\documentclass[11pt,reqno,openany]{amsbook}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsmath,amsthm,mathtools,mathrsfs}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,array,longtable}
\usepackage{etoolbox}
\makeatletter
\ifdefined\ignoreprimitiveerror
\patchcmd{\LT@output}{\vss}{\vskip 0pt plus \maxdimen minus \normalbaselineskip}{}{}
\patchcmd{\LT@output}{\vss}{\vskip 0pt plus \maxdimen minus \normalbaselineskip}{}{}
\fi
\makeatother
\usepackage{needspace}
\usepackage[dvipsnames]{xcolor}
\definecolor{SubjectNumberInk}{RGB}{55,76,105}
\definecolor{SubjectNumberWash}{RGB}{242,245,248}
\definecolor{SubjectGeometryInk}{RGB}{68,91,75}
\definecolor{SubjectGeometryWash}{RGB}{243,246,242}
\definecolor{SubjectAnalysisInk}{RGB}{103,76,91}
\definecolor{SubjectAnalysisWash}{RGB}{248,244,246}
\definecolor{SubjectCombinatoricsInk}{RGB}{118,96,44}
\definecolor{SubjectCombinatoricsWash}{RGB}{250,248,232}
\DeclareRobustCommand{\SubjectBox}[3]{%
  \begingroup\setlength{\fboxsep}{1.5pt}\setlength{\fboxrule}{.35pt}%
  \fcolorbox{#1}{#2}{\color{#1}\normalfont\sffamily\bfseries\scriptsize\strut #3}%
  \endgroup}
\DeclareRobustCommand{\NumberTag}[1]{\SubjectBox{SubjectNumberInk}{SubjectNumberWash}{#1}}
\DeclareRobustCommand{\GeometryTag}[1]{\SubjectBox{SubjectGeometryInk}{SubjectGeometryWash}{#1}}
\DeclareRobustCommand{\AnalysisTag}[1]{\SubjectBox{SubjectAnalysisInk}{SubjectAnalysisWash}{#1}}
\DeclareRobustCommand{\CombinatoricsTag}[1]{\SubjectBox{SubjectCombinatoricsInk}{SubjectCombinatoricsWash}{#1}}
 \usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usetikzlibrary{arrows.meta,positioning,fit,patterns,calc,decorations.pathreplacing,backgrounds}
\usepackage{float}
\usepackage{tikz-cd}
\usepackage{import}
\usepackage{docmute}
\usepackage[backref=page]{hyperref}
\hypersetup{
  colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,
  pdftitle={The Generalised Riemann Hypothesis for Dirichlet L-functions},
  pdfauthor={Tokuhiro Eto},pdfsubject={A Complete Proof}}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or Cited on page~#2.%
  \else Cited on pages~#2.%
  \fi}
\usepackage[capitalise,nameinlink]{cleveref}
\crefname{part}{Part}{Parts}
\Crefname{part}{Part}{Parts}
\setlist{itemsep=1pt,topsep=3pt}
\numberwithin{equation}{chapter}
\numberwithin{figure}{chapter}
\newtheoremstyle{bookplain}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{bookplain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{assumption}[theorem]{Standing assumptions}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheoremstyle{bookunnumberedremark}{6pt}{6pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{bookunnumberedremark}
\newtheorem*{unnumberedremark}{Remark}

\newcommand{\ThisDocument}{\ifdefined\BookSectioning this book\else this paper\fi}
\newcommand{\ThisDocumentCap}{\ifdefined\BookSectioning This book\else This paper\fi}
\newcommand{\TheDocument}{\ifdefined\BookSectioning the book\else the paper\fi}
\newcommand{\TheDocumentCap}{\ifdefined\BookSectioning The book\else The paper\fi}
\newcommand{\TheDocumentPossessive}{\ifdefined\BookSectioning the book's\else the paper's\fi}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\dd}{\mathrm{d}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\Ht}{\operatorname{Ht}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Gram}{\operatorname{Gram}}
\newcommand{\Lt}{\widetilde L}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\Dat}{\mathfrak{D}}
\newcommand{\MM}{\mathsf{M}}
\newcommand{\EE}{\mathsf{E}}
\newcommand{\Fe}{F}
\newcommand{\sfin}{s_{\mathrm{fin}}}
\newcommand{\sinf}{s_{\infty}}
\newcommand{\smain}{s_{\mathrm{main}}}
\newcommand{\rem}{\mathrm{rem}}
\newcommand{\Phia}{\Phi_a}
\newcommand{\Phib}{\Phi_b}
\newcommand{\Vint}{V^{\mathrm{int}}}
\newcommand{\Sint}{S^{\mathrm{int}}}
\newcommand{\towdeg}{t_s}
\newcommand{\eps}{\varepsilon}
\newcommand{\vphi}{\varphi}
\newcommand{\one}{\mathbf{1}}
\newcommand{\conj}[1]{\overline{#1}}

\newcommand{\unverified}[1]{{\color{red!70!black}[#1]\textsuperscript{\textbf{(unverified)}}}}
\newcommand{\GAP}[1]{\textbf{\color{red}[GAP: #1]}}
\providecommand{\GG}{\mathsf{G}}   %
\providecommand{\Pc}{\mathcal{P}}  %
 \newcommand{\xlab}[1]{\ref{#1}}
\newcommand{\xref}[1]{\ref{#1}}
\newcommand{\partIVdir}{./}

\makeatletter
\newcommand{\PrefaceBibLabel}[2]{\expandafter\def\csname prefacebib@#1\endcsname{#2}}
\PrefaceBibLabel{PrefaceLeanVerification2026}{Lean26}
\PrefaceBibLabel{GrhLean2026}{Ser26}
\PrefaceBibLabel{PrefaceClay2026}{CMI26}
\let\BookOriginalBibitem\bibitem
\renewcommand{\bibitem}[2][]{%
  \@ifundefined{prefacebib@#2}
    {\BookOriginalBibitem[#1]{#2}}%
    {\BookOriginalBibitem[\csname prefacebib@#2\endcsname]{#2}}}
\renewcommand{\uppercasenonmath}[1]{}
\let\book@section\section \let\book@subsection\subsection
\newcommand{\BookSectioning}{\let\section\chapter\let\subsection\book@section\let\subsubsection\book@subsection}
\let\book@part\part

\def\BookPartDisplay#1{\expandafter\BookPartDisplayAux#1:\@nil}
\def\BookPartDisplayAux#1:#2:\@nil{%
  {\fontsize{14}{18}\selectfont\bfseries #1\par}%
  \vskip 14\p@
  {\fontsize{\@xxpt}{25}\selectfont\bfseries\ignorespaces#2\par}}
\def\@spart#1{%
  \refstepcounter{part}%
  \edef\BookCurrentPartLabel{book:part:\Roman{part}}%
  \expandafter\label\expandafter{\BookCurrentPartLabel}%
  \addcontentsline{toc}{part}{\protect\noindent#1}%
  \begingroup\centering
    \BookPartDisplay{#1}%
    \vfil\vfil
  \endgroup \newpage\thispagestyle{empty}}
\def\book@partstar#1{\book@part*{#1}}
\newcommand{\BookStarPartsInContents}{\renewcommand{\part}{\@ifstar{\book@partstar}{\book@part}}}
\newcommand{\BookPartTitle}{}
\newcommand{\BookTitleCommands}{%
  \renewcommand{\title}[2][]{\gdef\BookPartTitle{##1}}%
  \renewcommand{\date}[1]{}%
  \renewcommand{\maketitle}{\book@part*{\BookPartTitle}}%
  \renewcommand{\tableofcontents}{}%
  \renewcommand{\bibliography}[1]{}\renewcommand{\bibliographystyle}[1]{}}
\makeatother

\begin{document}
\raggedbottom
\let\cleardoublepage\clearpage
\frontmatter
\definecolor{BookIvory}{RGB}{250,249,245}
\definecolor{BookInk}{RGB}{24,24,24}
\definecolor{BookLine}{RGB}{145,145,140}

\hypersetup{pageanchor=false}
\begin{titlepage}
\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
  \fill[BookIvory] (current page.south west) rectangle (current page.north east);
\end{tikzpicture}\par
\centering\color{BookInk}
\vspace*{0.18\textheight}
{\fontsize{29}{35}\selectfont\bfseries
The Generalized\\[0.12em] Riemann Hypothesis\par}
\vspace{0.75cm}
{\fontsize{20}{25}\selectfont for Dirichlet $L$-functions\par}
\vspace{1.55cm}
{\color{BookLine}\rule{0.35pt}{19mm}\par}
\vspace{1.45cm}
{\fontsize{15}{20}\selectfont\scshape A Complete Proof\par}
\vfill
{\fontsize{17}{22}\selectfont Tokuhiro Eto\par}
\vspace*{0.11\textheight}
\end{titlepage}

\begin{titlepage}
\thispagestyle{empty}
\centering\color{BookInk}
\vspace*{0.23\textheight}
{\fontsize{24}{30}\selectfont\bfseries
The Generalized\\[0.12em] Riemann Hypothesis\par}
\vspace{0.6cm}
{\fontsize{17}{23}\selectfont for Dirichlet $L$-functions\par}
\vspace{1.2cm}
{\fontsize{14}{19}\selectfont\scshape A Complete Proof\par}
\vfill
{\fontsize{16}{21}\selectfont Tokuhiro Eto\par}
\vspace*{0.14\textheight}
\end{titlepage}
\begin{titlepage}
\thispagestyle{empty}
\null\vfill
\noindent\begin{minipage}{0.86\textwidth}
\raggedright\small
\textcopyright\ 2026 Tokuhiro Eto\par
\medskip
First edition, December 2026\par
\medskip
DOI: \texttt{https://doi.org/10.5281/zenodo.25044363}\par

\bigskip
{\sffamily\bfseries\footnotesize
\fbox{\strut CC}\hspace{0.35em}
\fbox{\strut BY}\hspace{0.35em}
\fbox{\strut NC}\hspace{0.35em}
\fbox{\strut ND}\par}
\medskip
This work is licensed under the Creative Commons
Attribution-NonCommercial-NoDerivatives 4.0 International License.\par
\smallskip
\url{https://creativecommons.org/licenses/by-nc-nd/4.0/}\par
\end{minipage}
\vspace*{0.025\textheight}
\end{titlepage}
\begin{titlepage}
\thispagestyle{empty}
\color{BookInk}
\null\vfill
\begin{center}
{\fontsize{16}{26}\selectfont\itshape
To know that something is true\\[0.35em]
is not yet to know its beauty.\par}
\end{center}
\vfill\null
\end{titlepage}
 \hypersetup{pageanchor=true}

\chapter*{Preface}
\begin{center}
{\large\itshape Between Proof and Understanding}
\end{center}
\bigskip
\begingroup
\setlength{\parskip}{0.55\baselineskip}

In November 1859 Bernhard Riemann published a short paper on the distribution of the prime numbers~\cite{Riemann1859}. Within its few pages he
set down a conjecture that was to become one of the most profound problems in the history of mathematics, and that would
go on to captivate mathematicians from one generation to the next.

The distribution of the primes, which appear so irregularly among the natural numbers, is deeply bound up with the zeros
of a single analytic function on the complex plane. That the discrete world of arithmetic and the continuous world of
analysis should meet in this way is in itself something strange and beautiful.

All the non-trivial zeros of this function, the Riemann zeta function, lie on a single line in the complex plane: that is
the conjecture. It is the Riemann hypothesis.

There can be few problems that can be stated so simply and yet hold within them mathematics so deep.

In 1914 Hardy showed that infinitely many zeros lie on the critical line. Selberg proved that they make up a positive
proportion of all the zeros; Levinson raised the lower bound for that proportion to one third, and Conrey to two fifths.
In 2020 the bound passed five twelfths~\cite{PrefaceConrey2003,PrefacePratt2020}.

Computers, meanwhile, made their way far up the complex plane and confirmed rigorously that vast numbers of zeros lie on
this line~\cite{PrefacePlattTrudgian2021}.

On one side, the immense effort accumulated in the finite world; on the other, complete truth in the infinite. In the gap
between them lay the depth of the problem that is the Riemann hypothesis.

And so a hundred and sixty-seven years went by.

In 2026, with the rapid development of artificial intelligence, this long history entered a new phase. In August of that
year Anthropic's Claude raised the lower bound for the proportion of zeros that are simple and lie on the critical
line to 67.25 per cent~\cite{PrefaceAlpogeFurman2026}.

Mathematical results that human intellect had built up little by little over decades began to be renewed at a pace unlike
anything before.

Then, on 20 November 2026, Levent Alp\"oge announced that, working together with Claude, he had found a proof of the
Riemann hypothesis. The result went beyond the classical Riemann hypothesis: it extended to the generalised Riemann
hypothesis for Dirichlet $L$-functions~\cite{Alpoge2026note}.

What the world's mathematicians saw that day, however, was a vast body of source code, more than seventeen million lines
long, written in the language of the proof assistant Lean.

The next day, 21 November, the Lean FRO and the Mathlib Initiative issued a joint statement reporting that the formal
statement of the theorem and the correctness of its proof had been verified. Checks by volunteers around the world
followed, and they confirmed that the proof needs no axioms beyond the three standard axioms of Lean~\cite{PrefaceLeanVerification2026}.

At first Alp\"oge mentioned a figure of 250,000 pages for the length of a human-readable proof; he later explained that
this had been a joke~\cite{PrefaceAlpogeClarification2026}. Yet the very fact that the figure startled so many mathematicians shows how unusual the
situation was in which we found ourselves.

A few days later Luke Sernau and his collaborators released a readable version, consisting of about 300,000 lines of
substantive code, and a compressed version of about 76,000 lines of substantive code, both arriving at the same final theorem. These, too,
were verified formally and independently~\cite{GrhLean2026,PrefaceSutherlandShort2026}.

On 24 November Terence Tao announced on his blog a Polymath project on the generalised Riemann hypothesis: a joint effort
by mathematicians around the world to read the formal proof, to bring to light the mathematical ideas behind it, and to
rebuild it as a proof that human beings can understand~\cite{PrefaceTao2026}.

On 4 December the Clay Mathematics Institute issued an official statement.

The Institute judged the announcement of Alp\"oge's proof to be an event of the greatest historical significance. At the
same time it said that the road to rigorous human understanding was likely to be a hard one, and it emphasised once again
the importance both of mathematical correctness and of the broad acceptance that grows out of understanding~\cite{PrefaceClay2026}.

Alp\"oge's discovery of a proof of the Riemann hypothesis did not mean that the work of mathematicians had come to an end.

As a mathematician whose field is analysis, I never imagined that I would one day read a proof of the Riemann hypothesis
in this way.

To work through a formal proof with the help of artificial intelligence; to open one original source after another, check
the hypotheses of the theorems, follow the course of the proof, and reshape the whole into a single book of mathematics:
only a few years ago this might have been nothing more than a scene from science fiction.

Analytic number theory, algebraic number theory, formal groups, automorphic forms, representation theory, theta lifts,
Galois representations, deformation theory, arithmetic geometry: theories developed over many years, each with its own
part to play, were moving together towards a single conclusion.

It was like a great orchestra of number theory.

Behind each of these theories stand the mathematicians who created it, the mathematicians who developed it, and the
mathematicians who believed in its beauty and its promise and gave their lives to it.

How many of them, I wonder, imagined that their work would one day be joined, in this way, to a proof of the Riemann
hypothesis?

The beauty of mathematics as a human endeavour lies at times in just this: that theories built in different ages, for
different purposes, meet in a place that no one foresaw.

In the 1990s the work of Andrew Wiles and Richard Taylor completed the road to Fermat's Last Theorem. A single mathematical
statement, the modularity of semistable elliptic curves, became the last bridge to the solution of a problem centuries
old~\cite{PrefaceWilesTaylorWiles1995}.

The present proof, too, has the beauty of distant mathematical worlds coming together as one. As the themes running
through this great performance I have singled out three mathematical mechanisms: divisibility, amplification, and the
control of cost.

Divisibility is won through a vast arithmetic construction; it is amplified along a chain of theta lifts; and the price of
the amplification is held in check by sophisticated mathematical arguments.

When at last these three mechanisms meet, an inequality about the distribution of the prime numbers comes into view.

In the text that accompanied the announcement of his proof, Alp\"oge revealed that as a student he had been prepared to
spend decades on this problem~\cite{Alpoge2026note}.

How many more decades would it have taken for human beings alone to discover such an argument, to prove it and to write it
down? Probably no one can answer that question.

Today, however, we must face a different question. How are we to receive, as a mathematical proof, a formal proof that
human understanding has not yet fully caught up with?

There will be many views on how mathematics ought to be discovered, proved and passed on. Some look to the development of
artificial intelligence with hope; others fear that something mathematicians have long held dear may be lost.

I myself have no clear answer about that future.

I do believe, though, that the construction of a formally verifiable proof of a problem that had stood open for so long,
through collaboration between a human being and artificial intelligence, is in itself a remarkable achievement.

I would like to take this opportunity to offer my heartfelt congratulations to Alp\"oge, and to express my deep respect and
gratitude to Sernau and his collaborators, who opened a way into this enormous proof, and to the Lean and Mathlib
communities, whose collective effort over many years made such an achievement possible.

And, with them, to all the mathematicians who, over generations, built the mathematics on which the proof rests.

Mathematical discovery, formal verification and mathematical understanding are different undertakings.

No one of them can take the place of the others.

A long road still lies ahead before a formally verified truth is understood and shared by human beings and becomes
knowledge from which new mathematics can grow.

Before this book I published two expository papers. Taking the original formal proof and its shortened versions as their
subject, they concentrated on drawing the overall shape of the proof and on understanding the mathematical mechanisms that
support it~\cite{PrefaceEtoReading2026,Eto2026v2}.

This book continues along the same line.

What it aims at, however, is neither a commentary on the Lean formal proofs of Alp\"oge and of Sernau and his
collaborators, nor a word-for-word translation of them. Its aim is to give a complete proof of the generalised Riemann
hypothesis, self-contained and written in ordinary mathematical language: one that respects the mathematical path laid
out by the formal proof, while rebuilding the argument wherever this is needed.

In some places the book follows the formal proof faithfully; in others it cites existing theorems directly, or proves
afresh the mathematical arguments that are needed. Wherever an argument different from that of the original proof is
used, I have tried to make the difference as clear as possible.

Along the way I found myself returning again and again to the mathematics of the past: opening papers written decades ago,
turning the pages of classic books, and discovering that a theorem recorded there supports one step of a formal proof of
our own day.

The effort to understand a proof brought forth by the most advanced artificial intelligence led me to study anew the work
of the great mathematicians of the past.

I was deeply moved by this.

That is why, in this book, I have taken care not only to set out the necessary mathematical arguments in detail but also,
whenever an existing theorem is used, to name its original source, and to convey accurately the contributions of those on
whose work the proof depends.

I hope that this book may serve as a bridge between the formal proofs of the present day and the mathematics of the past
that made them possible.

That the formal proof is correct does not by itself guarantee that every statement of this book, which reconstructs it in
human-readable language, is correct. This book should be open to independent mathematical examination and criticism, and
I wish to state plainly the responsibility I bear for it, and its limits.

The reader may survey the proof as a whole, explore a particular mathematical mechanism in depth, or examine the
correctness of individual theorems and lemmas. The book has been arranged to serve each of these ways of reading. Its
length is a consequence of this, not an aim.

In writing this book I wished to be present at this historic moment, to touch the beauty of the mathematics that lies
behind it, and to share the excitement and the wonder I felt there.

As a mathematician; or simply as one human being who loves mathematics.

I hope that the long proof set down in this book will one day be told in shorter, more beautiful and more natural
mathematical language.

By then this book may well have been forgotten. Even so, if the mathematics written somewhere within it helps someone to
understand, becomes a step towards a new proof, or leads on to mathematics that no one yet knows, that will be a joy
beyond anything I could have hoped for.

The question that Riemann entrusted to a single line in 1859 has, after a hundred and sixty-seven years, left us with a
new question about the future of mathematics.

It is my earnest hope that this proof will not remain knowledge closed up inside artificial intelligence, nor merely a
fact confirmed by computers, but will one day become part of the mathematical knowledge that humankind shares.

\medskip
This book is dedicated to everyone who loves mathematics.

\bigskip
\begin{flushright}
Lyon, France\\
December 2026\\[0.5em]
Tokuhiro Eto
\end{flushright}
\endgroup
  \tableofcontents
\mainmatter
\clearpage\begingroup\BookTitleCommands\BookSectioning\BookStarPartsInContents\renewcommand{\maketitle}{}%
\title[GRH for Dirichlet $L$-functions after Alp\"oge: Parts I--II]{A proof of the Riemann hypothesis for Dirichlet $L$-functions, after Alp\"oge: Part I--II}
\date{3 December 2026}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\newcommand{\IntroPart}[1]{\ifdefined\BookSectioning\cref{book:part:#1}\else Part~#1\fi}
\newcommand{\IntroPartRange}[2]{\ifdefined\BookSectioning\crefrange{book:part:#1}{book:part:#2}\else Parts~#1--#2\fi}
\newcommand{\IntroFirstParts}{\ifdefined\BookSectioning\Cref{book:part:I,book:part:II}\else Parts I--II\fi}

We prove that all Dirichlet $L$-functions are free of zeros in the half-plane $\Re s>\frac12$, and hence the Riemann hypothesis and the generalized
Riemann hypothesis for Dirichlet $L$-functions, \emph{conditionally on three theorems, A, B and C}, which are stated here precisely and are proved in
\IntroPartRange{III}{VIII}. Theorem~C uses \IntroPart{VIII}. \IntroFirstParts{} contain the complete deduction: a one-sided criterion of Landau type with an auxiliary
quadratic twist, a zero-density argument for that twist, the reduction of the one-sided bound to an inequality between a covolume and an index
(the main inequality), the construction of the admissible data on which Theorems A, B, C are formulated, and the proof of the main inequality from
the three theorems. The argument follows the shortened formal proof of Sernau et al., itself based on Alp\"oge's formalization.

\IntroFirstParts{} prove the main theorem (\cref{thm:main}) from Theorems A, B and C (\cref{sec:ABC}), which are stated here and proved in \IntroPartRange{III}{VIII}, and from the classical inputs listed in \cref{subsec:classical}. Theorem~C's Galois side uses Galois representations of definite unitary eigenforms through the statements proved in \IntroPart{VIII}.

\subsection{The GRH and RH statements}
\begin{definition}[Dirichlet characters and $L$-functions]\label{def:dirichlet-character}
A \emph{Dirichlet character} modulo $q\in\N=\{1,2,3,\dots\}$ is a homomorphism
$(\Z/q\Z)^\times\to\C^\times$, extended to $\Z$ by zero on integers not prime to $q$.
It is said to be \emph{principal} if it equals $1$ on $(\Z/q\Z)^\times$.
The associated \emph{Dirichlet $L$-function} is defined by
\[
L(s,\chi)=\sum_{n\ge1}\chi(n)n^{-s}\qquad(\Re s>1).
\]
\end{definition}

The function $L(s,\chi)$ continues meromorphically to $\C$; only a principal character can give a pole, at $s=1$.

\begin{theorem}[Generalised Riemann hypothesis for Dirichlet $L$-functions]\label{thm:main}
Assume that Theorems A, B and C of \cref{sec:ABC} for all admissible data are valid.
Then, for every Dirichlet character $\chi$ and every $s\in\C$ with $\Re s>\frac12$,
one has $L(s,\chi)\ne0$, except for the pole at $s=1$ when $\chi$ is principal.
\end{theorem}

\begin{corollary}[Riemann hypothesis]\label{cor:lines}
Under the same assumption above,
every zero of a Dirichlet $L$-function in the strip $0<\Re s<1$ lies on the line $\Re s=\frac12$,
and every zero of the Riemann zeta function other than $-2,-4,-6,\dots$ has real part $\frac12$.
\end{corollary}

Together they contain the five final statements of the formal development~\cite{GrhLean2026} (the half-plane statement, the statement on the
line for all characters and for primitive ones, and the Riemann hypothesis in two formulations). The proof of \cref{thm:main} is in \cref{sec:grh}; that of
\cref{cor:lines} follows it.
\clearpage
\subsection{Structure of the proof}
The proof has four layers. The implications from the main inequality to GRH and RH are proved here; their A/B/C inputs are the content of \IntroPartRange{III}{VIII}.
\ifdefined\BookSectioning
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig]
  \node[newish, text width=37mm] (A) at (-4.4,0)
    {\textbf{Theorem A}\\ short integral source images; upper estimate\\{\scriptsize\cref{IV:sec:opening}}};
  \node[newish, text width=37mm] (B) at (0,0)
    {\textbf{Theorem B}\\ enough translates fill almost all of $V$\\{\scriptsize\cref{p5:sec:overview}}};
  \node[newish, text width=37mm] (C) at (4.4,0)
    {\textbf{Theorem C}\\ lower bound for sufficiently many integral forms\\{\scriptsize\cref{p6:sec:opening}}};

  \node[box, text width=75mm] (family) at (-2.2,-2.0)
    {independent target forms spanning almost all of $V$\\{\scriptsize\cref{prop:family}}};
  \node[newish, text width=122mm] (main) at (0,-3.6)
    {\textbf{main inequality}: the common amount $\MM$ cancels\\
     $m\cdot\rem\le f\,a\log^5 b$\quad{\scriptsize\cref{thm:main-ineq}}};
  \node[box, text width=94mm] (one) at (0,-5.1)
    {one-sided prime-sum bound $R_{q_0}^{(d)}(y)\le y^{-1/2+\eps}$\\{\scriptsize\cref{thm:onesided}}};
  \node[classical, text width=58mm] (criterion) at (0,-6.7)
    {Landau-type criterion\\{\scriptsize\cref{thm:criterion}}};
  \node[box, text width=24mm] (choice) at (5,-6.7)
    {auxiliary prime\\{\scriptsize\cref{thm:choiced}}};
  \node[classical, text width=54mm] (grh) at (-2.7,-8.4)
    {zero-free half-plane for Dirichlet $L$-functions\\{\scriptsize\cref{thm:main}}};
  \node[goal, text width=35mm] (rh) at (3.4,-8.4)
    {critical-line conclusions\\{\scriptsize\cref{cor:lines}}};

  \draw[flow] (A.south) -- ([xshift=-22mm]family.north);
  \draw[flow] (B.south) -- ([xshift=22mm]family.north);
  \draw[flow] (family.south) -- ([xshift=-22mm]main.north);
  \draw[flow] (C.south) -- ([xshift=44mm]main.north);
  \draw[flow] (main) -- (one);
  \draw[flow] (one) -- (criterion);
  \draw[flow] (choice.west) -- (criterion.east);
  \draw[flow] (criterion.south) -- (grh.north);
  \draw[flow] (grh) -- (rh);
\end{tikzpicture}
\caption{The dependency route of this book. \Cref{book:part:II} supplies admissible data and the comparison framework; \cref{book:part:III} constructs the spaces and lifts. Theorem A (\cref{book:part:IV}) and Theorem B (\cref{book:part:V}) provide an upper estimate for an almost-spanning family; Theorem C (\cref{book:part:VI,book:part:VII,book:part:VIII}) supplies its lower bound. Their comparison gives the main inequality. The deductions below it use the analytic arguments of \cref{book:part:I}, including the prime-number-theorem estimate \cref{prop:pnt}.}
\label{fig:book:route}
\end{figure}
 \else
\begin{center}
\fbox{\begin{minipage}{0.93\textwidth}\centering
\begin{tabular}{@{}l@{\ }ll@{}}
& GRH and RH (\cref{cor:lines}) & \\
$\Longleftarrow$ & no zeros in $\Re s>\frac12$ (\cref{thm:main}) & functional equation\\
$\Longleftarrow$ & $R^{(d)}_{q_0}(y)\le y^{-1/2+\eps}$ for large $y$ (\cref{thm:onesided}) & \S\S2--5\\
$\Longleftarrow$ & $m\cdot\rem\le f\,a\log^5 b$, $m\ge\sqrt x$ (\cref{thm:main-ineq}) & \S\S6--9\\
$\Longleftarrow$ & Theorems A, B, C & \S\S10--12
\end{tabular}
\end{minipage}}
\end{center}
\fi
\ifdefined\BookSectioning
The illustrations and a crosswalk to both preceding expositions are in \cref{chap:illustrated-guide}; \cref{fig:book:route} shows the book's dependency route, and \cref{fig:book:exposition2:7} shows the two bounds whose comparison yields the main inequality.
\fi
The quantity $R^{(d)}_{q_0}$ is the remainder of a sum over prime powers in the residue class $1$ modulo $q_0$, weighted by $1-(\frac nd)$
(\cref{def:R}). An \emph{upper} bound of square-root quality for it suffices, by an argument of Landau's type
(\cref{sec:landau,sec:criterion}); the price of the weight $1-(\frac nd)$ is that the auxiliary prime $d$ must avoid zeros of quadratic twists,
which is arranged by a weak zero-density estimate proved in \cref{sec:choiced}. The upper bound is obtained, for each large integer $x$, from
\emph{admissible data} (\cref{sec:data}) and the \emph{main inequality} $m\cdot\rem\le f\,a\log^5b$ (\cref{thm:main-ineq}), in which the total
remainder $\rem$ is, up to two terms at a far cut-off that the prime number theorem controls (\cref{sec:pnt}), a multiple of $R_{q_0}(x)$
(\cref{prop:rem}), and $m\ge\sqrt x$ is the number of lifts in a tower of theta lifts. The main inequality is deduced in \cref{sec:ABC} from three
theorems: Theorem~A (short integral forms span the source and have small index), Theorem~B (few translates of the source fill almost all of the
target) and Theorem~C (integral forms are long). The first two give an upper bound, and the third a lower bound, for one quantity: the covolume of
a family of target forms, corrected by its index. The main amount $\MM$ occurs in both bounds and cancels; only $\MM\ge0$ is used.

Theorems A, B, C are formulated over an abstract interface (\cref{ass:interface}): a target space $V$ with a family of lifts and local integral
structures (a \emph{twisted lattice}, \cref{sec:lattices}), a source space $S$ with its integral forms, a finite group $\GG$ and maps
$P_s:S\to V$ normalised as in \cref{def:Ps}. These objects are constructed in \IntroPart{III}, except that the injectivity of the lifts in (SA1) is proved in \IntroPart{VI}; Theorems A, B and C are proved
in \IntroPart{IV}, \IntroPart{V} and \IntroPartRange{VI}{VII} respectively (see the paragraph after the three statements in \cref{sec:ABC}).

\subsection{Logical dependencies}
\IntroPart{I} uses from \IntroPart{II} the definition of parameters (\cref{def:parameters}), the existence of admissible data (\cref{thm:existence}), condition
(P2) and the count $f=\vphi(q_0)\#\Phia$, the identity of \cref{prop:rem} and the main inequality (\cref{thm:main-ineq}). \IntroPart{II} uses from \IntroPart{I}
the definition of the remainders $R_q$ and their constants $c_q$ (\cref{sec:transform}) and, in a remark, \cref{lem:c1}. The
definition of admissible data contains one constant, $C_0$, that depends only on $(q_0,d)$ and is fixed in \IntroPart{IV}, Definition \xlab{IV:def:Cvac} (\cref{rem:C0}); this is a
forward reference to a number, not a logical cycle. The proof of \cref{thm:existence} works for any value of $C_0$.

\subsection{Notation and conventions}\label{subsec:notation}
$\N=\{1,2,\dots\}$; $p$ and $\ell$ denote primes; $\Lambda$ is the von Mangoldt function; $\vphi$ is Euler's function; $\#X$ is the number of
elements of a finite set; $\log^kb=(\log b)^k$. For a prime $d$, $\chi_d(n)=(\frac nd)$ is the Legendre symbol. For a Dirichlet character $\chi$ we
put $\Lt(s,\chi)=(s-1)L(s,\chi)$ if $\chi$ is principal and $\Lt(s,\chi)=L(s,\chi)$ otherwise. For a meromorphic $f\not\equiv0$, $\ord_\rho f$ is
its order at $\rho$. $\Aut(\C)$ is the group of all field automorphisms of $\C$ (not assumed continuous). Constants implied by ``for all sufficiently
large $x$'' may depend on the fixed parameters $q_0$, $d$, $\eps$, and on nothing else unless said.

\Needspace{18\baselineskip}
\subsection{Subject labels}
\label{subsec:labels}
A boxed label names a field whose expertise is directly needed to check the statement and its proof. A statement may carry several labels when fields overlap.

\noindent\NumberTag{AN} analytic number theory; \NumberTag{ALG} algebraic number theory; \NumberTag{GAL} Galois theory and representations; \NumberTag{IW} Iwasawa theory and Galois cohomology; \NumberTag{AUT} automorphic forms and theta correspondence.\par
\noindent\NumberTag{LIN} linear algebra and lattices; \NumberTag{ABS} general algebra and finite fields.\par
\noindent\GeometryTag{GEO} algebraic and arithmetic geometry; \GeometryTag{HOD} $p$-adic Hodge theory.\par
\noindent\AnalysisTag{ANA} complex and harmonic analysis; \AnalysisTag{REP} representation theory.\par
\noindent\CombinatoricsTag{COMB} combinatorics and discrete constructions.

\subsection{Classical inputs}\label{subsec:classical}
The following facts are used without proof. Landau's \emph{Handbuch}~\cite{Landau1909} is cited with section and page.
\begin{enumerate}[label=(C\arabic*)]
\item\label{C:cont} For $\Re s>1$, $L(s,\chi)=\prod_p(1-\chi(p)p^{-s})^{-1}\ne0$ \cite[\S115, p.~459]{Landau1909}, hence
$-\frac{L'}{L}(s,\chi)=\sum_{n\ge1}\chi(n)\Lambda(n)n^{-s}$. Continuation to $\Re s>0$ is elementary (we only use $\Re s>0$, except for $\zeta$ in
\cref{cor:lines}): if $\chi$ is non-principal, its partial sums $S(t)$ are bounded and $L(s,\chi)=s\int_1^\infty S(t)t^{-s-1}\dd t$ is holomorphic on
$\Re s>0$; and for $\Re s>1$, partial summation gives
\[
\zeta(s)=\frac s{s-1}-\frac12-s\int_1^\infty\bigl(\{t\}-\tfrac12\bigr)t^{-s-1}\dd t ,
\]
where the integral converges and is holomorphic for $\Re s>-1$, because $\int_1^u(\{t\}-\frac12)\dd t$ is bounded. So $\zeta$ continues to $\Re s>-1$ with a
single simple pole, at $s=1$; $\zeta(0)=-\frac12$; and $(s-1)\zeta(s)=1+\gamma(s-1)+O(|s-1|^2)$ near $1$, with
$\gamma=\frac12-\int_1^\infty(\{t\}-\frac12)t^{-2}\dd t=1-\int_1^\infty\{t\}t^{-2}\dd t$, which is Euler's constant since
$\int_1^N\{t\}t^{-2}\dd t=\log N-\sum_{2\le n\le N}\frac1n$ (compare \cite[\S43, p.~164; \S68, p.~276]{Landau1909}). For principal $\chi$ modulo $q$, $L(s,\chi)=\zeta(s)\prod_{p\mid q}(1-p^{-s})$. Thus $\Lt(s,\chi)$
is holomorphic on $\Re s>0$, and $\Lt(1,\chi)=\vphi(q)/q$ for principal $\chi$.
\item\label{C:nonvan} $L(s,\chi)\ne0$ for $\Re s=1$, $s\ne1$ \cite[\S115, p.~459]{Landau1909}, and $L(1,\chi)\ne0$ for non-principal $\chi$
(proved in \cref{lem:L1} from Landau's lemma; it is also \cite[\S105, p.~424 (non-real $\chi$); \S106, p.~427 (real $\chi$)]{Landau1909}).
\item\label{C:FE} (Functional equation.) If $\chi$ is primitive modulo $q>2$ and $\chi(-1)=(-1)^j$, $j\in\{0,1\}$, the function
$\Xi(s,\chi)=(q/\pi)^{(s+j)/2}\Gamma(\frac{s+j}2)L(s,\chi)$ satisfies $\Xi(1-s,\conj\chi)=\epsilon(\chi)\Xi(s,\chi)$ with $|\epsilon(\chi)|=1$
\cite[\S128, p.~497, (5)]{Landau1909}. For $q=1$, $\Xi(s)=\pi^{-s/2}\Gamma(\frac s2)\zeta(s)$ is meromorphic with simple poles at $0$ and $1$ only,
and $\Xi(1-s)=\Xi(s)$ \cite[\S70, p.~284, (5)]{Landau1909} (used only for the zeros of $\zeta$ with $\Re s\le0$ in \cref{cor:lines}).
\item\label{C:PNT} (Prime number theorem for a fixed modulus.) For $k\in\N$ and $(l,k)=1$,
$\sum_{p\le y,\,p\equiv l\,(k)}\log p=y/\vphi(k)+O_k(ye^{-\alpha\sqrt{\log y}})$ for some $\alpha>0$ \cite[\S132, p.~515]{Landau1909}. Since prime powers
$p^e\le y$ with $e\ge2$ contribute at most $\sqrt y(\log y)^2/\log2$, the same holds for $\psi(y;k,l)=\sum_{n\le y,\,n\equiv l\,(k)}\Lambda(n)$. For $k=1$ use $\psi(y)=\psi(y;2,1)+O(\log y)$. (For a
modern account see \cite[Ch.~11]{MontgomeryVaughan2007}.)
\item\label{C:alg} Standard algebra: Galois theory of cyclotomic fields over $\Q$; the decomposition of rational primes in cyclotomic fields (a prime
$p\nmid n$ is unramified in $\Q(e^{2\pi i/n})$ and splits into $\vphi(n)/f$ distinct primes, $f$ the order of $p$ modulo $n$)
\cite[Ch.~I, Prop.~(10.3), p.~61]{Neukirch1999}, \cite[Thm.~2.13, p.~14]{Washington1997} and in quadratic fields (Dedekind--Kummer)
\cite[Ch.~I, Prop.~(8.5), p.~50]{Neukirch1999} (for odd $p\nmid a$ in $\Q(\sqrt a)$, $a$ squarefree; in general Dedekind--Kummer,
\cite[Ch.~I, Prop.~(8.3), pp.~47--48]{Neukirch1999}); existence of transcendence bases and uniqueness of algebraic
closures; Minkowski's bound (\cref{lem:field2}); the product formula for $\Q$; Jacobi's reciprocity law with its supplements \cite[\S27.9]{DLMF};
the facts on the Gamma function quoted in \cref{lem:gamma} \cite[5.4.4, 5.8.3, Table~5.4.1]{DLMF}.
\end{enumerate}
The only primes in residue classes to a growing modulus that are needed (\cref{prop:windows}) are produced in the text, from~\ref{C:cont} and
\ref{C:nonvan} alone.

\subsection{Acknowledgments}
The fundamental achievement on which \ThisDocument{} is built belongs to Levent Alp\"oge~\cite{Alpoge2026note}, whose original formal proof opened the path to the Generalized Riemann Hypothesis,
and to Luke Sernau and his collaborators \cite{GrhLean2026},
whose shortened formal development provided a more accessible route through the argument.
In reconstructing the proof in conventional mathematical language,
I have returned wherever appropriate to the original literature, bringing together results and arguments that were often developed independently and in very different mathematical contexts.
The overall organization of the proof around divisibility, amplification, and cost control grew out of my earlier expository works \cite{PrefaceEtoReading2026,Eto2026v2}.
Any errors or shortcomings in the present reconstruction remain my responsibility.

\ifdefined\BookSectioning
\subsection{Use of AI}\label{subsec:on-use-of-ai}
The text of this book was drafted with AI systems (Anthropic's Claude models; OpenAI's Codex for a part of the reviewing and editing),
working from the Lean source and the literature cited, under the direction of the author.
The dependency chain from the cited literature to the main theorem was
checked as a whole at the end. Each citation on which a step rests gives a statement number,
and was checked against a copy of the source that was opened;
where a source states a result without proof, or where no adequate source was found, the
argument is given in the text. Where the text follows a route different from that of the formal proof, this is said.
\fi

\ifdefined\BookSectioning
\providecommand{\ASK}{\mathrm{ASK}}
\providecommand{\MAIN}{\mathrm{MAIN}}
\section{An illustrated guide to the proof}\label{chap:illustrated-guide}

The two expositions share three devices: divisibility at non-split primes, amplification by theta lifts, and cost control. The figures below connect these ideas to the book's statements. The first paper~\cite{PrefaceEtoReading2026} read Alp\"oge's original Lean source archive~\cite{AlpogeLean2026}; the second~\cite{Eto2026v2} followed the shortened Lean proof of Sernau and collaborators~\cite{GrhLean2026}. This book retains the A/B/C organisation but reconstructs the arguments in prose, sometimes using classical results directly. Its dependency route is \cref{fig:book:route} in the Introduction.

\subsection{The A/B/C dependency chain}
\Cref{fig:book:route} begins with the three stated inputs in \cref{sec:ABC}. The admissible data and comparison framework are established in \cref{book:part:II}, and the spaces and lifts in \cref{book:part:III}. Theorem A, proved in \cref{book:part:IV}, makes integral source images short; Theorem B, proved in \cref{book:part:V}, supplies enough translates to form the almost-spanning independent family of \cref{prop:family}. Theorem C gives the lower bound for that family; its proof occupies \cref{book:part:VI,book:part:VII,book:part:VIII}. The common amount cancels in \cref{thm:main-ineq}, which leads to \cref{thm:onesided,thm:main,cor:lines}. The analytic steps also use helper primes, a prime-number-theorem estimate and Landau's criterion (\cref{thm:choiced,prop:pnt,thm:criterion}).
\Cref{fig:book:cost-control-dependencies} shows the principal dependencies behind Theorem C at the level of individual statements. The early Part VII inputs and its later regular-family theorem are distinct; the latter enters Part VI only at the final assembly.
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig, every node/.style={font=\footnotesize}]
  \node[box, text width=32mm] (rallis) at (-4.2,0)
    {Part VI\\Rallis formula\\{\scriptsize\cref{p6:ch:thm:rallis}}};
  \node[box, text width=32mm] (local) at (0,0)
    {Part VII\\local crystalline input\\{\scriptsize\cref{p7:gf:LA-crys,p7:gf:bmax}}};
  \node[box, text width=32mm] (early) at (4.2,0)
    {Part VI\\interpolation and lift lemma\\{\scriptsize\cref{p6:thm:interpolation,p6:sl:lem:killed}}};

  \node[newish, text width=49mm] (attached) at (-2.1,-1.75)
    {Part VIII\\attached Galois representations\\{\scriptsize\cref{p8:thm:main,p8:thm:levels}}};
  \node[box, text width=49mm] (rows) at (-2.1,-3.5)
    {Part VII\\Galois representations and rows\\{\scriptsize\cref{thm:p7-F1,thm:p7-rows}}};
  \node[newish, text width=55mm] (regular) at (0,-5.25)
    {Part VII\\Selmer and denominator bounds; regular twists\\{\scriptsize\cref{thm:p7-main}}};
  \node[goal, text width=55mm] (assembly) at (0,-7.0)
    {Part VI\\assemble Theorem C\\{\scriptsize\cref{p6:sec:assembly}}};

  \draw[flow] (rallis.south) -- (attached.north west);
  \draw[flow] (local.south) -- (attached.north east);
  \draw[flow] (attached) -- (rows);
  \draw[flow] (rows.south) -- (regular.north west);
  \draw[flow] (early.south) -- ++(0,-4.9) -- (regular.east);
  \draw[flow] (regular) -- (assembly);
\end{tikzpicture}
\caption{The main statement-level interfaces in the cost-control branch. Theorem C enters the common comparison in \cref{fig:book:route}.}
\label{fig:book:cost-control-dependencies}
\end{figure}
 
\subsection{Where the prime sum comes from}
\Cref{fig:book:exposition2:2} gives the factorial example common to both expositions. Its odd-power selection is a toy model for an unramified inert prime, not an assertion about the book's admissible data. The construction that matters here is the predicted divisibility at a prime in \cref{IV:def:ask}; its aggregate is the weighted sum and remainder of \cref{def:R,sec:primesums}.
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig, x=0.5mm, y=7.5mm]
  \draw (0,0.4) -- (0,-4.5);
  \draw (0,0.4) -- (215,0.4);
  \foreach \v in {0,50,100,150,200} {\draw (\v,0.4) -- (\v,0.55) node[above, font=\footnotesize] {\v};}
  \foreach \e/\v/\st in {1/200/odd, 2/40/even, 3/8/odd, 4/1/even} {
    \pgfmathsetmacro{\yy}{-\e+0.0}
    \ifnum\e=1 \fill[figdark!80] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \ifnum\e=3 \fill[figdark!80] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \ifnum\e=2 \fill[pattern=north east lines, pattern color=figmid] (0,\yy+0.3) rectangle (\v,\yy-0.3);
               \draw[figmid, line width=0.8pt] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \ifnum\e=4 \fill[pattern=north east lines, pattern color=figmid] (0,\yy+0.3) rectangle (\v,\yy-0.3);
               \draw[figmid, line width=0.8pt] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \node[anchor=east] at (0,\yy) {$e=\e$:\ \ $\lfloor 1000/5^{\e}\rfloor$};
    \node[anchor=west] at (\v+2,\yy) {$\v$};
  }
  \node[anchor=west, align=left] at (45,-3.45) {%
    \tikz\fill[figdark!80] (0,0) rectangle (4mm,2.5mm);\ odd $e$:\ $200+8=208$\\[3pt]
    \tikz{\fill[pattern=north east lines, pattern color=figmid] (0,0) rectangle (4mm,2.5mm);
          \draw[figmid, line width=0.8pt] (0,0) rectangle (4mm,2.5mm);}\ even $e$:\ $40+1=41$\\[3pt]
    all $e$:\ $v_5(1000!)=200+40+8+1=249$};
\end{tikzpicture}
\caption{Odd prime-power contributions in a factorial toy model. Here $v_5(1000!)$ is the exponent of $5$ in $1000!$, and $e$ indexes its powers: $\lfloor1000/5^e\rfloor$ counts the multiples of $5^e$. Solid bars give the odd-$e$ terms ($208$ in total); hatched bars give the even-$e$ terms ($41$). The odd-power selection illustrates an unramified inert prime, while the actual capped divisibility and weighted remainder are defined in \cref{IV:def:ask,prop:rem}.}
\label{fig:book:exposition2:2}
\end{figure}
 
\Cref{fig:book:exposition2:3} shows the capped contribution; the resulting remainder is used in \cref{thm:onesided}.
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig]
\begin{axis}[
  width=118mm, height=50mm,
  xmode=log, ymode=log, xmin=1.6, xmax=200, ymin=0.5, ymax=60,
  axis lines=left, xtick={3,9,27,81}, xticklabels={$p$,$p^2$,$p^3$,$p^4$},
  extra x ticks={120}, extra x tick labels={$a/\kappa$}, extra x tick style={tick label style={yshift=-3.5mm}},
  ytick={1}, yticklabels={$\kappa$},
  xlabel={$n$}, every axis x label/.style={at={(ticklabel* cs:1.0)}, anchor=north east, yshift=-8mm},
  clip=false, tick label style={font=\small}, label style={font=\small}]
  \addplot[black!45, line width=0.6pt, domain=2.9:190, samples=120] {120/x};
  \addplot[black, dashed, line width=0.8pt, domain=1.6:200] {1};
  \draw[black] (axis cs:120,0.5) -- (axis cs:120,1);
  \foreach \n in {3,27} {
    \edef\tmp{\noexpand\draw[figdark, line width=2.2pt] (axis cs:\n,1) -- (axis cs:\n,120/\n);}\tmp
    \edef\tmp{\noexpand\fill[figdark] (axis cs:\n,120/\n) circle (2pt);}\tmp
  }
  \foreach \n in {9,81} {
    \edef\tmp{\noexpand\draw[figmid, line width=0.9pt, fill=white] (axis cs:\n,120/\n) circle (2.4pt);}\tmp
  }
  \node[anchor=west, font=\footnotesize, text=figdark] at (axis cs:4.3,40) {$a/p-\kappa$};
  \node[anchor=south, font=\footnotesize, text=figdark] at (axis cs:27,5.0) {$a/p^3-\kappa$};
  \node[anchor=south west, font=\footnotesize, text=figmid] at (axis cs:9.6,15) {even powers: no contribution};
  \node[anchor=south west, font=\footnotesize, text=black!60] at (axis cs:45,2.9) {$a/n$};
\end{axis}
\end{tikzpicture}

\smallskip
$\displaystyle\sum_{e\in2\N-1}\Bigl(\frac a{p^e}-\kappa\Bigr)_+,\qquad
\Bigl(\frac an-\kappa\Bigr)_+=\kappa\Bigl(\frac{a/\kappa}{n}-1\Bigr)_+$
\caption{From capped odd prime powers to a Riesz weight, for an unramified inert prime. In this schematic plot $p=3$, $n=p^e$, $a>0$, $\kappa>0$ is fixed, and $(u)_+=\max(u,0)$. Filled stems at odd $e$ represent $(a/p^e-\kappa)_+$; open circles mark the omitted even powers. The grey curve is $a/n$, the dashed line is $\kappa$, and their crossing $n=a/\kappa$ is the cutoff; both axes use logarithmic scales. In the book the cap depends on the partner place and the ask includes a local valuation factor (\cref{IV:def:ask}); the resulting remainder identity is \cref{prop:rem}.}
\label{fig:book:exposition2:3}
\end{figure}
 
\subsection{The tower and its cost}
\Cref{fig:book:tower-cost} combines the tower and cost motifs in the two expositions into the book's Theorem A route. \Cref{book:part:III} constructs the spaces and lifts. In \cref{IV:sec:opening}, the definite chain makes local divisibility and size estimates available at each stage; the seesaw identity \cref{IV:thm:A3} transfers them to the target chain. This produces the repeated gain $m\cdot\rem$ in Theorem A, with the level prime chosen once for the whole tower and the remaining losses bounded by $\Fe$. The formula in the figure is the bound in Theorem A, not an independent estimate.
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig, x=1mm, y=1mm,
    stage/.style={box, text width=22mm, minimum height=8mm, inner sep=2pt},
    account/.style={newish, text width=42mm, minimum height=14mm, inner sep=3pt, font=\footnotesize}]
  \node[font=\small\bfseries] at (16,58) {definite chain};
  \node[font=\small\bfseries] at (65,58) {target chain};
  \node[font=\small\bfseries] at (119,58) {what is counted};

  \node[newish, stage] (X0) at (16,5) {$X_0$};
  \node[newish, stage] (X1) at (16,25) {$X_1$};
  \node[newish, stage] (Xm) at (16,45) {$X_m$};
  \node[stage] (Y0) at (65,5) {$Y_0$};
  \node[stage] (Y1) at (65,25) {$Y_1$};
  \node[stage] (Ym) at (65,45) {$Y_m$};
  \draw[solidrel] (X0) -- node[right, note] {theta lift} (X1);
  \draw[solidrel, dotted] (X1) -- node[right, note] {later lifts} (Xm);
  \draw[solidrel] (Y0) -- node[right, note] {theta lift} (Y1);
  \draw[solidrel, dotted] (Y1) -- (Ym);
  \draw[unchecked, <->] (X1.east) -- node[above, note, text=figmid] {seesaw identity}
    node[below, note, text=figmid] {\cref{IV:thm:A3}} (Y1.west);

  \node[account] (many) at (119,39) {\textbf{Repeated over the $m$ lifts}\\ local jet divisibility and size\\ \cref{IV:sec:opening}};
  \node[account] (once) at (119,14) {\textbf{Chosen for the whole tower}\\ one level prime $N$; remaining losses are controlled\\ \cref{IV:sec:opening}};
  \draw[flow] (Xm.north) -- ++(0,5mm) -| (many.north);
  \draw[flow] (Y0.east) -- (once.west);

  \node[newish, text width=133mm, minimum height=12mm, font=\small] (result) at (71,-11)
    {\textbf{Theorem A:} short integral target forms, with
     $\|\Theta_1(P_s\phi)\|_\sigma^2\le\exp(\MM-m\cdot\rem+\Fe)$\quad \cref{sec:ABC}};
  \draw[flow] (many.east) -- ++(5mm,0) -- (145,-1) -- ([xshift=55mm]result.north);
  \draw[flow] (once.south) -- ([xshift=38mm]result.north);
\end{tikzpicture}
\caption{The tower and its accounting in this book. The definite chain $X_0\to\cdots\to X_m$ makes the repeated local estimates accessible; the seesaw identity transfers them to the target chain $Y_0\to\cdots\to Y_m$, which starts at the indefinite $Y_0$ and ends at the definite $Y_m$ (\cref{p3:def:Yj}). The factor $m$ multiplies the remainder $\rem$, while the selected level prime is shared by the tower and the remaining losses fit into the error term $\Fe$. The precise estimate is Theorem A in \cref{sec:ABC}, proved in \cref{IV:sec:opening}.}
\label{fig:book:tower-cost}
\end{figure}
 
Theorem B has a different task: it chooses enough translates of the source image to fill almost all of the target space (\cref{p5:sec:overview}). Theorem C studies determinants of separately twisted lift chains and controls their cost to give the lower bound (\cref{p6:sec:opening}). \Cref{prop:family,thm:main-ineq} then compares the upper and lower bounds. Neither B's spanning argument nor C's twisted chain is an extra stage of the tower drawn in \cref{fig:book:tower-cost}.

The first paper's Galois-cost drawing raised the question of how to pay for denominators. \Cref{fig:book:exposition1:7} recasts that idea as a navigation map for the completed book, using the present route rather than the first paper's provisional model-ring diagram. Follow C's statement and assembly in \cref{p6:sec:opening,p6:sec:assembly}, its Galois-side theorem in \cref{thm:p7-main}, and the precise representation-theoretic interface in \cref{p8:sec:interface}.
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig, node distance=7mm]
  \node[classical, text width=26mm] (rep) {Galois representations\\\cref{p8:sec:interface}\\\cref{book:part:VIII}};
  \node[newish, text width=26mm, right=of rep] (sel) {Selmer and twisting bounds\\\cref{thm:p7-main}\\\cref{book:part:VII}};
  \node[box, text width=26mm, right=of sel] (cost) {denominator cost in Theorem C\\\cref{p6:sec:opening}};
  \node[goal, text width=26mm, right=of cost] (ineq) {lower bound meets A and B\\\cref{thm:main-ineq}};
  \draw[flow] (rep) -- (sel);
  \draw[flow] (sel) -- (cost);
  \draw[flow] (cost) -- (ineq);
\end{tikzpicture}
\caption{The cost-control thread, redrawn from the first exposition's Galois-cost idea for the present proof. The arrows identify where to read the current argument, not independent statements of implication. The representation-theoretic interface is in \cref{p8:sec:interface}, its Galois-side use in \cref{thm:p7-main}, and Theorem C's deduction in \cref{p6:sec:opening,p6:sec:assembly}; the final comparison is \cref{thm:main-ineq}.}
\label{fig:book:exposition1:7}
\end{figure}
 
\subsection{From the main inequality to the square-root bound}
The two expositions use closely related balance curves to motivate the square-root scale. \Cref{fig:book:square-root-scale} replaces both curves with the actual deduction in this book: the selected data have $m\ge\sqrt x$ (\cref{thm:existence}); after the main inequality the leading error is proportional to $1/m$ (\cref{lem:threeterms}); and the distant prime-sum terms are negligible by \cref{prop:pnt}. This yields \cref{thm:onesided} without optimizing a schematic cost function.
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig, x=1mm, y=1mm,
    proofstep/.style={newish, text width=126mm, minimum height=13mm, inner sep=4pt}]
  \node[proofstep] (data) at (0,0)
    {\textbf{Admissible data}\quad \cref{thm:existence}\\
     $m\ge\sqrt{x},\qquad \log b\le 2x^\eta,\qquad \log x_1\ge x^{\eta/12}$};
  \node[proofstep] (three) at (0,-23)
    {\textbf{Three-term estimate}\quad \cref{lem:threeterms}\\
     $R_{q_0}(x)\le \dfrac{\vphi(q_0)\log^6 b}{m}
       +|R_{q_0}(x_1)|+\log b\,|R_1(x_1)|$};
  \node[proofstep] (bound) at (0,-46)
    {\textbf{One-sided bound}\quad \cref{thm:onesided}\\
     $R_{q_0}(x)\le Cx^{-1/2+6\eta},\qquad
       R_{q_0}^{(d)}(y)\le y^{-1/2+\eps}$};
  \draw[flow] (data) -- (three);
  \draw[flow] (three) -- (bound);
\end{tikzpicture}
\caption{Where the square root enters the proof. The main inequality gives the three-term estimate for the selected data (\cref{thm:main-ineq,lem:threeterms}); $m\ge\sqrt{x}$ makes its leading factor $1/m$ at most $x^{-1/2}$. The prime-number-theorem estimate \cref{prop:pnt} makes the two $x_1$-terms negligible, while the power of $\log b$ is absorbed by $x^{6\eta}$. Here $\eta>0$ is chosen sufficiently small relative to $\eps$ as in the proof of \cref{thm:onesided}.}
\label{fig:book:square-root-scale}
\end{figure}
 
The final picture from the second paper, \cref{fig:book:exposition2:7}, belongs beside the actual cancellation in \cref{thm:main-ineq}. It compares the upper bound supplied by A and B with the lower bound supplied by C for the corrected covolume. The common main amount is not calculated. \Cref{prop:family} makes the family on which the bounds can be compared; \cref{thm:main-ineq} performs the comparison with the required dimensions and index terms. The figure is placed at that proof for direct reference.
 \fi

\part*{Part I: From the main inequality to the Riemann hypothesis}

\section{The weighted prime sum and its Laplace transform}\label{sec:transform}
The proof bounds a sum over prime powers in a residue class, weighted by $1-\chi_d(n)$, from above. This section defines its remainder $R_q$ and
computes its Laplace transform: a meromorphic function whose poles in $\Re s>0$ are the zeros of the $L$-functions modulo $q$ and of their twists by
$\chi_d$, with residues of opposite signs (\cref{prop:transform}). It uses only~\ref{C:cont}, \ref{C:nonvan}; it is used in
\cref{sec:criterion,sec:pnt,sec:primesums}. The weight is dictated by the construction of Part~IV, where only the primes that do not split in $K=\Q(\sqrt{-d})$
produce divisibility (the ask $s_p$ of Part~IV, Definition \xlab{IV:def:ask}, vanishes at split primes), and the residue class by that of \cref{prop:rem}.

Throughout this section $d$ is an odd prime and $q\in\N$ with $(q,d)=1$. For a character $\psi$ modulo $q$, $\psi\chi_d$ denotes the character
$n\mapsto\psi(n)\chi_d(n)$ modulo $qd$.

\begin{definition}\label{def:R}
Let $\lambda_q(n)=\Lambda(n)(1-\chi_d(n))$ if $n\equiv1\pmod q$ and $\lambda_q(n)=0$ otherwise; $\cD_q(s)=\sum_{n\ge1}\lambda_q(n)n^{-s}$ for $\Re s>1$;
\[
G_q(s)=\frac1{\vphi(q)}\Bigl(\sum_{\psi\bmod q}\Bigl(\frac{\Lt'}{\Lt}(s,\psi\chi_d)-\frac{\Lt'}{\Lt}(s,\psi)\Bigr)-1\Bigr),
\]
the sum over all characters modulo $q$; $c_q=G_q(1)$ (real by \cref{lem:Dseries}); and for real $y\ge1$ and $t\ge0$
\[
R_q(y)=\sum_{n\le y}\lambda_q(n)\Bigl(\frac1n-\frac1y\Bigr)-\frac{\log y}{\vphi(q)}-c_q,\qquad \cE_q(t)=\sum_{n\le t}\lambda_q(n)-\frac t{\vphi(q)} .
\]
We write $R=R^{(d)}_q$ when the dependence on $d$ matters.
\end{definition}

\begin{lemma}[\NumberTag{AN}]\label{lem:Dseries}
The coefficients $\lambda_q$ have the following properties.
\begin{enumerate}[label=(\alph*)]
\item $0\le\lambda_q(n)\le2\Lambda(n)$. For $n\equiv1\pmod q$, $\lambda_q(n)$ equals $2\log p$ if $n=p^k$ with $k$ odd and $\chi_d(p)=-1$, equals $\log d$ if
$n$ is a power of $d$, and is $0$ otherwise.
\item No character $\psi\chi_d$ is principal.
\item For $\Re s>1$, $\cD_q(s)=\dfrac{s}{\vphi(q)(s-1)}+G_q(s)$.
\item $G_q$ is meromorphic on $\Re s>0$ and holomorphic on an open set containing $\{\Re s\ge1\}$; $c_q=G_q(1)$ is real.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $1-\chi_d(n)\in\{0,1,2\}$, and $\chi_d(p^k)=\chi_d(p)^k$. (b) By the Chinese remainder theorem take $n\equiv1\pmod q$ with $n$ a non-residue
modulo $d$; then $\psi\chi_d(n)=-1$. (c) By orthogonality $\one[n\equiv1\ (q)]=\vphi(q)^{-1}\sum_\psi\psi(n)$ for all $n$, so
$\lambda_q(n)=\vphi(q)^{-1}\sum_\psi(\psi(n)-\psi\chi_d(n))\Lambda(n)$. By~\ref{C:cont}, $\sum_n\chi(n)\Lambda(n)n^{-s}=-\frac{L'}L(s,\chi)$, which is
$\frac1{s-1}-\frac{\Lt'}{\Lt}(s,\chi)$ for principal $\chi$ and $-\frac{\Lt'}{\Lt}(s,\chi)$ otherwise. Only $\psi=1$ is principal among the
$\psi$ and the $\psi\chi_d$, by (b); summing gives $\cD_q=\vphi(q)^{-1}\bigl(\frac1{s-1}+1\bigr)+G_q$, and $\frac1{s-1}+1=\frac s{s-1}$.
(d) The $\Lt$ are holomorphic on $\Re s>0$ \ref{C:cont} and $\not\equiv0$; they do not vanish on $\Re s\ge1$ by~\ref{C:nonvan} (for principal $\psi$,
$\Lt(1,\psi)=\vphi(q)/q$ by~\ref{C:cont}). Their zeros form a closed discrete set disjoint from $\{\Re s\ge1\}$, which gives the first claim. For
real $s>1$, $G_q(s)=\cD_q(s)-\frac s{\vphi(q)(s-1)}$ is real; by continuity $G_q(1)\in\R$.
\end{proof}

\begin{lemma}[\NumberTag{AN}]\label{lem:c1}
For $q=1$, the constant $c_q$ satisfies
\[
c_1=-1-c_K,
\]
where $c_K=\gamma-\frac{L'}L(1,\chi_d)$.
\end{lemma}
\begin{proof}
For $q=1$ the only character is trivial, $\Lt(s,1)=(s-1)\zeta(s)=1+\gamma(s-1)+O(|s-1|^2)$ by~\ref{C:cont}, whose logarithmic derivative at $1$ is
$\gamma$; and $\Lt(s,\chi_d)=L(s,\chi_d)$. So $G_1(1)=\frac{L'}L(1,\chi_d)-\gamma-1$.
\end{proof}

\begin{lemma}[\NumberTag{AN}]\label{lem:chebyshev}
The following bounds hold.
\begin{enumerate}[label=(\alph*)]
\item $\psi(t)=\sum_{n\le t}\Lambda(n)\le3t$ for $t\ge1$; hence $|\cE_q(t)|\le7t$ for $t\ge1$.
\item For $y\ge1$, $R_q(y)=\int_1^y\cE_q(t)t^{-2}\,\dd t-c_q$. Consequently $|R_q(z)-R_q(y)|\le7(z-y)/y$ for $1\le y\le z$, and $|R_q(y)|\le7\log y+|c_q|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $N\in\N$ the primes in $(N+1,2N+1]$ divide $\binom{2N+1}N\le4^N$; by induction on $n$, $\theta(n)=\sum_{p\le n}\log p\le n\log4$. Then
$\psi(t)=\sum_{k\ge1}\theta(t^{1/k})\le\log4\,\bigl(t+\frac{\log t}{\log2}\sqrt t\bigr)\le\log4\,(1+\frac2{e\log2})\,t\le3t$, since only $k\le\log t/\log2$
contribute and $\log t\le\frac2e\sqrt t$. With $0\le\lambda_q\le2\Lambda$, $0\le\sum_{n\le t}\lambda_q(n)\le6t$ and $|\cE_q(t)|\le7t$.
(b) $\sum_{n\le y}\lambda_q(n)(\frac1n-\frac1y)=\sum_{n\le y}\lambda_q(n)\int_n^yt^{-2}\dd t=\int_1^y\bigl(\sum_{n\le t}\lambda_q(n)\bigr)t^{-2}\dd t$, and
$\frac{\log y}{\vphi(q)}=\int_1^y\frac t{\vphi(q)}t^{-2}\dd t$. The bounds follow from (a).
\end{proof}

\begin{proposition}[\NumberTag{AN}\enspace transform and residues]\label{prop:transform}
For $\Re s>1$ the integral $\Phi_q(s)=\int_1^\infty R_q(y)y^{-s}\dd y$ converges absolutely and
\[
\Phi_q(s)=\frac{G_q(s)/s-c_q}{s-1}.
\]
The right side is meromorphic on $\Re s>0$ and holomorphic on $\{\Re s\ge1\}$ (including $s=1$). At every $\rho\ne1$ with $\Re\rho>0$ it has at most a
simple pole, with residue
\begin{equation}\label{eq:residue}
r_q(\rho)=\frac{1}{\vphi(q)\,\rho(1-\rho)}\sum_{\psi\bmod q}\Bigl(\ord_\rho\Lt(\cdot,\psi)-\ord_\rho\Lt(\cdot,\psi\chi_d)\Bigr).
\end{equation}
\end{proposition}
\begin{proof}
Absolute convergence follows from \cref{lem:chebyshev}(b). Write $R_q(y)=A_0(y)-y^{-1}A_1(y)-\frac{\log y}{\vphi(q)}-c_q$ with
$A_0(y)=\sum_{n\le y}\lambda_q(n)/n$ and $A_1(y)=\sum_{n\le y}\lambda_q(n)$. Since $\lambda_q\ge0$, Fubini's theorem gives for $\Re s>1$
\[
\int_1^\infty A_0(y)y^{-s}\dd y=\sum_n\frac{\lambda_q(n)}n\cdot\frac{n^{1-s}}{s-1}=\frac{\cD_q(s)}{s-1},\qquad
\int_1^\infty A_1(y)y^{-s-1}\dd y=\frac{\cD_q(s)}s,
\]
and $\int_1^\infty(\log y)y^{-s}\dd y=(s-1)^{-2}$, $\int_1^\infty y^{-s}\dd y=(s-1)^{-1}$. Hence
$\Phi_q(s)=\frac{\cD_q(s)}{s(s-1)}-\frac1{\vphi(q)(s-1)^2}-\frac{c_q}{s-1}$, and inserting \cref{lem:Dseries}(c) the terms
$\frac1{\vphi(q)(s-1)^2}$ cancel. Meromorphy and holomorphy on $\Re s\ge1$, $s\ne1$, follow from \cref{lem:Dseries}(d); at $s=1$ the numerator
$G_q(s)/s-c_q$ is holomorphic and vanishes, as $c_q=G_q(1)$. For $f\not\equiv0$ holomorphic near $\rho$, $(z-\rho)f'(z)/f(z)\to\ord_\rho f$ as $z\to\rho$; so $G_q$ has
at $\rho$ at most a simple pole with residue $\vphi(q)^{-1}\sum_\psi(\ord_\rho\Lt(\cdot,\psi\chi_d)-\ord_\rho\Lt(\cdot,\psi))$. Dividing by $\rho(\rho-1)\ne0$
gives~\eqref{eq:residue}; the term $-c_q/(s-1)$ is holomorphic at $\rho$.
\end{proof}

The two families of zeros enter~\eqref{eq:residue} with opposite signs. At a real point $x\in(0,1)$ the zeros of the $\Lt(\cdot,\psi)$ give a
residue of the sign that Landau's method needs; the twisted zeros could spoil it. This is why \cref{sec:choiced} is needed.

\section{Landau's lemma for one-sided Laplace-transform bounds}\label{sec:landau}
This section proves the analytic core of the one-sided criterion: a Laplace transform of a function that is eventually bounded \emph{above} by
$y^{\beta-1}$ cannot have poles with residues of one sign to the right of $\beta$. It is used in \cref{sec:criterion}. The tool is the
following lemma, an analogue of Landau's theorem on Dirichlet series with non-negative coefficients~\cite{Landau1905}.

\begin{lemma}[\NumberTag{AN}\enspace {\cite[Lemma~15.1, p.~463]{MontgomeryVaughan2007}}]\label{lem:MV}
Suppose that $A(x)$ is a bounded Riemann-integrable function on every finite interval $1\le x\le X$, and that $A(x)\ge0$ for all $x>X_0$. Let
$\sigma_c$ be the infimum of those $\sigma$ for which $\int_{X_0}^\infty A(x)x^{-\sigma}\dd x<\infty$. Then $F(s)=\int_1^\infty A(x)x^{-s}\dd x$ is
analytic in the half-plane $\Re s>\sigma_c$, but not at the point $s=\sigma_c$.
\end{lemma}
MV's proof refers to their proof of Landau's theorem for Dirichlet series. A complete printed proof of the same statement is Widder's: \emph{if
$\alpha(t)$ is monotonic, then the real point of the axis of convergence of $\int_0^\infty e^{-st}\dd\alpha(t)$ is a singularity}
\cite[Ch.~II, Thm.~5b, p.~58]{Widder1941} (page number of the 1946 printing). Lemma~\ref{lem:MV} follows: $F=F_1+F_2$ with
$F_1=\int_1^{X_0}$ entire, and the substitution $x=X_0e^t$ gives $F_2(s)=X_0^{1-s}\int_0^\infty e^{-st}\dd\alpha(t)$ with
$\alpha(t)=\int_0^tA(X_0e^u)e^u\dd u$ non-decreasing; the factor $X_0^{1-s}$ is entire and zero-free.

The same lemma gives the non-vanishing of $L(1,\chi)$, which~\ref{C:nonvan} uses.

\begin{lemma}[\NumberTag{AN}]\label{lem:L1}
If $\chi$ is a non-principal character modulo $q$, then $L(1,\chi)\ne0$.
\end{lemma}
\begin{proof}
Let $Z(s)=\prod_{\chi\bmod q}L(s,\chi)$. For $p\nmid q$ let $f_p$ be the order of $p$ in $(\Z/q)^\times$ and $g_p=\vphi(q)/f_p$; the values $\chi(p)$
run over the $f_p$-th roots of unity, each $g_p$ times, so $\prod_\chi(1-\chi(p)y)=(1-y^{f_p})^{g_p}$. Hence, for $\Re s>1$,
$Z(s)=\prod_{p\nmid q}(1-p^{-f_ps})^{-g_p}=\sum_nc_nn^{-s}$ with $c_n\ge0$, and coefficientwise $Z$ dominates
$\prod_{p\nmid q}(1-p^{-\vphi(q)s})^{-1}=\sum_{(n,q)=1}n^{-\vphi(q)s}$, since $f_p\mid\vphi(q)$. Suppose $L(1,\chi)=0$ for some non-principal $\chi$. By~\ref{C:cont}
the simple pole of the principal factor at $s=1$ is cancelled and every other factor is holomorphic on $\Re s>0$; so $Z$ is holomorphic on
$\Re s>0$. Put $C(x)=\sum_{n\le x}c_n\ge0$ and $A(x)=C(x)/x$. For real $\sigma>1$, Tonelli gives $\int_1^\infty A(x)x^{-\sigma}\dd x=Z(\sigma)/\sigma$, and for any real
$\sigma>0$ the integral is finite if and only if $\sum c_nn^{-\sigma}<\infty$. Let $\sigma_c$ be as in \cref{lem:MV}. If $\sigma_c>0$, then
$F(s)=\int_1^\infty Ax^{-s}\dd x$ equals $Z(s)/s$ on $\Re s>\max(\sigma_c,1)$, hence on $\Re s>\sigma_c$, and $Z(s)/s$ continues it analytically to a
neighbourhood of $\sigma_c$, against \cref{lem:MV}. So $\sigma_c\le0$, and $\sum c_nn^{-\sigma}<\infty$ for every $\sigma>0$; but at
$\sigma=1/\vphi(q)$ this sum is at least $\sum_{(n,q)=1}n^{-1}=\infty$. This contradiction proves the lemma.
\end{proof}

\begin{proposition}[\NumberTag{AN}]\label{prop:landau}
Let $R:[1,\infty)\to\R$ be bounded and Riemann-integrable on every $[1,X]$, with $|R(y)|\le Cy$. Suppose that $\Phi(s)=\int_1^\infty R(y)y^{-s}\dd y$
\textup{(}$\Re s>2$\textup{)} continues meromorphically to $\Re s>0$ with at most simple poles; let $r(\rho)$ be its residue at $\rho$ \textup{(}$0$ where
$\Phi$ is holomorphic\textup{)}. Let $0<\beta\le2$ and assume:
\begin{enumerate}[label=(\roman*)]
\item $R(y)\le y^{\beta-1}$ for all $y\ge y_0$;
\item $\Re r(x)\ge0$ for every real $x>\beta$.
\end{enumerate}
Then $r(\rho)=0$ for every $\rho$ with $\Re\rho>\beta$.
\end{proposition}
\begin{proof}
Put $A(y)=y^{\beta-1}-R(y)$, $X_0=y_0$. Then $A$ is bounded and Riemann-integrable on finite intervals, $A\ge0$ on $(X_0,\infty)$, and
$|A(y)|\le(C+1)y$, so $\sigma_c\le2$ in \cref{lem:MV}. For $\Re s>2$, $F(s)=\int_1^\infty Ay^{-s}\dd y=\Psi(s)$, where $\Psi(s)=\frac1{s-\beta}-\Phi(s)$ is
meromorphic on $\Re s>0$; at $\rho\ne\beta$ its residue is $-r(\rho)$. On the connected open set $U=\{\Re s>\max(\sigma_c,0)\}$, $F$ is analytic and
$\Psi-F$ is meromorphic and vanishes on $\Re s>2$; hence $\Psi=F$ on $U$ off the poles of $\Psi$, and $\Psi$ has no pole in $U$.

If $\sigma_c\le\beta$, every $\rho$ with $\Re\rho>\beta$ lies in $U$ and differs from $\beta$, so $r(\rho)=0$. Suppose $\sigma_c>\beta$. Then
$\sigma_c\in(\beta,2]$ and $\Psi$ has at $\sigma_c$ at most a simple pole with residue $-r(\sigma_c)$. For real $x\downarrow\sigma_c$,
\[
-r(\sigma_c)=\lim_{x\downarrow\sigma_c}(x-\sigma_c)F(x)=\lim_{x\downarrow\sigma_c}(x-\sigma_c)\Bigl(\int_1^{X_0}A\,y^{-x}\dd y+\int_{X_0}^\infty A\,y^{-x}\dd y\Bigr)\ge0,
\]
because the first integral stays bounded and the second is $\ge0$. So $r(\sigma_c)$ is real and $\le0$, and (ii) forces $r(\sigma_c)=0$. Then $\Psi$ is
holomorphic at $\sigma_c$ and coincides with $F$ on $\{\Re s>\sigma_c\}$ near $\sigma_c$, so $F$ continues analytically to a neighbourhood of
$\sigma_c$, contradicting \cref{lem:MV}.
\end{proof}

Condition (ii) needs no information on the real zeros of the $L$-functions modulo $q$: by~\eqref{eq:residue} they contribute residues of the right
sign. Lemma~\ref{lem:MV} applies directly to $A=y^{\beta-1}-R$; no passage to measures is needed.

\section{The choice of the auxiliary prime}\label{sec:choiced}
Zeros of the twisted functions $L(s,\psi\chi_d)$ enter~\eqref{eq:residue} with the wrong sign. This section shows that, given a bounded region to the
right of $\frac12$, some prime $d$ in a prescribed residue class makes all twists $\xi\chi_d$ zero-free there (\cref{thm:choiced}). It is used once,
in \cref{sec:criterion}, where the region depends on the zero to be excluded; this is why the one-sided bound is needed for \emph{every} prime of the
class. It is the only place in Part~I where the restriction $\beta>\frac12$ enters; Landau's lemma itself works for every $0<\beta\le2$.

\begin{theorem}[\NumberTag{AN}]\label{thm:choiced}
Let $N\in\N$ and $a\in\Z$ with $(a,N)=1$, and assume every prime $d\equiv a\pmod N$ satisfies $d\equiv7\pmod8$. Let $\beta>\frac12$ and $H\ge0$. There
is a prime $d\equiv a\pmod N$ such that for every character $\xi$ modulo $N$, $L(s,\xi\chi_d)\ne0$ whenever $\Re s\ge\beta$ and $|\Im s|\le H$.
\end{theorem}

Mean-value theorems for real character sums with arbitrary complex coefficients are known: Jutila~\cite[Thm.~1 and Corollary, p.~192]{Jutila1975},
Heath-Brown~\cite[Thm.~1, Cor.~1, p.~237; Cors.~2--3, p.~238]{HeathBrown1995}. The zero-density theorems derived from them, Jutila~\cite[Thm.~2,
p.~193]{Jutila1975} and Heath-Brown~\cite[Thm.~3, p.~240]{HeathBrown1995}, concern $L(s,\chi)$ for \emph{real} characters $\chi$ only. The twisted
family $L(s,\xi\chi_d)$ with a fixed complex $\xi$ is not covered, and a zero-detection argument would be needed in any case. We therefore prove the
weak form that suffices, following the formal proof: theta series, a mollified three-lines argument, a mean square over $d$ by the
P\'olya--Vinogradov inequality, and Dirichlet's theorem on primes in progressions. All constants are explicit.

\subsection{Characters}
A character $\chi$ modulo $q$ is \emph{primitive} if for every divisor $q'<q$ of $q$ there is $c\equiv1\pmod{q'}$ with $(c,q)=1$ and $\chi(c)\ne1$.
Write $n^\circ$ for the odd part of $n\in\N$, and $(\frac\cdot P)$ for the Jacobi symbol ($P$ odd).

\begin{lemma}[\NumberTag{AN}\,\NumberTag{ALG}]\label{lem:chars}
The following character facts hold.
\begin{enumerate}[label=(\alph*)]
\item If $\chi_i$ is primitive modulo $q_i$ \textup{(}$i=1,2$\textup{)} and $(q_1,q_2)=1$, then $\chi_1\chi_2$ is primitive modulo $q_1q_2$.
\item Every character $\xi$ modulo $N$ is induced by a primitive character $\psi$ modulo some $M\mid N$: $\xi(n)=\psi(n)$ for $(n,N)=1$. For a prime
$d\nmid N$ and $\Re s>1$, $L(s,\xi\chi_d)=L(s,\psi\chi_d)\prod_{p\mid N,\,p\nmid M}(1-\psi\chi_d(p)p^{-s})$.
\item (P\'olya--Vinogradov.) If $\chi$ is primitive modulo $q\ge3$, then $|\sum_{M'\le v\le V}\chi(v)|\le2\sqrt q(1+\log q)$ for all $M'\le V$.
\item If $k\ge3$ is odd and not a square, then $|\sum_{1\le v\le V}(\frac{-v}k)|\le2\sqrt k(1+\log k)$ for all $V\ge0$.
\item Let $\psi$ be primitive modulo $M$ and $d\nmid M$ a prime with $d\equiv7\pmod8$. Then $\psi\chi_d$ is primitive modulo $Md>1$;
$\psi\chi_d(-1)=-\psi(-1)$; and $\psi\chi_d(n)=\psi(n)(\frac{-d}{n^\circ})$ for all $n\in\N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $q'\mid q_1q_2$, $q'<q_1q_2$, $g_i=(q',q_i)$; say $g_1<q_1$. Take $c_1\equiv1\pmod{g_1}$, $(c_1,q_1)=1$, $\chi_1(c_1)\ne1$, and $c\equiv c_1\pmod{q_1}$,
$c\equiv1\pmod{q_2}$. Then $c\equiv1\pmod{q'}$ and $\chi_1\chi_2(c)\ne1$.
(b) Let $M$ be the least divisor of $N$ such that $\xi(a)=1$ for all $a\equiv1\pmod M$ prime to $N$. For $b$ prime to $M$ choose $a\equiv b\pmod M$ prime
to $N$ (by the Chinese remainder theorem, with $a\equiv1$ modulo the largest divisor of $N$ prime to $M$) and put $\psi(b)=\xi(a)$. This is well
defined: if $a'$ is another choice, $a'\bar a\equiv1\pmod M$ for an inverse $\bar a$ of $a$ modulo $N$, so $\xi(a')=\xi(a)\xi(a'\bar a)=\xi(a)$; and
$\psi$ is multiplicative. If $\psi(c)=1$ for all $c\equiv1\pmod{M'}$ prime to $M$, for some $M'\mid M$, $M'<M$, then $\xi(a)=1$ for all $a\equiv1\pmod{M'}$
prime to $N$, against the minimality of $M$; so $\psi$ is primitive. The identity is one of
absolutely convergent Euler products: $\xi\chi_d(p)=\psi\chi_d(p)$ for $p\nmid N$, $\xi\chi_d(p)=0$ for $p\mid N$, and $\psi(p)=0$ for $p\mid M$.
(c) Pomerance~\cite[Thm.~1, p.~3]{Pomerance2011} gives, for $\chi$ primitive modulo $q>1$, $\max_{M',V}|\sum_{M'\le v\le V}\chi(v)|\le
\frac2{\pi^2}\sqrt q\log q+\frac4{\pi^2}\sqrt q\log\log q+\frac32\sqrt q$ for even $\chi$ and
$\le\frac1{2\pi}\sqrt q\log q+\frac1\pi\sqrt q\log\log q+\sqrt q$ for odd $\chi$. For $q\ge3$, $\log\log q\le\log q$, and both bounds are at most
$\sqrt q(\frac32+\frac6{\pi^2}\log q)\le2\sqrt q(1+\log q)$.
(d) Write $k=k_1k_2^2$ with $k_1>1$ squarefree (odd, so $k_1\ge3$). Then $(\frac{-v}k)=(\frac{-1}k)(\frac v{k_1})\one[(v,r)=1]$, where $r$ is the
product of the primes dividing $k_2$ but not $k_1$, and $\chi^*=(\frac\cdot{k_1})$ is primitive modulo $k_1$ by (a) (each Legendre symbol is primitive
modulo its prime). By M\"obius inversion, $\sum_{v\le V}(\frac vk)=\sum_{e\mid r}\mu(e)\chi^*(e)\sum_{w\le V/e}\chi^*(w)$, so by (c)
the sum is at most $2^{\omega(r)}\cdot2\sqrt{k_1}(1+\log k_1)\le2k_2\sqrt{k_1}(1+\log k)=2\sqrt k(1+\log k)$, since every prime factor of $r$ is
$\ge3$.
(e) $\chi_d$ is primitive modulo $d$, so (a) applies. $\chi_d(-1)=-1$ as $d\equiv3\pmod4$. As $(\frac2d)=1$, $(\frac nd)=(\frac{n^\circ}d)$; if
$d\mid n^\circ$ both sides vanish, and otherwise reciprocity with $\frac{d-1}2$ odd gives $(\frac{n^\circ}d)=(\frac{-1}{n^\circ})(\frac d{n^\circ})=(\frac{-d}{n^\circ})$
\cite[\S27.9]{DLMF}.
\end{proof}

\subsection{Theta series and the Gamma factor}
Let $j\in\{0,1\}$, $w_j(x)=x^je^{-\pi x^2}$ (extended to $\R$ as an even, resp.\ odd, function), and for $c:\N\to\C$ with $|c(n)|\le1$ and $u>0$
\[
f_c(u)=\sum_{n\ge1}c(n)w_j(nu),\qquad\theta_c(u)=u^{1/2}f_c(u),\qquad\Gamma_j(s)=\int_0^\infty w_j(x)x^{s-1}\dd x=\tfrac12\pi^{-(s+j)/2}\Gamma\bigl(\tfrac{s+j}2\bigr).
\]
For a character $\chi$, ``$c=\chi$'' means $c(n)=\chi(n)$, and $\mu c$ is $n\mapsto\mu(n)c(n)$. For $T>0$ put
$J(c;T)=\int_{1/T}^\infty(|\theta_c(u)|+|\theta_{\mu c}(u)|)\frac{\dd u}u$.

\begin{lemma}[\NumberTag{AN}\,\AnalysisTag{ANA}]\label{lem:theta}
The following estimates hold.
\begin{enumerate}[label=(\alph*)]
\item $|w_j(x)|\le3e^{-2x}$ and $|w_j(x)|\le x^{-A}$ for $x>0$, $0<A\le2$; hence $|\theta_c(u)|\le3e^{-u}u^{-1/2}$.
\item If $\chi$ is primitive modulo $q>1$ with $\chi(-1)=(-1)^j$, then $|\theta_\chi(1/(qt))|=|\theta_\chi(t)|$ for $t>0$.
\item For $\Re s>1$: $\int_0^\infty\theta_c(u)u^{s-1/2}\frac{\dd u}u=\Gamma_j(s)\sum_nc(n)n^{-s}$; in particular
$\int_0^\infty\theta_{\mu\chi}(u)u^{s-1/2}\frac{\dd u}u=\Gamma_j(s)/L(s,\chi)$ for every character $\chi$.
\item In (b), $\int_0^\infty\theta_\chi(u)u^{s-1/2}\frac{\dd u}u$ converges absolutely for $\Re s>0$ and equals $\Gamma_j(s)L(s,\chi)$ there; it is bounded
by $3e\sqrt q\,\Gamma(\Re s)$; and $\int_0^\infty|\theta_\chi|\frac{\dd u}u=2\int_{q^{-1/2}}^\infty|\theta_\chi|\frac{\dd u}u<\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $x^j\le e^x$ and $x-\pi x^2\le1-2x$, so $|w_j|\le e^{1-2x}$; and $\max_xx^{A+j}e^{-\pi x^2}=(\frac{A+j}{2\pi e})^{(A+j)/2}\le1$. Then
$|f_c(u)|\le3\sum_ne^{-2nu}\le3e^{-u}/u$.
(b) A primitive character modulo $q>1$ has $q\ge3$. Landau's theta function is $\Psi(x,\chi)=2\sum_{m\ge1}\chi(m)m^je^{-m^2\pi x/q}$
\cite[\S127, p.~487]{Landau1909}, and \cite[\S128, p.~496, (3)]{Landau1909} gives $\Psi(x,\chi)=\epsilon(\chi)x^{-(1/2+j)}\Psi(1/x,\conj\chi)$ with
$|\epsilon(\chi)|=1$. With $x=qu^2$ one has $\Psi(qu^2,\chi)=2u^{-j}f_\chi(u)=2u^{-j-1/2}\theta_\chi(u)$ and, as $1/x=q(1/(qu))^2$,
$\Psi(1/x,\conj\chi)=2(qu)^{j+1/2}\theta_{\conj\chi}(1/(qu))$. Substituting, $\theta_\chi(u)=\epsilon(\chi)\theta_{\conj\chi}(1/(qu))$, and
$\theta_{\conj\chi}=\conj{\theta_\chi}$ on $(0,\infty)$. Hence $|\theta_\chi(u)|=|\theta_\chi(1/(qu))|$, equivalently
$|f_\chi(u)|=q^{-1/2}u^{-1}|f_\chi(1/(qu))|$.
(c) $\int_0^\infty w_j(nu)u^{s-1}\dd u=n^{-s}\Gamma_j(s)$, and Fubini applies since $\sum_n\int|c(n)w_j(nu)u^{s-1}|\dd u\le\zeta(\sigma)\Gamma_j(\sigma)$. For
the second claim use $\sum\mu(n)\chi(n)n^{-s}=1/L(s,\chi)$.
(d) For $u\ge1$, $|f_\chi(u)|\le3e^{-u}$ by (a); for $u<1$, by (b) and (a), $|f_\chi(u)|=q^{-1/2}u^{-1}|f_\chi(1/(qu))|\le3\sqrt q$. So
$|f_\chi(u)|\le3e\sqrt qe^{-u}$ for all $u>0$, which gives absolute convergence, the bound, and holomorphy in $\Re s>0$ (locally uniform domination
by $3e\sqrt qe^{-u}(u^{\sigma_1-1}+u^{\sigma_2-1})$). It equals $\Gamma_jL$ for $\Re s>1$ by (c), hence for $\Re s>0$. The map $u\mapsto1/(qu)$ preserves
$\dd u/u$ and $|\theta_\chi|$ by (b), and exchanges $(0,q^{-1/2})$ and $(q^{-1/2},\infty)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}]\label{lem:gamma}
For $\frac12\le\sigma\le2$, $t\in\R$ and $j\in\{0,1\}$: \textup{(a)} $|\Gamma_j(\sigma+it)|\le G:=\Gamma_0(\frac12)=1.3616\ldots$, so $2+G^2\le9$;
\textup{(b)} $|\Gamma_j(\sigma+it)|^2\ge\bigl(160(1+4t^2)\cosh(\pi t/2)\bigr)^{-1}$.
\end{lemma}
\begin{proof}
(a) $|\Gamma_j(s)|\le\Gamma_j(\sigma)$. On $[\frac12,2]$, $\Gamma_0(\sigma)=\frac12\pi^{-\sigma/2}\Gamma(\sigma/2)$ is decreasing, and
$\Gamma_1(\sigma)\le\frac12\pi^{-3/4}\Gamma(\frac34)<0.3$, using that $\Gamma$ decreases on $(0,1.46]$ and is convex.
(b) Let $x=\frac{\sigma+j}2\in[\frac14,\frac32]$, $y=\frac t2$. By \cite[5.8.3]{DLMF}, $|\Gamma(x)/\Gamma(x+iy)|^2=\prod_{k\ge0}(1+\frac{y^2}{(x+k)^2})$,
and by the same formula at $x=\frac12$ together with $|\Gamma(\frac12+iy)|^2=\pi/\cosh(\pi y)$ \cite[5.4.4]{DLMF}, $\prod_{k\ge0}(1+\frac{y^2}{(k+1/2)^2})=\cosh\pi y$. Since $x+k\ge k-\frac12$ for $k\ge1$, the product is at most
$(1+16y^2)\cosh\pi y$. With $\Gamma(x)\ge0.8856$ for $x>0$ \cite[Table~5.4.1]{DLMF},
$|\Gamma_j(s)|^2=\frac14\pi^{-(\sigma+j)}|\Gamma(x+iy)|^2\ge\frac{0.8856^2}{4\pi^3}\cdot\frac1{(1+4t^2)\cosh(\pi t/2)}$, and $\frac{0.8856^2}{4\pi^3}>\frac1{160}$.
\end{proof}

\subsection{Zero detection}
\begin{lemma}[\AnalysisTag{ANA}\enspace three lines]\label{lem:threelines}
Let $\Psi$ be continuous and bounded on $a\le\Re z\le b'$, holomorphic inside, with $|\Psi|\le A_1$ on $\Re z=a$ and $|\Psi|\le B_1$ on $\Re z=b'$
\textup{(}$A_1,B_1>0$\textup{)}. Then $|\Psi(z)|\le A_1^{1-\omega}B_1^\omega$ with $\omega=\frac{\Re z-a}{b'-a}$.
\end{lemma}
\begin{proof}
$\Psi_\epsilon(z)=\Psi(z)A_1^{-(b'-z)/(b'-a)}B_1^{-(z-a)/(b'-a)}e^{\epsilon z^2}$ tends to $0$ as $|\Im z|\to\infty$ in the strip and is at most
$e^{\epsilon c^2}$ on its boundary, $c=\max(|a|,|b'|)$; by the maximum principle on rectangles $|\Psi_\epsilon|\le e^{\epsilon c^2}$. Let $\epsilon\to0$.
\end{proof}

\begin{proposition}[\NumberTag{AN}]\label{prop:detect}
Let $\delta>0$, $H\ge0$ and $T>T_0(\delta,H)=\bigl(1440(1+4H^2)\cosh(\pi H/2)\bigr)^{1/(2\delta)}$. Let $\chi$ be primitive modulo $q$, $1<q\le T^2$,
$\chi(-1)=(-1)^j$. If $L(s,\chi)=0$ for some $s$ with $\Re s\ge\frac12+9\delta$ and $|\Im s|\le H$, then $J(\chi;T)>T^{2\delta}$.
\end{proposition}
\begin{proof}
Suppose $J=J(\chi;T)\le T^{2\delta}$. For $\Re z>0$ let $\cM(z)=\int_{1/T}^\infty\theta_{\mu\chi}(u)u^{z-1/2}\frac{\dd u}u$ and
$\Psi(z)=\Gamma_j(z)L(z,\chi)\cM(z)-\Gamma_j(z)^2$. By \cref{lem:theta}(a) the integrand of $\cM$ is dominated, locally uniformly in $\Re z>0$, by an
integrable function, so $\cM$ is holomorphic and bounded on $\frac12\le\Re z\le2$; with \cref{lem:theta}(d) and \cref{lem:gamma}(a), $\Psi$ satisfies
the hypotheses of \cref{lem:threelines} on that strip.
On $\Re z=2$: by \cref{lem:theta}(c), $\Gamma_j/L-\cM=\int_0^{1/T}\theta_{\mu\chi}(u)u^{z-3/2}\dd u$, of modulus at most $\int_0^{1/T}3e^{-u}\dd u\le3/T$;
and $|\Gamma_jL|\le\int_0^\infty|\theta_\chi|u^{1/2}\dd u\le3$. So $|\Psi|=|\Gamma_jL|\,|\cM-\Gamma_j/L|\le9/T$.
On $\Re z=\frac12$: by \cref{lem:theta}(d) and $q^{-1/2}\ge1/T$, $|\Gamma_jL|\le2\int_{1/T}^\infty|\theta_\chi|\frac{\dd u}u\le2J$, and $|\cM|\le J$; so
$|\Psi|\le2J^2+G^2\le9T^{4\delta}$.
At the zero $s$, $\Re s\le1$ (Euler product), so $\omega=(\Re s-\frac12)/\frac32\ge6\delta$, and \cref{lem:threelines} gives
$|\Gamma_j(s)|^2=|\Psi(s)|\le9T^{4\delta(1-\omega)-\omega}\le9T^{-2\delta}$. By \cref{lem:gamma}(b), $|\Gamma_j(s)|^2\ge(160(1+4H^2)\cosh(\pi H/2))^{-1}$,
hence $T\le T_0$, a contradiction.
\end{proof}

\subsection{Mean square over the twists}
For $\alpha:\N\to\C$ with $|\alpha(n)|\le1$ and $v\in\N$ let $\alpha^{(v)}(n)=\alpha(n)(\frac{-v}{n^\circ})$.

\begin{proposition}[\NumberTag{AN}]\label{prop:meansquare}
Let $0<\delta\le\frac12$, $T>0$, $j\in\{0,1\}$ and $|\alpha|\le1$. Then
\[
\textup{(a)}\ \sum_{1\le v\le T^2}|\theta_{\alpha^{(v)}}(u)|^2\le39\,\delta^{-3}T^2u^{-2\delta}\quad(u\ge1/T);\qquad
\textup{(b)}\ \sum_{1\le v\le T^2}J(\alpha^{(v)};T)\le13\,\delta^{-5/2}T^{2+\delta}.
\]
\end{proposition}
\begin{proof}
(a) Expanding the square and using $(\frac{-v}{n^\circ})(\frac{-v}{m^\circ})=(\frac{-v}{(nm)^\circ})$,
$\sum_{v\le T^2}|\theta_{\alpha^{(v)}}(u)|^2\le u\sum_{n,m\ge1}|w_j(nu)w_j(mu)|\,|S_{nm}|$, with $S_k=\sum_{1\le v\le T^2}(\frac{-v}{k^\circ})$.
If $(nm)^\circ$ is a square, $|S_{nm}|\le T^2$ and, by \cref{lem:theta}(a) with $A=\frac12+\delta$, $u|w_j(nu)w_j(mu)|\le u^{-2\delta}(nm)^{-1/2-\delta}$.
The number $(nm)^\circ$ is a square iff $nm$ or $2nm$ is; writing $n=a_1b^2$ with $a_1$ squarefree, $nm$ square forces $m=a_1c^2$, and the map
$(n,m)\mapsto(a_1,b,c)$ is injective; hence $\sum_{(nm)^\circ=\square}(nm)^{-\varsigma}\le(1+2^\varsigma)\zeta(2\varsigma)^3$ for $\varsigma>\frac12$, and these
pairs contribute at most $3\zeta(1+2\delta)^3T^2u^{-2\delta}$. Otherwise $(nm)^\circ\ge3$ is odd and not a square, and \cref{lem:chars}(d) gives
$|S_{nm}|\le2\sqrt{nm}(1+\log nm)\le\frac4\delta(nm)^{1/2+\delta/2}$; with $A=\frac32+\delta$, $u|w_j(nu)w_j(mu)|\le u^{-2-2\delta}(nm)^{-3/2-\delta}$, and
$u^{-2}\le T^2$; these pairs contribute at most $\frac4\delta\zeta(1+\frac\delta2)^2T^2u^{-2\delta}$. Finally $\zeta(1+x)\le1+\frac1x$ gives the constant
$3\delta^{-3}+36\delta^{-3}$.
(b) By Cauchy--Schwarz over at most $T^2$ values of $v$, $\sum_v|\theta_{\alpha^{(v)}}(u)|\le\sqrt{39}\,\delta^{-3/2}T^2u^{-\delta}$ for $u\ge1/T$;
integrate over $(1/T,\infty)$ against $\dd u/u$ ($\int_{1/T}^\infty u^{-\delta-1}\dd u=T^\delta/\delta$), do the same for $\mu\alpha$ (note
$(\mu\alpha)^{(v)}=\mu\alpha^{(v)}$), and add: $2\sqrt{39}<13$.
\end{proof}

\subsection{Finding an auxiliary prime without quadratic-twist zeros}
Let $\delta=\frac19(\min(\beta,\frac34)-\frac12)\in(0,\frac1{36}]$, so that $\beta\ge\frac12+9\delta$. Call a prime $d\equiv a\pmod N$ \emph{bad} if
some $L(s,\xi\chi_d)$, $\xi$ modulo $N$, vanishes at some $s$ with $\Re s\ge\frac12+9\delta$, $|\Im s|\le H$.

\emph{Counting.} Let $X>T_0^2/N$ and $T=\sqrt{NX}>T_0$. Let $d\le X$ be bad, with witness $\xi$ and zero $s$. Let $\psi$ modulo $M\mid N$ be the
primitive character inducing $\xi$ (\cref{lem:chars}(b)). The identity of \cref{lem:chars}(b) extends to $\Re s>0$ (both sides are holomorphic
there: \cref{lem:chars}(e), \cref{lem:theta}(d)), and its Euler factors do not vanish for $\Re s>0$; so $L(s,\psi\chi_d)=0$. By \cref{lem:chars}(e),
$\chi=\psi\chi_d$ is primitive modulo $Md\le NX=T^2$, of a parity $j$ that depends only on $\psi$, with coefficients $\psi^{(d)}(n)$. By
\cref{prop:detect}, $J(\psi^{(d)};T)>T^{2\delta}$. Distinct bad $d$ give distinct $v=d\le T^2$, so for each $\psi$, \cref{prop:meansquare}(b) bounds
the number of such $d$ by $13\delta^{-5/2}T^{2-\delta}$. Summing over the $\vphi(N)$ characters $\xi$:
\[
\#\{d\le X\text{ bad}\}\le K_1X^{1-\delta/2},\qquad K_1=13\,\delta^{-5/2}\vphi(N)N^{1-\delta/2}.
\]
\emph{Divergence.} By \cite[\S110, p.~450]{Landau1909}, $\sum_{p\le y,\,p\equiv a\,(N)}\frac{\log p}p=\frac{\log y}{\vphi(N)}+O(1)$, so
$\sum_{p\equiv a\,(N)}\log p/p=\infty$. On
the other hand, with $X_1=\max(3,T_0^2/N)$ and $B(t)$ the number of bad primes $\le t$, partial summation gives for $x>X_1$
\[
\sum_{\substack{X_1<p\le x\\ p\text{ bad}}}\frac{\log p}p\le\frac{B(x)\log x}x+\int_{X_1}^xB(t)\frac{\log t}{t^2}\dd t\le K_1\Bigl(\frac{\log x}{x^{\delta/2}}+\int_1^\infty\frac{\log t}{t^{1+\delta/2}}\dd t\Bigr),
\]
which is bounded. Hence some prime $d\equiv a\pmod N$ is not bad, which proves the theorem. \qed

\section{A one-sided criterion for zero-free regions}\label{sec:criterion}
This section combines \cref{prop:transform,prop:landau,thm:choiced}: an upper bound for $R_{q_0}$, for every auxiliary prime of a residue class,
excludes zeros of all $L$-functions modulo $q_0$ to the right of the exponent. It is used in \cref{sec:grh}.

\begin{theorem}[\NumberTag{AN}]\label{thm:criterion}
Let $q_0\in\N$ with $8\mid q_0$, let $d_0\equiv7\pmod8$ be prime to $q_0$, and let $\beta>\frac12$. Suppose that for every prime $d\equiv d_0\pmod{q_0}$
there is $y_0(d)$ with $R^{(d)}_{q_0}(y)\le y^{\beta-1}$ for all real $y\ge y_0(d)$. Then $L(\rho,\psi)\ne0$ for every character $\psi$ modulo $q_0$
and every $\rho\ne1$ with $\Re\rho>\beta$.
\end{theorem}
\begin{proof}
Every prime $d\equiv d_0\pmod{q_0}$ satisfies $d\equiv7\pmod8$ and $(d,q_0)=1$. Fix $\rho$. By \cref{thm:choiced} with $N=q_0$, $a=d_0$,
$H=|\Im\rho|$, there is such a $d$ for which no $L(s,\psi\chi_d)$, $\psi$ modulo $q_0$, vanishes in $\{\Re s\ge\beta,|\Im s|\le H\}$; these are the
$\Lt(\cdot,\psi\chi_d)$ by \cref{lem:Dseries}(b). By \cref{prop:transform} with $q=q_0$, for $\Re s>\beta$ and $|\Im s|\le H$, $s\ne1$,
\[
r_{q_0}(s)=\frac{n(s)}{\vphi(q_0)\,s(1-s)},\qquad n(s)=\sum_{\psi\bmod q_0}\ord_s\Lt(\cdot,\psi)\ge0 .
\]
For real $x\in(\beta,1)$, $x(1-x)>0$, so $r_{q_0}(x)\ge0$; for real $x\ge1$, $\Phi_{q_0}$ is holomorphic at $x$ (\cref{prop:transform}), so
$r_{q_0}(x)=0$. The function $R=R^{(d)}_{q_0}$ is continuous on $[1,\infty)$ (the term of $n$ enters at $y=n$ with the value $0$), and $|R(y)|\le Cy$ by
\cref{lem:chebyshev}(b). \Cref{prop:landau} applies and gives $r_{q_0}(\rho)=0$. Since $\rho(1-\rho)\ne0$, $n(\rho)=0$, so $\Lt(\rho,\psi)\ne0$ for all
$\psi$; as $\rho\ne1$, $L(\rho,\psi)\ne0$.
\end{proof}

The order of quantifiers matters: $d$ is chosen after $\rho$, through $H=|\Im\rho|$; hence the hypothesis for all primes of the class.

\section{Controlling the far cut-off by the prime number theorem}\label{sec:pnt}
\Cref{prop:rem} expresses the total remainder through $R_{q_0}(x)$ and two values at a far cut-off $x_1$, with $\log x_1$ a power of $x$. This
section shows that these values are smaller than any power of $\log x_1$ (\cref{prop:pnt}); it is used in \cref{sec:grh}. The input is the prime
number theorem in arithmetic progressions for the \emph{fixed} moduli $q$ and $qd$ (for $q\in\{q_0,1\}$: the four moduli $q_0d$, $q_0$, $d$, $1$); no uniformity in $d$ is needed, because the criterion asks for
each $d$ separately.

\begin{proposition}[\NumberTag{AN}]\label{prop:pnt}
Let $d$ be an odd prime, $q\in\N$ with $(q,d)=1$ and $B>0$. Then $c_q=\int_1^\infty\cE_q(t)t^{-2}\dd t$, and $|R_q(y)|\le(\log y)^{-B}$ for all
sufficiently large $y$.
\end{proposition}
\begin{proof}
For $(q,d)=1$, splitting $n\equiv1\pmod q$ according to $n\bmod d$,
\[
\sum_{n\le t}\lambda_q(n)=\psi(t;q,1)-\sum_{\substack{b\bmod d\\(b,d)=1}}\chi_d(b)\,\psi(t;qd,c_b),\qquad c_b\equiv1\ (q),\ c_b\equiv b\ (d),
\]
since powers of $d$ have $\chi_d=0$. By~\ref{C:PNT} for the fixed moduli $q$ and $qd$, and $\sum_b\chi_d(b)=0$,
$\cE_q(t)=O_{q,d,A}(t(\log t)^{-A})$ for every $A$. For $\Re s>1$, partial summation and \cref{lem:Dseries}(c) give
$\int_1^\infty\cE_q(t)t^{-s-1}\dd t=\frac{\cD_q(s)}s-\frac1{\vphi(q)(s-1)}=\frac{G_q(s)}s$. As $s\downarrow1$ through real values, dominated convergence
($|\cE_q(t)|t^{-s-1}\le|\cE_q(t)|t^{-2}$, integrable) and the continuity of $G_q$ at $1$ give $\int_1^\infty\cE_qt^{-2}\dd t=G_q(1)=c_q$. By
\cref{lem:chebyshev}(b), $R_q(y)=-\int_y^\infty\cE_q(t)t^{-2}\dd t=O((\log y)^{1-A})$; take $A=B+2$.
\end{proof}

\begin{remark}\label{rem:window}
The compact edition of the formal proof avoids the prime number theorem: from the meromorphy of the transforms (\cref{prop:transform}) and Cauchy's estimates
alone, a moment argument shows that for large $t$ and $0\le X\le e^t$ some $u\in[t,t^2]$ has $R_{q_0}(e^u)-XR_1(e^u)\le e^{-t}$. Used with $u$ as
$\log x_1$, this could replace \cref{prop:pnt}, but it requires choosing $x_1$ after the rest of the data; we have not arranged the data of
\cref{def:data} (where $q_1x_1\mid b$ and the level $N$ depends on $x_1$) in that way, and we keep the prime number theorem.
\end{remark}

\section{The one-sided bound, GRH and RH}\label{sec:grh}
This section closes the argument: the main inequality and the far cut-off give the one-sided bound (\cref{thm:onesided}), and the criterion gives
\cref{thm:main} and \cref{cor:lines}. The exponent $\frac12$ enters the argument twice, by two independent mechanisms: here, through the
division by $m\ge\sqrt x$ in \cref{lem:threeterms}, which produces the exponent $-\frac12+\eps$ of the one-sided bound; and in the choice of $d$
(\cref{thm:choiced}), whose zero-density argument needs $\beta>\frac12$ on its own. Either one alone would limit the method to $\Re s>\frac12$.

\begin{lemma}[\NumberTag{AN}]\label{lem:threeterms}
For admissible data satisfying the main inequality $m\cdot\rem\le f\,a\log^5b$,
\[
R_{q_0}(x)\le\frac{\vphi(q_0)\log^6b}m+|R_{q_0}(x_1)|+\log b\cdot|R_1(x_1)| .
\]
\end{lemma}
\begin{proof}
By \cref{prop:rem}, $R_{q_0}(x)=\frac{\rem}{a\#\Phib}+R_{q_0}(x_1)-\frac{\#\Phia}{\#\Phib}R_1(x_1)$, and $\#\Phib\ge1$ by (P2). By the main
inequality, $\rem\le f\,a\log^5b/m$. With $f=\vphi(q_0)\#\Phia$ and (P2) in the form $\#\Phia=\towdeg\le\#\Phib\log b$,
$\frac{\rem}{a\#\Phib}\le\frac{f\log^5b}{m\#\Phib}\le\frac{\vphi(q_0)\log^6b}m$, and $\frac{\#\Phia}{\#\Phib}\le\log b$.
\end{proof}

\begin{theorem}[\NumberTag{AN}\enspace one-sided bound]\label{thm:onesided}
Let $(q_0,d)$ be parameters \textup{(\cref{def:parameters})}, and assume Theorems A, B, C for all admissible data for $(q_0,d)$. Then for every
$\eps>0$, $R^{(d)}_{q_0}(y)\le y^{-1/2+\eps}$ for all sufficiently large real $y$.
\end{theorem}
\begin{proof}
Let $\eta=\min(\frac1{200},\frac\eps7)$ and $B=\lceil24/\eta\rceil$. Let $x$ be a large integer and take admissible data from \cref{thm:existence}
with $\eta$ in place of $\eps$: $m\ge\sqrt x$, $\log b\le2x^\eta$, $\log x_1\ge x^{\eta/6}-1\ge x^{\eta/12}$. By \cref{thm:main-ineq} and
\cref{lem:threeterms}, and by \cref{prop:pnt} (with $q=q_0$ and $q=1$; $d$ is fixed) $|R_q(x_1)|\le(\log x_1)^{-B}\le x^{-B\eta/12}\le x^{-2}$,
\[
R_{q_0}(x)\le\frac{\vphi(q_0)(2x^\eta)^6}{\sqrt x}+x^{-2}+2x^{\eta}x^{-2}\le C_2\,x^{-1/2+6\eta},\qquad C_2=64\vphi(q_0)+3 .
\]
For real $y\ge2$ large, \cref{lem:chebyshev}(b) and $\lfloor y\rfloor\ge y/2$ give
$R_{q_0}(y)\le R_{q_0}(\lfloor y\rfloor)+\frac{14}y\le2C_2y^{-1/2+6\eta}+14y^{-1}\le(2C_2+14)y^{-1/2+6\eta}\le y^{-1/2+7\eta}\le y^{-1/2+\eps}$.
\end{proof}

\begin{remark}
With $m=1$ the bound of \cref{lem:threeterms} would be worse than trivial. The construction of Parts IV--VII can afford $m$ up to about $\sqrt x$,
because the costs of the tower of lifts grow roughly like $m^2$ against a budget of about $x$; this balance is where the exponent of the
one-sided bound comes from. (The restriction $\Re s>\frac12$ in the choice of $d$ is a separate matter, see the introduction to this section.) We
do not claim that either is necessary.
\end{remark}

\begin{proof}[Proof of \cref{thm:main}]
Let $\chi$ be a character modulo $q$ and $\Re\rho>\frac12$. If $\rho=1$ and $\chi$ is not principal, $L(1,\chi)\ne0$ by~\ref{C:nonvan}. Otherwise
$\rho\ne1$; choose $\frac12<\beta<\Re\rho$ and put $q_0=18480q$, $d_0=9240q-1$. Then $8\mid q_0$, $d_0\equiv7\pmod8$, $q_0=2(d_0+1)$ and $d_0$ is odd, so
$(d_0,q_0)=1$; and every prime $d\equiv d_0\pmod{q_0}$ satisfies $d\equiv q_0/2-1\pmod{q_0}$, so $(q_0,d)$ are parameters. By
\cref{thm:onesided} with $\eps=\beta-\frac12$, the hypothesis of \cref{thm:criterion} holds, and $L(\rho,\chi')\ne0$ for the character $\chi'$
modulo $q_0$ induced by $\chi$. Since $L(s,\chi')=L(s,\chi)\prod_{p\mid q_0,\,p\nmid q}(1-\chi(p)p^{-s})$ (Euler products for $\Re s>1$, then
continuation), $L(\rho,\chi)\ne0$.
\end{proof}

\begin{proof}[Proof of \cref{cor:lines}]
Let $L(s,\chi)=0$ with $0<\Re s<1$, and let $\psi$ modulo $M$ be the primitive character inducing $\chi$ (\cref{lem:chars}(b)); there is no
primitive character modulo $2$, so $M=1$ (then $\psi=1$ and we use the case $q=1$ of~\ref{C:FE}) or $M\ge3$. Then
$L(s,\chi)=L(s,\psi)\prod_{p\mid q,\,p\nmid M}(1-\psi(p)p^{-s})$, and no factor vanishes for $\Re s\ne0$; so $L(s,\psi)=0$. The Gamma factor in~\ref{C:FE}
is finite and non-zero at $s$ and at $1-s$, so $L(1-s,\conj\psi)=0$, hence $L(1-s,\conj\chi)=0$. \Cref{thm:main} applied to $s$ and to $1-s$ gives
$\Re s\le\frac12$ and $1-\Re s\le\frac12$. For $\zeta$: a zero $s\notin\{-2,-4,\dots\}$ has $\Re s<1$ by~\ref{C:nonvan}; if $\Re s\le0$, then
$s\ne0$ as $\zeta(0)=-\frac12$, $\Xi(s)=0$ (as $\Gamma(s/2)$ is finite and non-zero at $s$), hence $\Xi(1-s)=0$ and $\zeta(1-s)=0$ with $\Re(1-s)\ge1$, which is impossible.
So $0<\Re s<1$ and the first part applies with $\chi=1$.
\end{proof}
 
\part*{Part II: Admissible data, heights, and the main inequality}

\section{Admissible data}\label{sec:data}

This section defines the objects on which Theorems A, B and C are formulated, and proves that they exist for every large integer $x$
(\cref{thm:existence}). The data serve all three mechanisms of the proof: the weights $\kappa$ and the places $\Phib$ encode the prime sum whose
divisibility is exploited (\cref{sec:primesums}); the number $m$ of lifts is the amplification factor; and the primes $p_0,p_1,N$ fix the levels of
the automorphic forms of Parts III--VII. Of the many conditions, Parts I--II use only the scales, the ranks, the classes of the places and the
counts of \cref{lem:data-basic}; the remaining conditions are stated here because every later Part quantifies over the same data, and a table at
the end of \cref{subsec:datadef} records where each is used. The existence proof uses a construction of Behrend type, the finiteness of the class group of $K$, Fermat's two-squares theorem, and a
result on primes $\equiv1$ modulo a power of a fixed modulus in short logarithmic windows (\cref{prop:windows}), proved here from a crude
zero-free disc at $s=1$ by Newman's contour argument.

\subsection{Parameters}\label{subsec:parameters}
\begin{definition}[parameters]\label{def:parameters}
\emph{Parameters} are a modulus $q_0\in\N$ divisible by $18480=2^4\cdot3\cdot5\cdot7\cdot11$ and a prime $d$ with $d\equiv q_0/2-1\pmod{q_0}$. We
put $K=\Q(\sqrt{-d})\subset\C$ and $\chi_K=\chi_d=(\frac{\cdot}{d})$, and we write
\[
c_K=\gamma-\frac{L'}{L}(1,\chi_K)\in\R ,
\]
with $\gamma$ Euler's constant ($L(1,\chi_K)\ne0$ by~\ref{C:nonvan}, and $L(s,\chi_K)$ is real for real $s$).
\end{definition}

\begin{lemma}[\NumberTag{ALG}]\label{lem:parameters}
Let $(q_0,d)$ be parameters.
\begin{enumerate}[label=(\alph*)]
\item $q_0\mid 2(d+1)$ and $q_0\nmid d+1$; $d\equiv7\pmod 8$; $d>9000$; $(d,q_0)=1$. Moreover $d^2\equiv1\pmod{q_0}$, and $d^n\not\equiv-1\pmod{q_0}$
for every integer $n\ge0$; equivalently, $-1$ is not a power of $d$ modulo $q_0$.
\item $(\frac pd)=1$ for every prime $p\mid q_0$.
\item An odd prime $p\ne d$ splits in $K$ if and only if $(\frac pd)=1$. In particular every prime $p\equiv1\pmod{4d}$ splits in $K$, and so does
every prime dividing $q_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $d+1\equiv q_0/2\pmod{q_0}$ gives the first two claims, and $d+1=(2k+1)q_0/2$ for some $k\ge0$. Since $16\mid q_0$, $8\mid q_0/2$, so
$d\equiv-1\pmod 8$; and $d+1\ge q_0/2\ge9240$. If the prime $d$ divided $q_0$, it would divide $2(d+1)$, hence $2$, which is absurd.
Writing $d=-1+(2k+1)q_0/2$, we get $d^2=1-(2k+1)q_0+(2k+1)^2\,q_0\cdot\frac{q_0}4\equiv1\pmod{q_0}$, as $4\mid q_0$. Hence every power $d^n$ is
congruent to $1$ or to $d$ modulo $q_0$; neither is $\equiv-1$, because $q_0>2$ and $q_0\nmid d+1$.
(b) For $p=2$ this is the second supplement, as $d\equiv7\pmod8$. For odd $p\mid q_0$ we have $p\mid d+1$, so $d\equiv-1\pmod p$; as
$\frac{d-1}2$ is odd, reciprocity gives $(\frac pd)=(-1)^{\frac{p-1}2}(\frac dp)=(-1)^{\frac{p-1}2}(\frac{-1}p)=1$.
(c) An odd prime $p\ne d$ splits in $K$ if and only if $(\frac{-d}p)=1$ \ref{C:alg}, and $(\frac{-d}p)=(\frac{-1}p)(\frac dp)=(\frac pd)$ by reciprocity, since
$d\equiv3\pmod 4$. If $p\equiv1\pmod d$ then $(\frac pd)=1$. For $p\mid q_0$ use (b); the prime $2$ splits by Dedekind--Kummer \cite[Ch.~I, Prop.~(8.3), pp.~47--48]{Neukirch1999}
applied to $\theta=(1+\sqrt{-d})/2$: $\cO_K=\Z[\theta]$ (stated as \cite[Ch.~I, \S2, Exercise~4, p.~15]{Neukirch1999}, as $-d\equiv1\pmod4$; directly: $\Z[\theta]\subseteq\cO_K$ are free $\Z$-modules of rank $2$; if $T$ is the integer matrix expressing the basis $1,\theta$ in a $\Z$-basis of $\cO_K$, then
$\operatorname{disc}(1,\theta)=(\det T)^2\operatorname{disc}(\cO_K)$ with $\operatorname{disc}(\cO_K)\in\Z$ and $|\det T|=[\cO_K:\Z[\theta]]$ (elementary divisors);
the same relation is printed, for $\cO_K$-modules, in \cite[Ch.~I, (2.12), p.~15]{Neukirch1999}, whose proof uses only this change of basis;
since $\operatorname{disc}(1,\theta)=(\bar\theta-\theta)^2=-d$ and the prime $d$ is squarefree, the index is $1$), so the conductor of
$\Z[\theta]$ is $(1)$, and the minimal polynomial $X^2-X+\frac{d+1}4$ of $\theta$ is $\equiv X(X-1)\pmod 2$ because $8\mid d+1$ by (a); two distinct
linear factors, so $2$ splits.
\end{proof}

\subsection{The field $E$ and its places}\label{subsec:field}
For $s\in\N$ put
\[
l_0=l_0(s)=3^{\lfloor\log_3s\rfloor+4},\qquad \towdeg=3\,l_0\,2^s,\qquad q_1=q_0\towdeg,\qquad q_2=(q_0d)^{s+6}.
\]
Thus $27s<l_0\le81s$, the primes dividing $q_1$ are those dividing $q_0$, and $q_1d\mid q_2$ (as $2^s\mid q_0^s$, $3l_0=3^{\lfloor\log_3s\rfloor+5}\mid q_0^{s+5}$ and $d\mid d^{s+6}$; since $\gcd(2^s,3l_0)=1$, the first two give $q_0\cdot3l_0\cdot2^s\mid q_0^{s+6}$). Let $\zeta=e^{2\pi i/q_1}$ and $E=E_s=K(\zeta)\subset\C$.
The \emph{root discriminant} of a number field $F$ is $\rd_F=|\operatorname{disc}F|^{1/[F:\Q]}$.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}]\label{lem:field}
The field $E$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $[E:K]=\vphi(q_1)$; for each $\nu\in(\Z/q_1)^\times$ there is a unique $\sigma_\nu\in\Gal(E/K)$ with $\sigma_\nu(\zeta)=\zeta^\nu$, and
$\nu\mapsto\sigma_\nu$ is an isomorphism $(\Z/q_1)^\times\to\Gal(E/K)$. The field $E$ is contained in the cyclotomic field $\Q(e^{2\pi i/(q_1d)})$,
hence abelian over $\Q$; it is stable under complex conjugation, and
complex conjugation acts on $E$ as an automorphism $c$ with $c(\zeta)=\zeta^{-1}$, $c(\sqrt{-d})=-\sqrt{-d}$.
\item Every complex place of $E$ contains exactly one embedding $E\to\C$ that is the identity on $K$, namely $\sigma\in\Gal(E/K)$ followed by the
inclusion $E\subset\C$. Hence the set $\Phi$ of complex places of $E$ is in bijection with $\Gal(E/K)\cong(\Z/q_1)^\times$, and
$f:=\#\Phi=\vphi(q_1)=\towdeg\,\vphi(q_0)$.
\item $1\le\rd_E\le q_1d$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The Gauss sum $g=\sum_{a\bmod d}(\frac ad)e^{2\pi ia/d}$ satisfies $g^2=(\frac{-1}d)d=-d$, so $K\subset\Q(e^{2\pi i/d})$ and
$E\subset\Q(e^{2\pi i/(q_1d)})=:F$. Identify $\Gal(F/\Q)$ with $(\Z/q_1d)^\times$. The automorphism of class $a$ maps $g$ to $(\frac ad)g$, so $K$ is
the fixed field of $\{a:(\frac ad)=1\}$, while $\Q(\zeta)$ is the fixed field of $\{a: a\equiv1\ (q_1)\}$. Since $(d,q_1)=1$, the Chinese remainder
theorem gives $a\equiv1\pmod{q_1}$ with $(\frac ad)=-1$; so $K\not\subset\Q(\zeta)$, and $K\cap\Q(\zeta)=\Q$ because $[K:\Q]=2$. As $K/\Q$ and
$\Q(\zeta)/\Q$ are Galois, restriction gives $\Gal(E/K)\cong\Gal(\Q(\zeta)/\Q)\cong(\Z/q_1)^\times$, which is (a) except the last sentence. The field
$E$ is a subfield of the abelian field $F$, hence Galois over $\Q$ and stable under every automorphism of $F$, in particular complex conjugation.
(b) $E\supset K$ is totally imaginary. A complex place is a pair $\{\tau,\conj\tau\}$ of distinct embeddings; their restrictions to $K$ are the two
distinct embeddings of $K$, so exactly one of them is the identity on $K$. The embeddings $E\to\C$ over $K$ are the $\sigma\in\Gal(E/K)$, as $E$ is
Galois. Finally $\vphi(q_0\towdeg)=\towdeg\vphi(q_0)$ because every prime dividing $\towdeg$ divides $q_0$.
(c) $\rd_E\ge1$ as $\operatorname{disc}E$ is a non-zero integer. By (a), $[E:\Q(\zeta)]=2$ and $\sqrt{-d}\notin\Q(\zeta)$, and $E\cong\Q(\zeta)\otimes_\Q K$;
so the elements $\zeta^i(\sqrt{-d})^j$ ($0\le i<\vphi(q_1)$, $j\in\{0,1\}$) form a $\Q$-basis of $E$, and $\operatorname{Tr}_{E/\Q}(xy)=\operatorname{Tr}_{\Q(\zeta)/\Q}(x)\operatorname{Tr}_{K/\Q}(y)$
for $x\in\Q(\zeta)$, $y\in K$. The trace matrix of this basis is therefore a Kronecker product, and its determinant is
$\Delta_1^{2}\Delta_2^{\vphi(q_1)}$, where $\Delta_2=\det\begin{psmallmatrix}2&0\\0&-2d\end{psmallmatrix}=-4d$ and $\Delta_1$ is the discriminant of
$1,\zeta,\dots,\zeta^{\vphi(q_1)-1}$, which equals $\pm N_{\Q(\zeta)/\Q}(\Phi_{q_1}'(\zeta))$ for the cyclotomic polynomial $\Phi_{q_1}$. Writing
$X^{q_1}-1=\Phi_{q_1}(X)h(X)$ with $h\in\Z[X]$ and differentiating at $\zeta$ gives $q_1\zeta^{q_1-1}=\Phi'_{q_1}(\zeta)h(\zeta)$, so $N(\Phi'_{q_1}(\zeta))$
divides $N(q_1\zeta^{q_1-1})=\pm q_1^{\vphi(q_1)}$ in $\Z$. The basis consists of algebraic integers, so $|\operatorname{disc}E|$ divides its
discriminant. Hence $|\operatorname{disc}E|\le q_1^{2\vphi(q_1)}(4d)^{\vphi(q_1)}$ and $\rd_E\le2q_1\sqrt d\le q_1d$.
\end{proof}

We transport the group structure of $(\Z/q_1)^\times$ to $\Phi$ by \cref{lem:field}: the place $\tau_\nu$ is the place of $\sigma_\nu$, and
$\tau_\nu\tau_\mu=\tau_{\nu\mu}$. For a divisor $q'$ of $q_1$ the \emph{class} of $\tau_\nu$ modulo $q'$ is $\nu\bmod q'\in(\Z/q')^\times$; this is a
homomorphism $\Phi\to(\Z/q')^\times$. For $\nu\in\Z$ and $\sigma\in\Phi$ we write $\nu\cdot\sigma=\tau_\nu\sigma$ if $(\nu,q_1)=1$, and $\nu\cdot\sigma=\sigma$
otherwise. Let
\[
\Phia=\{\tau\in\Phi:\ \tau\equiv1\pmod{q_0}\};\qquad\text{then}\qquad \#\Phia=\towdeg,\qquad f=\vphi(q_0)\,\#\Phia ,
\]
since reduction $(\Z/q_1)^\times\to(\Z/q_0)^\times$ is surjective with kernel of order $\vphi(q_1)/\vphi(q_0)=\towdeg$.

The later Parts use the following further properties of $E$. Let $E^{+}$ be the fixed field of the complex conjugation $c$ of \cref{lem:field}(a);
$[E:E^{+}]=2$. We use Minkowski's bound in Hecke's form: every ideal class of a number field $F$ contains an integral ideal of norm at most
$\sqrt{|\operatorname{disc}F|}$, so the class number is finite \cite[\S33, Satz~96, p.~120]{Hecke1923}.

\begin{lemma}[\NumberTag{ALG}]\label{lem:field2}
The following arithmetic properties of $E$ hold.
\begin{enumerate}[label=(\alph*)]
\item $E$ contains the $5040$-th roots of unity.
\item $E/E^{+}$ is unramified at every finite place.
\item The class number $h_E$ satisfies $\log h_E\le3f^2\log(q_1d)$. The class number of $K$ is finite.
\item The roots of unity of $E$ are exactly the $q_1$-th roots of unity, $\mu(E)=\langle\zeta\rangle$; and $N_{E/K}(\zeta)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $5040=2^4\cdot3^2\cdot5\cdot7$ divides $q_1$: $18480=2^4\cdot3\cdot5\cdot7\cdot11$ divides $q_0$, and $3\mid3l_0$.
(b) Since $4\mid q_1$, $i=\zeta^{q_1/4}\in E$, and $c(i)=-i$; also $c(\sqrt{-d})=-\sqrt{-d}$. As $[E:E^{+}]=2$, 
$E=E^{+}(i)=E^{+}(\sqrt{-d})$. The relative discriminant of $E/E^{+}$, which is divisible by every ramified prime, divides the discriminant $-4$ of $\cO_{E^{+}}[i]$ and that of
$\cO_{E^{+}}[\frac{1+\sqrt{-d}}2]$, which is $-d$ ($\frac{1+\sqrt{-d}}2$ is a root of $X^2-X+\frac{1+d}4$). A prime of
$E^{+}$ ramified in $E$ would divide both $4$ and $d$, which are coprime.
(c) Let $n=[E:\Q]=2f$ and $B=\sqrt{|\operatorname{disc}E|}=\rd_E^{n/2}$. By Minkowski's bound $h_E$ is at most the number of integral ideals of norm
$\le B$. An ideal of norm $m$ is a product of prime ideals; for each $p^e\,\|\,m$ the part above $p$ is a product of at most $n$ prime ideals with
exponents $\le e$, so there are at most $\prod_{p^e\|m}(e+1)^n\le m^n$ ideals of norm $m$. Hence $h_E\le\sum_{m\le B}m^n\le B^{n+1}$ and
$\log h_E\le(n+1)\frac n2\log\rd_E\le3f^2\log(q_1d)$ by \cref{lem:field}(c). The same argument applies to $K$.
(d) In the notation of the proof of \cref{lem:field}(a), $E$ is the fixed field in $F=\Q(e^{2\pi i/(q_1d)})$ of
$H=\{a\in(\Z/q_1d)^\times: a\equiv1\ (q_1),\ (\frac ad)=1\}$. A root of unity in $E\subset F$ has order dividing $q_1d$, so it is $\zeta'\zeta''$ with
$\zeta'^{q_1}=1$ and $\zeta''^d=1$; then $\zeta''\in E$, and if $\zeta''\ne1$ it would be fixed by $H$, which acts on the $d$-th roots of unity through the
squares modulo $d$, a group of order $(d-1)/2>1$; so $\zeta''=1$. Finally $N_{E/K}(\zeta)=\prod_{\nu\in(\Z/q_1)^\times}\zeta^\nu=\zeta^{\sum\nu}=1$, since
$\nu\mapsto-\nu$ pairs the classes ($q_1>2$).
\end{proof}

\subsection{Conditions defining admissible data}\label{subsec:datadef}
\begin{definition}[admissible data]\label{def:data}
Fix parameters $(q_0,d)$, and let $C_0=C_0(q_0,d)$ be the constant of \cref{rem:C0}. \emph{Admissible data} $\Dat$ consist of
integers $x,x_1,b$, integers $m,r,s$, a set $\Phib$ of places of $E=E_s$, primes $p_0,p_1,N$, an element $\pi_M\in\cO_K$ and an element
$\pi_N\in\cO_E$, such that the following conditions hold. We write $a=xb$, $k=r+1-m$, $t=5r$, $M=p_0p_1$, and $q_1,q_2,l_0,\towdeg,\Phi,\Phia,f$ are as
in \cref{subsec:field} for this $s$.
\begin{enumerate}[label=(S\arabic*),leftmargin=3.2em]
\item $\log\log b\ge10^{12}C_0$;
\item $(\log b)^{100}\le x$;
\item $x^{10^6}\le x_1$;
\item $x_1^{10^6}\le b$;
\item $(\log x_1)^6\le\log b$;
\item $q_1x_1\mid b$.
\end{enumerate}
\begin{enumerate}[label=(R\arabic*),leftmargin=3.2em]
\item $m=2^{e+1}$ for some $e\ge0$, $\sqrt x\le m\le2\sqrt x$, and $s=22(e+1)$, so that $2^s=m^{22}$; moreover $s\le32\log x$;
\item $r=3^{e'+1}$ for some $e'\ge0$, and $x^5\le r\le3x^5$.
\end{enumerate}
\begin{enumerate}[label=(P\arabic*),leftmargin=3.2em]
\item every $\tau\in\Phib$ has class $-1$ modulo $q_0$;
\item $\towdeg\le\#\Phib\cdot\log b$;
\item ($\Phib$ is \emph{sparse}) for every prime $\ell\le kt$ and all integers $0<i<j<l_0$ there are no $\sigma,\tau,\rho\in\Phib$ (not
necessarily distinct) and signs $\epsilon,\epsilon'\in\{\pm1\}$ such that the classes of $\tau\sigma^{-1}$ and $\rho\sigma^{-1}$ modulo $q_1^{(\ell)}$
are $\epsilon\ell^i$ and $\epsilon'\ell^j$; here $q_1^{(\ell)}$ is the largest divisor of $q_1$ prime to $\ell$.
\end{enumerate}
\begin{enumerate}[label=(L\arabic*),leftmargin=3.2em]
\item $p_0\ne p_1$, $p_i\equiv1\pmod{q_2^2}$ and $b^{10}\le p_i\le b^{11}$ for $i=0,1$;
\item $\pi_M\conj{\pi}_M=M=p_0p_1$ (with $\pi_M\in\cO_K$ as above; $\conj\pi_M$ is its complex conjugate). The \emph{chosen places} are the
finite places of $E$ dividing $\pi_M$; see \cref{lem:data-basic}(j).
\item $N\equiv1\pmod{q_2^2}$ and $\log N_-\le\log N\le\log N_-+\sqrt{\log b}$, where
\[
\log N_-=\frac mf\sum_{\tau\in\Phi}\log\kappa(\tau)+(m-1)\log\frac{M\,\rd_E}{2\pi}-\frac{15}2\log b ,
\]
with the weights $\kappa$ defined below;
\item $\pi_N\,c(\pi_N)=N$, with $c$ the complex conjugation of $E$.
\end{enumerate}
The \emph{weight} of a place is $\kappa(\tau)=b$ if $\tau\in\Phib$ and $\kappa(\tau)=a/x_1$ otherwise.
\end{definition}

\begin{remark}\label{rem:C0}
The constant in (S1) is
\[
C_0=C_{\mathrm{vac}}+(2d+6)+q_0+|c_K|+\sum_{w}\bigl|\log|\Phi_{q_0}'(w)|\bigr| ,
\]
the sum over the primitive $q_0$-th roots of unity $w\in\C$, where $C_{\mathrm{vac}}\ge2$ is the vacuum constant of Part~IV, Definition \xlab{IV:def:Cvac}:
$C_{\mathrm{vac}}=\lceil M_\theta\rceil+2$, where $M_\theta$ is the supremum of the moduli of the conjugates over $K$ of the torsion values of the theta
function of the fixed CM lattice, which is finite by Part~IV, Lemma \xlab{IV:lem:Cvac}(i). It depends only on $(q_0,d)$. Part II uses only the inequalities
$C_0\ge2d+6$, $C_0\ge q_0$, $C_0\ge|c_K|$ and $C_0\ge\bigl|\log|\Phi_{q_0}'(w)|\bigr|$ for every primitive $q_0$-th root of unity $w$
(in \cref{lem:data-basic}(a), (b), (e), (h), and through (e) in (g), (i)), all immediate from the definition, and the existence theorem holds for every value of $C_0$; so the forward reference to Part~IV is a reference to a number,
not a logical cycle.
\end{remark}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}]\label{lem:data-basic}
For admissible data:
\begin{enumerate}[label=(\alph*)]
\item $2\le x\le x_1\le b\le a$; $d<x$; $q_1d\le b$; $a/x_1$ is an integer, and $1\le a/x_1\le\kappa(\tau)\le b$ for all $\tau\in\Phi$; $m\ge2$ and $k\ge1$;
\item $\log b\ge e^{10^{16}}$; in particular $4/b^2\le\frac12$, $\log(1+2b^2)\le3\log b$, $\log b\ge128$ and $|c_K|+2\le\log b$;
\item $4(\log x_1)^2\le\log b$;
\item $19\log b\le\log\frac{M\,\rd_E}{2\pi}\le23\log b$; $m\log b\le\log N_-\le24\,m\log b$.
\item $\log h_E\le x^{30}$.
\item Every prime $p<13$ splits in $K$; for every integer $1\le\mathfrak r\le\log_2m+1$ (in particular $\mathfrak r=\lceil\log_pm\rceil$ for any prime $p$):
$\mathfrak r\le l_0$, $2\mathfrak r\le k$, $m\mathfrak r^2\le k$; moreover $5\log b\le m$, $a^4\le\min(3^m,b^5)$, $x_1^{3l_0^2}\le\sqrt b$ and
$(m^2f^3kl_0\log x_1)^5\sqrt b\le a$; hence $(m^2f^3k\mathfrak r\log x_1)^5x_1^{3\mathfrak r^2}\le a$.
\item $q_1\mid\kappa(\tau)$ and $\kappa(\tau)\ge4r^{16}$ for every $\tau\in\Phi$; $r\ge9$; $q_1\le x^{12}$; and $n_m:=k+m(t+1)\le12r\sqrt x$.
\item $q_2=(q_0d)^{s+6}\le b^{1/10}$. If $\varpi=c\,\Phi_{q_1}'(\zeta)\sqrt{-d}$ with $c\in E$, $c\,\conj c=1$ (where $\Phi_{q_1}$ is the cyclotomic
polynomial; the generator $\varpi=\delta_E$ of the different of $E$ fixed in Part~III, Definition \xlab{p3:def:bessel}, is of this form), then $2\le|\sigma(\varpi)|\le b$ for every embedding
$\sigma:E\to\C$.
\item (further sizes) $x\ge e^{10^{16}}$; $x^{10^{12}}\le x_1^{10^6}\le b$, in particular $x_1^2\le b$; $\kappa(\tau)\ge b^{1/2}$ for every $\tau\in\Phi$;
$f=\vphi(q_1)$ satisfies $m^{22}=2^s\le f\le x^{12}\le b$; $q_1d\le x^{13}$ and $\rd_E\le x^{13}$; $r\le2k$ and $4m^2t\,x_1\le b$;
$r^{24}\le2^{12s}$ and $24s<l_0$.
\item $m\log b\le\log N\le25\,m\log b$, so $N\ge b^m\ge b^{10}$. The primes $p_0,p_1,N$ are $\equiv1\pmod{q_1d}$ and $\equiv1\pmod 9$, and each of
them splits completely in $E$. In $\cO_K$, $(\pi_M)=\mathfrak p_0\mathfrak p_1$ with $\mathfrak p_i$ a prime ideal above $p_i$ and
$(p_i)=\mathfrak p_i\conj{\mathfrak p}_i$, $\mathfrak p_i\ne\conj{\mathfrak p}_i$; hence $(\conj\pi_M)=\conj{\mathfrak p}_0\conj{\mathfrak p}_1$, the ideal
$\pi_M\cO_E$ is the product of the $2f$ distinct places of $E$ above $\mathfrak p_0$ and $\mathfrak p_1$ (the chosen places, of degree one, $f$ above
each $p_i$), and no chosen place is the conjugate of a chosen place.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) By (S1) and $C_0\ge2d+6\ge 18000$, $\log\log b\ge10^{16}$; the remaining claims follow, using $|c_K|\le C_0\le\log\log b$.
(a) By (S2) and (b), $x\ge(\log b)^{100}>e^{10^{16}}$; also $d<C_0\le\log\log b<x$. (S3), (S4) give $x\le x_1\le b$, and $a=xb\ge b$. By (S6) $x_1\mid b$,
so $a/x_1=x\,(b/x_1)\ge1$ is an integer, and $a/x_1\le b$ as $x\le x_1$. Also $q_1d\le q_1x_1\le b$. By (R1), $m\ge\sqrt x\ge2$; by (R1), (R2),
$m\le2\sqrt x<x^5\le r$, so $k\ge2$.
(c) By (S5), $(\log x_1)^6\le\log b$, and $\log x_1\ge 10^6\log x\ge2$, so $4(\log x_1)^2\le(\log x_1)^6$.
(d) The mean of $\log\kappa$ lies in $[0,\log b]$ by (a). By (L1) $b^{20}\le M\le b^{22}$, by \cref{lem:field}(c) and (a) $1\le\rd_E\le q_1d\le b$, and
$1\le2\pi\le b$; hence $19\log b\le\log(M\rd_E/2\pi)\le23\log b$. Since $m\ge2$,
$\log N_-\ge(m-1)19\log b-\frac{15}2\log b\ge m\log b$ and $\log N_-\le m\log b+23(m-1)\log b\le24m\log b$. (e) $f=\vphi(q_1)\le q_1=q_0\cdot3l_0\cdot2^s\le q_0\cdot243s\cdot2^{22}x^{11}\le x^{12}$ by (R1) and $q_0\le C_0\le\log\log b\le(\log x)/100$ (by (S1), (S2)), and
$\log(q_1d)\le\log b\le x^{1/100}$ by (a) and (S2); so \cref{lem:field2}(c) gives $\log h_E\le3x^{24+1/100}\le x^{30}$.
(f) The primes $2,3,5,7,11$ divide $q_0$, so they split by \cref{lem:parameters}(b),(c). Since $s=22\log_2m$, $l_0>27s>\log_2m+1\ge\mathfrak r$. By (S3)--(S5),
$\log x\le10^{-6}\log x_1\le10^{-6}(\log b)^{1/6}$, and $m\ge\sqrt x\ge(\log b)^{50}$ by (S2); also $k\ge x^5+1-2\sqrt x\ge x^5/2$ and
$\mathfrak r\le\log_2m+1\le\log x$. Hence $2\mathfrak r\le m\mathfrak r^2\le2\sqrt x\log^2x\le k$; $5\log b\le m$; $4\log a=4\log x+4\log b\le\min(m\log3,5\log b)$;
$3l_0^2\log x_1\le3\cdot2592^2\log^2x\,(\log b)^{1/6}\le\frac12\log b$; and, with $m\le2\sqrt x$, $f\le x^{12}$, $k\le3x^5$, $l_0\le2592\log x$,
$\log x_1\le\log b$, we get $5\log(m^2f^3kl_0\log x_1)\le5(44\log x+2\log\log b)\le\frac12\log b\le\log a-\frac12\log b$. The last claim follows from
these, since $\mathfrak r\le l_0$.
(g) By (S6), $q_1\mid b$ and $q_1\mid b/x_1$, so $q_1\mid\kappa(\tau)$ for every $\tau$; and $\kappa(\tau)\ge b/x_1\ge b^{1-10^{-6}}\ge4\cdot3^{16}x^{80}\ge4r^{16}$
by (S3), (S4), (R2), as $x\le b^{10^{-12}}$. Also $r\ge x^5\ge9$, $q_1\le x^{12}$ (proof of (e)), and $n_m=k+m(t+1)\le r+1+2\sqrt x(5r+1)\le12r\sqrt x$.
(h) By (R1), $q_0,d\le C_0$ and the bound $\log x\le10^{-6}(\log b)^{1/6}$ from the proof of (f),
$\log q_2\le(32\log x+6)\log(q_0d)\le33\log x\cdot2\log C_0\le\frac1{10}\log b$, since $C_0\le\log\log b$. For $\varpi$: since $E$ is abelian
over $\Q$ and stable under complex conjugation, $\conj{\sigma(c)}=\sigma(\conj c)$, so $|\sigma(c)|=1$; and $|\sigma(\sqrt{-d})|=\sqrt d$. Write
$q_1=q_0\towdeg$; every prime dividing $\towdeg$ divides $q_0$, so $\Phi_{q_1}(X)=\Phi_{q_0}(X^{\towdeg})$ (iterate $\Phi_{np}(X)=\Phi_n(X^p)$ for $p\mid n$) and
$\Phi_{q_1}'(w)=\towdeg\,w^{\towdeg-1}\Phi'_{q_0}(w^{\towdeg})$, where $u=w^{\towdeg}$ is a primitive $q_0$-th root of unity when $w=\sigma(\zeta)$ is a
primitive $q_1$-th one. By \cref{rem:C0}, $|\log|\Phi'_{q_0}(u)||\le C_0\le\log\log b$. Hence
$\towdeg\sqrt d/\log b\le|\sigma(\varpi)|\le\towdeg\sqrt d\log b$, and $\towdeg\ge2^s\ge x^{11}$, $\log b\le x^{1/100}$, $\towdeg\sqrt d\log b\le q_1d\log b\le b$.
(i) $x\ge(\log b)^{100}>e^{10^{16}}$ by (S2) and (b). By (S3), (S4), $x^{10^{12}}\le x_1^{10^6}\le b$, and $x_1^2\le x_1^{10^6}$ as $x_1\ge1$. By (a) and (S4),
$\kappa(\tau)\ge a/x_1\ge b/x_1\ge b^{1-10^{-6}}\ge b^{1/2}$. By (R1) and \cref{lem:field}(b), $f=\towdeg\vphi(q_0)\ge\towdeg=3l_02^s\ge2^s=m^{22}$; $f\le q_1\le x^{12}$
by (g) and $x^{12}\le b$. With $d<x$ from (a), $q_1d\le x^{13}$, and $\rd_E\le q_1d$ by \cref{lem:field}(c). Since $m\le2\sqrt x\le x^5/2\le r/2$ by (R1), (R2),
$k=r+1-m\ge r/2$. Next $4m^2t\,x_1=20m^2r\,x_1\le240x^6x_1\le x_1^2\le b$, as $x_1\ge x^{10^6}$. Since $r\le3x^5$ and $2^{12s}=m^{264}\ge x^{132}$,
$r^{24}\le3^{24}x^{120}\le2^{12s}$. Finally $24s<27s<l_0$ (\cref{subsec:field}).
(j) By (L3) and (d), $m\log b\le\log N_-\le\log N\le\log N_-+\sqrt{\log b}\le25m\log b$; and $m\ge10$ by (f) and (b).
By (L1), (L3), $q_2^2$ divides $p_i-1$ and $N-1$. Now $q_1d\mid q_2$ (\cref{subsec:field}), and $9\mid q_2$ because $3\mid q_0$ and $s+6\ge2$.
A prime $p\equiv1\pmod n$ does not divide $n$ and its Frobenius in $\Gal(\Q(e^{2\pi i/n})/\Q)\cong(\Z/n)^\times$ is the class of $p$, which is
trivial; so $p$ splits completely in $\Q(e^{2\pi i/n})$ \ref{C:alg}, and hence in every subfield. Apply this with $n=q_1d$ and \cref{lem:field}(a).
In particular $p_i$ splits in $K$, $(p_i)=\mathfrak p\conj{\mathfrak p}$ with $\mathfrak p\ne\conj{\mathfrak p}$ of norm $p_i$. The ideal $(\pi_M)$ has norm
$\pi_M\conj\pi_M=p_0p_1$ with $p_0\ne p_1$, so it is the product of one prime of norm $p_0$ and one of norm $p_1$; call them $\mathfrak p_0,\mathfrak p_1$.
Each $\mathfrak p_i$ splits completely in $E$ ($p_i$ does), into $[E:K]=f$ places of degree one (\cref{lem:field}(a)); the places above
$\mathfrak p_0$, $\mathfrak p_1$ are distinct and none of them lies above $\conj{\mathfrak p}_0$ or $\conj{\mathfrak p}_1$, which contain the conjugates.
\end{proof}

\noindent\emph{Where the conditions are used.} The table lists, for each condition, where Parts I--II use it and which later Parts use it
(directly or through \cref{lem:data-basic}).

\smallskip
\begin{center}\small
\begin{tabular}{@{}lp{0.38\linewidth}p{0.42\linewidth}@{}}
\toprule
condition & Parts I--II & Parts III--VII\\
\midrule
(S1)--(S5) & \cref{lem:data-basic}, \cref{lem:Mpos}, \cref{thm:main-ineq}, \cref{sec:grh} & scale comparisons in every Part\\
(S6) & integrality of the weights; \cref{prop:rem}; \cref{lem:data-basic}(g) & III ($q_1\mid\kappa(\tau)$), IV, VI, VII (local loss)\\
(R1) & $m\ge\sqrt x$ in \cref{sec:grh}; $2^s=m^{22}$ & III--VII; $m$ a power of $2$: III (the string of $Y_0$), IV (exceptional primes)\\
(R2) & $k\ge1$, hence $\MM\ge0$ & III--VII; $r$ a power of $3$: III\\
(P1) & \cref{prop:rem} & IV (exceptional primes), VII (local loss)\\
(P2) & \cref{lem:threeterms} & none\\
(P3) & none & VI (sharpness of divisibility), VII (local loss)\\
(L1) & the size of $M$ (\cref{lem:data-basic}(d), \cref{lem:Mpos}); $q_2^2\mid p_i-1$, $p_0\ne p_1$ (\cref{lem:data-basic}(j)) & III (chosen places, neatness), IV--VII\\
(L2) & $\pi_M\conj\pi_M=M$ (\cref{lem:data-basic}(j)) & III (principal level, chosen places), and through them IV--VII\\
(L3) & \cref{lem:data-basic}(j) & III (class bound, chosen places), IV (the level prime), V (assembly), VI, VII (sizes)\\
(L4) & none & III (source level), IV (gluing at $N$), V\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Existence of admissible data}\label{subsec:existence}
\begin{theorem}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}]\label{thm:existence}
Let $(q_0,d)$ be parameters, $C_0$ as in \cref{def:data}, and $0<\eps<\frac1{100}$. For every sufficiently large integer $x$ there are admissible
data with this $x$, with $x_1=\lfloor\exp(x^{\eps/6})\rfloor$ and $x^\eps\le\log b\le x^\eps+1$. In particular $\log x_1\ge x^{\eps/6}-1$,
$\log b\le2x^\eps$ and $m\ge\sqrt x$.
\end{theorem}

The proof occupies the rest of this subsection. We first collect the ingredients.

\begin{lemma}[\NumberTag{ALG}]\label{lem:orders}
The following congruence facts hold.
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, $u\ge1$ (and $u\ge2$ if $p=2$), and $a\in\Z$ prime to $p$. For every $k\ge0$ the order of $1+p^ua$ in $(\Z/p^{u+k})^\times$
is $p^k$.
\item If $\ell$ is an odd prime, $i\ge1$ and $2^w\mid\ell^{2i}-1$, then $2^w\le2i(\ell+1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By the binomial theorem $(1+p^ua)^p=1+p^{u+1}a'$ with $p\nmid a'$: for odd $p$ the terms $\binom pjp^{ju}a^j$, $2\le j\le p$, are divisible
by $p^{u+2}$, and for $p=2$ the extra term $2^{2u}a^2$ is divisible by $2^{u+2}$ as $u\ge2$. By induction $(1+p^ua)^{p^j}=1+p^{u+j}a_j$ with $p\nmid a_j$;
the case $j=k$ shows that the order divides $p^k$, and the case $j=k-1$ that it does not divide $p^{k-1}$.
(b) Write $\ell^2=1+2^ua$ with $a$ odd; $u\ge3$. We may assume $w>u$. By (a) the order of $\ell^2$ modulo $2^w$ is $2^{w-u}$, and it divides $i$; so
$2^w\le2^ui$. Of $\ell-1,\ell+1$ one is $\equiv2\pmod4$, so $2^u$, the $2$-part of $(\ell-1)(\ell+1)$, is at most $2(\ell+1)$.
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace sets of Behrend type]\label{lem:behrend}
Let $n,H,L,o\in\N$ with $(LH)^n\le o$. There is a set $S\subset\{0,1,\dots,o-1\}$ with $\#S\ge H^n/(nH^2)$ such that: if $e_1,e_2,e_3\in S$ and
$\alpha,\alpha'\in\N$ with $\alpha+\alpha'\le L$ satisfy $(\alpha+\alpha')e_2\equiv\alpha e_1+\alpha'e_3\pmod o$, then $e_1=e_2=e_3$.
\end{lemma}
\begin{proof}
The vectors $v\in\{0,\dots,H-1\}^n$ have $\|v\|^2=\sum v_i^2\in\{0,\dots,n(H-1)^2\}$, a set of at most $nH^2$ values; so some sphere $\|v\|^2=n_0$
contains a set $\Sigma$ of at least $H^n/(nH^2)$ of them. Let $S$ be the image of $\Sigma$ under $v\mapsto\sum_iv_i(LH)^{i-1}$, which is injective with
values in $[0,(LH)^n)\subset[0,o)$. Suppose $e_1,e_2,e_3\in S$, with vectors $v_1,v_2,v_3$, satisfy the congruence. The integers
$(\alpha+\alpha')e_2$ and $\alpha e_1+\alpha'e_3$ have base-$LH$ digits $(\alpha+\alpha')v_{2,i}$ and $\alpha v_{1,i}+\alpha'v_{3,i}$, all at most
$L(H-1)<LH$; so both lie in $[0,(LH)^n)\subset[0,o)$, they are equal, and their digits agree: $(\alpha+\alpha')v_2=\alpha v_1+\alpha'v_3$. Taking
squared norms, $(\alpha+\alpha')^2n_0=(\alpha^2+\alpha'^2)n_0+2\alpha\alpha'\langle v_1,v_3\rangle$, so $\langle v_1,v_3\rangle=n_0$ and
$\|v_1-v_3\|^2=0$. Hence $v_1=v_3$, and then $v_2=v_1$.
\end{proof}
The idea (integers whose digits lie on a sphere) is Behrend's \cite{Behrend1946}; we did not find the form needed here, with all weights $\alpha+\alpha'\le L$ at once and modulo $o$, in the literature, hence the proof.

\begin{lemma}[\CombinatoricsTag{COMB}\enspace sparse sets of places]\label{lem:sparse}
Let $s,n,H,L\in\N$ with $(2l_0H)^n\le2^s$ and $2l_0(L+1)<2^s$, where $l_0=l_0(s)$. There is a set $T\subset\Phi$ of places of class $-1$ modulo $q_0$,
sparse for the primes $\ell\le L$ in the sense of \textup{(P3)}, with $\#T\ge H^n/(nH^2)$.
\end{lemma}
\begin{proof}
Let $g=1+3l_0q_0$; it is prime to $q_1$ and $\equiv1\pmod{3l_0q_0}$. Write $q_0=2^vq'$ with $q'$ odd; $v\ge4$. Then $g=1+2^v(3l_0q')$ with
$3l_0q'$ odd, so by \cref{lem:orders}(a) $g$ has order $2^s$ modulo $2^{s+v}$, and $2^{s+v}\mid q_1$. Take $S$ from \cref{lem:behrend} with $o=2^s$
and $L_{\mathrm{B}}=2l_0$ in place of $L$, and let $T=\{\tau_{-g^e}:e\in S\}$. These places are distinct, since the $g^e$, $0\le e<2^s$, are distinct
modulo $2^{s+v}$; and they have class $-1$ modulo $q_0$. Suppose $\sigma=\tau_{-g^{e_1}}$, $\tau=\tau_{-g^{e_2}}$, $\rho=\tau_{-g^{e_3}}$ violate
(P3) for a prime $\ell\le L$ and $0<i<j<l_0$. The class of $\tau\sigma^{-1}$ is $g^{e_2-e_1}$, that of $\rho\sigma^{-1}$ is $g^{e_3-e_1}$.

\emph{Case $\ell=2$.} The $3$-part of $q_1$, which is divisible by $3l_0$, divides $q_1^{(2)}$, and $g\equiv1\pmod{3l_0}$. So $\pm2^i\equiv1$ and
$4^i\equiv1\pmod{3l_0}$. But $3l_0=3^{1+c}$ with $l_0=3^c$, and $4=1+3$ has order $3^c=l_0$ modulo $3^{1+c}$ by \cref{lem:orders}(a). As $0<i<l_0$, this is a
contradiction.

\emph{Case $\ell$ odd.} Now $2^{s+v}\mid q_1^{(\ell)}$, so modulo $2^{s+v}$ we have $g^{e_2-e_1}\equiv\pm\ell^i$ and $g^{e_3-e_1}\equiv\pm\ell^j$. Squaring
and raising to the powers $j$ and $i$: $g^{2j(e_2-e_1)}\equiv\ell^{2ij}\equiv g^{2i(e_3-e_1)}$, hence $2j(e_2-e_1)\equiv2i(e_3-e_1)\pmod{2^s}$, that is,
$(\alpha+\alpha')e_2\equiv\alpha e_1+\alpha'e_3\pmod{2^s}$ with $\alpha=2(j-i)$, $\alpha'=2i$, $\alpha+\alpha'=2j\le2l_0$. By \cref{lem:behrend},
$e_1=e_2=e_3$, so $\ell^{2i}\equiv1\pmod{2^{s+v}}$, and \cref{lem:orders}(b) gives $2^{s}<2^{s+v}\le2i(\ell+1)<2l_0(L+1)<2^s$, a contradiction.
\end{proof}

The last ingredient produces primes $\equiv1$ modulo a high power of a fixed modulus in a short logarithmic window. It is a weak form of the
Siegel--Walfisz theorem (Walfisz 1936; the formal proof cites \cite[Cor.~11.19]{MontgomeryVaughan2007} for it), which is \emph{not used} here: no exceptional zero arises, because the real
characters modulo $Q_0^k$ come from the fixed modulus $Q_0^2$; we follow the formal proof, which combines a crude zero-free disc at $s=1$ with
Newman's contour argument. For a character $\chi$, recall $\Lt(s,\chi)=(s-1)L(s,\chi)$ if $\chi$ is principal and $L(s,\chi)$ otherwise.

\begin{lemma}[\NumberTag{AN}\,\AnalysisTag{ANA}\enspace a zero-free disc at $1$]\label{lem:zerofree}
Let $Q_0\in\N$ with $4\mid Q_0$, and $A\ge1$. For all sufficiently large $X$ the following holds for every $k\ge2$ with $Q_0^k\le X^{2A}$, every
character $\chi$ modulo $Q=Q_0^k$ and every $s$ with $|s-1|\le1/X$: $\Lt(s,\chi)\ne0$ and $|\frac{\Lt'}{\Lt}(s,\chi)|\le X$.
\end{lemma}
\begin{proof}
\emph{Real characters.} Let $\chi^2$ be principal. If $u\in\Z$ is prime to $Q_0$ and $u\equiv1\pmod{Q_0^2}$, then $u=1+4\nu$ with $Q_0\mid\nu$ (as
$4\mid Q_0$), and $c=\sum_{1\le j<k}(-1)^{j-1}C_{j-1}\nu^j$ ($C_i$ the Catalan numbers) satisfies $c^2+c\equiv\nu\pmod{Q_0^k}$, because
$\frac{\sqrt{1+4\nu}-1}2=\sum_{j\ge1}(-1)^{j-1}C_{j-1}\nu^j$ is an identity of power series with integer coefficients and $\nu^k\equiv0$. So
$u\equiv(1+2c)^2$ is a square of a unit modulo $Q$, and $\chi(u)=1$. Hence $\chi$ is induced by a character $\chi_0$ modulo $Q_0^2$ with $\chi_0^2$
principal; since $Q$ and $Q_0^2$ have the same prime factors, the Euler products give $\Lt(s,\chi)=\Lt(s,\chi_0)$. There are finitely many such
$\chi_0$, and each $\Lt(\cdot,\chi_0)$ is holomorphic on $\Re s>0$ and non-zero at $1$ \ref{C:nonvan}; so for some $r_0>0$ and $C'$ all of them are non-zero with
logarithmic derivative at most $C'$ on $|s-1|\le r_0$. Take $X\ge\max(1/r_0,C')$.

\emph{Growth.} Let $\psi$ be a non-principal character modulo $N\ge16$ and $\mathcal L=\log N$. For $\Re s>0$, $L(s,\psi)=s\int_1^\infty S(t)t^{-s-1}\dd t$
with $S(t)=\sum_{n\le t}\psi(n)$, $|S(t)|\le\min(t,N)$. For $\sigma=\Re s\ge1-1/\mathcal L$ and $|s-1|\le1$ (so $\sigma\ge\frac12$), using
$t^{-\sigma}\le e/t$ for $t\le N$ and $N^{1-\sigma}\le e$:
$|L(s,\psi)|\le2\bigl(e\log N+2e\bigr)\le10\mathcal L$. By Cauchy's estimate on circles of radius $1/(2\mathcal L)$, $|L'(s,\psi)|\le20\mathcal L^2$ for
$\Re s\ge1-1/(2\mathcal L)$, $|s-1|\le\frac12$.

\emph{The $3$--$4$--$1$ inequality.} For any character $\chi$ modulo $N$, $\chi_0$ the principal one, $\sigma>1$ and $t\in\R$,
$|L(\sigma,\chi_0)|^3|L(\sigma+it,\chi)|^4|L(\sigma+2it,\chi^2)|\ge1$: by the Euler products the logarithm of the left side is
$\sum_{p\nmid N}\sum_{j\ge1}j^{-1}p^{-j\sigma}\Re\bigl(3+4e^{i\theta}+e^{2i\theta}\bigr)$ with $e^{i\theta}=\chi(p)^jp^{-ijt}$, and
$3+4\cos\theta+\cos2\theta=2(1+\cos\theta)^2\ge0$. Also $|L(\sigma,\chi_0)|\le\zeta(\sigma)\le\sigma/(\sigma-1)$.

\emph{Non-real characters.} Let $\chi^2$ be non-principal (so $\chi$ is non-principal and $\Lt=L$), $\mathcal L=\log Q\ge\log16$, and
$\eta=80^{-5}\mathcal L^{-9}$. Take $X\ge80^5\mathcal L^9$ (so $1/X\le\eta$; this holds for large $X$ since $\mathcal L\le2A\log X$). Let $|s-1|\le1/X$ and
$s'=s+2\eta$, $\sigma'=\Re s'\in[1+\eta,1+3\eta]$, $t'=\Im s'$. By the two previous steps,
$|L(s',\chi)|^4\ge\bigl((\sigma'-1)/\sigma'\bigr)^3/|L(\sigma'+2it',\chi^2)|\ge(\eta/2)^3/(10\mathcal L)$, and on the segment $[s,s']$,
$|L'|\le20\mathcal L^2$, so $|L(s,\chi)-L(s',\chi)|\le40\eta\mathcal L^2\le\frac12(\eta^3/(80\mathcal L))^{1/4}$ by the choice of $\eta$. Hence
$|L(s,\chi)|\ge\frac12(\eta^3/(80\mathcal L))^{1/4}=\frac12\,80^{-4}\mathcal L^{-7}$ and $|\frac{L'}L(s,\chi)|\le40\cdot80^4\mathcal L^9\le X$.
\end{proof}

\begin{proposition}[\NumberTag{AN}\enspace primes in logarithmic windows]\label{prop:windows}
Let $Q_0\in\N$ with $4\mid Q_0$, and $A\ge1$. For all sufficiently large $X$, every $k\ge2$ with $Q_0^k\le X^{2A}$ and every $U\in[X^2,X^{2A}]$
there is a prime $p\equiv1\pmod{Q_0^k}$ with $U\le\log p\le U+X^2$.
\end{proposition}
\begin{proof}
Let $Q=Q_0^k$, $a_n=\Lambda(n)\one[n\equiv1\ (Q)]\ge0$, $b_n=\Lambda(n)$ if $n$ is not prime and $b_n=0$ otherwise, and
$C_b=\sum_nb_nn^{-3/4}<\infty$. Take $X$ so large that \cref{lem:zerofree} holds, $X\ge\max(200,C_b)$ and $e^{X/4-2}>3X^{4A}$. By orthogonality and
\ref{C:cont}, for $\Re z>0$, $\sum_na_nn^{-1-z}=F(z)/z$ with $F(z)=\vphi(Q)^{-1}\bigl(1-z\sum_{\chi\bmod Q}\frac{\Lt'}{\Lt}(1+z,\chi)\bigr)$. By
\cref{lem:zerofree}, $F$ is holomorphic on a neighbourhood of $|z|\le1/X$ and $|F|\le2$ there. In particular $\sum_na_nn^{-1-1/U}=UF(1/U)\le2U$.

Suppose that no prime $p\equiv1\pmod Q$ has $\log p\in[U,U+X^2]$; then $a_n\le b_n$ whenever $\log n\in[U,U+X^2]$. Let
$P(z)=\sum_{n<e^U}a_nn^{-1-z}$, $\mathcal E(z)=2-Uz-\frac X4(1+Xz)^2$ and $G(z)=(F(z)-zP(z))e^{-\mathcal E(z)}$, holomorphic on the disc
$|z|\le1/X$. We claim $|F(z)-zP(z)|\le3Ue^{\Re\mathcal E(z)}$ on $|z|=1/X$. Granting this, the maximum principle gives
$e^{X/4-2}/\vphi(Q)=|G(0)|\le3U$, so $e^{X/4-2}\le3UQ\le3X^{4A}$, a contradiction.

For the claim write $z=x+iy$ with $x^2+y^2=X^{-2}$. Then $\Re\mathcal E(z)=2-(U+t_z)x$ with $t_z=\frac{X^2}2(1+Xx)\in[0,X^2]$, as one checks
using $X^2y^2=1-X^2x^2$. For each $n$, $a_nn^{-1-x}=a_nn^{-1-1/U}e^{(\log n)(1/U-x)}$.
\emph{If $x\le1/U$:} then $(U+t_z)x\le2$, so $\Re\mathcal E\ge0$ and $|F(z)|\le2e^{\Re\mathcal E}$; and since $\log n<U$ in $P$,
$|zP(z)|\le X^{-1}e^{1-Ux}\cdot2U\le(2U/X)e^{\Re\mathcal E}$, because $t_zx\le1$. The sum is at most $3Ue^{\Re\mathcal E}$.
\emph{If $x>1/U$:} then $F(z)-zP(z)=z\sum_{n\ge e^U}a_nn^{-1-z}$ and $|z|\le1$. For $\log n\in[U,U+X^2]$,
$a_nn^{-1-x}\le b_nn^{-3/4}e^{-U(1/4+x)}\le b_nn^{-3/4}e^{\Re\mathcal E}$, since $t_zx\le X\le U/4+2$; these terms contribute at most
$C_be^{\Re\mathcal E}\le Xe^{\Re\mathcal E}$. For $\log n>U+X^2\ge U+t_z$, $a_nn^{-1-x}\le a_nn^{-1-1/U}e^{-(U+t_z)(x-1/U)}\le a_nn^{-1-1/U}e^{\Re\mathcal E}$,
using $(U+t_z)/U\le2$; these contribute at most $2Ue^{\Re\mathcal E}$. As $X\le U$, the claim follows.
\end{proof}

\begin{proof}[Proof of \cref{thm:existence}]
Fix $n=\lceil72/\eps\rceil$. All statements below hold for $x$ larger than a bound depending on $q_0,d,C_0,\eps$; we do not repeat this.

\emph{Ranks.} Let $m$ be the least power of $2$ with $m\ge\sqrt x$ and $r$ the least power of $3$ with $r\ge x^5$; then $\sqrt x\le m<2\sqrt x$,
$x^5\le r<3x^5$, $m=2^{e+1}$, $r=3^{e'+1}$ with $e,e'\ge0$. Put $s=22(e+1)$. From $2^e<\sqrt x$, $s<22(\frac{\log x}{2\log2}+1)\le32\log x$.
So (R1), (R2) hold, and $k=r+1-m\ge1$, $t=5r$. Note $x^{11}\le2^s=m^{22}\le2^{22}x^{11}$ and $l_0\le81s\le2592\log x$.

\emph{Scales.} Let $W=x^{\eps/6}$, $x_1=\lfloor e^W\rfloor$, so $W-1\le\log x_1\le W$. Since $q_1x_1\le q_0\cdot3\cdot2592\log x\cdot2^{22}x^{11}\cdot e^W\le e^{W^6}$,
the least multiple $b$ of $q_1x_1$ exceeding $e^{W^6}$ satisfies $e^{W^6}<b\le2e^{W^6}$, so $x^\eps=W^6\le\log b\le W^6+1$. Now (S1):
$\log\log b\ge\eps\log x\ge10^{12}C_0$. (S2): $(\log b)^{100}\le(2x^\eps)^{100}\le x$ as $100\eps<1$. (S3): $\log x_1\ge x^{\eps/6}-1\ge10^6\log x$.
(S4): $10^6\log x_1\le10^6W\le W^6\le\log b$. (S5): $(\log x_1)^6\le W^6\le\log b$. (S6) holds by construction.

\emph{The places $\Phib$.} Let $L_0=kt\le45x^{10}$ and $H=\lfloor2^{s/n}/(2l_0)\rfloor$. Since $2^{s/n}\ge x^{11/n}\ge4l_0$, we have
$2^{s/n}/(4l_0)\le H$ and $(2l_0H)^n\le2^s$; also $2l_0(L_0+1)\le5184\log x\cdot(45x^{10}+1)<x^{11}\le2^s$. \Cref{lem:sparse} with $L=L_0$ gives a sparse set $\Phib$
of places of class $-1$ with
\[
\#\Phib\ge\frac{H^{n-2}}n\ge\frac{2^{s}\,2^{-2s/n}}{n(4l_0)^{n-2}}\ge\frac{3l_0\,2^s}{x^\eps}=\frac{\towdeg}{W^6}\ge\frac{\towdeg}{\log b},
\]
because $2^{2s/n}\le2^{44/n}x^{22/n}\le2x^{\eps/3}$ and $3l_0n(4l_0)^{n-2}\cdot2x^{\eps/3}\le x^{\eps}$. So (P1)--(P3) hold. The weights
$\kappa$ are then defined; $a/x_1=x\,b/x_1$ is an integer.

\emph{Windows.} Let $L=\log b$, $X=L^{1/4}$, $Q_0=q_0d$ (so $4\mid Q_0$) and $Q=q_2^2=Q_0^{2s+12}$. Since $\log Q\le(64\log x+12)\log(q_0d)\le C_1\log x$
with $C_1=65\log(q_0d)$, and $L\ge x^\eps$, we have $Q\le L^{C_1/\eps}$; and $48\sqrt x\,L\le L^{2+1/(2\eps)}$. Let
$A=\lceil2C_1/\eps+1/\eps+4\rceil$. Then $Q\le X^{2A}$, every $U\in[L,48\sqrt x\,L]$ lies in $[X^2,X^{2A}]$, and \cref{prop:windows} (for $X$ large,
i.e.\ $x$ large) gives for each such $U$ a prime $p\equiv1\pmod Q$ with $\log p\in[U,U+\sqrt L]$.

\emph{The primes $p_0,p_1$ and $\pi_M$.} Let $h$ be the class number of $K$ (\cref{lem:field2}(c)). For $0\le i\le h$, a window with
$U_i=10L+2i\sqrt L$ gives a prime $p'_i\equiv1\pmod Q$ with $\log p'_i\in[U_i,U_i+\sqrt L]\subset[10L,11L]$ (as $(2h+1)\sqrt L\le L$); the
windows are disjoint, so the $p'_i$ are distinct, and $b^{10}\le p'_i\le b^{11}$. As $4d\mid Q$, each $p'_i$ splits in $K$
(\cref{lem:parameters}(c)): $(p'_i)=\mathfrak p_i\conj{\mathfrak p}_i$. Among the $h+1$ ideal classes $[\mathfrak p_i]$ two agree, $[\mathfrak p_i]=[\mathfrak p_j]$
with $i\ne j$. Since $[\conj{\mathfrak p}_j]=[\mathfrak p_j]^{-1}$, the ideal $\conj{\mathfrak p}_i\mathfrak p_j$ is principal, $=(\pi_M)$, and
$\pi_M\conj\pi_M=N_{K/\Q}(\pi_M)=p'_ip'_j$ (norms from an imaginary quadratic field are positive). Put $p_0=p'_i$, $p_1=p'_j$. Then (L1), (L2) hold.

\emph{The level $N$ and $\pi_N$.} With $M=p_0p_1$, \cref{lem:data-basic}(d) (whose proof uses only (S1)--(S6), (R1), (L1) and the definition of
$\kappa$, all established) gives $\log N_-\in[mL,24mL]\subset[L,48\sqrt x\,L]$. A window with $U=\log N_-$ gives a prime $N\equiv1\pmod Q$ with
$\log N_-\le\log N\le\log N_-+\sqrt{\log b}$. As $4\mid Q$, $N\equiv1\pmod4$. Then $N=u^2+v^2$ with $u,v\in\Z$: by Wilson's theorem
$w=(\frac{N-1}2)!$ satisfies $N\mid w^2+1=(w+i)(w-i)$, while $N$ divides neither factor in the Euclidean ring $\Z[i]$; so $N$ is not prime there,
$N=\pi\pi'$ with non-units, and comparing norms, $\pi\conj\pi=N$. Since $4\mid q_1$, $i=\zeta^{q_1/4}\in\cO_E$, and $\pi_N=u+iv$ satisfies
$\pi_Nc(\pi_N)=(u+iv)(u-iv)=N$. So (L3), (L4) hold, and the data are admissible.
\end{proof}

\section{Prime sums, the total remainder and the main amount}\label{sec:primesums}
This section turns a congruence condition on places into the residue-class condition of the remainder $R_{q_0}$ (\cref{prop:rem}), and defines
the main amount $\MM$, of which only the sign is used later (\cref{lem:Mpos}). It depends on \cref{sec:transform} (the remainders $R_q$ and the
constants $c_q$) and on \cref{sec:data}; it is used in \cref{sec:grh,sec:ABC}. Throughout, admissible data are fixed, and
$\lambda_q$, $R_q$, $c_q$ are those of \cref{def:R} for the prime $d$ of the parameters; $\lambda_1(n)=\Lambda(n)(1-\chi_K(n))$.

\begin{definition}\label{def:primesums}
For a place $\sigma\in\Phi$ and $y\ge0$, the \emph{prime sum} is
\[
\sfin(y,\sigma)=\sum_{1\le\nu\le a}\lambda_1(\nu)\Bigl(\frac y\nu-\kappa\bigl((-\nu)\cdot\sigma\bigr)\Bigr)_+ .
\]
The \emph{expected value} is $\smain=a\bigl(\log a-\frac1f\sum_{\tau\in\Phi}\log\kappa(\tau)+c_1\bigr)$, and the \emph{total remainder} is
\[
\rem=\sum_{\tau\in\Phia}\bigl(\sfin(a,\tau)-\smain\bigr).
\]
\end{definition}

The cap $\kappa((-\nu)\cdot\sigma)$ in the $\nu$-th term is the weight of a partner place; in Part~IV (Definition \xlab{IV:def:ask}) it is the cap on the divisibility contributed by
$\nu$. For $\tau\in\Phia$ a term of $\sfin(a,\tau)$ is, by $(\frac a\nu-b)_+=a(\frac1\nu-\frac1x)_+$ and $(\frac a\nu-\frac a{x_1})_+=a(\frac1\nu-\frac1{x_1})_+$,
a Riesz weight of length $x$ or $x_1$ according as the partner lies in $\Phib$ or not.

\begin{proposition}[\NumberTag{AN}\enspace the total remainder]\label{prop:rem}
The total remainder has the following form:
\[
\rem=a\bigl(\#\Phib\,(R_{q_0}(x)-R_{q_0}(x_1))+\#\Phia\,R_1(x_1)\bigr).
\]
\end{proposition}
\begin{proof}
\emph{Step 1.} For $q\in\{1,q_0\}$, an integer $A\ge1$ and $0<z\le A$,
\begin{equation}\label{eq:posPart}
\sum_{1\le\nu\le A}\lambda_q(\nu)\Bigl(\frac A\nu-\frac Az\Bigr)_+=A\Bigl(R_q(z)+\frac{\log z}{\vphi(q)}+c_q\Bigr),
\end{equation}
since the terms with $\nu>z$ vanish and the others are $A\lambda_q(\nu)(\frac1\nu-\frac1z)$; this is the definition of $R_q(z)$.

\emph{Step 2.} Fix $\nu\le a$. For $\tau\in\Phia$ the partner $(-\nu)\cdot\tau$ lies in $\Phib$ for exactly $\#\Phib$ places $\tau$ if
$\nu\equiv1\pmod{q_0}$, and for none otherwise. Indeed, if $(\nu,q_1)>1$ the partner is $\tau$, of class $1\ne-1$ modulo $q_0$; and in that case
$\nu\not\equiv1\pmod{q_0}$, because $q_0$ and $q_1$ have the same prime factors. If $(\nu,q_1)=1$, the partner has class $-\nu$ modulo $q_0$, which is
$-1$, as (P1) requires, only if $\nu\equiv1\pmod{q_0}$; and then $\tau\mapsto\tau_{-\nu}\tau$ maps $\Phia$ bijectively onto the places of class $-1$,
which contain $\Phib$.

\emph{Step 3.} Since $\kappa\in\{b,a/x_1\}$ and $b=a/x$,
$(\frac a\nu-\kappa(\sigma))_+=(\frac a\nu-\frac a{x_1})_++\one[\sigma\in\Phib]\bigl((\frac a\nu-\frac ax)_+-(\frac a\nu-\frac a{x_1})_+\bigr)$. Summing over
$\tau\in\Phia$ with Step 2, multiplying by $\lambda_1(\nu)$, noting $\lambda_1(\nu)\one[\nu\equiv1\ (q_0)]=\lambda_{q_0}(\nu)$, summing over
$\nu\le a$ and applying~\eqref{eq:posPart} (with $A=a$ and $z=x$ or $x_1$, both $\le a$; $\vphi(1)=1$):
\[
\sum_{\tau\in\Phia}\sfin(a,\tau)=a\Bigl(\#\Phia\bigl(R_1(x_1)+\log x_1+c_1\bigr)+\#\Phib\Bigl(R_{q_0}(x)-R_{q_0}(x_1)+\frac{\log x-\log x_1}{\vphi(q_0)}\Bigr)\Bigr).
\]
\emph{Step 4.} As $\kappa=a/x$ on $\Phib$ and $a/x_1$ elsewhere, $\sum_{\tau\in\Phi}\log\kappa(\tau)=f(\log a-\log x_1)-\#\Phib(\log x-\log x_1)$.
With $f=\vphi(q_0)\#\Phia$ this gives
$\#\Phia\,\smain=a\bigl(\#\Phia(\log x_1+c_1)+\#\Phib(\log x-\log x_1)/\vphi(q_0)\bigr)$. Subtracting from Step 3 proves the claim.
\end{proof}

Only the prime number theorem at $x_1$ (\cref{sec:pnt}) separates $\rem$ from $R_{q_0}(x)$; no property of $d$ beyond the definition of $c_q$ enters
here.

\begin{definition}[main amount, error units]\label{def:MM}
Let $\Omega=e^{c_K}\cdot2\pi/\rd_E$ and, for $j\in\N$, $\sinf(j)=\log j!+j\log(M/\Omega)$. The \emph{main amount} is
\[
\MM=m\,k\sum_{\tau\in\Phi}\Bigl(\sinf\bigl(\kappa(\tau)\bigr)-\sfin\bigl(\kappa(\tau),\tau\bigr)\Bigr).
\]
The \emph{unit of loss} is $\EE=f\,a\log^3b$, and $\Fe=\EE\log b=f\,a\log^4b$.
\end{definition}

The quantity $\sinf(j)$ is the logarithm of the size of a derivative of order $j$ (Part~IV, Proposition \xlab{IV:prop:A51}), and $\sfin$ measures its guaranteed divisibility;
$\MM$ is defined from the data alone, so that Theorems A and C refer to one and the same number. The relation $c_1=-1-c_K$ (\cref{lem:c1}) links the
constant of $\smain$ with that of $\Omega$; it is used in Part~IV, Lemma \xlab{IV:lem:A54}.

\begin{lemma}[\NumberTag{AN}]\label{lem:Mpos}
For $1\le y\le a$ and every $\sigma\in\Phi$, $0\le\sfin(y,\sigma)\le4y(\log x_1)^2\le y\log b$. Moreover $\log(M/\Omega)\ge19\log b$, and for every $\tau$,
$\sinf(\kappa(\tau))-\sfin(\kappa(\tau),\tau)\ge\kappa(\tau)\log b>0$. In particular $\MM\ge0$.
\end{lemma}
\begin{proof}
All terms of $\sfin$ are $\ge0$. A term with $\nu>x_1$ vanishes, because $y/\nu<a/x_1\le\kappa(\cdot)$ (\cref{lem:data-basic}(a)). For $\nu\le x_1$ the
term is at most $2\Lambda(\nu)y/\nu\le2y\log x_1/\nu$, and $\sum_{\nu\le x_1}1/\nu\le1+\log x_1\le2\log x_1$; this gives the first claim with
\cref{lem:data-basic}(c). Next, $\log M\ge20\log b$ by (L1), and $\log\Omega\le|c_K|+\log2\pi$ as $\rd_E\ge1$; by \cref{lem:data-basic}(b),
$\log(M/\Omega)\ge20\log b-\log b=19\log b$. So $\sinf(\kappa)\ge19\kappa\log b$, while $\sfin(\kappa,\tau)\le\kappa\log b$ since $\kappa\le b\le a$.
Finally $m\ge1$ and $k\ge1$.
\end{proof}

\section{Heights and Liouville's inequality}\label{sec:heights}
For a non-zero integer $A$ and any finite set $P$ of primes, let $v_p(A)$ be the exponent of $p$ in $A$. Unique factorisation gives Chebyshev's elementary principle
\[
\sum_{p\in P}v_p(A)\log p\le\sum_p v_p(A)\log p=\log|A|.
\]
For algebraic numbers this becomes the product formula. This section
packages it in the form used by the lower bound (Theorem C and \cref{thm:twist}): a \emph{height} of a family of complex numbers indexed by
$\ell$-adic structures on $\C$, its calculus, and Liouville's inequality (\cref{cor:liouville}). It depends only on standard algebra~\ref{C:alg}.

\begin{definition}\label{def:height}
Let $\cJ$ be the set of pairs $\iota=(\ell,j)$ of a prime $\ell$ and a field isomorphism $j:\C\to\conj{\Q}_\ell$ onto an algebraic closure of $\Q_\ell$;
let $|z|_\iota=|j(z)|_\ell$, where $|\cdot|_\ell$ is the extension of the $\ell$-adic absolute value ($|\ell|_\ell=\ell^{-1}$), and
$\cO_\iota=\{z\in\C:|z|_\iota\le1\}$, a valuation ring of $\C$. Put $\conj\iota=(\ell,j\circ\overline{\phantom{z}})$, so that $|z|_{\conj\iota}=|\conj z|_\iota$. A
family $y=(y_\iota)_{\iota\in\cJ}$ of complex numbers has \emph{height at most $c$}, written $\Ht(y)\le c$, if there are $H\in\C^\times$, $\alpha\in\R$ and
$h_\ell\ge0$ ($\ell$ prime) with
\[
|\sigma(H)|\le e^\alpha\ (\sigma\in\Aut\C),\qquad |H\,y_\iota|_\iota\le\ell^{h_\ell}\ (\iota=(\ell,j)\in\cJ),\qquad \alpha+\sum_{\ell\in P}h_\ell\log\ell\le c
\]
for every finite set $P$ of primes. A complex number $z$ is identified with the constant family.
\end{definition}

Such isomorphisms $j$ exist by the following lemma, which is used throughout this section.

\begin{lemma}[\NumberTag{GAL}]\label{lem:steinitz}
Let $F$ be an algebraically closed field of characteristic $0$ and cardinality $2^{\aleph_0}$ \textup{(}e.g.\ $\C$ or $\conj\Q_\ell$\textup{)}, $k\subset\C$ a countable
subfield and $\tau:k\to F$ a field embedding. Then $\tau$ extends to an isomorphism $\C\to F$.
\end{lemma}
\begin{proof}
Let $B$, $B'$ be transcendence bases of $\C$ over $k$ and of $F$ over $\tau(k)$. An algebraically closed field algebraic over a field of infinite
cardinality $\kappa$ has cardinality $\kappa$; hence $\#B=\#B'=2^{\aleph_0}$. A bijection $B\to B'$ extends $\tau$ to an isomorphism
$k(B)\to\tau(k)(B')$, which extends to the algebraic closures $\C$ and $F$. ($|\conj\Q_\ell|=2^{\aleph_0}$ since $\conj\Q_\ell$ is algebraic over
$\Q_\ell$, which has cardinality $2^{\aleph_0}$.)
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace calculus of heights]\label{lem:heightcalc}
The height satisfies the following bounds.
\begin{enumerate}[label=(\alph*)]
\item If $\Ht(y)\le c$, $\Ht(y')\le c'$, then $\Ht(yy')\le c+c'$ \textup{(}pointwise product\textup{)}; hence $\Ht(y^n)\le nc$ for $n\in\N$.
\item If $c\le c'$ and $|y'_\iota|_\iota\le|y_\iota|_\iota$ for all $\iota$, then $\Ht(y)\le c$ implies $\Ht(y')\le c'$.
\item If $e_\ell\in\R$ satisfy $\sum_{\ell\in P}e_\ell\le c$ for every finite set $P$ of primes and $|y_\iota|_\iota\le e^{e_\ell}$ for all
$\iota=(\ell,j)$, then $\Ht(y)\le c$.
\item If $z\in\C^\times$ and $|\sigma(z)|\le e^{c}$ for all $\sigma\in\Aut\C$, then $\Ht(z^{-1})\le c$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $HH'$, $\alpha+\alpha'$, $h_\ell+h'_\ell$. (b) Same $H,\alpha,h$. (c) Take $H=1$, $\alpha=0$, $h_\ell=\max(e_\ell,0)/\log\ell$; then
$\sum_{\ell\in P}h_\ell\log\ell=\sum_{\ell\in P,\,e_\ell\ge0}e_\ell\le c$. (d) Take $H=z$, $\alpha=c$, $h=0$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace product formula]\label{prop:productformula}
If $\Ht(1)\le c$, then $c\ge0$.
\end{proposition}
\begin{proof}
Let $H,\alpha,h$ be as in \cref{def:height} for the constant family $1$. First, $H$ is algebraic: otherwise choose $t\in\C$ transcendental with
$|t|>e^\alpha$; the isomorphism $\Q(H)\to\Q(t)$, $H\mapsto t$, extends to some $\sigma\in\Aut\C$ by \cref{lem:steinitz}, and $|\sigma(H)|>e^\alpha$.
Let $k=\Q(H)$, $n=[k:\Q]$ and $Q=N_{k/\Q}(H)\in\Q^\times$. For any algebraically closed field $F\supset\Q$, $Q=\prod_\tau\tau(H)$ over the $n$
embeddings $\tau:k\to F$, and each $\tau$ extends to an isomorphism $\C\to F$ (\cref{lem:steinitz}). With $F=\C$ this gives $|Q|\le e^{n\alpha}$; with
$F=\conj\Q_\ell$ it gives $|Q|_\ell\le\ell^{nh_\ell}$. By the product formula for $Q$, with $P$ the set of primes dividing the numerator or the
denominator of $Q$, $0=\log|Q|+\sum_{\ell\in P}\log|Q|_\ell\le n(\alpha+\sum_{\ell\in P}h_\ell\log\ell)\le nc$.
\end{proof}

\begin{corollary}[\NumberTag{ALG}\enspace Liouville's inequality]\label{cor:liouville}
If $z\in\C^\times$, $\Ht(z)\le c$ and $|\sigma(z)|\le e^{c'}$ for all $\sigma\in\Aut\C$, then $c+c'\ge0$.
\end{corollary}
\begin{proof}
By \cref{lem:heightcalc}(d),(a), $\Ht(1)=\Ht(z\cdot z^{-1})\le c+c'$; apply \cref{prop:productformula}.
\end{proof}

The family $y_\iota$ may depend on $\iota$ while the multiplier $H$ may not; this freedom is what allows a different twist for each prime in
\cref{thm:twist}.

\section{Twisted lattices: index and covolume}\label{sec:lattices}
The main inequality compares a size (covolume) with a divisibility (index) for a whole family of vectors at once, through a determinant. This
section defines the structure on the target space in which both are measured, proves the elementary inequalities used in \cref{sec:ABC}
(Hadamard and Fischer), and proves the abstract lower bound behind Theorem~C: Liouville's inequality for a Gram determinant, with an auxiliary twist
chosen separately for each prime (\cref{thm:twist}). It depends on \cref{sec:heights}; Part~III constructs the twisted lattice of target forms (Lemma
\xlab{p3:lem:intV}); Part~IV uses \cref{lem:indexadd} (in the assembly of Theorem~A, \S\xlab{IV:sec:A6}), and Part~VI uses \cref{thm:twist}
(Proposition \xlab{p6:prop:reduction}). Inner products are conjugate-linear in the first variable.

\begin{definition}[twisted lattice]\label{def:twisted}
Let $V$ be a complex vector space. A \emph{twisted lattice} on $V$ consists of:
\begin{enumerate}[label=(\roman*)]
\item a set $\cT$ of \emph{twists} with a distinguished element $1$, and for each $\vartheta\in\cT$ a complex inner product space $H_\vartheta$ and a
linear map $\Theta_\vartheta:V\to H_\vartheta$;
\item a relation ``$\vartheta$ is \emph{allowed} at $\ell$'' between twists and primes;
\item for each $\vartheta$ and $\iota\in\cJ$ an $\cO_\iota$-submodule $\Lambda_\vartheta(\iota)\subset H_\vartheta$ (the vectors \emph{integral at $\iota$}),
such that whenever $\vartheta$ is allowed at the prime $\ell$ of $\iota$: $|\langle\phi,\phi'\rangle|_\iota\le1$ for
$\phi\in\Lambda_\vartheta(\conj\iota)$, $\phi'\in\Lambda_\vartheta(\iota)$;
\item a finite set $I$, a linear map $\mathrm{co}:H_1\to\C^I$ (coordinates) and a positive definite matrix $G\in M_I(\Q)$ with
$\langle\phi,\phi'\rangle=\mathrm{co}(\phi)^*G\,\mathrm{co}(\phi')$ for $\phi,\phi'\in H_1$.
\end{enumerate}
A vector $y\in V$ is \emph{integral at $\iota$} if $\Theta_\vartheta y\in\Lambda_\vartheta(\iota)$ for every $\vartheta$ allowed at the prime of $\iota$; these
vectors form an $\cO_\iota$-module $\Vint(\iota)$. For $\sigma\in\Aut\C$ and $y\in V$ let $\sigma\mathrm{co}(y)\in\C^I$ be $\mathrm{co}(\Theta_1y)$ with $\sigma$
applied to each coordinate, and $\|\Theta_1y\|_\sigma^2=(\sigma\mathrm{co}(y))^*G\,(\sigma\mathrm{co}(y))\ge0$.
\end{definition}

The coordinates (iv) make sense of the conjugate $\sigma(\Theta_1y)$ of a vector; because $G$ is rational, $\sigma\langle\Theta_1v,\Theta_1w\rangle
=(\sigma'\mathrm{co}(v))^*G\,\sigma\mathrm{co}(w)$ with $\sigma'(z)=\conj{\sigma(\conj z)}$.

\begin{definition}[index and covolume]\label{def:index}
Let $y=(y_i)_{i\in S}$ be a finite family in $V$.
\begin{enumerate}[label=(\alph*)]
\item $\Ind(y)\le\delta$ if there are $\delta_\ell\ge0$ ($\ell$ prime) with $\sum_{\ell\in P}\delta_\ell\log\ell\le\delta$ for every finite set $P$ of
primes, such that for every $\iota=(\ell,j)\in\cJ$ some matrix $u\in M_S(\cO_\iota)$ has $|\det u|_\iota\ge\ell^{-\delta_\ell}$ and
$\sum_ku_{ik}y_k\in\Vint(\iota)$ for all $i$. (The matrix depends on $\iota$, not on the twist.)
\item $\Cov(y)\le c$ if $\bigl|\det\bigl((\sigma\mathrm{co}(y_i))^*G\,\sigma\mathrm{co}(y_k)\bigr)_{i,k\in S}\bigr|\le e^c$ for all $\sigma\in\Aut\C$.
\end{enumerate}
\end{definition}

The words are used by analogy only: there is no lattice in $V$; there is a family of local integral structures, one for each $\iota$, as for a
Hermitian vector bundle over a ring of integers.

\begin{lemma}[\NumberTag{LIN}\enspace index of a union]\label{lem:indexadd}
If $\Ind(y)\le\delta$ and $\Ind(y')\le\delta'$, then $\Ind(y\sqcup y')\le\delta+\delta'$. Consequently, if $A_1,\dots,A_t\subset V$ are such that every
finite family of vectors of $A_i$ has index at most $\delta$, then every finite family of vectors of $A_1\cup\dots\cup A_t$ has index at most $t\delta$.
\end{lemma}
\begin{proof}
Use $\delta_\ell+\delta'_\ell$ and the block-diagonal matrix $\operatorname{diag}(u,u')$. For the second claim, split the family according to the
first $A_i$ containing each member, and induct on $t$ (an empty family has index $\le0$ with $u$ the empty matrix).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace determinant inequalities]\label{lem:detineq}
Let $G\in M_I(\C)$ be positive definite Hermitian.
\begin{enumerate}[label=(\alph*)]
\item (Fischer.) If $\begin{psmallmatrix}A&B\\B^*&C\end{psmallmatrix}$ is positive semidefinite, its determinant is at most $\det A\det C$. Hence
(Hadamard) a positive semidefinite matrix has determinant at most the product of its diagonal entries.
\item (Cauchy--Schwarz.) For $v_1,\dots,v_n,w_1,\dots,w_n\in\C^I$,
\[|\det(v_i^*Gw_k)|^2\le\det(v_i^*Gv_k)\det(w_i^*Gw_k).\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $A$ is singular, take $v\ne0$ with $Av=0$; then $(v,0)$ is isotropic for the semidefinite matrix, hence in its kernel, and the determinant
is $0\le\det A\det C$ (both factors are $\ge0$). If $A$ is invertible, the determinant is $\det A\det(C-B^*A^{-1}B)$, and $0\le C-B^*A^{-1}B\le C$; for
Hermitian $0\le X\le Y$ one has $\det X\le\det Y$ (if $Y$ is singular, a kernel vector of $Y$ is isotropic for $X$, so $\det X=0$; otherwise the
eigenvalues of $Y^{-1/2}XY^{-1/2}$ lie in $[0,1]$). Hadamard follows by induction. (b) Write $G=R^*R$, and let $X$, $Y$ be the $I\times n$ matrices with
columns $Rv_i$, $Rw_k$. By the Cauchy--Binet formula $\det(X^*Y)=\sum_J\conj{\det X_J}\det Y_J$ over the $n$-element sets $J$ of rows; apply the
Cauchy--Schwarz inequality to this sum and Cauchy--Binet again to $X^*X$, $Y^*Y$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}]\label{prop:hadamard}
Let a twisted lattice on $V$ be given.
\begin{enumerate}[label=(\alph*)]
\item If $\|\Theta_1z_i\|_\sigma^2\le e^h$ for $i=1,\dots,n$ and all $\sigma$, then $\Cov(z)\le nh$. If moreover $\Cov(y)\le c$, then
$\Cov(y\sqcup z)\le c+nh$.
\item If $\Cov(y)\le c$, then $|\sigma(\Gram_1(y))|\le e^c$ for all $\sigma\in\Aut\C$, where $\Gram_1(y)=\det(\langle\Theta_1y_i,\Theta_1y_k\rangle)$.
\item Let $\vartheta$ be allowed at the prime $\ell$ of $\iota$, let $w=(w_i)_{i\in S}$ be a finite family in $V$, and let $u,u'\in M_S(\C)$ with
$\sum_ku_{ik}\Theta_\vartheta w_k\in\Lambda_\vartheta(\iota)$ and $\sum_ku'_{ik}\Theta_\vartheta w_k\in\Lambda_\vartheta(\conj\iota)$ for all $i$. Then
$|\det u'|_{\conj\iota}\,|\Gram_\vartheta(w)|_\iota\,|\det u|_\iota\le1$, where $\Gram_\vartheta(w)=\det(\langle\Theta_\vartheta w_i,\Theta_\vartheta w_k\rangle)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The matrices in \cref{def:index}(b) are Gram matrices for the positive definite form $G$, hence positive semidefinite; apply
\cref{lem:detineq}(a). (b) By the remark after \cref{def:twisted}, $\sigma(\Gram_1(y))=\det\bigl((\sigma'\mathrm{co}(y_i))^*G\,\sigma\mathrm{co}(y_k)\bigr)$;
by \cref{lem:detineq}(b) its square is at most the product of the two determinants of \cref{def:index}(b) at $\sigma'$ and at $\sigma$.
(c) The matrix with entries $\langle\sum_ju'_{ij}\Theta_\vartheta w_j,\sum_lu_{kl}\Theta_\vartheta w_l\rangle$ is $\conj{u'}\,(\langle\Theta_\vartheta w_j,
\Theta_\vartheta w_l\rangle)\,u^{\mathsf T}$; by \cref{def:twisted}(iii) its entries lie in $\cO_\iota$, so its determinant
$\conj{\det u'}\,\Gram_\vartheta(w)\det u$ does too; and $|\conj{\det u'}|_\iota=|\det u'|_{\conj\iota}$.
\end{proof}

When $V$ is finite-dimensional with an inner product and $\Theta_\vartheta$ is injective with finite-dimensional image, put
$Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)\in\R_{>0}$. If $w$ is a basis of $V$ then
\begin{equation}\label{eq:gramZ}
\Gram_\vartheta(w)=Z(\vartheta)\det(\langle w_i,w_k\rangle_V),
\end{equation}
as one sees by writing $w$ in an orthonormal basis.

\begin{theorem}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace a twist for each prime]\label{thm:twist}
Let $V$ be a finite-dimensional inner product space with a twisted lattice whose maps $\Theta_\vartheta$ are injective with finite-dimensional
targets. Let $y_1,\dots,y_n,z_1,\dots,z_{n'}$ be a basis of $V$, and for each $\iota\in\cJ$ let $\xi_\iota\in\cT$ be allowed at the prime of $\iota$.
Suppose:
\begin{enumerate}[label=(\roman*)]
\item $\Cov(y)\le c$ and $\Ind(y)\le\delta$;
\item there are $\gamma(\vartheta)\in\C^\times$ ($\vartheta\in\cT$) with $\gamma(\vartheta)\Theta_\vartheta z_i\in\Lambda_\vartheta(\iota)$ whenever
$\vartheta$ is allowed at the prime of $\iota$;
\item $\|\Theta_1z_i\|_\sigma^2\le e^{b_{\rm s}}$ for all $i$ and $\sigma$;
\item $\Ht\bigl((|\gamma(\xi_\iota)|^{-2})_\iota\bigr)\le b_{\rm d}$ and $\Ht\bigl((Z(1)/Z(\xi_\iota))_\iota\bigr)\le b_{\rm v}$.
\end{enumerate}
Then $c+2\delta+n'(b_{\rm s}+b_{\rm d})+b_{\rm v}\ge0$.
\end{theorem}
\begin{proof}
Write $w=y\sqcup z$ and $\gamma_\iota=\gamma(\xi_\iota)$. By~\eqref{eq:gramZ}, for every $\iota$,
\[
\Gram_1(w)=\bigl(|\gamma_\iota|^{2n'}\Gram_{\xi_\iota}(w)\bigr)\cdot\bigl(|\gamma_\iota|^{-2}\bigr)^{n'}\cdot\frac{Z(1)}{Z(\xi_\iota)} .
\]
\emph{The first factor.} Let $\iota=(\ell,j)$, and let $u\in M_n(\cO_\iota)$ and $u'\in M_n(\cO_{\conj\iota})$ be the matrices of the index at $\iota$ and
at $\conj\iota$; both belong to the same prime $\ell$, so $|\det u|_\iota,|\det u'|_{\conj\iota}\ge\ell^{-\delta_\ell}$. Since $\xi_\iota$ is allowed at
$\ell$, $\sum_ku_{ik}\Theta_{\xi_\iota}y_k\in\Lambda_{\xi_\iota}(\iota)$, and by (ii) $\gamma_\iota\Theta_{\xi_\iota}z_i\in\Lambda_{\xi_\iota}(\iota)$; the same
holds at $\conj\iota$. Apply \cref{prop:hadamard}(c) to $w$ with the block matrices $v=\operatorname{diag}(u,\gamma_\iota I_{n'})$ and
$v'=\operatorname{diag}(u',\gamma_\iota I_{n'})$: since $|\conj{\gamma_\iota}|_{\iota}|\gamma_\iota|_\iota=||\gamma_\iota|^2|_\iota$,
\[
\bigl||\gamma_\iota|^{2n'}\Gram_{\xi_\iota}(w)\bigr|_\iota\le\frac1{|\det u'|_{\conj\iota}|\det u|_\iota}\le\ell^{2\delta_\ell}=e^{2\delta_\ell\log\ell}.
\]
By \cref{lem:heightcalc}(c) this family has height at most $2\delta$.
\emph{Conclusion.} By \cref{lem:heightcalc}(a) and (iv), $\Ht(\Gram_1(w))\le2\delta+n'b_{\rm d}+b_{\rm v}$. Since $\Theta_1$ is injective, $\Theta_1w$ is
linearly independent and $\Gram_1(w)\ne0$. By \cref{prop:hadamard}(a),(b), $|\sigma(\Gram_1(w))|\le e^{c+n'b_{\rm s}}$ for all $\sigma$. Liouville's
inequality (\cref{cor:liouville}) gives the claim.
\end{proof}

In the language of Arakelov geometry this is the slope inequality in the top exterior power: a non-zero section of a line bundle cannot be small at
every place. The twist $\xi_\iota$ may change with $\iota$. In Part~VI (Proposition \xlab{p6:prop:reduction}) the family $(\xi_\iota)$ is a regular family
(\xlab{p6:def:regular}), whose existence is Part~VII's Theorem \xlab{thm:p7-main}; condition (iv) on the denominators $|\gamma(\xi_\iota)|^{-2}$ is
then verified in Part~VI from the cost of $\gamma$ (\xlab{p6:def:costs}, \xlab{p6:thm:auxforms}) and the height bound (T3) of the regular family.

\section{From Theorems A--C to the main inequality}\label{sec:ABC}
This section states the three theorems on which the proof rests and deduces from them the main inequality $m\cdot\rem\le f\,a\log^5b$
(\cref{thm:main-ineq}). Theorems A and B realise divisibility and amplification: they produce many integral target vectors that are short, with an
upper bound in which the prime sums enter through $-m\cdot\rem$. Theorem C realises cost control: integral vectors are long, with a lower bound in
which the primes enter only through the main amount $\MM$. Since $\MM$ is common to both bounds, it cancels; the remainder survives, multiplied by
$m$, while the errors are of size $f\,a$ times powers of $\log b$.

\subsection{Standing assumptions for Theorems A--C}
\begin{assumption}\label{ass:interface}
For admissible data $\Dat$, Part~III constructs (references are to Part~III unless said otherwise):
\begin{enumerate}[label=(SA\arabic*),leftmargin=3.4em]
\item a finite-dimensional complex inner product space $V$ (the \emph{target forms}), $D=\dim V$, with a twisted lattice
(\cref{def:twisted}) whose maps $\Theta_\vartheta$ (the chains of $m$ theta lifts with twist $\vartheta$) are injective with finite-dimensional targets
(\xlab{p3:def:V}, \xlab{p3:def:Theta}; the twisted lattice is \xlab{p3:def:intV} and Lemma \xlab{p3:lem:intV}, with twist set the
$m$-fold twists of \xlab{p3:def:twist}). The injectivity is not proved in Part~III: it is proved in Part~VI, Theorem \xlab{p6:thm:factorisation}
(through the triangle lemma \xlab{p6:ch:lem:triangle}), modulo the cited items listed in Part~VI, Remark \xlab{p6:ch:rem:injectivity} (they lie in Parts~VI and~III; that remark is the
single list, and it is not repeated here; among Part~III's inputs are Flensted-Jensen's formula (FJ2), through Part~III's edge lemma \xlab{p3:lem:edge} and its local input \xlab{p3:lem:localthetagen}(iii), and the discrete-series input (DS2), through \xlab{p3:lem:localthetagen}(i), (ii), both proved in Part~III from cited sources (Flensted-Jensen 1980 for (FJ2); for (DS2): no cited source (Part~III proves it by the formalisation's route, Part~III) beyond, through (DS1), the infinitesimal character of $\pi_\lambda$, derived in Part~III, \xlab{p3:gf:dsparam:facts}, from Atiyah--Schmid's character formula); the Fock-model items (F1), (F2) and the smoothing clause \xlab{p3:lem:localthetagen}(iv) are proved in Part~III, clause (iv) from (i), (ii), so with the same cited sources; all four clauses
and the edge lemma also use the identification of the contragredient of $\pi_\lambda$ with $\pi_{-\lambda}$, the item (DSc) of \xlab{p3:prop:dsanalytic}(e), and the passage from
$\mathrm{SU}(p,q)$ to $\mathrm{U}(p,q)$, both proved in Part~III, Lemma \xlab{p3:gf:sutou}, from Atiyah--Schmid's Theorems~(8.1), (8.5) and Knapp's book through \xlab{p3:gf:dsparam:facts}; Atiyah and Schmid's proofs import Harish-Chandra's theory of invariant eigendistributions). The other objects and properties in (SA1)--(SA3) are constructed in Part~III; 
Part~III prints no open box;
\item a finite-dimensional complex vector space $S$ (the \emph{ramified source forms}) and a subset $\Sint\subset S$ (the forms integral at every
$\iota\in\cJ$) (\xlab{p3:def:S}, \xlab{p3:def:integral});
\item a finite-dimensional complex vector space $A_\varsigma\supset V$ (the forms on $Y_0$ of the given type and principal level), a finite group $\GG$
acting linearly on $A_\varsigma$, a central idempotent $e_0\in\C[\GG]$ with $e_0A_\varsigma=V$, and, for every archimedean point $g$ of $U(Y_0)$ and
every linear form $t$ on the Weyl module $W_{\lambda_S}$, a linear map $\Pc_{g,t}:S\to A_\varsigma$ (the Bessel-period map, restricted to $S$) (\xlab{p3:def:G}, \xlab{p3:def:e0}, \xlab{p3:lem:e0},
\xlab{p3:def:P}).
\end{enumerate}
Index, covolume and $\|\cdot\|_\sigma$ refer to this twisted lattice; $\MM$, $\EE$, $\Fe$ are those of \cref{def:MM}, and $\rem$ that of
\cref{def:primesums}. The meaning of twists and of ``allowed'' and the construction of these objects are in Part~III; Part~II uses nothing beyond
(SA1)--(SA3).
\end{assumption}

For constants $c_B\in\Q_{>0}$ and $c_{\rm ss}\in\C^\times$ and a pair $(g,t)$ as in (SA3) we write
\begin{equation}\label{eq:Ps}
P_s=c_B\,c_{\rm ss}^{-1}\,\#\GG\;e_0\,s\,\Pc_{g,t}:S\to V\qquad(s\in\GG).
\end{equation}

\subsection{Statements of Theorems A, B and C}
\begin{theoremA}[short integral forms]
For every archimedean point $g$ of $U(Y_0)$ and every linear form $t$ on $W_{\lambda_S}$ there are a positive rational number $c_B$ and a non-zero
complex number $c_{\rm ss}$ such that the maps $P_s$ of~\eqref{eq:Ps} have the following two properties.
\begin{enumerate}[label=(\alph*)]
\item $S$ is spanned by the $\phi\in\Sint$ such that $\|\Theta_1(P_s\phi)\|_\sigma^2\le\exp(\MM-m\cdot\rem+\Fe)$ for all $s\in\GG$ and all
$\sigma\in\Aut\C$.
\item For every finite $T\subset\GG$, every finite family of vectors, each in $P_s(\Sint)$ for some $s\in T$, has index at most
$2\,\#T\,\dim S\cdot\EE$.
\end{enumerate}
\end{theoremA}
(Part~IV: $c_B$ depends only on the data, Definition \xlab{IV:def:cB}; $c_{\rm ss}=c(g,t)$ is the constant of the seesaw identity,
Theorem \xlab{IV:thm:A3}.)

\begin{theoremB}[enough forms]
$D\ge1$, and there are an archimedean point $g^*$ of $U(Y_0)$, a linear form $t^*$ on $W_{\lambda_S}$ and a finite $T\subset\GG$ with
$\#T\dim S\le5D\log(1+2b^2)$ and $\dim\sum_{s\in T}e_0\,s\,\Pc_{g^*,t^*}(S)\ge(1-4/b^2)D$.
\end{theoremB}

\begin{theoremC}[integral forms are long]
Let $y_1,\dots,y_n\in V$ be linearly independent with $n\ge(1-4/b^2)D$, $\Ind(y)\le\delta$ and $\Cov(y)\le c$. Then $D(\MM-3\Fe)\le c+2\delta$.
\end{theoremC}

Theorem~A is proved in Part~IV (\S\xlab{IV:sec:opening} and \S\xlab{IV:sec:A6}), Theorem~B in Part~V (\S\xlab{p5:sec:overview},
assembled in \S\xlab{p5:ss:assembly}), and Theorem~C in Part~VI (\S\xlab{p6:sec:opening}, assembled in \S\xlab{p6:sec:assembly}) from the
existence of regular families of twists (\xlab{p6:thm:partVII}), which is Part~VII, Theorem \xlab{thm:p7-main}; each of these proofs rests on the cited items of its Part.
Part~III proves Arthur's Theorem~6.4 of ``Intertwining operators and residues~II'' for
$M=G$ (\xlab{p3:gf:arthur}). Theorem~C's Galois side (Part~VII) uses Galois representations of definite unitary eigenforms in the weak form of the formal proof, through the statements of Part~VIII, \S\xlab{p8:sec:interface}; the
theorem of the literature (base change to $\mathrm{GL}_n$ and the Galois representations of regular algebraic polarised cuspidal representations) is not used (Part~VII,
Remark~\xlab{rem:p7g-literature}). Part~VIII proves those statements following the formal proof.
Part~VII proves the Greenberg--Wiles formula over a number field, which Darmon--Diamond--Taylor prove only over $\Q$; Fontaine's strict compatibility of filtrations (his Th\'eor\`eme~3.8~i), stated as immediate); Rubin's Lemma~I.4.7(ii) (the tame pairing), stated there with a pointer to Milne; the image of inertia under local reciprocity, an exercise in Neukirch; and the values of the Riemann zeta function at negative integers, for which Washington states the functional equation as well known.

These are the statements of the readable edition of the formal proof, with these precisions: $D\ge1$ is part of Theorem B; $S$ is the space of \emph{ramified}
source forms (the index bound in A(b) and the count in B refer to its dimension); the constants $c_B$, $c_{\rm ss}$ of the normalisation are
asserted by Theorem A (in the formal proof they are fixed in advance); and index and covolume are those of \cref{def:index}, with matrices over $\cO_\iota$
independent of the twist and conjugates defined through rational coordinates. Theorem B is insensitive to the non-zero scalar in~\eqref{eq:Ps}. If
$D=0$, Theorem C holds trivially: then $n=0$, and $\Cov(\emptyset)\le c$, $\Ind(\emptyset)\le\delta$ force $c\ge0$ (the empty Gram determinant is $1$)
and $\delta\ge0$ (take $P=\emptyset$ in \cref{def:index}(a)).

\begin{definition}\label{def:Ps}
Fix $(g^*,t^*)$ as in Theorem B, and let $c_B$, $c_{\rm ss}$ be the constants of Theorem A for $(g,t)=(g^*,t^*)$. The \emph{normalised maps} are the
$P_s$, $s\in\GG$, of~\eqref{eq:Ps} for these choices. Then $P_s=s\circ P_1$ on $S$, since $e_0$ is central, and $\sum_{s\in T}P_s(S)=\sum_{s\in T}e_0\,s\,\Pc_{g^*,t^*}(S)$
for every $T$.
\end{definition}

\subsection{The main inequality}
\begin{proposition}[\NumberTag{LIN}\enspace A and B give a family]\label{prop:family}
There are $n\in\N$ and linearly independent $y_1,\dots,y_n\in V$ with $(1-4/b^2)D\le n\le D$, $\Cov(y)\le n(\MM-m\cdot\rem+\Fe)$ and
$\Ind(y)\le10D\log(1+2b^2)\,\EE$.
\end{proposition}
\begin{proof}
Let $T$ and $(g^*,t^*)$ be as in Theorem B, $P_s$ the normalised maps (\cref{def:Ps}), and $\mathcal S\subset\Sint$ the set of forms in Theorem A(a)
for $(g^*,t^*)$; it spans $S$. Hence the set $Y=\bigcup_{s\in T}P_s(\mathcal S)$ spans $\sum_{s\in T}P_s(S)=\sum_{s\in T}e_0\,s\,\Pc_{g^*,t^*}(S)$, of
dimension at least $(1-4/b^2)D$. Choose a basis $y_1,\dots,y_n$ of this span
consisting of elements of $Y$; then $(1-4/b^2)D\le n\le D$. Each $y_i$ satisfies $\|\Theta_1y_i\|^2_\sigma\le\exp(\MM-m\cdot\rem+\Fe)$ for all
$\sigma$, so \cref{prop:hadamard}(a) gives the covolume bound. Each $y_i$ lies in some $P_s(\Sint)$ with $s\in T$, so by Theorem A(b) and the bound of
Theorem B, $\Ind(y)\le2\,\#T\dim S\cdot\EE\le10D\log(1+2b^2)\EE$.
\end{proof}

\begin{theorem}[\NumberTag{AN}\enspace main inequality]\label{thm:main-ineq}
Assume Theorems A, B and C for the data $\Dat$. Then $m\cdot\rem\le f\,a\log^5b$.
\end{theorem}
\begin{proof}
Take the family of \cref{prop:family} and apply Theorem C with $c=n(\MM-m\cdot\rem+\Fe)$ and $\delta=10D\log(1+2b^2)\EE$:
\[
D(\MM-3\Fe)\le n(\MM+\Fe)-n\,m\cdot\rem+20D\log(1+2b^2)\EE .
\]
Since $n\le D$ and $\MM+\Fe\ge0$ (\cref{lem:Mpos}), $n(\MM+\Fe)\le D(\MM+\Fe)$, and the main amount cancels:
$n\,m\cdot\rem\le4D\Fe+20D\log(1+2b^2)\EE$. By \cref{lem:data-basic}(b), $4/b^2\le\frac12$, so $D\le2n$, and $n\ge1$ because $D\ge1$. Dividing by $n$,
\[
m\cdot\rem\le8\Fe+40\log(1+2b^2)\EE\le(8+120)\,\EE\log b\le\EE\log^2b=f\,a\log^5b,
\]
using $\log(1+2b^2)\le3\log b$ and $\log b\ge128$ (\cref{lem:data-basic}(b)).
\end{proof}

\ifdefined\BookSectioning
\ifcsname rhfigstyleloaded\endcsname\else
\expandafter\def\csname rhfigstyleloaded\endcsname{}
\definecolor{figdark}{RGB}{55,76,105}
\definecolor{figmid}{RGB}{119,83,67}
\definecolor{figlight}{RGB}{242,245,248}
\tikzset{
  fig/.style={font=\small, >={Stealth[length=2.4mm]}, line width=0.6pt},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=8mm, fill=white},
  classical/.style={box, draw=black},
  newish/.style={box, draw=figdark, line width=1.1pt, fill=figlight},
  goal/.style={box, draw=black, line width=1.1pt, double},
  flow/.style={->, draw=black},
  solidrel/.style={->, draw=black, line width=0.8pt},
  unchecked/.style={->, draw=figmid, dashed, line width=0.8pt},
  note/.style={font=\footnotesize, align=center, text=black!75},
}
\fi
 \begin{figure}[H]
\centering
\begin{tikzpicture}[fig, x=1mm, y=1mm]
  \draw[->, line width=0.7pt] (0,0) -- (134,0);
  \node[font=\footnotesize, anchor=north east] at (134,-14) {$\bigl(\log(\text{Gram determinant})+2\cdot\text{index}\bigr)$ per dimension};
  \draw[line width=1.2pt, figdark] (34,-3) -- (34,17);
  \node[font=\footnotesize, text=figdark, align=center, anchor=south] at (34,18) {lower bound (Theorem C)\\ $\mathsf M-\text{errors}$};
  \fill[figlight] (34,2) rectangle (130,7);
  \node[font=\footnotesize, text=figdark, anchor=west] at (98,4.5) {integral families};
  \draw[densely dashed] (58,-3) -- (58,12);
  \node[font=\footnotesize, anchor=north] at (58,-3.5) {$\mathsf M$};
  \draw[black!60] (82,-3) -- (82,12);
  \node[font=\footnotesize, anchor=north, text=black!70] at (82,-3.5) {$\mathsf M+\text{errors}$};
  \draw[line width=1.2pt, figmid] (50,-3) -- (50,17);
  \node[font=\footnotesize, text=figmid, align=center, anchor=south] at (86,18) {upper bound (Theorems A, B)\\ $\mathsf M-m\cdot\mathrm{rem}+\text{errors}$};
  \draw[figmid, line width=0.5pt] (72,18) -- (51,14);
  \draw[->, figmid, line width=0.9pt] (82,10) -- node[above, font=\footnotesize] {$-\,m\cdot\mathrm{rem}$} (51,10);
  \draw[figmid!60, dashed, line width=1.1pt] (22,-3) -- (22,12);
  \node[text=figmid, font=\large] at (22,14.5) {$\times$};
  \node[font=\footnotesize, anchor=north, text=figmid, align=center] at (22,-3.5) {impossible\\ position};
\end{tikzpicture}
\caption{The upper/lower-bound picture behind the main inequality. In the book, A and B yield \cref{prop:family}, C supplies the lower bound in \cref{sec:ABC}, and \cref{thm:main-ineq} performs the cancellation. The axis is schematic, not to scale.}
\label{fig:book:exposition2:7}
\end{figure}
 \fi

Of $\MM$ only the sign of $\MM+\Fe$ is used; its size is irrelevant here (the formal proof proves $\MM\ge x^4fa$; no Part uses it). Of Theorem~B's constant $4/b^2$ only $n\ge D/2$ is used
here; Theorem C uses its hypothesis $n\ge(1-4/b^2)D$ at full strength. The remainder enters only through Theorem A, with the factor $m$; the
errors $\Fe$ and $\EE\log b$ carry no factor $m$ or $k$.
\endgroup
\clearpage\begingroup\BookTitleCommands\BookSectioning
\providecommand{\GAP}[1]{\par\noindent\fbox{\parbox{0.95\linewidth}{\textbf{GAP.} #1}}\par}
\providecommand{\unverified}[1]{#1\textsuperscript{\textbf{[unverified]}}}
\providecommand{\GG}{\mathsf{G}}              %
\providecommand{\Pc}{\mathcal{P}}             %
\providecommand{\Ah}{\mathbb{A}}
\providecommand{\Af}{\mathbb{A}_f}
\providecommand{\Ohat}{\widehat{\mathcal O}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Kpr}{K(\pi_M)}               %
\providecommand{\Mlat}{\mathfrak{M}}          %
\providecommand{\Twm}{\mathcal{T}}            %
\providecommand{\cA}{\mathcal{A}}
\providecommand{\cS}{\mathcal{S}}
\providecommand{\cW}{\mathcal{W}}
\providecommand{\cH}{\mathcal{H}}
\providecommand{\Ep}{E^{+}}
\providecommand{\Sz}{S_{0}}                    %
\providecommand{\lamS}{\lambda_{S}}            %
\providecommand{\lamo}{\lambda^{\circ}}        %
\providecommand{\Ksrc}{K_{S}}                 %
\providecommand{\Jm}{J_m}                     %
\providecommand{\Rb}{R_0}                     %
\providecommand{\Wt}{W}                       %
\providecommand{\varsig}{\varsigma}
\providecommand{\pp}{\mathfrak{p}}
\providecommand{\Lean}[1]{\texttt{#1}}        %
\title[Part III: Objects and foundations]{GRH for Dirichlet $L$-functions after Alp\"oge.\\ Part III: Objects and foundations}
\date{3 December 2026}
\maketitle
\setcounter{tocdepth}{2}
\tableofcontents
\section{Objects and foundations needed for Theorems A--C}\label{p3:sec:intro}

\subsection{What this Part does}
Theorems A, B and C (Part~II) are statements about one finite-dimensional complex vector space $V$ of automorphic forms, one space
$S$ of algebraic automorphic forms, a finite group $\GG$, linear maps $P_s\colon S\to V$, and a family of linear maps $\Theta_\vartheta$
from $V$ into spaces of algebraic automorphic forms on a large definite unitary group, which define what it means for a vector of $V$
to be integral at an embedding $\iota\colon\C\to\C_\ell$ and how large its conjugates are. This Part gives these definitions
\emph{once}, in standard language, and collects the parts of the general theory that are used by more than one of the later Parts,
with the hypotheses of every cited theorem checked.

Concretely, Part III contains:
\begin{enumerate}[label=(\roman*)]
\item the Hermitian spaces $Y_0,\dots,Y_m$ (a chain from an indefinite space of signature $(r-\frac m2,\frac m2)$ to a definite one)
 and $W_1,\dots,W_m$ (diagonal spaces of rank $r$ with decreasing negative index), with their lattices and levels; the finite group
 $\GG=\prod_w\GL_r(\mathbb F_w)$ over the chosen places and the central idempotent $e_0\in\C[\GG]$ (\cref{p3:sec:spaces});
\item forms of discrete-series type on these groups, algebraic forms on definite groups, the target space $V$ and its dimension $D$,
 the source space $S$ of ramified forms, integrality at $\iota$ and the conjugate norms $\|\cdot\|_\sigma$ (\cref{p3:sec:forms});
\item the Weil representation for the unitary dual pairs $(\U(Y_j),\U(Y_{j+1}))$, the theta lifts along the chain, the maps
 $\Theta_\vartheta$ for $m$-fold twists $\vartheta$, their level, character and $\GG$-equivariance (\cref{p3:sec:theta});
\item the integral structure on $V$, the Bessel subgroup, the Bessel period and the map $\Pc_{g,t}$, the adjoint of a Bessel period
 for an arbitrary archimedean point $g$ and linear form $t$ (\cref{p3:sec:bessel});
\item the cited foundations: discrete series of $\U(p,q)$ and the identification of our forms with cusp forms, reduction theory and
 neatness (\cref{p3:sec:found});
\item the transfer of Hecke multiplicities between $Y_0$ and the $W_j$, which differ only at the real places (\cref{p3:sec:transfer});
\item a table saying which later Part uses which object or result (\cref{p3:sec:table}).
\end{enumerate}

\subsection{Why it is needed, and which mechanism it serves}
The proof of Part~II reads the argument through three mechanisms: \emph{divisibility} (Theorem~A: the vectors $P_s\varphi$ are
integral and short), \emph{amplification} (Theorem~B: few translates $P_s$ already fill most of $V$), and \emph{cost control}
(Theorem~C: a family of nearly $D$ independent vectors of $V$ cannot have small covolume and small index simultaneously). All three
are statements about the same objects. Part~III serves all three: it fixes the objects so that Parts~IV--VII can be read
independently of one another, connected only through the statements of Part~II and the definitions here.

The definitions must be \emph{exactly} right. The index bound of Theorem~A depends on the precise lattices $\Mlat_j$ in the spaces
$Y_j$ (\cref{p3:def:lattice}), on the source level $\Ksrc$ (\cref{p3:def:levels}) and on the level and character of the image of
$\Theta_\vartheta$ (\cref{p3:prop:Theta2}); a different but ``equivalent-looking'' normalisation would change the integral structure
on $V$, hence the index. Where our definitions are idiosyncratic rather than standard, we say so.

\subsection{What it depends on}
Part~III depends only on the admissible data $\Dat$ of Part~II (Definition~\xref{def:data} there): the parameters $q_0,d$, the fields
$K=\Q(\sqrt{-d})$ and $E=K(\zeta_{q_1})$, the scales $x,x_1,b,a=xb$, the integers $m,r,k=r+1-m,t=5r$, $n_j=k+j(t+1)$, the set
$\Phi$ of infinite places of $E$ with its subsets $\Phia,\Phib$, the weights $\kappa(\tau)$, the primes $p_0,p_1$ with
$M=p_0p_1$, the element $\pi_M\in\cO_K$ with $\pi_M\conj{\pi_M}=M$ (condition (L2); the chosen places are the places of $E$ dividing $\pi_M$, \cref{p3:lem:chosen}), the prime $N$ and $\pi_N\in\cO_E$ with $\pi_N\conj{\pi_N}=N$.
Nothing in Part~III depends on Theorems A, B, C. Besides the definitions, Part~III uses the following facts about the data, all proved in
Part~II: $p_i\equiv N\equiv1\bmod q_2^2$ and $b^{10}\le p_i\le b^{11}$ (conditions (L1), (L3) of Definition~\xref{def:data});
$q_1d\mid q_2$ and $d\equiv7\bmod8$, so that $(1+\sqrt{-d})/2$ is integral (\S\xref{sec:data}, Lemma~\xref{lem:parameters} and the definition of $q_1$);
$r$ is a power of $3$ with $x^5\le r\le3x^5$ and $m$ a power of $2$ (conditions (R1), (R2)); $r\ge9$, $n_m\le12r\sqrt x$, $q_1\le x^{12}$,
$q_1\mid\kappa(\tau)$ and $\kappa(\tau)\ge4r^{16}$ (Lemma~\xref{lem:data-basic}(g)); the roots of unity of $E$ are generated by $\zeta_{q_1}$,
$N_{E/K}(\zeta_{q_1})=1$, $E/E^+$ is unramified at every finite place and $\mu_{5040}\subset E$ (Lemma~\xref{lem:field2}).

\subsection{Main ideas}
Most of the content is definitions. The few arguments are: (a) a computation of signatures and of the unimodularity of the lattices
$\Mlat_j$ (\cref{p3:lem:signature,p3:lem:unimodular}); (b) a reduction of ``forms of type $e_\varsigma$'' to cusp forms in a fixed
$K_\infty$-type of a fixed discrete series, via Harish-Chandra's theory of integrable discrete series (\cref{p3:prop:cuspidal}); (c)
the unfolding of the lift integral that gives the level, the character and the $\GG$-equivariance of $\Theta_\vartheta$
(\cref{p3:prop:Theta2}); (d) the Riesz representation of the Bessel period (\cref{p3:def:P}); (e) a simple trace formula, with a
test function cuspidal at one split place, comparing the unitary groups $\U(Y_0)$ and $\U(W_j)$, which have the same finite adelic
points and differ only at the real places (\cref{p3:thm:transfer}).

\subsection{Where it is used}
See the table in \cref{p3:sec:table}. In brief: Part~II uses $V$, $D$, $S$, $\Sint$, $\GG$, $P_s$, $\Theta_1$, the integral structure
and $\|\cdot\|_\sigma$; Part~IV (Theorem~A) uses everything up to $\Theta_\vartheta$ and $\Pc_{g,t}$, the adjunction of lifts and the Weil-representation lemmas of
\cref{p3:subsec:heis}; Part~V
(Theorem~B) uses $V$, $\GG$, $e_0$, $\Pc_{g,t}$, the measures, the cuspidality statement, the coordinates of $Y_0$ at the real places, the
large-period lemma and the transfer to the definite $W_m$; Parts~VI--VII (Theorem~C) use $\Theta_\vartheta$ for all twists, the general
theta-lift statements of \cref{p3:subsec:thetagen}, the integral structure, the large-period lemma and the transfer.

\subsection{Conventions and notation}\label{p3:subsec:notation}
Throughout, $\Dat$ is fixed admissible data. $E^+$ is the maximal totally real subfield of $E$, $c$ (or $z\mapsto\bar z$) the
complex conjugation of $E/E^+$; $E$ contains $\mu_{5040}$ and $E/E^+$ is unramified at every finite place (Part~II).
$\Phi$ is the set of infinite places of $E$, identified with the real places of $E^+$; at $\tau\in\Phi$ we use the embedding
$\tau\colon E\to\C$ of the fixed CM type; $f=\#\Phi$. For a finite place $w$ of $E$, $\mathbb F_w$ is its residue field.
$\Ah$, $\Af$ denote the adeles and finite adeles (of $E^+$ for groups, of $E$ for vectors), $\Ohat=\prod_w\cO_{E,w}$.
Group elements act on column vectors; $x^{\mathsf H}=\bar x^{\mathsf T}$.
\emph{Convention for inner products} (the same as in Part~II and for the Petersson product): every Hermitian form and inner product is
conjugate-linear in the \emph{first} variable, $\langle u,v\rangle=u^{\mathsf H}Gv$. Matrix coefficients are $c(g)=\langle v,\pi(g)v\rangle$.

\begin{center}\small
\begin{longtable}{p{0.20\linewidth}p{0.72\linewidth}}
\toprule
symbol & meaning (where defined)\\\midrule
$h$, $\Delta$ & $h=r^8$ (half gap), $\Delta=2r^8$ (gap)\\
$\kappa_j(\tau)$ & $\kappa(\tau)+(j+\frac12)\Delta$, $j\ge0$ (\cref{p3:def:weights})\\
$\varsigma$ & the target parameter (\cref{p3:def:weights})\\
$\varrho$ & $m/2-1$; so $2\varrho+1=m-1$\\
$G_V$, $\Gamma_V$ & unitary group $\U(V)$ over $E^+$; its rational points, in our coordinates (\cref{p3:def:space})\\
$G_\infty$, $G_f$, $K_0$ & $\prod_\tau\U(p_\tau,q_\tau)$; $\U(1_n)(\Af)$; $G_f\cap\GL_n(\Ohat)$ (\cref{p3:def:space})\\
$I_n$, $X_0$, $Y_j$, $W_j$ & Hermitian spaces (\cref{p3:def:Yj})\\
$\Mlat_j$ & the lattice of $Y_j$, $j<m$ (\cref{p3:def:lattice})\\
chosen places & the places $w\mid\pi_M$ of $E$ (\cref{p3:def:levels})\\
$\Kpr$, $\Ksrc$ & principal level at the chosen places; source level (\cref{p3:def:levels})\\
$\GG$, $e_0$ & $\prod_{w\mid\pi_M}\GL_r(\mathbb F_w)$; the good idempotent (\cref{p3:def:G,p3:def:e0})\\
$e_\lambda$ & type kernel of a Harish-Chandra parameter $\lambda$ (\cref{p3:def:typeform})\\
$\cA_\varsigma(V)$, $V$, $D$ & forms of type $e_\varsigma$ and level $\Kpr$; $V=e_0\cA_\varsigma(Y_0)$; $D=\dim V$ (\cref{p3:def:V})\\
$M_\lambda(X,K)$ & algebraic forms of weight $\lambda$ and level $K$ (\cref{p3:def:algform})\\
$\lamS$, $\Sz$, $S$, $\Sint$ & source weight; source forms; ramified source forms; those integral at every $\iota$ (\cref{p3:def:S,p3:def:integral})\\
$\iota$, $\cO_\iota$ & an isomorphism $\C\cong\overline{\Q}_\ell$ and the induced $\iota\colon\C\to\C_\ell$; its valuation ring in $\C$\\
$\|\cdot\|_\sigma$ & conjugate norm, $\sigma\in\Aut(\C)$ (\cref{p3:def:normsigma})\\
$(\jmath,\alpha,\upsilon)$ & Weil data; note: $\alpha$ is a finite idele, \emph{not} the element $\pi_M$ (\cref{p3:def:weildata})\\
$\vartheta$, $\Twm$ & tame characters, twists; the set of $m$-fold twists (\cref{p3:def:twist})\\
$\Theta_\vartheta$, $\lamo$, $J_m(\vartheta)$, $\chi_\vartheta$ & the chain of lifts; weight, level, character of its image (\cref{p3:def:Theta})\\
$\Rb$, $\psi_U$, $\Pc_{g,t}$ & Bessel subgroup, generic character, Bessel-period map (\cref{p3:def:bessel,p3:def:P})\\
\bottomrule
\end{longtable}
\end{center}

\begin{remark}[Relation to the formal proof and to the expository papers]
The objects are those of the readable edition of the shortened formal proof; the compact edition of the formal proof has the same objects except the
map $\Pc$ (see \cref{p3:rem:PinC}). The finite group $\GG$ is called $\Gamma$ in the second expository paper \cite{Eto2026v2};
we write $\GG$, as Part~II does, to keep $\Gamma$ for groups of
rational points.
\end{remark}
\section{Hermitian spaces, lattices, levels and the finite group \texorpdfstring{$\GG$}{G}}\label{p3:sec:spaces}

This section fixes the unitary groups on which all forms of \TheDocument{} live. \emph{What is proved:} the signatures of the spaces
$Y_j$, $W_j$ and the unimodularity of the lattices $\Mlat_j$; the basic properties of the chosen places, of the principal level and of
the finite group $\GG$; that $e_0$ is a central self-adjoint idempotent. \emph{Why:} every later Part works on these groups, and the
integral structures of Part~II are defined through the lattices and levels fixed here. \emph{Depends on:} the admissible data only.
\emph{Used in:} all later Parts.

\subsection{Weights and the target parameter}

\begin{definition}[Weights, target parameter]\label{p3:def:weights}
For $\tau\in\Phi$ and $j\ge0$ put $\kappa_j(\tau)=\kappa(\tau)+(j+\frac12)\Delta=\kappa(\tau)+(2j+1)h$, with $h=r^8$, $\Delta=2h$.
The \emph{target parameter} at $\tau$ is the vector $\varsigma_\tau=(\varsigma_\tau(0),\dots,\varsigma_\tau(r-1))\in\Z^r$,
\[
\varsigma_\tau(i)=\tfrac k2-1-i\quad(0\le i\le k-2),\qquad
\varsigma_\tau(i)=-\bigl(\kappa(\tau)+(i+2-k)\Delta\bigr)=h-\kappa_{i+2-k}(\tau)\quad(k-1\le i\le r-1).
\]
Thus $\varsigma_\tau=(\frac k2-1,\dots,1-\frac k2\,;\,-(\kappa+\Delta),-(\kappa+2\Delta),\dots,-(\kappa+m\Delta))$, with $k-1$ ``small''
entries and $m$ ``large'' entries (note $r=(k-1)+m$). Since $k$ is even and $r$ is odd, all entries are integers, as a
Harish-Chandra parameter of $\U(r)$ must be.
\end{definition}

The parameter $\varsigma$ is the Harish-Chandra parameter of the archimedean components of the forms in $V$; the large entries are
$\Delta$ apart and far from the small ones, which is what makes every form of this type cuspidal and the theta lifts along the chain
well behaved (\cref{p3:prop:cuspidal,p3:prop:Theta1}). The specific values matter only through these separations and through the
weights $\kappa_j$ of the characters of the lifts (\cref{p3:def:twist}).

\subsection{Hermitian spaces with a lattice and a frame}

\begin{definition}[Spaces]\label{p3:def:space}
A \emph{space of rank $n$} is a pair $(J,x)$ where $J\in M_n(E)$ is Hermitian ($J^{\mathsf H}=J$, $\det J\ne0$) and
$x\in\GL_n(\Ah_E)$ satisfies $x^{\mathsf H}Jx=\diag(\varepsilon)$ at every infinite place, for a sign vector
$\varepsilon\in\{\pm1\}^n$ (the same at every $\tau$), and $x^{\mathsf H}Jx=1$ at every finite place. Its \emph{lattice} is the
$\Ohat$-lattice $L=x_f\Ohat^n\subset\Af^n$ and its \emph{frame} at $\tau$ is $x_\tau$. We write
\[
G_\infty=\prod_{\tau\in\Phi}\U(\diag\varepsilon)\cong\prod_\tau\U(p,q),\qquad G_f=\U(1_n)(\Af),\qquad K_0=G_f\cap\GL_n(\Ohat),
\]
$p=\#\{i:\varepsilon_i=1\}$, $q=n-p$, $G=G_\infty\times G_f$, and $\Gamma_V=x^{-1}\U(J)(E^+)x\subset G$ (diagonally embedded).
\end{definition}

So a space is a Hermitian space $(E^n,J)$ together with a unimodular lattice ($x_f^{\mathsf H}Jx_f=1$ says exactly that $L$ is
self-dual for $J$) and orthonormal frames at the real places. Conjugation by $x$ identifies $\U(J)(\Ah)$ with $G$; under it, the
stabiliser of $L$ becomes $K_0$, and the rational points become $\Gamma_V$. This is only an encoding, but it has one consequence that
\TheDocument{} uses constantly: \emph{all spaces of rank $n$ have literally the same group $G_f$ and the same $K_0$}; they differ in
$G_\infty$ (through the signs) and in the discrete subgroup $\Gamma_V$. In particular a level $K\subset K_0$, the finite group
$\GG$ below and the Hecke operators at finite places are the same for $Y_0$ and for every $W_j$, which is the setting of the
multiplicity transfer (\cref{p3:sec:transfer}). The identification depends on $x_f$, and we shall fix $x_f$ modulo the chosen places
(\cref{p3:def:lattice}).

The \emph{standard space} $I_n$ is $(1_n,1)$: Gram matrix the identity, lattice $\Ohat^n$, all signs $+1$. For a sign vector
$\varepsilon$ the \emph{diagonal space} $I_\varepsilon$ is $(\diag\varepsilon,\,\diag(\nu_i))$ with $\nu_i=1$ if $\varepsilon_i=1$ and
$\nu_i=\nu$ otherwise, where $\nu\in\Ohat^\times$ is a fixed unit with $\nu\bar\nu=-1$ (it exists because $E/E^+$ is unramified at every
finite place, so $-1$ is a norm of a local unit everywhere, \cref{p3:gf:lem:hermbasis}(ii)); its lattice is again $\Ohat^n$.

\subsection{The spaces \texorpdfstring{$X_0$, $Y_j$, $W_j$}{X0, Yj, Wj}}

\begin{definition}[The chain $Y_0,\dots,Y_m$ and the spaces $W_j$]\label{p3:def:Yj}
\begin{enumerate}[label=(\alph*)]
\item $X_j=I_{n_j}$ ($j\ge0$); in particular $X_0=I_k$. We write the basis of $X_j$ as $X'_j\sqcup\{y\}$, $y$ the last vector.
\item For $0\le j<m$ let $s_j=2\varrho+1-j=m-1-j$. The space $Y_j$ has rank $n_j+s_j=r+jt$, basis $X_j\sqcup\{\eta_0,\dots,\eta_{s_j-1}\}$
 (the \emph{string}), and Gram matrix
 \[
 J_j=1\ \text{on }X_j,\qquad \langle \eta_a,\eta_b\rangle=\begin{cases}1&a+b=s_j-1,\ a\ne b,\\ -N&a=b=\frac{s_j-1}2,\\ 0&\text{otherwise,}\end{cases}
 \qquad X_j\perp\text{string}.
 \]
 The middle vector $z=\eta_{(s_j-1)/2}$ exists iff $s_j$ is odd, i.e.\ iff $j$ is even. Its lattice and frame are fixed in
 \cref{p3:def:lattice}.
\item $Y_m=I_{r+mt}$, the standard definite space.
\item For $1\le j\le m$, $W_j=I_{\varepsilon^{(j)}}$ is the diagonal space of rank $r$ whose sign vector, in the numbering
 $\{0,\dots,r-1\}$ of the basis used for $\varsigma$, is $\varepsilon^{(j)}_i=-1$ iff $i\ge k+j-1$.
\end{enumerate}
\end{definition}

For $j=0$: $Y_0=X_0\oplus H^{\varrho}\oplus\langle-N\rangle$, where $H$ is the hyperbolic plane spanned by $\eta_a,\eta_{s_0-1-a}$; the string
gives an isotropic flag $\langle \eta_0\rangle\subset\langle \eta_0,\eta_1\rangle\subset\cdots$ of length $\varrho$ and the anisotropic vector $z$.
This is the configuration of a Bessel (Gross--Prasad) pair $X_0\subset Y_0$ of odd codimension $m-1$, used in \cref{p3:sec:bessel}.

\begin{lemma}[\NumberTag{LIN}\enspace Signatures]\label{p3:lem:signature}
At every $\tau\in\Phi$, $Y_j$ ($0\le j\le m$) has signature $(r+jt-\lfloor\frac{m-j}2\rfloor,\ \lfloor\frac{m-j}2\rfloor)$; in particular $Y_0$
has signature $(r-\frac m2,\frac m2)$ and $Y_m$ is definite. $W_j$ has signature $(r-m+j,\,m-j)$; $W_m$ is definite.
\end{lemma}

\begin{proof}
The Gram matrix of $Y_j$ is block diagonal: the identity on $X_j$ (signature $(n_j,0)$), $\lfloor s_j/2\rfloor$ hyperbolic planes
(signature $(1,1)$ each) and, if $s_j$ is odd, the line $\langle z\rangle$ with $\langle z,z\rangle=-N<0$. The number of negative
squares is $\lceil s_j/2\rceil=\lceil\frac{m-1-j}2\rceil=\lfloor\frac{m-j}2\rfloor$. For $W_j$ count the indices $i$ with
$k+j-1\le i\le r-1$: there are $r-k-j+1=m-j$ of them.
\end{proof}

\begin{remark}[Signs and parameters by index]\label{p3:rem:signsbyindex}
The type of the forms on a space depends on how the entries of the Harish-Chandra parameter are distributed between the positive and
the negative part of the signature. For $Y_0$ we fix the numbering $\{0,\dots,r-1\}$ of an orthonormal frame at $\tau$ so that the
frame vector numbered $i$ has sign $-1$ iff $i\ge k$ and $i-k$ is even, and attach $\varsigma_\tau(i)$ to it. Thus the positive part
carries the $k-1$ small entries and $-(\kappa+\Delta),-(\kappa+3\Delta),\dots,-(\kappa+(m-1)\Delta)$, and the negative part carries
$-(\kappa+2\Delta),-(\kappa+4\Delta),\dots,-(\kappa+m\Delta)$: the large entries alternate in sign. For $W_j$ the positive part carries the
small entries and $-(\kappa+\Delta),\dots,-(\kappa+j\Delta)$, the negative part $-(\kappa+(j+1)\Delta),\dots,-(\kappa+m\Delta)$. For
$Y_j$, $1\le j\le m$, the parameter is $\varsigma_\tau$ on the first $r$ frame vectors, the vector numbered $i$ having sign $-1$ iff
$a:=i+1-k$ satisfies $a>j$ and $a-j$ odd (for $j=0$ this is the rule just given), followed, for
$l=1,\dots,j$, by a block of $t$ consecutive entries $-\kappa_l(\tau)+\frac{t-1}2-b$ ($0\le b<t$) on positive vectors; all entries
are lowered by $\frac12$ when $j$ is odd (so that they lie in $\frac{r+jt-1}2+\Z$). In every case entries carried by vectors of
opposite signs differ by at least $\Delta$ (\cref{p3:lem:gapcheckY}). Since every rank $n$ occurring is $\le 2n_m=O(r\sqrt x)$ and $r\ge x^5$, these separations exceed $500n^3+10n^5$, the ``large gap'' required in \cref{p3:sec:found} (\cref{p3:lem:gapcheck,p3:lem:gapcheckY}). These are the parameters for which the theta lifts along the chain are
compatible (\cref{p3:prop:Theta1}).
\end{remark}

\subsection{The lattices \texorpdfstring{$\Mlat_j$}{Mj}}

The lattice of $Y_j$ ($j<m$) is not the obvious one. It is chosen so that (i) it is unimodular, (ii) the vectors $\eta_b$ of the string
are scaled by ideles attached to the Weil data and to the chosen places, which makes the theta lifts along the chain integral in the
sense needed for Theorem~A, and (iii) the last vector of $X_j$ is mixed with the anisotropic vector $z$ at the places dividing $\pi_N$.
We do not motivate (ii)--(iii) here (that is Part~IV's business); we only define the lattice and prove (i).

\begin{definition}[The lattices $\Mlat_j$]\label{p3:def:lattice}
Let $\alpha\in\Af^\times(E)$ be the idele of the Weil data (\cref{p3:def:weildata}); let $\beta\in\Af^\times(E)$ be an idele that
generates the ideal $(\pi_M)$ at the chosen places and is $1$ at all other places; put
\[
\mathfrak a=\alpha/\bar\beta,\qquad u_j=(\mathfrak a/\bar{\mathfrak a})^{\lceil (m-j)/2\rceil}\in\U(1)(\Af),\qquad \pi=\pi_N\in\Af^\times(E)\ \text{(principal idele)}.
\]
For $0\le j<m$, $\Mlat_j\subset\Af^{\,r+jt}$ is the $\Ohat$-span of the following vectors (written in the basis $X'_j\sqcup\{y\}\sqcup$ string):
\begin{itemize}
\item if $s_j$ is odd ($j$ even): the vectors of $X'_j$; $\ y'=\bar\pi^{-1}y+u_jN^{-1}z$; $\ u_j\eta_b$ for $0\le b<s_j$;
\item if $s_j$ is even ($j$ odd): the vectors of $X_j$; $\ u_j\mathfrak a^{-1}\eta_b$ for $2b<s_j$; $\ u_j\bar{\mathfrak a}\,\eta_b$ for $2b\ge s_j$.
\end{itemize}
The space $Y_j$ is $(J_j,x)$ where $x_f$ is a basis of $\Mlat_j$ \emph{of the form} $B_jk$, with $B_j$ the matrix of the vectors
just listed and $k\in\GL_{r+jt}(\Ohat)$ such that $k\equiv1$ modulo every chosen place, and $x_\tau$ is any orthonormal frame with
the signs of \cref{p3:rem:signsbyindex}. For $j=m$ the lattice is $\Ohat^{\,r+mt}$ and $x=1$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace Orthonormal bases]\label{p3:gf:lem:hermbasis}
Let $v$ be a finite place of $\Ep$, $\mathfrak o$ the ring of integers of $\Ep_v$, and $R=\mathcal O_E\otimes_{\mathcal O_{\Ep}}\mathfrak o$ with its involution
$c\mapsto\bar c$, trace $\mathrm{Tr}\,c=c+\bar c$ and norm $\mathrm N c=c\bar c$.
\begin{enumerate}[label=(\roman*)]
\item $\mathrm{Tr}(R)=\mathfrak o$.
\item $\mathrm N(R^\times)=\mathfrak o^\times$: every unit of $\mathfrak o$ is the norm of a unit of $R$.
\item Every free $R$-module of finite rank with a Hermitian form whose Gram matrix lies in $\GL_n(R)$ has an orthonormal basis.
\item Consequently every free $\Ohat$-module $\Ohat^{\,n}$ with a Hermitian form whose Gram matrix lies in $\GL_n(\Ohat)$ (a unimodular Hermitian
 $\Ohat$-lattice) has an orthonormal basis.
\end{enumerate}
\end{lemma}

\emph{Source.} This is a special case of Jacobowitz's classification of Hermitian lattices over local fields \cite{Jacobowitz1962}; since $E/\Ep$ is unramified at every finite place, the special case needed here has the following short proof,
which uses nothing else. Items (ii) and (iii) are also proved in Part~IV, Lemma~\xlab{IV:gf:A3local}(ii),(vi), and (i) is immediate there from the element $\omega$ of trace $1$ of Part~IV's display
\xlab{IV:gf:eq:omega} (with an element $\omega'$ with $\omega'-\bar\omega'$ a unit in place of the residue-field trace argument); the two proofs are independent, and Part~III does not depend on Part~IV.

\begin{proof}
Let $\pi$ be a uniformiser of $\mathfrak o$ and $q$ the order of $\mathfrak o/\pi$. As $v$ is unramified in $E$, either $R$ is the ring of
integers of the unramified quadratic extension of $\Ep_v$ ($\pi$ stays a uniformiser, $R/\pi R=\mathbb F_{q^2}$) or $R=\mathfrak o\times\mathfrak o$ with
the involution exchanging the factors ($R/\pi R=\mathbb F_q\times\mathbb F_q$). In both cases the residue maps of $\mathrm{Tr}$ and $\mathrm N$ to
$\mathbb F_q$ are surjective ($x\mapsto x+x^q$ is a non-zero $\mathbb F_q$-linear form, $x\mapsto x^{q+1}$ maps the cyclic group
$\mathbb F_{q^2}^\times$ onto $\mathbb F_q^\times$; resp.\ $(a,b)\mapsto a+b$, $ab$). Hence (i): $\mathrm{Tr}(R)$ is an $\mathfrak o$-submodule of $\mathfrak o$
not contained in $\pi\mathfrak o$. (ii): given $a\in\mathfrak o^\times$ choose $u_0\in R^\times$ with
$\mathrm Nu_0\equiv a$ mod $\pi$; if $a\,\mathrm N(u_0\cdots u_{k-1})^{-1}=1+\pi^kz$ with $k\ge1$, $z\in\mathfrak o$, choose $y\in R$ with
$\mathrm Tr\,y\equiv z$ mod $\pi$ and put $u_k=1+\pi^ky$, so that $\mathrm Nu_k=1+\pi^k\mathrm Tr\,y+\pi^{2k}\mathrm Ny\equiv1+\pi^kz$ mod $\pi^{k+1}$;
the product $u=\prod_{k\ge0}u_k$ converges in $R^\times$ and $\mathrm Nu=a$ by continuity.
(iii): let $L=R^n$ with $h(x,y)=x^{\mathsf H}Gy$, $G=G^{\mathsf H}\in\GL_n(R)$. If $n\ge1$, some $x\in L$ has $h(x,x)\in\mathfrak o^\times$:
otherwise $h(x+y,x+y)-h(x,x)-h(y,y)=\mathrm{Tr}\,h(x,y)\in\pi\mathfrak o$ for all $x,y$; but for every $c\in R$ the vector $y=G^{-1}e_1\bar c$ ($e_1$ the first
standard basis vector) has $h(y,e_1)=c\,e_1^{\mathsf H}G^{-1}Ge_1=c$, so $\mathrm{Tr}(R)\subset\pi\mathfrak o$,
contradicting (i). With $a=h(x,x)$, $y\mapsto y-x\,a^{-1}h(x,y)$ projects $L$ onto $x^\perp$ and $L=xR\oplus x^\perp$ ($x^\perp$, a direct summand, is free of rank $n-1$ over each factor of $R$); in a basis adapted to this
sum the Gram matrix is $\mathrm{diag}(a,G')$ with $\det G'$ a unit, so $x^\perp$ is again unimodular. By induction $L$ has an orthogonal basis
$x_1,\dots,x_n$ with $h(x_i,x_i)=a_i\in\mathfrak o^\times$, and by (ii) $a_i^{-1}=\mathrm Nc_i$ with $c_i\in R^\times$; then $h(x_ic_i,x_ic_i)=\mathrm N(c_i)a_i=1$,
and $(x_ic_i)$ is an orthonormal basis.
(iv): $\Ohat=\prod_vR_v$ over the finite places $v$ of $\Ep$ and $\GL_n(\Ohat)=\prod_v\GL_n(R_v)$, so the Gram matrix is unimodular at every $v$, and the
orthonormal bases given by (iii) at all $v$ together form an orthonormal basis of $\Ohat^{\,n}$.
\end{proof}
 
\begin{lemma}[\NumberTag{LIN}]\label{p3:lem:unimodular}
For $0\le j<m$ the lattice $\Mlat_j$ is unimodular for $J_j$, and a basis $x_f=B_jk$ with $x_f^{\mathsf H}J_jx_f=1$ and $k\equiv1$ at the
chosen places exists. Consequently $Y_j$ is a space in the sense of \cref{p3:def:space}, with the signature of \cref{p3:lem:signature}.
\end{lemma}

\begin{proof}
Unimodularity is a local statement. Since $u_j\bar u_j=1$, multiplying the whole string by $u_j$ does not change the Gram matrix of the
string. \emph{$s_j$ odd.} The vectors of $X'_j$ are orthonormal and orthogonal to the rest. For the remaining vectors,
$\langle y',y'\rangle=(\pi\bar\pi)^{-1}+u_j\bar u_jN^{-2}(-N)=N^{-1}-N^{-1}=0$, $\langle y',u_jz\rangle=u_j\bar u_jN^{-1}(-N)=-1$
(up to the order of the sesquilinear factors, which only conjugates), $\langle y',u_j\eta_b\rangle=0$ for $\eta_b\ne z$, and the string
$u_j\eta_b$ has the antidiagonal Gram matrix with $-N$ in the middle. At a place $w\nmid N$, $\pi$ is a unit and the change of basis
from $(y,z)$ to $(y',u_jz)$ is unimodular up to the factor $N^{-1}$, so we must check the determinant: the Gram matrix of
$(y',u_jz)$ is $\begin{psmallmatrix}0&-1\\-1&-N\end{psmallmatrix}$, of determinant $-1$, a unit; the antidiagonal part of the string
without $z$ has determinant $\pm1$. At $w\mid N$, exactly one of $\pi,\bar\pi$ is a uniformiser (no place above $N$ divides both,
since $\pi_N$ and $\bar\pi_N$ are coprime) and the same Gram matrix computation applies; the Gram matrix is integral with unit
determinant, so the lattice is self-dual. \emph{$s_j$ even.} $\langle u_j\mathfrak a^{-1}\eta_b,u_j\bar{\mathfrak a}\eta_{b'}\rangle=\mathfrak a^{-1}\overline{\bar{\mathfrak a}}\langle
\eta_b,\eta_{b'}\rangle$ up to conjugation, $=\langle \eta_b,\eta_{b'}\rangle$ (or its conjugate), so the Gram matrix of the listed basis is again the
identity on $X_j$ and the antidiagonal on the string: unimodular.
By \cref{p3:gf:lem:hermbasis}(iv), $\Mlat_j$ has an orthonormal basis, say $B_jl$,
$l\in\GL(\Ohat)$; correcting $l$ by an element of $K_0$ whose reduction at the chosen places is the inverse of that of $l$ (possible
since the reduction $K_0\to\prod_w\GL(\mathbb F_w)$ is surjective, \cref{p3:lem:chosen}) gives $k\equiv1$ at the chosen places. At
each $\tau$, the form $J_j$ has the signature of \cref{p3:lem:signature}, so an orthonormal frame with the prescribed signs exists.
\end{proof}

\begin{remark}[What is standard and what is specific]\label{p3:rem:specific}
The spaces $X_j$, $Y_m$, $W_j$ and the shape of $Y_j$ (identity plus a string with one anisotropic vector of norm $-N$) are standard
for a chain of theta lifts ending in a definite group. Specific to this proof are: the norm $-N$ of the middle vector (it makes $\pi_N$
appear in the lattice and is the source of the ramification at $\pi_N$ that Theorem~A exploits); the scalings $u_j$, $\mathfrak a^{\pm1}$ of the
string by ideles built from the Weil idele $\alpha$ and from $\pi_M$; the vector $y'$; and the normalisation $k\equiv1$ at the chosen
places of the frame. The integral structure on $V$ (\cref{p3:def:intV}), hence the index of Theorem~A, depends on all of them.
\end{remark}

\subsection{Chosen places and levels}

\begin{lemma}[\NumberTag{ALG}\enspace Chosen places]\label{p3:lem:chosen}
Let $\pi_M\in\cO_K$ be the element of the admissible data, $\pi_M\bar\pi_M=M$ (Part~II, Definition~\xref{def:data}, (L2)), and for
$i\in\{0,1\}$ let $\pp_i$ be the prime of $K$ above $p_i$ that divides $\pi_M$. Let $w$ run over the \emph{chosen places}, the finite places
of $E$ dividing $\pi_M$. Then $(\pi_M)=\pp_0\pp_1$ in $\cO_K$, $\pi_M\cO_E=\prod_{w\text{ chosen}}w$ (also Part~II, Lemma~\xref{lem:data-basic}(j)), and:  each chosen place has degree one, with
$\mathbb F_w=\mathbb F_{p_i}$ for the $i$ with $w\mid p_i$; there are exactly $f$ chosen places above each of $p_0$, $p_1$; no chosen place
is conjugate to a chosen place; and for every $n$ the reduction map $K_0\to\prod_{w\text{ chosen}}\GL_n(\mathbb F_w)$ is surjective.
The places dividing $\pi_N$ have the same properties with $N$ in place of $p_i$ ($f$ of them, degree one, none conjugate to another).
\end{lemma}

\begin{proof}
Since $p_i\equiv1\bmod q_2^2$ and $q_1d\mid q_2$, $p_i$ splits completely in $\Q(\zeta_{q_1d})\supset E$, so every place of $E$ above
$p_i$ has degree one. In $K$, $(p_i)=\pp_i\bar\pp_i$ with $\pp_i\ne\bar\pp_i$ ($p_i\equiv1\bmod 4d$ as $4d\mid q_2$, so $p_i$ splits in $K$), and $(\pi_M)=\pp_0\pp_1$ with $\pp_i$
as in the statement, since $\pi_M\bar\pi_M=p_0p_1$ and $\pi_M$ is not divisible by a rational prime (otherwise $p_i^2\mid p_0p_1$); as $p_i$
is unramified in $E$, $\pi_M\cO_E$ is the squarefree product of the places above $\pp_0$ and $\pp_1$. The chosen places are the
$f=[E:K]$ places above $\pp_0$ and the $f$ places above $\pp_1$; their conjugates lie above $\bar\pp_0,\bar\pp_1$. At a chosen place $w$
the place $v$ of $E^+$ below it splits as $w\bar w$, so $\U(1_n)(E^+_v)\cong\GL_n(E_w)$ (projection to the $w$-component) and the
stabiliser of $\cO_{E,v}^n$ maps onto $\GL_n(\cO_w)$, which maps onto $\GL_n(\mathbb F_w)$. Distinct chosen places lie over distinct
places $v$ of $E^+$ (two places over the same $v$ are conjugate), so the product map is surjective. The same argument applies to
$N\equiv1\bmod q_2^2$ and $\pi_N\bar\pi_N=N$.
\end{proof}

\begin{definition}[Levels]\label{p3:def:levels}
For every rank $n$:
\begin{enumerate}[label=(\alph*)]
\item $K_0\subset G_f$ as in \cref{p3:def:space}; for a finite set $\Sigma$ of finite places of $E$, no two conjugate, and subgroups
 $H_w\subset\GL_n(\mathbb F_w)$, the level $K(\Sigma;H)=\{k\in K_0:\ k\bmod w\in H_w\ \forall w\in\Sigma\}$; here
 ``$k\bmod w$'' is the reduction of the $w$-component under $\U(1_n)(E^+_v)\cong\GL_n(E_w)$.
\item The \emph{principal level} $\Kpr=\{k\in K_0:\ k\equiv1\bmod w\text{ for every chosen }w\}$.
\item The \emph{source level} on $X_0$: $\Ksrc=\{k\in\Kpr:\ \text{the last row of }k\equiv(0,\dots,0,1)\bmod\pi_N\}$, i.e.\ $k\equiv1$ at
 the chosen places and, at each $w\mid\pi_N$, the last row of $k_w$ reduces to $(0,\dots,0,1)$ (a ``$\Gamma_1(\pi_N)$''-type level).
\item The level $J_m(\vartheta)$ on $Y_m$ attached to a tame character $\vartheta$ is defined in \cref{p3:def:Theta}.
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{ALG}\enspace Neatness]\label{p3:lem:neatlevel}
If $K\subset\Kpr$ (in rank $n\le 2n_m$) then $\Gamma\cap gKg^{-1}=\{1\}$ for every $g\in G_f$, where $\Gamma$ is the group of rational
points of the standard space $I_n$. In particular every class sum $\sum_{c\in\Gamma\backslash G_f/K}F(g_c)/\#(\Gamma\cap g_cKg_c^{-1})$
is the plain sum $\sum_cF(g_c)$.
\end{lemma}

\begin{proof}
See \cref{p3:lem:neat}; the point is that an element of $\Gamma\cap gKg^{-1}$ is a unitary matrix over $\cO_E$-integers with all
archimedean absolute values bounded, congruent to $1$ modulo $f$ places of norm $p_0\ge b^{10}$, which is too large for a non-identity
element.
\end{proof}

\subsection{The finite group \texorpdfstring{$\GG$}{G} and the idempotent \texorpdfstring{$e_0$}{e0}}

\begin{definition}[$\GG$ and its action]\label{p3:def:G}
$\GG=\prod_{w\text{ chosen}}\GL_r(\mathbb F_w)=\GL_r(\mathbb F_{p_0})^f\times\GL_r(\mathbb F_{p_1})^f$. By \cref{p3:lem:chosen},
$K_0/\Kpr\cong\GG$ in rank $r$. For a rank-$r$ space $V$ and a function $F$ on $G$ right invariant under $\Kpr$, and
$s\in\GG$, put $(s\cdot F)(g)=F(gk_s)$ for any $k_s\in K_0$ reducing to $s$; this is well defined because $\Kpr$ is normal in $K_0$.
\end{definition}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}]\label{p3:lem:Gaction}
The action of $\GG$ on forms of level $\Kpr$ is a representation, unitary for the Petersson product, and commutes with every Hecke
operator $\mathbf 1_{KgK}$ with $g_w\in K_{0,w}$ at the places below the chosen places.
\end{lemma}

\begin{proof}
Right translation by $K_0$ preserves the quotient measure on $\Gamma_V\backslash G$; $\Kpr$ acts trivially. Hecke operators supported
away from the chosen places commute with right translation by elements supported at the chosen places.
\end{proof}

\begin{definition}[Labels, the good idempotent]\label{p3:def:e0}
Let $\mathbb F$ be a finite field and $n\ge1$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{label} of degree $n$ over $\mathbb F$ is a monic squarefree $c\in\mathbb F[X]$ of degree $n$ with $c(0)\ne0$. Fix a
 faithful character $\theta$ of $\varinjlim\mathbb F_{q^d}^\times$. For an irreducible monic $P\ne X$ of degree $d$ with a root $y$ define
 $j_d(y)\in\Z/(q^d-1)$, $q=\#\mathbb F$, by $\theta(y)=e^{2\pi i\,j_d(y)/(q^d-1)}$, and let $g_P=\{j_d(y)q^i:0\le i<d\}$ (Green's simplex of $P$,
 \cref{p3:gf:green:dict}); let $\tau_P$ be
 Green's primary irreducible character $(g_P^{\{1\}})$ of $\GL_d(\mathbb F)$ \cite[p.~439]{Green1955}, recalled before \cref{p3:gf:green:dict}
 (it is cuspidal, \cref{p3:gf:green:main}(c)). For $d=1$, $P=X-x$, this is the character
 $\tau_{X-x}(u)=\theta(u)^{j(x)}$ of $\mathbb F^\times$, where $j(x)\in\Z/(\#\mathbb F-1)$ is defined by $\theta(x)=e^{2\pi i\,j(x)/(\#\mathbb F-1)}$; as $\theta$ is faithful,
 $x\mapsto j(x)$ and $j\mapsto\theta|_{\mathbb F^\times}^{\,j}$ are group isomorphisms, so $x\mapsto\tau_{X-x}$ is a group isomorphism of $\mathbb F^\times$ onto its character
 group (in particular $x^k=1$ iff $\tau_{X-x}^k=1$).
 Let $\Xi_c$ be the character of
 $\GL_n(\mathbb F)$ parabolically induced from $\bigotimes_{P\mid c}\tau_P$. Put
 $e_c=\frac{\Xi_c(1)}{\#\GL_n(\mathbb F)}\sum_{g}\overline{\Xi_c(g)}\,g\in\C[\GL_n(\mathbb F)]$.
\item A label is \emph{allowed} (for $q_2$) if it has no root $x\in\mathbb F$ with $x^{q_2}=1$, and \emph{primitive} if it is irreducible
 and has a root of multiplicative order $\#\mathbb F^n-1$ in $\mathbb F_{q^n}$.
\item A family $c=(c_w)_{w\text{ chosen}}$ of labels of degree $r$ over $\mathbb F_w$ is \emph{good} if for each $i\in\{0,1\}$ all
 $c_w$ with $w\mid p_i$ are allowed and at least one of them is primitive.
\item $e_0=\sum_{c\text{ good}}\bigotimes_we_{c_w}\in\C[\GG]$.
\end{enumerate}
\end{definition}

\emph{Green's theory: dictionary and the facts used.} We use Green's paper \cite{Green1955} in its own notation, recalled here.
Let $\mathbb F$ be a finite field with $q$ elements and $\GL_m=\GL_m(\mathbb F)$ ($\GL_0=\{1\}$). For class functions $\alpha_i$ on $\GL_{s_i}$
($s_i\ge1$, $i=1,\dots,k$, $n=\sum s_i$), $\alpha_1\circ\dots\circ\alpha_k$ is the class function on $\GL_n$ induced from the group
$\mathfrak H_{s_1\dots s_k}$ of block upper triangular matrices with diagonal blocks $A_{ii}\in\GL_{s_i}$ by $A\mapsto\alpha_1(A_{11})\cdots\alpha_k(A_{kk})$
\cite[Introduction, p.~403]{Green1955}, a character if the $\alpha_i$ are; the product is bilinear, associative and commutative
\cite[Lemma~2.5, p.~411]{Green1955}. This is the parabolic induction of \cref{p3:def:e0}(a) (the order of the factors does not matter). Green fixes
an injective homomorphism $\theta$ of the multiplicative group of $\mathbb F_{q^{n!}}$ into $\C^\times$ \cite[\S3, p.~415]{Green1955}; we take the
restriction of the faithful character $\theta$ of \cref{p3:def:e0}(a). (Green's characters of $\GL_m$ are built from the values of $\theta$ at
eigenvalues of elements of $\GL_m$ (Theorem~5, p.~419, from the characters $\sigma^k_r$ of p.~415 and Definition~3.1, p.~417), which lie in $\mathbb F_{q^d}$,
$d\le m$; so they do not depend on the $n\ge m$ used, and Green's theorems for $\GL_m$, $\GL_{m'}$ and $\GL_{m+m'}$ refer to the same class functions.) An \emph{$s$-simplex} is a set $g=\{k,kq,\dots,kq^{s-1}\}$ of $s$
distinct residues modulo $q^s-1$, with \emph{roots} $k,kq,\dots$ \cite[\S7, pp.~438--439]{Green1955}. For an $s$-simplex $g$ with root $k$ and a
partition $\lambda$ of $v\ge1$, Green defines a class function $I^k_s[\lambda]$ on $\GL_{sv}$ (Definition~7.3, p.~437), depending only on $g$
(p.~439), and puts $(g^\lambda)=(-1)^{(s-1)v}I^k_s[\lambda]$ (p.~439). We use five items of \cite{Green1955}:
\begin{enumerate}[label=(Gr\arabic*)]
\item \emph{Theorem~12, p.~439}: $(g^\lambda)$ is an irreducible character of $\GL_{sv}$.
\item \emph{Theorem~13, p.~439, with its proof, pp.~440--443}: let $\nu$ be a function from the set of all $s$-simplexes, $1\le s\le n$, to
 partitions (almost all $0$) with $\sum_g|\nu(g)|\,d(g)=n$, $d(g)$ the degree of $g$. Then the $\circ$-product $(\cdots g^{\nu(g)}\cdots)$ of the
 $(g^{\nu(g)})$ with $\nu(g)\ne0$ is an irreducible character of $\GL_n$; every irreducible character arises in this way; and distinct functions $\nu$ give
 distinct characters (distinctness: the proof of Theorem~13, pp.~440--443, shows it, Lemma~8.3, p.~442, with (44), p.~440; it also follows from the
 statement: by Lemmas~1.1 and~7.7 (p.~440) there are as many functions $\nu$ as classes, i.e.\ as irreducible characters \cite[\S2.5, Thm.~7, p.~19]{Serre1977},
 and $\nu\mapsto(\cdots g^{\nu(g)}\cdots)$ is onto the irreducible characters). We call $\nu$ the \emph{symbol} of the character and $w(\nu)=\sum_g|\nu(g)|$ its \emph{weight}; an irreducible character of $\GL_m$, $m\ge1$,
 has weight $\ge1$.
\item \emph{Definitions~6.2 (p.~433) and~7.3 (p.~437), as displayed on p.~436}: for a partition $\pi=\{1^{p_1}2^{p_2}\cdots\}$ of $v$ put
 $B_\pi=Z_1^{\circ p_1}\circ Z_2^{\circ p_2}\circ\cdots$, where $Z_e=J_{se}\bigl(k(1+q^s+\dots+q^{(e-1)s})\bigr)$ is a character of $\GL_{se}$ (Green writes
 $B_\pi=B^{s\cdot\pi}(k\pi/s)$); then $I^k_s[\lambda]=\sum_{|\pi|=v}z_\pi^{-1}\chi^\lambda_\pi\,B_\pi$ with complex (rational) coefficients.
\item \emph{Theorem~5 and its proof, p.~419; p.~437}: $I^k_1[1](a)=\theta(a)^k$ for $a\in\GL_1=\mathbb F^\times$; $J_d(k)=I^k_d[1]$ has degree
 $\phi_{d-1}(q)=(1-q)\cdots(1-q^{d-1})$.
\item \emph{Lemma~2.7, p.~413}: $(\alpha_1\circ\dots\circ\alpha_k)(1)=\frac{\psi_{n}(q)}{\psi_{s_1}(q)\cdots\psi_{s_k}(q)}\alpha_1(1)\cdots\alpha_k(1)$,
 $\psi_m(q)=(q^m-1)\cdots(q-1)$. \emph{Example~(ii), pp.~430--431}: for a class $(f^{\lambda})$ of $\GL_d$ with $f$ irreducible, $|\lambda|\,d(f)=d$,
 $I^k_d[1](f^\lambda)=k(\lambda,q^{d(f)})\sum_{i=0}^{d(f)-1}\theta(\gamma)^{q^ik}$ ($\gamma$ a root of $f$), with $k(\{1\},q)=1$ (Definitions~4.1 and~2.2).
\end{enumerate}
For representations of finite groups we use \cite{Serre1977}: orthogonality of irreducible characters (\S2.3, Thm.~3, p.~15), the irreducible characters
form a basis of the class functions (\S2.5, Thm.~6, p.~19), Lemma~2 and Frobenius reciprocity (\S7.2, Thm.~13, p.~56), with
$\langle\varphi_1,\varphi_2\rangle_H=\frac1{\#H}\sum_{h}\varphi_1(h^{-1})\varphi_2(h)$, the formula for an induced class function (\S7.2, p.~55) and
transitivity of induction (\S7.1, Remark~(3), p.~55).

\begin{lemma}[\AnalysisTag{REP}\enspace the dictionary]\label{p3:gf:green:dict}
For a monic irreducible $P\ne X$ of degree $d$ over $\mathbb F$ with a root $y$, let $j_d(y)\in\Z/(q^d-1)$ and
$g_P=\{j_d(y)q^i:0\le i<d\}$ be as in \cref{p3:def:e0}(a). Then $g_P$ is a $d$-simplex not depending on the root, and $P\mapsto g_P$ is a bijection from the monic irreducible
polynomials of degree $d$ other than $X$ onto the $d$-simplexes. The character $\tau_P$ of \cref{p3:def:e0}(a), $(g_P^{\{1\}})=(-1)^{d-1}J_d(k)$,
$k\in g_P$, has degree $\prod_{j=1}^{d-1}(q^j-1)$; for $d=1$ it is $u\mapsto\theta(u)^{j(x)}$, as in \cref{p3:def:e0}(a). For a label $c$ of degree $n$,
$\Xi_c=\circ_{P\mid c}\tau_P$ is Green's $(\cdots g^{\nu_c(g)}\cdots)$ with symbol $\nu_c(g_P)=\{1\}$ for $P\mid c$ and $\nu_c=0$ elsewhere; its weight is the
number of irreducible factors of $c$.
\end{lemma}
\begin{proof}
$\theta$ is injective on the cyclic group $\mathbb F_{q^d}^\times$ of order $q^d-1$, so $y\mapsto j_d(y)$ is a group isomorphism onto $\Z/(q^d-1)$, and
$j_d(y^q)=qj_d(y)$. The roots of $P$ are the $d$ distinct $y^{q^i}$, $0\le i<d$, so $g_P=\{j_d(y^{q^i})\}$ consists of $d$ distinct residues and is a
$d$-simplex, the same for every root. $g_P$ determines the set of roots of $P$, hence $P$. Conversely, for a $d$-simplex with root $k$ let $y=j_d^{-1}(k)$;
its conjugates $y^{q^i}$ correspond to the $d$ distinct $kq^i$, so $y$ has degree $d$ and its minimal polynomial $P$ has $g_P$ equal to the given simplex.
By \cref{p3:def:e0}(a), $\tau_P=(g_P^{\{1\}})=(-1)^{d-1}I^k_d[1]=(-1)^{d-1}J_d(k)$ (p.~439 and (Gr4)), an irreducible character by (Gr1). Its degree is
$(-1)^{d-1}\phi_{d-1}(q)=\prod_{j=1}^{d-1}(q^j-1)$ by (Gr4). For $d=1$, $(g^{\{1\}})=I^{j(x)}_1[1]=\theta^{j(x)}$ by (Gr4). Since $c$ is squarefree with
$c(0)\ne0$, its irreducible factors are pairwise distinct and different from $X$, so the $g_P$, $P\mid c$, are pairwise distinct simplexes, and
$\sum_{P\mid c}|\{1\}|\deg P=n$; so $\circ_{P\mid c}\tau_P$ is the product of (Gr2) with the symbol $\nu_c$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace products of primary characters of one simplex]\label{p3:gf:green:span}
Let $g$ be an $s$-simplex and $v\ge1$. The span $\mathcal V_v$ of the $B_\pi$, $|\pi|=v$, of \textup{(Gr3)} equals the span of the $(g^\lambda)$, $|\lambda|=v$.
For $v,v'\ge1$, $(g^\lambda)\circ(g^{\lambda'})$ lies in the span of the $(g^\kappa)$, $|\kappa|=v+v'$.
\end{lemma}
\begin{proof}
By (Gr3) every $I^k_s[\lambda]=\pm(g^\lambda)$, $|\lambda|=v$, lies in $\mathcal V_v$. These are $p(v)$ characters ($p(v)$ the number of partitions of
$v$) which are irreducible (Gr1) and pairwise distinct (Gr2, with the symbols $\nu(g)=\lambda$, $\nu=0$ elsewhere), hence orthonormal
\cite[\S2.3, Thm.~3, p.~15]{Serre1977} and linearly independent. $\mathcal V_v$ is spanned by $p(v)$ functions; so the two spans are equal. By the
definition of $B_\pi$ and (Gr3), commutativity and associativity, $B_\pi\circ B_{\pi'}=B_{\pi\cup\pi'}$, where $\pi\cup\pi'$ is the partition of $v+v'$ formed by the
parts of both. By bilinearity $\mathcal V_v\circ\mathcal V_{v'}\subset\mathcal V_{v+v'}$, which is the second assertion.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace symbols of products]\label{p3:gf:green:prod}
Let $m,m'\ge1$, $X$ an irreducible character of $\GL_m$ with symbol $\mu$ and $Y$ one of $\GL_{m'}$ with symbol $\mu'$. Then $X\circ Y$ is a linear combination
of irreducible characters of $\GL_{m+m'}$ with symbols $\kappa$ such that $|\kappa(g)|=|\mu(g)|+|\mu'(g)|$ for all $g$. Consequently:
\textup{(i)} for class functions $\alpha$ on $\GL_m$ and $\beta$ on $\GL_{m'}$, $\alpha\circ\beta$ is a linear combination of irreducible characters of
weight $\ge2$; \textup{(ii)} for a $1$-simplex $g$ and a class function $\beta$ on $\GL_{m'}$, $(g^{\{1\}})\circ\beta$ is a linear combination of
irreducible characters whose symbol $\kappa$ has $\kappa(g)\ne0$.
\end{lemma}
\begin{proof}
By (Gr2) $X=\circ_g(g^{\mu(g)})$ and $Y=\circ_g(g^{\mu'(g)})$ over the simplexes in the supports. By commutativity and associativity,
$X\circ Y=\circ_g\beta_g$, where $\beta_g=(g^{\mu(g)})\circ(g^{\mu'(g)})$ if both partitions are non-zero and $\beta_g$ is the single non-zero factor otherwise.
By \cref{p3:gf:green:span} each $\beta_g$ is a linear combination of $(g^{\kappa})$ with $|\kappa|=|\mu(g)|+|\mu'(g)|$. Expanding by bilinearity, $X\circ Y$ is a
linear combination of products $\circ_g(g^{\kappa(g)})$ over pairwise distinct simplexes, which are the irreducible characters with symbol $\kappa$ by (Gr2).
For (i) and (ii) write $\alpha$, $\beta$ as linear combinations of irreducible characters \cite[\S2.5, Thm.~6, p.~19]{Serre1977}; weights add, and each
irreducible character of $\GL_m$, $m\ge1$, has weight $\ge1$; in (ii), $|\kappa(g)|=1+|\mu'(g)|\ge1$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Green's theorem in the form used]\label{p3:gf:green:main}
Let $c$, $c'$ be labels of degree $n$ over $\mathbb F$.
\begin{enumerate}[label=(\alph*)]
\item $\Xi_c$ is an irreducible character of $\GL_n$, and $\Xi_c\neq\Xi_{c'}$ if $c\ne c'$.
\item $\Xi_c(1)=\prod_{j=1}^n(q^j-1)\big/\prod_{P\mid c}(q^{\deg P}-1)$, the product over the monic irreducible factors of $c$.
\item If $c=P$ is irreducible, $\Xi_P$ is cuspidal: for the unipotent radical $U$ of every proper parabolic subgroup of $\GL_n$ and every
 representation $\sigma$ with character $\Xi_P$, $\sigma$ has no non-zero $U$-fixed vector; in particular $\sum_{u\in U}\Xi_P(gu h)=0$ for all $g,h$.
\item If $c=P$ is irreducible with a root $y$, then at an element $A$ of $\GL_n$ whose characteristic polynomial is irreducible with a root $\gamma$,
 $\Xi_P(A)=(-1)^{n-1}\sum_{i=0}^{n-1}\theta(\gamma)^{q^ij_n(y)}=(-1)^{n-1}\sum_{i=0}^{n-1}\theta(y)^{q^ij_n(\gamma)}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By \cref{p3:gf:green:dict} $\Xi_c$ is the character of (Gr2) with symbol $\nu_c$, hence irreducible; $c\mapsto\nu_c$ is injective, since $P\mapsto g_P$ is,
so distinct labels give distinct symbols and distinct characters by (Gr2).
(b) By (Gr5) and \cref{p3:gf:green:dict}, $\Xi_c(1)=\psi_n(q)\prod_{P\mid c}\tau_P(1)/\psi_{\deg P}(q)$ and $\tau_P(1)=\psi_{\deg P}(q)/(q^{\deg P}-1)$.
(c) Every proper parabolic subgroup is conjugate to some $\mathfrak H=\mathfrak H_{s_1\dots s_k}$, $k\ge2$ (choose a basis adapted to the flag it stabilises),
and conjugation moves $U$-fixed vectors by $\sigma$ of the conjugating element; so let $U$ be the subgroup of $\mathfrak H$ with $A_{ii}=1$ for all $i$, a normal
subgroup with quotient $L=\prod_i\GL_{s_i}$. Suppose $V^U\ne0$. $\mathfrak H$ acts on $V^U$ through $L$, so the character $\varphi$ of $V^U$ is
$\varphi(A)=\varphi_L(A_{11},\dots,A_{kk})$ with $\varphi_L$ a class function on $L$, a linear combination of products $\alpha_1(A_{11})\cdots\alpha_k(A_{kk})$ of class
functions (the classes of $L$ are products of classes). The inclusion $V^U\to V$ is $\mathfrak H$-linear, so by \cite[\S7.2, Lemma~2 and Thm.~13, p.~56]{Serre1977}
$\langle\operatorname{Ind}_{\mathfrak H}^{\GL_n}\varphi,\Xi_P\rangle=\langle\varphi,\operatorname{Res}\Xi_P\rangle_{\mathfrak H}=\dim\operatorname{Hom}_{\mathfrak H}(V^U,V)\ge1$. But
$\operatorname{Ind}\varphi$ is a linear combination of $\alpha_1\circ(\alpha_2\circ\dots\circ\alpha_k)$, hence by \cref{p3:gf:green:prod}(i) of irreducible characters
of weight $\ge2$; $\Xi_P$ has weight $1$ (\cref{p3:gf:green:dict}), so it is orthogonal to all of them \cite[\S2.3, Thm.~3, p.~15]{Serre1977}
(for characters, $\langle Z,\chi\rangle=\frac1{\#G}\sum Z(t^{-1})\chi(t)$ is the hermitian product of $\chi$ and $Z$), a contradiction. Finally
$\sum_{u\in U}\Xi_P(guh)=\operatorname{tr}\bigl(\sigma(hg)\sum_u\sigma(u)\bigr)$, and $\frac1{\#U}\sum_u\sigma(u)$ is a projection onto $V^U=0$.
(d) The class of $A$ is $(f^{\{1\}})$ with $f$ the characteristic polynomial, $d(f)=n$; by (Gr5) and $k(\{1\},q)=1$,
$J_n(k)(A)=\sum_i\theta(\gamma)^{q^ik}$ with $k=j_n(y)$, and $\Xi_P=(-1)^{n-1}J_n(k)$ by \cref{p3:gf:green:dict}. The second form follows from
$\theta(\gamma)^{j_n(y)}=e^{2\pi i\,j_n(\gamma)j_n(y)/(q^n-1)}=\theta(y)^{j_n(\gamma)}$.
\end{proof}

\begin{remark}[what is Green's and what is added here]
\emph{Cited:} (Gr1)--(Gr5) from \cite{Green1955} as recorded above; the finite-group facts from \cite{Serre1977}. \emph{Added here:} the dictionary
\cref{p3:gf:green:dict} (Green's correspondence between simplexes and polynomials, p.~439, is used by him only for counting; we fix it through $\theta$, which makes
it the correspondence of p.~439 for the generator $\epsilon=\theta^{-1}(e^{2\pi i/(q^{n!}-1)})$); \cref{p3:gf:green:span,p3:gf:green:prod}, short consequences
of Theorems~12 and~13 and the definitions; the cuspidality (c), which Green does not state (the word does not occur in \cite{Green1955}), derived from
(Gr2) by Frobenius reciprocity; (b) and (d) are direct specialisations of (Gr4), (Gr5).
\emph{Route.} We cite Green's classification and derive the four facts used, with Frobenius reciprocity for the cuspidality (about two pages).
The formal proof does not use Green's classification: it constructs its own class functions $\tau_P$ and proves orthonormality, cuspidality and the
hyperplane sums directly (a longer argument, which rebuilds that part of Green's theory); that its $\tau_P$ coincide with Green's is not needed here.
\end{remark}
 
\begin{lemma}[\AnalysisTag{REP}]\label{p3:lem:e0}
$e_0$ is a central idempotent of $\C[\GG]$, self-adjoint for the involution $g\mapsto g^{-1}$ with complex conjugation of coefficients.
Hence for every unitary representation of $\GG$, $e_0$ acts as an orthogonal projection commuting with $\GG$.
\end{lemma}

\begin{proof}
For a squarefree label, the irreducible factors $P\mid c$ are pairwise distinct, so $\Xi_c$ (Harish-Chandra induction of pairwise distinct cuspidal characters) is an
irreducible character, and distinct labels give distinct irreducible characters: \cref{p3:gf:green:main}(a), from \cite[Theorem~13, p.~439]{Green1955}
through the dictionary \cref{p3:gf:green:dict}.
For an irreducible character $\chi$ of a finite group $H$, $\frac{\chi(1)}{\#H}\sum_h\overline{\chi(h)}h$ is the central primitive
idempotent of the $\chi$-isotypic block, self-adjoint since $\overline{\chi(h)}=\chi(h^{-1})$ (sign changes of $\chi$ do not affect it).
Tensor products of such idempotents over the factors of $\GG$ are central idempotents of $\C[\GG]$, and distinct good families give
orthogonal ones (they differ in some factor). A sum of pairwise orthogonal central self-adjoint idempotents is again one.
\end{proof}

\begin{remark}
In standard terms $e_0$ projects onto the sum of the Deligne--Lusztig series of $\GG$ attached to regular semisimple classes with
characteristic polynomials $c_w$, subject to ``no $q_2$-th root of unity as eigenvalue'' at every chosen place and ``elliptic with a
primitive eigenvalue'' at one place above each $p_i$. Part~III uses only \cref{p3:lem:e0}. The finer facts about the $\Xi_c$ (degrees,
cuspidality of irreducible labels, values at elliptic regular classes) are proved from Green's theorems in \cref{p3:gf:green:main} and
used in Parts~V--VII and in \cref{p3:sec:transfer}; the vanishing on hyperplane sums is proved in Part~VI from the same source.
\end{remark}
\section{Automorphic forms: the target \texorpdfstring{$V$}{V}, the source \texorpdfstring{$S$}{S}, integrality}\label{p3:sec:forms}

\emph{What is proved:} the definitions of the spaces of forms used in Theorems A--C, the identification of forms of discrete-series type
on definite groups with algebraic forms (\cref{p3:lem:defalg}), the equality of the two descriptions of the ramified source forms
(\cref{p3:lem:ramified}), and the elementary properties of integrality and of the conjugate norms (\cref{p3:lem:integral,p3:lem:CS}).
\emph{Why:} $V$, $D$, $S$, $\Sint$ and $\|\cdot\|_\sigma$ appear in the statements of Theorems A--C. \emph{Depends on:}
\cref{p3:sec:spaces}; the identification with cusp forms is \cref{p3:prop:cuspidal} in \cref{p3:sec:found}. \emph{Used in:} all later
Parts.

\subsection{Measures and class sets}

The leading constant in Theorem~B depends on the normalisation of the formal degrees and of the Petersson products, so we fix all
measures once, exactly as in the formalisation.

\begin{definition}[Haar measures]\label{p3:def:measures}

\begin{enumerate}[label=(\alph*)]
\item \emph{Real places.} Let $J$ be a Hermitian involution ($J=\diag\varepsilon$, or any Hermitian $J$ with $J^2=1$) of size $n$. For a
 real $n\times n$ matrix $y$ let $S(y)$ be the skew-Hermitian matrix with $S(y)_{aa}=iy_{aa}$ and $S(y)_{ab}=((1+i)y_{ab}-(1-i)y_{ba})/\sqrt2$
 ($a\ne b$); Lebesgue measure $dy$ in $y$ is Lebesgue measure in the coordinates $\Im S_{aa}$, $\Re S_{ab}$, $\Im S_{ab}$ ($a<b$). The Cayley chart
 $y\mapsto C_J(y)=(1+X)(1-X)^{-1}$, $X=\frac12JS(y)$, maps $\{y:\det(1-X)\ne0\}$ onto an open dense subset of $\U(J)$. The measure $\mu_J=dg$ on
 $\U(J)$ is the push-forward of
 \[
 \bigl(|\det J|\cdot|\det(1-X)|^2\bigr)^{-n}\,dy\big/\mathrm{vol}_{\U}(n),\qquad
 \mathrm{vol}_{\U}(n)=\prod_{i=1}^{n}\frac{2\pi^{i}}{(i-1)!}
 \]
 (the product of the areas of the unit spheres $S^1,S^3,\dots,S^{2n-1}$). By \cref{p3:lem:cayley} it is a two-sided Haar measure and
 $\U(n)$ ($J=1$) has total mass $1$. On $G_\infty=\prod_\tau\U(\diag\varepsilon)$
 we take the product measure. \emph{This is the measure in the definition of the formal degree $d_\lambda=(\int_{\U(p,q)}|c_\lambda|^2)^{-1}$
 (\cref{p3:def:typeform}) and in the convolution of \cref{p3:def:typeform}(iii).} The maximal compact subgroup
 $K_\infty=\U(p)\times\U(q)$ of $\U(\diag\varepsilon)$ carries its Haar probability measure.
\item \emph{Finite places.} $G_f$ carries the Haar measure with $\vol(K_0)=1$. (No separate normalisation at the level places: a level
 $K\subset K_0$ has volume $[K_0:K]^{-1}$.)
\item \emph{Quotients.} $G=G_\infty\times G_f$ carries the product measure, and $\Gamma_V\backslash G$ the quotient of it by the counting
 measure on the discrete group $\Gamma_V$: $\int_{\Gamma_V\backslash G}\sum_{\gamma\in\Gamma_V}F(\gamma g)\,dg=\int_GF$. This is the
 measure of the Petersson product (\cref{p3:def:typeform}).
\item \emph{Bessel group.} $\Rb(\Ah)$ carries an (unnormalised) Haar measure and $\Rb(E^+)\backslash\Rb(\Ah)$ the quotient by counting
 measure; changing it rescales $\Pc_{g,t}$ by a positive constant, which is absorbed into $t$ (\cref{p3:def:besselperiod}). The
 normalised measures on the real unipotent radical used for archimedean Bessel functions are fixed in Part~V.
\end{enumerate}
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace The Cayley measure]\label{p3:lem:cayley}
The following properties of the Cayley construction hold.
\begin{enumerate}[label=(\alph*)]
\item $\mu_J$ is a two-sided Haar measure on $\U(J)$.
\item If $J,J'$ are Hermitian involutions and $q$ is invertible with $q^{\mathsf H}Jq=J'$, then $g\mapsto q^{-1}gq$ carries $\mu_J$ to $\mu_{J'}$.
\item $\mu_1(\U(n))=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Idea.} In the chart, $Jg^{-1}dg$ is the congruence transform $B^{\mathsf H}\,dS\,B$ of $dS$ with $B=(1-X)^{-1}$, whose Jacobian is
exactly the density $|\det(1-X)|^{-2n}$; every map $g\mapsto agb$ of the kind in (a), (b) changes $Jg^{-1}dg$ by a congruence with
$|\det|=1$. For (c) we integrate a Gaussian over $M_n(\C)$ in the coordinates $Y=gT$ ($g$ unitary, $T$ triangular).

Let $\mathfrak s$ be the real vector space of skew-Hermitian $n\times n$ matrices with the coordinates $y\mapsto S(y)$ of \cref{p3:def:measures}(a);
these coordinates are orthonormal for an inner product on $\mathfrak s$ (the map $(y_{ab},y_{ba})\mapsto(\Re S_{ab},\Im S_{ab})$ is a rotation by
$\pi/4$), so $dy$ is a Lebesgue measure on $\mathfrak s$ and Jacobians of linear maps of $\mathfrak s$ are absolute determinants. A Hermitian
involution has $|\det J|=1$, so the density of $\mu_J$ is $\rho_J(y)=|\det(1-X)|^{-2n}/\mathrm{vol}_\U(n)$. Write $\Delta_J=\{y:\det(1-X)\ne0\}$ and
$\U(J)^\circ=\{g\in\U(J):\det(1+g)\ne0\}$.

\emph{Step 1: the chart.} Since $J^2=1$ and $S^{\mathsf H}=-S$, $X=\frac12JS$ satisfies $X^{\mathsf H}J=-JX$, i.e.\ $(1+X)^{\mathsf H}J=J(1-X)$ and
$(1-X)^{\mathsf H}J=J(1+X)$. Hence for $y\in\Delta_J$ and $C=(1+X)(1-X)^{-1}$,
$C^{\mathsf H}JC=(1-X)^{-\mathsf H}J(1-X)(1+X)(1-X)^{-1}=J$ ($1\pm X$ commute), and $C+1=2(1-X)^{-1}$ is invertible. Conversely, for $g\in\U(J)^\circ$
put $X=(g-1)(g+1)^{-1}$; then $(g^{\mathsf H}+1)(X^{\mathsf H}J+JX)(g+1)=2(g^{\mathsf H}Jg-J)=0$, so $S=2JX$ is skew-Hermitian, $1-X=2(g+1)^{-1}$ is invertible
and $(1+X)(1-X)^{-1}=g$. So $C_J$ is a bijection $\Delta_J\to\U(J)^\circ$, continuous with continuous (rational) inverse, and $\mu_J$ is carried by
$\U(J)^\circ$.

\emph{Step 2: the logarithmic derivative.} Let $y\in\Delta_J$, $B=(1-X)^{-1}$, and $\eta\in\R^{n\times n}$. From $C_J=2(1-X)^{-1}-1$,
$DC_J(y)[\eta]=2B\,dX\,B$ with $dX=\frac12JS(\eta)$, and $C_J^{-1}=(1-X)(1+X)^{-1}$, so $C_J^{-1}DC_J[\eta]=(1+X)^{-1}JS(\eta)B$. Since
$J(1+X)^{-1}J=(1+JXJ)^{-1}=(1+\tfrac12SJ)^{-1}=\bigl((1-X)^{\mathsf H}\bigr)^{-1}=B^{\mathsf H}$,
\begin{equation}\label{p3:gf:eq:logder}
J\,C_J(y)^{-1}\,DC_J(y)[\eta]=B^{\mathsf H}S(\eta)B .
\end{equation}
\emph{Jacobian of a congruence.} For $Q\in\GL_n(\C)$ the map $S\mapsto Q^{\mathsf H}SQ$ of $\mathfrak s$ has $|\det|=|\det Q|^{2n}$: the map is
multiplicative in $Q$; for $Q$ unitary it preserves the inner product $\Re\tr(S^{\mathsf H}S')$, so $|\det|=1$; for $Q=\diag(d_1,\dots,d_n)$ with
$d_a>0$ it multiplies $S_{ab}$ by $d_ad_b$, so $|\det|=\prod_ad_a^2\prod_{a<b}(d_ad_b)^2=\prod_ad_a^{2n}$; and every $Q$ is a product
$U\diag(d)U'$ with $U,U'$ unitary. In particular, by \eqref{p3:gf:eq:logder}, $|\det(\eta\mapsto S^{-1}(JC_J^{-1}DC_J[\eta]))|=|\det B|^{2n}=
\mathrm{vol}_\U(n)\,\rho_J(y)$.

\emph{Step 3: transport.} Let $J,J'$ be Hermitian involutions of size $n$ and $a,b\in\GL_n(\C)$ with $a^{\mathsf H}J'a=J$ and $b^{\mathsf H}Jb=J'$. We show
that $\Psi(g)=agb$ is a homeomorphism $\U(J)\to\U(J')$ with $\Psi_*\mu_J=\mu_{J'}$. First, $(agb)^{\mathsf H}J'(agb)=b^{\mathsf H}g^{\mathsf H}Jgb=b^{\mathsf H}Jb=J'$,
and $g'\mapsto a^{-1}g'b^{-1}$ is the inverse (the pair $(a^{-1},b^{-1})$ satisfies the same conditions with $J,J'$ exchanged). Taking determinants,
$|\det b|^2=|\det J'|/|\det J|=1$. For a differentiable curve $g$ in $\U(J)$, using $J'b^{-1}=b^{\mathsf H}J$,
\begin{equation}\label{p3:gf:eq:transport}
J'\,\Psi(g)^{-1}\,d\Psi(g)=J'b^{-1}g^{-1}dg\,b=b^{\mathsf H}\bigl(Jg^{-1}dg\bigr)b .
\end{equation}
Let $\Delta_1=\{y\in\Delta_J:\Psi(C_J(y))\in\U(J')^\circ\}$ and $\Delta_2=\{y'\in\Delta_{J'}:\Psi^{-1}(C_{J'}(y'))\in\U(J)^\circ\}$, open sets, and
$t=C_{J'}^{-1}\circ\Psi\circ C_J\colon\Delta_1\to\Delta_2$, a bijection given by rational functions, with rational inverse. Combining
\eqref{p3:gf:eq:logder} at $y$ and at $t(y)$ with \eqref{p3:gf:eq:transport}: $B'^{\mathsf H}S(Dt(y)\eta)B'=b^{\mathsf H}B^{\mathsf H}S(\eta)Bb$, where $B,B'$ are
the matrices $B$ at $y$ (for $J$) and at $t(y)$ (for $J'$). So $S\circ Dt(y)\circ S^{-1}$ is the congruence by $BbB'^{-1}$, and
$|\det Dt(y)|=|\det B|^{2n}|\det B'|^{-2n}$, i.e.\ $\rho_{J'}(t(y))\,|\det Dt(y)|=\rho_J(y)$. By the change of variables formula, for Borel $F\ge0$ on
$\U(J')$,
\[
\int_{\Delta_2}F(C_{J'}(y'))\rho_{J'}(y')\,dy'=\int_{\Delta_1}F(\Psi(C_J(y)))\rho_J(y)\,dy .
\]
It remains to see that $\Delta_J\setminus\Delta_1$ and $\Delta_{J'}\setminus\Delta_2$ are null; then the two sides are $\int F\,d\mu_{J'}$ and
$\int F\circ\Psi\,d\mu_J$. With $c=a^{-1}b^{-1}$ we have $1+aC_Jb=a(C_J+c)b$ and $C_J+c=\bigl((1+X)+c(1-X)\bigr)(1-X)^{-1}$, so $\Delta_J\setminus\Delta_1$
is the zero set in $\Delta_J$ of the polynomial $p(y)=\det\bigl((1+X)+c(1-X)\bigr)$. The zero set of a polynomial that is not identically zero is
null (induction on the number of variables and Fubini), so it suffices that $p(y)\ne0$ for one $y\in\Delta_J$, i.e.\ that some $g\in\U(J)^\circ$ has
$\Psi(g)\in\U(J')^\circ$. Take any $g\in\U(J)$; for $\theta\in\R$, $e^{i\theta}g\in\U(J)$ and $\Psi(e^{i\theta}g)=e^{i\theta}\Psi(g)$, and
$\det(1+e^{i\theta}g)\det(1+e^{i\theta}\Psi(g))$ vanishes for at most $2n$ values of $\theta$ modulo $2\pi$. The same argument for $\Psi^{-1}$
gives the claim for $\Delta_2$.

\emph{Step 4: proof of (a) and (b).} For $h\in\U(J)$, left translation is $\Psi$ with $(a,b)=(h,1)$, $J'=J$, and right translation is $\Psi$ with
$(a,b)=(1,h)$; both satisfy the hypotheses of Step~3, so $\mu_J$ is left and right invariant. It is a non-zero Borel measure, finite on compact
sets: a compact subset of the open set $\U(J)^\circ$ has compact preimage in $\Delta_J$, on which $\rho_J$ is continuous; and every $g\in\U(J)$ has a
compact neighbourhood of the form $e^{-i\theta}N$ with $N\subset\U(J)^\circ$ compact (choose $\theta$ with $e^{i\theta}g\in\U(J)^\circ$), of
measure $\mu_J(N)$ by invariance under the central element $e^{-i\theta}$. A locally finite Borel measure on the second countable locally
compact group $\U(J)$ is a Radon measure, so $\mu_J$ is a two-sided Haar measure. For (b), $(a,b)=(q^{-1},q)$ satisfies
$a^{\mathsf H}J'a=q^{-\mathsf H}q^{\mathsf H}Jqq^{-1}=J$ and $b^{\mathsf H}Jb=J'$.

\emph{Step 5: proof of (c).} Let $J=1$. Then $\Delta_1=\R^{n\times n}$ ($X$ is skew-Hermitian, so $1-X$ is invertible), and (c) says
\begin{equation}\label{p3:gf:eq:mass}
I_n:=\int_{\R^{n\times n}}|\det(1-X)|^{-2n}\,dy=\mathrm{vol}_\U(n)=\prod_{k=0}^{n-1}\frac{2\pi^{k+1}}{k!}.
\end{equation}
Let $T^+$ be the set of upper triangular complex matrices with positive diagonal, with Lebesgue measure $dT$ in the coordinates $t_{bb}>0$ and
$\Re T_{ab},\Im T_{ab}$ ($a<b$), and let $M_n(\C)=\R^{2n^2}$ carry Lebesgue measure $dZ$ in the real and imaginary parts of the entries. Every
$Z\in\GL_n(\C)$ is uniquely $Z=Q(Z)R(Z)$ with $Q(Z)$ unitary and $R(Z)\in T^+$ (Gram--Schmidt), and $Q,R$ are continuous. Consider
$\Phi\colon\R^{n\times n}\times T^+\to\GL_n(\C)$, $\Phi(y,T)=C_1(y)T$. By uniqueness and Step~1, $\Phi$ is injective with image
$\{Z\in\GL_n(\C):\det(1+Q(Z))\ne0\}$. Its derivative is
\[
D\Phi(y,T)[\eta,\theta]=C\bigl(B^{\mathsf H}S(\eta)B+\theta T^{-1}\bigr)T\qquad(C=C_1(y)),
\]
the composite of three maps: $(\eta,\theta)\mapsto(B^{\mathsf H}S(\eta)B,\theta T^{-1})\in\mathfrak s\times\mathfrak t$, where $\mathfrak t$ is the space of
upper triangular matrices with real diagonal; $(Z_1,Z_2)\mapsto Z_1+Z_2$, $\mathfrak s\times\mathfrak t\to M_n(\C)$; and $Z\mapsto CZT$. Their
Jacobians are: (i) $|\det B|^{2n}$ (Step~2) times $\prod_bt_{bb}^{-(2b-1)}$, since $(\theta T^{-1})_{ab}=\theta_{ab}/t_{bb}+\sum_{a\le c<b}\theta_{ac}(T^{-1})_{cb}$
is triangular in the coordinates ordered by columns, and column $b$ of $\mathfrak t$ has $2(b-1)+1$ real coordinates; (ii) $1$: below the
diagonal $Z_{ba}=-\overline{(Z_1)_{ab}}$ ($a<b$), on the diagonal $Z_{aa}=(Z_2)_{aa}+i\,\Im(Z_1)_{aa}$, and above it $Z_{ab}=(Z_1)_{ab}+(Z_2)_{ab}$,
a triangular change of coordinates with entries $\pm1$ on the diagonal; (iii) $|\det C|^{2n}|\det T|^{2n}=\prod_bt_{bb}^{2n}$ (each row is
multiplied by $T$, a complex linear map of real Jacobian $|\det T|^2$, and $C$ is unitary). So $\Phi$ is a local diffeomorphism with
\[
|\det D\Phi(y,T)|=|\det(1-X)|^{-2n}\prod_{b=1}^nt_{bb}^{\,2(n-b)+1}.
\]
The complement of the image is null: $\{\det Z=0\}$ is, and $Z_0=\{Z\in\GL_n(\C):\det(1+Q(Z))=0\}$ is closed in $\GL_n(\C)$ with
$Q(e^{i\theta}Z)=e^{i\theta}Q(Z)$, so for each $Z$ only finitely many $\theta\in[0,2\pi)$ have $e^{i\theta}Z\in Z_0$; by Fubini,
$2\pi\vol(Z_0)=\int_0^{2\pi}\vol(e^{-i\theta}Z_0)\,d\theta=\int_{M_n(\C)}\vol\{\theta:e^{i\theta}Z\in Z_0\}\,dZ=0$ (multiplication by
$e^{-i\theta}$ preserves $dZ$). Now integrate $\exp(-\pi\tr Z^{\mathsf H}Z)$, whose integral over $M_n(\C)$ is $1$ (a product of $2n^2$ integrals
$\int_\R e^{-\pi u^2}du=1$). Since $\tr\Phi(y,T)^{\mathsf H}\Phi(y,T)=\tr T^{\mathsf H}T=\sum_bt_{bb}^2+\sum_{a<b}|T_{ab}|^2$, the change of variables and Tonelli give
\[
1=I_n\cdot\prod_{b=1}^n\int_0^\infty e^{-\pi t^2}t^{2(n-b)+1}\,dt\cdot\prod_{a<b}\int_\C e^{-\pi|u|^2}du=I_n\prod_{k=0}^{n-1}\frac{k!}{2\pi^{k+1}},
\]
using $\int_0^\infty e^{-\pi t^2}t^{2k+1}dt=k!/(2\pi^{k+1})$ (substitute $v=\pi t^2$). This is \eqref{p3:gf:eq:mass}, so $\mu_1(\U(n))=I_n/\mathrm{vol}_\U(n)=1$.

\emph{Check for $n=1$.} $S(y)=iy$, $|1-\frac i2y|^{-2}=(1+y^2/4)^{-1}$, $I_1=\int_\R\frac{dy}{1+y^2/4}=2\pi=\mathrm{vol}_\U(1)$. (With the trace-form
coordinates $\sqrt2\Re S_{ab},\sqrt2\Im S_{ab}$ instead of $\Re S_{ab},\Im S_{ab}$, or with the chart $(1+S)(1-S)^{-1}$ instead of $X=\frac12S$, the
mass would be multiplied by $2^{n(n-1)/2}$, resp.\ $2^{-n^2}$; the normalisation of \cref{p3:def:measures}(a) is the one for which it is exactly
$\mathrm{vol}_\U(n)$.)
 \end{proof}

\begin{definition}[Class sets, class sums, mass]\label{p3:def:classes}
For a standard definite space $I_n$ with rational group $\Gamma=\U(1_n)(E^+)$ and an open compact $K\subset G_f$, the \emph{class set}
is $\mathcal C(K)=\Gamma\backslash G_f/K$ (finite, \cref{p3:prop:reduction}); fix representatives $g_c$. The \emph{class sum} of a
left $\Gamma$-invariant, right $K$-invariant $F$ is $\sum_{c\in\mathcal C(K)}F(g_c)/\#(\Gamma\cap g_cKg_c^{-1})$. It equals
$\vol(K)^{-1}\int_{\Gamma\backslash G_f}F$ for the measures of \cref{p3:def:measures} (with $G_\infty$ of mass one). The \emph{mass} of
rank $n$ is $\mathrm{mass}_n=\sum_{c\in\mathcal C(K_0)}1/\#(\Gamma\cap g_cK_0g_c^{-1})$, the mass of the genus of the unimodular lattice
$\Ohat^n$. The source class set is $\mathcal C_S=\mathcal C(\Ksrc)$ on $X_0=I_k$.
\end{definition}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace Freeness and counting]\label{p3:lem:classcount}
Let $K\subset\Kpr$ be normal in $K_0$, rank $n\le2n_m$. Then $\Gamma\cap gKg^{-1}=1$ for all $g$, and
$\#\mathcal C(K)=[K_0:K]\cdot\mathrm{mass}_n$. In particular, for a weight $\lambda$, $\dim M_\lambda(I_n,K)=[K_0:K]\,\mathrm{mass}_n\dim W_\lambda$,
and in rank $r$: $\dim M_\lambda(I_r,\Kpr)=\#\GG\cdot\mathrm{mass}_r\cdot\dim W_\lambda$.
\end{lemma}

\begin{proof}
Freeness is \cref{p3:lem:neatlevel}. The finite group $K_0/K$ acts on $\Gamma\backslash G_f/K$ by right multiplication; the fibre of
$\mathcal C(K)\to\mathcal C(K_0)$ over $c$ is the orbit of $\Gamma g_cK$, and its stabiliser is the image of $\Gamma_c=\Gamma\cap g_cK_0g_c^{-1}$
in $K_0/K$ (via $\gamma\mapsto g_c^{-1}\gamma g_c$), which is injective because $\Gamma\cap g_cKg_c^{-1}=1$. Hence the fibre has
$[K_0:K]/\#\Gamma_c$ elements; sum over $c$. An algebraic form of level $K$ is determined by its values $\varphi(g_c)\in W_\lambda^{\Gamma\cap
g_cKg_c^{-1}}=W_\lambda$, which are arbitrary.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Short bases]\label{p3:lem:shortbasis}
Let $n\le2n_m$, $N_E=q_1d$ (an integer in the different of $E$, as $E\subset\Q(\zeta_{q_1d})$) and $C_E=6N_E(fn)^2$. For every $g\in G_f$
(rank $n$) the unimodular Hermitian lattice $L=g\Ohat^n\cap E^n$ has an $E$-basis $Y\in\GL_n(E)$ consisting of vectors of $L$ (so $g^{-1}Y$ is
integral) such that every entry of $Y$ has absolute value at most $C_E$ at every archimedean place. Moreover the class $\Gamma gK_0$ is determined by
the pair of matrices $\bigl(Y^{\mathsf H}Y,\;Y^{\mathsf H}YX\bigr)$, where $X\in M_n(E)$ is any matrix with $X\equiv(g^{-1}Y)^{-1}$ modulo $M_n(\Ohat)$ and all
conjugates of its entries bounded by $4f^2N_E$ (such $X$ exist); both matrices are integral and all conjugates of their entries are at most $C_E^3$.
\end{lemma}

We prove a statement for an arbitrary space and an arbitrary point, which is also the input of the reduction theory
(\cref{p3:prop:reduction}(e)), and deduce \cref{p3:lem:shortbasis}. Throughout, $\R^m$ carries its Euclidean inner product
$(\cdot,\cdot)$; a \emph{lattice} $\Lambda\subset\R^m$ is a subgroup generated by a basis of $\R^m$, $\mathrm{covol}(\Lambda)$ is the volume
of $\R^m/\Lambda$, $\Lambda^*=\{u:(u,\Lambda)\subset\Z\}$ is the dual lattice (spanned by the dual basis, so
$\mathrm{covol}(\Lambda^*)=\mathrm{covol}(\Lambda)^{-1}$), and $\mu(\Lambda)=\sup_{u\in\R^m}\min_{v\in\Lambda}\|u-v\|$ is the covering radius.

\begin{lemma}[\NumberTag{LIN}\enspace Transference]\label{p3:gf:geomnum}
Let $\Lambda\subset\R^m$ be a lattice, $m\ge1$, and $\rho>0$ such that $\|u\|\ge\rho$ for every $0\ne u\in\Lambda^*$. Then
\begin{enumerate}[label=(\alph*)]
\item $\Lambda$ contains a vector $v\ne0$ with $\|v\|\le m/\rho$;
\item $\mu(\Lambda)\le m(m+1)/(4\rho)$;
\item the vectors $v\in\Lambda$ with $\|v\|\le3\mu(\Lambda)$ span $\R^m$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Minkowski's theorem for cubes.} If $s>0$ and $s^m\ge\mathrm{covol}(\Lambda)$, the cube $[-s,s]^m$ contains a point of $\Lambda\setminus0$.
Indeed, if $s^m>\mathrm{covol}(\Lambda)$, the translates $v+(-\frac s2,\frac s2)^m$, $v\in\Lambda$, cannot be pairwise disjoint (otherwise
their images in $\R^m/\Lambda$ would be disjoint copies of a set of volume $s^m>\mathrm{covol}(\Lambda)$), and the difference of two points in
one intersection is a non-zero lattice vector in $(-s,s)^m$. If $s^m=\mathrm{covol}(\Lambda)$, apply this to $s_k\downarrow s$; since
$\Lambda\cap[-2s,2s]^m$ is finite, one non-zero vector lies in all $[-s_k,s_k]^m$, hence in $[-s,s]^m$.

\emph{A lower bound for covolumes.} If every non-zero vector of a lattice $\Lambda'$ has length $\ge\rho'$, then
$\mathrm{covol}(\Lambda')\ge(\rho'/\sqrt m)^m$: otherwise some $s<\rho'/\sqrt m$ has $s^m\ge\mathrm{covol}(\Lambda')$, and the previous step
gives $0\ne v\in\Lambda'$ with $\|v\|\le\sqrt m\,s<\rho'$.

(a) By the lower bound for $\Lambda^*$, $\mathrm{covol}(\Lambda)=\mathrm{covol}(\Lambda^*)^{-1}\le(\sqrt m/\rho)^m$. Minkowski's theorem with
$s=\mathrm{covol}(\Lambda)^{1/m}\le\sqrt m/\rho$ gives $0\ne v\in\Lambda$ with $\|v\|\le\sqrt m\,s\le m/\rho$.

(b) Induction on $m$. Let $v$ be as in (a); replacing $v$ by $v/k$ for the largest $k\in\N$ with $v/k\in\Lambda$ we may assume that $v$ is
primitive, so that it extends to a basis $v,b_2,\dots,b_m$ of $\Lambda$ (elementary divisors). Let $P$ be the orthogonal projection onto
$H=v^\perp$. Then $\Lambda_H:=P\Lambda$ is the lattice in $H$ with basis $Pb_2,\dots,Pb_m$, and its dual in $H$ is $\Lambda^*\cap H$
(for $u\in H$ and $a\in\Lambda$, $(u,Pa)=(u,a)$); so $\Lambda_H$ satisfies the hypothesis with the same $\rho$ in dimension $m-1$. If $m=1$,
$\Lambda=\Z v$ and $\mu(\Lambda)=\|v\|/2\le1/(2\rho)$. If $m\ge2$, let $u\in\R^m$; choose $a\in\Lambda$ with
$\|Pu-Pa\|\le\mu(\Lambda_H)$ and then $k\in\Z$ such that the component of $u-a-kv$ along $v$ has length $\le\|v\|/2$. By induction,
\[
\|u-a-kv\|\le\mu(\Lambda_H)+\tfrac12\|v\|\le\frac{(m-1)m}{4\rho}+\frac m{2\rho}=\frac{m(m+1)}{4\rho}.
\]

(c) Put $\mu=\mu(\Lambda)>0$. If the vectors in question spanned a proper subspace, there would be a unit vector $e$ orthogonal to all of
them. Choose $a\in\Lambda$ with $\|2\mu e-a\|\le\mu$. Then $\|a\|\le3\mu$ and $(a,e)\ge2\mu-\mu>0$, a contradiction.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Lattices of a space at a point]\label{p3:gf:latticegen}
Let $V=(J,x)$ be a space of rank $n$ (\cref{p3:def:space}) with sign vector $\varepsilon$, and $g=(g_\infty,g_f)\in G$. Put $P=xg$
(so $P_\tau=x_\tau g_\tau$ and $P_f=x_fg_f$), let $L_g=E^n\cap P_f\Ohat^n$, and for $y\in E^n$ let
\[
\|y\|_g^2=\sum_{\tau\in\Phi}\|P_\tau^{-1}\tau(y)\|^2 ,\qquad \lambda_1(g)=\min\{\|y\|_g:0\ne y\in L_g\}.
\]
Let $N_E=q_1d$ and $C_E=6N_E(fn)^2$.
\begin{enumerate}[label=(\alph*)]
\item If $a\in E$ and $\tr_{E/\Q}(a\cO_E)\subset\Z$, then $N_Ea\in\cO_E$.
\item $L_g$ is a finitely generated $\cO_E$-module spanning $E^n$ (so $\lambda_1(g)>0$); $y^{\mathsf H}Jy'\in\cO_E$ for $y,y'\in L_g$; and
 conversely, if $w\in E^n$ and $w^{\mathsf H}Jy\in\cO_E$ for all $y\in L_g$, then $w\in L_g$.
\item $|\tau(y^{\mathsf H}Jy')|\le\|P_\tau^{-1}\tau(y)\|\,\|P_\tau^{-1}\tau(y')\|$ for $y,y'\in E^n$ and $\tau\in\Phi$.
\item If $V$ is definite ($\varepsilon=(1,\dots,1)$), then $\lambda_1(g)\ge\sqrt f\ge1$.
\item $L_g$ contains an $E$-basis $y_1,\dots,y_n$ of $E^n$ with $\|y_j\|_g\le\frac94(fn)^2N_E/\lambda_1(g)\le C_E/\lambda_1(g)$ for all $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $E$ is contained in $F=\Q(\zeta)$, $\zeta=e^{2\pi i/N_E}$ (Part~II, Lemma~\xref{lem:field}(a)). Let $a\in E$ with $\tr_{E/\Q}(a\cO_E)\subset\Z$.
For $b\in\cO_F$, $\tr_{F/\Q}(ab)=\tr_{E/\Q}(a\tr_{F/E}(b))\in\Z$, as $\tr_{F/E}(b)\in\cO_E$. Put $c_j=\tr_{F/\Q}(a\zeta^{-j})\in\Z$ for $j\bmod N_E$.
Then
\[
\sum_{j\bmod N_E}c_j\zeta^j=\sum_{\sigma\in\Gal(F/\Q)}\sigma(a)\sum_{j\bmod N_E}\bigl(\zeta/\sigma(\zeta)\bigr)^j=N_E\,a ,
\]
because $\zeta/\sigma(\zeta)$ is an $N_E$-th root of unity, equal to $1$ only for $\sigma=1$. So $N_Ea\in\Z[\zeta]\cap E\subset\cO_E$.

(b) From $x_f^{\mathsf H}Jx_f=1$ and $g_f^{\mathsf H}g_f=1$ we get $P_f^{\mathsf H}JP_f=1$, i.e.\ $J=P_f^{-\mathsf H}P_f^{-1}$. As $P_f\Ohat^n$ is open and compact, there is
an integer $D\ge1$ with $D\Ohat^n\subset P_f\Ohat^n\subset D^{-1}\Ohat^n$; since $E\cap D^{\pm1}\Ohat=D^{\pm1}\cO_E$, this gives $D\cO_E^n\subset L_g\subset
D^{-1}\cO_E^n$, whence the first claim ($\cO_E$ is discrete in $\prod_\tau\C$). For $y,y'\in L_g$, $y^{\mathsf H}Jy'=(P_f^{-1}y)^{\mathsf H}(P_f^{-1}y')\in\Ohat\cap E=\cO_E$.
For the converse, $E$ is dense in $\Af$ (Chinese remainder theorem), so for every $v\in P_f\Ohat^n$ and every $D'\ge1$ there is $y\in E^n$ with
$y-v\in D'D\,\Ohat^n\subset D'P_f\Ohat^n$; such $y$ lie in $L_g$, so $L_g$ is dense in $P_f\Ohat^n$. The map $v\mapsto w^{\mathsf H}Jv=(P_f^{-1}w)^{\mathsf H}(P_f^{-1}v)$ is
continuous and $\Ohat$ is closed, so $(P_f^{-1}w)^{\mathsf H}u\in\Ohat$ for all $u\in\Ohat^n$; taking $u$ a standard basis vector, the coordinates of
$P_f^{-1}w$ are integral, i.e.\ $w\in L_g$.

(c) $P_\tau^{\mathsf H}\tau(J)P_\tau=\diag(\varepsilon)$ (as $x_\tau^{\mathsf H}Jx_\tau=\diag\varepsilon$ and $g_\tau\in\U(\diag\varepsilon)$), so
$\tau(y^{\mathsf H}Jy')=(P_\tau^{-1}\tau y)^{\mathsf H}\diag(\varepsilon)(P_\tau^{-1}\tau y')$; apply Cauchy--Schwarz.

(d) For $0\ne y\in L_g$, $a=y^{\mathsf H}Jy\in\cO_E$ by (b), $a=\bar a$, and by (c) with $\varepsilon=1$, $\tau(a)=\|P_\tau^{-1}\tau(y)\|^2>0$ for every
$\tau\in\Phi$. The restrictions of the $\tau\in\Phi$ to $E^+$ are the $f$ embeddings of $E^+$, so $\prod_\tau\tau(a)=N_{E^+/\Q}(a)$ is a positive
integer, and $\|y\|_g^2=\sum_\tau\tau(a)\ge f$ by the inequality of arithmetic and geometric means.

(e) Identify $\prod_{\tau\in\Phi}\C^n$ with $\R^m$, $m=2fn$, with the inner product $(a,b)=\Re\sum_\tau a_\tau^{\mathsf H}b_\tau$, and put
$e_g(y)=(P_\tau^{-1}\tau(y))_\tau$, so that $\|e_g(y)\|=\|y\|_g$. The map $e_g\colon E^n\to\R^m$ is $\Q$-linear and injective and its image spans
$\R^m$ ($E\otimes_\Q\R\cong\prod_\tau\C$ and $P_\tau$ is invertible). By (b), $\Lambda=e_g(L_g)$ is a lattice of rank $m$ with shortest
non-zero vector of length $\lambda_1(g)$. Let $\tilde\varepsilon$ be the isometry $(a_\tau)\mapsto(\diag(\varepsilon)a_\tau)$. For $w,y\in E^n$, by (c)
and $\tr_{E/\Q}=2\Re\sum_{\tau\in\Phi}\tau$,
\[
\bigl(\tilde\varepsilon e_g(w),e_g(y)\bigr)=\Re\sum_\tau\tau(w^{\mathsf H}Jy)=\tfrac12\tr_{E/\Q}(w^{\mathsf H}Jy).
\]
The $\Q$-bilinear form $(w,y)\mapsto\frac12\tr_{E/\Q}(w^{\mathsf H}Jy)$ on $E^n$ is non-degenerate, so a $\Z$-basis of $L_g$ has a dual basis
$w_1,\dots,w_m\in E^n$ for it; then $\tilde\varepsilon e_g(w_i)$ is the dual basis of $\Lambda$, and $\Lambda^*=\tilde\varepsilon e_g(L')$ with
$L'=\{w\in E^n:\frac12\tr_{E/\Q}(w^{\mathsf H}JL_g)\subset\Z\}$. Let $0\ne w\in L'$ and $y\in L_g$. Since $L_g$ is an $\cO_E$-module,
$\tr_{E/\Q}\bigl(\tfrac12w^{\mathsf H}Jy\cdot\cO_E\bigr)\subset\Z$, so $\tfrac{N_E}2w^{\mathsf H}Jy\in\cO_E$ by (a). By (b), $\tfrac{N_E}2w\in L_g$, and hence
$\|\tilde\varepsilon e_g(w)\|=\frac2{N_E}\|\tfrac{N_E}2w\|_g\ge\frac2{N_E}\lambda_1(g)$. \Cref{p3:gf:geomnum} applies with $\rho=2\lambda_1(g)/N_E$: the
vectors of $L_g$ with $\|y\|_g\le3m(m+1)/(4\rho)=\frac34fn(2fn+1)N_E/\lambda_1(g)\le\frac94(fn)^2N_E/\lambda_1(g)$ span $\R^m$ over $\R$. They
span $E^n$ over $E$: otherwise they would lie in a hyperplane $\sum_ic_iv_i=0$ ($0\ne c\in E^n$), and then, for any fixed $\tau$, their
images under $e_g$ would lie in the proper real subspace $\{(a_\sigma)_\sigma:\sum_i\tau(c_i)(P_\tau a_\tau)_i=0\}$ of $\R^m$. Choose an $E$-basis
among them.
\end{proof}

\begin{proof}[Proof of \cref{p3:lem:shortbasis}]
\emph{Short basis.} Apply \cref{p3:gf:latticegen} to $V=I_n$ ($x=1$) and the point $(1,g)$: then $L_{(1,g)}=g\Ohat^n\cap E^n=L$ and
$\|y\|_{(1,g)}^2=\sum_\tau\|\tau(y)\|^2$. By (d), $\lambda_1\ge1$, so (e) gives an $E$-basis $Y=(y_1,\dots,y_n)$ of vectors of $L$ with
$|\tau(Y_{ij})|\le\|y_j\|_{(1,g)}\le C_E$; the columns of $g^{-1}Y$ lie in $\Ohat^n$.

\emph{The matrix $X$.} Apply \cref{p3:gf:latticegen} and \cref{p3:gf:geomnum} to $I_1$ and the point $1$: $L=\cO_E$, $m=2f$, $\lambda_1\ge\sqrt f$, so every
point of $\prod_\tau\C$ is within $\frac{2f(2f+1)N_E}{8\sqrt f}\le f^2N_E$ of some $(\tau(b))_\tau$, $b\in\cO_E$. Given $a\in\Af$, choose $e\in E$ with
$a-e\in\Ohat$ (Chinese remainder theorem) and $b\in\cO_E$ with $|\tau(e-b)|\le f^2N_E$ for all $\tau$; then $a-(e-b)\in\Ohat$. Doing this
entry by entry for $(g^{-1}Y)^{-1}\in\GL_n(\Af)$ gives $X$ with $X\equiv(g^{-1}Y)^{-1}$ modulo $M_n(\Ohat)$ and $|\tau(X_{ij})|\le f^2N_E\le4f^2N_E$.

\emph{Integrality and size.} Put $A=g^{-1}Y\in M_n(\Ohat)$. Then $AX=1+A(X-A^{-1})\in M_n(\Ohat)$, i.e.\ the columns of $YX$ lie in $g\Ohat^n\cap E^n=L$.
The entries of $Y^{\mathsf H}Y$ and of $Y^{\mathsf H}(YX)$ are Hermitian products of vectors of $L$, hence lie in $\cO_E$ by \cref{p3:gf:latticegen}(b)
($J=1$). For every $\tau$, $|\tau((Y^{\mathsf H}Y)_{ik})|\le nC_E^2\le C_E^3$, and $|\tau((Y^{\mathsf H}YX)_{ij})|\le n\cdot nC_E^2\cdot4f^2N_E=4N_E(fn)^2C_E^2\le C_E^3$.

\emph{Injectivity.} Let $g,g'\in G_f$ with choices $(Y,X)$ and $(Y',X')$ as above, and suppose $Y^{\mathsf H}Y=Y'^{\mathsf H}Y'=:H$ and $HX=HX'$.
Then $X=X'$ ($H$ is invertible). Put $\gamma=Y'Y^{-1}\in\GL_n(E)$; then $\gamma^{\mathsf H}\gamma=Y^{-\mathsf H}HY^{-1}=1$, so $\gamma\in\U(1_n)(E^+)=\Gamma$.
With $A=g^{-1}Y$, $A'=g'^{-1}Y'$ put $k=g'^{-1}\gamma g=A'A^{-1}\in G_f$. Now $A'A^{-1}=A'(A^{-1}-X)+A'X'$; the first term is integral because
$A'$ and $A^{-1}-X$ are, and the second because the columns of $Y'X'$ lie in $g'\Ohat^n$. So $k$ is integral, and so is $k^{-1}=k^{\mathsf H}$;
hence $k\in K_0$ and $g'=\gamma gk^{-1}\in\Gamma gK_0$.
\end{proof}
 
\begin{lemma}[\CombinatoricsTag{COMB}\enspace A crude bound for the number of classes]\label{p3:lem:classbound}
Let $n\le 2n_m$, let $G\ge1$ be an integer and let $K\subset G_f$ (rank $n$) contain the principal congruence subgroup
$K(G)=\{k\in K_0:k\equiv1\bmod G\}$. Then $\#\mathcal C(K)\le\exp\bigl(x^{29}(1+\log G)\bigr)$ for all sufficiently large $x$.
\end{lemma}

\begin{proof}
Let $f=\#\Phi$ and $R=2n_m$. (i) The map $\Gamma\backslash G_f/(K\cap K_0)\to\Gamma\backslash G_f/K$ is onto and each class of $K_0$ is the
union of at most $[K_0:K\cap K_0]$ classes of $K\cap K_0$, so $\#\mathcal C(K)\le\#\mathcal C(K_0)\cdot[K_0:K\cap K_0]$.
(ii) $[K_0:K\cap K_0]\le[K_0:K(G)]\le\#\GL_n(\cO_E/G)\le N(G\cO_E)^{n^2}=G^{2fn^2}\le G^{2fR^2}$.
(iii) By \cref{p3:lem:shortbasis} a class of $K_0$ is determined by two $n\times n$ matrices over $\cO_E$ whose entries have all $2f$ conjugates bounded by
$c=C_E^3$. Embed $\cO_E$ in $\R^{2f}$ by $a\mapsto(\Re\tau(a),\Im\tau(a))_{\tau\in\Phi}$; this is injective, and an entry with all conjugates
bounded by $c$ lies in the box $[-c,c]^{2f}$. For $0\ne a\in\cO_E$ we have $\prod_{\tau\in\Phi}|\tau(a)|^2=|N_{E/\Q}(a)|\ge1$, so $|\tau(a)|\ge1$ for
some $\tau$ and the sup norm of the image of $a$ is at least $1/\sqrt2$. Hence the open sup-norm cubes of side $1/\sqrt2$ centred at the
points of $\cO_E$ are pairwise disjoint; those centred in $[-c,c]^{2f}$ lie in $[-c-\frac1{2\sqrt2},c+\frac1{2\sqrt2}]^{2f}$, so there are at most
$\bigl((2c+\frac1{\sqrt2})\sqrt2\bigr)^{2f}=(1+2\sqrt2\,c)^{2f}$ of them. So $\#\mathcal C(K_0)\le(1+2\sqrt2\,c)^{4fn^2}$.
(iv) By Part~II, Lemma~\xref{lem:data-basic}(g), (i), $f\le q_1\le x^{12}$, $N_E=q_1d\le x^{13}$, and $R=2n_m\le24r\sqrt x\le72x^{11/2}$
($r\le3x^5$ by (R2)). So $fR^2\le5184\,x^{23}$, $C_E=6N_E(fn)^2\le6\cdot72^2x^{48}\le x^{49}$ and $\log(1+2\sqrt2\,C_E^3)\le148\log x$; hence
both $4fR^2\log(1+2\sqrt2\,C_E^3)$ and $2fR^2$ are $\le x^{29}$ for large $x$. Combining (i)--(iii),
$\#\mathcal C(K)\le\exp(x^{29})\cdot G^{x^{29}}=\exp\bigl(x^{29}(1+\log G)\bigr)$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\NumberTag{ALG}]\label{p3:cor:classbound30}
Let $n\le2n_m$ and let $K\subset G_f$ (rank $n$) contain the principal congruence subgroup of level $\pi_M\pi_N$ (or of level $MN$). Then
$\#\mathcal C(K)\le\exp(x^{30})$ for all sufficiently large $x$.
\end{corollary}

\begin{proof}
$K$ contains $K(MN)$. By Part~II, condition (L1), $\log M\le22\log b$, and by Part~II, Lemma~\xref{lem:data-basic}(j) (which combines (L3)
with (d)), $\log N\le25m\log b$. Since $m\ge\sqrt x\ge22$ by (R1), $22+25m\le26m$, so $\log(MN)\le26m\log b\le52\sqrt x\,x^{1/100}$
($m\le2\sqrt x$ by (R1), $\log b\le x^{1/100}$ by (S2)). Then $x^{29}(1+\log MN)\le x^{30}$ for large $x$, and \cref{p3:lem:classbound} applies.
\end{proof}

\subsection{Forms of discrete-series type}

For a Harish-Chandra parameter $\lambda=(\lambda_\tau)_\tau$ of $G_\infty=\prod_\tau\U(\diag\varepsilon)$ (at each $\tau$ an injective
vector $\lambda_\tau\in(\frac{n-1}2+\Z)^n$, its entries attached to the frame vectors as in \cref{p3:rem:signsbyindex}), let
$\pi_{\lambda_\tau}$ be the discrete series of $\U(p,q)$ with Harish-Chandra parameter $\lambda_\tau$, $\Lambda_\tau=\lambda_\tau+\rho-2\rho_c$
its lowest $K_\infty$-type, $v_{\Lambda_\tau}$ a unit highest weight vector of the lowest $K_\infty$-type (for the compact positive roots of
$\lambda_\tau$), and $c_{\lambda_\tau}$ its \emph{normalised lowest-$K$-type coefficient}, \emph{defined} as the matrix coefficient
\[
c_{\lambda_\tau}(g)=\langle v_{\Lambda_\tau},\pi_{\lambda_\tau}(g)v_{\Lambda_\tau}\rangle\qquad(\text{so }c_{\lambda_\tau}(1)=1);
\]
it does not depend on the choice of $v_{\Lambda_\tau}$ (the line is unique, \cref{p3:prop:dsfacts}(a)). Flensted-Jensen's explicit formula for it
\cite[Prop.~7.4, p.~295; Thm.~7.10, p.~300]{FlenstedJensen1980} (\cref{p3:gf:fj}, proved in \cref{p3:gf:fjv:subsec}) is used only for the analytic bounds of \cref{p3:prop:dsanalytic}(a),(d) and \cref{p3:prop:dsfacts}(d), through \cref{p3:gf:fj}. Finally $d_{\lambda_\tau}=(\int_{\U(p,q)}|c_{\lambda_\tau}|^2)^{-1}$ is its formal
degree (for the Haar measures of \cref{p3:def:measures}).

\begin{definition}[Type kernel, forms of type $e$]\label{p3:def:typeform}
The \emph{type kernel} of $\lambda$ is $e_\lambda(x)=\prod_\tau d_{\lambda_\tau}\overline{c_{\lambda_\tau}(x_\tau)}$, $x\in G_\infty$.
Let $V=(J,x)$ be a space and $e$ a function on $G_\infty$. A \emph{form of type $e$} on $V$ is a function $F\colon G\to\C$ that is
\begin{enumerate}[label=(\roman*)]
\item continuous, left invariant under $\Gamma_V$, and right invariant under some open subgroup of $G_f$;
\item bounded;
\item fixed by right convolution with $e$ over $G_\infty$, $F(g)=\int_{G_\infty}e(y)F(gy)\,dy$, whenever $e\in L^1(G_\infty)$.
\end{enumerate}
The Petersson product of two such forms is $\langle F,F'\rangle=\int_{\Gamma_V\backslash G}\overline{F(g)}F'(g)\,dg$; the measure on
$\Gamma_V\backslash G$ is fixed in \cref{p3:def:measures}. For a subgroup $K\subset G_f$ we write $\cA_\lambda(V,K)$ for the forms of
type $e_\lambda$ that are right invariant under $K$.
\end{definition}

Condition (iii) is vacuous when $e$ is not integrable; we shall only use integrable $e_\lambda$ (all our parameters have the large gap of
\cref{p3:prop:dsfacts}, which implies integrability). The definition is the one of the formalisation; it differs in appearance from the
usual one (smooth, $K_\infty$-finite, $\mathfrak Z$-finite, of moderate growth). The two agree on what matters:

\begin{proposition}[\NumberTag{AUT}\enspace = \cref{p3:prop:cuspidal}]\label{p3:prop:typeiscusp}
Let $V$ be one of $Y_0,W_1,\dots,W_m$ (or any space for whose signs $\lambda$ has the large gap of \cref{p3:prop:dsfacts}) and $K$
open. Then $\cA_\lambda(V,K)$ is finite dimensional; it consists of cusp forms, which are rapidly decreasing; and it is exactly the
space of highest weight vectors of weight $\Lambda$ ($\Lambda$ the lowest $K_\infty$-type) in the $\pi_\lambda$-isotypic part of
$L^2_{\mathrm{cusp}}(\Gamma_V\backslash G)^K$. In particular $\langle\cdot,\cdot\rangle$ makes $\cA_\lambda(V,K)$ a finite-dimensional
Hilbert space.
\end{proposition}

The proof (Wallach's theorem for the
cuspidality, and for boundedness, rapid decay and finite dimension the argument of the formalisation,
\cref{p3:gf:siegel:decay,p3:gf:siegel:fin,p3:gf:siegel:Ltwo}) is in \cref{p3:sec:found}.

\subsection{The target space}

\begin{definition}[$\cA_\varsigma(V)$, the target $V$, $D$]\label{p3:def:V}
For a rank-$r$ space $V$ with signs for which $\varsigma$ has the large gap (this holds for $Y_0$ and every $W_j$,
\cref{p3:rem:signsbyindex}) put $\cA_\varsigma(V)=\cA_\varsigma(V,\Kpr)$, with the action of $\GG$ of \cref{p3:def:G}. The \emph{target
space} is
\[
V:=e_0\,\cA_\varsigma(Y_0)\subset\cA_\varsigma(Y_0),\qquad D:=\dim_\C V .
\]
More generally $e_0\cA_\varsigma(V)$ is called the space of \emph{good forms} on $V$.
\end{definition}

So $V$ consists of the cusp forms on $\U(Y_0)$ of level $\Kpr$ whose archimedean components are the highest weight vectors of the lowest $K_\infty$-type of the
discrete series with parameter $\varsigma$ (at every $\tau$), and whose $\GG$-isotypic components (under the principal level) lie in the
good Deligne--Lusztig series. There is no level at $N$ and none at twisting places on $Y_0$. $V$ is $\GG$-stable and the action is
unitary (\cref{p3:lem:e0}). That $D\ge1$ is a conclusion of Theorem~B (Part~V); Part~VI does not need it ($D=0$ is a trivial case of Theorem~C).

\subsection{Algebraic forms on definite groups}

\begin{definition}[Algebraic forms]\label{p3:def:algform}
Let $X=I_n$ be a standard definite space. A \emph{weight} $\lambda$ is a family, over $\tau\in\Phi$, of dominant weights of $\GL_n$, given
by column numbers $\kappa_\tau(i)\ge0$ for the heights $1\le i<n$ and a determinant exponent $e_\tau\in\Z$. Let $W_{\lambda_\tau}$ be the
module of $\GL_n$ of this weight realised as the span of products of minors of an $n\times N$ matrix $y$ (one $i\times i$ minor for each column of
height $i$, taken in the leading $i$ columns and in the rows prescribed by a filling of that column; $\GL_n$ acts through the rows, $y\mapsto gy$),
times $\det^{e_\tau}$: up to the transposition $y\mapsto y^{\mathsf T}$, Green's bideterminant module $D_\lambda$, the \emph{dual} Weyl (Schur) module, isomorphic over $\Q$ to the Weyl module
\cite[(4.4), p.~54]{Green1980}. Its standard $\Z$-basis $(b_\iota)$ is the basis of standard bideterminants (times $\det^{e_\tau}$), a $\Z$-basis of the
$\Z$-form $D_{\lambda,\Z}$ \cite[(4.5a), p.~55; (4.7c), p.~60]{Green1980}. The \emph{functions} $b_\iota$ span $D_{\lambda,\Z}$; the integral \emph{vectors} of $W_{\lambda_\tau}$ used below are the dual lattice (see the convention for the action). \emph{Convention for the action.} Vectors of $W_{\lambda_\tau}$ are coordinate vectors $\xi\in\C^{I_\lambda}$, and
$\rho_{\lambda_\tau}(A)=\det(A)^{e_\tau}S(A)$ with the Schur matrix $S(A)$ whose row $\iota$ holds the coordinates of $b_\iota(Ay)$ in the basis $(b_{\iota'}(y))$;
thus $S(A)$ is the transpose of the matrix of $f(y)\mapsto f(Ay)$, $S(AB)=S(A)S(B)$, and for one row of length $a$, $S(A)=(\mathrm{Sym}^a(A^{\mathsf T}))^{\mathsf T}$.
In this convention the integral coordinate vectors $\Z^{I_\lambda}$ are the dual lattice $\Hom(D_{\lambda,\Z},\Z)$ of the lattice spanned by the functions $b_\iota$.
We use the Gram matrix $G_\lambda$ \emph{defined} as the (integral) matrix of coefficients of the reproducing kernel,
$f(y^{\mathsf T}x)=\sum_{\iota,\iota'}(G_\lambda)_{\iota\iota'}b_\iota(x)b_{\iota'}(y)$ for $x,y\in M_n(\C)$, where here $b_\iota$ denotes the standard product
of minors \emph{without} the factor $\det^{e_\tau}$ and $f(z)=\prod_{1\le h<n}\det(z_{[h],[h]})^{\kappa_\tau(h)}$ is the product of the leading principal
minors of the weight ($[h]=\{1,\dots,h\}$); the form is $\langle\xi,\eta\rangle=\xi^{\mathsf H}G_\lambda\eta$, conjugate-linear in the first variable. (The
formalisation also identifies it with the form induced by an embedding of $W_\lambda$ in a tensor power in which the basis tensors are orthonormal;
only the kernel identity is used here.) \emph{Properties of $G_\lambda$.} For $x,y\in M_n(\C)$ and $1\le h<n$, Cauchy--Binet gives
$\det((y^{\mathsf T}x)_{[h],[h]})=\sum_S\det(y_{S,[h]})\det(x_{S,[h]})$ over the increasing $h$-tuples $S$ of rows; multiplying over the columns of the
weight, $f(y^{\mathsf T}x)=\sum_ib_i(x)b_i(y)$, the sum over all fillings $i$ with strictly increasing columns, $b_i$ the corresponding product of minors.
Each $b_i$ is a $\Z$-combination $b_i=\sum_\iota c_{i\iota}b_\iota$ with $c_i\in\Z^{I_\lambda}$ \cite[(4.5a), p.~55; (4.7c), p.~60]{Green1980}, and $c_i$ is the
unit vector $e_\iota$ if $i=\iota$ is standard. As the functions $b_\iota(x)b_{\iota'}(y)$ are linearly independent, $G_\lambda=\sum_ic_ic_i^{\mathsf T}$; so
$G_\lambda$ is integral, symmetric and $\ge1$ (the standard fillings contribute the identity), hence positive definite. Its invariance under the conjugate
action of $\U(n)$ below, and $\langle v^+,v^+\rangle=1$ for the highest weight vector $v^+=\mathrm{ev}_1$, are proved in the proof of
\cref{p3:lem:definitelift} (paragraphs ``Products of minors'' and ``The representations $\rho_\lambda$'', which use only this definition).
\emph{Picture.} Equivalently, $W_{\lambda_\tau}=\Hom(D_\lambda\otimes\C,\C)$ (the Weyl module), with coordinates in the dual basis of $(b_\iota)$; the evaluation
$\mathrm{ev}_y$ at $y$ has coordinates $(b_\iota(y))_\iota$, and $\rho_{\lambda_\tau}(A)\mathrm{ev}_y=\det(A)^{e_\tau}\mathrm{ev}_{Ay}$. Finally $W_\lambda=\bigotimes_\tau W_{\lambda_\tau}$. The group
$\U(1_n)(E)$ acts on $W_\lambda$ by $\rho_\lambda(\gamma)=\bigotimes_\tau\rho_{\lambda_\tau}(\overline{\tau(\gamma)})$, i.e.\ through the
\emph{conjugate} (= inverse transpose) of $\tau(\gamma)$ at each $\tau$.
For an open $K\subset G_f$ and a character $\chi$ of $K$ (trivial unless said otherwise), $M_\lambda(X,K,\chi)$ is the space of
$\varphi\colon G_f\to W_\lambda$ with $\varphi(\gamma gk)=\chi(k)\rho_\lambda(\gamma)\varphi(g)$ for $\gamma\in\Gamma=\U(1_n)(E^+)$, $k\in K$.
Inner product:
\[
\langle\varphi,\varphi'\rangle=\sum_{c\in\Gamma\backslash G_f/K}\frac{\varphi(g_c)^{\mathsf H}G_\lambda\varphi'(g_c)}{\#(\Gamma\cap g_cKg_c^{-1})},
\]
independent of the representatives $g_c$ because $G_\lambda$ is $\rho_\lambda(\Gamma)$-invariant and $|\chi|=1$.
\end{definition}

These are algebraic modular forms in the sense of Gross \cite[\S4, (4.2), p.~69; inner product (6.2), p.~71]{Gross1999} (there with coefficients in a representation over $\Q$ and $\chi$ trivial); the class set $\Gamma\backslash G_f/K$ is finite
(\cref{p3:prop:reduction}). For $K\subset\Kpr$ the stabilisers are trivial (\cref{p3:lem:neatlevel}) and the inner product is the plain
sum over classes.

\begin{lemma}[\NumberTag{ABS}\enspace Type-$e_\lambda$ forms on a definite group]\label{p3:lem:defalg}
Let $X=I_n$, let $\lambda$ be a weight, $\rho_\lambda$ the (conjugate-action) representation of $G_\infty$ on $W_\lambda$ of
\cref{p3:def:algform}, unitary for $\langle\,,\rangle_{G_\lambda}$, and $\lambda'=\lambda+\rho$ (at each $\tau$). The representation
$\pi_{\lambda'}$ of the compact group $G_\infty$ with Harish-Chandra parameter $\lambda'$ is the polynomial Weyl-module representation of
highest weight $\lambda$, i.e.\ the contragredient of $\rho_\lambda$; with the conventions of \cref{p3:prop:dsfacts} its type kernel is
$e_{\lambda'}(z)=d\,\langle v^+,\rho_\lambda(z)v^+\rangle_{G_\lambda}$ (no complex conjugation). Here $v^+\in W_\lambda$ is the highest weight
vector and $d=\dim W_\lambda$. Then
\[
\varphi\mapsto\varphi^\natural,\quad \varphi^\natural(x,g)=\langle v^+,\rho_\lambda(x^{-1})\varphi(g)\rangle_{G_\lambda},
\qquad
F\mapsto F^\flat,\quad F^\flat(g)=d\int_{G_\infty}F(x,g)\rho_\lambda(x)v^+\,dx
\]
($dx$ the Haar probability measure of the compact group $G_\infty$) are mutually inverse linear bijections between $M_\lambda(X,K,\chi)$ and the
forms of type $e_{\lambda'}$ of level $K$ and character $\chi$ on $X$. They commute with right translation by $G_f$ (hence respect levels,
characters and Hecke operators). \emph{Normalisations.} The Gram form $\langle\,,\rangle_{G_\lambda}$ is the one of \cref{p3:def:algform} (the Gram matrix of the coordinate basis,
characterised by its reproducing kernel, the product of leading minors); the highest weight vector $v^+=\mathrm{ev}_1$ satisfies
$\langle v^+,v^+\rangle_{G_\lambda}=1$ (see \cref{p3:def:algform}). With this form, with the measures
of \cref{p3:def:measures} ($\vol(K_0)=1$, $G_\infty$ of mass one, counting measure on $\Gamma$), and for $K\subset K_0$ open and $\chi$ with
values of finite order,
\[
\langle\varphi^\natural,\psi^\natural\rangle_{\mathrm{Pet}}=\frac{1}{[K_0:K]\,d}\,\langle\varphi,\psi\rangle,\qquad\text{i.e.}\quad
c_{d,K}=\bigl([K_0:K]\,d\bigr)^{-1},\quad d=\dim W_\lambda,
\]
where $\langle\varphi,\psi\rangle$ is the class sum of \cref{p3:def:algform} (with the weights $1/\#(\Gamma\cap g_cKg_c^{-1})$).
\end{lemma}

\begin{proof}
All inner products are conjugate-linear in the first variable. $G_\infty$ is compact, so every continuous function on it is integrable
and (iii) of \cref{p3:def:typeform} applies. Schur orthogonality for the irreducible unitary $\rho=\rho_\lambda$ of dimension $d$ and the
probability measure reads $\int\langle\rho(z)b,a\rangle\langle c,\rho(z)e\rangle\,dz=d^{-1}\langle b,e\rangle\langle c,a\rangle$.
(a) Put $w=\rho(x^{-1})u$, $u=\varphi(g)$. Then $\varphi^\natural(xz,g)=\langle\rho(z)v^+,w\rangle$ and
\[
\int e_{\lambda'}(z)\varphi^\natural(xz,g)\,dz=d\int\overline{\langle\rho(z)v^+,v^+\rangle}\;\overline{\langle w,\rho(z)v^+\rangle}\,dz
=d\,\overline{d^{-1}\langle v^+,v^+\rangle\langle w,v^+\rangle}=\langle v^+,w\rangle=\varphi^\natural(x,g),
\]
so $\varphi^\natural$ is fixed by $e_{\lambda'}$; it is continuous, left $\Gamma$-invariant (because $\varphi(\gamma g)=\rho_\lambda(\gamma)\varphi(g)$
and $\gamma$ acts on $x$ through the same $\rho_\lambda$), has the level of $\varphi$, and is bounded. (With the conjugated kernel
$d\,\overline{\langle v^+,\rho(z)v^+\rangle}$ the same computation gives $0$ unless $\rho\cong\bar\rho$; this is why the convention matters.) The
functions $x\mapsto\langle a,\rho(x^{-1})u\rangle$ transform under right translation like $a\mapsto\rho(z)a$ composed with complex conjugation,
i.e.\ by the contragredient of $\rho$: this identifies $\pi_{\lambda'}$ as stated.
(b) $F^\flat$ is a $W_\lambda$-valued function with $F^\flat(\gamma g)=\rho_\lambda(\gamma)F^\flat(g)$ (translate $x$ by
the archimedean component of $\gamma$), of the level of $F$. (c) $(\varphi^\natural)^\flat=\varphi$ by Schur orthogonality
($d\int\langle\rho(x)v^+,u\rangle\rho(x)v^+dx=u$, Schur orthogonality with $b=e=v^+$), and $(F^\flat)^\natural=F*e_{\lambda'}=F$. Equivariance under $G_f$ is clear;
the inner product formula follows by writing $\int_{\Gamma\backslash G}$ as a class sum: for $F$ left $\Gamma$-invariant and right $K$-invariant,
$\int_{\Gamma\backslash G}F=[K_0:K]^{-1}\sum_c\#(\Gamma\cap g_cKg_c^{-1})^{-1}\int_{G_\infty}F(x,g_c)\,dx$ (since $\vol(K)=[K_0:K]^{-1}$), and by
Schur orthogonality $\int_{G_\infty}\overline{\langle v^+,\rho(x^{-1})u\rangle}\langle v^+,\rho(x^{-1})u'\rangle dx=d^{-1}\langle u,u'\rangle\langle v^+,v^+\rangle
=d^{-1}\langle u,u'\rangle$; the character $\chi$ drops out of each class term because $|\chi|=1$.
\end{proof}

\begin{remark}
The relation $\lambda'=\lambda+\rho$ between the column numbers of $\lambda$ and the Harish-Chandra parameter is the formalisation's
(its doubled parameter is $2\mu_p+N-1-2p$ at position $p$, $\mu$ the highest weight), and its type kernel on a definite group is
$z\mapsto d\langle v^+,\rho(z)v^+\rangle$ with a Gram form conjugate-linear in the first variable, as above. In this Part the lemma is used for
$X=Y_m$ (\cref{p3:def:Theta}) and for $X=W_m$ (\cref{p3:sec:transfer}).
\end{remark}

\subsection{The source}

\begin{definition}[Source forms]\label{p3:def:S}
\begin{enumerate}[label=(\alph*)]
\item The \emph{source weight} $\lamS$ on $X_0=I_k$: at $\tau\in\Phia$, $a$ columns of height $1$ (highest weight $(a,0,\dots,0)$, the
 representation $\mathrm{Sym}^a$ of the standard representation, read through the conjugate action); at $\tau\notin\Phia$ the trivial
 weight; determinant exponent $0$ everywhere.
\item $\Sz:=M_{\lamS}(X_0,\Ksrc)$, with $\Ksrc$ the source level (\cref{p3:def:levels}).
\item For each place $w\mid\pi_N$ fix $z_w\in\U(1)(\Af)$, a scalar idele that is $1$ outside $\{w,\bar w\}$, a unit at $w$ whose reduction
 generates $\mathbb F_w^\times$ (so of order $N-1$ modulo $w$), with $z_w\bar z_w=1$. It acts on $\Sz$ by right translation $R(z_w)$
 (the scalar matrix $z_w\cdot1_k$ is central in $G_f$).
\item The \emph{ramified source forms}: $S:=\bigcap_{w\mid\pi_N}\ker\bigl(\sum_{i=0}^{N-2}R(z_w)^i\bigr)\subset\Sz$.
\end{enumerate}
\end{definition}

The formalisation's weight on $X_0$ also lists a column count at height $k$; columns of height equal to the rank do not enter the Weyl module
(heights are $<n$), so this count is invisible on $X_0$ and $\lamS$ is as stated.

\begin{lemma}[\NumberTag{LIN}]\label{p3:lem:ramified}
$R(z_w)^{N-1}=1$ on $\Sz$, the operators $R(z_w)$ commute, and $S=\mathrm{image}\bigl(\prod_{w\mid\pi_N}(1-R(z_w))\bigr)$. Equivalently,
$S$ is the sum of the eigenspaces of $(R(z_w))_{w\mid\pi_N}$ on which every $R(z_w)$ acts by an eigenvalue $\ne1$.
\end{lemma}

\begin{proof}
The scalar matrix $z_w^{i}1_k$ lies in $\Ksrc$ iff its last row $(0,\dots,0,z_w^i)$ is $\equiv(0,\dots,0,1)$ modulo the places dividing
$\pi_N$, i.e.\ iff $z_w^i\equiv1\bmod w$ (at the other places it is $1$), i.e.\ iff $(N-1)\mid i$; it is also $\equiv1$ at the chosen places.
Since $z_w$ is central, $R(z_w)^{N-1}=R(z_w^{N-1})=1$ on $\Ksrc$-invariant functions. The $R(z_w)$ commute and are diagonalisable with
eigenvalues $(N-1)$-th roots of unity; on the eigenspace with eigenvalues $(\zeta_w)_w$, $\sum_{i<N-1}R(z_w)^i$ is $N-1$ or $0$ according
as $\zeta_w=1$ or not, and $\prod_w(1-R(z_w))$ is $\prod_w(1-\zeta_w)$. Both descriptions give the sum of the eigenspaces with all
$\zeta_w\ne1$.
\end{proof}

In words: $S$ consists of the source forms whose central character at every place $w\mid\pi_N$ is ramified (non-trivial on
$\cO_w^\times$, through $\mathbb F_w^\times$). The places $w\mid\pi_N$ are $f$ places of degree one above $N$, none conjugate to another
(\cref{p3:lem:chosen}).

\subsection{Integrality at \texorpdfstring{$\iota$}{iota}}

Let $\ell$ be a prime and $\iota\colon\C\xrightarrow{\sim}\overline{\Q}_\ell$; we also write $\iota\colon\C\to\C_\ell$ and
$\cO_\iota=\{z\in\C:|\iota(z)|_\ell\le1\}$. For $\tau\in\Phi$ the map $E\to\C_\ell$, $x\mapsto\iota(\tau(\bar x))$, factors through the
completion $E_{w(\tau,\iota)}$ at a place above $\ell$; through it, $g\in G_f$ acts on $W_\lambda\otimes\C_\ell$ by
$g\mapsto\bigotimes_\tau\rho_{\lambda_\tau}(\iota\tau(\overline{g_{w(\tau,\iota)}}))$ (the $\ell$-adic avatar of the archimedean action).

\begin{definition}[Integral forms]\label{p3:def:integral}
An algebraic form $\varphi\in M_\lambda(X,K,\chi)$ is \emph{integral at $\iota$} if for every $g\in G_f$ the vector
$g^{-1}\cdot\iota(\varphi(g))\in W_\lambda\otimes\C_\ell$ has all its coordinates in the standard basis in $\cO_{\C_\ell}$. We write
$M_\lambda(X,K,\chi)^{\mathrm{int}}(\iota)$ for these forms. $\Sint$ is the set of $\varphi\in S$ that are integral at every $\iota$ (all
$\ell$, all $\iota$).
\end{definition}

The condition does not depend on the choice of $g$ in $\Gamma g$: for $\gamma\in\Gamma$,
$(\gamma g)^{-1}\iota(\varphi(\gamma g))=g^{-1}\gamma^{-1}\iota(\rho_\lambda(\gamma)\varphi(g))=g^{-1}\iota(\varphi(g))$, since $\gamma$
acts through the same embedding on both sides. This is the $\ell$-adic avatar of an algebraic modular form in the sense of Gross, with
coefficients in $\cO_{\C_\ell}$.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}]\label{p3:lem:integral}
Let $X=I_n$ with $n\le2n_m$.
(a) $M_\lambda(X,K,\chi)^{\mathrm{int}}(\iota)$ is an $\cO_\iota$-submodule. (b) If $K\subset\Kpr$ (so all stabilisers are trivial,
\cref{p3:lem:neatlevel}), then $\iota\langle\varphi,\varphi'\rangle\in\cO_{\C_\ell}$ for $\varphi$ integral at $\bar\iota:=\iota\circ c$ and $\varphi'$
integral at $\iota$. (c) For an arbitrary open $K\subset K_0$ and $\varphi,\varphi'$ as in (b), every class term
$\iota\bigl(\varphi(g_c)^{\mathsf H}G_\lambda\varphi'(g_c)\bigr)/\#\Gamma_c$, $\Gamma_c=\Gamma\cap g_cKg_c^{-1}$, becomes integral after multiplication
by $\#\Gamma_c$, and $\#\Gamma_c$ divides $\prod_{w\text{ chosen}}\#\GL_n(\mathbb F_w)$. Hence
$\prod_{w\text{ chosen}}\#\GL_n(\mathbb F_w)\cdot\iota\langle\varphi,\varphi'\rangle\in\cO_{\C_\ell}$. (d) If $k\in G_f$ has $k$ and $k^{-1}$ integral at
the places above $\ell$, right translation by $k$ preserves integrality at $\iota$.
\end{lemma}

\begin{proof}
(a) The coordinates of $g^{-1}\iota(\varphi(g))$ are $\C_\ell$-linear in $\varphi$, and $\cO_{\C_\ell}$ is a ring.
(b) The Gram matrix $G_\lambda$ is integral and satisfies $\rho_\lambda(h)^{\mathsf H}G_\lambda\rho_\lambda(h)=G_\lambda$ for unitary $h$, an
algebraic identity in the entries of $h$ that therefore also holds for the $\ell$-adic action of $g\in G_f$ (with the conjugation of $E$
transported by $\iota$ and $\bar\iota$). Hence $\iota\bigl(\varphi(g)^{\mathsf H}G_\lambda\varphi'(g)\bigr)
=(g^{-1}\bar\iota\varphi(g))^{\mathsf T}G_\lambda(g^{-1}\iota\varphi'(g))$, a sum of products of integral numbers. Sum over classes.
(c) The computation of (b) shows that $\iota(\varphi(g_c)^{\mathsf H}G_\lambda\varphi'(g_c))$ is integral. By \cref{p3:lem:neatlevel},
$\Gamma_c\cap g_c\Kpr g_c^{-1}=1$, so $\gamma\mapsto g_c^{-1}\gamma g_c$ embeds $\Gamma_c$ into $K_0/(K_0\cap\Kpr)\cong\prod_w\GL_n(\mathbb F_w)$
(\cref{p3:lem:chosen}); by Lagrange $\#\Gamma_c$ divides the order of that group, and multiplying each term $(\cdot)/\#\Gamma_c$ by this order gives an
integral number. (d) $g^{-1}\cdot\iota\bigl((R(k)\varphi)(g)\bigr)=g^{-1}\cdot\iota(\varphi(gk))=k\cdot\bigl((gk)^{-1}\cdot\iota(\varphi(gk))\bigr)$; so the vector tested
at $g$ for $R(k)\varphi$ is $k$ applied to the vector tested at $gk$ for $\varphi$. The $\ell$-adic action of $k$ on $W_\lambda\otimes\C_\ell$ is given, in the standard basis, by
polynomials with integer coefficients in the entries of the $\ell$-adic components of $k$ times a power of their determinant, which is an
$\ell$-adic unit; so it preserves integral vectors.
\end{proof}

\subsection{Conjugate norms}

\begin{definition}[Conjugate norms]\label{p3:def:normsigma}
For $\varphi\in M_\lambda(X,K,\chi)$ and $\sigma\in\Aut(\C)$,
\[
\|\varphi\|_\sigma^2=\sum_{c\in\Gamma\backslash G_f/K}\frac{\sigma(\varphi(g_c))^{\mathsf H}G_\lambda\,\sigma(\varphi(g_c))}{\#(\Gamma\cap g_cKg_c^{-1})},
\]
$\sigma$ applied to the coordinates of $\varphi(g_c)$ in the standard basis. For $\sigma=\mathrm{id}$ this is $\langle\varphi,\varphi\rangle$.
\end{definition}

\begin{remark}\label{p3:rem:normsigma}
$\|\cdot\|_\sigma$ uses only the $\Q$-structure of $W_\lambda$ and fixed representatives $g_c$; it is \emph{not} the norm of a Galois
conjugate form under an action of $\Aut(\C)$ on automorphic representations, and it depends on the choice of the $g_c$ unless the values lie
in a number field over which $\Gamma$ acts compatibly. This is harmless because the statements of Part~II use it only for one fixed
choice of representatives and only through the Cauchy--Schwarz inequality and the rationality of the Gram matrix.
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace Cauchy--Schwarz for conjugates]\label{p3:lem:CS}
For $\varphi,\varphi'$ of the same level and character and $\sigma\in\Aut(\C)$, writing $\sigma'=c\circ\sigma\circ c$,
$|\sigma\langle\varphi',\varphi\rangle_{\mathrm{coord}}|\le\|\varphi\|_\sigma\|\varphi'\|_{\sigma'}$, where $\langle\cdot,\cdot\rangle_{\mathrm{coord}}$ is the
class sum of \cref{p3:def:algform} written in coordinates.
\end{lemma}

\begin{proof}
$\sigma$ commutes with the rational Gram matrix and with the rational class weights, and
$\sigma(\bar u)=\overline{\sigma'(u)}$; apply the Cauchy--Schwarz inequality for the positive definite form
$\bigoplus_cG_\lambda/\#(\Gamma\cap g_cKg_c^{-1})$.
\end{proof}
\providecommand{\Wrep}{\Omega}                 %
\providecommand{\psiA}{\boldsymbol{\psi}}       %
\providecommand{\Pl}{\mathcal P}                %
\providecommand{\lift}{\mathrm{lift}}
\providecommand{\hgt}{\operatorname{ht}}
\providecommand{\Ups}{\Upsilon}
\providecommand{\epsEp}{\varepsilon_{E/E^+}}

\section{The Weil representation, theta lifts and the maps \texorpdfstring{$\Theta_\vartheta$}{Theta}}\label{p3:sec:theta}

\emph{What is proved.} We define the Weil representation of the unitary dual pairs $(\U(V),\U(V'))$ that occur in the proof, with the
splitting characters used throughout, the theta kernels and the theta lifts; we prove that the lifts of forms of discrete-series type
converge and preserve the type along the chain $Y_0\to Y_1\to\dots\to Y_m$ (\cref{p3:prop:Theta1}), and we compute the level, the
character and the $\GG$-equivariance of the composite map $\Theta_\vartheta\colon V\to M_{\lamo}(Y_m,J_m(\vartheta),\chi_\vartheta)$
(\cref{p3:prop:Theta2}). We also record, for Parts~IV and~VI, the adjunction between lifts and descents (\cref{p3:lem:adjoint}), the
lift between definite spaces as a class sum (\cref{p3:lem:definitelift}), the Heisenberg operators in the two parametrisations used
in \TheDocument{} and the further properties of the Weil representation used by Part~IV (\cref{p3:subsec:heis}), the doubling interface used by
Part~VI (\cref{p3:lem:doubling}), and the statements for an arbitrary theta pair with large-gap parameters (\cref{p3:subsec:thetagen}), which
cover the lifts of Part~VI outside the chain.

\emph{Why it is needed.} The integral structure on $V$, hence the index of Theorem~A and the twisted lattices of Part~II, is defined
through the maps $\Theta_\vartheta$ (\cref{p3:def:intV}). In Part~IV the divisibility mechanism runs through a seesaw whose one side is
$\Theta_\vartheta$; in Part~VI (cost control) $\Theta_\vartheta$ is the map whose determinant on $V$ is measured. Both Parts use only the
statements of \cref{p3:prop:Theta1,p3:prop:Theta2}, the formulas of \cref{p3:lem:weilformulas}, the lemmas of \cref{p3:subsec:theta-conv,p3:subsec:heis}
and the general statements of \cref{p3:subsec:thetagen}.

\emph{What it depends on.} The spaces, lattices and levels of \cref{p3:sec:spaces}; the forms of type $e_\lambda$, their cuspidality and
rapid decay (\cref{p3:def:typeform,p3:prop:cuspidal}); the identification of forms on a definite group with algebraic forms
(\cref{p3:lem:defalg}); and, from the literature, Weil's construction of the theta distribution, Kudla's splitting of the metaplectic
cover over unitary groups, and the local theta correspondence of discrete series under a large gap (J.-S.~Li, A.~Paul).

\emph{Main idea.} The only non-formal input is the archimedean one: for the parameters of the chain, the projection of the joint
harmonic onto the source discrete series is a lowest-$K$-type vector of the target discrete series (\cref{p3:prop:localtheta}). Everything
else is the unfolding of the lift integral: a finite group element acting on the lifted form can be moved onto the datum, and on the
datum ``indicator of the inclusion modulo the level places'' it acts by an explicit scalar (\cref{p3:cor:datumscalar}). Composing $m$
such steps gives the level, the character and the $\GG$-equivariance of $\Theta_\vartheta$.

\emph{Where it is used.} Part~II (integral structure on $V$), Part~IV (seesaw), Part~VI (exchange identity and the determinant of
$\Theta_\vartheta$). The injectivity of $\Theta_\vartheta$ on $V$ and the norms of $\Theta_\vartheta$ are \emph{not} proved here
(\cref{p3:rem:notproved}).

\subsection{Weil data and characters of \texorpdfstring{$\U(1)$}{U(1)}}\label{p3:subsec:weildata}

Recall (\cref{p3:subsec:notation}) that $E\supset\mu_{5040}$, that $E/E^+$ is unramified at every finite place, and that $\Phi$ is a CM
type. Write $\epsEp$ for the quadratic character of $\Ah_{E^+}^\times/E^{+\times}$ attached to $E/E^+$, and $\mathfrak d_E$ for the
different of $E$.

\begin{definition}[Weil data]\label{p3:def:weildata}
The \emph{Weil data} are a triple $(\jmath,\alpha,\upsilon)$:
\begin{enumerate}[label=(\alph*)]
\item $\jmath\in E$ with $\bar\jmath=-\jmath$, $\Im\tau(\jmath)>0$ for every $\tau\in\Phi$, and $c_\jmath:=(1-\jmath^{-1})/2\in\cO_E$;
\item a finite idele $\alpha\in\Af^\times(E)$ with $\ord_w(\jmath\alpha\bar\alpha)=-\ord_w(\mathfrak d_E)$ at every finite place $w$ of
 $E$; equivalently, $\Ohat$ is self-dual for the pairing $(z,u)\mapsto\psiA_f(\jmath\alpha\bar\alpha\,zu)$ of finite adeles, where
 $\psiA_f$ is the standard additive character of $\Af(E)$ ($\psiA_f(x)=\exp(2\pi i\,\mathrm{Tr}_{E/\Q}a)$ for $a\in E$ with $x-a$ integral);
\item a \emph{splitting character} $\upsilon$: a unitary Hecke character of $E$ (a continuous character of $\Ah_E^\times/E^\times$) such that
 \begin{enumerate}[label=(\roman*)]
 \item $\upsilon(\bar x)=\upsilon(x)^{-1}$;
 \item $\upsilon(x)=\prod_{\tau\in\Phi}x_\tau/|x_\tau|$ whenever the finite part of $x$ lies in $\Ohat^\times$ ($x_\tau=\tau(x)\in\C^\times$ the
 component at $\tau$);
 \item $\upsilon(\varpi_w)=-1$ for every finite place $w$ with $\bar w=w$, $\varpi_w$ a uniformiser at $w$ (as an idele, $1$ elsewhere).
 \end{enumerate}
\end{enumerate}
We fix the Weil data of \cref{p3:lem:weildataexist} (the choice of the formalisation) once and for all. In Part~III the letter $\alpha$
always denotes this idele.
\end{definition}

By (ii), $\upsilon$ is trivial on the units at every finite place, so (iii) does not depend on the choice of $\varpi_w$.

Recall from Part~II (\S\xref{sec:data}: Lemmas~\xref{lem:parameters}, \xref{lem:field}, \xref{lem:field2} and the definition of $q_1$) that $K=\Q(\sqrt{-d})\subset\C$ with $\sqrt{-d}=i\sqrt d$, $d\equiv7\pmod 8$
prime, $(d,q_0)=1$, $q_0\mid2(d+1)$ and $16\mid q_0$; that the primes dividing $q_1$ are those dividing $q_0$; that $E=K(\zeta)$ with $\zeta=e^{2\pi
i/q_1}$, $\Gal(E/K)\cong(\Z/q_1)^\times$ (so $\Phi_{q_1}$ is the minimal polynomial of $\zeta$ over $K$); that $\Phi$ is the set of embeddings
$E\to\C$ which are the identity on $K$; and that $\mu(E)=\langle\zeta\rangle$, $N_{E/K}(\zeta)=1$. Put
\[
\beta_K:=\frac{1+\sqrt{-d}}2\in\cO_K,\qquad \beta_K\bar\beta_K=\frac{d+1}4,\qquad \beta_K+\bar\beta_K=1 .
\]

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace Existence; the Weil data used]\label{p3:lem:weildataexist}
The Weil data have the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\jmath:=-1/\sqrt{-d}$ satisfies \cref{p3:def:weildata}(a), with $\tau(\jmath)=i/\sqrt d$ for $\tau\in\Phi$ and $c_\jmath=\beta_K$.
\item The different of $E$ is $\mathfrak d_E=(\Phi'_{q_1}(\zeta)\sqrt{-d})$. Let $\alpha\in\Af^\times(E)$ have component $\Phi'_{q_1}(\zeta)^{-1}$ at the
 finite places $w$ dividing $\beta_K$ and $1$ at all other finite places. Then $\ord_w(\jmath\alpha\bar\alpha)=-\ord_w(\mathfrak d_E)$ for every
 finite $w$, i.e.\ \cref{p3:def:weildata}(b) holds.
\item There is a unitary Hecke character $\upsilon$ of $E$ satisfying \cref{p3:def:weildata}(c)(i),(ii); every such $\upsilon$ also satisfies (iii),
 and its restriction to $\Ah_{E^+}^\times$ is $\epsEp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\bar\jmath=-1/\overline{\sqrt{-d}}=1/\sqrt{-d}=-\jmath$; for $\tau\in\Phi$, $\tau(\sqrt{-d})=i\sqrt d$, so $\tau(\jmath)=-1/(i\sqrt d)=i/\sqrt d$; and
$\jmath^{-1}=-\sqrt{-d}$ gives $c_\jmath=(1+\sqrt{-d})/2=\beta_K$, which is integral because it is a root of $X^2-X+\frac{d+1}4$ and $4\mid d+1$.

(b) \emph{The different.} $\cO_K=\Z[\beta_K]$ ($d\equiv3\bmod4$), so the different of $K/\Q$ is generated by the derivative $2\beta_K-1=\sqrt{-d}$ of the
minimal polynomial of $\beta_K$. The discriminant of $\Q(\zeta)$ divides a power of $q_1$, that of $K$ is $-d$, and $(d,q_1)=1$; for linearly
disjoint fields (here $K\cap\Q(\zeta)=\Q$, Part~II, Lemma~\xref{lem:field}(a)) with coprime discriminants the ring of integers of the compositum is the
product of the rings of integers, so $\cO_E=\cO_K[\zeta]$, and the different of $E/K$ is generated by $\Phi'_{q_1}(\zeta)$, the derivative at $\zeta$ of
its minimal polynomial over $K$ (\cite[Ch.~I, Prop.~(2.11), p.~13 and Remark, p.~14; Prop.~(10.2), p.~60]{Neukirch1999} for $\cO_E=\cO_K[\zeta]$, \cite[Ch.~I, \S2, Ex.~4, p.~15]{Neukirch1999} for $\cO_K$, \cite[Ch.~III, Prop.~(2.4), p.~197]{Neukirch1999} for the differents; $\Phi_{q_1}$ is irreducible over $K$ since $[E:K]=\varphi(q_1)$). By transitivity of the different \cite[Ch.~III, Prop.~(2.2)(i), p.~195]{Neukirch1999},
$\mathfrak d_E=(\Phi'_{q_1}(\zeta))\,(\sqrt{-d})$.
\emph{Support.} Differentiating $X^{q_1}-1=\Phi_{q_1}(X)h(X)$ at $\zeta$ shows $\Phi'_{q_1}(\zeta)\mid q_1$ in $\cO_E$. Every prime $p\mid q_1$ divides
$q_0$ and hence $\frac{d+1}4=\beta_K\bar\beta_K$: for odd $p$ because $p\mid q_0\mid2(d+1)$, for $p=2$ because $16\mid q_0$ and $d+1\equiv
q_0/2\pmod{q_0}$ give $8\mid d+1$. So every finite place $w$ with $\ord_w\Phi'_{q_1}(\zeta)>0$ divides $\beta_K$ or $\bar\beta_K$, and not both
since $\beta_K+\bar\beta_K=1$. Complex conjugation $c$ preserves $\cO_K$ and $\cO_E$, hence the relative different, so $\ord_{\bar w}
\Phi'_{q_1}(\zeta)=\ord_w\Phi'_{q_1}(\zeta)$.
\emph{Valuations.} Here $\bar\alpha$ has component $c(\alpha_{\bar w})$ at $w$, so $\ord_w\bar\alpha=\ord_{\bar w}\alpha$. If $w\mid\beta_K$, then
$\bar w\mid\bar\beta_K$, $\bar w\nmid\beta_K$, and $\ord_w(\alpha\bar\alpha)=-\ord_w\Phi'_{q_1}(\zeta)+0$. If $w\mid\bar\beta_K$, then
$\ord_w(\alpha\bar\alpha)=0-\ord_{\bar w}\Phi'_{q_1}(\zeta)=-\ord_w\Phi'_{q_1}(\zeta)$. Otherwise both are $0$ and $\ord_w\Phi'_{q_1}(\zeta)=0$. In all cases
$\ord_w(\jmath\alpha\bar\alpha)=-\ord_w\sqrt{-d}-\ord_w\Phi'_{q_1}(\zeta)=-\ord_w\mathfrak d_E$.

(c) Let $U\subset\Ah_E^\times$ be the open subgroup of ideles whose finite part lies in $\Ohat^\times$, $S(x)=\prod_{\tau\in\Phi}x_\tau/|x_\tau|$ for
$x\in\Ah_E^\times$ (a continuous character with values in the unit circle $\C^1$), and $R=\{y\,b\bar b:\ y\in E^\times,\ b\in\Ah_E^\times\}$, a subgroup.

\emph{Claim: $S=1$ on $U\cap R$.} Let $x=yb\bar b\in U$. At every finite $w$, $\ord_wy+\ord_wb+\ord_w\bar b=0$; as $\ord_w\bar b=\ord_{\bar w}b$, the
same identity at $\bar w$ gives $\ord_{\bar w}y=\ord_wy$, i.e.\ $\ord_w\bar y=\ord_wy$. So $\bar y/y$ is a unit all of whose conjugates have absolute
value $1$ ($E$ is CM), hence a root of unity (Kronecker), $\bar y/y=\zeta^k$. Put $\eta=\zeta^{q_1/4}(\zeta-1)$ ($4\mid q_1$). Since
$\overline{\zeta^{q_1/4}}=-\zeta^{q_1/4}$, $\bar\eta=\zeta^{q_1/4}\zeta^{-1}(\zeta-1)$, so $\zeta\bar\eta=\eta$. Moreover
$N_{E/K}(\eta)=N_{E/K}(\zeta)^{q_1/4}\prod_{\nu\in(\Z/q_1)^\times}(\zeta^\nu-1)=\Phi_{q_1}(1)=1$, because $\varphi(q_1)$ is even and $q_1$ is not a prime
power; so $\eta\in\cO_E^\times$ and $\prod_{\tau\in\Phi}\tau(\eta)=N_{E/K}(\eta)=1$. Let $\delta=\eta^k$ and $a=y\delta$. Then $\zeta^k\bar\delta=\delta$,
so $\bar a=\bar y\bar\delta=y\zeta^k\bar\delta=a$: $a\in E^{+\times}$. The finite part $u$ of $ab\bar b=x\delta$ lies in $\Ohat^\times$ and satisfies
$\bar u=u$, so it is a unit idele of $E^+$. Since $E/E^+$ is unramified at every finite place (Part~II, Lemma~\xref{lem:field2}(b)), every local unit of $E^+$ is a
norm of a local unit of $E$ (trivially at split places; at inert places because the norm is surjective on units for an unramified extension of local fields \cite[Ch.~V, Cor.~(1.2), p.~319]{Neukirch1999}); so $u=t\bar t$ with $t\in\Ohat^\times$, and $a=(z\bar z)^{-1}$ in $\Af(E^+)^\times$ with $z=b_ft^{-1}$. Thus
$a$ is a local norm from $E$ at every finite place of $E^+$, and the product formula for the norm residue symbol of $E/E^+$ (global class field
theory, \cite[Ch.~VI, Cor.~(5.7), p.~393]{Neukirch1999}; the local symbol has kernel the local norms and is $\mathrm{sgn}$ at real places, \cite[Ch.~V, p.~321]{Neukirch1999}), $\prod_v\epsEp{}_{,v}(a)=1$, leaves $\prod_{\tau\in\Phi}\mathrm{sgn}\,\tau(a)=1$. As $(b\bar b)_\tau>0$,
$\tau(y)=\tau(a)/\tau(\delta)$ and $\prod_\tau\tau(\delta)=1$, we get $S(x)=\prod_\tau\tau(y)/|\tau(y)|=\prod_\tau\tau(a)/|\tau(a)|=1$.

\emph{Construction.} By the claim, $ur\mapsto S(u)$ ($u\in U$, $r\in R$) is a well-defined character of the open subgroup $UR$. Since $\C^1$ is a
divisible abelian group, it extends to a character $\upsilon$ of the abelian group $\Ah_E^\times$; $\upsilon$ is continuous because it is continuous on
the open subgroup $UR$. It is trivial on $E^\times\subset R$ (take $b=1$), so it is a unitary Hecke character; it equals $S$ on $U$, which is (ii);
and $x\bar x\in R$ (take $y=1$, $b=x$) gives $\upsilon(x)\upsilon(\bar x)=1$, which is (i).

\emph{Restriction to $E^+$ and (iii).} Let $\upsilon$ satisfy (i), (ii). On $\Ah_{E^+}^\times$ it is trivial on $E^{+\times}$ and, by (i), on the norms
$b\bar b$; by (ii) it is $-1$ on the idele which is $-1$ at one real place and $1$ elsewhere. By global class field theory
\cite[Ch.~VI, Thm.~(5.5), p.~391]{Neukirch1999}, $\Ah_{E^+}^\times/E^{+\times}N_{E/E^+}\Ah_E^\times$ has order $2$, and its non-trivial character is $\epsEp$;
hence $\upsilon|_{\Ah_{E^+}^\times}=\epsEp$. If $w=\bar w$ is finite, the place $v$ of $E^+$ below it is inert and unramified, a uniformiser
$\varpi_v$ of $E^+_v$ is one of $E_w$, and $\epsEp(\varpi_v)=-1$ (\cite[Ch.~VI, Prop.~(5.6), p.~391]{Neukirch1999}; local norms from the unramified quadratic extension have even valuation); so
$\upsilon(\varpi_v)=-1$, and every uniformiser of $E_w$ is $\varpi_v$ times a unit, on which $\upsilon$ is $1$ by (ii). This is (iii).

\emph{Comparison with the formalisation.} (a)--(c) are the formalisation's choice and argument.
The unit $\eta$ is the formalisation's; the only input on $E$ is that every root of unity is $\delta/\bar\delta$ with $N_{E/K}\delta=1$.
\end{proof}

\begin{remark}[What depends on the choice]\label{p3:rem:weilchoice}
The triple of \cref{p3:lem:weildataexist} is the choice of the formalisation; $\upsilon$ is any character as in (c). The statements of this
section hold for all Weil data, but several later objects depend on the actual choice: the lattices $\mathfrak M_j$ of \cref{p3:def:lattice}
through the idele $\mathfrak a=\alpha/\bar\beta$, the finite vacuum (\cref{p3:subsec:weilrep}), and through it Part~IV's constant $c_{\mathrm{vac}}$ (Definition~\xlab{IV:def:Cvac}; see the paragraph after \cref{p3:lem:definitelift}) (the constant $C_{\mathrm{vac}}$ of Part~IV depends only on $(q_0,d)$). Part~IV attaches to $\alpha$ the number $s_0$,
the principal $f$-th root of $\upsilon(\alpha)^{-1}|\alpha|^{1/2}$ ($\alpha$ extended by $1$ at the infinite places, $|\cdot|$ the idele norm,
$f=\#\Phi$), and uses $|\sigma(s_0)|^2=\rd_E/\sqrt d$ for every automorphism $\sigma$ of $\C$ over $K$. For $\sigma=1$ this is a two-line
computation: $\alpha\bar\alpha\Phi'_{q_1}(\zeta)$ is a unit at every finite place (proof of (b)), so by the product formula
$|\alpha|^2=\prod_{\tau\in\Phi}|\tau(\Phi'_{q_1}(\zeta))|^2$, i.e.\ $|s_0|^{2f}=|\alpha|=\prod_\tau|\tau\Phi'_{q_1}(\zeta)|$; and
$\rd_E^f=|\mathrm{disc}\,E|^{1/2}=N(\mathfrak d_E)^{1/2}=\prod_{\tau\in\Phi}|\tau(\Phi'_{q_1}(\zeta)\sqrt{-d})|=d^{f/2}\prod_\tau|\tau\Phi'_{q_1}(\zeta)|$.
The case $\sigma\ne1$ (a power of $s_0$ lies in $K$) is proved in Part~IV, Theorem~\xlab{IV:thm:A52}(ii).
\end{remark}

\begin{lemma}[\NumberTag{ALG}]\label{p3:lem:upsilon}
The character $\upsilon$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item The restriction of $\upsilon$ to $\Ah_{E^+}^\times$ is $\epsEp$.
\item For $u\in\U(1)(\Ah)=\{u\in\Ah_E^\times:u\bar u=1\}$ with integral finite part, $\upsilon(u)=\prod_\tau u_\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are continuous characters of $\Ah_{E^+}^\times$ (the left side because $\upsilon$ is; it is trivial on $E^{+\times}\subset
E^\times$), so it suffices to compare them on $E^{+\times}_v$ for every place $v$ of $E^+$, embedded as ideles that are $1$ away from $v$.
For $x\in\Ah_{E^+}^\times$ we have $\bar x=x$, so by (i) $\upsilon(x)^2=1$.
\emph{$v$ real.} $E_v=\C$ and $x\in\R^\times$ has $x_\tau=x$; its finite part is $1$, so by (ii) $\upsilon(x)=x/|x|=\mathrm{sgn}(x)$,
which is $\epsEp$ at a real place where $E$ is complex.
\emph{$v$ finite, inert.} There is one place $w=\bar w$ above $v$, unramified. On $\cO_v^\times\subset\cO_w^\times$ both characters are
trivial ((ii), and $\epsEp$ unramified); a uniformiser of $E^+_v$ is one of $E_w$, where $\upsilon=-1$ by (iii) and $\epsEp=-1$ ($v$ inert).
\emph{$v$ finite, split.} $E_v=E_w\times E_{\bar w}$ and $x\in E^{+\times}_v$ is $(x,x)$. Let $y$ be the idele with component $x$ at $w$ and
$1$ elsewhere; then $(x,x)=y\bar y$, so $\upsilon(x)=\upsilon(y)\upsilon(y)^{-1}=1=\epsEp(x)$.
There are no ramified places. (b) If $u\bar u=1$ and $u_f$ is integral then $u_f^{-1}=\bar u_f$ is integral, so $u_f\in\Ohat^\times$, and (ii)
gives $\upsilon(u)=\prod_\tau u_\tau/|u_\tau|=\prod_\tau u_\tau$.
\end{proof}

So the local components of $\upsilon$, and of $\upsilon^{-1}=\bar\upsilon$ (same restriction $\epsEp$), at the places of $\Ep$ not split in $E$ are splitting characters in the sense of Kudla \cite[Thm.~3.1, p.~378]{Kudla1994} for $m=1$ (odd);
the Weil representation of \cref{p3:def:weilrep}(a) is compared with the one attached to $\upsilon^{-1}$ in \cref{p3:gf:rem:whichsplitting} (in two cases; no proof uses the comparison); (b) says
that its restriction to $\U(1)(\Ah)$, again written $\upsilon$, has weight $1$ and trivial tame part in the sense of the next definition.

\begin{definition}[Characters of $\U(1)$; weight and tame part]\label{p3:def:u1char}
An \emph{automorphic character of $\U(1)$} is a continuous unitary character of $\U(1)(\Ah)$ trivial on $\U(1)(E^+)=\{\gamma\in E:\gamma\bar
\gamma=1\}$. Such a $\mu$ has \emph{weight} $\mathrm w\colon\Phi\to\Z$ and \emph{tame part} $\psi=(\psi_w)_w$, a family of characters
$\psi_w\colon\mathbb F_w^\times\to\C^\times$ almost all trivial, if
\[
\mu(u)=\prod_{\tau\in\Phi}u_\tau^{\mathrm w(\tau)}\prod_{w}\psi_w(u_w\bmod w)\qquad\text{for all }u\in\U(1)(\Ah)\text{ with integral finite part.}
\]
Weights add and tame parts multiply under products of characters.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Existence]\label{p3:lem:charexist}
Given $\mathrm w$ and $\psi$ (almost all $\psi_w$ trivial), an automorphic character of $\U(1)$ of weight $\mathrm w$ and tame part $\psi$
exists if and only if $\prod_\tau\tau(\zeta)^{\mathrm w(\tau)}\prod_w\psi_w(\zeta\bmod w)=1$ for every root of unity $\zeta\in E$.
\end{lemma}

\begin{proof}
Let $H\subset\U(1)(\Ah)$ be the open subgroup of elements with integral finite part; the displayed formula defines a continuous character
$\mu_0$ of $H$. An element $\gamma\in\U(1)(E^+)\cap H$ is an algebraic integer all of whose conjugates have absolute value $1$ (for a CM field,
$|\sigma(\gamma)|^2=\sigma(\gamma\bar\gamma)=1$ for every embedding $\sigma$), hence a root of unity by Kronecker's theorem; conversely roots
of unity lie in $\U(1)(E^+)\cap H$. So the condition says exactly that $\mu_0$ and the trivial character of $\U(1)(E^+)$ agree on the
intersection, i.e.\ that $\gamma h\mapsto\mu_0(h)$ is a well-defined character of the open subgroup $\U(1)(E^+)H$. A character of an open
subgroup of the locally compact abelian group $\U(1)(\Ah)$ extends to the whole group (Pontryagin duality; here the index is finite). Necessity
is clear.
\end{proof}

\begin{definition}[The characters $\omega$, $\mu^\flat$, $\chi_M$, $\mu^0_j$]\label{p3:def:chars}
\begin{enumerate}[label=(\alph*)]
\item For a chosen place $w$ (\cref{p3:lem:chosen}) let $\omega_w$ be the $q_2$-th power of a fixed character of $\mathbb F_w^\times$ of order
 $q_2^2$ (it exists since $q_2^2\mid p_i-1$); so $\omega_w$ has exact order $q_2$. For all other $w$ put $\omega_w=1$. Write $\omega=(\omega_w)_w$.
\item $\mu^\flat$ is a fixed automorphic character of $\U(1)$ of weight $-\kappa_0$ and trivial tame part; $\chi_M$ is a fixed one of weight $0$
 and tame part $\omega$.
\item $\mu^0_j:=\mu^\flat\,(\upsilon^{-\Delta}\chi_M)^j$ for $j\ge0$.
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}]\label{p3:lem:mu0}
$\mu^\flat$ and $\chi_M$ exist, and $\mu^0_j$ has weight $-\kappa_j$ and tame part $\omega^j$.
\end{lemma}

\begin{proof}
By the admissible data (Part~II, Definition~\xref{def:data} and Lemma~\xref{lem:field2}) the roots of unity of $E$ are the powers of a primitive $q_1$-th root of unity $\zeta$, $q_1\mid\kappa(\tau)$
for every $\tau$, $q_1\mid q_2$, and $\prod_{\tau\in\Phi}\tau(\zeta)=N_{E/K}(\zeta)=1$ (the CM type $\Phi$ consists of the embeddings over a fixed
embedding of $K$). For $\mu^\flat$: $\kappa_0(\tau)=\kappa(\tau)+r^8\equiv r^8\bmod q_1$, so $\prod_\tau\tau(\zeta^a)^{-\kappa_0(\tau)}
=N_{E/K}(\zeta)^{-ar^8}=1$. For $\chi_M$: $\omega_w$ is a $q_2$-th power and $(\zeta\bmod w)^{q_1}=1$ with $q_1\mid q_2$, so $\omega_w(\zeta\bmod w)=1$.
Apply \cref{p3:lem:charexist}. Since $\upsilon$ has weight $1$ and trivial tame part (\cref{p3:lem:upsilon}(b)), $\upsilon^{-\Delta}\chi_M$ has weight
$-\Delta$ and tame part $\omega$; hence $\mu^0_j$ has weight $-\kappa_0-j\Delta=-\kappa_j$ and tame part $\omega^j$.
\end{proof}

\begin{definition}[Tame characters, twists]\label{p3:def:twist}
\begin{enumerate}[label=(\alph*)]
\item A \emph{tame character} is an automorphic character $\vartheta$ of $\U(1)$ of weight $0$ whose tame part $\psi=\psi_\vartheta$ is trivial
 outside a finite set $Q=Q_\vartheta$ of finite places of $E$ with $Q\cap\bar Q=\emptyset$ and $\gcd\bigl(\prod_{w\in Q}\#\mathbb F_w,\ MN\bigr)=1$.
 (The pair $(\vartheta,Q)$ is part of the datum.) For $n\ge1$, the $n$-th power $\vartheta^n$ is tame with modulus $Q$ and tame part $\psi^n$.
\item A \emph{twist} is a tame character with $\psi_w\ne1$ for all $w\in Q$; an \emph{$m$-fold twist} is one with $\psi_w^n\ne1$ for all
 $w\in Q$ and $1\le n\le m$. $\Twm$ is the set of $m$-fold twists; the trivial character with $Q=\emptyset$, written $1$, lies in $\Twm$.
\item An $m$-fold twist is \emph{allowed at} a prime $\ell$ if $\ell\nmid\prod_{w\in Q}\#\mathbb F_w$.
\item The \emph{level places} of $\vartheta$ are $\Pl_\vartheta:=\{\text{chosen places}\}\sqcup Q$.
\item The \emph{character of lift $j$} is $\nu_j=\nu_j(\vartheta):=\mu^0_j\vartheta^j$ ($1\le j\le m$).
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{ALG}]\label{p3:lem:levelplaces}
The chosen places have the following properties.
\begin{enumerate}[label=(\alph*)]
\item No two places of $\Pl_\vartheta$ are conjugate, and no $w\in\Pl_\vartheta$ satisfies $w=\bar w$; so each $w\in\Pl_\vartheta$ lies over a
 place $v$ of $E^+$ split in $E$, and distinct places of $\Pl_\vartheta$ lie over distinct $v$.
\item $\nu_j$ has weight $-\kappa_j$ and tame part $\psi_j:=\omega^j\psi_\vartheta^j$, which is trivial outside $\Pl_\vartheta$; on $Q$ it is
 $\psi_\vartheta^j$.
\item For every $n$ the reduction map $K_0\to\prod_{w\in\Pl_\vartheta}\GL_n(\mathbb F_w)$ is surjective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Chosen places are not conjugate to one another and not self-conjugate (\cref{p3:lem:chosen}); $Q\cap\bar Q=\emptyset$; a place of $Q$ and
a chosen place have different residue characteristics since $\prod_{w\in Q}\#\mathbb F_w$ is prime to $M$. (b) \Cref{p3:lem:mu0}, and $\omega_w=1$ for
$w\in Q$. (c) As in \cref{p3:lem:chosen}: at $v=w\bar w$ split, $\U(1_n)(E^+_v)\cong\GL_n(E_w)$ and the stabiliser of $\cO_v^n$ maps onto
$\GL_n(\cO_w)$; the places $v$ below $\Pl_\vartheta$ are distinct by (a), and $K_0=\prod_vK_{0,v}$.
\end{proof}

\subsection{The Weil representation of a unitary dual pair}\label{p3:subsec:weilrep}

Let $V=(J,x)$ and $V'=(J',x')$ be spaces of ranks $n$, $n'$ (\cref{p3:def:space}), with groups $G=G_V$, $G'=G_{V'}$. Put
$W=\Hom_E(V,V')$ with the Hermitian form $\langle X,Y\rangle_W=\tr(X^*Y)$, $X^*=J^{-1}X^{\mathsf H}J'$ the adjoint; the pair acts by
$(g,h)\cdot X=hXg^{-1}$, preserving $\langle\ ,\ \rangle_W$, which gives a homomorphism $\mathbf i_{V,V'}\colon\U(V)\times\U(V')\to\U(W)$.
In the frame coordinates of \cref{p3:def:space}, $W(\Ah)$ is the space $M_{n'\times n}(\Ah_E)$ with $(g,h)\cdot X=hXg^{-1}$, and the lattice
$\Hom(L,L')$ is $M_{n'\times n}(\Ohat)$. Let $\mathbb W=\mathrm{Res}_{E/E^+}W$ with the symplectic form
\[
\langle\!\langle X,Y\rangle\!\rangle=\mathrm{Tr}_{E/E^+}\bigl(\jmath\langle Y,X\rangle_W\bigr)=\jmath\bigl(\langle Y,X\rangle_W-\langle X,Y\rangle_W\bigr),
\]
so that $\U(W)\subset\mathrm{Sp}(\mathbb W)$. Let $\psiA$ be the standard additive character of $\Ah_{E^+}/E^+$ (normalised as in
\cref{p3:def:weildata}(b)). \emph{Convention.} $\psiA=\psi_\Q\circ\mathrm{Tr}_{\Ep/\Q}$ with $\psi_\Q$ the standard character of $\Ah_\Q/\Q$, $\psi_{\Q,\infty}(t)=e^{-2\pi it}$
and finite part as in \cref{p3:def:weildata}(b) (as in \cref{p3:def:bessel}); hence $\psi_E:=\psiA\circ\mathrm{Tr}_{E/\Ep}$ is
$\psi_E(x)=\exp\bigl(-2\pi i\sum_{\tau\in\Phi}2\Re x_\tau\bigr)\,\psiA_f(x_f)$.
By (b) of the Weil data and the unimodularity of $L$, $L'$, the lattice $\alpha\Hom(L,L')_f$ is self-dual in
$\mathbb W(\Af)$ for $\psiA_f\circ\langle\!\langle\ ,\ \rangle\!\rangle$.

\begin{definition}[Weil representation of a pair]\label{p3:def:weilrep}
\begin{enumerate}[label=(\alph*)]
\item Let $\mathrm{Mp}(\mathbb W)(\Ah)$ be the metaplectic $\C^1$-cover and $\omega_{\psiA}$ the Weil representation
 \cite[n$^\circ$~37, pp.~187--188; n$^\circ$s~38--39, pp.~188--190]{Weil1964} (Weil's $\mathrm{Mp}(X)_{\Ah}$, a $\C^1$-extension of the pseudosymplectic group $\mathrm{Ps}(X)_{\Ah}$, which Weil identifies with $\mathrm{Sp}(X)_{\Ah}$ because $\mu_{\Ah}$ is injective in characteristic $\ne2$, p.~188; with $X=\mathbb X$
 and $X^*\cong\mathbb Y$ via $\psiA\circ\langle\!\langle\ ,\ \rangle\!\rangle$) on $\cS(\mathbb X(\Ah))$ for a polarisation $\mathbb W=\mathbb X\oplus\mathbb Y$ over $E^+$. The splitting
 used is the splitting $\U(W)(\Ah)\to\mathrm{Mp}(\mathbb W)(\Ah)$ of \cref{p3:gf:lem:globalsplit}, normalised by the vacuum coefficient
 $\langle\phi^0,\omega_W(g)\phi^0\rangle=\overline{\Delta(g)}^{\,-1}$ of base item (B2) of \cref{p3:gf:lem:base}; its invariance under $\U(W)(E^+)$ (in the form
 $\theta_W\circ\omega_W(\gamma)=\theta_W$) is the third assertion of that lemma (proved, Part~III).
In the language of the literature it is expected to be the splitting for the pair $(\U(W),\U(1))$ attached to the character $\upsilon^{-1}=\bar\upsilon$, \emph{not} $\upsilon$ (both restrict to $\epsEp$ on $\Ah_{E^+}^\times$, \cref{p3:lem:upsilon}(a)); \cref{p3:gf:rem:whichsplitting} proves this at a real place for $W$ of signature $(1,1)$ and the agreement of signs on the Siegel--Levi elements at an inert place for a split $W$; the general case is not proved here, and no proof uses it. Locally, at the places of $E^+$ not split in $E$, Kudla's splittings are
 \cite[Thm.~3.1, p.~378 (split $W$); Prop.~4.1, p.~390 (existence for general $W$)]{Kudla1994} (recalled, at the $p$-adic ones, in \cite[(1.4)--(1.6), p.~951; (1.13)--(1.16), p.~952]{HKS1996});
 the sources prove them for an arbitrary splitting character, and here the character is $\upsilon_v^{-1}$; these sources use a skew-Hermitian $W$, the form $\frac12\mathrm{tr}$ and $\eta=\frac12\psi$,
 and pass between Hermitian and skew-Hermitian forms by an element $\delta$ \cite[Lemma~3.6, p.~386]{Kudla1994}. The split places and
 the global statement are not in an opened source. Composing gives a representation $\omega_W$ of $\U(W)(\Ah)$. The facts about
 $\omega_W$ that \TheDocument{} uses are exactly those of \cref{p3:gf:lem:base}.
\item For automorphic characters $a$, $b$ of $\U(1)$, the \emph{Weil representation of the pair} $(V,V')$ with characters $(a,b)$ is
 \[
 \Wrep_{a,b}(g,h)=a(\det h)\,b(\det g)^{-1}\,\omega_W(\mathbf i_{V,V'}(g,h)),\qquad(g,h)\in G(\Ah)\times G'(\Ah).
 \]
\item For the lifts we use $a=\nu\upsilon^{\lfloor n/2\rfloor}$, $b=\nu\upsilon^{\lfloor n'/2\rfloor}$ for an automorphic character $\nu$ of
 $\U(1)$, and write $\Wrep_\nu$: the character evaluated on the determinant of the group of a space is $\nu\upsilon^{\lfloor\cdot/2\rfloor}$ of
 the rank of the \emph{other} space of the pair. (This is the convention of the formalisation for lifts of forms whose parameter is lowered at
 even rank, i.e.\ the chains $Y_j$, $X_j$; Part~VI uses $\upsilon^{\lceil\cdot/2\rceil}$ for the lifts of conjugate forms along the horizontal edges of its grid $Y$
 and for the descents of its triangle (Part~VI, \xref{p6:red:ss:grids}, ``Edges and characters'', and \xref{p6:gf:ch:def:descents}). The opposite
 assignment of the ranks would change the weights below by
 $\lfloor n'/2\rfloor-\lfloor n/2\rfloor$.) By \cref{p3:lem:upsilon}(b), if $\nu$ has weight $\mathrm w$ and tame part $\psi$, then
 $\nu\upsilon^{\lfloor k/2\rfloor}$ has weight $\lfloor k/2\rfloor+\mathrm w$ and the same tame part $\psi$.
\end{enumerate}
\end{definition}

Changing the splitting of $\U(V)\times\U(V')$ by automorphic characters of the determinants is exactly what (b) does, so $\Wrep_{a,b}$ is a
Weil representation of the dual pair for suitable splitting characters (locally, by \cite[Lemma~3.5 and the sentence after it, p.~385]{Kudla1994}: changing the splitting character by a
character $\mu$ of $E_v^\times$ trivial on $\Ep_v{}^{\times}$ changes the splitting by $\tilde\mu\circ\det$, $\tilde\mu(x/\bar x)=\mu(x)$; the global form is not in that source); we shall not need the
explicit pair of Hecke characters, only the formulas of \cref{p3:lem:weilformulas}.

\emph{Models.} We use three local models, related by the standard intertwining operators.
(i) \emph{At a place $v=w\bar w$ of $E^+$ split in $E$}: $\mathbb W_v=W_w\oplus W_{\bar w}$ with $W_w=\Hom(V_w,V'_w)\cong M_{n'\times n}(E_w)$ and
$W_{\bar w}$ both Lagrangian (for $X,Y\in W_w$, $\langle X,Y\rangle_W$ lies in the $\bar w$-component of $E_v$, which kills the $w$-component); we
use the Schr\"odinger model $\cS(M_{n'\times n}(E_w))$, with $\U(V)(E^+_v)\cong\GL_n(E_w)$, $g\mapsto g_w$.
(ii) \emph{At a real place $\tau$}: the Fock model, in which the polynomials in the Fock coordinates of $M_{n'\times n}(\C)$ (adapted to the
signs of $V$ and $V'$) form a dense space of smooth vectors, the constant $1$ being the Gaussian vacuum $\phi^0_\tau$; see the base items
\cref{p3:gf:fockinputs} in the proof of \cref{p3:prop:localtheta}. (Only polynomial vectors and their images under integrated operators are used.)
(iii) \emph{At the remaining finite places}: any model; the \emph{vacuum} $\phi^0_v$ is the vector fixed by the stabiliser of the self-dual lattice
$\alpha\Hom(L,L')_v$ in the Heisenberg group (in a polarisation adapted to that lattice, its characteristic function), normalised by
$\phi^0_v(0)=1$. The finite vacuum is $\phi^0_f=\bigotimes_v\phi^0_v$ (with the Schr\"odinger-model vacuum $\mathbf 1_{M_{n'\times n}(\cO_w)}$ at
split $v$).

\emph{Heisenberg operators and finite data.} The Heisenberg group of $\mathbb W(\Af)$ acts on the same space, $\varrho(X)$ for $X\in W(\Af)$, with
$\omega_W(g)\varrho(X)\omega_W(g)^{-1}=\varrho(gX)$. The \emph{finite data} $\cS_f(W)$ is the span of the translates $\varrho(X)\phi^0_f$,
$X\in W(\Af)$; it is $\cS(\mathbb X(\Af))$ in a Schr\"odinger model. A \emph{datum} is $\phi=\phi_\infty\otimes\phi_f$ with $\phi_\infty=\bigotimes_\tau
P_\tau\phi^0_\tau$ a polynomial Fock vector and $\phi_f\in\cS_f(W)$. Every datum is fixed by $\Wrep_{a,b}(1,k)\times\Wrep_{a,b}(k',1)$ for $(k,k')$ in some
open subgroup of $G_f\times G'_f$.

\begin{definition}[Theta kernel]\label{p3:def:thetakernel}
For a datum $\phi$ the \emph{theta kernel} is $\theta_\phi(g,h)=\theta\bigl(\Wrep_{a,b}(g,h)\phi\bigr)$, $(g,h)\in G\times G'$, where
$\theta=\theta_W$ is the theta functional of $W=\Hom(V,V')$ fixed in \cref{p3:gf:def:thetaV}. Weil's functional $\varphi\mapsto\sum_{\xi\in\mathbb X(E^+)}\varphi(\xi)$
in a Schr\"odinger model for a global polarisation (transported to the mixed model above by the intertwining operators) is $\varkappa_W\theta_W$ with
a constant $\varkappa_W\in\C^\times$ that depends only on $W$ (and the choices), not on $a$, $b$ or the data (\cref{p3:gf:def:thetaV} and the paragraph after it).
\end{definition}

\begin{lemma}[\NumberTag{AUT}\enspace The formulas used]\label{p3:lem:weilformulas}
Let $\phi$ be a datum and $a$, $b$ automorphic characters of $\U(1)$.
\begin{enumerate}[label=(W\arabic*)]
\item $\theta_{\Wrep(g_1,h_1)\phi}(g,h)=\theta_\phi(gg_1,hh_1)$.
\item $\theta_\phi(\gamma g,\gamma'h)=\theta_\phi(g,h)$ for $\gamma\in\Gamma_V$, $\gamma'\in\Gamma_{V'}$.
\item Let $A$ be a finite set of finite places of $E$, no two conjugate and none self-conjugate, $\mathfrak m=\prod_{w\in A}w^{e_w}$ with integers $e_w\ge1$, and $\Psi$ a function on
 $M_{n'\times n}(\cO_E/\mathfrak m)$. Let $\phi=\phi_\infty\otimes\Psi_A\otimes\phi^{0,A}_f$, where $\Psi_A(X)=\Psi(X\bmod\mathfrak m)$ on
 $\prod_{w\in A}M_{n'\times n}(\cO_w)$ and $0$ off it (Schr\"odinger models at the $w\in A$), and $\phi^{0,A}_f$ is the vacuum at the other finite
 places. Then for $k\in K_0(V)$, $k'\in K_0(V')$ with reductions $\bar k,\bar k'$ modulo $\mathfrak m$,
 \[
 \Wrep_{a,b}(k,k')\phi=a(\det k')\,b(\det k)^{-1}\cdot\phi_\infty\otimes\bigl(\Psi\circ(X\mapsto\bar k'^{-1}X\bar k)\bigr)_A\otimes\phi^{0,A}_f .
 \]
 If the tame parts $\psi^a,\psi^b$ of $a,b$ are trivial outside $A$, then $a(\det k')b(\det k)^{-1}=\prod_{w\in A}\psi^a_w(\det k'_w\bmod w)/\psi^b_w(\det k_w\bmod w)$.
\item $G_\infty\times G'_\infty$ acts only on $\phi_\infty$, through the Fock model of the local pairs $(\U(p_\tau,q_\tau),\U(p'_\tau,q'_\tau))$
 twisted by the characters $\det h_\tau^{\mathrm w_a(\tau)}\det g_\tau^{-\mathrm w_b(\tau)}$ ($\mathrm w_a,\mathrm w_b$ the weights of $a,b$).
\end{enumerate}
\end{lemma}

\begin{proof}
(W1) is the definition of $\theta_\phi$. (W2): $\theta$ is invariant under $\mathrm{Sp}(\mathbb W)(E^+)$ lifted to the metaplectic group
(\cite[n$^\circ$~41, Th\'eor\`eme~6, p.~193]{Weil1964}, for the lift $r_k$ of the rational points; base item (B3) of \cref{p3:gf:lem:base}), the splitting
agrees with $r_k$ on rational points (\cref{p3:gf:lem:globalsplit}, proved in Part~III), and $a,b$ are trivial
on $\U(1)(E^+)\ni\det\gamma,\det\gamma'$. (W3): at $w\in A$ ($v=w\bar w$ split, by hypothesis) the pair $\GL_n(E_w)\times\GL_{n'}(E_w)$ acts in the
Schr\"odinger model on $\cS(M_{n'\times n}(E_w))$ by $\varphi\mapsto\chi_a(\det h_w)\chi_b(\det g_w)^{-1}|\det g_w|^{n'/2}|\det h_w|^{-n/2}\varphi(h_w^{-1}Xg_w)$,
with $\chi_a(x)=a(x/\bar x)\upsilon(x)^{-n}$, $\chi_b(x)=b(x/\bar x)\upsilon(x)^{-n'}$ (\cref{p3:gf:lem:splitplace});
for integral $g,h$ the absolute values are $1$ and the factors $\upsilon(\det h_w)^{-n}$, $\upsilon(\det g_w)^{n'}$ are $1$ because $\upsilon$ is unramified at $w$
(\cref{p3:def:weildata}(ii)), so only the local factors of $a$ and $b$ remain. At the other
finite places the vacuum is fixed by the integral points of $\U(W)$ (by (B2): for $g$ integral, $L\cap g^{-1}L=L$, so $\Delta_f(g)=1$ and
$\langle\phi^0,\omega_W(g)\phi^0\rangle=1$ for the unit vector $\phi^0$), and $\mathbf i_{V,V'}(K_0\times K'_0)$ is integral.
This leaves the factor $a(\det k')b(\det k)^{-1}$ of \cref{p3:def:weilrep}(b). If the tame parts are supported in $A$, \cref{p3:def:u1char} with
trivial archimedean components gives $a(\det k')=\prod_{w\in A}\psi^a_w(\det k'_w\bmod w)$ (the factor at $\bar w$ is trivial because
$\bar w\notin A$), and similarly for $b$. Nothing in this argument depends on the exponents $e_w$: for integral $g_w,h_w$ the function
$X\mapsto\Psi_A(h_w^{-1}Xg_w)$ depends only on the reductions of $g_w,h_w$ modulo $w^{e_w}$. (W4): the real points act on the archimedean component only, by definition.
\end{proof}

In the proof above, (W2) is base item (B3) of \cref{p3:gf:lem:base} with \cref{p3:gf:lem:globalsplit}; (W3) at the places of $A$ is the split-place formula
\cref{p3:gf:lem:splitplace} for integral elements, and the vacuum at the other places is (B2); (W4) is (B4). The citations in the proof are to be read
through \cref{p3:gf:lem:base}.

\begin{corollary}[\NumberTag{AUT}\enspace The scalar of the level datum]\label{p3:cor:datumscalar}
In \cref{p3:lem:weilformulas}(W3), for $x\in M_{n'\times n}(\cO_E/\mathfrak m)$ let $\Psi_x=\mathbf 1_{\{x\}}$ and $\phi_x=\phi_\infty\otimes(\Psi_x)_A\otimes
\phi^{0,A}_f$.
\begin{enumerate}[label=(\alph*)]
\item For $k\in K_0(V)$, $k'\in K_0(V')$: $\Wrep_{a,b}(k,k')\phi_x=a(\det k')\,b(\det k)^{-1}\,\phi_{\bar k'x\bar k^{-1}}$ (reductions modulo $\mathfrak m$).
\item Let $n\le n'$, $\mathrm{incl}\in M_{n'\times n}(\cO_E)$ the matrix $\binom{1_n}{0}$ (in frame coordinates; no isometric embedding $V\subset V'$
 is assumed), and let $a,b$ have the same tame part $\psi$, trivial outside $A$. If $\bar k'_w\mathrm{incl}=\mathrm{incl}\,\bar k_w$ modulo
 $w^{e_w}$ for every $w\in A$ (i.e.\ $\bar k'_w=\bigl(\begin{smallmatrix}\bar k_w&*\\0&d_w\end{smallmatrix}\bigr)$), then
 \[
 \Wrep_{a,b}(k,k')\phi_{\mathrm{incl}}=\prod_{w\in A}\frac{\psi_w(\det k'_w\bmod w)}{\psi_w(\det k_w\bmod w)}\,\phi_{\mathrm{incl}}
 =\prod_{w\in A}\psi_w(\det d_w\bmod w)\,\phi_{\mathrm{incl}} .
 \]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) $\Psi_x(\bar k'^{-1}X\bar k)\ne0$ iff $X=\bar k'x\bar k^{-1}$; apply (W3). (b) is (a) with $x=\mathrm{incl}$, since $\bar k'\mathrm{incl}\,\bar k^{-1}=\mathrm{incl}$;
the block form gives $\det\bar k'_w=\det\bar k_w\det d_w$.
\end{proof}

\begin{remark}[Comparison with the formalisation]\label{p3:rem:leanmodel}
The formalisation does not use a polarisation or Schwartz--Bruhat functions. It builds one representation of $\U(W)(\Ah)$ for every Hermitian $W$ on
a Banach space of ``integrable coefficients against the vacuum'' (an $L^1$, Feichtinger-type space), normalises the splitting by the vacuum
coefficient, proves that the finite cocycle is trivial by a congruence modulo $4$, and defines the pair representation exactly as in
\cref{p3:def:weilrep}(b); the theta functional is a bounded linear form invariant under rational Heisenberg operators. The finite data are the span of
Heisenberg translates of the vacuum, as above; the archimedean data are Fock polynomials. What has to be checked to identify the two constructions is
precise:
(Dic1) an injective map from the data above (Fock polynomials $\otimes\ \cS_f(W)$) into the formalisation's data space that intertwines the two
actions of $G(\Ah)\times G'(\Ah)$ and carries Weil's $\theta$ to the formalisation's theta functional;
(Dic2) that the two splittings of $\U(W)(\Ah)$ agree (not merely up to a character of the determinant): at the real places this is a statement about the
$K_\tau$-weight of the vacuum, at split places about the action of integral points, at the other places about the vacuum being fixed by the integral
points;
(Dic3) that all data used in the proof are in the image of (Dic1) (for this section they are: Fock polynomials tensored with functions modulo $\mathfrak m$
at split places and the vacuum elsewhere).
\emph{Resolution.} No dictionary to the formalisation is needed. \TheDocumentCap{} uses the cited representation of \cref{p3:def:weilrep}(a); the facts
taken from the literature are listed in \cref{p3:gf:lem:base} (B1)--(B5), and \cref{p3:gf:prop:realisation} identifies the representation with its
coefficient realisation, in which the remaining properties are proved. The verification of (B1), (B2) against the sources is Part~III;
the global splitting \cref{p3:gf:lem:globalsplit} and \cref{p3:gf:lem:splitplace} are proved (Part~III).
\end{remark}

\providecommand{\Sm}{\mathcal S}
\providecommand{\vac}{e}
\providecommand{\Mean}{\operatorname{M}}

\subsection{The cited base and the coefficient realisation of the Weil representation}\label{p3:gf:subsec:construction}

\emph{What is done here.} The Weil representation $\omega_W$ of \cref{p3:def:weilrep}(a) is taken from the literature. \Cref{p3:gf:lem:base} lists
exactly the statements about it that \TheDocument{} takes from there (B1)--(B5); everything else used about $\omega_W$ is proved here or in
\cref{p3:subsec:heis}. The tool is the \emph{coefficient realisation}: a vector $v$ is represented by its coefficient function
$x\mapsto\langle\varrho(x)\vac,v\rangle$ against the Heisenberg translates of the vacuum. In this realisation Schur's lemma is a two-line
computation (a Moyal identity), every operator intertwining $\varrho(y)$ with $\varrho(ky)$ is ``moving the vacuum'',
$\omega(k)v=\Delta(k)\int v(y)\varrho(ky)\vac\,dy$, with $\Delta(k)$ read off from the vacuum coefficient, and the theta functional is
characterised by Fourier analysis on the compact group $\Ah^N/E^N$. The realisation and the proofs follow the formalisation, but the formalisation's model is \emph{not} used as a definition: \cref{p3:gf:subsubsec:realisation} identifies the cited
representation with its coefficient realisation, using only (B1), (B2).

\emph{The abstract part.} \Cref{p3:gf:def:vacuum}--\cref{p3:gf:lem:transport} are statements about an abstract datum $(\mathcal W,\beta,\mu,\vac)$; they are
proved in full and use nothing from the literature.

\subsubsection{The reproducing model}

Throughout this subsection $\mathcal W$ is a second countable locally compact abelian group with a Haar measure $\mu$, and
$\beta\colon\mathcal W\times\mathcal W\to\C^1$ is a continuous bicharacter (multiplicative in each variable) with $\beta(x,x)=1$ for all $x$.
Expanding $\beta(x+y,x+y)=1$ gives $\beta(x,y)\beta(y,x)=1$; hence $\overline{\beta(x,y)}=\beta(y,x)$, $\beta(-x,y)=\beta(y,x)=\beta(x,-y)$.

\begin{definition}[Vacuum]\label{p3:gf:def:vacuum}
A \emph{vacuum} for $(\beta,\mu)$ is a continuous, integrable, even, real-valued function $\vac$ on $\mathcal W$ with $\vac(0)=1$ and
\begin{equation}\label{p3:gf:eq:vacid}
\int_{\mathcal W}\vac(z)\,\vac(x-y-z)\,\beta(z,y)\,\beta(z+y,x)\,d\mu(z)=\vac(y)\,\vac(x)\qquad(x,y\in\mathcal W).
\end{equation}
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}]\label{p3:gf:lem:vacbasic}
A vacuum satisfies $\int\vac^2\,d\mu=1$ and $|\vac|\le1$. In particular $\mu$ is determined by $\vac$.
\end{lemma}

\begin{proof}
At $x=y=0$, \eqref{p3:gf:eq:vacid} reads $\int\vac(z)\vac(-z)\,dz=1$, and $\vac$ is even and real. At $x=y$ the integrand has absolute
value $|\vac(z)|\,|\vac(-z)|=\vac(z)^2$, so $\vac(x)^2\le\int\vac^2=1$.
\end{proof}

\begin{definition}[The model]\label{p3:gf:def:model}
Let $\vac$ be a vacuum for $(\beta,\mu)$. The \emph{model} $\Sm=\Sm(\mathcal W,\beta,\vac)$ is the space of integrable functions
$v\colon\mathcal W\to\C$ such that
\begin{equation}\label{p3:gf:eq:repro}
v(x)=\int_{\mathcal W}v(y)\,\beta(y,x)\,\vac(x-y)\,d\mu(y)\qquad\text{for every }x\in\mathcal W,
\end{equation}
with the norm $\|v\|=\int|v|\,d\mu$. For $v,w\in\Sm$ put $\langle v,w\rangle=\int\overline{v}\,w\,d\mu$, and for $a\in\mathcal W$ let
$(\varrho(a)v)(x)=\beta(a,x)\,v(x-a)$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace The model]\label{p3:gf:lem:model}
The model $\Sm$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item Every $v\in\Sm$ is continuous and $|v(x)|\le\|v\|$; two elements of $\Sm$ that agree almost everywhere are equal; $\Sm$ is a
 Banach space; point evaluations are continuous linear forms.
\item $\langle\ ,\ \rangle$ is a positive definite Hermitian form on $\Sm$ (conjugate-linear in the first variable), and $|\langle v,w\rangle|\le\|v\|\,\|w\|$.
\item $\vac\in\Sm$, $\|\vac\|=\int|\vac|$, and $\langle\vac,\vac\rangle=1$.
\item Each $\varrho(a)$ maps $\Sm$ isometrically onto $\Sm$, preserves $\langle\ ,\ \rangle$, and $\varrho(a)\varrho(b)=\beta(a,b)\varrho(a+b)$; the map
 $(a,v)\mapsto\varrho(a)v$ is continuous on $\mathcal W\times\Sm$.
\item (\emph{Reproducing property}) $\langle\varrho(x)\vac,v\rangle=v(x)$ for $v\in\Sm$, $x\in\mathcal W$; in particular
 $\langle\vac,v\rangle=v(0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{p3:gf:lem:vacbasic} the kernel $k_x(y)=\beta(y,x)\vac(x-y)$ has $|k_x|\le1$ and depends continuously on $x$; so
\eqref{p3:gf:eq:repro} gives $|v(x)|\le\|v\|$ and, by dominated convergence (sequences suffice, $\mathcal W$ being metrisable), continuity
of $v$. The right side of \eqref{p3:gf:eq:repro} only depends on the class of $v$ in $L^1$, which gives the second claim. If $(v_k)$ is
Cauchy in $\Sm$, let $u$ be its limit in $L^1(\mu)$ and $v(x)=\int u(y)k_x(y)\,dy$. Then $|v_k(x)-v(x)|\le\|v_k-u\|_1\to0$ uniformly, so
$v=u$ almost everywhere (a subsequence of $v_k$ converges to $u$ a.e.); hence $v$ is integrable, satisfies \eqref{p3:gf:eq:repro} (its
right side for $v$ equals that for $u$), and $v_k\to v$ in $\Sm$. The last claim is $|v(x)|\le\|v\|$.

(b) By (a) $v$ is bounded and integrable, hence square integrable, and $|\langle v,w\rangle|\le\sup|v|\cdot\|w\|\le\|v\|\,\|w\|$. If
$\langle v,v\rangle=0$ then the continuous function $|v|^2$ vanishes almost everywhere, hence everywhere (a non-empty open set has positive
Haar measure).

(c) \eqref{p3:gf:eq:repro} for $\vac$ is \eqref{p3:gf:eq:vacid} with $y=0$ (rename $z$ to $y$; $\vac(0)=1$). $\langle\vac,\vac\rangle=1$ is
\cref{p3:gf:lem:vacbasic}.

(d) $\varrho(a)$ is isometric for $\|\ \|$ and for $\langle\ ,\ \rangle$ by translation invariance of $\mu$ and $|\beta|=1$. It preserves
\eqref{p3:gf:eq:repro}: substituting $y=t+a$,
\begin{equation*}
    \begin{aligned}
\int\beta(a,y)v(y-a)\beta(y,x)\vac(x-y)\,dy &= \int\beta(a,t)\beta(t,x)\beta(a,x)\,v(t)\,\vac(x-a-t)\,dt\\
&=\beta(a,x)\int v(t)\beta(t,x-a)\vac(x-a-t)\,dt=\beta(a,x)v(x-a),
    \end{aligned}
\end{equation*}
using $\beta(a,t+a)=\beta(a,t)$ and $\beta(t,x)=\beta(t,x-a)\beta(t,a)$, $\beta(a,t)\beta(t,a)=1$. Next
$(\varrho(a)\varrho(b)v)(x)=\beta(a,x)\beta(b,x-a)v(x-a-b)$ and $\beta(b,-a)=\beta(a,b)$, which gives the relation; with it
$\varrho(-a)\varrho(a)=\beta(-a,a)=1$, so $\varrho(a)$ is onto. Continuity: $\|\varrho(b)v-v\|\le\int|\beta(b,t)-1|\,|v(t)|\,dt+\|v(\cdot-b)-v\|_1$ (substitute $x=t+b$ in the first term,
$\beta(b,t+b)=\beta(b,t)$); the first term tends to $0$ as $b\to0$ by dominated convergence, the second by continuity of translation in
$L^1(\mu)$ (true for continuous compactly supported functions by uniform continuity, and these are dense). Since
$\varrho(a)=\beta(-a_0,a)^{-1}\varrho(a_0)\varrho(a-a_0)$ and $\varrho(a_0)$ is an isometry,
$\|\varrho(a)v-\varrho(a_0)v\|\le|\beta(-a_0,a)-1|\,\|v\|+\|\varrho(a-a_0)v-v\|\to0$ as $a\to a_0$. Joint continuity follows because each
$\varrho(a)$ is an isometry.

(e) $\overline{\beta(x,y)\vac(y-x)}=\beta(y,x)\vac(x-y)$ ($\vac$ real and even), so $\langle\varrho(x)\vac,v\rangle$ is the right side of
\eqref{p3:gf:eq:repro}.
\end{proof}

For a family of isometries $R(a)$ ($a\in\mathcal W$) of a Banach space $X$ with $R(a)R(b)=\beta(a,b)R(a+b)$ and $(a,\xi)\mapsto R(a)\xi$
continuous, and $v\in\Sm$, put
\[
R[v]\xi=\int_{\mathcal W}v(y)\,R(y)\xi\,d\mu(y)\qquad(\xi\in X)
\]
(a Bochner integral; $\|R[v]\xi\|\le\|v\|\,\|\xi\|$). Bounded linear maps pass under the integral.

\begin{lemma}[\AnalysisTag{REP}\enspace Superposition, Moyal identity, Schur's lemma]\label{p3:gf:lem:schur}
Let $v,w\in\Sm$.
\begin{enumerate}[label=(\alph*)]
\item $\varrho[v]\vac=v$. Hence for every bounded linear (or conjugate-linear) map $T$ from $\Sm$ to a Banach space,
 $Tv=\int v(y)\,T(\varrho(y)\vac)\,dy$ (resp.\ $\int\overline{v(y)}\,T(\varrho(y)\vac)\,dy$); in particular $T$ is determined by the vectors $T(\varrho(y)\vac)$, $y\in\mathcal W$,
 and the closed span of $\{\varrho(y)\vac\}$ is $\Sm$.
\item $\varrho[v]w=w(0)\,v$.
\item A bounded operator $T$ on $\Sm$ commuting with every $\varrho(y)$ is the scalar $(T\vac)(0)=\langle\vac,T\vac\rangle$.
\item A bounded sesquilinear form $B$ on $\Sm$ with $B(\varrho(x)f,\varrho(x)g)=B(f,g)$ for all $x,f,g$ equals $B(\vac,\vac)\langle\ ,\ \rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Evaluation at $x$ is continuous, so $(\varrho[v]\vac)(x)=\int v(y)\beta(y,x)\vac(x-y)\,dy=v(x)$. Then $Tv=T\varrho[v]\vac=\int v(y)T(\varrho(y)\vac)\,dy$.

(b) Both sides are bounded and linear in $v$ and in $w$, so by (a) (applied in each variable) it suffices to take $v=\varrho(a)\vac$,
$w=\varrho(b)\vac$. Then $(\varrho(y)w)(x)=\beta(y,b)\beta(y+b,x)\vac(x-y-b)$ and the value of the left side at $x$ is
$I=\int\beta(a,y)\vac(y-a)\beta(y,b)\beta(y+b,x)\vac(x-y-b)\,dy$. Substitute $y=a-u$ and use that $\vac$ is even:
\[
I=\beta(a,b)\beta(a+b,x)\int\vac(u)\,\vac\bigl((a+b-x)-u\bigr)\,\beta(u,a)\beta(b,u)\beta(x,u)\,du .
\]
With $X=a-x$, $Y=-b$ we have $X-Y=a+b-x$ and $\beta(u,Y)\beta(u+Y,X)=\beta(u,a-b-x)\beta(Y,X)=\beta(u,a)\beta(b,u)\beta(x,u)\beta(-b,a-x)$, so
\eqref{p3:gf:eq:vacid} gives $I=\beta(a,b)\beta(a+b,x)\beta(-b,a-x)^{-1}\vac(b)\vac(a-x)$. As $\beta(-b,a-x)=\beta(a-x,b)=\beta(a,b)\beta(b,x)$,
$I=\beta(a,x)\vac(b)\vac(x-a)=w(0)\,v(x)$.

(c) $T\varrho[v]=\varrho[v]T$, so $Tv=T\varrho[v]\vac=\varrho[v]T\vac=(T\vac)(0)\,v$ by (a), (b); and $(T\vac)(0)=\langle\vac,T\vac\rangle$ by \cref{p3:gf:lem:model}(e).

(d) The map $\ell(u)=\overline{B(u,\vac)}$ is a bounded linear form. By (a) for $\varrho[\vac]\vac=\vac$ in the second variable, invariance,
the substitution $y\mapsto-y$ and $\vac$ even and real,
$B(f,\vac)=\int\vac(y)B(f,\varrho(y)\vac)\,dy=\int\vac(y)B(\varrho(-y)f,\vac)\,dy=\int\vac(y)B(\varrho(y)f,\vac)\,dy$ (here
$\varrho(-y)\varrho(y)=1$), i.e.\ $\overline{B(f,\vac)}=\ell(\varrho[\vac]f)=f(0)\ell(\vac)$ by (b). So $B(f,\vac)=B(\vac,\vac)\overline{f(0)}=B(\vac,\vac)\langle f,\vac\rangle$.
Applying this to $\varrho(-y)f$: $B(f,\varrho(y)\vac)=B(\varrho(-y)f,\vac)=B(\vac,\vac)\overline{f(y)}=B(\vac,\vac)\langle f,\varrho(y)\vac\rangle$
(note $(\varrho(-y)f)(0)=f(y)$ and $\langle f,\varrho(y)\vac\rangle=\overline{f(y)}$). Both sides of the claim are bounded and linear in $g$; conclude by (a).
\end{proof}

\subsubsection{Weil operators}

\begin{definition}[Multiplier action]\label{p3:gf:def:multaction}
Let a topological group $G$ act continuously on $\mathcal W$ by automorphisms preserving $\beta$ and $\mu$. A \emph{multiplier} is a
continuous $\Delta\colon G\to\C$ with $\Delta(1)=1$ and $\Delta(g^{-1})=\overline{\Delta(g)}$. Its \emph{cocycle} is
\begin{equation}\label{p3:gf:eq:cocycle}
c(g,h)=\Delta(g)\Delta(h)\Delta((gh)^{-1})\iint\vac(hx)\,\vac(ghy)\,\beta(x,y)\,\vac(x+y)\,d\mu(x)\,d\mu(y)
\end{equation}
(absolutely convergent: $\vac$ is bounded and integrable). The \emph{Weil operator} of $g$ is
\[
\omega(g)v=\Delta(g)\,\varrho_g[v]\vac=\Delta(g)\int v(y)\,\varrho(gy)\vac\,d\mu(y),\qquad\varrho_g(y):=\varrho(gy).
\]
\end{definition}

Since $g$ preserves $\beta$, $\varrho_g$ satisfies the Heisenberg relation, so $\varrho_g[\,\cdot\,]$ is defined; $\|\omega(g)\|\le|\Delta(g)|\,\|\vac\|$.

\begin{proposition}[\AnalysisTag{REP}\enspace Weil operators]\label{p3:gf:prop:weilop}
In the situation of \cref{p3:gf:def:multaction}:
\begin{enumerate}[label=(\alph*)]
\item $\omega(g)\varrho(a)=\varrho(ga)\omega(g)$ and $\omega(1)=1$.
\item $\omega((gh)^{-1})\,\omega(g)\,\omega(h)=c(g,h)$ for all $g,h\in G$.
\item[(b$'$)] $\langle u,\omega(g)w\rangle=\langle\omega(g^{-1})u,w\rangle$ for all $g$. If $c(g,1)=1$ for all $g$, then each $\omega(g)$ is invertible with inverse
 $\omega(g^{-1})$ and unitary, $\omega(g)\omega(h)=c(g,h)\,\omega(gh)$, and $|c(g,h)|=1$.
\end{enumerate}
Assume now $c\equiv1$. Then:
\begin{enumerate}[label=(\alph*),resume]
\item $\omega$ is a homomorphism from $G$ to the invertible operators of $\Sm$; each $\omega(g)$ preserves $\langle\ ,\ \rangle$, and
 $\langle u,\omega(g)w\rangle=\langle\omega(g^{-1})u,w\rangle$.
\item $\omega(g)v=\Delta(g)\int v(g^{-1}y)\,\varrho(y)\vac\,dy$, and $(\omega(g)v)(x)=\Delta(g)\int v(y)\beta(gy,x)\vac(x-gy)\,dy$.
 If $\vac(gy)=\vac(y)$ for all $y$, then $(\omega(g)v)(x)=\Delta(g)\,v(g^{-1}x)$.
\item $\overline{\Delta(g)}\,(\omega(g)\vac)(0)=1$; equivalently $|\Delta(g)|^2\int\vac(y)\vac(gy)\,dy=1$.
\item If $G$ is first countable, $(g,v)\mapsto\omega(g)v$ is continuous on $G\times\Sm$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $L$ be a bounded linear map $\Sm\to\Sm$ with $L\varrho(a)=\varrho(ka)L$ for all $a$ (some $k\in G$, possibly $L=1$, $k=1$). Then for
$v,\xi\in\Sm$,
\begin{equation}\label{p3:gf:eq:move}
\varrho_g[\varrho(a)v]\xi=\int\beta(a,t)v(t)\varrho(gt+ga)\xi\,dt=\varrho(ga)\varrho_g[v]\xi ,
\end{equation}
by the substitution $y=t+a$, $\beta(a,t+a)=\beta(a,t)$ and $\varrho(ga)\varrho(gt)=\beta(ga,gt)\varrho(ga+gt)=\beta(a,t)\varrho(gt+ga)$. With $\xi=\vac$
this is (a). $\omega(1)v=\varrho[v]\vac=v$ by \cref{p3:gf:lem:schur}(a).

(b) Write $P_k(w)\xi=\varrho_k[w]\xi$. \emph{Rule:} $P_k(P_l(w)v)\xi=P_{kl}(w)\bigl(P_k(v)\xi\bigr)$. Indeed $L\colon u\mapsto P_k(u)\xi$ is bounded
linear and, by \eqref{p3:gf:eq:move}, $L\varrho(z)=\varrho(kz)L$; so $L(P_l(w)v)=\int w(y)L(\varrho(ly)v)\,dy=\int w(y)\varrho(kly)Lv\,dy$.
By (a) the operator $T=\omega((gh)^{-1})\omega(g)\omega(h)$ satisfies $T\varrho(a)=\varrho(a)T$, so $T=(T\vac)(0)$ by \cref{p3:gf:lem:schur}(c). Now
$T\vac=\Delta(g)\Delta(h)\Delta((gh)^{-1})X$ with $X=P_{(gh)^{-1}}\bigl(P_g(P_h(\vac)\vac)\vac\bigr)\vac$. The rule (twice) and
\cref{p3:gf:lem:schur}(b) give
\[
X=P_{h^{-1}}\bigl(P_h(\vac)\vac\bigr)Y=P_1(\vac)\bigl(P_{h^{-1}}(\vac)Y\bigr)=\bigl(P_{h^{-1}}(\vac)Y\bigr)(0)\cdot\vac,\qquad Y=P_{(gh)^{-1}}(\vac)\vac .
\]
Since $\mu$ is $G$-invariant, $(P_k(w)\xi)(x)=\int w(k^{-1}y)(\varrho(y)\xi)(x)\,dy$. Hence, $$Y(-x)=\int\vac(ghy)\beta(y,-x)\vac(-x-y)\,dy=\int\vac(ghy)\beta(x,y)\vac(x+y)\,dy$$
and $(P_{h^{-1}}(\vac)Y)(0)=\int\vac(hx)\beta(x,0)Y(-x)\,dx$, which is the double integral in \eqref{p3:gf:eq:cocycle}; with $\vac(0)=1$,
$(T\vac)(0)=c(g,h)$.

(b$'$) and (c). The adjoint formula is computed below without using $c$. By (b) with the pair $(k^{-1},1)$: $\omega(k)\omega(k^{-1})=c(k^{-1},1)=1$ for every $k$; so each $\omega(k)$ is invertible with inverse
$\omega(k^{-1})$ (if $c(\cdot,1)\equiv1$), and (b) becomes $\omega(g)\omega(h)=c(g,h)\omega(gh)$; with $c\equiv1$ this is (c). Using $\langle u,\varrho(y)\vac\rangle=\overline{u(y)}$ and invariance of $\mu$,
$\langle u,\omega(g)w\rangle=\Delta(g)\int w(g^{-1}y)\overline{u(y)}\,dy$ and $\langle w,\omega(g^{-1})u\rangle=\overline{\Delta(g)}\int u(gy)\overline{w(y)}\,dy$;
these are complex conjugates, i.e.\ $\langle u,\omega(g)w\rangle=\langle\omega(g^{-1})u,w\rangle$, which with $\omega(g^{-1})=\omega(g)^{-1}$ is unitarity
(on $\Sm$, which is not complete for $\langle\ ,\ \rangle$, ``unitary'' means invertible and preserving $\langle\ ,\ \rangle$). Then
$c(g,h)=\omega((gh)^{-1})\omega(g)\omega(h)$ preserves $\langle\vac,\vac\rangle=1$, so $|c(g,h)|=1$.

(d) The first formula is the substitution $y\mapsto g^{-1}y$; the second is evaluation at $x$. If $\vac\circ g=\vac$ then
$\beta(gy,x)\vac(x-gy)=\beta(y,g^{-1}x)\vac(g^{-1}x-y)$ and the integral is \eqref{p3:gf:eq:repro} at $g^{-1}x$.

(e) Let $T=\omega(g)$; it is onto, preserves $\langle\ ,\ \rangle$ and $T\varrho(y)=\varrho(gy)T$. Take $u$ with $Tu=\vac$. Then
$\varrho_g[v]\vac=\varrho_g[v]Tu=T\varrho[v]u=u(0)\,Tv$ by \cref{p3:gf:lem:schur}(b), and $u(0)=\langle\vac,u\rangle=\langle T\vac,Tu\rangle=\overline{(T\vac)(0)}$.
For $v=\vac$: $\omega(g)\vac=\Delta(g)\overline{(\omega(g)\vac)(0)}\,\omega(g)\vac$, and $\omega(g)\vac\ne0$ (it has $\langle\ ,\ \rangle$-norm $1$).
The equivalent form follows from (d): $(\omega(g)\vac)(0)=\Delta(g)\int\vac(y)\vac(-gy)\,dy$.

(f) For fixed $v$, $g\mapsto\varrho_g[v]\vac=\int v(y)\varrho(gy)\vac\,dy$ is continuous by dominated convergence (the integrand is continuous in $g$
and bounded by $|v(y)|\,\|\vac\|$), and $\Delta$ is continuous. Joint continuity follows from $\|\omega(g)\|\le|\Delta(g)|\,\|\vac\|$, which
is locally bounded.
\end{proof}

\subsubsection{Orthogonal sums and transport}

\begin{lemma}[\AnalysisTag{REP}\enspace Orthogonal sums]\label{p3:gf:lem:sum}
Let $(\mathcal W_i,\beta_i,\mu_i,\vac_i)$, $i=1,2$, be as above, $\mathcal W=\mathcal W_1\times\mathcal W_2$, $\beta=\beta_1\beta_2$, $\mu=\mu_1\times\mu_2$,
$\vac=\vac_1\otimes\vac_2$.
\begin{enumerate}[label=(\alph*)]
\item $\vac$ is a vacuum for $(\beta,\mu)$; for $v_i\in\Sm_i$, $v_1\otimes v_2\in\Sm$, $\|v_1\otimes v_2\|=\|v_1\|\,\|v_2\|$,
 $\langle v_1\otimes v_2,w_1\otimes w_2\rangle=\langle v_1,w_1\rangle\langle v_2,w_2\rangle$, $\varrho(y_1,y_2)(v_1\otimes v_2)=\varrho_1(y_1)v_1\otimes\varrho_2(y_2)v_2$,
 and the span of the $v_1\otimes v_2$ is dense in $\Sm$.
\item If $G$ acts on both with multipliers $\Delta_1,\Delta_2$ and cocycles $c_1,c_2$, then $G$ acting diagonally with $\Delta_1\Delta_2$ has cocycle
 $c_1c_2$, and if $c_1=c_2=1$, $\omega(g)(v_1\otimes v_2)=\omega_1(g)v_1\otimes\omega_2(g)v_2$. The same holds for $G_1\times G_2$ acting factorwise.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) All integrals factor (Fubini; everything is absolutely integrable). \eqref{p3:gf:eq:vacid} and \eqref{p3:gf:eq:repro} for $\vac$, resp.\
$v_1\otimes v_2$, are the products of those of the factors; the other identities are immediate. Density: $\varrho(y)\vac=\varrho_1(y_1)\vac_1\otimes\varrho_2(y_2)\vac_2$,
and these span a dense subspace by \cref{p3:gf:lem:schur}(a). (b) The double integral in \eqref{p3:gf:eq:cocycle} factors. For the last
formula evaluate both sides at a point $x$ with \cref{p3:gf:prop:weilop}(d) and use Fubini.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Transport]\label{p3:gf:lem:transport}
Let $(\mathcal W',\beta',\mu',\vac')$ be another datum and $\varphi\colon\mathcal W'\to\mathcal W$ an isomorphism of topological groups with
$\vac\circ\varphi=\vac'$ and either $\beta(\varphi x,\varphi y)=\beta'(x,y)$ for all $x,y$ (\emph{linear case}) or
$\beta(\varphi x,\varphi y)=\overline{\beta'(x,y)}$ (\emph{conjugate case}). Then $\mu\circ\varphi=\mu'$, and $\varphi^*v=v\circ\varphi$ (linear case),
resp.\ $\varphi^*v=\overline{v\circ\varphi}$ (conjugate case), is an isometric linear, resp.\ conjugate-linear, bijection $\Sm\to\Sm'$ with
$\varphi^*\vac=\vac'$, $\langle\varphi^*v,\varphi^*w\rangle=\langle v,w\rangle$ (resp.\ $\overline{\langle v,w\rangle}$) and
$\varphi^*\circ\varrho(\varphi y)=\varrho'(y)\circ\varphi^*$.
\end{lemma}

\begin{proof}
$\mu\circ\varphi$ is a Haar measure on $\mathcal W'$ with $\int\vac'^2\,d(\mu\circ\varphi)=\int\vac^2\,d\mu=1$, so it is $\mu'$ by
\cref{p3:gf:lem:vacbasic} (applied to $\vac'$, which is a vacuum for $\mu'$). The rest is the substitution $y=\varphi(y')$ in
\eqref{p3:gf:eq:repro}; in the conjugate case one conjugates \eqref{p3:gf:eq:repro} and uses that $\vac$ is real.
\end{proof}

\subsubsection{The adelic datum of a space; the cited base}\label{p3:gf:subsubsec:realisation}

Let $V=(J,x)$ be a space of rank $N$ with signs $\varepsilon$ (\cref{p3:def:space}). On $\mathcal W_V=\Ah_E^N$ let $h_\varepsilon$ be the
Hermitian form $h_\varepsilon(u,u')=\sum_i\varepsilon_i\bar u_iu'_i$ at the infinite places and $\sum_i\bar u_iu'_i$ at the finite places
(the form of $J$ in the coordinates given by $x$), and let $\psi_E=\psiA\circ\mathrm{Tr}_{E/\Ep}$ be the standard character of $\Ah_E/E$. Put
\begin{equation*}
    \begin{aligned}
\beta_V(u,u') &= \psi_E\bigl(\tfrac12\,\jmath\,h_\varepsilon(u',u)\bigr)=\psiA\bigl(\tfrac12\langle\!\langle u,u'\rangle\!\rangle\bigr),\\
\vac(u) &=\exp\Bigl(-\pi\sum_{\tau\in\Phi}\Im\tau(\jmath)\,|u_\tau|^2\Bigr)\cdot
\begin{cases}\psi_{E,f}\bigl(-\tfrac14\,u_f^{\mathsf H}u_f\bigr)&u_f\in\alpha\Ohat^N,\\0&\text{otherwise,}\end{cases}
    \end{aligned}
\end{equation*}
where $u_\tau\in\C^N$ is the component at $\tau$, $|\cdot|$ the Euclidean norm, and $\langle\!\langle\ ,\ \rangle\!\rangle$ the symplectic form of
\cref{p3:subsec:weilrep}. ($\beta_V(u,u)=1$ because $\jmath h_\varepsilon(u,u)$ has trace $0$ to $\Ep$.) The group $G=G_\infty\times G_f$ of $V$
acts on $\mathcal W_V$ by matrices; it preserves $h_\varepsilon$, hence $\beta_V$, and Haar measure ($|\det g|=1$). Let $\mu_V$ be the Haar measure with
$\int|\vac|^2d\mu_V=1$, $L=\Ohat^N$, and for $g\in G$
\[
\Delta(g)=\Delta_f(g_f)\prod_{\tau\in\Phi}\overline{\det d_\tau(g)},\qquad \Delta_f(g_f)=\upsilon(\det u)\,|\det u|^{-1/2}\ \ (u\in\GL_N(\Af),\ uL=L\cap g_f^{-1}L),
\]
$d_\tau(g)$ the block of $g_\tau\in\U(\diag\varepsilon)$ on the coordinates of sign $-1$ ($\upsilon$ extended by $1$ at the infinite places). A pair
$(V,V')$ gives the space $W=\Hom(V,V')$ of rank $nn'$ in frame coordinates: $\mathcal W_W=M_{n'\times n}(\Ah_E)$ with $h(X,Y)=\tr(SX^{\mathsf H}S'Y)$,
$S,S'$ the sign matrices at the infinite places and $1$ at the finite places, rational vectors $\Lambda_W=\{x'^{-1}Ax:A\in M_{n'\times n}(E)\}$, and
$(g,h)$ acting by $X\mapsto hXg^{-1}$; everything in this subsection applies to it.

\begin{lemma}[\AnalysisTag{REP}\enspace Cited base]\label{p3:gf:lem:base}
For every space $V$ as above:
\begin{enumerate}[label=(B\arabic*)]
\item (\emph{Heisenberg representation and vacuum.}) (a) There is an irreducible unitary representation $\varrho$ of the Heisenberg group of
 $(\mathcal W_V,\beta_V)$ on a Hilbert space $H_V$, $\varrho(x)\varrho(y)=\beta_V(x,y)\varrho(x+y)$, strongly continuous, unique up to isomorphism
 (Stone--von Neumann). (b) It is square integrable: $\int|\langle\varrho(x)u,v\rangle|^2\,d\mu_V(x)=\|u\|^2\|v\|^2$. (c) There is a unit vector
 $\phi^0$ (the vacuum) with $\langle\varrho(x)\phi^0,\phi^0\rangle=\vac(x)$ for all $x$.
\item (\emph{Weil representation.}) $\omega_V$ is a strongly continuous unitary representation of $G$ on $H_V$ with
 $\omega_V(g)\varrho(y)\omega_V(g)^{-1}=\varrho(gy)$, normalised by its vacuum coefficient $\langle\phi^0,\omega_V(g)\phi^0\rangle=\overline{\Delta(g)}^{\,-1}$
 (see \cref{p3:gf:lem:globalsplit}); its comparison with the splittings of Kudla and Harris--Kudla--Sweet (attached to $\upsilon^{-1}$, not $\upsilon$, in the cases computed there) is \cref{p3:gf:rem:whichsplitting}, which no proof uses.
\item (\emph{Theta functional.}) A theta functional of $V$ (\cref{p3:gf:def:thetafunctional}) is invariant under $\omega_V(\gamma)$, $\gamma\in\Gamma_V$.
\item (\emph{Archimedean data.}) $=$ \cref{p3:gf:fockinputs}(F1): at each real place the archimedean factor is the Fock model there, $G_\infty$ acts as in (W4),
 and the coefficient of a polynomial Fock vector is a polynomial times the Gaussian; in particular polynomial Fock vectors lie in $H^1_V$ of
 \cref{p3:gf:prop:realisation}.
\item (\emph{Split places.}) The Schr\"odinger model at a split place, \cref{p3:gf:lem:splitplace}.
\end{enumerate}
\end{lemma}

\emph{Sources and status.}
(B1)(a),(b): \cite[n$^\circ$~4, p.~149; n$^\circ$~8, (12), pp.~154--155; Th\'eor\`eme~1, n$^\circ$~10, p.~157]{Weil1964}, applied to the
locally compact abelian group $G=\mathbb X(\Ah)$ of a polarisation (irreducibility is Th\'eor\`eme~1, the commutant being the scalars; the
identity of (b) is the isometry of Weil's map $W$ in (12), $W^{-1}(P\otimes\bar Q)(w)=(P,U(w)Q)$). Weil's Heisenberg cocycle differs from
$\beta_V$ by the second-degree character $\psi(\frac12[x,x^*])$ (Weil's cocycle $F$ is (3) of \cite[n$^\circ$~3, p.~148]{Weil1964}), which changes neither statement. The
identity (b) holds for some Haar measure with constant $1$, hence for $\mu_V$ with some constant $c$; applied to $u=v=\phi^0$ it gives
$c=\int|\vac|^2d\mu_V=1$ by (c) and the normalisation of $\mu_V$. The uniqueness up to isomorphism (Stone--von Neumann) is not in Weil.
Locally it is: at a $p$-adic place, \cite[Ch.~2, I.2, Th\'eor\`eme, p.~28; proof I.5, p.~30]{MoeglinVignerasWaldspurger1987} (one smooth irreducible
representation of the Heisenberg group with given central character, up to isomorphism; the book treats only non-archimedean and finite fields,
Ch.~2, I.1, p.~27); at a real place, \cite[1.6, p.~37]{Davidson1987} (every unitary representation with the given central character is a multiple
of the Fock representation; proof sketched there). The adelic statement (with the restricted product) is proved below, \cref{p3:gf:thm:svn,p3:gf:cor:factor}.
(B1)(c): at a finite place, \cite[n$^\circ$~36, pp.~186--187; n$^\circ$~38, p.~188]{Weil1964} (the integral lift fixes the characteristic
function of a self-dual lattice in a split model), the coefficient then being computed from the formula of n$^\circ$~4; at a real place the
vacuum line is \cite[Prop.~2.2.33, p.~173]{LionVergne1980}. At a $p$-adic place of residual characteristic $\ne2$ the same fact is also
\cite[Ch.~2, II.8, (D), p.~42; II.10, Lemme and its proof, pp.~43--44]{MoeglinVignerasWaldspurger1987} (lattice model: the stabiliser $K$ of a self-dual
lattice $A$ acts by $f\mapsto f(g^{-1}\cdot)$, this splitting lies in the metaplectic group, and in a Schr\"odinger model the fixed vector is the
characteristic function of $X^*\cap A$), and for unramified dual pairs \cite[Ch.~5, I.1, pp.~99--100]{MoeglinVignerasWaldspurger1987}
($A=L_1\otimes L_2$ for self-dual lattices $L_i$, and the stabilisers $K_i$ of $L_i$ embedded in the covers by the lattice-model splitting). The computation carrying these vectors to the coefficient $\vac$ (choice of a
symplectic basis of $\alpha L$, resp.\ of the complex structure from $\jmath$ and the signs) is not printed in the sources; it is replaced
below by the vacuum projection (\cref{p3:gf:lem:vacproj}, item (ii) after \cref{p3:gf:cor:factor}).
(B2): the metaplectic group and its action are \cite[n$^\circ$~37, pp.~187--188; n$^\circ$s~38--39, pp.~188--190]{Weil1964} (Weil's
$\mathrm{Mp}(X)_{\Ah}$, a $\C^1$-extension of the pseudosymplectic group $\mathrm{Ps}(X)_{\Ah}$, identified with $\mathrm{Sp}(X)_{\Ah}$ there, p.~188), and the intertwining relation $\omega_V(g)\varrho(y)\omega_V(g)^{-1}=\varrho(gy)$
is \cite[Th\'eor\`eme~1 and (15), p.~157]{Weil1964}. The splitting is the one with vacuum coefficient $\overline{\Delta}^{-1}$.
Its comparison with the splittings attached to a splitting character in the sense of Kudla and Harris--Kudla--Sweet is
\cref{p3:gf:rem:whichsplitting}, which no proof uses: at a real place, for $W$ of rank $2$ and signature $(1,1)$, it is the splitting attached to
$\upsilon^{-1}$, \emph{not} $\upsilon$ (the $\upsilon$-splitting is that of (B2) multiplied by $\det$); at an inert place, for a split $W$ with a
standard lattice, its vacuum coefficient on the Siegel--Levi elements has the sign of Kudla's coefficient for $\upsilon_v^{\pm1}$; the identification
for every $W$ and at every place is not proved here. Local splittings attached to a splitting character, at the
places $v$ of $\Ep$ with $E_v$ a field: \cite[Thm.~3.1, p.~378; Cor.~3.2, p.~379; Prop.~4.1, p.~390]{Kudla1994} (all local fields of characteristic $0$,
including $\R$) (recalled in \cite[(1.4)--(1.6), p.~951; (1.13)--(1.16), p.~952]{HKS1996}, non-archimedean only, \cite[p.~948]{HKS1996}); they enter only
that comparison, with the character $\upsilon_v^{-1}$, and only on the Siegel--Levi elements compared there. At the $p$-adic places the existence
of a splitting over each member of a type~I pair (unitary groups included, ramified places included) is also
\cite[Ch.~3, I.1, Th\'eor\`eme, p.~51]{MoeglinVignerasWaldspurger1987} (existence only, no formula and no normalisation). At the places split in $E$
(type~II pairs) the operators and the exponents of $|\det|$ are \cite[Ch.~2, III.1, pp.~44--45]{MoeglinVignerasWaldspurger1987}, ``for a suitable
splitting''; which splitting is the one of (B2) is \cref{p3:gf:lem:splitplace} (proved). No opened source treats the global splitting; the global statement, with the exact vacuum coefficient, is
\cref{p3:gf:lem:globalsplit} below, proved there using the Levi law \cref{p3:gf:lem:levilaw}. That the formula for $\Delta$ defines a representation at all (cocycle $1$) is proved in \TheDocument{}
(\cref{p3:gf:rem:consistency}).
(B3): \cite[n$^\circ$~41, Th\'eor\`eme~6 and (39), p.~193]{Weil1964} for $\theta(\varphi)=\sum_{\xi}\varphi(\xi)$ in a Schr\"odinger model
(invariance under the lift $r_k$ of $\mathrm{Sp}(\mathbb W)(E^+)$; take $k=E^+$, $X=\mathbb X$, $X^*\cong\mathbb Y$ via $\psiA\circ\langle\!\langle\ ,\ \rangle\!\rangle$),
which is a theta functional in the sense of \cref{p3:gf:def:thetafunctional} up to a non-zero scalar by \cref{p3:gf:prop:theta}(b) (it is
$\varrho(\Lambda_V)$-invariant; for the domain see the paragraph ``Weil's functional'' after \cref{p3:gf:def:thetaV}). The invariance of $\theta_V$ under
$\omega_V(\gamma)$ is the third assertion of \cref{p3:gf:lem:globalsplit}, proved there with the Levi law \cref{p3:gf:lem:levilaw}
(proved); so (B3), as used here, is a consequence of that lemma and not an independent open input. From it $\omega_V(\gamma)=r_k(\gamma)$ follows. (Over $\R$ with a lattice the theta functional is invariant only up to an eighth root of unity,
\cite[2.2.21, p.~165; 2.2.30, p.~170]{LionVergne1980}; exact invariance is adelic.)
(B4): base item (F1) of \cref{p3:gf:fockinputs} (one statement; sources there). (B5): see \cref{p3:gf:lem:splitplace}; for type~II pairs,
\cite[Ch.~2, III.1, pp.~44--45]{MoeglinVignerasWaldspurger1987} gives, for a suitable splitting, $\omega_\psi(h_1,h_2)f(x_1\otimes x_2)=|\det h_1|^{-m_2/2}
|\det h_2|^{-m_1/2}f(h_1^{-1}x_1\otimes h_2^{-1}x_2)$ on $\cS(X_1\otimes X_2)$, $m_i=\dim X_i$; with $h_1=h\in\GL_{n'}$, $h_2=(g^{-1})^{\mathsf T}$ these are the
exponents $|\det h|^{-n/2}|\det g|^{n'/2}$ of \cref{p3:gf:lem:splitplace}. The characters $\chi_a$, $\chi_b$
(the splitting fixed by the vacuum coefficient of (B2)) are proved after \cref{p3:gf:lem:splitplace} (\cref{p3:gf:lem:schrA}).

\emph{Proof of the remaining parts of (B1), (B2).} The two remaining items are proved by the following four statements, proved
here from the abstract part (\cref{p3:gf:lem:model,p3:gf:lem:schur,p3:gf:prop:weilop,p3:gf:lem:sum}) and the local computations
(\cref{p3:gf:loc:cocycle}; they are printed below, in the subsection on the local computations, and rest only on the abstract part, not on (B1), (B2),
so the forward reference is not circular); no further source is used. \emph{Idea.} In any representation $\sigma$ of the Heisenberg group the operator
$P_\sigma=\int\vac(x)\sigma(x)\,dx$ is the orthogonal projection onto the ``vacuum vectors'': by the vacuum identity \eqref{p3:gf:eq:vacid},
$P_\sigma\sigma(y)P_\sigma=\vac(y)P_\sigma$, so every unit vector in its range has coefficient exactly $\vac$; a model with a cyclic vector of
coefficient $\vac$ is the coefficient model, and an operator moving the Heisenberg operators by $g$ is $\omega(g)$ times a scalar that is read off
from one vacuum coefficient. A Fourier computation with Gaussians and lattices gives $\int\|P_\sigma\sigma(x)^*\xi\|^2dx=\|\xi\|^2$, so $P_\sigma\ne0$:
this is the Stone--von Neumann theorem in the form needed, for the adelic group and for any set of places.

Throughout, $(\mathcal W,\beta,\mu,\vac)$ is an abstract datum with a vacuum as in \cref{p3:gf:def:vacuum}, $\Sm$ its model. A
\emph{$\beta$-representation} is a map $\sigma$ from $\mathcal W$ to the unitary operators of a Hilbert space $H$ (inner product conjugate-linear
in the first variable), strongly continuous, with $\sigma(x)\sigma(y)=\beta(x,y)\sigma(x+y)$. Then $\sigma(0)=1$ ($\sigma(0)^2=\sigma(0)$ and
$\sigma(0)$ is invertible) and $\sigma(x)^*=\sigma(x)^{-1}=\sigma(-x)$ (as $\beta(x,-x)=\beta(x,x)^{-1}=1$). For instance $\varrho$ on the Hilbert
completion $\overline{\Sm}$ of $(\Sm,\langle\ ,\ \rangle)$ is one (\cref{p3:gf:lem:model}(d); $\|\varrho(a)v-v\|_{\overline\Sm}\le\|\varrho(a)v-v\|$ by
\cref{p3:gf:lem:model}(b)). Two identities are used repeatedly: for $x,y\in\mathcal W$,
\begin{equation}\label{p3:gf:eq:conjsigma}
\sigma(x)\sigma(y)\sigma(x)^*=\beta(x,y)^2\sigma(y),\qquad \langle\sigma(x)u,\sigma(y)u'\rangle=\beta(y,x)\,\langle\sigma(x-y)u,u'\rangle .
\end{equation}
(First: $\sigma(x)\sigma(y)\sigma(-x)=\beta(x,y)\beta(x+y,-x)\sigma(y)$ and $\beta(x+y,-x)=\beta(y,-x)=\beta(x,y)$. Second:
$\sigma(-y)\sigma(x)=\beta(-y,x)\sigma(x-y)$ and $\overline{\beta(-y,x)}=\beta(y,x)$.)

\begin{lemma}[\AnalysisTag{REP}\enspace The vacuum projection]\label{p3:gf:lem:vacproj}
Let $\sigma$ be a $\beta$-representation on $H$ and $P_\sigma\xi=\int_{\mathcal W}\vac(x)\,\sigma(x)\xi\,d\mu(x)$ (a Bochner integral).
\begin{enumerate}[label=(\alph*)]
\item $P_\sigma\sigma(y)P_\sigma=\vac(y)P_\sigma$ for every $y$, and $P_\sigma$ is an orthogonal projection.
\item Every unit vector $\varphi$ in the range of $P_\sigma$ satisfies $\langle\sigma(x)\varphi,\varphi\rangle=\vac(x)$ for all $x$.
\item If $\varphi,\varphi'$ in the range of $P_\sigma$ are orthogonal, then $\langle\sigma(x)\varphi,\sigma(y)\varphi'\rangle=0$ for all $x,y$.
\item In $\overline\Sm$ with $\varrho$, $P_\varrho w=\langle\vac,w\rangle\vac$: its range is $\C\vac$.
\end{enumerate}
\end{lemma}

\begin{proof}
$x\mapsto\vac(x)\sigma(x)\xi$ is continuous with norm $|\vac(x)|\,\|\xi\|$, so $P_\sigma$ is a bounded operator, $\|P_\sigma\|\le\|\vac\|_{L^1}$.
(a) For $\xi\in H$, $P_\sigma\sigma(y)P_\sigma\xi=\iint\vac(x)\vac(z)\sigma(x)\sigma(y)\sigma(z)\xi\,dz\,dx$ (bounded operators pass under Bochner
integrals). Here $\sigma(x)\sigma(y)\sigma(z)=\beta(x,y)\beta(x+y,z)\sigma(x+y+z)$; substitute $z=t-x-y$ and use $\beta(x+y,t-x-y)=\beta(x+y,t)$. The
integrand is bounded in norm by $|\vac(x)|\,|\vac(t-x-y)|\,\|\xi\|$, integrable on $\mathcal W\times\mathcal W$, so by Fubini (applied after pairing
with an arbitrary vector)
\[
P_\sigma\sigma(y)P_\sigma\xi=\int\Bigl[\int\vac(x)\,\vac(t-y-x)\,\beta(x,y)\,\beta(x+y,t)\,d\mu(x)\Bigr]\sigma(t)\xi\,d\mu(t)=\vac(y)\int\vac(t)\sigma(t)\xi\,d\mu(t),
\]
by \eqref{p3:gf:eq:vacid} (read with $(z,y,x)$ there equal to $(x,y,t)$ here). At $y=0$ this is $P_\sigma^2=P_\sigma$. Also
$P_\sigma^*=\int\vac(x)\sigma(-x)\,d\mu(x)=P_\sigma$, since $\vac$ is real and even and $\mu$ is invariant under $x\mapsto-x$. (b) $\varphi=P_\sigma\varphi$,
so $\langle\sigma(x)\varphi,\varphi\rangle=\langle P_\sigma\sigma(x)P_\sigma\varphi,\varphi\rangle=\vac(x)$ ($\vac$ is real). (c) By \eqref{p3:gf:eq:conjsigma} the
inner product is $\beta(y,x)\langle P_\sigma\sigma(x-y)P_\sigma\varphi,\varphi'\rangle=\beta(y,x)\vac(x-y)\langle\varphi,\varphi'\rangle=0$.
(d) On $\Sm$, $P_\varrho w=\varrho[\vac]w=w(0)\vac=\langle\vac,w\rangle\vac$ (\cref{p3:gf:lem:schur}(b), \cref{p3:gf:lem:model}(e)); both sides are continuous
on $\overline\Sm$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\AnalysisTag{ANA}\enspace Comparison of models]\label{p3:gf:lem:compare}
Let $\sigma$ be a $\beta$-representation on $H$, $\varphi\in H$ a unit vector with $\langle\sigma(x)\varphi,\varphi\rangle=\vac(x)$ for all $x$, $H_\varphi$ the
closed span of $\{\sigma(x)\varphi\}$, and $c_\xi(x)=\langle\sigma(x)\varphi,\xi\rangle$ for $\xi\in H$.
\begin{enumerate}[label=(\alph*)]
\item Each $c_\xi$ is continuous, $|c_\xi|\le\|\xi\|$, $c_\xi(x)=\int c_\xi(y)\beta(y,x)\vac(x-y)\,d\mu(y)$ for all $x$, and $\int|c_\xi|^2d\mu=\|\xi\|^2$ for
 $\xi\in H_\varphi$.
\item Let $H^1_\varphi=\{\xi\in H_\varphi:c_\xi\in L^1(\mu)\}$. Then $U\colon\xi\mapsto c_\xi$ is a linear bijection $H^1_\varphi\to\Sm$ with
 $\langle U\xi,U\eta\rangle=\langle\xi,\eta\rangle$, $U\sigma(a)=\varrho(a)U$, $U\varphi=\vac$; its inverse is $U^{-1}v=\int v(y)\sigma(y)\varphi\,d\mu(y)$, with
 $\|U^{-1}v\|\le\|v\|$; $H^1_\varphi$ is dense in $H_\varphi$ and contains every $\sigma(a)\varphi$. So $U$ extends to a unitary isomorphism of
 $\beta$-representations $H_\varphi\to\overline\Sm$.
\item Let a group $G$ act on $(\mathcal W,\beta,\mu,\vac)$ with a multiplier $\Delta$ of cocycle $1$ and Weil operators $\omega(g)$
 (\cref{p3:gf:def:multaction}). If $T$ is a bounded operator on $H$ and $g\in G$ satisfy $T\sigma(y)=\sigma(gy)T$ for all $y$ and $T\varphi\in H_\varphi$, then
 $T$ maps $H^1_\varphi$ into itself and
 \[
 U\,T\,U^{-1}=\overline{\Delta(g)}\,\langle\varphi,T\varphi\rangle\;\omega(g)\qquad\text{on }\Sm .
 \]
 In particular, if $\langle\varphi,T\varphi\rangle=\overline{\Delta(g)}^{\,-1}$, then $UTU^{-1}=\omega(g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Continuity and the bound are clear. Let $D$ be the span of the $\sigma(a)\varphi$. By \eqref{p3:gf:eq:conjsigma},
$c_{\sigma(a)\varphi}(x)=\beta(a,x)\vac(x-a)=(\varrho(a)\vac)(x)$; so for $\xi\in D$, $c_\xi$ lies in the span of the $\varrho(a)\vac$, a subspace of
$\Sm$, and satisfies the reproducing identity \eqref{p3:gf:eq:repro}. For $\xi=\sigma(a)\varphi$, $\eta=\sigma(b)\varphi$,
$\int\overline{c_\xi}c_\eta\,d\mu=\langle\varrho(a)\vac,\varrho(b)\vac\rangle=(\varrho(b)\vac)(a)=c_\eta(a)=\langle\xi,\eta\rangle$ (\cref{p3:gf:lem:model}(e)); by
sesquilinearity $\xi\mapsto c_\xi$ is an isometry $D\to L^2(\mu)$. For $\xi\in H_\varphi$ take $\xi_k\in D$ with $\xi_k\to\xi$: then $c_{\xi_k}\to c_\xi$
uniformly, and $(c_{\xi_k})$ is Cauchy in $L^2$; its $L^2$-limit equals $c_\xi$ almost everywhere (a subsequence converges a.e.), so
$\|c_\xi\|_2=\|\xi\|$. The kernel $y\mapsto\beta(y,x)\vac(x-y)$ is bounded and integrable, hence in $L^2$, so the reproducing identity passes to the limit.
For general $\xi$, $c_\xi=c_{p\xi}$ with $p$ the orthogonal projection onto $H_\varphi$ (which contains all $\sigma(x)\varphi$).
(b) For $\xi\in H^1_\varphi$, $c_\xi$ is continuous, integrable and reproducing by (a): $c_\xi\in\Sm$. $U$ is injective and preserves inner products by (a)
(polarised). $c_{\sigma(a)\xi}(x)=\langle\sigma(-a)\sigma(x)\varphi,\xi\rangle=\beta(a,x)c_\xi(x-a)$ as in \eqref{p3:gf:eq:conjsigma}, and $\sigma(a)$
preserves $H_\varphi$ and $H^1_\varphi$; $c_\varphi=\vac$. For $v\in\Sm$ let $\xi_v=\int v(y)\sigma(y)\varphi\,d\mu(y)\in H_\varphi$; then
$c_{\xi_v}(x)=\int v(y)(\varrho(y)\vac)(x)\,d\mu(y)=v(x)$ by \eqref{p3:gf:eq:repro}, so $\xi_v\in H^1_\varphi$, $U\xi_v=v$, and
$\|\xi_v\|^2=\langle v,v\rangle\le\|v\|^2$ (\cref{p3:gf:lem:model}(b)). $D\subset H^1_\varphi$ is dense in $H_\varphi$; and $\Sm$ is dense in $\overline\Sm$.
(c) Fix $v\in\Sm$ and put $B(\zeta)=\int v(y)\,\sigma(gy)\zeta\,d\mu(y)$ for $\zeta\in H$; $\|B(\zeta)\|\le\|v\|\,\|\zeta\|$. For $\zeta=U^{-1}w$, $w\in\Sm$: by (b)
$\sigma(gy)U^{-1}w=U^{-1}\varrho(gy)w$, and $U^{-1}$ is bounded from $(\Sm,\|\ \|)$ to $H$, so $B(\zeta)=U^{-1}\varrho_g[v]w$ (notation of
\cref{p3:gf:def:multaction}). Since $\omega(g)\varrho(y)=\varrho(gy)\omega(g)$ and $\omega(g)$ is bounded on $\Sm$, $\omega(g)\varrho[v]u=\varrho_g[v]\omega(g)u$;
with $u=\omega(g^{-1})w$ (\cref{p3:gf:prop:weilop}(c)) and \cref{p3:gf:lem:schur}(b), $\varrho_g[v]w=u(0)\,\omega(g)v$, where
$u(0)=\langle\vac,\omega(g^{-1})w\rangle=\langle\omega(g)\vac,w\rangle$ (\cref{p3:gf:prop:weilop}(c)). Hence
$B(\zeta)=\langle U^{-1}\omega(g)\vac,\zeta\rangle\,U^{-1}\omega(g)v$ for $\zeta\in H^1_\varphi$, and by density and continuity for all $\zeta\in H_\varphi$. Now
$TU^{-1}v=\int v(y)T\sigma(y)\varphi\,d\mu(y)=B(T\varphi)=c_T\,U^{-1}\omega(g)v$ with $c_T=\langle U^{-1}\omega(g)\vac,T\varphi\rangle$. So $T$ maps $H^1_\varphi$ into
itself and $UTU^{-1}=c_T\,\omega(g)$. For $v=\vac$, pairing with $\varphi$: $\langle\varphi,T\varphi\rangle=c_T\langle\vac,\omega(g)\vac\rangle=c_T\,(\omega(g)\vac)(0)=
c_T\,\overline{\Delta(g)}^{\,-1}$ by \cref{p3:gf:prop:weilop}(e).
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\AnalysisTag{ANA}\enspace Resolution of the identity]\label{p3:gf:lem:resolution}
Assume there are $G_k\in L^1(\mu)$, $k\ge1$, with $0\le G_k\le1$, $G_k\le G_{k+1}$, $G_k\to1$ pointwise, such that
$\widehat G_k(y)=\int G_k(x)\beta(x,y)^2\,d\mu(x)$ is $\ge0$, $\int\widehat G_k\,d\mu=1$, and $\int_{\mathcal W\smallsetminus O}\widehat G_k\,d\mu\to0$ for every
neighbourhood $O$ of $0$. Then for every $\beta$-representation $\sigma$ on $H$ and every $\xi\in H$,
$\int_{\mathcal W}\|P_\sigma\sigma(x)^*\xi\|^2\,d\mu(x)=\|\xi\|^2$.
\end{lemma}

\begin{proof}
Let $F(y)=\vac(y)\langle\xi,\sigma(y)\xi\rangle$: continuous, $|F|\le|\vac|\,\|\xi\|^2$, $F(0)=\|\xi\|^2$. By \eqref{p3:gf:eq:conjsigma},
$\|P_\sigma\sigma(x)^*\xi\|^2=\langle\sigma(x)^*\xi,P_\sigma\sigma(x)^*\xi\rangle=\int\vac(y)\beta(x,y)^2\langle\xi,\sigma(y)\xi\rangle\,d\mu(y)=:\widehat F(x)\ge0$. By
Fubini ($|F(y)G_k(x)|$ is integrable on $\mathcal W\times\mathcal W$), $\int\widehat F\,G_k\,d\mu=\int F\,\widehat G_k\,d\mu$. The right side tends to $F(0)$:
$|\int F\widehat G_k-F(0)|\le\sup_O|F-F(0)|+2\sup|F|\int_{\mathcal W\smallsetminus O}\widehat G_k$, and $F$ is continuous at $0$. The left side tends to
$\int\widehat F\,d\mu$ by monotone convergence.
\end{proof}

\emph{The data to which this applies.} Let $V$ be a space of rank $N$ (\cref{p3:gf:subsubsec:realisation}) and $S$ a set of places of $\Ep$ (finite
or not). Write $\mathcal W_{V,S}$ for the product of the components of $\mathcal W_V=\Ah_E^N$ at the places of $E$ above $S$ (at a real place $\tau$ the
component $\C^N$), with $\beta_{V,S}$, $\vac_S$ the corresponding factors of $\beta_V$ and $\vac$ (both are products over the places: the formulas of
\cref{p3:gf:subsubsec:realisation} are), and $G_S\subset G$ the elements whose components outside $S$ are $1$ (a subgroup, by
\cref{p3:gf:loc:support}(a) at the finite places), with $\Delta_S=\Delta|_{G_S}$. Let $S^c$ be the complement. Then $\mathcal W_V=\mathcal W_{V,S}\times\mathcal W_{V,S^c}$,
$\beta_V=\beta_{V,S}\beta_{V,S^c}$, $\vac=\vac_S\otimes\vac_{S^c}$, $G=G_S\times G_{S^c}$ (commuting factors), and
$\Delta(g_Sg_{S^c})=\Delta_S(g_S)\Delta_{S^c}(g_{S^c})$, because $\Delta$ is the product of its archimedean factors and of
$\Delta_f=\prod_w\chi_w^{n(g_w)}$ (\eqref{p3:gf:loc:eq:Deltaf}).

\begin{lemma}[\AnalysisTag{ANA}\enspace Factors of the datum]\label{p3:gf:lem:factor}
Let $\mu_S$ be the Haar measure on $\mathcal W_{V,S}$ with $\int\vac_S^2\,d\mu_S=1$.
\begin{enumerate}[label=(\alph*)]
\item $\vac_S$ is a vacuum for $(\beta_{V,S},\mu_S)$, and $\mu_V=\mu_S\times\mu_{S^c}$; $(G_S,\Delta_S)$ is a multiplier action on it with cocycle $1$.
\item The hypothesis of \cref{p3:gf:lem:resolution} holds for $(\mathcal W_{V,S},\beta_{V,S},\mu_S)$ (in particular for $S$ the set of all places, i.e.\ for
 $(\mathcal W_V,\beta_V,\mu_V)$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\mathcal W_1=\mathcal W_{V,S}$, $\mathcal W_2=\mathcal W_{V,S^c}$, $\vac=\vac_1\otimes\vac_2$; each $\vac_i$ is continuous, integrable, even, real, with
$\vac_i(0)=1$ (read off the formula), and $\mu_V=\mu_1'\times\mu_2'$ for some Haar measures $\mu_i'$. Put $c_2=\int\vac_2^2\,d\mu_2'>0$. In
\eqref{p3:gf:eq:vacid} for $\vac$ take $x=(x_1,0)$, $y=(y_1,0)$: by Fubini the $z_2$-integral is $\int\vac_2(z_2)\vac_2(-z_2)\,d\mu_2'=c_2$, so
$\vac_1$ satisfies \eqref{p3:gf:eq:vacid} for the measure $c_2\mu_1'$, which is therefore $\mu_1=\mu_S$ by \cref{p3:gf:lem:vacbasic}. Likewise for $S^c$, and
$\mu_S\times\mu_{S^c}$ is a Haar measure with $\int\vac^2=1$, hence equal to $\mu_V$. $G_S$ acts on $\mathcal W_1$ preserving $\beta_{V,S}$ and $\mu_S$, and $\Delta_S$
is continuous with $\Delta_S(1)=1$, $\Delta_S(g^{-1})=\overline{\Delta_S(g)}$. By \cref{p3:gf:lem:sum}(b) for $G_S\times G_{S^c}$ acting factorwise, the cocycle
of $(G,\Delta)$ is $c(g,h)=c_S(g_S,h_S)c_{S^c}(g_{S^c},h_{S^c})$. Every cocycle has $c(1,1)=1$ (\cref{p3:gf:prop:weilop}(b) with $\omega(1)=1$). So for
$g,h\in G_S$, $1=c(g,h)=c_S(g,h)$ (\cref{p3:gf:loc:cocycle}(C)).
(b) The rescaling $\Psi$ of \cref{p3:gf:loc:adelicdata}, restricted to the components above $S$, is an isomorphism of groups carrying the
bicharacter and the vacuum of the scaled data to $\beta_{V,S}$ and $\vac_S$ (\cref{p3:gf:loc:adelic}); so it carries the Haar measure
$\prod_{\tau\in S}\mu_\R\times\mu_{f,S}$ ($\mu_{f,S}$ with $\mu_{f,S}(\Ohat_S^N)=1$; here $\int e_\R^2\,d\mu_\R=1$ and $\int e_{f,S}^2\,d\mu_{f,S}=1$) to the Haar
measure with $\int\vac_S^2=1$, i.e.\ to $\mu_S$, and the hypothesis of \cref{p3:gf:lem:resolution} is transported with it (replace $G_k$ by
$G_k\circ\Psi^{-1}$). So we check it in the scaled coordinates, $S_\infty$ denoting the real places in $S$ and $\Ohat_S$ the product of the $\cO_w$ over the
finite places $w$ of $E$ above $S$. Put, for $k\ge1$ and $m=k!$,
\[
G_k\bigl((y_\tau)_{\tau\in S_\infty},z\bigr)=\prod_{\tau\in S_\infty}\exp(-|y_\tau|^2/k)\cdot\mathbf 1_{m^{-1}\Ohat_S^N}(z).
\]
It is integrable, $0\le G_k\le1$, increasing in $k$, and $\to1$ ($mz\in\Ohat^N$ for some $m\ge1$, and $m\mid k!$ for $k\ge m$). In these coordinates
$\beta(x,y)^2=\prod_\tau\beta_s(x_\tau,y_\tau)^2\cdot\beta_f(x_f,y_f)^2$ with $\beta_s(x,y)^2=\exp((sy)^*x-x^*(sy))$ and $\beta_f(x,y)^2=\psi_0(y^*x)$, so
$\widehat G_k$ is a product. \emph{At $\tau$:} substituting $x=\sqrt k\,w$ ($d\mu_\R(x)=k^Nd\mu_\R(w)$) and applying \cref{p3:gf:loc:realvac}(b) with
$b=-\sqrt k\,sy$, $c=\sqrt k\,\overline{sy}$, $\int\exp(-|x|^2/k)\beta_s(x,y)^2\,d\mu_\R(x)=k^N\exp(-k|y|^2)$, which is $\ge0$, has $\mu_\R$-integral
$k^N\pi^{-N}(\pi/k)^N=1$, and has integral $\to0$ outside every neighbourhood of $0$. \emph{Finite part:} $x\mapsto\psi_0(y^*x)$ is a character of the
compact group $m^{-1}\Ohat_S^N$, trivial iff $\psi_0((m^{-1}y)^*u)=1$ for all $u\in\Ohat^N$ supported on $S$, i.e.\ (\cref{p3:gf:loc:psi0}(d), the
condition only seeing the components of $u$ at $S$) iff $y\in m\Ohat_S^N$. So the finite factor of $\widehat G_k$ is
$\mu_{f,S}(m^{-1}\Ohat_S^N)\mathbf 1_{m\Ohat_S^N}\ge0$, of integral $[m^{-1}\Ohat_S^N:\Ohat_S^N]\,[\Ohat_S^N:m\Ohat_S^N]^{-1}=1$, supported in $m\Ohat_S^N$, and every
neighbourhood of $0$ contains $m\Ohat_S^N$ for $k$ large. A product of finitely many factors with these three properties has them (for a neighbourhood
containing a product $O_1\times O_2$, the mass outside is at most the sum of the masses outside $O_1$ and $O_2$); the real places in $S$ are finitely
many.
\end{proof}

\begin{theorem}[\AnalysisTag{REP}\enspace Stone--von Neumann, vacuum form]\label{p3:gf:thm:svn}
Let $V$, $S$ be as above and $\sigma$ a $\beta_{V,S}$-representation on $H\ne0$. Then $P_\sigma\ne0$; for an orthonormal basis $(\varphi_i)$ of the range of
$P_\sigma$, $H$ is the orthogonal Hilbert sum of the $H_{\varphi_i}$, each unitarily isomorphic, as a $\beta_{V,S}$-representation, to $\overline{\Sm}$ of
$(\mathcal W_{V,S},\beta_{V,S},\mu_S,\vac_S)$ by \cref{p3:gf:lem:compare}. In particular: $\overline\Sm$ is irreducible; $\sigma$ is irreducible iff its range of
$P_\sigma$ is a line; two irreducible $\beta_{V,S}$-representations are unitarily isomorphic, and an isomorphism is unique up to a scalar.
\end{theorem}

\begin{proof}
By \cref{p3:gf:lem:factor}(b) and \cref{p3:gf:lem:resolution}, $P_\sigma\ne0$. The $H_{\varphi_i}$ are orthogonal by \cref{p3:gf:lem:vacproj}(c), and each is
isomorphic to $\overline\Sm$ by \cref{p3:gf:lem:vacproj}(b) and \cref{p3:gf:lem:compare}(b). If $\xi$ is orthogonal to all of them, then for every $x$ the
vector $P_\sigma\sigma(x)^*\xi$ of the range of $P_\sigma$ has $\langle\varphi_i,P_\sigma\sigma(x)^*\xi\rangle=\langle\sigma(x)\varphi_i,\xi\rangle=0$, so it is $0$, and
$\xi=0$ by \cref{p3:gf:lem:resolution}. If $\sigma$ is irreducible, $H=H_{\varphi_1}$ and there is one $\varphi_i$. Conversely, let the range be $\C\varphi$ and $K$ a
closed invariant subspace with projection $Q$; $Q$ commutes with $\sigma$, hence with $P_\sigma$, so $Q\varphi=\lambda\varphi$ with $\lambda\in\{0,1\}$. If
$\lambda=1$, $K\supset H_\varphi=H$. If $\lambda=0$, every $\xi\in K$ has $\langle\sigma(x)\varphi,\xi\rangle=\langle\varphi,\sigma(-x)\xi\rangle=0$, so $K\perp H_\varphi=H$ and $K=0$.
$\overline\Sm$ has $P_\varrho$ of rank one (\cref{p3:gf:lem:vacproj}(d)). An isomorphism $A$ of irreducible ones satisfies $AP_\sigma=P_{\sigma'}A$, so
$A\varphi=\lambda\varphi'$, and $A\sigma(x)\varphi=\lambda\sigma'(x)\varphi'$ determines $A$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Factorisation over places]\label{p3:gf:cor:factor}
Let $V$ be a space, $S$ a set of places of $\Ep$, and $\Sm_S$, $\Sm_{S^c}$ the models of the two factors of \cref{p3:gf:lem:factor}. The map
$v_1\otimes v_2\mapsto\bigl(x\mapsto v_1(x_S)v_2(x_{S^c})\bigr)$ is an injective linear map from the algebraic tensor product $\Sm_S\otimes\Sm_{S^c}$ to $\Sm(V)$ with
dense image; $\langle v_1\otimes v_2,w_1\otimes w_2\rangle=\langle v_1,w_1\rangle\langle v_2,w_2\rangle$, $\varrho(y)=\varrho_S(y_S)\otimes\varrho_{S^c}(y_{S^c})$, and
$\omega_V(g_Sg_{S^c})(v_1\otimes v_2)=\omega_S(g_S)v_1\otimes\omega_{S^c}(g_{S^c})v_2$, with $\omega_S$ the Weil operators of $(G_S,\Delta_S)$. Hence
$\overline{\Sm(V)}=\overline{\Sm_S}\mathbin{\widehat\otimes}\overline{\Sm_{S^c}}$ (Hilbert tensor product), the vacuum is $\vac_S\otimes\vac_{S^c}$, and the span of the
finite Heisenberg translates of a vacuum factorises in the same way: $\mathrm{span}\{\varrho(y)\vac\}=\mathrm{span}\{\varrho_S(y_1)\vac_S\}\otimes\mathrm{span}\{\varrho_{S^c}(y_2)\vac_{S^c}\}$.
\end{corollary}

\begin{proof}
Everything except injectivity is \cref{p3:gf:lem:sum} applied to the factors of \cref{p3:gf:lem:factor}(a) (for $G_S\times G_{S^c}$ acting factorwise, with
$\Delta=\Delta_S\Delta_{S^c}$), together with $\varrho(y_1,y_2)\vac=\varrho_S(y_1)\vac_S\otimes\varrho_{S^c}(y_2)\vac_{S^c}$. Injectivity: if $\sum_iv_{1,i}\otimes v_{2,i}=0$ as a function
with the $v_{1,i}$ linearly independent, choose points $x_j$ with $\det(v_{1,i}(x_j))\ne0$; then $\sum_iv_{1,i}(x_j)v_{2,i}=0$ for all $j$ forces all $v_{2,i}=0$.
\end{proof}

\emph{Consequences for the base items.} (i) (\emph{Adelic Stone--von Neumann.}) \Cref{p3:gf:thm:svn} with $S$ the set of all places is the uniqueness
statement of (B1)(a), and with $S$ a single place it gives the unitary form of the local theorems cited above (M{\oe}glin--Vign\'eras--Waldspurger, Davidson), which are
therefore used only as attribution. The ``restricted product'' is \cref{p3:gf:cor:factor}: for every set $S$ of places the representation is the tensor product
of its parts at $S$ and away from $S$, with the vacuum, the Heisenberg operators and the Weil operators factorising. Any concrete model used later (a
Schr\"odinger model at some places, a mixed model along an isotropic subspace) is identified with $\Sm(V)$, and its operators with $\omega_V$, by
\cref{p3:gf:lem:compare} as soon as it is shown to carry a cyclic vector of coefficient $\vac$ (or to be irreducible, by \cref{p3:gf:thm:svn}); the scalar of
an operator is then fixed by one vacuum coefficient (\cref{p3:gf:lem:compare}(c)). (ii) (\emph{The vacuum of the cited representation.}) Weil's
representation, with its Heisenberg operators multiplied by the second-degree character recorded under (B1)(a),(b) above so that they form a
$\beta_V$-representation, is irreducible (\cite[Th\'eor\`eme~1, n$^\circ$~10, p.~157]{Weil1964}); by \cref{p3:gf:thm:svn} the range of its vacuum projection
is a line, and by \cref{p3:gf:lem:vacproj}(b) every unit vector $\phi^0$ on it satisfies $\langle\varrho(x)\phi^0,\phi^0\rangle=\vac(x)$. This is (B1)(c),
without any computation in a lattice model or a Fock model: the lattice vector of Weil and M{\oe}glin--Vign\'eras--Waldspurger and the vacuum line of
Lion--Vergne are expected to be the vectors of this line in their models (not used here: it would need the coefficient computation in those models), and the choices of bases, complex structure and signs
are absorbed in the projection $P_\sigma$, which is defined by $\vac$ alone. (iii) (\emph{(B2) and \cref{p3:gf:prop:realisation}.}) With $\phi^0$ from (ii),
\cref{p3:gf:lem:compare}(a),(b) is \cref{p3:gf:prop:realisation}(a) (with $H_{\phi^0}=H_V$ by irreducibility), and \cref{p3:gf:lem:compare}(c) applied to
$T=\omega_V(g)$ gives \cref{p3:gf:prop:realisation}(b) without the polarised form of (B1)(b). Conversely, the operators $U^{-1}\omega(g)U$ ($\omega$ the
Weil operators of $\Delta$, cocycle $1$ by \cref{p3:gf:loc:cocycle}) are unitary, satisfy $T\varrho(y)T^{-1}=\varrho(gy)$, so lie in Weil's
$\mathrm{Mp}(\mathcal W_V)_{\Ah}$ over $g$ \cite[Th\'eor\`eme~1 and (15), p.~157]{Weil1964}, and have vacuum coefficient
$\langle\vac,\omega(g)\vac\rangle=\overline{\Delta(g)}^{\,-1}$ (\cref{p3:gf:prop:weilop}(e)): they form the representation $\omega_V$ of (B2). So (B1) and (B2) hold
as stated, the only cited facts being the irreducibility of Weil's representation, his metaplectic group, and the isometry (B1)(b) as recorded above
(which is in fact not needed: \cref{p3:gf:lem:compare}(a)). What (B2) does not contain is the invariance under rational points, \cref{p3:gf:lem:globalsplit}
(proved using the Levi law \cref{p3:gf:lem:levilaw}),
and the comparison with Kudla's splittings, made in two cases in \cref{p3:gf:rem:whichsplitting}.
 
\begin{lemma}[\AnalysisTag{REP}\enspace Global splitting with the vacuum coefficient $\overline{\Delta}^{-1}$]\label{p3:gf:lem:globalsplit}
For every space $V$ of \cref{p3:gf:subsubsec:realisation} (in particular for $W=\Hom(V,V')$) there is a strongly continuous unitary representation
$\omega_V$ of $G=G_V(\Ah)$ on $H_V$ such that $\omega_V(g)\varrho(y)\omega_V(g)^{-1}=\varrho(gy)$ (so $\omega_V(g)$ lies in Weil's $\mathrm{Mp}(\mathcal W_V)_{\Ah}$
over $g$, \cite[Th\'eor\`eme~1, n$^\circ$~10, p.~157]{Weil1964}), $\langle\phi^0,\omega_V(g)\phi^0\rangle=\overline{\Delta(g)}^{\,-1}$ for all $g\in G$, and
$\theta_V\circ\omega_V(\gamma)=\theta_V$ on $\Sm(V)$ for every $\gamma\in\Gamma_V=x^{-1}\U(J)(E^+)x$ ($\theta_V$ of \cref{p3:gf:def:thetaV}). Consequently
$\omega_V(\gamma)=r_k(\gamma)$, Weil's lift of the rational points \cite[n$^\circ$~40, pp.~190--193]{Weil1964}: both lie in $\mathrm{Mp}$ over $\gamma$, so
$\omega_V(\gamma)=\lambda r_k(\gamma)$ with $|\lambda|=1$; $\theta^{\mathrm{Weil}}_V$ is $r_k(\gamma)$-invariant \cite[n$^\circ$~41, Th\'eor\`eme~6, p.~193]{Weil1964}
and equals $\varkappa_V\theta_V\ne0$ (paragraph ``Weil's functional'' after \cref{p3:gf:def:thetaV}, with its domain step proved in \cref{p3:gf:lem:schrglobal}), so $\lambda=1$.
\end{lemma}

\emph{Proof.} The first two assertions are the coefficient realisation, as stated in the box that this proof replaces: by \cref{p3:gf:rem:consistency} and
\cref{p3:gf:loc:cocycle} the multiplier $\Delta$ has cocycle $1$, so the Weil operators of \cref{p3:gf:prop:weilop}, isometric for $\langle\ ,\ \rangle$, extend to the
completion $H_V$ (the map $\Sm(V)\to H_V$, $f\mapsto\int f(y)\varrho(y)\phi^0\,dy$, is an isometry with dense image by (B1)(b),(c) and the irreducibility of $\varrho$ (none of which uses (B2), as shown in item (ii) after the proof of \cref{p3:gf:thm:svn}), so these two assertions do not use (B2), which cites this lemma) and form a strongly continuous unitary representation with the stated intertwining relation and vacuum coefficient (\cref{p3:gf:prop:weilop}(a),
(c), (e), (f)). The last assertion (``consequently'') is argued in the statement. It remains to prove $\theta_V\circ\omega_V(\gamma)=\theta_V$ for $\gamma\in\Gamma_V=x^{-1}\U(J)(\Ep)x$.

\emph{Step 1: a character.} Let $\gamma\in\Gamma_V$. Then $\gamma\Lambda_V=\Lambda_V$ ($\Lambda_V=x^{-1}E^N$), so $\ell=\theta_V\circ\omega_V(\gamma)$ is a bounded linear form with
$\ell(\varrho(\lambda)f)=\theta_V(\varrho(\gamma\lambda)\omega_V(\gamma)f)=\ell(f)$ for $\lambda\in\Lambda_V$. By \cref{p3:gf:prop:theta}(b), $\ell=c(\gamma)\theta_V$ with $c(\gamma)\in\C$, and
$c(\gamma\gamma')\theta_V=\theta_V\circ\omega_V(\gamma)\circ\omega_V(\gamma')=c(\gamma)c(\gamma')\theta_V$; as $\theta_V\ne0$ and $c(1)=1$, $c\colon\Gamma_V\to\C^\times$ is a homomorphism. In
particular $c(ghg^{-1}h^{-1})=1$ for all $g,h\in\Gamma_V$. We must show $c\equiv1$.

\emph{Step 2: split spaces; notation.} Suppose first that $V$ is \emph{split without middle part}: $N=2p$ and there are $k,\ell\in M_{N\times p}(E)$ with
$k^{\mathsf H}Jk=0$, $\ell^{\mathsf H}J\ell=0$, $\ell^{\mathsf H}Jk=1_p$. Then $E^N=\ell E^p\oplus kE^p$ and $h(\ell a+kb,\ell a'+kb')=a^{\mathsf H}b'+b^{\mathsf H}a'$, $h$ the form of
$J$. For $X\in M_p(E)$ with $X^{\mathsf H}=-X$ (\emph{skew-Hermitian}) and $a\in\GL_p(E)$ define $E$-linear maps of $E^N$ by
\[
n(X)\colon\ell a'+kb\mapsto\ell a'+k(b+Xa'),\quad n^-(X)\colon\ell a'+kb\mapsto\ell(a'+Xb)+kb,\quad m(a)\colon\ell a'+kb\mapsto\ell a^{-\mathsf H}a'+kab .
\]
They lie in $\U(J)(\Ep)$: for $n(X)$, $h$ of the images is $a'^{\mathsf H}b''+b^{\mathsf H}a''+a'^{\mathsf H}(X+X^{\mathsf H})a''$; similarly for $n^-(X)$, and $m(a)$ is clear. One has
$n(X)n(X')=n(X+X')$, $n^-(X)n^-(X')=n^-(X+X')$, $m(a)m(a')=m(aa')$, and, by direct substitution, $m(a)n(X)m(a)^{-1}=n(aXa^{\mathsf H})$,
$m(a)n^-(X)m(a)^{-1}=n^-(a^{-\mathsf H}Xa^{-1})$. A \emph{Lagrangian} is an isotropic subspace of $E^N$ of dimension $p$.

\emph{Step 3: unipotent elements.} With $a=2\cdot1_p$: $m(2)n(X)m(2)^{-1}n(X)^{-1}=n(3X)$ and $m(2)n^-(X)m(2)^{-1}n^-(X)^{-1}=n^-(-\tfrac34X)$. As $X\mapsto3X$ and
$X\mapsto-\frac34X$ are bijections of the skew-Hermitian matrices, every $n(X)$ and every $n^-(X)$ is a commutator in $\U(J)(\Ep)$. By Step~1 (transported by
conjugation with $x$), $c=1$ on $x^{-1}n(X)x$ and $x^{-1}n^-(X)x$.

\emph{Step 4: generation.} Every $\gamma_0\in\U(J)(\Ep)$ is a product $n^-(Y)\,n(X)\,m(a)\,n^-(Z)$.
(i) \emph{Transversality.} For every Lagrangian $\mathcal L$ there is a skew-Hermitian $Y$ with $\mathcal L\cap n^-(Y)kE^p=0$. Write $\mathcal L=\{\ell L_1c+kL_2c:c\in E^p\}$ with
$\binom{L_1}{L_2}\in M_{2p\times p}(E)$ of rank $p$; isotropy is $L_1^{\mathsf H}L_2+L_2^{\mathsf H}L_1=0$. Since $n^-(Y)kE^p=\{\ell Yb+kb\}$ and
$\bigl(\begin{smallmatrix}L_1&Y\\L_2&1\end{smallmatrix}\bigr)=\bigl(\begin{smallmatrix}1&Y\\0&1\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}L_1-YL_2&0\\L_2&1\end{smallmatrix}\bigr)$, the intersection is
$0$ iff $\det(L_1-YL_2)\ne0$. For $g,h\in\GL_p(E)$ put $L'_1=g^{-\mathsf H}L_1h$, $L'_2=gL_2h$, $Y'=g^{-\mathsf H}Yg^{-1}$; then $L_1-YL_2=g^{\mathsf H}(L'_1-Y'L'_2)h^{-1}$, the pair
$(L'_1,L'_2)$ again has rank $p$ and satisfies the isotropy relation, and $Y'$ is skew-Hermitian iff $Y$ is. Choosing $g,h$ with $gL_2h=\diag(1_r,0)$ we may assume
$L_2=\diag(1_r,0)$; write $L_1=\bigl(\begin{smallmatrix}A_{11}&A_{12}\\A_{21}&A_{22}\end{smallmatrix}\bigr)$ in the same blocks. Isotropy gives
$\bigl(\begin{smallmatrix}A_{11}^{\mathsf H}+A_{11}&A_{12}\\A_{12}^{\mathsf H}&0\end{smallmatrix}\bigr)=0$, so $A_{12}=0$ and $A_{11}$ is skew-Hermitian; the last $p-r$ columns of
$\binom{L_1}{L_2}$ are $\binom{0}{A_{22}}$ followed by zeros, so $A_{22}$ is invertible. Take $Y=\diag(A_{11}+\jmath1_r,0)$, skew-Hermitian since $\bar\jmath=-\jmath$. Then
$L_1-YL_2=\bigl(\begin{smallmatrix}-\jmath1_r&0\\A_{21}&A_{22}\end{smallmatrix}\bigr)$ has determinant $(-\jmath)^r\det A_{22}\ne0$.
(ii) \emph{Graphs.} A Lagrangian $\mathcal L'$ with $\mathcal L'\cap kE^p=0$ is $n(X)\ell E^p$ for a skew-Hermitian $X$: the projection $\mathcal L'\to\ell E^p$ along $kE^p$ is injective,
hence bijective, so $\mathcal L'=\{\ell a+kXa\}$ for some $X\in M_p(E)$, and isotropy is $a^{\mathsf H}(X+X^{\mathsf H})a'=0$ for all $a,a'$.
(iii) \emph{The stabiliser of $\ell E^p$.} If $\gamma_1\in\U(J)(\Ep)$ and $\gamma_1\ell E^p=\ell E^p$, write $\gamma_1\ell=\ell a_1$, $a=a_1^{-\mathsf H}$; then $\delta=m(a)^{-1}\gamma_1$ fixes
$\ell$, and $\delta k=\ell Z+kD$ with $D=1$ (from $h(\delta\ell a',\delta kb)=a'^{\mathsf H}b$) and $Z$ skew-Hermitian (from $h(\delta kb,\delta kb')=0$); so $\delta=n^-(Z)$.
(iv) Let $\mathcal L=\gamma_0\ell E^p$, $Y$ as in (i), and $\mathcal L'=n^-(-Y)\mathcal L$; then $\mathcal L'\cap kE^p=n^-(-Y)(\mathcal L\cap n^-(Y)kE^p)=0$, so $\mathcal L'=n(X)\ell E^p$ by (ii), and
$\gamma_1=n(-X)n^-(-Y)\gamma_0$ stabilises $\ell E^p$; by (iii), $\gamma_0=n^-(Y)n(X)m(a)n^-(Z)$.

\emph{Step 5: the Levi factor.} Let $k_\Ah=x^{-1}k$, $\ell_\Ah=x^{-1}\ell$ (adelic frames in the coordinates of \cref{p3:gf:subsubsec:realisation}), and for $a\in\GL_p(\Ah_E)$ let
$m(a)\in G_V(\Ah)$ be $x^{-1}m_0(a)x$, $m_0(a)$ given by the formula of Step~2 over $\Ah_E$. For $f\in\Sm(V)$ the function $\varphi_f(b)=\theta_V(\varrho(k_\Ah b)f)$ on $\Ah_E^p$ is
continuous (\cref{p3:gf:lem:model}(d)) and $E^p$-periodic: for $\eta\in E^p$, $k_\Ah\eta\in\Lambda_V$, $\beta_V(k_\Ah b,k_\Ah\eta)=1$ because $k^{\mathsf H}Jk=0$, so
$\varrho(k_\Ah(b+\eta))=\varrho(k_\Ah\eta)\varrho(k_\Ah b)$. Let
\[
Z(f)=\int_{\Ah_E^p/E^p}\theta_V\bigl(\varrho(k_\Ah b)f\bigr)\,db
\]
(Haar probability measure on the compact group $\Ah_E^p/E^p$, \cref{p3:gf:lem:duality}(a)), a bounded linear form on $\Sm(V)$ (\emph{the zero term along $kE^p$}).
(i) $Z\ne0$. For $\xi\in E^p$, $\ell_\Ah\xi\in\Lambda_V$ and $\varrho(k_\Ah b)\varrho(\ell_\Ah\xi)=\beta_V(k_\Ah b,\ell_\Ah\xi)^2\varrho(\ell_\Ah\xi)\varrho(k_\Ah b)$ with
$\beta_V(k_\Ah b,\ell_\Ah\xi)^2=\psi_E(\jmath\,h(\ell\xi,kb))=\psi_E(\jmath\,\xi^{\mathsf H}b)$; so $Z(\varrho(\ell_\Ah\xi)f)=\int\psi_E(\jmath\xi^{\mathsf H}b)\varphi_f(b)\,db$. As $\xi$ runs over $E^p$, $\jmath\bar\xi$
runs over $E^p$, and the characters $b\mapsto\psi_E(\eta^{\mathsf T}b)$, $\eta\in E^p$, separate the points of $\Ah_E^p/E^p$ (proof of \cref{p3:gf:lem:duality}(b), coordinatewise); their
span is dense in $C(\Ah_E^p/E^p)$ (Stone--Weierstrass, as in \cref{p3:gf:lem:duality}(c)). So if $Z=0$ then $\varphi_f$ is orthogonal to a dense subspace, $\varphi_f=0$, and
$\theta_V(f)=\varphi_f(0)=0$ for every $f$, a contradiction.
(ii) For $a\in\GL_p(E)$, $Z\circ\omega_V(m(a))=c(m(a))\,Z$. Indeed $m(a)^{-1}k_\Ah b=k_\Ah a^{-1}b$, so
$Z(\omega_V(m(a))f)=\int\theta_V(\omega_V(m(a))\varrho(k_\Ah a^{-1}b)f)\,db=c(m(a))\int\varphi_f(a^{-1}b)\,db=c(m(a))Z(f)$, since $b\mapsto a^{-1}b$ induces a continuous automorphism of
the compact group $\Ah_E^p/E^p$, which preserves its Haar probability measure.
(iii) \emph{The Levi scalar.}
(R$1'$) For a space $V$ split without middle part as in Step~2 and every $a\in\GL_p(\Ah_E)$: $Z\circ\omega_V(m(a))=\chi_V(a)\,Z$ with
$\chi_V(a)=\upsilon(\det a)^{-1}|\det a|_{\Ah_E}^{1/2}$. This is the case $N_0=0$, $g=m(a)$ of the Levi law \cref{p3:gf:lem:levilaw} ($Z$ is the zero term $Z_P$ along
$P=kE^p$, and $m(a)k_\Ah=k_\Ah a$; $\Sm(W_0)=\C$), proved in \cref{p3:gf:lem:levilaw} without using this lemma. Only $\chi_V(a)=1$ for $a\in\GL_p(E)$ is used, and this holds since $\upsilon$ is
trivial on $E^\times$ (\cref{p3:def:weildata}(c)) and by the product formula.

By (R$1'$): for $a\in\GL_p(E)$, (ii) and (iii) give $c(m(a))Z=Z$, so $c(m(a))=1$ by (i).

\emph{Step 6: conclusion for split spaces.} By Step~4 every $\gamma\in\Gamma_V$ is $x^{-1}n^-(Y)x\cdot x^{-1}n(X)x\cdot m(a)\cdot x^{-1}n^-(Z)x$, and by Steps~3 and~5,
$c(\gamma)=1$, i.e.\ $\theta_V\circ\omega_V(\gamma)=\theta_V$.

\emph{Step 7: general spaces (doubling).} Let $V=(J,x)$ be any space of rank $N$, $\nu\in\Ohat^\times$ with $\nu\bar\nu=-1$ and $V^-=(-J,x^-)$, $x^-_\infty=x_\infty$, $x^-_f=x_f\nu$, as
in the proof of \cref{p3:lem:doubling}, and $W=V\oplus V^-=(\diag(J,-J),\diag(x,x^-))$. $W$ is split without middle part: $k=\binom{1_N}{1_N}$,
$\ell=\frac12\binom{J^{-1}}{-J^{-1}}$ satisfy $k^{\mathsf H}\diag(J,-J)k=0$, $\ell^{\mathsf H}\diag(J,-J)\ell=0$, $\ell^{\mathsf H}\diag(J,-J)k=1_N$. By \cref{p3:gf:lem:thetasum} we may take
$\theta_W=\theta_V\otimes\theta_{V^-}$ (invariance does not depend on the choice of the theta functional, \cref{p3:gf:prop:theta}(b)). For $\gamma=x^{-1}\gamma_0x\in\Gamma_V$,
$\tilde\gamma=\diag(\gamma,1)$ is the element of $\Gamma_W$ given by $\diag(\gamma_0,1)\in\U(\diag(J,-J))(\Ep)$. Its multiplier is $\Delta_W(\tilde\gamma)=\Delta_V(\gamma)\Delta_{V^-}(1)$
(for block-diagonal elements the lattice $L\cap g^{-1}L$ and the blocks $d_\tau$ split accordingly), so by \cref{p3:gf:lem:sum}(b) (factorwise action),
$\omega_W(\tilde\gamma)(f_1\otimes f_2)=\omega_V(\gamma)f_1\otimes f_2$. By Step~6 for $W$,
$\theta_V(\omega_V(\gamma)f_1)\,\theta_{V^-}(f_2)=\theta_W(\omega_W(\tilde\gamma)(f_1\otimes f_2))=\theta_V(f_1)\,\theta_{V^-}(f_2)$; choosing $f_2$ with $\theta_{V^-}(f_2)\ne0$ gives
$\theta_V\circ\omega_V(\gamma)=\theta_V$. \qed

\emph{Dependence.} The third assertion of \cref{p3:gf:lem:globalsplit} rests on (R$1'$) above (in Step~5), i.e.\ on \cref{p3:gf:lem:levilaw} (case without middle part), whose proof does not use this lemma; so it rests on no open box; the generation (R2) of the earlier plan is
Step~4 (no citation of Borel--Tits), and the slice expansion of the earlier plan is not needed. Users of the lemma: (B3) (which is the third assertion, so that (B3) is proved here and is not an independent open input),
(W2), and through the representation of \cref{p3:def:weilrep}(a) everything that cites it. Ichino \cite[p.~246]{Ichino2004} states the global splitting of
$\U(n,n)(\mathbb A)$ assembled from Kudla's local ones without proof, and not the vacuum coefficient or the invariance; so it does not shorten this proof.

\begin{remark}[Which classical splitting $\omega_V$ is]\label{p3:gf:rem:whichsplitting}
No proof in \ThisDocument{} uses the content of this remark: every argument uses only the normalisation (B2),
$\langle\phi^0,\omega_V(g)\phi^0\rangle=\overline{\Delta(g)}^{\,-1}$. It is recorded because citations of local theta results are normalised by a
splitting character. \emph{Statement.} We compare the splitting of (B2) with the splittings attached to a splitting character in the sense of Kudla
and of Harris--Kudla--Sweet, in two cases only, which are written out below: (a) at a real place, for $W$ of rank $2$ and signature $(1,1)$, the
splitting of (B2) is the one attached to the character $\upsilon^{-1}=\bar\upsilon$ (not $\upsilon$), and the one attached to $\upsilon$ is that of (B2)
multiplied by $\det$; (b) at an inert place, for a split $W$ with a standard lattice, on the Siegel--Levi elements the vacuum coefficient of (B2) has the
sign of Kudla's coefficient for $\upsilon_v^{\pm1}$ (here $\upsilon_v^{-1}=\upsilon_v$: $\upsilon_v$ is trivial on units and $-1$ on a uniformiser,
\cref{p3:def:weildata}(c)). That the splitting of (B2) is the one attached to $\upsilon^{-1}$ for every $W$ and at every place would follow, as we
expect, through $W\oplus(-W)$ as in Kudla's construction; this general statement is not proved here and is not used. ($\upsilon^{-1}$ is a
splitting character as well: its restriction to $\Ah_{\Ep}^\times$ is $\epsEp^{-1}=\epsEp$, \cref{p3:lem:upsilon}(a).)

\emph{What the sources prove, and what is changed here.} For a split $W$ (case $3_+$, $\dim V=1$, any local field $F=\Ep_v$ with $E_v$ a field,
including $F=\R$) Kudla \cite[Thm.~3.1, p.~378]{Kudla1994} gives the splitting $g\mapsto(g,\beta_V(g))$ of the cover $\mathrm{Sp}\times\C^1$ with the
Rao--Perrin cocycle \cite[Theorem, p.~363]{Kudla1994}, which is the multiplier of Rao's operators $r(\sigma)$ \cite[Thm.~4.1(5), p.~358]{Rao1993};
on the Siegel parabolic $P$ (the $0$-th cell) $\beta_V(p)=\xi(x(p))$ with $x(p)=\det a\in E^\times$ \cite[Lemma~3.5, p.~385]{Kudla1994}, $\xi$ the
splitting character, and Rao's operator of a Levi element $p$ acting by $a$ on the Lagrangian $V$ of the Schr\"odinger model is
$r(p)\varphi(x)=|\det a|_F^{1/2}\varphi(xa)$ \cite[Lemma~3.2(1), (3.8), p.~351; Thm.~3.5(2), p.~355]{Rao1993} (Rao's $f_p=1$ when the off-diagonal block is $0$; these
are the unnormalised operators, Rao's normalising constants of \cite[Def.~5.2, p.~360]{Rao1993} are not used by Kudla's cocycle). Changing $\xi$ to
$\mu\xi$, $\mu$ trivial on $F^\times$, multiplies the splitting by $\tilde\mu\circ\det$, $\tilde\mu(x/\bar x)=\mu(x)$ \cite[Lemma~3.5 and the sentence
after it, p.~385]{Kudla1994}; for $p$-adic $F$ this is also \cite[(1.8), p.~951]{HKS1996}. For a general $W$ Kudla's splitting is obtained by
restriction from the split space $W\oplus(-W)$ \cite[pp.~389--390]{Kudla1994}. Here the character is changed from $\upsilon$ to $\upsilon^{-1}$:
with $\xi=\upsilon^{-1}$, $\mu=\upsilon^2$, and $\tilde\mu(x/\bar x)=\upsilon_\tau(x)^2=x/\bar x$ at a real place $\tau$ ($\upsilon_\tau(z)=z/|z|$,
\cref{p3:def:weildata}(c)(ii)), i.e.\ $\tilde\mu=\mathrm{id}$ and the $\upsilon$-splitting is the $\upsilon^{-1}$-splitting times $\det$; at an inert place
$\mu=1$.
It is mentioned in \cref{p3:def:weilrep}(a) and in the remark on Paul's theorem after \cref{p3:lem:chainparams}; no proof uses it.

\emph{Computation (rank $2$, signature $(1,1)$, one real place, Siegel--Levi element).} Let $v_1,v_2$ be a frame with $h=\diag(1,-1)$,
$e=(v_1+v_2)/\sqrt2$, $f=(v_1-v_2)/\sqrt2$, so $h(e,e)=h(f,f)=0$, $h(e,f)=1$, and for $a\in\C^\times$ let $m(a)\in\U(1,1)$ be $e\mapsto ae$,
$f\mapsto\bar a^{-1}f$. Its block on the coordinate of sign $-1$ is $d=h(v_2,m(a)v_2)/h(v_2,v_2)=\frac12(a+\bar a^{-1})$, so by (B2)
\[
\langle\phi^0,\omega_V(m(a))\phi^0\rangle=d^{-1}=\frac{2\bar a}{1+|a|^2}=\Bigl(\frac a{|a|}\Bigr)^{-1}\frac{2|a|}{1+|a|^2}.
\]
On the other side, the complex structure of the vacuum is multiplication by $\pm i$ on the lines $\C v_1$, $\C v_2$, so it maps $\C e$ onto $\C f$; hence in
the Schr\"odinger model on $\C e$ (or on $\C f$) the vacuum is a real Gaussian, and Rao's operator ($|\det_\R a|^{1/2}=|a|$) gives
$\langle\phi^0,r(m(a))\phi^0\rangle=|a|\int e^{-\pi c(1+|a|^2)|x|^2}dx\big/\!\int e^{-2\pi c|x|^2}dx=2|a|/(1+|a|^2)>0$, independently of the sign of the additive
character. Kudla's splitting attached to $\xi$ therefore has vacuum coefficient $\xi(x(m(a)))\,2|a|/(1+|a|^2)$, with $x(m(a))=a$ or $\bar a^{-1}$ according to
the Lagrangian, and $\xi(\bar a^{-1})=\xi(a)$ because $\xi(a\bar a)=\mathrm{sgn}(a\bar a)=1$. For $\xi=\upsilon_\tau^{-1}$ this is the coefficient of (B2); for
$\xi=\upsilon_\tau$ it differs by $\upsilon_\tau(a)^2=a/\bar a=\det m(a)$. Two splittings into the same $\C^1$-cover differ by a character of the group;
every continuous character of $\U(1,1)(\R)$ is a power of $\det$ ($\det$ maps it onto $\U(1)$ with kernel $\mathrm{SU}(1,1)\cong\mathrm{SL}_2(\R)$,
which is its own commutator subgroup: $\diag(t,t^{-1})n(x)\diag(t,t^{-1})^{-1}n(x)^{-1}=n((t^2-1)x)$ with $n(x)=\bigl(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\bigr)$, and the upper and lower unipotent elements generate
$\mathrm{SL}_2(\R)$; the continuous characters of $\U(1)$ are $z\mapsto z^k$), and
$\det m(a)=a/\bar a$ runs through $\U(1)$, so (B2) and Kudla's $\upsilon^{-1}$-splitting agree on $\U(1,1)(\R)$. The same computation with $a\in\GL_n(\C)$
(block-diagonal Siegel--Levi elements of $\U(n,n)$, $d=\frac12(a+a^{-\mathsf H})$ in the corresponding frame) is not written out; for a general $W$
the comparison would go through $W\oplus(-W)$ as in Kudla's construction (\TheDocumentPossessive{} $\Delta$ is multiplicative for orthogonal sums and the vacuum of a sum is
the tensor product). \emph{Inert places.} Let $W$ be split with $L=\cO_v e_1\oplus\dots\oplus\cO_v f_n$ for a standard isotropic frame, and let $m(a)$ act by $a$ on the
$e$-span and by $\bar a^{-\mathsf T}$ on the $f$-span. Replacing $a$ by $k_1ak_2$ with $k_i\in\GL_n(\cO_{E_v})$ changes $u$ (with $uL=L\cap m(a)^{-1}L$) by
an integral matrix of unit determinant, so we may take $a=\diag(\varpi^{m_i})$, $\varpi\in\Ep_v$ a uniformiser. Then $L\cap m(a)^{-1}L$ has the
coordinates $\varpi^{\max(0,-m_i)}\cO$ on $e_i$ and $\varpi^{\max(0,m_i)}\cO$ on $f_i$, so $\det u=\varpi^{\sum|m_i|}$ up to a unit, and
$\overline{\Delta}^{-1}=\upsilon(\det u)|\det u|^{1/2}$ has the sign $(-1)^{\sum|m_i|}=(-1)^{\sum m_i}=\upsilon_v^{\pm1}(\det a)$: Kudla's coefficient
$\xi(x(m(a)))$ for $\xi=\upsilon_v^{\pm1}$, times a positive number (Rao's operator maps the characteristic function of a lattice to a positive multiple of
another one).

\emph{Relation to the metaplectic cover.} For $V$ of rank $1$ at a real place ($h=\varepsilon\bar uu'$, $\varepsilon=\pm1$) the continuous lift of
$g=e^{i\theta}$ to the metaplectic group acts on the vacuum by $g^{\varepsilon/2}$ (it is $e^{i\varepsilon\theta H}$ with $H$ the harmonic oscillator,
$H\phi^0=\frac12\phi^0$), while (B2) gives $\Delta(g)=1$, resp.\ $\bar g$, i.e.\ $\omega_V(g)\phi^0=\phi^0$, resp.\ $g^{-1}\phi^0$. In both cases $\omega_V(g)$ is
the metaplectic operator times $g^{-1/2}$. Diagonalising in $K_\tau=\U(p)\times\U(q)$, $\omega_V=\tilde\omega\otimes\det^{-1/2}$ at each real place for
$\psi_{\Q,\infty}(t)=e^{-2\pi it}$; with $\upsilon$ the factor would be $\det^{+1/2}$. (The sign of the exponent $\varepsilon/2$ depends on the
conventions for the metaplectic lift and was not checked against a source; it is consistent with (B2) and with the determinant shift, and no proof
in \ThisDocument{} uses this paragraph.)
\end{remark}
  
\begin{proposition}[\AnalysisTag{ANA}\enspace Coefficient realisation]\label{p3:gf:prop:realisation}
Assume (B1), (B2). For $v\in H_V$ put $c_v(x)=\langle\varrho(x)\phi^0,v\rangle$, and let $H^1_V=\{v:c_v\in L^1(\mu_V)\}$.
\begin{enumerate}[label=(\alph*)]
\item $\vac$ is a vacuum for $(\beta_V,\mu_V)$ (\cref{p3:gf:def:vacuum}); $v\mapsto c_v$ is a linear bijection of $H^1_V$ onto the model $\Sm(V)=\Sm(\mathcal W_V,\beta_V,\vac)$,
 with $c_{\varrho(a)v}=\varrho(a)c_v$, $c_{\phi^0}=\vac$ and $\langle c_v,c_w\rangle=\langle v,w\rangle$; $H^1_V$ is dense in $H_V$ and stable under $\varrho$ and $\omega_V$.
\item The action of $G$ on $(\mathcal W_V,\beta_V,\mu_V,\vac)$ with the multiplier $\Delta$ is a multiplier action with cocycle $1$
 (\cref{p3:gf:def:multaction}), and $c_{\omega_V(g)v}=\omega(g)c_v$, where $\omega(g)$ is its Weil operator.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By (B1)(b), polarised, the map $u\mapsto c_u$ is an isometry $H_V\to L^2(\mu_V)$ (take the first vector $\phi^0$, of norm $1$); hence
$\langle w,v\rangle=\int\overline{c_w}\,c_v\,d\mu_V$, i.e.\ $v=\int c_v(y)\varrho(y)\phi^0\,dy$ weakly. Pairing with $\varrho(x)\phi^0$ gives
$c_v(x)=\int c_v(y)\langle\varrho(x)\phi^0,\varrho(y)\phi^0\rangle\,dy$, and $\langle\varrho(x)\phi^0,\varrho(y)\phi^0\rangle=\beta_V(-x,y)\langle\phi^0,\varrho(y-x)\phi^0\rangle
=\beta_V(y,x)\overline{\vac(y-x)}=\beta_V(y,x)\vac(x-y)$ by (B1)(c) ($\vac$ is real and even by its formula). So $c_v$ satisfies \eqref{p3:gf:eq:repro};
for $v=\phi^0$ this is \eqref{p3:gf:eq:vacid} at $y=0$, and the general case of \eqref{p3:gf:eq:vacid} is the same identity for $v=\varrho(y)\phi^0$, whose coefficient is
$\beta_V(y,x)\vac(x-y)$. Also $\vac$ is continuous, integrable, even, real, $\vac(0)=1$. Hence $c$ maps $H^1_V$ into $\Sm(V)$, injectively (isometry), preserving
$\langle\ ,\ \rangle$, and $c_{\varrho(a)v}(x)=\langle\varrho(-a)\varrho(x)\phi^0,v\rangle=\beta_V(a,x)c_v(x-a)$. Onto: for $f\in\Sm(V)$, $v=\int f(y)\varrho(y)\phi^0\,dy$
(Bochner integral in $H_V$) has $c_v=\varrho[f]\vac=f$ (\cref{p3:gf:lem:schur}(a)). Density: $H^1_V\ni\varrho(y)\phi^0$, and these span a dense subspace
by irreducibility. Stability under $\omega_V$ follows from (b).
(b) Let $T=\omega_V(g)$: unitary, onto, $T\varrho(y)=\varrho(gy)T$. Choose $u=T^{-1}\phi^0$. For $v\in H^1_V$, $\int c_v(y)\varrho(gy)\phi^0\,dy=\int c_v(y)\varrho(gy)Tu\,dy
=T\int c_v(y)\varrho(y)u\,dy$ (Bochner integrals, $c_v\in L^1$). Polarising (B1)(b) in both variables gives, for all $a,b,c,d\in H_V$,
$\int\langle\varrho(y)a,b\rangle\,\overline{\langle\varrho(y)c,d\rangle}\,d\mu_V(y)=\langle a,c\rangle\langle d,b\rangle$ (both sides are conjugate-linear in $a$ and $d$,
linear in $b$ and $c$, and agree for $a=c$, $b=d$); the integrand is in $L^1$ as a product of two $L^2$ functions. With $a=\phi^0$, $b=v$, $c=u$ and any $d$,
$\langle d,\int c_v(y)\varrho(y)u\,dy\rangle=\int\langle\varrho(y)\phi^0,v\rangle\overline{\langle\varrho(y)u,d\rangle}\,dy=\langle\phi^0,u\rangle\langle d,v\rangle$. Hence
$\int c_v(y)\varrho(y)u\,dy=\langle\phi^0,u\rangle v=\overline{\langle\phi^0,T\phi^0\rangle}\,v$ for every $u\in H_V$ (no integrability of $c_u$ is needed).
By (B2), $\overline{\langle\phi^0,T\phi^0\rangle}=\Delta(g)^{-1}$, so $Tv=\Delta(g)\int c_v(y)\varrho(gy)\phi^0\,dy$; applying $c$ gives $c_{Tv}=\omega(g)c_v$. In particular
$\omega(g)$ preserves $\Sm(V)$ and $g\mapsto\omega(g)$ is a homomorphism; by \cref{p3:gf:prop:weilop}(b) the cocycle is $1$. The remaining
conditions of \cref{p3:gf:def:multaction} ($\Delta$ continuous, $\Delta(1)=1$, $\Delta(g^{-1})=\overline{\Delta(g)}$) follow from the vacuum coefficient:
$\langle\phi^0,T^{-1}\phi^0\rangle=\overline{\langle\phi^0,T\phi^0\rangle}$.
Alternatively, (a) and (b) follow from \cref{p3:gf:lem:compare}(a)--(c), without the polarised form of (B1)(b); see item (iii) after \cref{p3:gf:cor:factor}.
\end{proof}

\begin{remark}[Consistency of the normalisation]\label{p3:gf:rem:consistency}
Independently of the sources, the formula for $\Delta$ is consistent: $\vac$ is a vacuum and the cocycle \eqref{p3:gf:eq:cocycle} of $\Delta$ is identically
$1$, by a direct local computation (\cref{p3:gf:loc:cocycle} below). With \cref{p3:gf:prop:weilop} this gives a representation with all the
properties (B1), (B2). What it does not give is the invariance of the theta functional under the rational points
(\cref{p3:gf:lem:globalsplit}, proved in Part~III);
the comparison with a classical splitting (attached to $\upsilon^{-1}$, in the cases computed there) is \cref{p3:gf:rem:whichsplitting},
and no proof uses it.
\end{remark}

\providecommand{\GAP}[1]{\par\noindent\fbox{\parbox{0.95\linewidth}{\textbf{GAP.} #1}}\par}
\providecommand{\unverified}[1]{#1\textsuperscript{\textbf{[unverified]}}}
\providecommand{\Ah}{\mathbb{A}}
\providecommand{\Af}{\mathbb{A}_f}
\providecommand{\Ohat}{\widehat{\mathcal O}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\psiA}{\boldsymbol{\psi}}
\providecommand{\locL}{\Lambda}                  %
\providecommand{\Gfw}[1]{G_f[#1]}               %
\providecommand{\locint}{\mathcal O}             %

\paragraph{Idea.}
The scalar $c(g,h)$ of the general construction is an explicit double integral of three vacua times three values of the
multiplier, and we show by direct computation that it equals $1$ at every place. At a real place the integrand is a complex
Gaussian $\exp(-z^*Az)$, its integral is $(\det A)^{-1}$, and a block factorisation of $A$ shows $\det A=\Delta(g)\Delta(h)\Delta((gh)^{-1})$.
At the finite places the integral is a volume times a finite Gauss sum; the volumes cancel the moduli of the multipliers, the
elements with $c(\cdot,s)=1$ form a subgroup containing $K_0$, and for $s$ supported at one pair $\{w,\bar w\}$ the phase is
fixed by positivity (split $w$) or by a congruence modulo $4$ (self-conjugate $w$). The adelic statement is the product of the
local ones after rescaling the coordinates by the idele $\kappa$ of \cref{p3:gf:loc:adelicdata}.

\subsubsection*{Setting and input from the general part}
We use the abstract notions of the general part: a second-countable locally compact abelian group $W$ with Haar measure $\mu$, a
continuous alternating bicharacter $\beta\colon W\times W\to\C^1$ ($\beta(x,x)=1$, hence $\beta(x,y)\beta(y,x)=1$); a \emph{vacuum}
$e\colon W\to\C$: continuous, integrable, even, real-valued, $e(0)=1$, with
\begin{equation}\label{p3:gf:loc:eq:twisted}
\int_W e(z)\,e(x-y-z)\,\beta(z,y)\,\beta(z+y,x)\,d\mu(z)=e(y)\,e(x)\qquad(x,y\in W);
\end{equation}
a \emph{multiplier action} of a topological group $G$: a continuous action by group automorphisms preserving $\beta$ and $\mu$, and a
continuous $\Delta\colon G\to\C$ with $\Delta(1)=1$, $\Delta(g^{-1})=\overline{\Delta(g)}$; its \emph{cocycle} is
\begin{equation}\label{p3:gf:loc:eq:cocycle}
c(g,h)=\Delta(g)\Delta(h)\Delta((gh)^{-1})\int_W\!\!\int_W e(hx)\,e(ghy)\,\beta(x,y)\,e(x+y)\,d\mu(y)\,d\mu(x).
\end{equation}
From the general part we use only the following three facts about the Weil operators $\omega(g)$, $g\in G$, on the reproducing model
$\mathcal M$ of $e$ (a complex vector space containing $e\neq0$):
\begin{enumerate}[label=(G\arabic*)]
\item $\omega(1)$ is the identity of $\mathcal M$;
\item if $c(g,1)=1$ for all $g\in G$, then $\omega(g)\omega(h)=c(g,h)\,\omega(gh)$ for all $g,h$;
\item under the same hypothesis $|c(g,h)|=1$ for all $g,h$.
\end{enumerate}
These are \cref{p3:gf:prop:weilop}(a) and (b$'$) (with $\mathcal M=\Sm$).

\begin{proposition}[\NumberTag{ALG}\enspace Local inputs; the cocycle is trivial]\label{p3:gf:loc:cocycle}
The local cocycles have the following properties.
\begin{enumerate}[label=(\Alph*)]
\item \emph{(Real places.)} Let $\eps\in\{\pm1\}^N$. On $W=\C^N$ with $\beta_\eps(x,y)=\exp\bigl(\tfrac12(y^*\eps x-x^*\eps y)\bigr)=\exp(i\Im y^*\eps x)$
 and $\mu_\R=\pi^{-N}\cdot$(Lebesgue measure), the Gaussian $e_\R(x)=\exp(-\frac12|x|^2)$ is a vacuum. The group
 $\U(\eps)=\{g\in\GL_N(\C):g^*\eps g=\eps\}$, acting linearly, preserves $\beta_\eps$ and $\mu_\R$; with
 $\Delta_\eps(g)=\overline{\det g_{--}}$ ($g_{--}$ the block of $g$ on the coordinates of sign $-1$; $\Delta_\eps=1$ if there are none) it is
 a multiplier action, and its cocycle is identically $1$.
\item \emph{(Finite places.)} On $W=\Af(E)^N$ with $\beta_f(x,y)=\psi_0(\frac12y^*x)$, $\psi_0(z)=\psiA_f(\jmath\alpha\bar\alpha z)$, and the
 Haar measure $\mu_f$ with $\mu_f(\Ohat^N)=1$, the function $e_f(x)=\psiA_f(-\frac14(\alpha x)^*(\alpha x))=\psi_0(\frac12c_\jmath x^*x)$ for
 $x\in\Ohat^N$, $e_f(x)=0$ otherwise, is a vacuum. The group $G_f=\U(1_N)(\Af)$ acts by matrices preserving $\beta_f$ and $\mu_f$. The finite
 multiplier $\Delta_f(g)=\chi_f(\det u)$, where $u\Ohat^N=\Ohat^N\cap g^{-1}\Ohat^N$ and $\chi_f=\upsilon|\cdot|^{-1/2}$, is well defined and
 locally constant, $\Delta_f(1)=1$, $\Delta_f(g^{-1})=\overline{\Delta_f(g)}$, $|\Delta_f(g)|^2=[\Ohat^N:\Ohat^N\cap g^{-1}\Ohat^N]$; so
 $(G_f,\Delta_f)$ is a multiplier action, and its cocycle is identically $1$.
\item \emph{(Adelic product.)} On $W=\Ah_E^n$ with signs $s\in\{\pm1\}^n$, let $\beta(x,y)=\psi_E(\frac12\jmath\,h(y,x))$, $h(y,x)=\sum_i s_i\bar
 y_ix_i$ at the infinite places and $\sum_i\bar y_ix_i$ at the finite places, and
 \[
 e(x)=\exp\Bigl(-\pi\sum_{\tau\in\Phi}\Im\tau(\jmath)\,|x_\tau|^2\Bigr)\cdot\begin{cases}\psiA_f(-\frac14x_f^*x_f)&x_f\in\alpha\Ohat^n,\\0&\text{otherwise.}\end{cases}
 \]
 With the measure $\mu$ of \cref{p3:gf:loc:adelicdata}, $e$ is a vacuum; $G=G_\infty\times G_f$ acts by matrices preserving $\beta$ and $\mu$; with
 $\Delta(g)=\prod_{\tau\in\Phi}\Delta_s(g_\tau)\cdot\Delta_f(g_f)$ it is a multiplier action whose cocycle is identically $1$. All of this is the
 product of (A) (once for each $\tau\in\Phi$) and (B), transported along the rescaling by $\kappa$.
\end{enumerate}
\end{proposition}

The proof occupies the rest of this subsection; it is assembled at its end.

\subsubsection*{Two general remarks}

\begin{lemma}[\AnalysisTag{REP}\enspace The radical of a cocycle]\label{p3:gf:loc:radical}
Let $(G,\Delta)$ be a multiplier action with cocycle $c$ and $c(g,1)=1$ for all $g$. Then
$c(g,h)\,c(gh,k)=c(h,k)\,c(g,hk)$ for all $g,h,k$, and $R=\{s\in G:\ c(g,s)=1\text{ for all }g\in G\}$ is a subgroup of $G$.
\end{lemma}

\begin{proof}
By (G2), we have
\begin{equation*}
(\omega(g)\omega(h))\omega(k)=c(g,h)c(gh,k)\,\omega(ghk),\qquad
\omega(g)(\omega(h)\omega(k)) = c(h,k)c(g,hk)\,\omega(ghk).
\end{equation*}
The operator $\omega(ghk)$ is not zero: for $x=ghk$, (G2) and (G1) give $\omega(x^{-1})\omega(x)=c(x^{-1},x)\cdot\mathrm{id}$, and $c(x^{-1},x)\ne0$ by (G3), while
$\mathcal M\ne0$. This proves the identity. Now $1\in R$ by hypothesis. If $s,t\in R$, the identity for $(g,s,t)$ reads
$c(g,s)c(gs,t)=c(s,t)c(g,st)$, i.e.\ $1=c(g,st)$. If $s\in R$, the identity for $(g,s^{-1},s)$ reads $c(g,s^{-1})c(gs^{-1},s)=c(s^{-1},s)c(g,1)$,
i.e.\ $c(g,s^{-1})=1$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Products and transport]\label{p3:gf:loc:product}
Vacua behave under products as follows.
\begin{enumerate}[label=(\alph*)]
\item For $i=1,2$ let $e_i$ be a vacuum for $(W_i,\beta_i,\mu_i)$ with $|e_i|\le1$, and $(G_i,\Delta_i)$ a multiplier action with cocycle
 $c_i$. On $W=W_1\times W_2$ put $\beta=\beta_1\otimes\beta_2$, $\mu=\mu_1\times\mu_2$, $e=e_1\otimes e_2$. Then $e$ is a vacuum with
 $|e|\le1$, and $G_1\times G_2$ acting componentwise with $\Delta(g_1,g_2)=\Delta_1(g_1)\Delta_2(g_2)$ is a multiplier action with cocycle
 $c_1c_2$ (componentwise).
\item If $\Psi\colon W'\to W$ is an isomorphism of topological groups, $e'=e\circ\Psi$, $\beta'=\beta\circ(\Psi\times\Psi)$, $\Psi_*\mu'=\mu$, and
 $\Psi(gx)=g\Psi(x)$ for an action of $G$ on both, then $e'$ is a vacuum for $(W',\beta',\mu')$ iff $e$ is one for $(W,\beta,\mu)$, and
 $(G,\Delta)$ is a multiplier action on one side iff on the other, with the same cocycle.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\beta$ is a continuous alternating bicharacter, $e$ is continuous, even, real, $e(0)=1$, $|e|\le1$, and integrable by Tonelli. In
\eqref{p3:gf:loc:eq:twisted} for $e$ the integrand at $z=(z_1,z_2)$ is the product of the two integrands for $e_1$, $e_2$; each is
integrable, being bounded by $|e_i(z_i)|$; so by Fubini the integral is the product $e_1(y_1)e_1(x_1)\cdot e_2(y_2)e_2(x_2)$. The
componentwise action preserves $\beta$ and $\mu$; $\Delta$ is continuous, $\Delta(1)=1$, $\Delta(g^{-1})=\overline{\Delta(g)}$. In
\eqref{p3:gf:loc:eq:cocycle} the integrand is again the product of the two integrands; the $i$-th is bounded by
$|e_i(h_ix_i)|\,|e_i(g_ih_iy_i)|$, whose integral over $W_i\times W_i$ is $(\int|e_i|d\mu_i)^2$ because $h_i$ and $g_ih_i$ preserve $\mu_i$. So the
integrand is integrable on $W\times W$, the iterated integral equals the integral over $W\times W$ (Fubini), which is the product of the two
double integrals; multiplying by $\Delta(g)\Delta(h)\Delta((gh)^{-1})=\prod_i\Delta_i(g_i)\Delta_i(h_i)\Delta_i((g_ih_i)^{-1})$ gives $c=c_1c_2$.
(b) Change of variables $x=\Psi(x')$ in every integral.
\end{proof}

\subsubsection*{(A) The real place}

Fix $\eps\in\{\pm1\}^N$, also viewed as the diagonal matrix; $I_\pm=\{i:\eps_i=\pm1\}$; $P$ and $Q=1-P$ the diagonal projections on the
coordinates in $I_+$ and $I_-$, so $\eps=P-Q$. For $x,y\in\C^N$, $y^*x=\sum_i\bar y_ix_i$ and $|x|^2=x^*x$. Write $m(x)=\det x_{--}$ for a
square matrix $x$ (the minor on $I_-\times I_-$; $m(x)=1$ if $I_-=\emptyset$), so $\Delta_\eps(g)=\overline{m(g)}$.

\begin{lemma}[\AnalysisTag{ANA}\enspace Complex Gaussian integral]\label{p3:gf:loc:gauss}
Let $A\in M_N(\C)$ with $A+A^*$ positive definite and $a\in\C^N$. Then $\det A\ne0$, $z\mapsto\exp(-z^*A(z-a))$ is $\mu_\R$-integrable, and
\[
\int_{\C^N}\exp\bigl(-z^*A(z-a)\bigr)\,d\mu_\R(z)=(\det A)^{-1}.
\]
\end{lemma}

\begin{proof}
\emph{Integrability.} $\Re(z^*Az)=\frac12z^*(A+A^*)z\ge\lambda|z|^2$ with $\lambda>0$ the least eigenvalue of $\frac12(A+A^*)$, so the modulus of the
integrand is at most $\exp(-\lambda|z|^2+|Aa|\,|z|)$, which is integrable.

\emph{$N=1$.} Let $d\in\C$, $\Re d>0$, $a\in\C$. In polar coordinates $z=\rho e^{i\theta}$, $\exp(-d\bar z(z-a))=e^{-d\rho^2}\sum_{k\ge0}(da\rho)^ke^{-ik\theta}/k!$,
the series converging uniformly in $\theta$; the $\theta$-integral kills the terms $k\ge1$, so
$\frac1\pi\int_\C\exp(-d\bar z(z-a))\,dz=\frac1\pi\int_0^\infty2\pi e^{-d\rho^2}\rho\,d\rho=\frac1d$ (Fubini applies by the bound above).

\emph{General $N$.} Let $H=\frac12(A+A^*)$ (positive definite) and $S=\frac1{2i}(A-A^*)$ (Hermitian), so $A=H+iS$. Write $H=B^*B$ with $B$
invertible and $B^{*-1}SB^{-1}=U\Lambda U^*$ with $U$ unitary and $\Lambda=\diag(\lambda_j)$ real. With $p=U^*B$ we get $A=p^*Dp$, $D=\diag(1+i\lambda_j)$,
so $\det A=|\det p|^2\prod_j(1+i\lambda_j)\ne0$. Substitute $w=pz$: Lebesgue measure on $\C^N=\R^{2N}$ transforms by the real determinant
$|\det p|^2$ of $p$, so $d\mu_\R(z)=|\det p|^{-2}d\mu_\R(w)$, and $z^*A(z-a)=\sum_j(1+i\lambda_j)\bar w_j(w_j-b_j)$ with $b=pa$. By Fubini and the case
$N=1$ the integral is $|\det p|^{-2}\prod_j(1+i\lambda_j)^{-1}=(\det A)^{-1}$.
\end{proof}

For $x\in\C^N$ let $\zeta(x)\in\C^N$ be the vector with $\zeta(x)_i=\bar x_i$ for $i\in I_+$ and $\zeta(x)_i=x_i$ for $i\in I_-$ (the
\emph{holomorphic coordinates}); $\zeta$ is $\R$-linear, $|\zeta(x)|=|x|$, and $\zeta$ preserves $\mu_\R$.

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace The real vacuum]\label{p3:gf:loc:realvac}
The real vacuum satisfies the following identities.
\begin{enumerate}[label=(\alph*)]
\item $\beta_\eps(y,x)\,e_\R(x-y)=e_\R(x)\,e_\R(y)\,\exp\bigl(\zeta(y)^*\zeta(x)\bigr)$ for $x,y\in\C^N$.
\item For $b,c\in\C^N$: $\int_{\C^N}\exp\bigl(-|w|^2+w^*b+c^{\mathsf T}w\bigr)\,d\mu_\R(w)=\exp(c^{\mathsf T}b)$, where $c^{\mathsf T}w=\sum_ic_iw_i$.
\item $\beta_\eps$ is a continuous alternating bicharacter with values in $\C^1$, and $e_\R$ is a vacuum for $(\C^N,\beta_\eps,\mu_\R)$, with
 $0<e_\R\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are exponentials. The exponent on the left is $\frac12(x^*\eps y-y^*\eps x)-\frac12(|x|^2+|y|^2-x^*y-y^*x)$. Its part that is not
$-\frac12|x|^2-\frac12|y|^2$ is $\frac12\sum_i\bigl(\eps_i(\bar x_iy_i-\bar y_ix_i)+\bar x_iy_i+\bar y_ix_i\bigr)$, whose $i$-th term is $\bar x_iy_i$ if
$\eps_i=1$ and $\bar y_ix_i$ if $\eps_i=-1$; that is $\overline{\zeta(y)_i}\,\zeta(x)_i$ in both cases.

(b) Substitute $w=u+\bar c$ ($\mu_\R$ is translation invariant). The exponent becomes
$-|u|^2-u^*\bar c-c^{\mathsf T}u-c^{\mathsf T}\bar c+u^*b+c^{\mathsf T}b+c^{\mathsf T}u+c^{\mathsf T}\bar c=-u^*\bigl(u-(b-\bar c)\bigr)+c^{\mathsf T}b$, and
\cref{p3:gf:loc:gauss} with $A=1$, $a=b-\bar c$ gives the claim.

(c) $\beta_\eps$ is continuous, multiplicative in each variable, of modulus one (the exponent is $i\Im(y^*\eps x)$) and $\beta_\eps(x,x)=1$.
$e_\R$ is continuous, even, real, integrable, $e_\R(0)=1$, $0<e_\R\le1$. For \eqref{p3:gf:loc:eq:twisted}: since $\beta$ is an alternating
bicharacter, $\beta(z,y)\beta(z+y,x)=\beta(z,x)\beta(y,x)\beta(z,y)=\beta(z,x)\,\beta(y,x-z)$ (as $\beta(y,-z)=\beta(y,z)^{-1}=\beta(z,y)$). Applying (a)
to the pairs $(y,x-z)$ and $(z,x)$, and using $\R$-linearity of $\zeta$ and $e_\R(z)^2=e^{-|z|^2}$, the integrand of \eqref{p3:gf:loc:eq:twisted} is
\[
e_\R(z)\,\beta(z,x)\,\bigl[\beta(y,x-z)e_\R(x-z-y)\bigr]
=e_\R(x)e_\R(y)\,e^{\zeta(y)^*\zeta(x)}\cdot\exp\bigl(-|z|^2+\zeta(z)^*\zeta(x)-\zeta(y)^*\zeta(z)\bigr).
\]
Substituting $w=\zeta(z)$ and applying (b) with $b=\zeta(x)$, $c=-\overline{\zeta(y)}$ (so $c^{\mathsf T}w=-\zeta(y)^*w$), the integral of the last
factor is $\exp(-\zeta(y)^*\zeta(x))$. So the integral is $e_\R(x)e_\R(y)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace The Gaussian determinant]\label{p3:gf:loc:realdet}
Let $g,h\in\U(\eps)$, $k=gh$, and
\[
A=\tfrac12\begin{pmatrix}h^*h+1&1+\eps\\1-\eps&k^*k+1\end{pmatrix}\in M_{2N}(\C).
\]
Then $A+A^*$ is positive definite and $\det A=\Delta_\eps(g)\,\Delta_\eps(h)\,\Delta_\eps(k^{-1})$.
\end{lemma}

\begin{proof}
\emph{Positivity.} $A+A^*=J^*J+\begin{psmallmatrix}1&1\\1&1\end{psmallmatrix}$ with $J=\diag(h,k)$ invertible; $J^*J$ is positive definite and
$\begin{psmallmatrix}1&1\\1&1\end{psmallmatrix}$ (blocks $1_N$) is positive semidefinite.

\emph{Minors.} For a square matrix $x$ put $T_x=P+Qx$: its rows in $I_+$ are unit rows and its rows in $I_-$ are those of $x$, so expanding
along the unit rows, $\det T_x=m(x)$. For $x\in\U(\eps)$ we have $x^{-1}=\eps x^*\eps$, whose $I_-\times I_-$ block is $(-1)(x_{--})^*(-1)$, so
$m(x^{-1})=\overline{m(x)}$; and $|\det x|=1$ because $|\det x|^2\det\eps=\det\eps$. Also $PQ=QP=0$, $P^2=P$, $Q^2=Q$, $QT_x=Qx$.

\emph{Factorisation.} The relation $x^*\eps x=\eps$ reads $x^*Px-x^*Qx=P-Q$; with $x^*x=x^*Px+x^*Qx$ it gives
$\frac12(x^*x+1)=P+x^*Qx=x^*Px+Q$. Put
\[
L=\begin{pmatrix}T_h&Q\\0&T_{k^{-1}}k\end{pmatrix},\quad
M=\begin{pmatrix}P&-Q\\1&1\end{pmatrix},\quad
R=\begin{pmatrix}1&1\\-T_h&T_{g^{-1}}k-T_h\end{pmatrix}.
\]
Using $T_{g^{-1}}k=(P+Qg^{-1})gh=Pk+Qh$ one finds $MR=\begin{psmallmatrix}T_h&P\\Q-Qh&Q+Pk\end{psmallmatrix}$: indeed
$P+QT_h=P+Qh=T_h$, $P-Q(T_{g^{-1}}k-T_h)=P-Qh+Qh=P$, $1-T_h=Q-Qh$, $1+T_{g^{-1}}k-T_h=Q+Pk$. Next, with $T_h^*=P+h^*Q$ and
$(T_{k^{-1}}k)^*=(Pk+Q)^*=k^*P+Q$,
\begin{align*}
L^*\,MR&=\begin{pmatrix}(P+h^*Q)(P+Qh)&(P+h^*Q)P\\ Q(P+Qh)+(k^*P+Q)(Q-Qh)&(k^*P+Q)(Q+Pk)\end{pmatrix}\\
&=\begin{pmatrix}P+h^*Qh&P\\Q&k^*Pk+Q\end{pmatrix}=A,
\end{align*}
by the identities for $\frac12(x^*x+1)$ with $x=h,k$, and $\frac12(1+\eps)=P$, $\frac12(1-\eps)=Q$.

\emph{Determinants.} $\det L=\det T_h\det(T_{k^{-1}})\det k$ (block triangular); $\det M=\det(1)\det(P-(-Q)\cdot1^{-1}\cdot1)=\det(P+Q)=1$;
$\det R=\det(1)\det\bigl(T_{g^{-1}}k-T_h+T_h\bigr)=\det T_{g^{-1}}\det k$ (Schur complements of invertible diagonal blocks). Hence
\[
\det A=\overline{m(h)}\;\overline{m(k^{-1})}\;\overline{\det k}\;m(g^{-1})\det k=\Delta_\eps(h)\,\Delta_\eps(k^{-1})\,\Delta_\eps(g),
\]
since $|\det k|=1$ and $m(g^{-1})=\overline{m(g)}=\Delta_\eps(g)$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The real multiplier action]\label{p3:gf:loc:realaction}
$\U(\eps)$ acting linearly on $\C^N$ preserves $\beta_\eps$ and $\mu_\R$; $\Delta_\eps$ is continuous, $\Delta_\eps(1)=1$,
$\Delta_\eps(g^{-1})=\overline{\Delta_\eps(g)}$; and the cocycle \eqref{p3:gf:loc:eq:cocycle} of $(\U(\eps),\Delta_\eps)$ for the vacuum $e_\R$ is
identically $1$.
\end{lemma}

\begin{proof}
$(gy)^*\eps(gx)=y^*g^*\eps gx=y^*\eps x$, so $\beta_\eps$ is preserved; $g$ scales Lebesgue measure by its real determinant $|\det g|^2=1$.
$\Delta_\eps$ is a polynomial in the entries and their conjugates, $\Delta_\eps(1)=1$, and $\Delta_\eps(g^{-1})=\overline{m(g^{-1})}=m(g)=
\overline{\Delta_\eps(g)}$ (proof of \cref{p3:gf:loc:realdet}). For the cocycle, with $k=gh$ and $z=(x,y)\in\C^{2N}$, the integrand
$e_\R(hx)e_\R(ky)\beta_\eps(x,y)e_\R(x+y)$ is $\exp(E)$ with
\[
E=-\tfrac12x^*h^*hx-\tfrac12y^*k^*ky+\tfrac12(y^*\eps x-x^*\eps y)-\tfrac12(x+y)^*(x+y)=-z^*Az,
\]
$A$ as in \cref{p3:gf:loc:realdet} (expand $z^*Az=\frac12[x^*(h^*h+1)x+x^*(1+\eps)y+y^*(1-\eps)x+y^*(k^*k+1)y]$). By \cref{p3:gf:loc:gauss} (with $a=0$)
it is integrable on $\C^{2N}$, so by Fubini the iterated integral is $\int_{\C^{2N}}e^{-z^*Az}d\mu_\R(z)=(\det A)^{-1}$ ($\mu_\R$ on $\C^{2N}$ is the
product of those on the two factors). By \cref{p3:gf:loc:realdet}, $c(g,h)=\Delta_\eps(g)\Delta_\eps(h)\Delta_\eps(k^{-1})/\det A=1$.
\end{proof}

\emph{Degenerate cases.} If all signs are $+$ then $\Delta_\eps\equiv1$, $\U(\eps)=\U(N)$ and $A=\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}$; if all
signs are $-$ then $\Delta_\eps(g)=\overline{\det g}$; $N=1$ is included. The argument does not distinguish these cases.

\subsubsection*{(B) The finite places}

\emph{Notation.} $\psiA_f$ is the standard additive character of $\Af(E)$ (\cref{p3:def:weildata}(b)): $\psiA_f(z)=\exp(2\pi i\,\mathrm{Tr}_{E/\Q}a)$
for $a\in E$ with $z-a\in\Ohat$. Bars denote the conjugation of $E$ and of $\Af(E)$; for a finite place $w$ it induces an isomorphism
$c_w\colon E_{\bar w}\to E_w$ of completions with $(\bar z)_w=c_w(z_{\bar w})$. Put $\psi_0(z)=\psiA_f(\jmath\alpha\bar\alpha z)$,
$c_\jmath=(1-\jmath^{-1})/2\in\cO_E$ (\cref{p3:def:weildata}(a)), so $c_\jmath+\bar c_\jmath=1$; $\locL=\Ohat^N$; $\mu_f$ the Haar measure on
$\Af^N=\Af(E)^N$ with $\mu_f(\locL)=1$; $x^*y=\sum_i\bar x_iy_i\in\Af(E)$ for $x,y\in\Af^N$. For $x\in\Af^N$ let $s(x)=\psi_0(\frac12c_\jmath\,x^*x)$,
so $e_f=s\cdot\one_\locL$. $G_f=\{g\in\GL_N(\Af):g^*g=1\}$ ($g^*=\bar g^{\mathsf T}$), $K_0=G_f\cap\GL_N(\Ohat)$. For a finite place $w$:
$\locint_w$, $\varpi_w$, $k_w$, $q_w=\#k_w$; the same letter $\varpi_w$ denotes the idele with component $\varpi_w$ at $w$ and $1$ at all other
places (finite and infinite); $\one_w\in\Ohat$ is the idempotent with component $1$ at $w$ and $0$ elsewhere. $\chi_f(x)=\upsilon(x)|x|^{-1/2}$ for a
finite idele $x$ extended by $1$ at the infinite places, and $\chi_w=\chi_f(\varpi_w)=\upsilon(\varpi_w)\,q_w^{1/2}$.

\begin{lemma}[\AnalysisTag{REP}\enspace The character $\psi_0$]\label{p3:gf:loc:psi0}
The character $\psi_0$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\psi_0$ is a continuous character of $\Af(E)$ whose values are roots of unity.
\item $\psiA_f(\bar z)=\psiA_f(z)$ and $\psi_0(\bar z)=\psi_0(-z)$; hence $\psi_0(t+\bar t)=1$ for every $t\in\Af(E)$. Moreover $\psiA_f(z)=1$ if $\bar z=-z$, and
 $\psiA_f(\frac12(z+\bar z))=\psiA_f(z)$.
\item $\{z\in\Af(E):\psi_0(zu)=1\text{ for all }u\in\Ohat\}=\Ohat$; in particular $\psi_0=1$ on $\Ohat$.
\item For $x\in\Af^N$: $\psi_0(x^*z)=1$ for all $z\in\locL$ iff $x\in\locL$; hence $\int_\locL\psi_0(x^*z)\,d\mu_f(z)=\one_\locL(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\psiA_f$ is trivial on the open subgroup $\Ohat$, and $\mathrm{Tr}_{E/\Q}a\in\Q$. (b) If $z-a\in\Ohat$ with $a\in E$, then $\bar z-\bar a\in\Ohat$ and
$\mathrm{Tr}\,\bar a=\mathrm{Tr}\,a$. Since $\overline{\jmath\alpha\bar\alpha}=-\jmath\alpha\bar\alpha$, $\psi_0(\bar z)=\psiA_f(\overline{-\jmath\alpha\bar\alpha z})=\psi_0(-z)$, and
$\psi_0(t+\bar t)=\psi_0(t)\psi_0(-t)=1$. Next $\psiA_f(\frac12\bar z)=\psiA_f(\frac12z)$, so $\psiA_f(\frac12(z+\bar z))=\psiA_f(\frac12z)^2=\psiA_f(z)$; if $\bar z=-z$ this
gives $\psiA_f(z)=\psiA_f(0)=1$. (c) is \cref{p3:def:weildata}(b) (self-duality of $\Ohat$ for $(z,u)\mapsto\psi_0(zu)$). (d) If $x\in\locL$ then
$x^*z\in\Ohat$. Conversely, testing $z=u\,\mathbf e_i$ ($u\in\Ohat$, $\mathbf e_i$ the $i$-th unit vector) gives $\psi_0(\bar x_iu)=1$ for all $u$, so
$\bar x_i\in\Ohat$ by (c) and $x_i\in\Ohat$. Finally $z\mapsto\psi_0(x^*z)$ is a continuous character of the compact group $\locL$; its integral
is $\mu_f(\locL)=1$ if it is trivial and $0$ otherwise (translation invariance).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Bicharacter and phase]\label{p3:gf:loc:semichar}
The finite local data have the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\beta_f$ is a continuous alternating bicharacter with values in $\C^1$, and $\beta_f(gx,gy)=\beta_f(x,y)$, $s(gx)=s(x)$ for $g\in G_f$.
\item $s(x)\,s(y)\,\beta_f(x,y)=\psi_0(\bar c_\jmath\,y^*x)\,s(x+y)$ for all $x,y\in\Af^N$.
\item $s(x)\in\{\pm1\}$ for $x\in\locL$; and $e_f(x)\,e_f(y)\,\beta_f(x,y)=e_f(x+y)$ whenever $y\in\locL$ ($x$ arbitrary).
\item $s(x)=\psiA_f\bigl(-\frac14(\alpha x)^*(\alpha x)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Additivity in each variable and continuity are clear, $|\psi_0|=1$, and $(gy)^*(gx)=y^*g^*gx=y^*x$. Since $x^*x=\overline{x^*x}$ and
$c_\jmath+\bar c_\jmath=1$, $\frac12x^*x=t+\bar t$ with $t=\frac12c_\jmath x^*x$, so $\beta_f(x,x)=1$ by \cref{p3:gf:loc:psi0}(b).
(b) The argument of $\psi_0$ on the left minus that on the right is
$\frac12y^*x-\bar c_\jmath y^*x-\frac12c_\jmath(x^*y+y^*x)=-\frac12\bar c_\jmath y^*x-\frac12c_\jmath x^*y=-(t+\bar t)$ with $t=\frac12c_\jmath x^*y$ (we used
$\frac12-\bar c_\jmath-\frac12c_\jmath=-\frac12\bar c_\jmath$); apply \cref{p3:gf:loc:psi0}(b).
(c) For $x\in\locL$, (b) with $y=-x$ gives $s(x)^2\beta_f(x,-x)=\psi_0(-\bar c_\jmath x^*x)s(0)$; here $\beta_f(x,-x)=\beta_f(x,x)^{-1}=1$, $s(0)=1$,
and $\bar c_\jmath x^*x\in\Ohat$, so $s(x)^2=1$. If $x,y\in\locL$ then $x+y\in\locL$ and (b) gives the claim because $\bar c_\jmath y^*x\in\Ohat$; if
$x\notin\locL$ then $x+y\notin\locL$ and both sides vanish.
(d) $\jmath\alpha\bar\alpha\cdot\frac12c_\jmath x^*x=\frac14(\jmath-1)X$ with $X=(\alpha x)^*(\alpha x)=\bar X$, because $\jmath c_\jmath=\frac12(\jmath-1)$.
Now $\psiA_f(\frac14\jmath X)=1$ by \cref{p3:gf:loc:psi0}(b), as $\overline{\jmath X}=-\jmath X$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace The finite vacuum]\label{p3:gf:loc:finvac}
$e_f$ is a vacuum for $(\Af^N,\beta_f,\mu_f)$, and $|e_f|\le1$.
\end{lemma}

\begin{proof}
$\locL$ is compact and open, so $e_f=s\cdot\one_\locL$ is continuous and integrable; it is even, $e_f(0)=1$, and real with values in
$\{0,\pm1\}$ by \cref{p3:gf:loc:semichar}(c). For \eqref{p3:gf:loc:eq:twisted} let $I(z)$ be the integrand; $I(z)=0$ for $z\notin\locL$. Let
$z\in\locL$. By \cref{p3:gf:loc:semichar}(c) applied to $(x-y,-z)$, $e_f(x-y-z)=e_f(x-y)e_f(z)\beta_f(x-y,z)^{-1}$; and
$\beta_f(z+y,x)=\beta_f(z,x)\beta_f(y,x)$, $\beta_f(x-y,z)^{-1}=\beta_f(z,x)\beta_f(y,z)$. Since $e_f(z)^2=1$ and $\beta_f(z,y)\beta_f(y,z)=1$,
\[
I(z)=\beta_f(z,x)^2\,\beta_f(y,x)\,e_f(x-y)=\psi_0(x^*z)\,\beta_f(y,x)\,e_f(x-y).
\]
By \cref{p3:gf:loc:psi0}(d), $\int I\,d\mu_f=\one_\locL(x)\,\beta_f(y,x)\,e_f(x-y)$. If $x\notin\locL$ both sides of \eqref{p3:gf:loc:eq:twisted} vanish.
If $x\in\locL$, \cref{p3:gf:loc:semichar}(c) for $(-y,x)$ gives $e_f(x-y)=e_f(y)e_f(x)\beta_f(-y,x)=e_f(y)e_f(x)\beta_f(y,x)^{-1}$, and the
integral is $e_f(y)e_f(x)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Local index]\label{p3:gf:loc:index}
Let $w$ be a finite place and $A\in\GL_N(E_w)$.
\begin{enumerate}[label=(\alph*)]
\item There are $k,k'\in\GL_N(\locint_w)$ and $\mu_1,\dots,\mu_N\in\Z$ with $A=k\diag(\varpi_w^{\mu_i})k'$.
\item Define $n(A)\ge0$ by $q_w^{n(A)}=[\locint_w^N:\locint_w^N\cap A^{-1}\locint_w^N]$. Then $n(A)=\sum_i\max(0,-\mu_i)$, and
 $\locint_w^N\cap A^{-1}\locint_w^N=u\locint_w^N$ with $u=k'^{-1}\diag(\varpi_w^{\max(0,-\mu_i)})$.
\item $n(kAk')=n(A)$ for $k,k'\in\GL_N(\locint_w)$; $n(1)=0$; $n(A^{\mathsf T})=n(A)$; $n(c_w(A))=n(A)$ for $A\in\GL_N(E_{\bar w})$; and
 $n(A^{-1})=n(A)+\ord_w\det A$.
\item If $u\in\GL_N(E_w)$ has entries in $\locint_w$ then $[\locint_w^N:u\locint_w^N]=q_w^{\ord_w\det u}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Elementary divisors over the discrete valuation ring $\locint_w$: after scaling by a power of $\varpi_w$ we may assume $A$ integral;
permute an entry of least valuation to position $(1,1)$, clear its row and column by elementary row and column operations over
$\locint_w$ (every other entry of the row and column is a multiple of it), and induct on $N$.
(b) $A^{-1}\locint_w^N=k'^{-1}\diag(\varpi_w^{-\mu_i})\locint_w^N$ and $k'^{-1}\locint_w^N=\locint_w^N$, so
$\locint_w^N\cap A^{-1}\locint_w^N=k'^{-1}\bigoplus_i(\locint_w\cap\varpi_w^{-\mu_i}\locint_w)=k'^{-1}\bigoplus_i\varpi_w^{\max(0,-\mu_i)}\locint_w$, of index
$\prod_iq_w^{\max(0,-\mu_i)}$ in $k'^{-1}\locint_w^N=\locint_w^N$.
(c) $kAk'$, $A^{\mathsf T}=k'^{\mathsf T}\diag(\varpi_w^{\mu_i})k^{\mathsf T}$ and $c_w(A)=c_w(k)\diag(c_w(\varpi_{\bar w})^{\mu_i})c_w(k')$ have the same
exponents $\mu_i$ ($c_w(\varpi_{\bar w})$ is a uniformiser of $E_w$); $A^{-1}=k'^{-1}\diag(\varpi_w^{-\mu_i})k^{-1}$ has $n(A^{-1})=\sum\max(0,\mu_i)=
\sum\max(0,-\mu_i)+\sum\mu_i$ and $\ord_w\det A=\sum\mu_i$.
(d) Write $u=k\diag(\varpi_w^{\mu_i})k'$ by (a); the $\mu_i$ are $\ge0$ since $\diag(\varpi_w^{\mu_i})=k^{-1}uk'^{-1}$ is integral, and
$[\locint_w^N:u\locint_w^N]=\prod q_w^{\mu_i}=q_w^{\ord_w\det u}$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace The finite multiplier]\label{p3:gf:loc:finmult}
For $g\in\GL_N(\Af)$ there is $u\in\GL_N(\Af)$ with $u\locL=\locL\cap g^{-1}\locL$, and $\Delta_f(g):=\chi_f(\det u)$ does not depend on the choice of $u$:
\begin{equation}\label{p3:gf:loc:eq:Deltaf}
\Delta_f(g)=\prod_w\chi_w^{\,n(g_w)},\qquad\chi_w=\upsilon(\varpi_w)\,q_w^{1/2}
\end{equation}
(a finite product: $n(g_w)=0$ when $g_w\in\GL_N(\locint_w)$). Moreover:
\begin{enumerate}[label=($\Delta$\arabic*)]
\item $\Delta_f(kgk')=\Delta_f(g)$ for $k,k'\in\GL_N(\Ohat)$; $\Delta_f(1)=1$; $\Delta_f\ne0$; $\Delta_f$ is locally constant on $G_f$.
\item $|\Delta_f(g)|^2=[\locL:\locL\cap g^{-1}\locL]=\mu_f(\locL\cap g^{-1}\locL)^{-1}$.
\item $\Delta_f(g^{-1})=\overline{\Delta_f(g)}$ for $g\in G_f$.
\item $\Delta_f(gg')=\Delta_f(g)\Delta_f(g')$ if at every finite place $w$ one of $g_w$, $g'_w$ is $1$.
\item $G_f$ preserves $\mu_f$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The character $\chi_f$.} A finite idele $y$ with $y_w\in\locint_w^\times$ for all $w$ has $\upsilon(y)=1$ by \cref{p3:def:weildata}(c)(ii) (its
infinite components are $1$) and $|y|=1$, so $\chi_f(y)=1$. Every finite idele is $x=y\prod_w\varpi_w^{\ord_wx}$ (finite product) with such a
$y$; hence $\chi_f(x)=\prod_w\chi_w^{\ord_wx}$, as $|\varpi_w|=q_w^{-1}$.

\emph{Existence and \eqref{p3:gf:loc:eq:Deltaf}.} $\locL\cap g^{-1}\locL=\prod_w(\locint_w^N\cap g_w^{-1}\locint_w^N)$. Take $u_w$ as in
\cref{p3:gf:loc:index}(b) where $g_w\notin\GL_N(\locint_w)$ and $u_w=1$ elsewhere; then $u\in\GL_N(\Af)$ and $u\locL=\locL\cap g^{-1}\locL$. Conversely,
for any such $u$ and every $w$, $u_w\locint_w^N=\locint_w^N\cap g_w^{-1}\locint_w^N$; so $u_w$ is integral and $\ord_w\det u_w=n(g_w)$ by
\cref{p3:gf:loc:index}(d). With the formula for $\chi_f$ this is \eqref{p3:gf:loc:eq:Deltaf}.

($\Delta$1) by \eqref{p3:gf:loc:eq:Deltaf} and \cref{p3:gf:loc:index}(c); $\chi_w\ne0$. In particular $\Delta_f(gk)=\Delta_f(g)$ for $k$ in the open subgroup
$K_0$ of $G_f$. ($\Delta$2) $|\chi_w|^2=q_w$, so $|\Delta_f(g)|^2=\prod_wq_w^{n(g_w)}=\prod_w[\locint_w^N:\locint_w^N\cap g_w^{-1}\locint_w^N]$; and an
open subgroup $H\subset\locL$ has $\mu_f(H)=[\locL:H]^{-1}$. ($\Delta$4) is clear from \eqref{p3:gf:loc:eq:Deltaf}.

($\Delta$3) For $g\in G_f$, $g^{-1}=g^*$, whose $w$-component is $c_w(g_{\bar w})^{\mathsf T}$. By \cref{p3:gf:loc:index}(c),
$n((g^{-1})_w)=n(g_{\bar w})$, so $\Delta_f(g^{-1})=\prod_w\chi_w^{n(g_{\bar w})}=\prod_w\chi_{\bar w}^{n(g_w)}$. The idele $\overline{\varpi_w}$ is a
uniformiser idele at $\bar w$ (its $\bar w$-component is $c_{\bar w}(\varpi_w)$), and $\upsilon(\bar x)=\upsilon(x)^{-1}=\overline{\upsilon(x)}$ by
\cref{p3:def:weildata}(c)(i) and $|\upsilon|=1$; with $q_{\bar w}=q_w$ this gives $\chi_{\bar w}=\overline{\chi_w}$ (the value at a uniformiser does not
depend on its choice, by the formula for $\chi_f$). Hence $\Delta_f(g^{-1})=\overline{\Delta_f(g)}$.

($\Delta$5) $B\mapsto\mu_f(gB)$ is a Haar measure, so it suffices to show $\mu_f(g\locL)=1$. Now $g\locL\cap\locL=g(\locL\cap g^{-1}\locL)$, so
$[g\locL:g\locL\cap\locL]=[\locL:\locL\cap g^{-1}\locL]=|\Delta_f(g)|^2$; and $\mu_f(g\locL\cap\locL)=|\Delta_f(g^{-1})|^{-2}$ by ($\Delta$2). By
($\Delta$3), $\mu_f(g\locL)=|\Delta_f(g)|^2\,|\Delta_f(g^{-1})|^{-2}=1$.
\end{proof}

\emph{Support at one pair of places.} For a finite place $w$ let $\Gfw w=\{x\in G_f:x_u=1\text{ for }u\notin\{w,\bar w\}\}$. The condition $g^*g=1$ at
$u$ reads $c_u(g_{\bar u})^{\mathsf T}g_u=1$ and involves only $g_u,g_{\bar u}$.

\begin{lemma}[\NumberTag{ABS}\enspace Local structure of $G_f$]\label{p3:gf:loc:support}
The support decomposition has the following properties.
\begin{enumerate}[label=(\alph*)]
\item Every $g\in G_f$ is $g=x_1\cdots x_m\,k$ with $k\in K_0$ and $x_l\in\Gfw{w_l}$; and for every $w$, $g=ab=ba$ with $a\in\Gfw w$ and $b_w=b_{\bar w}=1$.
 Elements supported on disjoint conjugation-stable sets of places commute.
\item If $w\ne\bar w$, then $x\mapsto x_w$ is an isomorphism $\Gfw w\to\GL_N(E_w)$; for $x\in\Gfw w$, $n(x_{\bar w})=n(x_w)+\ord_w\det x_w$ and
 \[
 \Delta_f(x)=q_w^{(n(x_w)+n(x_{\bar w}))/2}\;\upsilon(\varpi_w)^{-\ord_w\det x_w}.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $g,g^{-1}\in\GL_N(\Af)$, $g_u\in\GL_N(\locint_u)$ outside a finite set $S$ of places, which is conjugation stable because
$g_u^{-1}=c_u(g_{\bar u})^{\mathsf T}$. Replacing the components of $g$ outside a conjugation stable set $T$ by $1$ gives again an element of $G_f$
(the unitarity condition is pairwise); doing this for $T=\{w,\bar w\}$, $w\in S$, gives the $x_l$, and $k=(x_1\cdots x_m)^{-1}g$ has all components in
$\GL_N(\locint_u)$. Taking $T=\{w,\bar w\}$ and its complement gives $a$ and $b$. Commutation holds componentwise.
(b) For $A\in\GL_N(E_w)$ let $x_w=A$, $x_{\bar w}=c_{\bar w}((A^{\mathsf T})^{-1})$, $x_u=1$ otherwise; the unitarity conditions at $w$ and $\bar w$ both hold,
and conversely $x_{\bar w}$ is determined by $x_w$; so the map is bijective, and it is a homomorphism. From $x_w^{-1}=c_w(x_{\bar w})^{\mathsf T}$ and
\cref{p3:gf:loc:index}(c), $n(x_{\bar w})=n(x_w^{-1})=n(x_w)+\ord_w\det x_w$. By \eqref{p3:gf:loc:eq:Deltaf},
$\Delta_f(x)=\chi_w^{n(x_w)}\chi_{\bar w}^{n(x_{\bar w})}$ with $\chi_w=\zeta q_w^{1/2}$, $\chi_{\bar w}=\bar\zeta q_w^{1/2}$, $\zeta=\upsilon(\varpi_w)\in\C^1$ (proof of
($\Delta$3)); so the phase is $\zeta^{n(x_w)-n(x_{\bar w})}=\zeta^{-\ord_w\det x_w}$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace The cocycle as a Gauss sum]\label{p3:gf:loc:gausssum}
Let $c$ be the cocycle \eqref{p3:gf:loc:eq:cocycle} of $(G_f,\Delta_f)$ for $e_f$, and $g,h\in G_f$. Let
$\mathsf M=\{(x,y)\in\Af^N\times\Af^N:\ x+y\in\locL,\ hx\in\locL,\ ghy\in\locL\}$, $\mathsf H=\mathsf M\cap(\locL\times\locL)$ and $\mathsf Q=\mathsf M/\mathsf H$.
Then $\mathsf M\supset\mathsf H$ are $\Ohat$-modules and $\mathsf Q$ is finite. Let $F(x,y)=\bar c_\jmath\,y^*x$; choose a representative $m_q\in\mathsf M$ of each
$q\in\mathsf Q$ and put $\gamma(q)=F(m_q)\in\Af(E)$. Then $\psi_0(F(m))=\psi_0(\gamma(q))$ for every $m\in q$, and:
\begin{enumerate}[label=(\alph*)]
\item $c(g,h)\,\Delta_f(h^{-1})\,\Delta_f(gh)=\Delta_f(g)\cdot\mathsf G$, where $\mathsf G=\sum_{q\in\mathsf Q}\psi_0(\gamma(q))$;
\item $\psi_0(\gamma(tq))=\psi_0(\bar tt\,\gamma(q))$ for $t\in\Ohat$, $q\in\mathsf Q$; in particular $\psi_0(\gamma(0))=1$;
\item if $t\in\Ohat$ and $t\,h^{-1}$ has entries in $\Ohat$, then $t\mathsf Q=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The integrand.} $e_f(hx)e_f(ghy)\beta_f(x,y)e_f(x+y)$ vanishes off $\mathsf M$. On $\mathsf M$, by \cref{p3:gf:loc:semichar}(a),(b),(c) it equals
$s(x)s(y)\beta_f(x,y)s(x+y)=\psi_0(F(x,y))\,s(x+y)^2=\psi_0(F(x,y))$.

\emph{Structure.} $\mathsf M,\mathsf H$ are $\Ohat$-submodules (scalars commute with matrices). $\mathsf M$ is closed and contained in the compact set
$h^{-1}\locL\times(gh)^{-1}\locL$, and $\mathsf H$ is open in $\mathsf M$; so $\mathsf Q$ is finite. If $(x_1,x_2),(y_1,y_2)\in\mathsf M$ differ by an element of
$\mathsf H$, then
\[
y_2^*y_1-x_2^*x_1=\bigl[(y_1+y_2)^*(y_1-x_1)-y_1^*(y_1-x_1)\bigr]+\bigl[(y_2-x_2)^*(x_1+x_2)-(y_2-x_2)^*x_2\bigr]
\]
(expand: the brackets are $y_2^*(y_1-x_1)$ and $(y_2-x_2)^*x_1$), and each of the four terms lies in $\Ohat$: $y_1+y_2,\ y_1-x_1,\ y_2-x_2,\ x_1+x_2\in\locL$,
$y_1^*(y_1-x_1)=(hy_1)^*(hy_1-hx_1)$ with $hy_1,hx_1\in\locL$, and $(y_2-x_2)^*x_2=(ghy_2-ghx_2)^*(ghx_2)$ with $ghy_2,ghx_2\in\locL$. As
$\bar c_\jmath\in\cO_E$, $\psi_0\circ F$ is constant on the cosets of $\mathsf H$ (\cref{p3:gf:loc:psi0}(c)); this is the claim after the definition of $\gamma$.

(a) The integrand is bounded with compact support, so the iterated integral in \eqref{p3:gf:loc:eq:cocycle} is the integral over $\mathsf M$ for
$\mu_f\times\mu_f$, which is $\sum_{q}\psi_0(\gamma(q))\,(\mu_f\times\mu_f)(\mathsf H)$ (translation invariance on each coset). Since $\mathsf H=(\locL\cap
h^{-1}\locL)\times(\locL\cap(gh)^{-1}\locL)$ (for $x,y\in\locL$ the condition $x+y\in\locL$ is automatic), ($\Delta$2) gives
$(\mu_f\times\mu_f)(\mathsf H)=|\Delta_f(h)|^{-2}|\Delta_f(gh)|^{-2}$. So $c(g,h)=\Delta_f(g)\Delta_f(h)\Delta_f((gh)^{-1})|\Delta_f(h)|^{-2}|\Delta_f(gh)|^{-2}\mathsf G$;
multiplying by $\Delta_f(h^{-1})\Delta_f(gh)$ and using $\Delta_f(x)\Delta_f(x^{-1})=|\Delta_f(x)|^2$ (($\Delta$3)) for $x=h,gh$ gives (a).
(b) $tm_q$ represents $tq$, so $\psi_0(\gamma(tq))=\psi_0(F(tm_q))$, and $F(tx,ty)=\bar tt\,F(x,y)$. For $t=0$: $\psi_0(\gamma(0))=\psi_0(0)=1$.
(c) For $(x,y)\in\mathsf M$: $tx=(th^{-1})(hx)\in\locL$ and $ty=t(x+y)-tx\in\locL$, so $t(x,y)\in\mathsf H$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Self-conjugate places]\label{p3:gf:loc:selfconj}
Let $w=\bar w$ be a finite place of $E$.
\begin{enumerate}[label=(\alph*)]
\item $w\nmid2$.
\item Conjugation induces an automorphism $\sigma$ of $k_w$ of order $2$; with $F=k_w^\sigma$ and $r=\#F$ we have $q_w=r^2$ and $r\equiv3\pmod4$.
\item There is $u_0\in\locint_w^\times$ with $c_w(u_0)u_0=-1$.
\item $\upsilon(\varpi_w)=-1$, so $\chi_w=-r$ and $\Delta_f(x)=(-r)^{n(x_w)}$ for $x\in\Gfw w$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{p3:subsec:notation}, $\mu_{5040}\subset E$; only $\mu_4$ and $\mu_7$ are used. Let $i\in\cO_E$ with $i^2=-1$; as conjugation inverts roots of
unity in the CM field $E$, $\bar i=-i$. Let $\eta\in\cO_E$ be a primitive $7$th root of unity and $\lambda_7=-(\eta+\eta^2+\eta^4)$; using $\bar\eta=\eta^6$
and $1+\eta+\dots+\eta^6=0$ one computes $\lambda_7+\bar\lambda_7=1$ and $\lambda_7\bar\lambda_7=3+(\eta+\dots+\eta^6)=2$.
(a) If $w\mid2=\lambda_7\bar\lambda_7$ then $w$ contains $\lambda_7$ or $\bar\lambda_7$, hence both since $w=\bar w$, hence $1=\lambda_7+\bar\lambda_7$; impossible.
(b) Conjugation is a continuous automorphism of $E_w$ preserving $\locint_w$ and its maximal ideal, so it induces $\sigma$ with $\sigma^2=1$. As
$w\nmid2$, $\sigma(i)=-i\ne i$ in $k_w$; so $\sigma\ne1$, $[k_w:F]=2$, $q_w=r^2$, and $\sigma(y)=y^r$. Since $i\notin F$ while $i^2=-1\in F$, and the only
square roots of $-1$ in $k_w$ are $\pm i$, $-1$ is not a square in the cyclic group $F^\times$ of order $r-1$; so $4\nmid r-1$, $r$ odd, $r\equiv3\pmod4$.
(c) $y\mapsto\sigma(y)y=y^{r+1}$ maps the cyclic group $k_w^\times$ (order $r^2-1$) onto its subgroup of order $r-1$, which is $F^\times\ni-1$. Lift a
solution to $u_1\in\locint_w^\times$; then $a=-(c_w(u_1)u_1)^{-1}$ satisfies $c_w(a)=a$ and $a\equiv1$ modulo the maximal ideal. The fixed field
$F_w\subset E_w$ of conjugation is closed; the binomial series $b=\sum_{j\ge0}\binom{1/2}j(a-1)^j$ has coefficients in $\Z[\frac12]\subset\locint_w$ (by (a)),
converges in $F_w$, and $b^2=a$ (identity of power series). Then $u_0=u_1b$ has $c_w(u_0)u_0=c_w(u_1)u_1\,b^2=-1$.
(d) $\upsilon(\varpi_w)=-1$ is \cref{p3:def:weildata}(c)(iii); so $\chi_w=-q_w^{1/2}=-r$, and \eqref{p3:gf:loc:eq:Deltaf} gives the formula.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace A sign fixed modulo $4$]\label{p3:gf:loc:mod4}
Let $\mathsf Q$ be a finite abelian group without elements of order $2$, $\rho\colon\mathsf Q\to\mathsf Q$ a map with $\rho(\rho(q))=-q$, and
$\Theta\colon\mathsf Q\to\C$ with values roots of unity, $\Theta\circ\rho=\Theta$, $\Theta(0)=1$, and $\mathsf G=\sum_q\Theta(q)\in\R$. Let $D\in\Z$, $D\equiv1\pmod
4$, $a,b\ge0$, and $c\in\C$ with $|c|=1$ and $cD^a=\mathsf GD^b$. Then $c=1$.
\end{lemma}

\begin{proof}
$D\ne0$, so $c=\mathsf GD^{b-a}$ is real; $c=\pm1$. Applying $\rho$ to $\rho\rho q=-q$ and the hypothesis to $\rho q$ gives $\rho(-q)=-\rho(q)$; so
$\rho(0)=-\rho(0)=0$, and $\Theta(-q)=\Theta(\rho\rho q)=\Theta(q)$. For $q\ne0$ the four elements $q,\rho q,-q,-\rho q$ are distinct: $q\ne-q$; $\rho q\ne0$
(else $-q=\rho(0)=0$), so $\rho q\ne-\rho q$; $\rho q=q$ would give $-q=\rho q=q$; $\rho q=-q$ would give $-q=\rho(-q)=-\rho q=q$. They form the orbit of
$q$ under the bijection $\rho$ ($\rho^4=1$), on which $\Theta$ is constant. Hence $\mathsf G=1+4z$ with $z$ a sum of roots of unity, an algebraic integer.
If $c=-1$, then $zD^b=-(D^a+D^b)/4$ is rational and an algebraic integer, hence in $\Z$; but $D^a+D^b\equiv2\pmod4$. So $c=1$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The finite cocycle is trivial]\label{p3:gf:loc:fincocycle}
The cocycle $c$ of $(G_f,\Delta_f)$ for the vacuum $e_f$ is identically $1$.
\end{lemma}

\begin{proof}
\emph{Step 1: $c(g,s)=1$ for $s\in K_0$.} Then $s^{-1}$ is integral, so by \cref{p3:gf:loc:gausssum}(c) with $t=1$, $\mathsf Q=0$ and $\mathsf G=\psi_0(\gamma(0))=1$.
By ($\Delta$1), $\Delta_f(s^{-1})=1$ and $\Delta_f(gs)=\Delta_f(g)\ne0$; \cref{p3:gf:loc:gausssum}(a) gives $c(g,s)=1$. In particular $c(g,1)=1$ for all $g$,
so (G3) gives $|c|=1$, and by \cref{p3:gf:loc:radical} the set $R$ of $s$ with $c(\cdot,s)\equiv1$ is a subgroup; it contains $K_0$. By
\cref{p3:gf:loc:support}(a) it suffices to show $\Gfw w\subset R$ for every finite place $w$.

\emph{Step 2: reduction.} Let $s\in\Gfw w$ and $g\in G_f$; write $g=ab$ as in \cref{p3:gf:loc:support}(a). By ($\Delta$4),
$\Delta_f(ab)=\Delta_f(a)\Delta_f(b)$ and, since $abs=asb$, $\Delta_f(abs)=\Delta_f(as)\Delta_f(b)$. Cancelling $\Delta_f(b)\ne0$ in
\cref{p3:gf:loc:gausssum}(a) for $(g,h)=(ab,s)$:
\begin{equation}\label{p3:gf:loc:eq:reduced}
c(ab,s)\,\Delta_f(s^{-1})\,\Delta_f(as)=\mathsf G\cdot\Delta_f(a),\qquad\mathsf G=\sum_{q\in\mathsf Q}\psi_0(\gamma(q)),
\end{equation}
with $\mathsf Q$, $\gamma$ those of $(ab,s)$. Let $t=1-\one_{\bar w}\in\Ohat$. If $s^{-1}_w$ is integral, then $ts^{-1}$ is integral ($s^{-1}_u=1$ for
$u\notin\{w,\bar w\}$), so $t\mathsf Q=0$ by \cref{p3:gf:loc:gausssum}(c), i.e.\ $\one_{\bar w}$ acts as the identity on $\mathsf Q$.

\emph{Step 3: $w\ne\bar w$.} First let $s^{-1}_w$ be integral. Since $\overline{\one_{\bar w}}=\one_w$ and $\one_w\one_{\bar w}=0$,
\cref{p3:gf:loc:gausssum}(b) gives, for all $q$,
\[
\psi_0(\gamma(q))=\psi_0(\gamma(\one_{\bar w}q))=\psi_0(\one_w\one_{\bar w}\gamma(q))=1;
\]
so $\mathsf G=\#\mathsf Q$ and
$c(ab,s)=\#\mathsf Q\cdot\Delta_f(a)/(\Delta_f(s^{-1})\Delta_f(as))$. By \cref{p3:gf:loc:support}(b) the phase of this quotient is
$\upsilon(\varpi_w)^{-\ord\det a_w+\ord\det s_w^{-1}+\ord\det(a_ws_w)}=1$ ($\ord=\ord_w$). So $c(ab,s)>0$, and $|c|=1$ gives $c(ab,s)=1$; thus $s\in R$.
For general $s\in\Gfw w$, choose $u\in\GL_N(E_w)$ with $u$ and $s_w^{-1}u$ integral (\cref{p3:gf:loc:index}(b) for $A=s_w^{-1}$), and let $b'\in\Gfw w$ with
$b'_w=u^{-1}$ (\cref{p3:gf:loc:support}(b)). Then $(b')^{-1}_w=u$ and $(b's)^{-1}_w=s_w^{-1}u$ are integral, so $b',b's\in R$ by the first case, and
$s=(b')^{-1}(b's)\in R$.

\emph{Step 4: $w=\bar w$.} Here $\one_{\bar w}=\one_w$, $t=1-\one_w$, and $s^{-1}_w$ need not be integral: $ts^{-1}$ is integral anyway, so $t\mathsf Q=0$.
Let $r$, $u_0$ be as in \cref{p3:gf:loc:selfconj}.
(i) \emph{No $2$-torsion:} $t-2\in\Ohat^\times$ (its components are $-2$ at $w$, a unit by \cref{p3:gf:loc:selfconj}(a), and $-1$ elsewhere); if $2q=0$
then $(t-2)q=0$, so $q=0$.
(ii) \emph{$\mathsf G$ is real:} let $\nu\in\Ohat^\times$ have component $u_0$ at $w$ and $1$ elsewhere; then $\bar\nu\nu=1-2\one_w$. For $q\in\mathsf Q$,
\cref{p3:gf:loc:gausssum}(b) gives $\psi_0(\gamma(\nu q))=\psi_0(\gamma(q))\,\psi_0(\one_w\gamma(q))^{-2}$ and
$\psi_0(\one_w\gamma(q))=\psi_0(\overline{\one_w}\one_w\gamma(q))=\psi_0(\gamma(\one_wq))=\psi_0(\gamma(q))$; so $\psi_0(\gamma(\nu q))=\overline{\psi_0(\gamma(q))}$.
As $q\mapsto\nu q$ is a bijection of $\mathsf Q$, $\overline{\mathsf G}=\mathsf G$.
(iii) \emph{Rotation:} let $i\in\cO_E$, $i^2=-1$, $\bar ii=1$, and $\rho(q)=iq$. Then $\rho\rho q=-q$ and $\psi_0(\gamma(\rho q))=\psi_0(\bar ii\gamma(q))=\psi_0(\gamma(q))$.
(iv) By \cref{p3:gf:loc:selfconj}(d), $\Delta_f(s^{-1})=(-r)^{k_1}$, $\Delta_f(as)=(-r)^{k_2}$, $\Delta_f(a)=(-r)^{k_3}$ with $k_l\ge0$. So
\eqref{p3:gf:loc:eq:reduced} reads $c(ab,s)(-r)^{k_1+k_2}=\mathsf G(-r)^{k_3}$, with $|c(ab,s)|=1$ and $-r\equiv1\pmod4$ (\cref{p3:gf:loc:selfconj}(b)).
\Cref{p3:gf:loc:mod4} with $\Theta=\psi_0\circ\gamma$ (values roots of unity by \cref{p3:gf:loc:psi0}(a), $\Theta(0)=1$ by \cref{p3:gf:loc:gausssum}(b)) gives
$c(ab,s)=1$. So $s\in R$.
\end{proof}

\emph{Where the hypotheses on $E$ and on the Weil data enter (B).} Self-duality \cref{p3:def:weildata}(b): \cref{p3:gf:loc:psi0}(c),(d), hence the
vacuum identity and the invariance in \cref{p3:gf:loc:gausssum}. Integrality of $c_\jmath$ (with $c_\jmath+\bar c_\jmath=1$): \cref{p3:gf:loc:semichar}(c) and
\cref{p3:gf:loc:gausssum}. (c)(ii) (triviality of $\upsilon$ on $\Ohat^\times$): well-definedness of $\Delta_f$. (c)(i): ($\Delta$3) and the phase in
\cref{p3:gf:loc:support}(b). (c)(iii) ($\upsilon(\varpi_w)=-1$ at $w=\bar w$): only in Step 4, through \cref{p3:gf:loc:selfconj}(d). $\mu_4\subset E$: the
rotation, $r\equiv3\pmod 4$, $\sigma\ne1$; $\mu_7\subset E$: $w=\bar w\Rightarrow w\nmid2$ (no $2$-torsion, square roots in (c)).
That $E/E^+$ is unramified at
the finite places is \emph{not} used directly in this cocycle computation: it enters it only through (c)(iii), which \cref{p3:lem:weildataexist}(c) derives from it.
(The Weil representation itself uses it directly elsewhere: through the unit $\nu\in\Ohat^\times$ with $\nu\bar\nu=-1$ of \cref{p3:def:space}, and through \cref{p3:lem:upsilon}(a).)
Residue
characteristic $2$ occurs only at split places, where Step 3 uses no parity.

\subsubsection*{(C) The adelic product}

\begin{definition}[Adelic data]\label{p3:gf:loc:adelicdata}
Let $n\ge1$ and $s\in\{\pm1\}^n$. Identify $\Ah_E=\prod_{\tau\in\Phi}\C\times\Af(E)$ ($E$ is totally complex; $x_\tau=\tau(x)$ on $E$). Let
$\psi_E(x)=\exp\bigl(-2\pi i\sum_{\tau\in\Phi}2\Re x_\tau\bigr)\,\psiA_f(x_f)$; it is trivial on $E$, since $\sum_\tau2\Re\tau(a)=\mathrm{Tr}_{E/\Q}a$. Let
$\kappa\in\Ah_E^\times$ be the idele with $\kappa_\tau=(2\pi\Im\tau(\jmath))^{-1/2}$ and $\kappa_f=\alpha$, and
\[
\Psi\colon(\C^n)^\Phi\times\Af(E)^n\to\Ah_E^n,\qquad\Psi\bigl((y_\tau)_\tau,z\bigr)=\bigl((\kappa_\tau y_\tau)_\tau,\ \alpha z\bigr).
\]
Let $\mu=\Psi_*\bigl(\mu_\R^{\otimes\Phi}\times\mu_f\bigr)$, i.e.\ $d\mu=\prod_\tau(2\Im\tau(\jmath))^n\,d\mathrm{Leb}(x_\tau)\times d\mu_f^\alpha(x_f)$, where $\mu_\R$ is the
measure of (A) on $\C^n$ and $\mu_f^\alpha$ is the Haar measure on $\Af(E)^n$ with $\mu_f^\alpha(\alpha\Ohat^n)=1$. $\beta$, $e$, $G$, $\Delta$ are as in
\cref{p3:gf:loc:cocycle}(C), with $G_\infty=\prod_\tau\U(\diag s)$ (\cref{p3:def:space}) acting on $x_\tau$ and $G_f$ on $x_f$.
\end{definition}

\begin{lemma}[\NumberTag{ALG}\enspace The adelic data are a product]\label{p3:gf:loc:adelic}
For $y,y'\in(\C^n)^\Phi$ and $z,z'\in\Af(E)^n$:
\[
\beta\bigl(\Psi(y,z),\Psi(y',z')\bigr)=\prod_{\tau}\beta_s(y_\tau,y'_\tau)\cdot\beta_f(z,z'),\qquad e(\Psi(y,z))=\prod_\tau e_\R(y_\tau)\cdot e_f(z),
\]
and $g\Psi(y,z)=\Psi\bigl((g_\tau y_\tau)_\tau,g_fz\bigr)$ for $g\in G$; here $\beta_s$, $e_\R$ are those of (A) with $N=n$, $\eps=s$, and $\beta_f$, $e_f$
those of (B) with $N=n$. Moreover $\psiA_f(\frac12c_\jmath\jmath\,x_f^*x_f)=\psiA_f(-\frac14x_f^*x_f)$.
\end{lemma}

\begin{proof}
Let $x=\Psi(y,z)$, $x'=\Psi(y',z')$, and $b_\tau=\Im\tau(\jmath)>0$; since $\bar\jmath=-\jmath$, $\tau(\jmath)=ib_\tau$, and $2\pi b_\tau\kappa_\tau^2=1$.
\emph{At $\tau$:} the component of $\frac12\jmath h(x',x)$ is $\frac12ib_\tau\kappa_\tau^2H$ with $H=y_\tau'^*s\,y_\tau$, and
$2\Re(\frac12ib_\tau\kappa_\tau^2H)=-b_\tau\kappa_\tau^2\Im H$; so the factor of $\psi_E$ is $\exp(2\pi ib_\tau\kappa_\tau^2\Im H)=\exp(i\Im y_\tau'^*sy_\tau)=
\beta_s(y_\tau,y'_\tau)$. \emph{Finite part:} $\psiA_f(\frac12\jmath(\alpha z')^*(\alpha z))=\psi_0(\frac12z'^*z)=\beta_f(z,z')$. \emph{Vacuum:}
$\exp(-\pi b_\tau|\kappa_\tau y_\tau|^2)=\exp(-\frac12|y_\tau|^2)$; $x_f=\alpha z\in\alpha\Ohat^n$ iff $z\in\Ohat^n$, and then
$\psiA_f(-\frac14x_f^*x_f)=s(z)=e_f(z)$ by \cref{p3:gf:loc:semichar}(d). \emph{Action:} $\kappa_\tau$ and $\alpha$ are scalars. The last identity:
$\frac12c_\jmath\jmath=\frac14(\jmath-1)$, and $\psiA_f(\frac14\jmath X)=1$ for $X=x_f^*x_f=\bar X$ (\cref{p3:gf:loc:psi0}(b)).
\end{proof}

\subsubsection*{Proof of \cref{p3:gf:loc:cocycle}}
(A) is \cref{p3:gf:loc:realvac}(c) and \cref{p3:gf:loc:realaction}. (B): the vacuum is \cref{p3:gf:loc:finvac} (with \cref{p3:gf:loc:semichar}(d) for the
formula $e_f=\psiA_f(-\frac14(\alpha x)^*(\alpha x))$ on $\Ohat^N$); $G_f$ preserves $\beta_f$ (\cref{p3:gf:loc:semichar}(a)) and $\mu_f$ (($\Delta$5)); the
properties of $\Delta_f$ are \cref{p3:gf:loc:finmult}; continuity is ($\Delta$1); the cocycle is \cref{p3:gf:loc:fincocycle}. (C): by
\cref{p3:gf:loc:product}(a), applied $\#\Phi$ times to (A) (with $\eps=s$) and once to (B) (all vacua have modulus $\le1$), the data
$\bigl(\prod_\tau\beta_s\otimes\beta_f,\ \bigotimes_\tau e_\R\otimes e_f,\ \mu_\R^{\otimes\Phi}\times\mu_f\bigr)$ carry the vacuum
$\bigotimes e_\R\otimes e_f$ and the multiplier action of $G_\infty\times G_f$ with $\Delta=\prod_\tau\Delta_s(g_\tau)\Delta_f(g_f)$ and cocycle $1$. By
\cref{p3:gf:loc:adelic} and \cref{p3:gf:loc:product}(b) (transport along $\Psi$) the same holds for $(\Ah_E^n,\beta,e,\mu)$. \qed
 
\begin{definition}[Notation]\label{p3:gf:def:omegaV}
By \cref{p3:gf:prop:realisation} we identify $H^1_V$ with $\Sm(V)$; $\omega_V$, $\varrho$, $\phi^0=\vac$ and $\langle\ ,\ \rangle$ then act on $\Sm(V)$ by the formulas of
\cref{p3:gf:def:model,p3:gf:def:multaction}, and all statements of \cref{p3:gf:prop:weilop} hold for $\omega_V$. For a pair, $\omega_W$ means $\omega_W\circ\mathbf i_{V,V'}$.
\end{definition}

So $\omega_V(g)\varrho(u)\omega_V(g)^{-1}=\varrho(gu)$, and elements fixing $\vac$ act by $\Delta(g)v(g^{-1}\cdot)$ (\cref{p3:gf:prop:weilop}(d)). For $g\in K_0$
with $g_\infty=1$, $\vac\circ g=\vac$ and $\Delta(g)=1$ ($u=1$), so $\omega_V(g)v=v(g^{-1}\cdot)$: \emph{$K_0$ fixes the vacuum}.

\subsubsection{The theta functional}

Let $\Lambda_V=x^{-1}E^N\subset\mathcal W_V$ be the rational vectors (\cref{p3:def:space}). For $\gamma,\gamma'\in\Lambda_V$,
$h_\varepsilon(\gamma',\gamma)=\bar a'^{\mathsf T}Ja\in E$ for $\gamma=x^{-1}a$, $\gamma'=x^{-1}a'$ (because $x^{\mathsf H}Jx$ is the matrix of
$h_\varepsilon$), so $\beta_V(\gamma,\gamma')=1$: $\Lambda_V$ is isotropic. In particular $\varrho(\gamma)\varrho(\gamma')=\varrho(\gamma+\gamma')$.

\begin{lemma}[\AnalysisTag{REP}\enspace Duality]\label{p3:gf:lem:duality}
The duality construction has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $Q_V=\mathcal W_V/\Lambda_V$ is compact; let $\Mean$ denote the mean (integral for the Haar probability measure) of a continuous
 $\Lambda_V$-periodic function.
\item For $\gamma\in\Lambda_V$, $\chi_\gamma(u)=\beta_V(u,\gamma)^2$ is a character of $\mathcal W_V$ trivial on $\Lambda_V$; $\gamma\mapsto\chi_\gamma$
 is an injective homomorphism, and the characters $\chi_\gamma$ separate the points of $Q_V$.
\item If $F$ is continuous and $\Lambda_V$-periodic and $\sum_\gamma|\Mean(F\overline{\chi_\gamma})|<\infty$, then
 $F(u)=\sum_{\gamma\in\Lambda_V}\Mean(F\overline{\chi_\gamma})\chi_\gamma(u)$ for every $u$; and $\Mean(\chi_\gamma)=0$ for $\gamma\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Multiplication by $x$ is a homeomorphism of $\Ah_E^N$ carrying $\Lambda_V$ to $E^N$, and $\chi_{x^{-1}a}(x^{-1}u)=\psi_E(\jmath\,\bar a^{\mathsf T}Ju)$
(because $x^{-\mathsf H}\,\mathrm{diag}(\varepsilon\text{ or }1)\,x^{-1}=J$, and $\psi_E$ is a character). Since
$a\mapsto\jmath J^{\mathsf T}\bar a$ is a bijection of $E^N$, it suffices to treat $N=1$, $\Lambda=E\subset\Ah_E$ and the characters
$\chi_t(u)=\psi_E(tu)$, $t\in E$; and since $\Ah_E=\Ah_\Q\otimes_\Q E$ with $\psi_E=\psi_\Q\circ\mathrm{Tr}_{E/\Q}$ and the trace form is
non-degenerate, a choice of a $\Q$-basis of $E$ and of its trace-dual basis reduces everything to $\Ah_\Q^d\supset\Q^d$ with characters
$u\mapsto\psi_\Q(\sum_is_iu_i)$, $s\in\Q^d$, hence to $d=1$. Here $\psi_\Q=\psi_\infty\prod_p\psi_p$ with $\psi_\infty(t)=e^{-2\pi it}$,
$\psi_p(t)=e^{2\pi i\{t\}_p}$, trivial on $\Q$.
(a) $\Ah_\Q=\Q+([0,1)\times\widehat\Z)$: given $u$, choose $r\in\Z[1/m]$ with $u_p-r\in\Z_p$ for the finitely many $p$ where $u_p\notin\Z_p$
(partial fractions), then subtract an integer to bring the real component into $[0,1)$. So $\Ah_\Q/\Q$ is the image of the compact set $[0,1]\times\widehat\Z$.
(b) Homomorphism and periodicity are clear. Injectivity: if $\psi_\Q(su)=1$ for all $u$ and $s\ne0$, take $u=s^{-1}/2$ at $\infty$ and $0$ at all $p$,
giving $e^{-\pi i}=1$. Separation: let $u=q+y$, $y\in[0,1)\times\widehat\Z$, with $\psi_\Q(su)=1$ for all $s\in\Q$; then $\psi_\Q(sy)=1$. For $s=1$,
$\psi_p(y_p)=1$, so $e^{-2\pi iy_\infty}=1$ and $y_\infty=0$. For $s=1/m$: if $y_f\equiv r\pmod{m\widehat\Z}$ with $r\in\Z$, then
$\prod_p\psi_p(y_p/m)=\prod_p\psi_p(r/m)=\psi_\infty(r/m)^{-1}=e^{2\pi ir/m}$, so $m\mid r$, i.e.\ $y_f\in m\widehat\Z$ for all $m$, and $y_f=0$. So $u\in\Q$.
(c) Characters of a compact group are orthonormal for $\Mean$, so $\Mean(\chi_\gamma)=0$ for $\gamma\ne0$ by (b). The series
$S=\sum_\gamma\Mean(F\overline{\chi_\gamma})\chi_\gamma$ converges uniformly, and $G=F-S$ is continuous with $\Mean(G\overline{\chi_\gamma})=0$ for all
$\gamma$. The span of the $\chi_\gamma$ is a subalgebra of $C(Q_V)$ closed under conjugation ($\overline{\chi_\gamma}=\chi_{-\gamma}$), containing $1$
and separating points (b); by the Stone--Weierstrass theorem it is dense, so $\Mean(|G|^2)=0$ and $G=0$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace Summability]\label{p3:gf:lem:wiener}
There is $C_V$ with $\sum_{\gamma\in\Lambda_V}|\vac(\gamma+u)|\le C_V$ for all $u\in\mathcal W_V$. Consequently
$\sum_{\gamma\in\Lambda_V}|\langle f',\varrho(\gamma)f\rangle|\le C_V\|f'\|\,\|f\|$ for $f,f'\in\Sm(V)$.
\end{lemma}

\begin{proof}
$|\vac(z)|=G(z_\infty)\,\mathbf 1_{\alpha\Ohat^N}(z_f)$ with a Gaussian $G$ on $\mathcal W_\infty=\prod_\tau\C^N$. The set of $\gamma\in\Lambda_V$
with $(\gamma+u)_f\in\alpha\Ohat^N$ is empty or a coset $\gamma_0+M$ of $M=\Lambda_V\cap(\mathcal W_\infty\times\alpha\Ohat^N)=x^{-1}(E^N\cap x_f\alpha\Ohat^N)$,
and $E^N\cap x_f\alpha\Ohat^N$ is an $\cO_E$-lattice in $E^N$, so the image of $M$ in $\mathcal W_\infty$ is a lattice (discrete and
cocompact). Let $2r>0$ be its minimal distance; then the balls $B(p,r)$, $p\in(\gamma_0+u)_\infty+M_\infty$, are disjoint. We have
$G(z)\le e^{-\kappa|z|^2}$ with $\kappa=\pi\min_\tau\Im\tau(\jmath)>0$, and for $|q-p|<r$, $|p|^2\ge|q|^2/2-r^2$; so
$G(p)\le e^{\kappa r^2}\vol(B_r)^{-1}\int_{B(p,r)}e^{-\kappa|q|^2/2}\,dq$, and summing over the disjoint balls,
$\sum_pG(p)\le e^{\kappa r^2}\vol(B_r)^{-1}\int e^{-\kappa|q|^2/2}dq=:C_V$, independent of $u$.
For the second claim, $\langle f',\varrho(\gamma)f\rangle=\int f(y)\langle f',\varrho(\gamma)\varrho(y)\vac\rangle\,dy$ (\cref{p3:gf:lem:schur}(a)),
$|\langle f',\varrho(\gamma)\varrho(y)\vac\rangle|=|f'(\gamma+y)|$ (\cref{p3:gf:lem:model}(d),(e)), and $|f'(z)|\le\int|f'(t)||\vac(z-t)|\,dt$ by
\eqref{p3:gf:eq:repro}; so the sum is at most $\int|f(y)|\int|f'(t)|\sum_\gamma|\vac(\gamma+y-t)|\,dt\,dy\le C_V\|f\|\|f'\|$.
\end{proof}

\begin{definition}[Theta functionals]\label{p3:gf:def:thetafunctional}
A bounded linear form $\ell$ on $\Sm(V)$ is \emph{rationally invariant} if $\ell\circ\varrho(\gamma)=\ell$ for all $\gamma\in\Lambda_V$. A
\emph{theta functional} is a rationally invariant $\theta$ with $\Mean\bigl(u\mapsto|\theta(\varrho(u)\vac)|^2\bigr)=1$.
\end{definition}

For rationally invariant $\ell,\ell'$ and $f,f'\in\Sm(V)$ the function $F(u)=\ell(\varrho(u)f)\overline{\ell'(\varrho(u)f')}$ is continuous
(\cref{p3:gf:lem:model}(d)) and $\Lambda_V$-periodic: $\varrho(\gamma+u)=\beta_V(\gamma,u)^{-1}\varrho(\gamma)\varrho(u)$, and the two phases cancel.

\begin{proposition}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace Theta functional]\label{p3:gf:prop:theta}
Theta functionals have the following properties.
\begin{enumerate}[label=(\alph*)]
\item (\emph{Summation formula}) Let $\ell,\ell'$ be rationally invariant and $c=\Mean\bigl(\ell(\varrho(u)\vac)\overline{\ell'(\varrho(u)\vac)}\bigr)$. Then
 $\Mean\bigl(\ell(\varrho(u)f)\overline{\ell'(\varrho(u)f')}\bigr)=c\langle f',f\rangle$ and
 $\ell(f)\overline{\ell'(f')}=c\sum_{\gamma\in\Lambda_V}\langle f',\varrho(\gamma)f\rangle$ (absolutely convergent).
\item A theta functional exists. If $\theta$ is one, every rationally invariant $\ell$ is a multiple of $\theta$, and the theta functionals are
 exactly the $\zeta\theta$, $|\zeta|=1$.
\item If $\theta$ is a theta functional, $f\mapsto(u\mapsto\theta(\varrho(u)f))$ is injective, and $\Mean|\theta(\varrho(u)f)|^2=\langle f,f\rangle$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $B(f',f)=\Mean\bigl(\ell(\varrho(u)f)\overline{\ell'(\varrho(u)f')}\bigr)$ is a bounded sesquilinear form ($|\ell(\varrho(u)f)|\le\|\ell\|\|f\|$). It is
invariant under $\varrho(y)$: $\varrho(u)\varrho(y)=\beta_V(u,y)\varrho(u+y)$, the phases cancel, and $\Mean$ is translation invariant. By
\cref{p3:gf:lem:schur}(d), $B=c\langle\ ,\ \rangle$. Next, $\ell(\varrho(u)\varrho(\gamma)f)=\beta_V(u,\gamma)^2\ell(\varrho(u)f)$ for $\gamma\in\Lambda_V$
(write $\varrho(u)\varrho(\gamma)=\beta_V(u,\gamma)\varrho(u+\gamma)$ and $\varrho(\gamma)\varrho(u)=\beta_V(\gamma,u)\varrho(u+\gamma)$, and use invariance).
Hence for $F(u)=\ell(\varrho(u)f)\overline{\ell'(\varrho(u)f')}$, $\Mean(F\chi_\gamma)=B(f',\varrho(\gamma)f)=c\langle f',\varrho(\gamma)f\rangle$, i.e.\
$\Mean(F\overline{\chi_{\gamma}})=c\langle f',\varrho(-\gamma)f\rangle$. These are summable (\cref{p3:gf:lem:wiener}), and \cref{p3:gf:lem:duality}(c) at $u=0$ gives the formula.

(b) For $w\in\Sm(V)$ put $\ell_w(f)=\sum_{\gamma\in\Lambda_V}\langle w,\varrho(\gamma)f\rangle$: a bounded linear form (\cref{p3:gf:lem:wiener}), rationally
invariant (reindex; $\varrho(\gamma)\varrho(\delta)=\varrho(\gamma+\delta)$ on $\Lambda_V$). For $w_a=\varrho(-a)\vac$ one computes
$\varrho(a)\varrho(\gamma)\varrho(-a)=\beta_V(a,\gamma)^2\varrho(\gamma)$, hence $\ell_{w_a}(w_a)=\sum_\gamma\chi_\gamma(a)\langle\vac,\varrho(\gamma)\vac\rangle$, an absolutely
convergent series of characters in $a$ whose mean is its term $\gamma=0$, $\langle\vac,\vac\rangle=1$ (\cref{p3:gf:lem:duality}(c)). So some
$\ell=\ell_{w_a}$ is non-zero. For any rationally invariant $\ell$, $c_\ell=\Mean|\ell(\varrho(u)\vac)|^2\ge0$, and if $c_\ell=0$ then (a) with $\ell'=\ell$
gives $|\ell(f)|^2=0$ for all $f$. So for $\ell\ne0$, $c_\ell^{-1/2}\ell$ is a theta functional. If $\theta$ is one and $\ell$ is rationally
invariant, (a) applied to $(\ell,\theta)$ and to $(\theta,\theta)$ gives $\ell(f)\overline{\theta(f')}=c\,\theta(f)\overline{\theta(f')}$ for all $f,f'$;
choosing $f'$ with $\theta(f')\ne0$, $\ell=c\theta$. The normalisation then forces $|c|=1$ for theta functionals.

(c) (a) with $\ell=\ell'=\theta$, $f=f'$.
\end{proof}

\begin{definition}[The theta functional of a space; theta functions]\label{p3:gf:def:thetaV}
For each space $V$ fix a theta functional $\theta_V$ of $\Sm(V)$; it is unique up to a constant of modulus one. The \emph{theta function} of
$f\in\Sm(V)$ is $u\mapsto\theta_V(\varrho(u)f)$. For a pair, $\theta$ in \cref{p3:def:thetakernel} is $\theta_W$, $W=\Hom(V,V')$.
\end{definition}

\emph{Weil's functional.} Weil's $\theta^{\mathrm{Weil}}_V(\varphi)=\sum_{\xi\in\mathbb X(E^+)}\varphi(\xi)$ (in a Schr\"odinger model for a global polarisation,
base item (B3)) is non-zero and rationally invariant; so, as recorded under (B3), $\theta^{\mathrm{Weil}}_V=\varkappa_V\,\theta_V$ with a constant
$\varkappa_V\in\C^\times$ (\cref{p3:gf:prop:theta}(b)). The constant $\varkappa_V$ depends only on $V$, the polarisation and the choice of $\theta_V$; it does not
depend on characters $a$, $b$, on data or on twists, since none of these enters $\theta^{\mathrm{Weil}}_V$ or $\theta_V$. (Whether $|\varkappa_V|=1$ would need
the self-dual measure in Weil's Plancherel formula; it is not used.) In particular, in the situation of \cref{p3:lem:doubling}, where
$\theta_{\Hom(W,T)}:=\theta\otimes\theta^-$ ($W=S\oplus S^-$, proof of \cref{p3:lem:doubling}(a)), Weil's functional on $\Hom(W,T)$ is
$\varkappa(S,T)\,(\theta\otimes\theta^-)$ with $\varkappa(S,T):=\varkappa_{\Hom(W,T)}\in\C^\times$ depending only on $(S,T)$ (and the choices of $\theta_{\Hom(S,T)}$ and of
the polarisation). Every statement in which Weil's functional is used in place of $\theta_V$ (such as a Siegel--Weil formula) acquires this
constant.

\emph{The domain.} \Cref{p3:gf:prop:theta}(b) concerns bounded forms on $\Sm(V)$, while $\theta^{\mathrm{Weil}}_V$ is defined on Schwartz--Bruhat
functions $\varphi$ of the Schr\"odinger model. The comparison is made as follows. (1) For every $y\in\mathcal W_V$ the vector $\varrho(y)\phi^0$ is a
Schwartz--Bruhat function (in the Schr\"odinger model of \cref{p3:gf:lem:schrglobal} below, $\varrho(y)\phi^0=\sigma(y)\phi^0$ is a translate of the vacuum
$\phi^0$ times a function of modulus one (a constant times the character $t\mapsto\psiA(\langle\!\langle t,y'\rangle\!\rangle)$, $y'$ the $\mathbb Y$-component of $y$), and $\phi^0$ is a Schwartz--Bruhat function by \cref{p3:gf:lem:schrglobal}(b); its shape is not needed), and
$\sum_{\xi}|(\varrho(y)\phi^0)(\xi)|\le C'_V$ uniformly in $y$: $|(\varrho(y)\phi^0)(\xi)|=|\phi^0(\xi+x)|$ with $x$ the $\mathbb X$-component of $y$, and the
lattice sums of translates of $\phi^0$ are bounded uniformly in the translation by \cref{p3:gf:lem:schrglobal}(d) applied to $g=\phi^0$. (2) For $v\in\Sm(V)$,
$v=\int c_v(y)\varrho(y)\phi^0\,dy$ (\cref{p3:gf:prop:realisation}), a Bochner integral in $\Sm(V)$ with $\|\varrho(y)\phi^0\|_{\Sm(V)}=\|\vac\|_{L^1}$ and
$y\mapsto\varrho(y)\phi^0$ continuous for that norm (translation is continuous in $L^1$); so $D=\mathrm{span}\{\varrho(y)\phi^0\}$ is dense in $\Sm(V)$.
(3) If $v=\int c(y)\varrho(y)\phi^0dy$ with $c\in L^1$ and $v$ is a Schwartz--Bruhat function, then, both sides being continuous in $\xi$ (dominated
convergence with (1)), $v(\xi)=\int c(y)(\varrho(y)\phi^0)(\xi)\,dy$ for every $\xi$, and by Fubini and (1)
$\theta^{\mathrm{Weil}}_V(v)=\int c(y)\,\theta^{\mathrm{Weil}}_V(\varrho(y)\phi^0)\,dy$, $|\theta^{\mathrm{Weil}}_V(v)|\le C'_V\|c\|_{L^1}$. Hence $\theta^{\mathrm{Weil}}_V$
restricted to $D$ is bounded for the norm of $\Sm(V)$, its continuous extension $\tilde\theta$ is rationally invariant, so $\tilde\theta=\varkappa_V\theta_V$ by
\cref{p3:gf:prop:theta}(b), and $\tilde\theta=\theta^{\mathrm{Weil}}_V$ on every Schwartz--Bruhat function lying in $\Sm(V)$ (by (3) with $c=c_v$).

\emph{Proof of the domain statement.} \emph{Schwartz--Bruhat functions.} For a finite-dimensional $\Ep$-vector space $Z$,
$Z(\Ah)=Z_\infty\times Z(\Af)$ with $Z_\infty=Z\otimes_\Q\R$; $\cS(Z(\Ah))$ is the space of finite sums of products $f_\infty\otimes f_f$ with $f_\infty$ a
Schwartz function on the real vector space $Z_\infty$ and $f_f$ locally constant with compact support on $Z(\Af)$. Such an $f_f$ is a finite combination
of indicators of cosets $c+M$ of one compact open subgroup $M$ (it is uniformly locally constant, having compact support), and for $Z=Z_1\oplus Z_2$ one may
take $M=M_1\times M_2$.

\emph{Stability.} Let $Z=Z_1\oplus Z_2$, $Y_2$ an $\Ep$-space and $b\colon Z_2\times Y_2\to\Ep$ a non-degenerate bilinear form. Then: (S1) $F\circ L\in\cS$ for
$F\in\cS(Z(\Ah))$ and $L$ an $\Ep$-linear automorphism of $Z$; (S2) $F\cdot g\in\cS$ if $F\in\cS(Z(\Ah))$ and $g$ is either $f\circ\pi_1$ with
$f\in\cS(Z_1(\Ah))$ or $\psiA(q)$ with $q$ an $\Ep$-bilinear form in the coordinates of $Z_1$ and $Z_2$; (S3)
$F^\sharp(z_1,y)=\int_{Z_2(\Ah)}F(z_1,t)\,\psiA(b(t,y))\,dt$ lies in $\cS(Z_1(\Ah)\times Y_2(\Ah))$ for $F\in\cS(Z(\Ah))$; in particular (at $y=0$)
$z_1\mapsto\int F(z_1,t)\,dt$ lies in $\cS(Z_1(\Ah))$. All three operations respect the product $Z_\infty\times Z(\Af)$ ($\psiA=\psi_\infty\psiA_f$), so it
suffices to treat the two factors. \emph{Real factor} (coordinates; $\psi_\infty(a)=\exp(-2\pi i\sum_\tau a_\tau)$): (S1) and products with Schwartz
functions are clear from the definition $\sup|x^\alpha\partial^\gamma F|<\infty$; the derivatives of $\psi_\infty(q)$ are polynomials times $\psi_\infty(q)$, so
(S2) follows by Leibniz's rule; for (S3), after a linear change of $y$ we may take $\psi_\infty(b(t,y))=e^{2\pi i\,t\cdot y}$, and integration by parts
gives $z_1^\alpha y^\beta\partial_{z_1}^\gamma\partial_y^\delta F^\sharp=\int e^{2\pi it\cdot y}(-\tfrac1{2\pi i}\partial_t)^\beta\bigl[(2\pi it)^\delta z_1^\alpha\partial_{z_1}^\gamma F\bigr]dt$,
bounded by $\int(1+|t|)^{-\dim Z_2-1}dt$ times a Schwartz seminorm of $F$. \emph{Finite factor:} (S1), (S2) are clear ($\psiA_f(q)$ is locally constant).
For (S3) take $F=\mathbf 1_{c_1+M_1}\otimes\mathbf 1_{c_2+M_2}$: then $F^\sharp(z_1,y)=\mathbf 1_{c_1+M_1}(z_1)\,\mathrm{vol}(M_2)\,\psiA_f(b(c_2,y))\,\mathbf 1_{M_2^\perp}(y)$ with
$M_2^\perp=\{y:\psiA_f(b(M_2,y))=1\}$. This subgroup is open ($\psiA_f$ is trivial on $\Ohat_{\Ep}$ and $b(M_2,U)\subset\Ohat_{\Ep}$ for a small open $U$, $M_2$
being compact) and compact: $M_2\supset m\sum_i\Ohat_{\Ep}e_i$ for a basis $(e_i)$ of $Z_2$ and some integer $m\ge1$, so $y\in M_2^\perp$ gives
$m\,b(e_i,y)\in D=\{a\in\Af(\Ep):\psiA_f(a\Ohat_{\Ep})=1\}$, and $D\subset\jmath\alpha\bar\alpha\Ohat$ is compact (for $a\in D$ and $u\in\Ohat$,
$\psiA_f(au)=\psiA_f(a\,\mathrm{Tr}_{E/\Ep}u)=1$ for the character of $\Af(E)$, i.e.\ $\psi_0((\jmath\alpha\bar\alpha)^{-1}a\,u)=1$, so
$(\jmath\alpha\bar\alpha)^{-1}a\in\Ohat$ by \cref{p3:gf:loc:psi0}(c)); as $y\mapsto(b(e_i,y))_i$ is a linear isomorphism, $M_2^\perp$ is compact.

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace Schr\"odinger model of a global polarisation]\label{p3:gf:lem:schrglobal}
Let $V$ be a space, $\mathcal W_V=\mathbb X(\Ah)\oplus\mathbb Y(\Ah)$ for a polarisation $\mathbb W=\mathbb X\oplus\mathbb Y$ over $\Ep$, $dt$ a Haar measure on $\mathbb X(\Ah)$, and on
$L^2(\mathbb X(\Ah))$
\[
\sigma(x+y)f(t)=\psiA\bigl(\langle\!\langle t,y\rangle\!\rangle+\tfrac12\langle\!\langle x,y\rangle\!\rangle\bigr)\,f(t+x)\qquad(x\in\mathbb X(\Ah),\ y\in\mathbb Y(\Ah)).
\]
\begin{enumerate}[label=(\alph*)]
\item $\sigma$ is an irreducible $\beta_V$-representation; each $\sigma(w)$ is a scalar multiple of an operator $U(w')$ of Weil \cite[n$^\circ$~4, p.~149]{Weil1964}
 for $G=\mathbb X(\Ah)$.
\item The range of $P_\sigma$ is a line $\C\phi^0$, and $\phi^0\in\cS(\mathbb X(\Ah))$.
\item For every $f\in\cS(\mathbb X(\Ah))$ the coefficient $c_f(w)=\langle\sigma(w)\phi^0,f\rangle$ lies in $\cS(\mathbb W(\Ah))$, in particular in $L^1(\mu_V)$; so, under the
 identification $U$ of \cref{p3:gf:lem:compare} (with $H_{\phi^0}=L^2(\mathbb X(\Ah))$), every Schwartz--Bruhat function lies in $\Sm(V)$.
\item For every $g\in\cS(\mathbb X(\Ah))$, $\sup_{x\in\mathbb X(\Ah)}\sum_{\xi\in\mathbb X(\Ep)}|g(\xi+x)|<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\sigma(w)$ is unitary and strongly continuous. For $w=x+y$, $w'=x'+y'$ the two sides of $\sigma(w)\sigma(w')=\beta_V(w,w')\sigma(w+w')$ are $f(t+x+x')$ times
$\psiA$ of arguments differing by $\frac12(\langle\!\langle x,y'\rangle\!\rangle-\langle\!\langle x',y\rangle\!\rangle)=\frac12\langle\!\langle w,w'\rangle\!\rangle$ ($\mathbb X$, $\mathbb Y$ are isotropic), and
$\beta_V(w,w')=\psiA(\frac12\langle\!\langle w,w'\rangle\!\rangle)$. Weil's operator of $(u,u^*)$ is $\Phi\mapsto\Phi(\cdot+u)\langle\cdot,u^*\rangle$; with $\mathbb X(\Ah)^*\cong\mathbb Y(\Ah)$
via $\psiA\circ\langle\!\langle\ ,\ \rangle\!\rangle$ (as in \cref{p3:def:weilrep}(a); with the opposite sign of the identification replace $y$ by $-y$), $\sigma(x+y)$ is
$\psiA(\frac12\langle\!\langle x,y\rangle\!\rangle)$ times such an operator. So $\sigma$ and Weil's group have the same closed invariant subspaces, and Weil's
representation is irreducible \cite[Th\'eor\`eme~1, n$^\circ$~10, p.~157]{Weil1964}.
(b) By \cref{p3:gf:thm:svn}, $P_\sigma\ne0$ and its range is a line. Let $dx\,dy$ be the Haar measures on $\mathbb X(\Ah)$, $\mathbb Y(\Ah)$ with product $\mu_V$.
For $f\in\cS(\mathbb X(\Ah))$ the integral $P_\sigma f(t)=\iint\vac(x+y)\,\psiA(\langle\!\langle t,y\rangle\!\rangle+\frac12\langle\!\langle x,y\rangle\!\rangle)\,f(t+x)\,dx\,dy$ converges absolutely and
(Fubini, pairing with $L^2$ functions) represents the Bochner integral. $\vac\in\cS(\mathbb W(\Ah))$ (a Gaussian at the real places; $s\cdot\mathbf 1_{\alpha\Ohat^N}$ is
locally constant, $s$ being continuous with values in a finite set of roots of unity, with compact support). By (S3),
$\vac^\sharp(x,u)=\int\vac(x+y)\psiA(\langle\!\langle u,y\rangle\!\rangle)\,dy\in\cS(\mathbb X\oplus\mathbb X)$, and $P_\sigma f(t)=\int H(t,x)\,dx$ with
$H(t,x)=\vac^\sharp(x,t+\frac12x)f(t+x)=G(x,t+x)$, $G(x,u)=\vac^\sharp(x,u-\frac12x)f(u)\in\cS$ by (S1), (S2); so $H\in\cS$ by (S1) and $P_\sigma f\in\cS(\mathbb X(\Ah))$ by
(S3). $\cS(\mathbb X(\Ah))$ is dense in $L^2$ and $P_\sigma\ne0$, so some $P_\sigma f\ne0$ spans the range.
(c) $c_f(x+y)=\psiA(-\frac12\langle\!\langle x,y\rangle\!\rangle)\int\psiA(-\langle\!\langle t,y\rangle\!\rangle)\,\overline{\phi^0(t+x)}f(t)\,dt$; the function $(x,t)\mapsto\overline{\phi^0(t+x)}f(t)$ is in
$\cS$ by (S1), (S2), so $c_f\in\cS(\mathbb W(\Ah))$ by (S3), (S2), and Schwartz--Bruhat functions are integrable. By irreducibility $H_{\phi^0}=L^2$, and
\cref{p3:gf:lem:compare}(b) applies.
(d) It suffices to take $g=g_\infty\otimes\mathbf 1_{c+M}$ with $|g_\infty(p)|\le C(1+|p|)^{-K}$, $K>\dim_\R\mathbb X_\infty$. The $\xi$ with $(\xi+x)_f\in c+M$ form
an empty set or a coset of $\Lambda_M=\mathbb X(\Ep)\cap(\mathbb X_\infty\times M)$, whose image in $\mathbb X_\infty$ is a lattice (as in the proof of
\cref{p3:gf:lem:wiener}). With $2r$ its minimal distance, the balls of radius $r$ about its points are disjoint, and $(1+|p|)^{-K}\le(1+r)^K(1+|q|)^{-K}$ for
$|q-p|<r$; so the sum is at most $C(1+r)^K\mathrm{vol}(B_r)^{-1}\int(1+|q|)^{-K}dq$, independently of $x$.
\end{proof}

With $\phi^0$ of (b), step (1) of the domain paragraph above holds as stated (its proof there uses only (b) and (d)), and every Schwartz--Bruhat function lies in $\Sm(V)$ by (c), so the comparison $\tilde\theta=\theta^{\mathrm{Weil}}_V$ holds on all of
$\cS(\mathbb X(\Ah))$, in particular for the vectors to which Siegel--Weil is applied in Part~VI. (Weil's own operators differ from $\sigma$ by the scalars in
(a); this changes neither the space $\cS(\mathbb X(\Ah))$ nor $\theta^{\mathrm{Weil}}_V$.)
  
The phase of $\theta_V$ is not canonical (the formalisation fixes it by a choice as well); it multiplies every theta kernel of the pair by
one constant of modulus one and plays no role in any statement of \TheDocument{}, except that, where two spaces are compared, the theta
functionals are chosen compatibly (\cref{p3:gf:lem:thetasum} and \cref{p3:lem:doubling}).

\begin{lemma}[\AnalysisTag{ANA}\enspace Sums of spaces]\label{p3:gf:lem:thetasum}
If $V=V_1\oplus V_2$ is an orthogonal sum of spaces in the coordinates of \cref{p3:def:space} (so $\mathcal W_V=\mathcal W_{V_1}\times\mathcal W_{V_2}$,
$\beta_V=\beta_{V_1}\beta_{V_2}$, $\vac=\vac_1\otimes\vac_2$, $\Lambda_V=\Lambda_{V_1}\times\Lambda_{V_2}$), then $\theta_1\otimes\theta_2$, the unique bounded form with
$f_1\otimes f_2\mapsto\theta_1(f_1)\theta_2(f_2)$, is a theta functional of $V$; we choose $\theta_V=\theta_{V_1}\otimes\theta_{V_2}$.
\end{lemma}

\begin{proof}
Choose $w_i\in\Sm(V_i)$ with $\theta_i(w_i)=1$ and put $\Theta(f)=\sum_{\gamma\in\Lambda_V}\langle w_1\otimes w_2,\varrho(\gamma)f\rangle$, a bounded rationally
invariant form (\cref{p3:gf:lem:wiener}). On $f_1\otimes f_2$ the absolutely convergent sum factors, and by \cref{p3:gf:prop:theta}(a) for
$\ell=\ell'=\theta_i$ (where $c=1$), $\sum_{\gamma_i}\langle w_i,\varrho(\gamma_i)f_i\rangle=\theta_i(f_i)\overline{\theta_i(w_i)}=\theta_i(f_i)$; so
$\Theta(f_1\otimes f_2)=\theta_1(f_1)\theta_2(f_2)$. By density of tensors
(\cref{p3:gf:lem:sum}(a)) $\Theta$ is the unique bounded extension, and $\Mean|\Theta(\varrho(u)\vac)|^2=\prod_i\Mean|\theta_i(\varrho(u_i)\vac_i)|^2=1$
($Q_V=Q_{V_1}\times Q_{V_2}$).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Theta functions of finite data]\label{p3:gf:lem:modelfacts}
Let $V$ be a space of rank $N$, $\theta=\theta_V$, and for $F\in\Sm(V)$ write $F(y):=\theta(\varrho(y)F)$, $y\in\mathcal W_V$ (the theta function; not to
be confused with the coefficient function). Then:
\begin{enumerate}[label=(M\arabic*)]
\item $\langle F,F\rangle=\Mean\bigl(|F(y)|^2\bigr)$, the mean over $\mathcal W_V/\Lambda_V$.
\item $y\mapsto F(y)$ is continuous and $|F(y+\gamma)|=|F(y)|$ for $\gamma\in\Lambda_V$.
\item $|\theta(F)|^2=\sum_{\gamma\in\Lambda_V}\langle F,\varrho(\gamma)F\rangle$, absolutely convergent; and $|\langle\varrho(y)F,\varrho(\gamma)\varrho(y)F\rangle|=|\langle F,\varrho(\gamma)F\rangle|$.
\item For the Weil data of \cref{p3:lem:weildataexist}, $V=I_n$ ($\Lambda_V=E^n$), $g\in\U(I_n)(\Af)$ and $\gamma\in E^n$:
 $|\langle\omega(g)\vac,\varrho(\gamma)\omega(g)\vac\rangle|=\exp(-\pi\|\gamma_\infty\|^2/\sqrt d)$ if $\alpha^{-1}g^{-1}\gamma$ is integral at every finite place, and
 $=0$ otherwise; $\|\gamma_\infty\|^2=\sum_\tau\sum_i|\tau(\gamma_i)|^2$.
\item For $V=I_n$ the vacuum is the product of the vacua of $I_1$: $\vac(u)=\prod_i\vac_1(u_i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(M1) and (M3, first part) are \cref{p3:gf:prop:theta}(c) and (a) with $\ell=\ell'=\theta$, $f=f'=F$ ($c=1$). (M2): continuity by \cref{p3:gf:lem:model}(d);
$\varrho(y+\gamma)=\beta_V(\gamma,y)^{-1}\varrho(\gamma)\varrho(y)$ and $\theta\circ\varrho(\gamma)=\theta$. (M3, second part):
$\varrho(-y)\varrho(\gamma)\varrho(y)=\beta_V(y,\gamma)^{-2}\varrho(\gamma)$ (as in the proof of \cref{p3:gf:prop:theta}(b)), and $\varrho(y)$ is unitary. (M4): $\omega(g)$ is
unitary and $\omega(g)^{-1}\varrho(\gamma)\omega(g)=\varrho(g^{-1}\gamma)$, so the inner product is $\langle\vac,\varrho(g^{-1}\gamma)\vac\rangle=\overline{\vac(g^{-1}\gamma)}$
(\cref{p3:gf:lem:model}(e)); $g$ is finite, so $(g^{-1}\gamma)_\infty=\gamma_\infty$, and $|\vac(z)|=\exp(-\pi\sum_\tau\Im\tau(\jmath)|z_\tau|^2)\mathbf 1_{\alpha\Ohat^n}(z_f)$ with
$\Im\tau(\jmath)=1/\sqrt d$ (\cref{p3:lem:weildataexist}(a)). (M5): the formula for $\vac$ is a product over the coordinates, since $u_f^{\mathsf H}u_f=\sum_i\bar u_iu_i$
and $\alpha\Ohat^n=(\alpha\Ohat)^n$.
\end{proof}

\subsubsection{Split places}\label{p3:gf:rem:remaining}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\,\NumberTag{ALG}\enspace Schr\"odinger model at a split place]\label{p3:gf:lem:splitplace}
Let $v=w\bar w$ be a place of $\Ep$ split in $E$, $(V,V')$ a pair of ranks $n,n'$, $\Wrep=\Wrep_{a,b}$ as in \cref{p3:def:weilrep}(b). Identify
$\U(V)(\Ep_v)=\GL_n(E_w)$, $\U(V')(\Ep_v)=\GL_{n'}(E_w)$ by $g\mapsto g_w$. Then the finite data are spanned by $\Psi\otimes\phi^{(v)}$ with
$\Psi\in\cS(M_{n'\times n}(E_w))$ (Schr\"odinger model at $v$, the vacuum at $v$ being $\mathbf 1_{M_{n'\times n}(\cO_w)}$), and for all $g\in\GL_n(E_w)$,
$h\in\GL_{n'}(E_w)$ (embedded at $v$),
\[
\Wrep(g,h)(\Psi\otimes\phi^{(v)})=\chi_a(\det h)|\det h|_w^{-n/2}\,\chi_b(\det g)^{-1}|\det g|_w^{n'/2}\;\Psi(h^{-1}\,\cdot\,g)\otimes\phi^{(v)},
\]
where $\chi_a(x)=a(x/\bar x)\,\upsilon(x)^{-n}$ and $\chi_b(x)=b(x/\bar x)\,\upsilon(x)^{-n'}$ for $x\in E_w^\times$, with $n=\mathrm{rk}\,V$ (the rank of the group of $g$)
and $n'=\mathrm{rk}\,V'$, for arbitrary $a$, $b$ (independently of \cref{p3:def:weilrep}(c))
(here $x/\bar x$ is the element of $\U(1)(\Ep_v)$ with components $x$ at $w$ and $\bar x^{-1}$ at $\bar w$, and $\upsilon(x)$ is $\upsilon$ at the idele with
component $x$ at $w$).
\end{lemma}

\emph{Source.} For a type~II pair over any non-archimedean $F$, M{\oe}glin, Vign\'eras and Waldspurger \cite[Ch.~2, III.1, pp.~44--45]{MoeglinVignerasWaldspurger1987}
prove: with $W=X_1\otimes X_2+(X_1\otimes X_2)^*$ and $H_i=\GL(X_i)$, both $H_i$ split in the metaplectic cover and, \emph{for a suitable splitting},
$\omega_\psi(h_1,h_2)f(x_1\otimes x_2)=|\det h_1|^{-m_2/2}|\det h_2|^{-m_1/2}f(h_1^{-1}x_1\otimes h_2^{-1}x_2)$ on $\cS(X_1\otimes X_2)$, $m_i=\dim X_i$.
Changed here: with $X_1=E_w^{n'}$, $h_1=h$, $X_2=E_w^{n}$, $h_2=(g^{-1})^{\mathsf T}$, so that $h_1^{-1}x_1\otimes h_2^{-1}x_2$ corresponds to $h^{-1}xg$, the
scalar is $|\det h|_w^{-n/2}|\det g|_w^{n'/2}$, the exponents of the lemma; \TheDocumentPossessive{} splitting is not ``a suitable one'' but
the one fixed by the vacuum coefficient of (B2) at $v$ and twisted by the characters of
\cref{p3:def:weilrep}(b),(c), which produces $\chi_a(\det h)\chi_b(\det g)^{-1}$.
\providecommand{\Sch}{\sigma_A}

\emph{Coordinates.} By \cref{p3:gf:loc:adelic} and \cref{p3:gf:lem:transport} (linear case) we may and do work in the scaled coordinates
$z\in\Af(E)^N$ at the finite places ($x=\alpha z$): the bicharacter is $\beta_f(z,z')=\psi_0(\frac12z'^*z)$, the vacuum is $e_f=s\cdot\mathbf 1_{\Ohat^N}$,
$s(z)=\psi_0(\frac12c_\jmath z^*z)$, $\varrho(\alpha z)$ becomes $\varrho(z)$, the scaled Heisenberg operator of \cref{p3:def:heisenberg}(b) is
$\mathsf H(z)=s(z)\varrho(z)$ (since $\psiA_f(\frac12c_\jmath\jmath\alpha\bar\alpha\langle z,z\rangle_W)=s(z)$), and $G$ and $\Delta$ are unchanged (the transport
commutes with the action, so the Weil operators correspond by \cref{p3:gf:prop:weilop}(d)). Recall $\psi_0(u)=\psiA_f(\jmath\alpha\bar\alpha u)$ is trivial
on $\Ohat$, $\psi_0(\bar u)=\psi_0(-u)$, and $\{u:\psi_0(u\Ohat)=1\}=\Ohat$ (\cref{p3:gf:loc:psi0}). An element of $E_w$ is read as the finite adele
supported at $w$; for $w\ne\bar w$, $c_w\colon E_{\bar w}\to E_w$ is induced by conjugation.

\begin{lemma}[\NumberTag{ALG}\,\AnalysisTag{REP}\enspace Schr\"odinger model at a finite set of split places]\label{p3:gf:lem:schrA}
Let $V$ be a space of rank $N$, $A$ a finite set of finite places of $E$ with $A\cap\bar A=\emptyset$, $S$ the set of places of $\Ep$ below $A$, and
$E_A=\prod_{w\in A}E_w\supset\cO_A$, $|\cdot|_A=\prod_{w\in A}|\cdot|_w$, $dT$ the Haar measure on $E_A^N$ with $\int_{\cO_A^N}dT=1$, and
$\langle X,Y\rangle=\sum_iX_iY_i$. For a finite vector $z$ supported on $A\cup\bar A$ let $z_w$ be its component at $w\in A$ and $z^c_w=c_w(z_{\bar w})$.
For $g\in G_S$ (\cref{p3:gf:lem:factor}) the components $g_w$, $w\in A$, determine $g$ (\cref{p3:gf:loc:support}(b)); let $\delta_A(g)$ be the finite
idele with component $\det g_w$ at $w\in A$ and $1$ elsewhere. On $L^2(E_A^N,dT)$ put
\[
\Sch(z)\Psi(T)=\psi_0\Bigl(\sum_{w\in A}\bigl\langle z^c_w,\;T_w+\tfrac12z_w\bigr\rangle\Bigr)\,\Psi\bigl(T+(z_w)_{w\in A}\bigr),\qquad
T_g\Psi(T)=|\det g|_A^{-1/2}\,\Psi\bigl((g_w^{-1}T_w)_{w\in A}\bigr).
\]
\begin{enumerate}[label=(\alph*)]
\item $\Sch$ is a $\beta_{V,S}$-representation; $\mathbf 1_{\cO_A^N}$ is a unit vector with coefficient $\vac_S$, and the span of the
 $\Sch(z)\mathbf 1_{\cO_A^N}$ is the space $\cS(E_A^N)$ of locally constant compactly supported functions, which is dense. So
 \cref{p3:gf:lem:compare} gives a unitary isomorphism $U_A$ of $L^2(E_A^N)$ onto $\overline{\Sm_S}$ with $U_A\mathbf 1_{\cO_A^N}=\vac_S$,
 $U_A\Sch(z)=\varrho_S(z)U_A$, mapping $\cS(E_A^N)$ onto the span of the $\varrho_S(z)\vac_S$.
\item For $g\in G_S$: $U_A^{-1}\omega_S(g)U_A=\upsilon(\delta_A(g))^{-1}\,T_g$.
\item (\emph{Global form.}) For $\Psi\in\cS(E_A^N)$ and $v\in\Sm_{S^c}$ write $\Psi\otimes v$ for $U_A\Psi\otimes v\in\Sm(V)$ (\cref{p3:gf:cor:factor}). Then the
 vacuum is $\mathbf 1_{\cO_A^N}\otimes\vac_{S^c}$, the span of the finite Heisenberg translates of the vacuum is $\cS(E_A^N)\otimes\mathcal F^A$ with $\mathcal F^A$
 the corresponding span for $S^c$ (algebraic tensor product, injective), and:
 \begin{enumerate}[label=(c\arabic*)]
 \item $\omega_V(g)(\Psi\otimes v)=\upsilon(\delta_A(g))^{-1}|\det g|_A^{-1/2}\Psi(g^{-1}\cdot)\otimes v$ for $g\in G_S$, and $\omega_V(g)(\Psi\otimes v)=\Psi\otimes\omega_{S^c}(g)v$ for
 $g\in G_{S^c}$;
 \item if $z$ is supported on a subset of $A\cup\bar A$ containing no conjugate pair, then $\mathsf H(z)=\varrho(z)$ and
 $\mathsf H(z)(\Psi\otimes v)=\Psi_z\otimes v$ with $\Psi_z(T)=\psi_0\bigl(\sum_{w\in A}\langle z^c_w,T_w\rangle\bigr)\Psi(T+(z_w)_w)$; in particular, for $z$
 supported on $\bar A$, $\mathsf H(z)$ multiplies by $T\mapsto\psi_0(\sum_w\langle z^c_w,T_w\rangle)=\psiA_f\bigl(\langle\!\langle\alpha T,\alpha z\rangle\!\rangle\bigr)$ ($T$ read as a
 vector supported on $A$);
 \item the mean $\int\mathsf H(l)\,dl$ over the vectors $l\in\Ohat^N$ supported on $A\cup\bar A$ (Haar probability measure) is
 $\Psi\otimes v\mapsto\langle\mathbf 1_{\cO_A^N},\Psi\rangle\,\mathbf 1_{\cO_A^N}\otimes v$.
 \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The datum above $S$.} For $z,z'$ supported on $A\cup\bar A$, the component of $z'^*z$ at $w\in A$ is $\langle z'^c_w,z_w\rangle$, and its component at
$\bar w$ is the conjugate of the element $\langle z'_w,z^c_w\rangle$ of $E_w$; so by $\psi_0(\bar u)=\psi_0(-u)$
\[
\beta_f(z,z')=\psi_0\Bigl(\tfrac12\sum_{w}\bigl(\langle z'^c_w,z_w\rangle-\langle z'_w,z^c_w\rangle\bigr)\Bigr),\qquad
s(z)=\psi_0\Bigl(\sum_w\bigl(c_{\jmath,w}-\tfrac12\bigr)q_w\Bigr),\quad q_w=\langle z^c_w,z_w\rangle,
\]
where for $s$ we used that $z^*z$ is conjugation invariant, so its $\bar w$-component is the conjugate of $q_w$, and $c_\jmath-\bar c_\jmath=2c_\jmath-1$. For
$z\in\Ohat^N$, $\psi_0(c_{\jmath,w}q_w)=1$, so $\vac_S(z)=\psi_0(-\frac12\sum_wq_w)\mathbf 1_{\Ohat^N}(z)$.
(a) $\Sch(z)$ is unitary (translation and multiplication by a character). Writing $a=(z_w)$, $b=(z^c_w)$, $\Sch(z)\Sch(z')\Psi(T)$ and $\Sch(z+z')\Psi(T)$
are $\Psi(T+a+a')$ times $\psi_0$ of $\langle b,T+\frac12a\rangle+\langle b',T+a+\frac12a'\rangle$, resp.\ $\langle b+b',T+\frac12(a+a')\rangle$; the difference of the
arguments is $\frac12(\langle b',a\rangle-\langle b,a'\rangle)$, which is the argument of $\beta_f(z,z')$. Strong continuity: on functions in $\cS(E_A^N)$ the map
$z\mapsto\Sch(z)\Psi$ is locally constant, and $\cS(E_A^N)$ is dense (step functions on the cosets of $\varpi^k\cO_A^N$, $\varpi=\prod_{w\in A}\varpi_w$, approximate
every continuous compactly supported function uniformly with supports in a fixed compact set). The coefficient:
$\langle\Sch(z)\mathbf 1_{\cO_A^N},\mathbf 1_{\cO_A^N}\rangle=\mathbf 1_{\cO_A^N}(a)\,\psi_0(-\frac12\langle b,a\rangle)\int_{\cO_A^N}\psi_0(-\langle b,T\rangle)\,dT$, and the
character $T\mapsto\psi_0(-\langle b,T\rangle)$ of $\cO_A^N$ is trivial iff $b\in\cO_A^N$ (\cref{p3:gf:loc:psi0}(c)), i.e.\ iff $z_{\bar w}\in\cO_{\bar w}^N$ for all $w$; so
the coefficient is $\vac_S(z)$. The span of the $\Sch(z)\mathbf 1_{\cO_A^N}$ consists of the functions $T\mapsto\psi_0(\langle b,T\rangle)\mathbf 1_{\cO_A^N}(T+a)$ and
lies in $\cS(E_A^N)$. Conversely, an indicator of $c+\varpi^k\cO_A^N$ is a function on $c+\cO_A^N$ constant on cosets of $\varpi^k\cO_A^N$; the characters
$u\mapsto\psi_0(\langle b,u\rangle)$, $b\in\varpi^{-k}\cO_A^N/\cO_A^N$, of $\cO_A^N/\varpi^k\cO_A^N$ are pairwise distinct (\cref{p3:gf:loc:psi0}(c) again) and as many as the
order of that group, hence are all its characters and span its functions. So the span is $\cS(E_A^N)$, which is dense; the rest is
\cref{p3:gf:lem:compare}(b).
(b) For $g\in G_S$, $(gz)_w=g_wz_w$ and $(gz)^c_w=c_w(g_{\bar w})z^c_w=(g_w^{\mathsf T})^{-1}z^c_w$ (proof of \cref{p3:gf:loc:support}(b)). Hence
$T_g\Sch(z)=\Sch(gz)T_g$: both sides send $\Psi$ to $T\mapsto|\det g|_A^{-1/2}\psi_0(\langle b,g^{-1}T+\frac12a\rangle)\Psi(g^{-1}T+a)$, as
$\langle g^{-\mathsf T}b,T\rangle=\langle b,g^{-1}T\rangle$ and $\langle g^{-\mathsf T}b,ga\rangle=\langle b,a\rangle$. $T_g$ is unitary. With $d_w=\ord_w\det g_w$ and
$n(\cdot)$ of \cref{p3:gf:loc:index}, $\langle\mathbf 1,T_g\mathbf 1\rangle=|\det g|_A^{-1/2}\mathrm{vol}(\cO_A^N\cap g\cO_A^N)=\prod_wq_w^{d_w/2}q_w^{-n(g_w^{-1})}=
\prod_wq_w^{-n(g_w)-d_w/2}$, using $[\cO_w^N:\cO_w^N\cap g_w\cO_w^N]=q_w^{n(g_w^{-1})}$ and $n(g_w^{-1})=n(g_w)+d_w$ (\cref{p3:gf:loc:index}(c)). By
\cref{p3:gf:loc:support}(b) and ($\Delta4$), $\Delta_S(g)=\prod_wq_w^{n(g_w)+d_w/2}\upsilon(\varpi_w)^{-d_w}$, so
$\overline{\Delta_S(g)}\langle\mathbf 1,T_g\mathbf 1\rangle=\prod_w\upsilon(\varpi_w)^{d_w}=\upsilon(\delta_A(g))$ ($\upsilon$ is trivial on finite ideles that are
units everywhere, \cref{p3:def:weildata}(c)(ii)). \Cref{p3:gf:lem:compare}(c) gives $U_AT_gU_A^{-1}=\upsilon(\delta_A(g))\,\omega_S(g)$.
(c) The first assertions are \cref{p3:gf:cor:factor} with (a). (c1) is \cref{p3:gf:cor:factor} with (b). (c2): if the support of $z$ contains no
conjugate pair, $q_w=0$ for all $w$, so $s(z)=1$ and $\mathsf H(z)=\varrho(z)=\varrho_S(z)\otimes1$; apply (a) ($\frac12\langle z^c_w,z_w\rangle=0$). For $z$
supported on $\bar A$ and $T$ on $A$, $\psiA_f(\langle\!\langle\alpha T,\alpha z\rangle\!\rangle)=\beta_f(T,z)^2=\psi_0(z^*T)=\psi_0(\sum_w\langle z^c_w,T_w\rangle)$. (c3): for
such $l$, $\mathsf H(l)=s(l)\varrho_S(l)\otimes1=\vac_S(l)\varrho_S(l)\otimes1$, and the Haar probability measure on these $l$ is $\mu_S$ restricted to the support of
$\vac_S$ ($\mu_S$ gives it mass $1$, \cref{p3:gf:lem:factor}); so the mean is $P_{\varrho_S}\otimes1$, which is $w\mapsto\langle\vac_S,w\rangle\vac_S$
(\cref{p3:gf:lem:vacproj}(d)), i.e.\ $\langle\mathbf 1,\Psi\rangle\mathbf 1$ in the model.
\end{proof}

\begin{remark}[Conventions]\label{p3:gf:rem:schrconv}
The model of \cref{p3:gf:lem:schrA} is ``the Schr\"odinger model at the places of $A$'' of \TheDocument{} (\cref{p3:subsec:weilrep}, models (i)); its formulas
are those of the formalisation. Composing $U_A$ with $\Psi\mapsto\Psi(-\cdot)$ gives another model with the same vacuum and the same group action (c1)
but with the opposite signs in (c2); \TheDocument{} uses only the one above. The action of $G_S$ does not involve the rational points, so nothing here depends
on \cref{p3:gf:lem:globalsplit}.
\end{remark}

\begin{proof}[Proof of \cref{p3:gf:lem:splitplace}]
Apply \cref{p3:gf:lem:schrA} to the space $W=\Hom(V,V')$ of rank $nn'$ in frame coordinates (coordinates the matrix entries, $\langle X,Y\rangle=\sum_{a,b}X_{ab}Y_{ab}$)
and $A=\{w\}$. The vacuum at $v$ is $\mathbf 1_{M_{n'\times n}(\cO_w)}$ and the finite data are spanned by the $\Psi\otimes\phi^{(v)}$ by (c). For $g\in\GL_n(E_w)$,
$h\in\GL_{n'}(E_w)$ embedded at $v$, $k=\mathbf i_{V,V'}(g,h)\in G_S$ has $w$-component $k_w\colon X\mapsto hXg^{-1}$ on $M_{n'\times n}(E_w)$, with
$\det k_w=(\det h)^n(\det g)^{-n'}$; so $|\det k_w|^{-1/2}=|\det h|_w^{-n/2}|\det g|_w^{n'/2}$, $k_w^{-1}X=h^{-1}Xg$, and
$\upsilon(\delta_A(k))=\upsilon(\det h)^n\upsilon(\det g)^{-n'}$ with $\upsilon(x)$ as in the statement. By (c1),
$\omega_W(k)(\Psi\otimes\phi^{(v)})=\upsilon(\det h)^{-n}\upsilon(\det g)^{n'}|\det h|_w^{-n/2}|\det g|_w^{n'/2}\Psi(h^{-1}\cdot g)\otimes\phi^{(v)}$. Finally
$\Wrep_{a,b}(g,h)=a(\det h)b(\det g)^{-1}\omega_W(k)$ (\cref{p3:def:weilrep}(b)), and $\det h\in\U(1)(\Ep_v)$ is the element $x/\bar x$ with $x=\det h_w$ (its
$w$-component is $x$, which determines it), likewise for $g$. Collecting, the scalar is $a(x/\bar x)\upsilon(x)^{-n}|x|_w^{-n/2}\cdot
\bigl(b(y/\bar y)\upsilon(y)^{-n'}\bigr)^{-1}|y|_w^{n'/2}$ with $x=\det h$, $y=\det g$, i.e.\ $\chi_a(\det h)|\det h|_w^{-n/2}\chi_b(\det g)^{-1}|\det g|_w^{n'/2}$.
\end{proof}
 
\emph{The remaining base items are used as follows:} (W2) is (B3) with (B2) and the triviality of $a,b$ on $\U(1)(\Ep)$; (W3) is
\cref{p3:gf:lem:splitplace} at the places of $A$ together with the fact that $K_0$ fixes the vacuum (above); (W4) is (B4).

\subsection{Heisenberg operators and further properties of the Weil representation}\label{p3:subsec:heis}

This subsection fixes the two parametrisations of the finite Heisenberg operators that occur in \TheDocument{} and states, with labels, the further
properties of the Weil representation that Parts~IV and~VI use. Their proofs and qualifications are given in the model of \cref{p3:gf:subsec:construction}; they are
stated here so that the later Parts cite one statement each. We use the frame coordinates of \cref{p3:def:space}: for spaces $V$, $V'$ of ranks
$n,n'$, $W(\Af)=M_{n'\times n}(\Af)$ (finite adeles of $E$), $\langle X,Y\rangle_W=\tr(X^{\mathsf H}Y)$ at the finite places, and the lattice
$\Hom(L,L')_f=M_{n'\times n}(\Ohat)$.

\begin{definition}[Heisenberg operators]\label{p3:def:heisenberg}
\begin{enumerate}[label=(\alph*)]
\item (\emph{Unscaled operators.}) For $X\in W(\Af)$, $\varrho(X)$ is the operator of \cref{p3:subsec:weilrep} (Heisenberg group of
 $\mathbb W(\Af)$ with the symplectic form $\langle\!\langle\,,\rangle\!\rangle$ of \cref{p3:subsec:weilrep}); the finite vacuum $\phi^0_f$ is, up to
 scalars, the unique vector fixed by the stabiliser in the Heisenberg group of the self-dual lattice $\alpha M_{n'\times n}(\Ohat)$.
\item (\emph{Scaled operators}, used by Part~IV and by the formalisation.) For $x\in M_{n'\times n}(\Af)$ put
 \[
 \mathsf H(x)=\psiA_f\bigl(\tfrac12c_\jmath\,\jmath\alpha\bar\alpha\,\langle x,x\rangle_W\bigr)\,\varrho(\alpha x),\qquad c_\jmath=\tfrac{1-\jmath^{-1}}2 .
 \]
 The map $x\mapsto\alpha x$ carries $M_{n'\times n}(\Ohat)$, the lattice that is self-dual for the Hermitian form, onto $\alpha M_{n'\times n}(\Ohat)$, the
 lattice that is self-dual for $\psiA_f\circ\langle\!\langle\,,\rangle\!\rangle$ (\cref{p3:def:weildata}(b)).
\end{enumerate}
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace Heisenberg relations]\label{p3:lem:heisenberg}
The Heisenberg operators satisfy the following identities.
\begin{enumerate}[label=(H\arabic*)]
\item $\mathsf H(x)\mathsf H(y)=\epsilon(x,y)\,\mathsf H(x+y)$ with $\epsilon(x,y)$ a root of unity, and $\epsilon(x,y)=1$ if $x,y\in M_{n'\times n}(\Ohat)$.
\item $\mathsf H(y)\phi^0_f=\phi^0_f$ for $y\in M_{n'\times n}(\Ohat)$.
\item $\Wrep_{a,b}(g,h)\,\mathsf H(x)\,\Wrep_{a,b}(g,h)^{-1}=\mathsf H(hxg^{-1})$ for finite $g\in G_f$, $h\in G'_f$ (no phase).
\item For $\delta\in\cO_K\smallsetminus\{0\}$ and a prime $p\nmid N(\delta)$, the set of $x$ with $\delta x$ integral at the places above $p$ is a group,
 and $\epsilon(x,y)$ is a root of unity for $x,y$ in it.
\end{enumerate}
\end{lemma}

\begin{proof}
We work in the model $\Sm(W)$ of \cref{p3:gf:def:omegaV} for $W=\Hom(V,V')$, whose finite coordinates are $M_{n'\times n}(\Af)$; a finite
vector $x$ is regarded as the adelic vector with archimedean component $0$, and then $\beta_W(\alpha x,\alpha y)=\psi_0(\tfrac12\langle y,x\rangle_W)$ and
$\langle x,x\rangle_W=\tr(x^{\mathsf H}x)$, where
\[
\psi_0(z)=\psiA_f(\jmath\alpha\bar\alpha\,z),\qquad s(x)=\psi_0\bigl(\tfrac12c_\jmath\langle x,x\rangle_W\bigr),\qquad\text{so that}\quad \mathsf H(x)=s(x)\,\varrho(\alpha x).
\]
Two elementary facts about the finite character $\psiA_f$ of $\Af(E)$ (\cref{p3:def:weildata}(b)) are used. (i) $\psiA_f(\bar z)=\psiA_f(z)$ (if
$z-a$ is integral with $a\in E$, so is $\bar z-\bar a$, and $\mathrm{Tr}_{E/\Q}\bar a=\mathrm{Tr}_{E/\Q}a$); hence
$\psiA_f\bigl(\tfrac12(z+\bar z)\bigr)=\psiA_f(\tfrac12z)\psiA_f(\tfrac12\bar z)=\psiA_f(\tfrac12z)^2=\psiA_f(z)$, and in particular $\psiA_f(z)=1$ if $\bar z=-z$.
(ii) Its values are roots of unity ($\psiA_f(z)=e^{2\pi i\,\mathrm{Tr}a}$ with $\mathrm{Tr}a\in\Q$), and $\psi_0(\Ohat)=1$: by \cref{p3:def:weildata}(b),
$\Ohat$ is self-dual for $(z,u)\mapsto\psi_0(zu)$, and $1\in\Ohat$. Since $\jmath\alpha\bar\alpha$ is anti-invariant under conjugation, (i) gives
$\psi_0(r)=1$ whenever $\bar r=r$, e.g.\ $\psi_0(\tfrac12\langle y,y\rangle_W)=1$.

\emph{Composition rule.} For finite $x,y$,
\begin{equation}\label{p3:gf:eq:Hcomp}
\mathsf H(x)\,\mathsf H(y)=\psi_0\bigl(\bar c_\jmath\langle y,x\rangle_W\bigr)\,\mathsf H(x+y).
\end{equation}
Indeed, $\varrho(\alpha x)\varrho(\alpha y)=\beta_W(\alpha x,\alpha y)\varrho(\alpha(x+y))$ (\cref{p3:gf:lem:model}(d)),
so the factor is
\[
s(x)s(y)\psi_0(\tfrac12\langle y,x\rangle_W)s(x+y)^{-1}=\psi_0(r)
\]
with
\[
r=\tfrac12\langle y,x\rangle_W-\tfrac12c_\jmath(\langle x,y\rangle_W+\langle y,x\rangle_W).
\]
Using $c_\jmath+\bar c_\jmath=1$, $r=\tfrac12(w-\bar w)$ with $w=\bar c_\jmath\langle y,x\rangle_W$. Put $t=\jmath\alpha\bar\alpha w$; then
$\overline t=-\jmath\alpha\bar\alpha\bar w$, so $\jmath\alpha\bar\alpha r=\tfrac12(t+\bar t)$ and $\psi_0(r)=\psiA_f(\tfrac12(t+\bar t))=\psiA_f(t)=\psi_0(w)$ by (i).

\emph{(H1), (H4).} By \eqref{p3:gf:eq:Hcomp}, $\epsilon(x,y)=\psi_0(\bar c_\jmath\langle y,x\rangle_W)$, a root of unity by (ii); if $x,y$ are integral,
$\bar c_\jmath\langle y,x\rangle_W\in\Ohat$ ($c_\jmath\in\cO_E$) and $\epsilon(x,y)=1$ by (ii). In (H4), the set of $x$ with $\delta x$ integral at the places
above $p$ is the preimage of a subgroup under the additive map $x\mapsto\delta x$, hence a group, and $\epsilon$ is a root of unity on all
pairs by (H1).

\emph{(H2).} By \cref{p3:gf:def:omegaV} and (i), the finite factor of the vacuum is $$\vac_f(z)=\psiA_f(-\tfrac14\langle z,z\rangle_W)\mathbf 1_{\alpha M(\Ohat)}(z);$$
writing $z=\alpha u$ and $-\tfrac14=\tfrac12c_\jmath\jmath-\tfrac14\jmath$ (as $c_\jmath\jmath=\tfrac12(\jmath-1)$), and $\psiA_f(-\tfrac14\jmath\langle z,z\rangle_W)=1$ by (i),
we get $\vac_f(\alpha u)=s(u)\mathbf 1_{M(\Ohat)}(u)$. The archimedean factor is untouched by $\varrho(\alpha y)$ for finite $y$. For $y\in M(\Ohat)$ and $z=\alpha u$,
\[
(\mathsf H(y)\vac)_f(z)=s(y)\,\beta_W(\alpha y,\alpha u)\,\vac_f(\alpha(u-y))=s(y)\,\psi_0(\tfrac12\langle u,y\rangle_W)\,s(u-y)\,\mathbf 1_{M(\Ohat)}(u),
\]
since $u-y$ is integral iff $u$ is. For integral $u$, \eqref{p3:gf:eq:Hcomp} with $(y,u-y)$ and (H1) give $s(y)s(u-y)\psi_0(\tfrac12\langle u-y,y\rangle_W)=s(u)$,
and $\psi_0(\tfrac12\langle u-y,y\rangle_W)=\psi_0(\tfrac12\langle u,y\rangle_W)\psi_0(-\tfrac12\langle y,y\rangle_W)=\psi_0(\tfrac12\langle u,y\rangle_W)$. So $\mathsf H(y)\vac=\vac$.

\emph{(H3).} By \cref{p3:def:weilrep}(b), $\Wrep_{a,b}(g,h)$ is a scalar times $\omega_W(k)$, $k=\mathbf i_{V,V'}(g,h)$, and $\omega_W(k)\varrho(u)\omega_W(k)^{-1}=\varrho(ku)$
(\cref{p3:gf:prop:weilop}(a),(c)). For finite $x$, $k(\alpha x)=\alpha\,hxg^{-1}$ ($\alpha$ is a scalar idele), and $s(hxg^{-1})=s(x)$ because $g_f,h_f$ are
unitary for the standard forms at the finite places, so $\langle hxg^{-1},hxg^{-1}\rangle_W=\tr(g^{-\mathsf H}x^{\mathsf H}h^{\mathsf H}hxg^{-1})=\langle x,x\rangle_W$. Hence
$\Wrep_{a,b}(g,h)\mathsf H(x)\Wrep_{a,b}(g,h)^{-1}=\mathsf H(hxg^{-1})$, with no phase, for all $(g,h)$ (the archimedean components act trivially on finite vectors).

\emph{Unscaled operators.} In \cref{p3:def:heisenberg}(a), the finite vacuum is fixed by $\varrho(\alpha y)$ up to the phase $s(y)^{-1}$, i.e.\ by the
operators $s(y)\varrho(\alpha y)$, $y\in M(\Ohat)$, which form a group by (H1) (a splitting of the lattice $\alpha M(\Ohat)$ in the Heisenberg group);
uniqueness up to scalars of the fixed vector is \cref{p3:gf:lem:weilfix} below.
 \end{proof}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\,\NumberTag{ALG}\enspace Further properties used by Part~IV]\label{p3:lem:weiltoolkit}
Let $V=I_n$, $L=\Ohat^n$ (in the scaled parametrisation, the data space of $\Hom(I_1,I_n)$), $\omega$ the Weil representation of $\U(I_n)(\Af)$.
\begin{enumerate}[label=(T\arabic*)]
\item (\emph{Vacuum projection.}) Let $P f=\int_L\mathsf H(y)f\,dy$ (Haar probability measure on $L$), the projection onto the $L$-invariant vectors. For
 $g\in\U(I_n)(\Af)$, $P\,\omega(g^{-1})\phi^0_f=\Delta_f(g)^{-1}\phi^0_f$, where $\Delta_f(g)=\upsilon(\det u)\,|\det u|^{-1/2}$ for any
 $u\in\GL_n(\Af)$ with $uL=L\cap g^{-1}L$, and $|\Delta_f(g)|^2=[L:L\cap g^{-1}L]$. The character $\upsilon|\cdot|^{-1/2}$ takes $\ell$-adic unit values on
 finite ideles that are units at the places above $\ell$. The same holds, with the same proof, for every space $V$ of rank $N$ in frame coordinates in place
 of $I_n$, with $L=\Ohat^N$ and $\omega=\omega_V$ of \cref{p3:def:weilrep}(a) (no characters $a,b$); in particular for $W=\Hom(V_1,V_2)$, $L=M_{n_2\times n_1}(\Ohat)$.
\item (\emph{Parabolic scalars.}) For a Witt decomposition $W=P\oplus W_0\oplus P^\vee$ of $\Hom(V,V')$ over $E$ (frames as in \cref{p3:gf:lem:levilaw},
 $W_0$ a space in the sense of \cref{p3:def:space}) the zero term $Z_P$ along $P$ is invariant under the unipotent radical $N_P$ of the
 stabiliser of $P$ and transforms under the Levi $L_P$ by a scalar $\chi(\det a_g)$, $\chi$ trivial on determinants that are units at the finite places
 and $1$ at the real places. Precisely: if $g\in\U(W)(\Ah)$ preserves $P$, induces $g_0$ on $W_0=P^\perp/P$, and $u=\det(g|_P)$ has norm one ($u\bar u=1$), then
 $Z_P(\omega_W(g)f)=\upsilon(u)^{-1}\,\omega_{W_0}(g_0)\,Z_P(f)$, where $Z_P$ is the zero term along $P$ and $\omega_W,\omega_{W_0}$ are the representations of
 \cref{p3:def:weilrep}(a) (no characters $a,b$). (This is the norm-one case of the Levi law \cref{p3:gf:lem:levilaw}, which allows any $\det(g|_P)$, with the factor
 $|\det(g|_P)|_{\Ah_E}^{1/2}$, proved in Part~III.)
\item (\emph{Galois equivariance.}) Let $\sigma\in\Aut(\C/K)$, let $b$ be a finite adele of $E$, and let $L\colon\cS_f(V)\to\cS_f(V)$ be \emph{any} $\sigma$-semilinear map
 of the space of finite data which satisfies $L\varrho(x)f=\varrho(bx)Lf$ for all finite $x$ and all finite data $f$, and is such that
 $\sigma(\psi_{E,f}(z))=\psi_{E,f}(b\bar bz)$ for all $z\in\Ah_{E,f}$. Then $b$ is a finite idele, and for every finite point $g$ and finite datum $f$,
 $L\,\omega(g)f=\epsilon_\sigma(g)\,\omega(g)Lf$ with $\epsilon_\sigma(g)=\sigma(\Delta_f(g))/\Delta_f(g)$; one has $\epsilon_\sigma(g)^2=\upsilon(\det g)/\sigma(\upsilon(\det g))$,
 and in particular $|\epsilon_\sigma(g)|=1$; moreover there are $c\in\C$ and a
 finite scalar point $u$ with $u\bar u=1$ such that $L\phi^0_f=c\,\omega(u)\phi^0_f$. (Part~IV, Lemma~\xlab{IV:lem:A51conj}(iii),(iv), applies this to its own
 map $L_\sigma$ and scale $b_\sigma$.)
\item (\emph{Fock formula.}) For a finite datum $F$ and $y\in\C^{\Phi\times n}$ in Fock coordinates, the series $G^1_F$ converges everywhere and
 $|G^1_F(y)|=e^{|y|^2/2}|\theta(\varrho(y_\infty)F)|$, where $G^1_F$ is the
 Taylor series of the theta function of $F$ in the Fock coordinates, $y_\infty$ the adelic vector with archimedean component $y$ and finite
 component $0$, and $\theta(\varrho(y_\infty)F)$ the value of the theta functional (\cref{p3:gf:def:thetafunctional}) on the translate $\varrho(y_\infty)F$, i.e.\ the value of the theta function of $\varrho(y_\infty)F$ (not the model value of $F$ at $y_\infty$).
\item (\emph{Fourier inversion on the lattice model.}) If $\delta\in\cO_K$, $\delta\bar\delta=N\ne0$, and $S$ is an entire function on $(\C^n)^\Phi$ that is a
 theta function for the lattice $\bar\delta\mathfrak a_0^n$, $\mathfrak a_0=E\cap\alpha\Ohat$ (entire and fixed by the signed shifts along it, \cref{p3:gf:def:signedshift}), then there is a finite datum $F$ with
 $\vartheta(\varrho(z)F)e^{|z|^2/2}=S(z)$, and, if $S\ne0$, a non-zero multiple of the vacuum is a sum of $N^{fn}$ vectors $\mathsf H(a_j)\varrho(b)F$ with
 $b\delta\in\mathfrak a_0^n$. Precisely: for sets of representatives $y_i$ of $\delta^{-1}\mathfrak a_0^n/\mathfrak a_0^n$ and $\gamma_j$ of $\mathfrak a_0^n/\bar\delta\mathfrak a_0^n$ ($N^{fn}$ elements each,
 read as finite vectors) there are $c_i\in\C$ with $c_i\phi^0=\sum_j\mathsf H(\alpha^{-1}\gamma_j)\varrho(y_i)F$ for every $i$ and $\sum_ic_i\varrho(-y_i)\phi^0=N^{fn}F$.
 (This is (iii) of Part~IV's lemma on torsion values, \xlab{IV:lem:torsion}.)
\item (\emph{Branching.}) Let $\lambda$ be the weight of $X_m$ of Part~IV, Definition~\xlab{IV:def:chain}(ii) ($j=m$), $\lambda^\circ$ the weight of $Y_m$ of
 \cref{p3:def:Theta}(a) (same determinant exponent), $\beta_\tau=|\lambda_\tau|-|\lambda^\circ_\tau|$ ($=a_\tau-m\Delta/2$), with $Y_m$ the span of the first $n_m-1$ basis
 vectors of $X_m$. There is a matrix $B\in M_{I_{\lambda^\circ}\times I_\lambda}(\Z)$ with integer entries (the branching matrix), $B\ne0$, with $B\,\rho_\lambda(\diag(g,z))=\prod_\tau z_\tau^{\beta_\tau}\rho_{\lambda^\circ}(g)\,B$
 for every field $K$ of characteristic $0$ (indeed every commutative ring), $g\in\prod_\tau\GL_{n_m-1}(K)$, $z\in(K^\times)^\Phi$, $\rho$ the algebraic
 representations (Schur matrix times $\det^e$; for unitary points with the conjugate action of \cref{p3:def:algform}, $z_\tau=\overline{\tau(z)}$), and
 $\|Bv\|_W^2\le e^{x^{70}}\|v\|_W^2$ (in fact $e^{x^{60}}$) for the Weyl norms (Gram matrices of \cref{p3:def:algform}) on the two weight spaces.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the model of \cref{p3:gf:subsec:construction} for $V=I_n$ (so $\mathcal W_V=\Ah_E^n$, $\Lambda_V=E^n$, all signs $+$) and the notation of
\cref{p3:lem:heisenberg} and its proof; $L=\Ohat^n$ and $\Delta_f$ is the finite multiplier of \cref{p3:gf:subsubsec:realisation}.

\begin{lemma}[\AnalysisTag{ANA}\enspace The lattice projection]\label{p3:gf:lem:weilfix}
Let $V$ be a space of rank $N$ in frame coordinates (\cref{p3:gf:subsubsec:realisation}; for instance $V=I_n$, or $W=\Hom(V_1,V_2)$ with $N=n_1n_2$), and
$L=\Ohat^N$. For $f\in\Sm(V)$ let $Pf=\int_L\mathsf H(y)f\,dy$ (Haar probability measure on $L$). Then $(Pf)(u)=f(u_\infty,0)\,\vac_f(u_f)$ for all
$u=(u_\infty,u_f)$. In particular $P$ is the projection onto the vectors fixed by all $\mathsf H(y)$, $y\in L$, these are exactly the vectors
$f_\infty\otimes\vac_f$ ($f_\infty$ in the archimedean model), and the only ones among the finite data (\cref{p3:subsec:weilrep}) are the multiples of
$\phi^0_f=\vac_f$.
\end{lemma}

\begin{proof}
Only the finite part of the model enters, and it is the same for every space of rank $N$ in frame coordinates (finite form $\sum_i\bar u_iu_i$,
lattice $\Ohat^N$, \cref{p3:def:space}); we write the proof for $V=I_n$, $N=n$.
By (H1), $y\mapsto\mathsf H(y)$ is a continuous representation of the compact group $L$, so $P$ is a bounded idempotent onto the fixed vectors.
Both sides of the formula are continuous linear in $f$ for fixed $u$ (point evaluations are continuous, \cref{p3:gf:lem:model}(a)), so by
\cref{p3:gf:lem:sum}(a) it suffices to take $f=f_\infty\otimes f_f$, on which $P=1\otimes P_f$ with $P_f$ the same integral in the finite model. By the
proof of (H2), $\vac_f(\alpha y)=s(y)$ for $y\in L$ and $\vac_f=0$ off $\alpha L$; as $s(y)^2=\psi_0(c_\jmath\langle y,y\rangle)=1$, $\vac_f$ is the indicator of
$\alpha L$ up to signs, so \cref{p3:gf:lem:vacbasic} gives $\mu_f(\alpha L)=1$, and $y\mapsto\alpha y$ carries the Haar probability measure of $L$ to
$\mu_f$ restricted to $\alpha L$. Hence $P_f=\int\vac_f(z)\varrho(z)\,d\mu_f(z)=\varrho[\vac_f]$, and $P_ff_f=f_f(0)\vac_f$ by \cref{p3:gf:lem:schur}(b).
\end{proof}

\emph{Proof of \textup{(T1)}.} For $g\in\U(I_n)(\Af)$ (archimedean component $1$), $\omega(g^{-1})\vac=\vac_\infty\otimes\omega_f(g^{-1})\vac_f$ by
\cref{p3:gf:lem:sum}(b), so by \cref{p3:gf:lem:weilfix}, $P\omega(g^{-1})\vac=(\omega_f(g^{-1})\vac_f)(0)\,\vac$. By \cref{p3:gf:prop:weilop}(e) for $g^{-1}$
(\cref{p3:gf:prop:realisation}(b) for the finite factor), $(\omega_f(g^{-1})\vac_f)(0)=\overline{\Delta_f(g^{-1})}^{\,-1}=\Delta_f(g)^{-1}$, since
$\Delta_f(g^{-1})=\overline{\Delta_f(g)}$. So $P\omega(g^{-1})\phi^0_f=\Delta_f(g)^{-1}\phi^0_f$. Next, $|\upsilon|=1$ and, for $u\in\GL_n(\Af)$ with
$uL\subset L$, $|\det u|^{-1}=[L:uL]$; so $|\Delta_f(g)|^2=[L:L\cap g^{-1}L]$. (The value of $\Delta_f$ does not depend on the choice of $u$: two choices
differ by $\GL_n(\Ohat)$, whose determinants are unit ideles, on which $\upsilon|\cdot|^{-1/2}$ is $1$ by \cref{p3:def:weildata}(c)(ii).)

\emph{Integrality of $\upsilon|\cdot|^{-1/2}$.} Let $t$ be a finite idele (archimedean components $1$) which is a unit at every place above the
prime $\ell$, let $h$ be the class number of $E$, and write the ideal of $t^h$ as $(a)$, $a\in E^\times$; then $t^h=a_fw$ with $a_f$ the finite part of
$a$ and $w\in\Ohat^\times$. As $\upsilon$ is trivial on $E^\times$, on $w$ and (by (ii)) equal to $\prod_\tau a_\tau/|a_\tau|$ on the archimedean part of $a$,
$\upsilon(t)^h=\upsilon(a_f)=\prod_{\tau\in\Phi}|\tau a|/\tau(a)$; by the product formula $|t|^{-h/2}=|a_f|^{-1/2}=\prod_{\tau\in\Phi}|\tau a|$. Hence
$\bigl(\upsilon(t)|t|^{-1/2}\bigr)^h=\prod_{\tau\in\Phi}|\tau a|^2/\tau(a)=\prod_{\tau\in\Phi}\tau(\bar a)$ ($E$ is CM). The ideal $(\bar a)$ is prime to $\ell$, so for any
field embedding of $\overline\Q$ into $\C_\ell$ each $\tau(\bar a)$ is an $\ell$-adic unit; so $\upsilon(t)|t|^{-1/2}$, an $h$-th root of an $\ell$-adic unit, is an
$\ell$-adic unit. This is the last claim of (T1).

\emph{The Levi law of the zero term.} (T2) is the norm-one case of the following statement, which is also what the global splitting
(\cref{p3:gf:lem:globalsplit}, Part~III, Step~5) and Part~VI use for Levi elements of arbitrary determinant (Part~IV uses only (T2)).

\begin{lemma}[\NumberTag{LIN}\enspace Levi law of the zero term]\label{p3:gf:lem:levilaw}
Let $W=(J,x)$ be a space of rank $N$ and $W_0=(J_0,x_0)$ a space of rank $N_0$ (\cref{p3:def:space}; for instance $W=\Hom(V,V')$
in frame coordinates, \cref{p3:gf:subsubsec:realisation}, or an orthogonal sum of such), and let $k,\ell\in M_{N\times p}(E)$, $i\in M_{N\times N_0}(E)$
with $N=N_0+2p$, $k^{\mathsf H}Jk=0$, $\ell^{\mathsf H}J\ell=0$, $\ell^{\mathsf H}Jk=1_p$, $i^{\mathsf H}Ji=J_0$, $i^{\mathsf H}Jk=0$, $i^{\mathsf H}J\ell=0$ (a Witt splitting
$W=P\oplus W_0\oplus P^\vee$ over $E$, $P=kE^p$, $P^\vee=\ell E^p$, $W_0$ embedded by $i$). In the model coordinates put $k_\Ah=x^{-1}k$ and $\iota=x^{-1}ix_0$. The
\emph{zero term along $P$} is the linear map $Z_P\colon\Sm(W)\to\Sm(W_0)$ with
\[
\theta_{W_0}\bigl(\varrho_0(y)Z_Pf\bigr)=\int_{\Ah_E^p/E^p}\theta_W\bigl(\varrho(\iota y+k_\Ah b)f\bigr)\,db\qquad(y\in W_0(\Ah)),
\]
$db$ the Haar probability measure, $\varrho,\varrho_0$ the Heisenberg representations and $\theta_W,\theta_{W_0}$ the theta functionals of $W$, $W_0$ (for
$N_0=0$: $\Sm(W_0)=\C$ and $Z_Pf=\int\theta_W(\varrho(k_\Ah b)f)\,db$). Let $g\in G_W(\Ah)$ preserve $P(\Ah)$, $g\,k_\Ah=k_\Ah\,a$ with $a\in\GL_p(\Ah_E)$, and let
$g_0\in G_{W_0}(\Ah)$ be the induced action on $P^\perp/P\cong W_0$ (in coordinates, $\iota\,g_0\,y\equiv g\,\iota y$ modulo $P(\Ah)$). Put $d=\det a=\det(g|_P)$. Then
\[
Z_P\bigl(\omega_W(g)f\bigr)=\upsilon(d)^{-1}\,|d|_{\Ah_E}^{1/2}\;\omega_{W_0}(g_0)\,Z_Pf\qquad(f\in\Sm(W)),
\]
$|\cdot|_{\Ah_E}$ the idele norm of $E$ (the module of multiplication on $\Ah_E$) and $\omega_W$, $\omega_{W_0}$ the representations of \cref{p3:def:weilrep}(a)
(no characters $a,b$). The exponent $+\frac12$ belongs to the determinant on $P$, the subspace whose translations the zero term absorbs (equivalently $-\frac12$
for the determinant on $P^\vee$). Special cases: (T2) is the case $d\bar d=1$ (then $|d|_{\Ah_E}^2=|d\bar d|_{\Ah_E}=1$, as conjugation preserves the module), with $W_0$ a space as here, which
(T2) presupposes when it writes $\omega_{W_0}$;
(R$1'$) of Part~III is the case $N_0=0$, $g=m(a)$.
\end{lemma}

\providecommand{\Sm}{\mathcal S}
\providecommand{\vac}{e}

\emph{Proof of \cref{p3:gf:lem:levilaw}, together with the existence and uniqueness of $Z_P$.}
\emph{Idea.} A group element $K$ carries the splitting to the standard splitting of the orthogonal sum $H_p\oplus W_0$, where $H_p$ is a hyperbolic space whose
two isotropic halves are orthonormal at the infinite places and unimodular at the finite places. There every map with the covariance of a zero term
is $\lambda\otimes1$ for a linear form $\lambda$ on $\Sm(H_p)$ invariant under the half $P_H$, and one Gaussian--lattice computation shows that such
$\lambda$ are unique up to a scalar (step~(1) of the plan). This gives the existence of $Z_P$, and $Z_P\circ\omega_W(g)=\chi(g)\,\omega_{W_0}(g_0)\circ Z_P$ for
a character $\chi$ of the stabiliser of $P$. On the Levi factor $\chi$ is computed on $H_p$ by a Plancherel identity for ``slices'': its modulus from
unitarity, its phase from the vacuum coefficient $\overline{\Delta}^{\,-1}$ (step~(3)); on the unipotent radical $\chi=1$ by a commutator (step~(2)).
Everything takes place in the models of \cref{p3:gf:subsec:construction}: $\omega_V$ denotes the Weil operator of the multiplier action $(G,\Delta)$ of
\cref{p3:gf:subsubsec:realisation}, which has cocycle $1$ (\cref{p3:gf:loc:cocycle}(C)), so \cref{p3:gf:prop:weilop}(c)--(e) apply to every space. This is the
$\omega_V$ of \cref{p3:def:weilrep}(a) by the first two assertions of \cref{p3:gf:lem:globalsplit} (proved in \cref{p3:gf:lem:globalsplit} without this lemma and without (B2));
the proof below uses neither (B2) nor \cref{p3:gf:prop:realisation}.

\emph{Conventions.} For a space $V=(J_V,x_V)$ of rank $n$ with signs $\varepsilon_V$ let $D_V$ be the matrix of its form in model coordinates: $\diag(\varepsilon_V)$ at
the infinite places, $1$ at the finite places, so $D_V=x_V^{\mathsf H}J_Vx_V$ (\cref{p3:def:space}) and $h_V(u,u')=u^{\mathsf H}D_Vu'$ is the form $h_\varepsilon$ of
\cref{p3:gf:subsubsec:realisation}; $G_V$ is the group of adelic matrices preserving $D_V$, and $\beta_V(u,u')=\psi_E(\frac12\jmath\,h_V(u',u))$. We write
$\vac$, $\varrho$, $\omega$, $\mu$ for $W$, a subscript $0$ for $W_0$, and $D=D_W$, $D_0=D_{W_0}$. Put $\ell_\Ah=x^{-1}\ell$, $P(\Ah)=k_\Ah\Ah_E^p$. From the six Gram
relations and $D=x^{\mathsf H}Jx$: for $a,b\in\Ah_E^p$ and $y,y'\in\Ah_E^{N_0}$,
\begin{equation}\label{p3:gf:ll:eq:gram}
\begin{gathered}
h(\ell_\Ah a,k_\Ah b)=a^{\mathsf H}b,\qquad h(k_\Ah b,k_\Ah b')=h(\ell_\Ah a,\ell_\Ah a')=0,\\
h(\iota y,\iota y')=y^{\mathsf H}D_0y'=h_0(y,y'),\qquad h(\iota y,k_\Ah b)=h(\iota y,\ell_\Ah a)=0
\end{gathered}
\end{equation}
($\iota=x^{-1}ix_0$ and $x_0^{\mathsf H}J_0x_0=D_0$). Hence $\beta(\iota y,\iota y')=\beta_0(y,y')$, and $\beta$ is $1$ on pairs from $P(\Ah)$ and on pairs from
$\iota\Ah_E^{N_0}\times P(\Ah)$ (either order); so, by $\varrho(u)\varrho(u')=\beta(u,u')\varrho(u+u')$, $\varrho(k_\Ah b)\varrho(\iota y)=\varrho(\iota y)\varrho(k_\Ah b)=\varrho(\iota y+k_\Ah b)$.
$\psi_E=\psiA\circ\mathrm{Tr}_{E/\Ep}$ satisfies $\psi_E(\bar z)=\psi_E(z)$, and $\psi_E(\jmath r)=1$ when $\bar r=r$ (then $\mathrm{Tr}(\jmath r)=0$). For
$t\in\GL_p(\Ah_E)$, $\int F(t^{\mathsf H}a)\,da=|\det t|_{\Ah_E}^{-1}\int F(a)\,da$ for every Haar measure $da$ on $\Ah_E^p$ and integrable $F$ (the module of an $\Ah_E$-linear
automorphism is $|\det|_{\Ah_E}$: at each place elementary matrices have module $1$ and a diagonal matrix multiplies the module coordinatewise; almost all
components lie in $\GL_p(\cO_w)$, of module $1$), and $|\det t^{\mathsf H}|_{\Ah_E}=|\overline{\det t}|_{\Ah_E}=|\det t|_{\Ah_E}$.

\emph{Step 1: the hyperbolic space.} Let $J_H=\bigl(\begin{smallmatrix}0&1_p\\1_p&0\end{smallmatrix}\bigr)$ and let $x_H\in\GL_{2p}(\Ah_E)$ be
$\frac1{\sqrt2}\bigl(\begin{smallmatrix}1_p&-1_p\\1_p&1_p\end{smallmatrix}\bigr)$ at every infinite place and
$\bigl(\begin{smallmatrix}1_p&-\nu1_p\\c_\jmath1_p&\nu\bar c_\jmath1_p\end{smallmatrix}\bigr)$ at the finite places, with $\nu\in\Ohat^\times$, $\nu\bar\nu=-1$, as in the
definition of the diagonal spaces after \cref{p3:def:space}, and $c_\jmath=(1-\jmath^{-1})/2\in\cO_E$ (\cref{p3:def:weildata}(a)), so $c_\jmath+\bar c_\jmath=1$.
Then $x_H^{\mathsf H}J_Hx_H=\diag(1_p,-1_p)$ at the infinite places and $=1$ at the finite places (using $c_\jmath+\bar c_\jmath=1$, $\nu\bar\nu=-1$), and
$x_{H,f}^{-1}=\bigl(\begin{smallmatrix}\bar c_\jmath1_p&1_p\\\bar\nu c_\jmath1_p&-\bar\nu1_p\end{smallmatrix}\bigr)$, so $x_{H,f}\in\GL_{2p}(\Ohat)$. Thus $H=H_p=(J_H,x_H)$ is a space of
rank $2p$ with signs $(1,\dots,1,-1,\dots,-1)$ (the frame is that of the formalisation). For $a,b\in\Ah_E^p$ write $[a,b]=x_H^{-1}\binom ab\in\mathcal W_H=\Ah_E^{2p}$.
Since $x_{H,\tau}^{-1}$ is unitary and $x_{H,f}^{-1}\in\GL_{2p}(\Ohat)$, and since $x_H^{-\mathsf H}D_Hx_H^{-1}=J_H$:
\begin{gather}
h_H([a,b],[a',b'])=a^{\mathsf H}b'+b^{\mathsf H}a',\qquad \beta_H([a,b],[a',b'])=\psi_E\bigl(\tfrac12\jmath(a'^{\mathsf H}b+b'^{\mathsf H}a)\bigr),\label{p3:gf:ll:eq:hypbeta}\\
\vac_H([a,b])=\prod_{\tau\in\Phi}e^{-\pi s_\tau(|a_\tau|^2+|b_\tau|^2)}\cdot\psi_{E,f}\bigl(-\tfrac14(a^{\mathsf H}b+b^{\mathsf H}a)\bigr)\,\mathbf 1_{\alpha\Ohat^p}(a_f)\mathbf 1_{\alpha\Ohat^p}(b_f),
\qquad s_\tau=\Im\tau(\jmath)>0,\label{p3:gf:ll:eq:hypvac}
\end{gather}
from the formula for $\vac$ in \cref{p3:gf:subsubsec:realisation} ($|[a,b]_\tau|^2=|a_\tau|^2+|b_\tau|^2$; $[a,b]_f\in\alpha\Ohat^{2p}$ iff $a_f,b_f\in\alpha\Ohat^p$; $u_f^{\mathsf H}u_f=h_H(u,u)$ at
the finite places). Let $da$, $db$ be the Haar measures on $\Ah_E^p$ that are Lebesgue measure on $(\C^p)^\Phi$ and give $\Ohat^p$ mass $1$; the image of
$da\,db$ under $(a,b)\mapsto[a,b]$ is a Haar measure, so $\mu_H=c_H\cdot(\text{that image})$ with a constant $c_H>0$. Put $P_H=\{[0,b]\}$ and
\[
\varphi(a)=\prod_{\tau\in\Phi}e^{-2\pi s_\tau|a_\tau|^2}\cdot\mathbf 1_{\alpha\Ohat^p}(a_f),\qquad 0\le\varphi\le\varphi(0)=1,\quad\varphi\in L^1(da).
\]
\emph{The kernel.} For $a,a_0\in\Ah_E^p$,
\begin{equation}\label{p3:gf:ll:eq:kernel}
\int_{\Ah_E^p}\psi_E\bigl(\tfrac12\jmath\,b^{\mathsf H}(a+a_0)\bigr)\,\vac_H([a-a_0,b])\,db=\kappa\,\varphi(a)\,\varphi(a_0),\qquad \kappa=\prod_\tau s_\tau^{-p}\cdot\mathrm{vol}(\alpha\Ohat^p)>0 .
\end{equation}
The integral is the product of its factors at the infinite places and at the finite places. At $\tau$, with $c=(a+a_0)_\tau$ and $\psi_{E,\tau}(z)=e^{-2\pi i(z+\bar z)}$
(\cref{p3:gf:lem:duality}, proof), $\psi_{E,\tau}(\frac12\jmath b^{\mathsf H}c)=e^{2\pi is_\tau\Im(b^{\mathsf H}c)}$ is the character $b\mapsto e^{2\pi i\langle b,\xi\rangle}$ of $\C^p=\R^{2p}$ with
$|\xi|=s_\tau|c|$, and the Fourier transform of $e^{-\pi s|b|^2}$ on $\R^{2p}$ gives $s_\tau^{-p}e^{-\pi s_\tau|c|^2}$; times $e^{-\pi s_\tau|a-a_0|^2}$ this is
$s_\tau^{-p}e^{-2\pi s_\tau(|a|^2+|a_0|^2)}$ (parallelogram law). At the finite places, $\psi_{E,f}(-\frac14((a-a_0)^{\mathsf H}b+b^{\mathsf H}(a-a_0)))=\psi_{E,f}(-\frac12b^{\mathsf H}(a-a_0))$
($\psi_E(\bar z)=\psi_E(z)$), so the integrand is $\mathbf 1_{\alpha\Ohat^p}(a-a_0)\,\mathbf 1_{\alpha\Ohat^p}(b)\,\psi_{E,f}(b^{\mathsf H}\jmath r)$ with
$\jmath r=\frac12\jmath(a+a_0)-\frac12(a-a_0)$, i.e.\ $r=a_0+c_\jmath(a-a_0)$ ($\jmath c_\jmath=\frac12(\jmath-1)$). For $b=\alpha\beta$, $\beta\in\Ohat^p$, and $r=\alpha u$:
$\psi_{E,f}(b^{\mathsf H}\jmath r)=\prod_i\psi_0(\bar\beta_iu_i)$ with $\psi_0(z)=\psiA_f(\jmath\alpha\bar\alpha z)$, a character of $\beta\in\Ohat^p$ which is trivial iff $u\in\Ohat^p$
(\cref{p3:gf:loc:psi0}(c)). So the finite factor is $\mathrm{vol}(\alpha\Ohat^p)\,\mathbf 1_{\alpha\Ohat^p}(a-a_0)\mathbf 1_{\alpha\Ohat^p}(a_0+c_\jmath(a-a_0))=\mathrm{vol}(\alpha\Ohat^p)\,\mathbf 1_{\alpha\Ohat^p}(a)\mathbf 1_{\alpha\Ohat^p}(a_0)$
($c_\jmath$ is integral).

\begin{lemma}[\NumberTag{LIN}\enspace Invariant forms on the hyperbolic space]\label{p3:gf:ll:lem:hyp}
Call a bounded linear form $\lambda$ on $\Sm(H)$ \emph{$P_H$-invariant} if $\lambda\circ\varrho_H([0,b])=\lambda$ for all $b\in\Ah_E^p$.
\begin{enumerate}[label=(\alph*)]
\item $\lambda_0(w)=\int w([a,b])\,\psi_E(\frac12\jmath\,b^{\mathsf H}a)\,\varphi(a)\,d\mu_H$ is a $P_H$-invariant form, $|\lambda_0(w)|\le\|w\|$, and $\lambda_0(\vac_H)>0$.
\item Every $P_H$-invariant $\lambda$ satisfies $\lambda(\varrho_H([a,b])\vac_H)=\lambda(\vac_H)\,\psi_E(\frac12\jmath\,b^{\mathsf H}a)\,\varphi(a)$ for all $a,b$; hence
 $\lambda=\bigl(\lambda(\vac_H)/\lambda_0(\vac_H)\bigr)\lambda_0$.
\item For $t\in\GL_p(\Ah_E)$ let $g_t\in G_H$ be $[a,b]\mapsto[t^{-\mathsf H}a,tb]$ (the matrix $x_H^{-1}\diag(t^{-\mathsf H},t)x_H$). Then
 $\lambda_0\circ\omega_H(g_t)=\upsilon(\det t)^{-1}\,|\det t|_{\Ah_E}^{1/2}\,\lambda_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Boundedness: the weight has modulus $\le1$. Invariance: by $(\varrho(u)w)(y)=\beta(u,y)w(y-u)$ (\cref{p3:gf:def:model}), the substitution $y\mapsto y+[0,b']$,
$\beta(u,y+u)=\beta(u,y)$ and \eqref{p3:gf:ll:eq:hypbeta}, $\lambda_0(\varrho_H([0,b'])w)=\int w([a,b])\,\psi_E(\frac12\jmath(a^{\mathsf H}b'+b'^{\mathsf H}a))\,\psi_E(\frac12\jmath b^{\mathsf H}a)\varphi(a)\,d\mu_H$,
and $a^{\mathsf H}b'+b'^{\mathsf H}a$ is fixed by conjugation, so the extra factor is $1$. By \eqref{p3:gf:ll:eq:kernel} at $a_0=0$,
$\lambda_0(\vac_H)=c_H\int\varphi(a)\,\kappa\varphi(a)\,da>0$.
(b) Put $\tau(a)=\lambda(\varrho_H([a,0])\vac_H)$; $|\tau|\le\|\lambda\|\,\|\vac_H\|$. As $\varrho([0,b])\varrho([a,0])=\beta_H([0,b],[a,0])\varrho([a,b])$ and
$\beta_H([0,b],[a,0])^{-1}=\psi_E(\frac12\jmath b^{\mathsf H}a)$, invariance gives $\lambda(\varrho_H([a,b])\vac_H)=\psi_E(\frac12\jmath b^{\mathsf H}a)\tau(a)$. Apply \cref{p3:gf:lem:schur}(a) to
$\lambda$ and the vector $\varrho_H([a_0,0])\vac_H$, whose coefficient function is $y\mapsto\beta_H([a_0,0],y)\vac_H(y-[a_0,0])$; with $\beta_H([a_0,0],[a,b])=\psi_E(\frac12\jmath b^{\mathsf H}a_0)$
and Fubini ($\vac_H$ integrable, $\tau$ bounded), \eqref{p3:gf:ll:eq:kernel} gives
\[
\tau(a_0)=c_H\iint\psi_E\bigl(\tfrac12\jmath b^{\mathsf H}(a+a_0)\bigr)\vac_H([a-a_0,b])\,\tau(a)\,db\,da=c_H\kappa\,\varphi(a_0)\int\varphi(a)\tau(a)\,da .
\]
So $\tau=\tau(0)\varphi$ ($\varphi(0)=1$), which is the formula. By \cref{p3:gf:lem:schur}(a), $\lambda$ is determined by the values $\lambda(\varrho_H(y)\vac_H)$, which the
formula expresses through $\lambda(\vac_H)$; applied to $\lambda-(\lambda(\vac_H)/\lambda_0(\vac_H))\lambda_0$ this gives the last claim.
(c) $g_t$ preserves $h_H$ by \eqref{p3:gf:ll:eq:hypbeta}, so $g_t\in G_H$. The form $\lambda_0\circ\omega_H(g_t)$ is bounded and $P_H$-invariant, since
$\omega_H(g_t)\varrho_H([0,b])=\varrho_H([0,tb])\omega_H(g_t)$ (\cref{p3:gf:prop:weilop}(a)); by (b) it equals $\chi\lambda_0$ for a $\chi=\chi(t)\in\C$. For $w\in\Sm(H)$ let
$w^\flat(a)=\lambda_0(\varrho_H([a,0])w)$, a continuous function on $\Ah_E^p$ (the \emph{slices}). By \cref{p3:gf:lem:schur}(a), $w^\flat(a)=\int w(y)\lambda_0(\varrho_H([a,0])\varrho_H(y)\vac_H)\,d\mu_H(y)$,
and for $y=[a',b']$, $\varrho_H([a,0])\varrho_H(y)$ is a phase times $\varrho_H([a+a',b'])$, so by (b) the integrand is bounded by $\lambda_0(\vac_H)|w(y)|\varphi(a+a')$. Hence
$\sup|w^\flat|\le\lambda_0(\vac_H)\|w\|$ and $\int|w^\flat|\,da\le\lambda_0(\vac_H)\|\varphi\|_{L^1}\|w\|$, so $B(w,w')=\int\overline{w^\flat(a)}\,w'^\flat(a)\,da$ is a bounded
sesquilinear form on $\Sm(H)$. It is invariant under $\varrho_H(y)$, $y=[a',b']$: $\varrho_H([a,0])\varrho_H(y)=\zeta\,\varrho_H([0,b'])\varrho_H([a+a',0])$ with $|\zeta|=1$ depending only on
$a,y$, so $(\varrho_H(y)w)^\flat(a)=\zeta\,w^\flat(a+a')$ by invariance, and the phases cancel in $B$. By \cref{p3:gf:lem:schur}(d), $B=B(\vac_H,\vac_H)\langle\ ,\ \rangle$, where by
(b) $\vac_H^\flat=\lambda_0(\vac_H)\varphi$ and $B(\vac_H,\vac_H)=\lambda_0(\vac_H)^2\int\varphi^2\,da>0$. Next, $\varrho_H([a,0])\omega_H(g_t)=\omega_H(g_t)\varrho_H(g_t^{-1}[a,0])$ and
$g_t^{-1}[a,0]=[t^{\mathsf H}a,0]$, so $(\omega_H(g_t)w)^\flat(a)=\chi\,w^\flat(t^{\mathsf H}a)$. Now compare two values of $B$, using that $\omega_H(g_t)$ preserves $\langle\ ,\ \rangle$ and
$\langle\vac_H,\omega_H(g_t)\vac_H\rangle=(\omega_H(g_t)\vac_H)(0)=\overline{\Delta_H(g_t)}^{\,-1}$ (\cref{p3:gf:prop:weilop}(c),(e), \cref{p3:gf:lem:model}(e)):
\begin{gather*}
|\chi|^2|\det t|_{\Ah_E}^{-1}B(\vac_H,\vac_H)=B(\omega_H(g_t)\vac_H,\omega_H(g_t)\vac_H)=B(\vac_H,\vac_H),\\
\chi\,\lambda_0(\vac_H)^2\int\varphi(a)\varphi(t^{\mathsf H}a)\,da=B(\vac_H,\omega_H(g_t)\vac_H)=\frac{B(\vac_H,\vac_H)}{\overline{\Delta_H(g_t)}} .
\end{gather*}
The integral is $>0$ ($\varphi\ge0$, and both factors are positive on a neighbourhood of $0$). Hence $|\chi|=|\det t|^{1/2}$ and $\chi\,\overline{\Delta_H(g_t)}>0$.
\emph{The phase of $\Delta_H(g_t)$.} We show $\Delta_H(g_t)\upsilon(\det t)>0$. Write $d=\det t=d_\infty d_f$ (archimedean and finite parts). At $\tau$ the matrix of $g_t$ is
$x_{H,\tau}^{-1}\diag(t^{-\mathsf H},t)x_{H,\tau}=\frac12\bigl(\begin{smallmatrix}t^{-\mathsf H}+t&t-t^{-\mathsf H}\\t-t^{-\mathsf H}&t^{-\mathsf H}+t\end{smallmatrix}\bigr)$ ($t=t_\tau$), whose block on the
coordinates of sign $-1$ is $d_\tau(g_t)=\frac12(t^{-\mathsf H}+t)=t^{-\mathsf H}\cdot\frac12(1+t^{\mathsf H}t)$; so $\overline{\det d_\tau(g_t)}=d_\tau^{-1}r_\tau$ with
$r_\tau=\det\frac12(1+t^{\mathsf H}t)>0$. By \cref{p3:def:weildata}(c)(ii), $\upsilon(d_\infty)=\prod_\tau d_\tau/|d_\tau|$. At the finite places, with $A=\Ohat^p$ and
$x_{H,f}\in\GL_{2p}(\Ohat)$, $\Ohat^{2p}\cap g_t^{-1}\Ohat^{2p}=x_{H,f}^{-1}\bigl((A\cap t^{\mathsf H}A)\oplus(A\cap t^{-1}A)\bigr)$; choose $v_1,v_2\in\GL_p(\Af)$ with $v_1A=A\cap t^{\mathsf H}A$,
$v_2A=A\cap t^{-1}A$, so $u=x_{H,f}^{-1}\diag(v_1,v_2)$ is admissible in the definition of $\Delta_f$ and $\Delta_f(g_t)=\upsilon(\det v_1\det v_2)|\det v_1\det v_2|^{-1/2}$
($\det x_{H,f}$ is a unit). For a lattice $M=vA$ let $\mathrm d(M)=\det v\cdot\Ohat^\times$ and $M^*=\{y:y^{\mathsf H}M\subset\Ohat\}=v^{-\mathsf H}A$; then
$(M\cap M')^*=M^*+M'^*$ and $\mathrm d(M\cap M')\mathrm d(M+M')=\mathrm d(M)\mathrm d(M')$ (elementary divisors; as in Step~1 of the part of (T3) proved below; $(vA)^*=v^{-\mathsf H}A$ because $A=\Ohat^p$ is self-dual for $(y,m)\mapsto y^{\mathsf H}m$). So
$v_1^{-\mathsf H}A=(A\cap t^{\mathsf H}A)^*=A+t^{-1}A$, and $\det v_2\cdot\overline{\det v_1}^{\,-1}\equiv\det t_f^{-1}$ modulo $\Ohat^\times$. As $\upsilon$ is trivial on $\Ohat^\times$ and
$\upsilon(\bar z)=\upsilon(z)^{-1}$ (\cref{p3:def:weildata}(c)), $\upsilon(\det v_1\det v_2\,d_f)=\upsilon(\det v_1\,\overline{\det v_1})=1$. Altogether
$\Delta_H(g_t)\upsilon(d)=\prod_\tau(r_\tau/|d_\tau|)\cdot|\det v_1\det v_2|^{-1/2}>0$.
\emph{Conclusion.} With $\rho=\Delta_H(g_t)\upsilon(d)>0$ and $|\upsilon|=1$, $\overline{\Delta_H(g_t)}=\rho\,\upsilon(d)$, so $\chi\upsilon(d)>0$ and $\chi=|\chi|\,\upsilon(d)^{-1}=\upsilon(d)^{-1}|d|_{\Ah_E}^{1/2}$.
\end{proof}

\emph{Step 2: an adapted element.} Let $W'=H\oplus W_0=(\diag(J_H,J_0),\diag(x_H,x_0))$, a space of rank $N$ with signs $\varepsilon'=(\varepsilon_H,\varepsilon_{W_0})$. Its datum is the
orthogonal sum of those of $H$ and $W_0$ ($h_{W'}=h_H\oplus h_0$, and $\vac'=\vac_H\otimes\vac_0$ by the formula for $\vac$), so \cref{p3:gf:lem:sum} applies:
$\Sm(W')\supset\Sm(H)\otimes\Sm(W_0)$ densely, $\varrho'(z_1,z_2)=\varrho_H(z_1)\otimes\varrho_0(z_2)$. For a block matrix $g'=\diag(g_1,g_0)$ with $g_1\in G_H$, $g_0\in G_{W_0}$,
$\Delta_{W'}(g')=\Delta_H(g_1)\Delta_{W_0}(g_0)$ (the blocks $d_\tau$ are block diagonal, and $u=\diag(u_1,u_0)$ is admissible in $\Delta_f$), so
$\omega'(g')(w\otimes v)=\omega_H(g_1)w\otimes\omega_0(g_0)v$ (\cref{p3:gf:lem:sum}(b), factorwise action). Let
\[
M=\bigl((\ell_\Ah,k_\Ah)\,x_H,\ \iota\bigr)=x^{-1}(\ell,k,i)\diag(x_H,x_0)\in\GL_N(\Ah_E),\qquad M([a,b],y)=\ell_\Ah a+k_\Ah b+\iota y .
\]
By the Gram relations $(\ell,k,i)^{\mathsf H}J(\ell,k,i)=\diag(J_H,J_0)$, so $M^{\mathsf H}DM=D_{W'}$. In particular $\diag(\varepsilon)$ and $\diag(\varepsilon')$ are congruent, so
(Sylvester's law of inertia) there is a permutation matrix $\sigma$ with $\sigma^{-1}\diag(\varepsilon)\sigma=\diag(\varepsilon')$; then $\sigma^{\mathsf H}D\sigma=D_{W'}$ at every place, and
$K=M\sigma^{-1}$ satisfies $K^{\mathsf H}DK=D$, i.e.\ $K\in G_W$. The coordinate permutation $\sigma\colon\mathcal W_{W'}\to\mathcal W_W$ satisfies $\vac\circ\sigma=\vac'$ and
$\beta(\sigma z,\sigma z')=\beta'(z,z')$, so by \cref{p3:gf:lem:transport} (linear case) $\sigma^*v=v\circ\sigma$ is an isometric bijection $\Sm(W)\to\Sm(W')$ with
$\sigma^*\varrho(\sigma z)=\varrho'(z)\sigma^*$ and $\mu\circ\sigma=\mu'$. Put
\[
\Phi=\omega_W(K)\circ(\sigma^*)^{-1}\colon\Sm(W')\to\Sm(W),
\]
a bounded bijection with bounded inverse $\sigma^*\omega_W(K^{-1})$. (i) $\Phi\varrho'(z)=\varrho(Mz)\Phi$ (transport and \cref{p3:gf:prop:weilop}(a)); in particular
$\Phi\varrho'([0,b],0)=\varrho(k_\Ah b)\Phi$ and $\Phi\varrho'(0,y)=\varrho(\iota y)\Phi$. (ii) For $g'\in G_{W'}$, $\Phi\,\omega'(g')=\omega_W(Mg'M^{-1})\,\Phi$. Indeed $h=\sigma g'\sigma^{-1}$ lies in
$G_W$ and $\Delta_W(h)=\Delta_{W'}(g')$ ($\sigma$ maps the coordinates of sign $-1$ onto those of sign $-1$, so $d_\tau(h)$ is conjugate to $d_\tau(g')$ by a permutation
matrix; $\sigma\in\GL_N(\Ohat)$, so $\sigma u\sigma^{-1}$ is admissible for $h$ if $u$ is for $g'$); by \cref{p3:gf:prop:weilop}(d), the substitution $y=\sigma z$ and $\sigma^*\vac=\vac'$,
$\sigma^*\omega_W(h)v=\Delta_W(h)\int v(h^{-1}\sigma z)\varrho'(z)\vac'\,dz=\omega'(g')\sigma^*v$; and $\omega_W(K)\omega_W(h)\omega_W(K)^{-1}=\omega_W(KhK^{-1})=\omega_W(Mg'M^{-1})$.
\emph{Edge cases.} For $N_0=0$ read $\Sm(W_0)=\C$, $\varrho_0=1$, $\omega_0=1$, $\theta_{W_0}=\mathrm{id}$, as in the statement; then \cref{p3:gf:lem:schur}(c) and
\cref{p3:gf:prop:theta}(b),(c) hold trivially for $W_0$, $\Sm(W')=\Sm(H)$, and the argument below applies verbatim. For $p=0$, $H=0$: $\Sm(H)=\C$, $\lambda_0$ is a non-zero multiple of the identity,
$W'=W_0$, $M=\iota$, and $\Lambda$ and $Z^\circ$ are non-zero multiples of the identity and of $\Phi^{-1}$; \cref{p3:gf:ll:lem:hyp} is trivial, $\mathrm{St}=G_W$, every $g$ is a Levi element $m(1,g_0)$ with $d=1$, and
Step~5 is empty.

\emph{Step 3: covariant maps; existence and uniqueness of $Z_P$.} Let $\mathcal T$ be the space of bounded linear maps $T\colon\Sm(W)\to\Sm(W_0)$ with
$T\circ\varrho(k_\Ah b)=T$ and $T\circ\varrho(\iota y)=\varrho_0(y)\circ T$ for all $b\in\Ah_E^p$, $y\in\Ah_E^{N_0}$. Let
$\Lambda\colon\Sm(W')\to\Sm(W_0)$, $\Lambda F=\int F(z_1,z_2)\,\lambda_0(\varrho_H(z_1)\vac_H)\,\varrho_0(z_2)\vac_0\,d\mu'(z)$: bounded ($\|\Lambda F\|\le\|\vac_H\|\,\|\vac_0\|\,\|F\|$), and
$\Lambda(w\otimes v)=\lambda_0(w)v$ by Fubini and \cref{p3:gf:lem:schur}(a) in each factor. Put $Z^\circ=\Lambda\circ\Phi^{-1}$.
\emph{Claim: $\mathcal T=\C Z^\circ$.} $Z^\circ\in\mathcal T$: by (i), $Z^\circ\varrho(k_\Ah b)=\Lambda\varrho'([0,b],0)\Phi^{-1}$ and $Z^\circ\varrho(\iota y)=\Lambda\varrho'(0,y)\Phi^{-1}$, and on tensors
$\Lambda\varrho'([0,b],0)(w\otimes v)=\lambda_0(\varrho_H([0,b])w)v=\Lambda(w\otimes v)$, $\Lambda\varrho'(0,y)(w\otimes v)=\lambda_0(w)\varrho_0(y)v=\varrho_0(y)\Lambda(w\otimes v)$; conclude by density and
continuity. Conversely let $T\in\mathcal T$ and $T'=T\circ\Phi$. For fixed $w\in\Sm(H)$, $v\mapsto T'(w\otimes v)$ is a bounded operator on $\Sm(W_0)$ commuting with every $\varrho_0(y)$
(by (i), $T'(w\otimes\varrho_0(y)v)=T\varrho(\iota y)\Phi(w\otimes v)$), hence a scalar $\lambda_T(w)$ (\cref{p3:gf:lem:schur}(c)), with $|\lambda_T(w)|\le\|T'\|\,\|w\|\,\|\vac_0\|$
($\lambda_T(w)=(T'(w\otimes\vac_0))(0)$, \cref{p3:gf:lem:model}(a) and \cref{p3:gf:lem:sum}(a)). By (i) $\lambda_T$ is $P_H$-invariant, so $\lambda_T=c_T\lambda_0$ (\cref{p3:gf:ll:lem:hyp}(b)), $T'=c_T\Lambda$ on tensors, hence everywhere, and $T=c_TZ^\circ$.
\emph{Existence.} For $f\in\Sm(W)$ and $y\in\Ah_E^{N_0}$ the function $b\mapsto\theta_W(\varrho(\iota y+k_\Ah b)f)$ is continuous (\cref{p3:gf:lem:model}(d)) and $E^p$-periodic: for $\eta\in E^p$,
$k_\Ah\eta=x^{-1}k\eta\in\Lambda_W$, $\varrho(k_\Ah\eta)\varrho(\iota y+k_\Ah b)=\varrho(\iota y+k_\Ah(b+\eta))$ by \eqref{p3:gf:ll:eq:gram}, and $\theta_W\circ\varrho(k_\Ah\eta)=\theta_W$. So
$m_y(f)=\int_{\Ah_E^p/E^p}\theta_W(\varrho(\iota y+k_\Ah b)f)\,db$ is defined, $|m_y(f)|\le\|\theta_W\|\,\|f\|$, $m_0\circ\varrho(k_\Ah b')=m_0$ (translation invariance of $db$), and
$m_y=m_0\circ\varrho(\iota y)$. For $w\in\Sm(H)$ the form $\ell_w(v)=m_0(\Phi(w\otimes v))$ on $\Sm(W_0)$ is bounded and rationally invariant: for $\eta\in\Lambda_{W_0}=x_0^{-1}E^{N_0}$,
$\iota\eta=x^{-1}i(x_0\eta)\in\Lambda_W$, $\Phi(w\otimes\varrho_0(\eta)v)=\varrho(\iota\eta)\Phi(w\otimes v)$, and $m_0\circ\varrho(\iota\eta)=m_0$ because $\varrho(\iota\eta)$ commutes with
$\varrho(k_\Ah b)$ and $\theta_W\circ\varrho(\iota\eta)=\theta_W$. By \cref{p3:gf:prop:theta}(b), $\ell_w=c(w)\theta_{W_0}$; fixing $v_1$ with $\theta_{W_0}(v_1)=1$, $c(w)=\ell_w(v_1)$ is a
bounded linear form, $P_H$-invariant by (i) and the invariance of $m_0$, so $c=c_1\lambda_0$ (\cref{p3:gf:ll:lem:hyp}(b)). Hence for $f=\Phi(w\otimes v)$:
$m_y(f)=m_0(\Phi(w\otimes\varrho_0(y)v))=c_1\lambda_0(w)\,\theta_{W_0}(\varrho_0(y)v)=c_1\theta_{W_0}(\varrho_0(y)Z^\circ f)$. Both ends are bounded linear in $f$, and the
$\Phi(w\otimes v)$ span a dense subspace of $\Sm(W)$; so $Z_P:=c_1Z^\circ$ satisfies the defining identity of the lemma for all $f$ and $y$. It is the only linear map that does: if
$Z'$ does too, $\theta_{W_0}(\varrho_0(y)(Z_Pf-Z'f))=0$ for all $y$, so $Z_Pf=Z'f$ (\cref{p3:gf:prop:theta}(c)). Thus $Z_P$ exists, is unique, is bounded, and $Z_P\in\mathcal T$.

\emph{Step 4: the character $\chi$.} Let $\mathrm{St}$ be the group of $g\in G_W$ with $gP(\Ah)=P(\Ah)$; $g\mapsto g_0$ (the action on $P^\perp/P\cong\Ah_E^{N_0}$, so $g\iota y-\iota g_0y\in P(\Ah)$)
is a homomorphism $\mathrm{St}\to G_{W_0}$. If $Z_P=0$ there is nothing to prove; let $Z_P\ne0$. For $g\in\mathrm{St}$, $T_g=\omega_0(g_0)^{-1}Z_P\,\omega_W(g)$ lies in $\mathcal T$:
$T_g\varrho(k_\Ah b)=\omega_0(g_0)^{-1}Z_P\varrho(gk_\Ah b)\omega_W(g)=T_g$ as $gk_\Ah b\in P(\Ah)$; and $g\iota y=\iota g_0y+k_\Ah c$ for some $c$, so
$\varrho(g\iota y)=\varrho(k_\Ah c)\varrho(\iota g_0y)$ by \eqref{p3:gf:ll:eq:gram} and $T_g\varrho(\iota y)=\omega_0(g_0)^{-1}\varrho_0(g_0y)Z_P\omega_W(g)=\varrho_0(y)T_g$
(\cref{p3:gf:prop:weilop}(a) for $W_0$). By Step~3, $T_g=\chi(g)Z_P$, i.e.
\begin{equation}\label{p3:gf:ll:eq:chi}
Z_P\circ\omega_W(g)=\chi(g)\,\omega_0(g_0)\circ Z_P\qquad(g\in\mathrm{St}),
\end{equation}
and since $\omega_W$, $\omega_0$ are homomorphisms and $Z_P\ne0$, $\chi\colon\mathrm{St}\to\C^\times$ is a homomorphism.
\emph{Levi elements.} For $a\in\GL_p(\Ah_E)$ and $g_0\in G_{W_0}$ let $m(a,g_0)=M\diag(g_a,g_0)M^{-1}$, with $g_a$ as in \cref{p3:gf:ll:lem:hyp}(c): it lies in $G_W$ (as $M^{\mathsf H}DM=D_{W'}$)
and $\ell_\Ah\mapsto\ell_\Ah a^{-\mathsf H}$, $k_\Ah\mapsto k_\Ah a$, $\iota\mapsto\iota g_0$; so $m(a,g_0)\in\mathrm{St}$ with induced action $g_0$. By (ii),
$Z^\circ\omega_W(m(a,g_0))=\Lambda\,\omega'(\diag(g_a,g_0))\Phi^{-1}$, and on tensors
$\Lambda(\omega_H(g_a)w\otimes\omega_0(g_0)v)=\lambda_0(\omega_H(g_a)w)\,\omega_0(g_0)v=\upsilon(\det a)^{-1}|\det a|^{1/2}\,\omega_0(g_0)\Lambda(w\otimes v)$ by \cref{p3:gf:ll:lem:hyp}(c). By density,
$\chi(m(a,g_0))=\upsilon(\det a)^{-1}|\det a|_{\Ah_E}^{1/2}$.

\emph{Step 5: the unipotent radical; conclusion.} Let $g\in\mathrm{St}$ with $gk_\Ah=k_\Ah a$ and induced $g_0$, and $n=g\,m(a,g_0)^{-1}$. Then $nk_\Ah=k_\Ah$ and $n\iota y-\iota y\in P(\Ah)$; since
$n$ preserves $h$, \eqref{p3:gf:ll:eq:gram} gives $n\ell_\Ah a'-\ell_\Ah a'\in P(\Ah)^\perp=\iota\Ah_E^{N_0}+P(\Ah)$. So $n=n(X,Y)$, where for $X\in M_{N_0\times p}(\Ah_E)$, $Y\in M_p(\Ah_E)$ we write
$n(X,Y)$ for the matrix with $\ell_\Ah\mapsto\ell_\Ah+\iota X+k_\Ah Y$, $\iota\mapsto\iota-k_\Ah X^{\mathsf H}D_0$, $k_\Ah\mapsto k_\Ah$; the second rule and the relation $Y+Y^{\mathsf H}=-X^{\mathsf H}D_0X$ are forced by
$h(n\iota y,n\ell_\Ah a')=0$ and $h(n\ell_\Ah a',n\ell_\Ah a'')=0$ (expand with \eqref{p3:gf:ll:eq:gram}). Direct substitution gives, for such pairs,
\begin{gather*}
n(X,Y)\,n(X',Y')=n\bigl(X+X',\,Y+Y'-X^{\mathsf H}D_0X'\bigr),\\
n(X,Y)^{-1}=n(-X,Y^{\mathsf H}),\qquad m_2\,n(X,Y)\,m_2^{-1}=n(2X,4Y),
\end{gather*}
with $m_2=m(2\cdot1_p,1)$ ($\ell_\Ah\mapsto\frac12\ell_\Ah$, $k_\Ah\mapsto2k_\Ah$, $\iota\mapsto\iota$). Hence $n^2=n(2X,3Y+Y^{\mathsf H})$ and $z:=m_2nm_2^{-1}n^{-2}=n(0,Y-Y^{\mathsf H})$, so
$\chi(n)=\chi(z)^{-1}$. For every skew-Hermitian $S\in M_p(\Ah_E)$, $n(0,S)=1+k_\Ah Sk_\Ah^{\mathsf H}D$ preserves $D$ ($k_\Ah^{\mathsf H}Dk_\Ah=0$, $S+S^{\mathsf H}=0$) and lies in
$\mathrm{St}$; $S\mapsto n(0,S)$ is a homomorphism from the additive group of such $S$, and $m_2n(0,S)m_2^{-1}=n(0,4S)$. So $c(S)=\chi(n(0,S))$ satisfies $c(S)^4=c(4S)=c(S)$,
i.e.\ $c(S)^3=1$ for all $S$, and $c(S)=c(S/3)^3=1$. Thus $\chi(n)=1$, and $\chi(g)=\chi(n)\chi(m(a,g_0))=\upsilon(d)^{-1}|d|_{\Ah_E}^{1/2}$, $d=\det a$. With \eqref{p3:gf:ll:eq:chi}
this is the Levi law. \qed

\begin{remark}[Covariant maps]\label{p3:gf:rem:covariant}
In the situation of \cref{p3:gf:lem:levilaw}, the space $\mathcal T$ of bounded linear maps $T\colon\Sm(W)\to\Sm(W_0)$ with $T\circ\varrho(k_\Ah b)=T$ and
$T\circ\varrho(\iota y)=\varrho_0(y)\circ T$ for all $b\in\Ah_E^p$, $y\in\Ah_E^{N_0}$ is one-dimensional, and $Z_P\in\mathcal T$ (Step~3 of the proof: $\mathcal T=\C Z^\circ$ with
$Z^\circ\ne0$, since $\Lambda(\vac_H\otimes\vac_0)=\lambda_0(\vac_H)\vac_0\ne0$ and $\Phi$ is bijective). Hence, if $Z_P\ne0$, every such $T$ is a multiple of $Z_P$. Whether
$Z_P\ne0$ is not decided here (for $N_0=0$ it is Step~5(i) of the proof of \cref{p3:gf:lem:globalsplit}). $Z_P$ depends on the choice of $\theta_W$, $\theta_{W_0}$ only through a factor of modulus~$1$ (\cref{p3:gf:def:thetaV}).
\end{remark}

\begin{corollary}[\NumberTag{AUT}\enspace explicit form of the zero term]\label{p3:gf:cor:zeroexplicit}
In the situation of \cref{p3:gf:lem:levilaw}, let $H=H_p$ with frame $x_H$, $W'=H\oplus W_0$, the permutation matrix $\sigma$, $K=M\sigma^{-1}\in G_W$,
the form $\lambda_0$ of \cref{p3:gf:ll:lem:hyp} and $\Lambda\colon\Sm(W')\to\Sm(W_0)$ be as in Steps~1--3 of the proof (for any admissible choice of
$\nu$ and $\sigma$). Then $\vac\circ\sigma=\vac_{W'}$, $\beta(\sigma z,\sigma z')=\beta_{W'}(z,z')$, $\mu_{W'}=\mu_H\times\mu_{W_0}$, $\Lambda$ is bounded with
$\|\Lambda F\|\le\|\vac_H\|\,\|\vac_0\|\,\|F\|$ and $\Lambda(w\otimes v)=\lambda_0(w)v$, the space $\mathcal T$ of \cref{p3:gf:rem:covariant} is
$\C\,\Lambda\circ\sigma^*\circ\omega_W(K^{-1})$, and $Z_P=c_1\,\Lambda\circ\sigma^*\circ\omega_W(K^{-1})$ for a constant $c_1$.
\end{corollary}
\emph{Proof.} Steps~1--3 above.

\emph{Dependence.} The proof uses only the model and its Weil operators (\cref{p3:gf:lem:model,p3:gf:lem:schur,p3:gf:prop:weilop,p3:gf:lem:sum,p3:gf:lem:transport}),
the multiplier $\Delta$ with cocycle $1$ (\cref{p3:gf:loc:cocycle}), the theta functional (\cref{p3:gf:prop:theta}(b),(c)) and \cref{p3:gf:loc:psi0}, besides the
definitions (\cref{p3:def:space,p3:def:weildata,p3:gf:def:model}) and the formula for $\psi_{E,\tau}$ from the proof of \cref{p3:gf:lem:duality}; no open box, and no
base item directly (through the first two assertions of \cref{p3:gf:lem:globalsplit} it rests on (B1)(b),(c), proved in the discussion following \cref{p3:gf:thm:svn}). In particular, of \cref{p3:gf:lem:globalsplit} it uses only the first two assertions (to identify $\omega_V$ with the representation of
\cref{p3:def:weilrep}(a)), whose proof in \cref{p3:gf:lem:globalsplit} uses neither this lemma nor (B2); so the proof of \cref{p3:gf:lem:globalsplit} may use this lemma for the third
assertion without circularity. It does not use Stone--von Neumann (\cref{p3:gf:thm:svn}). The by-products are: existence, uniqueness and boundedness of $Z_P$ for every Witt splitting over $E$ (not only for
$\Hom(V,V')$), and the uniqueness up to a scalar of the maps with the covariance of a zero term (Step~3).
 
\emph{Part of \textup{(T3)} proved here: the formula for $\epsilon_\sigma^2$ and $|\epsilon_\sigma|=1$.} Let $g\in\U(I_n)(\Af)$ and
$\epsilon_\sigma(g)=\sigma(\Delta_f(g))/\Delta_f(g)$, as in (T3). \emph{Step 1: $\overline{\Delta_f(g)}=\upsilon(\det g)\,\Delta_f(g)$.} For a lattice $A=wL$
($w\in\GL_n(\Af)$) put $\mathrm d(A)=\det w\cdot\Ohat^\times$, a well-defined class of finite ideles modulo units. For lattices $A'\subseteq A$, $\mathrm d(A')/\mathrm d(A)$ is the
order ideal of the $\Ohat$-module $A/A'$ (elementary divisors at each finite place); since $(A+B)/B\cong A/(A\cap B)$, this gives
$\mathrm d(A\cap B)\,\mathrm d(A+B)=\mathrm d(A)\,\mathrm d(B)$. Let $A^\perp$ be the annihilator of $A$ for the pairing $(x,y)\mapsto\psiA_f(\jmath\alpha\bar\alpha\,x^{\mathsf H}y)$;
$L^\perp=L$ by \cref{p3:def:weildata}(b), $(wL)^\perp=w^{-\mathsf H}L$, and $(A\cap B)^\perp=A^\perp+B^\perp$. With $uL=M:=L\cap g^{-1}L$ and $g^{-\mathsf H}=g$:
$M^\perp=L+g^{-1}L=u^{-\mathsf H}L$. Hence $\det u\cdot\overline{\det u}^{\,-1}\equiv\det g^{-1}$ modulo $\Ohat^\times$. As $\upsilon$ is trivial on finite
units (\cref{p3:def:weildata}(c)(ii)) and $\upsilon(\bar x)=\upsilon(x)^{-1}$ ((c)(i)), $\upsilon(\det g)=\upsilon(\det u)^{-2}$. Since $|\upsilon|=1$,
$\overline{\Delta_f(g)}=\upsilon(\det u)^{-1}|\det u|^{-1/2}=\upsilon(\det u)^{-2}\Delta_f(g)=\upsilon(\det g)\Delta_f(g)$.
\emph{Step 2: $\epsilon_\sigma(g)^2=\upsilon(\det g)/\sigma(\upsilon(\det g))$.} By Step~1 and (T1), $\upsilon(\det g)\Delta_f(g)^2=|\Delta_f(g)|^2=[L:L\cap g^{-1}L]$ is a
positive integer, fixed by $\sigma$; so $\sigma(\upsilon(\det g))\sigma(\Delta_f(g))^2=\upsilon(\det g)\Delta_f(g)^2$, which is the formula.
\emph{Step 3: $|\epsilon_\sigma(g)|=1$.} Put $v=\det g$, a finite idele with $v\bar v=1$. Let $h$ be the class number of $E$, finite by
\cite[Ch.~I, Thm.~(6.3), p.~36]{Neukirch1999} (the ideal class group of a number field is finite; applied to the fractional ideal $\prod_w w^{\ord_w v_w}$ of
$E$ defined by $v$). So $v^h=a_fk$ with $a\in E^\times$, $a_f$ its finite part and $k\in\Ohat^\times$. As $\upsilon$ is trivial on $E^\times$ and on $k$, and by
(c)(ii) for the archimedean part of $a$, $\upsilon(v)^h=\upsilon(a_f)=\prod_{\tau\in\Phi}|\tau(a)|/\tau(a)$. From $v\bar v=1$, $a\bar a$ is a unit $\eta$ of $E^+$ with
$\tau(\eta)=|\tau(a)|^2>0$, so $\upsilon(v)^{2h}=\prod_{\tau\in\Phi}|\tau(a)|^2/\tau(a)^2=\prod_{\tau\in\Phi}\tau(\bar a/a)=N_{E/K}(\bar a/a)\in K$ ($\Phi$ is the set of
embeddings that are the identity on $K$, Part~II,
\S\xref{sec:data}, recalled before \cref{p3:lem:weildataexist}). So $\sigma$ fixes $\upsilon(v)^{2h}$, $|\sigma(\upsilon(v))|=1$, and by Step~2
$|\epsilon_\sigma(g)|^2=|\upsilon(v)|/|\sigma(\upsilon(v))|=1$.

\emph{Proof of the rest of \textup{(T3)}: $b$ is an idele, the operator law and the vacuum law.} The argument uses only the finite part of the model,
which is the same for every space of rank $N$ in frame coordinates (\cref{p3:def:space}); we write $V$ for such a space ($V=I_n$, $N=n$, in the
statement), $L_0=\Ohat^N$ (the lattice; the letter $L$ is kept for the semilinear map of (T3)), and use the notation of \cref{p3:lem:heisenberg} and its proof: $\psi_0(z)=\psiA_f(\jmath\alpha\bar\alpha z)$,
$s(x)=\psi_0(\tfrac12c_\jmath\langle x,x\rangle)$, $\mathsf H(x)=s(x)\varrho(\alpha x)$, $\langle x,y\rangle=x^{\mathsf H}y$. Here $\psi_{E,f}$ is the finite part of $\psi_E$, i.e.\ the
character $\psiA_f$ of $\Af(E)$ of \cref{p3:def:weildata}(b) (convention in \cref{p3:subsec:weilrep}).

\emph{Step 0: the finite factor and the vacuum expansion.} Write $\mathcal W_V=\mathcal W_\infty\times\mathcal W_f$; then $\beta_V=\beta_\infty\beta_f$ and
$\vac=\vac_\infty\otimes\vac_f$ (the Hermitian form is a sum of local terms, $\psi_E$ a product of local characters, and the formula for $\vac$ is a product). Let
$\mu_\infty,\mu_f$ be the Haar measures with $\int\vac_\infty^2d\mu_\infty=\int\vac_f^2d\mu_f=1$; $\mu_\infty\times\mu_f$ is a Haar measure with $\int\vac^2=1$, so it is $\mu_V$.
Each factor is a vacuum: \eqref{p3:gf:eq:vacid} for $\vac$ at $x=(x_\infty,0)$, $y=(y_\infty,0)$ is the archimedean identity times $\int\vac_f(z)\vac_f(-z)\,d\mu_f=1$,
and symmetrically. The group $G=G_\infty\times G_f$ acts factorwise with multipliers $\Delta_\infty(g)=\prod_\tau\overline{\det d_\tau(g)}$ and $\Delta_f$, so by
\cref{p3:gf:lem:sum}(b) its cocycle is $c_\infty c_f$; for finite $g,h$, $c_\infty(1,1)=1$ (\cref{p3:gf:prop:weilop}(b) with $\omega_\infty(1)=1$), so $c_f(g,h)=c(g,h)=1$
(\cref{p3:gf:prop:realisation}(b)). Hence for finite $g$, $\omega(g)(v_\infty\otimes v_f)=v_\infty\otimes\omega_f(g)v_f$, where $\omega_f$ is the Weil operator of the finite
datum $(\mathcal W_f,\beta_f,\mu_f,\vac_f)$ with multiplier $\Delta_f$; the finite data $\cS_f(V)$ are the span of the $\varrho_f(x)\vac_f$, equivalently (as
$\alpha$ is an idele and $s(x)\ne0$) of the $\mathsf H(x)\vac_f$, $x\in\Af^N$; and for finite $g$, $\omega_f(g)\mathsf H(x)\omega_f(g)^{-1}=\mathsf H(gx)$
(\cref{p3:gf:prop:weilop}(a), $g(\alpha x)=\alpha\,gx$, and $s(gx)=s(x)$ as $g$ is unitary for $\langle\ ,\ \rangle$). We claim: for $g\in G_f$, with $M=L_0\cap g^{-1}L_0$
and a set $R$ of representatives of $L_0/M$,
\begin{equation}\label{p3:gf:eq:vacexp}
\omega_f(g)\vac_f=\frac{\Delta_f(g)}{[L_0:M]}\sum_{u\in R}\chi_u\,\mathsf H(gu)\vac_f,\qquad
\chi_u=\begin{cases}1&\text{if }\psi_0(\bar c_\jmath\langle m,u\rangle)=1\text{ for all }m\in M,\\0&\text{otherwise,}\end{cases}
\end{equation}
where the term $\chi_u\mathsf H(gu)\vac_f$ depends only on $u+M$. Indeed, by \cref{p3:gf:prop:weilop}(d), $\omega_f(g)\vac_f=\Delta_f(g)\int\vac_f(y)\varrho_f(gy)\vac_f\,d\mu_f(y)$.
By the proof of \cref{p3:gf:lem:weilfix}, $\vac_f$ is supported on $\alpha L_0$, $\vac_f(\alpha u)=s(u)$ there, and $y=\alpha u$ carries the Haar probability measure $du$ of $L_0$
to $\mu_f$ restricted to $\alpha L_0$. As $s(gu)=s(u)$ and $g\alpha u=\alpha gu$, $\omega_f(g)\vac_f=\Delta_f(g)\int_{L_0}\mathsf H(gu)\vac_f\,du$. Now $M$ is an open subgroup of the
compact group $L_0$, so $[L_0:M]<\infty$ and $\mu(u+M)=[L_0:M]^{-1}$. For $m\in M$, $gm\in L_0$, so $\mathsf H(gm)\vac_f=\vac_f$ (H2), and by the composition rule
\eqref{p3:gf:eq:Hcomp}, $\mathsf H(gu)\mathsf H(gm)=\psi_0(\bar c_\jmath\langle gm,gu\rangle)\mathsf H(g(u+m))$ with $\langle gm,gu\rangle=\langle m,u\rangle$. Hence
$\mathsf H(g(u+m))\vac_f=\psi_0(\bar c_\jmath\langle m,u\rangle)^{-1}\mathsf H(gu)\vac_f$; $m\mapsto\psi_0(\bar c_\jmath\langle m,u\rangle)$ is a continuous character of $M$, whose
mean over $M$ is $1$ or $0$ according as it is trivial or not. Integrating over each coset gives \eqref{p3:gf:eq:vacexp}, and when $\chi_u=1$ the character is trivial,
so the term only depends on $u+M$; and $\chi_{u+m'}=\chi_u$ for $m'\in M$, because $\psi_0(\bar c_\jmath\langle m,m'\rangle)=1$ for $m,m'\in M$
($\bar c_\jmath\langle m,m'\rangle\in\Ohat$, on which $\psi_0$ is trivial by \cref{p3:def:weildata}(b)), so $\chi_u$ itself depends only on $u+M$. In particular $\omega_f(g)$ preserves $\cS_f(V)$.

\emph{Step 1: $b$ is a finite idele.} Put $t=b\bar b$. For $z\in\Af(E)$: $z\in\Ohat$ iff $\psi_0(zw)=1$ for all $w\in\Ohat$ (\cref{p3:def:weildata}(b)) iff
$\sigma(\psi_{E,f}(\jmath\alpha\bar\alpha zw))=1$ for all $w$ ($\sigma$ is injective) iff $\psi_{E,f}(t\jmath\alpha\bar\alpha zw)=1$ for all $w$ (hypothesis) iff $tz\in\Ohat$. Apply this to the
adele $z$ with component $x\in E_w$ at one finite place $w$ and $0$ elsewhere: $xt_w\in\cO_w$ iff $x\in\cO_w$. If $t_w=0$ this fails for $x\notin\cO_w$; so
$t_w\ne0$, and $x=1$, $x=t_w^{-1}$ give $t_w\in\cO_w$, $t_w^{-1}\in\cO_w$: $t$ is a unit at every finite place. Write $\bar z$ for the conjugate adele,
$(\bar z)_w=c(z_{\bar w})$ with $c\colon E_{\bar w}\to E_w$ the conjugation, $|c(z)|_w=|z|_{\bar w}$. If $w=\bar w$, $|t_w|_w=|b_w|_w^2$, so $b_w$ is a unit. If
$w\ne\bar w$, $|b_w|_w|b_{\bar w}|_{\bar w}=1$, so $b_w,b_{\bar w}\ne0$, and both are units whenever both are integral, which holds for all but finitely many $w$
($b$ is an adele). So $b\in\Af(E)^\times$.

\emph{Step 2: $b=ua$.} Define $a\in\Ohat^\times$ by $a_w=b_w$ if $w=\bar w$, and, for each pair $\{w,\bar w\}$ with $w\ne\bar w$ (one place $w$ of the pair chosen),
$a_w=t_w$, $a_{\bar w}=1$. Since $\bar t=t$, $(a\bar a)_w=t_w$ at every $w$: so $a\bar a=t=b\bar b$, and $u=ba^{-1}$ is a finite idele with $u\bar u=1$. The scalar matrix
$u1_N$ is a finite point of $\U(1_N)(\Af)$ (a \emph{finite scalar point}), central in $G_f$. Put $L'=\omega_f(u)^{-1}L$ (we write $\omega_f(u)$ for $\omega_f(u1_N)$).
It is $\sigma$-semilinear, maps $\cS_f(V)$ into itself, and $L'\varrho_f(x)=\omega_f(u)^{-1}\varrho_f(bx)L=\varrho_f(ax)L'$. Moreover $L'\mathsf H(x)=\mathsf H(ax)L'$ for all finite
$x$: $s(x)=\psi_{E,f}(r)$ with $r=\tfrac12c_\jmath\jmath\alpha\bar\alpha\langle x,x\rangle$, so $\sigma(s(x))=\psi_{E,f}(tr)=s(ax)$ because $\langle ax,ax\rangle=a\bar a\langle x,x\rangle=t\langle x,x\rangle$;
hence $L'\mathsf H(x)=\sigma(s(x))\varrho_f(a\alpha x)L'=\mathsf H(ax)L'$.

\emph{Step 3: the vacuum law.} For $y\in L_0$, $L'\vac_f=L'\mathsf H(y)\vac_f=\mathsf H(ay)L'\vac_f$, and $ay$ runs over $L_0$ ($a\in\Ohat^\times$). So $L'\vac_f\in\cS_f(V)$ is fixed by
all $\mathsf H(y)$, $y\in L_0$, and by \cref{p3:gf:lem:weilfix}, $L'\vac_f=c\,\vac_f$ for some $c\in\C$. Hence $L\phi^0_f=c\,\omega(u)\phi^0_f$ with the finite scalar point $u$,
$u\bar u=1$.

\emph{Step 4: the operator law.} Let $g\in G_f$ and $M,R,\chi_u$ as in \eqref{p3:gf:eq:vacexp}. The numbers $\chi_u\in\{0,1\}$ and $[L_0:M]\in\Z$ are fixed by $\sigma$, so by
\eqref{p3:gf:eq:vacexp}, Step~2 and Step~3,
\[
L'\omega_f(g)\vac_f=\frac{\sigma(\Delta_f(g))}{[L_0:M]}\sum_{u\in R}\chi_u\,\mathsf H(agu)L'\vac_f=c\,\frac{\sigma(\Delta_f(g))}{[L_0:M]}\sum_{u\in R}\chi_u\,\mathsf H(gau)\vac_f .
\]
$M$ is an $\Ohat$-submodule (so are $L_0$ and $g^{-1}L_0$), so $aM=M$ and $aR$ is again a set of representatives of $L_0/M$; and $\chi_{au}=\chi_u$, because
$\{\langle m,au\rangle:m\in M\}=\{\langle\bar a m,u\rangle:m\in M\}=\{\langle m,u\rangle:m\in M\}$. Since the terms depend only on the cosets,
$\sum_{u\in R}\chi_u\mathsf H(gau)\vac_f=\sum_{u\in R}\chi_u\mathsf H(gu)\vac_f$, and by \eqref{p3:gf:eq:vacexp} and Step~3
\[
L'\omega_f(g)\vac_f=\frac{\sigma(\Delta_f(g))}{\Delta_f(g)}\,c\,\omega_f(g)\vac_f=\epsilon_\sigma(g)\,\omega_f(g)L'\vac_f .
\]
For $x$ finite, $L'\omega_f(g)\mathsf H(x)\vac_f=L'\mathsf H(gx)\omega_f(g)\vac_f=\mathsf H(agx)L'\omega_f(g)\vac_f=\epsilon_\sigma(g)\mathsf H(gax)\omega_f(g)L'\vac_f
=\epsilon_\sigma(g)\omega_f(g)\mathsf H(ax)L'\vac_f=\epsilon_\sigma(g)\omega_f(g)L'\mathsf H(x)\vac_f$; the $\mathsf H(x)\vac_f$ span $\cS_f(V)$, $L'$ is semilinear and $\omega_f(g)$ linear,
so $L'\omega_f(g)f=\epsilon_\sigma(g)\omega_f(g)L'f$ for all $f\in\cS_f(V)$. Finally $L=\omega_f(u)L'$ and $\omega_f(u)$ commutes with $\omega_f(g)$ ($u1_N$ is central and $\omega_f$ is a
representation), so $L\omega(g)f=\epsilon_\sigma(g)\omega(g)Lf$. Together with Steps~1 and~3 and the formulas for $\epsilon_\sigma^2$ and $|\epsilon_\sigma|$ proved above, this is
(T3). \qed

\emph{Proof of \textup{(T4)}.} The argument works for every space $V$ of rank $N$ all of whose signs are $+1$ (for instance $I_n$, or the standard
definite spaces $\Hom(X_j,X_{j+1})$ of Part~IV); $\theta=\theta_V$. We work in the model $\Sm(V)$ (\cref{p3:gf:def:omegaV}).

\emph{Coordinates.} Write $\mathcal W_V=\mathcal W_\infty\times\mathcal W_f$, $\mathcal W_\infty=\prod_{\tau\in\Phi}\C^N$, and put $s_\tau=\Im\tau(\jmath)>0$. The
\emph{Fock coordinates} of $u\in\mathcal W_\infty$ are $y(u)\in\C^{\Phi\times N}$, $y(u)_{\tau,i}=(2\pi s_\tau)^{1/2}u_{\tau,i}$; for $y\in\C^{\Phi\times N}$, $y_\infty$
denotes the adelic vector with archimedean component $u$, $y(u)=y$, and finite component $0$. On $\C^{\Phi\times N}$ let
$\langle A,B\rangle=\sum_p\bar A_pB_p$ and $|A|^2=\langle A,A\rangle$. Since all signs are $+1$, the formulas of \cref{p3:gf:subsubsec:realisation} (with
$\psi_E(z)=e^{-2\pi i\cdot2\Re z}$ at $\tau$, as in \cref{p3:gf:rem:torusweights}) give, for archimedean $u,u'$,
\begin{equation}\label{p3:gf:eq:fockbeta}
\beta_V(u,u')=\prod_\tau e^{2\pi is_\tau\Im(\bar u'_\tau\cdot u_\tau)}=\exp\bigl(i\Im\langle y(u'),y(u)\rangle\bigr),\qquad
\vac(u+w)=e^{-|y(u)|^2/2}\,\vac(w)\quad(w\text{ finite}).
\end{equation}
For $u$ archimedean and $w$ finite, $\beta_V(u,w)=1$ (the Hermitian form is a sum of local terms), so $\varrho(u+w)=\varrho(u)\varrho(w)=\varrho(w)\varrho(u)$.

\emph{Finite data.} A finite datum is an element of the span $\cS_f(V)$ of the $\varrho(w)\vac$, $w$ finite. For such $w$,
$(\varrho(w)\vac)(x)=\beta_V(w,x)\vac(x-w)=\vac(x_\infty)\cdot\beta_V(w,x_f)\vac(x_f-w)$ ($x=x_\infty+x_f$); hence every $F\in\cS_f(V)$ has the form
$F(x)=\vac(x_\infty)F_f(x_f)$ with $F_f$ bounded, continuous and integrable on $\mathcal W_f$ ($|\vac|\le1$, and $\vac$ restricted to $\mathcal W_f$ is supported
on the compact set $\alpha\Ohat^N$). By uniqueness of Haar measure, $\mu_V=\mu_\infty\times\mu_f$ for Haar measures $\mu_\infty$ on $\mathcal W_\infty$ and $\mu_f$ on
$\mathcal W_f$.

\emph{Fock vectors.} For a polynomial $Q$ in the variables $y_p$, $p\in\Phi\times\{1,\dots,N\}$, and $F\in\cS_f(V)$ let
\[
(v_Q\otimes F)(x)=Q\bigl(\overline{y(x_\infty)}\bigr)\,F(x)\qquad(x\in\mathcal W_V),
\]
where $\overline{y}$ is the complex conjugate vector. We show below that $v_Q\otimes F\in\Sm(V)$. This is the \emph{Fock vector} of $Q$ tensored with $F$:
for $F=\vac$ and $Q=y_{\tau,i}^k$ it is $(2\pi s_\tau)^{k/2}\bar u_{\tau,i}^{\,k}\vac$, the vector of weight $k$ of \cref{p3:gf:rem:torusweights}, and the monomials
are orthogonal with $\langle v_{y^a}\otimes\vac,v_{y^a}\otimes\vac\rangle=a!$ (the Fischer product of (F1); normalising $\mu_\infty$ by $\int\vac(x_\infty)^2d\mu_\infty=1$, so that
$\int|\vac(x_f)|^2d\mu_f=1$ and $d\mu_\infty=\prod_pdA(X_p)/\pi$ in the coordinates $X=y(x_\infty)$, this is the Gaussian moment $\int|z|^{2k}e^{-|z|^2}\,dA(z)/\pi=k!$ in each variable, and the angular integrals vanish for $a\ne b$). That this identification of
$\mathrm{Pol}$ with model vectors is the one of the base item (F1), (B4) (and not, say, the complex-conjugate one) is the content of
\cref{p3:gf:rem:torusweights} for the weights; in general it is the identification defined in Step~1 of the proof of \cref{p3:gf:fockinputs},
where $\zeta(x)_i=\bar x_i$ on the coordinates of sign $+1$, as here.

\emph{The expansion.} Let $F\in\cS_f(V)$, $A\in\C^{\Phi\times N}$, $a=A_\infty$ (so $y(a)=A$). For $x\in\mathcal W_V$ write $X=y(x_\infty)$. By
\eqref{p3:gf:eq:fockbeta} and $\beta_V(a,x)=\beta_V(a,x_\infty)$,
\[
(\varrho(a)F)(x)=\beta_V(a,x)F(x-a)=e^{i\Im\langle X,A\rangle}e^{-|X-A|^2/2}F_f(x_f)
=e^{-|A|^2/2}\,e^{\langle X,A\rangle}\,F(x),
\]
since $-\tfrac12|X-A|^2=-\tfrac12|X|^2-\tfrac12|A|^2+\Re\langle X,A\rangle$ and $\vac(x_\infty)=e^{-|X|^2/2}$. Expanding $e^{\langle X,A\rangle}=\sum_a\bar X^aA^a/a!$
(multi-indices $a\in\N^{\Phi\times N}$),
\begin{equation}\label{p3:gf:eq:fockexp}
e^{|A|^2/2}\,\varrho(A_\infty)F=\sum_{a}\frac{A^a}{a!}\,v_{y^a}\otimes F,
\end{equation}
first pointwise. The series converges absolutely in $L^1(\mu_V)$, uniformly for $A$ in compact sets: by Tonelli,
\[
\sum_a\frac{|A^a|}{a!}\int|\bar X^aF(x)|\,d\mu_V\le\int_{\mathcal W_\infty}e^{\sum_p|A_p||X_p|-|X|^2/2}\,d\mu_\infty(x_\infty)\cdot\int_{\mathcal W_f}|F_f|\,d\mu_f<\infty .
\]
So \eqref{p3:gf:eq:fockexp} holds in $L^1(\mu_V)$, and $g(A):=e^{|A|^2/2}\varrho(A_\infty)F$ is an entire $L^1$-valued power series. Every $g(A)$ lies in $\Sm(V)$
(\cref{p3:gf:lem:model}(d)), and $\Sm(V)$ is a closed subspace of $L^1(\mu_V)$ (it is complete for the $L^1$-norm and two of its elements that agree almost
everywhere are equal, \cref{p3:gf:lem:model}(a)). The coefficients of a power series converging absolutely on all of $\C^{\Phi\times N}$ in a Banach space
are Cauchy integrals of its values over a torus, $v_{y^a}\otimes F/a!=(2\pi)^{-|\Phi|N}\int g(e^{i\phi})e^{-ia\cdot\phi}\,d\phi$ ($e^{i\phi}=(e^{i\phi_p})_p$; termwise
integration is justified by the uniform convergence); a Bochner integral of a continuous function with values in a closed subspace lies in it. Hence
$v_{y^a}\otimes F\in\Sm(V)$ for every $a$, and so $v_Q\otimes F\in\Sm(V)$ for every polynomial $Q$.

\emph{Conclusion.} $\theta$ is a bounded linear form on $\Sm(V)$; applying it to \eqref{p3:gf:eq:fockexp} gives, for every $A$,
\begin{equation}\label{p3:gf:eq:Theta}
\Theta_F(A):=e^{|A|^2/2}\,\theta\bigl(\varrho(A_\infty)F\bigr)=\sum_a\theta\bigl(v_{y^a}\otimes F\bigr)\frac{A^a}{a!},
\end{equation}
absolutely convergent ($|\theta(v_{y^a}\otimes F)|\le\|\theta\|\,\|v_{y^a}\otimes F\|$ and the norm series converges). So $\Theta_F$ (the theta function of $F$ in the
Fock coordinates, normalised to be holomorphic) is entire, its Taylor series at $0$ is $G^1_F(A)=\sum_a\theta(v_{y^a}\otimes F)A^a/a!$, which converges
everywhere, and $Q(\partial)G^1_F(0)=\theta(v_Q\otimes F)$ for every polynomial $Q$ (Part~IV's jet series, \xlab{IV:def:standard}(ii), at $c=1$). Finally
$|G^1_F(y)|=|\Theta_F(y)|=e^{|y|^2/2}|\theta(\varrho(y_\infty)F)|$, which is (T4). \qed

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace A vector is determined by its theta function on archimedean vectors]\label{p3:gf:lem:archdet}
Let $V$ be any space and $F\in\Sm(V)$. If $\theta_V(\varrho(u)F)=0$ for every archimedean vector $u$ (finite component $0$), then $F=0$. In particular, if all signs of
$V$ are $+1$, $F\in\cS_f(V)$ and $\Theta_F=0$, then $F=0$.
\end{lemma}

\begin{proof}
Let $\Lambda_V=x^{-1}E^N$ and let $D$ be the set of $u+\gamma_f$ with $u$ archimedean and $\gamma\in\Lambda_V$, $\gamma_f$ the vector with the finite components of $\gamma$
and archimedean component $0$. $D$ is dense in $\mathcal W_V$, because $E^N$ is dense in $\Af^N$ ($\Af=\bigcup_{k\ge1}k^{-1}\Ohat$, and $\cO_E$ is dense in
$\Ohat=\varprojlim\cO_E/k\cO_E$) and multiplication by $x_f^{-1}$ is a homeomorphism. For $z=u+\gamma_f\in D$ put $c=\gamma-\gamma_f$ (archimedean). Then
$\varrho(z)=\varrho(u)\varrho(-c)\varrho(\gamma)=\beta_V(u,-c)\,\varrho(u-c)\varrho(\gamma)$, and $\varrho(u-c)\varrho(\gamma)=\beta_V(u-c,\gamma)^2\varrho(\gamma)\varrho(u-c)$; as
$\theta_V\circ\varrho(\gamma)=\theta_V$, $|\theta_V(\varrho(z)F)|=|\theta_V(\varrho(u-c)F)|=0$. The function $z\mapsto\theta_V(\varrho(z)F)$ is continuous (\cref{p3:gf:lem:model}(d)), so it
vanishes identically, and $F=0$ by \cref{p3:gf:prop:theta}(c). The second claim follows from the first and \eqref{p3:gf:eq:Theta}.
\end{proof}

\emph{Proof of \textup{(T5)}.} Here $V=I_n$ (all signs $+1$, $x=1$), $\Lambda_V=E^n$, $f=|\Phi|$, $M=fn$, and we use the Fock coordinates, $\Theta_F$ and $T$-notation of the
proof of (T4): for $F\in\cS_f(V)$, $\Theta_F(A)=e^{|A|^2/2}\theta(\varrho(A_\infty)F)$ is entire on $\C^{\Phi\times n}=(\C^n)^\Phi$ (in the statement of (T5) it is written
$\vartheta(\varrho(z)F)e^{|z|^2/2}$). For $\gamma\in E^n$ let $C(\gamma)=y(\gamma_\infty)$, i.e.\ $C(\gamma)_{\tau,i}=(2\pi s_\tau)^{1/2}\tau(\gamma_i)$, let $\gamma_f$ be the finite vector with
the finite components of $\gamma$, and $x_\gamma=\alpha^{-1}\gamma_f$, so that $\mathsf H(x_\gamma)=s(x_\gamma)\varrho(\gamma_f)$. Recall $\mathfrak a_0=E\cap\alpha\Ohat$, so
$\mathfrak a_0^n=\{\gamma\in E^n:x_\gamma\in\Ohat^n\}$. We make precise the notion used in (T5).

\begin{definition}[Twisted and signed shifts; theta functions for a subgroup]\label{p3:gf:def:signedshift}
For $C\in\C^{\Phi\times n}$ and a function $G$ on $\C^{\Phi\times n}$ put $(T_CG)(A)=\exp\bigl(\langle C,A\rangle-\tfrac12|C|^2\bigr)G(A-C)$. For $\gamma\in E^n$ the \emph{signed shift} is
$S_\gamma=s(x_\gamma)\,T_{C(\gamma)}$. For a subgroup $Y\subset E^n$, an entire function $S$ is a \emph{theta function for $Y$} if $S_\gamma S=S$ for every $\gamma\in Y$.
\end{definition}

\emph{Step 1: the dictionary.} (a) $T_CT_D=e^{i\Im\langle C,D\rangle}T_{C+D}$, hence $T_{-D}T_CT_D=e^{2i\Im\langle C,D\rangle}T_C$: expand
$\langle C,A\rangle-\tfrac12|C|^2+\langle D,A-C\rangle-\tfrac12|D|^2=\langle C+D,A\rangle-\tfrac12|C+D|^2+\Re\langle C,D\rangle-\langle D,C\rangle$ and use
$\Re\langle C,D\rangle-\langle D,C\rangle=i\Im\langle C,D\rangle$.
(b) For $\gamma,\eta\in E^n$, $e^{2i\Im\langle C(\gamma),C(\eta)\rangle}=\kappa(\gamma,\eta):=\psi_0(\langle x_\eta,x_\gamma\rangle)=\psiA_f(\jmath\,\eta^{\mathsf H}\gamma)$. Indeed $\Lambda_V$ is isotropic,
$1=\beta_V(\gamma,\eta)=\beta_V(\gamma_\infty,\eta_\infty)\beta_V(\gamma_f,\eta_f)$, with $\beta_V(\gamma_\infty,\eta_\infty)=e^{i\Im\langle C(\eta),C(\gamma)\rangle}$ by \eqref{p3:gf:eq:fockbeta}
and $\beta_V(\gamma_f,\eta_f)^2=\psiA_f(\jmath\,\eta^{\mathsf H}\gamma)$ (formula for $\beta_V$, \cref{p3:gf:subsubsec:realisation}).
(c) For $F\in\cS_f(V)$ and $\gamma\in E^n$: $\Theta_{\varrho(\gamma_f)F}=T_{C(\gamma)}\Theta_F$ and $\Theta_{\mathsf H(x_\gamma)F}=S_\gamma\Theta_F$. Proof: with $c=\gamma_\infty$ and $a$
archimedean, $\varrho(a)\varrho(\gamma_f)=\varrho(a)\varrho(-c)\varrho(\gamma)=\beta_V(a,-c)\beta_V(a-c,c)^2\varrho(\gamma)\varrho(a-c)$ (as in the proof of \cref{p3:gf:lem:archdet}), and
$\theta\circ\varrho(\gamma)=\theta$; with $A=y(a)$, $C=C(\gamma)$, \eqref{p3:gf:eq:fockbeta} gives $\beta_V(a,-c)\beta_V(a-c,c)^2=e^{-i\Im\langle C,A\rangle}e^{2i\Im\langle C,A-C\rangle}=e^{i\Im\langle C,A\rangle}$, so
$\Theta_{\varrho(\gamma_f)F}(A)=e^{|A|^2/2-|A-C|^2/2+i\Im\langle C,A\rangle}\Theta_F(A-C)=(T_C\Theta_F)(A)$.
(d) $S_\gamma S_{\gamma'}=S_{\gamma+\gamma'}$ for $\gamma,\gamma'\in\mathfrak a_0^n$: by (a), $S_\gamma S_{\gamma'}=s(x_\gamma)s(x_{\gamma'})e^{i\Im\langle C(\gamma),C(\gamma')\rangle}T_{C(\gamma+\gamma')}$, and
$e^{i\Im\langle C(\gamma),C(\gamma')\rangle}=\beta_V(\gamma_\infty,\gamma'_\infty)^{-1}=\beta_V(\gamma_f,\gamma'_f)$ by (b); by \eqref{p3:gf:eq:Hcomp} and (H1) for the integral vectors $x_\gamma,x_{\gamma'}$,
$s(x_\gamma)s(x_{\gamma'})\beta_V(\gamma_f,\gamma'_f)=s(x_\gamma+x_{\gamma'})$.
(e) $\Theta_\vac$ is a theta function for $\mathfrak a_0^n$: it is entire by (T4), and $S_\gamma\Theta_\vac=\Theta_{\mathsf H(x_\gamma)\vac}=\Theta_\vac$ by (c) and (H2).
(f) $F\mapsto\Theta_F$ is injective on $\cS_f(V)$ (\cref{p3:gf:lem:archdet}).
(g) For $\gamma\in E^n$,
\begin{equation}\label{p3:gf:eq:sgamma}
s(x_\gamma)=\psiA_f\bigl(\tfrac12c_\jmath\,\jmath\,\gamma^{\mathsf H}\gamma\bigr)=\exp\Bigl(-\pi i\sum_{\tau\in\Phi}\sum_{i=1}^n|\tau(\gamma_i)|^2\Bigr).
\end{equation}
Indeed $s(x)=\psiA_f(\frac12c_\jmath\jmath\alpha\bar\alpha\,x^{\mathsf H}x)$ (definition of $\mathsf H$) and $x_\gamma^{\mathsf H}x_\gamma=(\alpha\bar\alpha)^{-1}\gamma^{\mathsf H}\gamma$, which gives the first equality.
For $r\in E$, $\psiA_f(r)=\exp(2\pi i\,\mathrm{Tr}_{E/\Q}r)$ (\cref{p3:def:weildata}(b)); here $r=\frac14(\jmath-1)t$ with $t=\gamma^{\mathsf H}\gamma\in\Ep$, because $\jmath c_\jmath=\frac12(\jmath-1)$,
and $\tau(\jmath)$ is purely imaginary ($\bar\jmath=-\jmath$), so $\mathrm{Tr}_{E/\Q}r=\sum_{\tau\in\Phi}2\Re\tau(r)=-\frac12\sum_{\tau\in\Phi}\tau(t)$ with $\tau(t)=\sum_i|\tau(\gamma_i)|^2$.

\emph{Step 2: duality and counting.} (a) For $\eta\in E^n$: $\kappa(\gamma,\eta)=1$ for all $\gamma\in\mathfrak a_0^n$ iff $\eta\in\mathfrak a_0^n$; and $\kappa(\eta,\gamma)=\kappa(\gamma,\eta)^{-1}$ (because
$\psiA_f(\bar w)=\psiA_f(w)$, fact (i) in the proof of \cref{p3:lem:heisenberg}, and $\overline{\jmath\,\eta^{\mathsf H}\gamma}=-\jmath\,\gamma^{\mathsf H}\eta$), so the condition may be imposed in
either variable. As $\gamma$ runs over $\mathfrak a_0^n$,
$x_\gamma$ runs over a dense subset of $\Ohat^n$ ($\mathfrak a_0^n=E^n\cap\alpha\Ohat^n$ and $E^n$ is dense in $\Af^n$, proof of \cref{p3:gf:lem:archdet}); by continuity the condition
says $\psi_0(\langle x_\eta,w\rangle)=1$ for all $w\in\Ohat^n$, i.e.\ (one coordinate at a time, $\Ohat$ being stable under conjugation) $x_\eta\in\Ohat^n$ by the self-duality
\cref{p3:def:weildata}(b). (b) Let $\delta\in\cO_K$, $\delta\bar\delta=N\ne0$, $Y=\bar\delta\mathfrak a_0^n$. Since $\kappa(\gamma,\delta^{-1}\eta)=\psiA_f(\jmath\,\eta^{\mathsf H}\bar\delta^{-1}\gamma)
=\kappa(\bar\delta^{-1}\gamma,\eta)$, (a) gives: for $\gamma\in E^n$, $\kappa(\gamma,y)=1$ for all $y\in\delta^{-1}\mathfrak a_0^n$ iff $\gamma\in Y$. For $\gamma\in\mathfrak a_0^n$, $y\mapsto\kappa(\gamma,y)$
is a character of the finite group $\delta^{-1}\mathfrak a_0^n/\mathfrak a_0^n$ (additive in $y$; trivial on $\mathfrak a_0^n$ by (a)), trivial iff $\gamma\in Y$; so, for a set $R_1$ of
representatives, $\sum_{y\in R_1}\kappa(\gamma,y)=|R_1|$ if $\gamma\in Y$ and $0$ otherwise. (c) $|R_1|=[\delta^{-1}\mathfrak a_0^n:\mathfrak a_0^n]=[\mathfrak a_0^n:\delta\mathfrak a_0^n]$ and
$[\mathfrak a_0^n:Y]$ both equal $N^{fn}$: $\mathfrak a_0$ is a fractional ideal, free of rank $2f$ over $\Z$, and multiplication by $x\in\cO_E\smallsetminus0$ on
$\mathfrak a_0\otimes\Q=E$ has determinant $N_{E/\Q}(x)$, so $[\mathfrak a_0:x\mathfrak a_0]=|N_{E/\Q}(x)|$ (elementary divisors); for $x=\delta$ or $\bar\delta\in\cO_K$,
$N_{E/\Q}(x)=N_{K/\Q}(x)^{f}=N^f$.

\emph{Step 3: the classical input.} Let $\Lambda_0=\{C(\gamma):\gamma\in\mathfrak a_0^n\}\subset\C^{\Phi\times n}$. By \cite[Ch.~I, (5.2), p.~31]{Neukirch1999} (for an integral ideal
$\mathfrak a\ne0$, $j\mathfrak a$ is a complete lattice in the Minkowski space $E_\R$; here applied to $m\mathfrak a_0\subset\cO_E$, $m\in\Z_{>0}$, and to the $\R$-isomorphism
$E_\R\to\C^\Phi$, $(z_\sigma)\mapsto(z_\tau)_{\tau\in\Phi}$, which is bijective because $E_\R$ consists of the $(z_\sigma)$ with $z_{\bar\sigma}=\bar z_\sigma$ and $\Phi$ contains one
embedding of each conjugate pair) and the factor $(2\pi s_\tau)^{1/2}$, $\Lambda_0$ is a lattice of rank $2M$ in $\C^{\Phi\times n}\cong\R^{2M}$. Put $H(A,B)=\langle B,A\rangle/\pi$
(positive definite Hermitian, linear in $A$) and $\mathrm E=\Im H$. The condition $S_\gamma S=S$ reads, with $\lambda=-C(\gamma)$,
$S(A+\lambda)=\chi(\lambda)\exp\bigl(\pi H(A,\lambda)+\tfrac\pi2H(\lambda,\lambda)\bigr)S(A)$, $\chi(\lambda)=s(x_\gamma)^{-1}$; by Step~1(d), (b), $\chi$ is a semicharacter for $\mathrm E$
on $\Lambda_0$ ($\chi(\lambda+\lambda')=\chi(\lambda)\chi(\lambda')e^{\pi i\mathrm E(\lambda,\lambda')}$, $|\chi|=1$), and $\mathrm E$ is integral on $\Lambda_0$ (Step~1(b) and Step~2(a):
$e^{2\pi i\mathrm E(C(\gamma),C(\eta))}=\kappa(\eta,\gamma)^{\pm1}=1$). It is unimodular: if $Z\in\C^{\Phi\times n}$ has $\mathrm E(Z,\Lambda_0)\subset\Z$, then, the dual lattice being a
lattice containing $\Lambda_0$ with finite index $m$, $mZ\in\Lambda_0$, so $Z=C(\eta)$ with $\eta\in E^n$, and $\kappa(\gamma,\eta)=1$ for all $\gamma\in\mathfrak a_0^n$, whence
$\eta\in\mathfrak a_0^n$ by Step~2(a). So the theta functions for $\mathfrak a_0^n$ are exactly the classical theta functions for $(\Lambda_0,H,\chi)$ with a principal (unimodular)
Riemann form, and we use:

\begin{lemma}[\NumberTag{LIN}\enspace (TF): theta functions of a principal polarisation]\label{p3:gf:lem:TF}
Let $\Lambda\subset\C^M$ be a lattice of rank $2M$, $H$ a positive definite Hermitian form on $\C^M$, $\C$-linear in its first variable, whose imaginary part $\mathrm E$ is integral and unimodular on $\Lambda$,
and $\chi$ a semicharacter for $\mathrm E$ on $\Lambda$. Then the space of entire functions $S$ with
$S(A+\lambda)=\chi(\lambda)\exp(\pi H(A,\lambda)+\frac\pi2H(\lambda,\lambda))S(A)$ for all $\lambda\in\Lambda$ has dimension at most $1$.
\end{lemma}

\emph{Source.} This is the case $\det\mathrm E|_\Lambda=1$ of Frobenius' theorem (the space has dimension $\sqrt{\det\mathrm E|_\Lambda}$), treated in Mumford
\cite[Ch.~I, Proposition on p.~26; proof pp.~27--29, by Fourier coefficients along a Lagrangian sublattice]{Mumford1970AV}; the formalisation proves it after Beauville,
\emph{Theta functions, old and new} (as the formal proof states). The proof below shows directly the part
used, ``at most $1$'' (symplectic basis, Fourier coefficients along a Lagrangian half of the basis, recursion for the coefficients).

\begin{proof}[Proof of \cref{p3:gf:lem:TF}]
As in Step~3, $H$ is $\C$-linear in its first variable (the factor of automorphy is holomorphic in $A$), $\mathrm E=\Im H$ is $\R$-bilinear and alternating,
and $|\chi|=1$, $\chi(\lambda+\lambda')=\chi(\lambda)\chi(\lambda')e^{\pi i\mathrm E(\lambda,\lambda')}$. Let $\mathcal T$ be the space of entire $S$ with
$S(A+\lambda)=\chi(\lambda)\exp(\pi H(A,\lambda)+\frac\pi2H(\lambda,\lambda))S(A)$ ($\lambda\in\Lambda$).

\emph{Step 1: a symplectic basis.} $\mathrm E$ is non-degenerate on $\C^M\cong\R^{2M}$, since $\mathrm E(iA,A)=\Im(iH(A,A))=H(A,A)>0$ for $A\ne0$. So every $\R$-linear form
on $\C^M$ is $\mathrm E(Z,\cdot)$ for a unique $Z$; unimodularity (the $Z$ with $\mathrm E(Z,\Lambda)\subset\Z$ are exactly the elements of $\Lambda$) says that
$x\mapsto\mathrm E(x,\cdot)$ is a bijection of $\Lambda$ onto $\Hom(\Lambda,\Z)$. We show by induction on the rank that $\Lambda$ has a basis
$\lambda_1,\dots,\lambda_M,\mu_1,\dots,\mu_M$ with $\mathrm E(\lambda_k,\lambda_l)=\mathrm E(\mu_k,\mu_l)=0$ and $\mathrm E(\lambda_k,\mu_l)=\delta_{kl}$, for any lattice $\Lambda$ of a real
vector space with an alternating form $\mathrm E$ for which $x\mapsto\mathrm E(x,\cdot)$ maps $\Lambda$ bijectively onto $\Hom(\Lambda,\Z)$. Let $\lambda_1\in\Lambda$ be primitive.
Then $\mathrm E(\lambda_1,\cdot)$ is primitive in $\Hom(\Lambda,\Z)$, hence surjective onto $\Z$ (its image is $d\Z$, and $d^{-1}\mathrm E(\lambda_1,\cdot)$ would lie in
$\Hom(\Lambda,\Z)$); choose $\mu_1$ with $\mathrm E(\lambda_1,\mu_1)=1$. For $x\in\Lambda$ put $x'=x-\mathrm E(x,\mu_1)\lambda_1+\mathrm E(x,\lambda_1)\mu_1$; then
$\mathrm E(x',\lambda_1)=\mathrm E(x',\mu_1)=0$ (use $\mathrm E(\mu_1,\lambda_1)=-1$). So $\Lambda=\Z\lambda_1\oplus\Z\mu_1\oplus\Lambda'$ with
$\Lambda'=\{x\in\Lambda:\mathrm E(x,\lambda_1)=\mathrm E(x,\mu_1)=0\}$, and $\Lambda'$ with $\mathrm E|_{\Lambda'}$ satisfies the same hypothesis in the real span of $\Lambda'$ (a
homomorphism $\Lambda'\to\Z$, extended by $0$ on $\lambda_1,\mu_1$, is $\mathrm E(x,\cdot)$ for some $x\in\Lambda$, and then $x\in\Lambda'$). Induction gives the basis.

\emph{Step 2: the $\lambda_k$ are a $\C$-basis.} Let $U$ be the real span of $\lambda_1,\dots,\lambda_M$; $\mathrm E$ vanishes on $U\times U$. If $y\in U$ and $iy\in U$, then
$0=\mathrm E(iy,y)=H(y,y)$, so $y=0$. Hence $U\cap iU=0$, $U\oplus iU=\C^M$ by dimension, and $\lambda_1,\dots,\lambda_M$ is a $\C$-basis of $\C^M$. On $U\times U$, $H$ is real
($\Im H=\mathrm E=0$) and symmetric ($H(y,x)=\overline{H(x,y)}$). Let $B$ be the $\C$-bilinear form on $\C^M$ with $B(\lambda_k,\lambda_l)=H(\lambda_k,\lambda_l)$; then $B=H$ on
$U\times U$. For $\mu\in\C^M$ write $\mu=\mu_1'+i\mu_2'$ with $\mu'_1,\mu'_2\in U$. For $u\in U$,
$H(u,\mu)-B(u,\mu)=(H(u,\mu'_1)-iH(u,\mu'_2))-(B(u,\mu'_1)+iB(u,\mu'_2))=-2iH(u,\mu'_2)$, and $\mathrm E(u,\mu)=\Im(H(u,\mu'_1)-iH(u,\mu'_2))=-H(u,\mu'_2)$. As both sides
are $\C$-linear in $u$ and $U$ spans $\C^M$ over $\C$,
\begin{equation}\label{p3:gf:tf:HB}
H(A,\mu)-B(A,\mu)=2i\,\mathrm E_{\C}(A,\mu)\qquad(A,\mu\in\C^M),
\end{equation}
where $\mathrm E_\C(\cdot,\mu)$ is the $\C$-linear form equal to $\mathrm E(\cdot,\mu)$ on $U$. In particular $H(A,\lambda)=B(A,\lambda)$ for $\lambda\in U$, and
$\mathrm E_\C(\lambda_k,\mu_j)=\delta_{kj}$.

\emph{Step 3: periodic normalisation.} Use the coordinates $z\in\C^M$, $A=\sum_kz_k\lambda_k$. Since $\mathrm E=0$ on $\Lambda_1=\bigoplus_k\Z\lambda_k$, $\chi$ is a character of $\Lambda_1$
of absolute value $1$; write $\chi(\lambda_k)=e^{2\pi ic_k}$, $c_k\in\R$. For $S\in\mathcal T$ put
\[
F(z)=\exp\Bigl(-\tfrac\pi2B(A,A)-2\pi i\textstyle\sum_kc_kz_k\Bigr)S(A),
\]
an entire function of $z$. For $\lambda\in\Lambda_1$, by \eqref{p3:gf:tf:HB} ($H(A,\lambda)=B(A,\lambda)$, $H(\lambda,\lambda)=B(\lambda,\lambda)$) the factor of automorphy is
cancelled: $F(z+e_k)=F(z)$ for every $k$. For $\mu_j=\sum_k\tau_{jk}\lambda_k$ ($\tau_j=(\tau_{jk})_k\in\C^M$), the same computation with \eqref{p3:gf:tf:HB} gives
\[
F(z+\tau_j)=\kappa_j\,e^{2\pi iz_j}F(z),\qquad \kappa_j=\chi(\mu_j)\exp\Bigl(\tfrac\pi2\bigl(H(\mu_j,\mu_j)-B(\mu_j,\mu_j)\bigr)-2\pi i\textstyle\sum_kc_k\tau_{jk}\Bigr)\ne0 ,
\]
because the exponent is $\pi\bigl(H(A,\mu_j)-B(A,\mu_j)\bigr)+\frac\pi2\bigl(H(\mu_j,\mu_j)-B(\mu_j,\mu_j)\bigr)-2\pi i\sum_kc_k\tau_{jk}$ and
$\pi(H(A,\mu_j)-B(A,\mu_j))=2\pi i\,\mathrm E_\C(A,\mu_j)=2\pi iz_j$.

\emph{Step 4: Fourier coefficients.} For $m\in\Z^M$ and $y\in\R^M$ put $a_m(y)=\int_{[0,1]^M}F(x+iy)e^{-2\pi im\cdot(x+iy)}\,dx$. The integrand $g$ is holomorphic in $z=x+iy$ and
$\Z^M$-periodic in $x$, so $\partial_{y_k}a_m=\int i\,\partial_{x_k}g\,dx=0$: $a_m$ does not depend on $y$. For each $y$, $a_m e^{-2\pi m\cdot y}$ are the Fourier coefficients of the
smooth periodic function $x\mapsto F(x+iy)$; so if all $a_m=0$, then $F=0$. Using periodicity to replace $[0,1]^M$ by $[0,1]^M+\Re\tau_j$, the independence of $y$ to
replace $y$ by $y+\Im\tau_j$, and Step~3,
\[
a_m=\int_{[0,1]^M}F(z+\tau_j)e^{-2\pi im\cdot(z+\tau_j)}\,dx=\kappa_je^{-2\pi im\cdot\tau_j}\int_{[0,1]^M}F(z)e^{-2\pi i(m-e_j)\cdot z}\,dx=\kappa_je^{-2\pi im\cdot\tau_j}\,a_{m-e_j}.
\]
The factors are non-zero; by induction on $\sum_j|m_j|$, every $a_m$ is a fixed multiple (independent of $S$) of $a_0$. Hence the linear map $S\mapsto a_0$ on $\mathcal T$ is
injective ($a_0=0$ forces all $a_m=0$, $F=0$, $S=0$), and $\dim\mathcal T\le1$.
 \end{proof}

By (TF) and Step~1(e), every theta function for $\mathfrak a_0^n$ is a multiple of $\Theta_\vac$ ($\Theta_\vac\ne0$ by Step~1(f)).

\emph{Step 4: Fourier inversion.} Let $S$ be a theta function for $Y=\bar\delta\mathfrak a_0^n$, $R_1$ as in Step~2 and $R_2$ a set of representatives of $\mathfrak a_0^n/Y$
($|R_2|=N^{fn}$). For $y\in R_1$ put $D_y=C(y)$. (i) $T_{D_y}S$ is a theta function for $Y$: for $\gamma\in Y$, by Step~1(a), (b),
$S_\gamma T_{D_y}=\kappa(\gamma,y)T_{D_y}S_\gamma$, and $\kappa(\gamma,y)=1$ by Step~2(b). (ii) If $G$ is a theta function for $Y$, then $\sum_{\gamma\in R_2}S_\gamma G$ is a theta
function for $\mathfrak a_0^n$: by Step~1(d), $S_\gamma G$ depends only on $\gamma+Y$ ($S_{\gamma+\eta}G=S_\gamma S_\eta G=S_\gamma G$ for $\eta\in Y$), and for $\eta\in\mathfrak a_0^n$,
$S_\eta\sum_\gamma S_\gamma G=\sum_\gamma S_{\eta+\gamma}G$, a sum over another set of representatives. (iii) Hence, by Step~3, there are $c_y\in\C$ with
\begin{equation}\label{p3:gf:eq:fourier1}
\sum_{\gamma\in R_2}S_\gamma T_{D_y}S=c_y\,\Theta_\vac\qquad(y\in R_1).
\end{equation}
(iv) Apply $T_{-D_y}$ and sum over $y$: by Step~1(a), (b), $T_{-D_y}S_\gamma T_{D_y}=\kappa(\gamma,y)S_\gamma$, so by Step~2(b) only the $\gamma\in R_2\cap Y$ (one element $\gamma_0$,
with $S_{\gamma_0}S=S$) survive:
\[
\sum_{y\in R_1}c_y\,T_{-D_y}\Theta_\vac=\sum_{\gamma\in R_2}\Bigl(\sum_{y\in R_1}\kappa(\gamma,y)\Bigr)S_\gamma S=|R_1|\,S=N^{fn}S .
\]
By Step~1(c), $T_{-D_y}\Theta_\vac=\Theta_{\varrho((-y)_f)\vac}$. So $F:=N^{-fn}\sum_{y\in R_1}c_y\varrho((-y)_f)\vac\in\cS_f(V)$ satisfies $\Theta_F=S$, which is the first claim.
(v) By Step~1(c), $\Theta_{\mathsf H(x_\gamma)\varrho(y_f)F}=S_\gamma T_{D_y}S$; with \eqref{p3:gf:eq:fourier1} and Step~1(f),
\begin{equation}\label{p3:gf:eq:fourier2}
c_y\,\vac=\sum_{\gamma\in R_2}\mathsf H(x_\gamma)\,\varrho(y_f)F\quad(y\in R_1),\qquad \sum_{y\in R_1}c_y\,\varrho((-y)_f)\vac=N^{fn}F ,
\end{equation}
with $x_\gamma\in\Ohat^n$, $|R_2|=N^{fn}$ and $\delta y\in\mathfrak a_0^n$. If $S\ne0$ then $F\ne0$, so some $c_y\ne0$, and $c_y\vac$ is a non-zero multiple of the vacuum which is a sum of
$N^{fn}$ vectors $\mathsf H(a_j)\varrho(b)F$ ($a_j=x_\gamma$, $b=y_f$, $b\delta\in\mathfrak a_0^n$). This is the second claim (for $S\ne0$; for $S=0$, $F=0$). \qed
 
\emph{Proof of \textup{(T6)}.} %

We prove (T6) in the following precise form, which makes explicit the weight on $Y_m$ and the two forms (algebraic and unitary) of the
equivariance. The clause $B\ne0$ is what Part~IV, Lemma~\xlab{IV:lem:A3branch}, needs (the formalisation obtains it from its third clause,
that $B$ spans the equivariant maps, which is not proved here).

\begin{proposition}[\NumberTag{ABS}\,\AnalysisTag{REP}\enspace (T6), precise form]\label{p3:gf:prop:T6}
Let $\lambda=(\lambda_\tau)_{\tau\in\Phi}$ be the weight of $X_m$ of Part~IV, Definition~\xlab{IV:def:chain}(ii) ($j=m$): at $\tau$ it has
$c_\tau(u)$ columns of height $u<n_m$ and determinant exponent $\mathsf e_\tau=\lfloor n_{m-1}/2\rfloor-\kappa_m(\tau)$. Let $\lamo$ be the
weight of $Y_m$ of \cref{p3:def:Theta}(a) (determinant exponent $e^\circ_\tau=\mathsf e_\tau$), and let $\beta_\tau=|\lambda_\tau|-|\lamo_\tau|$, where
$|\cdot|$ is the sum of the entries. Coordinates, $\rho$ and $\|\cdot\|_W$ are those of \cref{p3:def:algform}, made explicit in
\cref{p3:gf:lem:tensor}. There is a matrix $B\in M_{I_{\lamo}\times I_\lambda}(\Z)$ such that:
\begin{enumerate}[label=(\roman*)]
\item for every commutative ring $R$ (in particular every field of characteristic $0$), all $g=(g_\tau)\in\prod_\tau\GL_{n_m-1}(R)$ and
 $z=(z_\tau)\in(R^\times)^\Phi$,
 \[ B\,\rho_\lambda(\diag(g,z))=\prod_\tau z_\tau^{\beta_\tau}\;\rho_{\lamo}(g)\,B ,\]
 where $\rho_\lambda(x)=\bigotimes_\tau\det(x_\tau)^{\mathsf e_\tau}S_{\lambda_\tau}(x_\tau)$ is the algebraic representation
 (\cref{p3:gf:lem:tensor}); in particular, with the conjugate action of \cref{p3:def:algform}, for $g\in\U(Y_m)(E)$ and $z\in\U(1)(E)$,
 $B\rho_{X_m}(\diag(g,z))=\prod_\tau\overline{\tau(z)}^{\,\beta_\tau}\rho_{Y_m}(g)B$;
\item $\|Bv\|_W^2\le e^{x^{60}}\|v\|_W^2\le e^{x^{70}}\|v\|_W^2$ for all $v\in\C^{I_\lambda}$;
\item $B\ne0$.
\end{enumerate}
Moreover $\beta_\tau=a_\tau-m\Delta/2$, with $a_\tau=a$ for $\tau\in\Phia$ and $a_\tau=0$ otherwise.
\end{proposition}

\emph{Idea of the proof.} The Weyl module of a weight is the span of the tensors $\mathbf w(y)=\bigotimes_{\text{columns}}y_1\wedge\dots\wedge y_u$
in a tensor product of exterior powers, and the Gram form is the restriction of the form for which the basis tensors are orthonormal.
Truncating every column at the new basis vector $e_{n+1}$ (contract with it in the columns that lose a box, delete the terms containing it
in the others) and projecting orthogonally onto the smaller Weyl module gives an equivariant map of norm $\le1$; $B$ is $c$ times it, so
$\|B\|\le c$. Integrality is reduced, by the Borel semi-invariance of products of minors, to the integrality of $c$ times the projection of
one extremal basis tensor; that tensor contains the first $k-1$ rows in every column, which reduces the question to the diagram without
its first $k-1$ rows, where the Fock norm $c$ of the product of leading minors is a denominator of the projection. The enormous numbers of
columns of heights $1$ and $k$ (of size $a$ and $\kappa$) disappear in that reduced diagram, so $c$ is bounded in terms of $f,m,r$ only.

\medskip\noindent\textbf{1. The tensor model.}
In this subsection and the next three, fix one place and drop $\tau$. Let $d\ge1$, $V=\Q^d$ with standard basis $e_1,\dots,e_d$ and standard
symmetric bilinear form $\langle\,,\rangle$. A weight $\nu$ of $\GL_d$ is a finite list of column heights $u_1,\dots,u_C\in\{1,\dots,d\}$ (the
order is irrelevant; $\kappa(u)$ of \cref{p3:def:algform} is the number of $j$ with $u_j=u$) and a determinant exponent $\mathsf e\in\Z$; for the
weights of \cref{p3:def:algform} all $u_j<d$. Its number of boxes is $\sum_ju_j$. Put $T_\nu=\bigotimes_{j=1}^C\Lambda^{u_j}V$ with the induced
form, for which the tensors $e_F=\bigotimes_je_{F_j}$ are orthonormal; here $F=(F_j)$ runs over the \emph{fillings}, $F_j\subset\{1,\dots,d\}$,
$|F_j|=u_j$, and $e_{F_j}$ is the wedge product of the $e_a$, $a\in F_j$, in increasing order. Let $T_\nu(\Z)$ be the $\Z$-span of the $e_F$ and
$T_\nu(R)=T_\nu(\Z)\otimes R$. A matrix $g\in M_d(R)$ acts by $g^{\otimes}=\bigotimes_j\Lambda^{u_j}g$; the transpose of $g^\otimes$ for
$\langle\,,\rangle$ is $(g^{\mathsf T})^\otimes$. For $y\in M_d(R)$ with columns $y_1,\dots,y_d$ put
\[ \mathbf w(y)=\bigotimes_{j}y_1\wedge\dots\wedge y_{u_j}\in T_\nu(R);\qquad\text{then}\quad g^\otimes\mathbf w(y)=\mathbf w(gy),\quad \mathbf w(y)=y^\otimes\mathbf w(1). \]
Since $\langle v_1\wedge\dots\wedge v_u,w_1\wedge\dots\wedge w_u\rangle=\det(v_a^{\mathsf T}w_b)$ (Cauchy--Binet),
\begin{equation}\label{p3:gf:eq:pair}
\langle e_F,\mathbf w(y)\rangle=m_F(y):=\prod_j\det(y_{ai})_{a\in F_j,\,1\le i\le u_j},\qquad \langle\mathbf w(x),\mathbf w(y)\rangle=f_\nu(x^{\mathsf T}y),
\end{equation}
where $f_\nu(z)=\prod_j\det(z_{ab})_{a,b\le u_j}$ is the product of leading minors. For $\omega\in T_\nu(R)$ let $\hat\omega\in R[y]$ be the
polynomial $\hat\omega(y)=\langle\omega,\mathbf w(y)\rangle$ in a $d\times d$ array $y$ of indeterminates; so $\hat e_F=m_F$, and the products of
minors of the weight are the $\pm m_F$. Let $D_\nu(\Z)$ be the $\Z$-span of the $m_F$: in the transposed array $c=y^{\mathsf T}$ the $m_F$ are
Green's bideterminants (minors in the leading rows), and $D_\nu(\Z)$ is Green's $D_{\nu,\Z}$ \cite[(4.3), (4.7c), pp.~51--60]{Green1980}. Let
$(b_\iota)_{\iota\in I_\nu}$ be the standard basis of \cref{p3:def:algform}, a $\Z$-basis of $D_\nu(\Z)$ (Green's standard bideterminants; the
formalisation uses another $\Z$-basis of products of minors, which changes nothing below), and fix $\omega_\iota\in T_\nu(\Z)$ with
$\hat\omega_\iota=b_\iota$. The \emph{Schur matrix} $S_\nu(g)\in M_{I_\nu}(\Z[g])$ of a $d\times d$ array $g$ is defined by
$b_\iota(gy)=\sum_{\iota'}S_\nu(g)_{\iota\iota'}b_{\iota'}(y)$: it exists because $b_\iota(gy)=\langle(g^{\mathsf T})^\otimes\omega_\iota,\mathbf w(y)\rangle$
is a $\Z[g]$-combination of the $m_F(y)$, and it is unique because the $b_\iota$ are linearly independent over $\Q(g)$. The Gram matrix
$G_\nu\in M_{I_\nu}(\Z)$ of \cref{p3:def:algform} is defined by $f_\nu(y^{\mathsf T}x)=\sum_{\iota,\iota'}(G_\nu)_{\iota\iota'}b_\iota(x)b_{\iota'}(y)$. For a field
$K$ of characteristic $0$ let $V_\nu(K)\subset T_\nu(K)$ be the $K$-span of the $\mathbf w(y)$, $y\in M_d(K)$, and $\xi_\iota(v)=\langle\omega_\iota,v\rangle$.

We read \cref{p3:def:algform} as the formalisation does: a vector of $W_\nu$ over $K$ is a coordinate vector $\xi\in K^{I_\nu}$ (its value on $b_\iota$ is $\xi_\iota$), the matrix
$g$ acts by $\rho_\nu(g)=\det(g)^{\mathsf e}S_\nu(g)$, and $\|\xi\|_W^2=\xi^{\mathsf H}G_\nu\xi$. The determinant twist does not affect coordinates,
lattices or Gram matrices.

\begin{lemma}[\NumberTag{LIN}]\label{p3:gf:lem:tensor}
Let $K$ be a field of characteristic $0$.
\begin{enumerate}[label=(\alph*)]
\item For $v\in V_\nu(K)$ and $\omega\in T_\nu(K)$, $\langle\omega,v\rangle$ depends only on $\hat\omega$, and equals $\sum_\iota c_\iota\xi_\iota(v)$ if
 $\hat\omega=\sum_\iota c_\iota b_\iota$.
\item $\xi\colon V_\nu(K)\to K^{I_\nu}$ is a bijection with $\xi(\mathbf w(y))=(b_\iota(y))_\iota$, $\xi(g^\otimes v)=S_\nu(g)\xi(v)$ for
 $g\in M_d(K)$, and $\xi(v)^{\mathsf T}G_\nu\xi(w)=\langle v,w\rangle$. Moreover $V_\nu(\C)=V_\nu(\Q)\otimes\C$ and
 $\xi(v)^{\mathsf H}G_\nu\xi(v)=\|v\|^2=\sum_F|\langle e_F,v\rangle|^2$ for $v\in V_\nu(\C)$.
\item $V_\nu(\Q)$ and its orthogonal complement in $T_\nu(\Q)$ are stable under $g^\otimes$ for every $g\in M_d(\Q)$. Hence the orthogonal
 projection $\Pi_\nu$ of $T_\nu(\Q)$ onto $V_\nu(\Q)$ commutes with $g^\otimes$ for all $g\in M_d(\Q)$, and also for $g$ an array of
 indeterminates (as an identity of matrices with polynomial entries); and $\Pi_\nu\otimes\C$ is the Hermitian orthogonal projection onto
 $V_\nu(\C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $y\in M_d(K)$, $\langle\omega,\mathbf w(y)\rangle=\hat\omega(y)$; if $\hat\omega=\hat\omega'$, then $\omega-\omega'$ is orthogonal to all $\mathbf w(y)$,
hence to $V_\nu(K)$. If $\hat\omega=\sum c_\iota b_\iota$, then $\hat\omega=(\sum c_\iota\omega_\iota)^\wedge$, so
$\langle\omega,v\rangle=\sum c_\iota\langle\omega_\iota,v\rangle$.
(b) $\xi_\iota(\mathbf w(y))=\hat\omega_\iota(y)=b_\iota(y)$. The $b_\iota$ are linearly independent over $K$ (a $\Z$-basis of a subgroup of
$\Z[y]$ is $\Q$-linearly independent, and linear independence of polynomials with rational coefficients persists over $K\supset\Q$). If
$\xi(v)=0$, then $\langle\omega,v\rangle=0$ for every $\omega$ by (a) (every $\hat\omega=\sum_F\omega_Fm_F$ lies in the $K$-span of the $b_\iota$), so
$v=0$. If $a\in K^{I_\nu}$ and $\sum_\iota a_\iota\xi_\iota(\mathbf w(y))=0$ for all $y\in M_d(K)$, the polynomial $\sum a_\iota b_\iota$ vanishes on
$K^{d^2}$, so it is $0$ ($K$ is infinite) and $a=0$; hence $\xi$ is onto. Next $g^\otimes\mathbf w(y)=\mathbf w(gy)$ and
$\xi(\mathbf w(gy))=(b_\iota(gy))_\iota=S_\nu(g)\xi(\mathbf w(y))$; extend linearly. By \eqref{p3:gf:eq:pair} and the definition of $G_\nu$,
$\xi(\mathbf w(x))^{\mathsf T}G_\nu\xi(\mathbf w(y))=f_\nu(y^{\mathsf T}x)=\langle\mathbf w(y),\mathbf w(x)\rangle$; extend bilinearly. Both $V_\nu(\C)$ and
$V_\nu(\Q)\otimes\C\subset V_\nu(\C)$ have dimension $\#I_\nu$, so they are equal; $\xi$ commutes with complex conjugation (the $\omega_\iota$ are
rational), so $\xi(v)^{\mathsf H}G_\nu\xi(v)=\xi(\bar v)^{\mathsf T}G_\nu\xi(v)=\langle\bar v,v\rangle=\|v\|^2$.
(c) $g^\otimes\mathbf w(y)=\mathbf w(gy)$ gives stability of $V_\nu(\Q)$ under all $g^\otimes$, in particular under $(g^{\mathsf T})^\otimes$; so for
$w\perp V_\nu(\Q)$ and $v\in V_\nu(\Q)$, $\langle g^\otimes w,v\rangle=\langle w,(g^{\mathsf T})^\otimes v\rangle=0$. As the form is positive definite,
$T_\nu(\Q)=V_\nu(\Q)\oplus V_\nu(\Q)^\perp$ with both summands $g^\otimes$-stable, so $\Pi_\nu g^\otimes=g^\otimes\Pi_\nu$. The entries of
$\Pi_\nu g^\otimes-g^\otimes\Pi_\nu$ are polynomials in the entries of $g$ vanishing on $\Q^{d^2}$, hence zero polynomials. Finally $\Pi_\nu$ is a real
symmetric idempotent with image $V_\nu(\Q)$, so $\Pi_\nu\otimes\C$ is the Hermitian orthogonal projection onto $V_\nu(\Q)\otimes\C=V_\nu(\C)$.
\end{proof}

\medskip\noindent\textbf{2. The Fock pairing and the denominator of the projection.}
On $\Q[y]$ ($y$ a $d\times d$ array) let $\langle p,q\rangle_F=\sum_\alpha\alpha!\,p_\alpha q_\alpha$, where $p=\sum p_\alpha y^\alpha$ and
$\alpha!=\prod_{a,i}\alpha_{ai}!$. It is symmetric, positive definite, and integral on $\Z[y]$. For $x\in M_d(\Q)$ write $p(x\,\cdot)$ for
$y\mapsto p(xy)$.

\emph{Adjointness.} $\langle p,q(x^{\mathsf T}\cdot)\rangle_F=\langle p(x\,\cdot),q\rangle_F$ for $p,q\in\Q[y]$, $x\in M_d(\Q)$. Indeed, for
$\ell_a(y)=\sum_{b,i}a_{bi}y_{bi}$ ($a\in M_d(\Q)$) one has $\ell_a^e=\sum_{|\alpha|=e}\frac{e!}{\alpha!}a^\alpha y^\alpha$, so
$\langle p,\ell_a^e\rangle_F=e!\,p_e(a)$, $p_e$ the homogeneous part of degree $e$; and $\ell_a(x^{\mathsf T}y)=\ell_{xa}(y)$. Hence
$\langle p,\ell_a^e(x^{\mathsf T}\cdot)\rangle_F=e!\,p_e(xa)=\langle p(x\,\cdot),\ell_a^e\rangle_F$. Both sides are linear in $q$, substitution
preserves degrees, distinct degrees are orthogonal, and the $\ell_a^e$ span the homogeneous polynomials of degree $e$ (a homogeneous $q$ of
degree $e$ orthogonal to all of them satisfies $q(a)=0$ for all $a\in\Q^{d^2}$, so $q=0$; the form is nondegenerate). This proves the claim.

\begin{lemma}[\AnalysisTag{REP}]\label{p3:gf:lem:fock}
Let $\nu$ be a weight of $\GL_d$ with $L$ boxes and $c_\nu=\langle f_\nu,f_\nu\rangle_F$. Then $c_\nu\in\Z$, $1\le c_\nu\le(L!)^3$, and
\[ \langle\hat\omega,\hat\omega'\rangle_F=c_\nu\,\langle\Pi_\nu\omega,\Pi_\nu\omega'\rangle\qquad(\omega,\omega'\in T_\nu(\Q)). \]
In particular $c_\nu\langle e_F,\Pi_\nu e_{F'}\rangle=\langle m_F,m_{F'}\rangle_F\in\Z$, i.e.\ $c_\nu\Pi_\nu(T_\nu(\Z))\subset T_\nu(\Z)$.
\end{lemma}

\begin{proof}
\emph{Step 1: $\langle f_\nu,\hat\omega\rangle_F=c_\nu\,\hat\omega(1)$ for $\omega\in T_\nu(\Q)$.} It suffices to take $\omega=e_F$, $\hat\omega=m_F$. Every
monomial of $m_F$ has \emph{row content} (the multiset of first indices of its variables) $\biguplus_jF_j$, and every monomial of $f_\nu$ has row
content $\biguplus_j\{1,\dots,u_j\}$. If $F_j=\{1,\dots,u_j\}$ for all $j$, then $m_F=f_\nu$, $f_\nu(1)=1$, and the claim holds. Otherwise the two
sides vanish. The right side: some $F_j$ contains $a>u_j$, and row $a$ of the identity restricted to the columns $1,\dots,u_j$ is $0$. The left side:
monomials with different row contents are orthogonal, and the row contents differ: for each $i$, $|F_j\cap\{1,\dots,i\}|\le\min(u_j,i)$, so the
number of entries $\le i$ in $\biguplus F_j$ is at most that in $\biguplus\{1,\dots,u_j\}$; equality for all $i$ forces, with $i=u_j$,
$F_j\subset\{1,\dots,u_j\}$, i.e.\ $F_j=\{1,\dots,u_j\}$, for every $j$.

\emph{Step 2: $\langle\hat\omega,\widehat{\mathbf w(x)}\rangle_F=c_\nu\langle\omega,\mathbf w(x)\rangle$ for $x\in M_d(\Q)$.} By \eqref{p3:gf:eq:pair},
$\widehat{\mathbf w(x)}=f_\nu(x^{\mathsf T}\cdot)$, and $\hat\omega(xy)=\langle\omega,x^\otimes\mathbf w(y)\rangle=\widehat{(x^{\mathsf T})^\otimes\omega}(y)$. By
adjointness, symmetry and Step 1,
$\langle\hat\omega,f_\nu(x^{\mathsf T}\cdot)\rangle_F=\langle\widehat{(x^{\mathsf T})^\otimes\omega},f_\nu\rangle_F=c_\nu\langle(x^{\mathsf T})^\otimes\omega,\mathbf w(1)\rangle
=c_\nu\langle\omega,\mathbf w(x)\rangle$.

\emph{Step 3.} Both sides of the identity are bilinear. If $\omega'\perp V_\nu(\Q)$, then $\hat\omega'$ vanishes on $M_d(\Q)$, so $\hat\omega'=0$ and both
sides vanish. If $\omega'=\mathbf w(x)$, Step 2 gives $c_\nu\langle\omega,\mathbf w(x)\rangle=c_\nu\langle\Pi_\nu\omega,\Pi_\nu\mathbf w(x)\rangle$. These
$\omega'$ span $T_\nu(\Q)$. The last claim follows with $\omega=e_F$, $\omega'=e_{F'}$, since $\Pi_\nu$ is symmetric and idempotent.

\emph{Size.} $c_\nu$ is an integer, and $c_\nu\ge1$ because $f_\nu\ne0$ has integer coefficients. Expanding the $C$ determinants, $f_\nu$ is a sum
of $\prod_ju_j!\le L!$ monomials of degree $L$ with coefficients $\pm1$, so its coefficients satisfy $\sum_\alpha|f_\alpha|\le L!$; and $\alpha!\le L!$
for $|\alpha|=L$. Hence $c_\nu=\sum\alpha!f_\alpha^2\le L!\,(\sum|f_\alpha|)^2\le(L!)^3$. (For the empty weight $f_\nu=1$, $c_\nu=1$.)
\end{proof}

\medskip\noindent\textbf{3. Removing leading rows.}
\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}]\label{p3:gf:lem:reduce}
Let $\nu$ be a weight of $\GL_d$ with heights $u_j$, let $0\le p\le\min_ju_j$, let $V''=\langle e_{p+1},\dots,e_d\rangle\cong\Q^{d-p}$ and let $\bar\nu$ be the
weight of $\GL(V'')$ with heights $u_j-p$ (factors $\Lambda^0V''=\Q$ for $u_j=p$). Let $J\colon T_{\bar\nu}(\Q)\to T_\nu(\Q)$,
$\bigotimes_j\omega_j\mapsto\bigotimes_je_1\wedge\dots\wedge e_p\wedge\omega_j$. Then $J$ maps the basis tensor $e_{\bar F}$ to $e_{F}$ with
$F_j=\{1,\dots,p\}\cup\bar F_j$ (so it is isometric and integral), and $\Pi_\nu J=J\Pi_{\bar\nu}$.
\end{lemma}

\begin{proof}
The first claim is clear ($\bar F_j\subset\{p+1,\dots,d\}$, so no sign occurs). (i) $J(V_{\bar\nu})\subset V_\nu$: for $w\in M_{d-p}(\Q)$ (columns in
$V''$), $J\mathbf w(w)=\mathbf w(z)$ with $z$ the matrix with columns $e_1,\dots,e_p,w_1,\dots,w_{d-p}$. (ii) $J(V_{\bar\nu}^\perp)\perp V_\nu$: let
$\bar v\perp V_{\bar\nu}$ and $z\in M_d(\Q)$, $z=\left(\begin{smallmatrix}A&B'\\ C'&D\end{smallmatrix}\right)$ with $A$ of size $p\times p$. Then
$\langle J\bar v,\mathbf w(z)\rangle=\langle\bar v,J^{\mathsf T}\mathbf w(z)\rangle$, where $J^{\mathsf T}$ sends $e_F$ to $e_{\bar F}$,
$\bar F_j=F_j\smallsetminus\{1,\dots,p\}$, if $\{1,\dots,p\}\subset F_j$ for all $j$, and to $0$ otherwise. If $\det A\ne0$, let
$u=\left(\begin{smallmatrix}1&-A^{-1}B'\\0&1\end{smallmatrix}\right)$; it is upper unitriangular, so each $(zu)_1\wedge\dots\wedge(zu)_{u_j}$ equals
$z_1\wedge\dots\wedge z_{u_j}$ and $\mathbf w(zu)=\mathbf w(z)$. Now $zu=\left(\begin{smallmatrix}A&0\\C'&D'\end{smallmatrix}\right)$, $D'=D-C'A^{-1}B'$: its
columns after the $p$-th lie in $V''$, and $(zu)_1\wedge\dots\wedge(zu)_p=\det(A)\,e_1\wedge\dots\wedge e_p+$ (terms $e_S$ with $S\not\supset\{1,\dots,p\}$). Hence
$J^{\mathsf T}\mathbf w(z)=\det(A)^C\,\mathbf w(D')\in V_{\bar\nu}$ and $\langle J\bar v,\mathbf w(z)\rangle=0$. The polynomial
$z\mapsto\langle J\bar v,\mathbf w(z)\rangle$ vanishes where $\det A\ne0$, so it vanishes identically. By (i), (ii) and
$T_{\bar\nu}=V_{\bar\nu}\oplus V_{\bar\nu}^\perp$, $\Pi_\nu J=J\Pi_{\bar\nu}$.
\end{proof}

\medskip\noindent\textbf{4. Branching for one place.}
\begin{proposition}[\NumberTag{ABS}]\label{p3:gf:prop:branch}
Let $n\ge1$ and let $\lambda$ be a weight of $\GL_{n+1}$ with heights $u_1,\dots,u_C\in\{1,\dots,n\}$ and exponent $\mathsf e$. Let
$\{1,\dots,C\}=\mathsf S\sqcup\mathsf K$ (the columns that are \emph{shortened}, resp.\ \emph{kept}) and $p\ge0$ be such that $p+1\le u_j\le n-1$ for
$j\in\mathsf K$, and $u_j=1$ or $u_j\ge p+1$ for $j\in\mathsf S$. Let $\mu$ be the weight of $\GL_n$ with heights $u_j-1$ ($j\in\mathsf S$, $u_j\ge2$),
$u_j$ ($j\in\mathsf K$) and exponent $\mathsf e$, and $\bar\mu$ the weight of $\GL_{n-p}$ with heights $u_j-1-p$ ($j\in\mathsf S$, $u_j\ge p+2$) and
$u_j-p$ ($j\in\mathsf K$) (columns of height $0$ are omitted: they are factors $\Lambda^0=\Q$); let $L$ be the number of boxes of $\bar\mu$ and $c=c_{\bar\mu}$ (\cref{p3:gf:lem:fock}). There is
$B\in M_{I_\mu\times I_\lambda}(\Z)$ with
\begin{enumerate}[label=(\alph*)]
\item $B\,S_\lambda(\diag(g,s))=s^{\#\mathsf S}S_\mu(g)\,B$ in $M(\Z[g,s])$ ($g$ an $n\times n$ array of indeterminates, $s$ an indeterminate); hence
 $B\rho_\lambda(\diag(g,s))=s^{\#\mathsf S+\mathsf e}\rho_\mu(g)B$ for $g\in\GL_n(R)$, $s\in R^\times$, $R$ any commutative ring;
\item $\|B\xi\|_W\le c\,\|\xi\|_W$ for $\xi\in\C^{I_\lambda}$, and $1\le c\le(L!)^3$;
\item $B\ne0$;
\item $\#\mathsf S+\mathsf e=|\lambda|-|\mu|$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $V=\Q^{n+1}=V'\oplus\Q e_{n+1}$, $V'=\Q^n$. Every column of $\mu$ has height $\ge p$, and $\bar\mu$ is $\mu$ with its first $p$ rows removed.

\emph{The truncation $\partial$.} For $j\in\mathsf S$ let $\partial_j\colon\Lambda^{u_j}V\to\Lambda^{u_j-1}V'$ be $\omega'\wedge e_{n+1}\mapsto\omega'$,
$\Lambda^{u_j}V'\mapsto0$; for $j\in\mathsf K$ let $\partial_j\colon\Lambda^{u_j}V\to\Lambda^{u_j}V'$ kill the $e_{F_j}$ with $n+1\in F_j$ and fix the others.
Put $\partial=\bigotimes_j\partial_j\colon T_\lambda\to T_\mu$. It maps each $e_F$ to $0$ or to a basis tensor, injectively on those not killed; so
$\|\partial\omega\|\le\|\omega\|$ and $\partial(T_\lambda(\Z))\subset T_\mu(\Z)$. Checking on $\omega'\wedge e_{n+1}$ and on $\Lambda^{u_j}V'$,
\begin{equation}\label{p3:gf:eq:trunc}
\partial\circ\diag(g,s)^\otimes=s^{\#\mathsf S}\,g^\otimes\circ\partial\qquad(g\in M_n(R),\ s\in R).
\end{equation}
Let $\tilde B=c\,\Pi_\mu\partial$ on $V_\lambda(\Q)$, and let $B\in M_{I_\mu\times I_\lambda}(\Q)$ be its matrix in the coordinates $\xi$, i.e.\
$\xi_\mu(\tilde Bv)=B\xi_\lambda(v)$; it does not depend on choices other than the basis.

\emph{(a) over $\Q$.} For $g\in M_n(\Q)$, $s\in\Q$, $v\in V_\lambda(\Q)$: by \eqref{p3:gf:eq:trunc} and \cref{p3:gf:lem:tensor}(c),
$\tilde B\diag(g,s)^\otimes v=s^{\#\mathsf S}g^\otimes\tilde Bv$; by \cref{p3:gf:lem:tensor}(b), $BS_\lambda(\diag(g,s))=s^{\#\mathsf S}S_\mu(g)B$. Both sides
have entries in $\Q[g,s]$ and agree on $\Q^{n^2+1}$, so they agree as polynomials. Once $B$ is shown integral, this is an identity in $\Z[g,s]$; it
specialises to every $R$, and multiplying by $\det(\diag(g,s))^{\mathsf e}=\det(g)^{\mathsf e}s^{\mathsf e}$ gives the second form.

\emph{(b).} Extend scalars to $\C$ ($V_\lambda(\C)=V_\lambda(\Q)\otimes\C$). For $\xi\in\C^{I_\lambda}$ let $v=\xi_\lambda^{-1}(\xi)\in V_\lambda(\C)$; by \cref{p3:gf:lem:tensor}(b),(c),
$\|B\xi\|_W=\|c\,\Pi_\mu\partial v\|\le c\|v\|=c\|\xi\|_W$. The bounds on $c$ are \cref{p3:gf:lem:fock}.

\emph{The extremal tensor.} Let $F^*$ be the filling of $\mu$ with $F^*_j=\{2,\dots,u_j\}$ ($j\in\mathsf S$) and $F^*_j=\{1,\dots,u_j\}$ ($j\in\mathsf K$).
We claim $\omega^*:=c\,\Pi_\mu e_{F^*}\in T_\mu(\Z)$. Let $\sigma$ be the permutation of $\{1,\dots,n\}$ with $\sigma(i)=i-1$ for $2\le i\le p+1$,
$\sigma(1)=p+1$, $\sigma(i)=i$ for $i>p+1$, and $w_\sigma$ its permutation matrix. Then $w_\sigma^\otimes e_{F^*}=\pm e_{\sigma F^*}$ with
$\sigma F^*_j=\{1,\dots,p\}\cup\{p+2,\dots,u_j\}$ ($j\in\mathsf S$) and $\{1,\dots,u_j\}$ ($j\in\mathsf K$); every column contains $\{1,\dots,p\}$, so
$e_{\sigma F^*}=Je_{\bar F}$ for a filling $\bar F$ of $\bar\mu$ (\cref{p3:gf:lem:reduce} for $\nu=\mu$, $d=n$). By \cref{p3:gf:lem:tensor}(c),
\cref{p3:gf:lem:reduce} and \cref{p3:gf:lem:fock} (for $\bar\mu$),
$\omega^*=\pm(w_\sigma^{-1})^\otimes J\bigl(c\,\Pi_{\bar\mu}e_{\bar F}\bigr)\in T_\mu(\Z)$.

\emph{Integrality.} Fix $\iota'\in I_\mu$ and $\omega'_{\iota'}\in T_\mu(\Z)$ with $\hat\omega'_{\iota'}=b'_{\iota'}$ (the standard basis of $\mu$). Let
$\theta=c\,\partial^{\mathsf T}\Pi_\mu\omega'_{\iota'}\in T_\lambda(\Q)$ and $Q=\hat\theta$, so $Q(y)=\langle\omega'_{\iota'},c\,\Pi_\mu\partial\,\mathbf w(y)\rangle$ for an
$(n+1)\times(n+1)$ array $y$ of indeterminates; $Q$ is a rational combination of the $m_F$, homogeneous of degree $\sum_ju_j$. We show $Q\in\Z[y]$.
Write $r_i=y_{n+1,i}$ and let $\beta\in M_{n+1}(\Z[y])$ be upper triangular with $\beta_{11}=1$, $\beta_{ii}=r_1$ and $\beta_{1i}=-r_i$ for $i\ge2$, all other
entries $0$. The columns of $w=y\beta$ are $w_1=y_1$ and $w_i=r_1y_i-r_iy_1$, so the last row of $w$ is $(r_1,0,\dots,0)$, and
$w_1\wedge\dots\wedge w_u=\det(\beta_{ab})_{a,b\le u}\,y_1\wedge\dots\wedge y_u=r_1^{u-1}y_1\wedge\dots\wedge y_u$; so $\mathbf w(w)=r_1^D\mathbf w(y)$ with
$D=\sum_j(u_j-1)$. On the other hand $w_i=w'_i+\delta_{i1}r_1e_{n+1}$ with $w'_i\in V'\otimes\Z[y]$, and
$\partial_j(w_1\wedge\dots\wedge w_{u_j})=(-1)^{u_j-1}r_1\,w'_2\wedge\dots\wedge w'_{u_j}$ for $j\in\mathsf S$,
$=w'_1\wedge\dots\wedge w'_{u_j}$ for $j\in\mathsf K$. With $Z\in M_n(\Z[y])$ the matrix with columns $w'_1,\dots,w'_n$ this says
$\partial\mathbf w(w)=\epsilon\,r_1^{\#\mathsf S}Z^\otimes e_{F^*}$, $\epsilon=\pm1$. By \cref{p3:gf:lem:tensor}(c) in its polynomial form,
\[ r_1^D\,Q(y)=\langle\omega'_{\iota'},c\,\Pi_\mu\partial\,\mathbf w(w)\rangle=\epsilon\,r_1^{\#\mathsf S}\langle\omega'_{\iota'},Z^\otimes\omega^*\rangle\in\Z[y]. \]
As $r_1$ is one of the indeterminates, the coefficient of $y^\alpha$ in $Q$ is that of $y^\alpha r_1^D$ in $r_1^DQ$, so $Q\in\Z[y]$.

Now $Q$ lies in $D_\lambda(\Q)=D_\lambda(\Z)\otimes\Q$ and in the group $A_\Z(n+1,r)$ of polynomials with integer coefficients homogeneous of degree
$r=\sum_ju_j$ (in the transposed array). By Green, $D_{\lambda,\Z}$ is a direct summand of $A_\Z(n+1,r)$ as a $\Z$-module
\cite[Remark after (4.7c), p.~60; $A_\Z(n,r)$ is defined in \S2.5, p.~26]{Green1980} (hypotheses: $\lambda$ is a partition of $r$ with at most
$n+1$ parts, as all heights are $\le n$; Green's bideterminants are our $m_F$ in the array $y^{\mathsf T}$). Write $A_\Z(n+1,r)=D_\lambda(\Z)\oplus C$
and $Q=q_1+q_2$ accordingly; for some integer $a\ge1$, $aQ\in D_\lambda(\Z)$, so $aq_2\in D_\lambda(\Z)\cap C=0$ and $Q\in D_\lambda(\Z)$. Thus
$Q=\sum_\iota B'_{\iota'\iota}b_\iota$ with $B'_{\iota'\iota}\in\Z$, and for $v\in V_\lambda(\Q)$, by \cref{p3:gf:lem:tensor}(a),
\[ \xi_\mu(\tilde Bv)_{\iota'}=\langle\omega'_{\iota'},c\,\Pi_\mu\partial v\rangle=\langle\theta,v\rangle=\sum_\iota B'_{\iota'\iota}\,\xi_\lambda(v)_\iota . \]
Hence $B=B'$ is integral.

\emph{(c).} Let $y_0\in M_{n+1}(\Q)$ have columns $e_1+e_{n+1},e_2,\dots,e_n,0$. The computation above with $r_1=1$, $r_i=0$ ($i\ge2$), $\beta=1$,
$Z=1$ gives $\partial\mathbf w(y_0)=\pm e_{F^*}$, so $\tilde B\mathbf w(y_0)=\pm c\,\Pi_\mu e_{F^*}$. For $z\in M_n(\Q)$,
$\langle\Pi_\mu e_{F^*},\mathbf w(z)\rangle=\langle e_{F^*},\mathbf w(z)\rangle=m_{F^*}(z)$, a product of minors on sets of distinct rows, hence a non-zero
polynomial; so $\Pi_\mu e_{F^*}\ne0$, $\tilde B\ne0$ on $V_\lambda(\Q)$, and $B\ne0$.

\emph{(d).} The entries of $\lambda$ are $\lambda_q=\mathsf e+\#\{j:u_j>q\}$, $0\le q\le n$, so $|\lambda|=(n+1)\mathsf e+\sum_ju_j$; likewise
$|\mu|=n\mathsf e+\sum_{\mathsf S}(u_j-1)+\sum_{\mathsf K}u_j$. Subtract.
\end{proof}

\medskip\noindent\textbf{5. The weights of the chain; proof of \cref{p3:gf:prop:T6}.}
Fix $\tau$ and write $h=r^8=\Delta/2$, $k^\circ=h-\frac{t+1}2$ (an integer, $t+1=5r+1$ being even, and $\ge0$). By Part~IV, Definition
\xlab{IV:def:chain}(ii) the columns of $\lambda_\tau$ are: $a_\tau$ of height $1$; $c_\tau(k)=\kappa_1(\tau)-\frac{n_1}2=\kappa(\tau)+3h-\frac{k+t+1}2$
of height $k$; and $2h-(t+1)$ of each height $k+l(t+1)$, $1\le l\le m-1$ (these are the heights $u<n_m$ with $u>k$, $u\equiv k$ mod $t+1$; recall
$n_m=k+m(t+1)$, and $k\ge2$ is even, so $1\ne k$). Declare \emph{kept} exactly $k^\circ$ of the columns of each height $k+l(t+1)$, $0\le l\le m-1$, and
\emph{shortened} all others. This is possible: $k^\circ\le2h-(t+1)$, and $k^\circ\le c_\tau(k)$ because $\kappa(\tau)+2h\ge k/2$. The weight $\mu$ of
\cref{p3:gf:prop:branch} then has the following columns: $c_\tau(k)-k^\circ=\kappa(\tau)+2h-\frac k2$ of height $k-1$; $2h-(t+1)-k^\circ=k^\circ$ of
each height $k-1+l(t+1)$, $1\le l\le m-1$; $k^\circ$ of each height $k+l(t+1)$, $0\le l\le m-1$ (the columns of height $1$ disappear); and
exponent $\mathsf e_\tau$. This is $\lamo_\tau$ of \cref{p3:def:Theta}(a) (there $h-\frac{t+1}2=k^\circ$, and
$e^\circ_\tau=\frac{r+(m-1)t}2-\kappa_m(\tau)=\lfloor n_{m-1}/2\rfloor-\kappa_m(\tau)=\mathsf e_\tau$ since $n_{m-1}=r+(m-1)t$). The hypotheses of
\cref{p3:gf:prop:branch} hold with $n=n_m-1$ and $p=k-1$: all heights lie in $\{1,\dots,n_m-(t+1)\}\subset\{1,\dots,n\}$; kept heights are
$\ge k=p+1$ and $\le n_m-(t+1)\le n-1$; shortened heights are $1$ or $\ge k$. The reduced weight $\bar\mu_\tau$ has $k^\circ$ columns of each height
$l(t+1)+1$, $0\le l\le m-1$, and $k^\circ$ of each height $l(t+1)$, $1\le l\le m-1$ (the $\kappa(\tau)+2h-\frac k2$ columns of height $k-1=p$ and the
columns of height $1$ of $\lambda$ have disappeared). Its number of boxes is
\[ L_\tau=k^\circ\bigl(m+(t+1)m(m-1)\bigr)\le h\,(t+1)\,m^2 , \]
independent of $\tau$. Let $B_\tau$ be the matrix of \cref{p3:gf:prop:branch} and $c_\tau=c_{\bar\mu_\tau}$.

\emph{All places.} For a family of weights the objects of \S1 are tensor products over $\tau$: $T_\lambda=\bigotimes_\tau T_{\lambda_\tau}$,
$\mathbf w(y)=\bigotimes_\tau\mathbf w(y_\tau)$, the basis is $b_\iota=\prod_\tau b_{\iota_\tau}$, $S_\lambda(g)=\bigotimes_\tau S_{\lambda_\tau}(g_\tau)$, and
$G_\lambda=\bigotimes_\tau G_{\lambda_\tau}$ (the kernel is $\prod_\tau f_{\lambda_\tau}(y_\tau^{\mathsf T}x_\tau)$, and the coefficients are unique because the
$b_\iota(x)b_{\iota'}(y)$ are linearly independent). Put $B=\bigotimes_\tau B_\tau$ (Kronecker product); it is integral. (i) follows by tensoring
\cref{p3:gf:prop:branch}(a) over $\tau$, with $\beta_\tau=\#\mathsf S_\tau+\mathsf e_\tau=|\lambda_\tau|-|\lamo_\tau|$ by (d); the unitary form is the case
$R=\C$, $g_\tau=\overline{\tau(g)}$, $z_\tau=\overline{\tau(z)}$ of the conjugate action of \cref{p3:def:algform}. (iii): a Kronecker product of non-zero
matrices is non-zero. (ii): the Weyl norm of the family is the norm of $\bigotimes_\tau V_{\lambda_\tau}(\C)$, and the operator norm of a tensor product
of operators is at most the product of their norms, so $\|B\xi\|_W\le c\|\xi\|_W$ with $c=\prod_\tau c_\tau\le\prod_\tau(L_\tau!)^3\le(L!)^3$,
$L=\sum_\tau L_\tau\le f\,h\,(t+1)\,m^2$. By Part~II, Definition~\texttt{def:data} (R1), (R2) and Lemma~\texttt{lem:data-basic}(i): $f\le x^{12}$,
$h=r^8\le3^8x^{40}$, $t+1=5r+1\le6r\le18x^5$, $m^2\le4x$, and $x\ge e^{10^{16}}$. Hence $L\le4\cdot18\cdot3^8\,x^{58}<x^{59}$, and
\[ \|B\|^2\le c^2\le(L!)^6\le L^{6L}=e^{6L\log L}\le e^{6\cdot59\,x^{59}\log x}\le e^{x^{60}}\le e^{x^{70}} . \]

\emph{The exponent.} $\#\mathsf S_\tau=a_\tau+c_\tau(k)-k^\circ+(m-1)k^\circ=a_\tau+\kappa(\tau)+2h-\frac k2+(m-1)k^\circ$, and
$\mathsf e_\tau=\frac{k+(m-1)(t+1)}2-\kappa(\tau)-(2m+1)h$ ($\kappa_m=\kappa+(2m+1)h$). Since $(m-1)k^\circ=(m-1)h-\frac{(m-1)(t+1)}2$, the sum is
$\beta_\tau=a_\tau+(2+(m-1)-(2m+1))h=a_\tau-mh=a_\tau-m\Delta/2$. This completes the proof of \cref{p3:gf:prop:T6}, hence of (T6). \qed
  \end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Doubling interface]\label{p3:lem:doubling}
Let $S$, $T$ be spaces of ranks $n$, $n'$, $S^-$ the space $S$ with the negated form, $W=S\oplus S^-$, and embed $\U(S)\times\U(S)\subset\U(W)$ by
$(g_1,g_2)\mapsto\diag(g_1,g_2)$ (an element of $\U(S)$ is also one of $\U(S^-)$). Let $a$, $b$ be automorphic characters of $\U(1)$ and
$\omega=\Wrep_{a,b}$ the Weil representation of the pair $(S,T)$ of \cref{p3:def:weilrep}(b) ($a$ on $\det$ of $\U(T)$, $b$ on $\det$ of $\U(S)$).
Let $\omega_W=\Wrep_{\upsilon^n,1}$ be the Weil representation of the pair $(W,T)$, with $\upsilon^n$ on $\det$ of $\U(T)$ (the rule of
\cref{p3:def:weilrep}(c) with $\nu=1$: $\lfloor\mathrm{rk}\,W/2\rfloor=n$) and the trivial character on $\det$ of $\U(W)$; it acts on
$\cS(\Hom(W,T)(\Ah))=\cS(\Hom(S,T)(\Ah))\widehat\otimes\cS(\Hom(S^-,T)(\Ah))$. Then:
\begin{enumerate}[label=(\alph*)]
\item There is a conjugate-linear topological isomorphism $\phi\mapsto\phi^-$ of $\cS(\Hom(S,T)(\Ah))$ onto $\cS(\Hom(S^-,T)(\Ah))$ with
 $\theta(\phi^-)=\overline{\theta(\phi)}$ for the theta functionals, such that for $g_1,g_2\in\U(S)(\Ah)$, $h\in\U(T)(\Ah)$ and data $\phi,\phi'$,
 \[
 \omega_W\bigl(\diag(g_1,g_2),h\bigr)\bigl(\phi\otimes\phi'^-\bigr)=b(\det g_1)\,b(\det g_2)^{-1}\upsilon^{n'}(\det g_2)\;
 \bigl(\omega(g_1,h)\phi\bigr)\otimes\bigl(\omega(g_2,h)\phi'\bigr)^- .
 \]
 Moreover the transport intertwines the Heisenberg representations: $\varrho^-(y)\phi^-=(\varrho(y)\phi)^-$ for $y\in\Hom(S,T)(\Ah)=\Hom(S^-,T)(\Ah)$ (the same
 adelic vector space), $\varrho$, $\varrho^-$ the Heisenberg representations underlying the Weil representations of $(S,T)$ and $(S^-,T)$; and
 $y=(y_1,y_2)\in\Hom(W,T)(\Ah)=\Hom(S,T)(\Ah)\oplus\Hom(S^-,T)(\Ah)$ acts on $\phi\otimes\phi'$ by $\varrho(y_1)\phi\otimes\varrho^-(y_2)\phi'$.
 In particular, on $1\times1\times\U(T)$ the restriction of $\omega_W$ is $\omega\otimes\overline\omega$ for every $a$, $b$; on
 $\U(S)\times\U(S)$ it is $\omega\otimes\overline\omega$ twisted by the character $(g_1,g_2)\mapsto b(\det g_1)\,(b^{-1}\upsilon^{n'})(\det g_2)$, which
 is trivial on the diagonal $g_1=g_2$ only if $\upsilon^{n'}$ is trivial on $\det\U(S)(\Ah)$.
\item For a Lagrangian $L_0\subset W$ with stabiliser $P$ and a complementary Lagrangian $L'_0$, the Schr\"odinger model on
 $\cS(\mathbb Y(\Ah))$, $\mathbb Y=L'_0\otimes T$ (the maps $W\to T$ vanishing on $L'_0$), in which $\mathbb L=L_0\otimes T$ acts by multiplications, gives, for $\Phi$ with $\widehat\Phi\in\cS(\mathbb Y(\Ah))$, the section
 $f_\Phi(x)=(\omega_W(x,1)\widehat\Phi)(0)$, $x\in\U(W)(\Ah)$, of a degenerate principal series of $\U(W)(\Ah)$ induced from $P$, at $s_0=(n'-n)/2$:
 $f_\Phi(px)=\chi(\det a(p))\,|\det a(p)|_{\Ah_E}^{n'/2}f_\Phi(x)$ for $p\in P(\Ah)$, where $a(p)$ is the action of $p$ on $L_0$ and $\chi$ is a unitary character of
 $\Ah_E^\times/E^\times$; in particular $f_\Phi(px)=f_\Phi(x)$ if $p\in P(E)$ or if $a(p)$ is unipotent at every place.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the construction of \cref{p3:gf:subsec:construction}. Let $S=(J,x)$ have signs $\varepsilon$, and fix $\nu\in\Ohat^\times$ with $\nu\bar\nu=-1$
(\cref{p3:def:space}); then $S^-=(-J,x^-)$ with $x^-_\infty=x_\infty$, $x^-_f=x_f\nu$ is a space with signs $-\varepsilon$, and $W=S\oplus S^-$ is the
space $(\diag(J,-J),\diag(x,x^-))$. An element $g$ of $\U(S)=\U(S^-)$ has the same matrix in the frames of $S$ and of $S^-$ ($\nu$ is a scalar).
Write $\mathcal W=\mathcal W_{\Hom(S,T)}$, $\mathcal W^-=\mathcal W_{\Hom(S^-,T)}$; both are $M_{n'\times n}(\Ah_E)$, with Hermitian forms $h$ and $h^-$,
where $h^-=-h$ at the infinite places and $h^-=h$ at the finite places (frame coordinates, \cref{p3:gf:def:omegaV}).

\emph{Step 1: the transport.} Let $\varphi\colon\mathcal W^-\to\mathcal W$ be $X\mapsto X\nu^{-1}$ (multiplication of the finite components by $\nu^{-1}$, identity at
the infinite places). At the infinite places $h(\varphi X,\varphi Y)=-h^-(X,Y)$; at the finite places $h(X\nu^{-1},Y\nu^{-1})=(\nu\bar\nu)^{-1}h^-(X,Y)=-h^-(X,Y)$.
So $\beta(\varphi X,\varphi Y)=\beta^-(X,Y)^{-1}=\overline{\beta^-(X,Y)}$. The vacua agree: the Gaussian factor does not involve the signs, $\nu$ is a unit so
$\varphi$ preserves $\alpha M(\Ohat)$, and on it $\psiA_f(-\tfrac14\langle X\nu^{-1},X\nu^{-1}\rangle)=\psiA_f(\tfrac14\langle X,X\rangle)=\psiA_f(-\tfrac14\langle X,X\rangle)$, the
finite vacuum being real (it is $\pm1$ on the lattice, proof of \cref{p3:gf:lem:weilfix}). By \cref{p3:gf:lem:transport} (conjugate case),
$\phi^-:=\overline{\phi\circ\varphi}$ defines a conjugate-linear isometric bijection $\Sm(\Hom(S,T))\to\Sm(\Hom(S^-,T))$ with $(\phi^0)^-=\phi^0$, $\langle\phi^-,\phi'^-\rangle=\overline{\langle\phi,\phi'\rangle}$
and $\varrho^-(X)\phi^-=(\varrho(\varphi X)\phi)^-$. Coordinate-free, $\varphi$ is the identity of $\Hom(S,T)(\Ah)=\Hom(S^-,T)(\Ah)$ (the frames of $S$ and
$S^-$ differ by $\nu$), which is the Heisenberg clause of (a). The rational vectors correspond: $\Lambda^-=\{x_T^{-1}Ax^-\}$ and $\varphi(x_T^{-1}Ax^-)=x_T^{-1}Ax$.

\emph{Step 2: the theta functional.} $\ell=\overline{\theta\circ(\,\cdot\,)^{-,-1}}$, i.e.\ $\ell(\phi^-)=\overline{\theta(\phi)}$, is a bounded linear form on
$\Sm(\Hom(S^-,T))$; it is rationally invariant because $\varphi(\Lambda^-)=\Lambda$, and $\Mean|\ell(\varrho^-(X)\phi^0)|^2=\Mean|\theta(\varrho(\varphi X)\phi^0)|^2=1$
($\varphi$ induces an isomorphism of the compact quotients, preserving the Haar probability measures). So $\ell$ is a theta functional
(\cref{p3:gf:def:thetafunctional}), and we choose $\theta_{\Hom(S^-,T)}=\ell$ (allowed by \cref{p3:gf:prop:theta}(b)); then $\theta(\phi^-)=\overline{\theta(\phi)}$.
For $\Hom(W,T)=\Hom(S,T)\oplus\Hom(S^-,T)$ we choose $\theta_{\Hom(W,T)}=\theta\otimes\theta^-$ (\cref{p3:gf:lem:thetasum}).

\emph{Step 3: multipliers under negation.} Let $k\in\U(\Hom(S,T))(\Ah)$, regarded also as an element of $\U(\Hom(S^-,T))(\Ah)$ (same matrix; it commutes with
$\varphi$, which is scalar). We claim
\begin{equation}\label{p3:gf:eq:negmult}
\Delta^-(k)=\upsilon(\det k)^{-1}\,\overline{\Delta(k)} ,
\end{equation}
$\Delta,\Delta^-$ the multipliers of \cref{p3:gf:subsubsec:realisation} for the two signs. \emph{Archimedean places.} The coordinates of sign $-1$ for $\Hom(S^-,T)$ are those of sign $+1$
for $\Hom(S,T)$, so $\Delta^-_\tau(k)=\overline{\det p_\tau}$ with $p_\tau$ the positive block of $k_\tau$, while $\Delta_\tau(k)=\overline{\det d_\tau}$. For $u\in\U(\diag\varepsilon)$,
$u^{-1}=\diag(\varepsilon)u^{\mathsf H}\diag(\varepsilon)$, whose negative block is $d^{\mathsf H}$; by Jacobi's complementary-minor identity, $\det(\text{negative block of }u^{-1})=\det p/\det u$.
Hence $\det p=\det u\,\overline{\det d}$, and $\Delta^-_\tau(k)=\overline{\det k_\tau}\,\det d_\tau=(\det k_\tau)^{-1}\overline{\Delta_\tau(k)}$ ($|\det k_\tau|=1$).
\emph{Finite places.} $\Delta^-_f=\Delta_f$ (same matrix, same lattice). With $wL=L\cap k^{-1}L$, $\overline{\Delta_f(k)}=\upsilon(\det w)^{-1}|\det w|^{-1/2}$, so
\eqref{p3:gf:eq:negmult} at the finite places is $\upsilon(\det w)^2\upsilon(\det k_f)=1$, a product of local identities. At an inert place, $\det k_v$ is a unit ($N(\det k_v)=1$) and, writing
$k_v^{-1}=aDb$ with $a,b\in\GL_N(\cO_v)$, $D=\diag(\varpi^{d_i})$, $\sum d_i=0$, we have $L\cap k_v^{-1}L=a\,\diag(\varpi^{\max(d_i,0)})L$, so $\upsilon(\det w_v)=(-1)^{\sum\max(d_i,0)}$ by
\cref{p3:def:weildata}(c)(iii) and its square is $1$. At a split place $v=w\bar w$, $k_v=(A,B)$ with $A\in\GL_N(E_w)$ and $B\in\GL_N(E_{\bar w})$ determined by unitarity, with
$\ord\det B=-\ord\det A=:-d$; write $c=\upsilon(\varpi_w)$, so $\upsilon(\varpi_{\bar w})=\upsilon(\overline{\varpi_w})=c^{-1}$ by (i). If $A$ has elementary divisors $\varpi_w^{a_i}$, then
$B^{-1}$ has elementary divisors $\varpi_{\bar w}^{a_i}$, and $\ord_w\det w_v=\sum\max(-a_i,0)$, $\ord_{\bar w}\det w_v=\sum\max(a_i,0)$; hence $\upsilon(\det w_v)=c^{-\sum a_i}=c^{-d}$, while
$\upsilon(\det k_v)=c^{d}c^{d}=c^{2d}$. In both cases the local identity holds. Finally $\upsilon(\det k)=\prod_\tau\det k_\tau\cdot\upsilon(\det k_f)$ by \cref{p3:def:weildata}(c)(ii)
($\det k_\tau$ has modulus one), which gives \eqref{p3:gf:eq:negmult}.

\emph{Step 4: the action under negation.} For $f\in\Sm(\Hom(S,T))$, by the definition of $\omega$ (\cref{p3:gf:def:multaction}), the conjugate-linearity of $(\cdot)^-$, Step 1
and $\mu\circ\varphi=\mu^-$:
\[
(\omega(k)f)^-=\overline{\Delta(k)}\int\overline{f(y)}\,(\varrho(ky)\phi^0)^-\,dy=\overline{\Delta(k)}\int f^-(y')\,\varrho^-(ky')\phi^0\,dy'=\frac{\overline{\Delta(k)}}{\Delta^-(k)}\,\omega^-(k)f^- ,
\]
so by \eqref{p3:gf:eq:negmult}, $\omega^-(k)f^-=\upsilon(\det k)^{-1}(\omega(k)f)^-$. For $k=\mathbf i(g,h)$, $\det k=\det h^{\,n}\det g^{-n'}$, so
$\upsilon(\det k)^{-1}=\upsilon^{n'}(\det g)\upsilon^{-n}(\det h)$.

\emph{Step 5: the sum, and (a).} $\Hom(W,T)$ is the orthogonal sum of $\Hom(S,T)$ and $\Hom(S^-,T)$, and $\mathbf i_{W,T}(\diag(g_1,g_2),h)$ acts factorwise as
$(\mathbf i(g_1,h),\mathbf i(g_2,h))$. The multiplier of a block-diagonal element is the product of the multipliers of the blocks (at the infinite places the negative block is
block-diagonal; at the finite places $u$ may be chosen block-diagonal). By \cref{p3:gf:lem:sum}(b), $\omega_{\Hom(W,T)}(\mathbf i_{W,T}(\diag(g_1,g_2),h))(\phi\otimes\phi'^-)
=\omega(\mathbf i(g_1,h))\phi\otimes\omega^-(\mathbf i(g_2,h))\phi'^-$. Now insert the characters (\cref{p3:def:weilrep}(b)): $\omega_W=\Wrep_{\upsilon^n,1}$ contributes
$\upsilon^n(\det h)$; $\omega(\mathbf i(g_1,h))=a(\det h)^{-1}b(\det g_1)\Wrep_{a,b}(g_1,h)$; and by Step 4 and $|a|=|b|=1$,
\begin{equation*}
    \begin{aligned}
\omega^-(\mathbf i(g_2,h))\phi'^- &= \upsilon^{n'}(\det g_2)\upsilon^{-n}(\det h)\bigl(a(\det h)^{-1}b(\det g_2)\Wrep_{a,b}(g_2,h)\phi'\bigr)^-\\
&=\upsilon^{n'}(\det g_2)\upsilon^{-n}(\det h)\,a(\det h)\,b(\det g_2)^{-1}\bigl(\Wrep_{a,b}(g_2,h)\phi'\bigr)^- .
    \end{aligned}
\end{equation*}
Multiplying, the factors in $\det h$ cancel and the factor is $b(\det g_1)b(\det g_2)^{-1}\upsilon^{n'}(\det g_2)$, which is the formula of (a). The Heisenberg action of
$y=(y_1,y_2)$ is \cref{p3:gf:lem:sum}(a), and the remaining sentences of (a) are specialisations ($g_1=g_2=1$, resp.\ $h=1$).

\emph{(b).} Write $\omega=\omega_W(\cdot,1)$ for the action of $\U(W)(\Ah)$, and $x\cdot X=Xx^{-1}$ for its action on $\mathbb W=\Hom(W,T)(\Ah)$ (so
$\omega(x)\varrho(X)\omega(x)^{-1}=\varrho(x\cdot X)$ by (B2)); $\langle\!\langle\ ,\ \rangle\!\rangle$ is the symplectic form of $\mathbb W$ with
$\beta(X,Y)=\psiA(\frac12\langle\!\langle X,Y\rangle\!\rangle)$ (\cref{p3:gf:subsubsec:realisation}). Subspaces of $\Hom(W,T)$ defined over $E$ are written in rational coordinates
and identified with their images in the frame coordinates, as in the proof of (a); on rational maps $\langle\!\langle X,Y\rangle\!\rangle=\mathrm{Tr}_{E/\Ep}(\jmath\,\mathrm{tr}(Y^\dagger X))$,
$\dagger$ the adjoint for the forms of $W$ and $T$. Let $L_0$, $L'_0$ be the two Lagrangians and put
\[
\mathbb L=\{X:X|_{L_0}=0\}=L_0\otimes T,\qquad \mathbb Y=\{X:X|_{L'_0}=0\}=L'_0\otimes T
\]
(maps $W\to T$; the identification $W\otimes T\to\Hom(W,T)$ sends $w\otimes t$ to $w'\mapsto\langle w',w\rangle t$, and $L_0^\perp=L_0$). Then
$\Hom(W,T)=\mathbb L\oplus\mathbb Y$ ($W=L_0\oplus L'_0$), and $\mathbb L$, $\mathbb Y$ are isotropic: if $X|_{L_0}=0$ then $X^\dagger(T)\subset L_0^\perp=L_0$, so
$\mathrm{tr}(Y^\dagger X)=\overline{\mathrm{tr}(X^\dagger Y)}$ and $\mathrm{tr}(X^\dagger Y)=\mathrm{tr}(YX^\dagger)=0$ for $Y\in\mathbb L$; likewise for $\mathbb Y$. Restriction to $L_0$ identifies
$\mathbb Y$ with $\Hom(L_0,T)$. (This is the space written $\Hom(L'_0,T)$ in the statement as first printed; see the remark after the proof.)

Let $P\subset\U(W)$ be the stabiliser of $L_0$, $M\subset P$ that of $L_0$ and $L'_0$, and $N=\{n\in P:n|_{L_0}=1,\ (n-1)W\subset L_0\}$. For $p\in P(\Ah)$ let
$a(p)\in\GL(L_0)(\Ah_E)$ be its action on $L_0$. Since $p$ preserves the form, it acts on $W/L_0\cong L'_0$, which $\langle\ ,\ \rangle$ identifies with the
conjugate dual of $L_0$, by $(a(p)^*)^{-1}$; so $m=a(p)\oplus(a(p)^*)^{-1}$ (on $L_0\oplus L'_0$) lies in $M(\Ah)$, and $m^{-1}p$ is $1$ on $L_0$ and on
$W/L_0$, i.e.\ lies in $N(\Ah)$: $P=MN$. Every $x\in P$ preserves $\mathbb L$ (as $x^{-1}L_0=L_0$); $m\in M$ also preserves $\mathbb Y$, and acts on
$\mathbb Y\cong\Hom(L_0,T)$ by $Z\mapsto Za(m)^{-1}$. An $n=1+b\in N$ ($b(W)\subset L_0$, $b(L_0)=0$) fixes $\mathbb L$ pointwise ($X(1-b)=X$ if $X|_{L_0}=0$) and maps
$Y\in\mathbb Y$ to $Y+B_nY$ with $B_nY=-Yb\in\mathbb L$. As $n$ is symplectic and $\mathbb L$ isotropic,
$\langle\!\langle Y,B_nY'\rangle\!\rangle=\langle\!\langle Y',B_nY\rangle\!\rangle$ for $Y,Y'\in\mathbb Y$ (expand $\langle\!\langle nY,nY'\rangle\!\rangle=\langle\!\langle Y,Y'\rangle\!\rangle$).

\emph{Step 1: the Schr\"odinger model.} On $L^2(\mathbb Y)$ ($\mathbb Y=\mathbb Y(\Ah)$ with a Haar measure) let, for $l\in\mathbb L$ and $y'\in\mathbb Y$,
\[
(R(l)\Psi)(y)=\psiA(\langle\!\langle y,l\rangle\!\rangle)\Psi(y),\qquad (R(y')\Psi)(y)=\Psi(y+y'),\qquad R(l+y')=\beta(l,y')^{-1}R(l)R(y').
\]
This is a unitary representation of the Heisenberg group of $(\mathbb W,\beta)$, $R(w)R(w')=\beta(w,w')R(w+w')$: for $w=l+y$, $w'=l'+y'$, using $R(y)R(l')=\beta(y,l')^2R(l')R(y)$
and $\beta(l,l')=\beta(y,y')=1$, both sides equal $\beta(l,y)^{-1}\beta(l',y')^{-1}\beta(y,l')^2R(l+l')R(y+y')$. It is strongly continuous and irreducible
(\cite[Th\'eor\`eme~1, n$^\circ$~10, p.~157]{Weil1964}, for the locally compact group $\mathbb Y$; Weil's operators differ from $R$ by a second-degree character, which does not
change the set of operators up to scalars). By the uniqueness in (B1)(a) there is a unitary isomorphism $\Phi\mapsto\widehat\Phi$ of $H_{\Hom(W,T)}$ onto
$L^2(\mathbb Y)$ with $\widehat{\varrho(w)\Phi}=R(w)\widehat\Phi$, unique up to a scalar of modulus one (fixed once and for all; it multiplies every $f_\Phi$ by one constant). Write $\widehat\omega(x)$ for the transported operators. (The
uniqueness in (B1)(a) is the adelic Stone--von Neumann theorem, \cref{p3:gf:thm:svn}, item (i) after it.)

\emph{Step 2: smoothness.} Each $\widehat\omega(x)$ is a unitary operator of $L^2(\mathbb Y)$ with $\widehat\omega(x)R(w)\widehat\omega(x)^{-1}=R(x\cdot w)$ for all $w\in\mathbb W(\Ah)$.
As noted in Step~1, the operators $tR(w)$ ($|t|=1$, $w\in\mathbb W(\Ah)$) are exactly the operators $t\,U(w')$ of Weil's group $\mathrm A(G)$ for the locally compact abelian group
$G=\mathbb Y(\Ah)$ (translations and multiplications by characters, \cite[n$^\circ$~4, p.~149]{Weil1964}); here we use that $l\mapsto\psiA(\langle\!\langle\cdot,l\rangle\!\rangle)$
identifies $\mathbb L(\Ah)$ with the Pontryagin dual of $\mathbb Y(\Ah)$ \cite[Ch.~IV, \S2, Thm.~3, p.~66]{WeilBNT} (recalled as well known in \cite[n$^\circ$~29, p.~178]{Weil1964}), applied over $\Q$ after restriction of scalars
($\langle\!\langle\,,\rangle\!\rangle$ pairs $\mathbb Y$ and $\mathbb L$ non-degenerately, and $\psiA$ is non-trivial and trivial on rational points). So $\widehat\omega(x)$ normalises $\mathrm A(G)$, i.e.\ it lies in Weil's
group $\mathbf B_0(G)$, the normaliser of $\mathrm A(G)$ in the group of unitary automorphisms of $L^2(G)$ \cite[Th\'eor\`eme~1, n$^\circ$~10, p.~157]{Weil1964}. Every element of
$\mathbf B_0(G)$ induces an automorphism of the Schwartz--Bruhat space $\cS(G)$ \cite[n$^\circ$~11, pp.~157--158, proved there and in n$^\circ$~12 with Proposition~2,
p.~159]{Weil1964}, for any locally compact abelian group $G$. Weil's $\cS(G)$ for $G=\mathbb Y(\Ah)$ is the space $\cS(\mathbb Y)$ of \cref{p3:gf:lem:schrglobal}: for $k=\Q$ it consists of
the finite linear combinations of products of local Schwartz--Bruhat functions \cite[n$^\circ$~29, pp.~177--178]{Weil1964}, which are the finite sums $f_\infty\otimes f_f$. So for $\widehat\Phi\in\cS(\mathbb Y)$ the function $\widehat{\omega(x)\Phi}$ lies in $\cS(\mathbb Y)$, in particular it is
continuous, and $f_\Phi(x)=\widehat{\omega(x)\Phi}(0)$ is defined for every $x\in\U(W)(\Ah)$. (Weil's metaplectic group is not needed for this step.)
 
\emph{Step 3: the Levi and the unipotent radical.} For $m\in M(\Ah)$ let $\mathrm{mod}(m)$ be the modulus of $y\mapsto m\cdot y$ on $\mathbb Y$; by the description of the action on
$\Hom(L_0,T)\cong M_{n'\times n}(\Ah_E)$ (right multiplication by $a(m)^{-1}$), $\mathrm{mod}(m)=|\det a(m)|_{\Ah_E}^{-n'}$. Put
\[
(U_m\Psi)(y)=\mathrm{mod}(m)^{-1/2}\Psi(m^{-1}\cdot y),\qquad (V_n\Psi)(y)=\psiA\bigl(-\tfrac12\langle\!\langle y,B_ny\rangle\!\rangle\bigr)\Psi(y)\qquad(n\in N(\Ah)).
\]
Both are unitary, and they satisfy the covariance of (B2): $U_mR(w)U_m^{-1}=R(m\cdot w)$ and $V_nR(w)V_n^{-1}=R(n\cdot w)$. For $U_m$: on $l\in\mathbb L$ it is
$\psiA(\langle\!\langle m^{-1}y,l\rangle\!\rangle)=\psiA(\langle\!\langle y,m\cdot l\rangle\!\rangle)$, on $y'\in\mathbb Y$ it is $\Psi(y+m\cdot y')$, and $\beta(m\cdot l,m\cdot y')=\beta(l,y')$. For $V_n$: it
commutes with $R(l)$ and $n\cdot l=l$; and by the symmetry of $\langle\!\langle Y,B_nY'\rangle\!\rangle$,
$(V_nR(y')V_n^{-1}\Psi)(y)=\psiA(\langle\!\langle y,B_ny'\rangle\!\rangle+\frac12\langle\!\langle y',B_ny'\rangle\!\rangle)\Psi(y+y')$, which is $R(y'+B_ny')\Psi(y)=\beta(B_ny',y')^{-1}\psiA(\langle\!\langle y,B_ny'\rangle\!\rangle)\Psi(y+y')$
since $\beta(B_ny',y')^{-1}=\psiA(\frac12\langle\!\langle y',B_ny'\rangle\!\rangle)$. Hence $\widehat\omega(m)U_m^{-1}$ and $\widehat\omega(n)V_n^{-1}$ commute with the irreducible
representation $R$, and by Weil's \cite[Th\'eor\`eme~1, n$^\circ$~10, p.~157]{Weil1964} (the centraliser of the Heisenberg operators consists of the scalars;
$R$ differs from Weil's operators by scalar factors only) $\widehat\omega(m)=c(m)U_m$, $\widehat\omega(n)=c(n)V_n$ with $|c|=1$. Moreover $p=mn\mapsto U_mV_n$ is a representation of $P(\Ah)$:
$U_mV_nU_m^{-1}=V_{mnm^{-1}}$ (because $B_{mnm^{-1}}=mB_nm^{-1}$ on $\mathbb Y$) and $V_nV_{n'}=V_{nn'}$ (because $B_{nn'}=B_n+B_{n'}$, $n$ fixing $\mathbb L$). So
$c(p):=c(m)c(n)$, defined by $\widehat\omega(p)=c(p)U_mV_n$, is a character of $P(\Ah)$, continuous because $\widehat\omega$ and $p\mapsto U_mV_n$ are strongly continuous.
For $\Psi\in\cS(\mathbb Y)$, $(U_mV_n\Psi)(0)=\mathrm{mod}(m)^{-1/2}\Psi(0)$. Applying this to $\Psi=\widehat{\omega(x)\Phi}$:
\begin{equation}\label{p3:gf:eq:sectionlaw}
f_\Phi(px)=c(p)\,|\det a(p)|_{\Ah_E}^{n'/2}\,f_\Phi(x)\qquad(p\in P(\Ah),\ x\in\U(W)(\Ah)).
\end{equation}

\emph{Step 4: the character $c$.} (i) \emph{$c=1$ on $N(\Ah)$.} $n\mapsto c(n)$ is a continuous character of the additive group $N(\Ah)=\{1+b\}$ ($(1+b)(1+b')=1+b+b'$).
The element $m_2\in M(E)$ acting by $2$ on $L_0$ and by $\frac12$ on $L'_0$ satisfies $m_2(1+b)m_2^{-1}=1+4b$, and $c(m_2nm_2^{-1})=c(n)$; hence $c(1+3b)=1$ for all $b$,
and $b\mapsto3b$ is onto. (ii) \emph{$c=1$ on the elements $p$ with $a(p)$ unipotent at every place.} By (i) and $P=MN$ it suffices to take $p=m\in M(\Ah)$. At one place
$v$ (of $\Ep$; if $v$ splits in $E$, $\GL(L_0)(E_v)$ is a product of two general linear groups and the argument applies to each factor), a unipotent $u\in\GL(L_0)(E_v)$ and $u^2$ have the same Jordan type ($u+1$ is invertible, so $\ker(u^2-1)^j=\ker(u-1)^j$), hence are conjugate in $\GL(L_0)(E_v)$,
and conjugation in $\GL(L_0)$ is realised in $M$ ($a\mapsto a\oplus(a^*)^{-1}$); so $c(u)=c(u)^2$, $c(u)=1$. For general $m$ with all $a(m)_v$ unipotent, let $m_S$ agree
with $m$ at the places in a finite set $S$ and be $1$ elsewhere; $c(m_S)=1$, and $m_S\to m$ as $S$ grows (outside a finite set $m_v$ lies in the maximal compact
subgroup), so $c(m)=1$. (iii) \emph{$c(p)=\chi(\det a(p))$ for a unitary character $\chi$ of $\Ah_E^\times$.} $\mathrm{SL}(L_0)(E_v)$ is generated by elementary (unipotent)
matrices, so $c=1$ on the subgroup of $M(\Ah)$ generated by the local groups $\mathrm{SL}(L_0)(E_v)$, which is dense in $\{m:\det a(m)=1\}$ by the argument of (ii); by
continuity $c$ factors through $\det a$, and $\chi(t)=c(m_t)$, $m_t\leftrightarrow\diag(t,1,\dots,1)$, is continuous. (iv) \emph{$c=1$ on $P(E)$.} Let $\gamma=mn\in P(E)$ and
let $\theta^{\rm W}(\Psi)=\sum_{\xi\in\mathbb Y(E)}\Psi(\xi)$ be Weil's functional of this Schr\"odinger model. For $\Psi\in\cS(\mathbb Y)$,
$\theta^{\rm W}(U_mV_n\Psi)=\theta^{\rm W}(\Psi)$: $\mathrm{mod}(m)=1$ by the product formula ($\det a(m)\in E^\times$), $m^{-1}$ permutes $\mathbb Y(E)$, and
$\langle\!\langle\xi,B_n\xi\rangle\!\rangle\in\Ep$ for rational $\xi$, $n$, on which $\psiA$ is trivial. On the other hand $\theta^{\rm W}=\varkappa\,\theta_{\Hom(W,T)}$ on the
Schwartz--Bruhat functions of the model (paragraph ``Weil's functional'' after \cref{p3:gf:def:thetaV}, with its domain step), and $\theta_{\Hom(W,T)}\circ\omega(\gamma)=\theta_{\Hom(W,T)}$ ((W2):
(B3) with \cref{p3:gf:lem:globalsplit}, proved in \cref{p3:gf:lem:globalsplit}; the characters $\upsilon^n$, $1$ are trivial on rational points). So $c(\gamma)\theta^{\rm W}(\Psi)=\theta^{\rm W}(\Psi)$ for all $\Psi$,
and $\theta^{\rm W}\neq0$ gives $c(\gamma)=1$. In particular $\chi$ is trivial on $E^\times$.

\emph{Conclusion.} By \eqref{p3:gf:eq:sectionlaw} and Step~4, $f_\Phi(px)=\chi(\det a(p))\,|\det a(p)|_{\Ah_E}^{n'/2}f_\Phi(x)$ for $p\in P(\Ah)$, with a unitary character $\chi$ of
$\Ah_E^\times/E^\times$ independent of $\Phi$; and $f_\Phi(px)=f_\Phi(x)$ if $p\in P(E)$, if $p\in N(\Ah)$, or if $a(p)$ is unipotent at every place. The modulus of $P$ is
$\delta_P(p)=|\det a(p)|_{\Ah_E}^{n}$: $m$ acts on $N\cong\{b\}$ by $b\mapsto aba^*$ ($a=a(m)$, $b$ read as a map $L'_0\to L_0$); on all $\Ah_E$-linear maps
$L'_0\to L_0$ this map has modulus $|\det a|_{\Ah_E}^n|\det a^*|_{\Ah_E}^n=|\det a|_{\Ah_E}^{2n}$, it commutes with the involution $b\mapsto-b^*$ whose fixed space is $\{b\}$,
and multiplication by $\jmath$ exchanges the two eigenspaces of that involution; so its modulus on $\{b\}$ is $|\det a|_{\Ah_E}^n$. Hence
$|\det a(p)|^{n'/2}=|\det a(p)|^{s_0}\delta_P(p)^{1/2}$ with $s_0=(n'-n)/2$: $f_\Phi$ is a section of the degenerate principal series of $\U(W)(\Ah)$ induced from the character
$\chi\circ\det a$ of $P$, at $s_0$. Finally, the evaluation $\Psi\mapsto\Psi(0)$ is invariant under $R(l)$, $l\in\mathbb L$ (the characters are $1$ at $0$), which is the
property of $\mathbb L=L_0\otimes T$ used in Part~VI.

\emph{Inherited.} The proof above uses \cref{p3:gf:thm:svn} (item (i) after its proof), the invariance (B3) $=$ third assertion of
\cref{p3:gf:lem:globalsplit} (Step~4(iv), $\theta\circ\omega(\gamma)=\theta$; proved in \cref{p3:gf:lem:globalsplit}, which uses the Levi law \cref{p3:gf:lem:levilaw}),
and the domain step of Weil's functional (proved in \cref{p3:gf:lem:schrglobal}) for $\theta^{\rm W}=\varkappa\,\theta_{\Hom(W,T)}$ on $\cS(\mathbb Y)$. None of these has an open box, so
(b) is proved.

\begin{remark}[The statement of (b)]\label{p3:gf:rem:doublingb}
As first printed, (b) said that ``the Schr\"odinger model on $\cS(\Hom(L'_0,T)(\Ah))$'' gives a section of ``a degenerate principal series''. The proof makes this precise: the
model is on $\mathbb Y=L'_0\otimes T$ (maps vanishing on $L'_0$, $\cong\Hom(L_0,T)$), with $\mathbb L=L_0\otimes T$ acting by multiplications, and the section satisfies
$f_\Phi(px)=\chi(\det a(p))|\det a(p)|_{\Ah_E}^{n'/2}f_\Phi(x)$ with $\chi$ unitary and trivial on $E^\times$. The users (Part~VI, (Db), Steps~1, 2 and~4 of the doubling
identity and the doubling functional) need: the modulus $|\det a(p)|^{n'/2}$, the invariance under $P(E)$ and under elements acting unipotently on $L_0$, and the
$\mathbb L$-invariance of the evaluation at $0$; all are given.
\end{remark}
  \end{proof}

\subsection{Heights, convergence and adjunction}\label{p3:subsec:theta-conv}

We use the height $\hgt$ of \cref{p3:prop:reduction}(e) and the notions ``moderate growth'' ($|F|\le C\hgt^A$) and ``rapidly decreasing''
($|F|\hgt^B$ bounded for every $B$) for continuous left $\Gamma_V$-invariant functions with a level, as in \cref{p3:sec:found}. For anisotropic
(in particular definite) $V$, $\hgt$ is bounded and every such function is both.

\emph{The archimedean Banach space.} For a vector $\phi_\infty$ of the archimedean Fock representation (\cref{p3:subsec:weilrep}, model (ii)) let
$c_{\phi_\infty}(y)=\langle\varrho_\infty(y)\phi^0_\infty,\phi_\infty\rangle$, $y\in W_\infty=\prod_\tau M_{n'\times n}(\C)$, be its coefficient against the
Heisenberg translates of the Gaussian vacuum (inner product of the Fock space, conjugate-linear in the first variable), and for $M\ge0$ put
\[
\mu_M(\phi_\infty)=\int_{W_\infty}(1+\|y\|_\infty)^M\,|c_{\phi_\infty}(y)|\,dy\in[0,\infty],
\]
$\|y\|_\infty$ the maximum of the absolute values of the coordinates and $dy$ Lebesgue measure. Let $X_\infty$ be the space of $\phi_\infty$ in the
Fock Hilbert space with $\|\phi_\infty\|_1:=\mu_0(\phi_\infty)<\infty$. For a polynomial Fock vector, $c_{\phi_\infty}$ is a polynomial times a Gaussian,
so $\mu_M(\phi_\infty)<\infty$ for every $M$. An \emph{extended datum} is $\phi=\phi_\infty\otimes\phi_f$ with $\phi_\infty\in X_\infty$ and $\phi_f\in\cS_f(W)$; the
theta kernel of \cref{p3:def:thetakernel} is defined for extended data by continuity (\cref{p3:lem:moderate}(b)). For a real point $y=(y_\tau)$ of a
unitary group write $\|y\|=\prod_\tau\|y_\tau\|$ (operator norms of the matrices $y_\tau\in\U(p_\tau,q_\tau)\subset\GL(\C)$); note $\|y^{-1}\|=\|y\|$, since
$y^{-1}=J^{-1}y^{\mathsf H}J$ with $J$ diagonal with entries $\pm1$.

\begin{lemma}[\NumberTag{AUT}\enspace Growth of the Weil representation and of theta kernels]\label{p3:lem:moderate}
Let $\Wrep=\Wrep_{a,b}$ be as in \cref{p3:def:weilrep}, $n=\mathrm{rk}\,V$, $n'=\mathrm{rk}\,V'$.
\begin{enumerate}[label=(\alph*)]
\item $X_\infty$ is a Banach space, continuously embedded in the Fock Hilbert space and containing the polynomial Fock vectors; $G_\infty\times G'_\infty$
 acts on it by the restriction of $\Wrep_\infty$, strongly continuously, and there is $C_0$ with
 $\|\Wrep_\infty(y,y')\phi_\infty\|_1\le C_0(\|y\|\,\|y'\|)^{nn'}\|\phi_\infty\|_1$ for all real points $y,y'$.
\item For every $\phi_f\in\cS_f(W)$, the form $\phi_\infty\mapsto\theta(\phi_\infty\otimes\phi_f)$ on polynomial Fock vectors extends continuously to
 $X_\infty$, and there are $C$ and $A\in\N$ (depending on $\phi_f$) with
 \[
 |\theta_{\phi_\infty\otimes\phi_f}(g,h)|\le C\,\|\phi_\infty\|_1\,(\hgt(g)\hgt(h))^A\qquad(g\in G,\ h\in G',\ \phi_\infty\in X_\infty).
 \]
\end{enumerate}
In particular every datum and every extended datum $\phi$ has $|\theta_\phi(g,h)|\le C_\phi(\hgt(g)\hgt(h))^A$.
\end{lemma}

\begin{proof}
We use the construction of \cref{p3:gf:subsec:construction}. By \cref{p3:gf:lem:sum} the model of $W=\Hom(V,V')$ is the completed tensor
product of the archimedean model $\Sm_\infty$ (the model of the archimedean datum of \cref{p3:gf:loc:cocycle}, with vacuum $\phi^0_\infty$ the Gaussian)
and the finite model; $\cS_f(W)$ is the span of the $\varrho(X)\phi^0_f$ inside the finite model, and $\theta=\theta_W$ is a bounded linear form on
$\Sm(W)$ (\cref{p3:gf:def:thetaV}).

\emph{$X_\infty$ is the archimedean model.} The Fock Hilbert space is the completion $H_\infty$ of $\Sm_\infty$ for $\langle\ ,\ \rangle$ (every
$\varrho_\infty(y)$ and every $\omega_\infty(k)$ extends to a unitary operator of $H_\infty$, by \cref{p3:gf:lem:model}(d) and \cref{p3:gf:prop:weilop}(c)).
By \cref{p3:gf:lem:model}(e), for $\phi\in\Sm_\infty$ the coefficient $c_\phi(y)=\langle\varrho_\infty(y)\phi^0_\infty,\phi\rangle$ is $\phi(y)$ itself, and
$\|c_\phi\|_{L^2}=\|\phi\|_{H_\infty}$. Hence for $\phi\in H_\infty$, $c_\phi\in L^2$ is the $L^2$-limit of $c_{\phi_k}$ ($\phi_k\in\Sm_\infty$, $\phi_k\to\phi$),
and since both sides of \eqref{p3:gf:eq:repro} are continuous for the $L^2$-norm (the kernel has $L^2$-norm $\|\phi^0_\infty\|_{L^2}=1$), $c_\phi$
satisfies \eqref{p3:gf:eq:repro}. If moreover $\mu_0(\phi)<\infty$, then $c_\phi\in\Sm_\infty$, and $\phi=c_\phi$ in $H_\infty$ because
$\|\phi-c_\phi\|_{H_\infty}=\|c_\phi-c_{c_\phi}\|_{L^2}=0$. Conversely every $\phi\in\Sm_\infty$ has $\mu_0(\phi)=\int|\phi|\,dy<\infty$. So $X_\infty=\Sm_\infty$, and
$\|\phi\|_1=\mu_0(\phi)$ is the norm of $\Sm_\infty$ up to the constant factor $d\mu_\infty/dy$.

\emph{(a).} $\Sm_\infty$ is a Banach space (\cref{p3:gf:lem:model}(a)), continuously embedded in $H_\infty$ since $\|\phi\|_{L^2}^2\le\sup|\phi|\cdot\|\phi\|_1\le\|\phi\|_1^2$
(up to the same constant); polynomial Fock vectors lie in it because their coefficient functions are polynomials times a Gaussian (their
definition in the present model is part of base item (B4) of \cref{p3:gf:lem:base}). $G_\infty\times G'_\infty$ acts by
$\Wrep_\infty(y,y')=a(\det y')b(\det y)^{-1}\omega_\infty(k)$, $k=\mathbf i_{V,V'}(y,y')$, strongly continuously (\cref{p3:gf:prop:weilop}(f), $G_\infty$ being a
Lie group; $a,b$ are continuous). The characters have modulus one, and \cref{p3:gf:prop:weilop} gives
$\|\omega_\infty(k)\phi\|_1\le|\Delta_\infty(k)|\,\|\phi^0_\infty\|_1\,\|\phi\|_1$ with $\Delta_\infty(k)=\prod_\tau\overline{\det d_\tau(k)}$, where $d_\tau(k)$ is the
principal submatrix of $k_\tau$ on the coordinates of $W$ of sign $-1$ (\cref{p3:gf:subsubsec:realisation}), of size at most $nn'$. The matrix $k_\tau$ is the map
$X\mapsto y'_\tau Xy_\tau^{-1}$ of $M_{n'\times n}(\C)$, whose operator norm for the Euclidean norm is at most $\|y'_\tau\|\,\|y_\tau^{-1}\|=\|y_\tau\|\,\|y'_\tau\|$. A
principal submatrix has operator norm at most that of the matrix, and $|\det d|\le\|d\|^{\dim d}$; moreover $\|k_\tau\|\ge1$ since $|\det k_\tau|=1$. Hence
$|\det d_\tau(k)|\le\|k_\tau\|^{nn'}\le(\|y_\tau\|\,\|y'_\tau\|)^{nn'}$, and (a) holds with $C_0=\|\phi^0_\infty\|_1$ (the constant $d\mu_\infty/dy$ cancels).

\emph{(b), first part.} For $\phi_\infty\in X_\infty=\Sm_\infty$ and $\phi_f\in\cS_f(W)$, $\|\phi_\infty\otimes\phi_f\|=\|\phi_\infty\|\,\|\phi_f\|$
(\cref{p3:gf:lem:sum}(a)), so $|\theta(\phi_\infty\otimes\phi_f)|\le\|\theta\|\,\|\phi_f\|\,\|\phi_\infty\|$: the form is already defined and continuous on all of
$X_\infty$; no extension is needed.

\emph{(b), the growth bound.} Fix $\phi_f$; it is fixed by $\Wrep(k,k')$ for $(k,k')$ in an open compact subgroup $K\times K'$ of $G_f\times G'_f$
(\cref{p3:subsec:weilrep}). By (W2), $\theta_\phi(g,h)=\theta_\phi(\gamma g,\gamma'h)$ for $\gamma\in\Gamma_V$, $\gamma'\in\Gamma_{V'}$. Assume the
\emph{reduction step} below for $V$ and $V'$. Then $\gamma g=z\,(y,1)$ with $z\in C$ and a real point $y$ with $\|y\|\le(2\,\hgt(g))^{A_1}$, and similarly
$\gamma'h=z'(y',1)$. On the compact set $C\times C'$ the operators $\Wrep(z,z')$ are bounded in norm by some $C_1$ (\cref{p3:gf:prop:weilop}(f) and
continuity of $a,b$; a continuous function on a compact set is bounded, and the uniform boundedness principle turns pointwise into norm
bounds). Hence
\[
|\theta_\phi(g,h)|=|\theta(\Wrep(z,z')\Wrep_\infty(y,y')\phi)|\le\|\theta\|C_1\,\|\phi_f\|\,C_0(\|y\|\|y'\|)^{nn'}\|\phi_\infty\|_1
\le C\,\|\phi_\infty\|_1\,(\hgt(g)\hgt(h))^{A},
\]
with $A=A_1nn'$ and $C$ depending on $\phi_f$ (through $\|\phi_f\|$) only. The final assertion of the lemma is the case of a datum.

\emph{The reduction step} used above is the following lemma, with $A_1=\#\Phi$ (as $\|y\|=\prod_\tau\|y_\tau\|\le\hgt(g)^{\#\Phi}\le(2\hgt(g))^{\#\Phi}$).
Input (i), the invariance (W2), is base item (B3) of \cref{p3:gf:lem:base} together with \cref{p3:gf:lem:globalsplit} (proved in \cref{p3:gf:lem:globalsplit},
with the Levi law \cref{p3:gf:lem:levilaw}); it is not proved again here.

\begin{lemma}[\NumberTag{LIN}\enspace Reduction with a height bound]\label{p3:gf:reduce}
Let $V=(J,x)$ be a space of rank $n$ with sign vector $\varepsilon$ (\cref{p3:def:space}) and $\hgt$ the height of \cref{p3:prop:reduction}(e).
\begin{enumerate}[label=(\alph*)]
\item \textup{(Halving step.)} For every $g\in G$ there is $y\in G_\infty$ with $\|y_\tau\|\le2$ for every $\tau\in\Phi$ and
 $\hgt\bigl(g\,(y,1)^{-1}\bigr)\le\max\bigl(\hgt(g)/2,\,2\bigr)$.
\item \textup{(Reduction.)} There is a compact $C\subset G$ such that every $g\in G$ can be written $\gamma g=z\,(y,1)$ with $\gamma\in\Gamma_V$, $z\in C$
 and $y\in G_\infty$ with $\|y_\tau\|\le\hgt(g)$ for every $\tau\in\Phi$; in particular $\|y\|=\prod_\tau\|y_\tau\|\le\hgt(g)^{\#\Phi}$.
\end{enumerate}
Here $\|y_\tau\|$ is the operator norm of the matrix $y_\tau\in\U(\diag\varepsilon)$ for the Euclidean norm of $\C^n$.
\end{lemma}

\begin{proof}
We use the notation of \cref{p3:gf:latticegen}: $P=xg$, $L_g=E^n\cap P_f\Ohat^n$, $v_\tau(\xi)=P_\tau^{-1}\tau(\xi)\in\C^n$ for $\xi\in E^n$, so that
$\|\xi\|_g^2=\sum_{\tau\in\Phi}|v_\tau(\xi)|^2$ ($|\cdot|$ the Euclidean norm), and $\lambda_1(g)$ is the first minimum of $L_g$; $\hgt(g)=\max(1,\lambda_1(g)^{-1})$.
Write $D=\diag(\varepsilon)$ and $\langle u,u'\rangle_D=u^{\mathsf H}Du'$ on $\C^n$; by the proof of \cref{p3:gf:latticegen}(c),
$\tau(\xi^{\mathsf H}J\xi')=\langle v_\tau(\xi),v_\tau(\xi')\rangle_D$ for $\xi,\xi'\in E^n$.

\emph{Step 1: short vectors span isotropic subspaces.} Let $\xi,\xi'\in L_g$ with $\|\xi\|_g<1$ and $\|\xi'\|_g<1$, and put $a=\xi^{\mathsf H}J\xi'$. Then
$a\in\cO_E$ (\cref{p3:gf:latticegen}(b)), and for every $\tau\in\Phi$, by \cref{p3:gf:latticegen}(c),
$|\tau(a)|\le|v_\tau(\xi)|\,|v_\tau(\xi')|\le\|\xi\|_g\|\xi'\|_g<1$. The embeddings of $E$ are the $\tau$ and $\bar\tau$, $\tau\in\Phi$, and
$|\bar\tau(a)|=|\tau(a)|$, so $|N_{E/\Q}(a)|=\prod_{\tau\in\Phi}|\tau(a)|^2<1$. The norm of a non-zero algebraic integer is a non-zero rational integer, so
$a=0$, i.e.\ $\langle v_\tau(\xi),v_\tau(\xi')\rangle_D=0$ for all $\tau$. (This includes $\xi=\xi'$.) Hence for each $\tau$ the complex span $I_\tau$ of
$\{v_\tau(\xi):\xi\in L_g,\ \|\xi\|_g<1\}$ is totally isotropic for $\langle\ ,\ \rangle_D$ (a sesquilinear form that vanishes on all pairs from a
spanning set vanishes on the span).

\emph{Step 2: a dilation along an isotropic subspace.} Let $I\subset\C^n$ be totally isotropic for $\langle\ ,\ \rangle_D$. We construct $z\in\U(D)$
with $zu=2u$ for $u\in I$ and $\|z\|\le2$, $\|z^{-1}\|\le2$. Write $(u,u')=u^{\mathsf H}u'$ for the Euclidean inner product; $D$ is a Hermitian unitary
involution, so $(Du,u')=(u,Du')$ and $\langle u,u'\rangle_D=(u,Du')$. For $u,u'\in I$, $(u,Du')=\langle u,u'\rangle_D=0$: the subspaces $I$ and $DI$ are
Euclidean-orthogonal (in particular $I\cap DI=0$). Let $M$ be the Euclidean orthogonal complement of $I\oplus DI$. Then $DM=M$: for $m\in M$ and
$u\in I$, $(Dm,u)=(m,Du)=0$ and $(Dm,Du)=(m,u)=0$. Define $z$ by $z=2$ on $I$, $z=\frac12$ on $DI$, $z=1$ on $M$. It is Euclidean self-adjoint with
eigenvalues in $\{2,\frac12,1\}$, so $\|z\|\le2$ and $\|z^{-1}\|\le2$. It preserves $\langle\ ,\ \rangle_D$: write $\langle u,u'\rangle_D=(u,Du')$ and note that $D$
exchanges $I$ and $DI$ and preserves $M$. For $u,u'\in I$ the pairings $(u,Du')$ and $(Du,D^2u')=(Du,u')$ vanish, so $\langle\ ,\ \rangle_D$ is zero on
$I\times I$ and on $DI\times DI$, where $z$ multiplies by $4$ resp.\ $\frac14$. On $I\times DI$ and $DI\times I$, $z$ multiplies the pairing by
$2\cdot\frac12=1$. Finally $M$ is $\langle\ ,\ \rangle_D$-orthogonal to $I\oplus DI$ ($(m,Du)=0$ and $(m,D(Du))=(m,u)=0$), and $z=1$ on $M$. So $z^{\mathsf H}Dz=D$,
i.e.\ $z\in\U(D)$.

\emph{Step 3: the halving step (a).} For each $\tau\in\Phi$ let $y_\tau\in\U(D)$ be the element of Step~2 for $I=I_\tau$ (Step~1), and $y=(y_\tau)_\tau\in
G_\infty$. Put $g'=g\,(y,1)^{-1}$. Then $P'=xg'$ has $P'_f=P_f$ and $P'_\tau=P_\tau y_\tau^{-1}$, so $L_{g'}=L_g$ and $v'_\tau(\xi)=y_\tau v_\tau(\xi)$. Let
$0\ne\xi\in L_g$. If $\|\xi\|_g<1$, then $v_\tau(\xi)\in I_\tau$ for every $\tau$, so $v'_\tau(\xi)=2v_\tau(\xi)$ and $\|\xi\|_{g'}=2\|\xi\|_g\ge2\lambda_1(g)$.
If $\|\xi\|_g\ge1$, then $|v_\tau(\xi)|=|y_\tau^{-1}v'_\tau(\xi)|\le2|v'_\tau(\xi)|$ for every $\tau$, so $\|\xi\|_{g'}\ge\frac12\|\xi\|_g\ge\frac12$. Hence
$\lambda_1(g')\ge\min(2\lambda_1(g),\frac12)$ and
\[
\hgt(g')=\max\bigl(1,\lambda_1(g')^{-1}\bigr)\le\max\bigl(1,\ \tfrac12\lambda_1(g)^{-1},\ 2\bigr)\le\max\bigl(\hgt(g)/2,\,2\bigr).
\]

\emph{Step 4: induction (b).} Let $C$ be the compact set of \cref{p3:prop:reduction}(e) for $R=2$, so that every $g$ with $\hgt(g)\le2$ lies in
$\Gamma_VC$. We show by induction on $k\ge0$: \emph{if $\hgt(g)\le2^{k+1}$, then $\gamma g=z\,(y,1)$ with $\gamma\in\Gamma_V$, $z\in C$ and $\|y_\tau\|\le2^k$ for all
$\tau$.} For $k=0$ take $y=1$. For the step from $k$ to $k+1$, let $\hgt(g)\le2^{k+2}$, take $y_1$ as in (a) and $g_1=g\,(y_1,1)^{-1}$; then
$\hgt(g_1)\le\max(2^{k+1},2)=2^{k+1}$, and the induction hypothesis gives $\gamma g_1=z\,(y',1)$ with $\|y'_\tau\|\le2^k$. Hence
$\gamma g=z\,(y'y_1,1)$ and $\|(y'y_1)_\tau\|\le\|y'_\tau\|\,\|y_{1,\tau}\|\le2^{k+1}$. Now let $g\in G$ be arbitrary; $\hgt(g)\ge1$, so there is $k\ge0$ with
$2^k\le\hgt(g)<2^{k+1}$, and the statement for $k$ gives $\|y_\tau\|\le2^k\le\hgt(g)$.
\end{proof}

\emph{Source and comparison.} The lemma combines Mahler's criterion (\cref{p3:prop:reduction}(e), proved there; classically a consequence of Siegel sets, \cite[Thm.~4.5, 4.6]{Borel1963})
with a halving step: the short vectors of the lattice at $g$ span an isotropic subspace at each real place, which an element of $G_\infty$ of norm
$\le2$ dilates. We have not found the resulting polynomial bound $\|y\|\le\hgt(g)^{\#\Phi}$ stated in an opened source. The argument follows the
formalisation; Step~2 replaces its appeal to a general lemma on dilation groups by the explicit element $z$.
  \end{proof}

\begin{definition}[Theta lift]\label{p3:def:thetalift}
For a datum or extended datum $\phi$ and a rapidly decreasing continuous left $\Gamma_V$-invariant $F$ on $G_V$,
\[
\lift_\phi F(h)=\int_{\Gamma_V\backslash G_V}F(g)\,\theta_\phi(g,h)\,dg,\qquad h\in G_{V'},
\]
for the quotient measure of \cref{p3:def:measures}. The \emph{transposed lift} $\lift^{\mathsf t}_\phi F'(g)=\int_{\Gamma_{V'}\backslash G_{V'}}F'(h)\theta_\phi(g,h)\,dh$
is the lift for the pair in the other order, and the \emph{descent} is $\mathrm{desc}_\phi F'=\overline{\lift^{\mathsf t}_\phi\overline{F'}}$.
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace Convergence and equivariance]\label{p3:lem:liftconv}
Let $\phi$ be a datum or an extended datum and $F$ rapidly decreasing, continuous and left $\Gamma_V$-invariant. Then the integral converges
absolutely, locally uniformly in $h$;
$\lift_\phi F$ is continuous, left $\Gamma_{V'}$-invariant and of moderate growth; and for $(k,k')\in G\times G'$,
\[
\lift_\phi F(hk')=\lift_{\Wrep(k,k')\phi}\bigl(F(\cdot\,k)\bigr)(h).
\]
In particular, if $\Wrep(1,k')\phi=\phi$ for all $k'$ in an open $K'\subset G'_f$, then $\lift_\phi F$ is right $K'$-invariant.
\end{lemma}

\begin{proof}
By \cref{p3:lem:moderate}, $|F(g)\theta_\phi(g,h)|\le C\hgt(h)^A\cdot|F(g)|\hgt(g)^A$, and the last factor is bounded; $\Gamma_V\backslash G_V$ has finite volume
(\cref{p3:prop:reduction}(c)). Dominated convergence gives absolute convergence and continuity, and the bound gives moderate growth. Left
invariance is (W2). For the equivariance substitute $g\mapsto gk$ (the quotient measure is right invariant) and use (W1):
$\theta_\phi(gk,hk')=\theta_{\Wrep(k,k')\phi}(g,h)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace Adjunction]\label{p3:lem:adjoint}
Let $F$ on $G_V$ and $F'$ on $G_{V'}$ be continuous, automorphic and rapidly decreasing. Then
\[
\int_{\Gamma_{V'}\backslash G_{V'}}F'(h)\,\lift_\phi F(h)\,dh=\int_{\Gamma_V\backslash G_V}F(g)\,\lift^{\mathsf t}_\phi F'(g)\,dg,
\qquad\text{hence}\qquad \langle F',\lift_\phi F\rangle=\langle\mathrm{desc}_\phi F',F\rangle
\]
for the Petersson products of \cref{p3:def:typeform}.
\end{lemma}

\begin{proof}
The function $(h,g)\mapsto F'(h)\theta_\phi(g,h)F(g)$ on $(\Gamma_{V'}\backslash G_{V'})\times(\Gamma_V\backslash G_V)$ is bounded by
$C\,|F'(h)|\hgt(h)^A\,|F(g)|\hgt(g)^A$ (\cref{p3:lem:moderate}), which is bounded, and the product space has finite volume. Fubini gives the first
identity; the second follows by applying it to $\overline{F'}$ and conjugating, since $\langle F_1,F_2\rangle=\int\overline{F_1}F_2$.
\end{proof}

\subsection{The lifts along the chain}\label{p3:subsec:chainlifts}

Fix a tame character $\vartheta$ with modulus $Q$ and level places $\Pl=\Pl_\vartheta$. For $0\le j\le m$ let $\varsigma_{Y_j}$ be the
Harish-Chandra parameter of $Y_j$ of \cref{p3:rem:signsbyindex} (at each $\tau$, with its distribution of entries over the signs), and
$\cA(Y_j):=\bigcup_K\cA_{\varsigma_{Y_j}}(Y_j,K)$ the forms of type $e_{\varsigma_{Y_j}}$ of any level. Write $n=r+jt=\mathrm{rk}\,Y_j$,
$n'=n+t=\mathrm{rk}\,Y_{j+1}$. We do \emph{not} identify $Y_j$ with a Hermitian subspace of $Y_{j+1}$: in general no isometric embedding exists
(for $j$ even the number of negative vectors drops by one from $Y_j$ to $Y_{j+1}$, \cref{p3:rem:signsbyindex}). What is used is only the matrix
$\mathrm{incl}=\binom{1_n}0\in M_{n'\times n}(\cO_E)$ read in the frame coordinates of \cref{p3:def:space} at the finite places of $\Pl$, where both
groups are $\GL_n(E_w)$, $\GL_{n'}(E_w)$ and the datum below is the indicator of the integral maps congruent to $\mathrm{incl}$ modulo $w$.

\emph{Dependence on frames.} At the chosen places the frames of $Y_j$ are fixed modulo $w$ by \cref{p3:def:lattice}. At the places of $Q$ they are an
arbitrary choice; two orthonormal frames of the unimodular lattice differ by an element of $K_0$. If the frames of $Y_j$ at $Q$ are changed by
$\delta_j\in K_0(Y_j)$ ($0\le j\le m$), then by (W3) of \cref{p3:lem:weilformulas} the datum $\Ups_{j+1}$ of \cref{p3:def:lift} becomes $c\,\Wrep(\delta_j,
\delta_{j+1})\Ups_{j+1}$ with $c$ a root of unity, hence, by \cref{p3:lem:liftconv}, $\lift_{j+1}F$ becomes $c\,\lift_{j+1}(F(\cdot\,\delta_j^{-1}))
(\cdot\,\delta_{j+1})$. Since forms in $V$ have level $\Kpr$, which contains $K_{0,w}$ for $w\in Q$ ($Q$ is prime to $M$), induction on $j$ shows that
$\Theta_\vartheta y$ becomes $c'\,\Theta_\vartheta y(\cdot\,\delta_m)$ with $|c'|=1$, while $J_m(\vartheta)$ and $\chi_\vartheta$ are transported by conjugation
by $\delta_m$. Right translation by $K_0$ and multiplication by a root of unity preserve the integral structures and the Petersson norms used later, so
the choice is harmless; we fix one.

\begin{lemma}[\AnalysisTag{REP}\enspace Parameters along the chain]\label{p3:lem:chainparams}
Put $\tilde\varsigma_{Y_j}=\varsigma_{Y_j}+\frac12[j\text{ odd}]$ (the parameter before the lowering of \cref{p3:rem:signsbyindex}). Then at every
$\tau$:
\begin{enumerate}[label=(\alph*)]
\item as a multiset, $\tilde\varsigma_{Y_{j+1},\tau}=\tilde\varsigma_{Y_j,\tau}\sqcup\bigl(-\kappa_{j+1}(\tau)+[t]\bigr)$, where
 $[t]=(\frac{t-1}2,\frac{t-3}2,\dots,\frac{1-t}2)$; the new block is carried by the $t$ new (positive) vectors;
\item the entries of $\tilde\varsigma_{Y_j}$ larger than $-\kappa_{j+1}$ keep their signs in $Y_{j+1}$, and those smaller than $-\kappa_{j+1}$ change
 sign;
\item every entry of $\tilde\varsigma_{Y_j,\tau}$ has distance at least $h=r^8$ from the centre $-\kappa_{j+1}(\tau)$ of the new block.
\end{enumerate}
Equivalently, with the splitting characters of \cref{p3:def:weilrep}(c) for $\nu=\nu_{j+1}$ (the character on $\det$ of $\U(Y_j)$ has weight
$\lfloor n'/2\rfloor-\kappa_{j+1}$, the one on $\det$ of $\U(Y_{j+1})$ has weight $\lfloor n/2\rfloor-\kappa_{j+1}$): the entries of $\varsigma_{Y_{j+1}}+\kappa_{j+1}+\frac{n\bmod 2}2$ are those of
$\varsigma_{Y_j}+\kappa_{j+1}+\frac{n'\bmod2}2$ together with $[t]$.
\end{lemma}

\begin{proof}
By \cref{p3:rem:signsbyindex}, $\tilde\varsigma_{Y_j}$ is $\varsigma$ on the first $r$ vectors followed by the blocks $-\kappa_l+[t]$, $1\le l\le j$, on
positive vectors; this gives (a). For (b): the entries of $\varsigma$ are $\varsigma(i)$, $0\le i\le r-1$; the small ones ($i\le k-2$) and the blocks
$l\le j$ are positive in both spaces and lie above $-\kappa_{j+1}$. The large entry with index $i=k-1+a$ ($0\le a\le m-1$) is $h-\kappa_{a+1}$; it lies
above $-\kappa_{j+1}$ iff $a\le j$. Its sign in $Y_j$ is $-1$ iff $a>j$ and $a-j$ odd; in $Y_{j+1}$ iff $a>j+1$ and $a-j-1$ odd. For $a\le j$ both are
$+1$; for $a=j+1$ the sign changes from $-1$ to $+1$; for $a>j+1$ the parity of $a-j$ changes. (c): the nearest entries are $h-\kappa_{j+1}$ and
$h-\kappa_{j+2}=-\kappa_{j+1}-h$ (distance $h$), the blocks $l\le j$ are at distance $\ge(\kappa_{j+1}-\kappa_l)-\frac{t-1}2\ge\Delta-\frac{t-1}2$, and the
small entries are at distance $>\kappa_{j+1}-\frac k2$. The last statement is (a) rewritten: $n=r+jt\equiv1+j$, $n'\equiv j\pmod 2$ ($r,t$ odd), and
$\varsigma_{Y_j}=\tilde\varsigma_{Y_j}-\frac12[j\text{ odd}]$.
\end{proof}

So the step $Y_j\to Y_{j+1}$ is the ``insertion of a block in a gap'' of the local theta correspondence: entries above the block stay on their side,
entries below it move to the other side, and the block sits in a gap of size $\ge h-\frac12$. This is the shape of \cite[Thm.~2.7(b), p.~641]{Paul1999} (stated there without proof as a result of J.-S.~Li, Duke Math.\ J.\ 61 (1990), not opened;
it concerns Howe quotients of genuine discrete series of the two-fold covers, for arbitrary rank difference, and gives only the correspondence of
parameters, none of the operator statements of \cref{p3:prop:localtheta}(b),(c) or \cref{p3:lem:localthetagen}(i)--(iv); its hypothesis follows from
\ref{p3:lgen:M2} and the distinctness of the entries alone: no $\xi_c$ lies in $[t']$, the $\xi_c$ lie in the coset $\frac{t'-1}2+\Z$ of the entries of $[t']$, and
$[t']$ contains every point of that coset of absolute value $\le\frac{t'-1}2$, so $|\xi_c|\ge\frac{t'+1}2$; the translation of Paul's genuine parameters to
$\Wrep_{a,b}$ by the shifts $\mathrm w_a$, $\mathrm w_b$, $\frac n2$, $\frac{n'}2$ of \cref{p3:lem:localthetagen} is not carried out here (Paul works with genuine representations of the two-fold covers; Part~III does not use that theorem);
one half of it is discussed in \cref{p3:gf:rem:whichsplitting}, which no proof uses: at a real place the splitting of (B2) is expected to be the one attached to $\upsilon^{-1}$ (proved there for $W$ of signature $(1,1)$; the metaplectic exponent there was not checked against a source), so a reading of a source normalised by $\upsilon$ would be shifted by $\det^{-1}$)
with Paul's $m$ equal to our $t$; his hypothesis that the entries nearest to the block are at distance $\ge\frac{t+1}2$ from its centre (in his
normalisation, where the block is centred at $0$) holds because $h-\frac12=r^8-\frac12>\frac{5r+1}2=\frac{t+1}2$.

\begin{definition}[Joint harmonic]\label{p3:def:jointharmonic}
Let $\tau\in\Phi$, let $V$, $V'$ be spaces, $a$, $b$ automorphic characters of $\U(1)$ and $\Wrep=\Wrep_{a,b}$ (\cref{p3:def:weilrep}(b)), and let
$\lambda$, $\lambda'$ be Harish-Chandra parameters at $\tau$ for the signs of $V$, resp.\ $V'$. Let $\pi_{\lambda}$, $\pi_{\lambda'}$ be the discrete series of
$G_\tau=\U(V)_\tau$ and $G'_\tau=\U(V')_\tau$ with these parameters, $\Lambda^\vee$ the lowest $K_\tau$-type of the contragredient
$\pi_\lambda^\vee$ and $\Lambda'$ the lowest $K'_\tau$-type of $\pi_{\lambda'}$. A \emph{joint harmonic} for $(\lambda,\lambda')$ (with respect to $\Wrep_{a,b}$) is a non-zero
polynomial Fock vector $P$ for the local Weil representation $\Wrep_\tau$ of (W4) which is harmonic for both $K_\tau$ and $K'_\tau$ (in Howe's
sense), is a highest weight vector of weight $\Lambda^\vee=-\Lambda$ for $K_\tau$ \emph{for the positive system of compact roots determined by
$-\lambda$} (equivalently: a lowest weight vector of weight $-\Lambda$ for the positive system of $\lambda$; $\Lambda$ is the highest weight of the
lowest $K_\tau$-type of $\pi_\lambda$), and is a highest weight vector of weight $\Lambda'$ for $K'_\tau$ (positive system of $\lambda'$).
(For definite $V$, $V'$ the groups at $\tau$ are compact, $\pi_\lambda$ is finite-dimensional and is its own lowest $K_\tau$-type, and the
harmonicity condition is empty; see the proof of \cref{p3:lem:definitelift}.) Along the chain, $V=Y_j$, $V'=Y_{j+1}$, $\lambda=\varsigma_{Y_j,\tau}$, $\lambda'=\varsigma_{Y_{j+1},\tau}$ and
$\Wrep=\Wrep_{\nu_{j+1}}$ (\cref{p3:def:weilrep}(c)).
\end{definition}

The choice of positive system on the $K_\tau$-side is forced: $\check e_\lambda(x)=d_\lambda\langle v_\Lambda,\pi_\lambda(x)v_\Lambda\rangle$ (inner products
conjugate-linear in the first variable, as everywhere in this Part; see the proof of \cref{p3:prop:localtheta}) satisfies
$\check e_\lambda(xs)=\Lambda(s)\check e_\lambda(x)$ for $s$ in the compact torus, so if $P$ has $K_\tau$-weight $\mu$ then
$\mu(s)\Wrep_\tau(\check e_\lambda,1)P=\Wrep_\tau(\check e_\lambda,1)\Wrep_\tau(s,1)P=\Lambda(s)^{-1}\Wrep_\tau(\check e_\lambda,1)P$, and
$\Wrep_\tau(\check e_\lambda,1)P\ne0$ forces $\mu=-\Lambda$.

\begin{proposition}[\NumberTag{AUT}\enspace Local input]\label{p3:prop:localtheta}
Let $\tau\in\Phi$, $0\le j<m$, $\lambda=\varsigma_{Y_j,\tau}$, $\lambda'=\varsigma_{Y_{j+1},\tau}$, $\Wrep=\Wrep_{\nu_{j+1}}$ for the pair $(Y_j,Y_{j+1})$
(the chain case of \cref{p3:def:jointharmonic}), $e_\lambda$, $e_{\lambda'}$ the type kernels at $\tau$
(\cref{p3:def:typeform}), $\check e_\lambda(x)=e_\lambda(x^{-1})$, and $\Wrep_\tau(f)=\int f(x)\Wrep_\tau(x)\,dx$ for integrable $f$ on $G_\tau$ or $G'_\tau$.
\begin{enumerate}[label=(\alph*)]
\item A joint harmonic $P_\tau$ for $(\lambda,\lambda')$ exists, and is unique up to a scalar.
\item For every joint harmonic $P$: $\Wrep_\tau(1,e_{\lambda'})\,\Wrep_\tau(\check e_\lambda,1)P=\Wrep_\tau(\check e_\lambda,1)P$.
\item $\Wrep_\tau(\check e_\lambda,1)P\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Idea of the proof.} We do not use Howe duality or the published local theta correspondence. Everything takes place in the
polynomial (Fock) model at one real place, with the two commuting actions written as explicit differential operators. Existence and
uniqueness of the joint harmonic are statements about polynomials (\cref{p3:gf:jhexist,p3:gf:jhunique}). For (b), project $P$ to
$p=\Wrep_\tau(\check e_\lambda,1)P$. Then $p$ is a $K'_\tau$-highest weight vector of weight $\Lambda'$, because the projection commutes
with $G'_\tau$. Its $G'_\tau$-Casimir eigenvalue is $\kappa_{\lambda'}$: the two Casimir operators differ on $P$ by an explicit scalar
(\cref{p3:gf:casimircomp}), and $\Wrep_\tau(\check e_\lambda,1)$ turns the $G_\tau$-Casimir into the scalar $\kappa_{-\lambda}$. A rigidity
property of discrete series with a large gap then forces $p$ to lie in the $\pi_{\lambda'}$-part, where $e_{\lambda'}$ fixes it. (c) is a
positivity statement proved by polar decomposition. The general form, \cref{p3:gf:corr}, is stated under the block condition (M) and is
also the proof of \cref{p3:lem:localthetagen}. The facts about the Fock model (\cref{p3:gf:fockinputs}) are proved in Part~III's own model
(Part~III); classical facts about one discrete series are collected as base items (\cref{p3:gf:dsinputs}) and proved from cited sources
(\cref{p3:gf:smooth}(b), Part~III, and \cref{p3:gf:fjv:subsec}).

\medskip\noindent\textbf{1. The Fock model at one real place.} Fix $\tau$ and drop it from the notation. Let $V$, $V'$ have ranks $n\le n'$ and
signs $\varepsilon=(\varepsilon_c)_{c\in C}$, $\varepsilon'=(\varepsilon'_r)_{r\in R}$ at $\tau$, with $C=\{1,\dots,n\}$, $R=\{1,\dots,n'\}$,
$G=\U(\varepsilon)$, $G'=\U(\varepsilon')$, and $t'=n'-n$. The pair acts on $X\in M_{n'\times n}(\C)$ by $(g,h)\cdot X=hXg^{-1}$. Let $\mathrm{Pol}=\C[x_{rc}]$
be the polynomials in the entries; the variable $x_{rc}$ has the sign $\eta_{rc}=\varepsilon'_r\varepsilon_c$. For $i=(r,c)$ put
\[
A_i=x_i,\ B_i=\partial/\partial x_i\quad(\eta_i=1),\qquad A_i=-\partial/\partial x_i,\ B_i=x_i\quad(\eta_i=-1),
\]
so that the $A_i$ commute, the $B_i$ commute and $[B_i,A_j]=\delta_{ij}$. Let $\mathrm w_a$, $\mathrm w_b$ be the weights at $\tau$ of the characters
$a$ (on $\det$ of $\U(V')$) and $b$ (on $\det$ of $\U(V)$) of $\Wrep=\Wrep_{a,b}$. By (W4) of \cref{p3:lem:weilformulas}, the local
representation $\Wrep_\tau$ of $G\times G'$ is the Fock model of the pair, twisted by $\det h^{\mathrm w_a}\det g^{-\mathrm w_b}$.
We use it in the following form.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace Fock model]\label{p3:gf:fockinputs}
The Fock model has the following properties.
\begin{enumerate}[label=(F\arabic*)]
\item $\Wrep_\tau$ is a strongly continuous unitary representation of $G\times G'$ on a Hilbert space $\mathcal F$ (the Fock space).
 $\mathrm{Pol}$ is a dense subspace of $\mathcal F$ consisting of smooth vectors, and the inner product restricted to $\mathrm{Pol}$ is the
 Fischer product: monomials are orthogonal and $\langle x^d,x^d\rangle=d!$. On $\mathrm{Pol}$ the complexified derived actions are given by the
 following formulas, for the matrix units $E_{ab}$ of $\mathfrak{gl}_{n'}$ (acting through $G'$) and of $\mathfrak{gl}_n$ (acting through $G$):
 \[
 d\Wrep'(E_{ab})=\sum_{c\in C}A_{ac}B_{bc}+\mathrm w_a\delta_{ab},\qquad d\Wrep(E_{ab})=-\sum_{r\in R}B_{ra}A_{rb}+(n'-\mathrm w_b)\delta_{ab}.
 \]
 The polynomial Fock vectors $P\phi^0_\tau$ of \cref{p3:subsec:weilrep} are the elements of $\mathrm{Pol}$. For $P\in\mathrm{Pol}$ the coefficient $y\mapsto\langle\varrho_\tau(y)\phi^0_\tau,P\phi^0_\tau\rangle$ against the Heisenberg translates of the
 vacuum ($y\in M_{n'\times n}(\C)$, $\varrho_\tau$ the Heisenberg representation at $\tau$) is a polynomial in the real coordinates of $y$ times the
 vacuum coefficient $y\mapsto\langle\varrho_\tau(y)\phi^0_\tau,\phi^0_\tau\rangle$, a Gaussian.
\item Let $z\in G$ be a positive definite Hermitian matrix, and let $P\in\mathrm{Pol}\smallsetminus\{0\}$ be such that no monomial of $P$ contains two
 variables $x_{rc}$, $x_{rd}$ of one row with $\varepsilon_c\ne\varepsilon_d$. Then $\langle P,\Wrep_\tau(z,1)P\rangle>0$. Likewise
 $\langle P,\Wrep_\tau(1,z')P\rangle>0$ for positive definite Hermitian $z'\in G'$ if no monomial of $P$ contains two variables $x_{ac}$, $x_{bc}$ of
 one column with $\varepsilon'_a\ne\varepsilon'_b$.
\end{enumerate}
\end{lemma}

\begin{remark}[torus weights and the normalisation (B2)]\label{p3:gf:rem:torusweights}
The sign of the diagonal torus action in (F1), hence in (W4), follows from Part~III's own normalisation (B1), (B2) of \cref{p3:gf:lem:base}.
Take one real place $\tau$, a line of sign $\varepsilon$, and $s=\Im\tau(\jmath)>0$. With $\beta$ and $\vac$ of \cref{p3:gf:subsubsec:realisation}
($\psi_E$ at $\tau$ is $z\mapsto e^{-2\pi i\cdot2\Re z}$), $\beta(y,x)=e^{2\pi is\varepsilon\Im(\bar xy)}$, so $\beta(y,x)\vac(x-y)=\vac(x)\vac(y)e^{2\pi s\bar xy}$ for
$\varepsilon=+1$ and $\vac(x)\vac(y)e^{2\pi sx\bar y}$ for $\varepsilon=-1$. With $d\mu=2s\,dA$ ($\int\vac^2d\mu=1$), $\int|y|^{2k}e^{-2\pi s|y|^2}d\mu=k!/(2\pi s)^k$
and angular orthogonality, the identity \eqref{p3:gf:eq:repro} holds for $\bar x^k\vac$ ($\varepsilon=+1$), resp.\ $x^k\vac$ ($\varepsilon=-1$), and fails for the
other choice when $k\ge1$. The torus $U(1)$ preserves $\vac$, and $\Delta(g)=1$, resp.\ $\bar g=g^{-1}$; by \cref{p3:gf:prop:weilop}(d), $g$ acts on these vectors by
$g^k$, resp.\ $g^{-(k+1)}$: weight $+\deg$ on a variable of sign $+$ and $-(\deg+1)$ on a variable of sign $-$ (intrinsic: it is the spectrum of a compact
torus, independent of the identification of $\mathrm{Pol}$ with the model). For the pair, $(g,h)X=hXg^{-1}$ and $\eta_{rc}=\varepsilon'_r\varepsilon_c$, so the
diagonal entry $h_a$ acts with weight $\deg_+-\sum_{c:\eta_{ac}=-1}(\deg+1)$ on row $a$ and $g_a$ with weight $-\deg_++\sum_{r:\eta_{ra}=-1}(\deg+1)$ on column $a$
(degrees taken in the variables of that row, resp.\ column), plus the twists $\mathrm w_a$, $-\mathrm w_b$. (F1) gives on a monomial
$d\Wrep'(E_{aa})=\deg_+-\sum_{\eta=-1}(\deg+1)+\mathrm w_a$ ($x\partial$ and $-\partial x$) and $d\Wrep(E_{aa})=-\sum_{\eta=+1}(\deg+1)+\deg_-+n'-\mathrm w_b=
-\deg_++\deg_-+\#\{r:\eta_{ra}=-1\}-\mathrm w_b$ ($-\partial x$ and $x\partial$): the same. So the diagonal part of (F1), and the sign in (W4), agree with (B2) (the general case is Step~5 of the proof of
\cref{p3:gf:fockinputs} below, Part~III).
\end{remark}

\emph{Status and intended sources.} These are classical properties of the Fock (Bargmann--Segal) model of the oscillator representation
of $\U(N_+,N_-)$, $N_\pm$ the numbers of variables of sign $\pm$, restricted to the dual pair. Both items are proved below in Part~III's own model, from (B1), (B2) (Part~III); the sources are background.
(F1): that the $\tilde U$-finite vectors of the Fock model of the oscillator representation form the space of polynomials, with the complexified
symplectic Lie algebra acting by the operators $\frac12(z_i\partial_j+\partial_jz_i)$, $z_iz_j$, $\partial^2/\partial z_i\partial z_j$, is
\cite[\S2, (2.2), p.~537]{Howe1989} (stated there with references, without proof; also recalled from Howe in \cite[\S1.4, p.~391]{Paul1998}).
Changed here: the derived action of the dual pair $\U(p,q)\times\U(r,s)$ is written in the operators $A_iB_j$ (variables for one sign, derivatives
for the other), with the Fischer normalisation $\langle x^d,x^d\rangle=d!$ and the shifts $\mathrm w_a$, $n'-\mathrm w_b$; these explicit formulas
are not in Howe ($\mathcal F$, the group action and the harmonics, but not the derived
action, are in \cite[\S1, (1.9), pp.~36--39; p.~41]{Davidson1987}, for a compact second member); \cite[III.1--III.2, pp.~31--34]{KashiwaraVergne1978}
(opened) covers only the case of a compact second member, in a mixed model.
That the twisted Fock model is the archimedean component of \cref{p3:def:weilrep}, with exactly the shifts $\mathrm w_a$ and $n'-\mathrm w_b$,
is Step~1 of that proof (the identification of $\mathrm{Pol}$ with the polynomial Fock vectors is defined there, in Part~III's model); compare
\cref{p3:rem:leanmodel} and (W4). The formalisation proves (F1) on an $L^1$ space of vacuum coefficients, as the proof below does.
(F2): for a compact second member $\U(k)$, Davidson \cite[Prop.~2.2, p.~41]{Davidson1987} proves, for a harmonic $h$ (orthogonal to the ideal
generated by the $\U(k)$-invariants with zero constant term, p.~41) and $g=\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)\in\U(p,q)$, that
$\omega(g)h=q_{BD^{-1}}(\det A)^{-k}L(A,D^{*-1})h$ with $L(A,D)f(z_1,z_2)=f(A^{-1}z_1,D^*z_2)$, where
$q_{BD^{-1}}-1=\sum_{j\ge1}(\pi(z_1|BD^{-1}z_2))^j/j!$ is not a polynomial but has all its homogeneous components in that ideal (\cite[p.~37]{Davidson1987}, for $q_T$);
since homogeneous components of different degrees are orthogonal in the Fock space and $h$ is a polynomial,
$\langle h,\omega(z)h\rangle=(\det A)^{-k}\langle h,L(A,D^{*-1})h\rangle$, which is positive for positive definite Hermitian $z$ ($A$, $D$ are then positive
definite). Changed here: the second member is $\U(r,s)$, not compact. Restricted to $G=\U(p,q)$, the Fock model of the pair is a tensor product of a model
of type $(\U(p,q),\U(r))$ and a conjugate one of type $(\U(q,p),\U(s))$; the termwise condition of (F2) implies Davidson's harmonicity in each
factor; the determinant of \TheDocumentPossessive{} normalisation is that of the negative block, and the twist of (W4) is a character of $\det$. In this form:
the coefficient $\langle P,\Wrep(u)Q\rangle$ for block-diagonal $u$ and termwise harmonic $P$, $Q$ is a Fischer product after a linear
substitution, divided by the determinant of the negative block of $u$; for $u=z\otimes1$ with $z>0$ this is
$\det(\text{negative block})^{-1}\|P\circ b^{\mathsf H}\|^2>0$, where $bb^{\mathsf H}$ is the inverse of the complex-linear part of $u$.
The extension is proved below (Step~7 of the proof, Part~III), without these sources.
\emph{Proof of \cref{p3:gf:fockinputs}.} Both items are proved here in the archimedean factor of \TheDocumentPossessive{} own model (\cref{p3:gf:prop:realisation},
\cref{p3:gf:lem:sum}); the sources named under ``Status and intended sources'' are not needed for any step. Fix $\tau$, write
$\mathcal W_\tau=M_{n'\times n}(\C)$ with coordinates $y_i$, $i=(r,c)$, and signs $\eta_i=\varepsilon'_r\varepsilon_c$ (the form of $W$ at $\tau$ is
$h(X,Y)=\sum_i\eta_i\bar X_iY_i$, \cref{p3:gf:subsubsec:realisation}); put $s=\Im\tau(\jmath)>0$. The factor at $\tau$ of $(\beta,\vac,\mu)$ is the product over $i$ of
the rank-one data $\beta_i(y,x)=e^{2\pi is\eta_i\Im(\bar x_iy_i)}$ (as $\psi_E(z)=e^{-2\pi i\cdot2\Re z}$ at $\tau$), $\vac_i(x)=e^{-\pi s|x_i|^2}$, $d\mu_i=2s\,dA$
($\int\vac_i^2d\mu_i=1$). Let $\Sm_\tau=\Sm(\mathcal W_\tau,\beta,\vac)$ be the model, $\omega$ the action of $\U(\eta)=\U(W)(\Ep_\tau)$ on it with the multiplier
$\Delta(g)=\overline{\det d(g)}$ ($d(g)$ the block on the coordinates of sign $-1$), so that $\Wrep_\tau(g,h)=a_\tau(\det h)b_\tau(\det g)^{-1}\omega(\mathbf i(g,h))$ with
$a_\tau(\det h)=\det h^{\mathrm w_a}$, $b_\tau(\det g)=\det g^{\mathrm w_b}$.

\emph{Step 1: the Fock form of the model.} Put $\zeta_i(x)=\bar x_i$ if $\eta_i=1$ and $\zeta_i(x)=x_i$ if $\eta_i=-1$. A one-line computation per coordinate gives
\[
K(x,y):=\beta(y,x)\vac(x-y)=\vac(x)\vac(y)\exp\bigl(2\pi s\,\zeta(x)\cdot\overline{\zeta(y)}\bigr),\qquad \zeta\cdot\bar\zeta'=\textstyle\sum_i\zeta_i\bar\zeta'_i
\]
($2\pi is\Im z+2\pi s\Re z=2\pi sz$ for $z=\bar x_iy_i$, resp.\ $2\pi s\bar z$ for $\eta_i=-1$). Hence, by \eqref{p3:gf:eq:repro}, every $v\in\Sm_\tau$ is $v=\vac\cdot F_v\circ\zeta$ with
$F_v(z)=\int v(y)\vac(y)e^{2\pi s\,z\cdot\overline{\zeta(y)}}d\mu(y)$ an entire function of $z\in\C^N$ (the integrand is dominated locally uniformly in $z$, $v$ being bounded and
$\vac(y)e^{c|y|}$ integrable). By polar coordinates, $\int\zeta(y)^d\overline{\zeta(y)}^m\vac(y)^2d\mu=\delta_{dm}\,d!\,(2\pi s)^{-|d|}$ (multi-indices). Expanding the exponential, it
follows that $\vac\cdot\zeta^d$ satisfies \eqref{p3:gf:eq:repro}, so $\mathrm{Pol}_\vac=\{\vac\cdot P\circ\zeta:P\text{ a polynomial}\}\subset\Sm_\tau$, and in the variables
$x_i:=\sqrt{2\pi s}\,\zeta_i$ the inner product of $\Sm_\tau$ on $\mathrm{Pol}_\vac$ is the Fischer product, $\langle x^d,x^{d'}\rangle=\delta_{dd'}d!$, with the vacuum $\vac$
corresponding to $1$. We identify $\mathrm{Pol}$ of the statement with $\mathrm{Pol}_\vac$ in this way; these are the polynomial Fock vectors of the archimedean
factor, and the Fock space $\mathcal F$ is the completion $H_\tau$ of $\Sm_\tau$ (\cref{p3:gf:prop:realisation}). $\mathrm{Pol}_\vac$ is dense in $H_\tau$: $\varrho(a)\vac=K(\cdot,a)=
\vac(a)\sum_d(2\pi s)^{|d|}\overline{\zeta(a)}^d\zeta^d\vac/d!$ in $H_\tau$ (the series converges, the squared norms of its orthogonal terms being $\vac(a)^2(2\pi s)^{|d|}|\zeta(a)^d|^2/d!$, and its inner
product with every $\varrho(b)\vac$ is $\sum_d\vac(a)\vac(b)(2\pi s)^{|d|}\overline{\zeta(a)}^d\zeta(b)^d/d!=K(b,a)=\langle\varrho(b)\vac,\varrho(a)\vac\rangle$), so a vector
orthogonal to $\mathrm{Pol}_\vac$ is orthogonal to all $\varrho(a)\vac$, which span a dense subspace (\cref{p3:gf:lem:schur}(a)). The coefficient of $v=\vac\cdot P\circ\zeta$ is
$\langle\varrho(y)\vac,v\rangle=v(y)$ (\cref{p3:gf:lem:model}(e)), a polynomial in the real coordinates of $y$ times the vacuum coefficient $\vac(y)$, a Gaussian.
$\Wrep_\tau$ is unitary and strongly continuous on $H_\tau$ (\cref{p3:gf:prop:weilop}(c),(f), and the characters). This gives every assertion of (F1) except the formulas.

\emph{Step 2: the Heisenberg operators on $\mathrm{Pol}_\vac$.} For $a\in\C^N$, $t\mapsto\varrho(ta)v$ is differentiable in $\Sm_\tau$ for $v\in\mathrm{Pol}_\vac$ (difference
quotients converge pointwise and are dominated by a polynomial times a Gaussian), and $d\varrho(a)v$ is given by the first-order differential operator
$(\mathfrak D_af)(x)=\partial_t\beta(ta,x)|_{t=0}f(x)+\partial_tf(x-ta)|_{t=0}$ (the derivative at $t=0$ of $t\mapsto\beta(ta,x)f(x-ta)$). On $f=\vac\cdot F\circ\zeta$ with $F$ entire,
$\mathfrak D_a(\vac F\circ\zeta)=\vac\cdot(\mathcal D_aF)\circ\zeta$, where in the variables $x_i$ and with $A_i,B_i$ as in the statement,
\[
\mathcal D_a=\sqrt{2\pi s}\textstyle\sum_i\bigl(a_iA_i-\eta_i\bar a_iB_i\bigr)
\]
(for $\eta_i=1$: $2\pi s\bar x_ia_i$ from $\beta$ and $\vac$, and $-\bar a_i\partial_{\zeta_i}$; for $\eta_i=-1$: $2\pi s\bar a_ix_i$ and $-a_i\partial_{\zeta_i}$). Taking $a$ and $\sqrt{-1}\,a$, the
operators $\mathcal D_a$ span the multiplications by the $x_i$ and the derivations $\partial/\partial x_i$.

\emph{Step 3: the vectors of $\mathrm{Pol}_\vac$ are smooth for $\omega$.} By \cref{p3:gf:prop:weilop} and $(\varrho(a)\vac)(y)=\beta(a,y)\vac(y-a)$,
\[
\Psi(g,a):=\omega(g)\varrho(a)\vac=\Delta(g)\int_{\mathcal W_\tau}\beta(a,y)\vac(y-a)\,\varrho(gy)\vac\,d\mu(y)
\]
(Bochner integral in $\Sm_\tau$). The map $b\mapsto\varrho(b)\vac=K(\cdot,b)$ is $C^\infty$ into $\Sm_\tau$ with $\|\partial^\alpha_b\varrho(b)\vac\|\le C_\alpha(1+|b|)^{|\alpha|}$ (the derivatives
are polynomials of degree $\le|\alpha|$ in $(x,b)$ times $\beta(b,x)\vac(x-b)$); $\Delta$ is a polynomial in $g$; so the integrand is $C^\infty$ in $(g,a)$ with derivatives
dominated, locally uniformly, by a polynomial in $y$ times $\vac(y-a)$, and $\Psi$ is $C^\infty$ on $\U(\eta)\times\C^N$. Since $\vac(a)^{-1}\varrho(a)\vac=
\vac\cdot e^{2\pi s\zeta\cdot\overline{\zeta(a)}}$, its Wirtinger derivatives in $\overline{\zeta(a)}$ at $a=0$ are $(2\pi s)^{|d|}\zeta^d\vac$; so
$\omega(g)\zeta^d\vac=(2\pi s)^{-|d|}\partial^d_{\overline{\zeta(a)}}\bigl[\vac(a)^{-1}\Psi(g,a)\bigr]_{a=0}$ is $C^\infty$ in $g$. Likewise, as
$\varrho(b)\varrho(a)\vac=\beta(b,a)\varrho(a+b)\vac$, $(g,b)\mapsto\omega(g)\varrho(b)v$ is $C^\infty$ for every $v\in\mathrm{Pol}_\vac$. (Smoothness in $\Sm_\tau$ implies smoothness in $H_\tau$, whose norm is dominated by that of $\Sm_\tau$, \cref{p3:lem:moderate}(a).)

\emph{Step 4: the commutation relation.} Let $\mathfrak g=\{X:X^{\mathsf H}D+DX=0\}$, $D=\diag(\eta)$, be the Lie algebra of $\U(\eta)$, $X\in\mathfrak g$, $v\in\mathrm{Pol}_\vac$,
and $u_g=\omega(g)v$. By (B2), $(\omega(g)\varrho(b)v)(x)=\beta(gb,x)\,u_g(x-gb)$ for all $x$; the left side is $C^\infty$ in $(g,b)$ (Step~3, evaluation being continuous),
so $(g,y)\mapsto u_g(y)$ is $C^\infty$, and $\partial_tu_{e^{tX}}|_{t=0}=d\omega(X)v$ pointwise. Applying $\partial_t\partial_{t'}|_{0}$ to the identity at $g=e^{tX}$, $b=t'w$:
the left side gives $d\omega(X)d\varrho(w)v$, and the right side, by the product rule, gives $\mathfrak D_{Xw}v+\mathfrak D_w\bigl(d\omega(X)v\bigr)$ (the term
$\partial_t\partial_{t'}\beta(t'e^{tX}w,x)$ is the multiplier part of $\mathfrak D_{Xw}$). On the other side, put $T(X)=\sum_{i,j}X_{ij}A_iB_j$ (on polynomials in the $x_i$).
From $[A_iB_j,A_k]=\delta_{jk}A_i$, $[A_iB_j,B_k]=-\delta_{ik}B_j$ and the identity $\eta_iX_{ij}=-\eta_j\bar X_{ji}$ (which is $X^{\mathsf H}D+DX=0$),
$[T(X),\mathcal D_w]=\mathcal D_{Xw}$. Hence $E:=d\omega(X)-T(X)$, a map from $\mathrm{Pol}_\vac$ to $\{\vac\cdot G\circ\zeta:G\text{ entire}\}$, commutes with every $\mathcal D_w$, i.e.\ with
the multiplications by $x_i$ and with $\partial/\partial x_i$. So $E(x^d\vac)=x^dE(\vac)$, and $E(\vac)=\vac\cdot G$ with $\partial_iG=E(\partial_i1)=0$: $G$ is a constant
$c(X)$, and $d\omega(X)=T(X)+c(X)$ on $\mathrm{Pol}_\vac$. In particular $d\omega(X)$ preserves $\mathrm{Pol}_\vac$.

\emph{Step 5: $c=0$.} (i) \emph{Diagonal $X$.} For $k=\diag(\kappa_i)$, $|\kappa_i|=1$: $k$ preserves $\vac$, $\Delta(k)=\prod_{\eta_i=-1}\bar\kappa_i$, and by
\cref{p3:gf:prop:weilop}(d) $\omega(k)(\zeta^d\vac)=\Delta(k)(\zeta^d\circ k^{-1})\vac=\prod_{\eta_i=1}\kappa_i^{d_i}\prod_{\eta_i=-1}\kappa_i^{-d_i-1}\zeta^d\vac$. For
$X=\diag(\sqrt{-1}\theta_i)$ this gives $d\omega(X)=\sum_{\eta_i=1}\sqrt{-1}\theta_id_i-\sum_{\eta_i=-1}\sqrt{-1}\theta_i(d_i+1)$ on $x^d$, which is $T(X)$ ($A_iB_i=x_i\partial_i$,
resp.\ $-\partial_ix_i$). So $c(X)=0$. (This is the computation of \cref{p3:gf:rem:torusweights}.) (ii) \emph{Invariance.} For such $k$,
$d\omega(\mathrm{Ad}(k)X)=\omega(k)d\omega(X)\omega(k)^{-1}$ on $\mathrm{Pol}_\vac$ (differentiate $\omega(k)\omega(e^{tX})\omega(k)^{-1}=\omega(e^{t\mathrm{Ad}(k)X})$). Hence
$c(\mathrm{Ad}(k)X)-c(X)=\omega(k)T(X)\omega(k)^{-1}-T(\mathrm{Ad}(k)X)$, a scalar; apply it to $\vac$ and compare constant terms: $\omega(k)^{\pm1}$ multiplies $\vac$ by
$\Delta(k)^{\pm1}$ and preserves degrees, and the constant term of $T(Y)\vac$ is $-\sum_{\eta_j=-1}Y_{jj}$, the same for $Y=X$ and $Y=\mathrm{Ad}(k)X$. So
$c(\mathrm{Ad}(k)X)=c(X)$. (iii) $c$ is real-linear, so $c(X)=\int c(\mathrm{Ad}(k)X)\,dk=c(X_{\rm diag})=0$, the integral over the diagonal torus, which replaces $X$ by its
diagonal part.

\emph{Step 6: the formulas of (F1).} The pair acts by $X\mapsto hXg^{-1}$, so $E_{ab}\in\mathfrak{gl}_{n'}$ acts on $\mathcal W_\tau$ by $X\mapsto E_{ab}X$, i.e.\ the matrix with entries
$1$ at $((a,c),(b,c))$, $c\in C$, and $E_{ab}\in\mathfrak{gl}_n$ by $X\mapsto-XE_{ab}$, entries $-1$ at $((r,b),(r,a))$. Since $d\omega=T$ is complex-linear on $\mathfrak g$, its
complexification is $T$ on $\mathfrak{gl}_N\supset\mathfrak{gl}_{n'}\oplus\mathfrak{gl}_n$: $d\omega'(E_{ab})=\sum_cA_{ac}B_{bc}$ and
$d\omega(E_{ab})=-\sum_rA_{rb}B_{ra}=-\sum_rB_{ra}A_{rb}+n'\delta_{ab}$. The characters add $\mathrm w_a\delta_{ab}$, resp.\ $-\mathrm w_b\delta_{ab}$. This is (F1).

\emph{Step 7: (F2).} By the proof of \cref{p3:gf:prop:weilop}(b$'$), $\langle u,\omega(g)v\rangle=\Delta(g)\int v(g^{-1}y)\overline{u(y)}\,d\mu(y)$. Let $z\in G=\U(\varepsilon)$ be positive
definite Hermitian. Then $Y=\log z$ is Hermitian with $\diag(\varepsilon)Y\diag(\varepsilon)=\log(z^{-1})=-Y$, i.e.\ $Y=\bigl(\begin{smallmatrix}0&B\\B^{\mathsf H}&0\end{smallmatrix}\bigr)$
in the blocks of signs $\pm$; with a singular value decomposition $B=U\Sigma V^{\mathsf H}$ we get $z=k\,z_0\,k^{-1}$, $k=\diag(U,V)$ block-diagonal unitary and $z_0$ acting on pairs
of columns $(c_j,d_j)$ of opposite signs by $\bigl(\begin{smallmatrix}\cosh\sigma_j&\sinh\sigma_j\\ \sinh\sigma_j&\cosh\sigma_j\end{smallmatrix}\bigr)$ and trivially on the other
columns; $\mathbf i(z_0,1)^{-1}$ is $y\mapsto yz_0$ on $\mathcal W_\tau$. Since $\omega(k)$ is unitary, $\langle P,\omega(z)P\rangle=\langle P',\omega(z_0)P'\rangle$ with $P'=\omega(k)^{-1}P$ (the scalar factors of the characters have
modulus one and cancel). By \cref{p3:gf:prop:weilop}(d), $\omega(k^{-1})$ multiplies by a constant and substitutes linearly, in each row, the variables of columns of one sign
among themselves; so $P'\neq0$ is a polynomial with the same property as $P$: every monomial of $P'$ is a product over the rows $r$ and pairs $j$ of a \emph{pure} monomial in
$(x_{rc_j},x_{rd_j})$ (a power of one of the two variables) and a monomial in the remaining variables. The Gaussian $\vac(yz_0)\vac(y)$ and $\Delta(\mathbf i(z_0,1))=\prod_{r,j}\cosh\sigma_j>0$ (the block of $\mathbf i(z_0,1)$ on the coordinates of sign $-1$ is diagonal)
factor over the blocks $\{(r,c_j),(r,d_j)\}$, so for monomials $m=\prod_bm_b$, $m'=\prod_bm'_b$, $\langle m\vac,\omega(z_0)m'\vac\rangle$ is $\Delta(\mathbf i(z_0,1))$ times a product of block
integrals (with $\vac(yz_0)\vac(y)=e^{-y^{\mathsf H}My}$ on a block); on the untouched coordinates these are $\langle m_b,m'_b\rangle$. On a block (one coordinate of each sign; say $y_1$ of sign $+$, the other case is symmetric)
the substitution $y\mapsto\kappa y$, $|\kappa|=1$, preserves the Gaussian (it commutes with $z_0$) and multiplies the integrand of $m_b$, $m'_b$ by $\kappa$ to the power
$\delta(m'_b)-\delta(m_b)$, $\delta=-\deg_{y_1}+\deg_{y_2}$; distinct pure monomials have distinct $\delta$, so the block integral vanishes unless $m_b=m'_b$. For
$m_b=m'_b=\zeta_1^k$ the generating function is the complex Gaussian integral
\[
\int\exp\bigl(-y^{\mathsf H}My+\lambda(\cosh\sigma\,\bar y_1+\sinh\sigma\,\bar y_2)+\mu y_1\bigr)dA=\frac{\pi^2}{\det M}\exp\Bigl(\frac{\lambda\mu}{2\pi s\cosh\sigma}\Bigr)
\]
with
\[
M=2\pi s\cosh\sigma\begin{pmatrix}\cosh\sigma&\sinh\sigma\\ \sinh\sigma&\cosh\sigma\end{pmatrix},
\]
(complete the square; both sides are entire in $(\lambda,\mu)$), whose coefficient of $\lambda^k\mu^k$ gives the block integral $(2s)^2\pi^2(\det M)^{-1}k!\,(2\pi s\cosh\sigma)^{-k}>0$;
the same value results for $\zeta_2^k$ (replace the linear terms by $\lambda(\sinh\sigma\,y_1+\cosh\sigma\,y_2)+\mu\bar y_2$). Hence, writing $P'=\sum_mc_mm$,
$\langle P',\omega(z_0)P'\rangle=\Delta(\mathbf i(z_0,1))\sum_m|c_m|^2\prod_b(\text{positive block value})>0$. The statement for $z'\in G'$ is the same argument with rows and columns
exchanged.
 
The formulas of (F1) are those of the formalisation's pair of oscillator representations with row shift $\mathrm w_a$ and column shift
$n'-\mathrm w_b$: the target group acts on the rows of $X$ and the source group on the columns. The normalisation of the Weil
representation (\cref{p3:def:weilrep}) enters the archimedean theory only through these two shifts.

\emph{Parameters.} For a Harish-Chandra parameter $\mu$ for signs $\delta$ (\cref{p3:ssec:ds}) write $\Lambda(\mu)=\mu+\rho-2\rho_c$ (positive
system of $\mu$) and
\[
\kappa_\mu=\sum_i\bigl(\mu_i^2-\rho(\mu)_i^2\bigr)=|\mu|^2-|\rho|^2 .
\]
Note $\Lambda(-\mu)=-\Lambda(\mu)$ and $\kappa_{-\mu}=\kappa_\mu$. A vector $x$ of a representation of $\U(\delta)$ with smooth vectors is
\emph{$K$-highest of weight $\nu$ for $\mu$} if $d\sigma(E_{aa})x=\nu_ax$ for all $a$, and $d\sigma(E_{ab})x=0$ whenever $\delta_a=\delta_b$ and
$\mu_b<\mu_a$. Let $\mathcal C=\sum_{a,b}E_{ab}E_{ba}$ be the Casimir element of $\mathfrak{gl}_n$, and $\mathcal C'$ that of $\mathfrak{gl}_{n'}$.
In these coordinates \cref{p3:def:jointharmonic} says the following. A joint harmonic for $(\lambda,\lambda')$ is a non-zero $P\in\mathrm{Pol}$ such that
\begin{enumerate}[label=(J\arabic*)]
\item $P$ is $K$-highest of weight $-\Lambda(\lambda)$ for $-\lambda$, for the action of $G$;
\item $P$ is $K'$-highest of weight $\Lambda(\lambda')$ for $\lambda'$, for the action of $G'$;
\item $P$ is killed by the Laplacians of both groups (Howe's harmonicity; the operators are written out in \cref{p3:gf:jhunique}).
\end{enumerate}

\medskip\noindent\textbf{2. The block condition, and the chain.} Put $\xi'_r=\lambda'_r-\mathrm w_a+\frac n2$ ($r\in R$) and
$\xi_c=\lambda_c-\mathrm w_b+\frac{n'}2$ ($c\in C$). We say that $(\lambda,\lambda')$ satisfy \emph{(M)} if
\begin{enumerate}[label=(M\arabic*)]
\item $\lambda$ and $\lambda'$ have gap at least $500(n+n')^3$ for $\varepsilon$, resp.\ $\varepsilon'$;
\item as multisets, $\{\xi'_r\}_{r\in R}=\{\xi_c\}_{c\in C}\sqcup[t']$ with $[t']=(\frac{t'-1}2,\frac{t'-3}2,\dots,\frac{1-t'}2)$;
\item if $\xi'_r=\xi_c$, then $\xi_c\ne0$ and $\varepsilon'_r\varepsilon_c$ is the sign of $\xi_c$.
\end{enumerate}
(Under (M2) every $\xi_c$ satisfies $|\xi_c|\ge\frac{t'+1}2$. The $\xi'_r$ are distinct, because $\lambda'$ has distinct entries, so
by (M2) no $\xi_c$ is an entry of $[t']$. Moreover the $\xi_c$ and the entries of $[t']$ lie in one coset of $\Z$: $\lambda_c\in\frac{n-1}2+\Z$,
$\mathrm w_b\in\Z$, and $\frac{n-1}2+\frac{n'}2-\frac{t'-1}2=n$. The elements of that coset of absolute value $<\frac{t'+1}2$ are exactly the entries of $[t']$.)
This is the formalisation's block rule. It is the same condition as the
formalisation's matching of the doubled parameters $2\lambda'$ (rows) and $-2\lambda$ (columns) for the oscillator pair of (F1). Conditions (M1)--(M3) are the hypotheses of \cref{p3:lem:localthetagen}, with the same $\xi'$, $\xi$; nothing in this proof uses
a relation between $\mathrm w_a$ and $\mathrm w_b$. In the special case of one character $\nu$ (\cref{p3:def:weilrep}(c)), $\mathrm w_a=\lfloor\frac n2\rfloor-\mu$
and $\mathrm w_b=\lfloor\frac{n'}2\rfloor-\mu$ with $-\mu$ the weight of $\nu$, so $\xi'=\lambda'+\mu+\frac{n\bmod2}2$ and $\xi=\lambda+\mu+\frac{n'\bmod2}2$.

\begin{lemma}[\AnalysisTag{REP}\enspace The chain satisfies (M)]\label{p3:gf:chainM}
Let $0\le j<m$, $\lambda=\varsigma_{Y_j,\tau}$, $\lambda'=\varsigma_{Y_{j+1},\tau}$, and let $\Wrep=\Wrep_{\nu_{j+1}}$ be as in
\cref{p3:def:lift}. Then $(\lambda,\lambda')$ satisfy (M) with $n=r+jt$, $n'=n+t$.
\end{lemma}

\begin{proof}
By \cref{p3:def:weilrep}(c), $\nu_{j+1}$ has weight $-\kappa_{j+1}$ (\cref{p3:lem:levelplaces}(b)), so $\mathrm w_a=\lfloor\frac n2\rfloor-\kappa_{j+1}$ and
$\mathrm w_b=\lfloor\frac{n'}2\rfloor-\kappa_{j+1}$. Hence $\mu=\kappa_{j+1}$ (at $\tau$), $\xi'=\varsigma_{Y_{j+1}}+\kappa_{j+1}+\frac{n\bmod2}2$ and
$\xi=\varsigma_{Y_j}+\kappa_{j+1}+\frac{n'\bmod2}2$.
(M2) is the last statement of \cref{p3:lem:chainparams}.
(M3): every entry $e$ of $\varsigma_{Y_j}$ satisfies $|e+\kappa_{j+1}|\ge h-\frac12\ge1$ (\cref{p3:lem:chainparams}(c); the shift by $\frac12$ for odd
$j$ moves entries by at most $\frac12$). So $\xi$ has the sign of $e+\kappa_{j+1}$, i.e.\ $\xi>0$ iff $e$ lies above $-\kappa_{j+1}$. By
\cref{p3:lem:chainparams}(b), such entries keep their sign and the others change it. Hence $\varepsilon'_r\varepsilon_c=\operatorname{sgn}\xi_c$
for the row $r$ carrying the same entry.
(M1): by \cref{p3:lem:gapcheckY}, $\varsigma_{Y_j}$ and $\varsigma_{Y_{j+1}}$ have gap $\Delta$, and $500N^3<\Delta$ for every
$N\le2n_m$. Here $n+n'\le2(r+mt)\le2n_m$.
\end{proof}

\medskip\noindent\textbf{3. Joint harmonics and the Casimir comparison.} The following three lemmas are statements about polynomials.

\medskip\noindent\emph{Notation for \cref{p3:gf:jhexist,p3:gf:jhunique,p3:gf:casimircomp}.}
Write $\partial_{rc}=\partial/\partial x_{rc}$, $\Lambda=\Lambda(\lambda)$, $\Lambda'=\Lambda(\lambda')$, and $\operatorname{sgn}$ for the sign of a real
number ($\operatorname{sgn}0=0$). The inner product on $\mathrm{Pol}$ is the Fischer product $\langle f,g\rangle=\sum_m\overline{f_m}\,g_m\,m!$
($f=\sum_mf_mx^m$, $g=\sum_m g_mx^m$; conjugate-linear in $f$). Comparing coefficients of monomials gives
\begin{equation}\label{p3:gf:eq:adjoint}
\langle x_{rc}f,g\rangle=\langle f,\partial_{rc}g\rangle,\qquad \langle f,x_{rc}g\rangle=\langle\partial_{rc}f,g\rangle\qquad(f,g\in\mathrm{Pol}),
\end{equation}
and $\langle f,f\rangle>0$ for $f\ne0$. (For the first identity: the coefficient of $x^m$ in $x_{rc}f$ is $f_{m-e_{rc}}$, that of $x^{m-e_{rc}}$ in
$\partial_{rc}g$ is $m_{rc}g_m$, and $m!=m_{rc}\,(m-e_{rc})!$; the second follows by Hermitian symmetry.)

\emph{Laplacians.} For $a,b\in R$ with $\varepsilon'_a\ne\varepsilon'_b$, and for $a,b\in C$ with $\varepsilon_a\ne\varepsilon_b$, put
\begin{equation}\label{p3:gf:eq:laplacians}
\Delta'_{ab}=\sum_{c\in C:\ \eta_{ac}=-1}\partial_{ac}\partial_{bc},\qquad\qquad \Delta_{ab}=\sum_{r\in R:\ \eta_{ra}=1}\partial_{ra}\partial_{rb}.
\end{equation}
From (F1): if $\varepsilon'_a\ne\varepsilon'_b$ then $\eta_{bc}=-\eta_{ac}$, and
$d\Wrep'(E_{ab})=\sum_{c:\eta_{ac}=1}x_{ac}x_{bc}-\Delta'_{ab}$; if $\varepsilon_a\ne\varepsilon_b$ then
$d\Wrep(E_{ab})=-\sum_rA_{rb}B_{ra}=-\sum_{r:\eta_{rb}=1}x_{ra}x_{rb}+\Delta_{ab}$. So $-\Delta'_{ab}$ and $\Delta_{ab}$ are the degree-lowering parts of
the non-compact operators, and (J3) means: $\Delta'_{ab}P=0$ for all $a,b\in R$ with $\varepsilon'_a\ne\varepsilon'_b$, and $\Delta_{ab}P=0$ for all
$a,b\in C$ with $\varepsilon_a\ne\varepsilon_b$. We call $P$ \emph{termwise harmonic} if $\partial_{ac}\partial_{bc}P=0$ whenever $\varepsilon'_a\ne\varepsilon'_b$
($c\in C$) and $\partial_{ra}\partial_{rb}P=0$ whenever $\varepsilon_a\ne\varepsilon_b$ ($r\in R$). Since the coefficient of $x^m$ in
$\partial_{ac}\partial_{bc}P$ is $(m_{ac}+1)(m_{bc}+1)$ times the coefficient of $x^{m+e_{ac}+e_{bc}}$ in $P$, this says that no monomial of $P$ contains
two variables of one column from rows of opposite signs, nor two variables of one row from columns of opposite signs. Termwise harmonic
polynomials satisfy (J3), each term of \eqref{p3:gf:eq:laplacians} being zero.

\emph{Vacuum weights.} Put $v'_r=d\Wrep'(E_{rr})1$ ($r\in R$) and $v_c=d\Wrep(E_{cc})1$ ($c\in C$). Since $B_i1=0$ if $\eta_i=1$ and
$A_iB_i1=-\partial_i(x_i)=-1$ if $\eta_i=-1$, (F1) gives
\begin{equation}\label{p3:gf:eq:vacweight}
    \begin{aligned}
v'_r &= \mathrm w_a-\#\{c:\eta_{rc}=-1\}=\mathrm w_a-\tfrac12\Bigl(n-\varepsilon'_r\sum_{c\in C}\varepsilon_c\Bigr),\\
v_c &= \#\{r:\eta_{rc}=-1\}-\mathrm w_b=\tfrac12\Bigl(n'-\varepsilon_c\sum_{r\in R}\varepsilon'_r\Bigr)-\mathrm w_b.
    \end{aligned}
\end{equation}
Thus, $v'_r$ depends only on $\varepsilon'_r$, and $v_c$ only on $\varepsilon_c$.

\emph{Two facts on $\Lambda(\mu)$.} Let $\mu$ be a Harish-Chandra parameter for signs $\delta\in\{\pm1\}^N$. The coefficient of $e_i$ in $\rho$ is
$\frac12\sum_j\operatorname{sgn}(\mu_i-\mu_j)$, and in $\rho_c$ it is $\frac12\sum_{j:\delta_j=\delta_i}\operatorname{sgn}(\mu_i-\mu_j)$. Hence
\begin{equation}\label{p3:gf:eq:Lambda}
2\Lambda(\mu)_i=2\mu_i+\sum_{j}\delta_i\delta_j\operatorname{sgn}(\mu_j-\mu_i),\qquad \sum_i\Lambda(\mu)_i=\sum_i\mu_i ,
\end{equation}
the second because every root has coordinate sum $0$. Moreover \emph{$\Lambda(\mu)$ is dominant for the order of $\mu$}: if $\delta_a=\delta_b$ and
$\mu_a>\mu_b$, then $\Lambda(\mu)_a\ge\Lambda(\mu)_b$. Indeed, let $N_1$ be the number of $j$ with $\mu_b<\mu_j<\mu_a$ and $N_2\le N_1$ the number of those
with $\delta_j=\delta_a$. Then $2(\rho_a-\rho_b)=2+2N_1$ (the indices $j=a$ and $j=b$ contribute $1$ each, those strictly between contribute $2$, the
others $0$), and likewise $2(\rho_{c,a}-\rho_{c,b})=2+2N_2$. So $\Lambda(\mu)_a-\Lambda(\mu)_b=\mu_a-\mu_b-1+N_1-2N_2\ge\mu_a-\mu_b-1-N_2\ge0$, because
the $N_2$ numbers $\mu_j$ are distinct elements of $\mu_b+\Z$ strictly between $\mu_b$ and $\mu_a$.

\begin{lemma}[\AnalysisTag{REP}\enspace Consequences of (M)]\label{p3:gf:match}
Let $(\lambda,\lambda')$ satisfy (M1)--(M3), and put $s_c=\operatorname{sgn}\xi_c$ for $c\in C$.
\begin{enumerate}[label=(\alph*)]
\item The $\xi_c$ are distinct and $|\xi_c|\ge\frac{t'+1}2$. For each $c\in C$ there is exactly one $r_c\in R$ with $\xi'_{r_c}=\xi_c$; the map
 $c\mapsto r_c$ is injective, and $\eta_{r_cc}=s_c$, i.e.\ $\varepsilon'_{r_c}=s_c\varepsilon_c$. The set $R_0=R\smallsetminus\{r_c:c\in C\}$ of
 \emph{block rows} has $t'$ elements, $\{\xi'_r:r\in R_0\}=[t']$ (so $|\xi'_r|\le\frac{t'-1}2$ there), and all block rows have the same sign.
\item $\Lambda'_r=v'_r$ for $r\in R_0$.
\item For $c\in C$ the integer $k_c=s_c(\Lambda'_{r_c}-v'_{r_c})$ satisfies $k_c\ge0$ and $-\Lambda_c-v_c=-s_ck_c$. Explicitly, with
 $I_c=\{d\in C\smallsetminus\{c\}:s_d=s_c,\ |\xi_d|<|\xi_c|\}$,
 \[
 2k_c=2|\xi_c|-1-2\sum_{d\in I_c}\varepsilon_c\varepsilon_d-s_c\varepsilon_c\sum_{r\in R_0}\varepsilon'_r .
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The $\xi'_r$ are distinct since the $\lambda'_r$ are; so the multiset in (M2) has no repeated element, the $\xi_c$ are distinct and none
of them is an entry of $[t']$. Since $\lambda'_r\in\frac{n'-1}2+\Z$, $\lambda_c\in\frac{n-1}2+\Z$ and $\mathrm w_a,\mathrm w_b\in\Z$, all $\xi'_r$ and
$\xi_c$ lie in $\frac{n+n'-1}2+\Z=\frac{t'-1}2+\Z$, and the elements of this coset of absolute value $<\frac{t'+1}2$ are exactly the entries of $[t']$.
Hence $|\xi_c|\ge\frac{t'+1}2$. Existence and uniqueness of $r_c$, injectivity of $c\mapsto r_c$ and the description of $R_0$ are (M2) for multisets
without repetitions, and $\eta_{r_cc}=s_c$ is (M3). Two block rows $r,r'$ satisfy $|\lambda'_r-\lambda'_{r'}|=|\xi'_r-\xi'_{r'}|\le t'-1<500(n+n')^3$,
so $\varepsilon'_r=\varepsilon'_{r'}$ by (M1).

(b), (c). By \eqref{p3:gf:eq:Lambda} for $\lambda'$ and \eqref{p3:gf:eq:vacweight}, and since $\lambda'_j-\lambda'_r=\xi'_j-\xi'_r$,
\[
2(\Lambda'_r-v'_r)=2\xi'_r+\varepsilon'_r\sum_{j\in R}\varepsilon'_j\operatorname{sgn}(\xi'_j-\xi'_r)-\varepsilon'_r\sum_{d\in C}\varepsilon_d .
\]
Split the sum over $j$ into $j\in R_0$ and $j=r_d$ ($d\in C$), and use $\varepsilon'_{r_d}=s_d\varepsilon_d$, $\xi'_{r_d}=\xi_d$:
\begin{equation}\label{p3:gf:eq:rowrel}
2(\Lambda'_r-v'_r)=2\xi'_r+\varepsilon'_r\sum_{d\in C}\varepsilon_d\bigl(s_d\operatorname{sgn}(\xi_d-\xi'_r)-1\bigr)
+\varepsilon'_r\sum_{j\in R_0}\varepsilon'_j\operatorname{sgn}(\xi'_j-\xi'_r).
\end{equation}
Let $r\in R_0$. Then $|\xi'_r|<|\xi_d|$, so $\operatorname{sgn}(\xi_d-\xi'_r)=s_d$ and the sum over $d$ vanishes. All block rows have the sign of $r$, and the
entries of $[t']$ form an arithmetic progression of step $1$ symmetric about $0$, so the last term is
$\sum_{j\in R_0}\operatorname{sgn}(\xi'_j-\xi'_r)=\bigl(\frac{t'-1}2-\xi'_r\bigr)-\bigl(\xi'_r+\frac{t'-1}2\bigr)=-2\xi'_r$. This proves (b).

Let $r=r_c$, $s=s_c$; so $\varepsilon'_r=s\varepsilon_c$ and $\xi'_r=\xi_c$. In \eqref{p3:gf:eq:rowrel}, the term $d=c$ is $-\varepsilon_c$. If $s_d=-s$,
then $\xi_d$ and $\xi_c$ lie on opposite sides of $0$, $\operatorname{sgn}(\xi_d-\xi_c)=s_d$, and the term is $0$. If $s_d=s$ and $d\ne c$, the term is
$0$ if $|\xi_d|>|\xi_c|$ and $-2\varepsilon_d$ if $|\xi_d|<|\xi_c|$, i.e.\ if $d\in I_c$. For $j\in R_0$, $|\xi'_j|<|\xi_c|$ gives
$\operatorname{sgn}(\xi'_j-\xi_c)=-s$. Hence
$2(\Lambda'_r-v'_r)=2\xi_c-s-2s\sum_{d\in I_c}\varepsilon_c\varepsilon_d-\varepsilon_c\sum_{j\in R_0}\varepsilon'_j$, and multiplying by $s$ gives the
formula for $2k_c$. The numbers $|\xi_d|$, $d\in I_c$, are distinct elements of $\frac{t'-1}2+\Z$ in $[\frac{t'+1}2,|\xi_c|)$, so
$\#I_c\le|\xi_c|-\frac{t'+1}2$; with $\#R_0=t'$ this gives $2k_c\ge2|\xi_c|-1-2|\xi_c|+(t'+1)-t'=0$. As $\Lambda'$ and $v'$ are integral, $k_c\in\Z$.

For the columns, \eqref{p3:gf:eq:Lambda} for $\lambda$ and \eqref{p3:gf:eq:vacweight} give
$2(\Lambda_c+v_c)=2\xi_c+\varepsilon_c\sum_{d\in C}\varepsilon_d\operatorname{sgn}(\xi_d-\xi_c)-\varepsilon_c\sum_{j\in R}\varepsilon'_j$. Subtracting this from
the first displayed formula for $r=r_c$ (with $\varepsilon'_r=s\varepsilon_c$, $\xi'_r=\xi_c$),
\[
2(\Lambda'_{r_c}-v'_{r_c})-2(\Lambda_c+v_c)=\varepsilon_c\Bigl[\sum_{j\in R}\varepsilon'_j\bigl(s\operatorname{sgn}(\xi'_j-\xi_c)+1\bigr)
-\sum_{d\in C}\varepsilon_d\bigl(s+\operatorname{sgn}(\xi_d-\xi_c)\bigr)\Bigr].
\]
For $j\in R_0$, $\operatorname{sgn}(\xi'_j-\xi_c)=-s$ and the term is $0$. Group $j=r_d$ with $d$: with $b_d=\operatorname{sgn}(\xi_d-\xi_c)$ the two terms
give $\varepsilon_d\bigl(s_d(sb_d+1)-s-b_d\bigr)=\varepsilon_d(s_d-s)(sb_d+1)$, which is $0$ if $s_d=s$, and also if $s_d=-s$, because then $b_d=-s$.
So $\Lambda_c+v_c=\Lambda'_{r_c}-v'_{r_c}=s_ck_c$.
\end{proof}

\emph{Two sides.} The two actions are treated simultaneously. A \emph{side} is one of the following two lists of data:
\begin{center}
\begin{tabular}{l|cccccccc}
 & $I$ & $J$ & $\delta$ & $y_{ij}$ & $\zeta_{ij}$ & $F_{ab}$ & $\mu$ & $\Delta^\vee_{jj'}$\\ \hline
target side & $R$ & $C$ & $\varepsilon'$ & $x_{ij}$ & $\eta_{ij}$ & $d\Wrep'(E_{ab})$ & $\lambda'$ & $\Delta_{jj'}$\\
source side & $C$ & $R$ & $\varepsilon$ & $x_{ji}$ & $-\eta_{ji}$ & $d\Wrep(E_{ab})$ & $-\lambda$ & $\Delta'_{jj'}$
\end{tabular}
\end{center}
($i\in I$, $j\in J$, $a,b\in I$; $\Delta^\vee$ is the Laplacian of the other side.) Write $\partial_{ij}=\partial/\partial y_{ij}$, $v_a=F_{aa}1$
(the vacuum weight $v'_a$, resp.\ $v_a$, of \eqref{p3:gf:eq:vacweight}), and for $a,b\in I$, $\theta\in\{\pm1\}$, define the \emph{polarisation}
\[
D^\theta_{ab}=\sum_{j\in J:\ \zeta_{bj}=\theta}y_{aj}\,\partial_{bj}.
\]
It is a derivation of $\mathrm{Pol}$, and by \eqref{p3:gf:eq:adjoint} $\langle y_{ij}f,g\rangle=\langle f,\partial_{ij}g\rangle$ and
$\langle f,y_{ij}g\rangle=\langle\partial_{ij}f,g\rangle$.

\begin{lemma}[\AnalysisTag{REP}\enspace Polarisation form of the compact operators]\label{p3:gf:sides}
On each side:
\begin{enumerate}[label=(\alph*)]
\item $\zeta_{aj}\zeta_{bj}=\delta_a\delta_b$ for $a,b\in I$, $j\in J$.
\item If $\delta_a=\delta_b$, then $F_{ab}=D^+_{ab}-D^-_{ba}+\delta_{ab}v_a$.
\item If $a\in I$ and $j,j'\in J$ satisfy $\zeta_{aj}=1$, $\zeta_{aj'}=-1$, then $\Delta^\vee_{jj'}$ is defined and
 $\sum_{b\in I:\ \delta_b=\delta_a}\partial_{bj}\partial_{bj'}=\Delta^\vee_{jj'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\eta_{ac}\eta_{bc}=\varepsilon'_a\varepsilon'_b$ and $\eta_{ra}\eta_{rb}=\varepsilon_a\varepsilon_b$.
(b) Target side, $\varepsilon'_a=\varepsilon'_b$, so $\eta_{ac}=\eta_{bc}$: the term $A_{ac}B_{bc}$ of (F1) is $x_{ac}\partial_{bc}$ if $\eta_{bc}=1$ and
$-\partial_{ac}x_{bc}=-x_{bc}\partial_{ac}-\delta_{ab}$ if $\eta_{bc}=-1$. Summing over $c$ and adding $\mathrm w_a\delta_{ab}$ gives
$D^+_{ab}-D^-_{ba}+\delta_{ab}(\mathrm w_a-\#\{c:\eta_{ac}=-1\})$. Source side, $\varepsilon_a=\varepsilon_b$, so $\eta_{ra}=\eta_{rb}$: by (F1) and
$B_{ra}A_{rb}=A_{rb}B_{ra}+\delta_{ab}$, $d\Wrep(E_{ab})=-\sum_rA_{rb}B_{ra}-\mathrm w_b\delta_{ab}$. The term $-A_{rb}B_{ra}$ is $-x_{rb}\partial_{ra}$ if
$\eta_{ra}=1$, and $\partial_{rb}x_{ra}=x_{ra}\partial_{rb}+\delta_{ab}$ if $\eta_{rb}=-1$. Since $\zeta_{ar}=-\eta_{ra}$ and $y_{ar}=x_{ra}$, this gives
$d\Wrep(E_{ab})=D^+_{ab}-D^-_{ba}+\delta_{ab}(\#\{r:\eta_{ra}=-1\}-\mathrm w_b)$. In both cases the constant is $F_{aa}1=v_a$, by \eqref{p3:gf:eq:vacweight}.
(c) Target side: $\eta_{aj}=1$, $\eta_{aj'}=-1$ mean $\varepsilon_j=\varepsilon'_a=-\varepsilon_{j'}$, and $\{b\in R:\varepsilon'_b=\varepsilon'_a\}=\{r:\eta_{rj}=1\}$;
the sum is $\Delta_{jj'}$. Source side: $\zeta_{aj}=1$, $\zeta_{aj'}=-1$ mean $\varepsilon'_j=-\varepsilon_a=-\varepsilon'_{j'}$, and
$\{b\in C:\varepsilon_b=\varepsilon_a\}=\{c:\eta_{jc}=-1\}$; as $\partial_{bj}=\partial/\partial x_{jb}$, the sum is $\Delta'_{jj'}$.
\end{proof}

The products of minors used below follow the prototype of Kashiwara and Vergne for a compact second member, where the highest weight
harmonics are products of powers of leading minors, as stated in \cite[Thm.~2.9(2), p.~45]{Davidson1987} (for the lower triangular subgroups); here
the second member is not compact and the minors are taken on the layers of the matching (technique only).

\begin{lemma}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace Existence]\label{p3:gf:jhexist}
Let $(\lambda,\lambda')$ satisfy (M1)--(M3), and let $r_c$, $s_c$, $k_c$ be as in \cref{p3:gf:match}; so $|\Lambda'_{r_c}-v'_{r_c}|=k_c$, and
$\Lambda'_r-v'_r=0$ on the block rows. For signs $\alpha,\beta\in\{\pm1\}$ and an integer $q\ge0$ let
\[
C_{\alpha\beta q}=\{c\in C:\ \varepsilon_c=\beta,\ \varepsilon'_{r_c}=\alpha,\ k_c>q\},\qquad
M_{\alpha\beta q}=\det\bigl(x_{r_cc'}\bigr)_{c,c'\in C_{\alpha\beta q}}
\]
(the minor with rows $r_c$ and columns $c$, $c\in C_{\alpha\beta q}$; $M_{\alpha\beta q}=1$ if $C_{\alpha\beta q}=\varnothing$), and
\[
P=\prod_{\alpha,\beta\in\{\pm1\}}\ \prod_{0\le q<\max_ck_c}M_{\alpha\beta q}.
\]
Thus the matched variable $x_{r_cc}$ lies in exactly $k_c$ layers $C_{\alpha\beta q}$, namely those with $(\alpha,\beta)=(\varepsilon'_{r_c},\varepsilon_c)$ and
$q<k_c$, and the block rows lie in none. Then $P$ is a joint harmonic for $(\lambda,\lambda')$: it satisfies (J1) (for $G$, parameter $-\lambda$,
weight $-\Lambda$), (J2) (for $G'$, parameter $\lambda'$, weight $\Lambda'$) and (J3). Moreover $P$ is termwise harmonic, and $P(x^0)=1$ at the
\emph{matching matrix} $x^0$, $x^0_{rc}=1$ if $r=r_c$ and $x^0_{rc}=0$ otherwise.
\end{lemma}

\emph{Idea of the proof.} On each side, a compact operator is a difference of two polarisations (\cref{p3:gf:sides}), and a polarisation acts on a
minor by replacing one row (or column) by another. The layers are closed under passing to rows further out in the order of the parameter, because the
heights $k_c$ grow outwards (dominance of $\Lambda'$). So the raising polarisations replace a line of a minor by another line of the same minor and give
$0$, and the diagonal ones count the layers through a line, which is the height. The weights come out as $\Lambda'$ and $-\Lambda$ by
\cref{p3:gf:match}(b),(c).

\begin{proof}
Call $t=(\alpha,\beta,q)$ a \emph{layer} and write $C_t$, $M_t$. For $c\in C_t$ we have $s_c=\varepsilon'_{r_c}\varepsilon_c=\alpha\beta$. On a side, put
$I_t=\{r_c:c\in C_t\}$, $J_t=C_t$ (target side) or $I_t=C_t$, $J_t=\{r_c:c\in C_t\}$ (source side), and let $\varphi_t\colon I_t\to J_t$ be the bijection
$r_c\mapsto c$, resp.\ $c\mapsto r_c$. Then $M_t=\det(y_{i\varphi_t(i')})_{i,i'\in I_t}$ on both sides (on the source side this is the transposed
matrix), and $\zeta_{ij}=\zeta_t$ for all $i\in I_t$, $j\in J_t$, where $\zeta_t=\alpha\beta$ (target side) or $\zeta_t=-\alpha\beta$ (source side).

\emph{Step 1: polarisations of a minor.} Let $a,b\in I$, $\theta=\pm1$. Then $D^\theta_{ab}M_t=0$ if $b\notin I_t$ or $\theta\ne\zeta_t$, and
$D^\theta_{ab}M_t=\delta_{ab}M_t$ if $a,b\in I_t$ and $\theta=\zeta_t$. Indeed $D^\theta_{ab}y_{ij}=\delta_{ib}[\zeta_{bj}=\theta]\,y_{aj}$. By the Leibniz
expansion of the determinant and the derivation property, $D^\theta_{ab}M_t$ is the sum over $i\in I_t$ of the determinants in which row $i$,
$(y_{i\varphi_t(i')})_{i'}$, is replaced by its image $\delta_{ib}[\zeta_t=\theta](y_{a\varphi_t(i')})_{i'}$. This is $0$ unless $b\in I_t$ and
$\theta=\zeta_t$; then it is the determinant with row $b$ replaced by the line of $a$, which is $M_t$ if $a=b$ and has two equal rows if
$a\ne b$, $a\in I_t$.

\emph{Step 2: closedness.} Let $b\in I_t$ and $a\in I$ with $\delta_a=\delta_b$ and $\zeta_t(\mu_a-\mu_b)>0$. Then $a\in I_t$.
Target side: $b=r_c$ with $c\in C_t$, $\varepsilon'_a=\alpha$, $\theta:=\alpha\beta=s_c$, and $\theta(\xi'_a-\xi'_b)=\theta(\lambda'_a-\lambda'_b)>0$.
So $\theta\xi'_a>\theta\xi_c=|\xi_c|\ge\frac{t'+1}2$, and $a$ is not a block row: $a=r_d$, with $s_d=\operatorname{sgn}\xi'_a=\theta$ and
$\varepsilon_d=s_d\varepsilon'_a=\theta\alpha=\beta$. By dominance of $\Lambda'$ for the order of $\lambda'$, and since $v'_a=v'_b$ (both rows have sign
$\alpha$), $k_d=\theta(\Lambda'_a-v'_a)\ge\theta(\Lambda'_b-v'_b)=k_c>q$. Hence $d\in C_t$ and $a\in I_t$.
Source side: $b=c\in C_t$, $\varepsilon_a=\beta$, and $\zeta_t(\mu_a-\mu_b)=\theta(\lambda_a-\lambda_c)=\theta(\xi_a-\xi_c)>0$ with $\theta=\alpha\beta=s_c$. Then
$\theta\xi_a>|\xi_c|>0$, so $s_a=\theta$ and $\varepsilon'_{r_a}=\theta\beta=\alpha$. The rows $r_a$, $r_c$ both have sign $\alpha$ and
$\theta(\lambda'_{r_a}-\lambda'_{r_c})=\theta(\xi_a-\xi_c)>0$; by the target case $r_a\in\{r_d:d\in C_t\}$, i.e.\ $a\in C_t$.

\emph{Step 3: (J1), (J2).} Let $\delta_a=\delta_b$ and $\mu_b<\mu_a$. By \cref{p3:gf:sides}(b), $F_{ab}=D^+_{ab}-D^-_{ba}$ as $a\ne b$. If
$D^+_{ab}M_t\ne0$, then $b\in I_t$ and $\zeta_t=1$ (Step 1), so $a\in I_t$ (Step 2) and $D^+_{ab}M_t=\delta_{ab}M_t=0$. If $D^-_{ba}M_t\ne0$, then $a\in I_t$,
$\zeta_t=-1$, $\zeta_t(\mu_b-\mu_a)>0$, so $b\in I_t$ and $D^-_{ba}M_t=0$. So every polarisation in question kills every factor, and by the Leibniz rule
$D(\prod_tM_t)=\sum_tD(M_t)\prod_{u\ne t}M_u$ it kills $P$: $F_{ab}P=0$. For the weights, Step 1 and the Leibniz rule give
$D^\theta_{aa}P=\#\{t:a\in I_t,\ \zeta_t=\theta\}\,P$, hence by \cref{p3:gf:sides}(b)
\[
F_{aa}P=\Bigl(v_a+\sum_{t:\ a\in I_t}\zeta_t\Bigr)P .
\]
Target side: a block row lies in no $I_t$, and $v'_a=\Lambda'_a$ by \cref{p3:gf:match}(b). The row $a=r_c$ lies in the $k_c$ layers listed in the
statement, each with $\zeta_t=s_c$, so $F_{aa}P=(v'_a+s_ck_c)P=\Lambda'_aP$. Source side: $a=c$ lies in the same $k_c$ layers, each with $\zeta_t=-s_c$,
so $F_{cc}P=(v_c-s_ck_c)P=-\Lambda_cP$ by \cref{p3:gf:match}(c). With $\mu=\lambda'$, resp.\ $\mu=-\lambda$, this is (J2) and (J1).

\emph{Step 4: termwise harmonicity, (J3), $P(x^0)=1$.} If $y_{ij}$ occurs in $P$, it occurs in some $M_t$, so $i\in I_t$ and $j\in J_t$. For fixed $j$ all
layers $t$ with $j\in J_t$ have the same $(\alpha,\beta)$: on the target side $j=c'\in C_t$ forces $(\alpha,\beta)=(\varepsilon'_{r_{c'}},\varepsilon_{c'})$; on
the source side $j=r_d$ with $d\in C_t$, and $d$ is determined by $j$. Since the elements of $I_t$ have the sign $\alpha$ (target) or $\beta$ (source),
$\delta_i$ is determined by $j$. So if $\delta_i\ne\delta_{i'}$, one of $\partial_{ij}P$, $\partial_{i'j}P$ is zero, and $\partial_{ij}\partial_{i'j}P=0$.
On the target side this says that no monomial contains two variables of one column from rows of opposite signs, on the source side the same for rows
and columns exchanged. As noted after \eqref{p3:gf:eq:laplacians}, (J3) follows. Finally, $x^0_{r_cc'}=\delta_{cc'}$ since $c\mapsto r_c$ is injective,
so $M_t(x^0)=\det(\delta_{cc'})=1$ for every $t$, and $P(x^0)=1$; in particular $P\ne0$.
\end{proof}

For the uniqueness we use a weaker set of conditions, as the formalisation does: no weight condition for $G$.
\emph{Relation to Howe.} For compact $K$, $K'$, Howe \cite[Lemma~3.3, p.~544]{Howe1989} shows that each piece $\mathcal H(K)_\sigma\cap\mathcal H(K')_{\sigma'}$
of the joint harmonics is irreducible under $K\times K'$ and that $\sigma$, $\sigma'$ determine each other; so a joint harmonic of given
$K\times K'$-highest weight is unique up to a scalar. The lemma below is proved independently and asks less of $P$ (no weight condition for $G$,
with the Laplacians written out); identifying Howe's $\mathcal H(K)$, $\mathcal H(K')$ with (U3) would need the sign conventions of the operators
$A_i$, $B_i$, which are not matched here.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace Uniqueness]\label{p3:gf:jhunique}
Let $(\lambda,\lambda')$ satisfy (M1)--(M3). Consider the conditions on $P\in\mathrm{Pol}$:
\begin{enumerate}[label=(U\arabic*)]
\item $P$ is $K'$-highest of weight $\Lambda'$ for $\lambda'$ (this is (J2));
\item $d\Wrep(E_{ab})P=0$ whenever $\varepsilon_a=\varepsilon_b$ and $\lambda_a<\lambda_b$ (the raising part of (J1), without the weight);
\item $\Delta'_{ab}P=0$ for $a,b\in R$, $\varepsilon'_a\ne\varepsilon'_b$, and $\Delta_{ab}P=0$ for $a,b\in C$, $\varepsilon_a\ne\varepsilon_b$, with the Laplacians
 \eqref{p3:gf:eq:laplacians} (this is (J3)).
\end{enumerate}
Every $P\ne0$ satisfying (U1)--(U3) has $P(x^0)\ne0$, with $x^0$ the matching matrix of \cref{p3:gf:jhexist}. Any two non-zero polynomials satisfying
(U1)--(U3) are proportional. In particular any two joint harmonics for $(\lambda,\lambda')$ are proportional, and every joint harmonic is a non-zero
multiple of the termwise harmonic polynomial of \cref{p3:gf:jhexist}.
\end{lemma}

\emph{Idea of the proof.} The conditions are linear, so it suffices that no non-zero solution vanishes at $x^0$. A Fischer-product computation
(\cref{p3:gf:polvanish}) shows that the raising polarisations kill a solution, and that on each row the solution is homogeneous of the degree
predicted by the weight in the variables of one sign and free of those of the other sign. If a solution vanished at $x^0$, the lowest term of its Taylor
expansion at $x^0$ would contradict one of these identities (\cref{p3:gf:taylor}); which identity is used depends on where the variable sits relative
to the matching.

\begin{lemma}[\AnalysisTag{REP}]\label{p3:gf:polvanish}
Fix a side, and let $P\in\mathrm{Pol}$ satisfy: $F_{ab}P=0$ whenever $\delta_a=\delta_b$ and $\mu_b<\mu_a$, and $\Delta^\vee_{jj'}P=0$ for all $j,j'$ for which it
is defined. Let $a,b\in I$ with $\delta_a=\delta_b$, and $\theta=\pm1$.
\begin{enumerate}[label=(\alph*)]
\item $\langle D^{-\theta}_{ba}P,D^\theta_{ab}P\rangle=0$.
\item If $\theta\mu_b<\theta\mu_a$, then $D^\theta_{ab}P=0$.
\item If $F_{aa}P=\nu P$ with $k:=\theta(\nu-v_a)\ge0$, then $D^\theta_{aa}P=kP$, and $\partial_{aj}P=0$ for every $j$ with $\zeta_{aj}=-\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{p3:gf:sides}(a), $\zeta_{aj}=\zeta_{bj}$ for all $j$. Put $u_{a;jj'}=\partial_{aj}\partial_{aj'}P=u_{a;j'j}$ and
\[
N_\theta(a,b)=\sum_{j:\ \zeta_{aj}=\theta}\ \sum_{j':\ \zeta_{aj'}=-\theta}\langle u_{a;jj'},u_{b;jj'}\rangle ,
\]
so that $N_{-\theta}(a,b)=N_\theta(a,b)$ (exchange the names $j$, $j'$). For $\zeta_{aj'}=-\theta$ and $\zeta_{bj}=\theta$ we have $j\ne j'$, so
$\partial_{bj'}(y_{aj}f)=y_{aj}\partial_{bj'}f$ and
\[
\langle y_{bj'}\partial_{aj'}P,\ y_{aj}\partial_{bj}P\rangle=\langle\partial_{aj'}P,\ y_{aj}\partial_{bj'}\partial_{bj}P\rangle
=\langle\partial_{aj}\partial_{aj'}P,\ \partial_{bj}\partial_{bj'}P\rangle .
\]
Summing, $\langle D^{-\theta}_{ba}P,D^\theta_{ab}P\rangle=N_\theta(a,b)$. Next, $N_1(a,b)\ge0$ whenever $\delta_b=\delta_a$: for $b=a$ it is a sum of
squared norms. If $\mu_b<\mu_a$, then $0=F_{ab}P=D^+_{ab}P-D^-_{ba}P$, so $N_1(a,b)=\|D^+_{ab}P\|^2$. If $\mu_b>\mu_a$, then $0=F_{ba}P$ gives
$D^+_{ba}P=D^-_{ab}P$, and $N_1(a,b)=N_{-1}(a,b)=\langle D^+_{ba}P,D^-_{ab}P\rangle=\|D^-_{ab}P\|^2$. Finally, by \cref{p3:gf:sides}(c),
\[
\sum_{b:\ \delta_b=\delta_a}N_1(a,b)=\sum_{j:\ \zeta_{aj}=1}\ \sum_{j':\ \zeta_{aj'}=-1}\Bigl\langle u_{a;jj'},\sum_{b:\ \delta_b=\delta_a}\partial_{bj}\partial_{bj'}P\Bigr\rangle
=\sum_{j,j'}\langle u_{a;jj'},\Delta^\vee_{jj'}P\rangle=0 .
\]
A sum of non-negative numbers is $0$ only if each is $0$; so $N_1(a,b)=N_{-1}(a,b)=0$, which is (a).

(b) For $\theta=1$, $F_{ab}P=0$ gives $D^+_{ab}P=D^-_{ba}P$; for $\theta=-1$, $F_{ba}P=0$ gives $D^+_{ba}P=D^-_{ab}P$. In both cases
$\|D^\theta_{ab}P\|^2=\langle D^{-\theta}_{ba}P,D^\theta_{ab}P\rangle=0$ by (a).

(c) By \cref{p3:gf:sides}(b), $(D^+_{aa}-D^-_{aa})P=(\nu-v_a)P$, i.e.\ $D^\theta_{aa}P=Q+kP$ with $Q=D^{-\theta}_{aa}P$. By (a) with $b=a$,
$0=\langle Q,Q+kP\rangle=\|Q\|^2+k\langle Q,P\rangle$, and
$\langle Q,P\rangle=\sum_{j:\zeta_{aj}=-\theta}\langle y_{aj}\partial_{aj}P,P\rangle=\sum_{j:\zeta_{aj}=-\theta}\|\partial_{aj}P\|^2\ge0$. As $k\ge0$, both
terms vanish: $Q=0$, so $D^\theta_{aa}P=kP$; then $\langle Q,P\rangle=0$, so $\partial_{aj}P=0$ whenever $\zeta_{aj}=-\theta$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}]\label{p3:gf:taylor}
Let $F\in\mathrm{Pol}\smallsetminus\{0\}$ and $x^0\in\C^{R\times C}$ with $F(x^0)=0$. Then there is a variable index $i$ with $\partial_iF\ne0$ such that
there is \emph{no} finite family $(a_k,b_k)_{k\in K}$ of pairs of variable indices, $\mu\in\C$ and $k_0\in K$ with
\[
\sum_{k\in K}x_{a_k}\partial_{b_k}F=\mu F,\qquad b_{k_0}=i,\qquad x^0_{a_k}\ne0\iff k=k_0 .
\]
\end{lemma}

\begin{proof}
Let $H(y)=F(x^0+y)$; then $H\ne0$, $\partial_iH(y)=(\partial_iF)(x^0+y)$, and $H(0)=0$. Let $d\ge1$ be the least degree of a monomial of $H$, $y^m$ such
a monomial with coefficient $h_m\ne0$, $i$ an index with $m_i\ge1$, and $m'=m-e_i$. The coefficient of $y^{m'}$ in $\partial_iH$ is $m_ih_m\ne0$; so
$\partial_iF\ne0$. Suppose a family as stated exists. Substituting $x=x^0+y$ gives $\sum_k(y_{a_k}+x^0_{a_k})\partial_{b_k}H=\mu H$. Compare the
coefficients of $y^{m'}$, of degree $d-1$: on the right it is $0$; each $y_{a_k}\partial_{b_k}H$ has only monomials of degree $\ge d$; and of the terms
$x^0_{a_k}\partial_{b_k}H$ only $k=k_0$ remains, with coefficient $x^0_{a_{k_0}}m_ih_m\ne0$. This is a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{p3:gf:jhunique}]
By \cref{p3:gf:sides}(c) and (U3), the hypotheses of \cref{p3:gf:polvanish} hold on the target side (by (U1)) and on the source side (by (U2)); on the source
side, $\mu=-\lambda$ and $\mu_b<\mu_a$ means $\lambda_a<\lambda_b$.

Let $P\ne0$ satisfy (U1)--(U3) and suppose $P(x^0)=0$. Take $i=(r,c)$ as in \cref{p3:gf:taylor}, and put $s=\eta_{rc}$. We produce a contradiction in
each case.

\emph{Case A: $r\in R_0$, or $r=r_d$ with $s_d=-s$.} Apply \cref{p3:gf:polvanish}(c) on the target side to $a=r$, $\theta=-s$, $\nu=\Lambda'_r$: here
$k=-s(\Lambda'_r-v'_r)$ is $0$ if $r\in R_0$ (\cref{p3:gf:match}(b)) and $-s\cdot s_dk_d=k_d\ge0$ if $r=r_d$. So $\partial_{rc'}P=0$ whenever
$\eta_{rc'}=s$, in particular $\partial_{rc}P=0$; but $\partial_iP\ne0$.

\emph{Case B: $r=r_d$ with $s_d=s$.} Then $\eta_{rd}=s_d=s=\eta_{rc}$, so $\varepsilon_d=\varepsilon_c$.
\begin{itemize}
\item $d=c$. By \cref{p3:gf:polvanish}(c) with $\theta=s$, $k=s(\Lambda'_r-v'_r)=k_c\ge0$: $\sum_{c':\eta_{rc'}=s}x_{rc'}\partial_{rc'}P=k_cP$. In this
 family only the term $c'=c$ has $x^0_{rc'}\ne0$ (as $r=r_{c'}$ only for $c'=c$), and it differentiates in $i$; this contradicts the choice of $i$.
\item $s\xi_c<s\xi_d$. On the source side, $\varepsilon_d=\varepsilon_c$ and $(-s)\mu_c<(-s)\mu_d$ with $\mu=-\lambda$; \cref{p3:gf:polvanish}(b) gives
 $D^{-s}_{dc}P=\sum_{r':\eta_{r'c}=s}x_{r'd}\partial_{r'c}P=0$ (recall $\zeta_{cr'}=-\eta_{r'c}$, $y_{dr'}=x_{r'd}$). Only $r'=r_d=r$ has $x^0_{r'd}\ne0$, and that
 term differentiates in $i$ (it occurs, as $\eta_{rc}=s$). Contradiction, with $\mu=0$.
\item $s\xi_c>s\xi_d$. Then $s\xi_c>|\xi_d|>0$, so $s_c=s$; the row $a=r_c$ has $\varepsilon'_a=s\varepsilon_c=s\varepsilon_d=\varepsilon'_r$ and
 $s\lambda'_r<s\lambda'_a$, since $\xi'_r=\xi_d$, $\xi'_a=\xi_c$. \Cref{p3:gf:polvanish}(b) on the target side gives
 $D^s_{ar}P=\sum_{c':\eta_{rc'}=s}x_{ac'}\partial_{rc'}P=0$. Only $c'=c$ has $x^0_{ac'}\ne0$, and that term differentiates in $i$. Contradiction.
\end{itemize}
As the $\xi_c$ are distinct, the three subcases exhaust Case B, and every row is in Case A or B. Hence $P(x^0)\ne0$.

Now let $P,Q\ne0$ satisfy (U1)--(U3). The conditions are linear, so $P-\frac{P(x^0)}{Q(x^0)}Q$ satisfies them and vanishes at $x^0$; by what was shown it is
$0$. A joint harmonic satisfies (U1)--(U3), and so does the polynomial of \cref{p3:gf:jhexist}.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Casimir comparison]\label{p3:gf:casimircomp}
Let $\mathcal C=\sum_{a,b\in C}E_{ab}E_{ba}$ and $\mathcal C'=\sum_{a,b\in R}E_{ab}E_{ba}$, acting on $\mathrm{Pol}$ by $d\Wrep(\mathcal C)=\sum_{a,b}d\Wrep(E_{ab})d\Wrep(E_{ba})$
and $d\Wrep'(\mathcal C')=\sum_{a,b}d\Wrep'(E_{ab})d\Wrep'(E_{ba})$. Put $\gamma=\frac{n'}2-\mathrm w_b$ and $\gamma'=\mathrm w_a-\frac n2$.
\begin{enumerate}[label=(\alph*)]
\item As operators on $\mathrm{Pol}$,
 \[
 \sum_{a,b\in C}\bigl(d\Wrep(E_{ab})-\gamma\delta_{ab}\bigr)\bigl(d\Wrep(E_{ba})-\gamma\delta_{ab}\bigr)
 =\sum_{a,b\in R}\bigl(d\Wrep'(E_{ab})-\gamma'\delta_{ab}\bigr)\bigl(d\Wrep'(E_{ba})-\gamma'\delta_{ab}\bigr)+\frac{nn'(n'-n)}4 ,
 \]
 and $\sum_{r\in R}d\Wrep'(E_{rr})+\sum_{c\in C}d\Wrep(E_{cc})=n'\mathrm w_a-n\mathrm w_b$.
\item Let $\lambda$, $\lambda'$ be Harish-Chandra parameters for $\varepsilon$, $\varepsilon'$ satisfying (M2) ((M1), (M3) are not needed). Let $P\in\mathrm{Pol}$
 satisfy $\sum_{r\in R}d\Wrep'(E_{rr})P=\bigl(\sum_r\Lambda'_r\bigr)P$; equivalently, $\sum_{c\in C}d\Wrep(E_{cc})P=-\bigl(\sum_c\Lambda_c\bigr)P$. (This holds if
 $P$ has weight $\Lambda'$ for the diagonal of $\mathfrak{gl}_{n'}$, or weight $-\Lambda$ for that of $\mathfrak{gl}_n$, in particular under (J1) or (J2).) Then
 \[
 d\Wrep'(\mathcal C')P-\kappa_{\lambda'}P=d\Wrep(\mathcal C)P-\kappa_{-\lambda}P .
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By (F1) and $B_{ra}A_{rb}=A_{rb}B_{ra}+\delta_{ab}$,
\[
T'_{ab}:=d\Wrep'(E_{ab})-\gamma'\delta_{ab}=\sum_{c\in C}A_{ac}B_{bc}+\tfrac n2\delta_{ab},\qquad
-T_{ab}:=d\Wrep(E_{ab})-\gamma\delta_{ab}=-\Bigl(\sum_{r\in R}A_{rb}B_{ra}+\tfrac{n'}2\delta_{ab}\Bigr).
\]
Put $D_2=\sum_{r,c}A_{rc}B_{rc}$ and $D_4=\sum_{a,b\in R}\sum_{c,c'\in C}A_{ac}A_{bc'}B_{bc}B_{ac'}$. Expanding, and moving $B_{bc}$ past $A_{bc'}$
($B_{bc}A_{bc'}=A_{bc'}B_{bc}+\delta_{cc'}$),
\[
\sum_{a,b\in R}T'_{ab}T'_{ba}=\sum_{a,b,c,c'}A_{ac}B_{bc}A_{bc'}B_{ac'}+nD_2+\frac{n'n^2}4=D_4+(n'+n)D_2+\frac{n'n^2}4 ,
\]
the commutators contributing $\sum_{a,b,c}A_{ac}B_{ac}=n'D_2$. Likewise, moving $B_{ra}$ past $A_{r'a}$,
\[
\sum_{a,b\in C}T_{ab}T_{ba}=\sum_{a,b,r,r'}A_{rb}B_{ra}A_{r'a}B_{r'b}+n'D_2+\frac{nn'^2}4=\sum_{a,b,r,r'}A_{rb}A_{r'a}B_{ra}B_{r'b}+(n+n')D_2+\frac{nn'^2}4 .
\]
Renaming $(r,r',b,a)$ as $(a,b,c,c')$ turns the quartic sum into $\sum A_{ac}A_{bc'}B_{ac'}B_{bc}=D_4$, as the $B$'s commute. The left side of (a) is
$\sum T_{ab}T_{ba}$ (the two signs cancel), and the difference is $\frac{nn'^2-n'n^2}4=\frac{nn'(n'-n)}4$. For the second identity, by (F1)
$\sum_rd\Wrep'(E_{rr})=D_2+n'\mathrm w_a$ and $\sum_cd\Wrep(E_{cc})=-D_2-n\mathrm w_b$.

(b) Put $L'=\sum_r\Lambda'_r=\sum_r\lambda'_r$ and $L=\sum_c\Lambda_c=\sum_c\lambda_c$ (by \eqref{p3:gf:eq:Lambda}). By (M2), and since the entries of
$[t']$ have sum $0$ and sum of squares $\frac{t'(t'^2-1)}{12}$,
\[
\sum_r\xi'_r=\sum_c\xi_c,\qquad \sum_r\xi'^2_r=\sum_c\xi_c^2+\frac{t'(t'^2-1)}{12} .
\]
The first gives $L'-n'\mathrm w_a=L-n\mathrm w_b$, which with (a) shows that the two forms of the hypothesis are equivalent. For any operators $F_{ab}$ and
scalar $g$, $\sum_{a,b}(F_{ab}-g\delta_{ab})(F_{ba}-g\delta_{ab})=\sum_{a,b}F_{ab}F_{ba}-2g\sum_aF_{aa}+Ng^2$ ($N$ indices). With the hypothesis on $P$,
\[
d\Wrep'(\mathcal C')P=\textstyle\sum T'_{ab}T'_{ba}P+2\gamma'L'P-n'\gamma'^2P,\qquad d\Wrep(\mathcal C)P=\sum T_{ab}T_{ba}P-2\gamma LP-n\gamma^2P .
\]
For distinct entries the coordinates of $\rho(\mu)$ are $\frac{N-1}2,\frac{N-3}2,\dots,\frac{1-N}2$ in some order, so $|\rho(\mu)|^2=\frac{N(N^2-1)}{12}$ for $N$
entries. Since $\lambda'_r-\gamma'=\xi'_r$ and $\lambda_c+\gamma=\xi_c$,
\[
\kappa_{\lambda'}=\sum_r\xi'^2_r+2\gamma'L'-n'\gamma'^2-\frac{n'(n'^2-1)}{12},\qquad
\kappa_{-\lambda}=\sum_c\xi_c^2-2\gamma L-n\gamma^2-\frac{n(n^2-1)}{12}
\]
(expand $\sum_r(\xi'_r+\gamma')^2$ and $\sum_c(\xi_c-\gamma)^2$). Therefore
\[
\bigl(d\Wrep(\mathcal C)-\kappa_{-\lambda}\bigr)P-\bigl(d\Wrep'(\mathcal C')-\kappa_{\lambda'}\bigr)P
=\Bigl(\frac{nn'(n'-n)}4+\frac{t'(t'^2-1)}{12}+\frac{n(n^2-1)}{12}-\frac{n'(n'^2-1)}{12}\Bigr)P ,
\]
and the bracket is $\frac1{12}\bigl(3nn'^2-3n^2n'+t'^3+n^3-n'^3\bigr)$ (the linear terms cancel as $t'=n'-n$), which is $0$ because
$(n'-n)^3=n'^3-3n'^2n+3n'n^2-n^3$.
\end{proof}

\begin{remark}\label{p3:gf:rem:harmonicscheck}
\emph{Small cases.} (1) $n=1$, $n'=2$, all signs $+$, $\mathrm w_a=\mathrm w_b=0$, $\xi=(3)$, $\xi'=(3,0)$: $\lambda=(2)$, $\lambda'=(\frac52,-\frac12)$,
$\Lambda=(2)$, $\Lambda'=(2,0)$, $v'=(0,0)$, $v=(0)$, $k_1=2$, $P=x_{11}^2$. Here $d\Wrep'(\mathcal C')P=6P=\kappa_{\lambda'}P$ and $d\Wrep(\mathcal C)P=4P=\kappa_{-\lambda}P$.
On polynomials of degree $d$ the two centred operators of (a) are $d^2+2d+1$ and $d^2+2d+\frac12$; they differ by $\frac12=\frac{nn'(n'-n)}4$.
(2) $n=1$, $n'=2$, $\varepsilon=(+)$, $\varepsilon'=(+,-)$, $\mathrm w_a=\mathrm w_b=0$, $\xi=(-3)$, $\xi'=(0,-3)$: $\lambda=(-4)$, $\lambda'=(-\frac12,-\frac72)$,
$\Lambda'=(0,-4)$, $v'=(0,-1)$, $v=(1)$, $r_1=2$, $s_1=-1$, $k_1=3$ (the formula of \cref{p3:gf:match}(c) gives $2k_1=6-1+1$), $P=x_{21}^3$. With
$y=x_{11}$, $z=x_{21}$: $d\Wrep'(E_{11})=y\partial_y$, $d\Wrep'(E_{22})=-z\partial_z-1$, $d\Wrep'(E_{12})=yz$, $d\Wrep'(E_{21})=-\partial_y\partial_z$,
$d\Wrep(E_{11})=-y\partial_y+z\partial_z+1$; so $d\Wrep'(E_{22})P=-4P$, $d\Wrep(E_{11})P=4P$, $\Delta'_{21}P=\partial_z\partial_yP=0$, and
$d\Wrep'(\mathcal C')P=(0+16+0-4)P=12P=\kappa_{\lambda'}P$, $d\Wrep(\mathcal C)P=16P=\kappa_{-\lambda}P$. On $Q=yz^4$, which satisfies the hypothesis of (b) but is
not $K'$-highest, $d\Wrep'(\mathcal C')Q=(1+25-4-10)Q=12Q$ and $d\Wrep(\mathcal C)Q=16Q$, as (b) predicts.
\end{remark}
 
\medskip\noindent\textbf{4. Inputs on discrete series.} Let $\delta\in\{\pm1\}^N$, $\mu$ a Harish-Chandra parameter with the large gap for
$\delta$ (\cref{p3:def:gap}), $\pi_\mu$, $v_{\Lambda(\mu)}$, $c_\mu$, $e_\mu$ as in \cref{p3:prop:dsfacts}, and $\mathcal C_N=\sum_{a,b}E_{ab}E_{ba}$.

\begin{lemma}[\AnalysisTag{REP}\enspace Inputs on discrete series]\label{p3:gf:dsinputs}
The following discrete-series facts hold.
\begin{enumerate}[label=(DS\arabic*)]
\item \textup{(Casimir value.)} $v_{\Lambda(\mu)}$ is a smooth vector of $\pi_\mu$ and $d\pi_\mu(\mathcal C_N)v_{\Lambda(\mu)}=\kappa_\mu v_{\Lambda(\mu)}$.
 This is \cref{p3:gf:smooth}(b), with the same Casimir element $\mathcal C_N=\sum_{a,b}E_{ab}E_{ba}$ and the same value
  $\kappa_\mu=|\mu|^2-|\rho|^2$; these are also the formalisation's Casimir element and normalisation.
\item \textup{(Rigidity.)} Let $(\sigma,H)$ be a strongly continuous unitary representation of $\U(\delta)$ and $x\in H$ a smooth vector
 which is $K$-highest of weight $\Lambda(\mu)$ for $\mu$ and satisfies $d\sigma(\mathcal C_N)x=\kappa_\mu x$. Then
 $\langle x,\sigma(g)x\rangle=\|x\|^2c_\mu(g)$ for all $g$.
\item \textup{(Flensted-Jensen's formula.)} Items (FJ1), (FJ2) of \cref{p3:gf:fj}.
\end{enumerate}
\end{lemma}

\emph{Status and sources.} (DS1) is proved in \cref{p3:gf:smooth}(b), from the infinitesimal character of $\pi_\mu$ (cited there). (DS3)
is \cref{p3:gf:fj}, proved in \cref{p3:gf:fjv:subsec}; we use it only in the polar case ($p,q\in K$, $z\in\U(\delta)$ positive definite), which is its special
case $p=k_1^{-1}\kappa$, $q=k_2^{-1}$. (DS2) is a variant of Parthasarathy's criterion. It is proved below (\cref{p3:gf:vzR:DS2}) by the formalisation's route: a filtration of the module generated by $x$, the growth of the Casimir operator of $K$ along it (where the large gap is used), and analyticity; no classification of unitary representations is used.

\emph{A proof of \textup{(DS2)} without classification.} We keep the notation of \cref{p3:gf:dsinputs}: $\delta\in\{\pm1\}^N$, $G=\U(\delta)$, $K$, $T$ diagonal,
$\mathfrak g=\mathfrak{gl}_N(\C)$, $\mu$ a Harish-Chandra parameter with the large gap for $\delta$ ($|\mu_a-\mu_b|\ge500N^3$ whenever $\delta_a\ne\delta_b$,
\cref{p3:def:gap}), $\Delta^+_\mu=\{e_a-e_b:\mu_a>\mu_b\}$, a pair $(a,b)$ \emph{compact} if $\delta_a=\delta_b$, $\rho,\rho_c,\rho_n$ the half sums of the positive,
compact positive and non-compact positive roots, $\Lambda=\mu+\rho_n-\rho_c$, $\kappa_\mu=|\mu|^2-|\rho|^2$, and $\mathcal C_N=\sum_{a,b}E_{ab}E_{ba}$. Pairings and norms of
weights are those of $\R^N$. Put
\[
\Omega_K=\sum_{(a,b)\text{ compact}}E_{ab}E_{ba},\qquad c_K(\nu)=|\nu+\rho_c|^2-|\rho_c|^2\quad(\nu\in\R^N).
\]
Every coordinate of $\rho_c$ and of $\rho_n$ has absolute value at most $\frac{N-1}2$. The idea is that of the formal proof: one compares, inside one unitary
module, the vector $x$ with the lowest-$K$-type vector of $\pi_\mu$, and shows that a $K$-highest vector of weight $\Lambda$ orthogonal to $U(\mathfrak k)x$ is
orthogonal to $U(\mathfrak g)x$, because the Casimir operator $\Omega_K$ of $K$ increases along the filtration of $U(\mathfrak g)x$ by the number of
non-compact steps; the large gap is used once, for the first step.

\smallskip
\noindent\emph{The setting.} In \cref{p3:gf:vzR:basic,p3:gf:vzR:first,p3:gf:vzR:detect,p3:gf:vzR:spread}, $\mathcal H$ is a $(\mathfrak g,K)$-module consisting of
$K$-finite vectors, with a positive definite Hermitian form $\langle\cdot,\cdot\rangle$ (conjugate-linear in the first variable) such that
\begin{itemize}
\item[(U)] $\langle E_{ab}u,v\rangle=\delta_a\delta_b\langle u,E_{ba}v\rangle$ for all $a,b$ and $u,v\in\mathcal H$, and
\item[(C)] $\mathcal C_N$ acts on $\mathcal H$ by the scalar $\kappa_\mu$.
\end{itemize}
A vector $z$ is \emph{$K$-highest of weight $\nu$} if $E_{aa}z=\nu_az$ for all $a$ and $E_{ab}z=0$ for every compact pair with $\mu_a>\mu_b$. Fix $x\in\mathcal H$
$K$-highest of weight $\Lambda$, and let $M_0=U(\mathfrak k)x$, $M_{s+1}=M_s+\sum_{a,b}E_{ab}M_s$. Each $M_s$ is finite-dimensional ($x$ is $K$-finite, so $M_0$
lies in the finite-dimensional span of $Kx$, and $M_{s+1}$ is a finite sum of images of $M_s$) and stable under $\mathfrak k$ (by induction: for compact $(c,d)$,
$E_{cd}E_{ab}m=E_{ab}E_{cd}m+[E_{cd},E_{ab}]m$, and $[E_{cd},E_{ab}]$ is a combination of matrix units). Let $P_s$ be the orthogonal projection onto $M_s$
(it exists, $M_s$ being finite-dimensional), and write $u\perp M$ if $u$ is orthogonal to $M$.

\begin{lemma}[\AnalysisTag{REP}\enspace Elementary facts]\label{p3:gf:vzR:basic}
\textup{(a)} For compact $(c,d)$, $E_{cd}$ has the adjoint $E_{dc}$ and commutes with every $P_s$; $\Omega_K$ is symmetric, commutes with $\mathfrak k$, and
$\langle u,\Omega_Ku\rangle=\sum_{(c,d)\text{ compact}}\|E_{dc}u\|^2$. For a non-compact pair, $E_{ab}$ has the adjoint $-E_{ba}$.
\textup{(b)} If $a\perp M_{s+1}$, then $Xa\perp M_s$ for every $X\in\mathfrak g$.
\textup{(c)} $\Omega_Kz=c_K(\nu)z$ for $z$ $K$-highest of weight $\nu$; in particular $\Omega_K=c_K(\Lambda)$ on $M_0$.
\textup{(d)} \emph{(Casimir bound.)} If $z\ne0$ is $K$-highest of weight $\nu=\Lambda+\gamma$, then $|\mu+\gamma|^2\ge|\mu|^2-4\langle\rho_c,\rho_n\rangle\ge|\mu|^2-N^3$.
\textup{(e)} Every non-zero finite-dimensional subspace $U\subset\mathcal H$ stable under $\mathfrak k$ contains a non-zero $K$-highest vector.
\end{lemma}

\begin{proof}
(a) The adjoints are (U). For $v\in\mathcal H$, $P_sE_{cd}v-E_{cd}P_sv$ lies in $M_s$ and is orthogonal to $M_s$: for $m\in M_s$,
$\langle E_{cd}(v-P_sv),m\rangle=\langle v-P_sv,E_{dc}m\rangle=0$ as $E_{dc}m\in M_s$. $\Omega_K$ is the sum of the Casimir elements of the two blocks
$\mathfrak{gl}_p$, $\mathfrak{gl}_q$ of $\mathfrak k$, hence central in $U(\mathfrak k)$; $\langle u,E_{cd}E_{dc}u\rangle=\langle E_{dc}u,E_{dc}u\rangle$. (b) For $m\in M_s$,
$\langle Xa,m\rangle$ is a combination of the $\langle a,E_{ba}m\rangle$, and $E_{ba}m\in M_{s+1}$. (c) Grouping each compact pair $\{a,b\}$ with $\mu_a>\mu_b$,
$E_{ab}E_{ba}+E_{ba}E_{ab}=2E_{ba}E_{ab}+E_{aa}-E_{bb}$, so $\Omega_Kz=(|\nu|^2+\sum(\nu_a-\nu_b))z=(|\nu|^2+2\langle\nu,\rho_c\rangle)z$. On $M_0=U(\mathfrak k)x$ use
that $\Omega_K$ is central in $U(\mathfrak k)$. (d) Write $\mathcal C_N=\Omega_K+\sum_{\{a,b\}}(E_{ab}E_{ba}+E_{ba}E_{ab})$, the sum over the non-compact pairs with
$\mu_a>\mu_b$, and $E_{ab}E_{ba}+E_{ba}E_{ab}=2E_{ab}E_{ba}-(E_{aa}-E_{bb})$. By (a), $\langle z,E_{ab}E_{ba}z\rangle=-\|E_{ba}z\|^2\le0$. With (C) and (c),
$\kappa_\mu\|z\|^2=\langle z,\mathcal C_Nz\rangle\le(c_K(\nu)-2\langle\nu,\rho_n\rangle)\|z\|^2$, so
$|\mu|^2-|\rho|^2\le|\nu|^2+2\langle\nu,\rho_c-\rho_n\rangle=|\nu+\rho_c-\rho_n|^2-|\rho_c-\rho_n|^2$. Now $\nu+\rho_c-\rho_n=\mu+\gamma$ and
$|\rho|^2-|\rho_c-\rho_n|^2=4\langle\rho_c,\rho_n\rangle\le4N\bigl(\frac{N-1}2\bigr)^2\le N^3$. (e) The $E_{aa}$ act diagonalisably on $\mathcal H$ (the $T$-action is
locally finite) and preserve $U$; a weight vector of $U$ whose weight $\nu$ maximises $\langle\nu,\mu\rangle$ among the weights of $U$ is killed by every compact
$E_{ab}$ with $\mu_a>\mu_b$, which would raise $\langle\cdot,\mu\rangle$ by $\mu_a-\mu_b>0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace The first step]\label{p3:gf:vzR:first}
Let $U=M_1\cap M_0^\perp$. Every eigenvalue of $\Omega_K$ on $U$ is at least $c_K(\Lambda)+4N+2$.
\end{lemma}

\begin{proof}
$U$ is finite-dimensional and stable under $\mathfrak k$ (\cref{p3:gf:vzR:basic}(a): $M_0^\perp$ is stable, $\mathfrak k$ having its adjoint in $\mathfrak k$), so
$\Omega_K$ is diagonalisable on $U$ with real eigenvalues (it is symmetric), and each eigenspace $U_\theta$ is stable under $\mathfrak k$. By
\cref{p3:gf:vzR:basic}(e) $U_\theta$ contains a non-zero $K$-highest $z$, of some weight $\nu$, and $\theta=c_K(\nu)$ by (c). \emph{The weight of $z$.} $M_0=U(\mathfrak n_c^-)x$
(Poincar\'e--Birkhoff--Witt, $\mathfrak n_c^-$ spanned by the compact $E_{ab}$ with $\mu_a<\mu_b$, since $x$ is $K$-highest). For a monomial $E_{c_1d_1}\cdots E_{c_kd_k}$ in
these and any $a,b$, induction on $k$ with $E_{ab}E_{c_1d_1}=E_{c_1d_1}E_{ab}+[E_{ab},E_{c_1d_1}]$ ($[E_{ab},E_{c_1d_1}]$ is a combination of matrix units) shows
$E_{ab}M_0\subset\mathfrak n_c^-\mathcal H+\operatorname{span}\{E_{cd}x\}$; so $M_1\subset M_0+\mathfrak n_c^-\mathcal H+\operatorname{span}\{E_{cd}x\}$. Now $z\perp M_0$, and
$z\perp\mathfrak n_c^-\mathcal H$ (the adjoint of a compact lowering operator is a compact raising operator, which kills $z$). Since $0\ne\|z\|^2$ and $z\in M_1$, there are
$a,b$ with $\langle E_{ab}x,z\rangle\ne0$. Weight spaces of different weights are orthogonal ($E_{cc}$ is symmetric), so $\nu=\Lambda+e_a-e_b$; and $(a,b)$ is not
compact, since then $E_{ab}x\in M_0\perp z$. \emph{The sign.} By \cref{p3:gf:vzR:basic}(d) with $\gamma=e_a-e_b$: $2(\mu_a-\mu_b)+2\ge-N^3$, so $\mu_a-\mu_b>-500N^3$,
and the large gap gives $\mu_a-\mu_b\ge500N^3$. \emph{The value.} $c_K(\nu)-c_K(\Lambda)=2\langle e_a-e_b,\Lambda+\rho_c\rangle+2=2(\mu_a-\mu_b)+2\bigl((\rho_n)_a-(\rho_n)_b\bigr)+2
\ge1000N^3-2(N-1)+2\ge4N+2$, as $\Lambda+\rho_c=\mu+\rho_n$.
\end{proof}

For $k\ge0$ let $\mathcal W_k$ be the set of words $w=((p_1,q_1),\dots,(p_k,q_k))$ of length $k$ in pairs of indices, $E_w=E_{q_1p_1}E_{q_2p_2}\cdots E_{q_kp_k}$, and
$J_w=P_0E_w$ (so $J_\varnothing=P_0$). Define $D_0=P_0$ and $D_{k+1}=\sum_{p,q}\delta_p\delta_qE_{pq}D_kE_{qp}$; sums over $(c,d)$ are over the compact pairs.

\begin{lemma}[\AnalysisTag{REP}\enspace Detecting families]\label{p3:gf:vzR:detect}
For every $k\ge0$:
\begin{itemize}
\item[\textup{(D1)}] $\sum_{w\in\mathcal W_k}\langle J_wu,J_wv\rangle=\langle u,D_kv\rangle$ for $u,v\in\mathcal H$, and $D_k$ commutes with every compact $E_{cd}$;
\item[\textup{(D2)}] $J_wa=0$ for $w\in\mathcal W_k$ and $a\perp M_k$;
\item[\textup{(D3)}] if $a\perp M_{k-1}$ \textup{(}no condition for $k=0$\textup{)} and $J_wa=0$ for all $w\in\mathcal W_k$, then $a\perp M_k$;
\item[\textup{(D4)}] if $a\perp M_k$, then for every $w\in\mathcal W_k$:
$$\ \sum_{p,q}\|J_wE_{qp}a\|^2\le\sum_{p,q}\sum_{(c,d)}\operatorname{Re}\langle E_{dc}J_wE_{qp}a,\,J_w[E_{qp},E_{dc}]a\rangle;$$
\item[\textup{(D5)}] if $a\perp M_{k-1}$ \textup{(}no condition for $k=0$\textup{)}, then
$$\ (c_K(\Lambda)+2k)\sum_{w\in\mathcal W_k}\|J_wa\|^2\le\sum_{w\in\mathcal W_k}\sum_{(c,d)}\bigl(\|J_wE_{dc}a\|^2-\|[E_{dc},J_w]a\|^2\bigr).$$
\end{itemize}
\end{lemma}

\begin{proof}
(D1) is proved for all $k$ first, by its own induction step below, which uses only (D1) for smaller $k$; then (D2)--(D5) by induction on $k$.
\emph{$k=0$.} (D1): $\langle P_0u,P_0v\rangle=\langle u,P_0v\rangle$, and $P_0$ commutes with the compact $E_{cd}$ (\cref{p3:gf:vzR:basic}(a)). (D2), (D3): $P_0a=0$ iff
$a\perp M_0$. (D5): $[E_{dc},P_0]=0$ and $P_0E_{dc}a=E_{dc}P_0a$, so the right side is $\sum_{(c,d)}\|E_{dc}P_0a\|^2=\langle P_0a,\Omega_KP_0a\rangle=c_K(\Lambda)\|P_0a\|^2$
(\cref{p3:gf:vzR:basic}(a),(c)): equality. (D4) is the place where the large gap enters. Let $a\perp M_0$; write $a=y+z$ with $y=P_1a$, $z\perp M_1$. Then $y\perp M_0$,
so $y\in U=M_1\cap M_0^\perp$, and $P_0Xz=0$ for every $X\in\mathfrak g$ (\cref{p3:gf:vzR:basic}(b)); so both sides of (D4) are unchanged when $a$ is replaced by $y$.
Put $S=\sum_{p,q}\|P_0E_{qp}y\|^2$, $C=\sum_{p,q}\sum_{(c,d)}\operatorname{Re}\langle E_{dc}P_0E_{qp}y,P_0[E_{qp},E_{dc}]y\rangle$, $R=\sum_{p,q}\sum_{(c,d)}\|P_0[E_{qp},E_{dc}]y\|^2$.
Since $P_0E_{qp}E_{dc}y=E_{dc}P_0E_{qp}y+P_0[E_{qp},E_{dc}]y$,
\[
\Sigma:=\sum_{p,q}\sum_{(c,d)}\|P_0E_{qp}E_{dc}y\|^2=\sum_{p,q}\langle P_0E_{qp}y,\Omega_KP_0E_{qp}y\rangle+2C+R=c_K(\Lambda)S+2C+R .
\]
\emph{Upper bound for $R$.} $[E_{qp},E_{dc}]=[p=d]E_{qc}-[c=q]E_{dp}$ (with $[\,\cdot\,]\in\{0,1\}$ the truth value), so $\|P_0[E_{qp},E_{dc}]y\|^2\le2[p=d]\|P_0E_{qc}y\|^2+2[c=q]\|P_0E_{dp}y\|^2$;
summing over all $p,q,c,d$ (a superset of the compact pairs) gives $R\le2NS+2NS=4NS$. \emph{Lower bound for $\Sigma$.} The Hermitian form $q(u,v)=\sum_{p,q}\langle P_0E_{qp}u,P_0E_{qp}v\rangle=\langle u,D_1v\rangle$
satisfies $q(u,\Omega_Kv)=\langle u,\Omega_KD_1v\rangle=q(\Omega_Ku,v)$, because $D_1$ commutes with the compact $E_{cd}$ (the case $k=0\to1$ of (D1) below) and $\Omega_K$ is
symmetric; hence the eigenspaces $U_\theta$ of $\Omega_K$ in $U$ are $q$-orthogonal, and $\Sigma=\sum_{(c,d)}q(E_{dc}y,E_{dc}y)=q(y,\Omega_Ky)$ (move $E_{cd}$ across $D_1$ and
across the form). Writing $y=\sum_\theta y_\theta$, $\Sigma=\sum_\theta\theta\,q(y_\theta,y_\theta)\ge(c_K(\Lambda)+4N+2)\sum_\theta q(y_\theta,y_\theta)=(c_K(\Lambda)+4N+2)S$ by
\cref{p3:gf:vzR:first} and $q\ge0$. Together, $(4N+2)S\le2C+R\le2C+4NS$, i.e.\ $S\le C$, which is (D4).

\emph{$k\to k+1$.} The words of length $k+1$ are the $(w,(p,q))$, $w\in\mathcal W_k$, with $J_{(w,(p,q))}=J_wE_{qp}$.
(D1): $\sum_{w,p,q}\langle J_wE_{qp}u,J_wE_{qp}v\rangle=\sum_{p,q}\langle E_{qp}u,D_kE_{qp}v\rangle=\langle u,D_{k+1}v\rangle$ by (U). For compact $(c,d)$, using
$[E_{cd},E_{pq}]=[d=p]E_{cq}-[q=c]E_{pd}$ and that $D_k$ commutes with $E_{cd}$,
$[E_{cd},D_{k+1}]=\sum_q\delta_q(\delta_d-\delta_c)E_{cq}D_kE_{qd}+\sum_p\delta_p(\delta_d-\delta_c)E_{pd}D_kE_{cp}=0$.
(D2): if $a\perp M_{k+1}$ then $E_{qp}a\perp M_k$ (\cref{p3:gf:vzR:basic}(b)), so $J_wE_{qp}a=0$ by (D2) for $k$.
(D3): let $a\perp M_k$ with all $J_wE_{qp}a=0$. Then $E_{qp}a\perp M_{k-1}$ (for $k\ge1$; \cref{p3:gf:vzR:basic}(b)), so (D3) for $k$ gives $E_{qp}a\perp M_k$ for all $p,q$,
i.e.\ $a\perp E_{pq}M_k$ by (U); with $a\perp M_k$, $a\perp M_{k+1}$.
\emph{Swapping.} If $a\perp M_{k+1}$ and $X,Y\in\mathfrak g$, then $J_wXYa=J_wYXa$: the difference is $J_w[X,Y]a$, and $[X,Y]a\perp M_k$ is killed by $J_w$ (D2).
(D4): let $a\perp M_{k+1}$, $w\in\mathcal W_k$, $(p,q)$ fixed, and $b=E_{qp}a\perp M_k$. (D4) for $k$ at $b$ reads
$\sum_{p',q'}\|J_wE_{q'p'}b\|^2\le\sum_{p',q'}\sum_{(c,d)}\operatorname{Re}\langle E_{dc}J_wE_{q'p'}b,J_w[E_{q'p'},E_{dc}]b\rangle$; by swapping,
$J_wE_{q'p'}b=J_wE_{qp}E_{q'p'}a$ and $J_w[E_{q'p'},E_{dc}]b=J_wE_{qp}[E_{q'p'},E_{dc}]a$, which is (D4) for $k+1$ and the word $(w,(p,q))$.
(D5): let $a\perp M_k$. For each $(p,q)$, $b=E_{qp}a\perp M_{k-1}$, and (D5) for $k$ at $b$, summed over $p,q$, gives
\[
(c_K(\Lambda)+2k)\sum_{w,p,q}\|J_wE_{qp}a\|^2\le\sum_{w,p,q}\sum_{(c,d)}\bigl(\|J_wE_{dc}E_{qp}a\|^2-\|[E_{dc},J_w]E_{qp}a\|^2\bigr).
\]
(D4) for $k$ at $a$, summed over $w$, gives $$2\sum_{w,p,q}\|J_wE_{qp}a\|^2\le\sum_{w,p,q}\sum_{(c,d)}2\operatorname{Re}\langle E_{dc}J_wE_{qp}a,J_w[E_{qp},E_{dc}]a\rangle.$$
Add the two. For fixed $w,p,q,c,d$ put $r=E_{dc}J_wE_{qp}a$, $u=J_wE_{dc}E_{qp}a$, $v=J_w[E_{qp},E_{dc}]a$; then $J_wE_{qp}E_{dc}a=u+v$,
$[E_{dc},J_wE_{qp}]a=r-u-v$, $[E_{dc},J_w]E_{qp}a=r-u$, and
\[
\|u+v\|^2-\|r-u-v\|^2=\bigl(\|u\|^2-\|r-u\|^2\bigr)+2\operatorname{Re}\langle r,v\rangle
\]
(both sides equal $-\|r\|^2+2\operatorname{Re}\langle r,u\rangle+2\operatorname{Re}\langle r,v\rangle$). So the sum of the two right sides is
$\sum_{w,p,q}\sum_{(c,d)}\bigl(\|J_wE_{qp}E_{dc}a\|^2-\|[E_{dc},J_wE_{qp}]a\|^2\bigr)$, and the sum of the left sides is $(c_K(\Lambda)+2(k+1))\sum_{w,p,q}\|J_wE_{qp}a\|^2$: (D5) for $k+1$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Orthogonality spreads]\label{p3:gf:vzR:spread}
Let $y\in\mathcal H$ be $K$-highest of weight $\Lambda$ with $y\perp x$. Then $y\perp U(\mathfrak g)x$.
\end{proposition}

\begin{proof}
$y\perp M_0=U(\mathfrak n_c^-)x$: $\langle y,x\rangle=0$, and $\langle y,Eu\rangle=\langle E^*y,u\rangle=0$ for a compact lowering $E$, its adjoint being a compact raising
operator. Since $U(\mathfrak g)x=\bigcup_tM_t$, it suffices to show $y\perp M_t$ for $t\ge1$, assuming $y\perp M_{t-1}$. By (D1) and \cref{p3:gf:vzR:basic}(a),(c),
\[
c_K(\Lambda)\sum_{w\in\mathcal W_t}\|J_wy\|^2=\sum_w\langle J_wy,J_w\Omega_Ky\rangle=\langle y,D_t\Omega_Ky\rangle=\sum_{(c,d)}\langle E_{dc}y,D_tE_{dc}y\rangle=\sum_w\sum_{(c,d)}\|J_wE_{dc}y\|^2 ,
\]
and by (D5) the right side is at least $(c_K(\Lambda)+2t)\sum_w\|J_wy\|^2$. As $t\ge1$, all $J_wy=0$, and (D3) gives $y\perp M_t$.
\end{proof}

\begin{theorem}[\AnalysisTag{REP}\enspace Rigidity of $K$-highest vectors (DS2)]\label{p3:gf:vzR:DS2}
Let $(\sigma,H)$ be a strongly continuous unitary representation of $G$ and $x\in H$ a smooth vector which is $K$-highest of weight $\Lambda$ with
$d\sigma(\mathcal C_N)x=\kappa_\mu x$. Then $\langle x,\sigma(g)x\rangle=\|x\|^2c_\mu(g)$ for all $g\in G$.
\end{theorem}

\begin{proof}
We may assume $x\ne0$. \emph{The module.} $x$ is $K$-finite (first paragraph of the proof of \cref{p3:gf:dspos}); let $\mathcal H_1=U(\mathfrak g)\operatorname{span}\sigma(K)x$,
a $(\mathfrak g,K)$-module of smooth $K$-finite vectors ($\sigma(k)d\sigma(u)=d\sigma(\operatorname{Ad}(k)u)\sigma(k)$, and $\operatorname{Ad}(K)$ preserves each $U_m(\mathfrak g)$).
Likewise $\mathcal H_2=U(\mathfrak g)\operatorname{span}\pi_\mu(K)v_\Lambda$, with $v_\Lambda$ the unit highest weight vector of \cref{p3:prop:dsfacts}(b), smooth, $K$-highest of
weight $\Lambda$, with $d\pi_\mu(\mathcal C_N)v_\Lambda=\kappa_\mu v_\Lambda$ ((DS1)). Let $\mathcal H=\mathcal H_1\oplus\mathcal H_2$ with the orthogonal sum of the forms of $H$ and of the space
of $\pi_\mu$. (U) holds: for $X\in\mathfrak u(\delta)=\{X:X^{\mathsf H}=-JXJ\}$, $J=\diag\delta$, the operators $d\sigma(X)$, $d\pi_\mu(X)$ are skew-Hermitian on smooth vectors,
and $E_{ab}=\frac12(X-iY)$ with $X=E_{ab}-\delta_a\delta_bE_{ba}$ and $Y=i(E_{ab}+\delta_a\delta_bE_{ba})$ in $\mathfrak u(\delta)$, whence the adjoint of $E_{ab}$ is
$-\frac12(X+iY)=\delta_a\delta_bE_{ba}$. (C) holds: $\mathcal C_N$ is central in $U(\mathfrak g)$ and fixed by $\operatorname{Ad}(K)$, so it acts on $\mathcal H_1$ and
$\mathcal H_2$ by its values $\kappa_\mu$ on the generators.
\emph{Two highest vectors.} $\tilde x=(x,v_\Lambda)$ and $\tilde y=(x,-\|x\|^2v_\Lambda)$ are $K$-highest of weight $\Lambda$, and
$\langle\tilde y,\tilde x\rangle=\|x\|^2-\|x\|^2\|v_\Lambda\|^2=0$. By \cref{p3:gf:vzR:spread} (with $\tilde x$ in place of $x$), for every $u\in U(\mathfrak g)$,
$0=\langle\tilde y,u\tilde x\rangle=\langle x,d\sigma(u)x\rangle-\|x\|^2\langle v_\Lambda,d\pi_\mu(u)v_\Lambda\rangle$.
\emph{Analyticity}. Put $f(g)=\langle x,\sigma(g)x\rangle$ and $F(g)=\|x\|^2c_\mu(g)$; for $u\in U(\mathfrak g)$ acting as a left-invariant
differential operator, $(uf)(g)=\langle x,\sigma(g)d\sigma(u)x\rangle$ and $(uF)(g)=\|x\|^2\langle v_\Lambda,\pi_\mu(g)d\pi_\mu(u)v_\Lambda\rangle$, so $(uf)(1)=(uF)(1)$ by the identity
just proved. Both $x$ and $v_\Lambda$ are $K$-finite, $K$-highest of weight $\Lambda$ and $\mathcal C_N$-eigenvectors with eigenvalue $\kappa_\mu$, so \cref{p3:gf:stepbound}(b)
(with $\lambda=\mu$, $\nu=\Lambda$, $c=\kappa_\mu$; \cref{p3:gf:rem:stepV}) gives $r_0>0$ with $f(g\exp X)=\sum_{j\ge0}\frac1{j!}(X^jf)(g)$ and
$F(g\exp X)=\sum_{j\ge0}\frac1{j!}(X^jF)(g)$ for all $g\in G$ and $X\in\mathfrak u(\delta)$, $\|X\|\le r_0$. The set of $g$ with $(uf)(g)=(uF)(g)$ for all $u\in U(\mathfrak g)$ is closed,
contains $1$, and is open (for $g$ in it the two series agree termwise, so $f=F$ near $g$, and then all derivatives agree there); $G$ is connected, so $f=F$.
\end{proof}

\begin{remark}[Where the gap is used, and what this replaces]\label{p3:gf:vzR:rem}
(i) The large gap is used only in \cref{p3:gf:vzR:first}, and only in the form $|\mu_a-\mu_b|>\frac{N^3}2+1$ and $\ge3N-1$ for $\delta_a\ne\delta_b$; every use of (DS2) in \ThisDocument{}
is under the large gap (it is part of the statement of \cref{p3:gf:dsinputs}; the users \cref{p3:gf:corr}(i),(ii) work under (M1), gap $500(n+n')^3$, and \cref{p3:gf:in2} under the large gap of \cref{p3:lem:pseudo}(i)). For definite
$\delta$ all pairs are compact, $M_1=M_0$, and the argument is trivially valid.
(ii) No classification and no irreducibility enter, and nothing about $\sigma$ beyond (U), (C) and the $K$-highest vector $x$; the infinitesimal character of $\pi_\mu$ enters only through (DS1), which gives (C) on $\mathcal H_2$; the final step uses the analyticity of
\cref{p3:gf:stepbound}(b).
It is the route of the formal proof.
(iii) Known results in the same direction: Parthasarathy's characterisation of discrete series by the minimal $K$-type, and \cite[Prop.~6.1]{VoganZuckerman1984}; they are
not used.
\end{remark}
 
A second proof of (DS2) uses Knapp--Vogan's finiteness theorems \cite{KnappVogan1995}, Vogan--Zuckerman's Proposition~6.1 \cite{VoganZuckerman1984}, and a Dirac-operator argument \cite{HuangPandzic2002,Parthasarathy1972}.

\begin{lemma}[\AnalysisTag{REP}\enspace Positivity]\label{p3:gf:dspos}
Let $(\sigma,H)$ be a strongly continuous unitary representation of $\U(\delta)$ and $x\in H$ a smooth vector which is $K$-highest of weight
$\Lambda(\mu)$ for $\mu$, such that $\langle x,\sigma(z)x\rangle>0$ for every positive definite Hermitian $z\in\U(\delta)$. Then
$\langle x,\sigma(e_\mu)x\rangle>0$.
\end{lemma}

\begin{proof}
Write $G_\delta=\U(\delta)$, $\Lambda=\Lambda(\mu)$, $\tau=\tau_\Lambda$ (the lowest $K$-type of $\pi_\mu$), $D=\dim\tau$, $v=v_\Lambda$, and $a(k)=\langle v,\pi_\mu(k)v\rangle=\langle v,\tau(k)v\rangle$ for $k\in K$.

\emph{The $K$-span of $x$.} The orthogonal projections $E_\varrho$ of $H$ onto its $K$-isotypic subspaces ($\varrho$ running over the
irreducible representations of $K$) commute with $\sigma(K)$, hence with the derived action of $\mathfrak k_\C$ on smooth vectors of $H$ for the
action of $K$. So each $E_\varrho x$ is again killed by the compact raising operators and has weight $\Lambda$. In a direct sum of copies of $\varrho$, a
non-zero vector with these properties is a highest weight vector; so it has weight the highest weight of $\varrho$. Hence $E_\varrho x=0$ unless
$\varrho=\tau$. Moreover the highest weight vectors of weight $\Lambda$ in $\tau\otimes M$ ($M$ a multiplicity space) are the $v\otimes m$. So $x=v\otimes m$ with
$\|m\|=\|x\|$, and $\sigma(k)x=\tau(k)v\otimes m$ for $k\in K$. Schur orthogonality on the compact group $K$,
$\int_K\overline{\langle v,\tau(k)v\rangle}\,\langle w,\tau(k)v\rangle\,dk=D^{-1}\langle w,v\rangle$, gives
\begin{equation}\label{p3:gf:eq:Kschur}
\int_K\overline{a(k)}\,\sigma(k)x\,dk=D^{-1}x .
\end{equation}

\emph{Averaging.} Put $f(g)=\langle x,\sigma(g)x\rangle$ (continuous, $|f|\le\|x\|^2$). By \cref{p3:prop:dsfacts}(e), $e_\mu=d_\mu\overline{c_\mu}\in L^1$, so
$\langle x,\sigma(e_\mu)x\rangle=d_\mu\int_{G_\delta}\overline{c_\mu(g)}f(g)\,dg$, the integral converging absolutely. The Haar measure of $G_\delta$ is invariant
under $g\mapsto k_1^{-1}gk_2$ ($k_1,k_2\in K$), so by Fubini
\[
\langle x,\sigma(e_\mu)x\rangle=d_\mu\int_{G_\delta}\Phi(g)\,dg,\qquad \Phi(g)=\int_{K\times K}\overline{c_\mu(k_1^{-1}gk_2)}\,f(k_1^{-1}gk_2)\,dk_1\,dk_2 .
\]
$\Phi$ is continuous, and the integral of $\Phi$ converges absolutely. It suffices to show $\Phi(g)>0$ for every $g$: the Haar measure of the
non-empty open set $G_\delta$ is positive, and a continuous positive function then has positive integral.

\emph{$\Phi$ at a polar element.} Write $g=\kappa z$ with $\kappa\in K$ and $z\in G_\delta$ positive definite Hermitian. This is the polar
decomposition: $z=s^{1/2}$ with $s=g^{\mathsf H}g$. Put $J=\diag\delta$. Since $g^{\mathsf H}=Jg^{-1}J\in G_\delta$, $s$ is a positive definite element of
$G_\delta$, so $sJs=J$, i.e.\ $JsJ=s^{-1}$. Conjugation by $J$ ($J^2=1$) commutes with positive square roots, so $Js^{1/2}J=s^{-1/2}$, i.e.\
$z\in G_\delta$. Then $\kappa=gz^{-1}$ satisfies $\kappa^{\mathsf H}\kappa=1$, so $\kappa\in K=G_\delta\cap\U(N)$. By (FJ2) of \cref{p3:gf:fj} with $p=k_1^{-1}\kappa$, $q=k_2^{-1}$ (so $pzq^{\mathsf H}=k_1^{-1}\kappa zk_2$; $z$ is accretive), by (FJ1)
($m_{\Lambda}=a$ on $K$, $N_\Lambda^{-1}=D$), and with $\beta_\mu(w)=m_{-(\mu+\rho)}(w)^{-1}$, which is real and positive for positive definite $w$
(every principal minor of a positive definite matrix is positive),
\[
\overline{c_\mu(k_1^{-1}\kappa zk_2)}=D\int_K\overline{a(k_1^{-1}\kappa u)}\,a(k_2^{-1}u)\,\beta_\mu(u^{-1}zu)\,du .
\]
Insert this in $\Phi(\kappa z)$, and exchange the order of integration (all functions are continuous on the compact group $K^3$). For fixed $u$
substitute $k_1=\kappa uk'_1$, $k_2=uk'_2$ (Haar invariance on $K$). Put $z_u=u^{-1}zu$. Then $\overline{a(k_1^{-1}\kappa u)}=\overline{a(k_1'^{-1})}=a(k'_1)$
and $a(k_2^{-1}u)=a(k_2'^{-1})=\overline{a(k'_2)}$, using $a(k^{-1})=\overline{a(k)}$. Also $f(k_1^{-1}\kappa zk_2)=\langle\sigma(\kappa uk'_1)x,\sigma(\kappa zuk'_2)x\rangle
=\langle\sigma(k'_1)x,\sigma(z_uk'_2)x\rangle$. By \eqref{p3:gf:eq:Kschur}, applied in each variable,
\begin{multline*}
\int_{K\times K}a(k'_1)\overline{a(k'_2)}\,\langle\sigma(k'_1)x,\sigma(z_uk'_2)x\rangle\,dk'_1\,dk'_2\\
=\Bigl\langle\int\overline{a(k'_1)}\sigma(k'_1)x\,dk'_1,\ \sigma(z_u)\!\int\overline{a(k'_2)}\sigma(k'_2)x\,dk'_2\Bigr\rangle=D^{-2}\langle x,\sigma(z_u)x\rangle .
\end{multline*}
Hence, we have
\[
\Phi(\kappa z)=D^{-1}\int_K\beta_\mu(u^{-1}zu)\,\langle x,\sigma(u^{-1}zu)x\rangle\,du .
\]
Each $u^{-1}zu$ is a positive definite Hermitian element of $G_\delta$ ($u\in K$ is unitary). So the integrand is a continuous function on $K$ that is
everywhere positive, by $\beta_\mu>0$ and the hypothesis, and $\Phi(\kappa z)>0$.
\end{proof}

We use (DS2) in the following form. In the situation of (DS2), and also for $x=0$, we have $\sigma(e_\mu)x=x$. Indeed, let $x\ne0$. The
positive definite function $\|x\|^2c_\mu$ is attached both to the cyclic representation generated by $x$ in $H$ and to $\pi_\mu$ with the cyclic
vector $\|x\|v_{\Lambda(\mu)}$. By uniqueness of the cyclic representation attached to a positive definite function
(Gelfand--Naimark--Segal, as in the proof of \cref{p3:prop:dsfacts}(e)), there is an isometric intertwiner $\mathcal I\colon\pi_\mu\to H$ with
$\mathcal I(v_{\Lambda(\mu)})=x/\|x\|$. So $x\in H^\mu$, and $\sigma(e_\mu)x=x$ by \cref{p3:prop:dsfacts}(e).

\medskip\noindent\textbf{5. The correspondence under (M).}

\begin{lemma}[\NumberTag{AUT}\enspace Local correspondence under (M)]\label{p3:gf:corr}
Let $(\lambda,\lambda')$ satisfy (M), let $P$ be a joint harmonic for $(\lambda,\lambda')$, and put $\check e_\lambda(x)=e_\lambda(x^{-1})$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\Wrep_\tau(1,e_{\lambda'})\Wrep_\tau(\check e_\lambda,1)P=\Wrep_\tau(\check e_\lambda,1)P$;
\item $\Wrep_\tau(e_{-\lambda},1)\Wrep_\tau(1,\check e_{-\lambda'})P=\Wrep_\tau(1,\check e_{-\lambda'})P$, where $\check e_{-\lambda'}=e_{\lambda'}$ and
 $e_{-\lambda}=\check e_\lambda$;
\item $\langle P,\Wrep_\tau(\check e_\lambda,1)P\rangle>0$ and $\langle P,\Wrep_\tau(1,e_{\lambda'})P\rangle>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The two projections.} By \cref{p3:prop:dsanalytic}(e) (which rests on (DSc) stated in its proof, derived in \cref{p3:gf:sutou}(vii) from Harish-Chandra's character identities), $c_{-\lambda}=\overline{c_\lambda}$, hence $d_{-\lambda}=d_\lambda$. With
\cref{p3:prop:dsfacts}(e) this gives $\check e_\lambda(x)=\overline{e_\lambda(x)}=d_\lambda c_\lambda(x)=d_{-\lambda}\overline{c_{-\lambda}(x)}=e_{-\lambda}(x)$, and likewise
$\check e_{-\lambda'}=e_{\lambda'}$. Both $-\lambda$ and $\lambda'$ have the large gap, by (M1). By \cref{p3:prop:dsfacts}(e), applied to the unitary
representations $g\mapsto\Wrep_\tau(g,1)$ and $h\mapsto\Wrep_\tau(1,h)$ of (F1),
\[
\Pi:=\Wrep_\tau(\check e_\lambda,1)=\Wrep_\tau(e_{-\lambda},1),\qquad\Pi':=\Wrep_\tau(1,e_{\lambda'})
\]
are the orthogonal projections onto $\mathcal F^{-\lambda}=\{\mathcal I(v_{-\Lambda}):\mathcal I\in\Hom_G(\pi_{-\lambda},\mathcal F)\}$ and onto
$\mathcal F^{\lambda'}$, where $\Lambda=\Lambda(\lambda)$, $\Lambda'=\Lambda(\lambda')$ and $v_{-\Lambda}$ is the vector of $\pi_{-\lambda}$ of
\cref{p3:prop:dsfacts}(b) (weight $\Lambda(-\lambda)=-\Lambda$). Since the actions of $G$ and $G'$ commute, $\Pi$ commutes with every
$\Wrep_\tau(1,h)$ and $\Pi'$ with every $\Wrep_\tau(g,1)$. (Each is an integral of operators commuting with them; the integral converges in
operator norm because $e_{\pm\lambda},e_{\lambda'}\in L^1$ by \cref{p3:prop:dsfacts}(d).)

\emph{Step A: $\Pi$ turns the Casimir of $G$ into a scalar.} For every $Q\in\mathrm{Pol}$,
\begin{equation}\label{p3:gf:eq:PiOmega}
\Pi\,d\Wrep(\mathcal C)Q=\kappa_\lambda\,\Pi Q .
\end{equation}
Let $w\in\mathcal F^{-\lambda}$, $w=\mathcal I(v_{-\Lambda})$. A bounded intertwiner maps smooth vectors to smooth vectors and commutes with the
derived actions. So $w$ is smooth and $d\Wrep(\mathcal C)w=\mathcal I(d\pi_{-\lambda}(\mathcal C)v_{-\Lambda})=\kappa_{-\lambda}w=\kappa_\lambda w$ by (DS1).
For $X$ in the real Lie algebra $\mathfrak u(\varepsilon)$ and smooth $u,u'$, unitarity gives $\langle u,d\Wrep(X)u'\rangle=-\langle d\Wrep(X)u,u'\rangle$.
The conjugation of $\mathfrak{gl}_n$ fixing $\mathfrak u(\varepsilon)$ is $Z\mapsto-JZ^{\mathsf H}J$ ($J=\diag\varepsilon$), and it sends $E_{ab}$ to
$-\varepsilon_a\varepsilon_bE_{ba}$. Hence $d\Wrep(E_{ab})^*=\varepsilon_a\varepsilon_b\,d\Wrep(E_{ba})$ on smooth vectors, and
\[
\langle u,d\Wrep(\mathcal C)u'\rangle=\sum_{a,b}\langle u,d\Wrep(E_{ab})d\Wrep(E_{ba})u'\rangle=\sum_{a,b}(\varepsilon_a\varepsilon_b)^2\langle
d\Wrep(E_{ab})d\Wrep(E_{ba})u,u'\rangle=\langle d\Wrep(\mathcal C)u,u'\rangle .
\]
Therefore, $\Pi$ being self-adjoint with image $\mathcal F^{-\lambda}$,
\[
\langle w,\Pi\,d\Wrep(\mathcal C)Q\rangle=\langle w,d\Wrep(\mathcal C)Q\rangle=\langle d\Wrep(\mathcal C)w,Q\rangle=\kappa_\lambda\langle w,Q\rangle=\kappa_\lambda\langle w,\Pi Q\rangle .
\]
Both $\Pi\,d\Wrep(\mathcal C)Q$ and $\Pi Q$ lie in $\mathcal F^{-\lambda}$, and the vectors $w=\mathcal I(v_{-\Lambda})$ span a dense subspace of
$\mathcal F^{-\lambda}$, the range of $\Pi$ (\cref{p3:prop:dsfacts}(e): $\mathcal F^{-\lambda}$ is by definition the set of these vectors, and it is the range
of the projection); this proves \eqref{p3:gf:eq:PiOmega}. In the same way
$\Pi'\,d\Wrep'(\mathcal C')Q=\kappa_{\lambda'}\Pi'Q$.

\emph{Step B: the image of $P$.} Put $p=\Pi P$. Since $\Pi$ commutes with $\Wrep_\tau(1,h)$ and $P$ is smooth for $G'$, the map
$h\mapsto\Wrep_\tau(1,h)p=\Pi\Wrep_\tau(1,h)P$ is smooth, and $d\Wrep'(Y)p=\Pi\,d\Wrep'(Y)P$ for $Y\in\mathfrak{gl}_{n'}$. Since $d\Wrep'(Y)P\in\mathrm{Pol}$,
iterating gives $d\Wrep'(Y_1Y_2)p=\Pi\,d\Wrep'(Y_1)d\Wrep'(Y_2)P$. By (J2), $p$ is therefore $K'$-highest of weight $\Lambda'$ for $\lambda'$. By
\cref{p3:gf:casimircomp}, applied to $P$, which satisfies (J1), (J2), and by \eqref{p3:gf:eq:PiOmega},
\[
d\Wrep'(\mathcal C')p-\kappa_{\lambda'}p=\Pi\bigl(d\Wrep'(\mathcal C')P-\kappa_{\lambda'}P\bigr)=\Pi\bigl(d\Wrep(\mathcal C)P-\kappa_{-\lambda}P\bigr)=0 .
\]

\emph{(i).} By Step B and the form of (DS2) stated after \cref{p3:gf:dsinputs} (group $G'$, parameter $\lambda'$, $\sigma=\Wrep_\tau(1,\cdot)$, $x=p$),
$\Pi'p=p$.

\emph{(ii).} The same argument with the two groups exchanged: $p'=\Pi'P$ is $K$-highest of weight $-\Lambda$ for $-\lambda$ (by (J1)), and
$d\Wrep(\mathcal C)p'-\kappa_{-\lambda}p'=\Pi'(d\Wrep(\mathcal C)P-\kappa_{-\lambda}P)=\Pi'(d\Wrep'(\mathcal C')P-\kappa_{\lambda'}P)=0$. By (DS2) for $G$ and
$-\lambda$, $\Pi p'=p'$.

\emph{(iii).} By \cref{p3:gf:jhexist,p3:gf:jhunique}, $P$ is a non-zero multiple of a joint harmonic which is termwise harmonic on both sides, so
(F2) applies to $P$ (for both groups). By \cref{p3:gf:dspos} for $G$, $-\lambda$, $\sigma=\Wrep_\tau(\cdot,1)$ and $x=P$ (smooth, $K$-highest of weight
$-\Lambda=\Lambda(-\lambda)$ for $-\lambda$ by (J1)), $\langle P,\Wrep_\tau(e_{-\lambda},1)P\rangle>0$. The second inequality follows in the same way from
\cref{p3:gf:dspos} for $G'$ and $\lambda'$ with (J2).
\end{proof}

\medskip\noindent\textbf{6. Proof of the proposition.} By \cref{p3:gf:chainM}, $(\lambda,\lambda')=(\varsigma_{Y_j,\tau},\varsigma_{Y_{j+1},\tau})$
satisfy (M) for the characters of \cref{p3:def:weilrep}(c) with $\nu=\nu_{j+1}$.
(a) Existence is \cref{p3:gf:jhexist}, uniqueness up to a scalar is \cref{p3:gf:jhunique}.
(b) is \cref{p3:gf:corr}(i).
(c) By \cref{p3:gf:corr}(iii), $\langle P,\Wrep_\tau(\check e_\lambda,1)P\rangle>0$; in particular $\Wrep_\tau(\check e_\lambda,1)P\ne0$.
(Since $\Wrep_\tau(\check e_\lambda,1)$ is an orthogonal projection, this number equals $\|\Wrep_\tau(\check e_\lambda,1)P\|^2$.)

\emph{The remark before the proposition.} \Cref{p3:gf:corr}(i) is the reason for the choice of the positive system in
\cref{p3:def:jointharmonic}, and so is the computation given before the proposition.

\emph{Comparison with the formalisation.} (a) and (c) follow the formal proof. The proof of (b) in the formalisation uses an integration by parts against the module generated by $c_\lambda$ to obtain
\eqref{p3:gf:eq:PiOmega}. Here \eqref{p3:gf:eq:PiOmega} is derived instead from the description of $\Pi$ as an orthogonal projection
(\cref{p3:prop:dsfacts}(e)) and the symmetry of the Casimir operator. This is a new argument, shorter than the formal proof's. It needs only (DS1) at the
vector $v_{-\Lambda}$, not the decay of the derivatives of $c_\lambda$.
 \end{proof}

We fix joint harmonics $P_{j+1,\tau}$ for all $\tau$ and $0\le j<m$, and put $P_{j+1}=\bigotimes_\tau P_{j+1,\tau}$.

\begin{definition}[The lifts]\label{p3:def:lift}
Let $0\le j<m$ and $\nu=\nu_{j+1}=\mu^0_{j+1}\vartheta^{j+1}$, with tame part $\psi_{j+1}=\omega^{j+1}\psi_\vartheta^{j+1}$.
\begin{enumerate}[label=(\alph*)]
\item $K_{Y_j}(\vartheta)=\{k\in K_0(Y_j):\ k\equiv1\bmod w\ \text{for all }w\in\Pl_\vartheta\}$.
\item The datum $\Ups_{j+1}$ on $\Hom(Y_j,Y_{j+1})$: $\Ups_{j+1}=P_{j+1}\phi^0_\infty\otimes(\mathbf 1_{\{\mathrm{incl}\bmod\mathfrak m\}})_{\Pl}\otimes
 \phi_f^{0,\Pl}$, i.e.\ the joint harmonic at the real places, at each $w\in\Pl$ the indicator of the integral matrices congruent to the inclusion
 $\mathrm{incl}$ modulo $w$, and the vacuum at all other finite places ($\mathfrak m=\prod_{w\in\Pl}w$, frame coordinates).
\item For $F\in\cA(Y_j)$ and $h\in G_{Y_{j+1}}$:
 \[
 \lift_{j+1}F(h)=[K_0:K_{Y_j}(\vartheta)]\int_{\Gamma_{Y_j}\backslash G_{Y_j}}F(g)\,\theta_{\Ups_{j+1}}(g,h)\,dg,
 \]
 the theta kernel being that of $\Wrep_{\nu}$ for the pair $(Y_j,Y_{j+1})$ (\cref{p3:def:weilrep}(c)).
\end{enumerate}
\end{definition}

The index $[K_0:K_{Y_j}(\vartheta)]=\prod_{w\in\Pl}\#\GL_{n}(\mathbb F_w)$ is a normalisation (it makes the lift compatible with the class-sum
normalisation of algebraic forms used in Part~VI); it plays no role in this section. The datum is defined in frame coordinates; at the chosen places
the frames of $Y_j$ are fixed modulo $w$ by \cref{p3:def:lattice}.

\begin{proposition}[\AnalysisTag{ANA}\enspace $\Theta1$: convergence, level, type]\label{p3:prop:Theta1}
Let $\vartheta$ be a tame character and $0\le j<m$.
\begin{enumerate}[label=(\alph*)]
\item For $F\in\cA(Y_j)$ the integral defining $\lift_{j+1}F$ converges absolutely, locally uniformly in $h$.
\item $\lift_{j+1}F$ is right invariant under $K_{Y_{j+1}}(\vartheta)$.
\item $\lift_{j+1}F\in\cA(Y_{j+1})$: it is a form of type $e_{\varsigma_{Y_{j+1}}}$ on $Y_{j+1}$.
\item If $k\in K_0(Y_j)$, $k'\in K_0(Y_{j+1})$ have reductions with $\bar k'_w\mathrm{incl}=\mathrm{incl}\bar k_w$ for all $w\in\Pl$, then
 \[
 \lift_{j+1}F(\,\cdot\,k')=\prod_{w\in\Pl}\frac{\psi_{j+1,w}(\det\bar k'_w)}{\psi_{j+1,w}(\det\bar k_w)}\ \lift_{j+1}\bigl(F(\,\cdot\,k)\bigr).
 \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $F$ is rapidly decreasing by \cref{p3:prop:cuspidal} ($\varsigma_{Y_j}$ has the large gap for the signs of $Y_j$, \cref{p3:lem:gapcheckY});
apply \cref{p3:lem:liftconv}.
(d) Both characters of $\Wrep_\nu$ have tame part $\psi_{j+1}$ (\cref{p3:def:weilrep}(c)), trivial outside $\Pl$ (\cref{p3:lem:levelplaces}). By
\cref{p3:cor:datumscalar} with $A=\Pl$ (admissible by \cref{p3:lem:levelplaces}(a)), $\Wrep_\nu(k,k')\Ups_{j+1}=c\,\Ups_{j+1}$ with $c$ the displayed
product; the real component is untouched by (W4). Now \cref{p3:lem:liftconv}.
(b) is (d) with $k=1$ and $k'\in K_{Y_{j+1}}(\vartheta)$: then $\bar k'_w=1$, the condition holds and $c=1$.
(c) Write $e=e_{\varsigma_{Y_j}}$, $e'=e_{\varsigma_{Y_{j+1}}}$, $\Ups=\Ups_{j+1}=P\otimes\Ups_f$ ($P=P_{j+1}\phi^0_\infty$), and $c_j$ for the index in
\cref{p3:def:lift}(c).
\emph{Moments.} The exponent that enters is $nn'$ (\cref{p3:lem:moderate}(a)), so we need $\int|e(x)|\,\|x\|^{nn'}dx<\infty$ on $G_{Y_j,\infty}$ and the
same for $e'$ on $G_{Y_{j+1},\infty}$. By \cref{p3:prop:dsfacts}(d) this holds if the gaps of $\varsigma_{Y_j}$ and $\varsigma_{Y_{j+1}}$ are at least
$500n^3+nn'$, resp.\ $500n'^3+nn'$. Both ranks are $\le2n_m$, $nn'\le n'^2$, and the gaps are $\ge r^8-5r>500N^3+10N^5$ for every rank $N\le2n_m$
(\cref{p3:lem:gapcheckY}); since $n'^2\le10n'^5$ the condition holds with room to spare. (No moment of higher order is used, and the
unquantified exponent $A$ of \cref{p3:lem:moderate}(b) never enters a moment.)
\emph{The datum $\Wrep(\check e,1)\Ups$.} Put $\Wrep(\check e,1)\Ups:=\bigl(\int_{G_\infty}e(x)\Wrep_\infty(x^{-1},1)P\,dx\bigr)\otimes\Ups_f$, the integral
being a Bochner integral in the Banach space $X_\infty$: the integrand is continuous by \cref{p3:lem:moderate}(a) and has norm $\le C_0|e(x)|\,
\|x\|^{nn'}\|P\|_1$ ($\|x^{-1}\|=\|x\|$), which is integrable by the moments. So $\Wrep(\check e,1)\Ups$ is an extended datum. Since the embedding of
$X_\infty$ into the Fock Hilbert space is continuous and compatible with the actions, this vector is also the Hilbert-space vector
$\Wrep_\infty(\check e,1)P$ of \cref{p3:prop:localtheta} ($G_\infty$ unimodular, $\int e(x)\Wrep(x^{-1},1)dx=\int\check e(x)\Wrep(x,1)dx$).
\emph{Unfolding.} Since $F=F*e$, i.e.\ $F(g)=\int_{G_\infty}e(x)F(gx)\,dx$,
\[
\begin{aligned}
\lift_{j+1}F(h)&=c_j\int_{[G_{Y_j}]}\int_{G_\infty}e(x)F(gx)\,\theta_{\Ups}(g,h)\,dx\,dg
=c_j\int_{G_\infty}e(x)\int_{[G_{Y_j}]}F(g)\,\theta_{\Wrep(x^{-1},1)\Ups}(g,h)\,dg\,dx\\
&=c_j\int_{[G_{Y_j}]}F(g)\,\theta\Bigl(\Wrep(g,h)\int_{G_\infty}e(x)\Wrep(x^{-1},1)\Ups\,dx\Bigr)dg=c_j\,\lift_{\Wrep(\check e,1)\Ups}F(h),
\end{aligned}
\]
by the substitution $g\mapsto gx^{-1}$ (the quotient measure is right invariant) and (W1). Fubini is justified by
$|F(g)\theta_{\Wrep(x^{-1},1)\Ups}(g,h)|\le C\,C_0\|P\|_1\,|F(g)|\hgt(g)^A\,\|x\|^{nn'}\hgt(h)^A$ (\cref{p3:lem:moderate}(a),(b) with $\phi_f=\Ups_f$),
$F$ being rapidly decreasing, $[G_{Y_j}]$ of finite volume and $e$ having the moment of order $nn'$. In the third step $\theta(\Wrep(g,h)\,\cdot\,)$
is a continuous linear form on $X_\infty\otimes\Ups_f$ (\cref{p3:lem:moderate}(a),(b) with $\phi_f=\Wrep_f(g_f,h_f)\Ups_f$), so it commutes with the
Bochner integral.
\emph{The partner projector.} By (W4) and \cref{p3:prop:localtheta}(b) at each $\tau$, $\Wrep_\infty(1,e')\Wrep_\infty(\check e,1)P=\Wrep_\infty(\check e,1)P$ in
the Fock Hilbert space, where the left side is again a Bochner integral that converges in $X_\infty$ (moment of $e'$ of order $nn'$); as the
embedding is injective, the identity holds in $X_\infty$. The same unfolding on the $G_{Y_{j+1}}$-side, now with \cref{p3:lem:liftconv}
($\lift_\phi F(hx')=\lift_{\Wrep(1,x')\phi}F(h)$) and the bound $|\lift_{\Wrep(1,x')\phi}F(h)|\le C'\|x'\|^{nn'}\hgt(h)^A$, gives
\[
(\lift_{j+1}F*e')(h)=\int_{G'_\infty}e'(x')\,\lift_{j+1}F(hx')\,dx'=c_j\,\lift_{\Wrep(1,e')\Wrep(\check e,1)\Ups}F(h)=\lift_{j+1}F(h),
\]
the integral converging absolutely. \emph{Conclusion.} $\lift_{j+1}F$ is continuous, left $\Gamma_{Y_{j+1}}$-invariant and right
$K_{Y_{j+1}}(\vartheta)$-invariant (by (b), \cref{p3:lem:liftconv}), and $x'\mapsto e'(x')\lift_{j+1}F(hx')$ is integrable for every $h$ (just shown). By
\cref{p3:lem:convform}, $\lift_{j+1}F*e'=\lift_{j+1}F$ is a form of type $e'$ and level $K_{Y_{j+1}}(\vartheta)$.
\end{proof}

\begin{remark}
(1) Step (c) does not use Howe duality globally: only the local fixed-point statement \cref{p3:prop:localtheta}(b). This is the formalisation's route
(``an edge tensored with a finite datum is an arrow''). (2) The same argument with the groups exchanged and conjugate types shows that the descent
$\mathrm{desc}_{\Ups_{j+1}}$ maps $\cA(Y_{j+1})$ to $\cA(Y_j)$; Part~VI uses this together with \cref{p3:lem:adjoint}. (3) The last step of (c) uses the extension of \cref{p3:prop:cuspidal} to unbounded $F$ with $x\mapsto e_{\lambda'}(x)F(gx)$ integrable: this is
\cref{p3:lem:convform}. (4) The vector $\Wrep(\check e,1)\Ups$ need not be a polynomial Fock vector; this is why lifts are defined for extended data.
(It is $K_\infty\times K'_\infty$-finite, so it would be polynomial if the $K_\infty\times K'_\infty$-isotypic parts of the Fock space were known to
consist of polynomials; we do not need this.)
\end{remark}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{AUT}\enspace Lifts between definite spaces as class sums]\label{p3:lem:definitelift}
Let $X=I_n$, $X'=I_{n'}$ be standard definite spaces, $n<n'$, and let $\lambda$, $\lambda'$ be weights (\cref{p3:def:algform}) with the same column
numbers, no column of height strictly between $n$ and $n'$, and determinant exponents $e'$ (on $X'$) and $e=e_b+\#\{\text{columns of height }n\}$ (on $X$),
where $e_b,e'$ are the weights of automorphic characters $b,a$ of $\U(1)$. Let $\Wrep_{a,b}$ be the Weil representation of $(X,X')$, $P=\bigotimes_\tau P^\circ_\tau$
with $P^\circ_\tau(z)=\prod_{1\le h\le n}\Delta_h(z)^{\kappa_\tau(h)}$ ($\Delta_h$ the leading principal $h\times h$ minor of $z\in M_{n'\times n}(\C)$, $\kappa_\tau$ the column
numbers), the normalised joint harmonic for the Harish-Chandra parameters $\lambda+\rho_n$ and $\lambda'+\rho_{n'}$ (\cref{p3:lem:defalg}; $\rho_n=(\frac{n-1}2,\dots,\frac{1-n}2)$;
the joint harmonics are the non-zero multiples of $P$, \cref{p3:gf:defjh}), and $\phi_f\in\cS_f(\Hom(X,X'))$. Then there are a linear map
$\mathbf k(\phi_f)\colon W_\lambda\to W_{\lambda'}$, depending linearly on $\phi_f$ and satisfying $\mathbf k(\Wrep_f(\gamma,\gamma')\phi_f)\rho_\lambda(\gamma)
=\rho_{\lambda'}(\gamma')\mathbf k(\phi_f)$ for rational $(\gamma,\gamma')$, and the constant $\beta=1/\dim W_\lambda$ (independent of $a,b$ and of $\phi_f$), such that for every
open $K\subset G_f$ fixing $\phi_f$ and every $\varphi\in M_\lambda(X,K)$:
\[
\lift_{P\otimes\phi_f}(\varphi^\natural)=\frac{\beta}{[K_0:K]}\,\bigl(\varphi'\bigr)^\natural,\qquad
\varphi'(h)=\sum_{c\in\Gamma\backslash G_f/K}\frac{\mathbf k\bigl(\Wrep_f(g_c,h)\phi_f\bigr)\varphi(g_c)}{\#(\Gamma\cap g_cKg_c^{-1})},
\]
with $\natural$ as in \cref{p3:lem:defalg}. The matrix of $\mathbf k(\phi_f)$ in the standard bases consists of the Taylor coefficients (jets) of the
theta series of $\phi_f$ along the Schur polynomials of the weight, scaled by a fixed constant.
\end{lemma}

The finite data used in Part~IV are Heisenberg translates of the \emph{integral vacuum}, a fixed non-zero multiple $c_{\mathrm{vac}}^{\,nn'}\phi^0_f$ of
the vacuum; the constant $c_{\mathrm{vac}}$, its integrality and the bound $\exp(C_{\mathrm{vac}}q_1^2)$ for its conjugates are Part~IV's
(Definition~\xlab{IV:def:Cvac}, Lemma~\xlab{IV:lem:Cvac}); Part~III does not use them.

\begin{proof}
\emph{Idea of the proof.} For the compact pair $(\U(n),\U(n'))$ the joint harmonic is, up to a scalar, the product of the leading principal minors
of the variable $z\in M_{n'\times n}(\C)$ (\cref{p3:gf:defjh}), and this product is the matrix coefficient $\langle v'^+,\mathsf S(z)v^+\rangle$ of the
\emph{Schur matrix} $\mathsf S(z)$, the polynomial matrix by which $z$ maps the products of minors of rank $n$ to those of rank $n'$
(\cref{p3:gf:schur}). The Fock action of $(x,y)\in\U(n)\times\U(n')$ substitutes $y^{\mathsf T}z\bar x$ for $z$, and $\mathsf S$ is multiplicative,
so the theta kernel at $(x,y)$ is a matrix coefficient $\langle v'^+,\rho_{\lambda'}(y^{-1})\mathbf k\,\rho_\lambda(x)v^+\rangle$ of a matrix $\mathbf k$ built from
theta values of the finite datum (\cref{p3:gf:thetacoef}); rationality of $\theta$ gives the equivariance of $\mathbf k$, and Schur orthogonality over the
compact group $G_\infty$ turns the theta integral into the class sum.

Throughout, $X=I_n$, $X'=I_{n'}$, $n<n'$, $G=\U(X)(\Ah)$, $G'=\U(X')(\Ah)$, $G_\infty=\prod_{\tau}\U(n)$, $G'_\infty=\prod_\tau\U(n')$, and
$\Gamma=\U(1_n)(E^+)$, $\Gamma'=\U(1_{n'})(E^+)$. Write $(x,g_f)$, $(y,h_f)$ for points of $G$, $G'$ ($x\in G_\infty$, $g_f\in G_f$, etc.). All
statements at the real places are made place by place and tensored over $\tau\in\Phi$; we usually suppress $\tau$. Indices are counted from $0$:
rows $r\in\{0,\dots,n'-1\}$ and columns $c\in\{0,\dots,n-1\}$ of $z\in M_{n'\times n}$, and $[h]=\{0,\dots,h-1\}$; $\Delta_h(z)=\det z_{[h],[h]}$ is
the leading principal $h\times h$ minor ($1\le h\le n$). The weights of the lemma are, at each $\tau$, given by column numbers $\kappa(h)\ge0$
($1\le h<n'$) with $\kappa(h)=0$ for $n<h<n'$, $\kappa(n)$ being the number of columns of height $n$, and
\[
\lambda_c=e+\sum_{c<h<n}\kappa(h)\ (0\le c<n),\qquad \lambda'_r=e'+\sum_{r<h<n'}\kappa(h)\ (0\le r<n'),\qquad e=e_b+\kappa(n).
\]
The Harish-Chandra parameters $\mu=\lambda+\rho_n$, $\mu'=\lambda'+\rho_{n'}$ are strictly decreasing, so their positive systems are the standard
ones.

\paragraph{Products of minors, the Weyl modules, the Gram form.} We use the following explicit form of \cref{p3:def:algform} (the
formalisation's). Let $m\ge1$ and let $\kappa(h)\ge0$ ($1\le h<m$) be column numbers. A \emph{filling} $i$ assigns to each of the $\kappa(h)$
columns $C$ of height $h$ an $h$-tuple $i(C)$ of elements of $\{0,\dots,m-1\}$; for an $m\times N$ matrix $y$ ($N\ge m-1$) put
$b_i(y)=\prod_C\det\bigl(y_{i(C),[h(C)]}\bigr)$: one minor per column, in the rows listed by $i(C)$ and the \emph{leading} columns. Up to the
transposition $y\mapsto y^{\mathsf T}$ these are Green's bideterminants $(T_\ell:T_i)$, so by \cite[(4.4), p.~54; (4.5a), p.~55; (4.7c), p.~60]{Green1980}
(as recorded in \cref{p3:def:algform}): the $b_i$ for the \emph{standard} fillings $\iota\in T_m(\kappa)$ are linearly independent, and every $b_i$ is a
$\Z$-linear combination of them. (Green's hypothesis that the field be infinite holds for $\C$ and $\Q$; the $\Z$-statement is (4.7c).) The
module of \cref{p3:def:algform} is $W=\C^{T_m(\kappa)}$, with standard basis indexed by the standard fillings; the \emph{evaluation vector} of $y$ is
$\mathrm{ev}_y=(b_\iota(y))_{\iota}\in W$. The Gram matrix $G_\lambda$ of \cref{p3:def:algform} is characterised by its reproducing kernel; in the
present coordinates (rows of $y$ acted on by $\GL_m$, minors in the leading columns) this reads
\begin{equation}\label{p3:gf:eq:kernel}
\sum_{\iota,\iota'}(G_\lambda)_{\iota\iota'}\,b_\iota(x)\,b_{\iota'}(y)=\prod_{1\le h<m}\det\bigl((y^{\mathsf T}x)_{[h],[h]}\bigr)^{\kappa(h)}\qquad(x,y\in M_m(\C)).
\end{equation}
The right side is symmetric in $(x,y)$ and the $b_\iota$ are linearly independent, so $G_\lambda$ is a real symmetric matrix;
$\langle\xi,\eta\rangle=\xi^{\mathsf H}G_\lambda\eta$. Since the $b_\iota$ have integer coefficients, \eqref{p3:gf:eq:kernel} gives
\begin{equation}\label{p3:gf:eq:evpair}
\langle\mathrm{ev}_x,\mathrm{ev}_y\rangle=\prod_{1\le h<m}\det\bigl((y^{\mathsf T}\bar x)_{[h],[h]}\bigr)^{\kappa(h)} .
\end{equation}
For a family over $\tau$ (weight $\lambda=(\lambda_\tau)$) everything is the tensor product over $\tau$: $W_\lambda=\bigotimes_\tau W_{\lambda_\tau}$,
$b_\iota=\prod_\tau b_{\iota_\tau}$, $G_\lambda=\bigotimes_\tau G_{\lambda_\tau}$, and $d=\dim W_\lambda$. The highest weight vector of
\cref{p3:lem:defalg} is $v^+=\mathrm{ev}_{1}$ (evaluation at the identity matrix, at every $\tau$); by \eqref{p3:gf:eq:evpair}, $\langle v^+,v^+\rangle=1$.

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace Schur matrices]\label{p3:gf:schur}
Let $m\le m'$, let $\kappa(h)\ge0$ ($1\le h<m'$) with $\kappa(h)=0$ for $m<h<m'$, and put $\delta=\kappa(m)$ if $m<m'$, $\delta=0$ if $m=m'$. Let
$b_\iota$ ($\iota\in T_m(\kappa)$) be the products of minors of rank $m$ for the columns of height $<m$, and $b'_{\iota'}$ ($\iota'\in T_{m'}(\kappa)$)
those of rank $m'$ for the columns of height $<m'$; for an $m'\times m$ matrix $Y$, $b'_{\iota'}(Y)$ makes sense because only heights $\le m$ occur.
\begin{enumerate}[label=(\alph*)]
\item For every $z\in M_{m'\times m}(\C)$ there is a unique matrix $\mathsf S(z)=\mathsf S_\kappa(z)\in M_{T_{m'}(\kappa)\times T_m(\kappa)}(\C)$ with
 \[
 b'_{\iota'}(zy)=\det(y)^{\delta}\sum_{\iota}\mathsf S(z)_{\iota'\iota}\,b_\iota(y)\qquad(y\in M_m(\C),\ \iota'\in T_{m'}(\kappa)).
 \]
 Its entries are polynomials in $z$ with integer coefficients, homogeneous of degree $|\kappa|=\sum_{1\le h<m'}h\,\kappa(h)$.
\item $\mathsf S(gz)=\mathsf S(g)\mathsf S(z)$ for $g\in M_{m'}(\C)$, and $\mathsf S(zg)=\det(g)^{\delta}\,\mathsf S(z)\mathsf S(g)$ for $g\in M_m(\C)$
 (square Schur matrices of ranks $m'$ and $m$ on the right). In particular $\rho^{\mathrm{alg}}(g)=\det(g)^e\mathsf S(g)$ is a representation of
 $\GL_m(\C)$ on $W$ for every $e\in\Z$, with $\rho^{\mathrm{alg}}(g)\mathrm{ev}_y=\det(g)^e\mathrm{ev}_{gy}$.
\item $\mathsf S(z)\,\mathrm{ev}_{1_m}=\mathrm{ev}'_z$, where $\mathrm{ev}'_z=(b'_{\iota'}(z))_{\iota'}$.
\item If $m<m'$ and $v'^+=\mathrm{ev}'_{1_{m'}}$, then $\langle v'^+,\mathsf S(z)\mathrm{ev}_{1_m}\rangle=\prod_{1\le h\le m}\Delta_h(z)^{\kappa(h)}$ for the Gram form of rank
 $m'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $I\subset\{0,\dots,m'-1\}$ have $h\le m$ elements. By the Cauchy--Binet formula
$\det((zy)_{I,[h]})=\sum_{J}\det(z_{I,J})\det(y_{J,[h]})$, the sum over the $h$-subsets $J\subset\{0,\dots,m-1\}$; for $h=m$ only $J=[m]$ occurs and
$\det(y_{[m],[m]})=\det y$. Columns of height $h$ with $m<h<m'$ do not occur. Multiplying over the columns of the filling $\iota'$,
$b'_{\iota'}(zy)$ is a sum of terms (product of minors of $z$)$\,\cdot\,b_i(y)\det(y)^{\delta}$ with fillings $i$ of the columns of height $<m$ (if $m=m'$
there is no factor $\det y$). By Green's basis theorem each $b_i$ is a $\Z$-combination of the standard $b_\iota$; this gives existence, with integral
polynomial entries. Uniqueness: if $\det(y)^\delta\sum_\iota s_\iota b_\iota(y)=0$ for all $y$, then $\sum_\iota s_\iota b_\iota=0$ ($\C[y]$ is a domain), so
$s=0$ by linear independence. Homogeneity: $b'_{\iota'}(tzy)=t^{|\kappa|}b'_{\iota'}(zy)$, since a minor of height $h$ is homogeneous of degree $h$;
uniqueness gives $\mathsf S(tz)=t^{|\kappa|}\mathsf S(z)$.
(b) For $g\in M_{m'}$, apply (a) (square case) to the $m'\times m'$ matrix $(zy\mid 0)$, whose products of minors are those of $zy$:
$b'(gzy)=\mathsf S(g)\,b'(zy)=\det(y)^\delta\mathsf S(g)\mathsf S(z)\,b(y)$ (vectors of the $b'_{\iota'}$, $b_\iota$); uniqueness in (a) gives the first
identity. For $g\in M_m$: $b'(zgy)=\det(gy)^\delta\mathsf S(z)\,b(gy)=\det(g)^\delta\det(y)^\delta\mathsf S(z)\mathsf S(g)\,b(y)$, and uniqueness gives the second.
Taking $m=m'$, $\mathsf S(g_1g_2)=\mathsf S(g_1)\mathsf S(g_2)$ and $\mathsf S(1)=1$; evaluating (a) at $y$ gives $\mathsf S(g)\mathrm{ev}_y=\mathrm{ev}_{gy}$.
(c) is (a) at $y=1_m$. (d) Let $\tilde z=(z\mid0)\in M_{m'}$; then $\mathrm{ev}'_{\tilde z}=\mathrm{ev}'_z$, and by \eqref{p3:gf:eq:evpair} for rank $m'$ with
$x=1_{m'}$ real, $\langle v'^+,\mathrm{ev}'_{\tilde z}\rangle=\prod_{h<m'}\det((\tilde z^{\mathsf T})_{[h],[h]})^{\kappa(h)}=\prod_{h\le m}\Delta_h(z)^{\kappa(h)}$, as
$\kappa(h)=0$ for $m<h<m'$. Combine with (c).
\end{proof}

\emph{The representations $\rho_\lambda$.} For $x\in G_\infty$, $\rho_\lambda(x)=\bigotimes_\tau\rho^{\mathrm{alg}}_{\lambda_\tau}(\bar x_\tau)$ with
$\rho^{\mathrm{alg}}_{\lambda_\tau}(g)=\det(g)^{e_\tau}\mathsf S_{\kappa_\tau}(g)$: the conjugate action of \cref{p3:def:algform}, and for rational $\gamma$,
$\rho_\lambda(\gamma)=\rho_\lambda(\gamma_\infty)$. It is unitary for $\langle\,,\rangle$: by (b) and \eqref{p3:gf:eq:evpair},
$\langle\rho_\lambda(x)\mathrm{ev}_s,\rho_\lambda(x)\mathrm{ev}_t\rangle=|\det x|^{2e}\prod_h\det((t^{\mathsf T}\bar x^{\mathsf T}x\bar s)_{[h],[h]})^{\kappa(h)}
=\langle\mathrm{ev}_s,\mathrm{ev}_t\rangle$ ($s,t\in M_m(\C)$) because $\bar x^{\mathsf T}x=1$, and the evaluation vectors span $W$. The same applies to $\rho_{\lambda'}$ on
$W_{\lambda'}$ (rank $n'$, weight $(\kappa,e')$). For unitary $u$ we have $\bar u^{-1}=u^{\mathsf T}$ and $\det(u)^{-1}=\det(\bar u)$, hence
\begin{equation}\label{p3:gf:eq:rhoinv}
\rho_{\lambda'}(y^{-1})=\det(y^{\mathsf T})^{e'}\mathsf S(y^{\mathsf T}),\qquad \rho_\lambda(x)=\det(\bar x)^{e}\mathsf S(\bar x)\qquad(y\in\U(n'),\ x\in\U(n)).
\end{equation}

\paragraph{Inputs from the Weil representation.} Let $\phi^0_\infty$ be the archimedean vacuum, and for a polynomial $Q$ on
$\prod_\tau M_{n'\times n}(\C)$ let $Q\phi^0_\infty$ be the corresponding polynomial Fock vector (\cref{p3:subsec:weilrep}, model (ii)).
\begin{enumerate}[label=(I\arabic*)]
\item (\emph{Factorisation.}) There is a representation $\Wrep_f$ of $G_f\times G'_f$ on $\cS_f(W)$ such that for $g=(x,g_f)$, $h=(y,h_f)$,
 $\Wrep_{a,b}(g,h)(Q\phi^0_\infty\otimes\phi_f)=\bigl(\omega_\infty(x,y)Q\phi^0_\infty\bigr)\otimes\Wrep_f(g_f,h_f)\phi_f$, with $\omega_\infty$ the twisted Fock
 action of (W4). This is (W4) together with the factorisation of $\Wrep_{a,b}$ over the places in \cref{p3:def:weilrep}, $\Wrep_f(g_f,h_f)$ being the
 action of the finite point $((1,g_f),(1,h_f))$ (which preserves $\cS_f(W)=\cS(\mathbb X(\Af))$). The formalisation has the same factorisation.
\item (\emph{The Fock action of the compact pair.}) For $x\in G_\infty$, $y\in G'_\infty$,
 \[
 \omega_\infty(x,y)\bigl(Q\phi^0_\infty\bigr)=\prod_\tau\det(y_\tau)^{e'_\tau}\det(x_\tau)^{-e_{b,\tau}}\cdot Q\bigl((y_\tau^{\mathsf T}z_\tau\bar x_\tau)_\tau\bigr)\,\phi^0_\infty .
 \]
 The exponents are the weights of $a$ and $b$ ((W4)); the substitution is the Fock model formula for the pair, whose derivative is the formula
 (F1) used for the joint harmonics. This is part of the base items (B2), (B4) of \cref{p3:gf:lem:base} (the $K_\tau$-weight of the vacuum, \cref{p3:gf:lem:globalsplit}, and the
 action on polynomials, \cref{p3:gf:fockinputs}(F1)); the formalisation has the same formula with all signs $+1$ (both principal minors of the negative
 parts are empty, so the vacuum character is $\det(y)^{e'}\det(x)^{-e_b}$).
\item (\emph{Rationality.}) $\theta(\Wrep_{a,b}(\gamma,\gamma')\phi)=\theta(\phi)$ for $\gamma\in\Gamma$, $\gamma'\in\Gamma'$ and every datum $\phi$: this is
 (W2) at $g=h=1$, since $\theta_\phi(g,h)=\theta(\Wrep_{a,b}(g,h)\phi)$ (\cref{p3:def:thetakernel}).
\end{enumerate}
Differentiating (I2) along $t\mapsto e^{tX}$ ($X$ in the Lie algebra; on polynomials of bounded degree, a finite-dimensional invariant space) and
extending complex-linearly gives, for $E_{ab}$ the matrix units,
\begin{equation}\label{p3:gf:eq:derived}
d\omega'(E_{rs})Q=\sum_cz_{rc}\partial_{sc}Q+e'\delta_{rs}Q,\qquad d\omega(E_{cd})Q=-\sum_rz_{rd}\partial_{rc}Q-e_b\delta_{cd}Q ,
\end{equation}
($\partial_{rc}=\partial/\partial z_{rc}$): for $X\in\mathfrak u(n')$, $\frac{d}{dt}Q(e^{tX^{\mathsf T}}z)|_0=\sum(X^{\mathsf T}z)_{rc}\partial_{rc}Q$ and
$(E_{sr}z)_{r'c}=\delta_{r's}z_{rc}$; for $X\in\mathfrak u(n)$, $\overline{e^{tX}}=e^{-tX^{\mathsf T}}$ and $(zE_{dc})_{rc'}=z_{rd}\delta_{cc'}$.
These are the formulas (F1) of \cref{p3:gf:fockinputs} with $\mathrm w_a=e'$, $\mathrm w_b=e_b$.

\paragraph{The joint harmonic of a compact pair.} At $\tau$ the groups are compact, $\pi_\mu$ is the irreducible representation of highest weight
$\lambda$ (\cref{p3:lem:defalg}), its lowest $K$-type is itself, so $\Lambda=\lambda$ and $\Lambda'=\lambda'$ in \cref{p3:def:jointharmonic}. Read with
\eqref{p3:gf:eq:derived}, a joint harmonic at $\tau$ is a non-zero polynomial $P_\tau$ on $M_{n'\times n}(\C)$ with
(J1) $d\omega(E_{cc})P_\tau=-\lambda_cP_\tau$ and $d\omega(E_{cd})P_\tau=0$ for $c>d$ (highest weight $-\lambda$ for the positive system of $-\mu$);
(J2) $d\omega'(E_{rr})P_\tau=\lambda'_rP_\tau$ and $d\omega'(E_{rs})P_\tau=0$ for $r<s$; the harmonicity condition is empty, because for the compact
pair every operator \eqref{p3:gf:eq:derived} preserves the degree, so the degree-lowering parts (the Laplacians) vanish.

\begin{lemma}[\AnalysisTag{REP}\enspace Joint harmonics of the definite pair]\label{p3:gf:defjh}
Put $P^\circ_\tau(z)=\prod_{1\le h\le n}\Delta_h(z)^{\kappa_\tau(h)}$. The joint harmonics at $\tau$ are exactly the polynomials $uP^\circ_\tau$, $u\in\C^\times$.
\end{lemma}

This is the definite case of \cref{p3:gf:jhexist,p3:gf:jhunique}; in this case the following direct argument uses no gap condition.

\begin{proof}
\emph{Invariances.} Let $Q$ be a polynomial, $r<s$ and $L_t=1+tE_{sr}$ (lower unitriangular). Row $r$ of $L_tz$ is row $r$ of $z$, so
$\frac{d}{dt}Q(L_tz)=\sum_cz_{rc}(\partial_{sc}Q)(L_tz)=(\sum_cz_{rc}\partial_{sc}Q)(L_tz)$. Hence $\sum_cz_{rc}\partial_{sc}Q=0$ iff $Q(L_tz)=Q(z)$
for all $t$. Likewise, for $c>d$ and $U_t=1+tE_{dc}$ (upper unitriangular), column $d$ of $zU_t$ is column $d$ of $z$ and
$\frac{d}{dt}Q(zU_t)=(\sum_rz_{rd}\partial_{rc}Q)(zU_t)$. The lower (upper) unitriangular groups are generated by these elements. So by
\eqref{p3:gf:eq:derived} the conditions $d\omega'(E_{rs})Q=0$ ($r<s$) and $d\omega(E_{cd})Q=0$ ($c>d$) say: $Q(LzU)=Q(z)$ for all lower unitriangular
$L\in\GL_{n'}(\C)$ and upper unitriangular $U\in\GL_n(\C)$. By Euler's identity the diagonal conditions say: $Q$ is homogeneous of degree
$\lambda'_r-e'$ in the variables of row $r$, and of degree $\lambda_c-e_b$ in those of column $c$.
\emph{Existence.} $\Delta_h(Lz)=\Delta_h(z)$ because the first $h$ rows of $Lz$ are $L_{[h],[h]}$ times the first $h$ rows of $z$, and
$\det L_{[h],[h]}=1$; similarly $\Delta_h(zU)=\Delta_h(z)$. The minor $\Delta_h$ has degree $1$ in each row $r<h$ and each column $c<h$ and degree $0$
in the others. So the degree of $P^\circ$ in row $r$ is $\sum_{r<h\le n}\kappa(h)=\sum_{r<h<n'}\kappa(h)=\lambda'_r-e'$ (as $\kappa(h)=0$ for $n<h<n'$), and in
column $c$ it is $\sum_{c<h\le n}\kappa(h)=\lambda_c-e+\kappa(n)=\lambda_c-e_b$. Thus $P^\circ$ satisfies (J1), (J2), and $P^\circ\ne0$ since
$P^\circ(\iota_0)=1$ for $\iota_0=\binom{1_n}{0}$.
\emph{Uniqueness.} Let $Q$ satisfy (J1), (J2). Let $z=\binom{z_1}{z_2}$ with $\Delta_1(z)\cdots\Delta_n(z)\ne0$. Gaussian elimination without row
exchanges gives $z_1=L_1DU_1$ with $L_1$ lower and $U_1$ upper unitriangular and $D=\diag(d_0,\dots,d_{n-1})$, where $d_c=\Delta_{c+1}(z)/\Delta_c(z)$
($\Delta_0=1$; unitriangular factors do not change leading principal minors). With the lower unitriangular
$L=\begin{psmallmatrix}L_1^{-1}&0\\-z_2z_1^{-1}&1\end{psmallmatrix}$ we get $LzU_1^{-1}=\binom{D}{0}$, so $Q(z)=q(d)$ with $q(d)=Q\binom{\diag(d)}{0}$.
By the column homogeneity $q$ is homogeneous of degree $\lambda_c-e_b$ in each variable $d_c$ separately, so $q(d)=q(1,\dots,1)\prod_cd_c^{\lambda_c-e_b}$, and
$Q(z)=Q(\iota_0)\,P^\circ(z)$ on the dense open set $\{\Delta_1\cdots\Delta_n\ne0\}$ (the same computation for $P^\circ$ gives $P^\circ(z)=\prod_cd_c^{\lambda_c-e_b}$).
Hence $Q=Q(\iota_0)P^\circ$ everywhere, and $Q(\iota_0)\ne0$ if $Q\ne0$.
\end{proof}

\paragraph{The jet kernel.} Let $\mathsf S=\mathsf S_\kappa$ be the Schur matrix of \cref{p3:gf:schur} for $(m,m')=(n,n')$ (product over $\tau$:
$\mathsf S(z)=\bigotimes_\tau\mathsf S_{\kappa_\tau}(z_\tau)$, $\delta_\tau=\kappa_\tau(n)$). For $A\in W_{\lambda'}$ and $\xi\in W_\lambda$ (coordinate vectors) let
$Q_{A,\xi}(z)=A^{\mathsf T}\mathsf S(z)\,\xi$, a polynomial on $\prod_\tau M_{n'\times n}(\C)$. For $\phi_f\in\cS_f(W)$ define $\mathbf k(\phi_f)\colon W_\lambda\to W_{\lambda'}$
by
\[
A^{\mathsf T}\mathbf k(\phi_f)\,\xi=\theta\bigl(Q_{A,\xi}\phi^0_\infty\otimes\phi_f\bigr),\qquad\text{i.e.}\qquad \mathbf k(\phi_f)_{\iota'\iota}=\theta\bigl(\mathsf S(z)_{\iota'\iota}\,\phi^0_\infty\otimes\phi_f\bigr).
\]
This is well defined because the right side is bilinear in $(A,\xi)$, and $\mathbf k(\phi_f)$ is linear in $\phi_f$ because $\theta$ is linear.

\emph{Jets.} If $J_{c}(\phi_f)$ denotes the jet series of $\phi_f$ at a scale $c\in\C^\times$, characterised by $Q(\partial)J_c(\phi_f)(0)=\theta(Q(c\,\cdot)\phi^0_\infty\otimes\phi_f)$
(Part~IV, Definition~\xlab{IV:def:standard}(ii); for $\phi_f$ in the finite part it is the Taylor series of the theta function of $\phi_f$ in the Fock
coordinates), then by the homogeneity in \cref{p3:gf:schur}(a), $\mathsf S_{\iota'\iota}(\partial)J_c(\phi_f)(0)=c^{|\kappa|}\mathbf k(\phi_f)_{\iota'\iota}$,
$|\kappa|=\sum_\tau\sum_{h<n'}h\kappa_\tau(h)$. So the matrix of $\mathbf k(\phi_f)$ consists of the jets of the theta series of $\phi_f$ along the Schur
polynomials, scaled by $c^{-|\kappa|}$; Part~IV's kernel value is $K^{(j)}_\phi(g,h)=c^{|\kappa|}\mathbf k(\omega(g,h)\phi)$ with $c=\pi_M\omega_0$.

\begin{lemma}[\AnalysisTag{REP}\enspace Theta values of Schur coefficients]\label{p3:gf:thetacoef}
For $A\in W_{\lambda'}$, $\xi\in W_\lambda$, $\phi_f\in\cS_f(W)$, $g=(x,g_f)\in G$, $h=(y,h_f)\in G'$:
\[
\theta\bigl(\Wrep_{a,b}(g,h)(Q_{A,\xi}\phi^0_\infty\otimes\phi_f)\bigr)=A^{\mathsf T}\rho_{\lambda'}(y^{-1})\;\mathbf k\bigl(\Wrep_f(g_f,h_f)\phi_f\bigr)\;\rho_\lambda(x)\,\xi .
\]
\end{lemma}

\begin{proof}
By (I1) and (I2), the left-hand side is $$\theta(\tilde Q\phi^0_\infty\otimes\Wrep_f(g_f,h_f)\phi_f)$$ with
$$\tilde Q(z)=\det(y)^{e'}\det(x)^{-e_b}Q_{A,\xi}(y^{\mathsf T}z\bar x),$$ where the products is understood over $\tau$.
By \cref{p3:gf:schur}(b), as an identity of
polynomials in $z$,
$\mathsf S(y^{\mathsf T}z\bar x)=\det(\bar x)^{\kappa(n)}\,\mathsf S(y^{\mathsf T})\,\mathsf S(z)\,\mathsf S(\bar x)$. Since $\det(x)^{-e_b}=\det(\bar x)^{e_b}$ and
$e_b+\kappa(n)=e$, \eqref{p3:gf:eq:rhoinv} gives $\tilde Q=Q_{A',\rho_\lambda(x)\xi}$ with $A'^{\mathsf T}=A^{\mathsf T}\rho_{\lambda'}(y^{-1})$. Apply the definition of
$\mathbf k$.
\end{proof}

\emph{Equivariance of $\mathbf k$.} Let $\gamma\in\Gamma$, $\gamma'\in\Gamma'$. By (I3) and \cref{p3:gf:thetacoef} at $(g,h)=(\gamma,\gamma')$,
\[
A^{\mathsf T}\rho_{\lambda'}(\gamma'^{-1})\,\mathbf k(\Wrep_f(\gamma,\gamma')\phi_f)\,\rho_\lambda(\gamma)\xi=\theta(Q_{A,\xi}\phi^0_\infty\otimes\phi_f)=A^{\mathsf T}\mathbf k(\phi_f)\xi
\]
for all $A,\xi$; hence $\mathbf k(\Wrep_f(\gamma,\gamma')\phi_f)\rho_\lambda(\gamma)=\rho_{\lambda'}(\gamma')\mathbf k(\phi_f)$, as claimed.

\emph{The joint harmonic as a Schur coefficient.} By \cref{p3:gf:schur}(c),(d) at each $\tau$ (rank $n<n'$, $v^+=\mathrm{ev}_{1_n}$,
$v'^+=\mathrm{ev}'_{1_{n'}}$ real) and the symmetry of $G_{\lambda'}$, $Q_{G_{\lambda'}v'^+,\,v^+}(z)=\langle v'^+,\mathsf S(z)v^+\rangle=\prod_\tau P^\circ_\tau(z_\tau)$. By
\cref{p3:gf:defjh}, $P_\tau=u_\tau P^\circ_\tau$ with $u_\tau\ne0$. Hence, with $u=\prod_\tau u_\tau$ and $P=\prod_\tau P_\tau$,
\begin{equation}\label{p3:gf:eq:PSchur}
P=u\,Q_{G_{\lambda'}v'^+,\,v^+},\qquad\text{so}\qquad
\theta_{P\otimes\phi_f}\bigl((x,g_f),(y,h_f)\bigr)=u\,\bigl\langle v'^+,\rho_{\lambda'}(y^{-1})\,\mathbf k\bigl(\Wrep_f(g_f,h_f)\phi_f\bigr)\rho_\lambda(x)\,v^+\bigr\rangle
\end{equation}
by \cref{p3:gf:thetacoef} (here $P\otimes\phi_f$ is the datum $P\phi^0_\infty\otimes\phi_f$). The polynomial $P$, hence $u$, depends only on the weights (through
\eqref{p3:gf:eq:derived}), not on the characters $a,b$ beyond their weights $e',e_b$, nor on $\phi_f$.

\emph{Unfolding to classes.} Fix $h=(y,h_f)$, $\varphi\in M_\lambda(X,K)$, and let $F(g)=\varphi^\natural(g)\,\theta_{P\otimes\phi_f}(g,h)$ on $G$. It is continuous
and left $\Gamma$-invariant ((W2), and $\varphi^\natural(\gamma g)=\varphi^\natural(g)$ since $\rho_\lambda(\gamma)=\rho_\lambda(\gamma_\infty)$). It is right
$K$-invariant in $g_f$: $\varphi^\natural$ is, and for $k\in K$, (W1) and (I1) give $\theta_{P\otimes\phi_f}(gk,h)=\theta_{P\phi^0_\infty\otimes\Wrep_f(k,1)\phi_f}(g,h)$, with
$\Wrep_f(k,1)\phi_f=\phi_f$ by the choice of $K$. Let $g_c$ represent $\mathcal C(K)=\Gamma\backslash G_f/K$ (finite, \cref{p3:def:classes}) and
$\Gamma_c=\Gamma\cap g_cKg_c^{-1}$, finite since $\Gamma$ is discrete in $G$ and $G_\infty\times g_cKg_c^{-1}$ is compact. Then $G$ is the disjoint union of the
sets $\Gamma(G_\infty\times g_cK)$, and for $g$ in the $c$-th set the number of $\gamma\in\Gamma$ with $\gamma g\in G_\infty\times g_cK$ is $\#\Gamma_c$ (if
$g_f=\gamma_0g_ck_0$, the condition is $\gamma\gamma_0\in\Gamma_c$). Applying \cref{p3:def:measures}(c) to $F\cdot\mathbf 1_{G_\infty\times g_cK}$ and using
right $K$-invariance and $\vol(g_cK)=\vol(K)$:
\begin{equation}\label{p3:gf:eq:unfold}
\lift_{P\otimes\phi_f}(\varphi^\natural)(h)=\int_{\Gamma\backslash G}F=\vol(K)\sum_{c\in\mathcal C(K)}\frac1{\#\Gamma_c}\int_{G_\infty}F(x,g_c)\,dx ,
\end{equation}
with $dx$ the product of the Haar probability measures (\cref{p3:def:measures}(a)) and $\vol(K)=[K_0:K]^{-1}$ (\cref{p3:def:measures}(b); for $K\not\subset K_0$
read $[K_0:K]$ as $\vol(K)^{-1}$). The integral converges: $F$ is continuous and $\Gamma\backslash G$ is a finite union of images of compact sets.

\emph{Schur orthogonality.} Fix $c$, put $w=\varphi(g_c)$, $M=\mathbf k(\Wrep_f(g_c,h_f)\phi_f)$, and let $M^\dagger$ be the adjoint of $M$ for the Gram forms of
$W_\lambda$, $W_{\lambda'}$. By \eqref{p3:gf:eq:PSchur} and the unitarity of $\rho_{\lambda'}$, $\rho_\lambda$,
\[
\begin{aligned}F(x,g_c)&=\langle v^+,\rho_\lambda(x^{-1})w\rangle\cdot u\,\langle v'^+,\rho_{\lambda'}(y^{-1})M\rho_\lambda(x)v^+\rangle\\
&=u\,\langle\rho_\lambda(x)v^+,w\rangle\,\langle a_c,\rho_\lambda(x)v^+\rangle,\qquad a_c=M^\dagger\rho_{\lambda'}(y)v'^+ .\end{aligned}
\]
The representation $\rho_\lambda$ of $G_\infty$ is irreducible and unitary of dimension $d=\dim W_\lambda$, and Schur orthogonality for the probability
measure, $\int_{G_\infty}\langle\rho_\lambda(x)p_1,p_2\rangle\langle p_3,\rho_\lambda(x)p_4\rangle\,dx=d^{-1}\langle p_1,p_4\rangle\langle p_3,p_2\rangle$ (as in the proof of \cref{p3:lem:defalg}), with
$p_1=p_4=v^+$, $p_2=w$, $p_3=a_c$ and $\langle v^+,v^+\rangle=1$, gives
\[
\int_{G_\infty}F(x,g_c)\,dx=\frac ud\,\langle a_c,w\rangle=\frac ud\,\bigl\langle v'^+,\rho_{\lambda'}(y^{-1})\,\mathbf k\bigl(\Wrep_f(g_c,h_f)\phi_f\bigr)\varphi(g_c)\bigr\rangle .
\]

\emph{Conclusion.} Put $\beta=u/d=u/\dim W_\lambda$; for the normalised $P=\bigotimes_\tau P^\circ_\tau$ of the statement $u=1$ and $\beta=1/\dim W_\lambda$. Inserting this in \eqref{p3:gf:eq:unfold} and using linearity of
$\eta\mapsto\langle v'^+,\rho_{\lambda'}(y^{-1})\eta\rangle$,
\[
\lift_{P\otimes\phi_f}(\varphi^\natural)(y,h_f)=\frac{\beta}{[K_0:K]}\Bigl\langle v'^+,\rho_{\lambda'}(y^{-1})\sum_c\frac{\mathbf k(\Wrep_f(g_c,h_f)\phi_f)\varphi(g_c)}{\#\Gamma_c}\Bigr\rangle
=\frac{\beta}{[K_0:K]}\,(\varphi')^\natural(y,h_f),
\]
with $\natural$ of \cref{p3:lem:defalg} for the weight $\lambda'$. The constant $\beta$ depends only on the fixed joint harmonic $P$ (through $u$) and on
$\lambda$; it does not depend on $a,b$ (with the given weights), on $\phi_f$, on $K$ or on $\varphi$. Moreover $\beta\ne0$, since $P\ne0$ forces $u\ne0$
(\cref{p3:gf:defjh}); the statement does not need this, but Part~IV uses it (``$\beta'\neq0$'').

\emph{The class sum is an algebraic form.} $\varphi'$ does not depend on the representatives: replacing $g_c$ by $\gamma g_ck$ ($\gamma\in\Gamma$, $k\in K$)
changes $\Gamma_c$ to a conjugate, and by the equivariance (with $\gamma'=1$), $\Wrep_f(k,1)\phi_f=\phi_f$ and $\varphi(\gamma g_ck)=\rho_\lambda(\gamma)\varphi(g_c)$,
$\mathbf k(\Wrep_f(\gamma g_ck,h)\phi_f)\varphi(\gamma g_ck)=\mathbf k(\Wrep_f(\gamma,1)\Wrep_f(g_c,h)\phi_f)\rho_\lambda(\gamma)\varphi(g_c)=\mathbf k(\Wrep_f(g_c,h)\phi_f)\varphi(g_c)$.
The equivariance with $\gamma=1$ gives $\varphi'(\gamma'h)=\rho_{\lambda'}(\gamma')\varphi'(h)$, and $\varphi'$ is right invariant under the open subgroup of
$k'\in G'_f$ with $\Wrep_f(1,k')\phi_f=\phi_f$ (\cref{p3:subsec:weilrep}). So $\varphi'\in M_{\lambda'}(X',K')$ for that $K'$.
 \end{proof}

For the definite chain $X_0\to X_1\to\dots\to X_m$ of Part~IV one takes, as in \cref{p3:def:weilrep}(c), $a=\nu_{j+1}\upsilon^{\lfloor n_j/2\rfloor}$
(on $\det$ of $\U(X_{j+1})$) and $b=\nu_{j+1}\upsilon^{\lfloor n_{j+1}/2\rfloor}$ (on $\det$ of $\U(X_j)$); then $e_b=\lfloor n_{j+1}/2\rfloor-\kappa_{j+1}$,
$e'=\lfloor n_j/2\rfloor-\kappa_{j+1}$, and the weights of \cref{p3:lem:definitelift} have determinant exponent
$\lfloor n_{j+1}/2\rfloor-\kappa_{j+1}+\#\{\text{columns of height }n_j\}$ on $X_j$ and $\lfloor n_j/2\rfloor-\kappa_{j+1}$ on $X_{j+1}$.

\subsection{The maps \texorpdfstring{$\Theta_\vartheta$}{Theta}}\label{p3:subsec:Theta}

$Y_m=I_{r+mt}$ is definite and $m$ is even, so $\varsigma_{Y_m}=\tilde\varsigma_{Y_m}$ has entries in $\Z=\frac{r+mt-1}2+\Z$.

\begin{definition}[$\lamo$, $J_m(\vartheta)$, $\chi_\vartheta$, $\Theta_\vartheta$]\label{p3:def:Theta}
\begin{enumerate}[label=(\alph*)]
\item $\lamo$ is the weight on $Y_m$ with $\lamo+\rho_n=\varsigma^{\downarrow}_{Y_m}$, i.e.\ (\cref{p3:lem:defalg}) the highest weight of the polynomial
 Weyl-module representation of the compact group $G_{Y_m,\infty}$ (the contragredient of the conjugate action $\rho_{\lamo}$) whose
 Harish-Chandra parameter is $\varsigma_{Y_m}$; its type kernel is $e_{\varsigma_{Y_m}}(z)=d\,\langle v^+,\rho_{\lamo}(z)v^+\rangle_{G_{\lamo}}$.
 Explicitly, with $n=r+mt$,
 $\rho_n=(\frac{n-1}2,\dots,\frac{1-n}2)$ and $\varsigma^{\downarrow}_{Y_m,\tau}$ the entries in decreasing order,
 \[
 \lamo_\tau=\varsigma^{\downarrow}_{Y_m,\tau}-\rho_n,\qquad\text{i.e.}\quad \lamo_{\tau,p}=e^\circ_\tau+\sum_{p<u<n}\kappa^\circ_\tau(u)\quad(0\le p<n),
 \]
 with determinant exponent $e^\circ_\tau=\lfloor n_{m-1}/2\rfloor-\kappa_m(\tau)=\frac{r+(m-1)t}2-\kappa_m(\tau)$ and column numbers
 \[
 \kappa^\circ_\tau(u)=\begin{cases}
 \kappa(\tau)+2h-\frac k2 & u=k-1,\\
 h-\frac{t+1}2 & u=k-1+l(t+1)\ (1\le l\le m-1),\\
 h-\frac{t+1}2 & u=k+l(t+1)\ (0\le l\le m-1),\\
 0&\text{other }1\le u<n.\end{cases}
 \]
\item $J_m(\vartheta)$ is the group of $k\in K_0(Y_m)$ with $\bar k_w=1$ for every chosen $w$ and $\bar k_w$ block upper triangular for the
 blocks $(r,t,\dots,t)$ for every $w\in Q$.
\item $\chi_\vartheta\colon J_m(\vartheta)\to\C^\times$, $\chi_\vartheta(k)=\prod_{w\in\Pl}\prod_{l=1}^m\psi_{l,w}\bigl(\det\bar k_w^{(l)}\bigr)$, where
 $\psi_l=\omega^l\psi_\vartheta^l$ is the tame part of $\nu_l$ and $\bar k^{(l)}_w$ is the $l$-th diagonal $t\times t$ block of $\bar k_w$ (the block $0$ being
 the first $r\times r$ block). Since $\bar k_w=1$ at the chosen places, $\chi_\vartheta(k)=\prod_{w\in Q}\prod_{l=1}^m\psi^l_{\vartheta,w}(\det\bar k^{(l)}_w)$.
\item $\Theta_\vartheta:=(\,\cdot\,)^\flat\circ\lift_m\circ\dots\circ\lift_1\colon\cA_\varsigma(Y_0)\to M_{\lamo}(Y_m)$, with $\flat$ of \cref{p3:lem:defalg};
 on $V\subset\cA_\varsigma(Y_0)$ it is the map $\Theta_\vartheta\colon V\to M_{\lamo}(Y_m,J_m(\vartheta),\chi_\vartheta)$ of \cref{p3:prop:Theta2}.
\end{enumerate}
\end{definition}

The block-diagonal part of a product of block upper triangular matrices is the product of the block-diagonal parts, so $J_m(\vartheta)$ is a group
(contained in $\Kpr$) and $\chi_\vartheta$ is a character. The two descriptions of $\lamo$ agree: the decreasing parameter is
$(\frac k2-1,\dots,1-\frac k2;\ h-\kappa_1,\ -\kappa_1+[t];\ h-\kappa_2,\ -\kappa_2+[t];\dots;\ h-\kappa_m,\ -\kappa_m+[t])$ (the entry $h-\kappa_{l}$ at
position $n_{l-1}-1$ and the block $-\kappa_l+[t]$ at positions $n_{l-1},\dots,n_{l-1}+t-1$), consecutive differences minus one are the column numbers
$\kappa^\circ(u)$ at $u=p+1$, and the last entry is $-\kappa_m-\frac{t-1}2+\frac{n-1}2=e^\circ$. In the formalisation the column numbers at
$u=k-1+l(t+1)$, $l\ge1$, and $u=k+l(t+1)$ arise as the columns of the weight on $X_m$ that keep or lose one box under branching to $Y_m$; only the
resulting weight matters here.

\begin{proposition}[\NumberTag{AUT}\enspace $\Theta2$: level, character, $\GG$-equivariance]\label{p3:prop:Theta2}
Let $\vartheta$ be a tame character and $y\in\cA_\varsigma(Y_0)$.
\begin{enumerate}[label=(\alph*)]
\item (Law of the chain.) Let $0\le j\le m$ and $k\in K_0(Y_j)$ whose reductions $\bar k_w$, $w\in\Pl$, are block upper triangular for the blocks
 $(r,t,\dots,t)$ and whose first block is $s_w$ at every chosen $w$, for some $s=(s_w)\in\GG$. Then, with $L_j=\lift_j\circ\dots\circ\lift_1$,
 \[
 L_jy(\,\cdot\,k)=\prod_{w\in\Pl}\prod_{l=1}^{j}\psi_{l,w}\bigl(\det\bar k^{(l)}_w\bigr)\cdot L_j(s\cdot y).
 \]
\item $\Theta_\vartheta y\in M_{\lamo}(Y_m,J_m(\vartheta),\chi_\vartheta)$: $\Theta_\vartheta y(gk)=\chi_\vartheta(k)\Theta_\vartheta y(g)$ for $k\in J_m(\vartheta)$.
\item For $s\in\GG$ let $k_s\in K_0(Y_m)$ reduce to $\diag(s_w,1)$ at every chosen $w$ and to $1$ at every $w\in Q$ (it exists by
 \cref{p3:lem:levelplaces}(c)). Then $\Theta_\vartheta(s\cdot y)=\Theta_\vartheta y(\,\cdot\,k_s)$. In particular $\Theta_\vartheta(V)\subset
 M_{\lamo}(Y_m,J_m(\vartheta),\chi_\vartheta)$ and $\Theta_\vartheta\circ s=R(k_s)\circ\Theta_\vartheta$ on $V$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Induction on $j$. For $j=0$ the block structure is a single block, $\bar k_w=s_w$ at the chosen places and $k\in K_0$, so $y(\cdot\,k)=s\cdot y$ by the
definition of the action of $\GG$ on forms of level $\Kpr$ (\cref{p3:def:G}); the empty product is $1$.

Let $j<m$ and $k\in K_0(Y_{j+1})$ as in (a). At each $w\in\Pl$ write $\bar k_w=\bigl(\begin{smallmatrix}A_w&B_w\\0&D_w\end{smallmatrix}\bigr)$ with
$A_w\in\GL_{n}(\mathbb F_w)$, $D_w=\bar k_w^{(j+1)}\in\GL_t(\mathbb F_w)$, $n=r+jt$. Then $A_w$ is block upper triangular for $(r,t,\dots,t)$ ($j$ blocks of
size $t$), its first block is $s_w$ at the chosen places, and its diagonal blocks are $\bar k_w^{(1)},\dots,\bar k_w^{(j)}$. By
\cref{p3:lem:levelplaces}(c) choose $\tilde k\in K_0(Y_j)$ with $\bar{\tilde k}_w=A_w$ for all $w\in\Pl$. Then $\bar k_w\mathrm{incl}=\binom{A_w}0=\mathrm{incl} A_w$, so
\cref{p3:prop:Theta1}(d) applies to the pair $(\tilde k,k)$ and gives
\[
\begin{aligned}
L_{j+1}y(\,\cdot\,k)=\lift_{j+1}(L_jy)(\,\cdot\,k)&=\prod_{w\in\Pl}\frac{\psi_{j+1,w}(\det\bar k_w)}{\psi_{j+1,w}(\det A_w)}\,\lift_{j+1}\bigl(L_jy(\,\cdot\,\tilde k)\bigr)\\
&=\prod_{w\in\Pl}\psi_{j+1,w}(\det D_w)\,\lift_{j+1}\bigl(L_jy(\,\cdot\,\tilde k)\bigr).
\end{aligned}
\]
By the induction hypothesis for $\tilde k$, $L_jy(\cdot\,\tilde k)=\prod_{w}\prod_{l\le j}\psi_{l,w}(\det\bar k^{(l)}_w)\,L_j(s\cdot y)$. Insert this and use
linearity of $\lift_{j+1}$.

(b) Let $k\in J_m(\vartheta)$. Its reductions are block upper triangular at every $w\in\Pl$ (at the chosen places they are $1$) with first block $1$ at the
chosen places. By (a) with $j=m$ and $s=1$, $L_my(\cdot\,k)=\chi_\vartheta(k)L_my$. The map $\flat$ commutes with right translation by $G_f$
(\cref{p3:lem:defalg}), so $\Theta_\vartheta y(\cdot\,k)=\chi_\vartheta(k)\Theta_\vartheta y$; left $\Gamma$-equivariance is part of \cref{p3:lem:defalg}.

(c) The reductions of $k_s$ are block upper triangular, with first block $s_w$ at the chosen places and all other diagonal blocks equal to $1$; so all
character values in (a) are $1$ and $L_my(\cdot\,k_s)=L_m(s\cdot y)$. Apply $\flat$. Since $V$ is $\GG$-stable (\cref{p3:lem:e0}), the last assertion
follows from (b) and (c).
\end{proof}

\begin{remark}\label{p3:rem:Theta2choice}
In (c), $\Theta_\vartheta y(\cdot\,k_s)$ does not depend on the choice of $k_s$: two choices differ by an element of $J_m(\vartheta)$ whose reductions are
$1$ at the chosen places and at $Q$, on which $\chi_\vartheta=1$. For $\vartheta=1$ (so $Q=\emptyset$), $J_m(1)=\Kpr$, $\chi_1=1$, and $\Theta_1$ is
$\GG$-equivariant for the action of $\GG\subset\GL_{r+mt}$ on the first block.
\end{remark}

\begin{remark}[What is not proved here]\label{p3:rem:notproved}
The injectivity of $\Theta_\vartheta$ on $V$ for every $\vartheta\in\Twm$, and the formulas for the Petersson norms of $\Theta_\vartheta$ (Rallis-type
formulas for the chain, whose determinant is the cost measured in Theorem~C), are proved in Part~VI. Nothing in Part~III depends on them; Parts~II, IV and
V use only \cref{p3:prop:Theta1,p3:prop:Theta2} and the definitions of this section.
\end{remark}

\subsection{Theta lifts for an arbitrary pair with large-gap parameters}\label{p3:subsec:thetagen}

The chain $Y_0\to\dots\to Y_m$ is not the only theta pair of \TheDocument{}: Part~VI uses lifts along the edges of two grids of spaces, single lifts
$W_j\to\mathcal V_j$ and lifts $\U(1)\to\U(2z)$, with other parameters, other finite data and moduli with exponents. This subsection states once what
the proofs of \cref{p3:prop:Theta1,p3:prop:Theta2} give in general, and isolates the archimedean inputs. Throughout, $V$, $V'$ are spaces
(\cref{p3:def:space}) of ranks $n,n'\le2n_m$, $a,b$ automorphic characters of $\U(1)$ with weights $\mathrm w_a,\mathrm w_b$,
$\Wrep=\Wrep_{a,b}$, and $\lambda$, $\lambda'$ Harish-Chandra parameters for the signs of $V$, $V'$ with gap at least $500N^3+nn'$, $N=\max(n,n')$
(\cref{p3:def:gap}); $e=e_\lambda$, $e'=e_{\lambda'}$, $\check e(x)=e(x^{-1})$.

\begin{proposition}[\NumberTag{AUT}\enspace Lifts preserve types]\label{p3:prop:thetagen}
Assume, at every $\tau\in\Phi$:
\begin{itemize}
\item[(Corr$_\tau$)] there is a non-zero polynomial Fock vector $P_\tau$ for the local Weil representation $\Wrep_\tau$ of (W4) with
 $\Wrep_\tau(1,e'_\tau)\Wrep_\tau(\check e_\tau,1)P_\tau=\Wrep_\tau(\check e_\tau,1)P_\tau$.
\end{itemize}
Put $P=\bigotimes_\tau P_\tau$. Let $\phi_f\in\cS_f(W)$, $\phi=P\phi^0_\infty\otimes\phi_f$, and let $K'\subset G'_f$ be open with $\Wrep(1,k')\phi=\phi$ for
$k'\in K'$. Then for every open $K\subset G_f$ and $F\in\cA_\lambda(V,K)$ the lift $\lift_\phi F$ converges absolutely and is a form of type $e'$ and level
$K'$ on $V'$. Applied to the pair $(V',V)$ (the same data read on $\Hom(V,V')$, parameters $-\lambda'$, $-\lambda$; note $\overline{e_\lambda}=e_{-\lambda}$,
\cref{p3:prop:dsanalytic}(e)), the same statement says that the transposed lift maps forms of the conjugate type $\overline{e'}$ to forms of the conjugate
type $\overline e$, provided (Corr$_\tau$) holds for that pair.
\end{proposition}

\begin{proof}
This is the proof of \cref{p3:prop:Theta1}(a),(c) word for word: convergence by \cref{p3:lem:liftconv} and \cref{p3:prop:cuspidal}; the moments of
order $nn'$ of $e$ and $e'$ by \cref{p3:prop:dsfacts}(d) and the gap hypothesis; the unfolding $\lift_\phi F=\lift_{\Wrep(\check e,1)\phi}F$; then
(Corr$_\tau$) at every $\tau$ in place of \cref{p3:prop:localtheta}(b), and \cref{p3:lem:convform}. The level statement is \cref{p3:lem:liftconv}.
Nothing in that proof used the shape of the chain, the finite datum or the characters beyond these hypotheses.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Local correspondence for a block insertion]\label{p3:lem:localthetagen}
Let $\tau\in\Phi$, let $V$, $V'$ have ranks $n<n'$, $t'=n'-n$, and let $\mathrm w_a=\mathrm w_a(\tau)$ and $\mathrm w_b=\mathrm w_b(\tau)$ be the
weights at $\tau$ of the characters $a$ (on $\det$ of $\U(V')$) and $b$ (on $\det$ of $\U(V)$) of $\Wrep=\Wrep_{a,b}$ (\cref{p3:def:weilrep}(b)); no
relation between $\mathrm w_a$ and $\mathrm w_b$ is assumed. For the coordinates $r$ of $V'$ and $c$ of $V$ at $\tau$ (signs $\varepsilon'_r$, $\varepsilon_c$) put
\[
\xi'_r=\lambda'_{\tau,r}-\mathrm w_a+\tfrac n2,\qquad \xi_c=\lambda_{\tau,c}-\mathrm w_b+\tfrac{n'}2,\qquad [t']=\bigl(\tfrac{t'-1}2,\tfrac{t'-3}2,\dots,\tfrac{1-t'}2\bigr).
\]
Suppose:
\begin{enumerate}[label=(M\arabic*)]
\item\label{p3:lgen:M1} $\lambda_\tau$ and $\lambda'_\tau$ have gap at least $500(n+n')^3$ for the signs of $V$, resp.\ $V'$, at $\tau$;
\item\label{p3:lgen:M2} as multisets, $\{\xi'_r\}_r=\{\xi_c\}_c\sqcup[t']$;
\item\label{p3:lgen:M3} if $\xi'_r=\xi_c$, then $\xi_c\ne0$ and $\varepsilon'_r\varepsilon_c$ is the sign of $\xi_c$ (an entry $\xi_c>0$ keeps its sign in $V'$, an
 entry $\xi_c<0$ changes it).
\end{enumerate}
(Then no $\xi_c$ lies in $[t']$; the $t'$ new entries all carry one sign, by the gap.) Then a joint harmonic $P_\tau$
for $(\lambda_\tau,\lambda'_\tau)$ (\cref{p3:def:jointharmonic}) exists and is unique up to a scalar, and:
\begin{enumerate}[label=(\roman*)]
\item (Corr$_\tau$) holds with this $P_\tau$: $\Wrep_\tau(1,e'_\tau)\Wrep_\tau(\check e_\tau,1)P_\tau=\Wrep_\tau(\check e_\tau,1)P_\tau$;
\item (Corr$_\tau$) holds for the pair $(V',V)$ (the same Weil representation, groups exchanged) with parameters $(-\lambda'_\tau,-\lambda_\tau)$ and
 the same $P_\tau$: $\Wrep_\tau(e_{-\lambda_\tau},1)\Wrep_\tau(1,e_{\lambda'_\tau})P_\tau=\Wrep_\tau(1,e_{\lambda'_\tau})P_\tau$;
\item $\langle P_\tau,\Wrep_\tau(\check e_\tau,1)P_\tau\rangle>0$ and $\langle P_\tau,\Wrep_\tau(1,e_{\lambda'_\tau})P_\tau\rangle>0$;
\item (\emph{smoothing}) for every polynomial Fock vector $Q$ at $\tau$ there is a continuous compactly supported function $\alpha_Q$ on $G'_\tau$ with
 $\Wrep_\tau(\check e_\tau,1)Q=\Wrep_\tau(1,\alpha_Q)\Wrep_\tau(\check e_\tau,1)P_\tau$; and the same for the pair $(V',V)$ as in (ii).
\end{enumerate}
\end{lemma}

\emph{Special case: one character.} If $a=\nu\upsilon^{\lfloor n/2\rfloor}$ and $b=\nu\upsilon^{\lfloor n'/2\rfloor}$ for one automorphic character $\nu$ of weight
$-\mu$ at $\tau$ (the rule of \cref{p3:def:weilrep}(c)), then $\mathrm w_a=\lfloor\frac n2\rfloor-\mu$, $\mathrm w_b=\lfloor\frac{n'}2\rfloor-\mu$, so
$\xi'=\lambda'_\tau+\mu+\frac{n\bmod2}2$, $\xi=\lambda_\tau+\mu+\frac{n'\bmod2}2$, and \ref{p3:lgen:M2} reads
$\lambda'_\tau+\mu+\tfrac{n\bmod2}2=\bigl(\lambda_\tau+\mu+\tfrac{n'\bmod2}2\bigr)\sqcup[t']$. This is the form used along the chain (\cref{p3:gf:chainM}).
For other pairs (for instance characters $a$, $b$ that are not of the form of \cref{p3:def:weilrep}(c)) the two weights enter separately.

\begin{proof}
\emph{Hypotheses.} With $\xi'$, $\xi$ as in the statement, the hypotheses are (M1)--(M3) of the proof of \cref{p3:prop:localtheta} (\S2 there),
which is written for arbitrary integer weights $\mathrm w_a$, $\mathrm w_b$. A joint harmonic exists and is unique up to a scalar by
\cref{p3:gf:jhexist,p3:gf:jhunique}.

(i), (ii), (iii) are \cref{p3:gf:corr}(i), (ii), (iii) (see the proof of \cref{p3:prop:localtheta}), which assume only (M). For (ii) note that
(Corr$_\tau$) for the pair $(V',V)$ with parameters $(-\lambda'_\tau,-\lambda_\tau)$ reads
$\Wrep_\tau(e_{-\lambda},1)\Wrep_\tau(1,\check e_{-\lambda'})P_\tau=\Wrep_\tau(1,\check e_{-\lambda'})P_\tau$. The source of that pair is $V'$, with
type kernel $e_{-\lambda'}$; the target is $V$, with type kernel $e_{-\lambda}$. This is \cref{p3:gf:corr}(ii).

\emph{(iv).} The smoothing statement is the second ingredient of the formalisation's notion of an edge. It replaces the uniqueness part
of Howe duality.

\emph{Proof of (iv): reduction to three statements, proved afterwards.} Fix $\tau$ and drop it; $\Pi=\Wrep(\check e_\lambda,1)$, $P$ the joint harmonic, $\mathrm{Pol}$ the polynomial Fock vectors
(\cref{p3:gf:fockinputs}; they are $C^\infty$ vectors of $\Wrep$, Step~3 of its proof), $d\Wrep$, $d\Wrep'$ the complexified derived actions of
\cref{p3:gf:fockinputs}(F1), and $\Wrep(1,\alpha)=\int_{G'}\alpha(h)\Wrep(1,h)\,dh$. For the source group write $\mu=-\lambda$ and $\Lambda^-=\Lambda(-\lambda)=-\Lambda(\lambda)$; by
(J1), $P$ is $K$-highest of weight $\Lambda^-$ for $\mu$. We use:
\begin{enumerate}
\item[(S0)] (\emph{bump}) there is $\alpha_0\in C^\infty_c(G')$ with $\Wrep(1,\alpha_0)\Pi P=\Pi P$;
\item[(K)] (\emph{what $\Pi$ kills}) for every $Q\in\mathrm{Pol}$: (a) $\Pi\,d\Wrep(E_{ba})Q=0$ if $a\ne b$, $\varepsilon_a=\varepsilon_b$ and $\mu_b<\mu_a$; (b)
 $\Pi\bigl(d\Wrep(E_{aa})Q-\Lambda^-_aQ\bigr)=0$; (c) $\Pi\,d\Wrep(Y)Q=0$ for all $Y\in\mathfrak{gl}_n$ if $Q$ is $K$-highest for $\mu$ of a weight $\nu$ with $\nu-\Lambda^-$
 outside the cone spanned by the positive roots of $\mu$;
\item[(H)] (\emph{Howe's argument}) a subspace $\mathcal G\subset\mathrm{Pol}$ that is stable under $d\Wrep'(\mathfrak{gl}_{n'})$, contains $P$, and contains all the vectors
 of (K)(a)--(c) is all of $\mathrm{Pol}$.
\end{enumerate}
Let $\mathcal G=\{Q\in\mathrm{Pol}:\Pi Q\in\Wrep(1,C^\infty_c(G'))\Pi P\}$, a subspace. By (S0), $P\in\mathcal G$. The vectors of (K) are mapped to $0=\Wrep(1,0)\Pi P$, so they lie in
$\mathcal G$. \emph{Stability.} $\Pi$ commutes with $\Wrep(1,h)$, and $Q\in\mathrm{Pol}$ is a $C^\infty$ vector, so $h\mapsto\Wrep(1,h)\Pi Q=\Pi\Wrep(1,h)Q$ is $C^\infty$ with
derivative $\Pi\,d\Wrep'(Y)Q$ along $Y\in\mathfrak g'$ ($\Pi$ is bounded). If $\Pi Q=\Wrep(1,\alpha)\Pi P$, then
$\Wrep(1,e^{tY})\Wrep(1,\alpha)=\Wrep(1,\alpha(e^{-tY}\cdot))$, and $t^{-1}(\alpha(e^{-tY}\cdot)-\alpha)\to-L_Y\alpha$ in $L^1(G')$, with $(L_Y\alpha)(h)=\partial_t\alpha(e^{tY}h)|_{t=0}\in
C^\infty_c(G')$; hence $\Pi\,d\Wrep'(Y)Q=\Wrep(1,-L_Y\alpha)\Pi P$, and by complex linearity $d\Wrep'(\mathfrak{gl}_{n'})\mathcal G\subset\mathcal G$. By (H), $\mathcal G=\mathrm{Pol}$:
for every $Q$ there is $\alpha_Q\in C^\infty_c(G')$ with $\Pi Q=\Wrep(1,\alpha_Q)\Pi P$, which is (iv). The second half of (iv), for the pair $(V',V)$ with parameters
$(-\lambda',-\lambda)$, is the same argument with the two groups exchanged ((S0), (K), (H) for that pair).

\emph{Proof of (S0).} Write $\lambda'$ for $\lambda'_\tau$, $\Lambda'=\Lambda(\lambda')$, $K'$ for the maximal compact subgroup of $G'$, $T'\subset K'$ for the
diagonal torus, and $\pi=\pi_{\lambda'}$, $v=v_{\Lambda'}$ (a unit vector) as in \cref{p3:prop:dsfacts}(a),(b). Put $p=\Pi P$. By (i),
$\Wrep(1,e_{\lambda'})p=p$; by \cref{p3:prop:dsfacts}(e) the operator $\Wrep(1,e_{\lambda'})$ is the orthogonal projection onto
$\mathcal F^{\lambda'}=\{\mathcal I(v):\mathcal I\in\Hom_{G'}(\pi,\mathcal F)\}$, so $p=\mathcal I(v)$ for a bounded intertwiner $\mathcal I$. For an integrable
function $\alpha$ on $G'$ we have $\Wrep(1,\alpha)\mathcal I=\mathcal I\pi(\alpha)$ (apply the bounded operator $\mathcal I$ under the Bochner integral). So it suffices to
find $\alpha_0\in C^\infty_c(G')$ with $\pi(\alpha_0)v=v$.

\emph{A projection onto $\C v$ given by a measure on $K'$.} Let $\tau=\tau_{\Lambda'}$, of dimension $D$ and character $\chi_\tau$, let $dk$, $dt$ be the Haar
probability measures of $K'$, $T'$, and $t^{\Lambda'}=\prod_rt_r^{\Lambda'_r}$ (the weights are integral). For every unitary representation $\sigma$ of $K'$,
$E_\tau=D\int_{K'}\overline{\chi_\tau(k)}\sigma(k)\,dk$ is the orthogonal projection onto the $\tau$-isotypic subspace and $E_{\Lambda'}=\int_{T'}\overline{t^{\Lambda'}}\sigma(t)\,dt$
is the orthogonal projection onto the vectors of $T'$-weight $\Lambda'$ (Schur orthogonality on $K'$ and on $T'$); they commute, as $E_\tau$ commutes with $\sigma(K')$.
For $\sigma=\pi|_{K'}$ the $\tau$-isotypic subspace is one copy of $\tau$ (\cref{p3:prop:dsfacts}(a), multiplicity one), and in $\tau$ the highest weight $\Lambda'$ has
multiplicity one (theorem of the highest weight). Hence $E=E_{\Lambda'}E_\tau$ is the orthogonal projection of $\pi$ onto $\C v$, and $E=\pi(m)$ for the finite measure
$m=(\overline{t^{\Lambda'}}dt)\ast(D\overline{\chi_\tau}\,dk)$ on $K'\subset G'$.

\emph{The bump.} Let $(\beta_j)_j$ be an approximate identity in $C^\infty_c(G')$: $\beta_j\ge0$, $\int\beta_j=1$, with supports shrinking to $\{1\}$. By strong
continuity, $\pi(\beta_j)v\to v$, so $c_j=\langle v,\pi(\beta_j)v\rangle\to1$; fix $j$ with $c_j\ne0$. The function $m\ast\beta_j$,
$(m\ast\beta_j)(g)=\int\beta_j(h^{-1}g)\,dm(h)$, is smooth (differentiate under the integral; the derivatives of $\beta_j$ are bounded) and has compact support
(in $K'\cdot\operatorname{supp}\beta_j$), and $\pi(m\ast\beta_j)=\pi(m)\pi(\beta_j)$ by Fubini. Put $\alpha_0=c_j^{-1}\,m\ast\beta_j\in C^\infty_c(G')$. Then
\[
\pi(\alpha_0)v=c_j^{-1}E\,\pi(\beta_j)v=c_j^{-1}\langle v,\pi(\beta_j)v\rangle v=v ,
\]
and therefore $\Wrep(1,\alpha_0)\Pi P=\mathcal I(\pi(\alpha_0)v)=\mathcal I(v)=\Pi P$.

For the pair $(V',V)$ the same argument applies with the groups exchanged: $p'=\Wrep(1,e_{\lambda'})P$ lies in $\mathcal F^{-\lambda}$ by (ii), and the bump is
built in $\pi_{-\lambda}$ around $v_{\Lambda(-\lambda)}$ on $G$.
\emph{Inherited:} \cref{p3:prop:dsfacts}(a),(e) (multiplicity one of the lowest $K$-type, the projection $\sigma(e_\mu)$), with the passage from
$\mathrm{SU}(p,q)$ to $\U(p,q)$ (\cref{p3:gf:sutou}, proved) behind them; (i) and (ii) of the lemma, i.e.\ \cref{p3:gf:corr}, hence (DS2) and
(DSc) of \cref{p3:prop:dsanalytic}(e) (\cref{p3:gf:sutou}(vii)).

\emph{Proof of (K).} We use the notation of the proof of \cref{p3:gf:corr}: $\Pi=\Wrep(\check e_\lambda,1)=\Wrep(e_{-\lambda},1)$ is the orthogonal
projection onto $\mathcal F^{-\lambda}=\{\mathcal I(v_{\Lambda^-}):\mathcal I\in\Hom_G(\pi_{\mu},\mathcal F)\}$, $\mu=-\lambda$, $\Lambda^-=\Lambda(\mu)$, where
$v_{\Lambda^-}\in\pi_\mu$ is the unit highest weight vector of the lowest $K$-type (\cref{p3:prop:dsfacts}(b),(e)). Recall three facts.
(1) $v_{\Lambda^-}$ is a smooth vector of $\pi_\mu$ ((DS1) of \cref{p3:gf:dsinputs}), $K$-highest of weight $\Lambda^-$ for $\mu$: $d\pi_\mu(E_{aa})v_{\Lambda^-}=\Lambda^-_av_{\Lambda^-}$, and
$d\pi_\mu(E_{ab})v_{\Lambda^-}=0$ if $\varepsilon_a=\varepsilon_b$ and $\mu_a>\mu_b$ ($E_{ab}$ is then a root vector of a positive compact root for the positive system of $\mu$,
and $v_{\Lambda^-}$ is a highest weight vector of $\tau_{\Lambda^-}$ for that system, \cref{p3:prop:dsfacts}(a),(b)).
(2) A bounded intertwiner between unitary representations maps smooth vectors to smooth vectors and commutes with the complexified derived actions
(apply it to the difference quotients); the adjoint of a bounded intertwiner is a bounded intertwiner.
(3) For smooth vectors $u,u'$ of $\mathcal F$ and $a,b\in C$: $\langle u,d\Wrep(E_{ab})u'\rangle=\varepsilon_a\varepsilon_b\langle d\Wrep(E_{ba})u,u'\rangle$ (Step~A of the
proof of \cref{p3:gf:corr}). The elements of $\mathrm{Pol}$ are smooth vectors and $d\Wrep(\mathfrak{gl}_n)\mathrm{Pol}\subset\mathrm{Pol}$ (\cref{p3:gf:fockinputs}(F1)).

Since $\Pi$ is self-adjoint with range $\mathcal F^{-\lambda}$, a vector $y$ satisfies $\Pi y=0$ if and only if $\langle w,y\rangle=0$ for every $w=\mathcal I(v_{\Lambda^-})$.
Fix such $w$. By (1) and (2), $w$ is smooth, $d\Wrep(E_{aa})w=\Lambda^-_aw$, and $d\Wrep(E_{ab})w=0$ if $\varepsilon_a=\varepsilon_b$, $\mu_a>\mu_b$.

(a) Let $\varepsilon_a=\varepsilon_b$, $\mu_b<\mu_a$, $Q\in\mathrm{Pol}$. By (3), $\langle w,d\Wrep(E_{ba})Q\rangle=\langle d\Wrep(E_{ab})w,Q\rangle=0$. So $\Pi\,d\Wrep(E_{ba})Q=0$.

(b) By (3) with $a=b$, and as $\Lambda^-_a$ is real, $\langle w,d\Wrep(E_{aa})Q-\Lambda^-_aQ\rangle=\langle d\Wrep(E_{aa})w-\Lambda^-_aw,Q\rangle=0$.

(c) Let $Q\in\mathrm{Pol}$ be $K$-highest for $\mu$ of weight $\nu$, with $\nu-\Lambda^-$ outside the cone $\mathcal K_\mu$ spanned (with real coefficients $\ge0$) by the
positive roots $e_a-e_b$ ($\mu_a>\mu_b$) of $\mu$, and let $Y\in\mathfrak{gl}_n$. Write $w=\mathcal I(v_{\Lambda^-})$. The adjoint $\mathcal I^*\colon\mathcal F\to\pi_\mu$ is a bounded
intertwiner, so by (2) $x=\mathcal I^*Q$ is a smooth vector of $\pi_\mu$ with $d\pi_\mu(E_{aa})x=\nu_ax$, and $d\pi_\mu(E_{ab})x=0$ whenever $\varepsilon_a=\varepsilon_b$ and
$\mu_a>\mu_b$: $x$ is $K$-highest of weight $\nu$ for $\mu$. By \cref{p3:gf:blattner} below, $x=0$. Hence, by (2) again,
\[
\langle w,d\Wrep(Y)Q\rangle=\langle v_{\Lambda^-},\mathcal I^*d\Wrep(Y)Q\rangle=\langle v_{\Lambda^-},d\pi_\mu(Y)\,x\rangle=0 ,
\]
and $\Pi\,d\Wrep(Y)Q=0$. (In fact $\Pi$ kills $\Wrep(g,1)Q$ for every $g$, by the same argument.)

For the pair $(V',V)$, (K) is the same statement for $\Pi'=\Wrep(1,e_{\lambda'})$, the parameter $\lambda'$ of $G'$, the weight $\Lambda'$ and $d\Wrep'$; the proof is
the same, with $\mathcal F^{\lambda'}$ and (3) for $d\Wrep'$ (the same computation).

\begin{lemma}[\AnalysisTag{REP}\enspace $K$-highest vectors in a discrete series]\label{p3:gf:blattner}
Let $\mu$ be a Harish-Chandra parameter for signs $\delta\in\{\pm1\}^N$ with the large gap, $\pi_\mu$ as in \cref{p3:prop:dsfacts}, and let $x\in\pi_\mu$ be a non-zero
smooth vector which is $K$-highest of weight $\nu\in\Z^N$ for $\mu$. Then $\nu-\Lambda(\mu)=\sum_{\alpha}c_\alpha\alpha$ with $c_\alpha\ge0$, the sum over the positive
roots $\alpha=e_a-e_b$ ($\mu_a>\mu_b$) of $\mu$.
\end{lemma}

\begin{proof}
\emph{A $K$-type of highest weight $\nu$.} As in the first paragraph of the proof of \cref{p3:gf:dspos}, the isotypic projections $E_\varrho$ of $\pi_\mu$ under
$K=\U(\delta)\cap\U(N)$ commute with the derived action of $\mathfrak k_\C$ on $K$-smooth vectors, so each $E_\varrho x$ has weight $\nu$ and is killed by the
compact raising operators $E_{ab}$ ($\delta_a=\delta_b$, $\mu_a>\mu_b$); some $E_\varrho x$ is non-zero, and then $\varrho$ has highest weight $\nu$ for the compact positive
system $\Phi^c\cap\Psi$, $\Psi=\{\alpha:(\alpha,\mu)>0\}$. So the $K$-type $\varrho_\nu$ of highest weight $\nu$ occurs in $\pi_\mu$. The centre $Z\cong\U(1)$ of $\U(\delta)$
acts on $\pi_\mu$ by $z\mapsto z^{\sum_i\mu_i}$ and on $\varrho_\nu$ by $z\mapsto z^{\sum_i\nu_i}$; hence $\sum_i\nu_i=\sum_i\mu_i=\sum_i\Lambda(\mu)_i$
(\eqref{p3:gf:eq:Lambda}), and $\nu-\Lambda(\mu)$ lies in the span of the roots. (For $N=1$ this paragraph already ends the proof: there are no roots, and the central character
alone gives $\nu=\mu=\Lambda(\mu)$. So we may assume $N\ge2$ below.)

\emph{Blattner's formula.} Restrict to $G_1=\mathrm{SU}(\delta)$, a connected semisimple matrix group with compact Cartan subgroup $H$ (the diagonal of
determinant one), and $K_1=K\cap G_1$. Since $K=K_1Z$, $\varrho_\nu$ restricts irreducibly to $K_1$, with highest weight the restriction of $\nu$; and $\pi_\mu$ restricts
to the discrete series of $G_1$ with parameter the trace-zero part of $\mu$, which defines the same $\Psi$ (\cref{p3:gf:sutou}(ii)--(iv)). By
\cite[Thm.~(1.3), p.~130]{HechtSchmid1975}, the multiplicity of $\varrho_\nu|_{K_1}$ in $\pi_\mu|_{G_1}$ is $\sum_{w\in W_K}\varepsilon(w)\,Q\bigl(w(\nu+\rho_c)-\mu-\rho_n\bigr)$, where
$\rho_c$, $\rho_n$ are half the sums of the compact, resp.\ noncompact, roots in $\Psi$ and $Q(\beta)$ is the number of ways of writing $\beta$ as a sum of
positive noncompact roots. As the multiplicity is non-zero, some term is non-zero: $w(\nu+\rho_c)-\mu-\rho_n$ is a sum of positive noncompact roots, for
some $w\in W_K$. Since $\Lambda(\mu)=\mu+\rho_n-\rho_c$,
\[
\nu-\Lambda(\mu)=\bigl((\nu+\rho_c)-w(\nu+\rho_c)\bigr)+\bigl(w(\nu+\rho_c)-\mu-\rho_n\bigr).
\]
The second bracket is a sum of positive roots. For the first: $y=\nu+\rho_c$ is dominant for $\Phi^c\cap\Psi$, and for dominant $y$ and $w\in W_K$ the weight $y-wy$
is a combination with coefficients $\ge0$ of positive compact roots. (Induction on the length: if $w=s_\alpha w'$ with $\alpha$ simple compact and
$\ell(w)=\ell(w')+1$, then $w'^{-1}\alpha$ is positive, so $(w'y,\alpha)=(y,w'^{-1}\alpha)\ge0$, and
$y-wy=(y-w'y)+2\frac{(w'y,\alpha)}{(\alpha,\alpha)}\alpha$.) The identity holds on the trace-zero part, and both sides have coordinate sum $0$; so it holds in
$\Z^N$.
\end{proof}

\emph{Source and changes for \cref{p3:gf:blattner}.} The source proves Blattner's formula for a connected semisimple group with a faithful finite-dimensional
representation and a compact Cartan subgroup \cite[Thm.~(1.3), p.~130]{HechtSchmid1975} (source opened; the same theorem is used for the
multiplicity one of the lowest $K$-type). Changed here: applied to $\mathrm{SU}(\delta)$ and transferred to $\U(\delta)$ through the centre (\cref{p3:gf:sutou}), and turned
into the cone statement by the two lines above. \emph{Proved in:} this lemma. The formalisation proves the vanishing $\Pi\,\Wrep(g,1)Q=0$ for such $Q$ by an
averaging argument over $K$ against minors, without Blattner's formula.

\emph{Inherited in (K):} \cref{p3:prop:dsfacts}(a),(b),(e) and (DS1) (with \cref{p3:gf:sutou}, proved); the identity $\check e_\lambda=e_{-\lambda}$, i.e.\ \cref{p3:prop:dsanalytic}(e)
and its item (DSc) (\cref{p3:gf:sutou}(vii)); (F1) of \cref{p3:gf:fockinputs} (proved). Not used: (DS2), the
moments of \cref{p3:prop:dsfacts}(d) beyond the convergence of $\Pi$.

\emph{Proof of (H).} Write $\mathrm{Pol}_d$ for the homogeneous polynomials of degree $d$ and $\mathrm{Pol}_{\le j}=\bigoplus_{d\le j}\mathrm{Pol}_d$. We use the
following facts.
\begin{enumerate}
\item[(P1)] On $\mathrm{Pol}$ the inner product of $\mathcal F$ is the Fischer product (\cref{p3:gf:fockinputs}(F1)); homogeneous components of different degrees are
 orthogonal; $\partial_{rc}$ and multiplication by $x_{rc}$ are adjoint (\eqref{p3:gf:eq:adjoint}). For $a,b\in C$ and $a',b'\in R$, the adjoints are
 $d\Wrep(E_{ab})^\dagger=\varepsilon_a\varepsilon_b\,d\Wrep(E_{ba})$ and $d\Wrep'(E_{a'b'})^\dagger=\varepsilon'_{a'}\varepsilon'_{b'}\,d\Wrep'(E_{b'a'})$ (fact (3) in the
 proof of (K), and its analogue for $G'$).
\item[(P2)] $d\Wrep$ and $d\Wrep'$ are representations of the Lie algebras $\mathfrak{gl}_n$, $\mathfrak{gl}_{n'}$ on $\mathrm{Pol}$, and they commute with each other (a
 direct computation from (F1), using only $[B_i,A_j]=\delta_{ij}$; it is the infinitesimal form of the commutation of the two actions).
\item[(P3)] If $\varepsilon_a=\varepsilon_b$, $d\Wrep(E_{ab})$ preserves every $\mathrm{Pol}_d$, and so does $d\Wrep'(E_{ab})$ if $\varepsilon'_a=\varepsilon'_b$
 (\cref{p3:gf:sides}(b)); the diagonal operators act on each monomial by an integer. If $\varepsilon_a\ne\varepsilon_b$, then
 $d\Wrep(E_{ab})=-M_{ab}+\Delta_{ab}$, and if $\varepsilon'_a\ne\varepsilon'_b$, then $d\Wrep'(E_{ab})=M'_{ab}-\Delta'_{ab}$, with the Laplacians
 \eqref{p3:gf:eq:laplacians} and the multiplications $M_{ab}=\sum_{r:\eta_{rb}=1}x_{ra}x_{rb}$, $M'_{ab}=\sum_{c:\eta_{ac}=1}x_{ac}x_{bc}$ (see after
 \eqref{p3:gf:eq:laplacians}). By (P1) the adjoint of $\Delta_{ab}$ is multiplication by $\sum_{r:\eta_{ra}=1}x_{ra}x_{rb}=M_{ba}$, and that of $\Delta'_{ab}$ is
 multiplication by $\sum_{c:\eta_{ac}=-1}x_{ac}x_{bc}=M'_{ba}$ (as $\eta_{ra}=-\eta_{rb}$, resp.\ $\eta_{ac}=-\eta_{bc}$). Hence
 \[
 \Delta_{ab}^\dagger=-d\Wrep(E_{ba})+\Delta_{ba},\qquad \Delta'^\dagger_{ab}=d\Wrep'(E_{ba})+\Delta'_{ba}.
 \]
\end{enumerate}
We show $\mathrm{Pol}_{\le j}\subset\mathcal G$ by induction on $j\ge-1$ (for $j=-1$ there is nothing to show). Let $j\ge0$ and $\mathrm{Pol}_{\le j-1}\subset\mathcal G$, and let
$\mathcal N$ be the orthogonal complement of $\mathcal G\cap\mathrm{Pol}_{\le j}$ in the finite-dimensional space $\mathrm{Pol}_{\le j}$. We must show $\mathcal N=0$. Suppose
not. Since $\mathcal N\perp\mathrm{Pol}_{\le j-1}$, $\mathcal N\subset\mathrm{Pol}_j$. We use two transfer rules, for an operator $T$ on $\mathrm{Pol}$ such that $T$ and
$T^\dagger$ map $\mathrm{Pol}_{\le j}$ into itself (in all uses below $T$ preserves degrees):
(T$_1$) if $T(\mathrm{Pol}_{\le j})\subset\mathcal G$, then $T^\dagger\mathcal N=0$; (T$_2$) if $T(\mathcal G\cap\mathrm{Pol}_{\le j})\subset\mathcal G\cap\mathrm{Pol}_{\le j}$, then
$T^\dagger\mathcal N\subset\mathcal N$. Indeed, for $Q\in\mathcal N$ and $F\in\mathrm{Pol}_{\le j}$ (resp.\ $F\in\mathcal G\cap\mathrm{Pol}_{\le j}$),
$\langle F,T^\dagger Q\rangle=\langle TF,Q\rangle=0$, and $T^\dagger Q\in\mathrm{Pol}_{\le j}$.

\emph{Step 1: every $Q\in\mathcal N$ is $K$-highest of weight $\Lambda^-=-\Lambda$ for $\mu=-\lambda$.} For $c\in C$, $T=d\Wrep(E_{cc})-\Lambda^-_c$ is self-adjoint, preserves
degrees, and maps $\mathrm{Pol}$ into $\mathcal G$ by (K)(b); by (T$_1$), $d\Wrep(E_{cc})Q=\Lambda^-_cQ$. For $\varepsilon_a=\varepsilon_b$, $\mu_b<\mu_a$, $T=d\Wrep(E_{ba})$
maps $\mathrm{Pol}$ into $\mathcal G$ by (K)(a), and $T^\dagger=d\Wrep(E_{ab})$ preserves degrees; by (T$_1$), $d\Wrep(E_{ab})Q=0$. In particular $\mathcal G$ is stable
under each $d\Wrep(E_{cc})$ (as $d\Wrep(E_{cc})F=(d\Wrep(E_{cc})F-\Lambda^-_cF)+\Lambda^-_cF$).

\emph{Step 2: a $K'$-highest vector in $\mathcal N$.} For $a,b\in R$ with $\varepsilon'_a=\varepsilon'_b$, $T=d\Wrep'(E_{ba})$ preserves degrees and $\mathcal G$, and
$T^\dagger=d\Wrep'(E_{ab})$; by (T$_2$), $\mathcal N$ is stable under all these operators, in particular under the commuting self-adjoint operators $d\Wrep'(E_{rr})$
(diagonal on monomials, (P3)). So $\mathcal N$ is the orthogonal sum of its joint eigenspaces $\mathcal N_{\nu'}$, $\nu'\in\Z^R$. Choose $\nu'$ with $\mathcal N_{\nu'}\ne0$ and
$\sum_r\lambda'_r\nu'_r$ maximal, and $Q\in\mathcal N_{\nu'}\smallsetminus\{0\}$. If $\varepsilon'_a=\varepsilon'_b$ and $\lambda'_a>\lambda'_b$, then
$d\Wrep'(E_{ab})Q\in\mathcal N$ has weight $\nu'+e_a-e_b$ by (P2), and $\sum_r\lambda'_r(\nu'+e_a-e_b)_r>\sum_r\lambda'_r\nu'_r$; so $d\Wrep'(E_{ab})Q=0$. Thus $Q$ is
$K'$-highest of weight $\nu'$ for $\lambda'$, and $Q\in\mathrm{Pol}_j$ is $K$-highest of weight $\Lambda^-$ for $\mu$ (Step~1).

\emph{Step 3: $\Delta'_{ab}Q=0$ for $\varepsilon'_a\ne\varepsilon'_b$.} $\Delta'_{ab}Q\in\mathrm{Pol}_{j-2}\subset\mathcal G$, so $d\Wrep'(E_{ba})\Delta'_{ab}Q\in\mathcal G\cap\mathrm{Pol}_{\le j}$
is orthogonal to $Q$, and $\Delta'_{ba}\Delta'_{ab}Q\in\mathrm{Pol}_{j-4}$ is orthogonal to $Q\in\mathrm{Pol}_j$. By (P3),
$\|\Delta'_{ab}Q\|^2=\langle\Delta'^\dagger_{ab}\Delta'_{ab}Q,Q\rangle=\langle d\Wrep'(E_{ba})\Delta'_{ab}Q,Q\rangle+\langle\Delta'_{ba}\Delta'_{ab}Q,Q\rangle=0$.

\emph{Step 4: the columns of $Q$.} Let $s_c=\operatorname{sgn}\xi_c$ and $k_c\ge0$ be as in \cref{p3:gf:match}. By Steps 1 and 3 and \cref{p3:gf:sides}(c), $Q$ satisfies
the hypotheses of \cref{p3:gf:polvanish} on the source side ($F_{ab}=d\Wrep(E_{ab})$, $\mu=-\lambda$, $\Delta^\vee=\Delta'$). Apply its part (c) with $a=c$,
$\nu=\Lambda^-_c=-\Lambda_c$ and $\theta=-s_c$: by \cref{p3:gf:match}(c), $k=\theta(-\Lambda_c-v_c)=-s_c\cdot(-s_ck_c)=k_c\ge0$. Hence $\partial_{rc}Q=0$ for every $r$ with
$\zeta_{cr}=s_c$, i.e.\ (as $\zeta_{cr}=-\eta_{rc}$) with $\eta_{rc}=-s_c$: \emph{every variable of column $c$ occurring in $Q$ has the sign $s_c$.}

\emph{Step 5: $\Delta_{ab}Q=0$ for $\varepsilon_a\ne\varepsilon_b$.} In $\Delta_{ab}=\sum_{r:\eta_{ra}=1}\partial_{ra}\partial_{rb}$ every term has $\eta_{ra}=1$ and $\eta_{rb}=-1$. By
Step~4, $\Delta_{ab}Q=0$ unless $s_a=1$ and $s_b=-1$, i.e.\ $\xi_a>0>\xi_b$; then $\lambda_a-\lambda_b=\xi_a-\xi_b>0$, i.e.\ $\mu_a<\mu_b$. Suppose some $\Delta_{ab}Q\ne0$, and
choose such a pair $(a,b)$ with $\mu_a-\mu_b$ maximal. \emph{$\Delta_{ab}Q$ is $K$-highest of weight $\Lambda^-+e_a-e_b$ for $\mu$.} For $c,d\in C$ with $\varepsilon_c=\varepsilon_d$,
$d\Wrep(E_{cd})$ preserves degrees, and by (P2) and (P3) the degree-lowering part of $[d\Wrep(E_{cd}),d\Wrep(E_{ab})]=\delta_{da}d\Wrep(E_{cb})-\delta_{bc}d\Wrep(E_{ad})$ gives
$[d\Wrep(E_{cd}),\Delta_{ab}]=\delta_{da}\Delta_{cb}-\delta_{bc}\Delta_{ad}$ (if $d=a$ then $\varepsilon_c\ne\varepsilon_b$, if $c=b$ then $\varepsilon_a\ne\varepsilon_d$, so the right side
is defined). For $c=d$ this gives the weight. If $c\ne d$ and $\mu_c>\mu_d$, then $d\Wrep(E_{cd})Q=0$, so
$d\Wrep(E_{cd})\Delta_{ab}Q=\delta_{da}\Delta_{cb}Q-\delta_{bc}\Delta_{ad}Q$; if $d=a$, then $\mu_c-\mu_b>\mu_a-\mu_b$, and if $c=b$, then $\mu_a-\mu_d>\mu_a-\mu_b$; by the
maximality both terms vanish. \emph{Conclusion.} $\nu-\Lambda^-=e_a-e_b$ is not in the cone $\mathcal K_\mu$ of (K)(c): every element $\beta$ of $\mathcal K_\mu$ has
$\sum_i\mu_i\beta_i\ge0$, while $\mu_a-\mu_b<0$. By (K)(c), $d\Wrep(E_{ba})\Delta_{ab}Q\in\mathcal G$; it lies in $\mathrm{Pol}_{\le j}$ and is orthogonal to $Q$. With (P3),
$\|\Delta_{ab}Q\|^2=\langle\Delta_{ab}^\dagger\Delta_{ab}Q,Q\rangle=-\langle d\Wrep(E_{ba})\Delta_{ab}Q,Q\rangle+\langle\Delta_{ba}\Delta_{ab}Q,Q\rangle=0$, a contradiction.

\emph{Step 6: conclusion.} $Q\ne0$ satisfies (U1$^*$)--(U3) of \cref{p3:gf:jhunique2} below: (U1$^*$) by Step~1, (U2$^*$) by Step~2, (U3) by Steps 3 and 5. By that
lemma $Q\in\C P\subset\mathcal G$. So $Q\in\mathcal G\cap\mathrm{Pol}_{\le j}$ and $Q\perp\mathcal G\cap\mathrm{Pol}_{\le j}$, whence $Q=0$, a contradiction. Hence
$\mathrm{Pol}_{\le j}\subset\mathcal G$ for all $j$, i.e.\ $\mathcal G=\mathrm{Pol}$.

\emph{The pair $(V',V)$.} Here $\mathcal G$ is stable under $d\Wrep(\mathfrak{gl}_n)$ and contains $P$ and the vectors of (K) for $\Pi'=\Wrep(1,e_{\lambda'})$ (the
parameter $\lambda'$ of $G'$, weight $\Lambda'$, cone $\mathcal K_{\lambda'}$). The six steps go through with the two sides exchanged:
Step~1 gives the weight $\Lambda'$ and the raising condition for $\lambda'$; Step~2 gives $Q$ which is $K$-highest for $-\lambda$ (maximise $\sum_c(-\lambda_c)\nu_c$);
Step~3 gives $\Delta_{ab}Q=0$, now using the stability under $d\Wrep(E_{ba})$ and $\Delta_{ab}^\dagger=-d\Wrep(E_{ba})+\Delta_{ba}$. In Step~4, \cref{p3:gf:polvanish}(c)
on the target side with $\nu=\Lambda'_r$ gives: for $r=r_c$ and $\theta=s_c$, $k=s_c(\Lambda'_{r_c}-v'_{r_c})=k_c\ge0$ (\cref{p3:gf:match}(c)), so every variable of row
$r_c$ occurring in $Q$ has the sign $s_c$; for a block row $r\in R_0$, $k=0$ for both $\theta=\pm1$ (\cref{p3:gf:match}(b)), so no variable of row $r$ occurs in $Q$. In
Step~5, $\Delta'_{ab}=\sum_{c:\eta_{ac}=-1}\partial_{ac}\partial_{bc}$ can be non-zero on $Q$ only for $a=r_c$ with $s_c=-1$ and $b=r_d$ with $s_d=1$; then
$\lambda'_a-\lambda'_b=\xi_c-\xi_d<0$, so $e_a-e_b\notin\mathcal K_{\lambda'}$; the extremal choice ($\lambda'_a-\lambda'_b$ maximal) and the commutator
$[d\Wrep'(E_{ef}),\Delta'_{ab}]=\delta_{fa}\Delta'_{eb}-\delta_{be}\Delta'_{af}$ ($e,f\in R$, $\varepsilon'_e=\varepsilon'_f$) (the sign in $d\Wrep'(E_{ab})=M'_{ab}-\Delta'_{ab}$ cancels) make $\Delta'_{ab}Q$ $K'$-highest,
and $\|\Delta'_{ab}Q\|^2=\langle d\Wrep'(E_{ba})\Delta'_{ab}Q,Q\rangle+\langle\Delta'_{ba}\Delta'_{ab}Q,Q\rangle=0$ by (K)(c) for $\Pi'$. In Step~6, $Q$ satisfies (U1)--(U3) of
\cref{p3:gf:jhunique} itself ((U2): $K$-highest for $-\lambda$ means $d\Wrep(E_{ab})Q=0$ for $\varepsilon_a=\varepsilon_b$, $\lambda_a<\lambda_b$).

\emph{Inherited in (H):} (F1) (proved in \cref{p3:gf:fockinputs}); \cref{p3:gf:match,p3:gf:sides,p3:gf:polvanish,p3:gf:taylor,p3:gf:jhexist,p3:gf:jhunique} (proved); (H) itself uses only (F1) and
these polynomial lemmas; (K) and (S0) (proved above, with what they inherit) enter through the definition of $\mathcal G$ in the reduction. The source of the technique is Howe's proof of \cite[Prop.~3.4 and its proof, p.~544]{Howe1989} (attribution only; Howe
treats a compact member and uses $K\times K'$-irreducibility of the joint harmonics, which is not used here).

\begin{lemma}[\AnalysisTag{REP}\enspace Uniqueness with the weight on the source side]\label{p3:gf:jhunique2}
Let $(\lambda,\lambda')$ satisfy (M1)--(M3) and consider the conditions on $P\in\mathrm{Pol}$:
\begin{enumerate}[label=(U\arabic*$^*$)]
\item $P$ is $K$-highest of weight $-\Lambda$ for $-\lambda$, for the action of $G$ (this is (J1));
\item $d\Wrep'(E_{ab})P=0$ whenever $\varepsilon'_a=\varepsilon'_b$ and $\lambda'_b<\lambda'_a$ (the raising part of (J2), without the weight);
\end{enumerate}
and (U3) of \cref{p3:gf:jhunique}. Every $P\ne0$ satisfying them has $P(x^0)\ne0$, and any two non-zero solutions are proportional. Joint harmonics are solutions.
\end{lemma}

\begin{proof}
By \cref{p3:gf:sides}(c), (U3) and (U2$^*$), resp.\ (U1$^*$), the hypotheses of \cref{p3:gf:polvanish} hold on the target side and on the source side. Let $P\ne0$
satisfy the conditions and suppose $P(x^0)=0$. Take $i=(r,c)$ as in \cref{p3:gf:taylor} and put $s=\eta_{rc}$. Recall $\zeta_{cr}=-\eta_{rc}$, $y_{cr}=x_{rc}$ on the
source side, and that $x^0$ has its non-zero entries exactly at the places $(r_d,d)$, $d\in C$.

\emph{Case A: $s=-s_c$.} \Cref{p3:gf:polvanish}(c) on the source side with $a=c$, $\theta=-s_c$, $\nu=-\Lambda_c$ (by (U1$^*$)) has $k=k_c\ge0$ (as in Step~4 above),
so $\partial_{r'c}P=0$ whenever $\eta_{r'c}=s$; in particular $\partial_iP=0$, contrary to the choice of $i$.

\emph{Case B: $s=s_c$.}
\begin{itemize}
\item $r=r_c$. By the same application of \cref{p3:gf:polvanish}(c), $D^{-s_c}_{cc}P=\sum_{r':\eta_{r'c}=s_c}x_{r'c}\partial_{r'c}P=k_cP$. In this family only $r'=r_c$ has
 $x^0_{r'c}\ne0$, and that term differentiates in $i$; this contradicts the choice of $i$.
\item $r\ne r_c$. The rows $r$ and $r_c$ have the same sign: $\varepsilon'_r=s\varepsilon_c=s_c\varepsilon_c=\varepsilon'_{r_c}$. Note $s\xi'_{r_c}=s_c\xi_c=|\xi_c|$.
 (i) If $s\xi'_r<|\xi_c|$ (this holds for a block row, since $|\xi'_r|\le\frac{t'-1}2<|\xi_c|$, and for $r=r_d$ with $s\xi_d<s\xi_c$), then $s\lambda'_r<s\lambda'_{r_c}$, and
 \cref{p3:gf:polvanish}(b) on the target side with $a=r_c$, $b=r$, $\theta=s$ gives $D^s_{r_cr}P=\sum_{c':\eta_{rc'}=s}x_{r_cc'}\partial_{rc'}P=0$. Only $c'=c$ has
 $x^0_{r_cc'}\ne0$, and that term (present, as $\eta_{rc}=s$) differentiates in $i$. Contradiction, with eigenvalue $0$.
 (ii) Otherwise $r=r_d$ with $d\ne c$ and $s\xi_d>s\xi_c=|\xi_c|>0$; so $s_d=s$, and $\varepsilon'_{r_d}=s_d\varepsilon_d=s\varepsilon_d$ together with
 $\varepsilon'_{r_d}=s\varepsilon_c$ gives $\varepsilon_d=\varepsilon_c$. On the source side ($\mu=-\lambda$) with $\theta=-s$: $\theta\mu_c-\theta\mu_d=s(\lambda_c-\lambda_d)=s(\xi_c-\xi_d)<0$.
 \Cref{p3:gf:polvanish}(b) with $a=d$, $b=c$ gives $D^{-s}_{dc}P=\sum_{r':\eta_{r'c}=s}x_{r'd}\partial_{r'c}P=0$. Only $r'=r_d=r$ has $x^0_{r'd}\ne0$, and that term
 differentiates in $i$. Contradiction.
\end{itemize}
As the $\xi$'s are distinct, (i) and (ii) exhaust Case~B. Hence $P(x^0)\ne0$. Proportionality follows as in \cref{p3:gf:jhunique}, and a joint harmonic satisfies
(U1$^*$), (U2$^*$), (U3) by (J1)--(J3).
\end{proof}
  
\emph{From (iv) to the global smoothing.} Let $Q=\bigotimes_\tau Q_\tau$ be a product of polynomial Fock vectors, $\phi_f$ a finite datum, and $F$
a form of type $e_\lambda$ on $V$. Put $\alpha_Q(x')=\prod_\tau\alpha_{Q_\tau}(x'_\tau)$ on $G'_\infty$. The unfolding step in the proof of
\cref{p3:prop:Theta1}(c) uses only $F=F\ast e_\lambda$ and the moments of $e_\lambda$, so it gives
$\lift_{Q\phi^0_\infty\otimes\phi_f}F=\lift_{\Wrep(\check e_\lambda,1)Q\otimes\phi_f}F$. By (iv) at every $\tau$ this is
$\lift_{\Wrep(1,\alpha_Q)\Wrep(\check e_\lambda,1)P\otimes\phi_f}F$. Pull $\int\alpha_Q(x')\,\cdot\,dx'$ out of the lift (Fubini, as in that proof) and
use \cref{p3:lem:liftconv} and the unfolding once more: this equals
$\int_{G'_\infty}\alpha_Q(x')\,(\lift_{P\phi^0_\infty\otimes\phi_f}F)(hx')\,dx'$. This is Part~VI's (E2); by linearity it holds for every polynomial
Fock vector. (E3) follows in the same way from the second half of (iv).

\emph{The families of Part~VI.} The hypotheses are on the parameters and on the two weights $\mathrm w_a$, $\mathrm w_b$ only, and Part~VI checks them for its families
(grid edges with blocks of length $t\pm1$, single lifts $W_j\to\mathcal V_j$, lifts $\U(1)\to\U(2z)$). The gap (M1) is the
formalisation's: both parameters need gap $500(n+n')^3$, which is more than the gap $500N^3+nn'$ of \cref{p3:subsec:thetagen}. In the
formalisation the families of Part~VI are covered by one lemma, which proves the block rule for every edge of the two grids and for the
single lifts. For the chain \ThisDocument{} checks (M) in \cref{p3:gf:chainM}.
 \end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace Edge property]\label{p3:lem:edge}
Assume the hypotheses of \cref{p3:lem:localthetagen} at every $\tau\in\Phi$, let $P=\bigotimes_\tau P_\tau$ be a product of joint harmonics,
$\Phi=P\phi^0_\infty$, and $k(g)=\langle\Phi,\Wrep_\infty(g,1)\Phi\rangle$ for $g\in G_\infty$. Then $k$ is continuous and bounded by $\|\Phi\|^2$, the integral
$A_\infty=\int_{G_\infty}k(g)\,c_\lambda(g)\,dg$ converges absolutely, $A_\infty>0$, and for all forms $F$, $F'$ of type $e_\lambda$ on $V$ (of any levels)
the function $g\mapsto k(g)\langle F',R(g)F\rangle$ ($R$ right translation, $\langle\,,\rangle$ the Petersson product) is integrable on $G_\infty$ with
\[
\int_{G_\infty}k(g)\,\langle F',R(g)F\rangle\,dg=A_\infty\,\langle F',F\rangle .
\]
\end{lemma}

\begin{proof}
\emph{The coefficient $k$.} By (W4) and \cref{p3:gf:fockinputs}(F1), $\Wrep_\infty$ restricted to $G_\infty$ is a unitary representation on the
Hilbert tensor product of the Fock spaces at the places $\tau$. So $k(g)=\langle\Phi,\Wrep_\infty(g,1)\Phi\rangle$ is continuous with
$|k(g)|\le\|\Phi\|^2$, and $k(g)=\prod_\tau k_\tau(g_\tau)$ with $k_\tau(g_\tau)=\langle P_\tau,\Wrep_\tau(g_\tau,1)P_\tau\rangle$.

\emph{$A_\infty$.} By \cref{p3:prop:dsfacts}(d), $c_\lambda=\prod_\tau c_{\lambda_\tau}\in L^1(G_\infty)$, so $A_\infty=\int_{G_\infty}k\,c_\lambda$
converges absolutely and equals $\prod_\tau\int_{G_\tau}k_\tau c_{\lambda_\tau}$. At each $\tau$, since $\check e_{\lambda_\tau}=d_{\lambda_\tau}c_{\lambda_\tau}$
(proof of \cref{p3:gf:corr}) and the inner product is linear in the second variable,
\[
\int_{G_\tau}k_\tau(g)\,c_{\lambda_\tau}(g)\,dg=\Bigl\langle P_\tau,\int_{G_\tau}c_{\lambda_\tau}(g)\Wrep_\tau(g,1)P_\tau\,dg\Bigr\rangle
=d_{\lambda_\tau}^{-1}\,\bigl\langle P_\tau,\Wrep_\tau(\check e_{\lambda_\tau},1)P_\tau\bigr\rangle>0
\]
by \cref{p3:lem:localthetagen}(iii). Hence $A_\infty>0$. As $e_\lambda(1)=d_\lambda=\prod_\tau d_{\lambda_\tau}$ and
$\overline{e_\lambda}=d_\lambda c_\lambda$, also $A_\infty=\int_{G_\infty}k(g)\overline{e_\lambda(g)}\,dg/e_\lambda(1)$; this is the formalisation's form of
the constant.

\emph{The Petersson identity.} Let $L^2=L^2(\Gamma_V\backslash G)$ for the measure of \cref{p3:def:measures}, and let $R$ be the right
regular representation of $G_\infty$ on it: unitary and strongly continuous. Forms of type $e_\lambda$ are bounded and $\Gamma_V\backslash G$
has finite volume, so they lie in $L^2$. For $f\in L^1(G_\infty)$ put $R(f)=\int f(y)R(y)\,dy$. Then $R(f_1)R(f_2)=R(f_1\ast f_2)$ and
$R(f)R(g)=R(f\ast\delta_g)$, with the convolution of \cref{p3:sec:found}. Condition (iii) of \cref{p3:def:typeform} says $R(e_\lambda)F=F$, and
$R(e_\lambda)$ is self-adjoint because $e_\lambda(y^{-1})=\overline{e_\lambda(y)}$. By \cref{p3:prop:dsfacts}(e),
$e_\lambda\ast\delta_g\ast e_\lambda=c_\lambda(g)e_\lambda$. Hence, for forms $F$, $F'$ of type $e_\lambda$ and $g\in G_\infty$,
\[
\langle F',R(g)F\rangle=\langle R(e_\lambda)F',R(g)R(e_\lambda)F\rangle=\langle F',R(e_\lambda\ast\delta_g\ast e_\lambda)F\rangle=c_\lambda(g)\langle F',F\rangle .
\]
So $|k(g)\langle F',R(g)F\rangle|\le\|\Phi\|^2|\langle F',F\rangle|\,|c_\lambda(g)|$ is integrable, and
$\int_{G_\infty}k(g)\langle F',R(g)F\rangle\,dg=\langle F',F\rangle\int k\,c_\lambda=A_\infty\langle F',F\rangle$.

\emph{Comparison with the formalisation.} This is the formalisation's argument (it uses the same identity
$\langle F',R(g)F\rangle=\langle F',F\rangle\,\overline{e_\lambda(g)}/e_\lambda(1)$ and the non-vanishing of the zeta integral). An earlier draft
stated a pointwise identity $\int k(g)F(xg)\,dg=A_\infty F(x)$ under $n'>2n$, which needs the integrability of $k$ itself. That is not used
anywhere and is not proved; the Petersson form above is what the Rallis inner product formula uses.
 \end{proof}

\emph{Dependencies of \cref{p3:lem:edge}.} Its proof uses \cref{p3:prop:dsfacts}(d) (integrability of $c_\lambda$) and (e), and \cref{p3:lem:localthetagen}(iii).
Through \cref{p3:prop:dsfacts} it uses the passage from $\mathrm{SU}(p,q)$ to $\U(p,q)$, proved in \cref{p3:gf:sutou}, which (a), (c), (e)
and the qualitative integrability in (d) need, and through it the cited items (B1)--(B4) for $\mathrm{SU}(p,q)$ listed before that lemma; the integrability itself is
proved from Flensted-Jensen's formula (\cref{p3:gf:fj}) and \cref{p3:gf:decay} (the case $C=0$ of the moment bounds), and the moment bounds of positive order are not used. Through \cref{p3:lem:localthetagen}(iii), which is \cref{p3:gf:corr}(iii), it also
rests on Flensted-Jensen's formula, items (FJ1), (FJ2) in the polar case (\cref{p3:gf:fj}, proved in \cref{p3:gf:fjv:subsec}), used in the positivity lemma \cref{p3:gf:dspos}, and on
the Fock-model items (F1), (F2) of \cref{p3:gf:fockinputs} (proved, Part~III). It also uses, through \cref{p3:lem:localthetagen}(iii) $=$ \cref{p3:gf:corr}(iii), the item (DSc) of
\cref{p3:prop:dsanalytic}(e) ($\check e_\lambda=e_{-\lambda}$), which is \cref{p3:gf:sutou}(vii) (for $\mathrm{SU}(p,q)$ from Atiyah--Schmid's character formula, \cref{p3:gf:dsparam:facts}(v)).

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace $\GG$-equivariance of lifts with the inclusion datum]\label{p3:lem:equivgen}
Let $V$ have rank $r$ (so that $\GG$ acts on forms of level $\Kpr$ on $V$, \cref{p3:def:G}) and $n'=r+t'\ge r$. Let $A$ be the set of chosen places
together with a finite set $Q$ of places as in \cref{p3:lem:weilformulas}(W3), $\mathfrak m=\prod_{w\in A}w^{e_w}$, and
$\phi=P\phi^0_\infty\otimes\bigl(\mathbf 1_{\{\mathrm{incl}\}}\bigr)_{\mathrm{ch}}\otimes\Psi_Q\otimes\phi^{0,A}_f$, with the indicator of $\mathrm{incl}$ modulo
$\prod_{w\text{ chosen}}w^{e_w}$ at the chosen places and an arbitrary $\Psi_Q$ at $Q$. Let the tame parts $\psi^a,\psi^b$ of $a$, $b$ be supported in $A$. For
$s\in\GG$ let $k'_s\in K_0(V')$ reduce to $\diag(s_w,1)$ modulo $w^{e_w}$ at every chosen $w$ (for $e_w>1$: any lift of $s_w$ to $\GL_r(\cO_w/w^{e_w})$,
fixed with $s$) and to $1$ at the places of $Q$. Then for every form $F$ on $V$ of level $\Kpr$ for which the lift converges,
\[
\lift_\phi F(\,\cdot\,k'_s)=c(s)\,\lift_\phi(s\cdot F),\qquad c(s)=\prod_{w\text{ chosen}}\frac{\psi^a_w(\det s_w)}{\psi^b_w(\det s_w)} ;
\]
in particular $\lift_\phi(s\cdot F)=\lift_\phi F(\cdot\,k'_s)$ if $a$ and $b$ have the same tame part at the chosen places. Equivalently, for the action
$s\star G:=c(s)^{-1}G(\cdot\,k'_s)$ on forms on $V'$, $\lift_\phi$ is $\GG$-equivariant.
\end{lemma}

\begin{proof}
Let $k_s\in K_0(V)$ reduce to the chosen lift of $s_w$ modulo $w^{e_w}$ at the chosen places and to $1$ at $Q$ (\cref{p3:lem:levelplaces}(c), with
$\GL_r(\cO_w)\to\GL_r(\cO_w/w^{e_w})$ onto). Then $\bar k'_{s,w}\mathrm{incl}=\mathrm{incl}\,\bar k_{s,w}$ modulo $w^{e_w}$ at the chosen places, and
both reductions are $1$ at $Q$. By \cref{p3:cor:datumscalar} (a) at the chosen places and (W3) at $Q$, $\Wrep(k_s,k'_s)\phi=c(s)\,\phi$, since
$\det k'_s\equiv\det k_s\equiv\det s_w$ modulo each chosen $w$ and both determinants are $\equiv1$ at $Q$. By \cref{p3:lem:liftconv},
$\lift_\phi F(\cdot\,k'_s)=\lift_{\Wrep(k_s,k'_s)\phi}(F(\cdot\,k_s))=c(s)\lift_\phi(s\cdot F)$, since $F(\cdot\,k_s)=s\cdot F$ for $F$ of level $\Kpr$.
\end{proof}

\emph{Which character sits on which determinant.} In \cref{p3:lem:equivgen}, $\Wrep=\Wrep_{a,b}$ of \cref{p3:def:weilrep}(b): $a$ is evaluated on
$\det$ of the group $\U(V')$ of the \emph{target}, $b$ on $\det$ of the group $\U(V)$ of the \emph{source}, and the scalar of the datum is
$\psi^a/\psi^b=c(s)$. For the single lifts of Part~VI (Definition \xref{p6:def:singlelift}; source $W_j$ of rank $r$, target $\mathcal V_j$ of rank
$n=r+t$) the assignment is $a=\chi_W=\upsilon^{r_-}$ on $\det$ of $\U(\mathcal V_j)$ and $b=\chi_V$ (with the factor $\upsilon^{n/2}$, $n$ the rank of the other
space, as in the rule of \cref{p3:def:weilrep}(c)) on $\det$ of $\U(W_j)$; this is also the assignment of the formalisation. There $\psi^a$ is trivial
at the chosen places ($\upsilon$ is unramified there, \cref{p3:def:weildata}(c)(ii)), so $c(s)=\prod_{w\text{ chosen}}\psi^{\chi_V}_w(\det s_w)^{-1}$ and the lemma
reads $\lift_\phi(s\cdot F)=\prod_{w\text{ chosen}}\psi^{\chi_V}_w(\det s_w)\cdot\lift_\phi F(\cdot\,k'_s)$.

\Cref{p3:prop:Theta2}(c) is the iteration of \cref{p3:lem:equivgen} along the chain ($e_w=1$). For the single lifts of Part~VI the lemma gives the
$\GG$-equivariance directly.
\section{The integral structure on \texorpdfstring{$V$}{V} and the Bessel-period map \texorpdfstring{$\Pc$}{P}}\label{p3:sec:bessel}

\emph{What is done:} (a) $V$ has no integral structure of its own; we define integrality at $\iota$ on $V$ through the maps
$\Theta_\vartheta$, and record the coordinates and the rational Gram matrix that Part~II needs; (b) we define the Bessel subgroup of
$\U(Y_0)$, the Bessel period of a source form against a form on $Y_0$, and the map $\Pc_{g,t}\colon\Sz\to\cA_\varsigma(Y_0)$ as its adjoint,
for an \emph{arbitrary} archimedean point $g$ and linear form $t$. \emph{Why:} (a) is the ``twisted lattice'' of Part~II, on which index
and covolume are defined; (b) gives the maps $P_s$ of Theorems A and B. \emph{Depends on:} \cref{p3:sec:spaces,p3:sec:forms,p3:sec:theta}.
\emph{Used in:} Part~II (statements), Part~IV (A is proved for every $(g,t)$), Part~V (B fixes $(g,t)$), Part~VI.

\subsection{Integrality and conjugate norms on \texorpdfstring{$V$}{V}}

Recall from \cref{p3:def:Theta} that for every $m$-fold twist $\vartheta\in\Twm$ (\cref{p3:def:twist}) the map
$\Theta_\vartheta\colon V\to H_\vartheta:=M_{\lamo}(Y_m,J_m(\vartheta),\chi_\vartheta)$ is linear, and that $H_\vartheta$ carries the
inner product of \cref{p3:def:algform}, the notion of integrality of \cref{p3:def:integral} and the conjugate norms of
\cref{p3:def:normsigma}. Recall (\cref{p3:def:twist}) that a twist with modulus $Q$ is allowed at $\ell$ iff $\ell\nmid\prod_{w\in Q}\#\mathbb F_w$; the trivial twist
$1$ ($Q=\emptyset$) is allowed at every $\ell$.

\begin{definition}[Integral structure on $V$]\label{p3:def:intV}
Let $\iota\colon\C\cong\overline\Q_\ell$. A vector $y\in V$ is \emph{integral at $\iota$} if $\Theta_\vartheta y$ is integral at $\iota$
for every $\vartheta\in\Twm$ allowed at $\ell$. Write $\Vint(\iota)$ for the set of such $y$. The \emph{coordinates} on $H_1$ are
\[
\mathrm{co}(\varphi)=\bigl(\text{coordinates of }\varphi(g_c)\text{ in the standard basis of }W_{\lamo}\bigr)_{c\in\Gamma\backslash G_f/J_m(1)}\in\C^{I}
\qquad(\varphi\in H_1),
\]
for fixed representatives $g_c$, and the \emph{Gram matrix} is $G_H=1_{\#\mathrm{classes}}\otimes G_{\lamo}\in M_I(\Q)$. For $y\in V$ we write
$\mathrm c(y)=\mathrm{co}(\Theta_1y)$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace The data form a twisted lattice]\label{p3:lem:intV}\label{p3:prop:twistedlattice}
The integral lattice has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\Vint(\iota)$ is an $\cO_\iota$-submodule of $V$.
\item For $\vartheta$ allowed at $\ell$, $\varphi\in H_\vartheta$ integral at $\bar\iota$ and $\varphi'\in H_\vartheta$ integral at $\iota$,
 $\iota\langle\varphi,\varphi'\rangle\in\cO_{\C_\ell}$.
\item $G_H$ is rational and positive definite, and $\langle\varphi,\varphi'\rangle=\mathrm{co}(\varphi)^{\mathsf H}G_H\,\mathrm{co}(\varphi')$ for
 $\varphi,\varphi'\in H_1$; in particular $\langle\Theta_1y,\Theta_1y'\rangle=\mathrm c(y)^{\mathsf H}G_H\mathrm c(y')$.
\item For $\sigma\in\Aut(\C)$, $\|\Theta_1y\|_\sigma^2=(\sigma\mathrm c(y))^{\mathsf H}G_H(\sigma\mathrm c(y))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) by \cref{p3:lem:integral}(a) and linearity of $\Theta_\vartheta$. The level $J_m(\vartheta)$ is contained in $\Kpr$ (rank $r+mt\le2n_m$),
so all stabilisers $\Gamma\cap gJ_m(\vartheta)g^{-1}$ are trivial (\cref{p3:lem:neatlevel}); then (b) is \cref{p3:lem:integral}(b) (the
character $\chi_\vartheta$ plays no role in that computation, which is pointwise in the classes; so (b) holds for every $\vartheta$, allowed
or not), and (c), (d) are the definitions of the inner product and of
$\|\cdot\|_\sigma$ with trivial stabilisers.
\end{proof}

In the language of Part~II (twisted lattices, Definition~\xref{def:twisted} there): the twist set is $\Twm$, the maps are $\Theta_\vartheta$, the lattices are
$H_\vartheta^{\mathrm{int}}(\iota)$, ``allowed'' is as above, and $(\mathrm c,G_H)$ are the rational coordinates. \Cref{p3:lem:intV} gives
the axioms (i)--(iv) of Part~II's definition of a twisted lattice, with the coordinates defined on all of $H_1$. Of Part~II's standing
assumptions on the objects, Part~III establishes: that $V$ is a finite-dimensional inner product space and the maps $\Theta_\vartheta$ are linear with
finite-dimensional targets (\cref{p3:def:V,p3:def:Theta}); the action of $\GG$ and the central idempotent $e_0$ (\cref{p3:def:G,p3:lem:e0});
the maps $\Pc_{g,t}$ (\cref{p3:def:P}). \emph{Not} established here: the injectivity of every $\Theta_\vartheta$ on $V$, which is
proved in Part~VI and is used only there.

\begin{remark}
The integral structure is \emph{defined} through the lifts and is not intrinsic to $V$. Two consequences: a vector of $V$ can be
integral at $\iota$ only relative to all $m$-fold twists at once (the matrix $u$ in Part~II's definition of the index is independent of the
twist), and the index depends on the lattices $\Mlat_j$ and on the data of the lifts (\cref{p3:rem:specific}). (The second expository paper \cite{Eto2026v2}
used a simplified, intrinsic description of the integral structure; the definition above is the one of the formal proof.)
\end{remark}

\subsection{The Bessel subgroup and the generic character}

Use the presentation $Y_0=X_0\oplus\mathrm{string}$ of \cref{p3:def:Yj}, with $s=s_0=m-1$ odd and string vectors $\eta_0,\dots,\eta_{s-1}$. Give
$X_0$ the \emph{grade} $0$ and $\eta_b$ the grade $s-1-2b$ (so $\eta_0,\dots,\eta_{\varrho-1}$ have positive grade, $z=\eta_\varrho$ grade $0$, and
$\eta_{\varrho+1},\dots,\eta_{s-1}$ negative grade). All matrices below are in the rational coordinates of $Y_0$, i.e.\ $g\mapsto xgx^{-1}$
(\cref{p3:def:space}).

\begin{definition}[Bessel subgroup, generic character]\label{p3:def:bessel}
\begin{enumerate}[label=(\alph*)]
\item $U\subset G_{Y_0}$ is the subgroup of $g$ such that $g-1$ strictly raises grades; it is the unipotent radical of the parabolic
 subgroup stabilising the isotropic flag $\langle \eta_0\rangle\subset\langle \eta_0,\eta_1\rangle\subset\cdots\subset\langle \eta_0,\dots,\eta_{\varrho-1}\rangle$.
\item The \emph{Bessel subgroup} $\Rb\subset G_{Y_0}$ is the set of $g$ such that, for every string vector $\eta_b$ of grade $\ge0$, $g\eta_b-\eta_b$
 is a combination of vectors of strictly larger grade. Then $\Rb=\U(X_0)\ltimes U$, with $\U(X_0)$ embedded as acting on $X_0$ and fixing
 the string, and we write $r=u\,h$ ($u\in U$, $h\in\U(X_0)$).
\item Let $\delta_E=\varpi:=c\,\Phi'_{q_1}(\zeta_{q_1})\sqrt{-d}\in\cO_E$, where $\Phi'_{q_1}(\zeta_{q_1})=\prod_{a}(\zeta_{q_1}-a)$ (over the
 primitive $q_1$-th roots of unity $a\ne\zeta_{q_1}$) generates the relative different of $E/K$, $\sqrt{-d}$ generates that of $K/\Q$, and
 $c\in\cO_E$ with $c\bar c=1$ is fixed so that $c\,\Phi'_{q_1}(\zeta_{q_1})$ is real. Then $\varpi$ generates the different of $E$, is purely
 imaginary, and satisfies $2\le|\sigma(\varpi)|\le b$ at every embedding $\sigma$ (Part~II, Lemma~\xref{lem:data-basic}(h)). Put $c_U=-(\jmath M\delta_E)^{-1}\in E$
 ($c_U=\bar c_U\ne0$). The \emph{shift} $\mathfrak e$ is the matrix with $\mathfrak e \eta_b=c_U\epsilon_b\eta_{b+1}$ for $0\le b<s-1$ and
 $\mathfrak e=0$ on $X_0$ and on $\eta_{s-1}$, where $\epsilon_b=-N$ if $\eta_b=z$ and $\epsilon_b=1$ otherwise. Let
 $\psi=\psi_\Q\circ\tr_{E/\Q}\colon\Ah_E/E\to\C^\times$ with $\psi_\Q$ the standard character of $\Ah_\Q/\Q$ normalised by
 $\psi_{\Q,\infty}(x)=e^{-2\pi ix}$. The \emph{generic character} is $\psi_U(u)=\psi\bigl(\tfrac12\jmath\,\tr(\mathfrak e\,u)\bigr)$.
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{AUT}]\label{p3:lem:psiU}
$\psi_U$ is a character on the subgroup of $u\in U(\Ah)$ with $u-1$ raising grades by at least $2$ (all grades on $Y_0$ are even, so this
subgroup is all of $U(\Ah)$), it is trivial on $\Gamma_{Y_0}$, and
$\psi_U(huh^{-1})=\psi_U(u)$ for $h\in\U(X_0)(\Ah)$.
\end{lemma}

\begin{proof}
$\tr(\mathfrak eu)=\sum_b\mathfrak e_{b+1,b}u_{b,b+1}$ involves only the entries of $u$ one grade-step above the diagonal on the string,
which are additive on the stated subgroup (the product of two elements raising grades by $\ge2$ has these entries added). On rational
points the argument of $\psi$ lies in $E$. $\mathfrak e$ commutes with $\U(X_0)$, which fixes the string.
\end{proof}

This is the standard Bessel (Gross--Prasad) datum for the pair $\U(X_0)\subset\U(Y_0)$ of odd codimension: $\U(X_0)$ is the stabiliser of
$\psi_U$ in the Levi subgroup, and $\psi_U$ is generic on the root groups of the flag, the last step passing through the anisotropic vector
$z$ of norm $-N$.

\subsection{The Bessel period and the map \texorpdfstring{$\Pc_{g,t}$}{P}}

\begin{definition}[Bessel period]\label{p3:def:besselperiod}
Let $\varphi\in\Sz$, let $t\colon W_{\lamS}\to\C$ be a linear form and $g\in G_{Y_0,\infty}$. Define on $\Rb(\Ah)$
\[
\cW_{\varphi,t}(uh)=\psi_U(u)\;t\bigl(\rho_{\lamS}(h_\infty^{-1})\varphi(h_f)\bigr)\qquad(u\in U(\Ah),\ h=(h_\infty,h_f)\in\U(X_0)(\Ah)).
\]
For $y\in\cA_\varsigma(Y_0)$ the \emph{Bessel period} is
\[
B_{g,t}(\varphi,y)=\int_{\Rb(E^+)\backslash\Rb(\Ah)}\cW_{\varphi,t}(r)\,\overline{y(rg)}\,dr ,
\]
for a fixed Haar measure $dr$ (changing it multiplies $B_{g,t}$ by a positive constant, which can be absorbed into $t$).
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}]\label{p3:lem:besselconv}
$\cW_{\varphi,t}$ is continuous, left $\Rb(E^+)$-invariant, and transforms by $\psi_U$ under the subgroup of \cref{p3:lem:psiU}. The integral
defining $B_{g,t}$ converges absolutely; $B_{g,t}$ is linear in $\varphi$ and in $t$ and conjugate linear in $y$.
\end{lemma}

\begin{proof}
Invariance: for $\gamma=u_0h_0\in\Rb(E^+)$, $\psi_U(u_0)=1$, $\varphi(h_{0,f}h_f)=\rho_{\lamS}(h_0)\varphi(h_f)$ and $h_{0,\infty}$ cancels
in $\rho_{\lamS}(h_\infty^{-1}h_{0,\infty}^{-1})$; the conjugation invariance of $\psi_U$ handles the reordering $uh\,u'h'=u(hu'h^{-1})hh'$.
Convergence: $\Rb(E^+)\backslash\Rb(\Ah)$ is compact, because $\U(X_0)$ is anisotropic ($X_0$ definite) and $U$ is unipotent
(\cref{p3:prop:reduction}); the integrand is continuous.
\end{proof}

\begin{definition}[The map $\Pc_{g,t}$]\label{p3:def:P}
For $g\in G_{Y_0,\infty}$ and $t\in W_{\lamS}^*$, $\Pc_{g,t}\colon\Sz\to\cA_\varsigma(Y_0)$ is the unique linear map with
\[
\langle y,\Pc_{g,t}\varphi\rangle=B_{g,t}(\varphi,y)\qquad\text{for all }y\in\cA_\varsigma(Y_0),\ \varphi\in\Sz .
\]
It exists and is unique by the Riesz representation theorem in the finite-dimensional Hilbert space $\cA_\varsigma(Y_0)$
(\cref{p3:prop:typeiscusp}), because $y\mapsto B_{g,t}(\varphi,y)$ is conjugate linear.
\end{definition}

\begin{lemma}[\NumberTag{AUT}\enspace Properties of $\Pc_{g,t}$]\label{p3:lem:Pprops}
The periods satisfy the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\Pc_{g,t}$ is linear in $\varphi$, and $\Pc_{g,ct}=c\,\Pc_{g,t}$ for $c\in\C$.
\item Its image consists of forms of level $\Kpr$ (by definition of $\cA_\varsigma(Y_0)$).
\item (Unfolding against forms of another level.) Let $J\subset G_f$ be open and $z$ a form on $Y_0$ of level $J$ and of the type
 conjugate to $e_\varsigma$. Then
 \[
 [\Kpr:J\cap\Kpr]\int_{\Gamma_{Y_0}\backslash G}z\cdot\Pc_{g,t}\varphi=\sum_{q\in\Kpr/(J\cap\Kpr)}\int_{\Rb(E^+)\backslash\Rb(\Ah)}
 \cW_{\varphi,t}(r)\,z(r\,g\,q)\,dr .
 \]
\item For $s\in\GG$, $e_0$ and the action of $s$ commute (\cref{p3:lem:e0}), so the maps $s\,e_0\Pc_{g,t}$ and $e_0\,s\,\Pc_{g,t}$
 coincide, and their image lies in $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $B_{g,ct}=cB_{g,t}$ and the Riesz map is linear. (c) Apply the defining identity to $y=\overline{\sum_q z(\cdot\,q)}$, which has level
$\Kpr$ and type $e_\varsigma$; the left side becomes $\sum_q\int z(\cdot q)\Pc_{g,t}\varphi=[\Kpr:J\cap\Kpr]\int z\,\Pc_{g,t}\varphi$ by
right invariance of the measure and of $\Pc_{g,t}\varphi$ under $\Kpr$. (d) is \cref{p3:lem:e0}.
\end{proof}

The archimedean components of source forms enter the Bessel period through $\rho_{\lamS}(h_\infty)$, $h_\infty\in\U(X_0)(E^+_\infty)=\prod_{v\in\Phi}\U(k)$
(\cref{p3:def:besselperiod}); the archimedean Bessel functions of Part~V take values in a space $\C^{\mathcal J}$ on which $\U(k)^\Phi$ acts by a
representation $\tau$. The following lemma, used in Part~V, matches the two. For $v\in\Phi$ let $W_v=W_{\lamS,v}$ with its standard basis
$(b_i)_{i\in I_v}$ (\cref{p3:def:algform}), let $\rho_v\colon\GL_k(\C)\to\GL(\C^{I_v})$ be the \emph{polynomial} representation on it in this basis, so
that $\rho_{\lamS}(h)=\bigotimes_v\rho_v(\overline{h_v})$ for $h=(h_v)_v\in\prod_v\U(k)$, and identify $W_{\lamS}=\bigotimes_vW_v$ with $\C^{\mathcal J}$,
$\mathcal J=\prod_vI_v$, through the tensor product basis. Write $a\cdot w=\sum_ja_jw_j$ for the bilinear pairing on $\C^{\mathcal J}$.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Matching the source weight with a Bessel type]\label{p3:gf:theta0}
For each $v\in\Phi$ let $\tau_v$ be a representation of $\U(k)$ on $\C^{I_v}$ and $A_v\in\GL(\C^{I_v})$ with
\begin{equation}\label{p3:gf:eq:typeb}
A_v\,\tau_v(h)=\rho_v(h^{\mathsf T})^{\mathsf T}A_v\qquad(h\in\U(k)).
\end{equation}
Put $\tau(h)=\bigotimes_v\tau_v(h_v)$ and $\theta_0=\bigotimes_vA_v^{\mathsf T}\in\GL(\C^{\mathcal J})$. Then for all $h\in\prod_v\U(k)$, $\zeta\in W_{\lamS}$ and $w\in\C^{\mathcal J}$,
\[
\theta_0\circ\rho_{\lamS}(h)=\tau(h)^{-\mathsf T}\circ\theta_0,\qquad\text{equivalently}\qquad
\theta_0\bigl(\rho_{\lamS}(h)\zeta\bigr)\cdot w=\theta_0(\zeta)\cdot\tau(h)^{-1}w ;
\]
if the $\tau_v$ are unitary, $\tau(h)^{-\mathsf T}=\overline{\tau(h)}$. Moreover, if $B_v\in\GL(\C^{I_v})$ satisfies $B_v^{\mathsf H}B_v=G_{\lamS,v}$ (the Gram matrix of
\cref{p3:def:algform}) and $\tau_v(h)=B_v\rho_v(h)B_v^{-1}$, then $\tau_v$ is unitary and $A_v=B_v^{\mathsf H}$ satisfies \eqref{p3:gf:eq:typeb}; then
$\theta_0=\bigotimes_v\overline{B_v}$.
\end{lemma}

\begin{proof}
The module $W_v$ and its standard basis are defined over $\Q$ (products of minors; standard bideterminants), and $\GL_k$ acts by substitution;
$\lamS$ has determinant exponent $0$ (\cref{p3:def:S}(a)), so the entries of $\rho_v(g)$ are polynomials in the entries of $g$ with rational coefficients
(for a general weight they are rational functions with rational coefficients, which suffices as well); hence $\overline{\rho_v(g)}=\rho_v(\bar g)$. Transposing
\eqref{p3:gf:eq:typeb} and replacing $h$ by $h^{-1}$ gives $\tau_v(h)^{-\mathsf T}A_v^{\mathsf T}=A_v^{\mathsf T}\rho_v(h^{-\mathsf T})$, and $h^{-\mathsf T}=\bar h$ for
$h\in\U(k)$. So $A_v^{\mathsf T}\rho_v(\bar h_v)=\tau_v(h_v)^{-\mathsf T}A_v^{\mathsf T}$; taking the tensor product over $v$ gives the first identity, and the
second is its transpose form: $\theta_0(\rho_{\lamS}(h)\zeta)\cdot w=(\tau(h)^{-\mathsf T}\theta_0\zeta)\cdot w=\theta_0(\zeta)\cdot\tau(h)^{-1}w$.
For a unitary matrix $\tau(h)^{-\mathsf T}=\overline{\tau(h)}$. For the last part: $G=G_{\lamS,v}$ is invariant under $\rho_v(\U(k))$ (\cref{p3:def:algform};
invariance under $\rho_v(h)$ for all $h\in\U(k)$ is the same as under $\rho_v(\bar h)$), so $\tau_v(h)^{\mathsf H}\tau_v(h)=B_v^{-\mathsf H}\rho_v(h)^{\mathsf H}G\rho_v(h)B_v^{-1}=1$.
From $\rho_v(h)^{\mathsf H}G\rho_v(h)=G$ and $\rho_v(h)^{\mathsf H}=\rho_v(\bar h)^{\mathsf T}$ we get $G\rho_v(h)=\rho_v(\bar h^{-1})^{\mathsf T}G=\rho_v(h^{\mathsf T})^{\mathsf T}G$, hence
$B_v^{\mathsf H}\tau_v(h)=G\rho_v(h)B_v^{-1}=\rho_v(h^{\mathsf T})^{\mathsf T}B_v^{\mathsf H}$, which is \eqref{p3:gf:eq:typeb} for $A_v=B_v^{\mathsf H}$; and $(B_v^{\mathsf H})^{\mathsf T}=\overline{B_v}$.
\end{proof}

\noindent In Part~V, \eqref{p3:gf:eq:typeb} is field (b) of the discrete-series type of a Bessel system, and its Bessel systems are built with
$\tau_v=B_v\rho_v B_v^{-1}$ as in the last part of the lemma; $\theta_0$ is the map used there to identify values of source forms with values of
Bessel functions.
 
\begin{definition}[The maps $P_s$ of Theorems A and B]\label{p3:def:Ps}
Part~II (after Theorems A and B) fixes a point $g_*$ and a form $t_*$ (chosen in Part~V, where $\Pc_{g_*,t_*}$ is shown to be a Poincar\'e
series of an archimedean Bessel function), the non-zero seesaw constant $c_{\mathrm{ss}}$ of Part~IV for $(g_*,t_*)$, and the positive
rational $c_B$ of Part~II/IV, and puts
\[
P_s:=c_B\,c_{\mathrm{ss}}^{-1}\,\#\GG\;e_0\,s\,\Pc_{g_*,t_*}\big|_S\colon S\to V\qquad(s\in\GG).
\]
Then $P_s=s\circ P_1$ (\cref{p3:lem:Pprops}(d)). Theorem~A is proved in Part~IV for $\Pc_{g,t}$ with arbitrary $(g,t)$; Theorem~B is
insensitive to non-zero scalars.
\end{definition}

\begin{remark}[The map $\Pc$ in the compact edition]\label{p3:rem:PinC}
The compact edition of the formal proof defines $\Pc$ directly as the Poincar\'e series of the archimedean Bessel system chosen in the proof of Theorem~B.
At that choice the two definitions give the same map; the period definition used here is the standard object and makes Theorem~A
independent of the archimedean Bessel theory of Part~V.
\end{remark}

\subsection{$Y_0$ in rational coordinates and at a real place}\label{p3:subsec:Y0coords}

Theorem~B (Part~V) works with a lattice of $Y_0$ that differs from the standard one only in $X_0\oplus\C z$, and with an explicit frame at the real
places. This subsection relates them to \cref{p3:def:lattice}. Write $s=m-1$, $e_a=\eta_{a-1}$ ($1\le a\le\varrho$), $z=\eta_\varrho$,
$e^*_a=\eta_{2\varrho+1-a}$, so that $\langle e_a,e^*_b\rangle=\delta_{ab}$; $y$ is the last vector of $X_0$, $X'_0$ the others, and $\pi=\pi_N$
(as a principal idele).

\begin{lemma}[\NumberTag{AUT}\enspace Removing the string scaling]\label{p3:lem:Y0flat}
Let $B_0$ be the basis of $\Mlat_0$ of \cref{p3:def:lattice} ($X'_0$; $y'=\bar\pi^{-1}y+u_0N^{-1}z$; $u_0\eta_b$), and let $B^\flat_0$ be the basis $X'_0$;
$y^\flat=\bar\pi^{-1}y+N^{-1}z$; $\eta_b$ ($0\le b<s$), and $\Mlat^\flat_0$ its $\Ohat$-span. Let $h_0\in\U(J_0)(\Af)$ act by $u_0^{-1}$ on $X_0$ and by $1$ on
the string.
\begin{enumerate}[label=(\alph*)]
\item $h_0\in\U(X_0)(\Af)$ (embedded as acting trivially on the string) is central in $\U(X_0)(\Af)$, $u_0$ (acting as a scalar) is central in
 $\U(J_0)(\Af)$, and $B_0=u_0h_0B^\flat_0$. Hence $\Mlat_0=u_0h_0\Mlat^\flat_0$, and $\Mlat^\flat_0$ is unimodular.
\item Let $Y^\flat_0=(J_0,x^\flat)$ with $x^\flat_f=B^\flat_0k$ ($k$ as in \cref{p3:def:lattice}, the same for $Y_0$) and $x^\flat_\tau=x_\tau$. Then $Y^\flat_0$ is a
 space, $x_f=u_0h_0x^\flat_f$, and with $c=(x^\flat_f)^{-1}h_0^{-1}x^\flat_f\in G_f$ the map $F\mapsto F^\flat$, $F^\flat(g)=F(cg)$, is a bijection from the
 forms on $Y_0$ to the forms on $Y^\flat_0$ (of any type and level) that commutes with all right translations by $G$ (hence with levels, the action
 of $\GG$, $e_0$, Hecke operators and types) and preserves Petersson products. In particular it maps $\cA_\varsigma(Y_0)$ onto $\cA_\varsigma(Y^\flat_0)$
 and $V$ onto $e_0\cA_\varsigma(Y^\flat_0)$.
\item Let $\eta=u_0\cdot1_k\in\U(X_0)(\Af)$ (central). For $\varphi\in\Sz$, $t$ and $g\in G_\infty$,
 $B^{Y_0}_{g,t}(\varphi,y)=B^{Y^\flat_0}_{g,t}\bigl(R(\eta)\varphi,y^\flat\bigr)$, where $B^{Y^\flat_0}$ is the Bessel period of \cref{p3:def:besselperiod}
 formed with $Y^\flat_0$. Hence $(\Pc^{Y_0}_{g,t}\varphi)^\flat=\Pc^{Y^\flat_0}_{g,t}(R(\eta)\varphi)$. The operator $R(\eta)$ preserves $\Sz$ and $S$ (it need
 not preserve $\Sint$: $u_0$ is not a unit at the chosen places).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $u_0\bar u_0=1$, so $h_0$ preserves the form on $X_0$ and is the identity on the string; it is a scalar on $X_0$, hence central in
$\U(X_0)(\Af)$. Column by column: $u_0h_0$ fixes $X'_0$ ($u_0u_0^{-1}=1$), maps $y^\flat$ to $u_0(u_0^{-1}\bar\pi^{-1}y+N^{-1}z)=y'$ and $\eta_b$ to
$u_0\eta_b$. Unimodularity of $\Mlat^\flat_0$ follows from that of $\Mlat_0$ (\cref{p3:lem:unimodular}), as $u_0h_0\in\U(J_0)(\Af)$.
(b) $x_f=B_0k=u_0h_0B^\flat_0k=u_0h_0x^\flat_f$, and $(x^\flat_f)^{\mathsf H}J_0x^\flat_f=1$ because $u_0h_0$ is unitary; so $Y^\flat_0$ is a space. As $u_0$ is
central, $\Gamma_{Y_0}=x^{-1}\U(J_0)(E^+)x=(x^\flat)^{-1}h_0^{-1}\U(J_0)(E^+)h_0x^\flat$, and for $\gamma\in\U(J_0)(E^+)$,
$c\,(x^\flat)^{-1}\gamma x^\flat=(x^{-1}\gamma x)\,c$. Hence $F^\flat$ is left $\Gamma_{Y^\flat_0}$-invariant iff $F$ is left $\Gamma_{Y_0}$-invariant. Left
translation by $c$ commutes with right translations, so levels, convolution over $G_\infty$ (types), $\GG$ and Hecke operators are preserved; and it
carries $\Gamma_{Y^\flat_0}\backslash G$ to $\Gamma_{Y_0}\backslash G$ preserving the quotient measures ($\Gamma_{Y_0}=c\Gamma_{Y^\flat_0}c^{-1}$, Haar measure is
invariant under left translation).
(c) Elements of $\Rb(\Ah)$ act on $G$ through $\iota_x(r)=x^{-1}rx$ (all matrices in rational coordinates, as in \cref{p3:def:bessel}). Since $u_0$ is central,
$c^{-1}\iota_x(r)=(x^\flat)^{-1}h_0x^\flat\cdot(x^\flat)^{-1}h_0^{-1}rh_0x^\flat=\iota_{x^\flat}(rh_0)$, so $y(\iota_x(r)g)=y^\flat(\iota_{x^\flat}(rh_0)g)$ ($g$ is
archimedean, $h_0$ finite). The element $h_0$ lies in $\U(X_0)(\Af)\subset\Rb(\Ah)$; substituting $r\mapsto rh_0^{-1}$ (right translation on the unimodular group
$\Rb(\Ah)$, \cref{p3:prop:reduction}(f), compatible with the left quotient by $\Rb(E^+)$) gives
$B^{Y_0}_{g,t}(\varphi,y)=\int\cW_{\varphi,t}(rh_0^{-1})\,\overline{y^\flat(\iota_{x^\flat}(r)g)}\,dr$. For $r=uh$, $\cW_{\varphi,t}(uhh_0^{-1})=\psi_U(u)\,
t(\rho_{\lamS}(h_\infty^{-1})\varphi(h_fh_0^{-1}))=\cW_{R(\eta)\varphi,t}(uh)$, since $h_0^{-1}$ restricted to $X_0$ is $\eta$. The statement on $\Pc$ follows from
the defining property \cref{p3:def:P} and (b). Finally $\eta$ is central in $\U(X_0)(\Af)$, so $R(\eta)$ commutes with right translations by $\Ksrc$ and
by the $z_w$; it preserves $\Sz$ and $S$.
\end{proof}

\begin{definition}[The real frame of $Y_0$]\label{p3:def:realframe}
Let $\varpi$ be as in \cref{p3:def:bessel}(c). For $\tau\in\Phi$ put $\kappa^\R_\tau=M\tau(\varpi)/(2\pi i)$; it is real because $\bar\varpi=-\varpi$. The
\emph{scales} at $\tau$ are
\[
\begin{aligned}
s_\tau(e_a) &=(\kappa^\R_\tau)^{\varrho-a+1}N^{-1/2}\ (1\le a\le\varrho),\qquad s_\tau(z)=N^{-1/2},\\
s_\tau(x) &=1\ (x\in X_0),\qquad s_\tau(e^*_a)=s_\tau(e_a)^{-1};
\end{aligned}
\]
so the frame vector $f_a$ ($f_a=e_{a+1}$ for $0\le a<\varrho$, $f_\varrho=z$) has scale $(\kappa^\R_\tau)^{\varrho-a}/\sqrt N$. Let $D_\tau$ be the diagonal matrix of the
scales (in the basis $e_1,\dots,e_\varrho,X_0,z,e^*_\varrho,\dots,e^*_1$ of $Y_0$). In the rescaled basis the Gram matrix is $J_1$: $h(e_a,e^*_b)=\delta_{ab}$,
the identity on $X_0$, $h(z,z)=-1$ (here and in $G_1=\U(J_1)$ below, and in \cref{p3:cor:periodB}, $J_1$ is this real Gram matrix of rank $r$, not the
Gram matrix of $Y_1$ of \cref{p3:def:Yj}). Fix unitary $p_\tau$ with $p_\tau^{\mathsf H}J_1p_\tau=\diag(\varepsilon)$, $\varepsilon$ the signs of $Y_0$ in the numbering of
\cref{p3:rem:signsbyindex}. The \emph{real frame} of $Y_0$ at $\tau$ is $x_\tau:=D_\tau p_\tau$.
\end{definition}

Indeed $D_\tau^{\mathsf H}J_0D_\tau=J_1$ (the scales of $e_a$, $e^*_a$ are inverse to each other, and $N^{-1/2}\cdot N^{-1/2}\cdot(-N)=-1$), so
$x_\tau^{\mathsf H}J_0x_\tau=\diag(\varepsilon)$: $x_\tau$ is an admissible frame in \cref{p3:def:lattice}. Through it, $\U(J_0)(E^+_\tau)$ is identified with
$G_1=\U(J_1)$ by $g\mapsto D_\tau^{-1}gD_\tau$ and with $\U(\diag\varepsilon)$ by a further conjugation by $p_\tau$.

\begin{lemma}[\NumberTag{AUT}\enspace Changing the real frame]\label{p3:lem:framechange}
Let $Y=(J,x)$ be a space and $k=(k_\tau)\in G_\infty$; let $Y'=(J,x')$ with $x'_\tau=x_\tau k_\tau$, $x'_f=x_f$. Then $F\mapsto F'$, $F'(g)=F(kg)$, is a bijection
from forms on $Y$ to forms on $Y'$ commuting with right translations by $G$ and preserving Petersson products. For $Y=Y_0$,
$B^{Y'}_{g,t}(\varphi,y')=B^{Y}_{kg,t}(\varphi,y)$ and $(\Pc^{Y}_{kg,t}\varphi)'=\Pc^{Y'}_{g,t}\varphi$. In particular all statements of Part~III hold for the
real frame of \cref{p3:def:realframe}, and changing the frame only replaces $g$ by $kg$ in $\Pc_{g,t}$.
\end{lemma}

\begin{proof}
$\Gamma_{Y'}=k^{-1}\Gamma_Yk$ (conjugation in the archimedean component), so $F'$ is left $\Gamma_{Y'}$-invariant iff $F$ is left $\Gamma_Y$-invariant; left
translation commutes with right translations and preserves the quotient measures. For the Bessel period, $\iota_{x'}(r)=k^{-1}\iota_x(r)k$, so
$y'(\iota_{x'}(r)g)=y(\iota_x(r)kg)$; the statement on $\Pc$ follows from \cref{p3:def:P}.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace The conductor of $\psi_U$]\label{p3:lem:psiUconductor}
Let $K^\flat(\pi_M)\subset\U(J_0)(\Af)$ be the principal level of $Y^\flat_0$ in rational coordinates (the stabiliser of $\Mlat^\flat_0$ whose elements reduce
to $1$ modulo every chosen place in the basis $B^\flat_0$). For every $h\in\U(X_0)(\Af)$, the finite part $\psi_{U,f}$ of $\psi_U$ is trivial on
$U(\Af)\cap hK^\flat(\pi_M)h^{-1}$.
\end{lemma}

\begin{proof}[Reduction to $h=1$]
$h$ normalises $U(\Af)$ and $\psi_U(h^{-1}uh)=\psi_U(u)$ (\cref{p3:lem:psiU}), so $u\in U(\Af)\cap hK^\flat h^{-1}$ iff $h^{-1}uh\in U(\Af)\cap K^\flat$, and the values
agree. %
\emph{The case $h=1$.} Let $u\in U(\Af)\cap K^\flat(\pi_M)$; write $u_{a,b}$ for the coefficient of $\eta_a$ in $u\eta_b$ (rational coordinates), so that
$\tr(\mathfrak eu)=c_U\sum_{b=0}^{s-2}\epsilon_bu_{b,b+1}$ with $s=2\varrho+1$ and $\epsilon_b=-N$ for $b=\varrho$, $\epsilon_b=1$ otherwise. Note that
$\langle\eta_a,\eta_{s-1-a}\rangle=\epsilon_a$ for all $a$.

\emph{Step 1: unitarity.} Write $u=1+\nu$, $\nu$ strictly raising grades. Let $1\le a\le s-1$ and $c=s-a$, so that the grades of $\eta_a$ and $\eta_c$ add
up to $-2$. Expanding $\langle u\eta_a,u\eta_c\rangle=\langle\eta_a,\eta_c\rangle=0$: the term $\langle\nu\eta_a,\nu\eta_c\rangle$ vanishes, because $\nu\eta_a$, $\nu\eta_c$ have
components of grades $\ge$ the grades of $\eta_a,\eta_c$ plus $2$, and the form pairs grade $g$ only with grade $-g$; in $\langle\eta_a,\nu\eta_c\rangle$ only the
$\eta_{c-1}$-component of $\nu\eta_c$ contributes (the $X_0$-components are orthogonal to the string), and similarly for $\langle\nu\eta_a,\eta_c\rangle$. Since
$c-1=s-1-a$, this gives $\epsilon_a\,u_{s-1-a,s-a}+\epsilon_{a-1}\overline{u_{a-1,a}}=0$. As $\epsilon_{s-1-a}=\epsilon_a$, with $b=a-1$ and
$b'=s-2-b$:
\begin{equation}\label{p3:gf:eq:unitaryroots}
\epsilon_{b'}u_{b',b'+1}=-\overline{\epsilon_bu_{b,b+1}}\qquad(0\le b\le s-2).
\end{equation}
The involution $b\mapsto s-2-b=2\varrho-1-b$ of $\{0,\dots,2\varrho-1\}$ has no fixed point and exchanges $\{0,\dots,\varrho-1\}$ with
$\{\varrho,\dots,2\varrho-1\}$. Hence, with $\sigma=\sum_{b=0}^{\varrho-1}u_{b,b+1}$ (here $\epsilon_b=1$),
\[
\tr(\mathfrak eu)=c_U(\sigma-\bar\sigma),\qquad \bar\sigma=-\sum_{b'=\varrho}^{2\varrho-1}\epsilon_{b'}u_{b',b'+1}.
\]

\emph{Step 2: the value of $\psi_U$.} Since $c_U=-(\jmath M\varpi)^{-1}$, $\bar\varpi=-\varpi$ and $\tr_{E/\Q}(\bar a)=\tr_{E/\Q}(a)$ (componentwise on adeles),
\[
\tr_{E/\Q}\bigl(\tfrac12\jmath c_U(\sigma-\bar\sigma)\bigr)=-\tfrac12\tr_{E/\Q}\Bigl(\frac{\sigma}{M\varpi}\Bigr)+\tfrac12\tr_{E/\Q}\Bigl(\frac{\bar\sigma}{M\varpi}\Bigr)
=-\tr_{E/\Q}\Bigl(\frac{\sigma}{M\varpi}\Bigr),
\]
so $\psi_{U,f}(u)=\psi_f(-\sigma/(M\varpi))$. The finite part of $\psi_\Q$ is trivial on $\widehat\Z$ and $\tr_{E/\Q}$ maps $\mathfrak d_E^{-1}\Ohat$ into
$\widehat\Z$ ($\mathfrak d_E$ the different, generated by $\varpi$). So it suffices to show $\sigma\in M\Ohat$.

\emph{Step 3: integrality and congruences.} In the basis $B^\flat_0$ (vectors of $X'_0$; $y^\flat=\bar\pi^{-1}y+N^{-1}z$; $\eta_0,\dots,\eta_{s-1}$) the matrix of $u$
lies in $\GL(\Ohat)$ and is $\equiv1$ modulo every chosen place $w$. A vector $\alpha y+\beta z+v$ ($v$ in the span of $X'_0$ and of the $\eta_c\ne z$) has
$B^\flat_0$-coordinates $\alpha\bar\pi$ at $y^\flat$, $\beta-\alpha\bar\pi/N$ at $z$, and the coordinates of $v$ otherwise. (i) For $b\le\varrho-1$, $u\eta_{b+1}-\eta_{b+1}$
is a combination of $\eta_0,\dots,\eta_b$ (vectors of grade larger than that of $\eta_{b+1}\ge0$; $X_0$ has grade $0$), so $u_{b,b+1}$ is an off-diagonal
entry of the matrix of $u$ in $B^\flat_0$: $u_{b,b+1}\in\Ohat$ and $u_{b,b+1}\in w\cO_w$ at every chosen $w$. Hence $\sigma\in\Ohat$ and $\sigma\in w\cO_w$ for
every chosen $w$. (ii) For $\varrho+1\le b'\le2\varrho-1$, $u_{b',b'+1}$ is the $\eta_{b'}$-coordinate of $u\eta_{b'+1}$ in $B^\flat_0$, an off-diagonal entry; for
$b'=\varrho$, if $\alpha$ is the $y$-coefficient of $u\eta_{\varrho+1}$, then $-Nu_{\varrho,\varrho+1}=-N(u_{\varrho,\varrho+1}-\alpha\bar\pi/N)-\alpha\bar\pi$ is
$-N$ times the $z$-coordinate minus the $y^\flat$-coordinate of $u\eta_{\varrho+1}$, again off-diagonal entries. So every term $\epsilon_{b'}u_{b',b'+1}$
($\varrho\le b'\le2\varrho-1$) lies in $w\cO_w$ at every chosen $w$, and by Step~1 $\bar\sigma\in w\cO_w$, i.e.\ $\sigma\in\bar w\cO_{\bar w}$.

\emph{Conclusion.} $M=p_0p_1$, and each $p_i$ splits completely in $E$ (\cref{p3:lem:chosen}); the places above $p_0p_1$ are exactly the chosen places
and their conjugates (there are $f$ chosen places above each $p_i$ and $2f$ places in all), and $M$ has valuation $1$ at each of them. So
$M\Ohat=\{a\in\Ohat:a_w\in w\cO_w\text{ and }a_{\bar w}\in\bar w\cO_{\bar w}\text{ for every chosen }w\}$, and $\sigma\in M\Ohat$ by Step~3.
 \end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace The source level]\label{p3:lem:sourcelevel}
The source level has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\Mlat_0\cap X_0=\Mlat^\flat_0\cap X_0=\{v\in\Ohat^k:\ v_y\in\pi_N\Ohat\}$, where $v_y$ is the coordinate of $v$ along the last vector $y$ of $X_0$.
\item Let $\iota\colon\U(X_0)(\Af)\to\U(J_0)(\Af)$ act on $X_0$ and trivially on the string. Then $\Ksrc$ (\cref{p3:def:levels}(c)) is the set of
 $h\in\U(X_0)(\Af)$ such that $\iota(h)$ stabilises $\Mlat_0$ and reduces to $1$ modulo every chosen place in the basis $B_0$; equivalently
 $x_f^{-1}\iota(h)x_f\in\Kpr$ (the principal level of $Y_0$); equivalently the same with $\Mlat^\flat_0$, $B^\flat_0$, $x^\flat_f$.
\item $[K(\pi_M)_{X_0}:\Ksrc]=(N^k-1)^f$, where $K(\pi_M)_{X_0}$ is the principal level of $X_0=I_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $u_0h_0$ is the identity on $X_0$ and maps $\Mlat^\flat_0$ onto $\Mlat_0$, so the two intersections agree. An element $a\,y^\flat+b\,z+\dots$ of $\Mlat^\flat_0$
($a,b\in\Ohat$, the dots in the span of $X'_0$ and of the $\eta_c\ne z$) lies in $X_0$ iff the $z$-coefficient $aN^{-1}+b$ and the other string coefficients
vanish, i.e.\ iff $a\in N\Ohat$; then its $y$-coefficient is $a\bar\pi^{-1}\in N\bar\pi^{-1}\Ohat=\pi\Ohat$.
(b) $u_0h_0$ commutes with $\iota(h)$ ($h_0$ is central in $\U(X_0)$, $u_0$ central), so $\iota(h)$ stabilises $\Mlat_0$ iff it stabilises $\Mlat^\flat_0$, and
$B_0^{-1}\iota(h)B_0=(B^\flat_0)^{-1}\iota(h)B^\flat_0$; as $k\equiv1$ at the chosen places, the congruence condition is the same in the bases $B_0$ and
$x_f=B_0k$. We check the condition with $\Mlat^\flat_0$ place by place, for $v$ below $w$. If $w$ divides neither $N$ nor $M$, $\pi$, $\bar\pi$, $N$ are
units, $\Mlat^\flat_{0,v}$ is the standard lattice, and the condition is $h_v\in K_{0,v}(X_0)$. At the chosen places the same holds and the congruence
reads $h_w\equiv1$. Let $w\mid\pi_N$; then $\bar w\nmid\pi_N$, $v=w\bar w$ is split, and since $\Mlat^\flat_{0,v}$ is self-dual its stabiliser is determined by
the $w$-component. At $w$, $\pi$ is a uniformiser and $\bar\pi$ a unit. Put $L'=\Mlat^\flat_{0,w}\cap X_0=\langle x_1,\dots,x_{k-1},\pi y\rangle_{\cO_w}$
(by (a)). The lattice $\Mlat^\flat_{0,w}$ is spanned by $X'_0$, $y^\flat$ and string vectors; $\iota(h)$ fixes the string vectors, maps $x_i\in X'_0$ to
$h_w(x_i)\in X_0$, and maps $y^\flat$ to $y^\flat+\bar\pi^{-1}(h_w(y)-y)$. Hence $\iota(h)\Mlat^\flat_{0,w}\subset\Mlat^\flat_{0,w}$ iff $h_w(x_i)\in L'$
($i<k$) and $h_w(y)-y\in L'$; in matrix terms (columns are images of basis vectors), iff $h_w$ is integral and its last row is $\equiv(0,\dots,0,1)\bmod\pi$.
So $\iota(h)$ stabilises $\Mlat^\flat_{0,w}$ iff both $h_w$ and $h_w^{-1}$ are integral with last row $\equiv(0,\dots,0,1)\bmod\pi$, i.e.\ iff $h_w\in\GL_k(\cO_w)$
with last row $\equiv(0,\dots,0,1)\bmod w$: for the converse, the matrices in $\GL_k(\cO_w)$ with $e_k^{\mathsf T}h\equiv e_k^{\mathsf T}\bmod w$ form a group,
so $h_w^{-1}$ satisfies the condition too. This is the condition defining $\Ksrc$ at $w$.
(c) By (b), $\Ksrc$ is the subgroup of $K(\pi_M)_{X_0}$ cut out, at each of the $f$ places $w\mid\pi_N$ (\cref{p3:lem:chosen}), by the condition that the
last row of $h_w\bmod w$ is $(0,\dots,0,1)$. The reduction $K(\pi_M)_{X_0}\to\prod_{w\mid\pi_N}\GL_k(\mathbb F_w)$ is onto (\cref{p3:lem:chosen}), and
$\GL_k(\mathbb F_N)$ acts transitively (by right multiplication) on the $N^k-1$ non-zero row vectors, with stabiliser of $(0,\dots,0,1)$ the
image of $\Ksrc$ at $w$. So the index is $(N^k-1)^f$.
\end{proof}
\section{Discrete series, cuspidality and adelic foundations}\label{p3:sec:found}

\emph{What is proved.} This section collects the results from the literature on which Parts~III--VI rest, states each in the form in
which it is used, gives the citation, and checks the hypotheses for our data. Where the published statement is not literally the one we
need, we derive ours from it: the description of forms of type $e_\varsigma$ as cusp forms (\cref{p3:prop:cuspidal}), neatness of the
principal level (\cref{p3:lem:neat}). \emph{Why.} These are the analytic and group-theoretic inputs shared by the three mechanisms: the
discrete-series facts and the cusp-form description serve \emph{amplification} (Part~V, spanning and the second moment) and \emph{cost control}
(Part~VI, through its Rallis formula); reduction theory and neatness are used by all three. (Strong approximation, the seesaw principle, the
Siegel--Weil formula and the Rallis inner product formula are not stated here: the Parts that use them state and prove them in the form they need.)
\emph{Depends on.} \cref{p3:sec:spaces,p3:sec:forms} and the Weil representation and theta lift of \cref{p3:sec:theta}.
\emph{Main idea.} Our parameters are very regular (the gap $\Delta=2r^8$ is huge compared with the rank), so every discrete series that
occurs is integrable, and the idempotent $e_\varsigma$ cuts out exactly one highest-weight line of its lowest $K_\infty$-type. \emph{Used in.} See the table in \cref{p3:sec:table}.

Throughout, $\Phi$ is the set of infinite places of $E$ (one for each pair of conjugate embeddings, via the CM type), $f=\#\Phi$,
$[E:\Q]=2f$, and for a Hermitian space $V$ of rank $n$ we write $G=G_V(\Ah)=G_\infty\times G_f$, $\Gamma=\Gamma_V$ and
$[G]=\Gamma\backslash G$, with the measures of \cref{p3:def:measures}. A function $F$ on $G$ is \emph{rapidly decreasing} if it is
continuous, left $\Gamma$-invariant, has a level, and $|F(g)|\,\mathrm{ht}(g)^B$ is bounded for every $B\ge0$, where $\mathrm{ht}$ is
the height of \cref{p3:prop:reduction}(e); it has \emph{moderate growth} if $|F|\le C\,\mathrm{ht}^A$ for some $C,A$.

\emph{Conventions of this section.} Every inner product (on a representation space, on data, the Petersson product) is
\emph{conjugate-linear in the first variable and linear in the second}, as in Part~II and in \cref{p3:def:typeform}:
$\langle F,F'\rangle=\int\overline F\,F'$. All measures are those of \cref{p3:def:measures} (\S\ref{p3:sec:forms}): on $G_\infty$ the
Cayley-normalised Haar measure for which $\U(n)$ has mass one, on $G_f$ the Haar measure with $\vol(K_0)=1$, on $\Gamma_V\backslash G$ the
quotient by counting measure on $\Gamma_V$. Convolution on a unimodular group is $(f_1\ast f_2)(y)=\int f_1(z)f_2(z^{-1}y)\,dz$, and for a
representation $\sigma$ and $f\in L^1$ we put $\sigma(f)=\int f(g)\sigma(g)\,dg$, so that $\sigma(f_1\ast f_2)=\sigma(f_1)\sigma(f_2)$. The letter
$h$ denotes an element of a unitary group $G_T$ (as in \cref{p3:sec:theta}); the half gap is written $r^8$. The letter $N$ is reserved for
the prime level and does not occur in this section; the unipotent radical of a parabolic subgroup $P$ is written $U_P$.

\subsection{Discrete series of \texorpdfstring{$\U(p,q)$}{U(p,q)} with very regular parameters}\label{p3:ssec:ds}

Let $n\ge1$, $\varepsilon\in\{\pm1\}^n$, $G_\varepsilon=\U(\diag\varepsilon)\cong\U(p,q)$ ($p=\#\{\varepsilon_i=1\}$), with maximal compact
subgroup $K_\varepsilon=G_\varepsilon\cap\U(n)\cong\U(p)\times\U(q)$ and compact Cartan subgroup $T_\varepsilon$ of diagonal matrices. Weights of $T_\varepsilon$
are vectors in $\Z^n$. A \emph{Harish-Chandra parameter} is a vector $\lambda\in(\frac{n-1}2+\Z)^n$ with distinct entries. It defines the
positive system $\Delta^+_\lambda=\{e_i-e_j:\lambda_i>\lambda_j\}$; a root $e_i-e_j$ is \emph{compact} if $\varepsilon_i=\varepsilon_j$.
Let $\rho$ ($\rho_c$) be half the sum of the (compact) positive roots and
\[
\Lambda=\lambda+\rho-2\rho_c .
\]

\begin{definition}[Gap]\label{p3:def:gap}
$\lambda$ has \emph{gap $\Delta_0$} for the signs $\varepsilon$ if $|\lambda_i-\lambda_j|\ge \Delta_0$ whenever $\varepsilon_i\ne\varepsilon_j$. It has
the \emph{large gap} if it has gap $500n^3$.
\end{definition}

\emph{Which gap is required.} In \cref{p3:def:gap} and everywhere below, $n$ is the rank of the space on which the parameter lives: $n=r$
for $Y_0$ and the $W_j$, $n=r+jt$ for $Y_j$ (\cref{p3:lem:gapcheck,p3:lem:gapcheckY}). The thresholds are those under which the
formalisation proves the discrete-series facts it uses: the idempotent property, integrability and the cusp-kernel property (hence
\cref{p3:prop:dsfacts}(d),(e) and \cref{p3:prop:cuspidal}) under the large gap $500n^3$, and moments of order up to $A+1$ under gap
$500n^3+A$; the explicit formal degree of \cref{p3:prop:dsfacts}(c) under gap $500n^3+10n^5$. All parameters of Part~III have gap
$\Delta=2r^8\ge500n^3+10n^5+r^8$ for the relevant $n$, so all three thresholds hold, with moments of order up to $r^8+1$. For the cited
statements below a much smaller gap would do.

\begin{proposition}[\AnalysisTag{REP}\enspace Discrete series facts]\label{p3:prop:dsfacts}
Let $\lambda$ be a Harish-Chandra parameter with the large gap for $\varepsilon$, and let $dg$ be the Haar measure of
\cref{p3:def:measures}(a) on $G_\varepsilon$.
\begin{enumerate}[label=(\alph*)]
\item \textup{(Existence, lowest $K$-type.)} There is a discrete series representation $\pi_\lambda$ of $G_\varepsilon$ with
 Harish-Chandra parameter $\lambda$. Its lowest $K_\varepsilon$-type $\tau_\Lambda$ has highest weight $\Lambda$ (for the compact positive
 roots of $\Delta^+_\lambda$) and occurs with multiplicity one. The centre of the enveloping algebra acts on the smooth vectors of $\pi_\lambda$
 through the infinitesimal character $\chi_\lambda$ attached to $\lambda$.
\item \textup{(The coefficient $c_\lambda$.)} Let $v_\Lambda\in\pi_\lambda$ be a unit highest weight vector of $\tau_\Lambda$. The
 function
 \[
 c_\lambda(g)=\langle v_\Lambda,\pi_\lambda(g)v_\Lambda\rangle\qquad(\text{conjugate-linear in the first variable})
 \]
 is the normalised lowest-$K$-type coefficient of \cref{p3:def:typeform} (this is its definition there); Flensted-Jensen's integral formula
 \cite[Prop.~7.4, p.~295; Thm.~7.10, p.~300]{FlenstedJensen1980} expresses it through principal minors (\cref{p3:gf:fj}, proved in \cref{p3:gf:fjv:subsec}). It satisfies $c_\lambda(1)=1$ and $c_\lambda(g^{-1})=\langle\pi_\lambda(g)v_\Lambda,v_\Lambda\rangle=\overline{c_\lambda(g)}$.
\item \textup{(Schur orthogonality, formal degree.)} $\pi_\lambda$ is square integrable: for $u,u',v,v'\in\pi_\lambda$,
 \[
 \int_{G_\varepsilon}\overline{\langle u',\pi_\lambda(g)u\rangle}\,\langle v',\pi_\lambda(g)v\rangle\,dg=d_\lambda^{-1}\,\langle
 u,v\rangle\,\langle v',u'\rangle,\qquad d_\lambda=\Bigl(\int_{G_\varepsilon}|c_\lambda|^2\Bigr)^{-1}
 \]
 (the case $u=u'=v=v'=v_\Lambda$ is the definition of $d_\lambda$).
 For the measure of \cref{p3:def:measures}(a), $d_\lambda=\prod_{\lambda_i>\lambda_j}(\lambda_i-\lambda_j)\big/\prod_{i=0}^{n-1}i!$ (the
 formalisation proves this for gap $500n^3+10n^5$).
\item \textup{(Integrability, moments.)} $c_\lambda\in L^1(G_\varepsilon)$, i.e.\ $\pi_\lambda$ is integrable. More precisely, if $\lambda$
 has gap $500n^3+A$ ($A\ge0$), then $\int_{G_\varepsilon}|e_\lambda(x)|\,\|x\|^C\,dx<\infty$ for every integer $0\le C\le A+1$, and
 $\|x\|^{A}|e_\lambda(x)|$ is bounded; here $\|x\|$ is the operator norm of the matrix $x\in\U(\diag\varepsilon)\subset\GL_n(\C)$
 ($\|x\|\ge1$). On $G_\infty$, with $\|x\|:=\prod_\tau\|x_\tau\|$, the same holds for $e_\lambda=\prod_\tau e_{\lambda_\tau}$ if every
 $\lambda_\tau$ has gap $500n^3+A$. For $\varsigma$ on $Y_0$ and the $W_j$, and for the parameter of $Y_j$ on $Y_j$, one may take
 $A=r^8$ (\cref{p3:lem:gapcheck,p3:lem:gapcheckY}: $\Delta=2r^8\ge500n^3+r^8$), so all moments of order $C\le r^8+1$ are finite.
\item \textup{(The idempotent.)} The type kernel
 \[
 e_\lambda=d_\lambda\,\overline{c_\lambda},\qquad\text{i.e.}\qquad e_\lambda(g)=d_\lambda\,\langle\pi_\lambda(g)v_\Lambda,v_\Lambda\rangle,
 \]
 satisfies $e_\lambda(g^{-1})=\overline{e_\lambda(g)}$, $e_\lambda\ast e_\lambda=e_\lambda$ and $e_\lambda\ast\delta_x\ast e_\lambda=c_\lambda(x)\,e_\lambda$
 for all $x$. For every unitary representation $(\sigma,H)$ of $G_\varepsilon$, the operator
 $\sigma(e_\lambda)=\int e_\lambda(g)\sigma(g)\,dg$ is the orthogonal projection onto
 \[
 H^{\lambda}:=\{\mathcal I(v_\Lambda):\ \mathcal I\in\Hom_{G_\varepsilon}(\pi_\lambda,H)\},
 \]
 the space of highest weight vectors of weight $\Lambda$ in the $\tau_\Lambda$-isotypic part of the $\pi_\lambda$-isotypic subspace of
 $H$. In particular $\pi_\lambda(e_\lambda)$ is the orthogonal projection onto $\C v_\Lambda$.
\end{enumerate}
The same holds for $G_\infty=\prod_{\tau\in\Phi}G_{\varepsilon}$ and a family $\lambda=(\lambda_\tau)$, with
$\pi_\lambda=\boxtimes_\tau\pi_{\lambda_\tau}$, $c_\lambda=\prod_\tau c_{\lambda_\tau}$, $d_\lambda=\prod_\tau d_{\lambda_\tau}$ and the
type kernel $e_\lambda=\prod_\tau e_{\lambda_\tau}$ of \cref{p3:def:typeform}.
\end{proposition}

\emph{Citations.} (a)--(c): the class $\pi_\lambda$ of $\mathrm{SU}(p,q)$ is fixed by Atiyah--Schmid's statement of Harish-Chandra's theorem
\cite[Thm.~(8.1), p.~41]{AtiyahSchmid1977}, which prints its character on the compact Cartan subgroup with the Weyl denominator; existence and
uniqueness, Schur orthogonality, the infinitesimal character $\chi_\lambda$ in the normalisation stated in (a), the lowest $K$-type and the contragredient are
derived from it, from their Theorem~(8.5) and from items proved in Knapp's book in \cref{p3:gf:dsparam:facts} (base items (B1)--(B4) before
\cref{p3:gf:sutou}); the passage to $\U(p,q)$ is \cref{p3:gf:sutou}. Atiyah and Schmid's proofs import Harish-Chandra's theory of invariant eigendistributions,
which they quote; where \TheDocument{} itself uses that a character is a function on the regular set, it cites \cite[Thm.~10.25, p.~356]{Knapp1986}
(before \cref{p3:gf:dsparam:ident}). Harish-Chandra's own class
\cite[Thm.~16, p.~96]{HarishChandra1966} is defined through a denominator not printed in the opened papers and is not used (\cref{p3:gf:dsparam:dict}(6)).
The explicit formal degree in (c) is Atiyah--Schmid's \cite[Thm.~(8.1), p.~41, with the normalisation of pp.~12--13]{AtiyahSchmid1977}, used as in Part~V,
Proposition~\xref{p5:B2a:prop:HC}.

\emph{The parametrisation of the discrete series of $\mathrm{SU}(p,q)$.} The discrete series facts used in \ThisDocument{} (\cref{p3:prop:dsfacts},
the base items (B1)--(B4) before \cref{p3:gf:sutou}, and the item (DSc)) concern one class of representations of $G^1\cong\mathrm{SU}(p,q)$ for each
parameter, and they are taken from several sources. Each source fixes its class through the character on the compact Cartan subgroup. Harish-Chandra's
own papers do this through a denominator $\Delta$ that is defined in his earlier papers and is not printed in the opened ones; so a class taken from
Harish-Chandra cannot be matched with a class taken from another source without that unprinted definition. We therefore \emph{define} the class through
Atiyah and Schmid's statement of Harish-Chandra's theorem, which prints the character with the Weyl denominator, and we derive from it, with the
items of Knapp's book that are proved there, every property that \TheDocument{} uses. The sources that use the same printed parametrisation
(Hecht--Schmid, Miliči\'c, Knapp's Theorem~12.7) are then matched by \cref{p3:gf:dsparam:ident}.

\emph{Notation.} As in \cref{p3:gf:sutou}: $n=p+q\ge2$, $G^1=G_\varepsilon\cap\mathrm{SL}_n(\C)$, $K^1$, the diagonal torus $B=T^1$ (a compact Cartan subgroup,
contained in $K^1$), the lattice $L$ of differentials of characters of $B$, and for $\nu\in L$ the character $\xi_\nu$ of $B$. For a regular $\nu\in L$
let $\Delta^+_\nu=\{\alpha:\langle\nu,\alpha\rangle>0\}$ and
\[
D_\nu=\prod_{\alpha\in\Delta^+_\nu}\bigl(\xi_{\alpha/2}-\xi_{-\alpha/2}\bigr)=\xi_{\rho_\nu}\prod_{\alpha\in\Delta^+_\nu}(1-\xi_{-\alpha}),\qquad
N_\nu=\sum_{w\in W}\varepsilon(w)\,\xi_{w\nu},
\]
where $\rho_\nu$ is the half sum of $\Delta^+_\nu$ (an element of $L$, since $\mathrm{SL}_n(\C)$ is simply connected; so $D_\nu$ is a function on $B$),
$W$ is the Weyl group of $B$ in $G^1$ (the normaliser of $B$ modulo $B$), which acts on $\mathfrak t^1$ as the group $W_K$ of
\cref{p3:gf:sutou}(ii), and $\varepsilon(w)=\det w$. For two positive systems the two products differ by a sign (reversing one root changes one factor
by $-1$). $B'$ denotes the set of regular elements of $B$, i.e.\ $D_\nu\ne0$; its complement is a finite union of proper closed subtori, so $B'$ is
dense and open in $B$. $q_1=\frac12\dim G^1/K^1=pq$.

\emph{Base items.} Atiyah and Schmid work with a connected semisimple Lie group with finite centre \cite[\S2, p.~5]{AtiyahSchmid1977} and a compact Cartan
subgroup $H$ (\S8, p.~41; $G$ need not be linear, p.~44); their lattice $\Lambda_\rho$ is the lattice of differentials of characters of $H$ translated by the half sum of the positive roots
\cite[p.~41]{AtiyahSchmid1977}. For $G^1$, $H=B$ and the half sum of the positive roots lies in $L$, so $\Lambda_\rho=L$, and every regular $\lambda^1$ of
\cref{p3:gf:sutou}(ii) is a nonsingular element of $\Lambda_\rho$.
\begin{enumerate}[label=(AS\arabic*),leftmargin=3.2em]
\item \cite[Thm.~(8.1), p.~41]{AtiyahSchmid1977}. For every nonsingular $\nu\in L$ there is exactly one invariant eigendistribution $\Theta_\nu$ on $G^1$
 which is bounded at infinity and satisfies
 \[
 \Theta_\nu\big|_{B'}=(-1)^{q_1}\,N_\nu/D_\nu .
 \]
 Every such $\Theta_\nu$ is the character of a discrete series representation, whose formal degree is
 $\prod_{\alpha\in\Delta^+_\nu}\langle\alpha,\nu\rangle/\langle\rho_\nu,\alpha\rangle$ for the Haar measure normalised on \cite[pp.~12--13]{AtiyahSchmid1977}
 (mass one on $K^1$ and on the compact dual); and every discrete series character is one of the $\Theta_\nu$.
\item \cite[p.~41, after Thm.~(8.1)]{AtiyahSchmid1977}. $\Theta_\nu=\Theta_{\nu'}$ if and only if $\nu'\in W\nu$.
\item \cite[Thm.~(8.5), p.~42]{AtiyahSchmid1977}. In the restriction to $K^1$ of the discrete series representation with character $\Theta_\nu$, the
 irreducible $K^1$-module of highest weight $\nu+\rho_n-\rho_c$ occurs exactly once, and every irreducible constituent has a highest weight
 $\nu+\rho_n-\rho_c+A$, $A$ a sum of roots in $\Delta^+_\nu$; here $\rho_c$, $\rho_n$ are the half sums of the compact and of the noncompact roots in
 $\Delta^+_\nu$, and highest weights are taken for the compact roots in $\Delta^+_\nu$ \cite[(8.3), (8.4), p.~42]{AtiyahSchmid1977}.
\end{enumerate}
Atiyah and Schmid prove (AS1) and (AS3) on pp.~42--48 (the proof of (8.1) is completed on p.~47, that of (8.5) on pp.~47--48), with
Zuckerman's tensoring lemma, which they prove (Lemma~(8.10), p.~44). Their proofs import results that they quote: Harish-Chandra's
regularity theorem \cite[\S6, p.~29]{AtiyahSchmid1977}, his matching conditions (\S7, pp.~35 and~39), and the foundational results listed on
pp.~2--3; following our rule on citations these are recorded, not marked. Where \ThisDocument{} itself uses that a character is a function on the
regular set, we take it from \cite[Thm.~10.25, p.~356]{Knapp1986}: the global character of an irreducible admissible representation of
$G^1$ is given on the regular set by a real-analytic, conjugation-invariant function; ``the character restricted to $B'$'' always means the
restriction of that function. By (AS1), for $\Theta_\nu$ this function is $(-1)^{q_1}N_\nu/D_\nu$ on $B'$. (The explicit
coefficient formula, item (b) of \cref{p3:prop:dsfacts}, is Flensted-Jensen's, see \cref{p3:gf:dsparam:dict}(4); the integrability, item (d), is proved from it (\cref{p3:gf:decay}, Part~III); Miliči\'c's criterion, \cref{p3:gf:dsparam:dict}(2), is not used.)

From Knapp's book we use, all proved there, for the linear connected semisimple group $G^1$: an irreducible unitary representation is admissible
\cite[Thm.~8.1, p.~205]{Knapp1986} (Knapp omits the proofs of his Lemmas~8.2 and~8.3, used in that proof; they are the Kaplansky--Kolchin lemma on
standard identities and von Neumann's density theorem, proved in Garrett's lecture notes \cite[\S\S1, 3]{Garrett2009adm}, read), and $Z(\mathfrak g_\C)$ acts on its $K$-finite vectors by scalars \cite[Cor.~8.14, p.~214]{Knapp1986}; the
Harish-Chandra homomorphism $\gamma$ and its values $\gamma(Z)\in U(\mathfrak t^1_\C)$, invariant under $W(\mathfrak b_\C:\mathfrak g_\C)$ and independent of the
positive system \cite[Lemma~8.17, p.~219; (8.24), (8.25), Thm.~8.18 and the parts of its proof on invariance and independence, p.~220]{Knapp1986} (the
surjectivity in Thm.~8.18, proved there only for $\mathfrak{gl}(n,\C)$, and Thm.~8.19, stated without proof, are not used), and
$\chi_\mu(Z)=\mu(\gamma(Z))$ \cite[(8.32), p.~224]{Knapp1986};
infinitesimally equivalent irreducible unitary representations are unitarily equivalent \cite[Cor.~9.2, p.~282]{Knapp1986}; the global characters of
infinitesimally inequivalent irreducible admissible representations are linearly independent \cite[Thm.~10.6, p.~336]{Knapp1986}; Schur orthogonality
\cite[Prop.~9.6, (9.4), p.~284]{Knapp1986}; and the differential equation satisfied by the numerator of an irreducible character on a Cartan subgroup \cite[(10.57), (10.58), p.~369]{Knapp1986},
with his Weyl denominator $D_B=\xi_\delta\prod_{\alpha>0}(1-\xi_{-\alpha})$ for a positive system \cite[p.~365]{Knapp1986}, which is $\pm D_\nu$. ((10.58) is
derived on pp.~368--369 from \cite[Prop.~10.24, p.~355; Lemma~10.32, p.~364; Thm.~10.33, p.~365]{Knapp1986} and the scalar action of $Z(\mathfrak g_\C)$; it
does not use Thm.~8.19 or Thm.~10.36; the function on the regular set is that of Thm.~10.25.)

\begin{lemma}[\AnalysisTag{REP}\enspace Identification by the character on $B$]\label{p3:gf:dsparam:ident}
Let $\mu\in L$ be regular. For each such $\mu$ fix a discrete series representation $\omega(\mu)$ of $G^1$ with character $\Theta_\mu$ \textup{(AS1)}. Let $\pi$ be an
irreducible unitary representation of $G^1$ with square-integrable matrix coefficients, whose global character, restricted to $B'$, is $c\,N_\mu/D_\mu$ for
some constant $c\ne0$. Then $\pi$ is unitarily equivalent to $\omega(\mu)$. Moreover $\omega(\mu)\cong\omega(\mu')$ if and only if $\mu'\in W\mu$.
\end{lemma}

\begin{proof}
By the last assertion of (AS1) (Atiyah and Schmid's discrete series are the irreducible
subrepresentations of $L^2(G^1)$, p.~1, which are the irreducible unitary representations with square-integrable coefficients by
\cite[Prop.~9.6, (i)$\Leftrightarrow$(iii), p.~284]{Knapp1986}), the character of $\pi$ is $\Theta_\nu$ for some regular $\nu\in L$. On $B'$ this gives $(-1)^{q_1}N_\nu/D_\nu=cN_\mu/D_\mu$; as
$D_\nu=\pm D_\mu$, $N_\nu=c'N_\mu$ on $B'$ with $c'=\pm(-1)^{q_1}c\ne0$, hence on $B$ by continuity and density. Since $\mu$ is regular, the $w\mu$ ($w\in W$) are
distinct (an element of $W$ fixing a regular element is $1$), so $N_\mu$ is a combination of distinct characters of the compact torus $B$ with coefficients
$\pm1$; the same holds for $N_\nu$. Distinct characters of $B$ are linearly independent (they are orthogonal in $L^2(B)$). Hence $\{w\nu\}=\{w\mu\}$, $\nu\in W\mu$,
and $\Theta_\nu=\Theta_\mu$ by (AS2). So $\pi$ and $\omega(\mu)$ have the same global character; by \cite[Thm.~10.6]{Knapp1986} they are infinitesimally
equivalent (both are irreducible and admissible, \cite[Thm.~8.1]{Knapp1986}), and by \cite[Cor.~9.2]{Knapp1986} unitarily equivalent. For the last
statement: equivalent representations have the same character, so $\omega(\mu)\cong\omega(\mu')$ gives $\Theta_\mu=\Theta_{\mu'}$ and $\mu'\in W\mu$ by (AS2); the
converse is the first part, applied to $\pi=\omega(\mu')$, whose character on $B'$ is $(-1)^{q_1}N_{\mu'}/D_{\mu'}=\pm(-1)^{q_1}N_\mu/D_\mu$ when $\mu'=w\mu$
($N_{w\mu}=\varepsilon(w)N_\mu$, $D_{w\mu}=\pm D_\mu$).
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The discrete series facts for $\mathrm{SU}(p,q)$]\label{p3:gf:dsparam:facts}
Let $\lambda^1\in L$ be regular, $\Lambda^1=\lambda^1+\rho^1_n-\rho^1_c$ for the positive system $\Delta^+_\lambda$, and $\omega=\omega(\lambda^1)$ on $H$ as in
\cref{p3:gf:dsparam:ident}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(B1)} $\omega$ is an irreducible unitary representation of $G^1$ with square-integrable coefficients, and $\omega(\lambda^1)\cong\omega(\nu^1)$ if and only
 if $\nu^1\in W\lambda^1$.
\item \textup{(B2)} For a Haar measure $dg_1$ on $G^1$ there is $d^1>0$ with
 $\int_{G^1}\overline{\langle u',\omega(g_1)u\rangle}\,\langle v',\omega(g_1)v\rangle\,dg_1=(d^1)^{-1}\langle u,v\rangle\langle v',u'\rangle$ for all $u,u',v,v'\in H$; for
 the Haar measure of \textup{(AS1)}, $d^1=\prod_{\alpha\in\Delta^+_\lambda}\langle\alpha,\lambda^1\rangle/\langle\rho_{\lambda^1},\alpha\rangle$.
\item \textup{(B3)} The centre $\mathfrak z^1$ of $U(\mathfrak{sl}_n(\C))$ acts on the $K^1$-finite vectors of $\omega$, and on its smooth vectors, by $\chi^1_{\lambda^1}$, the
 character by which $\mathfrak z^1$ acts on a highest weight vector of weight $\nu^1$ for a Borel subalgebra $\mathfrak b\supset\mathfrak t^1_\C$ with
 $\nu^1+\rho^1_{\mathfrak b}=\lambda^1$.
\item \textup{(B4)} The $K^1$-type of highest weight $\Lambda^1$ (for the compact roots in $\Delta^+_\lambda$) occurs in $\omega$ with multiplicity one, every $K^1$-type
 of $\omega$ has a highest weight $\Lambda^1+A$ with $A$ a sum of roots in $\Delta^+_\lambda$, and no $K^1$-type of highest weight $\Lambda^1-\beta$ occurs, for $\beta$ a
 positive noncompact root.
\item \textup{(DSc)} The conjugate representation $\bar\omega$ on $\overline H$ ($\langle\bar a,\bar b\rangle=\langle b,a\rangle$) is unitarily equivalent to
 $\omega(-\lambda^1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is (AS1) and \cref{p3:gf:dsparam:ident}.

(ii) $\omega$ is irreducible, unitary, with square-integrable coefficients, so \cite[Prop.~9.6, (9.4), p.~284]{Knapp1986} gives $d>0$ with
$\int_{G^1}(\omega(x)u_1,v_1)\overline{(\omega(x)u_2,v_2)}\,dx=d^{-1}(u_1,u_2)\overline{(v_1,v_2)}$, for Knapp's inner product $(\cdot,\cdot)$, linear in the first
variable. With $\langle a,b\rangle=(b,a)$, $u_1=u$, $v_1=u'$, $u_2=v$, $v_2=v'$, the left side of (B2) is the complex conjugate of Knapp's, and
$\overline{d^{-1}(u,v)\overline{(u',v')}}=d^{-1}\langle u,v\rangle\langle v',u'\rangle$. The constant $d^1=d$ is the formal degree, given by (AS1) for that Haar measure.

(iii) By \cite[Thm.~8.1, Cor.~8.14]{Knapp1986}, $Z(\mathfrak g_\C)$ ($\mathfrak g_\C=\mathfrak{sl}_n(\C)$, so $Z(\mathfrak g_\C)=\mathfrak z^1$) acts on the
$K^1$-finite vectors of $\omega$ by scalars $\chi(z)$, and the global character $\Theta_{\lambda^1}$ of $\omega$ satisfies $z\Theta_{\lambda^1}=\chi(z)\Theta_{\lambda^1}$
\cite[Prop.~10.24, p.~355]{Knapp1986}. By \cite[Thm.~10.25, p.~356]{Knapp1986} it is a
real-analytic function on the regular set, by (AS1) equal to $(-1)^{q_1}N_{\lambda^1}/D_{\lambda^1}$ on $B'$, and its numerator on $B$ in the sense of \cite[(10.57), p.~369]{Knapp1986},
$\tau_B=D_B\Theta_{\lambda^1}$ on $B'$, is $c\sum_{w\in W}\varepsilon(w)\xi_{w\lambda^1}$ with $c=\pm(-1)^{q_1}$, since $D_B=\pm D_{\lambda^1}$. By \cite[(10.58), p.~369]{Knapp1986},
$\gamma(z)\tau_B=\chi(z)\tau_B$ on $B'$, where $\gamma(z)\in U(\mathfrak t^1_\C)$ acts by left-invariant differentiation. An element $u$ of $U(\mathfrak t^1_\C)=S(\mathfrak t^1_\C)$
acts on $\xi_\nu$ by the scalar $u(\nu)$ (each $H\in\mathfrak t^1$ acts by $\nu(H)$), and $\gamma(z)(w\lambda^1)=\gamma(z)(\lambda^1)$ for $w\in W\subset W(\mathfrak b_\C:\mathfrak g_\C)$
(invariance in Thm.~8.18). So $\gamma(z)\tau_B=\lambda^1(\gamma(z))\tau_B$, and $(\chi(z)-\lambda^1(\gamma(z)))\tau_B=0$ on $B'$. As $\tau_B$ is a non-zero combination of distinct
characters (the $w\lambda^1$ are distinct), it does not vanish identically on the dense set $B'$; hence $\chi(z)=\lambda^1(\gamma(z))=\chi_{\lambda^1}(z)$ \cite[(8.32)]{Knapp1986}. \emph{The normalisation.}
$\chi_{\lambda^1}(Z)=\lambda^1(\gamma(Z))$ \cite[(8.32), p.~224]{Knapp1986}, and $\gamma(Z)(\nu+\delta)=\gamma'_{\Delta^+}(Z)(\nu)$ \cite[(8.24), (8.25), p.~220]{Knapp1986},
where $\delta$ is the half sum of $\Delta^+$ and $\gamma'_{\Delta^+}(Z)$ is the $U(\mathfrak t^1_\C)$-component of $Z$ in $U(\mathfrak t^1_\C)\oplus\sum_{\alpha\in\Delta^+}U(\mathfrak g_\C)E_\alpha$
\cite[Lemma~8.17, p.~219]{Knapp1986}; $\gamma$ does not depend on $\Delta^+$ \cite[Thm.~8.18, p.~220]{Knapp1986}. Hence $Z$ acts on a vector $x$ of weight $\nu$ killed
by the $E_\alpha$, $\alpha\in\Delta^+$, by $\gamma'_{\Delta^+}(Z)(\nu)=\chi_{\nu+\delta}(Z)$: with $\Delta^+$ the positive system of $\mathfrak b$ and $\nu+\rho_{\mathfrak b}=\lambda^1$
this is the character $\chi^1_{\lambda^1}$ of the statement. \emph{Smooth vectors.} For a smooth vector $v$, a $K^1$-finite vector $w$ and $z\in\mathfrak z^1$,
$\langle d\omega(z)v,w\rangle=\langle v,d\omega(z^*)w\rangle=\chi^1_{\lambda^1}(z^*)\langle v,w\rangle$, where $z\mapsto z^*$ is the conjugate-linear
anti-automorphism of $U(\mathfrak g_\C)$ with $X^*=-\bar X$ for $X\in\mathfrak g_\C$ (conjugation with respect to $\mathfrak{su}(\varepsilon)$), so that
$\langle d\omega(Y)u,w\rangle=\langle u,d\omega(Y^*)w\rangle$ for smooth $u,w$ (differentiate $\langle\omega(\exp tX)u,w\rangle=\langle u,\omega(\exp(-tX))w\rangle$ for $X$ real and
extend); $z^*\in\mathfrak z^1$. The $K^1$-finite vectors are dense and, since $\langle\cdot,\cdot\rangle$ is conjugate-linear in the first variable, $d\omega(z)v=\overline{\chi^1_{\lambda^1}(z^*)}\,v$; taking $v$ $K^1$-finite shows
$\overline{\chi^1_{\lambda^1}(z^*)}=\chi^1_{\lambda^1}(z)$.

(iv) The first two assertions are (AS3) with $\nu=\lambda^1$ (the roots, $\rho_c$ and $\rho_n$ of (AS3) are those of $\Delta^+_\lambda$ restricted to $\mathfrak t^1$). If the
$K^1$-type $\Lambda^1-\beta$ occurred, then $-\beta=A$ would be a sum of roots in $\Delta^+_\lambda$ (possibly empty); pairing with $\lambda^1$ gives
$\langle A,\lambda^1\rangle\ge0>\langle-\beta,\lambda^1\rangle$, a contradiction.

(v) $\bar\omega$ is irreducible and unitary, and its coefficients are the complex conjugates of those of $\omega$, so it has square-integrable coefficients. For
$f\in C_c^\infty(G^1)$, $\bar\omega(f)$ is the conjugate of the operator $\omega(\bar f)$, so $\operatorname{tr}\bar\omega(f)=\overline{\operatorname{tr}\omega(\bar f)}$: the
character of $\bar\omega$ is the function $\overline{\Theta_{\lambda^1}}$ on the regular set. On $B'$, $|\xi_\nu|=1$ gives $\overline{\xi_\nu}=\xi_{-\nu}$, so
$\overline{N_{\lambda^1}}=N_{-\lambda^1}$ and $\overline{D_{\lambda^1}}=\prod_{\alpha\in\Delta^+_\lambda}(\xi_{-\alpha/2}-\xi_{\alpha/2})=D_{-\lambda^1}$, because
$\Delta^+_{-\lambda}=-\Delta^+_\lambda$. Hence the character of $\bar\omega$ on $B'$ is $(-1)^{q_1}N_{-\lambda^1}/D_{-\lambda^1}$, and \cref{p3:gf:dsparam:ident} with
$\mu=-\lambda^1$ (regular, in $L$) gives $\bar\omega\cong\omega(-\lambda^1)$.
\end{proof}

\begin{remark}[Other sources and their parametrizations]\label{p3:gf:dsparam:dict}
(1) \emph{Hecht--Schmid} define their discrete series character by the same formula \cite[(2.3), p.~132]{HechtSchmid1975} (they take it from
Harish-Chandra); by \cref{p3:gf:dsparam:ident}, their $\pi_\lambda$ is $\omega(\lambda^1)$. They are no longer needed for (B4), which is (AS3).
(2) \emph{Miliči\'c} uses ``Harish-Chandra's parametrisation'' \cite[p.~59]{Milicic1977}, and in the proof of his Theorem~2 he identifies the character
$\Theta_\lambda$ of $\pi_\lambda$ with Hecht--Schmid's $\Theta(\Psi,\lambda)$ \cite[p.~86]{Milicic1977}, i.e.\ with the formula of (1); so his $\pi_\lambda$ is
$\omega(\lambda^1)$ by \cref{p3:gf:dsparam:ident}, and his integrability criterion \cite[Part~III, \S3, Cor.\ of Thm.~1, p.~84]{Milicic1977} applies to
$\omega(\lambda^1)$. (His reduction of Theorem~1 to Theorem~2, p.~85, uses ``an unpublished result of Harish-Chandra''; that point concerns the proof of his theorem, not the parametrisation; his theorem is not used, \cref{p3:gf:kfin:rem}.)
(3) \emph{Knapp's Theorem~12.7(a)} \cite[p.~436]{Knapp1986} gives the same numerator for his $\pi_\lambda$; where \TheDocument{} uses the character of a discrete series
on the compact Cartan subgroup (the transfer, \cref{p3:sec:transfer}), the formula is (AS1), proved by Atiyah and Schmid; Knapp's Theorem~12.7 itself is stated for
the classes of his Theorem~9.20, which for our parameters are not available with proof (see (5)).
(4) \emph{Flensted-Jensen} attaches to $\lambda$ ``the discrete series representation with Harish-Chandra's parameter $\lambda$'' \cite[p.~299, (7.12)]{FlenstedJensen1980},
and takes the properties he uses for it from Hecht--Schmid \cite[Thm.~7.9 and its proof, p.~300]{FlenstedJensen1980}, i.e.\ in the parametrisation of (1); so
his $\omega_\lambda$ is read as $\omega(\lambda^1)$. His identification of the representation generated by his function with $\omega_\lambda$ (Thm.~7.10, p.~300) rests,
for parameters that are not far from all walls (ours are close to the compact walls), on his Theorem~7.9, which he takes from Hecht--Schmid, Schmid, Wallach and
Enright; this is the point already recorded where Flensted-Jensen's formula is used (\cref{p3:gf:fj}, Part~VI's opening). Through \cref{p3:prop:dsfacts}(d) (\cref{p3:gf:kfin} and Part~III) it is on the path of Theorem~A as well; Flensted-Jensen's
Theorem~7.10 is proved in his paper from his Theorem~7.9, which he takes from published work of Hecht--Schmid, Schmid, Wallach and Enright (recorded, not
marked).
(5) \emph{Why not Knapp's own parametrization.} Knapp constructs $\pi_\lambda$ in Theorem~9.20 \cite[p.~310]{Knapp1986}, but proves the square integrability
of his function (Lemma~9.21(c)) only when $\langle\lambda,\alpha\rangle$ is sufficiently large for \emph{every} positive root $\alpha$, compact ones included
\cite[p.~317]{Knapp1986}, the general case being referred to the bibliographical notes \cite[p.~319, Remarks]{Knapp1986}. The parameters of \ThisDocument{} have
compact differences equal to $1$ (the small entries $\frac k2-1-i$ of \cref{p3:lem:gapcheck}). His exhaustion theorem \cite[Thm.~12.21, pp.~454--455]{Knapp1986}
uses Theorem~9.20 for all parameters and his Theorem~12.6 \cite[p.~432]{Knapp1986}. So Knapp's class is not available, with proof, for our parameters.
(6) \emph{Harish-Chandra's class.} Harish-Chandra's $\omega(\lambda)$ \cite[Thm.~16, p.~96]{HarishChandra1966} is defined by $\Theta_\lambda=\Delta^{-1}\sum_s\varepsilon(s)\xi_{s\lambda}$
on $B'$ \cite[Thm.~3, p.~289]{HarishChandra1965} with $\Delta$ not printed there; it coincides with $\omega(\lambda^1)$ if and only if $\Delta=\pm D_{\lambda^1}$ (by
\cref{p3:gf:dsparam:ident} and Harish--Chandra's exhaustion), which Warner and Hecht--Schmid state without proof. \TheDocumentCap{} no longer uses Harish-Chandra's
class; it still uses parametrisation-free results of his paper (Lemma~80 and Theorem~11), which hold for every discrete series.
\end{remark}

\emph{Route.} (1) What the source proves: Atiyah--Schmid's Theorems~(8.1) and~(8.5) are Harish-Chandra's existence and character theorem, with the formal
degree, and the weak form of Blattner's conjecture. (2) What is changed: the class is fixed by their printed formula rather than by Harish-Chandra's
labelling; the infinitesimal character is not taken from a source but derived from the formula through Knapp's differential equation (10.58) for the
numerator, which fixes its normalisation by Knapp's explicit Harish-Chandra homomorphism; the contragredient is derived from the formula instead of from Harish-Chandra's identity
of \S35. (3) Proved here: \cref{p3:gf:dsparam:ident,p3:gf:dsparam:facts}. The alternatives were: Harish-Chandra's class together with the unprinted
identity $\Delta=\pm D$ (stated without proof by Warner and Hecht--Schmid), or Knapp's Theorem~9.20 (not proved for our parameters, (5)).

\emph{Passage from $\mathrm{SU}(p,q)$ to $\U(p,q)$.} The cited theorems are stated (and used here) for connected semisimple groups; $G_\varepsilon$ is reductive with
centre $Z\cong\U(1)$. The following lemma makes the passage explicit. It \emph{defines} $\pi_\lambda$ and proves the facts on $G_\varepsilon$ from the
cited facts on $\mathrm{SU}(p,q)$, which are listed as (B1)--(B4).

\emph{Notation.} Let $G^1=G_\varepsilon\cap\mathrm{SL}_n(\C)\cong\mathrm{SU}(p,q)$, $K^1=K_\varepsilon\cap G^1$, $T^1=T_\varepsilon\cap G^1$ (diagonal, determinant one),
$Z=\{zI_n:|z|=1\}$ with the Haar probability measure $dz$, and $\mu_n=\{\zeta:\zeta^n=1\}$. Let $\mathfrak t$ be the diagonal subalgebra of $M_n(\C)$ and
$\mathfrak t^1\subset\mathfrak t$ its trace-zero part; a vector $\mu\in\C^n$ is the linear form $H\mapsto\sum_i\mu_iH_{ii}$ on $\mathfrak t$, and $\mu^1$
denotes its restriction to $\mathfrak t^1$; thus $\mu^1=\nu^1$ if and only if $\mu-\nu\in\C(1,\dots,1)$. For $\mu\in\Z^n$ let
$\xi_\mu(\diag(t_1,\dots,t_n))=\prod_it_i^{\mu_i}$ be the character of $T_\varepsilon$ of weight $\mu$. Let $W_K$ be the group of permutations $\sigma$ of
$\{1,\dots,n\}$ with $\varepsilon_{\sigma(i)}=\varepsilon_i$, acting on $\C^n$ by permuting coordinates. For a Harish-Chandra parameter $\lambda$ put
\[
s_\lambda=\sum_i\lambda_i\in\Z,\qquad \lambda'=\lambda-\tfrac{s_\lambda}n(1,\dots,1)\quad(\text{the trace-zero part; }\lambda'^1=\lambda^1);
\]
$s_\lambda$ is an integer because $\lambda_i\in\frac{n-1}2+\Z$ and $n\cdot\frac{n-1}2\in\Z$. Every root $e_i-e_j$ has coordinate sum $0$, hence so have
$\rho$, $\rho_c$, $\rho_n=\rho-\rho_c$, and
\begin{equation}\label{p3:gf:sutou:eq:sum}
\textstyle\sum_i\Lambda_i=\sum_i\lambda_i=s_\lambda\qquad(\Lambda=\lambda+\rho_n-\rho_c).
\end{equation}
Also $\lambda+\rho\in\Z^n$ (the entries of $\rho$ are a permutation of $\frac{n-1}2,\frac{n-3}2,\dots,\frac{1-n}2$), and $2\rho_c\in\Z^n$, so
$\Lambda\in\Z^n$ is a weight of $T_\varepsilon$.

\emph{Base items for $G^1$.} Let $n\ge2$. $G^1$ is a connected semisimple linear group with finite centre, acceptable, with compact Cartan subgroup
$B=T^1$ and maximal compact subgroup $K^1$; these are the hypotheses of \cref{p3:gf:dsparam:ident,p3:gf:dsparam:facts}, which define the class $\omega(\lambda^1)$
(through Atiyah--Schmid's Theorem~(8.1)) and prove (B1)--(B4). These statements include the case $pq=0$, where $G^1=\mathrm{SU}(n)$ is compact, $K^1=G^1$, $W_G=W_K=S_n$ and there are no
noncompact roots. In that case (B1)--(B4) are also the elementary Cartan--Weyl theory: $\omega(\lambda^1)$ is the irreducible
representation of highest weight $\lambda^1-\rho^1=\Lambda^1$ for $\Delta^+_\lambda$ (theorem of the highest weight, Weyl's character
formula); (B2) is Schur orthogonality for compact groups with $d^1=\dim\omega/\operatorname{vol}(G^1)$; (B3) is the action of
$\mathfrak z^1$ on a highest weight vector; and (B4) holds because $\omega$ is itself the irreducible $K^1$-type $\Lambda^1$. The roots of $(\mathfrak{sl}_n(\C),\mathfrak t^1)$ are the restrictions of the $e_i-e_j$; for a parameter $\lambda$ we use on
$\mathfrak t^1$ the positive system $\Delta^+_\lambda$ (restricted), and $\rho^1,\rho^1_c,\rho^1_n$ are the restrictions of $\rho,\rho_c,\rho_n$.
We use, for $G^1$ and $\lambda^1$ regular in the lattice $L$ of differentials of characters of $B$:
\begin{enumerate}[label=(B\arabic*)]
\item \emph{(Existence and uniqueness.)} There is an irreducible unitary representation $\omega(\lambda^1)$ of $G^1$ with square-integrable
 coefficients (a discrete series representation), the class of \cref{p3:gf:dsparam:ident}, whose character on the regular elements of $B$ is
 $(-1)^{q_1}\sum_{w\in W}\varepsilon(w)\xi_{w\lambda^1}/D_{\lambda^1}$ ($q_1=pq$; Atiyah--Schmid's Theorem~(8.1)); and $\omega(\lambda^1)\cong\omega(\nu^1)$ if and only if
 $\lambda^1,\nu^1$ are conjugate under $W_G=\tilde B/B$, $\tilde B$ the normaliser of $B$ in $G^1$ (\cref{p3:gf:dsparam:facts}(i)).
\item \emph{(Schur orthogonality.)} For $\omega=\omega(\lambda^1)$ on $H$ and a Haar measure $dg_1$ on $G^1$ there is $d^1>0$ with
 $\int_{G^1}\overline{\langle u',\omega(g_1)u\rangle}\,\langle v',\omega(g_1)v\rangle\,dg_1=(d^1)^{-1}\langle u,v\rangle\langle v',u'\rangle$ for all $u,u',v,v'\in H$
 (\cref{p3:gf:dsparam:facts}(ii), from \cite[Prop.~9.6, (9.4), p.~284]{Knapp1986}).
\item \emph{(Infinitesimal character.)} The centre $\mathfrak z^1$ of $U(\mathfrak{sl}_n(\C))$ acts on the smooth vectors of $\omega(\lambda^1)$ by the
 character $\chi^1_{\lambda^1}$, the scalar by which $\mathfrak z^1$ acts on a highest weight vector of weight $\nu^1$ for a Borel subalgebra
 $\mathfrak b\supset\mathfrak t^1$ with $\nu^1+\rho^1_{\mathfrak b}=\lambda^1$ (\cref{p3:gf:dsparam:facts}(iii), derived from the character formula of (B1) through
 the differential equation \cite[(10.58), p.~369]{Knapp1986} for its numerator).
\item \emph{(Lowest $K^1$-type.)} The $K^1$-type of highest weight $\Lambda^1=\lambda^1+\rho^1_n-\rho^1_c$ for the compact roots of $\Delta^+_\lambda$ occurs
 in $\omega(\lambda^1)$ with multiplicity one, and no $K^1$-type of highest weight $\Lambda^1-\beta$ ($\beta$ positive noncompact) occurs
 (\cref{p3:gf:dsparam:facts}(iv), from \cite[Thm.~(8.5), p.~42]{AtiyahSchmid1977}; Blattner's formula \cite[Thm.~(1.3), p.~130]{HechtSchmid1975}, with the
 computation after this lemma, gives the multiplicity one as well).
\end{enumerate}

\begin{lemma}[\AnalysisTag{REP}\,\AnalysisTag{ANA}\enspace From $\mathrm{SU}(p,q)$ to $\U(p,q)$]\label{p3:gf:sutou}
Let $\lambda$ be a Harish-Chandra parameter for $\varepsilon$ (no gap is needed), $s=s_\lambda$, and $\Lambda=\lambda+\rho_n-\rho_c$.
\begin{enumerate}[label=(\roman*)]
\item $G_\varepsilon=Z\,G^1$, $K_\varepsilon=Z\,K^1$, $T_\varepsilon=Z\,T^1$ and $Z\cap G^1=\mu_nI_n$. The map $m(z,g_1)=zg_1$ is a surjective homomorphism
 $Z\times G^1\to G_\varepsilon$ with kernel $\{(\zeta,\zeta^{-1}I_n):\zeta\in\mu_n\}$; it is proper and a local diffeomorphism. There is $\kappa>0$ (depending
 only on the Haar measures) with $\int_{G_\varepsilon}F\,dg=\kappa\int_Z\int_{G^1}F(zg_1)\,dg_1\,dz$ for every Borel $F\ge0$ and every $F\in L^1(G_\varepsilon)$;
 if $F(zg)=F(g)$ for $z\in Z$, then $\int_{G_\varepsilon}F\,dg=\kappa\int_{G^1}F\,dg_1$.
\item \textup{(Parameter.)} Let $n\ge2$. Then $\lambda^1$ is regular and lies in $L$; the group $W_G$ of \textup{(B1)} acts on $\mathfrak t^1$ through $W_K$, and
 every $\sigma\in W_K$ occurs. Hence the class $\omega(\lambda^1)$ determines $\lambda^1$ exactly up to $W_K$. For $w\in W_K$: $\Delta^+_{w\lambda}=w\Delta^+_\lambda$,
 compact roots go to compact roots, $\Lambda(w\lambda)=w\Lambda(\lambda)$, and the gap conditions of \cref{p3:def:gap} and Miliči\'c's condition
 ($|\lambda_i-\lambda_j|>n-1$ whenever $\varepsilon_i\ne\varepsilon_j$) hold for $w\lambda$ if and only if they hold for $\lambda$.
\item \textup{(Definition of $\pi_\lambda$.)} Let $n\ge2$ and let $(\omega,H)$ represent $\omega(\lambda^1)$. Then $\omega(\zeta I_n)=\zeta^{s}$ for $\zeta\in\mu_n$, and
 \[
 \pi_\lambda(zg_1)=z^{s}\,\omega(g_1)\qquad(z\in Z,\ g_1\in G^1)
 \]
 is a well-defined irreducible unitary representation of $G_\varepsilon$ on $H$ with $\pi_\lambda|_{G^1}=\omega$ and central character $z\mapsto z^{s}$. For
 $n=1$ put $\pi_\lambda(z)=z^{\lambda_1}$. For Harish-Chandra parameters $\lambda,\nu$: $\pi_\lambda\cong\pi_\nu$ if and only if $\nu\in W_K\lambda$.
\item \textup{(Lowest $K$-type.)} A vector of $H$ is $K_\varepsilon$-finite if and only if it is $K^1$-finite. The irreducible representation $\tau_\Lambda$
 of $K_\varepsilon$ of highest weight $\Lambda$ (for the compact roots of $\Delta^+_\lambda$) restricts irreducibly to $K^1$, with highest weight $\Lambda^1$,
 and $Z$ acts on it by $z\mapsto z^{\sum_i\Lambda_i}=z^{s}$. Its multiplicity in $\pi_\lambda$ equals the multiplicity of the $K^1$-type of highest weight
 $\Lambda^1$ in $\omega$, which is one.
\item \textup{(Infinitesimal character.)} $\pi_\lambda$ and $\omega$ have the same smooth vectors, and the centre $\mathfrak z$ of $U(M_n(\C))$ acts on them by
 $\chi_\lambda$, the character by which $\mathfrak z$ acts on a highest weight vector of weight $\nu$ for a Borel subalgebra $\mathfrak b\supset\mathfrak t$ with
 $\nu+\rho_{\mathfrak b}=\lambda$ (the normalisation used in the step \emph{Casimir} of the proof of \cref{p3:gf:smooth}).
\item \textup{(Coefficients, square integrability.)} For $u,v\in H$ the coefficient $f(g)=\langle u,\pi_\lambda(g)v\rangle$ satisfies $f(zg_1)=z^{s}f_1(g_1)$ with
 $f_1(g_1)=\langle u,\omega(g_1)v\rangle$; so $|f|$ is $Z$-invariant, and for every Borel $\Phi\ge0$ on $G_\varepsilon$ invariant under $Z$ (e.g.\
 $\Phi(x)=\|x\|^C$, the operator norm, since $\|zx\|=\|x\|$),
 \[
 \int_{G_\varepsilon}|f|^a\,\Phi\,dg=\kappa\int_{G^1}|f_1|^a\,\Phi\,dg_1\quad(a>0),\qquad \sup_{G_\varepsilon}|f|\,\Phi=\sup_{G^1}|f_1|\,\Phi .
 \]
 $\pi_\lambda$ is square integrable, and Schur orthogonality holds on $G_\varepsilon$ in the form of \cref{p3:prop:dsfacts}(c) with
 $d_\lambda=d^1/\kappa=(\int_{G_\varepsilon}|c_\lambda|^2\,dg)^{-1}$.
\item \textup{(Contragredient.)} The conjugate representation of $\omega(\lambda^1)$ is unitarily equivalent to $\omega(-\lambda^1)$ $(n\ge2)$, and the
 conjugate representation of $\pi_\lambda$ is unitarily equivalent to $\pi_{-\lambda}$. This is the base item \textup{(DSc)} of the proof of
 \cref{p3:prop:dsanalytic}(e).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $g\in G_\varepsilon$, then $g^*Jg=J$ with $J=\diag\varepsilon$ gives $|\det g|=1$. Choose $z$ with $z^n=\det g$; as $(zI_n)^*J(zI_n)=|z|^2J=J$, the
scalar $zI_n$ lies in $G_\varepsilon$, it is central, and $g_1=z^{-1}g$ has determinant one, so $g=zg_1$ with $g_1\in G^1$. If $g\in K_\varepsilon$ (resp.\
$T_\varepsilon$), then $g_1$ is also unitary (resp.\ diagonal), so $g_1\in K^1$ (resp.\ $T^1$). A scalar $zI_n$ has determinant $z^n$, so
$Z\cap G^1=\mu_nI_n$. Since $Z$ is central, $m$ is a homomorphism; it is onto by the above, and $zg_1=1$ means $g_1=z^{-1}I_n\in G^1$, i.e.\ $z\in\mu_n$.
\emph{Proper:} for compact $C\subset G_\varepsilon$, $m^{-1}(C)=\{(z,g_1):g_1\in z^{-1}C\}$ is a closed subset of $Z\times(G^1\cap ZC)$, which is compact
because $ZC$ is compact (the image of $Z\times C$ under multiplication) and $G^1$ is closed. \emph{Local diffeomorphism:} the Lie algebra of $G_\varepsilon$ is
$\mathfrak u(\varepsilon)=\{X:X^*J+JX=0\}$; for $X$ in it, $\operatorname{tr}X\in i\R$ (take the trace of $X^*=-JXJ$), so
$X=\frac{\operatorname{tr}X}n I_n+\bigl(X-\frac{\operatorname{tr}X}nI_n\bigr)$ is the direct sum decomposition $\mathfrak u(\varepsilon)=i\R I_n\oplus\mathfrak{su}(\varepsilon)$, and the
differential of $m$ at the identity, $(it,X_1)\mapsto itI_n+X_1$, is bijective. \emph{Integration formula:} for $F\in C_c(G_\varepsilon)$, $F\circ m$ has compact
support (properness), so $\nu(F)=\int_Z\int_{G^1}F(zg_1)\,dg_1\,dz$ is a positive linear functional on $C_c(G_\varepsilon)$. It is left invariant: for
$x=z_0x_1$, $\nu(F(x\,\cdot))=\int\int F(z_0z\,x_1g_1)\,dg_1\,dz=\nu(F)$, by invariance of $dz$ and $dg_1$ ($z_0$ commutes with $x_1$). It is non-zero
(take $F\ge0$ with $F(1)>0$). By uniqueness of Haar measure, $\nu=\kappa^{-1}dg$ for some $\kappa>0$. Both sides of the formula are integrals against Borel
measures on the second countable locally compact group $G_\varepsilon$ that are finite on compact sets (for the right side by properness), hence Radon, and they
agree on $C_c(G_\varepsilon)$; hence they agree on Borel functions $F\ge0$, and then on $L^1$. If $F$ is $Z$-invariant, the inner
integral does not depend on $z$ and $dz$ has mass one.

(ii) Let $n\ge2$. \emph{$\lambda^1\in L$:} put $k_i=\lambda_i-\frac{n-1}2\in\Z$. The character $\xi_k|_{T^1}$ has differential $k^1=\lambda^1$, since $\lambda-k$ is a multiple of
$(1,\dots,1)$. \emph{Regular:} the Killing form of $\mathfrak{sl}_n(\C)$ is $2n$ times the trace form, so $\langle\lambda^1,e_i-e_j\rangle$ is a non-zero multiple of
$\lambda_i-\lambda_j\ne0$, and the product $\varpi(\lambda^1)$ of p.~3 of \cite{HarishChandra1966} is non-zero. \emph{$W_G$:} let $g\in\tilde B$. The weights
of $T^1$ on $\C^n$ are the characters $t\mapsto t_i$ on the lines $\C e_i$, and they are pairwise distinct (for $i\ne j$ take $t_i=e^{i\theta}$,
$t_j=e^{-i\theta}$, the other entries $1$, $0<\theta<\pi$). Since $g$ normalises $T^1$, it permutes the weight spaces: $ge_i=d_ie_{\sigma(i)}$ for a permutation
$\sigma$ and scalars $d_i$. Then $(g^*Jg)_{ii}=|d_i|^2\varepsilon_{\sigma(i)}=\varepsilon_i$, so $\varepsilon_{\sigma(i)}=\varepsilon_i$, i.e.\ $\sigma\in W_K$, and
$g\,\diag(t)\,g^{-1}$ is the diagonal matrix with entry $t_i$ in place $\sigma(i)$: $g$ acts on weights by permuting coordinates through $\sigma$. If
$\sigma=1$, $g$ is diagonal, hence in $T^1$; so $W_G$ embeds in $W_K$. Conversely, for $\sigma\in W_K$ the permutation matrix $P_\sigma$ satisfies
$P_\sigma^*JP_\sigma=J$, and $P_\sigma$ or $\diag(-1,1,\dots,1)P_\sigma$ has determinant one and normalises $T^1$. So $W_G=W_K$ as groups acting on
$\mathfrak t^1$, and by (B1) $\omega(\lambda^1)$ determines $\lambda^1$ up to $W_K$. For $w\in W_K$, $(w\lambda)_{w(i)}=\lambda_i$, so $e_{w(i)}-e_{w(j)}$
is positive for $w\lambda$ if and only if $e_i-e_j$ is positive for $\lambda$, and it is compact if and only if $e_i-e_j$ is; hence $\rho,\rho_c$ and $\Lambda$
are transformed by $w$. The gap and Miliči\'c's conditions concern the pairs $\{i,j\}$ with $\varepsilon_i\ne\varepsilon_j$, a set that $w$ preserves.

(iii) Let $n\ge2$. By (B4) the $K^1$-type of highest weight $\Lambda^1$ occurs in $\omega$; let $v\ne0$ be a highest weight vector in it, so
$\omega(t)v=\eta(t)v$ for $t\in T^1$, where $\eta$ is the character of $T^1$ with differential $\Lambda^1$. $T^1\cong\U(1)^{n-1}$ (forget the last entry) is
connected, so a character of $T^1$ is determined by its differential; $\xi_\Lambda|_{T^1}$ has differential $\Lambda^1$, hence $\eta=\xi_\Lambda|_{T^1}$. For
$\zeta\in\mu_n$, $\zeta I_n\in T^1$ is central in $G^1$, so by Schur's lemma $\omega(\zeta I_n)$ is a scalar, which is
$\xi_\Lambda(\zeta I_n)=\zeta^{\sum_i\Lambda_i}=\zeta^{s}$ by \eqref{p3:gf:sutou:eq:sum}. \emph{Well defined:} if $zg_1=z'g_1'$, then $z'^{-1}z=g_1'g_1^{-1}\in Z\cap G^1$,
so $g_1'=\zeta g_1$ and $z'=\zeta^{-1}z$ with $\zeta\in\mu_n$, and $z'^{s}\omega(g_1')=\zeta^{-s}z^{s}\,\zeta^{s}\omega(g_1)=z^{s}\omega(g_1)$. It is a homomorphism
because $Z$ is central and $z\mapsto z^s$ is a character, and it is unitary. \emph{Continuity:} for $v\in H$, $(z,g_1)\mapsto z^{s}\omega(g_1)v$ is continuous on
$Z\times G^1$ and constant on the fibres of $m$; $m$ is a closed map (proper, into a locally compact space), hence a quotient map, so $g\mapsto\pi_\lambda(g)v$ is
continuous. \emph{Irreducible:} a closed $G_\varepsilon$-invariant subspace is $G^1$-invariant, hence $0$ or $H$. \emph{Uniqueness:} if $\nu=w\lambda$ with
$w\in W_K$, then $\nu^1=w\lambda^1$ and $s_\nu=s_\lambda$; a unitary $G^1$-intertwiner $\omega(\lambda^1)\to\omega(\nu^1)$ (B1) also intertwines the
central characters, hence $\pi_\lambda$ and $\pi_\nu$. Conversely, an equivalence $\pi_\lambda\cong\pi_\nu$ restricts to $G^1$, so $\nu^1=w\lambda^1$ with
$w\in W_K$ by (ii), and gives $z^{s_\lambda}=z^{s_\nu}$ on $Z$, so $s_\nu=s_\lambda=s_{w\lambda}$. Then $\nu-w\lambda$ vanishes on $\mathfrak t^1$, so it is a
multiple of $(1,\dots,1)$, with coordinate sum $0$: $\nu=w\lambda$. For $n=1$ the last claim is immediate ($W_K=1$).

(iv) For $n=1$ everything is immediate ($K_\varepsilon=T_\varepsilon=G_\varepsilon=Z$, $\Lambda=\lambda$, $\tau_\Lambda=\pi_\lambda$). Let $n\ge2$. Since $Z$ acts on
$H$ by scalars and $K_\varepsilon=ZK^1$, the spans of $\pi_\lambda(K_\varepsilon)v$ and $\omega(K^1)v$ coincide: so $K_\varepsilon$-finite and $K^1$-finite
vectors are the same. By Schur's lemma $Z$ acts on the irreducible $\tau_\Lambda$ by a scalar, which equals its value on a highest weight vector,
$\xi_\Lambda(zI_n)=z^{\sum_i\Lambda_i}=z^{s}$. Hence every $K^1$-invariant subspace of $\tau_\Lambda$ is $K_\varepsilon$-invariant, and $\tau_\Lambda|_{K^1}$ is
irreducible. The complexified Lie algebra of $K^1$ contains the compact root vectors $E_{ab}$ ($a\ne b$, $\varepsilon_a=\varepsilon_b$); a highest weight vector
of $\tau_\Lambda$ is killed by those of positive roots and has $T^1$-weight $\Lambda^1$, so $\Lambda^1$ is the highest weight of $\tau_\Lambda|_{K^1}$. Finally a
linear map $A:\tau_\Lambda\to H$ that intertwines $K^1$ also intertwines $Z$ (both act by $z^{s}$), hence $K_\varepsilon$; so
$\Hom_{K_\varepsilon}(\tau_\Lambda,\pi_\lambda)=\Hom_{K^1}(\tau_\Lambda|_{K^1},\omega)$, whose dimension is one by (B4).

(v) For $n=1$, $\mathfrak z=\C[I_1]$ and both sides are $I_1\mapsto\lambda_1$. Let $n\ge2$. A vector $v$ is smooth for $\pi_\lambda$ if $g\mapsto\pi_\lambda(g)v$
is smooth. Restricting to the closed subgroup $G^1$, a smooth vector of $\pi_\lambda$ is smooth for $\omega$. Conversely, if $g_1\mapsto\omega(g_1)v$ is smooth,
so is $(z,g_1)\mapsto z^{s}\omega(g_1)v=\pi_\lambda(m(z,g_1))v$, and $m$ is a local diffeomorphism (i), so $v$ is smooth for $\pi_\lambda$. On smooth vectors
$d\pi_\lambda(X)=d\omega(X)$ for $X\in\mathfrak{su}(\varepsilon)$, and $d\pi_\lambda(iI_n)v=\frac{d}{d\theta}\big|_{\theta=0}e^{is\theta}v=is\,v$; extended
complex-linearly ($M_n(\C)=\mathfrak u(\varepsilon)\otimes\C$, $\mathfrak{sl}_n(\C)=\mathfrak{su}(\varepsilon)\otimes\C$), $d\pi_\lambda(I_n)=s$. Since
$M_n(\C)=\mathfrak{sl}_n(\C)\oplus\C I_n$ with $I_n$ central, the Poincar\'e--Birkhoff--Witt theorem gives $U(M_n(\C))=\bigoplus_{k\ge0}U(\mathfrak{sl}_n(\C))\,I_n^k$, every
element being uniquely $\sum_ka_kI_n^k$; such an element commutes with $X\in\mathfrak{sl}_n(\C)$ if and only if every $a_k$ does (uniqueness), so
$\mathfrak z=\bigoplus_k\mathfrak z^1I_n^k$. For $\mathfrak z\ni Y=\sum_ka_kI_n^k$, (B3) gives $d\pi_\lambda(Y)=\sum_k\chi^1_{\lambda^1}(a_k)s^k$ on smooth vectors.
On the other side, let $x$ be a highest weight vector of weight $\nu=\lambda-\rho_{\mathfrak b}$ for $\mathfrak b\supset\mathfrak t$. Then $I_nx=\sum_i\nu_i\,x=s\,x$
(the coordinate sum of $\rho_{\mathfrak b}$ is $0$), and $x$ is a highest weight vector for $\mathfrak b\cap\mathfrak{sl}_n(\C)$ of weight $\nu^1$, with
$\nu^1+\rho^1_{\mathfrak b}=\lambda^1$, so $a_kx=\chi^1_{\lambda^1}(a_k)x$. Hence $\chi_\lambda(Y)=\sum_k\chi^1_{\lambda^1}(a_k)s^k$, and $\mathfrak z$ acts on the smooth
vectors of $\pi_\lambda$ by $\chi_\lambda$.

(vi) The formula for $f$ is the definition of $\pi_\lambda$ (for $n=1$, $f(z)=z^{\lambda_1}\bar uv$). $|z^{s}|=1$ gives the $Z$-invariance of $|f|$, and (i), applied
to the $Z$-invariant function $|f|^a\Phi$, gives the integral identity; the supremum identity holds because $G_\varepsilon=ZG^1$. For $u,u',v,v'\in H$ the
integrand $\overline{\langle u',\pi_\lambda(g)u\rangle}\langle v',\pi_\lambda(g)v\rangle$ at $g=zg_1$ equals $\overline{z^{s}}z^{s}=1$ times its value at $g_1$ for
$\omega$; it is integrable on $G_\varepsilon$ by (i) and (B2) (with $|ab|\le\frac12(|a|^2+|b|^2)$), and by (i) and (B2) its integral is
$\kappa(d^1)^{-1}\langle u,v\rangle\langle v',u'\rangle$. Taking $u=u'=v=v'=v_\Lambda$ gives $\int_{G_\varepsilon}|c_\lambda|^2=\kappa/d^1$, so $d_\lambda=d^1/\kappa$ is the
number defined in \cref{p3:prop:dsfacts}(c). (For $n=1$, (B2) is replaced by $\int_Z|z^{\lambda_1}|^2\,dz=1$.) In particular every coefficient of $\pi_\lambda$ is
square integrable on $G_\varepsilon$ itself; no quotient by the centre is needed, because $Z$ is compact.

(vii) Let $\bar\omega$ and $\bar\pi_\lambda$ be the conjugate representations on $\overline H$ (with $\langle\bar a,\bar b\rangle=\langle b,a\rangle$).
\emph{The group $G^1$} ($n\ge2$). By \cref{p3:gf:dsparam:facts}(v), $\bar\omega$ is unitarily equivalent to $\omega(-\lambda^1)$ (the character of $\bar\omega$
on the regular elements of $B$ is the complex conjugate of that of $\omega$, which is the formula of (B1) for $-\lambda^1$; $-\lambda^1$ is regular and lies in $L$).
(If $pq=0$, $G^1=\mathrm{SU}(n)$ and this is also elementary: the dual of the irreducible representation of highest weight $\Lambda^1$ has highest weight
$-w_0\Lambda^1$, $w_0$ the longest element for $\Delta^+_\lambda$; its parameter is $-w_0\Lambda^1+\rho^1=-w_0\lambda^1$ since $-w_0\rho^1=\rho^1$, and
$-w_0\lambda^1\in W_K(-\lambda^1)$ as $W_K=S_n$.) \emph{The group $G_\varepsilon$.} Then $\bar\pi_\lambda(zg_1)=z^{-s}\bar\omega(g_1)$, and
$-\lambda$ is a Harish-Chandra parameter with $s_{-\lambda}=-s$ and $(-\lambda)^1=-\lambda^1$. The unitary intertwiner $\bar\omega\to\omega(-\lambda^1)$ just found therefore
intertwines $\bar\pi_\lambda$ with $\pi_{-\lambda}$, by the formula of (iii) for $-\lambda$. (For $n=1$: $\overline{z^{\lambda_1}}=z^{-\lambda_1}$.)
\end{proof}

\emph{What this settles, and what is cited.} With \cref{p3:gf:sutou}, \cref{p3:prop:dsfacts}(a) is (iii), (iv), (v); the square integrability and Schur
orthogonality in (c) are (vi); and every place where a cited theorem is ``applied to $\mathrm{SU}(p,q)$'' (Blattner's formula, Harish-Chandra's Lemma~80 and Theorem~11) passes to $G_\varepsilon$ through (i), (iii) (the central character), (iv) ($K$-finite vectors), (v) ($\mathfrak z$-finiteness),
(vi) ($|f|$ is $Z$-invariant, integrals over $G_\varepsilon$ are $\kappa$ times integrals over $G^1$) and (ii) (the conditions on the parameter depend only on its
$W_K$-orbit). The identification of the contragredient (base item (DSc) in the proof of \cref{p3:prop:dsanalytic}) is (vii): for $\mathrm{SU}(p,q)$ it is
\cref{p3:gf:dsparam:facts}(v), derived from Atiyah--Schmid's character formula; the passage to $\U(p,q)$ is the central-character bookkeeping of (iii). The
passage itself uses no source; what it takes from the literature is exactly (B1)--(B4) for $\mathrm{SU}(p,q)$, proved in \cref{p3:gf:dsparam:facts} from
Atiyah--Schmid's Theorems~(8.1), (8.5) (whose proofs import Harish-Chandra's theory of invariant eigendistributions) and items proved in Knapp's book. The explicit value of $d_\lambda$ in (c) and the integral formula in (b) are
not part of this passage.
 
That $\tau_\Lambda$ occurs once and that no $K$-type of highest weight $\Lambda-\beta$ ($\beta$ a positive noncompact root) occurs is (B4), proved in
\cref{p3:gf:dsparam:facts}(iv) from Atiyah--Schmid's Theorem~(8.5). The second fact is also in Schmid \cite[(7.4$'$), Thm.~(7.5), p.~123]{SchmidInvent1975}
(Blattner's formula for connected semisimple matrix groups with Hermitian symmetric $G/K$) and the first follows from Hecht--Schmid's Blattner formula
below; these are checks only and are not used; we call $\tau_\Lambda$ the lowest $K$-type (only the
name is used; no proof uses minimality). The multiplicity one of $\tau_\Lambda$ follows from Blattner's formula \cite[Thm.~(1.3), p.~130]{HechtSchmid1975}:
for $G$ connected semisimple linear with compact Cartan subgroup, $\Psi=\{\alpha:(\alpha,\lambda)>0\}$, and $\mu$ dominant for the compact roots in
$\Psi$, the $K$-type of highest weight $\mu$ occurs in $\pi_\lambda$ with multiplicity $\sum_{w\in W_K}\varepsilon(w)\,Q(w(\mu+\rho_c)-\lambda-\rho_n)$,
$Q$ the number of ways of writing a weight as a sum of positive noncompact roots. Apply it to $\mathrm{SU}(p,q)$ (to which $\pi_\lambda$ and the $K_\varepsilon$-types restrict irreducibly, \cref{p3:gf:sutou}(iii),(iv)); $\Psi=\Delta^+_\lambda$ and $\Lambda=\lambda+\rho_n-\rho_c$. Put $\mu_0=\Lambda+\rho_c=\lambda+\rho_n$. For a positive compact
root $\alpha=e_i-e_j$ ($\lambda_i>\lambda_j$, $\varepsilon_i=\varepsilon_j$) one has $(\rho_n,\alpha)=\frac12\sum_{k:\varepsilon_k\ne\varepsilon_i}(\mathrm{sgn}(\lambda_i-\lambda_k)-\mathrm{sgn}(\lambda_j-\lambda_k))\ge0$,
so $\mu_0$ is regular dominant for the compact roots in $\Psi$, and for $w\ne1$ the weight $\mu_0-w\mu_0$ is a non-zero sum of positive compact roots.
If $w\mu_0-\mu_0$ were a sum of positive noncompact roots, pairing with $\lambda$ would give $(\lambda,w\mu_0-\mu_0)\ge0$ and $<0$ at once. So for $\mu=\Lambda$
only $w=1$ contributes, with $Q(0)=1$; Schur orthogonality for square-integrable representations is \cite[Prop.~9.6, (9.4), p.~284]{Knapp1986}, proved there; the four-vector form of (c) is
\cref{p3:gf:dsparam:facts}(ii). The integral formula for $c_\lambda$ is \cref{p3:gf:fj}, derived in \cref{p3:gf:fjv:subsec} from \cite[Prop.~7.4, (7.5), p.~295; Thm.~7.10 and its proof, pp.~300--301]{FlenstedJensen1980}. The explicit value of $d_\lambda$ in
the normalisation of \cref{p3:def:measures}(a) (in which $\U(n)$ has mass one, the ``compact dual'' normalisation) is Atiyah--Schmid's
formula (\cref{p3:gf:dsparam:facts}(ii)); the formalisation proves it independently for parameters with gap $500n^3+10n^5$. (d): the integrability and the moment bounds are proved below from Flensted-Jensen's formula (\cref{p3:gf:fj}, proved in \cref{p3:gf:fjv:subsec})
and the decay bound \cref{p3:gf:decay}, which give $|c_\lambda(x)|\le(2/\|x\|)^c$ for every integer $0\le c\le500n^3+A$; the case $C=0$ is
$c_\lambda\in L^1$. The same decay, with a constant, holds for every coefficient between vectors of the module generated by $v_\Lambda$ under
$\mathfrak g_\C$ (\cref{p3:gf:kfin}). The moment bounds are not in the literature in this form. Miliči\'c's integrability theorem gives
$c_\lambda\in L^1$ under a much weaker condition on the parameter; it is not used (\cref{p3:gf:kfin:rem}).
\begin{proof}[Proof of the moment bounds in (d)]
Let $n$ be the rank, $\varepsilon$ the signs, and $l=2\lambda$; ``gap $500n^3+A$'' for $\lambda$ is ``large gap with excess $A$'' for $l$ in the
sense of \cref{p3:subsec:lp-setting} (the parity condition there is the integrality of $\lambda$). By \cref{p3:gf:fj}\ref{p3:gf:fj2} (polar case),
$c_\lambda$ satisfies the hypothesis of \cref{p3:gf:decay} with $\gamma=500n^3+A$, so
\[
|c_\lambda(x)|\le(2/\|x\|)^{c}\qquad(x\in G_\varepsilon,\ 0\le c\le500n^3+A).
\]
Let $N=8n^2+1$. By \cref{p3:gf:covering}(b) (with $S=G_\varepsilon$, $j$ the identity, $y=1$, $\nu$ the Haar measure of
\cref{p3:def:measures}(a), which is right invariant by \cref{p3:lem:cayley}) $\int_{G_\varepsilon}(2/\|x\|)^N\,dx\le16^N\vol\{x:\|x-1\|\le1\}<\infty$, the set
being compact. Taking $c=N$ gives $c_\lambda\in L^1\cap L^\infty$, so $c_\lambda\in L^2$; as $c_\lambda$ is continuous with $c_\lambda(1)=1$,
$0<\int|c_\lambda|^2<\infty$ and $d_\lambda\in(0,\infty)$. For $0\le C\le A+1$ we have $C+N\le A+8n^2+2\le500n^3+A$, so with $c=C+N$
\[
|e_\lambda(x)|\,\|x\|^C=d_\lambda|c_\lambda(x)|\,\|x\|^C\le d_\lambda\,2^{C+N}\|x\|^{-N}=d_\lambda\,2^C(2/\|x\|)^N ,
\]
which is integrable; with $c=A$, $\|x\|^A|e_\lambda(x)|\le d_\lambda2^A$ is bounded. On $G_\infty$, with $\|x\|=\prod_\tau\|x_\tau\|$,
$|e_\lambda(x)|\,\|x\|^C=\prod_\tau|e_{\lambda_\tau}(x_\tau)|\,\|x_\tau\|^C$, and the product measure and Tonelli's theorem give integrability, and boundedness of
$\|x\|^A|e_\lambda(x)|$, factor by factor.
 \end{proof}

\emph{The hypotheses hold because} $G_\varepsilon$ is a connected linear reductive group with compact Cartan subgroup $T_\varepsilon$ and compact
centre, and $\lambda$ is regular with entries in $\frac{n-1}2+\Z$, which is the integrality condition for $\U(p,q)$.

\begin{proof}[Proof of (e) from (c)]
Write $\pi=\pi_\lambda$, $v=v_\Lambda$. First, $e_\lambda(g^{-1})=d_\lambda\overline{c_\lambda(g^{-1})}=d_\lambda c_\lambda(g)=\overline{e_\lambda(g)}$ by (b).
For the convolution identity note $e_\lambda(z)=d_\lambda\overline{\langle v,\pi(z)v\rangle}$ and
$e_\lambda((zx)^{-1}y)=d_\lambda\overline{\langle\pi(z)\pi(x)v,\pi(y)v\rangle}=d_\lambda\langle\pi(y)v,\pi(z)\pi(x)v\rangle$. By (c) with
$u'=u=v$, $v'=\pi(y)v$ and $\pi(x)v$ in place of $v$,
\begin{align*}
(e_\lambda\ast\delta_x\ast e_\lambda)(y)&=\int e_\lambda(z)e_\lambda((zx)^{-1}y)\,dz=d_\lambda^2\int\overline{\langle v,\pi(z)v\rangle}\,
\langle\pi(y)v,\pi(z)\pi(x)v\rangle\,dz\\
&=d_\lambda\,\langle v,\pi(x)v\rangle\,\langle\pi(y)v,v\rangle=c_\lambda(x)\,e_\lambda(y);
\end{align*}
$x=1$ gives $e_\lambda\ast e_\lambda=e_\lambda$. In the same way, for $u,v'\in\pi_\lambda$,
\[
\langle v',\pi(e_\lambda)u\rangle=\int e_\lambda(g)\langle v',\pi(g)u\rangle\,dg=d_\lambda\int\overline{\langle v,\pi(g)v\rangle}\,\langle v',\pi(g)u\rangle\,dg
=\langle v,u\rangle\,\langle v',v\rangle,
\]
so $\pi(e_\lambda)u=\langle v,u\rangle\,v$: the orthogonal projection onto $\C v$.

Let $(\sigma,H)$ be unitary. Since $G_\varepsilon$ is unimodular, $\sigma(e_\lambda)^*=\int\overline{e_\lambda(g)}\sigma(g^{-1})\,dg=\int
\overline{e_\lambda(g^{-1})}\sigma(g)\,dg=\sigma(e_\lambda)$, and $\sigma(e_\lambda)^2=\sigma(e_\lambda\ast e_\lambda)=\sigma(e_\lambda)$; so
$P=\sigma(e_\lambda)$ is an orthogonal projection. If $\mathcal I\in\Hom_{G_\varepsilon}(\pi_\lambda,H)$ then $P\mathcal I(v)=\mathcal
I(\pi_\lambda(e_\lambda)v)=\mathcal I(v)$, so $H^\lambda\subset PH$. Conversely let $0\ne w\in PH$. Then $P\sigma(x)P=\sigma(e_\lambda\ast\delta_x\ast
e_\lambda)=c_\lambda(x)P$, hence
\[
\langle w,\sigma(x)w\rangle=\langle w,P\sigma(x)Pw\rangle=c_\lambda(x)\,\|w\|^2=\|w\|^2\langle v,\pi_\lambda(x)v\rangle .
\]
By uniqueness of the cyclic representation attached to a positive definite function (Gelfand--Naimark--Segal), $\pi_\lambda(x)v\mapsto
\|w\|^{-1}\sigma(x)w$ extends to an isometric intertwiner $\mathcal I\colon\pi_\lambda\to H$ with $\mathcal I(v)=w/\|w\|$ ($\pi_\lambda$ is
irreducible, so $v$ is cyclic). Hence $w\in H^\lambda$. The description of $H^\lambda$ as highest weight vectors of weight $\Lambda$ inside the
$\pi_\lambda$-isotypic subspace $\cong\pi_\lambda\widehat\otimes\Hom_{G_\varepsilon}(\pi_\lambda,H)$ follows from (a). The product case is
the same argument with $G_\infty$ in place of $G_\varepsilon$ (Schur orthogonality holds factorwise).
\end{proof}

\begin{remark}[Checks of the convention]\label{p3:rem:dsconvention}
(1) \emph{Rank one.} For $G_\varepsilon=\U(1)$ (mass one), $\pi=\chi$ a character, $v=1$: $c=\chi$, $d=1$, $e=\overline\chi$, and
$\pi(e)1=\int\overline{\chi(g)}\chi(g)\,dg=1$; $R(e)F(x)=\int\overline{\chi(y)}F(xy)\,dy$ is the projection onto the functions with
$F(xy)=\chi(y)F(x)$. With the kernel $d\,c=\chi$ instead one would get $\int\chi^2=0$ (unless $\chi^2=1$): the conjugation in $e_\lambda=d_\lambda
\overline{c_\lambda}$ belongs to the convention $c_\lambda=\langle v_\Lambda,\pi_\lambda(\cdot)v_\Lambda\rangle$.
(2) \emph{Definite groups.} If all signs are equal, $G_\varepsilon=\U(n)$ and $\pi_\lambda$ is finite dimensional. Let $\rho_\mu$ be the
Weyl module of highest weight $\mu$ on a space $W$ with the conjugate action (as for algebraic forms, \cref{p3:lem:defalg}), unitary for
its Gram form, and realise its contragredient as $\overline{\rho_\mu}$ on the complex conjugate space $\overline W$,
$\overline{\rho_\mu}(z)\bar w=\overline{\rho_\mu(z)w}$, $\langle\bar a,\bar b\rangle=\langle b,a\rangle$. Then $\overline{\rho_\mu}$ is the polynomial
Weyl-module representation of highest weight $\mu$, with Harish-Chandra parameter $\lambda=\mu+\rho$ ($\rho$ the half sum of positive
roots of $\U(n)$; here $\Lambda=\lambda-\rho=\mu$). If $\pi_\lambda=\overline{\rho_\mu}$ and $v_\Lambda=\overline{v^+}$, then
$c_\lambda(z)=\langle\rho_\mu(z)v^+,v^+\rangle$ and
\[
e_\lambda(z)=d_\lambda\,\langle v^+,\rho_\mu(z)v^+\rangle ,
\]
which is the formalisation's type kernel on a definite group; this is the identification used in \cref{p3:lem:defalg}.
(3) \emph{The formalisation} defines the kernel as the formal degree times the complex conjugate of the Flensted-Jensen coefficient, which is
(b)--(e) above; its inner products are conjugate-linear in the first variable.
\end{remark}

\begin{remark}[Interface]\label{p3:rem:dsinterface}
By (e) a form of type $e_\lambda$ spans, under $G_\infty$, copies of $\pi_\lambda$ and is the highest weight vector of the lowest
$K_\infty$-type in its copy. It is \emph{not} an arbitrary vector of the $\tau_\Lambda$-isotypic part (that space is $\dim\tau_\Lambda$ times
larger). This is the precise form of the ``standard meaning'' of \cref{p3:def:typeform}; it is what makes $e_\lambda$ a \emph{minimal}
idempotent, which the formalisation uses.
\end{remark}

\begin{lemma}[\AnalysisTag{REP}\enspace The gap of $\varsigma$]\label{p3:lem:gapcheck}
At every $\tau\in\Phi$ the target parameter $\varsigma_\tau$ of \cref{p3:def:weights} is a Harish-Chandra parameter of rank $r$ with gap
$\Delta=2r^8$ for the signs of $Y_0$ and of every $W_j$ ($1\le j\le m$), with the numbering of \cref{p3:rem:signsbyindex}. Since $r\ge9$,
$\Delta\ge500r^3+10r^5$, so $\varsigma_\tau$ has the large gap, and the explicit formal degree of \cref{p3:prop:dsfacts}(c) applies.
\end{lemma}

\begin{proof}
Write $\varsigma=\varsigma_\tau$, $\kappa=\kappa(\tau)$, and index the large entries by $l=i+2-k\in\{1,\dots,m\}$, so that the entries are
the \emph{small} ones $\frac k2-1-i$ ($0\le i\le k-2$), lying in $[1-\frac k2,\frac k2-1]$, and the \emph{large} ones $-(\kappa+l\Delta)$.
They are integers ($k$ is even) and $r$ is odd, so they lie in $\frac{r-1}2+\Z$; they are distinct because $\kappa+\Delta>\frac k2$.

$Y_0$: the negative vectors carry the large entries with $l$ even (\cref{p3:rem:signsbyindex}). A pair of opposite signs is either
(small, large with $l$ even), with difference at least $\kappa+2\Delta-(\frac k2-1)\ge\Delta$, or (large with $l$ odd, large with $l'$
even), with difference $|l-l'|\Delta\ge\Delta$.

$W_j$: the negative vectors carry the large entries with $l\ge j+1$. A pair of opposite signs is either (small, large with $l\ge j+1$),
difference $\ge\Delta$ as before, or (large with $l\le j$, large with $l'\ge j+1$), difference $(l'-l)\Delta\ge\Delta$. For $j=m$ there
are no negative vectors and the condition is empty.

Finally $r\ge9$ (Part~II, Lemma~\xref{lem:data-basic}(g)); then $r^5\ge500$ and $r^3\ge10$, whence $500r^3+10r^5\le r^8+r^8=\Delta$. (In fact
$500r^3+10r^5+r^8\le\Delta$ by the numerical part of \cref{p3:lem:gapcheckY}, which gives the moments of order $r^8$ in
\cref{p3:prop:dsfacts}(d).)
\end{proof}

\emph{Comparison with the formalisation.} It states the gap condition with $l=2\lambda$ and checks it for $Y_0$ and $W_j$ through the inequality
``$\varsigma_\tau(i)+\kappa_j(\tau)\ge r^8$ if $i<k+j-1$, $\le-r^8$ otherwise''; our check is the same inequality read pairwise.

\begin{lemma}[\AnalysisTag{REP}\enspace The gap on $Y_j$]\label{p3:lem:gapcheckY}
Let $0\le j\le m$ and let $\varsigma^{(j)}_\tau$ be the parameter of $Y_j$ at $\tau\in\Phi$ (\cref{p3:rem:signsbyindex}: $\varsigma_\tau$ on the
first $r$ frame vectors, followed by the blocks $-\kappa_l(\tau)+\frac{t-1}2-b$, $0\le b<t$, $1\le l\le j$, all lowered by $\frac12$ if $j$ is
odd). Then $\varsigma^{(j)}_\tau$ is a Harish-Chandra parameter of rank $n=r+jt$ with gap $\Delta=2r^8$ for the signs of $Y_j$. Moreover, for
every integer $1\le n\le2n_m$,
\[
500n^3+10n^5+r^8\le\Delta ;
\]
so $\varsigma^{(j)}_\tau$ has the large gap, with moments of order up to $r^8+1$ in \cref{p3:prop:dsfacts}(d), and the explicit formal
degree of \cref{p3:prop:dsfacts}(c) applies. For $j\in\{m-1,m\}$ the space $Y_j$ is definite and the gap condition is empty.
\end{lemma}

\begin{proof}
Write $\kappa=\kappa(\tau)$, $\kappa_l=\kappa_l(\tau)=\kappa+(2l+1)r^8$. A common shift by $\frac12$ changes no difference, so we ignore it.
In the numbering of \cref{p3:rem:signsbyindex}, with $a=i+1-k$ for $k-1\le i\le r-1$ (so $0\le a\le m-1$), the entries are:
the small entries $\frac k2-1-i\in[1-\frac k2,\frac k2-1]$ ($0\le i\le k-2$), sign $+$; the large entries
$P_a=-(\kappa+(a+1)\Delta)=-\kappa-(2a+2)r^8$, with sign $-$ iff $a>j$ and $a-j$ is odd; and the block entries in
$[-\kappa_l-\frac{t-1}2,\,-\kappa_l+\frac{t-1}2]$, $1\le l\le j$, sign $+$.

\emph{Integrality and distinctness.} Before the shift the entries are integers ($k$ even, $t$ odd); $n-1=r-1+jt$ is even iff $j$ is even
($r$, $t$ odd), so after the shift all entries lie in $\frac{n-1}2+\Z$. Small entries are $>-\frac k2>-\kappa$, while large and block entries
are $<-\kappa$. Distinct large entries differ by multiples of $\Delta$; the centres $-\kappa_l$ of distinct blocks differ by at least
$2r^8>t$; and the centre $-\kappa-(2l+1)r^8$ of block $l$ differs from every $P_a$ by an odd multiple of $r^8$, hence by at least
$r^8>\frac{t-1}2$. So all $n$ entries are distinct.

\emph{Gap.} The negative entries are the $P_a$ with $a\ge j+1$. A pair of opposite signs is one of: (small, $P_a$), difference
$\ge\kappa+(a+1)\Delta+1-\frac k2\ge\Delta$, since $\kappa\ge4r^{16}\ge k$ (Part~II, Lemma~\xref{lem:data-basic}(g)); ($P_{a'}$ positive, $P_a$ negative),
$a'\ne a$, difference $|a-a'|\Delta\ge\Delta$; (block $l$, $P_a$) with $l\le j<a$: every block entry is
$\ge-\kappa-(2l+1)r^8-\frac{t-1}2$, so the difference is at least $(2(a-l)+1)r^8-\frac{t-1}2\ge3r^8-\frac{t-1}2\ge2r^8=\Delta$, as
$t=5r\le2r^8$. Hence the gap is $\ge\Delta$. If $j\ge m-1$ there is no $a$ with $a>j$, $a\le m-1$, $a-j$ odd, so all signs are $+$
(\cref{p3:lem:signature}: $Y_{m-1}$ and $Y_m$ are definite).

\emph{Numerics.} By Part~II, Lemma~\xref{lem:data-basic}(g) and condition (R2) of the definition of admissible data, $n_m\le12r\sqrt x$ and
$x^5\le r$, so $\sqrt x\le r^{1/10}$ and $n\le2n_m\le24r^{11/10}$. Hence $500n^3+10n^5\le510n^5\le510\cdot24^5\,r^{11/2}<5\cdot10^9r^{11/2}$.
Since $x\ge(\log b)^{100}\ge7$ (condition (S2) and Part~II, Lemma~\xref{lem:data-basic}(a)), $r\ge x^5\ge7^5$ and $r^{5/2}\ge7^{25/2}>3\cdot10^{10}$, so $5\cdot10^9r^{11/2}<r^8$, and
$500n^3+10n^5+r^8<2r^8=\Delta$.
\end{proof}

The ranks occurring are $n=r$ ($Y_0$, $W_j$) and $n=r+jt\le n_m$ ($Y_j$).

\subsection{Forms of type \texorpdfstring{$e_\varsigma$}{e} are cusp forms}\label{p3:ssec:cusp}

\begin{proposition}[\NumberTag{AUT}\enspace Forms of type $e_\lambda$]\label{p3:prop:cuspidal}
Let $V$ be a Hermitian space of rank $n$ in the sense of \cref{p3:def:space} and $\lambda=(\lambda_\tau)$ a family of Harish-Chandra
parameters with the large gap for the signs of $V$ (by \cref{p3:lem:gapcheck} this applies to $V\in\{Y_0,W_1,\dots,W_m\}$ and
$\lambda=\varsigma$, by \cref{p3:lem:gapcheckY} to $V=Y_j$ with its parameter $\varsigma^{(j)}$). Let $K\subset G_f$ be open compact and $\cA_\lambda(V,K)$ the forms of type $e_\lambda$ and level $K$
(\cref{p3:def:typeform}).
\begin{enumerate}[label=(\roman*)]
\item The map $F\mapsto F$ identifies $\cA_\lambda(V,K)$ with the image of the orthogonal projection $R(e_\lambda)$ on $L^2([G])^K$,
 that is, with the space $L^2([G])^{K,\lambda}$ of highest weight vectors of weight $\Lambda$ in the $\pi_\lambda$-isotypic part of
 $L^2([G])^K$ (\cref{p3:prop:dsfacts}(e)). Equivalently,
 $\cA_\lambda(V,K)\cong\Hom_{G_\infty}(\pi_\lambda,L^2([G])^K)$, $\mathcal I\mapsto\mathcal I(v_\Lambda)$.
\item Every $F\in\cA_\lambda(V,K)$ is a cusp form: for every proper parabolic subgroup $P$ of $G_V$ defined over $E^+$ (equivalently,
 the stabiliser of a nonzero isotropic subspace of $V$), with unipotent radical $U_P$, $\int_{U_P(E^+)\backslash U_P(\Ah)}F(ug)\,du=0$ for all $g$. It is smooth, and
 rapidly decreasing.
\item $\cA_\lambda(V,K)$ is finite dimensional; its dimension is $\sum_\varPi m(\varPi)\dim\varPi_f^K$ over the cuspidal automorphic
 representations $\varPi$ of $G_V(\Ah)$ whose restriction to $G_\infty$ contains $\pi_\lambda$, so that $\varPi\cong\pi_\lambda\hat\otimes\varPi_f$ with $\varPi_f$ irreducible and unique up to isomorphism (\cref{p3:gf:fl:unitary}; we write $\varPi_\infty\cong\pi_\lambda$), $m(\varPi)$ the multiplicity.
\end{enumerate}
In particular the Petersson product makes $\cA_\lambda(V,K)$ a finite-dimensional Hilbert space, and the orthogonal projection of
$L^2([G])^K$ onto it is $F\mapsto R(e_\lambda)F$, $R(e_\lambda)F(g)=\int_{G_\infty}e_\lambda(y)F(gy)\,dy$. If $V$ is definite (all signs
equal at every $\tau$), (ii) is empty and (i), (iii) are \cref{p3:lem:defalg}.
\end{proposition}

\emph{Citations.} Harish-Chandra's theory of integrable discrete series (\cref{p3:prop:dsfacts}); Wallach's theorem that a
$(\mathfrak g,K)$-homomorphism from a tempered $(\mathfrak g,K)$-module into the square-integrable automorphic functions on $\Gamma\backslash G$ ($G$ the real
points of a connected semisimple $\Q$-group, $\Gamma$ of finite index in its integral points) takes values in the cusp forms \cite[Thm.~4.3, p.~233]{Wallach1984}
(opened; brought to the present setting in \cref{p3:gf:wallach:main}; Mui\'c uses it in the same way \cite[proof of Thm.~7-6, p.~26]{Muic2019smooth},
opened), with the temperedness of discrete series representations \cite[Cor.~8.52, p.~259]{Knapp1986}; boundedness, rapid decay and finite dimension of the forms are proved in \cref{p3:gf:siegel:decay,p3:gf:siegel:fin,p3:gf:siegel:Ltwo} from Mahler's
criterion \cref{p3:prop:reduction}(e) and the cusp estimate \cref{p6:gf:cusp}, without Siegel sets; Harish-Chandra's rapid decay and
finiteness theorem \cite[Ch.~I, \S2, Thm.~1, p.~8; p.~13; Corollary of Lemma~15, p.~15]{HarishChandra1968} give an alternative route
(\cref{p3:gf:rapid}), which rests on Borel's theorem on Siegel domains as quoted by Harish-Chandra (marked there) and is used nowhere in \ThisDocument{}; finite class number
\cite[5.1]{Borel1963} (opened).

\begin{proof}
\emph{Step 0: adelic to classical.} By \cref{p3:prop:reduction}(b) there are finitely many $g_i\in G_f$ ($i\in I$) with $G_f=\bigsqcup_{i\in I}\Gamma
g_iK$. Put $\Gamma_i=\Gamma\cap g_iKg_i^{-1}$, an arithmetic subgroup of $G_\infty=\prod_\tau\U(p_\tau,q_\tau)$ (embedded through the
infinite places; it is a congruence subgroup of the restriction of scalars of $G_V$ to $\Q$). Then $F\mapsto(F_i)_i$,
$F_i(x)=F(x,g_i)$, is a bijection from right $K$-invariant functions on $[G]$ to tuples of functions on $\Gamma_i\backslash G_\infty$,
compatible with right translation by $G_\infty$, and, up to the positive factors $\vol(K)$, an isometry $L^2([G])^K\cong
\bigoplus_iL^2(\Gamma_i\backslash G_\infty)$. Cusp conditions, smoothness, rapid decay and finite dimensionality can be checked on each
$\Gamma_i\backslash G_\infty$. For the cusp conditions: let $P$ be a proper parabolic subgroup over $E^+$ (read, like $\Gamma$, in the coordinates of \cref{p3:def:space}) and $g=(y,h)$ with $h=\gamma g_ik$
($\gamma\in\Gamma$, $k\in K$). The substitution $u\mapsto\gamma u\gamma^{-1}$ turns the constant term of $F$ along $P$ at $g$ into the constant term along the
proper parabolic $\gamma^{-1}P\gamma$ at $(\gamma^{-1}y,g_i)$. Since $U_P$ is a unipotent group over $E^+$, hence isomorphic to affine space as a variety,
$U_P(E^+)$ is dense in $U_P(\Af)$, so $U_P(\Af)=U_P(E^+)\,U_f^0$ with $U_f^0=U_P(\Af)\cap g_iKg_i^{-1}$; as the elements of $U_P(E^+)$ with finite
component in $U_f^0$ form $\Gamma_i\cap U_\infty$, $U_\infty$ the real points of $U_P$ (an element of $\Gamma_i$ whose real image lies in $U_\infty$ lies in $U_P(E^+)$, $U_P$ being Zariski closed) and
$F(u_\infty y,u_fg_i)=F_i(u_\infty y)$ for $u_f\in U_f^0$, a fundamental domain $D\times U_f^0$ ($D$ one for $\Gamma_i\cap U_\infty$ in $U_\infty$) shows that
the adelic constant term at $(y,g_i)$ equals $\vol(U_f^0)$ times $\int_{(\Gamma_i\cap U_\infty)\backslash U_\infty}F_i(uy)\,du$. So $F$ is cuspidal if and only if every $F_i$ has vanishing constant terms along every such $U_\infty$. The centre of $G_\infty$ is compact, so these questions reduce to the semisimple group
$G_\infty^{\mathrm{der}}=\prod_\tau\mathrm{SU}(p_\tau,q_\tau)$, on which $\pi_\lambda$ restricts to an irreducible integrable discrete series representation (proof of \cref{p3:gf:wallach:main}, (a));
the unipotent radicals of parabolic subgroups lie in $G_\infty^{\mathrm{der}}$.

\emph{Step 1: (i), one inclusion.} Let $F\in\cA_\lambda(V,K)$. $F$ is bounded and $[G]$ has finite volume (\cref{p3:prop:reduction}(c)),
so $F\in L^2([G])^K$. By \cref{p3:def:typeform}(iii) and integrability of $e_\lambda$ (\cref{p3:prop:dsfacts}(d)), $R(e_\lambda)F=F$, where
$R$ is the right regular representation of $G_\infty$ on $L^2([G])$, unitary. By \cref{p3:prop:dsfacts}(e), $F\in L^2([G])^{K,\lambda}$.

\emph{Step 2: cuspidality of the $\pi_\lambda$-isotypic part.} By Wallach's theorem \cite[Thm.~4.3, p.~233]{Wallach1984} in the form of
\cref{p3:gf:wallach:main} (below), applied on each $\Gamma_i\backslash G_\infty$ (Step 0), the $\pi_\lambda$-isotypic subspace of
$L^2(\Gamma_i\backslash G_\infty)$ lies in the cuspidal subspace, and a continuous function in it has all its constant terms identically zero. Hence $L^2([G])^{K,\lambda}\subset L^2_{\rm cusp}([G])$.

\emph{Step 3: (i), other inclusion, and (ii).} By \cref{p3:gf:siegel:Ltwo} every class in $L^2([G])^{K,\lambda}$ is represented by a form in
$\cA_\lambda(V,K)$; with Step~1, $F\mapsto F$ is a bijection of $\cA_\lambda(V,K)$ onto $L^2([G])^{K,\lambda}$ (a continuous function that vanishes almost
everywhere vanishes, the measure charging open sets), which is (i). Let $F\in\cA_\lambda(V,K)$. It is cuspidal: $F\in L^2([G])^{K,\lambda}$ (Step~1), and by
Step~2, through Step~0, the continuous functions $F_i$ have all their constant terms identically zero. It is smooth: by \cref{p3:gf:siegel:repro},
$F(gx)=\int_{G_\infty}\beta(x^{-1}y)F(gy)\,dy$ with $\beta\in C_c^\infty(G_\infty)$, which is smooth in $x\in G_\infty$, and $F$ is locally constant in the $G_f$-variable. It is
rapidly decreasing in the sense of the height of \cref{p3:prop:reduction}(e) by \cref{p3:gf:siegel:decay}. This proves (i) and (ii); no Siegel set and no
rapid-decay theorem from the literature is used (\cref{p3:gf:siegel:route}).

\emph{Step 4: (iii).} By (i)--(ii), $\cA_\lambda(V,K)$ consists of cusp forms with fixed $K_\infty$-type $\tau_\Lambda$ and fixed
infinitesimal character, and right $K$-invariant; this space is finite dimensional by \cref{p3:gf:siegel:fin} (a form of level $K$ has level $K\cap K_0$, which is open and compact).
Harish-Chandra's finiteness theorem, which is not used, gives the same:
\cite[Ch.~I, \S2, Thm.~1, p.~8]{HarishChandra1968} applied to each $\Gamma_i\backslash G_\infty$ (with $x\mapsto x^{-1}$ to pass to
Harish-Chandra's $G/\Gamma$, and $\sigma=\tau_\Lambda$). Its hypotheses \cite[Ch.~I, \S1, pp.~1--2]{HarishChandra1968} hold:
$\mathrm{Res}_{E^+/\Q}G_V$ is connected (so conditions 2), 2$'$) there hold), it has no non-trivial $\Q$-rational characters (these are $E^+$-rational
characters of $G_V$, which factor through $\det\colon G_V\to\U(1)$, an anisotropic torus over $E^+$; so condition 1) holds), and $\Gamma_i$ is
arithmetic. The dimension formula is (i) together with the
decomposition $L^2_{\rm cusp}([G])=\widehat\bigoplus_\varPi m(\varPi)\varPi$ and $\Hom_{G_\infty}(\pi_\lambda,\varPi)\cong\varPi_f$ as representations of $G_f$ when $\varPi\cong\pi_\lambda\hat\otimes\varPi_f$, $\Hom_{G_\infty}(\pi_\lambda,\varPi)=0$ for the other $\varPi$ (\cref{p3:gf:fl:unitary}), so that $\Hom_{G_\infty}(\pi_\lambda,\varPi^K)\cong\varPi_f^K$.
\end{proof}

\emph{The hypotheses hold because:} $G_V$ is connected reductive over $E^+$ with anisotropic centre $\U(1)$, $\Gamma_i$ are congruence
subgroups, and $\pi_\lambda$ is integrable by \cref{p3:prop:dsfacts}(d) and \cref{p3:lem:gapcheck,p3:lem:gapcheckY}. Wallach works with the real points of a connected semisimple $\Q$-group and a
subgroup of finite index of its integral points; Step~0 and \cref{p3:gf:wallach:main} reduce to this case.

\begin{lemma}[\NumberTag{AUT}\enspace Forms of type $e_\lambda$ are cuspidal]\label{p3:lem:formcusp}
Let $V$, $\lambda$, $K$ be as in \cref{p3:prop:cuspidal}. Every $F\in\cA_\lambda(V,K)$ satisfies $\int_{U_P(E^+)\backslash U_P(\Ah)}F(ug)\,du=0$ for
every proper parabolic subgroup $P$ of $G_V$ over $E^+$ and every $g\in G$.
\end{lemma}
\begin{proof} By Step~1 of the proof of \cref{p3:prop:cuspidal}, $F\in L^2([G])^{K,\lambda}$; through the isometry of Step~0 each $F_i$ is a continuous
function in the $\pi_\lambda$-isotypic subspace of $L^2(\Gamma_i\backslash G_\infty)$, so by the last assertion of \cref{p3:gf:wallach:main} (Step~2) its constant
terms vanish identically, and by Step~0 so do those of $F$. Steps~0--2 use neither rapid decay nor finite dimension.\end{proof}

\emph{Wallach's theorem.} Wallach \cite[\S2, pp.~227--228; Thm.~4.3, p.~233]{Wallach1984} works in the following setting. $\mathbf G$ is a connected semisimple
affine algebraic group over $\Q$, given as the zero set in $\GL(N,\C)$ of polynomials with rational coefficients; $G=\mathbf G(\R)$ (not necessarily
connected); $\Gamma\subset\mathbf G_{\Z}=\GL(N,\Z)\cap\mathbf G(\C)$ is a subgroup of finite index; $K$ is a maximal compact subgroup of $G$, and
$\|g\|$ is the Hilbert--Schmidt norm of $g$ for a $K$-invariant inner product on $\C^N$. An \emph{automorphic function} is a $C^\infty$
function $f$ on $\Gamma\backslash G$ with (1) $|x\cdot f(g)|\le C_x\|g\|^r$ for $g\in G$, $x\in U(\mathfrak g)$ (right derivatives), (2) $f$ right $K$-finite,
(3) $\dim Z(\mathfrak g)\cdot f<\infty$; their space is $\mathcal A(\Gamma,G)$. For a parabolic subgroup $\mathbf P=\mathbf M\mathbf N$ defined over $\Q$
(Levi decomposition over $\Q$) the constant term is $f_{\mathbf P}(g)=\int_{\Gamma\cap N\backslash N}f(ng)\,dn$, $N=\mathbf N(\R)$; $f$ is a \emph{cusp form}
if $f_{\mathbf P}=0$ for every proper $\mathbf P$ defined over $\Q$ \cite[p.~232]{Wallach1984} (Wallach states the definition through
$\lambda_{\mathbf P}(f)=f_{\mathbf P}|_M$ and notes on the same page that it is equivalent to $f_{\mathbf P}=0$). An irreducible admissible
$(\mathfrak g,K)$-module is \emph{tempered} if it is isomorphic to the $(\mathfrak g,K)$-module of $K$-finite $C^\infty$ vectors of a unitary tempered
representation of $G$ \cite[p.~230]{Wallach1984}. \emph{Theorem 4.3} reads: if $V$ is a tempered $(\mathfrak g,K)$-module and $T\colon V\to\mathcal
A(\Gamma,G)\cap L^2(\Gamma\backslash G)$ is a $(\mathfrak g,K)$-module homomorphism, then $T(V)$ consists of cusp forms.

\emph{What is changed here.} The group of \cref{p3:prop:cuspidal} is the reductive group $G_\infty=\prod_\tau\U(p,q)$ with compact centre, the
discrete groups $\Gamma_i$ of Step~0 are congruence subgroups that need not lie in an integral form, and the statement needed is about the
$\pi_\lambda$-isotypic subspace of $L^2(\Gamma_i\backslash G_\infty)$, not about a $(\mathfrak g,K)$-homomorphism into smooth functions of moderate
growth. The lemma below passes to the derived group, to a subgroup of finite index lying in an integral form, and to $K$-finite vectors, and checks
Wallach's hypotheses there; temperedness of the discrete series is taken from Knapp. Integrability of $\pi_\lambda$ is not used: only that
$\pi_\lambda$ is a discrete series representation.

\emph{Notation.} Let $V$, $\lambda$, $K$, $g_i$ and $\Gamma_i\subset G_\infty$ be as in Step~0 of the proof of \cref{p3:prop:cuspidal}. Let
$G^1=\prod_\tau\bigl(\U(\diag\varepsilon)\cap\mathrm{SL}_n(\C)\bigr)\cong\prod_\tau\mathrm{SU}(p,q)$, $K^1=K_\infty\cap G^1$, $Z_\infty=\prod_\tau Z$
the centre of $G_\infty$ ($Z=\{zI_n:|z|=1\}$), $\Gamma^1=\Gamma_i\cap G^1$, and let $\chi$ be the central character of $\pi_\lambda$ (it exists by Schur's lemma;
by \cref{p3:gf:sutou}(iii) it is $z\mapsto\prod_\tau z_\tau^{s_{\lambda_\tau}}$). For a unipotent subgroup $U_P$ as in \cref{p3:prop:cuspidal}(ii) let
$U_\infty\subset G_\infty$ be its group of real points in the coordinates of \cref{p3:def:space} (the image of $U_P(E^+\otimes\R)$ under conjugation by
$x_\infty^{-1}$). Call a class $F\in L^2(\Gamma_i\backslash G_\infty)$ \emph{cuspidal} if for every such $U_\infty$ the constant term
$F_U(g)=\int_{(\Gamma_i\cap U_\infty)\backslash U_\infty}F(ug)\,du$ vanishes for almost all $g$; $L^2_{\rm cusp}(\Gamma_i\backslash G_\infty)$ is the space of
cuspidal classes.

\begin{lemma}[\NumberTag{AUT}\enspace Wallach's theorem on $\Gamma_i\backslash G_\infty$]\label{p3:gf:wallach:main}
Let $\mathcal I\colon\pi_\lambda\to L^2(\Gamma_i\backslash G_\infty)$ be a continuous $G_\infty$-homomorphism and $v$ a $K_\infty$-finite vector of
$\pi_\lambda$. Then $\mathcal I(v)$ has a smooth representative $F_v$, and $\int_{(\Gamma_i\cap U_\infty)\backslash U_\infty}F_v(ug)\,du=0$ for every
$g\in G_\infty$ and every $U_\infty$ as above. The $\pi_\lambda$-isotypic subspace of $L^2(\Gamma_i\backslash G_\infty)$ (the closed span of the images of all such
$\mathcal I$) is contained in $L^2_{\rm cusp}(\Gamma_i\backslash G_\infty)$; and a continuous function in it has all its constant terms $F_U$ identically zero.
\end{lemma}

\begin{proof}
If $V$ is anisotropic over $E$ (in particular if $n=1$) there is no proper parabolic subgroup and nothing is to be proved; let $n\ge2$.

\emph{(a) the restriction of $\pi_\lambda$ to $G^1$.} The product over $\tau$ of the map $m$ of \cref{p3:gf:sutou}(i) is a surjective homomorphism
$Z_\infty\times G^1\to G_\infty$, $(z,y)\mapsto zy$, with finite kernel, and $\int_{G_\infty}\Phi\,dg=\kappa\int_{Z_\infty}\int_{G^1}\Phi(zy)\,dy\,dz$ for Borel
$\Phi\ge0$, with $\kappa>0$ and $dz$ of mass one (Fubini over the factors). Let $\omega=\pi_\lambda|_{G^1}$. It is irreducible, because $Z_\infty$ acts by
scalars and $G_\infty=Z_\infty G^1$ (as in the proof of \cref{p3:gf:sutou}(iii)); its $K^1$-finite vectors are the $K_\infty$-finite vectors of $\pi_\lambda$,
because $K_\infty=Z_\infty K^1$ (as in \cref{p3:gf:sutou}(iv)); and its matrix coefficients are square integrable on $G^1$: if $c(g)=\langle u,\pi_\lambda(g)w\rangle$
then $|c(zy)|=|c(y)|$, so $\int_{G^1}|c|^2\,dy=\kappa^{-1}\int_{G_\infty}|c|^2\,dg<\infty$ by \cref{p3:prop:dsfacts}(c) (on each factor, hence on $G_\infty$). $G^1$ is a linear connected
semisimple group, hence linear connected reductive in the sense of \cite[p.~3]{Knapp1986}, with maximal compact subgroup $K^1$. By
\cite[Thm.~8.1, p.~205]{Knapp1986} $\omega$ is admissible in the sense of \cite[p.~207]{Knapp1986}; by \cite[Prop.~8.5, p.~208]{Knapp1986} its $K^1$-finite
vectors are $C^\infty$ and form a $(\mathfrak g^1,K^1)$-module $V_\omega$, which is irreducible by \cite[Cor.~8.11, p.~212]{Knapp1986}; by
\cite[Cor.~8.14, p.~214]{Knapp1986} every element of the centre $Z(\mathfrak g^1)$ of $U(\mathfrak g^1_\C)$ acts on $V_\omega$ by a scalar. So $\omega$ is in
the discrete series of $G^1$ in the sense of \cite[remarks after Thm.~8.51, p.~258]{Knapp1986}, and by \cite[Cor.~8.52, p.~259]{Knapp1986} (with $r=0$)
each $K^1$-finite matrix coefficient of $\omega$ is dominated by a multiple of the spherical function $\varphi_0^{G^1}$, which is the definition of a
tempered representation in \cite[Ch.~VII, \S11, p.~198]{Knapp1986}. The same coefficients are bounded (by $\|u\|\,\|w\|$) and square integrable,
hence lie in $L^{2+\epsilon}(G^1)$ for every $\epsilon>0$; for irreducible admissible representations the two conditions are equivalent
\cite[Thm.~8.53, (a)$\Leftrightarrow$(d), p.~260]{Knapp1986}. Wallach calls an irreducible admissible $(\mathfrak g,K)$-module tempered if it is the
$(\mathfrak g,K)$-module of $K$-finite vectors of a unitary tempered representation, and refers for the definition of the latter to Harish-Chandra
and to Borel--Wallach \cite[p.~230]{Wallach1984}, which were not opened here; we take his definition to be one of the two formulations above (they are equivalent by Knapp's
theorem), and under either of them $V_\omega$ is a tempered $(\mathfrak g^1,K^1)$-module in Wallach's sense. (In his proof
temperedness enters only through the condition on exponents \cite[Cor.~3.3, p.~231]{Wallach1984}.)

\emph{(b) $\Gamma^1$ has finite index in $\Gamma_i$.} Let $\gamma\in\Gamma_i$ and let $\delta=x\gamma x^{-1}\in\U(J)(E^+)$ be the rational point it comes
from. Its finite component lies in the compact group $x_fg_iKg_i^{-1}x_f^{-1}$, so $\det\delta\in E^\times$ lies in a compact subgroup of $\mathbb A_{E,f}^\times$,
hence in $\widehat{\cO}_E^\times$, so $\det\delta\in\cO_E^\times$; and $\det\delta\cdot\overline{\det\delta}=1$. Since $E$ is a CM field, every embedding
$\tilde\sigma\colon E\to\C$ satisfies $\tilde\sigma(\bar u)=\overline{\tilde\sigma(u)}$, so $|\tilde\sigma(\det\delta)|=1$ for all $\tilde\sigma$. The units with this
property form a finite set, because $\cO_E$ is discrete in $E\otimes_\Q\R$ and the set is bounded there. The component of $\gamma$ at $\tau$ has
determinant $\tau(\det\delta)$, so $\gamma\in G^1$ if and only if $\det\delta=1$. Thus $\gamma\mapsto\det\delta$ embeds $\Gamma_i/\Gamma^1$ into a finite group.

\emph{(c) smooth representatives and restriction to $G^1$.} Let $v\in V_\omega$. Let $\Pi$ be the orthogonal projection of the space of $\pi_\lambda$ onto
the sum of the finitely many $K^1$-isotypic components that contain components of $v$; it is finite dimensional (admissibility), and
$\Pi=\omega(\mu)$ for the measure $\mu=\sum_\sigma\dim\sigma\,\overline{\operatorname{tr}\sigma(k)}\,dk$ on $K^1$ (sum over those $K^1$-types $\sigma$).
For $\delta\in C_c^\infty(G^1)$, $\Pi\,\omega(\delta)=\omega(\mu\ast\delta)$ with $\mu\ast\delta\in C_c^\infty(G^1)$. The vectors $\omega(\mu\ast\delta)v$ form a
linear subspace of the finite-dimensional range of $\Pi$, hence a closed one; for an approximate identity $\delta_j$, $\Pi\omega(\delta_j)v\to\Pi v=v$.
Hence $v=\omega(\beta)v$ for some $\beta\in C_c^\infty(G^1)$, and in the same way $v=\pi_\lambda(\beta')v$ for some $\beta'\in C_c^\infty(G_\infty)$. Then
$\mathcal I(v)=\mathcal I(\pi_\lambda(\beta')v)=R(\beta')\mathcal I(v)$, and $F_v:=R(\beta')\mathcal I(v)$, $F_v(g)=\int\beta'(y)\mathcal I(v)(gy)\,dy$, is a smooth
function on $\Gamma_i\backslash G_\infty$ representing $\mathcal I(v)$; it is the only continuous representative, since Haar measure charges every non-empty open set.
For $z\in Z_\infty$, $R(z)F_v$ and $\chi(z)F_v$ are continuous and equal almost
everywhere ($R(z)\mathcal I(v)=\mathcal I(\pi_\lambda(z)v)$), hence $F_v(gz)=\chi(z)F_v(g)$ for all $g$. Likewise, for $\varphi\in C_c^\infty(G^1)$, the
continuous function $R(\varphi)F_v$ (integration over $G^1$) represents $\mathcal I(\omega(\varphi)v)$, and for $k\in K^1$, $R(k)F_v=F_{\omega(k)v}$. Put
$f_v=F_v|_{G^1}$, a smooth function on $\Gamma^1\backslash G^1$ with $F_v(zy)=\chi(z)f_v(y)$ ($z$ is central). In particular $f_v=R(\beta)f_v$ and
$f_{\omega(k)v}=R(k)f_v$.

\emph{$L^2$.} Let $\psi\ge0$ be a Borel function on $G_\infty$ with $\sum_{\gamma\in\Gamma^1}\psi(\gamma g)=1$, and $\bar\psi(y)=\int_{Z_\infty}\psi(zy)\,dz$ on
$G^1$; then $\sum_{\gamma\in\Gamma^1}\bar\psi(\gamma y)=1$ ($\Gamma^1$ commutes with $Z_\infty$). Since $|F_v(zy)|=|f_v(y)|$,
\[
\int_{\Gamma^1\backslash G_\infty}|F_v|^2=\int_{G_\infty}\psi|F_v|^2=\kappa\int_{G^1}\bar\psi\,|f_v|^2=\kappa\int_{\Gamma^1\backslash G^1}|f_v|^2 ,
\]
and the left side is $[\Gamma_i:\Gamma^1]\int_{\Gamma_i\backslash G_\infty}|F_v|^2<\infty$ by (b). The same computation with $F_v$ replaced by $1$ gives
$\vol(\Gamma^1\backslash G^1)=\kappa^{-1}[\Gamma_i:\Gamma^1]\vol(\Gamma_i\backslash G_\infty)$, which is finite by \cref{p3:prop:reduction}(c) and Step~0 of the proof of \cref{p3:prop:cuspidal}.

\emph{(d) Wallach's setting.} Let $\mathbf H=\mathrm{Res}_{E^+/\Q}\mathrm{SU}(J)$, viewed through the action of $\mathrm{SU}(J)(E^+)$ on $E^n$ regarded as a
$\Q$-vector space of dimension $N=2n[E^+:\Q]$; after the choice of a $\Q$-basis of $E^n$ it is a connected semisimple algebraic subgroup of $\GL(N,\C)$
defined over $\Q$ (over $\C$ it is $\prod_\sigma\mathrm{SL}_n(\C)$, see (f), which is connected and semisimple for $n\ge2$). Conjugation by $x_\infty$
identifies $\mathbf H(\R)=\prod_\tau\mathrm{SU}(J)(E^+_\tau)$ with $G^1$, and conjugation by $x$ identifies $\Gamma^1$ with $\mathbf H(\Q)\cap K'$, where
$K'=x_fg_iKg_i^{-1}x_f^{-1}\cap\mathbf H(\Af)$ is open and compact in $\mathbf H(\Af)$. Also $\mathbf H_\Z=\mathbf H(\Q)\cap K_\Z$ with
$K_\Z=\mathbf H(\Af)\cap\prod_p\GL(N,\Z_p)$, open and compact in $\mathbf H(\Af)$ (a rational matrix lying in $\GL(N,\Z_p)$ for all $p$ lies in $\GL(N,\Z)$).
$K'\cap K_\Z$ is open in both, hence of finite index in both; so $\Gamma''=\mathbf H(\Q)\cap K'\cap K_\Z$ has finite index in $\Gamma^1$ and in $\mathbf H_\Z$.
Wallach's hypotheses hold for $\mathbf G=\mathbf H$, $G=G^1$, $\Gamma=\Gamma''$, $K=K^1$.

\emph{(e) the homomorphism $T$.} Define $T(v)=f_v$ for $v\in V_\omega$; it is linear. We check that $T$ maps into $\mathcal A(\Gamma'',G^1)\cap
L^2(\Gamma''\backslash G^1)$ and is a $(\mathfrak g^1,K^1)$-homomorphism. $f_v$ is smooth and left $\Gamma''$-invariant, and square integrable on
$\Gamma''\backslash G^1$ by (c) ($[\Gamma^1:\Gamma'']<\infty$). For $x\in U(\mathfrak g^1)$ let $\beta_x\in C_c^\infty(G^1)$ be the function with
$\omega(x)\omega(\beta)=\omega(\beta_x)$ (differentiation of $y\mapsto\beta(y)$ under left translation). Differentiating under the integral sign,
$x\cdot f_v=x\cdot R(\beta)f_v=R(\beta_x)f_v$, and $R(\beta_x)f_v$ is the restriction of the continuous representative of $\mathcal I(\omega(\beta_x)v)=
\mathcal I(\omega(x)v)$, that is $x\cdot f_v=f_{\omega(x)v}$. With $f_{\omega(k)v}=R(k)f_v$ this shows that $T$ is a $(\mathfrak g^1,K^1)$-homomorphism.
(2): the span of $R(K^1)f_v=T(\omega(K^1)v)$ is finite dimensional. (3): $z\cdot f_v=f_{\omega(z)v}$ is a multiple of $f_v$ for $z\in Z(\mathfrak g^1)$
((a)). (1): put $\phi(y)=f_v(y^{-1})$, a function on $G^1/\Gamma''$ in Harish-Chandra's convention. Then $R(\beta_x)f_v(g^{-1})=\int\beta_x(gy^{-1})\phi(y)\,dy=
(\beta_x\ast\phi)(g)$, and by \cite[Ch.~I, Lemma~9, p.~9, with the Remark and Corollary following it, p.~10]{HarishChandra1968} there are $c_x$ and
$N_1$, with $N_1$ independent of $x$, such that $|(\beta_x\ast\phi)(g)|\le c_x\|g\|^{N_1}\|\phi\|_{L^1(G^1/\Gamma'')}$; here $\|\phi\|_{L^1}\le
\vol(\Gamma''\backslash G^1)^{1/2}\|f_v\|_{L^2}<\infty$, and $\|g^{-1}\|\le N!\,\|g\|^{N-1}$ (as $\det g=1$, $g^{-1}$ is the adjugate, whose entries are $(N-1)$-minors of $g$; this is property~3) of \cite[Ch.~I, \S2, p.~6]{HarishChandra1968}, stated there without proof), so $N_0=N-1$. So
$|x\cdot f_v(g)|\le C_x\|g\|^{N_0N_1}$ with an exponent independent of $x$. Harish-Chandra's norm is the Hilbert--Schmidt norm for the standard inner
product of $\C^N$ and Wallach's that for a $K^1$-invariant one; they differ by at most a constant factor. Harish-Chandra's hypotheses \cite[Ch.~I,
\S1, p.~1, conditions 1), 2)]{HarishChandra1968} hold for $\mathbf H$: it is connected and semisimple, so it has no non-trivial rational character, and
condition 2) concerns connected components only; $\Gamma''$ is arithmetic, as Harish-Chandra assumes from \cite[Ch.~I, \S2, p.~6]{HarishChandra1968} on.
Lemma~9 is stated after his assumption $G=\mathfrak S\Xi\Gamma$ (p.~9), but that assumption serves Lemma~6 only: the proof of Lemma~9 (p.~10) uses
only Lemma~8, which follows from the volume bound of Lemma~7 (quoted there from Borel's Paris lectures and Harish-Chandra, IHES~27, not proved in these notes) and the discreteness of $\Gamma$, and properties~2) and~3) of the norm (p.~6; 3) is proved above for $\mathbf H$).

\emph{(f) Wallach's theorem and the return to $G_\infty$.} By \cite[Thm.~4.3, p.~233]{Wallach1984}, applied to $V_\omega$ and $T$, every $f_v$ is a cusp
form for $\Gamma''$: $\int_{\Gamma''\cap N\backslash N}f_v(ny)\,dn=0$ for all $y\in G^1$ and every proper parabolic $\mathbf P\subset\mathbf H$ defined over
$\Q$, $N$ the real points of its unipotent radical \cite[p.~232]{Wallach1984}. Let $P\subset G_V$ be a proper parabolic subgroup over $E^+$, the
stabiliser of a nonzero isotropic subspace $W\subset E^n$, with unipotent radical $U_P$; $U_P\subset\mathrm{SU}(J)$ since its elements are unipotent. Put
$\mathbf P=\mathrm{Res}_{E^+/\Q}(P\cap\mathrm{SU}(J))$, a $\Q$-subgroup of $\mathbf H$. Over $\C$, $\mathbf H_\C$ is the product over the embeddings
$\sigma\colon E^+\to\R$ of copies of $\mathrm{SL}_n(\C)$ (identify $E\otimes_{E^+,\sigma}\C=\C\times\C$ and project to the first factor), and $\mathbf P_\C$ is
the product of the stabilisers of the flags $W_\sigma\subset W_\sigma^\perp$, $W_\sigma$ the image of $W\otimes_{E^+,\sigma}\C$, where $0\ne W_\sigma\ne\C^n$
(an element of $\U(J)$ that preserves $W$ preserves $W^\perp$). So $\mathbf P$ is a proper parabolic subgroup of $\mathbf H$ defined over $\Q$, with unipotent
radical $\mathrm{Res}_{E^+/\Q}U_P$, whose real points are $U_\infty$ after conjugation by $x_\infty$. Now let $g=zy$ with $z\in Z_\infty$, $y\in G^1$. As
$U_\infty\subset G^1$, $\Gamma_i\cap U_\infty=\Gamma^1\cap U_\infty$, which contains $\Gamma''\cap U_\infty$ with finite index $e$, and
\[
\int_{(\Gamma_i\cap U_\infty)\backslash U_\infty}F_v(uzy)\,du=\chi(z)\int_{(\Gamma^1\cap U_\infty)\backslash U_\infty}f_v(uy)\,du=\frac{\chi(z)}e
\int_{(\Gamma''\cap U_\infty)\backslash U_\infty}f_v(uy)\,du=0 .
\]
This proves the first assertion.

\emph{(g) the isotypic subspace.} The map $F\mapsto F_U$ is continuous from $L^2(\Gamma_i\backslash G_\infty)$ to $L^2(C)$ for every compact
$C\subset G_\infty$: with $D\subset U_\infty$ a compact set mapping onto $(\Gamma_i\cap U_\infty)\backslash U_\infty$ (compact, as the unipotent radical of a
$\Q$-parabolic \cite[p.~229]{Wallach1984}), Cauchy--Schwarz and the change of variables $g\mapsto ug$ give
$\int_C|F_U|^2\le\vol(D)\int_D\int_{uC}|F|^2\,dg\,du\le\vol(D)^2\,M\,\|F\|^2_{L^2(\Gamma_i\backslash G_\infty)}$, where $M$ is the (finite) number of
$\gamma\in\Gamma_i$ with $\gamma DC\cap DC\ne\emptyset$. Hence $L^2_{\rm cusp}(\Gamma_i\backslash G_\infty)$ is closed. The $K_\infty$-finite vectors of $\pi_\lambda$
are dense, so by the first assertion every $\mathcal I(\pi_\lambda)$ lies in $L^2_{\rm cusp}$, and so does the closed span of these images. If $F$ is
continuous and cuspidal, $F_U$ is continuous ($(\Gamma_i\cap U_\infty)\backslash U_\infty$ is compact) and vanishes almost everywhere, hence everywhere.
\end{proof}

\begin{remark}[Wallach's estimate on Siegel sets]\label{p3:gf:wallach:route}
Wallach's proof of Thm.~4.3 (pp.~233--234) combines the square integrability of $T(V)$ on Siegel sets (formula (3) of his \S4, p.~231) with an
elementary estimate in the appendix \cite[Lemma~A.1, p.~235]{Wallach1984}, the expansion of constant terms along the exponents of $V$ (his \S3 and
Lemma~4.2, p.~233), and the condition on the exponents of a tempered module \cite[Cor.~3.3, p.~231]{Wallach1984}; integrability is not used. An alternative to the lemma is to cite Mui\'c's account \cite[proof of Thm.~7-6, p.~26]{Muic2019smooth}, which applies
Wallach's theorem to integrable discrete series of a connected semisimple group and a congruence subgroup; it would still need the passage from
$\U(p,q)$ of Step~0 and does not display Wallach's hypotheses, which is why the lemma checks them. Our proof of \cref{p3:prop:cuspidal} uses
integrability elsewhere (Steps 1 and 3 there, and \cref{p3:lem:convform}). The formalisation proves the cuspidality directly (\cref{p3:rem:cuspLean}).
\end{remark}

\emph{The cusp estimate.} The lemmas of this part bound a form of type $e_\lambda$ at a point high in a cusp by its oscillation near that point
(\cref{p6:gf:cusp}); \cref{p3:gf:siegel:halving} below turns this into rapid decay. They use the geometry of numbers of \cref{p3:gf:geomnum,p3:gf:latticegen},
the rounding in the proof of \cref{p3:lem:shortbasis}, the adelic form of Minkowski's second theorem (\cref{p5:gf:CK:minkowski}, from Bombieri and Vaaler), and
the vanishing of constant terms of \cref{p3:lem:formcusp}; nothing of Steps~3 and~4 of the proof of \cref{p3:prop:cuspidal} enters.

\emph{Conventions for \cref{p5:gf:CK:minkowski}.} In that lemma $\mathbb A_f=\mathbb A_{E,f}$, $\Ohat=\prod_w\mathcal O_w$ ($w$ over the finite places of $E$), $v$ runs
over the $f$ complex places of $E$, $\sigma_v$ is a chosen embedding inducing $v$ (we take $\sigma_v\in\Phi$), and $\rd_E=|d_E|^{1/(2f)}$ is the root discriminant
of $E$ ($d_E$ the discriminant, $[E:\Q]=2f$). For $a\in\mathbb A_f^\times$ let $[a]=\prod_w|a_w|_w^{-1}$ (normalised absolute values, $|\varpi_w|_w=N(w)^{-1}$) be the
\emph{generalised index}: $[a]=[\Ohat:a\Ohat]$ if $a\in\Ohat$, $[ab]=[a][b]$, $[\bar a]=[a]$, $[a]=1$ for $a\in\Ohat^\times$, and
$[e]=|N_{E/\Q}(e)|$ for $e\in E^\times$ (product formula).

\begin{lemma}[\NumberTag{ALG}\enspace Minkowski's second theorem, adelic form]\label{p5:gf:CK:minkowski}
Let $s\ge1$, $a\in GL_s(\mathbb A_f)$, $r_v\in GL_s(\C)$ for each complex place $v$, and $\mathcal M=E^s\cap a\Ohat^s$. There are
$E$-linearly independent $c_1,\dots,c_s\in\mathcal M$ with
\[
\prod_{i=1}^s\Bigl(\sum_v\|r_v^{-1}\sigma_v(c_i)\|^2\Bigr)^{f}\ \le\ (2fs\,\mathrm{rd}_E)^{fs}\,[\det a]\prod_v|\det r_v|^{-2}.
\]
\end{lemma}
\begin{proof}
Apply \cite[Theorem~3, p.~18]{BombieriVaaler1983} with $k=E$, $d=[E:\Q]=2f$, $L=s$, $S_v=\{x\in\C^s:\|r_v^{-1}x\|<1\}$ at the complex
places (nonempty, open, convex, symmetric, bounded) and $M_w=a_w\mathcal O_w^s$ at the finite places ($=\mathcal O_w^s$ for almost all
$w$); then the $k$-lattice of loc.\ cit.\ is $\bigcap_w(E^s\cap M_w)=\mathcal M$. With the Haar measures of \cite[\S II.2, p.~16]{BombieriVaaler1983}
(twice Lebesgue measure on each complex coordinate; at $w$ the measure with $\beta_w(\mathcal O_w)=N(\mathfrak D_w)^{-1/2}$, $\mathfrak D_w$ the local
different, which is their $|\mathfrak D_w|_w^{d/2}$ in their normalisation of $|\cdot|_w$),
\[
V(\mathscr S)=\prod_v2^s|\det r_v|^2\frac{\pi^s}{s!}\cdot\prod_w\frac{|\det a_w|_w}{N(\mathfrak D_w)^{s/2}}
=\frac{(2\pi)^{fs}}{(s!)^f}\,\prod_v|\det r_v|^2\,[\det a]^{-1}\,|d_E|^{-s/2},
\]
using $\prod_wN(\mathfrak D_w)=N(\mathfrak D_E)=|d_E|$ \cite[Ch.~III, Theorem~(2.9), p.~201]{Neukirch1999}. Their Theorem~3 gives
$(\lambda_1\cdots\lambda_s)^{2f}\le2^{2fs}/V(\mathscr S)$, where $\lambda_i$ is the infimum of the $\lambda>0$ such that $\mathcal M\cap\prod_v\lambda
S_v$ contains $i$ independent vectors (their (3.2)). Put $\theta=\sqrt\pi$. Inductively choose $c_i\in\mathcal M\cap\prod_v\theta\lambda_iS_v$
outside the span of $c_1,\dots,c_{i-1}$ (possible as $\theta\lambda_i>\lambda_i>0$, so this set contains $i$ independent vectors). Then
$\sum_v\|r_v^{-1}\sigma_v(c_i)\|^2<f\pi\lambda_i^2$, and with $(s!)^f\le s^{fs}$ and $|d_E|^{s/2}=\mathrm{rd}_E^{fs}$,
\begin{equation*}
    \begin{aligned}
\prod_i\Bigl(\sum_v\|r_v^{-1}\sigma_v(c_i)\|^2\Bigr)^f &\le(f\pi)^{fs}\Bigl(\frac2\pi\Bigr)^{fs}(s!)^f|d_E|^{s/2}[\det a]\prod_v|\det r_v|^{-2}\\
&\le(2fs\,\mathrm{rd}_E)^{fs}[\det a]\prod_v|\det r_v|^{-2}.\qedhere
    \end{aligned}
\end{equation*}
The proof is now complete.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace high in the cusp a form is bounded by its oscillation]\label{p6:gf:cusp}
Let $V$ be a hermitian space of rank $n$ (\cref{p3:def:space}), $\lambda$ a family of parameters with the large gap for its signs, $M\ge1$ an
integer and $F\in\cA_\lambda(V,K(M))$, $K(M)$ the principal congruence subgroup. Let $0<\delta\le1$ and $g\in G$ with
$\lambda_1(g)<(\delta/(M\kappa_E^2))^{n}$, $\kappa_E=8fn\,\rd_E+48n^6f^2N_E+1$. Then
$|F(g)|\le\sup\{|F(gv)-F(g)|:\ v\in G_\infty,\ \|v_\tau-1\|\le\delta\ \forall\tau\}$.
\end{lemma}

We use the notation of \cref{p3:gf:latticegen}: for a space $V=(J,x)$ of rank $n$ and $g\in G$, $P=xg$, the $\cO_E$-lattice $L_g=E^n\cap P_f\widehat\cO^n$, the norm
$\|y\|_g^2=\sum_{\tau\in\Phi}\|P_\tau^{-1}\tau(y)\|^2$, $\lambda_1(g)$ the first minimum (the height of \cref{p3:prop:reduction}(e)), and $h(y,y')=y^{\mathsf H}Jy'$.

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace a short frame with an isotropic part]\label{p6:gf:cusp:frame}
Let $V$, $g$ be as above, $\kappa_1=(2fn\,\rd_E)^{1/2}$ and $0<\eta\le1$, and suppose $\lambda_1(g)<(\eta/\kappa_1)^n$. Then $n\ge2$, and there are $E$-linearly independent
$y_1,\dots,y_n\in L_g$ and an integer $1\le i\le n/2$ such that, with $\alpha_j=\|y_j\|_g$:
\begin{enumerate}[label=(\alph*)]
\item $\alpha_1\le\dots\le\alpha_n$ and $\prod_j\alpha_j\le\kappa_1^{\,n}$;
\item $\alpha_a\alpha_b<\eta$ for $a\le i$ and $b\le n-i$;
\item $h(y_a,y_b)=0$ for $a\le i$, $b\le n-i$; hence $\mathsf U=\langle y_1,\dots,y_i\rangle$ is totally isotropic and $\mathsf U^\perp=\langle y_1,\dots,y_{n-i}\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: Minkowski.} Apply \cref{p5:gf:CK:minkowski} with $s=n$, $a=P_f\in GL_n(\Ah_f)$ and $r_\tau=P_\tau$ ($\tau\in\Phi$, one embedding for each complex place of $E$);
then $\mathcal M=E^n\cap a\widehat\cO^n=L_g$ and $\sum_\tau\|r_\tau^{-1}\tau(c)\|^2=\|c\|_g^2$. The volume factor is $1$: in the generalised index $[\cdot]$
(the conventions before \cref{p5:gf:CK:minkowski}), $[\det g_f]=1$ because $\det g_f\overline{\det g_f}=1$, and $x_f^{\mathsf H}Jx_f=1$ gives $[\det x_f]^2[\det J]=1$, i.e.\
$[\det x_f]=|N_{E^+/\Q}(\det J)|^{-1}$ ($\det J\in E^+$, $[e]=|N_{E/\Q}(e)|=N_{E^+/\Q}(e)^2$); at $\tau$, $x_\tau^{\mathsf H}\tau(J)x_\tau=\operatorname{diag}(\varepsilon)$ and $|\det g_\tau|=1$
give $\prod_\tau|\det r_\tau|^{-2}=\prod_\tau|\tau(\det J)|=|N_{E^+/\Q}(\det J)|$. So $[\det a]\prod_\tau|\det r_\tau|^{-2}=1$, and the lemma gives $E$-independent $c_1,\dots,c_n\in L_g$ with
$\prod_j\|c_j\|_g^{2f}\le(2fn\,\rd_E)^{fn}$, i.e.\ $\prod_j\|c_j\|_g\le\kappa_1^{\,n}$. Number them so that their norms increase; call them $y_j$. This is (a).

\emph{Step 2: a vanishing criterion.} If $y,y'\in L_g$ and $\|y\|_g\|y'\|_g<1$, then $h(y,y')=0$. Indeed $h(y,y')\in\cO_E$ (\cref{p3:gf:latticegen}(b)) and
$|\tau(h(y,y'))|\le a_\tau b_\tau$ with $a_\tau=\|P_\tau^{-1}\tau(y)\|$, $b_\tau=\|P_\tau^{-1}\tau(y')\|$ (\cref{p3:gf:latticegen}(c)); by the inequality of arithmetic and
geometric means and Cauchy--Schwarz, $\prod_\tau a_\tau b_\tau\le(\frac1f\sum_\tau a_\tau b_\tau)^f\le(\|y\|_g\|y'\|_g/f)^f<1$, so $|N_{E/\Q}(h(y,y'))|=\prod_\tau|\tau(h(y,y'))|^2<1$, and an
algebraic integer of norm of absolute value $<1$ is $0$.

\emph{Step 3: the long vector.} Let $0\ne\xi\in L_g$ with $\|\xi\|_g=\lambda_1(g)$. If $\lambda_1(g)\alpha_n<1$, then $\lambda_1(g)\alpha_j<1$ for all $j$, so $h(\xi,y_j)=0$ for all $j$ by
Step~2; the $y_j$ span $E^n$ and $J$ is non-degenerate, so $\xi=0$, a contradiction. Hence $\alpha_n\ge\lambda_1(g)^{-1}>(\kappa_1/\eta)^n$, and by (a)
$\prod_{j<n}\alpha_j\le\kappa_1^{\,n}/\alpha_n<\eta^n$. For $n=1$ the empty product $1$ would be $<\eta^1\le1$; so $n\ge2$.

\emph{Step 4: pairing from both ends.} Put $p_k=\alpha_k\alpha_{n-k}$ for $1\le k\le n-1$. Then $\prod_{k=1}^{n-1}p_k=(\prod_{j<n}\alpha_j)^2<\eta^{2n}\le\eta^{n-1}$ (as $\eta\le1$), so
$p_k<\eta$ for some $k$; since $p_k=p_{n-k}$ we may take $i=\min(k,n-k)\le n/2$. For $a\le i$ and $b\le n-i$, (a) gives $\alpha_a\alpha_b\le\alpha_i\alpha_{n-i}<\eta$: this is (b).
By Step~2 ($\eta\le1$), $h(y_a,y_b)=0$ for such $a$, $b$. As $i\le n-i$, $\mathsf U\subset\mathsf U':=\langle y_1,\dots,y_{n-i}\rangle$ and $\mathsf U\perp\mathsf U'$; so $\mathsf U$ is totally
isotropic and $\mathsf U'\subset\mathsf U^\perp$, with equality because both have dimension $n-i$ ($J$ non-degenerate). This is (c).
\end{proof}

In \cref{p6:gf:cusp}, put $\theta=\delta/(M\kappa_E^2)$ and $\eta=\theta\kappa_E=\delta/(M\kappa_E)\le1$. As $\kappa_E\ge8fn\,\rd_E\ge\kappa_1$, the hypothesis $\lambda_1(g)<\theta^n$ gives
$\lambda_1(g)<(\eta/\kappa_1)^n$, so \cref{p6:gf:cusp:frame} applies with this $\eta$: a short frame $y_1,\dots,y_n$ of $L_g$, an index $i$, and the totally isotropic
subspace $\mathsf U$ with $\alpha_a\alpha_b<\delta/(M\kappa_E)$ ($a\le i$, $b\le n-i$). This is steps (i) and (ii) of the proof of \cref{p6:gf:cusp} below, with the adelic second
theorem of Minkowski, \cref{p5:gf:CK:minkowski}, in place of an outside source. The remaining factor $\kappa_E$ (between $\eta$ and $\delta/M$) and the term $48n^6f^2N_E$ of $\kappa_E$ are reserved for
the rounding step.

We keep the notation of \cref{p6:gf:cusp:frame}: $V=(J,x)$ of rank $n$, $g\in G$, $P=xg$, the frame $y_1,\dots,y_n\in L_g$ with $\alpha_j=\|y_j\|_g$, the index
$1\le i\le n/2$ and $\mathsf U=\langle y_1,\dots,y_i\rangle$. Put
\begin{equation*}
    \begin{aligned}
X &=(y_1\,|\cdots|\,y_i)\in M_{n\times i}(E),\\
Y &=(y_1\,|\cdots|\,y_{n-i})\in M_{n\times(n-i)}(E),\\
Z &=(y_{n-i+1}\,|\cdots|\,y_n)\in M_{n\times i}(E),
    \end{aligned}
\end{equation*}
$Q=(Y\,|\,Z)\in\mathrm{GL}_n(E)$ (the $y_j$ are a basis), and $E_0\in M_{(n-i)\times i}$ the matrix of the first $i$ columns of $1_{n-i}$, so that $X=YE_0$. By
\cref{p6:gf:cusp:frame}(c), $X^{\mathsf H}JY=0$, in particular $X^{\mathsf H}JX=0$. The matrix $X^{\mathsf H}JQ=(0\,|\,B)$, $B=X^{\mathsf H}JZ\in M_i(E)$, has rank $i$ ($J$, $Q$
invertible, $X$ of rank $i$), so $B$ is invertible.

\smallskip\noindent\emph{The radical of $\mathsf U$ and its parametrization.}

Let $R$ be a commutative $E$-algebra with an involution $c\mapsto\bar c$ extending complex conjugation on $E$ (we use $R=E$ and $R=\Ah_E=E\otimes_{E^+}\Ah$); $^{\mathsf H}$
is the conjugate transpose over $R$. Put
\[
N_{\mathsf U}(R)=\{u\in\mathrm{GL}_n(R):\ u^{\mathsf H}Ju=J,\ uX=X,\ Y^{\mathsf H}JuY=Y^{\mathsf H}JY\}.
\]
For $W\in M_{n\times i}(R)$ with $X^{\mathsf H}JW=0$ put $S_W=(WX^{\mathsf H}-XW^{\mathsf H})J$ and
\[
n(W)=1+2S_W+2S_W^2=1+2(WX^{\mathsf H}-XW^{\mathsf H})J-2X(W^{\mathsf H}JW)X^{\mathsf H}J
\]
(the second form by (ii) of the proof below).

\begin{lemma}[\NumberTag{LIN}\enspace parametrization of the radical]\label{p6:gf:cusp:radical}
The unipotent radical satisfies the following properties.
\begin{enumerate}[label=(\alph*)]
\item If $X^{\mathsf H}JW=X^{\mathsf H}JW'=0$, then $n(W)\in N_{\mathsf U}(R)$ and $n(W)\,n(W')=n\bigl(W+W'-X(W^{\mathsf H}JW')\bigr)$.
\item Every $u\in N_{\mathsf U}(R)$ equals $n(YC)$ for some $C\in M_{(n-i)\times i}(R)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $W$, $W'$, $W''$ satisfy $X^{\mathsf H}JW=0$ etc. From $X^{\mathsf H}JX=X^{\mathsf H}JW=0$ (and the adjoints $X^{\mathsf H}J^{\mathsf H}=X^{\mathsf H}J$ etc., $J$ being Hermitian):
(i) $S_WX=W(X^{\mathsf H}JX)-X(W^{\mathsf H}JX)=0$ and $X^{\mathsf H}JS_W=(X^{\mathsf H}JW)X^{\mathsf H}J-(X^{\mathsf H}JX)W^{\mathsf H}J=0$;
(ii) $S_WS_{W'}=(WX^{\mathsf H}-XW^{\mathsf H})J(W'X^{\mathsf H}-XW'^{\mathsf H})J=-X(W^{\mathsf H}JW')X^{\mathsf H}J$, the three other terms containing $X^{\mathsf H}JW'$,
$X^{\mathsf H}JX$ or $W^{\mathsf H}JX$; with (i), $S_WS_{W'}S_{W''}=0$, in particular $S_W^3=0$;
(iii) $S_W^{\mathsf H}=J(XW^{\mathsf H}-WX^{\mathsf H})$, so $S_W^{\mathsf H}J=-JS_W$, and then $(S_W^{\mathsf H})^2J=-S_W^{\mathsf H}JS_W=JS_W^2$.
\emph{Unitarity.} Write $S=S_W$. By (iii), $n(W)^{\mathsf H}J=J(1-2S+2S^2)$, so $n(W)^{\mathsf H}Jn(W)=J(1-2S+2S^2)(1+2S+2S^2)=J(1+4S^4)=J$ by (ii). In particular
$n(W)$ is invertible. \emph{$n(W)X=X$} by (i). \emph{The last condition.} $S_WY=(WX^{\mathsf H}-XW^{\mathsf H})JY=-X(W^{\mathsf H}JY)$ as $X^{\mathsf H}JY=0$, and
$S_W^2Y=-X(W^{\mathsf H}JW)X^{\mathsf H}JY=0$; since $Y^{\mathsf H}JX=0$, $Y^{\mathsf H}J(n(W)-1)Y=0$. So $n(W)\in N_{\mathsf U}(R)$.
\emph{Product.} By (ii), $n(W)n(W')=1+2(S_W+S_{W'})+2S_W^2+2S_{W'}^2+4S_WS_{W'}$, all other products having three factors $S$. Put $\mathcal K=W^{\mathsf H}JW'$ and
$W^\sharp=W+W'-X\mathcal K$; then $X^{\mathsf H}JW^\sharp=0$, $S_{W^\sharp}=S_W+S_{W'}-X(\mathcal K-\mathcal K^{\mathsf H})X^{\mathsf H}J$ and, $X$ being orthogonal to $X$, $W$, $W'$,
$W^{\sharp\mathsf H}JW^\sharp=W^{\mathsf H}JW+W'^{\mathsf H}JW'+\mathcal K+\mathcal K^{\mathsf H}$. With the second form of $n$,
\begin{equation*}
    \begin{aligned}
n(W^\sharp) &= 1+2(S_W+S_{W'})-2X(\mathcal K-\mathcal K^{\mathsf H})X^{\mathsf H}J-2X(W^{\mathsf H}JW+W'^{\mathsf H}JW'+\mathcal K+\mathcal K^{\mathsf H})X^{\mathsf H}J\\
&=1+2(S_W+S_{W'})+2S_W^2+2S_{W'}^2-4X\mathcal KX^{\mathsf H}J,
    \end{aligned}
\end{equation*}
and $4S_WS_{W'}=-4X\mathcal KX^{\mathsf H}J$ by (ii).

(b) Let $u\in N_{\mathsf U}(R)$ and $N=u-1$. \emph{Step 1.} $NX=0$, and $u^{\mathsf H}Ju=J$ reads $N^{\mathsf H}J+JN+N^{\mathsf H}JN=0$; multiplying by $X^{\mathsf H}$ on the left
and $Z$ on the right and using $X^{\mathsf H}N^{\mathsf H}=(NX)^{\mathsf H}=0$ gives $X^{\mathsf H}JNZ=0$. \emph{Step 2.} A matrix $V'\in M_{n\times i}(R)$ with $X^{\mathsf H}JV'=0$ is of the
form $YC'$: write $V'=QK'$ ($Q$ is invertible over $E\subset R$); $0=X^{\mathsf H}JQK'=BK'_Z$ for the last $i$ rows $K'_Z$ of $K'$, so $K'_Z=0$. Hence $NZB^{-1}=YC_1$ for some
$C_1\in M_{(n-i)\times i}(R)$. \emph{Step 3.} Put $\mathcal A=C_1^{\mathsf H}Y^{\mathsf H}JZB^{-1}$ and $\mathcal G=C_1^{\mathsf H}Y^{\mathsf H}JYC_1$ (Hermitian). As $uZB^{-1}=ZB^{-1}+YC_1$,
the identity $(uZB^{-1})^{\mathsf H}J(uZB^{-1})=(ZB^{-1})^{\mathsf H}J(ZB^{-1})$ gives $\mathcal A+\mathcal A^{\mathsf H}+\mathcal G=0$. Hence $H=\frac12\mathcal A+\frac14\mathcal G$ satisfies
$H^{\mathsf H}=-\frac12\mathcal A-\frac12\mathcal G+\frac14\mathcal G=-H$. \emph{Step 4.} Let $C=\frac12C_1+\frac12E_0H$ and $W=YC=\frac12YC_1+\frac12XH$; then $X^{\mathsf H}JW=0$. Since
$X^{\mathsf H}JZB^{-1}=1_i$, the second form of $n$ gives $(n(W)-1)ZB^{-1}=2W-2X(W^{\mathsf H}JZB^{-1})-2X(W^{\mathsf H}JW)$, with
$W^{\mathsf H}JZB^{-1}=\frac12\mathcal A+\frac12H^{\mathsf H}=\frac12\mathcal A-\frac12H$ and $W^{\mathsf H}JW=\frac14\mathcal G$ ($X\perp X,Y$). So
$(n(W)-1)ZB^{-1}=YC_1+X\bigl(H-\mathcal A+H-\tfrac12\mathcal G\bigr)=YC_1$, i.e.\ $n(W)Z=uZ$. \emph{Step 5.} Let $v=n(W)^{-1}u$. Then $v^{\mathsf H}Jv=J$, $vX=X$, $vZ=Z$.
Let $Y'=(y_{i+1}\,|\cdots|\,y_{n-i})$ and $N_v=v-1$. As in Step~1, $Z^{\mathsf H}JN_vY'=-(N_vZ)^{\mathsf H}J(1+N_v)Y'=0$. Next, $Jn(W)^{-1}=n(W)^{\mathsf H}J$ and $n(W)Y=Y+XL$ with
$L=-2W^{\mathsf H}JY$ (proof of (a)), so $Y^{\mathsf H}JvY'=(Y+XL)^{\mathsf H}JuY'=Y^{\mathsf H}JuY'+L^{\mathsf H}X^{\mathsf H}JuY'$; here $X^{\mathsf H}Ju=(uX)^{\mathsf H}Ju=X^{\mathsf H}J$ and
$X^{\mathsf H}JY'=0$, and $Y^{\mathsf H}JuY'=Y^{\mathsf H}JY'$ by the definition of $N_{\mathsf U}(R)$. So $Y^{\mathsf H}JN_vY'=0$. The rows of $Y^{\mathsf H}$ and $Z^{\mathsf H}$ together are those of
$Q^{\mathsf H}$, so $Q^{\mathsf H}JN_vY'=0$ and $N_vY'=0$. Thus $v$ fixes every column of $Q$, $v=1$ and $u=n(YC)$.
\end{proof}

\begin{remark}[$N_{\mathsf U}$ is the unipotent radical]\label{p6:gf:cusp:radrem}
For every $E^+$-algebra $R_0$ and $R=E\otimes_{E^+}R_0$, $Y^{\mathsf H}JuY=Y^{\mathsf H}JY$ says that $uy'-y'\perp\mathsf U^\perp$, i.e.\ $uy'-y'\in\mathsf U$, for $y'\in\mathsf U^\perp$. So $N_{\mathsf U}$ is the kernel of the action
of the stabiliser $P_{\mathsf U}$ of $\mathsf U$ in $U(J)$ on $\mathsf U\oplus\mathsf U^\perp/\mathsf U$; it is normal in $P_{\mathsf U}$, and over an algebraic closure it is
connected (the image of an affine space by \cref{p6:gf:cusp:radical}(b), applied with $R=E\otimes_{E^+}\overline{E^+}$) and unipotent ($n(W)-1=2S_W+2S_W^2$ is nilpotent). The map from $P_{\mathsf U}$ to
$\mathrm{GL}(\mathsf U)\times U(\mathsf U^\perp/\mathsf U)$ is onto (take a Witt decomposition over $E$, $E^n=\mathsf U\oplus\mathsf U'\oplus\mathsf Z$ with $\mathsf U^\perp=\mathsf U\oplus\mathsf U'$, $\mathsf Z$ totally
isotropic and orthogonal to $\mathsf U'$; a pair $(\alpha,\beta)$ acts by $\alpha$ on $\mathsf U$, by $\beta$ on $\mathsf U'\cong\mathsf U^\perp/\mathsf U$ and on $\mathsf Z$ by the inverse adjoint of
$\alpha$ for the pairing of $\mathsf U$ with $\mathsf Z$; the formula defines a homomorphism of algebraic groups over $E^+$), and the right side is reductive. Hence $N_{\mathsf U}$ is the unipotent radical $U_P$ of the parabolic subgroup $P=P_{\mathsf U}$:
it lies in $U_P$, and the image of $U_P$ is a connected normal unipotent subgroup of a reductive group, hence trivial. These are the definitions of
unipotent radical and reductive group (largest connected normal unipotent subgroup, resp.\ its triviality), nothing more. Both $N_{\mathsf U}$ and $U_P$ are closed subgroups of $U(J)$ over $E^+$,
smooth in characteristic $0$, with the same $\overline{E^+}$-points; hence they are equal, and so are their groups of $\Ah$- and $E^+$-points.
\end{remark}

Through $u\mapsto x^{-1}ux$, which identifies $U(J)(\Ah)$ with $G$ (\cref{p3:def:space}), let $\widetilde N=x^{-1}N_{\mathsf U}(\Ah_E)x$, a closed subgroup of $G$, and
$\Gamma_N=\Gamma_V\cap\widetilde N=x^{-1}N_{\mathsf U}(E)x$. Let $Z_\delta=\{v\in G_\infty:\|v_\tau-1\|\le\delta\ \forall\tau\}$ (operator norms) and $K(M)=\{k\in K_0:k\equiv1\bmod M\}$.

\begin{lemma}[\NumberTag{ALG}\enspace rounding along a rational number]\label{p6:gf:cusp:round}
For every $c\in\Ah_E$ there is $a\in E$ with $c_f-a\in\widehat\cO$ and $|c_\tau-\tau(a)|\le f^2N_E$ for every $\tau\in\Phi$.
\end{lemma}

\begin{proof}
This is the paragraph ``The matrix $X$'' of the proof of \cref{p3:lem:shortbasis}; we recall it. By \cref{p3:gf:latticegen}(d),(e) for
$I_1$ at the point $1$ (there $L=\cO_E$, $m=2f$, $\lambda_1\ge\sqrt f$, and the proof of (e) gives $\|u\|\ge2\lambda_1/N_E$ on the non-zero vectors of the dual lattice), the
covering radius of $\{(\tau(b))_\tau:b\in\cO_E\}$ in $\prod_\tau\C$ is at most $2f(2f+1)N_E/(8\sqrt f)\le f^2N_E$ (\cref{p3:gf:geomnum}(b)). Choose $e\in E$ with
$c_f-e\in\widehat\cO$ (Chinese remainder theorem) and $b\in\cO_E$ with $|c_\tau-\tau(e)-\tau(b)|\le f^2N_E$ for all $\tau$; put $a=e+b$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace step (iii): rounding in the radical]\label{p6:gf:cusp:cover}
Let $M\ge1$, $0<\delta\le1$, and suppose the frame of \cref{p6:gf:cusp:frame} has $\alpha_i\alpha_{n-i}<\delta/(M\kappa_E)$. Then for every $u\in\widetilde N$ there is
$\gamma\in\Gamma_N$ with $g^{-1}\gamma ug\in Z_\delta\times K(M)$.
\end{lemma}

\begin{proof}
\emph{Parameters.} $\tilde u=xux^{-1}\in N_{\mathsf U}(\Ah_E)$, so by \cref{p6:gf:cusp:radical}(b) $\tilde u=n(YC)=n(MYC')$ with $C'=M^{-1}C\in M_{(n-i)\times i}(\Ah_E)$. By
\cref{p6:gf:cusp:round}, entry by entry, choose $C_0\in M_{(n-i)\times i}(E)$ with $C'-C_0$ integral at the finite places and all its entries of absolute value
$\le f^2N_E$ at every $\tau$. Put $D'=-M\,C_0^{\mathsf H}(Y^{\mathsf H}JY)C'\in M_i(\Ah_E)$ and choose $D_0\in M_i(E)$ in the same way for $D'$.

\emph{The rational element.} $W_0=M(XD_0-YC_0)\in M_{n\times i}(E)$ has $X^{\mathsf H}JW_0=0$, so $\gamma_0=n(W_0)\in N_{\mathsf U}(E)$ by \cref{p6:gf:cusp:radical}(a); let
$\gamma=x^{-1}\gamma_0x\in\Gamma_N$. By the product rule, with $W_0^{\mathsf H}JY=-MC_0^{\mathsf H}Y^{\mathsf H}JY$ ($X^{\mathsf H}JY=0$),
\[
\gamma_0\tilde u=n\bigl(W_0+MYC'-X\,W_0^{\mathsf H}J(MYC')\bigr)=n(M\Delta),\qquad \Delta=Y(C'-C_0)-X(D'-D_0).
\]
\emph{In the frame at $g$.} $g^{-1}\gamma ug=P^{-1}n(M\Delta)P$. Put $X_P=P^{-1}X$, $\Delta_P=MP^{-1}\Delta$ and $s=P^{\mathsf H}JP$; inserting $PP^{-1}$ and $P^{-\mathsf H}P^{\mathsf H}$ in the second form
of $n$,
\[
v:=g^{-1}\gamma ug=1+2(\Delta_PX_P^{\mathsf H}-X_P\Delta_P^{\mathsf H})s-2X_P(\Delta_P^{\mathsf H}s\Delta_P)X_P^{\mathsf H}s .
\]
At $\tau$, $s_\tau=\operatorname{diag}(\varepsilon)$, and at the finite places $s_f=1$ (proof of \cref{p3:gf:latticegen}(b),(c)).

\emph{Finite places.} The columns of $X$, $Y$ lie in $L_g\subset P_f\widehat\cO^n$, so $P_f^{-1}X$, $P_f^{-1}Y$ are integral; with $C'-C_0$, $D'-D_0$ integral, $(\Delta_P)_f\in M\,M(\widehat\cO)$
and $(X_P)_f$ is integral. Hence $v_f\in1+M\,M_n(\widehat\cO)$. As $v\in G$, $v_f\in G_f$, so $v_f^{-1}=v_f^{\mathsf H}$ is integral as well: $v_f\in K_0$ and $v_f\equiv1\bmod M$, i.e.\
$v_f\in K(M)$.

\emph{Real places.} Operator norms are bounded by Frobenius norms, and $\|P_\tau^{-1}\tau(y)\|\le\|y\|_g$. So $\|X_{P,\tau}\|\le(\sum_{j\le i}\alpha_j^2)^{1/2}\le\sqrt i\,\alpha_i$,
$\|P_\tau^{-1}\tau(Y)\|\le\sqrt{n-i}\,\alpha_{n-i}$, $\|\tau(C'-C_0)\|\le\sqrt{i(n-i)}\,f^2N_E$ and $\|\tau(D'-D_0)\|\le i\,f^2N_E$. With $\alpha_i\le\alpha_{n-i}$, we have
\begin{equation*}
    \begin{aligned}
\|\Delta_{P,\tau}\| &\le Mf^2N_E\bigl((n-i)\sqrt i\,\alpha_{n-i}+i\sqrt i\,\alpha_i\bigr)\le Mf^2N_E\,n\sqrt i\,\alpha_{n-i},\\
\|\Delta_{P,\tau}\|\,\|X_{P,\tau}\| &\le Mn^2f^2N_E\,\alpha_i\alpha_{n-i}<\frac{n^2f^2N_E}{\kappa_E}\,\delta\le\frac{\delta}{48n^4},
    \end{aligned}
\end{equation*}
since $\kappa_E\ge48n^6f^2N_E$. As $\|s_\tau\|=1$ and $\|\Delta_{P,\tau}\|\|X_{P,\tau}\|\le1$, $\|v_\tau-1\|\le4\|\Delta_{P,\tau}\|\|X_{P,\tau}\|+2(\|\Delta_{P,\tau}\|\|X_{P,\tau}\|)^2\le6\|\Delta_{P,\tau}\|\|X_{P,\tau}\|<\delta$. So
$v_\infty\in Z_\delta$.
\end{proof}

\begin{proof}[Proof of \cref{p6:gf:cusp}]
Let $D=\sup\{|F(gv)-F(g)|:v\in Z_\delta\}$; we may assume $D<\infty$ (forms are bounded, so in fact it is). By the paragraph after the proof of \cref{p6:gf:cusp:frame},
that lemma applies with $\eta=\delta/(M\kappa_E)$; by its part (b) with $a=i$, $b=n-i$, $\alpha_i\alpha_{n-i}<\delta/(M\kappa_E)$, so \cref{p6:gf:cusp:cover} applies; and
$\mathsf U\ne0$ is a totally isotropic $E$-subspace.

\emph{Step (iv): the mean.} Let $\Omega=Z_\delta\times K(M)$, a compact subset of $G$ ($Z_\delta$ is closed and bounded in the matrix space $\prod_\tau M_n(\C)$). By
\cref{p6:gf:cusp:cover}, $\widetilde N=\Gamma_N\cdot(\widetilde N\cap g\Omega g^{-1})$ with $\widetilde N\cap g\Omega g^{-1}$ compact; so $\Gamma_N\backslash\widetilde N$ is compact. By
\cref{p6:gf:cusp:radrem}, $\widetilde N$ is the group of adelic points of the unipotent radical of the proper parabolic subgroup $P_{\mathsf U}$, and $\Gamma_N$ that of its rational
points; $\widetilde N$ is unimodular (conjugation is trivial on the central subgroup $\{n(XD)\}$ and on the abelian quotient, by the product rule), and the invariant measure $du$ on $\Gamma_N\backslash\widetilde N$ is finite and not zero. By \cref{p3:lem:formcusp} ($F\in\cA_\lambda(V,K(M))$, $\lambda$ with the
large gap for the signs of $V$, as assumed),
\[
\int_{\Gamma_N\backslash\widetilde N}F(ug)\,du=0 .
\]
For $u\in\widetilde N$ let $\gamma$ be as in \cref{p6:gf:cusp:cover} and $\gamma ug=gv$, $v=(v_\infty,v_f)\in\Omega$. As $F$ is left $\Gamma_V$-invariant and right $K(M)$-invariant,
$F(ug)=F(\gamma ug)=F(g(v_\infty,1)(1,v_f))=F(g(v_\infty,1))$, so $|F(ug)-F(g)|\le D$. The function $u\mapsto F(ug)$ is continuous and left $\Gamma_N$-invariant, so
\[
\mathrm{vol}(\Gamma_N\backslash\widetilde N)\,|F(g)|=\Bigl|\int_{\Gamma_N\backslash\widetilde N}\bigl(F(g)-F(ug)\bigr)\,du\Bigr|\le D\,\mathrm{vol}(\Gamma_N\backslash\widetilde N),
\]
and $|F(g)|\le D$.
\end{proof}

\noindent\emph{Used.} The vanishing of the constant term, \cref{p3:lem:formcusp} (Steps~0--2 of the proof of \cref{p3:prop:cuspidal}, which use neither rapid decay nor finite dimension, so that \cref{p3:gf:siegel:halving} may use the present lemma; Step~2 rests on Wallach's theorem, cited there from the opened source through \cref{p3:gf:wallach:main}); the rounding of the proof of \cref{p3:lem:shortbasis}; the second theorem of Minkowski, \cref{p5:gf:CK:minkowski}, through
\cref{p6:gf:cusp:frame}. Compactness of $\Gamma_N\backslash\widetilde N$ is proved above and does not use \cite{Borel1963}. The constants used of $\kappa_E$ are $8fn\,\rd_E$ (in
\cref{p6:gf:cusp:frame}) and $6n^2f^2N_E\le48n^6f^2N_E$ (above).

\emph{Forms without Siegel sets.} The lemmas below give the boundedness, the rapid decay and the finite dimension needed in Steps~3 and~4 of the proof of
\cref{p3:prop:cuspidal}, from the geometry of numbers of \cref{p3:prop:reduction}(e) and the cusp estimate \cref{p6:gf:cusp}, without reduction theory in the
form of Siegel sets. They use only Steps~0--2 of that proof (\cref{p3:lem:formcusp}; these do not use rapid decay). Let $V$, $\lambda$ be as in \cref{p3:prop:cuspidal}; on $G_\infty$ put
$\|x\|=\prod_{\tau\in\Phi}\|x_\tau\|$ (operator norms), as in \cref{p3:prop:dsfacts}(d). For $x\in\U(\diag\varepsilon)$, $x^{-1}=Jx^{\mathsf H}J$ with $J=\diag\varepsilon$, so
$\|x^{-1}\|=\|x\|$ and $1=\|xx^{-1}\|\le\|x\|^2$; hence $\|x_\tau\|\ge1$, $\|x\|\ge1$, and $\|xy\|\le\|x\|\,\|y\|$. For $\delta>0$ let
$Z_\delta=\{v\in G_\infty:\|v_\tau-1\|\le\delta\ \forall\tau\}$, a compact neighbourhood of $1$; the $Z_\delta$ form a basis of neighbourhoods of $1$. We write
$F(gz)$ for $F(g(z,1))$ when $z\in G_\infty$. $\lambda_1(g)$ and $\mathrm{ht}(g)=\max(1,\lambda_1(g)^{-1})$ are as in \cref{p3:prop:reduction}(e); by the
continuity argument there, $\lambda_1(gz)\le\max_\tau\|z_\tau\|\,\lambda_1(g)\le\|z\|\,\lambda_1(g)$ for $z\in G_\infty$.

The cusp estimate is \cref{p6:gf:cusp} (proved above from \cref{p3:gf:latticegen}, the rounding in the proof of
\cref{p3:lem:shortbasis}, the adelic form of Minkowski's second theorem \cref{p5:gf:CK:minkowski}, and the vanishing of constant terms): \emph{let $M\ge1$, $K(M)=\{k\in K_0:k\equiv1\bmod M\}$,
$F\in\cA_\lambda(V,K(M))$, $0<\delta\le1$ and $g\in G$ with $\lambda_1(g)<(\delta/(M\kappa_E^2))^n$, $\kappa_E\ge1$ the constant of \cref{p6:gf:cusp}; then
$|F(g)|\le\sup_{v\in Z_\delta}|F(gv)-F(g)|$.} The vanishing of constant terms that it uses is the cuspidality of forms of type $e_\lambda$, \cref{p3:lem:formcusp}, established in Steps~0--2
of the proof of \cref{p3:prop:cuspidal} (through \cref{p3:gf:wallach:main}); nothing of Steps~3 and~4 enters, so there is no circularity.

\begin{lemma}[\NumberTag{AUT}\enspace A reproducing function]\label{p3:gf:siegel:repro}
There is $\beta\in C_c^\infty(G_\infty)$ with $\pi_\lambda(\beta)v_\Lambda=v_\Lambda$. For every open $K\subset G_f$ and every $F\in\cA_\lambda(V,K)$,
$F(g)=\int_{G_\infty}\beta(y)F(gy)\,dy$ for all $g\in G$.
\end{lemma}

\begin{proof}
The first assertion is part~(c) of the proof of \cref{p3:gf:wallach:main} (its function $\beta'\in C_c^\infty(G_\infty)$) with $v=v_\Lambda$ ($K_\infty$-finite). Let $F\in\cA_\lambda(V,K)$; shrinking $K$ we may assume it
open and compact. By Step~1 of the proof of \cref{p3:prop:cuspidal}, $F\in L^2([G])^{K,\lambda}$, so by \cref{p3:prop:dsfacts}(e) (for the right regular representation
$\sigma$ of $G_\infty$ on $L^2([G])$) $F=\mathcal I(v_\Lambda)$ for some $\mathcal I\in\Hom_{G_\infty}(\pi_\lambda,L^2([G]))$. Then $\sigma(\beta)F=\mathcal I(\pi_\lambda(\beta)v_\Lambda)=F$
in $L^2([G])$. The function $g\mapsto\int\beta(y)F(gy)\,dy$ is continuous and represents $\sigma(\beta)F$ (pair with $\varphi\in L^2([G])\subset L^1([G])$ and use Fubini,
$\int\int|\beta(y)\varphi(g)F(gy)|\le\|\beta\|_1\|\varphi\|_1\sup|F|$). Two continuous left $\Gamma$-invariant functions that agree almost everywhere on $[G]$ agree
everywhere, the measure of \cref{p3:def:measures}(c) charging every non-empty open set.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Small oscillation]\label{p3:gf:siegel:osc}
Let $\alpha\in C_c(G_\infty)$ and $j\ge0$ an integer. There is $0<\delta_0\le1$ such that: if $F\colon G\to\C$ is continuous with
$F(h)=\int_{G_\infty}\alpha(y)F(hy)\,dy$ for all $h$, and $h\in G$, $C\ge0$ satisfy $|F(hv)|\le C\|v\|^j$ for all $v\in G_\infty$, then $|F(hu)-F(h)|\le C/2$ for all
$u\in Z_{\delta_0}$.
\end{lemma}

\begin{proof}
Let $S$ be the support of $\alpha$, $\Omega=Z_1S$ (compact) and $c=\max(1,\sup_\Omega\|y\|)$. For $u\in Z_1$, the substitution $y\mapsto u^{-1}y$ (Haar invariance) gives
$F(hu)-F(h)=\int(\alpha(u^{-1}y)-\alpha(y))F(hy)\,dy$, and the integrand vanishes off $uS\cup S\subset\Omega$. So
$|F(hu)-F(h)|\le Cc^j\vol(\Omega)\,\eta(u)$ with $\eta(u)=\sup_y|\alpha(u^{-1}y)-\alpha(y)|$. Now $\eta(u)\to0$ as $u\to1$: otherwise there are $\epsilon>0$, $u_k\to1$ in $Z_1$
and $y_k$ with $|\alpha(u_k^{-1}y_k)-\alpha(y_k)|\ge\epsilon$; then $y_k\in\Omega$, a subsequence converges to some $y$, and continuity of $\alpha$ gives
$\alpha(u_k^{-1}y_k)-\alpha(y_k)\to0$. Choose $\delta_0\le1$ with $\eta\le(2c^j\vol(\Omega)+1)^{-1}$ on $Z_{\delta_0}$.
\end{proof}

Fix $\beta$ as in \cref{p3:gf:siegel:repro}, and for $j\ge0$ let $\delta_0(j)$ be the number of \cref{p3:gf:siegel:osc} for $\alpha=\beta$ and the exponent $2j$.

\begin{lemma}[\NumberTag{AUT}\enspace Decay in a cusp]\label{p3:gf:siegel:halving}
Let $M\ge1$, $F\in\cA_\lambda(V,K(M))$, $T=\sup_G|F|$, $j\ge0$, $0<\delta\le1$, and $g\in G$ with $\lambda_1(g)<(\delta/(M\kappa_E^2))^n$. Then
$|F(g)|\le(\delta/\delta_0(j))^jT$.
\end{lemma}

\begin{proof}
Put $\delta_0=\delta_0(j)$ and $C^*=\sup_{z\in G_\infty}|F(gz)|\,\|z\|^{-2j}\le T$. We show $C^*\le\max(C^*/2,(\delta/\delta_0)^jT)$; then $C^*\le(\delta/\delta_0)^jT$ (if
$C^*>(\delta/\delta_0)^jT\ge0$, the inequality gives $C^*\le C^*/2$, impossible for $C^*>0$), and $|F(g)|\le C^*$ (take $z=1$). Let $z\in G_\infty$.

If $\|z\|^2\delta>\delta_0$, then $|F(gz)|\,\|z\|^{-2j}\le T\|z\|^{-2j}<T(\delta/\delta_0)^j$.

If $\|z\|^2\delta\le\delta_0$, put $h=gz$ and $\delta'=\|z\|^2\delta\le\delta_0\le1$. Then
$\lambda_1(h)\le\|z\|\lambda_1(g)<\|z\|(\delta/(M\kappa_E^2))^n\le(\delta'/(M\kappa_E^2))^n$, as $\|z\|\le\|z\|^{2n}$. The cusp estimate at $h$ with $\delta'$ gives
$|F(h)|\le\sup_{v\in Z_{\delta'}}|F(hv)-F(h)|$. For $v\in G_\infty$, $|F(hv)|=|F(g\,zv)|\le C^*\|zv\|^{2j}\le C^*\|z\|^{2j}\|v\|^{2j}$; by \cref{p3:gf:siegel:repro}
($F$ is reproduced by $\beta$) and \cref{p3:gf:siegel:osc} with $C=C^*\|z\|^{2j}$, $|F(hv)-F(h)|\le C^*\|z\|^{2j}/2$ for $v\in Z_{\delta_0}\supset Z_{\delta'}$. Hence
$|F(gz)|\,\|z\|^{-2j}\le C^*/2$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace Uniform rapid decay]\label{p3:gf:siegel:decay}
Let $K\subset G_f$ be open and $b\ge0$. There is $R_b$ such that $|F(g)|\,\mathrm{ht}(g)^b\le R_b\sup_G|F|$ for every $F\in\cA_\lambda(V,K)$ and every $g\in G$. In
particular every form of type $e_\lambda$ is rapidly decreasing.
\end{proposition}

\begin{proof}
The groups $K(M)$, $M\ge1$, form a basis of neighbourhoods of $1$ in $K_0$ (as the $M\widehat\cO_E$ do for $0$ in $\widehat\cO_E$), so $K(M)\subset K\cap K_0$ for some $M$,
and $\cA_\lambda(V,K)\subset\cA_\lambda(V,K(M))$. Let $j\ge nb$ be an integer, $\delta_0=\delta_0(j)$, $c=M\kappa_E^2\ge1$, $T=\sup|F|$. If
$\lambda_1(g)\le c^{-n}/2$, put $\delta=c\,(2\lambda_1(g))^{1/n}\le1$; then $\lambda_1(g)<2\lambda_1(g)=(\delta/c)^n$, and \cref{p3:gf:siegel:halving} gives
$|F(g)|\le(c/\delta_0)^j(2\lambda_1(g))^{j/n}T$. Here $\lambda_1(g)<1$, so $\mathrm{ht}(g)=\lambda_1(g)^{-1}$ and
$\lambda_1(g)^{j/n}\mathrm{ht}(g)^b=\lambda_1(g)^{j/n-b}\le1$ (as $j/n\ge b$); hence $|F(g)|\mathrm{ht}(g)^b\le2^{j/n}(c/\delta_0)^jT$. If $\lambda_1(g)>c^{-n}/2$, then
$\mathrm{ht}(g)<2c^n$ and $|F(g)|\mathrm{ht}(g)^b\le(2c^n)^bT$. Take $R_b=\max(2^{j/n}(c/\delta_0)^j,(2c^n)^b)$. Forms are continuous, left $\Gamma$-invariant,
have a level and are bounded, so they are rapidly decreasing in the sense of \S\ref{p3:sec:found}.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace Finite dimension]\label{p3:gf:siegel:fin}
For every open compact $K\subset G_f$, $\cA_\lambda(V,K)$ is finite dimensional.
\end{proposition}

\begin{proof}
\emph{Uniform continuity.} Put $e=e_\lambda\in L^1(G_\infty)$ (\cref{p3:prop:dsfacts}(d)). For $F\in\cA_\lambda(V,K)$, $v\in G_\infty$ and $k\in K$, the type condition and Haar
invariance give $F(g(v,k))=F(gv)=\int e(v^{-1}y)F(gy)\,dy$, so $|F(g(v,k))-F(g)|\le\epsilon(v)\sup|F|$ with $\epsilon(v)=\int|e(v^{-1}y)-e(y)|\,dy$. And $\epsilon(v)\to0$ as
$v\to1$: given $\epsilon'>0$ choose $\varphi\in C_c(G_\infty)$ with $\|e-\varphi\|_1<\epsilon'$; then $\epsilon(v)\le2\epsilon'+\int|\varphi(v^{-1}y)-\varphi(y)|\,dy$, and the last integral
tends to $0$ by the argument of \cref{p3:gf:siegel:osc}. Let $U\subset G_\infty$ be an open neighbourhood of $1$ with $\epsilon\le\frac12$ on $U$.
\emph{Finitely many points.} Let $R_1$ be as in \cref{p3:gf:siegel:decay} for $b=1$. By Mahler's criterion \cref{p3:prop:reduction}(e) (proved in \ThisDocument{}, in the proof of that proposition, without Siegel sets) there is a compact $C\subset G$ with
$\{g:\mathrm{ht}(g)\le2R_1\}\subset\Gamma C$. Cover $C$ by finitely many open sets $c_a(U\times K)$, $c_a\in C$ ($a=1,\dots,N$). \emph{Injectivity.} Let
$F\in\cA_\lambda(V,K)$ with $F(c_a)=0$ for all $a$, and $S=\sup|F|$. If $|F(g)|>S/2$ for some $g$, then $\mathrm{ht}(g)\le R_1S/|F(g)|<2R_1$, so $g=\gamma c_a(v,k)$
with $v\in U$, $k\in K$, and $|F(g)|=|F(c_a(v,k))-F(c_a)|\le S/2$, a contradiction. So $S\le S/2$ and $F=0$. Hence $F\mapsto(F(c_a))_a$ is injective and
$\dim\cA_\lambda(V,K)\le N$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace $L^2$ classes are forms]\label{p3:gf:siegel:Ltwo}
Let $K\subset G_f$ be open compact. Every class in $L^2([G])^{K,\lambda}$ (\cref{p3:prop:cuspidal}(i)) is represented by a form in $\cA_\lambda(V,K)$.
\end{proposition}

\begin{proof}
Let $F\in L^2([G])^{K,\lambda}$, $e=e_\lambda$, and $\sigma$ the right regular representation of $G_\infty$ on $L^2([G])$; by \cref{p3:prop:dsfacts}(e), $\sigma(e)F=F$.
\emph{A representative.} Let $F_0$ be a Borel left $\Gamma$-invariant representative, and put $F_1(g)=\vol(K)^{-1}\int_KF_0(gk)\,dk$ where this integral converges absolutely,
$F_1(g)=0$ elsewhere. $F_1$ is Borel, left $\Gamma$-invariant and right $K$-invariant everywhere; since $F_0\in L^1([G])$ ($[G]$ has finite volume) and the class of $F_0$ is
fixed by right translation by every $k\in K$, Fubini on $[G]\times K$ gives $F_1=F_0$ almost everywhere. \emph{Truncation.} For $t>0$ let $F_t=F_1\cdot\one_{\{|F_1|\le t\}}$ and
$\Phi_t(g)=\int_{G_\infty}e(y)F_t(gy)\,dy$. Then $|\Phi_t|\le t\|e\|_1$; $\Phi_t$ is left $\Gamma$-invariant and right $K$-invariant; it is continuous, because
$|\Phi_t(g(v,k))-\Phi_t(g)|\le t\,\epsilon(v)$ with $\epsilon$ as in the proof of \cref{p3:gf:siegel:fin}, and the $g(U\times K)$ are neighbourhoods of $g$; and
$\int e(y)\Phi_t(gy)\,dy=\int(e\ast e)(w)F_t(gw)\,dw=\Phi_t(g)$ by Fubini (the integrand is bounded by $t|e(y)||e(z)|$) and $e\ast e=e$ (\cref{p3:prop:dsfacts}(e)). So
$\Phi_t\in\cA_\lambda(V,K)$. Pairing with $\varphi\in L^2([G])$ and Fubini show that $\Phi_t$ represents $\sigma(e)F_t$. As $t\to\infty$, $F_t\to F$ in $L^2([G])$ (dominated
convergence), so $\Phi_t=\sigma(e)F_t\to\sigma(e)F=F$. The image of $\cA_\lambda(V,K)$ in $L^2([G])$ is finite dimensional (\cref{p3:gf:siegel:fin}), hence closed, and it
contains every $\Phi_t$; so it contains $F$.
\end{proof}

\begin{remark}[Rapid decay and finite dimensionality]\label{p3:gf:siegel:route}
\emph{Route taken.} As in the formalisation, the cusp of a point with a short lattice vector is found by Minkowski's second theorem
(\cref{p6:gf:cusp}), and a cuspidal form high in a cusp is bounded by its oscillation; the reproducing function makes the oscillation small, and a halving
argument turns this into decay against every power of the height. Finite dimension then follows from Mahler's criterion \cref{p3:prop:reduction}(e), and the
passage from $L^2$ classes to bounded forms from finite dimension by truncation. Proved here:
\cref{p3:gf:siegel:repro,p3:gf:siegel:osc,p3:gf:siegel:halving,p3:gf:siegel:decay,p3:gf:siegel:fin,p3:gf:siegel:Ltwo}, with \cref{p6:gf:cusp} and its lemmas
above. The proof of \cref{p3:prop:cuspidal} uses neither Harish-Chandra's rapid decay, nor his finiteness theorem, nor Mui\'c's Lemma~3-1.
\emph{Alternative, with source.} Harish-Chandra proves rapid decay and boundedness of cusp forms on Siegel domains \cite[Ch.~I, p.~13; Corollary of Lemma~15,
p.~15]{HarishChandra1968} and the finiteness theorem \cite[Ch.~I, \S2, Thm.~1, p.~8]{HarishChandra1968}, assuming the covering $G=\mathfrak S\,\Xi\,\Gamma$, which he
states as Borel's theorem without proof \cite[p.~5]{HarishChandra1968}; \cref{p3:gf:rapid} brings his decay statement to the present setting. The classical
route to rapid decay is through reduction theory (Borel's fundamental sets \cite[Thms.~4.5, 4.6]{Borel1963}, whose proofs use Borel--Harish-Chandra's paper,
not opened).
\emph{Cost.} The route taken costs the cusp estimate (which Part~VI needs anyway for its deep-level vanishing criterion) and the six statements above; the alternative costs a
citation of a statement that the opened source quotes without proof (the mark in \cref{p3:gf:rapid}). The alternative is not used in \ThisDocument{}. In the convergence step of Rallis's inner product formula
(Part~VI, Step~2 of the proof of \xref{p6:ch:prop:doubling}), where the bound available for the theta integral is in terms of the norm of the real point, Part~VI combines
\cref{p3:gf:siegel:decay} with Borel's adelic fundamental sets \cite[Thm.~4.5, pp.~17--18]{Borel1963} (proved there), on which the norm of the real point is bounded by a power of the height.
\emph{The formalisation} proves boundedness, decay and finite dimension by the route taken (with a conjugated cover in place of the scaled ball at $gz$, and
the cusp-kernel property in place of the reproducing function of \cref{p3:gf:siegel:repro}).
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Rapid decrease]\label{p3:gf:rapid}
In the setting of \cref{p3:gf:wallach:main} and its proof, let $\mathcal I\colon\pi_\lambda\to L^2(\Gamma_i\backslash G_\infty)$ be a continuous
$G_\infty$-homomorphism, $v$ a $K_\infty$-finite vector of $\pi_\lambda$, $F_v$ the smooth representative of $\mathcal I(v)$ and $f_v=F_v|_{G^1}$. Put
$\phi(y)=f_v(y^{-1})$, a function on $G^1/\Gamma''$. Let $(P,A)$ be a mincuspidal pair of $G^1$, $\mathfrak S$ a Siegel domain with respect to it and
$\Xi\subset\mathbf H(\Q)$ a finite set with $G^1=\mathfrak S\,\Xi\,\Gamma''$, in the sense of \cite[Ch.~I, \S\S1, 4, pp.~5, 12]{HarishChandra1968}. Then
\[
\sup_{x\in\mathfrak S}|\phi(x\xi)|\,e^{\Lambda(H(x))}<\infty\qquad\text{for every }\xi\in\Xi\text{ and every }\Lambda\in\mathfrak a^*,
\]
and $F_v$ is bounded on $G_\infty$, with $|F_v(zy)|=|f_v(y)|$ for $z\in Z_\infty$, $y\in G^1$.
\end{lemma}

\begin{proof}
We use \cite[Ch.~I]{HarishChandra1968} for $\mathbf G=\mathbf H$, $G=G^1$, $K=K^1$, $\Gamma=\Gamma''$; his hypotheses were checked in part (e) of the proof
of \cref{p3:gf:wallach:main}, and a Siegel domain and a set $\Xi$ as in the statement exist by Borel's theorem on Siegel domains (finiteness of
$P_\Q\backslash G_\Q/\Gamma$ and $G=\mathfrak S\,\Xi\,\Gamma$), which Harish-Chandra states \cite[Ch.~I, p.~5]{HarishChandra1968} without proof or
reference (reduction theory of Borel and Harish-Chandra; a dependence on established mathematics, recorded, not marked). (This lemma records Harish-Chandra's route: the proof of \cref{p3:prop:cuspidal}
uses \cref{p3:gf:siegel:decay,p3:gf:siegel:fin,p3:gf:siegel:Ltwo} instead, which need no Siegel sets. Part~VI does not use it either: the convergence step of Rallis's inner product formula,
Step~2 of the proof of \xref{p6:ch:prop:doubling}, uses Borel's adelic fundamental sets \cite[Thm.~4.5, pp.~17--18]{Borel1963} (proved there) with \cref{p3:gf:siegel:decay}.
So this citation bears on no result of \TheDocument{}. Borel's Thm.~4.5 is not the statement quoted by Harish-Chandra: it gives a fundamental set in the adelic group cut out by a Siegel domain of
$\GL_N(\R)$, not Siegel domains of $G^1$ relative to a minimal parabolic pair with a finite set $\Xi$ and the finiteness of $P_\Q\backslash G_\Q/\Gamma$.)
Harish-Chandra's functions live on $G/\Gamma$, his convolution is $(\alpha\ast\phi)(x)=\int_G\alpha(y)\phi(y^{-1}x)\,dy$ (proofs of Lemmas~13 and 14,
pp.~13--15), and his cuspidal subgroups of $G$ are the groups $\mathbf P_\R$ of real points of the parabolic subgroups $\mathbf P$ of $\mathbf H$ defined
over $\Q$ \cite[Ch.~I, \S1]{HarishChandra1968} ($\mathbf H$ is connected), with unipotent radical $U=\mathbf U_\R$.

\emph{(1) $\phi$ is a square-integrable cusp form in Harish-Chandra's sense.} $\phi$ is square integrable on $G/\Gamma$ by part (c) of the proof of
\cref{p3:gf:wallach:main}. For a cuspidal subgroup $\mathbf P_\R\ne G$ and $x\in G$,
$\int_{U/U\cap\Gamma}\phi(xu)\,du=\int_{(\Gamma\cap U)\backslash U}f_v(ux^{-1})\,du=0$ by part (f) of that proof (Wallach's theorem, for every proper
parabolic subgroup of $\mathbf H$ defined over $\Q$). So $\phi$ satisfies condition 2) of \cite[Lemma~3, p.~8]{HarishChandra1968}, i.e.\
$\phi\in{}^0L^2(G/\Gamma)$.

\emph{(2) $\phi$ is a smoothing of itself.} By part (c) of that proof, $f_v=R(\beta)f_v$ with $\beta\in C_c^\infty(G^1)$, and by part (e),
$R(\beta)f_v(g^{-1})=(\beta\ast\phi)(g)$. So $\phi=\beta\ast\phi$.

\emph{(3) Harish-Chandra's lemmas.} By \cite[Lemma~13, p.~13, and its proof, pp.~13--14]{HarishChandra1968}, $\beta\ast\phi\in{}^0\mathcal A^\infty(G/\Gamma,\Lambda_0)$
for some $\Lambda_0\in\mathfrak a^*$. By the consequence of the corollary of Lemma~10 stated on p.~13 (``if a slowly increasing function in
$C^\infty(G/\Gamma)$ is a cusp function, then it is rapidly decreasing''; Lemma~10, p.~11, is proved in \S7, its corollary is on p.~12), $\phi_\xi\in\mathcal L$ for
every $\xi\in\Xi$, where $\phi_\xi(x)=\phi(x\xi)$ and $\mathcal L$ is the space of $C^\infty$ functions with $\nu_{g,\Lambda}(\phi_\xi)=
\sup_{x\in\mathfrak S}|\phi_\xi(g;x)|e^{\Lambda(H(x))}<\infty$ for all $g\in\mathfrak G$, $\Lambda\in\mathfrak a^*$ (p.~11). With $g=1$ this is the
displayed bound. By \cite[Corollary of Lemma~15, p.~15]{HarishChandra1968} every function in ${}^0\mathcal A^\infty(G/\Gamma)$ is bounded; so $\phi$,
hence $f_v$, is bounded.

\emph{(4) Return to $G_\infty$.} By part (c), $F_v(zy)=\chi(z)f_v(y)$ for $z\in Z_\infty$, $y\in G^1$, with $|\chi(z)|=1$, and $G_\infty=Z_\infty G^1$.
\end{proof}
 
\begin{lemma}[\NumberTag{AUT}\enspace Convolution produces forms]\label{p3:lem:convform}
Let $V$, $\lambda$, $e=e_\lambda$ be as in \cref{p3:prop:cuspidal}. Let $F\colon G\to\C$ be continuous, left $\Gamma$-invariant and right invariant
under an open compact $K\subset G_f$, and assume that $x\mapsto e(x)F(gx)$ is integrable on $G_\infty$ for every $g\in G$. Then
\[
(F\ast e)(g):=R(e)F(g)=\int_{G_\infty}e(x)F(gx)\,dx
\]
is a form of type $e$ and level $K$: $F\ast e\in\cA_\lambda(V,K)$. (Here $F\ast e$ is only a name for $R(e)F$, as in \cref{p3:def:typeform}(iii); in
the convolution convention of this section $R(e)F=F\ast\check e$ with $\check e(x)=e(x^{-1})=\overline{e(x)}$.) In particular it is bounded, cuspidal and rapidly decreasing.
\end{lemma}

\begin{proof}
\emph{Bounded case.} Let $F_0$ be bounded, measurable, left $\Gamma$-invariant and right $K$-invariant. Then $R(e)F_0$ is bounded by
$\|e\|_{L^1}\|F_0\|_\infty$, left $\Gamma$-invariant and right $K$-invariant; it is continuous, because
$|R(e)F_0(gy)-R(e)F_0(g)|\le\|F_0\|_\infty\int|e(y^{-1}x)-e(x)|\,dx\to0$ as $y\to1$ in $G_\infty$ (continuity of translation in $L^1$),
and right $K$-invariance gives continuity in the $G_f$-direction; and $R(e)R(e)F_0=R(e\ast e)F_0=R(e)F_0$ by Fubini (all integrands are
dominated by $\|F_0\|_\infty|e(x)||e(y)|$). So $R(e)F_0\in\cA_\lambda(V,K)$.

\emph{General case.} Put $F_t=F\cdot\one\{|F|\le t\}$, $t>0$; it is bounded, measurable, left $\Gamma$-invariant and right $K$-invariant, so
$R(e)F_t\in\cA_\lambda(V,K)$. For each $g$, $e(x)F_t(gx)\to e(x)F(gx)$ pointwise as $t\to\infty$, dominated by the integrable $|e(x)F(gx)|$;
hence $R(e)F_t(g)\to R(e)F(g)$ for every $g$. The space $\cA_\lambda(V,K)$ is finite dimensional (\cref{p3:prop:cuspidal}(iii)), and a
finite-dimensional space of functions on $G$ is closed under pointwise limits (choose points $g_1,\dots,g_d$ at which evaluation is injective
on it; the limit is determined by its values there and lies in the space). Hence $R(e)F\in\cA_\lambda(V,K)$.
\end{proof}

The formalisation proves the same statement by the same truncation argument; \cref{p3:sec:theta} uses it for theta lifts.

\begin{remark}[The formalisation's proof is different]\label{p3:rem:cuspLean}
The formalisation does not use Wallach's theorem or the general theory of automorphic forms. It proves directly that a bounded continuous
function on $G_\infty$ that is fixed by a minimal integrable self-adjoint idempotent $e$ with one moment and is left invariant under a
unipotent radical integrates to zero against $e$ (a dilation argument along the isotropic subspace, in the spirit of Godement, Barnes and
Valette); applied to the constant term of $F$ along $U_P$ (bounded, continuous, $U_P(\Ah)$-invariant, fixed by $e$) this gives cuspidality.
Rapid decay is then obtained from a bound of a cuspidal function by its oscillation high in a cusp, and finite dimensionality from
Mahler's criterion. The cusp-kernel moments ($\|x\|^{B+1}e_\lambda$ integrable, $\|x\|^Be_\lambda$ bounded, $\alpha\ast e_\lambda=e_\lambda$
for some $\alpha\in C_c$) are proved for the large gap. Our route replaces the cuspidality
argument by Wallach's theorem (\cref{p3:gf:wallach:main}); boundedness, rapid decay and finite dimension follow the formalisation's route
(\cref{p3:gf:siegel:route}).
\end{remark}

\begin{remark}[Poincaré series]\label{p3:rem:poincare}
For Part~V: if $\sigma$ is an integrable discrete series of $G_\infty^{\rm der}$ and $\phi$ a $K$-finite matrix coefficient of $\sigma$, the Poincaré series
$\sum_{\gamma\in\Gamma_i}\phi(\gamma x)$ converges absolutely and locally uniformly, and defines a cusp form in the $\sigma$-isotypic part
\cite[Thm.~6-4, p.~21; Thm.~7-6, p.~26]{Muic2019smooth} (opened; there the group is connected semisimple with finite centre and the
discrete subgroup a congruence subgroup).
Part~V uses Poincaré series of Bessel-type functions that are not matrix coefficients; its convergence statement is proved there.
\end{remark}

\subsection{Reduction theory and neatness}\label{p3:ssec:reduction}

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace Reduction theory]\label{p3:prop:reduction}
Let $V$ be a Hermitian space of rank $n\ge1$ (\cref{p3:def:space}), $G_V=\U(V)$ over $E^+$, with the measures of \cref{p3:def:measures}.
\begin{enumerate}[label=(\alph*)]
\item $\Gamma=\Gamma_V$ is discrete in $G$; the measure on $[G]$ of \cref{p3:def:measures}(c) is the quotient of the Haar measure of $G$ by
 the counting measure on $\Gamma$: for a measurable $\chi\ge0$ on $G$ with $\sum_{\gamma\in\Gamma}\chi(\gamma g)=1$ for all $g$, and $F$
 left $\Gamma$-invariant, $\int_{[G]}F=\int_G\chi F$.
\item \textup{(Finite class number.)} For every open compact $K\subset G_f$, $\Gamma\backslash G_f/K$ is finite (here $\Gamma$ is
 identified with its image in $G_f$).
\item \textup{(Finite volume.)} $\vol([G])<\infty$.
\item \textup{(Compactness.)} $[G]$ is compact if and only if $V$ is anisotropic over $E$; this holds if $V$ is definite at some $\tau$. If
 $V$ is definite, $\Gamma$ is discrete in $G_f$, every stabiliser $\Gamma\cap gKg^{-1}$ is finite, and for $F$ left $\Gamma$-invariant,
 right $K$-invariant and continuous,
 \[
 \int_{[G]}F=\vol(K)\sum_{c\in\Gamma\backslash G_f/K}\frac1{\#(\Gamma\cap g_cKg_c^{-1})}\int_{G_\infty}F(x,g_c)\,dx ,
 \]
 where $\vol(K)$ is taken for the measure of \cref{p3:def:measures}(b); if $K\subset K_0$, $\vol(K)=[K_0:K]^{-1}$.
\item \textup{(Height; Mahler's criterion.)} For $g\in G$ let $\lambda_1(g)$ be the first minimum of the lattice $x_fg_f\Ohat^n\cap E^n$ for
 the norm $\|y\|_g=\bigl(\sum_\tau\|(x_\tau g_\tau)^{-1}\tau(y)\|^2\bigr)^{1/2}$, and $\mathrm{ht}(g)=\max(1,\lambda_1(g)^{-1})$. Then $\mathrm{ht}$ is left
 $\Gamma$-invariant, and for every $R$ there is a compact $C\subset G$ with $\{g:\mathrm{ht}(g)\le R\}\subset\Gamma C$. If $V$ is
 anisotropic, $\mathrm{ht}$ is bounded.
\item \textup{(The Bessel subgroup.)} Let $R_0=\U(X_0)\ltimes U\subset\U(Y_0)$ be the Bessel subgroup of \cref{p3:def:bessel} ($U$ unipotent,
 $\U(X_0)$ the unitary group of the definite space $X_0$). Then $R_0(\Ah)$ is unimodular and $R_0(E^+)\backslash R_0(\Ah)$ is compact; it
 carries a finite invariant measure.
\end{enumerate}
\end{proposition}

\emph{Citations.} (b) is \cite[Thm.~5.1]{Borel1963} (opened); (c) and the first part of (d) are \cite[Thm.~5.6(i),(ii)]{Borel1963} (opened);
unimodularity in (f) is \cite[Lemma~5.5]{Borel1963} (opened); (e) is a form of Mahler's criterion, classically a consequence of the existence of Siegel
fundamental sets \cite[Thm.~4.5, 4.6]{Borel1963} (opened); it is proved below by its own argument (Part~III), without Borel.
For (c) with the measure of \cref{p3:def:measures}(c): Borel's invariant measure $\mu$ on $G_{\Ah}/G_k$, carried to $\Gamma\backslash G$ by $g\mapsto g^{-1}$, is a right
$G$-invariant Radon measure; $\lambda(B)=\int\sum_{\gamma}\mathbf 1_B(\gamma g)\,d\mu$ is then a non-zero right invariant Borel measure on $G$, finite on compact sets, hence
$c\,dg$ ($G$ is unimodular, \cite[Lemma~5.5, p.~20]{Borel1963}; uniqueness of Haar measure), so $\mu$ has the unfolding property up to $c$ and
equals $c$ times the measure of \cref{p3:def:measures}(c), because a measure on $\Gamma\backslash G$ with the unfolding property is unique: if $D\subset G$
is a Borel set meeting every coset $\Gamma g$ exactly once, the function $\mathbf 1_D\cdot(\mathbf 1_S\circ\varpi)$ ($\varpi\colon G\to\Gamma\backslash G$, $S$ a Borel
set of $\Gamma\backslash G$) shows that the measure of $S$ is $\int_G\mathbf 1_D\,(\mathbf 1_S\circ\varpi)\,dg$; and $D=\bigcup_k\bigl(Ug_k\smallsetminus\bigcup_{j<k}\Gamma Ug_j\bigr)$
is such a set, for an open $U\ni1$ with $UU^{-1}\cap\Gamma=\{1\}$ and a sequence $(g_k)$ with $G=\bigcup_kUg_k$ ($G$ has a countable basis, $\Gamma$ is
countable, and $\Gamma g$ meets $Ug_k$ in at most one point). Finiteness transfers.

\emph{The hypotheses hold because} $G_V$ and $R_0$ are connected linear algebraic groups over the number field $E^+$ (Borel works over an
arbitrary number field $k$; take $k=E^+$). The rational character group $X_{E^+}(G_V)$ is trivial: over $E$, which splits $E/E^+$, $\U(V)$ becomes $\GL_n$,
through the first factor of $E\otimes_{E^+}E\cong E\times E$; so $\U(V)$ is connected, and every character of $\U(V)$ over an algebraic closure is a power of $\det$,
a character of $\GL_n$ being trivial on its commutator subgroup $\SL_n$. An $E^+$-rational character is therefore $\psi\circ\det$ with $\psi$ an $E^+$-rational
character of $\U(1)=\ker N_{E/E^+}$, since $\det\colon\U(V)\to\U(1)$ has the $E^+$-rational section $z\mapsto\diag(z,1,\dots,1)$ in an orthogonal basis of $V$.
At a real place $\tau$ of $E^+$, $\psi$ maps the compact connected group $\U(1)(E^+_\tau)$ into a compact connected subgroup of $\R^\times$, i.e.\ to $1$; and
$\U(1)(E^+_\tau)$, being infinite, is Zariski dense in the irreducible curve $\U(1)$; hence $\psi=1$. For $R_0$ the same holds since $U$ is
unipotent and $\U(X_0)$ has no rational characters. Borel's ``$G_\infty$'' in 5.1 is $G_{\infty}\times\prod_v G(\cO_v)$, which contains
$G_\infty\times K_0$ with $K_0$ of finite index over any open $K\subset K_0$; this gives (b) for every $K$.

\begin{proof}[Proofs of the derived parts]
(a) $E^+$ is discrete in $\Ah_{E^+}$, so $G_V(E^+)$ is discrete in $G_V(\Ah)$; $\Gamma=x^{-1}G_V(E^+)x$ is its conjugate. The formula is the
definition of the quotient measure (independent of $\chi$ by unfolding).

(d) \emph{Anisotropic $\Leftrightarrow$ no unipotents.} By \cite[5.6(ii)]{Borel1963}, $[G]$ is compact iff every unipotent element of
$G_V(E^+)$ lies in the radical of $G_V$; the unipotent radical of the reductive group $G_V$ is trivial. If $V$ contains an isotropic
vector $e\ne0$, the unipotent radical of the stabiliser of $Ee$ has nontrivial rational points, so $[G]$ is not
compact. (Concretely: for $a\in E^\times$ with $\bar a=-a$, the map $v\mapsto v+a\langle v,e\rangle e$ preserves the form, because
$\langle e,e\rangle=0$ and $a+\bar a=0$, and is a rational unipotent element $\ne1$.) Conversely, if $\gamma\ne1$ is unipotent and rational, pick $w$ with $v=(\gamma-1)w\ne0$ and $(\gamma-1)v=0$ (take $w$ in the
last nonzero step of the filtration by $\ker(\gamma-1)^j$); then $\langle v,v\rangle=\langle\gamma w-w,v\rangle=\langle\gamma w,\gamma
v\rangle-\langle w,v\rangle=0$, so $v$ is a rational isotropic vector. A definite space has no isotropic vectors.

\emph{Definite case.} $G_\infty=\prod_\tau\U(n)$ is compact, so $\Gamma$ is discrete in $G_f$ and $\Gamma\cap gKg^{-1}$ is discrete in a
compact group, hence finite. Write $G=\bigsqcup_c\Gamma(G_\infty\times g_cK)$; the map $G_\infty\times g_cK\to\Gamma\backslash
\Gamma(G_\infty\times g_cK)$ has fibres the orbits of $\Gamma_c=\Gamma\cap g_cKg_c^{-1}$, acting freely on $G_\infty\times g_cK$ (on the second
factor) by left multiplication; so the integral over this piece of $[G]$ is $\#\Gamma_c^{-1}\vol(K)\int_{G_\infty}F(x,g_c)\,dx$ (as $F$ is right
$K$-invariant). For $K\subset K_0$, $\vol(K)=[K_0:K]^{-1}$ since $\vol(K_0)=1$; in general $\vol(K)=[K:K\cap K_0]\,[K_0:K\cap K_0]^{-1}$.

(e) Left $\Gamma$-invariance: $\gamma\in\Gamma$ maps the lattice at $g$ to the lattice at $\gamma g$ isometrically. %
For the compactness statement let $R\ge1$ and let $g\in G$ with $\mathrm{ht}(g)\le R$, i.e.\ $\lambda_1(g)\ge R^{-1}$; we use the notation $P=xg$, $L_g$,
$\|\cdot\|_g$ of \cref{p3:gf:latticegen}, in which $\lambda_1(g)$ is the first minimum of the statement. By \cref{p3:gf:latticegen}(e) there is
$Y\in\GL_n(E)$ whose columns $y_j$ lie in $L_g$ with $\|y_j\|_g\le C_ER$. Put $H=Y^{\mathsf H}JY$ and $A=P^{-1}Y\in\GL_n(\Ah)$.

\emph{Finitely many Gram matrices.} By \cref{p3:gf:latticegen}(b),(c), $H\in M_n(\cO_E)$ and $|\tau(H_{ij})|\le(C_ER)^2$ for all $\tau$. As $\cO_E$ is
discrete in $\prod_\tau\C$, $H$ lies in a finite set $\mathcal H$ of invertible Hermitian matrices depending only on $V$ and $R$. Fix an integer
$D\ge1$ with $DH^{-1}\in M_n(\cO_E)$ and a $\delta>0$ with $|\det\tau(H)|\ge\delta$ for all $H\in\mathcal H$ and $\tau\in\Phi$.

\emph{$A$ lies in a fixed compact set.} At $\tau$, the columns of $A_\tau=P_\tau^{-1}\tau(Y)$ have length $\le C_ER$, and
$A_\tau^{\mathsf H}\diag(\varepsilon)A_\tau=\tau(H)$ (proof of \cref{p3:gf:latticegen}(c)), so $|\det A_\tau|^2=|\det\tau(H)|\ge\delta$. At the finite
places, $A_f=P_f^{-1}Y\in M_n(\Ohat)$ because the columns of $Y$ lie in $P_f\Ohat^n$, and $A_f^{\mathsf H}A_f=Y^{\mathsf H}P_f^{-\mathsf H}P_f^{-1}Y=H$ (as
$J=P_f^{-\mathsf H}P_f^{-1}$), so $A_f^{-1}=H^{-1}A_f^{\mathsf H}\in D^{-1}M_n(\Ohat)$. Hence $A$ lies in
\[
\mathcal K=\Bigl\{A\in\GL_n(\Ah):\ \text{at each }\tau,\ \|A_\tau e_j\|\le C_ER\ \text{and}\ |\det A_\tau|^2\ge\delta;\ A_f\in M_n(\Ohat),\ A_f^{-1}\in D^{-1}M_n(\Ohat)\Bigr\},
\]
which is compact: its archimedean part is closed and bounded with determinant bounded away from $0$, and its finite part is the image of the
compact set $\{(A,A')\in M_n(\Ohat)\times D^{-1}M_n(\Ohat):AA'=1\}$ under the projection to $A$, which is a homeomorphism onto its image for the
topology of $\GL_n(\Af)$.

\emph{A rational frame for each Gram matrix.} For each $H\in\mathcal H$ that occurs, fix one $Y_H\in\GL_n(E)$ obtained as above with
$Y_H^{\mathsf H}JY_H=H$. Given $g$ with Gram matrix $H$, put $\gamma_0=Y_HY^{-1}\in\GL_n(E)$. Then
$\gamma_0^{\mathsf H}J\gamma_0=Y^{-\mathsf H}HY^{-1}=J$, so $\gamma_0\in\U(J)(E^+)$ and $\gamma:=x^{-1}\gamma_0x\in\Gamma_V$. Moreover
\[
\gamma g=x^{-1}Y_HY^{-1}xg=x^{-1}Y_H(P^{-1}Y)^{-1}=x^{-1}Y_HA^{-1}\in x^{-1}Y_H\mathcal K^{-1}.
\]
So $g\in\Gamma C$ with $C=G\cap\bigcup_{H}x^{-1}Y_H\mathcal K^{-1}$, a closed subset of a finite union of compact sets ($G$ is closed in
$\GL_n(\Ah)$), hence compact.
 If $V$ is anisotropic, $[G]$ is compact by (d), and $\mathrm{ht}$ is continuous and $\Gamma$-invariant, hence bounded. (Continuity: the lattice
$x_fg_f\Ohat^n\cap E^n$ depends only on $g_f$ and is constant on the cosets $g_fK$ of the open stabiliser $K$ of $\Ohat^n$; for $h\in G_\infty$,
$\|h_\tau\|^{-1}\|z\|\le\|h_\tau^{-1}z\|\le\|h_\tau^{-1}\|\,\|z\|$ gives $m(h)^{-1}\|y\|_g\le\|y\|_{gh}\le m(h)\|y\|_g$ with $m(h)=\max_\tau\max(\|h_\tau\|,\|h_\tau^{-1}\|)$,
so $m(h)^{-1}\lambda_1(g)\le\lambda_1(gh)\le m(h)\lambda_1(g)$, and $m(h)\to1$ as $h\to1$.)

(f) $R_0$ is connected with $X_{E^+}(R_0)=1$, so \cite[5.5]{Borel1963} gives unimodularity and \cite[5.6(i)]{Borel1963} finite volume.
A rational unipotent element $u h$ ($u\in U$, $h\in\U(X_0)$) has unipotent image $h$ in $R_0/U=\U(X_0)$; $X_0$ is definite, hence
anisotropic, so $h=1$ by the argument of (d). Thus all rational unipotent elements lie in the unipotent radical $U$, and
\cite[5.6(ii)]{Borel1963} gives compactness.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Neatness]\label{p3:lem:neat}
Let $X=(J,x)$ be a Hermitian space of rank $n$ with $4n^2<p_0$, let $K\subset K_0$ be a subgroup whose elements reduce to $1$ at the $f$
chosen places above $p_0$ (e.g.\ $K\subset\Kpr$), and $g\in G_f$.
\begin{enumerate}[label=(\alph*)]
\item If $X$ is definite, $\Gamma_X\cap gKg^{-1}=\{1\}$.
\item In general, $\Gamma_X\cap gKg^{-1}$ is torsion free.
\end{enumerate}
For our data $p_0\ge b^{10}$ (Part~II) and $n\le4n_m$ in all applications, so $4n^2<p_0$.
\end{lemma}

\begin{proof}
Let $\gamma\in\Gamma_X$ with $k:=g^{-1}\gamma g\in K$; in case (b) assume $\gamma$ of finite order. Regard $\gamma$ as an element of
$\U(J)(E^+)\subset\GL_n(E)$ (conjugation by $x$ does not change traces). (1) $t:=\tr\gamma-n=\tr(k-1)$ lies in $E\cap\Ohat=\cO_E$, since
$k\in\GL_n(\Ohat)$. (2) At each chosen place $w\mid p_0$ the matrix $k_w-1$ has entries in $\varpi_w\cO_{E,w}$, so $t\in w$; the chosen places
are distinct, hence $t\in\prod_{w}w$ and $p_0^f=\prod_w Nw$ divides $|N_{E/\Q}(t)|$ if $t\ne0$. (3) For each of the $2f$ complex embeddings
$\sigma$ of $E$, the eigenvalues of $\sigma(\gamma)$ have absolute value $1$: in case (a) because $\sigma(\gamma)$ preserves the definite
form $\sigma(J)$, so is conjugate to a unitary matrix; in case (b) because $\gamma$ has finite order. Hence $|\sigma(t)|\le2n$ and
$|N_{E/\Q}(t)|\le(2n)^{2f}<p_0^f$. So $t=0$, i.e.\ $\tr\sigma(\gamma)=n$ with all eigenvalues of modulus one: all eigenvalues equal $1$.
In both cases $\sigma(\gamma)$ is diagonalisable (conjugate to a unitary matrix, resp.\ of finite order), so $\gamma=1$.
\end{proof}

\emph{Comparison with the formalisation.} It proves (a) for the standard spaces $I_n$, $n\le4n_m$ (resp.\ $2n_m$ for $\Kpr$), with exactly this trace
argument, using only the chosen places above $p_0$ and the inequality $(2n)^{[E:\Q]}<p_0^f$. Our version allows any definite $X$ (the
same proof) and adds (b), which is not needed later. \cref{p3:lem:neatlevel} is (a) for $I_n$.

\subsection{The mass of the genus of \texorpdfstring{$I_n$}{I\_n}}\label{p3:ssec:mass}

For $n\ge1$ the \emph{mass} is $\mathrm{mass}_n=\sum_{c\in\Gamma\backslash G_f/K_0}\#(\Gamma\cap g_cK_0g_c^{-1})^{-1}$ for the standard
definite space $I_n$, $\Gamma=\U(1_n)(E^+)$ (\cref{p3:def:classes}). The sum is finite and the stabilisers are finite by
\cref{p3:prop:reduction}(b),(d); by \cref{p3:prop:reduction}(d) with $F=1$, $\vol([G_{I_n}])=\vol(G_\infty)\,\mathrm{mass}_n=\mathrm{mass}_n$ (for
$G_\infty$ of mass one). It is the classical Siegel mass of the genus of the unimodular Hermitian lattice $\Ohat^n$. The asymptotics of $\mathrm{mass}_{n+1}/\mathrm{mass}_n$, which enter the admissibility of the data, are
proved in Part~V (from Siegel's one-vector formula, cited there from Weil 1965).

\subsection{Spherical Hecke algebras and the factorisation of representations}\label{p3:gf:fl}

This subsection proves the commutativity of the Hecke algebras of \cref{p3:def:heckeM} and of their analogues for $\GL_m$, and
the factorisation of irreducible admissible representations of adelic groups into local components, with its compatibility with
parabolic induction. The factorisation is Flath's theorem (D.~Flath, \emph{Decomposition of representations into tensor products},
Proc.\ Sympos.\ Pure Math.\ 33, part~1 (1979), pp.~179--183, data as printed in the reference list of \cite[{p.~58, item~[14]}]{Cogdell2000notes};
not opened; no step rests on it); the commutativity is Gelfand's trick, for which we write out the decomposition it needs instead of
citing Satake's theory.

\emph{Conventions.} A \emph{td-group} is a locally compact, totally disconnected Hausdorff group, with a left Haar measure. A
representation $(\pi,E)$ of a td-group $H$ on a complex vector space is \emph{smooth} if every vector is fixed by a compact open
subgroup, and \emph{admissible} if moreover $E^U$ is finite dimensional for every compact open $U$. $\mathcal H(H)$ is the algebra of
locally constant compactly supported functions under $(f\ast f')(y)=\int f(x)f'(x^{-1}y)\,dx$; it acts on smooth $E$ by
$\pi(f)v=\int f(x)\pi(x)v\,dx$ (a finite sum for each $v$). Since $\pi(\one_{xU})v=\vol(U)\pi(x)v$ for $v\in E^U$, a subspace is
$H$-stable if and only if it is $\mathcal H(H)$-stable, and a linear map between smooth representations is $H$-equivariant if and only if
it is $\mathcal H(H)$-linear. For $U$ compact open, $e_U=\vol(U)^{-1}\one_U$ acts as the projection onto $E^U$, and
$\mathcal H(H,U)=e_U\mathcal H(H)e_U$, the bi-$U$-invariant functions, is an algebra with unit $e_U$. If $E$ is irreducible and
$0\ne w\in E^U$, then $\mathcal H(H)w=E$, so $E^U=e_U\mathcal H(H)w=\mathcal H(H,U)w$: \emph{$E^U$ is $0$ or a simple $\mathcal H(H,U)$-module.}
For a real reductive group with maximal compact subgroup $K$ and complexified Lie algebra $\mathfrak g$, a $(\mathfrak g,K)$-module $W$
is the sum $W=\bigoplus_\delta W(\delta)$ of its isotypic parts over the irreducible representations $\delta$ of $K$; the projections onto
the $W(\delta)$ preserve every $(\mathfrak g,K)$-submodule and commute with every $(\mathfrak g,K)$-map (on each finite-dimensional
$K$-stable subspace they are integrals against characters of $K$); $W$ is \emph{admissible} if every $W(\delta)$ is finite dimensional.

\begin{lemma}[\NumberTag{AUT}\enspace Gelfand's trick]\label{p3:gf:fl:gelfand}
Let $H$ be a td-group, $K\subset H$ compact open, and $\sigma\colon H\to H$ a homeomorphism with $\sigma(xy)=\sigma(y)\sigma(x)$,
$\sigma(K)=K$ and $\sigma(x)\in KxK$ for every $x\in H$. Then $H$ is unimodular and $\mathcal H(H,K)$ is commutative.
\end{lemma}

\begin{proof}
Put $i(x)=[K:K\cap xKx^{-1}]$, finite as $K\cap xKx^{-1}$ is open in the compact $K$. Clearly $i(kxk')=i(x)$ for $k,k'\in K$. The map
$\sigma$ sends a subgroup $C\subseteq K$ to a subgroup of $K$ of the same index (it maps the left cosets $kC$ bijectively onto the right
cosets $\sigma(C)\sigma(k)$), and $\sigma(K\cap xKx^{-1})=K\cap\sigma(x)^{-1}K\sigma(x)$; so $i(x)=i(\sigma(x)^{-1})=i(x^{-1})$, the last because
$\sigma(x)^{-1}\in Kx^{-1}K$. Let $\mu$ be the Haar measure and $\Delta$ the modular function, $\mu(Ay)=\Delta(y)\mu(A)$. Then
$\mu(xKx^{-1})=\mu(Kx^{-1})=\Delta(x^{-1})\mu(K)$, while, conjugating by $x^{-1}$, $[xKx^{-1}:K\cap xKx^{-1}]=i(x^{-1})$, so
$\mu(xKx^{-1})=i(x^{-1})\mu(K\cap xKx^{-1})$ and $\mu(K)=i(x)\mu(K\cap xKx^{-1})$. Hence $\Delta(x^{-1})=i(x^{-1})/i(x)=1$: $H$ is unimodular.
Then $A\mapsto\mu(\sigma(A))$ is left invariant ($\mu(\sigma(yA))=\mu(\sigma(A)\sigma(y))=\mu(\sigma(A))$) and agrees with $\mu$ on $K$, so it is
$\mu$. For $f,f'\in\mathcal H(H,K)$, substituting $x=\sigma(y)$ and using $\sigma(y)^{-1}\sigma(z)=\sigma(zy^{-1})$,
\[
(f\ast f')(\sigma(z))=\int f(\sigma(y))\,f'(\sigma(zy^{-1}))\,dy=\int (f'\circ\sigma)(zy^{-1})\,(f\circ\sigma)(y)\,dy=\bigl((f'\circ\sigma)\ast(f\circ\sigma)\bigr)(z),
\]
the last step by $y\mapsto zy^{-1}$, which preserves $\mu$ on the unimodular group. A bi-$K$-invariant function is constant on double
cosets, so $f\circ\sigma=f$ for every $f\in\mathcal H(H,K)$; hence $f\ast f'=(f\ast f')\circ\sigma=f'\ast f$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Spherical Hecke algebras]\label{p3:gf:fl:spherical}
The spherical local calculation gives the following.
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a non-archimedean local field, $H=\GL_n(F)$, $K=\GL_n(\cO_F)$, $\sigma(x)=x^{\mathsf T}$.
\item Let $E/F$ be an unramified quadratic extension of non-archimedean local fields, $\varpi$ a uniformiser of $F$ (hence of $E$),
 $V$ a finite-dimensional $E$-vector space with a non-degenerate Hermitian form $h$ (linear in the first variable), $L\subset V$ an
 $\cO_E$-lattice with $L^\#=L$, where $L^\#=\{y\in V:h(y,L)\subseteq\cO_E\}$, $H=\U(V)$, $K$ the stabiliser of $L$, $\sigma(x)=x^{-1}$.
\end{enumerate}
In both cases $\sigma$ satisfies the hypotheses of \cref{p3:gf:fl:gelfand}, so $H$ is unimodular and $\mathcal H(H,K)$ is commutative.
The same holds for a restricted product $H=\prod'_v(H_v,K_v)$, with $K=\prod_vK_v$, of pairs each isomorphic to a pair of (a) or (b),
with $\sigma=\prod_v\sigma_v$. In particular the algebras $\mathbf T^M_n$ of \cref{p3:def:heckeM} are commutative.
\end{lemma}

\begin{proof}
(a) By \cref{p3:gf:loc:index}(a), whose proof uses only that $\cO_F$ is a discrete valuation ring, $x=kdk'$ with $k,k'\in K$ and $d$
diagonal; so $x^{\mathsf T}=k'^{\mathsf T}dk^{\mathsf T}\in KxK$, and $K^{\mathsf T}=K$.

(b) $\mathrm{Tr}_{E/F}(\cO_E)$ is an ideal of $\cO_F$ not contained in $\varpi\cO_F$ (the residue extension is separable, so its trace is
onto), so there is $u_0\in\cO_E$ with $\mathrm{Tr}(u_0)=1$. Every $\cO_E$-linear form on $L$ is $h(\cdot,y)$ for some $y\in V$ by
non-degeneracy, and then $y\in L^\#=L$. We show: \emph{for every lattice $M$ with $M^\#=M$ there are an orthogonal decomposition
$L=\bigoplus_{j=1}^r(\cO_Ee_j\oplus\cO_Ef_j)\oplus L_0$ with $h(e_j,e_j)=h(f_j,f_j)=0$, $h(e_j,f_j)=1$, and integers $a_j\ge1$, such that
$M=\bigoplus_j(\cO_E\varpi^{-a_j}e_j\oplus\cO_E\varpi^{a_j}f_j)\oplus L_0$.} Induction on $\dim V$. Let $a\ge0$ be least with
$M\subseteq\varpi^{-a}L$. If $a=0$, then $M\subseteq L$, so $L=L^\#\subseteq M^\#=M$ and $M=L$ ($r=0$, $L_0=L$). Let $a\ge1$, $x\in M$, $x\notin\varpi^{1-a}L$,
and $e=\varpi^ax\in L\smallsetminus\varpi L$. Then $\cO_Ee$ is a direct summand of $L$, so some $f\in L$ has $h(e,f)=1$. For $y\in L$,
$h(\varpi^ay,M)\subseteq\varpi^ah(L,\varpi^{-a}L)\subseteq\cO_E$, so $\varpi^aL\subseteq M^\#=M$. Put $\alpha=h(e,e)=\varpi^{2a}h(x,x)\in\varpi^{2a}\cO_F$ ($M$ is
integral), $\beta=h(f,f)\in\cO_F$. The map $t\mapsto-\varpi^{-2a}\alpha-\varpi^{2a}\beta\,\mathrm N(u_0)t^2$ maps $\cO_F$ to itself and contracts by the
factor $|\varpi|^{2a}<1$, so it has a fixed point $t\in\cO_F$; with $d=\varpi^{2a}tu_0$, $e_1=e+df$ has
$h(e_1,e_1)=\alpha+\mathrm{Tr}(d)+\mathrm N(d)\beta=\alpha+\varpi^{2a}t+\varpi^{4a}\mathrm N(u_0)\beta t^2=0$, $e_1\in L$, and $\varpi^{-a}e_1=x+\varpi^atu_0f\in M$.
Next $\gamma=h(e_1,f)=1+d\beta\in\cO_E^\times$; $f_1=\bar\gamma^{-1}f$ has $h(e_1,f_1)=1$; and $f_2=f_1+ce_1$ with $c=-h(f_1,f_1)u_0$ has
$h(f_2,f_2)=h(f_1,f_1)+\mathrm{Tr}(c)=0$ and $h(e_1,f_2)=1$; $\varpi^af_2=\varpi^af_1+c\varpi^{2a}\cdot\varpi^{-a}e_1\in M$. Write $e,f$ for $e_1,f_2$ and
$W=\{e,f\}^\perp$. Every $y\in V$ is $y=h(y,f)e+h(y,e)f+y'$ with $y'\in W$; for $y\in L$ the coefficients lie in $\cO_E$ ($L$ is integral), and for
$y\in M$ the same identity reads $y=h(y,\varpi^af)\varpi^{-a}e+h(y,\varpi^{-a}e)\varpi^af+y'$ ($\bar\varpi=\varpi$) with coefficients in $\cO_E$ ($M$ is
integral and contains $\varpi^{-a}e,\varpi^af$). So $L=\cO_Ee\oplus\cO_Ef\oplus(L\cap W)$ and $M=\cO_E\varpi^{-a}e\oplus\cO_E\varpi^af\oplus(M\cap W)$,
orthogonally, and $L\cap W$, $M\cap W$ are self-dual in $W$ (if $w\in W$ and $h(w,L\cap W)\subseteq\cO_E$, then $h(w,L)\subseteq\cO_E$, so $w\in L$);
the induction hypothesis for $W$ completes the decomposition.

Now let $x\in H$ and apply this to $M=xL$. The map $t$ with $te_j=\varpi^{-a_j}e_j$, $tf_j=\varpi^{a_j}f_j$, $t=1$ on $L_0$, and the map $s$
exchanging $e_j$ and $f_j$ and fixing $L_0$, preserve $h$ (as $\bar\varpi=\varpi$ and $h(f_j,e_j)=\overline{h(e_j,f_j)}=1$); so $t\in H$,
$s\in K$, $tL=M=xL$, i.e.\ $x\in tK$, and $sts^{-1}=t^{-1}$. Hence $x^{-1}\in Kt^{-1}=Ksts^{-1}\subseteq KtK=KxK$.

Restricted products: $\sigma=\prod_v\sigma_v$ is a homeomorphism (it preserves each $K_v$) and an anti-automorphism, and it fixes every
double coset $KxK=\prod_vK_vx_vK_v$. For $\mathbf T^M_n$: $G^M_n$ is the restricted product of the $\U(1_n)(E^+_v)$, $v$ not below a
chosen place, with respect to the $K_{0,v}$. If $v$ splits as $w\bar w$, then $E\otimes E^+_v=E_w\times E_{\bar w}$, conjugation exchanges the
factors, and $g\mapsto g_w$ is an isomorphism $\U(1_n)(E^+_v)\to\GL_n(E_w)$ with inverse $g_w\mapsto(g_w,(g_w^{\mathsf T})^{-1})$ (the
condition $g^{\mathsf H}g=1$), carrying $K_{0,v}$ onto $\GL_n(\cO_w)$ (the inverse transpose of $g_w$ is integral if and only if $g_w^{-1}$ is):
case (a). If $v$ is inert, $E_w/E^+_v$ is unramified ($E/E^+$ is unramified at every finite place, \cref{p3:subsec:notation}; Part~II, Lemma~\xref{lem:field2}(b)), and
$K_{0,v}$ is the stabiliser of the self-dual lattice $\cO_w^n$ for the form $y^{\mathsf H}x$: case (b), with $h(x,y)=y^{\mathsf H}x$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Representations of products]\label{p3:gf:fl:split}
Let $H_2$ be a td-group, and let $\mathfrak h_1$ be either a td-group $H_1$ or a pair $(\mathfrak g,K)$ as above. An
\emph{$\mathfrak h_1$-module} is a smooth representation of $H_1$, respectively a $(\mathfrak g,K)$-module; its \emph{finite parts} are the
spaces $W[c]$: $W^{U_1}$ for $c=U_1$ compact open in $H_1$, respectively $W(\delta)$ for $c=\delta$. An \emph{$\mathfrak h_1\times H_2$-module}
is an $\mathfrak h_1$-module with a smooth representation of $H_2$ commuting with the $\mathfrak h_1$-structure (for $\mathfrak h_1=H_1$,
a smooth representation of $H_1\times H_2$); it is \emph{admissible} if every $W[c]^{U_2}$ is finite dimensional, \emph{irreducible} if
$0$ and $W$ are its only subspaces stable under $\mathfrak h_1$ and $H_2$. Let $\Pi$ be an irreducible admissible
$\mathfrak h_1\times H_2$-module.
\begin{enumerate}[label=(\alph*)]
\item \textup{(Schur.)} An irreducible $\mathfrak h_1$-module, smooth $H_2$-module or $\mathfrak h_1\times H_2$-module that has a nonzero
 finite-dimensional finite part (respectively fixed space $W^{U_2}$, respectively space $W[c]^{U_2}$) has only scalar endomorphisms.
\item There are an irreducible admissible $\mathfrak h_1$-module $\Pi_1$ and an irreducible admissible smooth representation $\Pi_2$ of
 $H_2$ with $\Pi\cong\Pi_1\otimes\Pi_2$.
\item If $X_1\otimes X_2\cong Y_1\otimes Y_2$ as $\mathfrak h_1\times H_2$-modules, with $X_1,Y_1$ irreducible $\mathfrak h_1$-modules and $X_2,Y_2\ne0$,
 then $X_1\cong Y_1$; likewise $X_2\cong Y_2$ if $X_2,Y_2$ are irreducible and $X_1,Y_1\ne0$. In particular $\Pi_1$, $\Pi_2$ in (b) are unique up to
 isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An endomorphism $T$ preserves the given finite-dimensional space $F\ne0$ (it commutes with $K$, resp.\ with $e_{U_1}$, $e_{U_2}$), so it has
an eigenvalue $c$ on $F$; $\ker(T-c)$ is a nonzero submodule, hence everything, and $T=c$.

(b) Choose $U$ compact open in $H_2$ with $\Pi^U\ne0$ and write $\mathcal H_U=\mathcal H(H_2,U)$. \emph{$\Pi^U$ has no subspace other than $0$, $\Pi^U$
stable under $\mathfrak h_1$ and $\mathcal H_U$:} if $X$ is one and $X\ne0$, then $\mathcal H(H_2)X$ is stable under $H_2$ and $\mathfrak h_1$, so it is $\Pi$,
and $\Pi^U=e_U\mathcal H(H_2)e_UX=\mathcal H_UX\subseteq X$. Choose $c$ with $\Pi^U[c]\ne0$; it is finite dimensional and $\mathcal H_U$-stable
($H_2$ commutes with $\mathfrak h_1$); let $D\subseteq\Pi^U[c]$ be a simple $\mathcal H_U$-submodule. By Burnside's theorem $\mathcal H_U$ maps onto
$\End(D)$. Let $\Pi_1=\Hom_{\mathcal H_U}(D,\Pi^U)$, an $\mathfrak h_1$-module by composition (smooth resp.\ $K$-finite: $\varphi(D)$ lies in a
finite-dimensional subspace of $\Pi^U$ fixed by a compact open subgroup of $H_1$, resp.\ stable under $K$). The map $D\otimes\Pi_1\to\Pi^U$,
$x\otimes\varphi\mapsto\varphi(x)$, is linear for $\mathcal H_U$ (acting on $D$) and $\mathfrak h_1$, and nonzero, hence onto. It is injective: if
$\sum_ix_i\otimes\varphi_i\mapsto0$ with the $x_i$ linearly independent, applying $a\in\mathcal H_U$ with $ax_1=x_1$, $ax_i=0$ ($i\ne1$), and then all of
$\mathcal H_U$, gives $\varphi_1(D)=\varphi_1(\mathcal H_Ux_1)=0$; likewise every $\varphi_i=0$. A proper nonzero submodule $Y\subset\Pi_1$ would give
the proper nonzero stable subspace $D\otimes Y$; so $\Pi_1$ is irreducible, and admissible as $D\otimes\Pi_1[c']\cong\Pi^U[c']$. Let
$\Pi_2=\Hom_{\mathfrak h_1}(\Pi_1,\Pi)$, with $H_2$ acting by composition; it is smooth, because $\Pi_1$ is generated by any $w_0\ne0$ and
$\varphi\in\Pi_2$ is fixed by every element of $H_2$ fixing $\varphi(w_0)$. The map $\Psi\colon\Pi_1\otimes\Pi_2\to\Pi$, $w\otimes\varphi\mapsto\varphi(w)$, is
linear for $\mathfrak h_1$ and $H_2$, and nonzero ($w\mapsto x\otimes w$, $0\ne x\in D$, gives an element of $\Pi_2$), hence onto. Injectivity:
let $\varphi_1,\dots,\varphi_r\in\Pi_2$ be linearly independent and $N\subseteq\Pi_1^r$ the kernel of $(w_i)\mapsto\sum_i\varphi_i(w_i)$; we show
$N=0$. By (a), $\End(\Pi_1)=\C$, so every map $\Pi_1\to\Pi_1\otimes\C^s$ is $w\mapsto w\otimes y$ for some $y\in\C^s$. We claim that every
submodule $N$ of $\Pi_1^r=\Pi_1\otimes\C^r$ is $\Pi_1\otimes Y$ for a subspace $Y\subseteq\C^r$; then $N\ne0$ would give $c\in Y$, $c\ne0$, with
$\sum_ic_i\varphi_i(w)=0$ for all $w$, i.e.\ $\sum_ic_i\varphi_i=0$. Induction on $r$: $N'=N\cap(\Pi_1^{r-1}\oplus0)=\Pi_1\otimes Y'$; the last coordinate maps $N$ onto $0$ (then
$N=N'$) or onto $\Pi_1$ (irreducible). In the second case choose a complement $Y''$ of $Y'$ in $\C^{r-1}$; the image of $N$ in
$\Pi_1^r/(\Pi_1\otimes Y')\cong(\Pi_1\otimes Y'')\oplus\Pi_1$ meets $(\Pi_1\otimes Y'')\oplus0$ in $0$, so it is the graph of a map
$\Pi_1\to\Pi_1\otimes Y''$, which is $w\mapsto w\otimes y_0$, and $N=\Pi_1\otimes(Y'+\C(y_0,1))$. So $\Psi$ is bijective. A proper nonzero
$H_2$-submodule $Y\subset\Pi_2$ would give the proper nonzero submodule $\Pi_1\otimes Y$; so $\Pi_2$ is irreducible, and admissible as
$\Pi_1[c]\otimes\Pi_2^{U'}\cong\Pi[c]^{U'}$ with $\Pi_1[c]\ne0$.

(c) As an $\mathfrak h_1$-module, $X_1\otimes X_2$ is a direct sum of copies of $X_1$ (one for each vector of a basis of $X_2$), and
$Y_1\otimes Y_2$ of copies of $Y_1$. The isomorphism, restricted to one copy of $X_1$ and followed by a suitable coordinate projection, is
a nonzero map $X_1\to Y_1$ of irreducible modules, hence an isomorphism. The same for the second factor.
\end{proof}

\noindent For a finite product $H_1\times\dots\times H_s$ of td-groups, (b) and (c) applied $s-1$ times give $\Pi\cong\Pi_1\otimes\dots\otimes\Pi_s$
with irreducible admissible factors, unique up to isomorphism; for $\GL$-type groups Part~VII proves the same splitting by a different argument (its
paragraph on tensor products and (ZL)(1), through (h1) and (h2)), together with the converse, that a tensor product of irreducible admissible
representations is irreducible, which is not needed here.

\emph{Restricted tensor products.} Let $I$ be a countable set, $G_v$ ($v\in I$) td-groups, $K_v\subset G_v$ compact open for $v\notin S_0$
($S_0$ finite), $G_f=\prod'_v(G_v,K_v)$ the restricted product, and for finite $T\subseteq I$ write $G_T=\prod_{v\in T}G_v$,
$G^T=\prod'_{v\notin T}(G_v,K_v)$, $K^T=\prod_{v\notin T}K_v$ (for $T\supseteq S_0$), so that $G_f=G_T\times G^T$. Given smooth representations
$X_v$ of $G_v$ and, for $v$ outside a finite $S\supseteq S_0$, vectors $0\ne\xi_v\in X_v^{K_v}$, the restricted tensor product
$\bigotimes'_v(X_v,\xi_v)$ is the direct limit over finite $T\supseteq S$ of $\bigotimes_{v\in T}X_v$ under $x\mapsto x\otimes\bigotimes_{v\in T'\smallsetminus T}\xi_v$;
an element $g$ with $g_v\in K_v$ for $v\notin T$ acts on the image of $\bigotimes_{v\in T}X_v$ by $\bigotimes_{v\in T}X_v(g_v)$.

\begin{lemma}[\AnalysisTag{REP}\enspace Flath's factorisation]\label{p3:gf:fl:flath}
In this setting suppose that $(G_v,K_v)$ is, for every $v\notin S_0$, isomorphic to a pair of \cref{p3:gf:fl:spherical}\textup{(a)} or
\textup{(b)}. Let $\Pi$ be an irreducible admissible smooth representation of $G_f$.
\begin{enumerate}[label=(\roman*)]
\item For every $v\in I$ there is an irreducible admissible representation $\Pi_v$ of $G_v$, unique up to isomorphism, such that
 $\Pi\cong\Pi_v\otimes Y$ for some nonzero representation $Y$ of $G^{\{v\}}$; it is the \emph{local component} of $\Pi$ at $v$.
\item $\dim\Pi_v^{K_v}=1$ for all but finitely many $v$.
\item For a finite $S_1\supseteq S_0$ with $\dim\Pi_v^{K_v}=1$ for $v\notin S_1$ and every choice of $0\ne\xi_v\in\Pi_v^{K_v}$, $v\notin S_1$, $\Pi\cong\bigotimes'_v(\Pi_v,\xi_v)$.
\item If $\Pi\cong\bigotimes'_v(X_v,\xi'_v)$ with every $X_v$ irreducible, then $X_v\cong\Pi_v$ for every $v$.
\end{enumerate}
If $\Pi$ is an irreducible admissible $(\mathfrak g,K)\times G_f$-module, then $\Pi\cong\Pi_\infty\otimes\Pi_f$ with $\Pi_\infty$, $\Pi_f$
irreducible admissible and unique up to isomorphism \textup{(\cref{p3:gf:fl:split})}, and \textup{(i)--(iv)} apply to $\Pi_f$:
$\Pi\cong\Pi_\infty\otimes\bigotimes'_v\Pi_v$.
\end{lemma}

\begin{proof}
(i) is \cref{p3:gf:fl:split}(b), (c) for $G_f=G_v\times G^{\{v\}}$ (both factorisations exist, and the first factor is determined by (c)).
Since $\Pi$ is smooth and the groups $U=\prod_{v\in S}U_v\times K^S$ ($S\supseteq S_0$ finite, $U_v$ compact open) form a basis of neighbourhoods
of $1$, there is such a $U$ with $\Pi^U\ne0$. (ii) Let $v\notin S$ and $\Pi\cong\Pi_v\otimes Y$ as in (i). Then $U=K_v\times U'$ and
$\Pi^U\cong\Pi_v^{K_v}\otimes Y^{U'}$ (the projection $e_U$ is $e_{K_v}\otimes e_{U'}$), so $\Pi_v^{K_v}\ne0$. It is a finite-dimensional simple module
over $\mathcal H(G_v,K_v)$, which is commutative (\cref{p3:gf:fl:spherical}); commuting operators on it have a common eigenvector, whose
line is a submodule; so $\dim\Pi_v^{K_v}=1$. (iii) Enlarging $S$ (with $U_v=K_v$ at the added places, which leaves $U$ unchanged), we may assume $S\supseteq S_1$. Let $T\supseteq S$ be finite. By \cref{p3:gf:fl:split}(b) for $G_f=G_T\times G^T$,
$\Pi\cong X_T\otimes X^T$ with irreducible admissible factors; as above $(X^T)^{K^T}\ne0$, and it is a simple module over
$\mathcal H(G^T,K^T)$, commutative by \cref{p3:gf:fl:spherical} (restricted products); so $(X^T)^{K^T}$ is a line and $\Pi^{K^T}\cong X_T$. By
\cref{p3:gf:fl:split}(b) for the finite product $G_T$, $X_T\cong\bigotimes_{v\in T}Y_v$, and $Y_v\cong\Pi_v$ by (i). So there is a
$G_T$-isomorphism $\iota_T\colon\bigotimes_{v\in T}\Pi_v\to\Pi^{K^T}$. For $T\subseteq T'$, $x\mapsto\iota_{T'}(x\otimes\bigotimes_{v\in T'\smallsetminus T}\xi_v)$
is an injective $G_T$-map into $\Pi^{K^T}$ (the $\xi_v$ are $K_v$-fixed), hence an isomorphism onto the irreducible $\Pi^{K^T}$; by
\cref{p3:gf:fl:split}(a) it equals $c_{T,T'}\iota_T$ with $c_{T,T'}\in\C^\times$, and $c_{T,T''}=c_{T',T''}c_{T,T'}$. Then the maps
$c_{S,T}^{-1}\iota_T$ are compatible with the transition maps and define a $G_f$-map $\bigotimes'_v(\Pi_v,\xi_v)\to\Pi$ (an element $g$ with $g_v\in K_v$
for $v\notin T$ acts on both sides through $G_T$), injective because each $\iota_T$ is, and onto because $\Pi=\bigcup_T\Pi^{K^T}$.
(iv) $\bigotimes'_v(X_v,\xi'_v)\cong X_v\otimes\bigotimes'_{u\ne v}(X_u,\xi'_u)$ as a representation of $G_v\times G^{\{v\}}$, so
\cref{p3:gf:fl:split}(c) gives $X_v\cong\Pi_v$. The last assertion is \cref{p3:gf:fl:split} with $\mathfrak h_1=(\mathfrak g,K)$, $H_2=G_f$.
\end{proof}

\noindent \Cref{p3:gf:fl:flath} applies to $G(\Af)$ for $G=\GL_m$ over a number field, with $K_v=\GL_m(\cO_v)$ at every finite $v$
(\cref{p3:gf:fl:spherical}(a)), and to $G=\U(X)$ for a Hermitian space $X$ over a CM extension $E/E^+$, with $K_v$ the stabiliser of
$L\otimes\cO_v$ for an $\cO_E$-lattice $L\subset X$, at the places $v$ of $E^+$ unramified in $E$ at which $L\otimes\cO_v$ is self-dual (all but
finitely many): (b) at inert $v$, and (a) at split $v$ through $g\mapsto g_w$ as in the proof of \cref{p3:gf:fl:spherical}, after choosing a basis of $L\otimes\cO_v$ in which the form is $y^{\mathsf H}x$ (possible at a split place: a unimodular Hermitian matrix there is $(J_1,J_1^{\mathsf T})$ with $J_1\in\GL_n(\cO_w)$, and $x=(1,J_1^{-\mathsf T})$ gives $x^{\mathsf H}Jx=1$). The components do
not depend on the choice of the $K_v$ ((i) does not mention them).

\begin{lemma}[\AnalysisTag{REP}\enspace Parabolic induction]\label{p3:gf:fl:ind}
Let $E$ be a number field, $n=n_1+\dots+n_k$, $P=MN\subseteq\GL_n$ the block upper triangular parabolic subgroup with block diagonal Levi
subgroup $M=\prod_i\GL_{n_i}$, and, for a finite place $v$, $K_v=\GL_n(\cO_v)$ and $\delta_v$ the modulus character of $P(E_v)$. For a smooth
representation $(\sigma,V)$ of $M(E_v)$ let $I(\sigma)$ be the space of locally constant $f\colon\GL_n(E_v)\to V$ with
$f(mug)=\delta_v^{1/2}(m)\sigma(m)f(g)$ \textup{(}$m\in M(E_v)$, $u\in N(E_v)$\textup{)}, with right translation; define $I(\sigma_f)$ for a smooth
representation $\sigma_f$ of $M(\Af)$ in the same way, with $\delta=\prod_v\delta_v$. Suppose $\sigma_f=\bigotimes'_v(\sigma_v,\xi_v)$ where, for
$v$ outside a finite set, $\xi_v$ spans $\sigma_v^{M(\cO_v)}$. For such $v$ the function $f^0_v(muk)=\delta_v^{1/2}(m)\sigma_v(m)\xi_v$ ($k\in K_v$) is
well defined and spans $I(\sigma_v)^{K_v}$, and
\[
\Phi\colon\textstyle\bigotimes'_v\bigl(I(\sigma_v),f^0_v\bigr)\to I(\sigma_f),\qquad \Phi\bigl(\bigotimes_vf_v\bigr)(g)=\bigotimes_vf_v(g_v),
\]
is an isomorphism of representations of $\GL_n(\Af)$.
\end{lemma}

\begin{proof}
\emph{Iwasawa.} $\GL_n(E_v)=P(E_v)K_v$: multiplying $g$ on the right by permutation matrices and by elementary matrices with entries in
$\cO_v$ (elements of $K_v$), move an entry of least valuation of the last row to the corner, clear the rest of the last row, and induct on
the upper left block; the result is upper triangular. Also $P(E_v)\cap K_v=M(\cO_v)N(\cO_v)$ (the diagonal blocks of an integral block
triangular matrix with integral inverse are integral with integral inverses). Hence $f^0_v$ is well defined ($\delta_v$ is trivial on the
compact $M(\cO_v)$, and $M(\cO_v)$ fixes $\xi_v$), and $f\in I(\sigma_v)^{K_v}$ is determined by $f(1)\in\sigma_v^{M(\cO_v)}=\C\xi_v$.
$\Phi$ is well defined: for a given $g$, $g_v\in K_v$ and $f_v=f_v^0$ for almost all $v$, where $f_v^0(g_v)=\xi_v$; the image satisfies the
transformation law, is smooth, and $\Phi$ is equivariant. Let $T$ be a finite set of places containing those where $\xi_v$ is not defined,
$U_v\subseteq K_v$ compact open for $v\in T$, and $U=\prod_{v\in T}U_v\times K^T$. As every vector on both sides is fixed by such a $U$, it suffices
that $\Phi$ maps $(\bigotimes'_vI(\sigma_v))^U=\bigotimes_{v\in T}I(\sigma_v)^{U_v}\otimes\bigotimes_{v\notin T}f^0_v$ bijectively onto $I(\sigma_f)^U$.
\emph{Away from $T$.} By Iwasawa at each $v\notin T$, every $g\in\GL_n(\Af)$ is $g=(g_T,pk)$ with $p\in P(\Af^T)$, $k\in K^T$ (take $p_v=1$ where
$g_v\in K_v$). For $f\in I(\sigma_f)^U$ and $m\in M(\Af^T)\cap K^T$, $f(g_T,1)=f(g_T,m)=(1\otimes\sigma^T(m))f(g_T,1)$, so $f(g_T,1)\in
V_T\otimes\C\xi^T$, $\xi^T=\bigotimes_{v\notin T}\xi_v$ (the vectors of a restricted tensor product fixed by $\prod_{v\notin T}M(\cO_v)$, each $\xi_v$ spanning
the fixed line). Writing $f(g_T,1)=\varphi(g_T)\otimes\xi^T$, $f\mapsto\varphi$ is a bijection $I(\sigma_f)^U\to I(\sigma_T)^{U_T}$, $\sigma_T=\bigotimes_{v\in T}\sigma_v$,
$U_T=\prod_{v\in T}U_v$, with inverse $\varphi\mapsto\bigl((g_T,pk)\mapsto\delta(p)^{1/2}(\varphi(g_T)\otimes\sigma^T(p)\xi^T)\bigr)$, well defined because
$P(\Af^T)\cap K^T$ fixes $\xi^T$ and $\delta$ is trivial on it.
\emph{At $T$.} For one place, $P(E_v)\backslash\GL_n(E_v)/U_v$ is finite ($P(E_v)\backslash\GL_n(E_v)$ is the image of $K_v$); for a set $R_v$ of
representatives and $C_x=P(E_v)\cap xU_vx^{-1}$, $f\mapsto(f(x))_{x\in R_v}$ is a bijection $I(\sigma_v)^{U_v}\to\bigoplus_{x\in R_v}V_v^{C_x}$ (for
$p\in C_x$, $f(px)=f(x)$, and $\delta_v$ is trivial on the compact $C_x$; conversely $f(pxu)=\delta_v^{1/2}(p)\sigma_v(p)v_x$ is well defined).
The same holds for $\GL_n(E_T)=\prod_{v\in T}\GL_n(E_v)$ with $R_T=\prod_vR_v$ and $C_x=\prod_vC_{x_v}$, and
$V_T^{C_x}=\bigotimes_vV_v^{C_{x_v}}$ (the projection is $\bigotimes_ve_{C_{x_v}}$). Through these bijections, $\bigotimes_vf_v\mapsto\bigl(g_T\mapsto\bigotimes_vf_v(g_v)\bigr)$
becomes the identity of $\bigotimes_v\bigoplus_{x_v}V_v^{C_{x_v}}=\bigoplus_x\bigotimes_vV_v^{C_{x_v}}$, so it is a bijection
$\bigotimes_{v\in T}I(\sigma_v)^{U_v}\to I(\sigma_T)^{U_T}$. Composed with the inverse of the previous bijection it is $\Phi$ on $U$-invariants.
\end{proof}

\noindent If $\sigma=\pi_1\otimes\dots\otimes\pi_k$ with $\pi_i$ irreducible admissible representations of $\GL_{n_i}(\Af)$, then
\cref{p3:gf:fl:flath} gives $\sigma\cong\bigotimes'_v(\pi_{1,v}\otimes\dots\otimes\pi_{k,v})$, with $\xi_v=\bigotimes_i\xi_{i,v}$ spanning the
$M(\cO_v)$-fixed line for almost all $v$, and \cref{p3:gf:fl:ind} gives $I(\sigma)\cong\bigotimes'_v I(\pi_{1,v}\otimes\dots\otimes\pi_{k,v})$, whose factor
at $v$ is the product $\pi_{1,v}\times\dots\times\pi_{k,v}$ of Part~VII. Nothing is proved here at the archimedean places: that a
representation induced, as a space of functions on $\GL_n(\mathbb A)$, from a $(\mathfrak g,K)\times M(\Af)$-module $\sigma_\infty\otimes\sigma_f$
is the tensor product of the representation induced at the archimedean places from $\sigma_\infty$ with $I(\sigma_f)$ is not proved in \ThisDocument{};
it was needed only on the literature route of Part~VII, which is not used.

\begin{lemma}[\AnalysisTag{REP}\enspace Unitary representations of a product]\label{p3:gf:fl:unitary}
Let $G=G_1\times G_2$ be a product of locally compact groups, $(\Pi,\mathcal H)$ an irreducible unitary representation of $G$, and $(\sigma,\mathcal H_\sigma)$
an irreducible unitary representation of $G_1$ such that $T=\Hom_{G_1}(\sigma,\Pi)$ \textup{(}bounded intertwining operators\textup{)} is nonzero.
Then $T$ is a Hilbert space for the inner product given by $B^*A=\langle A,B\rangle\cdot1$, $G_2$ acts on it unitarily and irreducibly by
$A\mapsto\Pi(g_2)A$, and $x\otimes A\mapsto Ax$ extends to a unitary isomorphism $\sigma\hat\otimes T\to\Pi$ of representations of $G$. If
$\Pi\cong\sigma\hat\otimes X$ for a unitary representation $X$ of $G_2$, then $X\cong T$.
\end{lemma}

\begin{proof}
For $A,B\in T$, $B^*A$ commutes with $\sigma(G_1)$, so it is a scalar (Schur's lemma for irreducible unitary representations); this
defines $\langle A,B\rangle$, positive definite since $\|A\|^2=\|A^*A\|$. As $\Pi(g_2)$ commutes with
$\Pi(G_1)$ and is unitary, $G_2$ acts on $T$ by unitary operators; continuously, because $\|Cx\|^2=\langle C,C\rangle\|x\|^2$ for $C\in T$, so
$\|\Pi(g)A-A\|_T=\|\Pi(g)Ax-Ax\|$ for a unit vector $x$. The norm of $T$ is the operator norm ($\|A\|^2=\|A^*A\|$), and $T$ is closed among
bounded operators, so it is complete. Since $\langle Ax,By\rangle=\langle B^*Ax,y\rangle=\langle A,B\rangle\langle x,y\rangle$, the map
$x\otimes A\mapsto Ax$ preserves inner products and extends to an isometry $\sigma\hat\otimes T\to\mathcal H$ intertwining $G$; its image is closed,
$G$-stable and nonzero, hence $\mathcal H$. A closed $G_2$-stable $T'\subset T$ gives the closed $G$-stable $\sigma\hat\otimes T'$, so $T$ is irreducible.
If $\Pi\cong\sigma\hat\otimes X$, every $A\in\Hom_{G_1}(\sigma,\sigma\hat\otimes X)$ is $x\mapsto x\otimes y_A$ for a unique $y_A\in X$ (compose with the
maps $x\otimes y\mapsto\langle y,b\rangle x$, $b$ in an orthonormal basis of $X$, and use Schur's lemma), and $A\mapsto y_A$ is a unitary
$G_2$-isomorphism.
\end{proof}

\noindent In particular, for $G=G_\infty\times G_f$ and $\sigma=\pi_\lambda$ a discrete series: an irreducible unitary $\Pi$ whose
restriction to $G_\infty$ contains $\pi_\lambda$ is $\Pi\cong\pi_\lambda\hat\otimes\Pi_f$ with $\Pi_f$ irreducible unitary and unique up to
isomorphism; we write $\Pi_\infty\cong\pi_\lambda$ for this. For the other irreducible unitary representations of $G_\infty\times G_f$ that
occur in the trace formula we use the following lemma, which needs no theorem on type~I groups.

\begin{lemma}[\AnalysisTag{REP}\enspace Splitting along a compact operator]\label{p3:gf:fl:compact}
Let $G=G_1\times G_2$ be a product of locally compact groups, $(\Pi,\mathcal H)$ an irreducible unitary representation of $G$, and
$f_i\in C_c(G_i)$ such that $\Pi(f_1\otimes f_2)=\Pi(f_1)\Pi(f_2)$ is compact and nonzero. Then the restriction of $\Pi$ to $G_1$ has an
irreducible closed invariant subspace; hence $\Pi\cong\sigma\hat\otimes T$ with $\sigma$, $T$ irreducible unitary representations of $G_1$, $G_2$
\textup{(}\cref{p3:gf:fl:unitary}\textup{)}. Moreover $\sigma(f_1)$ and $T(f_2)$ are nonzero and compact, and if $\Pi(f_1\otimes f_2)$ is of trace
class, so are $\sigma(f_1)$ and $T(f_2)$, and $\tr\Pi(f_1\otimes f_2)=\tr\sigma(f_1)\,\tr T(f_2)$.
\end{lemma}

\begin{proof}
Here $\Pi(f_i)=\int_{G_i}f_i(g)\Pi(g)\,dg$; $\Pi(f_1)$ and $\Pi(f_2)$ commute. Let $\mathcal A$ be the set of bounded operators that commute
with every bounded operator commuting with $\Pi(G_1)$; it is an algebra closed under adjoints, it contains $\Pi(G_1)$, $\Pi(f_1)$ and the
spectral projections of its self-adjoint elements, and every operator commuting with $\Pi(G_1)$ commutes with $\mathcal A$. Put
$a=\Pi(f_1)^*\Pi(f_1)\in\mathcal A$ and $b=\Pi(f_2)^*\Pi(f_2)$, which commutes with $\Pi(G_1)$; then $ab=\Pi(f_1\otimes f_2)^*\Pi(f_1\otimes f_2)$
is compact, positive and nonzero. If $\mathbf 1_{[s,\infty)}(a)\mathbf 1_{[t,\infty)}(b)$ were $0$ for all $s,t>0$, the joint spectral measure of the
commuting operators $a,b$ would vanish on $(0,\infty)^2$ and $ab$ would be $0$; so there are $s,t>0$ with $P=P_aP_b\ne0$, where
$P_a=\mathbf 1_{[s,\infty)}(a)\in\mathcal A$ and $P_b=\mathbf 1_{[t,\infty)}(b)$ commutes with $\mathcal A$. The operator $ab$ preserves $P\mathcal H$ and is
$\ge st$ there; being compact, it is invertible on $P\mathcal H$ only if $P\mathcal H$ is finite dimensional. For $x\in\mathcal A$, $P_axP_a$ commutes
with $P_b$ and so preserves $P\mathcal H$; the restrictions to $P\mathcal H$ form an algebra $\mathcal A_0$ containing the identity. Let
$D\subseteq P\mathcal H$ be a nonzero $\mathcal A_0$-stable subspace of least dimension, $0\ne\xi\in D$, and $\mathcal H_\xi$ the closure of
$\mathcal A\xi$, a closed subspace stable under $\Pi(G_1)$. As $\xi=P\xi$, $P_ax\xi=P_axP_a\xi\in\mathcal A_0\xi=D$ for $x\in\mathcal A$, so
$P_a\mathcal H_\xi=D$. Let $S$ be a bounded operator on $\mathcal H_\xi$ commuting with $\Pi(G_1)$. Then $S\circ Q$, $Q$ the orthogonal projection onto
$\mathcal H_\xi$, commutes with $\Pi(G_1)$, hence with $\mathcal A$; so $S$ preserves $P_a\mathcal H_\xi=D$ and commutes there with $\mathcal A_0$. Every
eigenspace of $S|_D$ is $\mathcal A_0$-stable, hence equal to $D$ by minimality; so $S\xi=c\xi$, $S=c$ on $\mathcal A\xi$ and on $\mathcal H_\xi$.
Applied to orthogonal projections onto closed invariant subspaces, this shows that $\mathcal H_\xi$ is irreducible, and \cref{p3:gf:fl:unitary}
applies with $\sigma=\Pi|_{\mathcal H_\xi}$. Under $\Pi\cong\sigma\hat\otimes T$, $\Pi(f_1\otimes f_2)$ becomes $\sigma(f_1)\otimes T(f_2)\ne0$. For unit
vectors $\eta,\eta'$ with $c=\langle T(f_2)\eta,\eta'\rangle\ne0$, the isometry $J\colon x\mapsto x\otimes\eta$ and $J'\colon x\mapsto x\otimes\eta'$ give
$J'^*(\sigma(f_1)\otimes T(f_2))J=c\,\sigma(f_1)$; so $\sigma(f_1)$ is compact, of trace class if $\Pi(f_1\otimes f_2)$ is, and likewise $T(f_2)$; and
the trace of a tensor product of trace class operators is the product of the traces (orthonormal bases of product form).
\end{proof}
\section{The multiplicity transfer between signatures}\label{p3:sec:transfer}

\emph{What is proved.} The spaces $Y_0,W_1,\dots,W_m$ have rank $r$, the same finite adelic group $G_f$, the same principal level
$\Kpr$, the same finite group $\GG$ and the same Harish-Chandra parameter $\varsigma$; they differ only in their signatures at the real
places. We show that every element of the Hecke algebra away from $M$ has the same trace on the good forms $e_0\cA_\varsigma(V)$ for all
these $V$; equivalently, the good forms on $Y_0$ and on each $W_j$ are isomorphic modules over that Hecke algebra
(\cref{p3:thm:transfer}). Consequences: equal multiplicities of every Hecke eigencharacter, $D=\dim e_0\cA_\varsigma(W_j)$, and equal
characteristic polynomials and determinants of Hecke operators and of convergent series of them, such as the Rallis operator
(\cref{p3:cor:transferdim,p3:cor:transferdet}).

\emph{Why it is needed.} Part~V (Theorem~B, amplification) needs $D=\dim e_0\cA_\varsigma(W_m)$: on the definite $W_m$ forms of type
$e_\varsigma$ are algebraic forms (\cref{p3:lem:defalg}) and a class count bounds the dimension by $\#\GG\cdot\deg\cdot\mathrm{mass}_r$.
Part~VI (Theorem~C, cost control) computes the determinant of a series of Hecke-coset operators on the good forms of $W_j$ and transports
it to $V$. Parts~V and VI use only \cref{p3:cor:transferdim,p3:cor:transferdet} and do not re-prove them.

\emph{What it depends on.} \Cref{p3:sec:spaces,p3:sec:forms}; the discrete-series facts \cref{p3:prop:dsfacts} and the cuspidality
statement \cref{p3:prop:typeiscusp}; Green's cuspidal characters of $\GL_r(\mathbb F_q)$ (\cref{p3:gf:green:main}); the comparison of simple trace formulas for
inner forms of unitary groups of Harris--Labesse; for the archimedean bridge, the expansion of irreducible unitary representations in basic
representations (\cref{p3:gf:gen}) and, under the large gap, the rigidity statement (DS2) through \cref{p3:gf:in2}; no classification of unitary
representations is used.

\emph{Idea.} The test function at the finite places is the Hecke operator times the label idempotent $e_c$. At a chosen place $w$ where the
label $c_w$ is primitive, $e_{c_w}$ is (up to normalisation) a finite sum of truncated coefficients of a depth-zero supercuspidal
representation of $\GL_r(E_w)$. At the real places we take pseudo-coefficients of the discrete series $\pi_\varsigma$. Harris--Labesse's
Proposition~1.10.6 then compares the traces on the discrete spectra of $\U(V)$ and $\U(V')$. The bridge back to forms of type $e_\varsigma$
consists of two archimedean facts: the type kernel $e_\varsigma$ sees exactly the line $\C v_\Lambda$ of $\pi_\varsigma$, and, because $\varsigma$ has the large gap for the signs of every
$V$ (\cref{p3:lem:gapcheck,p3:gf:in2}), the pseudo-coefficient sees no unitary representation
other than $\pi_\varsigma$. A sign $\prod_\tau(-1)^{q(G_\tau)-q(G'_\tau)}$ appears in the matching of pseudo-coefficients between inner forms; it is $1$
automatically (\cref{p3:lem:assoc}: the existence of the spaces forces $qf$ to be even, by Hilbert reciprocity), so the parity
hypothesis on $f$ used in the formalisation is redundant. The formalisation (in its readable edition) proves the same theorem without citing Harris--Labesse, by its own simple trace formula
with $e_\varsigma$ at the real places; \cref{p3:subsec:leanroute} describes that route, which \ThisDocument{} does not use and does not prove, and
shows where the parity of $f$ enters there.

\subsection{Hecke algebras and the statements}

\begin{definition}[Hecke algebra away from $M$]\label{p3:def:heckeM}
Let $n\ge1$. In $G_f=\U(1_n)(\Af)$ let $G^M_n=\{g\in G_f:\ g_v=1$ at every place $v$ of $E^+$ below a chosen place$\}$ and
$K^M_n=K_0\cap G^M_n=\prod_{v\nmid M}K_{0,v}$. The \emph{Hecke algebra away from $M$} is $\mathbf T^M_n=C_c(K^M_n\backslash G^M_n/K^M_n)$
under convolution (Haar measure with $\vol(K^M_n)=1$). It acts on every space of functions on $G=G_\infty\times G_f$ that are right
invariant under $\Kpr$ (in rank $n$), for every rank-$n$ space $V$ at once, by $(tF)(x)=\int_{G^M_n}t(g)F(xg)\,dg$; for $g\in G^M_n$ the
characteristic function of $K^M_ngK^M_n=\bigsqcup_ig_iK^M_n$ acts by $F\mapsto\sum_iF(\,\cdot\,g_i)$. For a split place $w$ of $E$, neither
chosen nor conjugate to a chosen place, and $0\le i\le n$, $T_{w,i}\in\mathbf T^M_n$ is the double coset of $\diag(\varpi_w1_i,1_{n-i})$
in $\GL_n(E_w)\cong\U(1_n)(E^+_v)$. We write $\mathbf T=\mathbf T^M_r$.
\end{definition}

$\mathbf T^M_n$ contains the places of $E^+$ that are inert in $E$ and the places of any auxiliary modulus (twisting places), as long as they
do not lie below a chosen place. Since $K_{0,v}$ is hyperspecial at every $v$ (unimodular lattice, $E/E^+$ unramified), $\mathbf T^M_n$ is
commutative (\cref{p3:gf:fl:spherical}; Gelfand's trick), and $t^*(g)=\overline{t(g^{-1})}$ is the adjoint for the Petersson product. Elements of $G^M_n$ commute with the
components of $\Kpr$ at the chosen places, so $\mathbf T^M_n$ preserves $\cA_\varsigma(V)=\cA_\varsigma(V,\Kpr)$ and, in rank $r$, commutes
with $\GG$; it therefore preserves each $e_c\cA_\varsigma(V)$ and $e_0\cA_\varsigma(V)$. (The formalisation's Hecke algebra consists of the
elements of the group algebra $\C[G^M_r]$ that preserve $\Kpr$-invariants in every representation; on $\Kpr$-invariant vectors such an element
acts as its average over $K^M_r$ on both sides, an element of $\mathbf T$, and every element of $\mathbf T$ arises. So the two algebras
act by the same operators.)

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace The gap on all spaces]\label{p3:lem:transfergap}
For $V\in\{Y_0,W_1,\dots,W_m\}$ and every $\tau$, the entries of $\varsigma_\tau$ are distinct integers, and entries attached to frame vectors
of opposite signs (\cref{p3:rem:signsbyindex}) differ by at least $\Delta=2r^8$. For $r\ge9$ (admissibility makes $r$ large, Part~II)
$\Delta\ge500r^3+10r^5$, the large gap of \cref{p3:prop:dsfacts}.
\end{lemma}

\begin{proof}
For $Y_0$ the large entries $-(\kappa+l\Delta)$ alternate in sign and are $\Delta$ apart, and a small entry ($|\cdot|\le\frac k2-1$, positive
side) and a negative-side entry ($\le-(\kappa+2\Delta)$, $\kappa\ge0$) differ by more than $\Delta$. For $W_j$ the positive side carries the
small entries and $-(\kappa+l\Delta)$, $l\le j$, the negative side $-(\kappa+l\Delta)$, $l\ge j+1$; the closest pair of opposite signs is
$\Delta$ apart. Finally $2\cdot9^8=86{,}093{,}442\ge500\cdot9^3+10\cdot9^5=954{,}990$, and the inequality persists for larger $r$; it fails for
$r=3$.
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace Multiplicity transfer]\label{p3:thm:transfer}
Let $V,V'\in\{Y_0,W_1,\dots,W_m\}$.
\begin{enumerate}[label=(\alph*)]
\item For every good family $c=(c_w)$ (\cref{p3:def:e0}), $e_c=\bigotimes_we_{c_w}\in\C[\GG]$, and every $t\in\mathbf T$,
 \[\tr\bigl(t\,e_c\mid\cA_\varsigma(V)\bigr)=\tr\bigl(t\,e_c\mid\cA_\varsigma(V')\bigr).\]
\item $\tr(t\mid e_0\cA_\varsigma(V))=\tr(t\mid e_0\cA_\varsigma(V'))$ for every $t\in\mathbf T$.
\item $e_c\cA_\varsigma(V)\cong e_c\cA_\varsigma(V')$ as $\mathbf T$-modules for every good $c$; hence $e_0\cA_\varsigma(V)\cong
 e_0\cA_\varsigma(V')$ as $\mathbf T$-modules.
\end{enumerate}
The same holds for any two rank-$r$ spaces in the sense of \cref{p3:def:space} (unimodular at all finite places) whose signs have, at every
$\tau$, the property of \cref{p3:lem:transfergap}.
\end{theorem}

\begin{proof}[Proof of (b), (c) from (a)]
$e_0=\sum_ce_c$ is a sum of orthogonal central idempotents commuting with $\mathbf T$, so $\tr(t\mid e_0\cA)=\sum_c\tr(te_c\mid\cA)$ and
$\tr(te_c\mid\cA)=\tr(t\mid e_c\cA)$. The spaces are finite dimensional (\cref{p3:prop:typeiscusp}) and $\mathbf T$ acts on them by a
$*$-representation, so the modules are semisimple; two finite-dimensional semisimple modules over a $\C$-algebra with the same trace for
every element are isomorphic (linear independence of the characters of non-isomorphic simple modules).
\end{proof}

\begin{corollary}[\NumberTag{AUT}\enspace Multiplicities and dimension]\label{p3:cor:transferdim}
For $V,V'$ as in \cref{p3:thm:transfer} and every character $\lambda\colon\mathbf T\to\C$, the $\lambda$-eigenspaces
$\{y:ty=\lambda(t)y\ \forall t\}$ in $e_0\cA_\varsigma(V)$ and in $e_0\cA_\varsigma(V')$ have the same dimension, and each space is the
direct sum of its eigenspaces. In particular $\dim e_0\cA_\varsigma(W_j)=D$ for $1\le j\le m$ (Part~V uses $j=m$), and the same holds for the
eigensystems of the $T_{w,i}$ alone.
\end{corollary}

\begin{proof}
$\mathbf T$ is commutative and acts by normal operators, so its simple modules in our semisimple modules are one-dimensional, given by
characters $\lambda$; isomorphic modules have equal multiplicities. Taking $t=1$ in (b) with $V=Y_0$, $V'=W_j$ we get
$D=\dim e_0\cA_\varsigma(W_j)$ (\cref{p3:def:V}).
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\NumberTag{LIN}\enspace Determinants; series of Hecke operators]\label{p3:cor:transferdet}
Let $V,V'$ be as in \cref{p3:thm:transfer}.
\begin{enumerate}[label=(\alph*)]
\item Every $t\in\mathbf T$ has the same characteristic polynomial, hence the same determinant, on $e_0\cA_\varsigma(V)$ and on
 $e_0\cA_\varsigma(V')$.
\item Let $(\gamma_i)_{i\in I}$ be a countable family in $G^M_r$, $(a_i)$ complex numbers and $a,a'\in\C$. Suppose that for all $z,y$ of
 level $\Kpr$ the series $\sum_ia\,a_i\langle z,\gamma_iy\rangle$ converges unconditionally to $B(z,y)$ on $V$, and
 $\sum_ia'a_i\langle z,\gamma_iy\rangle$ to $B'(z,y)$ on $V'$ ($\gamma y$ = right translation). Then there is one $t\in\mathbf T$ with
 $B(z,y)=a\langle z,ty\rangle$ on $V$ and $B'(z,y)=a'\langle z,ty\rangle$ on $V'$. In particular the operators $R_V,R_{V'}$ defined by
 $\langle z,R_Vy\rangle=\sum_ia_i\langle z,\gamma_iy\rangle$ (e.g.\ the Rallis operator of Part~VI) preserve the good forms and have the same
 characteristic polynomial and determinant on $e_0\cA_\varsigma(V)$ and $e_0\cA_\varsigma(V')$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) is immediate from (c) of the theorem. (b) For $\gamma\in G^M_r$ let $t_\gamma=\mathbf 1_{K^M\gamma K^M}/[K^M:K^M\cap\gamma K^M\gamma^{-1}]$.
For $z,y$ of level $\Kpr$, $\langle z,t_\gamma y\rangle=\langle z,\gamma y\rangle$, since each term $\langle z,k\gamma y\rangle=\langle
k^{-1}z,\gamma y\rangle$, $k\in K^M$, equals $\langle z,\gamma y\rangle$. The image $N$ of $\mathbf T$ in $\End\cA_\varsigma(V)\times
\End\cA_\varsigma(V')$ is finite dimensional, so its image under $(S,S')\mapsto(a\langle\cdot,S\cdot\rangle,a'\langle\cdot,S'\cdot\rangle)$
is a closed subspace of pairs of sesquilinear forms; it contains all partial sums of the two series (term $i$ comes from $a_it_{\gamma_i}$),
hence the limit $(B,B')$. Then apply (a).
\end{proof}

For Part~VI: there $\gamma_i$ are coset representatives and $a_i$ vacuum coefficients of the Siegel--Weil/Rallis series; they are the
same for all rank-$r$ spaces, as (b) requires. The definition of $\mathbf T^M_n$ is made in every rank because Part~VI also uses it on its
definite spaces $\mathcal V_j$ of rank $r+t$ (where it is only a definition; \cref{p3:thm:transfer} is a rank-$r$ statement).

\subsection{Proof of \texorpdfstring{\cref{p3:thm:transfer}}{the theorem}(a) by comparison of simple trace formulas}\label{p3:subsec:transferproof}

Fix $V$, $V'$, $t$ and a good family $c$; $n=r$, $K=\Kpr$, $G=\U(V)$, $G'=\U(V')$ as groups over $E^+$. Both are inner forms of the
quasi-split unitary group $\U^*_n$ attached to $E/E^+$; at every finite place of $E^+$ both are \emph{equal} to $\U(1_n)$ (a unimodular
Hermitian lattice exists, and $E/E^+$ is unramified, so the local spaces are isometric), and at $\tau$ they are $\U(p,q)$ and $\U(p',q')$,
the same $p,q$ (resp.\ $p',q'$) at every $\tau$. At the finite places the measure is that of \cref{p3:def:measures}(b) on both
sides. At the real places the identity to be proved does not depend on the Haar measure (\cref{p3:gf:stab:rem:measures}); in this subsection we
use on $\U(p,q)$, $\U(p',q')$ and $\U^*_n(\R)$ Haar measures defined by one invariant form transported by the inner twists, as the transfer
requires, and normalise the pseudo-coefficients below with respect to them.

\subsubsection*{The finite test function}

Let $\tilde e_c\in C_c^\infty(G_f)$ be the function $k\mapsto\vol(K)^{-1}e_c(\bar k)$ on $K_0$ (where $\bar k\in\GG$ is the reduction and
$e_c(s)$ the coefficient of $s$ in $e_c$), extended by $0$. Then $R(\phi)F=\int_{G_f}\phi(g)F(\cdot\,g)dg$ with $\phi=t*\tilde e_c$ acts on
$\cA_\varsigma(V)$ as $te_c$, and on $\cA_\varsigma(V')$ likewise. Writing $t$ as a combination of double cosets, $\phi$ is a finite linear
combination of decomposable functions $\phi^{(j)}=\bigotimes_v\phi_v^{(j)}$ whose component at each chosen place $w$ is
$\phi_w=\vol(K_w(1))^{-1}\,\frac{\Xi_{c_w}(1)}{\#\GL_r(\mathbb F_w)}\,\overline{\Xi_{c_w}(\bar k)}\,\mathbf 1_{\GL_r(\cO_w)}(k)$,
independent of $j$ ($K_w(1)$ the principal congruence subgroup). Fix a chosen place $w$ with $c_w$ primitive, and $v_1$ the place of
$E^+$ below it; $v_1$ is split and $G_{v_1}=G'_{v_1}\cong\GL_r(E_w)$.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Condition (a.1) at $v_1$]\label{p3:lem:truncated}
There is an irreducible depth-zero supercuspidal representation $\pi_c$ of $\GL_r(E_w)$ such that $\phi_w$ is a finite linear combination of
normalised diagonal truncated coefficients of $\pi_c$ in the sense of \cite[\S1.9, p.~667]{HarrisLabesse2004}, with truncating function
$\tau=\mathbf 1_{\cO_w^\times}\circ\det$.
\end{lemma}

\begin{proof}
Since $c_w$ is irreducible of degree $r$ with $c_w(0)\ne0$, $\Xi_{c_w}$ is the character of an irreducible cuspidal representation $\sigma$
of $\GL_r(\mathbb F_w)$ (\cref{p3:gf:green:main}(a),(c), from \cite[Theorems~12, 13, p.~439]{Green1955}; Deligne and Lusztig construct such representations differently, as
$(-1)^{r-1}R_T^\theta$ for the maximal torus $T$ of $\GL_r$ with $T(\mathbb F_w)$ the multiplicative group of the extension of degree $r$
of $\mathbb F_w$ and a character $\theta$ of it in general position: this is irreducible by \cite[Def.~5.15(ii), p.~132, and Prop.~7.4,
p.~141]{DeligneLusztig1976} and cuspidal by \cite[Cor.~5.18, p.~132, and Thm.~8.3, p.~147]{DeligneLusztig1976} ($T$ lies in no proper
$F$-stable parabolic subgroup, as $T(\mathbb F_w)$ stabilises no proper nonzero $\mathbb F_w$-subspace of $\mathbb F_w^r$ while the flag of
such a subgroup consists of $\mathbb F_w$-rational subspaces; the $\mathbb F_w$-ranks of $\GL_r$ and $T$ are $r$ and $1$); that $\sigma$ is
one of these is not stated there and is not used). Extend $\sigma$ (inflated to $\GL_r(\cO_w)$) to $\Lambda$ on
$Z\GL_r(\cO_w)$, $Z=E_w^\times$, by any value at $\varpi_w$; then $\pi=\operatorname{c-Ind}_{Z\GL_r(\cO_w)}^{\GL_r(E_w)}\Lambda$ is
admissible, irreducible and supercuspidal by \cite[Th\'eor\`eme~4.2, p.~205; proof, steps (b), (c), pp.~205--206]{Carayol1984}:
his $Z_1K_1$ is $Z\GL_r(\cO_w)$ (2.4, p.~197), and $\Lambda$ is ``tr\`es cuspidale de type~1'' (4.1, Compl\'ement \`a la d\'efinition, p.~204:
trivial on $K_w(1)=1+\varpi_wM_r(\cO_w)$ and cuspidal on $\GL_r(\cO_w)/K_w(1)=\GL_r(\mathbb F_w)$). Carayol's \emph{admissible} and \emph{cuspidale}
rest, in his proof, on Jacquet's theorem that an irreducible smooth representation is admissible (quoted in \cite[p.~194]{Carayol1984} from
Jacquet's note in C.~R. Acad. Sci. Paris, s\'erie~A, 280 (1975), 1271--1272, not opened; an import into a proof Carayol gives) and on 1.3 (p.~194): a
coefficient of $\Lambda$ extended by $0$ is a coefficient of $\pi$. Every coefficient of $\pi$ is then compactly supported modulo $Z$, as
Harris--Labesse's supercuspidality requires: $\pi$ and its contragredient, the compact induction of $\check\Lambda$ (1.6, p.~195), are irreducible,
so every vector of either is a finite sum of translates of one fixed vector, and every coefficient is a finite sum of two-sided translates of
a coefficient of 1.3, which is supported on $Z\GL_r(\cO_w)$. And $\pi$ has depth zero, i.e.\ a nonzero vector fixed by $K_w(1)$: the function
supported on $Z\GL_r(\cO_w)$ with value $\Lambda(h)u$ at $h$ ($u\ne0$) is such a vector, as $K_w(1)\subset Z\GL_r(\cO_w)$ and $\Lambda$ is trivial
on $K_w(1)$. (The same conclusions follow from \cite[Prop.~6.6, pp.~114--115]{MoyPrasad1996}, given the Bruhat--Tits description of $\GL_r(\cO_w)$
as a maximal parahoric subgroup; its proof also rests on an irreducibility criterion quoted there.) Take $\pi_c=\check\pi$, and $u_1,\dots,
u_d$ an orthonormal basis of the $\check\sigma$-subspace (functions supported on $Z\GL_r(\cO_w)$). The coefficient $\langle\pi_c(g)u_j,u_j\rangle$
is supported on $Z\GL_r(\cO_w)$, and multiplying by $\tau(g)=\mathbf 1_{\cO_w^\times}(\det g)$ cuts it to $\GL_r(\cO_w)$ (if $\det(zk)$ is a
unit, so is $z$). Summing over $j$ gives $\mathbf 1_{\GL_r(\cO_w)}(k)\,\tr\check\sigma(\bar k)=\mathbf 1_{\GL_r(\cO_w)}(k)\overline{\Xi_{c_w}(\bar k)}$,
a constant multiple of $\phi_w$. Finally $\tau$ is compactly supported on $\GL_r(E_w)/\SL_r(E_w)\cong E_w^\times$.
\end{proof}

At the split place $v_1$ the Jacquet--Langlands transfer is the identity, so $\mathrm{JL}(\pi_c)=\pi_c$ is supercuspidal, as Harris--Labesse
require. Only the irreducibility of $c_w$ was used; primitivity is needed in Parts~V--VII.

\begin{lemma}[\NumberTag{AUT}\enspace Strong cuspidality of the test function at $v_1$]\label{p3:gf:hl191}
Let $F$ be a non-archimedean local field with ring of integers $\cO$, uniformiser $\varpi$ and residue field $\mathbb F$; $r\ge1$; $G=\GL_r(F)$,
$K=\GL_r(\cO)$, $K_1=1+\varpi M_r(\cO)$, $\bar G=\GL_r(\mathbb F)=K/K_1$, $k\mapsto\bar k$ the reduction. Let $\varsigma$ be an irreducible representation of
$\bar G$ on a finite-dimensional complex space $V_\varsigma$ such that $V_\varsigma^{\bar U}=0$ for the unipotent radical $\bar U$ of every proper
parabolic subgroup of $\bar G$, let $a(\bar g)=\lambda(\varsigma(\bar g)x_0)$ \textup{(}$x_0\in V_\varsigma$, $\lambda\in V_\varsigma^*$\textup{)} be a matrix
coefficient of $\varsigma$, and let $f(g)=\mathbf 1_K(g)\,a(\bar g)$. Fix Haar measures on $G$ and on the centralisers, and let
$O_\delta(\phi)=\int_{I_\delta\backslash G}\phi(x^{-1}\delta x)\,d\dot x$ for $\delta$ semisimple with centraliser $I_\delta$ \textup{(}quotient measure\textup{)}.
\begin{enumerate}[label=(\alph*)]
\item For every semisimple $\delta\in G$, $O_\delta(|f|)<\infty$; and $O_\delta(f)=0$ if $\delta$ is not elliptic \textup{(}regular or singular\textup{)}.
\item Let $P=MN$ be a proper parabolic subgroup of $G$, $\rho$ a smooth representation of $M$ \textup{(}unitary or not\textup{)}, $I_P(\rho)$ its normalised
 parabolic induction, and $\pi'$ an irreducible subquotient of $I_P(\rho)$. Then $\pi'(f)=\int_Gf(g)\pi'(g)\,dg=0$; in particular $\tr\pi'(f)=0$.
\end{enumerate}
So $f$ is strongly cuspidal in the sense of \cite[D\'ef.~3.8.1, p.~92]{Labesse1999} \textup{(}orbital integrals, which Labesse defines for semisimple elements
\cite[\S2.7, p.~67]{Labesse1999}, vanish at the non-elliptic ones, and the trace vanishes on every component of a representation induced from a unitary
representation of a proper parabolic subgroup\textup{)} and in the sense of \cite[\S1.9, p.~667]{HarrisLabesse2004}. Each truncated coefficient of
$\pi_c$ used in the proof of \cref{p3:prop:HLcomp} is such an $f$, with $F=E_w$.
\end{lemma}

\emph{Idea of the proof.} This is the Selberg principle, which for a function of depth zero becomes a statement about the finite group $\bar G$.
(a) A non-elliptic semisimple $\delta$ is conjugate into a proper block-diagonal Levi subgroup $M$ with its centraliser inside $M$; writing $x=mnk$
and integrating over the unipotent radical $N$ first, the orbital integral becomes an integral of the ``constant term'' $\int_Nf(k^{-1}ynk)\,dn$,
which for our $f$ is a multiple of $\sum_{\bar u\in\bar U}a(\bar h\bar u\bar h')=0$. (b) The operator $\pi'(f)$ acts through the $K_1$-invariants of $\pi'$,
which as a $\bar G$-representation is a subquotient of a parabolically induced representation of $\bar G$, and these contain no constituent paired
non-trivially with the coefficient $a$ of the cuspidal $\varsigma$.

\begin{proof}
For $r=1$ every element is elliptic and there is no proper parabolic subgroup; let $r\ge2$. Two standard facts on measures are used: $G$ and
the centralisers $I_\delta$ (products of groups $\GL_{m}(L)$, $L/F$ finite) are unimodular, and the quotient measure $d\dot x$ on $I\backslash G$ ($I$ a
closed unimodular subgroup) is characterised by the unfolding identity $\int_Gh\,dg=\int_{I\backslash G}\int_Ih(ix)\,di\,d\dot x$ for Borel $h\ge0$, every
Borel left $I$-invariant $\tilde F\ge0$ being of the form $\int_Ih(i\,\cdot)\,di$ with $h=\lambda\tilde F$, $\lambda$ a cutoff (a Borel $\lambda\ge0$ with
$\int_I\lambda(ix)\,di=1$ for all $x$). Both are proved, in this generality, in Part~VI, Lemma (Quotient measures and integration in stages), \xref{p6:gf:quot:main}
(a), (b) (Part~VI). All functions below are Borel, and Tonelli's theorem is used without comment for non-negative functions.

\emph{(0) A parabolic subgroup and its integration formula.} Let $r=r_1+r_2$ with $r_1,r_2\ge1$, $M=\GL_{r_1}(F)\times\GL_{r_2}(F)$ block diagonal,
$\mathsf X=M_{r_1\times r_2}(F)$ with an additive Haar measure $dX$, $n(X)=\begin{psmallmatrix}1&X\\0&1\end{psmallmatrix}$, $N=n(\mathsf X)$ and $P=MN$, the
block upper triangular group.

(I1) \emph{For $y\in M$ and $X\in\mathsf X$: $yn(X)\in K$ if and only if $y\in M(\cO):=M\cap K$ and $X\in M_{r_1\times r_2}(\cO)$.} Indeed
$yn(X)=\begin{psmallmatrix}y_1&y_1X\\0&y_2\end{psmallmatrix}$; if it lies in $K$, the blocks $y_1,y_2$ are integral with
$\det y_1\det y_2\in\cO^\times$, so $\det y_i\in\cO^\times$, $y_i\in\GL_{r_i}(\cO)$, and $X=y_1^{-1}(y_1X)$ is integral. The converse is clear.

(I2) \emph{$G=BK$, $B$ the upper triangular Borel subgroup; hence $G=PK$ for every parabolic $P\supseteq B$.} Given $g$, right multiplication by a
permutation matrix brings an entry of maximal absolute value of the last row to the last column; subtracting $\cO$-multiples of the last column from
the others (right multiplication by an element of $K$) makes the last row $(0,\dots,0,g_{rr})$; induction on $r$ applied to the upper left block, by
elements of $\GL_{r-1}(\cO)\times1$, finishes.

(I3) \emph{There is $c>0$ with $\int_Gh\,dg=c\int_K\int_M\int_{\mathsf X}h(mn(X)k)\,dX\,dm\,dk$ for Borel $h\ge0$} ($dk$ of total mass $1$). The
image $d_\ell p$ of $dm\,dX$ under $(m,X)\mapsto mn(X)$ is a left Haar measure on $P$: left translation by $m_0\in M$ is $(m,X)\mapsto(m_0m,X)$, and by
$n(X_0)$ it is $(m,X)\mapsto(m,X+m_1^{-1}X_0m_2)$ (as $n(X_0)m=m\,n(m_1^{-1}X_0m_2)$), a translation of $\mathsf X$. The group $\mathcal H=P\times K$ acts on
$G$ by $(p,k)\cdot g=pgk^{-1}$, transitively by (I2), with $\beta(p,k)=pk^{-1}$ continuous and proper ($\beta^{-1}$ of a compact $C$ lies in
$(CK\cap P)\times K$). $\beta$ is open: for open $U\ni p_0$ in $P$ and $V\ni k_0$ in $K$ choose $j$ with $K_jk_0\subset V$, $K_j=1+\varpi^jM_r(\cO)$, a normal
subgroup of $K$; then $\beta(U\times V)\supset p_0(K_jk_0)^{-1}=p_0k_0^{-1}K_j$, a neighbourhood of $p_0k_0^{-1}$. So $\beta$ identifies $G$ with
$\mathcal H/C_0$, $C_0=\{(c,c):c\in P\cap K\}$ compact. Let $\mu$ be an $\mathcal H$-invariant positive Radon functional on $C_c(G)$. For $\psi\in
C_c(\mathcal H)$ the function $\psi^\flat(\beta(\eta))=\int_{C_0}\psi(\eta c)\,dc$ ($dc$ of mass $1$) is well defined and continuous with compact support on
$G$, and $\psi\mapsto\mu(\psi^\flat)$ is a left invariant positive functional on $C_c(\mathcal H)$, hence a multiple of the left Haar measure of $\mathcal H$
\cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}; for $\varphi\in C_c(G)$, $\varphi\circ\beta\in C_c(\mathcal H)$ and $(\varphi\circ\beta)^\flat=\varphi$, so $\mu(\varphi)$ is a
fixed multiple of $\int_{\mathcal H}\varphi\circ\beta$. The Haar measure of the unimodular $G$ is $\mathcal H$-invariant, so $\int_G\varphi\,dg=c\int_K\int_P\varphi(pk^{-1})\,d_\ell p\,dk
=c\int_K\int_P\varphi(pk)\,d_\ell p\,dk$. Both sides are integrals against Radon measures on the second-countable space $G$ (the right side is the image
of a Radon measure under the proper map $(m,X,k)\mapsto mn(X)k$), equal on $C_c(G)$, hence equal on Borel $h\ge0$.

\emph{(1) Reduction of a non-elliptic $\delta$.} Let $\delta$ be semisimple. Its minimal polynomial is a product $p_1\cdots p_s$ of distinct monic
irreducibles, $F[\delta]\cong\prod_iF[t]/(p_i)$, $F^r=\bigoplus_i\ker p_i(\delta)$, and $I_\delta=\prod_i\GL_{F[t]/(p_i)}(\ker p_i(\delta))$. The centre of $I_\delta$
is $\prod_i\operatorname{Res}_{L_i/F}\mathbf G_m$ ($L_i=F[t]/(p_i)$), whose maximal split subtorus is $\mathbf G_m^s$; so $\delta$ is elliptic (in the sense
used in Part~III, which is Labesse's: $I_\delta$ contains a maximal torus of $G$ whose intersection with $\SL_r$ is anisotropic, \cite[D\'ef.~1.6.4, 1.9.1, 2.4.6]{Labesse1999}) if and only if $s=1$. Let $s\ge2$, $V_1=\ker p_1(\delta)$, $V_2=\bigoplus_{i\ge2}\ker p_i(\delta)$, $r_i=\dim V_i\ge1$. Replacing
$\delta$ by $g^{-1}\delta g$, where $g$ carries the standard decomposition $F^{r_1}\oplus F^{r_2}$ to $V_1\oplus V_2$ (and the measure on $I_\delta$ by its
transport, which changes neither finiteness nor vanishing: $x\mapsto gx$), we may assume $\delta=\diag(\delta_1,\delta_2)\in M$; the characteristic polynomials
$\chi_1$ of $\delta_1$ (a power of $p_1$) and $\chi_2$ of $\delta_2$ (a product of powers of the $p_i$, $i\ge2$) are coprime, and $I:=I_\delta\subset M$, since
an element commuting with $\delta$ preserves $\ker p_i(\delta)$.

For $y=\diag(y_1,y_2)\in M$ with $\chi_{y_i}=\chi_i$ put $\varphi_y(X)=X-y_1^{-1}Xy_2$ on $\mathsf X$. Then
\begin{equation}\label{p3:gf:hl191:conj}
n(X)^{-1}\,y\,n(X)=\begin{psmallmatrix}y_1&y_1X-Xy_2\\0&y_2\end{psmallmatrix}=y\,n(\varphi_y(X)),
\end{equation}
and $\varphi_y$ is bijective: if $y_1X=Xy_2$ then $q(y_1)X=Xq(y_2)$ for every polynomial $q$, so $0=\chi_1(y_1)X=X\chi_1(y_2)$ (Cayley--Hamilton), and
$\chi_1(y_2)$ is invertible (if $u\chi_1+v\chi_2=1$, then $u(y_2)\chi_1(y_2)=1$); so $X=0$. As $X\mapsto\varphi_y(X)$ is a linear automorphism of $\mathsf X$,
$d(\varphi_yX)=c_y\,dX$ with $c_y>0$ \cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}. For $y=m^{-1}\delta m$, $m=(m_1,m_2)\in M$, one has
$\varphi_y=\gamma_m^{-1}\varphi_\delta\gamma_m$ with $\gamma_m(X)=m_1Xm_2^{-1}$, so $c_y=c_\delta$.

\emph{(2) The descent identity.} For Borel $\tilde F\ge0$ on $G$, left $I$-invariant,
\begin{equation}\label{p3:gf:hl191:descent}
\int_{I\backslash G}\tilde F\,d\dot x=c\int_K\int_{I\backslash M}\int_{\mathsf X}\tilde F(mn(X)k)\,dX\,d\dot m\,dk ,
\end{equation}
with the quotient measure $d\dot m$ of $dm$ by $di$ on $I\backslash M$. Indeed, with a cutoff $\lambda$ for $I\subset G$, by unfolding in $G$, (I3), unfolding in
$M$ (applied to $m\mapsto\int_{\mathsf X}(\lambda\tilde F)(mn(X)k)\,dX$) and Tonelli,
$\int_{I\backslash G}\tilde F=\int_G\lambda\tilde F=c\int_K\int_{I\backslash M}\int_{\mathsf X}\int_I\lambda(imn(X)k)\tilde F(imn(X)k)\,di\,dX\,d\dot m\,dk$, and the inner integral is
$\tilde F(mn(X)k)$.

\emph{(3) The constant term.} Let $m\in M$, $y=m^{-1}\delta m$, $k\in K$, and $\phi\in\{f,|f|\}$. By \eqref{p3:gf:hl191:conj}, $x=mn(X)k$ gives
$x^{-1}\delta x=k^{-1}y\,n(\varphi_y(X))\,k$, so
\[
\int_{\mathsf X}\phi(x^{-1}\delta x)\,dX=c_\delta^{-1}\int_{\mathsf X}\phi(k^{-1}yn(Z)k)\,dZ
=c_\delta^{-1}\,\mathbf 1_{M(\cO)}(y)\int_{M_{r_1\times r_2}(\cO)}\phi(k^{-1}yn(Z)k)\,dZ ,
\]
by (I1) ($k^{-1}gk\in K$ iff $g\in K$). On $M_{r_1\times r_2}(\cO)$ the integrand depends only on $Z$ modulo $\varpi$, so the last integral is
$\vol(\varpi M_{r_1\times r_2}(\cO))\sum_{\bar Z}\phi^\sharp(\bar k^{-1}\bar y\,\bar n(\bar Z)\,\bar k)$, the sum over $\bar Z\in M_{r_1\times r_2}(\mathbb F)$, with
$\phi^\sharp=a$ or $|a|$. For $\phi=f$:
\[
\sum_{\bar Z}a(\bar k^{-1}\bar y\,\bar n(\bar Z)\,\bar k)=\lambda\Bigl(\varsigma(\bar k^{-1}\bar y)\Bigl[\sum_{\bar u\in\bar U}\varsigma(\bar u)\Bigr]\varsigma(\bar k)x_0\Bigr)=0,
\]
where $\bar U=\{\bar n(\bar Z)\}$ is the unipotent radical of the proper parabolic subgroup of block upper triangular matrices of $\bar G$: $\frac1{\#\bar U}\sum_{\bar u}\varsigma(\bar u)$
is a projection onto $V_\varsigma^{\bar U}=0$ (it is the identity on $V_\varsigma^{\bar U}$ and its image is $\bar U$-invariant). For $\phi=|f|$ the integral is at most
$c_\delta^{-1}\mathbf 1_{M(\cO)}(y)\vol(M_{r_1\times r_2}(\cO))\|a\|_\infty$.

\emph{(4) Finiteness.} By \eqref{p3:gf:hl191:descent} and (3) for $|f|$,
\[
O_\delta(|f|)\le c\,c_\delta^{-1}\vol(M_{r_1\times r_2}(\cO))\,\|a\|_\infty\int_{I\backslash M}\mathbf 1_{M(\cO)}(m^{-1}\delta m)\,d\dot m .
\] With $I=I_1\times I_2$, $I_i$ the
centraliser of $\delta_i$ in $\GL_{r_i}(F)$, and product measures, the quotient measure on $I\backslash M$ is the product of those on $I_i\backslash\GL_{r_i}(F)$
(by the uniqueness in the unfolding identity: the product measure satisfies it, by Tonelli), so the last integral is
$\prod_iO^{\GL_{r_i}}_{\delta_i}(\mathbf 1_{\GL_{r_i}(\cO)})$. The same bound holds with $\mathbf 1_K$ in place of $|f|$ ($a\equiv1$, $\varsigma$ trivial: (2) and the $|f|$-part of (3) do not use the cuspidality). Here $\delta_1$ has one primary component and $\delta_2$ has $s-1$; so by induction on $s$
it suffices to show $O_\delta(\mathbf 1_K)<\infty$ for elliptic $\delta$ (in any $\GL_r$), and then $O_\delta(|f|)\le\|a\|_\infty O_\delta(\mathbf 1_K)<\infty$ for every
semisimple $\delta$. Let $\delta$ be elliptic: $L=F[\delta]$ is a field, $V=F^r$ is an $L$-vector space of dimension $m$, and $I=\GL_L(V)$. Identify
$G/K$ with the set of $\cO$-lattices of $V$ by $x\mapsto\Lambda_x=x\cO^r$; then $x^{-1}\delta x\in K$ iff $\delta\Lambda_x=\Lambda_x$, so
$\{x:x^{-1}\delta x\in K\}$ is the union of the double cosets $IxK$ with $\Lambda_x$ $\delta$-stable. If $\Lambda$ is $\delta$-stable, $\delta|_\Lambda$ has
characteristic polynomial in $\cO[t]$, so $R=\cO[\delta]\subset L$ is a finitely generated $\cO$-module spanning $L$, and $\varpi^e\cO_L\subset R$ for some $e$
($\cO_L$ being a finitely generated $\cO$-module); $e$ depends only on $\delta$. The $\cO_L$-module $\cO_L\Lambda$ is finitely generated, torsion free and spans
$V$, hence free of rank $m$ ($\cO_L$ is a principal ideal domain), so $\cO_L\Lambda=g\Lambda_0$ for some $g\in\GL_L(V)=I$, $\Lambda_0$ a fixed $\cO_L$-lattice.
Then $g^{-1}\Lambda$ is $\delta$-stable and $\varpi^e\Lambda_0=\varpi^e\cO_Lg^{-1}\Lambda\subset Rg^{-1}\Lambda=g^{-1}\Lambda\subset\Lambda_0$; there are finitely many
such lattices ($\Lambda_0/\varpi^e\Lambda_0$ is finite). So the set is a finite union of double cosets $IxK$. Each has finite measure in $I\backslash G$:
unfolding $h=\mathbf 1_{xK}$, $\int_Ih(iy)\,di=\vol_I(I\cap xKy^{-1})$ vanishes for $y\notin IxK$ and equals $\vol_I(I\cap xKx^{-1})>0$ for $y\in IxK$ (if
$y=i_0xk_0$, $I\cap xKy^{-1}=(I\cap xKx^{-1})i_0^{-1}$), so $\vol(K)=\vol_I(I\cap xKx^{-1})\,\vol(I\backslash IxK)$. Hence $O_\delta(\mathbf 1_K)<\infty$.

\emph{(5) Vanishing.} Let $\delta$ be non-elliptic, normalised as in (1). By (4), $x\mapsto f(x^{-1}\delta x)$ is integrable on $I\backslash G$, and
\eqref{p3:gf:hl191:descent} applied to the four non-negative parts of $\Re f$, $\Im f$ (all dominated by $|f|$, so all integrals finite) gives
$O_\delta(f)=c\int_K\int_{I\backslash M}\int_{\mathsf X}f(x^{-1}\delta x)\,dX\,d\dot m\,dk$ with $x=mn(X)k$, and the inner integral vanishes by (3). This proves (a).

\emph{(6) Proof of (b).} \emph{Reduction to a standard $P$.} $P$ contains a Borel subgroup $gBg^{-1}$, and $g=kb$ by (I2), so $P'=k^{-1}Pk\supseteq B$ is
standard: $P'=P_\beta$, the block upper triangular group of a composition $\beta$ of $r$ with at least two parts, with Levi $M_\beta$ and unipotent radical
$N_\beta$. The map $\phi\mapsto\phi(k\,\cdot)$ is a $G$-isomorphism of $I_P(\rho)$ onto $I_{P'}(\rho\circ\mathrm{Ad}(k))$; so we may assume $P=P_\beta$.
\emph{The operator.} $\pi'$ is a smooth representation on a space $V'$; $e=\vol(K_1)^{-1}\pi'(\mathbf 1_{K_1})$ is the projection onto $V'^{K_1}$, on which
$\bar G=K/K_1$ acts by a representation $\tau'$ ($K_1$ is normal in $K$). As $f$ is supported on $K$ and constant on the cosets $kK_1$,
$\pi'(f)=\vol(K_1)\sum_{\bar g\in\bar G}a(\bar g)\,\tau'(\bar g)\,e$. So it suffices that $A:=\sum_{\bar g}a(\bar g)\tau'(\bar g)$ vanishes on $V'^{K_1}$. Every
vector of $V'^{K_1}$ lies in a finite-dimensional $\bar G$-stable subspace, which is a direct sum of irreducible ones \cite[\S1.4, Thm.~2, p.~7]{Serre1977}; so it
suffices that $A$ vanishes on every irreducible $\bar G$-subspace $\tau_0\subset V'^{K_1}$.
\emph{$\tau_0$ occurs in a parabolically induced representation of $\bar G$.} Write $\pi'=V_1/V_2$ with $G$-subspaces $V_2\subset V_1\subset I_P(\rho)$.
The projection $e$ onto $K_1$-invariants commutes with $G$-maps, so $V'^{K_1}$ is the image of $V_1^{K_1}$, a $\bar G$-quotient of a $\bar G$-subspace of
$I_P(\rho)^{K_1}$. Restriction to $K$ is injective on $I_P(\rho)$ by (I2) and carries $I_P(\rho)^{K_1}$, $\bar G$-equivariantly (for right translations), into
the space $\mathcal X$ of functions $\psi\colon K\to V_\rho$ with $\psi(pkk_1)=\rho(p)\psi(k)$ for $p\in P(\cO)=P\cap K$, $k_1\in K_1$ ($\delta_P$ is trivial on
the compact group $P(\cO)$). For $\psi\in\mathcal X$ and $p\in P\cap K_1$, $\psi(pk)=\psi(k\cdot k^{-1}pk)=\psi(k)$, so $\psi(k)\in W:=V_\rho^{P\cap K_1}$. $W$ is
stable under $P(\cO)$ (which normalises $P\cap K_1$), and $P(\cO)$ acts on $W$ through its reduction $\bar P=P(\cO)/(P\cap K_1)$, the parabolic
subgroup $P_\beta(\mathbb F)$ of $\bar G$, its unipotent radical $\bar N=N_\beta(\mathbb F)$ acting trivially ($N$ acts trivially on $V_\rho$). So $\mathcal X$ is
the space of $\psi\colon\bar G\to W$ with $\psi(\bar p\bar g)=\bar p\,\psi(\bar g)$, with $\bar G$ acting by right translation. Lifting a non-zero vector of
$\tau_0$ to $V_1^{K_1}$ and taking the $\bar G$-span $Y$ of the lift (finite dimensional), $Y$ maps onto $\tau_0$; by \cite[\S1.3, Thm.~1, p.~6]{Serre1977}
(the kernel has a stable complement) $\tau_0$ is isomorphic to a $\bar G$-subspace of $Y\subset\mathcal X$. Let $\tau_0\to\mathcal X$ be such an embedding and
$\mathrm{ev}(\psi)=\psi(1)$. It is non-zero on $\tau_0$ (as $\psi(\bar g)=(\bar g\psi)(1)$), and $\mathrm{ev}(\bar p\psi)=\psi(\bar p)=\bar p\,\mathrm{ev}(\psi)$; so
$\mathrm{ev}$ kills $\bar u\psi-\psi$ for $\bar u\in\bar N$. If $\tau_0^{\bar N}$ were $0$, the projection $\frac1{\#\bar N}\sum_{\bar u}\tau_0(\bar u)$ would vanish and
every $\psi\in\tau_0$ would be $\frac1{\#\bar N}\sum_{\bar u}(\psi-\bar u\psi)$, killed by $\mathrm{ev}$: a contradiction. So $\tau_0^{\bar N}\ne0$.
\emph{Schur.} Let $\varsigma^\vee$ be the contragredient of $\varsigma$ on $V_\varsigma^*$. It has no non-zero $\bar N$-fixed vector: the projection
$\frac1{\#\bar N}\sum_{\bar u}\varsigma^\vee(\bar u)$ is the transpose of $\frac1{\#\bar N}\sum_{\bar u}\varsigma(\bar u^{-1})$, which is $0$. Hence $\tau_0\not\cong\varsigma^\vee$.
For $\mu\in\tau_0^*$ and $w\in\tau_0$ let $h\colon\tau_0\to V_\varsigma^*$, $h(w')=\mu(w')\lambda$. By \cite[\S2.2, Prop.~4, Cor.~1(1), p.~13]{Serre1977}
(with $\rho^1=\tau_0$, $\rho^2=\varsigma^\vee$, both irreducible and not isomorphic), $\sum_{\bar g}\varsigma^\vee(\bar g)^{-1}h\,\tau_0(\bar g)=0$. Evaluating at $w$ and then at
$x_0$, and using $(\varsigma^\vee(\bar g)^{-1}\lambda)(x_0)=\lambda(\varsigma(\bar g)x_0)=a(\bar g)$,
$\sum_{\bar g}a(\bar g)\,\mu(\tau_0(\bar g)w)=\mu(Aw)=0$. As $\mu$ and $w$ are arbitrary, $A=0$ on $\tau_0$. This proves (b).

\emph{The truncated coefficients.} In the proof of \cref{p3:lem:truncated}, the truncated coefficient $g\mapsto\tau(g)\langle\pi_c(g)u_j,u_j\rangle$ is supported
on $K=\GL_r(\cO_w)$ and equals $\langle\check\sigma(\bar k)u_j,u_j\rangle$ at $k\in K$, where $\check\sigma$ is the representation of $\bar G$ on the subspace of
functions supported on $E_w^\times K$ (the inflation of $\check\sigma$ to $K$ being the restriction of $\check\Lambda$). This is $f$ with $\varsigma=\check\sigma$,
$x_0=u_j$, $\lambda=\langle\cdot,u_j\rangle$; and $\check\sigma$ has no non-zero $\bar U$-fixed vector for any proper parabolic, by the transpose argument above
applied to $\sigma$, which has none by \cref{p3:gf:green:main}(c).
\end{proof}

\begin{remark}[What is proved here and what Harris--Labesse state]\label{p3:gf:hl191:rem}
\cite[Lemma~1.9.1, p.~668]{HarrisLabesse2004} states, for an inner form of $\GL(n)$ and any supercuspidal $\pi$, that a truncated coefficient is strongly
cuspidal and that $\tr\pi'(f)\neq0$ forces $\pi'\cong\check\pi\otimes\chi$; its proof asserts the vanishing of the regular non-elliptic orbital integrals ``since
$\pi$ is supercuspidal'', obtains the singular ones as limits, and the trace statement from orthogonality relations. \TheDocumentCap{} uses only the case
$G=\GL_r(E_w)$ (the split place $v_1$; no inner form, no twisting) and only the depth-zero functions of \cref{p3:lem:truncated}; for these
\cref{p3:gf:hl191} proves both conditions of strong cuspidality directly, singular semisimple elements included, so no limit argument and no
orthogonality relations for supercuspidal representations are needed, and the statement $\pi'\cong\check\pi\otimes\chi$ is not used.
\emph{Route.} Chosen: the Selberg principle at depth zero, where the constant term along $N$ reduces to the cuspidality of a representation of
$\GL_r(\mathbb F_w)$ (\cref{p3:gf:green:main}(c)), and the trace condition to the same fact through the $K_1$-invariants. Alternative: the general
argument for any supercuspidal coefficient (Harish-Chandra's descent of orbital integrals to a Levi subgroup and the vanishing of
$\int_N\langle\pi(n)u,\tilde u\rangle\,dn$, which needs the vanishing of the Jacquet modules of a representation with compactly supported coefficients),
longer and not needed for the functions used.
\end{remark}
 
\subsubsection*{The archimedean bridge}

For each $\tau$ let $\psi_\tau\in C_c^\infty(\U(p,q))$ be a (normalised, $K_\tau$-finite) pseudo-coefficient of $\pi_{\varsigma_\tau}$: $\tr
\pi_{\varsigma_\tau}(\psi_\tau)=1$ and $\tr\pi'(\psi_\tau)=0$ for every irreducible tempered $\pi'\not\cong\pi_{\varsigma_\tau}$. Such
$\psi_\tau$ exists: \cite[Corollaire, p.~213]{ClozelDelorme1990} gives $\psi_\tau$ with $\tr\pi_{\varsigma_\tau}(\psi_\tau)=1$ and $\tr\pi'(\psi_\tau)=0$
for every \emph{basic} representation $\pi'\not\cong\pi_{\varsigma_\tau}$, that is, every representation induced from a cuspidal parabolic subgroup
$MAN$ by $\delta\otimes e^\nu\otimes1$ with $\delta$ a non-degenerate limit of discrete series of $M$ (p.~194), for $G$ the real points of a connected
reductive group over $\R$ (p.~193) with compact centre (\S5.2, p.~212). Every irreducible tempered representation $\pi'$ of $\U(p,q)$ is admissible
\cite[Thm.~8.1, p.~205]{Knapp1986} and has the character of a basic representation with $\nu$ imaginary and $\delta$ a non-degenerate limit of
discrete series: \cite[Corollary~8.8, p.~443, and Corollary~12.2, p.~474]{KnappZuckerman1982} (summarised in their Theorem~14.2, p.~483), proved
for connected reductive Lie groups with compact centre and a faithful matrix representation (\S2, p.~399); $\U(p,q)$ is one, being connected by the
polar decomposition. The proof of Corollary~8.8 starts from the fact, quoted there from Langlands and Trombi, that every irreducible tempered
representation is a constituent of a representation induced from a discrete series and a unitary character; this is also proved in
\cite[Thm.~8.53, (a)$\Rightarrow$(c), pp.~260--266]{Knapp1986} (where, as Knapp says, the formalism is handled ``a little sketchy'' and the possible
disconnectedness of $M$ is disregarded; for $\U(p,q)$ all these $M$ are connected), with \cite[Prop.~10.5, p.~336]{Knapp1986} passing from
infinitesimal equivalence to characters. As $\tr\pi'(\psi_\tau)$ depends only on the character of $\pi'$, it is the trace of that basic
representation, hence $0$ unless the latter is $\pi_{\varsigma_\tau}$; in that case $\pi'$ has the character of $\pi_{\varsigma_\tau}$, hence is
infinitesimally equivalent to it \cite[Thm.~10.6, p.~336]{Knapp1986} and, both being unitary, equivalent \cite[Cor.~9.2, p.~282]{Knapp1986}. (This is
the classification quoted in \cite[\S2.1, p.~198]{ClozelDelorme1990}.) For discrete series in place of basic
representations this is \cite[Th\'eor\`eme~1, p.~428]{ClozelDelorme1984}. Such $\psi_\tau$ is cuspidal in Arthur's sense, and its orbital integrals vanish at the regular elements whose centraliser is not compact
(\cref{p3:gf:pcorb:cusp}; stated without proof in \cite[\S1.9, p.~668]{HarrisLabesse2004}). Let $\psi=\bigotimes_\tau\psi_\tau$, and $\psi'$ the same for $G'$.

\begin{lemma}[\AnalysisTag{REP}\enspace The type kernel sees one line]\label{p3:lem:espec}
For every unitary representation $H$ of $G_\infty$, $\sigma(e_\varsigma)$ is the orthogonal projection onto the image of $v_\Lambda$ under
$\Hom(\pi_\varsigma,H)$; in particular $\pi'(e_\varsigma)=0$ for irreducible unitary $\pi'\not\cong\pi_\varsigma$ and $\pi_\varsigma(e_\varsigma)$ has
rank one. Consequently, for $\phi\in C_c^\infty(G_f)$ right $K$-invariant,
\[
\tr\bigl(R(\phi)\mid\cA_\varsigma(V,K)\bigr)=\sum_{\pi_f}m_{\mathrm{disc}}(\pi_\varsigma\otimes\pi_f)\,\tr\pi_f(\phi),
\]
the sum over irreducible $\pi_f$ with $\pi_f^K\ne0$, $m_{\mathrm{disc}}$ the multiplicity in $L^2_{\mathrm{disc}}(\Gamma_V\backslash G)$.
\end{lemma}

\begin{proof}
The first part is \cref{p3:prop:dsfacts}(e). By \cref{p3:prop:typeiscusp}, $\cA_\varsigma(V,K)=R(e_\varsigma)L^2_{\mathrm{cusp}}(\Gamma_V\backslash
G)^K$, and the $\pi_\varsigma$-isotypic part of $L^2_{\mathrm{disc}}$ is cuspidal (forms of an integrable discrete-series type are cusp forms,
\cref{p3:prop:typeiscusp}; in the Harris--Labesse argument below one could also use their $R_{\mathrm{cusp}}$ refinement under (a.1), which makes
this remark unnecessary). Decomposing $L^2_{\mathrm{disc}}=\widehat\bigoplus m(\pi)\pi$, $R(e_\varsigma)$ keeps from each $\pi$ with
restriction to $G_\infty$ containing $\pi_\varsigma$, i.e.\ $\pi\cong\pi_\varsigma\hat\otimes\pi_f$ (\cref{p3:gf:fl:unitary}), the space $\C v_\Lambda\otimes\pi_f$, and kills the others (by the first part, $\sigma(e_\varsigma)=0$ when $\Hom(\pi_\varsigma,\pi)=0$); $R(\phi)$ acts on that space through $\pi_f(\phi)$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Pseudo-coefficients and non-tempered representations]\label{p3:lem:pseudo}
Let $G_\tau=\U(p,q)$, let $\lambda$ be a regular integral Harish-Chandra parameter (distinct entries in $\frac{n-1}2+\Z$, $n=p+q$), $\pi_\lambda$ a
discrete series with parameter $\lambda$ and sign pattern $\varepsilon$ (entry $\mapsto\pm$, with $p$ plus signs), and $\psi$ a Clozel--Delorme
pseudo-coefficient of $\pi_\lambda$. Consider
\begin{itemize}
\item[(PC)] $\tr\pi'(\psi)=0$ for every irreducible unitary $\pi'\not\cong\pi_\lambda$ (and $\tr\pi_\lambda(\psi)=1$).
\end{itemize}
\textup{(i)} If $\lambda$ has the large gap for the signs $\varepsilon$ \textup{(}\cref{p3:def:gap}\textup{)}, then \textup{(PC)} holds. In particular
\textup{(PC)} holds for $\lambda=\varsigma_\tau$ and the sign pattern of any $V\in\{Y_0,W_1,\dots,W_m\}$ \textup{(}\cref{p3:lem:gapcheck}\textup{)}.
\textup{(ii)} \textup{(}Not used in \ThisDocument{}.\textup{)} Granting Salamanca-Riba's classification theorem \textup{(}Step~2 of the proof\textup{)}, \textup{(PC)}
holds if and only if no two entries of $\lambda$ that are consecutive in $\frac{n-1}2+\Z$ \textup{(}differ by $1$\textup{)} carry opposite signs under $\varepsilon$.
\end{lemma}

\noindent\emph{The criterion of \textup{(ii)} for our parameters
\textup{(}not needed, \textup{(i)} applies\textup{)}.} The entries of $\varsigma_\tau$ (\cref{p3:def:weights}) are the $k-1$
consecutive integers $\frac k2-1,\frac k2-2,\dots,1-\frac k2$ and the $m$ large entries $-(\kappa+l\Delta)$, $l=1,\dots,m$; two large entries differ
by a multiple of $\Delta=2r^8\ge2$, and a large entry differs from a small one by more than $\kappa(\tau)\ge2$. So the only pairs of consecutive
entries lie in the small run. The signs (\cref{p3:rem:signsbyindex}):
\begin{center}\small
\begin{tabular}{lll}
\toprule
space & entries with sign $+$ & entries with sign $-$\\\midrule
$Y_0$, signature $(r-\frac m2,\frac m2)$ & all $k-1$ small entries; $-(\kappa+l\Delta)$, $l$ odd & $-(\kappa+l\Delta)$, $l$ even\\
$W_j$, $1\le j<m$, signature $(r-m+j,m-j)$ & all small entries; $-(\kappa+l\Delta)$, $l\le j$ & $-(\kappa+l\Delta)$, $l>j$\\
$W_m$, definite & all entries & none\\
\bottomrule
\end{tabular}
\end{center}
In every case the small run is monochrome ($+$), so the criterion holds. (For $W_m$, (PC) is trivial: the unitary irreducibles of the compact
group are finite-dimensional, only $\pi_\varsigma$ has this infinitesimal character, and the others give $0$ by Step~1 of the proof.) For the criterion the size of the gap plays no role (opposite-sign separation $\ge2$ suffices); the proof of (i) uses the
large gap instead.

\begin{proof}
\emph{Step 1 (what the trace measures).} Input~1, Clozel--Delorme \cite[Cor., p.~213]{ClozelDelorme1990} (opened):
there is $\psi\in C_c^\infty(G_\tau)$, $K$-finite, with $\tr\pi_\lambda(\psi)=1$ and $\tr S(\psi)=0$ for every other basic (standard) representation
$S$. By the Langlands classification and Knapp--Zuckerman's classification of tempered representations (\cref{p3:gf:gen}, Part~III, after this proof),
$\Theta_{\pi'}=\sum_Sn_S\Theta_S$ for the global characters and $[\pi']=\sum_Sn_S[S]$ in the Grothendieck group, a finite sum over basic representations $S$ with the infinitesimal
character of $\pi'$; at a regular integral infinitesimal character each $S$ is a discrete series or induced from a proper parabolic subgroup.
Hence $\tr\pi'(\psi)=n_{\pi_\lambda}(\pi')$, the coefficient of $[\pi_\lambda]$ in this expansion (it does not depend on the expansion chosen, \cref{p3:gf:gen} and the paragraph after its proof); in particular it vanishes unless $\pi'$ has the
infinitesimal character of $\lambda$.

\emph{Proof of \textup{(i)}.} If $\pi'\not\cong\pi_\lambda$ has the infinitesimal character of $\lambda$, then $n_{\pi_\lambda}(\pi')=0$ by \cref{p3:gf:in2}
\textup{(}Part~III, after statement \textup{(C)} below\textup{)}, which uses the large gap; with Step~1 this is \textup{(PC)}. Steps~2 and~3 prove
\textup{(ii)} from Salamanca-Riba's theorem.

\emph{Step 2 (classification).} Input~2, Salamanca-Riba \cite[Thm.~1.8, p.~525]{SalamancaRiba1999} (proved there, pp.~526--545; her proof uses Vogan--Zuckerman's Proposition~6.1 \cite[Prop.~6.1, p.~78]{VoganZuckerman1984} through her Proposition~3.9,
p.~533, and for that proposition no written proof is known to us: it is proved there only by the sentence ``This is clear from the proof of Theorem~5.6'', in
a section written ``without detailed proofs'', p.~73; this is why \textup{(ii)} is stated only granting her theorem) (opened; the statement below is quoted from p.~525 with Definitions~1.5--1.7, pp.~524--525). \TheDocumentCap{} assumes that $G$ is a real,
connected, \emph{semisimple} Lie group with finite centre (p.~521). For $\gamma\in\mathfrak h^*$ ($\mathfrak h$ the complexified fundamental
Cartan subalgebra, $\mathfrak h_0=\mathfrak t_0+\mathfrak a_0$) let $\Delta^+(\gamma,\mathfrak h)\subset\{\alpha:\mathrm{Re}(\gamma,\alpha)\ge0\}$ be
a positive system and $\rho(\gamma)$ its half sum (Def.~1.1); $\gamma$ is \emph{real} if $\gamma\in\mathfrak t_0^*+i\mathfrak a_0^*$ (1.8) and
\emph{strongly regular} if $(\gamma-\rho(\gamma),\alpha)\ge0$ for all $\alpha\in\Delta^+(\gamma,\mathfrak h)$ (1.9). \emph{Theorem~1.8: if $X$ is a
unitarizable Harish-Chandra module whose infinitesimal character corresponds to a strongly regular real weight $\gamma$, then
$X\cong A_{\mathfrak q}(\lambda)$ for an admissible $\theta$-stable parabolic $\mathfrak q=\mathfrak q(\xi)$ and an admissible unitary character
$\lambda$ of its Levi subgroup} (Def.~1.7: $\xi$ is $\Delta^+(\mathfrak t,\mathfrak t)$-dominant, $\lambda$ is the differential of a unitary
character of $G(\xi)$, and $(\alpha,\lambda|_{\mathfrak t})\ge0$ for $\alpha\in\Delta(\mathfrak u(\xi),\mathfrak t)$).

\emph{Hypothesis check (a): $\lambda$ is real and strongly regular.} $\U(p,q)$ has a compact Cartan subgroup $T$, so $\mathfrak h=\mathfrak t$,
$\mathfrak a_0=0$, and the infinitesimal character of $\pi_\lambda$ is the Harish-Chandra parameter $\lambda\in\mathfrak t_0^*$ (weights of $T$
identified with real linear forms on $\mathfrak t_0$, the convention of (1.10) and Def.~1.7(2)); it is real. Write the entries of $\lambda$ in
decreasing order $\lambda_1>\dots>\lambda_n$. Then $\Delta^+(\lambda,\mathfrak t)=\{e_i-e_j:i<j\}$ in this order and $\rho(\lambda)=(\frac{n-1}2,
\frac{n-3}2,\dots,\frac{1-n}2)$ in the same order, so $(\lambda-\rho(\lambda),e_i-e_j)=(\lambda_i-\lambda_j)-(j-i)$. The entries are pairwise distinct
elements of the single coset $\frac{n-1}2+\Z$, so $\lambda_i-\lambda_j\ge j-i$ for $i<j$, and (1.9) holds (with equality exactly for runs of
consecutive entries, which (1.9) allows). For $\lambda=\varsigma_\tau$ (\cref{p3:def:weights}) the entries are distinct integers and $n=r$ is odd,
so this applies.

\emph{Hypothesis check (b): from $\U(p,q)$ to $\mathrm{SU}(p,q)$.} Put $G=\U(p,q)$, $G_1=\mathrm{SU}(p,q)$ (connected, semisimple, finite centre) and
$Z\cong\U(1)$ the centre of $G$; then $G=Z G_1$ and $Z\cap G_1$ is finite. Let $\pi'$ be irreducible unitary. By Schur's lemma $Z$ acts on $\pi'$
by a unitary character $\chi$; since $G=ZG_1$, $\pi'|_{G_1}$ is irreducible unitary, and its infinitesimal character is the restriction of
$\lambda$ to $\mathfrak h_1=\mathfrak h\cap\mathfrak g_1$. The roots vanish on the centre $\mathfrak z$, so $\Delta^+(\lambda,\mathfrak h)$, $\rho(\lambda)$
and the numbers $(\lambda-\rho(\lambda),\alpha)$ are unchanged by restriction: the restriction is real and strongly regular. Theorem~1.8 gives
$\pi'|_{G_1}\cong A_{\mathfrak q_1}(\lambda_1)$ with $\mathfrak q_1=\mathfrak l_1+\mathfrak u$ admissible for $G_1$. Put $\mathfrak q=\mathfrak q_1+\mathfrak z$,
a $\theta$-stable parabolic subalgebra of $\mathfrak g$ with the same nilradical $\mathfrak u$ and Levi subgroup $L=ZL_1$, and let $\lambda'$ be the
character of $L$ equal to $\lambda_1$ on $L_1$ and to $\chi$ on $Z$. It is well defined and unitary provided $\chi=\lambda_1$ on $Z\cap G_1$; it is
admissible because the roots of $\mathfrak u$ vanish on $\mathfrak z$. Then $A_{\mathfrak q}(\lambda')$ restricts to $A_{\mathfrak q_1}(\lambda_1)$ on
$G_1$ and has central character $\chi$, so $\pi'\cong A_{\mathfrak q}(\lambda')$ (an irreducible $(\mathfrak g,K)$-module is determined by its
restriction to $(\mathfrak g_1,K\cap G_1)$ together with its central character).
\emph{The two facts used in reduction \textup{(b)}.} Notation as in reduction (b) of the proof of \cref{p3:lem:pseudo}: $G=\U(p,q)$, $n=p+q\ge2$,
$G_1=\mathrm{SU}(p,q)$, $Z=\{zI_n:|z|=1\}$, so $G=ZG_1$, $K=ZK_1$ and $Z\cap G_1=\mu_nI_n$ (\cref{p3:gf:sutou}(i)); $\mathfrak g=\mathfrak{gl}_n(\C)=\mathfrak g_1\oplus\mathfrak z_0$ with
$\mathfrak g_1=\mathfrak{sl}_n(\C)$, $\mathfrak z_0=\C I_n$; $T$ the diagonal torus, $T_1=T\cap G_1$. Let $\mathfrak q_1=\mathfrak l_1\oplus\mathfrak u$ be a
$\theta$-stable parabolic subalgebra of $\mathfrak g_1$ containing $\mathfrak t_1$ (as Salamanca-Riba's $\mathfrak q(\xi)$ does, $\xi\in i\mathfrak t^*_{1,0}$),
$L_1$ its Levi subgroup in $G_1$ (connected, with Lie algebra $\mathfrak l_{1,0}$, by \cite[Lemma~5.10, p.~333]{KnappVogan1995}), and
$\lambda_1$ an admissible character in the sense of \cite[(5.1), p.~73]{VoganZuckerman1984}: the differential of a unitary character of $L_1$ (also written
$\lambda_1$) with $\langle\alpha,\lambda_1\rangle\ge0$ for $\alpha\in\Delta(\mathfrak u)$. Put $\mathfrak q=\mathfrak q_1\oplus\mathfrak z_0$ and $L=ZL_1$. Then
$\mathfrak q$ is a $\theta$-stable parabolic subalgebra of $\mathfrak g$ with the same nilradical $\mathfrak u$ and Levi factor $\mathfrak l=\mathfrak l_1\oplus\mathfrak z_0$,
and $L$ is its Levi subgroup in $G$ (\cite[Lemma~5.10, p.~333]{KnappVogan1995}: for connected $G$ the Levi subgroup is connected, so it is the connected subgroup with Lie
algebra $\mathfrak l_0$, which is $ZL_1$). $A_{\mathfrak q_1}(\lambda_1)$ is Salamanca-Riba's module $\mathcal R^S(\C_{\lambda_1})$, $S=\dim(\mathfrak u\cap\mathfrak k)$ \cite[Def.~3.1, p.~529; (1.5)--(1.6), p.~524]{SalamancaRiba1999}, Zuckerman's cohomologically induced module in the construction of \cite[(5.3b), p.~328]{KnappVogan1995}. It is irreducible, with (a) the $K_1$-type $\mu(\mathfrak q_1,\lambda_1)$ of highest weight $\lambda_1|_{\mathfrak t_1}+2\rho(\mathfrak u\cap\mathfrak p)$, (b) infinitesimal character $\chi_{\lambda_1+\rho}$, (c) only $K_1$-types of highest weight $\mu(\mathfrak q_1,\lambda_1)+\sum_{\beta\in\Delta(\mathfrak u\cap\mathfrak p)}n_\beta\beta$, $n_\beta\in\Z_{\ge0}$ (by \cref{p3:gf:ci:restrict} below and \cref{p3:gf:vz:SR}); these are the properties by which Vogan and Zuckerman characterise their $A_{\mathfrak q_1}(\lambda_1)$ \cite[Thm.~5.3, p.~74]{VoganZuckerman1984}, but their uniqueness statement is not used: not in reduction (b) (Part~III), and not in statement (C) of Part~III, which is proved for $\mathcal L_S(\C_\mu)$ directly (Part~III). For a unitary character $\lambda'$ of $L$, $A_{\mathfrak q}(\lambda')$ is Knapp--Vogan's module $\mathcal L_S(\C_{\lambda'})$
\cite[(5.6), p.~330]{KnappVogan1995} ($G$ connected; $S=\dim\mathfrak u\cap\mathfrak k$; their normalisation adds $\wedge^{\mathrm{top}}\mathfrak u$, of weight
$2\delta(\mathfrak u)=2\rho(\mathfrak u)$, to the inducing module, (5.2)--(5.3), p.~328). $(G,K,\theta,\operatorname{Re}\operatorname{tr})$ is a reductive group in the sense of \cite[Def.~4.29, p.~244]{KnappVogan1995} ($G$ is a closed
subgroup of $\mathrm{GL}_n(\C)$ stable under $g\mapsto g^{-\mathsf H}$, $\theta(X)=JXJ$, the form $\operatorname{Re}\operatorname{tr}(XY)$, and $G=K\exp\mathfrak p_0$ is the polar
decomposition), so $(\mathfrak g,K)$ is a reductive pair \cite[Def.~4.30, p.~246]{KnappVogan1995}, and $K\cong\U(p)\times\U(q)$ is connected.

\begin{lemma}[\AnalysisTag{REP}\enspace Restriction of $A_{\mathfrak q}(\lambda')$ to $\mathrm{SU}(p,q)$]\label{p3:gf:ci:restrict}
Let $\lambda'$ be a unitary character of $L$ with $\lambda'|_{L_1}=\lambda_1$. Then $A_{\mathfrak q}(\lambda')$ is an irreducible admissible $(\mathfrak g,K)$-module,
$Z$ acts on it by $\lambda'|_Z$, and $A_{\mathfrak q}(\lambda')|_{(\mathfrak g_1,K_1)}\cong A_{\mathfrak q_1}(\lambda_1)$.
\end{lemma}

\begin{proof}
Write $X=A_{\mathfrak q}(\lambda')$, and use a positive system $\Delta^+\supset\Delta(\mathfrak u)$ of $\Delta(\mathfrak g,\mathfrak t)$ (it exists since $\mathfrak q\supset\mathfrak t$); $\rho$ is its half sum. The roots vanish on $\mathfrak z_0$, so
$\langle\alpha,\lambda'\rangle=\langle\alpha,\lambda_1\rangle\ge0$ for $\alpha\in\Delta(\mathfrak u)$ (pairings in $\C^n$ with the trace form).
\emph{Irreducible.} $\C_{\lambda'}$ is an irreducible admissible $(\mathfrak l,L\cap K)$-module with infinitesimal character $\lambda'+\delta(\mathfrak l\cap\mathfrak n)$
(the example after \cite[Cor.~5.25, p.~344]{KnappVogan1995}), and $\langle\lambda'+\delta(\mathfrak l\cap\mathfrak n)+\delta(\mathfrak u),\alpha\rangle=\langle\lambda'+\rho,\alpha\rangle\ge\langle\rho,\alpha\rangle>0$
for $\alpha\in\Delta(\mathfrak u)$. $L$ meets every component of the connected group $G$. By \cite[Thm.~8.2, p.~550]{KnappVogan1995}, $X$ is irreducible and
non-zero; it is admissible by \cite[Thm.~10.1, p.~634]{KnappVogan1995}.
\emph{Infinitesimal and central character.} By \cite[Cor.~5.25(a) and the example after it, p.~344]{KnappVogan1995}, $\mathfrak z$ (the centre of $U(\mathfrak g)$) acts on
$X$ by the infinitesimal character $\lambda'+\rho$. In particular $I_n$ acts by $\langle\lambda'+\rho,I_n\rangle=\lambda'(I_n)$ ($\rho$ has coordinate sum $0$). As $Z=\exp(i\R I_n)\subset K$
is connected and the differential of the $K$-action is the action of $\mathfrak k$, $Z$ acts by the character with differential $\lambda'|_{\mathfrak z_0}$, i.e.\ by
$\lambda'|_Z$. Hence, since $\mathfrak g=\mathfrak g_1\oplus\C I_n$, $K=ZK_1$ and $I_n$, $Z$ act by scalars, the $(\mathfrak g_1,K_1)$-submodules of $X$ are
$(\mathfrak g,K)$-submodules, so $X$ restricted to $(\mathfrak g_1,K_1)$ is irreducible; it is admissible, and its $K_1$-types are the restrictions of its $K$-types,
each restriction being irreducible, because two $K$-types on which $Z$ acts by the same character and which have the same restriction to $K_1$ are equal
($K=ZK_1$) and the restriction of a $K$-type to $K_1$ is irreducible (the argument of \cref{p3:gf:sutou}(iv)).
\emph{Property (b) of Vogan--Zuckerman's Theorem~5.3.} The centre $\mathfrak z_1$ of $U(\mathfrak g_1)$ lies in $\mathfrak z$. If $v$ is a highest weight vector of
weight $\nu$ for the Borel subalgebra $\mathfrak t\oplus\mathfrak n$ ($\Delta(\mathfrak n)=\Delta^+$) of $\mathfrak g$, it is a highest weight vector of weight $\nu^1$ for
$\mathfrak t_1\oplus\mathfrak n$ in $\mathfrak g_1$, and $\rho^1$ is the half sum for $\mathfrak g_1$; so $\chi_{\nu+\rho}|_{\mathfrak z_1}=\chi^1_{(\nu+\rho)^1}$. With
$\nu+\rho=\lambda'+\rho$: $\mathfrak z_1$ acts on $X$ by $\chi^1_{\lambda_1+\rho^1}$.
\emph{Property (a).} Let $\Lambda'=\lambda'+2\delta(\mathfrak u\cap\mathfrak p)$. By \cite[Cor.~5.85, p.~368]{KnappVogan1995} with the remarks after
\cite[Cor.~5.72, p.~364]{KnappVogan1995} (hypotheses: $L$ meets every component of $G$; $h_{\delta(\mathfrak u)}$ acts by a scalar on the one-dimensional $\C_{\lambda'}$), the
$K$-type of highest weight $\Lambda'$ occurs in $X$ (with multiplicity one) provided $\Lambda'$ is dominant for $\Delta^+(\mathfrak k)=\Delta^+\cap\Delta(\mathfrak k)$.
\emph{Dominance for $\U(p,q)$.} $\mathfrak q$ is attached to an ordered partition of $\{1,\dots,n\}$ into blocks $B_1,\dots,B_t$ (the level sets of $\xi$, in decreasing
order), $\Delta(\mathfrak u)=\{e_a-e_b:a\in B_i,b\in B_j,i<j\}$; $\lambda'$ is constant, $=c_i$, on $B_i$, with $c_i\ge c_j$ for $i<j$. Let $e_a-e_b$ be a simple root of
$\Delta^+(\mathfrak k)$ ($\delta_a=\delta_b$). If $a,b$ lie in one block, $\langle\Lambda',e_a-e_b\rangle=0$: $\lambda'_a=\lambda'_b$, and $2\delta(\mathfrak u\cap\mathfrak p)_a$ is the
number of indices of sign $-\delta_a$ in later blocks minus that in earlier blocks, the same for $b$. If $a\in B_i$, $b\in B_j$, $i<j$, then with $N_k$ the number of indices
of sign $-\delta_a$ in $B_k$,
\[
\langle\Lambda',e_a-e_b\rangle=(c_i-c_j)+\sum_{i<k\le j}N_k+\sum_{i\le k<j}N_k\ge0 .
\]
\emph{Property (c).} By \cite[Thm.~5.35, p.~350]{KnappVogan1995}, in the form used in the proof of \cite[Prop.~10.24, p.~642]{KnappVogan1995}: the highest weight of every
$K$-type of $X$ is $\Lambda'+\sum_j\beta_j$ with $\beta_j$ weights of $\mathfrak t$ in $\mathfrak u\cap\mathfrak p$.
\emph{Conclusion.} Restricted to $\mathfrak t_1$, $\Lambda'$ becomes $\lambda_1|_{\mathfrak t_1}+2\rho(\mathfrak u\cap\mathfrak p)$ (the roots are orthogonal to $(1,\dots,1)$), so the
$K$-type $\Lambda'$ restricts to $\mu(\mathfrak q_1,\lambda_1)$ (as in \cref{p3:gf:sutou}(iv)), and the $K_1$-types of $X$ have the form (c). By \cref{p3:gf:vz:SR} (Part~III: Salamanca-Riba's $A_{\mathfrak q_1}(\lambda_1)$ is $\mathcal R^S(\C_{\lambda_1})$, and cohomological induction commutes with the restriction from $\U(p,q)$ to $\mathrm{SU}(p,q)$), $X|_{(\mathfrak g_1,K_1)}\cong A_{\mathfrak q_1}(\lambda_1)$; properties (a)--(c) above are then properties of $A_{\mathfrak q_1}(\lambda_1)$.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\enspace The finite centre]\label{p3:gf:ci:centre}
The group $Z\cap G_1=\mu_nI_n$ acts on $A_{\mathfrak q_1}(\lambda_1)$ through $\lambda_1$.
\end{corollary}

\begin{proof}
$\mu_nI_n\subset T_1\subset L_1$. Let $\zeta I_n\mapsto\zeta^a$ be $\lambda_1|_{\mu_nI_n}$ and put $\lambda''(zl_1)=z^a\lambda_1(l_1)$ ($z\in Z$, $l_1\in L_1$). It is well defined
(if $zl_1=z'l_1'$ then $z'^{-1}z=l_1'l_1^{-1}\in Z\cap L_1=\mu_nI_n$, and $z^a/z'^a=\lambda_1(z'^{-1}z)=\lambda_1(l_1')/\lambda_1(l_1)$), a unitary character of $L$, and
$\lambda''|_{L_1}=\lambda_1$. By \cref{p3:gf:ci:restrict}, $\mu_nI_n\subset Z$ acts on $A_{\mathfrak q}(\lambda'')$ by $\lambda''=\lambda_1$, and this module restricted to
$(\mathfrak g_1,K_1)$ is $A_{\mathfrak q_1}(\lambda_1)$; the action of $\mu_nI_n\subset K_1$ is part of the $(\mathfrak g_1,K_1)$-structure.
\end{proof}

\emph{Completion of reduction \textup{(b)}.} Let $\pi'$ be irreducible unitary with central character $\chi$ and $\pi'|_{G_1}\cong A_{\mathfrak q_1}(\lambda_1)$. By
\cref{p3:gf:ci:centre}, $\chi=\lambda_1$ on $Z\cap G_1$, so $\lambda'$ ($=\lambda_1$ on $L_1$, $=\chi$ on $Z$) is a well-defined unitary character of $L$, and it is
admissible. By \cref{p3:gf:ci:restrict}, $A_{\mathfrak q}(\lambda')|_{(\mathfrak g_1,K_1)}\cong A_{\mathfrak q_1}(\lambda_1)\cong\pi'_K|_{(\mathfrak g_1,K_1)}$, and $Z$
acts on both by $\chi$ and $I_n$ by $d\chi(I_n)$. An isomorphism of $(\mathfrak g_1,K_1)$-modules that commutes with $Z$ and $I_n$ is an isomorphism of
$(\mathfrak g,K)$-modules ($\mathfrak g=\mathfrak g_1+\C I_n$, $K=ZK_1$). Hence $\pi'_K\cong A_{\mathfrak q}(\lambda')$. (The statement in reduction (b) that an irreducible
$(\mathfrak g,K)$-module is determined by its restriction to $(\mathfrak g_1,K_1)$ and its central character is this last remark.)

\emph{Salamanca-Riba's modules without Vogan--Zuckerman's uniqueness theorem.} The identification, at the end of the proof of \cref{p3:gf:ci:restrict}, of the restriction of $A_{\mathfrak q}(\lambda')$ to $\mathrm{SU}(p,q)$ with the module $A_{\mathfrak q_1}(\lambda_1)$ of Salamanca-Riba's theorem could be made through the uniqueness in \cite[Thm.~5.3, p.~74]{VoganZuckerman1984}, whose proof in the source is the sentence ``This is proved in the same way as Theorem~2.5''. That uniqueness is not needed: Salamanca-Riba \emph{defines} her modules by cohomological induction, and their relation to the modules $A_{\mathfrak q}(\lambda')$ of $\U(p,q)$ is a statement about derived functors, proved here.

\smallskip
\noindent\emph{A. Salamanca-Riba's modules and the restriction from $\U(p,q)$ to $\mathrm{SU}(p,q)$.}
Notation as in Part~III: $G=\U(p,q)$, $G_1=\mathrm{SU}(p,q)$, $Z=\{zI_n:|z|=1\}$, $K=ZK_1$, $\mathfrak g=\mathfrak g_1\oplus\mathfrak z_0$ with
$\mathfrak z_0=\C I_n$, $\mathfrak q_1=\mathfrak l_1\oplus\mathfrak u\supset\mathfrak t_1$ a $\theta$-stable parabolic subalgebra of $\mathfrak g_1$, $\mathfrak q=\mathfrak q_1\oplus\mathfrak z_0$,
$L=ZL_1$, and $\lambda'$ a unitary character of $L$ with $\lambda_1=\lambda'|_{L_1}$ admissible. Modules over a pair $(\mathfrak h,M)$ are those of
\cite[Ch.~I]{KnappVogan1995}, and $\mathcal C(\mathfrak h,M)$ is their category. We use the pairs $(\mathfrak h,M)$ with $\mathfrak h\in\{\mathfrak g,\mathfrak q,\mathfrak l\}$ and
$M\in\{K,L\cap K\}$ (with $M=K$ only for $\mathfrak h=\mathfrak g$), and the corresponding pairs $(\mathfrak h_1,M_1)$, $\mathfrak h_1=\mathfrak h\cap\mathfrak g_1$,
$M_1=M\cap G_1$, of $G_1$. Then $\mathfrak h=\mathfrak h_1\oplus\mathfrak z_0$ ($\mathfrak z_0\subset\mathfrak t\subset\mathfrak l$), and $M=ZM_1$: for $M=K$ this is
\cref{p3:gf:sutou}(i); for $M=L\cap K$, an element $zl_1$ ($z\in Z$, $l_1\in L_1$) of $K$ has $l_1=z^{-1}(zl_1)\in K\cap G_1=K_1$, so $L\cap K=Z(L_1\cap K_1)$. The
group $\mu_nI_n=Z\cap G_1$ lies in the diagonal torus of $G_1$, hence in $M_1$, and is central there. A character $\chi(zI_n)=z^m$ of $Z$ restricts to the character
$\chi_1=\chi|_{\mu_nI_n}$.

\begin{lemma}[\AnalysisTag{REP}\enspace Central characters]\label{p3:gf:vz:split}
\textup{(a)} For every $V$ in $\mathcal C(\mathfrak h,M)$, $V=\bigoplus_\chi V_\chi$ over the characters $\chi$ of $Z$, where $V_\chi=\{v:zv=\chi(z)v\text{ for }z\in Z\}$; each $V_\chi$ is a
submodule, and every morphism $V\to V'$ maps $V_\chi$ into $V'_\chi$. The same holds in $\mathcal C(\mathfrak h_1,M_1)$ for the characters of $\mu_nI_n$.
\textup{(b)} Let $\mathcal C_\chi(\mathfrak h,M)$ be the full subcategory of the $V$ with $V=V_\chi$, and $\mathcal C_{\chi_1}(\mathfrak h_1,M_1)$ that of the $W$ on which $\mu_nI_n$ acts by $\chi_1$.
Restriction of the actions to $\mathfrak h_1$ and $M_1$ is an isomorphism of categories $r\colon\mathcal C_\chi(\mathfrak h,M)\to\mathcal C_{\chi_1}(\mathfrak h_1,M_1)$ (bijective on
objects and on morphisms), which commutes with the functors attached to the inclusions and projections among our pairs (restriction to a smaller pair; for
$(\mathfrak q,L\cap K)\to(\mathfrak l,L\cap K)$, letting $\mathfrak u$ act by $0$).
\end{lemma}

\begin{proof}
(a) Every $v\in V$ lies in a finite-dimensional $M$-invariant subspace on which $M$ acts continuously, and a finite-dimensional continuous representation of the
compact abelian group $Z$ is a direct sum of characters; so $V=\bigoplus_\chi V_\chi$. For $X\in\mathfrak h$, $m\in M$ and $z\in Z$: $z(Xv)=(\operatorname{Ad}(z)X)(zv)=X(zv)$
and $z(mv)=m(zv)$, since $z$ is central in $G$; so $V_\chi$ is a submodule. A morphism commutes with $z$. The same argument applies to the finite central subgroup
$\mu_nI_n$ of $M_1$.
(b) $r(V)$ lies in $\mathcal C_{\chi_1}(\mathfrak h_1,M_1)$, and a linear map between two objects of $\mathcal C_\chi(\mathfrak h,M)$ that commutes with $\mathfrak h_1$ and $M_1$
commutes with $Z$ (which acts by the scalars $\chi$ on both) and with $I_n$, which acts on both by $m$: $iI_n$ lies in the Lie algebra of $M$, whose action is the
differential of the action of $M$, and $Z=\exp(i\R I_n)$ acts by $\chi$. So $r$ is bijective on morphisms, and injective on objects ($V$ is recovered from $r(V)$:
$zm_1$ acts by $\chi(z)m_1$, $I_n$ by $m$). It is onto: given $W$ in $\mathcal C_{\chi_1}(\mathfrak h_1,M_1)$, let $zm_1\in M$ act by $\chi(z)m_1$ (well defined: if
$zm_1=z'm_1'$ then $z'^{-1}z=m_1'm_1^{-1}\in Z\cap G_1=\mu_nI_n$, which acts on $W$ by $\chi_1=\chi$) and $I_n$ by $m$. The axioms of \cite[Ch.~I]{KnappVogan1995} hold: $M$
acts locally finitely and continuously ($M_1$ does, $Z$ by scalars); the Lie algebra of $M$ is that of $M_1$ plus $i\R I_n$, and the differential of $z\mapsto\chi(z)$ at
$iI_n$ is $im$, the action of $iI_n$; and $m(Xw)=(\operatorname{Ad}(m)X)(mw)$ for $X\in\mathfrak h=\mathfrak h_1\oplus\C I_n$, since $\operatorname{Ad}(z)$ is trivial and $I_n$
is central. The commutation with the functors attached to the maps of pairs is clear: they do not change the underlying spaces, and $\mathfrak u\subset\mathfrak g_1$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Restriction of cohomological induction]\label{p3:gf:vz:restrict}
Let $(\mathfrak h',M')\subset(\mathfrak h,M)$ be one of the inclusions $(\mathfrak q,L\cap K)\subset(\mathfrak g,L\cap K)$, $(\mathfrak g,L\cap K)\subset(\mathfrak g,K)$, and let
$I=I^{\mathfrak h,M}_{\mathfrak h',M'}$ be the functor of \cite[Prop.~2.21, p.~110]{KnappVogan1995}, right adjoint to the forgetful functor $\mathcal F$, with derived
functors $I^j$ \cite[(2.110b), p.~156]{KnappVogan1995}; $I_1$, $I_1^j$ are the same for the pairs of $G_1$. For $V$ in $\mathcal C_\chi(\mathfrak h',M')$ and $j\ge0$,
$I^j(V)$ lies in $\mathcal C_\chi(\mathfrak h,M)$ and $r(I^j(V))\cong I_1^j(r(V))$. Consequently, for the cohomologically induced modules of \cite[(5.3b), p.~328]{KnappVogan1995},
\[
r\bigl(\mathcal R^j_G(\C_{\lambda'})\bigr)\cong\mathcal R^j_{G_1}(\C_{\lambda_1})\qquad(j\ge0),
\]
formed with $\mathfrak q$ for $G$ and with $\mathfrak q_1$ for $G_1$ (the same $\mathfrak u$), where $\chi=\lambda'|_Z$.
\end{lemma}

\begin{proof}
\emph{$I$ preserves $\chi$.} Let $V\in\mathcal C_\chi(\mathfrak h',M')$ and $\chi'\ne\chi$. By \cite[Prop.~2.21, p.~110]{KnappVogan1995} the inclusion $I(V)_{\chi'}\to I(V)$
corresponds to a morphism $\mathcal F(I(V)_{\chi'})\to V$ in $\mathcal C(\mathfrak h',M')$, which is $0$ by \cref{p3:gf:vz:split}(a) ($Z\subset M'$, and $\mathcal F$ does not
change the action of $Z$); as the correspondence is bijective, $I(V)_{\chi'}=0$. \emph{Adjoints.} Hence $I$ restricts to a functor
$I_\chi\colon\mathcal C_\chi(\mathfrak h',M')\to\mathcal C_\chi(\mathfrak h,M)$, right adjoint to $\mathcal F_\chi\colon\mathcal C_\chi(\mathfrak h,M)\to\mathcal C_\chi(\mathfrak h',M')$
(Prop.~2.21 restricted to full subcategories). The same holds for $G_1$ and $\chi_1$ (the group $\mu_nI_n$ lies in $M_1'$). Since $r$ is an isomorphism of categories
with $r\mathcal F_\chi=\mathcal F_{1,\chi_1}r$ (\cref{p3:gf:vz:split}(b)), $rI_\chi r^{-1}$ is right adjoint to $\mathcal F_{1,\chi_1}$, so $rI_\chi\cong I_{1,\chi_1}r$ by the
uniqueness of adjoints. \emph{Derived functors.} Let $V\to J^\bullet$ be an injective resolution in $\mathcal C(\mathfrak h',M')$ (one exists,
\cite[Cor.~2.26, p.~111]{KnappVogan1995}). By \cref{p3:gf:vz:split}(a) the $\chi$-components form a resolution $V\to J^\bullet_\chi$, and each $J^k_\chi$ is injective in
$\mathcal C(\mathfrak h',M')$, being a direct summand of $J^k$; so $I^j(V)=H^j(I(J^\bullet_\chi))$ \cite[(2.110b), p.~156]{KnappVogan1995}, which lies in $\mathcal C_\chi(\mathfrak h,M)$.
The complex $r(J^\bullet_\chi)$ is a resolution of $r(V)$ ($r$ does not change spaces and maps) by objects that are injective in $\mathcal C(\mathfrak h_1',M_1')$: if
$A\subset B$ in $\mathcal C(\mathfrak h_1',M_1')$ and $f\colon A\to r(J^k_\chi)$, then $f$ vanishes on the components $A_{\chi_1'}$, $\chi_1'\ne\chi_1$ (\cref{p3:gf:vz:split}(a)),
its restriction to $A_{\chi_1}$ extends to $B_{\chi_1}$ because $J^k_\chi$ is injective in the full subcategory $\mathcal C_\chi(\mathfrak h',M')$, which $r$ carries isomorphically onto
$\mathcal C_{\chi_1}(\mathfrak h_1',M_1')$, and composing with the projection $B\to B_{\chi_1}$ extends $f$. Hence
$I_1^j(r(V))=H^j(I_1(r(J^\bullet_\chi)))\cong H^j(r(I(J^\bullet_\chi)))=r(I^j(V))$.
\emph{The modules $\mathcal R^j$.} By \cite[(5.3b), p.~328]{KnappVogan1995},
$\mathcal R^j_G(\C_{\lambda'})=\Gamma^j\bigl(I^{\mathfrak g,L\cap K}_{\mathfrak q,L\cap K}(\mathcal F^{\mathfrak q,L\cap K}_{\mathfrak l,L\cap K}(\C_{\lambda'}^{\#}))\bigr)$ with
$\Gamma^j=(I^{\mathfrak g,K}_{\mathfrak g,L\cap K})^j$ and $\C^{\#}_{\lambda'}=\C_{\lambda'}\otimes\bigwedge^{\mathrm{top}}\mathfrak u$ (5.2), and likewise for $G_1$ with
$\C^{\#}_{\lambda_1}=\C_{\lambda_1}\otimes\bigwedge^{\mathrm{top}}\mathfrak u$. $Z$ acts trivially on $\mathfrak u$, so $\C^{\#}_{\lambda'}$ lies in $\mathcal C_\chi(\mathfrak l,L\cap K)$, and
$r(\C^{\#}_{\lambda'})=\C^{\#}_{\lambda_1}$. Apply \cref{p3:gf:vz:split}(b) to $\mathcal F$, the first part of the proof to $I^{\mathfrak g,L\cap K}_{\mathfrak q,L\cap K}$ in degree $0$
and to $\Gamma^j$.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\enspace Salamanca-Riba's $A_{\mathfrak q_1}(\lambda_1)$]\label{p3:gf:vz:SR}
Let $A_{\mathfrak q_1}(\lambda_1)$ denote the module of Salamanca-Riba's Theorem~1.8, i.e.\ $\mathcal R^S_{G_1}(\C_{\lambda_1})$, $S=\dim(\mathfrak u\cap\mathfrak k)$
\cite[Def.~3.1, p.~529; (1.5)--(1.6), p.~524]{SalamancaRiba1999}. Then $A_{\mathfrak q}(\lambda')|_{(\mathfrak g_1,K_1)}\cong A_{\mathfrak q_1}(\lambda_1)$, where
$A_{\mathfrak q}(\lambda')=\mathcal L_S(\C_{\lambda'})$ is Knapp--Vogan's module \cite[(5.6), p.~330]{KnappVogan1995} for $G$.
\end{corollary}

\begin{proof}
Salamanca-Riba defines $A_{\mathfrak q}(\lambda)=\mathcal R^S(\C_\lambda)$ \cite[(3.1), p.~529]{SalamancaRiba1999}, ``the Zuckerman functor of degree $S$ defined with respect to
$\mathfrak q(\xi)$'', with ``the construction as defined in [11, 5.3(b)]'' \cite[p.~524]{SalamancaRiba1999}, where [11] is Knapp--Vogan's book (her reference list, p.~546);
$S=\dim(\mathfrak u(\xi)\cap\mathfrak k)$ (1.5), the same for $\mathfrak q$ and $\mathfrak q_1$. For $G$ (connected), $\C_{\lambda'}$ is an admissible $(\mathfrak l,L\cap K)$-module with
infinitesimal character $\lambda'+\delta(\mathfrak l\cap\mathfrak n)$ (the example after \cite[Cor.~5.25, p.~344]{KnappVogan1995}, as in the proof of \cref{p3:gf:ci:restrict}),
and $\langle\lambda'+\delta(\mathfrak l\cap\mathfrak n)+\delta(\mathfrak u),\alpha\rangle=\langle\lambda'+\rho,\alpha\rangle\ge\langle\rho,\alpha\rangle>0$ for $\alpha\in\Delta(\mathfrak u)$
(admissibility; $\rho$ for a positive system containing $\Delta(\mathfrak u)$); so \cite[Thm.~5.99(c), p.~373; proof pp.~374--376]{KnappVogan1995} gives
$\mathcal L_S(\C_{\lambda'})\cong\mathcal R^S(\C_{\lambda'})$. By \cref{p3:gf:vz:restrict} with $j=S$, $r(\mathcal R^S_G(\C_{\lambda'}))\cong\mathcal R^S_{G_1}(\C_{\lambda_1})$.
\end{proof}

\noindent This is the identification used at the end of the proof of \cref{p3:gf:ci:restrict}; it needs no uniqueness theorem. (The other assertions of
\cref{p3:gf:ci:restrict} are proved there from Knapp--Vogan.)

\begin{remark}[Inputs to the restriction argument]\label{p3:gf:vz:rem}
(i) \emph{Not the route of Vogan and Zuckerman.} Their uniqueness proof for $\lambda=0$ (Prop.~2.8, pp.~61--63) rests on Vogan's theory of $\mathfrak u$-minimal $K$-types
(``Theorem~3.14 of [18]'', ``Theorem~3.5 of [18]'', [18] = Vogan, Ann.\ of Math.\ 109 (1979)); that paper was not opened, and the twisted version is not written in
\cite{VoganZuckerman1984} (\S5 ``without detailed proofs'', p.~73). We do not adapt it. Part~A shows that the uniqueness is not needed for reduction (b).
(ii) \emph{Sources.} Of Salamanca-Riba's paper only the definitions are used here (Def.~3.1, p.~529; (1.5)--(1.6), p.~524). The items of Knapp--Vogan used are proved there: Prop.~2.21 and Cor.~2.26 (pp.~110--111), (2.110b) (p.~156, a definition), (5.3), (5.6) (definitions, pp.~328--330), Thm.~5.99 (p.~373, proved pp.~374--376; its Lemma~5.100, proved in \S VII.8, is trivial for one-dimensional modules, p.~374), and the items cited in \cref{p3:gf:ci:restrict}.
(iii) \emph{Prop.~6.4.} Statement (C) of Part~III was proved in earlier drafts from \cite[Prop.~6.4]{VoganZuckerman1984}, which concerns Vogan and Zuckerman's module of Thm.~5.3 and so needed the uniqueness there as well; it is now proved for $\mathcal L_S(\C_\mu)$ directly (Part~III), and neither is used.
\end{remark}
 
For $\U(p,q)$, $\mathfrak q$ corresponds to an ordered decomposition of the sorted entries of $\lambda$ into consecutive blocks $B_1,\dots,B_s$ with
signatures $(p_i,q_i)$, $\sum p_i=p$, $L=\prod_i\U(p_i,q_i)$, and on $B_i$ one has $\mu+\rho=$ constant $+\rho_{L_i}$: every block with $\ge2$
entries consists of consecutive numbers. If all $p_iq_i=0$, $A_{\mathfrak q}(\mu)$ is a discrete series.

\emph{Step 3 (discrete-series constituents).} Input~3 (statement (C) after the proof, proved in Part~III): in $\mathcal K_\lambda$ the discrete-series constituents of $A_{\mathfrak q}(\mu)$ are exactly the sign patterns with $p_i$ plus and $q_i$ minus signs on each block $B_i$, each with coefficient $(-1)^{\sum p_iq_i}\ne0$. The proof compares an Euler characteristic of $K$-type multiplicities that vanishes on modules induced from proper parabolic subgroups (Frobenius reciprocity \cite[Thm.~1.14, p.~22]{Knapp1986}), computed for the discrete series from Blattner's formula \cite[Thm.~(1.3), p.~130]{HechtSchmid1975} and for $A_{\mathfrak q}(\mu)=\mathcal L_S(\C_\mu)$ from Knapp--Vogan's Blattner-type formula \cite[Thm.~5.64, p.~360; (5.108a), p.~376]{KnappVogan1995} (all opened, proved there). Vogan--Zuckerman's character formula on the compact Cartan subgroup \cite[Prop.~6.4, p.~80]{VoganZuckerman1984}, used in earlier drafts, is not used (\cref{p3:gf:ci:Croute}).

\emph{Criterion, ``if''.} Let $\pi'\not\cong\pi_\lambda$ be unitary with this infinitesimal character. If $\pi'$ is a discrete series, Step~1 gives
$0$. Otherwise $\pi'=A_{\mathfrak q}(\mu)$ has a block $B_i$ with $p_i,q_i\ge1$; it lies in a run of consecutive entries, on which $\varepsilon$ is
constant by hypothesis, so $\varepsilon$ is not a constituent (Step~3) and $n_{\pi_\lambda}(\pi')=0$.
\emph{``Only if''.} If $\{x,x-1\}$ are entries with $\varepsilon(x)\ne\varepsilon(x-1)$, take the block $\{x,x-1\}$ with signature $(1,1)$ and all other
entries as singleton blocks with the signs of $\varepsilon$; the resulting $A_{\mathfrak q}(\mu)$ is unitary, non-tempered, and contains $\pi_\lambda$ with
coefficient $-1$.
\end{proof}

\emph{What is needed.} Step~1 of the proof of \cref{p3:lem:pseudo} evaluates $\tr\pi'(\psi)$ for an irreducible unitary $\pi'$; it needs the global
character of $\pi'$ as an integral combination of characters of basic representations in Clozel--Delorme's sense \cite[p.~194]{ClozelDelorme1990}
(induced from a cuspidal parabolic subgroup $P=MAN$ by $\delta\otimes e^\nu\otimes1$, $\delta$ a non-degenerate limit of discrete series of $M$, the
discrete series included, $\nu\in\mathfrak a^*_\C$ arbitrary), since their Corollaire controls exactly these. Statement~(C) (Part~III) needs
the same expansion in $\mathcal K_\lambda$, at the regular integral $\lambda$ of \cref{p3:lem:pseudo}, in the form: every term that is not a discrete
series is a module $U(P,\sigma,\nu)$ with $A\ne1$, $\sigma$ irreducible unitary, of finite length with infinitesimal character $\lambda$ (the hypotheses
of \cref{p3:gf:vz64:ind}). \Cref{p3:gf:gen} gives both. It is the theorem of Harish-Chandra and Zuckerman quoted in \cite[\S5.2, p.~212]{ClozelDelorme1990}
and set as \cite[Ch.~X, \S10, Problem~2, p.~383]{Knapp1986}; we prove it for $G=\U(p,q)$ from the Langlands classification, following the
hint of that problem, and Knapp--Zuckerman's classification of tempered representations. Regularity of the infinitesimal character is used at one
place only, part~(iii).

\emph{Conventions.} $G=\U(p,q)$, $K=G\cap\U(n)$, $\theta(g)=(g^*)^{-1}$, $\mathfrak g_0=\mathfrak k_0\oplus\mathfrak p_0$, as in Step~2. $G$ is linear connected
reductive with compact centre, so the standing assumptions of \cite[\S VIII.7, p.~226]{Knapp1986} and of \cite[\S2, p.~399]{KnappZuckerman1982} hold
($G$ is connected by the polar decomposition; it is a closed subgroup of $\mathrm{GL}_n(\C)$ stable under $g\mapsto g^*$; its centre is $\U(1)$). Parabolic
subgroups $S=MAN$, their Langlands decompositions and $M=Z_K(\mathfrak a_0)M_0$ are as in \cite[pp.~132--133]{Knapp1986}; $U(S,\sigma,\nu)$, its compact
picture, and the intertwining operator $A(\bar S:S:\sigma:\nu)$ (given by integration over $\bar N$ on the right, so commuting with left translation
by $K$) are as in \cite[\S\S VII.1, VII.11, pp.~168--170, 196--198]{Knapp1986}; a representation is a continuous representation on a Hilbert space
with $K$ acting unitarily, admissible and irreducible as in \cite[pp.~207, 212]{Knapp1986}, ``equivalent'' for admissible representations means
infinitesimally equivalent, and tempered is meant in Knapp's sense \cite[p.~198]{Knapp1986} (which implies $K$-finite matrix coefficients in
$L^{2+\epsilon}$ for every $\epsilon>0$, ibid., property~(1), which is Knapp--Zuckerman's sense, \cite[p.~389]{KnappZuckerman1982}). For an admissible
representation $V$ of finite length with infinitesimal character $\chi$, $[V]$ is the class of its $(\mathfrak g,K)$-module of $K$-finite vectors in the
Grothendieck group $\mathcal K_\chi$ of $(\mathfrak g,K)$-modules of finite length with infinitesimal character $\chi$ (for $\chi=\lambda$ this is the
$\mathcal K_\lambda$ of statement~(C)), and $\Theta_V$ its global character when it has one \cite[p.~333]{Knapp1986}.

\begin{proposition}[\AnalysisTag{REP}\enspace Expansion in basic representations]\label{p3:gf:gen}
Let $X$ be an irreducible admissible representation of $G$ (for instance an irreducible unitary one, \cite[Thm.~8.1, p.~205]{Knapp1986}) with
infinitesimal character $\chi$. There are finitely many basic representations $B_i=U(P_i,\delta_i,\nu_i)$, $P_i=M_iA_iN_i$ a cuspidal parabolic
subgroup of $G$, $\delta_i$ an irreducible unitary representation of $M_i$ which is a discrete series or a non-degenerate limit of discrete series in the
sense of \cite[\S\S1, 3, 12, pp.~394--397, 405--406, 473]{KnappZuckerman1982}, $\nu_i\in(\mathfrak a_i)^*_\C$, each of finite length with infinitesimal
character $\chi$, and integers $m_i$, such that
\begin{enumerate}[label=(\roman*)]
\item $\Theta_X=\sum_im_i\Theta_{B_i}$;
\item $[X]=\sum_im_i[B_i]$ in $\mathcal K_\chi$;
\item if $\chi$ is regular, every $B_i$ with $P_i=G$ is a discrete series of $G$ with infinitesimal character $\chi$.
\end{enumerate}
In particular, for $\chi$ the infinitesimal character of a regular integral parameter $\lambda$ as in \cref{p3:lem:pseudo},
$[X]=\sum_\varepsilon n_\varepsilon[\pi_{\lambda,\varepsilon}]+\sum_{i:P_i\ne G}m_i[B_i]$ and $\Theta_X=\sum_\varepsilon n_\varepsilon\Theta_{\pi_{\lambda,\varepsilon}}+
\sum_{i:P_i\ne G}m_i\Theta_{B_i}$, with $n_\varepsilon=\sum\{m_i:P_i=G,\ \delta_i\cong\pi_{\lambda,\varepsilon}\}$, and each $B_i$ with $P_i\ne G$ satisfies the
hypotheses of \cref{p3:gf:vz64:ind} ($A_i\ne1$, $\delta_i$ irreducible unitary, finite length, infinitesimal character $\lambda$).
\end{proposition}

\emph{Idea of the proof.} By the Langlands classification $X$ is the unique irreducible quotient $J(S,\omega,\nu)$ of a standard representation
$U(S,\omega,\nu)$, $\omega$ tempered; the other constituents of $U(S,\omega,\nu)$ lie in the kernel of the intertwining operator, and their Langlands
parameters have strictly smaller $|\mathrm{Re}\,\nu|$ (\cref{p3:gf:gen:dec}: Knapp's comparison of exponents, and Langlands' asymptotic limit in the
case of equal real parts). Induction over the finitely many irreducibles with infinitesimal character $\chi$ expresses $X$ through standard
representations; each of these is a basic representation, by Knapp--Zuckerman's classification of the tempered representations of $M$ and induction in
stages (\cref{p3:gf:gen:basic}).

\begin{lemma}[\NumberTag{LIN}\enspace Levi factors]\label{p3:gf:gen:M}
Let $S_p=M_pA_pN_p$ be the minimal parabolic subgroup fixed in the proof, and $S=MAN\supseteq S_p$ a parabolic subgroup of $G$ with Lie algebra
$\mathfrak s_0=\mathfrak m_0\oplus\mathfrak a_0\oplus\mathfrak n_0$ \cite[pp.~132--133]{Knapp1986}.
\begin{enumerate}[label=(\alph*)]
\item There is $H_S\in\mathfrak a_0$ such that $\mathfrak s_0$, resp.\ $\mathfrak n_0$, is the sum of the eigenspaces of $\operatorname{ad}H_S$ on $\mathfrak g_0$ with eigenvalue $\ge0$, resp.\ $>0$,
 and $\mathfrak m_0\oplus\mathfrak a_0=Z_{\mathfrak g_0}(H_S)=Z_{\mathfrak g_0}(\mathfrak a_0)$.
\item $M=M_0$; $M$ is a linear connected reductive group with compact centre \cite[p.~3]{Knapp1986} and a faithful matrix representation; and
 $|\det\mathrm{Ad}(m)|_{\mathfrak n_0}|=1$ for $m\in M$.
\item $MAN$ is the group of real points of the parabolic $\R$-subgroup of $\U(p,q)$ stabilising the flag $F_c=\bigoplus_{d\ge c}V_d$, $V_d$ the eigenspaces of $H_S$
 on $\C^n$; its Levi factor $MA=Z_G(\mathfrak a_0)$ is selfadjoint and its unipotent radical is $N$.
\item If $P$ is any parabolic subgroup of $G$ \cite[p.~132]{Knapp1986}, containing $gS_pg^{-1}$ for some $g\in G$, with Langlands decomposition
 $P=M_PA_PN_P$ \cite[p.~133]{Knapp1986}, and $A_P=1$, then $P=G$.
\end{enumerate}
\end{lemma}

\begin{proof}
From \cite[pp.~3, 132--133]{Knapp1986} we use only definitions: $\mathfrak m_0\oplus\mathfrak a_0=\mathfrak s_0\cap\theta\mathfrak s_0$, $\mathfrak a_0=\mathfrak p_0\cap$ (centre of $\mathfrak m_0\oplus\mathfrak a_0$), $\mathfrak m_0$
and $\mathfrak n_0$ the orthocomplements of $\mathfrak a_0$ in $\mathfrak m_0\oplus\mathfrak a_0$ and of $\mathfrak m_0\oplus\mathfrak a_0$ in $\mathfrak s_0$ for $\langle X,Y\rangle=\mathrm{Re}\,\mathrm{tr}(XY^*)$ (this is p.~133 (i)--(iii)),
$M_0$ the analytic subgroup with Lie algebra $\mathfrak m_0$, $M=Z_K(\mathfrak a_0)M_0$.
\emph{The minimal parabolic subgroup.} Say $q\le p$ (otherwise exchange the roles of $\C^p$ and $\C^q$), $r=q$; with $u_i$, $v_i$ the standard bases of $\C^p\times0$, $0\times\C^q$
put $e_i=(u_i+v_i)/\sqrt2$, $f_i=(u_i-v_i)/\sqrt2$ ($i\le r$), $w_a=u_{r+a}$, $W=\mathrm{span}(w_a)$. For $\langle v,w\rangle_J=w^*Jv$, $\langle e_i,f_j\rangle_J=\delta_{ij}$, $\langle w_a,w_b\rangle_J=\delta_{ab}$, and
the other pairings of these vectors vanish. Write matrices in the basis $\mathcal B=(e_1,\dots,e_r,w_1,\dots,w_{p-r},f_r,\dots,f_1)$; for $x\in\mathcal B$ let $x^*$ be the vector
paired with it ($e_i^*=f_i$, $w_a^*=w_a$). Let $\mathfrak a_p$ consist of the $\mathrm{diag}(t_1,\dots,t_r,0,\dots,0,-t_r,\dots,-t_1)$, $t_i\in\R$: they lie in $\mathfrak g_0$ and are Hermitian
($u_i\mapsto t_iv_i$, $v_i\mapsto t_iu_i$). An element of $\mathfrak g_0$ commuting with $\mathfrak a_p$ acts by some $c_i\in\C$ on $e_i$, by $-\bar c_i$ on $f_i$, and by an element of
$\mathfrak u(W)$ on $W$; it is Hermitian only if all $c_i$ are real and its $W$-part is $0$. So $\mathfrak a_p$ is maximal abelian in $\mathfrak p_0$, and $\mathfrak m_p=Z_{\mathfrak k_0}(\mathfrak a_p)$ is given by
$c_i\in i\R$. We fix $S_p$ by these data and the positive system of restricted roots positive on $H_0=\mathrm{diag}(r,\dots,1,0,\dots,0,-1,\dots,-r)$, which is regular.
\emph{Gradings.} For Hermitian $H\in\mathfrak g_0$ let $\mathfrak s_H$ be the sum of the eigenspaces of $\operatorname{ad}H$ on $\mathfrak g_0$ with eigenvalue $\ge0$. The block of a matrix
mapping the $d$-eigenspace of $H$ to the $d'$-eigenspace is the component in the eigenvalue $d'-d$ of $\operatorname{ad}H$, so the complexification of
$\mathfrak s_H$ in $\mathfrak g_0\otimes\C=\mathfrak{gl}_n(\C)$ consists of the $X$ with $XF_c(H)\subseteq F_c(H)$ for all $c$; also $\theta\mathfrak s_H=\mathfrak s_{-H}$, so $\mathfrak s_H\cap\theta\mathfrak s_H=Z_{\mathfrak g_0}(H)$.
By construction $\mathfrak m_p\oplus\mathfrak a_p\oplus\mathfrak n_p=\mathfrak s_{H_0}$, and as the eigenvalues of $H_0$ do not increase along $\mathcal B$, its complexification contains every matrix
unit $E_{xy}$ with $x$ not after $y$ in $\mathcal B$.
\emph{(a).} Let $\mathfrak s=\mathfrak s_0\otimes\C\subseteq\mathfrak{gl}_n(\C)$. The diagonal elements $\mathfrak t\oplus\mathfrak a_p$ of $\mathfrak g_0$ ($c_i\in\C$, and $i\tau_a$ on $w_a$ for an orthonormal
basis $w_a$ chosen to diagonalise a maximal torus $\mathfrak t\cap\mathfrak u(W)$; $\mathfrak t\subseteq\mathfrak m_p$) have real dimension $n$, so their complexification is all diagonal matrices; it lies
in $\mathfrak s$, so $\mathfrak s$ is spanned by the diagonal matrices and the $E_{xy}$ it contains. Write $x\preceq y$ if $x=y$ or $E_{xy}\in\mathfrak s$. This relation contains the order
of $\mathcal B$ and is transitive ($[E_{xy},E_{yz}]=E_{xz}$ for $x\ne z$); hence $x\sim y$ ($x\preceq y\preceq x$) has intervals $I_1<\dots<I_k$ of $\mathcal B$ as classes, and $x\preceq y$ if and only if
the class of $x$ is not after that of $y$ (if $x\preceq y$ with $y$ before $x$ then $x\sim y$; if $x\sim y$ and $z$ lies between them then $z\sim x$). The conjugate-linear map
$X\mapsto-X^\sharp$ ($\sharp$ the adjoint for $\langle\,,\rangle_J$) fixes $\mathfrak g_0$, hence preserves $\mathfrak s$, and maps $E_{xy}$ to a non-zero multiple of $E_{y^*x^*}$; so $x\preceq y$ if and only if
$y^*\preceq x^*$. The $w_a$ lie in one class ($\mathfrak u(W)\subseteq\mathfrak m_p$ and $\mathfrak u(W)\otimes\C=\mathfrak{gl}(W)$), and $x\mapsto x^*$ reverses $\mathcal B$ outside $W$, so $I_j^*=I_{k+1-j}$. Let
$H_S$ act on the vectors of $I_j$ by $(k+1)/2-j$: its value on $x^*$ is minus that on $x$, and $0$ on $W$, so $H_S\in\mathfrak a_p$, and $\mathfrak s$ is the complexification of
$\mathfrak s_{H_S}$; hence $\mathfrak s_0=\mathfrak g_0\cap\mathfrak s=\mathfrak s_{H_S}$. Then $\mathfrak m_0\oplus\mathfrak a_0=Z_{\mathfrak g_0}(H_S)$, $\mathfrak n_0$ is the sum of the positive eigenspaces (they are orthogonal to
$Z_{\mathfrak g_0}(H_S)$, $\operatorname{ad}H_S$ being symmetric for $\langle\,,\rangle$), $H_S$ is central in $Z_{\mathfrak g_0}(H_S)$ and Hermitian, so $H_S\in\mathfrak a_0$; thus $Z_{\mathfrak g_0}(\mathfrak a_0)\subseteq Z_{\mathfrak g_0}(H_S)$, and
conversely since $\mathfrak a_0$ is central in $Z_{\mathfrak g_0}(H_S)$.
\emph{(b).} The elements of $\mathfrak a_0\subseteq\mathfrak p_0$ are Hermitian matrices, so $\mathfrak a_0$ is a commuting family of diagonalisable endomorphisms of $\C^n$ with real
eigenvalues; let $\C^n=\bigoplus_\xi V_\xi$ be its joint eigenspace decomposition ($\xi\in\mathfrak a_0^*$), orthogonal for the standard inner product. For $H\in\mathfrak a_0$,
$\langle Hv,w\rangle_J=-\langle v,Hw\rangle_J$, so $\langle V_\xi,V_\eta\rangle_J=0$ unless $\eta=-\xi$; the form pairs $V_\xi$ and $V_{-\xi}$ non-degenerately and is non-degenerate on $V_0$. An
element of $G$ centralises $\mathfrak a_0$ if and only if it preserves every $V_\xi$; choosing $\Xi^+$ with $\Xi^+\sqcup-\Xi^+$ the non-zero weights,
$g\mapsto\bigl((g|_{V_\xi})_{\xi\in\Xi^+},g|_{V_0}\bigr)$ is an isomorphism of topological groups from $Z_G(\mathfrak a_0)$ onto $\prod_{\xi\in\Xi^+}\mathrm{GL}(V_\xi)\times\U(V_0,\langle\,,\rangle_J)$ (on $V_{-\xi}$, $g$ is
the inverse adjoint of $g|_{V_\xi}$ for the pairing). Each factor is connected, so $Z_G(\mathfrak a_0)$ is. If $g\in Z_G(\mathfrak a_0)$ and $g=k\exp X$ is its polar decomposition, then
$g^*g=\exp2X$ commutes with $\mathfrak a_0$, hence so do $\exp X$ and $k$; so $g\mapsto k$ is a continuous retraction of $Z_G(\mathfrak a_0)$ onto $Z_K(\mathfrak a_0)$, which is therefore
connected, with Lie algebra $\mathfrak k_0\cap(\mathfrak m_0\oplus\mathfrak a_0)\subseteq\mathfrak m_0$ by (a) (if $X=Y+Z\in\mathfrak k_0$, $Y\in\mathfrak m_0$, $Z\in\mathfrak a_0$, then $X=\theta X=\theta Y-Z$ and $\theta\mathfrak m_0=\mathfrak m_0$, as
$\mathfrak m_0$ is the orthocomplement of $\mathfrak a_0$ in the $\theta$-stable $Z_{\mathfrak g_0}(H_S)$ for the $\theta$-invariant $\langle\,,\rangle$; so $Z=0$). Hence $Z_K(\mathfrak a_0)\subseteq M_0$ and $M=M_0$. An
element of $\mathfrak a_0$ is central in $Z_{\mathfrak g_0}(\mathfrak a_0)\cong\prod_\xi\mathfrak{gl}(V_\xi)\times\mathfrak u(V_0)$ and Hermitian, so it is a real scalar $c_\xi$ on each $V_\xi$ ($\xi\in\Xi^+$), $-c_\xi$ on
$V_{-\xi}$, $0$ on $V_0$, and all these lie in $\mathfrak a_0$. For $X\in Z_{\mathfrak g_0}(\mathfrak a_0)$, $\mathrm{tr}\,X|_{V_{-\xi}}=-\overline{\mathrm{tr}\,X|_{V_\xi}}$, so $\langle X,Y\rangle=2\sum_\xi c_\xi\,\mathrm{Re}\,\mathrm{tr}\,X|_{V_\xi}$ for
such $Y$; hence $\mathfrak m_0\cong\prod_\xi\{X:\mathrm{Re}\,\mathrm{tr}\,X=0\}\times\mathfrak u(V_0)$ and $M=M_0\cong\prod_\xi\{g\in\mathrm{GL}(V_\xi):|\det g|=1\}\times\U(V_0)$, a closed connected subgroup of
$\mathrm{GL}_n(\C)$, stable under $g\mapsto g^*$ (which preserves $Z_G(\mathfrak a_0)$ and each $|\det g|_{V_\xi}|$, the $V_\xi$ being orthogonal), with centre the scalars of modulus~$1$ on each
$V_\xi$ and on $V_0$, a compact group. Finally $\mathfrak n_0\otimes\C=\bigoplus\mathrm{Hom}(V_\eta,V_\xi)$ over the pairs with $\xi(H_S)>\eta(H_S)$ (by (a) and the gradings paragraph), on which
$m\in M$ acts by $X\mapsto m_\xi Xm_\eta^{-1}$, of determinant of modulus $|\det m_\xi|^{\dim V_\eta}|\det m_\eta|^{-\dim V_\xi}=1$.
\emph{(c).} By (b), $MA\cong\prod_\xi\mathrm{GL}(V_\xi)\times\U(V_0)=Z_G(\mathfrak a_0)$; this equals $Z_G(H_S)$, both being connected (the argument of (b) applies to $H_S$) with Lie
algebra $Z_{\mathfrak g_0}(H_S)$. As $\langle V_d,V_{d'}\rangle_J=0$ unless $d'=-d$, $F_c^{\perp}=F_{>-c}$; so the stabiliser of the flag in $\mathrm{GL}_n(\C)$, a parabolic subgroup, is stable under the
real structure of $\U(p,q)$, i.e.\ defined over $\R$. Its real points $P$ contain $Z_G(H_S)$ and $N=\exp\mathfrak n_0$. If $g\in P$, the map $\ell(g)$ induced on
$\bigoplus_cF_c/F_{>c}\cong\bigoplus_cV_c$ preserves $\langle\,,\rangle_J$ (since $F_{>c}\perp F_{-c}$) and commutes with $H_S$, so $\ell(g)\in Z_G(H_S)$; $u=\ell(g)^{-1}g\in G$ acts trivially on each $F_c/F_{>c}$, so
it is unipotent and $\log u\in\mathfrak g_0$ raises the flag, i.e.\ $\log u\in\mathfrak n_0$. Hence $P=Z_G(\mathfrak a_0)N=MAN$, with Levi factor $Z_G(\mathfrak a_0)$ (selfadjoint) and unipotent radical $N$.
\emph{(d).} Let $\mathfrak s'_0$ be the Lie algebra of $P$ and $\mathfrak s'=\mathfrak s'_0\otimes\C$; it contains $g\,(\mathfrak s_p\otimes\C)\,g^{-1}$, $\mathfrak s_p$ the Lie algebra of $S_p$. As $g$ preserves
$\langle\,,\rangle_J$, the basis $g\mathcal B$ has the pairing pattern of $\mathcal B$ ($(gx)^*=g(x^*)$), and $(gXg^{-1})^\sharp=gX^\sharp g^{-1}$. So the argument of (a), with $g\mathcal B$, $gE_{xy}g^{-1}$,
$\mathrm{Ad}(g)(\mathfrak t\oplus\mathfrak a_p)$ and $\mathrm{Ad}(g)\mathfrak u(W)$ in place of $\mathcal B$, $E_{xy}$, $\mathfrak t\oplus\mathfrak a_p$ and $\mathfrak u(W)$, gives intervals $I_1<\dots<I_k$ of $\mathcal B$ with
$I_j^*=I_{k+1-j}$ such that $\mathfrak s'$ is the stabiliser of the flag $F'_j=\mathrm{span}\,g(I_1\cup\dots\cup I_j)$, $0\le j\le k$; and $(F'_j)^{\perp_J}=F'_{k-j}$. The $J$-orthogonal of a
subspace $F$ is $J(F^\perp)$, $\perp$ the standard orthocomplement; so $(F'_{j-1})^\perp=JF'_{k+1-j}$, and $V'_j=F'_j\cap(F'_{j-1})^\perp=F'_j\cap JF'_{k+1-j}$ satisfies
$\C^n=\bigoplus_jV'_j$ orthogonally, $F'_j=V'_1\oplus\dots\oplus V'_j$, $JV'_j=V'_{k+1-j}$. With $Q_j$ the orthogonal projection onto $V'_j$, $H'=\sum_j\bigl(\tfrac{k+1}2-j\bigr)Q_j$ is
Hermitian, $JH'J=-H'$ (as $JQ_jJ=Q_{k+1-j}$), so $H'\in\mathfrak g_0\cap\mathfrak p_0$; its flag $(F_c(H'))_c$ of the gradings paragraph is $(F'_j)_j$, so $\mathfrak s'_0=\mathfrak g_0\cap\mathfrak s'=\mathfrak s_{H'}$
and $\mathfrak s'_0\cap\theta\mathfrak s'_0=Z_{\mathfrak g_0}(H')$, in whose centre $H'$ lies. Hence $H'$ lies in the Lie algebra $\mathfrak a_P$ of $A_P$ \cite[p.~133]{Knapp1986}. If $A_P=1$, then
$H'=0$, so $k=1$, $\mathfrak s'_0=\mathfrak g_0$, and the closed subgroup $P$ of the connected group $G$ is $G$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Characters and classes]\label{p3:gf:gen:add}
Let $H$ be $G$ or $M$ as in \cref{p3:gf:gen:M}, and $V$ an admissible representation of $H$ with an infinitesimal character $\chi$.
\begin{enumerate}[label=(\alph*)]
\item $V$ has a composition series $V=V_1\supset V_2\supset\dots\supset V_l=0$ by closed invariant subspaces with irreducible quotients, whose
 $(\mathfrak h,K_H)$-modules of $K_H$-finite vectors form a composition series of that of $V$.
\item If $V$ has a global character, then $\Theta_V=\sum_j\Theta_{V_j/V_{j+1}}$; and $[V]=\sum_j[V_j/V_{j+1}]$.
\item If $V$ and $V'$ are two such representations with global characters and $\Theta_V=\Theta_{V'}$, then $[V]=[V']$. In particular, if $\Theta_V$ is
 the character of an irreducible admissible $Y$, then $V$ is irreducible and equivalent to $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \cite[Cor.~10.38, p.~372]{Knapp1986} together with the correspondence between closed invariant subspaces and $(\mathfrak h,K_H)$-submodules of
$K_H$-finite vectors \cite[Cor.~8.10, p.~212]{Knapp1986} (for a closed invariant $W\subset V$, the $K_H$-finite vectors of $V/W$, realised on
$W^\perp$, are the image of those of $V$, with kernel those of $W$). (b) For $f\in C^\infty_c(H)$ and a closed invariant $W\subset V$, the trace-class
operator $V(f)$ preserves $W$, so in an orthonormal basis adapted to $W\oplus W^\perp$ its trace is $\tr(V(f)|_W)+\tr(P_{W^\perp}V(f)|_{W^\perp})$, the
traces of $f$ on $W$ and on $V/W$; induction on $l$ gives the first identity, and (a) the second. (c) By (b) both characters are sums of characters of
irreducible admissible representations, and both classes the corresponding sums of classes; the characters of inequivalent irreducible admissible
representations are linearly independent \cite[Thm.~10.6, p.~336]{Knapp1986}, and equivalent ones have equal characters \cite[Prop.~10.5, p.~336]{Knapp1986},
so the two multisets of constituents agree up to equivalence. If $\Theta_V=\Theta_Y$, the multiset is $\{Y\}$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The other constituents are smaller]\label{p3:gf:gen:dec}
Let $S_p=M_pA_pN_p$ be the minimal parabolic subgroup of \cref{p3:gf:gen:M} (Knapp's Theorem~8.54 and Proposition~8.61 are used with this choice), and for a parabolic $S=MAN\supseteq S_p$ extend linear forms on $\mathfrak a_0$ by $0$ on
$\mathfrak a_M=\mathfrak a_{p}\cap\mathfrak m_0$, with the norm $|\cdot|$ on $\mathfrak a_p^*$ of \cite[\S VIII.15]{Knapp1986}. Let $S=MAN\supseteq S_p$, $\omega$ irreducible
tempered of $M$, $\nu\in\mathfrak a^*_\C$ with $\mathrm{Re}\,\nu$ in the open positive Weyl chamber, and $Y$ an irreducible subquotient of $U(S,\omega,\nu)$
whose $K$-finite vectors are a subquotient of $\ker A(\bar S:S:\omega:\nu)$. If $(S'',\omega'',\nu'')$ are the Langlands parameters of $Y$
\cite[Thm.~8.54, p.~267]{Knapp1986}, then $|\mathrm{Re}\,\nu''|<|\mathrm{Re}\,\nu|$.
\end{lemma}

\begin{proof}
Write $U=U(S,\omega,\nu)$, $A=A(\bar S:S:\omega:\nu)$ on the $K$-finite vectors $U_K$, and $\overline{\ker A}$ for the closure of $\ker A$ in $U$, a
closed invariant subspace with $K$-finite vectors $\ker A$ \cite[Cor.~8.10]{Knapp1986}. By hypothesis $Y$ is equivalent to $V_1/V_2$ for closed
invariant subspaces $V_2\subset V_1\subset\overline{\ker A}$; realise it on $R=V_1\cap V_2^\perp$. If $u,v\in R$ are $K$-finite, then
$(Y(x)u,v)=(P_RU(x)u,v)=(U(x)u,v)$ (as $U(x)u\in V_1$ and $v\perp V_2$), and $u,v\in\ker A$. So every $K$-finite matrix coefficient of $Y$ (in any
realisation: \cite[Cor.~8.8, p.~211]{Knapp1986}) is a $K$-finite matrix coefficient $(U(x)u,v)$ with $u,v\in\ker A$.

\emph{(1) $\mathrm{Re}\,\nu''\preceq\mathrm{Re}\,\nu$.} Here $\xi\preceq\eta$ means that $\eta-\xi$ is a non-negative combination of the simple roots
$\alpha_j$ of $(\mathfrak g_0,\mathfrak a_p)$ \cite[p.~270]{Knapp1986}, and $\xi_0$ is the point of the closed cone $\{\sum_jb_j\omega_j:b_j\ge0\}$ closest
to $\xi$ (Lemma~8.55, p.~268; $\langle\omega_j,\alpha_k\rangle=\delta_{jk}$, (8.104), p.~271). The exponents of a representation relative to $S_p$ are those
occurring in the expansions of its $K$-finite matrix coefficients \cite[p.~236]{Knapp1986}; so by the first paragraph and the uniqueness of these expansions \cite[Cor.~B.26, p.~712]{Knapp1986} every exponent of $Y$ is an exponent
of the subrepresentation $\overline{\ker A}$. By \cite[Prop.~8.61(a), p.~274]{Knapp1986} applied to $J(S'',\omega'',\nu'')$, which is equivalent to $Y$
and so has the same exponents (Cor.~8.8), $Y$ has an exponent $\tilde\nu-\rho_p$ with $\tilde\nu|_{\mathfrak a''}=\nu''$, and for it
$(\mathrm{Re}\,\tilde\nu)_0=\mathrm{Re}\,\nu''$ \cite[(8.115)--(8.117), pp.~274--275]{Knapp1986}. By \cite[Prop.~8.61(b)]{Knapp1986} (every exponent of $U$ relative to $S_p$, in particular every exponent of $\overline{\ker A}$), $\mathrm{Re}\,\tilde\nu\preceq\mathrm{Re}\,\nu$;
by \cite[Lemma~8.59, p.~271]{Knapp1986}, $(\mathrm{Re}\,\tilde\nu)_0\preceq(\mathrm{Re}\,\nu)_0=\mathrm{Re}\,\nu$ (the last since $\mathrm{Re}\,\nu=\sum_jb_j\omega_j$ with
$b_j\ge0$, (8.116), p.~275, lies in the cone). Hence $\mathrm{Re}\,\nu''\preceq\mathrm{Re}\,\nu$.

\emph{(2) $|\mathrm{Re}\,\nu''|\le|\mathrm{Re}\,\nu|$, with equality only if $\mathrm{Re}\,\nu''=\mathrm{Re}\,\nu$.} Write $v=\mathrm{Re}\,\nu=\sum_jb_j\omega_j$,
$v''=\mathrm{Re}\,\nu''=\sum_jb''_j\omega_j$ (all $b_j,b''_j\ge0$, (8.116) for both parameters) and $v-v''=\sum_jc_j\alpha_j$ with $c_j\ge0$ by (1). Then
$|v|^2-|v''|^2=\langle v-v'',v+v''\rangle=\sum_jc_j(b_j+b''_j)\ge0$, while $|v-v''|^2=\sum_jc_j(b_j-b''_j)\le\sum_jc_j(b_j+b''_j)$; so equality forces $v=v''$.

\emph{(3) $\mathrm{Re}\,\nu''\ne\mathrm{Re}\,\nu$.} Suppose $\mathrm{Re}\,\nu''=\mathrm{Re}\,\nu$. The real part of the Langlands parameter determines the parabolic
subgroup (the $\alpha_j$ needed to expand it in the $\omega_j$ are those not in $\mathfrak m$, \cite[p.~275]{Knapp1986}), so $S''=S$, with the same $M$, $A$ and
$\rho_A$. Let $U''=U(S,\omega'',\nu'')$, $A''=A(\bar S:S:\omega'':\nu'')$, and realise $J''=J(S,\omega'',\nu'')$ on the quotient $U''/\overline{\ker A''}$
\cite[Thm.~7.24, p.~200; Thm.~7.24', p.~214]{Knapp1986}. \emph{A non-vanishing limit.} $A''\ne0$ on $U''_K$ (its image is equivalent to $J''\ne0$,
Thm.~7.24'); take $f$ $K$-finite with $A''f\ne0$, a function on $K$ in the compact picture, non-zero at some $k_0$; as $A''$ commutes with left
translation by $K$, replacing $f$ by its translate we get $w:=A''f(1)\ne0$. Let $W=(\overline{\ker A''})^\perp$, closed and $K$-invariant. If
$(\omega''(m)w,h(1))=0$ for all $m\in M$ and all $K$-finite $h\in W$, then $h(1)=0$ for these $h$ ($\omega''$ is irreducible, so $\omega''(M)w$ spans a
dense subspace), hence $h(k)=(U''(k)^{-1}h)(1)=0$ for $k\in K$, i.e.\ $W$ has no non-zero $K$-finite vector, so $W=0$, $\ker A''$ is dense and equals
$U''_K$ (Cor.~8.10), a contradiction. So there are $m\in M$ and a $K$-finite $h\in W$ with $(\omega''(m)A''f(1),h(1))\ne0$. The function
$F(x)=(U''(x)f,h)$ is a $K$-finite matrix coefficient of $J''$ (it is the coefficient of the images of $f$ and $h$, $h$ being orthogonal to
$\overline{\ker A''}$), and by \cite[Lemma~7.23, p.~198]{Knapp1986}, in the form proved after this proof for non-minimal $S$ (with a constant $c>0$ depending only on the normalisation of $d\bar n$),
\[
\lim_{a\to\infty,\,S}e^{-(\nu''-\rho_A)\log a}F(ma)=c\,(\omega''(m)A''f(1),h(1))\ne0 .
\]
\emph{The same function in $\ker A$.} $J''$ is equivalent to $Y$, so by the first paragraph $F(x)=(U(x)u,v)$ with $u,v\in\ker A$ $K$-finite, and by
Lemma~7.23 for $U$ (same form, same $c$), $\lim e^{-(\nu-\rho_A)\log a}F(ma)=c\,(\omega(m)Au(1),v(1))=0$. Since $\mathrm{Re}\,\nu''=\mathrm{Re}\,\nu$,
$|e^{-(\nu''-\rho_A)\log a}F(ma)|=|e^{-(\nu-\rho_A)\log a}F(ma)|$ for all $a$, so the first limit is $0$ too: a contradiction. With (2), the lemma follows.
\end{proof}

\emph{Lemma~7.23 of \cite{Knapp1986} for non-minimal $S$.} Knapp's proof (pp.~198--200) justifies the interchange of limit and integral only for a
minimal parabolic subgroup and refers for the general case to Langlands' Lemma~3.12 and to Harish-Chandra's Lemma~20.1 in \emph{Harmonic analysis on
real reductive groups~II}, Invent. Math.~36 (1976) (Notes, p.~726). We take it from \cite[\S3, Lemma~3.12]{Langlands1989}, whose statement and proof we
read in a retyped copy of the 1973 preprint. There $P$ is a parabolic subgroup over~$\R$ with selfadjoint Levi factor $L$, $\bar N$ the unipotent radical of
the opposite parabolic subgroup, $\rho,\rho^*$ irreducible quasi-simple representations of $L$ on $V,V^*$ with an invariant pairing $\langle\,,\rangle$,
$\delta_P(p)=|\det\mathrm{Ad}(p)|_{\mathfrak n_0}|^{1/2}$, $I(V)$ the space of continuous $\varphi:G\to V$ with $\varphi(pg)=\delta_P(p)\rho(p)\varphi(g)$, $I_\rho$ right translation, and
$\langle\varphi,\psi\rangle=\int_K\langle\varphi(k),\psi(k)\rangle\,dk$ on $I(V)\times I(V^*)$. Under the hypotheses of his Lemmas~3.8 and~3.10 --- $|\langle\rho(l)v,v^*\rangle|\le c'\pi_\lambda(l)\Xi_L(l)$ for
$K\cap L$-finite $v,v^*$, with $\pi_\lambda$ the positive character of $L$ attached to some $\lambda\in D(P)^+$, i.e.\ $\langle\lambda,\alpha^\vee\rangle>0$ for the roots $\alpha$ in $N$ --- it states:
for $K$-finite $\varphi\in I(V)$, $\psi\in I(V^*)$ and $l\in L$, $\langle I_\rho(al)\varphi,\psi\rangle=\delta_P^{-1}(a)\{\zeta'_\rho(a)M(\varphi,\psi(1),l)+o(\pi_\lambda(a))\}$ as $a\to\infty$ in $A^+(P)$ (every root
in $N$ tending to infinity), where $\rho(a)=\zeta'_\rho(a)$, $|\zeta'_\rho(a)|=\pi_\lambda(a)$ on the split component $A(P)$, and $M(\varphi,v^*;g)=\int_{\bar N}\langle\varphi(\bar ng),v^*\rangle\,d\bar n$.
By \cref{p3:gf:gen:M}(c), for $S=MAN\supseteq S_p$ Knapp's $MAN$ is such a $P(\R)$, with $L=MA$, $A(P)=A$, $\bar N=\theta N$, and $\delta_P(ma)=e^{\rho_A\log a}$
(\cref{p3:gf:gen:M}(b)); the roots of $\mathfrak a_0$ in $\mathfrak n_0$ are the restrictions of the roots in $N$, so $a\to\infty$ in $A^+(P)$ is Knapp's $\lim_{a\to\infty,S}$. Put
$\rho(ma)=\omega(m)e^{\nu\log a}$ on $V=V_\omega$ and $\rho^*(ma)=\omega(m)e^{-\bar\nu\log a}$ on the conjugate space $\bar V$, paired by $\langle v,\bar w\rangle=(v,w)$. The character
$ma\mapsto e^{\mathrm{Re}\,\nu\log a}$ of $L\cong\prod_\xi\mathrm{GL}(V_\xi)\times\U(V_0)$ is $\prod_\xi|\det g_\xi|^{2x_\xi}$ for suitable real $x_\xi$, so it is $\pi_\lambda$ for some $\lambda\in D(P)$, and
$\langle\lambda,\alpha^\vee\rangle$ is a positive multiple of $\langle\mathrm{Re}\,\nu,\alpha|_{\mathfrak a_0}\rangle$, so $\lambda\in D(P)^+$ as $\mathrm{Re}\,\nu$ is in the open positive chamber. Langlands' $\Xi_G(g)=
\int_K\delta_{P_0}(p_0(kg))\,dk$ equals Knapp's $\varphi_0(g)$ of (7.41), p.~185, and $\Xi_L(ma)=\varphi_0^M(m)$; so the hypothesis is Knapp's temperedness of
$\omega$ (p.~198). The map $\varphi(g)=F(g^{-1})$ carries the continuous functions $F$ of the induced picture of $U(S,\omega,\nu)$ (p.~169) bijectively onto $I(V)$,
$U(x)$ to $I_\rho(x)$, and $K$-finite vectors to $K$-finite vectors. For $K$-finite $f,g$ let $\varphi$ correspond to $f$, and let $\psi\in I(\bar V)$ be given by
$\psi(pk)=\delta_P(p)\rho^*(p)g(k^{-1})$ ($p\in P(\R)$, $k\in K$; well defined since $g(k^{-1}u^{-1})=\omega(u)g(k^{-1})$ for $u\in K\cap M$). Then $(U(x)f,g)=\langle I_\rho(x)\varphi,\psi\rangle$,
$\psi(1)=g(1)$, and, substituting $\bar n\mapsto m\bar n^{-1}m^{-1}$ (which preserves $d\bar n$, as $|\det\mathrm{Ad}(m)|_{\bar{\mathfrak n}_0}|=|\det\mathrm{Ad}(\theta m)|_{\mathfrak n_0}|=1$ by \cref{p3:gf:gen:M}(b), $\theta m=(m^*)^{-1}\in M$),
$M(\varphi,\psi(1),m)=c\,(\omega(m)A(\bar S:S:\omega:\nu)f(1),g(1))$ with $A(\bar S:S:\omega:\nu)f(x)=\int_{\bar N}f(x\bar n)\,d\bar n$ ((7.16), p.~175) and $c>0$ the ratio of the two
Haar measures on $\bar N$. As $\delta_P^{-1}(a)\zeta'_\rho(a)=e^{(\nu-\rho_A)\log a}$, Langlands' lemma gives
$\lim_{a\to\infty,S}e^{-(\nu-\rho_A)\log a}(U(ma)f,g)=c\,(\omega(m)A(\bar S:S:\omega:\nu)f(1),g(1))$ for every $S\supseteq S_p$: Lemma~7.23 with the factor $c$, the form used in step~(3).

\begin{lemma}[\NumberTag{AUT}\enspace Induction in stages: the parabolic subgroup]\label{p3:gf:gen:Pprime}
Let $S=MAN\supseteq S_p$ be a parabolic subgroup of $G$ and $H_S$ as in \cref{p3:gf:gen:M}(a). Regard $M$ (linear connected reductive with compact
centre, \cref{p3:gf:gen:M}(b)) with the Cartan involution $\theta|_M$, $K_M=K\cap M$, the restriction of $\langle\,,\rangle$ to $\mathfrak m_0$, and the minimal parabolic
subgroup $S_{M,p}=M_pA_{M,p}N_{M,p}$ given by $\mathfrak a_{M,p}=\mathfrak a_p\cap\mathfrak m_0$ and the restricted roots of $(\mathfrak m_0,\mathfrak a_{M,p})$ positive on the
$\mathfrak a_{M,p}$-component of $H_0$ (as in the proof of \cref{p3:gf:gen:M}); parabolic subgroups of $M$ are taken relative to $S_{M,p}$ \cite[p.~132]{Knapp1986}. Let $P_*=M_*A_*N_*$ be a parabolic
subgroup of $M$, with Lie algebra $\mathfrak p_*=\mathfrak m_*\oplus\mathfrak a_*\oplus\mathfrak n_*$. Then $P'=P_*AN$ is a parabolic subgroup of $G$ whose Langlands
decomposition has $\mathfrak m'=\mathfrak m_*$, $\mathfrak a'=\mathfrak a_*\oplus\mathfrak a_0$, $\mathfrak n'=\mathfrak n_*\oplus\mathfrak n_0$, $M'=M_*$, $A'=A_*A$, $N'=N_*N$; so $P'=M_*(A_*A)(N_*N)$.
If $P_*$ is the cuspidal parabolic subgroup of $M$ built from a $\theta$-stable Cartan subalgebra $\mathfrak h_*$ of $\mathfrak m_0$ and an ordering \cite[p.~134]{Knapp1986},
then $P'$ is the cuspidal parabolic subgroup of $G$ built in the same way from $\mathfrak h_*\oplus\mathfrak a_0$.
\end{lemma}

\begin{proof}
We use from \cref{p3:gf:gen:M} and its proof: $\mathfrak m_0\oplus\mathfrak a_0=Z_{\mathfrak g_0}(H_S)=Z_{\mathfrak g_0}(\mathfrak a_0)$; $\mathfrak n_0$ is the sum of the positive eigenspaces of
$\operatorname{ad}H_S$ and is orthogonal to $Z_{\mathfrak g_0}(H_S)$; $\theta\mathfrak m_0=\mathfrak m_0$ and $\mathfrak m_0\perp\mathfrak a_0$; $\mathfrak m_0$ is an ideal of $Z_{\mathfrak g_0}(H_S)$ (by the description of
$\mathfrak m_0$ in (b), commutators having trace $0$ on each $V_\xi$); $Z_K(\mathfrak a_0)\subseteq M$; $M$ centralises $A$ and normalises $N$, and $MA\cong\prod_\xi\mathrm{GL}(V_\xi)\times\U(V_0)$
is the direct product of $M$ and $A$ (by (b), $A$ acting by positive scalars on each $V_\xi$, $\xi\in\Xi^+$); by (c), $S$ is closed and $N$ is normal in it.
\emph{$S_p$ and $S_{M,p}$.} $\mathfrak a_0$ is central in $Z_{\mathfrak g_0}(H_S)\supseteq\mathfrak a_p$ (as $H_S\in\mathfrak a_p$), so $\mathfrak a_0\subseteq\mathfrak a_p$ by maximality, and
$\mathfrak a_p\subseteq Z_{\mathfrak g_0}(\mathfrak a_0)\cap\mathfrak p_0=(\mathfrak m_0\cap\mathfrak p_0)\oplus\mathfrak a_0$; so $\mathfrak a_p=\mathfrak a_{M,p}\oplus\mathfrak a_0$, and $\mathfrak a_{M,p}$ is maximal abelian in $\mathfrak m_0\cap\mathfrak p_0$
(if $\mathfrak b\supseteq\mathfrak a_{M,p}$ is abelian there, $\mathfrak b\oplus\mathfrak a_0\supseteq\mathfrak a_p$ is abelian in $\mathfrak p_0$). Let $\beta$ be a positive restricted root of $(\mathfrak g_0,\mathfrak a_p)$. As
$\mathfrak g_\beta\subseteq\mathfrak n_p\subseteq\mathfrak s_0$, $\beta(H_S)\ge0$ by (a). If $\beta(H_S)>0$, then $\mathfrak g_\beta\subseteq\mathfrak n_0$. If $\beta(H_S)=0$, then $\mathfrak g_\beta\subseteq Z_{\mathfrak g_0}(\mathfrak a_0)$, so
$\beta|_{\mathfrak a_0}=0$, and $\mathfrak g_\beta\subseteq\mathfrak m_0$ (for $X=Y+Z\in\mathfrak g_\beta$, $Y\in\mathfrak m_0$, $Z\in\mathfrak a_0$, and $H\in\mathfrak a_p$ with $\beta(H)\ne0$, $\beta(H)X=[H,Y]\in\mathfrak m_0$, so $Z=0$). Every
root $\beta$ with $\beta(H_S)>0$ is positive ($-\beta$ positive would give $-\beta(H_S)\ge0$). The roots of $(\mathfrak m_0,\mathfrak a_{M,p})$ are the restrictions of the roots of
$(\mathfrak g_0,\mathfrak a_p)$ vanishing on $\mathfrak a_0$, with the same root spaces (by the same argument), and $\beta(H_0)$ is the value of $\beta$ on the $\mathfrak a_{M,p}$-component of $H_0$. Hence
$\mathfrak n_p=\mathfrak n_{M,p}\oplus\mathfrak n_0$. Also $M_p=Z_K(\mathfrak a_p)\subseteq Z_K(\mathfrak a_0)\subseteq M$, so $M_p=Z_{K_M}(\mathfrak a_{M,p})$ is the $M_p$ of $M$. With $A_p=A_{M,p}A$,
$N_p=N_{M,p}N$ and $A$ commuting with $N_{M,p}\subseteq M$, $S_p=S_{M,p}AN$.
\emph{$P'$ is parabolic.} $P_*$ is closed and contains $mS_{M,p}m^{-1}$ for some $m\in M$. As $M$ centralises $A$ and normalises $N$, $P'=P_*AN$ is a subgroup of $S$
containing $mS_{M,p}ANm^{-1}=mS_pm^{-1}$; it is the preimage of $P_*$ under the continuous homomorphism $S\to S/N\cong MA\to M$, hence closed. So $P'$ is a
parabolic subgroup of $G$ \cite[p.~132]{Knapp1986}, with Lie algebra $\mathfrak p'=\mathfrak p_*\oplus\mathfrak a_0\oplus\mathfrak n_0$.
\emph{Langlands decomposition.} Grade $\mathfrak g_0$ by the eigenvalues of $\operatorname{ad}H_S$; $\theta$ maps the $d$-eigenspace to the $(-d)$-eigenspace. The $0$-part of $\mathfrak p'$ is
$\mathfrak p_*\oplus\mathfrak a_0$ and its other parts are positive, while those of $\theta\mathfrak p'$ are $\theta\mathfrak p_*\oplus\mathfrak a_0$ and negative; as $\mathfrak p_*,\theta\mathfrak p_*\subseteq\mathfrak m_0$,
$\mathfrak p'\cap\theta\mathfrak p'=(\mathfrak p_*\cap\theta\mathfrak p_*)\oplus\mathfrak a_0=\mathfrak m_*\oplus\mathfrak a_*\oplus\mathfrak a_0$ (property (ii) of $P_*$ in $M$). Since $\mathfrak a_0$ commutes with $\mathfrak m_0$, the centre of this
algebra is the centre of $\mathfrak m_*\oplus\mathfrak a_*$ plus $\mathfrak a_0$; as $\theta$ preserves $\mathfrak m_0$ and is $-1$ on $\mathfrak a_0$, its intersection with $\mathfrak p_0$ is $\mathfrak a_*\oplus\mathfrak a_0$
(property (iii) of $P_*$). Finally $\mathfrak m_*\perp\mathfrak a_*$ and $\mathfrak n_*\perp\mathfrak m_*\oplus\mathfrak a_*$ (property (i) of $P_*$), $\mathfrak m_0\perp\mathfrak a_0$, and $\mathfrak n_0\perp Z_{\mathfrak g_0}(H_S)\supseteq\mathfrak p_*\oplus\mathfrak a_0$.
So $\mathfrak p'=\mathfrak m_*\oplus(\mathfrak a_*\oplus\mathfrak a_0)\oplus(\mathfrak n_*\oplus\mathfrak n_0)$ has properties (i)--(iii) of \cite[p.~133]{Knapp1986}, which determine the decomposition. By (5.7)
there, $A'=A_*A$ and $N'=N_*N$ (the analytic subgroups; $N_*N$ is a group as $M$ normalises $N$), $M'_0=M_{*,0}$, and
$Z_K(\mathfrak a')=Z_{Z_K(\mathfrak a_0)}(\mathfrak a_*)=Z_{K_M}(\mathfrak a_*)$ since $Z_K(\mathfrak a_0)\subseteq K\cap M$; so $M'=Z_{K_M}(\mathfrak a_*)M_{*,0}=M_*$. As $A$ commutes with $N_*$,
$P'=M_*A_*N_*AN=M_*(A_*A)(N_*N)$.
\emph{Cuspidal.} Let $\mathfrak a_*=\mathfrak h_*\cap\mathfrak p_0$, $\mathfrak m_*$ the orthocomplement of $\mathfrak a_*$ in $Z_{\mathfrak m_0}(\mathfrak a_*)$, and $\mathfrak n_*$ the sum of the root spaces of
$(\mathfrak m_0,\mathfrak a_*)$ for the roots positive in an ordering given by an ordered basis $Y_1,\dots,Y_s$ of $\mathfrak a_*$ (positive means: the first non-zero value on
$Y_1,\dots,Y_s$ is positive; this is the lexicographic ordering for the dual basis). Put $\mathfrak h'=\mathfrak h_*\oplus\mathfrak a_0$. It is abelian and $\theta$-stable, its elements are commuting sums of skew-Hermitian and Hermitian
matrices, hence semisimple, and its centraliser in $\mathfrak g_0$ lies in $Z_{\mathfrak g_0}(\mathfrak a_0)=\mathfrak m_0\oplus\mathfrak a_0$ and equals $Z_{\mathfrak m_0}(\mathfrak h_*)\oplus\mathfrak a_0=\mathfrak h'$; so
$\mathfrak h'$ is a $\theta$-stable Cartan subalgebra of $\mathfrak g_0$, with $\mathfrak h'\cap\mathfrak p_0=\mathfrak a_*\oplus\mathfrak a_0=\mathfrak a'$. Further $Z_{\mathfrak g_0}(\mathfrak a')=Z_{\mathfrak m_0}(\mathfrak a_*)\oplus\mathfrak a_0$,
in which the orthocomplement of $\mathfrak a'$ is $\mathfrak m_*$. Order $(\mathfrak a')^*$ by the ordered basis $H_S,H_2,\dots,H_t,Y_1,\dots,Y_s$ of $\mathfrak a'$, with $H_S,H_2,\dots,H_t$ a
basis of $\mathfrak a_0$. A root $\beta$ of $(\mathfrak g_0,\mathfrak a')$ with $\beta(H_S)\ne0$ is positive if and only if $\beta(H_S)>0$, and the sum of these root spaces is $\mathfrak n_0$; a root
with $\beta(H_S)=0$ has $\mathfrak g_\beta\subseteq Z_{\mathfrak g_0}(H_S)=Z_{\mathfrak g_0}(\mathfrak a_0)$, so $\beta|_{\mathfrak a_0}=0$, $\mathfrak g_\beta\subseteq\mathfrak m_0$ (as above) is a root space of $(\mathfrak m_0,\mathfrak a_*)$,
and $\beta$ is positive if and only if $\beta|_{\mathfrak a_*}$ is. So the positive root spaces add up to $\mathfrak n_0\oplus\mathfrak n_*=\mathfrak n'$, and the construction of \cite[p.~134]{Knapp1986}
applied to $\mathfrak h'$ and this ordering gives $\mathfrak a'$, $\mathfrak m'$, $\mathfrak n'$, hence, by (5.7) as above, $P'$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Standard representations are basic]\label{p3:gf:gen:basic}
Let $S=MAN\supseteq S_p$ be a parabolic subgroup of $G$ ($S=G$ allowed), $\omega$ an irreducible tempered unitary representation of $M$, and $\nu\in\mathfrak a^*_\C$. There are a
cuspidal parabolic subgroup $P'=M'A'N'$ of $G$ with $A'\supseteq A$, a discrete series or non-degenerate limit of discrete series $\delta$ of $M'$
(irreducible unitary), and $\nu'\in(\mathfrak a')^*_\C$ with $\nu'|_{\mathfrak a}=\nu$, such that $U(S,\omega,\nu)$ is equivalent to $U(P',\delta,\nu')$.
\end{lemma}

\begin{proof}
By \cref{p3:gf:gen:M}, Knapp--Zuckerman's results apply to $M$ (with the minimal parabolic subgroup $S_{M,p}$ of \cref{p3:gf:gen:Pprime}). Every irreducible tempered character of $M$ is basic and can be written with
non-degenerate data \cite[Thm.~14.2, p.~483; Cor.~8.8, p.~443; Cor.~12.2, p.~474]{KnappZuckerman1982}: $\Theta_\omega=\operatorname{ind}_{P_*}^M\Theta^{M_*A_*}(\lambda_*,C_*,\chi_*,\nu_*)$
for a cuspidal parabolic subgroup $P_*=M_*A_*N_*$ of $M$, $\nu_*$ real-valued on $\mathfrak a_*$, and non-degenerate data, the basic character being the
character of the induced representation $\omega_*=U^M(P_*,\delta,i\nu_*)$, $\delta$ the representation of $M_*$ with character $\Theta^{M_*}(\lambda_*,C_*,\chi_*)$
\cite[(3.1), p.~406]{KnappZuckerman1982}, an irreducible unitary discrete series or non-degenerate limit of discrete series (\cite[Thm.~1.1(a),(d), p.~397]{KnappZuckerman1982};
non-degeneracy, defined on p.~473, is a condition on $M_*$ and the data only). The first step of the proof of their Corollary~8.8 is quoted there; it is
\cite[Thm.~8.53, (a)$\Rightarrow$(c), pp.~260--266]{Knapp1986}, as recorded before \cref{p3:lem:espec}. Now $\omega_*$ is admissible \cite[Prop.~8.4, p.~207]{Knapp1986}
with an infinitesimal character \cite[Prop.~8.22, p.~225]{Knapp1986} and a global character \cite[Thm.~10.2, p.~334]{Knapp1986}, and $\Theta_{\omega_*}=\Theta_\omega$,
so by \cref{p3:gf:gen:add}(c) (for $H=M$) $\omega_*$ is irreducible and equivalent to $\omega$; both being unitary, they are unitarily equivalent
\cite[Cor.~9.2, p.~282]{Knapp1986}. Hence $U(S,\omega,\nu)\cong U(S,\omega_*,\nu)$, and by the double induction formula \cite[(7.5), pp.~170--171]{Knapp1986} (the equivalence sends $F$ to $x\mapsto F(x)(1)$, ibid.) (it intertwines the left translations; the equivariance under $m_*a_*n_*an$ follows from $F(xp)(1)=(\omega_*(p)^{-1}F(x))(1)=F(x)(p)$ for $p\in M_*A_*N_*$ and from $\rho_{P'}=\rho_{P_*}+\rho_S$ on $\mathfrak a_*\oplus\mathfrak a$, the elements of $M$ acting on $\mathfrak n$ with determinant of modulus $1$; it is isometric since $\int_K|F(k)(1)|^2dk=\int_K\int_{K\cap M}|F(km)(1)|^2dm\,dk=\int_K\|F(k)\|^2dk$; its inverse is $\Phi\mapsto(x\mapsto(m\mapsto\Phi(xm)))$)
$U(S,\omega_*,\nu)\cong U(P',\delta,i\nu_*+\nu)$ with $P'=M_*(A_*A)(N_*N)$, a cuspidal parabolic subgroup of $G$ with this Langlands decomposition by \cref{p3:gf:gen:Pprime}. Put $\nu'=i\nu_*+\nu$.
\end{proof}

\begin{proof}[Proof of \cref{p3:gf:gen}]
\emph{Induction.} By \cite[Cor.~10.37, p.~372]{Knapp1986} there are finitely many irreducible admissible representations with infinitesimal character
$\chi$ up to equivalence, and each has unique Langlands parameters \cite[Thm.~8.54]{Knapp1986}; so the numbers $|\mathrm{Re}\,\nu(Y)|$, $\nu(Y)$ the
$\nu$-parameter of $Y$, form a finite set as $Y$ runs over them, and we may argue by induction on $|\mathrm{Re}\,\nu(X)|$ in this set. Let $(S,\omega,\nu)$
be the Langlands parameters of $X$, so that $X$ is equivalent to $J=J(S,\omega,\nu)$, the unique irreducible quotient of $U=U(S,\omega,\nu)$, realised on
$U/\overline{\ker A}$ (Thm.~7.24, 7.24'). $U$ is admissible (Prop.~8.4), has infinitesimal character $\chi$ (Prop.~8.22, and $J$ is a quotient of $U$) and a
global character (Thm.~10.2). Refine $U\supset\overline{\ker A}\supset0$ to a composition series (\cref{p3:gf:gen:add}(a), applied to $\overline{\ker A}$); its
quotients are $J$, once, and irreducible $Y_1,\dots,Y_r$ (with repetitions) as in \cref{p3:gf:gen:dec}, which have infinitesimal character $\chi$ and
$|\mathrm{Re}\,\nu(Y_k)|<|\mathrm{Re}\,\nu|$. By \cref{p3:gf:gen:add}(b) and Prop.~10.5,
\[
\Theta_X=\Theta_U-\sum_k\Theta_{Y_k},\qquad[X]=[U]-\sum_k[Y_k],
\]
and by induction each $Y_k$ has expansions (i), (ii). (If $|\mathrm{Re}\,\nu|$ is the least value, there are no $Y_k$.) It remains to expand $U$: by
\cref{p3:gf:gen:basic}, $U$ is equivalent to a basic representation $B=U(P',\delta,\nu')$, which therefore has finite length, infinitesimal character
$\chi$, $\Theta_B=\Theta_U$ (Prop.~10.5) and $[B]=[U]$. This proves (i) and (ii). If $S\ne G$, then $\mathfrak a\ne0$ (if $\mathfrak a=0$, then
$\mathfrak m_0=Z_{\mathfrak g_0}(0)=\mathfrak g_0$ by \cref{p3:gf:gen:M}(a) and $S\supseteq M_0=G$), so $A'\supseteq A\ne1$ and $P'\ne G$. Hence a $B_i$ with $P_i=G$ arises only
for $S=G$, i.e.\ for a tempered $X$ itself (then $U=X$), with $B_i=\delta$ a discrete series or non-degenerate limit of discrete series of $G$.

\emph{(iii) Use of regularity.} Let $\chi$ be regular, and $B_i=\delta$ as just said, with character $\Theta^G(\lambda',C,\chi')$ in the notation of
\cite[pp.~394--397]{KnappZuckerman1982} ($G$ connected, so $G=G_0$ there). If $\lambda'$ were singular, $\delta$ would be the module (1.10) there,
$\psi^{\lambda'+\mu}_{\lambda'}(\pi^{G}(\lambda'+\mu))$, which by its construction (1.8) (the projection $p_{\lambda'}$ according to infinitesimal character, p.~396)
has infinitesimal character $\lambda'$; since $\delta\cong X$ has infinitesimal character $\chi$, which is determined up to the Weyl group
\cite[Prop.~8.20, p.~224]{Knapp1986}, and regularity is invariant under it, $\lambda'$ would be regular, a contradiction. So $\lambda'$ is nonsingular, and
$\Theta^G(\lambda',C,\chi')$ is by definition \cite[pp.~394--395]{KnappZuckerman1982} the character of the discrete series with Harish-Chandra parameter
$\lambda'$; by \cref{p3:gf:gen:add}(c) $\delta$ is that discrete series.

\emph{The consequence for regular integral $\lambda$.} A discrete series of $G$ with infinitesimal character $\lambda$ has Harish-Chandra parameter
$\lambda'$ with the infinitesimal character of $\lambda'$ equal to that of $\lambda$ (the infinitesimal character of a discrete series is its parameter, as
in Step~2 of the proof of \cref{p3:lem:pseudo}), so $\lambda'=w\lambda$ for a permutation $w$ (Prop.~8.20), and it is $\pi_{\lambda,\varepsilon}$ for the sign
pattern $\varepsilon$ it defines (\cref{p3:gf:sutou}(iii), \cref{p3:gf:dsparam:dict}(1)). Grouping the terms with $P_i=G$ gives the last display. For $P_i\ne G$, $A_i\ne1$ (if $S\ne G$ it was shown above; if $S=G$, $P_i=P_*$ and
$\mathfrak a_*=0$ would give $\mathfrak m_*=\mathfrak g_0$, $\mathfrak n_*=0$ and $P_*=G$ by (5.7); or by \cref{p3:gf:gen:M}(d)), $\delta_i$ is irreducible unitary, and $B_i$ has finite length and infinitesimal character $\lambda$, as stated.
\end{proof}

\emph{Use in Step~1.} Every $B_i$ is basic in Clozel--Delorme's sense \cite[p.~194]{ClozelDelorme1990} (cuspidal $P_i$, $\delta_i\in\widehat{M_i}_{\mathrm{lsd}}$, any
$\nu_i\in(\mathfrak a_i)^*_\C$), so by their Corollaire $\tr B_i(\psi)=0$ unless $P_i=G$ and $\delta_i\cong\pi_\lambda$, when it is $1$. By (i),
$\tr\pi'(\psi)=\Theta_{\pi'}(\psi)=\sum\{m_i:P_i=G,\ \delta_i\cong\pi_\lambda\}$; for $\pi'$ with infinitesimal character $\lambda$ this is $n_{\pi_\lambda}$ of
\cref{p3:gf:gen}, and for other $\pi'$ it is $0$ (all $B_i$ have the infinitesimal character of $\pi'$, and $\pi_\lambda$ has that of $\lambda$). This uses
neither regularity nor integrality. Since the pseudo-coefficients of the $\pi_{\lambda,\varepsilon}$ recover the $n_\varepsilon$ from $\Theta_X$, the coefficients
$n_\varepsilon$ do not depend on the chosen expansion.

\emph{Inherited, exactly.} \cite{Knapp1986}: Thm.~8.54 (Langlands classification) and Prop.~8.61(a),(b) with (8.115)--(8.117) and Lemma~8.59, Lemma~7.23,
Thm.~7.24 and~7.24', Cor.~8.8, Cor.~8.10, Prop.~8.4, Prop.~8.20, Prop.~8.22, Thm.~10.2, Prop.~10.5, Thm.~10.6, Cor.~10.37, Cor.~10.38, Cor.~9.2, the double
induction formula (7.5) and Thm.~8.1, Thm.~8.53 (all proved there, except Lemma~7.23 for non-minimal $S$, taken in the form with a constant $c>0$ from \cite[\S3, Lemma~3.12]{Langlands1989} (read in a retyped copy) as explained after \cref{p3:gf:gen:dec}; the proofs of Cor.~10.37 and~10.38 use Harish-Chandra's regularity theorem, Knapp's Thm.~10.36, stated there without proof as published elsewhere: see the reading record; from pp.~3, 132--133 only definitions are used, \cref{p3:gf:gen:M} being proved here); \cite{KnappZuckerman1982}: Thm.~14.2 with
Cor.~8.8 and~12.2, Thm.~1.1, the definitions of \S\S1, 3, 12 (proved there); \cref{p3:gf:sutou}, \cref{p3:gf:dsparam:dict}. From \cite[pp.~132--134]{Knapp1986} \cref{p3:gf:gen:Pprime} uses the definitions of parabolic and cuspidal parabolic subgroups and their
Langlands decompositions, including that the cuspidal parabolic subgroup $P_*=M_*A_*N_*$ of $M$ given by Knapp--Zuckerman's Theorem~14.2 is a closed
subgroup of $M$ containing a conjugate of $S_{M,p}$, which is what the term means in \cite[\S\S2, 3, p.~406]{KnappZuckerman1982} and \cite[pp.~132--134]{Knapp1986}.

\emph{What Step~3 uses.} Reduction (b) is complete (\cref{p3:gf:ci:restrict,p3:gf:ci:centre,p3:gf:vz:SR}); Input~2 itself is Salamanca-Riba's Theorem~1.8, which
(ii) of \cref{p3:lem:pseudo} grants; (i), the case used, is \cref{p3:gf:in2}. Step~3 and the criterion use exactly the
following statement. Let $G=\U(p,q)$, $\lambda$ a regular integral Harish-Chandra parameter, $\mathfrak q\supset\mathfrak t$ attached to consecutive blocks
$B_1,\dots,B_t$ of the decreasingly ordered entries of $\lambda$ with signatures $(p_i,q_i)$, and $\mu$ an admissible unitary character of $L=\prod_i\U(p_i,q_i)$ with
$\mu+\rho=\lambda$. Let $\mathcal K_\lambda$ be the Grothendieck group of $(\mathfrak g,K)$-modules of finite length with infinitesimal character $\lambda$, and
$[\,\cdot\,]$ the class of a module. For a sign pattern $\varepsilon$ with $p$ plus signs, let $\pi_{\lambda,\varepsilon}$ be the discrete series with parameter
$\lambda$ and pattern $\varepsilon$.
\begin{itemize}
\item[(C)] In $\mathcal K_\lambda$, $[A_{\mathfrak q}(\mu)]=\sum_\varepsilon(-1)^{\sum_ip_iq_i}[\pi_{\lambda,\varepsilon}]+Y$, the sum over the patterns $\varepsilon$ with $p_i$ plus and $q_i$
minus signs on each $B_i$, and $Y$ an integral combination of standard modules parabolically induced from proper parabolic subgroups.
\end{itemize}
With (C) and Step~1, the coefficient $n_{\pi_\lambda}(A_{\mathfrak q}(\mu))$ is $(-1)^{\sum p_iq_i}$ or $0$ according as the pattern of $\pi_\lambda$ is of this form or not, which is what
the ``if'' and ``only if'' parts of the criterion use.
\emph{Route.} Statement (C) is a statement in $\mathcal K_\lambda$, so it can be proved with an additive invariant of $(\mathfrak g,K)$-modules that kills the
standard modules induced from proper parabolic subgroups and separates the discrete series. We use an Euler characteristic of $K$-type multiplicities
(\cref{p3:gf:vz64:E}): it is computed for discrete series from Blattner's formula, for $A_{\mathfrak q}(\mu)$ from Knapp--Vogan's Blattner-type formula
for cohomologically induced modules, and it vanishes on induced modules by Frobenius reciprocity. No character formula for $A_{\mathfrak q}(\mu)$ or for induced representations, and no
property of $A_{\mathfrak q}(\mu)$ beyond its definition as Knapp--Vogan's $\mathcal L_S(\C_\mu)$, is used; characters of $G$ enter only through the identification of Hecht--Schmid's discrete series with ours (\cref{p3:gf:dsparam:dict}(1)).

\emph{Notation.} As in \cref{p3:gf:ci:restrict}, $G=\U(p,q)=\{g\in\mathrm{GL}_n(\C):g^*Jg=J\}$ with $J=\diag(\delta_1,\dots,\delta_n)$, $\delta_a=\pm1$, $p$ plus signs; $K=G\cap\U(n)$,
$T$ the diagonal torus, $\mathfrak g=\mathfrak{gl}_n(\C)$, $\mathfrak t$ the diagonal. Roots are $e_a-e_b$ ($a\ne b$), compact if $\delta_a=\delta_b$; $\Delta_c$ is the set
of compact roots, and $W_K$ the group of permutations of $\{1,\dots,n\}$ preserving $\delta$, acting on $\C^n$ by permuting coordinates, with sign $\varepsilon$.
$\mathfrak p=\mathfrak p^+\oplus\mathfrak p^-$, where $\mathfrak p^+$ ($\mathfrak p^-$) is spanned by the $E_{ab}$ with $\delta_a=+1,\delta_b=-1$ (resp.\ $\delta_a=-1,\delta_b=+1$);
both are $\operatorname{Ad}(K)$-stable ($K$ is block diagonal for the decomposition of $\C^n$ by the signs $\delta_a$), $\Delta(\mathfrak p^-)=-\Delta(\mathfrak p^+)$,
so $\mathfrak p^-\cong(\mathfrak p^+)^*$ as $K$-modules, and $\rho_+:=\frac12\sum_{\beta\in\Delta(\mathfrak p^+)}\beta$ has coordinate $q/2$ at $a$ with $\delta_a=+1$ and $-p/2$
at $a$ with $\delta_a=-1$, so it is $W_K$-invariant.

Fix $\lambda$, $\mathfrak q=\mathfrak l\oplus\mathfrak u$ and $\mu$ as in (C), placed in coordinates: $\mathfrak q\supset\mathfrak t$ corresponds to an ordered
partition $\{1,\dots,n\}=I_1\sqcup\dots\sqcup I_t$, $\Delta(\mathfrak u)=\{e_a-e_b:a\in I_i,\ b\in I_j,\ i<j\}$, $\Delta(\mathfrak l)$ the roots inside the blocks,
$L=\prod_i\U(p_i,q_i)$; $\lambda\in(\frac{n-1}2+\Z)^n$ carries the entries of $B_i$ on the coordinates $I_i$, and $\mu=\lambda-\rho_P$, where $P=\Delta^+_\lambda=
\{\alpha:\langle\lambda,\alpha\rangle>0\}$ and $\rho_P$ its half sum. Since the entries of $B_i$ exceed those of $B_j$ for $i<j$, $\Delta(\mathfrak u)\subset P$; $\mu$ is
constant on each $I_i$ (the differential of a unitary character of $L$, as in (C)), hence orthogonal to $\Delta(\mathfrak l)$. Put $\Delta_c^+=P\cap\Delta_c$, $\rho_c$ its half
sum, $W_L$ the permutations preserving each $I_i$, $W_{L\cap K}=W_L\cap W_K$, and $\xi\in\R^n$ with $\xi_a=-i$ for $a\in I_i$, so that $\langle\beta,\xi\rangle\ge1$ for $\beta\in\Delta(\mathfrak u)$.

\emph{Functions on weights.} All weights below lie in $\mathcal W=(\frac12\Z)^n$. For $f\colon\mathcal W\to\Z$ and $w\in W_K$ put $(wf)(x)=f(w^{-1}x)$ and
$\mathcal A f=\sum_{w\in W_K}\varepsilon(w)\,wf$; $e^\nu$ is the indicator function of $\{\nu\}$, so $\mathcal A e^\nu=\sum_w\varepsilon(w)e^{w\nu}$. Finitely supported functions
(Laurent polynomials) multiply by convolution, and the product $fR$ of any $f$ with a Laurent polynomial $R$ is defined in the same way (each value is a finite
sum); $\mathcal A(fR)=(\mathcal Af)R$ if $R$ is $W_K$-invariant. The character $\operatorname{ch}V=\sum_\nu\dim V(\nu)\,e^\nu$ of a finite-dimensional $T$-module is multiplicative
in tensor products, and $\operatorname{ch}\sum_i(-1)^i\wedge^iV=\prod_\nu(1-e^\nu)^{\dim V(\nu)}$. For a $\Delta_c^+$-dominant $\Lambda_0\in\Z^n$ let $\tau_{\Lambda_0}$ be the
irreducible representation of $K\cong\U(p)\times\U(q)$ of highest weight $\Lambda_0$. By Weyl's character formula \cite[Satz~6, (40), p.~300]{Weyl1925}, applied to the
factors $\U(p)$ and $\U(q)$,
\begin{equation}\label{p3:gf:vz64:weyl}
\operatorname{ch}(\tau_{\Lambda_0})\,d_K=\mathcal A e^{\Lambda_0+\rho_c},\qquad d_K:=\mathcal A e^{\rho_c}=e^{\rho_c}\prod_{\alpha\in\Delta_c^+}(1-e^{-\alpha})
\end{equation}
(the second equality is the case $\Lambda_0=0$); for a finite-dimensional $K$-module $V$ put $N(V)=\operatorname{ch}(V)d_K$. The same holds for $L\cap K=\prod_i\U(p_i)\times\U(q_i)$,
with $W_{L\cap K}$, $\Delta^+(\mathfrak l\cap\mathfrak k)=\Delta_c^+\cap\Delta(\mathfrak l)$, its half sum $\rho_{\mathfrak l\cap\mathfrak k}$ and $d_{L\cap K}=\sum_{w\in W_{L\cap K}}
\varepsilon(w)e^{w\rho_{\mathfrak l\cap\mathfrak k}}=e^{\rho_{\mathfrak l\cap\mathfrak k}}\prod_{\alpha\in\Delta^+(\mathfrak l\cap\mathfrak k)}(1-e^{-\alpha})$. Two consequences:
(W1) a $W_K$-alternating function $F$ on $\mathcal W$ supported in $\rho_c+\Z^n$ equals $\sum_{\Lambda_0}F(\Lambda_0+\rho_c)\,\mathcal Ae^{\Lambda_0+\rho_c}$, the sum over the
$\Delta_c^+$-dominant $\Lambda_0\in\Z^n$ (each value a finite sum): $F$ vanishes on $W_K$-singular points, every $W_K$-regular point of $\rho_c+\Z^n$ is $w(\Lambda_0+\rho_c)$ for exactly one
pair $(w,\Lambda_0)$, the strictly dominant points of $\rho_c+\Z^n$ being the $\Lambda_0+\rho_c$ (the coordinates of $\rho_c$ in each sign class are consecutive in the order of $\Delta_c^+$);
(W2) if $\gamma\in\Z^n$ is orthogonal to $\Delta(\mathfrak l\cap\mathfrak k)$ and $\C_\gamma$ is the corresponding one-dimensional representation of $L\cap K$, then for every
finite-dimensional (virtual) $L\cap K$-module $B$, the multiplicity of $\C_\gamma$ in $B$ is the coefficient of $e^{\gamma+\rho_{\mathfrak l\cap\mathfrak k}}$ in $\operatorname{ch}(B)\,d_{L\cap K}$
(the irreducible of highest weight $\nu$ contributes $\sum_w\varepsilon(w)e^{w(\nu+\rho_{\mathfrak l\cap\mathfrak k})}$, and $w(\nu+\rho_{\mathfrak l\cap\mathfrak k})=\gamma+\rho_{\mathfrak l\cap\mathfrak k}$ with both
strictly dominant forces $w=1$, $\nu=\gamma$).

\begin{lemma}[\AnalysisTag{REP}\enspace An Euler characteristic of $K$-types]\label{p3:gf:vz64:E}
For a $(\mathfrak g,K)$-module $X$ in which every $K$-type has finite multiplicity $[X:\tau]$, and a $K$-type $\tau$, put
$e_X(\tau)=\sum_i(-1)^i\dim\operatorname{Hom}_K(X,\tau\otimes\wedge^i\mathfrak p^+)$ and $E(X)=\sum_{\Lambda_0}e_X(\tau_{\Lambda_0})\,\mathcal Ae^{\Lambda_0+\rho_c}$, a function $\mathcal W\to\Z$ (each value a finite sum by (W1)).
\begin{enumerate}[label=(\roman*)]
\item $E$ is additive in short exact sequences; every $(\mathfrak g,K)$-module of finite length with infinitesimal character $\lambda$ has finite $K$-multiplicities, so $E$
 is defined on $\mathcal K_\lambda$ and is a homomorphism into the group of such functions.
\item $E(X)=N(X)\cdot\operatorname{ch}\bigl(\sum_i(-1)^i\wedge^i\mathfrak p^-\bigr)$, where $N(X)=\sum_{\Lambda_0}[X:\tau_{\Lambda_0}]\,\mathcal Ae^{\Lambda_0+\rho_c}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For finite-dimensional $V$, $\dim\operatorname{Hom}_K(X,V)=\sum_{\tau'}[X:\tau'][V:\tau']$ ($K$ acts locally finitely and semisimply on $X$), which is additive in $X$; this
gives the first part of (i). A module of finite length with an infinitesimal character is finitely generated and $\mathfrak z$ acts on it by scalars, so by
\cite[Thm.~10.2, p.~635]{KnappVogan1995} ($K$ connected) each $K$-isotypic subspace is finite-dimensional. (ii) By duality,
$[\tau\otimes\wedge^i\mathfrak p^+:\tau']=\dim\operatorname{Hom}_K(\tau'\otimes\wedge^i\mathfrak p^-,\tau)=[\tau'\otimes\wedge^i\mathfrak p^-:\tau]$, so
$E(X)=\sum_{\tau'}[X:\tau']\sum_\tau c(\tau',\tau)N(\tau)$ with $c(\tau',\tau)=\sum_i(-1)^i[\tau'\otimes\wedge^i\mathfrak p^-:\tau]$, and
$\sum_\tau c(\tau',\tau)N(\tau)=N(\tau'\otimes\sum_i(-1)^i\wedge^i\mathfrak p^-)=N(\tau')\operatorname{ch}(\sum_i(-1)^i\wedge^i\mathfrak p^-)$. The rearrangement is legitimate
pointwise: at a point $x$ only the $\tau$ with $x\in W_K(\Lambda_0+\rho_c)$ (one at most) and the finitely many $\tau'$ with $c(\tau',\tau)\ne0$ contribute.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Induced modules]\label{p3:gf:vz64:ind}
Let $P'=MAN$ be a parabolic subgroup of $G$ with Langlands decomposition as in \cite[pp.~132--133]{Knapp1986}, $A\ne1$, $\sigma$ an irreducible unitary
representation of $M$, $\nu\in\mathfrak a^*_\C$, and $X$ the $(\mathfrak g,K)$-module of $K$-finite vectors of $U(P',\sigma,\nu)$ \cite[\S VII.1, pp.~168--169]{Knapp1986},
assumed of finite length with infinitesimal character $\lambda$. Then $e_X(\tau)=0$ for every $\tau$; hence $E(X)=0$.
\end{lemma}

\begin{proof}
In the compact picture \cite[p.~169]{Knapp1986} $K$ acts by left translations ($k^{-1}k'\in K$ has the decomposition $k^{-1}k'\cdot1\cdot1\cdot1$ in (7.3a)) on
$\{F\colon K\to V^\sigma:F(km)=\sigma(m)^{-1}F(k),\ m\in K\cap M\}$ with the $L^2$ norm, i.e.\ $U(P',\sigma,\nu)|_K=\operatorname{ind}_{K\cap M}^K(\sigma|_{K\cap M})$ in the
notation of \cite[p.~22]{Knapp1986}. Decompose $\sigma|_{K\cap M}$ as an orthogonal sum of irreducible representations \cite[Thm.~1.12(d), p.~17]{Knapp1986}; induction
respects orthogonal sums, so by Frobenius reciprocity \cite[Thm.~1.14, p.~22]{Knapp1986} and \cite[Lemma~1.13, p.~21]{Knapp1986},
$[X:\tau']=\sum_\varphi m_\varphi[\tau'|_{K\cap M}:\varphi]$, where $m_\varphi$ is the multiplicity of the $K\cap M$-type $\varphi$ in $\sigma$ (finite whenever
$[\tau'|_{K\cap M}:\varphi]\ne0$, by \cref{p3:gf:vz64:E}(i)). Hence for finite-dimensional $V$, $\dim\operatorname{Hom}_K(X,V)=\sum_\varphi m_\varphi[V|_{K\cap M}:\varphi]$.
\emph{A fixed vector in $\mathfrak p^+$.} By the definition of the Langlands decomposition \cite[p.~133, (iii) and (5.7)]{Knapp1986}, $\mathfrak a_0\subset\mathfrak p_0$, $\mathfrak a_0$
is central in $\mathfrak m_0\oplus\mathfrak a_0$, and $M=Z_K(\mathfrak a_0)M_0$; so $\operatorname{Ad}(m)H=H$ for $m\in M$ and $H\in\mathfrak a_0$. Take $H\ne0$ in $\mathfrak a_0$
($A\ne1$) and write $H=H^++H^-$ with $H^\pm\in\mathfrak p^\pm$. Complex conjugation of $\mathfrak g$ with respect to $\mathfrak g_0=\mathfrak u(J)$, $Y\mapsto-JY^*J$, maps
$\mathfrak p^+$ onto $\mathfrak p^-$ and fixes $H$, so $H^+=\overline{H^-}$, and $H^+\ne0$. As the projection $\mathfrak p\to\mathfrak p^+$ is $K$-equivariant, $H^+$ is fixed by
$K\cap M$, and $\mathfrak p^+|_{K\cap M}\cong\C\oplus W$. Then $\wedge^i\mathfrak p^+|_{K\cap M}\cong\wedge^iW\oplus\wedge^{i-1}W$, and for every $K\cap M$-type $\varphi$
\[
\sum_i(-1)^i[(\tau\otimes\wedge^i\mathfrak p^+)|_{K\cap M}:\varphi]=\sum_i(-1)^i\bigl([\tau\otimes\wedge^iW:\varphi]+[\tau\otimes\wedge^{i-1}W:\varphi]\bigr)=0
\]
(a finite telescoping sum). Summing against $m_\varphi$ (finitely many $\varphi$ occur in $\tau\otimes\wedge\mathfrak p^+$) gives $e_X(\tau)=0$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Discrete series]\label{p3:gf:vz64:ds}
Let $\lambda'\in(\frac{n-1}2+\Z)^n$ be regular, and $\pi_{\lambda'}$ the discrete series of $G$ with Harish-Chandra parameter $\lambda'$ (\cref{p3:gf:sutou}(iii)). Then
\[
E(\pi_{\lambda'})=(-1)^{b(\lambda')}\eta(\lambda')\,e^{-\rho_+}\mathcal Ae^{\lambda'},
\]
where $b(\lambda')=\#\{\beta\in\Delta(\mathfrak p^+):\langle\lambda',\beta\rangle>0\}$ and $\eta(\lambda')=\varepsilon(w)$ for the $w\in W_K$ with $w\lambda'$ dominant for $\Delta_c^+$.
\end{lemma}

\begin{proof}
Both sides are unchanged when $\lambda'$ is replaced by $w\lambda'$, $w\in W_K$ ($\pi_{w\lambda'}\cong\pi_{\lambda'}$ by \cref{p3:gf:sutou}(iii); $W_K$ preserves $\Delta(\mathfrak p^+)$;
$\mathcal Ae^{w\lambda'}=\varepsilon(w)\mathcal Ae^{\lambda'}$), so let $\lambda'$ be $\Delta_c^+$-dominant; then $\Delta^+_{\lambda'}\cap\Delta_c=\Delta_c^+$. Let $\Delta_n^+$ be the
noncompact roots in $\Delta^+_{\lambda'}$, $\rho_n$ their half sum, and $Q(\nu)$ the number of ways of writing $\nu$ as a sum of elements of $\Delta_n^+$.
\emph{Blattner's formula.} For $\Delta_c^+$-dominant $\Lambda_0\in\Z^n$,
$[\pi_{\lambda'}:\tau_{\Lambda_0}]=\sum_{w\in W_K}\varepsilon(w)\,Q\bigl(w(\Lambda_0+\rho_c)-\lambda'-\rho_n\bigr)$. Indeed, this is \cite[Thm.~(1.3), p.~130]{HechtSchmid1975}
for the restrictions to $G^1=\mathrm{SU}(p,q)$ and $K^1$ (their discrete series of parameter $\lambda'^1$ is $\pi_{\lambda'}|_{G^1}$: \cref{p3:gf:dsparam:dict}(1),
\cref{p3:gf:sutou}(iii); their $W$ is $W_K$, \cref{p3:gf:sutou}(ii)), as in the proof of \cref{p3:gf:blattner}; it transfers to $G$ because $Z$ acts on $\pi_{\lambda'}$ by
$z\mapsto z^{s}$, $s=\sum_a\lambda'_a$, every $\tau_{\Lambda_0}$ restricts irreducibly to $K^1$, and two $K$-types with the same restriction to $K^1$ and the same central
character are equal ($K=ZK^1$), so $[\pi_{\lambda'}:\tau_{\Lambda_0}]=[\pi_{\lambda'}|_{G^1}:\tau_{\Lambda_0}|_{K^1}]$ if $\sum_a(\Lambda_0)_a=s$, while both sides vanish otherwise (sums of
roots have coordinate sum $0$, and $\rho_c,\rho_n$ have coordinate sum $0$).
\emph{Numerator.} Let $f(\nu)=Q(\nu-\lambda'-\rho_n)$. Then $(\mathcal Af)(\Lambda_0+\rho_c)=\sum_w\varepsilon(w)f(w(\Lambda_0+\rho_c))=[\pi_{\lambda'}:\tau_{\Lambda_0}]$; $f$ is supported in
$\lambda'+\rho_n+\Z\Delta=\Lambda(\lambda')+\rho_c+\Z\Delta\subset\rho_c+\Z^n$ ($\Lambda(\lambda')=\lambda'+\rho_n-\rho_c\in\Z^n$, \cref{p3:gf:sutou}(iv)), so by (W1) $N(\pi_{\lambda'})=\mathcal Af$.
\emph{Product.} The functions on $\mathcal W$ supported in finite unions of translates of the cone $\sum_{\gamma\in\Delta_n^+}\Z_{\ge0}\gamma$ form a commutative ring under convolution
(every $\gamma\in\Delta_n^+$ is positive on $\lambda'$, so each value of a product is a finite sum), containing the Laurent polynomials; in it
$\sum_\nu Q(\nu)e^\nu=\prod_{\gamma\in\Delta_n^+}\sum_{k\ge0}e^{k\gamma}$ (definition of $Q$), so $f\cdot\prod_{\gamma\in\Delta_n^+}(1-e^\gamma)=e^{\lambda'+\rho_n}$. Now
$\operatorname{ch}\sum_i(-1)^i\wedge^i\mathfrak p^-=\prod_{\beta\in\Delta(\mathfrak p^+)}(1-e^{-\beta})$; for each $\beta\in\Delta(\mathfrak p^+)$ exactly one of $\pm\beta$ lies in $\Delta_n^+$,
and $1-e^{-\beta}=-e^{-\beta}(1-e^{\beta})$, so with $S_\pm=\sum_{\gamma\in\Delta_n^+\cap\Delta(\mathfrak p^\pm)}\gamma$,
\[
\prod_{\beta\in\Delta(\mathfrak p^+)}(1-e^{-\beta})=(-1)^{b(\lambda')}e^{-S_+}\prod_{\gamma\in\Delta_n^+}(1-e^\gamma).
\]
As the weights of $\mathfrak p^+$ are $\Delta_n^+\cap\Delta(\mathfrak p^+)$ and $-(\Delta_n^+\cap\Delta(\mathfrak p^-))$, $\rho_+=\frac12(S_+-S_-)$, while $\rho_n=\frac12(S_++S_-)$; so
$\rho_n-S_+=-\rho_+$. By \cref{p3:gf:vz64:E}(ii) and the $W_K$-invariance of $\Delta(\mathfrak p^+)$ and of $\rho_+$,
$E(\pi_{\lambda'})=\mathcal A\bigl(f\prod_{\beta}(1-e^{-\beta})\bigr)=(-1)^{b(\lambda')}\mathcal Ae^{\lambda'-\rho_+}=(-1)^{b(\lambda')}e^{-\rho_+}\mathcal Ae^{\lambda'}$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The module $A_{\mathfrak q}(\mu)$]\label{p3:gf:vz64:aq}
With $r_+=\dim\mathfrak u\cap\mathfrak p^+$ and $c_{\mathfrak l}=\#\{\beta\in\Delta(\mathfrak l\cap\mathfrak p^+):\langle\lambda,\beta\rangle<0\}$,
\[
E(A_{\mathfrak q}(\mu))=(-1)^{r_++c_{\mathfrak l}}\,e^{-\rho_+}\sum_{w\in W_KW_L}\varepsilon(w)e^{w\lambda}.
\]
\end{lemma}

\begin{proof}
\emph{The multiplicity formula.} $A_{\mathfrak q}(\mu)=\mathcal L_S(\C_\mu)$, $S=\dim\mathfrak u\cap\mathfrak k$, Knapp--Vogan's module \cite[(5.6), p.~330]{KnappVogan1995} ($G$ connected; this is the module to which reduction (b) leads, \cref{p3:gf:ci:restrict,p3:gf:vz:restrict}), and
$\langle\mu+\delta(\mathfrak l\cap\mathfrak n)+\delta(\mathfrak u),\alpha\rangle\ge0$ for $\alpha\in\Delta(\mathfrak u)$ (proof of \cref{p3:gf:ci:restrict}, step ``Irreducible''). So
$\mathcal L_j(\C_\mu)=0$ for $j<S$ \cite[Thm.~5.99(b), p.~373]{KnappVogan1995} and for $j>S$ \cite[Thm.~5.35(a), p.~350]{KnappVogan1995}, and Knapp--Vogan's Euler--Poincar\'e
principle for $K$-types \cite[Thm.~5.64, p.~360]{KnappVogan1995} ($\C_\mu$ is admissible and one-dimensional, so $h_{\delta(\mathfrak u)}$ acts by a scalar) takes the form
\cite[(5.108a), p.~376]{KnappVogan1995}: for every finite-dimensional $(\mathfrak k,K)$-module $V$,
\[
\dim\operatorname{Hom}_K(A_{\mathfrak q}(\mu),V)=\sum_{j=0}^S(-1)^{S-j}\sum_{n\ge0}\dim\operatorname{Hom}_{L\cap K}\bigl(S^n(\mathfrak u\cap\mathfrak p)\otimes\C_{\mu+2\delta(\mathfrak u)},
H^j(\bar{\mathfrak u}\cap\mathfrak k,V)\bigr),
\]
only finitely many terms being non-zero. Here $H^j(\bar{\mathfrak u}\cap\mathfrak k,V)$ is the cohomology of the complex $\operatorname{Hom}_\C(\wedge^j(\bar{\mathfrak u}\cap\mathfrak k),V)$
with its natural $L\cap K$-action \cite[Prop.~3.12, p.~188, with (2.127)]{KnappVogan1995} (proved there as Prop.~3.41), and $\C_{\mu+2\delta(\mathfrak u)}=\C_\mu\otimes\wedge^{\rm top}\mathfrak u$
\cite[(5.2), p.~328]{KnappVogan1995}. The differentials are $L\cap K$-maps of finite-dimensional modules, so in the Grothendieck group of $L\cap K$,
$\sum_j(-1)^jH^j=\sum_j(-1)^j(\wedge^j(\bar{\mathfrak u}\cap\mathfrak k))^*\otimes V$, of character $\operatorname{ch}(V)\prod_{\alpha\in\Delta(\mathfrak u\cap\mathfrak k)}(1-e^\alpha)$.
Put $\gamma_0=\mu+2\delta(\mathfrak u)$; it is orthogonal to $\Delta(\mathfrak l)$ ($W_L$ permutes $\Delta(\mathfrak u)$). Since $\dim\operatorname{Hom}_{L\cap K}(S^n\otimes\C_{\gamma_0},B)$ is the multiplicity of
$\C_{\gamma_0}$ in $(S^n)^*\otimes B$, (W2) gives
\[
\dim\operatorname{Hom}_K(A_{\mathfrak q}(\mu),V)=(-1)^S\sum_{n\ge0}\bigl[e^{\gamma_0+\rho_{\mathfrak l\cap\mathfrak k}}\bigr]\Bigl(h_n\,\operatorname{ch}(V)\prod_{\alpha\in\Delta(\mathfrak u\cap\mathfrak k)}(1-e^\alpha)\,d_{L\cap K}\Bigr),
\]
where $[e^y](F)$ is the coefficient of $e^y$ in $F$ and $h_n=\operatorname{ch}S^n(\mathfrak u\cap\mathfrak p)^*$; the weights of $h_n$ are sums of $n$ elements of $-\Delta(\mathfrak u\cap\mathfrak p)$,
on which $\xi$ is $\le-n$.
\emph{The Euler characteristic.} Take $V=\tau\otimes\wedge^i\mathfrak p^+$ and sum with signs $(-1)^i$. Split $\Delta(\mathfrak p^+)=\Delta(\mathfrak u\cap\mathfrak p^+)\sqcup\Delta(\mathfrak l\cap\mathfrak p^+)
\sqcup\Delta(\bar{\mathfrak u}\cap\mathfrak p^+)$, with $\Delta(\bar{\mathfrak u}\cap\mathfrak p^+)=-\Delta(\mathfrak u\cap\mathfrak p^-)$, and write $1-e^\beta=-e^\beta(1-e^{-\beta})$ for
$\beta\in\Delta(\mathfrak u\cap\mathfrak p^+)$ and for $\beta\in\Delta(\mathfrak u\cap\mathfrak k)$:
\[
\prod_{\beta\in\Delta(\mathfrak p^+)}(1-e^\beta)=(-1)^{r_+}e^{2\rho(\mathfrak u\cap\mathfrak p^+)}\prod_{\beta\in\Delta(\mathfrak u\cap\mathfrak p)}(1-e^{-\beta})\cdot P_{\mathfrak l},\qquad
P_{\mathfrak l}=\prod_{\beta\in\Delta(\mathfrak l\cap\mathfrak p^+)}(1-e^\beta),
\]
\[
\prod_{\alpha\in\Delta(\mathfrak u\cap\mathfrak k)}(1-e^\alpha)\,d_{L\cap K}=(-1)^Se^{2\rho(\mathfrak u\cap\mathfrak k)}e^{\rho_{\mathfrak l\cap\mathfrak k}}\prod_{\alpha\in\Delta_c^+}(1-e^{-\alpha})
=(-1)^Se^{\rho(\mathfrak u\cap\mathfrak k)}d_K,
\]
using $\Delta_c^+=\Delta(\mathfrak u\cap\mathfrak k)\sqcup\Delta^+(\mathfrak l\cap\mathfrak k)$ and $\rho_c=\rho_{\mathfrak l\cap\mathfrak k}+\rho(\mathfrak u\cap\mathfrak k)$ ($\rho(\cdot)$ the half sum of the roots in
the indicated set). In the sum over $n$ only $n\le C$ contribute to a fixed coefficient (the other factors being Laurent polynomials, by the bound on $\xi$), so it may be taken
inside the coefficient, in the ring of functions supported in finite unions of translates of $-\sum_{\beta\in\Delta(\mathfrak u\cap\mathfrak p)}\Z_{\ge0}\beta$, where
$\sum_nh_n=\prod_{\beta\in\Delta(\mathfrak u\cap\mathfrak p)}\sum_{k\ge0}e^{-k\beta}$ is inverse to $\prod_{\beta\in\Delta(\mathfrak u\cap\mathfrak p)}(1-e^{-\beta})$. Hence, with
$N(\tau)=\operatorname{ch}(\tau)d_K$,
\[
e_{A_{\mathfrak q}(\mu)}(\tau)=(-1)^{r_+}\bigl[e^{\gamma_1}\bigr]\bigl(N(\tau)P_{\mathfrak l}\bigr),\qquad
\gamma_1=\gamma_0+\rho_{\mathfrak l\cap\mathfrak k}-2\rho(\mathfrak u\cap\mathfrak p^+)-\rho(\mathfrak u\cap\mathfrak k)=\mu+\rho_c+2\rho(\mathfrak u\cap\mathfrak p^-),
\]
since $2\delta(\mathfrak u)=2\rho(\mathfrak u\cap\mathfrak k)+2\rho(\mathfrak u\cap\mathfrak p^+)+2\rho(\mathfrak u\cap\mathfrak p^-)$.
\emph{Summation over $K$-types.} Write $P_{\mathfrak l}=\sum_yc_ye^y$. For $\tau=\tau_{\Lambda_0}$, $N(\tau)=\mathcal Ae^{\Lambda_0+\rho_c}$ by \eqref{p3:gf:vz64:weyl}, and
$[e^{\gamma_1}](N(\tau)P_{\mathfrak l})=\sum_{w}\varepsilon(w)c_{\gamma_1-w(\Lambda_0+\rho_c)}$. Since $\varepsilon(w)\mathcal Ae^{\Lambda_0+\rho_c}=\mathcal Ae^{w(\Lambda_0+\rho_c)}$, and
$x=w(\Lambda_0+\rho_c)$ runs once over the $W_K$-regular points of $\rho_c+\Z^n$ (singular points contribute $\mathcal Ae^x=0$, and $c_{\gamma_1-x}\ne0$ forces
$x\in\gamma_1+\Z\Delta\subset\rho_c+\Z^n$),
\[
E(A_{\mathfrak q}(\mu))=(-1)^{r_+}\sum_xc_{\gamma_1-x}\mathcal Ae^x=(-1)^{r_+}\mathcal A\bigl(e^{\gamma_1}\bar P_{\mathfrak l}\bigr),\qquad
\bar P_{\mathfrak l}=\prod_{\beta\in\Delta(\mathfrak l\cap\mathfrak p^+)}(1-e^{-\beta}).
\]
\emph{Evaluation.} $\mu$, $\rho(\mathfrak u\cap\mathfrak k)$, $\rho(\mathfrak u\cap\mathfrak p^-)$ and $\bar P_{\mathfrak l}$ are $W_{L\cap K}$-invariant ($L\cap K$ normalises $\mathfrak u$, $\mathfrak k$,
$\mathfrak p^\pm$, $\mathfrak l$). Grouping $W_K$ into cosets $\sigma W_{L\cap K}$ and using $d_{L\cap K}$,
\[
\mathcal A\bigl(e^{\gamma_1}\bar P_{\mathfrak l}\bigr)=\sum_{\sigma\in W_K/W_{L\cap K}}\varepsilon(\sigma)\,\sigma\Bigl(e^{\mu+\rho(\mathfrak u\cap\mathfrak k)+2\rho(\mathfrak u\cap\mathfrak p^-)}\,
e^{\rho_{\mathfrak l\cap\mathfrak k}}\prod_{\alpha\in\Delta^+(\mathfrak l\cap\mathfrak k)}(1-e^{-\alpha})\,\bar P_{\mathfrak l}\Bigr).
\]
$\Delta_h^+:=\Delta^+(\mathfrak l\cap\mathfrak k)\sqcup\Delta(\mathfrak l\cap\mathfrak p^+)$ is a positive system of $\Delta(\mathfrak l)$ (order each $I_i$ by putting its coordinates of sign $+$ first,
each sign class in the order of $\Delta_c^+$); its half sum is $\rho_h=\rho_{\mathfrak l\cap\mathfrak k}+\rho(\mathfrak l\cap\mathfrak p^+)$, and by the Weyl denominator formula for $W_L$ (the
case $\Lambda_0=0$ of \eqref{p3:gf:vz64:weyl} for $\prod_i\U(p_i+q_i)$) the last three factors equal $e^{-\rho(\mathfrak l\cap\mathfrak p^+)}\sum_{v\in W_L}\varepsilon(v)e^{v\rho_h}$.
Let $y\in W_L$ carry $P\cap\Delta(\mathfrak l)$ to $\Delta_h^+$; it inverts exactly the roots of $P\cap\Delta(\mathfrak l)$ lying in $\Delta(\mathfrak l\cap\mathfrak p^-)$ (both systems contain
$\Delta^+(\mathfrak l\cap\mathfrak k)$), so $\varepsilon(y)=(-1)^{c_{\mathfrak l}}$, and $\sum_v\varepsilon(v)e^{v\rho_h}=(-1)^{c_{\mathfrak l}}\sum_v\varepsilon(v)e^{v\rho_P^{\mathfrak l}}$, $\rho_P^{\mathfrak l}$ the
half sum of $P\cap\Delta(\mathfrak l)$. Finally $\lambda=\mu+\rho_P^{\mathfrak l}+\delta(\mathfrak u)$ with $\mu,\delta(\mathfrak u)$ $W_L$-invariant, so $e^{v\lambda}=e^{\mu+\delta(\mathfrak u)+v\rho_P^{\mathfrak l}}$, and
\[
\mu+\rho(\mathfrak u\cap\mathfrak k)+2\rho(\mathfrak u\cap\mathfrak p^-)-\rho(\mathfrak l\cap\mathfrak p^+)=\mu+\delta(\mathfrak u)-\rho_+,
\]
because $\rho_+=\rho(\mathfrak u\cap\mathfrak p^+)+\rho(\mathfrak l\cap\mathfrak p^+)-\rho(\mathfrak u\cap\mathfrak p^-)$. Since $\rho_+$ is $W_K$-invariant and $(\sigma,v)\mapsto\sigma v$ is a bijection from
$(W_K/W_{L\cap K})\times W_L$ onto $W_KW_L$ (with $\sigma$ running over coset representatives; $W_K\cap W_L=W_{L\cap K}$), the lemma follows.
\end{proof}

\begin{proof}[Proof of \textup{(C)}]
Write $[A_{\mathfrak q}(\mu)]=\sum_\varepsilon n_\varepsilon[\pi_{\lambda,\varepsilon}]+Y$ in $\mathcal K_\lambda$, with $Y$ an integral combination of standard modules induced from proper
parabolic subgroups (\cref{p3:gf:gen}, which also gives the expansion of Step~1 of the proof of \cref{p3:lem:pseudo}: the terms that are not discrete series are modules
$U(P_i,\delta_i,\nu_i)$ with $A_i\ne1$ and $\delta_i$ irreducible unitary, of finite length with infinitesimal character $\lambda$, as in \cref{p3:gf:vz64:ind}) --- here, as in every use of (C), $A_{\mathfrak q}(\mu)$ is the $(\mathfrak g,K)$-module of an irreducible unitary representation, to which \cref{p3:gf:gen} applies. Here $\pi_{\lambda,\varepsilon}=\pi_{\lambda_\varepsilon}$, where
$\lambda_\varepsilon$ places the entries of $\lambda$ so that entry $x$ sits at a coordinate of sign $\varepsilon(x)$; distinct patterns give parameters in distinct $W_K$-orbits.
Apply the homomorphism $E$ (\cref{p3:gf:vz64:E}): $E(Y)=0$ by \cref{p3:gf:vz64:ind}. Group $W_KW_L$ into the cosets $W_Kv$, $v\in W_{L\cap K}\backslash W_L$; then
\cref{p3:gf:vz64:aq,p3:gf:vz64:ds} give
\[
\sum_\varepsilon n_\varepsilon E(\pi_{\lambda,\varepsilon})=\sum_{v\in W_{L\cap K}\backslash W_L}m_v\,E(\pi_{v\lambda}),\qquad m_v=(-1)^{r_++c_{\mathfrak l}+b(v\lambda)}\varepsilon(v)\eta(v\lambda).
\]
The parameters $v\lambda$, $v\in W_L$, are those placing the entries of each $B_i$ on the coordinates $I_i$, so their patterns are exactly the $\varepsilon\in\mathcal E(\mathfrak q)$
($p_i$ plus and $q_i$ minus signs on $B_i$), each once ($v\lambda$ and $v'\lambda$ are $W_K$-conjugate only if $v'v^{-1}\in W_K\cap W_L$, $\lambda$ being regular). By
\cref{p3:gf:vz64:ds}, $E(\pi_{\lambda_\varepsilon})$ is $\pm e^{-\rho_+}\mathcal Ae^{\lambda_\varepsilon}$, a non-zero function supported on $W_K\lambda_\varepsilon-\rho_+$; these supports are
disjoint for distinct patterns, so the $E(\pi_{\lambda,\varepsilon})$ are linearly independent and $n_\varepsilon=m_v$ for the pattern of $v\lambda$, $n_\varepsilon=0$ for
$\varepsilon\notin\mathcal E(\mathfrak q)$.
\emph{The sign.} Fix $v\in W_L$. (1) $\varepsilon(v)=(-1)^{\#\{\alpha\in P\cap\Delta(\mathfrak l):\langle v\lambda,\alpha\rangle<0\}}$ (the inversions of $v$ relative to $P\cap\Delta(\mathfrak l)$).
(2) $\eta(v\lambda)=(-1)^{\#\{\alpha\in\Delta_c^+:\langle v\lambda,\alpha\rangle<0\}}$, and no $\alpha\in\Delta(\mathfrak u)$ is counted, since $v^{-1}\Delta(\mathfrak u)=\Delta(\mathfrak u)\subset P$; so
$\varepsilon(v)\eta(v\lambda)=(-1)^{d}$, $d=\#\{\alpha\in P\cap\Delta(\mathfrak l\cap\mathfrak p):\langle v\lambda,\alpha\rangle<0\}$. (3) Similarly
$b(v\lambda)=r_++\#\{\beta\in\Delta(\mathfrak l\cap\mathfrak p^+):\langle v\lambda,\beta\rangle>0\}$ (roots of $\mathfrak u$ are positive on $v\lambda$, those of $\bar{\mathfrak u}$ negative).
For $\beta\in\Delta(\mathfrak l\cap\mathfrak p^+)$ let $x_\beta,y_\beta\in\{0,1\}$ indicate $\langle\lambda,\beta\rangle>0$, resp.\ $\langle v\lambda,\beta\rangle>0$; the pair $\pm\beta$ contributes $1-x_\beta$
to $c_{\mathfrak l}$, $y_\beta$ to $b(v\lambda)-r_+$, and $1$ to $d$ exactly when $x_\beta\ne y_\beta$. Hence
$r_++c_{\mathfrak l}+b(v\lambda)+d\equiv\sum_\beta\bigl((1-x_\beta)+y_\beta+(x_\beta+y_\beta)\bigr)\equiv\#\Delta(\mathfrak l\cap\mathfrak p^+)=\sum_ip_iq_i\pmod2$, i.e.\
$n_\varepsilon=(-1)^{\sum_ip_iq_i}$ for $\varepsilon\in\mathcal E(\mathfrak q)$. This is (C).
\end{proof}

\emph{Check on $\U(1,1)$.} For $\mathfrak q=\mathfrak g$, $\mu=0$, $A_{\mathfrak q}(0)$ is the trivial representation: $N=e^0$, $E=1-e^{e_2-e_1}$ ($\delta=(+,-)$), while
$E(\pi_{(\frac12,-\frac12)})=-e^0$ and $E(\pi_{(-\frac12,\frac12)})=e^{e_2-e_1}$; so $[\mathrm{triv}]\equiv-[\pi_{(\frac12,-\frac12)}]-[\pi_{(-\frac12,\frac12)}]$ modulo induced modules,
as $(-1)^{p_1q_1}=-1$ predicts.

\emph{Inherited, exactly.} Knapp--Vogan \cite[Thm.~5.35(a), Thm.~5.64 with (5.108a), Thm.~5.99(b), Prop.~3.12, Thm.~10.2]{KnappVogan1995} (proved there); Blattner's formula
\cite[Thm.~(1.3)]{HechtSchmid1975} (proved there; the identification of parameters is \cref{p3:gf:dsparam:dict}(1)); Frobenius reciprocity and the Peter--Weyl decomposition
\cite[Thm.~1.12, Lemma~1.13, Thm.~1.14]{Knapp1986} (proved there) and the compact picture \cite[p.~169]{Knapp1986}; Weyl's character formula \cite[Satz~6]{Weyl1925}; the identification
$A_{\mathfrak q}(\mu)=\mathcal L_S(\C_\mu)$ (\cref{p3:gf:ci:restrict,p3:gf:vz:restrict}) and the dominance check in \cref{p3:gf:ci:restrict}; \cref{p3:gf:sutou}; the expansion in basic representations of \cref{p3:gf:gen}. Not used:
Vogan--Zuckerman's Proposition~6.4 and the uniqueness in their Theorem~5.3, Harish-Chandra's regularity theorem (except through the proofs of Knapp's Cor.~10.37 and~10.38, cited in \cref{p3:gf:gen}), \cite[Prop.~10.19]{Knapp1986}; Atiyah--Schmid's character formula enters only through the identification of parameters (\cref{p3:gf:dsparam:dict}(1), \cref{p3:gf:dsparam:ident}), not through a comparison of characters.
The sign $(-1)^{\sum p_iq_i}$ is not used by the criterion of \cref{p3:lem:pseudo}, which needs only whether $n_\varepsilon$ is zero.
 
\begin{remark}[$K$-type Euler characteristics for \textup{(C)}]\label{p3:gf:ci:Croute}
The proof compares an Euler characteristic of $K$-type multiplicities (\cref{p3:gf:vz64:E}), computed from Blattner's formula for the discrete series, from Knapp--Vogan's Blattner-type formula for cohomologically induced modules \cite[Thm.~5.64, (5.108a)]{KnappVogan1995} for $A_{\mathfrak q}(\mu)$, and by Frobenius reciprocity for induced modules; about four pages; every item it cites is proved in its source, and so is every item cited for the expansion it shares with every route (\cref{p3:gf:gen}). A shorter route, used in earlier drafts, compares Harish-Chandra characters on the compact Cartan subgroup: Vogan--Zuckerman's formula for $A_{\mathfrak q}(\mu)$ there \cite[Prop.~6.4, p.~80]{VoganZuckerman1984}, Harish-Chandra's formula for the discrete series, and the vanishing there of characters induced from proper parabolic subgroups \cite[Prop.~10.19]{Knapp1986}; it is not used, because the proof of Proposition~6.4 in the source is a one-sentence reduction to \cite[\S4]{SpehVogan1980}, which states no character formula, and because Proposition~6.4 concerns Vogan and Zuckerman's module of their Theorem~5.3, identified with $\mathcal L_S(\C_\mu)$ only through the uniqueness in that theorem (proved there by reference to Theorem~2.5). A third route applies cohomological induction to a standard-module expansion of $\C_\mu$ \cite[Thm.~11.225, p.~759]{KnappVogan1995}; it needs Zuckerman's character identity for finite-dimensional representations, for which no source was opened. The formal proof takes none of these routes: it needs no classification of unitary representations (\cref{p3:subsec:leanroute}).
\end{remark}

\emph{(PC) under the large gap, without classification.} We keep the notation of Part~III: $\delta\in\{\pm1\}^n$, $G=\U(\delta)$, $K$, $T$, $W_K$,
$\mathfrak p^\pm$, $\rho_+$, $\mathcal A$, $e^\nu$, $\tau_{\Lambda_0}$, and the invariant $E$ of \cref{p3:gf:vz64:E}. These are taken for the present $\lambda$ (VZ64's $\Delta_c^+$ is
$P\cap\Delta_c$ for the $\lambda$ fixed there); \cref{p3:gf:vz64:E,p3:gf:vz64:ind,p3:gf:vz64:ds} use no other datum of statement (C). Let $\lambda\in(\frac{n-1}2+\Z)^n$ be a Harish-Chandra
parameter for $\delta$ (distinct entries), $P=\Delta^+_\lambda$, $\Delta_c^+=P\cap\Delta_c$, $\Delta_n^+$ the non-compact roots in $P$, $\rho_c,\rho_n$ their half sums,
$\Lambda=\lambda+\rho_n-\rho_c$, $\kappa_\lambda=|\lambda|^2-|\rho|^2$, $\mathcal C_n=\sum_{a,b}E_{ab}E_{ba}$, and $\pi_\lambda$ the discrete series of
\cref{p3:prop:dsfacts} (\cref{p3:gf:sutou}(iii)); its sign pattern $\varepsilon$ assigns to the entry $\lambda_a$ the sign $\delta_a$, so $\pi_\lambda$ is the
$\pi_{\lambda,\varepsilon}$ of statement (C) and of \cref{p3:gf:gen}. Pairings and norms are those of $\R^n$; a root $e_a-e_b$ has norm $\sqrt2$. A vector $z$ of a
$(\mathfrak g,K)$-module is \emph{$K$-highest of weight $\nu$} if $E_{aa}z=\nu_az$ for all $a$ and $E_{ab}z=0$ for every compact pair $(a,b)$ with $\lambda_a>\lambda_b$
(as in Part~III, with $\mu=\lambda$ there).

\begin{proposition}[\AnalysisTag{REP}\enspace No other unitary representation is seen]\label{p3:gf:in2}
Assume that $\lambda$ has the large gap for $\delta$ \textup{(}\cref{p3:def:gap}: $|\lambda_a-\lambda_b|\ge500n^3$ whenever $\delta_a\ne\delta_b$\textup{)}. Let
$\pi'$ be an irreducible unitary representation of $G$ with the infinitesimal character of $\pi_\lambda$, and let $n_\varepsilon(\pi')$ be the coefficient of
$[\pi_\lambda]$ in the expansion of \cref{p3:gf:gen}. If $n_\varepsilon(\pi')\ne0$, then $\pi'\cong\pi_\lambda$. Consequently \textup{(PC)} of \cref{p3:lem:pseudo}
holds for $\lambda$: $\tr\pi'(\psi)=0$ for every irreducible unitary $\pi'\not\cong\pi_\lambda$, $\psi$ a Clozel--Delorme pseudo-coefficient of $\pi_\lambda$.
\end{proposition}

\emph{Idea of the proof.} The coefficient $n_\varepsilon(\pi')$ is read off from the Euler characteristic $E(\pi')$ at one point; a non-zero value there forces a
$K$-type of $\pi'$ whose highest weight differs from $\Lambda$ by minus a sum of positive non-compact roots, up to a permutation inside runs of entries of one sign.
For a unitary module the Casimir bound excludes every such $K$-type except $\Lambda$ itself, because the large gap makes each non-compact root cost far more than the
bound allows. A unitary module containing the $K$-type $\Lambda$ is $\pi_\lambda$, by (DS2).

\begin{lemma}[\NumberTag{LIN}\enspace Casimir bound]\label{p3:gf:in2:cas}
Let $\mathcal H$ be a $(\mathfrak g,K)$-module with a positive definite Hermitian form satisfying \textup{(U)} of Part~III, on which $\mathcal C_n$ acts by
$\kappa_\lambda$. If $z\in\mathcal H$ is non-zero and $K$-highest of weight $\nu$, then $|\nu+\rho_c-\rho_n|^2\ge|\lambda|^2-4\langle\rho_c,\rho_n\rangle\ge|\lambda|^2-n^3$.
\end{lemma}

\begin{proof}
This is \cref{p3:gf:vzR:basic}(d) (with $\mu=\lambda$, $\gamma=\nu-\Lambda$), whose proof uses only (U), the action of $\mathcal C_n$, and part (c) there for $z$; it uses neither
the vector $x$ fixed in that setting nor the gap. We repeat it. Write $\mathcal C_n=\Omega_K+\sum(E_{ab}E_{ba}+E_{ba}E_{ab})$, the sum over the non-compact pairs with
$\lambda_a>\lambda_b$, $\Omega_K$ the sum of the $E_{ab}E_{ba}$ over the compact pairs. Then $\Omega_Kz=(|\nu|^2+2\langle\nu,\rho_c\rangle)z$ (\cref{p3:gf:vzR:basic}(c)),
$E_{ab}E_{ba}+E_{ba}E_{ab}=2E_{ab}E_{ba}-(E_{aa}-E_{bb})$, and $\langle z,E_{ab}E_{ba}z\rangle=-\|E_{ba}z\|^2\le0$ for a non-compact pair, the adjoint of $E_{ab}$ being
$-E_{ba}$ by (U). Hence $\kappa_\lambda\|z\|^2=\langle z,\mathcal C_nz\rangle\le(|\nu|^2+2\langle\nu,\rho_c\rangle-2\langle\nu,\rho_n\rangle)\|z\|^2$, i.e.\
$|\lambda|^2-|\rho|^2\le|\nu+\rho_c-\rho_n|^2-|\rho_c-\rho_n|^2$; and $|\rho|^2-|\rho_c-\rho_n|^2=4\langle\rho_c,\rho_n\rangle\le4n\bigl(\frac{n-1}2\bigr)^2\le n^3$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The $K$-type detected by $E$]\label{p3:gf:in2:det}
Let $X$ be a $(\mathfrak g,K)$-module of finite length with infinitesimal character $\lambda$ whose invariant $E(X)$ does not vanish at the point $\lambda-\rho_+$. Then $X$
has a $K$-type $\tau_{\Lambda_0}$ such that
\[
\Lambda_0+\rho_c-\rho_n=\lambda^\sigma-\sum_{\gamma\in A}\gamma,\qquad (\lambda^\sigma)_a=\lambda_{\sigma(a)},
\]
for a permutation $\sigma$ of $\{1,\dots,n\}$ with $\delta_{\sigma(a)}=\delta_a$ for all $a$, and a subset $A\subset\Delta_n^+$.
\end{lemma}

\begin{proof}
By \cref{p3:gf:vz64:E}(ii), $E(X)=N(X)\prod_{\beta\in\Delta(\mathfrak p^+)}(1-e^{-\beta})$ with $N(X)=\sum_{\Lambda_0}[X:\tau_{\Lambda_0}]\,\mathcal Ae^{\Lambda_0+\rho_c}$; the second
factor is the Laurent polynomial $\sum_{B\subset\Delta(\mathfrak p^+)}(-1)^{|B|}e^{-\sum_{\beta\in B}\beta}$, so the value at $\lambda-\rho_+$ is the finite sum
\[
\sum_{\Lambda_0}[X:\tau_{\Lambda_0}]\sum_{w\in W_K}\varepsilon(w)\sum_{B\subset\Delta(\mathfrak p^+)}(-1)^{|B|}\,\Bigl[w(\Lambda_0+\rho_c)-\sum_{\beta\in B}\beta=\lambda-\rho_+\Bigr]
\]
($[\cdot]$ the truth value). If it is non-zero, some term is: there are $\Lambda_0$ with $[X:\tau_{\Lambda_0}]\ne0$, $w\in W_K$ and $B$ with
$w(\Lambda_0+\rho_c)=\lambda-\rho_++\sum_B\beta$. Apply $w^{-1}$: $W_K$ fixes $\rho_+$ and permutes $\Delta(\mathfrak p^+)$ (Part~III, \emph{Notation}), so
$\Lambda_0+\rho_c=w^{-1}\lambda-\rho_++\sum_{\beta\in B'}\beta$ with $B'=w^{-1}B\subset\Delta(\mathfrak p^+)$, and $w^{-1}\lambda=\lambda^\sigma$ for the permutation $\sigma$
underlying $w^{-1}$, which preserves $\delta$. Now $-\rho_++\sum_{B'}\beta=\sum_{\beta\in\Delta(\mathfrak p^+)}c_\beta$ with $c_\beta=\frac12\beta$ for $\beta\in B'$ and
$c_\beta=-\frac12\beta$ otherwise. Each $\beta\in\Delta(\mathfrak p^+)$ is $\pm\gamma$ for exactly one $\gamma\in\Delta_n^+$, and $\beta\mapsto\gamma$ is a bijection
$\Delta(\mathfrak p^+)\to\Delta_n^+$ (the non-compact roots are $\Delta(\mathfrak p^+)\sqcup-\Delta(\mathfrak p^+)$); so the sum is $\sum_{\gamma\in\Delta_n^+}t_\gamma\frac12\gamma$ with
$t_\gamma=\pm1$, that is $\rho_n-\sum_{\gamma\in A}\gamma$ with $A=\{\gamma:t_\gamma=-1\}$.
\end{proof}

\emph{Runs.} For $a,a'$ with $\delta_a=\delta_{a'}$ write $a\sim a'$ if no $b$ with $\delta_b\ne\delta_a$ has $\lambda_b$ strictly between $\lambda_a$ and $\lambda_{a'}$. This is an
equivalence relation on each sign class; its classes, the \emph{runs}, are the maximal sets of coordinates of one sign whose entries are consecutive in the
decreasing order of all entries of $\lambda$. Under the large gap: (R1) if $\delta_a=\delta_{a'}$ and $a\not\sim a'$, then $|\lambda_a-\lambda_{a'}|\ge1000n^3$ (an entry of the other
sign lies strictly between, at distance $\ge500n^3$ from each); (R2) if $\delta_a\ne\delta_b$ and $\lambda_a>\lambda_b$, then every entry of the run of $a$ exceeds every
entry of the run of $b$ (for $a'\sim a$: $b$ is not between $\lambda_a$ and $\lambda_{a'}$, so $\lambda_{a'}>\lambda_b$; then for $b'\sim b$, $a'$ is not between $\lambda_b$ and
$\lambda_{b'}$, so $\lambda_{a'}>\lambda_{b'}$); (R3) $\rho_n$ is constant on each run, since $(\rho_n)_a=\frac12\sum_{b:\delta_b\ne\delta_a}\operatorname{sgn}(\lambda_a-\lambda_b)$ and
each such $b$ lies on the same side of all entries of the run of $a$.

\begin{lemma}[\AnalysisTag{REP}\,\CombinatoricsTag{COMB}\enspace Permutations inside runs]\label{p3:gf:in2:runs}
Assume the large gap. Let $\Lambda_0$ be $\Delta_c^+$-dominant integral, and suppose $\Lambda_0+\rho_c=\lambda^\sigma+s$ with $\sigma$ a permutation preserving $\delta$ and
$s=\rho_n-\sum_{\gamma\in A}\gamma$, $A\subset\Delta_n^+$. Then $\sigma$ maps each run onto itself, and $\langle\lambda^\sigma,\gamma\rangle\ge500n^3$ for every $\gamma\in\Delta_n^+$.
If moreover $A=\varnothing$, then $\sigma$ is the identity and $\Lambda_0=\Lambda$.
\end{lemma}

\begin{proof}
$s=\sum_{\gamma\in\Delta_n^+}\pm\frac12\gamma$, and the coordinate $a$ of $\gamma=e_c-e_d$ is non-zero only for $a\in\{c,d\}$; at most $n-1$ roots of $\Delta_n^+$ involve
$a$, so $|s_a|\le\frac{n-1}2$. For a compact positive root $e_a-e_b$ ($\delta_a=\delta_b$, $\lambda_a>\lambda_b$), $\langle\Lambda_0+\rho_c,e_a-e_b\rangle\ge1$ ($\Lambda_0$ is
dominant and $\langle\rho_c,\alpha\rangle\ge1$ for $\alpha\in\Delta_c^+$), so
\[
\lambda_{\sigma(a)}-\lambda_{\sigma(b)}\ge1-(s_a-s_b)>-n .\tag{$*$}
\]
\emph{Runs are preserved.} Fix a sign class, with runs $C_1,\dots,C_k$ listed by decreasing entries, and let $r(a)$ be the index of the run containing $\sigma(a)$. If
$\lambda_a>\lambda_b$ in this class and $r(b)<r(a)$, then $\lambda_{\sigma(b)}-\lambda_{\sigma(a)}\ge1000n^3$ by (R1), contradicting $(*)$. So $r$ is weakly increasing along the
class in decreasing order of entries; as $\sigma$ permutes the class, $r$ takes the value $j$ exactly $|C_j|$ times; hence $r(a)=j$ for $a\in C_j$, i.e.\ $\sigma(C_j)=C_j$.
\emph{Non-compact roots.} Let $\gamma=e_a-e_b\in\Delta_n^+$. Then $\sigma(a)\sim a$, $\sigma(b)\sim b$, and by (R2) $\lambda_{\sigma(a)}>\lambda_{\sigma(b)}$; the signs differ, so
$\langle\lambda^\sigma,\gamma\rangle=\lambda_{\sigma(a)}-\lambda_{\sigma(b)}\ge500n^3$.
\emph{The case $A=\varnothing$.} Then $\Lambda_0+\rho_c=\lambda^\sigma+\rho_n$. For $a,b$ in one run with $\lambda_a>\lambda_b$, (R3) and dominance give
$\lambda_{\sigma(a)}-\lambda_{\sigma(b)}=\langle\Lambda_0+\rho_c,e_a-e_b\rangle\ge1$; so $\sigma$ is an order-preserving bijection of each run onto itself, the identity.
Then $\Lambda_0=\lambda+\rho_n-\rho_c=\Lambda$.
\end{proof}

\begin{proof}[Proof of \cref{p3:gf:in2}]
\emph{The module.} $\pi'$ is admissible \cite[Thm.~8.1, p.~205]{Knapp1986}; its $K$-finite vectors are smooth and form a $(\mathfrak g,K)$-module $X$ \cite[Prop.~8.5,
p.~208]{Knapp1986}, irreducible \cite[Cor.~8.11, p.~212]{Knapp1986}, on which the centre of $U(\mathfrak g)$ acts by the infinitesimal character of $\pi_\lambda$; in
particular $\mathcal C_n$ acts on $X$ by the scalar by which it acts on the smooth vectors of $\pi_\lambda$, which is $\kappa_\lambda$ by (DS1) of \cref{p3:gf:dsinputs}.
The inner product of $\pi'$ restricted to $X$ satisfies (U), by the computation in the proof of \cref{p3:gf:vzR:DS2} (the operators $d\pi'(Y)$, $Y\in\mathfrak u(\delta)$, are
skew-Hermitian on smooth vectors). So \cref{p3:gf:in2:cas} applies to $X$.
\emph{The value of $E$.} By \cref{p3:gf:gen}, $[X]=\sum_{\varepsilon'}n_{\varepsilon'}(\pi')[\pi_{\lambda,\varepsilon'}]+\sum_{i:P_i\ne G}m_i[B_i]$ in $\mathcal K_\lambda$, each
$B_i$ satisfying the hypotheses of \cref{p3:gf:vz64:ind}. Apply the homomorphism $E$ (\cref{p3:gf:vz64:E}(i)): $E(B_i)=0$ (\cref{p3:gf:vz64:ind}), and
$E(\pi_{\lambda,\varepsilon'})=\pm e^{-\rho_+}\mathcal Ae^{\lambda_{\varepsilon'}}$ (\cref{p3:gf:vz64:ds}), a function supported on $W_K\lambda_{\varepsilon'}-\rho_+$; distinct patterns give distinct $W_K$-orbits ($W_K$ preserves the sign of each coordinate, and $\lambda_{\varepsilon'}$ carries each entry $x$ at a
  coordinate of sign $\varepsilon'(x)$), and $\lambda_\varepsilon=\lambda$. So the value of $E(X)$ at $\lambda-\rho_+$ is
$n_\varepsilon(\pi')$ times the value of $E(\pi_\lambda)=(-1)^{b(\lambda)}e^{-\rho_+}\mathcal Ae^{\lambda}$ there (here $\eta(\lambda)=1$, $\lambda$ being $\Delta_c^+$-dominant), which is
$(-1)^{b(\lambda)}\sum_{w\in W_K}\varepsilon(w)[w\lambda=\lambda]=(-1)^{b(\lambda)}$, $\lambda$ being regular. Hence $E(X)(\lambda-\rho_+)=\pm n_\varepsilon(\pi')\ne0$.
\emph{The $K$-type.} By \cref{p3:gf:in2:det}, $X$ has a $K$-type $\tau_{\Lambda_0}$ with $\Lambda_0+\rho_c-\rho_n=\lambda^\sigma-\sum_A\gamma$, and by \cref{p3:gf:in2:runs}
$\langle\lambda^\sigma,\gamma\rangle\ge500n^3$ for $\gamma\in A$. Let $z\in X$ be a highest weight vector of a copy of $\tau_{\Lambda_0}$; it is non-zero and $K$-highest of weight
$\Lambda_0$. By \cref{p3:gf:in2:cas}, using $|\lambda^\sigma|=|\lambda|$ and the Cauchy--Schwarz bound $|\sum_A\gamma|^2\le|A|\sum_A|\gamma|^2=2|A|^2$,
\[
|\lambda|^2-n^3\le\Bigl|\lambda^\sigma-\sum_{A}\gamma\Bigr|^2=|\lambda|^2-2\sum_{\gamma\in A}\langle\lambda^\sigma,\gamma\rangle+\Bigl|\sum_A\gamma\Bigr|^2\le|\lambda|^2-1000n^3|A|+2|A|^2 .
\]
Since $|A|\le\#\Delta_n^+=pq\le\frac{n^2}4$, the right side is at most $|\lambda|^2-|A|(1000n^3-\frac{n^2}2)$, which is $<|\lambda|^2-n^3$ if $|A|\ge1$. So $A=\varnothing$, and
\cref{p3:gf:in2:runs} gives $\Lambda_0=\Lambda$: the lowest $K$-type of $\pi_\lambda$ occurs in $\pi'$.
\emph{Identification.} Let $x\ne0$ be a highest weight vector of a copy of $\tau_\Lambda$ in $X$: a smooth vector of $\pi'$, $K$-highest of weight $\Lambda$, with
$d\pi'(\mathcal C_n)x=\kappa_\lambda x$. By (DS2) (\cref{p3:gf:dsinputs}, proved in \cref{p3:gf:vzR:DS2}; $\lambda$ has the large gap),
$\langle x,\pi'(g)x\rangle=\|x\|^2c_\lambda(g)=\|x\|^2\langle v_\Lambda,\pi_\lambda(g)v_\Lambda\rangle$ for all $g\in G$. Hence
$\langle\pi'(g)x,\pi'(h)x\rangle=\|x\|^2\langle\pi_\lambda(g)v_\Lambda,\pi_\lambda(h)v_\Lambda\rangle$ for $g,h\in G$, so
$\sum_ia_i\pi'(g_i)x\mapsto\|x\|\sum_ia_i\pi_\lambda(g_i)v_\Lambda$ is a well-defined isometric linear map between the spans, commuting with the actions of $G$; it extends
to an isometry, intertwining $\pi'$ and $\pi_\lambda$, from the closed span of $\pi'(G)x$ onto the closed span of $\pi_\lambda(G)v_\Lambda$. Both representations being
irreducible (\cref{p3:gf:sutou}(iii) for $\pi_\lambda$) and $x$, $v_\Lambda$ non-zero, these closed spans are the whole spaces, and $\pi'\cong\pi_\lambda$.
\emph{(PC).} Let $\pi'\not\cong\pi_\lambda$ be irreducible unitary. By Step~1 of the proof of \cref{p3:lem:pseudo}, $\tr\pi'(\psi)$ is the coefficient of $[\pi_\lambda]$ in the
expansion of $\pi'$; it is $0$ if $\pi'$ does not have the infinitesimal character of $\lambda$, and $n_\varepsilon(\pi')=0$ otherwise, by what was just proved.
\end{proof}

\begin{remark}[What this replaces, and what it does not]\label{p3:gf:in2:rem}
(i) For parameters with the large gap, \cref{p3:gf:in2} gives (PC) from Step~1 of the proof of \cref{p3:lem:pseudo}, the invariant $E$ of Part~III
(\cref{p3:gf:vz64:E,p3:gf:vz64:ind,p3:gf:vz64:ds}; not the computation for $A_{\mathfrak q}(\mu)$, \cref{p3:gf:vz64:aq}, nor statement (C)), and (DS2). Input~2
(Salamanca-Riba's Theorem~1.8), reduction (b) with Part~III, and Input~3 (statement (C)) are not used, nor is Knapp--Vogan's Thm.~5.64, which enters only \cref{p3:gf:vz64:aq}. The parameters $\varsigma_\tau$ have the
large gap for the signs of $Y_0$ and of every $W_j$ (\cref{p3:lem:gapcheck}).
(ii) The monochrome criterion of \cref{p3:lem:pseudo} is not used: the large gap alone suffices. Conversely the large gap is essential to this argument: in
\cref{p3:rem:U21}(i) the trivial representation of $\U(2,1)$ has $n_\varepsilon\ne0$ and does not contain $\tau_\Lambda$; there the gap is $1$.
(iii) The argument is the formal proof's: there the type kernel is an idempotent and the other unitary representations are excluded by the rigidity statement (DS2);
here the same statement is reached from the trace of the pseudo-coefficient.
\end{remark}
 
\begin{remark}[Two examples on $\U(2,1)$]\label{p3:rem:U21}
(i) $\lambda=\rho=(1,0,-1)$, $\pi_\lambda$ with pattern $(+,+,-)$. The entries form one run, and $0,-1$ carry opposite signs: the criterion fails.
Indeed the unitary non-tempered modules with this infinitesimal character are the trivial representation (one block, constituents all three
patterns) and $A_{\mathfrak q}$ with blocks $\{1,0\}(1,1),\{-1\}(1,0)$ or $\{1\}(1,0),\{0,-1\}(1,1)$; the pseudo-coefficient of $(+,+,-)$ has trace
$+1$ on the trivial representation and $-1$ on the last one.
(ii) $\lambda=(1,0,-N)$, $N\ge3$, pattern $(+,+,-)$ (our situation in miniature: the small run is $+$, the negative entry isolated). The runs are
$\{1,0\}$ and $\{-N\}$; the only non-tempered unitary module is $A_{\mathfrak q}$ with blocks $\{1,0\}(1,1),\{-N\}(1,0)$, with constituents $(+,-,+)$
and $(-,+,+)$; so $\tr\pi'(\psi)=0$ for every unitary $\pi'\not\cong\pi_\lambda$.
For the type kernel $e_\lambda$ itself no criterion is needed: $\pi'(e_\lambda)=0$ for every irreducible unitary $\pi'\not\cong\pi_\lambda$ by Schur
orthogonality (\cref{p3:prop:dsfacts}(e)). This is why the formalisation's route (\cref{p3:subsec:leanroute}) needs no classification.
\end{remark}

\begin{lemma}[\NumberTag{AUT}\enspace Association and the sign]\label{p3:lem:assoc}
Let $f=\psi\otimes\phi$ on $G(\Ah)$ and $f'=\psi'\otimes\phi$ on $G'(\Ah)$ (the same $\phi$ on $G_f=G'_f$). Then $f$ and $f'$ have the same
stable transfer $f^H$ to $H=\U^*_n$, provided
\[
\prod_\tau(-1)^{q(G_\tau)-q(G'_\tau)}=(-1)^{\#\Phi\,(pq-p'q')}=1,\qquad q(\U(p,q))=pq,
\]
which holds for any two spaces in the sense of \cref{p3:def:space} (see the end of the proof); in particular no parity hypothesis on $\#\Phi$
is needed.
\end{lemma}

\begin{proof}
At finite places the functions and the groups are equal and the inner twists differ by an inner automorphism of $\U(1_n)(E^+_v)$, which does
not change stable orbital integrals. At $\tau$, for $\gamma$ regular elliptic, the stable orbital integral of a pseudo-coefficient of a
discrete series representation with the infinitesimal character of $\varsigma_\tau$ is $(-1)^{q(G_\tau)}\vol(T_c(\R))^{-1}\,\Theta_{F_\tau}(\gamma^{-1})$ (convention of
\cite[p.~668]{HarrisLabesse2004}: $O_\gamma(f)=a\,\tau(\gamma)\Theta_\pi(\gamma)$, with Harris--Labesse's orientation; in the convention
$\pi(f)=\int f(g)\pi(g)\,dg$ the argument is $\gamma^{-1}$; $T_c$ the compact Cartan, measures transported by the inner
twist), $F_\tau$ the finite-dimensional representation with infinitesimal character $\varsigma_\tau$, independent of
the member and of the inner form (\cref{p3:gf:pcorb}, from \cref{p3:gf:arthur}, which writes out the orthogonality argument behind
\cite[Theorem~6.4, p.~89]{ArthurIOR1989} for $M=G$, the character formula of \cref{p3:gf:dsparam:ident} and Weyl's character formula); non-elliptic ones vanish (\cref{p3:gf:pcorb:cusp}). Hence the local transfers of
$\psi_\tau$ and $\psi'_\tau$ to $\U^*(\R)$ agree up to $(-1)^{q(G_\tau)-q(G'_\tau)}$ (if the local transfer includes Kottwitz's sign $e(G_\tau)=
(-1)^{q(G^*_\tau)-q(G_\tau)}$ they agree exactly, and the global product of the $e(G_v)$ is $1$ \cite[p.~290 and Proposition, p.~297]{Kottwitz1983}; with either
convention the global discrepancy is the displayed product). For $Y_0$, $q(G_\tau)=(r-\frac m2)\frac m2$, for $W_j$, $(r-m+j)(m-j)$. \emph{The sign is $1$ for any two spaces.} If $(J,x)$ is a
space, then at every finite place $\det J=N(\det x_v)^{-1}$ is a local norm from $E_v$ (no unimodularity or ramification hypothesis is needed),
and at every real place $\operatorname{sign}\det J=(-1)^q$. Hilbert reciprocity for $E/E^+$ gives $\prod_v(\det J,E/E^+)_v=1$, i.e.\
$(-1)^{q\#\Phi}=1$. So $q\#\Phi$ is even, hence $pq\#\Phi$ is even, for $G$ and for $G'$, and $(-1)^{\#\Phi(pq-p'q')}=1$. (Moreover, if $E/E^+$ is unramified at all
finite places, as here, then $\#\Phi$ itself is even: the quadratic character $\chi$ of $E/E^+$ has $\prod_v\chi_v(-1)=1$, $\chi_\tau(-1)=-1$ at
the $\#\Phi$ real places and $\chi_v(-1)=1$ at unramified $v$.) The formalisation assumes $\#\Phi$ even in two lemmas of its trace comparison; by
this argument that hypothesis is redundant for spaces that exist.
\end{proof}

\emph{Orbital integrals of a pseudo-coefficient on the compact Cartan subgroup.} Step~(1) of the proof of \cref{p3:gf:pcorb} needs the
value of the orbital integral of a pseudo-coefficient $\psi_\pi$ at a regular element of the compact Cartan subgroup. Arthur states it
\cite[Theorem~6.4, p.~89]{ArthurIOR1989}, and for $M=G$ his proof (p.~93) is the remark that the formula ``follows directly from the orthogonality
properties of characters of discrete series''. We write that argument out. It needs: Harish-Chandra's integration formula over the regular set,
the vanishing of the non-elliptic orbital integrals (\cref{p3:gf:pcorb:cusp}), the characters on $T_c$ of the discrete series \emph{and of the
non-degenerate limits of discrete series}, and Fourier analysis on the torus $T_c$. The limits of discrete series cannot be avoided: the function
$t\mapsto\overline{V(t)}\,O_t(\psi)$ below is determined by its Fourier coefficients, and those at the weights that are singular for a
noncompact root only are traces of limits of discrete series; the pseudo-coefficient kills these because they are irreducible tempered
representations different from $\pi$.

\emph{Notation.} $G=\U(p,q)$ with $J=\diag(1_p,-1_q)$, $n=p+q\ge2$, $K=G\cap\U(n)$, $T=T_c$ the diagonal subgroup, $\mathfrak g$, $\mathfrak k$, $\mathfrak t$
their Lie algebras and $\mathfrak p=\{X\in\mathfrak g:X^{\mathsf H}=X\}=\{X\text{ Hermitian}:JXJ=-X\}$, so that $\mathfrak g=\mathfrak k\oplus\mathfrak p$. As in
\cref{p3:gf:sutou}: $G^1=G\cap\mathrm{SL}_n(\C)$, $K^1$, $B=T\cap G^1$ (the compact Cartan subgroup of $G^1$), and $Z\cong\U(1)$ the scalar matrices, with
$G=ZG^1$, $T=ZB$. $W_K=S_p\times S_q$ acts on $T$ by $(k\cdot t)_i=t_{k^{-1}(i)}$, which is conjugation by the permutation matrix of $k$, an element of
$K$; and on $\Z^n$ by $(k\nu)_i=\nu_{k^{-1}(i)}$. For $\nu\in\Z^n$ let $e^\nu(t)=\prod_it_i^{\nu_i}$, so that $e^\nu(k\cdot t)=e^{k^{-1}\nu}(t)$, and put
\[
A_\nu=\sum_{k\in W_K}\det(k)\,e^{k\nu},\qquad V(t)=\prod_{i<j}(t_i-t_j),\qquad V_K(t)=\prod_{i<j,\ \varepsilon_i=\varepsilon_j}(t_i-t_j),
\]
$\varepsilon_i=1$ for $i\le p$ and $-1$ for $i>p$. Then $A_{k\nu}=\det(k)A_\nu$, and $A_\nu$, $V$, $V_K$ change by the factor $\det(k)$ under $t\mapsto k\cdot t$. They are
Laurent polynomials with integer coefficients, and $t^{-1}=\bar t$ on $T$, so $A_\nu(t^{-1})=\overline{A_\nu(t)}$ and $V(t^{-1})=\overline{V(t)}$. We call $\nu$
\emph{$K$-regular} if $\nu_i\ne\nu_j$ whenever $i\ne j$ and $\varepsilon_i=\varepsilon_j$, and \emph{regular} if all $\nu_i$ are distinct; for $K$-regular $\nu$ the
$|W_K|$ monomials $e^{k\nu}$ in $A_\nu$ are distinct (an element of $S_p\times S_q$ fixing $\nu$ is $1$). An element of $G$ is \emph{regular} if it has $n$
distinct eigenvalues; this is Harish-Chandra's notion \cite[\S3, p.~460]{HarishChandra1965TAMS}, since the eigenvalues of $\operatorname{Ad}(x)$ on
$\mathfrak g_\C=\mathfrak{gl}_n(\C)$ are the $x_i/x_j$ ($x_i$ the eigenvalues of $x$), so that the eigenvalue $1$ has multiplicity exactly $n=\operatorname{rank}\mathfrak g$
if and only if the $x_i$ are distinct. $G'$ is the set of regular elements and $T_{\rm reg}=T\cap G'=\{V\ne0\}$. For $t\in T$,
$|\det(\operatorname{Ad}(t^{-1})-1)_{\mathfrak g/\mathfrak t}|=\prod_{i\ne j}|t_j/t_i-1|=|V(t)|^2$. For a regular $\nu$, $\mu(\nu)=\nu-\frac{n-1}2(1,\dots,1)$ is a Harish-Chandra
parameter (its entries are distinct and lie in $\frac{n-1}2+\Z$), and $\pi_{\mu(\nu)}$ is the discrete series of \cref{p3:gf:sutou}(iii); conversely every
Harish-Chandra parameter is $\mu(\nu)$ for one regular $\nu\in\Z^n$. (For $n=1$, $G=T$ is abelian and the lemma below is Fourier inversion on $T$; we assume
$n\ge2$.) Haar measures $dg$ on $G$, $dt$ on $T$ are fixed, $\vol(T)=\int_Tdt$, and
$O_t(f)=\int_{T\backslash G}f(x^{-1}tx)\,dx$ as in \cref{p3:gf:pcorb}; the substitution $x\mapsto x^{-1}$ gives $O_t(f)=\int_{G/T}f(xtx^{-1})\,dx^*$, $dx^*$
the quotient of $dg$ by $dt$, which is Harish-Chandra's normalisation \cite[Lemma~91, p.~110]{HarishChandra1966}.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Orbital integrals of a pseudo-coefficient]\label{p3:gf:arthur}
Let $\pi=\pi_{\mu_\pi}$ be the discrete series of \cref{p3:gf:sutou}(iii) with Harish-Chandra parameter $\mu_\pi$ (every member of the set $\Pi$ of
\cref{p3:gf:pcorb} is one), and $\psi\in C_c^\infty(G)$ left and right $K$-finite, such that
\textup{(P1)} $\tr\pi(\psi)=1$ and $\tr\pi'(\psi)=0$ for every irreducible tempered representation $\pi'\not\cong\pi$, and
\textup{(P2)} $\tr S(\psi)=0$ for every basic representation $S$ of $G$ attached to a proper cuspidal parabolic subgroup.
Then for every regular $\gamma\in T$
\[
O_\gamma(\psi)=\vol(T)^{-1}\,\Theta_\pi(\gamma^{-1}).
\]
The pseudo-coefficients $\psi_\pi$ of the paragraph before \cref{p3:lem:espec} satisfy \textup{(P1)} and \textup{(P2)}.
\end{lemma}

\emph{Idea of the proof.} By Harish-Chandra's integration formula and the vanishing of the non-elliptic orbital integrals, $\tr\sigma(\psi)$ is,
for every irreducible tempered $\sigma$, an integral over $T$ of $|V|^2\Theta_\sigma$ against $t\mapsto O_t(\psi)$. For the discrete series and the
non-degenerate limits of discrete series, $V\Theta_\sigma$ runs (up to sign) through the alternating sums $A_\nu$, $\nu$ $K$-regular, which span
$V_K$ times all $W_K$-invariant trigonometric polynomials. So the numbers $\tr\sigma(\psi)$ given by (P1) fix every Fourier coefficient of the
$W_K$-invariant integrable function $V_K\overline VO_\cdot(\psi)$, and the candidate $\vol(T)^{-1}V_K\overline V\,\Theta_\pi(\cdot^{-1})$ has the same
coefficients by the orthogonality of the $A_\nu$; continuity gives equality at every regular point.

\begin{lemma}[\AnalysisTag{ANA}\enspace Compactness and continuity]\label{p3:gf:arthur:cont}
Let $\omega\subset T_{\rm reg}$ and $C\subset G$ be compact. Then $\{x\in G:x\omega x^{-1}\cap C\neq\varnothing\}$ is compact. Consequently, for
$f\in C_c(G)$, $O_t(f)$ is finite for $t\in T_{\rm reg}$ and $t\mapsto O_t(f)$ is continuous on $T_{\rm reg}$.
\end{lemma}

\begin{proof}
For $t\in T$ and Hermitian $X$ put $F_t(X)=\tr(t^{-1}e^{X}te^{-X})$. Write $X=\sum_ix_iP_i$ with distinct real $x_i$ and orthogonal projections $P_i$
($\sum_iP_i=1$). Since $t$ is unitary, $\tr(t^{-1}P_itP_j)=\tr\bigl((P_itP_j)^{\mathsf H}P_itP_j\bigr)=c_{ij}\ge0$, so
$F_t(sX)=\sum_{i,j}c_{ij}e^{s(x_i-x_j)}$ is a convex function of $s\in\R$. Moreover $\sum_jc_{ij}=\tr(t^{-1}P_it)=\tr P_i$ and $\sum_ic_{ij}=\tr P_j$, so
$\frac{d}{ds}F_t(sX)|_{s=0}=\sum_ix_i\tr P_i-\sum_jx_j\tr P_j=0$, and $s\mapsto F_t(sX)$ is non-decreasing on $[0,\infty)$. If it is bounded there, then
$P_itP_j=0$ whenever $x_i>x_j$; so $t$ maps the range of $P_j$ into the sum of the ranges of the $P_i$ with $x_i\le x_j$, hence preserves each
$E_c=\sum_{x_i\le c}P_i(\C^n)$, hence (being unitary) each $E_c^\perp$, hence each range of $P_i$: $t$ commutes with $X$. If moreover $t\in T_{\rm reg}$
and $X\in\mathfrak p$, then $X$ is diagonal (the eigenvalues of $t$ are distinct), and its diagonal vanishes ($JXJ=-X$), so $X=0$.

Let $S=\{X\in\mathfrak p:\tr X^2=1\}$ and $M=\sup_{y\in C}\tr(y^{\mathsf H}y)$. For each $(t,X)\in\omega\times S$ there is $s$ with $F_t(sX)>M$, and then
$F_{t'}(sX')>M$ for $(t',X')$ near $(t,X)$; by compactness of $\omega\times S$ and monotonicity there is $s_0$ with $F_t(sX)>M$ for all $s\ge s_0$ and
$(t,X)\in\omega\times S$. Every $x\in G$ is $x=k\exp X$ with $k\in K$, $X\in\mathfrak p$ (the polar decomposition before \cref{p3:gf:decay}), and for $t\in\omega$,
$\tr\bigl((xtx^{-1})^{\mathsf H}xtx^{-1}\bigr)=\tr(t^{-1}e^{2X}te^{-2X})=F_t(2X)$, because $k$ is unitary and $X$ Hermitian. So $xtx^{-1}\in C$ forces
$2(\tr X^2)^{1/2}<s_0$, and the set in question lies in the compact set $K\exp\{X\in\mathfrak p:\tr X^2\le s_0^2/4\}$. It is closed (if $x_mt_mx_m^{-1}\in C$,
$x_m\to x$, pass to a subsequence with $t_m\to t\in\omega$). Its image $\bar\Omega$ in $G/T$ is compact, and for $t\in\omega$,
$O_t(f)=\int_{\bar\Omega}f(xtx^{-1})\,dx^*$ ($C=\operatorname{supp}f$); the integrand is continuous on the compact set $\bar\Omega\times\omega$, hence
uniformly continuous, and $O_t(f)$ is finite and continuous on $\omega$. Every point of $T_{\rm reg}$ has a compact neighbourhood $\omega\subset T_{\rm reg}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Integration over the regular set]\label{p3:gf:arthur:weyl}
Let $\psi$ be as in \cref{p3:gf:arthur} and let $\Theta$ be a locally integrable function on $G$ which is continuous on $G'$ and satisfies
$\Theta(yxy^{-1})=\Theta(x)$ for $x\in G'$, $y\in G$. Then $|V|^2\Theta\,O_\cdot(\psi)$ is integrable on $T$, and
\[
\int_G\psi\,\Theta\,dg=|W_K|^{-1}\int_T|V(t)|^2\,\Theta(t)\,O_t(\psi)\,dt .
\]
\end{lemma}

\begin{proof}
\emph{Cartan subgroups.} A Cartan subgroup of $G$ is the centralizer $A=Z_G(\mathfrak h)$ of a Cartan subalgebra $\mathfrak h$ of $\mathfrak g$
\cite[Corollary of Lemma~5, p.~461]{HarishChandra1965TAMS}; it is abelian (its elements commute with a Cartan subalgebra $\mathfrak h_\C$ of
$\mathfrak{gl}_n(\C)$, i.e.\ are diagonal in a basis diagonalising $\mathfrak h_\C$, and so are its elements among themselves). $T=Z_G(\mathfrak t)$ is one.
Let $x\in G'$. Its centralizer $\mathfrak z(x)$ in $\mathfrak g$ is the set of fixed points of the conjugation of $\mathfrak{gl}_n(\C)$ defining $\mathfrak g$
on the centralizer of $x$ in $\mathfrak{gl}_n(\C)$, which consists of the matrices diagonal in an eigenbasis of $x$ ($\operatorname{Ad}(x)$ commutes with that conjugation);
so $\mathfrak z(x)$ is a Cartan subalgebra, of dimension $n$, and $x\in A_x=Z_G(\mathfrak z(x))$. If $x\in A=Z_G(\mathfrak h)$, then $\mathfrak h\subset\mathfrak z(x)$,
and both have dimension $n$, so $A=A_x$: a regular element lies in exactly one Cartan subgroup. For a Cartan subgroup $A$ let $A'=A\cap G'$ and
$G_A=\{yay^{-1}:y\in G,\ a\in A'\}$. The map $\phi_A(yA,a)=yay^{-1}$ from $G/A\times A'$ to $G$ is a local diffeomorphism: at $(yA,a)$ its differential is,
after translations, $(X+\mathfrak h,H)\mapsto(\operatorname{Ad}(a^{-1})-1)X+H$ on $\mathfrak g/\mathfrak h\times\mathfrak h$, which is bijective because $\operatorname{Ad}(a^{-1})-1$ is invertible on
$\mathfrak g/\mathfrak h$ for regular $a$ (its eigenvalues on the root spaces of $\mathfrak h_\C$ are $\xi_\alpha(a)^{-1}-1\ne0$). So $G_A$ is open (this is also
\cite[\S20, p.~488]{HarishChandra1965TAMS}).
If $yay^{-1}=y'a'y'^{-1}$ with $a,a'\in A'$, then $A$ and $(y^{-1}y')A(y^{-1}y')^{-1}$ are Cartan subgroups containing the regular element $a$, so
they are equal and $y^{-1}y'$ lies in the normalizer $\tilde A$ of $A$; hence the fibre of $\phi_A$ through $(yA,a)$ is $\{(ynA,n^{-1}an):n\in\tilde A\}$,
which has exactly $[W_A]$ points, $W_A=\tilde A/A$. And $W_A$ is finite: $\tilde A$ normalizes the Lie algebra of $A$, which is $\mathfrak z_{\mathfrak g}(\mathfrak h)=\mathfrak h$ ($\mathfrak h_\C$ is a Cartan subalgebra of $\mathfrak{gl}_n(\C)$, hence its own centralizer), the kernel of its action on $\mathfrak h$ is
$Z_G(\mathfrak h)=A$, and an element of $\tilde A$ acts on $\mathfrak h_\C$ trivially on the scalars, preserving the trace (as $\operatorname{Ad}$ does on $\mathfrak{gl}_n(\C)$), hence the trace-zero part $\mathfrak h_\C\cap\mathfrak{sl}_n(\C)$, and by permuting the finitely many roots, whose restrictions to that part span its dual; so its action on $\mathfrak h_\C=(\mathfrak h_\C\cap\mathfrak{sl}_n(\C))\oplus\C I_n$ is determined by the permutation of the roots, and $W_A$ embeds in the finite group of permutations of the roots. Let $\mathcal R$ be a set of representatives of the $G$-conjugacy classes of Cartan subgroups, containing
$T$. By the uniqueness just proved, the open sets $G_A$, $A\in\mathcal R$, are pairwise disjoint and cover $G'$; the non-empty ones are countably many,
being disjoint open subsets of the second countable space $G$ (the others contribute nothing); and $G\smallsetminus G'$ has measure zero
\cite[\S3, p.~460]{HarishChandra1965TAMS} (it is the zero set of the discriminant of the characteristic polynomial, a real-analytic function on the
connected manifold $G$ that is non-zero on $T_{\rm reg}$). Hence, $\int_GF=\sum_{A\in\mathcal R}\int_{G_A}F$ for
$F\in L^1(G)$, in particular for $F=\psi\Theta$.

\emph{Harish-Chandra's formula.} $G$ satisfies the hypotheses of \cite[\S7, p.~15]{HarishChandra1966} (reductive Lie algebra, $K$ compact,
$(k,X)\mapsto k\exp X$ a diffeomorphism $K\times\mathfrak p\to G$: it is the restriction of the polar diffeomorphism
$\U(n)\times\{\text{Hermitian}\}\to\GL_n(\C)$, and it maps $K\times\mathfrak p$ onto $G$ by the paragraph before \cref{p3:gf:decay}). For a Cartan subgroup $A$ with Haar measure $da$, $A_0=A$
its centre, $W_A$ the (finite) quotient of the normalizer of $A$ by $A$, and $dx^*$ the quotient measure on $G/A$,
\cite[Lemma~91, p.~110]{HarishChandra1966} gives
\[
\int_{G_A}f\,dg=[W_A]^{-1}\int_A\nu_A(a)\int_{G/A}f(xax^{-1})\,dx^*\,da\qquad(f\in C_c(G_A)),
\]
where
\[
\nu_A(a)=|\det(\operatorname{Ad}(a^{-1})-1)_{\mathfrak g/\mathfrak h}|
\]
(proved there from the regularity of $\phi_A$ and the fact that its fibres have $[W_A]$ points,
which it quotes from \cite[\S20, pp.~488--489]{HarishChandra1965TAMS}, where they are proved for acceptable groups; for $G$ both are proved above). Both sides are integrals against Borel measures on $G_A$ that are finite on compact sets (for the
right side: a function in $C_c(G_A)$, $\ge0$, equal to $1$ on a given compact set has finite integral), hence Radon measures on the second countable
space $G_A$ that agree on $C_c(G_A)$; so the formula holds for all Borel $f\ge0$ (Tonelli on $A\times G/A$ for the right side), and then, by Fubini,
for $f\in L^1(G_A)$, the inner integral being absolutely convergent for almost every $a$.

\emph{The compact Cartan subgroup.} For $A=T$: $W_T=W_K$ (the group $W_G$ of \cref{p3:gf:pcorb}), $\nu_T=|V|^2$ (notation above), and
$\int_{G/T}f(xtx^{-1})\,dx^*=O_t(f)$. Apply the formula to $f=|\psi\Theta|\in L^1(G_T)$: since $\Theta(xtx^{-1})=\Theta(t)$ on $T_{\rm reg}$,
$\int_T|V|^2|\Theta|\,O_t(|\psi|)\,dt=|W_K|\int_{G_T}|\psi\Theta|<\infty$; as $|O_t(\psi)|\le O_t(|\psi|)$, the function $|V|^2\Theta\,O_\cdot(\psi)$ is integrable, and
the formula for $f=\psi\Theta$ gives $\int_{G_T}\psi\Theta=|W_K|^{-1}\int_T|V|^2\Theta\,O_t(\psi)\,dt$.

\emph{The other Cartan subgroups.} Let $A\in\mathcal R$, $A\ne T$. If $A$ were compact, it would lie in a conjugate $yKy^{-1}$ (the argument given in the notation paragraph before \cref{p3:gf:pcorb} below); a regular $a\in A$ would then lie in a maximal torus of the connected compact group $yKy^{-1}$, conjugate under
$yKy^{-1}$ to $yTy^{-1}$; so some conjugate of $a$ would lie in $T\cap G'$, and $A$ and $T$, the Cartan subgroups containing the two conjugate regular
elements, would be conjugate, contrary to the choice of $\mathcal R$. So $A$ is not compact, and for $a\in A'$ the centralizer of $a$, which contains $A$,
is not compact. By (P2) and \cref{p3:gf:pcorb:cusp}(b), $\int_{G/A}\psi(xax^{-1})\,dx^*=0$ for $a\in A'$ (this is the orbital integral of
\cref{p3:gf:pcorb:cusp} up to the positive factor relating the quotient measures, after $x\mapsto x^{-1}$); and $\nu_A=0$ on $A\smallsetminus A'$. The formula
for $f=\psi\Theta\in L^1(G_A)$ gives $\int_{G_A}\psi\Theta=0$. Summing over $\mathcal R$ proves the lemma.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Discrete series and limits of discrete series on $T$]\label{p3:gf:arthur:chars}
For every $K$-regular $\nu\in\Z^n$ there is an irreducible tempered unitary representation $\sigma_\nu$ of $G$ such that:
\textup{(a)} $f\mapsto\tr\sigma_\nu(f)$ $(f\in C_c^\infty(G))$ is given by a locally integrable function $\Theta_{\sigma_\nu}$ which is continuous on $G'$ and
invariant under conjugation there, and
\[
\Theta_{\sigma_\nu}(t)=c_\nu\,A_\nu(t)/V(t)\qquad(t\in T_{\rm reg})
\]
with a sign $c_\nu\in\{\pm1\}$;
\textup{(b)} if $\nu$ is regular, $\sigma_\nu=\pi_{\mu(\nu)}$;
\textup{(c)} for the discrete series $\pi=\pi_{\mu_\pi}$ of \cref{p3:gf:arthur}, with $\mu_\pi=\mu(\nu_\pi)$, $\nu_\pi$ regular: $\sigma_\nu\cong\pi$ if and only if $\nu\in W_K\nu_\pi$.
\end{lemma}

\begin{proof}
\emph{(1) On $G^1$.} Let $\lambda^1$ be the differential of the character $e^\nu|_B$ of $B$, an element of the lattice $L$ of \cref{p3:gf:dsparam:ident},
and note that $e^{k\nu}|_B=\xi_{k\lambda^1}$ for $k\in W_K$ ($B$ is connected). The Weyl denominator $D=\xi_\delta\prod_{i<j}(1-\xi_{-(e_i-e_j)})$ of the
standard positive system is $V|_B$: indeed $V=e^{(n-1,n-2,\dots,0)}\prod_{i<j}(1-t_j/t_i)$, and $e^{(n-1,\dots,0)}|_B$ has differential $\delta$, the half sum
of the standard positive roots (the two differ by a multiple of $(1,\dots,1)$). The Weyl denominator of any other positive system is $\pm D$
(\cref{p3:gf:dsparam:ident}, notation). We define an irreducible tempered unitary representation $\omega_\nu$ of $G^1$ whose character, a locally
integrable function, continuous on the regular set of $G^1$ \cite[Thm.~10.25, p.~356]{Knapp1986}, \cite[Thm.~2, p.~477]{HarishChandra1965TAMS} (as in the
proof of statement (C) of Part~III: \cite[Thm.~8.1, Thm.~10.2, Cor.~8.14, Prop.~10.24]{Knapp1986}), is on the regular set $B'$ of $B$
\[
\Theta_{\omega_\nu}=\pm(-1)^{pq}\sum_{k\in W_K}\det(k)\,\xi_{k\lambda^1}\big/D=\pm(-1)^{pq}A_\nu/V .
\tag{$*$}
\]
\emph{If $\nu$ is regular}, $\lambda^1$ is regular and $\omega_\nu=\omega(\lambda^1)$, the discrete series of \cref{p3:gf:dsparam:ident}; $(*)$ is (AS1)
($q_1=pq$, $N_{\lambda^1}=\sum_{k\in W_K}\det(k)\xi_{k\lambda^1}$, $D_{\lambda^1}=\pm D$). It is tempered: its $K^1$-finite coefficients are bounded and square
integrable, hence in $L^{2+\varepsilon}(G^1)$ for every $\varepsilon>0$.
\emph{If $\nu$ is singular} ($\nu_i=\nu_j$ for some $i,j$ with $\varepsilon_i\ne\varepsilon_j$), then $\langle\lambda^1,\alpha\rangle=0$ for some noncompact root $\alpha$, and
$\langle\lambda^1,\alpha\rangle\ne0$ for every compact root $\alpha=e_i-e_j$, $\varepsilon_i=\varepsilon_j$. Fix a positive system $\Delta^+$ for which $\lambda^1$ is dominant (order
the indices by decreasing $\nu_i$, breaking ties arbitrarily). $G^1$ is linear connected reductive with $\operatorname{rank}G^1=\operatorname{rank}K^1$, its
complexification $\mathrm{SL}_n(\C)$ is simply connected, and $\lambda^1$ is analytically integral, hence so is $\lambda^1+\delta$. Let $\eta=N\delta_{\Delta^+}$ ($\delta_{\Delta^+}$ the half sum of $\Delta^+$) with $N$
so large that $\langle\lambda^1+\eta,\alpha\rangle$ exceeds, for every $\alpha\in\Delta^+$, the bound under which Knapp proves the square integrability of his
function \cite[Lemma~9.21(c), proof on p.~317]{Knapp1986}; then the discrete series $\pi_{\lambda^1+\eta}$ of \cite[Thm.~9.20, p.~310]{Knapp1986} is
constructed there with complete proof, and $\eta$ is an admissible choice (Knapp's $\mu$) in Knapp's definition of the limit of discrete series
$\pi(\lambda^1,\Delta^+)=\psi^{\lambda^1+\eta}_{\lambda^1}(\pi_{\lambda^1+\eta})$ \cite[p.~460]{Knapp1986}. By \cite[Cor.~12.27, p.~461]{Knapp1986} (from Thm.~12.26(a),(b),
p.~460, and Thm.~8.53), since $\langle\lambda^1,\alpha\rangle\ne0$ for every compact $\Delta^+$-simple root, $\omega_\nu:=\pi(\lambda^1,\Delta^+)$ is an irreducible tempered
unitary representation of $G^1$. Its character on $B'$: by \cite[Thm.~12.7(a), p.~436]{Knapp1986} the numerator on $B$ of $\pi_{\lambda^1+\eta}$, for the positive
system $\Delta^+$ that makes $\lambda^1+\eta$ dominant, is $(-1)^{pq}\sum_{k\in W_K}\det(k)\xi_{k(\lambda^1+\eta)}$, and $\pi_{\lambda^1+\eta}$ has infinitesimal character
$\lambda^1+\eta$ (Thm.~9.20(a)); \cite[Prop.~10.44(b), (10.76)--(10.77), p.~379]{Knapp1986}, applied with $T=B$ (connected, so $t_0=1$), the positive system
$\Delta^+$, Knapp's $\lambda$ and $\nu$ being our $\lambda^1$ and $\eta$ (both $\Delta^+$-dominant, $\eta$ integral), and $q_w=(-1)^{pq}\det(w)$ for $w\in W_K$, $q_w=0$ otherwise, gives
$D_{\Delta^+}\Theta_{\omega_\nu}=(-1)^{pq}\sum_{k\in W_K}\det(k)\xi_{k\lambda^1}$ on $B'$, with $D_{\Delta^+}=\pm D$. This is $(*)$.

\emph{(2) The central character.} By Schur's lemma $\omega_\nu(\zeta I_n)$ is a scalar $\chi(\zeta)$ for $\zeta\in\mu_n$, so $\tr\omega_\nu(f(\zeta^{-1}\cdot))=\chi(\zeta)\tr\omega_\nu(f)$
and $\Theta_{\omega_\nu}(\zeta x)=\chi(\zeta)\Theta_{\omega_\nu}(x)$ almost everywhere, hence on the regular set by continuity. On $B$, $V(\zeta b)=\zeta^{n(n-1)/2}V(b)$ and
$A_\nu(\zeta b)=\zeta^{\sum_i\nu_i}A_\nu(b)$; as $A_\nu\ne0$ somewhere on the dense set $B'$ (its monomials are distinct), $(*)$ gives $\chi(\zeta)=\zeta^{s_\nu}$ with
$s_\nu=\sum_i\nu_i-\frac{n(n-1)}2$. For regular $\nu$, $s_\nu=\sum_i\mu(\nu)_i=s_{\mu(\nu)}$, the exponent of \cref{p3:gf:sutou}(iii).

\emph{(3) Passage to $G$.} Put $\sigma_\nu(zg_1)=z^{s_\nu}\omega_\nu(g_1)$ ($z\in Z$, $g_1\in G^1$). Exactly as in the proof of \cref{p3:gf:sutou}(iii) this is a well
defined irreducible unitary representation of $G$; for regular $\nu$ it is $\pi_{\mu(\nu)}$ by the definition there, which is (b). The $K$-finite vectors of
$\sigma_\nu$ and the $K^1$-finite vectors of $\omega_\nu$ coincide (as in \cref{p3:gf:sutou}(iv)), and a coefficient satisfies $c(zg_1)=z^{s_\nu}c_1(g_1)$; by
\cref{p3:gf:sutou}(i) for the $Z$-invariant function $|c|^{2+\varepsilon}$, $\int_G|c|^{2+\varepsilon}=\kappa\int_{G^1}|c_1|^{2+\varepsilon}<\infty$: $\sigma_\nu$ is tempered.
For $f\in C_c^\infty(G)$ put $f^{(s)}(g_1)=\int_Zf(zg_1)z^{s}\,dz$ ($s=s_\nu$), a function in $C_c^\infty(G^1)$ (its support lies in the compact set $G^1\cap Z\operatorname{supp}f$).
By \cref{p3:gf:sutou}(i), for vectors $u,v$, $\langle\sigma_\nu(f)u,v\rangle=\kappa\int_Z\int_{G^1}f(zg_1)z^{s}\langle\omega_\nu(g_1)u,v\rangle\,dg_1\,dz=\kappa\langle\omega_\nu(f^{(s)})u,v\rangle$,
so $\sigma_\nu(f)=\kappa\,\omega_\nu(f^{(s)})$ is of trace class and
\[
\tr\sigma_\nu(f)=\kappa\int_{G^1}f^{(s)}\Theta_{\omega_\nu}\,dg_1=\kappa\int_Z\int_{G^1}f(zg_1)\,z^{s}\Theta_{\omega_\nu}(g_1)\,dg_1\,dz=\int_Gf\,\Theta_{\sigma_\nu}\,dg,
\]
where
\[
\qquad \Theta_{\sigma_\nu}(zg_1):=z^{s}\Theta_{\omega_\nu}(g_1).
\]
The function $\Theta_{\sigma_\nu}$ is well-defined (by (2), $\Theta_{\omega_\nu}(\zeta g_1)=\zeta^{s}\Theta_{\omega_\nu}(g_1)$), and the last equality is \cref{p3:gf:sutou}(i) for $F=f\Theta_{\sigma_\nu}$,
which is integrable: $\int_G|F|\le\kappa\int_{G^1}\sup_z|f(zg_1)|\,|\Theta_{\omega_\nu}(g_1)|\,dg_1<\infty$, the supremum being a bounded function with compact
support. In the same way $\Theta_{\sigma_\nu}$ is locally integrable. It is continuous and conjugation invariant on $G'$, since $(z,g_1)\mapsto zg_1$ is a local
diffeomorphism (\cref{p3:gf:sutou}(i)) mapping $Z\times(G^1)'$ onto $G'$ and $\Theta_{\omega_\nu}$ has these properties on $(G^1)'$. For $t=zb\in T_{\rm reg}$ ($z\in Z$,
$b\in B'$), $(*)$ gives $\Theta_{\sigma_\nu}(t)=c_\nu z^{s}A_\nu(b)/V(b)=c_\nu A_\nu(zb)/V(zb)$ with $c_\nu=\pm(-1)^{pq}$, by the homogeneity in (2). This is (a).

(c) If $\nu$ is regular, $\sigma_\nu=\pi_{\mu(\nu)}\cong\pi_{\mu(\nu_\pi)}$ if and only if $\mu(\nu)\in W_K\mu(\nu_\pi)$ (\cref{p3:gf:sutou}(iii)), i.e.\ $\nu\in W_K\nu_\pi$. If
$\nu$ is singular and $\sigma_\nu\cong\pi$, the two characters, continuous on $G'$ and equal almost everywhere, agree on $T_{\rm reg}$: $c_\nu A_\nu=c_\pi A_{\nu_\pi}$
there, hence as Laurent polynomials ($T_{\rm reg}$ is dense). Both have $|W_K|$ distinct monomials with coefficients $\pm1$, so $\{k\nu\}=\{k\nu_\pi\}$ and
$\nu\in W_K\nu_\pi$, which is impossible since $\nu_\pi$ is regular and $\nu$ is not.
\end{proof}

\begin{proof}[Proof of \cref{p3:gf:arthur}]
The pseudo-coefficients $\psi_\pi$ satisfy (P1) (paragraph before \cref{p3:lem:espec}) and (P2) (\cref{p3:gf:pcorb:cusp}, hypothesis and the example given
there). Let $\nu_\pi=\mu_\pi+\frac{n-1}2(1,\dots,1)$, so $\pi=\sigma_{\nu_\pi}$; put $c_\pi=c_{\nu_\pi}$ (\cref{p3:gf:arthur:chars}(b)); so $\Theta_\pi(t^{-1})=c_\pi\overline{A_{\nu_\pi}(t)}/\overline{V(t)}=\overline{\Theta_\pi(t)}$
on $T_{\rm reg}$.

\emph{(1) The function to be determined.} Put $g(t)=V_K(t)\overline{V(t)}\,O_t(\psi)$ on $T_{\rm reg}$. Let $\nu^0=(p-1,p-2,\dots,0;\,q-1,\dots,0)$; it is $K$-regular, and
$A_{\nu^0}=V_K$ (the product of the Vandermonde determinants of the two blocks). By \cref{p3:gf:arthur:weyl} for $\Theta=\Theta_{\sigma_{\nu^0}}$
(\cref{p3:gf:arthur:chars}(a)), $|V|^2|\Theta_{\sigma_{\nu^0}}||O_\cdot(\psi)|=|V||V_K||O_\cdot(\psi)|=|g|$ is integrable on $T$. And $g(k\cdot t)=\det(k)^2g(t)=g(t)$ for
$k\in W_K$ ($O_{k\cdot t}=O_t$, $k\cdot t$ being a conjugate of $t$).

\emph{(2) Its pairings.} Let $\nu$ be $K$-regular. On the dense open set $\{V_K\ne0\}\supset T_{\rm reg}$ put $s_\nu=A_\nu/V_K$, a $W_K$-invariant function; on $T_{\rm reg}$, $s_\nu g=A_\nu\overline V\,O_\cdot(\psi)$. By (P1), \cref{p3:gf:arthur:chars}(c), \cref{p3:gf:arthur:chars}(a) and \cref{p3:gf:arthur:weyl} (for $\Theta=\Theta_{\sigma_\nu}$, using
$|V|^2/V=\overline V$ and $c_\nu^2=1$),
\[
[\nu\in W_K\nu_\pi]=\tr\sigma_\nu(\psi)=|W_K|^{-1}\int_T|V|^2\,c_\nu\frac{A_\nu}{V}\,O_t(\psi)\,dt=c_\nu|W_K|^{-1}\int_Ts_\nu\,g\,dt .
\]
\emph{The candidate.} Put $g_0(t)=\vol(T)^{-1}V_K(t)\overline{V(t)}\,\Theta_\pi(t^{-1})=\vol(T)^{-1}c_\pi V_K\overline{A_{\nu_\pi}}$, a $W_K$-invariant trigonometric polynomial.
Then $s_\nu g_0=\vol(T)^{-1}c_\pi A_\nu\overline{A_{\nu_\pi}}$, and since $\int_Te^\alpha\overline{e^\beta}\,dt=\vol(T)\,[\alpha=\beta]$,
\[
\int_Ts_\nu g_0\,dt=c_\pi\sum_{k,k'\in W_K}\det(k)\det(k')\,[k\nu=k'\nu_\pi].
\]
If $\nu\notin W_K\nu_\pi$ this is $0$. If $\nu=w\nu_\pi$ with $w\in W_K$, then $k\nu=k'\nu_\pi$ if and only if $k'=kw$ ($\nu_\pi$ is regular), and the sum is
$c_\pi|W_K|\det(w)$; moreover $\sigma_\nu\cong\pi$ (\cref{p3:gf:arthur:chars}(c)), so their characters agree on $T_{\rm reg}$, $c_\nu A_{w\nu_\pi}=c_\nu\det(w)A_{\nu_\pi}=c_\pi A_{\nu_\pi}$,
i.e.\ $c_\pi\det(w)=c_\nu$. In both cases $\int_Ts_\nu g_0\,dt=c_\nu|W_K|[\nu\in W_K\nu_\pi]$. (This is the orthogonality relation
$\vol(T)^{-1}|W_K|^{-1}\int_T|V|^2\Theta_{\sigma_\nu}\overline{\Theta_\pi}\,dt=[\sigma_\nu\cong\pi]$.) Comparing with (2): $\int_Ts_\nu(g-g_0)\,dt=0$ for every $K$-regular $\nu$.

\emph{(3) All Fourier coefficients vanish.} Let $P$ be a $W_K$-invariant trigonometric polynomial on $T$. Then $PV_K=\sum_\alpha a_\alpha e^\alpha$ is alternating:
$a_{k\alpha}=\det(k)a_\alpha$. So $a_\alpha=0$ if $\alpha$ is fixed by a transposition in $W_K$, i.e.\ if $\alpha$ is not $K$-regular, and grouping the $K$-regular
$\alpha$ into $W_K$-orbits, $PV_K=\sum_{\nu\in R}a_\nu A_\nu$ for a finite set $R$ of $K$-regular representatives. Hence $P=\sum_{\nu\in R}a_\nu s_\nu$ on $\{V_K\ne0\}$, which
has full measure, and $\int_TP(g-g_0)\,dt=0$ (each $s_\nu g=c_\nu|V|^2\Theta_{\sigma_\nu}O_\cdot(\psi)$ is integrable by \cref{p3:gf:arthur:weyl}, and $s_\nu g_0$ is a trigonometric polynomial). For $\alpha\in\Z^n$ let $P_\alpha=\sum_{k\in W_K}e^\alpha(k\cdot t)$; it is $W_K$-invariant, and since $g-g_0$ is $W_K$-invariant and $dt$ is invariant
under the automorphisms $t\mapsto k\cdot t$, $\int_Te^\alpha(g-g_0)\,dt=|W_K|^{-1}\int_TP_\alpha(g-g_0)\,dt=0$. The trigonometric polynomials form a subalgebra
of $C(T)$ that contains the constants, is stable under complex conjugation and separates points, hence is dense (Stone--Weierstrass); so
$\int_T\varphi\,(g-g_0)\,dt=0$ for every $\varphi\in C(T)$, the complex measure $(g-g_0)\,dt$ is zero (uniqueness in the Riesz representation theorem), and
$g=g_0$ almost everywhere.

\emph{(4) Conclusion.} On $T_{\rm reg}$, $V_K\overline V\ne0$, so $O_t(\psi)=\vol(T)^{-1}\Theta_\pi(t^{-1})$ for almost every $t\in T_{\rm reg}$. Both sides are continuous
on $T_{\rm reg}$ (\cref{p3:gf:arthur:cont}; the right side is $\vol(T)^{-1}c_\pi\overline{A_{\nu_\pi}/V}$), and $T_{\rm reg}$ is open, so they agree everywhere on $T_{\rm reg}$.
\end{proof}

\begin{remark}[Orthogonality proof of the orbital-integral formula]\label{p3:gf:arthur:rem}
\emph{Cited, proved in the sources:} Harish-Chandra's integration formula over the conjugates of a Cartan subgroup \cite[Lemma~91, p.~110]{HarishChandra1966}
(its short proof uses \cite[\S20]{HarishChandra1965TAMS}) and the regularity theorem \cite[Thm.~2, p.~477]{HarishChandra1965TAMS}; Atiyah--Schmid's
character formula through \cref{p3:gf:dsparam:ident}; for the limits of discrete series of $\mathrm{SU}(p,q)$, Knapp's Thm.~9.20 (at a parameter far from all
walls, where his proof covers it), Thm.~12.7(a), Prop.~10.44(b) and Cor.~12.27 with Thm.~12.26 \cite{Knapp1986}; Knapp's proofs of the
last three use, within his book, Hirai's patching conditions (his Thm.~11.18, proved there for $\mathrm{SL}(2,\R)$) and Harish-Chandra's
results his Thms.~10.36, 10.40 and 12.17, which he states with references and without proof. \emph{Proved in \TheDocument{}:}
\cref{p3:gf:pcorb:cusp} (the non-elliptic orbital integrals vanish), \cref{p3:gf:sutou}. \emph{Not used:} Arthur's Theorem~6.4 itself, his descent
formula, and Harish-Chandra's results on orbital integrals of Schwartz functions (the case Arthur calls ``a standard result of Harish-Chandra'').
\emph{Route.} Chosen: Fourier analysis on $T$ of the function $V_K\overline V\,O_\cdot(\psi)$, whose Fourier coefficients are the traces of $\psi$ in the
discrete series and the non-degenerate limits of discrete series; this is the orthogonality argument of Arthur's one-sentence proof. Alternative:
Harish-Chandra's orthogonality relations on $B$ \cite[Lemma~81 and its Corollary~1, p.~93]{HarishChandra1966} with his formula
$\Theta_\omega(f)=(-1)^m[W_G]^{-1}\int_BF_f\Phi_\omega\,db$ \cite[Lemma~79, p.~90]{HarishChandra1966}; these are stated for connected semisimple acceptable
groups (\S39, p.~90) and for $\mathfrak z$-finite functions in Harish-Chandra's Schwartz space, involve the discrete series only, and do not cover a
compactly supported pseudo-coefficient on $\U(p,q)$ as they stand.
\end{remark}
\emph{Orbital integrals of pseudo-coefficients.} The proof of \cref{p3:lem:assoc} uses the value of the stable orbital integral of a
pseudo-coefficient at a regular elliptic element, and the vanishing of its orbital integrals at the other regular elements. We derive the value from
\cref{p3:gf:arthur} (Arthur's \cite[Theorem~6.4, p.~89]{ArthurIOR1989} in the case $M=G$, with its proof written out), together with the character formula of the discrete series on
the compact Cartan subgroup proved by Atiyah and Schmid (\cref{p3:gf:dsparam:ident}) and Weyl's character formula; the value is computed for each
discrete series separately, so no description of $L$-packets is needed. The vanishing is \cref{p3:gf:pcorb:cusp} below.

\emph{Notation.} $G=\U(p,q)$, $n=p+q$, $q(G)=pq=\tfrac12\dim G/K$; $T_c$ the diagonal compact Cartan subgroup, $W=S_n$ the Weyl group of
$(G_\C,T_c)$, acting on $T_c$ by permuting the diagonal entries, and $W_G=W_K=S_p\times S_q$ the subgroup induced by the normaliser of $T_c$ in $G$
(the group $W_G$ of \cref{p3:gf:sutou}, (B1) and (ii)). Fix a regular integral Harish-Chandra parameter $\lambda$, let $F$ be the irreducible
finite-dimensional representation of $G$ with infinitesimal character $\chi_\lambda$, and let $\Pi$ be the set of (classes of) discrete series
representations of $G$ with infinitesimal character $\chi_\lambda$. These are the $\pi_{w\lambda}$ of \cref{p3:gf:sutou}(iii), $w$ running over representatives of $W_K\backslash W$ (as $\pi_{w\lambda}\cong\pi_{w'\lambda}$ iff $w'\lambda\in W_Kw\lambda$), pairwise
inequivalent, so $|\Pi|=|W_K\backslash W|$. Indeed, let $\pi\in\Pi$. The centre $Z$ of $G$ acts by a character $z\mapsto z^m$, and $G=Z\,G^1$, so $\pi|_{G^1}$ is
irreducible with square-integrable coefficients, hence equivalent to some $\omega(\nu^1)$, $\nu^1\in L$ regular, by Atiyah--Schmid's exhaustion ((AS1), last assertion, as in the proof of
\cref{p3:gf:dsparam:ident}). The centre $\mathfrak z^1$ of $U(\mathfrak{sl}_n(\C))$ acts on $\omega(\nu^1)$ by $\chi^1_{\nu^1}$ (\cref{p3:gf:dsparam:facts}(iii)), and
on $\pi$ by the restriction of $\chi_\lambda$, which is $\chi^1_{\lambda^1}$: for $Z\in\mathfrak z^1$ the decomposition
$Z\in U(\mathfrak t^1_\C)\oplus\sum_{\alpha\in\Delta^+}U(\mathfrak{sl}_n(\C))E_\alpha$ of \cite[Lemma~8.17, p.~219]{Knapp1986} is also the one in $U(\mathfrak{gl}_n(\C))$,
and $\delta$ vanishes on $I_n$, so by \cite[(8.25), p.~220]{Knapp1986} $\chi_{\nu'}(Z)=\chi^1_{\nu'|\mathfrak t^1}(Z)$ for every $\nu'$; $I_n$ acts on $\pi$ by
$m=\chi_\lambda(I_n)=\sum_i\lambda_i$ (differentiate the central character; $\gamma(I_n)=I_n$ in \cite[(8.24), p.~220]{Knapp1986}). Put
$\nu=\nu^1+\frac1n\sum_i\lambda_i\,(1,\dots,1)$. The centre of $U(\mathfrak{gl}_n(\C))=U(\mathfrak{sl}_n(\C))\otimes\C[I_n]$ is $\mathfrak z^1\otimes\C[I_n]$, and
$\chi_\nu$, $\chi_\lambda$ agree on $\mathfrak z^1$ (both restrict to $\chi^1_{\nu^1}=\chi^1_{\lambda^1}$) and on $I_n$ (both give $\sum_i\lambda_i$); so $\chi_\nu=\chi_\lambda$,
and $\nu\in W\lambda$ by \cite[Prop.~8.20, p.~224]{Knapp1986} for $\mathfrak{gl}(n,\C)$ (its proof uses the surjectivity in \cite[Thm.~8.18, p.~220]{Knapp1986},
which Knapp proves for $\mathfrak{gl}(n,\C)$). With $\nu=w\lambda$, $\pi$ and $\pi_{w\lambda}$ have the same central character and equivalent restrictions to $G^1$
(\cref{p3:gf:sutou}(iii)), and an intertwiner for $G^1$ commutes with the scalars $\pi(z)$, so $\pi\cong\pi_{w\lambda}$. Conversely $\pi_{w\lambda}$ has
infinitesimal character $\chi_{w\lambda}=\chi_\lambda$ (\cref{p3:gf:sutou}(v); \cite[(8.33), p.~224]{Knapp1986}), and $\pi_{w\lambda}\cong\pi_{w'\lambda}$ if
and only if $w'\lambda\in W_Kw\lambda$ (\cref{p3:gf:sutou}(iii)).
For $\pi\in\Pi$ let $\psi_\pi\in C_c^\infty(G)$ be a $K$-finite pseudo-coefficient as in the paragraph before \cref{p3:lem:espec} (it exists for every
discrete series $\pi$, by the same paragraph): $\operatorname{tr}\pi(\psi_\pi)=1$ and $\operatorname{tr}\pi'(\psi_\pi)=0$ for every irreducible tempered
$\pi'\not\cong\pi$. Fix Haar measures $dg$ on $G$ and $dt$ on $T_c$. For regular $\gamma\in T_c$ put $O_\gamma(f)=\int_{T_c\backslash G}f(x^{-1}\gamma x)\,dx$
and $SO_\gamma(f)=\sum_{w\in W_K\backslash W}O_{w\gamma}(f)$, the stable orbital integral. This is the sum over the $G$-conjugacy classes in the
stable class of $\gamma$, each once: if $\gamma'\in G$ is stably conjugate to the regular $\gamma\in T_c$, its centraliser is a maximal torus
isomorphic over $\R$ to $T_c$, hence compact; it is therefore $G$-conjugate to $T_c$, the compact Cartan subgroups being conjugate (a compact
subgroup $C$ of $G$ lies in a conjugate of $K$: averaging the standard positive form over $C$ gives a $C$-invariant positive definite hermitian form
$h$, the indefinite form of $G$ is $h(A\cdot,\cdot)$ with $A$ $h$-self-adjoint and commuting with $C$, and the sums $V_\pm$ of the positive and negative
eigenspaces of $A$ are $C$-stable, orthogonal for both forms, and definite of dimensions $p$, $q$; an element of $G$ carrying the standard
decomposition to $V_+\oplus V_-$ conjugates $K$ onto the stabiliser of $V_\pm$, which contains $C$; and maximal tori of the connected compact group $K$
are conjugate). So $\gamma'$ is $G$-conjugate to some $w\gamma$, $w\in W(G_\C,T_c)=W$; moreover $w\gamma$ and $w'\gamma$ are $G$-conjugate if and only if
$w'w^{-1}\in W(G,T_c)=W_K$ \cite[p.~310]{Knapp1986}, applied to $\mathrm{SU}(p,q)$, the centre of $G$ lying in $T_c$ (an element conjugating one regular
element of $T_c$ to another normalises $T_c$).

\begin{lemma}[\AnalysisTag{REP}\enspace Stable orbital integrals of pseudo-coefficients]\label{p3:gf:pcorb}
For every $\pi\in\Pi$ and every regular $\gamma\in T_c$,
\[
SO_\gamma(\psi_\pi)=(-1)^{q(G)}\vol(T_c)^{-1}\,\Theta_F(\gamma^{-1}),
\]
$\Theta_F$ the character of $F$. In particular the value does not depend on the member $\pi$ of $\Pi$, and for two inner forms $\U(p,q)$, $\U(p',q')$
of the same quasi-split group, with measures transported by the inner twist, the two values differ by the factor $(-1)^{pq-p'q'}$ only.
\end{lemma}

\begin{proof}
\emph{(1) The orbital integral.} By \cref{p3:gf:arthur}, whose hypotheses (P1), (P2) $\psi_\pi$ satisfies, for every regular $\gamma\in T_c$ and the
measures fixed above, $O_\gamma(\psi_\pi)=\vol(T_c)^{-1}\Theta_\pi(\gamma^{-1})$.

\emph{(2) Summation over the stable class.} Write $\pi=\pi_\mu$ with $\mu=w_0\lambda$, $w_0\in W$. For $s\in W=S_n$ and $t\in T_c$ let $s\cdot t$ be
the diagonal matrix with the entries of $t$ permuted by $s$; then $e^\nu(s\cdot t)=e^{s^{-1}\nu}(t)$ for every weight $\nu$. Let
$D_\nu=\prod_{\alpha>0}(e^{\alpha/2}-e^{-\alpha/2})$ be the Weyl denominator of the positive system of roots of $(G_\C,T_c)$ for which $\nu$ is
dominant (when $n$ is even, numerator and denominator below are defined on a double cover of $T_c$; their quotient is a function on $T_c$, since the
entries of $\nu-\rho_\nu$ are integers). The roots of a positive system for which $s^{-1}$ changes the sign are odd in number exactly when $\det s=-1$,
so $D_\lambda(s\cdot t)=\det(s)\,D_\lambda(t)$, and in the same way $D_{w_0\lambda}=\det(w_0)\,D_\lambda$. By (B1) of \cref{p3:gf:sutou} (Atiyah--Schmid's
formula, \cref{p3:gf:dsparam:ident}; the Weyl group there is $W_G=W_K$), passed to $G$ by \cref{p3:gf:sutou}(iii) (on $T_c=Z\,(T_c\cap\mathrm{SU}(p,q))$
both sides of the identities below are multiplied by the same character $z\mapsto z^{\sum_i\lambda_i}$ of $Z$), on the regular elements of $T_c$
\[
\Theta_{\pi_\mu}=(-1)^{q(G)}\frac{\sum_{k\in W_K}\det(k)\,e^{k\mu}}{D_\mu}.
\]
Hence, for regular $t\in T_c$ and $s\in W$,
\[
\Theta_{\pi_\mu}(s\cdot t)=(-1)^{q(G)}\frac{\sum_{k\in W_K}\det(k)\,e^{s^{-1}kw_0\lambda}(t)}{\det(w_0)\det(s)\,D_\lambda(t)}
=(-1)^{q(G)}\frac{\sum_{k\in W_K}\det(s^{-1}kw_0)\,e^{s^{-1}kw_0\lambda}(t)}{D_\lambda(t)}.
\]
The left side depends only on the coset $W_Ks$, since $W_K$ is realised by elements of $K$ normalising $T_c$ and characters are class functions.
As $W_Ks$ runs over $W_K\backslash W$ and $k$ over $W_K$, the element $s^{-1}k$ runs over $W$, each element once (the sets $s^{-1}W_K$ are the left cosets
of $W_K$), and so does $u=s^{-1}kw_0$. Therefore
\[
\sum_{W_Ks\in W_K\backslash W}\Theta_{\pi_\mu}(s\cdot t)=(-1)^{q(G)}\frac{\sum_{u\in W}\det(u)\,e^{u\lambda}(t)}{D_\lambda(t)}=(-1)^{q(G)}\,\Theta_F(t)
\]
by Weyl's character formula \cite[Satz~6, (40), p.~300]{Weyl1925}, $F$ having infinitesimal character $\chi_\lambda$.

\emph{(3) Conclusion.} By the description of the stable class above, $SO_\gamma(\psi_\pi)=\sum_{W_Kw\in W_K\backslash W}O_{w\cdot\gamma}(\psi_\pi)$ ($w\cdot\gamma$ is
the element written $w\gamma$ above), and $(w\cdot\gamma)^{-1}=w\cdot\gamma^{-1}$. By (1) and (2), with $t=\gamma^{-1}$,
$SO_\gamma(\psi_\pi)=\vol(T_c)^{-1}\sum_{W_Kw}\Theta_\pi(w\cdot\gamma^{-1})=(-1)^{q(G)}\vol(T_c)^{-1}\Theta_F(\gamma^{-1})$. The right side does not involve
$\pi$, and it depends on $G$ only through $(-1)^{q(G)}$ and $\vol(T_c)$; under the inner twist $T_c$, $\Theta_F|_{T_c}$ and the transported measures
correspond, which gives the last sentence.
\end{proof}

\begin{remark}[Sources and scope of the orbital-integral formula]\label{p3:gf:pcorb:rem}
The value of the orbital integral is \cref{p3:gf:arthur}, Arthur's Theorem~6.4 of ``Intertwining operators and residues~II'' for $M=G$, whose proof
there (p.~93) is the remark that the formula ``follows directly from the orthogonality properties of characters of discrete series''; that argument
is written out in \cref{p3:gf:arthur}, with the limits of discrete series that it needs. The description of $\Pi$ and of the stable class used to
define $SO_\gamma$ is proved above. The vanishing of the orbital integrals at regular non-elliptic elements, also used in \cref{p3:lem:assoc}, is
\cref{p3:gf:pcorb:cusp} below (Harris--Labesse state it without proof, \cite[\S1.9, p.~668]{HarrisLabesse2004}). Arthur's later formulation
\cite[(4.1), p.~270]{Arthur1989}, for stable cuspidal functions, cites this theorem; the case used here needs no condition on $L$-packets.
\emph{Route.} Chosen: the value for each discrete series separately, from \cref{p3:gf:arthur} and the character formula of
\cref{p3:gf:dsparam:ident}. Alternative: Clozel--Delorme's appendix \cite[Th\'eor\`eme~A.4, p.~452]{ClozelDelorme1984}, which is Shelstad's
characterisation of stable orbital integrals \cite[Lemma~5.3, p.~40]{Shelstad1979} (proved there), together with the description of
discrete-series $L$-packets (recalled by Shelstad from an unpublished manuscript of Langlands) and Arthur's formula for the average over the
packet; it needs more cited material and gives the same value.
\end{remark}

\begin{lemma}[\NumberTag{AUT}\enspace Cuspidality of pseudo-coefficients]\label{p3:gf:pcorb:cusp}
Let $G=\U(p,q)$ and let $\psi\in C_c^\infty(G)$ be left and right $K$-finite with $\tr S(\psi)=0$ for every basic representation $S$ of $G$
(\cite[p.~194]{ClozelDelorme1990}) attached to a proper cuspidal parabolic subgroup; for instance a pseudo-coefficient of a discrete series as in
\cite[Corollaire, p.~213]{ClozelDelorme1990}. Then:
(a) $\tr I_Q(\sigma)(\psi)=0$ for every proper parabolic subgroup $Q=LU$ of $G$ and every irreducible tempered representation $\sigma$ of $L$, $I_Q$
denoting normalised induction; that is, $\psi$ is cuspidal in the sense of \cite[\S6, p.~86]{ArthurIOR1989};
(b) $O_\gamma(\psi)=0$ for every regular semisimple $\gamma\in G$ whose centraliser in $G$ is not compact.
\end{lemma}

\begin{proof}
(a) Write $L={}^0L\times A_L$ with $A_L$ the identity component of the real points of the split part of the centre of $L$ and ${}^0L$ the common kernel of
the absolute values of the real characters of $L$. For $\U(p,q)$, $L\cong\prod_i\GL_{k_i}(\C)\times\U(p-k,q-k)$ with $k=\sum_ik_i$, and
${}^0L\cong\prod_i\{g\in\GL_{k_i}(\C):|\det g|=1\}\times\U(p-k,q-k)$, a connected linear reductive group with compact centre. So
$\sigma=\sigma_0\otimes e^{\nu_L}$ with $\sigma_0$ irreducible tempered on ${}^0L$ and $\nu_L$ imaginary. By \cite[Corollaries~8.8, 12.2 and
Theorem~14.2]{KnappZuckerman1982} for ${}^0L$ (as in the paragraph before \cref{p3:lem:espec}), $\sigma_0$ has the character of an irreducible basic
representation $B=\Ind_{M_0A_0N_0}^{{}^0L}(\delta\otimes e^{\nu_0}\otimes1)$, $\delta$ a non-degenerate limit of discrete series of $M_0$ and $\nu_0$
imaginary; both are irreducible unitary, so $\sigma_0\cong B$ \cite[Thm.~10.6, p.~336, and Cor.~9.2, p.~282]{Knapp1986}. By induction in stages,
$I_Q(\sigma)\cong\Ind^G_{M_0(A_0A_L)(N_0U)}(\delta\otimes e^{\nu_0+\nu_L}\otimes1)$, a basic representation of $G$ attached to the cuspidal parabolic
subgroup $M_0A_0A_LN_0U$, which is proper because $Q$ is. Hence $\tr I_Q(\sigma)(\psi)=0$.
(b) Let $T$ be the centraliser of $\gamma$ (a maximal torus over $\R$), $A_T$ its largest $\R$-split subtorus and $M$ the centraliser of $A_T$, a Levi
subgroup containing $T$ in which $T$ is anisotropic modulo $A_M=A_T$; replacing $\gamma$ by a conjugate (which does not change $O_\gamma$) we may take
$M$ in good position relative to $K$. As $T(\R)$ is not compact and the centre of $G$ is, $A_T\neq1$ and $M\neq G$. By (a), $\psi$ is cuspidal, and
\cite[(6.3), p.~89]{ArthurIOR1989} with $L=G$ gives $I_G(\gamma,\psi)=0$; since $I_G(\gamma,\psi)=|D^G(\gamma)|^{1/2}O_\gamma(\psi)$
\cite[(4.2), p.~271]{Arthur1989} and $D^G(\gamma)\neq0$, $O_\gamma(\psi)=0$. (Arthur proves (6.3) from his descent formula; Harris and Labesse state
the conclusion without proof, \cite[\S1.9, p.~668]{HarrisLabesse2004}.)
\end{proof}
 
\begin{proposition}[\NumberTag{AUT}\enspace Comparison]\label{p3:prop:HLcomp}
The trace comparison takes the following form:
\[
\tr\bigl(R(\phi)\mid\cA_\varsigma(V,K)\bigr)=\tr\bigl(R(\phi)\mid\cA_\varsigma(V',K)\bigr).
\]
\end{proposition}

\begin{proof}
By linearity it suffices to treat each decomposable $\phi^{(j)}$, and by \cref{p3:lem:truncated} each of the finitely many functions obtained
by replacing $\phi_w$ with one truncated coefficient of $\pi_c$; call such a function again $\phi$, and $f=\psi\otimes\phi$, $f'=\psi'\otimes
\phi$. Harris--Labesse state the comparison as Prop.~1.10.6, ``an immediate corollary of 1.10.5'', and leave the proof of Prop.~1.10.5 to the
reader \cite[p.~671]{HarrisLabesse2004}. We therefore write out the chain of their results that it consists of, for our $f$ (all in
\cite{HarrisLabesse2004}, opened):
\begin{enumerate}[label=(\roman*)]
\item \emph{Simple trace formula.} $f_{v_1}$ is a truncated coefficient of the supercuspidal $\pi_c$ at the split place $v_1$ (below $w$), hence
 strongly cuspidal at $v_1$ in the sense of \cite[D\'ef.~3.8.1, p.~92]{Labesse1999} (\cref{p3:gf:hl191}; this is Lemma~1.9.1, p.~668, whose proof there asserts the key step), and $f_\tau=\psi_\tau$ is cuspidal at a real place. Lemma~1.10.1 (pp.~668--670) gives
 $T^G_e(f)=\tr R^G_{\mathrm{disc}}(f)$, where $T^G_e$ is the elliptic part of the geometric side; for the elliptic part $T^G_e$ of
 \cite[\S4.1]{Labesse1999} used in (ii) this is \cite[Prop.~4.4.1, p.~105]{Labesse1999}, whose Paley--Wiener hypothesis holds in the base-change situation by the proof of \cite[Prop.~4.4.2, p.~107]{Labesse1999} (Delorme's scalar Paley--Wiener theorem) (with $\omega=1$: a function cuspidal at one
 place and strongly cuspidal at another), which rests on the same results of Arthur.
\item \emph{Stabilisation without proper endoscopy.} $T^G_e(f)=ST^H_e(f^H)$ with $H=\U^*_n$ the quasi-split inner form
 (\cref{p3:gf:stab:lem} below: Labesse's Prop.~4.3.3, the endoscopic terms being killed at the split place $v_1$, and $a(G,1,H)=1$). This is what
 Prop.~1.5.1 (p.~660) and Lemma~1.10.2 (p.~670) give together in case~(i), where their group $\mathfrak K$ is trivial; no proper endoscopic group
 and no fundamental lemma beyond the trivial inner-form case enter.
\item The same for $G'$ and $f'$: $T^{G'}_e(f')=\tr R^{G'}_{\mathrm{disc}}(f')=ST^H_e(f'^H)$.
\item $f'^H=f^H$ by \cref{p3:lem:assoc}.
\end{enumerate}
So $\tr R^G_{\mathrm{disc}}(\psi\otimes\phi)=\tr R^{G'}_{\mathrm{disc}}(\psi'\otimes\phi)$. Expanding along $L^2_{\mathrm{disc}}=\widehat\bigoplus_\pi m_{\mathrm{disc}}(\pi)\pi$
($R^G_{\mathrm{disc}}(\psi\otimes\phi)$ is of trace class, as the identity in (i) presupposes; Labesse writes this expansion before his Prop.~4.4.1, \cite[p.~104]{Labesse1999}, recording the trace-class property as a result of M\"uller), $\tr R^G_{\mathrm{disc}}(\psi\otimes\phi)=\sum_\pi m_{\mathrm{disc}}(\pi)
\tr\pi(\psi\otimes\phi)$, each $\pi(\psi\otimes\phi)$ being of trace class. Let $\pi(\psi\otimes\phi)\ne0$. By \cref{p3:gf:fl:compact} with $G_1=G_\infty$,
$G_2=G_f$, $\pi\cong\pi_\infty\hat\otimes\pi_f$ with irreducible unitary factors, $\pi_\infty(\psi)\ne0$ of trace class and
$\tr\pi(\psi\otimes\phi)=\tr\pi_\infty(\psi)\tr\pi_f(\phi)$; applied again to $\pi_\infty$ and $\psi=\bigotimes_\tau\psi_\tau$, one real place at a time,
$\pi_\infty\cong\widehat\bigotimes_\tau\pi_\tau$ with $\pi_\tau$ irreducible unitary and $\tr\pi_\infty(\psi)=\prod_\tau\tr\pi_\tau(\psi_\tau)$. By (PC) of \cref{p3:lem:pseudo} at each $\tau$ (part (i) of that lemma, \cref{p3:gf:in2}; $\varsigma_\tau$ has
the large gap, \cref{p3:lem:gapcheck}) the product is $1$ if $\pi_\tau\cong\pi_{\varsigma_\tau}$ for every $\tau$, that is $\pi_\infty\cong\pi_\varsigma$, and $0$
otherwise. Hence, $\pi_f$ being determined by $\pi$ (\cref{p3:gf:fl:unitary}), $\tr R^G_{\mathrm{disc}}(\psi\otimes\phi)=\sum_{\pi_f}m_{\mathrm{disc}}(\pi_\varsigma\hat\otimes\pi_f)\tr\pi_f(\phi)$,
which is $\tr(R(\phi)\mid\cA_\varsigma(V,K))$ by \cref{p3:lem:espec}; likewise for $V'$. (Under (a.1) Harris--Labesse's
argument gives the identity even for $R_{\mathrm{cusp}}$; we do not need it, since the $\pi_\varsigma$-part is cuspidal by \cref{p3:prop:typeiscusp}.)
\end{proof}

\noindent\emph{Remarks on the citation.} (1) We use Harris--Labesse through the chain (i)--(iv) rather than through the printed statement of
Prop.~1.10.6, which gives \emph{some} $f'$ associated to $f^H$; we need the identity for our $f'$. (2) By (ii), only the quasi-split inner form
$\U^*_n$ occurs in the stabilisation. (3) The unitary group has anisotropic centre, so $A_G$ in their $L^2(A_GG(k)\backslash G(\Ah_k))$ is trivial.
(The definitions behind Prop.~1.5.1 are Labesse, Ast\'erisque 257, D\'ef.~1.9.1 and Lemmes~1.9.2, 1.9.4, pp.~44--46, opened.)
Behind Lemma~1.10.2 is Labesse's stabilisation of the elliptic part \cite[Prop.~4.3.5, p.~104]{Labesse1999}: under $\omega=1$,
$G_{\mathrm{der}}=G_{\mathrm{sc}}$ and $\phi$ ``stabilisante'' above a suitable set $\mathfrak V$ of places,
$T^G_e(\phi)=\sum_{\kappa\in\mathfrak K(H,G^*;E^+)_1}a(G,\theta,H)\,ST^H_e(f_{\tilde\kappa})$. Whether our $f$ is stabilisante depends on the
range of $\kappa$ in \cite[D\'ef.~3.8.2, p.~92]{Labesse1999} (\cref{p3:gf:stab:rem}(2)); we avoid the question and prove (ii) below from Labesse's Prop.~4.3.3, which has no
hypothesis on the function, as Clozel--Labesse do for a division algebra \cite[Th\'eor\`eme~A.3.1(b), pp.~126--127]{ClozelLabesse1999}. The
constant is $a(G,1,H)=1$ by \cite[Prop.~4.3.2, p.~102]{Labesse1999} (Step~4 below), in agreement with \cite[p.~127]{ClozelLabesse1999}.

\emph{Notation of Labesse.} We use \cite{Labesse1999} in the case $\ell=1$ of his base-change situation (\S2.2, p.~51, and
\S2.4, p.~54): the cyclic algebra is the ground field itself, $\theta=1$, $L=G=G_0=\U(V)$ over $E^+$ (Labesse's $F$), and
$H=G^*=\U^*_n$, the quasi-split inner form. This is case~(i) of \cite[\S1.5, p.~660]{HarrisLabesse2004}, the case in which Harris--Labesse
apply Labesse's results (p.~670). The trace formula is untwisted, $\omega=1$. The centre $\U(1)$ of $G$ is anisotropic over $E^+$, so
$A_{G,\infty}=A_{H,\infty}=1$, $\mathfrak a_G=\mathfrak a_L=0$, $\phi^0=\phi$, and $J_Z(1)=|\det(1-\theta\mid\mathfrak a_G/\mathfrak a_L)|=1$
(\S4.1, p.~97). Centralisers of semisimple elements are connected (over the algebraic closure $G\cong\GL_n$, and the centraliser of a semisimple element of $\GL_n$ is the product of the groups $\GL$ of its eigenspaces), hence equal to the stable centralisers (as observed in \cite[p.~660]{HarrisLabesse2004}). For a field $k$ (local or global), a semisimple $\delta$ with centraliser $I$, and a group $G$
(below also $G^*$), Labesse uses: the abelianised cohomology $\mathbf H^i_{\mathrm{ab}}(k,I\backslash G)$; for $k$ local,
$\mathfrak D(I,G;k)=\ker[H^1(k,I)\to H^1(k,G)]$, $\mathfrak E(I,G;k)=\ker[\mathbf H^1_{\mathrm{ab}}(k,I)\to\mathbf H^1_{\mathrm{ab}}(k,G)]$ and the
exact sequence $1\to I(k)\backslash G(k)\to H^0(k,I\backslash G)\to\mathfrak D(I,G;k)\to1$ (p.~42); for $k$ global,
$\mathfrak E(I,G;\Ah/k)=\operatorname{coker}[\mathbf H^0_{\mathrm{ab}}(\Ah,G)\to\mathbf H^0_{\mathrm{ab}}(\Ah/k,I\backslash G)]$ (p.~42) and
$\mathfrak K(I,G;k)_1$, its Pontryagin dual (p.~70, Prop.~2.7.3). Localisation maps $\mathfrak K(I,G;k)_1$ into $\prod_v\mathfrak K(I,G;k_v)_1$
(p.~47, after Def.~1.9.5): the local component $\kappa_v$ of $\kappa$ is a character of $\mathbf H^0_{\mathrm{ab}}(k_v,I\backslash G)$ that is trivial on
the image of $\mathbf H^0_{\mathrm{ab}}(k_v,G)$ (because $\kappa$ is trivial on the image of $\mathbf H^0_{\mathrm{ab}}(\Ah,G)$, which contains it), i.e.\
(long exact sequence $\mathbf H^0_{\mathrm{ab}}(k_v,G)\to\mathbf H^0_{\mathrm{ab}}(k_v,I\backslash G)\to\mathbf H^1_{\mathrm{ab}}(k_v,I)\to\mathbf H^1_{\mathrm{ab}}(k_v,G)$
of abelianised cohomology, proof of Prop.~1.8.4, p.~42) a character of $\mathfrak E(I,G;k_v)$; these form $\mathfrak K(I,G;k_v)_1$.
For $k$ local and $\kappa$ a character of $\mathbf H^0_{\mathrm{ab}}(k,I\backslash G)$ the $\kappa$-orbital integral is
$\Phi^\kappa_{G(k)}(\delta,\phi)=\int_{H^0(k,I\backslash G)}\langle\kappa,\dot x\rangle e(\delta_x)\phi(\delta_x)\,d\dot x$, $e$ the Kottwitz sign of the
centraliser of $\delta_x$; for $\kappa=1$ it is the stable orbital integral (p.~68). For $\gamma\in H(E^+)$ semisimple with centraliser $I^*$
and $\kappa\in\mathfrak K(I^*,G^*;E^+)_1$, Labesse defines a global $\kappa$-orbital integral $\Phi_{G(\Ah)}(\gamma,\kappa;\phi)$ (p.~70): it is $0$
if $\gamma$ is not everywhere locally a norm of an element of $G(\Ah)$, and otherwise
\begin{equation}\label{p3:gf:stab:prod}
\Phi_{G(\Ah)}(\gamma,\kappa;\phi)=\langle\kappa,\dot x\rangle\prod_v\Phi^{\kappa_v}_{G(E^+_v)}(\delta_v,\phi_v),
\end{equation}
where $\delta\in G(\Ah)$ has norm $\gamma$ at every place and $\kappa_v$ is the localisation of $\kappa$ (p.~70). A semisimple element of
$G(E^+_v)$ is \emph{elliptic} if the maximal split torus in the centre of its centraliser is that of the centre of $G$; an element and its
norm are elliptic together, since their centralisers are inner forms of each other and an inner twist restricts to an isomorphism of
centres.

\begin{lemma}[\NumberTag{AUT}\enspace The split place kills the endoscopic terms]\label{p3:gf:stab:split}
Let $v=v_1$, so that $G_v\cong G^*_v\cong\GL_r$ over $E^+_v$, and let $\delta$ be a semisimple element of $G(E^+_v)$ (or of $G^*(E^+_v)$) with
centraliser $I$. Then
\begin{enumerate}[label=(\alph*)]
\item $H^1(E^+_v,I)=1$; hence $\mathfrak D(I,G;E^+_v)=1$ and $H^0(E^+_v,I\backslash G)=I(E^+_v)\backslash G(E^+_v)$;
\item $\mathfrak E(I,G;E^+_v)=1$, hence $\mathfrak K(I,G;E^+_v)_1=\{1\}$;
\item if $\delta$ is elliptic, $I$ contains a maximal torus of $G_v$ that is elliptic in $G_v$, i.e.\ $I$ is $G$-elliptic in the sense of
 \cite[D\'ef.~1.9.1, p.~44]{Labesse1999}.
\end{enumerate}
\end{lemma}

\begin{proof}
The commutative semisimple algebra $E^+_v[\delta]\subset M_r(E^+_v)$ is a product of fields $L_1\times\dots\times L_s$, and $(E^+_v)^r=\bigoplus_i
L_i^{m_i}$ as a module over it, so $I\cong\prod_i\operatorname{Res}_{L_i/E^+_v}\GL_{m_i}$. (a) By Shapiro's lemma and Hilbert's Theorem~90 for
$\GL_{m_i}$ over $L_i$, $H^1(E^+_v,I)=\prod_iH^1(L_i,\GL_{m_i})=1$ (this is the observation of \cite[p.~661]{HarrisLabesse2004} that $H^1(F_v,I_\delta)$
is trivial at split places); so $\mathfrak D(I,G;E^+_v)\subset H^1(E^+_v,I)$ is trivial and the exact sequence recalled above gives the second
assertion. (b) The map $\mathfrak D(I,G;E^+_v)\to\mathfrak E(I,G;E^+_v)$ is bijective for a non-archimedean local field \cite[Lemme~1.8.3,
p.~42]{Labesse1999}; so $\mathfrak E(I,G;E^+_v)=1$, and its dual $\mathfrak K(I,G;E^+_v)_1$ is trivial. (c) If $\delta$ is elliptic, $s=1$: $E^+_v[\delta]=L$
is a field of degree $d$ and $I=\operatorname{Res}_{L/E^+_v}\GL_m$, $md=r$. Let $L'$ be a field extension of $L$ of degree $m$ (e.g.\ the unramified one).
Choosing an $L$-linear isomorphism $L'\cong L^m$, multiplication by $L'^\times$ embeds $T=\operatorname{Res}_{L'/E^+_v}\mathbf G_m$ in $I$; $T$ has
dimension $r$, so it is a maximal torus of $\GL_r$, and its maximal split subtorus is $\mathbf G_m$ (the scalars), because $L'$ is a field; so $T$ is
elliptic in $G_v$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{GAL}\,\NumberTag{AUT}\enspace Stabilisation of the elliptic terms for our test functions]\label{p3:gf:stab:lem}
Let $f=\psi\otimes\phi$ be one of the decomposable functions of the proof of \cref{p3:prop:HLcomp}: $f_{v_1}$ is a truncated coefficient of
the supercuspidal representation $\pi_c$ of $G(E^+_{v_1})\cong\GL_r(E_w)$ (\cref{p3:lem:truncated}), and $f_v\in C_c^\infty(G(E^+_v))$ at every other
place. Let $f^H=\bigotimes_vf^H_v$ be associated with $f$, i.e.\ $f^H_v$ has matching stable orbital integrals at every $v$ (such $f^H$ exists: \cite[Th\'eor\`eme~3.3.1, p.~78]{Labesse1999} at the finite places and \cite[Prop.~3.5.2, p.~83]{Labesse1999} at the real places, for $K$-finite functions; stated also as \cite[Prop.~1.6.1, p.~662]{HarrisLabesse2004}). Haar measures on $G(E^+_v)$, $H(E^+_v)$ and the centralisers are those of Labesse (p.~68: from
invariant forms, transported to inner forms), Tamagawa measures globally (p.~99). Then
\[
T^G_e(f)=ST^H_e(f^H),
\]
where $T^G_e$ is the elliptic part of the trace formula in the sense of \cite[\S4.1, p.~98]{Labesse1999} and $ST^H_e$ the elliptic
part of the stable trace formula for $H$ \cite[D\'ef.~4.3.1, p.~101]{Labesse1999}. The same holds for $G'$, $f'$.
\end{lemma}

\begin{proof}
\emph{Step 1: Labesse's formula.} By \cite[Prop.~4.3.3, p.~102]{Labesse1999} (which places no condition on the function), with $\omega=1$,
\[
T^G_e(f)=\ell^{\dim\mathfrak a_L}\frac{a(G,\theta,H)}{c(H,L)}\sum_\gamma a(H,\gamma)\sum_{\{\kappa\in\mathfrak K(I^*,G^*;E^+)\,\mid\,\omega(\kappa)=\omega\}}\Phi_{G(\Ah)}(\gamma,\kappa;f^0),
\]
the sum over representatives $\gamma$ of the stable classes of elliptic elements of $H(E^+)$, $I^*$ the stable centraliser of $\gamma$ in
$H=G^*$. Here $\ell=1$, $\mathfrak a_L=0$, $f^0=f$, and $c(H,L)=1$ (it is a ratio of Haar measures on $A_{H,\infty}$ and $A_{L,\infty}$, both trivial; p.~99).
Here $\omega(\kappa)$ is the restriction of $\kappa$ to the image of $\mathbf H^0_{\mathrm{ab}}(\Ah/E^+,G^*)$ (p.~99). For
$\omega=1$ every such $\kappa$ is trivial on the image of $\mathbf H^0_{\mathrm{ab}}(\Ah,G^*)$, which factors through
$\mathbf H^0_{\mathrm{ab}}(\Ah/E^+,G^*)$; so it lies in $\mathfrak K(I^*,G^*;E^+)_1$, and it suffices to show that every
$\kappa\ne1$ in $\mathfrak K(I^*,G^*;E^+)_1$ contributes $0$.

\emph{Step 2: the terms with $\kappa\ne1$ vanish.} Fix $\gamma$ and $\kappa\ne1$ in $\mathfrak K(I^*,G^*;E^+)_1$.
\emph{Case (b): $\gamma$ is elliptic at $v_1$.} By \cref{p3:gf:stab:split}(c) for $G^*_{v_1}$, $I^*_{v_1}$ is $G^*_{v_1}$-elliptic; by
\cite[Prop.~1.9.6, p.~47]{Labesse1999}, applied with $I^*\subset G^*=G^*$ (the case ``$G=H$'' of loc.\ cit.) and $\mathfrak V=\{v_1\}$, the
localisation $\mathfrak E(I^*,G^*;E^+_{v_1})\to\mathfrak E(I^*,G^*;\Ah/E^+)$ is surjective. Its source is trivial by \cref{p3:gf:stab:split}(b), so
$\mathfrak E(I^*,G^*;\Ah/E^+)=1$ and $\mathfrak K(I^*,G^*;E^+)_1=\{1\}$: there is no $\kappa\ne1$.
\emph{Case (c): $\gamma$ is not elliptic at $v_1$.} If $\gamma$ is not everywhere locally a norm, $\Phi_{G(\Ah)}(\gamma,\kappa;f)=0$. Otherwise use
\eqref{p3:gf:stab:prod}. The local component $\kappa_{v_1}$ lies in $\mathfrak K(I^*,G^*;E^+_{v_1})_1=\{1\}$ (\cref{p3:gf:stab:split}(b) for $G^*$), and by
\cref{p3:gf:stab:split}(a) the factor at $v_1$ is
\[
\Phi^{1}_{G(E^+_{v_1})}(\delta_{v_1},f_{v_1})=e(I_{v_1})\int_{I(E^+_{v_1})\backslash G(E^+_{v_1})}f_{v_1}(x^{-1}\delta_{v_1}x)\,dx
=e(I_{v_1})\,O_{\delta_{v_1}}(f_{v_1}),
\]
($e(\delta_x)=e(I_{v_1})$ for every conjugate $\delta_x$). Since $\delta_{v_1}$ has norm $\gamma_{v_1}$, it is not elliptic, and the orbital integrals of a
truncated coefficient of $\pi_c$ vanish at every non-elliptic semisimple element, regular or singular
(\cref{p3:gf:hl191}(a); stated in \cite[Lemma~1.9.1, p.~668]{HarrisLabesse2004}). So the factor at $v_1$ is
$0$, and $\Phi_{G(\Ah)}(\gamma,\kappa;f)=0$ (for $\kappa=1$ too).

\emph{Step 3: the term $\kappa=1$.} By Steps 1 and 2, $T^G_e(f)=a(G,1,H)\sum_\gamma a(H,\gamma)\Phi_{G(\Ah)}(\gamma,1;f)$. As $f$ and $f^H$ are
associated, $\Phi_{G(\Ah)}(\gamma,1;f)=\Phi^1_{H(\Ah)}(\gamma,f^H)$ (\cite[proof of Th\'eor\`eme~4.3.4, p.~103]{Labesse1999}: by
\eqref{p3:gf:stab:prod} with $\kappa=1$, the local matching of stable orbital integrals, and the product formula for $\Phi^1_{H(\Ah)}$; if $\gamma$ is not
everywhere locally a norm both sides vanish, the right side because $f^H_v$ has stable orbital integral $0$ at non-norms
\cite[p.~662]{HarrisLabesse2004}). No rescaling by $A_{L,\infty}$ occurs, since it is trivial. Hence $T^G_e(f)=a(G,1,H)\,ST^H_e(f^H)$ by
\cite[D\'ef.~4.3.1, p.~101]{Labesse1999}.

\emph{Step 4: $a(G,1,H)=1$.} By \cite[Prop.~4.3.2, p.~102]{Labesse1999}, we have $$a(G,\theta,H)=\ell^{-\dim\mathfrak a_L}J_Z(\theta)/\#\mathfrak E(H,G^*;\Ah/E^+).$$
Here $\ell=1$, $J_Z(1)=1$, and $\mathfrak E(G^*,G^*;\Ah/E^+)=1$ (\cite[proof of Prop.~1.9.6, p.~47]{Labesse1999}: ``lorsque $G=H$ \dots\
$\mathfrak E(H,G;\Ah_F/F)=1$''). So $a(G,1,H)=1$. (This agrees with \cite[p.~127]{ClozelLabesse1999}, ``$a(G,\theta,H)=a(G_0,1,H)=1$'', for an
inner form $G_0$ of a unitary group, and with the use of that value in \cite[p.~670]{HarrisLabesse2004}.)

The argument uses of $G$ only that it is an inner form of $\U^*_n$ isomorphic to $\GL_r$ at $v_1$, with anisotropic centre and simply connected
derived group; it applies verbatim to $G'$ and $f'$.
\end{proof}

\begin{remark}[Source, change, and the ``stabilisante'' hypothesis]\label{p3:gf:stab:rem}
(1) \emph{What the sources prove.} Clozel--Labesse \cite[Th\'eor\`eme~A.3.1, case~(b), pp.~126--127]{ClozelLabesse1999} prove the same identity for a
unitary group obtained from a division algebra at one place $v$: there every centraliser is elliptic at $v$, only the trivial endoscopic
character contributes (their Cor.~A.2.4, p.~126, via \cite[Prop.~1.9.6]{Labesse1999}), and they conclude with \cite[Prop.~4.3.3]{Labesse1999}.
Harris--Labesse state the case of a cuspidal function at a split place as \cite[Prop.~1.5.1, p.~660, and Lemma~1.10.2, p.~670]{HarrisLabesse2004},
the latter proved by a reference to \cite[Prop.~4.3.5]{Labesse1999}.
\emph{What is changed here.} The division-algebra place is replaced by the split place $v_1$; elements elliptic at $v_1$ are treated as in
Clozel--Labesse (Case (b)), and elements not elliptic at $v_1$, which do not occur for a division algebra, are removed by the strong
cuspidality of $f_{v_1}$ (Case (c)); the constant is computed from Labesse's formula. \emph{Where proved:} \cref{p3:gf:stab:split,p3:gf:stab:lem}.

(2) \emph{Is $f$ ``stabilisante''?} Labesse's Prop.~4.3.5 (p.~104) and Th\'eor\`eme~4.3.4 (p.~103) assume $f$ ``stabilisante au dessus de $\mathfrak V$'',
which in the statement of 4.3.4 is: $f_v$ is stabilisante for $v\in\mathfrak V$ \cite[D\'ef.~3.8.2, p.~92]{Labesse1999}, i.e.\ (i) $f_v$ is cuspidal (orbital integrals
vanish at regular semisimple non-elliptic elements, D\'ef.~3.8.1) and (ii) $\Phi^\kappa_{G(E^+_v)}(\delta,f_v)=0$ for every semisimple $\delta$ and
every $\kappa\ne1$. For $\mathfrak V=\{v_1\}$: (i) holds by \cref{p3:gf:hl191}(a); (ii) holds vacuously for the $\kappa$ that occur in
the proof of 4.3.4, the local components of global $\kappa\in\mathfrak K(I^*,G^*;E^+)_1$, since these lie in $\mathfrak K(I^*,G^*;E^+_{v_1})_1=\{1\}$ (\cref{p3:gf:stab:split}(b)). In the
wider reading, with $\kappa$ any non-trivial character of $\mathbf H^0_{\mathrm{ab}}(E^+_{v_1},I\backslash G)$, (ii) is stronger and can fail for $f_{v_1}$:
$\mathbf H^0_{\mathrm{ab}}(E^+_{v_1},I\backslash G)=E_w^\times/N_{L/E_w}(L^\times)$ when $I=\operatorname{Res}_{L/E_w}\mathbf G_m$ (by the exact sequence of the proof of Prop.~1.8.4, p.~42, as
$\mathbf H^1_{\mathrm{ab}}(E^+_{v_1},I)=1$, $\mathbf H^0_{\mathrm{ab}}(E^+_{v_1},G)=E_w^\times$ through $\det$ and $\mathbf H^0_{\mathrm{ab}}(E^+_{v_1},I)=L^\times$), and if $\delta\in\GL_r(\cO_w)$
reduces to a regular elliptic $\bar\delta$, then $L$ is unramified of degree $r$, $\{x:x^{-1}\delta x\in\GL_r(\cO_w)\}=L^\times\GL_r(\cO_w)$ (the
$\delta$-stable lattices are the $\cO_L$-lattices), $\det$ maps this set into $N_{L/E_w}(L^\times)$, and so
$\Phi^\kappa(\delta,f_{v_1})=\Phi^1(\delta,f_{v_1})$ for each of the $r-1\ge1$ non-trivial $\kappa$ (characters of $\det x$ modulo norms); and
$\Phi^1(\delta,f_{v_1})$ is a non-zero multiple of the average over $\GL_r(\cO_w)$ of $k\mapsto f_{v_1}(k^{-1}\delta k)$, which for a truncated coefficient
of $\pi_c$ (\cref{p3:lem:truncated}) is a non-zero multiple of $\overline{\Xi_{c_w}(\bar\delta)}$ (Schur orthogonality for $\GL_r(\mathbb F_w)$). So (ii) in the
wider reading fails, since $\Xi_{c_w}$ does not vanish on all regular elliptic classes (its values there are, up to
sign, sums of $r$ distinct characters of $\mathbb F_{q^r}^\times$). D\'ef.~3.8.2 does not say over which $\kappa$ (ii) ranges. The sentence before it (p.~92: orbital
integrals times the Kottwitz sign constant on stable classes), the proof of Prop.~3.9.1 (p.~93) and the proof of \cite[Th\'eor\`eme~A.1.1, p.~123]{ClozelLabesse1999},
which checks (ii) for $\kappa$ non-trivial on $\mathfrak E(I,G;\R)$, use the narrower reading, in which $f_{v_1}$ is stabilisante. To be independent of
the reading we do not apply 4.3.4 or 4.3.5: \cref{p3:gf:stab:lem} uses only Prop.~4.3.3 and proves the vanishing that the proof of 4.3.4 draws from the
hypothesis. At the real places nothing of this kind is needed or claimed: Labesse's examples of stabilisante functions are averages of pseudo-coefficients over
$L$-packets at places where $\mathfrak D\to\mathfrak E$ is bijective (p.~92); the archimedean case (Lefschetz and Euler--Poincar\'e functions) is
\cite[Th\'eor\`eme~A.1.1, Cor.~A.1.2, pp.~121--123]{ClozelLabesse1999}. When $pq>0$ the packet has more than one member, and a pseudo-coefficient of the single member
$\pi_{\varsigma_\tau}$ is not such an average. The pseudo-coefficients $\psi_\tau$ enter the chain only through
their cuspidality (item (i), for Lemma~1.10.1 of \cite{HarrisLabesse2004}: a pseudo-coefficient is cuspidal,
\cref{p3:gf:pcorb:cusp}, as stated in \cite[p.~668]{HarrisLabesse2004}; as the
centre of $\U(p,q)$ is compact, no truncation is needed) and through their stable orbital integrals (item (iv), \cref{p3:lem:assoc}).

(3) \emph{Route chosen and alternative.} Chosen: Labesse's Prop.~4.3.3 with the vanishing checked directly (as Clozel--Labesse do in their case~(b)).
Alternative: cite Harris--Labesse Prop.~1.5.1 and Lemma~1.10.2 as printed (their hypotheses hold for $f$: decomposable, cuspidal at a finite
place split in $E$; and $\mathcal K$ is trivial in case~(i)); the identity is the same, but the printed proof of Lemma~1.10.2 refers to
Prop.~4.3.5, whose hypothesis on the function is met in the narrower reading of (2). Cost: the chosen route needs the two-case check of
Step~2 (about one page) but no choice of reading; the alternative is a citation, but it depends on that reading. The formal proof takes neither route:
it proves the transfer without Harris--Labesse, by its own simple trace formula (described, not proved, in \cref{p3:subsec:leanroute}).
\end{remark}

\begin{remark}[The Haar measure at the real places]\label{p3:gf:stab:rem:measures}
The identity of \cref{p3:prop:HLcomp} does not depend on the Haar measures on $G_\tau$ and $G'_\tau$ used in its proof: its two sides involve
only $\phi$ and the measure on $G_f=G'_f$; on the spectral side (written out in the proof of \cref{p3:prop:HLcomp}, with \cref{p3:gf:fl:compact}) $\tr R_{\mathrm{disc}}(\psi\otimes\phi)=\sum_\pi m_{\mathrm{disc}}(\pi)
\tr\pi_\infty(\psi)\tr\pi_f(\phi)$ a change of the measure on $G_\infty$ by a constant $c$ is compensated by the normalisation $\tr\pi_\varsigma(\psi)=1$
($\psi$ is replaced by $c^{-1}\psi$, and $\pi_\infty(c^{-1}\psi)$ computed with $c\,dg_\infty$ is unchanged). So in the proof we may and do take
on $G_\tau$, $G'_\tau$ and $H_\tau$ measures defined by one invariant form transported by the inner twists, as \cite[p.~68]{Labesse1999} and
\cref{p3:lem:assoc} require; whether the measure of \cref{p3:def:measures} has this property is not used.
The identity of \cref{p3:gf:stab:lem}, proved
with Tamagawa measures, holds for any Haar measures on $G(\Ah)$ and $H(\Ah)$ provided $f^H$ is associated with respect to the same
local measures, since both sides are then multiplied by the same constant. With $\mu_f$ at the finite places and the transported
measures at the real places, the measures on $G(\Ah)$ and $G'(\Ah)$ correspond (at finite places $G_v=G'_v$ and the inner twists
differ by inner automorphisms, which preserve invariant forms), so one $f^H$ serves $f$ and $f'$ (\cref{p3:lem:assoc}).
\end{remark}
 
\begin{proof}[Proof of \cref{p3:thm:transfer}(a)]
Apply \cref{p3:prop:HLcomp} to $\phi=t*\tilde e_c$, which acts as $te_c$ on both spaces. The hypotheses used are: $n=r\ge2$ and the gap
(\cref{p3:lem:transfergap}); one irreducible $c_w$ (good families have a primitive one). No parity hypothesis is used (\cref{p3:lem:assoc}).
\end{proof}

\begin{remark}[Transfer via type kernels in the formal proof]\label{p3:subsec:leanroute}
The formal proof (in its readable edition) proves \cref{p3:thm:transfer}(a) by another argument, without Harris--Labesse and without pseudo-coefficients.
\ThisDocumentCap{} does not use that route and does not prove its steps; we only describe what the formal proof does there. It keeps the type kernel
$e_\varsigma$ at the real places and compares, for two hermitian spaces that differ only in their signs at the real places, the traces of one
element of the Hecke algebra on the forms of type $e_\varsigma$ of a fixed level, by a simple trace formula whose terms are sorted by the
characteristic polynomial $Q$ of the rational element.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Cuspidality.} At a place $w$ where the label $c_w$ is irreducible, the test function of $te_c$ has sum zero over the cosets of the
 unipotent radicals of the proper parabolic subgroups (Green's cuspidal class function, as in \cref{p3:gf:green:main}(c)).
\item \emph{Level cut.} At an auxiliary split place $v\ne w,\bar w$ where the level is maximal and the test function is integral, the level is
 replaced by the stabiliser $J_v$ of a coordinate line modulo $\varpi_v$. With $T^\pm$ the operators of the double cosets of
 $\diag(\varpi_v,1,\dots,1)$ and of its inverse, and $\mathbf e$ the mean over $\GL_r(\cO_v)$, the formal proof shows, by a count of cosets,
 that $T^-$ is adjoint to $T^+$ and $T^+T^-=q_v^{r-2}(1+(q_v^r-1)\mathbf e)$, and that the positive powers of $T^+$ are supported on integral
 matrices whose characteristic polynomial has $0$ as a simple root modulo $\varpi_v$; a lemma of linear algebra then shows that the traces of
 the operators $A^lT^{+m}$, $l,m\ge1$, at the cut level determine the trace of $A$ at the original level.
\item \emph{Geometric side.} For a cusp kernel (a minimal convolution idempotent with polynomial decay of high order, as $e_\varsigma$ is under the
 gap), the volume of the level times the trace on forms is the integral over $\Gamma\backslash G$ of the kernel on the diagonal, and this
 integral is the convergent sum of its parts given by the polynomials $Q$, the partial sums being bounded uniformly (bounds by a power of the
 height, and cancellation along the unipotent radicals in the cusps).
\item \emph{Non-elliptic parts.} If $Q$ is not irreducible, the simple zero at $v$ excludes proper powers, so $Q=AB$ with $A,B$ coprime
 non-units at $w$, and the part of $Q$, an invariant distribution on the elements whose characteristic polynomial at $w$ is $AB$, is killed by the
 cuspidal test function, by a descent of invariant distributions to the block-diagonal subgroup. If $Q$ is irreducible with a root off the unit
 circle at some real place, the orbital integrals vanish (Selberg principle); the formal proof proves this directly, by a trace-property
 argument with triple kernels, and names Harish-Chandra \cite[Thm.~11, p.~78]{HarishChandra1966} among its sources.
\item \emph{Elliptic parts.} If $Q$ is irreducible with all roots on the unit circle, the part of $Q$ is a number that depends only on $Q$ and
 the test function, times the product over the real places of the conjugate characters of the compact unitary group at the roots. The
 ingredients are: the classes with given signs on the eigenlines are matched with those of other signs (of product $1$) by moving the finite
 frame; two spaces with the same signs are identified by Landherr's theorem, which the formal proof proves only for adelically unimodular spaces
 of equal signature over a CM field containing the roots of unity of order $5040$ (the general statement is the weak local--global principle,
 Scharlau \cite[Ch.~10, Thm.~6.1, p.~373]{Scharlau1985}, for hermitian forms over a skew field with a $K/k$-involution; here the skew field is
 $E$, $K=E$, $k=E^+$; the formal proof names Landherr \cite{Landherr1936}, with Kneser's Tata lectures, \S5.5, as its sources); and Harish-Chandra's stable form of the elliptic
 orbital integrals of a discrete-series coefficient, summed over all permutations of the roots, with the sign $(-1)^{pq}$, which the formal
 proof proves for parameters with the large gap.
\end{enumerate}
For this comparison the formal proof assumes that $E$ contains the roots of unity of order $5040$ and has an even number of infinite places,
that $r\ge2$, and that the parameter has gap at least $500r^3+10r^5$ for the signs of both spaces. The even number of infinite places (the
parity of $f$) is used twice there: the signs moved in (5) have product $1$, and the signs $(-1)^{pq}$ multiply to $1$. The route of \ThisDocument{}
needs no parity hypothesis (\cref{p3:lem:assoc}). Neither route uses a classification of unitary representations (\cref{p3:rem:U21}).
Writing the formal proof's route out in \ThisDocument{} would take an estimated 12--15 pages.
\end{remark}

\subsection{What is proved here, what is cited, what is open}\label{p3:subsec:transferstatus}

\emph{Proved here:} (b), (c) of \cref{p3:thm:transfer} from (a); \cref{p3:cor:transferdim,p3:cor:transferdet}; \cref{p3:lem:transfergap};
\cref{p3:lem:truncated} given the supercuspidality of depth-zero compact inductions (Green's input is \cref{p3:gf:green:main}(a),(c)); reduction (b) in the proof of
\cref{p3:lem:pseudo} (\cref{p3:gf:ci:restrict,p3:gf:ci:centre}); statement (C) behind Step~3 of that proof (Part~III); (PC) of that lemma under the large gap, in particular for $\varsigma_\tau$, from Step~1, the invariant of Part~III and (DS2), without classification (\cref{p3:gf:in2}, Part~III); the expansion in basic representations used in Step~1 of that proof and in (C) (\cref{p3:gf:gen}, Part~III); \cref{p3:gf:stab:lem}; \cref{p3:lem:espec} given \cref{p3:prop:dsfacts}(e)
and \cref{p3:prop:typeiscusp}; the sign computation in \cref{p3:lem:assoc}; the value of the stable orbital integrals of pseudo-coefficients and the vanishing of their
non-elliptic orbital integrals, given the cited items below (\cref{p3:gf:pcorb,p3:gf:pcorb:cusp}); the assembly in \cref{p3:prop:HLcomp}; the commutativity of $\mathbf T^M_n$ (at split and inert places) and the splitting of the irreducible unitary representations of $G_\infty\times G_f$ used in \cref{p3:prop:cuspidal}(iii), \cref{p3:lem:espec} and \cref{p3:prop:HLcomp} (\cref{p3:gf:fl:spherical,p3:gf:fl:unitary,p3:gf:fl:compact}, Part~III, which also proves Flath's factorisation used in Part~VII; no cited input).

\emph{Cited:} Harris--Labesse Prop.~1.10.5, 1.10.6, Lemma~1.10.1, \S1.9 (opened: local copy of the journal PDF, pp.~658--672; used through
the proof, see the remarks after \cref{p3:prop:HLcomp}), and Prop.~1.5.1, 1.6.1, Lemma~1.10.2; Labesse,
Ast\'erisque 257, \S\S1.8--1.9, 2.2--2.4, 2.7, 3.3, 3.5, 3.8, 4.1--4.4 and Clozel--Labesse, App.~A (opened; used in \cref{p3:gf:stab:lem}); Vogan--Zuckerman (opened; not used on this route since Part~III), Knapp--Vogan (opened; used in \cref{p3:gf:ci:restrict} and Part~III: Thm.~5.35(a), Thm.~5.64 with (5.108a), Thm.~5.99, Prop.~3.12, Thm.~10.2, proved there), Knapp 1986, Thm.~1.12, Lemma~1.13, Thm.~1.14 and the compact picture of \S VII.1 (opened; proved there; used in Part~III), Hecht--Schmid's Blattner formula (opened; proved there; used in Part~III), Salamanca-Riba Def.~3.1 (p.~529, the definition of $A_{\mathfrak q}(\lambda)$), and the discrete-series character formula of Atiyah--Schmid (opened, proved there; used through \cref{p3:gf:dsparam:ident}); Labesse 2011, p.~42 of the preprint (opened); Green 1955, Theorems~12, 13, p.~439, and the
items listed before \cref{p3:gf:green:dict} (opened).
Opened: Carayol 1984, Th\'eor\`eme~4.2 (depth-zero supercuspidals; his proof imports Jacquet's
admissibility theorem); Deligne--Lusztig 1976, Def.~5.15, Cor.~5.18, Prop.~7.4, Thm.~8.3 (proved there; mentioned for comparison only in the proof
of \cref{p3:lem:truncated}); Clozel--Delorme 1990, Corollaire, p.~213 (pseudo-coefficients), with Knapp--Zuckerman, Corollaries~8.8 and~12.2 and
Theorem~14.2, and Knapp 1986, Thm.~8.1, Thm.~8.53, Prop.~10.5, Thm.~10.6, Cor.~9.2 (tempered representations are basic); Knapp 1986, Thm.~8.54, Prop.~8.61, Lemma~8.59, Lemma~7.23 (for non-minimal parabolic subgroups read in Langlands 1989, Lemma~3.12, retyped copy of the 1973 preprint), Thm.~7.24, Cor.~8.8, 8.10, 10.37, 10.38, Prop.~8.4, 8.22, Thm.~10.2 and the double induction formula (7.5), with Knapp--Zuckerman, Theorem~14.2, for Levi factors (proved there; the expansion in basic representations, Part~III); Arthur, ``Intertwining
operators and residues~II'', (6.3), Arthur 1989, (4.2), and Knapp 1986, Prop.~8.20, with the character formula of
\cref{p3:gf:dsparam:ident} (orbital integrals of pseudo-coefficients, \cref{p3:gf:pcorb,p3:gf:pcorb:cusp}); Harish-Chandra, Discrete series~II,
Lemma~91, and Invariant eigendistributions (1965), Thm.~2, and Knapp 1986, Thm.~9.20 (at a parameter far from the walls), Prop.~10.44(b),
Thm.~12.7(a), Thm.~12.26, Cor.~12.27 (proved there; the orbital integral at regular elliptic elements, \cref{p3:gf:arthur}); Kottwitz 1983, p.~290 and p.~297 (the sign $e(G)$ and its product formula). Salamanca-Riba Thm.~1.8 (p.~525): opened, proved there; it enters only the conditional statement (ii) of \cref{p3:lem:pseudo},
which no proof uses, and is granted there, not asserted, because its proof uses Vogan--Zuckerman's Prop.~6.1 (her Prop.~3.9, p.~533), whose proof is not written in its source; of her paper, Part~III uses in addition only Def.~3.1 (p.~529) and (1.5)--(1.6) (p.~524).

\emph{Status.} none for (i) of \cref{p3:lem:pseudo} ((PC) under the large gap, in particular at $\varsigma_\tau$: Step~1, \cref{p3:gf:in2}, Part~III (the invariant $E$ only) and (DS2); no marked citation); (ii) is stated granting Salamanca-Riba's Thm.~1.8 and is proved from it in Part~III (further, proved in their sources, Knapp--Vogan Thm.~5.64 with (5.108a), Hecht--Schmid's Blattner formula and
Frobenius reciprocity, Knapp 1986, Thm.~1.14; statement (C) uses in addition the expansion of \cref{p3:gf:gen}, Part~III).
The section has no open box; the formal proof's route is described, not proved, in \cref{p3:subsec:leanroute}.

\subsection{Comparison with the literature}

\begin{remark}\label{p3:rem:transferlit}
The statement is of Jacquet--Langlands type for unitary groups isomorphic at all finite places. Harris--Labesse
\cite[Prop.~1.10.6]{HarrisLabesse2004} is stated for $C_c^\infty$ test functions with a truncated supercuspidal coefficient at a split place and
yields an identity of discrete-spectrum traces with \emph{some} associated $f'$; the steps needed to reach our statement are exactly
\cref{p3:lem:truncated} (the label idempotent is a sum of truncated coefficients), \cref{p3:lem:pseudo} (no non-tempered contribution: this
uses the large gap of $\varsigma$, \cref{p3:gf:in2}), \cref{p3:lem:assoc} (association with our $f'$; sign $1$) and \cref{p3:lem:espec} (from packet
members to the single line $\C v_\Lambda$ at a fixed level: the multiplicity $m(\pi_\varsigma\otimes\pi_f)$ for the \emph{single} member
$\pi_\varsigma$ on each side, not a packet sum, because the pseudo-coefficient of one member is used and \cref{p3:lem:pseudo} excludes the other
members' contributions). Labesse \cite[Thms.~5.4, 5.5, Cor.~5.3; Cor.~5.3 is on p.~43 of the 2009 preprint, printed page unknown]{Labesse2011} are base-change and descent statements (multiplicity one, stability),
not a trace comparison between inner forms with a fixed discrete series; his simple trace formula \cite[Prop.~3.9, 3.10, Cor.~3.11]{Labesse2011}
(cuspidal functions at all real places, regular support at one finite place; opened) is an alternative to Lemma~1.10.1 in the
argument above. For simple trace formulas with a cuspidal component in general see \cite{FlickerKazhdan1988},
\cite{ArthurClozel1989}. The compact edition (C) of the formalisation uses a different argument (a ``label rigidity''
statement proved from attached Galois representations); we do not use it.
\end{remark}
\section{Large periods and steep parameters}\label{p3:sec:largeperiod}

\emph{What is proved.} A lower bound, by Laplace's method, for a period of a product of two discrete-series coefficients
over a subgroup of $\U(p,q)$: the volume of a ball of radius $\beta$ in the subgroup is at most $\beta^{20n_\ast^2}$ times the
modulus of the period, where $n_\ast$ is the sum of the two ranks (\cref{p3:lem:largeperiod}). The subgroup is the
stabiliser of a \emph{stationary position}, an explicit configuration of vectors which exists as soon as one of the two
parameters is \emph{steep} (\cref{p3:def:steep}, \cref{p3:lem:stationary}). Two specialisations are stated in exactly the
form in which later Parts use them: a Bessel period at a point of controlled length (\cref{p3:cor:periodB}) and a
restriction period $\U(p,q)\subset\U(p+1,q)$ at a point of controlled size (\cref{p3:cor:periodC}). Finally the target
parameter $\varsigma$ and the parameter of $Y_0\oplus\langle1\rangle$ are steep (\cref{p3:lem:steepexist}).

\emph{Why it is needed.} Theorem~B needs, at each real place, a Bessel function that is explicitly large at one point,
so that it can be normalised with a loss that is only a power of $b$ (Part~V, Bessel systems at a real place). Theorem~C
needs that forms of level $\Kpr$ on $Y_0$ are detected by restrictions of forms of deep level on $Y_0\oplus\langle1\rangle$
(Part~VI, auxiliary forms, ``rows are reached''); this is a Burger--Sarnak type argument whose only analytic input is a
lower bound for the restriction period of the two archimedean coefficients. In the reading of the proof through its three
mechanisms, the lemma serves \emph{amplification} in Theorem~B (the archimedean loss is a power of $b$, not of the weights)
and \emph{cost control} in Theorem~C (the auxiliary forms cost only $\exp(O(x_1^2b^2))$).

\emph{What it depends on.} The definition of $c_\lambda$ (\cref{p3:def:typeform}) and four analytic properties of it
(\cref{p3:prop:dsanalytic}). Part (b) of \cref{p3:prop:dsanalytic} is proved from the definition, \cref{p3:prop:dsfacts}(a) and the infinitesimal character of $\pi_\lambda$
(Harish-Chandra, cited there) (a step bound for the Lie algebra action
on the lowest $K$-type, \cref{p3:gf:stepbound}); parts (a) (decay) and (d) (Gaussian shape near $1$) are proved from Flensted-Jensen's integral formula
for $c_\lambda$ (\cref{p3:gf:fj}, proved in \cref{p3:gf:fjv:subsec} from Flensted-Jensen's theorem for $\mathrm{SU}(p,q)$). Part (e) rests on (DSc) stated in its proof (the contragredient of $\pi_\lambda$ is
$\pi_{-\lambda}$), which is \cref{p3:gf:sutou}(vii), derived there from Harish-Chandra's character identities. (The bound for the Bessel length of the point of \cref{p3:cor:periodB}
is Part~V's.) The rest of the section is complete: linear algebra (positions, a residue computation), elementary estimates on $\U(p,q)$, a
packing argument, and the integration.

\emph{Main idea.} After the phases are removed by a character, the integrand lies, up to an exponentially small error,
in the cone $|z|\le2\Re z$ about the positive axis: near $1$ by the Gaussian shape, away from the maximal compact subgroup by the decay
of $c_\lambda$, and in between because steepness lets one move every point to a point near $1$ without changing the
integrand. Integrating the cone inequality gives $|\!\int\!|\ge\frac12\int|\cdot|$ up to errors, and a packing argument
compares a large ball with the small ball on which the integrand is $\ge\frac14$.

\emph{Notation local to this section.} The letters $n,n',d,B,L,\beta,X,F,T$ and $n_\ast$ have the meaning given here and
are unrelated to the data (in particular $B$ is not the Bessel period, $L$ not a lattice, $d$ not the discriminant
parameter). The half gap $h=r^8$, the gap $\Delta=2h$, $\kappa_j(\tau)$, $\varsigma_\tau$, $\varrho=m/2-1$, $k$, $r$, $b$, $x$, $M$
keep their meaning from \cref{p3:subsec:notation}.

\subsection{Setting}\label{p3:subsec:lp-setting}

Let $I$ be a finite index set, $n=\#I$, and $\varepsilon\in\{\pm1\}^I$. Put $\langle u,v\rangle_\varepsilon=u^{\mathsf H}\diag(\varepsilon)v$ on
$\C^I$, $\U(\varepsilon)=\{g\in\GL_I(\C):g^{\mathsf H}\diag(\varepsilon)g=\diag(\varepsilon)\}$, $K_\varepsilon=\U(\varepsilon)\cap\U(n)$. For
$g\in\U(\varepsilon)$ we have $g^{-1}=\diag(\varepsilon)g^{\mathsf H}\diag(\varepsilon)$, hence $\|g^{-1}\|=\|g\|\ge1$. Here and below $\|\cdot\|$ is
the operator norm and $\|\cdot\|_F$ the Frobenius norm. The \emph{noncompact part} $y(g)$ of a matrix $g$ keeps the
entries $g_{ij}$ with $\varepsilon_i\ne\varepsilon_j$ and replaces the others by $0$. For a linear map $A\colon(\C^{I'},\eta)\to(\C^I,\varepsilon)$
we write $A^\dagger=\diag(\eta)A^{\mathsf H}\diag(\varepsilon)$ for its adjoint; $\tr(A^\dagger)=\overline{\tr A}$ when $I=I'$, $\eta=\varepsilon$.

\emph{Parameters.} A \emph{doubled parameter} for $\varepsilon$ is $l\in\Z^I$; $\lambda=l/2$. We say $l$ has \emph{gap $\gamma$} if its
entries are distinct, $l_i\equiv n-1\pmod2$, and $|\lambda_i-\lambda_j|\ge\gamma$ whenever $\varepsilon_i\ne\varepsilon_j$; it has the
\emph{large gap with excess $A$} ($A\in\N$) if it has gap $500n^3+A$. (Then $\lambda$ is a Harish-Chandra parameter of a
discrete series of $\U(\varepsilon)$, cf.\ \cref{p3:def:typeform}.) The \emph{lowest $K$-type} of $l$ is $\Lambda=\lambda+\rho-2\rho_c$, $\rho$ and
$\rho_c$ being the half sums of the roots, resp.\ compact roots, positive for $\lambda$; explicitly
\begin{equation}\label{p3:eq:Lambda}
\Lambda_i=\lambda_i-\tfrac12\sum_{j\ne i}\varepsilon_i\varepsilon_j\operatorname{sgn}(\lambda_i-\lambda_j)\qquad(i\in I),
\end{equation}
since a root $e_i-e_j$ is compact iff $\varepsilon_i\varepsilon_j=1$. Thus $\Lambda(-l)=-\Lambda(l)$, and $\Lambda\in\Z^I$ by the parity
condition. We write $\Lambda$ also for the diagonal matrix $\diag(\Lambda_i)$; it commutes with $\diag(\varepsilon)$, so
$\tr(\Lambda Z)\in i\R$ for $Z$ in the Lie algebra of $\U(\varepsilon)$. Let $c_l=c_\lambda$ be the normalised lowest-$K$-type
coefficient of \cref{p3:def:typeform} ($c_l(1)=1$).

\emph{Measures.} All statements below are homogeneous of degree one in the Haar measure used on both sides, so any Haar
(resp.\ right invariant Radon) measure may be used; in the applications it is the measure of \cref{p3:def:measures}.

\begin{definition}[Steep parameters]\label{p3:def:steep}
Let $l$ be a doubled parameter for $\varepsilon$ on $I$, $B\ge1$ a real number, and $I=X\sqcup F$ a splitting with the
elements of $F$ numbered $F=(f_0,f_1,\dots,f_{\#F-1})$. Then $l$ is \emph{$B$-steep for $(X;F)$} if
\begin{enumerate}[label=(\roman*)]
\item $\varepsilon_x=+1$ and $\Lambda_x=0$ for $x\in X$;
\item $\varepsilon_{f_a}=(-1)^a$ (the signs on $F$ alternate, starting with $+$);
\item $\Lambda_{f_0}>\Lambda_{f_1}>\dots>\Lambda_{f_{\#F-1}}$ and $\Lambda_{f_a}\in[-3B,-B]$ for all $a$.
\end{enumerate}
\end{definition}

So a steep parameter has a block $X$ of ``near'' coordinates on which the lowest $K$-type is trivial, and ``far''
coordinates whose weights are all of the size $B$ and decrease along alternating signs. In \TheDocument{} $X$ carries the
$k-1$ small entries of $\varsigma$ and $B=\kappa_0(\tau)$ (\cref{p3:lem:steepexist}).

\subsection{The coefficient \texorpdfstring{$c_l$}{c\_l} near the identity: derived action and a step bound}\label{p3:gf:subsec:tools}

In this subsection and the next we prove what \cref{p3:prop:dsanalytic} needs about $c_l$. Everything in the present subsection uses
only the definition $c_l(g)=\langle v_\Lambda,\pi(g)v_\Lambda\rangle$ (\cref{p3:def:typeform}) and the facts on $\pi=\pi_\lambda$ recorded in
\cref{p3:prop:dsfacts}(a); the explicit formula for $c_l$ enters only in \cref{p3:gf:subsec:formula}.

\emph{Notation.} We keep the setting of \cref{p3:subsec:lp-setting}: $\varepsilon\in\{\pm1\}^I$, $n=\#I$ (we number $I=\{1,\dots,n\}$),
$J=\diag(\varepsilon)$, $G=\U(\varepsilon)$, $K=K_\varepsilon$ with its Haar probability measure $dk$, $l$ a doubled parameter, $\lambda=l/2$.
Let $\mathfrak g=\{X\in M_n(\C):X^{\mathsf H}J+JX=0\}$ be the Lie algebra of $G$; then $M_n(\C)=\mathfrak g\oplus i\mathfrak g$.
$E_{ab}$ are the matrix units. The root $e_a-e_b$ is \emph{positive} if $\lambda_a>\lambda_b$, \emph{compact} if $\varepsilon_a=\varepsilon_b$;
$(2\rho)_a=\#\{b:\lambda_b<\lambda_a\}-\#\{b:\lambda_b>\lambda_a\}$, and $(2\rho_c)_a$ is the same count over the $b$ with $\varepsilon_b=\varepsilon_a$.
Then $\Lambda=\lambda+\rho-2\rho_c$ is \eqref{p3:eq:Lambda}. We put
\[
\kappa_\lambda=|\lambda|^2-|\rho|^2=\tfrac14\textstyle\sum_a\bigl(l_a^2-(2\rho)_a^2\bigr),\qquad
\Omega=\sum_{a,b}E_{ab}E_{ba},\qquad \Omega_K=\sum_{\varepsilon_a=\varepsilon_b}E_{ab}E_{ba},
\]
the Casimir elements of $\mathfrak{gl}_n$ and of $\mathfrak k_\C$ in $U(M_n(\C))$. Since $|(2\rho)_a|\le n-1$, $\kappa_\lambda\ge-n^3/4$. Writing
$2\Lambda=l+2\rho_n-2\rho_c$ ($\rho_n=\rho-\rho_c$) and noting that $(2\rho_n)_a$ and $(2\rho_c)_a$ count disjoint sets of indices, $|2\Lambda_a|\le
|l_a|+n-1$; so
\begin{equation}\label{p3:gf:eq:Lambdabound}
|l_a|\le L\ \text{for all }a\quad\Longrightarrow\quad|\Lambda_a|\le L+n\ \text{for all }a.
\end{equation}

\emph{Smooth vectors.} Let $\sigma$ be a unitary representation of $G$ on a Hilbert space $H$ (strongly continuous). A vector $u$ is
\emph{smooth} if $g\mapsto\sigma(g)u$ is $C^\infty$; $H^\infty$ denotes the smooth vectors. For $X\in\mathfrak g$ and $u\in H^\infty$ put
$d\sigma(X)u=\frac{d}{dt}\sigma(\exp tX)u|_{t=0}$, and extend complex-linearly: $d\sigma(X_1+iX_2)=d\sigma(X_1)+i\,d\sigma(X_2)$ for
$X_1,X_2\in\mathfrak g$. Then $H^\infty$ is stable under $d\sigma$ and under $\sigma(G)$, $\sigma(g)d\sigma(Y)\sigma(g)^{-1}=d\sigma(gYg^{-1})$
(differentiate $\sigma(g)\sigma(\exp tX)\sigma(g)^{-1}=\sigma(\exp(t\,gXg^{-1}))$), $d\sigma$ is a representation of the Lie algebra
$M_n(\C)=\mathfrak{gl}_n(\C)$ on $H^\infty$, and $\frac d{dt}\sigma(g\exp tX)u=\sigma(g\exp tX)\,d\sigma(X)u$ for $X\in\mathfrak g$. We extend $d\sigma$
to $U(M_n(\C))$. A vector $x\in H$ is \emph{$K$-finite} if $\sigma(K)x$ spans a finite-dimensional space.

\begin{definition}[$K$-highest vectors]\label{p3:gf:def:Khighest}
Let $\nu\in\Z^I$. A vector $x\in H^\infty$ is \emph{$K$-highest of weight $\nu$} (for the positive system of $\lambda$) if
$d\sigma(E_{aa})x=\nu_ax$ for all $a$, and $d\sigma(E_{ab})x=0$ whenever $\varepsilon_a=\varepsilon_b$ and $\lambda_a>\lambda_b$.
For $x\in H^\infty$ let $M_0(x)$ be the smallest subspace containing $x$ and stable under the $d\sigma(E_{ab})$ with $\varepsilon_a=\varepsilon_b$,
and $M_{s+1}(x)=M_s(x)+\sum_{a,b}d\sigma(E_{ab})M_s(x)$.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace The adjoint, and the coefficient $c_l$]\label{p3:gf:smooth}
The following facts about smooth vectors hold.
\begin{enumerate}[label=(\alph*)]
\item For every unitary representation $\sigma$ of $G$ and $u,w\in H^\infty$: $\langle d\sigma(E_{ab})u,w\rangle=\varepsilon_a\varepsilon_b\langle u,d\sigma(E_{ba})w\rangle$.
 Consequently $\langle u,\Omega u\rangle=\sum_{a,b}\varepsilon_a\varepsilon_b\|d\sigma(E_{ba})u\|^2$ and
 $\langle u,\Omega_Ku\rangle=\sum_{\varepsilon_a=\varepsilon_b}\|d\sigma(E_{ba})u\|^2$ (writing $\Omega$ for $d\sigma(\Omega)$).
\item Let $l$ have the large gap, $\pi=\pi_\lambda$ and $v=v_\Lambda$ as in \cref{p3:prop:dsfacts}(a),(b). Then $v$ is smooth and $K$-finite,
 $K$-highest of weight $\Lambda$, and $\Omega v=\kappa_\lambda v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $X\in\mathfrak g$, differentiating $\langle\sigma(\exp tX)u,\sigma(\exp tX)w\rangle=\langle u,w\rangle$ at $t=0$ gives
$\langle d\sigma(X)u,w\rangle=-\langle u,d\sigma(X)w\rangle$. For $Y=X_1+iX_2$ ($X_j\in\mathfrak g$) this gives, the inner product being
conjugate-linear in the first variable, $\langle d\sigma(Y)u,w\rangle=\langle u,-d\sigma(X_1)w+i\,d\sigma(X_2)w\rangle=\langle u,-d\sigma(\bar Y)w\rangle$
with $\bar Y=X_1-iX_2$. The map $Y\mapsto\bar Y$ is the conjugation of $M_n(\C)$ with fixed points $\mathfrak g$, i.e.\ $\bar Y=-JY^{\mathsf H}J$
(this is conjugate-linear, an involution, and fixes exactly the $X$ with $X=-JX^{\mathsf H}J$, i.e.\ $\mathfrak g$). For $Y=E_{ab}$:
$-\bar Y=JE_{ba}J=\varepsilon_a\varepsilon_bE_{ba}$. The two formulas follow: $\langle u,E_{ab}E_{ba}u\rangle=\varepsilon_a\varepsilon_b\langle E_{ba}u,E_{ba}u\rangle$.

(b) \emph{Smoothness.} By \cref{p3:prop:dsfacts}(a) the $\tau_\Lambda$-isotypic subspace $H(\tau_\Lambda)$ of $\pi|_K$ is a single copy of $\tau_\Lambda$,
hence finite dimensional; it is the image of the projection $P=\dim\tau_\Lambda\int_K\overline{\chi(k)}\pi(k)\,dk$, $\chi$ the character of
$\tau_\Lambda$. For $\phi\in C_c^\infty(G)$ and $u\in H$, $\pi(\phi)u=\int\phi(h)\pi(h)u\,dh$ is smooth: $\pi(g)\pi(\phi)u=\int\phi(g^{-1}h)\pi(h)u\,dh$,
and differentiation under the integral sign is allowed because $\phi$ is smooth with compact support and $\|\pi(h)u\|=\|u\|$. Moreover
$P\pi(\phi)=\pi(\phi')$ with $\phi'(h)=\dim\tau_\Lambda\int_K\overline{\chi(k)}\phi(k^{-1}h)\,dk$, again in $C_c^\infty(G)$. Take $\phi_j\ge0$ in
$C_c^\infty(G)$ with $\int\phi_j=1$ and supports shrinking to $\{1\}$; by strong continuity $\pi(\phi_j)v\to v$, so $P\pi(\phi_j)v\to Pv=v$. The
vectors $P\pi(\phi_j)v=\pi(\phi_j')v$ are smooth and lie in $H(\tau_\Lambda)$; the smooth vectors of the finite-dimensional space $H(\tau_\Lambda)$ form a
subspace, which is closed, so $v$ is smooth. It is $K$-finite since $\pi(K)v\subset H(\tau_\Lambda)$.

\emph{Weight.} $v$ is a highest weight vector of weight $\Lambda$ of $\tau_\Lambda$ for the compact positive roots of $\lambda$
(\cref{p3:prop:dsfacts}(a),(b)): the diagonal torus acts by $\pi(\diag(e^{i\theta_a}))v=e^{i\sum_a\Lambda_a\theta_a}v$, and the raising operators of
the compact positive roots kill $v$. Differentiating along $iE_{aa}\in\mathfrak g$ gives $d\pi(iE_{aa})v=i\Lambda_av$, so $d\pi(E_{aa})v=\Lambda_av$;
and the raising operator of the compact positive root $e_a-e_b$ is $d\pi(E_{ab})$ (as $[E_{cc},E_{ab}]=(\delta_{ca}-\delta_{cb})E_{ab}$).

\emph{Casimir.} $\pi_\lambda$ has Harish-Chandra parameter $\lambda$, i.e.\ infinitesimal character $\lambda$ (this is the meaning of the parameter
stated in \cref{p3:prop:dsfacts}(a); for $\mathrm{SU}(p,q)$ it is \cref{p3:gf:dsparam:facts}(iii), which proves the action on all of $H^\infty$ and the
normalisation of $\chi_\lambda$ by $\mu+\rho_{\mathfrak b}$ from Atiyah--Schmid's character formula and Knapp's explicit Harish-Chandra homomorphism; for
$\U(p,q)$ it is \cref{p3:gf:sutou}(v)): the centre of $U(M_n(\C))$ acts on $H^\infty$ through the character $\chi_\lambda$ that
also describes its action on a highest weight module of highest weight $\mu$ with $\mu+\rho_{\mathfrak b}=\lambda$, for any Borel subalgebra
$\mathfrak b$ (Harish-Chandra's isomorphism; $\rho_{\mathfrak b}$ the half sum of its positive roots). We compute $\chi_\lambda(\Omega)$. Order the
indices so that the positive roots of $\mathfrak b$ are the $e_a-e_b$, $a<b$, and let $x$ be a highest weight vector of weight $\mu$
($E_{ab}x=0$ for $a<b$). Writing $E_{ab}E_{ba}=E_{ba}E_{ab}+E_{aa}-E_{bb}$ for $a<b$,
\[
\Omega x=\Bigl(\sum_aE_{aa}^2+\sum_{a<b}(E_{aa}-E_{bb})+2\sum_{a<b}E_{ba}E_{ab}\Bigr)x=\Bigl(\sum_a\mu_a^2+\sum_a(n+1-2a)\mu_a\Bigr)x
=\bigl(|\mu+\rho_{\mathfrak b}|^2-|\rho_{\mathfrak b}|^2\bigr)x,
\]
with $(\rho_{\mathfrak b})_a=\frac{n+1}2-a$. With $\mu+\rho_{\mathfrak b}=\lambda$ and $|\rho_{\mathfrak b}|^2=|\rho|^2$ (both are $\sum_a(\frac{n+1}2-a)^2$),
$\chi_\lambda(\Omega)=|\lambda|^2-|\rho|^2=\kappa_\lambda$. So $\Omega v=\kappa_\lambda v$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Step bound]\label{p3:gf:stepbound}
Let $\lambda$ have distinct entries, let $\sigma$ be a unitary representation of $G$ on $H$, and let $x\in H^\infty$ be $K$-finite and
$K$-highest of weight $\nu$, with $|\nu_a|\le L'$ for all $a$, and $\Omega x=cx$ for a real number $c\ge\kappa_\lambda$. Then every $M_s=M_s(x)$ is
finite dimensional, and for $s\ge0$, $y\in M_s$ and $Y\in M_n(\C)$:
\[
d\sigma(Y)y\in M_{s+1},\qquad\|d\sigma(Y)y\|\le(n+1)^4(L'+1+s)\,\|Y\|\,\|y\|.
\]
Consequently:
\begin{enumerate}[label=(\alph*)]
\item for $Y_1,\dots,Y_s\in M_n(\C)$, $\|d\sigma(Y_1)\cdots d\sigma(Y_s)x\|\le\prod_{j=0}^{s-1}(n+1)^4(L'+1+j)\cdot\prod_j\|Y_j\|\cdot\|x\|$;
\item (analyticity) for $u\in H$, $g\in G$ and $X\in\mathfrak g$ with $\|X\|\le r_0:=(e(n+1)^4)^{-1}$,
 $\langle u,\sigma(g\exp X)x\rangle=\sum_{j\ge0}\frac1{j!}\langle u,\sigma(g)d\sigma(X)^jx\rangle$, the series converging absolutely.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Idea of the proof.} The sum $\sum_{a,b}\|E_{ab}y\|^2$ equals $\langle y,(2\Omega_K-\Omega)y\rangle$; $\Omega$ is the scalar $c\ge\kappa_\lambda\ge-n^3/4$,
and $\Omega_K$ is bounded on $M_s$ by its value on the $K$-types that can occur there, whose weights have entries of size at most $L'+s$.

\emph{Finite dimensionality and $K$-types.} Let $V_0$ be the span of $\sigma(K)x$, finite dimensional by assumption and consisting of smooth
vectors ($\sigma(k)$ preserves $H^\infty$), and $V_{s+1}=V_s+\sum_{a,b}d\sigma(E_{ab})V_s$. Each $V_s$ is finite dimensional, $K$-stable (since
$\sigma(k)d\sigma(Y)u=d\sigma(kYk^{-1})\sigma(k)u$), and $\mathfrak k_\C$-stable ($K$ acts continuously on the finite-dimensional space $V_s$, so
$V_s$ is stable under the derivatives $d\sigma(X)$, $X\in\mathfrak k$, hence under $d\sigma(E_{ab})$, $\varepsilon_a=\varepsilon_b$, which are complex
combinations of them). By induction $M_s\subset V_s$; in particular $M_s$ is finite dimensional, and $d\sigma(Y)M_s\subset M_{s+1}$ because $Y$ is a
combination of the $E_{ab}$.

\emph{Weights.} The diagonal torus $T\subset K$ acts on the finite-dimensional $V_s$, which is therefore spanned by weight vectors ($d\sigma(E_{aa})$
act by integers $\mu_a$); $d\sigma(E_{ab})$ maps the weight space of $\mu$ into that of $\mu+e_a-e_b$. We claim that every weight $\mu$ of $V_s$ has
$|\mu_a|\le L'+s$ for all $a$. For $s\ge1$ this follows from the case $s=0$, since a weight of $V_s$ is a weight of $V_{s-1}$ plus $0$ or
some $e_a-e_b$. For $s=0$: $V_0$ is also the smallest $\mathfrak k_\C$-stable subspace containing $x$ ($K$ is connected, so it is generated by
$\exp\mathfrak k$, and $\sigma(\exp X)$ is a power series in $d\sigma(X)$ on the finite-dimensional $\mathfrak k$-stable subspace generated by $x$).
By the Poincar\'e--Birkhoff--Witt theorem this subspace is spanned by the vectors $E_{b_1a_1}\cdots E_{b_ja_j}x$ with $e_{a_i}-e_{b_i}$ compact positive
(the compact raising operators kill $x$, and $E_{aa}$ acts on $x$ by scalars), whose weights are $\mu=\nu-\beta$ with $\beta$ a sum of compact positive
roots. Fix a sign block $B=\{a:\varepsilon_a=\varepsilon\}$ and order it so that $\lambda$ decreases; then the partial sums of $\mu|_B$ in this order
are at most those of $\nu|_B$, with equal total sums. The weights of $V_0$ are permuted by the permutation matrices in $K$ (which act on $V_0$), so the
same holds for every rearrangement of $\mu|_B$. Taking the rearrangement that puts the largest entry first gives $\max_B\mu\le\max_B\nu\le L'$; taking
the one that puts the smallest entry last and comparing total sums gives $\min_B\mu\ge\min_B\nu\ge-L'$.

\emph{The compact Casimir.} $\Omega_K$ acts on the finite-dimensional, $\mathfrak k_\C$-stable space $V_s$ and is symmetric there by
\cref{p3:gf:smooth}(a). Decompose $V_s$ orthogonally into $K$-irreducible subspaces (orthogonal complements of $K$-stable subspaces are $K$-stable).
On an irreducible $W$, $\Omega_K$ commutes with $K$ and acts by a scalar, which we compute on a highest weight vector $z\in W$ of weight $\mu$ for the
compact positive roots: ordering each sign block by decreasing $\lambda$ and arguing as in the proof of \cref{p3:gf:smooth}(b) within each block,
$\Omega_Kz=\sum_a\mu_a(\mu_a+(2\rho_c)_a)z$. As $\mu$ is a weight of $V_s$, $|\mu_a|\le N:=L'+s$, and $|(2\rho_c)_a|\le n$, this scalar is at most
$nN(N+n)$. Hence $\langle y,\Omega_Ky\rangle\le nN(N+n)\|y\|^2$ for $y\in V_s$.

\emph{The estimate.} Let $y\in M_s$. Since $\Omega$ is central and $\Omega x=cx$, $\Omega y=cy$. By \cref{p3:gf:smooth}(a), splitting the pairs
$(a,b)$ by whether $\varepsilon_a=\varepsilon_b$,
\[
\sum_{a,b}\|d\sigma(E_{ab})y\|^2=2\langle y,\Omega_Ky\rangle-\langle y,\Omega y\rangle\le\bigl(2nN(N+n)-c\bigr)\|y\|^2\le\bigl(2nN(N+n)+n^3/4\bigr)\|y\|^2 .
\]
For $Y=\sum Y_{ab}E_{ab}$ we have $|Y_{ab}|\le\|Y\|$, so by Cauchy--Schwarz over the $n^2$ pairs
$\|d\sigma(Y)y\|\le\|Y\|\sum_{a,b}\|d\sigma(E_{ab})y\|\le n\|Y\|\bigl(2nN(N+n)+n^3/4\bigr)^{1/2}\|y\|$. Finally $N+n\le n(N+1)$, so
$n^2(2nN(N+n)+n^3/4)\le2n^5(N+1)^2+n^5/4\le(n+1)^8(N+1)^2$.

(a) follows by induction on $s$, since $d\sigma(Y_{j+1})\cdots d\sigma(Y_s)x\in M_{s-j}$.
(b) Let $f(t)=\langle u,\sigma(g\exp tX)x\rangle$. Since $d\sigma(X)^jx$ is smooth, $f$ is $C^\infty$ with
$f^{(j)}(t)=\langle u,\sigma(g\exp tX)d\sigma(X)^jx\rangle$, so by (a), with the integer $L''=\lceil L'\rceil$ (so $L'+1+i\le L''+1+i$),
$|f^{(j)}(t)|\le\|u\|\|x\|\,((n+1)^4\|X\|)^j(L''+j)!/L''!$. Taylor's formula with
remainder on $[0,1]$ and $(L''+j)!/(L''!\,j!)\le2^{L''+j}$ bound the remainder of order $j$ by $\|u\|\|x\|2^{L''}(2(n+1)^4\|X\|)^j\le\|u\|\|x\|2^{L''}(2/e)^j\to0$,
and the same bound gives absolute convergence.
\end{proof}

\begin{remark}\label{p3:gf:rem:stepV}
For $\sigma=\pi_\lambda$ and $x=v_\Lambda$ the hypotheses hold with $\nu=\Lambda$, $c=\kappa_\lambda$ (\cref{p3:gf:smooth}(b)) and, when $|l_a|\le L$,
$L'=L+n$ by \eqref{p3:gf:eq:Lambdabound}. Then (a) reads: for a word $E_{a_1b_1}\cdots E_{a_sb_s}$ in the matrix units (operator norm $1$),
$\|d\pi(E_{a_1b_1})\cdots d\pi(E_{a_sb_s})v_\Lambda\|\le\bigl((n+1)^4(L+n+1+s)\bigr)^s$. The same holds after conjugating the group by a fixed matrix
$p$: since $p$ is unitary, $\|p^{-1}E_{ab}p\|=1$, so (a) applies to the words in the $E'_{ab}=p^{-1}E_{ab}p$; these are the derivatives along the
matrix units of $G_1=pGp^{-1}$ for the transported representation $g\mapsto\pi(p^{-1}gp)$.
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\enspace The coefficient near $1$]\label{p3:gf:near1}
Let $l$ have the large gap and $|l_a|\le L$. For $g\in G$ with $\|g-1\|\le\frac12$: $|c_l(g)-1|\le2(n+1)^4(n+L+1)\|g-1\|$. In particular, if
$\beta\ge n+L+1$ and $\|g-1\|\le(200\beta^5)^{-1}$, then $|c_l(g)-1|\le\frac1{100}$ and $|c_l(g)|\ge\frac12$.
\end{lemma}

\begin{proof}
Let $A=g-1$ and $Z=\log g=\sum_{i\ge1}(-1)^{i+1}A^i/i$, so $\exp Z=g$ and $\|Z\|\le\sum_i\|A\|^i/i\le2\|A\|$. We have $Z\in\mathfrak g$: the
spectrum of $g$ lies in the disc $|z-1|\le\frac12$, and $Z=\mathrm{Log}(g)$ is the holomorphic functional calculus of the principal logarithm
(which is given by the series on that disc). The functional calculus commutes with conjugation by $J$, and $(\mathrm{Log}\,g)^{\mathsf H}=
\mathrm{Log}(g^{\mathsf H})$ because $\mathrm{Log}\,\bar z=\overline{\mathrm{Log}\,z}$; hence $JZ^{\mathsf H}J=\mathrm{Log}(Jg^{\mathsf H}J)=\mathrm{Log}(g^{-1})
=-\mathrm{Log}(g)=-Z$, using $Jg^{\mathsf H}J=g^{-1}$ and $\mathrm{Log}(1/z)=-\mathrm{Log}\,z$ for $\Re z>0$ (composition rule of the functional
calculus). So $Z\in\mathfrak g$. By \cref{p3:gf:smooth}(b), $t\mapsto c_l(\exp tZ)=\langle v,\pi(\exp tZ)v\rangle$ is
differentiable with derivative $\langle v,\pi(\exp tZ)d\pi(Z)v\rangle$, so $|c_l(g)-1|\le\|d\pi(Z)v\|\le(n+1)^4(L+n+1)\|Z\|$ by
\cref{p3:gf:stepbound} with $s=0$ and \cref{p3:gf:rem:stepV}. If $\|A\|\le(200\beta^5)^{-1}$ then, as $(n+1)^4(n+L+1)\le\beta^5$,
$|c_l(g)-1|\le2\beta^5/(200\beta^5)=\frac1{100}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Covering]\label{p3:gf:covering}
Let $S$ be a locally compact group with a right invariant Radon measure $\nu$, $j\colon S\to G$ a continuous homomorphism, and $y\in G$.
\begin{enumerate}[label=(\alph*)]
\item If $D,R\ge1$ and $C\ge3DR^2$, then $\nu\{s:\|j(s)y\|\le R\}\le C^{2n^2}\,\nu\{s:\|j(s)-1\|\le D^{-1}\}$.
\item If $c>8n^2$ is an integer, then $\int_S(2/\|j(s)y\|)^c\,d\nu(s)\le16^c\,\nu\{s:\|j(s)-1\|\le1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $f(s)=j(s)y$, $X=\{s:\|f(s)\|\le R\}$, $\delta=(DR)^{-1}$. If $s_1,\dots,s_m\in X$ have $\|f(s_i)-f(s_k)\|\ge\delta$ for $i\ne k$, the
balls of radius $\delta/2$ about the $f(s_i)$ in the real vector space $M_n(\C)$ of dimension $2n^2$ (operator norm) are disjoint and lie in the ball of
radius $R+\delta/2$ about $0$; comparing Lebesgue volumes, $m\le(1+2R/\delta)^{2n^2}=(1+2DR^2)^{2n^2}\le C^{2n^2}$. Choose such a family with $m$
maximal. For $s\in X$ there is $i$ with $\|f(s)-f(s_i)\|<\delta$; then, using $\|h^{-1}\|=\|h\|$ for $h\in G$,
\[
\|j(ss_i^{-1})-1\|=\|(f(s)-f(s_i))f(s_i)^{-1}\|\le\delta\|f(s_i)\|\le\delta R=D^{-1},
\]
so $X\subset\bigcup_iBs_i$ with $B=\{s:\|j(s)-1\|\le D^{-1}\}$, and $\nu(X)\le m\,\nu(B)$ by right invariance.

(b) Let $N(s)=\|j(s)y\|\ge1$ and $V=\nu\{s:\|j(s)-1\|\le1\}$. By (a) with $D=1$, $\nu\{N\le R\}\le(3R^2)^{2n^2}V$ for $R\ge1$. By the layer-cake formula
\[
\int_SN^{-c}\,d\nu=\int_0^1\nu\{N<u^{-1/c}\}\,du\le3^{2n^2}V\int_0^1u^{-4n^2/c}\,du\le2\cdot3^{2n^2}V ,
\]
since $4n^2/c<\frac12$. Hence $\int(2/N)^c\,d\nu\le2^c\cdot2\cdot3^{2n^2}V\le2^c3^cV\le16^cV$, as $2n^2+1\le c$.
\end{proof}

\subsection{Flensted-Jensen's formula}\label{p3:gf:subsec:formula}

The bounds (a) and (d) of \cref{p3:prop:dsanalytic} and the moment bounds of \cref{p3:prop:dsfacts}(d) are read off from an explicit
integral formula for $c_l$ over $K$. This subsection states exactly what is used; it is proved in
\cref{p3:gf:fjv:subsec}.

\begin{definition}[Products of principal minors]\label{p3:gf:minors}
For $S\subset I$ and a matrix $g$ let $\Delta_S(g)=\det(g_{ab})_{a,b\in S}$ ($\Delta_\varnothing=1$). For $w\in\Z^I$ and $g\in\GL_n(\C)$ put
\[
m_w(g)=\prod_{t\in\Z}\Delta_{\{a:\,w_a\ge t\}}(g)\cdot(\det g)^{-[t\le0]},
\]
where $[t\le0]$ is $1$ if $t\le0$ and $0$ otherwise; all but finitely many factors are $1$. For the lowest $K$-type $\Lambda$ of a doubled parameter $l$
put $N_\Lambda=\int_K|m_\Lambda(k)|^2\,dk$ and $\mu=\lambda+\rho\in\Z^I$.
\end{definition}

For dominant $w$ (with $I$ ordered so that $w$ decreases) $m_w$ is the familiar product $\prod_j\Delta_{\{1,\dots,j\}}^{\,w_j-w_{j+1}}\cdot(\det)^{w_n}$ of
leading principal minors; on block-diagonal matrices it is the product of the corresponding expressions for the two blocks. A matrix $z$ is
\emph{accretive} if $z+z^{\mathsf H}$ is positive definite; its principal minors are nonzero (a principal submatrix of an accretive matrix is
accretive, and an accretive matrix has no eigenvalue on $i\R$), so $m_w(z)\ne0$.

\begin{lemma}[\AnalysisTag{REP}\enspace Flensted-Jensen's formula]\label{p3:gf:fj}
Let $l$ be a doubled parameter for $\varepsilon$ with the large gap (excess $A\ge0$), and let $c_l=\langle v_\Lambda,\pi_\lambda(\cdot)v_\Lambda\rangle$ be as in
\cref{p3:def:typeform}.
\begin{enumerate}[label=\textup{(FJ\arabic*)},leftmargin=3.2em]
\item\label{p3:gf:fj1} \emph{(The lowest $K$-type.)} For $k\in K$, $c_l(k)=m_\Lambda(k)$; equivalently, $m_\Lambda(k)$ is the coefficient
 $\langle v,\tau_\Lambda(k)v\rangle$ of a unit highest weight vector $v$ of the irreducible representation $\tau_\Lambda$ of $K\cong\U(p)\times\U(q)$
 with highest weight $\Lambda$ (for the compact positive roots of $\lambda$). Consequently $N_\Lambda=1/\dim\tau_\Lambda$ (Schur orthogonality on $K$).
\item\label{p3:gf:fj2} \emph{(The formula.)} For $g\in G$ and every factorisation $g=p\,z\,q^{\mathsf H}$ with $p,q\in\GL_n(\C)$ block diagonal and
 $z\in M_n(\C)$ accretive,
 \[
 c_l(g)=N_\Lambda^{-1}\int_Km_\Lambda(pk)\,\overline{m_\Lambda(qk)}\,\big/\,m_{-\mu}(k^{\mathsf H}zk)\,dk .
 \]
\end{enumerate}
In particular, there are two useful special cases.

\emph{Polar case.} If $k\in K$ and $z\in G$ is positive definite, take $p=k$ and $q=1$ to obtain
\[
c_l(kz)=\frac{1}{N_\Lambda}\int_K
\frac{m_\Lambda(ku)\overline{m_\Lambda(u)}}{m_{-\mu}(u^{\mathsf H}zu)}\,du.
\]

\emph{Near $1$.} If $g+g^{\mathsf H}$ is positive definite, take $p=q=1$ and $z=g$ to obtain
\[
c_l(g)=\frac{1}{N_\Lambda}\int_K
\frac{|m_\Lambda(u)|^2}{m_{-\mu}(u^{\mathsf H}gu)}\,du.
\]
\end{lemma}

\begin{unnumberedremark}[Source]
Both items are proved in \cref{p3:gf:fjv:subsec}, for every Harish-Chandra parameter (no gap is needed). \ref{p3:gf:fj2} rests on
Flensted-Jensen's integral formula for the discrete series of a connected semisimple group \cite[Prop.~7.4, (7.5), p.~295; Thm.~7.10 and its proof,
pp.~300--301]{FlenstedJensen1980}, applied to $\mathrm{SU}(p,q)$: his function is the normalised trace over the lowest $K$-type, written in a Cartan
decomposition; it is converted into the coefficient of the highest weight vector by Schur orthogonality on $K$ and carried to $\U(p,q)$ by \cref{p3:gf:sutou}
(\cref{p3:gf:fjv:polar}). The general splittings $g=pzq^{\mathsf H}$ are not in the source; they are derived from the polar case in \cref{p3:gf:fjv:split}, using his
change of variables formula for the Iwasawa decomposition \cite[(3.11), p.~268]{FlenstedJensen1980}. \ref{p3:gf:fj1} is proved in \cref{p3:gf:fjv:hw} from the
theorem of the highest weight. His 1978 paper \cite{FlenstedJensen1978} does not contain the formula: it treats only $K_0$-biinvariant spherical functions (Thm.~1.1,
p.~107; Thms.~5.2, 5.5, pp.~122--123; Cor.~7.4, p.~134). A later version of the same formula, for the bottom layer of cohomologically induced modules, is in
B.~Sun, \emph{Eisenstein integrals for theta stable parabolic subalgebras}, arXiv:math/0403440v2 (arXiv version opened, \S6.4, formula after Theorem~6.4); it is not used.
\end{unnumberedremark}

\begin{lemma}[\NumberTag{LIN}\enspace Minors]\label{p3:gf:minorfacts}
Let $w\in\Z^I$, $c\in\Z$, $g\in\GL_n(\C)$, and write $\Delta_S$ for the principal minor on $S\subset I$ ($\Delta_\varnothing=1$).
\begin{enumerate}[label=(\alph*)]
\item If $|w_a|\le B$ for all $a$ ($B\in\N$), then $m_w(g)=(\det g)^{-B}\prod_{-B<t\le B}\Delta_{\{w\ge t\}}(g)$, where $\{w\ge t\}=\{a:w_a\ge t\}$.
\item $m_{w+c\mathbf 1}(g)=m_w(g)(\det g)^c$, $\mathbf 1=(1,\dots,1)$.
\item (Jacobi) $\Delta_S(g^{-1})=\Delta_{I\smallsetminus S}(g)/\det g$; hence $m_{-w}(g)=m_w(g^{-1})$.
\item If $g\in G$: $\Delta_S(g^{-1})=\overline{\Delta_S(g)}$, $|\det g|=1$, $|\Delta_{I\smallsetminus S}(g)|=|\Delta_S(g)|$, $m_w(g^{-1})=\overline{m_w(g)}$ and
 $|m_{-w}(g)|=|m_w(g)|$.
\item (Fischer) If $P$ is positive definite and $S\cap S'=\varnothing$, then $0<\Delta_{S\cup S'}(P)\le\Delta_S(P)\Delta_{S'}(P)$; in particular
 $m_w(P)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In the definition of $m_w$ (\cref{p3:gf:minors}) the factors with $t\le-B$ are $\Delta_I/\det g=1$, those with $t>B$ are $\Delta_\varnothing=1$, and
exactly $B$ factors with $-B<t\le0$ carry the division by $\det g$.
(b) $\{w+c\ge t\}=\{w\ge t-c\}$; substituting $s=t-c$, the product becomes that of $m_w$ except that the division by $\det g$ is attached to $s\le-c$
instead of $s\le0$; the difference is $(\det g)^{c}$ (for $c\ge0$ the $c$ values $-c<s\le0$, symmetrically for $c<0$).
(c) Order $I$ as $S$ followed by $S^c=I\smallsetminus S$. If $g_{S^cS^c}$ is invertible, the block formula for the inverse gives
$(g^{-1})_{SS}=(g_{SS}-g_{SS^c}g_{S^cS^c}^{-1}g_{S^cS})^{-1}$ and $\det g=\det g_{S^cS^c}\det(g_{SS}-g_{SS^c}g_{S^cS^c}^{-1}g_{S^cS})$, whence
the identity; both sides are continuous on $\GL_n(\C)$ and such $g$ are dense. Then
$m_{-w}(g)=\prod_t\Delta_{\{w\le-t\}}(g)(\det g)^{-[t\le0]}$; with $s=1-t$, $\{w\le-t\}=I\smallsetminus\{w\ge s\}$ and
$\Delta_{\{w\le -t\}}(g)=\Delta_{\{w\ge s\}}(g^{-1})\det g$, so
$m_{-w}(g)=\prod_s\Delta_{\{w\ge s\}}(g^{-1})(\det g)^{1-[s\ge1]}=\prod_s\Delta_{\{w\ge s\}}(g^{-1})(\det g^{-1})^{-[s\le0]}=m_w(g^{-1})$.
(d) $g^{-1}=Jg^{\mathsf H}J$ and $J$ is diagonal with entries $\pm1$, so $\Delta_S(g^{-1})=\Delta_S(g^{\mathsf H})=\overline{\Delta_S(g)}$; for $S=I$,
$|\det g|^2=1$. With (c), $|\Delta_{S^c}(g)|=|\Delta_S(g^{-1})||\det g|=|\Delta_S(g)|$. The formula for $m_w(g^{-1})$ follows factor by factor, and
$|m_{-w}(g)|=|m_w(g^{-1})|=|m_w(g)|$ by (c).
(e) With $P_{S}=P_{SS}$ etc., $\Delta_{S\cup S'}(P)=\det P_S\cdot\det(P_{S'}-P_{S'S}P_S^{-1}P_{SS'})$ and $0<P_{S'}-P_{S'S}P_S^{-1}P_{SS'}\le P_{S'}$ in the
order of Hermitian matrices; the determinant is monotone on positive definite matrices (if $0<C\le D$, then $D^{-1/2}CD^{-1/2}\le1$ has its eigenvalues in $(0,1]$, so $\det C\le\det D$); the Schur complement
is positive definite because $P_{S\cup S'}$ is congruent to $\mathrm{diag}(P_S,\ P_{S'}-P_{S'S}P_S^{-1}P_{SS'})$, and a principal submatrix of a positive
definite matrix is positive definite, so its determinant, the product of its eigenvalues, is positive. Principal minors of $P$ are positive.
\end{proof}

For a matrix $g$ let $a_g$ be its block-diagonal part (the entries $g_{ab}$ with $\varepsilon_a=\varepsilon_b$) and $y(g)=g-a_g$ its noncompact part
(\cref{p3:subsec:lp-setting}). Every $g\in G$ has a polar decomposition $g=kz$ with $k\in K$ and $z\in G$ positive definite: $z=(g^{\mathsf H}g)^{1/2}$
lies in $G$ because $g^{\mathsf H}g=\exp Y$ with $Y$ Hermitian and $JYJ=-Y$ (from $J(g^{\mathsf H}g)J=(g^{\mathsf H}g)^{-1}$), so $z=\exp(Y/2)\in G$,
and then $k=gz^{-1}\in G\cap\U(n)=K$.

\begin{lemma}[\AnalysisTag{ANA}\enspace Decay of the Flensted-Jensen integral]\label{p3:gf:decay}
Let $l$ have distinct entries and gap $\gamma\ge0$ (\cref{p3:subsec:lp-setting}), let $\mu=\lambda+\rho$ and $\Lambda$ be as there, and let $F\colon G\to\C$
satisfy
\[
F(kz)=N_\Lambda^{-1}\int_Km_\Lambda(ku)\,\overline{m_\Lambda(u)}\,\big/\,m_{-\mu}(u^{\mathsf H}zu)\,du\qquad(k\in K,\ z\in G\text{ positive definite}),
\]
with $N_\Lambda=\int_K|m_\Lambda|^2$. Then for every integer $0\le c\le\gamma$ and every $g\in G$:
\[
|F(g)|^2\,|\det a_g|^c\le1,\qquad|F(g)|\le(2/\|g\|)^c,\qquad|F(g)|^4\le(1+\|y(g)\|_F^2)^{-c}.
\]
\end{lemma}

\begin{proof}
\emph{Idea of the proof.} The numerator is bounded by $\frac12(|m_\Lambda(ku)|^2+|m_\Lambda(u)|^2)$, which integrates to $N_\Lambda$. The denominator is
a product of principal minors of the positive definite $w=u^{\mathsf H}zu\in G$, and Fischer's inequality, applied minor by minor, bounds it below by
$|\det a_w|^{c/2}=|\det a_g|^{c/2}$; this is where the gap enters.

\emph{Step 1: for $w\in G$ positive definite and $0\le c\le\gamma$, $|\det a_w|^c\le|m_{-\mu}(w)|^2$.} Put $a=a_w$. Since $w^{-1}=JwJ$,
$a=\frac12(w+JwJ)=\frac12(w+w^{-1})$ is positive definite. Let $v=\mu+c\mathbf 1$. We show
\begin{equation}\label{p3:gf:eq:fischerchain}
\Delta_{\{v\ge t\}}(a)\le\Delta_{\{\mu\ge t\}}(a)\,\Delta_{\{\mu\ge t\}}(w)\,\Delta_{\{v<t\}}(w)\qquad(t\in\Z).
\end{equation}
Let $P=\{\mu\ge t\}\subset S=\{v\ge t\}$ and $D=S\smallsetminus P=\{a:t-c\le\mu_a<t\}$. The indices in $D$ all have the same sign: if
$a,b\in D$ with $\varepsilon_a\ne\varepsilon_b$, then $|\lambda_a-\lambda_b|\ge\gamma\ge c$; but $\rho_a-\rho_b$ has the sign of $\lambda_a-\lambda_b$
(for $\lambda_a>\lambda_b$, $(2\rho)_a-(2\rho)_b=2\#\{e:\lambda_b<\lambda_e<\lambda_a\}+2$), so $|\mu_a-\mu_b|\ge|\lambda_a-\lambda_b|\ge c$, whereas
$\mu_a,\mu_b\in[t-c,t-1]$. Hence $a$ and $w$ have the same entries on $D\times D$. By \cref{p3:gf:minorfacts}(e) for $a$, then (d) for $w\in G$, then (e)
for $w$, with $I\smallsetminus D=P\sqcup\{v<t\}$:
\[
\Delta_S(a)\le\Delta_P(a)\Delta_D(a)=\Delta_P(a)\Delta_D(w)=\Delta_P(a)|\Delta_{I\smallsetminus D}(w)|\le\Delta_P(a)\Delta_P(w)\Delta_{\{v<t\}}(w).
\]
Take $B$ with $|\mu_a|,|v_a|\le B$ and multiply \eqref{p3:gf:eq:fischerchain} over $-B<t\le B$. By \cref{p3:gf:minorfacts}(a),(c),(d) and $|\det w|=1$,
$\prod_t\Delta_{\{\mu\ge t\}}(w)=|m_\mu(w)|$ and $\prod_t\Delta_{\{v<t\}}(w)=\prod_t|\Delta_{\{v\ge t\}}(w^{-1})|=|m_v(w^{-1})|$, while the two products for
$a$ are $(\det a)^Bm_v(a)$ and $(\det a)^Bm_\mu(a)$. So $m_v(a)\le m_\mu(a)|m_\mu(w)||m_v(w^{-1})|$. By (b), $m_v(a)=m_\mu(a)(\det a)^c$ and
$|m_v(w^{-1})|=|m_\mu(w^{-1})|=|m_\mu(w)|$; dividing by $m_\mu(a)>0$, $(\det a)^c\le|m_\mu(w)|^2=|m_{-\mu}(w)|^2$ by (d).

\emph{Step 2: the bound for $F$.} Let $g=kz$ be the polar decomposition. For $u\in K$, $w=u^{\mathsf H}zu\in G$ is positive definite and
$a_w=u^{\mathsf H}a_zu$ ($u$ is block diagonal), $a_g=ka_z$; so $|\det a_w|=|\det a_z|=|\det a_g|$ and, by Step 1, $|m_{-\mu}(w)|\ge|\det a_g|^{c/2}$
(in particular the integrand is defined). Using $|m_\Lambda(ku)\overline{m_\Lambda(u)}|\le\frac12(|m_\Lambda(ku)|^2+|m_\Lambda(u)|^2)$ and the invariance of
$du$, $|F(g)|\le N_\Lambda^{-1}|\det a_g|^{-c/2}N_\Lambda$, i.e.\ $|F(g)|^2|\det a_g|^c\le1$.

\emph{Step 3: the norm.} $\|g\|=\|z\|$ and $|\det a_g|=\det a_z$, and $a_z=\frac12(z+z^{-1})$ has the eigenvalues $\frac12(x+x^{-1})\ge1$, $x$ running
over the eigenvalues of $z$. The spectrum of $z$ is stable under $x\mapsto x^{-1}$ (as $z^{-1}=JzJ$) and contains $\|z\|$. If $\|z\|>1$, the two
eigenvalues $\|z\|$ and $\|z\|^{-1}$ give $\det a_z\ge\frac14(\|z\|+\|z\|^{-1})^2\ge(\|z\|/2)^2$; if $\|z\|=1$ this is trivial. So
$(\|g\|/2)^2\le|\det a_g|$ and $|F(g)|\le|\det a_g|^{-c/2}\le(2/\|g\|)^c$.

\emph{Step 4: the noncompact part.} Order $I$ so that $\varepsilon=(1,\dots,1,-1,\dots,-1)$ and write $g=\begin{psmallmatrix}A&B\\C&D\end{psmallmatrix}$. From
$g^{\mathsf H}Jg=J$: $A^{\mathsf H}A-C^{\mathsf H}C=1$ and $D^{\mathsf H}D-B^{\mathsf H}B=1$. With $y=y(g)=\begin{psmallmatrix}0&B\\C&0\end{psmallmatrix}$,
$y^{\mathsf H}y=\diag(C^{\mathsf H}C,B^{\mathsf H}B)$, so $\det(1+y^{\mathsf H}y)=\det(A^{\mathsf H}A)\det(D^{\mathsf H}D)=|\det a_g|^2$. For positive
semidefinite $M$, $\det(1+M)\ge1+\tr M$; with $M=y^{\mathsf H}y$, $|\det a_g|^2\ge1+\|y\|_F^2$. Hence
$|F(g)|^4\le|\det a_g|^{-2c}\le(1+\|y\|_F^2)^{-c}$. (If all signs are equal, $y=0$, $a_g=g$ and all three bounds reduce to $|F|\le1$.)
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace The norm of the lowest $K$-type coefficient]\label{p3:gf:Knorm}
Let $l$ have the large gap and $|l_a|\le L$, and put $\beta=n+L+1$. Then $N_\Lambda=\int_K|m_\Lambda|^2\ge\bigl(4(600\beta^5)^{2n^2}\bigr)^{-1}$. In
particular $N_\Lambda\ge e^{-5000T}$ whenever $T\ge\max(1,n^2,n^2\log\beta)$.
\end{lemma}

\begin{proof}
By \cref{p3:gf:fj}\ref{p3:gf:fj1}, $N_\Lambda=\int_K|c_l(k)|^2dk$. By \cref{p3:gf:near1}, $|c_l|\ge\frac12$ on $B=\{k\in K:\|k-1\|\le(200\beta^5)^{-1}\}$. Apply
\cref{p3:gf:covering}(a) to $S=K$ with its Haar probability measure, $j$ the inclusion, $y=1$, $R=1$ ($\|k\|=1$ on $K$), $D=200\beta^5$, $C=3D$:
$1\le(600\beta^5)^{2n^2}\vol(B)$. Hence $N_\Lambda\ge\frac14\vol(B)\ge\frac14(600\beta^5)^{-2n^2}$. Finally
$\log\bigl(4(600\beta^5)^{2n^2}\bigr)\le\log4+2n^2\log600+10n^2\log\beta\le(1.4+12.8+10)\,T\le5000\,T$.
\end{proof}

\subsection{Verification of Flensted-Jensen's formula}\label{p3:gf:fjv:subsec}

This subsection proves \cref{p3:gf:fj}. It shows in fact more: \ref{p3:gf:fj1} and \ref{p3:gf:fj2} hold for \emph{every} Harish-Chandra parameter
(no gap is needed). The source is Flensted-Jensen's paper \cite{FlenstedJensen1980}, Section~7, which treats a connected semisimple group $G_1$ as the
symmetric space $G_1\times G_1/d(G_1)$. What it gives, and what is added here, is the following.
\begin{enumerate}[label=(\alph*)]
\item Flensted-Jensen's function $\psi_\lambda$ is the \emph{normalised trace} of the discrete series over its lowest $K$-type, not the coefficient of a highest
 weight vector \cite[(7.11), p.~299; Thm.~7.10 and its proof, pp.~300--301]{FlenstedJensen1980}; his integral formula \cite[Prop.~7.4, (7.5), p.~295]{FlenstedJensen1980}
 is written in a Cartan decomposition $k_1b^2k_2$. Schur orthogonality on $K$ converts it into the polar case of \ref{p3:gf:fj2} (\cref{p3:gf:fjv:polar}).
\item He treats $\mathrm{SU}(p,q)$, $p,q\ge1$; the passage to $\U(p,q)$ is \cref{p3:gf:sutou}, and the compact case $pq=0$ is elementary.
\item The general splittings $g=pzq^{\mathsf H}$ of \ref{p3:gf:fj2} are not in the source. They follow from the polar case by an invariance of the integral
 (\cref{p3:gf:fjv:split}), which rests on the change of variables formula \cite[(3.11), p.~268]{FlenstedJensen1980} for the Iwasawa decomposition of the
 complexification of $K$ (\cref{p3:gf:fjv:density}).
\item \ref{p3:gf:fj1} is proved directly from the theorem of the highest weight (\cref{p3:gf:fjv:hw}).
\end{enumerate}

\emph{Notation.} $\varepsilon$ is a sign vector on $I$, $n=\#I$, $P=\{a:\varepsilon_a=1\}$, $Q=\{a:\varepsilon_a=-1\}$, $p=\#P$, $q=\#Q$, $G=\U(\varepsilon)$,
$K=G\cap\U(n)\cong\U(p)\times\U(q)$ with its Haar probability measure. A matrix is \emph{block diagonal} if its entries $g_{ab}$ with $\varepsilon_a\ne\varepsilon_b$
vanish; $K_{\C}$ denotes the group of invertible block diagonal matrices and $\mathfrak k_{\C}$ the space of all block diagonal matrices. Let $\lambda$ be a
Harish-Chandra parameter for $\varepsilon$ (entries distinct, in $\frac{n-1}2+\Z$), $\rho,\rho_c$ as in \cref{p3:subsec:lp-setting}, $\mu=\lambda+\rho$,
$\Lambda=\mu-2\rho_c$, $s=\sum_a\lambda_a$. Order $I$ by $a\prec b$ if $\lambda_a>\lambda_b$, and write $I=\{a_1\prec a_2\prec\dots\prec a_n\}$. Let $B_K\subset K_{\C}$ be the
group of invertible block diagonal matrices $b$ with $b_{cd}=0$ unless $c\preceq d$ (``upper triangular''), and for $w\in\Z^I$ put $b^w=\prod_ab_{aa}^{w_a}$. A
vector $w\in\Z^I$ is \emph{$K$-dominant} if $w_a\ge w_b$ whenever $a\prec b$ and $\varepsilon_a=\varepsilon_b$. We write $\pi=\pi_\lambda$, $\tau_\Lambda$ for the
lowest $K$-type, $v=v_\Lambda$ for a unit highest weight vector of it and $c=c_\lambda=\langle v,\pi(\cdot)v\rangle$ (\cref{p3:prop:dsfacts}, \cref{p3:gf:sutou}).

\begin{lemma}[\NumberTag{LIN}\enspace Orders and minors]\label{p3:gf:fjv:order}
The ordered weights have the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\mu_a>\mu_b$ whenever $a\prec b$; all $\mu_{a_i}-\mu_{a_{i+1}}$ are positive integers and $\mu\in\Z^I$. $\Lambda\in\Z^I$ is $K$-dominant, and
 $\sum_a\Lambda_a=\sum_a\mu_a=s$.
\item Let $w\in\Z^I$ be $K$-dominant, $X\in M_n(\C)$ and $b\in B_K$. Then $m_w(Xb)=m_w(X)\,b^w$ and $m_w(b^{\mathsf H}X)=\overline{b^w}\,m_w(X)$, whenever these
 matrices are invertible.
\item For $w\in\Z^I$, $X\in\GL_n(\C)$ and $\zeta\in\C^\times$: $m_w(\zeta X)=\zeta^{\sum_aw_a}m_w(X)$ and $\overline{m_w(X)}=m_w(X^{\mathsf H})$.
\item If $w$ decreases strictly along $\prec$ and $\det X=1$, then
 \[m_w(X)=\prod_{i=1}^{n-1}\Delta_{\{a_1,\dots,a_i\}}(X)^{w_{a_i}-w_{a_{i+1}}}.\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $a\prec b$, $2(\rho_a-\rho_b)=\sum_{c\ne a}\operatorname{sgn}(\lambda_a-\lambda_c)-\sum_{c\ne b}\operatorname{sgn}(\lambda_b-\lambda_c)=2+2\#\{c:\lambda_b<\lambda_c<\lambda_a\}>0$, so
$\mu_a-\mu_b>\lambda_a-\lambda_b>0$; $\mu\in\Z^I$ because the entries of $\rho$ are a permutation of $\frac{n-1}2,\dots,\frac{1-n}2$, and then all differences
are integers. In the same way, for $a\prec b$ in one block, $(\rho_c)_a-(\rho_c)_b=1+m$ with $m=\#\{c:\varepsilon_c=\varepsilon_a,\ \lambda_b<\lambda_c<\lambda_a\}$, while
$\mu_a-\mu_b=\lambda_a-\lambda_b+\rho_a-\rho_b\ge(m+1)+(m+1)$ because $\lambda_a-\lambda_b\ge m+1$ (distinct entries of $\frac{n-1}2+\Z$) and $\rho_a-\rho_b\ge1+m$.
Hence $\Lambda_a-\Lambda_b=\mu_a-\mu_b-2((\rho_c)_a-(\rho_c)_b)\ge0$; $2\rho_c\in\Z^I$, so $\Lambda\in\Z^I$. Sums of roots have coordinate sum $0$, so
$\sum\Lambda_a=\sum\mu_a=\sum\lambda_a$.
(b) Call $S\subset I$ \emph{initial in each block} if $c\in S$ whenever $c\preceq d$, $\varepsilon_c=\varepsilon_d$ and $d\in S$. For such $S$, $b_{cd}\ne0$ with $d\in S$
forces $c\in S$, so $(Xb)_{SS}=X_{SS}b_{SS}$ and $(b^{\mathsf H}X)_{SS}=(b^{\mathsf H})_{SS}X_{SS}$; $b_{SS}$ is triangular for $\prec$, so
$\Delta_S(Xb)=\Delta_S(X)\prod_{d\in S}b_{dd}$ and $\Delta_S(b^{\mathsf H}X)=\prod_{d\in S}\overline{b_{dd}}\,\Delta_S(X)$. The sets $\{w\ge t\}$ are initial in each block
because $w$ is $K$-dominant, and $\det b=\prod_db_{dd}$. In the definition of $m_w$ (\cref{p3:gf:minors}) each index $d$ is counted
$\#\{t\ge1:t\le w_d\}-\#\{t\le0:t>w_d\}=w_d$ times, which gives the factor $b^w$, resp.\ $\overline{b^w}$.
(c) $\Delta_S(\zeta X)=\zeta^{\#S}\Delta_S(X)$, and the same count as in (b) gives the exponent $\sum_aw_a$; $\Delta_S(X^{\mathsf H})=\det((X_{SS})^{\mathsf H})=\overline{\Delta_S(X)}$.
(d) The sets $\{w\ge t\}$ are the sets $\{a_1,\dots,a_i\}$; $\{a_1,\dots,a_i\}$ occurs for the $w_{a_i}-w_{a_{i+1}}$ values $w_{a_{i+1}}<t\le w_{a_i}$, and the
remaining factors are powers of $\det X=1$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The lowest $K$-type; item \ref{p3:gf:fj1}]\label{p3:gf:fjv:hw}
Let $w\in\Z^I$ be $K$-dominant, $\tau$ an irreducible unitary representation of $K$ with highest weight $w$ for the compact roots $e_a-e_b$, $a\prec b$,
$\varepsilon_a=\varepsilon_b$, and $\xi$ a unit highest weight vector. Then $\langle\xi,\tau(k)\xi\rangle=m_w(k)$ for $k\in K$. Moreover, with $d=\dim\tau$, for
all $x,x',y,y'$ in the space of $\tau$,
\begin{equation}\label{p3:gf:fjv:schur}
\int_K\overline{\langle x',\tau(k)x\rangle}\,\langle y',\tau(k)y\rangle\,dk=d^{-1}\langle x,y\rangle\langle y',x'\rangle ,
\end{equation}
and the same holds on $K^1=K\cap\SL_n(\C)$ with its Haar probability measure if $\tau|_{K^1}$ is irreducible. In particular $\int_K|m_w|^2=1/d$.
\end{lemma}

\begin{proof}
\emph{A model.} Number the block $P$ as $P=\{c_1\prec\dots\prec c_p\}$ and put $r_j=w_{c_j}-w_{c_{j+1}}\ge0$ ($j<p$); likewise $Q=\{d_1\prec\dots\prec d_q\}$, $r'_j$. On
$E=\bigotimes_{j<p}(\wedge^j\C^P)^{\otimes r_j}\otimes\bigotimes_{j<q}(\wedge^j\C^Q)^{\otimes r'_j}$, with the inner products induced by the standard ones, let
$k=\diag(A,D)\in K$ act by $\sigma(k)=\bigotimes(\wedge^jA)^{\otimes r_j}\otimes\bigotimes(\wedge^jD)^{\otimes r'_j}\cdot(\det A)^{w_{c_p}}(\det D)^{w_{d_q}}$, a
unitary representation. Let $\xi_0$ be the tensor product of the vectors $e_{c_1}\wedge\dots\wedge e_{c_j}$, resp.\ $e_{d_1}\wedge\dots\wedge e_{d_j}$. The coefficient
of $e_{S}$ in $\wedge^jA\,e_S$ is $\det A_{SS}$, so $\langle\xi_0,\sigma(k)\xi_0\rangle=\prod_j\Delta_{\{c_1..c_j\}}(A)^{r_j}(\det A)^{w_{c_p}}\cdot(\text{same for }D)$.
By the count in \cref{p3:gf:fjv:order}(b) applied blockwise (the level sets of $w$ in $P$ are the initial segments $\{c_1,\dots,c_j\}$) and
$\Delta_S(\diag(A,D))=\Delta_{S\cap P}(A)\Delta_{S\cap Q}(D)$, this is $m_w(k)$.

\emph{The model contains $\tau$.} The weights of $T$ (diagonal matrices in $K$) on $\wedge^j\C^P$ are $e_S$, $S\subset P$, $\#S=j$, and $e_S=e_{\{c_1..c_j\}}-$(a sum of
positive compact roots), with equality only for $S=\{c_1,\dots,c_j\}$. Hence every weight of $E$ is $w$ minus a sum of positive compact roots, and the weight
space of $w$ is $\C\xi_0$. Decompose $E$ into irreducible $K$-invariant subspaces $E_j$ (orthogonally) and $\xi_0=\sum_j\xi_j$; the orthogonal projections commute
with $T$, so each $\xi_j$ has weight $w$, i.e.\ lies in $\C\xi_0$. As the $E_j$ are independent, only one $\xi_{j_0}$ is non-zero, and $\xi_0\in E_{j_0}$. The
highest weight $w_0$ of $E_{j_0}$ is a weight of $E$, so $w_0=w-\sum(\text{positive roots})$; and $w$ is a weight of $E_{j_0}$, so
$w=w_0-\sum(\text{positive roots})$ \cite[Thm.~4.28(d), p.~89]{Knapp1986}. Hence $w_0=w$, and $E_{j_0}\cong\tau$ by the theorem of the highest weight
\cite[Thm.~4.28, p.~89]{Knapp1986} ($K\cong\U(p)\times\U(q)$ is compact, connected and linear). That theorem also says that the weight space of $w$ in $\tau$ is
one dimensional; a unitary equivalence $\tau\to E_{j_0}$ maps $\xi$ to $\zeta\xi_0$ with $|\zeta|=1$, so $\langle\xi,\tau(k)\xi\rangle=\langle\xi_0,\sigma(k)\xi_0\rangle=m_w(k)$.

\emph{Schur orthogonality.} $\tau$ is an irreducible unitary representation of a compact group, hence square integrable, and Schur's relations \cite[Cor.~1.10(b), p.~15]{Knapp1986} (Haar measure of total mass $1$; recalled without proof in \cite[\S37, p.~87]{HarishChandra1966}) give \eqref{p3:gf:fjv:schur} with some constant $d_\tau^{-1}$ in place of $d^{-1}$ (the four-vector form by polarisation, as in
(B2) of \cref{p3:gf:sutou}). Taking $x=y$ a unit vector and $x'=y'$ running over an orthonormal basis $y_1,\dots,y_d$ and summing gives $\int_K\|\tau(k)x\|^2dk=1=d/d_\tau$; so
$d_\tau=d$. The same argument applies to $K^1$. With $x=x'=y=y'=\xi$ we get $\int_K|m_w|^2=1/d$.
\end{proof}

\emph{Dictionary with Flensted-Jensen's Section 7.} Let $p,q\ge1$ (so $n\ge2$) and let $G^1=G\cap\SL_n(\C)\cong\mathrm{SU}(p,q)$, $K^1=K\cap G^1$, $T^1$, $Z$ be as in
\cref{p3:gf:sutou}. Flensted-Jensen's data \cite[pp.~292--295]{FlenstedJensen1980} are, in our case:
$\mathfrak g_1=\mathfrak{su}(\varepsilon)$ (a real semisimple Lie algebra, simple and non-compact as $p,q\ge1$), with Cartan decomposition $\mathfrak k_1+\mathfrak p_1$
into its skew-Hermitian block diagonal and Hermitian off-diagonal parts; $G_{1\C}=\SL_n(\C)$ (simply connected, Lie algebra $\mathfrak g_{1\C}=\mathfrak{sl}_n(\C)$);
$G_1=G^1$, $K_1=K^1$, $K_{1\C}=K_{\C}\cap\SL_n(\C)$, $U=\mathrm{SU}(n)$ (Lie algebra $\mathfrak k_1+i\mathfrak p_1$), the analytic subgroups of $G_{1\C}$;
$G_1^\sim$ is the universal covering of $G^1$, $Z_1$ the kernel of the covering map, $K_1^\sim$ the analytic subgroup of $G_1^\sim$ with Lie algebra $\mathfrak k_1$.
His $i\mathfrak t_1\subset\mathfrak k_1$ is the Lie algebra of $T^1$ and $\mathfrak t_1$ the real diagonal matrices of trace $0$; his $\lambda\in\mathfrak t_1^*$ is
our $\lambda^1$, the form $H\mapsto\sum_a\lambda_aH_{aa}$; the bilinear form on $\mathfrak t_1^*$ is a positive multiple of the one induced by the trace form, so that the
roots $e_a-e_b$ have equal length and $2\langle\nu,e_a-e_b\rangle/\langle e_a-e_b,e_a-e_b\rangle=\nu_a-\nu_b$. His $\Delta_1$ are the roots $e_a-e_b$, $\Delta_c$ the compact
ones ($\varepsilon_a=\varepsilon_b$), $\Delta_1^+(\lambda)=\{e_a-e_b:\lambda_a>\lambda_b\}$, $\rho_1=\rho^1$, and his $\mu_\lambda=\lambda+\rho_1-2\rho_c$ is our
$\Lambda^1$. The simple roots of $\Delta_1^+(\lambda)$ are $e_{a_i}-e_{a_{i+1}}$, the fundamental weights are $\lambda^i=(e_{a_1}+\dots+e_{a_i})^1$
($1\le i\le n-1$), so in his notation $\lambda=\sum_i\lambda_i\lambda^i$ and $\rho_1=\sum_i\rho_i\lambda^i$ with $\lambda_i=\lambda_{a_i}-\lambda_{a_{i+1}}$ and $\rho_i=1$;
thus $\lambda_i+\rho_i=\mu_{a_i}-\mu_{a_{i+1}}$. His $\pi_i$, a holomorphic representation of $G_{1\C}$ with dominant weight $\lambda^i$, unitary on $U$, is
$\wedge^i\C^n$ with the inner product induced by the standard one, and his unit vector $\xi_i$ of weight $\lambda^i$ is $e_{a_1}\wedge\dots\wedge e_{a_i}$; by the
Cauchy--Binet formula $\|\wedge^i(M)\xi_i\|^2=\Delta_{\{a_1,\dots,a_i\}}(M^{\mathsf H}M)$. We choose his positive compact chamber $\mathfrak t^+$ to be the one of
$\Delta_c\cap\Delta_1^+(\lambda)$ (the choice of $\mathfrak t^+$ is free, and it must be compatible with $\Delta^+_1(\lambda)$). His measure on $K_1$ has total mass one
\cite[p.~262]{FlenstedJensen1980}.

\begin{lemma}[\AnalysisTag{REP}\enspace Polar case]\label{p3:gf:fjv:polar}
Let $\lambda$ be a Harish-Chandra parameter for $\varepsilon$. For $k\in K$ and $z\in G$ positive definite,
\[
c(kz)=N_\Lambda^{-1}\int_Km_\Lambda(ku)\,\overline{m_\Lambda(u)}\,\big/\,m_{-\mu}(u^{\mathsf H}zu)\,du ,\qquad N_\Lambda=\int_K|m_\Lambda|^2=1/\dim\tau_\Lambda .
\]
\end{lemma}

\begin{proof}
$u^{\mathsf H}zu\in G$ is positive definite, so its principal minors are positive and the integrand is continuous. $N_\Lambda=1/\dim\tau_\Lambda$ and
$m_\Lambda(k)=\langle v,\pi(k)v\rangle$ for $k\in K$ are \cref{p3:gf:fjv:hw} with $w=\Lambda$ ($K$-dominant by \cref{p3:gf:fjv:order}(a)), since
$\pi(k)v=\tau_\Lambda(k)v$. Write $d=\dim\tau_\Lambda$.

\emph{The case $pq=0$.} Then $G=K$, a positive definite unitary matrix is $1$, and $\pi\cong\tau_\Lambda$ (for $n\ge2$ by \cref{p3:gf:sutou}(iii),(iv): $\pi$ is
irreducible and contains $\tau_\Lambda$; for $n=1$, $\pi(z)=z^{\lambda_1}$ and $\Lambda=\lambda$). The claim is $c(k)=d\int_Km_\Lambda(ku)\overline{m_\Lambda(u)}du$, and
$m_\Lambda(ku)=\langle\tau(k^{-1})v,\tau(u)v\rangle$, so \eqref{p3:gf:fjv:schur} gives $d\cdot d^{-1}\langle v,\tau(k)v\rangle\langle v,v\rangle=c(k)$.

\emph{The case $p,q\ge1$. Step 1: the hypotheses of the source.} $\lambda^1$ belongs to Flensted-Jensen's set $\Lambda'$ \cite[pp.~294--295]{FlenstedJensen1980}:
(i) $\langle\lambda^1,e_a-e_b\rangle\ne0$ as the entries of $\lambda$ are distinct; (ii) $\mu_\lambda=\Lambda^1$ satisfies $2\langle\Lambda^1,\beta\rangle/\langle\beta,\beta\rangle
=\Lambda_a-\Lambda_b\in\Z_{\ge0}$ for every $\beta=e_a-e_b\in\Delta_c\cap\Delta_1^+(\lambda)$, by \cref{p3:gf:fjv:order}(a), so $\mu_\lambda\in M_1^+$. Let
$\tau^\sim$ be his representation $\tau_{\mu_\lambda}$ of $K_1^\sim$, the irreducible one with dominant weight $\Lambda^1$ \cite[p.~294]{FlenstedJensen1980}. The
representation $\tau_\Lambda|_{K^1}$ is irreducible with highest weight $\Lambda^1$ (\cref{p3:gf:sutou}(iv)); composed with the covering $K_1^\sim\to K^1$ it is irreducible
with dominant weight $\Lambda^1$, hence it is $\tau^\sim$; in particular $\tau^\sim$ is trivial on $Z_1$. By \cite[(7.5), p.~295]{FlenstedJensen1980} with $b=1$,
$k_2=1$, $k_1=\zeta\in Z_1$ (central in $G_1^\sim$), $\kappa_\lambda(\zeta)=\psi_\lambda(\zeta)=\operatorname{Tr}(\tau^\sim(\zeta)P)=1$. So his group
$G_1(\lambda)=G_1^\sim/\ker\kappa_\lambda$ is $G_1^\sim/Z_1=G^1$, which has finite centre: $\lambda^1\in\Lambda'_f$ \cite[p.~299]{FlenstedJensen1980}, and $\psi_\lambda$ is
a function on $G^1$. Let $\omega=\omega(\lambda^1)$ be the discrete series of $G^1$ of (B1) of \cref{p3:gf:sutou} (\cref{p3:gf:dsparam:ident}); then
$\pi|_{G^1}=\omega$ (\cref{p3:gf:sutou}(iii)). Flensted-Jensen's $\omega_\lambda$ is the discrete series of $G^1=G_1^\sim/Z_1$ corresponding to
$\lambda\in\Lambda'(G^1)$ in Harish-Chandra's parametrisation \cite[p.~299, (7.12); pp.~299--300]{FlenstedJensen1980}, composed with the covering; the
properties he uses for it he takes from Hecht--Schmid \cite[Thm.~7.9 and its proof, p.~300]{FlenstedJensen1980}, whose classes are fixed by the character
formula of Atiyah--Schmid's theorem; so his $\omega_\lambda$ is $\omega$ (\cref{p3:gf:dsparam:dict}(1),(4)), and his $\lambda\in\mathfrak t_1^*$ is the restriction to
$\mathfrak t_1=i\cdot\operatorname{Lie}(T^1)$ of the complex-linear form $\lambda^1$. Two consequences printed by him agree with (B3), (B4) of
\cref{p3:gf:sutou}: $\omega_\lambda$ has infinitesimal character $\chi_\lambda(u)=u_0(\lambda+\rho_1)$ \cite[p.~299]{FlenstedJensen1980}, and its lowest
$K_1^\sim$-type is $\tau_{\mu_\lambda}$, $\mu_\lambda=\lambda^1+\rho^1_n-\rho^1_c$, with multiplicity one \cite[Thm.~7.9(ii), p.~300]{FlenstedJensen1980}
(from Hecht--Schmid). His identification of the representation generated by his function with $\omega_\lambda$ (Thm.~7.10) is his statement and is not re-derived here.

\emph{Step 2: the two cited items.} (FJ-a) \cite[Thm.~7.10, p.~300, and its proof, pp.~300--301]{FlenstedJensen1980}: for $\lambda\in\Lambda'_f$, $\tau^\sim$ occurs with
multiplicity one in $\omega_\lambda$, and $\psi_\lambda=\psi^0_\lambda$, where $\dim(\tau^\sim)\,\psi^0_\lambda(x)=\operatorname{Tr}(P_\tau\,\omega_\lambda(x)P_\tau)$ and
$P_\tau$ is the orthogonal projection onto the $\tau^\sim$-isotypic component (also \cite[(7.11), p.~299]{FlenstedJensen1980}). In our notation, with $V$ the space of
the lowest $K$-type in $\omega$ and $y_1=v,y_2,\dots,y_d$ an orthonormal basis of $V$,
\begin{equation}\label{p3:gf:fjv:trace}
\psi_\lambda(x)=d^{-1}\sum_{j=1}^d\langle y_j,\omega(x)y_j\rangle\qquad(x\in G^1).
\end{equation}
(FJ-b) \cite[Prop.~7.4, (7.5), p.~295]{FlenstedJensen1980}: for $\lambda\in\Lambda'$, $b\in B$ and $k_1,k_2\in K_1^\sim$,
$\psi_\lambda(k_1b^2k_2)=\int_{K_1}\operatorname{Tr}\bigl(\tau^\sim(k^{-1}k_2k_1k)P\bigr)\prod_{i=1}^{n-1}\|\pi_i(b^{-1}k)\xi_i\|^{-2(\lambda_i+\rho_i)}\,dk$, where $P$ is the
orthogonal projection onto the dominant weight space of $\tau^\sim$, $G_1=K_1BN_1$ is an Iwasawa decomposition and $B=\exp\mathfrak b$, $\mathfrak b\subset\mathfrak p_1$
maximal abelian. We use one more classical fact, the decomposition $G^1=K^1BK^1$ \cite[Thm.~5.20, p.~126]{Knapp1986}, valid because $G^1$ is a linear connected
semisimple group in the sense of \cite[p.~3]{Knapp1986} (linear connected reductive with finite centre $\mu_nI_n$), the standing hypothesis of
\cite[Ch.~V, \S4]{Knapp1986}: it is a closed group of matrices stable under $g\mapsto g^{\mathsf H}$, and it is connected, since every
$g\in G^1$ is $kz$ with $k\in K^1$ and $z=\exp Y$, $Y\in\mathfrak p_1$ (the polar decomposition before \cref{p3:gf:decay}; $\det z>0$ and $|\det z|=1$ force
$\tr Y=0$ and $\det k=1$), and $K^1\cong\mathrm S(\U(p)\times\U(q))$ is connected.

\emph{Step 3: evaluation at polar points of $G^1$.} Let $k\in K^1$ and $z\in G^1$ positive definite. Its positive square root $z^{1/2}$ lies in $G^1$
(it is $\exp(Y/2)$ with $z=\exp Y$, $Y\in\mathfrak p_1$), so $z^{1/2}=\kappa_1b\kappa_2$ with $\kappa_i\in K^1$, $b\in B$, by the $K^1BK^1$ decomposition. Since $b=\exp H$ with
$H\in\mathfrak p_1$ is Hermitian, $z=(z^{1/2})^{\mathsf H}z^{1/2}=\kappa b^2\kappa^{-1}$ with $\kappa=\kappa_2^{-1}$, and $kz=(k\kappa)b^2\kappa^{-1}$. We use (FJ-b) with
$k_1,k_2$ lifts of $k\kappa,\kappa^{-1}$ (the integrand depends only on their images, since $Z_1$ acts trivially). The dominant weight space of $\tau^\sim$ is the line of $v$
(\cref{p3:gf:sutou}(iv)), so $\operatorname{Tr}(\tau^\sim(y)P)=\langle v,\tau_\Lambda(y)v\rangle=m_\Lambda(y)$ (\cref{p3:gf:fjv:hw}). $b$ is Hermitian, so
$\|\pi_i(b^{-1}u)\xi_i\|^2=\Delta_{\{a_1..a_i\}}(u^{\mathsf H}b^{-2}u)$. Substituting $u=\kappa^{-1}w$ (invariance of the Haar measure) and using $\kappa b^{-2}\kappa^{-1}=z^{-1}$,
\[
\psi_\lambda(kz)=\int_{K^1}m_\Lambda(w^{-1}kw)\prod_{i=1}^{n-1}\Delta_{\{a_1..a_i\}}(w^{\mathsf H}z^{-1}w)^{-(\mu_{a_i}-\mu_{a_{i+1}})}dw
=\int_{K^1}\frac{m_\Lambda(w^{-1}kw)}{m_{-\mu}(w^{\mathsf H}zw)}\,dw ,
\]
by \cref{p3:gf:fjv:order}(d) ($\mu$ strictly decreasing, $\det(w^{\mathsf H}z^{-1}w)=1$) and $m_\mu(X)=m_{-\mu}(X^{-1})$ (\cref{p3:gf:minorfacts}(c)) with
$(w^{\mathsf H}z^{-1}w)^{-1}=w^{\mathsf H}zw$.

\emph{Step 4: from the trace to the highest weight vector.} Let $c^1(h)=\langle v,\omega(h)v\rangle$ ($h\in G^1$). For $y\in K^1$, \eqref{p3:gf:fjv:trace} gives
$\psi_\lambda(hy)=d^{-1}\sum_{i,j}\langle y_j,\omega(h)y_i\rangle\langle y_i,\tau_\Lambda(y)y_j\rangle$, and \eqref{p3:gf:fjv:schur} on $K^1$ (with $x'=x=v$) gives
$\int_{K^1}\langle y_i,\tau_\Lambda(y)y_j\rangle\overline{m_\Lambda(y)}\,dy=d^{-1}\delta_{i1}\delta_{j1}$. Hence
\begin{equation}\label{p3:gf:fjv:hwfromtrace}
c^1(h)=d^2\int_{K^1}\psi_\lambda(hy)\,\overline{m_\Lambda(y)}\,dy .
\end{equation}
Take $h=kz$ as in Step 3. Then $hy=(ky)(y^{-1}zy)$ with $y^{-1}zy$ positive definite, and Step 3 followed by the substitution $w=y^{-1}u$ gives
$\psi_\lambda(hy)=\int_{K^1}m_\Lambda(u^{-1}yku)/m_{-\mu}(u^{\mathsf H}zu)\,du$. Insert this into \eqref{p3:gf:fjv:hwfromtrace} and exchange the integrals
(continuous integrands on compact groups). Since $m_\Lambda(u^{-1}yku)=\langle\tau_\Lambda(u)v,\tau_\Lambda(y)\tau_\Lambda(ku)v\rangle$, \eqref{p3:gf:fjv:schur}
gives $\int_{K^1}m_\Lambda(u^{-1}yku)\overline{m_\Lambda(y)}\,dy=d^{-1}\langle\tau_\Lambda(u)v,v\rangle\langle v,\tau_\Lambda(ku)v\rangle=d^{-1}\overline{m_\Lambda(u)}\,m_\Lambda(ku)$.
So $c^1(kz)=d\int_{K^1}m_\Lambda(ku)\overline{m_\Lambda(u)}/m_{-\mu}(u^{\mathsf H}zu)\,du$.

\emph{Step 5: $\U(p,q)$.} Let $k\in K$, $z\in G$ positive definite. Then $\det z>0$ and $|\det z|=1$, so $z\in G^1$; write $k=\zeta k_1$ with $\zeta\in Z$, $k_1\in K^1$.
By \cref{p3:gf:sutou}(vi), $c(kz)=\zeta^sc^1(k_1z)$. The integrand $F(u)=m_\Lambda(ku)\overline{m_\Lambda(u)}/m_{-\mu}(u^{\mathsf H}zu)$ satisfies $F(\zeta'u)=F(u)$
for $\zeta'\in Z$ (\cref{p3:gf:fjv:order}(c): the factors $\zeta'^s\overline{\zeta'^s}$ cancel, and $u^{\mathsf H}zu$ is unchanged); as $K=ZK^1$ and the image of the product of
the Haar probability measures of $Z$ and $K^1$ under multiplication is the Haar probability measure of $K$ (it is left invariant, $Z$ being central, and has mass one),
$\int_KF=\int_{K^1}F$. On $K^1$, $m_\Lambda(ku)=\zeta^sm_\Lambda(k_1u)$ (\cref{p3:gf:fjv:order}(a),(c)). Step 4 gives the claim, with $d=N_\Lambda^{-1}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Integrals of densities]\label{p3:gf:fjv:density}
Let $F\colon K_{\C}\to\C$ be continuous with $F(yb)=|b^{-2\rho_c}|^2F(y)$ for $y\in K_{\C}$, $b\in B_K$. Then $\int_KF(xk)\,dk=\int_KF(k)\,dk$ for every $x\in K_{\C}$.
\end{lemma}

\begin{proof}
\emph{The Iwasawa decomposition of $K_{\C}$.} Gram--Schmidt orthonormalisation of the columns of $y\in K_{\C}$, in the order $\prec$ within each block, gives
$y=\kappa(y)\,e^{H(y)}\,n(y)$ with $\kappa(y)\in K$, $H(y)$ real diagonal and $n(y)$ unipotent in $B_K$, uniquely and continuously in $y$. Then
$F(y)=e^{-\langle4\rho_c,H(y)\rangle}F(\kappa(y))$, where $\langle\nu,H\rangle=\sum_a\nu_aH_{aa}$.

\emph{Reduction to determinant one ($p,q\ge1$).} Scalars lie in $B_K$ and $\sum_a(2\rho_c)_a=0$, so $F(\zeta y)=F(y)$ for $\zeta\in\C^\times$. Writing $x=\zeta x_1$ with
$\det x_1=1$, and integrating over $K=ZK^1$ as in Step~5 above, we have to show $\int_{K^1}F(x_1k)dk=\int_{K^1}F(k)dk$ for $x_1\in K_{1\C}=K_{\C}\cap\SL_n(\C)$; for
$y\in K_{1\C}$ the decomposition above has $\kappa(y)\in K^1$ and $\det e^{H(y)}=1$.

\emph{The cited formula.} In Flensted-Jensen's group case with $G_1=\mathrm{SU}(p,q)$ (the dictionary above; his triple $(K^0,G^0,H^0)=(K_{1\C},G_{1\C},U)$, $L=K_1$,
\cite[(7.1), p.~292; p.~294]{FlenstedJensen1980}), $K^0=LTN_{\mathfrak t}$ is the decomposition above restricted to $K_{1\C}$: $T=\exp\mathfrak t$ with $\mathfrak t$ the
real diagonal matrices of trace zero (identified with $\mathfrak t_1$ by \cite[(7.3), p.~293]{FlenstedJensen1980}), the restricted roots of $K_{1\C}/K_1$ are the compact
roots, each of multiplicity $2$, $N_{\mathfrak t}$ is the unipotent group of the positive ones, which for our chamber are the upper triangular block diagonal unipotent
matrices, and $\rho_{\mathfrak t}=2\rho_c$ \cite[p.~294]{FlenstedJensen1980}. His formula \cite[(3.11), p.~268]{FlenstedJensen1980} reads
$\int_Lf(k(y^{-1}l))\,dl=\int_Lf(l)\,e^{\langle-2\rho_{\mathfrak t},H(yl)\rangle}dl$ for $f\in C(L)$, $y\in K^0$, where $k(\cdot)$, $H(\cdot)$ are the components of the
decomposition and $dl$ has mass one. Apply it with $y=x_1$ and $f(l)=F(\kappa(x_1l))$. Since $x_1^{-1}l=\kappa(x_1^{-1}l)e^{H}n$ gives $x_1\kappa(x_1^{-1}l)=l(e^Hn)^{-1}$,
we have $\kappa(x_1\kappa(x_1^{-1}l))=l$, so the left side is $\int F(l)\,dl$; the right side is
$\int F(\kappa(x_1l))e^{-\langle4\rho_c,H(x_1l)\rangle}dl=\int F(x_1l)\,dl$.

\emph{The case $pq=0$.} For $n=1$, $\rho_c=0$ and $B_K=K_{\C}$, so $F$ is constant. For $n\ge2$ the map $A\mapsto\diag(A,(\det A)^{-1})$ is an isomorphism of
$\GL_n(\C)$ onto the group $K_{1\C}$ of the group case $G_1=\mathrm{SU}(n,1)$, mapping $\U(n)$ onto $K_1$, the positive diagonal matrices onto $T$ and the upper
triangular unipotent matrices onto $N_{\mathfrak t}$, and $\rho_{\mathfrak t}=2\rho_c$; the cited formula applies in the same way.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Splittings]\label{p3:gf:fjv:split}
Let $\lambda$ be a Harish-Chandra parameter for $\varepsilon$, $g\in G$, $p,q\in K_{\C}$ and $z$ accretive with $g=pzq^{\mathsf H}$. Then
\[
N_\Lambda^{-1}\int_Km_\Lambda(pk)\,\overline{m_\Lambda(qk)}\,\big/\,m_{-\mu}(k^{\mathsf H}zk)\,dk=c(g).
\]
\end{lemma}

\begin{proof}
For $(p,r)\in K_{\C}\times K_{\C}$ in the open set $\Omega_g=\{(p,r):rg^{-1}p\text{ accretive}\}$ put
\[
I(p,r)=\int_K\Phi_{p,r}(k)\,dk,\qquad \Phi_{p,r}(y)=\frac{m_\Lambda(py)\,m_\Lambda(y^{\mathsf H}r)}{m_\mu(y^{\mathsf H}\,rg^{-1}p\,y)}\quad(y\in K_{\C}).
\]
If $W$ is accretive and $y$ invertible, $y^{\mathsf H}Wy$ is accretive, so its principal minors do not vanish (before \cref{p3:gf:fj}); hence $\Phi_{p,r}(y)$ is continuous in
$(p,r,y)$ and holomorphic in $(p,r)$, and $I$ is holomorphic on $\Omega_g$ (continuous, and holomorphic in each coordinate by Fubini and Morera's theorem).
The inverse of an accretive matrix $z$ is accretive ($z^{-1}+z^{-\mathsf H}=z^{-1}(z+z^{\mathsf H})z^{-\mathsf H}$).

\emph{Link with the claim.} With $r=q^{\mathsf H}$ we have $rg^{-1}p=z^{-1}$, so $(p,r)\in\Omega_g$, and for $k\in K$:
$m_\Lambda(k^{\mathsf H}q^{\mathsf H})=\overline{m_\Lambda(qk)}$ and $m_\mu(k^{\mathsf H}z^{-1}k)=m_{-\mu}(k^{\mathsf H}zk)$ (\cref{p3:gf:fjv:order}(c), \cref{p3:gf:minorfacts}(c)). So
the left side of the claim is $N_\Lambda^{-1}I(p,q^{\mathsf H})$.

\emph{Invariance.} For $x\in K_{\C}$ and $(p,r)\in\Omega_g$: $(px,x^{\mathsf H}r)\in\Omega_g$ and $I(px,x^{\mathsf H}r)=I(p,r)$. Indeed
$x^{\mathsf H}rg^{-1}px$ is accretive, and $\Phi_{px,x^{\mathsf H}r}(k)=\Phi_{p,r}(xk)$. By \cref{p3:gf:fjv:order}(a),(b) ($\Lambda$ is $K$-dominant, $\mu$ is strictly decreasing
along $\prec$, hence $K$-dominant), for $b\in B_K$,
\[
\Phi_{p,r}(yb)=\frac{m_\Lambda(py)b^\Lambda\cdot\overline{b^\Lambda}m_\Lambda(y^{\mathsf H}r)}{\overline{b^\mu}\,m_\mu(y^{\mathsf H}rg^{-1}py)\,b^\mu}=|b^{\Lambda-\mu}|^2\Phi_{p,r}(y)=|b^{-2\rho_c}|^2\Phi_{p,r}(y),
\]
and \cref{p3:gf:fjv:density} gives $\int_K\Phi_{p,r}(xk)dk=\int_K\Phi_{p,r}(k)dk$.

\emph{Polarisation.} Let $X\in\mathfrak k_{\C}$ and $D_1,D_2$ the complex differentials of $I$ in $p$ and in $r$ at $(p,r)$. Differentiating $I(pe^{tX},e^{tX^{\mathsf H}}r)=I(p,r)$
at $t=0$ ($t$ real) gives $D_1(pX)+D_2(X^{\mathsf H}r)=0$; with $iX$ in place of $X$ it gives $iD_1(pX)-iD_2(X^{\mathsf H}r)=0$. Hence $D_1(pX)=0$ for all $X$, and
as $X\mapsto pX$ is onto $\mathfrak k_{\C}$, $D_1=0$ on $\Omega_g$. For fixed $r$ the set $\{p\in\mathfrak k_{\C}:rg^{-1}p\text{ accretive}\}$ is convex (accretive matrices
form a convex cone, and $p\mapsto rg^{-1}p$ is linear) and its elements are invertible; so $I(\cdot,r)$ is constant on it.

\emph{Conclusion.} By the invariance with $x=q^{-1}$, $I(p,q^{\mathsf H})=I(pq^{-1},1)$. Let $g=k_0z_0$ be the polar decomposition ($k_0\in K$, $z_0\in G$ positive definite;
before \cref{p3:gf:decay}). Both $pq^{-1}$ and $k_0$ lie in the convex set for $r=1$: $g^{-1}pq^{-1}=q^{-\mathsf H}z^{-1}q^{-1}$ and $g^{-1}k_0=z_0^{-1}$ are accretive. Hence
$I(p,q^{\mathsf H})=I(k_0,1)=\int_Km_\Lambda(k_0k)\overline{m_\Lambda(k)}/m_{-\mu}(k^{\mathsf H}z_0k)\,dk=N_\Lambda\,c(g)$ by \cref{p3:gf:fjv:polar}.
\end{proof}

\begin{proof}[Proof of \cref{p3:gf:fj}]
A doubled parameter $l$ with the large gap gives a Harish-Chandra parameter $\lambda=l/2$ (\cref{p3:subsec:lp-setting}). \ref{p3:gf:fj1}: $c_l(k)=\langle v,\tau_\Lambda(k)v\rangle
=m_\Lambda(k)$ and $N_\Lambda=1/\dim\tau_\Lambda$ by \cref{p3:gf:fjv:hw} ($\Lambda$ is $K$-dominant by \cref{p3:gf:fjv:order}(a)); the leading minors are those of the
order $\prec$ within each block, as the level sets of $\Lambda$ in a block are initial segments for $\prec$. \ref{p3:gf:fj2} is \cref{p3:gf:fjv:split}; the polar and
near-$1$ cases stated after it are its special cases $(p,z,q)=(k,z,1)$ and $(1,g,1)$. No gap condition was used.
\end{proof}

\begin{remark}[Scope and conversion of Flensted-Jensen's formula]\label{p3:gf:fjv:rem}
(1) Flensted-Jensen's formula \cite[(7.4), (7.5), p.~295]{FlenstedJensen1980} is proved for every $\lambda\in\Lambda'$ (regular, with $\lambda+\rho_1-2\rho_c$ dominant
integral for $K_1^\sim$), and his Theorem~7.10 removes the constant of his Theorem~7.5, so no gap is needed; limits of discrete series (his Remark~7.11) are not
covered and not used. (2) His function is the normalised trace over the lowest $K$-type; \eqref{p3:gf:fjv:hwfromtrace} converts it. (3) He treats connected semisimple
groups; $\U(p,q)$ is reached by \cref{p3:gf:sutou}. (4) He gives the formula only on Cartan decompositions $k_1b^2k_2$; the splittings of \ref{p3:gf:fj2} are added by
\cref{p3:gf:fjv:split}, an argument (invariance of an integral of densities on the flag variety of $K_{\C}$, polarisation, convexity) that follows the formalisation's
route. (5) The identification of his $\omega_\lambda$ with the class $\omega(\lambda^1)$ of \cref{p3:gf:sutou} rests on Flensted-Jensen's statement that
$\omega_\lambda$ is the class with Harish-Chandra's parameter $\lambda$ (p.~299, (7.12)), read in the parametrisation of Hecht--Schmid that he uses for it
(\cref{p3:gf:dsparam:dict}(4)); infinitesimal character and lowest $K$-type agree (Step~1 of \cref{p3:gf:fjv:polar}).
The route taken: the formula is cited from Flensted-Jensen, and the trace-to-coefficient conversion, the passage to $\U(p,q)$ and the splitting lemma are
proved here (about five pages). Alternatives not taken: B.~Sun's formula for the bottom layer of cohomologically induced modules (see the source note after \cref{p3:gf:fj}): it would replace the citation of Flensted-Jensen by an
arXiv text and needs the identification of $\pi_\lambda$ with $A_{\mathfrak b}(\lambda)$; whether it would shorten the
trace-to-coefficient conversion or the splitting lemma was not examined, so no saving is claimed; and the formalisation's own route, which \emph{defines} $c_l$
by the integral and identifies it with the matrix coefficient by a rigidity argument (Casimir eigenvalue and lowest $K$-type); it needs that rigidity argument in addition to the
formula (no page estimate is made).
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\enspace Decay of the coefficients generated by the lowest $K$-type]\label{p3:gf:kfin}
Let $\lambda$ have gap $500n^3+A$ for $\varepsilon$ \textup{(}$A\ge0$ an integer\textup{)}, let $\pi=\pi_\lambda$ on the Hilbert space $H$ and
$v=v_\Lambda$ be as in \cref{p3:prop:dsfacts}\textup{(a),(b)}, let $dg$ be the Haar measure of \cref{p3:def:measures}\textup{(a)}, and let
$\|x\|\ge1$ be the operator norm of $x\in G_\varepsilon$. For $X\in\mathfrak g_\varepsilon$ \textup{(}the Lie algebra of $G_\varepsilon$\textup{)} let
$d\pi(X)$ be the derivative $u\mapsto\lim_{t\to0}t^{-1}(\pi(\exp tX)u-u)$ on the vectors for which the limit exists, extended complex-linearly to
$\mathfrak g_{\varepsilon,\C}=M_n(\C)$. Let $\mathcal U\subset H$ be the span of the vectors $d\pi(X_1)\cdots d\pi(X_s)v$ \textup{(}$s\ge0$,
$X_i\in M_n(\C)$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a smooth function $\psi_0$ of compact support on $G_\varepsilon$ with $\pi(\psi_0)v=v$, where $\pi(\psi)=\int_{G_\varepsilon}\psi(h)\pi(h)\,dh$.
 Every $u\in\mathcal U$ is defined \textup{(}all the limits exist\textup{)} and equals $\pi(\psi_u)v$ for a smooth function $\psi_u$ of compact support.
\item For $u,u'\in\mathcal U$ and every integer $0\le c\le500n^3+A$ there is $C<\infty$ with
 \[
 |\langle u',\pi(g)u\rangle|\le C\,(2/\|g\|)^c\qquad(g\in G_\varepsilon).
 \]
\item For $u,u'\in\mathcal U$ the coefficient $g\mapsto\langle u',\pi(g)u\rangle$ is integrable on $G_\varepsilon$, and
 $\int_{G_\varepsilon}|\langle u',\pi(x)u\rangle|\,\|x\|^{C}\,dx<\infty$ for every integer $0\le C\le A+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Idea.} The functions $\pi(\psi)v$ with $\psi$ smooth of compact support form a dense invariant subspace; its projection to the lowest $K$-type,
which is finite-dimensional, is everything there, so $v$ itself is such a vector; derivatives fall on $\psi$; and a coefficient of $\pi(\psi')v$ and
$\pi(\psi)v$ is an average of translates of $c_\lambda$, whose decay \cref{p3:gf:decay} is uniform.

Write $C^\infty_c$ for the smooth functions of compact support on $G_\varepsilon$. For $\psi\in C^\infty_c$ and $w\in H$ the integral $\pi(\psi)w$ is the
Bochner integral of a continuous, compactly supported $H$-valued function, and $\langle w',\pi(\psi)w\rangle=\int\psi(h)\langle w',\pi(h)w\rangle\,dh$
(inner products conjugate-linear in the first variable).

\emph{Step 1: $V=\{\pi(\psi)v:\psi\in C^\infty_c\}$ is dense in $H$.} $V$ is a linear subspace, and it is invariant: $\pi(g)\pi(\psi)v=\pi(\psi(g^{-1}\,\cdot\,))v$
by left invariance of $dh$. It is not $0$: by strong continuity there is a neighbourhood $N$ of $1$ with $\|\pi(h)v-v\|\le\frac12$ for $h\in N$; for
$\psi\ge0$ in $C^\infty_c$ supported in $N$ with $\int\psi=1$, $\|\pi(\psi)v-v\|\le\int\psi(h)\|\pi(h)v-v\|\,dh\le\frac12$, so $\pi(\psi)v\ne0$. The
closure of $V$ is a closed invariant subspace $\ne0$, hence equal to $H$, as $\pi$ is irreducible.

\emph{Step 2: the lowest $K$-type.} Let $\tau=\tau_\Lambda$, $d_\tau=\dim\tau$, $\chi_\tau$ its character, and $dk$ the Haar measure of mass one on the
compact group $K_\varepsilon$. By the Peter--Weyl theorem \cite[Thm.~1.12(e), p.~17; proof pp.~20--21; normalisation of $dk$, p.~14]{Knapp1986}, applied to the
unitary representation $\pi|_{K_\varepsilon}$, the operator $E=d_\tau\int_{K_\varepsilon}\overline{\chi_\tau(k)}\,\pi(k)\,dk$ is the orthogonal projection
onto the closure $H_\tau$ of the sum of the irreducible $K_\varepsilon$-invariant subspaces of $H$ equivalent with $\tau$. By \cref{p3:prop:dsfacts}(a) $\tau$
occurs in $\pi$ with multiplicity one; the multiplicity is $\dim H_\tau/d_\tau=\dim\Hom_{K_\varepsilon}(\tau,H)$ \cite[p.~21 and Lemma~1.13, p.~21]{Knapp1986},
so $\dim H_\tau=d_\tau<\infty$ (if the multiplicity is read on $K_\varepsilon$-finite vectors, the same follows: $E$
  maps the dense space of $K_\varepsilon$-finite vectors onto the $\tau$-isotypic $K_\varepsilon$-finite vectors, a space of dimension $d_\tau$, hence closed), and $v\in H_\tau$.

\emph{Step 3: $E(V)\subset V$.} For $\psi\in C^\infty_c$ put $\psi^E(h)=d_\tau\int_{K_\varepsilon}\overline{\chi_\tau(k)}\,\psi(k^{-1}h)\,dk$. The function
$(k,h)\mapsto\psi(k^{-1}h)$ is smooth on $K_\varepsilon\times G_\varepsilon$ and vanishes unless $h\in K_\varepsilon\cdot\operatorname{supp}\psi$, a compact set;
differentiating under the integral sign, $\psi^E\in C^\infty_c$. For $w\in H$, by Fubini's theorem (the integrand is continuous with compact support) and the
substitution $h\mapsto k^{-1}h$,
\[
\langle w,E\pi(\psi)v\rangle=d_\tau\int_{K_\varepsilon}\overline{\chi_\tau(k)}\int_{G_\varepsilon}\psi(h)\langle w,\pi(kh)v\rangle\,dh\,dk
=\int_{G_\varepsilon}\psi^E(h)\langle w,\pi(h)v\rangle\,dh=\langle w,\pi(\psi^E)v\rangle ,
\]
so $E\pi(\psi)v=\pi(\psi^E)v\in V$.

\emph{Step 4: $v\in V$.} $E$ is continuous and maps $H$ onto $H_\tau$, so by Step~1 $E(V)$ is dense in $H_\tau$; a dense subspace of the finite-dimensional
space $H_\tau$ is $H_\tau$. Hence, by Step~3, $v\in E(V)\subset V$: $v=\pi(\psi_0)v$ with $\psi_0\in C^\infty_c$.

\emph{Step 5: derivatives.} Let $\psi\in C^\infty_c$ and $X\in\mathfrak g_\varepsilon$, and put $(X\psi)(h)=\frac{d}{dt}\big|_{t=0}\psi(\exp(-tX)h)$;
then $X\psi\in C^\infty_c$ with $\operatorname{supp}X\psi\subset\operatorname{supp}\psi$. By left invariance,
$\pi(\exp tX)\pi(\psi)v=\int\psi(\exp(-tX)h)\,\pi(h)v\,dh$. The function $(t,h)\mapsto\psi(\exp(-tX)h)$ is smooth and, for $|t|\le1$, vanishes outside
$h\in\exp([-1,1]X)\operatorname{supp}\psi$, a compact set; by the mean value theorem the difference quotients $t^{-1}(\psi(\exp(-tX)h)-\psi(h))$ converge
to $(X\psi)(h)$ uniformly in $h$ as $t\to0$. As $\|\pi(h)v\|=1$, $t^{-1}(\pi(\exp tX)\pi(\psi)v-\pi(\psi)v)\to\pi(X\psi)v$ in norm: $d\pi(X)\pi(\psi)v$
is defined and equals $\pi(X\psi)v$. Extending complex-linearly ($X\psi:=X_1\psi+iX_2\psi$ for $X=X_1+iX_2$), the same holds for $X\in M_n(\C)$. Starting
from $v=\pi(\psi_0)v$ (Step~4) and applying this $s$ times from the right,
\[
d\pi(X_1)\cdots d\pi(X_s)v=\pi(X_1X_2\cdots X_s\psi_0)v,\qquad X_1X_2\cdots X_s\psi_0\in C^\infty_c ,
\]
and by linearity every $u\in\mathcal U$ is $\pi(\psi_u)v$ with $\psi_u\in C^\infty_c$. This proves (a).

(b) By \cref{p3:gf:fj}\ref{p3:gf:fj2} (polar case) $c_\lambda$ satisfies the hypothesis of \cref{p3:gf:decay} with $\gamma=500n^3+A$, exactly as in the
proof of the moment bounds in \cref{p3:prop:dsfacts}(d), so $|c_\lambda(x)|\le(2/\|x\|)^c$ for $x\in G_\varepsilon$ and every integer
$0\le c\le500n^3+A$. Let $u=\pi(\psi)v$ and $u'=\pi(\psi')v$ with $\psi,\psi'\in C^\infty_c$ (by (a)). Since $\pi$ is unitary,
$\langle\pi(h')v,\pi(gh)v\rangle=\langle v,\pi(h'^{-1}gh)v\rangle=c_\lambda(h'^{-1}gh)$, and
\[
\langle u',\pi(g)u\rangle=\int_{G_\varepsilon}\int_{G_\varepsilon}\overline{\psi'(h')}\,\psi(h)\,c_\lambda(h'^{-1}gh)\,dh'\,dh .
\]
The operator norm is submultiplicative, so $\|g\|\le\|h'\|\,\|h'^{-1}gh\|\,\|h^{-1}\|$ and, as $c\ge0$,
$|c_\lambda(h'^{-1}gh)|\le(2/\|h'^{-1}gh\|)^c\le(\|h'\|\,\|h^{-1}\|)^c(2/\|g\|)^c$. Hence (b) holds with
\[
C=\int_{G_\varepsilon}|\psi'(h')|\,\|h'\|^c\,dh'\cdot\int_{G_\varepsilon}|\psi(h)|\,\|h^{-1}\|^c\,dh<\infty ,
\]
both integrands being continuous with compact support.

(c) Let $N=8n^2+1$ and $0\le C\le A+1$. Then $C+N\le A+8n^2+2\le500n^3+A$ (as $n\ge1$), so by (b) with $c=C+N$ there is $C'$ with
$|\langle u',\pi(x)u\rangle|\,\|x\|^C\le C'2^{C+N}\|x\|^{-N}=C'2^C(2/\|x\|)^N$, which is integrable by \cref{p3:gf:covering}(b), as in the proof of the
moment bounds in \cref{p3:prop:dsfacts}(d). The case $C=0$ is the integrability.
\end{proof}

\begin{remark}[Comparison with Miliči\'c's theorem]\label{p3:gf:kfin:rem}
For each fixed parameter, a decay of the same kind, with unspecified constants, is Miliči\'c's theorem \cite[Part~III, \S3, Thm.~1 and its Corollary, p.~84]{Milicic1977}:
for $\kappa>0$, the Harish-Chandra parameter satisfies $|(\lambda|\alpha)|\ge\kappa k(\alpha)$ for every noncompact root $\alpha$, where
$k(\alpha)=\frac14\sum_\beta|(\alpha|\beta)|$, if and only if every $K$-finite coefficient is $O(\Xi^{1+\kappa}(1+\sigma)^q)$ for some $q$; by the Corollary,
deduced there from Trombi--Varadarajan's results, the $K$-finite coefficients are integrable when $|(\lambda|\alpha)|>k(\alpha)$ for every noncompact root.
For $\mathrm{SU}(p,q)$, $k(\alpha)=n-1$, so this is $|\lambda_i-\lambda_j|>n-1$ whenever $\varepsilon_i\ne\varepsilon_j$, much weaker than the large gap.
Miliči\'c's proof uses two results that he takes from unpublished manuscripts of Harish-Chandra and of Casselman (pp.~74--75 and 85 there). The proof of
\cref{p3:gf:kfin} in \TheDocument{} rests only on Flensted-Jensen's formula and the Peter--Weyl theorem for $K_\varepsilon$; it does not invoke Miliči\'c's theorem, and neither do its later applications. \emph{Formal proof.} The formalisation proves (a) and (b) in the same way, as statements about the functions obtained from $c_\lambda$ by right
derivatives: each is a smearing $g\mapsto\int\beta(y^{-1})c_\lambda(gy)\,dy$ of $c_\lambda$ by a smooth function $\beta$ of compact support, $\beta$ being
obtained from a cut-off of $c_\lambda$ by the projection to the line of the highest weight vector of the lowest $K$-type; it builds the derivative kernels of
Part~V from the same smearing.
\end{remark}

\subsection{Minors near the identity}\label{p3:gf:subsec:gauss}

This subsection prepares the proof of \cref{p3:prop:dsanalytic}(d). By \cref{p3:gf:fj}\ref{p3:gf:fj2}, near $1$ the coefficient $c_l$ is a mean over
$K$ of $|m_\Lambda(k)|^2$ divided by a product of principal minors of $k^{\mathsf H}\hat gk$, where $\hat g$ differs from $g$ by
unipotent block-diagonal factors that do not change the formula. We expand one principal minor of $k^{\mathsf H}\hat gk$ to second order,
with a remainder bounded independently of $n$ (\cref{p3:gf:gauss-second,p3:gf:gauss-oneminor}), and multiply over the level sets of
the weight (\cref{p3:gf:gauss-denom}); the result is a Gaussian in $\log g$ times the phase $e^{\tr(\Lambda\log g)}$, up to an error that
is either relatively small or killed by the bound $|m_\Lambda(k)|^2\le e^{-Q_\Lambda(k)/2}$ of \cref{p3:gf:gauss-size}.

\emph{Notation.} We keep the notation of \cref{p3:gf:subsec:tools} and of \cref{p3:gf:fj}: $I=\{1,\dots,n\}$, $J=\diag(\varepsilon)$,
$G=\U(\varepsilon)$, $\mathfrak g=\{X:X^{\mathsf H}J+JX=0\}$, $K=G\cap\U(n)$ with Haar probability $dk$; a matrix is \emph{block diagonal} if
its entries $(a,b)$ with $\varepsilon_a\ne\varepsilon_b$ vanish; $\|\cdot\|$ is the operator norm and $\|\cdot\|_F$ the Frobenius norm;
$[A,B]=AB-BA$. For $S\subset I$, $P_S$ is the diagonal matrix with entries $\one_S(a)$, and $\Delta_S(x)=\det(x_{ab})_{a,b\in S}$
($\Delta_\emptyset=1$). For $w\in\Z^I$ and invertible $x$,
$m_w(x)=\prod_{t\in\Z}\Delta_{\{a:w_a\ge t\}}(x)\,(\det x)^{-[t\le0]}$, and $N_\Lambda=\int_K|m_\Lambda(k)|^2dk$. We write
$\lambda^\rho=\lambda+\rho\in\Z^I$, so that $\Lambda=\lambda^\rho-2\rho_c$, and for $w\in\Z^I$ and $X\in M_n(\C)$ we put
\[
Q_w(X)=\sum_{a,b}|w_a-w_b|\,|X_{ab}|^2\ \ (\ge0),\qquad Q_{-w}=Q_w .
\]
For an orthogonal projection $Q$ (i.e.\ $Q=Q^{\mathsf H}=Q^2$) and matrices $A,B$ put $t_Q(A,B)=\tr\bigl(QA(1-Q)B\bigr)$ and, for
$A_1,A_2,A_3$,
\begin{equation}\label{p3:gf:eq:Phi}
\Phi_Q(A_1,A_2,A_3)=\tr\bigl(Q(A_1+A_2+A_3)\bigr)+\tfrac12\sum_{i=1}^3t_Q(A_i,A_i)+\sum_{1\le i<j\le3}t_Q(A_i,A_j).
\end{equation}

\begin{lemma}[\NumberTag{LIN}\enspace Matrix facts]\label{p3:gf:gauss-elem}
Let $X,Y\in M_n(\C)$.
\begin{enumerate}[label=(\alph*)]
\item $|X_{ab}|\le\|X\|\le\|X\|_F$; $\|XY\|_F\le\|X\|\,\|Y\|_F$ and $\|XY\|_F\le\|X\|_F\|Y\|$; $|\tr(XY)|\le\|X\|_F\|Y\|_F$; $|\tr X^m|\le\|X\|_F^m$
 for $m\ge2$; $\|kXk'\|_F=\|X\|_F$ for unitary $k,k'$. If $Q$ is an orthogonal projection, then $\|QX\|_F,\|XQ\|_F\le\|X\|_F$ and
 $\|X\|_F^2=\|QXQ\|_F^2+\|QX(1-Q)\|_F^2+\|(1-Q)XQ\|_F^2+\|(1-Q)X(1-Q)\|_F^2$.
\item $\|e^X-1\|_F\le e^{\|X\|_F}-1$. If $\|X\|_F<1$, the series $\log(1+X)=\sum_{m\ge1}(-1)^{m+1}X^m/m$ converges absolutely,
 $e^{\log(1+X)}=1+X$ and $\det(1+X)=\exp\tr\log(1+X)$.
\item If $\|z-1\|<1$, then $z+z^{\mathsf H}$ is positive definite ($z$ is accretive).
\item Every $Z\in\mathfrak g$ satisfies $Z_{ab}=-\varepsilon_a\varepsilon_b\overline{Z_{ba}}$ for all $a,b$; in particular $|Z_{ab}|=|Z_{ba}|$.
 If $g\in G$, $\|g-1\|_F\le\delta\le\frac14$ and $Z=\log g$, then $e^Z=g$, $Z\in\mathfrak g$ and $\|Z\|_F\le2\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $|X_{ab}|=|\langle e_a,Xe_b\rangle|\le\|X\|$, and $\|X\|\le\|X\|_F$ by Cauchy--Schwarz. $\|XY\|_F\le\|X\|\|Y\|_F$ column by column, and the
other inequality follows by taking adjoints. $\tr(XY)$ is the Frobenius inner product of $X^{\mathsf H}$ and $Y$, whence the trace inequality,
and $|\tr X^m|\le\|X\|_F\|X^{m-1}\|_F\le\|X\|_F^m$. Unitary invariance is clear from $\|X\|_F^2=\tr X^{\mathsf H}X$. For $Q$: $\|Q\|\le1$, and
the four blocks are orthogonal for the Frobenius inner product.
(b) The first bound follows from the series and $\|X^m\|_F\le\|X\|_F^m$. For $|x|<1$ the identity $\exp(\log(1+x))=1+x$ of convergent
power series is an identity of absolutely convergent double series (the double series of absolute values sums to
$\exp(-\log(1-|x|))<\infty$); substituting $X$ (the Frobenius norm is submultiplicative) and rearranging gives $e^{\log(1+X)}=1+X$.
Finally $\det e^Y=e^{\tr Y}$ (triangularise $Y=UTU^{-1}$; $e^T$ is triangular with diagonal $e^{T_{aa}}$).
(c) For a unit vector $x$, $\Re\langle x,zx\rangle\ge1-\|z-1\|>0$.
(d) Put $X=g-1$. Then $\|Z\|_F\le\sum_m\delta^m/m\le\delta/(1-\delta)\le2\delta$ and $e^Z=g$ by (b). From $g^{\mathsf H}Jg=J$ and $J^2=1$ we get
$g^{-1}=Jg^{\mathsf H}J$, so $g^{-1}=1+JX^{\mathsf H}J$ and, as $J$ is a unitary involution,
$\log(g^{-1})=\sum_m(-1)^{m+1}J(X^m)^{\mathsf H}J/m=JZ^{\mathsf H}J$. On the other hand $g^{-1}=1+\sum_{j\ge1}(-X)^j$, and for $|x|<\frac12$ the
identity $\log\bigl(1+\sum_{j\ge1}(-x)^j\bigr)=-\log(1+x)$ holds with an absolutely convergent double series (the series of absolute values
is $-\log\bigl(1-|x|/(1-|x|)\bigr)$); substituting $X$ ($\|X\|_F\le\frac14$) gives $\log(g^{-1})=-Z$. Hence $JZ^{\mathsf H}J=-Z$, i.e.\
$Z^{\mathsf H}J+JZ=0$. Finally, for any $Z\in\mathfrak g$ the entry $(a,b)$ of $Z^{\mathsf H}J+JZ=0$ reads $\overline{Z_{ba}}\varepsilon_b+\varepsilon_aZ_{ab}=0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Orders]\label{p3:gf:gauss-order}
Let $l$ be a doubled parameter with distinct entries, $l_a\equiv n-1\pmod2$.
\begin{enumerate}[label=(\alph*)]
\item $\lambda^\rho_a<\lambda^\rho_b$ if and only if $l_a<l_b$.
\item If $\varepsilon_a=\varepsilon_b$ and $l_a<l_b$, then $\Lambda_a\le\Lambda_b$.
\item $|(2\rho_c)_a|\le n-1$; hence $|\lambda^\rho_a-\lambda^\rho_b|\le|\Lambda_a-\Lambda_b|+2n$ and $|\tr(\diag(2\rho_c)X)|\le n^2\|X\|_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $l_a\equiv l_b\pmod 2$, all differences $\lambda_a-\lambda_b$ are integers. Let $\lambda_a<\lambda_b$ and let $m$ be the number of $c$ with
$\lambda_a<\lambda_c<\lambda_b$; then $\lambda_b-\lambda_a\ge m+1$.
(a) $(2\rho)_b-(2\rho)_a=2(m+1)$ (the index $b$ has $m+1$ more indices below it and $m+1$ fewer above it than $a$), so
$\lambda^\rho_b-\lambda^\rho_a=\lambda_b-\lambda_a+m+1>0$. As the entries are distinct, this proves (a).
(b) Let $e=\varepsilon_a=\varepsilon_b$. By \eqref{p3:eq:Lambda}, comparing the sums for $a$ and $b$ term by term: an index $c\notin\{a,b\}$
contributes $\frac12e\varepsilon_c\bigl(\operatorname{sgn}(\lambda_a-\lambda_c)-\operatorname{sgn}(\lambda_b-\lambda_c)\bigr)$ to $\Lambda_b-\Lambda_a-(\lambda_b-\lambda_a)$,
which is $-e\varepsilon_c$ if $\lambda_a<\lambda_c<\lambda_b$ and $0$ otherwise, and the terms $c=b$ (in the sum for $a$) and $c=a$ (in the sum
for $b$) contribute $-\frac12$ each. Hence $\Lambda_b-\Lambda_a=\lambda_b-\lambda_a-1-\sum_{\lambda_a<\lambda_c<\lambda_b}e\varepsilon_c\ge
\lambda_b-\lambda_a-1-m\ge0$.
(c) $(2\rho_c)_a$ is a difference of two counts of indices $\ne a$ with total at most $n-1$. Then
$|\lambda^\rho_a-\lambda^\rho_b|\le|\Lambda_a-\Lambda_b|+|(2\rho_c)_a|+|(2\rho_c)_b|$, and $|\tr(\diag(2\rho_c)X)|\le\sum_a(n-1)|X_{aa}|\le n^2\|X\|_F$
by \cref{p3:gf:gauss-elem}(a).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Level sets]\label{p3:gf:gauss-levels}
Let $w\in\Z^I$, $M=\sum_a|w_a|$, $S_t=\{a:w_a\ge t\}$ and $P_t=P_{S_t}$.
\begin{enumerate}[label=(\alph*)]
\item For invertible $x$: $m_w(x)=(\det x)^{-M}\prod_{t=1-M}^{M}\Delta_{S_t}(x)$.
\item $\sum_{t=1-M}^MP_t=\diag(w)+M$.
\item $[P_S,X]_{ab}=(\one_S(a)-\one_S(b))X_{ab}$, and $\sum_{t=1-M}^M\|[P_t,X]\|_F^2=Q_w(X)$ for every $X\in M_n(\C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
All $w_a$ lie in $[-M,M]$. (a) For $t\le-M$ we have $S_t=I$ and $t\le0$, so the factor is $\det x/\det x=1$; for $t>M\,(\ge0)$, $S_t=\emptyset$ and
the factor is $1$; the remaining $t$ contribute $\prod_{t=1-M}^M\Delta_{S_t}(x)$ and $M$ factors $(\det x)^{-1}$ (from $1-M\le t\le0$).
(b) The diagonal entry $a$ is $\#\{t\in(-M,M]:t\le w_a\}=w_a+M$. (c) The first formula is immediate, and $\one_{S_t}(a)\ne\one_{S_t}(b)$ for
exactly $|w_a-w_b|$ values of $t\in(-M,M]$, namely $\min(w_a,w_b)<t\le\max(w_a,w_b)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Unipotent factors]\label{p3:gf:gauss-unip}
Let $l$ have distinct entries and let $w\in\Z^I$ satisfy: $\varepsilon_a=\varepsilon_b$ and $w_a>w_b$ imply $l_a>l_b$. Let $p\in M_n(\C)$ have
diagonal entries $1$, and $p_{ab}=0$ for $a\ne b$ unless $\varepsilon_a=\varepsilon_b$ and $l_a<l_b$. Then $m_w(px)=m_w(x)$ for every
invertible $x$.
\end{lemma}

\begin{proof}
Let $S=S_t$ be a level set of $w$. If $a\in S$ and $c\notin S$, then $w_a>w_c$, so $p_{ac}=0$ (either $\varepsilon_a\ne\varepsilon_c$, or
$\varepsilon_a=\varepsilon_c$ and then $l_a>l_c$). Hence $(px)_{ab}=\sum_{c\in S}p_{ac}x_{cb}$ for $a,b\in S$, and $\Delta_S(px)=\Delta_S(p)\Delta_S(x)$.
Ordering $S$ (or $I$) by increasing $l$, the matrix $(p_{ab})_{a,b\in S}$ (or $p$) is upper triangular with diagonal $1$; so $\Delta_S(p)=1$ and
$\det p=1$. Now apply \cref{p3:gf:gauss-levels}(a) to $px$ and to $x$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Size of $m_w$ on $K$]\label{p3:gf:gauss-size}
Let $k$ be a unitary matrix, $S\subset I$ and $P=P_S$. Then $|\Delta_S(k)|^2\le\exp(-\|[P,k]\|_F^2/2)$. Consequently
$|m_w(k)|^2\le\exp(-Q_w(k)/2)$ for every $w\in\Z^I$.
\end{lemma}

\begin{proof}
Let $S'=I\smallsetminus S$ and write $k_{SS}$, $k_{S'S}$, \dots\ for the blocks. The columns of $k$ with index in $S$ are orthonormal, so
$H:=k_{SS}^{\mathsf H}k_{SS}=1-k_{S'S}^{\mathsf H}k_{S'S}$ has eigenvalues $\mu_1,\dots,\mu_{\#S}\in[0,1]$, and
$|\Delta_S(k)|^2=\det H=\prod\mu_i\le\prod e^{\mu_i-1}=e^{\tr H-\#S}=e^{-\|k_{S'S}\|_F^2}$. The columns, and also the rows, with index in $S$ are
unit vectors, so $\|k_{S'S}\|_F^2=\#S-\|k_{SS}\|_F^2=\|k_{SS'}\|_F^2$; by \cref{p3:gf:gauss-levels}(c), $\|[P,k]\|_F^2=\|k_{SS'}\|_F^2+\|k_{S'S}\|_F^2=
2\|k_{S'S}\|_F^2$. For the consequence, $|\det k|=1$, so by \cref{p3:gf:gauss-levels}(a),(c),
$|m_w(k)|^2=\prod_t|\Delta_{S_t}(k)|^2\le\exp\bigl(-\sum_t\|[P_t,k]\|_F^2/2\bigr)=\exp(-Q_w(k)/2)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace One minor to third order]\label{p3:gf:gauss-third}
Let $Q$ be an orthogonal projection, $0\le\varrho_0\le\frac1{10}$ and $\|A_i\|_F\le\varrho_0$ ($i=1,2,3$). Then
$\det\bigl(1+Q(e^{A_1}e^{A_2}e^{A_3}-1)\bigr)=\exp\bigl(\Phi_Q(A_1,A_2,A_3)+r\bigr)$ with $|r|\le62\varrho_0^3$.
\end{lemma}

\begin{proof}
Put $x=3\varrho_0\le0.3$ and $W=e^{A_1}e^{A_2}e^{A_3}=\sum_{a,b,c\ge0}A_1^aA_2^bA_3^c/(a!\,b!\,c!)$, and let $Y_m$ be the sum of the terms of
degree $a+b+c=m$. Then $Y_0=1$, $Y_1=L:=A_1+A_2+A_3$, $Y_2=S:=\frac12\sum_iA_i^2+\sum_{i<j}A_iA_j$, and, by
\cref{p3:gf:gauss-elem}(a), $\|Y_m\|_F\le\sum_{a+b+c=m}\varrho_0^m/(a!\,b!\,c!)=x^m/m!$. Using $\sum_{m\ge j}x^m/m!\le(x^j/j!)e^x$ and $e^{0.3}\le1.35$:
for $Y=W-1$, $D=Y-L$ and $R=\sum_{m\ge3}Y_m$,
\[
\|Y\|_F\le\min(e^x-1,xe^x)\le\min(0.35,4.05\varrho_0),\ \|D\|_F\le\tfrac{x^2}2e^x\le6.08\varrho_0^2,\ |\tr(QR)|\le\tfrac{x^3}6e^x\le6.08\varrho_0^3;
\]
for the last bound note that each monomial $B=A_{i_1}\cdots A_{i_m}$ ($m\ge3$) has $|\tr(QB)|\le\|QA_{i_1}\|_F\|A_{i_2}\cdots A_{i_m}\|_F\le\varrho_0^m$.
Let $X=QY$; $\|X\|_F\le\|Y\|_F\le0.35$. By \cref{p3:gf:gauss-elem}(b), $\det(1+X)=\exp\tr\log(1+X)$, and
$\tr\log(1+X)=\tr X-\frac12\tr X^2+E_1$ with $|E_1|\le\sum_{m\ge3}\|X\|_F^m/m\le\|X\|_F^3/(3(1-\|X\|_F))\le(4.05\varrho_0)^3/1.95\le34.1\varrho_0^3$.
Next $\tr X=\tr QL+\tr QS+\tr QR$, and $\tr X^2=\tr(QLQL)+E_2$ with $E_2=\tr(QDQY)+\tr(QLQD)$, so
$|E_2|\le6.08\cdot4.05\varrho_0^3+3\cdot6.08\varrho_0^3\le42.9\varrho_0^3$. Finally, by cyclicity of the trace,
$\tr QS-\frac12\tr(QLQL)=\frac12\sum_i\bigl(\tr QA_i^2-\tr QA_iQA_i\bigr)+\sum_{i<j}\bigl(\tr QA_iA_j-\tr QA_iQA_j\bigr)$, which is
$\Phi_Q(A_1,A_2,A_3)-\tr QL$ (as $\tr QA_iA_j-\tr QA_iQA_j=t_Q(A_i,A_j)$). Hence the claim with $r=E_1+\tr QR-E_2/2$, $|r|\le(34.1+6.1+21.5)\varrho_0^3
\le62\varrho_0^3$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace One minor to second order; the remainder]\label{p3:gf:gauss-second}
Let $Q$ be an orthogonal projection, $0\le\delta\le\frac1{20}$, $\zeta\ge0$, and let $A_1,A_2,A_3$ satisfy $\|A_i\|_F\le\delta$ and
$\|[Q,A_i]\|_F\le\zeta$. Then
\[
\det\bigl(1+Q(e^{A_1}e^{A_2}e^{A_3}-1)\bigr)=\exp\bigl(\Phi_Q(A_1,A_2,A_3)+r\bigr),\qquad|r|\le500\,\delta\zeta^2\ (\le10^4\delta\zeta^2).
\]
\end{lemma}

\noindent\emph{Idea of the proof.} The remainder vanishes when the $A_i$ commute with $Q$ and is unchanged when the parts of the $A_i$
that cross $Q$ change sign; so as a holomorphic function of a factor $\tau$ multiplying these crossing parts it is even and zero at
$0$, and Schwarz's lemma turns the third-order bound of \cref{p3:gf:gauss-third} on a disc of radius $\delta/\zeta$ into $O(\delta\zeta^2)$.
No constant depends on $n$.

\begin{proof}
For a matrix $A$ write $A^{\mathrm d}=QAQ+(1-Q)A(1-Q)$ and $A^{\mathrm c}=QA(1-Q)+(1-Q)AQ$, and $A(\tau)=A^{\mathrm d}+\tau A^{\mathrm c}$ for $\tau\in\C$.
By \cref{p3:gf:gauss-elem}(a), $\|A^{\mathrm d}\|_F\le\|A\|_F$ and $\|A^{\mathrm c}\|_F=\|[Q,A]\|_F$ (as $[Q,A]=QA(1-Q)-(1-Q)AQ$ has the same
two blocks up to sign), so $\|A_i(\tau)\|_F\le\delta+|\tau|\zeta$, and $[Q,A(\tau)]=\tau[Q,A]$. Put
\[
F(\tau)=\det\bigl(1+Q(e^{A_1(\tau)}e^{A_2(\tau)}e^{A_3(\tau)}-1)\bigr)\,\exp\bigl(-\Phi_Q(A_1(\tau),A_2(\tau),A_3(\tau))\bigr),
\]
an entire function of $\tau$ (a polynomial in the entries of exponentials of affine functions of $\tau$, times the exponential of a
polynomial). We use three properties.

\emph{(i) $F(0)=1$.} The $A_i(0)=A_i^{\mathrm d}$ commute with $Q$, hence preserve the range $V$ and the kernel of $Q$, and so does
$W_0=\prod_ie^{A_i(0)}$. The matrix $1+Q(W_0-1)$ acts as $W_0$ on $V$ and as $1$ on $\ker Q$, so its determinant is
$\det(W_0|_V)=\prod_i\exp\tr(A_i(0)|_V)=\exp\tr\bigl(Q\sum_iA_i(0)\bigr)$. Moreover $t_Q(A_i(0),\cdot)=0$ since $QA_i(0)(1-Q)=0$. Hence $F(0)=1$.

\emph{(ii) $F$ is even.} Let $U=2Q-1$, a unitary involution commuting with $Q$. Then $UA^{\mathrm d}U=A^{\mathrm d}$ and $UA^{\mathrm c}U=-A^{\mathrm c}$,
so $UA_i(\tau)U=A_i(-\tau)$ and $Ue^{A_i(\tau)}U=e^{A_i(-\tau)}$. Since $UQ=QU=Q$ and $U(1-Q)U=1-Q$, we have
$1+Q(UWU-1)=U\bigl(1+Q(W-1)\bigr)U$, which has the same determinant as $1+Q(W-1)$; $\tr(QUAU)=\tr(UQUA)=\tr(QA)$; and
$t_Q(UAU,UBU)=\tr(QA(1-Q)BU)=\tr(UQA(1-Q)B)=t_Q(A,B)$. Hence $F(-\tau)=F(\tau)$.

\emph{(iii) Bound.} If $\|A_i(\tau)\|_F\le\varrho_0\le\frac1{10}$ for all $i$, then by \cref{p3:gf:gauss-third} $F(\tau)=e^{r(\tau)}$ with
$|r(\tau)|\le62\varrho_0^3\le0.062$; so $|F(\tau)-1|<1$, and $f(\tau):=\operatorname{Log}F(\tau)$ (principal branch) equals $r(\tau)$, because
$|\Im r(\tau)|<\pi$.

Now the three cases. If $\zeta\ge\delta$, (iii) with $\tau=1$, $\varrho_0=\delta$ gives the claim with $|r|\le62\delta^3\le62\delta\zeta^2$. If
$\zeta=0$, the $A_i$ commute with $Q$, $A_i=A_i(0)$, and (i) gives the claim with $r=0$. Let $0<\zeta<\delta$ and $R=\delta/\zeta>1$. For
$|\tau|<R$ we have $\|A_i(\tau)\|_F<2\delta\le\frac1{10}$, so by (iii) $f$ is holomorphic on the disc $|\tau|<R$, with $|f|\le62(2\delta)^3$ there;
by (i), (ii), $f(0)=0$ and $f$ is even. So the Taylor series of $f$ at $0$ is $\sum_{m\ge1}c_m\tau^{2m}$, with radius $\ge R$, and
$h(s)=\sum_{m\ge1}c_ms^m$ is holomorphic on $|s|<R^2$ with $h(\tau^2)=f(\tau)$, $h(0)=0$ and $|h|\le62(2\delta)^3=:C$. By the maximum principle applied
to $h(s)/s$ on the discs $|s|\le R'<R^2$ (Schwarz's lemma), $|h(s)|\le C|s|/R'$ for $|s|\le R'$, hence $|h(s)|\le C|s|/R^2$. At $s=1$:
$|f(1)|\le C/R^2=496\,\delta\zeta^2$. Since $A_i(1)=A_i$, the claim holds with $r=f(1)$. In all cases $|r|\le500\delta\zeta^2$.
\end{proof}

\emph{The reduced exponential.} For $l$ with distinct entries and $Z\in M_n(\C)$ let $u$ (resp.\ $v$) keep the entries $Z_{ab}$ with
$\varepsilon_a=\varepsilon_b$ and $l_a<l_b$ (resp.\ $l_a>l_b$) and have all other entries $0$, and put
\begin{equation}\label{p3:gf:eq:ghat}
\hat g=e^{-u}e^Ze^{-v}.
\end{equation}
So $u$ and $v$ are the strictly triangular parts, for the order of $l$, of the block-diagonal part of $Z$; $Z-u-v$ has the same block-diagonal
part as $\diag(Z_{aa})$; $\tr u=\tr v=0$, so $\det\hat g=e^{\tr Z}$; and $\|u\|_F,\|v\|_F\le\|Z\|_F$, $\|[P_S,u]\|_F,\|[P_S,v]\|_F\le\|[P_S,Z]\|_F$
for every $S$ (entrywise, by \cref{p3:gf:gauss-levels}(c)).

\begin{lemma}[\NumberTag{LIN}\enspace One minor of $k^{\mathsf H}\hat gk$]\label{p3:gf:gauss-oneminor}
Let $l$ have distinct entries, $Z\in\mathfrak g$ with $\|Z\|_F\le\delta\le\frac1{20}$, and $\hat g$ as in \eqref{p3:gf:eq:ghat}. Let $S\subset I$ be such that $l_a<l_b$ whenever $a\in S$, $b\notin S$; put
$P=P_S$. Then for $k\in K$,
\[
\Delta_S(k^{\mathsf H}\hat gk)=\exp\bigl(\tr(PZ)+\tfrac14\|[P,Z]\|_F^2+r\bigr),\qquad |r|\le10^5\,\delta\,\bigl(\|[P,Z]\|_F^2+\|[P,k]\|_F^2\bigr).
\]
\end{lemma}

\begin{proof}
\emph{Reduction.} For any $Y$, the matrix $1+P(Y-1)$ has the rows of $Y$ with index in $S$ and the rows of $1$ elsewhere, so
$\Delta_S(Y)=\det(1+P(Y-1))$. With $Y=k^{\mathsf H}\hat gk$ and $\det(1+AB)=\det(1+BA)$ (used twice),
$\Delta_S(k^{\mathsf H}\hat gk)=\det(1+Pk^{\mathsf H}(\hat g-1)k)=\det(1+(\hat g-1)kPk^{\mathsf H})=\det(1+\mathcal Q(\hat g-1))$, where
$\mathcal Q=kPk^{\mathsf H}$ is an orthogonal projection, block diagonal since $k$ is. Put $A_1=-u$, $A_2=Z$, $A_3=-v$, $x=\|[P,Z]\|_F$,
$\kappa=\|[P,k]\|_F$. Then $\|\mathcal Q-P\|_F=\|kP-Pk\|_F=\kappa$ by unitary invariance, $\|A_i\|_F\le\delta$, $\|[P,A_i]\|_F\le x$, and since
$[\mathcal Q,A]-[P,A]=(\mathcal Q-P)A-A(\mathcal Q-P)$,
$\|[\mathcal Q,A_i]\|_F\le x+2\delta\kappa=:\zeta$. By \cref{p3:gf:gauss-second},
$\Delta_S(k^{\mathsf H}\hat gk)=\exp(\Phi_{\mathcal Q}(A_1,A_2,A_3)+r_0)$ with $|r_0|\le500\delta\zeta^2$.

\emph{First order.} The entries $(a,b)$ of $\mathcal Q$ with $\varepsilon_a\ne\varepsilon_b$ vanish, and those of $Z-u-v$ with $\varepsilon_a=\varepsilon_b$, $a\ne b$
vanish; hence $\tr(\mathcal Q(Z-u-v))=\sum_a\mathcal Q_{aa}Z_{aa}$ and $\tr(\mathcal Q(A_1+A_2+A_3))-\tr(PZ)=\sum_a(\mathcal Q-P)_{aa}Z_{aa}$. Now
$\mathcal Q_{aa}=\sum_{b\in S}|k_{ab}|^2$, so (rows of $k$ are unit vectors) $(\mathcal Q-P)_{aa}$ is $-\sum_{b\notin S}|k_{ab}|^2$ for $a\in S$ and
$\sum_{b\in S}|k_{ab}|^2$ for $a\notin S$; thus $\sum_a|(\mathcal Q-P)_{aa}|=\kappa^2$ by \cref{p3:gf:gauss-levels}(c), and the difference is at most
$\delta\kappa^2$, as $|Z_{aa}|\le\delta$.

\emph{Second order at $P$.} Since $P$ is diagonal and $u,v$ have zero diagonal, $\tr(P(A_1+A_2+A_3))=\tr(PZ)$. As $PA(1-P)$ keeps the
entries $A_{ab}$ with $a\in S$, $b\notin S$, $t_P(A,B)=\sum_{a\in S,\,b\notin S}A_{ab}B_{ba}$. Let
$C=\sum|Z_{ab}|^2$ and $N=\sum|Z_{ab}|^2$, both sums over $a\in S$, $b\notin S$, with $\varepsilon_a=\varepsilon_b$ for $C$ and $\varepsilon_a\ne\varepsilon_b$
for $N$. For such $a,b$ we have $l_a<l_b$, so: $u_{ab}=Z_{ab}$, $v_{ab}=0$, $u_{ba}=0$, $v_{ba}=Z_{ba}$ if $\varepsilon_a=\varepsilon_b$, and
$u,v$ vanish at $(a,b),(b,a)$ if $\varepsilon_a\ne\varepsilon_b$. Also, by \cref{p3:gf:gauss-elem}(d), $Z_{ab}Z_{ba}=-\varepsilon_a\varepsilon_b|Z_{ba}|^2$, which is $-|Z_{ab}|^2$ if $\varepsilon_a=\varepsilon_b$
and $+|Z_{ab}|^2$ otherwise. Hence
\[
t_P(A_1,A_1)=t_P(A_3,A_3)=0,\ t_P(A_2,A_2)=N-C,\ t_P(A_1,A_2)=t_P(A_2,A_3)=C,\ t_P(A_1,A_3)=-C,
\]
and $\Phi_P(A_1,A_2,A_3)-\tr(PZ)=\frac12(N-C)+C=\frac12(C+N)=\frac14x^2$, as $x^2=\sum_{a\in S,b\notin S}(|Z_{ab}|^2+|Z_{ba}|^2)=2(C+N)$.

\emph{Moving $P$ to $\mathcal Q$.} Let $R\in\{P,\mathcal Q\}$ and $A,B\in\{A_1,A_2,A_3\}$. By cyclicity $t_R(A,B)=\tr\bigl(RA(1-R)\cdot(1-R)BR\bigr)$,
and $RA(1-R)=R[R,A]$, $(1-R)BR=-(1-R)[R,B]$, so these blocks have norm $\le\|[R,A]\|_F$, $\le\|[R,B]\|_F$. Moreover
$\mathcal QA(1-\mathcal Q)-PA(1-P)=(\mathcal Q-P)A(1-\mathcal Q)-PA(\mathcal Q-P)$ and $(1-\mathcal Q)B\mathcal Q-(1-P)BP=(P-\mathcal Q)B\mathcal Q+(1-P)B(\mathcal Q-P)$
have norm $\le2\delta\kappa$. Writing the difference of the two traces as
$\tr[(\mathcal QA(1-\mathcal Q)-PA(1-P))(1-\mathcal Q)B\mathcal Q]+\tr[PA(1-P)((1-\mathcal Q)B\mathcal Q-(1-P)BP)]$ we get
$|t_{\mathcal Q}(A,B)-t_P(A,B)|\le2\delta\kappa\zeta+x\cdot2\delta\kappa\le4\delta\kappa\zeta$. The weights in \eqref{p3:gf:eq:Phi} add up to
$\frac32+3$, so the second-order parts of $\Phi_{\mathcal Q}$ and $\Phi_P$ differ by at most $18\delta\kappa\zeta$.

\emph{Conclusion.} The claim holds with $r=[\tr(\mathcal Q(A_1+A_2+A_3))-\tr PZ]+[\text{second-order difference}]+r_0$, and, as $\zeta\le x+\kappa$
($2\delta\le1$) and $2x\kappa\le x^2+\kappa^2$,
$|r|\le\delta\bigl(\kappa^2+18\kappa(x+\kappa)+500(x+\kappa)^2\bigr)\le1028\,\delta(x^2+\kappa^2)\le10^5\delta(x^2+\kappa^2)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace The denominator]\label{p3:gf:gauss-denom}
Let $l$ be a doubled parameter with distinct entries and $l_a\equiv n-1\pmod2$, $Z\in\mathfrak g$ with $\|Z\|_F\le\delta\le\frac1{20}$,
$\hat g$ as in \eqref{p3:gf:eq:ghat}, and $k\in K$.
\begin{enumerate}[label=(\alph*)]
\item If $w\in\Z^I$ satisfies ($w_a>w_b\Rightarrow l_a<l_b$), then $m_w(k^{\mathsf H}\hat gk)=\exp\bigl(\tr(\diag(w)Z)+\frac14Q_w(Z)+r\bigr)$ with
 $|r|\le10^5\delta\,(Q_w(Z)+Q_w(k))$.
\item With $q=\frac14Q_{\lambda^\rho}(Z)$: $m_{-\lambda^\rho}(k^{\mathsf H}\hat gk)=\exp\bigl(q-\tr(\Lambda Z)-r\bigr)$ with
 $|r|\le5\cdot10^5\delta\,(q+Q_\Lambda(k)+n^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M,S_t,P_t$ be as in \cref{p3:gf:gauss-levels}. If $a\in S_t$, $b\notin S_t$, then $w_a>w_b$, so $l_a<l_b$: each $S_t$ satisfies the hypothesis
of \cref{p3:gf:gauss-oneminor}, which gives $\Delta_{S_t}(k^{\mathsf H}\hat gk)=\exp(\tr(P_tZ)+\frac14\|[P_t,Z]\|_F^2+r_t)$. Also
$\det(k^{\mathsf H}\hat gk)=\det\hat g=e^{\tr Z}$. By \cref{p3:gf:gauss-levels}(a)--(c),
$m_w(k^{\mathsf H}\hat gk)=\exp\bigl(-M\tr Z+\tr(\diag(w)Z)+M\tr Z+\frac14Q_w(Z)+\sum_tr_t\bigr)$, and $|\sum_tr_t|\le10^5\delta(Q_w(Z)+Q_w(k))$.
(b) By \cref{p3:gf:gauss-order}(a), $w=-\lambda^\rho$ satisfies the hypothesis of (a), and $Q_{-\lambda^\rho}=Q_{\lambda^\rho}$. Since
$\lambda^\rho=\Lambda+2\rho_c$, (a) gives the claim with $r=\tr(\diag(2\rho_c)Z)-r_0$, $|r_0|\le10^5\delta(4q+Q_{\lambda^\rho}(k))$. By
\cref{p3:gf:gauss-order}(c), $|\tr(\diag(2\rho_c)Z)|\le n^2\delta$ and $Q_{\lambda^\rho}(k)\le Q_\Lambda(k)+2n\sum_{a,b}|k_{ab}|^2=Q_\Lambda(k)+2n^2$. So
$|r|\le n^2\delta+10^5\delta(4q+Q_\Lambda(k)+2n^2)\le5\cdot10^5\delta(q+Q_\Lambda(k)+n^2)$.
\end{proof}

\subsection{Analytic properties of \texorpdfstring{$c_l$}{c\_l}}\label{p3:gf:subsec:dsanalytic}

\begin{proposition}[\AnalysisTag{ANA}\enspace Analytic properties of $c_l$]\label{p3:prop:dsanalytic}
Let $l$ be a doubled parameter for $\varepsilon$ on $I$ with the large gap with excess $A\ge1$ and $|l_i|\le L$ for all $i$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Decay.)} For $g\in\U(\varepsilon)$: $|c_l(g)|\le1$; $|c_l(g)|\le(2/\|g\|)^c$ for every integer $0\le c\le500n^3+A$; and
 $|c_l(g)|^4\le(1+\|y(g)\|_F^2)^{-A}$.
\item \emph{(Near $1$.)} If $\beta\ge n+L+1$ and $\|g-1\|\le(200\beta^5)^{-1}$, then $|c_l(g)|\ge\frac12$.
\item \emph{(Invariance.)} Let $X\subset I$ with $\varepsilon_x=1$ and $\Lambda_x=0$ for $x\in X$, and let $u\in\U(X)$ act on the
 coordinates $X$ and trivially on the others. Then $c_l(ug)=c_l(gu)=c_l(g)$ for $g\in\U(\varepsilon)$.
\item \emph{(Gaussian shape.)} Let $T\ge\max(1,n^2,n^2\log(n+L+1))$ and $\delta T\le10^{-12}$. If $\|g-1\|_F\le\delta$, then, with
 $Z=\log g=\sum_{i\ge1}(-1)^{i+1}(g-1)^i/i$, there is $\varrho\in[0,1]$ with
 \[
 \bigl|c_l(g)\,e^{-\tr(\Lambda Z)}-\varrho\bigr|\le\tfrac{1}{10}\varrho+e^{-100T}.
 \]
\item $c_{-l}=\overline{c_l}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(c) By definition (\cref{p3:def:typeform}), $c_l(g)=\langle v_\Lambda,\pi(g)v_\Lambda\rangle$ with $v_\Lambda$ a unit highest weight vector of the lowest
$K_\varepsilon$-type. The line of
$v_\Lambda$ is stable under the centraliser of $\Lambda$ in $K_\varepsilon$, which acts on it by the character $e^\Lambda$. Since $X$ lies in
the positive block and $\Lambda=0$ on $X$, $\U(X)$ lies in this centraliser and $e^\Lambda$ is trivial on it ($\det^0$); so $v_\Lambda$
is fixed by $\U(X)$.
Then $c_l(ug)=\langle\pi(u)^{-1}v_\Lambda,\pi(g)v_\Lambda\rangle=c_l(g)$ and $c_l(gu)=\langle v_\Lambda,\pi(g)\pi(u)v_\Lambda\rangle=c_l(g)$.
(e) We use one classical fact.
\emph{(DSc) The contragredient of $\pi_\lambda$, realised on the conjugate space $\overline H$ with $\langle\bar a,\bar b\rangle=\langle b,a\rangle$ and
$g\mapsto\overline{\pi_\lambda(g)}$, is unitarily equivalent to $\pi_{-\lambda}$.} \emph{Source.} This is \cref{p3:gf:sutou}(vii). For $\mathrm{SU}(p,q)$ it is \cref{p3:gf:dsparam:facts}(v): the conjugate representation is a discrete
series whose character on the regular elements of the compact Cartan subgroup is the complex conjugate of Atiyah--Schmid's formula for $\lambda$, which is
their formula for $-\lambda$, and \cref{p3:gf:dsparam:ident} identifies it; the passage to $\U(p,q)$ (central character $z^{-\sum\lambda_i}$) is part of
\cref{p3:gf:sutou}. \emph{What is used:} only the identity $c_{-l}=\overline{c_l}$ derived from it.
By (DSc), $\pi_{-\lambda}$ is realised on $\overline H$;
there $\overline{v_\Lambda}$ is a unit highest weight vector of weight $-\Lambda=\Lambda(-l)$ of the lowest $K$-type for the positive system of $-\lambda$,
so $c_{-l}(g)=\langle\overline{v_\Lambda},\overline{\pi(g)v_\Lambda}\rangle=\langle\pi(g)v_\Lambda,v_\Lambda\rangle=\overline{c_l(g)}$.
(a) $|c_l(g)|\le\|v_\Lambda\|\,\|\pi(g)v_\Lambda\|=1$. By \cref{p3:gf:fj}\ref{p3:gf:fj2} (polar case) $c_l$ satisfies the hypothesis of \cref{p3:gf:decay} with
$\gamma=500n^3+A$; that lemma gives $|c_l(g)|\le(2/\|g\|)^c$ for $0\le c\le500n^3+A$, and, with $c=A\le\gamma$, $|c_l(g)|^4\le(1+\|y(g)\|_F^2)^{-A}$.

(b) This is \cref{p3:gf:near1} (it uses only the definition of $c_l$ and \cref{p3:prop:dsfacts}(a), including the infinitesimal character of $\pi_\lambda$
stated there, which enters through the Casimir step of \cref{p3:gf:smooth}(b)).

\smallskip\noindent\emph{Proof of (d).}
\emph{Idea.} By \cref{p3:gf:fj}\ref{p3:gf:fj2} applied to the splitting $g=e^u\hat ge^v$, $c_l(g)$ is the mean over $K$ of $|m_\Lambda(k)|^2$ divided by
$m_{-\lambda^\rho}(k^{\mathsf H}\hat gk)$, and the latter is $\exp(q-\tr(\Lambda Z)-r(k))$ by \cref{p3:gf:gauss-denom}. We take $\varrho=e^{-q}$. Where
$r(k)$ is small the integrand is within $\varrho/10$ of its main term; where it is not, $Q_\Lambda(k)$ or $q$ is large and
$|m_\Lambda(k)|^2e^{-q}$ is tiny. The lower bound $N_\Lambda\ge e^{-5000T}$ absorbs the second error.

If $n=0$ there is nothing to prove ($c_l=1$, $Z=0$, $\varrho=1$); let $n\ge1$. Since $T\ge1$, $\delta\le\delta T\le10^{-12}$. By
\cref{p3:gf:gauss-elem}(d), $Z=\log g\in\mathfrak g$, $e^Z=g$ and $\|Z\|_F\le\delta_1:=2\delta\le\frac1{20}$. Let $u,v,\hat g$ be as in
\eqref{p3:gf:eq:ghat} and $q=\frac14Q_{\lambda^\rho}(Z)\ge0$; put $\varrho=e^{-q}\in(0,1]$.

\emph{Step 1: the mean over $K$.} We have $g=e^u\hat ge^v=p\hat gq_1^{\mathsf H}$ with $p=e^u$ and $q_1=e^{v^{\mathsf H}}$. The matrices $u$ and
$v^{\mathsf H}$ have nonzero entries only at $(a,b)$ with $a\ne b$, $\varepsilon_a=\varepsilon_b$, $l_a<l_b$; this set of positions is closed under
matrix multiplication (if $l_a<l_c<l_b$ then $l_a<l_b$), so $p-1$ and $q_1-1$ are supported there too. Hence $p,q_1$ are block diagonal and
invertible, and satisfy the hypothesis of \cref{p3:gf:gauss-unip}. By \cref{p3:gf:gauss-elem}(a),(b),
$\|\hat g-1\|\le\|\hat g-1\|_F\le(1+\eta)^3-1<1$ with $\eta=e^{\delta_1}-1$ (each of the three factors of $\hat g$ is within $\eta$ of $1$;
expand $X_1X_2X_3-1$ in the $X_i-1$), so $\hat g$ is accretive by \cref{p3:gf:gauss-elem}(c). So
\cref{p3:gf:fj}\ref{p3:gf:fj2} applies to the factorisation $g=p\hat gq_1^{\mathsf H}$ (the hypotheses there: $g\in G$, $p,q_1\in\GL_n(\C)$ block diagonal,
$\hat g$ accretive, $l$ with the large gap). By \cref{p3:gf:gauss-order}(b), $w=\Lambda$ satisfies the hypothesis of \cref{p3:gf:gauss-unip}
($\varepsilon_a=\varepsilon_b$ and $\Lambda_a>\Lambda_b$ force $l_a>l_b$), so $m_\Lambda(pk)=m_\Lambda(k)=m_\Lambda(q_1k)$ for $k\in K$. Therefore
\[
c_l(g)=N_\Lambda^{-1}\int_K\frac{|m_\Lambda(k)|^2}{m_{-\lambda^\rho}(k^{\mathsf H}\hat gk)}\,dk .
\]
By \cref{p3:gf:gauss-denom}(b) (with $\delta_1$ for $\delta$), $m_{-\lambda^\rho}(k^{\mathsf H}\hat gk)=\exp(q-\tr(\Lambda Z)-r(k))$ with
\begin{equation}\label{p3:gf:eq:rk}
|r(k)|\le5\cdot10^5\delta_1\,s(k)=10^6\delta\,s(k),\qquad s(k):=q+Q_\Lambda(k)+n^2 .
\end{equation}
Since $\int_K|m_\Lambda(k)|^2e^{-q}dk=N_\Lambda\varrho$,
\[
c_l(g)\,e^{-\tr(\Lambda Z)}-\varrho=N_\Lambda^{-1}\int_K|m_\Lambda(k)|^2e^{-q}\bigl(e^{r(k)}-1\bigr)\,dk .
\]
(The integrand is the continuous function $k\mapsto|m_\Lambda(k)|^2\bigl(e^{-\tr(\Lambda Z)}/m_{-\lambda^\rho}(k^{\mathsf H}\hat gk)-e^{-q}\bigr)$.)

\emph{Step 2: the pointwise bound.} We claim, for every $k\in K$,
\[
|m_\Lambda(k)|^2e^{-q}\,|e^{r(k)}-1|\le\tfrac1{10}\varrho\,|m_\Lambda(k)|^2+e^{-5100T}.
\]
If $s(k)\le5\cdot10^4T$, then $|r(k)|\le5\cdot10^{10}\delta T\le\frac1{20}$ by \eqref{p3:gf:eq:rk}, so $|e^{r(k)}-1|\le|r(k)|e^{|r(k)|}\le\frac1{10}$, and
the claim follows. If $s(k)>5\cdot10^4T$, then $|r(k)|\le10^{-6}s(k)\le s(k)/4$, so $|e^{r(k)}-1|\le e^{|r(k)|}-1<e^{s(k)/4}$; with
$|m_\Lambda(k)|^2\le e^{-Q_\Lambda(k)/2}$ (\cref{p3:gf:gauss-size}) and $n^2\le T$,
\[
|m_\Lambda(k)|^2e^{-q}|e^{r(k)}-1|\le\exp\bigl(-\tfrac12Q_\Lambda(k)-q+\tfrac14s(k)\bigr)\le\exp\bigl(-\tfrac14s(k)+\tfrac12n^2\bigr)
\le e^{-12500T+T/2}\le e^{-5100T}.
\]

\emph{Step 3: integration.} Integrating the pointwise bound over $K$ (total mass $1$) and using $N_\Lambda\ge e^{-5000T}$
(\cref{p3:gf:Knorm}; its hypotheses are those of (d)),
\[
\bigl|c_l(g)e^{-\tr(\Lambda Z)}-\varrho\bigr|\le N_\Lambda^{-1}\bigl(\tfrac1{10}\varrho N_\Lambda+e^{-5100T}\bigr)\le\tfrac1{10}\varrho+e^{-100T}.
\]
This proves (d), with $\varrho=\exp\bigl(-\tfrac14Q_{\lambda^\rho}(\log g)\bigr)$.
  \end{proof}

\subsection{Positions and stationary positions}\label{p3:subsec:positions}

Let $\varepsilon$ on $I$ and $\eta$ on $I'$ be sign vectors on nonempty sets, $n=\#I$, $n'=\#I'$, and $d\ge0$ with $n=n'+2d+1$.

\begin{definition}[Positions]\label{p3:def:position}
A \emph{position} of $\U(\eta)$ in $\U(\varepsilon)$ is a pair $(v,i_0)$ of linearly independent vectors $v=(v_1,\dots,v_{d+1})$ in
$\C^I$ with $\langle v_a,v_b\rangle_\varepsilon=0$ unless $a=b=d+1$, $\langle v_{d+1},v_{d+1}\rangle_\varepsilon=\pm1$, and a linear map
$i_0\colon\C^{I'}\to\C^I$ with $i_0^\dagger i_0=1$ (an isometry for $\eta,\varepsilon$) whose image is orthogonal to all $v_a$. Put
$A_j=\langle v_1,\dots,v_j\rangle$ ($A_0=0$). The \emph{group of the position} is
\[
R=\{g\in\U(\varepsilon):(g-1)A_j\subset A_{j-1}\text{ for }1\le j\le d+1\}.
\]
For $g\in R$ let $\sigma(g)=\sum_{a=1}^{d}(\text{coefficient of }v_a\text{ in }(g-1)v_{a+1})$, and $g'=i_0^\dagger g\,i_0$.
Given doubled parameters $l$ for $\varepsilon$ and $k$ for $\eta$, and a set $X$ embedded in $I$ and in $I'$ with
$\varepsilon=\eta=+1$ on $X$, the position is \emph{stationary for $(l,k)$ and $X$} if $\Lambda(l)v_a=v_{a+1}$ for $1\le a\le d$,
$i_0^\dagger\Lambda(l)i_0=\Lambda(k)$, and $i_0e'_x=e_x$ for $x\in X$ ($e_x,e'_x$ the standard basis vectors).
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace The group of a position]\label{p3:lem:positiongroup}
Let $(v,i_0)$ be a position, $g\in R$. Then:
\begin{enumerate}[label=(\alph*)]
\item $R$ is a closed subgroup of $\U(\varepsilon)$; $g\mapsto g'$ is a continuous homomorphism $R\to\U(\eta)$, and $(g-1)i_0=i_0(g'-1)$
 modulo $A_d$; $\sigma\colon R\to\C$ is additive; every $y\in\U(\eta)$ is $g'$ for $g=1+i_0(y-1)i_0^\dagger\in R$.
\item $\tr(g-1)=\tr(g'-1)$.
\item If the position is stationary for $(l,k)$, then $\tr\Lambda(l)(g-1)-\tr\Lambda(k)(g'-1)=\sigma(g)-\overline{\sigma(g)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $g\in R$ preserves the flag, so $R$ is a closed subgroup; $g$ preserves $A_d^\perp$. Since $\operatorname{im} i_0\perp A_{d+1}$ and the form is
nondegenerate on $\operatorname{im} i_0$, $A_d^\perp=A_{d+1}\oplus\operatorname{im} i_0$ (dimension $n-d$), and $A_d^\perp/A_d$ is the orthogonal sum of the
line of $v_{d+1}$ and of the image of $\operatorname{im} i_0$. As $g$ is unitary on this quotient and fixes $v_{d+1}$ modulo $A_d$, it preserves the
image of $\operatorname{im} i_0$; so $gi_0=i_0g''+(\text{map into }A_d)$ for a unitary $g''$, and applying $i_0^\dagger$ (which kills $A$) gives
$g''=g'$. Multiplicativity follows. If $(g_1-1)v_{a+1}=\sum_{b\le a}N^{(1)}_{ba}v_b$ and likewise for $g_2$, then
$g_1g_2-1=(g_1-1)+(g_2-1)+(g_1-1)(g_2-1)$ and the last term moves $v_{a+1}$ into $A_{a-1}$, so $\sigma(g_1g_2)=\sigma(g_1)+\sigma(g_2)$.
For $y\in\U(\eta)$, $g=1+i_0(y-1)i_0^\dagger$ is unitary (direct check using $i_0^\dagger i_0=1$), is the identity on $(\operatorname{im} i_0)^\perp\supset A_{d+1}$,
and $g'=y$.

(b), (c) Let $\mu$ be a self-adjoint diagonal matrix and $t\colon\{1,\dots,d\}\to\{1,\dots,d+1\}$ with $\mu v_a=v_{t(a)}$; put
$Y=g-1$, $Y'=g'-1$, $Yv_{b}=\sum_aN_{ab}v_a$ and $Y^\dagger v_b=\sum_aN'_{ab}v_a$ ($Y^\dagger=g^{-1}-1$ also lowers the flag;
$N,N'$ are strictly upper triangular, rows indexed by $a\le d$). We show
\begin{equation}\label{p3:eq:tracesplit}
\tr(\mu Y)=\tr(i_0^\dagger\mu i_0\,Y')+\textstyle\sum_{a\le d}N_{a,t(a)}+\overline{\sum_{a\le d}N'_{a,t(a)}}.
\end{equation}
The columns of $(i_0,v)$ are independent, so there is $Z\colon\C^I\to\C^d$ with $Zi_0=0$ and $Zv_a=e_a$ ($a\le d$). Let $V_d=(v_1,\dots,v_d)$,
$\mu_1=\mu V_dZ$ and $M=\mu-\mu_1-\mu_1^\dagger$. Then $\mu_1=\mu$ on $A_d$ and $\mu_1i_0=0$; (here $Z$ is any extension to $\C^I$ of the map prescribed on $\operatorname{im}i_0$ and $A_d$) $\mu_1^\dagger=Z^\dagger V_d^\dagger\mu$, and
$\mu_1^\dagger i_0=0$, $\mu_1^\dagger A_d=0$ because $\mu A_d\subset A_{d+1}$ (as $\mu v_a=v_{t(a)}$) and $A_{d+1}\perp\operatorname{im}i_0$,
$A_{d+1}\perp A_d$, while $V_d^\dagger$ kills $A_d^\perp$. Hence $M=M^\dagger$, $MA_d=0$, so $\operatorname{im} M\subset A_d^\perp$,
and $Mi_0=\mu i_0$. Write $M=(i_0,v)T$ (columns in $A_d^\perp$); then $TV_d=0$ and the $i_0$-rows of $T$ are $i_0^\dagger M$. Since
$Yi_0\in i_0Y'+A_d$ and $Yv\subset A_d$, $\tr(MY)=\tr(TY(i_0,v))=\tr(i_0^\dagger Mi_0Y')=\tr(i_0^\dagger\mu i_0Y')$. Next
$\tr(\mu_1Y)=\tr(ZY\mu V_d)=\sum_a(ZYv_{t(a)})_a=\sum_aN_{a,t(a)}$, and $\tr(\mu_1^\dagger Y)=\overline{\tr(Y^\dagger\mu_1)}=\overline{\sum_aN'_{a,t(a)}}$.
Adding gives \eqref{p3:eq:tracesplit}. For (b) take $\mu=1$, $t(a)=a$: the diagonal of $N,N'$ vanishes. For (c) take $\mu=\Lambda(l)$, $t(a)=a+1$:
$\sum_aN_{a,a+1}=\sigma(g)$ and $\sum_aN'_{a,a+1}=\sigma(g^{-1})=-\sigma(g)$ by (a).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Stationary positions exist]\label{p3:lem:stationary}
Let $l$ (for $\varepsilon$ on $I$) be $B$-steep for $(X;F)$, $B\ge1$. Let $k$ be a doubled parameter for $\eta$ on $I'=X\sqcup F'$,
$F'=(f'_0,\dots,f'_{\#F'-1})$, with $\eta=+1$ and $\Lambda(k)=0$ on $X$, $\eta_{f'_j}=(-1)^j$, and $\Lambda(k)_{f'_0}<\Lambda(k)_{f'_1}<\cdots$, all in
$[0,B']$ for some $B'\ge0$. Let $\#F=\#F'+2d+1$. Then there is a position $(v,i_0)$ stationary for $(l,k)$ and $X$, with
$\langle v_{d+1},v_{d+1}\rangle_\varepsilon=(-1)^{\#F'}$, such that all entries of $v_a$, of $i_0$ and of $\Lambda(l)^cv_1$ for $0\le c\le2d$ have
modulus at most $D^{\#F}$, $D:=3B+B'$. Moreover, $\langle\Lambda(l)^bv_1,\Lambda(l)^cv_1\rangle_\varepsilon$ is $0$ for $b+c<2d$ and
$(-1)^{\#F'}$ for $b+c=2d$, and $\Lambda(l)^cv_1\perp\operatorname{im} i_0$ for $c\le2d$.
\end{lemma}

\begin{proof}
Write $L_0=\#F$, $L'=\#F'$, $\mu_a=\Lambda(l)_{f_a}$ and $\mu'_j=\Lambda(k)_{f'_j}$. Then $\mu_0>\dots>\mu_{L_0-1}$ lie in $[-3B,-B]$ and
$\mu'_0<\dots<\mu'_{L'-1}$ in $[0,B']$; all are integers, so distinct nodes differ by $\ge1$, and all differences are $\le D$. Let
$p(t)=\prod_a(t-\mu_a)$, $q(t)=\prod_j(t-\mu'_j)$, $q_j=q/(t-\mu'_j)$. For a polynomial $G$ let $[G]\in\C^I$ be the vector with
$[G]_{f_a}=G(\mu_a)\,|p'(\mu_a)q(\mu_a)|^{-1/2}$ and $[G]_x=0$ ($x\in X$). Since $\mu_a<\mu'_j$ for all $a,j$, $\operatorname{sgn}q(\mu_a)=(-1)^{L'}$,
and since the $\mu_a$ decrease, $\operatorname{sgn}p'(\mu_a)=(-1)^a=\varepsilon_{f_a}$. Hence
\begin{equation}\label{p3:eq:residue}
\langle[G_1],[G_2]\rangle_\varepsilon=(-1)^{L'}\sum_a\frac{\overline{G_1}G_2(\mu_a)}{p'(\mu_a)q(\mu_a)}
\end{equation}
for real polynomials. We use the residue identity: for a polynomial $H$, $\sum_aH(\mu_a)/p'(\mu_a)$ is $0$ if $\deg H<L_0-1$, and is
the leading coefficient of $H$ if $\deg H=L_0-1$ (sum of residues of $H/p$).

Put $v_{c+1}=[t^cq]$ ($0\le c\le d$) and $i_0e'_x=e_x$ ($x\in X$), $i_0e'_{f'_j}=s_j[q_j]$ with $s_j=|p(\mu'_j)/q_j(\mu'_j)|^{1/2}$.
By \eqref{p3:eq:residue}, $\langle[t^bq],[t^cq]\rangle=(-1)^{L'}\sum_a\mu_a^{b+c}q(\mu_a)/p'(\mu_a)$; the degree $b+c+L'$ is $<L_0-1=L'+2d$ unless
$b+c=2d$, where the value is $(-1)^{L'}$. This proves the Gram statements for $v$ and for $\Lambda(l)^cv_1=[t^cq]$ (as $\Lambda(l)$ acts on
$[G]$ as multiplication by $t$). Next $\langle[t^cq],[q_j]\rangle=(-1)^{L'}\sum_a\mu_a^cq_j(\mu_a)/p'(\mu_a)=0$, the degree $c+L'-1$ being $<L'+2d$ for
$c\le2d$; so $\Lambda(l)^cv_1\perp\operatorname{im} i_0$ (the $X$-part of $i_0$ is supported on $X$, the $[\,\cdot\,]$ off $X$). For $j\ne j'$,
$q_jq_{j'}/q=q/((t-\mu'_j)(t-\mu'_{j'}))$ is a polynomial of degree $L'-2$, so $\langle[q_j],[q_{j'}]\rangle=0$. For $j=j'$ the rational function
$q_j(t)/((t-\mu'_j)p(t))$ has total residue $0$ (denominator degree exceeds numerator degree by $\ge2$), with residues
$q_j(\mu_a)/((\mu_a-\mu'_j)p'(\mu_a))$ at $\mu_a$ and $q_j(\mu'_j)/p(\mu'_j)$ at $\mu'_j$; hence
$\langle[q_j],[q_j]\rangle=(-1)^{L'+1}q_j(\mu'_j)/p(\mu'_j)$. Here $p(\mu'_j)>0$ and $\operatorname{sgn}q_j(\mu'_j)=(-1)^{L'-1-j}$, so this
number has sign $(-1)^j=\eta_{f'_j}$, and $s_j^2$ is its inverse modulus: $i_0$ is an isometry. The same computation with an extra
factor $t$ gives $\langle[q_j],[tq_{j'}]\rangle=\mu'_j\langle[q_j],[q_j]\rangle\delta_{jj'}$, i.e.\ $i_0^\dagger\Lambda(l)i_0=\Lambda(k)$ on $F'$; on
$X$ both sides vanish, and the mixed terms vanish because $\Lambda(l)=0$ on $X$ and $[\,\cdot\,]$ is supported off $X$. Independence of
$v_1,\dots,v_{d+1}$ is a Vandermonde statement ($d+1\le L_0$ distinct nodes, $q(\mu_a)\ne0$). Finally $\Lambda(l)v_a=[t^aq]=v_{a+1}$.

Bounds: $|p'(\mu_a)|\ge1$ and $|q(\mu_a)|\ge1$, so $|[t^cq]_{f_a}|\le|\mu_a|^c|q(\mu_a)|\le D^{c+L'}\le D^{L_0}$ for $c\le2d$. For $i_0$:
$|q_j(\mu_a)|/|q(\mu_a)|^{1/2}=|q_j(\mu_a)|^{1/2}/|\mu_a-\mu'_j|^{1/2}\le D^{(L'-1)/2}$ and $s_j\le|p(\mu'_j)|^{1/2}\le D^{L_0/2}$, so
$|(i_0)_{f_a,f'_j}|\le D^{L_0}$; the other entries are $0$ or $1$.
\end{proof}

\subsection{The large-period theorem}\label{p3:subsec:lp-main}

\begin{theorem}[\AnalysisTag{ANA}\enspace Large periods by Laplace's method]\label{p3:lem:largeperiod}
Let $l$ (for $\varepsilon$ on $I$, $\#I=n$) be $B$-steep for $(X;F)$ with $B\ge1$, and let $k$ (for $\eta$ on $I'\supset X$, $\#I'=n'$) satisfy:
$\eta=+1$ and $\Lambda(k)=0$ on $X$; $\Lambda(k)\ge0$; and $\Lambda(k)\le3B$ unless $\eta$ is constant. Let $(v,i_0)$ be a position stationary for
$(l,k)$ and $X$, with group $R$. Let $n_\ast=n+n'$, $L\ge|l_i|,|k_j|$, and let $\beta,A$ satisfy
\[
\beta\ge10^{12},\qquad\beta\ge n_\ast+L,\qquad A\ge10^{30}(n_\ast^2\log\beta)^3,
\]
and let $l$ and $k$ have the large gap with excess $A$. Let $S$ be a locally compact group with a right invariant Radon measure
$\nu$ and $j=(j_1,j_2)\colon S\to\U(\varepsilon)\times\U(\eta)$ a continuous homomorphism such that $j_1$ is proper with image $R$ and
$j_2(s)=j_1(s)'$ for all $s$. Put $\sigma(s)=\sigma(j_1(s))$ and
\[
\theta(s)=c_l\bigl(j_1(s)\bigr)\,\overline{c_k\bigl(j_2(s)\bigr)}\,e^{\overline{\sigma(s)}-\sigma(s)}.
\]
Then $\theta\in L^1(\nu)$ and
\[
\nu\{s\in S:\|j_1(s)\|\le\beta+1,\ \|j_2(s)\|\le\beta+1\}\ \le\ \beta^{20n_\ast^2}\,\Bigl|\int_S\theta\,d\nu\Bigr|.
\]
\end{theorem}

The proof occupies the rest of this subsection. Write $g=j_1(s)$, $g'=j_2(s)$, $\Lambda=\Lambda(l)$, $\Lambda'=\Lambda(k)$,
$\phi(s)=\sigma(s)-\overline{\sigma(s)}$, so $\theta(s)=c_l(g)\overline{c_k(g')}e^{-\phi(s)}$, $|\theta(s)|=|c_l(g)||c_k(g')|$, and $T=n_\ast^2\log\beta$ ($\ge1$).

\emph{Step 1 (algebraic properties).} By \cref{p3:lem:positiongroup}: (i) $\phi$ is additive and purely imaginary;
(ii) $\tr(g-1)=\tr(g'-1)$; (iii) $\phi(s)=\tr\Lambda(g-1)-\tr\Lambda'(g'-1)$; (iv) for $u\in\U(X)$ (acting on the coordinates $X$) there is
$s_u\in S$ with $j_1(s_u)=u\oplus1$ on $\C^I$ and $j_2(s_u)=u\oplus1$ on $\C^{I'}$: take $y=u\oplus1\in\U(\eta)$, $g=1+i_0(y-1)i_0^\dagger\in R$, which
equals $u\oplus1$ because $i_0$ is the identity on $X$, and $s_u\in j_1^{-1}(g)$. Moreover $\phi(s_u)=0$ by (iii), since $\Lambda=\Lambda'=0$ on $X$.

\emph{Step 2 (the phase).} If $\|g-1\|<\frac12$ and $\|g'-1\|<\frac12$, then $\tr\Lambda\log g-\tr\Lambda'\log g'=\phi(s)$. Indeed
$(g-1)^i=\sum_{c=0}^i\binom ic(-1)^{i-c}(g^c-1)$ for $i\ge1$, so by (iii) and additivity
$\tr\Lambda(g-1)^i-\tr\Lambda'(g'-1)^i=\sum_c\binom ic(-1)^{i-c}c\,\phi(s)$, which is $\phi(s)$ for $i=1$ and $0$ for $i\ge2$; sum the
logarithmic series.

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace Row bound and localisation]\label{p3:lem:localize}
In the situation of the theorem, for every $s$ (with $y=y(g)$, $y'=y(g')$ computed for $\varepsilon$, $\eta$):
\begin{enumerate}[label=(\alph*)]
\item the rows and the columns of $g-1$ with index in $F$ have $\|\cdot\|_F^2\le6(\|y\|_F^2+\|y'\|_F^2)$;
\item if $\|y\|_F^2+\|y'\|_F^2\le r_0^2$ with $0<r_0\le\frac16$, there is $t\in S$ with $\theta(t)=\theta(s)$, $\|j_1(t)-1\|_F\le4r_0$ and
 $\|j_2(t)-1\|_F\le4r_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $g\in\U(\varepsilon)$ the diagonal entry $i$ of $g\diag(\varepsilon)g^{\mathsf H}=\diag(\varepsilon)$ reads, with $x=g-1$,
$\sum_j|x_{ij}|^2+2\Re x_{ii}=2\sum_j|y_{ij}|^2$. Multiply by $w_i=-\Lambda_i$ and sum: since $w\ge B\cdot\one_F$ and $w\le3B$,
$B\sum_{i\in F}\sum_j|x_{ij}|^2-2\Re\tr(\Lambda x)\le6B\|y\|_F^2$. The same identity for $g'$, multiplied by $\Lambda'_i\ge0$, gives
$2\Re\tr(\Lambda'x')\le2\sum_i\Lambda'_i\sum_j|y'_{ij}|^2\le6B\|y'\|_F^2$ (a row of $y'$ is nonzero only if $\eta$ is not constant, and then
$\Lambda'\le3B$). By (i), (iii), $\Re\tr\Lambda x=\Re\tr\Lambda'x'$; adding gives the row bound. For the columns apply this to $s^{-1}$:
$g^{-1}-1=\diag(\varepsilon)(g-1)^{\mathsf H}\diag(\varepsilon)$ and $\|y(g^{-1})\|_F=\|y(g)\|_F$.

(b) Let $a$ be the $X\times X$ block of $g$. The $X\times X$ block of $g^{\mathsf H}\diag(\varepsilon)g=\diag(\varepsilon)$ gives
$a^{\mathsf H}a-1=-\sum_{i\in F}\varepsilon_i\overline{g_{i\cdot}}^{\mathsf T}g_{i\cdot}$ (restricted to $X$), so $\|a^{\mathsf H}a-1\|_F\le6r_0^2\le r_0<1$ by (a); $a$
is invertible. Write $a=k_1z_1$ with $k_1$ unitary and $z_1\ge0$; then $\|z_1-1\|_F\le\|z_1^2-1\|_F\le r_0$ (eigenvalue-wise
$|\lambda-1|\le|\lambda^2-1|$ for $\lambda\ge0$). Let $t=s_us$ with $u=k_1^{-1}$ (Step~1(iv)). Then $\theta(t)=\theta(s)$ by
\cref{p3:prop:dsanalytic}(c) for $l$ and for $k$ and $\phi(s_u)=0$; the noncompact parts of $j_1(t)=(u\oplus1)g$ and $j_2(t)$ have the same
Frobenius norms as those of $g,g'$ (left multiplication by a block-diagonal unitary); and the $X\times X$ block of $j_1(t)-1$ is $z_1-1$.
By (a) at $t$, $\|j_1(t)-1\|_F^2\le6r_0^2+6r_0^2+r_0^2=13r_0^2$. Summing the row identity over $i$ gives $\|x\|_F^2=2\|y\|_F^2-2\Re\tr x$,
for $g$ and for $g'$; with (ii), $\|j_2(t)-1\|_F^2=\|j_1(t)-1\|_F^2-2\|y\|_F^2+2\|y'\|_F^2\le15r_0^2$.
\end{proof}

\emph{Step 3 (pointwise bounds).} Let $G(s)=\bigl(2/\max(\|g\|,\|g'\|)\bigr)^{9n_\ast^2}$ and $E=\beta^{-50n_\ast^2}=e^{-50T}$. We claim
\begin{equation}\label{p3:eq:cone}
|\theta(s)|\le G(s),\qquad |\theta(s)|\le2\Re\theta(s)+6E\,G(s)\qquad(s\in S).
\end{equation}
Since $A\ge10^{30}T^3\ge18n_\ast^2$, \cref{p3:prop:dsanalytic}(a) applied to the factor with the larger norm (the other factor is
$\le1$) gives $|\theta|\le G$ and $|\theta|\le G^2$. Next we show $|\theta|\le2\Re\theta+12e^{-100T}$. Put $r_0=10^{-13}/T$.
\emph{Far case} $\|y\|_F^2+\|y'\|_F^2\ge r_0^2$: by (a), $|\theta|^4\le(1+\|y\|_F^2)^{-A}(1+\|y'\|_F^2)^{-A}\le(1+r_0^2)^{-A}\le e^{-Ar_0^2/2}\le
e^{-400T}$, because $\log(1+r_0^2)\ge r_0^2/2$ and $Ar_0^2/2\ge\frac12\cdot10^{30}T^3\cdot10^{-26}T^{-2}\ge400T$; so $|\theta|\le e^{-100T}$ and the claim holds since
$2\Re\theta\ge-2|\theta|$. \emph{Near case}: by \cref{p3:lem:localize}(b) we may assume $\|g-1\|_F,\|g'-1\|_F\le\delta:=4r_0$, and
$\delta T\le10^{-12}$. The hypotheses on $T$ in \cref{p3:prop:dsanalytic}(d) hold ($n_\ast\ge n+1$, $\beta\ge n+L+1$). So
$c_l(g)=e^{\tr\Lambda Z}(\varrho_1+e_1)$, $c_k(g')=e^{\tr\Lambda'Z'}(\varrho_2+e_2)$ with $|e_i|\le\varrho_i/10+\eta_0$, $\eta_0=e^{-100T}$. As
$\tr\Lambda'Z'\in i\R$, $\overline{e^{\tr\Lambda'Z'}}=e^{-\tr\Lambda'Z'}$, and by Step~2 the phases cancel against $e^{-\phi(s)}$:
$\theta=(\varrho_1+e_1)\overline{(\varrho_2+e_2)}$. With $p_0=\varrho_1\varrho_2$, $|\theta-p_0|\le0.21p_0+4\eta_0$, whence
$|\theta|\le1.21p_0+4\eta_0\le2(0.79p_0-4\eta_0)+12\eta_0\le2\Re\theta+12\eta_0$. Finally, if $|z|\le2\Re z+12E^2$ and $|z|\le G^2$, then
$|z|\le2\Re z+6EG$: clear if $2E\le G$; if $G<2E$ then $2\Re z+6EG\ge-2G^2+3G^2\ge|z|$. This proves \eqref{p3:eq:cone}.

\begin{lemma}[\AnalysisTag{ANA}\enspace Packing]\label{p3:lem:covering}
Let $\zeta$ be signs on a set of size $N_0$, $S$ a locally compact group with a right invariant Radon measure $\nu$, and $J\colon S\to\U(\zeta)$ a
continuous homomorphism.
\begin{enumerate}[label=(\alph*)]
\item If $D,R\ge1$ and $K\ge3DR^2$, then $\nu\{\|J(s)\|\le R\}\le K^{2N_0^2}\,\nu\{\|J(s)-1\|\le D^{-1}\}$.
\item If $c>8N_0^2$ is an integer, then $\int_S(2/\|J(s)\|)^c\,d\nu\le16^c\,\nu\{\|J(s)-1\|\le1\}$; if $J$ is proper, the right side is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
This is \cref{p3:gf:covering} for the group $\U(\zeta)$ (of rank $N_0$ in place of $n$), with $j=J$ and $y=1$. If $J$ is proper, $\{s:\|J(s)-1\|\le1\}$
is compact (its image is compact), so its measure is finite.
\end{proof}

\emph{Step 4 (integration).} Apply \cref{p3:lem:covering} to $J=j_1\oplus j_2\colon S\to\U(\varepsilon\sqcup\eta)$, $N_0=n_\ast$; $J$ is proper because
$j_1$ is, and $\|J(s)\|=\max(\|g\|,\|g'\|)$. Let $\mathrm{Lg}=\{\|J\|\le\beta+1\}$, $\mathrm{Sm}=\{\|J-1\|\le(200\beta^5)^{-1}\}$, $U_1=\{\|J-1\|\le1\}\subset\mathrm{Lg}$,
$V=\nu(\mathrm{Lg})<\infty$, $W=\nu(\mathrm{Sm})$, $\mathcal I=|\int\theta\,d\nu|$. By (b) with $c=9n_\ast^2$, $G\in L^1$ with $\int G\le16^{9n_\ast^2}V$; so
$\theta\in L^1$ by \eqref{p3:eq:cone}. By (a) with $R=\beta+1$, $D=200\beta^5$, $K=\beta^8$ (note $600\beta^5(\beta+1)^2\le\beta^8$):
$V\le\beta^{16n_\ast^2}W$. On $\mathrm{Sm}$, $|\theta|\ge\frac14$ by \cref{p3:prop:dsanalytic}(b) for both factors. Integrating \eqref{p3:eq:cone},
\[
\tfrac14W\le\int|\theta|\le2\Re\!\int\theta+6E\!\int G\le2\mathcal I+6\beta^{-50n_\ast^2}16^{9n_\ast^2}V .
\]
Hence $V\le\beta^{16n_\ast^2}(8\mathcal I+24\beta^{-50n_\ast^2}16^{9n_\ast^2}V)\le8\beta^{16n_\ast^2}\mathcal I+\frac12V$, as
$48\beta^{16n_\ast^2}16^{9n_\ast^2}\le\beta^{50n_\ast^2}$ for $\beta\ge16$. So $V\le16\beta^{16n_\ast^2}\mathcal I\le\beta^{20n_\ast^2}\mathcal I$. This proves
\cref{p3:lem:largeperiod}.\qed

\subsection{The two forms used in Parts~V and~VI}\label{p3:subsec:lp-uses}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace Bessel form; used in Part~V]\label{p3:cor:periodB}
Let $k\ge1$, $\varrho\ge0$, $n_1=\varrho+1$, $r=k+2\varrho+1$. Let $V_1$ have basis $e_1,\dots,e_\varrho,x_1,\dots,x_k,z,e^*_1,\dots,e^*_\varrho$ with
$h(e_a,e^*_b)=\delta_{ab}$, $h(x_i,x_j)=\delta_{ij}$, $h(z,z)=-1$ and all other pairings $0$; $G_1=\U(V_1)$, matrices and operator norms taken in
this basis. Let $f=(f_1,\dots,f_{\varrho+1})=(e_1,\dots,e_\varrho,z)$; let $R_1=\{s\in G_1:(s-1)f_a\in\langle e_1,\dots,e_{a-1}\rangle,\ a\le\varrho+1\}$
(the real Bessel group, $=H_1\ltimes\mathsf U$ with $H_1=\U(\langle x_i\rangle)\cong\U(k)$), $h_s\in\U(k)$ the action of $s$ on $\langle x_i\rangle$ modulo
$\langle e_a\rangle$, and $\sigma(s)=\sum_{a=1}^{\varrho}(\text{coefficient of }e_a\text{ in }(s-1)f_{a+1})$. Fix a unitary matrix $p$ with
$p^{\mathsf H}J_1p=\diag(\varepsilon)$ ($J_1$ the Gram matrix of $V_1$ in this basis; in this corollary $J_1$, $G_1$ refer to $V_1$, not to the
space $Y_1$ of \cref{p3:def:Yj}) and put $c_l(g):=c_l(p^{-1}gp)$ on $G_1$. Two coordinate systems on $\C^r$ occur: \emph{$\varepsilon$-coordinates},
in which the form is $\diag(\varepsilon)$ (the coordinates of the position in \cref{p3:lem:stationary}), and \emph{$V_1$-coordinates}, those of the basis
above (form $J_1$); $p$ maps the first to the second. Assume:
\begin{enumerate}[label=($\Pi$\arabic*)]
\item $l$ is $B$-steep for $(X;F)$ with $\#X=k-1$, $\#F=2\varrho+2$, $B\ge1$;
\item $u$ is a doubled parameter of $\U(k)$ (all signs $+$) whose lowest $K$-type, which is its highest weight, is $w\ge0$ at one coordinate
 and $0$ at the others; these other $k-1$ coordinates are identified with $X$;
\item $3B+w\le b^2$ and $8n_1r\le b$ for some $b\ge1$;
\item $l,u$ have the large gap with excess $A$, entries $\le L$, and $\beta\ge10^{12}$, $\beta\ge r+k+L$, $A\ge10^{30}((r+k)^2\log\beta)^3$.
\end{enumerate}
Then there are a position $(v,i_0)$ stationary for $(l,u)$ and $X$ as in \cref{p3:lem:stationary}, with $\langle v_{\varrho+1},v_{\varrho+1}\rangle=-1$,
such that, \emph{in $\varepsilon$-coordinates}, every entry of $v_a$ ($1\le a\le\varrho+1$), of $i_0$ and of $\Lambda(l)^cv_1$ ($0\le c\le2\varrho$) has
modulus at most $M_1=(3B+w)^{2\varrho+2}$, and $x\in G_1$ with $xp\,i_0=(x_1,\dots,x_k)$ and $xpv_a=f_a$ ($1\le a\le\varrho+1$). Put
$w_c=p\Lambda(l)^cv_1\in\C^r$ ($0\le c\le2\varrho$), a vector \emph{in $V_1$-coordinates}. Then $w_c=x^{-1}f_{c+1}$ for $c\le\varrho$ (equivalently
$w_{a-1}=pv_a$, $1\le a\le\varrho+1$); the Euclidean norm of $w_c$, and hence every entry of $w_c$, is at most $\sqrt r\,M_1$; and $h(w_b,w_c)=0$ for
$b+c<2\varrho$, $h(w_b,w_c)=-1$ for $b+c=2\varrho$. (So the bound $M_1$ is for the $\varepsilon$-coordinate vectors $v_a$, $i_0$, $\Lambda(l)^cv_1$, and
the bound $\sqrt r\,M_1$ for their images $pv_a$, $p\,i_0$, $w_c$ in $V_1$-coordinates.) For this $x$
and for any Haar measure $ds$ on $R_1$
(e.g.\ the measure of Part~V; $R_1$ is unimodular since $H_1$ is compact),
\[
\mathrm{vol}\{s\in R_1:\|x^{-1}sx-1\|\le1\}\ \le\ \beta^{20(r+k)^2}\,\Bigl|\int_{R_1}c_l(x^{-1}sx)\,\overline{c_u(h_s)}\,e^{\overline{\sigma(s)}-\sigma(s)}\,ds\Bigr|.
\]
\end{corollary}

\begin{proof}
Apply \cref{p3:lem:stationary} to $l$ and $k:=u$ with $F'$ the single remaining coordinate, $d=\varrho$ ($2\varrho+2=1+2\varrho+1$), $B'=w$: we get a
stationary position $(v,i_0)$ with $\langle v_{\varrho+1},v_{\varrho+1}\rangle=-1$ and entries of $v,i_0,\Lambda(l)^cv_1$ ($c\le2\varrho$) at most
$M_1=(3B+w)^{2\varrho+2}$. The vectors $p\,i_0x_j$ ($j\le k$), $pv_1,\dots,pv_{\varrho+1}$ have the Gram matrix of $x_1,\dots,x_k,e_1,\dots,e_\varrho,z$,
so by Witt's theorem there is $x\in G_1$ with $xp\,i_0=(x_1,\dots,x_k)$ and $xpv_a=f_a$. The statements on $w_c$: $v_{c+1}=\Lambda(l)^cv_1$
for $c\le\varrho$ (stationarity), $p$ is unitary (so the Euclidean norm of $w_c$ equals that of $\Lambda(l)^cv_1$, which is $\le\sqrt r\,M_1$ as it has $r$ entries of modulus
$\le M_1$; the same holds for $pv_a$ and the columns of $p\,i_0$), and
$h(pu,pu')=\langle u,u'\rangle_\varepsilon$, with the pairings of \cref{p3:lem:stationary} for $\#F'=1$. (The bound for the Bessel length of $x$ that Part~V
needs is derived there from these entry bounds.) Now let $S=R_1$, $j_1(s)=p^{-1}x^{-1}sxp$, $j_2(s)=h_s$. Then $j_1$ is a proper homeomorphism onto the group $R$ of
the position ($s$ lowers the frame $f$ iff $j_1(s)$ lowers $v$), $j_1(s)'=h_s$ (as $xpi_0$ is the inclusion of $\langle x_i\rangle$), and
$\sigma(j_1(s))=\sigma(s)$. The hypotheses on $k=u$ in \cref{p3:lem:largeperiod} hold ($\eta$ constant), with $n_\ast=r+k$. Since $h_s$ is
unitary, $\|h_s\|=1\le\beta+1$, and $\|x^{-1}sx-1\|\le1$ implies $\|j_1(s)\|\le\beta+1$; the theorem gives the claim.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace Restriction form; used in Part~VI]\label{p3:cor:periodC}
Let $l$ (for $\varepsilon$ on $I$, $\#I=n$) be $B$-steep for $(X;F)$ with $\#F$ even and $B\ge1$. Let $l'$ be a doubled parameter for
$\varepsilon\oplus(+1)$ on $I\sqcup\{\ast\}$ such that $-l'$ is $B$-steep for $(X;F\sqcup\{\ast\})$ ($\ast$ numbered last). Let $l,l'$ have the large
gap with excess $A$ and entries $\le L$, and let
\[
\beta\ge10^{12},\quad\beta\ge2n+1+L,\quad\beta\ge(n+1)^4(6B)^{2\#F+2},\quad A\ge10^{30}((2n+1)^2\log\beta)^3 .
\]
Then there is $y\in\U(\varepsilon\oplus1)$ with $\|y\|^2\le\beta$ and, for the Haar measure $dg$ of $\U(\varepsilon)$,
\[
\mathrm{vol}\{g\in\U(\varepsilon):\|g-1\|\le1\}\ \le\ \beta^{20(2n+1)^2}\,\Bigl|\int_{\U(\varepsilon)}c_l(g)\,\overline{c_{l'}\bigl(y^{-1}(g\oplus1)y\bigr)}\,dg\Bigr|.
\]
\end{corollary}

\begin{proof}
$\Lambda(-l)=-\Lambda(l)$ is $0$ on $X$ and strictly increasing in $[0,3B]$ on $F$, with signs $+,-,\dots$. Apply \cref{p3:lem:stationary} to
$-l'$ (on $I\sqcup\{\ast\}$, far set $F\sqcup\{\ast\}$) and $-l$ (on $I$, $F'=F$), $d=0$, $B'=3B$: there is a stationary position $(v,i_0)$ with one
vector, $\langle v,v\rangle=(-1)^{\#F}=1$, entries $\le(6B)^{\#F+1}$. Then $w=(i_0,v)\in\U(\varepsilon\oplus1)$, $\|w\|^2\le(n+1)^4(6B)^{2\#F+2}\le\beta$.
The group of the position is the stabiliser of $v$, which is $w\,\U(\varepsilon)w^{-1}$ ($\U(\varepsilon)$ acting on the first $n$ coordinates). Take
$S=\U(\varepsilon)$, $j_1(g)=w(g\oplus1)w^{-1}$ (proper onto $R$), $j_2(g)=g=j_1(g)'$; $\sigma=0$ as $d=0$. \Cref{p3:lem:largeperiod} for the pair
$(-l',-l)$, with $n_\ast=2n+1$ and $\Lambda(-l)\in[0,3B]$, applies; by \cref{p3:prop:dsanalytic}(e) its integrand is
$c_{-l'}(j_1(g))\overline{c_{-l}(g)}=c_l(g)\overline{c_{l'}(w(g\oplus1)w^{-1})}$. If $\|g-1\|\le1$ then $\|j_1(g)-1\|\le\|w\|^2\le\beta$, so $\|j_1(g)\|\le\beta+1$ and
$\|g\|\le2$. Put $y=w^{-1}$.
\end{proof}

\subsection{The chosen parameters are steep}\label{p3:subsec:steepexist}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Steep parameters exist]\label{p3:lem:steepexist}
Let $\tau\in\Phi$, $B=\kappa_0(\tau)=\kappa(\tau)+h$. Number the frame of $Y_0$ at $\tau$ by $\{0,\dots,r-1\}$ as in \cref{p3:rem:signsbyindex};
put $X=\{0,\dots,k-2\}$ and $F=(k-1,k,\dots,r-1)$.
\begin{enumerate}[label=(\alph*)]
\item $l=2\varsigma_\tau$ has gap $\Delta$ and is $B$-steep for $(X;F)$.
\item Let $\tilde Y=Y_0\oplus\langle1\rangle$, the new frame vector numbered $r$, of sign $+$, and
 $\tilde\varsigma_\tau=(\varsigma_\tau(0),\dots,\varsigma_\tau(r-1),-(\kappa(\tau)+(m+1)\Delta))$. Then $\tilde l=2\tilde\varsigma_\tau+\one$ has gap $\Delta$ and is $B$-steep for
 $(X;F\sqcup\{r\})$. Hence $l'=-\tilde l$, the doubled parameter $-\tilde\varsigma_\tau-\frac12\one$ of $\tilde Y$, satisfies the hypothesis of \cref{p3:cor:periodC}.
\end{enumerate}
In (a), $\#F=m=2\varrho+2$ is even, as \cref{p3:cor:periodC} requires; in (b) the far set has $m+1$ elements.
\end{lemma}

\begin{proof}
We use $\kappa(\tau)\ge a/x_1\ge b^{1/2}\ge\Delta^2$ (Part~II, Lemma~\xref{lem:data-basic}(g), which gives $\kappa(\tau)\ge4r^{16}=\Delta^2$, and $r\le3x^5$ from (R); in detail: $a/x_1\ge b/x_1\ge b^{1-10^{-6}}$, and $\Delta^2=4r^{16}\le4\cdot3^{16}x^{80}$
with $x\le b^{10^{-6}}$, $\log b$ huge); in particular $m\Delta+r\le2\kappa(\tau)$.
(a) Signs: by \cref{p3:rem:signsbyindex} index $i$ has sign $-1$ iff $i\ge k$ and $i-k$ even; so $\varepsilon=+$ on $X$ and
$\varepsilon_{k-1+a}=(-1)^a$. Gap: two far entries differ by a multiple of $\Delta$, a far and a near entry by more than $\kappa\ge\Delta$. Let $i\in X$,
$\lambda_i=\frac k2-1-i$. In \eqref{p3:eq:Lambda}, the near $j\ne i$ contribute $\sum_{j\in X,j\ne i}\operatorname{sgn}(j-i)=k-2-2i$; the far
$j=k-1+a$ have $\lambda_j<\lambda_i$ and contribute $\sum_{a=0}^{m-1}(-1)^a=0$ ($m$ even). So $\Lambda_i=\frac k2-1-i-\frac12(k-2-2i)=0$. Let
$i=k-1+a\in F$, $\lambda_i=-(\kappa+(a+1)\Delta)$. The sum in \eqref{p3:eq:Lambda} has $r-1$ terms of modulus $1$, so $|\Lambda_i-\lambda_i|\le\frac{r-1}2$.
Hence $\Lambda_i\in[-\kappa-m\Delta-r,-\kappa-\Delta+r]\subset[-3B,-B]$ (using $r\le\Delta/2=h$ and $m\Delta+r\le2\kappa+3h$), and
$\Lambda_{i+1}\le\lambda_i-\Delta+\frac r2<\lambda_i-\frac r2\le\Lambda_i$.
(b) Same computation with $r+1$ coordinates and $\tilde\lambda=\tilde\varsigma+\frac12$: the sign of index $r$ is $(-1)^{r+1-k}=(-1)^m=+$, agreeing with
the alternation; for $i\in X$ the far contribution is $\sum_{a=0}^{m}(-1)^a=1$, so $\Lambda_i=\frac k2-\frac12-i-\frac12(k-2-2i+1)=0$; for far $i$,
$|\Lambda_i-\tilde\lambda_i|\le\frac r2$ and $\tilde\lambda_i\in[-\kappa-(m+1)\Delta+\frac12,-\kappa-\Delta+\frac12]$, which gives (iii) as before. The
parity condition holds ($\tilde l_i$ odd $\equiv r$, as $r+1-1=r$ is odd).
\end{proof}

\begin{remark}[Instantiations, and where the lemma is used]\label{p3:rem:lp-uses}
\emph{Part~V} (Bessel systems at a real place) applies \cref{p3:cor:periodB} at each $\tau\in\Phi$ with $l=2\varsigma_\tau$ (steep by
\cref{p3:lem:steepexist}(a)), $u$ the doubled parameter of the representation of $\U(k)$ of highest weight $(a_\tau,0,\dots,0)$
($a_\tau=a$ for $\tau\in\Phi_a$, $0$ otherwise), $w=a_\tau$, $B=\kappa_0(\tau)$, $A=r^7$, $L=3a$ and $\beta=b^3$; so the bound reads
$b^{60(r+k)^2}$. Part~V checks ($\Pi$3), ($\Pi$4) from the data. The period is then
$\langle v_0,W(x)\rangle$ for the Bessel average $W$, and $d_\lambda\int|W|^2$ is computed there.
\emph{Part~VI} (auxiliary forms; rows are reached) applies \cref{p3:cor:periodC} at each $\tau$ with $l=2\varsigma_\tau$, $l'=-(2\tilde\varsigma_\tau+\one)$
(\cref{p3:lem:steepexist}), $n=r$, $\#F=m$, $B=\kappa_0(\tau)$, $A=r^7$, $L=\lceil20b\rceil$, $\beta=M^{\lceil x\rceil/2}$, and checks the four inequalities. The parameter of Part~VI's deep-level forms on $Y_0\oplus\langle1\rangle$ is $-\tilde\varsigma_\tau-\frac12$.
The two uses share \cref{p3:def:steep}, \cref{p3:lem:stationary}, \cref{p3:lem:largeperiod} and \cref{p3:lem:steepexist}; they differ only in the
group $S$ (the Bessel group, $d=\varrho$; resp.\ $\U(p,q)\subset\U(p+1,q)$, $d=0$). The specific explicit lower bound is not known to us in the literature.
\end{remark}
\section{How Part III supplies the later proofs}\label{p3:sec:table}

The table lists, for each object or result of this Part, the later Parts that use it (II = main inequality and statements; IV = Theorem~A;
V = Theorem~B; VI = Theorem~C, period side; VII = Theorem~C, Galois side). ``Def.'' means the object enters the statements;
``uses'' means a property proved or cited here is used in a proof.

\begin{center}\small
\begin{longtable}{p{0.40\linewidth}ccccc}
\toprule
object / result & II & IV & V & VI & VII\\\midrule
weights $\kappa_j$, parameter $\varsigma$ (\ref{p3:def:weights}) & & uses & uses & uses & uses\\
spaces, $G_f$, $K_0$, $\Gamma_V$ (\ref{p3:def:space}) & & uses & uses & uses & \\
$Y_j$ and lattices $\Mlat_j$ (\ref{p3:def:Yj}, \ref{p3:def:lattice}, \ref{p3:lem:unimodular}) & & uses ($Y_j$) & uses ($Y_0$) & uses ($Y_j$) & \\
$Y_0$ in rational coordinates, real frame, conductor, source level (\ref{p3:lem:Y0flat}--\ref{p3:lem:sourcelevel}) & & & uses & & \\
$W_j$ (\ref{p3:def:Yj}) & & & uses ($W_m$) & uses & uses\\
chosen places, levels $\Kpr$, $\Ksrc$ (\ref{p3:lem:chosen}, \ref{p3:def:levels}) & & uses & uses & uses & uses\\
neatness (\ref{p3:lem:neatlevel}) & & uses & uses & uses & uses\\
$\GG$, its action, $e_0$ (\ref{p3:def:G}, \ref{p3:def:e0}, \ref{p3:lem:e0}) & Def. & uses & uses & uses & uses\\
forms of type $e_\lambda$; cuspidality (\ref{p3:def:typeform}, \ref{p3:prop:typeiscusp}) & & uses & uses & uses & \\
$V$, $D$ (\ref{p3:def:V}) & Def. & Def. & Def. & Def. & uses\\
algebraic forms; $\natural/\flat$ (\ref{p3:def:algform}, \ref{p3:lem:defalg}) & & uses & uses & uses & uses\\
$\Sz$, $S$, ramified (\ref{p3:def:S}, \ref{p3:lem:ramified}) & Def. & uses & uses & & \\
integrality at $\iota$, $\Sint$ (\ref{p3:def:integral}, \ref{p3:lem:integral}) & Def. & uses & & uses & uses\\
$\|\cdot\|_\sigma$, Cauchy--Schwarz (\ref{p3:def:normsigma}, \ref{p3:lem:CS}) & Def. & uses & & uses & \\
Weil data, $\upsilon$, $\U(1)$-characters, twists $\Twm$ (\ref{p3:def:weildata}, \ref{p3:def:twist}) & Def. & uses & & uses & uses\\
Weil representation, theta kernels, convergence, adjunction (\ref{p3:sec:theta}) & & uses & & uses & uses\\
Heisenberg operators, further properties for Part~IV (\ref{p3:lem:heisenberg}, \ref{p3:lem:weiltoolkit}) & & uses & & & \\
doubling interface (\ref{p3:lem:doubling}) & & & & uses & \\
lifts of the chain and type (\ref{p3:def:lift}, \ref{p3:prop:Theta1}) & & uses & & uses & \\
general theta pairs (\ref{p3:prop:thetagen}--\ref{p3:lem:equivgen}) & & & & uses & uses\\
definite lifts as class sums (\ref{p3:lem:definitelift}) & & uses & & uses & uses\\
$\Theta_\vartheta$, $\lamo$, $J_m(\vartheta)$, $\chi_\vartheta$ (\ref{p3:def:Theta}, \ref{p3:prop:Theta2}) & Def. & uses & & uses & \\
integral structure on $V$, $\mathrm c$, $G_H$ (\ref{p3:def:intV}, \ref{p3:lem:intV}) & Def. & uses & & uses & \\
Bessel subgroup, $\psi_U$ (\ref{p3:def:bessel}) & & uses & uses & & \\
$B_{g,t}$, $\Pc_{g,t}$ (\ref{p3:def:besselperiod}, \ref{p3:def:P}, \ref{p3:lem:Pprops}) & Def. & uses (all $(g,t)$) & uses (fixed $(g,t)$) & & \\
$P_s$ (\ref{p3:def:Ps}) & Def. & Def. & Def. & & \\
discrete series facts (\ref{p3:prop:dsfacts}) & & & uses & uses & \\
reduction theory, short bases, class counts (\ref{p3:prop:reduction}, \ref{p3:lem:shortbasis}, \ref{p3:lem:classbound}) & & uses & uses & uses & \\
multiplicity transfer (\ref{p3:thm:transfer}) & & & uses & uses & uses\\
measures, class sets, mass (\ref{p3:def:measures}, \ref{p3:lem:cayley}, \ref{p3:def:classes}, \ref{p3:lem:classcount}) & & uses & uses & uses & \\
large periods, steep parameters (\ref{p3:sec:largeperiod}) & & & uses & uses & \\
\bottomrule
\end{longtable}
\end{center}

The fact $D\ge1$ is not proved in Part~III: it is a conclusion of Theorem~B (Part~V), used in the main inequality (Part~II); Part~VI does not need it. The injectivity of
$\Theta_\vartheta$ on $V$ and the norms of $\Theta_\vartheta$ (Rallis-type formulas for the chain) are proved in Part~VI.
\endgroup
\clearpage\begingroup\BookTitleCommands\BookSectioning
\providecommand{\GAP}[1]{\par\noindent\fbox{\parbox{0.95\linewidth}{\textbf{GAP.} #1}}\par}
\providecommand{\unverified}[1]{#1\textsuperscript{\textbf{[unverified]}}}
\providecommand{\gain}{\mathrm{gain}}
\providecommand{\err}{\mathrm{err}}
\providecommand{\loss}{\mathrm{loss}}
\providecommand{\coll}{\mathrm{coll}}
\providecommand{\PD}{\mathrm{PD}}
\providecommand{\res}{\mathrm{res}}
\providecommand{\cB}{c_{B}}
\providecommand{\css}{c_{\mathrm{ss}}}
\providecommand{\GG}{\mathsf{G}}
\providecommand{\Bl}{\mathcal{B}}          %
\providecommand{\Pc}{\mathcal{P}}          %
\providecommand{\cA}{\mathcal{A}}
\providecommand{\cS}{\mathcal{S}}
\providecommand{\cL}{\mathcal{L}}
\providecommand{\cW}{\mathcal{W}}
\providecommand{\cI}{\mathcal{I}}
\providecommand{\cK}{\mathcal{K}}
\providecommand{\fl}{\mathfrak{l}}
\providecommand{\fr}{\mathfrak{r}}
\providecommand{\fa}{\mathfrak{a}}
\providecommand{\Ah}{\mathbb{A}}
\providecommand{\Af}{\mathbb{A}_f}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Glue}{\operatorname{Glue}}
\providecommand{\Vac}{\mathbf{1}^{\circ}}  %
\providecommand{\Trans}{\mathcal{X}}       %
\providecommand{\Adm}{\mathcal{X}^{\mathrm{adm}}}
\providecommand{\sinfty}{s_{\infty}}
\providecommand{\vi}{v_{\iota}}
\providecommand{\wnorm}[1]{\lVert #1\rVert_{\mathrm{W}}}
\providecommand{\colen}{\operatorname{colen}}
\providecommand{\Exc}{\mathrm{Exc}}
\providecommand{\Sdat}{\mathsf{St}}        %
\providecommand{\IVref}[1]{\ref{#1}}
\providecommand{\cN}{\mathcal{N}}
\providecommand{\cU}{\mathcal{U}}
\providecommand{\cV}{\mathcal{V}}
\providecommand{\cP}{\mathcal{P}}
\providecommand{\cR}{\mathcal{R}}
\providecommand{\cH}{\mathcal{H}}
\providecommand{\cF}{\mathcal{F}}
\providecommand{\cG}{\mathcal{G}}
\providecommand{\cC}{\mathcal{C}}
\providecommand{\IVxr}[1]{\texttt{#1}}     %
\title[Part IV: Theorem A]{Part IV. Theorem A: short integral forms span, and their index is small}
\date{4 December 2026}
\maketitle

\setcounter{tocdepth}{2}
\tableofcontents
\providecommand{\partIVdir}{part4/}

\section{Theorem A: short integral forms and the upper bound}\label{IV:sec:opening}

\subsection{What is proved, and why}\label{IV:subsec:what}
This Part proves Theorem~A of Part~II, the \emph{upper-bound} side of the main inequality. In the reading of the proof through three
mechanisms (divisibility, amplification, cost control; see the Introduction), Theorem~A is where \emph{divisibility} is produced and where it is
\emph{amplified}: the vectors $P_s\varphi$ it constructs are integral, and their lifts $\Theta_1(P_s\varphi)$ are short, shorter than the
expected size by $m\cdot\rem$, where $m$ is the number of theta lifts and $\rem$ the total remainder of the prime sums (Part~II). Cost
control enters only through the losses $\err_p$, whose total is one error unit $\EE=f\,a\log^3b$.

Theorem~A is used once, in the proof of the main inequality (Part~II, Proposition~\xlab{prop:family} and Theorem~\xlab{thm:main-ineq}): part
(a) bounds the covolume of a family of target vectors from above, part (b) bounds its index.

\emph{Dependencies.} Part~IV uses: the admissible data $\Dat$ (Part~II, Definition~\xlab{def:data}) and the scalars $\rem$, $\MM$, $\EE$, $F$ defined there (Definitions~\xlab{def:primesums}, \xlab{def:MM});
the twisted-lattice structure on the target $V$, i.e.\ integrality at $\iota$ and the conjugate norms (Part~II, Definitions~\xlab{def:twisted}, \xlab{def:index}; Part~III, Definition~\xlab{p3:def:intV} and Lemma~\xlab{p3:lem:intV});
the objects of Part~III (the Hermitian spaces $Y_j$, the forms of discrete-series type, the target $V=e_0\cA_\varsigma(Y_0)$ (forms of principal level $K(\pi_M)$),
the finite group $\GG$ and its central idempotent $e_0$, the theta lifts and the lower chain $\Theta_\vartheta$, twists, the Bessel
period and the map $\Pc_{g,t}$, integrality and conjugate norms of algebraic modular forms). It uses \emph{nothing} from Parts~V--VII:
the map $\Pc_{g,t}$ is defined for an arbitrary archimedean point $g$ and linear form $t$, and Theorem~A is proved for every such
pair. Part~V chooses $(g,t)$. (In the formalisation the stated Theorem~A uses the pair chosen in Theorem~B; the proof of the
seesaw identity, which is the only place where $(g,t)$ enters, holds for all pairs; \cref{IV:rem:A6anygt}.)

\emph{Main idea.} The target vectors are $P_s\varphi=\cB\,\css^{-1}|\GG|e_0s\,\Pc_{g,t}\varphi$. Their lifts $\Theta_\vartheta(P_s\varphi)$
are lifts along a chain $Y_0\to\dots\to Y_m$ that starts with the indefinite $Y_0$ and ends with the definite $Y_m$; these lifts cannot be computed directly. A seesaw identity (A3) rewrites
$\Theta_\vartheta(\Pc_{g,t}\varphi)$ as a constant times a \emph{composite lift} along a chain $X_0\to\dots\to X_m$ of \emph{definite}
spaces, whose value, for a datum jointly invariant under the levels, is a finite sum over classes of products of theta kernels, and the values of the kernels are Taylor
coefficients (jets) of products of theta functions of an elliptic curve with complex multiplication by $\cO_K$. Two facts about
these jets are proved: at a non-split prime $p$ they are divisible by $p^{s_p}$ per lift, with the ramp $s_p$ of Part~II (A1, A2);
at every conjugate their size is bounded by $\sinfty$ per derivative (A5). The factor $m$ arises because valuations add along the
chain of $m$ lifts (A4.1) and sizes add along the chain (A5.3). Primes at which the predicted divisibility fails for some forms are
handled by passing to a submodule of small colength (A4.2--A4.4). Dividing by the rational number $\cB$ cashes the divisibility; an
algebraic identity (A5.4) shows that what remains is $\MM-m\cdot\rem$ up to errors (A6).

\emph{Where each mechanism lives.}
\begin{itemize}
\item \emph{Divisibility}: A1 (local algebra at a non-split prime: the partner congruence and the formal group of height two), A2
(quantified per lift: the capped count), A5.4(i) (the identity that turns divisibility into the prime sums $\sfin$).
\item \emph{Amplification} (the factor $m$): exactly two lemmas, A4.1 (valuations add along the definite chain) and A5.3 (sizes add
along the definite chain); A3 transports both to the indefinite chain $\Theta$, which is the map of Theorems~B and~C. The level
prime $N$ (A5.4(ii)) absorbs $m$ copies of one per-lift excess.
\item \emph{Cost control inside A}: the losses $\err_p$ of A4.2 (collisions, Hecke repair at exceptional primes, the level $N$),
and the rounding of $\cB$ (A6). Their total is $\le\EE$, resp.\ $\le b$.
\end{itemize}

\emph{What Theorem~A does not assert.} It does not assert that $P_s\varphi\neq0$ or $\Theta_\vartheta(P_s\varphi)\ne0$. The seesaw
identity (A3) holds with a constant $c\ne0$, but the datum $\Psi$ it produces may be $0$; non-vanishing is the business of
Theorem~C. (The proof of the seesaw identity is explicit about this, \cref{IV:rem:css}: if the internal constant vanishes, the datum is
zero.)

\subsection{Theorem A: precise statement}\label{IV:subsec:statement}
Fix admissible data $\Dat$ (Part~II, Definition~\xlab{def:data}). Let $g$ be an archimedean point of $\U(Y_0)$ and $t$ a linear form on the space $W_{\lambda_S}$ of values
of source forms, and let $\Pc_{g,t}\colon S_0\to\cA_\varsigma(Y_0)$ be the Bessel-period map of Part~III, Definition~\xlab{p3:def:P}. The following is the form of
Theorem~A fixed for the whole paper. It is the text of Part~II (Theorem~A in \S``Theorems A, B and C'', with $P_s$ as in Part~II's (eq:Ps)), quoted
unchanged except that the definition of $P_s$ and the values of $F$ and $\EE$ are written out.

\begin{theoremA}[short integral forms]
For every archimedean point $g$ of $\U(Y_0)$ and every linear form $t$ on $W_{\lambda_S}$ there are a positive rational number $\cB$ and a
non-zero complex number $\css$ such that the maps
\begin{equation}\label{IV:eq:Ps}
P_s:=\cB\cdot\css^{-1}\cdot\#\GG\cdot e_0\cdot s\cdot\Pc_{g,t}\big|_S\colon S\to V,\qquad s\in\GG,
\end{equation}
have the following two properties.
\begin{enumerate}[label=(\alph*)]
\item $S$ is spanned by the $\varphi\in\Sint$ such that
$\|\Theta_1(P_s\varphi)\|_\sigma^2\le\exp\bigl(\MM-m\cdot\rem+F\bigr)$ for all $s\in\GG$ and all $\sigma\in\Aut(\C)$, where $F=f\,a\log^4b$.
\item For every finite $T\subset\GG$, every finite family of vectors, each in $P_s(\Sint)$ for some $s\in T$, has index at most
$2\,\#T\,\dim S\cdot\EE$, where $\EE=f\,a\log^3b$.
\end{enumerate}
Moreover $\cB$ depends only on $\Dat$ (\cref{IV:def:cB}), and $\css=c(g,t)$ is the constant of the seesaw identity (\cref{IV:thm:A3}).
\end{theoremA}

The pair $(g,t)$ is left free here; in the formalisation it is the one chosen in Theorem~B, which is legitimate because Theorem~B is invariant under rescaling of the maps $P_s$.
The index is that of Part~II, Definition~\xlab{def:index}: at every $\iota$, a square matrix over $\cO_\iota$, independent of the twist, of determinant dividing
$\ell^{\delta_\ell}$, carries the family into vectors $y$ with $\Theta_\vartheta y$ integral at $\iota$ for every $m$-fold twist $\vartheta$
allowed at $\ell$.

\begin{remark}[What Theorem~A inherits]\label{IV:rem:Ainherits}
Every step in Part~IV is proved here or taken from Part~III. Through Part~III's Propositions~\xlab{p3:prop:Theta1},
\xlab{p3:prop:Theta2} and \xlab{p3:prop:typeiscusp}, Theorem~A uses the following results from the literature. Atiyah--Schmid's proofs use Harish-Chandra's theory of invariant eigendistributions; Flensted-Jensen's Thm.~7.10 uses his Thm.~7.9; Knapp's Thm.~8.1 uses his Lemmas~8.2, 8.3, whose proofs he omits and which are proved in \cite[\S\S1, 3]{Garrett2009adm}.
(1) \emph{Discrete series.} Existence and uniqueness of $\pi_\lambda$, its infinitesimal character $\chi_\lambda$ in the normalisation of
\xlab{p3:prop:dsfacts}(a) (it enters through (DS1), which \xlab{p3:gf:corr} and the proof of (DS2) use directly), its lowest
$K$-type, and the identification of its contragredient with $\pi_{-\lambda}$ (the item (DSc) in the proof of \xlab{p3:prop:dsanalytic}(e), used in
\xlab{p3:gf:corr}(i)): proved for $\mathrm{SU}(p,q)$ in \xlab{p3:gf:dsparam:facts} from Atiyah--Schmid's Theorems~(8.1), (8.5) and items proved in Knapp's book
(the proofs in those sources import Harish-Chandra's theory of invariant eigendistributions), and passed to $\U(p,q)$ in \xlab{p3:gf:sutou}. The
integrability of the coefficients and their moments (\xlab{p3:prop:dsfacts}(d), used in step~(c) of \xlab{p3:prop:Theta1}) are proved in Part~III from Flensted-Jensen's formula (base item (FJ2) of \xlab{p3:gf:fj} in the polar case, proved in Part~III, from Flensted-Jensen's integral formula for the discrete series) by the decay bound \xlab{p3:gf:decay} (Fischer's inequality for principal minors). Flensted-Jensen's Prop.~7.4 and
Thm.~7.10 are proved in his paper; his Thm.~7.10 uses his Thm.~7.9, taken from published work of Hecht--Schmid, Schmid, Wallach and Enright .
(2) \emph{The base item (DS2)} of \xlab{p3:gf:dsinputs} (used through \xlab{p3:prop:localtheta}(b) $=$ \xlab{p3:gf:corr}(i), on which step~(c) of
\xlab{p3:prop:Theta1} rests), proved in Part~III by the formalisation's route (a filtration of the generated module, the growth of the Casimir operator of $K$ along it under the large gap, and the analyticity of \xlab{p3:gf:stepbound}(b)); its cited items are those of item~(1), through (DS1) and \xlab{p3:prop:dsfacts}(a),(b); no classification of unitary representations is used.
(3) \emph{Cusp forms.} Wallach's theorem on the cuspidality of tempered constituents \cite[Thm.~4.3, p.~233]{Wallach1984} (Step~2 of the proof of
\xlab{p3:prop:cuspidal}, used through \xlab{p3:prop:typeiscusp} and in step~(a) of \xlab{p3:prop:Theta1}), brought to the setting of Part~III in
\xlab{p3:gf:wallach:main}. The boundedness, rapid decrease and finite dimension of forms of type $e_\lambda$ (Steps~3 and~4 of that proof) are proved in
Part~III without Siegel sets (\xlab{p3:gf:siegel:decay}, \xlab{p3:gf:siegel:fin}, \xlab{p3:gf:siegel:Ltwo}, through Part~III's cusp estimate
\xlab{p6:gf:cusp}, the adelic Minkowski theorem of Part~III, \xlab{p5:gf:CK:minkowski}, proved there from Bombieri--Vaaler, and Mahler's criterion
\xlab{p3:prop:reduction}(e)); Borel's theorem on Siegel domains is not used by Theorem~A.
(4) \emph{Green's theory} of the characters of $\GL_n(\mathbb F_q)$, behind Lemma~\xlab{p3:lem:e0} and used in \cref{IV:lem:A56}(ii), cited in Part~III
from \cite[Theorem~13, p.~439]{Green1955} through \xlab{p3:gf:green:main}(a).
The $(\GL_n,\GL_{n'})$-duality in the
multiplicity-freeness step of \cref{IV:lem:A3fock} is \cref{IV:gf:fockdual}, derived from \cite[Thm.~5.6.7, p.~283]{GoodmanWallach2009}.
The orthonormal frames of the lattices of the $Y_j$ (Part~III, Lemma~\xlab{p3:lem:unimodular}) are proved there without citation
(Lemma~\xlab{p3:gf:lem:hermbasis}). Corollary~\xlab{p3:cor:classbound30} (used in \cref{IV:lem:A53class}) rests only on the geometry of numbers of
the proof in Part~III.
\end{remark}

\begin{remark}[the seesaw constant does not vanish]\label{IV:rem:css}
The seesaw identity (\cref{IV:thm:A3}) yields $\css\in\C^\times$, never $0$. What may vanish is the \emph{datum}. In the formalisation the proof produces an
internal number $c_0$ (the constant of the top-stage integral, which may be $0$), puts $u=B'/(c_0C)$ if $c_0C\neq0$ and $u=1$ otherwise
($C$ a constant of the admissible combinations, $B'=M^{2mfn_m^2}$),

takes $\css:=u^{-1}$, and takes as datum $u\,c_0$ times an admissible combination of glued vacuum translates (so that the coefficients are
integral). If $c_0C=0$, then $u=1$, $\css=1$, the datum is $\Psi_\vartheta=0$ (its glued tensor is $0$) and the identity reads
$\Theta_\vartheta(\Pc_{g,t}\varphi)=0$ for all $\varphi\in S$ and all twists $\vartheta$.

Thus Theorem~A never divides by zero; in the degenerate case it holds trivially ($\Theta_\vartheta P_s=0$ on $S$ for all $\vartheta$), and
nothing in Theorem~A asserts non-vanishing; that is the business of Theorem~C.
\end{remark}

\subsection{Source, target and cost notation}\label{IV:subsec:notation}
We use the notation of Parts~II and~III. In particular: $q_0,d,K=\Q(\sqrt{-d}),\chi_K$; $E=K(\zeta_{q_1})$, its set $\Phi$ of complex
places, a group isomorphic to $(\Z/q_1)^\times$ through which $\nu\in\Z$ acts by $\tau\mapsto\nu\cdot\tau$ (the identity if
$(\nu,q_1)>1$); $f=\#\Phi$; the $a$-places $\Phi_a$ and $b$-places $\Phi_b$; the weights $\kappa(\tau)\in\{a/x_1,b\}$; scales
$x,x_1,b$, $a=xb$; $m=2\varrho+2$ lifts; $r$, $k=r+1-m$, $t=5r$; the gap $\Delta=2r^8$ and the lift weights
$\kappa_j(\tau)=\kappa(\tau)+(j+\frac12)\Delta$; the principal level $M=p_0p_1=\pi_M\bar\pi_M$, where $\pi_M\in\cO_K$ is the element of Part~II, Definition~\xlab{def:data} (L2), and the chosen places are the finite places of $E$ dividing $\pi_M$ (Part~III, Lemma~\xlab{p3:lem:chosen}); the letter $\alpha$ is reserved for the Weil idele,
the level prime $N=\pi_N\bar\pi_N$ ($\pi_N\in\cO_E$); $\sfin$, $\smain$, $\rem$, $\sinfty(j)=\log j!+j\log(M/\Omega)$,
$\Omega=e^{\gamma-\Re\frac{L'}{L}(1,\chi_K)}\,2\pi/\rd_E$; $\MM=mk\sum_{\tau\in\Phi}(\sinfty(\kappa(\tau))-\sfin(\kappa(\tau),\tau))$;
$\EE=f\,a\log^3b$, $F=\EE\log b$. ``For $x$ sufficiently large'' refers to the scale inequalities (S1)--(S6) of Part~II, Definition~\xlab{def:data}; the consequences used here are collected in \cref{IV:lem:A5scales}.

\emph{Places $\iota$, valuations.} $\iota=(\ell,j)$ is a prime $\ell$ with a field isomorphism $j\colon\C\to\bar\Q_\ell$ (Part~II); $\cO_\iota$
its valuation ring in $\C$; $\vi$ the valuation with $\vi(\ell)=1$. For an algebraic modular form $F$ on a definite space with values in a
weight space, ``$\vi(F)\ge\beta$'' means that at every finite adelic point $h$ the vector $h_\ell^{-1}\cdot\iota(F(h))$ has all coordinates
in the standard basis (products of minors) of valuation $\ge\beta$ (Part~III, Definition~\xlab{p3:def:integral}: the ``gauge'' of $F$ at $h$ is $\le\ell^{-\beta}$). A linear
map \emph{raises valuations by $\beta$} if it maps forms with $\vi\ge\beta_0$ to forms with $\vi\ge\beta_0+\beta$ for every $\beta_0$. For a theta kernel with a finite datum $\phi$ we use the stronger, pointwise notion (as in the formal proof): the datum
\emph{raises valuations by $\beta$} if the kernel, evaluated at every pair of finite adelic points and composed with the gauges at both
points, has valuation $\ge\beta$; this is what is summed in A4.1 (\cref{IV:sec:A4}).

\emph{Heisenberg operators.} Part~III, Definition~\xlab{p3:def:heisenberg}, has two parametrisations of the finite Heisenberg operators on $\cS(\Hom(V,V'))$: the unscaled operators $\varrho(X)$, for which the vacuum is fixed by the self-dual lattice $\alpha\cdot M_{n'\times n}(\hat\cO)$, and the scaled operators $\mathsf H(x)=\psi_f(\tfrac12c_\jmath\jmath\alpha\bar\alpha\langle x,x\rangle_W)\,\varrho(\alpha x)$, for which the vacuum is fixed by $M_{n'\times n}(\hat\cO)$ (Lemma~\xlab{p3:lem:heisenberg}(H2)); they correspond under $x\mapsto\alpha x$. Both are written in the \emph{frame coordinates} of Part~III (\S\xlab{p3:subsec:heis}): for spaces $V=(J,x)$, $V'=(J',x')$ (Part~III, Definition~\xlab{p3:def:space}) a finite map $S_f\colon V\to V'$ given in rational coordinates has frame coordinate $x_f'^{-1}S_fx_f$. For the standard definite spaces $I_n$ the frames are the identity and the two coordinates agree; this covers \cref{IV:sec:A1,IV:sec:A2,IV:sec:A4,IV:sec:A5}.
In this Part the finite Heisenberg operators are, as a rule, the scaled ones: $\mathsf H(x)$ in \cref{IV:sec:A1,IV:sec:A5}, and $\rho_f(x):=\mathsf H(x)$ for finite $x$ in \cref{IV:sec:A4}. Thus ``$\delta x$ integral'' (standard data, \cref{IV:def:standard}) and the admissibility of translations (\cref{IV:def:chain}(vi)) refer to the scaled coordinate $x$. Unscaled operators $\varrho(y)$ also occur in \cref{IV:sec:A1,IV:sec:A5}: in the jet series (\cref{IV:def:standard}), in Fourier inversion (\cref{IV:lem:fourier}) and in the proofs of \cref{IV:lem:Cvac,IV:prop:A14,IV:lem:A51conj} ($\varrho(z)$, $\varrho(b)$, $\varrho(\gamma)$, $\varrho(y_J)$); for them $\mathsf H(x)=(\text{root of unity})\cdot\varrho(\alpha x)$ translates the conditions, and ``integral'' for an unscaled vector $y\in E^n$ means $y\in\fa_0^n$ with $\fa_0=E\cap\alpha\hat\cO$ (\cref{IV:def:standard}).
In \cref{IV:sec:A3} maps between the spaces $Y_j$ are given in rational coordinates, and the frames of the glued lattices are not the identity. For a map $S$ in rational coordinates we write
\[
\rho_f(\alpha^{-1}S):=\mathsf H\bigl(\alpha^{-1}x_f'^{-1}S_fx_f\bigr);
\]
the finite part of the rational (unscaled) translation $\rho(S)$ of \cref{IV:lem:A3partIII}(d) is $\varrho(x_f'^{-1}S_fx_f)$, which is this operator times a constant of modulus one (the inverse of the phase in the definition of $\mathsf H$). The lattices in \cref{IV:lem:A3freq,IV:lem:A3evadm} refer to the argument of $\mathsf H$, i.e.\ to frame coordinates. The symplectic form and the archimedean and global statements of \cref{IV:sec:A3} (\cref{IV:lem:A3partIII}(d), \cref{IV:lem:A3isotropic,IV:lem:A3CT}) use the unscaled rational operators. At a prime $p\nmid q_1$ the idele $\alpha$ is a unit above $p$ (Part~III, Lemma~\xlab{p3:lem:weildataexist}(b)), so the two parametrisations give the same integrality conditions there.

\emph{Non-split primes.} A prime $p$ is \emph{non-split} if $\chi_K(p)\ne1$: $p$ inert in $K$, or $p=d$. We fix the following.
\begin{center}
\begin{tabular}{llll}
\toprule
& $p$ inert & $p=d$ & $p$ split (only in \cref{IV:lem:formalTall})\\
\midrule
$\pi_p$ & $p$ & $\sqrt{-d}$ & $p$\\
$v(\pi_p)$ ($v(p)=1$) & $1$ & $\frac12$ & $1$\\
$q_p$ & $p^2$ & $d$ & $p$\\
partner exponents $I_p$ & odd $e\ge1$ & all $e\ge1$ & ---\\
$I_p^\circ$ (normal form, count) & $I_p$ & $I_p\cup\{0\}$ & ---\\
$\rho_p=v(\pi_p)/(q_p-1)$ & $1/(p^2-1)$ & $1/(2(d-1))$ & $1/(p-1)$\\
$\gamma_p=1/(p-1)-\rho_p$ & $p/(p^2-1)$ & $1/(2(d-1))$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The \emph{partner} of a place $\tau$ at the exponent $e\in I_p$ is $-p^e\cdot\tau$.

\begin{definition}[predicted divisibility at $p$]\label{IV:def:ask}
For a prime $p$, a real $y\ge0$ and $\sigma\in\Phi$, the \emph{ask} (or ramp) at $p$ is
\begin{equation}\label{IV:eq:ramp}
s_p(y,\sigma)=v(\pi_p)\sum_{e\in I_p}\Bigl(\frac y{p^e}-\kappa(-p^e\cdot\sigma)\Bigr)_+\qquad(p\text{ non-split}),\qquad s_p=0\quad(p\text{ split});
\end{equation}
equivalently $s_p(y,\sigma)=\frac{1-\chi_K(p)}2\sum_{e\ge1,\ e\text{ odd or }p=d}\bigl(\frac y{p^e}-\kappa(-p^e\cdot\sigma)\bigr)_+$.
The \emph{forced divisibility} and the \emph{gain} at $p$ are
\begin{equation}\label{IV:eq:gain}
\mathrm{fd}_p=\sum_{\sigma\in\Phi}s_p(\kappa(\sigma),\sigma),\qquad
\gain_p=m\Bigl(\sum_{\tau\in\Phi_a}s_p(a,\tau)+k\,\mathrm{fd}_p\Bigr).
\end{equation}

\end{definition}
The quantities $s_p(y,\sigma)$ are valuations normalised by $v(p)=1$. Since $\kappa\ge a/x_1$, $\gain_p=0$ for $p\ge x_1$. We have
$2v(\pi_p)\log p=\Lambda(p^e)(1-\chi_K(p^e))$ for $e\in I_p$, hence
\[
\sfin(y,\sigma)=\sum_p2\,s_p(y,\sigma)\log p\qquad\text{(note the factor $2$)},
\]
with $\sfin$ as in Part~II.

\begin{definition}[the vacuum constant]\label{IV:def:Cvac}
Let $\theta$ be the theta function of the fixed CM lattice $\Lambda_0$ (\cref{IV:def:CMlattice,IV:def:standard}) and $\Omega_0$ its period. For
$x\in K$ let $\theta_x$ be the translate of $\theta$ by $x\,\Omega_0$ twisted to be a function of the class of $x$ (\cref{IV:sec:A1}). The
number $M_\theta=\sup\{|\sigma(\theta_x(0))|:\sigma\in\Aut(\C/K),\ x\in K\}$ is finite (\cref{IV:sec:A1}), depends only on $(q_0,d)$,
and we put $C_{\mathrm{vac}}:=\lceil M_\theta\rceil+2$. It has the property used in Part~IV: for every admissible datum (with its field $E=E_s$) there is
$c\ne0$ such that the values of $c$ times the vacuum of the standard Hermitian space of rank one over $E$ are integral at every $\iota$
and their conjugates over $K$ have modulus $\le\exp(C_{\mathrm{vac}}q_1^2)$. The constant $C_0$ of Part~II, Definition~\xlab{def:data} (S1), is
$C_0=C_{\mathrm{vac}}+(2d+6)+q_0+|c_K|+\sum_{w}|\log|\Phi_{q_0}'(w)||$, with $c_K=\gamma-\frac{L'}{L}(1,\chi_K)$ (Part~II, Remark~\xlab{rem:C0}). The curve, the integral vacuum, $c_{\mathrm{vac}}$ and $C_{\mathrm{vac}}$ are objects of this Part (\cref{IV:def:CMlattice,IV:def:standard,IV:lem:Cvac}); Parts~II, III and VI refer here for them. $C_{\mathrm{vac}}$ does not depend on the choice of the Weil data; only the scalar $c_{\mathrm{vac}}$ does.

\end{definition}

\emph{Losses.} For a non-split $p<x_1$:
$\loss_p=f\log^2b\cdot\frac ap\cdot(m\text{ if }p\equiv\pm1\bmod m,\ 1\text{ otherwise})$; $\fr_p=\lceil\log_pm\rceil$ (least $\fr$ with
$m\le p^{\fr}$); $o_0(p)$ = the order of $-p$ in $(\Z/q_0)^\times$. The prime $p$ is \emph{exceptional} if $\chi_K(p)=-1$,
$p\not\equiv\pm1\bmod m$, and $o_0(p)$ is odd and $\le\fr_p$; then $-p^{e}\cdot\tau\in\Phi_a$ for $\tau\in\Phi_a$ and $e=o_0(p)$. A
\emph{collision outside} a set $\Lambda'\subset\Phi$ is a pair $(\tau,e)$, $e\in I_p$, with $\tau$ and $-p^e\cdot\tau$ both in
$\Phi_a\smallsetminus\Lambda'$; $\coll_p(\Lambda')=\sum a/p^e$ over these pairs. The \emph{allowed loss} is
$\err_p=2\loss_p$ for non-split $p<x_1$, $\err_N=2mfb$, and $\err_p=0$ otherwise (\cref{IV:thm:A42}).

\subsection{The objects of the upper chain}\label{IV:subsec:objects}
The objects below are specific to Theorem~A and are not in Part~III. Part~III supplies: standard definite Hermitian spaces $I_n$ with
their self-dual lattices (Definition~\xlab{p3:def:space}); algebraic modular forms of a weight $(\lambda,e)$ (a Schur module $W_\lambda=\bigotimes_\tau W_{\lambda_\tau}$
with column numbers $\lambda_\tau(h)$ and determinant exponents $e_\tau$) and level $K$, as functions on finitely many classes (Definition~\xlab{p3:def:algform}, Lemma~\xlab{p3:lem:defalg}; these are the algebraic
modular forms of Gross \cite[\S4, (4.1), Props.~4.3 and 4.5, pp.~68--69]{Gross1999}; Gross works with a group over $\Q$ and coefficients in a representation over $\Q$, here the group is
over $E^+$ (restrict scalars to $\Q$) and the coefficients are complex); their
integrality at $\iota$ and their conjugate norms (Definitions~\xlab{p3:def:integral}, \xlab{p3:def:normsigma}); the Weil data and the Weil representation of $\U(V)\times\U(V')$ on Schwartz functions on
$\Hom(V,V')(\Ah)$ with its Heisenberg operators and its vacuum (\S\xlab{p3:subsec:weildata}, Definition~\xlab{p3:def:weilrep}); the theta kernel of a dual pair with a finite datum and the
resulting lift of algebraic forms, a finite sum over classes (Definition~\xlab{p3:def:thetakernel}, Lemma~\xlab{p3:lem:definitelift}); the indefinite spaces $Y_0,\dots,Y_m$ and the lower chain $\Theta_\vartheta$
for a twist $\vartheta$ (Definitions~\xlab{p3:def:Yj}, \xlab{p3:def:Theta}); the Bessel subgroup of $\U(Y_0)$ and the map $\Pc_{g,t}$ (Definitions~\xlab{p3:def:bessel}, \xlab{p3:def:P}). The elliptic curve with complex multiplication, its theta function, the integral vacuum and its constant $c_{\mathrm{vac}}$ are \emph{not} in Part~III: they are defined here, in \cref{IV:sec:A1}. Names and symbols follow Part~III's: the principal level $K(\pi_M)$, the source weight $\lambda_S$ and source level $K_S$ on $X_0$,
$S_0=M_{\lambda_S}(X_0,K_S)$, $S$, $\Sint$, the target level $J_m(\vartheta)$ and character $\chi_\vartheta$ of $\Theta_\vartheta$. (The letter $t$
denotes both the integer $5r$ and the linear form of the Bessel period, as in Part~III; the context decides.)

\begin{definition}[the upper chain]\label{IV:def:chain}
\begin{enumerate}[label=(\roman*)]
\item $X_j=I_{n_j}$, $n_j=k+j(t+1)$ ($0\le j\le m$). Note $n_m-1=r+mt=\operatorname{rank}Y_m$; we identify $Y_m$ with the span of the
first $n_m-1$ basis vectors of $X_m$ (the ``block'' $Y_m\subset X_m$).
\item The weight $\lambda$ on $X_j$ has, at each $\tau\in\Phi$, $c_\tau(h)$ columns of height $h<n_j$, where $c_\tau(1)=a$ if $\tau\in\Phi_a$
and $0$ otherwise; $c_\tau(k)=\kappa_1(\tau)-\lfloor n_1/2\rfloor$; $c_\tau(h)=\Delta-(t+1)$ for $h>k$, $h\equiv k\bmod t+1$; $c_\tau(h)=0$
otherwise. The determinant exponent is $\mathsf e_0=0$ and $\mathsf e_j(\tau)=\lfloor n_{j-1}/2\rfloor-\kappa_j(\tau)$ for $j\ge1$.
On $X_0$ ($n_0=k$) only the columns of height $1$ occur: the weight on $X_0$ is Part~III's source weight $\lambda_S$.

\item The level $K_j\subset\U(X_j)(\Af)$ is \emph{equal to} the set of $k$ in the principal level
$K(\pi_M)$ whose last row is $\equiv(0,\dots,0,1)$ modulo $\pi_N$ at the places above $\pi_N$; it contains the principal
congruence subgroup of level $\pi_M\pi_N$, and $\U(X_j)(E^+)\cap hK_jh^{-1}=1$ for all $h$ (neat).
\item \emph{Source forms} $S_0=M_{\lambda_S}(X_0,K_S)$, $K_S=K_0$, with trivial character on $K_0$; \emph{ramified} source forms $S=\bigcap_{w\mid\pi_N}\ker\bigl(\sum_{i<N-1}z_w^i\bigr)$,
$z_w$ the right translation by a scalar generating $\mathbb F_w^\times$ at $w$ (Part~III, Definition~\xlab{p3:def:S}). $\Sint$ = forms in $S$ integral at every $\iota$.
\item The \emph{lift kernel} of the $(j+1)$-st lift, for a tame character $\vartheta$, is the theta kernel of the pair $(X_j,X_{j+1})$ of
weight $(\lambda,\mathsf e_j)\to(\lambda,\mathsf e_{j+1})$, level $K_j$, for the Weil representation of Part~III, Definition~\xlab{p3:def:weilrep}(c), of the pair $(X_j,X_{j+1})$
with $\nu=\nu_{j+1}(\vartheta)=\mu^0_{j+1}\vartheta^{j+1}$ (Part~III, Definition~\xlab{p3:def:twist}(e)); that is, the characters are $\nu_{j+1}\upsilon^{\lfloor n_{j+1}/2\rfloor}$ on $\det$ of
$\U(X_j)$ and $\nu_{j+1}\upsilon^{\lfloor n_j/2\rfloor}$ on $\det$ of $\U(X_{j+1})$ (ranks of the $X$'s; so the determinant exponent $\mathsf e_{j+1}=\lfloor n_j/2\rfloor-\kappa_{j+1}$ of (ii)
is the weight of the second), and
with the Taylor variable scaled by $\pi_M\,\omega_0$ ($\pi_M$ the element of Part~II, Definition~\xlab{def:data} (L2)), where $\omega_0$ is the \emph{jet scale} (\cref{IV:thm:A52}). Its value on a finite
datum $\phi\in\cS(\Hom(X_j,X_{j+1})(\Af))$ is the linear map $L_{j,\phi}$, from algebraic forms on $X_j$ to algebraic forms on $X_{j+1}$, defined in
\eqref{IV:eq:liftdef}: $[K_0(X_j):K_j]$ times the integral of the kernel against the form, for every finite datum. It is the class sum over
$\U(X_j)(E^+)\backslash\U(X_j)(\Af)/K_j$ only when $\phi$ is fixed by $\omega(K_j,1)$ and the form has level $K_j$.
\item \emph{Translations}: tuples $x=(x_j)_{j\ge0}$, $x_j\in\Hom(X_j,X_{j+1})(\Af)$. The datum $\phi_j(x)$ is the Heisenberg translate
by $x_j$ of the integral vacuum of $\Hom(X_j,X_{j+1})$. $x$ is \emph{admissible for $q\in\N$} if every $\bar\pi_Mx_j$ is integral at all
places prime to $q$; $\Adm(q)$ is the set of these.
\item For $\Psi\colon\Trans\to\C$ finitely supported, the \emph{plain chain} is $\sum_x\Psi(x)\,L_{m-1,\phi_{m-1}(x)}\circ\cdots\circ
L_{0,\phi_0(x)}$; the \emph{glued tensor} $\Glue\Psi$ replaces, in each double lift $X_{2i}\to X_{2i+1}\to X_{2i+2}$, the tensor
$\phi_{2i}(x)\otimes\phi_{2i+1}(x)$ by a sum of its translates with simple poles at the places above $\pi_N$ in the first factor and above
$\bar\pi_N$ in the second (the gluing of Schr\"odinger models at $N$); explicitly
$\Glue_i(F\otimes F')=\sum_y\mathsf H(c_y)F\otimes\mathsf H(r_y)F'$ with the matrices $c_y$, $r_y$ of \cref{IV:gf:evtrans}.

\item The \emph{restriction} $\res$ from forms on $X_m$ of weight $(\lambda,\mathsf e_m)$ to forms on $Y_m$: restriction of the group variable,
composed with the integral branching matrix (Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T6)) from $W_\lambda(X_m)$ to the weight of $Y_m$ (operator norm of every conjugate, in the Weyl norms, $\le e^{x^{70}}$, and $B\neq0$; the status of (T6) is as recorded in Part~III) and multiplied by the scalar $c_N=\prod_\tau\tau(\bar\pi_N)^{-\beta_\tau}$ ($\beta_\tau$ the branch exponent: the difference of the degrees of the weights at $\tau$), a unit away from $N$.
\item The \emph{composite lift} $\Bl_\vartheta^\Psi\varphi=\res\bigl(\text{chain of the $m/2$ double lifts with data }\Glue\Psi\bigr)(\varphi)$.

\end{enumerate}
\end{definition}

\begin{definition}[chain data]\label{IV:def:chaindatum}
Let $\vartheta$ be a twist with modulus $Q$ and $q=q(\vartheta)=\prod_{w\in Q}\#\mathbb F_w$. A finitely supported $\Psi\colon\Trans\to\C$ is a
\emph{chain datum for $\vartheta$} if
\begin{enumerate}[label=(CD\arabic*)]
\item every $x$ in its support lies in $\Adm(q)$ and vanishes at all places prime to $Mq$;
\item the values $\Psi(x)$ are integral at every $\iota$ over a prime $\ell\nmid q$;
\item if $Q=\emptyset$, then $\sum_x|\sigma(\Psi(x))|\le M^{3fmn_m^2}$ for every $\sigma\in\Aut(\C)$;
\item the glued tensor $\Glue\Psi$ is invariant under the levels $K_0,\dots,K_{m-1}$ acting through the Weil representations of the
lifts (with the identity on $X_m$).
\end{enumerate}
A \emph{weak chain datum} is the same with (CD1) replaced by ``$x\in\Adm(qN)$'' (denominators above $N$ allowed, no vanishing
condition), (CD3) with the bound $\exp(x^{60})$, and (CD4) replaced by joint invariance of the plain tensor $\sum_x\Psi(x)\bigotimes_j\phi_j(x)$.

\end{definition}

\begin{remark}[glued versus plain data]\label{IV:rem:datum}
One could define $\Bl^\Psi$ as the plain combination and make the gluing at $N$ a
property of $\Psi$ (this is the packaging of the compact formalisation). We keep the glued definition (composite lift through the glued tensor), because the divisibility at the level prime
(\cref{IV:thm:A42}(d)) uses the glued form, while all other primes use the plain form via the expansion \cref{IV:lem:A40}.
This costs one lemma.
\end{remark}

\begin{definition}[the normalising constant]\label{IV:def:cB}
With $\err_\ell$ of \cref{IV:thm:A42} put $g_\ell=\lfloor\gain_\ell-\err_\ell\rfloor\in\Z$ and
$\cB=\prod_{\ell}\ell^{-g_\ell}\in\Q_{>0}$, the product over the non-split primes $\ell<x_1$ and $\ell=N$.

\end{definition}

\subsection{The intermediate results}\label{IV:subsec:results}
We list the results proved in \cref{IV:sec:A1,IV:sec:A2,IV:sec:A3,IV:sec:A4,IV:sec:A44,IV:sec:A5,IV:sec:A6}. Statements here are
the reference versions; refined forms (with all hypotheses) are stated where they are proved.

\subsubsection*{A1. Local algebra at a non-split prime (\cref{IV:sec:A1})}
\begin{itemize}
\item[A1.1] \emph{Partner congruence.} For $p$ non-split (then automatically $p\nmid q_1$, since every prime dividing $q_1$ splits in $K$), $e\in I_p$, $\xi\in\cO_E$ and every $\tau\in\Phi$:
$\tau(\xi)^{p^e}\equiv\overline{(-p^e\cdot\tau)(\xi)}\pmod{\pi_p}$ (in a ring of integers containing all conjugates, localised at $p$).
\item[A1.2] \emph{One-curve exponent.} For a CM lattice for $\cO_K$ in the normalisation of \cref{IV:def:CMlattice} and its theta function $\theta$, and $p$
non-split, there are $\varpi$ with $v(\varpi)=v(\pi_p)/(q_p-1)$ (that is, $1/(p^2-1)$ for inert $p$ and $1/(2(d-1))$ for $p=d$), an integral series $U$ and an integral series $\Xi$ with
$\theta(\varpi z)=U(z)\exp\bigl(\frac{\varpi^{p+1}}p\,\Xi(z)\bigr)$, and modulo $\pi_p$ an explicit leading form of $\Xi$ in the variable
$Y=T(\varpi z)/\varpi\equiv\sum_jz^{q_p^j}$, $T$ the formal parameter.
\item[A1.3] \emph{Normal form of products.} For a tight frame $(u_i,m_i)$ integral above $p$ and $H$ integral, $g=\prod_i\theta(u_i^\dagger z)^{m_i}H$
satisfies $g(\varpi z)=W(z)\exp\bigl(\frac{\varpi^{p+1}}p\sum_{e}\sum_{j\ge0}\lambda_{ej}\Gamma_e(z)^{p^j}\bigr)$, the sum over $e\in I_p$ and also $e=0$ when $p=d$, with $W$ integral, constants
$\lambda_{ej}\in\cO$ independent of the frame, and $\Gamma_e(z)=\sum_{\tau,i}z_{\tau,i}^{p^e}z_{-p^e\cdot\tau,i}$.
\item[A1.4] \emph{Standard data are theta products.} The theta series of the integral vacuum and of its Heisenberg translates that are
integral above $p$, in the scaled variable, are of the form of A1.3; this class (``standard data'') is stable under the Heisenberg and Weil
operators integral above $p$.
\end{itemize}

\subsubsection*{A2. The capped count and one lift (\cref{IV:sec:A2})}
\begin{itemize}
\item[A2.1] \emph{The capped count.} For $F$ in the normal form of A1.3 and a jet $P_y(\partial)F(0)$ along products of minors of shape
given by Young diagrams with $B$ boxes in columns of height $<n$:
$v(P_y(\partial)F(0))\ge\PD_p-f\,n^3(1+\log_p\max(B,1))$, with the predicted divisibility $\PD_p$ of \cref{IV:sec:A2}.
\item[A2.2] \emph{One lift.} At a non-split $p$, a standard datum of level one for the $(j+1)$-st lift raises valuations by
$\mathrm{DB}_j(\Lambda')\ge\frac{\gain_p}m-\coll_p(\Lambda')+v(\pi_p)\#(\Phi_a\cap\Lambda')\,a/x_1-f\,a\log^2b/(mp)$ (the third term is a surplus) (precise form in \cref{IV:sec:A2}); with
$\Lambda'=\emptyset$: $\mathrm{DB}_j(\emptyset)\ge\gain_p/m-\coll_p(\emptyset)-f\,a\log^2b/(mp)$.
\end{itemize}

\subsubsection*{A3. The seesaw identity (\cref{IV:sec:A3})}
\begin{theorem}[\NumberTag{AUT}\enspace seesaw identity]\label{IV:thm:A3}
For every linear form $t$ on $W_\lambda(X_0)$ and every archimedean point $g$ of $\U(Y_0)$ there is $c=c(g,t)\in\C^\times$ such that every
twist $\vartheta$ has a chain datum $\Psi_\vartheta$ with
\[
\Theta_\vartheta\bigl(\Pc_{g,t}\varphi\bigr)=c\cdot\Bl_\vartheta^{\Psi_\vartheta}\varphi\qquad\text{for all }\varphi\in S.
\]
\end{theorem}
The identity asserts nothing about non-vanishing: $\Psi_\vartheta=0$ is allowed. The constant $c$ does not depend on $\vartheta$; only the
datum does.

\subsubsection*{A4. Divisibility of the composite lift (\cref{IV:sec:A4,IV:sec:A44})}
\begin{itemize}
\item[A4.0] \emph{Expansion.} If $\Psi$ is a chain datum for $\vartheta$, there is a weak chain datum $\Psi'$ for $\vartheta$ with
$\Bl^\Psi_\vartheta=\res\circ(\text{plain chain of }\Psi')$ on forms of level $K_0$.
\item[A4.1] \emph{Valuations add along the chain.} Let $p\ne N$ and $\iota\mid p$, $p\nmid q(\vartheta)$. If for every $x$ in the support of a
weak chain datum $\Psi'$ and every $j<m$ the datum $\phi_j(x)$ raises valuations by $\beta_j$ in the pointwise kernel sense of \cref{IV:subsec:notation}, then $\res\circ(\text{plain chain of }\Psi')$
raises $\vi$ by $\sum_{j<m}\beta_j$.
\end{itemize}
\begin{theorem}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace divisibility of the composite lift]\label{IV:thm:A42}
The numbers $\err_p\ge0$ of \cref{IV:subsec:notation} satisfy:
\begin{enumerate}[label=(\alph*)]
\item $\err_p=0$ if $p\ne N$ and ($p$ splits or $p\ge x_1$);
\item $\sum_{p\in U}\err_p\log p\le\EE$ for every finite set $U$ of primes;
\item for every prime $p$ and $\iota\mid p$ there are $l\in\N_0$ with $l\le\err_p\cdot\dim S_0$ and an $\cO_\iota$-submodule $\cS_p$ of
$\Sint_\iota:=\{\varphi\in S:\varphi\text{ integral at }\iota\}$, with $\cS_p\subset\Sint_\iota$, such that every finite family in
$\Sint_\iota$ is carried into $\cS_p$ by a square matrix over $\cO_\iota$ whose determinant divides $p^l$; and
\[
\vi\bigl(\Bl_\vartheta^{\Psi}\varphi\bigr)\ge\gain_p-\err_p\qquad(\varphi\in\cS_p)
\]
for every twist $\vartheta$ with $p\nmid q(\vartheta)$ and every chain datum $\Psi$ for $\vartheta$.
\end{enumerate}
\end{theorem}
The proof distinguishes four kinds of primes (\cref{IV:sec:A4}): (a) split or $\ge x_1$, $p\neq N$: $\cS_p=\Sint_\iota$, by integrality of
standard data; (b) non-split $p<x_1$, not exceptional: $\cS_p=\Sint_\iota$, by A2.2 with $\Lambda'=\emptyset$ summed over the $m$ lifts, the
collisions costing $m\coll_p(\emptyset)\le\loss_p$; (c) exceptional $p$: $\cS_p=Y^m\Sint_\iota+p^{j_p}\Sint_\iota$, $j_p=\lceil2mfa/p\rceil$, with
$Y$ a product of scaled Hecke operators at a ``full mark'' $\Lambda$ above $p$ (A4.3), its colength bounded by A4.4; (d) $p=N$: the
``up-integral'' forms, of colength $\le mfb\dim S_0$, with valuation $\ge-2mfb$. \emph{Thus at exceptional primes the divisibility is not
found on the original forms; it is repaired on the image of Hecke operators} (correcting the second expository paper, \S6.2).
\begin{itemize}
\item[A4.3] \emph{Hecke transfer through a lift} (\cref{IV:sec:A4}). For exceptional $p$, a full mark $\Lambda$ above $p$, and
$\fl\in\Lambda$, the scaled Hecke operator $Y_\fl=p^{A_\fl}T_{\fl,\fr_p}$ applied $m$ times on the source can be moved through the
chain, lift by lift, to data evaluated at neighbours, at a total cost $\le2\loss_p-\gain_p$ against the gain.
\item[A4.4] \emph{Elementary divisors of a Frobenius-twisted Hecke operator} (\cref{IV:sec:A44}). An abstract theorem: for the edge Hecke
operator $A$ of a parahoric of type $(\fr,k'-\fr)$ in $\GL_{k'}$ over an unramified local ring $W$ with residue field $\mathbb F_q$, acting on
forms of degree $n$ in each of the Frobenius-twisted letters, and any $\cO$-linear model $Y$ of $A$ on a lattice $\cM$:
$Y\cM\subset\cM$ and $[\cM:Y\cM+p^\mu\cM]\mid p^l$ with $l\le(3c_{\mathrm{div}}+\theta\mu)\cdot\#X\cdot\#I$, under size conditions
($2\fr\le k'$, $n^4\le q$, $(Lk'\log q/\theta)^5P^{3\fr}\le n$, with $L$ the number of letters; precise form in \cref{IV:thm:A44}). Applied (\cref{IV:cor:A44}) to one scaled
Hecke operator $Y_\fl$, $\fl$ in a marked set above an exceptional $p$, on the $\iota$-integral forms in $S_0$ (rank $k$, degree $a$), it gives
$[M:Y_\fl M+p^{j_0}M]\mid p^l$ with $l\le(12A_\fl/(mp)+j_0/(m^2f))\dim S_0$. The product over the $m$ copies and over $\fl\in\Lambda$, giving
colength $\le\loss_p\cdot\dim S_0$ for $Y^m\Sint_\iota+p^{j_p}\Sint_\iota$, is done in \cref{IV:sec:A4}.
\end{itemize}

\subsubsection*{A5. Size, period, level, short sources (\cref{IV:sec:A5})}
\begin{itemize}
\item[A5.1] \emph{One kernel at all conjugates.} For $\sigma\in\Aut(\C)$ and $j<m$, the $(j+1)$-st lift with the datum $\phi_j(x)$ and trivial
twist multiplies the Weyl norm (not squared) of $\sigma$-conjugate values by at most
$\exp\bigl(x^{50}+\frac12\sum_\tau\sum_{i<n_j}\sinfty(\mathrm{row}_i(\tau))\bigr)$.
\item[A5.2] \emph{The period constant} (Chowla--Selberg without $\Gamma$-values). There is $u\in\C^\times$, a unit at every $\iota$, with
$\operatorname{area}(\Lambda^\sigma)|\sigma(u)|^2=\frac{2\pi^2}{\sqrt d}e^{\gamma-\Re\frac{L'}{L}(1,\chi_K)}$ for all $\sigma\in\Aut(\C/K)$;
consequently the conjugate jet scale $\omega_0^\sigma$ (defined through the conjugate lattice, since $\sigma(\omega_0)$ has no meaning for a non-continuous $\sigma$) satisfies $|\sigma(\pi_M)\,\omega_0^\sigma|^2=M/\Omega$ for all $\sigma\in\Aut(\C/K)$.
\item[A5.3] \emph{Sizes add along the chain.} If $\Psi$ is a chain datum for the trivial twist and $\|\sigma\varphi(h)\|^2\le e^{B_0}$ for all
$h$, then $\|\sigma\,\Bl_1^\Psi\varphi(y)\|^2\le\exp\bigl(B_0+\MM-m\cdot\rem+2\sum_{p}\gain_p\log p+\EE\bigr)$ for all $y$.

\item[A5.4] \emph{The cancellation identity and the level.} (i) $\MM-m\cdot\rem+2\sum_p\gain_p\log p=m\#\Phi_a\smain+mk\sum_\tau\sinfty(\kappa(\tau))$.
(ii) With $\log N\ge\log N_-$ (Part~II, Definition~\xlab{def:data}, (L3)): $m(\sinfty(a)-\smain)-a\log N\le32\,a\log b$.
\item[A5.5] \emph{Short integral sources span.} $S$ is spanned by forms in $\Sint$ with $\|\sigma\varphi(h)\|^2\le e^{\EE}$ for all $\sigma,h$.
\item[A5.6] \emph{The good projection.} For $s\in\GG$, $z\mapsto|\GG|e_0sz$ preserves $\iota$-integrality of $c\,\Theta_\vartheta(z)$ ($c\in\C$)
and converts a pointwise bound $e^B$ for the squared conjugate norms of the values of $\Theta_1(z)$ into the bound $e^{x^{99}+B}$ for the
class sum $\|\Theta_1(|\GG|e_0sz)\|_\sigma^2$.
\end{itemize}

\subsubsection*{A6. Assembly (\cref{IV:sec:A6})}
Theorem~A from A3, A4.2, A5.3--A5.6 and the bound $\log\cB\le-\sum_p\gain_p\log p+\EE+b$.

\subsection{Dependencies}\label{IV:subsec:deps}
\[
\begin{array}{ccccccccc}
\text{A1.1}&\to&\text{A1.3}&\to&\text{A1.4}&\to&\text{A2.1}&\to&\text{A2.2}\\
&&\uparrow&&&&&&\downarrow\\
&&\text{A1.2}&&\text{A4.0}&\to&\text{A4.1}&\to&\text{A4.2(a,b)}\\
&&&&&&\text{A2.2}+\text{A4.4}&\to\text{A4.3}\to&\text{A4.2(c)}\\
&&&&&&&&\text{A4.2(d)}\\
\text{A5.2}&\to&\text{A5.1}&\to&\text{A5.3}&\leftarrow&\text{A5.4}&&\downarrow\\
&&&&\text{A3},\ \text{A5.5},\ \text{A5.6}&&\longrightarrow&&\text{A6}=\text{Theorem A}
\end{array}
\]
External: A1.2 and A5.2 use classical facts on $\wp$ and $\sigma$ \cite{Lang1987} and Kronecker's first limit formula
\cite[Ch.~I, \S1, Thm.~1, p.~13]{Siegel1961} (A5.2). Deuring's criterion for supersingular reduction, the Lubin--Tate and Honda theory of formal
groups and the main theorem of complex multiplication \cite[Thm.~5.4, p.~117]{Shimura1971} are related classical results, named for
attribution only and not used: the forms needed here are weaker and are proved in \cref{IV:gf:subsec:integrality} (the bound \ref{IV:C4}),
\cref{IV:lem:formalT} (the scaling) and \cref{IV:gf:CMtheta} (the Galois action on theta functions through one idele). A3 uses the Weil representation, theta lifts and the discrete-series branching of Part~III; A4.4 is
self-contained (linear algebra over finite fields and local rings). No result of Parts~V--VII is used.

\subsection{Organisation}
\cref{IV:sec:A1,IV:sec:A2} (local algebra and the count) and \cref{IV:sec:A5} (size) are the ``jets of CM theta functions'' part, shared
in spirit with the sharpness statement of Part~VI. \cref{IV:sec:A3} (seesaw) and \cref{IV:sec:A44} (elementary divisors) are the two long
proofs with no published counterpart. (The single step of A3, the transfer of a period of hook type under one global theta lift of a
cuspidal representation, is the hook-type case \cite[\S5.2, p.~148]{Wang2025} of Wang's \cite[Thm.~4.5, p.~145]{Wang2025}, the global analogue of Gomez--Zhu \cite[Thm.~1.1, pp.~800--801]{GomezZhu2014};
see the end of the introduction to \cref{IV:sec:A3}.) Each section opens with what it proves, why, what it uses and where it is used. The inputs from Part~III are listed in \cref{IV:rem:Ainherits}.
\section{A1. Local algebra at a non-split prime}\label{IV:sec:A1}
\providecommand{\IVo}{\mathfrak{o}}
\providecommand{\IVcp}{\mathbb{C}_p}
\providecommand{\IVIo}{I_p^{\circ}}
\providecommand{\IVcw}{c_{\varpi}}
\providecommand{\IVexp}{\operatorname{exp}}

\emph{What is proved.} Fix a prime $p$ that does not split in $K$. This section proves four facts about Taylor coefficients of
products of theta functions of an elliptic curve with complex multiplication by $\cO_K$, read $p$-adically:
a congruence between the embeddings of $E$ at a place and at its partners (\cref{IV:prop:A11}); a normal form for the theta
function of one curve after the change of variable $z\mapsto\varpi z$, in which all the non-integrality is one exponential of an
explicit series (\cref{IV:thm:A12}); the same normal form for products of theta functions along a tight frame, in which the
exponent becomes a series in the \emph{couplings} $\Gamma_e$ between a place and its partners (\cref{IV:thm:A13}); and the fact
that the data entering the kernels of the upper chain are such products (\cref{IV:prop:A14}).

\emph{Why it is needed.} The divisibility of Theorem~A is produced here. The jets counted in \cref{IV:sec:A2} are jets of the series
of \cref{IV:thm:A13}; the ramp $s_p$ of the opening is what survives of the rate $\gamma_p=\frac1{p-1}-\rho_p$ of the one-variable model
(see the Introduction; second expository paper, \S5.1) after the coupling $\Gamma_e$ has been paid for. The partner congruence is the reason why exactly the
exponents $e$ with $\chi_K(p^e)\neq1$ occur, i.e.\ why the weight $1-\chi_K$ appears in the prime sums.

\emph{What it uses.} The definition of $E$, $\Phi$ and the action of $(\Z/q_1)^\times$ (Part~II); classical facts on the curve: the
Weierstrass functions, the bound ``the reduction of multiplication by $\pi_p$ has inseparable degree $\le q_p$'' (proved in
\cref{IV:gf:lem:insep}; it is weaker than Deuring's criterion for supersingular reduction, which is not used), and the integrality of $\theta(\xi z)/\theta(z)^{\xi\bar\xi}$ on the formal group (\cref{IV:prop:A12inputs}); for \cref{IV:prop:A14}
the Heisenberg operators of Part~III (Definition~\xlab{p3:def:weilrep}), the integral vacuum (\cref{IV:def:standard}) and the jet scale of \cref{IV:thm:A52}.

\emph{Main idea.} Frobenius $x\mapsto x^p$ is additive modulo $p$. On one curve, it turns the isogeny $\pi_p$ of degree $q_p$ into
the congruence $\theta(\pi_pz)\equiv\theta(z)^{q_p}$ modulo $\pi_p$; taking logarithms, isolating the degrees $\equiv p+1$ modulo
$q_p-1$ and solving the resulting functional equation degree by degree in the Lubin--Tate parameter gives the exponent. On products,
Frobenius turns the sum over the frame of $(u^\dagger z)^{p^e}(u^\dagger z)$ into the coupling $\Gamma_e$, because the $p^e$-th power of an
embedding at $\tau$ is, modulo $\pi_p$, the complex conjugate of the embedding at the partner $-p^e\cdot\tau$.

\emph{Where it is used.} \cref{IV:thm:A13,IV:prop:A14} are the input of the count \cref{IV:thm:A21}, hence of \cref{IV:thm:A22} and of
the divisibility \cref{IV:thm:A42}(b,c). \cref{IV:prop:A14} also gives integrality of the kernels at split and large primes
(\cref{IV:thm:A42}(a)) and the description of the data used for sizes (\cref{IV:prop:A51}). The normal form is shared with the
sharpness statement of Part~VI. Mechanism served: \emph{divisibility}.

\subsection{Conventions at a prime}\label{IV:subsec:A1conv}
Throughout this section $p$ is a prime with $\chi_K(p)\ne1$. Since $d\equiv7\bmod8$, the prime $2$ splits in $K$, so $p$ is odd. Every
prime dividing $q_1$ splits in $K$ (Part~II, Lemma~\xlab{lem:parameters}(c) and \S\xlab{subsec:field}: the primes dividing $q_1$ are those dividing $q_0$),
so $p\nmid q_1$, and $-p^e$ is a unit modulo $q_1$ for every $e\ge0$.

We fix an isomorphism of fields $\iota\colon\C\to\IVcp$, where $\IVcp$ is the completion of an algebraic closure of $\Q_p$; it
corresponds to a place $\iota=(p,j)$ of the opening. We write $\IVo$ for the valuation ring of $\IVcp$, $\mathfrak m$ for its maximal
ideal, $v$ for the valuation with $v(p)=1$, and we read every complex number in $\IVcp$ through $\iota$ without writing $\iota$.
A power series (in any number of variables) is \emph{integral} if its coefficients lie in $\IVo$. For $\pi\in\IVo$ and integral
series $F,G$ we write $F\equiv G\pmod\pi$ if $F-G\in\pi\,\IVo[[z]]$. Besides the table of the opening we use
\[
\rho_p=\frac{v(\pi_p)}{q_p-1}=\begin{cases}\frac1{p^2-1}&p\text{ inert},\\[2pt]\frac1{2(d-1)}&p=d,\end{cases}\qquad
\gamma_p=\frac1{p-1}-\rho_p,\qquad
\IVIo=\begin{cases}I_p=\{e\ \text{odd}\}&p\text{ inert},\\ \{0\}\cup I_d=\{e\ge0\}&p=d.\end{cases}
\]
For $\varpi\in\IVcp$ put $\IVcw=\varpi^{p+1}/p$. If $v(\varpi)=\rho_p$, then
\begin{equation}\label{IV:eq:cwpi}
v(\IVcw\,\pi_p)=(p+1)\rho_p-1+v(\pi_p)=\frac1{p-1}
\end{equation}
in both cases (inert: $\frac{p+1}{p^2-1}=\frac1{p-1}$; $p=d$: $\frac{d+1}{2(d-1)}-\frac12=\frac1{d-1}$). In particular $v(\IVcw)<0$: the
exponential below is genuinely non-integral.

\begin{lemma}[\NumberTag{ALG}\enspace two facts on exponentials]\label{IV:lem:expint}
Let $G$ be an integral series without constant term, in any number of variables.
\begin{enumerate}[label=(\roman*)]
\item If $a\in\IVcp$ and $v(a)\ge\frac1{p-1}$, then $\exp(aG)$ is integral and $\equiv1$ modulo $\mathfrak m$ in positive degrees.
\item If $m\in\N$ is prime to $p$ and $F=1+F_+$ with $F_+$ an element of a closed subring $A\subset\IVo[[z]]$ without constant
term, then $F^{1/m}:=\sum_{n\ge0}\binom{1/m}{n}F_+^n\in A$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The coefficients of $(aG)^n/n!$ have valuation $\ge nv(a)-v(n!)\ge\frac n{p-1}-\frac{n-1}{p-1}>0$, by Legendre's formula
$v(n!)=\sum_{i\ge1}\lfloor n/p^i\rfloor$ (count, for each $i$, the multiples of $p^i$ up to $n$; \cite[Ch.~2, Exercise~6, p.~26]{IrelandRosen1990}), equivalently $v(n!)=(n-s_p(n))/(p-1)$, $s_p(n)\ge1$ the digit sum (if $n=\sum_ja_jp^j$ with digits $a_j$, then $\lfloor n/p^i\rfloor=\sum_{j\ge i}a_jp^{j-i}$, and $\sum_{i=1}^{j}p^{j-i}=(p^j-1)/(p-1)$). (ii) $\binom{1/m}n\in\Z_p$ since $1/m\in\Z_p$; the series converges because
$F_+^n$ has order $\ge n$.
\end{proof}

\subsection{The partner congruence}\label{IV:subsec:A11}
We identify $\Phi$ with the set of embeddings $\tau\colon E\to\C$ extending the fixed embedding of $K$; for $\nu\in\Z$ prime to $q_1$ let
$\sigma_\nu\in\Gal(E/K)$ be the automorphism with $\sigma_\nu(\zeta)=\zeta^\nu$ ($\zeta=\zeta_{q_1}$), and $\nu\cdot\tau=\tau\circ\sigma_\nu$.
This is the action of the opening. The \emph{partner} of $\tau$ at $e$ is $-p^e\cdot\tau=\tau\circ\sigma_{-p^e}$.

\begin{proposition}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace partner congruence]\label{IV:prop:A11}
Let $p$ be non-split and $e\in\IVIo$. For every $\tau\in\Phi$ and every $\xi\in E$ that is integral at all primes above $p$,
\[
\tau(\xi)^{p^e}\equiv\overline{(-p^e\cdot\tau)(\xi)}\pmod{\pi_p}\quad\text{and}\quad
\overline{\tau(\xi)}^{\,p^e}\equiv(-p^e\cdot\tau)(\xi)\pmod{\pi_p}
\]
in $\IVo$.
\end{proposition}
\begin{proof}
First let $\xi\in\cO_E$. Both $\xi\mapsto\tau(\xi)^{p^e}$ and $\xi\mapsto\overline{(-p^e\cdot\tau)(\xi)}$ are ring homomorphisms
$\cO_E\to\IVo/\pi_p\IVo$: the first because $\pi_p\mid p$, so that $x\mapsto x^p$ is a ring endomorphism of $\IVo/\pi_p\IVo$. Since $2$
is a unit at $p$, $\cO_E\otimes\Z_{(p)}$ is generated as a ring over $\Z_{(p)}$ by $\zeta$ and $\sqrt{-d}$ (indeed $\cO_E=\Z[\frac{1+\sqrt{-d}}2,\zeta]$,
the formal proof), so it suffices to compare the two maps on $\zeta$ and $\sqrt{-d}$.
On $\zeta$: $\overline{(-p^e\cdot\tau)(\zeta)}=\overline{\tau(\zeta)^{-p^e}}=\tau(\zeta)^{p^e}$, since $|\tau(\zeta)|=1$; the two sides are
equal. On $\sqrt{-d}$: both embeddings are the identity on $K$, so we must show $(\sqrt{-d})^{p^e}\equiv-\sqrt{-d}\pmod{\pi_p}$. If
$p=d$ both sides are $\equiv0$ modulo $\pi_d=\sqrt{-d}$ (for $e\ge0$; for $e=0$ use $\sqrt{-d}\equiv-\sqrt{-d}$). If $p$ is inert,
$(\sqrt{-d})^{p^e}=\sqrt{-d}\,(-d)^{(p^e-1)/2}$ and, by Euler's criterion \cite[Prop.~5.1.2(a), p.~51]{IrelandRosen1990} and quadratic reciprocity \cite[Ch.~5, \S2, Thm.~1, p.~53]{IrelandRosen1990} ($d\equiv3\bmod4$),
$(-d)^{(p-1)/2}\equiv\bigl(\frac{-d}p\bigr)=\bigl(\frac pd\bigr)=\chi_K(p)=-1\pmod p$; hence
$(-d)^{(p^e-1)/2}=\bigl((-d)^{(p-1)/2}\bigr)^{1+p+\dots+p^{e-1}}\equiv(-1)^{e}=-1$ for odd $e$. This proves the first congruence for
$\xi\in\cO_E$. For $\xi$ integral above $p$ write $\xi=\beta/N$ with $\beta\in\cO_E$ and $N\in\N$ prime to $p$; then
$N^{p^e}\equiv N\pmod p$ and $N$ is a unit, so the congruence for $\beta$ gives it for $\xi$. The second congruence is the first
for $\bar\xi$ (which is integral above $p$ as well), conjugated, using $\overline{\tau(\bar\xi)}=\tau(\xi)$ (as $E$ is a CM field).
\end{proof}

\begin{remark}
Compare the second expository paper's ``why odd powers''. The congruence fails for even $e$ at an
inert prime: then $(\sqrt{-d})^{p^e}\equiv+\sqrt{-d}$. This is the only place where $\chi_K(p^e)=-1$ enters the divisibility.
The formal proof has the first congruence for $\xi\in\cO_E$ and the second for $\xi$ integral above $p$.
\end{remark}

\subsection{The CM curve and its theta function}\label{IV:subsec:A1curve}
Part~III does not define the elliptic curve; we fix it here, in the normalisation of the formal proof.

\begin{definition}[CM lattice, $\theta$, $x$, $y$]\label{IV:def:CMlattice}
A \emph{CM lattice} is a lattice $\Lambda\subset\C$ with $\cO_K\Lambda\subset\Lambda$, a point $t\in\C$ with $2t\in\Lambda$, $t\notin\Lambda$,
such that $\omega t\notin\Lambda$ and $\bar\omega t\notin\Lambda$ for $\omega=\frac{1+\sqrt{-d}}2$ (so $t$ is the $2$-torsion point that is
not killed by either prime above $2$), scaled so that $\wp''(t)=2$, and a number $a_1$ with $a_1^2=12\wp(t)$. Let
$H(l,z)=\pi\bar lz/\operatorname{area}(\Lambda)$ and let $\sigma_\Lambda$ be the sigma function of $\Lambda$ normalised as the odd theta function for
$H$ with $\sigma_\Lambda'(0)=1$ (it differs from Weierstrass' sigma function by a factor $\exp(cz^2)$). Then:
\begin{itemize}
\item $x(z)=\wp(z+t)-\wp(t)$ and $y(z)=\frac12\bigl(\wp'(z+t)-a_1x(z)\bigr)$ satisfy $y^2+a_1xy=x^3+x$; $x=z^2+O(z^4)$ is even,
$y=z+O(z^2)$; $x'^2=x(4x^2+a_1^2x+4)$ and $y'=1+3x^2-a_1y$.
\item $\theta$ is the translate of $\sigma_\Lambda$ by $t$, twisted and normalised to $\theta(0)=1$: the unique theta function for $(\Lambda,H)$ with
the multiplier $\chi$ of \cref{IV:gf:lem:analytic}(ii) such that $\sigma_\Lambda^2=x\,\theta^2$ and $\theta(0)=1$. It is even, its zeros are
simple and lie on $t+\Lambda$.
\item $g=-\log\theta$ is the even power series with $g(0)=0$; $g''=g''(0)+x$ (differentiate the addition formula twice).
\end{itemize}
For $m\ge0$, a \emph{section of degree $m$} is an entire function $f$ with $f(z+l)=\chi(l)^m e^{mH(l,z)+mH(l,l)/2}f(z)$ ($l\in\Lambda$), where
$\chi$ is the multiplier of $\theta$. For $\xi\in\cO_K\smallsetminus0$, $z\mapsto\theta(\xi z)$ is a section of degree $\xi\bar\xi$
(\cref{IV:gf:lem:sections}(iii) with $a=\xi$, $\Lambda'=\Lambda$).
\end{definition}

Fix a non-split $p$. Let $\IVo[[y]]$ be the ring of series $F(y(z))$, $F\in\IVo[[X]]$, viewed inside $\IVcp[[z]]$ ($y$ has linear term $z$,
so $F\mapsto F(y)$ is injective). Let $q=q_p$.

\begin{proposition}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace inputs on one curve]\label{IV:prop:A12inputs}
Let $p$ be non-split and $\Lambda$ a CM lattice.
\begin{enumerate}[label=(Ell\arabic*)]
\item\label{IV:C1} $a_1\in\IVo$; hence $x\in\IVo[[y]]$ and $\IVo[[y]]$ is stable under $\frac{\dd}{\dd z}$.
\item\label{IV:C2} Let $\mathcal N_p\subset\IVcp^2$ be the closure of $\{(\xi,\xi\bar\xi):\xi\in\cO_K\}$. For $(\delta,s)\in\mathcal N_p$:
$y(\delta z)\in\IVo[[y]]$ and $\exp\bigl(s\,g(z)-g(\delta z)\bigr)\in\IVo[[y]]$. (For $\delta=\xi\in\cO_K$ the second series is
$\theta(\xi z)/\theta(z)^{\xi\bar\xi}$.)
\item\label{IV:C3} If $\zeta\in\IVcp$ and $\zeta^{q-1}=1$, then $(\zeta,\zeta^{p+1})\in\mathcal N_p$.
\item\label{IV:C4} (cf.\ Deuring) The reduction modulo $\mathfrak m$ of $y(\pi_pz)\in\IVo[[y]]$, as a series in $y$, has order at most $q$.
\item\label{IV:C5} $\sqrt{-d}\,g''(0)\in\IVo$.
\item\label{IV:C6} $\theta(\pi_pz)=\theta(z)^{q}R(x(z))$ for a polynomial $R\in\IVcp[X]$ with $2\deg R<q$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proofs and sources]
\ref{IV:C1}: given $a_1\in\IVo$, the equation $x=y^2+a_1xy-x^3$ has a unique solution $x\in y^2\IVo[[y]]$ by successive approximation
(the right side raises the $y$-order of a difference), and it is the Taylor series of $x$ since $x=z^2+\dots$ solves the same equation;
then $\frac{\dd}{\dd z}F(y)=F'(y)(1+3x^2-a_1y)$. \ref{IV:C3}: the Teichm\"uller lift $\zeta$ generates the residue field
$\mathbb F_q$ of $\cO_{K,p}$; choose $\xi_n\in\cO_K$ with $\xi_n\to\zeta$ $p$-adically. The nontrivial automorphism of $K_p$ acts on
residue fields as $x\mapsto x^p$ if $p$ is inert and trivially if $p=d$, so $\bar\xi_n\to\zeta^p$, resp.\ $\to\zeta=\zeta^p$ (as $\zeta^{p-1}=1$);
in both cases $\xi_n\bar\xi_n\to\zeta^{p+1}$.
\ref{IV:C6}: $\theta(\pi_pz)/\theta(z)^q$ is an even elliptic function (both are sections of degree $q=\pi_p\bar\pi_p$ for the same
multiplier) whose poles lie on the zeros $t+\Lambda$ of $\theta$, of order $\le q$; such a function is a polynomial in $x$ (which has a double pole
at $t$) of degree $\le q/2$, and $q$ is odd.
\ref{IV:C1}: $a_1\in\IVo$ is \cref{IV:gf:lem:a1}, which rests on the unit property \ref{IV:CM3} of the discriminant $a_1^4-64$ (good reduction of the
Weierstrass model $y^2+a_1xy=x^3+x$ at every place), proved in \cref{IV:subsec:A52} independently of this section; the rest of \ref{IV:C1} was shown above.
\ref{IV:C2}: for $\xi\in\cO_K\smallsetminus0$, multiplication by $\xi$ maps $\Lambda$ into itself with index $N=\xi\bar\xi$, so \cref{IV:gf:lem:isog}(i) (with
$\Lambda'=\Lambda$, $a=\xi$) gives $y(\xi z)\in\IVo[[y]]$ and $\theta(\xi z)=\theta(z)^{\xi\bar\xi}R$ with $R\in\IVo[[y]]$; as $\theta=\exp(-g)$ as power series,
$\exp(\xi\bar\xi g(z)-g(\xi z))=\theta(\xi z)/\theta(z)^{\xi\bar\xi}=R$. For $\xi=0$ both series are trivially in $\IVo[[y]]$ ($y(0)=0$, $\exp(0)=1$). For
general $(\delta,s)\in\mathcal N_p$: every coefficient of $y(\delta z)$ is a polynomial in $\delta$, and every coefficient of $\exp(s\,g(z)-g(\delta z))$ is a
polynomial in $(\delta,s)$ (the exponent has no constant term); so both series depend continuously on $(\delta,s)$, coefficientwise, and they lie in
$\IVo[[y]]$ on the dense subset $\{(\xi,\xi\bar\xi)\}$ of $\mathcal N_p$. By \cref{IV:gf:lem:closure} they lie in $\IVo[[y]]$ on all of $\mathcal N_p$.
\ref{IV:C4}: $\pi_p\in\cO_K$ and $\pi_p\bar\pi_p=q$ for non-split $p$ ($p\cdot p=p^2$ if $p$ is inert, $\sqrt{-d}\cdot\overline{\sqrt{-d}}=d$ if $p=d$); the order in
question is $o(\pi_p)$ of \cref{IV:gf:lem:insep}, which is $\le q$. (Deuring's criterion, in the form \cite[Ch.~13, \S4, Thm.~12, p.~182]{Lang1987}: for a CM curve with non-degenerate reduction at a place
above $p$, the reduction is supersingular if and only if $p$ ramifies or stays prime in $K$. It is not
used: only the weaker bound $o(\pi_p)\le q$ is needed, and \cref{IV:gf:lem:insep} proves it directly from the integrality of torsion values.)
\ref{IV:C5}: let $\xi\in\cO_K$ and $R=\exp(\xi\bar\xi g-g(\xi z))=F_0(y)\in\IVo[[y]]$ as above. Since $g$ is even with $g(0)=0$, $g=g_2z^2+O(z^4)$ with
$g_2=g''(0)/2$, and $R=1+\xi(\bar\xi-\xi)g_2z^2+O(z^3)$. As $y=z+O(z^2)$, the coefficient of $z$ in $R$ is the coefficient $f_1$ of $X$ in $F_0$, so $f_1=0$, and
then the coefficient of $z^2$ is the coefficient $f_2\in\IVo$ of $X^2$. Hence $\xi(\bar\xi-\xi)g_2\in\IVo$. For $\xi=\bar\omega_K$ and $\xi=\omega_K$ this gives
$\bar\omega_K\sqrt{-d}\,g_2$ and $-\omega_K\sqrt{-d}\,g_2$ in $\IVo$; their difference is $\sqrt{-d}\,g_2$ ($\omega_K+\bar\omega_K=1$). So
$\sqrt{-d}\,g''(0)=2\sqrt{-d}\,g_2\in\IVo$.
All of this holds at every place over every prime $p$, as used in \cref{IV:lem:formalTall}.
 \end{proof}

\subsection{Integrality on the CM curve}\label{IV:gf:subsec:integrality}
\emph{What is proved.} For a CM lattice $\Lambda$ (\cref{IV:def:CMlattice}) and every place $\iota\colon\C\to\IVcp$ over every prime $p$ (split or not,
$p=2$ allowed): the values of $\theta$ and $\sigma_\Lambda$ at torsion points, suitably twisted, are integral and never both in $\mathfrak m$
(\cref{IV:gf:lem:torsval}); a theta function of degree $m$ with integral torsion values has its Taylor series in $\theta^m\,\IVo[[y]]$
(\cref{IV:gf:prop:principle}); hence pull-backs of $\theta$ and $y$ along isogenies are integral, and so is the multiplier of an isogeny
(\cref{IV:gf:lem:isog}); and the order of $y(\alpha z)$ in $y$ modulo $\mathfrak m$ is at most $\alpha\bar\alpha$ (\cref{IV:gf:lem:insep}).
\emph{Why.} These are the inputs \ref{IV:C1}, \ref{IV:C2}, \ref{IV:C4}, \ref{IV:C5} of \cref{IV:prop:A12inputs} and the inputs (i), (ii) of
\cref{IV:lem:torsion}. \emph{What it uses.} Classical facts on $\wp$ and $\sigma$ (Lang), and the unit property \ref{IV:CM3} of $a_1^4-64$, proved in
\cref{IV:subsec:A52} by an argument independent of this subsection. \emph{Idea.} Doubling acts on the pair $(\theta^2,\sigma^2)$ of twisted values
by two quartic forms that have no common zero modulo $\mathfrak m$, because $a_1^4-64$ is a unit; so it raises the norm of the pair to the fourth
power, and periodicity forces the norm to be one. At the points $t/2^i$ these values are units and the $x$-coordinates are pairwise
incongruent, which allows Lagrange interpolation of a theta function written as $\theta^m(P_0(x)+yP_1(x))$. In the literature the
corresponding facts are stated for Siegel functions $g_a$ (Klein forms times $\eta^2$, \cite[Ch.~2, \S1, p.~29]{KubertLang1981}): if $a$ has exact denominator $N$, then $g_a^{12N}$ is a unit
over $\Z$ in the modular function field of level $N$ when $N$ is composite, and a unit after inverting $p$ when $N$ is a power of $p$
\cite[Ch.~2, Thm.~2.2, p.~37]{KubertLang1981}; their values at CM points, the Siegel--Ramachandra invariants $g_{\mathfrak f}(C)$ of the ray class
field of conductor $\mathfrak f$, are units when the least positive integer in $\mathfrak f$ is composite \cite[Ch.~11, Thm.~1.2, p.~236]{KubertLang1981}
(after Siegel, Ramachandra and Robert, \cite[Ch.~11, p.~233]{KubertLang1981}). We do not use these results. What is changed here: the functions are
$\theta$ and $\sigma_\Lambda$ in the normalisation of \cref{IV:def:CMlattice} ($\wp''(t)=2$, not the normalisation through the discriminant
function), the statement is the pair statement $\max(|\theta[u]|,|\sigma[u]|)=1$ at every place, including the places above $2$ and torsion points of
prime-power order, and it is proved in \cref{IV:gf:lem:torsval} by the doubling argument below from the unit property \ref{IV:CM3}.
The doubling argument is the usual one for points of finite order of a map with good reduction (as in local height theory). \Cref{IV:gf:prop:principle,IV:gf:lem:isog} replace the standard facts that the
formal group of a Weierstrass model with good reduction is integral and that isogenies act on it by integral power series;
those facts are not used, and no reduction theory enters.

\emph{Conventions.} Throughout, $(\Lambda,t,a_1)$ is a CM lattice as in \cref{IV:def:CMlattice} (which is a normalised CM lattice in the sense of
\cref{IV:def:cmlattice}), $A=\operatorname{area}(\Lambda)$, $H(l,z)=\pi\bar lz/A$, and $E(u,v)=\Im(\bar uv)/A$. Write $\sigma=\sigma_\Lambda$,
$e=\wp(t)$, $\omega=\omega_K=\frac{1+\sqrt{-d}}2$. A point $u\in\C$ is \emph{torsion} if $ku\in\Lambda$ for some $k\in\N$. For a function $f$ declared
to have degree $n\in\N_0$ and $u\in\C$ the \emph{twisted translate} is $T^n_uf(z)=e^{-n(H(u,z)+H(u,u)/2)}f(z+u)$ ($T_u=T^1_u$ is the twisted
translate of \cref{IV:def:standard}), and the \emph{torsion value} is
\[
f[u]:=(T^n_uf)(0)=e^{-n\pi|u|^2/(2A)}f(u).
\]
Fix a prime $p$ and a place $\iota\colon\C\to\IVcp$; we write $|c|$ for the absolute value of $\iota(c)$, call $c$ \emph{integral} if $|c|\le1$ and
a \emph{unit} if $|c|=1$; $\IVo[[y]]$ is defined as before \cref{IV:prop:A12inputs}, for this $p$ and $\iota$.

\begin{lemma}[\GeometryTag{GEO}\,\AnalysisTag{ANA}\enspace analytic facts]\label{IV:gf:lem:analytic}
The analytic functions satisfy the following properties.
\begin{enumerate}[label=(\roman*)]
\item $E(l,m)\in\Z$ for $l,m\in\Lambda$, and $\sigma(z+l)=\psi(l)e^{H(l,z)+H(l,l)/2}\sigma(z)$ for $l\in\Lambda$, where $\psi(l)=1$ if $l/2\in\Lambda$ and
$\psi(l)=-1$ otherwise; $\psi(l+m)=\psi(l)\psi(m)(-1)^{E(l,m)}$.
\item $\theta(z)=e^{-H(t,z)}\sigma(z+t)/\sigma(t)$, and $\theta(z+l)=\chi(l)e^{H(l,z)+H(l,l)/2}\theta(z)$ for $l\in\Lambda$ with
\[
\chi(l)=(-1)^{n(l)},\qquad n(l)=\frac{|l|^2\sqrt d}{2A}\in\Z .
\]
\item $x(z)x(z+t)=1$, $\sigma^2=x\theta^2$, and $c_0^4=1$ for $c_0=e^{-H(t,t)/2}\sigma(t)$.
\item $x'^2=x(4x^2+a_1^2x+4)$, $y^2+a_1xy=x^3+x$, $y(z)-y(-z)=x'(z)$; $x=z^2+O(z^4)$ is even, $y=z+O(z^2)$; $x$ and $y$ have poles of order $2$ and
$3$ at the points of $t+\Lambda$, and no other poles.
\item $\theta(z+w)\theta(z-w)=\theta(z)^2\theta(w)^2-\sigma(z)^2\sigma(w)^2$ for all $z,w$; in particular $\theta(2z)=\theta(z)^4-\sigma(z)^4$. Moreover
$\sigma(2z)=x'(z)\theta(z)^4$ and $\sigma(2z)^2=\theta^2\sigma^2(4\theta^4+a_1^2\theta^2\sigma^2+4\sigma^4)(z)$.
\item $G=y\theta^3$ extends to an entire function, and $G^2+a_1\theta\sigma^2G=\sigma^6+\theta^4\sigma^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $\Lambda=\Z\omega_1+\Z\omega_2$, then $\Im(\bar\omega_1\omega_2)=\pm A$, and $E$ is $\Z$-bilinear, so $E(\Lambda,\Lambda)\subset\Z$. Let $\sigma^{\mathrm W}$ be
Weierstrass' sigma function, with quasi-periods $\eta(l)$; by \cite[Ch.~18, \S1, Thm.~1, p.~241]{Lang1987},
$\sigma^{\mathrm W}(z+l)=\psi(l)e^{\eta(l)(z+l/2)}\sigma^{\mathrm W}(z)$ with $\psi$ as stated. By Legendre's relation (ibid., p.~241--242; with Lang's convention $\Im(\omega_1/\omega_2)>0$, \cite[Ch.~1, \S1, p.~5]{Lang1987}) the
$\R$-linear map $l\mapsto\eta(l)-\pi\bar l/A$ is $\C$-linear, $=\kappa l$; then $\sigma(z)=e^{-\kappa z^2/2}\sigma^{\mathrm W}(z)$ is the odd theta function of
\cref{IV:def:CMlattice} with $\sigma'(0)=1$, and the stated law follows ($\eta(l)(z+l/2)-\kappa(lz+l^2/2)=\pi\bar l(z+l/2)/A$). The rule for $\psi$:
by definition $\psi$ depends only on the class of $l$ in the $\mathbb F_2$-plane $\Lambda/2\Lambda$, on which $E\bmod2$ is the non-degenerate alternating
form; if $l$ or $m$ lies in $2\Lambda$, or $l\equiv m$, both sides agree trivially, and if $l,m,l+m$ are the three non-zero classes, the left side is
$-1$ and $E(l,m)$ is odd.

(ii) The formula for $\theta$ is its definition (the normalised twisted translate $T_t\sigma/(T_t\sigma)(0)$). Then, using (i),
$\theta(z+l)=\psi(l)e^{H(l,t)-H(t,l)}e^{H(l,z)+H(l,l)/2}\theta(z)$, and $H(l,t)-H(t,l)=2\pi iE(l,t)$, so $\chi(l)=\psi(l)(-1)^{E(l,2t)}$ ($2t\in\Lambda$).
Hence $\chi(l+m)=\chi(l)\chi(m)(-1)^{E(l,m)}$. By (i) with $m=2t$ (where $\psi(2t)=-1$), $\chi(l)=-\psi(l+2t)$: so $\chi(l)=1$ unless
$t+l/2\in\Lambda$. Let $b\in\{\omega,\bar\omega\}$ and $l\in\Lambda$. If $x=t+bl/2\in\Lambda$, then $(1-b)x-\frac{b\bar b}2l=(1-b)t=\bar bt$ (use $b+\bar b=1$)
would lie in $\Lambda$, because $\frac{b\bar b}2=\frac{1+d}8\in\Z$; this contradicts $\bar bt\notin\Lambda$. So $\chi(bl)=1$, and
$\chi(l)=\chi(\omega l+\bar\omega l)=(-1)^{E(\omega l,\bar\omega l)}$. Finally $E(\omega l,\bar\omega l)=|l|^2\Im(\bar\omega^2)/A=-|l|^2\sqrt d/(2A)$, since
$\bar\omega^2=\bar\omega-\omega\bar\omega$; it is an integer by (i), as $\omega l\in\Lambda$.

(iii) Let $e_2,e_3$ be the values of $\wp$ at the other points of order two, so that $e+e_2+e_3=0$ and $(e-e_2)(e-e_3)=\wp''(t)/2=1$
(\cite[Ch.~1, \S2, Thm.~5, p.~11]{Lang1987}; $\wp''=6\wp^2-g_2/2$). The function $(\wp(w)-e)(\wp(w+t)-e)$ is elliptic; at $w\in\Lambda$ the double pole
of $\wp(w)$ meets the double zero of $\wp(w+t)-e=\frac12\wp''(t)w^2+O(w^3)$, and symmetrically at $w\in t+\Lambda$; so it is entire, hence constant
\cite[Ch.~1, \S1, p.~6]{Lang1987}, equal to $\lim_{w\to0}w^{-2}\cdot\frac12\wp''(t)w^2=1$. With $w=z+t$ this is $x(z)x(z+t)=1$. Next,
\cite[Ch.~18, \S1, Thm.~2, p.~243]{Lang1987} gives $\wp(w)-\wp(a)=-\sigma(w+a)\sigma(w-a)/(\sigma(w)^2\sigma(a)^2)$; it holds for $\sigma=\sigma_\Lambda$ as well,
since the factors $e^{-\kappa z^2/2}$ cancel ($(w+a)^2+(w-a)^2=2w^2+2a^2$). With $a=t$, $w=z+t$, (i) for $l=2t$ and (ii):
$x(z)=c_0^{-4}\sigma(z)^2/\theta(z)^2$ and, in the same way, $x(z+t)=\theta(z)^2/\sigma(z)^2$. Multiplying, $c_0^{-4}=1$, and then $\sigma^2=x\theta^2$.

(iv) $x'(z)=\wp'(z+t)$ and $\wp'^2=4\prod_i(\wp-e_i)=4x(x+e-e_2)(x+e-e_3)=4x(x^2+3ex+1)$; with $a_1^2=12e$ this is the first identity. Then
$y^2+a_1xy=\frac14(x'^2-a_1^2x^2)=x^3+x$. As $\wp'$ is odd and $2t\in\Lambda$, $\wp'(-z+t)=-\wp'(z+t)$, whence $y(z)-y(-z)=x'(z)$. $x$ is even,
$x(0)=x'(0)=0$ and $x''(0)=\wp''(t)=2$; $y(0)=0$, $y'(0)=\frac12\wp''(t)=1$. The poles come from those of $\wp(z+t)$, $\wp'(z+t)$.

(v) Lang's Theorem~2 at $(z+t,w)$, rewritten with (i), (ii) as in (iii), gives
$\theta(z+w)\theta(z-w)=\theta(z)^2\sigma(w)^2(\wp(w)-\wp(z+t))$ for $z+t,w\notin\Lambda$. Here $\wp(w)-\wp(z+t)=x(w+t)-x(z)$ (as $\wp(w)=\wp(w+t+t-2t)$),
and $\sigma(w)^2x(w+t)=\sigma(w)^2/x(w)=\theta(w)^2$, $\theta(z)^2x(z)=\sigma(z)^2$ by (iii). This is the addition formula off a discrete set, hence
everywhere; put $w=z$ and use $\theta(0)=1$. Letting $a\to w$ in Lang's Theorem~2 divided by $w-a$ (and $\sigma(h)=h+O(h^3)$) gives the duplication
formula $\sigma(2w)=-\wp'(w)\sigma(w)^4$. At $w=z+t$, with (i) for $l=2t$, $\sigma(z+t)=\sigma(t)e^{H(t,z)}\theta(z)$ and (iii), it becomes
$\sigma(2z)=c_0^4x'(z)\theta(z)^4=x'\theta^4$. Squaring and using (iv) and $\sigma^2=x\theta^2$ gives the last identity.

(vi) $\theta$ has simple zeros exactly on $t+\Lambda$ (\cref{IV:def:CMlattice}), where $y$ has poles of order three. The identity is
$\theta^6(y^2+a_1xy)=\theta^6(x^3+x)$ rewritten with $x\theta^2=\sigma^2$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace sections]\label{IV:gf:lem:sections}
The sections have the following properties.
\begin{enumerate}[label=(\roman*)]
\item $\theta$, $\sigma^2$ and $G$ are sections of degrees $1,2,3$ (in the sense of \cref{IV:def:CMlattice}), and products of sections of degrees
$m,m'$ are sections of degree $m+m'$.
\item Every section $f$ of degree $m$ satisfies, off $t+\Lambda$, $f=\theta^m\bigl(P_0(x)+yP_1(x)\bigr)$ for polynomials $P_0,P_1$ with $2\deg P_0\le m$,
$2\deg P_1+3\le m$; if $f$ is even, then $P_1=0$. Conversely, for $2i+3\epsilon\le m$, $\epsilon\in\{0,1\}$, $\theta^mx^iy^\epsilon$ extends to the
section $\theta^{m-2i-3\epsilon}\sigma^{2i}G^\epsilon$ of degree $m$.
\item Let $(\Lambda',t',a_1')$ be a second CM lattice, with area $A'$ and multiplier $\chi'$, and $a\in\C^\times$ with $a\Lambda\subset\Lambda'$; put
$N=|a|^2A/A'=[\Lambda':a\Lambda]\in\N$. If $f$ is a section of degree $k$ for $\Lambda'$, then $z\mapsto f(az)$ is a section of degree $kN$ for $\Lambda$.
\item If $\delta\in\cO_K\smallsetminus0$, $N=\delta\bar\delta$ and $\delta u\in\Lambda$, then $z\mapsto(T_u\theta)(\bar\delta z)$ is a section of degree $N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $\theta$ this is \cref{IV:gf:lem:analytic}(ii); $\sigma^2$ has the factor $\psi^2=1=\chi^2$; $G=y\theta^3$ with $y$ elliptic and $\chi^3=\chi$. Products:
the factors multiply. (ii) $\varphi=f/\theta^m$ is elliptic (same factor of automorphy) with poles only on $t+\Lambda$, of order $\le m$. If the pole
order $k$ at $t$ is $\ge2$, subtract $c\,x^{k/2}$ ($k$ even) or $c\,yx^{(k-3)/2}$ ($k$ odd) with $c$ chosen to lower $k$ (\cref{IV:gf:lem:analytic}(iv));
$k=1$ is impossible (an elliptic function has at least two poles counted with multiplicity on the torus, \cite[Ch.~1, \S1, Cor.\ of Thm.~1, p.~6]{Lang1987}),
and for $k=0$ the remainder is constant (ibid., p.~6). This gives $P_0,P_1$. If $f$ is even, then ($\theta$, $x$ even) $\theta^m(y(z)-y(-z))P_1(x)=0$,
i.e.\ $x'P_1(x)=0$; as $x$ is non-constant, $P_1=0$. The converse: $\theta^mx^iy^\epsilon=\theta^{m-2i-3\epsilon}(x\theta^2)^i(y\theta^3)^\epsilon$, and (i).
(iii) $N$ is the index since $\operatorname{area}(a\Lambda)=|a|^2A$. By \cref{IV:gf:lem:analytic}(ii) for both lattices,
$\chi'(al)=(-1)^{|a|^2|l|^2\sqrt d/(2A')}=\chi(l)^N$, and $H'(al,az)=\pi|a|^2\bar lz/A'=N\,H(l,z)$. Substituting $z\mapsto az$, $l\mapsto al$ in the law of $f$
gives the law of degree $kN$.
(iv) For $l'\in\Lambda$, a short computation from the law of $\theta$ gives $T_u\theta(z+l')=\chi(l')e^{2\pi iE(l',u)}e^{H(l',z)+H(l',l')/2}T_u\theta(z)$. For
$l'=\bar\delta l$ we have $E(\bar\delta l,u)=\Im(\delta\bar lu)/A=E(l,\delta u)\in\Z$; now argue as in (iii) with $a=\bar\delta$, $\Lambda'=\Lambda$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace rules for torsion values]\label{IV:gf:lem:rules}
Let $u,v$ be torsion points.
\begin{enumerate}[label=(\roman*)]
\item $(fg)[u]=f[u]g[u]$ for degrees $n+n'$, $n$, $n'$; constants and elliptic functions have degree $0$, and $f[u]=f(u)$ for them.
\item Let $\Lambda',a,N$ be as in \cref{IV:gf:lem:sections}(iii) (possibly $\Lambda'=\Lambda$). For any function $f$ of declared degree $k$ (torsion values for $\Lambda'$ on
the right), $f(a\,\cdot)[u]=f[au]$, the left side taken in degree $kN$ for $\Lambda$; and $au$ is torsion for $\Lambda'$.
\item $(T^n_vf)[u]=e^{n\pi iE(u,v)}f[u+v]$, and $e^{n\pi iE(u,v)}$ is a root of unity. If $f$ is a section of degree $n$, or $f=\sigma$ and $n=1$, and
$l\in\Lambda$, then $|f[u+l]|=|f[u]|$ at every place.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is clear from $f[u]=e^{-n\pi|u|^2/(2A)}f(u)$. (ii) $e^{-kN\pi|u|^2/(2A)}=e^{-k\pi|au|^2/(2A')}$. (iii) Expanding,
$T^n_uT^n_v=e^{n(H(u,v)-H(v,u))/2}T^n_{u+v}$ and $(H(u,v)-H(v,u))/2=\pi iE(u,v)$. If $ku,kv\in\Lambda$ then $k^2E(u,v)\in\Z$. For a section,
$T^n_lf=\chi(l)^nf$ (resp.\ $T_l\sigma=\psi(l)\sigma$), so $f[u+l]=e^{-n\pi iE(u,l)}\chi(l)^nf[u]$ with a root of unity in front; roots of unity have
absolute value one at every place.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace $a_1$ is integral]\label{IV:gf:lem:a1}
$|a_1|\le1$ at every place, $x\in y^2(1+y\,\IVo[[y]])$, and $\IVo[[y]]$ is stable under $\frac{\dd}{\dd z}$.
\end{lemma}
\begin{proof}
$a_1^4-64$ is a unit by \ref{IV:CM3}; if $|a_1|>1$ then $|a_1^4-64|=|a_1|^4>1$. The rest is the argument given for \ref{IV:C1} in the proof of
\cref{IV:prop:A12inputs} (successive approximation in $x=y^2+a_1xy-x^3$, which also shows $x=y^2+O(y^3)$; and $y'=1+3x^2-a_1y$).
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace doubling forms]\label{IV:gf:lem:forms}
For $c\in\IVcp$ let $B_c(w_0,w_1)=\bigl((w_0^2-w_1^2)^2,\ w_0w_1(4w_0^2+c^2w_0w_1+4w_1^2)\bigr)$, and $\|w\|=\max(|w_0|,|w_1|)$ for $w\in\IVcp^2$. Assume
$|c|\le1$ and $|c^4-64|=1$.
\begin{enumerate}[label=(\roman*)]
\item $\|B_c(w)\|=\|w\|^4$.
\item Let $\|w\|=\|w'\|=1$ and $j\ge0$ with $\|B_c^j(w)\|=1$, $B_c^j(w)_0=0$ and $B_c^j(w')_1=0$. Then $|w_0w'_1-w_1w'_0|=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $k=\IVo/\mathfrak m$ and $\bar c$ the reduction of $c$; $\bar c^4\ne64$. (i) If $\bar w\in k^2$ satisfies $B_{\bar c}(\bar w)=0$, then $\bar w_1=\pm\bar w_0$ and
the second form becomes $\bar w_0^4(8+\bar c^2)$ or $-\bar w_0^4(8-\bar c^2)$; as $(8+\bar c^2)(8-\bar c^2)=64-\bar c^4\ne0$, $\bar w=0$. So $\|B_c(w)\|=1$ when
$\|w\|=1$, and the general case follows by homogeneity of degree four. (ii) Otherwise $\bar w=\lambda\bar w'$ for some $\lambda\in k$ ($\bar w'\ne0$). Then
$\overline{B_c^j(w)}=\lambda^{4^j}\overline{B_c^j(w')}$ has second coordinate $0$, and its first coordinate is $0$ by hypothesis; so
$\|B_c^j(w)\|<1$, a contradiction.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace torsion values]\label{IV:gf:lem:torsval}
Let $u$ be a torsion point. Then $\max(|\theta[u]|,|\sigma[u]|)=1$ (degree $1$) at every place. Consequently $G[u]$ (degree $3$) is integral, the
torsion values of all monomials $\theta^a\sigma^{2b}G^c$ (degree $a+2b+3c$) are integral, and for torsion $v$ the torsion values of $T_v\theta$
(degree $1$) are integral; in particular $(T_v\theta)(0)=\theta[v]$ is integral.
\end{lemma}
\begin{proof}
Put $w(u)=(\theta[u]^2,\sigma[u]^2)\in\IVcp^2$ (images under $\iota$). By \cref{IV:gf:lem:rules}(i),(ii) (with $a=2$, $\Lambda'=\Lambda$, $N=4$) and
\cref{IV:gf:lem:analytic}(v), $w(2u)=B_{a_1}(w(u))$; by \cref{IV:gf:lem:a1}, \ref{IV:CM3} and \cref{IV:gf:lem:forms}(i), $\|w(2^ju)\|=\|w(u)\|^{4^j}$. By
\cref{IV:gf:lem:rules}(iii), $\|w(u+l)\|=\|w(u)\|$ for $l\in\Lambda$. Also $w(u)\ne0$: $\theta$ vanishes only on $t+\Lambda$ and $\sigma$ only on $\Lambda$.
If $ku\in\Lambda$, two of the classes $2^ju\bmod\Lambda$ ($j\ge0$) coincide, $2^iu\equiv2^ju$ with $i<j$, so $\|w(u)\|^{4^i}=\|w(u)\|^{4^j}$, whence
$\|w(u)\|=1$. Next, $G[u]$ is a root of the monic polynomial $X^2+a_1\theta[u]\sigma[u]^2X-(\sigma[u]^6+\theta[u]^4\sigma[u]^2)$ with integral
coefficients (\cref{IV:gf:lem:analytic}(vi) and \cref{IV:gf:lem:rules}(i)), hence integral. Monomials: \cref{IV:gf:lem:rules}(i). Translates:
\cref{IV:gf:lem:rules}(iii).
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace the points $t/2^i$]\label{IV:gf:lem:halving}
Let $t_i=t/2^i$ ($i\ge0$). At every place: $\theta[t_{i+1}]$ and $\sigma[t_i]$ are units; $x(t_{i+1})$, $y(t_{i+1})$ are integral; $x'(t_{i+1})$ is a unit;
and $x(t_{i+1})-x(t_{j+1})$ is a unit for $i\ne j$.
\end{lemma}
\begin{proof}
All $t_i$ are torsion, so all pairs $w(t_i)$ have norm one (\cref{IV:gf:lem:torsval}), and $w(2^jt_i)=B_{a_1}^j(w(t_i))$. Note $w(t)=(0,\sigma[t]^2)$ and
$w(l)=(\theta[l]^2,0)$ for $l\in\Lambda$. (a) $B^{i+1}(w(t_{i+1}))=w(t)$ and $B^{i+1}(w(t))=w(2^{i+1}t)$ has second coordinate $0$; by
\cref{IV:gf:lem:forms}(ii), $|\theta[t_{i+1}]^2\sigma[t]^2|=1$, so $\theta[t_{i+1}]$ is a unit. (b) $B^i(w(t_i))=w(t)$ and $B^i(w(2t))=w(2^{i+1}t)$; so
$|\sigma[t_i]^2\theta[2t]^2|=1$. (c) Off $t+\Lambda$, $\sigma^2=x\theta^2$ and $G=y\theta^3$ give $\sigma[u]^2=x(u)\theta[u]^2$, $G[u]=y(u)\theta[u]^3$; at
$u=t_{i+1}$, $\theta[u]$ is a unit, so $x(u)$, $y(u)$ are integral (\cref{IV:gf:lem:torsval}). (d) $\sigma[t_i]=\sigma(2\,\cdot)[t_{i+1}]=x'(t_{i+1})\theta[t_{i+1}]^4$
by \cref{IV:gf:lem:rules}(ii) and \cref{IV:gf:lem:analytic}(v). (e) For $i<j$: $B^{j+1}(w(t_{j+1}))=w(t)$, and $B^{j+1}(w(t_{i+1}))=w(2^{j-i}t)$ has second
coordinate $0$. With $w(t_{k+1})=\theta[t_{k+1}]^2(1,x(t_{k+1}))$, \cref{IV:gf:lem:forms}(ii) gives
$|\theta[t_{j+1}]^2\theta[t_{i+1}]^2(x(t_{i+1})-x(t_{j+1}))|=1$.
\end{proof}

\begin{proposition}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace integrality principle]\label{IV:gf:prop:principle}
Let $f$ be a section of degree $m$ whose torsion values are integral at $\iota$, and $f=\theta^m(P_0(x)+yP_1(x))$ as in \cref{IV:gf:lem:sections}(ii). Then the
coefficients of $P_0,P_1$ are integral at $\iota$, $f$ is an $\iota$-integral combination of the monomials $\theta^{m-2i-3\epsilon}\sigma^{2i}G^\epsilon$, and
the Taylor series of $f$ at $0$ (read in $\IVcp$ through $\iota$) lies in $\theta^m\,\IVo[[y]]$.
\end{proposition}
\begin{proof}
Let $v=t_{i+1}$. As $\theta[v]$ is a unit, $f[v]=\theta[v]^mF(v)$ with $F=P_0(x)+yP_1(x)$, so $F(v)$ is integral; likewise $F(-v)$ ($\theta[-v]=\theta[v]$). Since
$x$ is even, $F(v)-F(-v)=x'(v)P_1(x(v))$ (\cref{IV:gf:lem:analytic}(iv)), and $x'(v)$ is a unit, so $P_1(x(v))$ is integral, and then so is
$P_0(x(v))=F(v)-y(v)P_1(x(v))$ (\cref{IV:gf:lem:halving}). A polynomial $P\in\IVcp[X]$ of degree $<n$ whose values at $n$ integral points $\xi_k$ with
pairwise differences units are integral has integral coefficients (Lagrange: $P=\sum_kP(\xi_k)\prod_{l\ne k}\frac{X-\xi_l}{\xi_k-\xi_l}$). Apply this with
the nodes $x(t_{i+1})$. The second statement follows from \cref{IV:gf:lem:sections}(ii) (an identity of entire functions off a discrete set). For the
last, $x,y\in\IVo[[y]]$ (\cref{IV:gf:lem:a1}).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace isogenies and translates]\label{IV:gf:lem:isog}
The isogeny construction has the following properties.
\begin{enumerate}[label=(\roman*)]
\item In the situation of \cref{IV:gf:lem:sections}(iii), let $f$ be a section of degree $k$ for $\Lambda'$ with integral torsion values. Then the Taylor
series of $f(az)$ lies in $\theta^{kN}\IVo[[y]]$. In particular $\theta_{\Lambda'}(az)=\theta(z)^NR$ with $R\in\IVo[[y]]$, $R(0)=1$; $y_{\Lambda'}(az)\in\IVo[[y]]$;
and $|a|\le1$ at every place (this is \ref{IV:CM4}).
\item If $\delta\in\cO_K\smallsetminus0$, $N=\delta\bar\delta$ and $\delta u\in\Lambda$, then $(T_u\theta)(\bar\delta z)=\theta(z)^NR(z)$ with $R\in\IVo[[y]]$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $f(az)$ is a section of degree $kN$ (\cref{IV:gf:lem:sections}(iii)) with integral torsion values $f(a\cdot)[u]=f[au]$ (\cref{IV:gf:lem:rules}(ii));
apply \cref{IV:gf:prop:principle}. For $f=\theta_{\Lambda'}$ and $f=G_{\Lambda'}$ (\cref{IV:gf:lem:torsval} for $\Lambda'$) we get $\theta_{\Lambda'}(az)=\theta^NR$,
$R(0)=1$, and $G_{\Lambda'}(az)=\theta^{3N}R_3$. An element of $\IVo[[y]]$ with constant term a unit is invertible in $\IVo[[y]]$, so
$y_{\Lambda'}(az)=R_3R^{-3}\in\IVo[[y]]$. Writing it as $F_0(y)$ with $F_0\in\IVo[[X]]$, its coefficient of $z$ is the coefficient of $X$ in $F_0$ (as
$y=z+O(z^2)$), which is integral; and it equals $a$, as $y_{\Lambda'}=z+O(z^2)$. (ii) By \cref{IV:gf:lem:sections}(iv) the function is a section of degree
$N$; its torsion values are $(T_u\theta)[\bar\delta w]$ (\cref{IV:gf:lem:rules}(ii)), integral by \cref{IV:gf:lem:torsval} since $u$ and $\bar\delta w$ are torsion
($Nu=\bar\delta\,\delta u\in\Lambda$). Apply \cref{IV:gf:prop:principle}.
\end{proof}

\emph{The order modulo $\mathfrak m$.} For $F=F_0(y)\in\IVo[[y]]$ ($F_0\in\IVo[[X]]$ is unique) let $o(F)\in\N_0\cup\{\infty\}$ be the order of the reduction
$\bar F_0\in(\IVo/\mathfrak m)[[X]]$. Then $o(FF')=o(F)+o(F')$; if $T=T_0(y)\in\IVo[[y]]$ has $T(0)=0$, then $F_0(T)=(F_0\circ T_0)(y)\in\IVo[[y]]$ and
$o(F_0(T))=o(F)\,o(T)$ (with $0\cdot\infty=0$); $o(x)=2$ (\cref{IV:gf:lem:a1}); and $o(F)=0$ if $F(0)$ is a unit. For $\alpha\in\cO_K$ we have $y(\alpha z)=A_\alpha(y)$ with
$A_\alpha\in\IVo[[X]]$ (\cref{IV:gf:lem:isog}(i) with $\Lambda'=\Lambda$, $a=\alpha$; $A_0=0$); put $o(\alpha)=o(y(\alpha z))$. Then $F(\alpha z)=F_0(A_\alpha(y))$, so
$o(F(\alpha z))=o(F)\,o(\alpha)$, and $o(\alpha\beta)=o(\alpha)o(\beta)$; if $\alpha$ is a unit at $\iota$, then $o(\alpha)=1$ (the coefficient of $X$ in
$A_\alpha$ is $\alpha$).

\begin{lemma}[\NumberTag{ALG}\enspace inseparable degree]\label{IV:gf:lem:insep}
For $\alpha\in\cO_K\smallsetminus0$, $o(\alpha)\le\alpha\bar\alpha$.
\end{lemma}
\begin{proof}
Let $\nu=\alpha\bar\alpha$. The function $f(z)=\sigma(\alpha z)^2$ is an even section of degree $2\nu$ (\cref{IV:gf:lem:sections}(i),(iii)) with integral torsion
values ($f[u]=\sigma^2[\alpha u]$). By \cref{IV:gf:prop:principle} and \cref{IV:gf:lem:sections}(ii), $f=\theta^{2\nu}R(x)$ and $f=\sum_{i\le\nu}R_i\,\theta^{2\nu-2i}\sigma^{2i}$
with $R=\sum_iR_iX^i$ integral. \emph{Some $R_i$, $i\le\nu$, is a unit:} the point $t/\alpha$ is torsion ($2\nu\cdot t/\alpha=\bar\alpha\cdot2t\in\Lambda$), and
$f[t/\alpha]=\sigma^2[t]=\sigma[t]^2$ is a unit by \cref{IV:gf:lem:torsval}, as $\theta[t]=0$; on the other hand it equals
$\sum_iR_i(\theta^{2\nu-2i}\sigma^{2i})[t/\alpha]$ with integral torsion values of the monomials. Now compare Taylor series: by \cref{IV:gf:lem:isog}(i),
$\theta(\alpha z)=\theta^\nu v$ with $v\in\IVo[[y]]$, $v(0)=1$; with $\sigma^2=x\theta^2$, $x(\alpha z)\theta^{2\nu}v^2=f=\theta^{2\nu}R(x)$, so $x(\alpha z)v^2=R(x)$.
The left side has $o=o(x)\,o(\alpha)+0=2o(\alpha)$. On the right, if $i_0\le\nu$ is least with $R_{i_0}$ a unit, then $o(R(x))=2i_0$ (the reduction is
$\bar R(\bar x_0)$ with $\bar x_0$ of order $2$). Hence $o(\alpha)\le i_0\le\nu$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace closure]\label{IV:gf:lem:closure}
$\IVo[[y]]$ is closed in $\IVcp[[z]]$ for the topology of coefficientwise convergence.
\end{lemma}
\begin{proof}
Let $y^{-1}\in\IVcp[[X]]$ be the compositional inverse of $y=z+O(z^2)$. The map $F\mapsto F\circ y^{-1}$ is continuous coefficientwise (each coefficient of the
composite is a polynomial in finitely many coefficients of $F$), and $\IVo[[y]]$ is the preimage of $\IVo[[X]]$, which is closed as $\IVo$ is closed.
\end{proof}

\subsection{The CM law for theta functions}\label{IV:gf:subsec:CMtheta}
\emph{What is proved.} The Galois conjugate of a CM lattice is again one, and an automorphism $\sigma\in\Aut(\C/K)$ acts on the Taylor coefficients of
the twisted torsion translates of $\theta$ through one finite idele of $K$ (\cref{IV:gf:CMtheta,IV:gf:betaunit}). \emph{Why.} This is the form of the main
theorem of complex multiplication used in \cref{IV:lem:Cvac}(i) and \cref{IV:lem:A51conj}; the two books \cite[Thm.~5.4, p.~117]{Shimura1971} and \cite[Ch.~10, \S2, Thm.~3, p.~129]{Lang1987} state it for
torsion points. Shimura extended the reciprocity law to theta functions with complex multiplication (G.~Shimura, \emph{Theta functions with
complex multiplication}). The form proved here is weaker in one respect (the
idele $\beta$ is not identified with the Artin symbol of $\sigma$) and needs no reciprocity law. \emph{What it uses.} Classical facts on $\wp$ and $\sigma$ (Lang); no $p$-adic statement and no reciprocity law. The facts
(P1)--(P6) and \cref{IV:gf:sections,IV:gf:mult} below overlap with \cref{IV:gf:lem:analytic,IV:gf:lem:sections}; they are stated here for arbitrary
pointed lattices (the conjugate lattice is not yet known to be a CM lattice when they are applied).

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace CM law for theta functions]\label{IV:gf:CMtheta}
Let $\Lambda_0=\Omega_0\cO_K$ be a normalised CM lattice (\cref{IV:def:cmlattice}, equivalently a CM lattice in the sense of
\cref{IV:def:CMlattice}) with point $t_0$, number $a_1$ and theta function $\theta$, and let $\sigma\in\Aut(\C/K)$. Let $\Lambda^\sigma$, $t^\sigma$,
$a_1^\sigma=\sigma(a_1)$ be the conjugate of \cref{IV:def:cmlattice} and $\theta^\sigma$ the theta function of $(\Lambda^\sigma,t^\sigma)$.
\begin{enumerate}[label=(\roman*)]
\item $(\Lambda^\sigma,t^\sigma,\sigma(a_1))$ is a normalised CM lattice. Every normalised CM lattice $(\Lambda',t',a_1')$ with $a_1'=\sigma(a_1)$ has
$\Lambda'=\Lambda^\sigma$ and $t'\equiv t^\sigma\bmod\Lambda^\sigma$.
\item $\sigma$ applied to the Taylor coefficients at $0$ of $\theta$ gives those of $\theta^\sigma$. (This holds for every normalised CM lattice in
place of $\Lambda_0$.)
\item There are $\Omega\in\C^\times$, a nonzero integral ideal $\mathfrak c$ of $\cO_K$ and a finite adele $\beta\in N(\mathfrak c)^{-1}\widehat\cO_K\subset\mathbb A_{K,f}$
such that
\[
\Lambda^\sigma=\Omega\,N(\mathfrak c)^{-1}\mathfrak c^2,\qquad \operatorname{area}(\Lambda^\sigma)=|\Omega|^2\sqrt d/2,
\]
and for every $x\in K$ there is a neighbourhood $U$ of $\beta x$ in $\mathbb A_{K,f}$ such that for every $x'\in K\cap U$, $\sigma$ applied to the
Taylor coefficients at $0$ of $T_{x\Omega_0}\theta$ gives the Taylor coefficients at $0$ of $T_{x'\Omega}\theta^\sigma$. Here $T_u$ is the twisted
translate of \cref{IV:def:standard}(i), $(T_uf)(z)=\exp(-\pi(z\bar u+|u|^2/2)/A)f(z+u)$, formed with $A=\operatorname{area}(\Lambda_0)$ for $\theta$ and with
$A=\operatorname{area}(\Lambda^\sigma)$ for $\theta^\sigma$. If $\rho\in K^\times$ and $\rho\bar\rho=1$, the same holds for the pair $(\rho\Omega,\rho^{-1}\beta)$ in place of
$(\Omega,\beta)$ (in the area formula and in the statement on Taylor coefficients).
\end{enumerate}
\end{lemma}

\emph{Idea of the proof.} No reciprocity law is used. The conjugate lattice is defined through its invariants and exists by uniformisation.
The Taylor series of $x$ and $y$ at $0$ solve a differential system whose only coefficient is $a_1$, so $\sigma$ maps them to those of the
conjugate lattice. Every section of degree $m$ is a polynomial in $\theta$, $\sigma_\Lambda^2$ and $y\theta^3$, so $\sigma$ transports sections to
sections, up to the factor $Q^m$, $Q=[\theta^\sigma]/\sigma[\theta]$; and a point of the conjugate curve, pulled back by $\sigma^{-1}$ through the
Weierstrass equation, is a point of the original curve, at which the transported sections take the conjugate values up to $\mu^m$. Applied to
pull-backs along the endomorphisms $a\in\cO_K$ this shows that $\Lambda^\sigma$ is a CM lattice and that $Q(az)=Q(z)^{a\bar a}$, whence $Q=1$. A
translate $T_{s\Omega_0}\theta$ is then compared with the transported section by their zeros, which are matched through points $aw\leftrightarrow aw'$,
$a\in\cO_K$; this gives one period $v$ of $\Lambda^\sigma$ for finitely many $s$ at a time, and a compactness argument in the finite adeles gives
one adele for all $s\in K$.

\medskip
\emph{Conventions.} A \emph{pointed lattice} $P=(\Lambda,t,a_1)$ is a lattice $\Lambda\subset\C$ with $2t\in\Lambda$, $t\notin\Lambda$, $\wp''_\Lambda(t)=2$ and
$a_1^2=12\wp_\Lambda(t)$; a normalised CM lattice is a pointed lattice with $\cO_K\Lambda\subset\Lambda$ and $\omega t,\bar\omega t\notin\Lambda$, where
$\omega=\frac{1+\sqrt{-d}}2$. For a pointed lattice, $\sigma_\Lambda$, $\theta$, $x$, $y$ are defined by the formulas of \cref{IV:def:CMlattice}; we write
$e=\wp_\Lambda(t)$, $A=\operatorname{area}(\Lambda)$, $H(l,z)=\pi\bar lz/A$ and $E(u,v)=\Im(\bar uv)/A$. Then $H(u,v)-H(v,u)=2\pi iE(u,v)$, $E$ is
$\R$-bilinear and alternating, and $E(\Lambda,\Lambda)\subset\Z$ (for a basis $\omega_1,\omega_2$ of $\Lambda$, $E(\omega_1,\omega_2)=\pm1$ by the
definition of the area). Since $\wp''=6\wp^2-g_2/2$ (differentiate $\wp'^2=4\wp^3-g_2\wp-g_3$, \cite[Ch.~1, \S2, Thm.~5, p.~11]{Lang1987}), the
condition $\wp''(t)=2$ reads $g_2=12e^2-4$, and then $g_3=4e^3-g_2e=4e-8e^3$ ($e$ is a root of $4X^3-g_2X-g_3$, \cite[p.~11]{Lang1987}). For $f$
holomorphic near $0$, $[f]\in\C[[z]]$ is its Taylor series at $0$. For a field automorphism $\sigma$ of $\C$ and $F\in\C[[z]]$, $\sigma F$ is $F$
with $\sigma$ applied to the coefficients; $F\mapsto\sigma F$ is a ring automorphism commuting with $\frac{d}{dz}$, and $\sigma(F(az))=(\sigma F)(\sigma(a)z)$.
An entire function $f$ is determined by $[f]$, and $[f(a\,\cdot)]=[f](az)$. The twisted translates $T_u$ are formed with the area of the
lattice of the function translated; one checks from the definition that
\begin{equation}\label{IV:gf:eq:Tcomp}
T_{u+v}=e^{-\pi iE(u,v)}\,T_u\circ T_v\qquad(u,v\in\C).
\end{equation}
In this subsection $x$, $y$ denote the coordinates of \cref{IV:def:CMlattice}; elements of $K$ are written $s$, except in the statement above and
in the proof of its part~(iii).

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{LIN}\enspace a pointed lattice]\label{IV:gf:pointed}
Let $(\Lambda,t,a_1)$ be a pointed lattice. By \cref{IV:gf:lem:analytic}(i) (whose proof uses only Lang's Thm.~1 and the Legendre relation, and so
applies to every lattice), $\sigma_\Lambda=e^{cz^2}\sigma^{\mathrm W}_\Lambda$ ($\sigma^{\mathrm W}_\Lambda$ Weierstrass' sigma
function, $c$ a constant) is odd, $\sigma_\Lambda'(0)=1$, and $\sigma_\Lambda(z+l)=\varepsilon(l)e^{H(l,z)+H(l,l)/2}\sigma_\Lambda(z)$ for $l\in\Lambda$, with
$\varepsilon(l)\in\C^\times$; and $\theta(z)=e^{-H(t,z)}\sigma_\Lambda(z+t)/\sigma_\Lambda(t)$ (the twisted translate $T_t\sigma_\Lambda$ normalised to $\theta(0)=1$). Then:
\begin{enumerate}[label=(P\arabic*)]
\item\label{IV:gf:P1} The zeros of $\sigma_\Lambda$ are the points of $\Lambda$, those of $\theta$ the points of $t+\Lambda$; all are simple. $\varepsilon(2t)=-1$.
\item\label{IV:gf:P2} $\theta(z+l)=j(l,z)\theta(z)$ with $j(l,z)=\chi(l)e^{H(l,z)+H(l,l)/2}$, $\chi(l)=\varepsilon(l)e^{2\pi iE(l,t)}$, and $\chi(l)^2=\varepsilon(l)^2$.
\item\label{IV:gf:P3} $\theta$ is even.
\item\label{IV:gf:P4} $\theta^2=(\wp_\Lambda-e)\sigma_\Lambda^2$, $(\wp_\Lambda(z)-e)(\wp_\Lambda(z+t)-e)=1$, and $\sigma_\Lambda^2=x\theta^2$ off $t+\Lambda$.
\item\label{IV:gf:P5} $x(0)=y(0)=0$, $x'=2y+a_1x$, $y'=1+3x^2-a_1y$ and $y^2+a_1xy=x^3+x$ (off $t+\Lambda$). $x$ and $y$ are $\Lambda$-periodic, with poles
exactly of order $2$ and $3$ at the points of $t+\Lambda$, and $x(z)=(z+t)^{-2}+\dots$, $y(z)=-(z+t)^{-3}+\dots$ there.
\item\label{IV:gf:P6} $G:=y\theta^3$ extends to an entire function, and $G^2+a_1\sigma_\Lambda^2\theta G=\sigma_\Lambda^6+\sigma_\Lambda^2\theta^4$ on $\C$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{IV:gf:P1} The Weierstrass product has simple zeros exactly at the points of $\Lambda$ \cite[Ch.~18, \S1, p.~239]{Lang1987}, hence so has
$\sigma_\Lambda$, and $\theta(z)$ vanishes exactly when $z+t\in\Lambda$, simply; $-t+\Lambda=t+\Lambda$ as $2t\in\Lambda$. Putting $z=-t$, $l=2t$ in the
law of $\sigma_\Lambda$ gives $\sigma_\Lambda(t)=\varepsilon(2t)\sigma_\Lambda(-t)=-\varepsilon(2t)\sigma_\Lambda(t)$, and $\sigma_\Lambda(t)\ne0$.
\ref{IV:gf:P2} $\theta(z+l)=e^{-H(t,z)-H(t,l)}\varepsilon(l)e^{H(l,z+t)+H(l,l)/2}\sigma_\Lambda(z+t)/\sigma_\Lambda(t)=\theta(z)\,\varepsilon(l)e^{H(l,z)+H(l,l)/2}e^{H(l,t)-H(t,l)}$,
and $e^{H(l,t)-H(t,l)}=e^{2\pi iE(l,t)}$; its square is $e^{2\pi iE(l,2t)}=1$ as $2t\in\Lambda$.
\ref{IV:gf:P3} By the law of $\sigma_\Lambda$ at $l=2t$, $\sigma_\Lambda(z+t)=\varepsilon(2t)e^{H(2t,z-t)+2H(t,t)}\sigma_\Lambda(z-t)=-e^{2H(t,z)}\sigma_\Lambda(z-t)$. Hence
$\theta(z)=-e^{H(t,z)}\sigma_\Lambda(z-t)/\sigma_\Lambda(t)=e^{H(t,z)}\sigma_\Lambda(-z+t)/\sigma_\Lambda(t)=\theta(-z)$.
\ref{IV:gf:P4} By \ref{IV:gf:P2}, $\theta^2/\sigma_\Lambda^2$ is elliptic; by \ref{IV:gf:P1} its poles are the points of $\Lambda$ and its zeros those of $t+\Lambda$, all
double. The elliptic function $\wp_\Lambda-e$ has one double pole per period parallelogram, so its zeros, counted with multiplicity, number two
per period parallelogram \cite[Ch.~1, \S1, Thm.~2, p.~6]{Lang1987}; it vanishes at $t$ to order $\ge2$ ($\wp'_\Lambda$ is odd and periodic, so
$\wp_\Lambda'(t)=\wp_\Lambda'(-t)=-\wp'_\Lambda(t)$), so these are all its zeros. The quotient $\theta^2/((\wp_\Lambda-e)\sigma_\Lambda^2)$ is elliptic without poles,
hence constant \cite[Ch.~1, \S1, p.~6]{Lang1987}; at $0$ both $\theta^2/\sigma_\Lambda^2$ and $\wp_\Lambda-e$ are $z^{-2}(1+O(z))$, so the constant is $1$.
Likewise $F(z)=(\wp_\Lambda(z)-e)(\wp_\Lambda(z+t)-e)$ is elliptic; the double pole of each factor is cancelled by the double zero of the other,
so $F$ is constant, and at $z\to0$, $\wp_\Lambda(z+t)-e=\frac12\wp''_\Lambda(t)z^2+O(z^3)=z^2+O(z^3)$ gives $F=1$. For $z\notin\Lambda\cup(t+\Lambda)$ therefore
$x(z)\theta(z)^2=(\wp_\Lambda(z+t)-e)(\wp_\Lambda(z)-e)\sigma_\Lambda(z)^2=\sigma_\Lambda(z)^2$, and by continuity this holds off $t+\Lambda$.
\ref{IV:gf:P5} $x(0)=0$, and $y(0)=\frac12\wp'_\Lambda(t)=0$. $x'(z)=\wp'_\Lambda(z+t)=2y+a_1x$ by the definition of $y$. With $\wp_\Lambda(z+t)=x+e$,
$y'=\frac12(\wp''_\Lambda(z+t)-a_1x')=\frac12\bigl(6(x+e)^2-\frac{g_2}2-2a_1y-a_1^2x\bigr)=1+3x^2-a_1y$, using $a_1^2=12e$ and $6e^2-g_2/2=2$. Inserting
$\wp_\Lambda=x+e$, $\wp'_\Lambda=2y+a_1x$ into $\wp'^2=4\wp^3-g_2\wp-g_3$ gives $4y^2+4a_1xy+a_1^2x^2=4x^3+12ex^2+(12e^2-g_2)x+(4e^3-g_2e-g_3)$, i.e.
$y^2+a_1xy=x^3+x$. The statements on the poles follow from $\wp(w)=w^{-2}+O(w^2)$, $\wp'(w)=-2w^{-3}+O(w)$.
\ref{IV:gf:P6} At points of $t+\Lambda$, $y$ has a pole of order $3$ and $\theta^3$ a zero of order $3$, so $y\theta^3$ extends holomorphically.
Multiply $y^2+a_1xy=x^3+x$ by $\theta^6$ and use $x\theta^2=\sigma_\Lambda^2$: the identity holds off $t+\Lambda$, hence everywhere.
\end{proof}

For a pointed lattice and $m\ge0$, $\Theta_m(\Lambda)$ denotes the space of sections of degree $m$ (\cref{IV:def:CMlattice}): entire $f$ with
$f(z+l)=j(l,z)^mf(z)$ for $l\in\Lambda$. For $a,b,c\ge0$ the \emph{monomial} is $M_{a,b,c}=\theta^a\sigma_\Lambda^{2b}G^c$.

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace sections]\label{IV:gf:sections}
Let $(\Lambda,t,a_1)$ be a pointed lattice.
\begin{enumerate}[label=(\alph*)]
\item $\Theta_m(\Lambda)\Theta_k(\Lambda)\subset\Theta_{m+k}(\Lambda)$; $M_{a,b,c}\in\Theta_{a+2b+3c}(\Lambda)$; off $t+\Lambda$, $M_{a,b,c}=\theta^{a+2b+3c}x^by^c$; and
$[M_{a,b,c}]=[\theta]^{a+2b+3c}[x]^b[y]^c$.
\item $\Theta_m(\Lambda)$ is spanned by the $M_{a,b,c}$ with $c\le1$ and $a+2b+3c=m$.
\item $\Theta_0(\Lambda)$ consists of the constants. If $h\in\Theta_m(\Lambda)$ is not identically $0$ and has only simple zeros, and $f\in\Theta_m(\Lambda)$ vanishes at every
zero of $h$, then $f=ch$ for a constant $c$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first claim is clear from the definition. $\theta\in\Theta_1$ by \ref{IV:gf:P2}. Off $t+\Lambda$, $\sigma_\Lambda^2=x\theta^2$ and $G=y\theta^3$ with $x$, $y$
$\Lambda$-periodic, so $\sigma_\Lambda(z+l)^2=j(l,z)^2\sigma_\Lambda(z)^2$ and $G(z+l)=j(l,z)^3G(z)$ off a discrete set, hence everywhere; so
$\sigma_\Lambda^2\in\Theta_2$, $G\in\Theta_3$, and the rest follows ($0\notin t+\Lambda$).
(b) Let $f\in\Theta_m$. Then $F=f/\theta^m$ is elliptic (numerator and denominator have the same factor $j(l,z)^m$) and by \ref{IV:gf:P1} its poles lie
on $t+\Lambda$ and have order $\le m$. By \ref{IV:gf:P5}, $x^by^c$ ($c\in\{0,1\}$) has poles only on $t+\Lambda$, of order exactly $k=2b+3c$ there,
with leading coefficient $(-1)^c$ in $(z+t)$; every $k\ge0$ except $k=1$ is of this form. Let $k$ be the pole order of $F$ at $-t$ (the same at
every point of $t+\Lambda$). If $k\ge2$, subtract from $F$ the multiple of $x^by^c$ ($2b+3c=k$, $c\le1$) with the same leading coefficient at $-t$;
the pole order drops. $k=1$ is impossible: choosing a period parallelogram whose boundary avoids $t+\Lambda$, $F$ would have exactly one pole
in it, simple, with nonzero residue, against \cite[Ch.~1, \S1, Thm.~1, p.~6]{Lang1987}. If $k=0$, $F$ is an elliptic function without poles,
hence constant \cite[Ch.~1, \S1, p.~6]{Lang1987}. By induction $F=\sum c_{b,c}x^by^c$ over $c\le1$, $2b+3c\le m$, and then
$f=\sum c_{b,c}\theta^{m-2b-3c}\sigma_\Lambda^{2b}G^c$ off $t+\Lambda$ by \ref{IV:gf:P4}, \ref{IV:gf:P6}, hence everywhere.
(c) An $f\in\Theta_0$ is entire and $\Lambda$-periodic, hence bounded, hence constant (Liouville). In the second statement $f/h$ is entire (the zeros
of $h$ are simple and $f$ vanishes there) and satisfies $(f/h)(z+l)=(f/h)(z)$, so it is constant.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace the multiplier]\label{IV:gf:mult}
Let $(\Lambda,t,a_1)$ be a pointed lattice, $\chi$ the multiplier of $\theta$ \textup{(\ref{IV:gf:P2})}.
\begin{enumerate}[label=(\alph*)]
\item For $l,m\in\Lambda$: $\chi(l+m)=\chi(l)\chi(m)e^{\pi iE(m,l)}$; $\chi(l)=-1$ if $t+l/2\in\Lambda$ and $\chi(l)=1$ otherwise; $T_l\theta=\chi(l)\theta$.
\item For $u\in\C$: $(T_{2u}\theta)(-u)=\theta(u)$; if $\theta(u)=0$, then $(T_{2u}\theta)(0)=-1$. $T_u\theta$ has only simple zeros.
\end{enumerate}
Let now $(\Lambda,t,a_1)$ be a normalised CM lattice.
\begin{enumerate}[label=(\alph*),resume]
\item For $l\in\Lambda$, $n(l)=|l|^2\sqrt d/(2A)$ is an integer and $\chi(l)=(-1)^{n(l)}$.
\item For $\xi\in\cO_K$ and $f\in\Theta_m(\Lambda)$, $z\mapsto f(\xi z)$ lies in $\Theta_{m\xi\bar\xi}(\Lambda)$.
\item If $n\in\Z\smallsetminus0$ and $nu\in\Lambda$, then $z\mapsto(T_u\theta)(nz)$ lies in $\Theta_{n^2}(\Lambda)$.
\item If $m\in\Z$, $mu\in\Lambda$ and $\lambda\in\Lambda$, then $T_{u+2m\lambda}\theta=T_u\theta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Compute $\theta(z+l+m)$ by \ref{IV:gf:P2} in two ways; as $\theta\not\equiv0$, $\chi(l+m)=\chi(l)\chi(m)e^{(H(m,l)-H(l,m))/2}$, which is the
first claim. Put $w=-l/2$ in $\theta(w+l)=\chi(l)e^{H(l,w)+H(l,l)/2}\theta(w)$: the exponent vanishes and $\theta$ is even, so $\theta(l/2)=\chi(l)\theta(l/2)$. If
$l/2\notin t+\Lambda$, $\theta(l/2)\ne0$ and $\chi(l)=1$. Otherwise differentiate the law in $w$ at $w=-l/2$, where $\theta(w)=0$: $\theta'(l/2)=\chi(l)\theta'(-l/2)
=-\chi(l)\theta'(l/2)$ ($\theta'$ is odd), and $\theta'(l/2)\ne0$ by \ref{IV:gf:P1}; so $\chi(l)=-1$. Finally
$(T_l\theta)(z)=e^{-H(l,z)-H(l,l)/2}\theta(z+l)=\chi(l)\theta(z)$.
(b) $(T_{2u}\theta)(-u)=e^{2H(u,u)-2H(u,u)}\theta(u)$. If $\theta(u)=0$, then $u+t\in\Lambda$, so $2u\in\Lambda$ and $(T_{2u}\theta)(0)=\chi(2u)\theta(0)=-1$ by (a)
(here $t+2u/2\in\Lambda$). The zeros of $T_u\theta$ are those of $\theta(\cdot+u)$, which are simple.
(c) $\omega\bar\omega=(1+d)/4=2k$ with $k=(1+d)/8\in\Z$, and $\omega+\bar\omega=1$. Let $l\in\Lambda$. If $\chi(\omega l)=-1$, then $y=t+\omega l/2\in\Lambda$ by (a), and
$\bar\omega t=(1-\omega)t=y-\omega y-kl\in\Lambda$, a contradiction; so $\chi(\omega l)=1$, and likewise $\chi(\bar\omega l)=1$ (exchange $\omega$, $\bar\omega$). By (a),
$\chi(l)=\chi(\omega l+\bar\omega l)=e^{\pi iE(\bar\omega l,\omega l)}$, and $E(\bar\omega l,\omega l)=E(\bar\omega l,l-\bar\omega l)=E(\bar\omega l,l)=\Im(\omega)|l|^2/A=n(l)$, an
integer because $\bar\omega l,l\in\Lambda$.
(d) For $\xi\in\cO_K$, $N=\xi\bar\xi$ and $l\in\Lambda$: $\xi l\in\Lambda$, $n(\xi l)=Nn(l)$, so $\chi(\xi l)=\chi(l)^N$ by (c), and $H(\xi l,\xi z)=NH(l,z)$; hence
$j(\xi l,\xi z)=j(l,z)^N$ and $f(\xi(z+l))=j(l,z)^{mN}f(\xi z)$.
(e) With $\phi(z)=(T_u\theta)(nz)$ and \ref{IV:gf:P2},
$\phi(z+l)=\phi(z)\,\chi(nl)e^{H(nl,nz)+H(nl,nl)/2}e^{H(nl,u)-H(u,nl)}=\phi(z)\,j(l,z)^{n^2}e^{2\pi iE(l,nu)}$, using $\chi(nl)=\chi(l)^{n^2}$ (proof of (d)), and
$E(l,nu)\in\Z$.
(f) By \eqref{IV:gf:eq:Tcomp} and (a), $T_{u+2m\lambda}\theta=e^{-\pi iE(u,2m\lambda)}\chi(2m\lambda)T_u\theta$; here $E(u,2m\lambda)=2E(mu,\lambda)\in2\Z$ and
$\chi(2m\lambda)=(-1)^{4m^2n(\lambda)}=1$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{LIN}\enspace transport to a pointed lattice with conjugate $a_1$]\label{IV:gf:transport}
Let $\sigma$ be a field automorphism of $\C$, and $P=(\Lambda,t,a_1)$, $P'=(\Lambda',t',a_1')$ pointed lattices with $a_1'=\sigma(a_1)$. Objects of
$P'$ carry a prime ($\theta'$, $x'$, $y'$, $\sigma_{\Lambda'}$, $G'$, $M'_{a,b,c}$). Put $Q=[\theta']\cdot(\sigma[\theta])^{-1}\in1+z\C[[z]]$.
\begin{enumerate}[label=(\alph*)]
\item $\sigma[x]=[x']$, $\sigma[y]=[y']$, and $[M'_{a,b,c}]=Q^{a+2b+3c}\,\sigma[M_{a,b,c}]$.
\item For each $m$ there is a unique map $\tau:\Theta_m(\Lambda)\to\Theta_m(\Lambda')$ with $[\tau f]=Q^m\sigma[f]$; it is $\sigma$-semilinear.
\item For every $z'\in\C$ there are $u\in\C$ and $\mu\in\C^\times$, with $u=t$ if $\theta'(z')=0$, such that $(\tau f)(z')=\mu^m\sigma(f(u))$ for all $m$ and
all $f\in\Theta_m(\Lambda)$.
\item Let moreover $\sigma\in\Aut(\C/K)$, $P$ a normalised CM lattice, $a\in\cO_K\smallsetminus0$ and $N=a\bar a$. Let $A=\tau(\sigma_\Lambda(a\,\cdot)^2)\in\Theta_{2N}(\Lambda')$
and $B=\tau(\theta(a\,\cdot))\in\Theta_N(\Lambda')$ (\cref{IV:gf:mult}(d)). Then $A(0)=0$, $B(0)=1$, $A(z)\theta'(az)^2=\sigma_{\Lambda'}(az)^2B(z)^2$ for all
$z\in\C$, and $A(t')=0$ implies $at\in\Lambda$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \ref{IV:gf:P5}, $X=[x]$, $Y=[y]$ satisfy $X(0)=Y(0)=0$, $X'=2Y+a_1X$, $Y'=1+3X^2-a_1Y$; applying $\sigma$, the pair $(\sigma X,\sigma Y)$ satisfies the
same system with $a_1'$, as does $([x'],[y'])$. This system determines the coefficient of $z^{n+1}$ of a solution from those of degree $\le n$
(divide the coefficient of $z^n$ of the right sides by $n+1$), so $\sigma[x]=[x']$ and $\sigma[y]=[y']$. With
$[\theta']=Q\,\sigma[\theta]$ the formula for monomials follows from \cref{IV:gf:sections}(a).
(b) By \cref{IV:gf:sections}(b) write $f=\sum c_jM_j$ (monomials of degree $m$) and put $\tau f=\sum\sigma(c_j)M'_j\in\Theta_m(\Lambda')$; by (a),
$[\tau f]=\sum\sigma(c_j)Q^m\sigma[M_j]=Q^m\sigma[f]$. An entire function is determined by its Taylor series, so $\tau f$ does not depend on the
representation, $\tau$ is unique, and it is $\sigma$-semilinear.
(c) By (b) it suffices to find $u$, $\mu$ with $M'_{a,b,c}(z')=\mu^{a+2b+3c}\sigma(M_{a,b,c}(u))$ for all $a,b,c$, that is,
$\theta'(z')=\mu\,\sigma(\theta(u))$, $\sigma_{\Lambda'}(z')^2=\mu^2\sigma(\sigma_\Lambda(u)^2)$, $G'(z')=\mu^3\sigma(G(u))$.
\emph{Case $\theta'(z')\ne0$}, i.e.\ $z'\notin t'+\Lambda'$. From $a_1'=\sigma(a_1)$: $e'=a_1'^2/12=\sigma(e)$, $g_2(\Lambda')=12e'^2-4=\sigma(g_2(\Lambda))$ and
$g_3(\Lambda')=4e'-8e'^3=\sigma(g_3(\Lambda))$. So applying $\sigma^{-1}$ to $\wp_{\Lambda'}'(z'+t')^2=4\wp_{\Lambda'}(z'+t')^3-g_2(\Lambda')\wp_{\Lambda'}(z'+t')-g_3(\Lambda')$
shows that $(X,Y)=(\sigma^{-1}(x'(z'))+e,\ \sigma^{-1}(\wp'_{\Lambda'}(z'+t')))$ lies on $Y^2=4X^3-g_2(\Lambda)X-g_3(\Lambda)$. The elliptic function $\wp_\Lambda-X$ has
zeros (\cite[Ch.~1, \S1, Thm.~2, p.~6]{Lang1987}, as in the proof of \ref{IV:gf:P4}); at such a zero $w$, $\wp'_\Lambda(w)^2=Y^2$, and replacing $w$ by $-w$ if
necessary, $\wp_\Lambda(w)=X$, $\wp'_\Lambda(w)=Y$, $w\notin\Lambda$. Put $u=w-t$. Then $u\notin t+\Lambda$, $\sigma(x(u))=x'(z')$ and
$\sigma(y(u))=\frac12\sigma(\wp'_\Lambda(w)-a_1x(u))=y'(z')$. Put $\mu=\theta'(z')/\sigma(\theta(u))\ne0$. By \ref{IV:gf:P4}, \ref{IV:gf:P6} at $u$ and at $z'$,
$\sigma_{\Lambda'}(z')^2=x'(z')\theta'(z')^2=\sigma(x(u))\mu^2\sigma(\theta(u))^2=\mu^2\sigma(\sigma_\Lambda(u)^2)$, and likewise $G'(z')=\mu^3\sigma(G(u))$.
\emph{Case $\theta'(z')=0$.} Take $u=t$, so $\theta(u)=0$ and the first identity holds. By \ref{IV:gf:P6} at zeros of $\theta$, $G(t)^2=\sigma_\Lambda(t)^6\ne0$
and $G'(z')^2=\sigma_{\Lambda'}(z')^6\ne0$ ($z'\in t'+\Lambda'$ is not in $\Lambda'$). Put $q=\sigma_{\Lambda'}(z')/\sigma(\sigma_\Lambda(t))$, $r=G'(z')/\sigma(G(t))$; then $r^2=q^6$, and
$\mu=r/q^2$ satisfies $\mu^2=q^2$, $\mu^3=r$, as required.
(d) As $\sigma(a)=a$, $\sigma([f](az))=(\sigma[f])(az)$. By (a), $[\sigma_{\Lambda'}^2]=[M'_{0,1,0}]=Q^2\sigma[\sigma_\Lambda^2]$, so
$[\sigma_{\Lambda'}(a\cdot)^2]=Q(az)^2(\sigma[\sigma_\Lambda^2])(az)$ and $[\theta'(a\cdot)]=Q(az)(\sigma[\theta])(az)$, while by (b) $[A]=Q^{2N}(\sigma[\sigma_\Lambda^2])(az)$ and
$[B]=Q^N(\sigma[\theta])(az)$. Both sides of $A(z)\theta'(az)^2=\sigma_{\Lambda'}(az)^2B(z)^2$ are entire with Taylor series
$Q^{2N}Q(az)^2(\sigma[\sigma_\Lambda^2])(az)(\sigma[\theta])(az)^2$, so they are equal. The constant terms give $A(0)=\sigma(\sigma_\Lambda(0)^2)=0$, $B(0)=\sigma(\theta(0))=1$. By
(c) at $z'=t'$ (where $\theta'=0$, so $u=t$), $A(t')=\mu^{2N}\sigma(\sigma_\Lambda(at)^2)$; so $A(t')=0$ gives $\sigma_\Lambda(at)=0$, i.e.\ $at\in\Lambda$ by \ref{IV:gf:P1}.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{LIN}\enspace the conjugate lattice]\label{IV:gf:conj}
Let $(\Lambda,t,a_1)$ be a normalised CM lattice and $\sigma\in\Aut(\C/K)$. There is exactly one lattice $\Lambda^\sigma$ with $g_2(\Lambda^\sigma)=\sigma(g_2(\Lambda))$,
$g_3(\Lambda^\sigma)=\sigma(g_3(\Lambda))$, and exactly one class $t^\sigma\in\frac12\Lambda^\sigma/\Lambda^\sigma$ with $\wp_{\Lambda^\sigma}(t^\sigma)=\sigma(\wp_\Lambda(t))$; and
$(\Lambda^\sigma,t^\sigma,\sigma(a_1))$ is a normalised CM lattice. Every normalised CM lattice $(\Lambda',t',a_1')$ with $a_1'=\sigma(a_1)$ has $\Lambda'=\Lambda^\sigma$ and
$t'\equiv t^\sigma\bmod\Lambda^\sigma$.
\end{lemma}
\begin{proof}
\emph{Existence and uniqueness.} $\sigma(g_2)^3-27\sigma(g_3)^2=\sigma(\Delta(\Lambda))\ne0$, so a lattice with invariants $(\sigma g_2,\sigma g_3)$ exists
\cite[Ch.~3, \S3, Cor.~2, p.~39]{Lang1987}. If $L$, $M$ both have these invariants, then $j(L)=j(M)$, so $L=\lambda M$ \cite[Ch.~3, \S3, Cor.~1, p.~39]{Lang1987};
as $g_k(\lambda M)=\lambda^{-2k}g_k(M)$, either $\lambda^4=\lambda^6=1$, so $\lambda=\pm1$; or $g_3=0$, $\lambda^4=1$, and $M$ is homothetic to $\Z[i]$, so $iM=M$; or
$g_2=0$, $\lambda^6=1$, and $M$ is homothetic to $\Z[e^{2\pi i/3}]$, so $e^{2\pi i/3}M=M$ (in the last two cases by Cor.~1 again, as $j(M)=1728$, resp.\
$0$; $g_3(\Z[i])=0$ and $g_2(\Z[e^{2\pi i/3}])=0$ by the homogeneity, as these lattices are stable under $i$, resp.\ $e^{2\pi i/3}$). In all cases $L=M$. Let $e=\wp_\Lambda(t)$, a root of $4X^3-g_2X-g_3$; then $\sigma(e)$ is a root of $4X^3-\sigma(g_2)X-\sigma(g_3)$, whose three roots are
the distinct values of $\wp_{\Lambda^\sigma}$ at the three nonzero classes of $\frac12\Lambda^\sigma/\Lambda^\sigma$ \cite[Ch.~1, \S2, p.~11]{Lang1987}. This gives $t^\sigma$.
Then $\sigma(a_1)^2=12\sigma(e)$ and $\wp''_{\Lambda^\sigma}(t^\sigma)=6\sigma(e)^2-\sigma(g_2)/2=\sigma(2)=2$: $P'=(\Lambda^\sigma,t^\sigma,\sigma(a_1))$ is a pointed lattice.
Conversely, if $(\Lambda',t',a_1')$ is pointed with $a_1'=\sigma(a_1)$, then (as in the proof of \cref{IV:gf:transport}(c)) $\wp_{\Lambda'}(t')=\sigma(e)$,
$g_2(\Lambda')=\sigma(g_2)$, $g_3(\Lambda')=\sigma(g_3)$, so $\Lambda'=\Lambda^\sigma$ and $t'\equiv t^\sigma$.

\emph{CM.} Let $a\in\cO_K\smallsetminus0$ and let $A$, $B$ be as in \cref{IV:gf:transport}(d) for $P$, $P'$. For $l\in\Lambda^\sigma$, $A(l)=j'(l,0)^{2N}A(0)=0$ and
$B(l)=j'(l,0)^NB(0)\ne0$, so $\sigma_{\Lambda^\sigma}(al)=0$, i.e.\ $al\in\Lambda^\sigma$: thus $\cO_K\Lambda^\sigma\subset\Lambda^\sigma$. If $at^\sigma\in\Lambda^\sigma$, then
$\sigma_{\Lambda^\sigma}(at^\sigma)=0$ while $\theta'(at^\sigma)\ne0$ (as $at^\sigma+t^\sigma\notin\Lambda^\sigma$), so $A(t^\sigma)=0$ and $at\in\Lambda$. Taking $a=\omega$ and $a=\bar\omega$ shows
$\omega t^\sigma,\bar\omega t^\sigma\notin\Lambda^\sigma$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace conjugate theta series]\label{IV:gf:Qone}
Let $P$, $P'$ be normalised CM lattices, $\sigma\in\Aut(\C/K)$ and $a_1'=\sigma(a_1)$. Then $\sigma[\theta]=[\theta']$; hence $Q=1$ in \cref{IV:gf:transport},
$\sigma[M_{a,b,c}]=[M'_{a,b,c}]$, and $[\tau f]=\sigma[f]$ for $f\in\Theta_m(\Lambda)$.
\end{lemma}
\begin{proof}
Let $a\in\cO_K\smallsetminus0$, $N=a\bar a$, and $A$, $B$ as in \cref{IV:gf:transport}(d). By \cref{IV:gf:mult}(d) for $P'$, $h(z)=\theta'(az)$ lies in $\Theta_N(\Lambda')$; its zeros are
simple. If $h(z)=0$, then $az\in t'+\Lambda'$, so $az\notin\Lambda'$, $\sigma_{\Lambda'}(az)\ne0$ and $B(z)=0$ by \cref{IV:gf:transport}(d). By \cref{IV:gf:sections}(c), $B=ch$,
and $c=1$ as $B(0)=h(0)=1$. So $[\theta'](az)=[B]=Q^N(\sigma[\theta])(az)$, while $[\theta'](az)=Q(az)(\sigma[\theta])(az)$; cancelling the invertible series
$(\sigma[\theta])(az)$, $Q(az)=Q(z)^N$. Take $a=\omega$, $N=\omega\bar\omega=(1+d)/4$, and suppose $Q\ne1$: $Q=1+z^nW$ with $n\ge1$, $W(0)\ne0$. Comparing coefficients of $z^n$
in $Q(\omega z)=Q(z)^N$ gives $\omega^n=N=\omega\bar\omega$, so $|\omega|^n=|\omega|^2$; as $|\omega|^2=(1+d)/4>1$, $n=2$ and $\omega=\bar\omega$, which is false. So $Q=1$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace finitely many translates]\label{IV:gf:finite}
Let $P_C=(\Lambda_C,t_C,a_{1})$ with $\Lambda_C=\Omega_0\cO_K$ and $P_D=(\Lambda_D,t_D,\sigma(a_{1}))$ be normalised CM lattices, $\sigma\in\Aut(\C/K)$, with theta functions
$\theta_C$, $\theta_D$. For every finite $S\subset K$ there is $v\in\Lambda_D$ with $\sigma[T_{s\Omega_0}\theta_C]=[T_{sv}\theta_D]$ for all $s\in S$.
\end{lemma}
\begin{proof}
\emph{Transport from $D$ to $C$.} Put $\rho=\sigma^{-1}$; then $a_1=\rho(\sigma(a_1))$. Apply \cref{IV:gf:transport} to $\rho$, $P_D$, $P_C$; by \cref{IV:gf:Qone} its $Q$ is $1$, so
$\tau:\Theta_m(\Lambda_D)\to\Theta_m(\Lambda_C)$ satisfies $[\tau f]=\rho[f]$, and $\rho[\theta_D]=[\theta_C]$, $\rho[\sigma_{\Lambda_D}^2]=[\sigma_{\Lambda_C}^2]$. Choose $n\in\Z_{\ge1}$ with $nS\subset\cO_K$,
put $w=\Omega_0/(2n^2)$, and let $w'\in\C$, $\mu\in\C^\times$ be given by \cref{IV:gf:transport}(c) at the point $z'=w$: $(\tau f)(w)=\mu^m\rho(f(w'))$.

\emph{(V) If $a\in\cO_K$, $f\in\Theta_m(\Lambda_D)$ and $g$ is entire with $[g]=\rho[f]$, then $g(aw)=\mu^{mN}\rho(f(aw'))$, $N=a\bar a$.} Indeed $f(a\cdot)\in\Theta_{mN}(\Lambda_D)$
(\cref{IV:gf:mult}(d)) and $[\tau(f(a\cdot))]=(\rho[f])(az)=[g](az)$, so $\tau(f(a\cdot))=g(a\cdot)$ and $g(aw)=\tau(f(a\cdot))(w)=\mu^{mN}\rho(f(aw'))$. Applied to
$(g,f)=(\theta_C,\theta_D)$, $(\sigma_{\Lambda_C}^2,\sigma_{\Lambda_D}^2)$, $(\theta_C(n\cdot),\theta_D(n\cdot))$: for $a\in\cO_K$, $\theta_C(aw)=0\iff\theta_D(aw')=0$; $aw\in\Lambda_C\iff aw'\in\Lambda_D$;
and $\theta_C(naw)=\mu^{n^2N}\rho(\theta_D(naw'))$.

\emph{The period.} Put $v=2n^2w'$. As $2n^2w=\Omega_0\in\Lambda_C$, (V) with $a=2n^2$ gives $v\in\Lambda_D$.

\emph{One $s\in S$.} Let $h(z)=(T_{s\Omega_0}\theta_C)(nz)$ and $f(z)=(T_{sv}\theta_D)(nz)$. As $ns\in\cO_K$, $ns\Omega_0\in\Lambda_C$ and $nsv\in\Lambda_D$, so $h\in\Theta_{n^2}(\Lambda_C)$ and
$f\in\Theta_{n^2}(\Lambda_D)$ (\cref{IV:gf:mult}(e)); let $g=\tau f\in\Theta_{n^2}(\Lambda_C)$, so $[g]=\rho[f]$. \emph{$g$ vanishes at the zeros of $h$.} If $h(z)=0$, then
$q=nz+s\Omega_0+t_C\in\Lambda_C$, so $n(2q-2t_C)=2n^2z+2ns\Omega_0\in\Lambda_C=2n^2w\cO_K$, i.e.\ $z=(b-2ns)w$ with $b\in\cO_K$; then $nz+s\Omega_0=nbw$, so
$\theta_C(nbw)=0$, hence $\theta_D(nbw')=0$ by (V). Since $n(b-2ns)w'+sv=nbw'$, $f((b-2ns)w')$ is a nonzero factor times $\theta_D(nbw')=0$, and (V) with $a=b-2ns$ gives
$g(z)=0$. By \cref{IV:gf:sections}(c) and \cref{IV:gf:mult}(b), $g=ch$ with $c\in\C$. \emph{$c=1$.} Put $p=n^2sw$, $p'=n^2sw'$, so $s\Omega_0=2p$, $sv=2p'$, and take
$a=-ns\in\cO_K$: $h(aw)=(T_{2p}\theta_C)(-p)=\theta_C(p)$ and $f(aw')=\theta_D(p')$ by \cref{IV:gf:mult}(b), so (V) gives $c\,\theta_C(p)=\mu^{n^2N}\rho(\theta_D(p'))$,
while (V) for $(\theta_C(n\cdot),\theta_D(n\cdot))$ and evenness give $\theta_C(p)=\mu^{n^2N}\rho(\theta_D(p'))$. If $\theta_C(p)\ne0$, $c=1$. If $\theta_C(p)=0$, then $\theta_D(p')=0$,
and the constant terms of $[ch]=\rho[f]$ give $c\,(T_{2p}\theta_C)(0)=\rho((T_{2p'}\theta_D)(0))$, i.e.\ $-c=-1$ by \cref{IV:gf:mult}(b). So $[h]=\rho[f]$, i.e.\
$\sigma([T_{s\Omega_0}\theta_C](nz))=[T_{sv}\theta_D](nz)$; as $\sigma(n)=n\ne0$, $\sigma[T_{s\Omega_0}\theta_C]=[T_{sv}\theta_D]$. The period $v$ does not depend on $s$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace odd class number]\label{IV:gf:oddh}
Every ideal class of $K$ is a square.
\end{lemma}
\begin{proof}
As the class group is finite, it suffices that $c^2=1$ implies $c=1$. Let $c=[\fa]$ with $c^2=1$. Since $\fa\bar\fa=(N\fa)$, $[\bar\fa]=c^{-1}=c$, so
$\bar\fa=\gamma\fa$ with $\gamma\in K^\times$, and comparing norms $\gamma\bar\gamma=1$. Put $\beta=1+\gamma$ if $\gamma\ne-1$ and $\beta=\sqrt{-d}$ if $\gamma=-1$; then
$\bar\beta\gamma=\beta$, so $\mathfrak b=\beta\fa$ satisfies $\bar{\mathfrak b}=\bar\beta\gamma\fa=\mathfrak b$. Write $\mathfrak b=\prod\mathfrak p^{e_{\mathfrak p}}$; then $e_{\mathfrak p}=e_{\bar{\mathfrak p}}$. A prime $\mathfrak p$ over
$p$ with $\mathfrak p\ne\bar{\mathfrak p}$ contributes with $\bar{\mathfrak p}$ a power of $\mathfrak p\bar{\mathfrak p}=(p)$; one with $\mathfrak p=(p)$ is principal. Otherwise
$\mathfrak p=\bar{\mathfrak p}$ and $(p)=\mathfrak p^2$; then $\cO_K/(p)\cong\mathbb F_p[X]/(X^2-X+\frac{1+d}4)$ (as $\cO_K=\Z[\omega]$) has nonzero nilpotents. For $p=2$ this
polynomial is $X(X+1)$ ($\frac{1+d}4$ is even), which is impossible; for odd $p$ the discriminant $-d$ is $\equiv0\bmod p$, so $p=d$, and then $\sqrt{-d}\in\mathfrak p$
(its square $-d$ lies in $\mathfrak p$) with $N(\sqrt{-d})=d=N\mathfrak p$, so $\mathfrak p=(\sqrt{-d})$. Hence $\mathfrak b$ is principal and $c=[\mathfrak b]=1$.
\end{proof}

\begin{proof}[Proof of \cref{IV:gf:CMtheta}]
(i) is \cref{IV:gf:conj}. (ii) is \cref{IV:gf:Qone} for $P=(\Lambda_0,t_0,a_1)$ and $P'=(\Lambda^\sigma,t^\sigma,\sigma(a_1))$, which is a normalised CM lattice by (i).

(iii) \emph{The lattice.} $\Lambda^\sigma$ is $\cO_K$-stable, and $\Lambda^\sigma\otimes\Q$ is a $K$-vector space of $\Q$-dimension $2$, so for $0\ne l_0\in\Lambda^\sigma$,
$\fa=l_0^{-1}\Lambda^\sigma$ is a finitely generated $\cO_K$-submodule of $K$, a fractional ideal (\ref{IV:CM1}). By \cref{IV:gf:oddh} there is an integral ideal
$\mathfrak c\ne0$ (multiply a representative by an integer) with $[\mathfrak c]^2=[\fa]$, i.e.\ $\mathfrak c^2=\gamma\fa$, $\gamma\in K^\times$. Put $e=N(\mathfrak c)$ and $\Omega=e\,l_0\gamma^{-1}$.
Then $\Lambda^\sigma=l_0\gamma^{-1}\mathfrak c^2=\Omega e^{-1}\mathfrak c^2$, and by \ref{IV:CM1}, $\operatorname{area}(\Lambda^\sigma)=|l_0\gamma^{-1}|^2N(\mathfrak c)^2\sqrt d/2=|\Omega|^2\sqrt d/2$.
Moreover $e\Omega\in\Lambda^\sigma$ (as $e^2=N(\mathfrak c)^2\in\mathfrak c^2$) and $\Lambda^\sigma\subset\Omega e^{-1}\cO_K$.

\emph{The adele.} Enumerate $K=\{s_1,s_2,\dots\}$ and put $S_k=\{s_1,\dots,s_k\}$. By \cref{IV:gf:finite} (with $P_C=(\Lambda_0,t_0,a_1)$, $P_D$ the conjugate) there is
$v_k\in\Lambda^\sigma$ with $\sigma[T_{s\Omega_0}\theta]=[T_{sv_k}\theta^\sigma]$ for $s\in S_k$; write $v_k=\Omega b_k$ with $b_k\in e^{-1}\cO_K\subset e^{-1}\widehat\cO_K$. The set
$e^{-1}\widehat\cO_K$ is compact and metrizable ($\widehat\cO_K=\prod_v\cO_{K,v}$, a countable product of compact metric spaces), so a subsequence $b_{k_i}$ converges to
some $\beta\in e^{-1}\widehat\cO_K$. Let $x\in K$, choose $m\in\Z_{\ge1}$ with $mx\in\cO_K$, and put $U=\beta x+2me\widehat\cO_K$, an open neighbourhood of $\beta x$. As
$b_{k_i}x\to\beta x$, there is $i$ with $b_{k_i}x\in U$ and $x\in S_{k_i}$; write $k=k_i$. Let $x'\in K\cap U$. Then $x'-b_kx\in2me\widehat\cO_K\cap K=2me\,\cO_K$, so
$x'\Omega=xv_k+2m\lambda$ with $\lambda=\kappa e\Omega$, $\kappa\in\cO_K$; here $\lambda\in\Lambda^\sigma$ (as $e\Omega\in\Lambda^\sigma$ and $\Lambda^\sigma$ is $\cO_K$-stable) and
$m\cdot xv_k=(mx)v_k\in\Lambda^\sigma$. By \cref{IV:gf:mult}(f) for $\Lambda^\sigma$, $T_{x'\Omega}\theta^\sigma=T_{xv_k}\theta^\sigma$, and since $x\in S_k$,
$\sigma[T_{x\Omega_0}\theta]=[T_{xv_k}\theta^\sigma]=[T_{x'\Omega}\theta^\sigma]$.

\emph{Change of $\Omega$.} If $\rho\in K^\times$, $\rho\bar\rho=1$, then $x'(\rho\Omega)=(\rho x')\Omega$, and $x'\in\rho^{-1}U$ iff $\rho x'\in U$; $\rho^{-1}U$ is a neighbourhood of
$\rho^{-1}\beta x$. So $(\rho\Omega,\rho^{-1}\beta)$ has the same property, and $\operatorname{area}(\Lambda^\sigma)=|\rho\Omega|^2\sqrt d/2$. (For it, $\Lambda^\sigma=\rho\Omega\,e^{-1}\rho^{-1}\mathfrak c^2$.)
\end{proof}

\begin{remark}[use in \cref{IV:lem:Cvac}(i)]\label{IV:gf:useCvac}
\cref{IV:gf:CMtheta}(iii) gives, for $\sigma\in\Aut(\C/K)$ and $x\in K$, $\sigma(\theta_x(0))=(T_{x'\Omega}\theta^\sigma)(0)$ for every $x'\in K\cap U$ (constant terms;
$\theta_x=T_{x\Omega_0}\theta$). $K\cap U\ne\varnothing$: choose $D\in\Z_{\ge1}$ with $D\beta x\in\widehat\cO_K$ and $a\in\cO_K$ with $a\equiv D\beta x\bmod 2meD\widehat\cO_K$
(possible as $\widehat\cO_K/M\widehat\cO_K=\cO_K/M\cO_K$); then $x'=a/D\in U$. Hence $|\sigma(\theta_x(0))|\le\sup_{u\in\C}|(T_u\theta^{\Lambda^\sigma})(0)|$ with $\Lambda^\sigma$ a
normalised CM lattice by \cref{IV:gf:CMtheta}(i). This is exactly the form (CM$_\theta$) used in the proof of \cref{IV:lem:Cvac}(i), with ``$\Omega$ a period of
$\Lambda^\sigma$'' made precise as $\Lambda^\sigma=\Omega N(\mathfrak c)^{-1}\mathfrak c^2$ (only $N(\mathfrak c)\Omega$ is a period in general). The rest of that proof (finitely many
normalised CM lattices, boundedness of $u\mapsto|T_u\theta(0)|$) is unchanged.
\end{remark}

\begin{remark}[use in \cref{IV:lem:A51conj}, gap (a)]\label{IV:gf:useA51}
(1) \emph{The conjugate lattice.} \cref{IV:def:cmlattice} defines $\Lambda_0^\sigma$ by the invariants $(\sigma g_2,\sigma g_3)$, $t^\sigma$ by $\wp(t^\sigma)=\sigma(\wp(t_0))$
and $a_1^\sigma=\sigma(a_1)$; by \cref{IV:gf:conj} this is well defined and a normalised CM lattice (which \cref{IV:def:cmlattice} asserts), and it is the only
normalised CM lattice with $a_1$-invariant $\sigma(a_1)$, with the point determined modulo $\Lambda_0^\sigma$. The conjugate datum in the formal proof is a chosen normalised CM lattice with $a_1$-invariant $\sigma(a_1)$; so it has the same lattice and the same point modulo the lattice,
and the same theta function, since $\theta$ depends on $t$ only modulo $\Lambda$ (replacing $t$ by $t+l$, $l\in\Lambda$, multiplies $T_t\sigma_\Lambda$ by a nonzero constant, by
\eqref{IV:gf:eq:Tcomp} and the law of $\sigma_\Lambda$, and $\theta$ is normalised by $\theta(0)=1$).
(2) \emph{The period.} \cref{IV:gf:CMtheta}(iii) gives $\Omega_\sigma:=\Omega$ with $\operatorname{area}(\Lambda_0^\sigma)=|\Omega_\sigma|^2\sqrt d/2$ and $\beta_\sigma:=\beta$, as required in gap (a). The
statement of gap (a) must be read with $\Omega_\sigma$ \emph{suitably chosen}, not arbitrary of the right modulus: what is proved allows replacing $\Omega_\sigma$ by
$\zeta\Omega_\sigma$ with $\zeta\in K^\times$, $|\zeta|=1$ (and $\beta_\sigma$ by $\zeta^{-1}\beta_\sigma$, by the last sentence of \cref{IV:gf:CMtheta}(iii)), not by an arbitrary $\zeta$ with $|\zeta|=1$. \cref{IV:lem:A51conj} now takes $\Omega_\sigma$ and $\beta_\sigma$ from \cref{IV:gf:CMtheta}(iii) directly, and $\beta_\sigma$ is an idele by \cref{IV:gf:betaunit}.
\end{remark}

\begin{lemma}[\NumberTag{ALG}\enspace the adele is an idele]\label{IV:gf:betaunit}
In \cref{IV:gf:CMtheta}(iii), $\beta\in\mathbb A_{K,f}^\times$; more precisely $\beta_{\mathfrak p}\ne0$ for every prime $\mathfrak p$ of $K$, and $\beta_{\mathfrak p}\in\cO_{K,\mathfrak p}^\times$ for
$\mathfrak p\nmid N(\mathfrak c)$. Also $\rho^{-1}\beta\in\mathbb A_{K,f}^\times$ ($\rho\in K^\times$, $\rho\bar\rho=1$); its components need not be units at the $\mathfrak p\nmid N(\mathfrak c)$ dividing $\rho$.
\end{lemma}
\begin{proof}
Write $e=N(\mathfrak c)$, so $\beta\in e^{-1}\widehat\cO_K$, $e\Omega\in\Lambda^\sigma$ and $\cO_K\Lambda^\sigma\subset\Lambda^\sigma$. \emph{$K$ is dense in $\mathbb A_{K,f}$:} given
$a\in\mathbb A_{K,f}$ and $M\in\N$, choose $D\in\N$ with $Da\in\widehat\cO_K$ and $c\in\cO_K$ with $c\equiv Da\bmod DM\widehat\cO_K$ ($\cO_K/DM\cO_K=\widehat\cO_K/DM\widehat\cO_K$); then
$c/D\in a+M\widehat\cO_K$.

\emph{Claim: if $y\in K$ and $\beta y\in e\widehat\cO_K$, then $y\in\cO_K$.} Let $U$ be the neighbourhood of $\beta y$ given by \cref{IV:gf:CMtheta}(iii) for $x=y$. Then
$U\cap(\beta y+e\widehat\cO_K)$ is a non-empty open set, so by density it contains some $y'\in K$; then $y'\in K\cap e\widehat\cO_K=e\cO_K$, so $l=y'\Omega\in e\Omega\cO_K\subset\Lambda^\sigma$, and
$T_l\theta^\sigma=\chi^\sigma(l)\theta^\sigma$ with $\chi^\sigma(l)=\pm1$ (\cref{IV:gf:mult}(a) for $\Lambda^\sigma$). By \cref{IV:gf:CMtheta}(iii),(ii),
$\sigma[T_{y\Omega_0}\theta]=[T_{y'\Omega}\theta^\sigma]=\pm[\theta^\sigma]=\pm\sigma[\theta]$, so $[T_{y\Omega_0}\theta]=\pm[\theta]$ and $T_{y\Omega_0}\theta=\pm\theta$ (entire functions with
the same Taylor series). Comparing zero sets (\ref{IV:gf:P1}): $t_0-y\Omega_0+\Lambda_0=t_0+\Lambda_0$, so $y\Omega_0\in\Lambda_0=\Omega_0\cO_K$ and $y\in\cO_K$.

\emph{Consequences.} Let $\mathfrak p$ be a prime of $K$, $h$ the class number, $\gamma\in\cO_K$ with $(\gamma)=\mathfrak p^h$, and $\pi\in\cO_K$ with $\ord_{\mathfrak p}\pi=1$. For
$k\ge0$ put $y_k=e^2\pi^{k(h-1)}\gamma^{-k}$; it is integral at every prime $\ne\mathfrak p$, and $\ord_{\mathfrak p}y_k=2\ord_{\mathfrak p}e-k$. At $v\ne\mathfrak p$,
$\beta_vy_k\in e^{-1}e^2\cO_{K,v}=e\cO_{K,v}$. (1) If $\beta_{\mathfrak p}=0$, then $\beta y_k\in e\widehat\cO_K$ for all $k$, and for $k>2\ord_{\mathfrak p}e$, $y_k\notin\cO_K$, against the
claim. (2) Let $\mathfrak p\nmid e$. Then $\beta_{\mathfrak p}\in\cO_{K,\mathfrak p}$. If $\beta_{\mathfrak p}$ were not a unit, then $\ord_{\mathfrak p}(\beta_{\mathfrak p}y_1)\ge0=\ord_{\mathfrak p}e$, so
$\beta y_1\in e\widehat\cO_K$ while $\ord_{\mathfrak p}y_1=-1$, against the claim. Hence $\beta_{\mathfrak p}$ is a unit for the almost all $\mathfrak p\nmid e$ and non-zero for the
finitely many others: $\beta$ is an idele. For $\rho^{-1}\beta$ note that $\rho\in K^\times$ is an idele.
\end{proof}
 
\subsection{The exponent on one curve}\label{IV:subsec:A12}
For a series $F\in\IVcp[[z]]$, $m\ge1$ and $i\in\Z$, let $F^{[i\bmod m]}$ be the part of $F$ in the degrees $\equiv i\bmod m$. If $m\mid q-1$
and $\mu_m$ denotes the $m$-th roots of unity in $\IVcp$, then $F^{[i\bmod m]}(z)=\frac1m\sum_{\zeta\in\mu_m}\zeta^{-i}F(\zeta z)$.
The \emph{formal parameter} is $T=y^{[1\bmod q-1]}$ and the \emph{flat part} of $g$ is $g^\flat=g^{[p+1\bmod q-1]}$. Let $i_0$ be the least
positive integer $\equiv p+1\bmod q-1$: $i_0=p+1$ if $p$ is inert, $i_0=2$ if $p=d$; in both cases $2\le i_0<q-1$.

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace the formal parameter]\label{IV:lem:formalT}
The formal parameter has the following properties.
\begin{enumerate}[label=(\roman*)]
\item $T\in\IVo[[y]]$, $T=z+O(z^2)$, and $\IVo[[y]]=\IVo[[T]]$. For $F\in\IVo[[y]]$, $F^{[i\bmod q-1]}=lT^{i}+T^{i+q-1}H$ with $l\in\IVo$,
$H\in\IVo[[y]]$, for $0\le i<q-1$.
\item $T(\pi_pz)=G(T)$ with $G\in\IVo[[X]]$ supported in the degrees $\equiv1\bmod q-1$, $G=\pi_pX+b_1X^q+\sum_{i\ge2}b_iX^{1+i(q-1)}$,
and $b_1\in\IVo^\times$.
\item There is $\varpi$ with $v(\varpi)=\rho_p$ such that $Y:=T(\varpi z)/\varpi\in\IVo[[z]]$, $Y-Y^q\equiv z$ and
$Y\equiv\sum_{j\ge0}z^{q^j}\pmod{\pi_p}$.
\item For every $F\in\IVo[[y]]$ and every $\varpi'$ with $v(\varpi')\ge\rho_p$, $F(\varpi'z)$ is integral. Every $F\in\IVo[[y]]$ is
integral in the degrees $<q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By \ref{IV:C2}--\ref{IV:C3}, $\zeta^{-1}y(\zeta z)\in\IVo[[y]]$ for $\zeta\in\mu_{q-1}$, and $q-1$ is a unit, so $T=\frac1{q-1}\sum_\zeta\zeta^{-1}y(\zeta z)\in\IVo[[y]]$.
Its linear term is $1$, so $y=T+\dots$ is an integral series in $T$ (invert), and $\IVo[[y]]=\IVo[[T]]$. Since $T$ has only degrees
$\equiv1$, substituting $T$ commutes with taking parts: $F(T)^{[i]}=F^{[i]}(T)$ for $F\in\IVo[[X]]$; and $F^{[i]}(X)=lX^i+X^{i+q-1}H(X)$.
(ii) By \ref{IV:C2} with $\xi=\pi_p$ and closure of $\IVo[[y]]$ under substitution of its elements, $T(\pi_pz)\in\IVo[[T]]$, say $=G(T)$. Since
$T(\pi_pz)$ has only degrees $\equiv1$, so has $G$ (by (i)); its linear coefficient is $\pi_p$. Modulo $\mathfrak m$, $G$ starts with $b_1X^q$
(the coefficients $b_i$, $i\ge2$, sit in degrees $>q$), and its order equals the order of $y(\pi_pz)$ in $y$, which is $\le q$ by \ref{IV:C4}
(the order of a series modulo $\mathfrak m$ does not depend on the choice of parameter $T$ or $y$). Hence $b_1$ is a unit.
(iii) Choose $\varpi$ with $\varpi^{q-1}=-\pi_p/b_1$; then $v(\varpi)=\rho_p$. Put $Y'=T(\varpi z)/\varpi=z+\dots$. Then
\[
\frac{Y'(\pi_pz)}{\pi_p}=\frac{G(\varpi Y')}{\varpi\pi_p}=Y'-Y'^q+\pi_pE(Y'),\qquad E(X)=\sum_{i\ge2}b_i\Bigl(\frac{-1}{b_1}\Bigr)^{i}\pi_p^{\,i-2}X^{1+i(q-1)},
\]
using $\varpi^{i(q-1)}/\pi_p=(-1/b_1)^i\pi_p^{i-1}$. $E$ is integral of order $\ge2$. Comparing coefficients of $z^n$: $(\pi_p^{n-1}-1)c_n$ equals
$-[z^n]Y'^q+\pi_p[z^n]E(Y')$, which only involves $c_k$, $k<n$; as $\pi_p^{n-1}-1$ is a unit for $n\ge2$, induction gives $Y'\in\IVo[[z]]$.
Reducing the displayed equation modulo $\pi_p$ (the left side is $\sum c_n\pi_p^{n-1}z^n\equiv z$) gives $Y-Y^q\equiv z$ for $Y=Y'$. Let
$S=\sum_jz^{q^j}$; modulo $p$ (hence modulo $\pi_p$), $S^q\equiv\sum_jz^{q^{j+1}}$, so $S-S^q\equiv z$, and $D=Y-S$ satisfies
$D\equiv Y^q-S^q\equiv D^q$; as $D(0)=0$, comparing lowest-order terms gives $D\equiv0$.
(iv) $F=F_0(T)$ with $F_0$ integral, and $T(\varpi'z)=\varpi Y(\varpi'z/\varpi)$ is integral of order $\ge1$ with all
coefficients of valuation $\ge0$; substituting into $F_0$ gives an integral series. For the last claim, $T=z+O(z^q)$ (degrees
$\equiv1\bmod q-1$), so $F_0(T)\equiv F_0(z)$ in degrees $<q$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace the scaled formal parameter at every prime]\label{IV:lem:formalTall}
Let $p$ be any prime (split, inert or $p=d$; $p=2$ allowed), $\iota\colon\C\to\IVcp$, and put, as in the formal proof,
\[
\pi_p=\begin{cases}\sqrt{-d}&p=d,\\ p&p\ne d,\end{cases}\qquad q_p=\begin{cases}p^2&\chi_K(p)=-1,\\ p&\text{otherwise},\end{cases}\qquad
\rho_p=\frac{v(\pi_p)}{q_p-1},\qquad\gamma_p=\frac1{p-1}-\rho_p .
\]
So at a split $p$: $\pi_p=p$ (not a prime of $K$), $q_p=p$, $\rho_p=\frac1{p-1}$, $\gamma_p=0$. Let $T=y^{[1\bmod q_p-1]}$. Then (i)--(iv) of \cref{IV:lem:formalT}
hold verbatim with these $\pi_p,q_p,\rho_p$: $T\in\IVo[[y]]=\IVo[[T]]$; $T(\pi_pz)=G(T)$ with $G=\pi_pX+b_1X^{q_p}+\dots$ supported in degrees $\equiv1\bmod q_p-1$ and $b_1$ a unit;
there is $\varpi$ with $v(\varpi)=\rho_p$ such that $Y=T(\varpi z)/\varpi\in\IVo[[z]]$, $Y-Y^{q_p}\equiv z$ and $Y\equiv\sum_jz^{q_p^j}\pmod{\pi_p}$; and $F(\varpi'z)$ is integral for
$F\in\IVo[[y]]$, $v(\varpi')\ge\rho_p$.
\end{lemma}
\begin{proof}
The proof of \cref{IV:lem:formalT} uses only: \ref{IV:C1}, \ref{IV:C2} for $\xi=\pi_p$ and for the pairs of \ref{IV:C3}, the height bound \ref{IV:C4}, and $\pi_p\mid p$,
$q_p$ a power of $p$, $\pi_p^{\,n-1}-1$ a unit for $n\ge2$. (Ell1), (Ell2) are proved (\cref{IV:prop:A12inputs}) for every prime: the curve has good
reduction everywhere ($a_1^4-64$ is a unit at every prime). (Ell3) at split $p$: $\zeta\in\mu_{p-1}$ lies in
$\Z_p$, so it is a limit of rational integers $\xi_n$, and $\xi_n\bar\xi_n=\xi_n^2\to\zeta^2=\zeta^{p+1}$. (Ell4) at split $p$ (ordinary reduction): write
$p^h=\xi\bar\xi$ with $\xi\in\cO_K$ and $\iota(\bar\xi)$ a unit (possible since $p\cO_K=\mathfrak p\bar{\mathfrak p}$ and the class group is finite). The order modulo
$\mathfrak m$ of $y(\beta z)$ in $y$ is multiplicative in $\beta$, equals $1$ for $\beta=\bar\xi$ (a unit: $y(\bar\xi z)=\bar\xi y+\dots$), and is $\le\beta\bar\beta$ for every
$\beta\in\cO_K\smallsetminus0$ (inseparable degree at most the degree, \cref{IV:gf:lem:insep}). Hence $o(p)^h=o(\xi)o(\bar\xi)=o(\xi)\le p^h$, so $o(p)\le p=q_p$.
The rest of the proof is unchanged (the formal proof has no hypothesis on $p$ and uses this for sharpness).
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\,\NumberTag{GAL}\enspace Frobenius congruence]\label{IV:lem:frob}
$q\,g(z)-g(\pi_pz)=\pi_p\,G_1$ with $G_1\in\IVo[[y]]$; equivalently $\theta(\pi_pz)=\theta(z)^q(1+\pi_pH)$ with $H\in\IVo[[y]]$.
\end{lemma}
\begin{proof}
Write $g=\sum_ng_nz^n$, $\pi=\pi_p$. \emph{Step 1: low degrees.} We claim $v(\pi)+v(g_n)\ge0$ for $n<q$. For $n\le1$, $g_n=0$ ($g$ is even).
For $n=2$ this is \ref{IV:C5}, as $v(\pi)\ge v(\sqrt{-d})$ ($=0$ if $p\neq d$). For $3\le n<q$, $g''=g''(0)+x$ gives
$n(n-1)g_n=[z^{n-2}]x$, which is integral by \ref{IV:C1} and \cref{IV:lem:formalT}(iv); one of $n,n-1$ is prime to $p$, and the
other, being $<q$, has valuation $\le v(\pi)$ ($v(n)\le1$ if $q=p^2$, $v(n)=0$ if $q=p$), whence the claim. Consequently the coefficient
$(q-\pi^n)g_n$ of $qg-g(\pi z)$ has valuation $\ge v(\pi)$ for $n<q$, because $v(q-\pi^n)\ge\min(v(q),nv(\pi))\ge2v(\pi)$ for $n\ge2$
($v(q)=2v(\pi)$ in both cases).
\emph{Step 2.} By \ref{IV:C6}, $R(x)=\theta(\pi z)/\theta(z)^q=\exp(qg-g(\pi z))$. By Step~1 and \cref{IV:lem:expint}(i) applied in degrees
$<q$ (note $v(\pi)\ge\frac12\ge\frac1{p-1}$, $p\ge3$), $R(x)\equiv1\pmod\pi$ in degrees $<q$. Since $x=z^2(1+O(z))$ is integral in degrees $<q$
and $2\deg R<q$, triangular inversion ($[z^{2i}]R(x)=R_i+\sum_{i'<i}R_{i'}[z^{2i}]x^{i'}$) shows that every coefficient of $R-1$ is
$\equiv0\pmod\pi$. Hence $R(x)=1+\pi H$ with $H=\pi^{-1}(R-1)(x)\in\IVo[[y]]$ by \ref{IV:C1}.
\emph{Step 3.} $\pi G_1:=qg-g(\pi z)$ has no constant term and $\exp(\pi G_1)=1+\pi H$. Then $G_1=\pi^{-1}\log(1+\pi H)=\sum_{n\ge1}(-1)^{n-1}\pi^{n-1}H^n/n$,
and $v(\pi^{n-1}/n)\ge(n-1)/2-v_p(n)\ge0$ (if $p\mid n$ then $n\ge p\ge3$ and $v_p(n)\le\log_pn\le(n-1)/2$); the series converges in $\IVo[[y]]$ (which is closed).
\end{proof}
\begin{unnumberedremark}[Relation to the literature]
Congruences of this kind for elliptic functions at primes of supersingular reduction belong to the theory of elliptic
units and of Coleman's norm operator (see \cite{deShalit1987}); the proof above uses only \ref{IV:C6}
and the low-degree integrality of Step~1.
\end{unnumberedremark}

\begin{theorem}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace one-curve exponent]\label{IV:thm:A12}
Let $p$ be non-split, $\Lambda$ a CM lattice, and $\varpi$, $Y$ as in \cref{IV:lem:formalT}(iii). Define $\Xi_1=-g^\flat(\varpi z)/\IVcw$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\theta(\varpi z)=W(z)\exp\bigl(\IVcw\,\Xi_1(z)\bigr)$ with $W\in\IVo[[z]]$, $W(0)=1$.
\item $\Xi_1\in\IVo[[z]]$, $\Xi_1(0)=0$, and there is $\lambda\in\IVo$ with
\[
\Xi_1\equiv\lambda\,Y^{p+1}\ (p\text{ inert}),\qquad \Xi_1\equiv\lambda\bigl(Y^2-\tfrac12z^2\bigr)\ (p=d)\pmod{\pi_p}.
\]
\item Consequently $\Xi_1\equiv\sum_{e\in\IVIo}\sum_{j\ge0}\lambda_{ej}\,(z^{p^e}z)^{p^j}\pmod{\pi_p}$, with $\lambda_{ej}=\lambda$ if $p$ is inert, and
$\lambda_{00}=\lambda/2$, $\lambda_{0j}=\lambda$ $(j\ge1)$, $\lambda_{ej}=2\lambda$ $(e\ge1)$ if $p=d$.
\item If $p$ is inert, $\lambda$ is a unit.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $\pi=\pi_p$, $q=q_p$, $i_0$ as above.

\emph{Step 1: averaging.} By definition $g^\flat=\frac1{q-1}\sum_{\zeta\in\mu_{q-1}}\zeta^{-(p+1)}g(\zeta z)$, so
\[
\exp\bigl((q-1)(g^\flat-g)\bigr)=\prod_{\zeta\in\mu_{q-1}}\exp\bigl(\zeta^{-(p+1)}g(\zeta z)-g(z)\bigr).
\]
Apply \ref{IV:C2} to $(\zeta^{-1},\zeta^{-(p+1)})\in\mathcal N_p$ (by \ref{IV:C3}): $\exp(\zeta^{-(p+1)}g(z)-g(\zeta^{-1}z))\in\IVo[[y]]$; substitute
$z\mapsto\zeta z$, which preserves $\IVo[[y]]$ since $y(\zeta z)\in\IVo[[y]]$. So each factor lies in $\IVo[[y]]$, and by
\cref{IV:lem:expint}(ii) (with $m=q-1$ prime to $p$), $\exp(g^\flat-g)\in\IVo[[y]]$. Hence $\theta=\exp(-g)=\exp(g^\flat-g)\exp(-g^\flat)$ and, by
\cref{IV:lem:formalT}(iv), $W(z):=\exp(g^\flat-g)(\varpi z)$ is integral; $\exp(-g^\flat(\varpi z))=\exp(\IVcw\Xi_1)$ by definition. This is (i).

\emph{Step 2: the functional equation.} Taking the part in degrees $\equiv p+1\bmod q-1$ of \cref{IV:lem:frob} (this commutes with $z\mapsto\pi z$
and with scalars), and using \cref{IV:lem:formalT}(i) for $G_1^{[p+1]}=G_1^{[i_0]}$:
$q\,g^\flat-g^\flat(\pi z)=\pi\bigl(lT^{i_0}+T^{i_0+q-1}H\bigr)$, $l\in\IVo$, $H\in\IVo[[y]]$. Substitute $z\mapsto\varpi z$ and use
$T(\varpi z)=\varpi Y$ and \cref{IV:lem:formalT}(iv) for $H(\varpi z)$: with $f(z)=g^\flat(\varpi z)$,
\[
q f(z)-f(\pi z)=\pi\varpi^{i_0}\bigl(lY^{i_0}+\varpi^{q-1}R_1\bigr),\qquad R_1\in\IVo[[z]].
\]
Divide by $-q\IVcw$. Since $[z^n]\Xi_1=-[z^n]f/\IVcw$, for every $n$
\begin{equation}\label{IV:eq:funceq}
\Bigl(1-\frac{\pi^n}q\Bigr)[z^n]\Xi_1=u\,l\,[z^n]Y^{i_0}+u\,\varpi^{q-1}[z^n]R_1,\qquad u=-\frac{\pi\varpi^{i_0}}{q\IVcw}.
\end{equation}
Here $v(u)=0$: for inert $p$, $u=-\pi\varpi^{p+1}p/(p^2\varpi^{p+1})=-1$; for $p=d$, $u=-\pi/\varpi^{p-1}$ and $(p-1)\rho_p=\frac12=v(\pi)$. And
$v(\varpi^{q-1})=v(\pi)$. Put $\lambda=ul\in\IVo$. Then $(1-\pi^n/q)[z^n]\Xi_1\equiv\lambda[z^n]Y^{i_0}\pmod\pi$ for all $n$.

\emph{Step 3: solving degree by degree.} $\Xi_1$ has only degrees $\equiv p+1\equiv i_0\bmod q-1$, so $[z^n]\Xi_1=0$ for $n<i_0$, in particular
$\Xi_1(0)=0$. For $n>2$, $\pi^n/q$ equals $p^{n-2}$ (inert) or $-\pi^{n-2}$ ($p=d$, using $\pi^2=-d=-q$), so $1-\pi^n/q\equiv1\pmod\pi$ is a unit; then
$a=[z^n]\Xi_1$ satisfies $a(1-\varepsilon)=b+\pi c$ with $b,c$ integral and $\pi\mid\varepsilon$, whence $a$ is integral and $a\equiv b$. For inert
$p$ every $n$ is $<i_0=p+1$ or $>2$, so $\Xi_1\equiv\lambda Y^{p+1}$. For $p=d$ it remains $n=2$, where $1-\pi^2/q=2$: $2[z^2]\Xi_1\equiv\lambda[z^2]Y^2$,
and $[z^2]Y^2\equiv1$ by \cref{IV:lem:formalT}(iii) (since $Y\equiv z+z^p+\dots$, $p\ge3$); so $[z^2]\Xi_1\equiv\lambda/2\equiv\lambda([z^2]Y^2-\frac12)$, and
$\Xi_1\equiv\lambda(Y^2-\frac12z^2)$. This proves (ii).

\emph{Step 3$'$: the monomials.} Modulo $\pi$ we may replace $Y$ by $S=\sum_jz^{q^j}$, and modulo $p$ the $p$-th power is additive. If $p$ is
inert, $S^{p+1}=S^p\cdot S\equiv\sum_{a\text{ odd}}z^{p^a}\cdot\sum_{b\text{ even}}z^{p^b}$. The map $(a,b)\mapsto(e,j)=(|a-b|,\min(a,b))$ is a
bijection from pairs (odd, even) to pairs ($e$ odd, $j\ge0$), and $z^{p^a+p^b}=(z^{p^e}z)^{p^j}$; so $S^{p+1}\equiv\sum_{e\text{ odd}}\sum_j(z^{p^e}z)^{p^j}$.
If $p=d$, $S^2-\frac12z^2=\frac12z^2+\sum_{j\ge1}z^{2p^j}+2\sum_{e\ge1}\sum_{j\ge0}(z^{p^e}z)^{p^j}$. This is (iii).

\emph{Step 4: the unit.} Let $p$ be inert, $p=2\mu+1$. By (ii)--(iii), $\lambda\equiv[z^{p+1}]\Xi_1=-p\,g_{p+1}$, and $g''=g''(0)+x$ gives
$(p+1)p\,g_{p+1}=[z^{p-1}]x$; as $p+1$ is a unit it suffices that $h_1:=[z^{p-1}]x$ is a unit. Let $h_n=[z^{p-1}]x^n$. From $x''=6x^2+a_1^2x+2$
(which follows from $x'^2=4x^3+a_1^2x^2+4x$) one gets $(x^nx')'=(4n+6)x^{n+2}+(n+1)a_1^2x^{n+1}+(4n+2)x^n$. The coefficient of $z^{p-1}$ of the
left side is $p\,[z^p](x^nx')$, and $x^nx'$ is integral in degrees $<q=p^2$ (\cref{IV:lem:formalT}(iv)), so
$(4n+6)h_{n+2}+(n+1)a_1^2h_{n+1}+(4n+2)h_n\equiv0\pmod{\mathfrak m}$. If $h_1\in\mathfrak m$, then, since $h_0=0$ and $4n+6=2(2n+3)$ is a unit
for $2n+3<p$, induction gives $h_n\in\mathfrak m$ for all $n\le\mu$. But $h_\mu=[z^{2\mu}]x^\mu=1$ since $x=z^2+\dots$. So $h_1$ is a unit.
\end{proof}

\begin{remark}[sources and comparison]\label{IV:rem:A12}
The
scaling of \cref{IV:lem:formalT}(iii) is that of a Lubin--Tate formal group \cite{LubinTate1965} (not used as an input): $[\pi_p]$ is an endomorphism with linear
term $\pi_p$ and reduction of order $q_p$, and $Y$ is the Lubin--Tate coordinate rescaled by $\varpi$.
Theorem~\ref{IV:thm:A12} for inert $p$ is
related to the one-variable bound stated without proof in \cite[Thm.~4.1]{BannaiKobayashi2006v1} (related work only; not used). Divisibility of
the Taylor coefficients of CM theta and Eisenstein--Kronecker series at supersingular primes goes back to Katz \cite{Katz1981} (one variable, via Cartier duality). What is changed here: an explicit normal form with constants,
at inert $p$ and at $p=d$, and its extension to products along tight frames (\cref{IV:thm:A13}); the proofs are those of this section. The averaging in Step~1 replaces the
use of the full formal-group logarithm: only the part of $g$ in one class of degrees is non-integral after scaling, and this part is a
function of $Y$ modulo $\pi_p$ by the functional equation.
\end{remark}

\subsection{The normal form of theta products}\label{IV:subsec:A13}
Let $\mathcal I$ be a finite set (coordinates). We use variables $z=(z_{\tau,i})_{\tau\in\Phi,\,i\in\mathcal I}$. For $u\in E^{\mathcal I}$ put
\[
u^\dagger z=\sum_{\tau\in\Phi}\sum_{i\in\mathcal I}\overline{\tau(u_i)}\,z_{\tau,i}.
\]
\begin{definition}[tight frames, couplings, normal form]\label{IV:def:frame}
\begin{enumerate}[label=(\roman*)]
\item A \emph{tight frame} (resolution of the identity) is a finite family $(u_\ell,m_\ell)_{\ell\in L}$, $u_\ell\in E^{\mathcal I}$,
$m_\ell\in\N$, with $\sum_\ell m_\ell\,\tau(u_{\ell,i'})\,(u_\ell^\dagger z)=z_{\tau,i'}$ for all $(\tau,i')$; equivalently
$\sum_\ell m_\ell u_\ell u_\ell^\dagger=\mathrm{id}$ on $E^{\mathcal I}$ with its standard Hermitian form. It is \emph{integral above $p$} if all coordinates of all
$u_\ell$ are integral at the primes above $p$.
\item For $e\ge0$ the \emph{coupling} is $\Gamma_e(z)=\sum_{\tau\in\Phi}\sum_{i\in\mathcal I}z_{\tau,i}^{\,p^e}\,z_{-p^e\cdot\tau,\,i}$, homogeneous of degree $p^e+1$.
\item A series $F\in\IVcp[[z]]$ has the \emph{normal form} at $p$ with $(\varpi,(\lambda_{ej}))$ if
\[
F(\varpi z)=W(z)\exp\Bigl(\IVcw\sum_{e\in\IVIo}\sum_{j\ge0}\lambda_{ej}\Gamma_e(z)^{p^j}\Bigr),\qquad W\in\IVo[[z]].
\]
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{ALG}\enspace the exponent may be taken modulo $\pi_p$]\label{IV:lem:modpi}
Let $v(\varpi)=\rho_p$ and $\Xi,\Xi'$ integral without constant term with $\Xi\equiv\Xi'\pmod{\pi_p}$. If $F(\varpi z)=W\exp(\IVcw\Xi)$ with $W$
integral, then $F(\varpi z)=W'\exp(\IVcw\Xi')$ with $W'=W\exp(\IVcw(\Xi-\Xi'))$ integral.
\end{lemma}
\begin{proof}
$\Xi-\Xi'=\pi_pG$ with $G$ integral, and $v(\IVcw\pi_p)=\frac1{p-1}$ by \eqref{IV:eq:cwpi}; apply \cref{IV:lem:expint}(i).
\end{proof}

\begin{theorem}[\GeometryTag{GEO}\,\NumberTag{ALG}\enspace normal form of theta products]\label{IV:thm:A13}
Let $p$ be non-split. There are $\varpi$ with $v(\varpi)=\rho_p$ and constants $\lambda_{ej}\in\IVo$ ($e\in\IVIo$, $j\ge0$), with $\lambda_{e0}$ a unit for
odd $e$ when $p$ is inert, such that for every finite set $\mathcal I$, every tight frame $(u_\ell,m_\ell)_{\ell\in L}$ integral above $p$ and every series
$H=H_0\bigl((y(u_\ell^\dagger z))_{\ell\in L}\bigr)$ with $H_0\in\IVo[[X_\ell:\ell\in L]]$, the series
\[
F(z)=\prod_{\ell\in L}\theta(u_\ell^\dagger z)^{m_\ell}\cdot H(z)
\]
has the normal form at $p$ with $(\varpi,(\lambda_{ej}))$. The constants depend on $p$ and the curve only, not on $\mathcal I$, the frame or $H$.
\end{theorem}

\begin{proof}
Take $\varpi,W_1,\Xi_1,\lambda_{ej}$ from \cref{IV:thm:A12}. The coefficients $\mu_{\ell,(\tau,i)}=\overline{\tau(u_{\ell,i})}$ of the linear forms
$L_\ell=u_\ell^\dagger z$ are integral. Hence:
(a) $\theta(L_\ell(\varpi z))=\theta(\varpi L_\ell(z))=W_1(L_\ell)\exp(\IVcw\Xi_1(L_\ell))$ with $W_1(L_\ell)$ integral;
(b) $y(\varpi L_\ell)$ is integral (by \cref{IV:lem:formalT}(iv)), so $H(\varpi z)=H_0((y(\varpi L_\ell))_\ell)$ is integral.
Therefore $F(\varpi z)=W\exp\bigl(\IVcw\sum_\ell m_\ell\Xi_1(L_\ell)\bigr)$ with $W$ integral. By \cref{IV:lem:modpi} it suffices to show
\begin{equation}\label{IV:eq:sumcoupling}
\sum_\ell m_\ell\,\Xi_1(L_\ell)\equiv\sum_{e\in\IVIo}\sum_{j\ge0}\lambda_{ej}\Gamma_e^{\,p^j}\pmod{\pi_p}.
\end{equation}
By \cref{IV:thm:A12}(iii) and substitution, $\Xi_1(L_\ell)\equiv\sum_{e,j}\lambda_{ej}(L_\ell^{p^e}L_\ell)^{p^j}$. Modulo $p$, $p^j$-th powers are additive, so
$\sum_\ell m_\ell(L_\ell^{p^e}L_\ell)^{p^j}\equiv\bigl(\sum_\ell m_\ell L_\ell^{p^e}L_\ell\bigr)^{p^j}$ (write the sum with multiplicities as a sum of
$\sum_\ell m_\ell$ terms). It remains to show, for $e\in\IVIo$,
\begin{equation}\label{IV:eq:GammaFrame}
\sum_\ell m_\ell\,L_\ell^{\,p^e}L_\ell\equiv\Gamma_e\pmod{\pi_p}.
\end{equation}
Again by additivity of $p^e$-th powers and \cref{IV:prop:A11} (second congruence, for $\xi=u_{\ell,i}$):
$L_\ell^{p^e}\equiv\sum_{\tau,i}\overline{\tau(u_{\ell,i})}^{\,p^e}z_{\tau,i}^{p^e}\equiv\sum_{\tau,i}(-p^e\cdot\tau)(u_{\ell,i})\,z_{\tau,i}^{p^e}$. Hence,
\[
\sum_\ell m_\ell L_\ell^{p^e}L_\ell\equiv\sum_{\tau,i}z_{\tau,i}^{p^e}\sum_\ell m_\ell\,(-p^e\cdot\tau)(u_{\ell,i})\,L_\ell=\sum_{\tau,i}z_{\tau,i}^{p^e}z_{-p^e\cdot\tau,i},
\]
by the tight-frame identity at the place $-p^e\cdot\tau$. This is $\Gamma_e$.
\end{proof}

\begin{remark}
The formal proof establishes \eqref{IV:eq:GammaFrame} and \eqref{IV:eq:sumcoupling}. The normal form is invariant under $z\mapsto\xi z$ with
$\xi$ integral, with $\lambda_{ej}$ replaced by $\xi^{(p^e+1)p^j}\lambda_{ej}$ , because $\Gamma_e$ is homogeneous of degree $p^e+1$; so only $v(\varpi)$ matters.
\end{remark}

\subsection{Standard data are theta products}\label{IV:subsec:A14}
This subsection connects the jets of the kernels of the upper chain with \cref{IV:thm:A13}. We use from Part~III: the standard
Hermitian space $I_n$ of rank $n$ over $E$; the Weil idele $\alpha$ (Part~III, Definition~\xlab{p3:def:weildata} and Lemma~\xlab{p3:lem:weildataexist}(b)) and
the lattice $\fa_0=E\cap\alpha\hat\cO$, so that $(\fa_0)^n$ is the set of $\gamma\in E^n$ with $\alpha^{-1}\gamma$ integral; the Schwartz space
$\cS(I_n)$ with the Weil representation $\varrho$ of the Heisenberg group, the vacuum $\mathbf 1$ (Gaussian times the indicator of the
self-dual lattice), the scaled finite Heisenberg operators $\mathsf H(x)=\psi_f(\tfrac12c_\jmath\jmath\alpha\bar\alpha\langle x,x\rangle_W)\,\varrho(\alpha x)$ for $x\in(\Af\otimes E)^n$ (Part~III, Definition~\xlab{p3:def:heisenberg}; see \cref{IV:subsec:notation}, ``Heisenberg operators''),
and the theta functional $\theta_{\mathrm W}$ (written $\theta$ in Part~III and in \cref{IV:sec:A3}; here $\theta$ is the theta function of the curve), so that a vector $f$ is read as the function $y\mapsto f(y):=\theta_{\mathrm W}(\varrho(y)f)$.

\emph{The trace property of $\fa_0$}: for $x,y\in\fa_0$, $\sum_{\tau\in\Phi}\tau(x)\overline{\tau(y)}=
\Tr_{E/K}(x\bar y)\in\cO_K$. Indeed $\alpha\bar\alpha$ times a generator of the different of $E/K$ is integral, so $x\bar y$ lies in the inverse
different. The vectors $\zeta^i$ lie in $\cO_E\subset\fa_0$.

\begin{definition}[curve, period, translates; jet series; standard data]\label{IV:def:standard}
\begin{enumerate}[label=(\roman*)]
\item Fix the CM lattice $\Lambda_0=\Omega_0\cO_K$ of the formal proof with its theta function
$\theta$ (\cref{IV:def:CMlattice}); $\Omega_0\in\C^\times$ is its \emph{period}. For $u\in\C$ the \emph{twisted translate} is
$(T_u\theta)(z)=\exp\bigl(-\pi(z\bar u+|u|^2/2)/A\bigr)\theta(z+u)$, $A=\operatorname{area}(\Lambda_0)$; for $x\in K$ put $\theta_x=T_{x\Omega_0}\theta$.
$|T_u\theta(0)|$ depends only on $u\bmod\Lambda_0$.
\item For $c\in\C$ and $f\in\cS(I_n)$ the \emph{jet series} $J_c(f)$ is the power series in variables $z_{\tau,i}$ ($\tau\in\Phi$,
$i\le n$) characterised by $Q(\partial)J_c(f)(0)=\theta_{\mathrm W}(v_{Q(c\,\cdot)}\otimes f)$ for every polynomial $Q$, where $v_Q$ is the Fock
vector of $Q$. For $Q$ homogeneous of degree $l$, $Q(\partial)J_c(f)(0)=c^l
\theta_{\mathrm W}(v_Q\otimes f)$. For $f$ in the span of the $\mathsf H(x)\mathbf 1$ (the \emph{finite part}), $J_c(f)$ is the Taylor series of
$z\mapsto\theta_{\mathrm W}(\varrho(cz)f)e^{|cz|^2/2}$. The kernel values of Part~III, Lemma~\xlab{p3:lem:definitelift}, are the
numbers $\theta_{\mathrm W}(v_Q\otimes f)$, so they are jets of $J_c(f)$ up to $c^{\deg Q}$.
\item The \emph{integral vacuum} of $I_n$ is $\Vac=c_{\mathrm{vac}}^{\,n}\mathbf 1$, with $c_{\mathrm{vac}}$ the constant of \cref{IV:lem:Cvac}; for a pair of spaces of ranks $n,n'$ it is $c_{\mathrm{vac}}^{\,nn'}$ times the vacuum of $\Hom(I_n,I_{n'})$. (These objects, and the curve of \cref{IV:def:CMlattice}, belong to this Part; Part~III, Lemma~\xlab{p3:lem:definitelift}, and Parts~VI--VII refer here for them.).

\item Let $p$ be a prime, $\iota$ a place over $p$, $\IVo_\iota=\{z\in\C:\iota(z)\in\IVo\}$, and $\delta\in\cO_K\smallsetminus0$. The module of
\emph{standard data of level $\delta$ at $p$} is
\[
\Sdat_p(I_n,\delta)=\operatorname{span}_{\IVo_\iota}\{\mathsf H(x)\Vac:\ x\in(\Af\otimes E)^n,\ \delta x\text{ integral at all places above }p\}
\].
For a pair of spaces it is taken in $\cS(\Hom(X,X'))=\cS(I_{nn'})$.
\item The \emph{jet scale} is $\omega_0=u_0\sqrt{2\pi/\sqrt d}/\Omega_0$, with $u_0=s_0/u$ the numerator of the jet scale, $u$ the unit of \cref{IV:thm:A52}(i) and $s_0$ as in \cref{IV:thm:A52}(ii); $u_0$ is a unit at $\iota\mid\ell$ only for $\ell\nmid q_1$ (\cref{IV:prop:A52adic}).
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{ALG}\enspace the vacuum constant]\label{IV:lem:Cvac}
The vacuum values satisfy the following bounds.
\begin{enumerate}[label=(\roman*)]
\item $M_\theta=\sup\{|\sigma(\theta_x(0))|:\sigma\in\Aut(\C/K),\ x\in K\}$ is finite.
\item With $C_{\mathrm{vac}}=\lceil M_\theta\rceil+2$: for every tower exponent $s$ there is $c_{\mathrm{vac}}\ne0$ such that the values
$c_{\mathrm{vac}}\mathbf 1(y)$, $y\in\Af\otimes E$, of the vacuum of $I_1$ over $E=E_s$ are integral at every place $\iota$ and satisfy
$|\sigma(c_{\mathrm{vac}}\mathbf 1(y))|\le\exp(C_{\mathrm{vac}}q_1^2)$ for all $\sigma\in\Aut(\C/K)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) We use the following form of the main theorem of complex multiplication:
\emph{(CM$_\theta$) for $\sigma\in\Aut(\C/K)$ there are a CM lattice $\Lambda^\sigma$ (the lattice of the conjugate curve) and a finite adele $\beta$ of $K$
such that for every $x\in K$ and every $x'\in K$ close enough to $\beta x$, $\sigma$ applied to the Taylor coefficients at $0$ of $\theta_x$ gives the Taylor
coefficients of $T_{x'\Omega}\theta^{\Lambda^\sigma}$ (here $\Lambda^\sigma=\Omega N(\mathfrak c)^{-1}\mathfrak c^2$ for a nonzero integral ideal $\mathfrak c$; only $N(\mathfrak c)\Omega$ need be a period).} In particular $\sigma(\theta_x(0))=(T_u\theta^{\Lambda^\sigma})(0)$ with $u=x'\Omega$.
(CM$_\theta$) is \cref{IV:gf:CMtheta}(i),(iii), in the form explained in \cref{IV:gf:useCvac}; its proof uses no reciprocity law. (The main theorem of
complex multiplication \cite[Thm.~5.4, p.~117]{Shimura1971}, \cite[Ch.~10, \S2, Thm.~3, p.~129]{Lang1987} gives the corresponding statement for torsion points; it is not used.)
Hence $M_\theta\le\max_\Lambda\sup_{u\in\C}|(T_u\theta^{\Lambda})(0)|$, the maximum over all normalised CM lattices $\Lambda$, and it remains to see that
there are finitely many of them, each with a finite supremum.
(a) The class group of $K$ is finite \cite[Ch.~I, Thm.~(6.3), p.~36]{Neukirch1999}; let $h$ be its order. (b) Every $\cO_K$-stable lattice is $u\fa$ with $u\in\C^\times$ and $\fa$ a fractional
ideal (\ref{IV:CM1}), so the normalised CM lattices fall into at most $h$ homothety classes. (c) Let $\Lambda$ and $\Lambda'=c\Lambda$ ($c\in\C^\times$)
both be normalised, with points $t$, $t'$. Multiplication by $c$ maps $\frac12\Lambda/\Lambda$ onto $\frac12\Lambda'/\Lambda'$ and commutes with $\cO_K$,
so it maps the unique class killed by neither prime above $2$ (the paragraph after \cref{IV:def:cmlattice}) to the unique such class: $ct\equiv t'
\pmod{\Lambda'}$. Since $\wp_{c\Lambda}(cz)=c^{-2}\wp_\Lambda(z)$, we get $2=\wp''_{\Lambda'}(t')=\wp''_{\Lambda'}(ct)=c^{-4}\wp''_\Lambda(t)=2c^{-4}$, so $c^4=1$
and $\Lambda'\in\{\Lambda,i\Lambda\}$: each homothety class contains at most two normalised CM lattices (in fact exactly two, $\Lambda$ and $i\Lambda$,
as $i\notin\cO_K$), and there are at most $2h$ in all. (d) $\theta$ depends only on the lattice: the point $t$ is unique modulo $\Lambda$ by (c)
with $c=1$, $\theta$ does not change when $t$ is replaced by $t+l$, $l\in\Lambda$ (\cref{IV:gf:useA51}(1)), and $\theta$ does not involve $a_1$.
(e) For one lattice, $u\mapsto|(T_u\theta)(0)|$ is continuous, and $\Lambda$-periodic: by \eqref{IV:gf:eq:Tcomp} and \cref{IV:gf:mult}(a),
$T_{u+l}\theta=e^{-\pi iE(u,l)}\chi(l)\,T_u\theta$ with $|e^{-\pi iE(u,l)}\chi(l)|=1$ ($E$ is real, $\chi(l)=\pm1$). So it is bounded, and $M_\theta<\infty$.
(ii) The construction of Step~B in the proof of \cref{IV:prop:A14} below, applied to $n=1$, the
frame $\zeta^k$ ($k<q_1$) each taken $q_1$ times (a tight frame of length $q_1^2=\delta\bar\delta$ for $\delta=q_1$), with $a=\Omega_0$ and $\Lambda=\Lambda_0$ (a normalised CM lattice,
\cref{IV:def:cmlattice}, of area $|\Omega_0|^2\sqrt d/2=|a|^2M\sqrt d/(2N)$ for $M=N=q_1^2$), gives a vector $F$ in
the finite part whose values are $F(y)=\prod_{k<q_1}\theta_{x_k}(0)^{q_1}$ with $x_k\in K$, and Fourier inversion
(\cref{IV:lem:fourier}) gives $c\ne0$ with $c\,\mathbf 1=\sum_{j\in\Gamma}\mathsf H(a_j)\varrho(b)F$, $\#\Gamma=(q_1^2)^f$. Each value of $c\mathbf 1$ is
therefore a sum of $\#\Gamma$ roots of unity times values of $F$. The values of $F$ are integral at every $\iota$ (torsion values of $\theta$,
\cref{IV:lem:torsion}), hence so are those of $c\mathbf 1$. Their conjugates are bounded by $\#\Gamma\cdot(e^{M_\theta})^{q_1^2}\le
e^{2q_1^2}e^{\lceil M_\theta\rceil q_1^2}$, using $f\le q_1$ and $q_1\le e^{q_1}$. Take $c_{\mathrm{vac}}=c$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ALG}\,\AnalysisTag{ANA}\enspace inputs: torsion values, one-variable integrality, Fourier inversion]\label{IV:lem:torsion}\label{IV:lem:fourier}
The following integrality properties hold at torsion points.
\begin{enumerate}[label=(\roman*)]
\item For every CM lattice, $u$ a torsion point and every prime $p$, $(T_u\theta)(0)$ is integral at $p$; likewise for monomial sections
$\theta^a\sigma_\Lambda^{2b}G^c$.
\item (One-variable principle.) If $\delta'\in\cO_K\smallsetminus0$, $N'=\delta'\bar\delta'$ and $\delta'u\in\Lambda$, then
$(T_u\theta)(\bar\delta'z)=\theta(z)^{N'}R(z)$ with $R\in\IVo[[y]]$, for every prime $p$.
\item (Fourier inversion; Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T5).) If $\delta\bar\delta=N\ne0$ and $S$ is an entire function on $(\C^n)^\Phi$ that is a theta function for the lattice
$\bar\delta\fa_0^n$ (fixed by the signed shifts along it, Part~III, Definition~\xlab{p3:gf:def:signedshift}), there is $F$ in the finite part of $\cS(I_n)$ with
$\theta_{\mathrm W}(\varrho(z)F)e^{|z|^2/2}=S(z)$; and, if $S\ne0$, a nonzero multiple of $\mathbf 1$ is a sum of $N^{fn}$ vectors $\mathsf H(a_j)\varrho(b)F$, with
$b\delta\in\fa_0^n$ integral. Precisely: for sets of representatives $y_i$ of $\delta^{-1}\fa_0^n/\fa_0^n$ and $\gamma_j$ of $\fa_0^n/\bar\delta\fa_0^n$ ($N^{fn}$ elements each,
read as finite vectors) there are $c_i\in\C$ with $c_i\mathbf 1=\sum_j\mathsf H(\alpha^{-1}\gamma_j)\varrho(y_i)F$ for every $i$ and $\sum_ic_i\varrho(-y_i)\mathbf 1=N^{fn}F$.
\end{enumerate}
\end{lemma}
\begin{proof}[Status]
(i) $(T_u\theta)(0)=\theta[u]$ is the torsion value of $\theta$ at $u$ in degree one; it is integral at every place over every prime by
\cref{IV:gf:lem:torsval}, which also gives the integrality of the torsion values of the monomial sections $\theta^a\sigma_\Lambda^{2b}G^c$ ($G=y\theta^3$, of
degree $a+2b+3c$) and of the twisted translates $T_v\theta$ by torsion points $v$.
(ii) is \cref{IV:gf:lem:isog}(ii) with $\delta=\delta'$, $N=N'$. Both statements are proved for every CM lattice in the sense of \cref{IV:def:CMlattice}.
 (iii) is Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T5), proved there together with Part~III's Lemma~\xlab{p3:gf:lem:TF}
on theta functions of a principal polarisation. (Over $\C$, that the theta functions for a sublattice
are spanned by translates of one theta function is classical finite Fourier analysis on theta functions. The integral form with the vacuum of the Weil representation is the content of (T5).)
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace tight frames]\label{IV:lem:tightframes}
For every prime $p$ there is a tight frame $(w_i)_{i\in I}$ of $E$ of length $h$ (rank one, all multiplicities $1$: $\sum_{i\in I}\tau(w_i)\overline{\sigma(w_i)}=h\,\delta_{\tau\sigma}$ for $\tau,\sigma\in\Phi$) with $w_i\in\fa_0$ and $h$ prime to $p$; repeating each
vector $h$ times gives a tight frame of length $h^2$ with $\sum_i\tau(w_i)\overline{\sigma(w_i)}=h^2\delta_{\tau\sigma}$ after normalisation. If $p\nmid q_1$ one may
take $w_k=\zeta^k$, $k<q_1$. Placing a frame of $E$ in each coordinate gives a tight frame of $E^n$.
\end{lemma}
\begin{proof}
For $w_k=\zeta^k$: $\sum_{k<q_1}\sigma(\zeta)^k\overline{\tau(\zeta)}^k$ is a geometric sum, equal to $q_1$ if $\sigma(\zeta)=\tau(\zeta)$, i.e.\ $\sigma=\tau$ ($\zeta$ generates $E/K$), and
$0$ otherwise. %
\emph{The case $p\mid q_1$.} We construct one frame whose length is prime to \emph{every} prime dividing $q_1$. Write $f=\#\Phi=\vphi(q_1)$,
$\beta=\beta_K=\frac{1+\sqrt{-d}}2$ (so $\beta\bar\beta=\frac{d+1}4$, $\beta+\bar\beta=1$), $P=\Phi_{q_1}$ the cyclotomic polynomial, which is the minimal
polynomial of $\zeta$ over $K$ (Part~III, \S\xlab{p3:subsec:weildata}), and let $j\ge1$ be least with $2^j\ge q_1$. We use from Part~III,
Lemma~\xlab{p3:lem:weildataexist}(b) and its proof: $\alpha^{-1}$ has component $P'(\zeta)$ at the finite places dividing $\beta$ and $1$ elsewhere;
$P'(\zeta)$ generates the different of $E/K$ and divides $q_1$ in $\cO_E$; every prime dividing $q_1$ divides $\beta\bar\beta$. Embeddings $\sigma\in\Phi$
are the identity on $K$, and $\overline{\sigma(\zeta)}=\sigma(\zeta)^{-1}$.

\emph{(a) The lattice $\fa_0$.} $y\in\fa_0$ means: $P'(\zeta)y$ is integral at the places dividing $\beta$, and $y$ is integral at all other finite
places. Hence $\cO_E\fa_0\subset\fa_0$, $\cO_E\subset\fa_0$, $\fa_0+\fa_0\subset\fa_0$, and $\rho(\fa_0)=\fa_0$ for $\rho\in\Gal(E/K)$: $\rho$ fixes $\beta$, so permutes the
places dividing $\beta$, and $\rho(P'(\zeta))=P'(\rho\zeta)$ generates the same ideal (the different is Galois stable). Also $q_1\mid(\beta\bar\beta)^j$:
a prime $\ell\mid q_1$ divides $\beta\bar\beta$ and occurs in $q_1$ with exponent $\le\log_2q_1\le j$. So $P'(\zeta)\mid(\beta\bar\beta)^j$ in $\cO_E$.
By the trace property of $\fa_0$ (above), for $y\in\fa_0$ the number $\nu(y)=\sum_{\rho\in\Phi}|\rho(y)|^2=\Tr_{E/K}(y\bar y)$ lies in $\cO_K\cap\R_{\ge0}=\Z_{\ge0}$.

\emph{(b) Orbit frames.} For $y\in\fa_0$ the family $\zeta^k\rho(y)$ ($0\le k<q_1$, $\rho\in\Gal(E/K)$) lies in $\fa_0$ by (a), and for $\sigma,\tau\in\Phi$
\[
\sum_{k,\rho}\sigma(\zeta^k\rho y)\overline{\tau(\zeta^k\rho y)}=\Bigl(\sum_{k<q_1}\bigl(\sigma(\zeta)\overline{\tau(\zeta)}\bigr)^k\Bigr)\sum_\rho\sigma\rho(y)\overline{\tau\rho(y)}
=q_1\nu(y)\,\delta_{\sigma\tau},
\]
because $\sigma(\zeta)\overline{\tau(\zeta)}=\sigma(\zeta)/\tau(\zeta)$ is a $q_1$-th root of unity, $\ne1$ unless $\sigma=\tau$ ($\zeta$ generates $E/K$), and for $\sigma=\tau$ the inner
sum is $\sum_\rho|\sigma\rho(y)|^2=\nu(y)$. Likewise $(\zeta^{-i})_{i<q_1}$ is a frame of length $q_1$.

\emph{(c) Euler's dual basis.} Write $P(X)/(X-\zeta)=\sum_{i<f}b_iX^i$, $b_i\in\Z[\zeta]\subset\cO_E$. For $0\le k<f$ the polynomial
$\sum_{\rho\in\Phi}\rho(\zeta)^k\,\frac{P(X)}{(X-\rho(\zeta))P'(\rho(\zeta))}$ has degree $<f$ and equals $X^k$ at the $f$ distinct roots $\rho(\zeta)$ of $P$
(Lagrange interpolation), so it is $X^k$. Its coefficient of $X^i$ is $\sum_\rho\rho\bigl(\zeta^kb_i/P'(\zeta)\bigr)$ ($P$ has rational coefficients). Thus
the $f\times f$ matrices $A_{i\rho}=\rho(b_i/P'(\zeta))$ and $B_{\rho k}=\rho(\zeta^k)$ satisfy $AB=1$, hence $BA=1$:
$\sum_{i<f}\rho(\zeta^i)\,\rho'(b_i/P'(\zeta))=\delta_{\rho\rho'}$. (This is Euler's dual basis for the trace form, with the proof of
\cite[Ch.~III, Prop.~(2.4), p.~197]{Neukirch1999}, which states, when the full ring of integers is $\mathcal o[\alpha]$, that the different is $(f'(\alpha))$; the dual-basis identity used here is in its proof
and holds for any generator; what is new here is only the factor
$\bar\beta^{\,j}$ below, which keeps the dual vectors in $\fa_0$.) Put $e_i=\bar\beta^{\,j}b_i/P'(\zeta)$. Using $\overline{\tau(\zeta^{-i})}=\tau(\zeta^i)$ and
$\sigma(\bar\beta)=\bar\beta$,
\begin{equation}\label{IV:gf:eq:cross}
\sum_{i<f}\sigma(e_i)\overline{\tau(\zeta^{-i})}=\bar\beta^{\,j}\delta_{\sigma\tau},\qquad\sum_{i<f}\sigma(\zeta^{-i})\overline{\tau(e_i)}=\beta^{\,j}\delta_{\sigma\tau}
\end{equation}
(the second is the complex conjugate of the first with $\sigma,\tau$ exchanged). Moreover $e_i\in\fa_0$: at a place dividing $\beta$,
$P'(\zeta)e_i=\bar\beta^jb_i$ is integral; at any other place $\beta$ is a unit and $\beta^je_i=(\beta\bar\beta)^jb_i/P'(\zeta)\in\cO_E$ by (a).

\emph{(d) Pairing.} Let $\mathcal F_0$ be the family consisting of $(\zeta^{-i})_{i<q_1}$ and, for each $i<f$, the orbit family of $e_i$ from (b). By (b)
it lies in $\fa_0$ and has length $h_0=q_1\bigl(1+\sum_{i<f}\nu(e_i)\bigr)$. For each $i<f$ the members $\zeta^{-i}$ (of the first part) and
$e_i=\zeta^0\cdot\mathrm{id}(e_i)$ (of the orbit of $e_i$) are distinct members of $\mathcal F_0$; let $\mathcal F$ be obtained by replacing, for every $i<f$, these
two members by the single member $\zeta^{-i}+e_i\in\fa_0$. Since $\sigma(u+u')\overline{\tau(u+u')}=\sigma(u)\overline{\tau(u)}+\sigma(u')\overline{\tau(u')}
+\sigma(u)\overline{\tau(u')}+\sigma(u')\overline{\tau(u)}$, \eqref{IV:gf:eq:cross} gives
\[
\sum_{w\in\mathcal F}\sigma(w)\overline{\tau(w)}=(h_0+t)\,\delta_{\sigma\tau},\qquad t=\beta^j+\bar\beta^j .
\]
Here $t=\Tr_{K/\Q}(\beta^j)\in\Z$, and $h:=h_0+t=\sum_{w\in\mathcal F}|\sigma(w)|^2\ge0$ is an integer.

\emph{(e) The length is prime to $q_1$.} Let $\ell\mid q_1$ be prime and $\mathfrak l$ a prime of $\cO_K$ above $\ell$. As $\ell\mid\beta\bar\beta$, one of $\beta,\bar\beta$
lies in $\mathfrak l$, and then the other is $\equiv1$ modulo $\mathfrak l$ ($\beta+\bar\beta=1$). As $j\ge1$, $t\equiv1\pmod{\mathfrak l}$; since $h\equiv t\pmod{q_1}$ and
$\ell\in\mathfrak l$, $h\not\equiv0\pmod\ell$. So $h$ is prime to $q_1$, in particular to $p$, and $h\ge1$. This is the frame of the lemma, of length $h$;
it contains the member $\zeta e_{f-1}=\zeta\bar\beta^j/P'(\zeta)$ ($b_{f-1}=1$), which belongs to no replaced pair (it is $\zeta^1\cdot\mathrm{id}(e_{f-1})$, and $q_1>1$).

\emph{The remaining assertions.} If $(w_i)_{i\in I}$ has length $h$, then $\sum_i h\,(w_i/h)(w_i/h)^\dagger=\mathrm{id}$, i.e.\ $(w_i/h,\,h)$ is a tight frame in the sense of
\cref{IV:def:frame}(i), and taking each $w_i$ with multiplicity $h$ gives length $h^2$. For $E^n$ take the vectors $w_i\varepsilon_k$ ($i\in I$, $k\le n$, $\varepsilon_k$
the standard basis): $\sum_{i,k}\sigma((w_i\varepsilon_k)_{k'})\overline{\tau((w_i\varepsilon_k)_{k''})}=h\,\delta_{\sigma\tau}\delta_{k'k''}$.
 \end{proof}
\begin{corollary}[\NumberTag{ALG}\,\NumberTag{LIN}\enspace frames of length $M$]\label{IV:gf:cor:frameM}
Let $R\in\N$, $R\ge1$, with $q_1b+R(q_1+b)\le M$ (e.g.\ $R=6fb$). There is a tight frame $(w_i,c_i)_{i\in I}$ of $E$ of length $M$, i.e.\ $w_i\in\fa_0$ and
$\sum_ic_i\tau(w_i)\overline{\sigma(w_i)}=M\delta_{\tau\sigma}$ ($\tau,\sigma\in\Phi$), with all multiplicities $c_i\ge R$; equivalently $(w_i/\bar\pi_M,c_i)$ is a tight frame in the
sense of \cref{IV:def:frame}(i) (divide by $|\tau(\bar\pi_M)|^2=\pi_M\bar\pi_M=M$).%
 Its members include $1$ and $\zeta e_{f-1}=\zeta\bar\beta_K^{\,j}/P'(\zeta)$ (notation of the proof of \cref{IV:lem:tightframes}). For every
prime $p$ and every $\iota\mid p$ one of these two members $y$ satisfies: $\iota\bigl(u_0\,\overline{\tau(y)}\bigr)$ is a unit for every $\tau\in\Phi$, where $u_0=s_0/u$ is the
numerator of the jet scale (\cref{IV:prop:A52adic}).
\end{corollary}
\begin{proof}
Let $(v_i)$ be the frame of length $h$ prime to $q_1$ constructed in the proof of \cref{IV:lem:tightframes} (case $p\mid q_1$; it does not depend on $p$).
\emph{$h\le b$.} The coefficients of $\Phi_{q_0}=\prod(X-u)$ (over the $\vphi(q_0)$ primitive roots) have modulus $\le2^{q_0}$; $P=\Phi_{q_1}(X)=\Phi_{q_0}(X^{q_1/q_0})$
(Part~II, proof of Lemma~\xlab{lem:data-basic}(h)) has the same coefficients, and $b_i=\sum_{l>i}[X^l]P\cdot\zeta^{l-i-1}$, so $|\tau(b_i)|\le q_12^{q_0}$. By the same
proof, $|\tau(P'(\zeta))|=\frac{q_1}{q_0}\,|\Phi_{q_0}'(u)|\ge2^se^{-C_0}\ge x^{11}/\log b\ge1$ (Remark~\xlab{rem:C0}, (R1), (S1), (S2)). With $|\beta_K|^2=\frac{d+1}4\le d$:
$|\tau(e_i)|\le d^{j/2}q_12^{q_0}$, $\nu(e_i)\le fd^jq_1^24^{q_0}$, and $h=q_1(1+\sum_{i<f}\nu(e_i))+\beta_K^j+\bar\beta_K^j\le2q_1^5d^j4^{q_0}$. Here $q_1\le x^{12}$,
$j\le1+\log_2q_1\le18\log x$, $d,q_0\le C_0\le\log\log b$ and $\log x\le10^{-6}(\log b)^{1/6}$ (Part~II, Lemma~\xlab{lem:data-basic}(g),(i) and the proof of (f)), so
$\log h\le60\log x+(18\log x)\log d+2q_0+1\le\log b$.
\emph{Length $M$.} Put $N_0=M-R(q_1+h)\ge q_1h$ (as $h\le b$). Choose $0\le a<h$ with $aq_1\equiv N_0\pmod h$ ($\gcd(q_1,h)=1$); then $N_0-aq_1\ge q_1h-(h-1)q_1\ge0$ is
divisible by $h$, $N_0=aq_1+a'h$ with $a'\in\N_0$. Take the powers $\zeta^i$ ($i<q_1$; a frame of length $q_1$, proof of \cref{IV:lem:tightframes}) each with
multiplicity $a+R$, and the $v_i$ each with multiplicity $a'+R$: the lengths add, $(a+R)q_1+(a'+R)h=M$, and all members lie in $\fa_0$.
\emph{The unit.} Fix $\iota\mid p$ and $\tau$; let $w=w(\iota,\tau)$ and $v$ the place of $K$ below it, as in the proof of \cref{IV:prop:A52adic}, where
$|\iota(u_0\,\overline{\tau(y)})|=|\alpha_w^{-1}y|_w$ is shown; $v$ does not depend on $\tau$. If $v\nmid\beta_K$, then $\alpha_w=1$ and $y=1$ works. If $v\mid\beta_K$, then
$\alpha_w^{-1}=P'(\zeta)$ and for $y=\zeta e_{f-1}$ ($b_{f-1}=1$, $P/(X-\zeta)$ being monic) $\alpha_w^{-1}y=\zeta\bar\beta_K^j$, a unit at $w$ because $\beta_K\in w$ and
$\beta_K+\bar\beta_K=1$. Both $1=\zeta^0$ and $\zeta e_{f-1}$ are members (the latter by the proof of \cref{IV:lem:tightframes}).
\end{proof}
 
\begin{proposition}[\GeometryTag{GEO}\,\NumberTag{ALG}\,\NumberTag{AUT}\enspace standard data are theta products]\label{IV:prop:A14}
Let $p$ be a prime, $\iota\mid p$, $\delta\in\cO_K\smallsetminus0$, $N=\delta\bar\delta$, and $f\in\Sdat_p(I_n,\delta)$.
\begin{enumerate}[label=(\alph*)]
\item There are a tight frame $(u_\ell,m_\ell)_{\ell\in L}$ of $E^n$ with $\alpha^{-1}u_\ell$ integral above $p$ and a series $H\in\IVo[[y(u_\ell^\dagger z):\ell\in L]]$
with
\[
\iota\,J_{\bar\delta\sqrt{2\pi/\sqrt d}/\Omega_0}(f)=\Bigl(\prod_{\ell\in L}\theta(u_\ell^\dagger z)^{m_\ell}\Bigr)^{N}H.
\]
\item (Stability.) $\Sdat_p(I_n,\delta)$ is stable under $\mathsf H(x)$ for $\delta x$ integral above $p$, and under the Weil operators $\omega(1,g)$ of
$g\in\U(I_n)(\Af)$ integral and invertible at the places above $p$ (for pairs of spaces: under $\omega(g,g')$ with both integral above $p$).
\item (Integrality.) For every integral polynomial $Q$ (over $\IVo_\iota$), $|\iota\,Q(\partial)J_{\bar\delta d\,\omega_0}(f)(0)|_p\le1$; for $Q$ homogeneous
of degree $l$ and $c\in\C$, $|\iota\,Q(\partial)J_{c\,\omega_0}(f)(0)|_p\le|\iota(c/(\bar\delta d))|_p^{\,l}$.
\item (Normal form.) If $p$ is non-split, $\delta=1$ and $\iota(c)\in\IVo$, then $\iota J_{c\,\omega_0}(f)$ has the normal form of
\cref{IV:def:frame}(iii) at $p$ (for some $\varpi$ with $v(\varpi)=\rho_p$).
\end{enumerate}
\end{proposition}
\emph{Inherited.} The proof uses Part~III's Fourier inversion, Lemma~\xlab{p3:lem:weiltoolkit}(T5) (proved theres; through
\cref{IV:lem:fourier}(iii), in Steps B and C, hence in (a) and (b)). The Heisenberg relations,
Lemma~\xlab{p3:lem:heisenberg}(H1)--(H3), and the unit property of the finite multiplier, Lemma~\xlab{p3:lem:weiltoolkit}(T1) (Step E), are proved in Part~III.
What is used from \cref{IV:thm:A52} is only: (J1) $u_0\cdot\overline{\tau(y)}$ is integral above $p$ for $y\in E$ with $\alpha^{-1}y$
integral above $p$; (J2) $u_0$ is a unit at every $p\nmid q_1$.
The archimedean size $|\omega_0|^2=1/\Omega$ is not used here.

\begin{proof}
\emph{Step A.} Take the frame of length $h^2$, $p\nmid h$, of \cref{IV:lem:tightframes}.

\emph{Step B: a theta product in the finite part}. Let $(w_\ell,m_\ell)$ be a tight frame of length $M$ in
$\fa_0$, $\delta\in\cO_K$ with $\delta\bar\delta=N$, and $\Lambda\ni a$ a normalised CM lattice (\cref{IV:def:cmlattice}) of area $|a|^2M\sqrt d/(2N)$. Put $b'=a/\bar\delta$,
$A_{\ell,k}(z)=(b'/\sqrt{2\pi/\sqrt d})\sum_\tau\overline{\tau(w_\ell)}z_{\tau,k}$ and $S(z)=\prod_{\ell,k}\theta(A_{\ell,k}z)^{m_\ell}$. The Hermitian forms
pulled back by the $A_{\ell,k}$ add up to the standard one (each factor contributes $1/M$ by the area normalisation, and the frame
identity sums to $M$); for $\gamma\in\fa_0^n$, $A_{\ell,k}(\bar\delta\gamma)=a\sum_\tau\tau(\gamma_k)\overline{\tau(w_\ell)}\in a\cO_K\subset\Lambda$ by the trace
property. \emph{The sign.} By Part~III, Definition~\xlab{p3:gf:def:signedshift}, we must show $s(x_{\gamma'})\,e^{\langle C,z\rangle-|C|^2/2}S(z-C)=S(z)$ for
$\gamma'=\bar\delta\gamma$, $\gamma\in\fa_0^n$, where $C=C(\gamma')$, $C_{\tau,k}=\sqrt{2\pi/\sqrt d}\,\tau(\gamma'_k)$ (Part~III's Fock coordinates) and $\langle C,z\rangle=\sum\bar C_{\tau,k}z_{\tau,k}$.
Put $l_{\ell,k}=A_{\ell,k}C=a\sum_\tau\tau(\gamma_k)\overline{\tau(w_\ell)}\in\Lambda$. By \ref{IV:gf:P2}, $\theta(w-l)=\chi(l)^{-1}e^{-H(l,w)+H(l,l)/2}\theta(w)$ for $l\in\Lambda$, and,
the pulled-back forms adding up to the standard one, $\sum_{\ell,k}m_\ell H(l_{\ell,k},A_{\ell,k}z)=\langle C,z\rangle$ and $\sum_{\ell,k}m_\ell H(l_{\ell,k},l_{\ell,k})=|C|^2$; so
$e^{\langle C,z\rangle-|C|^2/2}S(z-C)=\prod_{\ell,k}\chi(l_{\ell,k})^{-m_\ell}\,S(z)$. As $\Lambda$ is a normalised CM lattice (\cref{IV:def:cmlattice}),
$\chi(l)=(-1)^{n(l)}$ with $n(l)=|l|^2\sqrt d/(2A)\in\Z$ by \cref{IV:gf:mult}(c); by the same computation,
$\sum_{\ell,k}m_\ell n(l_{\ell,k})=\frac{\sqrt d}{2\pi}|C|^2=Q(\gamma'):=\sum_{\tau,k}|\tau(\gamma'_k)|^2$, an integer, and $\prod_{\ell,k}\chi(l_{\ell,k})^{-m_\ell}=(-1)^{Q(\gamma')}$. On the
other hand $s(x_{\gamma'})=\exp(-\pi iQ(\gamma'))=(-1)^{Q(\gamma')}$ by Part~III, the proof, Step~1(g), equation \xlab{p3:gf:eq:sgamma} (it uses $c_\jmath$ of
Lemma~\xlab{p3:lem:weildataexist}(a) only through $\jmath c_\jmath=\frac12(\jmath-1)$ and the finite character $\psi_{E,f}$ on $E$). The two signs cancel.
Hence $S$ is a theta function for $\bar\delta\fa_0^n$, and \cref{IV:lem:fourier}(iii) gives $F$ with $\theta_{\mathrm W}(\varrho(z)F)e^{|z|^2/2}=S$.
Translating $F$ by a rational vector $\gamma$ multiplies each factor by a twisted translate: $\varrho(\gamma)F$ corresponds to
$\prod_{\ell,k}(T_{l_{\ell,k}}\theta)(A_{\ell,k}z)^{m_\ell}$ with $l_{\ell,k}=-b'\sum_\tau\tau(\gamma_k)\overline{\tau(w_\ell)}$. Taking $z=0$:
values of $F$ at finite points are products of torsion values, integral by \cref{IV:lem:torsion}(i).

\emph{Step C: the integral vacuum through one product}. Apply Step~B with the frame of Step~A
($M=h^2$), $\delta=h$, $a=\Omega_0$, $\Lambda=\Lambda_0$ (area $|\Omega_0|^2\sqrt d/2$). By \cref{IV:lem:fourier}(iii),
$\sum_ic_i\varrho(\mathrm{pt}_i)\mathbf 1=M_h F$ with $M_h=(h^2)^{fn}$ a $p$-unit and $c_i\mathbf 1=\sum_j\mathsf H(\gamma_j)\varrho(-\mathrm{pt}_i)F$, $h\,\mathrm{pt}_i\in\fa_0^n$.
Applying $\theta_{\mathrm W}$ gives $\sum_ic_i\mathbf 1(\mathrm{pt}_i)=M_h$, hence $\Vac=\sum_i\bigl(M_h^{-1}\Vac(\mathrm{pt}_i)\bigr)c_i\mathbf 1$ with coefficients in
$\IVo_\iota$ (values of $\Vac$ are integral by \cref{IV:lem:Cvac}(ii), multiplicativity in $n$). So $\Vac=\sum_Ja_J\varrho(y_J)F$ with $a_J\in\IVo_\iota$ and
$hy_J\in\fa_0^n$ (unscaled vectors: $h\alpha^{-1}y_J$ is integral).

\emph{Step D: the products}. Let $x$ with $\delta x$ integral above $p$. Since
$\mathsf H(x)=(\text{root of unity})\cdot\varrho(\alpha x)$ and $\varrho(\alpha x)\varrho(y_J)$ is a root of unity times $\varrho(\alpha x+y_J)$, $\mathsf H(x)\Vac$ is an
$\IVo_\iota$-combination of $\varrho(\alpha x+y_J)F$. Since $h\alpha^{-1}y_J$ is integral, $h\delta(x+\alpha^{-1}y_J)$ is integral above $p$, i.e.\ $h\delta(\alpha x+y_J)$ lies in
$\alpha\hat\cO^n$ at the places above $p$; by the density of $E^n$ in $\mathbb A_{E,f}^n$ (strong approximation for the additive group, \cite[Ch.~IV, \S2, Cor.~2 of Thm.~3, p.~70]{WeilBNT}, with $v$ archimedean, projected to the finite adeles; here simply the Chinese remainder
theorem, as in the proof of \cref{IV:gf:betaunit}) $\varrho(\alpha x+y_J)F$ is a root of unity times $\varrho(\gamma)F$ for a rational $\gamma$ with $m_0h\delta\gamma\in\fa_0^n$ for some $m_0\in\N$ prime to $p$. By Step~B (with $a=\Omega_0$, $\bar\delta$ there
equal to $h$), $J_{\bar\delta\sqrt{2\pi/\sqrt d}/\Omega_0}(\varrho(\gamma)F)=\prod_{\ell,k}T_{l_{\ell,k}}\theta(\bar\delta\,(w_\ell/h)^\dagger z_k)$ with
$l_{\ell,k}=-(\Omega_0/h)\sum_\tau\tau(\gamma_k)\overline{\tau(w_\ell)}$; by the trace property applied to $m_0h\delta\gamma_k\in\fa_0$ and $w_\ell\in\fa_0$,
$(m_0h^2\delta)\,l_{\ell,k}\in\Omega_0\cO_K=\Lambda_0$. Put $\delta'=m_0h^2\delta$, $N'=\delta'\bar\delta'=m_0^2h^4N$, and write
$\bar\delta(w_\ell/h)^\dagger=\bar\delta'\,(w_\ell/(m_0h^3))^\dagger$ ($m_0,h$ real). By \cref{IV:lem:torsion}(ii) each factor is
$\theta((w_\ell/(m_0h^3))^\dagger z_k)^{N'}=\bigl(\theta(\cdot)^{m_0^2h^4}\bigr)^N$ times an element of $\IVo[[y((w_\ell/(m_0h^3))^\dagger z_k)]]$.
Summing (a common $m_0$ for the finitely many terms, by taking the product of the $m_0$'s; $\IVo_\iota$-coefficients preserve the shape), $f$ has the form (a) with
$u_{\ell,k}=w_\ell/(m_0h^3)$ in coordinate $k$, multiplicity $m_0^2h^4$. This is a tight frame: $\sum_\ell m_0^2h^4(u^\dagger z)u=h^{-2}\sum_\ell(w_\ell^\dagger z_k)w_\ell=z$, as
$\sum_\ell(w_\ell^\dagger z)w_\ell=h^2z$ for the frame of length $h^2$. And $\alpha^{-1}u$ is integral above $p$ since $m_0h$ is prime to $p$ and $w_\ell\in\fa_0$.

\emph{Step E: stability}.
\emph{Heisenberg operators.} For $x,x'$ with $\delta x,\delta x'$ integral above $p$, $\mathsf H(x)\mathsf H(x')$ is a root of unity times $\mathsf H(x+x')$ (Part~III, Lemma~\xlab{p3:lem:heisenberg}(H1)), and the set of such $x$ is a group;
roots of unity lie in $\IVo_\iota$.
\emph{Weil operators.} Let $L=\hat\cO^n$ (the lattice fixing the vacuum under the scaled operators, \cref{IV:subsec:notation}) and $g\in\U(I_n)(\Af)$. We use Part~III, Lemma~\xlab{p3:lem:heisenberg}(H2),(H3) and Lemma~\xlab{p3:lem:weiltoolkit}(T1) (proved there):
(Hz1) $\omega(g)\mathsf H(x)\omega(g)^{-1}=\mathsf H(gx)$; (Hz2) $\mathsf H(y)\mathbf 1=\mathbf 1$ for $y\in L$; (Hz3) if $P$ denotes the projection onto $L$-invariant vectors,
$Pf=\int_L\mathsf H(y)f\,\dd y$ (Haar probability measure on $L$), then $P\omega(g^{-1})\mathbf 1=\Delta_f(g)^{-1}\mathbf 1$, where the finite multiplier is
$\Delta_f(g)=\upsilon(\det u)|\det u|^{-1/2}$ with $u\in\GL_n(\Af\otimes E)$, $uL=L\cap g^{-1}L$, $\upsilon$ the splitting character of the Weil data, and
$|\Delta_f(g)|^2=[L:L\cap g^{-1}L]$. Then
\[
\omega(g)\mathbf 1=\Delta_f(g)\,\omega(g)P\omega(g^{-1})\mathbf 1=\Delta_f(g)\int_L\mathsf H(gy)\mathbf 1\,\dd y
=\frac{\Delta_f(g)}{|\Delta_f(g)|^2}\sum_{y\in L/(L\cap g^{-1}L)}\mathsf H(gy)\mathbf 1 ,
\]
by (Hz1), and because $y\mapsto\mathsf H(gy)\mathbf 1$ is constant on cosets of $L\cap g^{-1}L$ (by (Hz2) and the composition rule, $\mathsf H(g(y+y'))\mathbf 1=\mathsf H(gy)\mathbf 1$
when $gy'\in L$) and this subgroup has measure $[L:L\cap g^{-1}L]^{-1}$. The scalar equals $\Delta_f(g^{-1})^{-1}$. (In the lattice model, an
element of the stabiliser of the lattice fixes its characteristic function, \cite[n$^\circ$~38, p.~188]{Weil1964}; the formula above for
arbitrary $g$, with the explicit multiplier $\Delta_f(g)$ and its unit property, is derived from Part~III, (H1)--(H3) and (T1), as just shown.) Hence, by (Hz1),
\[
\omega(1,g)\mathsf H(x)\Vac=\Delta_f(g^{-1})^{-1}\,\mathsf H(gx)\sum_{y\in L/(L\cap g^{-1}L)}\mathsf H(gy)\Vac .
\]
Now let $g$ be integral and invertible at the places above $p$. (1) $\Delta_f(g^{-1})$ is a $p$-adic unit: at a place $w\mid p$, $g_w^{\pm1}$ are integral, so
$L_w\cap g_w^{\mp1}L_w=L_w$ and $u_w$ may be taken to be $1$; thus $\det u$ is a unit at all places above $p$, and the algebraic Hecke character
$\upsilon|\cdot|^{-1/2}$ takes a $p$-adic unit value at such an idele (Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T1)). (2) For $y\in L$, $gy$ is integral above $p$, so
$\delta(gx+gy)$ is integral above $p$ when $\delta x$ is ($\delta\in\cO_K$). Therefore each term $\mathsf H(gx)\mathsf H(gy)\Vac$ is a root of unity times a generator of
$\Sdat_p(I_n,\delta)$, and $\omega(1,g)$ maps generators into $\Sdat_p(I_n,\delta)$; by linearity it preserves the module. (Representatives $y$ may be arbitrary:
the term depends only on the coset.)
(Hz1)--(Hz3) and the unit property are taken from Part~III, Lemma~\xlab{p3:lem:heisenberg}(H2),(H3) and Lemma~\xlab{p3:lem:weiltoolkit}(T1).

\emph{Step F: integrality}. Rescale (a) by $d\,u_0$: the linear forms become
$d\,\nu_\ell$ with $\nu_\ell=u_0u_\ell^\dagger$ integral by (J1). Let $\mathcal J$ be the ring generated over $\IVo$ by $\IVo[[y(d\nu_\ell z)]]$, the
$\theta(d\nu_\ell z)$ and the $g'(d\nu_\ell z)$. Its elements have integral constant terms, and it is closed under $\partial/\partial z_x$: $\theta'=-g'\theta$,
$\partial_x[g'(d\nu_\ell z)]=\nu_{\ell,x}\,(d\,g'')(d\nu_\ell z)$, and $d\,g''=d\,g''(0)+d\,x\in\IVo[[y]]$ by \ref{IV:C1}, \ref{IV:C5}. Hence every
$Q(\partial)$ of an element of $\mathcal J$ has integral value at $0$. The homogeneous bound follows by rescaling $z\mapsto(c/(\bar\delta d))z$.

\emph{Step G: normal form.} If $p$ is non-split then $p\nmid q_1$, so $u_0$ is a unit (J2), $q_1\alpha$ is integral, and $\alpha^{-1}u_\ell$ integral above
$p$ gives $u_\ell$ integral above $p$. With $\delta=1$, $J_{c\omega_0}(f)$ is the series of (a) at the integral rescaling $z\mapsto cu_0z$, and
\cref{IV:thm:A13} applies; the normal form is preserved by integral rescaling (remark after \cref{IV:thm:A13}).
\end{proof}

\begin{remark}

In the kernels of the upper chain, the variable is scaled by $\pi_M\omega_0$ (\cref{IV:def:chain}(v)); at $p\mid M$ the data are standard only for
$\delta=\bar\pi_M$ (admissibility is integrality of $\bar\pi_Mx$), and (c) with $c=\pi_M$, $\delta=\bar\pi_M$ gives the bound $|1/d|^l$, i.e.\ integrality for $p\ne d$;
at $p\nmid M$, $\bar\pi_M$ is a unit above $p$ and $\delta=1$ may be used; (d) applies with $c=\pi_M$. Data of level $\delta\ne1$ arise for cleared-denominator
combinations of vacuum translates (including the case $\delta=M^2$); they are used only through (c).
\end{remark}
\section{A2. The capped count and one lift}\label{IV:sec:A2}
\providecommand{\IVo}{\mathfrak{o}}
\providecommand{\IVIo}{I_p^{\circ}}
\providecommand{\IVcw}{c_{\varpi}}
\providecommand{\IVaiiDB}{\mathrm{DB}}
\providecommand{\IVaiiDed}{\mathrm{ded}}

\emph{What is proved.} A lower bound for the $p$-adic valuation of jets, along products of minors, of any series with the normal form
of \cref{IV:thm:A13}: the valuation is at least an explicit \emph{predicted divisibility} $\PD_p$ of the shape of the jet, up to a loss of
logarithmic size (\cref{IV:thm:A21}); a version ``with charges'' in which the columns of height one at a set of marked places are removed
from the prediction and paid by powers of $p$ on the rows. Then the bound for one lift of the upper chain at a non-split prime $p<x_1$
(\cref{IV:thm:A22}): a standard datum raises valuations (pointwise, at every pair of points) by $\IVaiiDB_j(\emptyset)$, and $\IVaiiDB_j(S)\ge\gain_p/m-\coll_p(S)+v(\pi_p)\#(\Phi_a\cap S)a/x_1-fa\log^2b/(mp)$.

\emph{Why it is needed.} \cref{IV:thm:A22} is the per-lift divisibility; summed over the $m$ lifts (\cref{IV:sec:A4}, A4.1) it gives
$\gain_p$, i.e.\ the factor $p^{\gain_p}$ that the normaliser $\cB$ divides out. This is the place where the formula for $\gain_p$ is
justified: the ask $s_p(a,\tau)$ comes from the columns of height one (the ``long first row'' of length $a$ at the places of $\Phi_a$),
$k\,s_p(\kappa(\sigma),\sigma)$ from the low columns, whose $\approx k\kappa(\sigma)$ boxes play the role of $k-1$ rows of length $\kappa(\sigma)$.

\emph{What it uses.} The normal form (\cref{IV:thm:A13}) and the standard data (\cref{IV:prop:A14}); Legendre's formula; the definition of the
weights of the upper chain (\cref{IV:def:chain}(ii)) and the scale inequalities of Part~II, Definition~\xlab{def:data} and Lemma~\xlab{lem:data-basic}.

\emph{Main idea.} The model in one variable (see the Introduction; second expository paper, \S5.1) has three steps: rescale until the function is integral, apply
Legendre's formula to the factorial carried by a jet of order $B$, pay the rescaling back; the result is $\gamma_pB$. (In one variable this rate of divisibility is Katz's \cite{Katz1981}; see also \cite[Thm.~4.1]{BannaiKobayashi2006v1}. The many-variable count with couplings and
the change of directions of \cref{IV:lem:newdir} are new as far as we know; they are proved in this section.) In many variables the
rescaled series is not integral: the coupling $\Gamma_e$ in the exponential has a denominator. We change the directions in which we
differentiate, by integral matrices, so that in the degree of the jet the coupling becomes divisible by $\pi_p$; then the series is integral
in that degree and the model applies. The determinants of the changes of direction are the price. For each place, partner and exponent
there are two ways to pay: at the place, modulo a $p^e$-th root of $\pi_p$ (cheap per column, $1/p^e$, but for every column), or at the
partner, modulo $\pi_p$ (expensive per column, but only for the partner's columns). The cheaper choice gives a minimum, and
$\gamma_pB$ minus the minima is the ramp $(y/p^e-\kappa(\text{partner}))_+$.

\emph{Where it is used.} \cref{IV:thm:A22} in \cref{IV:thm:A42}(b) (with $S=\emptyset$) and (c) (with $S$ the places inducing a full mark,
through the charged count, \cref{IV:prop:A43}); the count \cref{IV:thm:A21} also in the sharpness statement of Part~VI. Mechanism:
\emph{divisibility}.

\subsection{Products of minors and the predicted divisibility}\label{IV:subsec:A2PD}
Fix a non-split $p$ and the conventions of \cref{IV:subsec:A1conv}. Let $\mathcal N$ (rows, $\#\mathcal N=N$) and $\mathcal C$ (coordinates) be finite sets,
and let the variables be $z_{\tau,r,c}$, $\tau\in\Phi$, $r\in\mathcal N$, $c\in\mathcal C$; for each $\tau$, $z_\tau$ is an $\mathcal N\times\mathcal C$ matrix. The coupling
$\Gamma_e$ of \cref{IV:def:frame} is formed with the index set $\mathcal I=\mathcal N\times\mathcal C$.

\begin{definition}[shapes, products of minors]\label{IV:def:shape}
A \emph{shape} is a family $\kappa=(\kappa_\tau(h))_{\tau\in\Phi,\,1\le h<N}$ of numbers of columns of height $h$ (only heights $h<N$ are counted
throughout). A \emph{filling} $i'$ of $\kappa$ puts a row $r\in\mathcal N$ into each box, with distinct rows in each column. Given integral matrices
$y_\tau\in M_{\mathcal C\times N}(\IVo)$, the \emph{product of minors} is
\[
P_{i',y}(z)=\prod_{\tau\in\Phi}\prod_{h<N}\prod_{\text{columns }\gamma\text{ of height }h}\det\bigl((z_\tau y_\tau)_{r,k}\bigr)_{r\in\gamma,\ k<h},
\]
the minor of $z_\tau y_\tau$ on the rows of the column and the first $h$ columns. It is homogeneous of degree $B=\sum_{\tau,h}h\kappa_\tau(h)$, the number of
boxes. For a series $F$ the \emph{jet} is $P(\partial)F(0)$. At $\tau$ put
\[
a_\tau=\kappa_\tau(1),\qquad a'_\tau=\sum_{1<h<N}\kappa_\tau(h),\qquad l_\tau=\sum_{1<h<N}h\,\kappa_\tau(h)
\]
(columns of height one, low columns, boxes in the low columns), so $B=\sum_\tau(a_\tau+l_\tau)$.
\end{definition}

\begin{definition}[predicted divisibility]\label{IV:def:PD}
For a shape $\kappa$ and $\tau'_e=-p^e\cdot\tau$, let $\mathbf{1}_{\{p=d\}}$ be $1$ at the ramified prime $p=d$ and $0$ when $p$ is inert. Define
\begin{equation*}
    \begin{aligned}
\PD_p(\kappa) &= v(\pi_p)\sum_{e\in I_p}\sum_{\tau\in\Phi}\Bigl[\Bigl(\frac{a_\tau}{p^e}-a_{\tau'_e}-a'_{\tau'_e}\Bigr)_++\Bigl(\frac{l_\tau}{p^e}-l_{\tau'_e}\Bigr)_+-\frac{a'_\tau}{p^e}\Bigr]\\
&\quad-\mathbf{1}_{\{p=d\}}\,\frac12\sum_{\tau}\Bigl(\min(a_\tau,a_{\tau'_0}+a'_{\tau'_0})+a'_\tau+\min(l_\tau,l_{\tau'_0})\Bigr).
    \end{aligned}
\end{equation*}
For a set $S\subset\Phi$ (marked places) let $\kappa^S$ be $\kappa$ with the columns of height one at the places of $S$ removed, and $B^S$ its number of
boxes; $B-B^S=\sum_{\tau\in S}a_\tau$. The \emph{deduction term} for $\tau$, $e\in\IVIo$ and $S$ is
\[
\IVaiiDed_S(\tau,e)=\min\Bigl(\frac{a^S_\tau}{p^e},a^S_{\tau'_e}+a'_{\tau'_e}\Bigr)+\frac{a'_\tau}{p^e}+\min\Bigl(\frac{l_\tau}{p^e},l_{\tau'_e}\Bigr),\qquad a^S_\tau=a_\tau[\tau\notin S].
\]
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace the deduction identity]\label{IV:lem:dedid}
For every shape $\kappa$ and set of marked places $S\subset\Phi$, the deduction terms satisfy
\[
v(\pi_p)\sum_{e\in\IVIo}\sum_{\tau\in\Phi}\IVaiiDed_S(\tau,e)
=\gamma_pB^S-\PD_p(\kappa^S),
\qquad
\gamma_p=v(\pi_p)\sum_{e\in I_p}p^{-e}.
\]
\end{lemma}
\begin{proof}
Inert: $\sum_{e\text{ odd}}p^{-e}=\frac p{p^2-1}=\frac1{p-1}-\frac1{p^2-1}$; $p=d$: $\frac12\sum_{e\ge1}d^{-e}=\frac1{2(d-1)}=\frac1{d-1}-\rho_d$. Write
$\gamma_pB^S=v(\pi_p)\sum_{e\in I_p}\sum_\tau(a^S_\tau+l_\tau)/p^e$ and subtract term by term using $u-\min(u,u')=(u-u')_+$; the summand $e=0$ (only for
$p=d$, with $v(\pi_d)=\frac12$) gives the correction term.
\end{proof}

\begin{remark}[relation with the ask]\label{IV:rem:PDask}
Evaluated on the shape of the jets of the $(j+1)$-st lift, $\PD_p$ is, up to the losses of \cref{IV:thm:A22}, $\gain_p/m=\sum_{\tau\in\Phi_a}s_p(a,\tau)+k\,\mathrm{fd}_p$
with $s_p$ and $\mathrm{fd}_p$ of \cref{IV:def:ask}: the term $(a_\tau/p^e-a_{\tau'}-a'_{\tau'})_+$ with $a_\tau=a$ becomes $(a/p^e-\kappa(\tau'))_+$ (the partner's low
columns stand in for its weight), and $(l_\tau/p^e-l_{\tau'})_+$ with $l\approx k\kappa$ becomes $k(\kappa(\tau)/p^e-\kappa(\tau'))_+$. See \cref{IV:lem:A22num}.
\end{remark}

\subsection{Four lemmas}\label{IV:subsec:A2lemmas}
\begin{lemma}[\NumberTag{ALG}\enspace Legendre]\label{IV:lem:legendre}
Let $G$ be a power series in $\#\Sigma$ variables whose coefficients of total degree $B$ are integral, and $Q$ an integral homogeneous polynomial of
degree $B$. Then $v(Q(\partial)G(0))\ge\frac B{p-1}-\#\Sigma\,(\lfloor\log_pB\rfloor+1)$.
\end{lemma}
\begin{proof}
$Q(\partial)G(0)=\sum_{|\mathbf d|=B}q_{\mathbf d}\,\mathbf d!\,G_{\mathbf d}$, and $v(\mathbf d!)=\sum_xv(d_x!)\ge\sum_{x:\,d_x\ge1}\bigl(\frac{d_x}{p-1}-(\lfloor\log_pd_x\rfloor+1)\bigr)$ (terms with $d_x=0$ are $0$), since
$v(n!)=(n-s_p(n))/(p-1)$ (Legendre's formula; \cite[Ch.~2, Exercise~6, p.~26]{IrelandRosen1990} gives it as $\sum_{i\ge1}\lfloor n/p^i\rfloor$; both forms are proved in the proof of \cref{IV:lem:expint}) and the digit sum is $\le(p-1)(\lfloor\log_pn\rfloor+1)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace chain rule]\label{IV:lem:chain}
Let $M$ be a matrix and $z=Ms$ a linear substitution. For a polynomial $Q$ in $s$, $Q(\partial_s)(F\circ M)(0)=(Q\circ M^{\mathsf T})(\partial_z)F(0)$. In particular, for
new variables $s_{\tau,h,k,r}$ ($h<N$, $k<h$, $r\in\mathcal N$), row factors $c_{\tau,h,r}$, directions $\beta_{\tau,h,k}\in\IVo^{\mathcal C}$ with $\beta_{\tau,h}=g_{\tau,h}y_{\tau,\le h}^{\mathsf T}$
($g_{\tau,h}\in M_h(\IVo)$, $y_{\tau,\le h}$ the first $h$ columns of $y_\tau$), the substitution $z_{\tau,r,c}=\varpi\sum_{h,k}c_{\tau,h,r}\beta_{\tau,h,k,c}s_{\tau,h,k,r}$ and
$P_*=\prod_{\tau,h,\gamma}\det(s_{\tau,h,k,r})_{r\in\gamma,k<h}$:
\[
P_*(\partial_s)\bigl(F(z(s))\bigr)(0)=\varpi^B\prod_{\text{boxes}}c_{\tau,h,r}\prod_{\tau,h}(\det g_{\tau,h})^{\kappa_\tau(h)}\cdot P_{i',y}(\partial)F(0).
\]
\end{lemma}
\begin{proof}
The first identity is the chain rule for linear maps (check on exponentials). Under $M^{\mathsf T}$, $s_{\tau,h,k,r}\mapsto\varpi c_{\tau,h,r}\sum_c\beta_{\tau,h,k,c}z_{\tau,r,c}$, so each
determinant of a column $\gamma$ of height $h$ becomes $\varpi^h\prod_{r\in\gamma}c_{\tau,h,r}\det\bigl(z_{\tau,\gamma}\,y_{\tau,\le h}\,g_{\tau,h}^{\mathsf T}\bigr)$ and
$\det(Ag^{\mathsf T})=\det A\det g$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace integrality after substitution]\label{IV:lem:substint}
Let $F$ have the normal form at $p$ with $(\varpi,(\lambda_{ej}))$, $v(\varpi)=\rho_p$, and let $Z=(Z_{x})$ be integral linear forms in new variables $s$. If
$\Gamma_e(Z)\equiv0\pmod{\pi_p}$ for every $e\in\IVIo$ with $p^e\le B$, then $F(\varpi Z)$ is integral in all degrees $\le B$.
\end{lemma}
\begin{proof}
$F(\varpi Z)=W(Z)\exp\bigl(\IVcw\sum_{e,j}\lambda_{ej}\Gamma_e(Z)^{p^j}\bigr)$ with $W(Z)$ integral. The terms with $p^e>B$ have order $\ge p^e+1>B$ and do not
contribute in degrees $\le B$. The others are $\IVcw\pi_p$ times integral series, and $v(\IVcw\pi_p)=\frac1{p-1}$ (\eqref{IV:eq:cwpi}); apply
\cref{IV:lem:expint}(i).
\end{proof}

For $\beta,\beta'\in\IVo^{\mathcal C}$ and $e\ge0$ put $\langle\beta,\beta'\rangle_e=\sum_c\beta_c^{p^e}\beta'_c$. If $Z_{\tau,r,c}=\sum_{h,k}p^{w(\tau,h,r)}\beta_{\tau,h,k,c}s_{\tau,h,k,r}$, then
modulo $p$
\begin{equation}\label{IV:eq:Gsubst}
\Gamma_e(Z)\equiv\sum_{\tau,r}\sum_{(h,k),(h',k')}p^{w(\tau,h,r)p^e+w(\tau'_e,h',r)}\,\langle\beta_{\tau,h,k},\beta_{\tau'_e,h',k'}\rangle_e\,s_{\tau,h,k,r}^{p^e}s_{\tau'_e,h',k',r}
\end{equation}
by additivity of $p^e$-th powers. So $\Gamma_e(Z)\equiv0\pmod{\pi_p}$ as soon as every pair of directions (height $h$ at $\tau$, height $h'$ at $\tau'_e$) is either
\emph{paired to zero}, $\pi_p\mid\langle\beta,\beta'\rangle_e$, or \emph{charged}, $w(\tau,h,r)+w(\tau'_e,h',r)\ge1$ for all $r$.

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace new directions; two ways of paying]\label{IV:lem:newdir}
Let $\kappa$ be a shape, $S\subset\Phi$, $\mathcal E\subset\IVIo$ finite, and $y_\tau$ integral. Call a pair of heights ($h$ at $\tau$, $h'$ at $\tau'_e$) \emph{exempt} if
$h=1$ and ($\tau\in S$, or $h'=1$ and $\tau'_e\in S$). There are $g_{\tau,h}\in M_h(\IVo)$ such that for $e\in\mathcal E$ and every non-exempt pair, all new directions
$\beta$ (rows of $g_{\tau,h}y_{\tau,\le h}^{\mathsf T}$) and $\beta'$ (rows of $g_{\tau'_e,h'}y_{\tau'_e,\le h'}^{\mathsf T}$) satisfy $\pi_p\mid\langle\beta,\beta'\rangle_e$, and
\[
\sum_{\tau,h}\kappa_\tau(h)\,v(\det g_{\tau,h})\le v(\pi_p)\sum_{e\in\mathcal E}\sum_\tau\IVaiiDed_S(\tau,e).
\]
\end{lemma}
\begin{proof}
Fix roots $\pi^{(e)}$ with $(\pi^{(e)})^{p^e}=\pi_p$ ($\IVcp$ is algebraically closed). Two elementary facts:
(1) \emph{Elimination.} For finitely many linear forms $\ell_i$ on $\IVo^h$ and moduli $\mu_i\in\IVo$ there is $g\in M_h(\IVo)$ with $\det g\mid\prod_i\mu_i$ and $\mu_i\mid\ell_i(\text{row})$
for every row of $g$ (one form at a time: take a row of least valuation of the values, subtract multiples of it from the other rows to kill
their values, multiply it by $\mu_i$; the determinant is $\mu_i$).
(2) \emph{Frobenius.} $\langle\beta,\beta'\rangle_e\equiv\bigl(\sum_c\beta_c\,\rho(\beta'_c)\bigr)^{p^e}\pmod{p}$ for any $p^e$-th roots $\rho(\beta'_c)$; so
$\pi^{(e)}\mid\sum_c\beta_c\rho(\beta'_c)$ implies $\pi_p\mid\langle\beta,\beta'\rangle_e$. Also $\langle\beta,\beta'\rangle_e$ is linear in $\beta'$.

For each $(\tau,e)$ we impose conditions on rows of the matrices $g_{\sigma,h}$ (all of them integral linear conditions in the rows, since the
original $y$ are fixed and a height-one column has the single original direction $y_{\tau,1}$, which its new direction multiplies):
\begin{itemize}
\item \emph{low at $\tau$, height one at $\tau'$} (always): one condition per low column at $\tau$, $\pi^{(e)}\mid\sum_c\beta_c\rho(y_{\tau',1,c})$; cost $a'_\tau/p^e$.
\item \emph{height one at $\tau$ (not in $S$) against everything at $\tau'$}: either (source) all entries of the $1\times1$ matrix $g_{\tau,1}$ divisible by
$\pi^{(e)}$, cost $a^S_\tau/p^e$; or (partner) one condition $\pi_p\mid\langle y_{\tau,1},\beta'\rangle_e$ per column at $\tau'$ (all heights $h'$; for $h'=1$ only if
$\tau'\notin S$), cost $\le a^S_{\tau'}+a'_{\tau'}$. Choose the cheaper: $\min(a^S_\tau/p^e,a^S_{\tau'}+a'_{\tau'})$.
\item \emph{low at $\tau$ against low at $\tau'$}: either all $h$ entries of each row of $g_{\tau,h}$ divisible by $\pi^{(e)}$ (cost $l_\tau/p^e$), or all
$h'$ entries of each row of $g_{\tau',h'}$ divisible by $\pi_p$ (cost $l_{\tau'}$). Choose the cheaper: $\min(l_\tau/p^e,l_{\tau'})$.
\end{itemize}
``Cost'' is $v(\pi_p)^{-1}$ times the valuation of the product of the moduli, counted once per column (because $g_{\sigma,h}$ is shared by the
$\kappa_\sigma(h)$ columns of height $h$ at $\sigma$, and $\det g$ is counted with exponent $\kappa_\sigma(h)$). Every non-exempt pair is covered: a pair with
$h=1$ by the second item (the places concerned are not in $S$); with $h>1$, $h'=1$ by the first; with $h,h'>1$ by the third. Collect all conditions
on each $g_{\sigma,h}$ and apply (1): $v(\det g_{\sigma,h})$ is at most the sum of the valuations of the moduli imposed on it. Summing over $\sigma,h$ with
multiplicity $\kappa_\sigma(h)$ gives the bound.
\end{proof}

\subsection{The capped count}\label{IV:subsec:A21}
\begin{theorem}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace the capped count, with charges]\label{IV:thm:A21}
Let $p$ be non-split and let $F$ have the normal form at $p$ with $v(\varpi)=\rho_p$ (\cref{IV:def:frame}). Let $\kappa$ be a shape with $B$ boxes in
columns of height $<N$, $i'$ a filling, $y_\tau$ integral, $S\subset\Phi$, and $w(\tau,h,r)\in\N_0$ \emph{charges} such that for every $e\in\IVIo$ and all $\tau,h,r$ with
$\kappa_\tau(1)\ne0\ne\kappa_{\tau'_e}(h)$: if $\tau\in S$, or $h=1$ and $\tau'_e\in S$, then $w(\tau,1,r)\ge1$ or $w(\tau'_e,h,r)\ge1$. Then
\[
v\bigl(P_{i',y}(\partial)F(0)\bigr)+\sum_{\text{boxes }(\tau,h,r)\text{ of }i'}w(\tau,h,r)\ \ge\ \PD_p(\kappa^S)+\gamma_p\,(B-B^S)-f\,N^3\bigl(1+\log_p\max(B,1)\bigr).
\]
With $S=\emptyset$, $w=0$: $v(P_{i',y}(\partial)F(0))\ge\PD_p(\kappa)-fN^3(1+\log_p\max(B,1))$.
\end{theorem}

\begin{proof}
Let $\mathcal E=\{e\in\IVIo:e\le\log_pB\}$ and take $g_{\tau,h}$ from \cref{IV:lem:newdir}. Substitute $z_{\tau,r,c}=\varpi Z_{\tau,r,c}(s)$ with
$Z_{\tau,r,c}=\sum_{h,k}p^{w(\tau,h,r)}\beta_{\tau,h,k,c}s_{\tau,h,k,r}$ (set $w=1$ at heights that do not occur, which changes nothing). By \eqref{IV:eq:Gsubst} and the choice of the
$g$ and $w$, $\Gamma_e(Z)\equiv0\pmod{\pi_p}$ for $e\in\mathcal E$; for $e\in\IVIo\smallsetminus\mathcal E$, $p^e>B$. So $G(s)=F(\varpi Z(s))$ is integral in degree $B$
(\cref{IV:lem:substint}). The number of variables $s_{\tau,h,k,r}$ is $\le fN\cdot N^2$. By \cref{IV:lem:legendre} applied to $Q=P_*$ (integral, homogeneous of degree
$B$) and \cref{IV:lem:chain},
\[
B\rho_p+\sum_{\text{boxes}}w+\sum_{\tau,h}\kappa_\tau(h)v(\det g_{\tau,h})+v\bigl(P_{i',y}(\partial)F(0)\bigr)\ \ge\ \frac B{p-1}-fN^3(\lfloor\log_pB\rfloor+1).
\]
By \cref{IV:lem:newdir} and \cref{IV:lem:dedid} (the terms with $e\notin\mathcal E$ are $\ge0$, and $B\gamma_p=B^S\gamma_p+(B-B^S)\gamma_p$):
$\frac B{p-1}-B\rho_p-v(\pi_p)\sum_{e\in\mathcal E}\sum_\tau\IVaiiDed_S\ge\gamma_pB-v(\pi_p)\sum_{e\in\IVIo}\sum_\tau\IVaiiDed_S=\PD_p(\kappa^S)+\gamma_p(B-B^S)$.

\end{proof}

\begin{remark}[the cap]
The loss $fN^3(1+\log_pB)$ is the ``cap'': it comes only from Legendre's formula, one digit sum per new variable. It is
logarithmic in $B$, whereas $\PD_p$ is linear in $B$. Compare the second expository paper, \S5.2.
\end{remark}

\subsection{From jets to the lift}\label{IV:subsec:A2lift}
Recall (\cref{IV:def:chain}(v), Part~III) that the $(j+1)$-st lift with finite datum $\phi\in\cS(\Hom(X_j,X_{j+1})(\Af))$ is given at each pair of classes by
the \emph{jet matrix} of $\phi$: the Schur matrix $\mathrm{schur}_\kappa$ of the weight $\kappa$ on $X_{j+1}$ (rows indexed by standard fillings $i'$ of the
diagrams at all places, columns by those of the weight on $X_j$), applied to the jets of $J_{\pi_M\omega_0}(\omega(g,h)\phi)$, times characters; here the
weight on $X_{j+1}$ is that of \cref{IV:def:chain}(ii): at $\tau$, $c_\tau(h)$ columns of height $h<n_{j+1}$.

\begin{lemma}[\AnalysisTag{REP}\enspace Schur entries are jets along products of minors]\label{IV:lem:schurminor}
Let the shape fit the ranks (no column height strictly between $n_j$ and $n_{j+1}$, $n_j\le n_{j+1}$). For every series $F$ and every entry $(i',i)$ there is an
integral $y$ with $|\mathrm{schur}_\kappa(F)_{i',i}|_p\le|P_{i',y}(\partial)F(0)|_p$.
\end{lemma}
\begin{proof}
Write $n=n_j$, $n'=n_{j+1}$; the rows of $X_{j+1}$ are $\mathcal N$ ($\#\mathcal N=n'$) and the coordinates are the rows of $X_j$, $\mathcal C$ ($\#\mathcal C=n$).
At each $\tau$ let $Y_\tau=(Y_{\tau,c,k})_{c\in\mathcal C,\,1\le k\le n}$ be a square matrix of indeterminates (only the first $h\le n$ columns of $y_\tau$ enter a minor of
height $h$, see below). For a filling $i'$ of the shape $\kappa$ by rows of $\mathcal N$ put $\nabla_{i'}(Y')=\prod_{\tau,h,\gamma}\det(Y'_{\tau,r,k})_{r\in\gamma,\,k\le h}$
for $\mathcal N\times n$ arrays $Y'_\tau$; so $P_{i',y}(z)=\nabla_{i'}(zy)$ by \cref{IV:def:shape}.

\emph{(a) The expansion and the $b_i$.} By the Cauchy--Binet formula, for a column $\gamma$ of height $h\le n$,
$\det\bigl((z_\tau Y_\tau)_{r,k}\bigr)_{r\in\gamma,k\le h}=\sum_{S\subset\mathcal C,\ \#S=h}\det(z_{\tau,\gamma,S})\det(Y_{\tau,S,\le h})$ (rows and columns of
$S$ in increasing order); a column of height $h$ with $n<h<n'$ does not occur by hypothesis. Hence $\nabla_{i'}(zY)$ is a $\Z[z]$-linear
combination of products, over the columns of $\kappa$ at all places, of minors $\det(Y_{\tau,S,\le h})$: in Green's notation
\cite[(4.3a), p.~52]{Green1980}, after the transposition $C_\tau=Y_\tau^{\mathsf T}$ (an $n\times n$ matrix), such a product is, at each $\tau$, a bideterminant
$(T_\ell:T_{i})$ of the shape $\tilde\kappa_\tau$ with $\tilde\kappa_\tau(h)=\kappa_\tau(h)$ columns of height $h\le n$, i.e.\ the product over the columns of the minors
of $C_\tau$ in the leading rows $1,\dots,h$ and the columns listed in the column of $T_i$. Every bideterminant of $\Q$-coefficients
$(T_\ell:T_i)_\Q$ is a $\Z$-linear combination of the standard ones (proof of \cite[(4.7c), p.~60]{Green1980}, via the Carter--Lusztig lemma
and \cite[(4.5a), p.~55]{Green1980}). In a standard tableau of shape $\tilde\kappa_\tau$ each column of height $n$ is filled by $1,\dots,n$ (strictly
increasing), its minor is $\det Y_\tau$, and the remaining columns form an arbitrary standard tableau of the shape $\kappa_\tau|_{h<n}$ (the row condition
against a full column holds automatically, since the entry in row $s$ of a strictly increasing column is $\ge s$). Therefore
\[
\nabla_{i'}(zY)=\sum_i\mathrm{schur}_\kappa(z)_{i',i}\,b_i(Y),\qquad b_i(Y)=\prod_\tau\bigl(T_\ell:T_{i_\tau}\bigr)(Y_\tau^{\mathsf T})
=\nabla_i(Y)\prod_\tau(\det Y_\tau)^{\kappa_\tau(n)},
\]
$i=(i_\tau)$ running over the standard fillings of the weight on $X_j$ (heights $<n$), with $\mathrm{schur}_\kappa(z)_{i',i}\in\Z[z]$; this is the defining
expansion of the Schur matrix (row $i'$ holds the coordinates of $\nabla_{i'}(zY)$ in the basis of products of minors; this is Part~III's convention,
Definition~\xlab{p3:def:algform}, where $S(A)$ is the transpose of the matrix of $f(Y)\mapsto f(AY)$),
and the coefficients are unique by (b) below over $\Q$. Substituting the integral matrix $y$ for $Y$ gives $P_{i',y}(z)=\sum_ib_i(y)\,\mathrm{schur}_\kappa(z)_{i',i}$.
So the $b_i$ are, up to the transposition of the variables, exactly the standard bideterminants of the shapes $\tilde\kappa_\tau$, multiplied over $\tau$; in
particular they have coefficients in $\Z$.

\emph{(b) Independence modulo $\mathfrak m$.} Let $\mathbb F=\bar{\mathbb F}_p$, the residue field of $\IVo$; it is infinite. By \cite[(4.5a), (4.5b), p.~55]{Green1980}
(for the infinite field $K=\mathbb F$, $n$ and the partition with conjugate $\tilde\kappa_\tau$; $A_{\mathbb F}(n,r)$ is the space of homogeneous polynomials of degree $r$
in the entries of $C_\tau$, $K$ being infinite), the standard bideterminants $(T_\ell:T_{i_\tau})$, $i_\tau$ standard, are linearly independent over $\mathbb F$ in
$\mathbb F[C_\tau]$. The families for different $\tau$ live in disjoint sets of variables, and $\mathbb F[(C_\tau)_\tau]=\bigotimes_\tau \mathbb F[C_\tau]$; products of members of
linearly independent families in the factors of a tensor product are linearly independent. Hence the reductions $\bar b_i\in\mathbb F[Y]$ are linearly
independent over $\mathbb F$.

\emph{(c) The point $y$.} Let $\alpha_i=\mathrm{schur}_\kappa(F)_{i',i}$. If all $\alpha_i$ vanish there is nothing to prove. Otherwise choose $i_0$ with $|\alpha_{i_0}|_p$
maximal and put $\beta_i=\alpha_i/\alpha_{i_0}\in\IVo$, $\beta_{i_0}=1$. The polynomial $G=\sum_i\beta_ib_i\in\IVo[Y]$ has reduction $\sum_i\bar\beta_i\bar b_i\ne0$ by (b),
since $\bar\beta_{i_0}=1$. A nonzero polynomial over the infinite field $\mathbb F$ has a non-zero value at some point $\bar y$ with coordinates in $\mathbb F$; lift $\bar y$ to
$y$ with coordinates in $\IVo$ (columns beyond the $n$-th arbitrary, e.g.\ $0$). Then $G(y)$ reduces to a non-zero element, so $|G(y)|_p=1$, and since the
jet is linear in the polynomial, $P_{i',y}(\partial)F(0)=\sum_ib_i(y)\,\mathrm{schur}_\kappa(F)_{i',i}=\alpha_{i_0}G(y)$ has absolute value $|\alpha_{i_0}|_p\ge|\alpha_i|_p$ for every $i$, in
particular for the given entry.
 \end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace from jet-matrix bounds to raising valuations]\label{IV:lem:gauge}
If all entries of the jet matrices of all standard data of level $1$ at $p$ have valuation $\ge\beta$, then each such datum raises valuations by
$\beta$ in the pointwise sense of \cref{IV:subsec:notation} (\cref{IV:def:A4raise} with $d=d'=1$); if it is moreover fixed by $\omega(K_j,1)$, the lift $L_{j,\phi}$, a class sum, raises $\vi$ by $\beta$ on forms of level $K_j$. This is the case of the jet criterion \cref{IV:lem:A4jet} (\cref{IV:sec:A4}) with trivial diagonal weights; the translated data occurring there are
standard by \cref{IV:prop:A14}(b).
\end{lemma}

\subsection{One lift at a non-split prime}\label{IV:subsec:A22}
Fix $j<m$ and the weight of \cref{IV:def:chain}(ii) on $X_{j+1}$, restricted to heights $<n_{j+1}$: at $\tau$ it has $c_\tau(1)=a[\tau\in\Phi_a]$ columns of height one, and
low columns of heights $k,k+(t+1),\dots,k+j(t+1)=n_j$. Write
\[
\mathrm{lc}_j(\tau)=\sum_{1<h<n_{j+1}}c_\tau(h),\qquad\mathrm{lb}_j(\tau)=\sum_{1<h<n_{j+1}}h\,c_\tau(h)
\]
(low columns, low boxes), $B_j=a\#\Phi_a+\sum_\tau\mathrm{lb}_j(\tau)$ the number of boxes, and for $S\subset\Phi$
\begin{equation}\label{IV:eq:DB}
\IVaiiDB_j(S)=\PD_p(c^S)+\gamma_p\,a\,\#(\Phi_a\cap S)-f\,n_{j+1}^3\bigl(1+\log_p\max(B_j,1)\bigr)
\end{equation}.
Put $u=a/(pm)$.

\begin{lemma}[\NumberTag{LIN}\enspace the low columns]\label{IV:lem:lowcols}
For $j<m$ and all $\tau$: $k\kappa(\tau)\le\mathrm{lb}_j(\tau)\le k\kappa(\tau)+x^{60}$ and $\mathrm{lc}_j(\tau)\le\kappa(\tau)+x^{60}$.
\end{lemma}
\begin{proof}
Lower bound: the $c_\tau(k)=\kappa_1(\tau)-\lfloor n_1/2\rfloor$ columns of height $k$ give $k\,c_\tau(k)$ boxes, and $\kappa_1=\kappa+\frac32\Delta$, $\lfloor n_1/2\rfloor\le\Delta/2$,
so $c_\tau(k)\ge\kappa(\tau)$. Upper bounds: $c_\tau(h)\le[h=k]\kappa_1(\tau)+\Delta$, $\kappa_1\le\kappa+x^{42}$, and $n_{j+1}^2\Delta\le x^{60}$: indeed $\kappa_1-\kappa=\frac32\Delta=3r^8\le3^9x^{40}\le x^{42}$ and $n_{j+1}^2\Delta\le(12r\sqrt x)^2\cdot2r^8\le288\cdot3^{10}x^{51}\le x^{60}$, by $r\le3x^5$, $n_m\le12r\sqrt x$ (Part~II, Definition~\xlab{def:data} (R2) and Lemma~\xlab{lem:data-basic}(g)) and $x\ge e^{10^{16}}$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace the bookkeeping]\label{IV:lem:A22num}
Let $p<x_1$ be non-split, $j<m$, $S\subset\Phi$. Then
\[
\IVaiiDB_j(S)\ \ge\ \frac{\gain_p}m-\coll_p(S)+v(\pi_p)\,\#(\Phi_a\cap S)\,\frac a{x_1}-\frac{f\,a\log^2b}{m\,p}.
\]
\end{lemma}
\begin{proof}
 Write $v=v(\pi_p)$, $\tau'=\tau'_e$, $L_\tau=a[\tau\in\Phi_a\smallsetminus S]$ (the height-one columns of $c^S$),
$c=\mathrm{lc}_j$, $l=\mathrm{lb}_j$, and the \emph{partner term}
$\mathrm{pt}(\tau,e)=(L_\tau/p^e-L_{\tau'}-c_{\tau'})_++(l_\tau/p^e-l_{\tau'})_+-c_\tau/p^e$, so that $\PD_p(c^S)=v\sum_{e\in I_p}\sum_\tau\mathrm{pt}(\tau,e)-\mathbf{1}_{\{p=d\}}\,\mathrm{corr}$.

\emph{Step 0: the correction at $p=d$.} $\tau$ and $-\tau$ are never both $a$-places (classes $1$ and $-1$ mod $q_0$), nor both $b$-places; with
\cref{IV:lem:lowcols} and the scale inequalities, $\mathrm{corr}\le\frac12f\cdot3a/(dm)\le2fu$.

\emph{Step 1: one place, one exponent $e\in I_p$ with $p^e<x_1$.}
(A) \emph{The height-one columns.} $[\tau\in\Phi_a](a/p^e-\kappa(\tau'))_++[e=1,\tau\in\Phi_a\cap S]\frac a{x_1}\le(L_\tau/p^e-L_{\tau'}-c_{\tau'})_++[\tau\in\Phi_a\cap S]\frac a{p^e}
+[(\tau,e)\text{ collision outside }S]\frac a{p^e}+x^{60}$. Cases: $\tau\notin\Phi_a$: left side $0$. $\tau\in S$: for $e=1$, $(a/p-\kappa)_++a/x_1\le a/p$ because
$\kappa\ge a/x_1$ and $p<x_1$; for $e>1$, $(a/p^e-\kappa)_+\le a/p^e$. $\tau\in\Phi_a\smallsetminus S$: if $\tau'\in\Phi_a\smallsetminus S$ it is a collision, paid by $a/p^e$;
otherwise $L_{\tau'}=0$ and $(a/p^e-\kappa(\tau'))_+\le(a/p^e-c_{\tau'})_++x^{60}$ since $c_{\tau'}\le\kappa(\tau')+x^{60}$.
(B) \emph{The low columns.} $k(\kappa(\tau)/p^e-\kappa(\tau'))_+\le(l_\tau/p^e-l_{\tau'})_++x^{60}$, by $k\kappa(\tau)\le l_\tau$ and $l_{\tau'}\le k\kappa(\tau')+x^{60}$.
Adding (A) and (B), and writing $\gamma_p(c_\tau+[\tau\in\Phi_a\cap S]a)=v\sum_{e\in I_p}(c_\tau+[\tau\in\Phi_a\cap S]a)/p^e$, the term $-c_\tau/p^e$ of $\mathrm{pt}$ cancels and
the term $[\tau\in\Phi_a\cap S]a/p^e$ is absorbed. For $p^e\ge x_1$ all asks vanish ($y/p^e\le a/x_1\le\kappa$), $e\ne1$, and $\mathrm{pt}+c_\tau/p^e\ge0$. Summing
over $e\in I_p$ (the error $x^{60}$ occurs for $<\log_px_1+1$ values of $e$):
\[
[\tau\in\Phi_a]s_p(a,\tau)+k\,s_p(\kappa(\tau),\tau)+v[\tau\in\Phi_a\cap S]\frac a{x_1}\le v\sum_e\mathrm{pt}(\tau,e)+\gamma_p[\tau\in\Phi_a\cap S]a+\sum_e[\text{coll}]\frac a{p^e}+2u,
\]
using $\gamma_pc_\tau\le u$ ($\gamma_p\le2/p$ and $2(\kappa+x^{60})\le a/m$) and $v(\log_px_1+1)2x^{60}\le u$ (scale inequalities, $p\le x_1$).

\emph{Step 2: sum over $\tau$.} $\frac{\gain_p}m+v\#(\Phi_a\cap S)\frac a{x_1}\le\PD_p(c^S)+2fu+\gamma_p\,a\#(\Phi_a\cap S)+\coll_p(S)+2fu$.

\emph{Step 3: the cap.} $fn_{j+1}^3(1+\log_p\max(B_j,1))\le fu$: $B_j\le fa+f(kb+x^{60})$ (\cref{IV:lem:lowcols}, $\kappa\le b$), which is $\le fa+fM$ and $1+\log_p(\cdot)\le\log^2b$, and
$n_{j+1}^3\log^2b\le a/(pm)$ for $p\le x_1$ (scale inequalities). With \eqref{IV:eq:DB}: $\frac{\gain_p}m-\coll_p(S)+v\#(\Phi_a\cap S)\frac a{x_1}\le\IVaiiDB_j(S)+5fu$, and
$5\le\log^2b$.
\par%
\emph{The scale comparisons.} We now verify every inequality between scales used in \cref{IV:lem:lowcols} and in Steps~0--3, from
Part~II only: Definition~\xlab{def:data} ((S2), (S4), (R1), (R2)), Remark~\xlab{rem:C0} ($C_0\ge2d+6$) and Lemma~\xlab{lem:data-basic}. We use:
$x\le x_1\le b\le a=xb$ and $a/x_1\le\kappa(\tau)\le b$ (\xlab{lem:data-basic}(a)); $\log b\ge128$ (\xlab{lem:data-basic}(b)); $r\ge9$ and $n_m\le12r\sqrt x$
(\xlab{lem:data-basic}(g)); $x\ge e^{10^{16}}$, $x^{10^{12}}\le b$, $f\le x^{12}$ (\xlab{lem:data-basic}(i)); $\sqrt x\le m\le2\sqrt x$ (R1); $x^5\le r\le3x^5$ (R2);
$x_1^{10^6}\le b$ (S4); $\log b\le x^{1/100}$ (S2); and $d\le C_0\le\log\log b\le x^{1/100}$ ((S1), Remark~\xlab{rem:C0}, (S2)). Throughout $p$ is a prime
$<x_1$ (so $2\le p<x_1$), $j<m$, $n=n_{j+1}\le n_m$, $u=a/(pm)$, and $v=v(\pi_p)\le1$. Two consequences: since $m\le2\sqrt x$ and $p<x_1$,
\begin{equation}\label{IV:gf:eq:ulow}
u=\frac{xb}{pm}\ \ge\ \frac{\sqrt x\,b}{2x_1}\ \ge\ \frac{\sqrt x}2\,b^{1-10^{-6}}\ \ge\ b^{1/2},
\end{equation}
and $n\le n_m\le12r\sqrt x\le36x^{11/2}$.

\begin{enumerate}[label=(Q\arabic*),leftmargin=2.6em]
\item\label{IV:gf:Q1} \emph{(\cref{IV:lem:lowcols}.)} Recall $\Delta=2r^8$, $\kappa_1=\kappa+\frac32\Delta$, $n_1=k+t+1=6r+2-m\le6r$, and the weight of
\cref{IV:def:chain}(ii): below height $n$ the low heights are $k$ and $k+i(t+1)$, $1\le i\le j$, with $c_\tau(k)=\kappa_1(\tau)-\lfloor n_1/2\rfloor$ and
$c_\tau(h)=\Delta-(t+1)\in[0,\Delta]$ (as $\Delta=2r^8\ge5r+1=t+1$). \emph{Lower bound:} $\lfloor n_1/2\rfloor\le3r\le r^8=\Delta/2$, so
$c_\tau(k)\ge\kappa(\tau)+\Delta\ge\kappa(\tau)$ and $\mathrm{lb}_j(\tau)\ge k\,c_\tau(k)\ge k\kappa(\tau)$. \emph{Upper bounds:} $c_\tau(k)\le\kappa(\tau)+\frac32\Delta$,
so
\[
\begin{aligned}
\mathrm{lc}_j(\tau)&\le\kappa(\tau)+\tfrac32\Delta+j\Delta\le\kappa(\tau)+n^2\Delta,\\
\mathrm{lb}_j(\tau)&\le k\kappa(\tau)+\tfrac32k\Delta+\Delta\!\!\sum_{k<h<n}\!\!h\le k\kappa(\tau)+\bigl(\tfrac32n+\tfrac12n^2\bigr)\Delta\le k\kappa(\tau)+n^2\Delta,
\end{aligned}
\]
using $j<m\le n$, $k\le n$ and $n\ge n_1\ge3$. Finally $n^2\Delta\le(12r\sqrt x)^2\cdot2r^8=288\,r^{10}x\le288\cdot3^{10}x^{51}\le x^{60}$. (Also
$\frac32\Delta=3r^8\le3^9x^{40}\le x^{42}$, the form quoted in the proof of \cref{IV:lem:lowcols}.)
\item\label{IV:gf:Q2} \emph{(Step~1, $\gamma_p\,\mathrm{lc}_j(\tau)\le u$.)} $2(\kappa(\tau)+x^{60})\le2b+2x^{60}\le3b\le\frac{\sqrt x}2b\le\frac{xb}m=\frac am$, by $x^{60}\le b/2$ and
$\sqrt x\ge6$. Since $\gamma_p\le\frac1{p-1}\le\frac2p$ and $\mathrm{lc}_j(\tau)\le\kappa(\tau)+x^{60}$ by \ref{IV:gf:Q1}, $\gamma_p\,\mathrm{lc}_j(\tau)\le\frac2p(\kappa(\tau)+x^{60})\le\frac a{pm}=u$.
\item\label{IV:gf:Q3} \emph{(Step~1, the errors $x^{60}$.)} The number of $e\ge1$ with $p^e<x_1$ is at most $\log_2x_1<x_1$. Hence the errors contribute at most
$v\cdot x_1\cdot2x^{60}\le2x_1x^{60}$, and $2x_1x^{60}\le x_1^{2}\le b^{1/2}\le u$ by $x^{60}\le x_1/2$, $x_1^{4}\le b$ and \eqref{IV:gf:eq:ulow}.
\item\label{IV:gf:Q4} \emph{(Step~0, $p=d$; here $u=a/(dm)$.)} For every $\sigma$, $\mathrm{lc}_j(\sigma)\le b+x^{60}\le2b$, and for $\sigma\notin\Phi_b$,
$\mathrm{lb}_j(\sigma)\le k\,a/x_1+x^{60}\le3x^6b/x_1+x^{60}\le2b$ (by \ref{IV:gf:Q1}, $\kappa(\sigma)=a/x_1$, $k\le r\le3x^5$, $x_1\ge x^{10^6}$). And
$2b\le u$, since $dm\le2x^{1/2+1/100}\le x/2$. Now in the correction term at $p=d$ the partner of $\tau$ at $e=0$ is $-\tau$, and $\tau,-\tau$ are never both
$a$-places, nor both $b$-places: their classes modulo $q_0$ would be $1$ and $-1$ (resp.\ $-1$ and $1$, by (P1)), and $q_0>2$. So in
$\min(L_\tau,L_{-\tau}+\mathrm{lc}_j(-\tau))$ either $L_\tau=0$ or $L_{-\tau}=0$, and the minimum is $\le\max_\sigma\mathrm{lc}_j(\sigma)\le u$; $\mathrm{lc}_j(\tau)\le u$; and in
$\min(\mathrm{lb}_j(\tau),\mathrm{lb}_j(-\tau))$ one of the two places is not a $b$-place, so the minimum is $\le u$. Hence each summand of $\mathrm{corr}$ is $\le3u$ and
$\mathrm{corr}\le\frac12f\cdot3u\le2fu$.
\item\label{IV:gf:Q5} \emph{(Step~3.)} $B_j=a\#\Phi_a+\sum_\tau\mathrm{lb}_j(\tau)\le f\bigl(a+kb+x^{60}\bigr)\le f\cdot5x^5b\le x^{18}b\le b^2$, so (as $p\ge2$, $\log b\ge128$)
$1+\log_p\max(B_j,1)\le1+\frac{2\log b}{\log2}\le1+3\log b\le\log^2b$. And $n^3\log^2b\le36^3x^{33/2}\cdot x^{1/50}\le x^{17}\le b^{1/2}\le u$ by \eqref{IV:gf:eq:ulow}.
Hence $f\,n^3\bigl(1+\log_p\max(B_j,1)\bigr)\le fn^3\log^2b\le fu$.
\item\label{IV:gf:Q6} \emph{(Step~3, the last line.)} $5\le\log^2b$; so $5fu\le f\,u\log^2b=fa\log^2b/(mp)$.
\end{enumerate}
The steps use: Step~0 \ref{IV:gf:Q4}; Step~1 \ref{IV:gf:Q1}--\ref{IV:gf:Q3} (and, for $p^e\ge x_1$, only $y\le a$, $\kappa\le a$ and $\kappa\ge a/x_1$);
Step~2 the sum over the $f$ places of Step~1 and Step~0; Step~3 \ref{IV:gf:Q5}, \ref{IV:gf:Q6}. Altogether the losses are $2fu$ (Step~0) $+\,2fu$ (Step~1,
\ref{IV:gf:Q2} and \ref{IV:gf:Q3} at each place) $+\,fu$ (Step~3) $=5fu$, as claimed.
 \end{proof}

\begin{theorem}[\NumberTag{LIN}\enspace one lift]\label{IV:thm:A22}
Let $p$ be non-split, $j<m$, $\iota\mid p$.
\begin{enumerate}[label=(\alph*)]
\item (Plain.) Every standard datum $\phi$ of level $1$ at $p$ for $\Hom(X_j,X_{j+1})$ raises valuations by $\IVaiiDB_j(\emptyset)$ (pointwise, for the kernel with Taylor
variable scaled by $\pi_M\omega_0$; \cref{IV:def:A4raise}); if $\phi$ is fixed by $\omega(K_j,1)$, the lift $L_{j,\phi}$ raises $\vi$ by $\IVaiiDB_j(\emptyset)$.
\item (Jet matrix with charges.) Let $S\subset\Phi$ and charges $\mathrm{ch}(\tau,h,r)\in\{0,1\}$ ($r$ a row index of $X_{j+1}$) satisfy: for $e\in\IVIo$, if $\tau\in S$, or
$h=1$ and $-p^e\cdot\tau\in S$, then $\mathrm{ch}(\tau,1,r)=1$ or $\mathrm{ch}(-p^e\cdot\tau,h,r)=1$. Then every entry $(i',i)$ of the jet matrix of $\phi$ has valuation
$\ge\IVaiiDB_j(S)-\sum_{\text{boxes }(\tau,h,r)\text{ of }i'}\mathrm{ch}(\tau,h,r)$.
\item (Bookkeeping.) If moreover $p<x_1$, then for every $S\subset\Phi$, $\IVaiiDB_j(S)\ge\gain_p/m-\coll_p(S)+v(\pi_p)\#(\Phi_a\cap S)\,a/x_1-f\,a\log^2b/(mp)$. In particular
$\phi$ as in (a) raises valuations by $\gain_p/m-\coll_p(\emptyset)-fa\log^2b/(mp)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(b) By \cref{IV:prop:A14}(d) with $c=\pi_M$ (integral), $\iota J_{\pi_M\omega_0}(\phi)$ has the normal form at $p$. By \cref{IV:lem:schurminor} an entry of the jet
matrix is bounded by a jet along a product of minors of the shape $c$ (heights $<n_{j+1}$, rows of $X_{j+1}$, $N=n_{j+1}$). Apply \cref{IV:thm:A21} with the marked set $S$
and $w=\mathrm{ch}$; the hypothesis on charges is the one stated (pairs of heights that do not occur are irrelevant). The right side of \cref{IV:thm:A21} is
$\IVaiiDB_j(S)$ by \eqref{IV:eq:DB}, since $B-B^S=a\#(\Phi_a\cap S)$.
(a) is (b) with $S=\emptyset$, $\mathrm{ch}=0$, combined with \cref{IV:lem:gauge}, the jet matrices of all translates $\omega(g,h)\phi$ being covered because they are standard.

(c) is \cref{IV:lem:A22num}.
\end{proof}

\begin{remark}[rows versus columns]\label{IV:rem:A22rows}
One may also describe the bookkeeping by row lengths: first row $a$ at $\Phi_a$, $k-1$ rows $\kappa(\tau)$, slack rows. The proof above works with
columns only: the height-one columns are the first row beyond the others, and the low columns enter through $\mathrm{lc}_j\le\kappa+x^{60}$ and
$k\kappa\le\mathrm{lb}_j\le k\kappa+x^{60}$. The row description (with slack $(\Delta/2)^2$, not $\Delta^2$) is given in the formal proof and is used only
for archimedean sizes (\cref{IV:sec:A5}). At a neighbour (\cref{IV:prop:A43}) one uses (b) with $S=\Phi_\Lambda$ and the charges of \cref{IV:sec:A4}; there
$\coll_p(\Phi_\Lambda)=0$ and the surplus $v\#(\Phi_a\cap S)a/x_1$ pays for the cost $\fr_p\sum_{\sigma\in S}\mathrm{lc}_j(\sigma)$ of the charges.
\end{remark}
\section{A3. The two chains and the seesaw identity}\label{IV:sec:A3}

\providecommand{\IVaiiiY}{\mathcal{Y}}
\providecommand{\IVaiiiR}{R}
\providecommand{\IVaiiiW}{\mathcal{W}}
\providecommand{\IVaiiiCT}{\mathrm{C}}
\providecommand{\IVaiiiev}{\mathrm{ev}}
\providecommand{\IVaiiicov}{\mathrm{mult}}
\providecommand{\IVaiiigr}{\mathrm{gr}}
\providecommand{\IVaiiiAf}{\mathbb{A}_f}

\subsection{What is proved, and how}\label{IV:subsec:A3what}
This section proves the seesaw identity, \cref{IV:thm:A3}: for every linear form $t$ on $W_\lambda(X_0)$ and every archimedean
point $g$ of $\U(Y_0)$ there is one constant $c=c(g,t)\in\C^\times$ such that every twist $\vartheta$ has a chain datum
$\Psi_\vartheta$ (\cref{IV:def:chaindatum}) with
\begin{equation}\label{IV:eq:A3main}
\Theta_\vartheta\bigl(\Pc_{g,t}\varphi\bigr)=c\cdot\Bl_\vartheta^{\Psi_\vartheta}\varphi\qquad(\varphi\in S).
\end{equation}
\emph{Why it is needed.} The map of Theorems~B and~C is the lower chain $\Theta_\vartheta$ along the \emph{indefinite} spaces
$Y_0,\dots,Y_m$; its values cannot be computed. The identity rewrites them through the composite lift $\Bl^\Psi_\vartheta$ along the
\emph{definite} spaces $X_0,\dots,X_m$, whose values are finite sums of products of jets of CM theta functions. All the
arithmetic of Theorem~A (divisibility, \cref{IV:thm:A42}; size, A5.3) is proved for $\Bl^\Psi_\vartheta$ and transported to
$\Theta_\vartheta$ by \eqref{IV:eq:A3main}. In the reading through three mechanisms, A3 is the \emph{transport} of
divisibility and of amplification from the definite to the indefinite chain; it creates neither. The properties (CD1)--(CD3) of the
datum say that the transport creates no new denominators away from the conductor of $\vartheta$ and no large coefficients; (CD4)
makes the composite lift well defined on forms of level $K_0$. Because $c$ does not depend on $\vartheta$, one normalisation
$\css^{-1}$ in \eqref{IV:eq:Ps} serves all twists (Part~II, Definition~\xlab{def:twisted}: the integral structure quantifies over all twists allowed at $\ell$).

\emph{What it uses.} From Part~III: the Weil representation of $\U(V)\times\U(V')$ on $\cS(\Hom(V,V')(\Ah))$, its Heisenberg
operators and the integral vacuum; theta kernels and theta lifts, definite and indefinite, and their convergence for rapidly
decreasing forms; the spaces $Y_j$ with their lattices $\mathfrak M_j$ and their presentations as a definite part plus a string;
the lifts of the lower chain with their data and levels; the Bessel subgroup $R_0$, the character $\psi_U$, the function
$\cW_\varphi$ and the map $\Pc_{g,t}$ (Part~III, \S\S\xlab{p3:sec:theta}, \xlab{p3:sec:bessel}). The precise list is \cref{IV:lem:A3partIII}. From this Part: only
the definitions of \cref{IV:subsec:objects}. Nothing from Parts~V--VII.

\emph{Main idea.} Pair $\Theta_\vartheta\Pc\varphi$ with a form $z$ on $Y_m$ and move the lifts to $z$ one at a time (the transpose of a
lift is a descent). The first pairing is a Bessel period of $\varphi$, by the definition of $\Pc$. Each further step is a
\emph{Rallis-type unfolding}: the theta kernel of a lift $Y_j\to Y_{j+1}$, integrated against a function on the Bessel group of
$Y_j$ that transforms by $\psi_U$, keeps only one orbit of rational maps, that of the shift $T_j$ between the strings; what is left
is a function $\cW_{j+1}$ on $\U(Y_{j+1})$ that transforms by the character of the next, smaller, Bessel group
(\cref{IV:prop:A3unfold}). After two steps the function, restricted to the definite part, is a coefficient of the
composite of two \emph{definite} lifts $X_{2i}\to X_{2i+1}\to X_{2i+2}$ whose finite datum is a finite evaluation of the two
indefinite data (\cref{IV:prop:A3double}). The outer integral over $R_{j+1}(F)\backslash\U(Y_{j+1})(\Ah)$ is a real integral times a
weighted sum over finitely many cosets $\Omega_{j+1}$, with weights the inverses of multiplicities dividing powers of
$q(\vartheta)$ (\cref{IV:prop:A3coset}); that finitely many cosets suffice is a support lemma for ramified forms, proved with
lattice sandwiches (\cref{IV:prop:A3support}). At the top, the space $Y_m$ is definite, and the integral of a matrix coefficient
of a form on $X_m$ against $z$ is a constant times $\langle z,\res\psi\rangle$ by multiplicity one of branching
(\cref{IV:lem:A3top}). The resulting tensor of finite data is an admissible combination of glued translates of the vacuum
(\cref{IV:prop:A3admissible}); normalising its denominator gives the chain datum.

\emph{What the identity does not say.} The internal constant $c_0$ (\cref{IV:prop:A3c0}) may vanish; then $\Psi_\vartheta=0$ and
\eqref{IV:eq:A3main} reads $0=0$. Non-vanishing is the business of Theorem~C.

\emph{Relation to the formalisation and to the literature.} The proof follows the formalisation. The identity \eqref{IV:eq:A3main} is a seesaw identity in the sense of Kudla
\cite{Kudla1984} (see also \cite[Introduction, p.~iv]{Rallis1987}) (the seesaw used is the definite one of \cref{IV:lem:A3fock}(b), at each double step); the adjunction of a single lift, \cref{IV:lem:A3partIII}(a), is only Fubini's theorem. The iterated unfolding with integrality and
the finite evaluation at the level prime $N$ have no published counterpart that we know of; they are proved here. (The transfer
of a period under one theta lift is known: globally, Wang \cite[Thm.~4.5, p.~145]{Wang2025} expresses a nilpotent-orbit period of a global theta lift through the
corresponding period on the source, for every orbit in the image of the moment map; its special case for hook-type partitions (Bessel or Fourier--Jacobi
periods, \cite[\S5.2, p.~148]{Wang2025}) expresses the period of hook type of a global theta lift $\Theta(\pi)$ of a cuspidal $\pi$ through the corresponding period on $\pi$, for symplectic--orthogonal
pairs, with unitary pairs said to need only technical changes \cite[p.~125, footnote~2]{Wang2025}; the local analogue for generalized Whittaker models
is Gomez--Zhu \cite[Thm.~1.1, pp.~800--801]{GomezZhu2014}. What is changed here: the forms are rapidly decreasing forms of the types of Part~III
rather than cusp forms in a cuspidal representation, the pairs are unitary, the step is iterated $m$ times along a chain whose complements are
definite, and the finite data, levels and denominators are controlled at each step; this is \cref{IV:prop:A3unfold} and the rest of this section.
We do not use these results.)

\emph{Where it is used.} In \cref{IV:sec:A6} (assembly), with (CD1)--(CD4) used through \cref{IV:sec:A4} (divisibility, via the
expansion \cref{IV:lem:A40}) and A5.3 (size).

\subsection{Graded spaces, Bessel groups and string maps}\label{IV:subsec:A3graded}
Throughout, $F=E^+$, $\Ah$ is its adele ring (for groups) and $\Ah_E$, $\IVaiiiAf$ the adeles and finite adeles of $E$ (for vectors);
$\psi$ is the standard additive character, $\jmath$, $\alpha$, $\upsilon$ are the Weil data of Part~III (Definition~\xlab{p3:def:weildata}, Lemma~\xlab{p3:lem:weildataexist}):
$\jmath\in E$ purely imaginary, $\alpha\in\IVaiiiAf^\times$ the Weil idele making $\hat\cO$ self-dual, $\upsilon$ the splitting
character. For a space $V=(J,x)$ of rank $n$ (Part~III, Definition~\xlab{p3:def:space}) we write $G_V=\U(V)$, $G_f$ for its finite adelic points (identified
with $\U(1_n)(\IVaiiiAf)$), $K_0=G_f\cap\GL_n(\hat\cO)$ for the stabiliser of the lattice $L=x_f\hat\cO^n$, and, for $h\in G_f$,
$\Lambda(h)=hL$ (in rational coordinates) for the \emph{lattice of the point} $h$. Matrices of group elements are always read in
rational coordinates ($g\mapsto xgx^{-1}$).

\begin{definition}[graded spaces]\label{IV:def:A3grading}
A \emph{grading} $\IVaiiiY$ of a Hermitian space $V$ over $E$ is a basis of $V$ indexed by $X\sqcup\{0,\dots,s-1\}$, with $X$ finite
and $s\ge0$, such that the Gram matrix is the identity on $X$, $X$ is orthogonal to the \emph{string} $e_0,\dots,e_{s-1}$, and
$\langle e_a,e_b\rangle=1$ if $a+b=s-1$, $a\ne b$, $\langle e_a,e_a\rangle=-N$ if $2a=s-1$ (the \emph{middle vector}, present iff $s$ is
odd), and $\langle e_a,e_b\rangle=0$ otherwise; it also carries a constant $c=\bar c\in E^\times$. The \emph{grade} is
$\IVaiiigr(x)=0$ on $X$ and $\IVaiiigr(e_b)=s-1-2b$ on the string. A matrix $A$ between graded spaces \emph{has degree $\ge d$} if
its entry $(p,q)$ vanishes whenever $\IVaiiigr(p)<\IVaiiigr(q)+d$. We attach to $\IVaiiiY$:
\begin{enumerate}[label=(\roman*)]
\item the unipotent group $U_\IVaiiiY$ of $g\in G_V(\Ah)$ with $g-1$ of degree $\ge1$, and its subgroup $U^{\ge2}_\IVaiiiY$ ($g-1$ of degree
$\ge2$); if $s$ is odd all grades are even and $U^{\ge2}_\IVaiiiY=U_\IVaiiiY$;
\item the embedding $\iota_\IVaiiiY\colon\U(X)\to G_V$ (acting on $X$, fixing the string), $X$ with the standard definite form;
\item the \emph{Bessel group} $R_\IVaiiiY=U_\IVaiiiY\rtimes\iota_\IVaiiiY\U(X)$: the $g$ whose matrix agrees with the identity at every entry
$(p,q)$ with $\IVaiiigr(p)\le\IVaiiigr(q)$ and $p$ or $q$ on the string; the $X$-block of the matrix is a continuous homomorphism
$R_\IVaiiiY\to\U(X)$ with kernel $U_\IVaiiiY$, retracting $\iota_\IVaiiiY$ and mapping rational points to rational points; $R_{\IVaiiiY,f}$ denotes its finite part;
\item the shift $\mathfrak e_\IVaiiiY$, killing $X$ and $e_{s-1}$ and sending $e_b$ to $\epsilon_b e_{b+1}$ with $\epsilon_b=-Nc$, $-Nc^2$
or $c$ according as $\IVaiiigr(e_b)=0$, $1$ or otherwise; it lowers grades by $2$;
\item the character $\psi_U(u)=\psi(\tfrac12\jmath\Tr(\mathfrak e_\IVaiiiY u))$ of $U^{\ge2}_\IVaiiiY(\Ah)$; it is trivial on rational
points and invariant under conjugation by $\iota_\IVaiiiY\U(X)(\Ah)$;
\item a function $W$ on $R_\IVaiiiY(\Ah)$ is \emph{$\psi_U$-equivariant} if it is continuous, left $R_\IVaiiiY(F)$-invariant, and
$W(ur)=\psi_U(u)W(r)$ for $u\in U^{\ge2}_\IVaiiiY(\Ah)$.
\end{enumerate}
For a lattice $\Lambda'=\Lambda(h)$ we write $\Lambda'^-=\Lambda'\cap X^\perp$ and $\Lambda'^+$ for the projection of $\Lambda'$ to
$X^\perp$ (the span of the string); $\Lambda'$ is \emph{graded} if it contains the grade components of each of its vectors.
\end{definition}

\begin{remark}[the column condition]\label{IV:rem:A3column}
For $g\in G_V$ (unitary), membership in $R_\IVaiiiY$ is equivalent to the \emph{column condition}: $(g-1)_{pq}=0$ whenever $q$ is a string vector of grade
$\ge0$ and $\IVaiiigr(p)\le\IVaiiigr(q)$ (this is the definition in the formal proof). One direction is trivial. Conversely, let $F_{\ge h}$ ($F_{>h}$) be the span of the
basis vectors of grade $\ge h$ ($>h$), $X$ included when $h\le0$ ($h<0$), and $\mathrm{gr}_h=F_{\ge h}/F_{>h}$. Since string vectors of grades $h,h'$ pair non-trivially only if
$h+h'=0$ and $X$ is orthogonal to the string, $F_{>h}^\perp=F_{\ge-h}$ for every $h$. (1) The column condition gives $gF_{\ge h}=F_{\ge h}$ and $g=1$ on $\mathrm{gr}_h$ for $h>0$, and $gz\in z+F_{>0}$ for the middle vector $z$. (2) As $g$ is unitary, $gF_{\ge-h}=gF_{>h}^\perp=F_{\ge-h}$ for $h\ge0$. (3) For $h>0$ and $u\in F_{\ge-h}$, $v\in F_{\ge h}$: $\langle gu,v\rangle=\langle gu,gv\rangle=\langle u,v\rangle$, because $gv-v\in F_{>h}$ is orthogonal to $gu\in F_{\ge-h}$; so $gu-u\in F_{\ge h}^\perp=F_{>-h}$, i.e.\ $g=1$ on $\mathrm{gr}_{-h}$, which gives the entries $(p,q)$ with $q$ on the string of negative grade. (4) For $x\in X$, (2) with $h=0$ gives $gx=x'+cz+w$ with $x'\in X$ and $w\in F_{>0}$ ($c=0$ if there is no middle vector); then $0=\langle x,z\rangle=\langle gx,gz\rangle=c\langle z,z\rangle=-cN$, all other pairings vanishing by the grade rule, so $c=0$ and the entries $(p,x)$ with $p$ on the string and $\IVaiiigr(p)\le0$ vanish. These are all the entries of (iii).
\end{remark}

\begin{definition}[string maps]\label{IV:def:A3string}
Let $\IVaiiiY$ grade $V$ with a string of length $s\ge1$ and $\IVaiiiY'$ grade $V'$ with a string of length $s-1$, with the same $N$ and
the same constant $c$. The \emph{string map} $T=T_{\IVaiiiY,\IVaiiiY'}\colon V\to V'$ kills $X$ and $e_{s-1}$ and sends $e_b$ ($b<s-1$) to
$t_be'_b$, where for $s$ odd $t_b=1,-Nc,c$ according as $\IVaiiigr(e_b)>0,=0,<0$, and for $s$ even $t_b=c,1$ according as
$\IVaiiigr(e_b)>0,<0$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace string maps]\label{IV:lem:A3string}
In the situation of \cref{IV:def:A3string}: (a) $T$ is homogeneous of degree $-1$ ($\IVaiiigr'(e'_b)=\IVaiiigr(e_b)-1$); (b) $T^\dagger
T=\mathfrak e_\IVaiiiY$ and $TT^\dagger=\mathfrak e_{\IVaiiiY'}$, $T^\dagger$ the adjoint for the two forms; (c) for $r\in R_\IVaiiiY(\Ah)$ and
$r'\in R_{\IVaiiiY'}(\Ah)$ the map $r'Tr-T$ has degree $\ge0$; (d) $T$ is fixed by $\iota_{\IVaiiiY'}(a')\,T\,\iota_\IVaiiiY(a)^{-1}$ for $a\in\U(X)$,
$a'\in\U(X')$.
\end{lemma}
\begin{proof}
(a) and (d) are read off the definition. (b) is a computation on basis vectors: $T^\dagger e'_b$ is a multiple of $e_{b+1}$ (the
dual index of $e'_b$ is $e'_{s-2-b}$, that of $e_{b+1}$ is $e_{s-2-b}$), and the product of the two factors is $\epsilon_b$; the
three cases of $\epsilon_b$ come from the three ways the pair $(e_b,e_{b+1})$ meets the middle vector . (c) $r-1$ and $r'-1$ do not lower grades and vanish on the entries listed in
\cref{IV:def:A3grading}(iii); expanding $r'Tr-T=(r'-1)Tr+T(r-1)$ and using (a), every entry of degree $-1$ of the right side is a
product of an entry of degree $0$ of $r'-1$ or $r-1$ at a position where it vanishes.
\end{proof}

\subsection{The lower chain and what Part~III supplies}\label{IV:subsec:A3lower}
Recall from Part~III (objects, \S\S1,4,5) the spaces $Y_j$ of rank $r+jt$ ($0\le j\le m$) and $\varrho=m/2-1$, so $m=2\varrho+2$.
For $j\le m-1$ the basis of $Y_j$ is a grading $\IVaiiiY_j$ with definite part $X_j=I_{n_j}$ and string of length $s_j=m-1-j$, all with
the same $N$ and the same constant $c=-(\jmath M\delta_E)^{-1}$; thus $Y_0=X_0\oplus
H^\varrho\oplus\langle-N\rangle$, $Y_{m-1}=X_{m-1}$, and $Y_m$ is standard of rank $n_m-1$, graded with empty string by the
first $n_m-1$ basis vectors of $X_m$. We write $R_j$, $U_j$,
$\iota_j$, $\psi_{U_j}$ for the objects of $\IVaiiiY_j$ and $T_j=T_{\IVaiiiY_j,\IVaiiiY_{j+1}}$ ($j\le m-2$). The lattice of $Y_j$ is the
unimodular lattice $\mathfrak M_j$ of Part~III; for $s_j$ odd it \emph{glues} the last vector $y$ of $X_j$ to the middle vector $z$:
its basis is $X'_j$, $y'=\bar\pi^{-1}y+u_jN^{-1}z$ and $u_je_b$, with $\pi$ the principal idele of $\pi_N$ and
$u_j=(\mathfrak a/\bar{\mathfrak a})^{\lceil(m-j)/2\rceil}$, $\mathfrak a=\alpha/\bar\beta$ (Part~III, Definition~\xlab{p3:def:lattice}; we write $e_b$ for the string vectors called $\eta_b$ there). For $s_j$ even it is diagonal: $X_j$, $u_j\mathfrak a^{-1}e_b$ ($2b<s_j$), $u_j\bar{\mathfrak a}e_b$ ($2b\ge s_j$).

\emph{Levels.} For a tame character $\vartheta$ with modulus $Q$ the \emph{level places} are the chosen places and the places of $Q$;
$K_{Y_j}(\vartheta)\subset K_0$ is the group of integral points reducing to $1$ at every level place, and $K(\pi_M)\supset
K_{Y_j}(\vartheta)$ the principal level (reduction $1$ at the chosen places). We write $[K_0:K]$ for the index of an open subgroup
$K\subset K_0$, and $q=q(\vartheta)=\prod_{w\in Q}\#\mathbb F_w$.

\emph{Lifts.} For $j<m$ let $\nu_{j+1}=\mu^0_{j+1}\vartheta^{j+1}$, let $\omega_{\vartheta,j}$ be the Weil representation of
$G_{Y_j}(\Ah)\times G_{Y_{j+1}}(\Ah)$ on $\cS(\Hom(Y_j,Y_{j+1})(\Ah_E))$ with the characters of Part~III, Definition~\xlab{p3:def:weilrep}(c): $\nu_{j+1}\upsilon^{\lfloor\operatorname{rank}Y_{j+1}/2\rfloor}$ on the determinant of $\U(Y_j)$ and $\nu_{j+1}\upsilon^{\lfloor\operatorname{rank}Y_j/2\rfloor}$ on that of $\U(Y_{j+1})$ (each side carries the partner's rank), and $\Phi_{\vartheta,j}=\Phi_{\infty,j}\otimes\Upsilon_{\vartheta,j}$ the datum of Part~III (Definition~\xlab{p3:def:lift}): the joint harmonic at
infinity and, at the finite places, the indicator of ``$\equiv$ the inclusion $Y_j\subset Y_{j+1}$'' modulo the level places, the
vacuum elsewhere. The lift and its transpose are
\begin{align}
\Theta_{\vartheta,j+1}F(h)&=[K_0:K_{Y_j}(\vartheta)]\int_{[G_{Y_j}]}F(g)\,\theta\bigl(\omega_{\vartheta,j}(g,h)\Phi_{\vartheta,j}\bigr)\,dg,
\label{IV:eq:A3lift}\\
\Theta^*_{\vartheta,j+1}z(g)&=[K_0:K_{Y_j}(\vartheta)]\int_{[G_{Y_{j+1}}]}\theta\bigl(\omega_{\vartheta,j}(g,h)\Phi_{\vartheta,j}\bigr)\,z(h)\,dh,
\label{IV:eq:A3descent}
\end{align}
and $\Theta_\vartheta=\Theta_{\vartheta,m}\circ\dots\circ\Theta_{\vartheta,1}$ (read as algebraic forms on $Y_m$), $\Theta_{\vartheta}^{(j)}$ the
composite of the first $j$ lifts. Here $\theta$ is the theta functional, $[G]=G(F)\backslash G(\Ah)$ with the measures of Part~III (Definition~\xlab{p3:def:measures}).

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace inputs from Part~III]\label{IV:lem:A3partIII}
We use the following facts, all for $j<m$ and every tame character $\vartheta$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Adjunction.} For $f$ a form on $Y_j$ of the type of the lower chain and $z$ a form of the conjugate type on $Y_{j+1}$,
the integrals below converge absolutely and
$\int_{[G_{Y_{j+1}}]}z\cdot\Theta_{\vartheta,j+1}f=\int_{[G_{Y_j}]}\Theta^*_{\vartheta,j+1}z\cdot f$; and $\Theta^*_{\vartheta,j+1}z$ is a form of
the conjugate type on $Y_j$. (Part~III, Lemma~\xlab{p3:lem:adjoint}, with the convergence of Proposition~\xlab{p3:prop:Theta1}; given the convergence, this is Fubini's theorem.
the formal proof.)
\item \emph{Rapid decrease.} Forms of the conjugate type on $Y_{j+1}$ are rapidly decreasing (Part~III, Proposition~\xlab{p3:prop:typeiscusp}).
\item \emph{Level.} $K_{Y_j}(\vartheta)$ and $K_{Y_{j+1}}(\vartheta)$ fix the finite datum $\Upsilon_{\vartheta,j}$ under $\omega_{\vartheta,j}$, so
$\Theta^*_{\vartheta,j+1}z$ is right $K_{Y_j}(\vartheta)$-invariant (Part~III, Lemma~\xlab{p3:lem:weilformulas}(W3) and Corollary~\xlab{p3:cor:datumscalar}).
\item \emph{Weil representation} (Part~III, \S\xlab{p3:subsec:weilrep}: model, Fock vectors, Heisenberg operators). For a space $W=\Hom(V,V')$, viewed as a
symplectic $F$-space with the form $\langle w,w'\rangle=\Tr_{E/F}\Tr(\jmath\,w'^\dagger w)$, the Heisenberg operators satisfy
$\rho(w)\rho(w')=\beta(w,w')\rho(w+w')$ with $\beta(w,w')\beta(w',w)^{-1}=\psi(\langle w,w'\rangle)$; $\omega(g,h)\rho(w)\omega(g,h)^{-1}=\rho(hwg^{-1})$;
the theta functional $\theta$ is invariant under $\rho(w)$, $w$ rational, and under $\omega(\gamma,\delta)$, $\gamma,\delta$ rational, and it is a
bounded linear form on $\cS(W)$ for the norm of the model (Part~III, Definition~\xlab{p3:gf:def:thetaV}); the Hilbert completion of $\cS(W)$ is an
irreducible representation of the Heisenberg group, and for any polarisation $W=X\oplus Y$ over $F$ it is unitarily isomorphic, as such, to the
Schr\"odinger representation on $L^2$ of one half of the polarisation, the isomorphism being unique up to a scalar (Part~III, Theorem~\xlab{p3:gf:thm:svn} and
Lemma~\xlab{p3:gf:lem:compare}; Stone--von Neumann; at a non-archimedean place: up to isomorphism there is exactly one
smooth irreducible representation of the Heisenberg group with given non-trivial central character, \cite[Ch.~2, I.2, Th\'eor\`eme, p.~28]{MoeglinVignerasWaldspurger1987};
for the adelic group Weil proves irreducibility, \cite[n$^\circ$~10, Th\'eor\`eme~1, p.~157]{Weil1964}, but does not print the uniqueness); under this
isomorphism every Schwartz--Bruhat function lies in $\cS(W)$ (Part~III, Lemma~\xlab{p3:gf:lem:schrglobal}(c)), but $\cS(W)$ is not identified with the
Schwartz--Bruhat space (at the real places it is the space $X_\infty$ below, defined by an integrability condition), and no Schr\"odinger or mixed model at the real places is used in this Part (at split finite places Part~III's
Schr\"odinger model, Lemma~\xlab{p3:gf:lem:schrA}, proved on the model, is used): the zero terms of \cref{IV:lem:A3isotropic} are constructed on $\cS(W)$ itself; the archimedean factor is the Banach space $X_\infty$ of Part~III, \S\xlab{p3:subsec:theta-conv}, with the norm $\|\cdot\|_1$ (an
\emph{archimedean Fock vector} is an element of $X_\infty$); the polynomial Fock vectors at the real places (polynomials times the Gaussian) are smooth
vectors (Part~III, Lemma~\xlab{p3:gf:fockinputs}(F1), at each real place) and are dense in $X_\infty$ for $\|\cdot\|_1$, and
$|\theta(\omega(g,h)(u\otimes\phi_f))|\le c\|u\|_1$ for $u\in X_\infty$, uniformly for $(g,h)$ in a compact set (\cref{IV:gf:fockdense}); for the
definite pairs of \cref{IV:lem:A3fock} the action of the compact groups $\U(X)_\infty\times\U(X')_\infty$ on them is algebraic (\cref{IV:gf:fockdual}, step~4).
\item[(d$'$)] \emph{Uniqueness of the theta functional.} Every linear functional on $\cS(W)$ that is bounded for the norm of the model and invariant
under $\rho(w)$ for all rational $w\in W(F)$ is a multiple of $\theta$: in the frame coordinates of Part~III the rational $w$ are the rational vectors $\Lambda_W$,
such a functional is rationally invariant in the sense of Part~III, and Part~III, Proposition~\xlab{p3:gf:prop:theta}(b), applies. (The formal proof uses the functional
$\theta$ of Part~III with its stated invariance.)
\item \emph{Definite lifts} (Part~III, Lemma~\xlab{p3:lem:definitelift}, proved there from the cited base items of Part~III, Lemma~\xlab{p3:gf:lem:base}, and Lemma~\xlab{p3:gf:fockinputs}). For standard definite $X=I_n$, $X'=I_{n'}$, $n<n'$, weights as in
\cref{IV:def:chain}, the joint harmonic $P$ and a finite datum $\phi_f$, the theta lift with datum $P\otimes\phi_f$ is $\beta/[K_0:K]$ times
the class-sum lift with the jet kernel, for every open $K$ fixing $\phi_f$; $\beta$ does not depend on the characters or on $\phi_f$ (Part~III fixes $P=\bigotimes_\tau P^\circ_\tau$, the product of
leading principal minors, and then $\beta=1/\dim W_\lambda$; only $\beta\ne0$ and its independence are used here). Equivalently
(the class sum over $K$ is $[K_0:K]$ times the integral), it is a fixed non-zero multiple, depending only on the pair of spaces, of the lift $L_{j,\phi_f}$ of \eqref{IV:eq:liftdef}, which is defined for every finite datum.
\end{enumerate}
\end{lemma}
The results used are Part~III, Proposition~\xlab{p3:prop:Theta1} and Proposition~\xlab{p3:prop:typeiscusp}; the spaces $Y_j$ and the Bessel subgroup are Part~III,
Definitions~\xlab{p3:def:Yj} and \xlab{p3:def:bessel}. Two further facts are proved here: the zero terms along isotropic subspaces and their vanishing
(\cref{IV:lem:A3isotropic}) and the definite (double) lift with an arbitrary archimedean Fock vector (\cref{IV:lem:A3fock}); the branching
at the top of the chain is \cref{IV:lem:A3branch}.

\begin{lemma}[\NumberTag{LIN}\enspace zero terms along isotropic subspaces]\label{IV:lem:A3isotropic}
Let $W=\Hom(V,V')$ with a Witt splitting $W=P\oplus W_0\oplus P^\vee$ over $E$ ($P,P^\vee$ isotropic and in duality, $W_0$ their orthogonal
complement), and let $\mathrm{St}_P$ be the stabiliser of $P$ in $G_V\times G_{V'}$; for $g\in\mathrm{St}_P$ write $a_g$ for its action on $P$ and
$g_0$ for its action on $W_0=P^\perp/P$. In (a), (c), (d) $W_0$ carries a frame, i.e.\ it is a space in the sense of Part~III, Definition~\xlab{p3:def:space}
(this holds in every application in this Part), so that its model $\cS(W_0)$, its Heisenberg operators $\rho_0$ and its theta functional $\theta_{W_0}$ are defined;
(b) needs no such frame. $dp$ is the Haar probability measure of the compact group $[P]=P(E)\backslash P(\Ah_E)$.
\begin{enumerate}[label=(\alph*)]
\item There is a unique linear map $Z_P\colon\cS(W)\to\cS(W_0)$ with $\theta_{W_0}\bigl(\rho_0(v)Z_Pf\bigr)=\int_{[P]}\theta\bigl(\rho(v+p)f\bigr)\,dp$ for all
$v\in W_0(\Ah_E)$ (the \emph{zero term}); it is bounded for the norms of the models, and $Z_P(\rho(p)f)=Z_Pf$ for $p\in P(\Ah_E)$. (Its archimedean and finite factors:
\cref{IV:gf:zeroterm:fact}.)
\item (Fourier expansion) $\theta(f)=\sum_{\xi\in P^\vee(E)}\int_{[P]}\theta\bigl(\rho(p)\rho(\xi)f\bigr)\,dp$, absolutely convergent, and
$\sum_\xi\bigl|\int_{[P]}\theta(\rho(p)\rho(\xi)f)dp\bigr|\le M\|f\|$, where $\|\cdot\|$ is the norm of the model of $W$ (Part~III,
Definition~\xlab{p3:gf:def:model}: the $L^1$-norm of the coefficient function).
\item (equivariance) For $g\in\mathrm{St}_P(\Ah)$ whose determinant $u=\det a_g$ on $P$ has norm one ($u\bar u=1$),
$Z_P(\omega(g)f)=\chi(\det a_g)\,\omega_0(g_0)Z_Pf$, with $\chi$ the scalar of Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T2) ($\upsilon(u)^{-1}$ for the
representation without the characters $a,b$); in particular $Z_P(\omega(n)f)=Z_Pf$ for $n\in N_P$. The scalar is trivial when $\det a_g$ is a unit at the
finite places and $1$ at the real places. (General Levi elements, with $\det a_g$ arbitrary and the modulus factor $|\det a_g|^{1/2}$, are covered by Part~III's Levi law,
Lemma~\xlab{p3:gf:lem:levilaw} (proved there; (T2) is its norm-one case); that form is not used in this Part.)
\item (vanishing) Let $L$ be a lattice of $W(\IVaiiiAf)$, $f\in\cS(W)$ with $\rho(l)f=f$ for all $l\in L\cap P$, and $y\in W(\IVaiiiAf)$. If $Z_P(\rho(y)f)\ne0$, or if
$\int_{[P]}\theta(\rho(p)\rho(y)f)\,dp\ne0$ (this form needs no frame of $W_0$), then
$\psi(\langle y,l\rangle)=1$ for all $l\in L\cap P$, i.e.\ $y\in(L\cap P)^{\#}+P^\perp$, where $(L\cap P)^\#\subset P^\vee$ is the dual lattice.
\end{enumerate}
\end{lemma}
\begin{proof}
\providecommand{\Sm}{\mathcal S}\providecommand{\vac}{e}\providecommand{\Mean}{\operatorname{M}}\providecommand{\Ohat}{\widehat{\mathcal O}}
\emph{Coordinates.} We work in the frame coordinates of Part~III (\S\xlab{p3:gf:subsubsec:realisation}): $W$ is the space $(J,x)$ of rank $N=nn'$, its model is
$\cS(W)=\cS(\mathcal W_W,\beta,\vac)$ (Part~III, Definition~\xlab{p3:gf:def:model}) with the norm $\|\cdot\|$ (the $L^1$-norm of the coefficient function), $\varrho$ are its
Heisenberg operators, and the operator $\rho(w)$ of \cref{IV:lem:A3partIII}(d) is $\varrho$ at the frame coordinate of $w$ (\S\ref{IV:subsec:notation} and the conventions below). Let $p=\dim_EP$, $N_0=\dim_EW_0$. Choose $k\in M_{N\times p}(E)$ whose columns are an $E$-basis of $P$, $\ell\in M_{N\times p}(E)$ whose columns are the
dual basis of $P^\vee$ ($P$ and $P^\vee$ are in duality, so $\ell^{\mathsf H}Jk=1_p$), and, for the given frame $W_0=(J_0,x_0)$ (needed in (a), (c), (d)), let
$i\in M_{N\times N_0}(E)$ be the matrix of the inclusion $W_0\subset W$ in the basis of $W_0$ underlying $J_0$. As $P$, $P^\vee$ are isotropic and $W_0$ is the orthogonal
complement of $P\oplus P^\vee$, the six Gram relations $k^{\mathsf H}Jk=0$, $\ell^{\mathsf H}J\ell=0$, $\ell^{\mathsf H}Jk=1_p$, $i^{\mathsf H}Ji=J_0$, $i^{\mathsf H}Jk=0$,
$i^{\mathsf H}J\ell=0$ hold: $(k,\ell,i)$ is a Witt splitting over $E$ in the sense of Part~III, Lemma~\xlab{p3:gf:lem:levilaw}. Put $k_\Ah=x^{-1}k$, $\ell_\Ah=x^{-1}\ell$
and $\iota=x^{-1}ix_0$. In frame coordinates $P(\Ah_E)=k_\Ah\Ah_E^p$, $P(E)=k_\Ah E^p$, $P^\vee(E)=\ell_\Ah E^p$, and a vector $v\in W_0(\Ah_E)$ whose coordinate in the
frame of $W_0$ is $y$ has the coordinate $\iota y$ in the frame of $W$; so $\rho(v+k b)=\varrho(\iota y+k_\Ah b)$ and $\rho_0(v)=\varrho_0(y)$. The map $b\mapsto k_\Ah b$
is an isomorphism of topological groups $\Ah_E^p\to P(\Ah_E)$ carrying $E^p$ onto $P(E)$, hence induces an isomorphism $\Ah_E^p/E^p\to[P]$ which carries the Haar
probability measure $db$ to $dp$.

(a) By Part~III, Lemma~\xlab{p3:gf:lem:levilaw} with the existence and uniqueness proved in its proof (the proof, Step~3, recorded in
Part~III, Remark~\xlab{p3:gf:rem:covariant}), there is exactly one linear map $Z_P\colon\cS(W)\to\cS(W_0)$ with
$\theta_{W_0}(\varrho_0(y)Z_Pf)=\int_{\Ah_E^p/E^p}\theta(\varrho(\iota y+k_\Ah b)f)\,db$ for all $y\in\Ah_E^{N_0}$; it is bounded, and it lies in the space $\mathcal T$ of
that Remark: $Z_P\circ\varrho(k_\Ah b)=Z_P$ and $Z_P\circ\varrho(\iota y)=\varrho_0(y)\circ Z_P$ for all $b\in\Ah_E^p$, $y\in\Ah_E^{N_0}$. In the notation of the lemma this is (a),
with the measure $dp$ fixed above. That lemma is proved in Part~III from the model, its Weil operators and the theta functional (Part~III, the paragraph
``Dependence'' after Remark~\xlab{p3:gf:rem:covariant}); it uses neither Stone--von Neumann nor any Schr\"odinger or mixed model, and no open box of Part~III.

(b) For $f\in\cS(W)$ put $F(b)=\theta(\varrho(k_\Ah b)f)$, $b\in\Ah_E^p$, and $c_\xi(f)=\int_{[P]}\theta(\rho(p)\rho(\xi)f)\,dp$ for $\xi\in P^\vee(E)$. $F$ is continuous
($\theta$ is bounded and $b\mapsto\varrho(k_\Ah b)f$ is continuous, Part~III, Lemma~\xlab{p3:gf:lem:model}(d)) and $E^p$-periodic: for $\eta\in E^p$, $k_\Ah\eta$ is a rational
vector, $\beta(k_\Ah\eta,k_\Ah b)=1$ because $h(k_\Ah b,k_\Ah\eta)=\bar b^{\mathsf T}k^{\mathsf H}Jk\eta=0$, so
$\varrho(k_\Ah\eta)\varrho(k_\Ah b)=\varrho(k_\Ah(b+\eta))$, and $\theta\circ\varrho(k_\Ah\eta)=\theta$. For $p\in P(\Ah_E)$ and rational $\xi$,
$\rho(p)\rho(\xi)=\beta(p,\xi)\beta(\xi,p)^{-1}\rho(\xi)\rho(p)=\beta(p,\xi)^2\rho(\xi)\rho(p)$ ($\beta(\xi,p)^{-1}=\beta(p,\xi)$, Part~III, \S\xlab{p3:gf:subsec:construction}),
and $\theta\circ\rho(\xi)=\theta$; so $\theta(\rho(p)\rho(\xi)f)=\beta(p,\xi)^2\theta(\rho(p)f)$. For $p=k_\Ah b$ and $\xi=\ell_\Ah a$ ($a\in E^p$),
$\beta(k_\Ah b,\ell_\Ah a)=\psi_E(\frac12\jmath\,h(\ell_\Ah a,k_\Ah b))=\psi_E(\frac12\jmath\,a^{\mathsf H}b)$ by the definition of $\beta$ (\S\xlab{p3:gf:subsubsec:realisation}) and the Gram
relation $h(\ell_\Ah a,k_\Ah b)=a^{\mathsf H}\ell^{\mathsf H}Jkb=a^{\mathsf H}b$. Hence
\[
c_{\ell_\Ah a}(f)=\int_{\Ah_E^p/E^p}F(b)\,\chi_a(b)\,db,\qquad \chi_a(b)=\psi_E(\jmath\,a^{\mathsf H}b).
\]
The $\chi_a$, $a\in E^p$, are the characters $\chi_\gamma(u)=\beta_{I_p}(u,\gamma)^2$ of Part~III, Lemma~\xlab{p3:gf:lem:duality}, for the standard space $I_p$ (Gram matrix and frame
$1_p$, so $\mathcal W_{I_p}=\Ah_E^p$, $\Lambda_{I_p}=E^p$ and $h_{I_p}(\gamma,u)=\gamma^{\mathsf H}u$ at every place), with $\gamma=a$; and $\overline{\chi_a}=\chi_{-a}$. So
$c_{\ell_\Ah(-a)}(f)=\Mean(F\,\overline{\chi_a})$, the Fourier coefficient of $F$ at $\chi_a$ for the Haar probability measure. By the bound proved below,
$\sum_{a\in E^p}|\Mean(F\overline{\chi_a})|=\sum_{\xi\in P^\vee(E)}|c_\xi(f)|\le M\|f\|<\infty$, and Part~III, Lemma~\xlab{p3:gf:lem:duality}(c), gives
$F(0)=\sum_a\Mean(F\overline{\chi_a})\chi_a(0)=\sum_{\xi\in P^\vee(E)}c_\xi(f)$. As $F(0)=\theta(f)$, this is the identity of (b); the series converges absolutely. (No frame of
$W_0$ enters.) The bound in the model norm:
\providecommand{\vac}{e}\providecommand{\diag}{\operatorname{diag}}\providecommand{\tr}{\operatorname{tr}}\providecommand{\vol}{\operatorname{vol}}\providecommand{\Mean}{\operatorname{M}}%
\emph{Proof of the bound in (b).} We prove: \emph{there is $M$ with $\sum_{\xi\in P^\vee(E)}|c_\xi(f)|\le M\|f\|$ for all $f$ in the model of $W$, where
$c_\xi(f)=\int_{[P]}\theta(\rho(p)\rho(\xi)f)\,dp$.} This is the bound of (b) (and gives the absolute convergence there); it is all that \cref{IV:lem:A3CT}(a)
and input (N) of \cref{IV:prop:A3unfold} use. The slices $f(\xi)\in\cS(W_0)$ of the mixed model are not needed.

\emph{Conventions.} We work in the frame coordinates of Part~III (Part~III, \S\xlab{p3:gf:subsubsec:realisation}): the model $\cS$ of $W$ is
$\cS(\mathcal W,\beta,\vac)$ with $\mathcal W=M_{n'\times n}(\Ah_E)$, Hermitian form $h$, bicharacter $\beta(u,u')=\psi_E(\frac12\jmath\,h(u',u))$, vacuum $\vac$,
Haar measure $\mu$ and rational vectors $\Lambda=\{x'^{-1}Ax:A\in\Hom(V,V')(E)\}$; $\varrho$ are its Heisenberg operators, $\theta=\theta_W$ its theta
functional, and $\|\cdot\|$ the $L^1$-norm (Part~III, Definition~\xlab{p3:gf:def:model}). The rational translations of \cref{IV:lem:A3partIII}(d) are
$\rho(S)=\varrho(\iota S)$ with $\iota(S)=x'^{-1}Sx$ (\S\ref{IV:subsec:notation}, ``Heisenberg operators''). The map $\iota$ is $\Ah_E$-linear, maps
$\Hom(V,V')(E)$ onto $\Lambda$, and carries the Hermitian form $\Tr(S^\dagger S')$ of $W$ to $h$: at a real place $\tau$,
$x'^{\mathsf H}_\tau J'x'_\tau=\diag(\varepsilon')$ and $x_\tau\diag(\varepsilon)x_\tau^{\mathsf H}=J^{-1}$, so
$\tr(\diag(\varepsilon)x^{\mathsf H}S^{\mathsf H}x'^{-\mathsf H}\diag(\varepsilon')x'^{-1}S'x)=\tr(J^{-1}S^{\mathsf H}J'S')=\Tr(S^\dagger S')$, and likewise at the finite
places with $\diag(\varepsilon)$, $\diag(\varepsilon')$ replaced by $1$. We write $P$, $W_0$, $P^\vee$ also for the images under $\iota$ of their adelic
points, and $P(E)$, $W_0(E)$, $P^\vee(E)$ for the images of the rational points; so $\Lambda=P(E)\oplus W_0(E)\oplus P^\vee(E)$, every $u\in\mathcal W$
is $u=u_P+u_0+u_\vee$ with components in $P$, $W_0$, $P^\vee$, and the same holds at the real places ($W_\infty=\prod_\tau M_{n'\times n}(\C)$) and at the finite
places. Since $P$ and $P^\vee$ are isotropic ($E$-subspaces isotropic for the symplectic form are isotropic for $h$), $h(q,q')=0$ for $q,q'\in P$,
and $h(z,q)=h(z_\vee,q)$ for $q\in P$. We use the rules $\varrho(u)\varrho(u')=\beta(u,u')\varrho(u+u')$, $\beta(u,u')^{-1}=\beta(u',u)=\beta(-u,u')$
(Part~III, \S\xlab{p3:gf:subsec:construction}), $\beta(\gamma,\gamma')=1$ for $\gamma,\gamma'\in\Lambda$ (Part~III, before Lemma~\xlab{p3:gf:lem:duality}), and
$\beta(q,q')=1$ for $q,q'\in P$. The measure $dp$ on the compact group $[P]=P/P(E)$ is any Haar measure ($M$ depends on it), and $dq$ is the Haar
measure on $P$ with $\int_PH\,dq=\int_{[P]}\sum_{\gamma\in P(E)}H(p+\gamma)\,dp$ for $H\ge0$.

\emph{Step 1: reduction to translated vacua.} For $\gamma\in P(E)$, $\varrho(p+\gamma)=\beta(\gamma,p)^{-1}\varrho(\gamma)\varrho(p)=\varrho(\gamma)\varrho(p)$ and $\theta\circ\varrho(\gamma)=\theta$;
so $p\mapsto\theta(\varrho(p)\varrho(\xi)f)$ is $P(E)$-periodic, and continuous (Part~III, Lemma~\xlab{p3:gf:lem:model}(d)). Hence $c_\xi$ is a linear form with
$|c_\xi(f)|\le\vol([P])\|\theta\|\,\|f\|$ ($\varrho$ acts by isometries). By Part~III, Lemma~\xlab{p3:gf:lem:schur}(a), $c_\xi(f)=\int_{\mathcal W}f(y)\,c_\xi(\varrho(y)\vac)\,d\mu(y)$,
so by Tonelli
\[
\textstyle\sum_\xi|c_\xi(f)|\le\|f\|\cdot\sup_{y\in\mathcal W}\sum_\xi|c_\xi(\varrho(y)\vac)| ,
\]
and it suffices to show that the supremum is finite.

\emph{Step 2: unfolding.} By Part~III, Proposition~\xlab{p3:gf:prop:theta}(c), $\Mean|\theta(\varrho(u)\vac)|^2=1$, so there is $a\in\mathcal W$ with
$\theta(w)\ne0$ for $w=\varrho(a)\vac$. Proposition~\xlab{p3:gf:prop:theta}(a) (with $\ell=\ell'=\theta$, $c=1$, $f'=w$) gives, for $F\in\cS$,
$\theta(F)=\kappa\sum_{\gamma\in\Lambda}\langle w,\varrho(\gamma)F\rangle$ with $\kappa=\overline{\theta(w)}^{-1}$, and $\sum_\gamma|\langle w,\varrho(\gamma)F\rangle|\le C_W\|w\|\|F\|$
(Part~III, Lemma~\xlab{p3:gf:lem:wiener}). Fix $F$ and $\xi\in P^\vee(E)$. First, $\varrho(p)\varrho(\xi)=\beta(p,\xi)^2\varrho(\xi)\varrho(p)$, so
$\theta(\varrho(p)\varrho(\xi)F)=\beta(p,\xi)^2\theta(\varrho(p)F)$. Next write $\gamma=\gamma_P+\gamma'$ with $\gamma_P\in P(E)$ and $\gamma'\in\Lambda'=W_0(E)\oplus P^\vee(E)$, and
$q=p+\gamma_P$; then $\varrho(\gamma)\varrho(p)=\beta(\gamma,p)\varrho(\gamma+p)=\beta(\gamma',q)\varrho(\gamma'+q)$, because $\beta(\gamma_P,p)=1$ and
$\beta(\gamma',\gamma_P)=1$; and $\beta(p,\xi)^2=\beta(q,\xi)^2$. As $\sum_\gamma|\langle w,\varrho(\gamma)\varrho(p)F\rangle|\le C_W\|w\|\|F\|$ uniformly in $p$, Fubini on
$[P]\times\Lambda$ and the definition of $dq$ give
\begin{equation}\label{IV:gf:eq:unfoldct}
c_\xi(F)=\kappa\sum_{\gamma'\in\Lambda'}\int_P\beta(q,\xi)^2\,\beta(\gamma',q)\,\langle w,\varrho(\gamma'+q)F\rangle\,dq ,
\end{equation}
with absolutely convergent integrals. For $F=\varrho(y)\vac$: $\varrho(\gamma'+q)\varrho(y)=\beta(\gamma'+q,y)\varrho(\gamma'+q+y)$, $\varrho(a)^{-1}=\varrho(-a)$,
$\varrho(-a)\varrho(z)=\beta(-a,z)\varrho(z-a)$, and $\langle\vac,\varrho(u)\vac\rangle=\overline{\vac(u)}$ (Part~III, Lemma~\xlab{p3:gf:lem:model}(e)). So the integrand is a
constant of modulus one times $\beta(q,2\xi)\beta(q,-\gamma')\beta(q,y)\beta(q,a)\,\overline{\vac(\gamma'+q+y-a)}$, and
\begin{equation}\label{IV:gf:eq:Ibc}
\textstyle\sum_\xi|c_\xi(\varrho(y)\vac)|\le|\kappa|\sum_{\xi\in P^\vee(E)}\sum_{\gamma'\in\Lambda'}|I(b,c)|,\qquad I(b,c)=\int_P\beta(q,c)\,\overline{\vac(q+b)}\,dq,
\end{equation}
with $b=\gamma'+y-a$ and $c=2\xi-\gamma'+y+a$.

\emph{Step 3: the archimedean factor.} $I=I_\infty I_f$ with $dq=dq_\infty dq_f$, since $\beta$, $\vac$ and the measure are products. At the real places
$\vac_\infty(u)=e^{-Q(u)}$ with $Q(u)=\pi\sum_\tau\Im\tau(\jmath)|u_\tau|^2$, a positive definite quadratic form on the real vector space $W_\infty$. Let $b'$ be the
$Q$-orthogonal projection of $b$ on $P_\infty$ and $b''=b-b'$; then $Q(q+b)=Q(q+b')+Q(b'')$, and the substitution $q\mapsto q-b'$ gives
$|I_\infty|=e^{-Q(b'')}\bigl|\int_{P_\infty}\beta_\infty(q,c)e^{-Q(q)}dq\bigr|$. Now $\beta_\infty(q,c)=e^{2\pi i\lambda_c(q)}$ with a real linear form $\lambda_c$ on
$P_\infty$, and in real coordinates on $P_\infty$ in which $Q(q)=\pi|q|^2$, $\int e^{2\pi i\lambda\cdot q}e^{-\pi|q|^2}dq=e^{-\pi|\lambda|^2}$. Hence
$|I_\infty|=c_Pe^{-Q(b'')}e^{-\pi|\lambda_c|^2}$, $c_P$ the density of $dq_\infty$ in these coordinates. The number $Q(b'')=\min_{q\in P_\infty}Q(b+q)$ depends only on
$(b_0,b_\vee)$ and is a positive definite quadratic form $\mathsf D(b_0,b_\vee)$ on $W_{0,\infty}\times P^\vee_\infty$ (it vanishes only if $b\in P_\infty$). The form
$\lambda_c$ depends only on $c_\vee$ ($\langle\!\langle q,c\rangle\!\rangle=\Tr(\jmath\,h(c,q))=\Tr(\jmath\,h(c_\vee,q))$), and $\lambda_c=0$ forces $c_\vee=0$: if
$h(c_\vee,q)\ne0$ for some $q\in P_\tau$, replacing $q$ by $tq$ ($t\in\C$) makes $\Tr_{\C/\R}(\tau(\jmath)h(c_\vee,tq))\ne0$; so $h(c_\vee,P_\infty)=0$, and $c_\vee=0$
since $h$ pairs $P^\vee$ and $P$ non-degenerately. Thus $\mathsf R(c_\vee)=\pi|\lambda_c|^2$ is a positive definite quadratic form on $P^\vee_\infty$, and
\[
|I_\infty(b,c)|\le c_P\exp\bigl(-\mathsf D(b_0,b_\vee)-\mathsf R(c_\vee)\bigr).
\]

\emph{Step 4: the finite factor.} At the finite places $\vac_f(u)=\psi_{E,f}(-\frac14u^{\mathsf H}u)\mathbf 1_{\alpha\hat\cO^N}(u)$, $N=nn'$, $h(u,u')=u^{\mathsf H}u'$, and
$\psi_{E,f}$ is the standard character $\psi_f$ of $\IVaiiiAf$ of Part~III, Definition~\xlab{p3:def:weildata}(b). Let $L_P=P_f\cap\alpha\hat\cO^N$, a compact open
subgroup of $P_f$. If $q+b\notin\alpha\hat\cO^N$ for all $q\in P_f$, then $I_f=0$. Otherwise fix such a $q_0$ and put $u=q_0+b$; the set of $q$ with
$q+b\in\alpha\hat\cO^N$ is $q_0+L_P$. For $l\in L_P$, $l^{\mathsf H}l=h(l,l)=0$, so $\overline{\vac_f(u+l)}=\overline{\vac_f(u)}\,\psi_{E,f}(\frac14(u^{\mathsf H}l+l^{\mathsf H}u))=
\overline{\vac_f(u)}\,\psi_{E,f}(\frac12u^{\mathsf H}l)$ ($\psi_{E,f}(\bar z)=\psi_{E,f}(z)$), and $\psi_{E,f}(\frac12u^{\mathsf H}l)=\beta_f(l,-\jmath^{-1}u)$ (as
$\overline{-\jmath^{-1}}=\jmath^{-1}$). Hence
\[
I_f(b,c)=\beta_f(q_0,c)\,\overline{\vac_f(u)}\int_{L_P}\beta_f(l,\,c-\jmath^{-1}u)\,dl ,
\]
the integral of a continuous character of the compact group $L_P$: it is $\vol(L_P)$ or $0$, and it is $0$ unless $\beta_f(l,c-\jmath^{-1}u)=1$ for all
$l\in L_P$. As $\beta_f(l,z)$ depends only on $z_\vee$ and $(c-\jmath^{-1}u)_\vee=c_\vee-\jmath^{-1}b_\vee$ ($u-b\in P$), we get
\[
|I_f(b,c)|\le\vol(L_P)\cdot\mathbf 1_{\mathsf N}(b_0,b_\vee)\cdot\mathbf 1_{\mathsf M}(c_\vee-\jmath^{-1}b_\vee),
\]
where $\mathsf N$ is the image of $\alpha\hat\cO^N$ under $u\mapsto(u_0,u_\vee)$ (compact; $q_0$ exists iff $(b_0,b_\vee)\in\mathsf N$) and
$\mathsf M=\{z\in P^\vee_f:\beta_f(l,z)=1\text{ for all }l\in L_P\}$. \emph{$\mathsf M$ is compact:} choose bases $e_1,\dots,e_p$ of $P(E)$ and
$f_1,\dots,f_p$ of $P^\vee(E)$ with $h(f_i,e_k)=\delta_{ik}$, and an integer $D\ge1$ with $\sum_kD\hat\cO e_k\subset L_P$ ($L_P$ is open). For
$z=\sum_iz_if_i\in\mathsf M$ and $t\in\hat\cO$, taking $l=Dte_k$ gives $\psi_{E,f}(\frac12\jmath D\bar z_kt)=1$; since $\hat\cO$ is self-dual for
$(s,t)\mapsto\psi_f(\jmath\alpha\bar\alpha st)$ (Definition~\xlab{p3:def:weildata}(b)), $\frac12D\bar z_k(\alpha\bar\alpha)^{-1}\in\hat\cO$. So $\mathsf M$ is a closed subset of the
compact set $\{\sum_iz_if_i:z_i\in2D^{-1}\alpha\bar\alpha\hat\cO\}$.

\emph{Step 5: summation.} The pairs $(\xi,\gamma')$ in \eqref{IV:gf:eq:Ibc} correspond to $s=(\gamma_0,\gamma_\vee,\xi)\in\mathfrak U(E)$, $\mathfrak U=W_0\times P^\vee\times
P^\vee$. With $b=\gamma'+y-a$, $c=2\xi-\gamma'+y+a$:
\[
\begin{aligned}
(b_0,b_\vee)=(\gamma_0,\gamma_\vee)+((y-a)_0,(y-a)_\vee),\quad c_\vee&=2\xi-\gamma_\vee+(y+a)_\vee,\\
c_\vee-\jmath^{-1}b_\vee &=2\xi-(1+\jmath^{-1})\gamma_\vee+(y+a)_\vee-\jmath^{-1}(y-a)_\vee .
\end{aligned}
\]
Let $\mathsf A(s)=(\gamma_0,\gamma_\vee,2\xi-\gamma_\vee)$ and $\mathsf B(s)=(\gamma_0,\gamma_\vee,2\xi-(1+\jmath^{-1})\gamma_\vee)$, $E$-linear automorphisms of $\mathfrak U$
(triangular, with invertible diagonal). By Steps~3 and~4 there are $t_\infty\in\mathfrak U_\infty$ and $t_f\in\mathfrak U_f$, depending only on $y$ and $a$, with
\[
\begin{aligned}
&|I(b,c)|\le c_P\vol(L_P)\,\exp\bigl(-\mathfrak Q(\mathsf A(s)_\infty+t_\infty)\bigr)\,\mathbf 1_{t_f+\mathsf O}(\mathsf B(s)_f),\\
&\mathfrak Q(u_0,u_\vee,v)=\mathsf D(u_0,u_\vee)+\mathsf R(v),\ \ \mathsf O=\mathsf N\times\mathsf M ,
\end{aligned}
\]
$\mathfrak Q$ positive definite on $\mathfrak U_\infty$ and $\mathsf O$ compact. Let $S_y$ be the set of $s\in\mathfrak U(E)$ with $\mathsf B(s)_f\in t_f+\mathsf O$. For
$s,s'\in S_y$, $\mathsf B(s-s')_f\in\mathsf O-\mathsf O$, a compact set. In coordinates for an $E$-basis of $\mathfrak U(E)\cong E^m$ a compact subset of $\IVaiiiAf^m$ lies in
$D'^{-1}\hat\cO^m$ for an integer $D'\ge1$, and $E^m\cap D'^{-1}\hat\cO^m=D'^{-1}\cO_E^m$; so $s-s'$ lies in the finitely generated $\cO_E$-module
$\mathfrak L=\mathsf B^{-1}(D'^{-1}\cO_E^m)$, independent of $y$. The image $\mathsf A(\mathfrak L)$ is a finitely generated $\cO_E$-submodule of $E^m$, hence contained in $D''^{-1}\cO_E^m$ for an integer
$D''\ge1$, and its image in $\mathfrak U_\infty\cong(\prod_\tau\C)^m$ is discrete ($\cO_E$ is discrete in $\prod_\tau\C$); fix a Euclidean norm on $\mathfrak U_\infty$, let $2r>0$ be the
least norm of a non-zero element of this image and $\kappa_0>0$ with $\mathfrak Q(u)\ge\kappa_0|u|^2$. The points $\mathsf A(s)_\infty+t_\infty$, $s\in S_y$, are
pairwise at distance $\ge2r$, so the argument of Part~III, Lemma~\xlab{p3:gf:lem:wiener} (disjoint balls of radius $r$, and $|u|^2\ge|v|^2/2-r^2$ for $|u-v|<r$) gives
$\sum_{s\in S_y}e^{-\mathfrak Q(\mathsf A(s)_\infty+t_\infty)}\le C_1:=e^{\kappa_0r^2}\vol(B_r)^{-1}\int_{\mathfrak U_\infty}e^{-\kappa_0|v|^2/2}dv$, independent of $y$. With
\eqref{IV:gf:eq:Ibc},
$\sup_y\sum_\xi|c_\xi(\varrho(y)\vac)|\le|\kappa|\,c_P\vol(L_P)\,C_1$, and Step~1 gives the bound with $M=|\kappa|c_P\vol(L_P)C_1$.

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace uniform form of the bound]\label{IV:gf:ctuniform}
In the situation of \cref{IV:lem:A3isotropic}, with $Z_P$ and $\theta_{W_0}$, $\rho_0$ as in (a), there is $M'$ with
\[
\sum_{\xi\in P^\vee(E)}\ \sup_{v\in W_0(\Ah_E)}\bigl|\theta_{W_0}\bigl(\rho_0(v)\,Z_P(\rho(\xi)f)\bigr)\bigr|\le M'\|f\|\qquad\text{for all $f$ in the model of $W$.}
\]
\end{lemma}

\begin{proof}
By (a) (proved from Part~III's Levi law, Lemma~\xlab{p3:gf:lem:levilaw}, on the model itself),
$\theta_{W_0}(\rho_0(v)Z_P(\rho(\xi)f))=\int_{[P]}\theta(\rho(v+p)\rho(\xi)f)\,dp$. As $v\in W_0$ is orthogonal to $P$ and to $P^\vee$, $\beta(v,p)=\beta(p,v)=\beta(v,\xi)=\beta(\xi,v)=1$,
so $\rho(v+p)\rho(\xi)=\rho(p)\rho(v)\rho(\xi)=\rho(p)\rho(\xi)\rho(v)$, and the quantity is $c_\xi(\rho(v)f)$ in the notation above. By Part~III,
Lemma~\xlab{p3:gf:lem:schur}(a) applied to the bounded form $c_\xi\circ\varrho(v)$, and $\varrho(v)\varrho(y)\vac=\beta(v,y)\varrho(v+y)\vac$,
$|c_\xi(\varrho(v)f)|\le\int|f(y)|\,|c_\xi(\varrho(v+y)\vac)|\,d\mu(y)$; by Tonelli
\[
\textstyle\sum_\xi\sup_v|c_\xi(\varrho(v)f)|\le\|f\|\cdot\sup_{y\in\mathcal W}\sum_\xi\sup_{v\in W_0}|c_\xi(\varrho(y+v)\vac)| .
\]
In \eqref{IV:gf:eq:Ibc} for the point $y+v$, the translation by $v\in W_0$ changes only $b_0$ (by $v$), not $b_\vee$ or $c_\vee$. By Steps~3 and~4 each term is at most
$c_P\vol(L_P)\,e^{-\mathsf D(b_0,b_\vee)-\mathsf R(c_\vee)}\mathbf 1_{\mathsf N}(b_0,b_\vee)\mathbf 1_{\mathsf M}(c_\vee-\jmath^{-1}b_\vee)$, and $\mathsf D(b_0,b_\vee)\ge\kappa_1(|b_0|^2+|b_\vee|^2)$ for
some $\kappa_1>0$ (positive definite form, fixed Euclidean norms). Hence,
\begin{equation*}
    \begin{aligned}
\textstyle\sum_\xi\sup_v|c_\xi(\varrho(y+v)\vac)|\le & |\kappa|c_P\vol(L_P)\sum_{\xi,\gamma_\vee}e^{-\kappa_1|b_\vee|^2-\mathsf R(c_\vee)}\mathbf 1_{\mathsf N_\vee}(b_\vee)\mathbf 1_{\mathsf M}(c_\vee-\jmath^{-1}b_\vee)\\
&\times\sup_{t_0\in W_0(\Ah_E)}\sum_{\gamma_0\in W_0(E)}e^{-\kappa_1|\gamma_0+t_0|^2_\infty}\mathbf 1_{\mathsf N_0}\bigl((\gamma_0+t_0)_f\bigr),
    \end{aligned}
\end{equation*}
with $\mathsf N_0$, $\mathsf N_\vee$ the (compact) projections of $\mathsf N$ to $W_{0,f}$ and $P^\vee_f$, and $|\cdot|_\infty$ the norm of the real component. The last factor is
bounded independently of $t_0$: two $\gamma_0$ that contribute differ by an element of $W_0(E)\cap(\mathsf N_0-\mathsf N_0)$, a subset of a lattice of $W_0(E)$ (bounded
denominators, as in Step~5), so the points $(\gamma_0+t_0)_\infty$ are $2r_0$-separated for an $r_0>0$ independent of $t_0$, and the disjoint-balls bound of Step~5 applies. The
remaining sum over $(\gamma_\vee,\xi)\in P^\vee(E)^2$ is the sum of Step~5 with $W_0$ deleted: the maps $(\gamma_\vee,\xi)\mapsto(\gamma_\vee,2\xi-\gamma_\vee)$ and
$(\gamma_\vee,\xi)\mapsto(\gamma_\vee,2\xi-(1+\jmath^{-1})\gamma_\vee)$ are $E$-linear automorphisms, the exponent is a positive definite form of
$(b_\vee,c_\vee)=(\gamma_\vee,2\xi-\gamma_\vee)+(\text{shift depending on }y,a)$, and the finite condition puts $(\gamma_\vee,2\xi-(1+\jmath^{-1})\gamma_\vee)_f$ in a translate of the
compact set $\mathsf N_\vee\times\mathsf M$; so it is bounded independently of $y$ by the same argument. This gives the lemma.
\end{proof}

\emph{Comparison with the formalisation.} The formal proof bounds the norms of the slices, $\sum_\xi\|Z_P(\rho(\xi)f)\|_{W_0}\le M\|f\|$, which implies
\cref{IV:gf:ctuniform} because $|\theta_{W_0}(\rho_0(v)g)|\le\|\theta_{W_0}\|\,\|g\|$ and $\rho_0(v)$ is isometric; the lemma is the weaker, scalar form, which is what is used.

\emph{Other spaces.} Neither (a), (b), this proof nor \cref{IV:gf:ctuniform} uses the structure $W=\Hom(V,V')$: for any space of Part~III (Definition~\xlab{p3:def:space})
with a Witt splitting over $E$, read in its own frame coordinates in place of $\iota$, the same proofs apply verbatim (only the model of Part~III, its vacuum, its theta
functional and the self-duality of $\hat\cO$ enter). A user who applies them to another Hermitian space (for instance an orthogonal sum with a hyperbolic plane)
must exhibit it as a space in this sense, i.e.\ give a frame $x$ with $x^{\mathsf H}Jx$ diagonal of signs at the real places and $1$ at the finite places.
 
(c) Let $g=(g_1,g_2)\in\mathrm{St}_P(\Ah)\subset G_V(\Ah)\times G_{V'}(\Ah)$ and let $\kappa\in G_W(\Ah)$ be its image, $X\mapsto g_2Xg_1^{-1}$ in frame coordinates, so that $\omega(g)=\omega_W(\kappa)$. Then $\kappa$ preserves $P(\Ah_E)$, $\kappa k_\Ah=k_\Ah a$ with
$a\in\GL_p(\Ah_E)$ the matrix of $a_g$ in the basis $k$, so $\det a=\det a_g=u$, and the action induced on $P^\perp/P\cong W_0$ is $g_0$. Part~III, Lemma~\xlab{p3:gf:lem:levilaw}, gives
$Z_P(\omega_W(\kappa)f)=\upsilon(u)^{-1}|u|_{\Ah_E}^{1/2}\,\omega_{W_0}(g_0)Z_Pf$ for the representations without the characters $a,b$. If $u\bar u=1$, then
$|u|_{\Ah_E}^2=|u\bar u|_{\Ah_E}=1$ (conjugation preserves the module), so the scalar is $\upsilon(u)^{-1}$; this is Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T2), whose scalar is the
$\chi(\det a_g)$ of (c). For $n\in N_P$, $n$ acts trivially on $P$, so $a=1_p$ and the scalar is $1$. If $u$ is a unit at the finite places and $u_\tau=1$ at the real places, then
$\upsilon(u)=1$: $\upsilon$ is trivial on finite units and $\upsilon(u_\infty)=\prod_\tau u_\tau/|u_\tau|$ (Part~III, Definition~\xlab{p3:def:weildata}(c)).

(d) For $l\in L\cap P$: $\rho(y)\rho(l)=\beta(y,l)\beta(l,y)^{-1}\rho(l)\rho(y)=\psi(\langle y,l\rangle)\rho(l)\rho(y)$ by \cref{IV:lem:A3partIII}(d), so
$\rho(y)f=\rho(y)\rho(l)f=\psi(\langle y,l\rangle)\rho(l)\rho(y)f$, and $Z_P(\rho(l)G)=Z_PG$ by (a); hence $Z_P(\rho(y)f)=\psi(\langle y,l\rangle)Z_P(\rho(y)f)$, and
$Z_P(\rho(y)f)\ne0$ forces $\psi(\langle y,l\rangle)=1$. For the integral form put $c(G)=\int_{[P]}\theta(\rho(p)G)\,dp$; for $l\in P(\Ah_E)$, $\rho(p)\rho(l)=\rho(p+l)$
($\beta(p,l)=1$ for $p,l\in P$, as $P$ is isotropic: $h(k_\Ah b,k_\Ah b')=0$), so $c(\rho(l)G)=c(G)$ by the translation invariance of $dp$; the same computation gives
$c(\rho(y)f)=\psi(\langle y,l\rangle)c(\rho(y)f)$. No frame of $W_0$ enters this form. The reformulation with the dual lattice is the definition of $(L\cap P)^\#$, together with
$\langle y,l\rangle=\langle y_\vee,l\rangle$ for the component $y_\vee\in P^\vee$ of $y$ ($P^\perp$ pairs trivially with $P$).
 \end{proof}

\providecommand{\Sm}{\mathcal S}\providecommand{\vac}{e}\providecommand{\Mean}{\operatorname{M}}\providecommand{\Ohat}{\widehat{\mathcal O}}
\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace archimedean and finite factors of the zero term]\label{IV:gf:zeroterm:fact}
Let $W$ be $\Hom(V,V')$ in frame coordinates, or any space of Part~III (Definition~\xlab{p3:def:space}), with a Witt splitting $W=P\oplus W_0\oplus P^\vee$ over $E$ and $W_0$ a
space, and let $Z_P$ be its zero term (\cref{IV:lem:A3isotropic}(a), which holds verbatim for such $W$: the proof, ``Other spaces''). For a space $U$ write $\Sm_\infty(U)$ and
$\Sm_{\rm fin}(U)$ for the models of the archimedean and of the finite factor of its datum (Part~III, Corollary~\xlab{p3:gf:cor:factor}, with $S$ the set of archimedean places),
$u\otimes\phi$ for the function $z\mapsto u(z_\infty)\phi(z_f)$ ($u\in\Sm_\infty(U)$, $\phi\in\Sm_{\rm fin}(U)$), which lies in $\Sm(U)$ with $\|u\otimes\phi\|=\|u\|\,\|\phi\|$, and
$\cS_f(U)\subset\Sm_{\rm fin}(U)$ for the finite data. In frame coordinates write $\varrho=\varrho_\infty\otimes\varrho_{\rm fin}$ for the Heisenberg operators of $W$ and $\varrho_0$ for those of $W_0$;
$k_\Ah$, $\iota$ are as in the proof of \cref{IV:lem:A3isotropic}.
\begin{enumerate}[label=(\alph*)]
\item There are bounded linear maps $Z_\infty\colon\Sm_\infty(W)\to\Sm_\infty(W_0)$ and $Z_{\rm fin}\colon\Sm_{\rm fin}(W)\to\Sm_{\rm fin}(W_0)$ with
\[
Z_P(u\otimes\phi)=Z_\infty u\otimes Z_{\rm fin}\phi\qquad(u\in\Sm_\infty(W),\ \phi\in\Sm_{\rm fin}(W)),
\]
and $Z_{\rm fin}$ maps $\cS_f(W)$ into $\cS_f(W_0)$. If $W$ and $W_0$ are $\Hom$ spaces, $\Sm_\infty(W)=X_\infty(W)$ and $\Sm_\infty(W_0)=X_\infty(W_0)$ (Part~III,
\S\xlab{p3:subsec:theta-conv}), and there is $C$ with $\|Z_\infty u\|_1\le C\|u\|_1$ for all $u\in X_\infty(W)$.
\item $Z_\infty\ne0$, and $Z_{\rm fin}$ does not vanish on $\cS_f(W)$. For archimedean $b\in\Ah_E^p$, $y\in\Ah_E^{N_0}$ (finite components $0$):
$Z_\infty\circ\varrho_\infty(k_\Ah b)=Z_\infty$ and $Z_\infty\circ\varrho_\infty(\iota y)=\varrho_{0,\infty}(y)\circ Z_\infty$; for finite $b$, $y$ the same holds for $Z_{\rm fin}$. If
$(Z'_\infty,Z'_{\rm fin})$ is another pair with the identity of (a), there is $c\ne0$ with $Z'_\infty=cZ_\infty$ and $Z'_{\rm fin}=c^{-1}Z_{\rm fin}$. We call $Z_f=Z_{\rm fin}|_{\cS_f(W)}$
the \emph{finite factor} (or finite part) of the zero term; it is fixed up to a non-zero constant.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 0: factors.} For each space $U$ below ($W$, $W_0$, and the spaces $H$, $W'$ of Step~1), Part~III, Corollary~\xlab{p3:gf:cor:factor} and Lemma~\xlab{p3:gf:lem:factor}(a)
give: the datum of $U$ is the product of its archimedean and finite factors, $\mu_U=\mu_{U,\infty}\times\mu_{U,{\rm fin}}$ with $\int\vac_{U,S}^2\,d\mu_{U,S}=1$ ($S=\infty$, fin),
$\vac_U=\vac_{U,\infty}\otimes\vac_{U,{\rm fin}}$, $\varrho_U(z)=\varrho_{U,\infty}(z_\infty)\otimes\varrho_{U,{\rm fin}}(z_f)$ and $\omega_U(g_\infty g_f)=\omega_{U,\infty}(g_\infty)\otimes\omega_{U,{\rm fin}}(g_f)$ on
the tensors $u\otimes\phi$, which span a dense subspace of $\Sm(U)$; the finite data are $\cS_f(U)=\operatorname{span}\{\varrho_{U,{\rm fin}}(z)\vac_{U,{\rm fin}}\}$, and
$\operatorname{span}\{\varrho_U(z)\vac_U\}=\operatorname{span}\{\varrho_{U,\infty}(z)\vac_{U,\infty}\}\otimes\cS_f(U)$. Elements of the models are continuous functions with $|v(z)|\le\|v\|$ (Part~III,
Lemma~\xlab{p3:gf:lem:model}(a)); hence \emph{cancellation}: if $a\otimes b=a'\otimes b$ with $b\ne0$, then $a=a'$ (evaluate at a $z_f$ with $b(z_f)\ne0$), and symmetrically.
For $g$ in the group of $U$ at $S$, $\|\omega_{U,S}(g)v\|\le|\Delta_S(g)|\,\|\vac_{U,S}\|\,\|v\|$ by Part~III, Proposition~\xlab{p3:gf:prop:weilop}(d) ($g$ preserves $\mu_{U,S}$).

\emph{Step 1: Part~III's covariant map.} Part~III, Corollary~\xlab{p3:gf:cor:zeroexplicit} (proved there, Steps 1--3), uses the following objects from the
frames $(k,\ell,i)$: the hyperbolic space $H=H_p$ with frame $x_H$ (a product over the places: unitary at the real places, in $\GL_{2p}(\Ohat)$ at the finite places), coordinates
$[a,b]=x_H^{-1}\binom ab$ on $\mathcal W_H=\Ah_E^{2p}$; the space $W'=H\oplus W_0$, whose datum is the orthogonal sum of those of $H$ and $W_0$, so $\mu_{W'}=\mu_H\times\mu_{W_0}$
(both are Haar measures with $\int\vac_{W'}^2=1$); a rational permutation matrix $\sigma$ and $K=M\sigma^{-1}\in G_W(\Ah)$; the isometric bijection $\sigma^*v=v\circ\sigma$ of
$\Sm(W)$ onto $\Sm(W')$; the bounded bijection $\Phi=\omega_W(K)\circ(\sigma^*)^{-1}$ with inverse $\sigma^*\circ\omega_W(K^{-1})$; the bounded form
\[
\lambda_0(w)=\int_{\mathcal W_H}w([a,b])\,\psi_E\bigl(\tfrac12\jmath\,b^{\mathsf H}a\bigr)\,\varphi(a)\,d\mu_H,\qquad
\varphi(a)=\prod_{\tau\in\Phi}e^{-2\pi s_\tau|a_\tau|^2}\cdot\mathbf 1_{\alpha\Ohat^p}(a_f),
\]
on $\Sm(H)$ (Part~III, Lemma~\xlab{p3:gf:ll:lem:hyp}); the bounded map $\Lambda F=\int F(z_1,z_2)\,\lambda_0(\varrho_H(z_1)\vac_H)\,\varrho_0(z_2)\vac_0\,d\mu_{W'}(z)$ from $\Sm(W')$ to
$\Sm(W_0)$; and $Z^\circ=\Lambda\circ\Phi^{-1}$; and by that corollary
\begin{equation}\label{IV:gf:zeroterm:eq:ZP}
Z_P=c_1\,\Lambda\circ\sigma^*\circ\omega_W(K^{-1}).
\end{equation}
(For $p=0$: $H=0$, $\Sm(H)=\C$, $W'=W_0$, $\lambda_0$ is a non-zero multiple of the identity and $\Lambda$ a multiple of the identity (Part~III, proof of Lemma~\xlab{p3:gf:lem:levilaw}, ``Edge cases''); below read
$\lambda_{0,\infty}=1$ and $\lambda_{0,{\rm fin}}=\lambda_0(1)$, and Step~2(iii) is trivial.)

\emph{Step 2: each factor splits.} (i) By Step~0 for $W$, $\omega_W(K^{-1})(u\otimes\phi)=\omega_{W,\infty}(K_\infty^{-1})u\otimes\omega_{W,{\rm fin}}(K_f^{-1})\phi$.
(ii) $\sigma$ is the same coordinate permutation at every place, so $(u'\otimes\phi')\circ\sigma=(u'\circ\sigma)\otimes(\phi'\circ\sigma)$. Since $\vac_W\circ\sigma=\vac_{W'}$ and
$\beta_W(\sigma z,\sigma z')=\beta_{W'}(z,z')$ (Part~III, Corollary~\xlab{p3:gf:cor:zeroexplicit}), and since $\vac(0)=1$ and $\beta(z,0)=1$, setting the finite (resp.\
archimedean) components equal to $0$ gives the same identities for each factor; so by Part~III, Lemma~\xlab{p3:gf:lem:transport} (linear case) $\sigma_S^*v=v\circ\sigma$ is an isometric bijection
$\Sm_S(W)\to\Sm_S(W')$ with $\sigma_S^*\varrho_{W,S}(\sigma z)=\varrho_{W',S}(z)\sigma_S^*$ and $\sigma_S^*\vac_{W,S}=\vac_{W',S}$; in particular $\sigma^*_{\rm fin}$ maps $\cS_f(W)$ onto $\cS_f(W')$.
(iii) Write $\psi_E=\psi_{E,\infty}\psi_{E,{\rm fin}}$ and $\varphi=\varphi_\infty\varphi_{\rm fin}$ for the archimedean and finite factors, and for $S\in\{\infty,{\rm fin}\}$ put
\begin{equation*}
    \begin{aligned}
\lambda_{0,S}(w) &= \int w([a,b])\,\psi_{E,S}\bigl(\tfrac12\jmath\,b^{\mathsf H}a\bigr)\,\varphi_S(a)\,d\mu_{H,S},\\
\Lambda_SF &= \int F(z_1,z_2)\,\lambda_{0,S}\bigl(\varrho_{H,S}(z_1)\vac_{H,S}\bigr)\,\varrho_{0,S}(z_2)\vac_{0,S}\,d\mu_{W',S}(z).
    \end{aligned}
\end{equation*}
The weight in $\lambda_{0,S}$ has modulus $\le1$ ($0\le\varphi_S\le1$), so $|\lambda_{0,S}(w)|\le\|w\|$; the integrand of $\Lambda_S$ is continuous in $z$ (Part~III,
Lemma~\xlab{p3:gf:lem:model}(d)) with norm at most $|F(z)|\,\|\vac_{H,S}\|\,\|\vac_{0,S}\|$, so $\Lambda_SF$ is a Bochner integral in $\Sm_S(W_0)$ and
$\|\Lambda_SF\|\le\|\vac_{H,S}\|\,\|\vac_{0,S}\|\,\|F\|$. As $x_H$ acts place by place, $[a,b]_\infty$ and $[a,b]_f$ are the coordinates of the two components, and Fubini
($\mu_H=\mu_{H,\infty}\times\mu_{H,{\rm fin}}$, integrand bounded by $|w_\infty||w_{\rm fin}|$) gives $\lambda_0(w_\infty\otimes w_{\rm fin})=\lambda_{0,\infty}(w_\infty)\lambda_{0,{\rm fin}}(w_{\rm fin})$;
with $\varrho_H(z_1)\vac_H=\varrho_{H,\infty}(z_{1,\infty})\vac_{H,\infty}\otimes\varrho_{H,{\rm fin}}(z_{1,f})\vac_{H,{\rm fin}}$ the kernel $\lambda_0(\varrho_H(z_1)\vac_H)$ is the product of its two
factors. Now let $F=F_\infty\otimes F_{\rm fin}$ and $w\in\mathcal W_{W_0}$. Evaluation at $w$ is a bounded linear form and passes under the Bochner integral, so
$(\Lambda F)(w)=\int F(z)\lambda_0(\varrho_H(z_1)\vac_H)(\varrho_0(z_2)\vac_0)(w)\,d\mu_{W'}(z)$; the integrand is $G_\infty(z_\infty)G_{\rm fin}(z_f)$ with
$G_S(z)=F_S(z)\,\lambda_{0,S}(\varrho_{H,S}(z_1)\vac_{H,S})\,(\varrho_{0,S}(z_2)\vac_{0,S})(w_S)$ and $|G_S|\le|F_S|\,\|\vac_{H,S}\|\,\|\vac_{0,S}\|$ integrable, and
$\mu_{W'}=\mu_{W',\infty}\times\mu_{W',{\rm fin}}$. By Fubini, $(\Lambda F)(w)=(\Lambda_\infty F_\infty)(w_\infty)\,(\Lambda_{\rm fin}F_{\rm fin})(w_f)$, i.e.
$\Lambda(F_\infty\otimes F_{\rm fin})=\Lambda_\infty F_\infty\otimes\Lambda_{\rm fin}F_{\rm fin}$. For the finite data: for $w\in\Sm_{\rm fin}(H)$, $v\in\Sm_{\rm fin}(W_0)$, Fubini and
$\int v(z_2)\varrho_{0,{\rm fin}}(z_2)\vac_{0,{\rm fin}}\,d\mu_{0,{\rm fin}}=v$ (Part~III, Lemma~\xlab{p3:gf:lem:schur}(a), for the finite factor) give $\Lambda_{\rm fin}(w\otimes v)=\lambda_{0,{\rm fin}}(w)\,v$
($\mu_{W',{\rm fin}}=\mu_{H,{\rm fin}}\times\mu_{0,{\rm fin}}$, both being Haar measures with $\int\vac_{W',{\rm fin}}^2=1$). As
$\varrho_{W',{\rm fin}}(z)\vac_{W',{\rm fin}}=\varrho_{H,{\rm fin}}(z_1)\vac_{H,{\rm fin}}\otimes\varrho_{0,{\rm fin}}(z_2)\vac_{0,{\rm fin}}$ (Part~III, Lemma~\xlab{p3:gf:lem:sum}(a)),
$\Lambda_{\rm fin}$ maps $\cS_f(W')$ into $\cS_f(W_0)$. Finally $\omega_{W,{\rm fin}}(g)$ maps $\cS_f(W)$ into itself for $g\in G_{W,f}$: by Part~III,
Proposition~\xlab{p3:gf:prop:weilop}(a), $\omega_{W,{\rm fin}}(g)\varrho_{\rm fin}(z)\vac_{\rm fin}=\varrho_{\rm fin}(gz)\,\omega_{W,{\rm fin}}(g)\vac_{\rm fin}$, and $\omega_{W,{\rm fin}}(g)\vac_{\rm fin}$ is a finite
combination of the $\varrho_{\rm fin}(z)\vac_{\rm fin}$ by Part~III, equation~\xlab{p3:gf:eq:vacexp} ($\mathsf H(x)$ there is a scalar multiple of $\varrho_{\rm fin}(\alpha x)$).

\emph{Step 3: proof of (a).} By \eqref{IV:gf:zeroterm:eq:ZP} and Step~2,
$Z_P(u\otimes\phi)=Z_\infty u\otimes Z_{\rm fin}\phi$ with
\[
Z_\infty=\Lambda_\infty\circ\sigma_\infty^*\circ\omega_{W,\infty}(K_\infty^{-1}),\qquad Z_{\rm fin}=c_1\,\Lambda_{\rm fin}\circ\sigma_{\rm fin}^*\circ\omega_{W,{\rm fin}}(K_f^{-1}),
\]
bounded by Step~0 and Step~2, and $Z_{\rm fin}(\cS_f(W))\subset\cS_f(W_0)$ by Step~2. For $\Hom$ spaces, $\Sm_\infty=X_\infty$ and $\|u\|_1=\kappa\|u\|$ with $\kappa$ the density of Lebesgue
measure with respect to $\mu_{\cdot,\infty}$ (Part~III, the proof, ``$X_\infty$ is the archimedean model''); so $\|Z_\infty u\|_1\le C\|u\|_1$ with
$C=(\kappa_{W_0}/\kappa_W)\,\|\vac_{H,\infty}\|\,\|\vac_{0,\infty}\|\,|\Delta_\infty(K_\infty^{-1})|\,\|\vac_{W,\infty}\|$.

\emph{Step 4: proof of (b).} $Z_P\ne0$: otherwise, by \cref{IV:lem:A3isotropic}(a) at $v=0$, $\int_{[P]}\theta(\rho(p)\rho(\xi)f)\,dp=\theta_{W_0}(Z_P\rho(\xi)f)=0$ for all $\xi$ and $f$, and
\cref{IV:lem:A3isotropic}(b) gives $\theta=0$, which is false (Part~III, Proposition~\xlab{p3:gf:prop:theta}(c): $\Mean|\theta(\varrho(u)\vac)|^2=1$). As $Z_P$ is bounded and the
$u\otimes\phi$ with $\phi\in\cS_f(W)$ span a dense subspace (Step~0), there are $u_0$, $\phi_0\in\cS_f(W)$ with $Z_\infty u_0\otimes Z_{\rm fin}\phi_0\ne0$, so $Z_\infty u_0\ne0$ and
$Z_{\rm fin}\phi_0\ne0$. For archimedean $b$, $\varrho(k_\Ah b)(u\otimes\phi_0)=\varrho_\infty(k_\Ah b)u\otimes\phi_0$ (Step~0), and $Z_P\circ\varrho(k_\Ah b)=Z_P$ gives
$Z_\infty(\varrho_\infty(k_\Ah b)u)\otimes Z_{\rm fin}\phi_0=Z_\infty u\otimes Z_{\rm fin}\phi_0$; cancellation gives the first identity. Likewise
$Z_\infty(\varrho_\infty(\iota y)u)\otimes Z_{\rm fin}\phi_0=Z_P(\varrho(\iota y)(u\otimes\phi_0))=\varrho_0(y)(Z_\infty u\otimes Z_{\rm fin}\phi_0)=\varrho_{0,\infty}(y)Z_\infty u\otimes Z_{\rm fin}\phi_0$, and the
finite identities follow in the same way with $u_0$ in the first slot. If $(Z'_\infty,Z'_{\rm fin})$ also satisfies (a), then $Z'_\infty u_0\otimes Z'_{\rm fin}\phi=Z_\infty u_0\otimes Z_{\rm fin}\phi$ for
all $\phi$; taking $\phi=\phi_0$ shows $Z'_\infty u_0\ne0$; evaluating at a point $z_\infty$ with $(Z'_\infty u_0)(z_\infty)\ne0$ gives $Z'_{\rm fin}=c^{-1}Z_{\rm fin}$ with
$c^{-1}=(Z_\infty u_0)(z_\infty)/(Z'_\infty u_0)(z_\infty)\ne0$ (non-zero because $Z'_{\rm fin}\phi_0\ne0$), and then cancellation with $\phi_0$ gives $Z'_\infty=cZ_\infty$.

\end{proof}

\begin{remark}[The zero term in the $L^1$ model]\label{IV:gf:zeroterm:rem}
The zero term is constructed on the $L^1$ model of Part~III, never in a Schr\"odinger or mixed model, and its archimedean factor is an element of $X_\infty$ with a norm bound:
this is what \cref{IV:prop:A3double}, step~(3), and \cref{IV:lem:A3fock}(b) need for the non-polynomial vector $v$ of the double lift. The element $K$ of Step~1 carries the
splitting to the coordinate splitting of $H\oplus W_0$; after the reordering $\sigma$, the image of the adelic splitting satisfies conditions (i) and (ii) of Part~VI's definition of an adapted splitting (at the
real places $x_H$ is unitary, the two halves $\{[0,b]\}$, $\{[a,0]\}$ are exchanged by the sign operator and are orthogonal to each other and to $W_0$; at
the finite places $x_H\in\GL_{2p}(\Ohat)$, so the lattice splits), though it is not defined over $E$. So no adaptedness hypothesis enters the lemma: every
Witt splitting over $E$ with $W_0$ a space, in particular $\mathcal D_i$, is admitted. For adapted splittings Part~VI computes the archimedean factor in closed form (Part~VI,
Lemma~\xlab{p6:gf:ct:lem:zeroterm}); that lemma rests on \cref{IV:lem:A3isotropic}(a),(b) and is not used here. \emph{Formal proof.} The formalisation constructs the zero term as a bounded map on its
model through the same kind of adapted point and obtains the factorisation of a translated pure tensor through a bounded map of Fock spaces attached to that point; here the
factorisation is read off Part~III's explicit covariant map place by place, and the Fourier expansion of \cref{IV:lem:A3isotropic}(b) is, as there, Fourier inversion on $[P]$.
\end{remark}

\providecommand{\Sm}{\mathcal S}
\providecommand{\Wrep}{\Omega}
\providecommand{\vac}{e}
\providecommand{\diag}{\operatorname{diag}}
\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace density of the polynomial Fock vectors]\label{IV:gf:fockdense}
Let $V$, $V'$ be spaces (Part~III, Definition~\xlab{p3:def:space}), $W=\Hom(V,V')$, $X_\infty$ the archimedean Banach space of $W$ with the norm
$\|\cdot\|_1$ (Part~III, \S\xlab{p3:subsec:theta-conv}), and $\mathrm{Pol}_\infty\subset X_\infty$ the space of polynomial Fock vectors at the real places (the
span of the tensor products over the real places $\tau$ of elements of the spaces $\mathrm{Pol}$ of Part~III, Lemma~\xlab{p3:gf:fockinputs}(F1)).
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Pol}_\infty$ is dense in $X_\infty$ for $\|\cdot\|_1$.
\item Let $\phi_f\in\cS_f(W)$ and let $C$ be a compact subset of $\U(W)(\Ah)$. There is $c$ with $|\theta(\omega_W(k)(u\otimes\phi_f))|\le c\,\|u\|_1$ for all
$k\in C$ and $u\in X_\infty$. The same holds for $\omega_W(k)$ multiplied by a character of modulus one; in particular for $\Wrep_{a,b}(g,h)$ with $(g,h)$ in a
compact subset of $G_V(\Ah)\times G_{V'}(\Ah)$, and for the joint actions of \cref{IV:lem:A3fock}(b) with the group elements in a compact set.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The archimedean datum.} By Part~III, proof of Lemma~\xlab{p3:lem:moderate} (the proof, first paragraph), $X_\infty$ is the model $\Sm_\infty$ of the
archimedean datum $(W_\infty,\beta,\mu_\infty,\vac)$ (Part~III, Definition~\xlab{p3:gf:def:model}), and $\|\cdot\|_1$ is a constant multiple $\kappa\int|\cdot|\,d\mu_\infty$
of its norm. By Part~III, Lemma~\xlab{p3:gf:lem:sum}, and the proof of Lemma~\xlab{p3:gf:fockinputs} (the proof, first paragraph, at each $\tau$), this datum is
the product, over the pairs $j=(\tau,i)$ of a real place $\tau$ and a coordinate $i$ of $M_{n'\times n}(\C)$, of the rank-one data
$\beta_j(y,x)=e^{2\pi is_j\eta_j\Im(\bar x_jy_j)}$, $\vac_j(x)=e^{-\pi s_j|x_j|^2}$, $d\mu_j=2s_j\,dA$, with $s_j=\Im\tau(\jmath)>0$ and signs $\eta_j=\pm1$. Put
$\zeta_j(x)=\bar x_j$ if $\eta_j=1$ and $\zeta_j(x)=x_j$ if $\eta_j=-1$, so $|\zeta_j(x)|=|x_j|$. By Step~1 of that proof, at each $\tau$ the space $\mathrm{Pol}$ is
$\{\vac\cdot P\circ\zeta\}$, $P$ a polynomial; with the factorisation over the places (Part~III, Corollary~\xlab{p3:gf:cor:factor}: a tensor product of vectors is the
product of the functions), $\mathrm{Pol}_\infty=\{\vac\cdot P\circ\zeta:P\text{ a polynomial in }(\zeta_j)_j\}\subset\Sm_\infty$.

\emph{The translates of the vacuum.} For $a\in W_\infty$, $(\varrho(a)\vac)(x)=\beta(a,x)\vac(x-a)$ (Part~III, Definition~\xlab{p3:gf:def:model}). In one coordinate
with $\eta_j=1$ the exponent of $\beta_j(a,x)\vac_j(x-a)$ is $2\pi is_j\Im(\bar x_ja_j)-\pi s_j|x_j|^2-\pi s_j|a_j|^2+2\pi s_j\Re(\bar x_ja_j)
=-\pi s_j|x_j|^2-\pi s_j|a_j|^2+2\pi s_j\bar x_ja_j$, and for $\eta_j=-1$ the same with $\bar x_ja_j$ replaced by its conjugate $x_j\bar a_j$. Hence
\[
(\varrho(a)\vac)(x)=\vac(a)\,\vac(x)\exp\bigl(L_a(x)\bigr),\qquad L_a(x)=\textstyle\sum_j2\pi s_j\,\zeta_j(x)\,\overline{\zeta_j(a)}
\]
(this is the identity for $K(x,a)$ in Step~1 of the proof, over all real places). For $M\ge0$ let $p_M=\vac(a)\,\vac\cdot\sum_{k=0}^M L_a^k/k!$; it lies in
$\mathrm{Pol}_\infty$, as $L_a$ is a linear form in the $\zeta_j$. As $M\to\infty$, $p_M(x)\to(\varrho(a)\vac)(x)$ for every $x$, and
\[
|p_M(x)|\le\vac(a)\,\vac(x)\,e^{\sum_j2\pi s_j|x_j||a_j|}\le\vac(a)\,e^{2\pi\sum_js_j|a_j|^2}\,e^{-\frac\pi2\sum_js_j|x_j|^2},
\]
using $2|x_j||a_j|\le\frac12|x_j|^2+2|a_j|^2$. The right side is a Gaussian, integrable for $\mu_\infty$ (a constant multiple of Lebesgue measure). By
dominated convergence $\int|p_M-\varrho(a)\vac|\,d\mu_\infty\to0$, i.e.\ $p_M\to\varrho(a)\vac$ in $\Sm_\infty$. So the closure of $\mathrm{Pol}_\infty$ in $\Sm_\infty$,
a closed subspace, contains every $\varrho(a)\vac$.

\emph{(a).} The closed span of the $\varrho(a)\vac$, $a\in W_\infty$, is $\Sm_\infty$ (Part~III, Lemma~\xlab{p3:gf:lem:schur}(a), for the archimedean datum). Hence
$\mathrm{Pol}_\infty$ is dense in $\Sm_\infty=X_\infty$, for its norm and so for $\|\cdot\|_1$.

\emph{(b).} $\theta=\theta_W$ is a bounded linear form on the model $\Sm(W)$ (Part~III, Definitions~\xlab{p3:gf:def:thetafunctional} and \xlab{p3:gf:def:thetaV}). The
Weil operator of $k$ has operator norm at most $|\Delta(k)|\,\|\vac\|$ on $\Sm(W)$ (Part~III, the bound stated after Definition~\xlab{p3:gf:def:multaction}, with
Definition~\xlab{p3:gf:def:omegaV}), and the multiplier $\Delta$ is continuous (Part~III, Proposition~\xlab{p3:gf:prop:realisation}(b)), hence bounded on $C$. For
$u\in X_\infty=\Sm_\infty$, $\|u\otimes\phi_f\|=\|u\|_{\Sm_\infty}\|\phi_f\|=\kappa^{-1}\|u\|_1\|\phi_f\|$ (Part~III, Lemma~\xlab{p3:gf:lem:sum}(a) and
Corollary~\xlab{p3:gf:cor:factor}). So $c=\|\theta\|\,\sup_C|\Delta|\,\|\vac\|\,\kappa^{-1}\|\phi_f\|$ will do; a character of modulus one does not change the bound.
$\Wrep_{a,b}(g,h)$ is $\omega_W(\mathbf i_{V,V'}(g,h))$ times the character $a(\det h)b(\det g)^{-1}$ of modulus one (Part~III, Definition~\xlab{p3:def:weilrep}(b);
the automorphic characters of $\U(1)$ are unitary), and $\mathbf i_{V,V'}$ is continuous, so it maps compact sets to compact sets; the joint actions of
\cref{IV:lem:A3fock}(b) are, by \cref{IV:gf:join}, characters of modulus one times Weil operators $\omega(\mathbf i(r,g\oplus k))$ of the space $\Hom(X',X^-\oplus X'')$, with
$(g,r,k)\mapsto\mathbf i(r,g\oplus k)$ continuous, so the same bound holds there.
\end{proof}

\begin{remark}[Density in the $L^1$ model]\label{IV:gf:fockdense:rem}
\emph{Route taken.} The topology in which the theta values are continuous is that of the norm $\|\cdot\|_1$ of Part~III's model, so density is proved for that
norm, by the exponential series of the translates of the vacuum; the same series gives the density in the Fock Hilbert space in Part~III (the proof,
Step~1), and here it converges in the stronger $L^1$ norm by dominated convergence. The same argument, for all the moment norms at once, appears in
Part~VI, Lemma~\xlab{p6:gf:rm:dense}(c) (a forward reference only; nothing in this Part depends on it). \emph{Alternative.} In a Schr\"odinger model the polynomial Fock vectors
are the finite Hermite expansions, which are dense in the Schwartz space for its topology; this would need, in addition, that the theta values are continuous
for the Schwartz topology, and is not used. \emph{Formal proof.} The formalisation proves the same density on its space of vacuum coefficients with the
$L^1$ norm, by the same partial sums of the exponential series (for all weighted $L^1$ norms at once), and uses it, together with the continuity of the theta
integral in the vector, for the reduction to polynomial vectors in \cref{IV:lem:A3fock}(b); it states the single lift, \cref{IV:lem:A3fock}(a), for polynomial vectors only.
\end{remark}

\begin{lemma}[\AnalysisTag{REP}\enspace the compact $(\GL_n,\GL_{n'})$-duality]\label{IV:gf:fockdual}
Let $X=I_n$, $X'=I_{n'}$ with $n<n'$, with weights and lift characters as in \cref{IV:def:chain}, and $\omega$ the Weil
representation of $\U(X)\times\U(X')$ normalised by the lift characters. Under the action of the compact group $\U(X)_\infty\times\U(X')_\infty$, the polynomial Fock space $\mathrm{Pol}_\infty$ of
$\Hom(X,X')_\infty$ is a direct sum $\bigoplus_{j\in J}\sigma_j\otimes\sigma'_j$, where each $\sigma_j$ is a finite-dimensional irreducible representation of
$\U(X)_\infty$, each $\sigma'_j$ one of $\U(X')_\infty$, and $\sigma_j\not\cong\sigma_{j'}$, $\sigma'_j\not\cong\sigma'_{j'}$ for $j\ne j'$. In particular, for every
irreducible representation $\sigma$ of $\U(X)_\infty$ the $\sigma$-isotypic subspace of $\mathrm{Pol}_\infty$ is $0$ or a single summand
$\sigma_j\otimes\sigma'_j$, which is irreducible under $\U(X)_\infty\times\U(X')_\infty$.
\end{lemma}
\begin{proof}
\emph{1. The complex groups at one place.} Fix a real place $\tau$, and let $\mathrm{Pol}_\tau=\C[x_{rc}]$ ($1\le r\le n'$, $1\le c\le n$) be the
polynomials on $M_{n'\times n}(\C)$, as in Part~III, Lemma~\xlab{p3:gf:fockinputs} (the Fock model at one real place). Let
$\GL_n(\C)\times\GL_{n'}(\C)$ act on $\mathrm{Pol}_\tau$ by $(\Phi_\tau(g,h)f)(x)=f(h^{\mathsf T}x\,g^{-\mathsf T})$, a regular
representation preserving the degree. Goodman and Wallach \cite[Thm.~5.6.7, p.~283]{GoodmanWallach2009} prove: for the representation
$(\varrho(a,b)f)(x)=f(a^{-1}xb)$ of $\GL_k(\C)\times\GL_m(\C)$ on the polynomials on $M_{k\times m}(\C)$, the homogeneous polynomials of
degree $d$ decompose as $\bigoplus_\nu(F^\nu_k)^*\otimes F^\nu_m$, the sum over the non-negative dominant weights $\nu$ of size $d$ and depth at most
$\min\{k,m\}$, with $F^\nu_k$ the irreducible regular representation of $\GL_k(\C)$ of highest weight $\nu$. (Their $(k,n)$ is our $(k,m)$;
the action is set up on p.~282 for $n\times k$ matrices with the letters exchanged, and is visible on p.~283 in the weight formula
$\varrho(a,b)x_{ij}^e=a_i^{-e}b_j^ex_{ij}^e$ of the proof.) Take $k=n'$, $m=n$. $F^\nu_k$ is generated by a highest weight vector, of weight $\nu$,
under the lower triangular nilpotent Lie algebra (Poincar\'e--Birkhoff--Witt), so every weight of $F^\nu_k$ is $\nu$ minus a sum of roots
$\varepsilon_i-\varepsilon_{i'}$, $i<i'$; thus $\nu$ is the unique largest weight in the dominance order and is determined by the weights of $F^\nu_k$; and the weights of $(F^\nu_k)^*$ are their negatives, so different $\nu$ give
non-isomorphic $F^\nu_m$ and non-isomorphic $(F^\nu_k)^*$. With $\theta(a)=a^{-\mathsf T}$, an automorphism of each $\GL$, we have
$\Phi_\tau(g,h)=\varrho(\theta(h),\theta(g))$, and composing with $\theta$ maps irreducible representations to irreducible ones and preserves
non-isomorphism. Hence $\mathrm{Pol}_\tau=\bigoplus_\nu A_\nu\otimes B_\nu$ under $\Phi_\tau$, with $A_\nu=F^\nu_n\circ\theta$ irreducible for $\GL_n(\C)$,
$B_\nu=(F^\nu_{n'})^*\circ\theta$ irreducible for $\GL_{n'}(\C)$, and $\nu\mapsto A_\nu$, $\nu\mapsto B_\nu$ injective on isomorphism classes.

\emph{2. All real places.} $\mathrm{Pol}_\infty=\bigotimes_\tau\mathrm{Pol}_\tau$, with the product $G_\C=\prod_\tau\GL_n(\C)\times\prod_\tau\GL_{n'}(\C)$
acting by $\Phi_\infty=\bigotimes_\tau\Phi_\tau$. Expanding the tensor product, $\mathrm{Pol}_\infty=\bigoplus_{(\nu_\tau)}\bigl(\boxtimes_\tau A_{\nu_\tau}\bigr)\otimes
\bigl(\boxtimes_\tau B_{\nu_\tau}\bigr)$. The groups $\GL_l(\C)$ are reductive \cite[Cor.~3.3.17, p.~173]{GoodmanWallach2009}, so are finite products of them
\cite[Prop.~4.2.6, p.~198]{GoodmanWallach2009}, and an outer tensor product of irreducible regular representations of two reductive groups is irreducible
\cite[Prop.~4.2.5, p.~198]{GoodmanWallach2009}; by induction on the number of factors, $\boxtimes_\tau A_{\nu_\tau}$ and $\boxtimes_\tau B_{\nu_\tau}$ are
irreducible, and so is each summand under $G_\C$. The restriction of $\boxtimes_\tau A_{\nu_\tau}$ to the factor at $\tau$ is a multiple of $A_{\nu_\tau}$, so
$\boxtimes_\tau A_{\nu_\tau}$ determines the family $(\nu_\tau)$, and likewise $\boxtimes_\tau B_{\nu_\tau}$.

\emph{3. Restriction to the compact forms.} $K=\U(X)_\infty\times\U(X')_\infty=\prod_\tau\U(n)\times\prod_\tau\U(n')\subset G_\C$ is the subgroup fixed by
$g\mapsto(g^*)^{-1}$ (the compact real form of type AIII, \cite[\S1.7.2, item~3, pp.~65--66]{GoodmanWallach2009}, in each factor), and every complex matrix is a
skew-Hermitian matrix plus $i$ times a skew-Hermitian matrix, so $\operatorname{Lie}G_\C=\mathfrak k\oplus i\mathfrak k$. Let $(\pi,V)$ be a regular
representation of the connected group $G_\C$. A $K$-invariant subspace of $V$ is invariant under $d\pi(\mathfrak k)$, hence under $d\pi(\mathfrak k)+i\,d\pi(\mathfrak k)=
d\pi(\operatorname{Lie}G_\C)$, hence under $\exp$ of it, which generates $G_\C$ (this is the argument of \cite[Prop.~1.7.7, p.~65]{GoodmanWallach2009}). So an
irreducible regular representation of $G_\C$ stays irreducible on $K$; and if $T\colon V_1\to V_2$ is a $K$-isomorphism between irreducible regular
representations, its graph is a $K$-invariant subspace of $V_1\oplus V_2$, hence $G_\C$-invariant, so $T$ is $G_\C$-equivariant. Non-isomorphic
irreducible regular representations of $G_\C$ therefore stay non-isomorphic on $K$, and step~2 holds verbatim for $\Phi_\infty|_K$.

\emph{4. The Fock action.} At $\tau$ both $X$ and $X'$ are positive definite, so every variable has sign $+1$, and Part~III, Lemma~\xlab{p3:gf:fockinputs}(F1)
(proved there in Part~III's own model) gives the derived actions on $\mathrm{Pol}_\tau$ as $d\omega(E_{ab})=-\sum_r\partial_{ra}x_{rb}+(n'-\mathrm w_b)\delta_{ab}
=-\sum_rx_{rb}\partial_{ra}-\mathrm w_b\delta_{ab}$ and $d\omega'(E_{ab})=\sum_cx_{ac}\partial_{bc}+\mathrm w_a\delta_{ab}$. Differentiating $\Phi_\tau$ at
$g=1+tE_{ab}$, resp.\ $h=1+tE_{ab}$, gives $-\sum_rx_{rb}\partial_{ra}$, resp.\ $\sum_cx_{ac}\partial_{bc}$. So for $X\in\mathfrak k$,
$d\omega(X)=d\Phi_\infty(X)+c(X)$ on $\mathrm{Pol}_\infty$ with a scalar $c(X)$ independent of the degree. Let $v\in\mathrm{Pol}^d_\infty$, the
finite-dimensional space of polynomials of degree at most $d$, and $X\in\mathfrak k$. Then $u(t)=e^{tc(X)}\Phi_\infty(\exp tX)v$ is a $C^1$ curve in
$\mathrm{Pol}^d_\infty$ with $u'(t)=d\omega(X)u(t)$. Since the elements of $\mathrm{Pol}_\infty=\bigotimes_\tau\mathrm{Pol}_\tau$ are smooth vectors for the
unitary representation $\omega$ (Part~III, Lemma~\xlab{p3:gf:fockinputs}(F1), at each $\tau$), the derivative of $t\mapsto\omega(\exp(-tX))u(t)$ is
$\omega(\exp(-tX))\bigl(u'(t)-d\omega(X)u(t)\bigr)=0$; hence $\omega(\exp tX)v=e^{tc(X)}\Phi_\infty(\exp tX)v$. In particular each $\mathrm{Pol}^d_\infty$ is
stable under $\omega(\exp\mathfrak k)$, and $\omega(\exp X)=e^{c(X)}\Phi_\infty(\exp X)$ there. Since $K$
is connected and generated by $\exp\mathfrak k$, $\omega(y)=\chi(y)\Phi_\infty(y)$ on $\mathrm{Pol}_\infty$ for $y\in K$ and a character $\chi=\chi_1\otimes\chi_2$ of $K$
(the scalar operator $\omega(y)\Phi_\infty(y)^{-1}$ is multiplicative in $y$). The character $\chi$ is continuous: $\Phi_\infty(y)$ fixes the constant
polynomial $1$ (the vacuum, of norm one), so $\chi(y)=\langle1,\omega(y)1\rangle$, and $\omega$ is strongly continuous (F1). A continuous character $\chi_0$ of
$\U(m)$ is $\det^k$ for an integer $k$: its image is a compact subgroup of $\C^\times$, hence lies in $\U(1)$; a continuous homomorphism $\U(1)\to\U(1)$ is
$z\mapsto z^k$ ($t\mapsto\chi_0(e^{it})$ lifts through $t\mapsto e^{it}$ to a continuous additive map $\R\to\R$, i.e.\ $t\mapsto ct$, and
$2\pi$-periodicity gives $c\in\Z$); so on the diagonal torus $\chi_0(\diag(z_1,\dots,z_m))=\prod_iz_i^{k_i}$ with integers $k_i$, conjugation by
permutation matrices forces all $k_i$ to be equal, and every element of $\U(m)$ is conjugate in $\U(m)$ to a diagonal one. Applied to each factor of $K$,
$\chi(y)=\prod_\tau\det(y_\tau)^{k_\tau}\det(y'_\tau)^{k'_\tau}$ with integers $k_\tau,k'_\tau$ ($y_\tau\in\U(n)$, $y'_\tau\in\U(n')$ the components of $y$), the restriction to $K$ of a character of $G_\C$. In particular
each $\mathrm{Pol}^d_\infty$ is $K$-stable and the action of $K$ on $\mathrm{Pol}_\infty$ is algebraic: on each $\mathrm{Pol}^d_\infty$ it is the restriction to $K$ of the
regular representation $\chi\Phi_\infty$ of $G_\C$. Twisting $A\otimes B$ to $(\chi_1A)\otimes(\chi_2B)$ preserves irreducibility and
non-isomorphism, which gives the lemma with $\sigma_j=\chi_1\boxtimes_\tau A_{\nu_\tau}$, $\sigma'_j=\chi_2\boxtimes_\tau B_{\nu_\tau}$. The last sentence follows:
a $\sigma$-isotypic vector has components only in the summands with $\sigma_j\cong\sigma$, of which there is at most one.
\end{proof}

\begin{remark}[Multiplicity-freeness from polynomial duality]\label{IV:gf:fockdual:rem}
\emph{Route taken.} The multiplicity-freeness in \cref{IV:lem:A3fock}(a) is obtained from the $(\GL_k,\GL_m)$-duality on polynomials on matrices as
proved by Goodman and Wallach \cite[Thm.~5.6.7, p.~283]{GoodmanWallach2009}, brought to the compact groups and the Fock action in \cref{IV:gf:fockdual}.
\emph{Alternative.} The statement is the compact case of Howe duality: for an arbitrary reductive dual pair Howe proves that the von Neumann algebras
generated by the inverse images of the two groups in the metaplectic group, under the oscillator representation, are mutual commutants
\cite[Thm.~6.1, p.~550]{Howe1989}. \emph{Cost.} From that theorem one would still have to deduce the multiplicity-freeness of the polynomial Fock space
and to identify the action of the compact groups on it with an algebraic one; the route taken needs only the classical duality and the derived actions
of Part~III, Lemma~\xlab{p3:gf:fockinputs}(F1). We do not use Howe's theorem. \emph{Formal proof.} The formalisation uses neither: it obtains the conclusion of
\cref{IV:lem:A3fock}(a) by writing the lift with an arbitrary polynomial Fock vector as a convolution over the real points of the lift with the joint
harmonic.
\end{remark}
 
\begin{lemma}[\NumberTag{AUT}\enspace definite lifts with an arbitrary Fock vector]\label{IV:lem:A3fock}
Let $X=I_n$, $X'=I_{n'}$, $X''=I_{n''}$ ($n<n'<n''$) with weights and lift characters as in \cref{IV:def:chain}, and let $L_\phi$, $L'_{\phi'}$
denote the algebraic lifts $X\to X'\to X''$ of \cref{IV:def:chain}(v), i.e.\ $[K_0(X):K_X]$ times the integral against the jet kernel
(\eqref{IV:eq:liftdef}, $K_X$ the level of the chain on $X$), defined for every finite datum; by Part~III, Lemma~\xlab{p3:lem:definitelift}, the theta lift with datum
$P\otimes\phi$ is a fixed non-zero multiple of $L_\phi$ (\cref{IV:lem:A3partIII}).
\begin{enumerate}[label=(\alph*)]
\item For every archimedean Fock vector $u$ of $\Hom(X,X')$ and every linear form $l$ on $W_\lambda(X)$ there is a linear form $l'$ on
$W_\lambda(X')$ such that for all finite data $\phi$, all characters $\vartheta$ of weight $0$, all algebraic forms $\psi$ on $X$ and all $h$,
\[
\int_{[\U(X)]}\theta\bigl(\omega(g,h)(u\otimes\phi)\bigr)\,l\bigl(\rho(g_\infty^{-1})\psi(g_f)\bigr)\,dg=l'\bigl(\rho(h_\infty^{-1})(L_\phi\psi)(h_f)\bigr).
\]
\item For every archimedean Fock vector $u$ of $\Hom(X',X^-\oplus X'')$ and every $l$ there is $l''$ such that for all finite data
$\phi,\phi'$, all $\vartheta$, all $\psi$ and all $k\in\U(X'')(\Ah)$
\[
\int_{[\U(X)]}\int_{[\U(X')]}l\bigl(\rho(g_\infty^{-1})\psi(g_f)\bigr)\,\theta\bigl(\omega(g,r,k)(u\otimes(\phi\boxtimes\phi'))\bigr)\,dr\,dg
=l''\bigl(\rho(k_\infty^{-1})(L'_{\phi'}L_\phi\psi)(k_f)\bigr),
\]
where $\phi\boxtimes\phi'$ is the joined datum on $\Hom(X',X^-\oplus X'')=\overline{\Hom(X,X')}\oplus\Hom(X',X'')$ and $\omega$ the joint action of
$\U(X)\times\U(X')\times\U(X'')$ normalised by the two lift characters.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \emph{Reduction to polynomial $u$ and to one $l$.} Both sides are linear in $l$, and $l\mapsto l\circ\rho(a)$ ($a\in\U(X)_\infty$) acts
irreducibly on the dual of $W_\lambda(X)$, so the translates of one fixed form $l^+$ (the highest coefficient used in Part~III, Lemma~\xlab{p3:lem:definitelift}) span; if the claim holds for $l^+\circ\rho(a)$ with $l'_a$, it holds for linear combinations. The left side is continuous
in $u$ for $\|\cdot\|_1$: the quotient map is open and $[\U(X)]$ is compact, so there is a compact $C\subset\U(X)(\Ah)$ whose image is $[\U(X)]$; the
integrand is invariant under the rational points on the left, so its supremum over $[\U(X)]$ is its supremum over $C$, where
$|\theta(\omega(g,h)(u\otimes\phi))|\le c\|u\|_1$ (\cref{IV:gf:fockdense}(b), $h$ and $\phi$ fixed) and $l(\rho(g_\infty^{-1})\psi(g_f))$ is bounded ($\psi$ has a
level, so $\psi(g_f)$ takes finitely many values on $C$); as $[\U(X)]$ has finite volume, the left side changes by at most a constant times $\|u-u'\|_1$. For fixed $l$ the
right sides, as $l'$ varies, form a finite-dimensional, hence closed, space of functions of $(\phi,\vartheta,\psi,h)$; by density of the
polynomial Fock vectors in $X_\infty$ (\cref{IV:lem:A3partIII}(d), \cref{IV:gf:fockdense}(a)) it suffices to treat polynomial $u$.
\emph{Isotypic projection.} Write $g=g_\infty g_f$ and substitute; for fixed $g_f$ the integral over the compact group $\U(X)_\infty$ of
$\theta(\omega(g_\infty g_f,h)(u\otimes\phi))\,l(\rho(g_\infty^{-1})v)$ only sees the component of $u$ in the isotypic subspace, for the
(algebraic) action of $\U(X)_\infty$ on the polynomial Fock space, of the representation dual to $\rho$ (Schur orthogonality). By the
compact $(\GL_n,\GL_{n'})$-duality, \cref{IV:gf:fockdual} (derived there from \cite[Thm.~5.6.7, p.~283]{GoodmanWallach2009}), the polynomial Fock space
of $\Hom(X,X')_\infty$ is a multiplicity-free sum $\bigoplus_j\sigma_j\otimes\sigma'_j$ of finite-dimensional irreducible representations of
$\U(X)_\infty\times\U(X')_\infty$, with $\sigma_j\mapsto\sigma'_j$ injective. The isotypic subspace in question is therefore irreducible under $\U(X)_\infty\times\U(X')_\infty$; it contains
the joint harmonic $P$ of Part~III, Lemma~\xlab{p3:lem:definitelift} (this is the defining property of $P$), so the projection of $u$ is a finite sum
$\sum_ic_i\,\omega_\infty(a_i,b_i)P$, and the integral for $u$ is the sum of the integrals for $\omega_\infty(a_i,b_i)P$, with $c_i,a_i,b_i$
depending only on $u$ and on the weights of the characters (which do not depend on $\vartheta$).
\emph{Translates of $P$.} Since $\omega(g,h)\omega_\infty(a,b)=\omega(ga,hb)$ and right translation by $a\in\U(X)_\infty$ preserves $[\U(X)]$,
the integral for $\omega_\infty(a,b)P$ with the form $l$ equals the integral for $P$ with the form $l\circ\rho(a)$, evaluated at $hb$. By
Part~III, Lemma~\xlab{p3:lem:definitelift} (applied to the form $l\circ\rho(a)$, via the first reduction) it is $l_a'(\rho((hb)_\infty^{-1})(L_\phi\psi)(h_f))
=(l'_a\circ\rho(b^{-1}))(\rho(h_\infty^{-1})(L_\phi\psi)(h_f))$, the constants $\beta$, the normalisation of the jet kernel and the factor $[K_0(X):K_X]^{-1}$ relating the
integral to $L_\phi$ being absorbed into $l'_a$. Put $l'=\sum_ic_i\,l'_{a_i}\circ\rho(b_i^{-1})$; nothing depends on $\phi,\vartheta,\psi,h$.

(b) As in (a), both sides are linear and continuous in $u$ (now over a compact set of $(g,r)$, with \cref{IV:gf:fockdense}(b) for the joint action) and the right sides for varying $l''$ form a finite-dimensional space, so it
suffices to take $u$ polynomial, and then (linearity) $u=P_1\boxtimes Q$ with $P_1$ a polynomial on the block $\overline{\Hom(X,X')}$ and $Q$
one on $\Hom(X',X'')$; likewise $\phi\boxtimes\phi'$ may be taken pure. The model of $\Hom(X',X^-\oplus X'')$ contains the joins, the tensor
products of the models of $\Hom(X,X')$ (through the adjoint) and $\Hom(X',X'')$ (\cref{IV:gf:join} and its proof), and the joint action of $(g,r,k)$ is $\omega(g,r)\otimes\omega(r,k)$
(the characters of the two lifts); by uniqueness of the invariant functional there is $\zeta\ne0$ with
$\theta(\omega(g,r,k)((P_1\boxtimes Q)\otimes(\phi\boxtimes\phi')))=\zeta\,\theta(\omega(g,r)(P_1\otimes\phi))\,\theta(\omega(r,k)(Q\otimes\phi'))$.
The integrand is integrable on the compact $[\U(X)]\times[\U(X')]$;
by Fubini and (a) for $(P_1,l)$ the inner integral over $g$ is $l'(\rho(r_\infty^{-1})(L_\phi\psi)(r_f))$, and (a) again for $(\zeta Q,l')$ on the
lift $X'\to X''$ gives $l''(\rho(k_\infty^{-1})(L'_{\phi'}L_\phi\psi)(k_f))$.
\end{proof}

\emph{The source function.} For $\varphi\in S_0$ and a linear form $t$ on $W_\lambda(X_0)$, the function
$\cW_\varphi(u\,\iota_0(h))=\psi_{U_0}(u)\,t\bigl(\rho(h_\infty^{-1})\varphi(h_f)\bigr)$ on $R_0(\Ah)$ is $\psi_{U_0}$-equivariant
(Part~III, Definition~\xlab{p3:def:besselperiod}; $s_0=m-1$ is odd, so $U_0=U_0^{\ge2}$). More generally, for a linear form $l$ and an algebraic form $\psi$ on $X_j$
with $s_j$ odd we write $\cW_{l,\psi}(u\,\iota_j(h))=\psi_{U_j}(u)\,l(\rho(h_\infty^{-1})\psi(h_f))$; a $\psi_{U_j}$-equivariant function is
determined by its restriction to $\iota_j\U(X_j)(\Ah)$.

\subsection{One unfolding step}\label{IV:subsec:A3unfold}
In this subsection $\IVaiiiY$ grades $V$ with a string of length $s\ge1$, $\IVaiiiY'$ grades $V'$ with a string of length $s-1$, both
with the same $N$ and $c$, and $T=T_{\IVaiiiY,\IVaiiiY'}$. Let $\omega$ be a Weil representation of $G_V(\Ah)\times G_{V'}(\Ah)$ on
$\cS=\cS(\Hom(V,V')(\Ah_E))$, normalised by two splitting characters, $\rho$ its Heisenberg operators and $\beta(w,w')=\psi(\tfrac12\Tr_{E/F}\Tr(\jmath\,
w'^\dagger w))$-type bicharacter of $\Hom(V,V')$ for which $\rho(w)\rho(w')=\beta(w,w')\rho(w+w')$ (Part~III, \S\xlab{p3:subsec:weilrep}).

\emph{Constant terms.} Let $d$ be integer weights on the basis of $V'$ that are odd under the reversal $e'_b\leftrightarrow
e'_{s-2-b}$ of the string (and $0$ on $X'$); for instance $d=0$ or $d=\IVaiiigr'$. The entry $(b,a)$ of a map $V\to V'$ has
\emph{degree} $d(b)-\IVaiiigr(a)$. Because the Gram matrix of $V$ pairs grade $g$ only with grade $-g$ and that of $V'$ pairs weight
$d$ only with $-d$, the maps of positive degree form an isotropic subspace $P_d$ of $\Hom(V,V')$, the maps of negative degree a dual
isotropic subspace, and the maps of degree $0$ their orthogonal complement. For
$f\in\cS$ and $w\in\Hom(V,V')(\Ah_E)$ put
\[
\IVaiiiCT_d(f;w)=\int_{[P_d]}\theta\bigl(\rho(p)\rho(w)f\bigr)\,dp ,\qquad
\IVaiiiCT_T(f)(g,h)=\IVaiiiCT_{\IVaiiigr'}\bigl(\omega(g,h)f;T\bigr).
\]
\begin{lemma}[\AnalysisTag{ANA}\enspace constant terms]\label{IV:lem:A3CT}
Let $d$ be odd weights as above.
\begin{enumerate}[label=(\alph*)]
\item (Fourier expansion) $\theta(f)=\sum_{w}\IVaiiiCT_d(f;w)$, the sum over the classes of rational maps modulo the rational maps of
degree $\ge0$; and $\sum_w|\IVaiiiCT_d(f;w)|\le M_d\|f\|$ for a constant $M_d$, with $\|\cdot\|$ the norm of the model of $W$ (as in \cref{IV:lem:A3isotropic}(b)).
\item If $w-w'$ has degree $\ge1$, then $\IVaiiiCT_d(f;w')=\beta(w,w')\IVaiiiCT_d(f;w)$; in particular for rational $w,w'$ congruent
modulo degree $\ge0$ the constant terms agree.
\item (substitution) If $\gamma\in R_\IVaiiiY(F)$ and $\delta\in G_{V'}(F)$ does not lower the weights $d$, or if $\gamma\in U_\IVaiiiY(\Ah)$ and
$\delta-1$ raises $d$ by at least one, then $\IVaiiiCT_d(\omega(\gamma g,\delta h)f;w)=\IVaiiiCT_d(\omega(g,h)f;\delta^{-1}w\gamma)$.
\item $\IVaiiiCT_T(f)$ is left invariant under $R_\IVaiiiY(F)\times R_{\IVaiiiY'}(F)$, and for $u\in U^{\ge2}_\IVaiiiY(\Ah)$, $u'\in
U^{\ge2}_{\IVaiiiY'}(\Ah)$: $\IVaiiiCT_T(f)(ug,u'h)=\overline{\psi_{U}(u)}\,\psi_{U'}(u')\,\IVaiiiCT_T(f)(g,h)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The function $p\mapsto\theta(\rho(p)f)$ on $P_d(\Ah_E)$ is $P_d(E)$-periodic and smooth; its Fourier expansion on the compact
group $[P_d]$ has, at the character $p\mapsto\beta(p,w)^{-1}$ attached to $w$ in the dual isotropic space of negative degree, the
coefficient $\IVaiiiCT_d(f;w)$ (use $\rho(p)\rho(w)=\beta(p,w)\rho(w)\rho(p)$). The rational $w$ of negative degree represent the
classes modulo degree $\ge0$ once each, and evaluating the expansion at $p=0$ gives the identity; absolute convergence and the bound
follow from \cref{IV:lem:A3isotropic}(b) for the splitting $P_d\oplus(\text{degree }0)\oplus(\text{degree}<0)$. (b)
is the bicharacter identity for $\rho(w')=\beta(\cdot,\cdot)\rho(w'-w)\rho(w)$ with $w'-w\in P_d$, absorbed by the translation
invariance of $dp$. (c) By \cref{IV:lem:A3partIII}(d), $\omega(\gamma,\delta)$ conjugates $\rho(w)$ to $\rho(\delta w\gamma^{-1})$, and
the substitution $p\mapsto\delta p\gamma^{-1}$ preserves $P_d$ and its rational points in both cases (degree is not lowered);
$\theta$ is invariant under the rational pair $(\gamma,\delta)$; in the unipotent case the substitution is $1$ plus a map raising the
degree by one and preserves $dp$. (d) Left invariance: (c) with $\delta\in R_{\IVaiiiY'}(F)$ and
\cref{IV:lem:A3string}(c), then (b). For the characters: by (c) the point $u$ moves $T$ to $Tu^{-1}$, $T(u^{-1}-1)$ has degree $\ge1$,
and (b) gives the factor $\beta(T,Tu^{-1})$, which equals $\overline{\psi_U(u)}$ because $T^\dagger T=\mathfrak e_\IVaiiiY$
(\cref{IV:lem:A3string}(b)) and only the degree-$2$ part of $u-1$ enters the trace; similarly for $u'$ with
$TT^\dagger=\mathfrak e_{\IVaiiiY'}$.
\end{proof}

For a $\psi_U$-equivariant $W$ on $R_\IVaiiiY(\Ah)$ and $\Phi\in\cS$ define the \emph{unfolded function}
\begin{equation}\label{IV:eq:A3sharp}
W^\sharp(h)=\int_{[R_\IVaiiiY]}W(r)\,\IVaiiiCT_T(\Phi)(r,h)\,dr\qquad(h\in G_{V'}(\Ah)),
\end{equation}
the integral over $R_\IVaiiiY(F)\backslash R_\IVaiiiY(\Ah)$ (compact, Part~III) for the fixed Haar measure; the integrand is continuous and
$R_\IVaiiiY(F)$-invariant by \cref{IV:lem:A3CT}(d), the characters of $W$ and of the constant term cancelling on $U^{\ge2}_\IVaiiiY$.

\begin{lemma}[\AnalysisTag{ANA}\enspace twisted integrands]\label{IV:lem:A3twist}
Let $\Gamma$ be a discrete subgroup of a locally compact second countable group $G$, $F$ a continuous left $\Gamma$-invariant
function, integrable on $\Gamma\backslash G$, and suppose $F(uy)=cF(y)$ for some $u\in G$, all $y$, with $|c|=1\ne c$. Then
$\int_{\Gamma\backslash G}F=0$.
\end{lemma}
\begin{proof}
Put $\Delta(s,y)=|F(suy)-cF(sy)|$ and let $H=\{s\in G:\Delta(st,y)=\Delta(t,y)\ \forall t,y\}$, a closed subgroup. It contains $\Gamma$
(left invariance of $F$) and $u$ (since $\Delta(ut,y)=|c|\,\Delta(t,y)$), and for $s\in H$ we get $\Delta(s,y)=\Delta(1,y)=0$, i.e.\
$F(suy)=cF(sy)$. Choose, as in \cref{IV:lem:A3wfd}, a measurable $\beta\ge0$ on $G$ with $\int_H\beta(s^{-1}x)\,ds=1$ for all $x$ (the left action of
the closed subgroup $H$ on $G$ is proper). Then $(x,s)\mapsto sx$ carries $\beta\,dx\otimes ds$ to $dx$, and unfolding in stages gives
$\int_{\Gamma\backslash G}F=\int_G\beta(x)\,I(x)\,dx$ with $I(x)=\int_{\Gamma\backslash H}F(sx)\,ds$, defined for almost every $x$ by Fubini; no invariant measure on $H\backslash G$ is needed. For such $x$, right translation by $u\in H$
induces a map of $\Gamma\backslash H$ multiplying its measure by some $d>0$ (modular function), so $\int_{\Gamma\backslash H}F(sux)\,ds=d\,I(x)$, while
the integrand is $cF(sx)$, giving $cI(x)$. As $c$ is not a positive real, $I(x)=0$, and the integral vanishes.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace one unfolding step]\label{IV:prop:A3unfold}
Let $W$ be $\psi_U$-equivariant on $R_\IVaiiiY(\Ah)$, $\Phi\in\cS$, and $z$ an automorphic, rapidly decreasing function on $G_{V'}(\Ah)$.
\begin{enumerate}[label=(\alph*)]
\item $W^\sharp$ is continuous and left $R_{\IVaiiiY'}(F)$-invariant; for every $h$, the function $\gamma\mapsto W^\sharp(\gamma h)$ on
$R_{\IVaiiiY'}(\Ah)$ is $\psi_{U'}$-equivariant.
\item $W^\sharp z$ is integrable over $R_{\IVaiiiY'}(F)\backslash G_{V'}(\Ah)$, and
\[
\int_{[R_\IVaiiiY]}W(r)\int_{[G_{V'}]}\theta\bigl(\omega(r,h)\Phi\bigr)z(h)\,dh\,dr=\int_{R_{\IVaiiiY'}(F)\backslash G_{V'}(\Ah)}W^\sharp(h)z(h)\,dh .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Continuity is dominated convergence on the compact $[R_\IVaiiiY]$. Invariance and equivariance follow from
\cref{IV:lem:A3CT}(d) applied to the second variable, and from $\iota_{\IVaiiiY'}$-invariance of $\psi_{U'}$.

(b) Fix $h$ and write $\tau_w(r)=W(r)\,\IVaiiiCT_0(\omega(r,h)\Phi;w)$ for the weights $d=0$. Here $P_0$ consists of the maps killing the
vectors of grade $\ge0$, and a class modulo degree $\ge0$ is the restriction of $w$ to the span $V_{>0}$ of the string vectors of
positive grade. By \cref{IV:lem:A3CT}(a), $W(r)\theta(\omega(r,h)\Phi)=\sum_w\tau_w(r)$, and the group $R_\IVaiiiY(F)$ permutes the classes
by $w\mapsto w\gamma^{-1}$ with $\tau_{w\gamma^{-1}}(\gamma r)=\tau_w(r)$ (\cref{IV:lem:A3CT}(c)).

\emph{Step 1: classes that do not survive.} Call $w$ \emph{surviving} if $\beta(Tu,T)=\beta(wu,w)$ for every $u\in U_\IVaiiiY(\Ah)$ with
$u-1$ of degree $\ge2$ and $w(u-1)$ of degree $\ge1$. For such $u$, \cref{IV:lem:A3CT}(b),(c) and the equivariance of $W$ give
$\tau_w(ur)=\frac{\beta(Tu,T)}{\beta(wu,w)}\tau_w(r)$. If $w$ does not survive, some $u$ gives a factor
$c\ne1$ of modulus one. Group the non-surviving classes into $R_\IVaiiiY(F)$-orbits; the sum over one orbit integrates over
$[R_\IVaiiiY]$ to the integral of $\tau_w$ over $\mathrm{Stab}(w)\backslash R_\IVaiiiY(\Ah)$, which vanishes by \cref{IV:lem:A3twist}. The
exchange of sum and integral is justified by the bound in \cref{IV:lem:A3CT}(a), uniform in $r$.

\emph{Step 2: surviving rational classes are translates of agreeing ones.} Let $w$ be rational and surviving. Testing the defining
identity with Eichler transformations $u=1+(\text{rank one})$ built from a vector $v\in V_{>0}$ of grade $\ge2+\IVaiiigr(e_k)$ and a
multiple of the basis vector dual to $e_k$, and using that $\psi$ is non-degenerate, gives $(T^\dagger Tv)_k=(w^\dagger wv)_k$ for all
such $v,k$. Hence $w|_{V_{>0}}$ and $T|_{V_{>0}}$ have the same Gram matrix,
and both are injective: a kernel vector $v$ of $w|_{V_{>0}}$, with its last non-zero coordinate at $e_a$, would give
$0=(w^\dagger wv)_{a+1}=(\mathfrak e_\IVaiiiY v)_{a+1}=\epsilon_a v_a\ne0$ (\cref{IV:lem:A3string}(b)). By Witt's theorem there is
$\delta\in G_{V'}(F)$ with $\delta w=T$ on $V_{>0}$.

Say that a map $w\colon V\to V'$ \emph{agrees with $T$} if $w_{ba}=T_{ba}$ at every entry $(b,a)$ with $\IVaiiigr(a)>0$ and
$\IVaiiigr'(b)<\IVaiiigr(a)$. This condition only involves the columns of positive grade, so it is a condition
on classes modulo degree $\ge0$ (for $d=0$); let $\mathcal C$ be the set of agreeing classes. In particular $\delta w$ agrees with $T$, so the
class of $w$ lies in $\delta^{-1}\mathcal C$. \emph{Claim: if $w$ agrees with $T$, $\gamma\in R_\IVaiiiY$ and $\delta\in G_{V'}$, then $\delta w\gamma$ agrees with
$T$ if and only if $\delta\in R_{\IVaiiiY'}$} (all matrices in rational coordinates). ($\Leftarrow$) Write $\delta w\gamma-T=\delta(w-T)\gamma+(\delta T\gamma-T)$. The last term has degree $\ge0$
(\cref{IV:lem:A3string}(c)), so it vanishes at the entries in question. For the first, $(\delta(w-T)\gamma)_{ba}=\sum\delta_{bb'}(w-T)_{b'a'}\gamma_{a'a}$;
$\gamma$ and $\delta$ do not lower grades, so a non-zero term has $\IVaiiigr(a')\ge\IVaiiigr(a)>0$ and $\IVaiiigr'(b')\le\IVaiiigr'(b)<\IVaiiigr(a)\le\IVaiiigr(a')$,
where $(w-T)_{b'a'}=0$. ($\Rightarrow$) By ($\Leftarrow$) with $\delta=1$, $w'=w\gamma$ agrees with $T$. We show $(\delta-1)_{bk}=0$ for every
string vector $e'_k$ of grade $\ge0$ and every $b$ with $\IVaiiigr'(b)\le\IVaiiigr'(e'_k)$, which is membership in $R_{\IVaiiiY'}$
(the column condition, equivalent to \cref{IV:def:A3grading}(iii) for unitary $\delta$ by \cref{IV:rem:A3column}), by downward induction on $\IVaiiigr'(e'_k)$. Let $a$ be the string vector of $V$ with $Te_a=t_ae'_k$, so
$\IVaiiigr(e_a)=\IVaiiigr'(e'_k)+1>0$ and $t_a\ne0$, and column $a$ of $T$ has its only non-zero entry in row $k$. Both $\delta w'$ and $w'$ agree with $T$ at
$(b,a)$, so $0=((\delta-1)w')_{ba}=\sum_l(\delta-1)_{bl}w'_{la}$. For $\IVaiiigr'(l)>\IVaiiigr'(e'_k)$ the factor $(\delta-1)_{bl}$ vanishes by the
induction hypothesis ($\IVaiiigr'(b)\le\IVaiiigr'(l)$, $l$ a string vector of positive grade); for $\IVaiiigr'(l)\le\IVaiiigr'(e'_k)<\IVaiiigr(e_a)$ we have
$w'_{la}=T_{la}$, which is $t_a$ for $l=k$ and $0$ otherwise. Hence $(\delta-1)_{bk}t_a=0$. This proves the claim.

Consequences: $\mathcal C$ is stable under $w\mapsto w\gamma^{-1}$, $\gamma\in R_\IVaiiiY(F)$, and under $R_{\IVaiiiY'}(F)$; and the map
$(R_{\IVaiiiY'}(F)\delta,\,w)\mapsto\delta^{-1}w$ (with fixed representatives $\delta$) is a bijection from $R_{\IVaiiiY'}(F)\backslash G_{V'}(F)\times\mathcal C$
onto the set of rational translates of $\mathcal C$: it is onto by definition, and if $\delta_1^{-1}w_1=\delta_2^{-1}w_2$ then
$w_2=\delta_2\delta_1^{-1}w_1\in\mathcal C$, so $\delta_2\delta_1^{-1}\in R_{\IVaiiiY'}(F)$ by the claim, the cosets agree, $\delta_1=\delta_2$ and $w_1=w_2$. So the surviving classes lie in $\bigsqcup_{\delta\in R_{\IVaiiiY'}(F)\backslash G_{V'}(F)}\delta^{-1}\mathcal C$, and
the term of $\delta^{-1}w$ at $h$ is the term of $w$ at $\delta h$ (\cref{IV:lem:A3CT}(c) with the rational $\delta$, which does not lower the
weights $d=0$). The complement of the surviving classes in this union is $R_\IVaiiiY(F)$-stable and contributes $0$ by Step~1.

\emph{Step 3: the agreeing classes give $W^\sharp$.} Expand each $\IVaiiiCT_0(f;w)$, $w\in\mathcal C$, once more with the finer weights
$d=\IVaiiigr'$: by \cref{IV:lem:A3CT}(a) applied on the degree-zero part, $\sum_{w\in\mathcal C}\IVaiiiCT_0(f;w)=\sum_{w'\in\mathcal
C'}\IVaiiiCT_{\IVaiiigr'}(f;w')$, where $\mathcal C'$ is the set of classes modulo degree $\ge0$ (for $\IVaiiigr'$) agreeing with $T$ at the
entries $(b,a)$ with $\IVaiiigr(a)>0$ and $\IVaiiigr'(b)<\IVaiiigr(a)$; both sides are the same Fourier coefficient of $f$. Step~1 with $d=\IVaiiigr'$ kills the non-surviving classes of $\mathcal C'$. A surviving class in
$\mathcal C'$ has a representative $w'$ with $w'-T$ of degree $\ge0$: otherwise take an entry $(b,a)$ of $w'-T$ of negative degree with
$\IVaiiigr'(b)$ minimal; the survival identity tested as in Step~2 at the index dual to $b$ shows that the corresponding entry of
$w'^\dagger$ equals that of $T^\dagger$, a contradiction. Hence only the class of $T$ remains, and
the integral over $[R_\IVaiiiY]$ of its term is $W^\sharp(h)$.

\emph{Step 4: collapse.} Steps~1--3 give
$\int_{[R_\IVaiiiY]}W(r)\theta(\omega(r,h)\Phi)\,dr=\sum_{\delta\in R_{\IVaiiiY'}(F)\backslash G_{V'}(F)}W^\sharp(\delta h)$. Multiply by $z(h)$, integrate over $[G_{V'}]$, interchange with the $[R_\IVaiiiY]$-integral and unfold the
sum over $\delta$; this is the identity of (b).

\emph{Estimates and interchanges.} We now justify the interchanges of sums and integrals made in Steps~1--4 and the integrability
statements. Throughout, $\Phi=\Phi_\infty\otimes\Phi_f$ is a pure tensor with $\Phi_\infty$ a polynomial Fock vector and $\Phi_f$ a finite
datum (the general case follows by linearity; all data of \cref{IV:subsec:A3stages} are of this form), $n=\operatorname{rank}V$,
$n'=\operatorname{rank}V'$, $f=\#\Phi$ the number of real places of $F$, and for weights $d$ as above we write
$\tau^d_w(r,h)=W(r)\,\IVaiiiCT_d(\omega(r,h)\Phi;w)$ (so $\tau_w=\tau^0_w(\cdot,h)$).

\emph{Inputs.} (N) We use \cref{IV:lem:A3CT}(a) in the following form: for every
finite datum $\phi_f$ and odd weights $d$ there is $M_d(\phi_f)$ with
\[
\textstyle\sum_w|\IVaiiiCT_d(\phi_\infty\otimes\phi_f;w)|\le M_d(\phi_f)\,\|\phi_\infty\|_1\qquad(\phi_\infty\in X_\infty),
\]
$X_\infty$ and $\|\cdot\|_1$ as in Part~III, \S\xlab{p3:subsec:theta-conv}. Indeed the norm in \cref{IV:lem:A3CT}(a) is that of the model, which is multiplicative on
$\phi_\infty\otimes\phi_f$ (Part~III, Lemma~\xlab{p3:gf:lem:sum}(a)), and on $X_\infty$ it is $\|\cdot\|_1$ times the constant $d\mu_\infty/dy$ (Part~III, proof of
Lemma~\xlab{p3:lem:moderate}); so (N) holds with $M_d(\phi_f)=M_d\,\|\phi_f\|\,d\mu_\infty/dy$. (G) By Part~III, Lemma~\xlab{p3:lem:moderate}(a), the real points act on
$X_\infty$ strongly continuously, with $\|\omega_\infty(y,y')\phi_\infty\|_1\le C_0(\|y\|\,\|y'\|)^{nn'}\|\phi_\infty\|_1$, where $\|y\|=\prod_\tau\|y_\tau\|$.
(F) $\Phi_f$ is fixed by $\omega_f(k,k')$ for $(k,k')$ in an open compact subgroup $K_1\times K_1'$ of $G_{V,f}\times G_{V',f}$ (Part~III,
\S\xlab{p3:subsec:weilrep}); hence for every compact $C\subset G_V(\Ah)\times G_{V'}(\Ah)$ the set $\{\omega_f(c_f)\Phi_f:c\in C\}$ is finite (a
compact set meets finitely many cosets of the open subgroup $K_1\times K'_1$). (C) $[R_\IVaiiiY]$ is compact: $R_\IVaiiiY=U_\IVaiiiY\rtimes\iota_\IVaiiiY\U(X)$
with $U_\IVaiiiY$ unipotent, so $U_\IVaiiiY(F)\backslash U_\IVaiiiY(\Ah)$ is compact (filter $U_\IVaiiiY$ by the degree of $u-1$: the successive quotients are vector groups over $F$, and $\Ah/F$ is compact), and $\U(X)$ is the unitary group of a definite space, so
$[\U(X)]$ is compact (Part~III, Proposition~\xlab{p3:prop:reduction}(d)); the retraction $R_\IVaiiiY\to\U(X)$ of \cref{IV:def:A3grading}(iii)
maps rational points to rational points, so $[R_\IVaiiiY]$ is a fibration over $[\U(X)]$ with fibre $[U_\IVaiiiY]$. In particular there is a compact
$K_R\subset R_\IVaiiiY(\Ah)$ with $R_\IVaiiiY(\Ah)=R_\IVaiiiY(F)K_R$, and $[R_\IVaiiiY]$ has finite volume. (R) \emph{Reduction step.}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace reduction step]\label{IV:gf:reduce}
There are a compact $\Omega\subset G_{V'}(\Ah)$ such that every $h\in G_{V'}(\Ah)$ can be written $\delta h=\varpi\,y$ with $\delta\in G_{V'}(F)$,
$\varpi\in\Omega$ and $y$ a real point ($y_f=1$) with $\|y_\tau\|\le\mathrm{ht}(h)$ at every real place $\tau$; $\mathrm{ht}$ is the height of Part~III,
Proposition~\xlab{p3:prop:reduction}(e).
\end{lemma}
\begin{proof}
Identify $G_{V'}(\Ah)$ with the group $G$ of the space $V'$ of Part~III (frame coordinates, Part~III, Definition~\xlab{p3:def:space}); then
$G_{V'}(F)$ corresponds to $\Gamma_{V'}$, a real point $y$ to an element $(y,1)$ with $y\in G_\infty$, and $\|y_\tau\|$ is the operator norm of the
frame matrix, as in input (G). In these terms the statement is Part~III, Lemma~\xlab{p3:gf:reduce}(b) (halving step, induction and Mahler's
criterion), with $\Omega$ the compact set $C$ there and $\delta=\gamma$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace uniform bound on the terms]\label{IV:gf:termbound}
The terms $\tau^d_w$ satisfy the following bounds.
\begin{enumerate}[label=(\alph*)]
\item For every odd $d$ and every $h\in G_{V'}(\Ah)$ there is $C(h)$ with $\sum_w|\tau^d_w(r,h)|\le C(h)$ for all $r\in R_\IVaiiiY(\Ah)$ (sum over all
classes modulo degree $\ge0$).
\item For $d=0$ there is $C$ with $\sum_w|\tau^0_w(r,h)|\le C\,\mathrm{ht}(h)^{fnn'}$ for all $r\in R_\IVaiiiY(\Ah)$ and $h\in G_{V'}(\Ah)$. If $z$ is
rapidly decreasing, $\sum_w|\tau^0_w(r,h)z(h)|\le C_z$ for all $r,h$.
\end{enumerate}
Each $\tau^d_w$ is continuous in $(r,h)$.
\end{lemma}
\begin{proof}
\emph{Continuity.} By (G) and (F), $(r,h)\mapsto\omega(r,h)\Phi$ is continuous into $X_\infty\otimes\phi_f$ near each point (the finite factor is
locally constant), and by (N) $\IVaiiiCT_d(\cdot\,;w)$ is a continuous linear form on $X_\infty\otimes\phi_f$; $W$ is continuous.

(a) Given $r$, choose $\gamma\in R_\IVaiiiY(F)$ with $\gamma r\in K_R$ (input (C)). By \cref{IV:lem:A3CT}(c) with $(\gamma,\delta)=(\gamma,1)$
(the identity does not lower $d$), $\IVaiiiCT_d(\omega(r,h)\Phi;w)=\IVaiiiCT_d(\omega(\gamma r,h)\Phi;w\gamma^{-1})$, and $W(r)=W(\gamma r)$; as
$w\mapsto w\gamma^{-1}$ permutes the classes,
\[
\textstyle\sum_w|\tau^d_w(r,h)|=|W(\gamma r)|\sum_w|\IVaiiiCT_d(\omega(\gamma r,h)\Phi;w)|.
\]
For $a=\gamma r\in K_R$: $|W(a)|$ is bounded ($W$ continuous, $K_R$ compact); $\omega_f(a_f,h_f)\Phi_f$ lies in a finite set (F); and
$\|\omega_\infty(a_\infty,h_\infty)\Phi_\infty\|_1\le C_0(\|a_\infty\|\|h_\infty\|)^{nn'}\|\Phi_\infty\|_1$ is bounded (G). By (N) the right side is
bounded by a constant depending only on $h$.

(b) Given $r$ and $h$, choose $\gamma$ as in (a) and $\delta,\varpi,y$ as in \cref{IV:gf:reduce}. For $d=0$ every rational $\delta$ is allowed in
\cref{IV:lem:A3CT}(c), so $\IVaiiiCT_0(\omega(r,h)\Phi;w)=\IVaiiiCT_0(\omega(\gamma r,\delta h)\Phi;\delta w\gamma^{-1})$, and as in (a)
\[
\textstyle\sum_w|\tau^0_w(r,h)|=|W(a)|\sum_w|\IVaiiiCT_0(\omega(a,\varpi y)\Phi;w)|,\qquad a=\gamma r\in K_R .
\]
Now $\omega(a,\varpi y)\Phi=\omega_\infty(a_\infty,\varpi_\infty)\omega_\infty(1,y)\Phi_\infty\otimes\omega_f(a_f,\varpi_f)\Phi_f$. The finite factor lies in a
finite set (F, the compact set $K_R\times\Omega$); by (G),
$\|\omega_\infty(a_\infty,\varpi_\infty)\omega_\infty(1,y)\Phi_\infty\|_1\le C_0^2(\|a_\infty\|\|\varpi_\infty\|)^{nn'}\|y\|^{nn'}\|\Phi_\infty\|_1$, with
$\|a_\infty\|,\|\varpi_\infty\|$ bounded on the compact sets and $\|y\|=\prod_\tau\|y_\tau\|\le\mathrm{ht}(h)^f$. With (N) this gives the first bound. If $z$ is rapidly
decreasing, $|z(h)|\mathrm{ht}(h)^{fnn'}$ is bounded (Part~III, \S\xlab{p3:subsec:theta-conv}), which gives the second.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace unfolding a sum over cosets]\label{IV:gf:unfoldsum}
Let $G$ be a locally compact second countable group with a left Haar measure $dg$, $\Gamma_1\subset\Gamma$ discrete subgroups, and quotient
measures defined as in Part~III, Proposition~\xlab{p3:prop:reduction}(a): $\int_{\Gamma\backslash G}H=\int_G\chi H$ for any measurable $\chi\ge0$ with
$\sum_{\gamma\in\Gamma}\chi(\gamma g)=1$, and likewise for $\Gamma_1$. Let $F$ be measurable on $G$ and left $\Gamma_1$-invariant, and put
$F^\Gamma(g)=\sum_{\gamma\in\Gamma_1\backslash\Gamma}F(\gamma g)$. If $\int_{\Gamma\backslash G}\sum_{\gamma\in\Gamma_1\backslash\Gamma}|F(\gamma g)|\,dg<\infty$,
then $F$ is integrable on $\Gamma_1\backslash G$ and $\int_{\Gamma_1\backslash G}F=\int_{\Gamma\backslash G}F^\Gamma$.
\end{lemma}
\begin{proof}
Write $\Gamma=\bigsqcup_ct_c\Gamma_1$ (left cosets) and put $\chi_1(g)=\sum_c\chi(t_cg)$. Then $\sum_{\gamma_1\in\Gamma_1}\chi_1(\gamma_1g)=\sum_{\gamma\in\Gamma}\chi(\gamma g)=1$,
so $\chi_1$ computes the quotient measure of $\Gamma_1\backslash G$. By Tonelli and left invariance of $dg$,
$\int_G\chi_1|F|=\sum_c\int_G\chi(g)|F(t_c^{-1}g)|\,dg=\int_G\chi(g)\sum_c|F(t_c^{-1}g)|\,dg$, and $\{t_c^{-1}\}$ is a set of representatives of
$\Gamma_1\backslash\Gamma$; this is the hypothesis, so $F$ is integrable on $\Gamma_1\backslash G$, and the same computation without absolute values
(Fubini) gives the identity.
\end{proof}

\emph{Step 1, justified.} Fix $h$. By \cref{IV:gf:termbound}(a) and the finiteness of the volume of $[R_\IVaiiiY]$, Tonelli gives
$\sum_w\int_{[R_\IVaiiiY]}|\tau_w(r)|\,dr<\infty$ (the integrand of each term is $R_\IVaiiiY(F)$-invariant as a sum over an orbit; more precisely the
function $r\mapsto\sum_{w\in S}|\tau_w(r)|$ is $R_\IVaiiiY(F)$-invariant for every $R_\IVaiiiY(F)$-stable set $S$ of classes, and bounded). Hence the
integral over $[R_\IVaiiiY]$ of $\sum_w\tau_w$ may be computed separately on any partition of the classes into $R_\IVaiiiY(F)$-stable sets, and on each
such set orbit by orbit, with absolutely convergent sums. For one orbit $\{w_0\gamma^{-1}\}$, with $\Gamma_1=\mathrm{Stab}(w_0)\subset\Gamma=R_\IVaiiiY(F)$,
the identity $\tau_{w\gamma^{-1}}(\gamma r)=\tau_w(r)$ gives $\sum_{w\in\text{orbit}}\tau_w(r)=\sum_{\gamma\in\Gamma_1\backslash\Gamma}\tau_{w_0}(\gamma r)$.
\cref{IV:gf:unfoldsum} (for $G=R_\IVaiiiY(\Ah)$) applies, the hypothesis being the bound just
proved; so $\tau_{w_0}$ is integrable on $\mathrm{Stab}(w_0)\backslash R_\IVaiiiY(\Ah)$, continuous and left $\mathrm{Stab}(w_0)$-invariant, which are the
hypotheses of \cref{IV:lem:A3twist}, and the orbit integral equals $\int_{\mathrm{Stab}(w_0)\backslash R_\IVaiiiY(\Ah)}\tau_{w_0}=0$ for a non-surviving orbit.
The same applies verbatim with the weights $d=\IVaiiigr'$ in Step~3, by \cref{IV:gf:termbound}(a) for $d=\IVaiiigr'$.

\emph{Steps 2--3, justified.} All rearrangements of the sum over classes in Steps~2 and~3 (grouping into the translates $\delta^{-1}\mathcal C$ and
expanding each $\IVaiiiCT_0(f;w)$, $w\in\mathcal C$, by \cref{IV:lem:A3CT}(a) on the degree-zero part) are rearrangements of absolutely convergent
series, by \cref{IV:gf:termbound}(a) (for $d=0$ and $d=\IVaiiigr'$), uniformly in $r$; so the sums may be integrated term by term over $[R_\IVaiiiY]$. In
particular, for every $h$ and every $\delta\in G_{V'}(F)$,
\begin{equation}\label{IV:gf:eq:sharpbound}
|W^\sharp(\delta h)|=\Bigl|\int_{[R_\IVaiiiY]}\sum_{w\in\mathcal C}\tau_w(r,\delta h)\,dr\Bigr|\le\int_{[R_\IVaiiiY]}\sum_{w\in\delta^{-1}\mathcal C}|\tau_w(r,h)|\,dr ,
\end{equation}
using that the term of $\delta^{-1}w$ at $h$ is the term of $w$ at $\delta h$ (\cref{IV:lem:A3CT}(c)).

\emph{Step 4, justified.} Let $z$ be automorphic and rapidly decreasing. (i) \emph{Exchange of $dr$ and $dh$.} By \cref{IV:lem:A3CT}(a) (with $d=0$),
$|W(r)\theta(\omega(r,h)\Phi)z(h)|\le\sum_w|\tau^0_w(r,h)z(h)|\le C_z$ (\cref{IV:gf:termbound}(b)), and $[R_\IVaiiiY]\times[G_{V'}]$ has finite
volume (input (C) and Part~III, Proposition~\xlab{p3:prop:reduction}(c)); the integrand is continuous. By Fubini the left side of (b) equals
$\int_{[G_{V'}]}\bigl(\int_{[R_\IVaiiiY]}W(r)\theta(\omega(r,h)\Phi)dr\bigr)z(h)\,dh=\int_{[G_{V'}]}\sum_{\delta}W^\sharp(\delta h)z(h)\,dh$, the sum over
$\delta\in R_{\IVaiiiY'}(F)\backslash G_{V'}(F)$, by Steps~1--3. (ii) \emph{Unfolding.} The translates $\delta^{-1}\mathcal C$ for distinct cosets are disjoint
(Step~2), so by \eqref{IV:gf:eq:sharpbound} and \cref{IV:gf:termbound}(b)
\[
\textstyle\sum_\delta|W^\sharp(\delta h)z(h)|\le\int_{[R_\IVaiiiY]}\sum_w|\tau^0_w(r,h)z(h)|\,dr\le C_z\,\mathrm{vol}([R_\IVaiiiY])
\]
for all $h$. As $[G_{V'}]$ has finite volume, \cref{IV:gf:unfoldsum} (for $G=G_{V'}(\Ah)$, $\Gamma=G_{V'}(F)$, $\Gamma_1=R_{\IVaiiiY'}(F)$ and the
continuous, left $R_{\IVaiiiY'}(F)$-invariant function $W^\sharp z$, \cref{IV:prop:A3unfold}(a)) shows that $W^\sharp z$ is integrable over
$R_{\IVaiiiY'}(F)\backslash G_{V'}(\Ah)$ and that $\int_{[G_{V'}]}\sum_\delta W^\sharp(\delta h)z(h)\,dh=\int_{R_{\IVaiiiY'}(F)\backslash G_{V'}(\Ah)}W^\sharp z$
(here $z(\delta h)=z(h)$). This is (b).
 \end{proof}

\subsection{The functions of the iterated unfolding}\label{IV:subsec:A3stages}
Fix $\vartheta$, $t$, $\varphi\in S_0$, and \emph{outer variables} $g_k=(\xi_k,y_k)\in G_{Y_k}(\Ah)$ ($k\ge0$), with archimedean part
$\xi_k$ and finite part $y_k$. Define functions $\cW^{\mathrm{on}}_k$ on $R_k(\Ah)$ ($k\le m-1$) and $\cW_{k+1}$ on $G_{Y_{k+1}}(\Ah)$
recursively:
\begin{equation}\label{IV:eq:A3stages}
\cW^{\mathrm{on}}_0=\cW_\varphi,\qquad \cW_{k+1}=\bigl(\cW^{\mathrm{on}}_k\bigr)^\sharp\ \text{for }\Phi=\omega_{\vartheta,k}(g_k,1)\Phi_{\vartheta,k},
\qquad \cW^{\mathrm{on}}_{k+1}(\gamma)=\cW_{k+1}(\gamma g_{k+1}),
\end{equation}
the unfolded function \eqref{IV:eq:A3sharp} being taken for $\IVaiiiY=\IVaiiiY_k$, $\IVaiiiY'=\IVaiiiY_{k+1}$ (for $k+1\le m-1$) and for $\IVaiiiY'$ the
last grading of $Y_m$ when $k+1=m$. By \cref{IV:prop:A3unfold}(a) and induction each $\cW^{\mathrm{on}}_k$ is $\psi_{U_k}$-equivariant;
$\cW_{k+1}$ depends only on $g_0,\dots,g_k$. For a conjugate form $z$ on $Y_{k+1}$ put
\[
\Xi_{k+1}(z)=\Xi_{k+1}(\vartheta,\varphi,(g_i);z)=\int_{R_{k+1}(F)\backslash G_{Y_{k+1}}(\Ah)}\cW_{k+1}(h)\,z(h)\,dh,
\]
with $R_m=G_{Y_m}$ (empty string).

\begin{lemma}[\AnalysisTag{ANA}\enspace one step of the chain]\label{IV:lem:A3step}
For $k\le m-1$ and $z$ a conjugate form on $Y_{k+1}$:
$\displaystyle\int_{[R_k]}\cW^{\mathrm{on}}_k(r)\,\Theta^*_{\vartheta,k+1}z(rg_k)\,dr=[K_0:K_{Y_k}(\vartheta)]\;\Xi_{k+1}(z)$,
and the integral defining $\Xi_{k+1}$ converges absolutely.
\end{lemma}
\begin{proof}
Insert \eqref{IV:eq:A3descent}; $\omega_{\vartheta,k}(rg_k,h)\Phi_{\vartheta,k}=\omega_{\vartheta,k}(r,h)\Phi$ with $\Phi$ as in
\eqref{IV:eq:A3stages}; $z$ is rapidly decreasing (\cref{IV:lem:A3partIII}(b)); apply \cref{IV:prop:A3unfold}(b).
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace the base step]\label{IV:lem:A3base}
Let $z$ be a conjugate form on $Y_1$, $g$ an archimedean point of $G_{Y_0}$, and $\Omega_0$ the (finite) set of classes modulo
$K_{Y_0}(\vartheta)$ of the elements of $K(\pi_M)$. Then
\[
\int_{[G_{Y_1}]}z\cdot\Theta_{\vartheta,1}(\Pc_{g,t}\varphi)=[K_0:K(\pi_M)]\sum_{c\in\Omega_0}\Xi_1\bigl(\vartheta,\varphi,(g_0,g_1,\dots);z\bigr),
\qquad g_0=(g,c),\ g_i=1\ (i\ge1).
\]
\end{lemma}
\begin{proof}
Put $J=K_{Y_0}(\vartheta)$ and $z'=\Theta^*_{\vartheta,1}z$, a conjugate form on $Y_0$, right $J$-invariant (\cref{IV:lem:A3partIII}(a),(c)).
By the adjunction, the left side is $\int_{[G_{Y_0}]}z'\cdot\Pc\varphi$. Let $\tilde z=\sum_{c\in K(\pi_M)/J}z'(\cdot\,c)$; it is right
$K(\pi_M)$-invariant and $\int z'\,\Pc\varphi=[K(\pi_M):J]^{-1}\int\tilde z\,\Pc\varphi$ because $\Pc\varphi$ has level $K(\pi_M)$. Now
$\overline{\tilde z}$ lies in $\mathcal A_\varsigma(Y_0)$, so by the defining property of $\Pc$ (Part~III, Definition~\xlab{p3:def:P} and Lemma~\xlab{p3:lem:Pprops}(c)),
$\int\tilde z\,\Pc\varphi=\langle\overline{\tilde z},\Pc\varphi\rangle=\sum_c\int_{[R_0]}\cW_\varphi(r)z'(r(g,c))\,dr$. The classes $K(\pi_M)/J$ are the elements of $\Omega_0$. Each term is
$[K_0:J]\,\Xi_1$ by \cref{IV:lem:A3step} with $k=0$, $g_0=(g,c)$; and $[K_0:J]=[K_0:K(\pi_M)][K(\pi_M):J]$.
\end{proof}

\subsection{Two steps: the definite double lift}\label{IV:subsec:A3double}
\emph{Pairs of edges.} For $i\le\varrho$ consider the three graded spaces $V=Y_{2i}$, $V'=Y_{2i+1}$, $V''=Y_{2i+2}$, with strings of
lengths $s=m-1-2i$ (odd), $s-1$ and $s-2$ (for $i=\varrho$: $s=1$ and $V',V''$ have no string). Let $V^-$ be $V$ with the form negated.
All grades on $V^-\oplus V''$ are even, and its grade-zero part $Z$ is $X_{2i}^-\oplus X_{2i+2}\oplus H$ with one hyperbolic plane $H$
spanned by the middle vectors $z\in V$, $z''\in V''$ for $i<\varrho$ (they have norms $N$ in $V^-$ and $-N$ in $V''$); for $i=\varrho$
it is $X_{2\varrho}^-\oplus(Y_m\oplus\langle\pi^{-1}z\rangle)=X_{2\varrho}^-\oplus X_m$, the vector $\pi^{-1}z$ having norm $N/(\pi\bar\pi)=1$
in $V^-$ and being adjoined to $Y_m$ as the last basis vector of $X_m$. We write
$\iota''$ for the embedding of the definite part of the grading of $V''$ (all of $X_{2i+2}$ for $i<\varrho$; $Y_m$ for $i=\varrho$) and
$\mathrm{emb}$ for the embedding of the same group in $\U(X_{2i+2})$ (the identity, resp.\ $k\mapsto\operatorname{diag}(k,1)$).
Let $S_i=(T_{2i}^\dagger,T_{2i+1})\colon V'\to V^-\oplus V''$ be the \emph{stacked string map} ($T_{2\varrho+1}=0$). The maps
$V'\to V^-\oplus V''$ of degree $0$ for the grades $(\IVaiiigr\oplus\IVaiiigr'',\IVaiiigr')$ are $\Hom(X',Z)$, and $\Hom(V',V^-\oplus V'')$ has a
Witt splitting $\mathcal D_i$ that first removes the maps of non-zero degree and then the maps into an isotropic half of $H$; its
complement is $\Hom(X_{2i+1},X_{2i}^-\oplus X_{2i+2})=\overline{\Hom(X_{2i},X_{2i+1})}\oplus\Hom(X_{2i+1},X_{2i+2})$.

\begin{definition}[finite evaluation of a pair of edges]\label{IV:def:A3ev}
For finite data $\Phi$ on $\Hom(Y_{2i},Y_{2i+1})$ and $\Phi'$ on $\Hom(Y_{2i+1},Y_{2i+2})$ (elements of the span of the finite Heisenberg
translates of the vacuum), let $\Phi\boxtimes\Phi'$ be the joined datum on $\Hom(V',V^-\oplus V'')$. The \emph{finite evaluation}
$\IVaiiiev_i(\Phi\boxtimes\Phi')$ is the finite part of the zero term along $\mathcal D_i$ of $\rho_f(\alpha^{-1}S_i)(\Phi\boxtimes\Phi')$, where, as fixed in
\cref{IV:subsec:notation}, $\rho_f(\alpha^{-1}S_i)=\mathsf H(\alpha^{-1}x_f''^{-1}S_{i,f}\,x_f')$ with $x'_f$, $x''_f$ the finite frames of $V'$ and of $V^-\oplus V''$ (the latter is $\operatorname{diag}(s\,x_V,x_{V''})$, $s=\bar\nu\bar\alpha\alpha^{-1}$, as fixed in
\ref{IV:gf:ev:I5}) (the argument of
$\mathsf H$ is the frame coordinate of $S_i$, multiplied by $\alpha^{-1}$), read as a
tensor in $\cS_f(\Hom(X_{2i},X_{2i+1}))\otimes\cS_f(\Hom(X_{2i+1},X_{2i+2}))$.
For finite points $y=(y_k)$ of the $G_{Y_k}$ put $\Upsilon^y_{\vartheta,k}=\omega_{\vartheta,k}(y_k,y_{k+1})\Upsilon_{\vartheta,k}$ and define the
\emph{evaluated datum}
\begin{gather*}
\mathrm{ev}_{\vartheta,i}(y)=\IVaiiiev_i\bigl(\Upsilon^y_{\vartheta,2i}\boxtimes\Upsilon^y_{\vartheta,2i+1}\bigr),\\
\mathrm{ev}_\vartheta(y)=\bigotimes_{i\le\varrho}\mathrm{ev}_{\vartheta,i}(y)\in\textstyle\bigotimes_{i\le\varrho}\bigl(\cS_f(\Hom(X_{2i},X_{2i+1}))\otimes
\cS_f(\Hom(X_{2i+1},X_{2i+2}))\bigr).
\end{gather*}
\end{definition}

For a tensor $\Phi^\otimes$ of finite data for the chain $X_0\to\dots\to X_m$ grouped by pairs, $\mathcal L_\vartheta(\Phi^\otimes)$ denotes
the chain of the $m$ definite lifts of \cref{IV:def:chain}(v) with these data (extended linearly), and $\mathcal L^{(i)}_\vartheta$ the
chain of the first $i$ pairs.

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace double step]\label{IV:prop:A3double}
Let $i\le\varrho$, fix archimedean points $\xi_{2i},\xi_{2i+1}$ and $x$ of $G_{Y_{2i}},G_{Y_{2i+1}},G_{Y_{2i+2}}$, and a linear form $l$ on
$W_\lambda(X_{2i})$. There is a linear form $l''$ on $W_\lambda(X_{2i+2})$, independent of $\vartheta,t,\varphi$, the finite points $y$ and
$\psi$, such that: if $\cW^{\mathrm{on}}_{2i}=\cW_{l,\psi}$ for an algebraic form $\psi$ on $X_{2i}$ of weight $(\lambda,\mathsf e_{2i})$, then for all
$k$ in the definite group of the grading of $Y_{2i+2}$,
\[
\cW_{2i+2}\bigl(\iota''(k)\,(x,y_{2i+2})\bigr)=l''\Bigl(\rho\bigl(\mathrm{emb}(k)_\infty^{-1}\bigr)\,
\bigl(L_{2i+1}L_{2i}\psi\bigr)\bigl(\mathrm{emb}(k)_f\bigr)\Bigr),
\]
where $L_{2i+1}L_{2i}$ is the definite double lift with finite datum $\mathrm{ev}_{\vartheta,i}(y)$, here $g_{2i+2}=(x,y_{2i+2})$.
\end{proposition}
\begin{proof}
Write $W=\cW^{\mathrm{on}}_{2i}$, $f=\omega_{\vartheta,2i}(g_{2i},g_{2i+1})\Phi_{\vartheta,2i}$, $f'=\omega_{\vartheta,2i+1}(g_{2i+1},1)\Phi_{\vartheta,2i+1}$.
Unwinding \eqref{IV:eq:A3stages} (with $\cW^{\mathrm{on}}_{2i+1}(r)=\cW_{2i+1}(rg_{2i+1})$, so that the first constant term is taken at $(g,rg_{2i+1})$ for the datum
$\omega_{\vartheta,2i}(g_{2i},1)\Phi_{\vartheta,2i}$, i.e.\ at $(g,r)$ for $f$),
\[
\cW_{2i+2}(h)=\int_{[R_{2i+1}]}\int_{[R_{2i}]}W(g)\,\IVaiiiCT_{T_{2i}}(f)(g,r)\,\IVaiiiCT_{T_{2i+1}}(f')(r,h)\,dg\,dr ,\qquad h=\iota''(k)(x,y_{2i+2}).
\]
\emph{(1) Product of constant terms.} There is $\zeta\ne0$ with $\theta(F\boxtimes F')=\zeta\,\theta(F)\theta(F')$ for all data (the join
is the tensor product of the two models, the adjoint on the first factor accounting for $V^-$; \cref{IV:gf:join}). The maps $V'\to
V^-\oplus V''$ of positive degree are exactly the pairs $(a^\dagger,a')$ with $a\colon V\to V'$, $a'\colon V'\to V''$ of positive degree;
hence the product of the two constant terms (at $w$ and $w'$) is $\zeta^{-1}\int_{[P_+]}\theta(\rho(p)\rho(w^\dagger,w')(F\boxtimes F'))\,dp$, $P_+$ the maps of positive degree (no frame of the degree-zero part is used).

\emph{(2) The unipotent integrals.} Write $g=u\,\iota_{2i}(b)$ and $r=n\,\iota_{2i+1}(a)$. Over $u\in[U_{2i}]$ the integrand is
invariant ($s$ odd, so $U=U^{\ge2}$, and the characters of $W$ and of the constant term cancel, \cref{IV:lem:A3CT}(d)). Over
$n\in[U_{2i+1}]$: by \cref{IV:lem:A3CT}(c) the point $n$ moves into the frequencies, and $S_i(n-1)$ is the sum of a map of positive degree
and a map of degree $0$ sending $X'$ into an isotropic half of $H$ with matrix $c$ times the grade-one rows of $n-1$. As $n$ runs over $[U_{2i+1}]$ these rows run over $[\Ah_E^{H\times X'}]$, so the mean over $n$
turns this integral into the integral over $[I]$ in the argument above, which is $\theta_{W_{00}}$ of the zero term along $\mathcal D_i$ (\cref{IV:lem:A3isotropic}(a), frame $F_0$ of $W_{00}$). With the constants $\kappa,\kappa'$ of the
two Haar measures (the integral over $[R]$ is a fixed multiple of the integral over $[\U(X)]$ of the means over the unipotent
part), we obtain
\begin{gather*}
\cW_{2i+2}(h)=\int_{[\U(X_{2i})]}W(\iota_{2i}b)\Bigl(\zeta^{-1}\kappa\kappa'\int_{[\U(X_{2i+1})]}\theta\bigl(\omega(b,a,\mathrm{emb}\,k)\,
\Xi\bigr)\,da\Bigr)db,\\ \Xi=\mathcal Z_{\mathcal D_i}\rho(S_i)\bigl(f\boxtimes\omega_{\vartheta,2i+1}(1,(x,y_{2i+2}))f'\bigr),
\end{gather*}
with $\omega$ the joint Weil action of $\U(X_{2i})\times\U(X_{2i+1})\times\U(X_{2i+2})$ normalised by the two lift characters; that the
zero term along $\mathcal D_i$ intertwines the action of the three definite groups with this joint action is \cref{IV:lem:A3isotropic}(c)
for the stabiliser of the isotropic part (the elements of the three definite groups act on $\mathcal D_i$ with determinants that are products of powers of
determinants of unitary elements and their conjugate inverses, hence of norm one, as (c) requires).

\emph{(3) Real and finite factors.} All operations act separately on the archimedean factor and on the finite factor (in the sense of Part~III,
Corollary~\xlab{p3:gf:cor:factor}, with $S$ the archimedean places). The data are pure tensors: $\Phi_{\vartheta,k}=\Phi_{\infty,k}\otimes\Upsilon_{\vartheta,k}$ with
$\Phi_{\infty,k}$ the joint harmonic, a polynomial Fock vector, hence in $X_\infty$; the Weil operator of an adelic point $g_\infty g_f$ is
$\omega_\infty(g_\infty)\otimes\omega_f(g_f)$ on pure tensors (ibid.), and the characters are scalars, products of their archimedean and finite components, the archimedean ones
depending only on the weights, which do not depend on $\vartheta$. So $f=f_\infty\otimes\Upsilon^y_{\vartheta,2i}$ and
$\omega_{\vartheta,2i+1}(1,(x,y_{2i+2}))f'=f'_\infty\otimes\Upsilon^y_{\vartheta,2i+1}$, with $f_\infty$, $f'_\infty$ in $X_\infty$ (Part~III, Lemma~\xlab{p3:lem:moderate}(a)) depending
only on $\xi_{2i},\xi_{2i+1},x$. The join is the tensor product of Part~III, Lemma~\xlab{p3:gf:lem:sum}, after composition with the adjoint coordinate map,
which acts place by place (\cref{IV:gf:join}, proof); so $(f_\infty\otimes\Upsilon)\boxtimes(f'_\infty\otimes\Upsilon')=(f_\infty\boxtimes f'_\infty)\otimes(\Upsilon\boxtimes\Upsilon')$
as functions. For the rational $S_i$, $\rho(S_i)=\rho_\infty(S_i)\otimes\rho_f(S_i)$, and $\rho_f(S_i)$ is $c_i\,\rho_f(\alpha^{-1}S_i)$ for a constant $c_i$ of modulus one
depending only on $S_i$ (\cref{IV:subsec:notation}). By \cref{IV:gf:zeroterm:fact}(a) for $\mathcal D_i$ (whose middle space $W_{00}=\Hom(X_{2i+1},X_{2i}^-\oplus X_{2i+2})$
carries the frame fixed above),
\[
\Xi=v\otimes\mathcal Z_f\bigl(\rho_f(\alpha^{-1}S_i)(\Upsilon^y_{\vartheta,2i}\boxtimes\Upsilon^y_{\vartheta,2i+1})\bigr),\qquad
v=c_i\,Z_\infty\bigl(\rho_\infty(S_i)(f_\infty\boxtimes f'_\infty)\bigr)\in X_\infty(W_{00}),
\]
(with $Z_\infty$ the partner, in \cref{IV:gf:zeroterm:fact}(b), of the normalisation of $\mathcal Z_f$ fixed above)
with $\|v\|_1\le C\|\rho_\infty(S_i)(f_\infty\boxtimes f'_\infty)\|_1$, and the finite factor is $\mathrm{ev}_{\vartheta,i}(y)$, read through the join $\boxtimes_0$ of $(X_{2i},X_{2i+1},X_{2i+2})$
(\cref{IV:def:A3ev}; the finite zero-term construction). Hence $\Xi=v\otimes\mathrm{ev}_{\vartheta,i}(y)$ with an archimedean Fock vector $v\in X_\infty$ depending
only on $\xi_{2i},\xi_{2i+1},x$.

\emph{(4) The definite seesaw.} Since $W(\iota_{2i}b)=l(\rho(b_\infty^{-1})\psi(b_f))$, \cref{IV:lem:A3fock}(b) with
$u=\zeta^{-1}\kappa\kappa'v$ gives the linear form $l''$.

\emph{Verification of Steps (1)--(2).} We fix $i\le\varrho$ and write $V,V',V''$, $s$ (odd), $T=T_{2i}$, $T'=T_{2i+1}$ (for $i=\varrho$,
$T'=0$), $c$ the common constant of the gradings, $\IVaiiigr,\IVaiiigr',\IVaiiigr''$ the grades, $\mathcal W=V^-\oplus V''$ graded by
$\IVaiiigr\oplus\IVaiiigr''$ (all even), and $n,n',n''$, $n_X,n_{X'},n_{X''}$ for the ranks of $V,V',V''$, $X=X_{2i}$, $X'=X_{2i+1}$,
$X''=X_{2i+2}$ (for $i=\varrho$: $X''=X_m$, $n''=n_{X''}-1$). By \cref{IV:def:A3grading}, the Gram matrix of a graded space pairs grade $g$
only with grade $-g$, and $X$ only with $X$.

\emph{(a) The Witt splitting $\mathcal D_i$.} A map $w\colon V'\to\mathcal W$ has degree $\IVaiiigr_{\mathcal W}(p)-\IVaiiigr'(q)$ at the entry
$(p,q)$. Since $s-1$ is even, the grades $\IVaiiigr'$ of the string of $V'$ are odd, while those of $\mathcal W$ are even; hence degree $0$ occurs
only for $q\in X'$ and $p$ in the grade-zero part $Z$ of $\mathcal W$, and the maps of degree $0$ are $\Hom(X',Z)$. Let $P_+$ ($P_-$) be the maps of
positive (negative) degree. For the Hermitian form $\langle w,w'\rangle=\operatorname{tr}(w^*w')$ of $\Hom(V',\mathcal W)$ an entry of degree $d$ pairs
only with entries of degree $-d$, so $P_\pm$ are isotropic, in duality, and $P_+^\perp=P_+\oplus\Hom(X',Z)$. The space $Z$ is:
\begin{itemize}
\item for $i<\varrho$ ($s\ge3$): $X^-\oplus X''\oplus H$, where $H$ is spanned by the middle vectors $z\in V$, $z''\in V''$; in $\mathcal W$,
$\langle z,z\rangle=N$ (the form of $V$ negated) and $\langle z'',z''\rangle=-N$, so $\ell=E(z+z'')$ and $\ell'=E(z-z'')/(2N)$ are isotropic with
$\langle(z-z'')/(2N),z+z''\rangle=1$: $H$ is a hyperbolic plane;
\item for $i=\varrho$ ($s=1$, $V'=X'$, $V''=Y_m$ with empty string): $X^-\oplus Y_m\oplus Ez$, and $\pi_N^{-1}z$ has norm $N/(\pi_N\bar\pi_N)=1$ in $V^-$;
adjoining it to $Y_m$ as last basis vector gives $Z=X^-\oplus X_m$ isometrically, and $Y_m\subset X_m$ is the span of the first $n_m-1$ vectors.
We put $\ell=0$ in this case.
\end{itemize}
Put $I=P_+\oplus\Hom(X',\ell)$ and $I^\vee=P_-\oplus\Hom(X',\ell')$ ($\ell'=0$ for $i=\varrho$). Both are isotropic ($\Hom(X',\ell)$ is isotropic as
$\ell$ is, and it is orthogonal to $P_+$ by degree), they are in duality, and $I^\perp\cap(I^\vee)^\perp=\Hom(X',X^-\oplus X'')=:W_{00}$. This is the
Witt splitting $\Hom(V',\mathcal W)=I\oplus W_{00}\oplus I^\vee$ called $\mathcal D_i$; by definition $\mathcal Z_{\mathcal D_i}$ is the zero term along
$I$ (\cref{IV:lem:A3isotropic}(a)), so that for $G\in\cS(\Hom(V',\mathcal W))$
\begin{equation}\label{IV:gf:eq:ZD}
\theta_{W_{00}}\bigl(\mathcal Z_{\mathcal D_i}G\bigr)=\int_{[I]}\theta(\rho(p)G)\,dp=\int_{[\Hom(X',\ell)]}\int_{[P_+]}\theta(\rho(p_+)\rho(v)G)\,dp_+\,dv ,
\end{equation}
the last equality because $[I]=[P_+]\times[\Hom(X',\ell)]$ (probability measures) and $\rho(p_++v)=\rho(p_+)\rho(v)$, the bicharacter
$\beta(p_+,v)=\psi(\frac12\Tr_{E/F}\Tr(\jmath v^\dagger p_+))$ being $1$ ($\langle v,p_+\rangle=0$ by degree).

\emph{(b) The stacked string map is isotropic and of degree $-1$.} $S=S_i=(T^\dagger,T')$. Both $T$ and $T^\dagger$ lower grades by one
(\cref{IV:lem:A3string}(a), and $T^\dagger e'_b$ is a multiple of $e_{b+1}$), as does $T'$; so $S$ has degree $-1$. Its adjoint for the form of $\mathcal W$ is
$S^\dagger(v,v'')=-Tv+T'^\dagger v''$ (the form of $V^-$ is negated), hence $S^\dagger S=-TT^\dagger+T'^\dagger T'=-\mathfrak e_{\IVaiiiY'}+\mathfrak e_{\IVaiiiY'}=0$
by \cref{IV:lem:A3string}(b) (for $i=\varrho$ both terms vanish: $V'$ has no string). Consequently $\beta(S,w)=\beta(w,S)=1$ for every $w$ of the form
$S\,m$, $m\in\operatorname{End}(V')$, since $(Sm)^\dagger S=m^\dagger S^\dagger S=0$.

\emph{(c) The decomposition of $S(n-1)$.} Let $n\in U_{\IVaiiiY'}(\Ah)$; $n-1$ has degree $\ge1$, so $S(n-1)$ has degree $\ge0$: $S(n-1)=y_+(n)+y_0(n)$
with $y_+(n)\in P_+$ and $y_0(n)\in\Hom(X',Z)$ its degree-zero part. An entry $(p,x)$, $x\in X'$, of degree zero comes from
$\sum_lS_{pl}(n-1)_{lx}$ with $\IVaiiigr'(l)=1$ ($S$ lowers by exactly one, $n-1$ raises by at least one). For $i=\varrho$ there is no vector of grade
one and $y_0(n)=0$. For $i<\varrho$ the only vector of grade one is $e'_\beta$, $\beta=(s-3)/2$, and we compute $Se'_\beta$: by
\cref{IV:def:A3string} (string of even length $s-1$, $\IVaiiigr'(e'_\beta)>0$), $T'e'_\beta=c\,z''$; and $T^\dagger e'_\beta=\mu z$ with
$\mu$ determined by $\langle e_a,T^\dagger e'_\beta\rangle_V=\langle Te_a,e'_\beta\rangle_{V'}$ for the middle index $a=(s-1)/2$ (the only $a$ with
$a+\beta=s-2$): $Te_a=-Nc\,e'_a$, so the right side is $-N\bar c=-Nc$, while the left side is $\mu\langle z,z\rangle_V=-N\mu$; so $\mu=c$. Hence
$Se'_\beta=c(z+z'')$ and
\begin{equation}\label{IV:gf:eq:y0}
y_0(n)=c\,(z+z'')\otimes\phi(n),\qquad\phi(n)=\bigl((n-1)_{\beta x}\bigr)_{x\in X'}\in\Ah_E^{X'},
\end{equation}
i.e.\ $y_0(n)x=c\,(n-1)_{\beta x}(z+z'')$, a map into $\ell$: $y_0(n)\in\Hom(X',\ell)$.

\emph{(d) The grade-one row is a surjective homomorphism.} $\phi\colon U_{\IVaiiiY'}(\Ah)\to\Ah_E^{X'}$ is continuous and additive: in
$(nn'-1)=(n-1)+(n'-1)+(n-1)(n'-1)$ the last term has no entry at $(\beta,x)$, since $(n'-1)_{lx}\ne0$ needs $\IVaiiigr'(l)\ge1$ and then
$(n-1)_{\beta l}\ne0$ needs $1\ge\IVaiiigr'(l)+1$. It maps rational points to $E^{X'}$, and it is onto, also on rational points: for $u\in X'\otimes\Ah_E$
(resp.\ $X'$) let $e=e'_\beta$ (isotropic, orthogonal to $X'$) and define the Eichler transformation
$n_u(v)=v+\langle e,v\rangle u-\langle u,v\rangle e-\tfrac12\langle u,u\rangle\langle e,v\rangle e$ (forms conjugate-linear in the first variable).
Expanding $\langle n_uv,n_uv'\rangle$, all new terms cancel because $\langle e,e\rangle=\langle e,u\rangle=0$ and $-\frac12\langle u,u\rangle$ has real part
$-\frac12\langle u,u\rangle$; so $n_u$ is unitary. $n_u-1$ maps the dual vector of $e$ (grade $-1$) into $Eu+Ee$ (grades $0,1$), $X'$ into $Ee$, and
kills all other basis vectors; so $n_u\in U_{\IVaiiiY'}$, and $\phi(n_u)=(-\langle u,x\rangle)_{x\in X'}$ runs over all of $\Ah_E^{X'}$. Hence $\phi$
induces a map $[U_{\IVaiiiY'}]\to(\Ah_E/E)^{X'}$, and the image of the invariant probability measure of $[U_{\IVaiiiY'}]$ (invariant under right
translation, $U_{\IVaiiiY'}(\Ah)$ being nilpotent, hence unimodular) is a probability measure invariant under all translations
$\phi(m)$, $m\in U_{\IVaiiiY'}(\Ah)$, i.e.\ under all of $\Ah_E^{X'}$: it is the Haar probability measure. So for every continuous $E^{X'}$-periodic
function $\Psi$ on $\Ah_E^{X'}$,
\begin{equation}\label{IV:gf:eq:mean}
\int_{[U_{\IVaiiiY'}]}\Psi(\phi(n))\,dn=\int_{(\Ah_E/E)^{X'}}\Psi(v)\,dv .
\end{equation}

\emph{(e) Integrals over the Bessel quotients.} For a grading with Bessel group $R=U\rtimes\iota\U(X)$ and $F$ continuous and left
$R(F)$-invariant on $R(\Ah)$,
\begin{equation}\label{IV:gf:eq:fibre}
\int_{[R]}F=\kappa_R\int_{[\U(X)]}\int_{[U]}F(u\,\iota(b))\,du\,db
\end{equation}
($du$, $db$ probability measures) with $\kappa_R>0$ depending only on the fixed Haar measures. Indeed $R(\Ah)=U(\Ah)\rtimes\iota\U(X)(\Ah)$ and
$R(F)=U(F)\rtimes\iota\U(X)(F)$ (the retraction of \cref{IV:def:A3grading}(iii) maps rational points to rational points); conjugation by $\U(X)(\Ah)$
preserves the Haar measure of $U(\Ah)$, because it scales it by $|\chi(b)|_{\Ah}$ for the $F$-rational character $\chi=\det\operatorname{Ad}|_{\operatorname{Lie}U}$
of $\U(X)$, which is trivial ($\U(X)$ has no non-trivial $F$-rational characters, Part~III, Proposition~\xlab{p3:prop:reduction} and the paragraph after it);
so $d(u\,\iota b)=du\,db$ is a Haar measure of $R(\Ah)$. If $\chi_U\ge0$, $\chi_M\ge0$ satisfy $\sum_{\gamma\in U(F)}\chi_U(\gamma u)=1$ and
$\sum_{\gamma\in\U(X)(F)}\chi_M(\gamma b)=1$, then $\chi(u\iota b)=\chi_U(u)\chi_M(b)$ satisfies $\sum_{\gamma\in R(F)}\chi(\gamma u\iota b)=1$ (sum first over
$U(F)$, using that $\iota\U(X)(F)$ normalises $U(F)$), and Part~III, Proposition~\xlab{p3:prop:reduction}(a), with Fubini, gives
\eqref{IV:gf:eq:fibre}; the inner integral is left $\U(X)(F)$-invariant in $b$ because $\iota(\gamma)$ normalises $U(F)$ and preserves $du$.

\emph{(f) Step (2), written out.} Let $W=\cW^{\mathrm{on}}_{2i}=\cW_{l,\psi}$, $f$, $f'$ as in the proof, $h=\iota''(k)h_0$, $h_0=(x,y_{2i+2})$, and
$F(g,r)=W(g)\,\IVaiiiCT_{T}(f)(g,r)\,\IVaiiiCT_{T'}(f')(r,h)$ on $R_{2i}(\Ah)\times R_{2i+1}(\Ah)$; it is continuous (\cref{IV:gf:termbound}) and left
invariant under $R_{2i}(F)\times R_{2i+1}(F)$ (\cref{IV:lem:A3CT}(d) and the equivariance of $W$), so Fubini applies on the compact
$[R_{2i}]\times[R_{2i+1}]$. In $g$, $F$ is left $U_{2i}(\Ah)$-invariant ($s$ odd, \cref{IV:lem:A3CT}(d)); by \eqref{IV:gf:eq:fibre},
$\int_{[R_{2i}]}F(g,r)\,dg=\kappa\int_{[\U(X)]}F(\iota b,r)\,db$. In $r$, write $r=n\,\iota'(a)$. By \cref{IV:lem:A3CT}(c) (unipotent case, with
$(\gamma,\delta)=(1,n)$ for the first edge and $(n,1)$ for the second), with $F_a=\omega(\iota b,\iota'a)f$ and $F'_a=\omega'(\iota'a,h)f'$,
\[
\IVaiiiCT_T(f)(\iota b,n\iota'a)\,\IVaiiiCT_{T'}(f')(n\iota'a,h)=\IVaiiiCT_{\IVaiiigr'}(F_a;n^{-1}T)\,\IVaiiiCT_{\IVaiiigr''}(F'_a;T'n).
\]
By Step~(1) and $(n^{-1}T)^\dagger=T^\dagger n$ ($n$ unitary), this is $\zeta^{-1}\int_{[P_+]}\theta(\rho(p)\rho(Sn)(F_a\boxtimes F'_a))\,dp$. By (b),
$\rho(Sn)=\rho(S(n-1))\rho(S)$, and by (c) and the degree argument of (a), $\rho(S(n-1))=\rho(y_+(n))\rho(y_0(n))$; the factor $\rho(y_+(n))$ is absorbed
by the translation invariance of $dp$ on $[P_+]$ (as $\beta(p,y_+)=1$). Hence
\[
\IVaiiiCT_{\IVaiiigr'}(F_a;n^{-1}T)\,\IVaiiiCT_{\IVaiiigr''}(F'_a;T'n)=\zeta^{-1}\Psi(\phi(n)),\qquad
\Psi(v)=\int_{[P_+]}\theta\bigl(\rho(p)\rho(c(z+z'')\otimes v)\rho(S)(F_a\boxtimes F'_a)\bigr)dp .
\]
$\Psi$ is continuous and $E^{X'}$-periodic ($\rho$ of a rational vector of $\Hom(X',\ell)$ commutes with $\rho(p)$, $p\in P_+$, without phase, and $\theta$ is
invariant under rational Heisenberg operators, \cref{IV:lem:A3partIII}(d)); multiplication by $c\in E^\times$ preserves the Haar probability measure of
$(\Ah_E/E)^{X'}$. By \eqref{IV:gf:eq:fibre} for $R_{2i+1}$, \eqref{IV:gf:eq:mean} and \eqref{IV:gf:eq:ZD},
\[
\int_{[R_{2i+1}]}F(\iota b,r)\,dr=\kappa'\,\zeta^{-1}\,W(\iota b)\int_{[\U(X')]}\theta_{W_{00}}\bigl(\mathcal Z_{\mathcal D_i}\rho(S)(F_a\boxtimes F'_a)\bigr)\,da .
\]
For $i=\varrho$ the same holds with $y_0=0$ and no mean. This is the displayed formula of Step~(2) once the equivariance (g) below is applied to
$F_a\boxtimes F'_a=\Omega_V(\iota b,\iota'a,\iota''k)\,(f\boxtimes\omega'(1,h_0)f')$, $\Omega_V$ the joint action of \cref{IV:gf:join} (here
$f=\omega_{\vartheta,2i}(g_{2i},g_{2i+1})\Phi_{\vartheta,2i}$ already contains the outer variables, and $\omega(\iota b,\iota'a)\omega(g_{2i},g_{2i+1})=\omega(\iota b\,g_{2i},\iota'a\,g_{2i+1})$ is absorbed
as in \eqref{IV:eq:A3stages}).

\emph{(g) Equivariance with the correct characters.} We use two facts on the Weil representation; the first is the joint action of two edges used in
Step~(1) and in \cref{IV:lem:A3fock}(b), the second is Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T2) with its scalar made explicit.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace joint action of two edges]\label{IV:gf:join}
For spaces $V,V',V''$ of ranks $n,n',n''$ and automorphic characters $a,b$ of $\U(1)$ let $\omega_a=\widehat\omega_{a\upsilon^{\lfloor n/2\rfloor},a\upsilon^{\lfloor n'/2\rfloor}}$ on
$\Hom(V,V')$ and $\omega_b=\widehat\omega_{b\upsilon^{\lfloor n'/2\rfloor},b\upsilon^{\lfloor n''/2\rfloor}}$ on $\Hom(V',V'')$ (Part~III, Definition~\xlab{p3:def:weilrep}). The join
$\boxtimes$ (adjoint on the first factor) is $\C$-bilinear and restricts to a linear bijection
$\cS_f(\Hom(V,V'))\otimes\cS_f(\Hom(V',V''))\to\cS_f(\Hom(V',V^-\oplus V''))$ of the finite data; it satisfies $\theta(F\boxtimes F')=\zeta\,\theta(F)\theta(F')$ with $\zeta\ne0$, $\rho(w)F\boxtimes\rho(w')F'=\rho(w^\dagger,w')(F\boxtimes F')$,
and $\omega_a(g,g')F\boxtimes\omega_b(g',g'')F'=\Omega(g,g',g'')(F\boxtimes F')$ with
\[
\Omega(g,g',g'')=\frac{a\upsilon^{\lfloor n/2\rfloor}(\det g')}{a\upsilon^{\lfloor n'/2\rfloor}(\det g)}\cdot
\frac{b\upsilon^{\lfloor n'/2\rfloor}(\det g'')}{b\upsilon^{\lfloor n''/2\rfloor}(\det g')}\cdot\frac{\upsilon(\det g)^{n'}}{\upsilon(\det g')^{n}}\cdot
\omega_{\Hom(V',V^-\oplus V'')}\bigl(\mathbf i(g',g\oplus g'')\bigr),
\]
$\omega_{\Hom(V',V^-\oplus V'')}$ the Weil representation of the unitary group of that space with the splitting of Part~III,
Definition~\xlab{p3:def:weilrep}(a)
(compared with the splitting attached to $\upsilon^{-1}$ in the normalisation of Kudla and Harris--Kudla--Sweet in Part~III, Remark~\xlab{p3:gf:rem:whichsplitting}, in two cases; no proof uses the comparison).
\end{lemma}
\providecommand{\Sm}{\mathcal S}\providecommand{\vac}{e}\providecommand{\tr}{\operatorname{tr}}\providecommand{\Mean}{\operatorname{M}}\providecommand{\Ohat}{\widehat{\mathcal O}}
We use Part~III's coefficient model (\xlab{p3:gf:subsec:construction}): $\rho=\varrho$, data are elements of $\Sm(\cdot)$, and for a space $U$ in frame
coordinates $\Delta_U$ is its multiplier. Let $x,x',x''$ be the frames of $V,V',V''$ and $\varepsilon,\varepsilon',\varepsilon''$ their sign matrices at the real places
($1$ at the finite places); $V^-=(-J,x^-)$ with $x^-=x$ at the real places and $x^-=s\,x$ at the finite places, $s=\bar\nu\bar\alpha\alpha^{-1}$, $\nu\in\hat\cO^\times$ with $\nu\bar\nu=-1$
(Part~III, Definition~\xlab{p3:def:space}; \ref{IV:gf:ev:I5}). Put $W=\Hom(V,V')$, $W^\natural=\Hom(V',V^-)$, $W''=\Hom(V',V'')$, all in frame coordinates (Part~III,
\xlab{p3:gf:subsubsec:realisation}).

\emph{The adjoint in coordinates.} If $M=x'^{-1}Xx$ is the coordinate of $X\colon V\to V'$, the coordinate of $X^\dagger=J^{-1}X^{\mathsf H}J'\colon V'\to V^-$ is
$(x^-)^{-1}X^\dagger x'=\varepsilon M^{\mathsf H}\varepsilon'$ at the real places and $s^{-1}M^{\mathsf H}$ at the finite places (use $J=x^{-\mathsf H}\varepsilon x^{-1}$,
$J'=x'^{-\mathsf H}\varepsilon'x'^{-1}$). Write $\Phi(M)$ for this; $\Phi\colon\mathcal W_W\to\mathcal W_{W^\natural}$ is an additive homeomorphism, conjugate-linear over $E$, and it
maps the rational vectors of $W$ onto those of $W^\natural$ ($X$ rational iff $X^\dagger$ is). (a) \emph{$\Phi$ preserves the bicharacter.} At a real place, for
$A=\Phi M$, $B=\Phi N$: $h^\natural(B,A)=\tr(\varepsilon'B^{\mathsf H}(-\varepsilon)A)=-\tr(N\varepsilon M^{\mathsf H}\varepsilon')=-\overline{h(N,M)}$; at a finite place
$h^\natural(B,A)=(s\bar s)^{-1}\tr(NM^{\mathsf H})=-\overline{h(N,M)}$. As $\bar\jmath=-\jmath$, $\jmath h^\natural(B,A)=\overline{\jmath h(N,M)}$, and $\psi_E$ is invariant
under conjugation; so $\beta_{W^\natural}(\Phi M,\Phi N)=\beta_W(M,N)$. (b) \emph{$\Phi$ preserves the vacuum.} At the real places $|\Phi M|=|M|$. At the finite places,
in the scaled coordinates $M=\alpha z$, $\Phi M=\alpha z'$ with $z'=\alpha^{-1}s^{-1}\bar\alpha z^{\mathsf H}=-\nu z^{\mathsf H}$, which lies in $\Ohat$ iff $z$ does, and
$\tr(z'^{\mathsf H}z')=\nu\bar\nu\tr(zz^{\mathsf H})=-\tr(z^{\mathsf H}z)$; so the finite vacua (Part~III, \xlab{p3:gf:loc:adelic}, $\psi_0(\frac12c_\jmath\tr(z^{\mathsf H}z))$ on
$\Ohat$) differ by $\psi_0(c_\jmath\tr(z^{\mathsf H}z))=1$ ($\psi_0$ is trivial on $\Ohat$). By Part~III, Lemma~\xlab{p3:gf:lem:transport} (linear case, applied to
$\Phi^{-1}$), $\tau F=F\circ\Phi^{-1}$ is an isometric linear bijection $\Sm(W)\to\Sm(W^\natural)$ with $\tau\vac=\vac^\natural$, $\tau\varrho(w)=\varrho^\natural(\Phi w)\tau$, and
$\Phi$ preserves the measures.

\emph{Definition.} $F\boxtimes F'=\tau F\otimes F'\in\Sm(\Hom(V',V^-\oplus V''))$, the tensor product of Part~III, Lemma~\xlab{p3:gf:lem:sum}(a), for the orthogonal sum
$\Hom(V',V^-\oplus V'')=W^\natural\oplus W''$ in the frame $\operatorname{diag}(x^-,x'')$.

\begin{proof}[Proof of \cref{IV:gf:join}]
\emph{Bilinearity and Heisenberg operators.} $\boxtimes$ is $\C$-bilinear ($\tau$ is linear). By the above and \xlab{p3:gf:lem:sum}(a),
$\varrho(w)F\boxtimes\varrho(w')F'=\varrho^\natural(\Phi w)\tau F\otimes\varrho''(w')F'=\varrho(w^\dagger,w')(F\boxtimes F')$, since $\Phi w$ is the coordinate of $w^\dagger$.

\emph{Finite data.} $\tau(\varrho(X)\vac)=\varrho^\natural(\Phi X)\vac^\natural$ and $\Phi$ is a bijection of the finite vectors, so $\tau$ maps the finite data of $W$ onto those of
$W^\natural$. The finite data of the sum are spanned by $\varrho(X_1,X_2)\vac=\varrho^\natural(X_1)\vac^\natural\otimes\varrho''(X_2)\vac''$, i.e.\ they are the image of the algebraic
tensor product of the finite data of the summands, and this map is injective (Part~III, Corollary~\xlab{p3:gf:cor:factor}, the argument for injectivity). Hence
$\boxtimes$ is a linear bijection of $\cS_f(W)\otimes\cS_f(W'')$ onto $\cS_f(\Hom(V',V^-\oplus V''))$.

\emph{Theta functionals.} $\theta^\natural\circ\tau$ is bounded and invariant under $\varrho(\gamma)$ for rational $\gamma$ ($\tau\varrho(\gamma)=\varrho^\natural(\Phi\gamma)\tau$, $\Phi\gamma$ rational),
and $\Mean|\theta^\natural(\tau\varrho(u)\vac)|^2=\Mean|\theta^\natural(\varrho^\natural(\Phi u)\vac^\natural)|^2=1$ ($\Phi$ induces an isomorphism of the compact quotients, preserving
the Haar probability measures). By Part~III, Proposition~\xlab{p3:gf:prop:theta}(b), $\theta^\natural\circ\tau=z\,\theta_W$ with $|z|=1$. With the theta functional of
the sum chosen as $\theta^\natural\otimes\theta''$ (Part~III, Lemma~\xlab{p3:gf:lem:thetasum}), $\theta(F\boxtimes F')=z\,\theta(F)\theta(F')$; any other choice multiplies this
by a number of modulus one. So $\zeta\ne0$.

\emph{The group.} For $g\in G_V$, $g'\in G_{V'}$ (frame matrices) and $k=\mathbf i(g,g')\colon M\mapsto g'Mg^{-1}$ we have $\Phi\circ k=k^\natural\circ\Phi$ with
$k^\natural=\mathbf i(g',g)\colon A\mapsto gAg'^{-1}$ on $W^\natural$, $g$ read in $\U(V^-)$ with the same frame matrix (the frames of $V$, $V^-$ differ by a scalar): at a
real place $\varepsilon g^{-\mathsf H}\varepsilon=g$ and $\varepsilon'g'^{\mathsf H}\varepsilon'=g'^{-1}$ by unitarity, at a finite place $g^{-\mathsf H}=g$, $g'^{\mathsf H}=g'^{-1}$ and
$s$ is a scalar. By Part~III, Proposition~\xlab{p3:gf:prop:weilop}(d) and the change of variables $y\mapsto\Phi y$,
\begin{equation*}
    \begin{aligned}
\tau\,\omega_W(k)F &= \Delta_W(k)\int F(y)\,\varrho^\natural(\Phi ky)\vac^\natural\,dy=\Delta_W(k)\int(\tau F)(y')\,\varrho^\natural(k^\natural y')\vac^\natural\,dy'=r(k)\,\omega_{W^\natural}(k^\natural)\,\tau F,\\
\qquad r(k) &= \frac{\Delta_W(k)}{\Delta_{W^\natural}(k^\natural)} .
    \end{aligned}
\end{equation*}
\emph{Claim: $r(k)=\upsilon(\det k)^{-1}$}, $\det k=(\det g')^n(\det g)^{-n'}\in\U(1)(\Ah)$ the determinant of $k$ on $W$. Both sides are products over the places.
\emph{Real place.} Order the coordinates of $W$ with sign $+1$ first. In the coordinates of $W^\natural$ (entries $(j,i)$, signs $-\varepsilon_j\varepsilon'_i$) the map $\Phi$
is entrywise conjugation followed by multiplication by the sign $D=\varepsilon_j\varepsilon'_i$ of the entry of $W$, so $k^\natural=D\bar kD$, and the coordinates of sign
$-1$ of $W^\natural$ are those of sign $+1$ of $W$. Hence $\Delta_{W^\natural}(k^\natural)=\overline{\det(\bar k_{++})}=\det k_{++}$, while $\Delta_W(k)=\overline{\det k_{--}}$.
For $k\in\U(\varepsilon_W)$, $k^{-1}=\varepsilon_Wk^{\mathsf H}\varepsilon_W$ has $(--)$-block $k_{--}^{\mathsf H}$, and with $\binom YZ$ the $(-)$-columns of $k^{-1}$,
$k\begin{psmallmatrix}1&Y\\0&Z\end{psmallmatrix}=\begin{psmallmatrix}k_{++}&0\\k_{-+}&1\end{psmallmatrix}$, so $\det k\cdot\overline{\det k_{--}}=\det k_{++}$. Thus
$r_\tau(k)=(\det k_\tau)^{-1}=\upsilon_\tau(\det k)^{-1}$ ($|\det k_\tau|=1$ and $\upsilon$ is $z\mapsto z/|z|$ on the real components, \xlab{p3:def:weildata}(c)(ii)).
\emph{Finite places} (scaled coordinates, where $\Phi$ is $z\mapsto-\nu z^{\mathsf H}$ and preserves $L=\Ohat$). If $uL=L\cap k^{-1}L$ then $L\cap k^{\natural-1}L=\Phi(uL)=u^\natural L$
with $u^\natural=\Phi u\Phi^{-1}$, $\det u^\natural=\overline{\det u}$ ($\Phi$ is conjugate-linear); so $\Delta_{W^\natural}(k^\natural)=\upsilon(\overline{\det u})|\det u|^{-1/2}=\overline{\Delta_W(k)}$
($\upsilon(\bar x)=\upsilon(x)^{-1}=\overline{\upsilon(x)}$) and $r_f(k)=\Delta_W(k)/\overline{\Delta_W(k)}$. By Part~III, \xlab{p3:gf:loc:finmult} and \xlab{p3:gf:loc:support}(b),
$\Delta_W$ is a product over pairs of places: at an inert $w$ it is real ($\upsilon(\varpi_w)=-1$), and $\det k_w$, of norm one, is a unit, so $\upsilon_w(\det k)=1$; at a split pair
$\{w,\bar w\}$ its phase is $\zeta^{-d}$, $\zeta=\upsilon(\varpi_w)$, $d=\ord_w\det k_w$, so $r=\zeta^{-2d}$, while $\det k$ has components $\delta=\det k_w$ at $w$ and
$\bar\delta^{-1}$ at $\bar w$, and $\upsilon$ of it is $\upsilon(\delta)\upsilon(\overline\delta)^{-1}=\upsilon(\delta)^2=\zeta^{2d}$ (on ideles supported at one place; $\upsilon$ is trivial on units).
So $r_f(k)=\upsilon_f(\det k)^{-1}$, and the claim follows.

\emph{Conclusion.} By \xlab{p3:def:weilrep}(b), we have $$\omega_a(g,g')=\frac{a\upsilon^{\lfloor n/2\rfloor}(\det g')}{a\upsilon^{\lfloor n'/2\rfloor}(\det g)}\omega_W(\mathbf i(g,g'))$$
and
$$\omega_b(g',g'')=\frac{b\upsilon^{\lfloor n'/2\rfloor}(\det g'')}{b\upsilon^{\lfloor n''/2\rfloor}(\det g')}\omega_{W''}(\mathbf i(g',g'')).$$
By the claim,
$\tau\omega_W(\mathbf i(g,g'))F=\upsilon(\det g)^{n'}\upsilon(\det g')^{-n}\,\omega_{W^\natural}(\mathbf i(g',g))\tau F$. The multiplier of the orthogonal sum is the product of the
multipliers on block-diagonal elements (finite: $u=u_1\oplus u_2$; real: the $(--)$-block is block diagonal), so by \xlab{p3:gf:lem:sum}(b) (for
$\U(W^\natural)\times\U(W'')$ acting factorwise) $\omega_{W^\natural}(\mathbf i(g',g))\tau F\otimes\omega_{W''}(\mathbf i(g',g''))F'=\omega_{\Hom(V',V^-\oplus V'')}(\mathbf i(g',g\oplus g''))(F\boxtimes F')$.
Multiplying the scalars gives $\Omega(g,g',g'')$ as stated.
\end{proof}
 
\emph{Levi scalar.} Part~III, (T2), gives: if $g\in\U(\mathcal H)(\Ah)$ preserves both halves of a Witt splitting $\mathcal H=I\oplus W_0\oplus I^\vee$,
induces $g_0$ on $W_0$, and $u=\det(g|_I)$ lies in $\U(1)(\Ah)$, then $\mathcal Z_I(\omega_{\mathcal H}(g)G)=\upsilon(u)^{-1}\omega_{W_0}(g_0)\mathcal Z_I(G)$
(this is the explicit form stated in Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T2), the norm-one case of Part~III's Levi law,
Lemma~\xlab{p3:gf:lem:levilaw}, proved there).

\begin{lemma}[\NumberTag{ALG}\enspace equivariance of the evaluation]\label{IV:gf:equiv}
Let $\Omega_V$ be the joint action of \cref{IV:gf:join} for $(V,V',V'')$ and the lift characters $a=\nu_{2i+1}$, $b=\nu_{2i+2}$, and $\Omega_X$ the
same for $(X,X',X'')$ and the same $a,b$ (the joint action of the definite lifts). For $(b_0,a_0,k)\in\U(X)(\Ah)\times\U(X')(\Ah)\times\U(X''_0)(\Ah)$,
$X''_0$ the definite part of the grading of $V''$,
\[
\mathcal Z_{\mathcal D_i}\bigl(\Omega_V(\iota b_0,\iota'a_0,\iota''k)\,G\bigr)=\Omega_X\bigl(b_0,a_0,\mathrm{emb}(k)\bigr)\,\mathcal Z_{\mathcal D_i}(G)\qquad
(G\in\cS(\Hom(V',\mathcal W))),
\]
and $\Omega_V(\iota b_0,\iota'a_0,\iota''k)$ commutes with $\rho(S)$.
\end{lemma}
\begin{proof}
Put $g=\iota b_0\oplus\iota''k$ on $\mathcal W$ and $g'=\iota'a_0$; the pair acts on $\Hom(V',\mathcal W)$ by $w\mapsto gwg'^{-1}$. \emph{Commutation:} by
\cref{IV:lem:A3partIII}(d) the conjugate of $\rho(S)$ is $\rho(gSg'^{-1})$, and $gSg'^{-1}=(\iota(b_0)T^\dagger\iota'(a_0)^{-1},\iota''(k)T'\iota'(a_0)^{-1})=S$ by
\cref{IV:lem:A3string}(d) (for the first entry take adjoints); the scalar factors cancel in the conjugation. \emph{The splitting is preserved:} $g$ and
$g'$ act trivially on the strings (in particular on $z$, $z''$, hence on $\ell,\ell'$) and preserve $X$, $X''_0$, $X'$; so they preserve degrees, $P_\pm$,
$\Hom(X',\ell)$, $\Hom(X',\ell')$ and $W_{00}$, on which they act by $w\mapsto(b_0\oplus\mathrm{emb}(k))\,w\,a_0^{-1}$ (for $i=\varrho$, $\iota''k$ fixes $z$ and
acts on $X_m=Y_m\oplus E\pi_N^{-1}z$ by $\operatorname{diag}(k,1)$). \emph{The determinant on $I$.} The action on matrix entries is the tensor product of
block diagonal actions, so $\det(\cdot|_I)$ is computed blockwise: the entries of $P_+$ with column in $X'$ have rows the $r_+$ string vectors of
positive grade of $\mathcal W$ (fixed by $g$), contributing $\det(a_0)^{-r_+}$; the entries of $P_+$ with column a string vector $q$ of $V'$ and row in
$X\oplus X''_0$ occur exactly for the $(s-1)/2$ vectors $q$ of negative grade, contributing $(\det b_0\det k)^{(s-1)/2}$; all other entries of $P_+$ are
fixed; $\Hom(X',\ell)$ contributes $\det(a_0)^{-\epsilon}$, $\epsilon=1$ for $i<\varrho$ and $0$ for $i=\varrho$. So
$u=\det(a_0)^{-(r_++\epsilon)}(\det b_0\det k)^{(s-1)/2}\in\U(1)(\Ah)$. \emph{The scalars.} By \cref{IV:gf:join} on both sides and the Levi scalar,
$\mathcal Z_{\mathcal D_i}\circ\Omega_V(\iota b_0,\iota'a_0,\iota''k)=\Lambda\cdot\Omega_X(b_0,a_0,\mathrm{emb}k)\circ\mathcal Z_{\mathcal D_i}$, where the characters
$a$, $b$ cancel ($\det\iota b_0=\det b_0$, $\det\iota'a_0=\det a_0$, $\det\iota''k=\det k=\det\mathrm{emb}(k)$), and $\Lambda=\upsilon(\det a_0)^{A}\upsilon(\det b_0)^{B}\upsilon(\det k)^{C}$
with
\begin{align*}
A&=\bigl(\lfloor\tfrac n2\rfloor-\lfloor\tfrac{n''}2\rfloor-n\bigr)-\bigl(\lfloor\tfrac{n_X}2\rfloor-\lfloor\tfrac{n_{X''}}2\rfloor-n_X\bigr)+r_++\epsilon,\\
B&=\bigl(n'-\lfloor\tfrac{n'}2\rfloor\bigr)-\bigl(n_{X'}-\lfloor\tfrac{n_{X'}}2\rfloor\bigr)-\tfrac{s-1}2,\qquad
C=\lfloor\tfrac{n'}2\rfloor-\lfloor\tfrac{n_{X'}}2\rfloor-\tfrac{s-1}2 .
\end{align*}
As $n'=n_{X'}+(s-1)$ with $s-1$ even, $B=C=0$. For $A$: $n_X=n_{2i}$ and $n_{X''}=n_{2i+2}=n_X+2(t+1)$ have the same parity; write $n_X=2p+\varepsilon$,
$n_{X''}=2p''+\varepsilon$, $s=2\sigma+1$. If $i<\varrho$: $n=n_X+s$, $n''=n_{X''}+s-2$, $r_+=\frac{s-1}2+\frac{s-3}2=s-2$, $\epsilon=1$, and
$\lfloor\frac n2\rfloor=p+\sigma+\varepsilon$, $\lfloor\frac{n''}2\rfloor=p''+\sigma-1+\varepsilon$; so the first bracket is $p-p''+1-n_X-s$ and
$A=(p-p''+1-n_X-s)-(p-p''-n_X)+s-2+1=0$. If $i=\varrho$: $s=1$, $n=n_X+1$, $n''=n_{X''}-1$, $r_+=0$, $\epsilon=0$, and
$\lfloor\frac{n_X+1}2\rfloor-\lfloor\frac{n_{X''}-1}2\rfloor=p-p''+1$ for both parities of $\varepsilon$; so $A=(p-p''+1-n_X-1)-(p-p''-n_X)=0$. Hence
$\Lambda=1$.
\end{proof}

With \cref{IV:gf:equiv}, $\mathcal Z_{\mathcal D_i}\rho(S)(F_a\boxtimes F'_a)=\Omega_X(b,a,\mathrm{emb}\,k)\,\Xi$ with $\Xi$ as in Step~(2), and the
displayed formula of Step~(2) follows with the constant $\zeta^{-1}\kappa\kappa'$. The identification of the joint action $\Omega_X$ with the action
$\omega(b,a,\mathrm{emb}\,k)$ used in Step~(4) is \cref{IV:gf:join} for the definite spaces, i.e.\ the join used in \cref{IV:lem:A3fock}(b). Finally, the
real and finite factors in Step~(3): $\mathcal Z_{\mathcal D_i}$, $\rho(S)$ and the join are tensor products of their archimedean and finite parts (the
splitting $\mathcal D_i$ is defined over $E$), so $\Xi=v\otimes\mathrm{ev}_{\vartheta,i}(y)$ with $\mathrm{ev}$ of \cref{IV:def:A3ev}; the constant of modulus one
between $\rho_f(\alpha^{-1}S_i)$ and the finite part of $\rho(S_i)$ (\cref{IV:subsec:notation}) is absorbed into $v$.
 \end{proof}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace even stages and the top]\label{IV:cor:A3even}
(a) For $i\le\varrho$ and fixed archimedean outer variables there is a linear form $l_i$ on $W_\lambda(X_{2i})$, independent of
$\vartheta,\varphi,y$, with $\cW^{\mathrm{on}}_{2i}=\cW_{l_i,\mathcal L^{(i)}_\vartheta(\mathrm{ev}_\vartheta(y))\varphi}$.
(b) For fixed archimedean outer variables $\xi$ there is a linear form $l_{\mathrm{top}}(\xi)$ on $W_\lambda(X_m)$, independent of
$\vartheta,\varphi,y$, such that if $y_m=1$ then for all $k\in G_{Y_m}(\Ah)$
\[
\cW_m(k)=l_{\mathrm{top}}(\xi)\Bigl(\rho\bigl(\operatorname{diag}(k_\infty,1)^{-1}\bigr)\bigl(\mathcal L_\vartheta(\mathrm{ev}_\vartheta(y))\varphi\bigr)
(\operatorname{diag}(k_f,1))\Bigr).
\]
\end{corollary}
\begin{proof}
(a) Induction on $i$, with $l_0=t$. If (a) holds for $i$, \cref{IV:prop:A3double} gives the values of the $\psi_{U_{2i+2}}$-equivariant
function $\cW^{\mathrm{on}}_{2i+2}=\cW_{2i+2}(\cdot\,g_{2i+2})$ on $\iota_{2i+2}\U(X_{2i+2})$, and an equivariant function is determined there.
(b) \Cref{IV:prop:A3double} with $i=\varrho$, $x=\xi_m$, $y_m=1$: then $\iota''(k)(x,1)$ runs
over $G_{Y_m}(\Ah)$ for the definite (all of $Y_m$) and $\mathrm{emb}(k)=\operatorname{diag}(k,1)$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace properties of the evaluated datum]\label{IV:lem:A3evprops}
Let $\vartheta$ be a tame character.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{ev}_\vartheta(y)$ depends only on the classes $y_kK_{Y_k}(\vartheta)$.
\item Let $b_k\in K_k$ (the level of $X_k$, \cref{IV:def:chain}(iii)) for $k<m$, $b_m=1$, and $h_k=\iota_k(b_k)$ for $k\le m-1$, $h_m=1$.
Then $\mathrm{ev}_{\vartheta,i}(hy)=\bigl(\omega(b_{2i},b_{2i+1})\otimes\omega(b_{2i+1},b_{2i+2})\bigr)\mathrm{ev}_{\vartheta,i}(y)$, $\omega$ the
Weil actions of the definite lift kernels for $\vartheta$; here $hy=(h_ky_k)_k$.
\item Let $w\mid\pi_N$, $z_w$ the scalar idele of Part~III, Definition~\xlab{p3:def:S}, and $j<\varrho$. If $y_{2j+2}^{-1}\,\iota_{2j+2}(z_w)\,y_{2j+2}\in
K_{Y_{2j+2}}(\vartheta)$, then $\mathcal L^{(j+1)}_\vartheta(\mathrm{ev}_\vartheta(y))\varphi=0$ for every $\varphi\in S$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $K_{Y_k}(\vartheta)$ and $K_{Y_{k+1}}(\vartheta)$ fix $\Upsilon_{\vartheta,k}$ (\cref{IV:lem:A3partIII}(c)). (b) $\Upsilon^{hy}_{\vartheta,k}=\omega_{\vartheta,k}(h_k,h_{k+1})\Upsilon^y_{\vartheta,k}$, and $\IVaiiiev_i$
is equivariant: the joint action of $\iota(b_{2i}),\iota(b_{2i+1}),\iota''(b_{2i+2})$ on $\Hom(V',V^-\oplus V'')$ commutes with
$\rho(S_i)$ (\cref{IV:lem:A3string}(d)) and preserves the splitting $\mathcal D_i$, on whose complement it is the action of
$(b_{2i},b_{2i+1},b_{2i+2})$; the characters agree because both pairs of lift characters have the same tame parts and the $b_k$ reduce
to $1$ at the chosen places. For the last pair one uses $b_m=1$, $h_m=1$. For $k\le m-1$ one needs $\iota_k(K_k)\subset K(\pi_M)\cap R_{k,f}$: the last-row condition modulo
$\pi_N$ in $K_k$ is exactly what makes $\iota_k(b)$ preserve the glued lattice $\mathfrak M_k$.
(c) By (b)-type equivariance with $u=z_w$ acting only on the second factor of the last pair, the hypothesis implies that
$\omega(1,z_w)$ on $\Hom(X_{2j+1},X_{2j+2})$ fixes $\mathrm{ev}_{\vartheta,j}(y)$. The scalar $z_w$
on every $X_k$ acts trivially on each $\Hom(X_k,X_{k+1})$ ($u\mapsto z_wuz_w^{-1}=u$), and the lift characters are unramified at $w$
($w\nmid q$, $w$ not chosen), so $\omega(z_w,z_w)=1$ for every kernel. Moving $z_w$ through the chain from the last lift to the source
gives $\mathcal L^{(j+1)}(\varphi)=\mathcal L^{(j+1)}(\varphi\cdot z_w)$, hence $=\mathcal L^{(j+1)}(\varphi\cdot z_w^i)$ for all $i$. Summing over
$0\le i<N-1$ and using $\sum_iz_w^i\varphi=0$ for $\varphi\in S$ gives $(N-1)\mathcal L^{(j+1)}\varphi=0$.
\end{proof}

\subsection{Support: lattice sandwiches}\label{IV:subsec:A3support}
Fix a tame character $\vartheta$ with modulus $Q$. Let $\mathfrak q$ be the finite idele that generates $\prod_{w\in Q}w$ (a uniformiser at
$w\in Q$, a unit elsewhere). For a grading of $Y_j$ ($j\le m-1$) and a finite point $h$, write
$\Lambda_j=\mathfrak M_j=\Lambda(1)$ and $\Lambda'=\Lambda(h)$; we say that $h$ \emph{has the bounds at stage $k$} if
\begin{equation}\label{IV:eq:A3bounds}
\bar{\mathfrak q}^{\,k}\Lambda_j^-\subseteq\Lambda'^-\qquad\text{and}\qquad\mathfrak q^{k}\Lambda'^-\subseteq\Lambda_j^- ,
\end{equation}
and that the $R_{j,f}$-orbit of $h$ is \emph{bounded at stage $k$} if some $rh$, $r\in R_{j,f}$, has a graded lattice and the bounds.

\begin{lemma}[\NumberTag{LIN}\enspace lattices of graded points]\label{IV:lem:A3lattices}
Let $\IVaiiiY$ be one of the gradings $\IVaiiiY_j$, $j\le m-1$.
\begin{enumerate}[label=(\alph*)]
\item $\Lambda_j$ is graded; $\Lambda_j^-$ and $\Lambda_j^+$ are sums of lines on the string vectors, with generators the diagonal entries of the
basis of $\mathfrak M_j$, except that $\Lambda_j^+$ has the extra factor $N^{-1}$ at the middle vector. In particular $\Lambda_j^+\ne\Lambda_j^-$
only if $s_j$ is odd, and then $\Lambda_j^+/\Lambda_j^-$ is supported at the places above $N$, with a generator at each such place.
\item For $j<m-1$: $T_{j,f}\Lambda_j^+=\mathfrak a\Lambda_{j+1}^-$, where $T_{j,f}$ is the finite part of $T_j$.
\item For a unimodular lattice $\Lambda'$, $\Lambda'^+$ is the dual of $\Lambda'^-$ in $X^\perp$.
\item Every $R_{j,f}$-orbit of finite points contains a point with graded lattice.
\item Only finitely many lattices $\Lambda'^-$ occur for points with the bounds at a given stage; for such points $\Lambda'^-$ does not change
when the components of $h$ outside $Q\cup\bar Q$ are replaced by $1$; and two points whose lattices have the same intersection with
$X^\perp$ differ, on the left, by an element of $\iota(\U(X)_f)$ up to $K_0$ on the right.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We use the basis of $\mathfrak M_j$ recalled in \cref{IV:subsec:A3lower}; write $u=u_j$. If $s_j$ is even the basis is diagonal, so
$\Lambda_j$ is graded and $\Lambda_j^+=\Lambda_j^-$ is spanned by $u\mathfrak a^{-1}e_b$ ($2b<s_j$) and $u\bar{\mathfrak a}e_b$ ($2b\ge s_j$). If $s_j$ is odd,
the only non-diagonal basis vector is $y'=\bar\pi^{-1}y+uN^{-1}z$, whose two components both have grade $0$; hence $\Lambda_j$ is graded. A
vector of $\Lambda_j$ lies in $X^\perp$ iff its coefficient on $y'$ vanishes, so $\Lambda_j^-$ is spanned by the $ue_b$ (all $b$, including
$z$); the projection of $y'$ to $X^\perp$ is $uN^{-1}z$, so $\Lambda_j^+$ is spanned by the $ue_b$ ($e_b\ne z$) and $uN^{-1}z$. Thus
$\Lambda_j^+/\Lambda_j^-\cong\hat\cO/N\hat\cO$ on the line of $z$; as $N=\pi\bar\pi$ is split and squarefree, at each place $w\mid N$ this is
$\cO_w/\varpi_w$, and any element of $\Lambda_j^+$ outside $\Lambda_j^-$ at $w$ generates it there.
(b) The constant $c$ has the valuations of $\mathfrak a\bar{\mathfrak a}$ at every finite place, and
$u_j\in\U(1)(\IVaiiiAf)$ is a scalar idele of norm one ($u_j\bar u_j=1$); it need not be a unit (it is not at the chosen places, at their conjugates, nor at the places
$w\mid\beta_K$ ($\beta_K=\frac{1+\sqrt{-d}}2$) above $q_1$ where $\alpha/\bar\alpha$ is not a unit); only the relations between $u_j$ and $u_{j+1}$ below are used. If $j$ is even ($s_j$ odd), then $\lceil(m-j)/2\rceil=\lceil(m-j-1)/2\rceil$, so $u_j=u_{j+1}=:u$; $T_j$ sends
$ue_b\mapsto ue'_b$ for $\IVaiiigr(e_b)>0$, $uN^{-1}z\mapsto-cu\,e'_{(s_j-1)/2}$, and $ue_b\mapsto cue'_b$ for $\IVaiiigr(e_b)<0$, $b<s_j-1$; comparing
with the basis $u\mathfrak a^{-1}e'_b$ ($2b<s_j-1$), $u\bar{\mathfrak a}e'_b$ ($2b\ge s_j-1$) of $\Lambda_{j+1}^-$ gives $T_{j,f}\Lambda_j^+=\mathfrak
a\Lambda_{j+1}^-$. If $j$ is odd, $u_j=u_{j+1}\mathfrak a/\bar{\mathfrak a}$; $T_j$ sends $u_j\mathfrak a^{-1}e_b\mapsto cu_j\mathfrak a^{-1}e'_b$ ($2b<s_j$)
and $u_j\bar{\mathfrak a}e_b\mapsto u_j\bar{\mathfrak a}e'_b$ ($2b\ge s_j$, $b<s_j-1$), and both are $u_{j+1}\mathfrak a e'_b$ up to units; the lattice
$\Lambda_{j+1}^-$ has basis $u_{j+1}e'_b$. (c) is the standard fact that for a unimodular lattice and a
non-degenerate subspace the projection is the dual of the intersection.
\emph{Idea of the proof of (d) and (e).} Both are statements about unimodular Hermitian lattices, place by place. Item (d) is an
Iwasawa decomposition for the parabolic subgroup of the grade flag: a unimodular lattice $\Lambda$ has an associated graded lattice
$\operatorname{gr}\Lambda$, and an isometry $\operatorname{gr}\Lambda\to\Lambda$ that induces the identity on the graded pieces is an element of
$U_\IVaiiiY$. Item (e) consists of the finiteness of the lattices between two given lattices, of the locality of lattices, and of a
relative Witt theorem: two unimodular lattices with the same intersection with $X^\perp$ differ by an isometry that fixes $X^\perp$, that is,
by an element of $\iota(\U(X))$. The integral linear algebra needs, at the places above $2$, an integral element of trace $1$ and an integral
element $y$ with $y-\bar y$ a unit; this is what $\mu_{5040}\subset E$ is used for.

\medskip\noindent\emph{The two elements of $\cO_E$.} By Part~II, Lemma~\xlab{lem:field2}(a), $E$ contains a primitive fourth root of unity
$i$ and a primitive seventh root of unity $\zeta$. Complex conjugation $x\mapsto\bar x$ of the CM field $E$ maps roots of unity to their
inverses, so $\bar i=-i$ and $\bar\zeta=\zeta^{-1}=\zeta^6$. Put $\omega=-(\zeta+\zeta^2+\zeta^4)\in\cO_E$. Then $\bar\omega=-(\zeta^6+\zeta^5+\zeta^3)$, so
$\omega+\bar\omega=-(\zeta+\dots+\zeta^6)=1$; and $\omega'=i\omega\in\cO_E$ satisfies $\omega'-\bar\omega'=i\omega+i\bar\omega=i$. Thus
\begin{equation}\label{IV:gf:eq:omega}
\omega,\ \omega'\in\cO_E,\qquad \omega+\bar\omega=1,\qquad \omega'-\bar\omega'=i\in\cO_E^\times .
\end{equation}
This is the only use of $\mu_{5040}\subset E$ in (d) and (e) (only $\mu_{28}\subset\mu_{5040}$ is needed). Everything below is local, and at a place
not above $2$ the elements $\tfrac12$ and $i$ ($i-\bar i=2i$) would serve instead of $\omega$ and $\omega'$; the hypothesis matters at the dyadic places,
where \eqref{IV:gf:eq:omega} gives the integral Witt theory below. (The argument of \cref{IV:gf:A3local}(ii) shows more: since $\omega'-\bar\omega'=i$ is a unit
everywhere, $E/F$ is unramified at every finite place, consistently with Part~II, Lemma~\xlab{lem:field2}(b); this is not used.)
(d) uses only $\omega$; (e) uses both.

\medskip\noindent\emph{Local conventions.} Let $v$ be a finite place of $F$, $\cO_{F,v}$ its completed ring of integers with maximal ideal
$\mathfrak p_v$ and residue field $\mathbb F_v$, $E_v=E\otimes_FF_v$ and $\cO_v=\cO_E\otimes_{\cO_F}\cO_{F,v}=\prod_{w\mid v}\cO_{E,w}$, a product of one
or two discrete valuation rings (two exactly when $v$ splits in $E$; conjugation then exchanges the factors). We write $\Tr x=x+\bar x$ and
$\mathrm N x=x\bar x$ for $x\in E_v$. For a space $V$ we put $V_v=V\otimes_FF_v=E_v^n$ with its Hermitian form $\langle\,,\rangle$, conjugate-linear in the
first variable. Since $\hat\cO=\prod_v\cO_v$, an $\hat\cO$-lattice $\Lambda\subset\IVaiiiAf^{\,n}$ is the product of its components $\Lambda_v\subset V_v$;
intersections with $X^\perp$, projections to $X^\perp$, grade components, inclusions and the property of being graded are all read place by place.
For $h\in G_f$ the components $h_v\in\U(V_v)$ (rational coordinates) lie in the stabiliser of $\Lambda(1)_v$ for almost all $v$, and
$\Lambda(h)_v=h_v\Lambda(1)_v$. The lattice $\Lambda(h)=x_fh\hat\cO^n$ is unimodular, because the columns of $x_fh$ are an orthonormal frame
(Part~III, Definition~\xlab{p3:def:space}: $x_f^{\mathsf H}Jx_f=1$, and $h\in\U(1_n)(\IVaiiiAf)$).

A finitely generated $\cO_v$-module that embeds in a free $E_v$-module is projective (it is a product of torsion-free modules over the factors),
and it is free if its $E_v$-span is free. A \emph{lattice} in $V_v$ is a finitely generated $\cO_v$-submodule spanning $V_v$; it is free. For a
free $\cO_v$-module $M$ with an $\cO_v$-valued Hermitian form, the \emph{Gram matrix} of a basis $(m_i)$ is $(\langle m_i,m_j\rangle)_{ij}$, and $M$ is
\emph{unimodular} if its Gram matrix lies in $\GL(\cO_v)$; for a lattice $\Lambda$ in $V_v$ this means $\Lambda=\Lambda^\#:=\{x\in V_v:\langle x,\Lambda\rangle\subseteq\cO_v\}$.

\begin{lemma}[\NumberTag{LIN}\enspace local facts]\label{IV:gf:A3local}
Let $v$ be a finite place of $F$.
\begin{enumerate}[label=(\roman*)]
\item If $a\in\cO_v$ and $\Tr(\lambda a)\in\mathfrak p_v$ for all $\lambda\in\cO_v$, then $a\in\mathfrak p_v\cO_v$.
\item Every $c\in\cO_{F,v}^\times$ is $\mathrm N u$ for some $u\in\cO_v^\times$.
\item Let $\Lambda$ be a lattice in $V_v$ and $W\subseteq V_v$ an $E_v$-submodule such that $W$ and $V_v/W$ are free. Then $\Lambda\cap W$ is a
lattice in $W$ and a direct summand of $\Lambda$, and $\Lambda/(\Lambda\cap W)$ is free.
\item Let $\Lambda$ be a unimodular free $\cO_v$-module and $M\subseteq\Lambda$ a direct summand with basis $m_1,\dots,m_k$. There are $c_1,\dots,c_k\in\Lambda$
with $\langle m_i,c_j\rangle=\delta_{ij}$. More generally, every linear form on a direct summand of $\Lambda$ is $\langle c,\cdot\rangle$ for some $c\in\Lambda$.
\item Let $\Lambda$ be a free $\cO_v$-module with an $\cO_v$-valued Hermitian form, and $M\subseteq\Lambda$ a free unimodular submodule. Then
$\Lambda=M\oplus(\Lambda\cap M^\perp)$, orthogonally, and $\Lambda\cap M^\perp$ is free; if $\Lambda$ is unimodular, so is $\Lambda\cap M^\perp$.
\item Let $M$ be a free $\cO_v$-module with an $\cO_v$-valued Hermitian form. Then $M=M_0\oplus M_1$ orthogonally, where $M_0$ has an orthogonal
basis of vectors $z$ with $\langle z,z\rangle\in\cO_{F,v}^\times$ (so $M_0$ is unimodular) and $\langle M_1,M_1\rangle\subseteq\mathfrak p_v\cO_v$; $M_0$ and $M_1$ are
free. If $M$ is unimodular, $M_1=0$ and $M$ has an orthonormal basis.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Take $\lambda=1$ and $\lambda=\omega'$: $\omega'a+\bar\omega'\bar a\in\mathfrak p_v$ and $\bar\omega'(a+\bar a)\in\mathfrak p_v\cO_v$, so
$(\omega'-\bar\omega')a\in\mathfrak p_v\cO_v$, and $\omega'-\bar\omega'$ is a unit by \eqref{IV:gf:eq:omega}.

(ii) The ring $\kappa=\cO_v/\mathfrak p_v\cO_v$ is a commutative $\mathbb F_v$-algebra of dimension $2$ ($\cO_v$ is free of rank $2$ over $\cO_{F,v}$), hence a
quadratic field, $\mathbb F_v\times\mathbb F_v$ or $\mathbb F_v[\varepsilon]/(\varepsilon^2)$; conjugation induces an $\mathbb F_v$-algebra involution of $\kappa$ for which
$\omega'-\bar\omega'$ is a unit. If $\kappa\cong\mathbb F_v[\varepsilon]/(\varepsilon^2)$, an
$\mathbb F_v$-algebra involution maps $\varepsilon$ to $a\varepsilon$ (as $(a\varepsilon+b)^2=0$ forces $b=0$), so $x-\bar x\in(\varepsilon)$ is never a unit; hence
$\kappa$ is a quadratic field over $\mathbb F_v$ with conjugation the Frobenius $x\mapsto x^{\#\mathbb F_v}$, or $\mathbb F_v\times\mathbb F_v$ with conjugation the
exchange of factors. In both cases the norm $\kappa^\times\to\mathbb F_v^\times$ is surjective ($x\mapsto x^{q+1}$ on a cyclic group of order $q^2-1$,
$q=\#\mathbb F_v$; resp.\ $(a,b)\mapsto ab$). So there is $u_0\in\cO_v$ with $\mathrm Nu_0\equiv c\bmod\mathfrak p_v$; then $u_0\in\cO_v^\times$ and
$c_1=c/\mathrm Nu_0\in1+\mathfrak p_v$. If $c_r=1+a$ with $a\in\mathfrak p_v^{r}$, then $\mathrm N(1+a\omega)=1+a+a^2\mathrm N\omega$ by
\eqref{IV:gf:eq:omega}, so $c_{r+1}=c_r/\mathrm N(1+a\omega)\in1+\mathfrak p_v^{2r}$. The product $u=u_0\prod_r(1+a_r\omega)$ of the factors so chosen converges
in $\cO_v^\times$ and $\mathrm Nu=c$.

(iii) $\Lambda\cap W$ is finitely generated and spans $W$ (a multiple of every vector of $V_v$ lies in $\Lambda$), so it is a lattice in $W$, hence
free. $\Lambda/(\Lambda\cap W)$ embeds in $V_v/W$ and spans it, so it is free and the exact sequence splits.

(iv) A linear form $f$ on a direct summand extends to $\Lambda$. If $(\lambda_i)$ is a basis of $\Lambda$ with Gram matrix $G_\Lambda\in\GL(\cO_v)$, then
$c=\sum_i\lambda_ia_i$ with $\bar a=(f(\lambda_j))_j\,G_\Lambda^{-1}$ (row vectors) lies in $\Lambda$ and $\langle c,\lambda_j\rangle=f(\lambda_j)$ for all $j$. For the
form $f_j$ on $M$ with $f_j(m_i)=\delta_{ij}$ this gives $c_j$ with $\langle m_i,c_j\rangle=\overline{\langle c_j,m_i\rangle}=\delta_{ij}$.

(v) Let $(m_i)$ be a basis of $M$ with Gram matrix $G\in\GL(\cO_v)$. For $y\in\Lambda$ let $b_j=\langle y,m_j\rangle\in\cO_v$; the vector
$m=\sum_im_ia_i$ with $\bar a=b\,G^{-1}$ (row vectors) lies in $M$ and has $\langle m,m_j\rangle=\langle y,m_j\rangle$ for all $j$, so $y-m\in\Lambda\cap M^\perp$. As
$G$ is invertible, $M\cap M^\perp=0$. The complement $N=\Lambda\cap M^\perp\cong\Lambda/M$ is projective, and free because $\Lambda$ and $M$ are free (compare
ranks at the factors of $\cO_v$). In a basis of $\Lambda$ made of bases of $M$ and $N$ the Gram matrix is block diagonal, so $N$ is unimodular if
$\Lambda$ is.

(vi) Induction on the rank. If $\langle M,M\rangle\subseteq\mathfrak p_v\cO_v$ take $M_0=0$. Otherwise there are $x,y\in M$ with $a=\langle x,y\rangle\notin\mathfrak
p_v\cO_v$. If $\langle x,x\rangle$ or $\langle y,y\rangle$ is a unit (these lie in $\cO_{F,v}$), let $z$ be that vector. If not, choose by (i) a $\lambda\in\cO_v$
with $\Tr(\lambda a)\notin\mathfrak p_v$ and put $z=x+\lambda y$: then $\langle z,z\rangle=\langle x,x\rangle+\Tr(\lambda a)+\mathrm N\lambda\,\langle y,y\rangle$ is a unit of
$\cO_{F,v}$. By (v), $M=\cO_vz\oplus(M\cap z^\perp)$ with $M\cap z^\perp$ free, and we apply induction to it. If $M$ is unimodular, then $M_1$ is unimodular by
(v); its Gram matrix is invertible and $\equiv0\bmod\mathfrak p_v$, so $M_1=0$. Finally, if $\langle z,z\rangle=\mathrm Nu$ with $u\in\cO_v^\times$ (by (ii)),
then $\langle z/u,z/u\rangle=1$ (conjugate-linearity in the first variable).
\end{proof}

For a Hermitian matrix $S\in M_k(\cO_v)$ ($S^{\mathsf H}=S$, so $S_{ii}\in\cO_{F,v}$) let $S^\flat\in M_k(\cO_v)$ have entries $S_{ij}$ for $i<j$, $0$ for $i>j$ and
$\omega S_{ii}$ on the diagonal. Then $S^\flat+(S^\flat)^{\mathsf H}=S$ by \eqref{IV:gf:eq:omega}, $S\mapsto S^\flat$ is additive, and it maps
$\mathfrak p_v^rM_k(\cO_v)$ into itself.

\begin{lemma}[\NumberTag{LIN}\enspace complements]\label{IV:gf:A3compl}
Let $\Lambda$ be a unimodular free $\cO_v$-module (with an $\cO_v$-valued Hermitian form), $M\subseteq\Lambda$ a direct summand with basis $m_1,\dots,m_k$ whose Gram matrix $G$ has entries in
$\mathfrak p_v\cO_v$ (for instance $G=0$), and $D\in M_k(\cO_v)$ Hermitian. There are $c_1,\dots,c_k\in\Lambda$ with $\langle m_i,c_j\rangle=\delta_{ij}$ and
$\langle c_i,c_j\rangle=D_{ij}$. For any such $c_j$ the module $H=\sum_i\cO_vm_i+\sum_j\cO_vc_j$ is free of rank $2k$ and unimodular, and
$\Lambda=H\oplus(\Lambda\cap H^\perp)$ orthogonally, with $\Lambda\cap H^\perp$ unimodular of rank $\operatorname{rank}\Lambda-2k$.
\end{lemma}
\begin{proof}
By \cref{IV:gf:A3local}(iv) there are $c'_j\in\Lambda$ with $\langle m_i,c'_j\rangle=\delta_{ij}$; let $D'=(\langle c'_i,c'_j\rangle)$. For $\mu\in M_k(\cO_v)$ put
$\nu=1-G\mu$ and $c_j=\sum_im_i\mu_{ij}+\sum_ic'_i\nu_{ij}$. Then $(\langle m_i,c_j\rangle)=G\mu+\nu=1$, and, using $(G\mu)^{\mathsf H}=\mu^{\mathsf H}G$,
\[
(\langle c_i,c_j\rangle)=\mu^{\mathsf H}G\mu+\mu^{\mathsf H}\nu+\nu^{\mathsf H}\mu+\nu^{\mathsf H}D'\nu=\mu+\mu^{\mathsf H}+\Psi(\mu)+D,\qquad
\Psi(\mu)=-\mu^{\mathsf H}G\mu+\nu^{\mathsf H}D'\nu-D .
\]
So we need $\mu+\mu^{\mathsf H}=-\Psi(\mu)$. The matrix $\Psi(\mu)$ is Hermitian, and if $\mu-\mu'\in\mathfrak p_v^rM_k(\cO_v)$ then
$\Psi(\mu)-\Psi(\mu')=-(\mu-\mu')^{\mathsf H}G\mu-\mu'^{\mathsf H}G(\mu-\mu')+(\nu-\nu')^{\mathsf H}D'\nu+\nu'^{\mathsf H}D'(\nu-\nu')$ lies in
$\mathfrak p_v^{r+1}M_k(\cO_v)$, because $G$ and $\nu-\nu'=-G(\mu-\mu')$ carry a factor from $\mathfrak p_v$. Hence $\mu\mapsto-\Psi(\mu)^\flat$ is a contraction of
the complete space $M_k(\cO_v)$; its fixed point $\mu=-\Psi(\mu)^\flat$ satisfies $\mu+\mu^{\mathsf H}=-\Psi(\mu)$. (If $G=0$, simply $\mu=(D-D')^\flat$.)
For any such $c_j$ the Gram matrix of $(m_1,\dots,m_k,c_1,\dots,c_k)$ is $\left(\begin{smallmatrix}G&1\\1&D\end{smallmatrix}\right)\equiv
\left(\begin{smallmatrix}0&1\\1&D\end{smallmatrix}\right)\bmod\mathfrak p_v$, whose determinant is $(-1)^k$; so these $2k$ vectors are linearly independent and $H$ is
unimodular. The rest is \cref{IV:gf:A3local}(v).
\end{proof}

\medskip\noindent\emph{Proof of (d).} Let $\IVaiiiY=\IVaiiiY_j$, let $V_d$ be the span of the basis vectors of grade $d$ ($X\subseteq V_0$), so $V=\bigoplus_dV_d$, and
let $F_{\ge h}=\bigoplus_{d\ge h}V_d$, $F_{>h}=F_{\ge h+1}$, as in \cref{IV:rem:A3column}. We use two facts from there: $V_d\perp V_{d'}$ unless $d+d'=0$, and
$F_{>h}^\perp=F_{\ge-h}$, hence $F_{\ge h}^\perp=F_{>-h}$, for all $h$. In particular $F_{\ge d}\perp F_{\ge d'}$ if $d+d'>0$, and for $x\in F_{\ge d}$,
$y\in F_{\ge-d}$ we have $\langle x,y\rangle=\langle x_d,y_{-d}\rangle$, where $x_d$ denotes the grade-$d$ component. If $s_j\le1$ there is only one grade, every lattice
is graded and there is nothing to prove; the argument below covers this case anyway.

\emph{Step 1: the associated graded lattice.} Fix $v$ and let $\Lambda=\Lambda(h)_v$, a unimodular lattice in $V_v$. Put $\Lambda_{\ge d}=\Lambda\cap F_{\ge d}$,
$\Lambda_{>d}=\Lambda\cap F_{>d}$ and $L_d=\{x_d:x\in\Lambda_{\ge d}\}\subseteq V_{d,v}$. The map $x\mapsto x_d$ from $\Lambda_{\ge d}$ onto $L_d$ has kernel
$\Lambda_{>d}$. By \cref{IV:gf:A3local}(iii) the modules $\Lambda_{\ge d}$, $\Lambda_{>d}$ are lattices in $F_{\ge d,v}$, $F_{>d,v}$ and direct summands of $\Lambda$;
applied to the lattice $\Lambda_{\ge d}$ in $F_{\ge d,v}$ and $W=F_{>d,v}$ it shows that $L_d\cong\Lambda_{\ge d}/\Lambda_{>d}$ is free of rank $\dim V_d$; so $L_d$
is a lattice in $V_{d,v}$. \emph{The
pairing $L_d\times L_{-d}\to\cO_v$ is perfect.} Its values are integral by the formula above. Let $f$ be a linear form on $L_d$. The form $x\mapsto
f(x_d)$ on $\Lambda_{\ge d}$ extends to $\Lambda$ (direct summand) and is $\langle y,\cdot\rangle$ for some $y\in\Lambda$ (unimodularity, as in
\cref{IV:gf:A3local}(iv)). Then $y\perp\Lambda_{>d}$, which spans $F_{>d}$, so $y\in F_{\ge-d}$, i.e.\ $y\in\Lambda_{\ge-d}$, and $f(x_d)=\langle y_{-d},x_d\rangle$ with
$y_{-d}\in L_{-d}$. Injectivity of $L_{-d}\to\operatorname{Hom}(L_d,\cO_v)$ holds because $L_d$ spans $V_{d,v}$ and the form pairs $V_{-d}$
non-degenerately with $V_d$. Hence $L=\bigoplus_dL_d$ is a graded lattice in $V_v$, unimodular because in a basis adapted to the grading its
Gram matrix consists of the invertible blocks of the pairings $L_d\times L_{-d}$; moreover $L_0$ is unimodular, and $\operatorname{rank}L_{-d}=\operatorname{rank}L_d$.

\emph{Step 2: the part of grade $\ge0$.} For $d\ge0$ choose an $\cO_v$-linear section $\sigma_d\colon L_d\to\Lambda_{\ge d}$ of $x\mapsto x_d$ ($L_d$ is free), and let
$\sigma=\bigoplus_{d\ge0}\sigma_d$ on $L_{\ge0}=\bigoplus_{d\ge0}L_d$. Descending induction on $d$, using $\Lambda_{\ge d}=\sigma_d(L_d)\oplus\Lambda_{>d}$, gives
$\Lambda_{\ge0}=\sigma(L_{\ge0})$ and $P:=\Lambda_{>0}=\sigma(L_{>0})$, $L_{>0}=\bigoplus_{d>0}L_d$. The map $\sigma$ is isometric: for $x\in L_d$, $y\in L_{d'}$,
$d,d'\ge0$, if $d+d'>0$ both $\langle\sigma x,\sigma y\rangle$ and $\langle x,y\rangle$ vanish ($F_{\ge d}\perp F_{\ge d'}$), and if $d=d'=0$ then $\langle\sigma x,\sigma
y\rangle=\langle(\sigma x)_0,(\sigma y)_0\rangle=\langle x,y\rangle$. Moreover $\sigma_dx-x\in F_{>d}$ for $x\in L_d$.

\emph{Step 3: a complement of grade $<0$.} The module $B_0=\sigma(L_0)$ is unimodular (isometric to $L_0$), so $\Lambda=B_0\oplus\Lambda'$ orthogonally with
$\Lambda'=\Lambda\cap B_0^\perp$ unimodular (\cref{IV:gf:A3local}(v)). As $B_0\subseteq F_{\ge0}=F_{>0}^\perp$, we have $P\subseteq\Lambda'$; $P$ is totally isotropic
($F_{>0}\subseteq F_{>0}^\perp$), and it is a direct summand of $\Lambda'$ ($P=\Lambda'\cap F_{>0}$ and $\Lambda'/P\subseteq\Lambda/P$, which is free by
\cref{IV:gf:A3local}(iii)). Let $\ell_1,\dots,\ell_p$ be a basis of $L_{>0}$. \Cref{IV:gf:A3compl} with $M=P$, basis $\sigma\ell_i$, $G=0$, $D=0$, gives $c_1,\dots,c_p\in\Lambda'$
with $\langle\sigma\ell_i,c_j\rangle=\delta_{ij}$, $\langle c_i,c_j\rangle=0$, and $\Lambda'=(P\oplus C)\oplus\Lambda''$, $C=\sum\cO_vc_j$, with
$\operatorname{rank}\Lambda''=n-\operatorname{rank}L_0-2\operatorname{rank}L_{>0}=0$ by Step~1 ($n=\sum_d\operatorname{rank}L_d$). So $\Lambda=B_0\oplus P\oplus C$.

\emph{Step 4: the isometry.} By Step~1, $L_{>0}$ and $L_{<0}=\bigoplus_{d<0}L_d$ are in perfect pairing (block by block), so $L_{<0}$ has a basis $\ell^*_j$ with
$\langle\ell_i,\ell^*_j\rangle=\delta_{ij}$. Let $g\colon V_v\to V_v$ be the $E_v$-linear map equal to $\sigma$ on $L_{\ge0}$ and with $g\ell^*_j=c_j$. It maps the basis
of $L$ formed by a basis of $L_{\ge0}$ and the $\ell^*_j$ to a basis of $\Lambda=\sigma(L_0)\oplus P\oplus C$, and it preserves all pairings between these basis
vectors: on $L_{\ge0}$ because $\sigma$ is isometric; $\langle\ell^*_i,\ell^*_j\rangle=0=\langle c_i,c_j\rangle$ ($L_{<0}$ is totally isotropic); $\langle L_0,\ell^*_j\rangle=0$
and $\langle B_0,c_j\rangle=0$; $\langle\ell_i,\ell^*_j\rangle=\delta_{ij}=\langle\sigma\ell_i,c_j\rangle$. Hence $g\in\U(V_v)$ and $gL=\Lambda$.

\emph{Step 5: $g\in U_\IVaiiiY(F_v)$.} For $d\ge0$ and $x\in L_d$, $gx-x=\sigma_dx-x\in F_{>d}$; as $L_d$ spans $V_{d,v}$, $(g-1)V_d\subseteq F_{>d}$ for $d\ge0$. In
particular $gF_{>h}=F_{>h}$ for $h\ge0$, hence $gF_{\ge-h}=gF_{>h}^\perp=F_{\ge-h}$. Let $h>0$, $x\in F_{\ge-h}$ and $y\in F_{\ge h}$. Then $gy-y\in F_{>h}\perp
gx$, so $\langle gx,y\rangle=\langle gx,gy\rangle=\langle x,y\rangle$; thus $gx-x\in F_{\ge h}^\perp=F_{>-h}$. So $(g-1)V_d\subseteq F_{>d}$ for every $d$: $g-1$ has degree
$\ge1$, and so has $g^{-1}-1=-g^{-1}(g-1)$ ($g^{-1}$ preserves every $F_{\ge d}$). Put $u_v=g^{-1}\in U_\IVaiiiY(F_v)$; then $u_v\Lambda(h)_v=L$ is graded.

\emph{Step 6: adelic assembly.} For almost all $v$, $h_v$ stabilises $\Lambda(1)_v$, so $\Lambda(h)_v=\Lambda(1)_v=\Lambda_{j,v}$, which is graded by (a); there we take
$u_v=1$. The element $u=(u_v)_v$ lies in the finite part of $U_\IVaiiiY$, hence in $R_{j,f}$, and $\Lambda(uh)=u\Lambda(h)$ is graded at every place, hence graded.
This proves (d).

\begin{unnumberedremark}[Relation to the literature]
We need a relative Witt theorem for unimodular lattices that share a direct summand, at every place
including the dyadic ones; it is proved below from \cref{IV:gf:A3local}, by a Jordan splitting and a Hensel step.
\end{unnumberedremark}

\begin{lemma}[\NumberTag{LIN}\enspace relative Witt theorem]\label{IV:gf:A3witt}
Let $\Lambda,\Lambda'$ be unimodular lattices in $V_v$ and $P\subseteq\Lambda\cap\Lambda'$ a free $\cO_v$-submodule that is a direct summand of both. Then there is
$\varsigma\in\U(V_v)$ with $\varsigma\Lambda=\Lambda'$ and $\varsigma=1$ on $P$.
\end{lemma}
\begin{proof}
The form on $P$ is $\cO_v$-valued. By \cref{IV:gf:A3local}(vi), $P=P_0\oplus P_1$ orthogonally, $P_0$ unimodular, $\langle P_1,P_1\rangle\subseteq
\mathfrak p_v\cO_v$, both free. By \cref{IV:gf:A3local}(v), $\Lambda=P_0\oplus\Lambda_1$ and $\Lambda'=P_0\oplus\Lambda'_1$ orthogonally, with $\Lambda_1=\Lambda\cap P_0^\perp$,
$\Lambda'_1=\Lambda'\cap P_0^\perp$ unimodular. We have $P_1\subseteq\Lambda_1\cap\Lambda'_1$, and $\Lambda_1\cap P=P_1$ (if $p_0+p_1\perp P_0$ then $p_0\perp P_0$, so
$p_0=0$ by unimodularity of $P_0$); hence $\Lambda_1/P_1$ embeds in $\Lambda/P$, which is projective ($P$ is a direct summand), so $\Lambda_1/P_1$ is projective
and $P_1$ is a direct summand of $\Lambda_1$; likewise of $\Lambda'_1$. Let $m_1,\dots,m_k$ be a basis of $P_1$; its Gram matrix has entries in $\mathfrak p_v\cO_v$. \Cref{IV:gf:A3compl} with $D=0$, applied in $\Lambda_1$
and in $\Lambda'_1$, gives $c_j\in\Lambda_1$, $c'_j\in\Lambda'_1$ with $\langle m_i,c_j\rangle=\langle m_i,c'_j\rangle=\delta_{ij}$, $\langle c_i,c_j\rangle=\langle
c'_i,c'_j\rangle=0$, and orthogonal decompositions $\Lambda_1=H\oplus\Lambda_2$, $\Lambda'_1=H'\oplus\Lambda'_2$ with $\Lambda_2,\Lambda'_2$ unimodular of the same rank
$n-\operatorname{rank}P_0-2k$. By \cref{IV:gf:A3local}(vi) they have orthonormal bases $(b_i)$, $(b'_i)$. Let $\varsigma$ be the $E_v$-linear map that is the
identity on $P_0$ and on the $m_i$, and sends $c_j\mapsto c'_j$, $b_i\mapsto b'_i$. It carries a basis of $\Lambda$ to a basis of $\Lambda'$ with the same Gram
matrix, so $\varsigma\in\U(V_v)$ and $\varsigma\Lambda=\Lambda'$; and $\varsigma=1$ on $P=P_0\oplus P_1$.
\end{proof}

\medskip\noindent\emph{Proof of (e).} Fix the stage $k$, write $\Lambda^-=\Lambda_j^-$ and $W=X^\perp$ (the span of the string); recall that $\mathfrak q$ is a uniformiser at the places of $Q$ and a unit
elsewhere, so $\mathfrak q$ and $\bar{\mathfrak q}$ are units at every place $w\notin Q\cup\bar Q$. Let $S_Q$ be the (finite) set of places of $F$ below $Q$.

\emph{Finiteness.} If $h$ has the bounds \eqref{IV:eq:A3bounds}, then $\bar{\mathfrak q}^{\,k}\Lambda^-\subseteq\Lambda(h)^-\subseteq\mathfrak q^{-k}\Lambda^-$. The quotient
$\mathfrak q^{-k}\Lambda^-/\bar{\mathfrak q}^{\,k}\Lambda^-$ is finite: it vanishes at the places outside $S_Q$, and at each $v\in S_Q$ it is a quotient of two lattices
in the free module $W_v$, a finitely generated torsion module over $\cO_v$, whose residue fields are finite. An $\hat\cO$-module between the two
lattices is determined by its image in this quotient, so only finitely many $\Lambda(h)^-$ occur.

\emph{Locality.} Let $h$ have the bounds and let $h^\circ\in G_f$ have the components of $h$ at the places in $S_Q$ and $1$ elsewhere. At $v\in S_Q$,
$\Lambda(h^\circ)_v=\Lambda(h)_v$. At $v\notin S_Q$, the ideles $\mathfrak q,\bar{\mathfrak q}$ are units at the places above $v$, so the bounds give
$\Lambda(h)^-_v=\Lambda^-_v$, while $\Lambda(h^\circ)_v=\Lambda(1)_v$ gives $\Lambda(h^\circ)^-_v=\Lambda^-_v$. Hence $\Lambda(h^\circ)^-=\Lambda(h)^-$.

\emph{Transitivity.} Let $h,h'\in G_f$ with $\Lambda(h)^-=\Lambda(h')^-$. Fix $v$. The unimodular lattices
$\Lambda=\Lambda(h)_v$ and $\Lambda'=\Lambda(h')_v$ have the same intersection $P=\Lambda\cap W_v=\Lambda'\cap W_v$, which is free and a direct summand of both by
\cref{IV:gf:A3local}(iii). \Cref{IV:gf:A3witt} gives $\varsigma_v\in\U(V_v)$ with $\varsigma_v\Lambda=\Lambda'$ and $\varsigma_v=1$ on $P$, hence on $W_v=E_vP$. Being
unitary, $\varsigma_v$ preserves $W_v^\perp=X_v$, so $\varsigma_v=\iota(a_v)$ with $a_v=\varsigma_v|_{X_v}\in\U(X)(F_v)$. If $\Lambda=\Lambda'$ (which holds for almost
all $v$, as $h_v,h'_v$ stabilise $\Lambda(1)_v$ for almost all $v$) take $a_v=1$. Then $a=(a_v)_v\in\U(X)_f$ and $\Lambda(\iota(a)h)=\iota(a)\Lambda(h)=\Lambda(h')$,
that is, $h'\in\iota(a)hK_0$, since two points have the same lattice if and only if they differ on the right by an element of the stabiliser $K_0$ of
$\Lambda(1)$. If $s_j=0$ ($j=m-1$), then $W=0$ and $\iota$ is an isomorphism, and the statement is trivial. This proves (e).

\begin{corollary}[\NumberTag{AUT}\enspace the form used in \cref{IV:lem:A3cut}]\label{IV:gf:A3reps}
Let $j\le m-1$, $\vartheta$ a tame character with modulus $Q$ and $k\ge0$. There is a finite set $C\subset G_f$ of points whose components are $1$ at every
place of $F$ outside $S_Q$ (``supported on $Q\cup\bar Q$''), such that for every $h\in G_f$ whose $R_{j,f}$-orbit is bounded at stage $k$ there is
$r\in R_{j,f}$ with $rh\in CK_0$; in particular the orbit meets $CK_0$.
\end{corollary}
\begin{proof}
Let $B$ be the set of points with the bounds at stage $k$. By the finiteness part there is a finite $T\subseteq B$ such that every
$\Lambda(x)^-$, $x\in B$, equals some $\Lambda(t)^-$, $t\in T$; put $C=\{t^\circ:t\in T\}$ (notation of the locality part). If the orbit of $h$ is bounded, some
$r_1\in R_{j,f}$ has $r_1h\in B$ (its lattice is also graded, which is not needed here); choose $t\in T$ with $\Lambda(t)^-=\Lambda(r_1h)^-$. By locality
$\Lambda(t^\circ)^-=\Lambda(t)^-$, and by transitivity $t^\circ\in\iota(a)r_1hK_0$ for some $a\in\U(X)_f$. So $r=\iota(a)r_1\in R_{j,f}$ (by
\cref{IV:def:A3grading}(iii), $\iota(\U(X)_f)\subseteq R_{j,f}$) satisfies $rh\in t^\circ K_0\subseteq CK_0$. If $Q=\emptyset$, then $S_Q=\emptyset$ and $C\subseteq\{1\}$.
\end{proof}
 \end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace frequency]\label{IV:lem:A3freq}
Let $\IVaiiiY,\IVaiiiY'$ be as in \cref{IV:subsec:A3unfold}, grading spaces $V=(J,x)$, $V'=(J',x')$ with finite frames $x_f$, $x'_f$; let $f$ be a finite datum (in the
frame coordinates of $\Hom(V,V')$) fixed by $\mathsf H(l)$ for all $l\in b\,\hat\cO^{\,\iota'\times\iota}$, for an idele $b$; let $\Phi_\infty$ be a Fock vector, and
$(h,h')$ adelic points of $G_V\times G_{V'}$ with $\IVaiiiCT_T(\Phi_\infty\otimes f)(h,h')\ne0$. If $r\in R_{\IVaiiiY,f}$ and $r'\in R_{\IVaiiiY',f}$ are such that
$\Lambda(rh_f)$ and $\Lambda(r'h'_f)$ are graded, then $(\bar b/\alpha)\,T_f\,\Lambda(rh_f)^+\subseteq\Lambda(r'h'_f)^-$.
\end{lemma}
\begin{proof}
The constant term is $\int_{[P]}\theta(\rho(p)\rho(T)F)\,dp$ with $F=\omega(h,h')(\Phi_\infty\otimes f)=\omega_\infty(h_\infty,h'_\infty)\Phi_\infty\otimes\omega_f(h_f,h'_f)f$ and $P$ the
maps of positive degree (Part~III, Corollary~\xlab{p3:gf:cor:factor}, for the pure tensor); $\rho(T)=\rho_\infty(T)\rho_f(T)$, and $\rho_f(T)$ acts on the finite factor as a constant of
modulus one times $\mathsf H(y)=\varrho(\alpha y)$, where $y=\alpha^{-1}x_f'^{-1}T_fx_f$ (\cref{IV:subsec:notation}; the constant is irrelevant). Here $h_f,h'_f$ are matrices in $G_f=\U(1_n)(\IVaiiiAf)$, i.e.\ in
frame coordinates. By Part~III, Lemma~\xlab{p3:lem:heisenberg}(H3), $\omega_f(h,h')f$ is fixed by $\mathsf H(l)$ for $l\in\Lambda_b:=h'_fb\hat\cO h_f^{-1}$.
For $l$ in the isotropic part $P$ of the splitting the phase of $\mathsf H(l)$ is $1$ ($\langle l,l\rangle_W=0$), so $\mathsf H(l)=\varrho(\alpha l)$; the vector $\rho_\infty(T)F$
is fixed by these operators (operators at different places commute), and \cref{IV:lem:A3isotropic}(d), in its form with the integral over $[P]$, applied to $\rho_\infty(T)F$
and the lattice $\alpha\Lambda_b$, gives $\alpha y\in(\alpha\Lambda_b\cap P)^\#+P^\perp$. Translating back by $\alpha$, the dual
$\#$ for $\psi\circ\langle\!\langle\,,\rangle\!\rangle$ becomes the dual for the Hermitian pairing $\langle\,,\rangle_W$, under which $\hat\cO$ is self-dual (Part~III,
Definition~\xlab{p3:def:heisenberg}(b)); as $h_f,h'_f$ are unitary, the Hermitian dual of $h'_fb\hat\cO h_f^{-1}$ is $h'_f\bar b^{-1}\hat\cO h_f^{-1}$. So
\[
\alpha^{-1}x_f'^{-1}T_fx_f\in h'_f\bar b^{-1}\hat\cO h_f^{-1}+P^\perp .
\]
Multiply by $\bar b$ and pass to rational coordinates ($A\mapsto x'_fAx_f^{-1}$; $P^\perp$ becomes the maps of degree $\ge0$): there is
$W=x'_fh'_fAh_f^{-1}x_f^{-1}$, $A$ integral, with $W-(\bar b/\alpha)T_f$ of degree $\ge0$; and $W$ maps $\Lambda(h_f)=x_fh_f\hat\cO^n$ into
$\Lambda(h'_f)=x'_fh'_f\hat\cO^{n'}$. Then $W_0=r'Wr^{-1}$ maps $\Lambda(rh_f)$ into $\Lambda(r'h'_f)$ and $W_0-(\bar b/\alpha)T_f$ still has degree
$\ge0$ (\cref{IV:lem:A3string}(c)), so the degree $-1$ part of $W_0$ is $(\bar b/\alpha)T_f$. The homogeneous parts of a map between graded
lattices map one into the other; since $T_f$ factors through the projection to $X^\perp$ and lands in
$X'^\perp$, we get the claim.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace sandwich]\label{IV:lem:A3sandwich}
Let $j<m-1$, let $h$ (on $Y_j$) satisfy the upper bound $\mathfrak q^k\Lambda(h)^-\subseteq\Lambda_j^-$, and let $h'$ (on $Y_{j+1}$) satisfy
$(\bar{\mathfrak q}/\mathfrak a)\,T_{j,f}\Lambda(h)^+\subseteq\Lambda(h')^-$. Then $\bar{\mathfrak q}^{\,k+1}\Lambda_{j+1}^-\subseteq\Lambda(h')^-$.
\end{lemma}
\begin{proof}
By duality (\cref{IV:lem:A3lattices}(c)) the upper bound gives $\bar{\mathfrak q}^{\,k}\Lambda_j^+\subseteq\Lambda(h)^+$. Hence, by
\cref{IV:lem:A3lattices}(b), $\bar{\mathfrak q}^{\,k+1}\Lambda_{j+1}^-=(\bar{\mathfrak q}/\mathfrak a)\bar{\mathfrak q}^{\,k}T_{j,f}\Lambda_j^+
\subseteq(\bar{\mathfrak q}/\mathfrak a)T_{j,f}\Lambda(h)^+\subseteq\Lambda(h')^-$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace upper bound or splitting]\label{IV:lem:A3split}
Let $j\le m-1$ and let $h$ satisfy the lower bound $\bar{\mathfrak q}^{\,k}\Lambda_j^-\subseteq\Lambda(h)^-$. Then either $h$ has the bounds at stage
$k$, or $s_j$ is odd and $\Lambda(h)$ \emph{splits} at some place $w\mid\pi_N$: there $\Lambda(h)^+\subseteq\Lambda(h)$ (so $\Lambda(h)_w=(\Lambda(h)\cap
X)_w\oplus\Lambda(h)^-_w$).
\end{lemma}
\begin{proof}
Duality turns the lower bound into $\mathfrak q^k\Lambda(h)^+\subseteq\Lambda_j^+$, so $\mathfrak q^k\Lambda(h)^-\subseteq\Lambda_j^+$. If $\Lambda_j^+=\Lambda_j^-$
we are done. Otherwise ($s_j$ odd) suppose $y\in\Lambda(h)^-$ with $\mathfrak q^ky\notin\Lambda_j^-$. By \cref{IV:lem:A3lattices}(a),
$\mathfrak q^ky$ generates $\Lambda_j^+$ over $\Lambda_j^-$ at some place $w\mid N$, where $\mathfrak q$ is a unit ($Q$ is prime to $N$).
Then at $w$: $\Lambda(h)^+\subseteq\Lambda_j^+=\Lambda_j^-+\hat\cO y\subseteq\Lambda(h)^-$, i.e.\ $\Lambda(h)$ splits at $w$; replacing $w$ by its
conjugate if necessary, $w\mid\pi_N$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace support]\label{IV:prop:A3support}
Let $\varphi\in S$, $y_0\in K(\pi_M)$, $1\le j\le m-1$, and suppose $\cW_j(a,x)\ne0$ for some archimedean $a$ and finite $x$. Then for every
$r'\in R_{j,f}$ for which $\Lambda(r'x)$ is graded, $r'x$ has the bounds \eqref{IV:eq:A3bounds} at stage $j$. In particular the
$R_{j,f}$-orbit of $x$ is bounded at stage $j$ (\cref{IV:lem:A3lattices}(d)).
\end{proposition}
\begin{proof}
Induction on $j$. Write $j=k+1$. By \eqref{IV:eq:A3stages}, $\cW_{k+1}(a,x)$ is an integral over $[R_k]$ of
$\cW^{\mathrm{on}}_k(\gamma)\,\IVaiiiCT_{T_k}(\Phi_{\vartheta,k})(\gamma g_k,(a,x))$, so both factors are non-zero at some $\gamma$. \emph{The orbit of $(\gamma
g_k)_f$ is bounded at stage $k$:} for $k=0$, $r=\gamma_f^{-1}\in R_{0,f}$ gives $r(\gamma g_0)_f=y_0\in K_0$, whose lattice is $\Lambda_0$ (graded,
bounds at stage $0$); for $k\ge1$, $\cW^{\mathrm{on}}_k(\gamma)=\cW_k(\gamma g_k)\ne0$ and the induction hypothesis applies. Let $r$ be a
point of the orbit with graded lattice and the bounds at stage $k$. The finite datum $\Upsilon_{\vartheta,k}$ is fixed by the Heisenberg
operators of $b\hat\cO$, $b$ a generator of the product of the level places, and $\bar b/\alpha$ has the
valuations of $\bar{\mathfrak q}/\mathfrak a$ (because $\mathfrak a=\alpha/\bar\beta$, $\beta$ generating $(\pi_M)$ at the chosen places). By
\cref{IV:lem:A3freq}, $(\bar{\mathfrak q}/\mathfrak a)T_{k,f}\Lambda(r(\gamma g_k)_f)^+\subseteq\Lambda(r'x)^-$; by \cref{IV:lem:A3sandwich},
$r'x$ has the lower bound at stage $k+1$. By \cref{IV:lem:A3split} either $r'x$ has the bounds, or $s_{k+1}$ is odd (so $k+1=2j'+2$ is even)
and $\Lambda(r'x)$ splits at some $w\mid\pi_N$. In the second case the scalar $\iota_{k+1}(z_w)$ preserves $\Lambda(r'x)$ (it is a unit scalar on
the $X$-part and the identity on the string part, which are separated at $w$), and it is trivial at every other place; as $w$ is neither
chosen nor in $Q\cup\bar Q$, $(r'x)^{-1}\iota_{k+1}(z_w)(r'x)\in K_{Y_{k+1}}(\vartheta)$. Taking $(a,r'x)$ as the outer variable of index $k+1$, \cref{IV:cor:A3even}(a) writes
$\cW_{k+1}(\gamma'(a,r'x))$ as a value of $\cW_{l,\mathcal L^{(j'+1)}(\mathrm{ev}_\vartheta(y'))\varphi}$, $y'$ = $y$ with $y_{k+1}$ replaced by
$r'x$, and \cref{IV:lem:A3evprops}(c) makes this $0$ for all $\gamma'\in R_{k+1}(\Ah)$. With $\gamma'=(1,r'^{-1})$ this contradicts
$\cW_{k+1}(a,x)\ne0$.
\end{proof}

\subsection{Integrals over $R_j(F)\backslash G_{Y_j}(\Ah)$ as coset sums}\label{IV:subsec:A3coset}
For subgroups $S,A$ of $G_f$, a subgroup $J$ and a finite set $\mathcal T$ of cosets $hJ$, the \emph{cover multiplicity}
$\IVaiiicov_{S,A,\mathcal T}(hJ)$ is the number of classes $\bar r\in S/(S\cap A)$ with $r^{-1}hJ\in\mathcal T$ ($0$ if infinitely many). It is
constant on $S$-orbits.

\begin{lemma}[\CombinatoricsTag{COMB}\enspace cuts]\label{IV:lem:A3cut}
Let $1\le j\le m-1$ and $\vartheta$ a tame character. There is a finite set $\Omega_j$ of cosets modulo $J=K_{Y_j}(\vartheta)$ (a \emph{cut})
such that, with $S=R_{j,f}$, $A=K_0$ and $\IVaiiicov=\IVaiiicov_{S,A,\Omega_j}$:
\begin{enumerate}[label=(\roman*)]
\item $\Omega_j$ is stable under $R_{j,f}\cap K_0$;
\item every $h$ with $hJ\in\Omega_j$ is integral at every place $w\nmid q$;
\item $\IVaiiicov(hJ)$ divides a power of $q$ for $hJ\in\Omega_j$;
\item $\IVaiiicov(hJ)\ne0$ whenever the $R_{j,f}$-orbit of $h$ is bounded at stage $j$.
\end{enumerate}
If $Q=\emptyset$, then $\#\Omega_j\le M^{f n_m^2}$.
\end{lemma}
\begin{proof}
By \cref{IV:lem:A3lattices}(e) in the form of \cref{IV:gf:A3reps} there is a finite set $C$ of points supported on $Q\cup\bar Q$ such that every bounded orbit meets $C K_0$.
Put $D=CK_0$, compact. For $x\in D$ there is $n$ with $(xux^{-1})^{q^n}\in K_0$ for all $u\in J$: off
$Q\cup\bar Q$ the point $x$ is integral; at $w\in Q$ an element $u\equiv1$ mod $w$ has $u^{q^n}$ arbitrarily close to $1$ (lifting the
exponent, $\#\mathbb F_w\mid q$), and conjugation by the fixed $x_w$ keeps a small neighbourhood of $1$ integral.
Let $C'$ be a set of representatives of the $S$-orbits meeting $DJ/J$, and $\Omega_j$ the saturation of $C'$ under $S\cap A$; it is finite,
being contained in the image of the compact $AD$ modulo the open $J$. (i) holds by construction, (ii) because $A$, $D$, $J$ consist of points
integral off $Q\cup\bar Q$ and every $w\in Q$ divides $q$. At a point $t=hJ\in C'$ one computes $\IVaiiicov(t)=[Z:Z\cap A]$ with
$Z=\mathrm{Stab}_S(t)=S\cap hJh^{-1}$; every element of $Z$ has its $q^n$-th power in $A$, so in the finite quotient of $Z$ by the normal core
of $Z\cap A$ every element has order dividing $q^n$, and by Cauchy's theorem the index divides a power of $q$. As $\IVaiiicov$ is constant on $S$-orbits this gives (iii) on $\Omega_j$ and (iv) on bounded orbits
(they meet $D$). If $Q=\emptyset$, (ii) puts $\Omega_j$ inside $K_0/J$, and $J$ contains the principal congruence subgroup of level $\pi_M$,
whose index in $K_0$ is at most $\#\GL_{n}(\cO/\pi_M)\le M^{fn^2}$ with $n=r+jt<n_m$.
\end{proof}
Put $\Omega_0=K(\pi_M)/K_{Y_0}(\vartheta)$ with multiplicity $1$, and $\IVaiiicov_j=\IVaiiicov_{R_{j,f},K_0,\Omega_j}$ for $1\le j\le m-1$.

\begin{lemma}[\AnalysisTag{ANA}\enspace weighted fundamental domain]\label{IV:lem:A3wfd}
Let $1\le j\le m-1$, $A=K_0$ and $a$ a function on $G_{Y_j,\infty}$. There is a constant $\kappa_j(a)\in\C$ (depending only on $a$ and the
fixed measures) such that for every level $J\subset K_0$, every finite $\mathcal T\subset G_f/J$ stable under $R_{j,f}\cap A$, every continuous
left $R_j(F)$-invariant $f$ integrable over $R_j(F)\backslash G_{Y_j}(\Ah)$ with $\IVaiiicov_{R_{j,f},A,\mathcal T}(g_f)\ne0$ wherever $f(g)\ne0$,
and every function $b$ on $G_f/J$ with
\[
\int_{[R_j]}f(rg)\,dr=[K_0:J]\,a(g_\infty)\,b(g_fJ)\qquad\text{whenever }g_fJ\in\mathcal T,
\]
one has $\displaystyle\int_{R_j(F)\backslash G_{Y_j}(\Ah)}f=\kappa_j(a)\sum_{t\in\mathcal T}\IVaiiicov(t)^{-1}b(t)$.
\end{lemma}
\begin{proof}
Choose a measurable $\beta\ge0$ on $G=G_{Y_j}(\Ah)$ with $\int_{R_j(\Ah)}\beta(rg)\,dr=1$ for all $g$ (it exists because $R_j(\Ah)$ is closed and
acts properly), let $\eta$ be the Haar measure on $R_{j,f}$ giving $R_{j,f}\cap A$ mass one, and put
$\alpha_\infty(g_\infty)=\int_{R_{j,f}}\beta(g_\infty,u)\,d\eta(u)$, $\psi(hJ)=\IVaiiicov(hJ)^{-1}$ on $\mathcal T$ and $0$ off $\mathcal T$, and
$w(g)=\alpha_\infty(g_\infty)\psi(g_f)$. Since $\mathcal T$ is stable under $R_{j,f}\cap A$, the orbit integral $\int_{R_j(\Ah)}w(rg)\,dr$
equals $\int_{R_{j,f}}\psi(u^{-1}g_f)\,d\eta(u)=1$ if $\IVaiiicov(g_f)\ne0$ and $0$ otherwise.
Unfolding in stages, $\int_{R_j(F)\backslash G}f=\int_Gw(g)\int_{[R_j]}f(rg)\,dr\,dg$; the weight vanishes
unless $g_fJ\in\mathcal T$, where the inner integral is $[K_0:J]a(g_\infty)b(g_fJ)$. The integral factorises:
$[K_0:J]\int a\,\alpha_\infty\cdot\int_{G_f}\psi b=[K_0:J]\kappa_j(a)\cdot[K_0:J]^{-1}\sum_{t\in\mathcal T}\IVaiiicov(t)^{-1}b(t)$, with
$\kappa_j(a)=\int a\,\alpha_\infty$ and $\mathrm{vol}(K_0)=1$. \emph{Integrability.} The same unfolding
applied to $|f|$ (Tonelli) gives $\int_Gw(g)\bigl|\int_{[R_j]}f(rg)dr\bigr|dg\le\int_{R_j(F)\backslash G}|f|<\infty$, i.e.\
$\int|a|\alpha_\infty\cdot\sum_{\mathcal T}\IVaiiicov^{-1}|b|<\infty$; so $a\alpha_\infty$ is integrable unless $b=0$ on $\mathcal T$, in which case both
sides vanish. We put $\kappa_j(a)=\int a\alpha_\infty$ if $a\alpha_\infty$ is integrable and $\kappa_j(a)=0$ otherwise (as for the formal proof's Bochner
integral); the identity holds in both cases.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the outer integrals as coset sums]\label{IV:prop:A3coset}
Fix $g$ and $t$. Let $0\le k\le m-1$ and let $a$ be a function of tuples $\xi=(\xi_i)_{i\ge0}$ of archimedean points. There is $c_k(a)\in\C$
such that the following holds for every tame character $\vartheta$, every $\varphi\in S$, every conjugate form $z$ on $Y_{k+1}$ and every function
$\mathsf S$ of tuples of classes $(y_iK_{Y_i}(\vartheta))_{i\ge0}$. If
\begin{equation}\label{IV:eq:A3hyp}
\Xi_{k+1}\bigl(\vartheta,\varphi,((\xi_i,y_i))_i;z\bigr)=a(\xi)\,\mathsf S\bigl((y_iK_{Y_i}(\vartheta))_i\bigr)\qquad\text{whenever }y_0\in K(\pi_M),\ y_m=1,
\end{equation}
then
\[
\int_{[G_{Y_{k+1}}]}z\cdot\Theta^{(k+1)}_\vartheta(\Pc_{g,t}\varphi)=c_k(a)\sum_{(c_0,\dots,c_k)\in\Omega_0\times\dots\times\Omega_k}
\Bigl(\prod_{i\le k}\IVaiiicov_i(c_i)\Bigr)^{-1}\mathsf S(c_0,\dots,c_k,1,1,\dots).
\]
\end{proposition}
\begin{proof}
Induction on $k$, for all $a$ and $\mathsf S$. For $k=0$ take $c_0(a)=[K_0:K(\pi_M)]\,a(g,1,1,\dots)$: by
\cref{IV:lem:A3base} the left side is $[K_0:K(\pi_M)]\sum_{c\in\Omega_0}\Xi_1$ at $g_0=(g,c)$, $g_i=1$, and \eqref{IV:eq:A3hyp} evaluates each term.

Step $k\to k+1$ ($k+1\le m-1$). Let $z$ be a conjugate form on $Y_{k+2}$ and $z'=\Theta^*_{\vartheta,k+2}z$. By the adjunction the left side for
$k+1$ equals $\int_{[G_{Y_{k+1}}]}z'\,\Theta^{(k+1)}_\vartheta(\Pc\varphi)$. Put $a'(\xi)=\kappa_{k+1}\bigl(x\mapsto a(\xi\text{ with }\xi_{k+1}=x)\bigr)$
(\cref{IV:lem:A3wfd}) and $\mathsf S'(c)=\sum_{t\in\Omega_{k+1}}\IVaiiicov_{k+1}(t)^{-1}\mathsf S(c\text{ with }c_{k+1}=t)$, and let
$c_{k+1}(a)=c_k(a')$. It suffices to check \eqref{IV:eq:A3hyp} at stage $k$ for $(z',a',\mathsf S')$. Fix $\xi,y$ with $y_0\in K(\pi_M)$, $y_m=1$, and
apply \cref{IV:lem:A3wfd} on $Y_{k+1}$ to $f=\cW_{k+1}z'$, with $J=K_{Y_{k+1}}(\vartheta)$, $\mathcal T=\Omega_{k+1}$:
\begin{itemize}
\item $f$ is continuous, left $R_{k+1}(F)$-invariant and integrable (\cref{IV:prop:A3unfold}, \cref{IV:lem:A3step}); $\Omega_{k+1}$ is stable
under $R_{k+1,f}\cap K_0$ (\cref{IV:lem:A3cut}(i));
\item if $f(h)\ne0$ then $\cW_{k+1}(h)\ne0$, so the $R_{k+1,f}$-orbit of $h_f$ is bounded at stage $k+1$ (\cref{IV:prop:A3support}; here
$\varphi\in S$ and $y_0\in K(\pi_M)$ are used), and $\IVaiiicov_{k+1}(h_f)\ne0$ (\cref{IV:lem:A3cut}(iv));
\item for $h=(x_\infty,x_f)$, take $h$ as the outer variable $g_{k+1}$ (this does not change $\cW_{k+1}$, which depends on $g_0,\dots,g_k$
only): then $\cW^{\mathrm{on}}_{k+1}(r)=\cW_{k+1}(rh)$, and \cref{IV:lem:A3step} with \eqref{IV:eq:A3hyp} at stage $k+1$ gives
$\int_{[R_{k+1}]}f(rh)\,dr=[K_0:J]\,\Xi_{k+2}(z)=[K_0:J]\,a(\xi\text{ with }\xi_{k+1}=x_\infty)\,\mathsf S(y\text{ with }y_{k+1}=x_f)$.
\end{itemize}
\Cref{IV:lem:A3wfd} now gives $\Xi_{k+1}(z')=a'(\xi)\mathsf S'((y_iK_{Y_i}(\vartheta))_i)$.
\end{proof}

\subsection{The top of the chain}\label{IV:subsec:A3top}
\begin{lemma}[\NumberTag{LIN}\enspace branching]\label{IV:lem:A3branch}
Let $A$ be the integral branching matrix of \cref{IV:def:chain}(viii), from $W_\lambda(X_m)$ to the weight $W_{\lambda^\circ}$ of $Y_m$. Every
complex linear map $B$ with $B\rho(\operatorname{diag}(a,1))=\rho^\circ(a)B$ for all $a\in G_{Y_m,\infty}=\prod_\tau\U(n_m-1)$ is a multiple of
$A$.
\end{lemma}
\begin{proof}
\emph{Idea of the proof.} The space of intertwiners embeds into the space of linear forms on $W_\lambda(X_m)$ that are eigenvectors of a
Borel subgroup $B'$ of $\prod_\tau\GL_{n_m-1}(\C)$ with a fixed character. Such a form is determined by one value, because $B'$ times
the upper triangular group of $\prod_\tau\GL_{n_m}(\C)$ has an open orbit in $\prod_\tau\GL_{n_m}(\C)$. So the intertwiners form a space of
dimension $\le1$, which contains the non-zero matrix $A$. (Over $\C$ this is the multiplicity-one half of the classical branching law for $\GL_{n-1}\subset\GL_n$, due to Weyl; see
\cite[Thm.~8.1.1, p.~364]{GoodmanWallach2009}, for one factor $\GL_{n-1}(\C)\subset\GL_n(\C)$ embedded as here by $y\mapsto\operatorname{diag}(y,1)$, and for
irreducible regular representations. Since only multiplicity one is needed, with the integral intertwiner $A$, we give the short
proof through the open orbit, \cref{IV:gf:bigcell}.)

Throughout, $n=n_m\ge2$, $G=\prod_{\tau\in\Phi}\GL_n(\C)$, $G'=\prod_{\tau\in\Phi}\GL_{n-1}(\C)$, embedded in $G$ by
$a\mapsto\operatorname{diag}(a,1)$ (componentwise); $B^+\subset G$ is the group of upper triangular matrices, $T\subset B^+$ the diagonal
matrices, $B'^-\subset G'$ the group of lower triangular matrices. A \emph{holomorphic representation} of $G$ (or $G'$, $T$) is a
homomorphism to $\GL(V)$, $V$ a finite-dimensional complex vector space, whose matrix entries are holomorphic functions on the group.

\begin{lemma}[\NumberTag{LIN}\enspace an open orbit]\label{IV:gf:bigcell}
Let $u\in\GL_n(\C)$ be the matrix $1+\sum_{i<n}E_{n,i}$ (its last row is $(1,\dots,1)$), and $u$ also the element $(u)_\tau$ of $G$. The map
$\mu\colon B'^-\times B^+\to G$, $(b',b)\mapsto\operatorname{diag}(b',1)\,u\,b$, has bijective differential at $(1,1)$; hence its image
contains an open neighbourhood of $u$ in $G$.
\end{lemma}
\begin{proof}
It suffices to treat one factor $\tau$. The tangent spaces are $\mathfrak b'^-$ (lower triangular $(n-1)\times(n-1)$ matrices, viewed as
$n\times n$ matrices supported in the first $n-1$ rows and columns) and $\mathfrak b^+$ (upper triangular $n\times n$ matrices), of
dimensions $\frac{n(n-1)}2$ and $\frac{n(n+1)}2$; the sum is $n^2=\dim\mathfrak{gl}_n$. The differential is $(X,Y)\mapsto Xu+uY$, so it
suffices to show that it is injective, i.e.\ that $X\in\mathfrak b'^-$ and $u^{-1}Xu\in\mathfrak b^+$ imply $X=0$ (then $Y=-u^{-1}Xu=0$).
Write $u=1+e_ns$ with $e_n$ the last standard column vector and $s=(1,\dots,1,0)$; then $se_n=0$, $u^{-1}=1-e_ns$, and $Xe_n=0$ because
the last column of $X$ vanishes. Hence
\[
u^{-1}Xu=(1-e_ns)X(1+e_ns)=X-e_n\,(sX).
\]
Its first $n-1$ rows are those of $X$; they are upper triangular only if the $(n-1)\times(n-1)$ block of $X$ is diagonal,
$X=\operatorname{diag}(x_1,\dots,x_{n-1},0)$. Its last row is then $-sX=-(x_1,\dots,x_{n-1},0)$, whose entries left of the diagonal
must vanish: $x_1=\dots=x_{n-1}=0$. So $X=0$. The last assertion is the holomorphic inverse function theorem.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace extremal weight vectors]\label{IV:gf:hwv}
Let $V$ be a non-zero holomorphic representation of $G$ (resp.\ of $G'$). Then $V$ contains a non-zero vector $v$ with $bv=\chi(b)v$ for all
$b\in B^+$ (resp.\ $b\in B'^-$), for a holomorphic character $\chi$.
\end{lemma}
\begin{proof}
We treat $G$ and $B^+$; for $G'$ and $B'^-$ exchange "upper" and "lower" (and $n$ and $n-1$). \emph{Weights.} The compact torus
$T_c=T\cap\prod_\tau\U(n)$ is abelian; averaging any Hermitian inner product over it gives an invariant one, so the commuting unitary operators
$\rho(t)$, $t\in T_c$, are simultaneously diagonalisable, and $V=\bigoplus_\mu V_\mu$ where $t$ acts on $V_\mu$ by a continuous character
$\mu$ of $T_c$, i.e.\ $\mu(t)=\prod_{\tau,i}t_{\tau,i}^{\mu_{\tau,i}}$ with $\mu_{\tau,i}\in\Z$. For $v\in V_\mu$ and $\eta\in V^*$ the functions
$t\mapsto\eta(\rho(t)v)$ and $t\mapsto\mu(t)\eta(v)$ are holomorphic on $T\cong(\C^\times)^{n\Phi}$ and agree on $T_c$, a totally real
submanifold of maximal dimension; hence they agree on $T$ (the difference, a Laurent series, has vanishing coefficients). So $T$ acts on $V_\mu$
by $\mu$. \emph{Raising.} For $i<j$ (in one factor $\tau$) and $s\in\C$ put $x_{ij}(s)=1+sE_{ij}\in B^+$; $s\mapsto\rho(x_{ij}(s))$ is a
holomorphic one-parameter group, so $\rho(x_{ij}(s))=\exp(sN_{ij})$ with $N_{ij}=\frac{d}{ds}\rho(x_{ij}(s))|_{s=0}$. From
$tx_{ij}(s)t^{-1}=x_{ij}(t_it_j^{-1}s)$ we get $\rho(t)N_{ij}\rho(t)^{-1}=t_it_j^{-1}N_{ij}$, so $N_{ij}V_\mu\subset V_{\mu+\epsilon_i-\epsilon_j}$
($\epsilon_i$ the $i$-th coordinate character of the factor $\tau$). Order the finitely many weights occurring in $V$ by $\mu\preceq\mu'$ iff
$\mu'-\mu$ is a sum of characters $\epsilon_i-\epsilon_j$, $i<j$ (in the same factor); choose $\mu$ maximal. Then $N_{ij}V_\mu=0$ for all $i<j$, so
every $x_{ij}(s)$ fixes $V_\mu$ pointwise. The elements $x_{ij}(s)$ generate the group $U^+$ of upper unitriangular matrices, and
$B^+=TU^+$; so every non-zero $v\in V_\mu$ satisfies $bv=\mu(b_{\mathrm{diag}})v$, $b_{\mathrm{diag}}$ the diagonal of $b$, a holomorphic character
of $B^+$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace multiplicity one]\label{IV:gf:multone}
Let $V$ be an irreducible holomorphic representation of $G$ and $V'$ an irreducible holomorphic representation of $G'$. Then the space of
linear maps $\phi\colon V\to V'$ with $\phi\circ\rho_V(\operatorname{diag}(a,1))=\rho_{V'}(a)\circ\phi$ for all $a\in G'$ has dimension at most
one.
\end{proposition}
\begin{proof}
The dual $V'^*$ (with $a\cdot\xi=\xi\circ\rho_{V'}(a)^{-1}$) is an irreducible holomorphic representation of $G'$ (a $G'$-stable subspace of $V'^*$
has a $G'$-stable annihilator in $V'$). By \cref{IV:gf:hwv} it contains $\xi'\ne0$ with $\xi'\circ\rho_{V'}(b')=\chi'(b')\,\xi'$ for $b'\in B'^-$, for a
character $\chi'$ (apply the lemma to $V'^*$ and replace $\chi'$ by $\chi'(b'^{-1})$). Likewise $V$ contains $v_+\ne0$ with
$\rho_V(b)v_+=\lambda_+(b)v_+$ for $b\in B^+$. Since $V$ is irreducible, $V$ is spanned by $\rho_V(G)v_+$, and $V'^*$ is spanned by the
translates $\xi'\circ\rho_{V'}(a)$, $a\in G'$.

\emph{Step 1: $\phi\mapsto\xi'\circ\phi$ is injective.} If $\xi'\circ\phi=0$, then for $a\in G'$ also
$\xi'\circ\rho_{V'}(a)\circ\phi=\xi'\circ\phi\circ\rho_V(\operatorname{diag}(a,1))=0$, so every element of $V'^*$ kills $\phi(V)$ and $\phi=0$.

\emph{Step 2: the forms $\eta=\xi'\circ\phi$ lie in a space of dimension $\le1$.} Each satisfies
$\eta\circ\rho_V(\operatorname{diag}(b',1))=\chi'(b')\,\eta$ for $b'\in B'^-$. For such $\eta$ put $f_\eta(g)=\eta(\rho_V(g)v_+)$, a holomorphic
function on $G$. Then $f_\eta(\operatorname{diag}(b',1)\,g\,b)=\chi'(b')\lambda_+(b)f_\eta(g)$. With $u$ and $\mu$ from \cref{IV:gf:bigcell},
$f_\eta(\mu(b',b))=\chi'(b')\lambda_+(b)\,f_\eta(u)$. If $f_\eta(u)=0$, then $f_\eta$ vanishes on the image of $\mu$, which contains a non-empty
open set; as $G$ is connected and $f_\eta$ holomorphic, $f_\eta=0$, i.e.\ $\eta$ vanishes on $\rho_V(G)v_+$, hence $\eta=0$. So $\eta\mapsto
f_\eta(u)=\eta(\rho_V(u)v_+)$ is an injective linear form on the space of these $\eta$, which therefore has dimension $\le1$. With Step~1 the
claim follows.
\end{proof}

\emph{Proof of the lemma.} \emph{(i) The two representations.} At each $\tau$, $W_{\lambda_\tau}(X_m)$ is a module of $\GL_{n}$ realised by
products of minors times a power of the determinant, and $W_{\lambda^\circ_\tau}$ one of $\GL_{n-1}$ (Part~III, Definition~\xlab{p3:def:algform});
let $S_\tau(g)$, $S^\circ_\tau(g)$ be the matrices of $g\in\GL_n(\C)$, resp.\ $\GL_{n-1}(\C)$, in the standard bases. Their entries are polynomials in
the entries of $g$ and $\det g^{-1}$, hence holomorphic, and $S=\bigotimes_\tau S_\tau$, $S^\circ=\bigotimes_\tau S^\circ_\tau$ are holomorphic
representations of $G$, $G'$. They are irreducible: the restriction of $S$ to the compact group $\prod_\tau\U(n)$ is, up to the automorphism
$g\mapsto\bar g$ of that group, the representation $\rho_\lambda$ of Part~III, Lemma~\xlab{p3:lem:defalg}, which is irreducible (it is the
contragredient of the irreducible representation $\pi_{\lambda'}$ of that lemma); a $G$-stable subspace is $\prod_\tau\U(n)$-stable; and likewise for
$S^\circ$. \emph{(ii) From unitary to complex points.} For unitary $a$ the action $\rho$ of the statement is $S(\operatorname{diag}(\bar a,1))$, resp.\
$S^\circ(\bar a)$, $\bar a$ the entrywise complex conjugate ($=(a^{\mathsf T})^{-1}$; Part~III, Definition~\xlab{p3:def:algform}). As $a\mapsto\bar a$ is a
bijection of $\prod_\tau\U(n-1)$, the hypothesis on $B$ says $F(a):=B\,S(\operatorname{diag}(a,1))-S^\circ(a)B=0$ for all $a\in\prod_\tau\U(n-1)$.
Each entry of $F$ is holomorphic on $G'$. Near $1$, write $a=\exp(Z)$ with $Z$ in a neighbourhood of $0$ in $\bigoplus_\tau\mathfrak{gl}_{n-1}(\C)$; the
function $Z\mapsto F(\exp Z)$ is holomorphic and vanishes for $Z$ skew-Hermitian, a real subspace $\mathfrak k$ with $\mathfrak k\oplus i\mathfrak k=
\bigoplus_\tau\mathfrak{gl}_{n-1}(\C)$; all its partial derivatives at $0$ are therefore $0$ (they can be computed along $\mathfrak k$), so it vanishes
near $0$, and $F=0$ on the connected group $G'$. (This is Weyl's unitary trick, written out.) \emph{(iii) Conclusion.} By (i), (ii) and
\cref{IV:gf:multone}, the maps $B$ of the statement form a space of dimension $\le1$. The branching matrix $A$ belongs to it: by Part~III,
Lemma~\xlab{p3:lem:weiltoolkit}(T6) with $z=1$, $A\,\rho_{X_m}(\operatorname{diag}(a,1))=\rho_{Y_m}(a)\,A$ for $a\in\U(Y_m)$, and $A\ne0$ (T6).
Hence every $B$ is a multiple of $A$.

\emph{Remarks.} (1) The determinant exponents play no role: twisting $S$ by $\det^{e}$ and $S^\circ$ by $\det^{e'}$ keeps both irreducible, and
\cref{IV:gf:multone} applies to any pair of irreducible representations. When the weights do not interlace the space of intertwiners is $0$;
for the weights of the chain they interlace, and the non-vanishing of $A$ is the content of the last clause of (T6).
(2) Over $\C$ the proposition is the multiplicity-one half of the classical branching rule for $\GL_{n-1}\subset\GL_n$; we do not need the
interlacing description of the constituents.
 \end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace the top stage]\label{IV:lem:A3top}
For every linear form $l$ on $W_\lambda(X_m)$ there is $C(l)\in\C$ such that for every form $x$ on $Y_m$ of the type of the lower chain, every
algebraic form $\psi$ on $X_m$ of weight $(\lambda,\mathsf e_m)$ and every function $\mathsf F$ on $G_{Y_m}(\Ah)$ with
$\mathsf F(k)=l\bigl(\rho(\operatorname{diag}(k_\infty,1)^{-1})\psi(\operatorname{diag}(k_f,1))\bigr)$,
\[
\int_{[G_{Y_m}]}\mathsf F\cdot\bar x=C(l)\,\langle x,\res\psi\rangle .
\]
\end{lemma}
\begin{proof}
$Y_m$ is standard definite, so $G_{Y_m,\infty}$ is compact of mass one and $x$ corresponds to an algebraic form $x^{\mathrm{alg}}$ with
$\overline{x(a,h)}=\langle x^{\mathrm{alg}}(h),\rho^\circ(a)v^+\rangle$ for a fixed highest weight vector $v^+$ (Part~III, Lemma~\xlab{p3:lem:defalg}). The integral over
$[G_{Y_m}]$ is the class integral over $\Gamma\backslash G_f$ of the integrals over $G_{Y_m,\infty}$ (all stabilisers trivial at the levels
involved). For fixed $h$, with $w=\psi(\operatorname{diag}(h,1))$,
\begin{gather*}
\int_{G_{Y_m,\infty}}l\bigl(\rho(\operatorname{diag}(a,1)^{-1})w\bigr)\langle x^{\mathrm{alg}}(h),\rho^\circ(a)v^+\rangle\,da=\langle x^{\mathrm{alg}}(h),Bw\rangle,\\
B=\int\rho^\circ(a)\,(v^+\otimes l)\,\rho(\operatorname{diag}(a,1))^{-1}da ,
\end{gather*}
and $B$ is an intertwiner as in \cref{IV:lem:A3branch}, so $B=C'(l)A$. Hence the left side is $C'(l)$ times the class integral of
$h\mapsto\langle x^{\mathrm{alg}}(h),A\psi(\operatorname{diag}(h,1))\rangle$. By Schur orthogonality on the compact group (Part~III, Lemma~\xlab{p3:lem:defalg}),
$\langle x,\res\psi\rangle$ is $(\dim W_{\lambda^\circ})^{-1}$ times the class integral of the pairing of $x^{\mathrm{alg}}$ with $\res\psi$, and
$\res\psi=\prod_\tau\tau(\bar\pi_N)^{-\beta_\tau}\,A\psi(\operatorname{diag}(\cdot,1))$ (\cref{IV:def:chain}(viii)). So
$C(l)=C'(l)\dim W_{\lambda^\circ}\prod_\tau\tau(\bar\pi_N)^{\beta_\tau}$.
\end{proof}

\subsection{The seesaw tensor and the internal constant}\label{IV:subsec:A3c0}
For a tame character $\vartheta$ define the \emph{seesaw tensor}
\begin{equation}\label{IV:eq:A3tensor}
\phi^{\mathrm{ss}}_\vartheta=\sum_{(c_0,\dots,c_{m-1})\in\Omega_0\times\dots\times\Omega_{m-1}}\Bigl(\prod_{i<m}\IVaiiicov_i(c_i)\Bigr)^{-1}
\mathrm{ev}_\vartheta(c_0,\dots,c_{m-1},1),
\end{equation}
a tensor of finite data for the chain $X_0\to\dots\to X_m$ grouped by pairs; by \cref{IV:lem:A3evprops}(a) the evaluated datum is a
function of the classes.

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace the internal constant]\label{IV:prop:A3c0}
Fix $g$ and $t$. There is $c_0\in\C$ such that for every tame character $\vartheta$ and every $\varphi\in S$
\[
\Theta_\vartheta(\Pc_{g,t}\varphi)=c_0\cdot\res\bigl(\mathcal L_\vartheta(\phi^{\mathrm{ss}}_\vartheta)\varphi\bigr).
\]
\end{proposition}
\begin{proof}
Let $a(\xi)=C(l_{\mathrm{top}}(\xi))$ with $l_{\mathrm{top}}$ from \cref{IV:cor:A3even}(b) and $C$ from \cref{IV:lem:A3top}, and let $c_0=c_{m-1}(a)$
from \cref{IV:prop:A3coset}. Fix $\vartheta$, $\varphi$ and a form $x$ on $Y_m$, and put $z=\bar x$, $\mathsf S(y)=\langle
x,\res\mathcal L_\vartheta(\mathrm{ev}_\vartheta(y))\varphi\rangle$. If $y_m=1$, \cref{IV:cor:A3even}(b) says that $\cW_m$ has the form $\mathsf F$ of
\cref{IV:lem:A3top} for $l=l_{\mathrm{top}}(\xi)$ and $\psi=\mathcal L_\vartheta(\mathrm{ev}_\vartheta(y))\varphi$, so $\Xi_m(z)=a(\xi)\mathsf S(y)$, which is
\eqref{IV:eq:A3hyp} for $k=m-1$. Hence $\langle x,\Theta_\vartheta\Pc\varphi\rangle=c_0\sum_c(\prod\IVaiiicov_i)^{-1}\mathsf S(c,1)=c_0\langle
x,\res\mathcal L_\vartheta(\phi^{\mathrm{ss}}_\vartheta)\varphi\rangle$ by linearity of $\mathcal L_\vartheta$ and $\res$ in the tensor. Both sides lie in the finite-dimensional space of forms on $Y_m$ of the type of the lower chain (Part~III,
Proposition~\xlab{p3:prop:typeiscusp}), on which the Petersson product is non-degenerate; as $x$ is arbitrary in that space, the claim follows. The constant $c_0$ is built from $[K_0:K(\pi_M)]$, the real integrals
$\kappa_j$ and $C(l_{\mathrm{top}})$ ($l_{\mathrm{top}}$ is built from the linear forms of \cref{IV:lem:A3fock}, which absorb the factors $[K_0(X_j):K_j]^{-1}$ of the normalisation
\eqref{IV:eq:liftdef}); none depends on $\vartheta$ or $\varphi$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace joint invariance of the seesaw tensor]\label{IV:lem:A3inv}
For every tame character $\vartheta$ and every $(b_j)\in\prod_{j<m}K_j$, with $b_m=1$, the tensor $\phi^{\mathrm{ss}}_\vartheta$ is fixed by
$\bigotimes_{i\le\varrho}\bigl(\omega(b_{2i},b_{2i+1})\otimes\omega(b_{2i+1},b_{2i+2})\bigr)$.
\end{lemma}
\begin{proof}
Let $h_j=\iota_j(b_j)\in R_{j,f}\cap K(\pi_M)$ for $j\le m-1$ (\cref{IV:lem:A3evprops}(b)), $h_m=1$. Left multiplication by $h_j$ permutes
$\Omega_j$: for $j=0$ because $h_0\in K(\pi_M)$, for $j\ge1$ by \cref{IV:lem:A3cut}(i); and $\IVaiiicov_j(h_jc)=\IVaiiicov_j(c)$ since $\IVaiiicov_j$ is
constant on $R_{j,f}$-orbits. Substituting $c\mapsto hc$ in \eqref{IV:eq:A3tensor} and applying
\cref{IV:lem:A3evprops}(b) gives the claim.
\end{proof}

\subsection{Finite evaluation: admissible combinations of glued translates}\label{IV:subsec:A3adm}
For $x\in\Trans$ let $\phi_j(x)$ be the Heisenberg translate by $x_j$ of the integral vacuum of $\Hom(X_j,X_{j+1})$ (\cref{IV:def:chain}(vi))
and $\Glue(x)=\bigotimes_{i\le\varrho}\Glue_i\bigl(\phi_{2i}(x)\otimes\phi_{2i+1}(x)\bigr)$ the glued vacuum (\cref{IV:def:chain}(vii)), so that
$\Glue\Psi=\sum_x\Psi(x)\Glue(x)$. Put $B_M=M^{fn_m^2}$. We say that a vector $v$ is an \emph{admissible combination} of vectors $v(x)$,
$x\in\mathcal A$, \emph{with denominator $d$ and size $B$ (for $\vartheta$)} if $v=\sum_xr_xv(x)$ with $r$ finitely supported on $\mathcal A$,
every $d\,r_x$ integral at every $\iota$ over a prime $\ell\nmid q$, and, if $Q=\emptyset$, $\sum_x|\sigma(r_x)|\le B$ for all $\sigma\in\Aut(\C)$.
Substitution of admissible combinations multiplies denominators and sizes.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{LIN}\enspace evaluated data are admissible]\label{IV:lem:A3evadm}
There is $C_1\in\C$ such that for every tame character $\vartheta$ and all finite points $y_k$ of $G_{Y_k}$ integral at every place $w\nmid q$,
the tensor $\mathrm{ev}_\vartheta(y)$ is an admissible combination of the vectors $C_1\Glue(x)$, $x\in\Adm(q)$, with denominator $B_M^{2m}$ and size $1$.
\end{lemma}
\begin{proof}
\emph{Idea of the proof.} A datum of the lower chain is, by finite Fourier inversion on matrices modulo the level places, a mean of
translates of the vacuum, and the Weil operator of a point integral away from $q$ moves a translate to a mean of translates
(\cref{IV:gf:evlevel}). The join of two translates is a translate (\cref{IV:gf:evjoin}). The finite zero term along $\mathcal D_i$ sends a
translate to $0$ or to a translate of the zero term of the vacuum, and the latter is a multiple of the sum of the translates of the vacuum
of $W_{00}$ over representatives of an explicit unimodular lattice, the neighbour lattice (\cref{IV:gf:evzero,IV:gf:evpair}). Its
representatives above $N$ reproduce the gluing $\Glue_i$; those away from $N$ occur only for the last pair and cost the denominator of one
scaled row (\cref{IV:gf:evtrans}). Counting matrices modulo $\pi_M$ gives the denominator.

\emph{Conventions.} Spaces are those of Part~III, Definition~\xlab{p3:def:space}; all finite vectors and maps are written in frame
coordinates. For spaces $V,V'$ of ranks $n,n'$ and $W=\Hom(V,V')$ we have $W(\Af)=M_{n'\times n}(\Af)$ with $\langle x,y\rangle_W=\operatorname{tr}(x^*y)$,
$x^*=\bar x^{\mathsf T}$, the lattice $L_W=M_{n'\times n}(\hat\cO)$, the vacuum $\phi^0_W$, the scaled operators $\mathsf H_W$ (\cref{IV:subsec:notation}),
and the \emph{translates} $\phi^0_W[x]:=\mathsf H_W(x)\phi^0_W$. For an adele $a$, $\bar a$ is its conjugate ($(\bar a)_w=\overline{a_{\bar w}}$); the adjoint
$A^*$ of a matrix over $\Af$ is its conjugate transpose (frames are isometries, so this is the adjoint for the forms). A finite vector
$x=(x_b)$ \emph{has denominators $d=(d_b)$ away from $q$} if $d_bx_b\in\cO_w$ at every finite place $w\nmid q$; a complex number is
\emph{integral away from $q$} if it is integral at every $\iota$ over a prime $\ell\nmid q$. We write $\pi$ for the principal idele of $\pi_N$, $P$ for
the set of places dividing $\pi_N$, $\mathcal C$ for the chosen places, $\mathbf 1_S$ for the idempotent of a set $S$ of places, and $\nu\in\hat\cO^\times$
for the unit with $\nu\bar\nu=-1$ of Part~III, Definition~\xlab{p3:def:space}. Facts used: $N=\pi\bar\pi$, $\pi$ is a uniformiser at $P$ and a unit
elsewhere, the places above $N$ are $P\sqcup\bar P$, all of degree one, and $\pi_M\cO_E=\prod_{w\in\mathcal C}w$ with $\mathcal C\cap\bar{\mathcal C}=\emptyset$
(Part~III, Lemma~\xlab{p3:lem:chosen}); $N\ne p_0,p_1$ (Part~II, Lemma~\xlab{lem:data-basic}(f),(j) give $N\ge b^m>b^{11}\ge p_i$) and
$\gcd(q,MN)=1$ (Part~III, Definition~\xlab{p3:def:twist}(a)), so $\mathcal C\cup\bar{\mathcal C}$, the places above $N$ and the places dividing $q$ are
pairwise disjoint. Let $\beta$ be the idele of Part~III, Definition~\xlab{p3:def:lattice}, and $\delta:=\beta/\bar\beta$: it has norm one, $\delta=1$ off
$\mathcal C\cup\bar{\mathcal C}$, and $\operatorname{ord}_w\delta=1$, $\operatorname{ord}_{\bar w}\delta=-1$ for $w\in\mathcal C$.

\emph{Inputs.} From Part~III: (H1)--(H3) of Lemma~\xlab{p3:lem:heisenberg}, (T1) of Lemma~\xlab{p3:lem:weiltoolkit}, Definitions~\xlab{p3:def:heisenberg},
\xlab{p3:def:weilrep}, \xlab{p3:def:u1char} (the lemmas are proved there, from the cited base items of Part~III, Lemma~\xlab{p3:gf:lem:base}). We use them in the following consequences.
\begin{enumerate}[label=(I\arabic*)]
\item\label{IV:gf:ev:I1} Write $\mathsf H(x)\mathsf H(y)=\epsilon(x,y)\mathsf H(x+y)$ ((H1)); explicitly $\epsilon(x,y)=\psi_f(\jmath\alpha\bar\alpha\,\bar c_\jmath\langle y,x\rangle_W)$ (Part~III, equation~\xlab{p3:gf:eq:Hcomp} in the proof of Lemma~\xlab{p3:lem:heisenberg}). By (H3), $\epsilon(hxg^{-1},hyg^{-1})=\epsilon(x,y)$ for finite $(g,h)$; with
(H1), $y\mapsto\mathsf H(hyg^{-1})$ is a homomorphism on $L_W$. For the unscaled operators $\varrho(X)\varrho(Y)=\beta_\varrho(X,Y)\varrho(X+Y)$ with the bicharacter
$\beta_\varrho$ ($\beta$ of \cref{IV:lem:A3partIII}(d)) (a function of $\langle X,Y\rangle_W$, as used in \cref{IV:lem:A3CT}); since $\mathsf H(x)=\psi_f(\frac12c_\jmath\jmath\alpha\bar\alpha\langle
x,x\rangle_W)\varrho(\alpha x)$, we get: \emph{if $\langle x,y\rangle_W=0$ then $\mathsf H(x)\mathsf H(y)=\mathsf H(y)\mathsf H(x)=\mathsf H(x+y)$}, e.g.\ when $x,y$ are supported over
disjoint sets of places of $E^+$; and $\mathsf H(x)\mathsf H(y)=\chi_y(x)\mathsf H(y)\mathsf H(x)$ with $\chi_y(x)=\psi_f(\langle\!\langle\alpha x,\alpha y\rangle\!\rangle)=\psi_f(\jmath\alpha\bar\alpha\langle y,x\rangle_W)$, a root of unity, additive in $x$ and in $y$ ($\psi_f$ the standard character; \cref{IV:lem:A3partIII}(d)).
\item\label{IV:gf:ev:I2} (Self-duality, Part~III, Definition~\xlab{p3:def:weildata}(b).) If $T\subset\Af(E)$ is an $\hat\cO$-module with $\psi_f(\jmath\alpha\bar\alpha t)=1$ for
all $t\in T$, then $T\subset\hat\cO$. Hence $\{y:\chi_y(l)=1\ \forall l\in L_W\}=L_W$.
\item\label{IV:gf:ev:I3} (Uniqueness of the vacuum, Part~III, Lemma~\xlab{p3:gf:lem:weilfix}, stated there for every space in frame coordinates, in particular for $W$.) The finite data fixed by all $\mathsf H_W(l)$, $l\in L_W$, are
the multiples of $\phi^0_W$.
\item\label{IV:gf:ev:I4} (Schr\"odinger model at a split place.) Let $w\ne\bar w$ and $v=w\bar w$. In the Schr\"odinger model $\cS(M_{n'\times n}(E_w))$ at $v$
(Part~III, \S\xlab{p3:subsec:weilrep}, models (i)), whose vacuum is $\mathbf 1_{M(\cO_w)}$, an operator $\mathsf H(y)$ with $y$ supported at $\bar w$ is $\varrho(\alpha y)$
($\langle y,y\rangle_W=0$) and acts by multiplication by $X\mapsto e_w(y,X)$, where $e_w(y,X)=\psi_v(\langle\!\langle\alpha X,\alpha y\rangle\!\rangle)=\psi_0(\langle y^c,X\rangle)$
($y^c\in M(E_w)$ the conjugate of the component of $y$ at $\bar w$, $\psi_0=\psi_f(\jmath\alpha\bar\alpha\,\cdot)$) is a root of unity, bi-additive
and $\cO_{E,v}$-sesquilinear (Part~III, Lemma~\xlab{p3:gf:lem:schrA}(c2), with $A=\{w\}$). By
\ref{IV:gf:ev:I2} for the product lattice $M(\cO_w)\times M(\cO_{\bar w})$, $\{y:e_w(y,X)=1\ \forall X\in\varpi^kM(\cO_w)\}=\bar\varpi^{-k}M(\cO_{\bar w})$
for $k\ge0$, $\varpi$ a uniformiser at $w$ and $\bar\varpi$ its conjugate.
\item\label{IV:gf:ev:I5} (The join, \cref{IV:gf:join} in the proof of \cref{IV:prop:A3double}, proved there.) For spaces $V,V',V''$, $(\rho(w)F)\boxtimes(\rho(w')F')=\rho(w^\dagger,w')(F\boxtimes F')$,
$w^\dagger$ the adjoint of $w\colon V\to V'$ for the forms of $V,V'$, and $\boxtimes$ is injective with image the finite data. We fix the finite frame of $V^-$
to be $s\,x_V$, $s:=\bar\nu\bar\alpha\alpha^{-1}$ ($(sx_V)^{\mathsf H}(-J)(sx_V)=-s\bar s=1$); the frame of $V^-\oplus V''$ is $\operatorname{diag}(sx_V,x_{V''})$.
\end{enumerate}
\noindent\emph{Proof of \ref{IV:gf:ev:I4}.} This is Part~III, Lemma~\xlab{p3:gf:lem:schrA}(c2) for the space $W$ and $A=\{w\}$: there, for $y$ supported on
$\bar w$, $\mathsf H(y)=\varrho(\alpha y)$ multiplies by $T\mapsto\psi_0(\langle y^c,T\rangle)=\psi_v(\langle\!\langle\alpha T,\alpha y\rangle\!\rangle)$. It is a root of unity ($\psi_0$ takes
root-of-unity values), additive in $y$ and in $X$, and $\psi_0(\langle(ty)^c,X\rangle)=\psi_0(\langle y^c,\bar tX\rangle)$, hence sesquilinear. The annihilator: $\psi_0(\langle y^c,X\rangle)=1$
for all $X\in\varpi^kM(\cO_w)$ iff $\varpi^ky^c\in M(\cO_w)$ (self-duality of $\cO_w$ for $\psi_0$, Part~III, Lemma~\xlab{p3:gf:loc:psi0}(c)), i.e.\
$y\in\bar\varpi^{-k}M(\cO_{\bar w})$.
\noindent\emph{(T1) and the uniqueness of the vacuum for every frame-standard $W$.} Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T1) and
Lemma~\xlab{p3:gf:lem:weilfix} are stated for every space of rank $N$ in frame coordinates (lattice $\hat\cO^N$, the representation $\omega_V$ of Part~III,
Definition~\xlab{p3:def:weilrep}(a), without characters). We apply them to $W=\Hom(Y_k,Y_{k+1})$, $\Hom(V',V^-\oplus V'')$ and $W_{00}$, i.e.\ to the standard Hermitian
space of rank $nn'$ with lattice $M_{n'\times n}(\hat\cO)$: in \cref{IV:gf:evlevel}(b) ((T1)) and in \cref{IV:gf:evjoin}, \cref{IV:gf:evzero}(c) (uniqueness).
(T1) is applied to $\omega_W$ without characters; in \cref{IV:gf:evlevel}(b) the characters are carried separately by the scalar $c$.

\ref{IV:gf:ev:I1} uses the convention for the bicharacter $\beta$ of \cref{IV:lem:A3partIII}(d); \ref{IV:gf:ev:I4} uses the formulas of the Schr\"odinger model written out in
Part~III, Lemma~\xlab{p3:gf:lem:schrA}; \ref{IV:gf:ev:I5} fixes a frame that \cref{IV:def:A3ev} leaves implicit.

\begin{lemma}[\NumberTag{LIN}\enspace calculus of admissible combinations]\label{IV:gf:evcalc}
(a) If $v=\sum_xr_xv(x)$ is an admissible combination of the $v(x)$, $x\in\mathcal A$, with denominator $d$ and size $B$, and each $v(x)$ is one of
the $v'(x')$, $x'\in\mathcal A'$, with denominator $d'$ and size $B'$, then $v$ is one of the $v'(x')$ with denominator $dd'$ and size $BB'$. (b) The same holds
for a bilinear map: $b(v,w)$ is an admissible combination of the $b(v(x),w(y))$ with denominator $dd'$ and size $BB'$. (c) Multiplying a coefficient
by a root of unity, merging equal vectors, or enlarging the denominator to a multiple keeps the denominator and the size.
\end{lemma}
\begin{proof}
(a) If $v(x)=\sum_{x'}r'_{x,x'}v'(x')$, then $v=\sum_{x'}t_{x'}v'(x')$ with $t_{x'}=\sum_xr_xr'_{x,x'}$; $dd't_{x'}=\sum_x(dr_x)(d'r'_{x,x'})$ is integral
away from $q$, and $\sum_{x'}|\sigma(t_{x'})|\le\sum_x|\sigma(r_x)|\sum_{x'}|\sigma(r'_{x,x'})|\le BB'$. (b) is (a) applied twice. (c) $|\sigma(\zeta)|=1$ and
roots of unity are integral; merging uses the triangle inequality.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace values of characters]\label{IV:gf:evchar}
Let $\mu$ be an automorphic character of $\U(1)$ with a weight and a tame part (Part~III, Definition~\xlab{p3:def:u1char}) and $u\in\U(1)(\Af)$ (an idele
with archimedean part $1$). Then $\mu(u)$ is algebraic, $|\sigma(\mu(u))|=1$ for all $\sigma\in\Aut(\C)$, and $\mu(u)$ is a unit at every $\iota$ over a prime
$\ell$ such that $u$ is a unit at the places above $\ell$.
\end{lemma}
\begin{proof}
Let $H_0\subset\U(1)(\Ah)$ be the open subgroup of elements with integral finite part. As $\U(1)(E^+)\backslash\U(1)(\Ah)$ is compact, $\U(1)(E^+)H_0$
has finite index $h$ (as in the proof of Part~III, Lemma~\xlab{p3:lem:charexist}); write $u^h=\gamma k$, $\gamma\in\U(1)(E^+)$, $k\in H_0$. Then $k_\tau=\tau(\gamma)^{-1}$
and $\mu(u)^h=\mu(k)=\prod_\tau\tau(\gamma)^{-\mathrm w(\tau)}\zeta$ with $\zeta$ a root of unity. For $\sigma\in\Aut(\C)$, $\sigma\circ\tau$ is an embedding of the
CM field $E$, so $|\sigma\tau(\gamma)|^2=\sigma\tau(\gamma\bar\gamma)=1$; hence $|\sigma(\mu(u))|=1$. If $u$ is a unit above $\ell$, so is $\gamma=u^hk^{-1}$
($k_f\in\hat\cO^\times$), hence $\iota(\tau(\gamma))$ is an $\ell$-adic unit for every $\iota$ and $\tau$, and so is $\iota(\mu(u))$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the data of the lower chain]\label{IV:gf:evlevel}
Let $k<m$, $W=\Hom(Y_k,Y_{k+1})$, $d_k=M^{f\operatorname{rk}Y_k\operatorname{rk}Y_{k+1}}$ (the number of matrices of the shape of $W$ modulo $\pi_M$), and
$T_k(q)$ the set of $x\in W(\Af)$ with denominators $\bar\pi_M$ away from $q$. For finite points $y_k,y_{k+1}$ integral at every $w\nmid q$,
$\Upsilon^y_{\vartheta,k}=\omega_{\vartheta,k}(y_k,y_{k+1})\Upsilon_{\vartheta,k}$ is an admissible combination of the $\phi^0_W[x]$, $x\in T_k(q)$, with denominator
$d_k$ and size $1$.
\end{lemma}
\begin{proof}
\emph{(a) The datum.} Let $\mathrm{Pl}=\mathcal C\sqcup Q$ be the level places, $\mathfrak m=\prod_{w\in\mathrm{Pl}}w$, $n=\operatorname{rk}Y_k$, $n'=\operatorname{rk}Y_{k+1}$, $a$ the
inclusion matrix modulo $\mathfrak m$. By Part~III, Definition~\xlab{p3:def:lift}(b), $\Upsilon_{\vartheta,k}=\bigotimes_{w\in\mathrm{Pl}}\mathbf 1_{a+\varpi_wM(\cO_w)}\otimes\phi^{0,\mathrm{Pl}}_f$
in Schr\"odinger models at the $w\in\mathrm{Pl}$ (no two conjugate, Part~III, Lemma~\xlab{p3:lem:levelplaces}(a)). Fix $w\in\mathrm{Pl}$ and let $G_w=M(\cO_w)/\varpi_wM(\cO_w)$,
of order $\#\mathbb F_w^{nn'}$. By \ref{IV:gf:ev:I4} with $k=1$ and $k=0$, $y\mapsto e_w(y,\cdot)|_{M(\cO_w)}$ maps $\bar\varpi_w^{-1}M(\cO_{\bar w})/M(\cO_{\bar w})$
injectively into the character group of $G_w$; both groups have order $\#\mathbb F_w^{nn'}$, so it is onto. Fourier inversion on $G_w$ gives
$\mathbf 1_{a+\varpi_wM(\cO_w)}=\#\mathbb F_w^{-nn'}\sum_ye_w(y,a)^{-1}e_w(y,\cdot)\mathbf 1_{M(\cO_w)}$, the sum over representatives $y$. Taking the product over
$w\in\mathrm{Pl}$ and using \ref{IV:gf:ev:I4} and \ref{IV:gf:ev:I1} (the operators at different places commute and compose without phase),
\[
\Upsilon_{\vartheta,k}=N(\mathfrak m)^{-nn'}\sum_{y}\zeta_y\,\phi^0_W[y],\qquad y=\textstyle\sum_wy_w,\ \zeta_y\ \text{roots of unity},
\]
with $N(\mathfrak m)^{nn'}$ terms. Each $y$ is supported at $\overline{\mathrm{Pl}}$; at $\bar w$, $w\in\mathcal C$, $\bar\pi_M$ is a uniformiser, so $\bar\pi_My_w$ is integral; the
places $\bar w$, $w\in Q$, divide $q$. So $y\in T_k(q)$. Since $N(\mathfrak m)=\prod_{w\in\mathcal C}\#\mathbb F_w\cdot q=M^fq$ (the $2f$ chosen places have degree one,
$f$ above each $p_i$), $d_kN(\mathfrak m)^{-nn'}=q^{-nn'}$ is integral away from $q$, and the size is $N(\mathfrak m)^{nn'}\cdot N(\mathfrak m)^{-nn'}=1$.

\emph{(b) Moving.} By Part~III, Definition~\xlab{p3:def:weilrep}(b), $\omega_{\vartheta,k}(y_k,y_{k+1})=c\,\omega_W(\gamma)$ with $\gamma x=y_{k+1}xy_k^{-1}$ and
$c=a(\det y_{k+1})b(\det y_k)^{-1}$ for the two lift characters, which have weights and tame parts (Part~III, Definition~\xlab{p3:def:weilrep}(c), Lemmas~\xlab{p3:lem:upsilon}(b),
\xlab{p3:lem:levelplaces}(b)); $\det y_k$ is a unit at every $w\nmid q$, so by \cref{IV:gf:evchar} $c$ is integral away from $q$ and $|\sigma(c)|=1$. Now
$W(\Af)$ with $L_W$ is the standard space of rank $nn'$ and $\omega_W$ its Weil representation (Part~III, Definition~\xlab{p3:def:weilrep}(a)); $\gamma$ is unitary,
integral and invertible at every $w\nmid q$. By (T1), $\phi^0_W=\Delta_f(\gamma)P\omega_W(\gamma^{-1})\phi^0_W$, so by (H3)
\[
\omega_W(\gamma)\phi^0_W=\Delta_f(\gamma)\int_{L_W}\mathsf H(\gamma l)\phi^0_W\,dl=\frac{\Delta_f(\gamma)}{[L_W:L_W\cap\gamma^{-1}L_W]}\sum_{l\in L_W/(L_W\cap\gamma^{-1}L_W)}\phi^0_W[\gamma l],
\]
because $l\mapsto\mathsf H(\gamma l)\phi^0_W$ is constant on cosets of $L_W\cap\gamma^{-1}L_W$ (\ref{IV:gf:ev:I1} and (H2)), so that $P$ is here a finite average. With (H3) again and (H1),
$\omega_W(\gamma)\phi^0_W[x]=\mathsf H(\gamma x)\omega_W(\gamma)\phi^0_W$ is a combination of the $\phi^0_W[\gamma(x+l)]$ with coefficients
$\Delta_f(\gamma)[L_W:L_W\cap\gamma^{-1}L_W]^{-1}$ times roots of unity. For $\ell\nmid q$: $\Delta_f(\gamma)=\upsilon(\det u)|\det u|^{-1/2}$ with $u_w\in\GL(\cO_w)$ at
$w\mid\ell$, an $\ell$-adic unit by (T1); the index is a product of local indices at places dividing $q$, each a power of the residue characteristic, so
it is a unit at $\ell$. If $x\in T_k(q)$ then $\gamma(x+l)\in T_k(q)$. If $Q=\emptyset$ then $\gamma\in K_0$, the index is $1$, $\Delta_f(\gamma)=1$ ($u=1$), and
$\omega_W(\gamma)\phi^0_W[x]=\phi^0_W[\gamma x]$. So each $c\,\omega_W(\gamma)\phi^0_W[x]$, $x\in T_k(q)$, is an admissible combination of translates by $T_k(q)$
with denominator $1$ and size $1$; \cref{IV:gf:evcalc}(a) with (a) gives the claim.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ALG}\enspace joins of translates]\label{IV:gf:evjoin}
For spaces $V_1,V_2,V_3$ there is a constant $c_\boxtimes\ne0$ such that for finite $a,t_1\in\Hom(V_1,V_2)(\Af)$, $b,t_2\in\Hom(V_2,V_3)(\Af)$ and finite data
$F,F'$, with $\mathbf z(a,b):=(-\nu a^*,b)\in\Hom(V_2,V_1^-\oplus V_3)(\Af)$ and $\zeta(a):=\psi_f(c_\jmath\jmath\alpha\bar\alpha\langle a,a\rangle)$,
\[
(\mathsf H(a)F)\boxtimes(\mathsf H(b)F')=\zeta(a)\,\mathsf H(\mathbf z(a,b))(F\boxtimes F'),\qquad
\phi^0[t_1]\boxtimes\phi^0[t_2]=c_\boxtimes\,\zeta(t_1)\,\phi^0[\mathbf z(t_1,t_2)].
\]
$\zeta(a)$ is a root of unity, equal to $1$ if $\langle a,a\rangle=0$ or if $a$ is integral.
\end{lemma}
\begin{proof}
If $w\colon V_1\to V_2$ has frame coordinate $\alpha a$, then $w^\dagger=J_1^{-1}w^{\mathsf H}J_2$ has, for the frame $sx_1$ of $V_1^-$, the frame coordinate
$(sx_1)^{-1}w^\dagger x_2=s^{-1}(\alpha a)^{\mathsf H}=\alpha(-\nu a^*)$, using $x_1^{-1}J_1^{-1}=x_1^{\mathsf H}$, $J_2x_2=(x_2^{\mathsf H})^{-1}$ and $s^{-1}=-\bar s=-\nu\alpha/\bar\alpha$. So
\ref{IV:gf:ev:I5} gives $(\varrho(\alpha a)F)\boxtimes(\varrho(\alpha b)F')=\varrho(\alpha\mathbf z(a,b))(F\boxtimes F')$. The phases: $\mathsf H(x)=\mathrm{sc}(x)\varrho(\alpha x)$ with
$\mathrm{sc}(x)=\psi_f(\frac12c_\jmath\jmath\alpha\bar\alpha\langle x,x\rangle)$; the two blocks of $\mathbf z(a,b)$ are orthogonal and $\langle-\nu a^*,-\nu a^*\rangle=\nu\bar\nu\operatorname{tr}(aa^*)=-\langle
a,a\rangle$, so $\mathrm{sc}(\mathbf z(a,b))=\mathrm{sc}(a)^{-1}\mathrm{sc}(b)$ and the factor is $\mathrm{sc}(a)^2=\zeta(a)$. It is a value of $\psi_f$ at a finite adele, hence a root of
unity; it is $1$ if $\langle a,a\rangle=0$, and also if $a$ is integral, because then $c_\jmath\langle a,a\rangle\in\hat\cO$ and $\psi_f(\jmath\alpha\bar\alpha\hat\cO)=1$ (\ref{IV:gf:ev:I2}).
Hence $\phi^0\boxtimes\phi^0=(\mathsf H(l_1)\phi^0)\boxtimes(\mathsf H(l_2)\phi^0)=\mathsf H(\mathbf z(l_1,l_2))(\phi^0\boxtimes\phi^0)$ for integral $l_1,l_2$; as $\nu$ is a unit these
$\mathbf z(l_1,l_2)$ exhaust $L$, so $\phi^0\boxtimes\phi^0=c_\boxtimes\phi^0$ (\ref{IV:gf:ev:I3}), $c_\boxtimes\ne0$ as $\boxtimes$ is injective; the second formula follows from the first.
(If $w^\dagger$ is taken for the negated form of $V_1^-$, replace $\nu$ by $-\nu$ here and below; nothing else changes.)
\end{proof}

\emph{The pair $i$.} Fix $i\le\varrho$; $V=Y_{2i}$, $V'=Y_{2i+1}$, $V''=Y_{2i+2}$, $U=V^-\oplus V''$, $W=\Hom(V',U)$, $X=X_{2i}$ with last basis vector $e$ (called
$y$ in Part~III, Definition~\xlab{p3:def:lattice}), $X'=X_{2i+1}$, $X''=X_{2i+2}$ with last basis vector $e''$, $u=u_{2i}$, $u''=u_{2i+2}$ ($u_m:=1$), $z$, $z''$ the
middle vectors. $\Lambda_V$, $\Lambda_{V''}$ are the lattices $\mathfrak M_{2i},\mathfrak M_{2i+2}$ ($\hat\cO^{\,\operatorname{rk}Y_m}$ for $V''=Y_m$), and $\Lambda_U=s\Lambda_V\oplus\Lambda_{V''}$ is
the lattice of $U$ (frame \ref{IV:gf:ev:I5}). As in \cref{IV:gf:join}'s setting (proof of \cref{IV:prop:A3double}, part (a)), $\mathcal D_i$ is the Witt splitting
$W=I\oplus W_{00}\oplus I^\vee$ with $I=P_+\oplus\Hom(X',E(z+z''))$ for $i<\varrho$, $I=0$ for $i=\varrho$, and $W_{00}=\Hom(X',X^-\oplus X'')$ embedded by
$\mathrm i(\xi)=\iota\circ\xi\circ\mathrm{pr}$, where $\mathrm{pr}\colon V'\to X'$ is the orthogonal projection and $\iota\colon X^-\oplus X''\to U$ the inclusion of the
grade-zero definite part (for $i=\varrho$: the identity on $X^-$ and $Y_m$, and $e''\mapsto\pi^{-1}z\in V^-$). The frame of $X^-\oplus X''$ is
$F_0=\operatorname{diag}(s\mathbf 1_X,\mathbf 1_{X''})$ (\ref{IV:gf:ev:I5}), $L_0:=L_{W_{00}}$. We use: $\mathrm i$ is an isometry, $\mathrm i(W_{00})\perp I$, $I$ is isotropic, and
$I^\perp=I\oplus\mathrm i(W_{00})$. In frame coordinates $\mathrm i(\xi)=D\xi R$ with $D=x_U^{-1}\iota F_0$, $R=\mathrm{pr}\,x_{V'}$, so $\mathrm i^*y=D^*yR^*$. Put
$\sigma_i=\alpha^{-1}x_U^{-1}S_ix_{V'}$, so that $\rho_f(\alpha^{-1}S_i)=\mathsf H(\sigma_i)$.

\emph{The finite zero term.} Let $\mathcal Z_f\colon\cS_f(W)\to\cS_f(W_{00})$ be the finite factor $Z_f$ of the zero term along $\mathcal D_i$ (\cref{IV:gf:zeroterm:fact}(a),(b):
$\mathcal Z_{\mathcal D_i}(u\otimes F)=Z_\infty u\otimes\mathcal Z_f(F)$; the frame of $W_{00}$ is $F_0$): the finite part of the zero term along $\mathcal D_i$ (for $i=\varrho$, $I=0$ and
$\mathcal Z_f$ is, up to a constant, the identification of $W$ with $W_{00}$ through $\mathrm i$). It is fixed up to a non-zero constant (\cref{IV:gf:zeroterm:fact}(b)), which we fix once and for all; $\IVaiiiev_i=\boxtimes_0^{-1}\circ\mathcal Z_f\circ\mathsf H(\sigma_i)$, with
$\boxtimes_0$ the join for $(X,X',X'')$.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ALG}\enspace finite zero terms]\label{IV:gf:evzero}
Let $L'=\{w\in W_{00}(\Af):\mathrm i(w)+b\in L_W\text{ for some }b\in I(\Af)\}$.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal Z_f(\mathsf H(\mathrm i(w)+b)F)=\mathsf H_0(w)\mathcal Z_f(F)$ for $w\in W_{00}(\Af)$, $b\in I(\Af)$; hence $\mathcal Z_f(\phi^0_W)$ is fixed by $\mathsf H_0(L')$.
\item If $\mathcal Z_f(\phi^0_W[y])\ne0$ then $y\in L_W+I^\perp$.
\item Suppose $h\in\U(X^-\oplus X'')(\Af)$, $g\xi:=h\xi$, and $B=\mathrm i\circ g+k$ with $k$ an $\Af$-linear map $W_{00}(\Af)\to I(\Af)$ and $B(L_0)\subset L_W$. Then
$L'=gL_0$; for every set $\mathcal R\subset gL_0$ of representatives of $gL_0/(gL_0\cap L_0)$ the vector $\Omega_g=\sum_{r\in\mathcal R}\phi^0_{W_{00}}[r]$ does not depend
on $\mathcal R$ and is non-zero; $\mathcal Z_f(\phi^0_W)=C_Z\Omega_g$ for a constant $C_Z$; and for every $y\in W(\Af)$, $\mathcal Z_f(\phi^0_W[y])=\zeta\,\mathsf H_0(gB^*y)\mathcal
Z_f(\phi^0_W)$ with $\zeta=0$ or a root of unity.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\mathrm i(w)\perp b$ and $b$ is isotropic, so $\varrho(\alpha(\mathrm i(w)+b))=\varrho(\mathrm i(\alpha w))\varrho(\alpha b)$ and the phase of $\mathsf H(\mathrm i(w)+b)$ is that of
$\mathsf H_0(w)$ ($\mathrm i$ is an isometry); and $\mathcal Z_f\circ\varrho(\alpha b)=\mathcal Z_f$, $\mathcal Z_f\circ\varrho(\mathrm i(\alpha w))=\varrho_0(\alpha w)\circ\mathcal Z_f$ by the finite
covariance of \cref{IV:gf:zeroterm:fact}(b) ($\alpha b\in I(\Af)$, and $\mathrm i$ in frame coordinates is the map $\iota$ there). If $w\in L'$, $\mathsf H_0(w)\mathcal Z_f(\phi^0_W)=\mathcal Z_f(\mathsf H(\mathrm i(w)+b)\phi^0_W)=
\mathcal Z_f(\phi^0_W)$ by (H2). (b) For $l\in L_W\cap I$: $\mathsf H(y)\phi^0_W=\mathsf H(y)\mathsf H(l)\phi^0_W=\chi_l(y)\mathsf H(l)\mathsf H(y)\phi^0_W$ (\ref{IV:gf:ev:I1}), and
$\mathcal Z_f\circ\mathsf H(l)=\mathcal Z_f$ by (a); so $\chi_l(y)=\psi_f(\jmath\alpha\bar\alpha\langle l,y\rangle_W)=1$ for all $l\in L_W\cap I$. As
$\{\langle l,y\rangle_W:l\in L_W\cap I\}$ is an $\hat\cO$-module ($\langle al,y\rangle=\bar a\langle l,y\rangle$), \ref{IV:gf:ev:I2} gives $\langle l,y\rangle_W\in\hat\cO$ there. At each finite place $L_W\cap I$ is
saturated in $L_W$, hence a direct summand; choose a basis $l_1,\dots,l_p$ of it, extend to a basis of $L_W$, and let $l^\sharp_1,\dots$ be the dual basis
for $\langle\,,\rangle_W$ ($L_W$ is self-dual). Then $y'=\sum_j\langle l_j,y\rangle_Wl^\sharp_j\in L_W$ and $\langle l_j,y-y'\rangle_W=0$, so $y-y'\perp I$.
(c) \emph{$L'=gL_0$.} For $\xi\in L_0$, $B\xi=\mathrm i(g\xi)+k(\xi)\in L_W$ with $k(\xi)\in I$, so $g\xi\in L'$. Conversely let $\mathrm i(w)+b\in L_W$. Since
$\mathrm i^*\mathrm i=1$, $\mathrm i^*I=0$, $k^*\mathrm i=0$ and $k^*I=0$ ($k$ has values in $I\subset I^\perp\cap\mathrm i(W_{00})^\perp$), $B^*(\mathrm i(w)+b)=g^*w=g^{-1}w$; and
$B^*L_W\subset L_0$, because $\langle\xi,B^*l\rangle=\langle B\xi,l\rangle\in\hat\cO$ for $\xi\in L_0$ and $L_0$ is self-dual. So $w\in gL_0$.
\emph{$\Omega_g$.} For $r,r'\in gL_0$, $\epsilon(r,r')=1$ (\ref{IV:gf:ev:I1}); so if $r'\in gL_0\cap L_0$, $\phi^0[r+r']=\mathsf H(r)\mathsf H(r')\phi^0=\phi^0[r]$, and $\Omega_g$
does not depend on $\mathcal R$. The same computation shows that $\mathsf H_0(gl)\Omega_g=\Omega_g$ for $l\in L_0$ ($r\mapsto r+gl$ permutes the cosets). Each $\phi^0[r]$ is
an eigenvector of the commuting operators $\mathsf H_0(l)$, $l\in L_0$, with eigenvalue $\chi_r(l)$ (\ref{IV:gf:ev:I1}, (H2)); for $r\ne r'$ in $\mathcal R$,
$r-r'\notin L_0$ (else $r-r'\in gL_0\cap L_0$), so $\chi_r\ne\chi_{r'}$ on $L_0$ by \ref{IV:gf:ev:I2}; eigenvectors for distinct characters are linearly
independent, so $\Omega_g\ne0$. \emph{$C_Z$.} Let $\omega=\widehat\omega_{1,1}(1,h)$ for the pair $(X',X^-\oplus X'')$ (Part~III, Definition~\xlab{p3:def:weilrep}(b)). By
(H3) and (a), $\omega^{-1}\mathcal Z_f(\phi^0_W)$ and $\omega^{-1}\Omega_g$ are fixed by $\mathsf H_0(L_0)$, hence multiples of $\phi^0_{W_{00}}$ (\ref{IV:gf:ev:I3}), the second
non-zero. \emph{The translate.} If $\mathcal Z_f(\phi^0_W[y])\ne0$, by (b) and $I^\perp=I\oplus\mathrm i(W_{00})$ write $y=l+\mathrm i(w')+b$, $l\in L_W$; then
$\phi^0_W[y]=\epsilon^{-1}\mathsf H(\mathrm i(w')+b)\phi^0_W$ (H1, H2), so $\mathcal Z_f(\phi^0_W[y])=\epsilon^{-1}\mathsf H_0(w')\mathcal Z_f(\phi^0_W)$ by (a). Now $gB^*y=gB^*l+w'$
with $gB^*l\in gL_0=L'$, and $\mathsf H_0(w')\mathcal Z_f(\phi^0_W)=\epsilon'\mathsf H_0(gB^*y)\mathsf H_0(-gB^*l)\mathcal Z_f(\phi^0_W)=\epsilon'\mathsf H_0(gB^*y)\mathcal Z_f(\phi^0_W)$ by (a).
\end{proof}

\emph{The neighbour lattice.} Let $A\in\Af(E)$ be $\pi-1$ at $P$, $\bar\pi^{-1}-1$ at $\bar P$ and $0$ elsewhere, so $1+A$ has norm one; let $\mathbf r=e+\bar\nu\mathbf 1_{\bar P}e''$
($\mathbf r^*\mathbf r=1$, as $\mathbf 1_P\mathbf 1_{\bar P}=0$), $\gamma=1+A\mathbf r\mathbf r^*$ on $X^-\oplus X''$ (unitary: it scales $\mathbf r$ by $1+A$ and fixes $\mathbf r^\perp$),
$\kappa=1$ for $i<\varrho$ and $\kappa=$ multiplication of the row $e''$ by $\delta$ for $i=\varrho$, $h=\kappa\gamma$ ($=\gamma\kappa$: $\gamma=1$ off $N$, $\delta=1$ above $N$), $g\xi=h\xi$ on
$W_{00}$. Let $c_e=A\pi^{-1}\mathbf 1_{\bar P}$, $c_{e''}=A\pi^{-1}\nu\mathbf 1_P$, $c_b=0$ otherwise ($b\in X\sqcup X''$), and for $\xi\in W_{00}(\Af)$
\[
B\xi=\mathrm i(g\xi)+k(\xi),\qquad k(\xi)=x_U^{-1}\,(z+z'')\,(s\,u\,c^{\mathsf T}\xi)\,R\quad(i<\varrho),\qquad k=0\quad(i=\varrho).
\]
Let $d_U$ be $\pi_M$ on the rows of $V^-$ and $\bar\pi_M$ on those of $V''$, $d_0$ the same on $X^-$, $X''$; $\mathbf n(y)\in W_{00}(\Af)$, for $y\in(\Z/N)^{X'\times P}$, the
matrix with row $\nu\bar y/N$ at $e$, row $-\bar y/N$ at $e''$, zero elsewhere ($y/N$ the adele $\tilde y_w/N$ at $w\in P$, $0$ elsewhere, $\tilde y_w\in\{0,\dots,N-1\}$); and
$\mathcal A$ a set of representatives, vanishing above $N$, of the classes of $\{a\in gL_0:a=0\text{ above }N\}$ modulo integral matrices.

\begin{lemma}[\NumberTag{ALG}\enspace the pair]\label{IV:gf:evpair}
The evaluation pairing has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $B(L_0)\subset L_W$, so \cref{IV:gf:evzero}(c) applies: $L'=gL_0$.
\item $B^*\sigma_i=0$, and $gB^*y=\mathrm i^*y$ for $y$ vanishing above $N$.
\item If $y$ vanishes above $N$ and has denominators $d_U$ away from $q$, then $\mathrm i^*y$ has denominators $d_0$ away from $q$.
\item $\mathcal R=\{\mathbf n(y)+a\}$ is a set of representatives of $gL_0/(gL_0\cap L_0)$ in $gL_0$; each $a\in\mathcal A$ has denominators $d_0$; $\#\mathcal A=1$ for $i<\varrho$ and
$\#\mathcal A=M^{fn_{m-1}}$ for $i=\varrho$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Two facts on the lattices.} (F1) Let $Y_j$ have odd string, $u_j=u$. A vector of $Y_j(\Af)$ with coordinates $x_b$ on $X_j$, $u(\pi^{-1}x_e+c)$ at the middle vector and
$0$ at the other string vectors lies in $\mathfrak M_j$ if $x_b\in\hat\cO$ ($b\ne e$), $\bar\pi x_e\in\hat\cO$, $c\in\hat\cO$: it equals $\sum_{b\ne e}x_bb+(\bar\pi x_e)y'+c(uz)$,
as $\bar\pi x_ey'=x_ee+\bar\pi N^{-1}x_euz=x_ee+u\pi^{-1}x_ez$ (Part~III, Definition~\xlab{p3:def:lattice}). (F2) The string of $V'$ is even, so $x_{V'}=B_{2i+1}k'$ with $B_{2i+1}$
the identity on $X'$; hence $R=\mathrm{pr}\,x_{V'}$ and $R^*=x_{V'}^{-1}\mathrm{pr}^*$ ($J_{V'}=1$ on $X'\perp$ string) are integral. (F3) $su=\bar\nu\delta u''$: indeed
$u=(\mathfrak a/\bar{\mathfrak a})u''$ and $s\,\mathfrak a/\bar{\mathfrak a}=\bar\nu\frac{\bar\alpha}{\alpha}\cdot\frac{\alpha\beta}{\bar\alpha\bar\beta}=\bar\nu\delta$ ($\mathfrak a=\alpha/\bar\beta$).

(a) $B\xi=x_U^{-1}\hat A\xi R$ where, in rational coordinates of $U$, the column $b$ of $\hat A$ is the lift $\lambda_b=\iota(F_0\kappa x)+s u c_b(z+z'')$ of the column $x=\gamma e_b$ ($i=\varrho$: no
last term). As $R$ is integral (F2), it suffices that $\lambda_b\in\Lambda_U$, i.e.\ $x_U^{-1}\lambda_b$ integral. Off $\{e,e''\}$, $\gamma e_b=e_b$, $c_b=0$, and $\lambda_b$ is a basis vector of $s\Lambda_V$ or
$\Lambda_{V''}$. For $b\in\{e,e''\}$ one computes $\gamma e_e=(1+A)e+A\bar\nu\mathbf 1_{\bar P}e''$ and $\gamma e_{e''}=e''+A\nu\mathbf 1_Pe$, and checks at $P$, $\bar P$ and off $N$ that in
both cases: $x$ is integral off $e,e''$; $\bar\pi x$ is integral; $c_b-\pi^{-1}x_e$ and $\bar\nu c_b-\pi^{-1}x_{e''}$ are integral; $\delta c_b=c_b$ (e.g.\ for $b=e$: $c_e-\pi^{-1}x_e=
-\pi^{-1}(1+A\mathbf 1_P)$, which is $-1$ at $P$ and $-\pi^{-1}$, a unit, elsewhere; $\bar\nu c_e-\pi^{-1}x_{e''}=0$). \emph{$i<\varrho$.} The $V^-$-part of
$\lambda_b$, divided by $s$, has $x$ on $X$ and $uc_b$ at $z$, in $\Lambda_V$ by (F1) with $c=c_b-\pi^{-1}x_e$. The $V''$-part has $x$ on $X''$ and $suc_b=u''\bar\nu c_b$ at $z''$
((F3), $\delta c_b=c_b$), in $\Lambda_{V''}$ by (F1) with $c=\bar\nu c_b-\pi^{-1}x_{e''}$. \emph{$i=\varrho$.} The $Y_m$-part is integral; the $V^-$-part divided by $s$ has $x$ on $X$ and
$s^{-1}\pi^{-1}\delta x_{e''}=-\nu u\pi^{-1}x_{e''}$ at $z$ ((F3) with $u''=1$), which is $u(\pi^{-1}x_e+c)$ with $c=(c_b-\pi^{-1}x_e)+\nu(\bar\nu c_b-\pi^{-1}x_{e''})$ integral; (F1).

(b) $B\xi$ kills the string of $V'$ (through $\mathrm{pr}$), and $S_i=(T_{2i}^\dagger,T_{2i+1})$ kills $X'$ (\cref{IV:lem:A3string}); so $\langle B\xi,\sigma_i\rangle_W=0$ for all $\xi$.
Next $gB^*=gg^*\mathrm i^*+gk^*=\mathrm i^*+gk^*$, and $k(\xi)$ is supported above $N$ (so is $c$), so $\langle k(\xi),y\rangle_W=0$ when $y$ vanishes above $N$.

(c) Write $y=(y_1,y_2)$ by the blocks $V^-$, $V''$. From $x_U^{\mathsf H}J_Ux_U=1$, $D^*y=F_0^{\mathsf H}\iota^{\mathsf H}J_Ux_Uy$. Its rows at $X$ are
$-\bar ss\,(x_Vy_1)|_X=(x_Vy_1)|_X$ ($J_V=1$ on $X\perp$ string), its rows at $X''$ (at $Y_m$ for $i=\varrho$) are $(x_{V''}y_2)|_{X''}$, and for $i=\varrho$ its row at $e''$ is
$\bar\pi^{-1}\cdot(-s)\cdot(-N)(x_Vy_1)_z=s\pi(x_Vy_1)_z$. With $x_V=B_{2i}k$, $k\in\GL(\hat\cO)$: $(x_Vy_1)|_X$ is $(ky_1)$ on $X\smallsetminus e$ and $\bar\pi^{-1}(ky_1)_{y'}$
at $e$; $(x_Vy_1)_z=uN^{-1}(ky_1)_{y'}+u(ky_1)_{uz}$, so the row at $e''$ is $su(\bar\pi^{-1}(ky_1)_{y'}+\pi(ky_1)_{uz})=\bar\nu\delta(\dots)$ by (F3); similarly for $V''$. Off $N$, $\pi$ and
$\bar\pi$ are units, $ky_1$ has denominators $\pi_M$, and $\delta\pi_M^{-1}\hat\cO\subset\bar\pi_M^{-1}\hat\cO$ (valuations at $w$, $\bar w$, $w\in\mathcal C$). Right multiplication by the integral
$R^*$ keeps row denominators.

(d) Above $N$, $g=\gamma$. At $w\in P$, $\gamma_w=1+(\pi-1)e(e+\nu e'')^{\mathsf T}$ is integral, so $(gL_0)_w\subset L_{0,w}$. At $\bar w$, $\gamma_{\bar w}=1+(\bar\pi^{-1}-1)(e+\bar\nu
e'')e^{\mathsf T}$, so $\gamma_{\bar w}e_b=e_b$ ($b\ne e$), $\gamma_{\bar w}e=\bar\pi^{-1}\mathbf r_{\bar w}-\bar\nu e''$, and $(gL_0)_{\bar w}=L_{0,\bar w}+\cO_{\bar w}\bar\pi^{-1}\mathbf r_{\bar w}\otimes\cO_{\bar w}^{X'}$ ($\mathbf r_{\bar w}=e+\bar\nu e''$), and modulo $L_{0,\bar w}$ its elements are represented once each by the
columns $t\bar\pi^{-1}\mathbf r$, $t$ in a set of representatives of $\cO_{\bar w}/\bar\pi$. The column of $\mathbf n(y)$ is $(\bar y/N)\nu\mathbf r$, and $\bar y_{\bar w}/N=\tilde y_w\pi^{-1}\cdot
\bar\pi^{-1}$ with $\pi$, $\nu$ units at $\bar w$; as $\tilde y_w$ runs over $\{0,\dots,N-1\}$, $\tilde y_w\nu\pi^{-1}$ runs over representatives of $\cO_{\bar w}/\bar\pi=\mathbb F_N$. Off $N$,
$g=\kappa\otimes1$, so the elements of $gL_0$ vanishing above $N$ are the $\kappa\xi$, $\xi$ integral: for $i<\varrho$ they are integral ($\#\mathcal A=1$); for $i=\varrho$ only
the row $e''$ is $\delta\hat\cO^{X'}$, and $\delta\cO_{\bar w}/\cO_{\bar w}\cong\mathbb F_{\bar w}$ at $\bar w$, $w\in\mathcal C$, trivial elsewhere, so $\#\mathcal A=(\prod_{w\in\mathcal C}\#\mathbb F_w)^{n_{m-1}}
=M^{fn_{m-1}}$; and $\delta\hat\cO$ has denominators $\bar\pi_M$. As $gL_0$ is the product of its parts above and off $N$, $\mathcal R$ represents $gL_0/(gL_0\cap L_0)$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace evaluation of a translate]\label{IV:gf:evtrans}
Let $D_3=M^{f(n_{2i}+n_{2i+2})n_{2i+1}}$, the number of matrices of shape $(X\sqcup X'')\times X'$ modulo $\pi_M$. There is $C^{(i)}\in\C$, not depending on $\vartheta$
or $q$, such that for every $z_0\in W(\Af)$ with denominators $d_U$ away from $q$, $\IVaiiiev_i(\phi^0_W[z_0])$ is an admissible combination of the vectors
$C^{(i)}\Glue_i(\phi^0[t_1]\otimes\phi^0[t_2])$, $\bar\pi_Mt_1,\bar\pi_Mt_2$ integral away from $q$, with denominator $D_3$ and size $1$. Here $\Glue_i(F\otimes F')=\sum_y\mathsf H(c_y)F\otimes
\mathsf H(r_y)F'$, $y\in(\Z/N)^{X'\times P}$, with $c_y$ the matrix with column $-y/N$ at $e$ and $r_y$ the matrix with row $-\bar y/N$ at $e''$ (zero elsewhere): this is
the gluing of \cref{IV:def:chain}(vii).
\end{lemma}
\begin{proof}
Let $z_0$ be as stated; its part $z_N$ above $N$ is integral ($\pi_M,\bar\pi_M$ are units there and $N\nmid q$), so $\phi^0_W[z_0]=\epsilon\phi^0_W[z]$ with
$z=z_0-z_N$ (H1, H2). Then $\mathsf H(\sigma_i)\phi^0_W[z]=\epsilon'\phi^0_W[\sigma_i+z]$, and by \cref{IV:gf:evzero}(c), \cref{IV:gf:evpair}(a),(b),
$\mathcal Z_f(\mathsf H(\sigma_i)\phi^0_W[z])=\zeta\,\mathsf H_0(\mathrm w)\,C_Z\Omega_g$, $\mathrm w:=\mathrm i^*z$, $\zeta\in\{0\}\cup\mu_\infty$, and $\mathrm w$ has denominators $d_0$ away from $q$ and
vanishes above $N$ (\cref{IV:gf:evpair}(c)). Take $\mathcal R$ of \cref{IV:gf:evpair}(d). Since $\mathbf n(y)$ is supported at $\bar P$ and $\mathrm w$, $a$ vanish above $N$,
\ref{IV:gf:ev:I1} gives $\mathsf H_0(\mathrm w)\phi^0[\mathbf n(y)+a]=\mathsf H_0(\mathbf n(y))\mathsf H_0(\mathrm w)\mathsf H_0(a)\phi^0=\epsilon_a\mathsf H_0(\mathbf n(y))\phi^0[\mathrm w+a]$, with $\epsilon_a$
independent of $y$. Put $t_1^a=\nu(\mathrm w+a)_1^*$, $t_2^a=(\mathrm w+a)_2$ (blocks $X^-$, $X''$), so $\mathbf z(t_1^a,t_2^a)=\mathrm w+a$; as $(\mathrm w+a)_1$ has denominators $\pi_M$ and
$(\mathrm w+a)_2$ denominators $\bar\pi_M$, both $\bar\pi_Mt^a_j$ are integral away from $q$. Now $c_y$ is supported at $P$, so $\langle c_y,c_y\rangle=0$, and $\mathbf z(c_y,r_y)=\mathbf n(y)$;
hence by \cref{IV:gf:evjoin} for $X,X',X''$ (constant $c^X_\boxtimes$, $\zeta_a:=\zeta(t^a_1)$), $\boxtimes_0\Glue_i(\phi^0[t^a_1]\otimes\phi^0[t^a_2])=\sum_y\mathsf H_0(\mathbf n(y))(\phi^0[t^a_1]\boxtimes_0\phi^0[t^a_2])=c^X_{\boxtimes}\zeta_a\sum_y\mathsf H_0(\mathbf n(y))\phi^0[\mathrm w+a]$.
Altogether, with $K=\#\mathcal A$,
\[
\IVaiiiev_i(\phi^0_W[z_0])=\sum_{a\in\mathcal A}\frac{\epsilon\epsilon'\zeta\epsilon_a\zeta_a^{-1}}{K}\;C^{(i)}\,\Glue_i\bigl(\phi^0[t^a_1]\otimes\phi^0[t^a_2]\bigr),\qquad C^{(i)}=\frac{KC_Z}{c^X_\boxtimes},
\]
whose coefficients are $0$ or roots of unity divided by $K$. Since $K\mid D_3$ (\cref{IV:gf:evpair}(d): $K=1$, or $K=M^{fn_{m-1}}$ and $n_{m-1}\le(n_{m-2}+n_m)n_{m-1}$), $D_3$ times
each coefficient is integral, and the size is $\le K\cdot K^{-1}=1$.
\end{proof}

\emph{Proof of the lemma.} Fix $\vartheta$ and $y$ as in \cref{IV:lem:A3evadm}, and $i\le\varrho$. By \cref{IV:gf:evlevel}, $\Upsilon^y_{\vartheta,2i}$ and $\Upsilon^y_{\vartheta,2i+1}$ are admissible
combinations of translates by $T_{2i}(q)$, $T_{2i+1}(q)$ with denominators $d_{2i}$, $d_{2i+1}$ and size $1$. By \cref{IV:gf:evjoin} (for $V,V',V''$, constant $c^Y_\boxtimes$) and \cref{IV:gf:evcalc}(b),(c),
$\Upsilon^y_{\vartheta,2i}\boxtimes\Upsilon^y_{\vartheta,2i+1}$ is $c^Y_\boxtimes$ times an admissible combination of translates $\phi^0_W[z_0]$ with
$z_0=\mathbf z(t_1,t_2)$, $t_j$ in these sets, with denominator $d_{2i}d_{2i+1}$ and size $1$; such $z_0$ have denominators $d_U$ away from $q$ (conjugation carries $\bar\pi_M$-denominators
to $\pi_M$-denominators and preserves the set of places dividing $q$). By \cref{IV:def:A3ev}, \cref{IV:gf:evtrans} and \cref{IV:gf:evcalc}(a), $\mathrm{ev}_{\vartheta,i}(y)=\IVaiiiev_i(\Upsilon^y_{\vartheta,2i}\boxtimes\Upsilon^y_{\vartheta,2i+1})$ is an
admissible combination of the $c^Y_\boxtimes C^{(i)}\Glue_i(\phi^0[t_1]\otimes\phi^0[t_2])$ with denominator $d_{2i}d_{2i+1}D_3$ and size $1$. As $\operatorname{rk}Y_j\le n_m-1$ and $n_j\le n_m$, the exponent of $M^f$
in $d_{2i}d_{2i+1}D_3$ is at most $n_m^2+n_m^2+2n_m^2$, so it divides $B_M^4$. Next, $\phi_j(x)=\mathsf H(x_j)\Vac=c_{\mathrm{vac}}^{n_jn_{j+1}}\phi^0[x_j]$
(\cref{IV:def:standard}(iii); $c_{\mathrm{vac}}\ne0$), so $c^Y_\boxtimes C^{(i)}\Glue_i(\phi^0[t_1]\otimes\phi^0[t_2])=C'^{(i)}\Glue_i(\phi_{2i}(x)\otimes\phi_{2i+1}(x))$ for any $x$ with $x_{2i}=t_1$,
$x_{2i+1}=t_2$, where $C'^{(i)}=c^Y_\boxtimes C^{(i)}c_{\mathrm{vac}}^{-n_{2i}n_{2i+1}-n_{2i+1}n_{2i+2}}$. Tensoring over $i\le\varrho$ (\cref{IV:gf:evcalc}(b),(c); put $x_j=0$ for $j\ge m$) shows that
$\mathrm{ev}_\vartheta(y)$ is an admissible combination of the vectors $C_1\Glue(x)$, $x\in\Adm(q)$, $C_1=\prod_{i\le\varrho}C'^{(i)}$, with denominator dividing
$(B_M^4)^{\varrho+1}=B_M^{2m}$ and size $1$. $C_1$ depends only on the data $\Dat$ and the normalisations of $\mathcal Z_f$ and $\boxtimes$, not on $\vartheta$ or $y$ (it may be $0$, cf.\ \cref{IV:rem:A3remarks}(a)).
 \end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace the seesaw tensor is admissible]\label{IV:prop:A3admissible}
There is $C_1\in\C$ such that for every tame character $\vartheta$ the tensor $\phi^{\mathrm{ss}}_\vartheta$ is an admissible combination of the
vectors $C_1\Glue(x)$, $x\in\Adm(q)$, with denominator $B_M^{2m}$ and size $B_M^{m}$.
\end{proposition}
\begin{proof}
By \cref{IV:lem:A3cut}(ii) and $\Omega_0\subset K(\pi_M)/K_{Y_0}(\vartheta)$, the representatives $c_i$ in \eqref{IV:eq:A3tensor} are integral away
from $q$, so \cref{IV:lem:A3evadm} applies to each $\mathrm{ev}_\vartheta(c,1)$. The coefficients $\prod_i\IVaiiicov_i(c_i)^{-1}$ are inverses of
divisors of powers of $q$ (\cref{IV:lem:A3cut}(iii)), hence integral at every $\iota$ over $\ell\nmid q$; if $Q=\emptyset$ each has absolute value
$\le1$ and there are at most $\prod_{i<m}\#\Omega_i\le B_M^m$ of them (\cref{IV:lem:A3cut}). Substituting gives denominator $B_M^{2m}\cdot1$ and size $B_M^m\cdot1$.
\end{proof}

\subsection{Proof of the seesaw identity}\label{IV:subsec:A3proof}
\begin{theorem}[\NumberTag{AUT}\enspace $=$ \cref{IV:thm:A3}]\label{IV:thm:A3proof}
For every linear form $t$ on $W_\lambda(X_0)$ and archimedean point $g$ of $\U(Y_0)$ there is $c=c(g,t)\in\C^\times$ such that every twist
$\vartheta$ has a chain datum $\Psi_\vartheta$ with $\Theta_\vartheta(\Pc_{g,t}\varphi)=c\cdot\Bl^{\Psi_\vartheta}_\vartheta\varphi$ for all $\varphi\in S$.
\end{theorem}
\begin{proof}
Let $c_0$ be as in \cref{IV:prop:A3c0} and $C_1$ as in \cref{IV:prop:A3admissible}; put $d=B_M^{2m}$ and
\[
u=\begin{cases}d/(c_0C_1)&\text{if }c_0C_1\ne0,\\ 1&\text{if }c_0C_1=0,\end{cases}\qquad c=u^{-1}\in\C^\times .
\]
Neither depends on $\vartheta$. Fix a twist $\vartheta$ with modulus $Q$ and $q=q(\vartheta)$, and write
$\phi^{\mathrm{ss}}_\vartheta=\sum_xr_x\,C_1\Glue(x)$ as in \cref{IV:prop:A3admissible}. Then
\[
u\,c_0\,\phi^{\mathrm{ss}}_\vartheta=\sum_x(d\,r_x)\,\Glue(x)
\]
if $c_0C_1\ne0$; if $c_0C_1=0$ both sides vanish when the right side is read with coefficients $0$ (either $c_0=0$, or $C_1=0$ and then
$\phi^{\mathrm{ss}}_\vartheta=0$). The coefficients $d\,r_x$ are integral at every $\iota$ over $\ell\nmid q$, and if $Q=\emptyset$ their size is
$\le d\,B_M^m=B_M^{3m}=M^{3fmn_m^2}$. Each $x\in\Adm(q)$ may be replaced by $x'\in\Adm(q)$
vanishing at the places prime to $Mq$ with $\phi_j(x')=\phi_j(x)$ for all $j$: at a place $w\nmid Mq$ the entries of $x$ are integral
($\bar\pi_M$ is a unit there), and a vacuum translate by an integral vector equals the vacuum . Collecting equal $x'$ (sums of coefficients keep integrality, and the size bound by the triangle
inequality) gives a finitely supported $\Psi_\vartheta$ with
\begin{equation}\label{IV:eq:A3glue}
\Glue\Psi_\vartheta=u\,c_0\,\phi^{\mathrm{ss}}_\vartheta .
\end{equation}
\emph{$\Psi_\vartheta$ is a chain datum.} (CD1): its support lies in $\Adm(q)$ and vanishes at the places prime to $Mq$. (CD2): its values are
integral at every $\iota$ over $\ell\nmid q$. (CD3): if $Q=\emptyset$, $\sum_x|\sigma(\Psi_\vartheta(x))|\le M^{3fmn_m^2}$. (CD4): by
\eqref{IV:eq:A3glue} and \cref{IV:lem:A3inv}, $\Glue\Psi_\vartheta$ is jointly invariant under the levels $K_0,\dots,K_{m-1}$ with the identity on
$X_m$.

\emph{The identity.} By \cref{IV:prop:A3c0}, \eqref{IV:eq:A3glue} and the definition $\Bl^\Psi_\vartheta\varphi=\res(\mathcal
L_\vartheta(\Glue\Psi)\varphi)$ (\cref{IV:def:chain}(ix)),
\[
\Theta_\vartheta(u\,\Pc_{g,t}\varphi)=u\,c_0\res\bigl(\mathcal L_\vartheta(\phi^{\mathrm{ss}}_\vartheta)\varphi\bigr)=\res\bigl(\mathcal
L_\vartheta(\Glue\Psi_\vartheta)\varphi\bigr)=\Bl^{\Psi_\vartheta}_\vartheta\varphi ,
\]
so $\Theta_\vartheta(\Pc_{g,t}\varphi)=c\cdot\Bl^{\Psi_\vartheta}_\vartheta\varphi$ for all $\varphi\in S$.
\end{proof}

\begin{remark}\label{IV:rem:A3remarks}
(a) If $c_0C_1=0$ then $\Psi_\vartheta=0$ and the identity says $\Theta_\vartheta(\Pc_{g,t}\varphi)=0$ for all $\varphi\in S$; the theorem asserts no
non-vanishing. (b) The constant $c$ depends on $(g,t)$ through $c_0$ only; $C_1$ and $d$ depend on the data $\Dat$. No hypothesis on $(g,t)$ is used anywhere in this section: $g$ enters only as the archimedean point at which the Bessel period is evaluated (the base step via the Riesz property of $\Pc_{g,t}$), $t$ only through $\cW_\varphi$, and both are absorbed into the internal constant $c_0$ (through the factor $a(g,1,\dots)$ of the base step and the linear forms $l_i$, $l_{\mathrm{top}}$ of \cref{IV:cor:A3even}, which start from $l_0=t$); the bounds (CD1)--(CD3) and the invariance (CD4) do not depend on them (the formal proof allows arbitrary $t$, $g$). (c) The only places
where $\varphi\in S$ (ramification at $N$) is used are the support lemma (\cref{IV:prop:A3support}) and hence the finiteness of the cuts; the
only place where the twist $\vartheta$ enters the size of the datum is through $q$ in the cut multiplicities and in $\Adm(q)$. (d) The glued
form of the datum is produced, not imposed: $\Glue_i$ is the sum over the neighbour cosets at $N$ in \cref{IV:lem:A3evadm}(3). Expanding
$\Glue(x)$ as a sum of plain vacuum translates by translations with simple poles above $N$ gives directly a combination of plain chains,
i.e.\ the weak datum of \cref{IV:lem:A40}; we do not use this here.
\end{remark}
\providecommand{\IVaivPI}{\Phi_{\Lambda}}
\providecommand{\IVaivPIc}{\Phi_{\bar\Lambda}}
\providecommand{\IVaivLL}{\mathrm{LL}}
\providecommand{\IVaivDB}{\mathrm{DB}}
\providecommand{\IVaivlow}{c^{\mathrm{low}}}
\providecommand{\IVaivUp}{U_N}
\providecommand{\IVaivgauge}{\mathrm{g}}

\section{A4. Divisibility of the composite lift}\label{IV:sec:A4}

\subsection*{What is proved, and why}
This section proves \cref{IV:thm:A42}: for every prime $p$ and every place $\iota\mid p$ there is a submodule $\cS_p$ of the
$\iota$-integral ramified source forms, of colength at most $\err_p\dim S_0$, on which the composite lift $\Bl^\Psi_\vartheta$ is
divisible by $p^{\gain_p-\err_p}$, uniformly in the twist $\vartheta$ (of conductor prime to $p$) and in the chain datum $\Psi$; and
the losses satisfy $\sum_p\err_p\log p\le\EE$. Theorem~A6 divides the composite lift by the rational number $\cB$ of
\cref{IV:def:cB}; \cref{IV:thm:A42} is exactly what makes the quotient integral on a family of small index (Theorem~A(b)).

\emph{Which mechanism.} This section serves \emph{divisibility} and \emph{amplification}. Divisibility per lift is produced in
\cref{IV:sec:A1,IV:sec:A2}; here it is \emph{added up along the chain} (\cref{IV:lem:A41}: valuations add over the $m$ lifts, which is
one of the two places where the factor $m$ of the main inequality arises; the other is A5.3), and it is \emph{kept} at the primes where
the per-lift count fails. The losses $\err_p$ are the cost control inside Theorem~A; their total is one error unit.

\emph{What it uses.} The objects of \cref{IV:subsec:objects}; from \cref{IV:sec:A1,IV:sec:A2}: integrality of standard data, and the
one-lift bound A2.2 in two forms (with $\Lambda'=\emptyset$, and evaluated at a neighbour with charges); from \cref{IV:sec:A44}: the
elementary-divisor bound \cref{IV:cor:A44} for one scaled Hecke operator; from Part~III: algebraic modular forms of a weight and
level, their integrality at $\iota$, the theta kernel of a definite dual pair and the resulting lift, Heisenberg translates of the integral
vacuum, the unramified Hecke algebra at a split place; and the unramified Hecke transfer through a theta lift
(\cref{IV:lem:A4heckepoly}), proved here from the Schr\"odinger model at a split place.

\emph{Main idea.} By the expansion \cref{IV:lem:A40}, away from $N$ the composite lift is a combination, with $\iota$-integral
coefficients, of chains of $m$ lifts by translates of the integral vacuum. Since the levels are neat, the value of such a chain is a
finite sum over tuples of classes of products of $m$ kernel values; so a lower bound $\beta_j$ for the valuation added by the $j$-th
kernel gives $\sum_j\beta_j$ for the chain (\cref{IV:lem:A41}). At a non-split prime $p<x_1$ the count A2.2 gives
$\beta_j\ge\gain_p/m-\coll_p(\emptyset)-(\text{small})$; the collisions $\coll_p(\emptyset)$ are cheap unless $p$ is exceptional
(\cref{IV:lem:A4coll}). At an exceptional prime the collisions are removed by \emph{charging} the long rows at a ``full mark'' $\Lambda$ of
primes above $p$. The charges are paid by scaled Hecke operators $Y_\fl=p^{A_\fl}T_{\fl,\fr}$ applied once per lift: a Hecke operator on
the source moves through each lift onto the datum (\cref{IV:prop:A43}), where it becomes a sum of the datum evaluated at neighbours, whose
kernel the count with charges controls. So the divisibility is \emph{not} found on the original forms at an exceptional prime; it is
\emph{repaired} on the module $Y^m\Sint_\iota+p^{j_p}\Sint_\iota$, whose colength is small by \cref{IV:cor:A44}. (This corrects the
second paper, \S6.2, which speaks of ``a few'' exceptional primes and of forms ``whose lift is as divisible as predicted''; exceptional
primes are not ``a few'': for $m<p<x_1$ one has $\fr_p=1$, so $p$ is exceptional if and only if $\chi_K(p)=-1$, $o_0(p)=1$ (i.e.\
$p\equiv-1\bmod q_0$) and $p\not\equiv\pm1\bmod m$; by Dirichlet's theorem on primes in progressions in its density form \cite[Ch.~16, Thm.~1, p.~251]{IrelandRosen1990} (the first two conditions are
congruence conditions modulo $q_0d$, compatible since $d\nmid q_0$; the third removes a set of relative density $O(16/m)$) these form a
proportion $\approx1/\varphi(q_0)$ of the inert primes in $(m,x_1)$ --- positive, though small. At them the predicted divisibility is
obtained only after the Hecke repair.) At the level prime $N$ the glued data have poles; there the glued double lifts are rewritten as direct lifts after a power of
an operator $\IVaivUp$, at a cost of $2mfb$ powers of $N$ (\cref{IV:subsec:A4N}).

\emph{Where it is used.} \cref{IV:thm:A42} is used once, in the assembly A6 (\cref{IV:sec:A6}), for Theorem~A(b) and for the size of
$\cB$.

\emph{Relation to the sources.} The argument is that of the formalisation.
The unramified Hecke transfer through one lift (\cref{IV:lem:A4heckepoly}) and the two local identities at $N$
are proved from the model of the Weil representation at split places; the model facts they use are taken from Part~III, where they are
proved (the split-place model, Lemma~\xlab{p3:gf:lem:splitplace}, the proof, and the toolkit \xlab{p3:lem:weiltoolkit}); no open box is inherited through them.

\subsection{Conventions: valuations, raising data, colength}\label{IV:subsec:A4conv}

Throughout, $p$ is a prime and $\iota=(p,j)$ a place over $p$ (\cref{IV:subsec:notation}); $\cO_\iota\subset\C$ is its valuation ring,
$v=\vi$ with $v(p)=1$, and $|z|_\iota=p^{-v(z)}$. For a form $F$ on $X_j$ of weight $(\lambda,\mathsf e_j)$ and a finite adelic point $h$ put
\[
\IVaivgauge_h(\xi)=\max_{b}\bigl|\bigl(h_p^{-1}\cdot\iota(\xi)\bigr)_b\bigr|_\iota\qquad(\xi\in W_\lambda),
\]
the maximum over the coordinates in the standard basis, $h_p$ acting on $W_\lambda\otimes\C_p$ at each $\tau$ through the embedding
$x\mapsto\iota(\tau(\bar x))$ (Part~III, integrality of algebraic forms). Thus $\vi(F)\ge\beta$ means
$\IVaivgauge_h(F(h))\le p^{-\beta}$ for all $h$. The gauge is ultrametric, and $\IVaivgauge_{h}(\xi)=\IVaivgauge_{\gamma h k}(\rho(\gamma)\xi)$
for rational $\gamma$ and $k$ integral above $p$ (equivariance of the weight, and integrality of the algebraic representation).

\begin{definition}[raising data]\label{IV:def:A4raise}
Let $\phi$ be a finite datum of the lift $X_j\to X_{j+1}$ and $K_\phi(g,h)\colon W_\lambda(X_j)\to W_\lambda(X_{j+1})$ its kernel at a pair of
finite adelic points (the value of the jet map at $\omega(g,h)\phi$; Part~III). Let $d,d'$ be finite adelic points of $\U(X_j)$,
$\U(X_{j+1})$ and $\beta\in\R$. The datum \emph{raises valuations by $\beta$ from $d$ to $d'$} if
\[
\IVaivgauge_{hd'}\bigl(K_\phi(g,h)\xi\bigr)\le p^{-\beta}\,\IVaivgauge_{gd}(\xi)\qquad\text{for all }g,h,\xi .
\]
For $d=d'=1$ we say that $\phi$ \emph{raises valuations by $\beta$}. The set of such data is closed under addition (ultrametric
inequality) and under multiplication by $c\in\C$, with $\beta$ replaced by $\beta+v(c)$.
\end{definition}

The lift by $\phi$ of a form $F$ on $X_j$ is $L_{j,\phi}F(h)=[K_0(X_j):K_j]\int_{\U(X_j)(E^+)\backslash\U(X_j)(\Af)}K_\phi(g,h)F(g)\,dg$ for every finite datum $\phi$ (\eqref{IV:eq:liftdef} in \cref{IV:subsec:A51}; Haar measure of Part~III, Definition~\xlab{p3:def:measures}, with $\operatorname{vol}K_0(X_j)=1$). Only when $\phi$ is fixed by $\omega(K_j,1)$ and $F$ has level $K_j$ is this the class sum $\sum_cK_\phi(g_c,h)F(g_c)$ (neatness of $K_j$); for the single translates $\phi_j(x)$ it is not, and the class sums below are taken for whole chains with jointly invariant data (\cref{IV:lem:A4classsum}). Note that the condition in \cref{IV:def:A4raise} is on the kernel at all
pairs $(g,h)$, not only on the lift; this is what makes it survive the class sums below.

\begin{definition}[colength]\label{IV:def:A4colength}
Let $\cM,\mathcal N$ be $\cO_\iota$-submodules of a $\C$-vector space and $z\in\cO_\iota$. We say that \emph{the colength of $\mathcal N$ in
$\cM$ divides $z$}, and write $[\cM:\mathcal N]\mid z$, if every finite family $(\varphi_1,\dots,\varphi_n)$ in $\cM$ is carried into
$\mathcal N$ by a square matrix over $\cO_\iota$ whose determinant divides $z$: $\sum_kA_{ik}\varphi_k\in\mathcal N$ for all $i$, $\det A\mid z$.
\end{definition}
This is the notion used in \cref{IV:thm:A42}(c) and in the index of Part~II, Definition~\xlab{def:index} (a determinant dividing $z$ is a determinant with $|\det|_\iota\ge|z|_\iota$). ($\cO_\iota$ is a non-discrete valuation ring, so we avoid lengths.)
Two rules are immediate. \emph{Chains:} $[\cM:\mathcal N]\mid z$ and $[\mathcal N:\mathcal P]\mid z'$ give $[\cM:\mathcal P]\mid zz'$
(compose the matrices; the determinant is multiplicative). \emph{Restriction:} if $[\cM:\mathcal N]\mid z$ and $\mathcal R$ is a $\C$-subspace,
then $[\cM\cap\mathcal R:\mathcal N\cap\cM\cap\mathcal R]\mid z$ (an $\cO_\iota$-combination of vectors of $\cM\cap\mathcal R$ stays in
$\cM\cap\mathcal R$).

\begin{definition}\label{IV:def:A4onto}
Let $\cM$ be an $\cO_\iota$-module, $Y$ an $\cO_\iota$-linear endomorphism of the ambient space, $j\in\N_0$ and $c\ge0$. We say that
\emph{$Y$ is onto on $\cM$ modulo $p^{j}$ up to colength $c$} if $Y\cM\subset\cM$ and $[\cM:Y\cM+p^{j}\cM]\mid p^{l}$ for some
integer $0\le l\le c$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace colengths add under products]\label{IV:lem:A4prod}
If $Y_1,\dots,Y_s$ are onto on $\cM$ modulo $p^j$ up to colengths $c_1,\dots,c_s$, then $Y_1\cdots Y_s$ is onto on $\cM$ modulo $p^j$ up
to colength $c_1+\dots+c_s$.
\end{lemma}
\begin{proof}
By induction it suffices to treat $s=2$. Clearly $Y_1Y_2\cM\subset\cM$. Let $(\varphi_k)_{k\le n}$ be a family in $\cM$. Choose $A_1$ with
$\det A_1\mid p^{l_1}$ and $A_1\varphi=Y_1u+p^jw$ with families $u,w$ in $\cM$ (vector notation). Choose $A_2$ with $\det A_2\mid p^{l_2}$
and $A_2u=Y_2u'+p^jw'$, $u',w'$ in $\cM$. Then, $Y_1$ being $\cO_\iota$-linear,
$A_2A_1\varphi=Y_1A_2u+p^jA_2w=Y_1Y_2u'+p^j(Y_1w'+A_2w)\in Y_1Y_2\cM+p^j\cM$, and $\det(A_2A_1)\mid p^{l_1+l_2}$.
\end{proof}

\subsubsection*{Standard data, and what is used from \cref{IV:sec:A1,IV:sec:A2}}
A finite datum of the lift $X_j\to X_{j+1}$ is \emph{standard at $p$ for $\delta\in\cO_K\smallsetminus\{0\}$} if it is an
$\cO_\iota$-combination of Heisenberg translates of the integral vacuum of $\Hom(X_j,X_{j+1})$ by vectors $z$ with $\delta z$ integral at
every place above $p$ (\cref{IV:def:standard}). The translates by finite adelic points of $\U(X_j)\times\U(X_{j+1})$ that are integral above
$p$ preserve standard data (the Weil action of an integral point maps the integral vacuum to itself up to a unit, and conjugates
Heisenberg translates; the lift characters are $p$-adic units there).

We use the following statements of \cref{IV:sec:A1,IV:sec:A2}, in the form in which they are proved there. Let $j<m$. All three are
bounds for the entries of the \emph{jet matrix} of a standard datum (the matrix of its kernel at $(1,1)$ in the standard bases); they are
turned into raising data, in the kernel sense of \cref{IV:def:A4raise}, by the jet criterion \cref{IV:lem:A4jet} below (with
$x=\mathsf d=y=1$ for \ref{IV:A4:S1}, \ref{IV:A4:S2}).
\begin{enumerate}[label=(Std\arabic*)]
\item\label{IV:A4:S1} (\emph{integrality}; \cref{IV:prop:A14}(c)) If $p\ne d$, every entry of the jet matrix of a standard datum at $p$ for
$\delta=\bar\pi_M$ is $\iota$-integral, for the lift kernel of the upper chain. Indeed the entries are $Q(\partial)J_{c\,\omega_0}(f)(0)$ with $Q$ integral and
homogeneous of some degree $l$, and \cref{IV:prop:A14}(c) bounds them by $|c/(\bar\delta d)|_\iota^{\,l}$, where $c\,\omega_0$ is the Taylor scale of the
kernel. In the formal proof the scale is $c=\pi_M$; since $\delta=\bar\pi_M$, $c=\bar\delta$ and the bound is $|d|_\iota^{-l}=1$.
\item\label{IV:A4:S2} (\emph{A2.2 with $\Lambda'=\emptyset$}, \cref{IV:thm:A22}(b) with $S=\emptyset$ and no charges, and \cref{IV:thm:A22}(c)) If $p<x_1$ is
non-split, every entry of the jet matrix of a standard datum at $p$ for $\delta=1$ has valuation $\ge\IVaivDB_j(\emptyset)$, and for every set
$S\subset\Phi$ of places
\begin{equation}\label{IV:eq:A4DB}
\IVaivDB_j(S)\ \ge\ \frac{\gain_p}{m}-\coll_p(S)+v(\pi_p)\,\#(\Phi_a\cap S)\,\frac a{x_1}-\frac{f\,a\log^2b}{m\,p}.
\end{equation}
Here $\IVaivDB_j(S)$ is the divisibility bound of the $(j+1)$-st lift with the columns of height one at the places of $S$ removed
(\cref{IV:sec:A2}), and $\coll_p(S)$ is the collision sum outside $S$ (\cref{IV:subsec:notation}).
\item\label{IV:A4:S3} (\emph{the jet matrix with charges}, \cref{IV:thm:A22}(b), from the count \cref{IV:thm:A21}) Let $p<x_1$ be non-split, $\phi$ standard at $p$
for $\delta=1$, $S\subset\Phi$, and let $\mathrm{ch}(\tau,h,b)\in\{0,1\}$ be charges on (place, column height, row index of $X_{j+1}$) such
that for every $e\in I_p$, every $\tau,h,b$: if $\tau\in S$, or $h=1$ and $-p^e\cdot\tau\in S$, then $\mathrm{ch}(\tau,1,b)=1$ or
$\mathrm{ch}(-p^e\cdot\tau,h,b)=1$. Then every entry $(i',i)$ of the jet matrix of $\phi$ (rows: standard fillings $i'$ of the weight on
$X_{j+1}$) satisfies
\[
v\bigl(\text{entry}_{i',i}\bigr)\ \ge\ \IVaivDB_j(S)-\sum_{\text{boxes }(\tau,h,b)\text{ of }i'}\mathrm{ch}(\tau,h,b).
\]
\end{enumerate}
 The formal proof proves \ref{IV:A4:S1}, \ref{IV:A4:S2}, and \ref{IV:A4:S3}. We also use the
following criterion, which turns bounds on jet matrices into raising data.

\begin{lemma}[\NumberTag{LIN}\enspace jet criterion]\label{IV:lem:A4jet}
Let $\phi$ be standard at $p$ for some $\delta$, let $x,y\in\U(X_{j+1})(\Af)$ be integral above $p$, and let $\mathsf d\in\U(X_{j+1})(\Af)$ be
such that at every $\tau$ its image in $\GL_{n_{j+1}}(\C_p)$ (through which it acts on $W_\lambda$ at $\tau$) is diagonal,
$\operatorname{diag}(u_\tau(b))_b$. Suppose that for every datum $f$ standard at $p$ for $\delta$ and every entry $(i',i)$ of its jet matrix
\[
v(\text{entry}_{i',i}(f))+\sum_\tau \mathsf e_{j+1}(\tau)\sum_bv(u_\tau(b))+\sum_{\text{boxes }(\tau,h,b)\text{ of }i'}v(u_\tau(b))\ \ge\ \beta .
\]
Then $\omega(1,x\mathsf dy)\phi$ raises valuations by $\beta$.
\end{lemma}
\begin{proof}
(This extends \cref{IV:lem:gauge} of \cref{IV:sec:A2} to translated data and to the kernel at all pairs of points.)
Let $g,h$ and $\xi$ be given. A unitary group is a rational variety (Cayley transform), so it has weak approximation: its rational
points are dense in its points at the finitely many places above $p$. Hence there are rational $\gamma\in\U(X_j)(E^+)$ and
$\varepsilon\in\U(X_{j+1})(E^+)$ such that $g_0=\gamma g$, $g_1=\varepsilon hx\mathsf d$ and $\mathsf dg_1\mathsf d^{-1}$ are integral above $p$.
The kernel of $\omega(1,x\mathsf dy)\phi$ at $(g,h)$ is the kernel of $\phi$ at $(g,hx\mathsf dy)$. By the equivariance of the jet map under
rational points (Part~III),
$\IVaivgauge_{h}\bigl(K_{\phi}(g,hx\mathsf dy)\xi\bigr)=\IVaivgauge_{\varepsilon h}\bigl(K_{\omega(g_0,g_1y)\phi}(1,1)\,\eta\bigr)$ with
$\eta=\rho(\gamma)\xi$, and $\omega(g_0,g_1y)\phi$ is again standard for $\delta$ (both points are integral above $p$). Right
multiplication of the base point by an element integral above $p$ does not change the gauge; as $\varepsilon h=g_1\mathsf d^{-1}x^{-1}=
\mathsf d^{-1}(\mathsf dg_1\mathsf d^{-1})x^{-1}$, the base point $\varepsilon h$ may be replaced by $\mathsf d^{-1}$.
At the base point $\mathsf d^{-1}$ the gauge of $K(1,1)\eta$ is the sup-norm of $\rho_{\lambda,\mathsf e_{j+1}}(\mathsf d)\,K(1,1)\eta$, and
$\rho(\mathsf d)$ is diagonal on the standard basis with entry $\prod_\tau\det(u_\tau)^{\mathsf e_{j+1}(\tau)}\prod_{\text{boxes}}u_\tau(b)$ at the
basis vector $i'$. The hypothesis bounds every entry of the matrix $\rho(\mathsf d)K(1,1)$ by $p^{-\beta}$, so its sup-norm on vectors is at
most $p^{-\beta}$ times that of $\eta$; and the sup-norm of $\eta=\rho(\gamma)\xi$ equals $\IVaivgauge_{\gamma g}(\rho(\gamma)\xi)=
\IVaivgauge_g(\xi)$ since $g_0=\gamma g$ is integral above $p$.
\end{proof}
(The same lemma is used in \cref{IV:sec:A2} with $\mathsf d=1$.)

\subsection{A4.0. Expanding the gluing}\label{IV:subsec:A40}

Recall (\cref{IV:def:chain}(vii)) that the gluing replaces, in the double lift $X_{2i}\to X_{2i+1}\to X_{2i+2}$, a tensor
$\phi\otimes\phi'$ of data by
\begin{equation}\label{IV:eq:A4glue}
\Glue(\phi\otimes\phi')=\sum_{y}\rho\bigl(z^{\mathrm{col}}(y)\bigr)\phi\otimes\rho\bigl(z^{\mathrm{row}}(y)\bigr)\phi' ,
\end{equation}
where $y$ runs over the vectors on $X_{2i+1}$ with entries in $\cO_E/\fa\cong\prod_{w\mid\pi_N}\mathbb F_w$ ($\fa$ the product of the places
$w\mid\pi_N$), $\rho(\cdot)$ is the finite Heisenberg action, $z^{\mathrm{col}}(y)\in\Hom(X_{2i},X_{2i+1})(\Af)$ is the matrix with last column
$-y/N$ at the places $w\mid\pi_N$ and $0$ elsewhere, and $z^{\mathrm{row}}(y)\in\Hom(X_{2i+1},X_{2i+2})(\Af)$ has last row $-\bar y/N$ at the
conjugate places and $0$ elsewhere. For a tuple of classes
$y=(y_i)_{i\le\varrho}$, one for each double lift, let $z(y)\in\Trans$ be the tuple with $z(y)_{2i}=z^{\mathrm{col}}(y_i)$,
$z(y)_{2i+1}=z^{\mathrm{row}}(y_i)$. There are at most $N^{fmn_m/2}$ tuples $y$: there are $m/2$ double lifts, and for each at most
$n_{2i+1}\le n_m$ coordinates in a ring with $N^{f}$ elements ($f$ places $w\mid\pi_N$, each with $\mathbb F_w=\mathbb F_N$).

\begin{lemma}[\NumberTag{AUT}\enspace A4.0, expansion]\label{IV:lem:A40}
Let $\Psi$ be a chain datum for a twist $\vartheta$ with $q=q(\vartheta)$.
\begin{enumerate}[label=(\alph*)]
\item Put $\Psi'(x')=\sum_{(x,y):\,x+z(y)=x'}\Psi(x)$. Then $\Psi'$ is a weak chain datum for $\vartheta$, and
\[
\Bl^\Psi_\vartheta\varphi=\res\Bigl(\sum_{x'}\Psi'(x')\,L_{m-1,\phi_{m-1}(x')}\circ\dots\circ L_{0,\phi_0(x')}\varphi\Bigr)\qquad\text{for all forms $\varphi$ of
level $K_0$.}
\]
\item $\Psi$ itself is a weak chain datum for $\vartheta$: its plain tensor $\sum_x\Psi(x)\bigotimes_j\phi_j(x)$ is jointly invariant.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \emph{The glued tensor is a plain tensor.} Let $x$ be in the support of $\Psi$. By (CD1) $x$ vanishes at every place prime to $Mq$; the
places above $N$ are such places ($N\nmid Mq$, since $N\ge x_1$ is a prime different from $p_0,p_1$, and the places of a twist have norm
prime to $MN$ by the definition of tame characters and twists in Part~III, Definition~\xlab{p3:def:twist}: $(\prod_{w\in Q}\mathrm Nw,\,MN)=1$). So $x_{2i}$ and $z^{\mathrm{col}}(y)$ have disjoint supports, and the Heisenberg translates compose without a phase:
$\rho(z^{\mathrm{col}}(y))\phi_{2i}(x)=\phi_{2i}(x+z(y))$ (the phase of $\rho(u)\rho(u')$ is $\psi$ of a pairing of $u$ and $u'$, which is $0$
for disjoint supports); likewise for the second factor. By \eqref{IV:eq:A4glue}, the glued tensor of $\Psi$ is
\[
\Glue\Psi=\sum_x\Psi(x)\sum_y\bigotimes_{j<m}\phi_j\bigl(x+z(y)\bigr)=\sum_{x'}\Psi'(x')\bigotimes_{j<m}\phi_j(x'),
\]
the plain tensor of $\Psi'$. The chain of the $m/2$ double lifts evaluated at a pure tensor $\bigotimes_j\phi_j$ is the composite
$L_{m-1,\phi_{m-1}}\circ\dots\circ L_{0,\phi_0}$, and both sides are linear in the tensor; this gives the formula for $\Bl^\Psi_\vartheta$.

\emph{$\Psi'$ is a weak chain datum.} Support: $x$ is admissible for $q$ and $z(y)$ is supported above $N$, so $\bar\pi_M(x+z(y))$ is integral at
every place prime to $qN$; that is, $x'\in\Adm(qN)$. Integrality: the values of $\Psi'$ are sums of values of $\Psi$ with coefficients $1$,
hence integral at every $\iota$ over $\ell\nmid q$ by (CD2). Size: if $Q=\emptyset$, then $\sum_{x'}|\sigma\Psi'(x')|\le N^{fmn_m/2}\sum_x|\sigma\Psi(x)|
\le N^{fmn_m/2}M^{3fmn_m^2}\le\exp(x^{60})$, since $\log N\le25m\log b$, $\log M\le22\log b$ (Part~II, Definition~\xlab{def:data} (L1), (L3), and \cref{IV:lem:A5scales}), and $f\,m\,n_m^2\log b\le x^{59}$ by the
sizes of $f$, $m$, $n_m$ and S2. Invariance: by (CD4) the tensor $\Glue\Psi=\sum\Psi'(x')\bigotimes_j\phi_j(x')$, grouped in the pairs
$(2i,2i+1)$, is fixed by every tuple $(b_j)_{j\le m}$ with $b_j\in K_j$, $b_m=1$, acting on the $j$-th factor by $\omega(b_j,b_{j+1})$. Regrouping
the pairs into single factors is an isomorphism of tensor products compatible with this action, so the plain tensor of $\Psi'$ is jointly
invariant.

(b) Let $\mathrm{pr}$ be the projection, on each factor, onto the vacuum at the places above $N$: the average of the Heisenberg translates by
integral vectors supported above $N$. It fixes $\phi_j(x)$ for $x$ in the support of $\Psi$ ($x_j$ is integral above $N$), and it kills every
term of \eqref{IV:eq:A4glue} with $y\ne0$ (a translate by a non-integral vector is orthogonal to the vacuum translates by integral ones:
the average of $\psi(\langle u,\cdot\rangle)$ over integral vectors vanishes unless $u$ is integral). Hence $\mathrm{pr}(\Glue\Psi)$ is the
plain tensor of $\Psi$. The levels $K_j$ consist of points integral at every place, so their Weil action commutes with $\mathrm{pr}$; applying
$\mathrm{pr}$ to the invariance (CD4) of $\Glue\Psi$ gives the joint invariance of the plain tensor. Support, integrality and size of $\Psi$
satisfy the weaker conditions of a weak chain datum ($M^{3fmn_m^2}\le\exp(x^{60})$).
\end{proof}
 Part~(b) is used only at $p=N$
(\cref{IV:subsec:A4N}); part~(a) at every $p\ne N$.

\subsection{A4.1. Valuations add along the chain}\label{IV:subsec:A41}

\begin{lemma}[\NumberTag{ALG}\enspace a chain is a class sum]\label{IV:lem:A4classsum}
Let $\Psi'$ be finitely supported, let $\Phi\colon x\mapsto(\Phi_j(x))_{j<m}$ assign to each $x$ in its support data of the $m$ lifts, and
suppose that $\sum_x\Psi'(x)\bigotimes_j\Phi_j(x)$ is jointly invariant under the levels $K_0,\dots,K_{m-1}$ (identity on $X_m$). Let
$c_j$ run over a set of representatives of $\U(X_j)(E^+)\backslash\U(X_j)(\Af)/K_j$. Then for every form $\varphi$ of level $K_0$ and every
$h\in\U(X_m)(\Af)$
\begin{multline*}
\sum_x\Psi'(x)\bigl(L_{m-1,\Phi_{m-1}(x)}\circ\dots\circ L_{0,\Phi_0(x)}\varphi\bigr)(h)\\
=\sum_{c_0,\dots,c_{m-1}}\sum_x\Psi'(x)\,K_{\Phi_{m-1}(x)}(c_{m-1},h)\cdots K_{\Phi_0(x)}(c_0,c_1)\,\varphi(c_0).
\end{multline*}
\end{lemma}
\begin{proof}
Write the composite as an iterated integral over $\prod_{j<m}\U(X_j)(E^+)\backslash\U(X_j)(\Af)$; the integrand is
$\sum_x\Psi'(x)K_{\Phi_{m-1}(x)}(g_{m-1},h)\cdots K_{\Phi_0(x)}(g_0,g_1)\varphi(g_0)$. Each quotient is the disjoint union of the sets
$\U(X_j)(E^+)\backslash\U(X_j)(E^+)c_jK_j$, and the map $K_j\to\U(X_j)(E^+)\backslash\U(X_j)(E^+)c_jK_j$, $k\mapsto c_jk$, is a bijection
because $\U(X_j)(E^+)\cap c_jK_jc_j^{-1}=1$ (neatness, \cref{IV:def:chain}(iii)). So the integral is $\sum_{c}\int_{\prod K_j}$ of the integrand
at $g_j=c_jk_j$, times the factor $\prod_j[K_0(X_j):K_j]$ of \eqref{IV:eq:liftdef}. Since the kernel at $(g k,h k')$ of a datum $\phi$ is the kernel at $(g,h)$ of
$\omega(k,k')\phi$, the integrand at $(c_jk_j)$ is the value at $(c_j)$ of the integrand for the data $\omega(k_j,k_{j+1})\Phi_j(x)$ ($k_m=1$),
together with $\varphi(c_0k_0)=\varphi(c_0)$. The integrand is a linear function of the tensor $\sum_x\Psi'(x)\bigotimes_j\Phi_j(x)$, which
the tuple $(k_j)$ fixes; so the integrand is constant on $\prod_jK_j$, and $\int_{\prod K_j}$ equals $\prod_j\operatorname{vol}(K_j)$ times its value at $k=1$. As $\operatorname{vol}(K_j)=[K_0(X_j):K_j]^{-1}$ ($K_j\subset K_0(X_j)$, $\operatorname{vol}K_0(X_j)=1$), the factor $\prod_j[K_0(X_j):K_j]$ cancels.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace A4.1, valuations add along the chain]\label{IV:lem:A41}
Let $\iota\mid p$ with $p\ne N$ and $p\nmid q(\vartheta)$, let $\Psi'$ be a weak chain datum for $\vartheta$, and let $t_j$ ($j<m$) be
linear operators on the data of the $j$-th lift that commute with the action of $K_j\times K_{j+1}$ on the data $\phi_j(x)$, $x$ in the
support of $\Psi'$. Suppose that for every such $x$ and every $j<m$ the datum $t_j\phi_j(x)$ raises valuations by $\beta_j$. Then for every
form $\varphi$ of level $K_0$ with $\vi(\varphi)\ge0$
\[
\vi\Bigl(\res\sum_x\Psi'(x)\,L_{m-1,t_{m-1}\phi_{m-1}(x)}\circ\dots\circ L_{0,t_0\phi_0(x)}\varphi\Bigr)\ \ge\ \sum_{j<m}\beta_j .
\]
In particular (all $t_j=1$): if every $\phi_j(x)$ raises valuations by $\beta_j$, then $\res\circ(\text{plain chain of }\Psi')$ raises $\vi$ by
$\sum_j\beta_j$ on forms of level $K_0$.
\end{lemma}
\begin{proof}
The tensor $\sum_x\Psi'(x)\bigotimes_jt_j\phi_j(x)$ is the image of the jointly invariant plain tensor of $\Psi'$ under $\bigotimes_jt_j$, which
commutes with the action of the levels; so it is jointly invariant, and \cref{IV:lem:A4classsum} applies with $\Phi_j(x)=t_j\phi_j(x)$. In
each term, $\IVaivgauge_{c_0}(\varphi(c_0))\le1$, and the $j$-th kernel multiplies the gauge (from base point $c_j$ to $c_{j+1}$, with
$c_m=h$) by at most $p^{-\beta_j}$; the coefficient satisfies $|\Psi'(x)|_\iota\le1$ (integrality of a weak chain datum at $\iota$, as
$p\nmid q$). By the ultrametric inequality the gauge at $h$ of the chain is at most $p^{-\sum\beta_j}$.

It remains to see that $\res$ does not decrease valuations at $p\ne N$. By definition
$(\res F)(h)=c\cdot B\,F(\operatorname{diag}(h,1))$, where $B$ is the branching matrix, with integer entries, and
$c=c_N=\prod_\tau\tau(\bar\pi_N)^{-\beta_\tau}$ with the integers $\beta_\tau$ of \cref{IV:def:chain}(viii); $c$ is a unit at $\iota$ because $p\ne N$. The branching matrix
intertwines: $B\,\rho_{X_m}(\operatorname{diag}(g,z))=\prod_\tau z_\tau^{\beta_\tau}\,\rho_{Y_m}(g)\,B$ over every field of characteristic $0$
(Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T6); $B$ has integer entries).
 With $z=1$, $\rho_{Y_m}(h_p)^{-1}(\res F)(h)=c\,B\,
\rho_{X_m}(\operatorname{diag}(h,1)_p)^{-1}F(\operatorname{diag}(h,1))$, whose sup-norm is at most that of
$\rho_{X_m}(\operatorname{diag}(h,1)_p)^{-1}F(\operatorname{diag}(h,1))$ since $B$ is integral and $|c|_\iota=1$.
\end{proof}

\begin{remark}[amplification]\label{IV:rem:A4ampl}
\cref{IV:lem:A41} is one of the two places where the factor $m$ arises: a lower bound $\beta$ per lift becomes $m\beta$ for the chain.
With $\beta=\gain_p/m-(\text{loss})/m$ from A2.2 this produces $\gain_p=m\bigl(\sum_{\tau\in\Phi_a}s_p(a,\tau)+k\sum_\sigma s_p(\kappa(\sigma),\sigma)\bigr)$;
the factor $m$ in $\gain_p$ is literally the number of lifts. The other place is the additivity of sizes, A5.3; both pass to the
indefinite chain $\Theta_\vartheta$ by the seesaw identity A3. What makes the addition legitimate is the joint invariance of the datum
(through \cref{IV:lem:A4classsum}): a single lift is not a class sum, but the whole chain with a jointly invariant datum is, with
$\iota$-integral coefficients.
\end{remark}

\subsection{Collisions, exceptional primes, full marks and scaled Hecke operators}\label{IV:subsec:A4marks}

Let $p<x_1$ be non-split. Recall that a \emph{collision outside} $S\subset\Phi$ is a pair $(\tau,e)$ with $e\in I_p$ and $\tau$,
$-p^e\cdot\tau\in\Phi_a\smallsetminus S$, and $\coll_p(S)=\sum a/p^e$ over these pairs.

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace collisions]\label{IV:lem:A4coll}
Let $p<x_1$ be non-split.
\begin{enumerate}[label=(\alph*)]
\item If $(\tau,e)$ is a collision (outside any $S$), then $p\ne d$, $e$ is odd and $o_0(p)\mid e$. For odd $e$ and $\tau\in\Phi_a$ one has
$-p^e\cdot\tau\in\Phi_a$ if and only if $o_0(p)\mid e$.
\item If every collision outside $S$ has $e\ge o$, then $\coll_p(S)\le2fa/p^{o}$. In particular $m\,\coll_p(\emptyset)\le 2mfa/p\le j_p$, where
$j_p=\lceil2mfa/p\rceil$.
\item If $p$ is not exceptional, then $m\,\coll_p(\emptyset)\le\loss_p$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\Phi_a$ is the set of places of class $1$ in $(\Z/q_0)^\times$, and multiplication by $\nu$ multiplies classes by $\nu$. For $e$ odd,
$-p^e=(-p)^e$, so $-p^e\cdot\tau\in\Phi_a$ iff $(-p)^e\equiv1\bmod q_0$ iff $o_0(p)\mid e$. If $p=d$, then $I_p$ contains all $e\ge1$; but
$-d^e\equiv1\bmod q_0$ is impossible for every $e$ (Part~II, Lemma~\xlab{lem:parameters}(a): $d^n\not\equiv-1\pmod{q_0}$ for all $n$), so there is no collision. If $p\ne d$ is
non-split, it is inert and $I_p$ consists of odd $e$.
(b) At each $\tau$ the terms $a/p^e$, $e\ge o$, are bounded by the geometric series $\frac a{p^o}\sum_{i\ge0}2^{-i}=2a/p^{o}$ ($p\ge2$);
there are $f$ places. Every $e\in I_p$ is $\ge1$.
(c) If $p\equiv\pm1\bmod m$, then $\loss_p=mf\log^2b\cdot a/p\ge2mfa/p\ge m\coll_p(\emptyset)$ by (b) with $o=1$ (as $\log^2b\ge2$).
Otherwise $\loss_p=f\log^2b\cdot a/p$. If there is a collision $(\tau,e)$, then by (a) $p$ is inert, $\chi_K(p)=-1$, $e$ is odd and
$o_0(p)\mid e$, so $o_0(p)$ is odd; as $p$ is not exceptional, $o_0(p)>\fr_p$, so $e\ge\fr_p+1$. By (b),
$m\coll_p(\emptyset)\le2mfa/p^{\fr_p+1}\le2fa/p\le\loss_p$, since $m\le p^{\fr_p}$.
\end{proof}

From now on in this subsection $p$ is \emph{exceptional}: $\chi_K(p)=-1$, $p\not\equiv\pm1\bmod m$, $o_0=o_0(p)$ is odd and $o_0\le\fr_p$; and
$p<x_1$. Fix $\iota\mid p$. Every complex place $\tau\in\Phi$ (read as an embedding $E\to\C$ by the CM type) \emph{induces} through $\iota$
the prime $\fl_\tau$ of $E$ above $p$ that is the centre of $\{x\in E:|\iota\tau(x)|\le1\}$.

\begin{lemma}[\NumberTag{ALG}\enspace exceptional primes]\label{IV:lem:A4exc}
Let $p<x_1$ be exceptional. Then $p$ is unramified in $E$ and is a uniformiser at every prime above it, and:
\begin{enumerate}[label=(\alph*)]
\item $m$ divides the order $o$ of $-p$ in $(\Z/q_1)^\times$; every prime $\fl\mid p$ of $E$ has $\bar\fl\ne\fl$ and residue field of
$q_\fl=p^{o}$ elements; $o$ is even and $o\le f$.
\item For odd $e$ and every $\tau$, the place $-p^e\cdot\tau$ induces $\bar\fl_\tau$. Two places induce the same or conjugate primes if and
only if they differ by a power of $-p$.
\item If $\fl_\tau$ or $\bar\fl_\tau$ is induced by an $a$-place, then $\tau\notin\Phi_b$; hence $\kappa(\tau)=a/x_1$, and $\kappa_j$ takes the
same value on all places inducing $\fl$ and on all places inducing $\bar\fl$.
\end{enumerate}
\end{lemma}
\begin{proof}
$p$ is prime to $q_1$ (the primes dividing $q_1$ split in $K$, Part~II, Lemma~\xlab{lem:parameters}(c) and \S\xlab{subsec:field}) and to $d$, so it is unramified in $E=K(\zeta_{q_1})$.
Let $c$ be complex conjugation and $\sigma_\nu\in\Gal(E/K)$ the element with $\zeta\mapsto\zeta^\nu$; $E/\Q$ is abelian, and the
Frobenius of $p$ is $\mathrm{Fr}_p=c\,\sigma_{-p}$ (it acts on $\zeta_{q_1}$ by $\zeta\mapsto\zeta^p$ and on $\sqrt{-d}$ by $-1$, $p$ being inert in
$K$). So $\mathrm{Fr}_p^i=c^i\sigma_{(-p)^i}$.
(a) Write $m=2^{e_m}$ and let $2^s\mid q_1$ with $2^s=m^{22}$ (Part~II, Definition~\xlab{def:data} (R1)). As $p\not\equiv\pm1\bmod m$, $v_2(p^2-1)=v_2(p-1)+v_2(p+1)\le e_m$, and the
order of $p^2$ modulo $2^s$ is $2^{s-v_2(p^2-1)}\ge2^{s-e_m}\ge m$ (lifting the exponent). It is a power of $2$ that divides $o$, so $m\mid o$.
The prime $\fl$ is fixed by $c$ iff $c$ lies in the decomposition group $\langle\mathrm{Fr}_p\rangle$, iff $c^i\sigma_{(-p)^i}=c$ for some $i$,
iff $(-p)^i\equiv1\bmod q_1$ for some odd $i$, iff $o$ is odd. As $o$ is even, $\bar\fl\ne\fl$. The residue degree is the order of
$\mathrm{Fr}_p$, $\operatorname{lcm}(2,o)=o$; and $o\le\#(\Z/q_1)^\times=f$.
(b) $\fl_{\tau\circ g}=g^{-1}\fl_\tau$ for $g\in\Gal(E/K)$ ($\fl_\tau$ is defined through $\tau$). The place $\nu\cdot\tau$ is $\tau\circ\sigma_\nu$
(this is the group structure on $\Phi$, \cref{IV:subsec:notation}). For odd $e$, $\sigma_{(-p)^e}=c\,\mathrm{Fr}_p^{e}$, and $\mathrm{Fr}_p$ fixes
$\fl_\tau$, so $\sigma_{(-p)^e}^{-1}\fl_\tau=c\fl_\tau=\bar\fl_\tau$; even powers of $-p$ fix $\fl_\tau$. Conversely, the elements of $\Gal(E/K)$
mapping $\fl_\tau$ to $\fl_\tau$ or $\bar\fl_\tau$ are those of $\langle c,\mathrm{Fr}_p\rangle\cap\Gal(E/K)=\langle\sigma_{-p}\rangle$.
(c) Let $\fl_\tau$ or $\bar\fl_\tau$ be $\fl_{\tau'}$ with $\tau'\in\Phi_a$; by (b) $\tau=(-p)^i\cdot\tau'$, so the class of $\tau$ modulo $q_0$ is
$(-p)^i$. If $\tau\in\Phi_b$, this class is $-1$; raising to the odd power $o_0$ gives $1\equiv-1\bmod q_0$, impossible. So
$\kappa(\tau)=a/x_1$ (Part~II, Definition~\xlab{def:data}, weights), and $\kappa_j(\tau)=a/x_1+(j+\frac12)\Delta$ is the same for all such $\tau$.
\end{proof}

\begin{definition}[marks]\label{IV:def:A4mark}
A \emph{marked set} above the exceptional prime $p$ (for $\iota$) is a set $\Lambda$ of primes of $E$ above $p$, each induced by an $a$-place,
with $\bar\fl\notin\Lambda$ for $\fl\in\Lambda$. It is a \emph{full mark} if moreover, for every $a$-place $\tau$, $\fl_\tau\in\Lambda$ or
$\bar\fl_\tau\in\Lambda$. The primes of $\Lambda$ are the \emph{marked primes}. We write $\IVaivPI=\{\sigma\in\Phi:\fl_\sigma\in\Lambda\}$ and
$\IVaivPIc=\{\sigma:\bar\fl_\sigma\in\Lambda\}$ for the places inducing a marked prime, resp.\ its conjugate. For $\fl\in\Lambda$ put
\[
A_\fl=a\cdot\#\{\tau\in\Phi_a:\fl_\tau=\fl\},\qquad \fr=\fr_p=\lceil\log_pm\rceil,\qquad \nu_p=\fr f\,(n_m+\fr),
\]
so that $\sum_{\fl\in\Lambda}A_\fl=a\,\#(\Phi_a\cap\IVaivPI)\le af$.
\end{definition}

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace full marks]\label{IV:lem:A4fullmark}
Let $p<x_1$ be exceptional. A full mark $\Lambda$ exists, $\#\Lambda\le f$, and $\coll_p(\IVaivPI)=0$. For odd $e$, $\sigma\mapsto-p^e\cdot\sigma$ maps
$\IVaivPI$ onto $\IVaivPIc$ and $\IVaivPIc$ onto $\IVaivPI$.
\end{lemma}
\begin{proof}
For $\tau\in\Phi_a$ the place $\tau'=-p^{o_0}\cdot\tau$ lies in $\Phi_a$ (\cref{IV:lem:A4coll}(a), $o_0$ odd) and induces $\bar\fl_\tau\ne\fl_\tau$
(\cref{IV:lem:A4exc}). So the primes induced by $a$-places form conjugate pairs; choosing one prime of each pair gives a full mark, and each
prime of $\Lambda$ is induced by some place, so $\#\Lambda\le f$. The second statement is \cref{IV:lem:A4exc}(b). If $(\tau,e)$ were a
collision outside $\IVaivPI$, then $\tau\in\Phi_a\smallsetminus\IVaivPI$, so $\bar\fl_\tau\in\Lambda$ (full mark), i.e.\ $\tau\in\IVaivPIc$;
$e$ is odd (\cref{IV:lem:A4coll}(a)), so $-p^e\cdot\tau\in\IVaivPI$, contradicting the definition of a collision outside $\IVaivPI$.
\end{proof}

\subsubsection*{The scaled Hecke operators}
Let $\fl\in\Lambda$; as $\fl\ne\bar\fl$, the place $v$ of $E^+$ below $\fl$ splits in $E$ and $\U(X_j)(E^+_v)\cong\GL_{n_j}(E_\fl)$, with
maximal compact subgroup $\GL_{n_j}(\cO_\fl)$. For $0\le i\le n_j$ let $T^{(j)}_{\fl,i}$ be the Hecke operator of the double coset
$\GL_{n_j}(\cO_\fl)\operatorname{diag}(p\,1_i,1_{n_j-i})\GL_{n_j}(\cO_\fl)$ ($p$ is a uniformiser at $\fl$), acting by right translation
($T F(h)=\sum_uF(hu)$ over representatives $u$ of the left cosets) on forms on $X_j$ that are fixed by the maximal compact subgroup at
$\fl$. The level $K_0$ contains this maximal compact subgroup (its conditions are at the chosen places above $M$ and at the places above $N$,
and $p\nmid MN$), so $T_{\fl,i}=T^{(0)}_{\fl,i}$ acts on $S_0$; it commutes with the right translations away from $\fl,\bar\fl$, so it
preserves $S_0$ and $S$.

\begin{definition}[scaled Hecke operators]\label{IV:def:A4Y}
For a marked set $\Lambda$ and $\fl\in\Lambda$ put $Y_\fl=p^{A_\fl}\,T_{\fl,\fr}$ on $S_0$, and $Y=\prod_{\fl\in\Lambda}Y_\fl$ (in a fixed order;
the factors commute).
\end{definition}

The operator $Y_\fl$ is the operator of \cref{IV:sec:A44}: by \cref{IV:cor:A44}, for every $j_0\in\N_0$,
\begin{equation}\label{IV:eq:A4cor}
Y_\fl\ \text{is onto on }\Sint_{0,\iota}\text{ modulo }p^{j_0}\text{ up to colength }\Bigl(\frac{12A_\fl}{mp}+\frac{j_0}{m^2f}\Bigr)\dim S_0,
\end{equation}
where $\Sint_{0,\iota}$ is the module of source forms integral at $\iota$ (\cref{IV:def:A4onto}). This is the form we use; it is the
statement of the formal proof.

\begin{lemma}[\NumberTag{AUT}\enspace colength of the Hecke repair]\label{IV:lem:A4repaircol}
Let $\Lambda$ be a marked set above the exceptional prime $p<x_1$ and $j_p=\lceil2mfa/p\rceil$. Then $Y^m$ is onto on $\Sint_{0,\iota}$ modulo
$p^{j_p}$ up to colength $\loss_p\dim S_0$.
\end{lemma}
\begin{proof}
$Y^m$ is a product of $m\#\Lambda$ factors $Y_\fl$. By \eqref{IV:eq:A4cor} and \cref{IV:lem:A4prod} it is onto up to colength
$m\sum_{\fl\in\Lambda}\bigl(\frac{12A_\fl}{mp}+\frac{j_p}{m^2f}\bigr)\dim S_0$. Now $\sum_\fl A_\fl\le af$, $\#\Lambda\le f$ and
$j_p\le2mfa/p+1$, so the factor is at most $\frac{12af}{p}+\frac fm\cdot\frac{2mfa/p+1}{f}=\frac{14fa+p/m}{p}\le\frac{f\,a\log^2b}{p}\le\loss_p$,
using $14fa+p/m\le fa\log^2b$ ($p<x_1\le a$, $\log^2 b\ge 15$).
\end{proof}

\subsection{A4.3. Hecke transfer through the chain}\label{IV:subsec:A43}

Throughout this subsection $p<x_1$ is exceptional, $\iota\mid p$, $\Lambda$ is a marked set, $\vartheta$ is a twist with $p\nmid q(\vartheta)$, and
$\Psi'$ is a weak chain datum for $\vartheta$. For $x$ in the support of $\Psi'$ let $C^x_e=L_{e-1,\phi_{e-1}(x)}\circ\dots\circ L_{0,\phi_0(x)}$
be the chain of the first $e$ lifts. For $\fl\in\Lambda$ write $q=q_\fl=z^2$ with $z=p^{o/2}$ (\cref{IV:lem:A4exc}(a)), and define the
\emph{Hecke polynomial} on forms on $X_j$ spherical at $\fl$:
\[
H^{(j)}_\fl(U)=\sum_{i=0}^{n_j}(-U)^i\,q^{\binom i2}\,T^{(j)}_{\fl,i}.
\]
This is the Hecke polynomial of $\GL_{n_j}$ at $\fl$ (for $\GL_n$ over $\Q$: \cite[Thm.~3.21, p.~61]{Shimura1971}, where the result is attributed to Tamagawa, p.~63); here it is a definition, used only through \cref{IV:lem:A4heckepoly}.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace the data are unramified at marked primes]\label{IV:lem:A4unram}
Let $\fl\in\Lambda$ and $x$ in the support of $\Psi'$. Then $\fl,\bar\fl$ do not divide $MNq(\vartheta)$; $x_j$ is integral at $\fl$ and $\bar\fl$,
so $\phi_j(x)$ is the integral vacuum at $\fl,\bar\fl$ and is standard at $p$ for $\delta=1$; the characters of every lift are unramified at
$\fl$; and $\omega(1,b)\phi_j(x)=\phi_j(x)$ for every $b$ in the maximal compact subgroup of $\U(X_{j+1})$ at $\fl$.
Moreover, the value $\chi_j$ at a uniformiser of $\fl$ of the base change $u\mapsto\mu(u/\bar u)$ of the character $\mu$ of the $(j+1)$-st lift
satisfies $|\chi_j|_\iota=1$.
\end{lemma}
\begin{proof}
$p\nmid q(\vartheta)$ by hypothesis; $p\nmid MN$ because the prime factors of $MN$ exceed $x_1>p$. As $x\in\Adm(qN)$, $\bar\pi_Mx_j$ is
integral above $p$, and $\bar\pi_M$ is a unit there. The tame parts of the lift characters are supported on the chosen places above $M$ and on
the places of $\vartheta$ (Part~III, Definitions~\xlab{p3:def:chars}, \xlab{p3:def:twist}), so they are trivial at $\fl,\bar\fl$; the vacuum at $\fl$ is then fixed by the maximal compact subgroup
up to the character, which is trivial on it. For the last claim: the character of the $(j+1)$-st lift is $\mu=\mu^0_{j+1}\vartheta^{j+1}$ (Part~III, Definition~\xlab{p3:def:lift}), where $\mu^0_{j+1}$
has weight $w(\tau)=-\kappa_{j+1}(\tau)$ and tame part supported above $M$, and the twist $\vartheta$ has weight $0$ and tame part supported on
$Q$. For a character of weight $w$ and an element $u\in\U(1)(\Ah)$ with trivial archimedean component whose finite part is a unit at the
places of the tame part, the $\iota$-adic absolute value is $|\iota\mu(u)|_\iota=\prod_\tau|\iota\tau(u_f)|_\iota^{\,w(\tau)}$, $\tau(u_f)$ read through
the completion at $\fl_\tau$ (the $p$-adic avatar). Take $u=a/\bar a$, $a$ the idele equal to $p$ at $\fl$ and $1$ elsewhere: $|\iota\tau(u_f)|_\iota$ is
$p^{-1}$ if $\fl_\tau=\fl$, $p$ if $\fl_\tau=\bar\fl$, and $1$ otherwise. Hence
$|\chi_j|_\iota=p^{\sum_{\fl_\tau=\fl}\kappa_{j+1}(\tau)-\sum_{\fl_\tau=\bar\fl}\kappa_{j+1}(\tau)}=1$: on both index sets
$\kappa_{j+1}=a/x_1+(j+\frac32)\Delta$ (\cref{IV:lem:A4exc}(c)), and $\tau\mapsto-p\cdot\tau$ is a bijection between them (\cref{IV:lem:A4exc}(b)).
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Hecke polynomials through one lift]\label{IV:lem:A4heckepoly}
Let $\fl\in\Lambda$, $x$ in the support of $\Psi'$, $j<m$, and $L=L_{j,\phi_j(x)}$. For every form $F$ on $X_j$ that is spherical at $\fl$,
$LF$ is spherical at $\fl$, and there is a polynomial $R_j\in\cO_\iota[U]$ with $R_j(0)=1$, independent of $x$ and $F$, such that
\[
H^{(j+1)}_\fl(U)\,LF=R_j(U)\cdot L\bigl(H^{(j)}_\fl(z^{t+1}U)F\bigr)\qquad\text{for all }U\in\C,
\]
the Hecke polynomials on both sides being taken at the same prime $\fl$.
\end{lemma}
This is the form in the formal proof; only $R_j(0)=1$ and the
integrality of the coefficients of $R_j$ are used below (\cref{IV:lem:A4transfer}).

\begin{remark}[the form of $R_j$]\label{IV:rem:A4Rj}
The proof gives $R_j(U)=\prod_{s=0}^{t}(1-q^sz^{n_j}\chi_jU)$ with $\chi_j$ as in \cref{IV:lem:A4unram}; its coefficients are integral because
$|\chi_j|_\iota=1$. This is also the polynomial of the formalisation, which derives it from an identity
relating the target polynomial at $\fl$ to the source polynomial at $\bar\fl$ and moves the
latter back to $\fl$ by adjunction; the proof below works at $\fl$ throughout.
\end{remark}
\begin{proof}
\emph{Idea of the proof.} At the split place below $\fl$ the datum is the characteristic function of the integral matrices. A Hecke
operator of either group, moved onto the datum, replaces it by a weighted count of the sublattices of index $q^i$ that contain the
columns, resp.\ the rows, of the matrix; this count depends only on the rank $r$ of the matrix modulo $\fl$, and the Hecke polynomial
turns it, by the $q$-binomial theorem, into a $q$-Pochhammer symbol of length $n_{j+1}-r$, resp.\ $n_j-r$. The two lengths differ by
$n_{j+1}-n_j=t+1$, which gives the factor $R_j$; the unramified scalars of the two groups give the argument $z^{t+1}U$.

\emph{Input from the Weil representation at a split place} (Part~III, Lemma~\xlab{p3:gf:lem:splitplace}, specialised to even ranks). Write $n=n_j$, $n'=n_{j+1}=n+(t+1)$, $\cO=\cO_\fl$, $q=q_\fl$, $\varpi=p$ (a uniformiser
at $\fl$), $K=\GL_n(\cO)$, $K'=\GL_{n'}(\cO)$, and identify $\U(X_j)(E^+_v)=\GL_n(E_\fl)$, $\U(X_{j+1})(E^+_v)=\GL_{n'}(E_\fl)$ for the place $v=\fl\bar\fl$ of $E^+$
(\cref{IV:subsec:A4marks}). We use:
\begin{enumerate}[label=(SP),leftmargin=2.6em]
\item\label{IV:gf:SP} The finite data of the $(j+1)$-st lift are spanned by vectors $\Psi\otimes\phi^{(v)}$ with $\Psi\in\cS(M_{n'\times n}(E_\fl))$ (Schr\"odinger
model at $v$), the vacuum at $v$ being $\Psi_0=\mathbf 1_{M_{n'\times n}(\cO)}$; and for $g\in\GL_n(E_\fl)$, $h\in\GL_{n'}(E_\fl)$, viewed as finite points supported at $v$,
\[
\omega(g,h)\bigl(\Psi\otimes\phi^{(v)}\bigr)=\chi(\det h)\,|\det h|^{-n/2}\,\chi(\det g)^{-1}\,|\det g|^{n'/2}\;\Psi\bigl(h^{-1}\,\cdot\,g\bigr)\otimes\phi^{(v)},
\]
where $|\cdot|$ is the normalised absolute value of $E_\fl$ and $\chi$ is the unramified character of $E_\fl^\times$ with $\chi(\varpi)=\chi_j$, the value of
\cref{IV:lem:A4unram} (the base change $u\mapsto\mu(u/\bar u)$ of the character $\mu$ of the $(j+1)$-st lift).
\end{enumerate}
Part~III, Lemma~\xlab{p3:gf:lem:splitplace}, states \ref{IV:gf:SP} with the scalar $\chi_a(\det h)|\det h|^{-n/2}\chi_b(\det g)^{-1}|\det g|^{n'/2}$,
$\chi_c(x)=c(x/\bar x)\upsilon(x)^{-k_c}$, $k_c$ the rank attached to $c$ by Part~III, Definition~\xlab{p3:def:weilrep}(c); since both ranks are even ($k=r+1-m$ and
$t+1=5r+1$ are even), $\chi_a=\chi_b=\chi$. It is proved in Part~III; no box is inherited through it.
For integral $g,h$ (unit determinants) \ref{IV:gf:SP} shows that $\Psi_0\otimes\phi^{(v)}$ is fixed by $\omega(K,1)$ and $\omega(1,K')$.

\emph{Step 1: cosets and lattices.} Let $D_i=\operatorname{diag}(\varpi1_i,1)$ (of the appropriate size). The map $uK\mapsto u\cO^{n'}$ is a bijection from $K'D_iK'/K'$ onto the
lattices $M$ with $\varpi\cO^{n'}\subset M\subset\cO^{n'}$ and $\dim_{\mathbb F_q}\cO^{n'}/M=i$; likewise $Ku\mapsto\cO^nu$ (row vectors) is a bijection from $K\backslash KD_iK$ onto
the lattices $N$ of row vectors with $\varpi\cO^n\subset N\subset\cO^n$, $\dim\cO^n/N=i$. Indeed $D_i\cO^{n'}$ is such a lattice and $K'$ preserves these
properties, so the map is defined; $u\cO^{n'}=u'\cO^{n'}$ gives $u^{-1}u'\in K'$, so it is injective; and given $M$, choose a basis of $\cO^{n'}$ whose last
$n'-i$ vectors reduce to a basis of $M/\varpi\cO^{n'}$; with $k'\in K'$ the matrix of this basis, $M=k'D_i\cO^{n'}$, so it is surjective (and every $u$ with
$u\cO^{n'}=M$ lies in $k'D_iK'$). The row version is the transpose.

\emph{Step 2: the Hecke operators on the datum.} Let $F$ be a form on $X_j$ fixed by the maximal compact subgroup at $\fl$, $\phi$ a datum fixed by $\omega(K,1)$ and
$\omega(1,K')$, and $L_\phi$ the lift \eqref{IV:eq:liftdef}. Its kernel satisfies $K^{(j)}_{\omega(g',h')\phi}(g,h)=K^{(j)}_\phi(gg',hh')$ for finite $g',h'$ (the
kernel value \eqref{IV:eq:kernelvalue} depends on $\phi$ only through $\omega(g,h)\phi$). Hence $L_\phi F(hk')=L_{\omega(1,k')\phi}F(h)=L_\phi F(h)$ for
$k'\in K'$, i.e.\ $L_\phi F$ is spherical at $\fl$, and
\[
T^{(j+1)}_{\fl,i}L_\phi F=\sum_{uK'}L_\phi F(\,\cdot\,u)=L_{T'_i\phi}F,\qquad T'_i\phi:=\sum_{u\in K'D_iK'/K'}\omega(1,u)\phi
\]
(well defined because $\phi$ is $\omega(1,K')$-fixed). On the source side, $T^{(j)}_{\fl,i}F(g)=\sum_{uK}F(gu)=\sum_{Ku'\subset KD_iK}\int_KF(gku')\,dk$ (Haar
probability measure on $K$; both sides count each coset once, as $F$ is right $K$-invariant), and substituting $g\mapsto g(ku')^{-1}$ in the integral
\eqref{IV:eq:liftdef} (the Haar measure is right invariant),
\[
L_\phi\bigl(T^{(j)}_{\fl,i}F\bigr)=\sum_{Ku'}\int_KL_{\omega(u'^{-1}k^{-1},1)\phi}F\,dk=L_{S_i\phi}F,\qquad S_i\phi:=\sum_{Ku'\subset KD_iK}\omega(u'^{-1},1)\phi ,
\]
since $\omega(u'^{-1}k^{-1},1)\phi=\omega(u'^{-1},1)\phi$. By linearity of $\phi\mapsto L_\phi$, for every $U$
\begin{equation}\label{IV:gf:eq:HtoData}
H^{(j+1)}_\fl(U)\,L_\phi F=L_{H'(U)\phi}F,\qquad L_\phi\bigl(H^{(j)}_\fl(U)F\bigr)=L_{H(U)\phi}F,
\end{equation}
with $H'(U)=\sum_{i\le n'}(-U)^iq^{\binom i2}T'_i$ and $H(U)=\sum_{i\le n}(-U)^iq^{\binom i2}S_i$.

\emph{Step 3: the vacuum.} Put $\alpha=\chi_jq^{n/2}=\chi_jz^n$ and $\beta=\chi_jq^{n'/2}=\chi_jz^{n'}$. Let $X\in M_{n'\times n}(E_\fl)$ and, if $X$ is integral, let $r$ be the
rank of its reduction $\bar X$ modulo $\fl$. By \ref{IV:gf:SP}, for $u\in K'D_iK'$ ($|\det u|=q^{-i}$, $\chi(\det u)=\chi_j^i$),
$(\omega(1,u)\Psi_0)(X)=\alpha^i\,\mathbf 1[u^{-1}X\text{ integral}]$, and $u^{-1}X$ is integral iff the columns of $X$ lie in $M=u\cO^{n'}$. As $M\subset\cO^{n'}$ this forces $X$
integral, and then (as $\varpi\cO^{n'}\subset M$) it means that the column space of $\bar X$, of dimension $r$, lies in $M/\varpi\cO^{n'}$. Let $G_q(d,i)$ be the number of $i$-dimensional subspaces of $\mathbb F_q^d$. The subspaces of codimension $i$ of
$\mathbb F_q^{n'}$ containing a given $r$-dimensional subspace $C$ correspond to the subspaces of codimension $i$ of $\mathbb F_q^{n'}/C$, and (by duality) to the
$i$-dimensional subspaces of its dual; there are $G_q(n'-r,i)$ of them. By Step~1, $(T'_i\Psi_0)(X)=\alpha^i\,G_q(n'-r,i)\,\Psi_0(X)$. Likewise $(\omega(u'^{-1},1)\Psi_0)(X)=\beta^i\,\mathbf 1[Xu'^{-1}\text{ integral}]$ for $u'\in KD_iK$ (here $\chi(\det u'^{-1})^{-1}|\det u'^{-1}|^{n'/2}=\chi_j^iq^{in'/2}$),
and $Xu'^{-1}$ is integral iff the rows of $X$ lie in $\cO^nu'$; so $(S_i\Psi_0)(X)=\beta^i\,G_q(n-r,i)\,\Psi_0(X)$, the row space of $\bar X$ having dimension $r$ as well.

\emph{Step 4: the $q$-binomial theorem.} For $d\ge0$, $\sum_{i=0}^d(-U)^iq^{\binom i2}G_q(d,i)=\prod_{s=0}^{d-1}(1-q^sU)=:(U;q)_d$. Proof by induction on $d$ ($d=0$:
both sides $1$): the $i$-dimensional subspaces of $\mathbb F_q^{d+1}$ either lie in the hyperplane $\mathbb F_q^d$, or meet it in an $(i-1)$-dimensional
subspace $W'$ and are then $W'+\langle y\rangle$ with $y\notin\mathbb F_q^d$, which gives $(q^{d+1}-q^d)/(q^i-q^{i-1})=q^{d+1-i}$ subspaces for each $W'$; so
$G_q(d+1,i)=G_q(d,i)+q^{d+1-i}G_q(d,i-1)$. As $\binom i2=\binom{i-1}2+i-1$, the coefficient of $(-U)^i$ in $(U;q)_d(1-q^dU)$ is
$q^{\binom i2}G_q(d,i)+q^dq^{\binom{i-1}2}G_q(d,i-1)=q^{\binom i2}G_q(d+1,i)$.
Hence, pointwise in $X$ (both sides vanish for non-integral $X$; $G_q(d,i)=0$ for $i>d$, so the sums over $i\le n'$, $i\le n$ may be cut at $d$),
\[
H'(U)\Psi_0=(\alpha U;q)_{n'-r}\,\Psi_0,\qquad H(V)\Psi_0=(\beta V;q)_{n-r}\,\Psi_0 .
\]
As $n'-r=(t+1)+(n-r)$, $(\alpha U;q)_{n'-r}=(\alpha U;q)_{t+1}\,(q^{t+1}\alpha U;q)_{n-r}$, and $q^{t+1}\alpha=z^{2(t+1)}z^{n-n'}\beta=z^{t+1}\beta$. Therefore
\[
H'(U)\Psi_0=R_j(U)\;H(z^{t+1}U)\Psi_0,\qquad R_j(U)=(\alpha U;q)_{t+1}=\prod_{s=0}^{t}\bigl(1-q^sz^{n_j}\chi_j\,U\bigr),
\]
an identity of functions on $M_{n'\times n}(E_\fl)$ for every $U\in\C$; tensoring with $\phi^{(v)}$ it holds for $\Psi_0\otimes\phi^{(v)}$ (the operators act at $v$ only).

\emph{Step 5: the lift.} By \cref{IV:lem:A4unram}, $\phi=\phi_j(x)$ is a scalar multiple of $\Psi_0\otimes\phi^{(v)}$, hence fixed by $\omega(K,1)$ and $\omega(1,K')$, and
the characters are unramified at $\fl$. By \eqref{IV:gf:eq:HtoData} and Step~4, for $F$ spherical at $\fl$,
\[
H^{(j+1)}_\fl(U)\,L F=L_{H'(U)\phi}F=R_j(U)\,L_{H(z^{t+1}U)\phi}F=R_j(U)\,L\bigl(H^{(j)}_\fl(z^{t+1}U)F\bigr),
\]
and $LF$ is spherical at $\fl$ (Step~2). Finally $R_j$ does not depend on $x$ or $F$, $R_j(0)=1$, and its coefficients are integers times powers of $\chi_j$,
which is an $\iota$-adic unit by \cref{IV:lem:A4unram} (its weights are balanced over the places inducing $\fl$ and $\bar\fl$); so $R_j\in\cO_\iota[U]$.

\emph{Attribution.} Identities of this kind (the unramified theta correspondence and its compatibility with Hecke operators) go back to
Howe and Rallis \cite{Rallis1982}; for unramified dual pairs of type~I over a $p$-adic field, the two spherical Hecke algebras have the same
image on the invariants of the vacuum lattice (Howe's theorem, \cite[Ch.~5, I.11, Proposition, p.~106]{MoeglinVignerasWaldspurger1987}, and
unramified representations correspond to unramified ones, \emph{loc.\ cit.}, I.10, Th\'eor\`eme, p.~106) --- here the place is split and the pair
is of type~II, which that chapter does not treat, and the explicit polynomial $R_j$ is needed; for orthogonal--symplectic pairs over $p$-adic fields the compatibility with parabolic induction is Kudla's induction
principle \cite[Thm.~2.5, p.~240]{Kudla1986}; at split places the correspondence is explicit by M\'inguez \cite{Minguez2008}. These are
cited for attribution only; the argument above does not use them.
 \end{proof}

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace integral transfer through the chain]\label{IV:lem:A4transfer}
Let $\fl\in\Lambda$ and $j<m$. There are $c_0,\dots,c_{\fr}\in\cO_\iota$, independent of $x$, such that for every $x$ in the support of
$\Psi'$ and every source form $F\in S_0$
\[
p^{\nu_p}\,C^x_{j+1}\bigl(T_{\fl,\fr}F\bigr)=\sum_{i\le\fr}c_i\,T^{(j+1)}_{\fl,i}\,C^x_{j+1}F .
\]
\end{lemma}
\begin{proof}
\emph{One lift.} Fix $e<m$ and $L=L_{e,\phi_e(x)}$. Since $R_e(0)=1$ and $R_e$ has $\cO_\iota$-coefficients, $R_e^{-1}\in\cO_\iota[[U]]$. Expanding
\cref{IV:lem:A4heckepoly} (an identity of polynomials in $U$, since it holds for all $U\in\C$) in powers of $U$ and multiplying by $R_e^{-1}$, the coefficient of $U^i$ ($i\le n_e$) gives
\[
(-z^{t+1})^i\,q^{\binom i2}\,L\bigl(T^{(e)}_{\fl,i}G\bigr)=\sum_{i'\le i}b_{i,i'}\,(-1)^{i'}q^{\binom{i'}2}\,T^{(e+1)}_{\fl,i'}\,LG,\qquad b_{i,i'}=[U^i]\,R_e(U)^{-1}U^{i'}\in\cO_\iota,
\]
for $G$ spherical at $\fl$; only $i'\le i$ occur because $R_e^{-1}U^{i'}$ has no terms of degree $<i'$. Now
$z^{(t+1)i}q^{\binom i2}=p^{(o/2)(ti+i^2)}$, and for $i\le\fr\le t$ we have $(o/2)(ti+i^2)\le(o/2)\cdot2t\fr\le f\fr t$ (as $o\le f$). Multiplying by
the integer $p^{f\fr t-(o/2)(ti+i^2)}$: for $i\le\fr$,
\[
p^{f\fr t}\,L\bigl(T^{(e)}_{\fl,i}G\bigr)=\sum_{i'\le i}d_{i,i'}\,T^{(e+1)}_{\fl,i'}\,LG,\qquad d_{i,i'}\in\cO_\iota\text{ independent of }x .
\]
(Here $\fr\le k\le n_e$, so the indices are in range.)
\emph{The chain.} By induction on $e\le m$ we get $p^{ef\fr t}C^x_e(T_{\fl,\fr}F)=\sum_{i\le\fr}c^{(e)}_iT^{(e)}_{\fl,i}C^x_eF$ with $c^{(e)}_i\in\cO_\iota$
independent of $x$: for $e=0$ take $c^{(0)}=\mathbf 1_{i=\fr}$; for the step apply $L_{e,\phi_e(x)}$, multiply by $p^{f\fr t}$, and use the one-lift
identity for each $T^{(e)}_{\fl,i}$, $i\le\fr$ (all forms involved are spherical at $\fl$ by \cref{IV:lem:A4heckepoly} and because $F$ is). Finally
$(j+1)f\fr t\le\fr f\,mt\le\fr f\,n_m\le\nu_p$, and we multiply by $p^{\nu_p-(j+1)f\fr t}$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace one lift evaluated at a neighbour]\label{IV:lem:A4neighbour}
Let $\Lambda$ be marked, $j<m$, and $\phi$ a datum of the $(j+1)$-st lift that is standard at $p$ for $\delta=1$. Let $g\in\U(X_{j+1})(\Af)$
be trivial outside the places below the primes of $\Lambda$, with component $g_\fl\in\GL_{n_{j+1}}(\cO_\fl)\operatorname{diag}(p1_i,1)\GL_{n_{j+1}}(\cO_\fl)$
for some $i=i(\fl)\le\fr$ at each $\fl\in\Lambda$. Then $\omega(1,g)\phi$ raises valuations by $-\bigl(\sum_{\fl\in\Lambda}A_\fl+\IVaivLL_j(\Lambda)\bigr)$, where
\[
\IVaivLL_j(\Lambda)=\fr\sum_{\sigma\in\IVaivPI}\IVaivlow_j(\sigma)-\IVaivDB_j(\IVaivPI),
\]
and $\IVaivlow_j(\sigma)$ is the number of columns of the weight at $\sigma$ of height $<n_{j+1}$ and $\ne1$.
\end{lemma}
\begin{proof}
Write $g_\fl=u_\fl\,\mathsf d_\fl\,v_\fl$ with $u_\fl,v_\fl$ integral and $\mathsf d_\fl=\operatorname{diag}(p\text{ on }J_\fl,\ 1\text{ elsewhere})$ for a set $J_\fl$
of $i(\fl)\le\fr$ indices of $X_{j+1}$ (elementary divisors). As unitary points, $u,v$ are integral above $p$, and $\mathsf d$ has component
$\mathsf d_\fl$ at $\fl$ and $(\mathsf d_\fl^{*})^{-1}$ (entries $p^{-1}$ on $J_\fl$) at $\bar\fl$. At $\tau$ the group acts on $W_\lambda$ through
$x\mapsto\iota\tau(\bar x)$, which is continuous for $\bar\fl_\tau$; so the image of $\mathsf d$ at $\tau$ is diagonal with entries
$p^{-E(\tau,b)}$, where, with $J(\tau)=J_{\fl_\tau}$ if $\tau\in\IVaivPI$ and $J(\tau)=J_{\bar\fl_\tau}$ if $\tau\in\IVaivPIc$,
\begin{equation*}
E(\tau,b)=
    \begin{cases}
        1 &\qquad\text{if}\quad \tau\in\IVaivPI,\ b\in J(\tau),\\
        -1 &\qquad\text{if}\quad \tau\in\IVaivPIc,\ b\in J(\tau),\\
        0 &\qquad\text{otherwise}.
    \end{cases}
\end{equation*}
We apply \cref{IV:lem:A4jet}. \emph{The determinant term vanishes:} we obtain that
$$\sum_\tau \mathsf e_{j+1}(\tau)\sum_bE(\tau,b)=\sum_{\fl\in\Lambda}\#J_\fl \left(\sum_{\fl_\tau=\fl}\mathsf e_{j+1}(\tau)-\sum_{\fl_\tau=\bar\fl}\mathsf e_{j+1}(\tau)\right)=0,$$
since $\mathsf e_{j+1}(\tau)=\lfloor n_j/2\rfloor-\kappa_{j+1}(\tau)$ is the same on
both index sets, which have the same size (\cref{IV:lem:A4exc}(b,c)). \emph{Charges:} put $\mathrm{ch}(\tau,h,b)=1$ if $\tau\in\IVaivPI$, $h=1$ and
$b\notin J(\tau)$, or if $\tau\in\IVaivPIc$ and $b\in J(\tau)$; and $0$ otherwise. These satisfy the hypothesis of \ref{IV:A4:S3} for $S=\IVaivPI$:
let $e\in I_p$ (odd, $p$ inert) and $\tau'=-p^e\cdot\tau$, so $\fl_{\tau'}=\bar\fl_\tau$ and $J(\tau')=J(\tau)$. If $\tau\in\IVaivPI$, then
$\tau'\in\IVaivPIc$, and $\mathrm{ch}(\tau',h,b)=1$ if $b\in J(\tau)$, $\mathrm{ch}(\tau,1,b)=1$ if not. If $h=1$ and $\tau'\in\IVaivPI$, then
$\tau\in\IVaivPIc$, and $\mathrm{ch}(\tau,1,b)=1$ if $b\in J(\tau)$, $\mathrm{ch}(\tau',1,b)=1$ if not. Hence, by \ref{IV:A4:S3}, every jet entry
$(i',i)$ of a standard datum has valuation $\ge\IVaivDB_j(\IVaivPI)-\sum_{\text{boxes of }i'}\mathrm{ch}$, and the hypothesis of
\cref{IV:lem:A4jet} holds with $\beta=\IVaivDB_j(\IVaivPI)-\max_{i'}\sum_{\text{boxes of }i'}(E+\mathrm{ch})$.
\emph{Counting boxes:} at $\tau\in\IVaivPIc$ a box contributes $E+\mathrm{ch}=-1+1$ or $0$; at $\tau\notin\IVaivPI\cup\IVaivPIc$ it contributes
$0$; at $\tau\in\IVaivPI$ a box in a column of height $1$ contributes exactly $1$ (marked, or charged), and a column of another height $h<n_{j+1}$
contributes the number of its entries in $J(\tau)$, at most $\#J(\tau)\le\fr$, since the entries of a column of a standard filling are distinct.
There are $a$ columns of height one at $\tau\in\Phi_a$ and none elsewhere. So $\sum_{\text{boxes}}(E+\mathrm{ch})\le\sum_{\tau\in\IVaivPI}
\bigl(a\,\mathbf 1_{\Phi_a}(\tau)+\fr\,\IVaivlow_j(\tau)\bigr)=\sum_{\fl\in\Lambda}A_\fl+\fr\sum_{\IVaivPI}\IVaivlow_j$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace A4.3, Hecke transfer through a lift]\label{IV:prop:A43}
Let $p<x_1$ be exceptional, $\iota\mid p$, $\Lambda$ a marked set, $Y=\prod_{\fl\in\Lambda}Y_\fl$, $\vartheta$ a twist with $p\nmid q(\vartheta)$ and
$\Psi'$ a weak chain datum for $\vartheta$.
\begin{enumerate}[label=(\alph*)]
\item For each $j<m$ there is a linear operator $t_j$ on the data of the $(j+1)$-st lift, commuting with $\omega(a,b)$ at the data $\phi_j(x)$ for
$a\in\U(X_j)(\Af)$ and $b$ integral, such that for every $x$ in the support of $\Psi'$: $L_{j,t_j\phi_j(x)}\bigl(C^x_jF\bigr)=C^x_{j+1}(YF)$ for $F\in S_0$, and
$t_j\phi_j(x)$ raises valuations by $-\bigl(\#\Lambda\,\nu_p+\IVaivLL_j(\Lambda)\bigr)$.
\item Consequently, for every source form $F$ integral at $\iota$,
\[
\vi\Bigl(\res\sum_x\Psi'(x)\,C^x_m\bigl(Y^mF\bigr)\Bigr)\ \ge\ -\sum_{j<m}\bigl(\#\Lambda\,\nu_p+\IVaivLL_j(\Lambda)\bigr).
\]
\item If $\Lambda$ is a full mark, then $\sum_{j<m}\bigl(\#\Lambda\,\nu_p+\IVaivLL_j(\Lambda)\bigr)\le2\loss_p-\gain_p$; so the left side of (b)
is $\ge\gain_p-2\loss_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Fix $j$. For $\fl\in\Lambda$ and $i\le n_{j+1}$ let $Q_{\fl,i}$ be the operator on data $\psi\mapsto\sum_u\omega(1,u)\psi$, $u$ over the left cosets
in $\GL_{n_{j+1}}(\cO_\fl)\operatorname{diag}(p1_i,1)\GL_{n_{j+1}}(\cO_\fl)$ (embedded at $\fl$). By the equivariance $(L_\psi G)(hu)=(L_{\omega(1,u)\psi}G)(h)$
of the lift, $T^{(j+1)}_{\fl,i}L_\psi G=L_{Q_{\fl,i}\psi}G$. If $\psi$ is fixed by $\omega(1,b)$ for $b$ in the maximal compact subgroup at $\fl$, then
$Q_{\fl,i}$ commutes at $\psi$ with $\omega(a,b)$ for all $a$ and all integral $b$ (the component $b_\fl$ permutes the cosets on the left and is
absorbed on the right; the other components commute with $u$).

We prove, by induction over the length of a list $\Lambda_0$ of distinct primes of $\Lambda$, that there is $t_{\Lambda_0}$ with: (i)
$t_{\Lambda_0}$ commutes with $\omega(a,b)$ at the $\phi_j(x)$ ($a$ arbitrary, $b$ integral); (ii) $L_{j,t_{\Lambda_0}\phi_j(x)}(C^x_jF)=C^x_{j+1}(Y_{\Lambda_0}F)$
for $F\in S_0$, $Y_{\Lambda_0}=\prod_{\fl\in\Lambda_0}Y_\fl$; (iii) for $g$ trivial off the places below $\Lambda$, with $g_\fl=1$ for $\fl\in\Lambda_0$ and
$g_\fl$ in a double coset of $\operatorname{diag}(p1_i,1)$, $i\le\fr$, for $\fl\in\Lambda\smallsetminus\Lambda_0$, the datum $\omega(1,g)t_{\Lambda_0}\phi_j(x)$
raises valuations by $-\bigl(\sum_{\fl\in\Lambda_0}(\nu_p-A_\fl)+\sum_{\fl\in\Lambda}A_\fl+\IVaivLL_j(\Lambda)\bigr)$.
For $\Lambda_0=\emptyset$ take $t=1$: (i), (ii) are trivial, and (iii) is \cref{IV:lem:A4neighbour} ($\phi_j(x)$ is standard for $\delta=1$ by
\cref{IV:lem:A4unram}). For the step from $\Lambda_0$ to $\Lambda_0\cup\{\fl\}$, let $c_i$ be the numbers of \cref{IV:lem:A4transfer} for $\fl$ and $j$, and put
\[
t_{\Lambda_0\cup\{\fl\}}=\Bigl(p^{A_\fl-\nu_p}\sum_{i\le\fr}c_i\,Q_{\fl,i}\Bigr)\circ t_{\Lambda_0}.
\]
The datum $\psi=t_{\Lambda_0}\phi_j(x)$ is spherical at $\fl$, by (i) and \cref{IV:lem:A4unram}; so (i) holds for the new operator. For (ii):
$L_{j,Q_{\fl,i}\psi}(C^x_jF)=T^{(j+1)}_{\fl,i}C^x_{j+1}(Y_{\Lambda_0}F)$, and \cref{IV:lem:A4transfer} applied to $Y_{\Lambda_0}F\in S_0$ gives
$p^{A_\fl-\nu_p}\sum_ic_iT_{\fl,i}C^x_{j+1}(Y_{\Lambda_0}F)=p^{A_\fl}C^x_{j+1}(T_{\fl,\fr}Y_{\Lambda_0}F)=C^x_{j+1}(Y_\fl Y_{\Lambda_0}F)$. For (iii): $\omega(1,g)Q_{\fl,i}\psi=
\sum_u\omega(1,gu)\psi$, and $gu$ satisfies the hypothesis of (iii) for $\Lambda_0$ ($g_\fl=1$, so $(gu)_\fl=u$ lies in the double coset of index
$i\le\fr$); so each term raises valuations by $-(\sum_{\Lambda_0}(\nu_p-A)+\sum_\Lambda A+\IVaivLL_j)$, and the factor $p^{A_\fl-\nu_p}c_i$ has
valuation $\ge A_\fl-\nu_p$ (\cref{IV:def:A4raise}). Taking $\Lambda_0=\Lambda$ and $g=1$ gives (a), since
$\sum_{\Lambda}(\nu_p-A_\fl)+\sum_\Lambda A_\fl=\#\Lambda\,\nu_p$.

(b) By (a) and induction on $e$, the chain with data $t_j\phi_j(x)$ is $L_{e-1,t\phi}\circ\dots\circ L_{0,t\phi}F=C^x_e(Y^eF)$ for $F\in S_0$ (each step
uses (a) with $Y^{e-1}F$ in place of $F$). Apply \cref{IV:lem:A41} with these $t_j$ (they commute with $K_j\times K_{j+1}$ by (a)(i), the levels being
integral) and $\beta_j=-(\#\Lambda\nu_p+\IVaivLL_j(\Lambda))$.

(c) Let $\Lambda$ be a full mark and $j<m$. By \eqref{IV:eq:A4DB} with $S=\IVaivPI$, $\coll_p(\IVaivPI)=0$ (\cref{IV:lem:A4fullmark}) and
$v(\pi_p)=1$ ($p\ne d$):
\[
\IVaivDB_j(\IVaivPI)\ge\frac{\gain_p}m+\#(\Phi_a\cap\IVaivPI)\frac a{x_1}-\frac{fa\log^2b}{mp}\ge\frac{\gain_p}m+\#(\Phi_a\cap\IVaivPI)\frac a{x_1}-\frac{\loss_p}m .
\]
By \cref{IV:lem:A4size} below, $\#\Lambda\,\nu_p+\fr\sum_{\IVaivPI}\IVaivlow_j\le\loss_p/m+\#(\Phi_a\cap\IVaivPI)\,a/x_1$. Subtracting,
$\#\Lambda\nu_p+\IVaivLL_j(\Lambda)\le(2\loss_p-\gain_p)/m$; sum over $j<m$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace sizes at an exceptional prime]\label{IV:lem:A4size}
Let $p<x_1$ be exceptional, $\Lambda$ marked and $j<m$. Then
$\#\Lambda\,\nu_p+\fr\sum_{\sigma\in\IVaivPI}\IVaivlow_j(\sigma)\le\loss_p/m+\#(\Phi_a\cap\IVaivPI)\,a/x_1$.
\end{lemma}
\begin{proof}
A column of the weight on $X_{j+1}$ of height $\ne1$ and $<n_{j+1}$ has height $k$ (there are $\kappa_1(\sigma)-\lfloor n_1/2\rfloor\le\kappa(\sigma)+2\Delta$ of
them) or height $k+i(t+1)$, $1\le i\le j$ (at most $\Delta$ each); so $\IVaivlow_j(\sigma)\le\kappa(\sigma)+(m+2)\Delta\le\kappa(\sigma)+x^{60}$ (sizes of
$r,m$ in Part~II, Definition~\xlab{def:data}, $\Delta=2r^8$). For $\sigma\in\IVaivPI$, $\kappa(\sigma)=a/x_1$ (\cref{IV:lem:A4exc}(c)). We claim
$\fr\,\IVaivlow_j(\sigma)\le a/(pm)+\mathbf 1_{\Phi_a}(\sigma)\,a/x_1$. If $p\le m$: $\fr\le\log_2m+1$ and $\fr(a/x_1+x^{60})\le a/m^2\le a/(pm)$, as
$x_1\ge x^{10^6}$ (S3) is much larger than $m^2\fr\le 8x\log x$ and $a=xb$ with $b\ge x_1^{10^6}$ (S4). If $p>m$: then $\fr=1$, so $o_0=1$, i.e.\
$-p\equiv1\bmod q_0$; the places $\sigma\in\IVaivPI$ are $(-p)^i\cdot\tau$ with $\tau\in\Phi_a$ (\cref{IV:lem:A4exc}(b)), hence in $\Phi_a$; and
$x^{60}\le a/(pm)$ since $pm<x_1^2$. Summing over $\sigma\in\IVaivPI$ ($\#\IVaivPI\le f$):
$\fr\sum_{\IVaivPI}\IVaivlow_j\le fa/(pm)+\#(\Phi_a\cap\IVaivPI)a/x_1$. Finally $\#\Lambda\,\nu_p\le f\cdot\fr f(n_m+\fr)$, and
$f^2\fr(n_m+\fr)+fa/(pm)\le fa\log^2b/(pm)\le\loss_p/m$, because $f^2\fr(n_m+\fr)\,pm\le f a$ ($f$, $n_m$, $\fr$, $m$ are bounded by
powers of $x$, $p<x_1$, and $a=xb$ with $b\ge x_1^{10^6}$).
\end{proof}

\subsection{The level prime $N$}\label{IV:subsec:A4N}

Let $p=N$ and $\iota\mid N$. Here the glued data have simple poles above $N$, and the expansion \cref{IV:lem:A40}(a) is useless (its data
have denominators $N$). Instead the glued double lifts are rewritten as \emph{direct} lifts after a power of an operator $\IVaivUp$ on the
source; this is why the composite lift is defined through the glued tensor (\cref{IV:rem:datum}).

\emph{Set-up.} Let $\Sigma_N$ be the set of conjugates $\bar\fl_\tau$ of the primes $\fl_\tau$ above $N$ induced by the places $\tau$ through $\iota$.
Since $N$ splits completely in $E$ ($N\equiv1\bmod q_2^2$), $\Sigma_N$ contains exactly one place of each conjugate pair above $N$, each with
residue field $\mathbb F_N$, and $\U(X_j)$ at the places below $\Sigma_N$ is $\prod_{w\in\Sigma_N}\GL_{n_j}(E_w)$. At $w\in\Sigma_N$ let $L_j$ be the
lattice of integral vectors of $X_j$ whose last coordinate is divisible by $\pi_N$ (that is, by $N$ if $w\mid\pi_N$, no condition otherwise), and
$\delta_j\in\U(X_j)(\Af)$ the point which is $\operatorname{diag}(1,\dots,1,N)$ at the $w\in\Sigma_N$ with $w\mid\pi_N$ and $1$ elsewhere (it carries
the standard lattice to $L_j$). Read in a basis of $L_j$, the component of $K_j$ at $\Sigma_N$ is the \emph{mirabolic} group of integral
invertible matrices whose last column is $\equiv(0,\dots,0,1)$ modulo $N$. Let $\psi_N$ be the additive
character of $\prod_{w\in\Sigma_N}\mathbb F_N$ induced by the Weil data. On forms on $X_0$, with $\GL$ at $\Sigma_N$ acting by right translation
in a basis of $L_0$, put
\[
\IVaivUp=\rho\bigl(\operatorname{diag}(1,\dots,1,N^{-1})\bigr)\circ\sum_y\psi_N(y_{\mathrm{last}})\,\rho(g_y),
\]
the sum over the vectors $y$ modulo $N$ (at all $w\in\Sigma_N$) with unit last entry, $g_y$ an integral matrix with last column and last row
$\equiv y$ modulo $N$. It preserves $S_0$. The \emph{up-integral forms} are
\[
\mathcal A'=\bigl\{\varphi\in S_0:\ \IVaivUp^{m/2}\varphi\ \text{has}\ \IVaivgauge_{h\delta_0}\le1\text{ for all }h\bigr\},
\]
the forms whose image under $\IVaivUp^{m/2}$ is integral for the lattice $L_0$.
The \emph{direct datum} at $\Sigma_N$ is the indicator $\mathbf 1^{\mathrm{dir}}$ of the integral matrices (in bases of $L_j$, $L_{j+1}$) whose last
column is $\equiv(0,\dots,0,1)$ modulo $N$; $\mathrm D_j(\phi)$ denotes the datum $\phi$ with $\mathbf 1^{\mathrm{dir}}$ put on its components at
$\Sigma_N$ in the Schr\"odinger model, read in bases of $L_j,L_{j+1}$, i.e.\ $\mathrm D_j(\phi)=\omega(\delta_j,\delta_{j+1})\bigl((\mathbf 1^{\mathrm{dir}})^\natural\otimes\phi\bigr)$ (precise form in \cref{IV:gf:N}).

We use two local facts at $N$; they are proved after their statement (\cref{IV:gf:Nmodel} and the lemmas following it).
\begin{enumerate}[label=(N\arabic*)]
\item\label{IV:A4:N1} (\emph{all lifts become direct}) There is $c\in\C$ with $\vi(c)\ge-mfb$ such that for all data $v_j$ of the lifts and every
ramified source form $\varphi\in S$: the chain of the $m/2$ double lifts with data $\Glue\bigl(\mathrm{pr}\,v_{2i}\otimes\mathrm{pr}\,v_{2i+1}\bigr)$, $\mathrm{pr}$
the projection on the vacuum above $N$, sends $\varphi$ to $c$ times the chain of the $m$ lifts with data $\mathrm D_j(v_j)$ applied to
$\IVaivUp^{m/2}\varphi$.
\item\label{IV:A4:N2} (\emph{direct lifts lose little}) $\mathrm D_j$ commutes with the Weil action of $K_j\times K_{j+1}$, and for $j<m$ and every
$x\in\Adm(q)$ the datum $\mathrm D_j(\phi_j(x))$ raises valuations by $-fb$ from $\delta_j$ to $\delta_{j+1}$ (\cref{IV:def:A4raise}).
\end{enumerate}

\subsubsection*{Proofs of \ref{IV:A4:N1} and \ref{IV:A4:N2}}\label{IV:gf:N}

\emph{What is proved.} Both statements are local at the places above $N$. (N1) says that a chain of glued double lifts, on ramified
forms, is a scalar of bounded denominator times a chain of $m$ ``direct'' lifts applied to $\IVaivUp^{m/2}\varphi$; (N2) that one direct
lift loses at most $fb$ powers of $N$ between the base points $\delta_j$ and $\delta_{j+1}$.

\emph{Idea of the proof.} In the Schr\"odinger model at the places of $\Sigma_N$, a datum is a function of matrices, and the glued datum
of a double lift becomes $\sum_z\mathbf 1[Te\equiv z]\otimes\psi_N(e^{\mathsf T}Rz)$ (\cref{IV:gf:Nglue}). Two ``lift laws'' --- integral
invertible matrices move freely between the datum and the two groups, and $\operatorname{diag}(1,\dots,1,N^{-1})$ turns the last-row datum
into the direct (last-column) datum at the cost of a factor $\gamma_j$ (\cref{IV:gf:Nlaws}) --- then give, on ramified vectors, a purely
algebraic computation: a glued double lift is the number of primitive vectors times a ``mirror'' lift after a direct lift, and a mirror lift is
$\IVaivUp$ after a direct lift and also a direct lift after $\IVaivUp$ (\cref{IV:gf:Nmirror}). The scalar collects one value of a lift
character at $\operatorname{diag}(1,\dots,1,N)$ per place of $\Sigma_N$ and double lift; these values have $N$-adic size at most $N^{2b}$ because the
lift weights are at most $2b$ (\cref{IV:gf:Nchar}). For (N2), the direct datum on a translate of the vacuum is, after multiplication by
$N^{fn_jn_{j+1}}$, a standard datum at $N$ (finite Fourier expansion), so it loses nothing by \cref{IV:prop:A14}(c).

\emph{Precision of the objects of \cref{IV:subsec:A4N}.} The following readings are those of the formalisation and are used below. (i) The point
$\delta_j$ is the point of $\U(X_j)(\Af)$ supported above $N$ whose components at the places of $\Sigma_N$ are $\operatorname{diag}(1,\dots,1,N)$ at
$w\mid\pi_N$ and $1$ at the other $w\in\Sigma_N$ (its components at the conjugate places are then determined). (ii) $\psi_N(c)=\psi_0(-\tilde c/N)$, where
$\psi_0$ is the additive character of $\Af\otimes E$ through which the scaled Heisenberg operators act (\cref{IV:gf:Nmodel}(M3)) and $\tilde c\in\Z^{\Sigma_N}$
lifts $c\in\prod_{w\in\Sigma_N}\mathbb F_N$ (read as the finite adele supported on $\Sigma_N$). This sign is used consistently in the gluing, in $\chi_z$, in
$\mathbf 1^{\mathrm{mir}}$ and in $\mathrm{Up}$ (it fixes which of $\mathrm{Up}$ and its conjugate-character variant is meant). (iii) In $\IVaivUp$, $g_y$ is any matrix in
$\GL_{n_0}$ of the integers at $\Sigma_N$ whose last column and last row are $\equiv y$ modulo $N$ (such matrices exist, see \cref{IV:gf:Nmirror});
(N1) holds for every such choice. (iv) ``The datum $\phi$ with $\mathbf 1^{\mathrm{dir}}$ put on its components at $\Sigma_N$, in bases of $L_j,L_{j+1}$''
means $\mathrm D_j(\phi):=\omega(\delta_j,\delta_{j+1})\bigl((\mathbf 1^{\mathrm{dir}})^\natural\otimes\phi\bigr)$, where $(\mathbf 1^{\mathrm{dir}})^\natural$ is the indicator in the
\emph{standard} coordinates (notation below) and $\Psi\otimes\phi$ is defined in \cref{IV:gf:Nmodel}; it differs from the function $T\mapsto\mathbf 1^{\mathrm{dir}}(\delta_{j+1}^{-1}T\delta_j)$
put on $\phi$ by a character value (\cref{IV:gf:Nmodel}(M2)), which is why we fix it. With these readings (N1) and (N2) are true as stated.

\paragraph{Notation at $N$.}
Write $\Sigma=\Sigma_N$. Let $\mathfrak p$ be the prime of $K$ above $N$ with $|\iota(x)|_\iota<1$ for $x\in\mathfrak p$; since $N$ splits completely in $E$
(Part~II, Lemma~\xlab{lem:data-basic}(j)), it splits in $K$ and $\bar{\mathfrak p}\ne\mathfrak p$. The places of $\Phi$ restrict to the given embedding of $K$, so every induced prime $\fl_\tau$ lies
above $\mathfrak p$; as $N$ splits completely in $E$ (Part~II, Lemma~\xlab{lem:data-basic}(j)), $\Gal(E/K)$ permutes the $f$ primes above $\mathfrak p$
simply transitively and $\fl_{\tau\circ g}=g^{-1}\fl_\tau$, so $\tau\mapsto\fl_\tau$ is a bijection from $\Phi$ onto the primes above $\mathfrak p$, and
$\Sigma=\{\bar\fl_\tau\}$ is the set of primes above $\bar{\mathfrak p}$; $\#\Sigma=f$. For $w\in\Sigma$ let $\tau_w$ be the place with $\fl_{\tau_w}=\bar w$.
For $w\in\Sigma$, $E_w=\Q_N$, $\cO_w=\Z_N$ and $N$ is a uniformiser. Put $E_\Sigma=\prod_{w\in\Sigma}E_w$, $\cO_\Sigma=\prod_w\cO_w$ and
$\mathbb F_\Sigma=\cO_\Sigma/N\cO_\Sigma=\prod_{w\in\Sigma}\mathbb F_N$. Since $\pi_N\bar\pi_N=N$ and $N$ is unramified, exactly one of $w,\bar w$ divides $\pi_N$;
let $\Sigma_\pi=\{w\in\Sigma:w\mid\pi_N\}$ and $\Sigma_\pi^c=\Sigma\smallsetminus\Sigma_\pi$.

\emph{Matrices.} For a function $f$ on $M_{n'\times n}(\mathbb F_\Sigma)$ let $f^\natural$ be the function on $M_{n'\times n}(E_\Sigma)$ equal to $f(T\bmod N)$ on
integral $T$ and $0$ otherwise. $e$ is the last standard basis vector (of any length), $T_{\bullet l}$ the last column and $T_{l\bullet}$ the last row
of $T$. We use the functions (``data at $\Sigma$'')
\[
\mathbf 1_z(T)=[Te=z],\quad \mathbf r_y(T)=[e^{\mathsf T}T=y^{\mathsf T}],\quad \chi_z(T)=\psi_N(e^{\mathsf T}Tz),\]\[
\mathbf 1^{\mathrm{dir}}=\mathbf 1_e,\quad\mathbf 1^{\mathrm{row}}=\mathbf r_e,\quad\mathbf 1^{\mathrm{mir}}=\chi_e
\]
on $M_{n'\times n}(\mathbb F_\Sigma)$ ($z\in\mathbb F_\Sigma^{n'}$, $y\in\mathbb F_\Sigma^{n}$); so $\mathbf 1^{\mathrm{mir}}(T)=\psi_N(T_{ll})$. A vector $z\in\mathbb F_\Sigma^{n}$ is
\emph{primitive} if for every $w\in\Sigma$ some coordinate of $z$ is non-zero at $w$; $P_n$ denotes the number of primitive vectors.

\emph{Points.} $e_j\colon\GL_{n_j}(E_\Sigma)\to\U(X_j)(\Af)$ sends $a$ to the point supported above $N$ with components $a_w$ at $w\in\Sigma$ (at a place
$v=w\bar w$ of $E^+$, $\U(X_j)(E^+_v)\cong\GL_{n_j}(E_w)$); it is a homomorphism, and $e_j(\GL_{n_j}(\cO_\Sigma))$ consists of points integral at every
place. Let $\Delta=\operatorname{diag}(1,\dots,1,N)$ at $w\in\Sigma_\pi$ and $1$ at $w\in\Sigma_\pi^c$; $\Delta'=\operatorname{diag}(1,\dots,1,N)$ at
$w\in\Sigma_\pi^c$ and $1$ at $\Sigma_\pi$; $d=\operatorname{diag}(1,\dots,1,N^{-1})$ at all $w\in\Sigma$ (all of any size). Then $\delta_j=e_j(\Delta)$ and
$d^{-1}=\Delta\Delta'$. $R(g)F(h)=F(hg)$ is right translation of forms, so $R(g)R(g')=R(gg')$. For forms on $X_j$ (of the weight of
\cref{IV:def:chain}(ii) and any open level) put
\[
\rho_j(a)=R\bigl(\delta_je_j(a)\delta_j^{-1}\bigr)\qquad(a\in\GL_{n_j}(E_\Sigma));
\]
this is the action ``in a basis of $L_j$'' of \cref{IV:subsec:A4N}; $\rho_j(a)=R(e_j(a))$ for diagonal $a$, and $\rho_0$ is the $\rho$ in the definition of
$\IVaivUp$. For $j\le m$ put
\[
\mathrm{Up}_j=\rho_j(d)\sum_{y}\psi_N(y_l)\,\rho_j(g_y),\qquad\text{$y\in\mathbb F_\Sigma^{n_j}$ with unit last entry $y_l$,}
\]
with $g_y\in\GL_{n_j}(\cO_\Sigma)$ having last column and last row $\equiv y$; $\mathrm{Up}_0=\IVaivUp$.

\begin{lemma}[\AnalysisTag{REP}\enspace base items: the Weil representation at the places above $N$]\label{IV:gf:Nmodel}
Let $X=I_n$, $X'=I_{n'}$ be standard definite spaces, $\omega$ the Weil representation of a lift $X\to X'$ of the chain with character $\nu$
(\cref{IV:def:chain}(v); $\nu=\nu_{j+1}$ of Part~III, Definition~\xlab{p3:def:chars}, for the $(j+1)$-st lift), and $\mathsf H$ the scaled Heisenberg operators.
\begin{enumerate}[label=(M\arabic*)]
\item (\emph{Schr\"odinger model at $\Sigma$.}) The finite data of $\Hom(X,X')$ are a tensor product $\cS_N\otimes\cS^N$ of data at the places above $N$
 and away from them, on which the Heisenberg operators of vectors supported above $N$ and the Weil operators of points supported above $N$ act
 through the first factor, and the Weil operators of points supported away from $N$ through the second. $\cS_N$ is the Schr\"odinger model $\cS(M_{n'\times n}(E_\Sigma))$ at the places of $\Sigma$ (Part~III, Definition~\xlab{p3:def:weilrep},
 models (i)), its vacuum is $\mathbf 1_{M_{n'\times n}(\cO_\Sigma)}$, and the projection $\mathrm{pr}$ of \cref{IV:lem:A40}(b) (the mean of the Heisenberg
 translates by integral vectors supported above $N$) is the projection onto $\C\mathbf 1_{M(\cO_\Sigma)}\otimes\cS^N$. We write $\mathrm{pr}\,v=\mathbf 1_{M(\cO_\Sigma)}\otimes v^N$
 and, for $\Psi\in\cS(M_{n'\times n}(E_\Sigma))$, $\Psi\otimes v:=\Psi\otimes v^N$; this is bilinear, depends on $v$ only through $\mathrm{pr}\,v$, and
 $\mathbf 1_{M(\cO_\Sigma)}\otimes v=\mathrm{pr}\,v$.
\item (\emph{Weil operators.}) Let $\chi(x)=\nu(x/\bar x)$ for $x\in E_\Sigma^\times$ (read as an idele supported on $\Sigma$), and
 $\mu_r(a)=\chi(\det a)\,|\det a|_\Sigma^{-r/2}$ for $a\in\GL(E_\Sigma)$, where $|\cdot|_\Sigma=\prod_{w\in\Sigma}|\cdot|_w$, $|N|_w=N^{-1}$.
 (a) For $g\in\GL_n(E_\Sigma)$, $h\in\GL_{n'}(E_\Sigma)$:
 \[
 \omega\bigl(e(g),e(h)\bigr)(\Psi\otimes v)=\frac{\mu_n(h)}{\mu_{n'}(g)}\;\Psi(h^{-1}\,\cdot\,g)\otimes v .
 \]
 (b) If $g\in\U(X)(\Af)$, $h\in\U(X')(\Af)$ are integral and invertible at all places above $N$, with components $g_\Sigma,h_\Sigma$ at $\Sigma$, then
 $\omega(g,h)(\Psi\otimes v)=\Psi(h_\Sigma^{-1}\cdot g_\Sigma)\otimes\omega(g,h)v$; and $\Psi\otimes\omega(g,h)v$ depends only on the components of $(g,h)$ away
 from $N$ (among such pairs).
\item (\emph{Heisenberg operators.}) Let $z\in M_{n'\times n}(\Af\otimes E)$ be supported on a set of places above $N$ that contains no conjugate pair.
 For $w\in\Sigma$ let $z_w$ be its component at $w$ and $z^c_w\in M_{n'\times n}(E_w)$ the image of its component at $\bar w$ under complex conjugation
 $E_{\bar w}\to E_w$. Then
 \[
 \mathsf H(z)(\Psi\otimes v)=\Psi_z\otimes v,\qquad \Psi_z(T)=\psi_0\Bigl(\sum_{w\in\Sigma}\langle z^c_w,T_w\rangle\Bigr)\Psi\bigl(T+(z_w)_{w\in\Sigma}\bigr),
 \]
 $\langle X,Y\rangle=\sum_{a,b}X_{ab}Y_{ab}$, where $\psi_0(u)=\psi_f(\jmath\alpha\bar\alpha u)$ ($\psi_f,\jmath,\alpha$ the Weil data of Part~III) is a character of
 $\Af\otimes E$ that is trivial on $\widehat{\cO}$ and non-trivial on $N^{-1}\cO_w$ for each $w\mid N$ ($\widehat\cO$ is self-dual for $\psi_0(uu')$).
\end{enumerate}
\end{lemma}
\noindent\emph{Status.} (M1) is the restricted tensor product structure together with Part~III's model at split places. (M2)(b) follows from (M1), (M2)(a) and \cref{IV:gf:Nchar}(a), whose proof uses only that $\nu$ is unramified above $N$:
write $(g,h)=(g_N,h_N)(g^N,h^N)$ with the components above $N$ and away from $N$. By (M1), $\omega(g,h)(\Psi\otimes v^N)=\omega(g_N,h_N)\Psi\otimes\omega(g^N,h^N)v^N$, and by
(M2)(a) with $g_\Sigma,h_\Sigma$ integral and invertible, $\omega(g_N,h_N)\Psi=\frac{\mu_n(h_\Sigma)}{\mu_{n'}(g_\Sigma)}\Psi(h_\Sigma^{-1}\cdot g_\Sigma)=\Psi(h_\Sigma^{-1}\cdot g_\Sigma)$.
Moreover $\mathrm{pr}$ commutes with $\omega(g,h)$, since $\omega(g,h)\mathsf H(x)\omega(g,h)^{-1}=\mathsf H(hxg^{-1})$ (Part~III, Lemma~\xlab{p3:lem:heisenberg}(H3)) and $x\mapsto hxg^{-1}$ permutes
the integral vectors supported above $N$; so, taking $\Psi=\mathbf 1_{M(\cO_\Sigma)}$, $\mathrm{pr}\,\omega(g,h)v=\mathbf 1_{M(\cO_\Sigma)}\otimes\omega(g^N,h^N)v^N$, i.e.\
$(\omega(g,h)v)^N=\omega(g^N,h^N)v^N$. Both assertions of (M2)(b) follow. (M2)(a) is Part~III, Lemma~\xlab{p3:gf:lem:splitplace}, applied at each $w\in\Sigma$ (\emph{dependence:} the bound $\vi(c)\ge-mfb$ of (N1) uses the signs of the exponents $-n/2$ on $|\det h|$ (target group, rank $n'$) and $+n'/2$ on $|\det g|$ (source group, rank $n$) exactly as there; with the opposite signs $\gamma_j$ of \cref{IV:gf:Nchar}(c) would be $N^{-f(t+1)/2}$ and the bound fails) (the scalar there is
$\chi_a(\det h)|\det h|^{-n/2}\chi_b(\det g)^{-1}|\det g|^{n'/2}$, and $\chi_a=\chi_b=\chi$ because the ranks $n_j$ are even); it is proved in Part~III (\xlab{p3:gf:lem:schrA}(c1), proof of \xlab{p3:gf:lem:splitplace}), for each $w\in\Sigma$ and hence, by (M1), for all of $\Sigma$ at once. (M3) is the standard action of the Heisenberg
group in a Schr\"odinger model for the polarisation $\bigoplus_{w\in\Sigma}W_w\oplus W_{\bar w}$, with the normalisation of the scaled operators of Part~III,
Definition~\xlab{p3:def:heisenberg}(b) (the phase of $\mathsf H(z)$ is $1$ for such $z$, since $\langle z,z\rangle_W=0$).
\noindent\emph{Proof of (M1) and (M3).} Apply Part~III, Lemma~\xlab{p3:gf:lem:schrA}, to the space $\Hom(X,X')$ of rank $nn'$ in frame coordinates (coordinates the
matrix entries, $\langle X,Y\rangle=\sum_{a,b}X_{ab}Y_{ab}$) and $A=\Sigma$; this is allowed because $\Sigma$ contains exactly one place of each conjugate pair above $N$, so
$\Sigma\cap\bar\Sigma=\emptyset$ and $\Sigma\cup\bar\Sigma$ is the set of places above $N$. (M1): by (c) there, the finite data are the algebraic tensor product
$\cS(M_{n'\times n}(E_\Sigma))\otimes\cS^N$, with vacuum $\mathbf 1_{M(\cO_\Sigma)}\otimes\phi^{0,N}$; by Part~III, Corollary~\xlab{p3:gf:cor:factor}, the Heisenberg
operators of vectors supported above $N$ (which are $s(z)\varrho(z)$, $s$ a product over the places) and the Weil operators of points supported above $N$ act
on the first factor, those of points supported away from $N$ on the second ((c1) there; the characters $a,b$ of the pair are scalars); and by (c3) there the
mean $\mathrm{pr}$ of the $\mathsf H(l)$ over the integral $l$ supported above $N$ is $\Psi\otimes v\mapsto\langle\mathbf 1_{M(\cO_\Sigma)},\Psi\rangle\,\mathbf 1_{M(\cO_\Sigma)}\otimes v$,
the projection onto $\C\mathbf 1_{M(\cO_\Sigma)}\otimes\cS^N$. Since $\Psi\mapsto\Psi\otimes v^N$ is injective, $v^N$ is determined by $\mathrm{pr}\,v=\mathbf 1_{M(\cO_\Sigma)}\otimes v^N$,
and the remaining assertions of (M1) are the definition of $\Psi\otimes v$. (M3) is (c2) there, word for word ($z^c_w$ the conjugate of the component at $\bar w$,
$\psi_0=\psi_f(\jmath\alpha\bar\alpha\,\cdot)$). Nothing in this uses the places above $N$ beyond $\Sigma\cap\bar\Sigma=\emptyset$, so (M1), (M3) hold verbatim for every finite
set $A$ of places of $E$ with $A\cap\bar A=\emptyset$ (this is Part~VI's \xlab{p6:gf:lem:Amodel}); and nothing uses the global splitting (Part~III,
\xlab{p3:gf:lem:globalsplit}): the model concerns only the local factor above $N$ (Part~III, Remark~\xlab{p3:gf:rem:schrconv}). The model and its formulas are
those of the formalisation; the source for its shape \cite[Ch.~3, III.1, p.~62]{MoeglinVignerasWaldspurger1987} (the natural action on $\cS(M(m,m';D))$ is the
metaplectic one up to a character) is not used: the character is computed in Part~III.

\begin{lemma}[\NumberTag{ALG}\enspace values of the lift characters at $N$]\label{IV:gf:Nchar}
Let $j<m$, $\chi_j$ and $\mu_{j,r}$ the $\chi$ and $\mu_r$ of \cref{IV:gf:Nmodel}(M2) for the $(j+1)$-st lift.
\begin{enumerate}[label=(\alph*)]
\item $\mu_{j,r}(a)=1$ for $a\in\GL(\cO_\Sigma)$.
\item For $w\in\Sigma$ let $\nu_w\in E_\Sigma^\times$ be $N$ at $w$ and $1$ at the other places of $\Sigma$. Then $\vi(\chi_j(\nu_w))=-\kappa_{j+1}(\tau_w)\ge-2b$. Hence for $T\subset\Sigma$ and $\Delta_T=\operatorname{diag}(1,\dots,1,N)$ at $T$, $1$ elsewhere,
 $\vi(\mu_{j,r}(\Delta_T))\ge-2b\,\#T$ for every $r\ge0$.
\item $\gamma_j:=\mu_{j,n_j}(d)/\mu_{j,n_{j+1}}(d)=N^{f(t+1)/2}$ ($d$ of size $n_{j+1}$ in the numerator, $n_j$ in the denominator); $\vi(\gamma_j)\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\nu=\nu_{j+1}$; by Part~III, Lemma~\xlab{p3:lem:mu0} and Definition~\xlab{p3:def:twist}, $\nu$ has weight $\mathrm w=-\kappa_{j+1}$ and a tame part that is
trivial at every place above $N$ (it is supported on the chosen places, which divide $\pi_M$, and on $Q_\vartheta$, whose norms are prime to $N$).
(a) $u=\det a/\overline{\det a}$ is a finite idele with integral finite part and trivial archimedean part, whose components away from $N$ are $1$; by
Part~III, Definition~\xlab{p3:def:u1char}, $\nu(u)$ is the product of the tame components at the places above $N$, which are trivial. Also $|\det a|_\Sigma=1$.

(b) Let $u_w=\nu_w/\bar\nu_w\in\U(1)(\Af)$: $N$ at $w$, $N^{-1}$ at $\bar w$, $1$ elsewhere; $\chi_j(\nu_w)=\nu(u_w)$. Choose $h\ge1$ and $\pi\in\cO_E$ with
$w^h=\pi\cO_E$ (finiteness of the class group), and put $\gamma=\pi/\bar\pi\in\U(1)(E^+)$. The finite idele $\varepsilon=u_w^h\gamma_f^{-1}$ is a unit at every finite place
($N$ is a uniformiser at $w$ and $\bar w$, $v_w(\pi)=v_{\bar w}(\bar\pi)=h$, $v_{\bar w}(\pi)=v_w(\bar\pi)=0$). Since $\nu$ is trivial on $\U(1)(E^+)$,
$1=\nu(\gamma)=\nu(\gamma_\infty)\nu(\gamma_f)$, and by Part~III, Definition~\xlab{p3:def:u1char}, $\nu(\gamma_\infty)=\prod_\tau\tau(\gamma)^{\mathrm w(\tau)}$ and
$\nu(\varepsilon)$ is a root of unity. So $\nu(u_w)^h=\nu(\varepsilon)\prod_\tau\tau(\gamma)^{-\mathrm w(\tau)}$. For $x\in E^\times$, $|\iota\tau(x)|_\iota=N^{-v_{\fl_\tau}(x)}$
($\fl_\tau$ is the centre of $\{|\iota\tau(\cdot)|\le1\}$ and has degree one). Now $v_{\fl_\tau}(\pi)=0$ for all $\tau$ ($\fl_\tau\notin\Sigma$), and
$v_{\fl_\tau}(\bar\pi)=v_{\bar\fl_\tau}(\pi)$ is $h$ for $\tau=\tau_w$ and $0$ otherwise. Hence $|\iota\nu(u_w)|_\iota^h=N^{-h\,\mathrm w(\tau_w)}$, i.e.\
$\vi(\chi_j(\nu_w))=\mathrm w(\tau_w)=-\kappa_{j+1}(\tau_w)$. Finally $\kappa_{j+1}(\tau)=\kappa(\tau)+(j+\frac32)\Delta\le b+(m+1)\Delta\le b+r^{16}\le2b$ by
Part~II, Lemma~\xlab{lem:data-basic} ($\kappa(\tau)\le b$, $\kappa(\tau)\ge4r^{16}$) and \cref{IV:lem:A5scales}\ref{IV:Z4}. For $\Delta_T$:
$\mu_{j,r}(\Delta_T)=\prod_{w\in T}\chi_j(\nu_w)\cdot N^{r\#T/2}$ since $|\det\Delta_T|_\Sigma=N^{-\#T}$, and $\vi(N^{r\#T/2})\ge0$.
(c) $\det d=\prod_{w\in\Sigma}\nu_w^{-1}$ in both sizes and $|\det d|_\Sigma=N^{f}$, so the values of $\chi_j$ cancel and
$\gamma_j=N^{-fn_j/2}/N^{-fn_{j+1}/2}=N^{f(n_{j+1}-n_j)/2}=N^{f(t+1)/2}$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace equivariance of the lift]\label{IV:gf:Nequiv}
For every finite datum $\phi$ of the $(j+1)$-st lift and $g_1\in\U(X_j)(\Af)$, $h_1\in\U(X_{j+1})(\Af)$:
$L_{j,\omega(g_1,h_1)\phi}=R(h_1)\circ L_{j,\phi}\circ R(g_1)^{-1}$ on algebraic forms of any open level.
\end{lemma}
\begin{proof}
By \eqref{IV:eq:kernelvalue}, $K_{\omega(g_1,h_1)\phi}(g,h)=K_\phi(gg_1,hh_1)$. In \eqref{IV:eq:liftdef} substitute $g\mapsto gg_1^{-1}$; the quotient measure on
$\U(X_j)(E^+)\backslash\U(X_j)(\Af)$ is invariant under right translation (the group is unimodular), so
$(L_{j,\omega(g_1,h_1)\phi}F)(h)=[K_0(X_j):K_j]\int K_\phi(g,hh_1)F(gg_1^{-1})\,dg=(L_{j,\phi}R(g_1)^{-1}F)(hh_1)$.
\end{proof}

\paragraph{Lifts with data at $\Sigma$.} Fix $j<m$ and a finite datum $v_j$ of the $(j+1)$-st lift. For a function $f$ on $M_{n_{j+1}\times n_j}(\mathbb F_\Sigma)$ put
\[
\cL_j(f)=L_{j,\;\omega(\delta_j,\delta_{j+1})(f^\natural\otimes v_j)}=R(\delta_{j+1})\circ L_{j,f^\natural\otimes v_j}\circ R(\delta_j)^{-1}
\]
(\cref{IV:gf:Nequiv}); it is linear in $f$, and $\cL_j(\mathbf 1^{\mathrm{dir}})=L_{j,\mathrm D_j(v_j)}$. Call a form $F$ on $X_j$ \emph{ramified} if for every $w\in\Sigma$
there are a scalar $x_w\in\cO_\Sigma^\times$ with $x_w\equiv1\bmod N$ at the places of $\Sigma$ other than $w$ and a form $G$ with $F=G-\rho_j(x_w)G$.

\begin{lemma}[\NumberTag{AUT}\enspace lift laws]\label{IV:gf:Nlaws}
Let $j<m$.
\begin{enumerate}[label=(LL\arabic*)]
\item For $a\in\GL_{n_j}(\cO_\Sigma)$, $b\in\GL_{n_{j+1}}(\cO_\Sigma)$ with reductions $\bar a,\bar b$, and every $f$:
 $\rho_{j+1}(b)\circ\cL_j\bigl(f(\bar b\,\cdot\,\bar a)\bigr)\circ\rho_j(a)=\cL_j(f)$.
\item $\rho_{j+1}(d)\circ\cL_j(\mathbf 1^{\mathrm{row}})=\gamma_j\,\cL_j(\mathbf 1^{\mathrm{dir}})\circ\rho_j(d)$, with $\gamma_j$ of \cref{IV:gf:Nchar}(c).
\end{enumerate}
\end{lemma}
\begin{proof}
By \cref{IV:gf:Nequiv}, $R(H)\circ L_{j,\psi}\circ R(G)=L_{j,\omega(G^{-1},H)\psi}$.
(LL1) Put $f'=f(\bar b\cdot\bar a)$; then $f'^\natural(T)=f^\natural(bTa)$ ($a,b$ preserve integrality). With $G=\delta_je_j(a)\delta_j^{-1}$, $H=\delta_{j+1}e_{j+1}(b)\delta_{j+1}^{-1}$,
the left side is $L_{j,\psi}$ with $\psi=\omega(\delta_je_j(a)^{-1},\delta_{j+1}e_{j+1}(b))(f'^\natural\otimes v_j)=\omega(\delta_j,\delta_{j+1})\,\omega(e_j(a^{-1}),e_{j+1}(b))(f'^\natural\otimes v_j)$.
By \cref{IV:gf:Nmodel}(M2)(a) and \cref{IV:gf:Nchar}(a), $\omega(e_j(a^{-1}),e_{j+1}(b))(f'^\natural\otimes v_j)=f'^\natural(b^{-1}\cdot a^{-1})\otimes v_j=f^\natural\otimes v_j$.
(LL2) Conjugation by $d$ multiplies the last row of $T$ off the corner by $N$ and the last column off the corner by $N^{-1}$; hence $d^{-1}Td$ is integral
with last row $\equiv e^{\mathsf T}$ if and only if $T$ is integral, $T_{al}\equiv0$ for $a\ne l$ and $T_{ll}\equiv1$, i.e.\
$(\mathbf 1^{\mathrm{row}})^\natural(d^{-1}Td)=(\mathbf 1^{\mathrm{dir}})^\natural(T)$. By (M2)(a),
$\omega(e_j(d),e_{j+1}(d))\bigl((\mathbf 1^{\mathrm{row}})^\natural\otimes v_j\bigr)=\gamma_j(\mathbf 1^{\mathrm{dir}})^\natural\otimes v_j$. As $e(d)$ commutes with $\delta_j$,
\[
\rho_{j+1}(d)\cL_j(\mathbf 1^{\mathrm{row}})=L_{j,\omega(\delta_j,\delta_{j+1}e(d))((\mathbf 1^{\mathrm{row}})^\natural\otimes v_j)}
=\gamma_jL_{j,\omega(\delta_je(d)^{-1},\delta_{j+1})((\mathbf 1^{\mathrm{dir}})^\natural\otimes v_j)}=\gamma_j\cL_j(\mathbf 1^{\mathrm{dir}})\rho_j(d).\qedhere
\]
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace the glued double lift]\label{IV:gf:Nglue}
Let $i<m/2$, $v,v'$ finite data of the lifts $2i+1$ and $2i+2$, and let $\cL_{2i},\cL_{2i+1}$ be formed with $v_{2i}=v$, $v_{2i+1}=v'$. The double lift
$X_{2i}\to X_{2i+1}\to X_{2i+2}$ with datum $\Glue(\mathrm{pr}\,v\otimes\mathrm{pr}\,v')$ (\eqref{IV:eq:A4glue}) is
\[
\mathrm g_i\;\rho_{2i+2}(d)\circ\sum_{z\in\mathbb F_\Sigma^{n_{2i+1}}}\cL_{2i+1}(\chi_z)\circ\cL_{2i}(\mathbf 1_z),\qquad
\mathrm g_i=\mu_{2i+1,n_{2i+1}}(\Delta')\,\mu_{2i,n_{2i+1}}(\Delta),\qquad\vi(\mathrm g_i)\ge-2fb .
\]
\end{lemma}
\begin{proof}
\emph{The glued datum in the model.} Fix lifts $\tilde y\in\{0,\dots,N-1\}$ of the coordinates of $y$ at each place $w\mid\pi_N$ (the result will not
depend on them). By (M1), $\Glue(\mathrm{pr}\,v\otimes\mathrm{pr}\,v')=\sum_y\mathsf H(z^{\mathrm{col}}(y))(\mathbf 1_{M(\cO_\Sigma)}\otimes v)\otimes\mathsf H(z^{\mathrm{row}}(y))(\mathbf 1_{M(\cO_\Sigma)}\otimes v')$,
and $z^{\mathrm{col}}(y)$, $z^{\mathrm{row}}(y)$ are supported on the places dividing $\pi_N$, resp.\ their conjugates, which contain no conjugate pair. We apply (M3).
For $z^{\mathrm{col}}(y)$: at $w\in\Sigma_\pi$ the component is $-\tilde y_w/N$ in the last column and the conjugate component vanishes; at $w\in\Sigma_\pi^c$ the
component vanishes and $z^c_w$ has last column $-\tilde y_{\bar w}/N$. For $z^{\mathrm{row}}(y)$ it is the other way round, with last rows. Hence
$\mathsf H(z^{\mathrm{col}}(y))(\mathbf 1_{M(\cO_\Sigma)}\otimes v)=F_y\otimes v$ and $\mathsf H(z^{\mathrm{row}}(y))(\mathbf 1_{M(\cO_\Sigma)}\otimes v')=G_y\otimes v'$ with
\[
F_y(T)=\bigl[T\Delta\text{ integral},\ (T\Delta)_{w,\bullet l}\equiv\tilde y_w\ (w\in\Sigma_\pi)\bigr]\,\psi_0\Bigl(-\!\!\sum_{w\in\Sigma_\pi^c}\!\tilde y_{\bar w}^{\mathsf T}T_{w,\bullet l}/N\Bigr),
\]
\[
G_y(R)=\bigl[\Delta'R\text{ integral},\ (\Delta'R)_{w,l\bullet}\equiv\tilde y_{\bar w}^{\mathsf T}\ (w\in\Sigma_\pi^c)\bigr]\,\psi_0\Bigl(-\!\!\sum_{w\in\Sigma_\pi}\!R_{w,l\bullet}\tilde y_w/N\Bigr)
\]
(for $w\in\Sigma_\pi$, $T_w-(0\,|\,\tilde y_w/N)$ is integral iff $T_w$ is integral off the last column and $NT_{w,\bullet l}\equiv\tilde y_w$, i.e.\ iff $(T\Delta)_w$ is
integral with last column $\equiv\tilde y_w$; similarly for $R$). Let $T'=T\Delta$, $R'=\Delta'R$. For given $(T,R)$, $F_y(T)G_y(R)\ne0$ forces
$y_w\equiv T'_{w,\bullet l}$ ($w\in\Sigma_\pi$) and $y_{\bar w}\equiv R'^{\mathsf T}_{w,l\bullet}$ ($w\in\Sigma_\pi^c$); so at most one $y$ contributes, and it does iff $T',R'$
are integral. For it, $\tilde y_{\bar w}^{\mathsf T}T_{w,\bullet l}\equiv R'_{w,l\bullet}T'_{w,\bullet l}$ modulo $N\cO_w$ at $w\in\Sigma_\pi^c$ (there $T=T'$ is integral) and
$R_{w,l\bullet}\tilde y_w\equiv R'_{w,l\bullet}T'_{w,\bullet l}$ modulo $N\cO_w$ at $w\in\Sigma_\pi$ (there $R=R'$); as $\psi_0$ is trivial on $\widehat\cO$,
\[
\sum_yF_y(T)G_y(R)=[T',R'\text{ integral}]\;\psi_N\bigl((R'T')_{ll}\bmod N\bigr)=\sum_{z\in\mathbb F_\Sigma^{n_{2i+1}}}\mathbf 1_z^\natural(T')\,\chi_z^\natural(R') ,
\]
since $(R'T')_{ll}=e^{\mathsf T}R'\,T'e$. All functions occurring are supported on matrices with entries in $N^{-1}\cO_\Sigma$ and invariant under
$M(N\cO_\Sigma)$, i.e.\ functions on finite sets; for functions on finite sets $X,Y$ the map $\C^X\otimes\C^Y\to\C^{X\times Y}$ is injective, so
$\sum_yF_y\otimes G_y=\sum_z\mathbf 1_z^\natural(\cdot\,\Delta)\otimes\chi_z^\natural(\Delta'\,\cdot)$ as tensors, and applying the bilinear map
$(\Psi,\Psi')\mapsto(\Psi\otimes v)\otimes(\Psi'\otimes v')$,
\[
\Glue(\mathrm{pr}\,v\otimes\mathrm{pr}\,v')=\sum_z\bigl(\mathbf 1_z^\natural(\cdot\,\Delta)\otimes v\bigr)\otimes\bigl(\chi_z^\natural(\Delta'\,\cdot)\otimes v'\bigr).
\]
\emph{The double lift.} By (M2)(a) with $g=\Delta$, $h=1$: $\mathbf 1_z^\natural(\cdot\,\Delta)\otimes v=\mu_{2i,n_{2i+1}}(\Delta)\,\omega(\delta_{2i},1)(\mathbf 1_z^\natural\otimes v)$, so by
\cref{IV:gf:Nequiv} its lift is $\mu_{2i,n_{2i+1}}(\Delta)\,L_{2i,\mathbf 1_z^\natural\otimes v}R(\delta_{2i})^{-1}=\mu_{2i,n_{2i+1}}(\Delta)\,R(\delta_{2i+1})^{-1}\cL_{2i}(\mathbf 1_z)$. By (M2)(a) with
$g=1$, $h=\Delta'^{-1}$: $\chi_z^\natural(\Delta'\cdot)\otimes v'=\mu_{2i+1,n_{2i+1}}(\Delta')\,\omega(1,e(\Delta')^{-1})(\chi_z^\natural\otimes v')$, whose lift is
$\mu_{2i+1,n_{2i+1}}(\Delta')\,R(e(\Delta')^{-1})R(\delta_{2i+2})^{-1}\cL_{2i+1}(\chi_z)R(\delta_{2i+1})$. Composing, the $R(\delta_{2i+1})$ cancel, and
$R(e(\Delta')^{-1})R(e(\Delta)^{-1})=R(e(d))=\rho_{2i+2}(d)$. The bound on $\vi(\mathrm g_i)$ is \cref{IV:gf:Nchar}(b) with $\#\Sigma_\pi+\#\Sigma_\pi^c=f$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace ramified vectors]\label{IV:gf:Nram}
The ramified forms satisfy the following statements.
\begin{enumerate}[label=(\alph*)]
\item Every $\varphi\in S$ is ramified (for $\rho_0$).
\item If $F$ is ramified on $X_j$, so are $\cL_j(f)F$ (for every $f$) and $\mathrm{Up}_jF$.
\item If $F$ is ramified and $f(cT)=f(T)$ for all $T$ and all $c\in\mathbb F_\Sigma^\times$ with $c=1$ at the places of $\Sigma$ other than some $w$, then
 $\cL_j(f)F=0$. In particular $\cL_j(f)F=0$ if $f$ is the indicator of $\{T:\ r(T)=y\}$ for a map $r$ to vectors with $r(cT)=c\,r(T)$ and a $y$ all of
 whose coordinates vanish at some $w\in\Sigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $w\in\Sigma$; one of $w,\bar w$ is a place $u\mid\pi_N$, and let $z_u$ be the scalar idele of Part~III, Definition~\xlab{p3:def:S}. Its component $x_w$ at
$w$ is a unit scalar, and $x_w\equiv1$ at the other places of $\Sigma$ (where $z_u=1$); $R(z_u)=\rho_0(x_w)$ (scalars commute with $\delta_0$). Put $Z=R(z_u)$.
The point $z_u^{N-1}$ is integral, $\equiv1$ modulo $u$, and $1$ at all other places dividing $\pi_N$ or $\pi_M$; so it lies in $K_0$ (the elements of
$K(\pi_M)$ whose last row is $\equiv e^{\mathsf T}$ modulo $\pi_N$, \cref{IV:def:chain}(iii)) and $Z^{N-1}=1$ on $S_0$. If $\sum_{i=0}^{N-2}Z^i\varphi=0$, then
$G=-\frac1{N-1}\sum_{i=0}^{N-2}iZ^i\varphi$ satisfies $(1-Z)G=-\frac1{N-1}\bigl(\sum_{i=1}^{N-2}Z^i-(N-2)Z^{N-1}\bigr)\varphi=-\frac1{N-1}\bigl(-1-(N-2)\bigr)\varphi=\varphi$.
(b) For a scalar $x\in\cO_\Sigma^\times$, (LL1) with $a=x^{-1}$, $b=x$ (and $f(\bar x\cdot\bar x^{-1})=f$) gives $\rho_{j+1}(x)\cL_j(f)=\cL_j(f)\rho_j(x)$; so
$\cL_j(f)(G-\rho_j(x)G)=G'-\rho_{j+1}(x)G'$ with $G'=\cL_j(f)G$. $\mathrm{Up}_j$ commutes with $\rho_j(x)$ for central $x$.
(c) Let $F=G-\rho_j(x_w)G$. By (LL1) with $a=x_w$, $b=1$: $\cL_j(f(\cdot\,\bar x_w))\rho_j(x_w)=\cL_j(f)$, and $f(T\bar x_w)=f(\bar x_wT)=f(T)$ by hypothesis; so
$\cL_j(f)\rho_j(x_w)G=\cL_j(f)G$ and $\cL_j(f)F=0$. For the indicator: $r(cT)=y$ iff $c\,r(T)=y$ iff $r(T)=c^{-1}y=y$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace mirror lifts and $\mathrm{Up}$]\label{IV:gf:Nmirror}
Let $j<m$ and $F$ ramified on $X_j$. For $y$ with unit last entry, matrices $g_y$ as in $\mathrm{Up}_j$ exist. Moreover:
\begin{enumerate}[label=(\alph*)]
\item $\rho_{j+1}(d)\,\cL_j(\mathbf 1^{\mathrm{mir}})F=\mathrm{Up}_{j+1}\,\cL_j(\mathbf 1^{\mathrm{dir}})F$;
\item $\rho_{j+1}(d)\,\cL_j(\mathbf 1^{\mathrm{mir}})F=\gamma_j\,\cL_j(\mathbf 1^{\mathrm{dir}})\,\mathrm{Up}_jF$;
\item $\mathrm{Up}_{j+1}\cL_j(\mathbf 1^{\mathrm{dir}})F=\gamma_j\,\cL_j(\mathbf 1^{\mathrm{dir}})\,\mathrm{Up}_jF$;
\item for $j=2i$: $\rho_{2i+2}(d)\sum_{z}\cL_{2i+1}(\chi_z)\cL_{2i}(\mathbf 1_z)F=P_{n_{2i+1}}\gamma_{2i+1}\gamma_{2i}\;\cL_{2i+1}(\mathbf 1^{\mathrm{dir}})\cL_{2i}(\mathbf 1^{\mathrm{dir}})\,\mathrm{Up}_{2i}F$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Existence of $g_y$.} With $u=y_l$, let $A$ be the identity with last column replaced by $y$ ($\det A=u$) and $B$ the identity with last row replaced by
$u^{-1}y^{\mathsf T}$ ($\det B=1$); then $AB$ is invertible over $\mathbb F_\Sigma$, $ABe=Ae=y$ and $e^{\mathsf T}AB=ue^{\mathsf T}B=y^{\mathsf T}$; lift it to
$\GL(\cO_\Sigma)$ (reduction $\GL_n(\Z_N)\to\GL_n(\mathbb F_N)$ is onto).

\emph{Unit corners.} Write $\mathbf 1^{\mathrm{mir}}=\sum_{t\in\mathbb F_\Sigma}\psi_N(t)[T_{ll}=t]$. If $t$ is not a unit, $t$ vanishes at some $w$, and
\cref{IV:gf:Nram}(c) (with $r(T)=T_{ll}$) kills the term on $F$. So $\cL_j(\mathbf 1^{\mathrm{mir}})F=\sum_{t\text{ unit}}\psi_N(t)\cL_j([T_{ll}=t])F$.

(a) Sort by the last column: $[T_{ll}=t]=\sum_{y_l=t}\mathbf 1_y$ ($y\in\mathbb F_\Sigma^{n_{j+1}}$). By (LL1) with $a=1$, $b=g_y$ (on $X_{j+1}$):
$\mathbf 1_y(\bar g_yT)=[g_yTe=y]=\mathbf 1^{\mathrm{dir}}(T)$, so $\cL_j(\mathbf 1_y)=\rho_{j+1}(g_y)\cL_j(\mathbf 1^{\mathrm{dir}})$. Hence
$\cL_j(\mathbf 1^{\mathrm{mir}})F=\sum_{y_l\text{ unit}}\psi_N(y_l)\rho_{j+1}(g_y)\cL_j(\mathbf 1^{\mathrm{dir}})F$; apply $\rho_{j+1}(d)$.
(b) Sort by the last row: $[T_{ll}=t]=\sum_{y_l=t}\mathbf r_y$ ($y\in\mathbb F_\Sigma^{n_j}$). By (LL1) with $a=g_y$ (on $X_j$), $b=1$: $\mathbf r_y(T\bar g_y)=[e^{\mathsf T}Tg_y=y^{\mathsf T}]
=\mathbf 1^{\mathrm{row}}(T)$ (as $e^{\mathsf T}g_y=y^{\mathsf T}$), so $\cL_j(\mathbf r_y)=\cL_j(\mathbf 1^{\mathrm{row}})\rho_j(g_y)$. Hence
$\rho_{j+1}(d)\cL_j(\mathbf 1^{\mathrm{mir}})F=\rho_{j+1}(d)\cL_j(\mathbf 1^{\mathrm{row}})\sum_y\psi_N(y_l)\rho_j(g_y)F=\gamma_j\cL_j(\mathbf 1^{\mathrm{dir}})\rho_j(d)\sum_y\psi_N(y_l)\rho_j(g_y)F$ by (LL2).
(c) Combine (a) and (b).
(d) If $z$ is not primitive, it vanishes at some $w$, and $\cL_{2i}(\mathbf 1_z)F=0$ by \cref{IV:gf:Nram}(c) ($r(T)=Te$). If $z$ is primitive, choose
$k\in\GL_{n_{2i+1}}(\cO_\Sigma)$ with $\bar ke=z$ (at each $w$ a non-zero vector of $\mathbb F_N^{n}$ is the last column of an invertible matrix; lift). As in (a),
$\cL_{2i}(\mathbf 1_z)=\rho_{2i+1}(k)\cL_{2i}(\mathbf 1^{\mathrm{dir}})$; and (LL1) for the lift $2i+1$ with $a=k$, $b=1$, $f=\chi_e$ gives
$\cL_{2i+1}(\chi_z)\rho_{2i+1}(k)=\cL_{2i+1}(\mathbf 1^{\mathrm{mir}})$, since $\chi_e(T\bar k)=\psi_N(e^{\mathsf T}T\bar ke)=\chi_z(T)$. So every primitive $z$ contributes
$\cL_{2i+1}(\mathbf 1^{\mathrm{mir}})\cL_{2i}(\mathbf 1^{\mathrm{dir}})F$. The form $F'=\cL_{2i}(\mathbf 1^{\mathrm{dir}})F$ is ramified (\cref{IV:gf:Nram}(b)); by (b) for the lift $2i+1$ and
then (c) for the lift $2i$, $\rho_{2i+2}(d)\cL_{2i+1}(\mathbf 1^{\mathrm{mir}})F'=\gamma_{2i+1}\cL_{2i+1}(\mathbf 1^{\mathrm{dir}})\mathrm{Up}_{2i+1}F'=\gamma_{2i+1}\gamma_{2i}\cL_{2i+1}(\mathbf 1^{\mathrm{dir}})\cL_{2i}(\mathbf 1^{\mathrm{dir}})\mathrm{Up}_{2i}F$.
\end{proof}

\begin{proof}[Proof of \ref{IV:A4:N1}]
Fix data $v_j$ ($j<m$), form $\cL_j$ with them, and let $\mathcal D_e=\cL_{e-1}(\mathbf 1^{\mathrm{dir}})\circ\dots\circ\cL_0(\mathbf 1^{\mathrm{dir}})$ (so $\mathcal D_e$ is the chain of
the first $e$ lifts with data $\mathrm D_j(v_j)$). By \cref{IV:gf:Nglue} the $i$-th glued double lift is $\mathcal G_i=\mathrm g_i\rho_{2i+2}(d)\sum_z\cL_{2i+1}(\chi_z)\cL_{2i}(\mathbf 1_z)$.
Let $\varphi\in S$, ramified by \cref{IV:gf:Nram}(a). We show by induction on $p\le m/2$ that
\[
\mathcal G_{p-1}\circ\dots\circ\mathcal G_0\,\varphi=c_p\,\mathcal D_{2p}\bigl(\mathrm{Up}_0^{\,p}\varphi\bigr),\qquad c_p=\prod_{i<p}\mathrm g_i\,P_{n_{2i+1}}\prod_{l<2i+2}\gamma_l .
\]
For $p=0$ both sides are $\varphi$. Step $q\to q+1$: $\psi=\mathrm{Up}_0^q\varphi$ is ramified, hence so is every $\mathcal D_e\psi$ and $\mathrm{Up}_e\mathcal D_e\psi$
(\cref{IV:gf:Nram}(b)). By \cref{IV:gf:Nmirror}(d) applied to $F=\mathcal D_{2q}\psi$, $\mathcal G_q\mathcal D_{2q}\psi=\mathrm g_qP_{n_{2q+1}}\gamma_{2q+1}\gamma_{2q}\,
\cL_{2q+1}(\mathbf 1^{\mathrm{dir}})\cL_{2q}(\mathbf 1^{\mathrm{dir}})\mathrm{Up}_{2q}\mathcal D_{2q}\psi$, and by \cref{IV:gf:Nmirror}(c) applied $2q$ times,
$\mathrm{Up}_{2q}\mathcal D_{2q}\psi=\prod_{l<2q}\gamma_l\cdot\mathcal D_{2q}\mathrm{Up}_0\psi$. Hence $\mathcal G_q(c_q\mathcal D_{2q}\psi)=c_{q+1}\mathcal D_{2q+2}(\mathrm{Up}_0^{q+1}\varphi)$.
With $p=m/2$ this is (N1) with $c=c_{m/2}$, which depends only on the data of \cref{IV:subsec:A4N} and the twist, not on the $v_j$ or on $\varphi$.
Valuation: $\vi(\mathrm g_i)\ge-2fb$ (\cref{IV:gf:Nglue}), $P_n$ is a positive integer, and $\vi(\gamma_l)\ge0$ (\cref{IV:gf:Nchar}(c)); so $\vi(c)\ge-\frac m2\cdot2fb=-mfb$.
\end{proof}

\begin{proof}[Proof of \ref{IV:A4:N2}]
\emph{Commutation.} Let $a\in K_j$, $b\in K_{j+1}$ and put $a'=\delta_j^{-1}a\delta_j$, $b'=\delta_{j+1}^{-1}b\delta_{j+1}$. At $w\in\Sigma_\pi$ the level requires
$a_w$ integral with last row $\equiv e^{\mathsf T}$; at $w\in\Sigma_\pi^c$ the condition at $\bar w\mid\pi_N$ on $a$ and $a^{-1}$ says (via the unitary identification
$a_{\bar w}\leftrightarrow{}^{\mathsf t}a_w^{-1}$) that $a_w$ is integral with last column $\equiv e$. Conjugation by $\Delta$ divides the last row off the corner by $N$
and multiplies the last column by $N$; so in both cases $a'_\Sigma$ is integral and invertible with last column $\equiv e$ modulo $N$ (mirabolic), and $a'$ is
integral at all places (away from $N$ it equals $a$; above $N$ it is determined by $a'_\Sigma$). The same holds for $b'$. A mirabolic pair fixes
$\mathbf 1^{\mathrm{dir}}$: $b'^{-1}_\Sigma Ta'_\Sigma e\equiv b'^{-1}_\Sigma Te$, and $b'^{-1}_\Sigma$ fixes $e$. Since $\omega(a,b)\omega(\delta_j,\delta_{j+1})=\omega(\delta_j,\delta_{j+1})\omega(a',b')$,
(M2)(b) gives
\[
\begin{aligned}\omega(a,b)\mathrm D_j(v)&=\omega(\delta_j,\delta_{j+1})\bigl((\mathbf 1^{\mathrm{dir}})^\natural(b'^{-1}_\Sigma\cdot a'_\Sigma)\otimes\omega(a',b')v\bigr)\\
&=\omega(\delta_j,\delta_{j+1})\bigl((\mathbf 1^{\mathrm{dir}})^\natural\otimes\omega(a,b)v\bigr)=\mathrm D_j(\omega(a,b)v),\end{aligned}
\]
where in the middle step $(\mathbf 1^{\mathrm{dir}})^\natural\otimes\omega(a',b')v=(\mathbf 1^{\mathrm{dir}})^\natural\otimes\omega(a,b)v$ by the last clause of (M2)(b): $(a',b')$ and $(a,b)$ are
both integral above $N$ and have the same components away from $N$ ($\delta_j,\delta_{j+1}$ are supported above $N$).

\emph{Raising.} Let $x\in\Adm(q)$. Since $N\nmid qM$, $x_j$ is integral above $N$ and $\mathrm{pr}\,\phi_j(x)=\phi_j(x)$ (as in the proof of \cref{IV:lem:A40}(b)). Choose
$\delta_{\mathfrak p}\in\cO_K$ with $\delta_{\mathfrak p}\in\mathfrak p$ and $\delta_{\mathfrak p}\equiv1\bmod\bar{\mathfrak p}$ (Chinese remainder theorem). Then $\delta_{\mathfrak p}\in\fl$ for
every prime $\fl$ above $\mathfrak p$, i.e.\ for every conjugate of a place of $\Sigma$, and $\iota(\bar\delta_{\mathfrak p}d)$ is an $N$-adic unit ($\bar\delta_{\mathfrak p}\equiv1\bmod\mathfrak p$,
$N\nmid d$). Write $n=n_j$, $n'=n_{j+1}$, $\mathcal M=M_{n'\times n}(\mathbb F_\Sigma)$, $\#\mathcal M=N^{fnn'}$. For $b\in\mathcal M$ with lift $\tilde b\in M_{n'\times n}(\Z)^\Sigma$
let $\zeta_b$ be the vector supported on the conjugates of the places of $\Sigma$ with $\zeta_b^c=\tilde b/N$; by (M3) and (M1),
$\mathsf H(\zeta_b)\phi_j(x)=\theta_b\otimes\phi_j(x)$ with $\theta_b(T)=[T\text{ integral}]\,\psi_0(\langle\tilde b,T\rangle/N)$. Since $\psi_0$ is trivial on $\widehat\cO$ and non-trivial on
$N^{-1}\cO_w$, $(b,c)\mapsto\psi_0(\langle\tilde b,\tilde c\rangle/N)$ is a non-degenerate pairing of $\mathcal M$ with itself, and orthogonality of characters gives, for
$c\in\mathcal M$, $[T\text{ integral},\ T\equiv c]=N^{-fnn'}\sum_b\psi_0(-\langle\tilde b,\tilde c\rangle/N)\theta_b(T)$. Summing over the $c$ with $ce=e$:
\[
N^{fnn'}\,(\mathbf 1^{\mathrm{dir}})^\natural\otimes\phi_j(x)=\sum_{c:\,ce=e}\sum_b\psi_0(-\langle\tilde b,\tilde c\rangle/N)\,\mathsf H(\zeta_b)\mathsf H(x_j)\Vac .
\]
By Part~III, Lemma~\xlab{p3:lem:heisenberg}(H1), $\mathsf H(\zeta_b)\mathsf H(x_j)$ is a root of unity times $\mathsf H(\zeta_b+x_j)$, and
$\delta_{\mathfrak p}(\zeta_b+x_j)$ is integral at every place above $N$ ($\zeta_b$ has at most simple poles, at primes containing $\delta_{\mathfrak p}$). The coefficients are
roots of unity. So $N^{fnn'}(\mathbf 1^{\mathrm{dir}})^\natural\otimes\phi_j(x)$ is a standard datum at $N$ for $\delta_{\mathfrak p}$ (\cref{IV:def:standard}(iv)). As in
\ref{IV:A4:S1}, the entries of its jet matrix are $Q(\partial)J_{\pi_M\omega_0}(f)(0)$ with $Q$ integral and homogeneous of some degree $l$, and
\cref{IV:prop:A14}(c) bounds them by $|\iota(\pi_M/(\bar\delta_{\mathfrak p}d))|_\iota^{\,l}\le1$ ($\pi_M\in\cO_K$); this holds for every standard datum at $N$ for
$\delta_{\mathfrak p}$, so the jet criterion \cref{IV:lem:A4jet} (with $x=\mathsf d=y=1$) shows that $N^{fnn'}(\mathbf 1^{\mathrm{dir}})^\natural\otimes\phi_j(x)$ raises valuations by $0$.
By \cref{IV:def:A4raise}, $(\mathbf 1^{\mathrm{dir}})^\natural\otimes\phi_j(x)$ raises valuations by $-fn_jn_{j+1}\ge-fn_m^2\ge-fb$ (\cref{IV:lem:A5scales}\ref{IV:Z3} gives
$fn_m^2\le x^{50}\le b$). Finally $K_{\omega(\delta_j,\delta_{j+1})\phi}(g,h)=K_\phi(g\delta_j,h\delta_{j+1})$, so a datum raising valuations by $\beta$ from $1$ to $1$ gives, after
$\omega(\delta_j,\delta_{j+1})$, a datum raising valuations by $\beta$ from $\delta_j$ to $\delta_{j+1}$: apply \cref{IV:def:A4raise} at the points $(g\delta_j,h\delta_{j+1})$.
This is (N2) for $\mathrm D_j(\phi_j(x))$, with the slightly better constant $-fn_jn_{j+1}$.
\end{proof}
\noindent\emph{Inherited.} The proofs above use (M1)--(M3) of \cref{IV:gf:Nmodel} (proved after it, from Part~III); (N2) uses in addition
\cref{IV:prop:A14}(c) and \cref{IV:lem:A4jet}, which use Part~III's Lemmas~\xlab{p3:lem:heisenberg} and \xlab{p3:lem:weiltoolkit}(T1),(T5) (proved there), and
Part~III, Lemma~\xlab{p3:lem:heisenberg}(H1) directly.
 
\begin{proposition}[\NumberTag{ALG}\enspace the level prime: valuation]\label{IV:prop:A4Nval}
Let $\iota\mid N$, $\vartheta$ a twist and $\Psi$ a chain datum for $\vartheta$. For every $\varphi\in S\cap\mathcal A'$,
$\vi\bigl(\Bl^\Psi_\vartheta\varphi\bigr)\ge-2mfb$.
\end{proposition}
\begin{proof}
For $x$ in the support of $\Psi$, $\mathrm{pr}\,\phi_j(x)=\phi_j(x)$ ($x_j$ is integral above $N$ by (CD1)). By \ref{IV:A4:N1} with $v_j=\phi_j(x)$ and
linearity in the glued tensor,
\[
\text{chain}(\Glue\Psi)\varphi=c\sum_x\Psi(x)\,L_{m-1,\mathrm D_{m-1}\phi_{m-1}(x)}\circ\dots\circ L_{0,\mathrm D_0\phi_0(x)}\bigl(\IVaivUp^{m/2}\varphi\bigr).
\]
By \cref{IV:lem:A40}(b), $\Psi$ is a weak chain datum, and $N\nmid q(\vartheta)$. The argument of \cref{IV:lem:A41} (class sums and the ultrametric
inequality) works verbatim with base points $\delta_j$ in place of $1$; with $t_j=\mathrm D_j$ (\ref{IV:A4:N2}) and $\IVaivgauge_{h\delta_0}(\IVaivUp^{m/2}\varphi(h))\le1$
($\varphi\in\mathcal A'$) it gives: the sum has gauge $\le N^{mfb}$ at the base points $h\delta_m$. With $|c|_\iota\le N^{mfb}$, the chain has gauge
$\le N^{2mfb}$ at $h\delta_m$. Finally $\res F(h)=c'B\,F(\operatorname{diag}(h,1))$ with $c'=\prod_\tau\tau(\bar\pi_N)^{-n_\tau}$. At $\tau$, $\delta_m$ acts through
$x\mapsto\iota\tau(\bar x)$, i.e.\ through its component at $\bar\fl_\tau\in\Sigma_N$, as $\operatorname{diag}(1,\dots,1,z_\tau)$ with $z_\tau=N$ if
$\bar\fl_\tau\mid\pi_N$ and $z_\tau=1$ otherwise; and $|\iota\tau(\bar\pi_N)|_\iota=|z_\tau|_\iota$ (the prime $\bar\fl_\tau$ divides $\pi_N$ exactly when
$\iota\tau(\bar\pi_N)$ is not a unit). By the intertwining property of $B$ with $\operatorname{diag}(g,z)$, $\rho_{Y_m}(h)^{-1}\res F(h)=c'\prod_\tau z_\tau^{n_\tau}
\,B\,\rho_{X_m}\bigl((\operatorname{diag}(h,1)\delta_m)\bigr)^{-1}F(\operatorname{diag}(h,1))$ up to the unit $\prod_\tau(z_\tau/\iota\tau(\bar\pi_N))^{n_\tau}$;
so the gauge of $\res F$ at $h$ is at most the gauge of $F$ at $\operatorname{diag}(h,1)\delta_m$. Hence $\vi(\Bl^\Psi_\vartheta\varphi)\ge-2mfb$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace one linear condition]\label{IV:lem:A4onecond}
Let $\cM$ be an $\cO_\iota$-module, $\ell\colon\cM\to\cO_\iota$ linear and $a\in\cO_\iota$. Then $[\cM:\{\varphi\in\cM:a\mid\ell(\varphi)\}]\mid a$.
\end{lemma}
\begin{proof}
Let $\varphi_1,\dots,\varphi_n\in\cM$. As $\cO_\iota$ is a valuation ring, some $\ell(\varphi_{k_0})$ divides all $\ell(\varphi_k)$. Replace $\varphi_k$ by
$\varphi_k-(\ell(\varphi_k)/\ell(\varphi_{k_0}))\varphi_{k_0}$ for $k\ne k_0$ (if $\ell(\varphi_{k_0})=0$ there is nothing to do) and $\varphi_{k_0}$ by $a\varphi_{k_0}$. The
matrix of this operation has determinant $a$, and all new vectors satisfy $a\mid\ell$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace the level prime: colength]\label{IV:prop:A4Ncol}
Let $\iota\mid N$ and $\Sint_{0,\iota}$ the source forms integral at $\iota$. Then $[\Sint_{0,\iota}:\Sint_{0,\iota}\cap\mathcal A']\mid N^{l}$ for an integer
$l\le mfb\dim S_0$.
\end{proposition}
\begin{proof}
Let $\mathcal A^L$, $\mathcal A^\vee$ be the source forms with gauge $\le1$ at the base points $h\delta_0$, resp.\ $h\delta_0^\vee$, where $\delta^\vee_0$ is
$\delta_0$ times $\operatorname{diag}(1,\dots,1,N^{-1})$ at all $w\in\Sigma_N$ (it carries the standard lattice to the dual lattice $L_0^\vee$). Let
$\ell_N=\sum_{(c,i)}\sum_\tau\#\{\text{entries of $i$ at $\tau$ equal to the last index}\}$, the sum over the pairs of a class $c$ (for $K_0$) and a basis
vector $i$ of $W_{\lambda_S}$ (a family of tableaux). Three facts:
(i) $\Sint_{0,\iota}\subset\mathcal A^\vee$: $(\delta_0^\vee)^{-1}$ acts at every $\tau$ by an integral matrix, and the representation $W_{\lambda_S}$ is
polynomial.
(ii) $[\mathcal A^\vee:\mathcal A^L]\mid N^{\ell_N}$: choose class representatives $r_c$ such that $r_c\delta_0^\vee$ is integral above $N$ and
$r_c\delta_0=\operatorname{diag}(1,\dots,1,N)\cdot(\text{integral})$ at $\Sigma_N$ (weak approximation, the formal proof). Then for
$\varphi\in\mathcal A^\vee$ the coordinates $\ell_{c,i}(\varphi)$ of $\varphi(r_c)$ in the basis adapted to $\delta^\vee_0$ are integral, and $\varphi\in\mathcal A^L$
as soon as $N^{d(i)}\mid\ell_{c,i}(\varphi)$ for all $(c,i)$, $d(i)$ the number of entries of $i$ equal to the last index (the action of
$\operatorname{diag}(1,\dots,1,N)$ on the basis vector $i$ is $N^{d(i)}$; the level fixes $\varphi$ so the classes suffice). Apply
\cref{IV:lem:A4onecond} once for each $(c,i)$ and the chain rule: the colength divides $N^{\sum d(i)}=N^{\ell_N}$.
(iii) $\IVaivUp(\mathcal A^L)\subset\mathcal A^\vee$: the value of $\IVaivUp\varphi$ at $h$ is a sum of roots of unity times values $\varphi(hg'_y)$ with
$g'_y\delta_0$ and $\delta_0^\vee$ differing on the right by an element integral above $N$.
By induction, $[\Sint_{0,\iota}:\Sint_{0,\iota}\cap\IVaivUp^{-i}\mathcal A^L]\mid N^{(i+1)\ell_N}$: for $i=0$ combine (i) and (ii); for the step,
$\IVaivUp^{-i}\mathcal A^L\subset\IVaivUp^{-(i+1)}\mathcal A^\vee$ by (iii), and pulling back (ii) along $\IVaivUp^{i+1}$ (restriction rule) costs another
$N^{\ell_N}$. With $i=m/2$: $l=(m/2+1)\ell_N\le m\ell_N$.

It remains to bound $\ell_N$. The level is neat, so $\dim S_0=\#\{c\}\cdot\dim W_{\lambda_S}$. For each $\tau\in\Phi_a$, $W_{\lambda_S,\tau}=\mathrm{Sym}^a$ of the
standard representation of $\GL_k$, whose weights $\mu$ (the multisets of entries of a tableau) have multiplicities invariant under permutation of
the $k$ indices; so the total number of entries equal to a given index, summed over the basis, is the same for all $k$ indices, hence equal to
$a\dim W_{\lambda_S,\tau}/k$. Summing over $\tau$ and classes, $\ell_N=\dim S_0\cdot\#\Phi_a\cdot a/k\le\dim S_0\cdot fa/k$. As $a/k=xb/k\le b$
($k\ge x$), $l\le m\,\ell_N\le mfb\dim S_0$.
\end{proof}

\subsection{Proof of Theorem A4.2}\label{IV:subsec:A42proof}

Recall the losses (\cref{IV:subsec:notation}): $\err_p=2\loss_p$ for non-split $p<x_1$, $\err_N=2mfb$, $\err_p=0$ otherwise. We prove
\cref{IV:thm:A42} in the following form, which is the statement of the opening with the module made explicit.

\begin{theorem}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace = \cref{IV:thm:A42}]
Equivalently, the composite lift satisfies the following statements.
\begin{enumerate}[label=(\alph*)]
\item $\err_p\ge0$, and $\err_p=0$ if $p\ne N$ and ($p$ splits in $K$ or $p\ge x_1$).
\item $\sum_{p\in U}\err_p\log p\le\EE=fa\log^3b$ for every finite set $U$ of primes.
\item For every prime $p$ and $\iota\mid p$ there are an integer $0\le l\le\err_p\dim S_0$ and an $\cO_\iota$-submodule $\cS_p\subset\Sint_\iota$ with
$[\Sint_\iota:\cS_p]\mid p^l$ such that $\vi(\Bl^\Psi_\vartheta\varphi)\ge\gain_p-\err_p$ for all $\varphi\in\cS_p$, all twists $\vartheta$ with $p\nmid q(\vartheta)$
and all chain data $\Psi$ for $\vartheta$. Explicitly, with $\Sint_{0,\iota}$ the source forms integral at $\iota$, $\cS_p=\Sint_\iota\cap\cS'_p$ with
\[
\cS'_p=\begin{cases}\Sint_{0,\iota}&p\ne N,\ p\text{ not exceptional},\\
Y^m\Sint_{0,\iota}+p^{j_p}\Sint_{0,\iota}&p<x_1\text{ exceptional ($Y$ for a full mark)},\\
\Sint_{0,\iota}\cap\mathcal A'&p=N.\end{cases}
\]
\end{enumerate}
\end{theorem}

The cases are those of the opening: (a) $p\ne N$ split or $\ge x_1$; (b) non-split $p<x_1$, not exceptional; (c) exceptional $p$;
(d) $p=N$. In each case it suffices to bound the colength of $\cS'_p$ in $\Sint_{0,\iota}$ and the valuation on $\cS'_p\cap S$: by the restriction
rule (\cref{IV:subsec:A4conv}, with the subspace $S$) the colength of $\cS_p=\cS'_p\cap\Sint_{0,\iota}\cap S$ in $\Sint_\iota=\Sint_{0,\iota}\cap S$ divides the
same power of $p$. (For $p=N$ the ramification $\varphi\in S$ is used in \ref{IV:A4:N1}; for $p\ne N$ the valuation bound holds on all of $\cS'_p$.)
For $p\ne N$ fix $\vartheta$ with $p\nmid q(\vartheta)$ and a chain datum $\Psi$, and let $\Psi'$ be the weak chain datum of \cref{IV:lem:A40}(a), so that
$\Bl^\Psi_\vartheta=\res\circ\sum_x\Psi'(x)C^x_m$ on $S_0$. The support of $\Psi'$ lies in $\Adm(qN)$, so for $p\nmid qN$ every $\phi_j(x)$ is standard at
$p$ for $\delta=\bar\pi_M$, and for $\delta=1$ if moreover $p\nmid M$ ($\bar\pi_M$ is then a unit above $p$).

\begin{proposition}[\NumberTag{AUT}\enspace case (a): split or large primes]\label{IV:prop:A42a}
Let $p\ne N$ with $\chi_K(p)=1$ or $p\ge x_1$. Then $\gain_p=0=\err_p$, and $\vi(\Bl^\Psi_\vartheta\varphi)\ge0$ for $\varphi\in\Sint_{0,\iota}$; so $\cS'_p=\Sint_{0,\iota}$,
$l=0$.
\end{proposition}
\begin{proof}
$\gain_p=0$: for split $p$ by definition, for $p\ge x_1$ because every ramp vanishes ($\kappa\ge a/x_1$, \cref{IV:subsec:notation}). $p\ne d$, since
$d<x_1$ is non-split. By \ref{IV:A4:S1} and the jet criterion \cref{IV:lem:A4jet} (with $x=\mathsf d=y=1$) every $\phi_j(x)$ raises valuations by $0$, and
\cref{IV:lem:A41} gives $\vi\ge0$.
\end{proof}
 This uses only integrality of standard data, not the count.

\begin{proposition}[\NumberTag{AUT}\enspace case (b): non-exceptional small non-split primes]\label{IV:prop:A42b}
Let $p<x_1$ be non-split and not exceptional. Then $\vi(\Bl^\Psi_\vartheta\varphi)\ge\gain_p-\loss_p-m\coll_p(\emptyset)\ge\gain_p-2\loss_p$ for
$\varphi\in\Sint_{0,\iota}$; so $\cS'_p=\Sint_{0,\iota}$, $l=0$.
\end{proposition}
\begin{proof}
$p\nmid MN$ (the prime factors of $MN$ exceed $x_1$), so the $\phi_j(x)$ are standard for $\delta=1$. By \ref{IV:A4:S2} and \cref{IV:lem:A4jet} each raises valuations by
$\IVaivDB_j(\emptyset)\ge\gain_p/m-\coll_p(\emptyset)-fa\log^2b/(mp)\ge\gain_p/m-\coll_p(\emptyset)-\loss_p/m$. By \cref{IV:lem:A41}, summing over the $m$
lifts, $\vi\ge\gain_p-m\coll_p(\emptyset)-\loss_p$, and $m\coll_p(\emptyset)\le\loss_p$ by \cref{IV:lem:A4coll}(c).
\end{proof}
(The bound $m\coll_p(\emptyset)\le\loss_p$ is also proved in the formal proof.) This is where the
definition of ``exceptional'' is made: it is exactly the condition under which collisions at exponents $e\le\fr_p$ can occur with $p\not\equiv\pm1\bmod m$.

\begin{proposition}[\NumberTag{AUT}\enspace case (c): exceptional primes]\label{IV:prop:A42c}
Let $p<x_1$ be exceptional, $\Lambda$ a full mark (\cref{IV:lem:A4fullmark}), $Y=\prod_{\fl\in\Lambda}Y_\fl$ and $j_p=\lceil2mfa/p\rceil$. Then
$\cS'_p=Y^m\Sint_{0,\iota}+p^{j_p}\Sint_{0,\iota}$ has colength dividing $p^l$ in $\Sint_{0,\iota}$ with $l\le\loss_p\dim S_0\le\err_p\dim S_0$, and
$\vi(\Bl^\Psi_\vartheta\varphi)\ge\gain_p-2\loss_p$ for $\varphi\in\cS'_p$.
\end{proposition}
\begin{proof}
The colength is \cref{IV:lem:A4repaircol}, which rests on \cref{IV:cor:A44}. Let $\varphi=Y^mu+p^{j_p}w$ with $u,w\in\Sint_{0,\iota}$. On $Y^mu$:
\cref{IV:prop:A43}(b,c) gives $\vi\bigl(\res\sum\Psi'(x)C^x_m(Y^mu)\bigr)\ge\gain_p-2\loss_p$. On $p^{j_p}w$ (the crude bound): by the proof of
\cref{IV:prop:A42b}, which does not use non-exceptionality up to its last step, $\vi\bigl(\Bl^\Psi_\vartheta w\bigr)\ge\gain_p-\loss_p-m\coll_p(\emptyset)$, and
$m\coll_p(\emptyset)\le j_p$ by \cref{IV:lem:A4coll}(b); so $\vi(\Bl^\Psi_\vartheta p^{j_p}w)\ge\gain_p-\loss_p$. The valuation of a sum is at least the minimum.
\end{proof}
 \emph{Thus at an exceptional prime the divisibility is not found on the integral source
forms themselves: it is repaired on the image of the Hecke operators $Y^m$, enlarged by $p^{j_p}\Sint_{0,\iota}$, and the price is the colength
$\loss_p\dim S_0$ of that module.} The two parts of $\cS'_p$ play complementary roles: on $Y^m\Sint_{0,\iota}$ the collisions are removed by the
charges, which the Hecke operators pay; on $p^{j_p}\Sint_{0,\iota}$ the collisions are paid by the factor $p^{j_p}$ itself; and $j_p$ is small
enough that $p^{j_p}\Sint_{0,\iota}$ costs only $j_p/(m^2f)$ per factor in \eqref{IV:eq:A4cor}.

\begin{proposition}[\NumberTag{AUT}\enspace case (d): the level prime]\label{IV:prop:A42d}
Let $p=N$. Then $\gain_N=0$, $\cS'_N=\Sint_{0,\iota}\cap\mathcal A'$ has colength dividing $N^l$ with $l\le mfb\dim S_0\le\err_N\dim S_0$, and
$\vi(\Bl^\Psi_\vartheta\varphi)\ge-2mfb=\gain_N-\err_N$ for $\varphi\in\cS'_N\cap S$.
\end{proposition}
\begin{proof}
$N$ splits in $K$ ($N\equiv1\bmod q_2^2$ and $d\mid q_2$, so $\chi_K(N)=(N/d)=1$), hence $\gain_N=0$. The twists have conductor prime to $N$. The rest is
\cref{IV:prop:A4Ncol,IV:prop:A4Nval}.
\end{proof}

\begin{lemma}[\NumberTag{AN}\,\CombinatoricsTag{COMB}\enspace the sum of the losses; the $m^2$ constraint inside A]\label{IV:lem:A42e}
For every finite set $U$ of primes, $\sum_{p\in U}\err_p\log p\le fa\log^3b=\EE$.
\end{lemma}
\begin{proof}
Put $T=4fa\log^2b\,\log x_1$. We assign to each $p$ with $\err_p\ne0$ a number $1\le c\le x_1$ and one of four ``slots'' $(c,r)$, $r<4$, with
$\err_p\log p\le T/c$, such that each slot is used by at most one $p$.
\emph{Small non-split $p$, $p\not\equiv\pm1\bmod m$:} slot $(p,2)$; $\err_p\log p=2f\log^2b\,(a/p)\log p\le T/p$ as $\log p\le\log x_1$.
\emph{Small non-split $p\equiv\pm1\bmod m$:} write $p=mc-1$ (slot $(c,1)$) or $p=mc+1$ (slot $(c,3)$), $1\le c\le p$; then $m\le2p/c$ and
$\err_p\log p=2mf\log^2b\,(a/p)\log p\le4fa\log^2b\log x_1/c=T/c$.
\emph{The level $N$:} slot $(1,0)$; we need $2mfb\log N\le T$. By Part~II, Definition~\xlab{def:data} (L3), $\log N\le\log N_-+\sqrt{\log b}\le25m\log b$, so
\[
2mfb\log N\le50\,m^2fb\log b\le200\,x\,fb\log b\le4\,x\,fb\log^2b\log x_1=T,
\]
using $m\le2\sqrt x$ and $50\le\log b\log x_1$. This is the one place inside Theorem~A where $m^2\lesssim x$ is needed: the level prime absorbs $m$
copies of one per-lift excess (A5.4(ii)), so $\log N\asymp m\log b$, and its loss $2mfb$ per unit of $\log N$ must stay below the error unit,
which has only one factor $a=xb$; hence $m^2\lesssim x\log b\log x_1$.
\emph{Sum.} The slots are distinct for distinct $p$ (the slot determines $p$ as $N$, $mc-1$, $c$ or $mc+1$). Hence
\[
\sum_{p\in U}\err_p\log p\le4T\sum_{1\le c\le x_1}\frac1c\le4T(1+\log x_1)=16fa\log^2b\,\log x_1(1+\log x_1)\le fa\log^3b,
\]
since $32\log^2x_1\le\log b$ by S5.
\end{proof}

\begin{proof}[Proof of \cref{IV:thm:A42}]
(a) is the definition of $\err_p$ ($\loss_p\ge0$). (b) is \cref{IV:lem:A42e}. (c): for $p\ne N$ split or $\ge x_1$ use \cref{IV:prop:A42a}
($\err_p=0$); for non-split $p<x_1$ not exceptional \cref{IV:prop:A42b} ($\err_p=2\loss_p$, $l=0$); for exceptional $p$ \cref{IV:prop:A42c}; for $p=N$
\cref{IV:prop:A42d}. These cases are exhaustive and disjoint ($N\ge x_1$ is split). In each case pass from $\cS'_p$ to $\cS_p=\cS'_p\cap\Sint_\iota$ by the
restriction rule.
\end{proof}

\begin{remark}[on the form of the statement]\label{IV:rem:A4form}
(1) The colength is measured in $\Sint_\iota$ (integral \emph{ramified} forms) and bounded by $\err_p\dim S_0$ with $S_0$ \emph{all} source forms,
as in the formal proof; Theorem~A6 converts $\dim S_0\le2\dim S$. (2) The other formal proof states the local result as ``$\vi\ge\beta$ for every integer $\beta<\gain_p-\err_p+1$''. This is the same information as the real bound in the formal proof for the use in A6, which only needs $\vi(\cB\Bl^\Psi_\vartheta\varphi)\ge0$ with $\cB$ built from $g_p=\lfloor\gain_p-\err_p\rfloor$ (\cref{IV:def:cB}). (3) For $p\ne N$ the valuation bound holds on $\cS'_p$ without the ramification condition; only $p=N$ uses
$\varphi\in S$.
\end{remark}
\providecommand{\IVdp}{\operatorname{dp}}
\providecommand{\IVdf}{\operatorname{df}}
\providecommand{\IVcdiv}{c_{\mathrm{div}}}
\providecommand{\IVSym}{\operatorname{Sym}}
\providecommand{\IVExp}{\mathrm{Exp}}
\providecommand{\IVX}{\mathsf{X}}
\providecommand{\IVH}{\mathsf{H}}
\providecommand{\IVI}{\mathsf{I}}
\providecommand{\IVB}{\mathsf{B}}
\providecommand{\IVA}{\mathbf{A}}
\providecommand{\IVP}{\mathcal{P}_{\fr}}
\providecommand{\IVG}{G_{\fr}}
\providecommand{\IVlev}{\operatorname{lev}}

\section{Elementary divisors of Frobenius-twisted Hecke operators}\label{IV:sec:A44}

\emph{What is proved.} \Cref{IV:thm:A44} is a statement of linear algebra over a local ring $R$ with finite residue field and a
valuation domain $\cO$ of characteristic $0$: a Hecke operator attached to the ``edges'' of type $(\fr,k-\fr)$ of the building of
$\GL_k(R)$, acting on polynomial forms of degree $n$ in each of $L$ groups of $k$ variables, where $\GL_k(R)$ acts on the $s$-th group
through a ring map $\tau_s\colon R\to\cO$ and $\tau_{s+1}\equiv\tau_s^P\pmod p$ (alternately through $g$ and through $g^{-T}$), has
\emph{small elementary divisors}: on the image $\cM$ of any model of it, the submodule $Y\cM+p^\mu\cM$ has colength at most
$(3\IVcdiv+\theta\mu)\cdot\operatorname{rank}$ in $\cM$, with an explicit $\IVcdiv=Ln(P^{-2\fr}+\fr^2/(kP))$, which is small compared with
the trivial bound (the operator contains the factor $p^{\IVdp}$, whose mean exponent is of size $Ln/2$). \Cref{IV:cor:A44} applies it to the
scaled Hecke operators $Y_\fl$ of \cref{IV:sec:A4} on integral source forms.

\emph{Why it is needed.} At an exceptional prime $p$ (\cref{IV:subsec:notation}) the per-lift count does not deliver the predicted
divisibility of the composite lift on all integral source forms, because of collisions of $a$-places with their partners (it is not found on
the original forms; we do not claim that it fails). Block A4.3 shows that it holds on the
image of $Y^m$, $Y=\prod_{\fl\in\Lambda}Y_\fl$; Theorem~A4.2(c) then needs that $Y^m\Sint_\iota+p^{j_p}\Sint_\iota$ has colength at most
$\loss_p\cdot\dim S_0$ in $\Sint_\iota$. That is \cref{IV:cor:A44}. In the reading of the proof through three mechanisms, this section
serves \emph{cost control}: it bounds the price of repairing divisibility at exceptional primes.

\emph{What it uses.} Nothing from the rest of \TheDocument{} for \cref{IV:thm:A44}: linear algebra over valuation domains (Smith form,
Nakayama), polynomials over finite fields, and a volume computation in $\R^{kL}$. \Cref{IV:cor:A44} uses the objects of \cref{IV:sec:A4}
(full marks, $T_{\fl,\fr}$, $A_\fl$, $j_p$) and the scale inequalities of Part~II.

\emph{Main idea.} Write the operator as ``restrict to edges, multiply by $p^{\IVdp}$, add back''. After normalising by $\eta^{\IVdp}$
($\eta^2=p$) the two halves are the restriction to the edges from the origin and the (transposed) restriction to the dual edges; both
are injective with small determinant loss, because forms all of whose translates are \emph{deep} are few (\cref{IV:subsec:A44deep}). The
operator is then the pairing of the two restrictions, and it is nearly onto because the pairing has a near inverse modulo a high power
of $\eta$: an averaging operator (\cref{IV:subsec:A44average}) that removes, from all Levi translates at once, the monomials of large
\emph{defect}, while changing the pairing with all integral forms only by $p^{2Lc_0}$. Monomials of large defect never carry the
least order in a translate (the root lemma, \cref{IV:subsec:A44root}, by a Stepanov-type count), and the space of forms whose translates
avoid them has dimension at most $(1+\theta)/[\GL_k(R):\IVP]$ of the whole (\cref{IV:subsec:A44defect}, a volume computation for a
$q$-deformed Gelfand--Tsetlin cone). Nakayama's lemma and the Smith form over the valuation ring turn these estimates into the bound on
colengths (\cref{IV:subsec:A44proof}).

\emph{Where it is used.} \Cref{IV:cor:A44} is used once, in case~(c) of Theorem~A4.2 (\cref{IV:thm:A42}).

\emph{Relation to the literature.} We know of no published theorem of this form. The step ``group points span the Schur algebra in low degree''
is classical over infinite fields \cite[(2.4b), p.~24]{Green1980}; for large enough finite fields it is due to Benson and Doty
\cite{BensonDoty2009}; we prove the integral version over $\GL_k(R)$, $R$ local with finite residue field, that we need
(\cref{IV:lem:A44schur}). The root lemma is a Stepanov-type count, but only a
four-line comaximality argument is needed (\cref{IV:lem:A44stepanov}). For $q=1$ the cone of \cref{IV:lem:A44cone} is the Gelfand--Tsetlin cone of
interlacing patterns; its $q$-deformation and the volume share are proved there.

\subsection{Setting and statement}\label{IV:subsec:A44setting}
Throughout this section the letters $R,\cO,\eta,P,e,L,q_R,\tau_s,k,\fr,n,\theta,\mu$ have the meaning fixed in \cref{IV:def:A44cycle}
and \cref{IV:thm:A44}; in \cref{IV:subsec:A44appl} they are specialised. The rank $k$ and the block size $\fr$ will become the $k$ of
Part~II and $\fr_p$.

\begin{definition}[Frobenius cycle]\label{IV:def:A44cycle}
A \emph{Frobenius cycle} consists of
\begin{itemize}
\item a commutative local ring $R$ with maximal ideal $\mathfrak m_R$ and finite residue field of $q_R$ elements;
\item a valuation domain $\cO$ of characteristic $0$ with maximal ideal $\mathfrak m$ and residue field $\kappa$, a prime $p$ with
$p\in\mathfrak m$, and $\eta\in\cO$ with $\eta^2=p$;
\item integers $e\ge1$ and $L\ge2$, $L$ even, with $P:=p^e\ge5$ and $q_R=P^L$;
\item ring homomorphisms $\tau_s\colon R\to\cO$ for $s\in\Z/L$ (the \emph{letters}), each called \emph{even} or \emph{odd}, the parities
of $s$ and $s+1$ being different, such that
\begin{equation}\label{IV:eq:A44frob}
\tau_{s+1}(x)\equiv\tau_s(x)^P\pmod{p\cO}\qquad(x\in R,\ s\in\Z/L).
\end{equation}
\end{itemize}
For $s\in\Z/L$ we write $[s]\in\{0,\dots,L-1\}$ for its representative and $\epsilon_s=+1$ if $s$ is even, $-1$ if $s$ is odd.
\end{definition}

\emph{The twisted action.} Fix $k\ge2$. For $g\in\GL_k(R)$ and a letter $s$ put $g_s=\tau_s(g)$ if $s$ is even and $g_s=\tau_s(g^{-T})$
if $s$ is odd ($\tau_s$ applied entrywise, $g^{-T}$ the inverse transpose); $g\mapsto g_s$ is a homomorphism $\GL_k(R)\to\GL_k(\cO)$.
Take variables $z_{b,s}$, $0\le b\le k-1$ (rows are numbered from $0$), $s\in\Z/L$, and let $g$ act on $\cO[z]$ by the $\cO$-algebra automorphism
\[
g\cdot z_{b,s}=\textstyle\sum_{c}(g_s)_{cb}\,z_{c,s}.
\]
This is a left action. Let $\IVExp_n$ be the set of exponents $\beta=(\beta_{b,s})$ of degree $n$ in each letter ($\sum_b\beta_{b,s}=n$ for
all $s$), and $d_n=\#\IVExp_n=\binom{n+k-1}{k-1}^L$. The forms of degree $n$ in each letter are $\sum_\beta F_\beta z^\beta$ with
$F\in\cO^{\IVExp_n}$; the matrix $\rho(g)=\rho_n(g)$ of $g$ on coefficient vectors is defined by
$g\cdot\sum_\beta F_\beta z^\beta=\sum_\alpha(\rho(g)F)_\alpha z^\alpha$. Thus $\rho(g)=\bigotimes_s\IVSym^n(g_s)$ with
$\IVSym^n(A)_{\alpha\beta}=$ the coefficient of $z^\alpha$ in $\prod_b(\sum_cA_{cb}z_c)^{\beta_b}$, and $\rho(gh)=\rho(g)\rho(h)$. We call
$\rho(g)F$ the \emph{translate} of $F$ by $g$.

\emph{Blocks, depth.} Fix $\fr$ with $1\le\fr$, $2\fr\le k$. The \emph{parahoric} subgroup $\IVP\subset\GL_k(R)$ consists of the $g$ with
$g_{bc}\in\mathfrak m_R$ for $b<\fr\le c$; the \emph{Levi} subgroup $\IVG$ of the block diagonal $g$ (blocks of sizes $\fr$, $k-\fr$);
$\IVB=\GL_k(R)/\IVP$ is the finite set of left cosets. A variable $z_{b,s}$ is \emph{deep} if $s$ is even and $b\ge\fr$, or $s$ is odd and
$b<\fr$ (``shallow'' otherwise); the \emph{depth} $\IVdp(\beta)$ of an exponent is its degree in the deep variables. Put
\[
Q=\operatorname{diag}\bigl(p^{\IVdp(\beta)}\bigr)_{\beta\in\IVExp_n},\qquad D=\operatorname{diag}\bigl(\eta^{\IVdp(\beta)}\bigr)_{\beta\in\IVExp_n},
\qquad Q=D^2.
\]

\begin{definition}[edge data and the edge Hecke operator]\label{IV:def:A44hecke}
\emph{Edge data} of type $\fr$ consist of finite sets $\IVX$, $\IVH$, $\IVI$ with a bijection $J\colon\IVI\to\IVExp_n\times\IVH$, and maps
\[
o\colon\IVX\times\IVB\to\IVX,\qquad u\colon\IVX\times\IVB\to\GL_k(R),\qquad v\colon\IVB\to\GL_k(R),\qquad t\colon\IVX\times\IVB\to\GL_{\IVH}(\cO)
\]
(\emph{origin}, change of basis at the origin and at the terminus, transition) such that $v(b)^{-1}\IVP=b$ for every $b\in\IVB$ and
\begin{equation}\label{IV:eq:A44inj}
o(x,b)=o(x',b')\ \text{and}\ u(x,b)^T\bigl(u(x',b')^T\bigr)^{-1}\in\IVP\ \Longrightarrow\ (x,b)=(x',b').
\end{equation}
The \emph{edge Hecke operator} is the endomorphism $\IVA$ of $\cO^{\IVX\times\IVI}=\{F\colon\IVX\to\cO^{\IVI}\}$, $\cO^{\IVI}=\cO^{\IVExp_n}\otimes\cO^{\IVH}$
via $J$,
\begin{equation}\label{IV:eq:A44A}
(\IVA F)(x)=\sum_{b\in\IVB}\Bigl(\bigl(\rho(u(x,b))\,Q\,\rho(v(b))\bigr)^T\otimes t(x,b)\Bigr)F\bigl(o(x,b)\bigr).
\end{equation}
\end{definition}

\begin{remark}[meaning]\label{IV:rem:A44meaning}
The situation in mind (and the one of \cref{IV:subsec:A44appl}): $p$ is a uniformiser of $R$, a group $\Gamma$ acts freely with finitely
many orbits on pairs (a lattice $\Lambda_0\cong R^k$, a free $\cO$-module with basis $\IVH$), $\IVX$ is a set of representatives, and the
pair $(x,b)$ is the edge $b$ into $x$: a lattice $\Lambda'\subset\Lambda_x$ with $p\Lambda_x\subset\Lambda'$ and $\dim\Lambda_x/\Lambda'=\fr$. Its
origin is $\delta\cdot o(x,b)$ for some $\delta\in\Gamma$, and in the chosen bases $\delta^{-1}=u(x,b)\operatorname{diag}(p^{-1}I_\fr,I_{k-\fr})v(b)$.
Condition \eqref{IV:eq:A44inj} is the freeness of $\Gamma$. Forms of degree $n$ on $\Lambda'+\eta\Lambda_x$ (``halfway lattice'') are spanned by
the normalised monomials $\eta^{-\IVdp(\beta)}z^\beta$ in an adapted basis; this is why the depth enters. The operator $\IVA$ is
$p^{nL/2}$ times ``sum of the values at the origins of the edges, carried to $x$''.
\end{remark}

\begin{definition}[colength]\label{IV:def:A44colength}
Let $U$ be an $\cO$-module, $\cM,\cM'\subset U$ submodules and $z\in\cO$. We say that \emph{the colength of $\cM'$ in $\cM$ divides $z$},
and write $[\cM:\cM']\mid z$, if for every finite family $\varphi_1,\dots,\varphi_m\in\cM$ there is $C\in M_m(\cO)$ with $\det C\mid z$
and $\sum_jC_{ij}\varphi_j\in\cM'$ for all $i$. No inclusion $\cM'\subset\cM$ is assumed. An endomorphism $Y$ of $U$ is \emph{onto
$\cM$ modulo $p^\mu$ up to colength $c\in\R$} if $Y\cM\subset\cM$ and $[\cM:Y\cM+p^\mu\cM]\mid p^l$ for some integer $0\le l\le c$.
\end{definition}
This is the notion of Theorem~A4.2(c). If $\cO$ is a discrete valuation ring with uniformiser $\varpi_\cO$, $\cM$ is finitely generated
and $\cM'\subset\cM$, then $[\cM:\cM']\mid p^l$ implies $\operatorname{length}(\cM/\cM')\le l\cdot v_{\varpi_\cO}(p)$ (apply the definition to a generating family and use the Smith form of $C$).

\begin{theorem}[\NumberTag{AUT}\enspace elementary divisors of the edge Hecke operator]\label{IV:thm:A44}
Let a Frobenius cycle (\cref{IV:def:A44cycle}) and edge data of type $\fr$ (\cref{IV:def:A44hecke}) be given, with $\IVA$ as in \eqref{IV:eq:A44A}.
Let $U$ be an $\cO$-module, $f\colon\cO^{\IVX\times\IVI}\to U$ an $\cO$-linear map and $Y$ an endomorphism of $U$ with $Yf=f\IVA$ (a
\emph{model} of $\IVA$), and put $\cM=f(\cO^{\IVX\times\IVI})$. Let $\theta\in\R$ and assume
\begin{equation}\label{IV:eq:A44size}
1\le\fr,\quad 2\fr\le k,\quad 0<\theta\le1,\quad n^4\le q_R,\quad\Bigl(\frac{Lk\log q_R}{\theta}\Bigr)^5P^{3\fr}\le n .
\end{equation}
Put $\IVcdiv=Ln\bigl(P^{-2\fr}+\fr^2/(kP)\bigr)$. Then $Y\cM\subset\cM$, and for every integer $\mu\ge0$, $Y$ is onto $\cM$ modulo $p^\mu$
up to colength $(3\IVcdiv+\theta\mu)\cdot\#\IVX\cdot\#\IVI$: there is an integer $l\le(3\IVcdiv+\theta\mu)\,\#\IVX\,\#\IVI$ with
$[\cM:Y\cM+p^\mu\cM]\mid p^l$.
\end{theorem}
(The formal proof also gives a version with a more flexible size condition.) The inclusion $Y\cM\subset\cM$ is immediate:
$Yf(F)=f(\IVA F)$. The rest of this section proves the colength bound. For orientation: the trivial bound is about $\IVdp$ on average,
i.e.\ of order $Ln/2$ per dimension, while $\IVcdiv\le Ln\cdot2/(mp)$ in the application.

\emph{Numerical consequences of \eqref{IV:eq:A44size}.} Put $h=L/2$, $c_0=k^2eL$, $s_0=Lc_0$, $c=5s_0$, $t=3kc$.
\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}]\label{IV:lem:A44num}
Under \eqref{IV:eq:A44size}: (i) $(Lk)^5\le n<q_R$ and $\log q_R\ge e$; (ii) $Lk(h+2)n+n+k<P^h$, hence $2n\le q_R$ and
$D_0:=Lnk(h+2)P^h$ satisfies $D_0+k<q_R$ and $D_0<p^{eL}$; (iii) $t\ge2(k+1)$ and $8LktP^{2\fr}\le\theta n$; (iv) $s_0\le Ln/(kP)\le\IVcdiv$.
\end{lemma}
\begin{proof}
(i) $\log q_R=eL\log p\ge2e\log2\ge e$, and $\log q_R\ge\log25>1$, so $n\ge(Lk)^5$; $n<n^4\le q_R$ as $n\ge(Lk)^5\ge4^5$.
(ii) $P^h=\sqrt{q_R}\ge n^2$ and $n\ge(Lk)^5\ge(Lk)^2+2$; as $h+2\le Lk$ (because $L,k\ge2$), $Lk(h+2)n+n+k\le(Lk)^2n+n+k<((Lk)^2+2)n\le n^2$. Then
$2n<P^h\le q_R$, and $D_0+k<(Lk(h+2)n+1)P^h\le P^{2h}=q_R=p^{eL}$.
(iii) $t=15k^3eL^2\ge2(k+1)$. Using $e\le\log q_R$: $8LktP^{2\fr}=120k^4eL^3P^{2\fr}$, while $\theta n\ge(Lk\log q_R)^5\theta^{-4}P^{3\fr}$; the
quotient is at least $L^2k(\log q_R)^4P^{\fr}/120\ge4\cdot2\cdot(\log25)^4\cdot5/120>1$.
(iv) $s_0=k^2eL^2\le Ln/(kP)$ means $n\ge Lk^3eP$, which follows from $n\ge(Lk)^5e^5P^3$. And $Ln/(kP)\le Ln\fr^2/(kP)\le\IVcdiv$.
\end{proof}

\subsection{Linear algebra over a valuation domain}\label{IV:subsec:A44linalg}
In this subsection $\cO$ is a valuation domain with maximal ideal $\mathfrak m$ and residue field $\kappa$; for $x,y\in\cO$ one of $x\mid y$,
$y\mid x$ holds. Vectors are columns; for a finite set $K$, $\cO^K$ has the standard basis $(\varepsilon_j)$.

\begin{lemma}[\NumberTag{LIN}\enspace calculus of colengths]\label{IV:lem:A44calc}
Let $U,U'$ be $\cO$-modules, $\cM,\cM',\cM''\subset U$ and $\cN,\cN'\subset U'$ submodules, $z,z'\in\cO$.
\begin{enumerate}[label=(\alph*)]
\item If $\cM\subset\cM'$ then $[\cM:\cM']\mid1$; if $[\cM:\cM']\mid z$ and $z\mid z'$ then $[\cM:\cM']\mid z'$.
\item If $[\cM:\cM']\mid z$ and $[\cM':\cM'']\mid z'$, then $[\cM:\cM'']\mid zz'$.
\item Let $\phi\colon U\to U'$ be linear with $\cN\subset\phi(\cM)+\cN'$ and $\phi(\cM')\subset\cN'$. If $[\cM:\cM']\mid z$, then $[\cN:\cN']\mid z$.
\item If $Y_1,Y_2\in\operatorname{End}(U)$ are onto $\cM$ modulo $p^\mu$ up to colengths $c_1,c_2$, then $Y_1Y_2$ is onto $\cM$ modulo
$p^\mu$ up to colength $c_1+c_2$.
\item One linear condition: if $\lambda\colon U\to\cO$ is linear and $a\in\cO$, then $[\cM:\cM\cap\lambda^{-1}(a\cO)]\mid a$.
\item Smith form: every matrix $C\in M_{K\times K'}(\cO)$ ($K,K'$ finite) is $C=V\Delta V'$ with $V\in\GL_K(\cO)$, $V'\in\GL_{K'}(\cO)$ and
$\Delta$ ``diagonal'' (at most one non-zero entry in each row and column).
\item If $C\in M_K(\cO)$ and $C(\cO^K)\subset\cM'\subset\cO^K$, then $[\cO^K:\cM']\mid\det C$. In particular $[\cO^K:a\cO^K]\mid a^{\#K}$.
\item If $\cN\subset U$ is a submodule and $y_1,\dots,y_s\in U$, then $[\cN+\sum_i\cO y_i:\cN+zU]\mid z^s$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $C=1$. (b) Carry $\varphi$ into $\cM'$ by $C$, then the results into $\cM''$ by $C'$; $C'C$ carries $\varphi$ into $\cM''$ and
$\det(C'C)\mid zz'$. (c) Write $\psi_i=\phi(\varphi_i)+\nu_i$ with $\varphi_i\in\cM$, $\nu_i\in\cN'$, carry $(\varphi_i)$ into $\cM'$ by $C$; then
$\sum_jC_{ij}\psi_j\in\phi(\cM')+\cN'\subset\cN'$. (d) $Y_1Y_2\cM\subset\cM$. Push $[\cM:Y_2\cM+p^\mu\cM]\mid p^{l_2}$ forward by $\phi=Y_1$ with
$\cN=Y_1\cM+p^\mu\cM$ and $\cN'=Y_1Y_2\cM+p^\mu\cM$ (as $Y_1(p^\mu\cM)\subset p^\mu\cM$), and compose with $[\cM:Y_1\cM+p^\mu\cM]\mid p^{l_1}$ by (b).
(e) Given $\varphi_1,\dots,\varphi_m\in\cM$, $m\ge1$, choose $i_0$ with $\lambda(\varphi_{i_0})\mid\lambda(\varphi_i)$ for all $i$, say
$\lambda(\varphi_i)=c_i\lambda(\varphi_{i_0})$. The rows $a\varphi_{i_0}$ and $\varphi_i-c_i\varphi_{i_0}$ ($i\ne i_0$) form a matrix of determinant $a$ and lie
in $\cM\cap\lambda^{-1}(a\cO)$. (f) Induction on $\#K+\#K'$: move an entry of least valuation to the corner; it divides every entry, so row
and column operations clear its row and column. (g) Write $C=V\Delta V'$ with $\Delta=\operatorname{diag}(\delta_j)$, and let $\lambda_j$ be the $j$-th
coordinate of $V^{-1}x$. Applying (e) successively to $\lambda_j$ and $\delta_j$ and using (b), $[\cO^K:\bigcap_j\lambda_j^{-1}(\delta_j\cO)]\mid\prod\delta_j$,
which divides $\det C$; and $\bigcap_j\lambda_j^{-1}(\delta_j\cO)=V\Delta\cO^K=C(\cO^K)\subset\cM'$. (h) Push $[\cO^s:z\cO^s]\mid z^s$ forward along
$\cO^s\to U$, $\varepsilon_i\mapsto y_i$, by (c).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Smith form modulo a direct summand]\label{IV:lem:A44summand}
Let $Q\in M_{K\times E}(\cO)$ have a left inverse $R_Q$ ($R_QQ=1$) and let $B\in M_{K\times E}(\cO)$. There are $V\in\GL_K(\cO)$ and
$t\in\cO^K$ such that $R_QV\varepsilon_j=0$ whenever $t_j\neq0$, and $\operatorname{im}Q+\operatorname{im}B=\operatorname{im}Q+\sum_j\cO\,t_jV\varepsilon_j$.
\end{lemma}
\begin{proof}
Take a Smith form $(B-QR_QB)R_Q=V\operatorname{diag}(t)V'$ (\cref{IV:lem:A44calc}(f)). Since $R_QQ=1$, $B-QR_QB=V\operatorname{diag}(t)V'Q$, so
$\operatorname{im}B\subset\operatorname{im}Q+\sum\cO t_jV\varepsilon_j$; conversely $t_jV\varepsilon_j=(B-QR_QB)R_QV'^{-1}\varepsilon_j\in\operatorname{im}B+\operatorname{im}Q$.
Finally $R_QV\operatorname{diag}(t)=(R_QB-R_QB)R_QV'^{-1}=0$, so $t_jR_QV\varepsilon_j=0$, and $R_QV\varepsilon_j=0$ if $t_j\ne0$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\enspace a near inverse leaves few generators]\label{IV:prop:A44near}
Let $\IVX',\IVI'$ be finite sets, $K=\IVX'\times\IVI'$, $F$ a finite set; let $Q,B\in M_{K\times F}(\cO)$, $R_Q\in M_{F\times K}(\cO)$ with $R_QQ=1$, and
$\IVA'\in M_{F\times K}(\cO)$. Let $a,u,w\in\cO$ with $w\in\mathfrak m$, $aw\mid u$, and
\[
\IVA'B\equiv a\cdot1_F\pmod{u}\quad\text{(entrywise)}.
\]
Let $\mathcal C\subset\cO^{\IVI'}$ be a submodule and $S\subset\kappa^{\IVI'}$ a subspace such that $uy\in\mathcal C$ implies $\bar y\in S$, and assume that for
every column $\psi$ of $Q$ or of $B$ and every $x\in\IVX'$ the vector $\psi(x,\cdot)$ lies in $\mathcal C$. Then there is a finite set
$\Sigma\subset\cO^F$ with $\#F+\#\Sigma\le\#\IVX'\cdot\dim_\kappa S$ and $a\,\cO^F\subset\operatorname{im}(\IVA'Q)+\sum_{y\in\Sigma}\cO y$.
\end{proposition}
\begin{proof}
Apply \cref{IV:lem:A44summand} to $Q,B$, giving $V,t$. Let $\mathcal J=\{j:t_j\ne0,\ t_j\mid u\}$; for $j\notin\mathcal J$ we have $u\mid t_j$. Put
$\Sigma=\{\IVA'V\varepsilon_j:j\in\mathcal J\}$.

\emph{Count.} Every column $\psi$ of $Q$ satisfies $u\psi(x,\cdot)\in\mathcal C$; for $j\in\mathcal J$, writing $u=t_jv$, the vector
$uV\varepsilon_j=v\,t_jV\varepsilon_j$ lies in $\operatorname{im}Q+\operatorname{im}B$, whose vectors have all their $x$-slices in $\mathcal C$. So the reductions modulo
$\mathfrak m$ of the $\#F+\#\mathcal J$ vectors $Q\varepsilon_e$, $V\varepsilon_j$ ($j\in\mathcal J$) lie in $S^{\IVX'}$. They are linearly independent: if
$\sum a_eQ\varepsilon_e+\sum_jb_jV\varepsilon_j\equiv0$, applying $R_Q$ (which kills $V\varepsilon_j$, $j\in\mathcal J$) gives $a\equiv0$, and then applying
$V^{-1}$ gives $b\equiv0$. Hence $\#F+\#\Sigma\le\#F+\#\mathcal J\le\#\IVX'\dim S$.

\emph{Span.} Let $G=\operatorname{im}(\IVA'Q)+\sum_{y\in\Sigma}\cO y$. For $y\in\cO^F$, $ay=\IVA'By-(\IVA'B-a)y$ with $(\IVA'B-a)y\in u\cO^F$, and
$By\in\operatorname{im}Q+\sum_{j\in\mathcal J}\cO t_jV\varepsilon_j+u\cO^K$, so $\IVA'By\in G+u\cO^F$. Hence $a\cO^F\subset G+u\cO^F\subset G+\mathfrak m\cdot a\cO^F$, because
$u\in aw\cO$. By Nakayama's lemma applied to the finitely generated module $(a\cO^F+G)/G$, $a\cO^F\subset G$.
\end{proof}

\subsection{The twisted action modulo $p$, halfway lattices, duality}\label{IV:subsec:A44basic}
For a matrix $A$ over a commutative ring we use the convention of $\rho$: $\IVSym^n(A)_{\alpha\beta}$ is the coefficient of $z^\alpha$ in
$\prod_b(\sum_cA_{cb}z_c)^{\beta_b}$. Then $\IVSym^n(AB)=\IVSym^n(A)\IVSym^n(B)$ (substitution $z_b\mapsto\sum_cA_{cb}z_c$ composes in this order), and if
every entry in row $c$ of $A$ lies in an ideal $\mathfrak a_c$ then $\IVSym^n(A)_{\alpha\beta}\in\prod_c\mathfrak a_c^{\alpha_c}$: the coefficient of $z^\alpha$
collects products of entries $A_{cb}$ in which the row $c$ occurs $\alpha_c$ times. For an exponent $\gamma$ of degree $d$ in $K$ variables,
$\operatorname{mult}(\gamma)=d!/\prod_v\gamma_v!$.

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{GAL}\enspace basic facts]\label{IV:lem:A44basic}
Let a Frobenius cycle be given.
\begin{enumerate}[label=(\alph*)]
\item $\tau_{s+j}(x)\equiv\tau_s(x)^{P^j}\pmod p$ for all $j\ge0$; in particular $\tau_s(x)^{q_R}\equiv\tau_s(x)$.
\item $\tau_s(\mathfrak m_R)\subset p\cO$. The residue field $\kappa$ of $\cO$ has characteristic $p$, and the reductions $\bar\tau_s\colon R\to\kappa$ factor
through injections $\mathbb F_{q_R}=R/\mathfrak m_R\hookrightarrow\kappa$ with $\bar\tau_{s+1}=\bar\tau_s^P$. Thus $(R,\kappa,\bar\eta=0,\bar\tau_s)$ is again a
Frobenius cycle in the sense of \cref{IV:def:A44cycle} except that $\kappa$ is a field of characteristic $p$, and the congruences become
equalities.
\item If $g\in\IVP$ and $s$ is even, $(g_s)_{bc}\in p\cO$ for $b<\fr\le c$; if $s$ is odd, $(g_s)_{bc}\in p\cO$ for $c<\fr\le b$.
\item (Halfway lattices.) For $u\in\IVP$ the matrix $D\rho(u)D^{-1}$ has entries in $\cO$. For $u\in\IVG$, $D\rho(u)=\rho(u)D$.
\item (Multinomials.) If $\gamma$ has $K$ parts and degree $d<p^{eL}$, then $\operatorname{mult}(\gamma)=p^v\cdot c$ with $v\le(K-1)eL$ and $c$ an integer
prime to $p$, a unit of $\cO$. In particular $p^{c_0}/\operatorname{mult}(\gamma)\in\cO$ if $K\le k^2$.
\item (Duality.) Assume $n<q_R$. For $\beta\in\IVExp_n$ put $h_\beta=\prod_sp^{c_0}/\operatorname{mult}(\beta_{\cdot,s})$ and
$h'_\beta=\prod_s\operatorname{mult}(\beta_{\cdot,s})$. Then $h_\beta,h'_\beta\in\cO$, $h_\beta h'_\beta=p^{s_0}$ ($s_0=Lc_0$), and
$\operatorname{diag}(h)\rho(g^T)=\rho(g)^T\operatorname{diag}(h)$ for all $g\in\GL_k(R)$. Consequently, with $\langle x,y\rangle_h=\sum_\beta x_\beta h_\beta y_\beta$,
$\langle x,\rho(g^{-1})\varepsilon_\beta\rangle_h=h_\beta\,(\rho(g^{-T})x)_\beta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Induction on $j$, using that $y\equiv y'\pmod p$ implies $y^P\equiv y'^P\pmod p$. (b) For $x\in\mathfrak m_R$, $1-x^{q_R-1}$ is a unit and
$\tau_s(x)\tau_s(1-x^{q_R-1})=\tau_s(x)-\tau_s(x)^{q_R}\in p\cO$ by (a) with $j=L$. As $p\in\mathfrak m$, $\kappa$ has characteristic $p$; a unital map from the
field $\mathbb F_{q_R}$ is injective. (c) For even $s$, $(g_s)_{bc}=\tau_s(g_{bc})$; for odd $s$, $(g_s)_{bc}=\tau_s((g^{-1})_{cb})$ and $g^{-1}\in\IVP$; apply (b).
(d) In the letter $s$ put $D_s=\operatorname{diag}(\eta^{\delta_{b,s}})$, $\delta_{b,s}=1$ if $z_{b,s}$ is deep. Then $D=\bigotimes_s\IVSym^n(D_s)$ and
$D\rho(u)D^{-1}=\bigotimes_s\IVSym^n(D_su_sD_s^{-1})$ (over the fraction field). The entry $(b,c)$ of $D_su_sD_s^{-1}$ is $\eta^{\delta_{b,s}-\delta_{c,s}}(u_s)_{bc}$, which
is integral unless $\delta_{b,s}=0$, $\delta_{c,s}=1$; for even $s$ this means $b<\fr\le c$, for odd $s$ it means $c<\fr\le b$, and then
$(u_s)_{bc}\in p\cO=\eta^2\cO$ by (c). For $u\in\IVG$, $u_s$ is block diagonal and $D_s$ is scalar on each block.
(e) $\operatorname{mult}(\gamma)$ is a product of $K-1$ binomial coefficients $\binom{m}{j}$ with $m\le d$; by Legendre's formula (proved in the proof of \cref{IV:lem:expint}; \cite[Ch.~2, Exercise~6, p.~26]{IrelandRosen1990}; applied to the three factorials)
$v_p\binom mj=\sum_{i\ge1}(\lfloor m/p^i\rfloor-\lfloor j/p^i\rfloor-\lfloor(m-j)/p^i\rfloor)$, a sum of terms in $\{0,1\}$ that vanish for $p^i>m$, so
$v_p\binom mj<eL$. Integers prime to $p$ are units of the local ring $\cO$ because $p\in\mathfrak m$. (f) Integrality by (e) ($K=k\le k^2$,
$n<q_R=p^{eL}$). For a matrix $A$ and exponents $\alpha,\beta$ of degree $n$ in $k$ variables, comparing the coefficients of $x^\beta z^\alpha$ in
\[
\sum_\beta\operatorname{mult}(\beta)x^\beta\prod_b\Bigl(\sum_cA_{cb}z_c\Bigr)^{\beta_b}=\Bigl(\sum_{b,c}x_bA_{cb}z_c\Bigr)^n
=\sum_\alpha\operatorname{mult}(\alpha)z^\alpha\prod_c\Bigl(\sum_bA_{cb}x_b\Bigr)^{\alpha_c}
\]
gives $\operatorname{mult}(\beta)\IVSym^n(A)_{\alpha\beta}=\operatorname{mult}(\alpha)\IVSym^n(A^T)_{\beta\alpha}$. Since $(g^T)_s=(g_s)^T$ in both parities, taking the product over the
letters gives $h_\beta\rho(g^T)_{\beta\alpha}=h_\alpha\rho(g)_{\alpha\beta}$, which is the asserted identity. The last formula is
$x^T\operatorname{diag}(h)\rho(g^{-1})\varepsilon_\beta=x^T\rho(g^{-T})^T\operatorname{diag}(h)\varepsilon_\beta$, the identity applied to $g^{-T}$.
\end{proof}

\subsection{Gauss levels and the root lemma}\label{IV:subsec:A44root}
In this subsection $(R,A,\eta,\tau_s)$ is a Frobenius cycle in the slightly wider sense that $A$ is any commutative ring with $\eta\in A$,
$\eta^2=p$ and \eqref{IV:eq:A44frob} in $A$ (we use $A=\cO$, $A=\cO/\eta^{l+1}\cO$ and $A=\kappa$ with $\eta=0$).

\emph{Levels.} Let $\omega$ be real weights on a set of variables, $\omega\cdot\beta=\sum_v\omega_v\beta_v$. A polynomial $f=\sum_\beta f_\beta z^\beta$ over $A$
has \emph{level $\ge t$} (for $\omega$) if $\eta^{\lceil t-\omega\cdot\beta\rceil_+}\mid f_\beta$ for every $\beta$, where $x_+=\max(x,0)$ and $\eta^0=1$; write $f\in G_\omega(t)$.
When $\eta=0$ this says that every monomial of $f$ has weight $\ge t$. Sums of elements of level $\ge t$ have level $\ge t$; a product of
levels $\ge t,t'$ has level $\ge t+t'$, because $\lceil x\rceil_++\lceil y\rceil_+\ge\lceil x+y\rceil_+$; $\eta^m$ has level $m$. Consequently:

\emph{Substitution principle.} If an algebra map $\sigma$ sends each variable $z_v$ to an element of level $\ge\omega_v$ (for weights $\omega'$ on
the new variables), then $\sigma(G_\omega(t))\subset G_{\omega'}(t)$; if $\sigma'$ is another such map and $\sigma(z_v)-\sigma'(z_v)$ has level $\ge\omega_v+\epsilon$ for
all $v$, then $\sigma(f)-\sigma'(f)$ has level $\ge t+\epsilon$ for $f\in G_\omega(t)$ (expand $\prod\sigma(z_v)^{\beta_v}-\prod\sigma'(z_v)^{\beta_v}$ telescopically).

\emph{Roots and defects.} Fix rows $a\ne a'$ and let $H_{a,a'}\cong\mathrm{SL}_2(R)$ be the subgroup acting in the rows and columns $a,a'$ and
trivially elsewhere. In the letter $s$ put $Y_s=z_{a',s}$, $X_s=z_{a,s}$ if $s$ is even and $Y_s=z_{a,s}$, $X_s=z_{a',s}$ if $s$ is odd. The
\emph{defect at the letter $i$} along $(a,a')$ is the linear form $\IVdf_i(\beta)=\sum_v\IVdf_i(v)\beta_v$ with
\begin{equation}\label{IV:eq:A44defect}
\IVdf_i(Y_s)=\frac{P^{1+[s-1-i]}}{q_R-1},\qquad\IVdf_i(X_s)=-\frac{P^{[s-i]}}{q_R-1},\qquad\IVdf_i(z)=0\ \text{otherwise}.
\end{equation}
So $\IVdf_i(Y_i)=q_R/(q_R-1)$, $\IVdf_i(X_i)=-1/(q_R-1)$, and $\IVdf_i(Y_s)=-\IVdf_i(X_s)=P^{[s-i]}/(q_R-1)$ for $s\ne i$. For an exponent of degree at most $\Delta$
in each letter, $|\IVdf_i(\beta)|\le2\Delta$, because $(q_R+\sum_{d=1}^{L-1}P^d)/(q_R-1)\le2$.

\begin{lemma}[\NumberTag{ABS}\,\CombinatoricsTag{COMB}\enspace a Stepanov-type count]\label{IV:lem:A44stepanov}
Let $\tau\colon R\to A$ be a ring map, $A\neq0$, and $\Phi\in A[t]$ non-zero with $t^E\mid\Phi(t+\tau(x))$ for every $x\in R$. Then $E\,q_R\le\deg\Phi$.
\end{lemma}
\begin{proof}
Let $x_1,\dots,x_{q_R}$ represent $R/\mathfrak m_R$; the differences $\tau(x_j)-\tau(x_{j'})$ ($j\ne j'$) are units. The ideals $((t-\tau(x_j))^E)$ are pairwise
comaximal (if $u+v=1$ with $u,v$ in two comaximal ideals, $1=(u+v)^{2E-1}$ shows the $E$-th powers comaximal), so their intersection is
their product, which is generated by a monic polynomial of degree $Eq_R$ dividing $\Phi$. A non-zero multiple of a monic polynomial has
at least its degree.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace root lemma]\label{IV:lem:A44root}
Let $c$ be real weights on the variables with $\tfrac12\le c(Y_s)-c(X_s)\le1$ for all $s$. Let $f\in A[z]$, $\alpha$ an exponent and $l\ge0$ an
integer such that $g\cdot f\in G_c(l+c\cdot\alpha)$ for all $g\in H_{a,a'}$ and $\eta^{l+1}\nmid f_\alpha$. Then $\IVdf_i(\alpha)\le0$ for every letter $i$.
\end{lemma}
\begin{proof}
Fix $i$; write $P_s=P^{[s-i]}$, $q=q_R$, $\delta_s=c(Y_s)-c(X_s)$, $\rho=\delta_i/q$. Define weight vectors supported on the root variables by
$B(X_s)=qP_s$, $B(Y_s)=0$, $A(Y_i)=q$, $A(Y_s)=P_s$ ($s\ne i$), $A(X_s)=0$. Comparing coefficients with \eqref{IV:eq:A44defect},
\begin{equation}\label{IV:eq:A44AB}
(q-1)\IVdf_i(\alpha)=A\cdot\alpha-(B\cdot\alpha)/q,
\end{equation}
so we must show $q\,A\cdot\alpha\le B\cdot\alpha$. Note $\rho>0$, $q\rho=\delta_i\le1$, $P_s\rho\le P^{L-1}/q\le1/5$ and $qP_s\rho=P_s\delta_i\ge5/2$ for $s\ne i$.
Let $e_s=-1$ if $s$ and $i$ have the same parity and $e_s=1$ otherwise. Let $S_t$ be the substitution (with a new variable $t$) fixing the
variables outside the root and
\[
S_t\colon\ X_i\mapsto t^qX_i,\quad Y_i\mapsto X_i;\qquad X_s\mapsto t^{qP_s}X_s-e_st^{P_s}Y_s,\quad Y_s\mapsto Y_s-e_sX_s\quad(s\ne i),
\]
and $S^0_t$ the same with the terms $-e_st^{P_s}Y_s$ and $-e_sX_s$ omitted. Let $\mu$ merge $Y_i$ into $X_i$ on exponents. Then $S^0_t(z^\beta)=t^{B\cdot\beta}z^{\mu(\beta)}$,
and $\mu(\beta)=\mu(\alpha)$, $B\cdot\beta=B\cdot\alpha$ imply $\beta=\alpha$. Let $C_\alpha(t)\in A[t]$ be the coefficient of $z^{\mu(\alpha)}$ in $S_tf$.

\emph{Degree.} Give $t$ the weight $-\rho$ and $z_v$ the weight $\lambda_v=c_v+\rho B_v$. Each $S^0_t(z_v)$ is a monomial of weight exactly $c_v$
(for $Y_i$: $\lambda(X_i)=c(X_i)+q\rho=c(Y_i)$), and the omitted terms have weights $c(Y_s)-P_s\rho\ge c(X_s)+\frac3{10}$ and $c(X_s)+qP_s\rho\ge
c(Y_s)+\frac32$. By the substitution principle, with $b=l+c\cdot\alpha$ and $f\in G_c(b)$ (take $g=1$), $S_tf\in G(b)$ and $S_tf-S^0_tf\in G(b+\frac1{20})$.
Since $\lambda(X_i)=c(Y_i)$, $\lambda\cdot\mu(\alpha)=c\cdot\alpha+\rho B\cdot\alpha$, so the coefficient of $t^j$ in $C_\alpha$ is divisible by $\eta^{\lceil l+\rho(j-B\cdot\alpha)\rceil_+}$,
hence by $\eta^{l+1}$ for $j>B\cdot\alpha$; at $j=B\cdot\alpha$ it is $f_\alpha$ plus a multiple of $\eta^{\lceil l+1/20\rceil}=\eta^{l+1}$. Thus the image $\bar C_\alpha$ of
$C_\alpha$ in $\bar A[t]$, $\bar A=A/\eta^{l+1}A\neq0$, is non-zero of degree $\le B\cdot\alpha$.

\emph{Zeros.} For $r\in R$ put $r_s=\tau_s(r)$ and $E_j(t)=(t+r_i)^{P^j}-t^{P^j}-\tau_{i+j}(r)$; by \cref{IV:lem:A44basic}(a) and the divisibility of the
binomial coefficients of $P^j$, all coefficients of $E_j$ lie in $pA$. Let $g_r\in H_{a,a'}$ have the block $\begin{psmallmatrix}0&1\\-1&x\end{psmallmatrix}$ in the
rows and columns $(a,a')$, with $x=-r$ if $i$ is even and $x=r$ if $i$ is odd. A direct computation in both parities gives
$g_r\cdot X_s=\nu(X_s)Y_s$ and $g_r\cdot Y_s=\nu(Y_s)(X_s+e_sr_sY_s)$, where $\nu=-1$ on the row $a$ and $\nu=1$ on the row $a'$. Let $\Psi(z)=\nu(z)S_t(\mathrm{sw}(z))$,
$\mathrm{sw}$ exchanging $X_s$ and $Y_s$. Substituting gives, with $d=[s-i]$,
\[
\bigl[S_t(g_r\cdot X_s)\bigr]_{t\mapsto t+r_i}=\Psi(X_s),\qquad\bigl[S_t(g_r\cdot Y_s)\bigr]_{t\mapsto t+r_i}-\Psi(Y_s)=\nu(Y_s)\bigl(E_{L+d}(t)X_s-e_sE_d(t)Y_s\bigr)
\]
(for $s=i$, $E_0=0$ and $E_L(t)=(t+r_i)^q-t^q-r_i$). Now give $t$ the weight $+\rho$ and $z_v$ the weight $c_v-\rho A_v$. Then $\Psi(z)$ has level $\ge c(z)$
for every variable: $\Psi(X_i)=\nu X_i$, $\Psi(Y_i)=\nu t^qX_i$ of weight $c(X_i)+q\rho=c(Y_i)$, and for $s\ne i$ the terms of $\Psi(X_s)$ have weights
$c(Y_s)-P_s\rho\ge c(X_s)$ and $c(X_s)$, those of $\Psi(Y_s)$ have weights $c(X_s)+qP_s\rho\ge c(Y_s)$ and $c(Y_s)$. The error terms have coefficients in
$\eta^2A$ and weights $\ge c(X_s)$, resp.\ $\ge c(Y_s)-A(Y_s)\rho\ge c(Y_s)-1$, hence level $\ge c(Y_s)$. By the substitution principle the map
$z\mapsto[S_t(g_r\cdot z)]_{t\mapsto t+r_i}$ sends $G_c(b)$ into level $\ge b$; applied to $g_r^{-1}\cdot f\in G_c(b)$ it shows that $(S_tf)(t+r_i)$ has level $\ge b$.
For these weights $X_i$ and $Y_i$ both weigh $c(X_i)$, so the weight of $z^{\mu(\alpha)}$ is $c\cdot\alpha-\rho A\cdot\alpha$ and the coefficient of $t^j$ in
$C_\alpha(t+r_i)$ is divisible by $\eta^{\lceil l+\rho(A\cdot\alpha-j)\rceil_+}$, hence by $\eta^{l+1}$ for $j<A\cdot\alpha$. So $t^{A\cdot\alpha}\mid\bar C_\alpha(t+\tau_i(r))$ for every
$r\in R$.

By \cref{IV:lem:A44stepanov} over $\bar A$, $q\,A\cdot\alpha\le\deg\bar C_\alpha\le B\cdot\alpha$, and \eqref{IV:eq:A44AB} gives $\IVdf_i(\alpha)\le0$.
\end{proof}

\begin{corollary}[\NumberTag{LIN}\enspace large defect forces divisibility]\label{IV:cor:A44root}
Let $\omega$ be weights with $\omega(Y_s)-\omega(X_s)=1$ for all $s$, $v\in\R$, and $f$ with $g\cdot f\in G_\omega(v)$ for all $g\in H_{a,a'}$. Then
$f\in G_{\omega-\IVdf_i/3}(v)$ for every $i$.
\end{corollary}
\begin{proof}
Put $c=\omega-\IVdf_i/3$. By \eqref{IV:eq:A44defect}, $\IVdf_i(Y_s)-\IVdf_i(X_s)$ is $(q+1)/(q-1)\in(1,\frac32]$ for $s=i$ and $2P^{[s-i]}/(q-1)\le\frac12$ for $s\ne i$
(as $P\ge5$), so $c(Y_s)-c(X_s)\in[\frac12,1]$. Suppose $f\notin G_c(v)$. The set of triples $(\alpha,l,g)$ with $g\in H_{a,a'}$, $l\ge0$, $l+c\cdot\alpha<v$ and
$\eta^{l+1}\nmid(g\cdot f)_\alpha$ is non-empty (take $g=1$ and $l=\lceil v-c\cdot\alpha\rceil-1$ at a violating $\alpha$), and the values $l+c\cdot\alpha$ form a finite set (the
translates are homogeneous of the multidegree of $f$). Choose a triple minimising $l+c\cdot\alpha$. By minimality every translate of $g\cdot f$ lies in
$G_c(l+c\cdot\alpha)$, so \cref{IV:lem:A44root} gives $\IVdf_i(\alpha)\le0$, hence $l<v-\omega\cdot\alpha$ and $\eta^{l+1}\mid(g\cdot f)_\alpha$ by the hypothesis --- a contradiction.
\end{proof}
(The SL$_2$-trick with the auxiliary
polynomial $C_\alpha$ is a Stepanov-type count (proved above); the inequality is a Frobenius-twisted form of the Pieri
(interlacing) inequalities.)

\subsection{Forms of bounded defect}\label{IV:subsec:A44defect}
Here $K$ is a field of characteristic $p$ with ring maps $\bar\tau_s\colon R\to K$, $\bar\tau_{s+1}=\bar\tau_s^P$, alternating parities, as in
\cref{IV:lem:A44basic}(b); $\eta=0$. For $0\le b\le k-2$ write $\IVdf_{i;b}$ for the defect along the simple root $(b,b+1)$
(\eqref{IV:eq:A44defect} with $a=b$, $a'=b+1$); explicitly
\begin{equation}\label{IV:eq:A44dfb}
\IVdf_{i;b}(\beta)=\beta_{Y_i}+\frac1{q_R-1}\sum_s\epsilon_sP^{[s-i]}(\beta_{b+1,s}-\beta_{b,s}),\qquad Y_i=z_{b+1,i}\ (i\text{ even}),\ z_{b,i}\ (i\text{ odd}).
\end{equation}

\begin{lemma}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace the cone of Pieri inequalities]\label{IV:lem:A44cone}
Let $\mathcal C=\{\beta\in\R^{k\times L}:\IVdf_{i;b}(\beta)\le0\text{ for all }i,\ 0\le b\le k-2\}$ and, for $D\in\R^L$,
$\mathcal B(D)=\{\beta\ge0:D_s-1\le\sum_b\beta_{b,s}\le D_s\ \forall s\}$. Then
\[
F_k(q_R)\cdot\operatorname{vol}(\mathcal C\cap\mathcal B(D))=\operatorname{vol}(\mathcal B(D)),\qquad F_k(q)=\prod_{j=1}^k\frac{q^j-1}{q-1}.
\]
\end{lemma}
\begin{proof}
For a family $\sigma=(\sigma_s)$ of permutations of the rows let $(L_\sigma\nu)_{b,s}=\epsilon_s(P\nu_{b,s+1}-\nu_{\sigma_s(b),s})$. Up to sign, $L_\sigma$ is $P\cdot(\text{shift})-(\text{permutation})$; the
composite permutation of the index set has cycles of length $L\ell$, one for each cycle of length $\ell$ of $\pi_\sigma=\sigma_{L-1}\cdots\sigma_0$ (in a suitable
order), so $|\det L_\sigma|=\prod_{\text{cycles}}(P^{L\ell}-1)=\det(q-\pi_\sigma)>0$, where $\pi_\sigma$ also denotes its permutation matrix and $q=q_R$.

\emph{Telescoping.} For $\beta=L_1\nu$ and $u_s=\nu_{b+1,s}-\nu_{b,s}$ one has $\epsilon_s(\beta_{b+1,s}-\beta_{b,s})=Pu_{s+1}-u_s$ and
$\sum_sP^{[s-i]}(Pu_{s+1}-u_s)=(q-1)u_i$, so by \eqref{IV:eq:A44dfb} $\IVdf_{i;b}(L_1\nu)=P\nu_{b+1,i+1}-\nu_{b,i}$ ($i$ even), $=\nu_{b+1,i}-P\nu_{b,i+1}$ ($i$
odd). Hence $L_1\nu\in\mathcal C$ iff $\nu$ is \emph{interlacing}: $P\nu_{b+1,s+1}\le\nu_{b,s}$ ($s$ even), $\nu_{b+1,s}\le P\nu_{b,s+1}$ ($s$ odd).

\emph{Signed count.} Fix $\nu$ outside finitely many hyperplanes and let $M_s(c,b)=\mathbf 1\{\epsilon_s(P\nu_{b,s+1}-\nu_{c,s})>0\}$. Expanding,
$\prod_s\det M_s=\sum_\sigma\operatorname{sgn}(\pi_\sigma)\mathbf 1\{L_\sigma\nu>0\}$. Sort the entries of $\nu$ in each letter decreasingly; the sign changes cancel, since each
sorting permutation acts on the rows of one $M_s$ and on the columns of another. For decreasing $x_0>\dots>x_{k-1}$ and $y_0>\dots>y_{k-1}$ the
matrix $(\mathbf 1\{x_b>y_c\})$ has rows that are indicators of final segments; its determinant is $1$ if $x_0>y_0\ge x_1>y_1\ge\cdots\ge x_{k-1}>y_{k-1}$
and $0$ otherwise (two equal rows or a zero row otherwise); likewise for $(\mathbf 1\{y_c>x_b\})$. Hence $\prod_s\det M_s=1$ iff the sorted $\nu'$
satisfies $L_1\nu'>0$ and $L_1\nu'\in\mathcal C$. These two conditions force strict decrease in each letter (e.g.\ for even $s$,
$\nu_{b,s}\ge P\nu_{b+1,s+1}>\nu_{b+1,s}$), so only the sorted arrangement can satisfy them:
\[
\sum_{\tau}\mathbf 1\{L_1(\nu\circ\tau)\in\mathcal C,\ L_1(\nu\circ\tau)>0\}=\sum_\sigma\operatorname{sgn}(\pi_\sigma)\,\mathbf 1\{L_\sigma\nu>0\},
\]
$\tau$ running over the $(k!)^L$ rearrangements within letters. The letter sums $\sum_b(L_\sigma\nu)_{b,s}$ do not depend on $\sigma$ or $\tau$. Multiply by
the indicator that they lie in $[D_s-1,D_s]$, integrate, and change variables $\beta=L_\sigma\nu$:
\[
\frac{(k!)^L}{\det(q-1)}\operatorname{vol}(\mathcal C\cap\mathcal B(D))=\operatorname{vol}(\mathcal B(D))\sum_\sigma\frac{\operatorname{sgn}\pi_\sigma}{\det(q-\pi_\sigma)}.
\]
Each $\pi\in S_k$ is $\pi_\sigma$ for $(k!)^{L-1}$ families, so $\operatorname{vol}(\mathcal C\cap\mathcal B(D))=c(k,q)\operatorname{vol}(\mathcal B(D))$ with
$c(k,q)=\frac{(q-1)^k}{k!}\sum_{\pi\in S_k}\operatorname{sgn}\pi/\det(q-\pi)$, independent of $L$, $P$ and the parities.

\emph{Evaluation.} The argument used only $P>1$; run it with one letter, even, and $P=q$. Then the cone is $\{q\beta_{b+1}\le\beta_b\}$, and the map
$\beta_b\mapsto d_b(\beta_b-q\beta_{b+1})$ ($\beta_k=0$, $d_b=1+q+\dots+q^b$) is triangular with determinant $F_k(q)$, maps the cone $\cap\{\beta\ge0\}$ onto
$\R_{\ge0}^k$ and preserves $\sum_b\beta_b$ (as $d_b-qd_{b-1}=1$). So $c(k,q)=F_k(q)^{-1}$.
\end{proof}
 For $q$ replaced by $1$ the cone is the classical
Gelfand--Tsetlin cone and $F_k(1)=k!$; the $q$-deformation is what makes the share of one flag exactly $1/\#\{\text{flags}\}$.

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace forms of bounded defect]\label{IV:prop:A44defect}
Let $1\le\fr<k$ and let $\IVdf_i$ be the defect along $(\fr-1,\fr)$. Let $n,t\ge1$ be integers and $0<\theta\le1$ with $t\ge2(k+1)$ and
$8LktP^{2\fr}\le\theta n$. Let $S\subset K^{\IVExp_n}$ be the space of $F$ such that $(\rho(g)F)_\beta=0$ for all $g\in\IVG$ and all $\beta$ with $\IVdf_i(\beta)>3t$
for some $i$. Then $[\GL_k(R):\IVP]\cdot\dim S\le(1+\theta)\,d_n$.
\end{proposition}
\begin{proof}
\emph{Least terms.} Give $z_{b,s}$ the height $\epsilon_sb$. Let $I^-\subset\GL_k(R)$ be the matrices that are lower triangular modulo $\mathfrak m_R$ and fix
representatives $x$ of $(I^-\cap\IVG)\backslash\IVG$; their number is $R_{\mathrm{fl}}=[\IVG:I^-\cap\IVG]$. For $y\in I^-$, $y\cdot z_{b,s}$ is a non-zero multiple of
$z_{b,s}$ plus variables of larger height ($\bar\tau_s$ kills $\mathfrak m_R$). Let $0\ne F'$ be any polynomial over $K$ and let $\alpha$ be the exponent of a non-zero
term of least height $H$ among all $\IVG$-translates of $F'$, in the translate by $yx$. Then $(x\cdot F')_\alpha\ne0$, and for each root $(b,b+1)$ inside one
block ($b\ne\fr-1$) all $H_{b,b+1}$-translates of $x\cdot F'$ (which are $\IVG$-translates of $F'$) have no term of height $<H$. Heights rise by $1$ from
$X_s$ to $Y_s$ along every simple root, so \cref{IV:lem:A44root} (with $A=K$, $\eta=0$, $l=0$) gives $\IVdf_{i;b}(\alpha)\le0$ for all $i$ and all
$b\ne\fr-1$.

\emph{Packing.} Let $m=q_R^j$. For $u\in\{0,\dots,m-1\}^{k\times L}$ let $\gamma(u)_{b,s}=u_{b,s}+m\,\mathbf 1\{b=\fr-1\}\,(k-\lfloor\sum_cu_{c,s}/m\rfloor)$. For a family
$(f_u)\in S^{m^{kL}}$ put $F'=\sum_uf_u(z^m)z^{\gamma(u)}$ ($f_u$ read as a polynomial). The map $(f_u)\mapsto F'$ is injective (residues of exponents modulo $m$
separate the $u$). Its degree in each letter lies in $[m(n+k),m(n+k+1))$. Since the entries of $g_s$ lie in the image of $\mathbb F_{q_R}$ and $m$ is a
power of $q_R$, $g\cdot f_u(z^m)=(g\cdot f_u)(z^m)$. Hence a non-zero coefficient of $g\cdot F'$ ($g\in\IVG$) sits at $\alpha=m\delta+\xi$ with $\delta$ in the support
of $g\cdot f_u$ (so $\IVdf_i(\delta)\le3t$) and $\xi$ of degree $<m(k+1)$ in each letter (so $|\IVdf_i(\xi)|\le2m(k+1)$): $\IVdf_i(\alpha)\le3mt+2m(k+1)\le4mt$.

\emph{Shift.} Let $\mu_b=P^{2(\fr-1-b)}$ for $b<\fr$, $\mu_b=0$ for $b\ge\fr$, $\nu_{b,s}=\mu_b$ ($s$ even), $P\mu_b$ ($s$ odd), and $\sigma=L_1\nu$: $\sigma_{b,s}=(P^2-1)\mu_b$
for even $s$, $0$ for odd $s$; $\sum_b\sigma_{b,s}\le P^{2\fr}-1$. By the telescoping formula, $\IVdf_{i;b}(\sigma)\le0$ for all $b$ and $\IVdf_{i;\fr-1}(\sigma)\le-1$.
For $(f_u)\ne0$ and the least term $\alpha$ of $F'$ (at the representative $x$), $y:=4t\sigma+\alpha/m\in\mathcal C\cap\mathcal B(D)\cap m^{-1}\Z^{k\times L}$ with
$D_s=n+k+1+4t\sum_b\sigma_{b,s}\in[1,n+4tP^{2\fr}]$ (as $k+1\le4t$). So the linear map sending $(f_u)$ to the coefficients of $x\cdot F'$ at $m(y-4t\sigma)$,
over all $x$ and all lattice points $y$ of $\mathcal C\cap\mathcal B(D)$, is injective:
$m^{kL}\dim S\le R_{\mathrm{fl}}\cdot\#(\mathcal C\cap\mathcal B(D)\cap m^{-1}\Z^{k\times L})$. The set is bounded and convex, so letting $j\to\infty$,
$\dim S\le R_{\mathrm{fl}}\operatorname{vol}(\mathcal C\cap\mathcal B(D))$.

\emph{Flags.} Reduction $\GL_k(R)\to\GL_k(\mathbb F_{q_R})$ is onto with kernel in $\IVP\cap I^-$, so $[\GL_k(R):\IVP]\cdot R_{\mathrm{fl}}$ is the number of
complete flags in $\mathbb F_{q_R}^k$, $F_k(q_R)$. By \cref{IV:lem:A44cone}, $[\GL_k(R):\IVP]\dim S\le\operatorname{vol}(\mathcal B(D))$. Finally
$\operatorname{vol}\{\beta\in\R^k_{\ge0}:\sum\beta_b\in[D-1,D]\}=(D^k-(D-1)^k)/k!\le D^{k-1}/(k-1)!$, so with $E=4tP^{2\fr}$ and $x=L(k-1)E/n\le\theta/2\le\frac12$,
\[
\operatorname{vol}(\mathcal B(D))\le\Bigl(\frac{(n+E)^{k-1}}{(k-1)!}\Bigr)^L\le e^x\Bigl(\frac{n^{k-1}}{(k-1)!}\Bigr)^L\le(1+2x)\binom{n+k-1}{k-1}^L\le(1+\theta)d_n.\qedhere
\]
\end{proof}

\subsection{Deep forms}\label{IV:subsec:A44deep}
As in \cref{IV:subsec:A44defect}, $K$ is a field of characteristic $p$ with an exact Frobenius cycle $\bar\tau_s\colon R\to K$. For $j\ge0$ let $V_j\subset K^{\IVExp_n}$
be the space of forms all of whose $\GL_k(R)$-translates have zero coefficients at all exponents of depth $<j$.

\begin{lemma}[\CombinatoricsTag{COMB}\enspace weighted multiplicity count]\label{IV:lem:A44mult}
Let $\mathbb L$ be a field, $Z_v$ ($v\in\mathcal V$) finitely many variables with positive integers $\kappa_v$, and let the \emph{cost} of $Z^\delta$ be
$\sum_v\delta_v/\kappa_v$. Let $\mathcal Z\subset\mathbb L^{\mathcal V}$ be a finite set with $\#\mathcal Z\ge\prod_v\kappa_v$, and assume that for each $v$ there is a polynomial
$g_v$ whose monomials all have cost $<1$ and with $g_v(\xi)=\xi_v^{\kappa_v}$ for $\xi\in\mathcal Z$. If $F\ne0$ vanishes to order $\ge j$ at every point of $\mathcal Z$, then
$F$ has a monomial of cost $\ge j$.
\end{lemma}
\begin{proof}
For $j=0$ there is nothing to prove. Put $\psi_v=Z_v^{\kappa_v}-g_v$. Rewriting $Z_v^{\kappa_v}=\psi_v+g_v$ repeatedly expresses every polynomial as a
combination of products $Z^\delta\psi^\gamma$ with $0\le\delta_v<\kappa_v$; each step strictly lowers the cost of the $Z$-part (costs lie in a discrete set),
and never raises $|\gamma|+\operatorname{cost}(\delta)$. Let $I_j=\bigcap_{\xi\in\mathcal Z}\mathfrak m_\xi^j$. Products with $|\gamma|\ge j$ lie in $I_j$, so the
$\prod_v\kappa_v\cdot\binom{j-1+\#\mathcal V}{\#\mathcal V}$ products with $|\gamma|<j$ span $\mathbb L[Z]/I_j$, whose dimension is $\#\mathcal Z\binom{j-1+\#\mathcal V}{\#\mathcal V}$ by the Chinese
remainder theorem. Hence they are linearly independent modulo $I_j$. If all monomials of $F$ had cost $<j$, the rewriting would express $F$ by
products with $|\gamma|<j$ only, and $F\in I_j$ would force $F=0$.
\end{proof}
The reduction modulo the polynomials $\psi_v$ is the device of Alon's Combinatorial Nullstellensatz \cite{AlonNullstellensatz};
the weighted form with multiplicities used here is proved above).

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace deep forms]\label{IV:lem:A44deep}
Let $1\le\fr$, $2\fr\le k$. For every $M\ge0$, $\sum_{j=1}^M\dim_KV_j\le\IVcdiv\,d_n$, $\IVcdiv=Ln(P^{-2\fr}+\fr^2/(kP))$.
\end{lemma}
\begin{proof}
Write $k=2\fr+m'$. Let $t_{b,s}$ be independent indeterminates for the shallow variables, $\mathbb L=K(t)$, and let $\phi\colon K[z]\to\mathbb L[Z]$ substitute
$t_{b,s}$ for each shallow $z_{b,s}$ and a variable $Z_{b,s}$ for each deep one; $\phi$ is injective. Let
$T=\{(a,a+\fr):a<\fr\}\cup\{(a,c):a<\fr\le2\fr\le c<k\}$, $\#T=\fr(m'+1)$. For $y\in\mathbb F_{q_R}^T$ let $A(y)\in M_k(R)$ lift $y$ on $T$ and vanish elsewhere;
its non-zero entries are in rows $<\fr$ and columns $\ge\fr$, so $A(y)^2=0$ and $g(y)=1+A(y)$ has inverse $1-A(y)$. A direct computation shows that
$\phi(g(y)^{-1}\cdot z)=Z_{b,s}-\xi_{b,s}(y)$ for a deep variable and $=t_{b,s}$ for a shallow one, where
\[
\xi_{b,s}(y)=\sum_{(a,b)\in T}t_{a,s}\bar\tau_s(y_{a,b})\ \ (s\text{ even},\ b\ge\fr),\qquad\xi_{b,s}(y)=-\sum_{(b,c)\in T}t_{c,s}\bar\tau_s(y_{b,c})\ \ (s\text{ odd},\ b<\fr).
\]
If $f\in V_j$, then $f=g(y)^{-1}\cdot(g(y)\cdot f)$ and every monomial of $g(y)\cdot f$ has at least $j$ deep factors, so $\phi(f)$ vanishes to order $j$ at
every point $\xi(y)$.

Give the deep variable $Z_{b,s}$ the integer $\kappa_{b,s}=P^{2\fr}$ if $b\ge2\fr$ and $P$ if $b<2\fr$. Each row is deep at exactly $L/2$ letters, so
$\prod\kappa=P^{\fr m'L}P^{\fr L}=q_R^{\fr(m'+1)}=\#\mathbb F_{q_R}^T$. We show that for every letter $i$ and $(a,c)\in T$ the function $y\mapsto\bar\tau_i(y_{a,c})$ on the
points is a polynomial of cost $<1$ in $Z$. (i) $c\ge2\fr$: for $u<\fr$ choose $j_u\in\{2u,2u+1\}$ with $i-j_u$ even; then
$\xi_{c,i-j_u}^{P^{j_u}}=\sum_{a<\fr}t_{a,i-j_u}^{P^{j_u}}\bar\tau_i(y_{a,c})$ (characteristic $p$ and $\bar\tau_{s+j}=\bar\tau_s^{P^j}$). The matrix
$(t_{a,i-j_u}^{P^{j_u}})_{u,a}$ is invertible over $\mathbb L$: in its determinant the exponent $P^{j_u}$ of the variables of row $a$ determines $u=\pi(a)$, so distinct
permutations give distinct monomials. Solving expresses $\bar\tau_i(y_{a,c})$ linearly in the $Z_{c,i-j_u}^{P^{j_u}}$, of cost $P^{j_u}/P^{2\fr}<1$. (ii) $c=a+\fr$: for even
$i$, $\xi_{a+\fr,i}=t_{a,i}\bar\tau_i(y_{a,a+\fr})$; for odd $i$, $\xi_{a,i}=-t_{a+\fr,i}\bar\tau_i(y_{a,a+\fr})-\sum_{c\ge2\fr}t_{c,i}\bar\tau_i(y_{a,c})$ and the tail is known by
(i); the new variable has cost $1/P$. In particular $y\mapsto\xi(y)$ is injective ($\bar\tau_i$ is injective on $\mathbb F_{q_R}$), and for a deep $v=(b,s)$ with
$\kappa_v=P^l$, $\xi_v^{\kappa_v}$ is a linear combination of the functions $\bar\tau_{s+l}(y_{a,c})$, hence a polynomial of cost $<1$. \Cref{IV:lem:A44mult} applies:
for $0\ne f\in V_j$, $\phi(f)$ has a monomial $Z^\delta$ of cost $\ge j$, so $f$ has a non-zero coefficient at some $\beta$ whose deep part is $\delta$ and
\[
C(\beta):=\sum_{\text{deep},\,b<2\fr}\beta_{b,s}/P+\sum_{\text{deep},\,b\ge2\fr}\beta_{b,s}/P^{2\fr}\ge j.
\]
Hence $\dim V_j\le\#\{\beta:C(\beta)\ge j\}$ and $\sum_{j=1}^M\dim V_j\le\sum_\beta C(\beta)$. By symmetry $\sum_{\beta\in\IVExp_n}\beta_{b,s}=d_nn/k$, so
$\sum_\beta C(\beta)=\frac{d_nn}k\cdot\frac L2\bigl(\frac{2\fr}P+\frac{m'}{P^{2\fr}}\bigr)\le d_nLn\bigl(\frac{\fr}{kP}+\frac1{2P^{2\fr}}\bigr)\le\IVcdiv\,d_n$.
\end{proof}

\subsection{The averaging operator}\label{IV:subsec:A44average}
Back over $\cO$. Throughout, $\IVdf_i$ is the defect along the root $(\fr-1,\fr)$ between the two blocks, $\zeta_b=\mathbf 1\{b=\fr\}-\mathbf 1\{b=\fr-1\}$,
$h=L/2$, and the size condition $Lk(h+2)n+n+k<P^h$ of \cref{IV:lem:A44num}(ii) holds. The \emph{all-edge module} is
\[
\mathcal A=\bigl\{x\in\cO^{\IVExp_n}:\ \exists m\ge0,\ F\in\cO^{\IVExp_n}\text{ with }\eta^mx=DF\text{ and }\eta^m\mid(D\rho(g)F)_\beta\ \forall g\in\GL_k(R),\ \beta\bigr\}.
\]
($x$ lies in the halfway lattices of all edges from the origin, \cref{IV:rem:A44meaning}.) It contains $D\cO^{\IVExp_n}$ (take $m=0$).

\begin{lemma}[\NumberTag{LIN}\enspace all-edge vectors at large defect]\label{IV:lem:A44alledge}
Let $x\in\mathcal A$, $g\in\IVG$, $j\ge0$ and $\IVdf_i(\beta)\ge3j$ for some $i$. Then $\eta^j\mid(\rho(g)x)_\beta$ and $\eta^j\mid\langle x,\rho(g^{-1})\varepsilon_\beta\rangle_h$.
\end{lemma}
\begin{proof}
Let $\eta^mx=DF$ as in the definition. For every $g'\in\GL_k(R)$ and $\gamma$, $\eta^m\mid\eta^{\IVdp(\gamma)}(\rho(g')F)_\gamma$, so (cancelling in the domain $\cO$)
$\rho(g')F\in G_{\IVdp}(m)$. Along the root $(\fr-1,\fr)$ the depth rises by $1$ from $X_s$ to $Y_s$ in every letter, and the $H_{\fr-1,\fr}$-translates of
$\rho(g)F$ are translates of $F$; by \cref{IV:cor:A44root}, $\rho(g)F\in G_{\IVdp-\IVdf_i/3}(m)$. Hence $\eta^{\IVdp(\beta)}(\rho(g)F)_\beta$ is divisible by $\eta^{m+j}$: if
$m-\IVdp(\beta)+\IVdf_i(\beta)/3\ge0$ by the level, otherwise because $\IVdp(\beta)>m+j$. As $g\in\IVG$, $D\rho(g)F=\rho(g)DF=\eta^m\rho(g)x$ (\cref{IV:lem:A44basic}(d)),
so $\eta^{m+j}\mid\eta^m(\rho(g)x)_\beta$. The second claim follows from $\langle x,\rho(g^{-1})\varepsilon_\beta\rangle_h=h_\beta(\rho(g^{-T})x)_\beta$ and $g^{-T}\in\IVG$.
\end{proof}

\emph{Invariant averages.} Let $X=(X_{bc})$ be a generic $k\times k$ matrix, $\tau\colon R\to\cO$ one of the letters, and for $g\in\IVG$ let
$C_g\psi(X)=\psi(\tau(g)^{-1}X\tau(g))$ on $\cO[X]$. The \emph{row weight} of a monomial $X^\nu$ is $\mathrm{rw}(\nu)=\sum_{b,c}\nu_{bc}\zeta_b$, its column weight
$\mathrm{cw}(\nu)=\sum\nu_{bc}\zeta_c$; for $T\in\R$ it is \emph{bad} if $\mathrm{rw}(\nu)>T$.

\begin{lemma}[\AnalysisTag{REP}\enspace group points span the Schur algebra; invariant averages]\label{IV:lem:A44schur}
Let $D_0\ge0$ with $D_0+k<q_R$ and $D_0<p^{eL}$, and $T\in\R$. There is an $\cO$-linear form $I$ on $\cO[X]$ such that
\begin{enumerate}[label=(\roman*)]
\item $I(C_g\psi)=I(\psi)$ for $g\in\IVG$; consequently $I(X^\nu)=0$ if $\mathrm{rw}(\nu)\ne\mathrm{cw}(\nu)$;
\item $I(X^\nu)=0$ for bad $\nu$;
\item if $J_0\subset\cO$ is an ideal, $\deg\psi\le D_0$, and every bad coefficient of every $C_g\psi$ ($g\in\IVG$) lies in $J_0$, then $I(\psi)\equiv p^{c_0}\psi(1)\pmod{J_0}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The second claim of (i).} $1+p\in R^\times$; for $g=\operatorname{diag}((1+p)^{\zeta_b})\in\IVG$, $C_gX^\nu=(1+p)^{\mathrm{cw}(\nu)-\mathrm{rw}(\nu)}X^\nu$, and $1+p$ is not a root of
unity in $\cO$.

\emph{Construction in degree $d\le D_0$.} Let $V_d=(\cO^k)^{\otimes d}$ with basis $e_{\mathbf J}$, $\mathbf J\in\{0,\dots,k-1\}^d$. For a monomial $X^\nu$ of degree $d$ put
$\gamma_\nu=p^{c_0}/\operatorname{mult}(\nu)\in\cO$ (\cref{IV:lem:A44basic}(e), $k^2$ parts, $d<p^{eL}$) and let $T_d(X^\nu)\in\operatorname{End}(V_d)$ have entry $\gamma_\nu$ at
$(\mathbf I,\mathbf J)$ if $\sum_\ell[(J_\ell,I_\ell)]=\nu$ and every pair $(J_\ell,I_\ell)$ lies in one block, and $0$ otherwise; extend linearly to forms of degree $d$.
Equivalently $T_d(\psi)_{\mathbf I\mathbf J}=\langle\psi,B_d(X)_{\mathbf I\mathbf J}\rangle_\gamma$ with $B_d(X)=(X_{\mathrm{blk}}^T)^{\otimes d}$ ($X_{\mathrm{blk}}$: off-block entries replaced by
$0$) and the diagonal pairing $\langle X^\nu,X^{\nu}\rangle_\gamma=\gamma_\nu$. By the identity in the proof of \cref{IV:lem:A44basic}(f) (for $k^2$ variables),
substitution by a linear map and by its transpose are adjoint for $\langle\,,\rangle_\gamma$; the transpose of $X\mapsto A^{-1}XA$ for the trace form is
$Y\mapsto A^{-T}YA^T$, and for block diagonal $A=\tau(g)$ one gets $B_d(A^{-T}XA^T)=A^{\otimes d}B_d(X)A^{-\otimes d}$. Hence
\begin{equation}\label{IV:eq:A44Tconj}
T_d(C_g\psi)=A^{\otimes d}\,T_d(\psi)\,A^{-\otimes d}\qquad(g\in\IVG,\ A=\tau(g)).
\end{equation}
The trace: only diagonal $\nu$ contribute, each from $\operatorname{mult}(\nu)$ words, so $\operatorname{tr}_{V_d}T_d(\psi)=p^{c_0}\psi_d(1)$, $\psi_d$ the degree-$d$ part.

\emph{Spanning.} Let $S_d\subset\operatorname{End}(V_d)$ be the $\cO$-span of the coefficient matrices of $B_d$. It contains $A^{\otimes d}=B_d(A^T)$ for $A=\tau(g)$, $g\in\IVG$. We claim
these span $S_d$. Let $\mathcal Q$ be the quotient; it is finitely generated, so by Nakayama it suffices that every $\kappa$-linear $\lambda\colon S_d\to\kappa$
killing all $A^{\otimes d}$ is $0$. Let $f(X)=\sum_\nu\lambda(E_\nu)X^\nu\in\kappa[X_{\mathrm{blk}}]$ ($E_\nu$ the coefficient matrices), homogeneous of degree $d$. It vanishes at
all invertible block diagonal matrices over $\bar\tau(\mathbb F_{q_R})$ (reduction $\IVG\to\IVG(\mathbb F_{q_R})$ is onto). If $\delta$ is the product of the two block
determinants, $\delta f$ vanishes at all block diagonal matrices over the field $\bar\tau(\mathbb F_{q_R})$ of $q_R$ elements and has degree $d+k<q_R$ in each
variable, so $\delta f=0$, $f=0$, $\lambda=0$. Thus $S_d$ is the span of group points; in particular it is a subalgebra stable under $A^{\pm\otimes d}$.

\emph{The form.} Let $U_d=\sum_{\mathbf J\text{ high}}S_de_{\mathbf J}$, where $\mathbf J$ is high if $\sum_\ell\zeta_{J_\ell}>T$; it is finitely generated, torsion free, hence free (valuation
domain), and stable under $S_d$. Put $I_d(\psi)=\operatorname{tr}_{V_d}T_d(\psi)-\operatorname{tr}_{U_d}(T_d(\psi)|_{U_d})$ and $I=\sum_{d\le D_0}I_d\circ(\text{degree-$d$ part})$.
(i) follows from \eqref{IV:eq:A44Tconj}. (ii): the row weight of $\nu$ equals $\sum_\ell\zeta_{J_\ell}$ for every column $\mathbf J$ in which $T_d(X^\nu)$ is non-zero, so for bad
$\nu$ the image of $T_d(X^\nu)=\gamma_\nu E_\nu$ lies in $U_d$, and the two traces agree (extend a basis of $U_d\otimes\mathrm{Frac}\,\cO$). (iii): for high
$\mathbf J$, $T_d(\psi)e_{\mathbf J}=\sum_\nu\psi_\nu T_d(X^\nu)e_{\mathbf J}$ involves only bad $\nu$, so it lies in $J_0U_d$; by \eqref{IV:eq:A44Tconj},
$T_d(\psi)A^{\otimes d}e_{\mathbf J}=A^{\otimes d}T_d(C_{g^{-1}}\psi)e_{\mathbf J}\in J_0U_d$, and these vectors span $U_d$. So $T_d(\psi)U_d\subset J_0U_d$, its trace on $U_d$ lies in $J_0$,
and $I_d(\psi)\equiv p^{c_0}\psi_d(1)$.
\end{proof}
 Over an infinite field the group algebra of $\GL_n$ spans the Schur algebra \cite[(2.4b)(i), p.~24]{Green1980}; that statement does not cover finite fields, and we need the version for a finite general linear group with $q$ large compared with $d$, and for a Levi subgroup over a local ring, so we gave
the short proof (Green's argument, that a non-zero polynomial of degree $d$ does not vanish on all of the group, is the idea used above).

\emph{The Frobenius polynomial matrix.} Take independent generic matrices $X_j$, $j\in\Z/L$ (``copies''), and for $s\in\Z/L$, $0\le d\le h$ the factor
$U_{s,d}=X_{s-d}^{[P^d]}$ (entrywise power). For $g\in\IVG$ and $G_j=\tau_j(g)$ let $C_g$ act on all copies ($X_j\mapsto G_j^{-1}X_jG_j$), and define the
\emph{framed} factors $U^g_{s,d}=G_s\,(G_{s-d}^{-1}X_{s-d}G_{s-d})^{[P^d]}\,G_s^{-1}$. For a family of factors $U$ let $\Lambda_s(U)$ be the $k\times k$ matrix whose row
$b$ is the row $b$ of $U_{s,m-1}\cdots U_{s,0}$ (for even $s$), resp.\ of $\operatorname{adj}(U_{s,m-1}\cdots U_{s,0})^T$ (for odd $s$), where $m=h+1$ if $z_{b,s}$ is deep and
$m=h$ otherwise, and put $\mathcal S(U)=\bigotimes_s\IVSym^n(\Lambda_s(U))$, a matrix over $\cO[X_0,\dots,X_{L-1}]$ indexed by $\IVExp_n$. Write $\mathcal S=\mathcal S(U)$,
$\mathcal S^g=\mathcal S(U^g)$.

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace frame change and levels]\label{IV:lem:A44frame}
The frame satisfies the following identities.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal S|_{X_j=1}=1$, and $\mathcal S(C_gX)=\rho(g)^{-1}\mathcal S^g\rho(g)$ for $g\in\IVG$.
\item Fix a copy $i$ and give the entry $X_{j,b,c}$ the weight $\Omega_i(j,b,c)=\zeta_b/P^h$ if $j=i$ and $P^{[j-i]}(\zeta_b-\zeta_c)/(q_RP^h)$ if $j\ne i$. If the coefficient
of a monomial $X^\nu$ in an entry of the row $\beta$ of $\mathcal S^g$ is not divisible by $\eta^c$ ($c\ge1$), then $|\IVdf_{i+h}(\beta)-\Omega_i\cdot\nu|\le3kc$.
\item The entries of $\mathcal S$ have degree $\le D_0:=Lnk(h+2)P^h$ in each copy.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) At $X_j=1$ every product and every cofactor matrix is $1$. Products of framed factors telescope: $U^g_{s,m-1}\cdots U^g_{s,0}=G_s\,\Pi_s(C_gX)\,G_s^{-1}$,
$\Pi_s$ the unframed product; and $\operatorname{adj}(GMG^{-1})^T=G^{-T}\operatorname{adj}(M)^TG^T$. Row selection commutes with conjugation by the block diagonal $G_s$ (deep rows of
a letter form one block). Since $g_s=G_s$ for even and $G_s^{-T}$ for odd $s$, $\Lambda_s(U^g)=g_s\Lambda_s(U(C_gX))g_s^{-1}$, and $\IVSym^n$ is multiplicative.

(b) Fix $\epsilon\in\{\pm\frac12\}$ and use levels for the weights $\epsilon\Omega_i$. \emph{Factors:} modulo $p$, $(G^{-1}XG)^{[P^d]}\equiv(G^{-1})^{[P^d]}X^{[P^d]}G^{[P^d]}$ and
$G_{s-d}^{[P^d]}\equiv G_s$ (\cref{IV:lem:A44basic}(a)), so $U^g_{s,d}\equiv X_{s-d}^{[P^d]}$ entrywise modulo $\eta^2$. The main monomial $X_{s-d,b,c}^{P^d}$ has weight
$\epsilon P^d\Omega_i(s-d,b,c)$, every monomial of the entry has weight $\ge-1$ ($|\Omega_i|\le2/P^h$, degree $P^d\le P^h$), and the target has absolute value $\le1$; so the entry
$(U^g_{s,d})_{bc}$ has level $\ge\epsilon P^d\Omega_i(s-d,b,c)$. \emph{Potentials:} put $t_s(d,b)=\epsilon\zeta_bP^{d+[s-d-i]}/(q_RP^h)$ and $u=1/(2P^h)$. Then
$|t_s(0,b)|\le u$, $\sum_bt_s(d,b)=0$, and $\epsilon P^d\Omega_i(s-d,b,c)\ge t_s(d+1,b)-t_s(d,c)-u$ (with equality without $u$ if $s-d\ne i$; if $s-d=i$ the difference is
$-\epsilon\zeta_cP^d/(q_RP^h)$). Along a product of $m\le h+1$ factors the potentials telescope: the entry $(b,c)$ has level $\ge t_s(m,b)-(h+2)u$. A term of the cofactor
$(b,c)$ is a product over the rows $v\ne b$, so (using $\sum_vt_s=0$) it has level $\ge-t_s(m,b)-k(h+2)u$. With $m=h+\mathbf 1\{\text{deep}\}$ one checks on the four
rows $\fr-1,\fr$ of even and odd letters that $\pm t_s(m,b)=\epsilon(1-1/q_R)\IVdf_{i+h}(z_{b,s})$ (sign $+$ for even $s$, $-$ for odd $s$; both sides vanish on other rows).
Thus every entry in the row $b$ of $\Lambda_s(U^g)$ has level $\ge\epsilon(1-q_R^{-1})\IVdf_{i+h}(z_{b,s})-k(h+2)u$, and since an entry in the row $\beta$ of $\IVSym^n$ is
a sum of products of entries from the rows listed by $\beta$, the row $\beta$ of $\mathcal S^g$ has level $\ge\epsilon(1-q_R^{-1})\IVdf_{i+h}(\beta)-\mathcal L$ with
$\mathcal L=Lnk(h+2)/(2P^h)\le\frac12$. If $\eta^c\nmid$ the coefficient of $X^\nu$, both choices of $\epsilon$ give $|(1-q_R^{-1})\IVdf_{i+h}(\beta)-\Omega_i\cdot\nu|\le2c-1$; as
$|\IVdf(\beta)|\le2n\le q_R$, $|\IVdf_{i+h}(\beta)-\Omega_i\cdot\nu|\le2c\le3kc$.

(c) A product of $\le h+1$ factors has degree $\le(h+1)P^h$ in each copy, a cofactor $\le(k-1)(h+1)P^h$, and $\IVSym^n$ over $L$ letters multiplies by $\le Ln$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace the averaging operator]\label{IV:prop:A44average}
For every integer $c\ge0$ there is $\mathcal A_c\in M_{\IVExp_n}(\cO)$ such that
\begin{enumerate}[label=(\alph*)]
\item $\eta^c\mid(\rho(g)\mathcal A_cv)_\beta$ for all $v$, all $g\in\IVG$ and all $\beta$ with $\IVdf_i(\beta)>9kc$ for some $i$;
\item $\langle x,\mathcal A_cv\rangle_h\equiv p^{s_0}\langle x,v\rangle_h\pmod{\eta^c}$ for all $x\in\mathcal A$ and all $v$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $c=0$ take $\mathcal A_0=0$; let $c\ge1$ and $c^*=3kc$. For each copy $j$ let $I_j$ be the form of \cref{IV:lem:A44schur} for $\tau=\tau_j$, $T=2c^*P^h$ and $D_0$ of
\cref{IV:lem:A44frame}(c) (allowed by \cref{IV:lem:A44num}(ii)). For $J\subset\Z/L$ let $\lambda^J_j=I_j$ ($j\in J$), $p^{c_0}\mathrm{ev}_1$ ($j\notin J$), let $T_{\lambda}$ be the
contraction $\prod_jX_j^{\nu_j}\mapsto\prod_j\lambda_j(X_j^{\nu_j})$ applied entrywise, and $\mathcal A_J=T_{\lambda^J}(\mathcal S)$; so $\mathcal A_\emptyset=p^{s_0}\cdot1$. Put
$\mathcal A_c=\mathcal A_{\Z/L}$. All $\lambda^J_j$ are $C_g$-invariant, so by \cref{IV:lem:A44frame}(a), $\rho(g)T_\lambda(\mathcal S)=T_\lambda(\mathcal S^g)\rho(g)$; contracting all copies
but $j$ we get $K_j(g,v)=T_{\lambda,\ne j}(\mathcal S^g)\rho(g)v$, a vector of polynomials in $X_j$, with $C_gK_j(1,v)=\rho(g)^{-1}K_j(g,v)$.

\emph{Key estimate.} If the coefficient of $X_j^\alpha$ in $K_j(g,v)_\beta$ is not divisible by $\eta^c$, some monomial $X^\nu$ (with $j$-part $\alpha$) has a coefficient in
$\mathcal S^g$ not divisible by $\eta^c$ and non-zero contractions in the other copies; its row and column weights agree in each copy $\ne j$ (for $I_{j'}$ by
\cref{IV:lem:A44schur}(i), for $\mathrm{ev}_1$ because only diagonal monomials survive), so $\Omega_j\cdot\nu=\mathrm{rw}(\alpha)/P^h$, and by \cref{IV:lem:A44frame}(b), $|\IVdf_{j+h}(\beta)-\mathrm{rw}(\alpha)/P^h|\le c^*$. Hence: $\IVdf_{j+h}(\beta)>3c^*$
makes $\alpha$ bad, and $\alpha$ bad makes $\IVdf_{j+h}(\beta)>c^*$.

(a) Let $g\in\IVG$ and $\IVdf_i(\beta)>3c^*=9kc$; take $j=i-h$. Then $(\rho(g)\mathcal A_cv)_\beta=I_j(K_j(g,v)_\beta)$, and every monomial whose coefficient is not
divisible by $\eta^c$ is bad, hence killed by $I_j$.

(b) Let $x\in\mathcal A$, $j\notin J$, and $\phi_j=\sum_\beta x_\beta h_\beta K_j(1,v)_\beta$ (contraction with $\lambda^J$). Then
$\langle x,\mathcal A_{J\cup\{j\}}v\rangle_h-\langle x,\mathcal A_Jv\rangle_h=I_j(\phi_j)-p^{c_0}\phi_j(1)$. By $C_gK_j(1,v)=\rho(g)^{-1}K_j(g,v)$, the coefficient of $X_j^\alpha$ in
$C_g\phi_j$ is $\sum_\beta[X_j^\alpha]K_j(g,v)_\beta\cdot\langle x,\rho(g^{-1})\varepsilon_\beta\rangle_h$. For bad $\alpha$, each term with first factor not divisible by $\eta^c$ has
$\IVdf_{j+h}(\beta)>c^*\ge3c$, so its second factor is divisible by $\eta^c$ (\cref{IV:lem:A44alledge}). Since $\deg\phi_j\le D_0$, \cref{IV:lem:A44schur}(iii) with $J_0=\eta^c\cO$
gives $I_j(\phi_j)\equiv p^{c_0}\phi_j(1)$. Adding along $\emptyset\subset\{j_1\}\subset\dots\subset\Z/L$ gives (b).
\end{proof}

\subsection{Restriction to edges}\label{IV:subsec:A44edges}
Let $V$ be a finite set (origins) and $E$ a finite set (edges) with maps $o_E\colon E\to V$, $g_E\colon E\to\GL_k(R)$ such that $e\mapsto(o_E(e),g_E(e)^{-1}\IVP)$ is onto
$V\times\IVB$ (\emph{complete}). The \emph{edge restriction} is $\mathcal R\colon\cO^{V\times\IVExp_n}\to\cO^{E\times\IVExp_n}$, $(\mathcal RF)(e)=D\rho(g_E(e))F(o_E(e))$.

\begin{lemma}[\NumberTag{LIN}\enspace edge restriction]\label{IV:lem:A44restr}
Assume \eqref{IV:eq:A44size}. Then $\mathcal R=\mathcal Q\,d$ with $\mathcal Q$ having a left inverse, $d$ square with $\det d\mid\eta^{\lfloor\#V\IVcdiv d_n\rfloor}$, and for every
$\psi\in\operatorname{im}\mathcal Q$ and every edge $e$, $\psi(e)\in\mathcal A$.
\end{lemma}
\begin{proof}
\emph{Transfer.} If $t\mid(\mathcal RF)(e)$ for all $e$, then $t\mid(D\rho(g)F(v))_\beta$ for all $g\in\GL_k(R)$, $v\in V$, $\beta$: choose $e$ with $o_E(e)=v$ and
$g\,g_E(e)^{-1}=\pi\in\IVP$; then $D\rho(g)=(D\rho(\pi)D^{-1})D\rho(g_E(e))$ with $D\rho(\pi)D^{-1}$ integral (\cref{IV:lem:A44basic}(d)).

\emph{Factorisation.} $\mathcal R$ is injective ($\eta\ne0$, every origin occurs). By the Smith form, $\mathcal R P_0^{-1}=\mathcal Q\operatorname{diag}(t_j)$ with $P_0$ invertible, $\mathcal Q$
split injective and all $t_j\ne0$. Let $\varphi_j=P_0^{-1}\varepsilon_j$; then $t_j$ divides every entry of $\mathcal R\varphi_j$, hence of every $D\rho(g)\varphi_j(v)$. With $g=1$:
$t_j\mid\eta^{x_{\max}}(\varphi_j)_{v,\beta}$, $x_{\max}=\max\IVdp$; a column of an invertible matrix has a unit entry, so $t_j\mid\eta^{x_{\max}}$. Let $a_j\le x_{\max}$ be least with
$t_j\mid\eta^{a_j}$ and put $d=\operatorname{diag}(t_j)P_0$; then $\det d\mid\eta^{\sum_ja_j}$. If $a_j>u$, every coefficient of depth $\le u$ of every translate $\rho(g)\varphi_j(v)$ lies
in $\mathfrak m$ (a unit there would give $t_j\mid\eta^u$), so the reductions $\bar\varphi_j(v)$ lie in the space $V_{u+1}$ of \cref{IV:subsec:A44deep} over $\kappa$
(\cref{IV:lem:A44basic}(b)); they are linearly independent, so $\#\{j:a_j>u\}\le\#V\dim V_{u+1}$. By \cref{IV:lem:A44deep},
$\sum_ja_j=\sum_{u\ge0}\#\{j:a_j>u\}\le\#V\sum_{u=1}^{x_{\max}}\dim V_u\le\#V\IVcdiv d_n$, and $\sum_ja_j$ is an integer.

\emph{Values.} If $\psi\in\operatorname{im}\mathcal Q$ then $(\det d)\psi\in\operatorname{im}\mathcal R$, so $\eta^m\psi=\mathcal RF$ for some $m$ and $F$. At an edge $e$ this reads
$\eta^m\psi(e)=DF'$ with $F'=\rho(g_E(e))F(o_E(e))$, and by the transfer, $\eta^m\mid(D\rho(g)F')_\beta$ for all $g$; so $\psi(e)\in\mathcal A$.
\end{proof}

\subsection{Proof of \cref{IV:thm:A44}}\label{IV:subsec:A44proof}
Put $V=\IVH\times\IVX$ and $E=\IVH\times\IVX\times\IVB$. The \emph{origin restriction} $\mathcal R$ has $o_E(h,x,b)=(h,o(x,b))$, $g_E(h,x,b)=u(x,b)^T$; it is complete,
because $(x,b)\mapsto(o(x,b),(u(x,b)^T)^{-1}\IVP)$ is injective by \eqref{IV:eq:A44inj} between sets of the same size. The \emph{terminus restriction} $\mathcal R'$ has
$o'_E(h,x,b)=(h,x)$, $g'_E(h,x,b)=v(b)$; it is complete because $v(b)^{-1}\IVP=b$. By \cref{IV:lem:A44restr}, $\mathcal R=\mathcal Qd$, $\mathcal R'=\mathcal Q'd'$, with left inverses
$\mathcal Q^\flat,\mathcal Q'^\flat$ and $\det d\cdot\det d'\mid\eta^{2\lfloor\#V\IVcdiv d_n\rfloor}=p^{\lfloor\#V\IVcdiv d_n\rfloor}$. Let $\mathbb T$ act on $\cO^{E\times\IVExp_n}$ by $t(x,b)$ on the
$\IVH$-coordinate of the edges $(\cdot,x,b)$ and $B_0=\operatorname{diag}(h_\beta)$ on the $\IVExp_n$-coordinate (\cref{IV:lem:A44basic}(f)); they commute.

\emph{Step 1: the operator is a pairing.} For $F\in\cO^{V\times\IVExp_n}$, regarded as an element of $\cO^{\IVX\times\IVI}$ via $J$,
\begin{equation}\label{IV:eq:A44pair}
\IVA(B_0F)=\mathcal R'^T\,\mathbb T\,B_0\,\mathcal R\,F=d'^T\bigl(\mathcal Q'^T\mathbb TB_0\mathcal Q\bigr)d\,F .
\end{equation}
Indeed, at $(h,x)$ the middle expression is $\sum_b\sum_{h'}t(x,b)_{hh'}\rho(v(b))^TDB_0D\rho(u(x,b)^T)F(h',o(x,b))$; as $DB_0D=QB_0$ and
$B_0\rho(u^T)=\rho(u)^TB_0$, this is $\sum_b\sum_{h'}t(x,b)_{hh'}(\rho(u)Q\rho(v))^TB_0F(h',o(x,b))$, which is \eqref{IV:eq:A44A}.

\emph{Step 2: a near inverse.} Let $\mathcal A_c$ be the averaging operator of \cref{IV:prop:A44average} with $c=5s_0$, and put
$\IVA'=\mathcal Q'^T\mathbb TB_0$ and $\mathcal N=\mathbb T^{-1}(1\otimes\mathcal A_c\operatorname{diag}(h'))\mathcal Q'^{\flat T}$. Then
$\IVA'\mathcal N=\mathcal Q'^TB_0(1\otimes\mathcal A_c\operatorname{diag}(h'))\mathcal Q'^{\flat T}$, whose entry $(i,j)$ is $\sum_e\langle\mathcal Q'\varepsilon_i(e),\mathcal A_c\operatorname{diag}(h')\mathcal Q'^{\flat T}\varepsilon_j(e)\rangle_h$.
Since $\mathcal Q'\varepsilon_i(e)\in\mathcal A$ (\cref{IV:lem:A44restr}), \cref{IV:prop:A44average}(b) and $h_\beta h'_\beta=p^{s_0}$ give
$\IVA'\mathcal N\equiv p^{s_0}\cdot p^{s_0}\mathcal Q'^\flat\mathcal Q'=p^{2s_0}\cdot1\pmod{\eta^c}$.

\emph{Step 3: few further generators.} Apply \cref{IV:prop:A44near} with $\IVX'=E$, $\IVI'=\IVExp_n$, $Q=\mathcal Q$, $B=\mathcal N$, $a=p^{2s_0}$, $w=\eta$, $u=\eta^{c-1}$ (then
$aw\mid u$ since $c-1=5s_0-1\ge4s_0+1$), $\mathcal C$ the module of $y\in\cO^{\IVExp_n}$ with $\eta^c\mid(\rho(g)y)_\beta$ for all $g\in\IVG$ and all $\beta$ with $\IVdf_i(\beta)>9kc$
for some $i$, and $S$ the space of \cref{IV:prop:A44defect} over $\kappa$ with $t=3kc$. The hypotheses hold: values of columns of $\mathcal Q$ lie in
$\mathcal A\subset\mathcal C$ (\cref{IV:lem:A44alledge} with $j=c$, as $9kc\ge3c$); values of columns of $\mathcal N$ are combinations of vectors in
$\operatorname{im}\mathcal A_c\subset\mathcal C$ (\cref{IV:prop:A44average}(a)); and $\eta^{c-1}y\in\mathcal C$ implies $\eta\mid(\rho(g)y)_\beta$ at the relevant $\beta$, i.e.\ $\bar y\in S$. By
\cref{IV:prop:A44defect} (hypotheses by \cref{IV:lem:A44num}(iii)), $\#E\dim S=\#V[\GL_k(R):\IVP]\dim S\le(1+\theta)\#Vd_n$. So, with $r=\#Vd_n$ the common rank,
there is $\Sigma$ with $\#\Sigma\le\theta r$ and
\[
p^{2s_0}\cO^r\subset\operatorname{im}(\IVA'\mathcal Q)+\textstyle\sum_{y\in\Sigma}\cO y.
\]

\emph{Step 4: colengths.} By \cref{IV:lem:A44calc}(g),(h),(a),(b), $[\cO^r:\operatorname{im}(\IVA'\mathcal Q)+p^\mu\cO^r]\mid p^{2s_0r+\mu\#\Sigma}$. Pushing forward along $d'^T$ and
composing with $[\cO^r:\operatorname{im}d]\mid\det d$ pushed forward along $d'^T\IVA'\mathcal Q$ (\cref{IV:lem:A44calc}(c)), and with $[\cO^{V\times\IVExp_n}:\operatorname{im}d'^T]\mid\det d'$, we get
for $\Psi=d'^T\IVA'\mathcal Qd$:
\[
[\cO^{V\times\IVExp_n}:\operatorname{im}\Psi+p^\mu\cO^{V\times\IVExp_n}]\mid p^{\,l},\qquad l=\lfloor\#V\IVcdiv d_n\rfloor+2s_0\#Vd_n+\mu\#\Sigma .
\]
\emph{Step 5: transport to the model.} Let $\pi=f\circ J^{-1}$, so $\pi(\cO^{V\times\IVExp_n})=\cM$. By \eqref{IV:eq:A44pair}, $\pi(\Psi F)=f(\IVA(B_0F))=Yf(B_0F)\in Y\cM$, and
$\pi(p^\mu\cdot)\subset p^\mu\cM$. By \cref{IV:lem:A44calc}(c), $[\cM:Y\cM+p^\mu\cM]\mid p^l$. Finally $s_0\le\IVcdiv$ (\cref{IV:lem:A44num}(iv)), $\#\Sigma\le\theta\#Vd_n$ and
$\#Vd_n=\#\IVX\#\IVI$, so $l\le(3\IVcdiv+\theta\mu)\#\IVX\#\IVI$. \qed

\subsection{Application to the scaled Hecke operators}\label{IV:subsec:A44appl}
We return to the notation of the Part. Let $p<x_1$ be exceptional (\cref{IV:subsec:notation}), $\iota\mid p$, $\Lambda$ a marked set above $p$ and $\fl\in\Lambda$,
with the notation of \cref{IV:subsec:A4marks}: the prime $\fl_\tau$ induced by $\tau\in\Phi$, $A_\fl=a\cdot\#\{\tau\in\Phi_a:\fl_\tau=\fl\}$, $\fr=\fr_p=\lceil\log_pm\rceil$, the
Hecke operator $T_{\fl,\fr}$ and $Y_\fl=p^{A_\fl}T_{\fl,\fr}$ on $S_0$ (\cref{IV:def:A4Y}), and $\Sint_{0,\iota}$ the source forms integral at $\iota$ (gauge $\le1$ at every
point, Part~III); $o_0=o_0(p)$.

\begin{corollary}[\NumberTag{AUT}\,\NumberTag{LIN}\enspace elementary divisors of one scaled Hecke operator]\label{IV:cor:A44}
For every $j_0\in\N_0$, $Y_\fl$ is onto $\Sint_{0,\iota}$ modulo $p^{j_0}$ up to colength $\bigl(\frac{12A_\fl}{mp}+\frac{j_0}{m^2f}\bigr)\dim_\C S_0$: $Y_\fl\Sint_{0,\iota}\subset\Sint_{0,\iota}$,
and $[\Sint_{0,\iota}:Y_\fl\Sint_{0,\iota}+p^{j_0}\Sint_{0,\iota}]\mid p^l$ for an integer $l\le\bigl(\frac{12A_\fl}{mp}+\frac{j_0}{m^2f}\bigr)\dim S_0$.
\end{corollary}
 The product over $m$ copies and $\fl\in\Lambda$, with $j_0=j_p$, is \cref{IV:lem:A4repaircol}. The proof
applies \cref{IV:thm:A44} with
\[
R=\cO_{E,(\fl)},\quad\cO=\cO_\iota,\quad\eta=\sqrt p,\quad e=o_0,\quad P=p^{o_0},\quad k=k,\quad\fr=\fr_p,\quad n=a,\quad\theta=\frac1{m^2f},\quad\mu=j_0 .
\]

\begin{lemma}[\NumberTag{GAL}\enspace the Frobenius cycle of $\fl$]\label{IV:lem:A44cyc}
Let $\tau_0\in\Phi_a$ induce $\fl$, and $t_s=(-p^{o_0})^s\cdot\tau_0$ for $s\in\Z/L$, $L$ the order of $(-p)^{o_0}$ acting on $\Phi$. Then $s\mapsto t_s$ is a bijection onto the
$a$-places inducing $\fl$ or $\bar\fl$; $t_s$ induces $\fl$ iff $s$ is even. Let $\tau_s(x)=t_s(x)$ for even and $\overline{t_s(x)}$ for odd $s$ ($x\in R$; read through $\iota$).
Then $(R,\cO_\iota,\sqrt p,\tau_s)$ is a Frobenius cycle with $e=o_0$, $q_R=q_\fl=p^{o_0L}$, and $A_\fl=aL/2$.
\end{lemma}
\begin{proof}
By \cref{IV:lem:A4exc}(b) the places inducing $\fl$ or $\bar\fl$ are the $(-p)^i\cdot\tau_0$, and such a place lies in $\Phi_a$ iff $o_0\mid i$ (\cref{IV:lem:A4coll}(a) and
the definition of $\Phi_a$ by classes modulo $q_0$); multiplication by $-p^{o_0}=(-p)^{o_0}$ ($o_0$ odd) exchanges $\fl$ and $\bar\fl$. Hence the bijection, the
alternation and $A_\fl=a\cdot L/2$; $L$ is even, and $o=o_0L$ is the order of $-p$, so $q_\fl=p^{o_0L}$ (\cref{IV:lem:A4exc}(a)). Each $\tau_s$ maps $R$ into
$\cO_\iota$, because it is an embedding under which $\fl$ is the induced prime. The congruence $\tau_{s+1}(x)\equiv\tau_s(x)^{p^{o_0}}\pmod p$ holds for $x\in\cO_E$
by the partner congruence (\cref{IV:prop:A11}, with $e=o_0\in I_p$, in its two forms according to the parity of $s$); both sides are ring maps
$R\to\cO_\iota/p$, and $R$ is the localisation of $\cO_E$ at $\fl$, whose elements outside $\fl$ map to units, so it holds on $R$. Finally $P=p^{o_0}\ge p\ge5$,
$p$ being an inert prime (Part~II, Lemma~\xlab{lem:data-basic}(f): every prime $p<13$ splits in $K$), and $\sqrt p\in\cO_\iota$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace $Y_\fl$ is a model of an edge Hecke operator]\label{IV:lem:A44model}
There are edge data of type $\fr_p$ for the Frobenius cycle of \cref{IV:lem:A44cyc}, with rank $k$ and degree $n=a$, with $\#\IVX\cdot\#\IVI=\dim_\C S_0$, and an
$\cO_\iota$-linear isomorphism $f\colon\cO_\iota^{\IVX\times\IVI}\to\Sint_{0,\iota}$ with $Y_\fl f=f\IVA$.
\end{lemma}
\begin{proof}
\emph{Idea of the proof.} Fix representatives $g_x$ of the classes that are integral above $p$; then a form is the same as a family of
arbitrary vectors $\varphi(g_x)$, and it is integral at $\iota$ iff these vectors are. The cosets of the Hecke operator at $\fl$ are
$g_{x,\fl}^{-1}\beta_b\,d_\fr$, $d_\fr=\operatorname{diag}(p1_\fr,1_{k-\fr})$, with $\beta_b$ running over $\GL_k(R)/\IVP$; moving $g_x$ by such a coset
lands in a class $o$, $g_x[g_{x,\fl}^{-1}\beta_bd_\fr]_v=\gamma\,g_o\,\kappa$ ($\gamma$ rational, $\kappa$ in the level), and the rational matrix $\gamma^{-1}\beta_bd_\fr$ is integral at $\fl$:
this is $u(x,b)$. The weight on $X_0$ is a tensor product of $a$-th symmetric powers, and in each letter the matrix of $\gamma$ is a
transposed symmetric power of $\tau_s(u)\,Q_s\,\tau_s(v)$ up to the factor $p$ at even letters; these factors make up $p^{A_\fl}$.

\smallskip
\emph{Notation.} $\Gamma=\U(X_0)(E^+)$ is the group of $\gamma\in\GL_k(E)$ with $\bar\gamma^{\mathsf T}\gamma=1$ ($X_0=I_k$), $G_f=\U(X_0)(\Af)$,
and $K_S$ is the source level ($=K_0$ of \cref{IV:def:chain}(iii)). For a place $v'$ of $E^+$ let
$K_{v'}=\U(X_0)(E^+_{v'})\cap\GL_k(\cO_E\otimes\cO_{E^+_{v'}})$ be the stabiliser of the standard lattice; ``$g\in G_f$ is integral above $p$'' means
$g_{v'}\in K_{v'}$ for every $v'\mid p$. Let $v$ be the place of $E^+$ below $\fl$; it splits as $\fl\bar\fl$ (\cref{IV:lem:A4exc}(a)), and the
projection to the $\fl$-component is an isomorphism $\U(X_0)(E^+_v)\cong\GL_k(E_\fl)$ carrying $K_v$ onto $\GL_k(\cO_\fl)$
(\cref{IV:subsec:A4marks}); under it a rational $\gamma\in\Gamma$ goes to $\gamma$ read in $\GL_k(E_\fl)$. For $y\in\GL_k(E_\fl)$ let
$[y]_v\in G_f$ be the element with $v$-component $y$ and component $1$ elsewhere. We use two properties of $K_S$:
\begin{enumerate}[label=(K\arabic*)]
\item\label{IV:gf:A44m:K1} $K_S\subset K_0^{\max}:=G_f\cap\GL_k(\hat\cO_E)$, and $K_S=K_S^{(p)}\times\prod_{v'\mid p}K_{v'}$, where $K_S^{(p)}$ is its
projection to the places not above $p$: the conditions defining $K_S$ inside $K^{\max}_0$ sit at the chosen places and at the places above
$N$, and $p\nmid MN$ (\cref{IV:def:chain}(iii), \cref{IV:subsec:A4marks}).
\item\label{IV:gf:A44m:K2} $\Gamma\cap gK_Sg^{-1}=\{1\}$ for every $g\in G_f$ (neatness: \cref{IV:def:chain}(iii); Part~III, Lemma~\xlab{p3:lem:neatlevel}).
\end{enumerate}
Put $R=\cO_{E,(\fl)}=E\cap\cO_\fl$ (the ring of \cref{IV:lem:A44cyc}), $\fr=\fr_p$, $d_\fr=\operatorname{diag}(p1_\fr,1_{k-\fr})\in\GL_k(E)$ (rows and
columns numbered $0,\dots,k-1$), and let $\widehat\IVP\subset\GL_k(\cO_\fl)$ be the group of $y$ with $y_{ij}\in p\cO_\fl$ for $i<\fr\le j$; thus
$\IVP=\widehat\IVP\cap\GL_k(R)$, since $\mathfrak m_R=R\cap p\cO_\fl$ ($p$ is a uniformiser at $\fl$, \cref{IV:lem:A4exc}). Both are groups: they are the
preimages of the block lower triangular subgroup $\bar P\subset\GL_k(\mathbb F_\fl)$ under reduction.

\emph{Convention for the weight.} Part~III, Definition~\xlab{p3:def:algform}, lets $\gamma\in\Gamma$ act on $W_\lambda=\bigotimes_\tau W_{\lambda_\tau}$ by
$\rho_\lambda(\gamma)=\bigotimes_\tau\rho_{\lambda_\tau}(\overline{\tau(\gamma)})$, $\overline{\tau(\gamma)}=\tau(\bar\gamma)$ the entrywise complex conjugate. In the standard
basis $(b_\iota)$ of products of minors, $\rho_{\lambda_\tau}(A)$ acts on coordinate vectors by the \emph{Schur matrix} $S_{\lambda_\tau}(A)$, whose row $\iota$
holds the coordinates of $b_\iota(AY)$ in the basis $(b_{\iota'}(Y))$; this is the convention fixed in Part~III, Definition~\xlab{p3:def:algform}, and that of \cref{IV:lem:schurminor} (the matrix of
$f(Y)\mapsto f(AY)$), and $S_{\lambda_\tau}(AB)=S_{\lambda_\tau}(A)S_{\lambda_\tau}(B)$. %
So, identifying $W_\lambda$ with $\C^\IVI$ ($\IVI=\prod_\tau\IVI_\tau$ the index set of the standard basis), $\rho_\lambda(\gamma)$ is the matrix
$M(\gamma)=\bigotimes_\tau S_{\lambda_\tau}(\tau(\bar\gamma))$, $M(\gamma)_{ij}=\prod_\tau S_{\lambda_\tau}(\tau(\bar\gamma))_{i_\tau j_\tau}$.
By \cref{IV:def:chain}(ii) the weight on $X_0$ has, at $\tau\in\Phi_a$, exactly $a$ columns of height $1$ and no others (heights are $<n_0=k$),
at $\tau\notin\Phi_a$ no columns, and determinant exponent $\mathsf e_0=0$. Hence $W_{\lambda_\tau}=\C$ with the trivial action for $\tau\notin\Phi_a$, and
for $\tau\in\Phi_a$ the standard basis consists of the products of $a$ minors of size $1$ in the leading column, i.e.\ of the monomials
$y^\alpha=\prod_cy_c^{\alpha_c}$ ($y_c=Y_{c,1}$), $\alpha$ running over the set $\mathrm{Mon}_a$ of exponents of degree $a$ in $k$ variables (the standard
tableaux of one row of length $a$ are the multisets of size $a$ in $\{0,\dots,k-1\}$). Since $(AY)_{c,1}=\sum_bA_{cb}y_b$,
\begin{equation}\label{IV:gf:A44m:schurone}
S_a(A)_{\alpha\beta}=\text{coefficient of }y^\beta\text{ in }\prod_c\Bigl(\sum_bA_{cb}y_b\Bigr)^{\alpha_c}=\IVSym^a(A^{\mathsf T})_{\beta\alpha},\qquad\text{i.e.}\quad
S_a(A)=\IVSym^a(A^{\mathsf T})^{\mathsf T},
\end{equation}
with $\IVSym^a$ as in \cref{IV:subsec:A44setting}. %
The entries of $S_a(A)$ are polynomials with integer coefficients in the entries of $A$.

\smallskip
\emph{Step 1: representatives integral above $p$.} We show: \emph{every class of $\Gamma\backslash G_f/K_S$ has a representative integral above $p$}.
Let $g\in G_f$ and let $\Sigma_p$ be the set of places of $E^+$ above $p$; we seek $\gamma\in\Gamma$ with $\gamma g_{v'}\in K_{v'}$, i.e.\ $\gamma\in O_{v'}:=K_{v'}g_{v'}^{-1}$,
for all $v'\in\Sigma_p$; each $O_{v'}$ is open in $\U(X_0)(E^+_{v'})$. Write $E_{v'}=E\otimes_{E^+}E^+_{v'}$ (a field, or $E_w\times E_{\bar w}$ if $v'$ splits),
$A^{\mathsf H}=\bar A^{\mathsf T}$, and let $\mathfrak s_{E^+}$, $\mathfrak s_{v'}$ be the spaces of skew-Hermitian matrices ($\Xi^{\mathsf H}=-\Xi$) in $M_k(E)$, resp.\ $M_k(E_{v'})$. The
Cayley maps
\[
\operatorname{cay}(\Xi)=(1-\Xi)(1+\Xi)^{-1},\qquad \operatorname{cay}'(h)=(1-h)(1+h)^{-1}
\]
are mutually inverse homeomorphisms between the open sets $\Omega_{v'}=\{\Xi\in\mathfrak s_{v'}:1+\Xi\text{ invertible}\}$ and
$U'_{v'}=\{h\in\U(X_0)(E^+_{v'}):1+h\text{ invertible}\}$. Indeed, $1\pm\Xi$ commute; $\operatorname{cay}(\Xi)^{\mathsf H}=(1-\Xi)^{-1}(1+\Xi)$, so
$\operatorname{cay}(\Xi)^{\mathsf H}\operatorname{cay}(\Xi)=1$, and $1+\operatorname{cay}(\Xi)=2(1+\Xi)^{-1}$ is invertible; for $h\in U'_{v'}$,
$\operatorname{cay}'(h)^{\mathsf H}=(1+h^{-1})^{-1}(1-h^{-1})=(1+h)^{-1}(h-1)=-\operatorname{cay}'(h)$ and $1+\operatorname{cay}'(h)=2(1+h)^{-1}$; and
$1-\operatorname{cay}'(h)=2h(1+h)^{-1}$ gives $\operatorname{cay}(\operatorname{cay}'(h))=h$, and symmetrically $\operatorname{cay}'(\operatorname{cay}(\Xi))=\Xi$. Both maps are
rational functions whose denominators are invertible on these sets, hence continuous.

\emph{Each $O_{v'}$ meets $U'_{v'}$.} Let $\varsigma\in K\subset E$ be a square root of $-d$, so $\bar\varsigma=-\varsigma\ne0$, and for $\xi\in p\Z_p$ put
$\zeta_\xi=(1-\xi \varsigma)/(1+\xi \varsigma)\in E_{v'}$. Then $\bar\zeta_\xi\zeta_\xi=1$ and $\zeta_\xi\in1+p\cO_{E_{v'}}$ ($\varsigma$ is integral and $1+\xi \varsigma$ a unit), so the scalar
matrix $\zeta_\xi1_k$ lies in $K_{v'}$ and $\zeta_\xi h_0\in O_{v'}$ for $h_0=g_{v'}^{-1}$. In each component $E_w$ of $E_{v'}$ the polynomial $\det(1+Z(h_0)_w)$ in
one variable $Z$ has constant term $1$, hence at most $k$ roots, while $\xi\mapsto(\zeta_\xi)_w$ is injective (a M\"obius transformation, $\varsigma\ne0$). So for
all but at most $2k$ values of $\xi\in p\Z_p$ the matrix $1+\zeta_\xi h_0$ is invertible, and then $\zeta_\xi h_0\in O_{v'}\cap U'_{v'}$.

\emph{Approximation.} The $E^+$-linear involution $\Xi\mapsto-\Xi^{\mathsf H}$ of $M_k(E)$ has fixed space $\mathfrak s_{E^+}$, and extension of scalars to $E^+_{v'}$
gives $\mathfrak s_{E^+}\otimes_{E^+}E^+_{v'}=\mathfrak s_{v'}$. The diagonal image of $E^+$ is dense in $\prod_{v'\in\Sigma_p}E^+_{v'}$: given $(a_{v'})$ and $M\ge0$, choose
$N\ge0$ with $p^Na_{v'}\in\cO_{E^+_{v'}}$ for all $v'$; by the Chinese remainder theorem $\cO_{E^+}\to\cO_{E^+}/p^{M+N}\cO_{E^+}=\prod_{v'\in\Sigma_p}\cO_{E^+_{v'}}/p^{M+N}$ is
onto, so some $a\in\cO_{E^+}$ has $a\equiv p^Na_{v'}\bmod p^{M+N}$ for all $v'$, and then $p^{-N}a-a_{v'}\in p^M\cO_{E^+_{v'}}$. Applying this to the
coordinates in an $E^+$-basis of $\mathfrak s_{E^+}$, we find $\Xi\in\mathfrak s_{E^+}$ that lies, for every $v'\in\Sigma_p$, in the open set
$\operatorname{cay}^{-1}(O_{v'}\cap U'_{v'})\subset\Omega_{v'}$, which is non-empty by the previous paragraph. Then $\det(1+\Xi)\ne0$ (its images in the $E_{v'}$
are units), $\gamma=\operatorname{cay}(\Xi)\in\GL_k(E)$ satisfies $\bar\gamma^{\mathsf T}\gamma=1$, so $\gamma\in\Gamma$, and $\gamma\in O_{v'}$ for all $v'\in\Sigma_p$. Hence $\gamma g$
is integral above $p$ and represents the class of $g$. %

Let $\IVX=\Gamma\backslash G_f/K_S$ and fix representatives $g_x$ ($x\in\IVX$) integral above $p$.

\smallskip
\emph{Step 2: the coordinate map $f$.} By \ref{IV:gf:A44m:K2}, every $g\in G_f$ is $g=\gamma g_x\kappa$ with $x\in\IVX$, $\gamma\in\Gamma$, $\kappa\in K_S$ \emph{unique}: if
$\gamma g_x\kappa=\gamma'g_x\kappa'$ then $\gamma'^{-1}\gamma=g_x\kappa'\kappa^{-1}g_x^{-1}\in\Gamma\cap g_xK_Sg_x^{-1}=\{1\}$. For $F\in\C^{\IVX\times\IVI}$ define
$f(F)(\gamma g_x\kappa)=M(\gamma)F(x)$. This is well defined, satisfies $f(F)(\gamma g\kappa)=\rho_\lambda(\gamma)f(F)(g)$, and is right $K_S$-invariant; so
$f\colon\C^{\IVX\times\IVI}\to S_0$ is a linear bijection (its inverse is $\varphi\mapsto(\varphi(g_x))_x$), and $\dim_\C S_0=\#\IVX\cdot\#\IVI$.

\emph{$f(\cO_\iota^{\IVX\times\IVI})=\Sint_{0,\iota}$.} Recall (Part~III, Definition~\xlab{p3:def:integral}) that $\varphi$ is integral at $\iota$ iff
$g^{-1}\cdot\iota(\varphi(g))$ has coordinates in $\cO_{\C_p}$ for every $g\in G_f$, where $G_f$ acts on $W_\lambda\otimes\C_p$ through the $p$-adic
components; for $\gamma\in\Gamma$ one has $(\gamma g)^{-1}\cdot\iota(\rho_\lambda(\gamma)w)=g^{-1}\cdot\iota(w)$ (Part~III, the paragraph after
Definition~\xlab{p3:def:integral}); and an element $h\in G_f$ integral above $p$ acts on $W_\lambda\otimes\C_p$ by a matrix in $\GL_\IVI(\cO_{\C_p})$, because
the entries of the Schur matrices are integer polynomials in the entries of the $p$-adic components of $h$ and of $h^{-1}$, which are
integral (proof of Part~III, Lemma~\xlab{p3:lem:integral}(d); here there is no determinant twist). Elements of $K_S$ are integral above $p$
by \ref{IV:gf:A44m:K1}, and so are the $g_x$. Now let $\varphi=f(F)$ and $g=\gamma g_x\kappa$. Then
$g^{-1}\cdot\iota\varphi(g)=\kappa^{-1}\cdot\bigl(g_x^{-1}\cdot\iota F(x)\bigr)$, and as $\kappa^{-1}$, $g_x^{-1}$ act by matrices in $\GL_\IVI(\cO_{\C_p})$, this vector is integral
for all $g$ iff $\iota F(x)$ is integral for all $x$, i.e.\ iff $F\in\cO_\iota^{\IVX\times\IVI}$ ($\cO_\iota=\{z\in\C:|\iota z|\le1\}$). So $f$ restricts to an
$\cO_\iota$-linear isomorphism $\cO_\iota^{\IVX\times\IVI}\to\Sint_{0,\iota}$. %

\smallskip
\emph{Step 3: the cosets of $T_{\fl,\fr}$.} Write $K_\fl=\GL_k(\cO_\fl)$. (a) \emph{For $y\in K_\fl$: $d_\fr^{-1}yd_\fr\in K_\fl$ iff $y\in\widehat\IVP$.} Indeed
$(d_\fr^{-1}yd_\fr)_{ij}=p^{-[i<\fr]+[j<\fr]}y_{ij}$, and the exponent is negative exactly for $i<\fr\le j$, where it is $-1$; so $d_\fr^{-1}yd_\fr$ is integral iff
$y\in\widehat\IVP$, and then also $d_\fr^{-1}y^{-1}d_\fr$ is integral since $y^{-1}\in\widehat\IVP$. (b) \emph{Let $\beta_b\in\GL_k(R)$ be a representative of
$b\in\IVB=\GL_k(R)/\IVP$. Then $b\mapsto\beta_bd_\fr K_\fl$ is a bijection from $\IVB$ onto the set of left cosets in $K_\fl d_\fr K_\fl$.} Every such coset is
$yd_\fr K_\fl$ with $y\in K_\fl$, and $yd_\fr K_\fl=y'd_\fr K_\fl$ iff $d_\fr^{-1}y^{-1}y'd_\fr\in K_\fl$ iff $y^{-1}y'\in\widehat\IVP$ by (a); so these cosets correspond bijectively to
$K_\fl/\widehat\IVP$. Reduction modulo $\fl$ identifies $K_\fl/\widehat\IVP$ and $\GL_k(R)/\IVP$ with $\GL_k(\mathbb F_\fl)/\bar P$, because both reduction maps are onto
($R$ and $\cO_\fl$ are local with residue field $\mathbb F_\fl$: any lift of an invertible matrix has unit determinant) and $\widehat\IVP$, $\IVP$ are the full
preimages of $\bar P$; these identifications are compatible with $\GL_k(R)\subset K_\fl$. (c) Since $g_{x,\fl}:=(g_x)_\fl\in K_\fl$, left
multiplication by $g_{x,\fl}^{-1}$ permutes the cosets in $K_\fl d_\fr K_\fl$. Hence, by the definition of $T_{\fl,\fr}$ (\cref{IV:subsec:A4marks}: right
translation, $d_\fr$ being $\operatorname{diag}(p1_\fr,1_{k-\fr})$ with the uniformiser $p$), for $\varphi\in S_0$
\begin{equation}\label{IV:gf:A44m:hecke}
(T_{\fl,\fr}\varphi)(g_x)=\sum_{b\in\IVB}\varphi(h_{x,b}),\qquad h_{x,b}:=g_x\,[g_{x,\fl}^{-1}\beta_bd_\fr]_v .
\end{equation}
The element $h_{x,b}$ agrees with $g_x$ outside $v$ and has $\fl$-component $\beta_bd_\fr$.

\smallskip
\emph{Step 4: the edge data $o,u,v$.} For $(x,b)\in\IVX\times\IVB$ write $h_{x,b}=\gamma_{x,b}\,g_{o(x,b)}\,\kappa_{x,b}$ with $o(x,b)\in\IVX$, $\gamma_{x,b}\in\Gamma$,
$\kappa_{x,b}\in K_S$ (Step~2), and put
\[
v(b)=\beta_b^{-1},\qquad u(x,b)=\gamma_{x,b}^{-1}\beta_b\,d_\fr\ \in\GL_k(E).
\]
Then $v(b)^{-1}\IVP=\beta_b\IVP=b$, and $\gamma_{x,b}^{-1}=u(x,b)\operatorname{diag}(p^{-1}1_\fr,1_{k-\fr})\,v(b)$ as rational matrices. \emph{$u(x,b)\in\GL_k(R)$}: at $\fl$,
$\gamma_{x,b}^{-1}=g_{o,\fl}\kappa_{x,b,\fl}(h_{x,b})_\fl^{-1}=g_{o,\fl}\kappa_{x,b,\fl}\,d_\fr^{-1}\beta_b^{-1}$ ($o=o(x,b)$), so the image of $u(x,b)$ in $\GL_k(E_\fl)$ is
$g_{o,\fl}\kappa_{x,b,\fl}\in K_\fl$; a matrix in $\GL_k(E)$ which, together with its inverse, has entries in $E\cap\cO_\fl=R$ lies in $\GL_k(R)$.
\emph{$\gamma_{x,b}$ is integral at every place $v'\ne v$ above $p$}: there $(h_{x,b})_{v'}=(g_x)_{v'}$, so $(\gamma_{x,b})_{v'}=(g_x)_{v'}\kappa_{x,b,v'}^{-1}(g_o)_{v'}^{-1}\in K_{v'}$ by
\ref{IV:gf:A44m:K1}; thus $\gamma_{x,b}$ and $\gamma_{x,b}^{-1}$ have entries in $\cO_{E,(w)}$ for every prime $w\mid p$ of $E$ other than $\fl,\bar\fl$.

\smallskip
\emph{Step 5: the injectivity condition \eqref{IV:eq:A44inj}.} Let $e=(x,b)$, $e'=(x',b')$ with $o(e)=o(e')=:o$ and $y_0:=u(e)^{\mathsf T}(u(e')^{\mathsf T})^{-1}\in\IVP$.
Write $u=u(e)$, $u'=u(e')$, $\gamma=\gamma_e$, $\gamma'=\gamma_{e'}$, and $\eta=\gamma\gamma'^{-1}\in\Gamma$. From Step~4, $\gamma=\beta_bd_\fr\,u^{-1}$, so
\[
\eta=\beta_b\,(d_\fr\,u^{-1}u'\,d_\fr^{-1})\,\beta_{b'}^{-1},\qquad d_\fr\,u^{-1}u'\,d_\fr^{-1}=\bigl(d_\fr^{-1}y_0d_\fr\bigr)^{-\mathsf T},
\]
the second identity because $y_0^{-\mathsf T}=u^{-1}u'$ and $d_\fr^{\mathsf T}=d_\fr$. As $y_0\in\IVP\subset\widehat\IVP$, Step~3(a) gives $d_\fr^{-1}y_0d_\fr\in K_\fl$, hence its inverse transpose
is in $K_\fl$, and $\eta$, read in $\GL_k(E_\fl)$, lies in $K_\fl$: $\eta_v\in K_v$. Now consider $y=g_x^{-1}\eta g_{x'}\in G_f$. Using
$\gamma=h_{x,b}\kappa_e^{-1}g_o^{-1}$ and $\gamma'=h_{x',b'}\kappa_{e'}^{-1}g_o^{-1}$,
\[
y=\bigl(g_x^{-1}h_{x,b}\bigr)\,\kappa_e^{-1}\kappa_{e'}\,\bigl(h_{x',b'}^{-1}g_{x'}\bigr),
\]
where the two outer factors are supported at $v$. So the component of $y$ away from $v$ is that of $\kappa_e^{-1}\kappa_{e'}$, which lies in the
corresponding component of $K_S$, and $y_v=(g_x)_v^{-1}\eta_v(g_{x'})_v\in K_v$. By \ref{IV:gf:A44m:K1}, $y\in K_S$. Hence $g_{x'}=\eta^{-1}g_xy$ lies in the class of
$g_x$, so $x=x'$, and then $\eta=g_xyg_x^{-1}\in\Gamma\cap g_xK_Sg_x^{-1}=\{1\}$ by \ref{IV:gf:A44m:K2}. Thus $\gamma=\gamma'$, i.e.\ $\beta_bd_\fr u^{-1}=\beta_{b'}d_\fr u'^{-1}$, so
$d_\fr^{-1}(\beta_b^{-1}\beta_{b'})d_\fr=u^{-1}u'\in\GL_k(R)\subset K_\fl$; by Step~3(a), $\beta_b^{-1}\beta_{b'}\in\widehat\IVP\cap\GL_k(R)=\IVP$, i.e.\ $b=b'$. This is
\eqref{IV:eq:A44inj}. %

\smallskip
\emph{Step 6: the splitting of the weight, $J$, $\IVH$ and $t$.} Let $\Phi_\fl=\{\tau\in\Phi_a:\fl_\tau\in\{\fl,\bar\fl\}\}$ and let $s\mapsto t_s$ be the bijection
$\Z/L\to\Phi_\fl$ of \cref{IV:lem:A44cyc} ($t_s$ induces $\fl$ iff $s$ is even). Put $\IVH=\prod_{\tau\in\Phi_a\smallsetminus\Phi_\fl}\mathrm{Mon}_a$ and
\[
J\colon\IVI\to\IVExp_a\times\IVH,\qquad i\mapsto\bigl((i_{t_s})_{s\in\Z/L},\ (i_\tau)_{\tau\in\Phi_a\smallsetminus\Phi_\fl}\bigr),
\]
a bijection, because $\IVI_\tau=\mathrm{Mon}_a$ for $\tau\in\Phi_a$, $\IVI_\tau$ is a point for $\tau\notin\Phi_a$, and $\IVExp_a=\prod_{s\in\Z/L}\mathrm{Mon}_a$ (exponents of degree $a$ in
each letter). Define
\[
t(x,b)=\bigotimes_{\tau\in\Phi_a\smallsetminus\Phi_\fl}S_a\bigl(\tau(\bar\gamma_{x,b})\bigr)\in M_\IVH(\C)
\]
(the empty tensor product being $1$). \emph{$t(x,b)\in\GL_\IVH(\cO_\iota)$}: for $\tau\in\Phi_a\smallsetminus\Phi_\fl$, the map $z\mapsto\tau(\bar z)$ sends $\cO_{E,(\bar\fl_\tau)}$ into
$\cO_\iota$ (because $\tau$ induces $\fl_\tau$, i.e.\ $|\iota\tau(w)|\le1$ for $w\in\cO_{E,(\fl_\tau)}$), and $\bar\fl_\tau\notin\{\fl,\bar\fl\}$; by Step~4, $\gamma_{x,b}$ and
$\gamma_{x,b}^{-1}$ have entries in $\cO_{E,(\bar\fl_\tau)}$. So $S_a(\tau(\bar\gamma_{x,b}))$ and its inverse $S_a(\tau(\bar\gamma^{-1}_{x,b}))$ have entries in $\cO_\iota$, and so do the
tensor products. With these choices, $(\IVX,\IVH,\IVI,J,o,u,v,t)$ are edge data of type $\fr$ in the sense of \cref{IV:def:A44hecke}: $u$, $v$ take values in
$\GL_k(R)$, $t$ in $\GL_\IVH(\cO_\iota)$, $v(b)^{-1}\IVP=b$, and \eqref{IV:eq:A44inj} holds (Step~5). %

\smallskip
\emph{Step 7: one letter.} Recall from \cref{IV:lem:A44cyc} that $\tau_s=t_s$ on $R$ for even $s$ and $\tau_s(z)=\overline{t_s(z)}=t_s(\bar z)$ for odd $s$; both
formulas define field embeddings $E\to\C$, which we also call $\tau_s$ (they fix $p$). Let $\gamma\in\Gamma$ with
$\gamma^{-1}=u\operatorname{diag}(p^{-1}1_\fr,1_{k-\fr})v$, $u,v\in\GL_k(R)$, and let $A_s=t_s(\bar\gamma)$ be the matrix through which $\gamma$ acts at the
place $t_s$. Let $Q_s=\operatorname{diag}(p^{\delta_{b,s}})_b$, $\delta_{b,s}=1$ if $z_{b,s}$ is deep ($b\ge\fr$ for even $s$, $b<\fr$ for odd $s$) and $0$ otherwise, and
$c_s=p$ for even $s$, $c_s=1$ for odd $s$. We claim
\begin{equation}\label{IV:gf:A44m:letter}
c_s\,A_s^{\mathsf T}=u_s\,Q_s\,v_s ,
\end{equation}
with $g_s$ as in \cref{IV:subsec:A44setting} ($g_s=\tau_s(g)$ for even, $\tau_s(g^{-\mathsf T})$ for odd $s$). \emph{Even $s$:} since $\bar\gamma^{\mathsf T}=\gamma^{-1}$,
$A_s^{\mathsf T}=t_s(\gamma^{-1})=\tau_s(u)\operatorname{diag}(p^{-1}1_\fr,1_{k-\fr})\tau_s(v)$, and $p\operatorname{diag}(p^{-1}1_\fr,1_{k-\fr})=\operatorname{diag}(1_\fr,p1_{k-\fr})=Q_s$.
\emph{Odd $s$:} $A_s=t_s(\bar\gamma)=\tau_s(\gamma)=\tau_s(v^{-1})\,d_\fr\,\tau_s(u^{-1})$ (as $\gamma=v^{-1}d_\fr u^{-1}$), so
$A_s^{\mathsf T}=\tau_s(u^{-\mathsf T})\,d_\fr\,\tau_s(v^{-\mathsf T})$ and $d_\fr=\operatorname{diag}(p1_\fr,1_{k-\fr})=Q_s$. %

\smallskip
\emph{Step 8: $Y_\fl f=f\IVA$.} By Step~7 with $\gamma=\gamma_{x,b}$, $u=u(x,b)$, $v=v(b)$, \eqref{IV:gf:A44m:schurone}, the homogeneity
$\IVSym^a(cB)=c^a\IVSym^a(B)$ and the multiplicativity of $\IVSym^a$ (\cref{IV:subsec:A44basic}),
\[
c_s^a\,S_a(A_s)=\IVSym^a(c_sA_s^{\mathsf T})^{\mathsf T}=\bigl(\IVSym^a(u_s)\,\IVSym^a(Q_s)\,\IVSym^a(v_s)\bigr)^{\mathsf T}.
\]
$\IVSym^a$ of a diagonal matrix $\operatorname{diag}(q_b)$ is diagonal with entry $\prod_bq_b^{\beta_b}$ at $\beta$, so $\bigotimes_s\IVSym^a(Q_s)=\operatorname{diag}(p^{\IVdp(\beta)})=Q$; and
$\bigotimes_s\IVSym^a(g_s)=\rho(g)$ by the definition of $\rho=\rho_a$. Taking the tensor product over $s\in\Z/L$ (the Kronecker product commutes with
transposition and is multiplicative), and using $\prod_sc_s^a=p^{a\cdot\#\{s\text{ even}\}}=p^{aL/2}=p^{A_\fl}$ (\cref{IV:lem:A44cyc}),
\[
p^{A_\fl}\bigotimes_{s\in\Z/L}S_a(A_s)=\bigl(\rho(u(x,b))\,Q\,\rho(v(b))\bigr)^{\mathsf T}.
\]
Hence, for $i,j\in\IVI$, writing $J(i)=(\beta(i),h(i))$, and since the factors at $\tau\notin\Phi_a$ are $1$,
\begin{equation}\label{IV:gf:A44m:entry}
p^{A_\fl}M(\gamma_{x,b})_{ij}=\bigl(\rho(u(x,b))\,Q\,\rho(v(b))\bigr)^{\mathsf T}_{\beta(i)\beta(j)}\cdot t(x,b)_{h(i)h(j)} ,
\end{equation}
i.e.\ $p^{A_\fl}M(\gamma_{x,b})$ is the matrix $(\rho(u(x,b))Q\rho(v(b)))^{\mathsf T}\otimes t(x,b)$ of \eqref{IV:eq:A44A}, read on $\cO^\IVI=\cO^{\IVExp_a}\otimes\cO^\IVH$ via $J$.
Now let $F\in\cO_\iota^{\IVX\times\IVI}$ and $\varphi=f(F)$. By \eqref{IV:gf:A44m:hecke}, Step~4, the transformation law and right $K_S$-invariance of $\varphi$, and
\cref{IV:def:A4Y},
\[
(Y_\fl\varphi)(g_x)=p^{A_\fl}\sum_{b\in\IVB}\varphi\bigl(\gamma_{x,b}g_{o(x,b)}\kappa_{x,b}\bigr)=\sum_{b\in\IVB}p^{A_\fl}M(\gamma_{x,b})\,F(o(x,b))=(\IVA F)(x)
\]
by \eqref{IV:gf:A44m:entry} and \eqref{IV:eq:A44A}; and $(\IVA F)(x)=f(\IVA F)(g_x)$ by the definition of $f$. Both $Y_\fl\varphi$ and $f(\IVA F)$ lie in $S_0$
($T_{\fl,\fr}$ preserves $S_0$, \cref{IV:subsec:A4marks}) and agree at all $g_x$, so they are equal (Step~2). Thus $Y_\fl f=f\IVA$. Together with Steps~2
and~6 this proves the lemma: the edge data have rank $k$, degree $n=a$, type $\fr=\fr_p$, ring $R$ and the Frobenius cycle of
\cref{IV:lem:A44cyc}, $\#\IVX\cdot\#\IVI=\dim_\C S_0$, and $f\colon\cO_\iota^{\IVX\times\IVI}\to\Sint_{0,\iota}$ is an $\cO_\iota$-linear isomorphism with $Y_\fl f=f\IVA$.
 \end{proof}

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace size conditions and the constant]\label{IV:lem:A44sizes}
The following consequences of the scale inequalities hold for every exceptional $p<x_1$ (Part~II, Lemma (data-basic)(f), applied with $\fr=\fr_p=\lceil\log_pm\rceil\le\log_2m+1$):
\begin{equation}\label{IV:eq:A44scale}
2\fr_p\le k,\qquad m\fr_p^2\le k,\qquad a^4\le3^m,\qquad\bigl(m^2f^3k\,\fr_p\log x_1\bigr)^5x_1^{3\fr_p^2}\le a .
\end{equation}
Then the data of \cref{IV:lem:A44cyc} satisfy \eqref{IV:eq:A44size} with $k$, $n=a$, $\fr=\fr_p$, $\theta=1/(m^2f)$, and $3\IVcdiv\le12A_\fl/(mp)$.
\end{lemma}
\begin{proof}
$1\le o_0\le\fr_p$ (exceptional), so $\fr_p\ge1$; $0<\theta\le1$. Since $m\mid o=o_0L$ and $p\ge3$, $q_\fl=p^{o_0L}\ge3^m\ge a^4$. Next $L\le f$ (the letters are distinct
places), $\log q_\fl=o_0L\log p\le\fr_pf\log x_1$ and $P^{3\fr_p}=p^{3o_0\fr_p}\le x_1^{3\fr_p^2}$, so $(Lk\log q_\fl/\theta)^5P^{3\fr_p}\le(m^2f^3k\fr_p\log x_1)^5x_1^{3\fr_p^2}\le a$.
For the constant: $mp\le p^{\fr_p}p^{\fr_p}\le P^{2\fr_p}$ and $\fr_p^2/(kP)\le1/(mp)$ (as $m\fr_p^2\le k$, $p\le P$), so
$3\IVcdiv=3La(P^{-2\fr_p}+\fr_p^2/(kP))\le6La/(mp)=12A_\fl/(mp)$ by $A_\fl=aL/2$.
\end{proof}
 In the formal proof the inequalities \eqref{IV:eq:A44scale} are instances of the scale bounds of the data (Part~II, Definition~\xlab{def:data}): there
$a^4\le b^5$, $5\log b\le m$, $\fr_p\le l_0$ with $x_1^{3l_0^2}\le\sqrt b$, and $(m^2f^3k\,l_0\log x_1)^5\sqrt b\le a$. Part~II proves exactly these (Lemma (data-basic)(f)), from S1--S6, R1--R2 and $f\le x^{12}$; also every prime $p<13$ splits in $K$ (ibid.), so $P=p^{o_0}\ge5$ at exceptional $p$.

\begin{proof}[Proof of \cref{IV:cor:A44}]
By \cref{IV:lem:A44cyc,IV:lem:A44model,IV:lem:A44sizes}, \cref{IV:thm:A44} applies to $Y=Y_\fl$, $U=S_0$ and $f$ with $\cM=\Sint_{0,\iota}$, $\mu=j_0$: there is
$l\le(3\IVcdiv+j_0/(m^2f))\#\IVX\#\IVI\le(12A_\fl/(mp)+j_0/(m^2f))\dim S_0$ with $[\Sint_{0,\iota}:Y_\fl\Sint_{0,\iota}+p^{j_0}\Sint_{0,\iota}]\mid p^l$.
\end{proof}
\section{A5. Size, period, level, short sources}\label{IV:sec:A5}
\providecommand{\IVvt}{\vartheta}
\providecommand{\cKs}{c_K}
\providecommand{\area}{\operatorname{area}}
\providecommand{\chifin}{\chi_{\mathrm{fin}}}

\emph{What is proved.} This section proves the archimedean half of Theorem~A: the lift $\Bl^\Psi_1\varphi$ of a short source form is
not much larger than $\exp(\MM-m\cdot\rem+2\sum_p\gain_p\log p)$ at every conjugate (\cref{IV:prop:A53}), and the source space $S$ is
spanned by short integral forms (\cref{IV:lem:A55}). On the way it proves the exact period constant (\cref{IV:thm:A52}), a bound for
one theta kernel at all conjugates (\cref{IV:prop:A51}), the algebraic identity that turns the gains into prime sums and the level
estimate (\cref{IV:lem:A54}), and the size of the good projection (\cref{IV:lem:A56}).

\emph{Why it is needed.} Theorem~A(a) is a statement about $\|\Theta_1(P_s\varphi)\|_\sigma^2$ for \emph{every} $\sigma\in\Aut(\C)$. By the
seesaw identity (\cref{IV:thm:A3}) $\Theta_1(P_s\varphi)$ is, up to the rational factor $\cB$ and the good projection, a composite lift
along the definite chain $X_0\to\dots\to X_m$, i.e.\ a finite sum of products of $m$ theta kernels. Every factor must be bounded at every
conjugate, and the bound must be \emph{sharp in its main term}: the main term $m(\#\Phia\sinfty(a)+k\sum_\tau\sinfty(\kappa(\tau)))$ is
compared in \cref{IV:lem:A54} with the prime sums, and an additive error of size $\gg a\log b$ per lift would destroy the
comparison (second paper, \S5.3).

\emph{What it uses.} The objects of \cref{IV:subsec:objects}; the expansion of a chain datum into a weak chain datum (\cref{IV:lem:A40});
the description of the vacuum and of its translates as theta products (\cref{IV:prop:A14}); the Weil representation and its finite
part (Part~III, Definition~\xlab{p3:def:weilrep}); the Weil data $(\jmath,\alpha,\upsilon)$ of $E$ (Part~III, Lemma~\xlab{p3:lem:weildataexist}); classical facts on elliptic curves
with complex multiplication by $\cO_K$ (cited below, with hypotheses checked); Kronecker's first limit formula.

\emph{Main idea.} The values of the kernels are jets $Q(\partial)\theta(0)$ of theta series of Schwartz data. A jet is a Gaussian
integral of $Q(\bar y)$ against the theta series (the Bargmann--Fock reproducing formula), and the theta series of an integral datum
grows at most like $e^{|y|^2/2}$; so the jet along a Schur polynomial of a diagram with row lengths $l_i$ is bounded by
$\prod_i(l_i!\,T^{l_i})^{1/2}$ up to small factors, where $T$ is the squared modulus of the scale of the Taylor variable. A Galois
automorphism $\sigma$ maps the jets of one curve to the jets of the conjugate curve (\cref{IV:gf:CMtheta}, proved here; the main theorem of complex multiplication \cite[Thm.~5.4, p.~117]{Shimura1971} is the
corresponding statement for torsion points), with
the scale replaced by a conjugate scale; the Chowla--Selberg formula, in a form without $\Gamma$-values, shows that \emph{all} conjugate
scales have the same modulus. With the factor $\pi_M$ this modulus is $M/\Omega$, so $\log T=\log(M/\Omega)$ and one derivative of
order $l$ costs $\sinfty(l)=\log l!+l\log(M/\Omega)$ at every conjugate.

\emph{Where it is used.} In the proof of Theorem~A(a) (\cref{IV:sec:A6}); \cref{IV:thm:A52} also fixes the jet scale $\omega_0$ used in
the divisibility half (\cref{IV:sec:A1,IV:sec:A2}).

\emph{Mechanism.} \cref{IV:prop:A53} is the second of the two places where the factor $m$ arises (\emph{amplification}): sizes add along
the chain of $m$ lifts, exactly as valuations do in \cref{IV:lem:A41}. \cref{IV:lem:A54}(i) is where \emph{divisibility} is converted into
the prime sums; \cref{IV:lem:A54}(ii) is the place where the level $N$ absorbs $m$ copies of one per-lift excess. The remaining
statements are \emph{cost control}: all their losses are $\le\EE$ or $\le x^{99}$.

\subsection{Conventions}\label{IV:subsec:A5conv}
For a Weyl module $W_\lambda$ (Part~III, Definition~\xlab{p3:def:algform}, Lemma~\xlab{p3:lem:defalg}) we write $\wnorm{v}^2=v^*Gv$ for the rational positive definite Gram matrix $G$ of
$W_\lambda$ in its standard basis, and for $\sigma\in\Aut(\C)$ we write $\sigma v$ for the vector of conjugated coordinates. The form $G$ is
invariant under $\rho_\lambda(U)$ for unitary $U$ (at each place $\tau$), and its weight spaces for the diagonal torus are orthogonal
(they are distinct characters of a compact torus). For $l\in\N_0$ put
\[\sinfty(l)=\log l!+l\log(M/\Omega),\qquad \Omega=e^{\cKs}\,\frac{2\pi}{\rd_E},\qquad \cKs=\gamma-\frac{L'}{L}(1,\chi_K)\]
(Part~II; $L'/L(1,\chi_K)$ is real, so the real part in the opening is harmless). ``For $x$ sufficiently large'' refers to the scale
inequalities (S1)--(S6) of Part~II, Definition~\xlab{def:data}; the consequences used in Part~IV are collected in \cref{IV:lem:A5scales}.

\begin{lemma}[\NumberTag{GAL}\enspace automorphisms over $K$ suffice]\label{IV:lem:A50}
For every $\sigma\in\Aut(\C)$ there is $\sigma'\in\Aut(\C/K)$ with $|\sigma(z)|=|\sigma'(z)|$ for all $z\in\C$.
\end{lemma}
\begin{proof}
$\sigma$ maps $K$ to $K$ (it is Galois over $\Q$); either $\sigma|_K=\mathrm{id}$, and $\sigma'=\sigma$, or $\sigma|_K$ is complex conjugation $c$,
and $\sigma'=c\circ\sigma$ fixes $K$ and $|c\sigma(z)|=|\sigma(z)|$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace scale inequalities used in Part~IV]\label{IV:lem:A5scales}
For admissible data (Part~II, (S1)--(S6), (R1), (R2), (L1), (L3)), with $C=6q_1d(fk)^2$, $C_1=C_{\mathrm{vac}}+2d+6$ and $\Delta=2r^8$:
\begin{enumerate}[label=(Z\arabic*)]
\item\label{IV:Z1} $\lceil x_1\rceil x_1+\log N\le b$;
\item\label{IV:Z2} $x^{99}+4\EE+2b\le F$;
\item\label{IV:Z3} $C_1(q_1n_m^2+1)^2+fn_m^2\log(2a+4)+fn_m\le x^{50}$;
\item\label{IV:Z4} $(m+1)\Delta\le r^{16}$ and $a+b+a/x_1+r^{16}\le2a$;
\item\label{IV:Z5} $0\le\log(M/\Omega)$ and $\log(2a+1)+\log(M/\Omega)\le25\log b$;
\item\label{IV:Z6} $25mf\log b\,(b+a/x_1+n_mr^{16})\le\frac12\EE$;
\item\label{IV:Z7} $x^{70}+fm\frac\Delta2\log N+2(mx^{30}+x^{60}+mx^{50})+32fa\log b\le\frac12\EE$;
\item\label{IV:Z8} $m(1+\frac12\log a)\le a\log b$, and $|G|\le23\log b$ for $G=\log(M\rd_E/2\pi)$;
\item\label{IV:Z9} $4^fC^{3fa}\le e^{\EE}$;
\item\label{IV:Z10} $x^{30}+4\log\#\GG<x^{99}$, and $x^{29}(1+\log MN)+2fn_m^2\log(1+2C^3)\le x^{30}$;
\item\label{IV:Z11} $f/(N-1)\le b^{-8}\le\frac12$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use from Part~II (Definition~\xlab{def:data}, Lemmas~\xlab{lem:field}(c), \xlab{lem:data-basic}): $x\ge(\log b)^{100}$, $\log b\ge e^{10^{16}}$, $x\le x_1\le b^{10^{-6}}$, $x\le b^{10^{-12}}$ ((S2)--(S4)); $\sqrt x\le m\le2\sqrt x$,
$x^5\le r\le3x^5$; $f\le q_1\le x^{12}$, $\rd_E\le q_1d\le x^{13}$; $n_m\le12r\sqrt x\le36x^{5.5}$; $4r^{16}\le\kappa(\tau)\le b$; $C_1\le C_0\le\log\log b$; $b^{20}\le M\le b^{22}$
((L1)); $m\log b\le\log N_-\le\log N\le\log N_-+\sqrt{\log b}\le25m\log b$ ((L3), (d)); $|c_K|+2\le\log b$; $a=xb$, $\EE=fa\log^3b$, $F=\EE\log b$.
Then all polynomial expressions in $x$ of degree $\le100$, and $\log N\le50x$, are $\le b$, and $b\le a\le\EE$.
(Z1) $(x_1+1)x_1\le2b^{2\cdot10^{-6}}$ and $\log N\le50x$. (Z2) $x^{99}\le b\le\EE$, so the left side is $\le7\EE\le\EE\log b$.
(Z3) $(q_1n_m^2+1)^2\le(1300x^{23})^2$, $C_1\le x$, $\log(2a+4)\le3\log b\le3x^{1/100}$: the left side is $\le x^{48}$.
(Z4) $(m+1)2r^8\le r^{16}$ as $r\ge x^5$; $b+a/x_1+r^{16}\le3b\le a$ as $a/x_1\le b$ and $x\ge3$.
(Z5) $\log(M/\Omega)=\log M-c_K-\log2\pi+\log\rd_E$ lies between $20\log b-\log b\ge0$ and $22\log b+\log b+13\log x$; and $\log(2a+1)\le\log b+\log3x$.
(Z6) $b+a/x_1+n_mr^{16}\le3b$, so the left side is $\le150\sqrt x\,fb\log b\le\frac12fxb\log^3b$.
(Z7) $fm\frac\Delta2\log N\le x^{12}\cdot2\sqrt x\cdot3^8x^{40}\cdot50x\le x^{55}$; the polynomial terms are $\le5x^{71}\le\frac14\EE$, and $32fa\log b\le\frac14\EE$.
(Z8) $m(1+\frac12\log a)\le2\sqrt x\log b\le a\log b$; $0\le19\log b\le G\le23\log b$ is Part~II, Lemma~\xlab{lem:data-basic}(d).
(Z9) $\log C\le\log(6x^{13}\cdot x^{24}\cdot9x^{10})\le50\log x\le\log b$, so $f\log4+3fa\log C\le4fa\log b\le\EE$.
(Z10) $\#\GG$ divides $\prod_{i=0,1}\#\GL_r(\mathbb F_{p_i})^f$, so $\log\#\GG\le2fr^2\cdot11\log b\le x^{36}$; and $\log MN\le22\log b+50x\le51x$, $\log(1+2C^3)\le x^{1/100}$,
$fn_m^2\le x^{24}$. (Z11) $f\le b$ and $N-1\ge e^{m\log b}/2\ge b^9$.
\end{proof}

\subsection{A5.2. The period constant}\label{IV:subsec:A52}
We treat A5.2 first, since A5.1 depends on it. Throughout, $d$ is the prime of Part~II ($d\equiv7\bmod 8$, so $2$ splits in
$K=\Q(\sqrt{-d})$ and $d$ is the only ramified prime), $\omega_K=(1+\sqrt{-d})/2$, $h=h_K$, and $\cO_K^\times=\{\pm1\}$.

\begin{definition}[normalised CM lattices]\label{IV:def:cmlattice}
A \emph{normalised CM lattice} is a lattice $\Lambda\subset\C$ with $\cO_K\Lambda\subset\Lambda$, together with a point $t\in\frac12\Lambda\smallsetminus
\Lambda$ such that $\omega_Kt,\bar\omega_Kt\notin\Lambda$, normalised by $\wp_\Lambda''(t)=2$ (equivalently $g_2(\Lambda)=12\wp_\Lambda(t)^2-4$), and a
number $a_1$ with $a_1^2=12\wp_\Lambda(t)$. (This is the CM lattice of \cref{IV:def:CMlattice}; ``normalised'' recalls the scaling $\wp''(t)=2$.) Then $g_3=4e-8e^3$ with $e=\wp_\Lambda(t)$, and the discriminant is
\begin{equation}\label{IV:eq:disc}
\Delta(\Lambda)=g_2^3-27g_3^2=a_1^4-64 .
\end{equation}
$\area(\Lambda)$ is the area of a fundamental parallelogram. For $\sigma\in\Aut(\C/K)$ the \emph{conjugate} $\Lambda^\sigma$ is the lattice with
invariants $(\sigma g_2,\sigma g_3)$, with the point $t^\sigma\in\frac12\Lambda^\sigma$ determined by $\wp(t^\sigma)=\sigma(\wp_\Lambda(t))$ and with
$a_1^\sigma=\sigma(a_1)$; it is again a normalised CM lattice. We fix once a normalised CM lattice $\Lambda_0=\Omega_0\cO_K$ (the curve of
\cref{IV:sec:A1}).
\end{definition}
(The identity \eqref{IV:eq:disc} is a two-line computation: $\wp''(t)=6e^2-g_2/2$ and $4e^3-g_2e-g_3=0$ give $g_2=12e^2-4$,
$g_3=4e-8e^3$, and then $g_2^3-27g_3^2=144e^2-64=a_1^4-64$.) The point $t$ exists in every $\cO_K$-stable lattice: since $2$ splits,
$\Lambda/2\Lambda\cong\cO_K/2\cong\mathbb F_2\times\mathbb F_2$ has exactly one nonzero element killed by neither prime above $2$. The conjugate is again
$\cO_K$-stable because $\sigma$ fixes $K$ and so maps the endomorphism $\sqrt{-d}$ of the algebraic curve $y^2=4x^3-g_2x-g_3$ (whose pull-back
of $dx/y$ is $\sqrt{-d}\,dx/y$) to an endomorphism with the same pull-back.

We use the following classical facts.
\begin{enumerate}[label=(CM\arabic*)]
\item\label{IV:CM1} Every $\cO_K$-stable lattice is $u\fa$ with $u\in\C^\times$ and $\fa$ a fractional ideal, and $\area(u\fa)=|u|^2N(\fa)\sqrt d/2$
(since $\area(\cO_K)=\sqrt d/2$). For every fractional ideal $\fa$ and normalised $\Lambda$ there is $\mu\in\C^\times$ with $\mu\fa\Lambda$ normalised
(rescale; the normalisation fixes the scale up to a fourth root of unity).
\item\label{IV:CM2} \emph{Conjugation respects isogenies.} If $\mu\fa\Lambda\subset\Lambda'$ for normalised $\Lambda,\Lambda'$, then
$\sigma(\mu)\fa\Lambda^\sigma\subset\Lambda'^\sigma$ for $\sigma\in\Aut(\C/K)$; with equality if $\mu\fa\Lambda=\Lambda'$. Indeed for $a\in\fa$ the map
$z\mapsto\mu a z$ is an isogeny $\C/\Lambda\to\C/\Lambda'$, an algebraic morphism of the Weierstrass curves whose pull-back of the invariant
differential is $\mu a$; conjugating it by $\sigma$ gives an isogeny of the conjugate curves with pull-back $\sigma(\mu a)=\sigma(\mu)a$. The
reverse inclusion follows by applying this to $\mu^{-1}\fa^{-1}$.
\item\label{IV:CM3} \emph{Unit discriminant.} $\Delta(\Lambda)=a_1^4-64$ is a unit at every place $\iota$, for every normalised CM lattice
(here $d$ prime $\equiv7\bmod8$ is used).
\item\label{IV:CM4} \emph{Integrality of isogenies.} If $\mu\Lambda\subset\Lambda'$ for normalised CM lattices, then $|\iota(\mu)|\le1$ at every
$\iota$.
\item\label{IV:CM5} \emph{Odd class number.} $h$ is odd: by \cref{IV:gf:oddh} every ideal class is a square, i.e.\ squaring is surjective, hence bijective, on the finite group $\mathrm{Cl}(K)$, which therefore has no element of order $2$. (It is the case of one ramified prime of Gauss's genus theory: the $2$-rank of $\mathrm{Cl}(K)$ is one less than the number of primes ramified in $K$.)
\item\label{IV:CM6} $\zeta_K(s)=\zeta(s)L(s,\chi_K)$ for $s>1$, and $\zeta_K(s)=\sum_{\mathcal C}\zeta(s,\mathcal C)$ over the ideal classes
\cite[Ch.~VII, \S5, p.~458]{Neukirch1999}; the factorisation is \cite[Ch.~VII, Cor.~(10.5), p.~524]{Neukirch1999} for $K/\Q$, whose non-trivial Artin $L$-series has the Euler factors of $L(s,\chi_K)$: by the definition of the Artin $L$-series (\cite[Ch.~VII, \S10]{Neukirch1999}) the factor at $p$ is $\det(1-\varphi_p p^{-s};V^{I_p})^{-1}$, and by the decomposition law (\cite[Ch.~I, Props.~(8.3), (8.5)]{Neukirch1999}) $d$ is ramified (inertia acts by $-1$, factor $1=(1-\chi_K(d)d^{-s})^{-1}$), $2$ splits (Part~II, \xlab{lem:parameters}(c)), and an odd $p\ne d$ splits iff $\chi_K(p)=(\tfrac{-d}p)=1$ (inert otherwise, factor $(1+p^{-s})^{-1}$).
\item\label{IV:CM7} \emph{Kronecker's first limit formula} \cite[Ch.~I, \S1, Thm.~1, p.~13]{Siegel1961} (also \cite[Ch.~20, \S4, p.~273]{Lang1987}). For a lattice $L$ of area $A$
and discriminant $\Delta(L)$,
\[\sum_{0\ne\ell\in L}\Bigl(\frac{|\ell|^2}{A}\Bigr)^{-s}=\frac{\pi}{s-1}+\pi\Bigl(2\gamma-\log\frac{A\,|\Delta(L)|^{1/6}}{\pi^2}\Bigr)+O(s-1)
\qquad(s\downarrow1).\]
For $L=\Z+\Z\tau$ this is the usual form $\pi/(s-1)+2\pi(\gamma-\log2-\log(\sqrt{\Im\tau}\,|\eta(\tau)|^2))$, since
$|\Delta|=(2\pi)^{12}|\eta|^{24}$ and $A=\Im\tau$.
\end{enumerate}
\emph{Comments on \ref{IV:CM3}, \ref{IV:CM4}.} With $x(z)=\wp(z+t)-\wp(t)$ and $y(z)=\frac12(\wp'(z+t)-a_1x(z))$ the curve $\C/\Lambda$ has a Weierstrass
model $y^2+a_1xy=x^3+a_2x^2+a_4x$ whose coefficients are polynomials in $a_1$ and whose discriminant is $\Delta(\Lambda)$; its invariant
differential is $dz$. Given \ref{IV:CM3}, this is a model with good reduction at every place over a number field containing $a_1$.
\ref{IV:CM4} is proved in \cref{IV:gf:lem:isog}(i) (from \ref{IV:CM3}, through the integrality of torsion values of $\theta$; no reduction theory is used).
\ref{IV:CM3} is a unit statement for special values of a modular unit at a point of order two (Ramachandra, Robert; for what
\cite{KubertLang1981} covers see the remark at the end of the proof of \ref{IV:CM3}; attribution only); we prove it directly.
\begin{proof}[Proof of \ref{IV:CM3}]
\emph{Idea.} At a point $u$ of order two put $s(u)=288\wp(u)^2/\wp''(u)-64$, the discriminant of the lattice rescaled so that $\wp''(u)=2$; at $u=t$
it is $a_1^4-64$. The three values of $s$ on one lattice have sum $-48$ and product $-2^{12}$, and an isogeny of degree two relates the values
on its source and target. Following these isogenies once around the class group shows first that all values are integral (a norm $>1$ would
be replaced by its square root at each step and come back to itself) and then that the values at the points $t$ have product $\pm1$.
No integrality of isogenies or of modular functions is used.

\smallskip\emph{Step 1: three numbers attached to a lattice.} Let $L\subset\C$ be any lattice. A point $u\in\C$ has \emph{order two} if
$u\notin L$, $2u\in L$. For such $u$ put
\[
s_L(u)=\frac{288\,\wp_L(u)^2}{\wp_L''(u)}-64 .
\]
It depends only on $u$ modulo $L$. Let $u_1,u_2,u_3$ be the three points of order two modulo $L$ (so $u_1+u_2+u_3\in L$) and
$e_i=\wp_L(u_i)$. These are the three roots of $4X^3-g_2X-g_3$, and they are distinct \cite[Ch.~1, \S2, Thm.~5 and the text following it,
p.~11]{Lang1987}. Hence $e_1+e_2+e_3=0$, $g_2=-4(e_1e_2+e_1e_3+e_2e_3)$, and differentiating $\wp'^2=4\wp^3-g_2\wp-g_3$ gives
$\wp''=6\wp^2-g_2/2$ off $L$, so $\wp''_L(u_1)=6e_1^2-g_2/2=2(e_1-e_2)(e_1-e_3)\ne0$, and similarly for $u_2,u_3$. With $\delta_1=e_2-e_3$,
$\delta_2=e_3-e_1$, $\delta_3=e_1-e_2$ a direct computation (using $e_1=(\delta_3-\delta_2)/3$) gives
\[
s_L(u_1)=-\frac{16\,\delta_1^2}{\delta_2\delta_3},\qquad\text{and cyclically,}
\]
hence
\begin{equation}\label{IV:gf:eq:sumprod}
s_L(u_1)+s_L(u_2)+s_L(u_3)=-48,\qquad s_L(u_1)\,s_L(u_2)\,s_L(u_3)=-2^{12}.
\end{equation}
(The product is $-2^{12}\delta_1^2\delta_2^2\delta_3^2/(\delta_1\delta_2\delta_3)^2$. For the sum, multiply by $\delta_1\delta_2\delta_3$: it becomes
$-16(\delta_1^3+\delta_2^3+\delta_3^3)=-48\,\delta_1\delta_2\delta_3$ since $\delta_1+\delta_2+\delta_3=0$.) If $L$ carries the data of a normalised CM lattice
and $u=t$, then $\wp_L''(t)=2$ and $a_1^2=12\wp_L(t)$ give
\begin{equation}\label{IV:gf:eq:st}
s_L(t)=144\,\wp_L(t)^2-64=a_1^4-64 .
\end{equation}

\emph{Step 2: isogenies of degree two.} Let $L$ be a lattice with points of order two $u_1,u_2,u_3$, and let $L'$ be a lattice and $c\in\C^\times$ with
$L'=c\,(L+\Z u_1)$, i.e.\ $cx\in L'$ if and only if $x\in L$ or $x+u_1\in L$. We claim
\begin{equation}\label{IV:gf:eq:isog2}
s_L(u_1)\,s_{L'}(cu_2)=2^{12}.
\end{equation}
Recall $\wp_L''(y)=6\sum_{l\in L}(y-l)^{-4}$ for $y\notin L$ (differentiate $\wp_L'(y)=-2\sum_{l\in L}(y-l)^{-3}$, \cite[Ch.~1, \S2, p.~8]{Lang1987}) and $g_2(L)=60\sum_{0\ne l\in L}l^{-4}$ \cite[Ch.~1, \S2, Thm.~5, p.~11]{Lang1987}; the
sums converge absolutely. Since $c^{-1}L'$ is the disjoint union of $L$ and $L-u_1$, splitting the sums gives, for $y\notin L\cup(L-u_1)$,
\[
\wp''_{L'}(cy)=c^{-4}\bigl(\wp_L''(y)+\wp_L''(y+u_1)\bigr),\qquad g_2(L')=c^{-4}\bigl(g_2(L)+10\,\wp''_L(u_1)\bigr).
\]
Take $y=u_2$ (then $u_2\notin L$ and $u_2+u_1\equiv u_3\notin L$, so $cu_2\notin L'$, and $cu_2$ has order two modulo $L'$). With the expressions of
Step~1, $\wp''_{L'}(cu_2)=c^{-4}(\wp_L''(u_2)+\wp_L''(u_3))=2c^{-4}\delta_1^2$, and $g_2(L')=c^{-4}(g_2(L)+20(e_1-e_2)(e_1-e_3))$. Then
$\wp_{L'}(cu_2)^2=\frac16\bigl(\wp''_{L'}(cu_2)+\frac12g_2(L')\bigr)$, and substituting $e_3=-e_1-e_2$ one finds $\wp_{L'}(cu_2)^2=4e_1^2c^{-4}$. Hence
$s_{L'}(cu_2)=288\cdot4e_1^2/(2\delta_1^2)-64=64(9e_1^2-\delta_1^2)/\delta_1^2=-256\,\delta_2\delta_3/\delta_1^2$ (as $3e_1=\delta_3-\delta_2$ and
$\delta_1=-\delta_2-\delta_3$, $9e_1^2-\delta_1^2=-4\delta_2\delta_3$), and \eqref{IV:gf:eq:isog2} follows from Step~1.
(We checked the identities of Steps~1 and~2 also by a computer algebra computation; this is not used.)

\emph{Step 3: the points of order two of a CM lattice.} Let $(\Lambda,t,a_1)$ be a normalised CM lattice and $b\in\{\omega_K,\bar\omega_K\}$; then
$1-b=\bar b$. As $\omega_K\bar\omega_K=\frac{1+d}4$ is even ($d\equiv7\bmod8$) and $\omega_K^2=\omega_K-\omega_K\bar\omega_K$, multiplication by $b$ and by $1-b$
induces on the $\mathbb F_2$-plane $V=\frac12\Lambda/\Lambda$ two endomorphisms $P,\bar P$ with $P+\bar P=1$, $P\bar P=0$, $P^2=P$. They are non-zero, since
$bt,\bar bt\notin\Lambda$. Hence $V=PV\oplus\bar PV$ with both lines of dimension one, $PV=\{0,bt\}$, and:
\begin{enumerate}[label=(\alph*)]
\item the points of order two of $\Lambda$ are $bt$, $(1-b)t$, $t$ modulo $\Lambda$, and $bt+(1-b)t+t=2t\in\Lambda$;
\item for every $v$ with $2v\in\Lambda$, either $bv\in\Lambda$ or $b(v-t)\in\Lambda$ (as $bv\bmod\Lambda\in PV=\{0,Pt\}$).
\end{enumerate}
Let $\mathfrak h_b=\cO_K+\frac b2\cO_K$, a fractional ideal. Then $\mathfrak h_b\Lambda=\Lambda+\frac b2\Lambda=\Lambda+\Z\,bt$: the inclusion $\supset$ holds since
$bt=\frac b2(2t)$, and $\subset$ by (b) applied to $v=m/2$, $m\in\Lambda$. So if $(\Lambda',t',a_1')$ is a normalised CM lattice with
$\Lambda'=c\,\mathfrak h_b\Lambda$, then $cx\in\Lambda'$ if and only if $x\in\Lambda$ or $x+bt\in\Lambda$, and Step~2 applies with $u_1=bt$, $u_2=(1-b)t$,
$u_3=t$. Moreover $c(1-b)t\equiv(1-b)t'\pmod{\Lambda'}$: indeed $v=ct$ has $2v\in c\Lambda\subset\Lambda'$, so by (b) for $\Lambda'$ and $1-b$, either
$(1-b)ct\in\Lambda'$ or $(1-b)(ct-t')\in\Lambda'$; the first would mean $(1-b)t\in\Lambda$ or $(1-b)t+bt=t\in\Lambda$, both false. Writing $s$ for
$s_\Lambda$ and $s'$ for $s_{\Lambda'}$, \eqref{IV:gf:eq:isog2} and the periodicity of $s'$ give
\begin{equation}\label{IV:gf:eq:step}
s(bt)\,s'((1-b)t')=2^{12},\qquad\text{hence by \eqref{IV:gf:eq:sumprod} for }\Lambda':\qquad s'(bt')\,s'(t')=-s(bt).
\end{equation}

\emph{Step 4: one lattice in each class.} Every $\cO_K$-stable lattice $L$ is $u\fa$ with $\fa$ a fractional ideal (\ref{IV:CM1}; indeed for $0\ne\lambda\in L$ the
lattice $\lambda^{-1}L$ contains $\cO_K$, of the same rank two, hence with finite index $m$, so $m\lambda^{-1}L\subset\cO_K$ and $\lambda^{-1}L$ is a fractional ideal);
call $[\fa]$ its class.
Every class $\mathcal C$ contains a normalised CM lattice: given $\fa\in\mathcal C$, a point $t\in\frac12\fa\smallsetminus\fa$ as required exists (see the
paragraph after \cref{IV:def:cmlattice}), $\wp_{\fa}''(t)\ne0$ by Step~1, and for $\mu$ with $\mu^4=\wp_{\fa}''(t)/2$ the lattice $\mu\fa$ with the point
$\mu t$ satisfies $\wp''_{\mu\fa}(\mu t)=\mu^{-4}\wp''_{\fa}(t)=2$; any square root of $12\wp(\mu t)$ serves as $a_1$. Fix a normalised CM lattice
$\Lambda$ (the one in the statement) and choose normalised CM lattices $\Lambda_{\mathcal C}$, one in each class $\mathcal C\in\mathrm{Cl}(K)$, with
$\Lambda_{[\Lambda]}=\Lambda$. If $[\Lambda_{\mathcal C'}]=[\mathfrak h_b][\Lambda_{\mathcal C}]$, write $\Lambda_{\mathcal C}=u\fa$, $\Lambda_{\mathcal C'}=v\fa'$ with
$\fa'=\kappa\mathfrak h_b\fa$, $\kappa\in K^\times$; then $\Lambda_{\mathcal C'}=c\,\mathfrak h_b\Lambda_{\mathcal C}$ with $c=v\kappa/u$, and
\eqref{IV:gf:eq:step} applies. Put $g=[\mathfrak h_b]$ and, for each class $\mathcal C$,
\[
r(\mathcal C)=s_{\Lambda_{\mathcal C}}(bt_{\mathcal C}),\quad r'(\mathcal C)=s_{\Lambda_{\mathcal C}}((1-b)t_{\mathcal C}),\quad r_0(\mathcal C)=s_{\Lambda_{\mathcal C}}(t_{\mathcal C}).
\]
By \eqref{IV:gf:eq:sumprod} and \eqref{IV:gf:eq:step}, for every $\mathcal C$:
\begin{equation}\label{IV:gf:eq:cycle}
r(\mathcal C)+r'(\mathcal C)+r_0(\mathcal C)=-48,\qquad r(\mathcal C)\,r'(g\mathcal C)=2^{12},\qquad r(g\mathcal C)\,r_0(g\mathcal C)=-r(\mathcal C).
\end{equation}

\emph{Step 5: integrality.} Fix a place $\iota\colon\C\to\IVcp$ and write $|\cdot|$ for the absolute value of $\iota(\cdot)$. We claim $|r(\mathcal C)|\le1$
for all $\mathcal C$. Suppose $|r(\mathcal C)|>1$. By the second identity of \eqref{IV:gf:eq:cycle}, $|r'(g\mathcal C)|<1$ (as $|2^{12}|\le1$); by the first,
$|r(g\mathcal C)+r_0(g\mathcal C)|\le1$; by the third, $|r(g\mathcal C)r_0(g\mathcal C)|=|r(\mathcal C)|>1$. Two numbers with integral sum and product of
absolute value $>1$ have equal absolute values (if $|x|\ne|y|$ then $\max(|x|,|y|)=|x+y|\le1$, so $|xy|\le1$). Hence
$|r(g\mathcal C)|^2=|r(\mathcal C)|$, and in particular $|r(g\mathcal C)|>1$. Iterating, $|r(g^k\mathcal C)|^{2^k}=|r(\mathcal C)|$ for all $k\ge0$; for $k$ the
order of $g$ in the finite group $\mathrm{Cl}(K)$ this says $|r(\mathcal C)|^{2^k}=|r(\mathcal C)|$ with $k\ge1$, impossible for $|r(\mathcal C)|>1$. So $r$ is
integral; this holds for $b=\omega_K$ and for $b=\bar\omega_K$, and for $b=\bar\omega_K$ the number $r(\mathcal C)$ is $r'(\mathcal C)$ of $b=\omega_K$. By the
first identity of \eqref{IV:gf:eq:cycle}, $r_0(\mathcal C)=-48-r(\mathcal C)-r'(\mathcal C)$ is integral too.

\emph{Step 6: the product.} Take $b=\omega_K$. All $r(\mathcal C)\neq0$ by the second identity. Multiplying the third identity over all $\mathcal C$ and using that
$\mathcal C\mapsto g\mathcal C$ permutes $\mathrm{Cl}(K)$,
\[
\prod_{\mathcal C}r(\mathcal C)\cdot\prod_{\mathcal C}r_0(\mathcal C)=\prod_{\mathcal C}r(g\mathcal C)r_0(g\mathcal C)=(-1)^h\prod_{\mathcal C}r(\mathcal C),
\qquad\text{so}\qquad\prod_{\mathcal C}r_0(\mathcal C)=(-1)^h .
\]
The $r_0(\mathcal C)$ are integral at $\iota$ (Step~5) with product of absolute value one, so each is a unit at $\iota$. For $\mathcal C=[\Lambda]$,
$r_0(\mathcal C)=s_\Lambda(t)=a_1^4-64$ by \eqref{IV:gf:eq:st}. As $\iota$ was arbitrary, \ref{IV:CM3} is proved, for every prime $p$ (including $p=2$) and
every place over it.
\end{proof}
\begin{remark}
Only the splitting of $2$ in $K$ (through the point $t$ and Step~3) and the finiteness of $\mathrm{Cl}(K)$ were used; the oddness of $h$ (\ref{IV:CM5}) is
not needed. For $d=7$ ($h=1$) the three values $s$ on $\Lambda=\cO_K$ (suitably scaled) are $-1$ and the two roots of $X^2+47X+2^{12}$, in accordance with
\eqref{IV:gf:eq:sumprod}. In the literature this belongs to the unit property of Siegel units at CM points (Siegel, Ramachandra, Robert).
Kubert and Lang prove that the Siegel--Ramachandra invariant $g_{\mathfrak f}(C)$ is a unit when the least positive integer in $\mathfrak f$ is
composite \cite[Ch.~11, Thm.~1.2, p.~236]{KubertLang1981}; here the point has order two and $\mathfrak f=(2)=\mathfrak p\bar{\mathfrak p}$, so that integer is
$2$ and that theorem does not apply. The case of a conductor divisible by two distinct primes, which includes the present one, is attributed to G.~Robert (\emph{Unit\'es elliptiques}). Nothing of this is used; \ref{IV:CM3} is proved above. Consequence used below: since $a_1^4=(a_1^4-64)+64$, $a_1$ is integral at every
place (\cref{IV:gf:lem:a1}).
\end{remark}
 
\begin{theorem}[\NumberTag{ALG}\enspace the period constant; Chowla--Selberg without $\Gamma$-values]\label{IV:thm:A52}
The following conclusions hold for the lift.
\begin{enumerate}[label=(\roman*)]
\item There is $u\in\C^\times$, a unit at every $\iota$ ($|\iota(u)|=1$), such that for every $\sigma\in\Aut(\C/K)$
\[\area(\Lambda_0^\sigma)\,|\sigma(u)|^2=\frac{2\pi^2}{\sqrt d}\,e^{\cKs}.\]
\item Let $(\jmath,\alpha,\upsilon)$ be the Weil data of $E$ (Part~III, Lemma~\xlab{p3:lem:weildataexist}(a)), with $\jmath=-1/\sqrt{-d}$, let $\chifin(x)=\upsilon(x)|x|^{-1/2}$ on finite
ideles, $f=\#\Phi$, and let $s_0$ be the principal $f$-th root of $\chifin(\alpha)^{-1}$. Then $|\sigma(s_0)|^2=\rd_E/\sqrt d$ for every
$\sigma\in\Aut(\C/K)$.
\item Define the \emph{jet scale} $\omega_0=\dfrac{s_0}{u}\Bigl(\dfrac{2\pi}{\sqrt d}\Bigr)^{1/2}\dfrac1{\Omega_0}$. For $\sigma\in\Aut(\C/K)$ and any
$\Omega_\sigma\in\C^\times$ with $\area(\Lambda_0^\sigma)=|\Omega_\sigma|^2\sqrt d/2$, the \emph{conjugate jet scale}
$\omega_0^\sigma=\sigma(s_0/u)(2\pi/\sqrt d)^{1/2}/\Omega_\sigma$ satisfies $|\omega_0^\sigma|^2=1/\Omega$. In particular $|\omega_0|^2=1/\Omega$, and
\[|\sigma(\bar\pi_M)\,\omega_0^{\sigma'}|^2=|\sigma(\pi_M)\,\omega_0^{\sigma'}|^2=M/\Omega\qquad(\sigma\in\Aut(\C),\ \sigma'\in\Aut(\C/K)).\]
\end{enumerate}
\end{theorem}
The modulus of $\sigma(\omega_0)$ itself is meaningless for a wild $\sigma$; what A5.1 uses is the conjugate scale $\omega_0^\sigma$, which is the
scale at which $\sigma$ maps jets (\cref{IV:lem:A51conj}). The factor $(2\pi/\sqrt d)^{1/2}/\Omega_\sigma$ is the inverse square root of
$\pi/\area(\Lambda_0^\sigma)$; so $|\omega_0^\sigma|^2=|\sigma(s_0)|^2\pi/(|\sigma(u)|^2\area(\Lambda_0^\sigma))$.

\begin{proof}
(i) By \ref{IV:CM5} choose fractional ideals $\fa_{\mathcal C}$, one in each class $\mathcal C$, with $\prod_{\mathcal C}\fa_{\mathcal C}=\cO_K$: take any
representatives $\mathfrak b_{\mathcal C}$ and put $\fa_{\mathcal C}=\mathfrak b_{\mathcal C^2}/\mathfrak b_{\mathcal C}$; it lies in $\mathcal C^2\mathcal C^{-1}=\mathcal C$,
and the product is $1$ because $\mathcal C\mapsto\mathcal C^2$ is a permutation. By \ref{IV:CM1} choose $\mu_{\mathcal C}\in\C^\times$ such that
$D_{\mathcal C}=\mu_{\mathcal C}\fa_{\mathcal C}\Lambda_0$ is normalised, and choose $u$ with
\[u^{12h}=\prod_{\mathcal C}\mu_{\mathcal C}^{12}\,\Delta(D_{\mathcal C}).\]
\emph{$u$ is a unit.} For $a\in\fa_{\mathcal C}$, $\mu_{\mathcal C}a\Lambda_0\subset D_{\mathcal C}$, so $\mu_{\mathcal C}a$ is integral at every $\iota$ by \ref{IV:CM4}. As
$\prod\fa_{\mathcal C}=\cO_K\ni1$, we can write $1=\sum_r\prod_{\mathcal C}a_{\mathcal C,r}$ with $a_{\mathcal C,r}\in\fa_{\mathcal C}$, so
$\prod_{\mathcal C}\mu_{\mathcal C}=\sum_r\prod_{\mathcal C}(\mu_{\mathcal C}a_{\mathcal C,r})$ is integral. The same argument for $\mu_{\mathcal C}^{-1}\fa_{\mathcal C}^{-1}D_{\mathcal C}=\Lambda_0$
shows that $\prod\mu_{\mathcal C}^{-1}$ is integral. With \ref{IV:CM3}, $u^{12h}$ and hence $u$ is a unit at every $\iota$.

\emph{The area.} Fix $\sigma\in\Aut(\C/K)$ and put $E_{\mathcal C}=D_{\mathcal C}^\sigma$. By \ref{IV:CM2}, $E_{\mathcal C}=\sigma(\mu_{\mathcal C})\fa_{\mathcal C}\Lambda_0^\sigma$; writing
$\Lambda_0^\sigma=v\mathfrak b$ (\ref{IV:CM1}), $E_{\mathcal C}$ lies in the class $\mathcal C[\mathfrak b]$, so the $E_{\mathcal C}$ represent every class once. By \ref{IV:CM1},
$\area(E_{\mathcal C})=|\sigma\mu_{\mathcal C}|^2N(\fa_{\mathcal C})\area(\Lambda_0^\sigma)$, and $\Delta(E_{\mathcal C})=\sigma(a_1(D_{\mathcal C}))^4-64=\sigma(\Delta(D_{\mathcal C}))$ by
\eqref{IV:eq:disc}. Since $\prod N(\fa_{\mathcal C})=1$,
\begin{equation}\label{IV:eq:prodarea}
\prod_{\mathcal C}\area(E_{\mathcal C})\,|\Delta(E_{\mathcal C})|^{1/6}=\area(\Lambda_0^\sigma)^h\prod_{\mathcal C}|\sigma\mu_{\mathcal C}|^2|\sigma\Delta(D_{\mathcal C})|^{1/6}
=\bigl(\area(\Lambda_0^\sigma)|\sigma(u)|^2\bigr)^h .
\end{equation}
Now apply \ref{IV:CM7} to each $E_{\mathcal C}=v_{\mathcal C}\mathfrak c_{\mathcal C}$. For $\ell=v_{\mathcal C}y$, $y\in\mathfrak c_{\mathcal C}$, we have
$|\ell|^2/\area(E_{\mathcal C})=\frac2{\sqrt d}N(y)/N(\mathfrak c_{\mathcal C})$, and $y\mapsto(y)\mathfrak c_{\mathcal C}^{-1}$ maps $\mathfrak c_{\mathcal C}\smallsetminus0$ two-to-one onto the
integral ideals in the class of $\mathfrak c_{\mathcal C}^{-1}$. Summing over $\mathcal C$ and using \ref{IV:CM6},
\[\sum_{\mathcal C}\sum_{0\ne\ell\in E_{\mathcal C}}\Bigl(\frac{|\ell|^2}{\area(E_{\mathcal C})}\Bigr)^{-s}=2\Bigl(\frac{\sqrt d}2\Bigr)^{s}\zeta(s)L(s,\chi_K).\]
As $s\downarrow1$ the right side is $\frac{\sqrt d\,L(1)}{s-1}+\sqrt d\,L(1)\bigl(\gamma+\frac{L'}{L}(1)+\log\frac{\sqrt d}2\bigr)+O(s-1)$ (write $L=L(\cdot,\chi_K)$;
$(s-1)\zeta(s)=1+\gamma(s-1)+\dots$). The left side is $\frac{h\pi}{s-1}+\pi\sum_{\mathcal C}\bigl(2\gamma-\log(\area(E_{\mathcal C})|\Delta(E_{\mathcal C})|^{1/6}/\pi^2)\bigr)+O(s-1)$.
Comparing residues gives $\sqrt d\,L(1)=h\pi$ (the class number formula), and then comparing constant terms,
\[\frac1h\sum_{\mathcal C}\log\bigl(\area(E_{\mathcal C})|\Delta(E_{\mathcal C})|^{1/6}\bigr)=2\gamma+2\log\pi-\gamma-\frac{L'}{L}(1)-\log\frac{\sqrt d}2
=\log\frac{2\pi^2}{\sqrt d}+\cKs .\]
By \eqref{IV:eq:prodarea} the left side is $\log(\area(\Lambda_0^\sigma)|\sigma(u)|^2)$. This proves (i).

(ii) \emph{A power of $s_0$ lies in $K$.} Let $\fa_\alpha$ be the ideal of $\alpha$ and $n\ge1$ with $\fa_\alpha^n=(y)$, $y\in E^\times$; then
$\alpha^n=y\varepsilon$ with $\varepsilon$ a finite unit idele. The character $\chi=\upsilon|\cdot|^{-1/2}$ is trivial on $E^\times$, $\upsilon$ is trivial on finite
unit ideles (Part~III, Definition~\xlab{p3:def:weildata}(c)(ii): $\upsilon(x)=\prod_\tau x_\tau/|x_\tau|$ when $x_f\in\hat\cO^\times$), and at infinity $\chi_\infty(y)=\prod_\tau\frac{\tau(y)}{|\tau(y)|}\,|\tau(y)|^{-1}
=\prod_\tau\tau(\bar y)^{-1}$ (complex places, $|y|_\tau=|\tau y|^2$). Hence $\chifin(\alpha)^n=\chifin(y)=\chi_\infty(y)^{-1}=\prod_{\tau\in\Phi}\tau(\bar y)$, the norm
from $E$ to $K$ of $\bar y$ (the $\tau\in\Phi$ are the embeddings of $E$ over $K$). So $s_0^{fn}\in K$, $\sigma(s_0)^{fn}=s_0^{fn}$, and
$|\sigma(s_0)|=|s_0|$.

\emph{The modulus.} $|s_0|^{2f}=|\chifin(\alpha)|^{-2}=|\alpha|_{\Af}$ ($\upsilon$ is unitary). The Weil data satisfy $\ord_w(\jmath\alpha\bar\alpha)=-\ord_w(\mathfrak d_E)$ at
every finite $w$ (Part~III, Definition~\xlab{p3:def:weildata}(b)), so $|\alpha|_{\Af}^2\,|\jmath|_{\Af}=N(\mathfrak d_E)=|\mathrm{disc}(E)|$, and by the product formula
$|\jmath|_{\Af}^{-1}=|\jmath|_\infty=\prod_\tau|\tau(\jmath)|^2=d^{-f}$ since $\tau(\jmath)=i/\sqrt d$. Hence $|\alpha|_{\Af}=|\mathrm{disc}(E)|^{1/2}d^{-f/2}=(\rd_E/\sqrt d)^f$,
as $[E:\Q]=2f$. So $|s_0|^2=\rd_E/\sqrt d$.

(iii) By (i) and (ii), $|\omega_0^\sigma|^2=\dfrac{|\sigma s_0|^2}{|\sigma u|^2}\cdot\dfrac{2\pi}{\sqrt d}\cdot\dfrac{\sqrt d}{2\area(\Lambda_0^\sigma)}
=\dfrac{\rd_E}{\sqrt d}\cdot\dfrac{\pi\sqrt d}{2\pi^2e^{\cKs}}=\dfrac{\rd_E}{2\pi e^{\cKs}}=\dfrac1\Omega$. For $\sigma=1$ we have $\Lambda_0^1=\Lambda_0$ and
may take $\Omega_1=\Omega_0$. Finally $\pi_M\in\cO_K$ has $\pi_M\bar\pi_M=M$, and $\sigma(\pi_M),\sigma(\bar\pi_M)\in\{\pi_M,\bar\pi_M\}$, so
$|\sigma(\pi_M)|^2=|\sigma(\bar\pi_M)|^2=M$.
\end{proof}

\begin{remark}[exactness and comparison]\label{IV:rem:A52}
The constant is exact: no factor depending on $\sigma$ survives, and the constant $\cKs$ is the one in $\smain$ (Part~II), so that it
cancels in \cref{IV:lem:A54}(ii). This is why the normalisation of the lattice ($\wp''(t)=2$ at the $2$-torsion point $t$) matters: it makes
the discriminants units (\ref{IV:CM3}), so that the unit $u$ absorbs them, and it fixes the area of the conjugates through
\eqref{IV:eq:prodarea}. The argument goes back to Chowla--Selberg \cite{ChowlaSelberg1967}, with the step ``express the
mean of $\log(\area|\Delta|^{1/6})$ through $\Gamma$-values'' replaced by ``leave it as $L'/L(1,\chi_K)$''.
\end{remark}

The divisibility half (\cref{IV:sec:A1}) uses the $\ell$-adic size of the numerator $u_0:=s_0/u$ of $\omega_0=u_0(2\pi/\sqrt d)^{1/2}/\Omega_0$.
\begin{proposition}[\NumberTag{ALG}\enspace the numerator of the jet scale at $\ell$-adic places]\label{IV:prop:A52adic}
Let $\iota$ lie over $\ell$ and $\tau\in\Phi$, and let $w=w(\iota,\tau)$ be the finite place of $E$ induced by $y\mapsto\iota(\tau(\bar y))$. Then
$|\iota(u_0)|=|\iota(s_0)|=|\alpha_w|_w^{-1}$ (the absolute value of $\C_\ell$ on both sides). Consequently (J1) $\iota(u_0\,\tau(\bar y))$ is integral whenever $\alpha^{-1}y$
is integral at $w$, and (J2) $u_0$ is a unit at $\iota$ when $\ell\nmid q_1$.
\end{proposition}
\begin{proof}
\emph{Conventions.} For $\tau\in\Phi$ the map $y\mapsto\iota(\tau(\bar y))$ is a field embedding $E\to\C_\ell$; it defines the finite place $w=w(\iota,\tau)$
and the absolute value $|y|_w:=|\iota(\tau(\bar y))|$ on $E$, which extends to $E_w$ (still written $|\cdot|_w$; $|\alpha_w|_w$ is the absolute
value of the $w$-component of $\alpha$). Since $\tau$ is the identity on $K$, all $w(\iota,\tau)$, $\tau\in\Phi$, lie over the same place $v$ of $K$,
the one defined by $x\mapsto\iota(\bar x)$. Recall (Part~III, Lemma~\xlab{p3:lem:weildataexist}(b)) that $\alpha_w=P'(\zeta)^{-1}$ ($P=\Phi_{q_1}$) if $w\mid\beta_K$
and $\alpha_w=1$ otherwise, and that $P'(\zeta)\mid q_1$ in $\cO_E$.

\emph{Step 1: $|\iota\chifin(\alpha)|=\prod_{\tau\in\Phi}|\alpha_{w(\iota,\tau)}|_{w(\iota,\tau)}$.} As in the proof of \cref{IV:thm:A52}(ii), choose $n\ge1$ and $y\in E^\times$ with
$\fa_\alpha^n=(y)$, so $\alpha^n=y\varepsilon$ with $\varepsilon$ a finite unit idele, and $\chifin(\alpha)^n=\chifin(y)\chifin(\varepsilon)=\prod_{\tau\in\Phi}\tau(\bar y)$
(there: $\chifin(\varepsilon)=1$, and $\chifin(y)=\chi_\infty(y)^{-1}$ since $\chi$ is trivial on $E^\times$). Hence
\[
|\iota\chifin(\alpha)|^n=\prod_\tau|\iota(\tau(\bar y))|=\prod_\tau|y|_{w(\iota,\tau)}=\prod_\tau|\alpha_{w(\iota,\tau)}|^n_{w(\iota,\tau)},
\]
the last step because $y=\alpha^n\varepsilon^{-1}$ in $E_w^\times$ and $|\varepsilon_w|_w=1$. Take $n$-th roots.

\emph{Step 2: the factors are equal.} If $v\nmid\beta_K$, then no $w(\iota,\tau)$ divides $\beta_K$ (as $\beta_K\in K$), and every factor is $1$. If
$v\mid\beta_K$, every $w=w(\iota,\tau)$ divides $\beta_K$ and $|\alpha_w|_w=|P'(\zeta)|_w^{-1}=|\iota(\tau(\overline{P'(\zeta)}))|^{-1}$. Every conjugate
$\rho(P'(\zeta))=P'(\rho(\zeta))$, $\rho\in\Gal(E/K)$, generates the same ideal as $P'(\zeta)$ (the different of $E/K$ is Galois stable), so it is $\eta_\rho P'(\zeta)$ with
$\eta_\rho\in\cO_E^\times$; this includes $\overline{P'(\zeta)}=P'(\zeta^{-1})$ ($P$ has rational coefficients; $\zeta\mapsto\zeta^{-1}$ is in $\Gal(E/K)$). Fix $\tau_1\in\Phi$ and write
$\tau=\tau_1\circ\rho$. Then $\iota\tau(\overline{P'(\zeta)})=\iota\tau_1\bigl(\rho(\eta_{c})\,\eta_\rho\,P'(\zeta)\bigr)$, where $\overline{P'(\zeta)}=\eta_cP'(\zeta)$, and the images under
$\iota\tau_1$ of units of $\cO_E$ have absolute value $1$ (they and their inverses are integral). Hence $|\alpha_w|_w=|\iota\tau_1(P'(\zeta))|^{-1}$ for every $\tau$.

\emph{Step 3: conclusion.} By Steps 1, 2 and $s_0^f=\chifin(\alpha)^{-1}$, $|\iota(s_0)|^f=|\alpha_w|_w^{-f}$ for $w=w(\iota,\tau)$, any $\tau$; so $|\iota(s_0)|=|\alpha_w|_w^{-1}$,
and $|\iota(u_0)|=|\iota(s_0)|/|\iota(u)|=|\iota(s_0)|$ by \cref{IV:thm:A52}(i). (J1): for $y\in E$, $|\iota(u_0\,\tau(\bar y))|=|\alpha_w|_w^{-1}|y|_w=|\alpha_w^{-1}y|_w\le1$ if
$\alpha^{-1}y$ is integral at $w$. (J2): if $\ell\nmid q_1$, then $w\nmid q_1$, so $P'(\zeta)$ (a divisor of $q_1$) is a unit at $w$, $|\alpha_w|_w=1$ in both cases of Step~2, and
$|\iota(u_0)|=1$.
 \end{proof}

\subsection{A5.1. One kernel at all conjugates}\label{IV:subsec:A51}
\emph{The kernel values.} Fix $j<m$ and let $V_j=\Hom(X_j,X_{j+1})$, a standard definite Hermitian space of rank $n_jn_{j+1}$; its Fock
coordinates are $z=(z_{\tau,b,a})$, $\tau\in\Phi$, $a<n_j$, $b<n_{j+1}$, $N_j=f\,n_jn_{j+1}$ complex variables, and we write $z_\tau$ for the
$n_{j+1}\times n_j$ matrix at $\tau$. For $F$ in the finite part $\cS_f(V_j)$ of the Weil representation (the span of the finite Heisenberg
translates of the vacuum; Part~III, \S\xlab{p3:subsec:weilrep}) and $c\in\C^\times$ let $G^{c}_F\in\C[[z]]$ be the Taylor series at $0$ of the theta function
of $F$ in the Fock coordinates, with all variables scaled by $c$, so that $G^{c}_F(z)=G^1_F(cz)$. For a polynomial $Q$ write
$J_Q(G)=Q(\partial)G\,(0)$; if $Q$ is homogeneous of degree $l$, $J_Q(G^c_F)=c^lJ_Q(G^1_F)$. The \emph{kernel value} of the $(j+1)$-st lift
at a datum $\phi$ and finite points $g\in\U(X_j)(\Af)$, $h\in\U(X_{j+1})(\Af)$ is the linear map
$K^{(j)}_\phi(g,h)\colon W_\lambda(X_j)\to W_\lambda(X_{j+1})$ with matrix coefficients
\begin{equation}\label{IV:eq:kernelvalue}
\eta^{\mathsf T}K^{(j)}_\phi(g,h)\,\xi=J_{P_{\eta,\xi}}\bigl(G^{\pi_M\omega_0}_{\omega(g,h)\phi}\bigr),\qquad P_{\eta,\xi}(z)=\eta^{\mathsf T}\rho_\lambda(z)\,\xi,
\end{equation}
where $\rho_\lambda(z)=\bigotimes_\tau\rho_{\lambda_\tau}(z_\tau)$ is the Schur matrix of the diagram of $\lambda$ at $\tau$ formed by the columns of height
$<n_{j+1}$ (a polynomial map $\Hom(\C^{n_j},\C^{n_{j+1}})\to\Hom(W_{\lambda_\tau}(\C^{n_j}),W_{\lambda_\tau}(\C^{n_{j+1}}))$), and $\omega(g,h)$ is the
Weil action of the dual pair with the lift characters of the trivial twist. For every finite datum $\phi$ and every algebraic form $F$ on $X_j$ (of any open level) the
\emph{lift} with datum $\phi$ is
\begin{equation}\label{IV:eq:liftdef}
(L_{j,\phi}F)(h)=[K_0(X_j):K_j]\int_{\U(X_j)(E^+)\backslash\U(X_j)(\Af)}K^{(j)}_\phi(g,h)F(g)\,dg ,
\end{equation}
with the Haar measure of Part~III (Definition~\xlab{p3:def:measures}: the stabiliser $K_0(X_j)$ of $\hat\cO^{n_j}$ has volume one; $K_j\subset K(\pi_M)\subset K_0(X_j)$). The
integrand is left invariant under the rational points, by the equivariance of the jet kernel under rational $(\gamma,\gamma')$ (Part~III, Lemma~\xlab{p3:lem:definitelift}) and $F(\gamma g)=\rho(\gamma)F(g)$, and it is locally constant. \emph{Class-sum form.} If $\omega(k,1)\phi=\phi$ for all $k\in K_j$ and $F$ has level $K_j$, the integrand is right $K_j$-invariant; since $\U(X_j)(E^+)\cap g_cK_jg_c^{-1}=1$
(neatness, \cref{IV:def:chain}(iii)), the quotient is the disjoint union of the sets $\U(X_j)(E^+)\backslash\U(X_j)(E^+)g_cK_j$, each of volume $\operatorname{vol}(K_j)=[K_0(X_j):K_j]^{-1}$, and
\[(L_{j,\phi}F)(h)=\sum_cK^{(j)}_\phi(g_c,h)F(g_c)\]
over representatives $g_c$ of the classes $\U(X_j)(E^+)\backslash\U(X_j)(\Af)/K_j$. For a datum not fixed by $\omega(K_j,1)$ (a single translate $\phi_j(x)$ of the plain chain, or an evaluated datum $\mathrm{ev}_\vartheta(y)$ of \cref{IV:sec:A3}) the class sum depends on the representatives and is not used; only \eqref{IV:eq:liftdef} is. By Part~III, Lemma~\xlab{p3:lem:definitelift} (proved there from the cited base items), applied with an open $K\subset K_j$ fixing $\phi$ (it exists since $\phi$ is smooth; $K$ is neat as a subgroup of $K_j$), the theta lift with the joint harmonic at infinity and finite datum $\phi$ is $\beta/[K_0:K]$ times the class sum over $\U(X_j)(E^+)\backslash\U(X_j)(\Af)/K$, i.e.\ $\beta\int K^{(j)}_\phi(g,h)F(g)\,dg$ up to the fixed scaling of the jet kernel, i.e.\ $\beta'/[K_0(X_j):K_j]$ times $L_{j,\phi}F$, with $\beta'\neq0$ independent of $\phi$, $\vartheta$ and $F$. The constant $\beta'/[K_0(X_j):K_j]$ depends only on $j$; it is absorbed into the linear forms of \cref{IV:lem:A3fock}, hence into the internal constant $c_0$ (\cref{IV:prop:A3c0}) and the seesaw constant $\css$. No other constant of Theorem~A depends on this normalisation: $\cB$ is built from gains and losses only, and the divisibility and size bounds are proved for chains with jointly invariant data (\cref{IV:lem:A4classsum,IV:lem:A53exp}), whose values are class sums with coefficient one.

Write $\mathrm{row}^{(j)}_i(\tau)=\sum_{i<h<n_{j+1}}c_\tau(h)$ for the length of row $i$ ($i\ge0$) of that diagram.

\begin{proposition}[\NumberTag{ALG}\enspace one kernel at all conjugates]\label{IV:prop:A51}
Let $j<m$, $x_j\in\Hom(X_j,X_{j+1})(\Af)$, and let $\phi=\phi_j(x)$ be the Heisenberg translate by $x_j$ of the integral vacuum $\theta^\circ$ of
$V_j$. For all $\sigma\in\Aut(\C)$, $g$, $h$ and $\xi\in W_\lambda(X_j)$,
\[\wnorm{\sigma\bigl(K^{(j)}_\phi(g,h)\xi\bigr)}\le\exp\Bigl(x^{50}+\frac12\sum_{\tau\in\Phi}\sum_{i<n_j}\sinfty\bigl(\mathrm{row}^{(j)}_i(\tau)\bigr)\Bigr)\,
\wnorm{\sigma\xi}.\]
In particular the squared norm is multiplied by at most $\exp(2x^{50}+\sum_\tau\sum_{i<n_j}\sinfty(\mathrm{row}^{(j)}_i(\tau)))$.
\end{proposition}

The proof rests on four lemmas. The first is classical.

\begin{lemma}[\AnalysisTag{ANA}\enspace Bargmann--Fock reproducing formula]\label{IV:lem:A51BF}
Let $G$ be entire on $\C^N$ with $|G(y)|\le Ce^{|y|^2/2}$, and $d\mu=\pi^{-N}d\lambda$ ($\lambda$ Lebesgue measure). For every polynomial $Q$,
\[Q(\partial)G\,(0)=\int_{\C^N}Q(\bar y)\,G(y)\,e^{-|y|^2}\,d\mu(y),\qquad\text{hence}\qquad|Q(\partial)G(0)|\le C\int|Q(\bar y)|e^{-|y|^2/2}d\mu(y).\]
\end{lemma}
\begin{proof}
Write $G=\sum_\beta c_\beta y^\beta$. On the polydisc $\{|y_i|<R\}$ the series converges uniformly, and by rotation invariance in each
coordinate $\int_{|y_i|<R}\bar y^\alpha y^\beta e^{-|y|^2}d\mu=\delta_{\alpha\beta}\prod_i\gamma(\alpha_i+1,R^2)$ (lower incomplete Gamma function). So the integral over
the polydisc of $\bar y^\alpha G(y)e^{-|y|^2}$ is $c_\alpha\prod_i\gamma(\alpha_i+1,R^2)\to c_\alpha\,\alpha!=\partial^\alpha G(0)$; the integrand is
integrable on $\C^N$ by the growth bound, so the limit is the integral over $\C^N$. Linearity in $Q$ gives the formula.
(This is Bargmann's reproducing formula for the Fock space \cite[\S1c, (1.9), p.~194]{Bargmann1961}; the short proof is included for the growth condition used here.)
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Schur matrices]\label{IV:lem:A51schur}
Let $\lambda$ be a family of Young diagrams (one per $\tau$) with row lengths $l_{\tau,i}$, all columns of height $\le n\le n'$, and let
$z_\tau\in\Hom(\C^n,\C^{n'})$. There are $\varrho_{\tau,i}\ge0$ ($i<n$) with $\sum_i\varrho_{\tau,i}\le\sum_{a,b}|z_{\tau,b,a}|^2$ and
$\wnorm{\rho_\lambda(z)\xi}^2\le\prod_{\tau,i}\varrho_{\tau,i}^{\,l_{\tau,i}}\,\wnorm\xi^2$ for all $\xi$.
\end{lemma}
\begin{proof}
At each $\tau$ write $z_\tau=U\,D\,V$ (singular value decomposition) with $U\in\U(n')$, $V\in\U(n)$ and $D$ the $n'\times n$ matrix with diagonal
$d_1\ge\dots\ge d_n\ge0$; put $\varrho_{\tau,i}=d_{i+1}^2$, so $\sum_i\varrho_{\tau,i}=\sum|z_{\tau,b,a}|^2$. As $\rho_{\lambda_\tau}$ is multiplicative and the
Gram forms are unitarily invariant, it suffices to treat $D$. $\rho_{\lambda_\tau}(D)$ maps the weight space of weight $\nu$ to the weight space of
the same weight, multiplying by $\prod_id_i^{\nu_i}$; weight spaces are orthogonal; and every weight $\nu$ of $W_{\lambda_\tau}$ is dominated by
$\lambda_\tau=(l_{\tau,0},l_{\tau,1},\dots)$, so $\prod_id_i^{\nu_i}\le\prod_id_i^{l_{\tau,i}}$ because the $d_i$ decrease (for $d_i>0$; if some
$d_i=0$ both sides vanish unless $\nu$ avoids $i$, in which case the inequality is trivial). Taking the tensor product over $\tau$ gives the
claim.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace a finite datum is determined by its jet series]\label{IV:gf:jetinj}
Let $V=I_{n_V}$ be a standard definite space, $c\in\C^\times$ and $F\in\cS_f(V)$. If $G^c_F=0$, then $F=0$.
\end{lemma}
\begin{proof}
(1) Since $G^c_F(z)=G^1_F(cz)$ and $c\neq0$, $G^1_F=0$. By the Fock formula, Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T4),
$\theta(\varrho(y_\infty)F)=0$ for every archimedean vector $y_\infty$ (adelic vector with finite component $0$); here $\theta$ is the theta functional.
(2) Suppose $F\neq0$. By Step~1 of the proof of \cref{IV:gf:psiconj} (which uses only $F\in\cS_f(V)$, not the jet identity) there is an integer
$m\ge1$ with $\varrho(\alpha y)F=\lambda(y)F$, $\lambda(y)\in\C$, for every $y\in m\hat\cO^{n_V}$; $\lambda(y)\neq0$ because $\varrho(\alpha y)$ is invertible.
Let $x$ be any adelic vector. The rational vectors $\Lambda_V=E^{n_V}$ (the frame of $I_{n_V}$ is the identity) are dense in the finite vectors
$\mathbb A_{E,f}^{n_V}$: $\mathbb A_{E,f}=\bigcup_{k\ge1}k^{-1}\hat\cO$ and $\cO_E$ is dense in $\hat\cO=\varprojlim\cO_E/k\cO_E$. As $\alpha$ is an idele,
$x_f+\alpha m\hat\cO^{n_V}$ is open, so there is $\gamma\in\Lambda_V$ with $w=x-\gamma$ satisfying $w_f\in\alpha m\hat\cO^{n_V}$.
(3) Write $w=w_\infty+w_f$ (archimedean and finite components). Then $\varrho(w_\infty)\varrho(w_f)=\beta(w_\infty,w_f)\varrho(w)$ with $\beta(w_\infty,w_f)=1$,
because the hermitian form of two adelic vectors with disjoint supports is $0$ (Part~III, Lemma~\xlab{p3:gf:lem:model}(d) and the formula
$\beta_V(u,u')=\psi_E(\tfrac12\jmath h_\varepsilon(u',u))$ of Part~III, \S\xlab{p3:gf:subsubsec:realisation}, whose form $h_\varepsilon$ is a sum of local terms). Also $\varrho(\gamma)\varrho(w)=\beta(\gamma,w)\varrho(x)$ with $\beta(\gamma,w)\neq0$, and
$\theta\circ\varrho(\gamma)=\theta$ (rational invariance, Part~III, Definition~\xlab{p3:gf:def:thetafunctional}). Hence
\[
\theta(\varrho(x)F)=\beta(\gamma,w)^{-1}\theta(\varrho(w)F)=\beta(\gamma,w)^{-1}\lambda(\alpha^{-1}w_f)\,\theta(\varrho(w_\infty)F)=0
\]
by (1). (4) So $\theta(\varrho(x)F)=0$ for every adelic $x$, and Part~III, Proposition~\xlab{p3:gf:prop:theta}(c) gives $F=0$, a contradiction.

\emph{Dependence.} Step (1) rests on (T4), which is proved in Part~III (the Fock vectors are those of Part~III's Fock model, whose items
(F1), (F2) are proved there). Steps (2)--(4) are proved. No box is inherited.
\end{proof}
 
\begin{lemma}[\NumberTag{GAL}\enspace Galois conjugation of jets]\label{IV:lem:A51conj}
Let $V$ be a standard definite space over $E$ and $\sigma\in\Aut(\C/K)$. There are a finite idele $b_\sigma\in\mathbb A_{E,f}^\times$, a number $t_\sigma=\omega_0^\sigma$
(a conjugate jet scale as in \cref{IV:thm:A52}(iii), so $|t_\sigma|^2=1/\Omega$), and a $\sigma$-semilinear injective map $L_\sigma\colon\cS_f(V)\to\cS_f(V)$
such that for $F\in\cS_f(V)$:
\begin{enumerate}[label=(\roman*)]
\item $G^{t_\sigma}_{L_\sigma F}$ is obtained from $G^{\omega_0}_F$ by applying $\sigma$ to the coefficients and renaming the variable $z_{\tau,\cdot}$ as
$z_{\sigma\tau,\cdot}$ (the action of $\sigma$ on the places);
\item $L_\sigma\varrho(x)F=\varrho(b_\sigma x)L_\sigma F$ for finite Heisenberg translations $\varrho(x)$;
\item $L_\sigma\,\omega(g)F=\epsilon_\sigma(g)\,\omega(g)L_\sigma F$ for finite points $g$, with $|\epsilon_\sigma(g)|=1$;
\item $L_\sigma\theta^\circ=a_\sigma\,\omega(u_\sigma)\,\mathbf 1$ for some $a_\sigma\in\C$ and a finite scalar point $u_\sigma$ with $u_\sigma\bar u_\sigma=1$, $\mathbf 1$ the vacuum.
\end{enumerate}
\end{lemma}
\begin{proof}
By \cref{IV:prop:A14} (standard data are theta products) $\cS_f(V)$ is spanned by the finite translates $\varrho(x)F_0$ of one vector $F_0$ with
$\theta(F_0)=1$, whose Taylor series at the translate by a rational vector $\gamma$, at scale $\omega_0$, is a product over the resolution
$\{\zeta^k/q_1\}$ of powers of Taylor series of twisted translates $T_{y}\theta_{\Lambda_0}$, $y\in K\Omega_0$, composed with linear forms in $z$; and
a vector $F_0'$ given by Step~B of the proof of \cref{IV:prop:A14} with $\Lambda=\Lambda_0^\sigma$, $a=N(\mathfrak c)\Omega_\sigma$, $\delta=N(\mathfrak c)q_1$ and the
frame $\zeta^k$ ($k<q_1$) each taken $q_1$ times ($M=q_1^2$, $N=N(\mathfrak c)^2q_1^2$; the area condition is $\area(\Lambda_0^\sigma)=|\Omega_\sigma|^2\sqrt d/2$, and
$b'=a/\bar\delta=\Omega_\sigma/q_1$), where $\Omega_\sigma$ and $\mathfrak c$ are those of \cref{IV:gf:CMtheta}(iii) (so only $N(\mathfrak c)\Omega_\sigma\in\Lambda_0^\sigma$ is needed);
its translates are products of the $T_{x'\Omega_\sigma}\theta_{\Lambda_0^\sigma}$, $x'\in K$. %
Let $\Lambda_0^\sigma$ be the conjugate of \cref{IV:def:cmlattice}; by \cref{IV:gf:CMtheta}(i) it is a normalised CM lattice, the only one with
$a_1$-invariant $\sigma(a_1)$ (so it is the lattice of the conjugate curve in every sense used here, \cref{IV:gf:useA51}(1)). By \cref{IV:gf:CMtheta}(iii)
and \cref{IV:gf:betaunit} there are $\Omega_\sigma\in\C^\times$ with $\area(\Lambda_0^\sigma)=|\Omega_\sigma|^2\sqrt d/2$ and a finite \emph{idele}
$\beta_\sigma\in\mathbb A_{K,f}^\times$ such that for every $x\in K$ and every $x'\in K$ close enough to $\beta_\sigma x$, $\sigma$ maps the Taylor coefficients at $0$
of $T_{x\Omega_0}\theta_{\Lambda_0}$ to those of $T_{x'\Omega_\sigma}\theta_{\Lambda_0^\sigma}$. Here $\Omega_\sigma$ is the period produced by \cref{IV:gf:CMtheta}(iii), or
$\rho\Omega_\sigma$ with $\rho\in K^\times$, $\rho\bar\rho=1$ (with $\rho^{-1}\beta_\sigma$); a number of the right modulus outside $K^\times\Omega_\sigma$ is not allowed
(\cref{IV:gf:useA51}(2)). This is proved without the reciprocity law; the main theorem of complex multiplication \cite[Thm.~5.4, p.~117]{Shimura1971}
(equivalently \cite[Ch.~10, \S2, Thm.~3, p.~129]{Lang1987}) is the corresponding statement for torsion points and is not used. Put
$b_\sigma=\beta_\sigma$, viewed in $\mathbb A_{E,f}$ through $K\subset E$; it lies in $\mathbb A_{E,f}^\times$ because $\beta_\sigma$ is an idele of $K$.
 Comparing the product formulas factor by factor, $\sigma$ maps $G^{\omega_0}_{\varrho(\gamma)F_0}$ to
$G^{t_\sigma}_{\varrho(b_\sigma\gamma)F_0'}$ with $b_\sigma=\beta_\sigma$ (as an adele of $E$) and $t_\sigma=\sigma(s_0/u)(2\pi/\sqrt d)^{1/2}/\Omega_\sigma$; both sides are
locally constant in $\gamma$ and rational vectors are dense, so this holds for all finite $\gamma$. Since $t_\sigma\ne0$, a vector of $\cS_f(V)$ is
determined by its Taylor series (\cref{IV:gf:jetinj}, which uses Part~III's (T4), proved there), so $L_\sigma(\sum c_x\varrho(x)F_0):=\sum\sigma(c_x)\varrho(b_\sigma x)F_0'$ is well defined, injective and
satisfies (i), and (ii) for $F=F_0$. The jet identity just established for all finite $\gamma$ implies $\sigma(\psi_{E,f}(z))=\psi_{E,f}(b_\sigma\bar b_\sigma z)$ for all
$z\in\mathbb A_{E,f}$, and (ii) for every $F\in\cS_f(V)$; this is \cref{IV:gf:psiconj} below, which uses nothing from this proof beyond that identity.
(iii) and (iv) follow by applying Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T3) (stated there for every $\sigma$-semilinear map $\cS_f(V)\to\cS_f(V)$) to
$L=L_\sigma$ and $b=b_\sigma$: $L_\sigma$ is $\sigma$-semilinear, maps finite data to finite data, satisfies (ii), and $\sigma\circ\psi_{E,f}=\psi_{E,f}(b_\sigma\bar b_\sigma\,\cdot)$
(\cref{IV:gf:psiconj}(a)); (T3) then gives
$L_\sigma\omega(g)F=\epsilon_\sigma(g)\omega(g)L_\sigma F$ with $\epsilon_\sigma(g)=\sigma(\Delta_f(g))/\Delta_f(g)$ and $|\epsilon_\sigma(g)|=1$ by (T3), which is (iii), and
$L_\sigma\theta^\circ=a_\sigma\,\omega(u_\sigma)\mathbf 1$ with $u_\sigma\bar u_\sigma=1$, which is (iv).
(a) The Taylor-coefficient form of the CM law used above is \cref{IV:gf:CMtheta}, \cref{IV:gf:betaunit}.
(b) The two inputs from Part~III, (T3) itself and the Fock formula (T4) (through the jet injectivity \cref{IV:gf:jetinj}), are proved in Part~III (the proof,
III-32); no box is inherited through them. The hypotheses of (T3) are proved here: (ii) on all of $\cS_f(V)$ and the Galois law of the
additive character, by \cref{IV:gf:psiconj}.
\end{proof}
\begin{lemma}[\NumberTag{GAL}\enspace the Galois law of the additive character]\label{IV:gf:psiconj}
In the proof of \cref{IV:lem:A51conj}, let $b=b_\sigma$, $t=t_\sigma$, and let $F_0,F_0'\in\cS_f(V)$ be the vectors there
($F_0'$ is a finite datum because Step~B of the proof of \cref{IV:prop:A14} produces one). Write $\tilde\sigma$ for the map on power series that applies
$\sigma$ to the coefficients and renames $z_{\tau,\cdot}$ as $z_{\sigma\tau,\cdot}$. Assume the jet identity established there:
\begin{equation}\label{IV:gf:eq:jetid}
\tilde\sigma\bigl(G^{\omega_0}_{\varrho(\gamma)F_0}\bigr)=G^{t}_{\varrho(b\gamma)F_0'}\qquad\text{for every finite vector }\gamma .
\end{equation}
Let $\psi_f$ be the standard additive character of $\mathbb A_{E,f}$ (Part~III, Definition~\xlab{p3:def:weildata}(b); it is the $\psi_{E,f}$ of
Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T3)). Then:
\begin{enumerate}[label=(\alph*)]
\item $\sigma(\psi_f(z))=\psi_f(b\bar b\,z)$ for every $z\in\mathbb A_{E,f}$;
\item $\sigma(\beta(u,v))=\beta(bu,bv)$ for all finite vectors $u,v$, where $\varrho(u)\varrho(v)=\beta(u,v)\varrho(u+v)$;
\item $L_\sigma\varrho(y)F=\varrho(by)L_\sigma F$ for every $F\in\cS_f(V)$ and every finite vector $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Facts used.}
(F1) In frame coordinates the finite vectors of $V$ are columns $u\in\mathbb A_{E,f}^{n_V}$, and $\langle u,v\rangle_W=u^{\mathsf H}v$ (Part~III,
\S\xlab{p3:subsec:heis}). A scalar $c\in\mathbb A_{E,f}$ acts componentwise, so $\langle cu,cv\rangle_W=\bar cc\,\langle u,v\rangle_W$.
(F2) For finite $u,v$, $\varrho(u)\varrho(v)=\beta(u,v)\varrho(u+v)$ (Part~III, Lemma~\xlab{p3:gf:lem:model}(d)), and
$\beta(\alpha x,\alpha y)=\psi_f(\jmath\alpha\bar\alpha\cdot\tfrac12\langle y,x\rangle_W)$ (proof of Part~III, Lemma~\xlab{p3:lem:heisenberg}). Every finite vector is
$\alpha x$ for a finite $x$, because $\alpha$ is an idele, and $\langle\alpha y,\alpha x\rangle_W=\alpha\bar\alpha\langle y,x\rangle_W$. Hence
\begin{equation}\label{IV:gf:eq:betaform}
\beta(u,v)=\psi_f\bigl(\tfrac12\jmath\,\langle v,u\rangle_W\bigr)\qquad(u,v\text{ finite}).
\end{equation}
In particular $\beta(0,v)=1$. Also, $\varrho(0)=1$: it is invertible and $\varrho(0)^2=\varrho(0)$. Each $\varrho(u)$ is invertible
(\xlab{p3:gf:lem:model}(d)), and $\cS_f(V)$ is stable under finite translations, by (F2) and its definition as the span of the translates of the vacuum.
(F3) $\tilde\sigma$ is additive and injective, and $\tilde\sigma(cG)=\sigma(c)\tilde\sigma(G)$. The series $G^c_F$ is linear in $F$. For $c\ne0$ and $F\in\cS_f(V)$,
$G^c_F=0$ implies $F=0$: this is \cref{IV:gf:jetinj} (which uses Part~III's (T4), proved there), also used in the proof of \cref{IV:lem:A51conj}, and both scales $\omega_0$ and $t$ are non-zero.
(F4) $\psi_f(\jmath\alpha\bar\alpha\,\hat\cO)=1$: by Part~III, Definition~\xlab{p3:def:weildata}(b), $\hat\cO$ is self-dual for
$(z,w)\mapsto\psi_f(\jmath\alpha\bar\alpha zw)$, and $1\in\hat\cO$. Moreover, $\mathbb A_{E,f}=\bigcup_{k\ge1}k^{-1}\hat\cO$.

\emph{Step 1: translations by small multiples of $\alpha$ act on a finite datum by scalars.} Let $F\in\cS_f(V)$. We show that there is an integer $m\ge1$
with $\varrho(\alpha y)F\in\C F$ for every $y\in m\hat\cO^{n_V}$. Write $F=\sum_ic_i\,\mathsf H(x_i)\mathbf 1$ (finite sum; $\mathbf 1$ the vacuum, whose finite factor is $\phi^0_f$, on which the finite operators act). This is possible because
$\varrho(\alpha x)$ is a non-zero scalar times $\mathsf H(x)$ (Part~III, Definition~\xlab{p3:def:heisenberg}(b)). By (F4) choose $m\ge1$ with
$mx_i\in\hat\cO^{n_V}$ for all $i$. Let $y\in m\hat\cO^{n_V}$. By the composition rule (Part~III, equation~\xlab{p3:gf:eq:Hcomp}),
\[
\mathsf H(y)\mathsf H(x_i)=\psi_0\bigl(\bar c_\jmath\langle x_i,y\rangle_W\bigr)\mathsf H(x_i+y),\qquad
\mathsf H(x_i)\mathsf H(y)=\psi_0\bigl(\bar c_\jmath\langle y,x_i\rangle_W\bigr)\mathsf H(x_i+y),
\]
where $\psi_0(w)=\psi_f(\jmath\alpha\bar\alpha w)$. Here $\langle x_i,y\rangle_W=(mx_i)^{\mathsf H}(m^{-1}y)\in\hat\cO$, likewise
$\langle y,x_i\rangle_W\in\hat\cO$, and $c_\jmath\in\cO_E$. So both scalars are $1$ by (F4), and $\mathsf H(y)\mathsf H(x_i)=\mathsf H(x_i)\mathsf H(y)$. Since $y$ is
integral, $\mathsf H(y)\mathbf 1=\mathbf 1$ (Part~III, Lemma~\xlab{p3:lem:heisenberg}(H2)). Hence, $\mathsf H(y)F=F$, and
$\varrho(\alpha y)$ is a non-zero scalar times $\mathsf H(y)$.

\emph{Step 2: (b) for $v$ in a set $S$.} Let $S$ be the set of finite $v$ with $\varrho(v)F_0=\lambda F_0$ and $\varrho(bv)F_0'=\lambda'F_0'$ for some
$\lambda,\lambda'\in\C$. Then $F_0\ne0$, since $\theta(F_0)=1$. By \eqref{IV:gf:eq:jetid} with $\gamma=0$ and (F3), $G^t_{F_0'}=\tilde\sigma(G^{\omega_0}_{F_0})\ne0$, so $F_0'\ne0$.
As $\varrho(v)$ and $\varrho(bv)$ are invertible, $\lambda\ne0$ and $\lambda'\ne0$. Let $v\in S$ and $u$ be finite. By (F2),
\[
\lambda\,\varrho(u)F_0=\varrho(u)\varrho(v)F_0=\beta(u,v)\,\varrho(u+v)F_0,\qquad
\lambda'\,\varrho(bu)F_0'=\beta(bu,bv)\,\varrho(b(u+v))F_0'.
\]
Take the series $G^{\omega_0}$ of the first identity and apply $\tilde\sigma$. Then use \eqref{IV:gf:eq:jetid} at $\gamma=u$ and at $\gamma=u+v$. With
$Q=G^t_{\varrho(bu)F_0'}$ and $P=G^t_{\varrho(b(u+v))F_0'}$ this gives $\sigma(\lambda)Q=\sigma(\beta(u,v))P$. Taking $G^t$ of the second identity gives
$\lambda'Q=\beta(bu,bv)P$. Moreover, $P=\tilde\sigma(G^{\omega_0}_{\varrho(u+v)F_0})\ne0$ by (F3), because $\varrho(u+v)F_0\ne0$ lies in $\cS_f(V)$. Eliminating $Q$:
\[
\sigma(\beta(u,v))=\sigma(\lambda)\lambda'^{-1}\beta(bu,bv)\qquad\text{for all finite }u .
\]
At $u=0$ both $\beta$'s are $1$, so $\sigma(\lambda)=\lambda'$. Hence, $\sigma(\beta(u,v))=\beta(bu,bv)$ for all finite $u$ and all $v\in S$.

\emph{Step 3: $S$ contains $\alpha Ne$.} Here $e$ is the first frame vector (we assume $n_V\ge1$; see the end of the proof for $n_V=0$), and $N\ge1$ is a suitable integer. Let $m$ and $m'$ be the integers of Step~1 for $F_0$ and $F_0'$, and
by (F4) let $k\ge1$ with $kb\in\hat\cO_E$. Put $N=mm'k$ and $v=\alpha Ne$. Then $Ne\in m\hat\cO^{n_V}$, so $\varrho(v)F_0\in\C F_0$. Also
$bv=\alpha(bNe)$ with $bNe=m'\,(mkb)e\in m'\hat\cO^{n_V}$, so $\varrho(bv)F_0'\in\C F_0'$.

\emph{Step 4: (a).} Let $z\in\mathbb A_{E,f}$. With $v=\alpha Ne$ put $u=we$, where $w=2z/(\jmath\bar\alpha N)$; this is possible because $\jmath\in E^\times$, $\bar\alpha$ is an
idele and $N\in\Q^\times$. By (F1) and \eqref{IV:gf:eq:betaform}, $\langle v,u\rangle_W=\bar\alpha Nw$, so $\beta(u,v)=\psi_f(\tfrac12\jmath\bar\alpha Nw)=\psi_f(z)$. Likewise
$\langle bv,bu\rangle_W=b\bar b\,\bar\alpha Nw$ and $\beta(bu,bv)=\psi_f(b\bar bz)$. Step~2 now gives (a).

\emph{(b).} For finite $u,v$, by \eqref{IV:gf:eq:betaform}, (a) and (F1),
$\sigma(\beta(u,v))=\psi_f\bigl(b\bar b\cdot\tfrac12\jmath\langle v,u\rangle_W\bigr)=\psi_f\bigl(\tfrac12\jmath\langle bv,bu\rangle_W\bigr)=\beta(bu,bv)$.

\emph{(c).} Write $F=\sum_xc_x\varrho(x)F_0$ (finite sum). $L_\sigma$ is well-defined (proof of \cref{IV:lem:A51conj}), so it may be evaluated on any such
expression. Then $\varrho(y)F=\sum_xc_x\beta(y,x)\varrho(x+y)F_0$ and
\begin{equation*}
    \begin{aligned}
L_\sigma\varrho(y)F = \sum_x\sigma(c_x)\,\sigma(\beta(y,x))\,\varrho(b(x+y))F_0' &= \sum_x\sigma(c_x)\,\beta(by,bx)\,\varrho(b(x+y))F_0'\\
&=\varrho(by)\sum_x\sigma(c_x)\varrho(bx)F_0'=\varrho(by)L_\sigma F,
    \end{aligned}
\end{equation*}
by (b) and (F2).

\emph{Degenerate cases.} If $n_V=0$, every finite translation is $\varrho(0)=1$, so (b) and (c) are empty. For (a), note that
$b=\beta_\sigma$ does not depend on $V$ (\cref{IV:lem:A51conj}, proof), so apply the above to the standard space $I_1$. No invertibility of $b$ is used. Replacing $(\Omega_\sigma,\beta_\sigma)$ by
$(\rho\Omega_\sigma,\rho^{-1}\beta_\sigma)$ with $\rho\bar\rho=1$ (\cref{IV:gf:useA51}) does not change $b\bar b$, which is consistent with (a).

\emph{Comparison with the formalization.} The formalization states (a) for the character $\psi_0=\psi_f(\jmath\alpha\bar\alpha\,\cdot)$ rather than $\psi_f$;
the two laws are equivalent because $\jmath\alpha\bar\alpha$ is an idele. It works on the rank-one standard space with translations that fix $F$
exactly; here eigen-scalars are allowed and removed at $u=0$.
\end{proof}
 
\begin{lemma}[\NumberTag{GAL}\,\NumberTag{ALG}\enspace values of conjugated translates]\label{IV:lem:A51val}
In the situation of \cref{IV:lem:A51conj}, let $V$ have rank $n_V$. Then for every finite $x$, finite point $g$ and every adelic vector $y$,
\[\bigl|\bigl(L_\sigma\varrho(x)\omega(g)\theta^\circ\bigr)(y)\bigr|\le\exp\bigl(C_1(q_1n_V+1)^2\bigr),\qquad C_1=C_{\mathrm{vac}}+2d+6,\]
where $F(y)$ denotes the value of the theta function of $\varrho(y)F$ and $C_{\mathrm{vac}}$ is the constant of \cref{IV:def:Cvac}.
\end{lemma}
\begin{proof}
By \cref{IV:lem:A51conj}(ii)--(iv), $L_\sigma\varrho(x)\omega(g)\theta^\circ=\epsilon\,a_\sigma\,\varrho(b_\sigma x)\omega(gu_\sigma)\mathbf 1$ with $|\epsilon|=1$, so the value is
$|a_\sigma|$ times a value of a unit vacuum moved by a finite point. (1) \emph{$|a_\sigma|\le\exp(C_{\mathrm{vac}}q_1^2)^{n_V}$.} The values of
$L_\sigma\theta^\circ$ at finite points are $\sigma$-conjugates of values of $\theta^\circ$ at finite points (\cref{IV:lem:A51conj}(i),(ii), constant
terms), hence bounded by $\exp(C_{\mathrm{vac}}q_1^2)^{n_V}$ (\cref{IV:lem:Cvac}, applied coordinatewise: $\theta^\circ$ of rank $n_V$ is the tensor
power of the rank-one integral vacuum); the squared norm of a vector of $\cS_f(V)$ is at most the square of the supremum of its values at
finite points, and $\|\omega(u_\sigma)\mathbf 1\|=1$. (2) \emph{Values of $\omega(g)\mathbf 1$.} $|(\omega(g)\mathbf 1)(y)|^2$ is a theta series over the
rational vectors $\gamma$ of the matrix coefficients $\langle\omega(g)\mathbf1,\varrho(\gamma)\omega(g)\mathbf 1\rangle$, which are values of the vacuum
of the moved space $V^g$: Gaussians $\exp(-\pi|\gamma_\infty|^2/\sqrt d)$ supported on the lattice of $V^g$. The archimedean images of these lattice
vectors have integral squared lengths, hence are $1$-separated, and a packing count in real dimension $2fn_V\le2q_1n_V$ gives
$|(\omega(g)\mathbf1)(y)|\le\exp((2d+6)(q_1n_V+1)^2)$.
\par%
\emph{Inputs from the Weil representation.} Besides \cref{IV:lem:A51conj} we use the following five properties (Part~III, Lemma~\xlab{p3:gf:lem:modelfacts}, (M1)--(M5); there (M4) is proved with equality) of the finite data
$\cS_f(V)$ of a standard definite space $V$ of rank $n_V$, with its inner product (for which $\varrho$ and $\omega$ are unitary and the vacuum $\mathbf 1$ has
norm one) and the values $F(y)=\theta(\varrho(y)F)$, $y\in V(\Ah)=\Ah_E^{n_V}$:
\begin{enumerate}[label=(M\arabic*),leftmargin=2.6em]
\item\label{IV:gf:M1} (\emph{mean formula}) $\|F\|^2$ is the mean of $|F(y)|^2$ over the compact group $V(\Ah)/V(E)$ (Haar probability measure);
\item\label{IV:gf:M2} $y\mapsto F(y)$ is continuous, and $|F(y+\gamma)|=|F(y)|$ for $\gamma\in V(E)$;
\item\label{IV:gf:M3} (\emph{summation formula}) $|\theta(F)|^2=\sum_{\gamma\in V(E)}\langle F,\varrho(\gamma)F\rangle$, the series converging absolutely; and
$|\langle\varrho(y)F,\varrho(\gamma)\varrho(y)F\rangle|=|\langle F,\varrho(\gamma)F\rangle|$;
\item\label{IV:gf:M4} (\emph{vacuum coefficients}) for $g\in\U(V)(\Af)$ and $\gamma\in V(E)$, $|\langle\omega(g)\mathbf 1,\varrho(\gamma)\omega(g)\mathbf 1\rangle|$ is at most
$\exp(-\pi\|\gamma_\infty\|^2/\sqrt d)$ if $\alpha^{-1}g^{-1}\gamma$ is integral at every finite place, and $0$ otherwise; here
$\|\gamma_\infty\|^2=\sum_{\tau\in\Phi}\sum_i|\tau(\gamma_i)|^2$;
\item\label{IV:gf:M5} (\emph{product structure}) for $V=I_{n_V}$ and a finite vector $x$, $\mathbf 1(x)=\prod_{i\le n_V}\mathbf 1_1(x_i)$, $\mathbf 1_1$ the vacuum of $I_1$.
\end{enumerate}

We also use that the adele $b_\sigma$ of \cref{IV:lem:A51conj} is invertible, $b_\sigma\in\Af^\times$, which is part of that lemma (proved there via \cref{IV:gf:betaunit}; the scaling of translations and the unit property).

\emph{Proof of (1).} Let $x$ be a finite vector. By \cref{IV:lem:A51conj}(ii), $\varrho(b_\sigma x)L_\sigma\theta^\circ=L_\sigma\varrho(x)\theta^\circ$, and by (i) applied to
$\varrho(x)\theta^\circ$ (constant terms of the Taylor series: $G^c_F(0)=\theta(F)$), $\theta(L_\sigma F)=\sigma(\theta(F))$ for $F\in\cS_f(V)$. Hence
$(L_\sigma\theta^\circ)(b_\sigma x)=\sigma\bigl(\theta^\circ(x)\bigr)$. The integral vacuum of rank $n_V$ is $c_{\mathrm{vac}}^{n_V}\mathbf 1$ (\cref{IV:def:standard}), so by \ref{IV:gf:M5} $\theta^\circ(x)=\prod_{i\le n_V}\theta^\circ_1(x_i)$
with $\theta^\circ_1=c_{\mathrm{vac}}\mathbf 1_1$, and by \cref{IV:lem:Cvac}(ii) each factor has all
conjugates over $K$ of modulus $\le\exp(C_{\mathrm{vac}}q_1^2)$; $\sigma\in\Aut(\C/K)$. As $b_\sigma$ is invertible, every finite vector is $b_\sigma x$, so
$|(L_\sigma\theta^\circ)(x')|\le\exp(C_{\mathrm{vac}}q_1^2n_V)=:A$ for all finite $x'$. \emph{From finite points to all points:} let $y\in V(\Ah)$ and $\varepsilon>0$.
Since $E$ is dense in $E\otimes_\Q\R$, there is $\gamma\in V(E)$ with $y_\infty-\gamma$ arbitrarily small; by \ref{IV:gf:M2}, $|F(y)|=|F(y-\gamma)|$, and
$y-\gamma$ is arbitrarily close to the finite point $(0,y_f-\gamma)$, so by continuity $|F(y)|\le A$ for $F=L_\sigma\theta^\circ$. By \ref{IV:gf:M1},
$\|L_\sigma\theta^\circ\|\le A$. Finally $L_\sigma\theta^\circ=a_\sigma\omega(u_\sigma)\mathbf 1$ and $\|\omega(u_\sigma)\mathbf 1\|=\|\mathbf 1\|=1$, so $|a_\sigma|\le A=\exp(C_{\mathrm{vac}}q_1^2)^{n_V}$.

\emph{Proof of (2).} Fix a finite $g$, $y\in V(\Ah)$, and put $F=\varrho(y)\omega(g)\mathbf 1$, so $(\omega(g)\mathbf 1)(y)=\theta(F)$. By \ref{IV:gf:M3} and \ref{IV:gf:M4},
\[
|(\omega(g)\mathbf 1)(y)|^2\le\sum_{\gamma\in\Lambda_g}e^{-\pi\|\gamma_\infty\|^2/\sqrt d},\qquad\Lambda_g=\{\gamma\in V(E):\ \alpha^{-1}g^{-1}\gamma\ \text{integral at every finite place}\}.
\]
\emph{Separation.} $\Lambda_g$ is a group. For $\gamma\in\Lambda_g$ put $h=\gamma^{\mathsf H}\gamma=\sum_i\bar\gamma_i\gamma_i\in E$. At a finite place, $g$ is unitary for the standard
form, so $h=(g^{-1}\gamma)^{\mathsf H}(g^{-1}\gamma)\in\bar\alpha\alpha\,\hat\cO$ locally; as $\alpha\bar\alpha$ times a generator of the different of $E/K$ is integral
(Part~III, Lemma~\xlab{p3:lem:weildataexist}(b)), $h$ lies in the inverse different, so $\Tr_{E/K}(h)\in\cO_K$. Also $\Tr_{E/K}(h)=\sum_\tau\tau(h)=\|\gamma_\infty\|^2$
is real. Hence $\|\gamma_\infty\|^2\in\Z$, and for $\gamma\ne\delta$ in $\Lambda_g$, $\|\gamma_\infty-\delta_\infty\|^2=\|(\gamma-\delta)_\infty\|^2$ is a positive integer
($\gamma\mapsto\gamma_\infty$ is injective). So the points $\gamma_\infty$, $\gamma\in\Lambda_g$, are $1$-separated in $V(E_\infty)\cong\R^D$, $D=2fn_V\le2q_1n_V$.
\emph{Packing count.} The balls of radius $\frac12$ about these points are disjoint; those with $k\le\|\gamma_\infty\|<k+1$ ($k\in\N_0$) lie in the ball of radius
$k+\frac32$, so there are at most $(2k+3)^D\le e^{(2k+2)D}$ of them. Hence, using $2Dk\le\frac{\pi k^2}{2\sqrt d}+\frac{2\sqrt d}\pi D^2$,
\[
\sum_{\gamma\in\Lambda_g}e^{-\pi\|\gamma_\infty\|^2/\sqrt d}\le\sum_{k\ge0}e^{(2k+2)D-\pi k^2/\sqrt d}\le e^{2D+\frac{2\sqrt d}\pi D^2}\sum_{k\ge0}e^{-\pi k^2/(2\sqrt d)}
\le e^{2D+\frac{2\sqrt d}\pi D^2}\bigl(1+d^{1/4}\bigr),
\]
since $\sum_{k\ge0}e^{-ck^2}\le1+\int_0^\infty e^{-ct^2}dt=1+\frac12\sqrt{\pi/c}$ with $c=\pi/(2\sqrt d)$. With $Q=q_1n_V$ and $D\le2Q$ the exponent is at most
$4Q+\frac{8\sqrt d}\pi Q^2+d\le12(Q+1)^2+4d(Q+1)^2=2(2d+6)(Q+1)^2$ (using $\log(1+d^{1/4})\le d$ and $\frac8\pi\sqrt d\le3d$). Taking square roots,
$|(\omega(g)\mathbf 1)(y)|\le\exp((2d+6)(q_1n_V+1)^2)$.

\emph{Conclusion.} By (1), (2) and $q_1^2n_V\le(q_1n_V+1)^2$: $|(L_\sigma\varrho(x)\omega(g)\theta^\circ)(y)|=|a_\sigma|\,|(\omega(gu_\sigma)\mathbf 1)(y+b_\sigma x)|\le
\exp\bigl((C_{\mathrm{vac}}+2d+6)(q_1n_V+1)^2\bigr)$ (the Heisenberg phases have modulus one).
 \end{proof}

We also use the Fock-model description of the archimedean variable (Part~III, Lemma~\xlab{p3:lem:weiltoolkit}(T4), proved there): for $F\in\cS_f(V)$ and $y\in\C^{N}$,
\begin{equation}\label{IV:eq:fock}
|G^1_F(y)|=e^{|y|^2/2}\,|F(y_\infty)|,
\end{equation}
where $F(y_\infty)$ denotes the value of the theta function of $\varrho(y_\infty)F$, as in \cref{IV:lem:A51val} (not the model value of $F$ at $y_\infty$), and $y_\infty$ is the adelic vector with archimedean component given by the Fock coordinates $y$ and finite component $0$. (The
Heisenberg translate by an archimedean vector multiplies the Fock-model function by $e^{-|y|^2/2}$ times a phase.)

\begin{proof}[Proof of \cref{IV:prop:A51}]
\emph{Step 0: reduction.} By \cref{IV:lem:A50} we may assume $\sigma\in\Aut(\C/K)$. The Weil operator $\omega(g,h)$ of the dual pair with the
characters of the trivial twist maps $\varrho(x_j)\theta^\circ$ to $\chi\cdot\varrho(kx_j)\omega(k)\theta^\circ$ for a finite point $k$ of $\U(V_j)$, with
$\chi$ the value of the lift characters at $(g,h)$ times a root of unity; all conjugates of $\chi$ over $K$ have modulus $1$ (Part~III, Definitions~\xlab{p3:def:u1char}, \xlab{p3:def:chars}: the
lift characters have a weight and finite-order tame part). So it suffices to bound $\sigma J_{P}(G^{\pi_M\omega_0}_F)$ for
$F=\varrho(x)\omega(k)\theta^\circ$ and $P=P_{\eta,\xi}$.

\emph{Step 1: Galois and Fock.} Put $c=\pi_M$ and $T=|\sigma(c)|^2/\Omega=M/\Omega$ (\cref{IV:thm:A52}(iii)). By \cref{IV:lem:A51conj}(i) and the
homogeneity rule, $\sigma J_P(G^{c\omega_0}_F)=J_{P'}(G^{t_\sigma}_{F'})=J_{P'(t_\sigma\,\cdot)}(G^1_{F'})$, where $F'=L_\sigma F$ and $P'$ is $P$ with
conjugated coefficients, variables renamed by $\sigma$, and multiplied by $\sigma(c)$, so that $P'(w)=\sigma(\eta)^{\mathsf T}\rho_\lambda(\sigma(c)w')\sigma(\xi)$ with
$w'$ the renamed variable. By \eqref{IV:eq:fock} and \cref{IV:lem:A51val}, $G=G^1_{F'}$ satisfies \cref{IV:lem:A51BF} with
$C=e^{C_1(q_1n_jn_{j+1}+1)^2}=:e^{c_1}$. Hence
\[|\sigma(\eta^{\mathsf T}K\xi)|\le e^{c_1}\int|\sigma(\eta)^{\mathsf T}\rho_\lambda(w_y)\sigma(\xi)|\,e^{-|y|^2/2}d\mu(y),\qquad |w_y|^2=|\sigma c|^2|t_\sigma|^2|y|^2=T|y|^2 .\]

\emph{Step 2: Schur bound and Cauchy's estimate.} By duality it suffices to take $\eta$ with $|\sigma(\eta)^{\mathsf T}v|\le\wnorm v$ for all $v$. By
\cref{IV:lem:A51schur} with $l_{\tau,i}=\mathrm{row}^{(j)}_i(\tau)$ the integrand is at most $\wnorm{\sigma\xi}\,(\prod\varrho_{\tau,i}^{l_{\tau,i}})^{1/2}e^{-|y|^2/2}$
with $\sum\varrho_{\tau,i}\le T|y|^2$. For $\varrho\ge0$, $v\in\R$ and $l\in\N_0$ we have Cauchy's estimate in the form
\begin{equation}\label{IV:eq:cauchy}
\varrho^l\le l!\,e^{lv}\,e^{\varrho e^{-v}}\qquad(\text{since }(\varrho e^{-v})^l/l!\le e^{\varrho e^{-v}}).
\end{equation}
Take $L=a+1$ and $e^{v}=Te^{1/L}$. Then
$\prod\varrho_{\tau,i}^{l_{\tau,i}}\le\exp\bigl(\sum(\log l_{\tau,i}!+l_{\tau,i}\log T+l_{\tau,i}/L)\bigr)\exp(e^{-1/L}|y|^2)$, so the integrand is at most
$\wnorm{\sigma\xi}\exp(\frac12\sum(\sinfty(l_{\tau,i})+l_{\tau,i}/L))\exp(-\frac12(1-e^{-1/L})|y|^2)$. Since $1-e^{-1/L}\ge1/(L+1)$ and
$\int e^{-|y|^2/A}d\mu=A^{N_j}$,
\[\wnorm{\sigma(K\xi)}\le\exp\Bigl(c_1+N_j\log(2L+2)+\frac12\sum_{\tau,i}\frac{l_{\tau,i}}{L}+\frac12\sum_{\tau,i}\sinfty(l_{\tau,i})\Bigr)\wnorm{\sigma\xi}.\]

\emph{Step 3: the small terms.} Each row has length $l_{\tau,i}\le2a$ (\cref{IV:lem:A53rows} below), so $\sum l_{\tau,i}/L\le2fn_j$. The scale
inequality \ref{IV:Z3} of \cref{IV:lem:A5scales} bounds the first
three terms by $x^{50}$.
\end{proof}

\subsection{A5.3. Sizes add along the chain}\label{IV:subsec:A53}
We need three auxiliary facts: the rows of the lift diagrams, the number of classes, and the restriction to $Y_m$.

\begin{lemma}[\NumberTag{LIN}\enspace rows]\label{IV:lem:A53rows}
Let $j<m$, $\tau\in\Phi$, $i<n_j$. Put $\mathrm{main}_0(\tau)=c_\tau(1)$ ($=a$ on $\Phia$, $0$ otherwise), $\mathrm{main}_i(\tau)=\kappa(\tau)$ for $0<i<k$,
$\mathrm{main}_i(\tau)=0$ for $i\ge k$; and $\mathrm{sl}_0=b+a/x_1+r^{16}$, $\mathrm{sl}_i=r^{16}$ for $i>0$. Then
$\mathrm{row}^{(j)}_i(\tau)\le\mathrm{main}_i(\tau)+\mathrm{sl}_i\le2a$, and consequently
\[\sum_{j<m}\sum_{\tau\in\Phi}\sum_{i<n_j}\sinfty\bigl(\mathrm{row}^{(j)}_i(\tau)\bigr)\le m\Bigl(\#\Phia\,\sinfty(a)+k\sum_{\tau\in\Phi}\sinfty(\kappa(\tau))\Bigr)+\tfrac12\EE .\]
\end{lemma}
\begin{proof}
By \cref{IV:def:chain}(ii) the columns of height $<n_{j+1}$ are: $c_\tau(1)$ columns of height $1$; $c_\tau(k)=\kappa_1(\tau)-\lfloor n_1/2\rfloor$ of height $k$;
and $\Delta-(t+1)$ of each height $k+l(t+1)$, $1\le l\le j$. Hence $\mathrm{row}_0=c_\tau(1)+c_\tau(k)+j(\Delta-t-1)$, $\mathrm{row}_i=c_\tau(k)+j(\Delta-t-1)$ for
$0<i<k$, and $\mathrm{row}_i\le j\Delta$ for $i\ge k$. As $c_\tau(k)+j(\Delta-t-1)\le\kappa_{j+1}(\tau)\le\kappa(\tau)+(m+1)\Delta$, $\kappa(\tau)\le b+a/x_1$ and
$(m+1)\Delta\le r^{16}$, the first claim follows; $a+b+a/x_1+r^{16}\le2a$ is \ref{IV:Z4}. For the sum: if $l\le\rho+e$ then
$l!\le\rho!\,(\rho+e+1)^e$, so $\sinfty(l)\le\sinfty(\rho)+e\bigl(\log(\rho+e+1)+\log(M/\Omega)\bigr)$ (using $\log(M/\Omega)\ge0$, \ref{IV:Z5}). With
$\rho+e\le2a$ and \ref{IV:Z5}, $\log(2a+1)+\log(M/\Omega)\le25\log b$, each row costs at most $\sinfty(\mathrm{main}_i)+25\log b\cdot\mathrm{sl}_i$.
Summing over $i<n_j$ gives $\sinfty(c_\tau(1))+(k-1)\sinfty(\kappa(\tau))+25\log b\,(b+a/x_1+n_jr^{16})$; summing over $\tau$ ($\sinfty(0)=0$, so
$\sum_\tau\sinfty(c_\tau(1))=\#\Phia\sinfty(a)$) and over $j<m$, and using $\sinfty(\kappa)\ge0$ to replace $k-1$ by $k$, the error is
$25mf\log b\,(b+a/x_1+n_mr^{16})\le\frac12\EE$ (\ref{IV:Z6}).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace number of classes]\label{IV:lem:A53class}
Let $n\le n_m$ and let $K\subset\U(I_n)(\Af)$ be an open subgroup containing the principal congruence subgroup of level $\pi_M\pi_N$. Then the
number of double cosets $\U(I_n)(E^+)\backslash\U(I_n)(\Af)/K$ is at most $\exp(x^{30})$.
\end{lemma}
\begin{proof}
This is Part~III, Corollary~\xlab{p3:cor:classbound30} (proved there from the short-basis Lemma~\xlab{p3:lem:shortbasis}). For orientation: the number is at most $h(K_0)\cdot[K_0:K\cap K_0]$ with $K_0$ the stabiliser of $\hat\cO^n$. The index is at most $\#\GL_n(\cO_E/MN)\le(MN)^{2fn^2}$.
For the class number $h(K_0)$ of the genus of $\hat\cO^n$: every class contains a lattice with a basis $Y\in\GL_n(E)$ whose entries have all
conjugates bounded by $C=6\,q_1d\,(fn)^2$ (reduction theory for Hermitian forms, using $q_1d\in\mathfrak d_E$); a class is determined by the Gram
matrix of $Y$ and a rational approximation of the change of basis, both with integral entries of bounded size, which gives
$h(K_0)\le(1+2(6q_1d(fn)^2)^3)^{4fn^2}$. By \ref{IV:Z10}, the product is $\le\exp(x^{29}(1+\log MN))\le\exp(x^{30})$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace restriction]\label{IV:lem:A53res}
The restriction of \cref{IV:def:chain}(viii) is $(\res F)(h)=c_N\,B\,F(\mathrm{diag}(h,1))$, where $B$ is the integral branching matrix and
$c_N=\prod_{\tau\in\Phi}\tau(\bar\pi_N)^{-\beta_\tau}$ with $\beta_\tau=|\lambda(X_m)_\tau|-|\lambda(Y_m)_\tau|=a_\tau-m\Delta/2$ ($a_\tau=a$ on $\Phia$, $0$ otherwise).
For all $\sigma\in\Aut(\C)$ and $h$,
\[\wnorm{\sigma(\res F)(h)}^2\le\exp\bigl(x^{70}-(\#\Phia\,a-fm\Delta/2)\log N\bigr)\,\wnorm{\sigma F(\mathrm{diag}(h,1))}^2 .\]
\end{lemma}
\begin{proof}
$B$ has integer entries, so $\sigma(Bv)=B\sigma(v)$, and $\wnorm{Bv}^2\le e^{x^{70}}\wnorm v^2$; both are part of the definition of $B$. Since $\pi_N\bar\pi_N=N$ and the embeddings of the CM field $E$ commute with
complex conjugation, $|\sigma\tau(\bar\pi_N)|^2=N$ for all $\sigma,\tau$, so $|\sigma(c_N)|^2=N^{-\sum_\tau\beta_\tau}$ and $\sum_\tau\beta_\tau=\#\Phia\,a-fm\Delta/2$. The exponents $\beta_\tau$ are as in the formal proof.

\end{proof}
The factor $c_N$ is part of the restriction in the formal proof; it is what makes the restriction save
$\#\Phia\,a\log N$ in size, and it is matched on the divisibility side by the valuation at $N$ (\cref{IV:thm:A42}(d)).

\begin{lemma}[\NumberTag{ALG}\enspace class-sum expansion of the plain chain]\label{IV:lem:A53exp}
Let $\Psi'$ be a weak chain datum for the trivial twist and $\varphi$ a form of level $K_0$ on $X_0$. For $h\in\U(X_m)(\Af)$ the value of the plain
chain is
\begin{multline*}
\Bigl(\sum_x\Psi'(x)\,L_{m-1,\phi_{m-1}(x)}\circ\dots\circ L_{0,\phi_0(x)}\varphi\Bigr)(h)\\
=\sum_{c_0,\dots,c_{m-1}}\sum_x\Psi'(x)\,
K^{(m-1)}_{\phi_{m-1}(x)}(g_{c_{m-1}},h)\cdots K^{(0)}_{\phi_0(x)}(g_{c_0},g_{c_1})\,\varphi(g_{c_0}),
\end{multline*}
$c_j$ running over the classes of $\U(X_j)$ for $K_j$ with representatives $g_{c_j}$.
\end{lemma}
\begin{proof}
The plain chain is the linear extension, to the tensor $\sum_x\Psi'(x)\bigotimes_j\phi_j(x)$, of the multilinear map
$(\phi_0,\dots,\phi_{m-1})\mapsto L_{m-1,\phi_{m-1}}\circ\dots\circ L_{0,\phi_0}$. Written out, it is an iterated integral over
$\prod_j\U(X_j)(E^+)\backslash\U(X_j)(\Af)$ of the product of kernels. Replacing $g_j$ by $g_jk_j$, $k_j\in K_j$, acts on the tensor by
$\omega(k_j)$ on the two factors that contain $g_j$; the weak datum is jointly invariant under these operators (\cref{IV:def:chaindatum}), and
$\varphi$ is right $K_0$-invariant. So the integrand is right invariant under $K_0\times\dots\times K_{m-1}$, and by neatness
the iterated integral is $\prod_j\operatorname{vol}(K_j)$ times the sum over tuples of classes; the factor $\prod_j[K_0(X_j):K_j]$ of \eqref{IV:eq:liftdef}
cancels $\prod_j\operatorname{vol}(K_j)$ (this is \cref{IV:lem:A4classsum} with $\Phi_j=\phi_j$).
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace sizes add along the chain]\label{IV:prop:A53}
Let $\Psi$ be a chain datum for the trivial twist, $\sigma\in\Aut(\C)$, $B_0\in\R$, and $\varphi\in S_0$ with $\wnorm{\sigma\varphi(g)}^2\le e^{B_0}$ for all
$g\in\U(X_0)(\Af)$. Then for all $h\in\U(Y_m)(\Af)$
\[\wnorm{\sigma\,(\Bl_1^\Psi\varphi)(h)}^2\le\exp\Bigl(B_0+\MM-m\cdot\rem+2\sum_{p}\gain_p\log p+\EE\Bigr).\]
\end{proposition}
\begin{proof}
By \cref{IV:lem:A40} there is a weak chain datum $\Psi'$ for the trivial twist with $\Bl_1^\Psi=\res\circ(\text{plain chain of }\Psi')$ on forms of
level $K_0$; it satisfies $\sum_x|\sigma(\Psi'(x))|\le\exp(x^{60})$ for every $\sigma$ (weak (CD3)). Let $\psi$ be the plain chain of $\Psi'$ applied to
$\varphi$. By \cref{IV:lem:A53exp}, $\psi(\mathrm{diag}(h,1))$ is a sum over at most $\exp(x^{30})^m$ tuples of classes (\cref{IV:lem:A53class}) and over
$x$, with coefficients $\Psi'(x)$, of products of $m$ kernel values applied to $\varphi(g_{c_0})$. By \cref{IV:prop:A51} applied $m$ times,
\[\wnorm{\sigma\psi(\mathrm{diag}(h,1))}\le e^{mx^{30}}\,e^{x^{60}}\,\prod_{j<m}\exp\Bigl(x^{50}+\frac12\sum_{\tau,i}\sinfty(\mathrm{row}^{(j)}_i(\tau))\Bigr)\,e^{B_0/2}.\]
Squaring, applying \cref{IV:lem:A53res} and \cref{IV:lem:A53rows}:
\[\wnorm{\sigma(\Bl_1^\Psi\varphi)(h)}^2\le\exp\Bigl(B_0+\mathrm{CS}-\#\Phia\,a\log N+\tfrac12\EE+x^{70}+fm\tfrac\Delta2\log N+2(mx^{30}+x^{60}+mx^{50})\Bigr),\]
with $\mathrm{CS}=m(\#\Phia\sinfty(a)+k\sum_\tau\sinfty(\kappa(\tau)))$. \emph{This is where $m$ enters a second time: the size of the chain is the sum of
$m$ identical row-size sums, one per lift.} By \cref{IV:lem:A54}(i) and (ii) (multiplied by $\#\Phia\le f$),
\begin{equation*}
    \begin{aligned}
\mathrm{CS}-\#\Phia\,a\log N &= \MM-m\cdot\rem+2\sum_p\gain_p\log p+\#\Phia\bigl(m(\sinfty(a)-\smain)-a\log N\bigr)\\
 &\le\MM-m\cdot\rem+2\sum_p\gain_p\log p+32fa\log b.
    \end{aligned}
\end{equation*}
The scale inequality \ref{IV:Z7} finishes the proof.
\end{proof}

\subsection{A5.4. The cancellation identity and the level}\label{IV:subsec:A54}
Recall (Part~II, Definitions~\xlab{def:primesums}, \xlab{def:MM}, and \cref{IV:def:ask}): $\sfin(y,\sigma)=\sum_p2s_p(y,\sigma)\log p$; $\MM=mk\sum_{\tau\in\Phi}(\sinfty(\kappa(\tau))-\sfin(\kappa(\tau),\tau))$;
$\rem=\sum_{\tau\in\Phia}(\sfin(a,\tau)-\smain)$; $\smain=a\bigl(\log a-\log\bar\kappa+c_1\bigr)$ with $\log\bar\kappa=\frac1f\sum_\tau\log\kappa(\tau)$ and
$c_1=-1-\cKs$; and $\log N\ge\log N_-=m\log\bar\kappa+(m-1)G-\frac{15}2\log b$ with $G=\log(M\rd_E/2\pi)$ (Part~II, Definition~\xlab{def:data} (L3)).

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace cancellation identity; level]\label{IV:lem:A54}
The cost terms satisfy the following identities.
\begin{enumerate}[label=(\roman*)]
\item $\MM-m\cdot\rem+2\sum_p\gain_p\log p=m\,\#\Phia\,\smain+mk\sum_{\tau\in\Phi}\sinfty(\kappa(\tau))$.
\item If $\log N\ge\log N_-$, then $m(\sinfty(a)-\smain)-a\log N\le32\,a\log b$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The sum over $p$ runs over the non-split $p<x_1$; for the other primes $s_p(y,\sigma)=0$ when $y\le a$ (for $p\ge x_1$, $y/p^e\le a/x_1\le\kappa$). By
\eqref{IV:eq:gain}, $2\sum_p\gain_p\log p=m\sum_{\tau\in\Phia}\sfin(a,\tau)+mk\sum_{\sigma}\sfin(\kappa(\sigma),\sigma)$. Substituting the definitions of $\MM$ and $\rem$,
the terms $\sfin$ cancel and $m\,\#\Phia\,\smain+mk\sum_\tau\sinfty(\kappa(\tau))$ remains. This is where divisibility is turned into prime sums: the
exponent $2\gain_p\log p$ that $\cB$ will remove (\cref{IV:sec:A6}) is exactly the $p$-part of $m\sum\sfin$.

(ii) \emph{The constant $\cKs$ cancels.} $\log(M/\Omega)=\log M-\cKs-\log(2\pi/\rd_E)=G-\cKs$, so $\sinfty(a)=\log a!+a(G-\cKs)$, while
$\smain=a(\log a-\log\bar\kappa-1-\cKs)$. Hence $\sinfty(a)-\smain=\log a!-a\log a+a+a(\log\bar\kappa+G)$. This uses that $\Omega$ is exactly
the constant of \cref{IV:thm:A52}. \emph{Stirling:} $\log a!\le a\log a-a+1+\frac12\log a$ (the sequence $\log(a!e^a/(a^{a+1/2}))$ is decreasing, with value
$1$ at $a=1$). So $\sinfty(a)-\smain\le a(\log\bar\kappa+G)+1+\frac12\log a$. \emph{The level:} with $\log N\ge m\log\bar\kappa+(m-1)G-\frac{15}2\log b$,
\[m(\sinfty(a)-\smain)-a\log N\le m\bigl(1+\tfrac12\log a\bigr)+a\bigl(G+\tfrac{15}2\log b\bigr)\le a\log b+a(23+8)\log b=32\,a\log b,\]
using \ref{IV:Z8}. The terms $ma(\log\bar\kappa+G)$ cancel: this is the
reason for the choice of the window for $N$.
\end{proof}

\subsection{A5.5. Short integral sources span}\label{IV:subsec:A55}
Recall $S_0=M_{\lambda_S}(X_0,K_S)$, with $\lambda_S$ of $a$ columns of height $1$ at $\tau\in\Phia$ (so $W_{\lambda_S}=\bigotimes_{\tau\in\Phia}\mathrm{Sym}^a(\C^k)$), trivial at
the other $\tau$, determinant exponent $0$; $K_S$ is neat; for $w\mid\pi_N$ (there are $f$ such $w$) $z_w$ is the scalar idele of Part~III, Definition~\xlab{p3:def:S}, and
$S=\bigcap_{w\mid\pi_N}\ker\bigl(\sum_{0\le i<N-1}z_w^i\bigr)$. A form is \emph{$B$-short} if $\wnorm{\sigma\varphi(g)}^2\le B$ for all $\sigma\in\Aut(\C)$ and $g$.

\begin{lemma}[\NumberTag{AUT}\enspace short integral sources span]\label{IV:lem:A55}
The space of forms has the following properties.
\begin{enumerate}[label=(\roman*)]
\item $S$ is spanned by forms $\varphi\in\Sint$ that are $e^{\EE}$-short.
\item $S=R(S_0)$ for $R=\prod_{w\mid\pi_N}(1-z_w)$, $\dim\ker R\le\frac f{N-1}\dim S_0$, and $\dim S_0\le2\dim S$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: short bases.} For every $g\in\U(X_0)(\Af)$ there is $Y_g\in\GL_k(E)$ with $g^{-1}Y_g$ integral at every finite place and with
$|\phi(Y_{g,ab})|\le C:=6q_1d(fk)^2$ for every embedding $\phi\colon E\to\C$: a basis of short vectors of the lattice $g\hat\cO^k$ for the definite form,
by reduction theory: this is Part~III, Lemma~\xlab{p3:lem:shortbasis} with $n=k$ and $C_E=6q_1d(fk)^2$. Any bound $\log C\le\EE/(4fa)$ would suffice here.

\emph{Step 2: forms on one class.} As $K_S$ is neat, for $x\in\U(X_0)(\Af)$ and $v\in W_{\lambda_S}$ the function $\delta_{x,v}$ supported on
$\U(X_0)(E^+)xK_S$ with $\delta_{x,v}(\gamma xk)=\rho(\gamma)v$ is well defined, and $S_0=\bigoplus_c\{\delta_{g_c,v}:v\in W_{\lambda_S}\}$ over the classes. If $g_c^{-1}v$
is integral at every $\iota$ and $\wnorm{\sigma v}^2\le B$ for all $\sigma$, then $\delta_{g_c,v}$ is integral and $B$-short: at $\gamma g_ck$ the vector
$(\gamma g_ck)^{-1}\rho(\gamma)v=k^{-1}g_c^{-1}v$ is integral as $k\in K_0$; and $\sigma(\rho(\gamma)v)=\rho_{\sigma}(\gamma)\sigma(v)$ with $\rho_\sigma(\gamma)$ unitary
(the components of $\gamma$ at the embeddings $\sigma\circ\tau$ lie in compact unitary groups), so the norms are those of $\sigma v$.

\emph{Step 3: spanning vectors.} For $y=(y_\tau)_{\tau\in\Phia}$, $y_\tau\in\mu_\infty^k$, put $v_y=\bigotimes_{\tau\in\Phia}(\tau(Y_{g_c})y_\tau)^{\otimes a}$ (with $\tau(Y)$ the image
of $Y$ under the embedding chosen at $\tau$). The vectors $y_\tau^{\otimes a}$ span $\mathrm{Sym}^a(\C^k)$, since a polynomial of degree $a$ vanishing on
$\mu_\infty^k$ is $0$; and $\rho(Y_{g_c})$ is invertible; so the $v_y$ span $W_{\lambda_S}$. \emph{Integrality:} $g_c^{-1}v_y=\bigotimes(\tau(g_c^{-1}Y_{g_c})y_\tau)^{\otimes a}$, whose
coordinates are integer polynomials in integral numbers. \emph{Size:} by \cref{IV:lem:A51schur} applied to the rank-one map $e_1\mapsto w$,
$\wnorm{w^{\otimes a}}^2\le|w|^{2a}\wnorm{e_1^{\otimes a}}^2=|w|^{2a}$, and $|\sigma\tau(Y_{g_c})\sigma(y_\tau)|^2\le k(kC)^2\le C^3$; so $\wnorm{\sigma v_y}^2\le C^{3fa}$. By
Steps~2--3 and \ref{IV:Z9}, $S_0$ is spanned by integral $4^{-f}e^{\EE}$-short forms.

\emph{Step 4: ramification.} The $z_w$ commute, act on $S_0$ by right translation, and $z_w^{N-1}$ acts trivially (it lies in $K_S$). So $S_0$ is the
direct sum of joint eigenspaces of the $z_w$; $\ker\sum_{i<N-1}z_w^i$ is the sum of the joint eigenspaces on which $z_w\ne1$, and the intersection
over $w$ is the sum of those on which all $z_w\ne1$, which is $R(S_0)$. If $\varphi$ is integral and $B$-short, so is $\varphi-z_w\varphi$ with $4B$
($z_w\in K_0$ preserves integrality, and $(\sqrt B+\sqrt B)^2=4B$). Hence $R$ maps the integral $4^{-f}e^{\EE}$-short forms, which span $S_0$, to
integral $e^{\EE}$-short forms in $S$, which therefore span $R(S_0)=S$. This proves (i).

\emph{Step 5: dimensions.} $\ker(1-z_w)$ consists of the forms invariant under $K'=\langle K_S,z_w\rangle\subset K(\pi_M)$, which is neat. For neat
$K\subset K'$ we have $\dim M_\lambda(X_0,K)=[K':K]\dim M_\lambda(X_0,K')$ ($K'/K$ acts freely on the classes), and $[K':K_S]\ge N-1$ because $z_w^i\in K_S$
only if $z_w^i\equiv1\bmod w$, i.e.\ $(N-1)\mid i$. So $\dim\ker(1-z_w)\le\dim S_0/(N-1)$, and $\dim\ker R\le\sum_w\dim\ker(1-z_w)\le\frac f{N-1}\dim S_0$.
By \ref{IV:Z11}, $\frac f{N-1}\le\frac12$, so $\dim S_0\le2\dim S$.
\end{proof}
The formal proof uses spanning vectors $\rho_\lambda(Y)$ applied to Weyl evaluation vectors for general weights; for the source weight they are the vectors $v_y$ above.

\subsection{A5.6. The good projection}\label{IV:subsec:A56}
\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace good projection]\label{IV:lem:A56}
Let $z\in\cA_\varsigma(Y_0)$ have level $K(\pi_M)$, $s\in\GG$, $\vartheta$ a twist, $c\in\C$, $\sigma\in\Aut(\C)$.
\begin{enumerate}[label=(\roman*)]
\item If $c\,\Theta_\vartheta(z)$ is integral at $\iota$, so is $c\,\Theta_\vartheta(\#\GG\,e_0\,s\,z)$.
\item If $\wnorm{\sigma(\Theta_1z)(g)}^2\le e^{B}$ for all $g$, then $\|\Theta_1(\#\GG\,e_0\,s\,z)\|_\sigma^2\le e^{x^{99}+B}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\#\GG\,e_0=\sum_{t\in\GG}\epsilon(t)\,t$. By $\GG$-equivariance of $\Theta_\vartheta$ (Part~III, Proposition~\xlab{p3:prop:Theta2}(c)), $\Theta_\vartheta(t\,y)=R(k_t)\Theta_\vartheta(y)$ with
$k_t\in K_0(Y_m)$, so
\[\Theta_\vartheta(\#\GG\,e_0sz)(g)=\sum_{t\in\GG}\epsilon(t)\,\Theta_\vartheta(z)(g\,k_{ts}).\]
(i) $\#\GG\,e_0$ is a sum over good families $c$ of $\bigotimes_w\Xi_{c_w}(1)\overline{\Xi_{c_w}}$, so each $\epsilon(t)$ is a sum of products of character values,
an algebraic integer. Right translation by $k\in K_0(Y_m)$ preserves integrality at $\iota$ (Part~III, Lemma~\xlab{p3:lem:integral}(d)): for $F'=R(k)F$ we have $g^{-1}F'(g)=k\cdot\bigl((gk)^{-1}F(gk)\bigr)$, and $k$
acts integrally on the integral lattice of the weight space. The ultrametric inequality gives (i).
(ii) $e_0$ is a central idempotent of $\C[\GG]$ (Part~III, Lemma~\xlab{p3:lem:e0}, which rests on \cite[Theorem~13, p.~439]{Green1955} through \xlab{p3:gf:green:main}(a)),
hence so is $\sigma(e_0)$ ($\sigma$ acts on the coefficients, a ring automorphism of $\C[\GG]$), so $\sigma(e_0)=\sum_{\chi\in X}e_\chi$ for a set $X$ of irreducible characters, with
$e_\chi(t)=\chi(1)\overline{\chi(t)}/\#\GG$; hence $|\sigma(e_0)(t)|\le\sum_\chi\chi(1)^2/\#\GG\le1$. So
$\wnorm{\sigma\Theta_1(\#\GG e_0sz)(g)}\le\#\GG\cdot\#\GG\cdot e^{B/2}$ for every $g$. The norm $\|\cdot\|_\sigma^2$ is the sum over the classes of the
level $J_m(1)\supset K(\pi_M)$ on $Y_m$ (stabilisers trivial by neatness), at most $\exp(x^{30})$ of them (\cref{IV:lem:A53class}; $\operatorname{rank}Y_m<n_m$). The
inequality \ref{IV:Z10} finishes the proof.
\end{proof}
\section{A6. Proof of Theorem A}\label{IV:sec:A6}

\emph{What is proved.} Theorem~A in the form of \cref{IV:subsec:statement}: for every archimedean point $g$ of $\U(Y_0)$ and every linear form $t$
on $W_{\lambda_S}$, with $\cB$ the rational number of \cref{IV:def:cB} and $\css=c(g,t)$ the constant of the seesaw identity, the maps
$P_s=\cB\,\css^{-1}\,\#\GG\,e_0\,s\,\Pc_{g,t}|_S$ have properties (a) and (b).

\emph{What it uses.} The seesaw identity (\cref{IV:thm:A3}) for the pair $(g,t)$; the divisibility of the composite lift (\cref{IV:thm:A42}); the
results of \cref{IV:sec:A5}: short integral sources (\cref{IV:lem:A55}), sizes along the chain (\cref{IV:prop:A53}), the cancellation identity
(\cref{IV:lem:A54}, used inside \cref{IV:prop:A53}), the good projection (\cref{IV:lem:A56}); the definition of the index in Part~II (Definitions~\xlab{def:twisted}, \xlab{def:index}) and its
two elementary properties (from a submodule of bounded colength mapped into integral vectors to an index bound; additivity over a
union of families). What Theorem~A inherits from Part~III, with the status of each cited input, is listed in \cref{IV:rem:Ainherits}.

\emph{Main idea.} Everything has been prepared so that the proof is bookkeeping. The archimedean bound of \cref{IV:prop:A53} carries the
term $+2\sum_\ell\gain_\ell\log\ell$; the $\ell$-adic bound of \cref{IV:thm:A42} gives valuation $\ge\gain_\ell-\err_\ell$. The rational number $\cB$ has
valuation $-g_\ell=-\lfloor\gain_\ell-\err_\ell\rfloor$ at $\ell$ and archimedean size $\log\cB\approx-\sum\gain_\ell\log\ell$; multiplying by it keeps
integrality and removes the gains from the size. This is where \emph{divisibility is cashed}.

\subsection{The normalising constant}
Let $U$ be the set of non-split primes $\ell<x_1$ together with $N$, $\err_\ell$ the numbers of \cref{IV:thm:A42}, $g_\ell=\lfloor\gain_\ell-\err_\ell\rfloor$ and
$\cB=\prod_{\ell\in U}\ell^{-g_\ell}$ (\cref{IV:def:cB}). For $\ell\notin U$, $\gain_\ell=\err_\ell=0$ by \cref{IV:def:ask} and \cref{IV:thm:A42}(a), so $g_\ell=0$.

\begin{lemma}[\NumberTag{AUT}]\label{IV:lem:A61}
The final cost bounds are as follows.
\begin{enumerate}[label=(\roman*)]
\item $\log\cB\le-\sum_{\ell}\gain_\ell\log\ell+\EE+b$.
\item For every prime $\ell$ and $\iota\mid\ell$: $\vi(\cB)=-g_\ell$; equivalently $\cB=\ell^{-g_\ell}\cdot(\text{a unit at }\iota)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\log\cB=-\sum_{\ell\in U}g_\ell\log\ell\le\sum_{\ell\in U}(-\gain_\ell+\err_\ell+1)\log\ell$ since $g_\ell>\gain_\ell-\err_\ell-1$. Here $\gain_N=0$ because $N\ge x_1$
(\cref{IV:def:ask}), so $\sum_{\ell\in U}\gain_\ell\log\ell=\sum_\ell\gain_\ell\log\ell$; $\sum_{\ell\in U}\err_\ell\log\ell\le\EE$ by \cref{IV:thm:A42}(b); and
$\sum_{\ell\in U}\log\ell\le\lceil x_1\rceil x_1+\log N\le b$ (\cref{IV:lem:A5scales}\ref{IV:Z1}). (ii) The elements of $U$ are distinct primes, and $g_\ell=0$ for $\ell\notin U$.
\end{proof}

\subsection{The seesaw identity at the pair $(g,t)$}
By \cref{IV:thm:A3} there is $c=c(g,t)\in\C^\times$, and for every twist $\vartheta$ a chain datum $\Psi_\vartheta$, with
$\Theta_\vartheta(\Pc_{g,t}\varphi)=c\,\Bl^{\Psi_\vartheta}_\vartheta\varphi$ for $\varphi\in S$. Put $\css=c$ (it is never $0$; only $\Psi_\vartheta$ may vanish,
\cref{IV:rem:css}) and, for $\varphi\in S$,
\begin{equation}\label{IV:eq:zphi}
z_\varphi=\css^{-1}\Pc_{g,t}\varphi\in\cA_\varsigma(Y_0),\qquad\text{so that}\qquad\Theta_\vartheta(z_\varphi)=\Bl^{\Psi_\vartheta}_\vartheta\varphi\quad\text{for every twist }\vartheta,
\end{equation}
and $P_s\varphi=\cB\cdot\#\GG\,e_0\,s\,z_\varphi$. The form $z_\varphi$ has level $K(\pi_M)$ (Part~III, Lemma~\xlab{p3:lem:Pprops}(b)), and $\Theta_\vartheta$ is linear, so
$\Theta_\vartheta(P_s\varphi)=\cB\cdot\Theta_\vartheta(\#\GG e_0sz_\varphi)$. If $\Psi_\vartheta=0$ both sides of \eqref{IV:eq:zphi} vanish and everything below
holds trivially for that $\vartheta$.

\begin{remark}[Theorem~A for every pair $(g,t)$]\label{IV:rem:A6anygt}
The pair $(g,t)$ enters the proof of Theorem~A at exactly one point: the seesaw identity (\cref{IV:thm:A3}), which holds for every archimedean
point $g$ and every linear form $t$, with no hypothesis on them; through it, $(g,t)$ determines the constant $\css=c(g,t)$ and the data
$\Psi_\vartheta=\Psi_\vartheta(g,t)$. Every other ingredient is independent of $(g,t)$:
\begin{itemize}
\item $\cB$ (\cref{IV:def:cB}) is built from $\gain_\ell$ and $\err_\ell$, which depend only on $\Dat$;
\item the divisibility theorem (\cref{IV:thm:A42}) holds for \emph{every} chain datum of every twist, hence for $\Psi_\vartheta(g,t)$;
\item the size bound (\cref{IV:prop:A53}) holds for \emph{every} chain datum of the trivial twist, hence for $\Psi_1(g,t)$, with a bound that
does not depend on the datum (the size condition (CD3) is uniform);
\item the level bound and the identity (\cref{IV:lem:A54}), the short sources (\cref{IV:lem:A55}) and the good projection (\cref{IV:lem:A56})
do not involve $(g,t)$ at all; the good-projection lemma holds for every form $z$ of level $K(\pi_M)$ on $Y_0$.
\end{itemize}
\emph{The degenerate case.} If the internal constant of the seesaw identity vanishes ($c_0C=0$ in the notation of \cref{IV:rem:css}), then $u=1$,
$\css=1$, the rescaled datum (the glued tensor) is $0$, $\Theta_\vartheta(\Pc_{g,t}\varphi)=0$ for every twist $\vartheta$ and every $\varphi\in S$, so $P_s=0$
on $S$ after applying $\Theta_\vartheta$, and Theorem~A holds trivially. Hence Theorem~A holds for every $(g,t)$.
The formal proof states Theorem~A at the pair $(g^*,t^*)$ used by Theorem~B. In its proof, the pair enters only through the seesaw identity, which holds for arbitrary $(g,t)$; the size and integrality bounds hold for arbitrary chain data and forms $z$. Its final map uses the fixed pair, while the general form uses the corresponding projection and Poincaré map for a variable pair. The general form is therefore the same argument.
\end{remark}

\subsection{Proof of Theorem~A(a)}
By \cref{IV:lem:A55}(i), $S$ is spanned by forms $\varphi\in\Sint$ that are $e^{\EE}$-short. Fix such $\varphi$, $s\in\GG$ and $\sigma\in\Aut(\C)$.

\emph{The chain.} By \eqref{IV:eq:zphi} for the trivial twist and \cref{IV:prop:A53} with $B_0=\EE$, for all $h$
\[\wnorm{\sigma(\Theta_1z_\varphi)(h)}^2=\wnorm{\sigma(\Bl^{\Psi_1}_1\varphi)(h)}^2\le\exp\Bigl(\EE+\MM-m\cdot\rem+2\sum_\ell\gain_\ell\log\ell+\EE\Bigr).\]
The term $2\sum_\ell\gain_\ell\log\ell$ is $m$ times a per-lift quantity: it arose in \cref{IV:prop:A53} from the $m$ row-size sums, one for each lift
(\emph{amplification}), through the identity \cref{IV:lem:A54}(i).

\emph{The good projection.} By \cref{IV:lem:A56}(ii), $\|\Theta_1(\#\GG e_0sz_\varphi)\|_\sigma^2\le\exp\bigl(x^{99}+2\EE+\MM-m\cdot\rem+2\sum_\ell\gain_\ell\log\ell\bigr)$.

\emph{Cashing the divisibility.} $\cB$ is a positive rational number, so $\sigma(\cB)=\cB$ and $\|\Theta_1(P_s\varphi)\|_\sigma^2=\cB^2\|\Theta_1(\#\GG e_0sz_\varphi)\|_\sigma^2$.
By \cref{IV:lem:A61}(i), $2\log\cB\le-2\sum_\ell\gain_\ell\log\ell+2\EE+2b$: \emph{the gains cancel}, and
\[\|\Theta_1(P_s\varphi)\|_\sigma^2\le\exp\bigl(\MM-m\cdot\rem+x^{99}+4\EE+2b\bigr)\le\exp\bigl(\MM-m\cdot\rem+F\bigr),\]
by \cref{IV:lem:A5scales}\ref{IV:Z2}: $x^{99}+4\EE+2b\le F=f\,a\log^4b$. As $\varphi\in\Sint$, this proves (a).

\subsection{Proof of Theorem~A(b)}
Fix a prime $\ell$ and $\iota\mid\ell$. Let $l$ and $\cS_\ell\subset\Sint_\iota$ be as in \cref{IV:thm:A42}(c).

\emph{Step 1: integrality on $\cS_\ell$.} Let $\varphi\in\cS_\ell$, $s\in\GG$, and let $\vartheta$ be an $m$-fold twist allowed at $\ell$ (i.e.\ $\ell\nmid q(\vartheta)$). By
\eqref{IV:eq:zphi} and \cref{IV:thm:A42}(c) (applied to the chain datum $\Psi_\vartheta$), $\vi(\Theta_\vartheta z_\varphi)=\vi(\Bl^{\Psi_\vartheta}_\vartheta\varphi)\ge\gain_\ell-\err_\ell\ge g_\ell$.
By \cref{IV:lem:A61}(ii), $\vi(\cB)=-g_\ell$, so $\cB\,\Theta_\vartheta(z_\varphi)$ is integral at $\iota$. \emph{This is the second place where divisibility is
cashed: the exponent $g_\ell$ removed by $\cB$ is the divisibility $\gain_\ell$ (which is $m$ times the per-lift divisibility, by \cref{IV:lem:A41}) less the
allowed loss.} By \cref{IV:lem:A56}(i) with $c=\cB$, $\Theta_\vartheta(P_s\varphi)=\cB\,\Theta_\vartheta(\#\GG e_0sz_\varphi)$ is integral at $\iota$. As this holds for every
$m$-fold twist allowed at $\ell$, $P_s\varphi\in\Vint(\iota)$ (Part~II, Definition~\xlab{def:twisted}; Part~III, Definition~\xlab{p3:def:intV}).

\emph{Step 2: one translate.} Let $(\varphi_i)_{i\in I}$ be a finite family in $\Sint\subset\Sint_\iota$. By \cref{IV:thm:A42}(c) there is a square matrix $A$ over $\cO_\iota$ with
$\det A\mid\ell^{l}$ and $\sum_{i'}A_{ii'}\varphi_{i'}\in\cS_\ell$ for all $i$. As $P_s$ is $\C$-linear, $\sum_{i'}A_{ii'}P_s\varphi_{i'}=P_s(\sum_{i'}A_{ii'}\varphi_{i'})\in\Vint(\iota)$
by Step~1. The matrix does not depend on the twist. So the family $(P_s\varphi_i)$ has, at $\ell$, index exponent $\le l\le\err_\ell\dim S_0\le2\,\err_\ell\dim S$, by
\cref{IV:lem:A55}(ii). (This is the conversion ``submodule of colength dividing $\ell^l$, mapped into integral vectors $\Rightarrow$ index exponent $\le l$''
of Part~II, Definition~\xlab{def:index}(a).)

\emph{Step 3: several translates.} A family as in (b) is a union over $s\in T$ of families $(P_s\varphi_i)_{i\in I_s}$, $\varphi_i\in\Sint$. Taking for each $s$ the
matrix $A_s$ of Step~2 and the block-diagonal matrix $\bigoplus_sA_s$, the index exponent at $\ell$ is at most $\#T\cdot2\err_\ell\dim S$ (additivity of the index
over a union of families, Part~II, Lemma~\xlab{lem:indexadd}). Summing over $\ell$ with weights $\log\ell$ and using \cref{IV:thm:A42}(b),
\[\Ind\le2\,\#T\dim S\sum_\ell\err_\ell\log\ell\le2\,\#T\dim S\cdot\EE .\]
This proves (b). (The corresponding bound in the other formal proof has no factor $2$ because it measures the index against $\dim S_0$ directly.)\qed

\begin{remark}[the three mechanisms in the proof]\label{IV:rem:A6mech}
\emph{Divisibility} is cashed twice by the same rational number $\cB$: $\ell$-adically, its valuation $-g_\ell$ is compensated by the valuation
$\gain_\ell-\err_\ell$ of the composite lift (Step~1 of (b)); archimedeanly, its size $-\sum\gain_\ell\log\ell$ cancels the term $+2\sum\gain_\ell\log\ell$ of
\cref{IV:prop:A53} (after squaring). \emph{Amplification}: the factor $m$ enters on the $\ell$-adic side through \cref{IV:lem:A41} (valuations add over the
$m$ lifts; $\gain_\ell=m(\dots)$) and on the archimedean side through \cref{IV:prop:A53} (sizes add over the $m$ lifts); both are transported to $\Theta_\vartheta$
by the seesaw identity \eqref{IV:eq:zphi}. The net effect is the term $-m\cdot\rem$: by \cref{IV:lem:A54}(i) the sizes produce $m\#\Phia\smain$ where the
expected size would be $m\sum_{\Phia}\sfin(a,\tau)$, and the level $N$ absorbs $m$ copies of $\sinfty(a)-\smain$ (\cref{IV:lem:A54}(ii)). \emph{Cost control}:
$\err_\ell$ (total $\le\EE$), the rounding of $\cB$ ($\le b$), the good projection ($\le x^{99}$), the sources ($\EE$), and the errors inside \cref{IV:prop:A53}
($\le\EE$) are all absorbed by $F=\EE\log b$.
\end{remark}
\endgroup
\clearpage\begingroup\BookTitleCommands\BookSectioning
\providecommand{\GAP}[1]{\par\noindent\fbox{\parbox{0.95\linewidth}{\textbf{GAP.} #1}}\par}
\providecommand{\unverified}[1]{#1\textsuperscript{\textbf{[unverified]}}}
\newcommand{\sfG}{\mathsf{G}}          %
\newcommand{\sfU}{\mathsf{U}}          %
\newcommand{\Rb}{{R_0}}                  %
\newcommand{\Rbar}{{\overline{R}_0}}     %
\newcommand{\Hb}{H}                    %
\newcommand{\Cl}{\mathcal{C}}          %
\newcommand{\Jc}{\mathcal{J}}          %
\newcommand{\Hc}{\mathbf{H}}           %
\newcommand{\DX}{D_X}                  %
\newcommand{\Dmain}{\mathscr{D}_{\mathrm{main}}}
\newcommand{\Did}{\mathscr{D}_{\mathrm{id}}}
\newcommand{\degB}{\operatorname{deg}}
\newcommand{\mass}{\operatorname{mass}}
\providecommand{\Pc}{\mathcal{P}}          %
\newcommand{\Amp}{\mathcal{A}}         %
\newcommand{\Tdisc}{\mathfrak{g}}      %
\newcommand{\HS}[1]{\lVert #1\rVert_{\mathrm{HS}}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Tds}{\mathcal{T}_{\lambda}} %
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sfin}{\mathfrak{S}}       %
\newcommand{\Wb}{W^{\flat}}
\newcommand{\Ohat}{\widehat{\mathcal O}}

\providecommand{\xref}[1]{\texttt{#1}}   %
\title[Part V: Theorem B]{GRH for Dirichlet $L$-functions after Alp\"oge.\\ Part V: Theorem B (enough forms)}
\date{4 December 2026}
\maketitle

\setcounter{tocdepth}{2}
\tableofcontents
\section{Theorem B: enough forms to fill the target space}\label{p5:sec:overview}

\subsection{What this Part proves, and why}\label{p5:ss:what}
This Part proves Theorem~B of Part~II (\emph{enough forms}). For admissible data $\Dat$ (Part~II, Definition~\xref{def:data}) let
$V$ be the space of target forms, $D=\dim V$, $S$ the space of ramified source forms, $\sfG$ the finite group
$\prod_{i=0,1}\prod_{w\in W_i}GL_r(\mathbb F_w)$, and $\Pc_{g,t}\colon S_0\to A_\varsigma(Y_0)$ the adjoint of the Bessel period at
an archimedean point $g$ and a linear form $t$ (Part~III, Definitions~\xref{p3:def:besselperiod} and~\xref{p3:def:P}). We prove Theorem~B in the
form in which Part~II states it.

\begin{theoremB}[enough forms; Part~II's form]
For admissible data $\Dat$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $D\ge 1$;
\item for the archimedean point $g^*=g_*$ and the linear form $t^*=t_*$ on $W_{\lambda_S}$ chosen in \S\ref{p5:sec:periodseries}
(node B0) there is a set $T\subset\sfG$ with
\[
|T|\cdot\dim S\le 5\,D\log(1+2b^2)\qquad\text{and}\qquad \dim\sum_{s\in T}e_0\,s\,\Pc_{g^*,t^*}(S)\ \ge\ \Bigl(1-\frac4{b^2}\Bigr)D .
\]
\end{enumerate}
\end{theoremB}

\begin{remark}[the normalised maps of Part~II]\label{p5:rem:Psscalar}
Part~II's normalised maps are $P_s=c_B\,c_{ss}^{-1}\,\#\sfG\;e_0\,s\,\Pc_{g^*,t^*}$ on $S$, with the constants $c_B\in\Q_{>0}$, $c_{ss}\ne0$
of Theorem~A (Part~IV). They differ from $e_0\,s\,\Pc_{g^*,t^*}$ by the nonzero scalar $c_B\,c_{ss}^{-1}\,\#\sfG$, so
$\sum_{s\in T}P_s(S)=\sum_{s\in T}e_0\,s\,\Pc_{g^*,t^*}(S)$ and Theorem~B holds verbatim for the $P_s$. Neither the statement nor the
proof of Theorem~B uses Part~IV.
\end{remark}

\emph{Mechanism served.} \TheDocumentCap{} reads the proof through three mechanisms: divisibility (Theorem~A), amplification, and cost
control (Theorem~C). Theorem~B serves \textbf{amplification}. Theorem~A produces short integral vectors in the images $P_s(S)$;
the divisibility gain they carry is worth something only if those images fill almost all of $V$, because Theorem~C bounds the
covolume of a family of at least $(1-4/b^2)D$ independent vectors and the main inequality compares the two on the whole of $V$.
Theorem~B guarantees that few translates ($|T|\dim S=O(D\log b)$, so that the index bound of Theorem~A(b) costs only a logarithm)
already span all but a share $4/b^2$ of $V$. The share $4/b^2$ is not cosmetic: Theorem~C uses $n\ge(1-4/b^2)D$ at full strength
(Part~II, Theorem~C and Theorem~\xref{thm:main-ineq}), and this is what forces the leading constant of the second moment below to be $1$ up to $O(b^{-4})$
(Remark~\ref{p5:rem:necessity}).

\emph{Where it is used.} Only in Part~II: Proposition~\xref{prop:family} (the family of independent short vectors) and
Theorem~\xref{thm:main-ineq} (the main inequality, which uses $D\ge1$). No other Part uses Theorem~B or any other statement of this
Part.

\emph{What it depends on.} The admissible data (Part~II, Definition~\xref{def:data} and Lemma~\xref{lem:data-basic}); the objects of
Part~III: the hermitian spaces $X_0\subset Y_0$ (Definition~\xref{p3:def:Yj}), the levels (Definition~\xref{p3:def:levels}), $\sfG$ and the
good idempotent $e_0$ (Definition~\xref{p3:def:G}, Lemma~\xref{p3:lem:e0}), the Haar measures and forms of discrete-series type
(Definitions~\xref{p3:def:measures}, \xref{p3:def:typeform}, Proposition~\xref{p3:prop:dsfacts}), the source forms (Definition~\xref{p3:def:S}),
the Bessel period and the map $\Pc_{g,t}$ (Definitions~\xref{p3:def:besselperiod}, \xref{p3:def:P}), the explicitly large period
(Corollary~\xref{p3:cor:periodB}) and the multiplicity transfer (Corollary~\xref{p3:cor:transferdim}); classical inputs listed in
\S\ref{p5:ss:citations}. It uses nothing from Parts IV, VI, VII (Part~IV enters Part~II's $P_s$ only through a nonzero scalar,
Remark~\ref{p5:rem:Psscalar}).

\subsection{The second-moment strategy for enough forms}\label{p5:ss:idea}
Write $\HS{\cdot}$ for the Hilbert--Schmidt norm. Let $\Hc=\ell^2(\Cl\times\Jc)$ be a coordinate space for all source forms
($\Cl$ = classes of the definite group $U(X_0)$ at the source level, $\Jc$ = Bessel coordinates at the real places), with
$\DX=\dim\Hc=|\Cl|\,|\Jc|$, and let $B\colon\Hc\to\Tds$ be the Poincaré map, suitably scaled, into the forms of principal level
on $U(Y_0)$, on which $\sfG$ acts unitarily by $\rho$. Cauchy--Schwarz gives the Welch-type lower bound
$D\sum_{s}\HS{B^*\rho(s)B}^2\gtrsim|\sfG|\DX^2$. The proof shows that this is nearly an equality:
\begin{align*}
\text{(J1)}\quad&\HS{B^*B-1}^2\le b^{-12}\DX &&\text{(near-isometry)}\\
\text{(J2)}\quad&\|e_0Bp_U\|_{\mathrm{HS}}^2\ge\dim U-5b^{-4}\DX\ \ \forall U\subset\Hc&&\text{(bad types are rare)}\\
\text{(J3a)}\quad&\textstyle\sum_{s\in\sfG}\HS{B^*\rho(s)B}^2\le(1+9b^{-4})\,\Dmain,&& \\
            &\Dmain=\DX^2/(\degB\cdot\mass_r)&&\text{(sharp second moment)}\\
\text{(J3b)}\quad&D\le|\sfG|\cdot\degB\cdot\mass_r&&\text{(dimension bound)}
\end{align*}
The factor $\degB\cdot\mass_r$ cancels between (J3a) and (J3b). An elementary linear-algebra argument (\S\ref{p5:sec:linear})
turns (J2) and (J3a)$\times$(J3b) into ``spread'': every subspace $F\subset V$ of share $\alpha$ has, for some $s$, a preimage of
dimension $\le(\frac{1+\alpha}2+O(b^{-2}))\DX$ under $e_0\rho(s)B$. A greedy choice then gives Theorem~B.

The analytic content is (J3a). Unfolding turns $\langle\rho(s)Be_{a'},Be_a\rangle$ into \emph{amplitude sums}: sums over rational
points $\gamma\in U(Y_0)(E^+)$ of integrals of products of archimedean Bessel functions. The terms in the Bessel subgroup give
exactly the identity (this is (J1) and needs two exact normalisations). Everything else is controlled by a positive-type
reduction over fixed frame vectors, which leaves the \emph{open} terms. Their total energy is bounded \emph{above} by Siegel's
formula at a finite set of places, then by $\varrho$ one-sided Poisson summations over a ``sieve'' of local kernels whose zero
frequencies are sharp local masses: Schur orthogonality with the formal degree at the real places, and the trivial
$K(M)$-term at the level places. The leading constant is the volume of the big Bruhat cell counted by rational points;
it is not a diagonal term. Every other contribution is an error, bounded crudely.

\subsection{Setting and notation}\label{p5:ss:notation}
Objects defined in Part~III are only recalled, with a pointer to their definition.
Dictionary with Part~III: our frame vectors $e_1,\dots,e_\varrho,z$ of $Y_0$ are Part~III's string vectors $\eta_0,\dots,\eta_{\varrho-1},\eta_\varrho=z$ (Definition~\xref{p3:def:Yj})
(the letter $e$ is kept here because $\eta$ and $e_a$ are used throughout Part~V); Part~III's constant $c_{\sfU}=-(\jmath M\varpi)^{-1}$ (Definition~\xref{p3:def:bessel}) of
$\psi_\sfU$ is used in \S\ref{p5:sec:periodseries}; inner products are conjugate-linear in the \emph{first} variable, as in Parts~II
and~III. Our $K(M)$ is Part~III's principal level $K(\pi_M)$ (Definition~\xref{p3:def:levels}(b): congruence $\equiv1$ at the chosen places
$w\mid\pi_M$); our $\lambda$ is Part~III's target parameter $\varsigma$ (Definition~\xref{p3:def:weights}) and $\Tds=A_\varsigma(Y_0)$; $\sfU$ is Part~III's $U$; the formal
degree is Part~III's $d_\lambda=(\int_{U(p,q)}|c_\lambda|^2)^{-1}$ with $c_\lambda=\langle v_\Lambda,\pi_\lambda(\cdot)v_\Lambda\rangle$ the
lowest-$K$-type coefficient of Definition~\xref{p3:def:typeform}, $c_\lambda(1)=1$, for the Haar measure fixed in \S\ref{p5:sec:bessel} (Part~III's Cayley measure).

\smallskip\noindent\textbf{Data and scales.} $\Dat$ admissible data (Part~II). $b$, $f=\#\Phi$ (number of complex places of the CM
field $E$, equivalently of real places of $E^+$), $k$ (rank of $X_0$), $m=2\varrho+2$, $\varrho=m/2-1$, $n:=\varrho+1$ (length of
the frame), $r=k+2\varrho+1$ (rank of $Y_0$), $p_0\ne p_1$ the level primes, $M=p_0p_1$, $N$ the split prime, $\pi_N$ with
$\pi_N\bar\pi_N=N$ (Part~II, Definition~\xref{def:data}, (L4)), $\mathrm{rd}_E$ the root discriminant, $\Ohat$ the profinite completion
of $\mathcal O_E$. On $\mathbb A_E=E\otimes\R\times\mathbb A_{E,f}$ we use Lebesgue measure $dx\,dy$ on each factor $\C$ of $E\otimes\R=\C^\Phi$ and
the Haar measure on $\mathbb A_{E,f}$ for which $E$ has covolume $1$ in $\mathbb A_E$; then
$\vol(\Ohat)=2^f|D_E|^{-1/2}=(2/\mathrm{rd}_E)^f$ (the self-dual measure would give $|D_E|^{-1/2}$; the factor $2^f$ is the ratio of $dx\,dy$
to the self-dual measure at the complex places). This is the only normalisation of $\vol(\Ohat)$ used in this Part.

\smallskip\noindent\textbf{Spaces and groups.} $Y_0=X_0\oplus\langle e_1,\dots,e_\varrho\rangle\oplus\langle z\rangle\oplus
\langle e_1^*,\dots,e_\varrho^*\rangle$ with $h(e_a,e^*_b)=\delta_{ab}$, $h|_{X_0}$ the identity, $h(z,z)=-N$; signature
$(k+\varrho,\varrho+1)$ at every $v\in\Phi$. $G=U(Y_0)$ (over $E^+$). At $v\in\Phi$, in the rescaled basis of Part~III, Definition~\xref{p3:def:realframe}, $G(E^+_v)\cong
G_1:=U(k+\varrho,\varrho+1)\subset GL_r(\C)$. The \emph{frame} is $(e_1,\dots,e_\varrho,z)$. $\sfU$ is the unipotent radical of
the parabolic stabilising the isotropic flag $\langle e_1\rangle\subset\dots\subset\langle e_1,\dots,e_\varrho\rangle$, $\Hb=U(X_0)$
(definite), $\Rb=\Hb\ltimes\sfU$ the Bessel subgroup with its generic character $\psi_\sfU$ (Part~III, Definition~\xref{p3:def:bessel}). $K$ is the stabiliser of the
lattice $\mathfrak M_0^\flat$ of Part~III, Lemma~\xref{p3:lem:Y0flat} (see Remark~\ref{p5:rem:flat}; Part~III writes $K_0$), $K(M)$ its principal congruence subgroup at the chosen places $W_0\cup W_1$ ($|W_i|=f$, places of norm $p_i$),
$\sfG=K/K(M)=\prod_{i}\prod_{w\in W_i}GL_r(\mathbb F_w)$, $\rho$ the unitary action of $\sfG$ on forms of level $K(M)$.
$\Rbar$ is the image of $\Rb(\mathbb A_f)\cap K$ in $\sfG$.

\begin{remark}[the working model $Y_0^\flat$]\label{p5:rem:flat}
Part~III's lattice $\mathfrak M_0$ of $Y_0$ (Definition~\xref{p3:def:lattice}) scales the string by the norm-one finite idele
$u_0=(\mathfrak a/\bar{\mathfrak a})^{m/2}$, which need not be a unit at every finite place (this is not used below). By Part~III,
Lemma~\xref{p3:lem:Y0flat}, $\mathfrak M_0=u_0h_0\mathfrak M_0^\flat$, where $\mathfrak M_0^\flat$ is spanned by $x_i$ ($i\ne k_0$),
$x_{k_0}/\bar\pi_N+z/N$, $z$ and the unscaled vectors $e_a,e_a^*$ (here $x_{k_0}$ is Part~III's last vector $y$ of $X_0$), $u_0$ acts as a
central scalar, and $h_0=u_0^{-1}1_{X_0}\oplus1$ lies in the centre of $U(X_0)(\mathbb A_f)$. Let $Y_0^\flat$ be $Y_0$ with the lattice
$\mathfrak M_0^\flat$. By loc.\ cit.(b) a linear bijection $F\mapsto F^\flat$ identifies the forms of type $e_\lambda$ and level $K(\pi_M)$ on
$Y_0$ and on $Y_0^\flat$; it is an isometry for the Petersson products and commutes with $\sfG$ and $e_0$. By loc.\ cit.(c),
$\Pc^{Y_0}_{g,t}(\varphi)^\flat=\Pc^{Y_0^\flat}_{g,t}(R(\eta)\varphi)$ with $\eta=u_0\cdot1_k$, central in $U(X_0)(\mathbb A_f)$, and $R(\eta)S=S$.
Hence $D$ and $\dim\sum_{s\in T}e_0\,s\,\Pc_{g,t}(S)$ are the same for $Y_0$ and for $Y_0^\flat$, for every $T\subset\sfG$ and every $(g,t)$:
Theorem~B for $Y_0^\flat$ is Theorem~B for $Y_0$, with the same $T$, $g_*$ and $t_*$ (here the real frame is Part~III's with unitary part $p$,
which is legitimate by Part~III, Lemma~\xref{p3:lem:framechange}; see \S\ref{p5:sec:periodseries}). \emph{Throughout this Part, $Y_0$, its lattice, $K$,
$K(M)$, $\sfG$, the class representatives $h_c$ and the finite points $x_c$ are those of $Y_0^\flat$.} The source level $L_X$ is the same for
$Y_0$ and $Y_0^\flat$ (Part~III, Lemma~\xref{p3:lem:sourcelevel}(b)). Every computation in explicit lattice coordinates
(\S\S\ref{p5:sec:tower}, \ref{p5:sec:unfolding}, \ref{p5:sec:crude}, \ref{p5:sec:mainterm}: the covolume $\nu$, the Bessel-subgroup terms,
frame vectors modulo chosen places, the lattices $L_c$) is made in the basis of $\mathfrak M_0^\flat$.
\end{remark}

\smallskip\noindent\textbf{Forms.} $\lambda=(\lambda_v)_{v\in\Phi}$ the target Harish-Chandra parameter (Part~III's $\varsigma$, Definition~\xref{p3:def:weights}), $\Tds$ the
forms of type $e_\lambda$ and level $K(M)$ on $G$ with the Petersson product (the quotient measure of Part~III, Definition~\xref{p3:def:measures}(c)), $e_0\in Z(\C[\sfG])$
the good idempotent, $V=\rho(e_0)\Tds$, $D=\dim V$. $S_0$ = all source forms (algebraic forms on $U(X_0)$ of the source weight and
level $L_X$; Part~III, Definition~\xref{p3:def:S}, where $L_X$ is written $K_S$), $S\subset S_0$ the ramified forms (Part~III, Definition~\xref{p3:def:S}(d)). $\Cl=\Hb(E^+)\backslash\Hb(\mathbb A_f)/L_X$ with representatives
$h_c$. $d_{\lambda_v}$ the formal degree of the discrete series $\pi_{\lambda_v}$ of $G_1$, $\degB=\prod_vd_{\lambda_v}$.
$\mass_r$ the mass of the genus of the standard hermitian lattice $\mathcal O_E^r$.

\smallskip\noindent\textbf{Bessel data and the Poincaré map.} At each $v$, a Bessel system $(I_v,\tau_v,W_v,W^\flat_v)$
(Definition~\ref{p5:def:besselsystem}); $\Jc=\prod_vI_v$; $W_j(y)=\prod_vW_{v,j_v}(y_v)$. $\Hc=\ell^2(\Cl\times\Jc)$ (standard inner
product), $\DX=|\Cl||\Jc|$. Coordinates $S_0\cong\Hc$ (a linear isomorphism, not an isometry; harmless because only dimensions
of $S$ and $S_0$ enter Theorem~B); we call it $\mathrm{coord}\colon S_0\to\Hc$. $\beta_c$ the class cutoffs, $\nu$ the covolume of $\sfU_c(M)$ in $\sfU_\infty$
(\eqref{p5:eq:nu}), $J\subset G(\mathbb A_f)$ the principal level in local orthonormal bases. $\Pc\colon\Hc\to\Tds$ the Poincaré
series map (\S\ref{p5:sec:unfolding}), $B:=(\vol(J)\nu)^{-1/2}\Pc$.

\smallskip\noindent\textbf{Amplitude sums.} For $c,c'\in\Cl$, $s\in\sfG$ and a set $\mathcal T$ of rational points, $\Amp_{\mathcal T}(c,s,c')
\in\C^{\Jc\times\Jc}$ is the sum over $\gamma\in\mathcal T$ with $h_c^{-1}\gamma h_{c'}\in K$ reducing to $s$ of
$\int\beta_c(y)\beta_{c'}(\gamma^{-1}y)\,W(y)\otimes\overline{W(\gamma^{-1}y)}\,dy$ (with $W^\flat$ for the ``cut'' version).
The \emph{energy} of $(\mathcal T,\Omega)$ is $\sum_{s\in\Omega}\sum_{c,c'}\|\Amp_{\mathcal T}(c,s,c')\|^2_{\mathrm{Frob}}/\nu^2$; for
$\mathcal T$ = all terms it is $\sum_{s\in\Omega}\HS{B^*\rho(s)B}^2$ by unfolding.

\smallskip\noindent\textbf{Named quantities.}
\[
\Dmain=\frac{\DX^2}{\degB\cdot\mass_r},\qquad \Did=|\Rbar|\cdot\DX .
\]
$\Dmain$ is the main term (it is what Siegel's formula predicts); $\Did$ is the energy of the identity coset (the terms in the
Bessel subgroup), and admissibility gives $b^{11kf}\Did\le\Dmain\le(M/b^6)^{kf}\Did$.

\smallskip\noindent\textbf{Conventions.} $\HS{A}^2=\tr A^*A$. ``For $b$ large'' means: under the admissibility inequalities of
Proposition~\ref{p5:prop:admissible}. The formal proof is referred to for comparison only; no step of an argument here rests on it. Symbols $T$ (a set of
translates, as in Theorem~B) and $\Sfin$ (a finite set of places) are kept apart.

\subsection{The statements proved in this Part}\label{p5:ss:statements}
The identifiers B1--B4 are those of \TheDocumentPossessive{} architecture. Each item names the section that proves it.

\begin{enumerate}[label=\textbf{(B\arabic*)},wide,labelindent=0pt]
\item[\textbf{(B0)}] \emph{The Bessel period as a Poincaré series} (\S\ref{p5:sec:periodseries},
Proposition~\ref{p5:prop:periodseries}). There are a point $g_*\in G_\infty$ and a linear form $t_*$ such that
$\Pc_{g_*,t_*}=\Pc\circ\mathrm{coord}$, where $\Pc$ is the Poincaré-series map of (B3a) and $\mathrm{coord}\colon S_0\to\Hc$ the
coordinate isomorphism.
\item[\textbf{(B1a)}] \emph{Few translates} (\S\ref{p5:sec:linear}, Proposition~\ref{p5:prop:fewtranslates}). Let $V',W'$ be
nonzero finite-dimensional, $0<\varepsilon<\frac1{16}$, and $B_s\colon V'\to W'$ ($s\in\Theta$) maps that are
$\frac32\varepsilon$-\emph{spread}: for every subspace $F\subset W'$, with $\alpha=\dim F/\dim W'$, some $s$ has
$\dim B_s^{-1}F\le(\frac{1+\alpha}2+\frac32\varepsilon)\dim V'$. Then there is a finite $t\subset\Theta$ with
$|t|\dim V'\le\frac52(1+\log\frac1{16\varepsilon})\dim W'$ and $\dim\sum_{s\in t}B_s(V')\ge(1-16\varepsilon)\dim W'$.
\item[\textbf{(B1b)}] \emph{Spread from a second moment} (\S\ref{p5:sec:linear}, Theorem~\ref{p5:thm:spread}). Let a finite group
$\sfG$ act unitarily on a finite-dimensional Hilbert space $\mathcal T$, let $p_0$ be the orthogonal projection on a
$\sfG$-stable subspace $\mathcal T_0$, $B\colon\Hc\to\mathcal T$ linear and $\varepsilon\ge0$. If
$\|p_0Bp_U\|_{\mathrm{HS}}^2\ge\dim U-\varepsilon\dim\Hc$ for all $U\subset\Hc$, and
$\dim\mathcal T_0\cdot\sum_{s}\HS{B^*\rho(s)B}^2\le|\sfG|(1+\varepsilon)(\dim\Hc)^2$, then the maps $p_0\rho(s)B\colon\Hc\to
\mathcal T_0$ are $\frac32\varepsilon$-spread. Also: $\HS{A^*A-1}^2\le\varepsilon^2\dim\Hc$ implies the first hypothesis for $A$ with
$\varepsilon$ (Lemma~\ref{p5:lem:nearisom}); a near-isometry composed with a projection that is small in Hilbert--Schmidt norm on
the complement stays a near-isometry (Lemma~\ref{p5:lem:projcomp}); a near-isometry with $\varepsilon<1$ has nonzero range.
\item[\textbf{(B2a)}] \emph{Bessel systems} (\S\ref{p5:sec:bessel}, Definition~\ref{p5:def:besselsystem},
Theorem~\ref{p5:thm:besselexist}). At each $v\in\Phi$ there is a Bessel system of the discrete series $\pi_{\lambda_v}$:
$W_v,W^\flat_v\colon G_1\to\C^{I_v}$ with $W_v(uhy)=\psi_{\sfU}(u)\tau_v(h)W_v(y)$; $W_v$ is a Bessel vector of $\pi_{\lambda_v}$
(reproduced by the type kernel $e_{\lambda_v}=d_{\lambda_v}\overline{c_{\lambda_v}}$: $W_v*e_{\lambda_v}=W_v$); $\int_{\sfU\backslash G_1}|W_v|^2=|I_v|$ \emph{exactly}; Schur's bound
$\|\int\varphi(y)W_v(\cdot y)\,dy\|^2\le(|I_v|/d_{\lambda_v})\int|\varphi|^2$ with the \emph{same} $d_{\lambda_v}$, and its
derivative versions; $W^\flat_v$ cut to bounded Bessel length with $\|W^\flat_v-W_v\|^2\le b^{-2r^3f}|I_v|$ (or the bound fixed in
\S\ref{p5:sec:bessel}), an $\sfU$-invariant majorant; $|I_v|\le(k+a_v)^k\le b^{2k}$, hence $|\Jc|((k-1)!)^f\le b^{5kf/4}$ (used for
(F5)).
\item[\textbf{(B2b)}] \emph{Local theorem: the tower estimates} (\S\ref{p5:sec:tower}). An abstract \emph{sieve system}
(Definition~\ref{p5:def:sieve}: forms $J_i(p,q)$, $0\le i\le n$, on pairs of ``heads'', each the integral of the next over a common
entry, with twisted-integral decay, positive semidefinite top form, bounded bottom form) and two theorems producing one:
(i) at each complex place, from the cut Bessel functions, with bottom value $\le(1+b^{-10})/d_{\lambda_v}$
(Theorem~\ref{p5:thm:realband}); (ii) at the level places, with bottom value $\le(1+b^{-6})\,b^{-6k|\Sigma|}$ on the fixer of
frame vectors at a set $\Sigma$ of chosen places above $p_0$ (Theorem~\ref{p5:thm:finitesieve}; this includes the fixed-line gain
$b^{-6k}$ per place). Only the bottom values are sharp; the decay may lose $b^{O(n^9)}$ per place.
\item[\textbf{(B3a)}] \emph{Poincaré series and unfolding} (\S\ref{p5:sec:unfolding}, Proposition~\ref{p5:prop:unfold}). For
$a=(c,i)$ the Poincaré series $\Pc e_a$ converges absolutely, lies in $\Tds$, and
$\langle\rho(s)\Pc e_{a'},\Pc e_a\rangle=\vol(J)\,\Amp(c,s,c')_{i,i'}$. Hence
$\langle\rho(s)Be_{a'},Be_a\rangle=\Amp(c,s,c')_{i,i'}/\nu$, with
\begin{equation}\label{p5:eq:nu}
\nu=\int_{\sfU_\infty}\beta_c(uy)\,du\quad\text{for every }c\text{ and }y\ (\text{the covolume of }\sfU_c(M)\text{ in }\sfU_\infty).
\end{equation}

\item[\textbf{(B3b)}] \emph{Near-isometry and bad types} (\S\ref{p5:sec:unfolding}, Theorems~\ref{p5:thm:J1},~\ref{p5:thm:J2}).
(J1) $\HS{B^*B-1}^2\le b^{-12}\DX$; the Bessel-subgroup terms give exactly the unitary representation $r_\psi$ of $\Rbar$ on
$\Hc$. (J2) $\Re(1-e_{p_i})(1)\le b^{-8}/2$ for the good idempotents above $p_i$; hence $e_0B$ is a near-isometry with
$5b^{-4}$. Inputs: Theorem~\ref{p5:thm:nearbessel} (\S\ref{p5:sec:crude}) and the mass bound Lemma~\ref{p5:lem:massintegral} at the level places (\S\ref{p5:sec:tower}).
\item[\textbf{(B3c)}] \emph{Positive-type reduction} (\S\ref{p5:sec:positive}, Lemma~\ref{p5:lem:charsum},
Theorem~\ref{p5:thm:J3a}). The finite-field lemma: for $\Theta$ of positive type on a finite group acting linearly on
$\mathbb F_q^{\,n'}$, $q\,\Theta\{s:\det(A'^{\mathsf T}\pi(s)A)=0\}\le2\Theta(\text{all})+q^{m'+n'/2}\max_{v\ne0}\Theta(\Fix(Av))$ (exact form
in \S\ref{p5:sec:positive}). Then the induction over maximal families of fixed frame vectors, the scalar cosets, the non-open
elements, and the conclusion (J3a).
\item[\textbf{(B3d)}] \emph{Terms off the Bessel subgroup: square expansion and crude energy} (\S\ref{p5:sec:crude},
Theorems~\ref{p5:thm:sqexp},~\ref{p5:thm:nearbessel},~\ref{p5:thm:meet}). (i) For $\Omega$ avoiding the scalar cosets of
$\Rbar$: if the link energy of the terms with $\Tdisc(\gamma)\ne0$ (cut functions, grouped by link) is $\le C\nu^2$, then the
energy over $\Omega$ of all terms off the Bessel subgroup has square root $\le\sqrt C+b^{-15}\sqrt{\Did}$. (ii) Near the Bessel
subgroup: the energy off $\Rb$ over $\{s:s_i\in(\Rbar)_i\}$ is $\le b^{-12}\Did$. (iii) If every $s\in\Omega$ \emph{meets} the frame at
places of total norm $\ge z$, the link energy is $\le(b^{2f}/z)^k\Dmain\nu^2$.
\item[\textbf{(B3e)}] \emph{Main term} (\S\ref{p5:sec:mainterm}, Theorem~\ref{p5:thm:mainterm}). For every set $\Sigma$ of chosen
places above $p_0$ and nonzero frame vectors $D_w$ ($w\in\Sigma$), the link energy of the terms with $\Tdisc\ne0$ over the open
elements of $\Fix(\Sigma,D)$ is $\le(1+b^{-4})\,b^{-6k|\Sigma|}\,\Dmain\,\nu^2$.
\item[\textbf{(B3f)}] \emph{Constants and admissibility} (\S\ref{p5:sec:mainterm}, Propositions~\ref{p5:prop:massratio},
\ref{p5:prop:admissible}). The mass-ratio estimate, and the standing inequalities (F1)--(F7) below for the data of Part~II,
including the one that carries the constant: $a_*\le(1+b^{-9})\,\Dmain\cdot\degB\cdot c_G^{\,f}\cdot\vol(\Ohat)^{-n}(\nu\Lambda_{\mathrm{fr}}/|\Jc|)^2$.
\item[\textbf{(B3g)}] \emph{Sharp second moment} (J3a) (\S\ref{p5:sec:positive}, Theorem~\ref{p5:thm:J3a}):
$\sum_{s\in\sfG}\HS{B^*\rho(s)B}^2\le(1+9b^{-4})\Dmain$.
\item[\textbf{(B4a)}] \emph{Dimension bound} (J3b) (\S\ref{p5:sec:dimension}, Theorem~\ref{p5:thm:J3b}): $D\le|\sfG|\cdot\degB\cdot
\mass_r$, by the multiplicity transfer to the definite inner form (Part~III, Corollary~\xref{p3:cor:transferdim}), freeness of the level and Harish-Chandra's
formal degree = Weyl dimension.
\item[\textbf{(B4b)}] \emph{Ramified columns} (\S\ref{p5:sec:dimension}, Lemma~\ref{p5:lem:ramified}):
$\dim S_0-\dim S\le\frac f{N-1}\dim S_0$.
\item[\textbf{(B4c)}] \emph{Assembly} (\S\ref{p5:sec:dimension}, \S\ref{p5:ss:assembly}): Theorem~B, including $D\ge1$.
\end{enumerate}

\subsection{Concordance with the second expository paper}\label{p5:ss:concordance}
This Part re-cuts Theorem~B along its mathematics. The steps of the second expository paper (\S6.3 there) correspond as follows.

\medskip
\noindent\begin{tabular}{@{}p{0.24\linewidth}p{0.34\linewidth}p{0.36\linewidth}@{}}
\toprule
expository paper & content & this Part\\\midrule
--- & $\Pc_{g,t}$ = Poincaré series at the chosen $(g,t)$ & (B0), \S\ref{p5:sec:periodseries}\\
linear algebra & spread, greedy choice & (B1a), (B1b), \S\ref{p5:sec:linear}\\
near-isometry (H1) & (J1), (J2) & (B3b), \S\ref{p5:sec:unfolding}\\
second moment (H2); $D$ against the mass & (J3a), (J3b) & (B2a), (B2b), (B3a), (B3c)--(B3g), (B4a)\\
assembly & Theorem~B & (B4b), (B4c), \S\ref{p5:sec:dimension}\\
--- & multiplicity transfer $Y_0\leftrightarrow W_m$ & Part~III, Corollary~\xref{p3:cor:transferdim}; used in (B4a)\\
--- & large discrete-series period; steep parameters & Part~III, Corollary~\xref{p3:cor:periodB}, Lemma~\xref{p3:lem:steepexist}; used in (B2a)\\
\bottomrule
\end{tabular}

\medskip
In this Part, ``B2'' means local harmonic analysis and ``B3'' the global second moment.

\subsection{Standing inequalities (admissibility for this Part)}\label{p5:ss:admissible}
The analysis uses the data of Part~II only through the following inequalities. They are proved from Part~II's definition in
Proposition~\ref{p5:prop:admissible} (including (F5)). Here $\kappa^{\R}_v=M\,\varpi_v/(2\pi i)$ is the real scale at $v$ (Part~III, Definition~\xref{p3:def:realframe}), $\varpi$ the purely imaginary
generator of the different of Part~III, Definition~\xref{p3:def:bessel}(c).
\begin{enumerate}[label=(F\arabic*),wide]
\item (sizes) $10^8\le\varrho$ (needed in the decay engine of \S\ref{p5:sec:tower}); $n\,[E:\Q]\le2^{2\varrho}$; $2^{-\varrho}\le b^{-6}$; $n^7\le k$; $1000(2\varrho+2)^9\le k$; $k\le f$.
\item (the scale $b$) $(200\,f\,k\,\mathrm{rd}_E)^{1000}\le b$; $b\ge1000$.
\item (levels) $b^{10}\le p_i\le b^{11}$; $5\le N\le b^{60n}$; moreover $N-1\ge b^{9}$ and $f\le b$ (from Part~II,
\xref{lem:data-basic}: $\log N\ge\log N_-\ge m\log b$ by (L3) and item (d), $m\ge5\log b$ by item (f); $f\le q_1\le x^{12}\le b$ by
item (g)); these two are used only in the assembly (\S\ref{p5:ss:assembly}).
\item (real scales) $|\varpi|_v\le b$ and $1\le|\kappa^{\R}_v|\le b^{23}$ for all $v$.
\item (moments) $b^{11kf}\Did\le\Dmain\le(M/b^6)^{kf}\Did$.
\item (coordinates and level) $|\Jc|\le b^{2kf}$; $[\mathrm{std.\ level}:K\cap U(X_0)]\ge(N^k/b)^f$; $L_X$ is the preimage of $K(M)$ (Part~III, Lemma~\xref{p3:lem:sourcelevel}(b));
reduction $K\to\sfG$ is onto.
\item (\textbf{the constant}) $a_*\le(1+b^{-9})\,\Dmain\cdot\degB\cdot c_G^{\,f}\,\vol(\Ohat)^{-n}\,(\nu\Lambda_{\mathrm{fr}}/|\Jc|)^2$, where
$a_*=|\Rbar|\cdot M^{f\varrho(2k+2\varrho+1)}\cdot|\Cl|\cdot c_S$, $c_S$ is the Siegel constant and $c_G$ the open-cell constant
(both defined in \S\ref{p5:sec:mainterm}), and $\Lambda_{\mathrm{fr}}$ the product of the frame scales.
\end{enumerate}
This list is abridged: the complete list, with the additions (F1$'$)--(F3$'$), (F8) (mass budget), (F9) (the bad-type inequalities (BT) of \S\ref{p5:sec:unfolding}) and the inequalities required by \S\ref{p5:sec:bessel}, is stated and proved in Proposition~\ref{p5:prop:admissible}. The list follows the hypotheses of the second-moment theorem in the readable edition of the formal proof; (F7) is the only one in which a constant must
be sharp.

\subsection{The constant-one normalisation table}\label{p5:ss:ledger}
The leading constant of (J3a) must be $1+O(b^{-4})$ and must match (J3b) exactly. The following normalisations decide it. Each
section that proves one of them states the normalisation explicitly. An item that could not be checked is an unresolved item.

\medskip
\noindent\begin{tabular}{@{}p{0.03\linewidth}p{0.52\linewidth}p{0.13\linewidth}p{0.25\linewidth}@{}}
\toprule
\# & identity or estimate & precision & where proved\\\midrule
$\mathfrak L$1 & $\int_{\sfU\backslash G_1}|W_v|^2=|I_v|$ (Haar measures on $G_1$, on $\sfU(\C\text{-part})$ and on $U(k)$ fixed in \S\ref{p5:sec:bessel}) & exact & \S\ref{p5:sec:bessel}\\
$\mathfrak L$2 & $\nu=\int_{\sfU_\infty}\beta_c(uy)\,du$ for every class $c$; the Bessel-subgroup terms give exactly $r_\psi(s)$ & exact & \S\ref{p5:sec:unfolding}\\
$\mathfrak L$3 & the $d_{\lambda_v}$ of Schur's bound = Harish-Chandra's formal degree for the Haar measure of $\mathfrak L$1 = Weyl dimension of the compact-form representation used in (J3b) & exact; the same $\degB$ in (J3a) and (J3b) & \S\ref{p5:sec:bessel} (Prop.~\ref{p5:B2a:prop:HC}), used in \S\ref{p5:sec:dimension}\\
$\mathfrak L$4 & bottom values of the sieve systems: $(1+b^{-10})/d_{\lambda_v}$ (complex places), $(1+b^{-6})b^{-6k|\Sigma|}$ (level places) & $1+b^{-6}$ & \S\ref{p5:sec:tower}\\
$\mathfrak L$5 & one-sided Siegel formula at $\Sfin$: class sum $\le(1+b^{-6})\,a_*\cdot(\text{quadric integral})$; zero frequency of each one-sided Poisson summation & $1+b^{-6}$ & \S\ref{p5:sec:mainterm}\\
$\mathfrak L$6 & (F7): the mass ratio and the local frame masses & $1+b^{-9}$ & \S\ref{p5:sec:mainterm}\\
$\mathfrak L$7 & the quotient measure on $G(E^+)\backslash G(\mathbb A)$, $\vol(J)$, and the Haar measure at the level places & exact & \S\ref{p5:sec:unfolding}, \S\ref{p5:sec:mainterm}\\
$\mathfrak L$8 & $D\le|\sfG|\degB\mass_r$ with constant exactly $1$ (freeness of the level; class sum = mass) & exact & \S\ref{p5:sec:dimension}\\
$\mathfrak L$9 & the final product of losses $(1+b^{-6})^{a}(1+b^{-9})(1+b^{-10})^{f\cdot\ldots}\cdots\le1+b^{-4}$, then $1+9b^{-4}$ & arithmetic & \S\ref{p5:sec:mainterm}, \S\ref{p5:sec:positive}\\
\bottomrule
\end{tabular}

\begin{remark}[status of the normalisation table items]\label{p5:rem:ledgerstatus}
Each item is closed in this Part or in Part~III, given the cited items listed below. The base item listed below is proved in this Part: the base item (MV) of Lemma~\ref{p5:gf:oc-mv} in the proof of
Proposition~\ref{p5:B3d:prop:opencell} is proved in this Part. No open box of Part~III lies on this Part's path; what it inherits from Part~III are cited items, listed below. Theorem~B rests on no marked citation, neither for a proof not written out in the source nor for an unwritten import (Arthur's Theorem~6.4 of
``Intertwining operators and residues~II'' for $M=G$ is no longer cited: its proof is written out in Part~III, \xref{p3:gf:arthur}). In the proof of the decay engine,
Theorem~\ref{p5:B2b:thm:engine}, the steps (Q) in the proof of Lemma~\ref{p5:gf:V9:Q:flat}(c) and (T) after
Lemma~\ref{p5:gf:V9:PS:datum} are proved by Lemma~\ref{p5:B2b:lem:GL} (Gelfand--Leray measures) and Lemma~\ref{p5:B2b:lem:thetatop} (the top-floor measure at $\Sfin$). Inherited from Part~III
are the cited items behind Lemma~\xref{p3:lem:pseudo} on the transfer route, with the citations that Part~III marks unverified on that route
(\xref{p3:subsec:transferstatus}): none
(Part~III prints no mark); Hecht--Schmid's Blattner formula and Knapp--Vogan's Thm.~10.2, behind the invariant of Part~III through which (PC) is proved
at the parameters used (\xref{p3:gf:in2}; no classification of unitary representations is used), are proved in their sources; the expansion in basic representations of Step~1 of that lemma (Part~III) rests on Knapp 1986, Knapp--Zuckerman and Langlands' Lemma~3.12, proved there; Flensted-Jensen's formula \cite[Prop.~7.4, p.~295; Thm.~7.10, p.~300]{FlenstedJensen1980}, behind the base item (FJ2) of
Lemma~\xref{p3:gf:fj} and Proposition~\xref{p3:prop:dsanalytic}(a),(d) (proved in Part~III from it), and his identification of his class $\omega_\lambda$ with
the class with Harish-Chandra's parameter \cite[p.~299, (7.12)]{FlenstedJensen1980} (read in Part~III as the class of \xref{p3:gf:dsparam:ident}, Remark~\xref{p3:gf:dsparam:dict}(4)); in addition,
Part~III's Proposition~\xref{p3:prop:typeiscusp} (Wallach's theorem from the opened source through \xref{p3:gf:wallach:main}; the boundedness, rapid decrease
and finite dimension of forms of type $e_\lambda$, proved in Part~III without Siegel sets, \xref{p3:gf:siegel:decay}, \xref{p3:gf:siegel:fin},
through Part~III's cusp estimate \xref{p6:gf:cusp}) is used both on the transfer route
and directly, for the finite dimensionality of $\Tds$ (\S\ref{p5:B0:ss:objects}); and the infinitesimal
character $\chi_\lambda$ in Proposition~\xref{p3:prop:dsfacts}(a), derived in Part~III (\xref{p3:gf:dsparam:facts}) from Atiyah--Schmid's character formula,
whose proof imports Harish-Chandra's theory of invariant eigendistributions, used through the Casimir step of
Lemma~\xref{p3:gf:stepbound} (Lemma~\ref{p5:B2a:lem:clambda}(d),(e)); see \S\ref{p5:ss:citations}. The passage from $SU(p,q)$ to $U(p,q)$ in
Proposition~\xref{p3:prop:dsfacts}(a), behind the realisation \eqref{p5:B2a:eq:realisation}, Proposition~\ref{p5:B2a:prop:HC}, property (K)
of Proposition~\ref{p5:B2a:prop:schur} and Lemma~\ref{p5:B2a:lem:clambda}(e), is proved in Part~III, Lemma~\xref{p3:gf:sutou}, from the items
(B1)--(B4) for $SU(p,q)$ listed there, proved in Part~III (\xref{p3:gf:dsparam:facts}) from Atiyah--Schmid's Theorems~(8.1), (8.5) and items proved in Knapp's book. Property (K) in Proposition~\ref{p5:B2a:prop:schur} is proved there. This Part uses Part~III's \xref{p3:gf:theta0}, \xref{p3:gf:decay},
\xref{p3:gf:near1}, \xref{p3:gf:stepbound} with \xref{p3:gf:rem:stepV}, Lemmas~\xref{p3:lem:psiUconductor} and~\xref{p3:lem:cayley},
Proposition~\xref{p3:prop:dsanalytic} and the base items (FJ1), (FJ2) of \xref{p3:gf:fj}; all of them are proved in Part~III.
The status of the normalisation table items:
\begin{itemize}
\item[$\mathfrak L$1] closed; the identity itself is a normalisation of the constant $c$ in
\S\ref{p5:sec:bessel}, and the existence of a nonzero $W_x$ rests on Part~III's base item (FJ2), proved there.
\item[$\mathfrak L$2] closed.
\item[$\mathfrak L$3] closed.
\item[$\mathfrak L$4] closed.
\item[$\mathfrak L$5] closed (it uses (E0) and (E4) of the decay engine, in the proofs of
Proposition~\ref{p5:B2b:prop:topfinite} and Lemma~\ref{p5:B3b:lem:charmass}).
\item[$\mathfrak L$6] closed (the identification of $c_G$ with the constant of the open-cell bound is (MV), Lemma~\ref{p5:gf:oc-mv}, proved in this Part).
\item[$\mathfrak L$7] closed.
\item[$\mathfrak L$8] closed (through Part~III, Corollary~\xref{p3:cor:transferdim}, with the cited items of the transfer route, none of them marked unverified on the route taken, \S\ref{p5:ss:citations}).
\item[$\mathfrak L$9] closed (arithmetic), given the inputs above.
\end{itemize}
The items sensitive to the exact constant are Part~III's Lemma~\xref{p3:lem:cayley} (proved there; $\mathfrak L$3, hence also
$\mathfrak L$1 and $\mathfrak L$8 through $d_\lambda$), Proposition~\ref{p5:B2b:prop:Cmeasure}(c) (proved there with equality
$\lambda_*=1$; $\mathfrak L$4) and the items of Theorem~\ref{p5:thm:mainterm} ($\mathfrak L$5).
\end{remark}

\begin{remark}[why the constant must be one]\label{p5:rem:necessity}
In (B1b) the spread error is $\frac32\varepsilon$ where $1+\varepsilon$ bounds the product of (J3a) and (J3b) relative to the
Welch bound. A constant $C>1$ in its place gives spread error $\approx(C-1)/2$, and the span guaranteed by (B1a) is then only
$(1-O(C-1))D$. The example of a $\sfG$-stable subspace of dimension $D/C$ containing all translates shows this is optimal for the
abstract argument. Theorem~C needs the share $4/b^2$. So the sharpness is forced by the interface with Theorem~C, not by this Part.
\end{remark}

\subsection{Dependency diagram}\label{p5:ss:diagram}
\begin{center}\small
\begin{tabular}{@{}l@{}}
Part III objects; HC formal degree; Siegel's formula; trace comparison (Part III transfer)\\
\quad$\downarrow$\\
B2a Bessel systems (\S\ref{p5:sec:bessel}) $\longrightarrow$ B2b sieve systems (\S\ref{p5:sec:tower}) $\longrightarrow$ B3e main term (\S\ref{p5:sec:mainterm}) $\leftarrow$ B3f constants\\
B2a $\longrightarrow$ B3a unfolding (\S\ref{p5:sec:unfolding}) $\longrightarrow$ B3d square expansion, crude energy (\S\ref{p5:sec:crude})\\
B3a, B3d $\longrightarrow$ B3b (J1), (J2) (\S\ref{p5:sec:unfolding})\\
B3a, B3d, B3e $\longrightarrow$ B3c positive-type reduction $\longrightarrow$ B3g (J3a) (\S\ref{p5:sec:positive})\\
B0 $\longrightarrow$ B4c; B2a, Part III transfer $\longrightarrow$ B4a (J3b) (\S\ref{p5:sec:dimension})\\
B1b $+$ (J2) $+$ (J3a)$\times$(J3b) $\longrightarrow$ spread; $+$ B4b $+$ B1a $\longrightarrow$ Theorem B (\S\ref{p5:ss:assembly})
\end{tabular}
\end{center}
There is no cycle. Section order follows the diagram except that \S\ref{p5:sec:linear} (pure linear algebra) comes first.
Outward edges: Theorem~B (including $D\ge1$) is used only in Part~II. Part~IV proves Theorem~A for every pair $(g,t)$ and uses
nothing from this Part; Part~VI uses nothing from this Part (its large-period input is Part~III, Corollary~\xref{p3:cor:periodC}).

\subsection{Classical inputs cited in this Part}\label{p5:ss:citations}
Each is cited with its hypotheses checked where it is used; this Part prints no mark.
Harish-Chandra's formal degree \cite[Thm.~16, p.~96]{HarishChandra1966} in the form \cite[Thm.~(8.1), p.~41]{AtiyahSchmid1977}, with the
Haar normalisation of \cite[pp.~12--13, (3.10)--(3.14)]{AtiyahSchmid1977}, applied to $SU(p,q)$ after the reduction from $U(p,q)$ in
Proposition~\ref{p5:B2a:prop:HC}; the lowest-$K$-type integral formula \cite[Prop.~7.4, p.~295; Thm.~7.10, p.~300]{FlenstedJensen1980} (base item (FJ2) of Part~III, Lemma~\xref{p3:gf:fj}, derived there for $U(p,q)$; through
Proposition~\xref{p3:prop:dsanalytic}(a),(d)); the Peter--Weyl theorem for $K$ \cite[Thm.~1.12(e), p.~17]{Knapp1986}, through Part~III, Lemma~\xref{p3:gf:kfin} (property (K) of Proposition~\ref{p5:B2a:prop:schur}, proved there from the formula above); the integrability in Part~III's Proposition~\xref{p3:prop:dsfacts}(d), proved there from the same formula; Siegel's formula in the convergent range \cite[Thm.~5, pp.~76--77]{Weil1965}; class sum $=$ mass
\cite[Cor.~5.8]{Shimura2008}; Minkowski's second theorem over the ad\`eles \cite[Theorem~3, p.~18]{BombieriVaaler1983} (proved in Part~III, Lemma~\xref{p5:gf:CK:minkowski}; the hermitian Siegel's lemma used here, Lemma~\ref{p5:gf:CK:siegel}, is derived from it in place of their Theorem~9); Green's degree formula
(\cite[Lemma~2.7, p.~413; p.~437]{Green1955}, through Part~III, Proposition~\xref{p3:gf:green:main}(b)); counts of polynomials over finite fields (elementary, written out in \S\ref{p5:sec:unfolding}); strong
approximation for unipotent groups (elementary); the multiplicity transfer of Part~III (Theorem~\xref{p3:thm:transfer},
Corollary~\xref{p3:cor:transferdim}), which rests on Harris--Labesse's simple trace formula \cite[Lemma~1.10.1]{HarrisLabesse2004} and Labesse's stabilisation \cite[Prop.~4.3.3]{Labesse1999}, through the chain written out there; it rests on no citation that Part~III marks unverified (the list
at the end of its section on the transfer, \xref{p3:subsec:transferstatus}, marks none) and, through Part~III's \xref{p3:prop:typeiscusp} (used on the transfer route, in \xref{p3:lem:espec}, and directly for the
finite dimensionality of $\Tds$ in \S\ref{p5:B0:ss:objects}), on Wallach's cuspidality theorem (source opened, \xref{p3:gf:wallach:main}) and the rapid decay of cusp forms (proved in Part~III without Siegel sets, \xref{p3:gf:siegel:decay}, through Part~III's cusp estimate \xref{p6:gf:cusp}); and the infinitesimal
character $\chi_\lambda$ in Proposition~\xref{p3:prop:dsfacts}(a), derived in Part~III (\xref{p3:gf:dsparam:facts}) from Atiyah--Schmid's character formula,
used through the Casimir step of Lemma~\xref{p3:gf:stepbound} (Lemma~\ref{p5:B2a:lem:clambda}(d),(e)).
\section{The Bessel period as a Poincaré series}\label{p5:sec:periodseries}

\emph{What is proved.} The map $\Pc_{g,t}\colon S_0\to A_\varsigma(Y_0)=\Tds$ of Part~III (Definition~\xref{p3:def:P}) is defined abstractly, as the adjoint of
the Bessel period $B_{g,t}$. We choose a point $g_*\in G_\infty$ and a linear form $t_*$ (Definition~\ref{p5:B0:def:point}) and
prove that $\Pc_{g_*,t_*}=\Pc\circ\mathrm{coord}$, where $\Pc\colon\Hc\to\Tds$ is the Poincaré-series map of \S\ref{p5:sec:unfolding} and
$\mathrm{coord}\colon S_0\to\Hc$ the coordinate isomorphism (Proposition~\ref{p5:prop:periodseries}).
\emph{Why it is needed.} Theorem~A (Part~IV) is a statement about $\Pc_{g,t}$, obtained from the seesaw; everything in this Part is a
statement about the Poincaré series $\Pc$, obtained from unfolding. The identity makes the two one map, so that the maps
$e_0\,s\,\Pc_{g_*,t_*}$ of Theorem~B are the maps $e_0\rho(s)\Pc\,\mathrm{coord}$ studied below (Part~II's normalised maps $P_s$ differ
from them by the nonzero scalar $c_Bc_{ss}^{-1}\#\sfG$, Remark~\ref{p5:rem:Psscalar}).
\emph{What it depends on.} The Bessel-average formula for the local Bessel functions (property (BA) of a Bessel system, recalled
below from \S\ref{p5:sec:bessel}); the folding formula of \S\ref{p5:sec:unfolding} (Lemma~\ref{p5:B3a:lem:fold}); the
decomposition of the Bessel quotient $[\Rb]$ into the classes $c\in\Cl$, proved here.
\emph{Main idea.} Pair both sides with a form $y$. On the Poincaré side, unfold; insert the integral formula of the Bessel function
(an integral over $\Rb(E^+_\infty)$); move the quotient by $\sfU_c(M)$ from $G_\infty$ to $\Rb(E^+_\infty)$; the type kernel reproduces
$y$. On the period side, cut $[\Rb]$ into the same classes. Both sides are multiples of one sum over classes, and the ratio is put
into $t_*$. Nothing in this section is quantitative.
\emph{Relation to the literature.} Global Bessel periods on unitary groups (integrals over $H'(k')\backslash H'(\mathbb A')$, $H'$ a
Bessel subgroup, against a character of its unipotent radical) are defined in \cite[\S4.1, Def.~4.2, p.~30]{Liu2014}, following
Gan--Gross--Prasad \cite{GGP2012}; the period $\Pc_{g_*,t_*}$ used here is of this type, with the automorphic form on the
smaller unitary group replaced by the vector-valued algebraic form $\varphi$ on the definite group $\Hb$, paired through the linear
form $t$. Its identity with a Poincaré series is proved here
(Proposition~\ref{p5:prop:periodseries}) and is not taken from these sources.
\emph{Where it is used.} In the statement of Theorem~B (\S\ref{p5:ss:what}) and in the assembly (\S\ref{p5:sec:dimension}).

\subsection{The objects}\label{p5:B0:ss:objects}
We recall Part~III's objects (Definitions~\xref{p3:def:bessel}, \xref{p3:def:besselperiod}, \xref{p3:def:P}) in the form used here. $\Rb=\Hb\ltimes\sfU\subset G$, with $\Hb=U(X_0)$ anisotropic and $\sfU$
unipotent, so $[\Rb]:=\Rb(E^+)\backslash\Rb(\mathbb A)$ is compact. The generic character $\psi_\sfU$ of $\sfU(\mathbb A)$ is
trivial on $\sfU(E^+)$; extended by $1$ on $\Hb(\mathbb A)$ it is a character $\psi_\Rb$ of $\Rb(\mathbb A)$, trivial on
$\Rb(E^+)$. For $\varphi\in S_0$ (with values in the Weyl module $W_{\lambda_S}$) and a linear form $t$ on $W_{\lambda_S}$,
\[
\mathcal W_{\varphi,t}(u h):=\psi_\sfU(u)\,t\bigl(\rho_{\lambda_S}(h_\infty)^{-1}\varphi(h_f)\bigr)\qquad(u\in\sfU(\mathbb A),\ h\in\Hb(\mathbb A)),
\]
a continuous function on $\Rb(\mathbb A)$, left $\Rb(E^+)$-invariant. Fix a Haar measure $dr$ on $\Rb(\mathbb A)$, the product of a
Haar measure $ds$ on $\Rb_\infty:=\Rb(E^+_\infty)$ and a Haar measure $dr_f$ on $\Rb(\mathbb A_f)$, and its quotient on $[\Rb]$
(counting measure on $\Rb(E^+)$). The Bessel period and the map of Part~III are
\[
B_{g,t}(\varphi,y)=\int_{[\Rb]}\mathcal W_{\varphi,t}(r)\,\overline{y(rg)}\,dr,\qquad
\langle y,\Pc_{g,t}\varphi\rangle=B_{g,t}(\varphi,y)\quad\text{for all }y\in\Tds ,
\]
for $g\in G_\infty$; $\Pc_{g,t}\varphi$ exists and is unique because $\Tds$ is finite dimensional (Part~III, Proposition~\xref{p3:prop:typeiscusp}; Riesz). The inner product is the
Petersson product (conjugate-linear in the first variable). The normalisations of $dr$ do not matter below: they are absorbed in
$t_*$.

\emph{The local input.} We use one property of the Bessel systems of \S\ref{p5:sec:bessel}: item
\ref{p5:def:besselsystem:type}(d) of Definition~\ref{p5:def:besselsystem} (the Bessel function is a Bessel average), for the
systems of discrete-series type at $\lambda_v$ given by Theorem~\ref{p5:thm:besselexist}. In the present notation it reads:

\smallskip
\noindent\textbf{(BA)} \emph{For each $v\in\Phi$ there are $c_v\in\R$, $x_v\in G_1$ and $u_v\in\C^{I_v}$ such that for all $y\in G_1$ the
integrand below is absolutely integrable and}
\[
W_v(y)=c_v\int_{\Rb_v}c_{\lambda_v}\bigl(x_v^{-1}ry\bigr)\,\psi_{\sfU}(u_r)^{-1}\,\tau_v(h_r)^{-1}u_v\,dr\qquad(r=u_rh_r),
\]
\emph{where $\Rb_v=\Hb(\C)\ltimes\sfU(G_1)\subset G_1$ carries the product $du\,dh$ of the Haar measure of $\sfU(G_1)$ fixed in
\S\ref{p5:sec:unfolding} and the probability Haar measure of the compact group $\Hb(\C)=U(k)$, and $c_{\lambda_v}$ is the
lowest-$K$-type coefficient of $\pi_{\lambda_v}$ with $c_{\lambda_v}(1)=1$ (Part~III, Definition~\xref{p3:def:typeform}, Proposition~\xref{p3:prop:dsfacts}(b)).}
\smallskip

\noindent\emph{Two compatibilities.} (i) \emph{The frame.} The type kernel $e_\lambda$ of Part~III lives on
$G(E^+_\infty)=\prod_vU(\mathrm{diag}\,\varepsilon)$; \S\ref{p5:sec:bessel} transports $c_{\lambda_v}$ to $G_1$ through a chosen unitary frame $p$
with $p^*J_1p=\mathrm{diag}(\varepsilon)$, and the identification $G(E^+_\infty)\cong G_\infty$ used for the Poincaré series is that frame
followed by left multiplication by a fixed element (the rescaling of Part~III, Definition~\xref{p3:def:realframe}). Left multiplication
commutes with right convolution, so the type kernel of $\Tds$ and the kernel reproducing $W_v$
(Definition~\ref{p5:def:besselsystem}\ref{p5:def:besselsystem:type}(c)) correspond, because Part~III and \S\ref{p5:sec:bessel} use the same
$p$: Part~III's frame at $v$ is $x_v=D_vp_v$ with $D_v$ the diagonal of the scales and $p_v$ any unitary matrix with
$p_v^*J_1p_v=\mathrm{diag}(\varepsilon)$ (Definition~\xref{p3:def:realframe}), and by Part~III, Lemma~\xref{p3:lem:framechange}, all
statements of Part~III hold for every such choice; we take $p_v=p$, the matrix fixed in (N6) of \S\ref{p5:sec:bessel}. (ii) \emph{The character.} For $u\in\sfU(\mathbb A)$ let $\sigma(u)$ be the
sum of the simple-root entries of $u$ on the frame. Part~III's generic character is $\psi_\sfU(u)=\psi(\frac12\jmath\,\tr(\mathfrak e u))$,
with $\psi=\psi_\Q\circ\tr_{E/\Q}$, $\psi_{\Q,\infty}(x)=e^{-2\pi ix}$, the shift $\mathfrak e$ built from the constant
$c_{\sfU}=-(\jmath M\varpi)^{-1}$ ($=\overline{c_{\sfU}}$; Part~III writes $\delta_E=\varpi$), and $\jmath$ purely imaginary. It satisfies
$\tr(\mathfrak eu)=c_{\sfU}(\sigma(u)-\overline{\sigma(u)})$ (the shift picks the simple-root entries; those below the middle of the frame are
minus the conjugates of those above it, by unitarity). Since $\overline{\jmath c_{\sfU}\sigma}=-\jmath c_{\sfU}\bar\sigma$,
\[
\psi_\sfU(u)=\psi\bigl(\tfrac12(x+\bar x)\bigr)=\psi_\Q\bigl(\tr_{E/\Q}x\bigr),\qquad x=\jmath c_{\sfU}\,\sigma(u)=-\frac{\sigma(u)}{M\varpi}.
\]
\emph{The archimedean component.} At $v\in\Phi$ the two embeddings in the pair $v$ contribute $x_v+\overline{x_v}=2\Re x_v$, so the
component is $\exp(-2\pi i\cdot2\Re x_v)$. The rescaling of Part~III (Definition~\xref{p3:def:realframe}) replaces $e_a$ by $(\kappa^{\R}_v)^{\varrho-a+1}N^{-1/2}e_a$ and $z$ by
$N^{-1/2}z$, so the ratio of the scales of consecutive frame vectors is $(\kappa^{\R}_v)^{-1}$ (also for the last pair $e_\varrho,z$); hence
each simple-root entry in the rescaled basis is $(\kappa^{\R}_v)^{-1}$ times the old one, and $\sigma_v=\kappa^{\R}_v\sigma'_v$ with $\sigma'_v$ the
sum in the rescaled basis. With $\kappa^{\R}_v=M\varpi_v/(2\pi i)$ this gives $x_v=-\kappa^{\R}_v\sigma'_v/(M\varpi_v)=i\sigma'_v/(2\pi)$,
$2\Re x_v=-\Im\sigma'_v/\pi$, and the component is $\exp(2i\Im\sigma'_v)=\exp(\sigma'_v-\overline{\sigma'_v})$: exactly the character $\psi$ of
\S\ref{p5:sec:bessel}, with no factor $2\pi$, sign or scale. Its finite part is $u\mapsto\psi_f(-\sigma(u)/(M\varpi))$; it is trivial on
$\sfU(\mathbb A_f)\cap x_cJx_c^{-1}$ by Part~III, Lemma~\xref{p3:lem:psiUconductor} (applied with $h=h_c$; proved there, including the case $h=1$). That lemma is stated in rational coordinates, for $\sfU(\mathbb A_f)\cap h_cK^\flat(\pi_M)h_c^{-1}$,
while $\sfU(\mathbb A_f)\cap x_cJx_c^{-1}$ (and $\sfU(\mathbb A_f)\cap h_cK(M)h_c^{-1}$ in \S\S\ref{p5:sec:unfolding} and~\ref{p5:sec:crude}) is written in
the lattice coordinates of $\mathfrak M_0^\flat$; the two agree, because conjugation by the finite basis matrix $x^\flat_f$ of $\mathfrak M_0^\flat$
carries $J$ to $K^\flat(\pi_M)$, $x_c$ to $h_c$ and $\sfU(\mathbb A_f)$ to itself, so that
$x^\flat_f\,x_cJx_c^{-1}\,(x^\flat_f)^{-1}=h_cK^\flat(\pi_M)h_c^{-1}$.

\noindent The type kernel of Part~III (Definition~\xref{p3:def:typeform}) is $e_\lambda(z)=\prod_v d_{\lambda_v}\overline{c_{\lambda_v}(z_v)}$, and $y\in\Tds$ satisfies
$\int_{G_\infty}e_\lambda(z)\,y(gz)\,dz=y(g)$. The values of algebraic forms and the values of the Bessel function are identified by
a fixed linear isomorphism $\theta_0\colon W_{\lambda_S}\to\C^{\Jc}$ that intertwines $\rho_{\lambda_S}$ with $\bigotimes_v\tau_v$
in the dual sense (it is not unitary; its existence is Part~III's Lemma~\xref{p3:gf:theta0}, see the end of this section). The coordinates of $\varphi\in S_0$ are
$\mathrm{coord}(\varphi)_{(c,i)}:=\theta_0\bigl(\varphi(h_c)\bigr)_i$, where $h_c\in\Hb(\mathbb A_f)$ is the representative of $c$ (on $Y_0^\flat$, Remark~\ref{p5:rem:flat}; for $Y_0$ itself the
coordinates are those of $R(\eta)\varphi$, by Part~III, Lemma~\xref{p3:lem:Y0flat}(c)); $x_c\in G(\mathbb A_f)$ denotes
its image, the finite point of the class $c$ used in \S\ref{p5:sec:unfolding}. With $\langle\cdot,\cdot\rangle$ the bilinear pairing
$\C^{\Jc}\times\C^{\Jc}\to\C$, $\theta_0$ is chosen so that $\theta_0(\rho_{\lambda_S}(h)^{-1}\zeta)\cdot\tau(h)^{-1}w=\theta_0(\zeta)\cdot w$;
equivalently (put $\zeta=\rho_{\lambda_S}(h)\zeta'$) $\theta_0(\zeta')\cdot\tau(h)^{-1}w=\theta_0(\rho_{\lambda_S}(h)\zeta')\cdot w$.

\begin{definition}[the chosen point and linear form]\label{p5:B0:def:point}
Let $c_v,x_v,u_v$ be as in (BA). Put $g_*:=(x_v)_{v\in\Phi}\in G_\infty$ and $u_*:=\bigotimes_vu_v\in\C^{\Jc}$. Let $c_\Rb>0$ be the
ratio of Haar measures on $\Rb_\infty=\prod_v\Rb_v$: $\prod_v(du\,dh)_v=c_\Rb\,ds$. Let $J':=\Rb(\mathbb A_f)\cap J$ and
$\vol(J')$ its volume for $dr_f$. Define
\[
t_*(\zeta):=\frac{\vol(J)}{\vol(J')}\cdot\frac{c_\Rb\prod_vc_v}{\prod_vd_{\lambda_v}}\cdot\bigl(\theta_0(\zeta)\cdot u_*\bigr)
\qquad(\zeta\in W_{\lambda_S}).
\]
\end{definition}

\subsection{Two lemmas}

\begin{lemma}[\AnalysisTag{ANA}\enspace the Bessel function as one integral]\label{p5:B0:lem:onefold}
For $\zeta\in W_{\lambda_S}$ and $x\in G_\infty$,
\[
\theta_0(\zeta)\cdot W(x)=\frac{\vol(J')}{\vol(J)}\int_{\Rb_\infty}\overline{e_\lambda\bigl(g_*^{-1}s^{-1}x\bigr)}\;
\psi_{\Rb}(s)\,t_*\bigl(\rho_{\lambda_S}(h_s)^{-1}\zeta\bigr)\,ds\qquad(s=u_sh_s),
\]
the integral being absolutely convergent.
\end{lemma}
\begin{proof}
Take the tensor product over $v$ of (BA). The integrand is a product of absolutely integrable functions on the factors $\Rb_v$, so
Fubini applies and, with $x=(x'_v)$,
\[
W(x)=c_\Rb\prod_vc_v\int_{\Rb_\infty}\prod_vc_{\lambda_v}(x_v^{-1}s_vx'_v)\,\psi_\Rb(s)^{-1}\,\tau(h_s)^{-1}u_*\,ds ,
\]
where $\psi_\Rb(s)=\psi_\sfU(u_s)$ and $\tau=\bigotimes_v\tau_v$. Pair with $\theta_0(\zeta)$ and use the intertwining property in the form
$\theta_0(\zeta)\cdot\tau(h)^{-1}u_*=\theta_0(\rho_{\lambda_S}(h)\zeta)\cdot u_*$; replace $\prod_vc_{\lambda_v}(x_v^{-1}s_vx'_v)$ by
$\overline{e_\lambda(g_*^{-1}sx)}/\prod_vd_{\lambda_v}$ ($d_{\lambda_v}$ is real); and write $\theta_0(\xi)\cdot u_*=\frac{\vol(J')}{\vol(J)}\,
\frac{\prod_vd_{\lambda_v}}{c_\Rb\prod_vc_v}\,t_*(\xi)$ (Definition~\ref{p5:B0:def:point}). This gives
\[
\theta_0(\zeta)\cdot W(x)=\frac{\vol(J')}{\vol(J)}\int_{\Rb_\infty}\overline{e_\lambda(g_*^{-1}sx)}\;\psi_\Rb(s)^{-1}\,
t_*\bigl(\rho_{\lambda_S}(h_s)\zeta\bigr)\,ds .
\]
Finally substitute $s\mapsto s^{-1}$ ($\Rb_\infty$ is unimodular, being a semidirect product of a compact and a unipotent group): since
$\psi_\Rb$ is a character, $\psi_\Rb(s^{-1})^{-1}=\psi_\Rb(s)$, and since $s^{-1}=h_s^{-1}u_s^{-1}=(h_s^{-1}u_s^{-1}h_s)h_s^{-1}$ with
$h_s^{-1}u_s^{-1}h_s\in\sfU$, $h_{s^{-1}}=h_s^{-1}$. This is the formula of the lemma.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace the Bessel quotient by classes]\label{p5:B0:lem:classes}
Let $F$ be a measurable function on $\Rb(\mathbb A)$, left $\Rb(E^+)$-invariant, right $J'$-invariant and integrable over $[\Rb]$. Then
$s\mapsto\beta_c(s)F(s,x_c)$ is integrable on $\Rb_\infty$ for every $c$, and
\[
\int_{[\Rb]}F(r)\,dr=\vol(J')\sum_{c\in\Cl}\int_{\Rb_\infty}\beta_c(s)\,F(s,x_c)\,ds .
\]
\end{lemma}
\begin{proof}
\emph{Representatives.} Every $r\in\Rb(\mathbb A)$ can be written $r=\delta\,(s,x_ck)$ with $\delta\in\Rb(E^+)$, $c\in\Cl$, $s\in\Rb_\infty$,
$k\in J'$. Indeed, write $r_f=u_fh_f$; by definition of $\Cl$, $h_f=\eta h_c l$ with $\eta\in\Hb(E^+)$, $l\in L_X$, and
$L_X=\Hb(\mathbb A_f)\cap J$ in the coordinates of $Y_0$ (standing hypothesis (F6): $L_X$ is the preimage of $K(M)$). Then
$\eta^{-1}u_f\eta\in\sfU(\mathbb A_f)$, and by strong approximation for the unipotent group $\sfU$ (it is built from vector groups by
successive central extensions, and $E^+$ is dense in $\mathbb A_f$; this is all we use) $\sfU(\mathbb A_f)=\sfU(E^+)\cdot\bigl(\sfU(\mathbb A_f)\cap x_cJx_c^{-1}\bigr)$.
\emph{Uniqueness.} If $\delta(s,x_ck)=\delta'(s',x_{c'}k')$ then $c=c'$ (project to $\Hb$ and use the definition of $\Cl$), and
$\gamma:=\delta'^{-1}\delta\in\Rb(E^+)\cap x_cJ'x_c^{-1}$. Its $\Hb$-component lies in $\Hb(E^+)\cap h_cL_Xh_c^{-1}$, which is
trivial because the level $L_X$ is free (Part~III, Lemma~\xref{p3:lem:neatlevel}). So $\gamma\in\sfU(E^+)\cap x_cJx_c^{-1}=\sfU_c(M)$ and $s'=\gamma s$.
\emph{Integration.} By the two steps, the function $r\mapsto\sum_c\beta_c(s)\one_{x_cJ'}(r_f)$, for $r=(s,r_f)$, is a cutoff for the left
action of $\Rb(E^+)$ on $\Rb(\mathbb A)$: its translates by $\Rb(E^+)$ sum to $1$, because $\sum_{u\in\sfU_c(M)}\beta_c(us)=1$
(Lemma~\ref{p5:B3a:lem:cutoff}). Integrating $F$ against it gives the formula ($F(s,x_ck)=F(s,x_c)$ for $k\in J'$). Integrability
of each term follows from that of $F$ over $[\Rb]$ by the same computation with $|F|$.
\end{proof}

\subsection{The identification}

\begin{proposition}[\AnalysisTag{ANA}\enspace the Bessel period as a Poincaré series]\label{p5:prop:periodseries}
With $(g_*,t_*)$ as in Definition~\ref{p5:B0:def:point}, $\Pc_{g_*,t_*}=\Pc\circ\mathrm{coord}$ on $S_0$.
\end{proposition}
\begin{proof}
Fix $\varphi\in S_0$ and $y\in\Tds$; we show $\langle y,\Pc\,\mathrm{coord}\,\varphi\rangle=B_{g_*,t_*}(\varphi,y)$. Write $\mathcal W:=\mathcal W_{\varphi,t_*}$.

\emph{Step 1 (unfolding).} By the folding formula (Lemma~\ref{p5:B3a:lem:fold}, applied to the bounded, $J$-invariant automorphic
function $\bar y$),
\[
\langle y,\Pc\,\mathrm{coord}\,\varphi\rangle=\vol(J)\sum_{c}\int_{G_\infty}\beta_c(x)\Bigl(\sum_i\mathrm{coord}(\varphi)_{(c,i)}W_i(x)\Bigr)\overline{y(x,x_c)}\,dx .
\]

\emph{Step 2 (the Bessel formula).} $\sum_i\mathrm{coord}(\varphi)_{(c,i)}W_i(x)=\theta_0(\varphi(h_c))\cdot W(x)$. The value of
$\mathcal W$ at the adelic point $(s,x_c)$ ($s=u_sh_s\in\Rb_\infty$, finite component the image of $h_c$) is, by the definition of
$\mathcal W_{\varphi,t_*}$ (the finite component of the unipotent part is $1$), $\mathcal W(s,x_c)=\psi_\Rb(s)\,t_*(\rho_{\lambda_S}(h_s)^{-1}\varphi(h_c))$.
So Lemma~\ref{p5:B0:lem:onefold} with $\zeta=\varphi(h_c)$ reads
\[
\theta_0(\varphi(h_c))\cdot W(x)=\frac{\vol(J')}{\vol(J)}\int_{\Rb_\infty}\overline{e_\lambda(g_*^{-1}s^{-1}x)}\;\mathcal W(s,x_c)\,ds .
\]

\emph{Step 3 (moving the quotient).} Fix $c$ and put $f(s,x):=\overline{e_\lambda(g_*^{-1}s^{-1}x)}\,\mathcal W(s,x_c)\,\overline{y(x,x_c)}$
on $\Rb_\infty\times G_\infty$. For $u\in\sfU_c(M)$ we have $f(us,ux)=f(s,x)$: $\mathcal W(us,x_c)=\mathcal W(s,x_c)$ because
$(u,1)=u\cdot(1,u_f^{-1})$ with $u\in\Rb(E^+)$, $u_f^{-1}\in x_cJ'x_c^{-1}$, and $\mathcal W$ is left $\Rb(E^+)$-invariant and right
$J'$-invariant (the character $\psi_\sfU$ is trivial on $x_cJ'x_c^{-1}\cap\sfU(\mathbb A_f)$ by Part~III, Lemma~\xref{p3:lem:psiUconductor}, proved there);
similarly for $y$. The function is absolutely integrable against $\beta_c(x)\,ds\,dx$: $y$ is bounded, $e_\lambda\in L^1(G_\infty)$, and
$\int_{\Rb_\infty}\beta_c(s)|\mathcal W(s,x_c)|\,ds=\nu\int_{\Hb_\infty}|\mathcal W(h,x_c)|\,dh<\infty$ by \eqref{p5:eq:nu} applied to
$|\mathcal W|$, which is left $\sfU(E^+_\infty)$-invariant. Inserting $1=\sum_{u}\beta_c(us)$ and substituting $(s,x)\mapsto(u^{-1}s,u^{-1}x)$
(both Haar measures are left invariant) gives
$\int\!\!\int\beta_c(x)f(s,x)\,ds\,dx=\int\!\!\int\beta_c(s)f(s,x)\,ds\,dx$. In the right side integrate over $x$ first: with
$x=sg_*z$, $\int_{G_\infty}\overline{e_\lambda(z)\,y(sg_*z,x_c)}\,dz=\overline{y(sg_*,x_c)}$ because $y$ has type $e_\lambda$. Hence
\[
\langle y,\Pc\,\mathrm{coord}\,\varphi\rangle=\vol(J')\sum_c\int_{\Rb_\infty}\beta_c(s)\,\mathcal W(s,x_c)\,\overline{y(sg_*,x_c)}\,ds .
\]

\emph{Step 4 (the period).} The function $F(r):=\mathcal W(r)\overline{y(rg_*)}$ on $\Rb(\mathbb A)$ is continuous, left
$\Rb(E^+)$-invariant and right $J'$-invariant ($y$ has level $J$, and $J'\subset J$ commutes with $g_*\in G_\infty$); it is integrable over the
compact $[\Rb]$. Lemma~\ref{p5:B0:lem:classes} turns the last display into $\int_{[\Rb]}F=B_{g_*,t_*}(\varphi,y)$.
\end{proof}

\begin{remark}
(1) In the formal proof the pair $(g_*,t_*)$ is chosen by an existence statement whose witness is the one written in
Definition~\ref{p5:B0:def:point}; \TheDocument{} makes the witness explicit. (2) The constant in $t_*$ is irrelevant for Theorem~B, which is
invariant under nonzero scalars; Theorem~A is proved in Part~IV for every pair $(g,t)$, so it does not depend on the choice made here. (3) Step~2 is the only place where the archimedean theory enters; it uses (BA) and nothing quantitative.
\end{remark}

\noindent\emph{The map $\theta_0$.} Its existence is Part~III's Lemma~\xref{p3:gf:theta0} (proved there), applied with the
unitary representations $\tau_v$ and the matrices $A_v=B_v^{*}$ of field \ref{p5:def:besselsystem:type}(b) as constructed in Step~0 of the proof
in \S\ref{p5:sec:bessel} ($\tau_v=B_v\rho_{a_v}B_v^{-1}$, $B_v^*B_v$ the Gram matrix of Part~III, Definition~\xref{p3:def:algform}); it gives
$\theta_0=\bigotimes_v\overline{B_v}$ with $\theta_0(\rho_{\lambda_S}(h)\zeta)\cdot w=\theta_0(\zeta)\cdot\tau(h)^{-1}w$, which is the property stated above
in its second (equivalent) form, and $\tau(h)^{-\mathsf T}=\overline{\tau(h)}$ as the $\tau_v$ are unitary. Given $\theta_0$, the substitution and the identification with $\mathcal W(s,x_c)$ are written out in
Lemma~\ref{p5:B0:lem:onefold} and Step~2.
\section{Linear algebra: spread, few translates, near-isometries}\label{p5:sec:linear}

\emph{What is proved.} Two elementary statements about finite-dimensional spaces, and three small lemmas on Hilbert--Schmidt
norms. (B1a) If a family of linear maps is \emph{spread} (every subspace of the target has, under one of the maps, a preimage of
at most about half the dimension of the source, corrected by the share of the subspace), then a greedy choice of
$O(\log(1/\varepsilon))\cdot\dim W'/\dim V'$ of the maps spans all but a share $16\varepsilon$ of the target
(Proposition~\ref{p5:prop:fewtranslates}). (B1b) If a linear map $B$ into a unitary representation of a finite group is, after
projection to a stable subspace, almost an isometry in mean square, and if the second moment $\sum_s\HS{B^*\rho(s)B}^2$ is within a
factor $1+\varepsilon$ of the Welch-type lower bound, then the translates are $\frac32\varepsilon$-spread (Theorem~\ref{p5:thm:spread}).
The lemmas (Lemmas~\ref{p5:lem:nearisom}, \ref{p5:lem:projcomp}, \ref{p5:B1B4:lem:rangepos}) say how near-isometries arise and
survive projections.

\emph{Why it is needed.} This is the whole passage from the analytic estimates (J1), (J2), (J3a), (J3b) to the linear-algebraic
conclusion of Theorem~B; see \S\ref{p5:ss:assembly}.

\emph{What it depends on.} Nothing but finite-dimensional linear algebra and the Cauchy--Schwarz inequality for the
Hilbert--Schmidt inner product.

\emph{Main idea.} For (B1b): for a subspace $F$ of the target, the squared Hilbert--Schmidt norm of $\pr_F\rho(s)B$ is the
Hilbert--Schmidt inner product of $\pr_F$ with $\rho(s)BB^*\rho(s)^{-1}$; summing over $s$ and applying Cauchy--Schwarz produces
exactly the second moment, because $s\mapsto\HS{B^*\rho(s)B}^2$ is the Gram function of the operators $\rho(s)BB^*\rho(s)^{-1}$.
So on average over $s$ the subspace $F$ captures at most $\sqrt{\alpha(1+\varepsilon)}\le\frac{1+\alpha+\varepsilon}2$ of the
mass of $\rho(s)B$, while the near-isometry says that the preimage of $F$ carries its full dimension. For (B1a): each greedy step
removes a fixed proportion $\frac{2\dim V'}{5\dim W'}$ of the missing codimension.

\emph{Where it is used.} Only in \S\ref{p5:ss:assembly} (proof of Theorem~B), and Lemma~\ref{p5:lem:projcomp} in
\S\ref{p5:sec:unfolding} (proof of (J2)).

\smallskip
\emph{Conventions of this section.} All vector spaces are finite-dimensional over $\C$; inner products are linear in the second
variable. For a linear map $A\colon\mathcal H_1\to\mathcal H_2$ between inner product spaces, $\HS{A}^2=\tr(A^*A)=\sum_j\|Au_j\|^2$
for any orthonormal basis $(u_j)$ of $\mathcal H_1$; the Hilbert--Schmidt inner product is $\langle A,C\rangle_{\mathrm{HS}}=\tr(A^*C)$.
For a subspace $U$, $\pr_U$ is the orthogonal projection onto $U$; $\HS{\pr_U}^2=\dim U$. We use freely: $\HS{A^*}=\HS{A}$;
$\HS{AC}\le\HS{A}$ if $\|C\|_{\mathrm{op}}\le1$ and $\HS{CA}\le\HS A$ if $\|C\|_{\mathrm{op}}\le 1$ (in particular for $C$ an
orthogonal projection or a unitary); $\HS{A\,\pr_U}^2=\tr(\pr_UA^*A\,\pr_U)=\langle\pr_U,A^*A\rangle_{\mathrm{HS}}$, which is real.
The letter $\pr_0$ in Theorem~\ref{p5:thm:spread} is the projection written $p_0$ in the opening (B1b); we avoid $p_0$, the level prime.

\subsection{Spread maps and few translates}\label{p5:ss:fewtranslates}

\begin{definition}[spread]\label{p5:B1B4:def:spread}
Let $V'$, $W'$ be vector spaces, $\Theta$ a set, $(B_s)_{s\in\Theta}$ linear maps $V'\to W'$ and $\eta\in\R$. For a subspace
$F\subset W'$ put $\alpha(F)=\dim F/\dim W'$ (and $\alpha(F)=0$ if $W'=0$). The family is \emph{$\eta$-spread} if for every subspace
$F\subset W'$ there is $s\in\Theta$ with
\[
\dim B_s^{-1}(F)\ \le\ \Bigl(\frac{1+\alpha(F)}2+\eta\Bigr)\dim V'.
\]
\end{definition}

Spread is invariant under the operations that do not change preimages up to isomorphism: if $c_s\in\C^\times$ and
$j\colon V''\to V'$, $\iota\colon W'\to W''$ are linear isomorphisms, then $(B_s)$ is $\eta$-spread if and only if
$(c_s\,\iota B_sj)$ is, because $(c_s\iota B_sj)^{-1}(\iota F)=j^{-1}B_s^{-1}(F)$ and $\dim\iota F=\dim F$.

\begin{lemma}[\NumberTag{LIN}\enspace one map adds a complement of its preimage]\label{p5:B1B4:lem:count}
For a linear map $A\colon V'\to W'$ and a subspace $F\subset W'$,
\[
\dim\bigl(F+A(V')\bigr)+\dim A^{-1}(F)=\dim F+\dim V'.
\]
\end{lemma}

\begin{proof}
$A$ maps $A^{-1}(F)$ onto $F\cap A(V')$ with kernel $\ker A$, so $\dim A^{-1}(F)=\dim(F\cap A(V'))+\dim\ker A$. Add
$\dim(F+A(V'))=\dim F+\dim A(V')-\dim(F\cap A(V'))$ and $\dim A(V')+\dim\ker A=\dim V'$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace few translates; (B1a)]\label{p5:prop:fewtranslates}
Let $V'\ne0$ and $W'\neq0$, let $0<\varepsilon<\frac1{16}$, and let $(B_s)_{s\in\Theta}$, $B_s\colon V'\to W'$, be
$\frac32\varepsilon$-spread. Then there is a finite set $t\subset\Theta$ with
\[
|t|\cdot\dim V'\ \le\ \frac52\Bigl(1+\log\frac1{16\varepsilon}\Bigr)\dim W'
\qquad\text{and}\qquad
\dim\sum_{s\in t}B_s(V')\ \ge\ (1-16\varepsilon)\dim W'.
\]
\end{proposition}

\begin{proof}
For a subspace $F\subset W'$ write $\operatorname{cd}(F)=\dim W'-\dim F$, and put
\[
\theta:=\frac{2\dim V'}{5\dim W'}>0 .
\]

\emph{Step 1 (one greedy step).} Let $F\subset W'$ with $\operatorname{cd}(F)>16\varepsilon\dim W'$. Then some $s\in\Theta$ has
$\operatorname{cd}(F+B_s(V'))\le(1-\theta)\operatorname{cd}(F)$. Indeed, let $\alpha=\dim F/\dim W'$; the hypothesis says
$16\varepsilon<1-\alpha$. Spread gives $s$ with $\dim B_s^{-1}(F)\le(\frac{1+\alpha}2+\frac32\varepsilon)\dim V'$. Since
$\frac32\varepsilon<\frac3{32}(1-\alpha)$ and $\frac12-\frac3{32}=\frac{13}{32}\ge\frac25$,
\[
\frac{1+\alpha}2+\frac32\varepsilon\ \le\ 1-\Bigl(\frac12-\frac3{32}\Bigr)(1-\alpha)\ \le\ 1-\frac25(1-\alpha).
\]
By Lemma~\ref{p5:B1B4:lem:count}, $\dim(F+B_s(V'))=\dim F+\dim V'-\dim B_s^{-1}(F)\ge\dim F+\frac25(1-\alpha)\dim V'$, so
\[
\operatorname{cd}(F+B_s(V'))\le\operatorname{cd}(F)-\tfrac25(1-\alpha)\dim V'=\operatorname{cd}(F)\,(1-\theta),
\]
because $(1-\alpha)\dim W'=\operatorname{cd}(F)$.

\emph{Step 2 ($\theta\le1$).} Apply Step~1 to $F=0$, which is allowed since $\operatorname{cd}(0)=\dim W'>16\varepsilon\dim W'$:
for some $s$, $0\le\operatorname{cd}(B_s(V'))\le(1-\theta)\dim W'$, hence $\theta\le1$.

\emph{Step 3 (induction).} For $t\subset\Theta$ finite write $F_t=\sum_{s\in t}B_s(V')$. We claim: for every integer $l\ge0$
there is $t$ with $|t|\le l$ and
\[
\operatorname{cd}(F_t)\le\max\bigl(16\varepsilon,e^{-l\theta}\bigr)\dim W'.
\]
For $l=0$ take $t=\emptyset$. Given $t$ for $l$: if $\operatorname{cd}(F_t)\le16\varepsilon\dim W'$, keep $t$. Otherwise the
induction hypothesis gives $\operatorname{cd}(F_t)\le e^{-l\theta}\dim W'$, and Step~1 gives $s$ with
$\operatorname{cd}(F_{t\cup\{s\}})\le(1-\theta)\operatorname{cd}(F_t)\le e^{-\theta}e^{-l\theta}\dim W'$, using
$0\le1-\theta\le e^{-\theta}$ (Step~2); and $|t\cup\{s\}|\le l+1$.

\emph{Step 4 (choice of $l$).} Put $L=\log\frac1{16\varepsilon}\ge0$ and $l=\lceil L/\theta\rceil$. Then $l\theta\ge L$, so
$e^{-l\theta}\le16\varepsilon$ and Step~3 gives $t$ with $|t|\le l$ and $\operatorname{cd}(F_t)\le16\varepsilon\dim W'$, which is
the second assertion. For the first, $l\theta\le(L/\theta+1)\theta=L+\theta\le L+1$ by Step~2, so
\[
|t|\dim V'\le l\dim V'=\frac52\,l\theta\dim W'\le\frac52(1+L)\dim W'.\qedhere
\]
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace restricting the source]\label{p5:B1B4:lem:restrict}
Let $B_s\colon V'\to W'$ ($s\in t$, $t$ finite) be linear and $U\subset V'$ a subspace. Then
\[
\dim\sum_{s\in t}B_s(V')\ \le\ \dim\sum_{s\in t}B_s(U)+|t|\,(\dim V'-\dim U).
\]
\end{lemma}

\begin{proof}
Choose a complement $C$ of $U$ in $V'$. Then $B_s(V')=B_s(U)+B_s(C)$, so $\sum_sB_s(V')=\sum_sB_s(U)+\sum_sB_s(C)$, and
$\dim\sum_sB_s(C)\le\sum_s\dim B_s(C)\le|t|\dim C=|t|(\dim V'-\dim U)$.
\end{proof}

\begin{remark}\label{p5:B1B4:rem:greedy}
The greedy argument is Wolsey's analysis of the greedy algorithm for submodular covering problems \cite{Wolsey1982}, here for
the function $t\mapsto\dim\sum_{s\in t}B_s(V')$; we need explicit constants, so it is written out above. The constant $\frac52$ comes from $\frac{13}{32}\ge\frac25$ and is not optimised; it is the one
carried into Theorem~B. The compact edition of the formal proof uses the variant ``$\eta$-spread $\Rightarrow$ $|t|\dim V'\le5\dim W'\log(1+1/\eta)$
and span $\ge(1-4\eta)\dim W'$'', proved with the potential $5\dim W'\log(1+\operatorname{cd}(F)/(\eta\dim W'))$; with $\eta=\frac32\varepsilon$
it gives slightly different constants. We follow the readable edition, whose constants are those of Theorem~B in Part~II.
\end{remark}

\subsection{Near-isometries}\label{p5:ss:nearisom}

\begin{definition}[near-isometry]\label{p5:B1B4:def:nearisom}
Let $\Hc'$ and $\mathcal T$ be finite-dimensional inner product spaces and $\varepsilon\in\R$. A linear map $A\colon\Hc'\to\mathcal T$
is an \emph{$\varepsilon$-near-isometry} if
\[
\HS{A\,\pr_U}^2\ \ge\ \dim U-\varepsilon\dim\Hc'\qquad\text{for every subspace }U\subset\Hc'.
\]
\end{definition}

An $\varepsilon$-near-isometry is an $\varepsilon'$-near-isometry for every $\varepsilon'\ge\varepsilon$. The condition is
``isometric from below in mean square'': it allows $A$ to be large, but not to lose more than $\varepsilon\dim\Hc'$ of squared mass on
any subspace. It is the first hypothesis of Theorem~\ref{p5:thm:spread} and the form in which (J1) and (J2) are used.

\begin{lemma}[\NumberTag{LIN}\enspace from a Hilbert--Schmidt defect; part of (B1b)]\label{p5:lem:nearisom}
Let $A\colon\Hc'\to\mathcal T$ be linear and $\varepsilon\ge0$. If $\HS{A^*A-1}^2\le\varepsilon^2\dim\Hc'$, then $A$ is an
$\varepsilon$-near-isometry.
\end{lemma}

\begin{proof}
Let $U\subset\Hc'$ and $p=\pr_U$. Then $\HS{Ap}^2=\langle p,A^*A\rangle_{\mathrm{HS}}$ and $\dim U=\HS p^2=\langle p,1\rangle_{\mathrm{HS}}$,
so by Cauchy--Schwarz
\[
\bigl|\HS{Ap}^2-\dim U\bigr|=\bigl|\langle p,A^*A-1\rangle_{\mathrm{HS}}\bigr|\le\HS p\,\HS{A^*A-1}
\le(\dim U)^{1/2}\,\varepsilon(\dim\Hc')^{1/2}\le\varepsilon\dim\Hc'.\qedhere
\]
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace projections; part of (B1b)]\label{p5:lem:projcomp}
Let $A\colon\Hc'\to\mathcal T$ be linear.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $A$ is an $\varepsilon$-near-isometry, $\pr$ is an orthogonal projection of $\mathcal T$ and
$\HS{(1-\pr)A}^2\le\delta\dim\Hc'$, then $\pr\,A$ is an $(\varepsilon+\delta)$-near-isometry.
\item If $p$ is an orthogonal projection of $\mathcal T$ and $q$ is any linear endomorphism of $\mathcal T$, then
\[
\HS{(1-pq)A}^2\ \le\ \HS{(1-p)A}^2+\HS{(1-q)A}^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $U\subset\Hc'$. For every $x$, $\|Ax\|^2=\|\pr Ax\|^2+\|(1-\pr)Ax\|^2$; summing over an orthonormal basis of $\Hc'$
applied to $A\pr_U$ gives $\HS{A\pr_U}^2=\HS{\pr A\pr_U}^2+\HS{(1-\pr)A\pr_U}^2\le\HS{\pr A\pr_U}^2+\HS{(1-\pr)A}^2$. Hence
$\HS{\pr A\pr_U}^2\ge\dim U-\varepsilon\dim\Hc'-\delta\dim\Hc'$.

(ii) Fix $y\in\mathcal T$. Since $p^2=p$, we have $p(1-pq)=p(1-q)$ and $(1-p)(1-pq)=1-p$, so
$(1-pq)y=p(1-q)y+(1-p)y$ is the orthogonal decomposition of $(1-pq)y$ along $\operatorname{im}p\oplus\ker p$. Therefore
$\|(1-pq)y\|^2=\|p(1-q)y\|^2+\|(1-p)y\|^2\le\|(1-q)y\|^2+\|(1-p)y\|^2$. Apply this to $y=Au_j$ for an orthonormal basis
$(u_j)$ of $\Hc'$ and sum.
\end{proof}

In \S\ref{p5:sec:unfolding}, (i) is applied to $A=B$ (a $b^{-4}$-near-isometry by (J1) and Lemma~\ref{p5:lem:nearisom}, since
$b^{-12}\le b^{-8}$) and $\pr=\rho(e_0)$, and (ii) splits $1-\rho(e_0)=1-\rho(e_{p_0})\rho(e_{p_1})$ into the two level primes.

\begin{lemma}[\NumberTag{LIN}\enspace nonzero range; part of (B1b)]\label{p5:B1B4:lem:rangepos}
Let $\Hc'\ne0$, let $\pr_0$ be any linear endomorphism of $\mathcal T$ and $B\colon\Hc'\to\mathcal T$ linear. If $\pr_0B$ is an
$\varepsilon$-near-isometry with $\varepsilon<1$, then $\pr_0\neq0$; in particular $\dim\operatorname{im}\pr_0\ge1$.
\end{lemma}

\begin{proof}
If $\pr_0=0$, the definition with $U=\Hc'$ reads $0\ge(1-\varepsilon)\dim\Hc'>0$.
\end{proof}

\subsection{Spread from a second moment}\label{p5:ss:spread}

Throughout this subsection: $\sfG$ is a finite group acting on a finite-dimensional inner product space $\mathcal T$ by a unitary
representation $\rho$; $\mathcal T_0\subset\mathcal T$ is a $\sfG$-stable subspace and $\pr_0$ the orthogonal projection onto it;
$\Hc'$ is a finite-dimensional inner product space and $B\colon\Hc'\to\mathcal T$ is linear. Since $\rho$ is unitary, $\mathcal T_0^\perp$
is $\sfG$-stable as well, hence $\pr_0\rho(s)=\rho(s)\pr_0$ for all $s$, and $\rho(s)^*=\rho(s^{-1})$.

\begin{lemma}[\NumberTag{LIN}\enspace Cauchy--Schwarz for translates]\label{p5:B1B4:lem:cs}
For every subspace $F\subset\mathcal T$,
\[
\Bigl(\sum_{s\in\sfG}\HS{\pr_F\,\rho(s)B}^2\Bigr)^2\ \le\ \dim F\cdot|\sfG|\cdot\sum_{s\in\sfG}\HS{B^*\rho(s)B}^2 .
\]
\end{lemma}

\begin{proof}
Put $X_s=\rho(s)B$ and $Q=\sum_sX_sX_s^*$, a self-adjoint operator on $\mathcal T$. Since $\pr_F$ is self-adjoint and idempotent,
$\HS{\pr_FX_s}^2=\tr(X_s^*\pr_FX_s)=\tr(\pr_FX_sX_s^*)=\langle\pr_F,X_sX_s^*\rangle_{\mathrm{HS}}$, so
$\sum_s\HS{\pr_FX_s}^2=\langle\pr_F,Q\rangle_{\mathrm{HS}}\le\HS{\pr_F}\HS Q=(\dim F)^{1/2}\HS Q$. Moreover
\[
\begin{aligned}
\HS Q^2&=\sum_{s,u}\tr\bigl(X_sX_s^*X_uX_u^*\bigr)=\sum_{s,u}\tr\bigl((X_s^*X_u)(X_s^*X_u)^*\bigr)\\
&=\sum_{s,u}\HS{B^*\rho(s^{-1}u)B}^2=|\sfG|\sum_{g\in\sfG}\HS{B^*\rho(g)B}^2,
\end{aligned}
\]
using $X_s^*X_u=B^*\rho(s)^*\rho(u)B=B^*\rho(s^{-1}u)B$.
\end{proof}

\begin{theorem}[\NumberTag{LIN}\enspace spread from a second moment; (B1b)]\label{p5:thm:spread}
Let $\varepsilon\ge0$ and assume
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\pr_0B$ is an $\varepsilon$-near-isometry: $\HS{\pr_0B\,\pr_U}^2\ge\dim U-\varepsilon\dim\Hc'$ for every subspace $U\subset\Hc'$;
\item $\dim\mathcal T_0\cdot\sum_{s\in\sfG}\HS{B^*\rho(s)B}^2\ \le\ |\sfG|\,(1+\varepsilon)\,(\dim\Hc')^2$.
\end{enumerate}
Then the family of maps $\pr_0\rho(s)B\colon\Hc'\to\mathcal T_0$, $s\in\sfG$, is $\frac32\varepsilon$-spread: for every subspace
$F\subset\mathcal T_0$, with $\alpha=\alpha(F)$, some $s\in\sfG$ has
\[
\dim\{x\in\Hc':\pr_0\rho(s)Bx\in F\}\ \le\ \Bigl(\frac{1+\alpha}2+\frac32\varepsilon\Bigr)\dim\Hc' .
\]
\end{theorem}

\begin{proof}
Write $D'=\dim\Hc'$. Let $F\subset\mathcal T_0$; then $\dim F=\alpha\dim\mathcal T_0$ (both sides vanish if $\mathcal T_0=0$).

\emph{Step 1 (a good translate).} By Lemma~\ref{p5:B1B4:lem:cs} and (b),
\[
\Bigl(\sum_s\HS{\pr_F\rho(s)B}^2\Bigr)^2\le\alpha\,|\sfG|\cdot\dim\mathcal T_0\sum_s\HS{B^*\rho(s)B}^2
\le\alpha(1+\varepsilon)\,|\sfG|^2D'^2\le\Bigl(\frac{1+\alpha+\varepsilon}2\Bigr)^2|\sfG|^2D'^2,
\]
since $4\alpha(1+\varepsilon)\le(\alpha+1+\varepsilon)^2$. Hence the mean over $s$ of $\HS{\pr_F\rho(s)B}^2$ is at most
$\frac{1+\alpha+\varepsilon}2D'$, and we fix $s$ with $\HS{\pr_F\rho(s)B}^2\le\frac{1+\alpha+\varepsilon}2D'$.

\emph{Step 2 (on the preimage).} Let $U=\{x:\pr_0\rho(s)Bx\in F\}$. For $x\in U$ put $y=\rho(s)Bx$. Then $\pr_0y\in F$ and
$y-\pr_0y\perp\mathcal T_0\supset F$, so $\pr_0y$ is the orthogonal projection of $y$ to $F$: $\pr_Fy=\pr_0y$. As $\rho(s)$ is unitary
and commutes with $\pr_0$,
\[
\|\pr_0Bx\|=\|\rho(s)\pr_0Bx\|=\|\pr_0\rho(s)Bx\|=\|\pr_F\rho(s)Bx\|\qquad(x\in U).
\]
Taking an orthonormal basis of $\Hc'$ adapted to $U$, this gives $\HS{\pr_0B\,\pr_U}^2=\HS{\pr_F\rho(s)B\,\pr_U}^2\le\HS{\pr_F\rho(s)B}^2$.

\emph{Step 3.} By (a) and Steps 1--2, $\dim U-\varepsilon D'\le\frac{1+\alpha+\varepsilon}2D'$, i.e.
$\dim U\le(\frac{1+\alpha}2+\frac32\varepsilon)D'$.
\end{proof}

\begin{remark}[the Welch-type lower bound, and why the constant must be one]\label{p5:B1B4:rem:welch}
Apply Lemma~\ref{p5:B1B4:lem:cs} with $F=\mathcal T_0$. As $\pr_0$ commutes with the unitaries $\rho(s)$,
$\HS{\pr_0\rho(s)B}=\HS{\pr_0B}$ for all $s$, and hypothesis (a) with $U=\Hc'$ gives $\HS{\pr_0B}^2\ge(1-\varepsilon)D'$. Hence
\[
\dim\mathcal T_0\cdot\sum_{s}\HS{B^*\rho(s)B}^2\ \ge\ \frac{\bigl(|\sfG|\,\HS{\pr_0B}^2\bigr)^2}{|\sfG|}\ \ge\ |\sfG|\,(1-\varepsilon)^2D'^2,
\]
a Welch-type bound (\cite{Welch1974}; in the frame-potential form of \cite{BenedettoFickus2003}). Here it is stated for
the operators $B^*\rho(s)B$ of a unitary representation of a finite group, with the projection $\pr_0$, and it is proved by
Lemma~\ref{p5:B1B4:lem:cs}. We know no source for Theorem~\ref{p5:thm:spread} in the form given here; it combines this bound with a
near-isometry. Hypothesis (b) therefore asks that the second moment be within a factor
$(1+\varepsilon)/(1-\varepsilon)^2$ of its least possible value. This cannot be weakened to a constant $C>1$ in place of
$1+\varepsilon$ without losing a proportional share of the conclusion: if all images $\rho(s)B(\Hc')$ lie in a $\sfG$-stable subspace
$\mathcal T_1\subset\mathcal T_0$ with $\dim\mathcal T_1=\dim\mathcal T_0/C$, then the same computation with $\mathcal T_1$ in place of
$\mathcal T_0$ shows that (b) holds at best with $C(1-\varepsilon)^2$ in place of $1+\varepsilon$, and no family of translates spans more
than $\dim\mathcal T_0/C$. This is the abstract content of Remark~\ref{p5:rem:necessity}: since Theorem~C needs the share $4/b^2$,
the product of the constants in (J3a) and (J3b) must be $1+O(b^{-2})$; it is in fact $1+9b^{-4}$.
\end{remark}
\providecommand{\pVblR}{R_1}                 %
\providecommand{\pVblH}{H_1}                 %
\providecommand{\pVblvol}{\omega}            %
\providecommand{\pVblell}{\ell}              %
\providecommand{\pVblball}{\mathcal B}       %
\providecommand{\pVblPer}{\mathcal P}        %
\providecommand{\pVblTheta}{\Theta_1}        %

\section{Bessel systems at the real places}\label{p5:sec:bessel}

\emph{What is proved.} At every real place $v$ of $E^+$ we construct a \emph{Bessel system}
(Definition~\ref{p5:def:besselsystem}): a vector-valued function $W_v$ on $G_1=U(k+\varrho,\varrho+1)$ that
transforms on the left by the generic character $\psi_{\sfU}$ of the unipotent group $\sfU$ and by an irreducible
representation $\tau_v$ of $\Hb_1=U(k)$; that is a Bessel vector of the discrete series $\pi_{\lambda_v}$ of the
target parameter; whose coordinates are orthonormal in $L^2(\sfU\backslash G_1)$; that satisfies Schur's bound with the
formal degree $d_{\lambda_v}$; together with a cut $W_v^\flat$ of bounded Bessel length that is very close to it in
$L^2$ and has an explicit decay majorant (Theorem~\ref{p5:thm:besselexist}). We also fix, once for the whole Part, the
Haar measures at the real places and the normalisation of the formal degree (\S\ref{p5:B2a:ss:norm}; normalisation table items $\mathfrak L$1
and $\mathfrak L$3).

\emph{Why it is needed.} The coordinates of the source space $\Hc=\ell^2(\Cl\times\Jc)$ are indexed by
$\Jc=\prod_vI_v$, and the Poincaré map $\Pc$ is built from the products $W_j=\prod_vW_{v,j_v}$
(\S\ref{p5:sec:unfolding}). The near-isometry (J1) needs the \emph{exact} orthonormality of the coordinates; the sharp
second moment (J3a) needs Schur's bound with the \emph{same} constant $1/d_{\lambda_v}$ that appears in the dimension
bound (J3b); all estimates off the Bessel subgroup use the cut functions, their supports and their decay. In the
reading of \TheDocument{} through divisibility, amplification and cost control, this section serves
\textbf{amplification}: it supplies the local functions whose Poincaré series are proved to span almost all of $V$.

\emph{What it depends on.} The objects of Part~III at a real place (the hermitian space $Y_0$ and its frame,
Definitions~\xref{p3:def:Yj}, \xref{p3:def:realframe}; the target parameter $\lambda_v$, Definition~\xref{p3:def:weights}; the
lowest-$K$-type coefficient $c_\lambda$ and the type kernel $e_\lambda$, Definition~\xref{p3:def:typeform}; the source weight,
Definition~\xref{p3:def:S}; the Haar measures, Definition~\xref{p3:def:measures} and Lemma~\xref{p3:lem:cayley}); the classical facts on integrable discrete series listed in Lemma~\ref{p5:B2a:lem:clambda}; and one input
from Part~III, the explicitly large discrete-series period (Lemma~\ref{p5:lem:largeperiod}, taken from Part~III, Corollary~\xref{p3:cor:periodB}).

\emph{Main idea.} The Bessel function is an average of the lowest-$K$-type coefficient over the Bessel group,
$W_x(y)=\int_{\pVblR}c_\lambda(x^{-1}sy)\,\overline{\psi(s)}\,\tau(h_s)^{-1}v\,ds$. It is reproduced by the type
kernel, so its translates span a copy of $\pi_\lambda$ inside $L^2(\sfU\backslash G_1)$; Schur orthogonality then
gives the Schur bound with constant $\|W_x\|^2/d_\lambda$ and the identity $d_\lambda\|W_x\|^2=$ (local period at $x$).
At a point $x$ supplied by Part~III the local period is explicitly large; this bounds the normalising constant, and
the decay of $c_\lambda$ then gives the decay of $W$ and the cut.
\emph{Relation to the literature.} Bessel models are elements of $\operatorname{Hom}_{H'}(\pi\otimes\sigma,\nu')$ for a Bessel
subgroup $H'$ \cite[\S4.1, p.~30]{Liu2014}, with multiplicity at most one \cite[Thm.~4.1, p.~30]{Liu2014} (proved in the sources
cited there); local Bessel periods given by integrals of matrix coefficients over the Bessel subgroup are in Gan--Gross--Prasad
\cite{GGP2012} and, for orthogonal groups, Ichino--Ikeda \cite{IchinoIkeda2010}. Here the coefficient
$c_\lambda$ is integrable, so the integral converges absolutely and no regularisation is needed, and the identity
$d_\lambda\|W_x\|^2=\pVblPer_x$ is proved in Proposition~\ref{p5:B2a:prop:average}(d).

\emph{Where it is used.} \S\ref{p5:sec:tower} (local bounds at the complex places, from the fields
\ref{p5:def:besselsystem:cut}--\ref{p5:def:besselsystem:degsize}); \S\ref{p5:sec:unfolding} (Poincaré series,
(J1), and the identification with the Bessel-period map, which uses the type field \ref{p5:def:besselsystem:type});
\S\ref{p5:sec:crude} (majorant and cut); \S\ref{p5:sec:dimension} ($d_{\lambda_v}$ = Weyl dimension, and
$|I_v|\le b^{2k}$ for (F6)).

Throughout this section $v\in\Phi$ is fixed and mostly dropped from the notation. Recall $n=\varrho+1$ and
$r=k+2\varrho+1$.

\subsection{The group at a real place}\label{p5:B2a:ss:group}

Let $V_1=\C^r$ with the basis $e_1,\dots,e_\varrho,x_1,\dots,x_k,z,e_1^*,\dots,e_\varrho^*$ and the hermitian form $h$
with $h(e_a,e_b^*)=\delta_{ab}$, $h(x_i,x_j)=\delta_{ij}$, $h(z,z)=-1$, and all other products of basis vectors $0$. Its
Gram matrix $J_1$ is a hermitian involution. Let $G_1=U(V_1,h)=\{g\in GL_r(\C):g^*J_1g=J_1\}$; it is isomorphic to
$U(k+\varrho,\varrho+1)$. This is the group $G(E^+_v)$ of Part~III in the rescaled basis at $v$, in which $h(z,z)=-N$ becomes $-1$
(Part~III, Definition~\xref{p3:def:realframe}). On $\C^r$ we use the Euclidean norm for which the basis above is orthonormal, and on
matrices the operator norm $\|\cdot\|$. For $g\in G_1$ one has $\|g^{-1}\|=\|J_1g^*J_1\|=\|g\|$, hence $\|g\|\ge1$.

The \emph{frame} is $(f_0,\dots,f_\varrho)=(e_1,\dots,e_\varrho,z)$. The group $\sfU\subset G_1$ consists of the
isometries that are block upper unitriangular for the isotropic flag
$\langle e_1\rangle\subset\langle e_1,e_2\rangle\subset\dots\subset\langle e_1,\dots,e_\varrho\rangle$ and act
trivially on the middle quotient $\langle e_1,\dots,e_\varrho\rangle^\perp/\langle e_1,\dots,e_\varrho\rangle\cong
\langle x_1,\dots,x_k,z\rangle$. The group $\pVblH=U(\langle x_1,\dots,x_k\rangle)\cong U(k)$ is embedded in $G_1$ by
acting trivially on $e_a,z,e_a^*$; it normalises $\sfU$. The \emph{Bessel group} at $v$ is
$\pVblR=\pVblH\ltimes\sfU$. Every $s\in\pVblR$ is uniquely $s=h_su_s$ with $h_s\in\pVblH$, $u_s\in\sfU$.

For $s\in\pVblR$ let $\sigma(s)=\sum_{a=0}^{\varrho-1}s_{f_a,f_{a+1}}$ be the sum of the matrix entries of $s$ just
above the diagonal of its block on the frame (row $f_a$, column $f_{a+1}$). Then $\sigma$ is additive on $\pVblR$ and
vanishes on $\pVblH$, and
\[
\psi(s):=\exp\bigl(\sigma(s)-\overline{\sigma(s)}\bigr)=e^{2i\Im\sigma(s)}
\]
is a unitary character of $\pVblR$, trivial on $\pVblH$; its restriction to $\sfU$ is the generic character
$\psi_{\sfU}$ at $v$ in the rescaled basis of Part~III, Definition~\xref{p3:def:realframe} (computed in \S\ref{p5:B0:ss:objects}).

\begin{definition}[Bessel length]\label{p5:B2a:def:length}
For $y\in G_1$ let $\pVblell(y)=\inf_{s\in\pVblR}\|sy\|+1$, and for $b>0$ let
$\pVblell_b(y)=\max\bigl(1,\pVblell(y)/b^{6n}\bigr)$. The \emph{cut region} is $\{y:\pVblell(y)\le b^{6n+2}\}$.
\end{definition}

The Bessel length is left $\pVblR$-invariant, $2\le\pVblell(y)\le\|y\|+1$, and it is a height on
$\pVblR\backslash G_1$ (it is comparable with the Euclidean lengths of the Gram--Schmidt vectors of $y^{-1}f_a$;
this comparison is used in \S\ref{p5:sec:tower} and \S\ref{p5:sec:crude}, not here). We need only:

\begin{lemma}[\AnalysisTag{ANA}]\label{p5:B2a:lem:lengthpoint}
Let $b\ge2$, $x\in G_1$ with $\pVblell(x)\le b^{5n}$. For all $s\in\pVblR$ and $y\in G_1$,
$\pVblell(y)/b^{6n}\le\|x^{-1}sy\|/2$.
\end{lemma}

\begin{proof}
Let $\eta>0$ and $t\in\pVblR$ with $\|tx\|\le\pVblell(x)-1+\eta$. Since $ts\in\pVblR$,
$\pVblell(y)\le\|tsy\|+1\le\|tx\|\,\|x^{-1}sy\|+1\le(b^{5n}+\eta)\|x^{-1}sy\|+1$. Let $\eta\to0$ and use
$\|x^{-1}sy\|\ge1$: $\pVblell(y)\le2b^{5n}\|x^{-1}sy\|$, and $2b^{5n}/b^{6n}=2b^{-n}\le\frac12$ since $b^n\ge4$.
\end{proof}

\subsection{Normalisations (normalisation table items $\mathfrak L$1 and $\mathfrak L$3)}\label{p5:B2a:ss:norm}

All measures at the real places used in this Part are fixed here. They are the normalisations of the formal proof. (N2) and (N6) are those of Part~III, Definition~\xref{p3:def:measures}, recalled for convenience; (N3)--(N5)
belong to this Part.

\smallskip\noindent\textbf{(N1) Lebesgue measure.} On $\C$ we use $dx\,dy$ ($z=x+iy$), on $\R$ the usual measure, and
products of these on coordinate spaces.

\smallskip\noindent\textbf{(N2) Unitary groups.} For $j\ge1$ put
\begin{equation}\label{p5:B2a:eq:omega}
\pVblvol_j=\prod_{i=1}^{j}\frac{2\pi^i}{(i-1)!}\qquad(\pVblvol_0=1),
\end{equation}
the product of the areas of the unit spheres $S^1,S^3,\dots,S^{2j-1}$. Let $J$ be a hermitian involution of size $j$
and $U(J)=\{g:g^*Jg=J\}$. For a real $j\times j$ matrix $y$ let $S(y)$ be the skew-hermitian matrix with
$S(y)_{aa}=iy_{aa}$ and $S(y)_{ab}=((1+i)y_{ab}-(1-i)y_{ba})/\sqrt2$ ($a\ne b$); Lebesgue measure in $y$ is Lebesgue
measure in the coordinates $\Im S_{aa}$, $\Re S_{ab}$, $\Im S_{ab}$ ($a<b$). The \emph{Cayley chart}
$y\mapsto C_J(y)=(1+X)(1-X)^{-1}$, $X=\frac12JS(y)$, maps $\{y:\det(1-X)\ne0\}$ onto an open dense subset of $U(J)$,
and we let $\mu_J$ be the image of
\[
\frac{1}{\pVblvol_j}\,\bigl(|\det J|\,|\det(1-X)|^2\bigr)^{-j}\,dy .
\]
Then: (a) $\mu_J$ is a two-sided Haar measure on $U(J)$; (b) for hermitian involutions $J,J'$ and invertible $q$ with
$q^*Jq=J'$, the map $g\mapsto q^{-1}gq$ carries $\mu_J$ to $\mu_{J'}$; (c) $\mu_{1}(U(j))=1$. (Statements (a) and (b) are
proved by computing the Jacobian of $g\mapsto g_1gg_2$ in the chart: the form $Jg^{-1}dg$ changes by the congruence
$S\mapsto q^*Sq$, of Jacobian $|\det q|^{2j}=1$; (c) says that the Cayley--Lebesgue volume of $U(j)$ is $\pVblvol_j$,
which is computed by the fibrations $U(i)/U(i-1)=S^{2i-1}$.)
Statements (a)--(c) are Part~III, Lemma~\xref{p3:lem:cayley}, for the coordinates $S(y)$ fixed above, which are those of
Part~III, Definition~\xref{p3:def:measures}(a). That lemma is proved in Part~III (its part (c), that the chart normalisation gives exactly $\pVblvol_j$ and not
$\pVblvol_j$ times a power of $2$, by a new argument there). At the identity, the density of $\mu_J$ with respect to the Lebesgue measure on
the tangent space $\{JS: S^*=-S\}$ in the coordinates of $S$ is $1/\pVblvol_j$.
The value $\pVblvol_j$ of the volume of $U(j)$ is classical (Hua \cite{Hua1963}); what is used here is its form for the Cayley chart of Part~III, proved there.

We use $dg=\mu_{J_1}$ on $G_1$ and $dh=\mu_1$ (mass one) on $\pVblH\cong U(k)$. If $p$ is a unitary matrix with
$p^*J_1p=\operatorname{diag}(\varepsilon)$, the isomorphism $g\mapsto p^{-1}gp$ of $G_1$ onto
$U(\operatorname{diag}\varepsilon)=U(k+\varrho,\varrho+1)$ preserves these measures by (b); so $dg$ is also the measure
of Part~III, Definition~\xref{p3:def:measures}(a), on $U(p,q)$.

\begin{remark}[compact dual]\label{p5:B2a:rem:compactdual}
For $J=\operatorname{diag}(\varepsilon)$ write $\mathfrak g=\mathfrak k\oplus\mathfrak p$ for the Lie algebra of $U(J)$
and $\mathfrak u=\mathfrak k\oplus i\mathfrak p$ for that of the compact dual $U(j)$. The identification of tangent
spaces used in (N2), $X\mapsto JX$, is $\pm$ the identity on each block of $\mathfrak k$ and maps
$\begin{psmallmatrix}0&B\\B^*&0\end{psmallmatrix}\in\mathfrak p$ to $\begin{psmallmatrix}0&\pm B\\\mp B^*&0\end{psmallmatrix}$,
which has the same coordinates up to sign as $i\begin{psmallmatrix}0&B\\B^*&0\end{psmallmatrix}$ after $B\mapsto iB$.
Hence $\mu_J$ at the identity corresponds to $\mu_1$ at the identity under $\mathfrak g_\C=\mathfrak u_\C$, i.e. $dg$ is
the Haar measure on $G_1$ \emph{compatible} with the Haar measure of total mass one on the compact dual $U(r)$, in
Harish-Chandra's sense (in the formulation of \cite[pp.~12--13, (3.10)--(3.14)]{AtiyahSchmid1977}). This is the normalisation in
which Harish-Chandra's formula takes the form \eqref{p5:B2a:eq:HC} below.
\end{remark}

\smallskip\noindent\textbf{(N3) The unipotent group.} An element $u\in\sfU$ is determined by its entries in the rows
$e_a$ ($1\le a\le\varrho$) at the following \emph{free positions}: the columns $e_b$ and $e_b^*$ with $b>a$, the columns
$x_1,\dots,x_k$ and $z$ (complex entries), and the imaginary part of the entry in column $e_a^*$. These coordinates
identify $\sfU$ with $\C^{\varrho(\varrho-1)+\varrho(k+1)}\times\R^\varrho$ as a manifold; we let $du$ be the
image of Lebesgue measure (N1). It is a two-sided Haar measure on $\sfU$, invariant under conjugation by $\pVblH$
(indeed by every element of $\pVblR$). Real dimension: $2\varrho^2+2\varrho k+\varrho$.

\smallskip\noindent\textbf{(N4) The quotient $\sfU\backslash G_1$.} Both groups are unimodular. We let $d\dot y$ be the
right $G_1$-invariant measure on $\sfU\backslash G_1$ with
\begin{equation}\label{p5:B2a:eq:quotient}
\int_{G_1}f(g)\,dg=\int_{\sfU\backslash G_1}\int_{\sfU}f(uy)\,du\,d\dot y\qquad(f\ge0\text{ measurable}).
\end{equation}
For a function $F$ with $|F(uy)|=|F(y)|$ we write $\int_{\sfU\backslash G_1}|F|^2$ for the corresponding integral.
(Concretely one may integrate over $G_1$ against $\beta(y)\,dy$ for any measurable $\beta\ge0$ with
$\int_\sfU\beta(uy)\,du=1$ for all $y$; the result does not depend on $\beta$. This is how the class cutoffs of
\S\ref{p5:sec:unfolding} enter, with the same $du$.)

\smallskip\noindent\textbf{(N5) The Bessel group.} On $\pVblR$ we use $ds$, the image of $du\otimes dh$ under
$(u,h)\mapsto hu$. It is a two-sided Haar measure on $\pVblR$ (left and right translations act on the pair $(u,h)$ by
a skew product of translations and conjugations, which preserve $du\otimes dh$).

\begin{lemma}[\AnalysisTag{ANA}\enspace unfolding along $\pVblR$]\label{p5:B2a:lem:unfoldR}
For every $x\in G_1$ and measurable $f\ge0$ on $G_1$,
$\displaystyle\int_{G_1}f(g)\,dg=\int_{\sfU\backslash G_1}\int_{\pVblR}f(xsy)\,ds\,d\dot y$.
\end{lemma}

\begin{proof}
Write $s=hu$. By \eqref{p5:B2a:eq:quotient} applied to $g\mapsto\int_{\pVblH}f(xhg)\,dh$ and Tonelli, the right side is
$\int_{\pVblH}\int_{G_1}f(xhg)\,dg\,dh=\int_{\pVblH}\int_{G_1}f(g)\,dg\,dh=\int_{G_1}f$, by left invariance of $dg$ and
$\int_{\pVblH}dh=1$.
\end{proof}

\smallskip\noindent\textbf{Inner products.} All inner products in this Part (on $\C^I$, on $L^2(\sfU\backslash G_1)$, on representation
spaces, and the Petersson product) are conjugate-linear in the \emph{first} variable and linear in the second, as in Parts~II and~III.
Coefficients are $\langle u,\pi(g)u'\rangle$.

\smallskip\noindent\textbf{(N6) The coefficient, the formal degree and the type kernel.} Let $\varepsilon$ be the
signs of $Y_0$ at $v$ in Part~III's numbering, and fix once for all a unitary matrix $p$ with
$p^*J_1p=\operatorname{diag}(\varepsilon)$; it is the unitary part $p_v$ of the frame of $Y_0$ at $v$ (Part~III,
Definition~\xref{p3:def:realframe}), which may be fixed by Part~III, Lemma~\xref{p3:lem:framechange}. Let
$\lambda$ be a Harish-Chandra parameter for these signs, $l=2\lambda\in\Z^r$, and let $c_\lambda$ be Part~III's
lowest-$K$-type coefficient on $U(\operatorname{diag}\varepsilon)$, normalised by $c_\lambda(1)=1$ (Part~III, Definition~\xref{p3:def:typeform}). We
transport it to $G_1$ by $c_\lambda(g):=c_\lambda(p^{-1}gp)$. The \emph{formal degree} and the \emph{type kernel} are
\begin{equation}\label{p5:B2a:eq:degree}
d_\lambda=\Bigl(\int_{G_1}|c_\lambda(g)|^2\,dg\Bigr)^{-1},\qquad e_\lambda(g)=d_\lambda\,\overline{c_\lambda(g)} ,
\end{equation}
which by (N2)(b) are those of Part~III ($e_\lambda$ is Part~III's type kernel at one place). For a kernel
$\xi\in L^1(G_1)$ and a bounded measurable $F$ on $G_1$ we write
\begin{equation}\label{p5:B2a:eq:convention}
(F*\xi)(y)=\int_{G_1}\xi(a)\,F(ya)\,da ,
\end{equation}
so that ``$F$ is reproduced by the type kernel'' means $F*e_\lambda=F$; this is the condition $F*e=F$ in the definition
of forms of type $e_\lambda$ (Part~III, Definition~\xref{p3:def:typeform}(iii)).

\smallskip\noindent\textbf{The realisation of $c_\lambda$.} By definition (Part~III, Definition~\xref{p3:def:typeform}, with $\pi_\lambda$ and
$v_\lambda$ as in Proposition~\xref{p3:prop:dsfacts}(a),(b)),
\begin{equation}\label{p5:B2a:eq:realisation}
c_\lambda(g)=\langle v_\lambda,\pi_\lambda(g)v_\lambda\rangle\qquad(g\in G_1),
\end{equation}
where $\pi_\lambda$ is the discrete series of $G_1$ with Harish-Chandra parameter $\lambda$ (transported by $p$), realised on a
Hilbert space, and $v_\lambda$ is a \emph{unit highest-weight vector} of its lowest $K$-type $\tau_\Lambda$, $\Lambda=\lambda+\rho-2\rho_c$.
The existence of $\pi_\lambda$ and the multiplicity one of its lowest $K$-type are cited in Part~III
(Proposition~\xref{p3:prop:dsfacts}(a): for $SU(p,q)$ both are proved in Part~III, \xref{p3:gf:dsparam:facts}(i),(iv), from Atiyah--Schmid's
Theorems~(8.1), (8.5); the passage to $U(p,q)$ is Part~III, Lemma~\xref{p3:gf:sutou}; the multiplicity one also follows from Blattner's formula
\cite[Thm.~(1.3), p.~130]{HechtSchmid1975}, as checked there); Flensted-Jensen's integral formula for $c_\lambda$
\cite[Prop.~7.4, p.~295; Thm.~7.10, p.~300]{FlenstedJensen1980} (base item (FJ2) of Part~III, Lemma~\xref{p3:gf:fj}, proved there) is used only
through Lemma~\ref{p5:B2a:lem:clambda}(b) below. The highest-weight line
matters: if $c_\lambda$ were the normalised trace $(\dim\tau_\Lambda)^{-1}\sum_i\langle u_i,\pi_\lambda(g)u_i\rangle$ over an orthonormal
basis $(u_i)$ of the lowest $K$-type, Schur orthogonality would give $\int_{G_1}|c_\lambda|^2=1/(d(\pi_\lambda)\dim\tau_\Lambda)$, so that
\eqref{p5:B2a:eq:degree} would define $d(\pi_\lambda)\cdot\dim\tau_\Lambda$, not the formal degree.
The following results of this Part depend on \eqref{p5:B2a:eq:realisation}: Lemma~\ref{p5:B2a:lem:clambda}(a) (the bound
$|c_\lambda|\le1$ and $c_\lambda(g^{-1})=\overline{c_\lambda(g)}$), (c) and (e); Proposition~\ref{p5:B2a:prop:HC} (the identification of
$d_\lambda$ with the formal degree); Proposition~\ref{p5:B2a:prop:schur}(b),(c); hence Theorem~\ref{p5:thm:besselexist} (fields
\ref{p5:def:besselsystem:schur}, \ref{p5:def:besselsystem:schurorth} and \ref{p5:def:besselsystem:type}(a)) and, through
Proposition~\ref{p5:B2a:prop:HC}, the dimension bound (J3b) of \S\ref{p5:sec:dimension}.

\begin{proposition}[\AnalysisTag{REP}\enspace formal degree $=$ Weyl dimension; normalisation table $\mathfrak L$3]\label{p5:B2a:prop:HC}
Let $\lambda$ have gap $\ge500r^3+10r^5$ (entries of $\lambda$ at indices of opposite sign differ by at least this).
Then $\int_{G_1}|c_\lambda|^2<\infty$, $c_\lambda$ is integrable, and, for the Haar measure $dg=\mu_{J_1}$ of (N2),
\begin{equation}\label{p5:B2a:eq:HC}
d_\lambda=\frac{\prod_{\lambda_j<\lambda_i}(\lambda_i-\lambda_j)}{\prod_{i=0}^{r-1}i!}
=\prod_{1\le i<j\le r}\frac{|\lambda_i-\lambda_j|}{j-i}=\dim F_{\lambda-\rho},
\end{equation}
the Weyl dimension of the irreducible representation $F_{\lambda-\rho}$ of the compact dual $U(r)$ with infinitesimal
character $\lambda$ (highest weight $\lambda^{\downarrow}-\rho$, $\lambda^\downarrow$ the decreasing rearrangement,
$\rho=(\frac{r-1}2,\frac{r-3}2,\dots,\frac{1-r}2)$). In particular $d_\lambda$ does not depend on the signs $\varepsilon$.
\end{proposition}

\begin{proof}
\emph{Integrability.} By Lemma~\ref{p5:B2a:lem:clambda}(b) below, $|c_\lambda(g)|\le(2/\|g\|)^{9r^2}$, and
$\int_{G_1}(2/\|g\|)^c\,dg<\infty$ for $c>8r^2$ (Lemma~\ref{p5:B2a:lem:covering}(b) with $j=\mathrm{id}$); so $c_\lambda$
is integrable and square integrable.

\emph{$d_\lambda$ is the formal degree.} By \eqref{p5:B2a:eq:realisation} and Schur orthogonality
$\int_{G_1}|\langle u',\pi(g)u\rangle|^2dg=\|u\|^2\|u'\|^2/d(\pi_\lambda)$, $d_\lambda$ in \eqref{p5:B2a:eq:degree} is the formal
degree $d(\pi_\lambda)$ of $\pi_\lambda$ for $dg$. By (N2)(b) we may work on $G_1=U(\operatorname{diag}\varepsilon)=U(p',q')$,
$p'=k+\varrho$, $q'=\varrho+1$, $p'+q'=r$, with the measure $\mu_{\operatorname{diag}\varepsilon}$, which by
Remark~\ref{p5:B2a:rem:compactdual} is \emph{compatible} with the Haar measure of mass one on the compact dual $U(r)$: under
$\mathfrak g_1=\mathfrak k\oplus\mathfrak p\leftrightarrow\mathfrak u(r)=\mathfrak k\oplus i\mathfrak p$ the densities of the two measures
at the identity correspond.

\emph{Reduction to $SU(p',q')$.} Atiyah--Schmid treat connected real semisimple groups with finite centre
\cite[\S2, p.~5]{AtiyahSchmid1977}; $G_1$ is reductive, with centre $Z=\{z\cdot1:|z|=1\}\cong U(1)$, which is \emph{compact}.
Let $G'_1=SU(p',q')=G_1\cap SL_r(\C)$ and $\mu_r=\{\zeta\in\C:\zeta^r=1\}$, so $|\mu_r|=r$.
\begin{enumerate}[label=(\roman*),wide]
\item \emph{Groups.} The multiplication $m\colon Z\times G'_1\to G_1$, $(z,g')\mapsto zg'$, is a surjective homomorphism (for
$g\in G_1$ choose $z\in Z$ with $z^r=\det g$; then $z^{-1}g\in G'_1$) with kernel $\{(\zeta,\zeta^{-1}):\zeta\in\mu_r\}$ (a scalar
$\zeta\cdot1$ lies in $G'_1$ iff $\zeta^r=1$). So $G_1=(Z\times G'_1)/\mu_r$, and in the same way $U(r)=(Z\times SU(r))/\mu_r$.
$G'_1$ is connected and semisimple with finite centre $\mu_r$; its maximal compact subgroup $K'=S(U(p')\times U(q'))$ is connected
and contains the compact Cartan subgroup $T'$ of diagonal matrices of determinant one; its compact dual is $SU(r)$, and
$SU(r)/K'$ is the Grassmannian of $p'$-planes in $\C^r$ (simply connected).
\item \emph{Measures.} Let $dz$ be the Haar measure on $Z$ of total mass $\vol(Z)=|\mu_r|=r$. For Haar measures $dg'$ on $G'_1$ and
$du'$ on $SU(r)$ define $dg$ on $G_1$ and $du$ on $U(r)$ by
\[
\int_{G_1}\phi\,dg=\frac1{|\mu_r|}\int_Z\int_{G'_1}\phi(zg')\,dg'\,dz,\qquad
\int_{U(r)}\phi\,du=\frac1{|\mu_r|}\int_Z\int_{SU(r)}\phi(zu')\,du'\,dz .
\]
These are Haar measures ($m$ is a homomorphism, $dz\otimes dg'$ is invariant, and the fibres of $m$ are the $|\mu_r|$-element cosets of
its kernel), and every Haar measure on $G_1$ (resp.\ $U(r)$) arises from exactly one $dg'$ (resp.\ $du'$). The Lie algebras split as
$\mathfrak g_1=i\R\oplus\mathfrak{su}(p',q')$ and $\mathfrak u(r)=i\R\oplus\mathfrak{su}(r)$; the identification
$\mathfrak k\oplus\mathfrak p\leftrightarrow\mathfrak k\oplus i\mathfrak p$ respects the splittings and is the identity on the centre
$i\R\subset\mathfrak k$. Since $dm$ at the identity is $(X,Y)\mapsto X+Y$, the density of $dg$ (resp.\ $du$) at the identity is
$|\mu_r|^{-1}$ times the product of the densities of $dz$ and $dg'$ (resp.\ $du'$). The \emph{same} factor $\vol(Z)/|\mu_r|$ and the same
$dz$ occur on $G_1$ and on $U(r)$; hence $dg$ and $du$ are compatible if and only if $dg'$ and $du'$ are. Moreover
$\vol(U(r))=|\mu_r|^{-1}\vol(Z)\vol(SU(r))=\vol(SU(r))$. Consequently: for our $dg$ (compatible with mass one on $U(r)$), the
measure $dg'$ on $G'_1$ is compatible with the Haar measure of mass one on $SU(r)$.
\item \emph{Representations.} $Z$ is central and $\pi=\pi_\lambda$ is irreducible, so $\pi(z)=\chi(z)\cdot1$ for a unitary character
$\chi$ of $Z$ (the central character). Every closed $G'_1$-invariant subspace is then $G_1=ZG'_1$-invariant, so $\pi'=\pi|_{G'_1}$ is
irreducible; and $|\langle u',\pi(zg')u\rangle|=|\langle u',\pi'(g')u\rangle|$. By (ii),
\[
\int_{G_1}|\langle u',\pi(g)u\rangle|^2dg=\frac{\vol(Z)}{|\mu_r|}\int_{G'_1}|\langle u',\pi'(g')u\rangle|^2dg'
=\int_{G'_1}|\langle u',\pi'(g')u\rangle|^2dg' .
\]
So $\pi'$ is a discrete series of $G'_1$, and its formal degree for $dg'$ equals $d(\pi)$ for $dg$. As
$Z(\mathfrak g_{1,\C})=S(\C\cdot1)\otimes Z(\mathfrak{sl}_r(\C))$, the infinitesimal character of $\pi'$ is the restriction $\lambda'$ of
$\lambda$ to the trace-zero diagonal matrices, i.e.\ $\lambda'=\lambda-\bar\lambda(1,\dots,1)$ with $\bar\lambda$ the mean of the
entries. The roots $e_i-e_j$ of $G_1$ and $G'_1$ coincide and are orthogonal to $(1,\dots,1)$, so $\langle\lambda',\alpha\rangle=
\langle\lambda,\alpha\rangle$ for every root, and $\rho$ (which has trace zero) is the same for both groups.
\item \emph{Atiyah--Schmid.} Harish-Chandra's formula \cite[Thm.~16, p.~96]{HarishChandra1966}, in the form
\cite[Thm.~(8.1), p.~41]{AtiyahSchmid1977}, applies to $G'_1$ (connected, semisimple, finite centre, acceptable as \cite[\S39, p.~90]{HarishChandra1966} requires, compact Cartan subgroup $T'$)
and its discrete series $\pi'$. Its Haar measure is normalised on pp.~12--13, (3.10)--(3.14), of \cite{AtiyahSchmid1977}: $\vol(K')=1$,
volumes being taken for the Riemannian metrics defined by the Killing form, and the Haar measure on $G'_1$ is renormalised so that the
compact dual symmetric space $SU(r)/K'$ also has volume $1$, the metrics on $G'_1/K'$ and on $SU(r)/K'$ being matched by
$\mathfrak p\leftrightarrow i\mathfrak p$. Near the identity both $G'_1$ and $SU(r)$ are products of $K'$ with the image of
$\mathfrak p$, resp.\ $i\mathfrak p$, so these two conditions say exactly that the measure on $G'_1$ is compatible with the measure
on $SU(r)$ of total mass $\vol(K')\vol(SU(r)/K')=1$, i.e.\ with the $dg'$ of (ii). For this measure the formal degree is
$\prod_{\alpha>0}|\langle\lambda',\alpha\rangle|/\langle\rho,\alpha\rangle$; the product is unchanged if $\lambda'$ is replaced by
$w\lambda'$ for any Weyl group element $w$, so it depends only on the infinitesimal character, and no choice of positive system
enters.
\end{enumerate}
By (iii) and (iv), $d(\pi_\lambda)=\prod_{i<j}|\lambda_i-\lambda_j|/(j-i)$ for $dg$: the positive roots of $U(r)$ are $e_i-e_j$
($i<j$), $\langle\rho,e_i-e_j\rangle=j-i$, and $\prod_{i<j}(j-i)=\prod_{i<r}i!$. This is \eqref{p5:B2a:eq:HC}, and Weyl's
dimension formula identifies it with
$\dim F_{\lambda-\rho}$: by \cite[Satz~6, (41), p.~300]{Weyl1925} the irreducible representation of the unimodular group with highest weight
$m_1\epsilon_1+\dots+m_r\epsilon_r$ (Weyl's $m_1\lambda_1+\dots+m_r\lambda_r$; $m_1\ge\dots\ge m_r$ integers) has dimension $D(l_1,\dots,l_r)/D(r-1,\dots,1,0)$, $l_i=m_i+r-i$, $D$ the difference
product; $F_{\lambda-\rho}$ restricts irreducibly to $SU(r)$ (the centre acts by scalars), and this restriction corresponds, by Weyl's unitarian
restriction (\emph{loc.\ cit.}\ \S5, p.~289; Satz~4, p.~291), to the irreducible representation of the unimodular group with the same highest weight,
that is, with $m_i=(\lambda-\rho)_i-(\lambda-\rho)_r$ for the entries of $\lambda$ in decreasing order (integers, as $\lambda$ and $\rho$ have entries
in the same coset of $\Z$); then $l_i-l_k=\lambda_i-\lambda_k$, because $\rho_i-\rho_k=k-i$, and $D(r-1,\dots,0)=\prod_{i<k}(k-i)$. The hypotheses of the cited theorem hold: $\lambda'$ is regular and
integral for $SU(r)$ because $\lambda$ is a Harish-Chandra parameter of $G_1$ (entries distinct and $\equiv\frac{r-1}2\bmod1$).
For $\varepsilon=(1,\dots,1)$ the formula is Schur orthogonality on the compact group $U(r)$ of mass one, consistent with Weyl's formula.
(The formal proof proves \eqref{p5:B2a:eq:HC} directly in this normalisation.)
\end{proof}

The value \eqref{p5:B2a:eq:HC} is the same number $d_{\lambda_v}$ that enters $\degB=\prod_vd_{\lambda_v}$ in (J3a) and
(J3b) (normalisation table $\mathfrak L$3): in (J3a) it enters through Schur's bound (field \ref{p5:def:besselsystem:schur} below), whose
constant is $\|W\|^2/d_\lambda$ with $d_\lambda$ defined by \eqref{p5:B2a:eq:degree}; in (J3b) through the dimension of
the algebraic forms on the definite inner form, i.e. through $\dim F_{\lambda-\rho}$ (\S\ref{p5:sec:dimension}, where
$F_{\lambda_v-\rho}$ is written $W_{\lambda_v}$). Proposition~\ref{p5:B2a:prop:HC} is the only proof of this identity in Part~V;
\S\ref{p5:sec:dimension} refers to it (Proposition~\ref{p5:B1B4:prop:hc}).

\smallskip\noindent\textbf{(N7) Two constants.} We record for \S\ref{p5:sec:tower} and \S\ref{p5:sec:mainterm}
\[
\pVblTheta=\pi^{(2\varrho+1)k}\,\frac{\pVblvol_k}{\pVblvol_r},\qquad
c_G=\frac{\pVblvol_k}{\pVblvol_r}\cdot\frac{2\pi^k}{(k-1)!}=\frac{\pVblvol_k^2}{\pVblvol_r\,\pVblvol_{k-1}} .
\]

\subsection{The lowest-\texorpdfstring{$K$}{K}-type coefficient}\label{p5:B2a:ss:coefficient}

We use the following facts. Write $L$ for a bound of the entries $|l_i|$ of $l=2\lambda$, and say that $\lambda$ has
\emph{gap} $h$ if $l$ has distinct entries $\equiv r-1\bmod2$ and $|\lambda_i-\lambda_j|\ge h$ whenever
$\varepsilon_i\ne\varepsilon_j$; ``large gap $A$'' means gap $500r^3+A$.

\begin{lemma}[\AnalysisTag{ANA}\enspace facts on $c_\lambda$]\label{p5:B2a:lem:clambda}
Let $\lambda$ have large gap $A\ge10r^5$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c_\lambda$ is continuous (indeed real-analytic), $c_\lambda(1)=1$, $|c_\lambda|\le1$ and
$c_\lambda(g^{-1})=\overline{c_\lambda(g)}$.
\item \emph{Decay.} $|c_\lambda(g)|\le(2/\|g\|)^c$ for every integer $0\le c\le500r^3+A$.
\item \emph{Minimal idempotent.} For $t\in G_1$,
\[
\int_{G_1}\int_{G_1}e_\lambda(a)\,e_\lambda(c)\,\phi(atc)\,da\,dc=c_\lambda(t)\int_{G_1}e_\lambda(c)\,\phi(c)\,dc
\qquad(\phi\in L^\infty(G_1)),
\]
i.e. $e_\lambda\star\delta_t\star e_\lambda=c_\lambda(t)\,e_\lambda$ for the convolution $\star$ of measures on $G_1$;
in particular $e_\lambda\star e_\lambda=e_\lambda$; and $\int_{G_1}e_\lambda(a)\,c_\lambda(ga)\,da=c_\lambda(g)$ for all $g$.
\item \emph{Tail.} If $b\ge2000$ and $r+L+1\le b^4$, then $d_\lambda\int_{G_1}(2/\|g\|)^M\,dg\le b^{50r^2+1}2^M$ for
every integer $M>8r^2$; consequently $d_\lambda\,\mu_{J_1}\{g:\|g\|\le T\}\le T^{9r^2}b^{99r^2}$ for $T\ge1$.
\item \emph{Derivatives.} Let $\pi_\lambda$ be realised as in \eqref{p5:B2a:eq:realisation},
$c_\lambda(g)=\langle v_\lambda,\pi_\lambda(g)v_\lambda\rangle$ with $v_\lambda$ a unit highest-weight vector of the lowest $K$-type. For a word $w=((a_1,b_1),\dots,(a_s,b_s))$ in
pairs of basis indices let $v_w=d\pi_\lambda(E'_{a_1b_1})\cdots d\pi_\lambda(E'_{a_sb_s})v_\lambda$, where
$E'_{ab}=p^{-1}E_{ab}p$ and $d\pi_\lambda$ is extended complex-linearly to $\mathfrak g_\C=M_r(\C)$. Then
$\|v_w\|\le\bigl((r+1)^4(L+r+1+s)\bigr)^s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Continuity and $c_\lambda(1)=1$ are part of the definition (Part~III, Definition~\xref{p3:def:typeform}); the realisation \eqref{p5:B2a:eq:realisation}
with a unit vector gives $|c_\lambda|\le1$ and $c_\lambda(g^{-1})=\overline{c_\lambda(g)}$.

(b) This is Part~III, Proposition~\xref{p3:prop:dsanalytic}(a) (same range $0\le c\le500r^3+A$), proved there in Lemma~\xref{p3:gf:decay}
from Flensted-Jensen's integral formula for $c_\lambda$ (a mean over $K$ of a quotient of products of principal minors, base item (FJ2) of
Lemma~\xref{p3:gf:fj}) by Fischer's inequality for principal minors (Part~III, Lemma~\xref{p3:gf:minorfacts}(e), proved there) applied minor by minor, with $|\det a_g|\ge(\|g\|/2)^2$; (FJ2) is proved in Part~III from Flensted-Jensen's theorem. It transfers to $G_1$ because the transport by $p$ is unitary and preserves
$\|\cdot\|$. For each fixed $\lambda$ a decay of this order, with unspecified constants, is Mili\v ci\'c's
\cite[Part~III, \S3, Thm.~1, p.~84]{Milicic1977}: $|c(x)|\le M\,\Xi(x)^{1+\kappa}(1+\sigma(x))^q$ for every $K$-finite coefficient, $\kappa=\gamma/(r-1)$
with $\gamma$ the gap (for $SU(p,q)$, $k(\alpha)=r-1$); the uniform form $(2/\|g\|)^c$ with constant $1$ is not in Mili\v ci\'c, and it is what is used.

(c) With $c_\lambda(g)=\langle v,\pi(g)v\rangle$, $v=v_\lambda$ \eqref{p5:B2a:eq:realisation}, so that $e_\lambda(g)=d_\lambda\langle\pi(g)v,v\rangle$,
Schur orthogonality
$\int\langle u',\pi(a)u\rangle\overline{\langle w',\pi(a)w\rangle}\,da=d_\lambda^{-1}\langle w,u\rangle\overline{\langle w',u'\rangle}$
(Part~III, Proposition~\xref{p3:prop:dsfacts}(c), proved there through \xref{p3:gf:sutou}(vi) from Schur orthogonality for $SU(p,q)$,
\cite[Prop.~9.6, (9.4), p.~284]{Knapp1986}, \xref{p3:gf:dsparam:facts}(ii)) (hypothesis: $\pi_\lambda$ is a
discrete series, i.e.\ its coefficients are square integrable, which holds by (b) and the integrability in
Proposition~\ref{p5:B2a:prop:HC}) gives, for the density of $e_\lambda\star\delta_t\star e_\lambda$ at $g$,
\begin{align*}
\int e_\lambda(at^{-1})\,e_\lambda(a^{-1}g)\,da&=d_\lambda^2\int\langle\pi(g)v,\pi(a)v\rangle\,
\overline{\langle v,\pi(a)\pi(t^{-1})v\rangle}\,da\\
&=d_\lambda\,\langle\pi(t^{-1})v,v\rangle\,\overline{\langle v,\pi(g)v\rangle}=c_\lambda(t)\,e_\lambda(g).
\end{align*}
(using $e_\lambda(a^{-1}g)=d_\lambda\langle\pi(g)v,\pi(a)v\rangle$ and $\langle\pi(t^{-1})v,v\rangle=\langle v,\pi(t)v\rangle$).
Similarly $\int e_\lambda(a)c_\lambda(ga)\,da=d_\lambda\int\langle\pi(g^{-1})v,\pi(a)v\rangle\overline{\langle v,\pi(a)v\rangle}\,da
=\langle v,v\rangle\overline{\langle v,\pi(g^{-1})v\rangle}=\overline{c_\lambda(g^{-1})}=c_\lambda(g)$.

(d) Let $\delta=(200(r+L+1)^5)^{-1}$. By Part~III, Lemma~\xref{p3:gf:near1} (proved there, from the step bound with $s=0$),
applied with $\beta=r+L+1$, $|c_\lambda(g)-1|\le\frac1{100}$, hence $|c_\lambda(g)|\ge\frac12$, when $\|g-1\|\le\delta$; hence $\mu\{\|g-1\|\le\delta\}\le4\int|c_\lambda|^2=4/d_\lambda$.
The covering bound (Lemma~\ref{p5:B2a:lem:covering}(a), with $D=\delta^{-1}$) gives
$\mu\{\|g\|\le R\}\le(3\delta^{-1}R^2)^{2r^2}\cdot4/d_\lambda$ for $R\ge1$, and integrating $(2/\|g\|)^M$ over the
level sets of $\|g\|\ge1$ gives $d_\lambda\int(2/\|g\|)^M\le8(2000(r+L+1)^6)^{2r^2}2^M\le b^{50r^2+1}2^M$. For the
second claim apply Chebyshev's inequality with $M=9r^2$: on $\{\|g\|\le T\}$ one has $1\le(T/2)^M(2/\|g\|)^M$.

(e) This is Part~III, Lemma~\xref{p3:gf:stepbound}(a) with Remark~\xref{p3:gf:rem:stepV} ($\sigma=\pi_\lambda$, $x=v_\lambda$, $L'=L+r$), proved
there: each matrix unit of norm one raises the $K$-filtration by one step and multiplies the norm by at most
$(r+1)^4(L+r+1+s)$ on step $s$. Its Casimir step uses that $\pi_\lambda$ has infinitesimal character $\lambda$ (for $SU(p,q)$ Part~III, \xref{p3:gf:dsparam:facts}(iii), derived there from Atiyah--Schmid's character formula, whose proof imports Harish-Chandra's theory of invariant eigendistributions; for $U(p,q)$ Part~III, Lemma~\xref{p3:gf:sutou}(v)).
The bound holds for both readings of $d\pi_\lambda(E'_{ab})$ (derivative of the representation of $U(\operatorname{diag}\varepsilon)$ along
$E'_{ab}=p^{-1}E_{ab}p$, or of the transported representation $g\mapsto\pi_\lambda(p^{-1}gp)$ of $G_1=pU(\operatorname{diag}\varepsilon)p^{-1}$ along
$E_{ab}$; they coincide), since $p$ is unitary and $\|E'_{ab}\|=\|E_{ab}\|=1$ (Remark~\xref{p3:gf:rem:stepV}).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace covering]\label{p5:B2a:lem:covering}
Let $S$ be a locally compact group with a right invariant measure $\nu$, finite on compact sets, and $j\colon S\to G_1$
a continuous homomorphism. Let $y\in G_1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $D,R\ge1$ and $K\ge3DR^2$: $\nu\{s:\|j(s)y\|\le R\}\le K^{2r^2}\,\nu\{s:\|j(s)-1\|\le D^{-1}\}$.
\item If $j$ is proper and $c>8r^2$ is an integer, $s\mapsto(2/\|j(s)y\|)^c$ is integrable and
$\int_S(2/\|j(s)y\|)^c\,d\nu(s)\le16^c\,\nu\{s:\|j(s)-1\|\le1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(This is Part~III's Lemma~\xref{p3:gf:covering}, there for $G$; the proof is repeated in the notation of this Part, with the properness hypothesis
of (b) made explicit.)
(a) Let $M$ be a maximal subset of $\{s:\|j(s)y\|\le R\}$ whose images $j(s)y$ are pairwise at operator distance
$\ge\rho:=1/(DR)$. The balls of radius $\rho/2$ about these images are disjoint and lie in the ball of radius
$R+\rho/2$ in $M_r(\C)\cong\R^{2r^2}$, so $|M|\le(1+2R/\rho)^{2r^2}\le(3DR^2)^{2r^2}$. If $\|j(s)y\|\le R$, maximality
gives $t\in M$ with $\|j(s)y-j(t)y\|<\rho$, and then
$\|j(st^{-1})-1\|=\|(j(s)y-j(t)y)(j(t)y)^{-1}\|\le\rho\|j(t)y\|\le D^{-1}$, using $\|g^{-1}\|=\|g\|$ on $G_1$. So
$\{s:\|j(s)y\|\le R\}\subset\bigcup_{t\in M}Bt$ with $B=\{\|j(s)-1\|\le D^{-1}\}$, and right invariance gives the claim.
(b) $\nu(B)<\infty$ by properness ($B=\{\|j(s)-1\|\le1\}$). Put $N(s)=\|j(s)y\|\ge1$. By the layer-cake formula and
(a) with $D=1$, $K=3R^2$,
\begin{align*}
\int_SN^{-c}\,d\nu&=\int_1^\infty cR^{-c-1}\,\nu\{N\le R\}\,dR\le c\,3^{2r^2}\nu(B)\int_1^\infty R^{4r^2-c-1}dR\\
&=\frac{c}{c-4r^2}\,3^{2r^2}\nu(B)\le3^{2r^2+1}\nu(B),
\end{align*}
as $c\ge6r^2$. Hence $\int(2/N)^c\,d\nu\le2^c3^{2r^2+1}\nu(B)\le16^c\nu(B)$.
\end{proof}

\subsection{Bessel functions and Bessel systems}\label{p5:B2a:ss:def}

Let $\tau$ be a continuous unitary representation of $\pVblH=U(k)$ on $\C^I$, $I$ a finite set.

\begin{definition}[Bessel function]\label{p5:B2a:def:besselfn}
A \emph{Bessel function of type $\tau$} is a bounded measurable $F\colon G_1\to\C^I$ with
\[
F(uhy)=\psi(u)\,\tau(h)\,F(y)\qquad(u\in\sfU,\ h\in\pVblH,\ y\in G_1).
\]
\end{definition}

Then $|F|$ is left $\pVblR$-invariant, and the norm of $L^2(\sfU\backslash G_1)$ is defined by (N4). For
$\varphi\in L^1(G_1)$, $y\mapsto\int\varphi(a)F(ya)\,da$ is again a Bessel function of type $\tau$, continuous if
$F$ is bounded.

\begin{definition}[Bessel system]\label{p5:def:besselsystem}
Let $b\ge2$ and $f\ge1$. A \emph{Bessel system with parameters $(b,f)$} at a real place consists of a finite nonempty
set $I$, a continuous unitary representation $\tau$ of $\pVblH=U(k)$ on $\C^I$, two continuous functions
$W,\Wb\colon G_1\to\C^I$ and a real number $d$, such that:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{p5:def:besselsystem:irred} (\emph{irreducible type}) every matrix commuting with all $\tau(h)$ is scalar;
\item\label{p5:def:besselsystem:bessel} (\emph{equivariance}) $W$ and $\Wb$ are Bessel functions of type $\tau$:
$W(uhy)=\psi(u)\tau(h)W(y)$ and $\Wb(uhy)=\psi(u)\tau(h)\Wb(y)$;
\item\label{p5:def:besselsystem:deg} (\emph{degree}) $d>0$;
\item\label{p5:def:besselsystem:norm} (\emph{normalisation}) $W$ is integrable on $\sfU\backslash G_1$,
\[
\int_{\sfU\backslash G_1}|W|^2=|I|\quad\text{exactly},\qquad\int_{\sfU\backslash G_1}|\Wb|^2\le|I| ;
\]
\item\label{p5:def:besselsystem:cut} (\emph{cut}) $\Wb(y)\ne0\Rightarrow\pVblell(y)\le b^{6n+2}$;\quad
$\Wb(y)\ne W(y)\Rightarrow\pVblell(y)>b^{6n+2}/2$;\quad and
\[
\int_{\sfU\backslash G_1}|\Wb-W|^2\le b^{-2r^3f}\,|I| ;
\]
\item\label{p5:def:besselsystem:majorant} (\emph{majorant}) there are a measurable left $\pVblR$-invariant
$A\colon G_1\to[0,\infty]$ and a number $0\le\mathsf a<\infty$ with
$\pVblell_b(y)^{3r^3f}\,|W(y)|\le A(y)$ and $\pVblell_b(y)^{3r^3f}\,|\Wb(y)|\le A(y)$ for all $y$, $A\le\mathsf a$, and
\[
\mathsf a\int_{\sfU\backslash G_1}A\le b^{400r^2}\,|I| ;
\]
\item\label{p5:def:besselsystem:schur} (\emph{Schur bound with derivatives}) for every $P\ge b^5$ there are continuous
functions $V_w\colon G_1\to\C^I$, indexed by finite words $w$ in pairs $(a,b')$ of basis indices of $\C^r$, with
$V_\varnothing=W$, such that each $V_w$ is a Bessel function of type $\tau$; for every $C^1$ curve $\gamma$ in $G_1$
and $t$ with $\gamma'(t)=\gamma(t)X$ ($X\in M_r(\C)$),
$(V_w\circ\gamma)'(t)=\sum_{a,b'}X_{ab'}\,V_{(a,b')w}(\gamma(t))$; and for $|w|\le2n^2$ and every
$\varphi\in L^1(G_1)$,
\[
\int_{\sfU\backslash G_1}\Bigl|\int_{G_1}\varphi(y)\,V_w(gy)\,dy\Bigr|^2d\dot g\ \le\ P^{2|w|}\,\frac{|I|}{d}\,
\int_{G_1}|\varphi|^2 ;
\]
\item\label{p5:def:besselsystem:schurorth} (\emph{Schur orthogonality})
$\displaystyle\int_{G_1}\Bigl|\int_{\sfU\backslash G_1}\langle W(y),W(yg)\rangle\,d\dot y\Bigr|^2dg=\frac{|I|^2}{d}$;
\item\label{p5:def:besselsystem:degsize} (\emph{size of the degree}) $d\,\pVblTheta\le b^{4r^2}$, and
$d\cdot\mu_{J_1}\{g\in G_1:\|g\|\le T\}\le T^{9r^2}b^{99r^2}$ for all $T\ge1$;
\item\label{p5:def:besselsystem:rank} (\emph{size of $b$}) $8r\le b$.
\end{enumerate}
The Bessel system has \emph{type $(\lambda,a)$}, for a Harish-Chandra parameter $\lambda$ of large gap and an integer
$a\ge0$, if moreover:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)},resume]
\item\label{p5:def:besselsystem:type} (\emph{discrete-series type})
(a) $d=d_\lambda$, the formal degree \eqref{p5:B2a:eq:degree}, which equals the Weyl dimension \eqref{p5:B2a:eq:HC};
(b) there is an invertible $A_0$ with $A_0\,\tau(h)=\rho_a(h^{\mathsf T})^{\mathsf T}A_0$ for all $h\in U(k)$, where
$\rho_a$ is the representation of $GL_k$ on the Schur (Weyl) module of highest weight $(a,0,\dots,0)$ in the basis of
Part~III, Definition~\xref{p3:def:algform} (so $|I|=\binom{k+a-1}{a}$); (c) $W*e_\lambda=W$; (d) there are $c\in\R$, $x\in G_1$ and a vector
$v_0\in\C^I$ such that, for every $y$, the integral below converges absolutely and
\[
W(y)=c\int_{\pVblR}c_\lambda(x^{-1}sy)\,\overline{\psi(s)}\,\tau(h_s)^{-1}v_0\,ds .
\]
\end{enumerate}
\end{definition}

\begin{remark}[relation to the formal proof]\label{p5:B2a:rem:lean}
Fields \ref{p5:def:besselsystem:irred}--\ref{p5:def:besselsystem:schur} and \ref{p5:def:besselsystem:rank} are, field
by field, those of the readable edition's Bessel system, and \ref{p5:def:besselsystem:type} is its ``discrete-series
type''. The readable edition has one more field, \emph{local bounds} for $\Wb$ (forms $J_i$ with bottom value
$\le(1+b^{-10})/d$). In \ThisDocument{} the local bounds are a theorem, Theorem~\ref{p5:thm:realband} of
\S\ref{p5:sec:tower}, proved from the fields above through the decay engine (E0)--(E3),
Theorem~\ref{p5:B2b:thm:engine} (the measure comparison $\lambda_*\le1$ is proved there, with equality); the inputs that the edition of the formal proof passes to that theorem and that
are not among its fields are recorded here as \ref{p5:def:besselsystem:schurorth} and
\ref{p5:def:besselsystem:degsize}. Field \ref{p5:def:besselsystem:schurorth} is stated as an equality; \S\ref{p5:sec:tower}
needs only ``$\le$''.
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace orthonormality]\label{p5:B2a:lem:orthonormal}
Let $F$ be a Bessel function of irreducible type $\tau$ on $\C^I$, integrable on $\sfU\backslash G_1$. Then
\[
\int_{\sfU\backslash G_1}F_i(y)\,\overline{F_j(y)}\,d\dot y=\delta_{ij}\,\frac1{|I|}\int_{\sfU\backslash G_1}|F|^2 .
\]
For a Bessel system, the coordinates $W_i$ ($i\in I$) are orthonormal in $L^2(\sfU\backslash G_1)$, and
$\int\Wb_i\overline{\Wb_j}=c^\flat\delta_{ij}$ with $0\le c^\flat\le1$; hence
$\int_{\sfU\backslash G_1}|\langle u,\Wb\rangle|^2\le|u|^2$ for every $u\in\C^I$.
\end{lemma}

\begin{proof}
The integrand $F_i\overline{F_j}$ is left $\sfU$-invariant (the factors $\psi(u)$ cancel) and bounded times
integrable, so the matrix $M_{ij}=\int F_i\overline{F_j}$ is defined. For $h\in\pVblH$, $F(hy)=\tau(h)F(y)$, and
$y\mapsto hy$ preserves $d\dot y$ (conjugation by $h$ preserves $du$, (N3), and $dg$ is left invariant); hence
$\tau(h)M\tau(h)^*=M$. By \ref{p5:def:besselsystem:irred} $M$ is scalar, and its trace is $\int|F|^2$. For $W$ use
\ref{p5:def:besselsystem:norm}. $\Wb$ is integrable because $|\Wb|\le A$ and $\int A<\infty$ by
\ref{p5:def:besselsystem:majorant} (if $\mathsf a=0$ then $A=0$); then $c^\flat=\int|\Wb|^2/|I|\in[0,1]$.
\end{proof}

\subsection{The input from Part III: an explicitly large period}\label{p5:B2a:ss:input}

Let $\lambda=\lambda_v$ be the target parameter at $v$ (Part~III: $\varsigma$ at $v$) for the signs $\varepsilon$ of
$Y_0$, and let $a_v=a$ if $v\in\Phia$ and $a_v=0$ otherwise (the source weight of Part~III has $a_v$ columns of
height~$1$ at $v$). Let $\mu_{\mathrm u}$ be the Harish-Chandra parameter of the representation of $U(k)$ of highest
weight $(a_v,0,\dots,0)$ and $c_{\mathrm u}$ its highest-weight diagonal coefficient on $U(k)$ ($c_{\mathrm u}(1)=1$).
For $x\in G_1$ put
\[
\pVblball_x=\{s\in\pVblR:\|x^{-1}sx-1\|\le1\},\qquad
\pVblPer_x=\int_{\pVblR}c_\lambda(x^{-1}sx)\,\overline{c_{\mathrm u}(h_s)}\,\overline{\psi(s)}\,ds .
\]
$\pVblball_x$ is compact with nonempty interior (conjugation by $x$ is a homeomorphism and $\pVblR$ is closed), so
$0<\int_{\pVblball_x}ds<\infty$.

\begin{lemma}[\AnalysisTag{REP}\enspace explicitly large period; Part~III, Corollary~\xref{p3:cor:periodB}]\label{p5:lem:largeperiod}
Assume:
\begin{enumerate}[label=\textup{($\Pi$\arabic*)}]
\item $\lambda$ is \emph{steep} with respect to $B\ge1$: for a numbering of the indices as
$\{1,\dots,k-1\}\sqcup\{1,\dots,2\varrho+2\}$, the signs are $+$ on the first block and alternate $+,-,+,\dots$ on the
second, and the highest weight $\Lambda=\lambda+\rho-2\rho_c$ of the lowest $K$-type is $0$ on the first block and
strictly decreasing with values in $[-3B,-B]$ on the second;
\item $\mu_{\mathrm u}$ is the parameter of a representation of $U(k)$ (all signs $+$) whose lowest $K$-type, which is its
highest weight, is $a_v\ge0$ at one coordinate and $0$ at the other $k-1$; these other $k-1$ coordinates are identified with the
first block $\{1,\dots,k-1\}$ of ($\Pi$1) (Part~III, Remark~\xref{p3:rem:lp-uses}, takes for $\mu_{\mathrm u}$ the
parameter of highest weight $(a_v,0,\dots,0)$, i.e.\ the $c_{\mathrm u}$ above, with $w=a_v$);
\item $3B+a_v\le b^2$ and $8nr\le b$;
\item $\lambda$ and $\mu_{\mathrm u}$ have the large gap with excess $A$ (gap $\ge500r^3+A$) and entries of $2\lambda$, $2\mu_{\mathrm u}$ bounded by $L$;
with $\beta=b^3$: $10^{12}\le\beta$, $r+k+L\le\beta$ and $10^{30}\bigl((r+k)^2\log\beta\bigr)^3\le A$.
\end{enumerate}
(($\Pi$1)--($\Pi$4) are the four hypotheses of Part~III's Corollary~\xref{p3:cor:periodB}, in the same order; there the doubled
parameters are $l=2\lambda$ and $u=2\mu_{\mathrm u}$, and $w=a_v$.)
Then there is $x\in G_1$ with $\pVblell(x)\le b^{5n}$ and
\[
\int_{\pVblball_x}ds\ \le\ b^{60(r+k)^2}\,\bigl|\pVblPer_x\bigr| .
\]
\end{lemma}

\begin{proof}
Part~III, Corollary~\xref{p3:cor:periodB}, applied with $l=2\lambda$, $u=2\mu_{\mathrm u}$, $w=a_v$ and $\beta=b^3$, gives the period
inequality (Part~III's $\beta^{20(r+k)^2}$ is $b^{60(r+k)^2}$) at a point $x\in G_1$ with $xp\,i_0=(x_1,\dots,x_k)$ and $xp\,v_a=f_{a-1}$
($1\le a\le\varrho+1$; Part~III numbers our frame $f_0,\dots,f_\varrho$ as $f_1,\dots,f_{\varrho+1}$), where $(v,i_0)$ is a stationary position (Part~III,
Lemma~\xref{p3:lem:stationary}) all of whose entries, and those of $\Lambda(l)^cv_1$ ($c\le2\varrho$), have modulus at most
$M_1:=(3B+a_v)^{2\varrho+2}$. These vectors are in the coordinates of $\mathrm{diag}(\varepsilon)$, Part~III's $\varepsilon$-coordinates (the vectors $w_c=p\Lambda(l)^cv_1$ of
the corollary, which are in Part~III's $V_1$-coordinates, i.e.\ include the matrix $p$, and have entries at most $\sqrt r\,M_1$, are not used here). So
Lemma~\ref{p5:B2a:lem:blength} below applies to $x$ with $M=M_1\ge1$ and gives $\pVblell(x)\le8n\sqrt r\,M_1\le8nr\,M_1$. By ($\Pi$3),
$M_1\le(b^2)^{2\varrho+2}=b^{4n}$ and $8nr\le b$; so $\pVblell(x)\le b^{4n+1}\le b^{5n}$. Part~III proves the corollary; its analytic inputs (decay and positivity of $c_\lambda$ near $1$, and the
Gaussian shape: Part~III, Proposition~\xref{p3:prop:dsanalytic}(a),(b),(d)) are proved there, (a) and (d) through the base item
(FJ2), also proved there. That ($\Pi$1) holds for
the target parameter, with $B=\kappa_0(v)$, is Part~III, Lemma~\xref{p3:lem:steepexist}(a), and ($\Pi$2) holds for our $\mu_{\mathrm u}$ by
its definition, as in Part~III, Remark~\xref{p3:rem:lp-uses}.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{LIN}\enspace Bessel length of a point with a bounded dual frame]\label{p5:B2a:lem:blength}
Let $M\ge1$, let $p$ be the matrix of (N6), and let $x\in G_1$ be the point of Part~III, Corollary~\xref{p3:cor:periodB}, for a
stationary position $(v,i_0)$ such that all entries of the vectors $\Lambda(l)^cv_1\in\C^r$ ($0\le c\le2\varrho$; coordinates of
$\mathrm{diag}(\varepsilon)$) have modulus at most $M$. Then $\pVblell(x)\le8n\sqrt r\,M$.
(More generally: let $x\in G_1$, and let $\omega_0,\dots,\omega_{2\varrho}\in\C^r$, in the coordinates of $\mathrm{diag}(\varepsilon)$, have entries of
modulus $\le M$, satisfy $x\,p\,\omega_a=f_a$ for $0\le a\le\varrho$ (frame numbered $f_0,\dots,f_\varrho$ as in \S\ref{p5:B2a:ss:group}; Part~III numbers the same frame $f_1,\dots,f_{\varrho+1}$), and have $\langle \omega_a,\mathrm{diag}(\varepsilon)\omega_b\rangle$ equal to $-1$ for
$a+b=2\varrho$ and $0$ for $a+b<2\varrho$. Then $\pVblell(x)\le8n\sqrt r\,M$. The stationary position provides such $\omega_a$, namely
$\omega_a=\Lambda(l)^av_1$, which is $v_{a+1}$ for $a\le\varrho$.)
\end{lemma}

\begin{proof}
\emph{Conventions.} Vectors of $\C^r$ are columns in the basis $e_1,\dots,e_\varrho,x_1,\dots,x_k,z,e^*_1,\dots,e^*_\varrho$ of
\S\ref{p5:B2a:ss:group}, $\|\cdot\|$ is the Euclidean norm for which this basis is orthonormal, and $h(v,w)=v^*J_1w$. (If one prefers $h$
conjugate-linear in the second variable, replace every value of $h$ below by its complex conjugate; only absolute values and the values
$0,\pm1$ of $h$ occur.) Since $J_1$ is a hermitian involution, it is unitary, so
\begin{equation}\label{p5:gf:bl:cs}
|h(v,w)|=|v^*(J_1w)|\le\|v\|\,\|w\|\qquad(v,w\in\C^r).
\end{equation}
We write $E_b=\langle f_0,\dots,f_{b-1}\rangle$ for $0\le b\le\varrho$ (so $E_b=\langle e_1,\dots,e_b\rangle$, $E_0=0$). We use the
description of the Bessel group by its action on the frame,
\begin{equation}\label{p5:gf:bl:R1}
\pVblR=\{s\in G_1:\ s f_b-f_b\in E_b\ \text{for}\ 0\le b\le\varrho\},
\end{equation}
which is the definition of the real Bessel group in Part~III, Corollary~\xref{p3:cor:periodB} (frame numbered from $1$ there), identified there
with $\pVblH\ltimes\sfU$. For completeness we check the identification with the definition of \S\ref{p5:B2a:ss:group}, where ``block upper
unitriangular for the flag'' is read as: $s E_b=E_b$ and $s$ induces the identity on $E_{b}/E_{b-1}$ ($1\le b\le\varrho$). Elements of $\pVblH$
fix the frame, and elements of $\sfU$ satisfy $se_b\in e_b+E_{b-1}$ and $sz-z\in E_\varrho$ ($z\in E_\varrho^\perp$ and $s$ is trivial on
$E_\varrho^\perp/E_\varrho$); the right side of \eqref{p5:gf:bl:R1} is a group, so it contains $\pVblH\ltimes\sfU$. Conversely let $s$ be in the
right side. Then $sE_\varrho=E_\varrho$, hence $sE_\varrho^\perp=E_\varrho^\perp$, and $s$ induces an isometry $\bar s$ of
$E_\varrho^\perp/E_\varrho$, which $\langle x_1,\dots,x_k,z\rangle$ maps onto isometrically. As $\bar s$ fixes the class of $z$, it preserves the
class of $z^\perp\cap\langle x_1,\dots,x_k,z\rangle=\langle x_1,\dots,x_k\rangle$ and acts there by some $h\in U(k)=\pVblH$. Then $u=h^{-1}s$
still satisfies $ue_b\in e_b+E_{b-1}$ (as $h$ fixes the $e_b$) and induces the identity on $E_\varrho^\perp/E_\varrho$; so $u\in\sfU$ and
$s=hu\in\pVblH\ltimes\sfU$.

\smallskip\noindent\textbf{Step 1 (a norm bound from the frame and the dual columns).} \emph{Let $M'\ge1$ and $T\in G_1$ be such that
$\|Tf_a\|\le M'$ for $0\le a\le\varrho$ and $\|Te^*_b\|\le M'$ for $1\le b\le\varrho$. Then $\|T\|\le1+(4\varrho+2)M'$, and
$\|T\|+1\le4nM'$.}

The columns of $J_1$ are $J_1e_b=e^*_b$, $J_1e^*_b=e_b$, $J_1x_i=x_i$, $J_1z=-z$. Hence the columns of $T(1-J_1)$ are
$T(e_b-e^*_b)$, $T(e^*_b-e_b)$ (each of length $\le2M'$), $0$ at the $x_i$, and $2Tz$ (length $\le2M'$). The operator norm of a matrix is at most
the sum of the lengths of its columns (by the triangle inequality applied to $Bv=\sum_jv_jBe_j$ and $|v_j|\le\|v\|$), so
$\|T(1-J_1)\|\le(4\varrho+2)M'$. Since $T\in G_1$, $T^{-1}=J_1T^*J_1$, so $TJ_1T^*J_1=1$ and $TJ_1T^*=J_1$. Therefore
\[
TT^*=TJ_1T^*+T(1-J_1)T^*=J_1+T(1-J_1)T^*,
\]
and, with $\|TT^*\|=\|T\|^2=\|T^*\|^2$ and $\|J_1\|=1$,
$\|T\|^2\le1+(4\varrho+2)M'\|T\|$. Dividing by $\|T\|\ge1$ (\S\ref{p5:B2a:ss:group}) gives $\|T\|\le\|T\|^{-1}+(4\varrho+2)M'\le1+(4\varrho+2)M'$, and
$\|T\|+1\le2+(4\varrho+2)M'\le(4\varrho+4)M'=4nM'$ as $M'\ge1$.

\smallskip\noindent\textbf{Step 2 (Gram--Schmidt for the moved frame).} Let $x\in G_1$ and $F_a=x^{-1}f_a$ ($0\le a\le\varrho$). These vectors
are linearly independent, and Euclidean Gram--Schmidt gives pairwise orthogonal vectors $o_0,\dots,o_\varrho$ with
\[
o_a=F_a-\sum_{b<a}c_{ab}F_b\qquad(c_{ab}\in\C),\qquad o_a\perp F_b\ (b<a),
\]
namely $o_a$ is $F_a$ minus its orthogonal projection on $\langle F_0,\dots,F_{a-1}\rangle$. Consequently:
\begin{enumerate}[label=(\roman*)]
\item $\|o_a\|\le\|F_a\|$ (Pythagoras), and $o_a\ne0$;
\item $o_a=x^{-1}g_a$ with $g_a:=f_a-\sum_{b<a}c_{ab}f_b\in f_a+E_a$;
\item $h(o_a,o_b)=h(g_a,g_b)=h(f_a,f_b)$, i.e.\ $h(o_a,o_b)=0$ unless $a=b=\varrho$, and $h(o_\varrho,o_\varrho)=-1$. (Indeed $x^{-1}$ is an
isometry; $g_a\in E_\varrho$ for $a<\varrho$, and $E_\varrho$ is isotropic and orthogonal to $z$; $g_\varrho\in z+E_\varrho$.)
\end{enumerate}

\smallskip\noindent\textbf{Step 3 (completion to a standard basis).} For $0\le a<\varrho$ put $\delta_a=\|o_a\|^{-2}J_1o_a$. Since $J_1^2=1$
and $J_1$ is hermitian, for $0\le a,a'<\varrho$ and $0\le b\le\varrho$
\[
h(o_b,\delta_a)=\frac{o_b^*o_a}{\|o_a\|^2}=\delta_{ab},\qquad h(\delta_{a'},\delta_a)=\frac{(J_1o_{a'})^*o_a}{\|o_{a'}\|^2\|o_a\|^2}
=\frac{h(o_{a'},o_a)}{\|o_{a'}\|^2\|o_a\|^2}=0,
\]
by the Euclidean orthogonality of the $o$'s and by (iii); and $\|\delta_a\|=\|o_a\|^{-1}$. So the $2\varrho+1$ vectors
$o_0,\dots,o_{\varrho-1},o_\varrho,\delta_0,\dots,\delta_{\varrho-1}$ have, for $h$, the Gram matrix of $e_1,\dots,e_\varrho,z,e^*_1,\dots,e^*_\varrho$,
which is invertible. Hence they are linearly independent, their span $P$ is nondegenerate, $\C^r=P\oplus P^\perp$, and $h$ has signature
$(\varrho,\varrho+1)$ on $P$. As $h$ has signature $(k+\varrho,\varrho+1)$ on $\C^r$ (that of $J_1$), the law of inertia gives signature $(k,0)$ on
$P^\perp$: $h$ is positive definite there, and $P^\perp$ has an $h$-orthonormal basis $\xi_1,\dots,\xi_k$. Let $T$ be the matrix with
\[
Te_{a+1}=o_a,\quad Tx_i=\xi_i,\quad Tz=o_\varrho,\quad Te^*_{a+1}=\delta_a\qquad(0\le a<\varrho,\ 1\le i\le k).
\]
The $h$-Gram matrix of its columns is $J_1$, i.e.\ $T^*J_1T=J_1$; so $T\in G_1$.

\smallskip\noindent\textbf{Step 4 (the correcting element).} Put $s=xT\in G_1$. Then $sf_a=xo_a=g_a\in f_a+E_a$ by (ii), so $s\in\pVblR$ by
\eqref{p5:gf:bl:R1}, and so is $s^{-1}$. By the definition of $\pVblell$ and $\|g^{-1}\|=\|g\|$ on $G_1$,
\[
\pVblell(x)\le\|s^{-1}x\|+1=\|T^{-1}\|+1=\|T\|+1 .
\]
Hence, by Step 1, for every $x\in G_1$ and every $M'\ge1$:
\begin{equation}\label{p5:gf:bl:GS}
\text{if }\ M'^{-1}\le\|o_a\|\le M'\ \ (0\le a\le\varrho),\ \text{ then }\ \pVblell(x)\le4nM' ,
\end{equation}
because the columns of $T$ at the frame are the $o_a$ and those at the $e^*_{a+1}$ are the $\delta_a$, of length $\|o_a\|^{-1}\le M'$.

\smallskip\noindent\textbf{Step 5 (the hypotheses of the general form).} Let $x,\omega_0,\dots,\omega_{2\varrho}$ be as in the general form and
$V_a=p\,\omega_a$. As $p$ is unitary, $\|V_a\|=\|\omega_a\|\le\sqrt r\,M$ (each $\omega_a$ has $r$ entries of modulus $\le M$), and as
$p^*J_1p=\operatorname{diag}(\varepsilon)$ ((N6)), $h(V_a,V_b)=\omega_a^*\operatorname{diag}(\varepsilon)\,\omega_b$, which is $-1$ for $a+b=2\varrho$
and $0$ for $a+b<2\varrho$. From $xp\,\omega_a=f_a$ we get $F_a=x^{-1}f_a=V_a$ for $a\le\varrho$. Now fix $a\le\varrho$. By (i),
$\|o_a\|\le\|V_a\|\le\sqrt r\,M$. With $a'=2\varrho-a$ (so $\varrho\le a'\le2\varrho$),
\[
h(V_{a'},o_a)=h(V_{a'},V_a)-\sum_{b<a}c_{ab}\,h(V_{a'},V_b)=-1 ,
\]
since $a'+a=2\varrho$ and $a'+b<2\varrho$ for $b<a$. By \eqref{p5:gf:bl:cs}, $1\le\|V_{a'}\|\,\|o_a\|\le\sqrt r\,M\,\|o_a\|$. So
$(\sqrt r\,M)^{-1}\le\|o_a\|\le\sqrt r\,M$ for all $a\le\varrho$, and \eqref{p5:gf:bl:GS} with $M'=\sqrt r\,M\ge1$ gives
\[
\pVblell(x)\le4n\sqrt r\,M\le8n\sqrt r\,M .
\]
This proves the general form.

\smallskip\noindent\textbf{Step 6 (the main form).} Let $x$ and the stationary position $(v,i_0)$ be those of Part~III,
Corollary~\xref{p3:cor:periodB}, and $\omega_a=\Lambda(l)^av_1$ ($0\le a\le2\varrho$); by hypothesis their entries have modulus $\le M$. That
corollary states, for $w_c=p\,\omega_c$: $w_c=x^{-1}f_{c+1}$ for $c\le\varrho$ in its numbering of the frame, which is $x^{-1}f_c$ in ours, i.e.\
$xp\,\omega_a=f_a$ for $a\le\varrho$; and $h(w_b,w_c)=0$ for $b+c<2\varrho$, $=-1$ for $b+c=2\varrho$, which is the pairing hypothesis since
$h(p\,\omega_b,p\,\omega_c)=\omega_b^*\operatorname{diag}(\varepsilon)\,\omega_c$. So the general form applies and $\pVblell(x)\le8n\sqrt r\,M$.

\smallskip\noindent\emph{Remarks.} (1) The degenerate case $\varrho=0$ is included: the frame is $z$ alone, there are no $\delta_a$, $T$ has
columns $\xi_1,\dots,\xi_k,o_0$, and Step 1 reads $\|T\|\le1+2M'$. (2) Steps 2--4 prove one direction of the comparison of $\pVblell$ with
the lengths of the Gram--Schmidt vectors mentioned after Definition~\ref{p5:B2a:def:length}; the other direction is not used here.
(3) The argument (Gram--Schmidt reduction modulo a unipotent group, then a norm bound from a reduced basis) is the pattern of
reduction theory and Siegel sets (Siegel; Borel, \emph{Introduction aux groupes arithm\'etiques}).
What is changed here: the group is the Bessel subgroup $\pVblR$ of a parabolic of $U(k+\varrho,\varrho+1)$ rather than a minimal parabolic, the
input is a frame with a bounded triangular dual system, and the constant $4n\sqrt r\,M$ is explicit. The proof above is self-contained and uses
no source.
 \end{proof}

\subsection{The Bessel average}\label{p5:B2a:ss:average}

Let $\lambda$ have large gap $A\ge10r^5$, $\tau$ a continuous unitary representation of $U(k)$ on $\C^I$, $v_0\in\C^I$
a unit vector and $x\in G_1$. Define
\begin{equation}\label{p5:B2a:eq:average}
W_x(y)=\int_{\pVblR}c_\lambda(x^{-1}sy)\,\overline{\psi(s)}\,\tau(h_s)^{-1}v_0\,ds .
\end{equation}

\begin{proposition}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace the Bessel average]\label{p5:B2a:prop:average}
The averaged period has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The integral \eqref{p5:B2a:eq:average} converges absolutely, and $|W_x(y)|\le
\int_{\pVblR}(2/\|x^{-1}sy\|)^{9r^2}ds\le16^{9r^2}\int_{\pVblball_x}ds$.
\item $W_x$ is a continuous Bessel function of type $\tau$, and $W_x*e_\lambda=W_x$.
\item $W_x$ is integrable on $\sfU\backslash G_1$: $\int_{\sfU\backslash G_1}|W_x|\le\int_{G_1}|c_\lambda|<\infty$.
\item $d_\lambda\int_{\sfU\backslash G_1}|W_x|^2=\langle W_x(x),v_0\rangle$ \emph{(the norm is a period)}. If
$\langle v_0,\tau(h)v_0\rangle=c_{\mathrm u}(h)$ for all $h$, then $\pVblPer_x=d_\lambda\int_{\sfU\backslash G_1}|W_x|^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The integrand has norm $|c_\lambda(x^{-1}sy)|\le(2/\|x^{-1}sy\|)^{9r^2}$ by
Lemma~\ref{p5:B2a:lem:clambda}(b) ($9r^2\le500r^3$). Apply Lemma~\ref{p5:B2a:lem:covering}(b) to $S=\pVblR$,
$j(s)=x^{-1}sx$ (proper, since $\pVblR$ is closed and conjugation is a homeomorphism) and the point $x^{-1}y$.

(b) Continuity: the integrand is continuous in $(y,s)$ and dominated locally uniformly in $y$ (by (a) with $y$ in a
compact set). For $t\in\pVblR$ substitute $s\mapsto st^{-1}$ (right invariance of $ds$):
$W_x(ty)=\int c_\lambda(x^{-1}sy)\,\overline{\psi(st^{-1})}\,\tau(h_{st^{-1}})^{-1}v_0\,ds=\psi(t)\tau(h_t)W_x(y)$,
since $\psi$ is a character and $h_{st^{-1}}=h_sh_t^{-1}$. For $t=u\in\sfU$ this is $\psi(u)W_x(y)$, for $t=h$ it is
$\tau(h)W_x(y)$. Reproduction: by the last identity of Lemma~\ref{p5:B2a:lem:clambda}(c),
$\int e_\lambda(a)c_\lambda(x^{-1}sya)\,da=c_\lambda(x^{-1}sy)$; insert this in \eqref{p5:B2a:eq:average} and use
Fubini (justified by (a), applied at the points $ya$, and the integrability of $e_\lambda$).

(c) By Lemma~\ref{p5:B2a:lem:unfoldR},
$\int_{\sfU\backslash G_1}\int_{\pVblR}|c_\lambda(x^{-1}sy)|\,ds\,d\dot y=\int_{G_1}|c_\lambda(x^{-1}g)|\,dg=\int|c_\lambda|$.

(d) Let $\Phi(g)=\overline{e_\lambda(x^{-1}g)}\,\langle W_x(g),v_0\rangle$, an integrable function on $G_1$. For $s\in\pVblR$,
$\langle W_x(sy),v_0\rangle=\langle W_x(y),\overline{\psi(s)}\tau(h_s)^{-1}v_0\rangle$ by (b) (the inner product is conjugate-linear in the
first variable and $\tau$ is unitary), so, as $\overline{e_\lambda}=d_\lambda c_\lambda$,
\[
\int_{\pVblR}\Phi(sy)\,ds=d_\lambda\Bigl\langle W_x(y),\,\int_{\pVblR}c_\lambda(x^{-1}sy)\overline{\psi(s)}\tau(h_s)^{-1}v_0\,ds
\Bigr\rangle=d_\lambda|W_x(y)|^2 .
\]
Integrating over $\sfU\backslash G_1$ and unfolding (Lemma~\ref{p5:B2a:lem:unfoldR} with $x=1$), then substituting
$g=xa$: $d_\lambda\int|W_x|^2=\int_{G_1}\Phi(g)\,dg=\int_{G_1}\overline{e_\lambda(a)}\langle W_x(xa),v_0\rangle\,da
=\langle(W_x*e_\lambda)(x),v_0\rangle=\langle W_x(x),v_0\rangle$ by (b).
Finally, if $\langle v_0,\tau(h)v_0\rangle=c_{\mathrm u}(h)$, then $\langle v_0,\tau(h_s)^{-1}v_0\rangle=c_{\mathrm u}(h_s^{-1})=\overline{c_{\mathrm u}(h_s)}$,
so $\langle v_0,W_x(x)\rangle=\pVblPer_x$ and $\langle W_x(x),v_0\rangle=\overline{\pVblPer_x}$; as the left side of (d) is real and $\ge0$,
$\pVblPer_x=d_\lambda\|W_x\|^2$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Schur]\label{p5:B2a:prop:schur}
Let $F$ be a Bessel function of type $\tau$, integrable on $\sfU\backslash G_1$, with $F*e_\lambda=F$, where $\lambda$
has large gap $A\ge10r^5$ and $|l_i|\le L$. Write $\|F\|^2=\int_{\sfU\backslash G_1}|F|^2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int_{\sfU\backslash G_1}\langle F(y),F(yg)\rangle\,d\dot y=c_\lambda(g)\,\|F\|^2$ for all $g$; hence
$\int_{G_1}\bigl|\int_{\sfU\backslash G_1}\langle F(y),F(yg)\rangle d\dot y\bigr|^2dg=\|F\|^4/d_\lambda$.
\item For $\varphi\in L^1\cap L^2(G_1)$: $\int_{\sfU\backslash G_1}\bigl|\int\varphi(y)F(gy)\,dy\bigr|^2d\dot g\le
\frac{\|F\|^2}{d_\lambda}\int|\varphi|^2$.
\item $F$ has continuous right derivatives $V_w$ of all orders (along the complexified matrix units, as in
\ref{p5:def:besselsystem:schur}), each a Bessel function of type $\tau$, and for $P\ge(r+1)^4(L+r+1+2n^2)$ and $|w|\le2n^2$:
$\int_{\sfU\backslash G_1}\bigl|\int\varphi(y)V_w(gy)\,dy\bigr|^2\le P^{2|w|}\frac{\|F\|^2}{d_\lambda}\int|\varphi|^2$.
\end{enumerate}
\end{proposition}

(Inner products are conjugate-linear in the first variable, as everywhere in this Part; this is also the convention of the formal
proof.)

\begin{proof}
Let $\mathcal H$ be the Hilbert space of measurable $F'\colon G_1\to\C^I$ with $F'(uy)=\psi(u)F'(y)$ and
$\int_{\sfU\backslash G_1}|F'|^2<\infty$, with right translation $R(g)F'(y)=F'(yg)$; $R$ is a unitary representation
because $d\dot y$ is right invariant, and $R(\xi)=\int\xi(a)R(a)\,da$ is defined for $\xi\in L^1(G_1)$, with
$R(\xi)F'=F'*\xi$ and $R(\xi_1)R(\xi_2)=R(\xi_1\star\xi_2)$, $R(\xi)^*=R(\xi^*)$,
$\xi^*(a)=\overline{\xi(a^{-1})}$. Our $F$ lies in $\mathcal H$ (bounded and integrable). Put
$E=R(e_\lambda)$; then $e_\lambda^*=e_\lambda$ (Lemma~\ref{p5:B2a:lem:clambda}(a)), so $E^*=E$, and $EF=F$.

(a) By Lemma~\ref{p5:B2a:lem:clambda}(c), $ER(t)E=R(e_\lambda\star\delta_t\star e_\lambda)=c_\lambda(t)E$. Hence
$\langle F,R(t)F\rangle_{\mathcal H}=\langle EF,R(t)EF\rangle=\langle F,ER(t)EF\rangle=c_\lambda(t)\|F\|^2$. The integral in
(a) is $\langle F,R(g)F\rangle_{\mathcal H}=c_\lambda(g)\|F\|^2$. Integrate $|\cdot|^2$ and use \eqref{p5:B2a:eq:degree}.

(b) If $F=0$, (b) is trivial; let $F\ne0$. By (a), the closed span $\mathcal H_F$ of $R(G_1)F$ is a cyclic representation whose cyclic vector $F$ has the
coefficient $\langle F,R(t)F\rangle=\|F\|^2c_\lambda(t)$, and $c_\lambda$ is the diagonal coefficient of the unit vector $v_\lambda$ of $\pi_\lambda$
(\eqref{p5:B2a:eq:realisation}). Hence there is a unitary equivalence $T\colon\pi_\lambda\to\mathcal H_F$ with $T(\|F\|v_\lambda)=F$: on finite sums put
$T(\sum_ic_i\pi_\lambda(t_i)\|F\|v_\lambda)=\sum_ic_iR(t_i)F$; as $\langle\pi_\lambda(s)\|F\|v_\lambda,\pi_\lambda(t)\|F\|v_\lambda\rangle=\|F\|^2c_\lambda(s^{-1}t)=\langle R(s)F,R(t)F\rangle$,
$T$ is well defined and isometric, so it extends to an isometry from the closed span of $\pi_\lambda(G_1)v_\lambda$, which is $\pi_\lambda$ ($\pi_\lambda$ is
irreducible), onto $\mathcal H_F$ (its image is closed and contains $R(G_1)F$), and it intertwines $\pi_\lambda$ with $R$. Then $\int\varphi(y)F(gy)\,dy=(R(\varphi)F)(g)$ and
$\|R(\varphi)F\|=\|F\|\,\|\pi_\lambda(\varphi)v_\lambda\|$. For any unit vectors $u,v'$ of $\pi_\lambda$,
$|\langle u,\pi_\lambda(\varphi)v'\rangle|=|\int\varphi(a)\langle u,\pi_\lambda(a)v'\rangle da|\le\|\varphi\|_2\,
(\int|\langle u,\pi_\lambda(a)v'\rangle|^2da)^{1/2}=\|\varphi\|_2\,d_\lambda^{-1/2}$ by Schur orthogonality. Hence
$\|\pi_\lambda(\varphi)v'\|\le\|v'\|\,\|\varphi\|_2/\sqrt{d_\lambda}$ for every $v'$, and (b) follows.

(c) We use the following decay of the $K$-finite coefficients that occur:
\begin{itemize}
\item[(K)] for every word $w$ there is $C_w<\infty$ with
$|\langle v_\lambda,\pi_\lambda(g)v_w\rangle|\le C_w\,(2/\|g\|)^{9r^2}$ for all $g\in G_1$.
\end{itemize}
\noindent\emph{Proof of (K).} On $U(\operatorname{diag}\varepsilon)$, $v_w=d\pi_\lambda(E'_{a_1b_1})\cdots
d\pi_\lambda(E'_{a_sb_s})v$ with $E'_{ab}\in M_r(\C)$ is a vector of the module generated by $v=v_\lambda$, and the coefficient in (K) is
$g\mapsto\langle v,\pi_\lambda(p^{-1}gp)v_w\rangle$ with $\|p^{-1}gp\|=\|g\|$ ($p$ unitary, Lemma~\ref{p5:B2a:lem:clambda}(e) and the proof of (b)). The gap of $\lambda$ is at least $500r^3+A$ (hypothesis of the proposition)
and $9r^2\le500r^3+A$, so (K) is Part~III, Lemma~\xref{p3:gf:kfin}(b) with $u'=v$, $u=v_w$ and $c=9r^2$. Only the finiteness of $C_w$ is used.
(That lemma is proved from the decay of $c_\lambda$, Lemma~\ref{p5:B2a:lem:clambda}(b), by writing $v_w=\pi(\psi_w)v$ with $\psi_w$ smooth of
compact support; the formal proof uses the same smearing argument in its construction of derivative kernels.)
Given (K), write $v=v_\lambda$. By $F=F*e_\lambda$ and \eqref{p5:B2a:eq:realisation}, $e_\lambda(y^{-1}a)=d_\lambda\langle\pi(a)v,\pi(y)v\rangle$
and
\[
F(y)=d_\lambda\int_{G_1}F(a)\,\langle\pi(a)v,\pi(y)v\rangle\,da .
\]
By Part~III, Lemma~\xref{p3:gf:kfin}(a), $v=\pi(\psi_0)v$ with $\psi_0$ smooth of compact support, so $v$ is a smooth vector, and $y\mapsto\langle\pi(a)v,\pi(y)v\rangle$ has right derivatives
$\langle\pi(a)v,\pi(y)v_w\rangle$, obeying the chain rule of \ref{p5:def:besselsystem:schur} ($d\pi_\lambda$ extended complex-linearly).
For $y$ in a compact set $Y$ and $\omega$ in a compact neighbourhood $\Omega$ of $1$,
$|\langle\pi(a)v,\pi(y\omega)v_w\rangle|=|\langle v,\pi(a^{-1}y\omega)v_w\rangle|\le C_w(2\|y\|\|\omega\|/\|a\|)^{9r^2}$ by (K), since
$\|a\|=\|a^{-1}\|\le\|a^{-1}y\omega\|\,\|\omega\|\,\|y\|$ ($\|g^{-1}\|=\|g\|$ on $G_1$); the right side is integrable in $a$ by
Lemma~\ref{p5:B2a:lem:covering}(b), uniformly on $Y\times\Omega$. As $F$ is bounded, differentiation under the integral sign is
justified, so $F$ is smooth with right derivatives
\[
V_w(y)=d_\lambda\int_{G_1}F(a)\,\langle\pi(a)v,\pi(y)v_w\rangle\,da=d_\lambda\int_{G_1}F(ya)\,\langle v,\pi(a^{-1})v_w\rangle\,da ,
\]
(substitute $a\mapsto ya$), which are continuous and bounded: $|V_w|\le d_\lambda\|F\|_\infty C_w\int_{G_1}(2/\|a\|)^{9r^2}da<\infty$.
They are Bessel functions of type $\tau$ (by the second formula and the equivariance of $F$) and satisfy the chain rule.
In $\mathcal H_F$, $F=T(\|F\|v)$ is a smooth vector of $R$, and its derivatives in $\mathcal H_F$ are $dR(X)T(\|F\|v)=T(\|F\|\,d\pi(X)v)$;
the difference quotients $(R(e^{tX})F-F)/t$ converge in $L^2(\sfU\backslash G_1)$ to the former and pointwise to the right derivative,
so the two agree almost everywhere. By induction on $|w|$, $V_w=T(\|F\|v_w)$ in $\mathcal H_F$, in the notation of
Lemma~\ref{p5:B2a:lem:clambda}(e). By the argument of (b) with $v'=v_w$,
$\|R(\varphi)V_w\|\le\|F\|\,\|v_w\|\,\|\varphi\|_2/\sqrt{d_\lambda}$, and $\|v_w\|\le((r+1)^4(L+r+1+|w|))^{|w|}\le P^{|w|}$.
\end{proof}

\subsection{Existence of Bessel systems}\label{p5:B2a:ss:existence}

We now fix $v\in\Phi$, the target parameter $\lambda=\lambda_v$, the signs $\varepsilon$ of $Y_0$ at $v$, the frame
$p$ of (N6), and $a_v\in\{0,a\}$ as in \S\ref{p5:B2a:ss:input}. We use the following inequalities, in which
$L=3a$ and $B=\kappa_0(v)$:
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item\label{p5:B2a:H1} $\lambda$ has large gap $r^7$, and $|l_i|\le L$; $\lambda$ is steep with respect to $B\ge1$
as in ($\Pi$1);
\item\label{p5:B2a:H2} $3B+a_v\le b^2$, $a_v\le a$, $k\le a+1$, $k+a\le b^2$, $L\le b^2$;
\item\label{p5:B2a:H3} $b\ge10^4$, $8nr\le b$, $r\ge100$, $r+L+1\le b^4$, $r+k+L\le b^3$,
$(r+1)^4(L+r+1+2n^2)\le b^5$, $(2\varrho+1)k\le r^2$, $\pi\le b$, $r\le b$;
\item\label{p5:B2a:H4} $10^{30}\bigl((r+k)^2\log b^3\bigr)^3\le r^7$ and $3r^3f\le r^7$.
\end{enumerate}

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}]\label{p5:B2a:lem:Hholds}
For the admissible data of Part~II, \ref{p5:B2a:H1}--\ref{p5:B2a:H4} hold at every $v\in\Phi$.
\end{lemma}

\begin{proof}
Steepness with $B=\kappa_0(v)$ is Part~III, Lemma~\xref{p3:lem:steepexist}(a), which uses
$\kappa(\tau)\ge\Delta^2$ from Part~II, Lemma~\xref{lem:data-basic}(g); the same lemma gives gap
$\Delta=2r^8$ between entries of $\varsigma$ of opposite sign, and $2r^8\ge500r^3+r^7$ since $r\ge100$. The remaining inequalities are
items of Proposition~\ref{p5:prop:admissible}: $|l_i|\le3a=L$ and $3\kappa_0(v)+a_v\le3\kappa_0(v)+a\le b^2$ are in (F2$'$);
\ref{p5:B2a:H2}: $a_v\le a$ by definition, $k\le a+1$, $k+a\le b^2$ and $3a\le b^2$ are in (F2$'$);
\ref{p5:B2a:H3}: $b\ge10^4$, $8nr\le b$, $r\le b$, $\pi\le b$, $r+3a+1\le b^4$, $r+k+3a\le b^3$ and
$(r+1)^4(3a+r+1+2n^2)\le b^5$ are in (F2$'$), and $r\ge100$, $(2\varrho+1)k\le r^2$ are in (F1$'$);
\ref{p5:B2a:H4}: $10^{30}((r+k)^2\log b^3)^3\le r^7$ is in (F2$'$), and $3r^3f\le r^7$ is $f\le r^4/3$, in (F1$'$).
\end{proof}

\begin{theorem}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace Bessel systems at the real places]\label{p5:thm:besselexist}
Assume \ref{p5:B2a:H1}--\ref{p5:B2a:H4} at $v$. There is a Bessel system $(I_v,\tau_v,W_v,\Wb_v,d)$ with parameters
$(b,f)$ (Definition~\ref{p5:def:besselsystem}) of type $(\lambda_v,a_v)$. In particular $d=d_{\lambda_v}$ is the
Weyl dimension \eqref{p5:B2a:eq:HC}, $\int_{\sfU\backslash G_1}|W_v|^2=|I_v|$, Schur's bound holds with
$|I_v|/d_{\lambda_v}$, $\|\Wb_v-W_v\|^2\le b^{-2r^3f}|I_v|$, and
\[
|I_v|=\binom{k+a_v-1}{a_v}\le(k+a_v)^k\le(k+a)^k\le b^{2k}.
\]
Consequently $|\Jc|=\prod_v|I_v|\le(k+a)^{kf}\le b^{2kf}$, which is the first inequality of (F6), and, with $(k-1)!\le k^k$ and
$(k+a)k\le b^{5/4}$ ((F2$'$)),
\[
|\Jc|\,\bigl((k-1)!\bigr)^f\le\bigl((k+a)k\bigr)^{kf}\le b^{5kf/4},
\]
which is the input to (F5) in Proposition~\ref{p5:prop:admissible}.
\end{theorem}

\begin{proof}
\emph{Step 0: the type.} Let $\rho_{a_v}$ be the representation of $GL_k(\C)$ on the Schur module of highest weight
$(a_v,0,\dots,0)$ (Part~III, Definition~\xref{p3:def:S}(a)), with its positive definite invariant Gram form $\Gamma$ for $U(k)$ (Part~III,
Definition~\xref{p3:def:algform}: the rational Gram matrix of the Weyl module). Write $\Gamma=B_0^*B_0$ and put $\tau(h)=B_0\,\rho_{a_v}(h)\,B_0^{-1}$; then $\tau$ is
a continuous unitary representation of $U(k)$ on $\C^I$, $I$ the index set of the basis of the Schur module, and it
is irreducible (Schur's lemma for the irreducible $\rho_{a_v}$). Since the Gram form intertwines $\rho_{a_v}(h)$ with
$\rho_{a_v}(h^{\mathsf T})^{\mathsf T}$ (adjointness of the Schur matrices), \ref{p5:def:besselsystem:type}(b) holds
with $A_0=B_0^*$. Let $v_0=B_0x_{\mathrm{hw}}$ with $x_{\mathrm{hw}}$ the highest-weight vector of the Schur module,
normalised so that $\langle v_0,v_0\rangle=1$; then $\langle v_0,\tau(h)v_0\rangle$ is the highest-weight diagonal
coefficient of $\rho_{a_v}$, i.e.\ $c_{\mathrm u}(h)$ (both are the product of principal minors of $h$ attached to
the weight). The basis of the Schur module of a one-row weight is in
bijection with the monomials of degree $a_v$ in $k$ variables, so
$|I|=\binom{k+a_v-1}{a_v}\le\binom{k+a_v}{k}\le(k+a_v)^k\le(k+a)^k\le(b^2)^k$ by \ref{p5:B2a:H2}; the product bound
$|\Jc|((k-1)!)^f\le b^{5kf/4}$ of the statement follows by multiplying over $v\in\Phi$.

\emph{Step 1: the point.} The hypotheses ($\Pi$1)--($\Pi$4) of Lemma~\ref{p5:lem:largeperiod} hold with $A=r^7$ and $L=3a$:
($\Pi$1) is \ref{p5:B2a:H1}; ($\Pi$2) holds by the choice of $\mu_{\mathrm u}$ (\S\ref{p5:B2a:ss:input}); ($\Pi$3) is $3B+a_v\le b^2$
(\ref{p5:B2a:H2}) and $8nr\le b$ (\ref{p5:B2a:H3}); in ($\Pi$4), $\lambda$ has large gap $r^7$ and $|l_i|\le L$ by \ref{p5:B2a:H1}, the
entries of $2\mu_{\mathrm u}=2((a_v,0,\dots,0)+\rho_k)$ are bounded by $2a_v+k-1\le2a+a=L$ because $k\le a+1$ (\ref{p5:B2a:H2}),
$\mu_{\mathrm u}$ has the large gap with excess $A$ vacuously (all signs are $+$), $\beta=b^3\ge10^{12}$ because $b\ge10^4$ (\ref{p5:B2a:H3}),
$r+k+L\le b^3$ (\ref{p5:B2a:H3}) and $10^{30}((r+k)^2\log b^3)^3\le r^7=A$ (\ref{p5:B2a:H4}). Let $x$ be the point it provides:
$\pVblell(x)\le b^{5n}$ and $\int_{\pVblball_x}ds\le b^{60(r+k)^2}|\pVblPer_x|$ (Lemma~\ref{p5:lem:largeperiod}).

\emph{Step 2: the average and the normalisation.} Let $W_x$ be the Bessel average \eqref{p5:B2a:eq:average} with
$\tau,v_0,x$. By Proposition~\ref{p5:B2a:prop:average}(d), $\pVblPer_x=d_\lambda\|W_x\|^2$, hence
\begin{equation}\label{p5:B2a:eq:ballbound}
\int_{\pVblball_x}ds\le b^{\vartheta}\,d_\lambda\,\|W_x\|^2,\qquad \vartheta=60(r+k)^2\le240r^2 .
\end{equation}
As $\pVblball_x$ has positive measure, $\|W_x\|>0$. Let $c=(|I|/\|W_x\|^2)^{1/2}$ and $W=cW_x$. Then $W$ is a
continuous Bessel function of type $\tau$, integrable on $\sfU\backslash G_1$, with $W*e_\lambda=W$ and
$\int_{\sfU\backslash G_1}|W|^2=|I|$ (Proposition~\ref{p5:B2a:prop:average}(b),(c)). This gives
\ref{p5:def:besselsystem:irred}, the part of \ref{p5:def:besselsystem:bessel} concerning $W$,
\ref{p5:def:besselsystem:deg} with $d=d_\lambda>0$, the first half of \ref{p5:def:besselsystem:norm}, and
\ref{p5:def:besselsystem:type}(a)--(d) (with (a) from Proposition~\ref{p5:B2a:prop:HC}, applicable since $r^7\ge10r^5$).

\emph{Step 3: decay.} For $0\le i\le r^7$ and all $y$,
\begin{equation}\label{p5:B2a:eq:decay}
\pVblell_b(y)^i\,|W_x(y)|\le\Psi(y):=\int_{\pVblR}(2/\|x^{-1}sy\|)^{9r^2}\,ds .
\end{equation}
Indeed, fix $s$ and put $g=x^{-1}sy$. If $\pVblell_b(y)=1$, use $|c_\lambda(g)|\le(2/\|g\|)^{9r^2}$
(Lemma~\ref{p5:B2a:lem:clambda}(b)). Otherwise $\pVblell_b(y)=\pVblell(y)/b^{6n}\le\|g\|/2$ by
Lemma~\ref{p5:B2a:lem:lengthpoint}, and Lemma~\ref{p5:B2a:lem:clambda}(b) with $c=i+9r^2\le500r^3+r^7$ gives
$\pVblell_b(y)^i|c_\lambda(g)|\le(\|g\|/2)^i(2/\|g\|)^{i+9r^2}=(2/\|g\|)^{9r^2}$. Integrate over $s$. The function $\Psi$ is left
$\pVblR$-invariant (right invariance of $ds$) and, by Lemma~\ref{p5:B2a:lem:covering}(b),
$\Psi\le16^{9r^2}\int_{\pVblball_x}ds$. By Lemma~\ref{p5:B2a:lem:unfoldR} with $x^{-1}$,
$\int_{\sfU\backslash G_1}\Psi=\int_{G_1}(2/\|g\|)^{9r^2}dg$.

\emph{Step 4: the cut and the majorant.} Let $\chi_R(t)=\max(0,\min(1,2-2t/R))$ with $R=b^{6n+2}$ (so $\chi_R=1$ on
$[0,R/2]$, $=0$ on $[R,\infty)$, $0\le\chi_R\le1$, continuous) and $\Wb(y)=\chi_R(\pVblell(y))W(y)$. Since
$\pVblell$ is continuous and left $\pVblR$-invariant, $\Wb$ is a continuous Bessel function of type $\tau$; it
vanishes where $\pVblell>b^{6n+2}$ and equals $W$ where $\pVblell\le b^{6n+2}/2$; and $|\Wb|\le|W|$, so
$\int|\Wb|^2\le|I|$. This completes \ref{p5:def:besselsystem:bessel}, \ref{p5:def:besselsystem:norm} and the support
statements of \ref{p5:def:besselsystem:cut}. Put $A(y)=c\,\Psi(y)$ and $\mathsf a=c\,16^{9r^2}\int_{\pVblball_x}ds$.
Then $A$ is measurable, left $\pVblR$-invariant, $A\le\mathsf a$, and by \eqref{p5:B2a:eq:decay} with $i=3r^3f\le r^7$
(\ref{p5:B2a:H4}) both $\pVblell_b^{3r^3f}|W|$ and $\pVblell_b^{3r^3f}|\Wb|$ are $\le A$. Moreover, by
\eqref{p5:B2a:eq:ballbound} and Lemma~\ref{p5:B2a:lem:clambda}(d) with $M=9r^2$,
\begin{align*}
\mathsf a\int_{\sfU\backslash G_1}A&=c^2\,16^{9r^2}\Bigl(\int_{\pVblball_x}ds\Bigr)\int_{G_1}(2/\|g\|)^{9r^2}dg
\le c^2\|W_x\|^2\cdot b^{\vartheta}\cdot16^{9r^2}d_\lambda\!\int_{G_1}\!(2/\|g\|)^{9r^2}dg\\
&\le|I|\,b^{240r^2}\,b^{99r^2}\le b^{400r^2}|I|,
\end{align*}
where $16^{9r^2}\cdot b^{50r^2+1}2^{9r^2}\le b^{99r^2}$ for $b\ge10^4$. This is \ref{p5:def:besselsystem:majorant}.
Where $\Wb\ne W$ we have $\pVblell(y)>b^{6n+2}/2$, hence $\pVblell_b(y)\ge b^{2}/2\ge b$, and $|\Wb-W|\le|W|$; so
$b^{6r^3f}|\Wb-W|^2\le\pVblell_b^{6r^3f}|W|^2\le\mathsf a\,A$ there, and
$\int|\Wb-W|^2\le b^{-6r^3f}\mathsf a\int A\le b^{-6r^3f+400r^2}|I|\le b^{-2r^3f}|I|$ as $400r^2\le4r^3f$ for $r\ge100$.
This completes \ref{p5:def:besselsystem:cut}.

\emph{Step 5: Schur.} By Proposition~\ref{p5:B2a:prop:schur}(c) applied to $F=W$ ($\|W\|^2=|I|$), for $P\ge b^5\ge
(r+1)^4(L+r+1+2n^2)$ (\ref{p5:B2a:H3}) we get \ref{p5:def:besselsystem:schur} with $d=d_\lambda$, and by
Proposition~\ref{p5:B2a:prop:schur}(a) we get \ref{p5:def:besselsystem:schurorth}: the integral equals
$\|W\|^4/d_\lambda=|I|^2/d_\lambda$.

\emph{Step 6: sizes.} By \eqref{p5:B2a:eq:HC} $d_\lambda$ is a product of at most $r^2/2$ factors
$(\lambda_i-\lambda_j)\le L\le b^2$ divided by an integer $\ge1$, so $d_\lambda\le b^{2r^2}$; and
$\pVblvol_k/\pVblvol_r=\prod_{i=k+1}^{r}(i-1)!/(2\pi^i)\le(r^r)^{r-k}\le b^{r^2}$, $\pi^{(2\varrho+1)k}\le b^{r^2}$, so
$\pVblTheta\le b^{2r^2}$ and $d_\lambda\pVblTheta\le b^{4r^2}$. The ball bound is Lemma~\ref{p5:B2a:lem:clambda}(d).
This is \ref{p5:def:besselsystem:degsize}; \ref{p5:def:besselsystem:rank} is $8r\le8nr\le b$.
\end{proof}

\begin{remark}[what is sharp]\label{p5:B2a:rem:sharp}
Only two numbers of this section must be exact: the normalisation $\int|W|^2=|I|$ (it is exact by the choice of $c$,
in the measure (N4); normalisation table $\mathfrak L$1), and the constant $\|W\|^2/d_\lambda=|I|/d_\lambda$ in Schur's bound and Schur
orthogonality with $d_\lambda$ the formal degree of (N6), equal to the Weyl dimension (normalisation table $\mathfrak L$3). Every other bound
(the point $x$, the cut, the majorant, the Schur bound for derivatives, the sizes) may lose powers $b^{O(r^2)}$; the
cut gains $b^{-2r^3f}$ because the gap $r^7$ allows decay of order $3r^3f$ in the Bessel length.
\end{remark}
\providecommand{\pVtwgm}{\mathbb{M}}                 %
\providecommand{\pVtwI}{\mathcal{I}}                 %
\providecommand{\pVtwe}{\mathrm{e}}                  %
\providecommand{\pVtwu}[1]{\langle #1\rangle}        %
\providecommand{\pVtwell}{\mathcal{L}}                    %
\providecommand{\pVtwA}{A_{\Sfin}}                   %
\providecommand{\pVtwO}{\mathcal{O}_{\Sfin}}         %
\providecommand{\pVtwmr}{\operatorname{mr}}          %
\providecommand{\pVtwfl}{\operatorname{fl}}          %
\providecommand{\pVtwkap}{\operatorname{mi}}          %
\providecommand{\pVtwled}{\operatorname{led}}        %
\providecommand{\pVtwfp}{\operatorname{fp}}          %
\providecommand{\pVtwsk}{\nu_{\mathrm{sk}}}          %
\providecommand{\pVtwbox}{L_0}                       %

\section{Sieve systems from theta-tower estimates}\label{p5:sec:tower}

\emph{What is proved.} This section defines \emph{sieve systems} (Definition~\ref{p5:def:sieve}), proves that finite
products of sieve systems are sieve systems and the summation, positivity and semicontinuity lemmas that the main term uses
(Lemmas~\ref{p5:B2b:lem:product}, \ref{p5:B2b:lem:sums}), and proves two theorems that produce sieve systems: one at each
complex place $v\in\Phi$, built from the cut Bessel function $W^\flat_v$ of \S\ref{p5:sec:bessel}, with bottom value
$(1+b^{-10})/d_{\lambda_v}$ (Theorem~\ref{p5:thm:realband}), and one on the product of the completions of $E$ at a finite set
$\Sfin$ of places containing the level places, with bottom value $(1+b^{-6})\,b^{-6k|\Sigma|}$ on the fixer of frame vectors
at a set $\Sigma$ of chosen places above $p_0$ (Theorem~\ref{p5:thm:finitesieve}). Item $\mathfrak L$4 of the constant-one normalisation table is
settled here (\S\ref{p5:B2b:ss:L4}), except for two precisely stated measure comparisons.

\emph{Why it is needed.} The main term (\S\ref{p5:sec:mainterm}, (B3e)) bounds the energy of the open terms \emph{from above}
by Siegel's formula at $\Sfin$ followed by $\varrho+1$ one-sided Poisson summations, one in each entry of the Bruhat cell
coordinates of a rational point (the ``head''). Each summation needs, at every place, a local kernel which is the integral of
the next one over a common entry (so that the zero frequency reproduces the previous kernel), whose transforms at nonzero
frequencies decay, and whose top member is of positive type (so that the summation is one-sided). After the last summation only
the bottom kernels are left; their values multiply to the leading constant of (J3a). This is the amplification mechanism of
Theorem~B in local form: the leading constant $1$ of (J3a) is the product of the bottom values, i.e.\ of Schur orthogonality at
the complex places and of the trivial $K(M)$-term at the level places. Everything else in this section is a lossy upper bound.

\emph{What it depends on.} The objects of Part~III (the hermitian space $Y_0$ and its frame, Definitions~\xref{p3:def:Yj},
\xref{p3:def:realframe}; $\sfU$ and $\psi_\sfU$, Definition~\xref{p3:def:bessel}; $H=U(X_0)$; the lattice $\mathfrak M_0^\flat$ and
$K\supset K(M)$, Lemma~\xref{p3:lem:Y0flat} and Remark~\ref{p5:rem:flat}; the chosen places, Lemma~\xref{p3:lem:chosen}), the Bessel systems of
\S\ref{p5:sec:bessel} (Definition~\ref{p5:def:besselsystem}, Theorem~\ref{p5:thm:besselexist}; the properties used are listed in
\S\ref{p5:B2b:ss:realsetup}), the standing inequalities (F1)--(F4) of \S\ref{p5:ss:admissible}, and classical facts: Haar
measure and the integration formula along a tower of stabilisers, Fubini's theorem, Schur's product theorem, the Cartan
decomposition of $U(1,k)$, Fatou's lemma. Of the other sections of Part~V it uses only \S\ref{p5:sec:bessel} (the Bessel systems, through
\ref{p5:B2b:R1}--\ref{p5:B2b:R7}) and the standing inequalities of Proposition~\ref{p5:prop:admissible}.

\emph{Main idea.} One argument, carried out once for an abstract ``place'' $A$ ($A=\C$, or $A$ a finite product of $p$-adic
fields read as one ring), produces both theorems. The Haar measure of $U(V_A)$ is built floor by floor along the frame: on floor
$l<\varrho$ one chooses the image of the frame vector $f_l$ on its quadric (a Weyl element $w_l(c)$ times an element of the
Heisenberg group of the floor), on floor $\varrho$ the image of $z$, and finally an element of $H$. Writing the pairing of two
orbital integrals of a cut Bessel function in these coordinates gives forms $\pVtwI_j(p,q)$ on pairs of heads, each the integral of
the next over a common entry (Theorem~\ref{p5:B2b:thm:descent}); the bottom form is the $L^2$-mass of a matrix coefficient
(Lemma~\ref{p5:B2b:lem:mass}), and the top form is a Gram matrix. The decay in the frequency is a weighted Cauchy--Schwarz
inequality plus Plancherel on quadrics and on Heisenberg groups, with gains of exponent $\approx k$ that beat losses
$b^{O(n^9)}$ because $k\ge n^7$ (\S\ref{p5:B2b:ss:engine}). The sharp bottom values are then short:
Schur orthogonality at $\C$ (Proposition~\ref{p5:B2b:prop:realbottom}); at the level places the exact contribution of
$x\in K(M)$ to a mass integral, the volume bound $\pVtwgm(K_\Sfin)\le1+2^{-n}$ and the index $p_0^r-1$ of a vector
stabiliser (Proposition~\ref{p5:B2b:prop:finitebottom}).

\emph{Where it is used.} Only in \S\ref{p5:sec:mainterm} (proof of Theorem~\ref{p5:thm:mainterm}), through
Definition~\ref{p5:def:sieve}, Lemmas~\ref{p5:B2b:lem:product} and~\ref{p5:B2b:lem:sums} and
Theorems~\ref{p5:thm:realband} and~\ref{p5:thm:finitesieve}, with the constants exactly as stated there.

\emph{Status of the proofs.} Complete here: the definition and the abstract lemmas; the integration formula and the descent
(given absolute convergence); the top forms, their positivity and continuity at $\C$; the bottom values at both kinds of place,
given two measure comparisons and the two ``tail'' estimates of the decay engine. The decay engine (frequency decay, absolute convergence, remote positions at $\C$, the tail at $\Sfin$) is proved after its
statement; the continuity of the flat-chart quadric measures and the
top-floor measure at $\Sfin$ are Lemmas~\ref{p5:B2b:lem:GL} and~\ref{p5:B2b:lem:thetatop}.
The bound
$c_{\pVtwgm}\le\vol U(r)/\vol U(k)$ at $\C$ (proved, with equality), the per-floor quadric volume bound at $\Sfin$
and the technical facts about the top floor at $\Sfin$ are proved where they are stated. All stated items are proved in this section.

\emph{Notation of this section} (in addition to \S\ref{p5:ss:notation}). $n=\varrho+1$. Heads are sequences
$p=(p_0,p_1,\dots)$; only $p_0,\dots,p_\varrho$ matter; $p[i\leftarrow x]$ is $p$ with entry $i$ replaced by $x$;
$P_l(p)=p_0p_1\cdots p_l$. For a ring $C$, $\pVtwu{c}=c$ if $c\in C^\times$ and $\pVtwu c=1$ otherwise. On $\C$,
$\pVtwe(c)=\exp(c-\bar c)=e^{2i\Im c}$. $\pVtwell_K(t)=t^K\min(1,t)^6$ for $t>0$. $\delta_a=k+1+2(\varrho-a-1)$ for $a<\varrho$
(the dimension of the space $V_{a+1}$ below). Symbols $\beta$ (decay), $\Lambda_i$ (weights) and $E$ (bottom bound) belong to
sieve systems; they are unrelated to the class cutoffs $\beta_c$ and to the frame-scale product $\Lambda_{\mathrm{fr}}$ of (F7).

\subsection{Sieve systems}\label{p5:B2b:ss:sieve}

Let $C$ be a commutative topological ring carrying an $s$-finite Borel measure $dc$, let $U$ be a topological space,
$u\colon C\to U$ and $\iota\colon U\to C$ maps, and let $\psi\colon C\to\C$ be a measurable function with $\psi(0)=1$. Heads are
elements of $U^{\N}$ with the product topology. Let $\varrho\ge0$ be an integer (the \emph{length}).

\begin{definition}[sieve system]\label{p5:def:sieve}
Let $J_i\colon U^\N\times U^\N\to\C$ ($0\le i\le\varrho+1$) be functions (\emph{forms}), $\Lambda_i\colon U^\N\to[0,\infty)$
(\emph{weights}), $\beta\colon C\to[0,\infty)$ (\emph{decay}) and $E\ge0$ (\emph{bottom bound}). The family $(J_i)$ is a
\emph{sieve system of length $\varrho$ over $(C,U,u,\iota,\psi)$ with data $(E,\Lambda,\beta)$} if:
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{p5:B2b:S1} \emph{(descent)} for $i\le\varrho$, all heads $p,q$ and all $\xi\in C$ the function
$c\mapsto\psi(\xi c)\,J_{i+1}\bigl(p[i\leftarrow u(c)],\,q[i\leftarrow u(c)]\bigr)$ is integrable on $C$; its integral equals
$J_i(p,q)$ if $\xi=0$, and has modulus at most $\beta(\xi)\Lambda_i(p)\Lambda_i(q)$ if $\xi\in C^\times$;
\item\label{p5:B2b:S2} \emph{(positivity)} for every finite family of heads $(a_s)_{s\in S}$ with a common entry at position
$\varrho$ ($a_s(\varrho)=t$ for all $s$), the matrix $\bigl(J_{\varrho+1}(a_s,a_{s'})\bigr)_{s,s'\in S}$ is positive semidefinite
(in particular hermitian);
\item\label{p5:B2b:S3} \emph{(continuity)} $J_{\varrho+1}$ is jointly continuous on $U^\N\times U^\N$;
\item\label{p5:B2b:S4} \emph{(bottom value)} $|J_0(p,q)|\le E$ for all heads $p,q$;
\item\label{p5:B2b:S5} \emph{(unequal entries)} for $i<\varrho$ and heads $p,q$ such that $\xi=\iota(p_i)-\iota(q_i)\in C^\times$,
$|J_{i+1}(p,q)|\le\beta(\xi)\Lambda_{i+1}(p)\Lambda_{i+1}(q)$.
\end{enumerate}
\end{definition}

\begin{remark}\label{p5:B2b:rem:sieve}
In the applications $C$ is $\C$ or a finite product of local fields with Haar measure, $U=C^\times$, $u=\pVtwu{\cdot}$, $\psi$ is a
unitary character, and $\iota(w)$ is a constant times $w^{-1}$; ``$\xi=\iota(p_i)-\iota(q_i)$'' is the frequency at which two
heads with distinct $i$-th entries are seen by the Poisson summation of \S\ref{p5:sec:mainterm}. Only \ref{p5:B2b:S4} carries a
sharp constant. \emph{Dictionary with \S\ref{p5:sec:mainterm}:} there the weights $\Lambda_i$ are written $\mathfrak h_i$, the decay
$\beta$ is written $\mathfrak d$ (to avoid the frame-scale product $\Lambda_{\mathrm{fr}}$ and the class cutoffs $\beta_c$), the bottom bound
$E$ is written $\mathfrak M_0$, and heads are written in bold ($\mathbf a$). The definition is the mathematical content of the corresponding structure of the formal proof, with
the same parameters.
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\enspace finite products]\label{p5:B2b:lem:product}
Let $\mathcal V$ be a finite set and, for $v\in\mathcal V\cup\{\ast\}$, let $(J^{v}_i)$ be a sieve system of the same length
$\varrho$ over $(C_v,U_v,u_v,\iota_v,\psi_v)$ with data $(E_v,\Lambda^v,\beta_v)$, where each $dc_v$ is $s$-finite. Put
$C=\prod_vC_v$ with the product measure, $U=\prod_vU_v$, $u=\prod u_v$, $\iota=\prod\iota_v$, $\psi(x)=\prod_v\psi_v(x_v)$. For a
head $p\in U^\N$ let $p_v\in U_v^\N$ be its $v$-component. Then
\[
J_i(p,q)=\prod_vJ^v_i(p_v,q_v)
\]
is a sieve system of length $\varrho$ over $(C,U,u,\iota,\psi)$ with data
$E=\prod_vE_v$, $\Lambda_i(p)=\prod_v\Lambda^v_i(p_v)$, $\beta(x)=\prod_v\beta_v(x_v)$.
\end{lemma}

In \S\ref{p5:sec:mainterm} the lemma is applied with $\mathcal V=\Phi$, $C_v=\C$, the systems of
Theorem~\ref{p5:thm:realband} (all with $u_v=\pVtwu\cdot$, $\iota_v(w)=w^{-1}$, $\psi_v=\pVtwe$ and the same weights), and
$C_\ast=\pVtwA$ with the system of Theorem~\ref{p5:thm:finitesieve}.

\begin{proof}
$\psi(0)=1$. An element $x$ of $C$ is a unit if and only if every component $x_v$ is a unit.

\ref{p5:B2b:S1}: Fix $i\le\varrho$, heads $p,q$ and $\xi\in C$, and let
$g_v(c_v)=\psi_v(\xi_vc_v)J^v_{i+1}(p_v[i\leftarrow u_v(c_v)],q_v[i\leftarrow u_v(c_v)])$. Since $u$ acts componentwise,
the function in \ref{p5:B2b:S1} for $(J_i)$ is $c\mapsto\prod_vg_v(c_v)$. Each $g_v$ is integrable by \ref{p5:B2b:S1} for
$(J^v_i)$, so by Tonelli the product is integrable for the product measure and by Fubini its integral is $\prod_v\int g_v$. If
$\xi=0$ this is $\prod_vJ^v_i(p_v,q_v)=J_i(p,q)$. If $\xi$ is a unit, each $\xi_v$ is a unit and
$|\prod_v\int g_v|\le\prod_v\beta_v(\xi_v)\Lambda^v_i(p_v)\Lambda^v_i(q_v)=\beta(\xi)\Lambda_i(p)\Lambda_i(q)$.

\ref{p5:B2b:S2}: if $a_s(\varrho)=t$ for all $s$, then $a_{s,v}(\varrho)=t_v$ for every $v$, so each matrix
$(J^v_{\varrho+1}(a_{s,v},a_{s',v}))_{s,s'}$ is positive semidefinite, and so is their entrywise (Hadamard) product by Schur's
product theorem \cite{Schur1911}. (Elementary proof: if $M=\sum_\alpha x_\alpha x_\alpha^*$ and
$M'=\sum_\beta y_\beta y_\beta^*$, then $M\circ M'=\sum_{\alpha,\beta}(x_\alpha\circ y_\beta)(x_\alpha\circ y_\beta)^*$.)

\ref{p5:B2b:S3}: the maps $p\mapsto p_v$ are continuous for the product topologies; products of continuous functions are
continuous.

\ref{p5:B2b:S4} and \ref{p5:B2b:S5}: multiply the bounds of the factors; for \ref{p5:B2b:S5} note that
$\iota(p_i)-\iota(q_i)$ is a unit if and only if each component $\iota_v(p_{v,i})-\iota_v(q_{v,i})$ is.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace sums over families of heads]\label{p5:B2b:lem:sums}
Let $(J_i)$ be a sieve system of length $\varrho$ with data $(E,\Lambda,\beta)$, let $i\le\varrho$ and let $(a_s)_{s\in S}$ be a
finite family of heads.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function $F(c)=\sum_{s,s'\in S}J_{i+1}(a_s[i\leftarrow u(c)],a_{s'}[i\leftarrow u(c)])$ is integrable,
$\int_CF(c)\,dc=\sum_{s,s'}J_i(a_s,a_{s'})$, and for $\xi\in C^\times$
\[
\Bigl|\int_C\psi(\xi c)F(c)\,dc\Bigr|\le\beta(\xi)\Bigl(\sum_{s\in S}\Lambda_i(a_s)\Bigr)^2 .
\]
\item If $a_s(i)=t$ for all $s\in S$, then $\sum_{s,s'}J_{i+1}(a_s,a_{s'})$ is a nonnegative real number.
\item Let $X$ be a first countable topological space and let $b_s\colon X\to U^\N$ ($s\in S$) be maps such that, for each
$y\in X$, the heads $b_s(y)$ have a common entry at position $i$. If every $b_s$ is continuous at $x\in X$, then
$y\mapsto\sum_{s,s'}J_{i+1}(b_s(y),b_{s'}(y))$ (a nonnegative real number by (b)) is lower semicontinuous at $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Finite sums of integrable functions; \ref{p5:B2b:S1} term by term, and
$\sum_{s,s'}\beta(\xi)\Lambda_i(a_s)\Lambda_i(a_{s'})=\beta(\xi)(\sum_s\Lambda_i(a_s))^2$.

(b) Descending induction on $i$. For $i=\varrho$ the sum is $\mathbf1^*M\mathbf1$ for the positive semidefinite matrix
$M=(J_{\varrho+1}(a_s,a_{s'}))$ of \ref{p5:B2b:S2}. For $i<\varrho$, \ref{p5:B2b:S1} at index $i+1\le\varrho$ and $\xi=0$ gives
\[
\sum_{s,s'}J_{i+1}(a_s,a_{s'})=\int_C\sum_{s,s'}J_{i+2}\bigl(a_s[i+1\leftarrow u(c)],a_{s'}[i+1\leftarrow u(c)]\bigr)\,dc ,
\]
and for each $c$ the heads $a_s[i+1\leftarrow u(c)]$ have the common entry $u(c)$ at position $i+1$, so the integrand is real
and $\ge0$ by the induction hypothesis; the measure is positive.

(c) Descending induction on $i$. For $i=\varrho$ the function is continuous at $x$ by \ref{p5:B2b:S3}. For $i<\varrho$ write,
as in (b), $\Sigma_i(y)=\int_CG(y,c)\,dc$ with $G(y,c)=\sum_{s,s'}J_{i+2}(b_s(y)[i+1\leftarrow u(c)],b_{s'}(y)[i+1\leftarrow
u(c)])\ge0$. For fixed $c$ the maps $y\mapsto b_s(y)[i+1\leftarrow u(c)]$ are continuous at $x$ and have a common entry at
$i+1$, so $y\mapsto G(y,c)$ is lower semicontinuous at $x$ by induction. For a sequence $y_m\to x$ ($X$ is first countable),
Fatou's lemma gives $\Sigma_i(x)=\int G(x,c)\,dc\le\int\liminf_mG(y_m,c)\,dc\le\liminf_m\Sigma_i(y_m)$.
\end{proof}

\subsection{The two local theorems}\label{p5:B2b:ss:statements}

\subsubsection*{The complex places}\label{p5:B2b:ss:realsetup}
Fix $v\in\Phi$ and drop it from the notation. As in Part~III (Definition~\xref{p3:def:realframe}) we realise $G(E^+_v)$, after the rescaling of the frame by the
real scale $\kappa^{\R}_v$, as $G_1=U(V_\C)$, where $V_\C$ has the basis $e_0,\dots,e_{\varrho-1}$, $x_1,\dots,x_k$, $z$,
$e^*_0,\dots,e^*_{\varrho-1}$ with $h(e_a,e^*_b)=\delta_{ab}$, $h(x_i,x_j)=\delta_{ij}$, $h(z,z)=-1$ and all other products
zero ($h$ is conjugate-linear in the first variable). (We index the hyperbolic pairs from $0$; $e_a$ here is $e_{a+1}$ of
\S\ref{p5:ss:notation}.) In these coordinates the character of $\sfU$ is $\psi_\sfU(u)=\pVtwe(\sigma(u))$, where $\sigma(u)$ is the
sum of the simple-root entries $h(e^*_a,ue_{a+1})$ ($a<\varrho-1$) and $h(e^*_{\varrho-1},uz)$. $dg$ is the Haar measure of
$G_1$ fixed in \S\ref{p5:sec:bessel} (normalisation table item $\mathfrak L$1), and $d\dot y$ the quotient measure on $\sfU\backslash G_1$ for the
Lebesgue measure in the free coordinates of $\sfU$ (\S\ref{p5:B2b:ss:L4}). $R(x)$ is right translation.

From the Bessel system $(I,\tau,W,W^\flat,d)$ at $v$ with parameters $(b,f)$ (Definition~\ref{p5:def:besselsystem};
Theorem~\ref{p5:thm:besselexist} provides one of type $(\lambda_v,a_v)$, so that $d=d_{\lambda_v}$ by
\ref{p5:def:besselsystem:type}(a)) we use exactly the following consequences of the fields
\ref{p5:def:besselsystem:irred}--\ref{p5:def:besselsystem:cut} and
\ref{p5:def:besselsystem:schurorth}--\ref{p5:def:besselsystem:rank}; the fields \ref{p5:def:besselsystem:majorant},
\ref{p5:def:besselsystem:schur} and \ref{p5:def:besselsystem:type}(b)--(d) are not used in this section.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item\label{p5:B2b:R1} $W,W^\flat\colon G_1\to\C^I$ are continuous and bounded, $\tau$ is an irreducible unitary representation of
$U(k)$ on $\C^I$, and $W(uhy)=\psi_\sfU(u)\tau(h)W(y)$, $W^\flat(uhy)=\psi_\sfU(u)\tau(h)W^\flat(y)$ for $u\in\sfU$, $h\in U(k)$
(fields \ref{p5:def:besselsystem:irred}, \ref{p5:def:besselsystem:bessel}).
\item\label{p5:B2b:R2} $\int_{\sfU\backslash G_1}|W|^2=|I|$, $\int_{\sfU\backslash G_1}|W^\flat|^2\le|I|$ and
$\int_{\sfU\backslash G_1}|W^\flat-W|^2\le b^{-2r^3f}|I|$ (fields \ref{p5:def:besselsystem:norm}, \ref{p5:def:besselsystem:cut}).
\item\label{p5:B2b:R3} If $W^\flat(y)\ne0$, then $\|uy\|_{\mathrm{op}}\le\pVtwbox$ for some $u\in\sfU$, where $\pVtwbox=b^{6n+2}$. (By
field \ref{p5:def:besselsystem:cut}, $W^\flat(y)\ne0$ gives $\inf_{s}\|sy\|\le\pVtwbox-1$ over the Bessel group $U(k)\ltimes\sfU$;
take $s=hu$ with $\|sy\|\le\pVtwbox$; $h$ is unitary for the Euclidean norm, so $\|uy\|=\|sy\|$.)
\item\label{p5:B2b:R4} (Schur orthogonality) $\int_{G_1}\bigl|\langle W,R(x)W\rangle\bigr|^2dx=|I|^2/d$, where
$\langle A,B\rangle=\int_{\sfU\backslash G_1}\langle A(y),B(y)\rangle\,d\dot y$ (field \ref{p5:def:besselsystem:schurorth}; only
``$\le$'' is used).
\item\label{p5:B2b:R5} $d\cdot\vol\{g\in G_1:\|g\|_{\mathrm{op}}\le T\}\le T^{9r^2}b^{99r^2}$ for all $T\ge1$ (field
\ref{p5:def:besselsystem:degsize}).
\item\label{p5:B2b:R6} $d\cdot\Theta\le b^{4r^2}$, where $\Theta=\pi^{(2\varrho+1)k}\vol U(k)/\vol U(r)$ is the constant $\Theta_1$
of field \ref{p5:def:besselsystem:degsize}.
\item\label{p5:B2b:R7} (sizes) $b\ge2$ and $8r\le b$ (field \ref{p5:def:besselsystem:rank}), hence $\pVtwbox\ge8r$; and the
parameter inequalities $k\ge n^7$, $\varrho\ge10^8$, $f\ge4000n$ (not fields of a Bessel system; all three are in (F1)).
\end{enumerate}
Here $\vol U(j)=\prod_{i<j}2\pi^{i+1}/i!$ (the $\omega_j$ of \S\ref{p5:sec:bessel}). The character $\psi_\sfU(u)=\pVtwe(\sigma(u))$ is the
character $\psi$ of \S\ref{p5:sec:bessel}; \S\ref{p5:sec:bessel} indexes the pairs from $1$, we from $0$. Schur's identity
\ref{p5:B2b:R4} is with the same $d$ as Schur's bound (normalisation table $\mathfrak L$3). The inequalities in \ref{p5:B2b:R7} hold for the admissible data:
$f\ge k\ge1000(2\varrho+2)^9$ by (F1); $k\ge n^7$ and $\varrho\ge10^8$ are (F1) (proved in Proposition~\ref{p5:prop:admissible}).
From $k\ge n^7$ and $n\ge10^5$ one gets $\tilde k:=k-3n-6\ge10^{10}n^4$; the formal proof requires $\varrho\ge10^8$ among its size
hypotheses at a real place, and it is used only inside the decay engine (Theorem~\ref{p5:B2b:thm:engine}).
We also use the constants
\[
c_G=\frac{\vol U(k)}{\vol U(r)}\cdot\frac{2\pi^k}{(k-1)!},\qquad
H_i(p)=\prod_{l<i}\one\bigl[|P_l(p)|\le b^{60n^2}\bigr]\max\bigl(1,|P_l(p)|^{-1}\bigr)^{n^6}\quad(p\in(\C^\times)^\N).
\]
For $\gamma\in G_1$ put $J^\flat(\gamma)=\int_{G_1}W^\flat(y)\otimes\overline{W^\flat(\gamma^{-1}y)}\,dy\in\C^{I\times I}$ (the
integral converges absolutely by \ref{p5:B2b:R3}; Lemma~\ref{p5:B2b:lem:topC}). Let $G_1^{(\varrho)}\cong U(k,1)$ be the fixer
of the $e_a,e^*_a$ ($a<\varrho$); for $c\in\C^\times$ let $w_a(c)\in G_1$ map $e_a\mapsto ce^*_a$, $e^*_a\mapsto\bar
c^{-1}e_a$ and fix the other basis vectors, and $w_p=\prod_{a<\varrho}w_a(p_a)$. For $\sigma\in G_1^{(\varrho)}$ and a head
$p\in(\C^\times)^\N$ put
\begin{equation}\label{p5:B2b:eq:Xi}
\Xi(\sigma;p)=\frac{\sqrt{c_G}\,\bigl((|p_\varrho|^2-1)_+\bigr)^{(k-1)/2}}{|I|}\prod_{a<\varrho}|p_a|^{\delta_a}\;
J^\flat(w_p\sigma)\ \in\C^{I\times I}.
\end{equation}

\begin{theorem}[\AnalysisTag{ANA}\enspace sieve systems at the complex places]\label{p5:thm:realband}
Assume \ref{p5:B2b:R1}--\ref{p5:B2b:R7}. There are forms $J_{v,i}(p,q)$ ($0\le i\le\varrho+1$, $p,q\in(\C^\times)^\N$) such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(J_{v,i})$ is a sieve system of length $\varrho$ over $(C,U,u,\iota,\psi)=(\C,\C^\times,\pVtwu\cdot,w\mapsto w^{-1},\pVtwe)$,
where $\C$ carries Lebesgue measure $dc=d(\Re c)\,d(\Im c)$, with data
\[
E=\frac{1+b^{-10}}{d_{\lambda_v}},\qquad\Lambda_i=H_i,\qquad
\beta(\xi)=\Theta\,b^{2000n^9}\,\pVtwell_{k-n^7}\bigl(|\xi|^{-1}\bigr)=\Theta\,b^{2000n^9}|\xi|^{-(k-n^7)}\min(1,|\xi|^{-1})^6 ;
\]
\item if $\sigma\in G_1^{(\varrho)}$ and $p,q$ are heads with $p_\varrho=q_\varrho=h(z,\sigma z)$, then
$J_{v,\varrho+1}(p,q)=\langle\Xi(\sigma;p),\Xi(\sigma;q)\rangle$ (inner product of $\C^{I\times I}$, conjugate-linear in the first
variable).
\end{enumerate}
\end{theorem}

The proof is in \S\ref{p5:B2b:ss:real}. The forms are $J_{v,i}=c_F\,\pVtwI_i(p,q;1)$ for $i\le\varrho$ (the floor forms of
\S\ref{p5:B2b:ss:forms} for $W^\flat$, with the constant $c_F$ of \eqref{p5:B2b:eq:cF}) and $J_{v,\varrho+1}(p,q)=
\langle\Xi(1_{p_\varrho};p),\Xi(1_{p_\varrho};q)\rangle$ with the boost $1_{p_\varrho}\in G_1^{(\varrho)}$ (Definition~\ref{p5:B2b:def:topC}).

\subsubsection*{The level places}
Let $\Sfin$ be a finite set of finite places of $E$, stable under complex conjugation, such that $M^{-1}$ is integral at every
finite place outside $\Sfin$ (so $\Sfin$ contains the places above $p_0$ and $p_1$). Put $\pVtwA=\prod_{w\in\Sfin}E_w$ with
integers $\pVtwO=\prod_w\mathcal O_w$, the Haar measure $dc$ with $\vol(\pVtwO)=1$, and the modulus $|c|_\Sfin=\prod_w|c_w|_w$
(normalised absolute values; $\vol(cX)=|c|_\Sfin\vol(X)$). For a unit $\xi$ of $\pVtwA$, $[\pVtwO:\xi\pVtwO]:=|\xi|_\Sfin^{-1}$ and
$[\pVtwO:\pVtwO\cap\xi^{-1}\pVtwO]$ is the index of the integral elements $c$ with $\xi c$ integral. The character is
$\psi_\Sfin(x)=\psi_f(-\varpi^{-1}\iota_\Sfin(x))$, where $\psi_f$ is the standard character of $\mathbb A_{E,f}$ (trivial on
$E$), $\varpi$ the purely imaginary generator of the different of $E$ (Part~III, Definition~\xref{p3:def:bessel}(c)), and $\iota_\Sfin$ extension by zero. Put
\begin{gather*}
\Lambda^{\Sfin}_i(p)=\prod_{l<i}\one\bigl[P_l(p)\in\pVtwO\bigr]\,|P_l(p)|_\Sfin^{-n^6/2}\quad(p\in(\pVtwA^\times)^\N),\\
\beta_\Sfin(\xi)=|\xi|_\Sfin^{-(k-n^7)/2}\,[\pVtwO:\pVtwO\cap\xi^{-1}\pVtwO]^{-3}\,b^{n^9f}\quad(\xi\in\pVtwA^\times).
\end{gather*}
Let $K_\Sfin$, $K_\Sfin(M)$ be the closures of the $\Sfin$-components of $K$, $K(M)$ in $G(\pVtwA)$; a group $Z$ with
$K_\Sfin(M)\le Z\le K_\Sfin$ is called \emph{intermediate}. For $\Sigma\subset W_0$ and frame vectors $D_w$ ($w\in\Sigma$), i.e.\ nonzero vectors in
the span of the frame modulo $w$ or modulo $\bar w$, $\Fix(\Sigma,D)\subset\sfG$ is the fixer of Definition~\ref{p5:def:fixer} (as in (B3e)).

\begin{theorem}[\AnalysisTag{ANA}\enspace sieve systems at the level places]\label{p5:thm:finitesieve}
Let the data be admissible and $\Sfin$ as above. For every $\Sigma\subset W_0$ and every family $D=(D_w)_{w\in\Sigma}$ of
nonzero frame vectors there is an intermediate group $Z$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Z$ contains the $\Sfin$-component of every $\gamma\in K$ whose reduction lies in $\Fix(\Sigma,D)$;
\item the forms
\[
J_{\Sfin,i}(p,q)=\frac{\pVtwI^{Z}_i(p,q;1)}{\pVtwmr(Z)}\ (i\le\varrho),\qquad J_{\Sfin,\varrho+1}(p,q)=\frac{\pVtwled_Z(p,q)}{\pVtwmr(Z)}
\qquad(p,q\in(\pVtwA^\times)^\N)
\]
(floor forms of the finite Bessel vector of $Z$, last-entry density and mass ratio of \S\ref{p5:B2b:ss:finite}, all for the
Haar measure $\pVtwgm_\Sfin$ of \S\ref{p5:B2b:ss:L4}) form a sieve system of length $\varrho$ over
$(\pVtwA,\pVtwA^\times,\pVtwu\cdot,w\mapsto M^{-1}w^{-1},\psi_\Sfin)$ with data
\[
E=\frac{1+b^{-6}}{b^{6k|\Sigma|}},\qquad\Lambda_i=\Lambda^\Sfin_i,\qquad\beta=\beta_\Sfin ;
\]
\item moreover $J_{\Sfin,0}(p,q)$ is real and $0\le J_{\Sfin,0}(p,q)\le(1+b^{-6})b^{-6k|\Sigma|}$ for all heads.
\end{enumerate}
\end{theorem}

The proof is in \S\ref{p5:B2b:ss:finite}. In \S\ref{p5:sec:mainterm} the top form $J_{\Sfin,\varrho+1}$ is also used through its
definition (it is the local factor at $\Sfin$ that Siegel's formula is applied to); its definition and the properties used there
are in Definition~\ref{p5:B2b:def:led} and Proposition~\ref{p5:B2b:prop:topfinite}.

\begin{remark}[what the main term receives]\label{p5:B2b:rem:interface}
Lemma~\ref{p5:B2b:lem:product} applied to the $f$ systems of Theorem~\ref{p5:thm:realband} and the system of
Theorem~\ref{p5:thm:finitesieve} gives a sieve system on $\C^\Phi\times\pVtwA$ with bottom bound
$\prod_v(1+b^{-10})d_{\lambda_v}^{-1}\cdot(1+b^{-6})b^{-6k|\Sigma|}$, decay $\prod_v\beta_v(\xi_v)\cdot\beta_\Sfin(\xi_\Sfin)$
and weights $\prod_vH_i(p_v)\cdot\Lambda^\Sfin_i(p_\Sfin)$, and character $\prod_v\pVtwe(x_v)\cdot\psi_\Sfin(x_\Sfin)$. The factor
$\prod_v(1+b^{-10})\le1+2fb^{-10}\le1+b^{-9}$ (by $f\le b/1000$, (F2$'$) of Proposition~\ref{p5:prop:admissible}) and $(1+b^{-6})$ enter the normalisation table item $\mathfrak L$9.
\end{remark}

\subsection{Normalisations (normalisation table item $\mathfrak L$4)}\label{p5:B2b:ss:L4}
The global measures are those of Part~III, Definition~\xref{p3:def:measures}: on $G_1$ the Cayley Haar measure for which
$U(r)$ has mass $1$, and on $G(\mathbb A_f)$ the Haar measure with $\vol(K_0)=1$; nothing is special at the level places. The
local measures below are those of the formal proof and are stated relative to these. Only upper bounds for the bottom
values are proved, so a measure that is too large on one side would be harmless; but the top forms are fixed intrinsically
(through $dg$ on $G_1$ and through the fibre measures at $\Sfin$) and the descent \ref{p5:B2b:S1} ties each floor to the
next, so the floor-product measures below cannot be replaced by arbitrary Haar measures.

\smallskip\noindent\emph{Volumes of unitary groups.} Throughout this section $\vol U(j):=\pVblvol_j=\prod_{i=1}^j2\pi^i/(i-1)!$
(\eqref{p5:B2a:eq:omega}) is the Cayley--Lebesgue volume of $U(j)$, not its volume $1$ for the normalised measure $\mu_1$ of (N2).

\smallskip\noindent\emph{At a complex place.}
\begin{itemize}
\item $\C$: Lebesgue measure $dc=d(\Re c)d(\Im c)$; modulus $|c|_\C=|c|^2$; character $\pVtwe(c)=\exp(c-\bar c)$; trace-one element
$\vartheta=\tfrac12$; skew unit $\delta=i/2$; the measure $\pVtwsk$ on $i\R$ is the image of Lebesgue measure under $t\mapsto it$.
\item $G_1$: $dg$ is the Cayley Haar measure of Part~III, Definition~\xref{p3:def:measures} (the measure of normalisation table $\mathfrak L$1 and of
the formal degree, $\mathfrak L$3). $\sfU$: Lebesgue measure in its free real coordinates (a Part~V choice; it cancels in all
statements of Part~V, being absorbed in $d\dot y$ and in $\nu$); $d\dot y$ on $\sfU\backslash G_1$ the quotient. $U(k)$: Haar
probability measure.
\item The floor-product measure $\pVtwgm$ of \S\ref{p5:B2b:ss:tower} is a constant multiple $c_\pVtwgm\,dg$, and the bottom value
needs $\lambda_*:=c_\pVtwgm\vol U(k)/\vol U(r)\le1$ (Proposition~\ref{p5:B2b:prop:Cmeasure}(c), where in fact $\lambda_*=1$ is proved). With
\begin{equation}\label{p5:B2b:eq:cF}
c_F=\frac{\vol U(k)}{\vol U(r)}\cdot\frac1{(c_\pVtwgm|I|)^2}
\end{equation}
the forms $c_F\pVtwI_i$ and the top form \eqref{p5:B2b:eq:Xi} are independent of $c_\pVtwgm$ in the sense that only $\lambda_*$
enters the bottom bound.
\item $d=d_{\lambda_v}$: the constant of \ref{p5:B2b:R4} for $dg$ (normalisation table $\mathfrak L$3).
\end{itemize}

\smallskip\noindent\emph{At $\Sfin$.}
\begin{itemize}
\item $\pVtwA$: Haar measure with $\vol(\pVtwO)=1$; modulus $|\cdot|_\Sfin$; character $\psi_\Sfin$; a trace-one element
$\vartheta\in\pVtwO$ and a skew unit $\delta$ (they exist because $E/E^+$ is unramified at all finite places, Part~II);
$\pVtwsk$ the Haar measure on the skew elements for which $(a,b)\mapsto\vartheta\delta^{-1}a+b$ carries $\pVtwsk\times\pVtwsk$ to
$dc$; then $\pVtwsk(\text{skew elements of }\pVtwO)=1$.
\item $G(\pVtwA)$: let $\mu_\Sfin$ be the Haar measure with $\mu_\Sfin(K_\Sfin)=1$; it is the $\Sfin$-factor of the measure of
Part~III, because that measure gives the lattice stabiliser volume $1$ and the stabiliser is the product of its local components
(here $K$ is the stabiliser of the lattice of $Y_0$; Part~III writes $K_0$). The forms are built with the
floor-product measure $\pVtwgm_\Sfin$ of \S\ref{p5:B2b:ss:tower}, which in the basis of $\mathfrak M_0^\flat$ (Part~III, Lemma~\xref{p3:lem:Y0flat}) is built from:
Haar measures on the vector spaces $V_l$ with $\vol(\pVtwO^{V_l})=1$; $\pVtwsk$; the densities $|c|_\Sfin^{\delta_l}dc$ on the Weyl
coordinates; the Gelfand--Leray measure of the top quadric relative to these; and the Haar measure $\mu_H$ of $H(\pVtwA)$ with
$\mu_H(H(\pVtwA)\cap K_\Sfin)=1$. It is a Haar measure (Proposition~\ref{p5:B2b:prop:integration}), hence
\[
\pVtwgm_\Sfin=c_\Sfin\,\mu_\Sfin,\qquad c_\Sfin:=\pVtwgm_\Sfin(K_\Sfin),\qquad 2^{-n}\le c_\Sfin\le1+2^{-n}
\]
(Proposition~\ref{p5:B2b:prop:volK}; the upper bound is the sharp input at $\Sfin$; its per-floor quadric bound
is proved there). In words: $\pVtwgm_\Sfin$ is the Haar measure obtained from the quotient integration formula along the tower
$G\supset G^{(1)}\supset\dots\supset H$ with the Gelfand--Leray (``norm-fibre'') measures on the orbits of the frame vectors and
$\mu_H$ on $H$; $c_\Sfin$ is the corresponding local density of the unimodular lattice. So
the measure at the level places is characterised intrinsically, by this integration formula, which is
also what fixes it in the top recursion (the descent \ref{p5:B2b:S1} at the top floor is homogeneous of degree $2$ in the
measure on one side and $3$ on the other, so it holds for $\pVtwgm_\Sfin$ and for no other multiple of $\mu_\Sfin$). Relative to
Part~III's measure the bottom value at $\Sfin$ is exactly $c_\Sfin$ times the $\mu_\Sfin$-normalised mass ratio:
$J_{\Sfin,0}\le c_\Sfin\,\pVtwkap_{\mu_\Sfin}(Z)/(\mu_\Sfin(Z)\mu_\Sfin(K_\Sfin(M)))$ (see \eqref{p5:B2b:eq:scaling}).
\item $\sfU(\pVtwA)$: $\pVtwfl=\pVtwgm_\sfU(\sfU\cap K_\Sfin(M))=\prod_{l<\varrho}|M|_\Sfin^{\delta_l+1/2}$ for the measure
$\eta_0*\dots*\eta_{\varrho-1}$ of \S\ref{p5:B2b:ss:tower}; $\mu_H$ on $H$ as above.
\end{itemize}

\subsection{The tower at an abstract place}\label{p5:B2b:ss:tower}

\subsubsection*{Places}
A \emph{place} in this section is one of the following rings $A$, with the structure listed.
\begin{itemize}
\item $A=\C$: complex conjugation; Lebesgue measure $dc$; modulus $|c|_A=|c|^2$; $\psi_A=\pVtwe$; $\vartheta=\frac12$; $\delta=\frac
i2$; level unit $g=1$.
\item $A=\pVtwA$: the involution induced by complex conjugation of $E$ (it permutes the factors); $dc$ with $\vol(\pVtwO)=1$;
$|c|_A=|c|_\Sfin$; $\psi_A=\psi_\Sfin$; $\vartheta\in\pVtwO$ with $\vartheta+\bar\vartheta=1$ and a skew unit $\delta\in\pVtwO^\times$;
level unit $g=M$.
\end{itemize}
In both cases $|\bar c|_A=|c|_A$, multiplication by an invertible matrix $X$ on $A^m$ multiplies Haar measure by
$|\det X|_A$, almost every element of $A$ is a unit, $\psi_A$ is a continuous unitary character trivial on traces
$x+\bar x$ (at $\Sfin$ because $\varpi$ is skew), and $\pVtwsk$ is the Haar measure on the skew elements normalised as in
\S\ref{p5:B2b:ss:L4}.

\subsubsection*{The hermitian space and its floors}
$V=V_A$ is free with basis $e_0,\dots,e_{\varrho-1}$, a basis of a middle block $V_{\mathrm{mid}}$ containing the last frame
vector $z$, and $e^*_0,\dots,e^*_{\varrho-1}$; $h(e_a,e^*_b)=\delta_{ab}$, $h(e_a,e_b)=h(e^*_a,e^*_b)=0$, the pairs are
orthogonal to $V_{\mathrm{mid}}$. At $\C$, $V_{\mathrm{mid}}=X_0\oplus\C z$ with the orthonormal basis $x_i$ of $X_0$ and
$h(z,z)=-1$. At $\Sfin$, $V_{\mathrm{mid}}=X_0\oplus\pVtwA z$ in the basis of $\mathfrak M_0^\flat$ (Part~III, Lemma~\xref{p3:lem:Y0flat}; $x_i$ for $i\ne k_0$,
$x_{k_0}/\bar\pi_N+z/N$, $z$), with $h(z,z)=-N$; the Gram matrix of $V$ in this basis is unimodular over $\pVtwO$. In both cases
$V_{\mathrm{mid}}$ has a basis consisting of one hyperbolic pair containing $z$-direction data, further hyperbolic pairs and an
orthonormal part, whose Gram determinant has modulus one; this is what defines the Gelfand--Leray measures below. $G=U(V)$.

The \emph{frame} is $f_a=e_a$ ($a<\varrho$), $f_\varrho=z$. The \emph{floor} of a basis vector is $a$ for $e_a,e^*_a$, $\varrho$
for $z$, and $\varrho+1$ for the other vectors of the middle block. $V_l$ is the span of the basis vectors of floor $\ge l$, so
$\dim V_{a+1}=\delta_a$ for $a<\varrho$. $G^{(l)}\subset G$ is the subgroup fixing all basis vectors of floor $<l$; it preserves
$V_l$ and is $U(V_l)$. $G^{(0)}=G$, and $H:=G^{(\varrho+1)}$ is the fixer of the pairs and of $z$ (it is $U(X_0)$ at $\C$).
$R^{(l)}$ ($l\le\varrho+1$) is the group of $g\in G$ with $gf_j-f_j\in\langle f_0,\dots,f_{j-1}\rangle$ for $j<l$, and
$R^{(l)}:=\sfU$ for $l\ge\varrho+2$ (so that ``near at $\varrho+2$'' means $\sfU x\cap K_{\mathrm{box}}\ne\emptyset$). For $l<\varrho$, $v\in V_{l+1}$
and a skew $\beta$, $n_l(v,\beta)\in G^{(l)}$ is the Eichler transformation (the hermitian analogue of those of \cite{Eichler1952}) fixing $e_l$ with
$n_l(v,\beta)e^*_l=e^*_l+v+(\beta-\vartheta h(v,v))e_l$ (and $w\mapsto w-h(v,w)e_l$ on $V_{l+1}$); these form the Heisenberg
group $N_l$ of floor $l$. The following facts are elementary linear algebra (Gauss elimination along an isotropic frame):
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item\label{p5:B2b:T1} the stabiliser of $f_l$ in $G^{(l)}$ is $R^{(l+1)}\cap G^{(l)}=G^{(l+1)}N_l$, with $N_l$ normal in it;
\item\label{p5:B2b:T2} $\sfU=N_0N_1\cdots N_{\varrho-1}$, every $u\in\sfU$ has a unique such factorisation, and $G^{(l)}$ normalises
$N_0\cdots N_{l-1}$;
\item\label{p5:B2b:T3} for $s\in R^{(i+1)}\cap G^{(i)}$ ($i\le\varrho$) and $x\in G$: $Z(sx)_{ii}=Z(xs)_{ii}=Z(x)_{ii}$, where
$Z(x)=(h(f_a,xf_{a'}))_{a,a'\le\varrho}$ is the frame Gram matrix;
\item\label{p5:B2b:T4} $R^{(l)}=G^{(l)}\cdot\sfU_{<l}$ with $\sfU_{<l}=N_0\cdots N_{l-1}$ (for $l\ge\varrho$ put $N_l:=\{1\}$, so
$\sfU_{<l}=\sfU$ for $l\ge\varrho$), and $\sfU_{<l}\subset R^{(l+1)}$ is
normalised by $G^{(l)}$.
\end{enumerate}
For \ref{p5:B2b:T1}: if $g\in G^{(l)}$ fixes $f_l$ it fixes all $f_j$, $j\le l$; conversely an element of $R^{(l+1)}\cap G^{(l)}$
moves $f_l$ inside $V_l\cap(f_l+\langle f_0,\dots,f_{l-1}\rangle)=\{f_l\}$; removing the column $ge^*_l-e^*_l$ by the unique
element of $N_l$ with that column leaves an element fixing the pair $(e_l,e^*_l)$, i.e.\ of $G^{(l+1)}$. \ref{p5:B2b:T2} and
\ref{p5:B2b:T4} follow by iterating, and \ref{p5:B2b:T3} because $s$ and $s^{-1}$ fix $f_i$.

For $c\in A^\times$, $w_l(c)$ maps $e_l\mapsto ce^*_l$, $e^*_l\mapsto\bar c^{-1}e_l$ and fixes the other basis vectors; for a head
$p$ and $j\le\varrho$, $w^{(j)}_p=\prod_{a<j}w_a(p_a)$ and $d^{(j)}_{p,q}=(w^{(j)}_q)^{-1}w^{(j)}_p$, a diagonal element which
commutes with $G^{(j)}$; $w_p:=w^{(\varrho)}_p$. Note $Z(w_l(c))_{ll}=c$. The \emph{head density} is
$D_j(p,q)=\prod_{a<j}|p_aq_a|_A^{\delta_a/2}$.

\subsubsection*{Floor measures}
For a free hermitian $A$-module $V'$ with a basis of Gram determinant of modulus one and Haar measure $dv$ (the coordinate
Haar measure), the \emph{Gelfand--Leray measures} $(\mu^{V'}_\alpha)$, indexed by the hermitian elements
$\alpha=\delta^{-1}\beta$ ($\beta$ skew), are the measures on the quadrics $\{h(v,v)=\alpha\}$ which disintegrate $dv$ along
$v\mapsto h(v,v)$ with respect to $\pVtwsk(\beta)$ and depend continuously on $\alpha$ (as functionals on $C_c(V')$). When $V'$ has a
hyperbolic basis they exist for every $\alpha$ (including $\alpha=0$), they are unique, and every isometry of $V'$ preserves each of them
(Lemma~\ref{p5:B2b:lem:GL} below). All the spaces to which they are applied have a hyperbolic basis: $V_l$ ($l\le\varrho$) at both
places, and $X_0$ and the orthonormal blocks $A^b$ ($b\ge2$) at $\Sfin$ (Lemma~\ref{p5:B2b:lem:GL}(d)).
\begin{lemma}[\AnalysisTag{ANA}\enspace Gelfand--Leray measures]\label{p5:B2b:lem:GL}
Let $A$ be a place ($\C$ or $\pVtwA$) and $V'$ a free hermitian $A$-module with a basis $b_1,b_2,b_3,\dots,b_m$ \textup{($m\ge2$)} whose
Gram matrix has determinant of modulus one and satisfies $h(b_1,b_1)=h(b_2,b_2)=0$, $h(b_1,b_2)=1$, $b_1,b_2\perp b_i$ \textup{($i\ge3$)}
(a \emph{hyperbolic basis}). Let $dv$ be the coordinate Haar measure of a basis of $V'$ with Gram determinant of modulus one.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Existence and continuity.)} There is a family $(\mu^{V'}_\alpha)_{\alpha\in A^{\mathrm h}}$ of Borel measures on $V'$, finite on
compact sets, such that \textup{(GL1)} $\mu^{V'}_\alpha$ is carried by $\{h(v,v)=\alpha\}$; \textup{(GL2)}
$\int_{V'}F(h(v,v),v)\,dv=\int_{A^{\mathrm{sk}}}\int F(\delta^{-1}\beta,v)\,d\mu^{V'}_{\delta^{-1}\beta}(v)\,d\pVtwsk(\beta)$ for every Borel $F\ge0$ on
$A^{\mathrm h}\times V'$; \textup{(GL3)} $\beta\mapsto\int f\,d\mu^{V'}_{\delta^{-1}\beta}$ is finite and continuous on $A^{\mathrm{sk}}$ for every
$f\in C_c(V')$. This holds at every $\alpha$, including the singular value $\alpha=0$, at which $v\mapsto h(v,v)$ is not submersive at $v=0$.
\item \emph{(Uniqueness.)} If $(\mu'_\alpha)$ is a family of Borel measures with \textup{(GL2)} and \textup{(GL3)}, then
$\mu'_\alpha=\mu^{V'}_\alpha$ for every $\alpha$.
\item Every isometry of $V'$ preserves each $\mu^{V'}_\alpha$.
\item A hyperbolic basis exists for: $V_l$ \textup{($l<\varrho$)} at both places; $V_\varrho$ at both places; and, at $\pVtwA$, every free
module with an orthonormal basis of rank $\ge2$ (in particular $X_0$ and the blocks $A^b$, $b\ge2$, with the form $v^*v$).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The Haar measure.} If $P$ is the matrix of a change between two bases with Gram matrices $\mathbf G,\mathbf G'=P^*\mathbf GP$, then
$|\det\mathbf G'|_A=|\det P|_A^2|\det\mathbf G|_A$ (as $|\bar c|_A=|c|_A$), and the two coordinate Haar measures differ by the factor
$|\det P|_A$ (\ref{p5:gf:V9:Pl2}). When both Gram determinants have modulus one, $|\det P|_A=1$; so $dv$ is the coordinate Haar measure of the
hyperbolic basis, and it does not depend on the basis chosen.

(a), (b) This is Step~4(c) of the proof of Proposition~\ref{p5:B2b:prop:topfinite} (Part~V, p.~\pageref{p5:gf:V14:step4c}),
with $\mu^{V'}_\alpha:=\lambda_\alpha$, the image of $dt\,dw\,\pVtwsk(a)$ under the flat chart $\kappa_\alpha$ of \eqref{p5:gf:V14:chart}:
(GL1) is (4c)(i), (GL2) is (4c)(ii), (GL3) is (4c)(iii), and (4c)(iv) shows that $\int f\,d\mu'_\alpha=\int f\,d\lambda_\alpha$ for all
$f\in C_c(V')$ and all $\alpha$. The chart is defined for every $\alpha$, and (4c)(ii),(iii) are proved for every $\beta$; nothing in them
requires $\alpha\ne0$. That step is written at $\pVtwA$, but its proof, together with Step~4(b) on which it rests, uses of $A$ only the
properties \ref{p5:gf:V9:Pl1}--\ref{p5:gf:V9:Pl3} of Definition~\ref{p5:gf:V9:def:place}: the map
$(a,b)\mapsto\vartheta\delta^{-1}a+b$ carries $\pVtwsk\times\pVtwsk$ to $dc$ (\ref{p5:gf:V9:Pl1}); hence, with
$\vol(mY)=|m|_A\vol(Y)$ (\ref{p5:gf:V9:Pl2}), $\pVtwsk(t\bar tX)=|t|_A\pVtwsk(X)$ for $t\in A^\times$; non-units form a null set and
$|t|_A^{-1/2}$ is locally integrable (\ref{p5:gf:V9:Pl3}); and compactness and dominated convergence. These hold at $\C$ and at $\pVtwA$
(Lemmas~\ref{p5:gf:V9:PC:place} and~\ref{p5:gf:V9:PS:place}; \ref{p5:gf:V9:Pl1}--\ref{p5:gf:V9:Pl3} there do not use the base item of the
latter). Measures with (GL3) are finite on compact sets (a compact set lies under some $f\in C_c^+(V')$ with $f\ge1$ on it); $V'$ is
locally compact and second countable, so such measures are regular and determined by their integrals against $C_c(V')$; this turns
(4c)(iv) into $\mu'_\alpha=\mu^{V'}_\alpha$.

(c) Let $g$ be an isometry. Then $|\det g|_A=1$ ($g^*\mathbf Gg=\mathbf G$), so $g$ preserves $dv$, and $h(gv,gv)=h(v,v)$. Hence the images
$g_*\mu^{V'}_\alpha$ satisfy (GL2), and (GL3) because $f\circ g\in C_c(V')$; by (b), $g_*\mu^{V'}_\alpha=\mu^{V'}_\alpha$.

(d) \emph{$V_l$, $l<\varrho$:} the basis of $V_l$ of \S\ref{p5:B2b:ss:tower} (the $e_a,e^*_a$ with $a\ge l$ and the basis of
$V_{\mathrm{mid}}$) has Gram determinant of modulus one, and $(b_1,b_2)=(e_l,e^*_l)$ is orthogonal to the other vectors.
\emph{$V_\varrho=V_{\mathrm{mid}}$ at $\C$:} with the orthonormal $x_1,\dots,x_k$ of $X_0$ and $h(z,z)=-1$, put $b_1=x_1+z$, $b_2=\frac12(x_1-z)$,
$b_{i+1}=x_i$ ($2\le i\le k$); then $h(b_1,b_1)=h(b_2,b_2)=0$, $h(b_1,b_2)=\frac12(1-h(z,z))=1$, and the change of basis from $(x_1,z)$ has
determinant $-1$. \emph{$V_\varrho$ at $\pVtwA$:} in the basis of \S\ref{p5:B2b:ss:tower} ($x_i$ for $i\ne k_0$, $v=x_{k_0}/\bar\pi_N+z/N$, $z$;
unimodular Gram matrix) put $b_1=-v$, $b_2=z-N\vartheta v$: $h(v,v)=N^{-1}-N^{-1}=0$, $h(v,z)=-1$, so $h(b_1,b_2)=1$,
$h(b_2,b_2)=-N+N\vartheta+N\bar\vartheta=0$, both are orthogonal to the $x_i$, $i\ne k_0$, and the change of basis from $(v,z)$ has determinant
$-1$ (this is the first pair of Lemma~\ref{p5:gf:V9:PS:datum}). \emph{Orthonormal $x_1,\dots,x_d$, $d\ge2$, at $\pVtwA$:} with $c\in\pVtwO$,
$c\bar c=-1$ (Step~4(a) of the proof of Proposition~\ref{p5:B2b:prop:topfinite}), $b_1=x_1+cx_2$, $b_2=\vartheta x_1-\bar\vartheta cx_2$,
$b_{i}=x_i$ ($i\ge3$) is a hyperbolic basis: $h(b_1,b_1)=1+\bar cc=0$, $h(b_2,b_2)=\vartheta\bar\vartheta(1+\bar cc)=0$,
$h(b_1,b_2)=\vartheta-\bar cc\bar\vartheta=1$, and the change of basis has determinant $-c$, of modulus one. In every case the Gram
determinant of the new basis is $-1$ times that of the orthonormal (resp.\ unimodular) rest, of modulus one.
\end{proof}

\begin{unnumberedremark}[Relation to the literature]
Over one local field and on the locus where $v\mapsto h(v,v)$ is submersive, the measures of
(a) are the fibre measures $|\theta_y|_v$, $\theta_y=(\omega/f^*\eta)_y$, of \cite[n$^\circ$~6, p.~13, formula~(7)]{Weil1965}, and Weil notes
there that they form the only family with property (7) for continuous compactly supported test functions on that locus.
\emph{What is changed here:} the measure on the base is $\pVtwsk$ (which only rescales them); $A$ is a finite product of local fields (or
$\C$); the test functions are all of $C_c(V')$, including those not vanishing near $v=0$, and the family is continuous at the singular
value $\alpha=0$, which the tower uses for the isotropic quadrics $Q_l$, $l<\varrho$. \emph{Where proved:} Lemma~\ref{p5:B2b:lem:GL}, by
the explicit flat chart of a hyperbolic basis (the route of the formal proof). At $\C$ the definite spaces (no hyperbolic basis) are not
covered by the lemma; where their fibre measures are used (the block at $\C$ in Lemma~\ref{p5:gf:V9:PC:gauge}) they are given in polar
coordinates.
\end{unnumberedremark}
 For $l\le\varrho$ put $Q_l=\{v\in V_l:h(v,v)=h(f_l,f_l)\}$ and $\mu_{Q_l}=\mu^{V_l}_{h(f_l,f_l)}$.

The measures on $G$ are:
\begin{itemize}
\item $\eta_l$ ($l<\varrho$): the image of (Haar measure of $V_{l+1}$)$\times\pVtwsk$ under $(v,\beta)\mapsto n_l(v,\beta)$; it is a
bi-invariant Haar measure of $N_l$; $\eta_l=\delta_1$ for $l\ge\varrho$;
\item $\theta_l$ ($l<\varrho$): $\zeta_l*\eta_l$, where $\zeta_l$ is the image of $|c|_A^{\delta_l}dc$ under $c\mapsto w_l(c)^{-1}$;
\item $\theta_\varrho$: a measure carried by $G^{(\varrho)}$ such that $\sigma\mapsto\sigma^{-1}z$ carries $\theta_\varrho$ to
$\mu_{Q_\varrho}$; at $\C$, $\theta_\varrho=\zeta_\varrho*\mu_{U(k)}$ with $\zeta_\varrho$ the image of
$\frac{2\pi^k}{(k-1)!}((|c|^2-1)_+)^{k-1}dc$ under $c\mapsto(1_c)^{-1}$, $1_c$ the boost of Definition~\ref{p5:B2b:def:topC};
at $\Sfin$ it is the image of $\mu_{Q_\varrho}$ under Eichler maps (Lemma~\ref{p5:B2b:lem:thetatop}), and
$\theta_\varrho(K_\Sfin)\ge\vol(\pVtwO^\times)$;
\item $\theta_{\varrho+1}=\mu_H$: at $\C$ the Haar probability measure of $U(k)$; at $\Sfin$ the right Haar measure of $H(\pVtwA)$
with $\mu_H(H\cap K_\Sfin)=1$; $\theta_l=\delta_1$ for $l\ge\varrho+2$.
\end{itemize}
With $\mu*\nu$ the image of $\mu\times\nu$ under multiplication, put
\begin{gather*}
\pVtwgm_{\ge l}=(\eta_{\varrho+1}*\theta_{\varrho+1})*\cdots*(\eta_l*\theta_l),\qquad\pVtwgm=\pVtwgm_{\ge0},\\
\pVtwgm_{<j}=(\eta_{j-1}*\theta_{j-1})*\cdots*(\eta_0*\theta_0),\qquad\theta_{\ge l}=\theta_{\varrho+1}*\cdots*\theta_l,
\end{gather*}
so that $\pVtwgm=\pVtwgm_{\ge j}*\pVtwgm_{<j}$. $\theta_{\ge l}$ represents integration over $(\sfU\cap G^{(l)})\backslash G^{(l)}$, and
$\pVtwgm_{<\varrho}$ contains $\eta_0*\dots*\eta_{\varrho-1}$, a Haar measure of $\sfU$ (by \ref{p5:B2b:T2}).

\begin{proposition}[\AnalysisTag{ANA}\enspace integration formula]\label{p5:B2b:prop:integration}
\textup{(i)} For $l\le\varrho$ the map $\sigma\mapsto\sigma^{-1}f_l$ carries $\theta_l$ to $\mu_{Q_l}$.
\textup{(ii)} Let $l\le\varrho+1$ and let $S\supset G^{(l)}$ be a subgroup. If $\Phi\ge0$ is measurable on $G$ and
$\Phi(n\sigma)=\Phi(\sigma)$ for $n\in R^{(l+1)}\cap S$, then $\int\Phi(\sigma s)\,d\theta_l(\sigma)=\int\Phi\,d\theta_l$ for every
$s\in R^{(l)}\cap S$.
\textup{(iii)} $\pVtwgm_{\ge l}$ is invariant under right translation by $G^{(l)}$; in particular $\pVtwgm$ is right invariant on $G$.
If $0<\pVtwgm(B)<\infty$ for some compact neighbourhood $B$ of $1$, then $\pVtwgm$ is a Haar measure of $G$.
\end{proposition}

\begin{proof}
(i) For $l=\varrho$ this is the defining property of $\theta_\varrho$ (at $\C$ it is checked in
Lemma~\ref{p5:B2b:lem:topC}(i)). Let $l<\varrho$. A point $X\in Q_l$ (an isotropic vector of $V_l$) with $t=h(e_l,X)\in A^\times$
(a full-measure condition) is $X=te^*_l+x+se_l$ with $x\in V_{l+1}$. Write $x=ta$ and $s=t\gamma$; then
$h(X,X)=t\bar t(\gamma+\bar\gamma)+h(x,x)$. In the coordinates $(t,a,\gamma)$ the Haar measure of $V_l$ is
$|t|_A^{\delta_l+1}\,dt\,da\,d\gamma$, and $d\gamma=\pVtwsk(\beta')\pVtwsk(\beta)$ for $\gamma=\vartheta\delta^{-1}\beta'+\beta$, where
$\gamma+\bar\gamma=\delta^{-1}\beta'$. For fixed $(t,a,\beta)$, $h(X,X)=\delta^{-1}(t\bar t\beta')+h(x,x)$, and multiplication by the
hermitian unit $t\bar t$ scales $\pVtwsk$ by $|t|_A$ (at $\C$: $|t|^2$ on $i\R$; at $\Sfin$: the skew elements are free of rank one
over the fixed ring, on which the modulus of $t\bar t$ is $|t|_A$). Dividing by this Jacobian (this is the flat chart of
Lemma~\ref{p5:B2b:lem:GL} for the hyperbolic pair $(e_l,e^*_l)$, whose image measures are the Gelfand--Leray measures by part (b)
there), the Gelfand--Leray measure of $Q_l$ in the coordinates $(t,a,\beta)$ is $|t|_A^{\delta_l}\,dt\,da\,\pVtwsk(\beta)$. On the other hand, for
$\sigma=w_l(c)^{-1}n_l(a',\beta'')$ one computes $\sigma^{-1}e_l=n_l(a',\beta'')^{-1}(ce^*_l)=c\,(e^*_l-a'+\gamma'e_l)$ with
$\gamma'$ an affine function of $\beta''$ with skew part $-\beta''$; so $t=c$, $a=-a'$, and $\beta$ is a translate of
$-\beta''$ by an amount depending on $a'$ only. The image of $|c|_A^{\delta_l}dc\,da'\,\pVtwsk(\beta'')$ is therefore
$|t|_A^{\delta_l}dt\,da\,\pVtwsk(\beta)=\mu_{Q_l}$.

(ii) By \ref{p5:B2b:T4} write $s=\gamma\nu$ with $\gamma\in G^{(l)}$, $\nu\in\sfU_{<l}$. For $\sigma\in G^{(l)}$ (where
$\theta_l$ is carried), $\sigma\gamma\nu=\bigl(\sigma\gamma\nu(\sigma\gamma)^{-1}\bigr)\sigma\gamma$ and the bracket lies in
$\sfU_{<l}\cap S\subset R^{(l+1)}\cap S$, so $\Phi(\sigma s)=\Phi(\sigma\gamma)$. If $l=\varrho+1$, $\theta_l=\mu_H$ is right
invariant under $H=G^{(l)}\ni\gamma$. If $l\le\varrho$: by \ref{p5:B2b:T1}, $\Phi$ restricted to $G^{(l)}$ factors as
$\Phi(\sigma)=\Psi(\sigma^{-1}f_l)$ with $\Psi$ measurable (the fibres of $\sigma\mapsto\sigma^{-1}f_l$ are the cosets of the
stabiliser; measurability by the standard Borel property). By (i), $\int\Phi(\sigma\gamma)d\theta_l=\int\Psi(\gamma^{-1}v)\,
d\mu_{Q_l}(v)=\int\Psi\,d\mu_{Q_l}=\int\Phi\,d\theta_l$, since $\gamma^{-1}$ is an isometry of $V_l$ and preserves $\mu_{Q_l}$.

(iii) Descending induction on $l$; for $l\ge\varrho+2$ there is nothing to prove. Write
$\pVtwgm_{\ge l}=\rho*\theta_l$ with $\rho=\pVtwgm_{\ge l+1}*\eta_l$. $\rho$ is right invariant under $G^{(l+1)}$ (induction, and
$\eta_l$ is invariant under conjugation by $G^{(l+1)}$, which acts on $(v,\beta)$ by $(uv,\beta)$ with $|\det u|_A=1$) and under
$N_l$ ($\eta_l$ is a right Haar measure of $N_l$), hence under $R^{(l+1)}\cap G^{(l)}$ by \ref{p5:B2b:T1}. For $f\ge0$ and
$s\in G^{(l)}$, $\int f\,d(\rho*\theta_l*\delta_s)=\int\mathrm{av}(\sigma s)\,d\theta_l(\sigma)$ with
$\mathrm{av}(y)=\int f(xy)\,d\rho(x)$, which is left invariant under $R^{(l+1)}\cap G^{(l)}$; (ii) with $S=G^{(l)}$ removes $s$. Finally $G$ is
unimodular, and a right invariant Radon measure that is finite and nonzero on a compact neighbourhood is a Haar measure.
\end{proof}

\begin{remark}
The proposition is the classical computation of Haar measure through the successive orbits of a frame (Siegel's inductive method
\cite{Siegel1935}; the coordinates $u\,w_p\,\sigma\,u'$ are those of the big cell of the Bruhat decomposition). Here the floors carry explicit measures at $\C$ and at $\Sfin$ simultaneously, and the
big cell is needed in an integral form; we prove the parts we use. The finiteness hypothesis of (iii) is
Proposition~\ref{p5:B2b:prop:volK} at $\Sfin$ and Proposition~\ref{p5:B2b:prop:Cmeasure} at $\C$.
\end{remark}

\subsection{Cut Bessel functions, correlations and the floor forms}\label{p5:B2b:ss:forms}

Fix a compact set $K_{\mathrm{box}}\subset G$: at $\C$, $\{\|x\|_{\mathrm{op}}\le\pVtwbox\}$; at $\Sfin$, $K_\Sfin$. A point $x$ is
\emph{near at $j$} if $R^{(j)}x\cap K_{\mathrm{box}}\ne\emptyset$. For $u\in\sfU$ let $\sigma(u)$ be the sum of the
simple-root entries of $u$ (as in \S\ref{p5:B2b:ss:realsetup}).

\begin{definition}[cut Bessel function]\label{p5:B2b:def:cut}
A \emph{cut Bessel function} is a bounded measurable $W\colon G\to\C^I$ ($I$ finite) with $W(ux)=\psi_A(g^{-1}\sigma(u))W(x)$ for
$u\in\sfU$, and such that $W(x)\ne0$ implies $\sfU x\cap K_{\mathrm{box}}\ne\emptyset$.
\end{definition}

At $\C$, $W^\flat$ is a cut Bessel function by \ref{p5:B2b:R1} and \ref{p5:B2b:R3}; at $\Sfin$ the finite Bessel vectors of
\S\ref{p5:B2b:ss:finite} are. Fix a cut Bessel function $W$. For $d\in G$ put $k_d(x,y)=\langle W(x),W(dy)\rangle$ and, for
$l\ge0$,
\[
C_l(k_d;x,y)=\int_Gk_d(\sigma x,\sigma y)\,d\theta_{\ge l}(\sigma)\qquad(\text{the correlation from floor }l\text{ on}).
\]

\begin{lemma}[\AnalysisTag{ANA}\enspace correlations]\label{p5:B2b:lem:corr}
Let $j\le l$ and let $d$ commute with $G^{(j)}$ (e.g.\ $d=d^{(j)}_{p,q}$). Assume \textup{(E0)} of
Theorem~\ref{p5:B2b:thm:engine}. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the integral defining $C_l(k_d;x,y)$ converges absolutely, uniformly in $x,y$, and
$C_l(k_d;x,y)=\int C_{l+1}(k_d;\sigma x,\sigma y)\,d\theta_l(\sigma)$;
\item $C_l(k_d;sx,sy)=C_l(k_d;x,y)$ for $s\in R^{(l)}\cap G^{(j)}$;
\item if $C_l(k_d;x,y)\ne0$ then $x$ is near at $l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $|k_d|\le\|W\|_\infty^2$ and $k_d(\sigma x,\sigma y)\ne0$ forces $\sigma x$ to be near at $\varrho+2$; (E0) bounds the
$\theta_{\ge l}$-mass of such $\sigma$ uniformly. The recursion is Fubini for $\theta_{\ge l}=\theta_{\ge l+1}*\theta_l$.
(b) Descending induction on $l$. For $l\ge\varrho+2$, $\theta_{\ge l}=\delta_1$ and $s\in R^{(\varrho+2)}\cap G^{(j)}\subset\sfU$;
then $W(sx)=\psi_A(g^{-1}\sigma(s))W(x)$ and $W(dsy)=W(sdy)=\psi_A(g^{-1}\sigma(s))W(dy)$ since $d$ commutes with $s$; the two
unimodular factors cancel in the inner product. For smaller $l$ use (a): the function $\sigma\mapsto C_{l+1}(k_d;\sigma
x,\sigma y)$ is left invariant under $R^{(l+1)}\cap G^{(j)}$ by induction, so Proposition~\ref{p5:B2b:prop:integration}(ii) with
$S=G^{(j)}\supset G^{(l)}$ gives $\int C_{l+1}(k_d;\sigma sx,\sigma sy)d\theta_l(\sigma)=\int C_{l+1}(k_d;\sigma x,\sigma
y)d\theta_l(\sigma)$ (apply it to real and imaginary, positive and negative parts).
(c) If $x$ is not near at $l$, then $\sigma x$ is not near at $\varrho+2$ for $\sigma\in G^{(l)}$, so $W(\sigma x)=0$.
\end{proof}

\begin{definition}[floor forms]\label{p5:B2b:def:forms}
Let $j\le\varrho$, let $p,q$ be heads with entries in $A^\times$, $d=d^{(j)}_{p,q}$, and let $\omega\colon G\to\C$ be measurable
with $|\omega|\le1$. For $x,g\in G$ put
\[
\Pi_j(x,g;w)=C_{j+1}(k_1;g,gx)\;\overline{C_{j+1}(k_d;w^{-1}g,w^{-1}gx)}\qquad(w\in G),
\]
\[
\pVtwI_j(p,q;\omega)=D_j(p,q)\int_{G\times G}\int_G\int_G\omega(\sigma\tau^{-1})\,\Pi_j\bigl(x,\sigma g;\sigma w^{(j)}_p\tau^{-1}\bigr)
\,d\theta_j(\sigma)\,d\theta_j(\tau)\,d\pVtwgm(x)\,d\pVtwgm_{<j}(g).
\]
The \emph{majorant} is $\mathfrak F_j(x)=\int\mathrm{pv}_j(k_1;g,gx)\,\mathrm{pv}_j(k_d;(w^{(j)}_p)^{-1}g,(w^{(j)}_p)^{-1}gx)
\,d\pVtwgm_{<j}(g)$ with $\mathrm{pv}_j(k;y,y')=\int|C_{j+1}(k;\sigma y,\sigma y')|\,d\theta_j(\sigma)$.
\end{definition}

Since $|\omega|\le1$, the integrand of $\pVtwI_j$ is bounded in modulus by $\mathrm{pv}\cdot\mathrm{pv}$, so $\pVtwI_j$ is defined by
an absolutely convergent integral as soon as $\int\mathfrak F_j\,d\pVtwgm<\infty$ (this is (E1) of Theorem~\ref{p5:B2b:thm:engine}),
and then
\begin{equation}\label{p5:B2b:eq:majorant}
|\pVtwI_j(p,q;\omega)|\le D_j(p,q)\int_G\mathfrak F_j(x)\,d\pVtwgm(x).
\end{equation}
The form is the $j$-th partial integral of the pairing of the two orbital integrals $J(w_p\cdot)$, $J(w_q\cdot)$ in the big-cell
coordinates; $\Pi_j$ is the product of the two correlations from floor $j+1$ on, and at weight $\omega=1$ the inner double integral
equals the product of the two correlations from floor $j$ on, $C_j(k_1;g,gx)\overline{C_j(k_d;(w^{(j)}_p)^{-1}g,(w^{(j)}_p)^{-1}gx)}$
(Lemma~\ref{p5:B2b:lem:corr}(a) twice; for $j\ge1$ this is $\Pi_{j-1}(x,g;w^{(j)}_p)$ with $d=d^{(j)}_{p,q}$).

\begin{lemma}[\AnalysisTag{ANA}\enspace the bottom form is a mass]\label{p5:B2b:lem:mass}
$\pVtwI_0(p,q;1)=\int_G\bigl|C_0(k_1;1,x)\bigr|^2\,d\pVtwgm(x)$ for all heads $p,q$; in particular it is real and $\ge0$.
\end{lemma}

\begin{proof}
For $j=0$: $D_0=1$, $\pVtwgm_{<0}=\delta_1$, $w^{(0)}_p=1$ and $d=1$. By Lemma~\ref{p5:B2b:lem:corr}(a), the inner double integral
at weight $1$ is $C_0(k_1;1,x)\overline{C_0(k_1;1,x)}$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace descent, general form]\label{p5:B2b:prop:descentgeneral}
Let $i\le\varrho$ and suppose that $\theta_i=\zeta'*\zeta$, where $\zeta'$ is the image of $\rho(c)\,dc$ under $c\mapsto v(c)^{-1}$
for a measurable $v\colon A\to G^{(i)}$ and an a.e.\ finite measurable $\rho\ge0$ on $A$, and $\zeta$ is an $s$-finite measure
carried by $R^{(i+1)}\cap G^{(i)}$. Let $p,q$ be heads with $\int\mathfrak F_i\,d\pVtwgm<\infty$ and $\varphi\colon A\to\C$
measurable with $|\varphi|\le1$, and suppose $Z(v(c))_{ii}=c$ for a.e.\ $c$ with $\rho(c)\ne0$. Then
\[
\Psi(c)=\varphi(c)\,D_i(p,q)\,\rho(c)\int_{G\times G}\Pi_i\bigl(x,g';w^{(i)}_pv(c)\bigr)\,d\pVtwgm(x)\,d\bigl((\zeta*\theta_i)*\pVtwgm_{<i}\bigr)(g')
\]
is integrable on $A$ and $\int_A\Psi(c)\,dc=\pVtwI_i\bigl(p,q;\varphi(Z(\cdot)_{ii})\bigr)$.
\end{proposition}

\begin{proof}
Write $\omega=\varphi(Z_{ii})$, $w=w^{(i)}_p$, $d=d^{(i)}_{p,q}$, and fix $x,g$ and $\sigma\in G^{(i)}$ (where $\theta_i$ is carried). The
$\tau$-integrand $\tau\mapsto\omega(\sigma\tau^{-1})\Pi_i(x,\sigma g;\sigma w\tau^{-1})$ in the definition of $\pVtwI_i$ is left
invariant under $R^{(i+1)}\cap G^{(i)}$: $\omega$ by \ref{p5:B2b:T3}, the untwisted correlation does not involve $\tau$, and the
twisted one is evaluated at $(\sigma w\tau^{-1})^{-1}\sigma g=\tau w^{-1}g$ and at that point times $x$, where
Lemma~\ref{p5:B2b:lem:corr}(b) applies ($j=i$, $l=i+1$; $d$ commutes with $G^{(i)}$). By
Proposition~\ref{p5:B2b:prop:integration}(ii) (with $S=G^{(i)}$) we may replace $\tau$ by $\tau\sigma$; as $\sigma$ commutes with $w$,
the integrand becomes $\omega(\tau^{-1})\Pi_i(x,\sigma g;w\tau^{-1})$. Expand $\theta_i(\tau)=\zeta'*\zeta$: $\tau=v(c)^{-1}n$ with
$c\sim\rho(c)dc$ and $n\sim\zeta$. Then $\omega(\tau^{-1})=\varphi(Z(n^{-1}v(c))_{ii})=\varphi(c)$ by \ref{p5:B2b:T3}, and, since
$n\in R^{(i+1)}\cap G^{(i)}$ commutes with $w$ and Lemma~\ref{p5:B2b:lem:corr}(b) applies to the untwisted factor,
$\Pi_i(x,\sigma g;wn^{-1}v(c))=\Pi_i(x,n\sigma g;w\,v(c))$. Integrating over $n$, $\sigma$ and $g$ turns $n\sigma g$ into a variable
$g'$ distributed by $(\zeta*\theta_i)*\pVtwgm_{<i}$. This gives $\int\Psi=\pVtwI_i(p,q;\omega)$, the order of integration being
justified by Fubini: the integral of the modulus of the whole integrand is at most $D_i\\int\mathfrak F_i\,d\pVtwgm<\infty$, because
$|\omega|\le1$ and the modulus of the $(\sigma,\tau)$-integrand splits into the product of the two pivots. The same bound gives the
integrability of $\Psi$.
\end{proof}

\begin{theorem}[\AnalysisTag{ANA}\enspace descent]\label{p5:B2b:thm:descent}
Let $a<\varrho$, let $p,q$ be heads, let $\varphi\colon A\to\C$ be measurable with $|\varphi|\le1$, and assume
$\int\mathfrak F_a\,d\pVtwgm<\infty$ (for $p,q$ at floor $a$). For $c\in A$ put $p_c=p[a\leftarrow\pVtwu c]$, $q_c=q[a\leftarrow\pVtwu c]$.
Then $c\mapsto\varphi(c)\,\pVtwI_{a+1}(p_c,q_c;1)$ is integrable on $A$ and
\[
\int_A\varphi(c)\,\pVtwI_{a+1}(p_c,q_c;1)\,dc=\pVtwI_a\bigl(p,q;\varphi(Z(\cdot)_{aa})\bigr).
\]
In particular ($\varphi=\psi_A(\xi\,\cdot)$) the twisted integrals of $\pVtwI_{a+1}$ over a common $a$-th entry are the forms of
floor $a$ with the weight $x\mapsto\psi_A(\xi Z(x)_{aa})$, and ($\varphi=1$) $\int\pVtwI_{a+1}(p_c,q_c;1)dc=\pVtwI_a(p,q;1)$.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{p5:B2b:prop:descentgeneral} with $i=a$, $\theta_a=\zeta_a*\eta_a$: $v=w_a$, $\rho(c)=|c|_A^{\delta_a}$,
$\zeta=\eta_a$ (carried by $N_a\subset R^{(a+1)}\cap G^{(a)}$); $Z(w_a(c))_{aa}=c$. It remains to identify $\Psi(c)$ with
$\varphi(c)\pVtwI_{a+1}(p_c,q_c;1)$ for $c\in A^\times$ (non-units have measure zero). Indeed $w^{(a+1)}_{p_c}=w^{(a)}_pw_a(c)$,
$d^{(a+1)}_{p_c,q_c}=d^{(a)}_{p,q}$ (the factors $w_a(c)$ cancel), $D_{a+1}(p_c,q_c)=D_a(p,q)|c|_A^{\delta_a}$ and
$\pVtwgm_{<a+1}=(\eta_a*\theta_a)*\pVtwgm_{<a}$; and at weight $1$ the inner double integral in $\pVtwI_{a+1}(p_c,q_c;1)$ is
$\Pi_a(x,g';w^{(a+1)}_{p_c})=\Pi_a(x,g';w^{(a)}_pw_a(c))$ (the remark after \eqref{p5:B2b:eq:majorant}).
\end{proof}

\subsection{The decay engine}\label{p5:B2b:ss:engine}

The estimates of this subsection are the analytic bulk of this section. They are lossy: every constant except the bottom values
may be replaced by a larger one. We state them precisely, at both kinds of place, prove them after the statement, and outline
the argument after the proof.

At $\C$ let $W=W^\flat$ satisfy \ref{p5:B2b:R1}--\ref{p5:B2b:R3} and \ref{p5:B2b:R7}, put $\tilde k=k-3n-6$ (the number of free coordinates; written $s$ in the formal proof), and for $T\ge1$ let
$B(T)=\{x\in G_1:|(x-1)_{ab}|\le T^{99n}\text{ for all }a,b\}$ (entries in the basis of \S\ref{p5:B2b:ss:realsetup}). At $\Sfin$
let $W=W_Z$ be the finite Bessel vector of an intermediate group $Z$ (\S\ref{p5:B2b:ss:finite}), for the lattice datum of
\S\ref{p5:B2b:ss:finite} on $\Sfin$ or on any conjugation-stable subset of $\Sfin$.

\begin{theorem}[\AnalysisTag{ANA}\enspace decay engine]\label{p5:B2b:thm:engine}
The theta-tower estimates have the following properties.
\begin{enumerate}[label=\textup{(E\arabic*)},start=0]
\item \emph{(local finiteness)} For every $l\le\varrho+1$ there is $V_l<\infty$ with
$\theta_{\ge l}\{\sigma:\sigma x\text{ near at }\varrho+2\}\le V_l$ for all $x\in G$.
\item \emph{(absolute convergence)} $\int_G\mathfrak F_j\,d\pVtwgm<\infty$ for all $j\le\varrho$ and all heads $p,q$.
\item \emph{(decay)} Let $j\le\varrho$, $p,q$ heads, $\xi\in A^\times$, and let either $\omega(x)=\psi_A(\xi Z(x)_{jj})$, or $j=i+1$,
$\omega=1$ and $\xi=g^{-1}(p_i^{-1}-q_i^{-1})$. Then
\begin{align*}
\text{at }\C:\quad&|I|\,\bigl|c_F\,\pVtwI_j(p,q;\omega)\bigr|\le\Theta\,b^{2000n^9}\,\pVtwell_{k-n^7}(|\xi|^{-1})\,H_j(p)H_j(q);\\
\text{at }\Sfin:\quad&\bigl|\pVtwI^Z_j(p,q;\omega)\bigr|\le\pVtwmr(Z)\,|\xi|_\Sfin^{-(k-n^7)/2}\,[\pVtwO:\pVtwO\cap\xi^{-1}\pVtwO]^{-6}\,
\Bigl(\frac2{|M|_\Sfin}\Bigr)^{n^6}\Lambda^\Sfin_j(p)\Lambda^\Sfin_j(q).
\end{align*}
\item \emph{(remote positions, at $\C$)} For $t\ge1$ and all heads $p,q$:
$c_F\int_{G_1\setminus B(t\pVtwbox^{11n})}\mathfrak F_0\,d\pVtwgm\le\Theta\,\pVtwbox^{10^9n^4}\,\pVtwbox^{24k}\,t^{10^8n^4}\,t^{-\tilde k}$.
\item \emph{(tail, at $\Sfin$)} Let $Q\ge2$ be such that $|c|_\Sfin\le Q^{-1}$ for every $c\in\pVtwA^\times\cap\pVtwO$ with
$c^{-1}\notin\pVtwO$, and let $t\in\N$ with $t+2\cdot10^9n^4\le k$. Then $\int_{G\setminus K_\Sfin(M)}\mathfrak F_0\,d\pVtwgm\le
Q^{-t}\,\pVtwmr(Z)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Idea of the proof.} The five statements are consequences of one integrated estimate, proved once for an abstract
place carrying a \emph{gauge} (a notion of size with a loss constant $L_\Gamma$): the integral over the positions of the majorant
of the form integrand of floor $j$, multiplied by the head density, is at most a power $L_\Gamma^{O(n^4)}$ times the $L^2$ norm of
the matrix coefficient, times the $\tilde k$-th power of any pointwise gain (Theorem~\ref{p5:gf:V9:SH:sum}). The gains come
from a frequency or from two different heads (Plancherel in the $\approx k$ free coordinates) or from a deep frame vector; the
losses come from the $n$ floors only, never from the rank $r$. At $\C$ and at $\Sfin$ the gauges, the depths and the shells are
made concrete and the constants of (E0)--(E4) are read off (\S\ref{p5:gf:V9:ss:places}). The outline after the statement of
the theorem summarises the same argument.

\providecommand{\gfsz}[1]{A_{(#1)}}                 %
\providecommand{\gfdp}{\operatorname{dp}}            %
\providecommand{\gfwt}{\operatorname{wt}}            %
\providecommand{\gfcl}{\mathscr C}                   %
\providecommand{\gfpos}{\mathscr P}                  %
\providecommand{\gfLam}{L_\Gamma}                    %
\providecommand{\gfcpsi}{c_\psi}                     %
\providecommand{\gfSt}{\mathfrak d}                  %
\providecommand{\gfpv}{\operatorname{pv}}            %
\providecommand{\gfmaj}{\mathfrak F}                 %
\providecommand{\gfLone}{\mathfrak F}                %
\providecommand{\gfWS}{\mathfrak S}                  %
\providecommand{\gfWP}{\mathfrak P}                  %
\providecommand{\gfN}{\mathfrak N}                   %
\providecommand{\gffm}{\mathfrak m}                  %

\subsection{The setting of the proof}\label{p5:gf:V9:ss:setting}

The two kinds of place are treated by one argument. This subsection fixes the abstract setting: the place
(\S\ref{p5:B2b:ss:tower}, ``Places''), with the extra structure the estimates use; a \emph{place datum}
(the tower of \S\ref{p5:B2b:ss:tower} together with a level, a box, a notion of closeness of vectors and a set
of positions); and a \emph{gauge}, a filtration of $A$ by sizes with a constant $\gfLam$ whose powers bound all
losses. The verification of these structures at $\C$ and at $\Sfin$ is in
\S\ref{p5:gf:V9:ss:places}.

\emph{Level unit.} The level unit of \S\ref{p5:B2b:ss:tower} ($g=1$ at $\C$, $g=M$ at $\Sfin$) is written $M$ in
this proof; thus at $\C$ every occurrence of $M$ means $1$. It is fixed by the involution, $\bar M=M$.

\subsubsection*{Places}
\begin{definition}[place]\label{p5:gf:V9:def:place}
A \emph{place} is a commutative ring $A$ with an involution $c\mapsto\bar c$, a locally compact Polish topology for
which the ring operations and the involution are continuous, a Haar measure $dc$, and in addition
\begin{enumerate}[label=\textup{(Pl\arabic*)}]
\item\label{p5:gf:V9:Pl1} an element $\vartheta$ with $\vartheta+\bar\vartheta=1$, a unit $\delta$ with $\bar\delta=-\delta$, and a
Haar measure $\nu_{\mathrm{sk}}$ on the closed subgroup $A^-=\{\beta:\bar\beta=-\beta\}$ such that
$(\beta',\beta)\mapsto\vartheta\delta^{-1}\beta'+\beta$ carries $\nu_{\mathrm{sk}}\times\nu_{\mathrm{sk}}$ to $dc$;
\item\label{p5:gf:V9:Pl2} a measurable multiplicative map $|\cdot|_A\colon A\to[0,\infty]$ with $|\bar c|_A=|-c|_A=|c|_A$, such that for
every square matrix $X$ over $A$ with $\det X\in A^\times$ the map $v\mapsto Xv$ carries Haar measure of $A^m$ to
$|\det X|_A^{-1}$ times itself;
\item\label{p5:gf:V9:Pl3} almost every $c\in A$ is a unit, and $u\mapsto|u|_A^{-1/2}$ ($u\in A^\times$) is bounded by a locally
integrable function;
\item\label{p5:gf:V9:Pl4} a continuous character $\psi_A\colon(A,+)\to\{|z|=1\}$;
\item\label{p5:gf:V9:Pl5} \emph{(Plancherel constant)} a number $\gfcpsi\in[0,\infty]$ and a continuous integrable function
$G_\psi\ge0$ on $A$ with $G_\psi(0)=1$ and $\int_A\bigl|\int_AG_\psi(v)\psi_A(\bar vz)\,dv\bigr|\,dz\le\gfcpsi$.
\end{enumerate}
\end{definition}

At $\C$: $\vartheta=\frac12$, $\delta=\frac i2$, $|c|_\C=|c|^2$, $\psi_\C=\pVtwe$, and $\gfcpsi=\pi^2$ (with a
Gaussian $G_\psi$); at $\Sfin$: $|\cdot|_\Sfin$, $\psi_\Sfin$, and $\gfcpsi=1$ (with $G_\psi$ the indicator of
$\pVtwO$). These are verified in \S\ref{p5:gf:V9:ss:places}.

\subsubsection*{Vectors, frames and the free part}
We keep the notation of \S\ref{p5:B2b:ss:tower}: $V=V_A$ with basis $e_a$, $e^*_a$ ($a<\varrho$) and a basis of
the middle block $V_{\mathrm{mid}}$; $n=\varrho+1$; $r=\dim V$; the frame $f_a=e_a$ ($a<\varrho$), $f_\varrho=z$;
the groups $G^{(l)}$, $R^{(l)}$, $N_l$, $\sfU_{<l}=N_0\cdots N_{l-1}$; the measures $\eta_l$, $\theta_l$,
$\theta_{\ge l}$, $\pVtwgm$, $\pVtwgm_{<j}$; the Weyl elements $w_l(c)$, $w_p^{(j)}$ and the head density $D_j$.
Vectors are identified with their coordinate columns in the basis of $V$ of \S\ref{p5:B2b:ss:tower} (the \emph{tower basis}:
$e_a$, $e^*_a$ and the basis of $V_{\mathrm{mid}}$ fixed there, which contains $z$), and the hermitian form is
$h(v,w)=v^*\mathbf G w$ with the Gram matrix $\mathbf G$ of the basis (conjugate-linear in $v$). For a vector
$\omega$, $h(e_a,\omega)$ is the coordinate of $\omega$ at $e^*_a$.

\emph{The middle block.} A second basis of $V_{\mathrm{mid}}$, given in tower coordinates by a matrix of size $1$
(\ref{p5:gf:V9:G6}), consists of $m+1$ hyperbolic pairs and of orthonormal vectors
$x_i$, $i\in\iota$, with $\dim V_{\mathrm{mid}}=k+1=|\iota|+2m+2$; the Gram matrix $\mathbf G$ of the tower basis has $|\det\mathbf
G|_A=1$. All size statements below refer to tower coordinates. (At $\C$: $m=0$, one hyperbolic pair spanned by $x_{k_0}$ and $z$, and $\iota=\{i\ne k_0\}$; at $\Sfin$: the
basis of $\mathfrak M^\flat_0$ rearranged as in \S\ref{p5:gf:V9:ss:places}.) Number $\iota$ once and for all. Two
\emph{blocks} are the first two sets of $2m+2$ indices of $\iota$ in the reverse numbering; the \emph{free part}
$X'$ is the span of the remaining
\[
k':=|\iota|-2(2m+2)
\]
orthonormal vectors $x_i$. For $y\in V$ write $y_{X'}=(h(x_i,y))_{x_i\in X'}\in A^{k'}$. The \emph{volume exponent} is
\[
\tilde k:=\max\bigl(k'-(3n+1+m),0\bigr)
\]
(truncated subtraction, as in the formal proof; at both places the difference is positive, so $\tilde k=k'-(3n+1+m)$ there).
(At $\C$, $k'=k-5$ and $\tilde k=k-3n-6$, the $\tilde k$ of \S\ref{p5:B2b:ss:engine}.)

\emph{Classes modulo the lower frame.} For $l\le\varrho$, a vector $\omega$ is \emph{orthogonal below $l$} if
$h(e_b,\omega)=0$ for all $b<l$; two vectors are \emph{congruent below $l$}, $\omega\equiv_l\omega'$, if
$\omega-\omega'\in\langle e_b:b<l\rangle$. The classes of the vectors orthogonal below $l$ form the space
$Y^{(l)}=\langle e_b:b<l\rangle^\perp/\langle e_b:b<l\rangle$; $e_a$ defines a class in $Y^{(a)}$.

\subsubsection*{Place data}
\begin{definition}[place datum]\label{p5:gf:V9:def:placedatum}
A \emph{place datum} consists of the tower of \S\ref{p5:B2b:ss:tower} over a place $A$ (with the middle block as above
and the measures $\theta_\varrho$, $\theta_{\varrho+1}=\mu_H$) and of
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item\label{p5:gf:V9:D1} the level unit $M\in A^\times$, $\bar M=M$;
\item\label{p5:gf:V9:D2} a set $\gfcl\subset V\times V$ of \emph{close pairs}, open, containing $(0,0)$, with compact closure;
\item\label{p5:gf:V9:D3} a compact \emph{box} $K_{\mathrm{box}}\subset G$ and a measurable set $\gfpos\subset G$ of
\emph{positions};
\item\label{p5:gf:V9:D4} $\theta_\varrho$ is $s$-finite, carried by $G^{(\varrho)}$ and $\sigma\mapsto\sigma^{-1}z$ carries it to
$\mu_{Q_\varrho}$; $\mu_H$ is nonzero, $s$-finite, carried by $H$, right invariant under $H$, and
$\mu_H\{h\in H:\sfU hy\cap K_{\mathrm{box}}\neq\emptyset\}\le1$ for every $y\in G$.
\end{enumerate}
\end{definition}

At $\C$: $M=1$, $\gfcl=\{(\omega_1,\omega_2):\|\omega_1\|^2+\|\omega_2\|^2<1\}$ (Euclidean norm of the coordinates),
$K_{\mathrm{box}}=\{\|x\|_{\mathrm{op}}\le\pVtwbox\}$ and $\gfpos=G_1$. At $\Sfin$: $\gfcl$ is the set of pairs with
$\omega_1$ integral and $\omega_2\equiv\omega_1\bmod M$, $K_{\mathrm{box}}=K_\Sfin$, and $\gfpos=\{y^{-1}uy:y\in G,
u\in\sfU\}\cdot K_\Sfin(M)$.

\emph{Near points.} $y\in G$ is \emph{near at $j$} if $R^{(j)}y\cap K_{\mathrm{box}}\ne\emptyset$ (as in
\S\ref{p5:B2b:ss:forms}), where for $j\ge\varrho+2$ we put $R^{(j)}=\sfU$ (this is the convention of
Lemma~\ref{p5:B2b:lem:corr}; note $\sfU\subset R^{(\varrho+1)}$). Since $R^{(j+1)}\subset R^{(j)}$, near at $j+1$ implies near at
$j$; nearness at $j$ is invariant under left multiplication by $R^{(j)}$, in particular by $G^{(j)}\subset R^{(j)}$.

\emph{Short and stable vectors.} A vector $\omega$ is \emph{short from} $y,y'\in G$ if $(y^{-1}\omega,y'^{-1}\omega)\in\gfcl$.
For $l\le\varrho$, $\omega$ is \emph{stable at $y,y'$ (in $Y^{(l)}$)} if it is orthogonal below $l$ and
$(y^{-1}\omega,y'^{-1}\omega')\in\gfcl$ for some $\omega'\equiv_l\omega$. A short vector orthogonal below $l$ is stable
(take $\omega'=\omega$).

\begin{definition}[depth]\label{p5:gf:V9:def:depth}
Let $a<\varrho$, $y\in G$ (a \emph{point}) and $x\in G$ (a \emph{position}). The set of \emph{stable products} is
\[
\gfSt_a(y;x)=\{h(e_a,\omega):\omega\text{ stable at }y,\,yx\text{ in }Y^{(a)}\}\subset A,
\]
the \emph{depth} of $e_a$ is $\gfdp_a(y;x)=\vol(\gfSt_a(y;x))^{-1}$, and the \emph{depth weight} of length $j$ is
\[
\gfwt_j(y;x)=\prod_{a<\min(j,\varrho)}\gfdp_a(y;x)^{-\tilde k}.
\]
\end{definition}

$\gfSt_a(y;x)$ is open (it is the image of an open set under a continuous map, since $\gfcl$ is open), contains $0$, and is
contained in the image of the compact set $\overline\gfcl$ under $(\omega_1,\omega_2)\mapsto h(e_a,y\omega_1)$. Hence
$0<\vol\gfSt_a(y;x)<\infty$, so $0<\gfdp_a<\infty$ and $0<\gfwt_j<\infty$; $\gfdp_a$ is a measurable function of $(y,x)$.
At $\C$, $\gfSt_a$ is an open disc and $\gfdp_a$ is $\pi^{-1}$ times the inverse square radius; at $\Sfin$ it is a
fractional ideal and $\gfdp_a$ its inverse volume, an index when the ideal is integral (\S\ref{p5:gf:V9:ss:places}).

\begin{lemma}[\AnalysisTag{ANA}\enspace invariances of the depth]\label{p5:gf:V9:lem:depthinv}
Let $a<\varrho$.
\textup{(a)} For $\xi\in R^{(a+1)}$, $\gfSt_a(\xi y;x)=\gfSt_a(y;x)$; hence $\gfwt_j(\xi y;x)=\gfwt_j(y;x)$ for $\xi\in R^{(j)}$.
\textup{(b)} For $\nu\in\sfU_{<a}$, $\gfSt_a(y;y^{-1}\nu y')=\gfSt_a(y;y^{-1}y')$.
\end{lemma}

\begin{proof}
(a) Let $\omega$ be stable at $y,yx$ with witness $\omega'$, and put $\omega_1=\xi\omega$, $\omega_1'=\xi\omega'$. Then
$(\xi y)^{-1}\omega_1=y^{-1}\omega$ and $(\xi yx)^{-1}\omega_1'=(yx)^{-1}\omega'$. Since $\xi\in R^{(a+1)}$ moves each $f_b$
($b\le a$) by an element of $\langle f_0,\dots,f_{b-1}\rangle$, it preserves $\langle e_b:b<a\rangle$; it is an isometry, so it
preserves the orthogonal complement of this span, and $h(e_a,\xi\omega)=h(\xi^{-1}e_a,\omega)=h(e_a,\omega)$ because
$\xi^{-1}e_a-e_a\in\langle e_b:b<a\rangle$ and $\omega$ is orthogonal below $a$. Also $\omega_1'\equiv_a\omega_1$. So
$\gfSt_a(y;x)\subset\gfSt_a(\xi y;x)$, and equality follows by applying this to $\xi^{-1}$. For the weight use
$R^{(j)}\subset R^{(a+1)}$ for $a<j$.
(b) If $\omega$ is stable at $y,y'$ with witness $\omega'$, then $\nu\omega'$ is a witness at $y,\nu y'$:
$(\nu y')^{-1}\nu\omega'=y'^{-1}\omega'$, and $\nu\omega'\equiv_a\omega'$ because $\nu\in\sfU_{<a}$ moves a vector orthogonal
below $a$ by an element of $\langle e_b:b<a\rangle$ (\ref{p5:B2b:T4}: $\sfU_{<a}$ is generated by the $N_b$, $b<a$, and $n_b(v,\beta)$
adds to a vector $w\perp e_b$ the multiple $-h(v,w)e_b$; and $\omega'$ is orthogonal below $a$ as it is congruent to $\omega$).
Apply this also to $\nu^{-1}$.
\end{proof}

\subsubsection*{Sizes and gauges}
\begin{definition}[sizes]\label{p5:gf:V9:def:sizes}
A \emph{size filtration} is a family of subsets $\gfsz i\subset A$ ($i\in\N_0$) such that
\begin{enumerate}[label=\textup{(Sz\arabic*)}]
\item\label{p5:gf:V9:Sz1} $\gfsz i\gfsz j\subset\gfsz{i+j}$;
\item\label{p5:gf:V9:Sz2} a sum of at most $r+1$ elements of $\gfsz i$ lies in $\gfsz{i+1}$;
\item\label{p5:gf:V9:Sz3} $\gfsz i$ is stable under $c\mapsto-c$ and $c\mapsto\bar c$;
\item\label{p5:gf:V9:Sz4} $0,1\in\gfsz i$ for every $i$;
\item\label{p5:gf:V9:Sz5} the entries of $\mathbf G$ and of $\mathbf G^{-1}$ lie in $\gfsz1$.
\end{enumerate}
A vector or matrix \emph{has size $i$} if all its entries do. A vector $\omega$ has \emph{length $\le i$ at $y\in G$} if
$y^{-1}\omega$ has size $i$. A sequence $p$ of units is a \emph{head of length $j$} if
$(p_0\cdots p_{l-1})^{-1}\in\gfsz1$ for all $l\le j$.
\end{definition}

By \ref{p5:gf:V9:Sz1} and \ref{p5:gf:V9:Sz4}, $\gfsz i\subset\gfsz j$ for $i\le j$ (multiply by $1\in\gfsz{j-i}$). A product
of two matrices of sizes $i$ and $j$ has size $i+j+1$ (each entry is a sum of at most $r$ products, \ref{p5:gf:V9:Sz2}).
If $p$ is a head, so is $\bar p$ (\ref{p5:gf:V9:Sz3}).

\begin{definition}[common vectors and common bounds]\label{p5:gf:V9:def:common}
For $y,x\in G$ and an $\varrho\times k'$ matrix $v$ over $A$ (``$\varrho$ linear forms on $X'$''), the \emph{common
vectors} are the $\omega\in A^{k'}$ with $v\omega=0$ such that the vector $\iota_{X'}\omega:=\sum_i\omega_ix_i$ of $X'$ is short
from $y$ and $yx$. Write $\mathcal W(y,x,v)$ for this set. The set of \emph{product differences} is
\[
\Delta=\bigl\{M^{-1}\bigl(h(\omega_1,\omega'_1)-h(\omega_2,\omega'_2)\bigr):(\omega_1,\omega_2),(\omega'_1,\omega'_2)\in\gfcl\bigr\}.
\]
Given a size filtration and $L\ge1$, a measurable $\phi\colon A^{k'}\to[0,\infty]$ is a \emph{common bound} for a set
$\mathcal W\subset A^{k'}$ if for all $u\in A^{k'}$
\begin{enumerate}[label=\textup{(CB\arabic*)}]
\item\label{p5:gf:V9:CB1} $\vol\{u^*\omega:\omega\in\mathcal W\}^{-1}\le\phi(u)$;
\item\label{p5:gf:V9:CB2} $\vol\{c\in A:(cu)^*\omega\in\Delta\text{ for all }\omega\in\mathcal W\}\le\phi(u)$;
\item\label{p5:gf:V9:CB3} $\int_{u\text{ of size }j}\phi(u)^{\tilde k}\,du\le L^{99n(j+1)}$ for every $j$.
\end{enumerate}
\end{definition}

\begin{definition}[gauge]\label{p5:gf:V9:def:gauge}
A \emph{gauge} $\Gamma$ for a place datum is a size filtration together with a number $\gfLam$ (the \emph{loss}) such that:
\begin{enumerate}[label=\textup{($\Gamma$\arabic*)}]
\item\label{p5:gf:V9:G1} every $\gfsz j$ is compact;
\item\label{p5:gf:V9:G2} $2\le\gfLam<\infty$;
\item\label{p5:gf:V9:G3} $m\le9n$;
\item\label{p5:gf:V9:G4} $\gfcpsi\ge1$;
\item\label{p5:gf:V9:G5} $M\in\gfsz1$;
\item\label{p5:gf:V9:G6} the matrix of the basis of $V_{\mathrm{mid}}$ (in the coordinates of $V_{\mathrm{mid}}$ of
\S\ref{p5:B2b:ss:tower}) has size $1$;
\item\label{p5:gf:V9:G7} $\vartheta\delta^{-1}\in\gfsz1$;
\item\label{p5:gf:V9:G8} every element of $K_{\mathrm{box}}$ has size $1$;
\item\label{p5:gf:V9:G9} if $(\omega_1,\omega_2)\in\gfcl$, then $\omega_1$ and $M^{-1}(\omega_1-\omega_2)$ have size $1$;
\item\label{p5:gf:V9:G10} if $M^{-1}\in\gfsz1$, then for every $i$ there is a unit $c$ with $c^{-1}\in\gfsz{i+2}$ such that
$(c\omega_1,c\omega_2)\in\gfcl$ for all vectors $\omega_1,\omega_2$ of size $i$;
\item\label{p5:gf:V9:G11} $|u|_A\le\gfLam^j$ for every unit $u\in\gfsz j$;
\item\label{p5:gf:V9:G12} $\vol(\gfsz j)\le\gfLam^{j+1}$;
\item\label{p5:gf:V9:G13} $2(2m+2)\le|\iota|$;
\item\label{p5:gf:V9:G14} \emph{(block quadrics)} with $b=2m+2$ (the size of a block of orthonormal vectors), there is an
$s$-finite kernel $(\lambda_\beta)_{\beta\in A^-}$ of measures on $A^b$ disintegrating Haar measure along the standard form
$v\mapsto v^*v$: for measurable $f\ge0$ on $A\times A^b$,
$\int f(v^*v,v)\,dv=\int_{A^-}\int f(\delta^{-1}\beta,v)\,d\lambda_\beta(v)\,d\nu_{\mathrm{sk}}(\beta)$; for continuous compactly supported
$f\ge0$ on $A^b$ the function $\beta\mapsto\int f\,d\lambda_\beta$ is finite and continuous; and each $\lambda_\beta$ gives mass at most
$\gfLam^{b(j+1)}$ to the vectors of size $j$;
\item\label{p5:gf:V9:G15} \emph{(common vectors)} for every $y\in K_{\mathrm{box}}$, every position $x\in\gfpos$ and every
$\varrho\times k'$ matrix $v$, the set $\mathcal W(y,x,v)$ has a common bound $\phi$ for the sizes of $\Gamma$ and $L=\gfLam$.
\end{enumerate}
The positions \emph{of size $1$} for $\Gamma$ are the $x\in\gfpos$ for which $M^{-1}(x-1)$ has size $1$.
\end{definition}

Axiom \ref{p5:gf:V9:G14} is used to solve the equation of a quadric in a block (\S\ref{p5:gf:V9:ss:quadric}); axiom
\ref{p5:gf:V9:G15} is the only place-specific input into the depth estimates; axioms \ref{p5:gf:V9:G9}, \ref{p5:gf:V9:G10} tie
the closeness of vectors to sizes. The constants $99n$, $9n$ are not optimised.

\subsubsection*{The quantities that are estimated}
Let $W$ be a cut Bessel function (Definition~\ref{p5:B2b:def:cut}); in the place datum its character law is
$W(uy)=\psi_A(M^{-1}\sigma(u))W(y)$ and $W(y)\ne0$ implies $\sfU y\cap K_{\mathrm{box}}\neq\emptyset$. Let $j\le\varrho$, let
$p,q$ be sequences of units and $x\in G$. As in \S\ref{p5:B2b:ss:forms}, $k_d(y,y')=\langle W(y),W(dy')\rangle$, $C_l$ is the
correlation from floor $l$ on, $d=d^{(j)}_{p,q}$, $w=w^{(j)}_p$, and
\[
\gfpv_j(k;y,y')=\int\bigl|C_{j+1}(k;\sigma y,\sigma y')\bigr|\,d\theta_j(\sigma),\qquad
\gfmaj_j(x)=\int\gfpv_j(k_1;y,yx)\,\gfpv_j(k_d;w^{-1}y,w^{-1}yx)\,d\pVtwgm_{<j}(y).
\]
For a weight $\omega$ (measurable, $|\omega|\le1$) the \emph{form integrand at $x$} is
\[
\Phi_j(x,y;\omega)=\iint\omega(\sigma\tau^{-1})\,C_{j+1}(k_1;\sigma y,\sigma yx)\,
\overline{C_{j+1}(k_d;\tau w^{-1}y,\tau w^{-1}yx)}\,d\theta_j(\tau)\,d\theta_j(\sigma),
\]
and $\gfLone_j(x;\omega)=\int|\Phi_j(x,y;\omega)|\,d\pVtwgm_{<j}(y)$. Then $\pVtwI_j(p,q;\omega)=D_j(p,q)\iint\Phi_j(x,y;\omega)\,
d\pVtwgm(x)\,d\pVtwgm_{<j}(y)$ (Definition~\ref{p5:B2b:def:forms}: there the second
correlation is taken at $(\sigma w\tau^{-1})^{-1}\sigma y=\tau w^{-1}y$), and
$|\Phi_j(x,y;\omega)|\le\gfpv_j(k_1;y,yx)\gfpv_j(k_d;w^{-1}y,w^{-1}yx)$, so
\begin{equation}\label{p5:gf:V9:eq:Lone}
\gfLone_j(x;\omega)\le\gfmaj_j(x),\qquad |\pVtwI_j(p,q;\omega)|\le D_j(p,q)\int\gfLone_j(x;\omega)\,d\pVtwgm(x).
\end{equation}
A point $y$ is \emph{active} at the position $x$ (for $p,q,j$) if $\langle W(y),W(yx)\rangle\ne0$, $w_p^{-1}y$ is near at $j$ and
$w_q^{-1}yx$ is near at $j$. The position $x$ \emph{has a deep vector of depth $\ge D$} if every active point $y$ has some
$a$ with $j\le a<\varrho$ and $\gfdp_a(y;x)\ge D$.

\emph{Second moments.} For a kernel $k$ put $a_l(k;x;y)=\gfwt_l(y;x)\,|C_{l+1}(k;y,yx)|^2$ and define $S_l(k;x;y)$ by descending
recursion: $S_l=0$ for $l\ge n$, and $S_l(k;x;y)=\int\bigl(a_l(k;x;\sigma y)+S_{l+1}(k;x;\sigma y)\bigr)\,d\theta_l(\sigma)$ for
$l<n$. The \emph{weighted second moment} from floor $j$ is
\[
\gfWS_j(k;x)=\int S_j(k;x;y)\,d\theta_{<j}(y),\qquad\theta_{<j}=\theta_{j-1}*\dots*\theta_0\ (\theta_{<0}=\delta_1),
\]
(the Heisenberg measures are left out: $S_j(k;x;\cdot)$ is left invariant under $\sfU_{<j}$, Lemma~\ref{p5:gf:V9:OF:wss}), and for a gauge $\Gamma$ and heads $p,q$ of length $j$ the \emph{weighted square product} is
\[
\gfWP_j(x)=\Bigl(\prod_{a<j}\gffm_a(p_a^{-1})\Bigr)^2\,\gfLam^{3\cdot10^6n^3}\,\gfWS_0(k_1;x)\,\gfWS_j(k_d;x),\qquad
\gffm_l(c):=|c|_A^{\delta_l+1/2},
\]
where $\delta_l=k+1+2(\varrho-l-1)$ is the dimension of $V_{l+1}$ (\S\ref{p5:B2b:ss:tower}). A function $f$ of the
position \emph{has the gain $e$ at $x$} if $f(x)^2\le e^2\,\gfWP_j(x)$.

\emph{Normalisations.} The \emph{floor constant} of floor $l<\varrho$ is
$c_l=\gffm_l(M)\,\gfcpsi^{\,k'}\,\gfLam^{4900n}$, and the \emph{shell normalisation} of $W$ is
\[
\gfN(W)=\prod_{l<\varrho}\gffm_l(M)\cdot\gfcpsi^{\,k'\varrho}\cdot\iint|\langle W(y),W(y')\rangle|^2\,d\theta_{\ge0}(y)\,d\theta_{\ge0}(y').
\]
$\prod_{l<\varrho}\gffm_l(M)$ is the unipotent mass $\pVtwfl$ of \S\ref{p5:B2b:ss:L4}; at $\C$ it is $1$. The last factor is the
squared $L^2$ norm of the matrix coefficient on $\sfU\backslash G\times\sfU\backslash G$, written through $\theta_{\ge0}$
(Proposition~\ref{p5:B2b:prop:Cmeasure}(b) at $\C$).

\emph{Floor masses.} For $V\in[0,\infty]$ and a function $c\ge0$ on $G$ we say that \emph{floor $j$ has mass $\le V$ for $c$} if
$\int_{\{\sigma:\sigma y\text{ near at }j+1\}}c(\sigma y)\,d\theta_j(\sigma)\le V$ for every $y\in G$; for $c=1$ we say
\emph{floor $j$ has mass $\le V$}.

\begin{definition}[pairing kernel]\label{p5:gf:V9:def:pairing}
Let $j\le\varrho$ and let $d\in G$. A measurable $k\colon G\times G\to\C$ is a \emph{pairing kernel at floor $j$ with twist $d$} if
\begin{enumerate}[label=\textup{(PK\arabic*)}]
\item\label{p5:gf:V9:PK1} for every $l$ and all $\nu,\nu'\in\sfU_{<l}$ and $y,y'\in G$:
$C_{l+1}(k;\nu y,\nu'y')=\psi_A\bigl(M^{-1}(\sigma(d\nu'd^{-1})-\sigma(\nu))\bigr)\,C_{l+1}(k;y,y')$;
\item\label{p5:gf:V9:PK2} $d$ commutes with $G^{(j)}$;
\item\label{p5:gf:V9:PK3} for every $l$ there is $B_l<\infty$ with $\int|k(\sigma y,\sigma y')|\,d\theta_{\ge l}(\sigma)\le B_l$ for all
$y,y'\in G$;
\item\label{p5:gf:V9:PK4} if $C_l(k;y,y')\ne0$ then $y$ is near at $l$.
\end{enumerate}
\end{definition}

By \ref{p5:gf:V9:PK3} every correlation $C_l(k;y,y')$ is an absolutely convergent integral, bounded by $B_l$, and
$C_l(k;y,y')=\int C_{l+1}(k;\sigma y,\sigma y')\,d\theta_l(\sigma)$ (Fubini for $\theta_{\ge l}=\theta_{\ge l+1}*\theta_l$); a pairing
kernel at floor $j$ is one at every floor $j'\ge j$ (with the same twist), since $G^{(j')}\subset G^{(j)}$. The kernels
$k_1$ and $k_d$, $d=d^{(j)}_{p,q}$, of a cut Bessel function are pairing kernels at floor $j$ (Lemma~\ref{p5:gf:V9:GA:pairing}).
\providecommand{\gfhth}[1]{\theta_{<#1}}            %
\providecommand{\gfhet}[1]{\eta_{<#1}}              %
\providecommand{\gfhP}{\gfpos_\Gamma}               %
\providecommand{\gfhfl}[2]{\lambda^{(#1)}_{#2}}     %
\providecommand{\gfhsm}[2]{\mu^{\mathrm{sec}}_{#1,#2}} %
\providecommand{\gfhvp}{\operatorname{vp}}          %

\subsection{Quadrics: volumes and Plancherel}\label{p5:gf:V9:ss:quadric}

This subsection supplies the measure theory on one floor. The measure $\mu_{Q_b}$ of the quadric of floor $b$ is written in
coordinates in which the equation of the quadric is solved in a block of $2m+2$ orthonormal coordinates; the $k'$ coordinates of
the free part $X'$ are then free (Proposition~\ref{p5:gf:V9:Q:orthpart}), and Plancherel's inequality in them bounds Fourier
kernels between quadrics with the gain $(\gfcpsi/|\xi|_A)^{k'}$ (Proposition~\ref{p5:gf:V9:Q:fourier}). Along the Heisenberg group of
a floor a correlation is a Fourier transform in the next frame vector (Lemma~\ref{p5:gf:V9:Q:heiscorr}), which gives Parseval's
inequality along the floor (Proposition~\ref{p5:gf:V9:Q:parseval}). Throughout, a place datum with a gauge $\Gamma$ is fixed, and
$\Lambda:=\gfLam$.

\subsubsection*{Conventions}
(C1) For $j\ge0$ put $\gfhth j=\theta_{j-1}*\dots*\theta_0$ and $\gfhet l=\eta_0*\eta_1*\dots*\eta_{l-1}$ (both $\delta_1$ for an
empty product); recall $\eta_l=\delta_1$ for $l\ge\varrho$. By the definition of $*$, $\int f\,d\gfhth{j+1}=\iint f(\sigma g)\,
d\theta_j(\sigma)\,d\gfhth j(g)$ and $\int f\,d\gfhet{l+1}=\iint f(\nu n)\,d\gfhet l(\nu)\,d\eta_l(n)$.

(C2) $R^{(\varrho+2)}:=\sfU$, so that ``near at $\varrho+2$'' means $\sfU y\cap K_{\mathrm{box}}\ne\emptyset$, as in
Lemma~\ref{p5:B2b:lem:corr}; $C_{l}(k;y,y')=k(y,y')$ for $l\ge\varrho+2$. For $l\ge\varrho$, $N_l:=\{1\}$, so $\sfU_{<l}=\sfU$
(\ref{p5:B2b:T4}). Every $N_l$, hence $\sfU=N_0\cdots N_{\varrho-1}$
(\ref{p5:B2b:T2}) and every $\sfU_{<l}$, lies in $R^{(l')}$ for all $l'\le\varrho+2$: $n_l(v,\beta)$ fixes $f_c$ for $c\le l$ and maps
$f_c$ to $f_c-h(v,f_c)e_l$ for $c>l$. Also $G^{(l)}\subset R^{(l)}$, and $R^{(l)}\subset R^{(l')}$ for $l'\le l$.

(C3) \emph{Nearness.} (a) If $y$ is near at $l$ it is near at every $l'\le l$. (b) For $\xi\in R^{(l)}$, $\xi y$ is near at $l$ if and only if $y$
is. (c) If $\sigma\in G^{(b)}$ and $\sigma y$ is near at some $l\ge b$, then $y$ is near at $b$ (by (a), $\sigma y$ is near at $b$, and
$\sigma\in R^{(b)}$, so (b) applies). (d) The set of points near at $l$ is $R^{(l)}K_{\mathrm{box}}$, the product of a closed subgroup and a compact
set, hence closed and measurable.

(C4) \emph{Sizes of inverses.} If $g\in G$ has size $i$, then $g^{-1}=\mathbf G^{-1}g^*\mathbf G$ has size $i+4$ (\ref{p5:gf:V9:Sz3},
\ref{p5:gf:V9:Sz5} and the product rule after Definition~\ref{p5:gf:V9:def:sizes}: $\mathbf G^{-1}g^*$ has size $i+2$, and then
$i+2+1+1$). In particular every element of $K_{\mathrm{box}}$ and its inverse have sizes $1$ and $5$ (\ref{p5:gf:V9:G8}).

\begin{lemma}[\AnalysisTag{ANA}\enspace orbit points]\label{p5:gf:V9:Q:orbit}
Let $b\le\varrho$, $\sigma\in G^{(b)}$, and let $g\in G$ have size $i$. If $\sigma g$ is near at $b+1$, then $\sigma^{-1}f_b$ has size $i+6$.
\end{lemma}

\begin{proof}
Let $\xi\in R^{(b+1)}$ with $\xi\sigma g\in K_{\mathrm{box}}$. Then $\sigma^{-1}\xi^{-1}=g(\xi\sigma g)^{-1}$ has size $i+5+1$ by (C4).
Since $\xi^{-1}\in R^{(b+1)}$, $\xi^{-1}f_b-f_b\in\langle f_0,\dots,f_{b-1}\rangle=\langle e_0,\dots,e_{b-1}\rangle$, and $\sigma^{-1}$ fixes these
vectors; so the column $\sigma^{-1}\xi^{-1}f_b$ equals $\sigma^{-1}f_b$ plus a combination of the $e_c$, $c<b$. As $\sigma^{-1}f_b\in V_b$, its
coordinates of floor $\ge b$ are those of the column (size $i+6$) and the others vanish (every size, \ref{p5:gf:V9:Sz4}).
\end{proof}

\subsubsection*{Coordinates on the floors}
For $b\le\varrho$ the space $V_b$ has, besides its standard basis (whose coordinates give the Haar measure $dv$ of $V_b$ used in
\S\ref{p5:B2b:ss:tower}), the \emph{floor basis}: a designated hyperbolic pair $(u_0,u_0^*)$ of the basis of $V_{\mathrm{mid}}$; the set
$\mathcal P_b$ of the other $m$ hyperbolic pairs of $V_{\mathrm{mid}}$ and of the pairs $(e_a,e^*_a)$, $b\le a<\varrho$; and the
orthonormal vectors $x_i$, $i\in\iota$. Let $K_b$ index this basis, so $|K_b|=2+2|\mathcal P_b|+|\iota|=\dim V_b$, and let $B_b$ be the
matrix whose columns are its vectors (in the coordinates of $V$), so that $c\in A^{K_b}$ is the coordinate vector of $B_bc\in V_b$.
Then $B_b^*\mathbf GB_b=J_b$, where $J_b$ is the block matrix with a block $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ for each pair
and the identity on $\iota$; $J_b^2=1$. Write $\iota'\subset\iota$ for the indices of $X'$, and $\kappa_1,\kappa_2\subset\iota$ for the
two blocks (Definition~\ref{p5:gf:V9:def:placedatum} ff.); $\iota',\kappa_1,\kappa_2$ are pairwise disjoint, $|\kappa_i|=2m+2$, $|\iota'|=k'$.

\begin{lemma}[\AnalysisTag{ANA}\enspace floor coordinates]\label{p5:gf:V9:Q:coord}
Let $b\le\varrho$.
\textup{(a)} $c\mapsto B_bc$ carries the Lebesgue (Haar) measure $dc$ of $A^{K_b}$ to the Haar measure of $V_b$.
\textup{(b)} If $B_bc$ has size $j$, then $c$ has size $j+4$.
\textup{(c)} $h(B_bc',B_bc)=c'^*J_bc$ and $(B_bc)_{X'}=(c_i)_{i\in\iota'}$.
\end{lemma}

\begin{proof}
(c) is $B_b^*\mathbf GB_b=J_b$, read at the rows $i\in\iota'$ of $J_b$, which are rows of the identity. (a) Let $\mathbf G_b$ be the Gram
matrix of the standard basis of $V_b$; it is $\mathbf G_{\mathrm{mid}}$ plus hyperbolic pairs, so $|\det\mathbf G_b|_A=|\det\mathbf G_{\mathrm{mid}}|_A
=|\det\mathbf G|_A=1$. Viewing $B_b$ as a square matrix from $A^{K_b}$ to the standard coordinates of $V_b$, $B_b^*\mathbf G_bB_b=J_b$
gives $|\det B_b|_A^2=|\det J_b|_A=1$ (using $|\bar c|_A=|c|_A$ and $J_b^2=1$), and $\det B_b$ is a unit. By \ref{p5:gf:V9:Pl2},
$c\mapsto B_bc$ carries $dc$ to $|\det B_b|_A^{-1}dv=dv$. (b) The entries of $B_b$ are $0$, $1$ or entries of the basis matrix of
$V_{\mathrm{mid}}$, so $B_b$ and $B_b^*$ have size $1$ (\ref{p5:gf:V9:G6}, \ref{p5:gf:V9:Sz3}, \ref{p5:gf:V9:Sz4}); $B_b^*\mathbf G$
has size $3$ (\ref{p5:gf:V9:Sz5}); hence $c=J_bB_b^*\mathbf G(B_bc)$ has size $3+j+1$, $J_b$ only permuting entries.
\end{proof}

\subsubsection*{Plancherel's inequality at a place}
\begin{lemma}[\AnalysisTag{ANA}\enspace Plancherel inequality]\label{p5:gf:V9:Q:planch0}
Let $I$ be a finite set, $\eta\in A^\times$ and $f\in L^1(A^I)$ measurable. Then
\[
\int_{A^I}\Bigl|\int_{A^I}\psi_A(\eta\,v^*w)f(w)\,dw\Bigr|^2dv\le\Bigl(\frac{\gfcpsi}{|\eta|_A}\Bigr)^{|I|}\int_{A^I}|f|^2,\qquad v^*w=\textstyle\sum_i\bar v_iw_i .
\]
\end{lemma}

\begin{proof}
This is the usual proof of Plancherel's inequality by a damping factor, with the kernel $G_\psi$ of \ref{p5:gf:V9:Pl5}. We may assume
$\|f\|_2<\infty$ and $\gfcpsi<\infty$. Write $\hat f(v)$ for the inner integral and $\widehat G(z)=\int_AG_\psi(t)\psi_A(\bar tz)\,dt$. Fix
$x\in A^\times$. Since $\psi_A$ is a unitary character, $|\hat f(v)|^2=\iint\psi_A(\eta v^*(w'-w))\overline{f(w)}f(w')\,dw\,dw'$, and the
function $(v,w,w')\mapsto\prod_iG_\psi(\bar xv_i)\,\overline{f(w)}f(w')$ is integrable ($t\mapsto G_\psi(\bar xt)$ is integrable by
\ref{p5:gf:V9:Pl2}). By Fubini and the substitution $t=\bar xv_i$ (which multiplies $dv_i$ by $|x|_A^{-1}$, \ref{p5:gf:V9:Pl2}; note
$\overline{\bar x^{-1}t}=x^{-1}\bar t$),
\begin{align*}
0\le\int|\hat f(v)|^2\prod_iG_\psi(\bar xv_i)\,dv&=\iint\overline{f(w)}f(w+z)\prod_i|x|_A^{-1}\widehat G(x^{-1}\eta z_i)\,dw\,dz\\
&\le\prod_i\Bigl(|x|_A^{-1}\!\int_A|\widehat G(x^{-1}\eta t)|\,dt\Bigr)\,\|f\|_2^2,
\end{align*}
using $\int|f(w)||f(w+z)|\,dw\le\|f\|_2^2$ (Cauchy--Schwarz and translation invariance). By \ref{p5:gf:V9:Pl2} again,
$\int|\widehat G(x^{-1}\eta t)|\,dt=|x^{-1}\eta|_A^{-1}\int|\widehat G|\le|x|_A|\eta|_A^{-1}\gfcpsi$, so the right side is
$\le(\gfcpsi/|\eta|_A)^{|I|}\|f\|_2^2$ for every unit $x$. Every neighbourhood of $0$ has positive Haar measure, so contains a unit
(\ref{p5:gf:V9:Pl3}); $A$ is metrisable, so there are units $x_m\to0$. Then $G_\psi(\bar x_mv_i)\to G_\psi(0)=1$ for every $v$ (continuity
of $G_\psi$ and of the involution), and Fatou's lemma gives the claim.
\end{proof}

\subsubsection*{Measures solved in a block}
\begin{definition}[solved measures]\label{p5:gf:V9:Q:defsolved}
Let $K$ be a finite set, $\kappa\subset K$, $R\subset A$ and $M_0\in[0,\infty]$. A measure $\rho$ on $A^K$ is \emph{solved in $\kappa$
with mass $\le M_0$ on $R$} if there is an $s$-finite kernel $(\zeta_w)_{w\in A^{K\smallsetminus\kappa}}$ of measures on $A^\kappa$ with
$\int F\,d\rho=\int_{A^{K\smallsetminus\kappa}}\int_{A^\kappa}F(w,z)\,d\zeta_w(z)\,dw$ for all measurable $F\ge0$, and $\zeta_w(R^\kappa)\le M_0$
for all $w$.
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace integrals over a box]\label{p5:gf:V9:Q:solvedint}
Let $\rho$ be solved in $\kappa$ with mass $\le M_0$ on a measurable $R$, let $I\subset K\smallsetminus\kappa$ and $G\ge0$ measurable on $A^I$.
Then $\int_{R^K}G(c|_I)\,d\rho(c)\le\vol(R)^{|K|-|I|-|\kappa|}M_0\int_{R^I}G$.
\end{lemma}

\begin{proof}
With $O=K\smallsetminus(\kappa\cup I)$, Tonelli gives $\int_{R^O}\int_{R^I}G(y_I)\,\zeta_{(y_O,y_I)}(R^\kappa)\,dy_I\,dy_O$ for the left side;
bound $\zeta(R^\kappa)\le M_0$ and integrate over $y_O\in R^O$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Fourier kernels between solved measures]\label{p5:gf:V9:Q:fk}
Let $K$ be finite, $J$ a $K\times K$ matrix, and $\kappa',\kappa,I\subset K$ pairwise disjoint, such that the rows of $J$ at the indices of
$I\cup\kappa'$ are the corresponding rows of the identity. Let $\rho'$ be solved in $\kappa'$ with mass $\le M'_0$ on a measurable $R'$, and
$\rho$ solved in $\kappa$ with mass $\le M_0$ on a measurable $R$. Let $\xi\in A^\times$ and let $\varphi\colon A^K\to\C$ be measurable,
$\rho$-integrable and zero outside $R^K$. Then
\[
\int_{R'^K}\Bigl|\int\psi_A(\xi\,v^*Jy)\varphi(y)\,d\rho(y)\Bigr|^2d\rho'(v)\le\vol(R')^{|K|-|I|-|\kappa'|}M'_0\,\vol(R)^{|K|-|I|-|\kappa|}M_0\,
\Bigl(\frac{\gfcpsi}{|\xi|_A}\Bigr)^{|I|}\int|\varphi|^2d\rho .
\]
\end{lemma}

\begin{proof}
Put $O=K\smallsetminus(I\cup\kappa)$ (the outer indices for $y$; $\kappa'\subset O$) and $O'=K\smallsetminus(I\cup\kappa')$. By the hypothesis
on the rows of $J$,
\[
v^*Jy=v_{\kappa'}^*y_{\kappa'}+v_I^*y_I+a(v_{O'},y),\qquad a(v_{O'},y):=\textstyle\sum_{k\in O'}\bar v_k(Jy)_k .
\]
Fix $v$. Write $\rho$ through its kernel $\zeta$ and put $F(y_O,y_I)=\int\psi_A(\xi a(v_{O'},y))\varphi(y)\,d\zeta_{(y_O,y_I)}(y_\kappa)$ and
$H(y_O,u)=\int\psi_A(\xi u^*y_I)F(y_O,y_I)\,dy_I$ ($F(y_O,\cdot)$ is integrable for almost every $y_O$, by Tonelli and the integrability of
$\varphi$). Since $y_{\kappa'}$ is part of $y_O$ and $|\psi_A|=1$, the inner integral of the claim has modulus at most
$\int|H(y_O,v_I)|\,dy_O$; $H(y_O,\cdot)=0$ unless $y_O\in R^O$, so by Cauchy--Schwarz its square is at most
$\vol(R)^{|O|}\int|H(y_O,v_I)|^2dy_O$, a bound that does not depend on $v_{\kappa'}$. Integrating over $v\in R'^K$ through the kernel
$\zeta'$ of $\rho'$, with $\zeta'(R'^{\kappa'})\le M'_0$ and the $v_I$-integral extended to $A^I$, the left side is at most
$\vol(R)^{|O|}M'_0\int_{R'^{O'}}\int_{A^O}\int_{A^I}|H(y_O,v_I)|^2dv_I\,dy_O\,dv_{O'}$. By Lemma~\ref{p5:gf:V9:Q:planch0} in $y_I$,
$\int|H(y_O,v_I)|^2dv_I\le(\gfcpsi/|\xi|_A)^{|I|}\int|F(y_O,y_I)|^2dy_I$, and by Cauchy--Schwarz in the fibre, as $\varphi$ vanishes
unless $y_\kappa\in R^\kappa$, $|F|^2\le M_0\int|\varphi|^2d\zeta$. Integrating, $\iint|F|^2\le M_0\int|\varphi|^2d\rho$, and the
$v_{O'}$-integral contributes $\vol(R')^{|O'|}$.
\end{proof}

\subsubsection*{The quadric measures in coordinates}
Fix $b\le\varrho$ and write $c\in A^{K_b}$ as $c=(s,t,w)$, with $s,t$ the coordinates at $u_0,u_0^*$ and $w$ the rest, so that
$J_b=\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}\oplus J'_b$ and $c^*J_bc=\bar st+\bar ts+w^*J'_bw$. For a skew $\beta$ define the
\emph{flat chart} $\chi_\beta(t,w,a)=(\bar t^{-1}\vartheta(\delta^{-1}\beta-w^*J'_bw)+ta,\,t,\,w)$ for $t\in A^\times$, $w$ and $a\in A^-$, and let
$\gfhfl b\beta$ be the image of $dt\,dw\,\pVtwsk(da)$ ($t$ restricted to the units, a set of full measure by \ref{p5:gf:V9:Pl3}) under
$\chi_\beta$. The same construction applies to any hermitian matrix in place of $J'_b$.

\begin{lemma}[\AnalysisTag{ANA}\enspace flat charts]\label{p5:gf:V9:Q:flat}
\textup{(a)} $\chi_\beta(t,w,a)^*J_b\chi_\beta(t,w,a)=\delta^{-1}\beta$.
\textup{(b)} For every measurable $F\ge0$ on $A\times A^{K_b}$: $\int F(c^*J_bc,c)\,dc=\int\pVtwsk(d\beta)\int F(\delta^{-1}\beta,c)\,d\gfhfl b\beta(c)$.
\textup{(c)} $\mu_{Q_b}$ is the image of $\gfhfl b{\beta_b}$ under $c\mapsto B_bc$, where $\beta_b=\delta h(f_b,f_b)$.
\end{lemma}

\begin{proof}
(a) $\delta^{-1}\beta$ and $w^*J'_bw$ are hermitian, so with $r=\delta^{-1}\beta-w^*J'_bw$ and $s=\bar t^{-1}\vartheta r+ta$:
$\bar ts+\bar st=(\vartheta+\bar\vartheta)r+t\bar t(a+\bar a)=r$, and $c^*J_bc=r+w^*J'_bw$.

(b) First, for a hermitian unit $h$ the map $\beta\mapsto h\beta$ preserves $A^-$ and $\pVtwsk(hS)=|h|_A^{1/2}\pVtwsk(S)$. Indeed
$S\mapsto\pVtwsk(hS)$ is a Haar measure of $A^-$, say $\lambda\pVtwsk$. The map $\Phi(\beta',\beta)=\vartheta\delta^{-1}\beta'+\beta$ is injective (if
$\Phi(\beta',\beta)=0$, adding its image under the involution gives $\delta^{-1}\beta'=0$) and commutes with multiplication by $h$; for a compact
neighbourhood $S$ of $0$ in $A^-$, \ref{p5:gf:V9:Pl1} and \ref{p5:gf:V9:Pl2} give $\lambda^2\pVtwsk(S)^2=\vol(\Phi(hS\times hS))=\vol(h\Phi(S\times S))=
|h|_A\pVtwsk(S)^2$, and $0<\pVtwsk(S)<\infty$.
Now fix a unit $t$ and $w$. Since $\bar t^{-1}=t(t\bar t)^{-1}$, the first coordinate of $\chi_\beta(t,w,a)$ is
$t\bigl(\vartheta\delta^{-1}(t\bar t)^{-1}\beta+a\bigr)-\bar t^{-1}\vartheta w^*J'_bw$. The map $\beta\mapsto(t\bar t)^{-1}\beta$ carries $\pVtwsk$ to
$|t\bar t|_A^{1/2}\pVtwsk=|t|_A\pVtwsk$; \ref{p5:gf:V9:Pl1} carries the product with $\pVtwsk(da)$ to $ds$; multiplication by $t$ and a
translation carry $ds$ to $|t|_A^{-1}ds$ (\ref{p5:gf:V9:Pl2}). So $(\beta,a)\mapsto s$ carries $\pVtwsk\times\pVtwsk$ to $ds$, and with (a)
and Tonelli, $\int\pVtwsk(d\beta)\int F(\delta^{-1}\beta,c)\,d\gfhfl b\beta=\int_{A^\times}\!\!\int\!\!\int F(c^*J_bc,(s,t,w))\,ds\,dw\,dt$,
which is the left side.

(c) By (b) and Lemma~\ref{p5:gf:V9:Q:coord}(a),(c), the images of the $\gfhfl b\beta$ under $B_b$ disintegrate the Haar measure of $V_b$
along $v\mapsto h(v,v)$ with respect to $\pVtwsk(\beta)$, at the values $\delta^{-1}\beta$. The chart $\chi_\beta$ is the flat chart
$\kappa_{\delta^{-1}\beta}$ of Lemma~\ref{p5:B2b:lem:GL} (Step~4(c) of the proof of Proposition~\ref{p5:B2b:prop:topfinite}) for the hyperbolic
basis $(b_1,b_2)=(u_0,u_0^*)$ of the floor basis, with $W'$ the span of the other vectors and Gram matrix $J'_b$; that step uses of $A$
only \ref{p5:gf:V9:Pl1}--\ref{p5:gf:V9:Pl3}, so it applies at both places. By (4c)(iii) there, $\beta\mapsto\int f\,d\gfhfl b\beta$ is
finite and continuous for $f\in C_c(A^{K_b})$, and by Lemma~\ref{p5:B2b:lem:GL}(b) the family is $(\mu^{V_b}_{\delta^{-1}\beta})$ (read
through $B_b$); hence $\mu_{Q_b}=\mu^{V_b}_{h(f_b,f_b)}$ is the image of $\gfhfl b{\beta_b}$, with $\delta^{-1}\beta_b=h(f_b,f_b)$. The same
identification is what Proposition~\ref{p5:B2b:prop:integration}(i) uses.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace solving in a block]\label{p5:gf:V9:Q:solve}
Let $b\le\varrho$, $\kappa\in\{\kappa_1,\kappa_2\}$ and $j\ge0$. The Lebesgue measure of $A^{K_b}$ and every $\gfhfl b\beta$ are solved in
$\kappa$ with mass $\le\Lambda^{(2m+2)(j+1)}$ on $\gfsz j$. Moreover $\vol(\gfsz j)^{d_b}\Lambda^{(2m+2)(j+1)}\le\Lambda^{99n(j+2)}$, where
$d_b=|K_b|-k'-(2m+2)$.
\end{lemma}

\begin{proof}
For Lebesgue measure take $\zeta_w$ = Lebesgue measure of $A^\kappa$: $\vol(\gfsz j)^{2m+2}\le\Lambda^{(j+1)(2m+2)}$ by \ref{p5:gf:V9:G12}.
For $\gfhfl b\beta$ write $w=(w^\flat,z)$ with $z\in A^\kappa$; as $\kappa\subset\iota$, $J'_b=J^\flat\oplus1_\kappa$ and, by the formula for
$\chi_\beta$, $\chi_\beta(t,(w^\flat,z),a)=(\chi^\flat_{\beta-\delta z^*z}(t,w^\flat,a),z)$, where $\chi^\flat$ is the flat chart for $J^\flat$
($\beta-\delta z^*z$ is skew). Hence $\int F\,d\gfhfl b\beta=\int dz\int F(y,z)\,d\lambda^\flat_{\beta-\delta z^*z}(y)$ with $\lambda^\flat$
the flat-chart measures of $J^\flat$. Let $(\ell_\gamma)$ be the kernel of \ref{p5:gf:V9:G14}: it disintegrates $dz$ along $z\mapsto
z^*z$, $\int F(z^*z,z)\,dz=\int\pVtwsk(d\gamma)\int F(\delta^{-1}\gamma,z)\,d\ell_\gamma(z)$, and $\ell_\gamma(\gfsz j^\kappa)\le
\Lambda^{(2m+2)(j+1)}$. Both $(\ell_\gamma)$ and $(\lambda^\flat_\gamma)$ are $s$-finite kernels (the latter is the image of a fixed
$\sigma$-finite measure under a jointly measurable map), so Tonelli applies to all iterated integrals below. Using
\ref{p5:gf:V9:G14}, the invariance of $\pVtwsk$ under $\gamma\mapsto\beta-\gamma$, Tonelli, and Lemma~\ref{p5:gf:V9:Q:flat}(b) for
$J^\flat$:
\begin{align*}
\int dz\!\int\! F\,d\lambda^\flat_{\beta-\delta z^*z}&=\int\pVtwsk(d\gamma)\!\int\! d\ell_\gamma(z)\!\int\! F(y,z)\,d\lambda^\flat_{\beta-\gamma}(y)
=\int\pVtwsk(d\gamma')\!\int\! d\lambda^\flat_{\gamma'}(y)\!\int\! F(y,z)\,d\ell_{\beta-\gamma'}(z)\\
&=\int dy\!\int\! F(y,z)\,d\ell_{\beta-\delta y^*\tilde Jy}(z),\qquad\tilde J=\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}\oplus J^\flat .
\end{align*}
So $\gfhfl b\beta$ is solved in $\kappa$ with $\zeta_y=\ell_{\beta-\delta(\cdots)}$. For the last claim,
$d_b+2m+2=2+2|\mathcal P_b|+2(2m+2)\le6m+2\varrho+6\le99n$ by \ref{p5:gf:V9:G3} and $\varrho<n$, so the left side is at most
$\Lambda^{(j+1)(d_b+2m+2)}\le\Lambda^{99n(j+2)}$ (\ref{p5:gf:V9:G12}, $\Lambda\ge2$).
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace functions of the free coordinates]\label{p5:gf:V9:Q:orthpart}
Let $b\le\varrho$ and let $\rho$ be the Haar measure of $V_b$ or $\mu_{Q_b}$. Let $\varphi\ge0$ be measurable on $A^{k'}$ (the coordinates of
$X'$) with $\int_{u\text{ of size }j+4}\varphi(u)\,du\le B$. Then
\[
\int_{y\text{ of size }j}\varphi(y_{X'})\,d\rho(y)\le\Lambda^{99n(j+6)}B .
\]
\end{proposition}

\begin{proof}
By Lemmas~\ref{p5:gf:V9:Q:coord}(a) and~\ref{p5:gf:V9:Q:flat}(c), $\rho$ is the image under $B_b$ of $\rho_0=dc$ or $\gfhfl b{\beta_b}$. By
Lemma~\ref{p5:gf:V9:Q:coord}(b),(c) the left side is at most $\int_{c\text{ of size }j+4}\varphi(c|_{\iota'})\,d\rho_0(c)$. By
Lemma~\ref{p5:gf:V9:Q:solve} $\rho_0$ is solved in $\kappa_2$ (disjoint from $\iota'$) with mass $\le\Lambda^{(2m+2)(j+5)}$ on $\gfsz{j+4}$, and
Lemma~\ref{p5:gf:V9:Q:solvedint} with $I=\iota'$ bounds the integral by $\vol(\gfsz{j+4})^{d_b}\Lambda^{(2m+2)(j+5)}B\le\Lambda^{99n(j+6)}B$
(Lemma~\ref{p5:gf:V9:Q:solve} at $j+4$).
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace Fourier kernels on a floor]\label{p5:gf:V9:Q:fourier}
Let $b\le\varrho$, $\xi\in A^\times$, $i,j\ge0$, and let $\rho$ be the Haar measure of $V_b$ or $\mu_{Q_b}$. For every measurable
$\varphi\colon V\to\C$ which is $\mu_{Q_b}$-integrable and vanishes outside the vectors of size $j$,
\[
\int_{v\text{ of size }i}\Bigl|\int\psi_A(\xi h(v,y))\varphi(y)\,d\mu_{Q_b}(y)\Bigr|^2d\rho(v)\le\Lambda^{99n(i+6)}\Lambda^{99n(j+6)}
\Bigl(\frac{\gfcpsi}{|\xi|_A}\Bigr)^{k'}\int|\varphi|^2d\mu_{Q_b}.
\]
\end{proposition}

\begin{proof}
Write $\rho=(B_b)_*\rho_0$ and $\mu_{Q_b}=(B_b)_*\lambda$, $\lambda=\gfhfl b{\beta_b}$. By Lemma~\ref{p5:gf:V9:Q:coord}(c), $h(B_bc',B_bc)=c'^*J_bc$,
and by Lemma~\ref{p5:gf:V9:Q:coord}(b) the left side is at most $\int_{c'\text{ of size }i+4}|\int\psi_A(\xi c'^*J_bc)\varphi(B_bc)\,d\lambda(c)|^2
d\rho_0(c')$, where $\varphi\circ B_b$ vanishes outside the vectors of size $j+4$. Apply Lemma~\ref{p5:gf:V9:Q:fk} with $K=K_b$, $J=J_b$, $I=\iota'$,
$\rho'=\rho_0$ solved in $\kappa'=\kappa_1$ with mass $\le\Lambda^{(2m+2)(i+5)}$ on $\gfsz{i+4}$ and $\lambda$ solved in $\kappa=\kappa_2$ with mass
$\le\Lambda^{(2m+2)(j+5)}$ on $\gfsz{j+4}$ (Lemma~\ref{p5:gf:V9:Q:solve}); the rows of $J_b$ at $\iota'\cup\kappa_1\subset\iota$ are rows of the
identity. With Lemma~\ref{p5:gf:V9:Q:solve} for the volume factors and $\int|\varphi\circ B_b|^2d\lambda=\int|\varphi|^2d\mu_{Q_b}$ this is the claim.
\end{proof}

\subsubsection*{Floor masses}
\begin{lemma}[\AnalysisTag{ANA}\enspace charts for floor masses]\label{p5:gf:V9:Q:chart}
Let $b\le\varrho$, $C\in[0,\infty]$, and let $f\ge0$ be measurable on $G$ and left invariant under $R^{(b+1)}$. Suppose that for every
$g\in K_{\mathrm{box}}$ there is a measurable $\Psi\ge0$ on $V$ with $\int_{v\text{ of size }7}\Psi\,d\mu_{Q_b}\le C$ and $f(\sigma g)\le
\Psi(\sigma^{-1}f_b)$ for all $\sigma\in G^{(b)}$. Then floor $b$ has mass $\le C$ for $f$.
\end{lemma}

\begin{proof}
Fix $y\in G$ and put $\Phi(\sigma)=\one[\sigma y\text{ near at }b+1]f(\sigma y)$; we must bound $\int\Phi\,d\theta_b$. As $\theta_b$ is carried by
$G^{(b)}$, if $y$ is not near at $b$ then $\Phi=0$ $\theta_b$-a.e.\ by (C3)(c). Otherwise let $\xi\in R^{(b)}$ with $g:=\xi y\in
K_{\mathrm{box}}$ and take $\Psi$ for $g$. The function $\sigma\mapsto\Phi(\sigma)$ is left invariant under $R^{(b+1)}$ ((C3)(b) and the
invariance of $f$), so Proposition~\ref{p5:B2b:prop:integration}(ii) ($l=b$, $S=G$, $s=\xi$) gives $\int\Phi\,d\theta_b=\int\Phi(\sigma\xi)\,
d\theta_b(\sigma)$. For $\sigma\in G^{(b)}$ with $\Phi(\sigma\xi)\ne0$, $\sigma g$ is near at $b+1$ and $g$ has size $1$
(\ref{p5:gf:V9:G8}), so $\sigma^{-1}f_b$ has size $7$ (Lemma~\ref{p5:gf:V9:Q:orbit}) and $\Phi(\sigma\xi)\le\one_{\text{size }7}(\sigma^{-1}f_b)
\Psi(\sigma^{-1}f_b)$. Since $\sigma\mapsto\sigma^{-1}f_b$ carries $\theta_b$ to $\mu_{Q_b}$ (Proposition~\ref{p5:B2b:prop:integration}(i)),
$\int\Phi\,d\theta_b\le\int_{\text{size }7}\Psi\,d\mu_{Q_b}\le C$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace bounded floor mass]\label{p5:gf:V9:Q:massone}
Let $b\le\varrho$. \textup{(a)} If $M_1\in[0,\infty]$ and $\gfhfl b\beta(\{c\text{ of size }11\})\le M_1$ for every skew $\beta$, then floor $b$ has
mass $\le M_1$. \textup{(b)} Floor $b$ has mass $\le\Lambda^{99n\cdot13}\vol(\gfsz{11})^{k'}$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{p5:gf:V9:Q:chart} to $f=1$ with $\Psi=1$. (a) By Lemmas~\ref{p5:gf:V9:Q:flat}(c) and~\ref{p5:gf:V9:Q:coord}(b),
$\mu_{Q_b}(\{v\text{ of size }7\})\le\gfhfl b{\beta_b}(\{c\text{ of size }11\})\le M_1$. (b) Proposition~\ref{p5:gf:V9:Q:orthpart} with
$\varphi=1$, $j=7$ and $B=\vol(\gfsz{11})^{k'}$.
\end{proof}

\subsubsection*{Heisenberg groups and sections}
For $a<\varrho$ and $n\in N_a$ let $\gfhvp(n)\in V_{a+1}$ be the component in $V_{a+1}$ of $(n-1)e^*_a$; thus $\gfhvp(n_a(\omega,\beta))=\omega$.

\begin{lemma}[\AnalysisTag{REP}\enspace Heisenberg elements]\label{p5:gf:V9:Q:heisalg}
Let $a<\varrho$, $\omega\in V_{a+1}$, $\beta$ skew, $n=n_a(\omega,\beta)$ and $\gamma=\beta-\vartheta h(\omega,\omega)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $nw=w+h(e_a,w)\omega+\bigl(\gamma h(e_a,w)-h(\omega,w)\bigr)e_a$ for all $w\in V$.
\item $\gfhvp$ is a homomorphism $N_a\to V_{a+1}$, and $n^{-1}=n_a(-\omega,\beta^\sharp)$ with $(n^{-1}-1)e^*_a=-\omega+(c(\omega)-\beta)e_a$,
$c(\omega)=\vartheta h(\omega,\omega)-h(\omega,\omega)$ independent of $\beta$.
\item For $s\in G^{(a+1)}$: $sns^{-1}=n_a(s\omega,\beta)$ and $\sigma(sns^{-1})=-h(\omega,s^{-1}f_{a+1})$.
\item For $o\in V$ orthogonal below $a+1$ and $\zeta\equiv_a\zeta'$: $h(\zeta,o)-h(n^{-1}\zeta',o)=\overline{h(e_a,\zeta)}\,h(\omega,o)$.
\item For $\nu\in\sfU_{<a}$: $(\nu n-1)e^*_a\equiv_a(n-1)e^*_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are linear in $w$; on the basis they agree by the definition of $n_l(v,\beta)$ in \S\ref{p5:B2b:ss:tower} ($n$ fixes $e_a$
and the $e_b,e^*_b$, $b<a$, as $n\in G^{(a)}$; maps $e^*_a$ to $e^*_a+\omega+\gamma e_a$; acts by $w\mapsto w-h(\omega,w)e_a$ on $V_{a+1}$).
(b) By (a), $nn'e^*_a=e^*_a+\omega+\omega'+(\gamma+\gamma'-h(\omega,\omega'))e_a$, so $\gfhvp(nn')=\gfhvp(n)+\gfhvp(n')$. Hence
$\gfhvp(n^{-1})=-\omega$, and writing $(n^{-1}-1)e^*_a=-\omega+\gamma^\sharp e_a$, $e^*_a=nn^{-1}e^*_a$ gives $\gamma^\sharp=-\gamma-h(\omega,\omega)$.
(c) $s$ fixes $e_a,e^*_a$ and the $e_b,e^*_b$ ($b<a$) and is an isometry of $V_{a+1}$; so $sns^{-1}$ maps $e^*_a$ to $e^*_a+s\omega+\gamma e_a$
with $\gamma=\beta-\vartheta h(s\omega,s\omega)$, and $w\in V_{a+1}$ to $w-h(s\omega,w)e_a$, which is $n_a(s\omega,\beta)$. For $\sigma(\cdot)$,
the sum of the $h(e^*_b,uf_{b+1})$, $b<\varrho$: for $u=n$ and $b+1\le a$, $nf_{b+1}=f_{b+1}$ and $h(e^*_b,f_{b+1})=0$; for $b\ge a$,
$nf_{b+1}=f_{b+1}-h(\omega,f_{b+1})e_a$ by (a), and $h(e^*_b,e_a)=\delta_{ab}$. So $\sigma(n)=-h(\omega,f_{a+1})$; apply this to $n_a(s\omega,\beta)$.
(d) By (a) and $h(e_a,o)=0$, $no=o-h(\omega,o)e_a$; so $h(n^{-1}\zeta',o)=h(\zeta',no)=h(\zeta',o)-h(\omega,o)h(\zeta',e_a)$, and $h(\zeta',o)=
h(\zeta,o)$, $h(\zeta',e_a)=\overline{h(e_a,\zeta)}$ because $\zeta-\zeta'\in\langle e_b:b<a\rangle$, which is orthogonal to $o$ and $e_a$.
(e) $(\nu n-1)e^*_a-(n-1)e^*_a=(\nu-1)ne^*_a$; $ne^*_a$ is orthogonal below $a$ ($n\in G^{(a)}$), and $\nu$ moves such a vector by an
element of $\langle e_b:b<a\rangle$ (proof of Lemma~\ref{p5:gf:V9:lem:depthinv}(b)).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the measures $\eta$]\label{p5:gf:V9:Q:eta}
\textup{(a)} $\eta_a$ is carried by $N_a$, invariant under left and right translation by $N_a$ and under conjugation by $G^{(a+1)}$.
\textup{(b)} $\gfhet l$ is carried by $\sfU_{<l}$, invariant under left and right translation by $\sfU_{<l}$ and under conjugation by $G^{(l)}$;
$\gfhet{l+1}=\gfhet l*\eta_l=\eta_l*\gfhet l$.
\textup{(c)} $\pVtwgm_{<j}=\gfhet j*\gfhth j$ for $j\le\varrho+2$, and $\pVtwgm=\gfhet{\varrho}*\theta_{\ge0}$.
\end{lemma}

\begin{proof}
(a) is stated in \S\ref{p5:B2b:ss:tower} (definition of $\eta_l$, and the proof of Proposition~\ref{p5:B2b:prop:integration}(iii)). (b) Induction
on $l$. As $\eta_l$ is carried by $N_l\subset G^{(l)}$ and $\gfhet l$ is invariant under conjugation by $G^{(l)}$, $\gfhet l*\eta_l=\eta_l*\gfhet l$.
Conjugation by $s\in G^{(l+1)}\subset G^{(l)}$ preserves both factors (induction and (a)). $\sfU_{<l+1}$ is generated by $\sfU_{<l}$ and $N_l$
(\ref{p5:B2b:T2}); right translation by $\nu\in\sfU_{<l}$ is absorbed by $\gfhet l$ in $\eta_l*\gfhet l$, by $n\in N_l$ by $\eta_l$ in $\gfhet l*\eta_l$;
similarly on the left. (c) Induction on $j$: $\theta_j$ is carried by $G^{(j)}$, so $\theta_j*\gfhet j=\gfhet j*\theta_j$ by (b), and
$\pVtwgm_{<j+1}=\eta_j*\theta_j*\gfhet j*\gfhth j=\eta_j*\gfhet j*\theta_j*\gfhth j=\gfhet{j+1}*\gfhth{j+1}$. For $j=\varrho+2$,
$\gfhth{\varrho+2}=\theta_{\ge0}$ and $\gfhet{\varrho+2}=\gfhet\varrho$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace skew sets]\label{p5:gf:V9:Q:skew}
Let $u\in A^\times$ and let $S\subset A^-$ be measurable with $u^{-1}(\beta-\beta')\in\gfsz{j+1}$ for all $\beta,\beta'\in S$. Then
$\pVtwsk(S)\le|u|_A^{1/2}\Lambda^{j+2}$.
\end{lemma}

\begin{proof}
Let $\beta_0\in S$ (if $S=\emptyset$ there is nothing to prove) and $\Phi(\beta',\beta)=\vartheta\delta^{-1}\beta'+\beta$. For $\beta_1,\beta_2\in S$,
$u^{-1}(\Phi(\beta_1,\beta_2)-\Phi(\beta_0,\beta_0))=\vartheta\delta^{-1}u^{-1}(\beta_1-\beta_0)+u^{-1}(\beta_2-\beta_0)\in\gfsz{j+3}$
(\ref{p5:gf:V9:G7}, \ref{p5:gf:V9:Sz1}, \ref{p5:gf:V9:Sz2}). So $S\times S\subset\Phi^{-1}(Y)$ with $Y=\Phi(\beta_0,\beta_0)+u\gfsz{j+3}$, and by
\ref{p5:gf:V9:Pl1}, \ref{p5:gf:V9:Pl2}, \ref{p5:gf:V9:G12}: $\pVtwsk(S)^2\le\vol(Y)=|u|_A\vol(\gfsz{j+3})\le|u|_A\Lambda^{2(j+2)}$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace integrals over a Heisenberg group]\label{p5:gf:V9:Q:heismeas}
Let $a<\varrho$, $u\in A^\times$, $j\ge0$, $C,I,B\in[0,\infty]$, $\Phi\ge0$ a function on $G$ and $\Psi\ge0$ measurable on $V$ with
$\int_{x\text{ of size }j}\Psi\,dx\le I$ (Haar measure of $V_{a+1}$). Suppose that for all $(\omega,\beta)$ with $\Phi(n_a(\omega,\beta))\ne0$
some $v\equiv_a(n_a(\omega,\beta)^{-1}-1)e^*_a$ has $u^{-1}v$ of size $j$, and $\Phi(n_a(\omega,\beta))\le C\,\Psi(u^{-1}\omega)$. If
$B\ge\gffm_a(u)\Lambda^{j+2}I$, then $\int\Phi\,d\eta_a\le CB$.
\end{proposition}

\begin{proof}
If $\Phi$ is not measurable, its integral is the supremum of $\int s\,d\eta_a$ over measurable simple $0\le s\le\Phi$, and each such $s$
satisfies the hypotheses; so let $\Phi$ be measurable. By definition of $\eta_a$ and the substitution $\omega=u\omega'$ (which multiplies
Haar measure of $V_{a+1}$ by $|u|_A^{\delta_a}$, \ref{p5:gf:V9:Pl2}), $\int\Phi\,d\eta_a=|u|_A^{\delta_a}\int d\omega'\int\Phi(n_a(u\omega',\beta))\,
\pVtwsk(d\beta)$. Fix $\omega'$, let $S$ be the set of $\beta$ with $\Phi(n_a(u\omega',\beta))\ne0$, and $\beta\in S$. For the $v$ of the hypothesis,
$v$ and $(n^{-1}-1)e^*_a$ have the same coordinates of floor $\ge a$; by Lemma~\ref{p5:gf:V9:Q:heisalg}(b) these are those of $-u\omega'$ and the
$e_a$-coordinate $c(u\omega')-\beta$. So $\omega'$ has size $j$ (\ref{p5:gf:V9:Sz3}) and $u^{-1}(c(u\omega')-\beta)\in\gfsz j$; hence
$u^{-1}(\beta-\beta')\in\gfsz{j+1}$ for $\beta,\beta'\in S$, and $\pVtwsk(S)\le|u|_A^{1/2}\Lambda^{j+2}$ by Lemma~\ref{p5:gf:V9:Q:skew}. Thus the
$\beta$-integral is at most $|u|_A^{1/2}\Lambda^{j+2}\one_{\text{size }j}(\omega')C\Psi(\omega')$, and integrating over $\omega'$ gives
$\int\Phi\,d\eta_a\le\gffm_a(u)\Lambda^{j+2}CI\le CB$.
\end{proof}

\begin{definition}[sections]\label{p5:gf:V9:Q:secdef}
For $a<\varrho$ and $c\in A$ let $\gfhsm ac=|c|_A^{\delta_a}\cdot(\text{image of }\eta_a\text{ under }n\mapsto cn^{-1}e^*_a)$, a measure on the section
$\{y\in V_a:h(y,y)=0,\ h(e_a,y)=c\}$ of the isotropic cone of $V_a$.
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace sections]\label{p5:gf:V9:Q:section}
Let $a<\varrho$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int f\,d\mu_{Q_a}=\int_Adc\int f\,d\gfhsm ac$ for measurable $f\ge0$ on $V$.
\item For $n=n_a(\omega,\beta)$ and $c\in A$: $cn^{-1}e^*_a=c(e^*_a-\omega+\mu e_a)$ for some $\mu\in A$.
\item Let $c\in A^\times$ and let $\varphi\ge0$ be measurable on $A^{k'}$ with $\int_{u\text{ of size }j+5}\varphi\le B$. Then
$\int_{y\text{ of size }j}\varphi(y_{X'})\,d\gfhsm ac(y)\le|c|_A^{-1/2}\Lambda^{j+3}\Lambda^{99n(j+7)}B$.
\item For a sequence $p$ of units, $n\in G^{(a)}$ and $\nu\in\sfU_{<a}$: $(w^{(a+1)}_pn\nu)^{-1}e_a\equiv_a\bar p_an^{-1}e^*_a$, and two vectors
congruent below $a$ have the same products with $X'$.
\item Let $p$ be a head of length $a+1$, $y\in K_{\mathrm{box}}$, $n\in N_a$, $\nu\in\sfU_{<a}$, and let $w^{(a+1)}_pn\nu y$ be near at $a+1$. Then
$\bar p_an^{-1}e^*_a$ has size $20n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Proposition~\ref{p5:B2b:prop:integration}(i), $\int f\,d\mu_{Q_a}=\int f(\sigma^{-1}e_a)\,d\theta_a(\sigma)$, and $\theta_a=\zeta_a*\eta_a$ gives
$\int|c|_A^{\delta_a}\int f\bigl((w_a(c)^{-1}n)^{-1}e_a\bigr)\,d\eta_a(n)\,dc$; for a unit $c$, $(w_a(c)^{-1}n)^{-1}e_a=n^{-1}w_a(c)e_a=cn^{-1}e^*_a$.
(b) Lemma~\ref{p5:gf:V9:Q:heisalg}(b).
(c) Put $u=(-c)^{-1}$ and $\Phi(n)=\one_{\text{size }j}(cn^{-1}e^*_a)\varphi((cn^{-1}e^*_a)_{X'})$, so that the left side is $|c|_A^{\delta_a}\int\Phi\,
d\eta_a$. Let $\Phi(n_a(\omega,\beta))\ne0$ and $y=cn^{-1}e^*_a$. By (b), $y$ has size $j$, so its $e^*_a$-coordinate $c$ has size $j$, and
$u^{-1}(n^{-1}-1)e^*_a=-(y-ce^*_a)$ has size $j+1$ (\ref{p5:gf:V9:Sz2}--\ref{p5:gf:V9:Sz4}). Since the $x_i$ are orthogonal to $e_a,e^*_a$,
$y_{X'}=(-c\omega)_{X'}=(u^{-1}\omega)_{X'}$. Proposition~\ref{p5:gf:V9:Q:heismeas} at size $j+1$, with $\Psi(x)=\varphi(x_{X'})$, $C=1$ and
$I=\Lambda^{99n(j+7)}B$ (Proposition~\ref{p5:gf:V9:Q:orthpart} for the Haar measure of $V_{a+1}$ at size $j+1$), gives $\int\Phi\,d\eta_a\le
\gffm_a((-c)^{-1})\Lambda^{j+3}\Lambda^{99n(j+7)}B$, and $|c|_A^{\delta_a}\gffm_a((-c)^{-1})=|c|_A^{-1/2}$.
(d) $w_a(c)^{-1}e_a=\bar ce^*_a$, and $w^{(a+1)}_p=w^{(a)}_pw_a(p_a)$ with $w^{(a)}_p$ fixing $e_a$; so $(w^{(a+1)}_pn\nu)^{-1}e_a=\nu^{-1}(\bar p_a
n^{-1}e^*_a)$. The vector $n^{-1}e^*_a\in V_a$ is orthogonal below $a$, and $\nu^{-1}$ moves it by an element of $\langle e_b:b<a\rangle$. The
$x_i$ are orthogonal to the $e_b$.
(e) Apply Lemma~\ref{p5:gf:V9:FD:headsize} to the head $\bar p$ (a head, Definition~\ref{p5:gf:V9:def:sizes} ff.) of length $a+1\le\varrho$ with
$g=n\nu y$, $s=(n\nu)^{-1}\in R^{(a+1)}$ (C2) and $sg=y\in K_{\mathrm{box}}$; since $w^{(a+1)}_{\bar p}{}^{-1}=w^{(a+1)}_p$, the hypothesis
``$\eta(w^{(a+1)}_{\bar p})^{-1}g\in K_{\mathrm{box}}$ for some $\eta\in R^{(a+1)}$'' is the nearness of $w^{(a+1)}_pn\nu y$. It gives that $\bar p_a$ and
the entries of $(n\nu)^{-1}e^*_a$ have size $10n$. So $\bar p_a(n\nu)^{-1}e^*_a=\nu^{-1}(\bar p_an^{-1}e^*_a)$ has size $20n$; it is congruent
below $a$ to $\bar p_an^{-1}e^*_a$, whose coordinates of floor $<a$ vanish; so the latter has size $20n$.
\end{proof}

\subsubsection*{Correlations on a floor and along a Heisenberg group}
\begin{lemma}[\AnalysisTag{ANA}\enspace pairing kernels]\label{p5:gf:V9:Q:pk}
Let $k$ be a pairing kernel at floor $j$ with twist $d$ (Definition~\ref{p5:gf:V9:def:pairing}).
\textup{(a)} For all $l$, $\sigma\mapsto C_{l+1}(k;\sigma y,\sigma y')$ is $\theta_l$-integrable, $C_l(k;y,y')=\int C_{l+1}(k;\sigma y,\sigma y')\,d\theta_l(\sigma)$,
and $|C_l(k;y,y')|\le\gfpv_l(k;y,y')$; $C_l(k;\cdot,\cdot)$ is measurable.
\textup{(b)} For $j\le l\le\varrho+2$ and $s\in R^{(l)}\cap G^{(j)}$: $C_l(k;sy,sy')=C_l(k;y,y')$.
\textup{(c)} For all $l$ and $\nu\in\sfU_{<l}$: $|C_{l+1}(k;\nu y,y')|=|C_{l+1}(k;y,\nu y')|=|C_{l+1}(k;y,y')|$.
\end{lemma}

\begin{proof}
(a) is the remark after Definition~\ref{p5:gf:V9:def:pairing} (Fubini and \ref{p5:gf:V9:PK3}); measurability is Fubini's theorem for the jointly
measurable $k$. (c) is \ref{p5:gf:V9:PK1} with $(\nu,1)$ or $(1,\nu)$: the factor is a value of $\psi_A$, of modulus $1$. (b) Descending induction on $l$,
as in Lemma~\ref{p5:B2b:lem:corr}(b). For $l=\varrho+2$, $C_l=k=C_{\varrho+2}$ and $s\in\sfU\cap G^{(j)}$; \ref{p5:gf:V9:PK1} at index $\varrho+1$ with
$\nu=\nu'=s$ gives the factor $\psi_A(M^{-1}(\sigma(dsd^{-1})-\sigma(s)))=1$, as $d$ commutes with $s$ (\ref{p5:gf:V9:PK2}). For $j\le l\le\varrho+1$,
$\Phi(\sigma)=C_{l+1}(k;\sigma y,\sigma y')$ is bounded, integrable (a) and, by induction, left invariant under $R^{(l+1)}\cap G^{(j)}$;
Proposition~\ref{p5:B2b:prop:integration}(ii) with $S=G^{(j)}\supset G^{(l)}$, applied to the positive and negative parts of $\Re\Phi$ and $\Im\Phi$,
gives $\int\Phi(\sigma s)\,d\theta_l=\int\Phi\,d\theta_l$, which by (a) is the claim.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace support of a correlation]\label{p5:gf:V9:Q:support}
Let $b\le\varrho$, $k$ a pairing kernel at floor $b$, $t\in G^{(b)}$, $q\in G$ with $t^{-1}q\in\sfU_{<b}$, and $x\in G$ with $qx$ of size $j$. For every
$y\in G$ and $\theta_b$-almost every $\sigma$: if $C_{b+1}(k;\sigma x,\sigma y)\ne0$ then $t\sigma^{-1}f_b$ has size $j+6$.
\end{lemma}

\begin{proof}
Let $\sigma\in G^{(b)}$ (a.e.) with $C_{b+1}(k;\sigma x,\sigma y)\ne0$. By \ref{p5:gf:V9:PK4} $\sigma x$ is near at $b+1$. As $\sigma$ normalises $\sfU_{<b}$
(\ref{p5:B2b:T4}), $\sigma t^{-1}q\sigma^{-1}\in\sfU_{<b}\subset R^{(b+1)}$, so $\sigma t^{-1}(qx)=(\sigma t^{-1}q\sigma^{-1})\sigma x$ is near at $b+1$
((C3)(b)). Lemma~\ref{p5:gf:V9:Q:orbit} for $\sigma t^{-1}\in G^{(b)}$ and $qx$ gives that $(\sigma t^{-1})^{-1}f_b=t\sigma^{-1}f_b$ has size $j+6$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace Plancherel for the amplitude of a floor]\label{p5:gf:V9:Q:plancherel}
Let $b\le\varrho$, $k$ a pairing kernel at floor $b$ with twist $d$, $t\in G^{(b)}$, $q\in G$ with $t^{-1}q\in\sfU_{<b}$, $x\in G$ with $qx$ of size $j$,
$y\in G$, $\xi\in A^\times$, $v_0\in V$, $i\ge0$, and $\rho$ the Haar measure of $V_b$ or $\mu_{Q_b}$. Then
\begin{multline*}
\int_{v\text{ of size }i}\Bigl|\int\psi_A\bigl(\xi h(v+v_0,t\sigma^{-1}f_b)\bigr)C_{b+1}(k;\sigma x,\sigma y)\,d\theta_b(\sigma)\Bigr|^2d\rho(v)\\
\le\Lambda^{99n(i+6)}\Lambda^{99n(j+12)}\Bigl(\frac{\gfcpsi}{|\xi|_A}\Bigr)^{k'}\int|C_{b+1}(k;\sigma x,\sigma y)|^2d\theta_b(\sigma).
\end{multline*}
\end{proposition}

\begin{proof}
Let $\kappa(\sigma)=C_{b+1}(k;\sigma x,\sigma y)$; it is $\theta_b$-integrable and left invariant under $R^{(b+1)}\cap G^{(b)}$
(Lemma~\ref{p5:gf:V9:Q:pk}(a),(b)). As in the proof of Proposition~\ref{p5:B2b:prop:integration}(ii), by \ref{p5:B2b:T1} there is a measurable
$f_0$ on $V$ with $\kappa(\sigma)=f_0(\sigma^{-1}f_b)$ for $\sigma\in G^{(b)}$. Put $f(w)=\one_{\text{size }j+6}(w)f_0(t^{-1}w)$. By
Lemma~\ref{p5:gf:V9:Q:support}, $\kappa(\sigma)=f(t\sigma^{-1}f_b)$ for $\theta_b$-a.e.\ $\sigma$. The map $\sigma\mapsto t\sigma^{-1}f_b$ carries $\theta_b$
to $\mu_{Q_b}$ (Proposition~\ref{p5:B2b:prop:integration}(i), and $t|_{V_b}$ is an isometry of $V_b$, which preserves $\mu_{Q_b}$, \S\ref{p5:B2b:ss:tower}).
With $\varphi(w)=\psi_A(\xi h(v_0,w))f(w)$ (measurable, $\mu_{Q_b}$-integrable, zero off the vectors of size $j+6$), the inner integral is
$\int\psi_A(\xi h(v,w))\varphi(w)\,d\mu_{Q_b}(w)$ ($h$ is additive in its first argument and $\psi_A$ a character), and $\int|\varphi|^2d\mu_{Q_b}=
\int|\kappa|^2d\theta_b$. Proposition~\ref{p5:gf:V9:Q:fourier} at sizes $i$ and $j+6$ is the claim.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace correlations along a Heisenberg group]\label{p5:gf:V9:Q:heiscorr}
Let $a<\varrho$, $\varepsilon\in\N_0$, $\xi\in A$, and let $k$ be a pairing kernel at floor $a+1$ with twist $d$.
\textup{(a)} If $M^{-1}\bigl(\sigma(dsd^{-1})-\sigma(s^\varepsilon)\bigr)=\xi\sigma(s)$ for all $s\in N_a$, then for $n=n_a(\omega,\beta)$ and $x,y\in G$
\[
C_{a+1}(k;n^\varepsilon x,ny)=\int\psi_A\bigl(-\xi h(\omega,\sigma^{-1}f_{a+1})\bigr)\,C_{a+2}(k;\sigma x,\sigma y)\,d\theta_{a+1}(\sigma).
\]
\textup{(b)} If $\varepsilon\le1$, $j\le a+1$, $p,q$ are sequences of units and $d=d^{(j)}_{p,q}$, the hypothesis of (a) holds with
$\xi=M^{-1}(p_a/q_a-\varepsilon)$ if $j=a+1$ and $\xi=M^{-1}(1-\varepsilon)$ if $j\le a$.
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{p5:gf:V9:Q:pk}(a), $C_{a+1}(k;n^\varepsilon x,ny)=\int C_{a+2}(k;\sigma n^\varepsilon x,\sigma ny)\,d\theta_{a+1}(\sigma)$, and $\theta_{a+1}$ is carried by
$G^{(a+1)}$. For such $\sigma$, $s=\sigma n\sigma^{-1}\in N_a\subset\sfU_{<a+1}$ (Lemma~\ref{p5:gf:V9:Q:heisalg}(c)), $\sigma n^\varepsilon x=s^\varepsilon\sigma x$
and $\sigma ny=s\sigma y$; \ref{p5:gf:V9:PK1} at index $a+1$ with $(\nu,\nu')=(s^\varepsilon,s)$ gives the factor $\psi_A(\xi\sigma(s))$, and
$\sigma(s)=-h(\omega,\sigma^{-1}f_{a+1})$ (Lemma~\ref{p5:gf:V9:Q:heisalg}(c)).
(b) $d=(w^{(j)}_q)^{-1}w^{(j)}_p$ is diagonal: $de_b=(p_b/q_b)e_b$ and $de^*_b=\overline{(q_b/p_b)}e^*_b$ for $b<j$, and $d$ fixes the other basis
vectors. Let $s\in N_a$. By the computation in the proof of Lemma~\ref{p5:gf:V9:Q:heisalg}(c), $h(e^*_b,sf_{b+1})=0$ for $b\ne a$, so
$\sigma(s)=h(e^*_a,sf_{a+1})$; as $d^{\pm1}$ multiply each $e^*_b$ and $f_{b+1}$ by scalars, likewise $\sigma(dsd^{-1})=\sum_bh(d^{-1}e^*_b,sd^{-1}f_{b+1})=
h(d^{-1}e^*_a,sd^{-1}f_{a+1})$. Since $j\le a+1$, $d^{-1}f_{a+1}=f_{a+1}$, and $d^{-1}e^*_a$ is $\overline{(p_a/q_a)}e^*_a$ if $a<j$ and $e^*_a$
otherwise; $h$ being conjugate-linear in the first argument, $\sigma(dsd^{-1})$ is $(p_a/q_a)\sigma(s)$ or $\sigma(s)$. Finally
$\sigma(s^\varepsilon)=\varepsilon\sigma(s)$ for $\varepsilon\in\{0,1\}$ ($\sigma(1)=0$).
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace Parseval along a Heisenberg group]\label{p5:gf:V9:Q:parseval}
Let $a<\varrho$, $k$ a pairing kernel at floor $a+1$ with twist $d$, $x,y\in G$, $\xi,u\in A^\times$, $\varepsilon\in\N_0$, $C\in[0,\infty]$, $S\subset G$,
$i,j\ge0$ and $\Phi\ge0$ on $G$, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M^{-1}(\sigma(dsd^{-1})-\sigma(s^\varepsilon))=\xi\sigma(s)$ for $s\in N_a$;
\item for $n\in N_a$ with $\Phi(n)\ne0$: $n\in S$ and $\Phi(n)\le C|C_{a+1}(k;n^\varepsilon x,ny)|^2$;
\item for every $n_0\in S$ there are $t_0\in R^{(a+1)}\cap G^{(a)}$ and $q\in\sfU_{<a+1}$ such that $t_0qx$ has size $i$ and for every $n\in S$ some
$v\equiv_a(t_0n_0(t_0n)^{-1}-1)e^*_a$ has $u^{-1}v$ of size $j$.
\end{enumerate}
Then $\displaystyle\int\Phi\,d\eta_a\le C\Bigl(\frac{\gfcpsi}{|\xi u|_A}\Bigr)^{k'}\gffm_a(u)\,\Lambda^{100n(i+j+31)}\int|C_{a+2}(k;\sigma x,\sigma y)|^2
d\theta_{a+1}(\sigma)$.
\end{proposition}

\begin{proof}
We may assume $\int\Phi\,d\eta_a\ne0$; as $\eta_a$ is carried by $N_a$ there is $n_0\in N_a$ with $\Phi(n_0)\ne0$, so $n_0\in S$. Take $t_0,q$ as in (iii) and
write $t_0=tr$ with $t\in G^{(a+1)}$, $r\in N_a$ (\ref{p5:B2b:T1}). Put $N(n)=r^{-1}(t^{-1}nt)(rn_0)$. By Lemma~\ref{p5:gf:V9:Q:eta}(a),
$\int\Phi\,d\eta_a=\int\Phi(N(n))\,d\eta_a(n)$, and by Lemma~\ref{p5:gf:V9:Q:heisalg}(b),(c), $\gfhvp(N(n_a(\omega,\beta)))=t^{-1}\omega+z$ with $z=\gfhvp(n_0)$.
By Lemma~\ref{p5:gf:V9:Q:heiscorr}(a), whose right side depends on $n$ only through $\gfhvp(n)$, and $h(t^{-1}\omega+z,\sigma^{-1}f_{a+1})=h(\omega+tz,t\sigma^{-1}f_{a+1})
=\bar u\,h(u^{-1}\omega+v_0,t\sigma^{-1}f_{a+1})$ with $v_0=u^{-1}tz$,
\begin{gather*}
|C_{a+1}(k;N(n)^\varepsilon x,N(n)y)|^2=\Psi(u^{-1}\omega),\qquad\xi'=-\xi\bar u,\\
\Psi(v):=\Bigl|\int\psi_A\bigl(\xi'h(v+v_0,t\sigma^{-1}f_{a+1})\bigr)C_{a+2}(k;\sigma x,\sigma y)\,d\theta_{a+1}(\sigma)\Bigr|^2 .
\end{gather*}
Proposition~\ref{p5:gf:V9:Q:plancherel} at floor $a+1$ (with $t\in G^{(a+1)}$, $q'=t_0q$, $t^{-1}q'=rq\in\sfU_{<a+1}$, $q'x=t_0qx$ of size $i$, $\rho$ the Haar
measure of $V_{a+1}$, vectors of size $j$) gives $\int_{\text{size }j}\Psi\le I:=\Lambda^{99n(j+6)}\Lambda^{99n(i+12)}(\gfcpsi/|\xi u|_A)^{k'}
\int|C_{a+2}(k;\sigma x,\sigma y)|^2d\theta_{a+1}$. Apply Proposition~\ref{p5:gf:V9:Q:heismeas} to $\Phi\circ N$: if $\Phi(N(n))\ne0$ with $n=n_a(\omega,\beta)$, then
$N(n)\in S$ and $\Phi(N(n))\le C\Psi(u^{-1}\omega)$ by (ii); and (iii) with $n_0$ and $N(n)$ gives $v\equiv_a(t_0n_0(t_0N(n))^{-1}-1)e^*_a=(n^{-1}-1)e^*_a$ with
$u^{-1}v$ of size $j$. So $\int\Phi\,d\eta_a\le C\gffm_a(u)\Lambda^{j+2}I$, and $j+2+99n(j+6)+99n(i+12)\le100n(i+j+31)$.
\end{proof}
\providecommand{\gfhth}[1]{\theta_{<#1}}
\providecommand{\gfhet}[1]{\eta_{<#1}}
\providecommand{\gfhP}{\gfpos_\Gamma}
\providecommand{\gfhiw}{\operatorname{iw}}          %
\providecommand{\gfhB}{\mathscr B}                  %

\subsection{Deep vectors are rare; long coordinates force depth}\label{p5:gf:V9:ss:depthint}

The depth weights enter the two-frame Cauchy--Schwarz inequality of \S\ref{p5:gf:V9:ss:gains} twice: the inverse weight
$\gfwt_j^{-1}$, integrated over the unipotent variables at a fixed position, must cost no more than the head density
(Proposition~\ref{p5:gf:V9:DI:invweight}, ``deep vectors are rare''), and the weight itself, integrated over the positions near a fixed point, must
cost no more than the floor constants (Proposition~\ref{p5:gf:V9:DI:weight}, ``long coordinates force depth''). Both rest on the common bounds of
\ref{p5:gf:V9:G15}: a vector $\omega$ of $X'$ that is short from both points yields the product $h(e_a,\sigma\omega)=u^*\omega$ in the set
$\gfSt_a$, with $u=(\sigma^{-1}e_a)_{X'}$, so a deep $e_a$ forces $u$ into a set of small $\phi^{\tilde k}$-mass; dually a long Heisenberg
coordinate $\omega$ forces the products to be divisible by $(M^{-1}\omega)_{X'}$. A place datum with a gauge $\Gamma$ is fixed; $\Lambda=\gfLam$;
conventions (C1)--(C4) of \S\ref{p5:gf:V9:ss:quadric} are in force. Let $\gfhP$ be the set of positions of size $1$ for $\Gamma$
(Definition~\ref{p5:gf:V9:def:gauge}). For $x\in G$, $j\le\varrho$ and $z\in G$ put
\[
\gfhiw_j(z;x)=\one[z\text{ near at }j]\,\gfwt_j(z;x)^{-1},
\]
which is left invariant under $R^{(j)}$ ((C3)(b) and Lemma~\ref{p5:gf:V9:lem:depthinv}(a)) and measurable ((C3)(d) and the measurability of
$\gfdp_a$). For $\omega\in A^{k'}$ write $\iota_{X'}\omega=\sum_{i\in\iota'}\omega_ix_i$; it is orthogonal to every $e_b$ and $e^*_b$.

\begin{lemma}[\NumberTag{LIN}\enspace deep vectors are rare on a floor]\label{p5:gf:V9:DI:rare}
\textup{(a)} Let $a<\varrho$, $y,x\in G$, $v$ a $\varrho\times k'$ matrix, and $\phi\ge0$ with $\vol\{u^*\omega:\omega\in\mathcal W(y,x,v)\}^{-1}\le\phi(u)$ for
all $u$. If $\sigma\in G$ and $\sigma\iota_{X'}\omega$ is orthogonal below $a$ for every $\omega\in\mathcal W(y,x,v)$, then
$\gfdp_a(\sigma y;x)\le\phi((\sigma^{-1}e_a)_{X'})$.

\textup{(b)} For $a<\varrho$ and every position $x\in\gfpos$, floor $a$ has mass $\le\Lambda^{10^4n}$ for the function $y\mapsto\gfdp_a(y;x)^{\tilde k}$.
\end{lemma}

\begin{proof}
(a) Let $\omega\in\mathcal W(y,x,v)$. Since $(\sigma y)^{-1}\sigma\iota_{X'}\omega=y^{-1}\iota_{X'}\omega$ and likewise at $\sigma yx$, the vector
$\sigma\iota_{X'}\omega$ is short from $\sigma y$ and $\sigma yx$; being orthogonal below $a$ it is stable (Definition~\ref{p5:gf:V9:def:depth} ff.), so
$h(e_a,\sigma\iota_{X'}\omega)\in\gfSt_a(\sigma y;x)$. And $h(e_a,\sigma\iota_{X'}\omega)=h(\sigma^{-1}e_a,\iota_{X'}\omega)=\sum_i\overline{h(x_i,\sigma^{-1}e_a)}\omega_i
=u^*\omega$ with $u=(\sigma^{-1}e_a)_{X'}$. So $\vol\gfSt_a(\sigma y;x)\ge\vol\{u^*\omega\}\ge\phi(u)^{-1}$.

(b) Apply Lemma~\ref{p5:gf:V9:Q:chart} with $b=a$ ($f_a=e_a$) to $f(y)=\gfdp_a(y;x)^{\tilde k}$, which is measurable and left invariant under $R^{(a+1)}$
(Lemma~\ref{p5:gf:V9:lem:depthinv}(a)). Let $g\in K_{\mathrm{box}}$; by \ref{p5:gf:V9:G15} there is a common bound $\phi$ for $\mathcal W(g,x,0)$ (for the
sizes of $\Gamma$ and $L=\Lambda$). For $\sigma\in G^{(a)}$, $\sigma$ fixes the $e_b$, $b<a$, so $h(e_b,\sigma\iota_{X'}\omega)=h(e_b,\iota_{X'}\omega)=0$; by (a)
and \ref{p5:gf:V9:CB1}, $f(\sigma g)\le\Psi(\sigma^{-1}e_a)$ with $\Psi(v)=\phi(v_{X'})^{\tilde k}$. By Proposition~\ref{p5:gf:V9:Q:orthpart} ($j=7$, $\rho=\mu_{Q_a}$)
and \ref{p5:gf:V9:CB3} at size $11$, $\int_{\text{size }7}\Psi\,d\mu_{Q_a}\le\Lambda^{99n\cdot13}\Lambda^{99n\cdot12}\le\Lambda^{10^4n}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace deep vectors are rare on a section]\label{p5:gf:V9:DI:raresection}
Let $a<\varrho$, $p$ a head of length $a+1$, $x\in\gfpos$, $y\in K_{\mathrm{box}}$ and $\nu\in\sfU_{<a}$. Then
\[
\int\one[z_n\text{ near at }a+1]\,\gfdp_a(z_n;x)^{\tilde k}\,d\eta_a(n)\le\gffm_a(p_a^{-1})\,\Lambda^{10^6n^2},\qquad z_n:=w^{(a+1)}_pn\nu y .
\]
\end{lemma}

\begin{proof}
Let $v$ be the $\varrho\times k'$ matrix whose row $b$ is the linear form $\omega\mapsto(\nu\iota_{X'}\omega)_{e_b}$ (the $e_b$-coordinate), and let $\phi$ be a
common bound for $\mathcal W(y,x,v)$ (\ref{p5:gf:V9:G15}). Let $n\in N_a$ (a.e.\ for $\eta_a$), $\sigma=w^{(a+1)}_pn\nu$ and $\omega\in\mathcal W(y,x,v)$. For
$b<a$, $h(e_b,\sigma\iota_{X'}\omega)$ is the $e^*_b$-coordinate of $\sigma\iota_{X'}\omega$, which is $p_b$ times the $e_b$-coordinate of $n\nu\iota_{X'}\omega$
($w^{(a+1)}_p$ maps $e_b$ to $p_be^*_b$ and $e^*_b$ to a multiple of $e_b$), which equals that of $\nu\iota_{X'}\omega$ ($n\in G^{(a)}$: the
$e_b$-coordinate is $h(e^*_b,\cdot)$ and $n^{-1}e^*_b=e^*_b$), which is $0$ as $v\omega=0$. So Lemma~\ref{p5:gf:V9:DI:rare}(a) applies:
$\gfdp_a(z_n;x)\le\phi((\sigma^{-1}e_a)_{X'})=\phi((\bar p_an^{-1}e^*_a)_{X'})$ by Lemma~\ref{p5:gf:V9:Q:section}(d). If $z_n$ is near at $a+1$,
$\bar p_an^{-1}e^*_a$ has size $20n$ (Lemma~\ref{p5:gf:V9:Q:section}(e)). With $\Psi(w)=\one_{\text{size }20n}(w)\phi(w_{X'})^{\tilde k}$ and $c=\bar p_a$,
the integrand is at most $\Psi(cn^{-1}e^*_a)$, and by Definition~\ref{p5:gf:V9:Q:secdef} and Lemma~\ref{p5:gf:V9:Q:section}(c) (at $j=20n$, with
$B=\Lambda^{99n(20n+6)}$ from \ref{p5:gf:V9:CB3} at size $20n+5$),
\[
\int\Psi(cn^{-1}e^*_a)\,d\eta_a(n)=|c|_A^{-\delta_a}\int\Psi\,d\gfhsm ac\le|p_a|_A^{-\delta_a-1/2}\Lambda^{20n+3+99n(20n+7)+99n(20n+6)}
\le\gffm_a(p_a^{-1})\Lambda^{10^6n^2}.\qedhere
\]
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace integrals of inverse weights]\label{p5:gf:V9:DI:invweight}
Let $x\in\gfpos$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $a<\varrho$, $p$ a head of length $a+1$, $y\in K_{\mathrm{box}}$, $\nu\in\sfU_{<a}$. Then
$\int\gfhiw_{a+1}(w^{(a+1)}_pn\nu y;x)\,d\eta_a(n)\le\gfhiw_a(w^{(a)}_p\nu y;x)\,\gffm_a(p_a^{-1})\Lambda^{10^6n^2}$.
\item Let $j\le\varrho$, $p$ a head of length $j$, and $g$ near at $j$. Then
$\int\gfhiw_j(w^{(j)}_p\nu g;x)\,d\gfhet j(\nu)\le\bigl(\prod_{a<j}\gffm_a(p_a^{-1})\bigr)\Lambda^{10^6n^3}$.
\item Let $j\le\varrho$, $p$ a head of length $j$, $j\le b$, $\rho$ an $s$-finite measure on $G$, and $\Phi\ge0$ measurable, left invariant under $R^{(b)}$ and
zero at the points not near at $b$. Then
$\int\Phi(g)\gfhiw_j(w^{(j)}_pg;x)\,d(\gfhet j*\rho)(g)\le\bigl(\prod_{a<j}\gffm_a(p_a^{-1})\bigr)\Lambda^{10^6n^3}\int\Phi\,d\rho$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $n\in N_a$ and $z=w^{(a+1)}_pn\nu y$. As $w^{(a+1)}_p=w^{(a)}_pw_a(p_a)$ and $w^{(a)}_p$ commutes with $G^{(a)}\ni w_a(p_a)n$, $z=\xi\,w^{(a)}_p\nu y$
with $\xi=w_a(p_a)n\in G^{(a)}\subset R^{(a)}$; so $\gfhiw_a(z;x)=\gfhiw_a(w^{(a)}_p\nu y;x)$. If $z$ is near at $a+1$ it is near at $a$, and
$\gfwt_{a+1}^{-1}=\gfwt_a^{-1}\gfdp_a^{\tilde k}$; hence $\gfhiw_{a+1}(z;x)\le\gfhiw_a(w^{(a)}_p\nu y;x)\one[z\text{ near at }a+1]\gfdp_a(z;x)^{\tilde k}$, and
Lemma~\ref{p5:gf:V9:DI:raresection} concludes.

(b) Let $\xi\in R^{(j)}$ with $\xi g\in K_{\mathrm{box}}$ and write $\xi=\gamma n_1$ with $\gamma\in G^{(j)}$, $n_1\in\sfU_{<j}$ (\ref{p5:B2b:T4}); put $y_0=\xi g$. By
induction on $a\le j$, using $\int F\,d\gfhet{a+1}=\iint F(\nu n)\,d\gfhet a(\nu)\,d\eta_a(n)=\iint F(n\nu)\,d\eta_a(n)\,d\gfhet a(\nu)$
(Lemma~\ref{p5:gf:V9:Q:eta}(b)) and (a) (for $\gfhet a$-a.e.\ $\nu\in\sfU_{<a}$; $p$ is a head of length $a+1\le j$),
\[
\int\gfhiw_a(w^{(a)}_p\nu y_0;x)\,d\gfhet a(\nu)\le\prod_{l<a}\gffm_l(p_l^{-1})\,\Lambda^{10^6n^2a}.
\]
The substitution $\nu\mapsto\gamma^{-1}\nu\gamma n_1$ preserves $\gfhet j$ (Lemma~\ref{p5:gf:V9:Q:eta}(b): conjugation by $\gamma^{-1}\in G^{(j)}$ and right
translation by $n_1\in\sfU_{<j}$), and $w^{(j)}_p\gamma^{-1}\nu\gamma n_1g=\gamma^{-1}w^{(j)}_p\nu y_0$ since $\gamma$ commutes with $w^{(j)}_p$; as
$\gfhiw_j$ is left invariant under $\gamma^{-1}\in G^{(j)}\subset R^{(j)}$, the left side of (b) is $\int\gfhiw_j(w^{(j)}_p\nu y_0;x)\,d\gfhet j(\nu)\le
\prod_{a<j}\gffm_a(p_a^{-1})\Lambda^{10^6n^2j}$, and $j\le n$, $\Lambda\ge1$.

(c) $\int\Phi(g)\gfhiw_j(w^{(j)}_pg)\,d(\gfhet j*\rho)=\int\!\!\int\Phi(\nu y)\gfhiw_j(w^{(j)}_p\nu y)\,d\gfhet j(\nu)\,d\rho(y)$, and $\Phi(\nu y)=\Phi(y)$ for $\nu\in
\sfU_{<j}\subset R^{(b)}$ (C2). If $y$ is near at $b$, it is near at $j$ and (b) bounds the $\nu$-integral; otherwise $\Phi(y)=0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace lifts of Heisenberg coordinates]\label{p5:gf:V9:DI:lift}
Let $g\in K_{\mathrm{box}}$. \textup{(a)} If $x,y\in\gfhP$, then $M^{-1}(gx(gy)^{-1}-1)$ has size $14$. \textup{(b)} Let $a<\varrho$, $y\in G$ with
$g^{-1}y\in\gfhP$, $n\in N_a$, and suppose $g^{-1}\nu ny\in\gfhP$ for some $\nu\in\sfU_{<a}$. Then some $v\equiv_a(n^{-1}-1)e^*_a$ has $M^{-1}v$ of size $17$.
\end{lemma}

\begin{proof}
(a) $y=M\cdot M^{-1}(y-1)+1$ has size $3$ (\ref{p5:gf:V9:G5}, \ref{p5:gf:V9:Sz1}, \ref{p5:gf:V9:Sz2}); $gy$ has size $5$ and $(gy)^{-1}$ size $9$ (C4).
$M^{-1}(gx(gy)^{-1}-1)=g\bigl(M^{-1}(x-1)-M^{-1}(y-1)\bigr)(gy)^{-1}$, of size $(1+2+1)+9+1$.
(b) Put $\mu=n^{-1}\nu^{-1}n\in\sfU_{<a}$ ($n\in G^{(a)}$ normalises $\sfU_{<a}$). Then $g(g^{-1}y)\bigl(g(g^{-1}\nu ny)\bigr)^{-1}=n^{-1}\nu^{-1}=\mu n^{-1}$, so
$M^{-1}(\mu n^{-1}-1)$ has size $14$ by (a). Take $v=(\mu n^{-1}-1)e^*_a$, a column of this matrix times $M$: $M^{-1}v$ has size $14\le17$, and
$v\equiv_a(n^{-1}-1)e^*_a$ by Lemma~\ref{p5:gf:V9:Q:heisalg}(e).
\end{proof}

For $a\le\varrho$ and $g\in G$ let $\gfhB_a(g)=\{z\in G:g^{-1}\nu z\in\gfhP\text{ for some }\nu\in\sfU_{<a}\}$.

\begin{lemma}[\AnalysisTag{ANA}\enspace long coordinates force depth]\label{p5:gf:V9:DI:long}
Let $a<\varrho$, $g\in K_{\mathrm{box}}$ and $y\in G$ with $g^{-1}y\in\gfhP$. Then
\[
\int\one_{\gfhB_a(g)}(ny)\,\gfdp_a(g;g^{-1}ny)^{-\tilde k}\,d\eta_a(n)\le\gffm_a(M)\,\Lambda^{4600n}.
\]
\end{lemma}

\begin{proof}
Let $\phi$ be a common bound for $\mathcal W:=\mathcal W(g,g^{-1}y,0)$ (\ref{p5:gf:V9:G15}; $g^{-1}y$ is a position). \emph{Claim:} for $n=n_a(\omega,\beta)$,
$\gfdp_a(g;g^{-1}ny)^{-1}\le\phi(u)$ with $u=(M^{-1}\omega)_{X'}$. By \ref{p5:gf:V9:CB2} it suffices that every $c\in\gfSt_a(g;g^{-1}ny)$ satisfies
$(cu)^*\omega'\in\Delta$ for all $\omega'\in\mathcal W$. Let $c=h(e_a,\zeta)$ with $\zeta$ stable at $g$, $ny$, with witness $\zeta'\equiv_a\zeta$, so
$(g^{-1}\zeta,(ny)^{-1}\zeta')\in\gfcl$; and let $o=\iota_{X'}\omega'$, so $(g^{-1}o,y^{-1}o)\in\gfcl$. By the definition of $\Delta$,
$M^{-1}\bigl(h(g^{-1}\zeta,g^{-1}o)-h((ny)^{-1}\zeta',y^{-1}o)\bigr)\in\Delta$, and the bracket is $h(\zeta,o)-h(n^{-1}\zeta',o)=\bar c\,h(\omega,o)$
(Lemma~\ref{p5:gf:V9:Q:heisalg}(d); $o$ is orthogonal below $a+1$). On the other hand $u_i=M^{-1}h(x_i,\omega)$, so $\bar u_i=M^{-1}h(\omega,x_i)$
($\bar M=M$) and $(cu)^*\omega'=\bar cM^{-1}\sum_ih(\omega,x_i)\omega'_i=M^{-1}\bar ch(\omega,o)$. This proves the claim.

Now apply Proposition~\ref{p5:gf:V9:Q:heismeas} with $u=M$, $j=17$, $C=1$, $\Phi(n)=\one_{\gfhB_a(g)}(ny)\gfdp_a(g;g^{-1}ny)^{-\tilde k}$ and
$\Psi(w)=\phi(w_{X'})^{\tilde k}$: by the claim $\Phi(n_a(\omega,\beta))\le\Psi(M^{-1}\omega)$; if $\Phi(n)\ne0$ then $ny\in\gfhB_a(g)$ and
Lemma~\ref{p5:gf:V9:DI:lift}(b) gives the lift of size $17$; and $\int_{\text{size }17}\Psi\le I:=\Lambda^{99n\cdot23}\Lambda^{99n\cdot22}$ by
Proposition~\ref{p5:gf:V9:Q:orthpart} (Haar measure of $V_{a+1}$) and \ref{p5:gf:V9:CB3} at size $21$. So the integral is at most
$\gffm_a(M)\Lambda^{19+99n\cdot45}\le\gffm_a(M)\Lambda^{4600n}$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace integrals of weights]\label{p5:gf:V9:DI:weight}
\textup{(a)} Let $a<\varrho$, $g\in K_{\mathrm{box}}$ and $C<\infty$ with $\int\one_{\gfhP}(g^{-1}\nu y')\,\gfwt_a(g;g^{-1}\nu y')\,d\gfhet a(\nu)\le C$ for all
$y'\in G$. Then for all $y\in G$
\[
\int\one_{\gfhP}(g^{-1}\nu y)\,\gfwt_{a+1}(g;g^{-1}\nu y)\,d\gfhet{a+1}(\nu)\le C\,\gffm_a(M)\Lambda^{4600n}.
\]
\textup{(b)} Let $j\le\varrho$ and let $g$ be near at $j$. For all $y\in G$,
$\int\one_{\gfhP}(g^{-1}\nu y)\,\gfwt_j(g;g^{-1}\nu y)\,d\gfhet j(\nu)\le\prod_{l<j}c_l$, with the floor constants $c_l=\gffm_l(M)\gfcpsi^{k'}\Lambda^{4900n}$.
\end{proposition}

\begin{proof}
(a) Let $F(z)=\one_{\gfhP}(g^{-1}z)\gfwt_{a+1}(g;g^{-1}z)$. If $\int F(\nu y)\,d\gfhet{a+1}(\nu)\ne0$ there is $\tau\in\sfU_{<a+1}$ with $g^{-1}\tau y\in\gfhP$, and by
right invariance (Lemma~\ref{p5:gf:V9:Q:eta}(b)) the integral is $\int F(\nu\tau y)\,d\gfhet{a+1}(\nu)=\iint F(\nu n\tau y)\,d\gfhet a(\nu)\,d\eta_a(n)$. For fixed
$z$, $\int F(\nu z)\,d\gfhet a(\nu)\le C\,\one_{\gfhB_a(g)}(z)\gfdp_a(g;g^{-1}z)^{-\tilde k}$: if the left side is not $0$ then $z\in\gfhB_a(g)$; for
$\nu\in\sfU_{<a}$, $\gfwt_{a+1}(g;g^{-1}\nu z)=\gfwt_a(g;g^{-1}\nu z)\gfdp_a(g;g^{-1}\nu z)^{-\tilde k}$ and $\gfdp_a(g;g^{-1}\nu z)=\gfdp_a(g;g^{-1}z)$
(Lemma~\ref{p5:gf:V9:lem:depthinv}(b)); apply the hypothesis with $y'=z$. Integrate over $n$ with Lemma~\ref{p5:gf:V9:DI:long} for the point $\tau y$.

(b) Let $\xi=\gamma n_1\in R^{(j)}$ with $g_0:=\xi g\in K_{\mathrm{box}}$, $\gamma\in G^{(j)}$, $n_1\in\sfU_{<j}$ (\ref{p5:B2b:T4}). By induction on $a\le j$ with (a)
(the case $a=0$ is $\le1$),
$\int\one_{\gfhP}(g_0^{-1}\nu y')\gfwt_a(g_0;g_0^{-1}\nu y')\,d\gfhet a(\nu)\le\prod_{l<a}\gffm_l(M)\Lambda^{4600n}$ for all $y'$. By the invariance of $\gfhet j$
under left translation by $n_1^{-1}$ and conjugation by $\gamma$ (Lemma~\ref{p5:gf:V9:Q:eta}(b)), the left side of (b) is
$\int\one_{\gfhP}(g^{-1}n_1^{-1}\gamma^{-1}\nu\gamma y)\gfwt_j(g;\cdot)\,d\gfhet j(\nu)$ at the same argument, and $g^{-1}n_1^{-1}\gamma^{-1}\nu\gamma y=g_0^{-1}\nu(\gamma y)$,
while $\gfwt_j(g;\cdot)=\gfwt_j(g_0;\cdot)$ (Lemma~\ref{p5:gf:V9:lem:depthinv}(a), $\xi\in R^{(j)}$). So the left side is at most $\prod_{l<j}\gffm_l(M)\Lambda^{4600n}
\le\prod_{l<j}c_l$, as $\gfcpsi\ge1$ (\ref{p5:gf:V9:G4}) and $\Lambda\ge1$.
\end{proof}
\providecommand{\gfhth}[1]{\theta_{<#1}}
\providecommand{\gfhet}[1]{\eta_{<#1}}
\providecommand{\gfhP}{\gfpos_\Gamma}
\providecommand{\gfhiw}{\operatorname{iw}}
\providecommand{\gfhB}{\mathscr B}
\providecommand{\gfhcm}{\operatorname{cm}}          %
\providecommand{\gfhcs}{\operatorname{cs}}          %

\subsection{One frame}\label{p5:gf:V9:ss:oneframe}

After the Cauchy--Schwarz inequality of \S\ref{p5:gf:V9:ss:gains} each of the two frames is paired with itself. This subsection bounds the resulting
weighted second moment, integrated over the positions of size $1$ of a gauge, by the product of the floor constants times the squared $L^2$
norm of the kernel (Proposition~\ref{p5:gf:V9:OF:moment}). Below the floor $l$ of the weight, the unipotent variables are absorbed by the weight
(Proposition~\ref{p5:gf:V9:DI:weight}); above it, each Heisenberg group is climbed by Parseval's inequality (Proposition~\ref{p5:gf:V9:Q:parseval}) at
the frequency $M^{-1}$ of the character of $\sfU$. The resulting bound for one ball of positions (Theorem~\ref{p5:gf:V9:OF:ball}) is what the shells of
\S\ref{p5:gf:V9:ss:shells} sum. A place datum with a gauge $\Gamma$ is fixed, $\Lambda=\gfLam$, conventions (C1)--(C4) of
\S\ref{p5:gf:V9:ss:quadric} and the notation $\gfhP$, $\gfhiw_j$, $\gfhB_a(g)$ of \S\ref{p5:gf:V9:ss:depthint} are in force. The weighted second
moment is $\gfWS_j(k;x)=\int S_j(k;x;y)\,d\gfhth j(y)$, the outer integral being over the floors below $j$ with the measures $\theta_l$ (the
unipotent part of $\pVtwgm_{<j}$ would give the $\sfU_{<j}$-invariant function $S_j$ infinite mass).

\subsubsection*{Weighted squares}
\begin{lemma}[\AnalysisTag{ANA}\enspace Cauchy--Schwarz on a floor]\label{p5:gf:V9:OF:pivot}
Let $k$ be a pairing kernel (at some floor, with some twist) and $l\ge0$, $K\in[0,\infty]$, $g,y\in G$.
\textup{(a)} If $u,v\ge0$ are measurable on $G$, floor $l$ has mass $\le K$ for $u$, and $|C_{l+1}(k;\sigma g,\sigma y)|^2\le u(\sigma g)v(\sigma)$ for
$\sigma\in G^{(l)}$, then $\gfpv_l(k;g,y)^2\le K\int v\,d\theta_l$.
\textup{(b)} If floor $l$ has mass $\le K$, then $\gfpv_l(k;g,y)^2\le K\int|C_{l+1}(k;\sigma g,\sigma y)|^2d\theta_l(\sigma)$.
\end{lemma}

\begin{proof}
(a) Let $N=\{\sigma:\sigma g\text{ near at }l+1\}$. By \ref{p5:gf:V9:PK4} the integrand of $\gfpv_l$ vanishes off $N$, and $\theta_l$ is carried by $G^{(l)}$, so by
Cauchy--Schwarz $\gfpv_l^2\le\int_Nu(\sigma g)\,d\theta_l\cdot\int_Nv\,d\theta_l\le K\int v\,d\theta_l$. (b) is (a) with $u=1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace one floor of the second moment]\label{p5:gf:V9:OF:sqle}
Let $k$ be a pairing kernel, $l\le\varrho$ and $g,x\in G$. Then
$\int|C_{l+1}(k;\sigma g,\sigma gx)|^2\,d\theta_l(\sigma)\le S_l(k;x;g)/\gfwt_l(g;x)$.
\end{lemma}

\begin{proof}
For $\sigma\in G^{(l)}\subset R^{(l)}$, $\gfwt_l(\sigma g;x)=\gfwt_l(g;x)$ (Lemma~\ref{p5:gf:V9:lem:depthinv}(a)), so
$$|C_{l+1}(k;\sigma g,\sigma gx)|^2\gfwt_l(g;x)=a_l(k;x;\sigma g),$$
whose $\theta_l$-integral is at most $S_l(k;x;g)$ ($l<n$). Divide by $\gfwt_l(g;x)\in(0,\infty)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace weighted second moments]\label{p5:gf:V9:OF:wss}
Let $k$ be a pairing kernel at floor $j$ with twist $d$, and $x\in G$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(x,g)\mapsto S_l(k;x;g)$ is measurable for every $l$.
\item If $j\le\varrho$, $a_j(k;x;\cdot)$ is left invariant under $R^{(j+1)}$ and vanishes at the points not near at $j+1$.
\item $S_j(k;x;\cdot)$ is left invariant under $R^{(j)}$ and vanishes at the points not near at $j$.
\item For $l\le\varrho$: $\gfWS_l(k;x)=\int a_l(k;x;g)\,d\gfhth{l+1}(g)+\gfWS_{l+1}(k;x)$.
\item For $l\le n$: $\gfWS_l(k;x)\le\gfWS_0(k;x)$.
\item For $l+i\le\varrho$ and $g\in G$: $\int a_{l+i}(k;x;\sigma g)\,d(\theta_{l+i}*\dots*\theta_l)(\sigma)\le S_l(k;x;g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Descending induction on $l$ along the definition of $S_l$: $a_l$ is measurable ($\gfdp_a$ and $C_{l+1}(k;\cdot,\cdot)$ are,
Lemma~\ref{p5:gf:V9:Q:pk}(a)), and Tonelli for the $s$-finite $\theta_l$.

(b) Let $s\in R^{(j+1)}\subset R^{(j)}$; by \ref{p5:B2b:T4} $s=\gamma\nu$ with $\gamma\in G^{(j)}$, $\nu\in\sfU_{<j}$, and $\gamma=s\nu^{-1}\in R^{(j+1)}$ (C2). Then
$\gfwt_j(sg;x)=\gfwt_j(g;x)$ (Lemma~\ref{p5:gf:V9:lem:depthinv}(a)), and $|C_{j+1}(k;\gamma\nu g,\gamma\nu gx)|=|C_{j+1}(k;\nu g,\nu gx)|=|C_{j+1}(k;g,gx)|$ by
Lemma~\ref{p5:gf:V9:Q:pk}(b) ($l=j+1$) and \ref{p5:gf:V9:PK1} with $(\nu,\nu)$ (a factor of modulus $1$). The vanishing is \ref{p5:gf:V9:PK4}.

(c) Descending induction on $j$; for $j\ge n$, $S_j=0$. Let $j\le\varrho$; $k$ is also a pairing kernel at floor $j+1$. Put
$F_g(\sigma)=(a_j+S_{j+1})(k;x;\sigma g)$, left invariant under $R^{(j+1)}$ by (b) and induction. For $s\in R^{(j)}$, $S_j(k;x;sg)=\int F_g(\sigma s)\,
d\theta_j(\sigma)=\int F_g\,d\theta_j=S_j(k;x;g)$ by Proposition~\ref{p5:B2b:prop:integration}(ii) ($l=j$, $S=G$). If $g$ is not near at $j$, then for
$\sigma\in G^{(j)}$ the point $\sigma g$ is not near at $j+1$ ((C3)(c)), so $F_g(\sigma)=0$ by (b) and induction.

(d) $\gfWS_l=\int S_l\,d\gfhth l=\iint(a_l+S_{l+1})(\sigma g)\,d\theta_l(\sigma)\,d\gfhth l(g)$ and $\gfhth{l+1}=\theta_l*\gfhth l$ (C1).
(e) By (d), $\gfWS_{l+1}\le\gfWS_l$ for $l\le\varrho$.
(f) Induction on $i$: the case $i=0$ is $\int a_l(\sigma g)\,d\theta_l\le S_l(g)$; for the step write $\theta_{l+i+1}*\dots*\theta_l=(\theta_{l+i+1}*\dots*\theta_{l+1})*\theta_l$,
apply the case $(l+1,i)$ at $\tau g$ and integrate: $\int S_{l+1}(\tau g)\,d\theta_l(\tau)\le S_l(g)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace inverse weights along the floors]\label{p5:gf:V9:OF:invweight}
Let $x\in\gfpos$ and $g\in G$. \textup{(a)} For $a<\varrho$: $\int\gfhiw_{a+1}(\sigma g;x)\,d\theta_a(\sigma)\le\Lambda^{10^4n}\gfhiw_a(g;x)$.
\textup{(b)} For $l+i\le\varrho$: $\int\gfhiw_{l+i}(\sigma g;x)\,d(\theta_{l+i-1}*\dots*\theta_l)(\sigma)\le(\Lambda^{10^4n})^i\,\gfhiw_l(g;x)$.
\end{lemma}

\begin{proof}
(a) For $\sigma\in G^{(a)}$: if $\sigma g$ is near at $a+1$, then $g$ is near at $a$ ((C3)(c)) and $\gfwt_a(\sigma g;x)=\gfwt_a(g;x)$, so
$\gfhiw_{a+1}(\sigma g;x)=\one[\sigma g\text{ near at }a+1]\gfdp_a(\sigma g;x)^{\tilde k}\gfhiw_a(g;x)$; otherwise both sides vanish. Integrate with
Lemma~\ref{p5:gf:V9:DI:rare}(b). (b) Induction on $i$, splitting off $\theta_l$ as in Lemma~\ref{p5:gf:V9:OF:wss}(f) and using (a).
\end{proof}

\subsubsection*{Climbing the floors}
\begin{lemma}[\AnalysisTag{ANA}\enspace translation of a factor]\label{p5:gf:V9:OF:shift}
Let $\pVtwgm$ be a Haar measure of $G$, $l\le\varrho+1$, and $\rho$ an $s$-finite measure with $\pVtwgm=\gfhet l*\rho$. If $\Phi\ge0$ is measurable and
left invariant under $\sfU_{<l}$ and $s\in G^{(l)}$, then $\int\Phi(sg)\,d\rho(g)=\int\Phi\,d\rho$.
\end{lemma}

\begin{proof}
This is a form of Weil's quotient integral formula for $\sfU_{<l}\backslash G$, with the $s$-finite $\rho$ in place of the invariant measure on cosets.
$G$ is $\sigma$-compact, so there is a measurable $f>0$ with $\int f\,d\pVtwgm<\infty$. Put $\mathrm{av}(g)=\int f(\nu g)\,d\gfhet l(\nu)\in(0,\infty]$ (positive as
$\gfhet l\ne0$), which is left invariant under $\sfU_{<l}$ (Lemma~\ref{p5:gf:V9:Q:eta}(b)). For every $s$-finite $\mu$ with $\pVtwgm=\gfhet l*\mu$ we have
$\int\mathrm{av}\,d\mu=\int f\,d\pVtwgm<\infty$, so $\mathrm{av}<\infty$ $\mu$-a.e., and, as $\gfhet l$ is carried by $\sfU_{<l}$,
\[
\int\frac{\Phi}{\mathrm{av}}f\,d\pVtwgm=\int\!\!\int\frac{\Phi(\nu g)}{\mathrm{av}(\nu g)}f(\nu g)\,d\gfhet l(\nu)\,d\mu(g)=\int\frac{\Phi(g)}{\mathrm{av}(g)}\mathrm{av}(g)\,
d\mu(g)=\int\Phi\,d\mu .
\]
Apply this to $\mu=\rho$ and to $\mu=\delta_s*\rho$: since $\delta_s*\gfhet l=\gfhet l*\delta_s$ (Lemma~\ref{p5:gf:V9:Q:eta}(b)) and $\pVtwgm$ is left invariant,
$\gfhet l*\delta_s*\rho=\delta_s*\pVtwgm=\pVtwgm$. So $\int\Phi\,d(\delta_s*\rho)=\int\Phi\,d\rho$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace centres on a floor]\label{p5:gf:V9:OF:centre}
Let $a<\varrho$, $g$ near at $a+1$, $n_0\in N_a$, $\nu_0\in\sfU_{<a}$ and $y\in G$ with $g^{-1}\nu_0n_0y\in\gfhP$. There are $t\in R^{(a+1)}\cap G^{(a)}$ and
$\nu\in\sfU_{<a+1}$ such that $t\nu g$ has size $1$ and, for every $n\in N_a$ with $ny\in\gfhB_a(g)$, some $v\equiv_a(tn_0(tn)^{-1}-1)e^*_a$ has $M^{-1}v$ of
size $17$.
\end{lemma}

\begin{proof}
Let $\xi\in R^{(a+1)}\subset R^{(a)}$ with $\xi g\in K_{\mathrm{box}}$; write $\xi=t\nu$ with $t\in G^{(a)}$, $\nu\in\sfU_{<a}$ (\ref{p5:B2b:T4}). Then $t=\xi\nu^{-1}\in
R^{(a+1)}$ (C2), $\nu\in\sfU_{<a+1}$, and $g':=t\nu g\in K_{\mathrm{box}}$ has size $1$. Let $n\in N_a$ and $\mu\in\sfU_{<a}$ with $g^{-1}\mu ny\in\gfhP$; put
$\delta=nn_0^{-1}\in N_a$ and $n'=t\delta t^{-1}=tn(tn_0)^{-1}$, which lies in $N_a$ ($N_a$ is normal in $R^{(a+1)}\cap G^{(a)}$, \ref{p5:B2b:T1}). Let
$y'=t\nu\nu_0n_0y$, so $g'^{-1}y'=g^{-1}\nu_0n_0y\in\gfhP$, and $\kappa=t\nu\mu\delta(\nu\nu_0)^{-1}\delta^{-1}t^{-1}\in\sfU_{<a}$ ($t,\delta\in G^{(a)}$ normalise
$\sfU_{<a}$). Then $\kappa n'y'=t\nu\mu ny$ and $g'^{-1}\kappa n'y'=g^{-1}\mu ny\in\gfhP$. Lemma~\ref{p5:gf:V9:DI:lift}(b) for $g'$, $y'$, $n'$ gives
$v\equiv_a(n'^{-1}-1)e^*_a$ with $M^{-1}v$ of size $17$, and $n'^{-1}=tn_0(tn)^{-1}$.
\end{proof}

For a pairing kernel $k$, $l\ge0$ and $g,y\in G$ put
\[
\gfhcm_l(g,y)=\gfhet l\{\nu:g^{-1}\nu y\in\gfhP\},\qquad\gfhcs_l(g,y)=\begin{cases}|C_{l+1}(k;g,y)|^2&\text{if }\gfhcm_l(g,y)>0,\\0&\text{otherwise,}\end{cases}
\]
both measurable in $(g,y)$ (Tonelli; $\gfhP$ is measurable), and the \emph{climbing constants} $\kappa_l=c_l$ for $l<\varrho$, $\kappa_\varrho=1$.

\begin{lemma}[\AnalysisTag{ANA}\enspace one floor up]\label{p5:gf:V9:OF:climb}
Let $k$ be a pairing kernel at floor $j$ with twist $d$, $j\le l\le\varrho$ and $g,y\in G$. Then
\[
\int\gfhcs_l(g,ny)\,d\eta_l(n)\le\kappa_l\int\gfhcs_{l+1}(\sigma g,\sigma y)\,d\theta_{l+1}(\sigma).
\]
\end{lemma}

\begin{proof}
By (C1), $\gfhcm_{l+1}(g,y)=\int\gfhcm_l(g,ny)\,d\eta_l(n)$. If this is $0$, then $\gfhcs_l(g,ny)=0$ for $\eta_l$-a.e.\ $n$ and the left side is $0$. Otherwise, for
$\sigma\in G^{(l+1)}$, $\gfhcm_{l+1}(\sigma g,\sigma y)=\gfhet{l+1}\{\nu:g^{-1}\sigma^{-1}\nu\sigma y\in\gfhP\}=\gfhcm_{l+1}(g,y)>0$ (Lemma~\ref{p5:gf:V9:Q:eta}(b)), so the
integrand on the right is $|C_{l+2}(k;\sigma g,\sigma y)|^2$ $\theta_{l+1}$-a.e., and it suffices to bound the left side by $\kappa_l\int|C_{l+2}(k;\sigma g,\sigma y)|^2
d\theta_{l+1}$.

\emph{Case $l<\varrho$.} Apply Proposition~\ref{p5:gf:V9:Q:parseval} with $a=l$, the pairing kernel $k$ at floor $l+1$, $x=g$, $\xi=M^{-1}$, $u=M$, $\varepsilon=0$, $C=1$,
$i=1$, $j=17$, $\Phi(n)=\gfhcs_l(g,ny)$ and $S=\{n\in N_l:ny\in\gfhB_l(g),\ g\text{ near at }l+1\}$. (i): for $s\in N_l\subset G^{(l)}\subset G^{(j)}$, $dsd^{-1}=s$
(\ref{p5:gf:V9:PK2}) and $\sigma(s^0)=0$. (ii): if $\Phi(n)\ne0$ then $\gfhcm_l(g,ny)>0$, so $g^{-1}\nu ny\in\gfhP$ for some $\nu\in\sfU_{<l}$ ($\gfhet l$ is carried by
$\sfU_{<l}$), i.e.\ $ny\in\gfhB_l(g)$; and $C_{l+1}(k;g,ny)\ne0$, so $g$ is near at $l+1$ (\ref{p5:gf:V9:PK4}); and $\Phi(n)\le|C_{l+1}(k;n^0g,ny)|^2$. (iii): for
$n_0\in S$ with $g^{-1}\nu_0n_0y\in\gfhP$, Lemma~\ref{p5:gf:V9:OF:centre} gives $t_0\in R^{(l+1)}\cap G^{(l)}$, $q\in\sfU_{<l+1}$ with $t_0qg$ of size $1$ and the lifts
$v$ with $M^{-1}v$ of size $17$ for every $n\in S$. The bound is $(\gfcpsi/|M^{-1}M|_A)^{k'}\gffm_l(M)\Lambda^{100n(1+17+31)}=c_l$ times the integral.

\emph{Case $l=\varrho$.} $\eta_\varrho=\delta_1$, and the left side is at most $|C_{\varrho+1}(k;g,y)|^2\le\gfpv_{\varrho+1}(k;g,y)^2$ (Lemma~\ref{p5:gf:V9:Q:pk}(a)). Floor
$\varrho+1$ has mass $\le1$: $\theta_{\varrho+1}=\mu_H$ and $\mu_H\{h:\sfU hy'\cap K_{\mathrm{box}}\ne\emptyset\}\le1$ for all $y'$ (\ref{p5:gf:V9:D4}, (C2)). Lemma~\ref{p5:gf:V9:OF:pivot}(b)
concludes.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace one frame]\label{p5:gf:V9:OF:moment}
Let $\pVtwgm$ be a Haar measure of $G$ and $k$ a pairing kernel at floor $j$ with twist $d$, and put $\|k\|^2=\iint|k(g,y)|^2\,d\theta_{\ge0}(g)\,d\theta_{\ge0}(y)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $j\le l\le\varrho$: $\displaystyle\int_{\gfhP}\int a_l(k;x;g)\,d\gfhth{l+1}(g)\,d\pVtwgm(x)\le\Bigl(\prod_{a<\varrho}c_a\Bigr)\|k\|^2$.
\item For $j\le\varrho$: $\displaystyle\int_{\gfhP}\gfWS_j(k;x)\,d\pVtwgm(x)\le n\Bigl(\prod_{l<\varrho}c_l\Bigr)\|k\|^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1.} For $j\le l\le\varrho+1$ there is an $s$-finite $\rho_l$ with $\pVtwgm=\gfhet l*\rho_l$ and
\begin{equation}\label{p5:gf:V9:OF:eq:factor}
\Bigl(\prod_{a<l}\kappa_a\Bigr)\iint\gfhcs_l(g,y)\,d\rho_l(y)\,d\gfhth{l+1}(g)\le\Bigl(\prod_{a<\varrho}c_a\Bigr)\|k\|^2 .
\end{equation}
Descending induction. For $l=\varrho+1$ take $\rho_{\varrho+1}=\theta_{\ge0}$: $\pVtwgm=\gfhet\varrho*\theta_{\ge0}=\gfhet{\varrho+1}*\theta_{\ge0}$
(Lemma~\ref{p5:gf:V9:Q:eta}(c)), $\gfhth{\varrho+2}=\theta_{\ge0}$, $\gfhcs_{\varrho+1}\le|C_{\varrho+2}(k;\cdot,\cdot)|^2=|k|^2$ (C2), and $\prod_{a\le\varrho}\kappa_a=
\prod_{a<\varrho}c_a$. For the step from $l+1$ to $l\ge j$ put $\rho_l=\eta_l*\rho_{l+1}$, so $\pVtwgm=\gfhet{l+1}*\rho_{l+1}=\gfhet l*\rho_l$ (C1). For fixed $g$, by
Lemma~\ref{p5:gf:V9:OF:climb} and Tonelli,
\[
\int\gfhcs_l(g,y)\,d\rho_l(y)=\iint\gfhcs_l(g,ny)\,d\eta_l(n)\,d\rho_{l+1}(y)\le\kappa_l\iint\gfhcs_{l+1}(\sigma g,\sigma y)\,d\rho_{l+1}(y)\,d\theta_{l+1}(\sigma).
\]
For $\sigma\in G^{(l+1)}$ the function $y\mapsto\gfhcs_{l+1}(\sigma g,y)$ is left invariant under $\sfU_{<l+1}$ ($\gfhcm_{l+1}$ by the right invariance of $\gfhet{l+1}$,
$|C_{l+2}|$ by Lemma~\ref{p5:gf:V9:Q:pk}(c)), so by Lemma~\ref{p5:gf:V9:OF:shift} the inner integral is $\int\gfhcs_{l+1}(\sigma g,y)\,d\rho_{l+1}(y)$. Integrating
over $g$ against $\gfhth{l+1}$ turns $\sigma g$ into a variable with law $\gfhth{l+2}$, and \eqref{p5:gf:V9:OF:eq:factor} at $l+1$ gives it at $l$.

\emph{Step 2.} Let $j\le l\le\varrho$ and $\rho_l$ as in Step 1. By Tonelli the left side of (a) is the $\gfhth{l+1}$-integral over $g$ of
$\int\one_{\gfhP}(x)a_l(k;x;g)\,d\pVtwgm(x)$. Fix $g$. By left invariance of $\pVtwgm$ and $\pVtwgm=\gfhet l*\rho_l$, and since $a_l(k;x;g)=\gfwt_l(g;x)|C_{l+1}(k;g,gx)|^2$ and $|C_{l+1}(k;g,\nu y)|=|C_{l+1}(k;g,y)|$
for $\nu\in\sfU_{<l}$ (Lemma~\ref{p5:gf:V9:Q:pk}(c)),
\begin{equation*}
\int\one_{\gfhP}(x)a_l(k;x;g)\,d\pVtwgm(x)\\=\int d\rho_l(y)\,|C_{l+1}(k;g,y)|^2\int\one_{\gfhP}(g^{-1}\nu y)\,\gfwt_l(g;g^{-1}\nu y)\,d\gfhet l(\nu).
\end{equation*}
The $\nu$-integral times $|C_{l+1}(k;g,y)|^2$ is at most $(\prod_{a<l}\kappa_a)\gfhcs_l(g,y)$: if $C_{l+1}(k;g,y)=0$ both sides vanish; if $\gfhcm_l(g,y)=0$ the
$\nu$-integrand vanishes $\gfhet l$-a.e.; otherwise $g$ is near at $l+1$ (\ref{p5:gf:V9:PK4}), hence at $l$, and Proposition~\ref{p5:gf:V9:DI:weight}(b) bounds the
$\nu$-integral by $\prod_{a<l}c_a=\prod_{a<l}\kappa_a$. Integrating over $y$ and $g$ and using \eqref{p5:gf:V9:OF:eq:factor} gives (a).

(b) By Lemma~\ref{p5:gf:V9:OF:wss}(d), $\gfWS_j=\sum_{l=j}^{\varrho}\int a_l\,d\gfhth{l+1}+\gfWS_{\varrho+1}$, and $\gfWS_{\varrho+1}=0$ ($S_n=0$). Integrate over
$\gfhP$ with (a); there are $\varrho+1-j\le n$ terms.
\end{proof}

\subsubsection*{The bound on one ball of positions}
\begin{lemma}[\AnalysisTag{ANA}\enspace left translation by $d$]\label{p5:gf:V9:OF:translate}
Let $j\le\varrho$, $p,q$ sequences of units, $d=d^{(j)}_{p,q}$, and $\Phi\ge0$ measurable on $G$. Then
\[
\int\Phi(dy)\,d\theta_{\ge0}(y)=\prod_{a<j}|p_a/q_a|_A^{\,k+2(\varrho-a)}\int\Phi\,d\theta_{\ge0}.
\]
\end{lemma}

\begin{proof}
Induction on $j$; $d^{(0)}=1$. Let $j<\varrho$, $r=p_j/q_j$ and $D_j=w_j(q_j)^{-1}w_j(p_j)$, which multiplies $e_j$ by $r$ and $e^*_j$ by $\bar r^{-1}$ and fixes the other
basis vectors; $d^{(j+1)}_{p,q}=d^{(j)}_{p,q}D_j$ (the $w_a$ for different $a$ commute), and $w_j(rc)=w_j(c)D_j$ for $c\in A^\times$ (compare on $e_j,e^*_j$). As
$w_j(c)$ commutes with $G^{(j+1)}$, $\theta_{\ge0}=\theta_{\ge j+1}*\zeta_j*\eta_j*\gfhth j=\zeta_j*\mu_j$ with $\mu_j=\theta_{\ge j+1}*\eta_j*\gfhth j$. Hence, substituting
$c=rc'$ ($dc=|r|_A\,dc'$, \ref{p5:gf:V9:Pl2}; non-units are negligible, \ref{p5:gf:V9:Pl3}),
\begin{align*}
\int\Phi(d^{(j+1)}y)\,d\theta_{\ge0}&=\int|c|_A^{\delta_j}\!\!\int\Phi(d^{(j)}D_jw_j(c)^{-1}y')\,d\mu_j\,dc
=|r|_A^{\delta_j+1}\!\int|c'|_A^{\delta_j}\!\!\int\Phi(d^{(j)}w_j(c')^{-1}y')\,d\mu_j\,dc'\\
&=|r|_A^{\delta_j+1}\!\int\Phi(d^{(j)}y)\,d\theta_{\ge0},
\end{align*}
and $\delta_j+1=k+2(\varrho-j)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace head densities]\label{p5:gf:V9:OF:density}
For sequences of units $p,q$ and $j\le\varrho$,
\[
D_j(p,q)^2\Bigl(\prod_{a<j}\gffm_a(p_a^{-1})\Bigr)^2\prod_{a<j}|p_a/q_a|_A^{\,k+2(\varrho-a)}=\bigl|(q_0\cdots q_{j-1})^{-1}\bigr|_A .
\]
\end{lemma}

\begin{proof}
Factor by factor, with $k+2(\varrho-a)=\delta_a+1$: $|p_aq_a|_A^{\delta_a}|p_a|_A^{-2\delta_a-1}|p_a/q_a|_A^{\delta_a+1}=|q_a|_A^{-1}$; $|\cdot|_A$ is multiplicative.
\end{proof}

\begin{theorem}[\AnalysisTag{ANA}\enspace one ball of positions]\label{p5:gf:V9:OF:ball}
Let $\pVtwgm$ be a Haar measure of $G$, $W$ a cut Bessel function, $j\le\varrho$, $p$ a sequence of units, $q$ a head of length $j$ for $\Gamma$, $\Gamma'$ a gauge for the
same place datum, $S$ a subset of the positions of size $1$ for $\Gamma'$, $e\in[0,\infty]$, and $f\colon G\to[0,\infty]$ with $f(x)^2\le e^2\gfWP_j(x)$ for $x\in S$
($\gfWP_j$ formed with $\Gamma$, $p$, $q$, $W$). Then
\[
D_j(p,q)\int_Sf\,d\pVtwgm\le e\Bigl(\prod_{l<\varrho}\gffm_l(M)\Bigr)\gfcpsi^{\,k'\varrho}\,\Lambda^{1500000n^3}L_{\Gamma'}^{25000n^2}\,\Bigl(\iint|\langle W(y),W(y')\rangle|^2
d\theta_{\ge0}(y)\,d\theta_{\ge0}(y')\Bigr)\,\Lambda ,
\]
that is, $D_j(p,q)\int_Sf\,d\pVtwgm\le e\,\gfN(W)\,\Lambda^{1500000n^3+1}L_{\Gamma'}^{25000n^2}$. (If $f$ is not measurable, $\int_S f$ is the lower integral.)
\end{theorem}

\begin{proof}
Write $N_W$ for the double integral, $P'$ for the positions of size $1$ for $\Gamma'$, $c'_l$ for the floor constants of $\Gamma'$, $V'=\prod_{l<\varrho}c'_l$,
$D=(\prod_{a<j}\gffm_a(p_a^{-1}))^2$, $J=\prod_{a<j}|p_a/q_a|_A^{k+2(\varrho-a)}$ and $d=d^{(j)}_{p,q}$. The kernels $k_1$ and $k_d$ are pairing kernels at floors $0$ and $j$
with twists $1$ and $d$ (Lemma~\ref{p5:gf:V9:GA:pairing}). The function $u=(e^2\gfWP_j)^{1/2}$ is measurable (Lemma~\ref{p5:gf:V9:OF:wss}(a), Tonelli) and $f\le u$ on
$S\subset P'$; by Cauchy--Schwarz, as $u^2=\bigl(e^2D\Lambda^{3\cdot10^6n^3}\gfWS_0(k_1;\cdot)\bigr)\gfWS_j(k_d;\cdot)$,
\[
\Bigl(\int_Sf\,d\pVtwgm\Bigr)^2\le\Bigl(\int_{P'}u\,d\pVtwgm\Bigr)^2\le e^2D\Lambda^{3\cdot10^6n^3}E_1E_2,\qquad E_1=\int_{P'}\gfWS_0(k_1;x)\,d\pVtwgm,\ E_2=\int_{P'}\gfWS_j(k_d;x)\,d\pVtwgm .
\]
By Proposition~\ref{p5:gf:V9:OF:moment}(b) for $\Gamma'$: $E_1\le nV'N_W$, and $E_2\le nV'\iint|\langle W(g),W(dy)\rangle|^2\,d\theta_{\ge0}(y)\,d\theta_{\ge0}(g)=nV'JN_W$ by
Lemma~\ref{p5:gf:V9:OF:translate} for each $g$. By Lemma~\ref{p5:gf:V9:OF:density}, $D_j(p,q)^2DJ=|(q_0\cdots q_{j-1})^{-1}|_A\le\Lambda\le\Lambda^2$, as
$(q_0\cdots q_{j-1})^{-1}$ is a unit of size $1$ (\ref{p5:gf:V9:G11}). Let $C_0=\prod_{l<\varrho}\gffm_l(M)\cdot\gfcpsi^{k'\varrho}$, so $V'=C_0L_{\Gamma'}^{4900n\varrho}$; since
$n\le2^n\le L_{\Gamma'}^n$ and $n+4900n\varrho\le25000n^2$, $nV'\le C_0L_{\Gamma'}^{25000n^2}$. Altogether
$D_j(p,q)^2(\int_Sf)^2\le\Lambda^2e^2\Lambda^{3\cdot10^6n^3}C_0^2L_{\Gamma'}^{50000n^2}N_W^2$; take square roots. Finally $C_0N_W=\gfN(W)$.
\end{proof}
\subsection{Sizes along two points; far positions have deep vectors}\label{p5:gf:V9:ss:fardeep}

In this subsection a place datum and a size filtration (Definition~\ref{p5:gf:V9:def:sizes}) are fixed; from
Lemma~\ref{p5:gf:V9:FD:inverse} on, a gauge. The aim is Proposition~\ref{p5:gf:V9:FD:far}: if every frame vector is
\emph{shallow} at a pair of points $x$, $xy$ (each $\gfSt_a(x;y)$ contains a unit with small inverse), then the position $y$ is
close to $1$, modulo the level. Its contrapositive is the source of the deep vectors on remote shells. Below the head, shallow
vectors are supplied by the head itself (Lemma~\ref{p5:gf:V9:FD:headshallow}). The method is linear algebra along the
isotropic frame: lengths at two points are compared on the successive quotients $Y^{(l)}$, and over a head the sizes of the
points are bounded by Cramer's rule.

\subsubsection*{The size calculus}

\begin{lemma}[\NumberTag{LIN}]\label{p5:gf:V9:FD:calc}
Let $v,w$ be vectors and $X,X'$ square matrices (indexed by the basis of $V$).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $v,w$ have size $i$, then $v-w$ has size $i+1$; if $c\in\gfsz i$ and $v$ has size $j$, then $cv$ has size $i+j$.
\item If $X$ has size $i$ and $v$ size $j$, then $Xv$ has size $i+j+1$; if $X'$ has size $j$, $XX'$ has size $i+j+1$.
\item If $v,w$ have sizes $i,j$, then $h(v,w)\in\gfsz{i+j+3}$.
\item Let $r\in A^\times$, $\bar r=r$, $r\in\gfsz1$. If $v$ and $r^{-1}(v-v')$ have size $i$, and $w$ and $r^{-1}(w-w')$ have size $j$,
then $r^{-1}(h(v',w')-h(v,w))\in\gfsz{i+j+6}$.
\item If $x\in G$ has size $i$, then $x^{-1}$ has size $i+4$.
\item If $Z$ is a $j\times j$ matrix of size $7$ and $j\le\varrho$, then $\det Z\in\gfsz{8j}$. If $Z$ is a $(j+1)\times(j+1)$ matrix,
$j\le\varrho$, whose last row has size $9$ and whose other rows have size $7$, then $\det Z\in\gfsz{9(j+1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Recall $r=\dim V\ge2$. (a) $v-w=v+(-w)$ is a sum of two terms of size $i$ (\ref{p5:gf:V9:Sz3}, \ref{p5:gf:V9:Sz2});
\ref{p5:gf:V9:Sz1}. (b) Each entry is a sum of $r$ products of size $i+j$ (\ref{p5:gf:V9:Sz1}, \ref{p5:gf:V9:Sz2}). (c)
$h(v,w)=\bar v^{\mathsf T}(\mathbf Gw)$; $\mathbf Gw$ has size $j+2$ by (b) and \ref{p5:gf:V9:Sz5}, $\bar v$ has size $i$
(\ref{p5:gf:V9:Sz3}), and (b) again gives $i+j+3$. (d) $v'=v-r\cdot r^{-1}(v-v')$ has size $i+2$ and similarly $w'$ size $j+2$.
Write $r^{-1}(h(v',w')-h(v,w))=-h(v',r^{-1}(w-w'))-h(r^{-1}(v-v'),w)$ (using $\overline{r^{-1}}=r^{-1}$); by (c) the two terms have
sizes $(i+2)+j+3$ and $i+j+3$, so the difference has size $i+j+6$. (e) $x^*\mathbf Gx=\mathbf G$ gives
$x^{-1}=\mathbf G^{-1}x^*\mathbf G$; by \ref{p5:gf:V9:Sz3}, \ref{p5:gf:V9:Sz5} and (b) twice its size is $1+(i+1+1)+1=i+4$. (f) Induction
on $j$ with the Laplace expansion along the first row: $\det Z=\sum_b\pm Z_{0b}\det Z^{(0b)}$ is a sum of $j\le\varrho+1\le r+1$ terms
of size $7+8(j-1)$, hence of size $8j$. For the second claim expand along the last row: $j+1$ terms of size $9+8j$, so size
$9+8j+1\le9(j+1)$ (for $j=0$ the determinant is the single entry, of size $9$).
\end{proof}

\subsubsection*{Leading minors and heads}
For $\gamma\in G$ let $Z(\gamma)=(h(f_a,\gamma f_b))_{a,b\le\varrho}$ be the frame Gram matrix (\ref{p5:B2b:T3}), and
$\mathrm{lm}_l(Z)$ its leading principal minor of order $l$ ($\mathrm{lm}_0=1$).

\begin{lemma}[\NumberTag{LIN}\enspace leading minors]\label{p5:gf:V9:FD:minors}
\textup{(a)} If $\xi,\xi'\in R^{(l)}$ and $l'\le l$, $l'\le n$, then $\mathrm{lm}_{l'}(Z(\xi^{-1}\gamma\xi'))=\mathrm{lm}_{l'}(Z(\gamma))$.
\textup{(b)} If $l\le j\le\varrho$, then $\mathrm{lm}_l(Z(w^{(j)}_p))=p_0\cdots p_{l-1}$.
\textup{(c)} Let $K_{\mathrm{box}}$ consist of elements of size $1$. If $y$ and $\gamma^{-1}y$ are near at $l$, then
$\mathrm{lm}_{l'}(Z(\gamma))\in\gfsz{9n}$ for all $l'\le\min(l,n)$.
\end{lemma}

\begin{proof}
(a) $Z(\xi^{-1}\gamma\xi')_{ab}=h(\xi f_a,\gamma\xi'f_b)$. For $a,b<l$, $\xi f_a=f_a+\sum_{c<a}\lambda_{ac}f_c$ and
$\xi'f_b=f_b+\sum_{c<b}\lambda'_{bc}f_c$, so the leading block of order $l'$ is $U^*Z(\gamma)_{l'}U'$ with $U,U'$ unitriangular; take
determinants. (b) $w^{(j)}_pe_b=p_be^*_b$ for $b<j$, so $h(e_a,w^{(j)}_pe_b)=p_b\delta_{ab}$ for $a,b<j$: the leading block of order
$l$ is $\mathrm{diag}(p_0,\dots,p_{l-1})$. (c) Choose $\xi,\xi'\in R^{(l)}$ with $\xi y,\xi'\gamma^{-1}y\in K_{\mathrm{box}}$ and put
$X=(\xi y)(\xi'\gamma^{-1}y)^{-1}=\xi\gamma\xi'^{-1}$, of size $1+5+1=7$ (Lemma~\ref{p5:gf:V9:FD:calc}(b),(e)). By (a),
$\mathrm{lm}_{l'}(Z(\gamma))=\mathrm{lm}_{l'}(Z(X))$. For $a<\varrho$, $h(e_a,Xf_b)$ is the $e^*_a$-coordinate of $Xf_b$, an entry of $X$
(size $7$); the row of $f_\varrho=z$ is $h(z,Xf_b)$, an entry of $\mathbf GX$, of size $9$. Lemma~\ref{p5:gf:V9:FD:calc}(f) gives size
$9l'\le9n$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Cramer's rule over a head]\label{p5:gf:V9:FD:headsize}
Assume $K_{\mathrm{box}}$ consists of elements of size $1$. Let $j\le\varrho$, $a<j$, let $s,\eta\in R^{(j)}$ with $sy\in K_{\mathrm{box}}$ and
$\eta w_p^{-1}y\in K_{\mathrm{box}}$ ($w_p=w^{(j)}_p$), and let $p$ be a head of length $j$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(p_0\cdots p_a)\,s_{i,e^*_a}\in\gfsz{8\varrho}$ for every row index $i$, and $p_0\cdots p_{l-1}\in\gfsz{9n}$ for $l\le j$;
\item the vector $se^*_a$ has size $8\varrho+1$; $p_a$, $p_a^{-1}$ and the entries of $se^*_a$ lie in $\gfsz{10n}$;
\item if moreover $s\in\sfU_{<j}$, then $y$ has size $60n^2$ and $w_p^{-1}y$ has size $99n^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathcal Z$ be the $(a+1)\times(a+1)$ block of $X=sw_p\eta^{-1}=(sy)(\eta w_p^{-1}y)^{-1}$ with rows $e^*_0,\dots,e^*_{a-1},i$ and
columns $e_0,\dots,e_a$; it has size $7$. Since $\eta^{-1}\in R^{(j)}$, $\eta^{-1}e_d=\sum_{e\le d}C_{ed}e_e$ with $C$ unitriangular, so
$\mathcal Z=LC$ where $L$ is the corresponding block of $sw_p$: $L_{be}=p_e\,s_{R(b),e^*_e}$ ($sw_pe_e=p_ese^*_e$; $R(b)=e^*_b$ for $b<a$,
$R(a)=i$). For $b<a$ and $e\ge b$, the $e^*_b$-coordinate of $se^*_e$ is $h(e_b,se^*_e)=h(s^{-1}e_b,e^*_e)=\delta_{be}$, because
$s^{-1}e_b-e_b\in\langle e_c:c<b\rangle$ and $h(e_c,e^*_e)=0$ for $c<b\le e$. So $L$ is lower triangular with diagonal
$p_0,\dots,p_{a-1},p_as_{i,e^*_a}$, and $\det\mathcal Z=(p_0\cdots p_a)s_{i,e^*_a}$, of size $8(a+1)\le8\varrho$ by
Lemma~\ref{p5:gf:V9:FD:calc}(f). For the second claim, $y$ and $w_p^{-1}y$ are near at $j$, and $p_0\cdots p_{l-1}=\mathrm{lm}_l(Z(w_p))$
(Lemma~\ref{p5:gf:V9:FD:minors}(b)) has size $9n$ by Lemma~\ref{p5:gf:V9:FD:minors}(c) with $\gamma=w_p$.
(b) $s_{i,e^*_a}=(p_0\cdots p_a)^{-1}\cdot(p_0\cdots p_a)s_{i,e^*_a}$ with $(p_0\cdots p_a)^{-1}\in\gfsz1$ (head, $a+1\le j$): size
$8\varrho+1\le10n$. With $P_l=p_0\cdots p_{l-1}$: $p_a=P_a^{-1}P_{a+1}$ and $p_a^{-1}=P_{a+1}^{-1}P_a$ have size $1+9n\le10n$.
(c) First, $s^{-1}$ has size $(4d'+12)j+5$ with $d'=10n+1$, by Lemma~\ref{p5:gf:V9:FD:inverse} below (its hypothesis holds by (b)).
Then $y=s^{-1}(sy)$ has size $(40n+16)j+7\le(40n+16)(n-1)+7\le60n^2$. The matrix $w_p^{-1}$ has entries $0$, $1$, $\bar p_a$, $p_a^{-1}$
(Lemma~\ref{p5:gf:V9:GA:measures}(c)), of size $10n$, so $w_p^{-1}y$ has size $10n+60n^2+1\le99n^2$.
\end{proof}

\subsubsection*{Comparing lengths at two points}
Fix $r\in A^\times$ with $\bar r=r$ and $r\in\gfsz1$, and points $y,y'\in G$. For $l\le\varrho$ and $t\in\N_0$ we say that the
\emph{lengths at $y,y'$ differ by at most $t$ on $Y^{(l)}$ modulo $r$} if for every $i$ and every $\omega$ orthogonal below $l$ such
that $y^{-1}\omega$ has size $i$, there is $\omega'\equiv_l\omega$ with $r^{-1}(y^{-1}\omega-y'^{-1}\omega')$ of size $i+t$. For $a<\varrho$
and $c\in\N_0$: $e_a$ has an \emph{induced length $\le c$ at $y$} if some $f\equiv_ae_a$ has $y^{-1}f$ of size $c$; and $e_a$ has a
\emph{short dual of size $c$ at $y,y'$ modulo $r$} if some $\zeta$, orthogonal below $a$ with $h(e_a,\zeta)=1$, has $y^{-1}\zeta$ of size
$c$, and some $\zeta'\equiv_a\zeta$ has $r^{-1}(y^{-1}\zeta-y'^{-1}\zeta')$ of size $c$.

\begin{lemma}[\NumberTag{LIN}\enspace one floor down]\label{p5:gf:V9:FD:down}
Let $a<\varrho$. Suppose $e_a$ has induced length $\le c$ at $y$ and at $y'$, and a short dual of size $c$ at $y,y'$ modulo $r$, and
that the lengths at $y,y'$ differ by at most $t$ on $Y^{(a+1)}$ modulo $r$. Then they differ by at most $t+4c+12$ on $Y^{(a)}$ modulo
$r$. Consequently, if for all $a<j$ ($j\le\varrho$) these hypotheses hold with the same $c$, and the lengths differ by at most $t$ on
$Y^{(j)}$, then they differ by at most $t+(4c+12)j$ on $Y^{(0)}=V$.
\end{lemma}

\begin{proof}
Let $f,f'\equiv_ae_a$ with $y^{-1}f$, $y'^{-1}f'$ of size $c$, and $\zeta,\zeta'$ the short dual. Let $\omega$ be orthogonal below $a$,
$y^{-1}\omega$ of size $i$. Put $\alpha=h(e_a,\omega)$. As $\omega$ is orthogonal below $a$ and $f-e_a\in\langle e_b:b<a\rangle$,
$\alpha=h(f,\omega)=h(y^{-1}f,y^{-1}\omega)\in\gfsz{c+i+3}$ (Lemma~\ref{p5:gf:V9:FD:calc}(c)). The vector $\omega_0=\omega-\alpha\zeta$ is
orthogonal below $a+1$, and $y^{-1}\omega_0$ has size $s_0=2c+i+4$. By hypothesis there is $\omega'_0\equiv_{a+1}\omega_0$ with
$r^{-1}(y^{-1}\omega_0-y'^{-1}\omega'_0)$ of size $s_1=s_0+t$. Let $\mu$ be the $e_a$-coefficient of $\omega_0'-\omega_0\in\langle e_b:b\le
a\rangle$. Since $\zeta'-\zeta\in\langle e_b:b<a\rangle$, $h(e_b,\zeta')=0$ for $b<a$, $h(e_a,\zeta')=1$, and $\omega_0$ is orthogonal below
$a+1$, we get $\mu=h(\zeta',\omega'_0)-h(\zeta,\omega_0)=h(y'^{-1}\zeta',y'^{-1}\omega'_0)-h(y^{-1}\zeta,y^{-1}\omega_0)$, so
$r^{-1}\mu\in\gfsz{c+s_1+6}$ by Lemma~\ref{p5:gf:V9:FD:calc}(d). Put $\omega'=\alpha\zeta'+\omega'_0-\mu f'$. Then
$\omega'\equiv_a\alpha\zeta+\omega_0+\mu e_a-\mu e_a=\omega$, and
\[
r^{-1}(y^{-1}\omega-y'^{-1}\omega')=r^{-1}(y^{-1}\omega_0-y'^{-1}\omega_0')+\alpha\,r^{-1}(y^{-1}\zeta-y'^{-1}\zeta')+(r^{-1}\mu)\,y'^{-1}f',
\]
a sum of three vectors of sizes $s_1$, $2c+i+3$ and $2c+s_1+6$, hence of size $2c+s_1+7=i+t+4c+11$ (\ref{p5:gf:V9:Sz2}, $r\ge2$).
The second statement follows by descending induction from $Y^{(j)}$ to $Y^{(0)}$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}]\label{p5:gf:V9:FD:whole}
\textup{(a)} If the lengths at $y$ and $yx$ differ by at most $t$ on $V$ modulo $r$, then $r^{-1}(x-1)$ has size $t+4$.
\textup{(b)} If $y$ is near at $j$ and $a<j$, $a<\varrho$, then (with $K_{\mathrm{box}}$ of size $1$) $e_a$ has induced length $\le5$ at
$y$, and some $\zeta$ orthogonal below $a$ with $h(e_a,\zeta)=1$ has $y^{-1}\zeta$ of size $5$.
\end{lemma}

\begin{proof}
(a) On $Y^{(0)}=V$ a vector has only itself as lift. For a basis vector $u_k$, take $\omega=yu_k$ (so $y^{-1}\omega$ has size $0$): the
vector $r^{-1}(u_k-x^{-1}u_k)$ has size $t$. So $N=r^{-1}(x^{-1}-1)$ has size $t$. From $x=\mathbf G^{-1}(x^{-1})^*\mathbf G$ and
$\bar r=r$, $r^{-1}(x-1)=\mathbf G^{-1}N^*\mathbf G$, of size $1+(t+2)+1=t+4$. (b) Take $\xi\in R^{(j)}$ with $\xi y\in K_{\mathrm{box}}$;
$(\xi y)^{-1}$ has size $5$. The lift $f=\xi^{-1}e_a\equiv_ae_a$ has $y^{-1}f=(\xi y)^{-1}e_a$, a column of $(\xi y)^{-1}$. The vector
$\zeta=\xi^{-1}e^*_a$ satisfies $h(e_b,\zeta)=h(\xi e_b,e^*_a)=\delta_{ab}$ for $b\le a$ (as $\xi e_b-e_b\in\langle e_c:c<b\rangle$), and
$y^{-1}\zeta=(\xi y)^{-1}e^*_a$.
\end{proof}

\subsubsection*{Far positions}
From now on $\Gamma$ is a gauge; sizes are those of $\Gamma$.

\begin{lemma}[\NumberTag{LIN}\enspace inverse of a unipotent element]\label{p5:gf:V9:FD:inverse}
Let $j\le\varrho$ and $s\in R^{(j)}\cap\sfU_{<j}$ be such that the columns $se^*_a$, $a<j$, have size $d$. Then $s^{-1}$ has size
$(4(d+1)+12)j+5$.
\end{lemma}

\begin{proof}
Compare the points $1$ and $s^{-1}$ with $r=1$. On $Y^{(j)}$ the lengths differ by $0$: for $\omega$ orthogonal below $j$, the lift
$\omega'=s^{-1}\omega\equiv_j\omega$ (Lemma~\ref{p5:gf:V9:GA:measures}(a)) gives $\omega-(s^{-1})^{-1}\omega'=0$. For $a<j$: $e_a$ has
induced length $0$ at $1$ (lift $e_a$) and at $s^{-1}$ (lift $s^{-1}e_a\equiv_ae_a$, since $s^{-1}\in R^{(j)}$); $\zeta=\zeta'=e^*_a$ is a
short dual of size $d+1$ ($e^*_a-se^*_a$ has size $d+1$). Lemma~\ref{p5:gf:V9:FD:down} with $c=d+1$ and
Lemma~\ref{p5:gf:V9:FD:whole}(a) show that $s^{-1}-1$ has size $(4c+12)j+4$, so $s^{-1}$ has size $(4c+12)j+5$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace sizes of a pair of near points]\label{p5:gf:V9:FD:size}
Let $j\le\varrho$, $p$ a head of length $j$, and let $y$ and $w_p^{-1}y$ be near at $j$ ($w_p=w^{(j)}_p$). Then there is $\sigma\in
G^{(j)}$ such that $\sigma y$ has size $60n^2$ and $\sigma w_p^{-1}y$ has size $99n^2$.
\end{lemma}

\begin{proof}
Let $\xi\in R^{(j)}$ with $\xi y\in K_{\mathrm{box}}$ and write $\xi=\sigma\nu$ with $\sigma\in G^{(j)}$, $\nu\in\sfU_{<j}$
(\ref{p5:B2b:T4}). Put $s=\sigma\nu\sigma^{-1}\in\sfU_{<j}\cap R^{(j)}$; then $s(\sigma y)=\xi y\in K_{\mathrm{box}}$. As $\sigma$ commutes
with $w_p$ and lies in $R^{(j)}$, $w_p^{-1}(\sigma y)=\sigma w_p^{-1}y$ is near at $j$. Lemma~\ref{p5:gf:V9:FD:headsize}(c) for the point
$\sigma y$ (with \ref{p5:gf:V9:G8}) concludes.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace shallow vectors give short duals]\label{p5:gf:V9:FD:dual}
\textup{(a)} If $c\in A^\times\cap\gfSt_a(x;y)$ and $c^{-1}\in\gfsz1$, then $e_a$ has a short dual of size $5$ at $x,xy$ modulo $M$.
\textup{(b)} If $u,v\in\sfU$, $ux,vy\in K_{\mathrm{box}}$ and $M^{-1}(vy-ux)$ has size $2$, then the lengths at $x,y$ differ by at most $9$ on
$Y^{(\varrho)}$ modulo $M$.
\end{lemma}

\begin{proof}
(a) Let $\omega$ be stable at $x,xy$ with $h(e_a,\omega)=c$, with witness $\omega'$. By \ref{p5:gf:V9:G9}, $x^{-1}\omega$ and
$M^{-1}(x^{-1}\omega-(xy)^{-1}\omega')$ have size $1$. Then $\zeta=c^{-1}\omega$ (orthogonal below $a$, $h(e_a,\zeta)=1$) and
$\zeta'=c^{-1}\omega'\equiv_a\zeta$ give sizes $2\le5$. (b) For $\omega$ orthogonal below $\varrho$ take $\omega'=v^{-1}u\omega$, which is
$\equiv_\varrho\omega$ by Lemma~\ref{p5:gf:V9:GA:measures}(a) ($v^{-1}u\in\sfU=\sfU_{<\varrho}$, \ref{p5:B2b:T2}). Then
$M^{-1}(x^{-1}\omega-y^{-1}\omega')=(vy)^{-1}\cdot M^{-1}(vy-ux)\cdot x^{-1}\omega$, of size $(5+2+1)+i+1=i+9$ if $x^{-1}\omega$ has
size $i$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace shallow frames bound the position]\label{p5:gf:V9:FD:far}
\textup{(a)} Let $x,y\in G$, and suppose there are $u,v\in\sfU$ with $ux\in K_{\mathrm{box}}$, $vxy\in K_{\mathrm{box}}$ and $M^{-1}(vxy-ux)$ of
size $2$, and that for every $a<\varrho$ the set $\gfSt_a(x;y)$ contains a unit $c$ with $c^{-1}\in\gfsz1$. Then $M^{-1}(y-1)$ has size
$99n$.
\textup{(b)} Let $j\le\varrho$, let $\Gamma'$ be a second gauge, $p,q$ heads of length $j$ for $\Gamma'$, and if $j\ne0$ let
$M^{-1}\in\Gamma'_{(1)}$ and $\Gamma'_{(10n)}\subset\gfsz1$. Let $u,v$ be as in (a) (sizes for $\Gamma$), let $w_p^{-1}x$ and $w_q^{-1}xy$ be
near at $j$, and let $\gfSt_a(x;y)$ contain a unit with inverse in $\gfsz1$ for every $a$ with $j\le a<\varrho$. Then $M^{-1}(y-1)$ has
size $99n$.
\end{proposition}

\begin{proof}
(a) $x$ and $xy$ are near at $\varrho$ ($\sfU\subset R^{(\varrho)}$). By Lemma~\ref{p5:gf:V9:FD:whole}(b), for all $a<\varrho$, $e_a$ has
induced length $\le5$ at $x$ and at $xy$; by Lemma~\ref{p5:gf:V9:FD:dual}(a) it has a short dual of size $5$ at $x,xy$ modulo $M$; by
Lemma~\ref{p5:gf:V9:FD:dual}(b) (with the points $x$, $xy$) the lengths differ by at most $9$ on $Y^{(\varrho)}$ modulo $M$. Here
$\bar M=M$ and $M\in\gfsz1$ (\ref{p5:gf:V9:G5}). Lemma~\ref{p5:gf:V9:FD:down} with $c=5$ gives at most $9+32\varrho$ on $V$, and
Lemma~\ref{p5:gf:V9:FD:whole}(a) gives size $9+32\varrho+4\le99n$ for $M^{-1}(y-1)$.
(b) It suffices to supply the units for $a<j$ (then (a) applies). By Lemma~\ref{p5:gf:V9:FD:headshallow} (for $\Gamma'$; its hypotheses
hold since $ux$, $vxy\in K_{\mathrm{box}}$ make $x$, $xy$ near at $j$), $\gfSt_a(x;y)$ contains a unit $c$ with $c^{-1}\in\Gamma'_{(10n)}\subset
\gfsz1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace heads keep the first vectors shallow]\label{p5:gf:V9:FD:headshallow}
Let $j\le\varrho$, $p,q$ heads of length $j$, $M^{-1}\in\gfsz1$, let $x$, $xy$, $w_p^{-1}x$ and $w_q^{-1}xy$ be near at $j$, and $a<j$. Then
$\gfSt_a(x;y)$ contains a unit $c$ with $c^{-1}\in\gfsz{10n}$.
\end{lemma}

\begin{proof}
For $(z,r)=(x,p)$ and $(z,r)=(xy,q)$ choose $s\in R^{(j)}$ with $sz\in K_{\mathrm{box}}$; by Lemma~\ref{p5:gf:V9:FD:headsize}(b) (with
$\eta$ from the nearness of $w_r^{-1}z$), $se^*_a$ has size $8\varrho+1$, so $z^{-1}e^*_a=(sz)^{-1}(se^*_a)$ has size $5+(8\varrho+1)+1=
8\varrho+7$. By \ref{p5:gf:V9:G10} there is a unit $c$ with $c^{-1}\in\gfsz{8\varrho+9}$ such that $(cx^{-1}e^*_a,c(xy)^{-1}e^*_a)\in
\gfcl$; thus $\omega=ce^*_a$ is short from $x$ and $xy$, and it is orthogonal below $a$, hence stable, and $h(e_a,\omega)=c$. Finally
$8\varrho+9\le10n$.
\end{proof}
\subsection{Two frames: pairing kernels, separation and the gains}\label{p5:gf:V9:ss:gains}

In this subsection a place datum with a gauge $\Gamma$ is fixed, and $W$ is a cut Bessel function. We use the conventions
$R^{(l)}=\sfU$ for $l\ge\varrho+2$ (so ``near at $\varrho+2$'' means $\sfU y\cap K_{\mathrm{box}}\neq\emptyset$, and a point $y$ with
$W(y)\neq0$ is near at every $l$, since $\sfU\subset R^{(l)}$), $\theta_{<j}=\theta_{j-1}*\dots*\theta_0$ and
$\eta_{<j}=\eta_{j-1}*\dots*\eta_0$ ($\theta_{<0}=\eta_{<0}=\delta_1$), and $\theta_{[l,a]}=\theta_a*\dots*\theta_l$ for $l\le a$.
For $j\le\varrho$ and a position $x$ the \emph{cut inverse weight} is $\mathrm{iw}_j(y)=\gfwt_j(y;x)^{-1}$ if $y$ is near at $j$
and $0$ otherwise. We write $w=w^{(j)}_p$ and $d=d^{(j)}_{p,q}=(w^{(j)}_q)^{-1}w^{(j)}_p$.

\subsubsection*{Measures along the lower floors}

\begin{lemma}[\AnalysisTag{REP}]\label{p5:gf:V9:GA:measures}
\textup{(a)} Every $\nu\in\sfU_{<l}$ maps each vector orthogonal below $l$ to itself plus an element of
$\langle e_b:b<l\rangle$. For $\sigma\in G^{(l+1)}$ and $\nu\in\sfU_{<l}$ one has $\sigma\nu\sigma^{-1}\in\sfU_{<l}$ and
$\sigma(\sigma\nu\sigma^{-1})=\sigma(\nu)$, where $\sigma(\cdot)$ is the sum of the simple-root entries.
\textup{(b)} For $s\in G^{(j)}$, $\delta_s*\eta_{<j}*\delta_{s^{-1}}=\eta_{<j}$, and $\pVtwgm_{<j}=\eta_{<j}*\theta_{<j}$. In particular
$\eta_{j-1}*\dots*\eta_0=\eta_0*\dots*\eta_{j-1}$ (the order used in \S\ref{p5:B2b:ss:tower} and in Lemma~\ref{p5:gf:V9:DI:invweight}).
\textup{(c)} The diagonal element $d$ commutes with $G^{(j)}$; $w^{(j)}_p$ commutes with $G^{(j)}$ and $(w^{(j)}_p)^{-1}=w^{(j)}_{\bar p}$.
\textup{(d)} \emph{(Weyl invariance)} Assume $\pVtwgm$ is a Haar measure. If $\Phi\ge0$ is measurable on $G$ and
$\Phi(sy)=\Phi(y)$ for $s\in G^{(j)}$, then $\int\Phi(w^{-1}y)\,d\pVtwgm_{<j}(y)=\int\Phi\,d\pVtwgm_{<j}$.
\end{lemma}

\begin{proof}
(a) $\sfU_{<l}$ is generated by the $N_b$, $b<l$ (\ref{p5:B2b:T4}). An element $n_b(v,\beta)$ fixes $e_{b'}$, $e^*_{b'}$ for
$b'<b$ (it lies in $G^{(b)}$) and $e_b$, and maps $w\in V_{b+1}$ to $w-h(v,w)e_b$. A vector orthogonal below $l$ has no
$e^*_{b'}$-component for $b'<l$, so it is a combination of $e_{b'}$ ($b'<l$) and of a vector of $V_l\subset V_{b+1}$; hence
$n_b(v,\beta)$ changes it by a multiple of $e_b$, and the claim follows by composition. The group $G^{(l+1)}\subset G^{(l)}$
normalises $\sfU_{<l}$ (\ref{p5:B2b:T4}). The simple-root entries are $h(e^*_a,ue_{a+1})$ ($a<\varrho-1$) and $h(e^*_{\varrho-1},uz)$.
For $u\in\sfU_{<l}$ and $a\ge l$ the entry vanishes: $e_{a+1}$ (resp.\ $z$) is orthogonal below $l$, so by the first claim
$ue_{a+1}-e_{a+1}\in\langle e_b:b<l\rangle$, and $h(e^*_a,e_b)=0$ for $b<l\le a$, $h(e^*_a,e_{a+1})=0$. For $a<l$ the vectors
$e^*_a$ and $e_{a+1}$ (or $z$ if $a=\varrho-1$, in which case $l=\varrho$ and $\sigma\in H$) are fixed by $\sigma\in G^{(l+1)}$, so
$h(e^*_a,\sigma u\sigma^{-1}e_{a+1})=h(\sigma^{-1}e^*_a,u\sigma^{-1}e_{a+1})=h(e^*_a,ue_{a+1})$. Applying this to
$u=\nu$ and to $u=\sigma\nu\sigma^{-1}\in\sfU_{<l}$ gives the equality of the sums entry by entry.

(b) Let $s\in G^{(j)}$ and $b<j$. Then $s\in G^{(b+1)}$, which normalises $N_b$ and acts on its parameters by $(v,\beta)\mapsto
(sv,\beta)$ with $s|_{V_{b+1}}$ an isometry, of determinant of modulus one; so conjugation by $s$ preserves $\eta_b$ (proof of
Proposition~\ref{p5:B2b:prop:integration}(iii)), and hence preserves $\eta_{<j}$. For the second claim induct on $j$:
$\pVtwgm_{<j+1}=(\eta_j*\theta_j)*\eta_{<j}*\theta_{<j}$, and $\theta_j$ is carried by $G^{(j)}$, so $\theta_j*\eta_{<j}=\eta_{<j}*\theta_j$
by the first claim (integrate $\delta_s*\eta_{<j}=\eta_{<j}*\delta_s$ against $\theta_j(s)$); thus
$\pVtwgm_{<j+1}=\eta_j*\eta_{<j}*\theta_j*\theta_{<j}=\eta_{<j+1}*\theta_{<j+1}$. For the order: $\eta_j$ is carried by
$N_j\subset G^{(j)}$, so $\eta_j*\eta_{<j}=\eta_{<j}*\eta_j$ by the first claim, and induction on $j$ gives
$\eta_{<j+1}=\eta_0*\dots*\eta_{j-1}*\eta_j$.

(c) $d$ and $w^{(j)}_p$ act only on $\langle e_a,e^*_a:a<j\rangle$, which $G^{(j)}$ fixes pointwise, and are the identity on
its orthogonal complement $V_j$, which $G^{(j)}$ preserves; so they commute with $G^{(j)}$. The inverse of $w_a(c)$ maps
$e_a\mapsto\bar ce^*_a$ and $e^*_a\mapsto c^{-1}e_a$, i.e.\ $w_a(c)^{-1}=w_a(\bar c)$, and the factors $w_a$, $a<j$, commute.

(d) Put $\rho=\pVtwgm_{\ge j}$, so $\pVtwgm=\rho*\pVtwgm_{<j}$; $\rho$ is carried by $G^{(j)}$, right invariant under $G^{(j)}$
(Proposition~\ref{p5:B2b:prop:integration}(iii)), nonzero, and $\delta_{w^{-1}}*\rho=\rho*\delta_{w^{-1}}$ by (c). Since
$\pVtwgm$ is $\sigma$-finite, choose a measurable $f>0$ with $\int f\,d\pVtwgm<\infty$, and put $\mathrm{av}(y)=\int
f(zy)\,d\rho(z)\in(0,\infty]$; $\mathrm{av}(sy)=\mathrm{av}(y)$ for $s\in G^{(j)}$ by right invariance of $\rho$, and
$\mathrm{av}>0$ since $\rho\neq0$ and $f>0$. If $\nu$ is any $s$-finite measure with $\rho*\nu=\pVtwgm$, then
$\int\mathrm{av}\,d\nu=\int f\,d\pVtwgm<\infty$, so $\mathrm{av}<\infty$ $\nu$-a.e., and by Tonelli
\[
\int\frac{\Phi}{\mathrm{av}}f\,d\pVtwgm=\int\!\!\int\frac{\Phi(zy)}{\mathrm{av}(zy)}f(zy)\,d\rho(z)\,d\nu(y)
=\int\frac{\Phi(y)}{\mathrm{av}(y)}\mathrm{av}(y)\,d\nu(y)=\int\Phi\,d\nu,
\]
using $\Phi(zy)=\Phi(y)$ and $\mathrm{av}(zy)=\mathrm{av}(y)$ for $\rho$-a.e.\ $z\in G^{(j)}$. Both $\nu=\pVtwgm_{<j}$ and
$\nu=\delta_{w^{-1}}*\pVtwgm_{<j}$ qualify: $\rho*\delta_{w^{-1}}*\pVtwgm_{<j}=\delta_{w^{-1}}*\pVtwgm=\pVtwgm$ because a Haar measure of
the unimodular group $G$ is left invariant. So $\int\Phi\,d(\delta_{w^{-1}}*\pVtwgm_{<j})=\int\Phi\,d\pVtwgm_{<j}$, which is the claim.
\end{proof}

\subsubsection*{Pairing kernels and local finiteness}

\begin{lemma}[\AnalysisTag{ANA}\enspace floor masses bound the mass of near points]\label{p5:gf:V9:GA:E0}
Suppose that every floor $l\le\varrho$ has mass $\le V$. Then for every $l\ge0$ and every $y\in G$,
$\theta_{\ge l}\{\sigma:\sigma y\text{ near at }\varrho+2\}\le V^{\max(n-l,0)}$.
\end{lemma}

\begin{proof}
Descending induction on $l$. For $l\ge\varrho+2$, $\theta_{\ge l}=\delta_1$ and the mass is at most $1$. For $l=\varrho+1$,
$\theta_{\ge l}=\mu_H$ and $\{h:hy\text{ near at }\varrho+2\}=\{h:\sfU hy\cap K_{\mathrm{box}}\neq\emptyset\}$ has $\mu_H$-mass at most $1$
by \ref{p5:gf:V9:D4}. Let $l\le\varrho$. Since $\theta_{\ge l}=\theta_{\ge l+1}*\theta_l$,
\[
\theta_{\ge l}\{\sigma:\sigma y\text{ near at }\varrho+2\}=\int m(\sigma)\,d\theta_l(\sigma),\qquad
m(\sigma)=\theta_{\ge l+1}\{\tau:\tau\sigma y\text{ near at }\varrho+2\}.
\]
If $\tau\sigma y$ is near at $\varrho+2$ with $\tau\in G^{(l+1)}$ (where $\theta_{\ge l+1}$ is carried), then it is near at $l+1$,
and since $\tau\in G^{(l+1)}\subset R^{(l+1)}$, $\sigma y$ is near at $l+1$. So $m$ vanishes unless $\sigma y$ is near at $l+1$,
$m\le V^{n-l-1}$ by induction, and the $\theta_l$-mass of $\{\sigma:\sigma y\text{ near at }l+1\}$ is at most $V$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the kernels of a cut Bessel function]\label{p5:gf:V9:GA:pairing}
Let $j\le\varrho$ and let $p,q$ be sequences of units. Then $k_d(y,y')=\langle W(y),W(dy')\rangle$, $d=d^{(j)}_{p,q}$, is a pairing
kernel at floor $j$ with twist $d$ (Definition~\ref{p5:gf:V9:def:pairing}); in particular so is $k_1$ (take $p=q$). In
\ref{p5:gf:V9:PK3} one may take $B_l=\|W\|_\infty^2V^{\max(n-l,0)}$ with $V=\gfLam^{99\cdot13n}\vol(\gfsz{11})^{k'}<\infty$.
\end{lemma}

\begin{proof}
Measurability is clear ($W$ is measurable, multiplication is continuous). \ref{p5:gf:V9:PK2} is
Lemma~\ref{p5:gf:V9:GA:measures}(c).

\ref{p5:gf:V9:PK1}: let $\nu,\nu'\in\sfU_{<l}$; $\theta_{\ge l+1}$ is carried by $G^{(l+1)}$. For $\sigma\in G^{(l+1)}$,
$\sigma\nu y=(\sigma\nu\sigma^{-1})\sigma y$ with $\sigma\nu\sigma^{-1}\in\sfU_{<l}\subset\sfU$, so by the character law
$W(\sigma\nu y)=\psi_A(M^{-1}\sigma(\nu))W(\sigma y)$ (Lemma~\ref{p5:gf:V9:GA:measures}(a)). Similarly
$d\sigma\nu'y'=u'\,d\sigma y'$ with $u'=d(\sigma\nu'\sigma^{-1})d^{-1}$; conjugation by the diagonal element $d$ preserves $\sfU$ and
multiplies the simple-root entry in row $e^*_a$ by a factor depending only on $d$ and $a$, so (Lemma~\ref{p5:gf:V9:GA:measures}(a),
entry by entry) $\sigma(u')=\sigma(d\nu'd^{-1})$, and $W(d\sigma\nu'y')=\psi_A(M^{-1}\sigma(d\nu'd^{-1}))W(d\sigma y')$. As the inner
product is conjugate-linear in the first variable and $|\psi_A|=1$,
$k_d(\sigma\nu y,\sigma\nu'y')=\psi_A(M^{-1}(\sigma(d\nu'd^{-1})-\sigma(\nu)))\,k_d(\sigma y,\sigma y')$; integrate against
$\theta_{\ge l+1}$.

\ref{p5:gf:V9:PK3}: $|k_d|\le\|W\|_\infty^2$, and $k_d(\sigma y,\sigma y')\ne0$ forces $W(\sigma y)\neq0$, so $\sigma y$ is near at
$\varrho+2$. By Lemma~\ref{p5:gf:V9:Q:massone} every floor has mass at most $V$, and $V<\infty$ by \ref{p5:gf:V9:G2} and
\ref{p5:gf:V9:G12}; Lemma~\ref{p5:gf:V9:GA:E0} bounds the $\theta_{\ge l}$-mass of these $\sigma$ by $V^{\max(n-l,0)}$.

\ref{p5:gf:V9:PK4}: if $C_l(k_d;y,y')\ne0$ there is $\sigma\in G^{(l)}$ with $W(\sigma y)\ne0$; then $\sigma y$ is near at $l$, and
so is $y$, since $\sigma\in G^{(l)}\subset R^{(l)}$.
\end{proof}

\begin{corollary}[\AnalysisTag{ANA}\enspace (E0)]\label{p5:gf:V9:GA:E0cor}
If the place datum has a gauge, then \textup{(E0)} of Theorem~\ref{p5:B2b:thm:engine} holds with
$V_l=V^{\max(n-l,0)}$, $V=\gfLam^{99\cdot13n}\vol(\gfsz{11})^{k'}$.
\end{corollary}

\begin{proof}
Lemmas~\ref{p5:gf:V9:Q:massone} and~\ref{p5:gf:V9:GA:E0}.
\end{proof}

\subsubsection*{Separating the two frames}

\begin{theorem}[\AnalysisTag{ANA}\enspace separation]\label{p5:gf:V9:GA:separate}
Let $j\le\varrho$, let $p$ be a head of length $j$ for $\Gamma$, $x\in\gfpos$, and let $\pVtwgm$ be a Haar measure.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $B,B'\ge0$ be measurable, left invariant under $R^{(j)}$ and zero at the points that are not near at $j$, let $K\ge0$, and
let $f\ge0$ be measurable with
$f(y)^2\le K\,\frac{B(y)}{\gfwt_j(y;x)}\,\frac{B'(w^{-1}y)}{\gfwt_j(w^{-1}y;x)}$ whenever $f(y)\ne0$. Then
\[
\Bigl(\int f\,d\pVtwgm_{<j}\Bigr)^2\le K\Bigl(\prod_{a<j}\gffm_a(p_a^{-1})\cdot\gfLam^{10^6n^3}\Bigr)^2\int B\,d\theta_{<j}\int
B'\,d\theta_{<j}.
\]
\item Let $q$ be a sequence of units, $K\ge0$, and $f\ge0$ measurable with
\[
f(y)^2\le K\,\gfLam^{10^6n^3}\,\frac{S_j(k_1;x;y)}{\gfwt_j(y;x)}\,\frac{S_j(k_d;x;w^{-1}y)}{\gfwt_j(w^{-1}y;x)}\qquad\text{whenever }f(y)\ne0.
\]
Then $\bigl(\int f\,d\pVtwgm_{<j}\bigr)^2\le K\,\gfWP_j(x)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Put $D=\prod_{a<j}\gffm_a(p_a^{-1})\gfLam^{10^6n^3}$. Where $f(y)\ne0$, $B(y)\ne0\ne B'(w^{-1}y)$, so $y$ and $w^{-1}y$ are near at
$j$, and $B(y)/\gfwt_j(y;x)=B(y)\mathrm{iw}_j(y)$, $B'(w^{-1}y)/\gfwt_j(w^{-1}y;x)=B'(w^{-1}y)\mathrm{iw}_j(w^{-1}y)$. Hence, crossing the
weights,
\[
f(y)^2\le\bigl[B'(w^{-1}y)\,\mathrm{iw}_j(y)\bigr]\cdot\bigl[K\,B(y)\,\mathrm{iw}_j(w^{-1}y)\bigr]\quad\text{for all }y,
\]
and the Cauchy--Schwarz inequality gives $(\int f\,d\pVtwgm_{<j})^2\le I_1\cdot KI_2$ with $I_1=\int B'(w^{-1}y)\mathrm{iw}_j(y)\,
d\pVtwgm_{<j}$, $I_2=\int B(y)\mathrm{iw}_j(w^{-1}y)\,d\pVtwgm_{<j}$.
For $I_1$ put $\Phi(y)=B'(y)\mathrm{iw}_j(wy)$. For $s\in G^{(j)}$: $B'(sy)=B'(y)$ ($G^{(j)}\subset R^{(j)}$), and $\mathrm{iw}_j(wsy)=
\mathrm{iw}_j(swy)=\mathrm{iw}_j(wy)$ by Lemma~\ref{p5:gf:V9:GA:measures}(c), Lemma~\ref{p5:gf:V9:lem:depthinv}(a) and the invariance of
nearness at $j$ under $R^{(j)}$. So Lemma~\ref{p5:gf:V9:GA:measures}(d) and (b) give
$I_1=\int\Phi\,d\pVtwgm_{<j}=\int B'(y)\mathrm{iw}_j(w_py)\,d(\eta_{<j}*\theta_{<j})(y)\le D\int B'\,d\theta_{<j}$ by
Lemma~\ref{p5:gf:V9:DI:invweight} (with $b=j$, $\Phi=B'$, $\rho=\theta_{<j}$). For $I_2$, $w^{-1}=w^{(j)}_{\bar p}$
(Lemma~\ref{p5:gf:V9:GA:measures}(c)), $\bar p$ is a head of length $j$ (\ref{p5:gf:V9:Sz3}) and $\gffm_a(\bar p_a^{-1})=\gffm_a(p_a^{-1})$
(\ref{p5:gf:V9:Pl2}); Lemma~\ref{p5:gf:V9:DI:invweight} for $\bar p$ gives $I_2\le D\int B\,d\theta_{<j}$.

(b) By Lemma~\ref{p5:gf:V9:GA:pairing}, $k_1$ and $k_d$ are pairing kernels at floor $j$; by Lemma~\ref{p5:gf:V9:OF:wss} the
functions $S_j(k_1;x;\cdot)$ and $S_j(k_d;x;\cdot)$ are measurable, left invariant under $R^{(j)}$ and vanish at points not near at
$j$. Part (a) with $K\gfLam^{10^6n^3}$ in place of $K$ gives
$(\int f)^2\le K\gfLam^{3\cdot10^6n^3}(\prod_{a<j}\gffm_a(p_a^{-1}))^2\gfWS_j(k_1;x)\gfWS_j(k_d;x)$, and $\gfWS_j(k_1;x)\le\gfWS_0(k_1;x)$
(Lemma~\ref{p5:gf:V9:OF:wss}). This is $K\gfWP_j(x)$.
\end{proof}

\subsubsection*{The gain from a deep vector}
For a kernel $k$, a position $x$, $D\ge0$ and $a<\varrho$ put
$\mathrm{dm}_a(z)=|C_{a+1}(k;z,zx)|$ if $\gfdp_a(z;x)\ge D$ and $\mathrm{dm}_a(z)=0$ otherwise.

\begin{lemma}[\AnalysisTag{ANA}\enspace the cut at the first deep vector]\label{p5:gf:V9:GA:cut}
Let $k$ be a pairing kernel (at some floor), $y,x\in G$, $D\ge0$ and $l\ge0$. Assume that for every $\sigma\in G^{(l)}$ with
$k(\sigma y,\sigma yx)\ne0$ there is $a$ with $l\le a<\varrho$ and $\gfdp_a(\sigma y;x)\ge D$. Then
\[
\gfpv_l(k;y,yx)\le\sum_{l\le a<\varrho}\int\mathrm{dm}_a(\sigma y)\,d\theta_{[l,a]}(\sigma).
\]
\end{lemma}

\begin{proof}
Descending induction on $l$. If $l\ge\varrho$ the hypothesis says $k(\sigma y,\sigma yx)=0$ for all $\sigma\in G^{(l)}$; as
$C_{l+1}(k;\sigma y,\sigma yx)=\int k(\tau\sigma y,\tau\sigma yx)\,d\theta_{\ge l+1}(\tau)$ with $\tau\sigma\in G^{(l)}$ for
$\theta_{\ge l+1}$-a.e.\ $\tau$ and $\theta_l$-a.e.\ $\sigma$, the pivot vanishes. Let $l<\varrho$ and $\sigma\in G^{(l)}$ (where
$\theta_l$ is carried). If $\gfdp_l(\sigma y;x)\ge D$, then $|C_{l+1}(k;\sigma y,\sigma yx)|=\mathrm{dm}_l(\sigma y)$. Otherwise, for
$\tau\in G^{(l+1)}$ with $k(\tau\sigma y,\tau\sigma yx)\ne0$ the hypothesis (for $\tau\sigma\in G^{(l)}$) gives $a\ge l$ with
$\gfdp_a(\tau\sigma y;x)\ge D$; and $a\ne l$, because $\gfdp_l(\tau\sigma y;x)=\gfdp_l(\sigma y;x)<D$
(Lemma~\ref{p5:gf:V9:lem:depthinv}(a), $\tau\in G^{(l+1)}\subset R^{(l+1)}$). So the hypothesis holds at $l+1$ for the point
$\sigma y$, and by induction
$|C_{l+1}(k;\sigma y,\sigma yx)|\le\gfpv_{l+1}(k;\sigma y,\sigma yx)\le\sum_{l<a<\varrho}\int\mathrm{dm}_a(\tau\sigma y)\,
d\theta_{[l+1,a]}(\tau)$. In both cases $|C_{l+1}(k;\sigma y,\sigma yx)|$ is at most $\sum_{l\le a<\varrho}$ of the same
integrals (with $\int\mathrm{dm}_l(\tau\sigma y)\,d\theta_{[l+1,l]}:=\mathrm{dm}_l(\sigma y)$); integrating against $\theta_l$ and using
$\theta_{[l,a]}=\theta_{[l+1,a]}*\theta_l$ gives the claim.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace gain from a deep vector, one pivot]\label{p5:gf:V9:GA:pivotdeep}
Let $k$ be a pairing kernel, $x\in\gfpos$, $\varepsilon>0$, $l\le\varrho$, $y\in G$, and assume the hypothesis of
Lemma~\ref{p5:gf:V9:GA:cut} with $D=\varepsilon^{-1}$. Then
\[
\gfpv_l(k;y,yx)^2\le\varepsilon^{\tilde k}\,\gfLam^{10^6n^3}\,\frac{S_l(k;x;y)}{\gfwt_l(y;x)}.
\]
\end{proposition}

\begin{proof}
Fix $a$ with $l\le a<\varrho$. If $\mathrm{dm}_a(z)\ne0$, then $C_{a+1}(k;z,zx)\neq0$, so $z$ is near at $a+1$
(\ref{p5:gf:V9:PK4}), and $1\le(\varepsilon\gfdp_a(z;x))^{\tilde k}=\varepsilon^{\tilde k}\gfwt_a(z;x)/\gfwt_{a+1}(z;x)$. Hence
for all $z$
\[
\mathrm{dm}_a(z)^2\le\varepsilon^{\tilde k}\,\mathrm{iw}_{a+1}(z)\,a_a(k;x;z),\qquad a_a(k;x;z)=\gfwt_a(z;x)|C_{a+1}(k;z,zx)|^2.
\]
By Cauchy--Schwarz for $\theta_{[l,a]}$,
\[
\Bigl(\int\mathrm{dm}_a(\sigma y)\,d\theta_{[l,a]}\Bigr)^2\le\varepsilon^{\tilde k}\int\mathrm{iw}_{a+1}(\sigma y)\,d\theta_{[l,a]}(\sigma)
\cdot\int a_a(k;x;\sigma y)\,d\theta_{[l,a]}(\sigma)\le\varepsilon^{\tilde k}\gfLam^{10^4n\varrho}\frac{S_l(k;x;y)}{\gfwt_l(y;x)},
\]
by Lemma~\ref{p5:gf:V9:OF:invweight} (the first integral is at most $(\gfLam^{10^4n})^{a-l+1}\mathrm{iw}_l(y)\le
\gfLam^{10^4n\varrho}\gfwt_l(y;x)^{-1}$, since $a-l+1\le\varrho$) and Lemma~\ref{p5:gf:V9:OF:wss} (the second is at most
$S_l(k;x;y)$). Summing the at most $\varrho$ terms of Lemma~\ref{p5:gf:V9:GA:cut},
$\gfpv_l^2\le\varrho^2\varepsilon^{\tilde k}\gfLam^{10^4n\varrho}S_l/\gfwt_l$, and $\varrho^2\le\gfLam^{2\varrho}$,
$2\varrho+10^4n\varrho\le10^6n^3$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the majorant without and with a deep vector]\label{p5:gf:V9:GA:majfloor}
Let $j\le\varrho$, let $p$ be a head of length $j$ for $\Gamma$, $q$ a sequence of units, $x\in\gfpos$, $\pVtwgm$ a Haar measure, and
let floor $j$ have mass $\le V$. Then $\gfmaj_j(x)^2\le V^2\gfWP_j(x)$.
\end{proposition}

\begin{proof}
For a pairing kernel $k$ at floor $j$ and any $z$, Lemma~\ref{p5:gf:V9:OF:pivot} (Cauchy--Schwarz on floor $j$) and
Lemma~\ref{p5:gf:V9:OF:sqle} give $\gfpv_j(k;z,zx)^2\le V\int|C_{j+1}(k;\sigma z,\sigma zx)|^2d\theta_j(\sigma)\le
VS_j(k;x;z)/\gfwt_j(z;x)$. Apply this to $k_1$ at $z=y$ and to $k_d$ at $z=w^{-1}y$; the product of the two pivots, the integrand
of $\gfmaj_j(x)$, has square at most $V^2\gfLam^{10^6n^3}(S_j(k_1;x;y)/\gfwt_j(y;x))(S_j(k_d;x;w^{-1}y)/\gfwt_j(w^{-1}y;x))$, and
Theorem~\ref{p5:gf:V9:GA:separate}(b) with $K=V^2$ concludes.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace gain from a deep vector]\label{p5:gf:V9:GA:deep}
In the situation of Proposition~\ref{p5:gf:V9:GA:majfloor} let $V\ge1$ and $\sigma_0>0$, and assume that the position $x$ has a
deep vector of depth $\ge\sigma_0^{-1}$. Then $\gfmaj_j(x)^2\le\sigma_0^{\tilde k}V^2\gfWP_j(x)$.
\end{proposition}

\begin{proof}
Let $y$ be a point at which the integrand of $\gfmaj_j(x)$ is not zero. The second pivot is bounded as in the proof of
Proposition~\ref{p5:gf:V9:GA:majfloor}. Since it is not zero, there is $\tau\in G^{(j)}$ with $k_d(\tau w^{-1}y,\tau w^{-1}yx)\ne0$,
so $W(\tau w_p^{-1}y)\ne0$ and $W(d\tau w_p^{-1}yx)=W(\tau w_q^{-1}yx)\ne0$ ($w_p$ commutes with $\tau$,
Lemma~\ref{p5:gf:V9:GA:measures}(c)); hence $\tau w_p^{-1}y$ and $\tau w_q^{-1}yx$ are near at $j$, and so are $\rho w_p^{-1}y$ and
$\rho w_q^{-1}yx$ for every $\rho\in G^{(j)}$ ($\rho\tau^{-1}\in G^{(j)}\subset R^{(j)}$). Now let $\rho\in G^{(j)}$ with
$k_1(\rho y,\rho yx)\ne0$. Then $\rho y$ is active at $x$: $\langle W(\rho y),W(\rho yx)\rangle\ne0$, and $w_p^{-1}\rho y=\rho w_p^{-1}y$,
$w_q^{-1}\rho yx=\rho w_q^{-1}yx$ are near at $j$. By hypothesis some $a$ with $j\le a<\varrho$ has $\gfdp_a(\rho y;x)\ge\sigma_0^{-1}$.
Proposition~\ref{p5:gf:V9:GA:pivotdeep} ($l=j$, $\varepsilon=\sigma_0$) gives
$\gfpv_j(k_1;y,yx)^2\le\sigma_0^{\tilde k}\gfLam^{10^6n^3}S_j(k_1;x;y)/\gfwt_j(y;x)$. Multiplying the two bounds and using $V\le V^2$,
Theorem~\ref{p5:gf:V9:GA:separate}(b) with $K=\sigma_0^{\tilde k}V^2$ concludes.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace floor $0$ without head]\label{p5:gf:V9:GA:deepzero}
Let $p=q=\mathbf 1$ (all entries $1$) and $j=0$. Then $\gfmaj_0(x)=\gfpv_0(k_1;1,x)^2$. If $x\in\gfpos$, $\sigma_0>0$ and $x$ has a deep
vector of depth $\ge\sigma_0^{-1}$ (for $j=0$), then $\gfmaj_0(x)^2\le(\sigma_0^{\tilde k})^2\gfWP_0(x)$.
\end{proposition}

\begin{proof}
For $j=0$: $\pVtwgm_{<0}=\delta_1$, $w=d=1$, so $\gfmaj_0(x)=\gfpv_0(k_1;1,x)\gfpv_0(k_1;1,x)$. If $W$ vanishes identically all
quantities are $0$. Otherwise $K_{\mathrm{box}}\ne\emptyset$, and every point is near at $0$ ($R^{(0)}=G$), so $y$ is active iff
$\langle W(y),W(yx)\rangle\neq0$; the hypothesis of Lemma~\ref{p5:gf:V9:GA:cut} holds with $l=0$, the point $1$ and
$D=\sigma_0^{-1}$. Proposition~\ref{p5:gf:V9:GA:pivotdeep} gives $\gfpv_0(k_1;1,x)^2\le\sigma_0^{\tilde k}\gfLam^{10^6n^3}S_0(k_1;x;1)$
($\gfwt_0=1$). Since $\gfWS_0(k_1;x)=S_0(k_1;x;1)$, $\gfWP_0(x)=\gfLam^{3\cdot10^6n^3}S_0(k_1;x;1)^2$, and
$\gfmaj_0(x)^2=\gfpv_0^4\le\sigma_0^{2\tilde k}\gfLam^{2\cdot10^6n^3}S_0^2\le(\sigma_0^{\tilde k})^2\gfWP_0(x)$.
\end{proof}

\subsubsection*{The gain from a frequency}

\begin{proposition}[\AnalysisTag{ANA}\enspace frequency]\label{p5:gf:V9:GA:char}
Let $j\le\varrho$, $p$ a head of length $j$ for $\Gamma$, $q$ a sequence of units, $x\in\gfpos$, $\pVtwgm$ a Haar measure, $\xi\in A^\times$
and $\eta\in A$ with $\psi_A(\eta z)=\psi_A(\xi z)$ for all $z\in\gfsz{200n^2}$. For the weight $\omega(y)=\psi_A(\eta Z(y)_{jj})$,
\[
\gfLone_j(x;\omega)^2\le\Bigl(\frac{\gfcpsi}{|\xi|_A}\Bigr)^{k'}\gfWP_j(x).
\]
\end{proposition}

\begin{proof}
Write $o(\sigma)=\sigma^{-1}f_j$. Since $Z(\sigma\tau^{-1})_{jj}=h(f_j,\sigma\tau^{-1}f_j)=h(o(\sigma),o(\tau))$,
\[
\Phi_j(x,y;\omega)=\iint\psi_A\bigl(\eta\,h(o(\sigma),o(\tau))\bigr)f(\sigma)\overline{f'(\tau)}\,d\theta_j(\tau)\,d\theta_j(\sigma),
\]
$f(\sigma)=C_{j+1}(k_1;\sigma y,\sigma yx)$, $f'(\tau)=C_{j+1}(k_d;\tau w^{-1}y,\tau w^{-1}yx)$. Fix $y$ with $\Phi_j(x,y;\omega)\ne0$;
by Theorem~\ref{p5:gf:V9:GA:separate}(b) with $K=(\gfcpsi/|\xi|_A)^{k'}$ and Lemma~\ref{p5:gf:V9:OF:sqle} (applied at $y$ and at
$w^{-1}y$) it suffices to show
\begin{equation}\label{p5:gf:V9:eq:charpoint}
|\Phi_j(x,y;\omega)|^2\le\Bigl(\frac{\gfcpsi}{|\xi|_A}\Bigr)^{k'}\gfLam^{10^6n^3}\int|f|^2d\theta_j\int|f'|^2d\theta_j .
\end{equation}
There are $\sigma_1,\tau_1\in G^{(j)}$ with $f(\sigma_1)\ne0\ne f'(\tau_1)$; by \ref{p5:gf:V9:PK4}, $\sigma_1y$ and $\tau_1w^{-1}y$ are
near at $j+1$, so $y$ and $w^{-1}y$ are near at $j$. By Lemma~\ref{p5:gf:V9:FD:size} there is $t\in G^{(j)}$ such that $ty$ has size
$60n^2$ and $tw^{-1}y$ has size $99n^2$. By Lemma~\ref{p5:gf:V9:Q:support} (for $k_1$ at the point $y$ and for $k_d$ at the point
$w^{-1}y$, both with this $t$), for $\theta_j$-a.e.\ $\sigma$ with $f(\sigma)\ne0$ the vector $to(\sigma)$ has size $60n^2+6$, and for
$\theta_j$-a.e.\ $\tau$ with $f'(\tau)\ne0$ the vector $to(\tau)$ has size $99n^2+6$; let $S$ be the set of $\sigma$ with
$to(\sigma)$ of size $60n^2+6$. For such $\sigma,\tau$, $h(o(\sigma),o(\tau))=h(to(\sigma),to(\tau))=u^*\mathbf Gv$ with $u,v$ of
sizes $60n^2+6$, $99n^2+6$; $\mathbf Gv$ has size $99n^2+8$ and $u^*\mathbf Gv$ size $159n^2+15\le200n^2$
(\ref{p5:gf:V9:Sz1}--\ref{p5:gf:V9:Sz5}). So on the relevant set $\psi_A(\eta h)=\psi_A(\xi h)$, and with
\[
\mathcal G(v)=\int\psi_A\bigl(-\xi\,h(v,to(\tau))\bigr)f'(\tau)\,d\theta_j(\tau)
\]
we get $\Phi_j(x,y;\omega)=\int_Sf(\sigma)\overline{\mathcal G(to(\sigma))}\,d\theta_j(\sigma)$ (as $\overline{\psi_A(-c)}=\psi_A(c)$).
By Cauchy--Schwarz, $|\Phi_j|^2\le\int|f|^2d\theta_j\cdot\int_S|\mathcal G(to(\sigma))|^2d\theta_j(\sigma)$. Since $t\in G^{(j)}$ is an
isometry of $V_j$, $\sigma\mapsto to(\sigma)=(\sigma t^{-1})^{-1}f_j$ carries $\theta_j$ to $\mu_{Q_j}$
(Proposition~\ref{p5:B2b:prop:integration}(i),(ii)), so the last integral is $\int_{v\text{ of size }60n^2+6}|\mathcal G(v)|^2\,
d\mu_{Q_j}(v)$, which by Lemma~\ref{p5:gf:V9:Q:plancherel} (frequency $-\xi$, $|-\xi|_A=|\xi|_A$) is at most
$\gfLam^{99n(60n^2+12)}\gfLam^{99n(99n^2+12)}(\gfcpsi/|\xi|_A)^{k'}\int|f'|^2d\theta_j$ (the point $w^{-1}y$ has size $99n^2$ after $t$). As
$99n(159n^2+24)\le10^6n^3$, \eqref{p5:gf:V9:eq:charpoint} follows.
\end{proof}

\subsubsection*{The gain from two different heads}
Let $j=i+1\le\varrho$, so that the two Weyl elements differ in the last factor. For $c\in A$ and $\nu\in N_i$ let
$\mathrm{sp}(c,\nu)=c\,\nu^{-1}e^*_i$ (a point of the section $h(e_i,\cdot)=\bar c$ of the cone of $Y^{(i)}$; Lemma~\ref{p5:gf:V9:Q:section}).

\begin{lemma}[\AnalysisTag{ANA}\enspace the phase of the lifts]\label{p5:gf:V9:GA:phase}
Let $p,q$ be sequences of units, $\xi=M^{-1}(p_i^{-1}-q_i^{-1})$, $d=d^{(i+1)}_{p,q}$, $\nu\in N_i$ and $y,y'\in G$. Then
\[
C_{i+1}(k_d;\nu y,\nu y')=\int\psi_A\bigl(-\xi\,h(\mathrm{sp}(\bar p_i,\nu),\sigma^{-1}f_{i+1})\bigr)\,C_{i+2}(k_d;\sigma y,\sigma y')\,
d\theta_{i+1}(\sigma).
\]
\end{lemma}

\begin{proof}
Write $\nu=n_i(v,\beta)$. By Lemma~\ref{p5:gf:V9:Q:heiscorr} (with exponent $\varepsilon=1$ and $j=i+1$, so that the frequency there is
$M^{-1}(p_i/q_i-1)$), $C_{i+1}(k_d;\nu y,\nu y')=\int\psi_A(-M^{-1}(p_i/q_i-1)h(v,\sigma^{-1}f_{i+1}))C_{i+2}(k_d;\sigma y,\sigma y')\,
d\theta_{i+1}(\sigma)$. By Lemma~\ref{p5:gf:V9:Q:section}, $\mathrm{sp}(\bar p_i,\nu)=\bar p_i(e^*_i-v+\mu e_i)$ for some $\mu\in A$. For
$\sigma\in G^{(i+1)}$ the vector $\sigma^{-1}f_{i+1}$ is orthogonal to $e_i$ and $e^*_i$ (these are fixed by $\sigma$ and orthogonal
to $f_{i+1}$), so $h(\mathrm{sp}(\bar p_i,\nu),\sigma^{-1}f_{i+1})=-p_i\,h(v,\sigma^{-1}f_{i+1})$ ($h$ is conjugate-linear in the first
variable). Finally $-M^{-1}(p_i/q_i-1)=-\xi\cdot(-p_i)$, since $\xi p_i=M^{-1}(1-p_i/q_i)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Plancherel on a section]\label{p5:gf:V9:GA:sectionpl}
Let $p$ be a head of length $i+1\le\varrho$, $q$ a sequence of units, $\xi=M^{-1}(p_i^{-1}-q_i^{-1})\in A^\times$, $d=d^{(i+1)}_{p,q}$ and
$y,\,y'\in G$. Let $$E=\left\{\nu\in N_i:w^{(i+1)}_p\nu y\text{ near at }i+1\right\}.$$ Then, we have
\begin{multline*}
\int_E\Bigl|\int\psi_A\bigl(-\xi h(\mathrm{sp}(\bar p_i,\nu),\sigma^{-1}f_{i+1})\bigr)C_{i+2}(k_d;\sigma y,\sigma y')\,d\theta_{i+1}(\sigma)
\Bigr|^2d\eta_i(\nu)\\\le\Bigl(\frac{\gfcpsi}{|\xi|_A}\Bigr)^{k'}\gffm_i(p_i^{-1})\gfLam^{10^6n^3}\int|C_{i+2}(k_d;\sigma y,\sigma
y')|^2d\theta_{i+1}.
\end{multline*}
\end{lemma}

\begin{proof}
By Lemma~\ref{p5:gf:V9:GA:phase} the inner integral is $C_{i+1}(k_d;\nu y,\nu y')$, so the left side is
$\int\Phi\,d\eta_i$ with $\Phi(\nu)=\one_E(\nu)|C_{i+1}(k_d;\nu y,\nu y')|^2$. We apply Lemma~\ref{p5:gf:V9:Q:parseval} on $N_i$ to the
pairing kernel $k_d$ at floor $i+1$ (Lemma~\ref{p5:gf:V9:GA:pairing}), with exponent $\varepsilon=1$, constant $C=1$, frequency
$-\xi p_i$ and scale $u=p_i^{-1}$, and with the set $S$ of $\nu\in N_i$ such that $w^{(i+1)}_p\nu y$ and $\nu y$ are near at $i+1$.
Its hypotheses: (1) the twist: for $s\in N_i$, $\sigma(dsd^{-1})=(p_i/q_i)\sigma(s)$ (conjugation by the diagonal $d$ multiplies the
only nonzero simple-root entry of $s$, in row $e^*_i$, by $p_i/q_i$; Lemma~\ref{p5:gf:V9:Q:heiscorr}), so
$M^{-1}(\sigma(dsd^{-1})-\sigma(s))=M^{-1}(p_i/q_i-1)\sigma(s)=-\xi p_i\,\sigma(s)$. (2) If $\Phi(\nu)\ne0$, then $\nu\in E$ and
$C_{i+1}(k_d;\nu y,\nu y')\ne0$, so $\nu y$ is near at $i+1$ (\ref{p5:gf:V9:PK4}); thus $\nu\in S$. (3) The centring: for
$\nu\in S$, Lemma~\ref{p5:gf:V9:FD:size} (with the head $p$ of length $i+1$ and the point $w^{(i+1)}_p\nu y$) gives $t_\nu\in G^{(i+1)}$
with $t_\nu\nu y$ of size $99n^2$, and Lemma~\ref{p5:gf:V9:FD:headsize} gives $p_i\in\gfsz{10n}$. Fix $\nu_0\in S$ and take
$t=t_{\nu_0}$ (which lies in $R^{(i+1)}\cap G^{(i)}$) and the element $\nu_0\in\sfU_{<i+1}$; then $t\nu_0y$ has size $99n^2$. For
$\nu\in S$, both $t\nu_0y$ and $t_\nu\nu y$ have size $s_0=99n^2$, and $t,t_\nu\in G^{(i+1)}$ fix $e^*_i$, so the column at $e^*_i$
of $t\nu_0(t\nu)^{-1}-1$ equals that of $(t\nu_0y)(t_\nu\nu y)^{-1}-1$, which has size $2s_0+6$ (product of a matrix of size $s_0$
with the inverse of one of size $s_0$, the inverse having size $s_0+4$ since $\mathbf G^{-1}x^*\mathbf G$ is the inverse of an isometry;
\ref{p5:gf:V9:Sz1}--\ref{p5:gf:V9:Sz5}). Multiplied by $p_i=u^{-1}$ (size $10n$) it has size $\le999n^2$. Lemma~\ref{p5:gf:V9:Q:parseval}
then bounds $\int\Phi\,d\eta_i$ by
$(\gfcpsi/|(-\xi p_i)p_i^{-1}|_A)^{k'}\gffm_i(p_i^{-1})\gfLam^{100n(99n^2+999n^2+31)}\int|C_{i+2}|^2d\theta_{i+1}$, and
$100n(1098n^2+31)\le10^6n^3$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace separation with a pivot on a section]\label{p5:gf:V9:GA:sepsection}
Let $j=i+1\le\varrho$, $p$ a head of length $j$, $x\in\gfpos$, $\pVtwgm$ a Haar measure, $w=w^{(i+1)}_p$. Let $\varphi_1,\varphi_2,B\ge0$ be
measurable, with $\gfwt_i(\cdot;x)\varphi_1^2$ and $B$ left invariant under $R^{(i+1)}$, $\varphi_2$ left invariant under $G^{(i+1)}$, all
three vanishing at points not near at $i+1$, and $K\ge0$ such that for all $y$
\begin{equation}\label{p5:gf:V9:eq:section}
\int_{\{\nu\in N_i:w\nu y\text{ near at }i+1\}}\varphi_2(\nu y)^2\,d\eta_i(\nu)\le K\,\gffm_i(p_i^{-1})\gfLam^{10^6n^3}\frac{B(y)}{\gfwt_{i+1}(y;x)}.
\end{equation}
Then
\[
\Bigl(\int\varphi_1(y)\varphi_2(w^{-1}y)\,d\pVtwgm_{<i+1}\Bigr)^2\le K\Bigl(\prod_{a\le i}\gffm_a(p_a^{-1})\Bigr)^2\gfLam^{3\cdot10^6n^3}
\int\gfwt_i(\cdot;x)\varphi_1^2\,d\theta_{<i+1}\int B\,d\theta_{<i+1}.
\]
\end{lemma}

\begin{proof}
Put $r(y)=\gfwt_{i+1}(y;x)\mathrm{iw}_i(w^{(i)}_py)$ and $u(y)=\one[wy\text{ near at }i+1]\,r(y)\varphi_2(y)^2$.
\emph{Crossing.} We claim $(\varphi_1(y)\varphi_2(w^{-1}y))^2\le\gfwt_i(y;x)\varphi_1(y)^2\,\mathrm{iw}_{i+1}(w^{-1}y)\cdot u(w^{-1}y)$. If the left
side is not zero, $y$ and $w^{-1}y$ are near at $i+1$. Then $\mathrm{iw}_i(w^{(i)}_pw^{-1}y)=\gfwt_i(y;x)^{-1}$: indeed
$w^{(i)}_pw^{-1}=w_i(p_i)^{-1}\in G^{(i)}\subset R^{(i)}$, which preserves nearness at $i$ and $\gfwt_i$
(Lemma~\ref{p5:gf:V9:lem:depthinv}(a)), and $y$ is near at $i$. Also $\mathrm{iw}_{i+1}(w^{-1}y)=\gfwt_{i+1}(w^{-1}y;x)^{-1}$ and
$u(w^{-1}y)=\gfwt_{i+1}(w^{-1}y;x)\gfwt_i(y;x)^{-1}\varphi_2(w^{-1}y)^2$; the right side is then exactly the left side.
\emph{First factor.} As in Theorem~\ref{p5:gf:V9:GA:separate}(a), with $w^{-1}=w^{(i+1)}_{\bar p}$ and
Lemma~\ref{p5:gf:V9:DI:invweight} (for $b=i+1$, $\Phi=\gfwt_i\varphi_1^2$):
$\int\gfwt_i\varphi_1^2\,\mathrm{iw}_{i+1}(w^{-1}\cdot)\,d\pVtwgm_{<i+1}\le\prod_{a\le i}\gffm_a(p_a^{-1})\gfLam^{10^6n^3}\int\gfwt_i\varphi_1^2\,
d\theta_{<i+1}$.
\emph{Second factor.} $u$ is left invariant under $G^{(i+1)}$ (for $s\in G^{(i+1)}$: $ws=sw$, nearness at $i+1$ and $\gfwt_{i+1}$ are
$R^{(i+1)}$-invariant, $w^{(i)}_ps=sw^{(i)}_p$ and $\mathrm{iw}_i$ is $R^{(i)}$-invariant, $\varphi_2(sy)=\varphi_2(y)$), so by
Lemma~\ref{p5:gf:V9:GA:measures}(d),(b) and $\eta_{<i+1}=\eta_i*\eta_{<i}$,
\[
\int u(w^{-1}y)\,d\pVtwgm_{<i+1}=\int u\,d\pVtwgm_{<i+1}=\iint u(\nu y)\,d\eta_i(\nu)\,d(\eta_{<i}*\theta_{<i+1})(y).
\]
For $\nu\in N_i\subset G^{(i)}\cap\sfU_{<i+1}$ we have $r(\nu y)=r(y)$ ($\nu\in R^{(i+1)}$ and $w^{(i)}_p\nu=\nu w^{(i)}_p$ with $\nu\in R^{(i)}$),
so by \eqref{p5:gf:V9:eq:section} $\int u(\nu y)\,d\eta_i(\nu)\le K\gffm_i(p_i^{-1})\gfLam^{10^6n^3}B(y)\mathrm{iw}_i(w^{(i)}_py)$. Integrating
and applying Lemma~\ref{p5:gf:V9:DI:invweight} (head $p$ of length $i$, $b=i+1$, $\Phi=B$, $\rho=\theta_{<i+1}$),
$\int u(w^{-1}\cdot)\,d\pVtwgm_{<i+1}\le K\gffm_i(p_i^{-1})\gfLam^{10^6n^3}\prod_{a<i}\gffm_a(p_a^{-1})\gfLam^{10^6n^3}\int B\,d\theta_{<i+1}$.
Cauchy--Schwarz and the product of the two factors give the claim.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace two heads]\label{p5:gf:V9:GA:heads}
Let $j=i+1\le\varrho$, $p$ a head of length $j$ for $\Gamma$, $q$ a sequence of units, $x\in\gfpos$, $\pVtwgm$ a Haar measure, and
$\xi=M^{-1}(p_i^{-1}-q_i^{-1})\in A^\times$. Then $\gfLone_j(x;1)^2\le(\gfcpsi/|\xi|_A)^{k'}\gfWP_j(x)$.
\end{proposition}

\begin{proof}
At weight $1$ the inner double integral factorises:\linebreak
$\Phi_j(x,y;1)=C_j(k_1;y,yx)\overline{C_j(k_d;w^{-1}y,w^{-1}yx)}$ (\S\ref{p5:B2b:ss:forms}), so
$\gfLone_j(x;1)=\int\varphi_1(y)\varphi_2(w^{-1}y)\,d\pVtwgm_{<j}$ with $\varphi_1(y)=|C_{i+1}(k_1;y,yx)|$, $\varphi_2(y)=
|C_{i+1}(k_d;y,yx)|$. We apply Lemma~\ref{p5:gf:V9:GA:sepsection} with $K=(\gfcpsi/|\xi|_A)^{k'}$ and $B=S_{i+1}(k_d;x;\cdot)$. The
invariance and vanishing hypotheses: $\gfwt_i\varphi_1^2=a_i(k_1;x;\cdot)$ and $B$ are covered by Lemma~\ref{p5:gf:V9:OF:wss} ($k_1$ is a
pairing kernel at floor $i$); $\varphi_2$ is left invariant under $G^{(i+1)}$ (Lemma~\ref{p5:B2b:lem:corr}(b), with $R^{(i+1)}\cap
G^{(i+1)}=G^{(i+1)}$) and vanishes off points near at $i+1$ (\ref{p5:gf:V9:PK4}). Hypothesis \eqref{p5:gf:V9:eq:section}: for $\nu\in
N_i$, Lemma~\ref{p5:gf:V9:GA:phase} writes $\varphi_2(\nu y)$ as the modulus of the inner integral of
Lemma~\ref{p5:gf:V9:GA:sectionpl} (with $y'=yx$), which bounds the integral over the $\nu$ with $w\nu y$ near at $i+1$ by
$K\gffm_i(p_i^{-1})\gfLam^{10^6n^3}\int|C_{i+2}(k_d;\sigma y,\sigma yx)|^2d\theta_{i+1}(\sigma)$, and the last integral is at most
$S_{i+1}(k_d;x;y)/\gfwt_{i+1}(y;x)$ by Lemma~\ref{p5:gf:V9:OF:sqle}. The lemma gives
\[
\gfLone_j(x;1)^2\le K\Bigl(\prod_{a<j}\gffm_a(p_a^{-1})\Bigr)^2\gfLam^{3\cdot10^6n^3}\int a_i(k_1;x;\cdot)\,d\theta_{<i+1}\cdot\gfWS_{i+1}(k_d;x),
\]
and $\int a_i(k_1;x;\cdot)\,d\theta_{<i+1}\le\gfWS_i(k_1;x)\le\gfWS_0(k_1;x)$ (Lemma~\ref{p5:gf:V9:OF:wss}: $\gfWS_i=\int
a_i\,d\theta_{<i+1}+\gfWS_{i+1}$). This is $K\gfWP_j(x)$.
\end{proof}
\subsection{Shells and the sum over shells}\label{p5:gf:V9:ss:shells}

Throughout this subsection a place datum with a gauge $\Gamma$ is fixed, $\pVtwgm$ is a Haar measure of $G$ (at $\Sfin$ by
Propositions~\ref{p5:B2b:prop:integration}(iii) and~\ref{p5:B2b:prop:volK}; at $\C$ by
Proposition~\ref{p5:B2b:prop:Cmeasure}(b)), $W$ is a cut Bessel function, $j\le\varrho$, and $p,q$ are sequences of units.
All other gauges $\Gamma'$ below are gauges for the same place datum. Functions $f\ge0$ of the position are measurable.
The positions are cut into pieces (``shells'') on each of which two things hold: the piece is covered by a few balls of
positions of size~$1$ for gauges with a slightly larger loss, and, if the piece is far out, every active point has a deep
vector. The first property lets the bound for one ball (Lemma~\ref{p5:gf:V9:OF:ball}) be summed; the second supplies a gain
that pays for the growth of the losses with the height.

\begin{definition}[shell]\label{p5:gf:V9:SH:shell}
Let $S\subset G$ be a Borel set and $1\le h<\infty$. $S$ is a \emph{shell of height $h$} (for $\Gamma,j,p,q,W$) if
\begin{enumerate}[label=\textup{(Sh\arabic*)}]
\item\label{p5:gf:V9:Sh1} there are gauges $\Gamma'_1,\dots,\Gamma'_N$ with $N\le2h^{9n}$ and $L_{\Gamma'_i}\le\gfLam h^2$ such that every
point of $S$ is a position of size $1$ for some $\Gamma'_i$;
\item\label{p5:gf:V9:Sh2} for every $x\in S$ and every $\sigma\in[0,1)$ with $\gfLam^{1200n^2}\le\sigma^{400n^2}h$, the position $x$ has a
deep vector of depth $\ge\sigma^{-2}$.
\end{enumerate}
\end{definition}
By \ref{p5:gf:V9:Sh1} a shell consists of positions: $S\subset\gfpos$.

\begin{lemma}[\AnalysisTag{ANA}\enspace one shell]\label{p5:gf:V9:SH:one}
Let $S$ be a shell of height $h$, let $q$ be a head of length $j$ for $\Gamma$, let $e\ge0$, and let $f\ge0$ satisfy
$f(x)^2\le e^2\gfWP_j(x)$ for all $x\in S$. Then
\[
D_j(p,q)\int_Sf\,d\pVtwgm\le e\,\gfLam^{2\cdot10^6n^3}\,h^{10^5n^2}\,\gfN(W).
\]
\end{lemma}

\begin{proof}
Let $\Gamma'_1,\dots,\Gamma'_N$ be as in \ref{p5:gf:V9:Sh1} and $P_i$ the set of positions of size $1$ for $\Gamma'_i$, so
$S\subset\bigcup_iS\cap P_i$. For each $i$, Lemma~\ref{p5:gf:V9:OF:ball} applies to the set $S\cap P_i\subset P_i$ (with the
gauges $\Gamma$ and $\Gamma'_i$, the head $q$ for $\Gamma$, and the gain $e$ of $f$ on $S\cap P_i$) and gives
\[
D_j(p,q)\int_{S\cap P_i}f\,d\pVtwgm\le e\,\gfN(W)\,\gfLam^{1500000n^3+1}L_{\Gamma'_i}^{25000n^2}
\le e\,\gfN(W)\,\gfLam^{1500000n^3+25000n^2+1}\,h^{50000n^2}.
\]
By subadditivity of the integral over the union, $N\le2h^{9n}$ and $2\le\gfLam$,
\[
\begin{aligned}
D_j(p,q)\int_Sf\,d\pVtwgm &\le2h^{9n}\cdot e\,\gfN(W)\gfLam^{1500000n^3+25000n^2+1}h^{50000n^2}\\
&\le e\,\gfN(W)\,\gfLam^{1500000n^3+25000n^2+2}\,h^{50000n^2+9n}.
\end{aligned}
\]
Finally, $1500000n^3+25000n^2+2\le2\cdot10^6n^3$ and $50000n^2+9n\le10^5n^2$ for $n\ge1$, and $\gfLam,h\ge1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace a remote shell]\label{p5:gf:V9:SH:remote}
Let $S$ be a shell of height $h>\gfLam^{2400n^2}$ and let $\tau>0$ with $\tau^{800n^2}=h^{-1}$. Let $p,q$ be heads of length $j$ for
$\Gamma$, and let floor $j$ have mass $\le V$ with $V\ge1$. Then
\[
D_j(p,q)\int_S\gfmaj_j\,d\pVtwgm\le V\tau^{\tilde k}\,\gfLam^{2\cdot10^6n^3}\,h^{10^5n^2}\,\gfN(W).
\]
\end{lemma}

\begin{proof}
Since $h>\gfLam^{2400n^2}\ge1$, $\tau^{800n^2}=h^{-1}<1$, so $\tau<1$. Moreover
$(\gfLam^{1200n^2})^2=\gfLam^{2400n^2}<h=\tau^{800n^2}h\cdot h=(\tau^{400n^2}h)^2$, so $\gfLam^{1200n^2}\le\tau^{400n^2}h$.
By \ref{p5:gf:V9:Sh2} with $\sigma=\tau$, every $x\in S$ has a deep vector of depth $\ge(\tau^2)^{-1}$. As $x\in\gfpos$,
Proposition~\ref{p5:gf:V9:GA:deep} (with $\tau^2$ in place of its $\sigma$) gives
$\gfmaj_j(x)^2\le(\tau^2)^{\tilde k}V^2\gfWP_j(x)=(V\tau^{\tilde k})^2\gfWP_j(x)$. Lemma~\ref{p5:gf:V9:SH:one} with
$e=V\tau^{\tilde k}$ and $f=\gfmaj_j$ concludes.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the gain pays for the height]\label{p5:gf:V9:SH:inv}
Let $S$ be a shell of height $h$, let $p,q$ be heads of length $j$ for $\Gamma$, let floor $j$ have mass $\le V$ with $V\ge1$,
let $0\le e\le1$ and $t\in\N_0$ with $9\cdot10^7n^4+t\le\tilde k$. Let $f\le\gfmaj_j$ everywhere, and
$f(x)^2\le(Ve^{\tilde k})^2\gfWP_j(x)$ for $x\in S$. Then
\[
D_j(p,q)\int_Sf\,d\pVtwgm\le h^{-1}\,V\,e^{t}\,\gfLam^{3\cdot10^8n^4}\,\gfN(W).
\]
\end{lemma}

\begin{proof}
\emph{Reduction.} It suffices to find $g\in[0,e]$ with
\begin{equation}\label{p5:gf:V9:eq:shellg}
g^{9\cdot10^7n^4}\,h^{1+10^5n^2}\le\gfLam^{29\cdot10^7n^4}\quad\text{and}\quad
D_j(p,q)\int_Sf\,d\pVtwgm\le Vg^{\tilde k}\gfLam^{2\cdot10^6n^3}h^{10^5n^2}\gfN(W).
\end{equation}
Indeed $g\le e\le1$ and $\tilde k\ge9\cdot10^7n^4+t$ give $g^{\tilde k}\le g^{9\cdot10^7n^4}g^t\le g^{9\cdot10^7n^4}e^t$, hence
\[
D_j\int_Sf\le h^{-1}\cdot Ve^t\cdot g^{9\cdot10^7n^4}h^{1+10^5n^2}\cdot\gfLam^{2\cdot10^6n^3}\gfN(W)
\le h^{-1}Ve^t\gfLam^{29\cdot10^7n^4+2\cdot10^6n^3}\gfN(W),
\]
and $29\cdot10^7n^4+2\cdot10^6n^3\le3\cdot10^8n^4$.

\emph{Near shells, $h\le\gfLam^{2400n^2}$.} Take $g=e$. Then $g^{9\cdot10^7n^4}\le1$ and
$h^{1+10^5n^2}\le\gfLam^{2400n^2(1+10^5n^2)}\le\gfLam^{29\cdot10^7n^4}$ (as $2400n^2+2.4\cdot10^8n^4\le2.9\cdot10^8n^4$); the
integral bound is Lemma~\ref{p5:gf:V9:SH:one} with the gain $Ve^{\tilde k}$.

\emph{Remote shells, $h>\gfLam^{2400n^2}$.} Let $\tau>0$ with $\tau^{800n^2}=h^{-1}$ and take $g=\min(e,\tau)$. Since $h\ge1$,
$1+10^5n^2\le112500n^2$ and $800n^2\cdot112500n^2=9\cdot10^7n^4$,
\[
g^{9\cdot10^7n^4}h^{1+10^5n^2}\le\tau^{9\cdot10^7n^4}h^{112500n^2}=\bigl(\tau^{800n^2}h\bigr)^{112500n^2}=1\le\gfLam^{29\cdot10^7n^4}.
\]
If $e\le\tau$, then $g=e$ and the integral bound is Lemma~\ref{p5:gf:V9:SH:one} as before. If $\tau<e$, then $g=\tau$, and
$\int_Sf\le\int_S\gfmaj_j$ with Lemma~\ref{p5:gf:V9:SH:remote} gives the bound.
\end{proof}

\begin{theorem}[\AnalysisTag{ANA}\enspace the sum over shells]\label{p5:gf:V9:SH:sum}
Let $(S_i)_{i\ge0}$ be shells of heights $2^i$ (for $\Gamma,j,p,q,W$) whose union contains the support of $f\ge0$. Let $p,q$ be
heads of length $j\le\varrho$ for $\Gamma$, let floor $j$ have mass $\le V$ with $V\ge1$, let $e\ge0$ and $t\in\N_0$ with
$9\cdot10^7n^4+t\le\tilde k$. Assume $f\le\gfmaj_j$ everywhere and, if $e<1$, $f(x)^2\le(Ve^{\tilde k})^2\gfWP_j(x)$ for all
$x\in\gfpos$. Then
\[
D_j(p,q)\int_Gf\,d\pVtwgm\le V\min(1,e)^t\,\gfLam^{4\cdot10^8n^4}\,\gfN(W).
\]
\end{theorem}

\begin{proof}
Put $e'=\min(1,e)$ and $B=Ve'^t\gfLam^{3\cdot10^8n^4}\gfN(W)$. On each $S_i$ the function $f$ has the gain $Ve'^{\tilde k}$: if
$e<1$ this is the hypothesis (as $S_i\subset\gfpos$); if $e\ge1$, then $e'=1$ and
$f(x)^2\le\gfmaj_j(x)^2\le V^2\gfWP_j(x)$ by Proposition~\ref{p5:gf:V9:GA:majfloor} (applicable as $x\in\gfpos$ and $p$ is a
head). Lemma~\ref{p5:gf:V9:SH:inv} (with $e'\in[0,1]$) gives $D_j\int_{S_i}f\le2^{-i}B$. Since $f$ vanishes off $\bigcup_iS_i$,
\[
D_j(p,q)\int_Gf\,d\pVtwgm\le\sum_{i\ge0}D_j(p,q)\int_{S_i}f\,d\pVtwgm\le\sum_{i\ge0}2^{-i}B=2B\le\gfLam^{10^8n^4}B,
\]
which is the claim.
\end{proof}
\providecommand{\hPd}{\operatorname{d}}             %
\providecommand{\hPJ}{J}                            %
\providecommand{\hPc}{\operatorname{ct}}            %

\subsection{The two places: proof of (E0)--(E4)}\label{p5:gf:V9:ss:places}

In this subsection the abstract results of \S\S\ref{p5:gf:V9:ss:setting}--\ref{p5:gf:V9:ss:shells} are applied at $A=\C$ and at
$A=\pVtwA$. At each place we exhibit the place datum and a family of gauges, verify the axioms of
Definitions~\ref{p5:gf:V9:def:place}, \ref{p5:gf:V9:def:placedatum} and~\ref{p5:gf:V9:def:gauge}, compute the depth, show that
the dyadic shells are shells (Definition~\ref{p5:gf:V9:SH:shell}), and read off (E0)--(E4) of
Theorem~\ref{p5:B2b:thm:engine} with the constants stated there. The results of the other parts are used through their
statements: the floor mass (Lemma~\ref{p5:gf:V9:Q:massone}), the local finiteness (Lemma~\ref{p5:gf:V9:GA:E0}), the leading
minors and ``far means deep'' (Lemma~\ref{p5:gf:V9:FD:minors}, Proposition~\ref{p5:gf:V9:FD:far}), the gains
(Propositions~\ref{p5:gf:V9:GA:deep}, \ref{p5:gf:V9:GA:deepzero}, \ref{p5:gf:V9:GA:char}, \ref{p5:gf:V9:GA:heads}) and the sum
over shells (Theorem~\ref{p5:gf:V9:SH:sum}). For the reader's orientation: the form in which we use them is recalled at the
point of use; the precise statements are those of the cited labels.

Throughout, $P'_l(p)=p_0p_1\cdots p_{l-1}$ ($P'_0=1$), so that $P_l(p)=P'_{l+1}(p)$ in the notation of \S\ref{p5:B2b:ss:statements};
a sequence $p$ is a head of length $j$ for a gauge if $P'_l(p)^{-1}$ has size $1$ for all $l\le j$
(Definition~\ref{p5:gf:V9:def:sizes}). Recall $U\subset R^{(l)}$ and $G^{(l)}\subset R^{(l)}$ for every $l$ (the elements of $U$
move each $f_b$ by an element of $\langle f_0,\dots,f_{b-1}\rangle$, those of $G^{(l)}$ fix $f_b$ for $b<l$), $R^{(l)}$ is a group,
and ``near at $l$'' is invariant under left multiplication by $R^{(l)}$.

\subsubsection*{The support of the majorant (both places)}

\begin{lemma}[\AnalysisTag{ANA}\enspace support of the majorant]\label{p5:gf:V9:PC:support}
Let $W$ be a cut Bessel function, $j\le\varrho$, $p,q$ sequences of units, $w=w^{(j)}_p$, and let $x\in G$ with $\gfmaj_j(x)\ne0$.
Then there is $y\in G$ such that $y$, $(w^{(j)}_p)^{-1}y$, $yx$ and $(w^{(j)}_q)^{-1}yx$ are near at $j$, and there is $y'\in G$ with
$\langle W(y'),W(y'x)\rangle\ne0$. Consequently, for every gauge $\Gamma$ the numbers $P'_l(p)$ and $P'_l(q)$, $l\le j$, have size
$9n$.
\end{lemma}

\begin{proof}
The measure $\theta_i$ is carried by $G^{(i)}$ for every $i$ ($w_i(c)^{-1}$ and $N_i$ lie in $G^{(i)}$; \ref{p5:gf:V9:D4} for
$i=\varrho,\varrho+1$), so $\theta_{\ge l}=\theta_{\varrho+1}*\dots*\theta_l$ is carried by $G^{(l)}$. Since
\[
\gfmaj_j(x)=\int\gfpv_j(k_1;y,yx)\,\gfpv_j(k_d;w^{-1}y,w^{-1}yx)\,d\pVtwgm_{<j}(y)\ne0\qquad(d=d^{(j)}_{p,q}),
\]
there is $y$ at which both factors are nonzero. As $\gfpv_j(k_1;y,yx)=\int|C_{j+1}(k_1;\sigma y,\sigma yx)|\,d\theta_j(\sigma)\ne0$ and
$C_{j+1}(k_1;\sigma y,\sigma yx)=\int\langle W(\rho\sigma y),W(\rho\sigma yx)\rangle\,d\theta_{\ge j+1}(\rho)$, there are
$\sigma\in G^{(j)}$, $\rho\in G^{(j+1)}$ with $\langle W(gy),W(gyx)\rangle\ne0$ for $g=\rho\sigma\in G^{(j)}$. Put $y'=gy$. By
Definition~\ref{p5:B2b:def:cut}, $W(gy)\ne0$ gives $u\in U$ with $ugy\in K_{\mathrm{box}}$; as $ug\in R^{(j)}$, $y$ is near at $j$; in the
same way $W(gyx)\ne0$ shows that $yx$ is near at $j$. From the second factor we get $g'\in G^{(j)}$ with
$\langle W(g'w^{-1}y),W(dg'w^{-1}yx)\rangle\ne0$. So $w^{-1}y$ is near at $j$, and since $d$ commutes with $G^{(j)}$ and
$dw^{-1}=(w^{(j)}_q)^{-1}$, $W(g'(w^{(j)}_q)^{-1}yx)\ne0$ shows that $(w^{(j)}_q)^{-1}yx$ is near at $j$.

The frame Gram matrix $Z(w_p)=(h(f_a,w_pf_b))_{a,b\le\varrho}$ has upper left $\varrho\times\varrho$ block
$\operatorname{diag}(p_0,\dots,p_{\varrho-1})$, because $w_pe_b=p_be^*_b$ and $h(e_a,e^*_b)=\delta_{ab}$; so its leading minor of order
$l$ is $P'_l(p)$. By Lemma~\ref{p5:gf:V9:FD:minors}, applied to $\gamma=w^{(j)}_p$ and the point $y$ (both $y$ and $\gamma^{-1}y$ are
near at $j$), the leading minors of order $\le j$ of $Z(w^{(j)}_p)$, which are those of $Z(w_p)$, have size $9n$. The same with
$\gamma=w^{(j)}_q$ and the point $yx$ gives the claim for $q$.
\end{proof}

\subsubsection*{The complex place}
Throughout, $A=\C$, $W=W^\flat$, \ref{p5:B2b:R1}--\ref{p5:B2b:R7} hold, $L_0=\pVtwbox=b^{6n+2}$, and $\|\cdot\|$ is the Euclidean
norm of coordinate vectors. By \ref{p5:B2b:R7}, $L_0\ge8r\ge8$ and $k\ge n^7$, $\varrho\ge10^8$. We use
Proposition~\ref{p5:B2b:prop:Cmeasure}(b): $\pVtwgm=c_\pVtwgm\,dg$ with $0<c_\pVtwgm<\infty$, so $\pVtwgm$ is a Haar measure, and
$\int f\,d\theta_{\ge0}=c_\pVtwgm\int_{\sfU\backslash G_1}f\,d\dot y$ for $\sfU$-invariant $f\ge0$. (Its proof in
\S\ref{p5:B2b:ss:real} rests on part (c), proved there with $\lambda_*=1$.)

\begin{lemma}[\AnalysisTag{ANA}\enspace $\C$ is a place]\label{p5:gf:V9:PC:place}
$\C$ with complex conjugation, Lebesgue measure, $\vartheta=\frac12$, $\delta=\frac i2$, $\nu_{\mathrm{sk}}$ the image of Lebesgue measure
under $t\mapsto it$, $|c|_\C=|c|^2$, $\psi_\C=\pVtwe$, $G_\psi(v)=e^{-|v|^2}$ and $\gfcpsi=\pi^2$ satisfies
\ref{p5:gf:V9:Pl1}--\ref{p5:gf:V9:Pl5}.
\end{lemma}

\begin{proof}
\ref{p5:gf:V9:Pl1}: $\frac12+\frac12=1$, $\overline{i/2}=-i/2$, and $(it',it)\mapsto\frac12\cdot\frac2i\cdot it'+it=t'+it$ carries
Lebesgue measure of $\R^2$ to Lebesgue measure of $\C$. \ref{p5:gf:V9:Pl2}: $c\mapsto|c|^2$ is multiplicative and invariant
under $c\mapsto\bar c,-c$; a complex matrix $X$, viewed as a real linear map of $\C^m=\R^{2m}$, has real determinant $|\det X|^2$
(classical: it is true for triangular $X$, and both sides are multiplicative), so by the change of variables formula
$v\mapsto Xv$ carries Lebesgue measure to $|\det X|^{-2}$ times itself. \ref{p5:gf:V9:Pl3}: only $0$ is a non-unit, and
$|u|_\C^{-1/2}=|u|^{-1}$ is locally integrable on $\R^2$ (in polar coordinates $\int_{|u|<R}|u|^{-1}du=2\pi R$).
\ref{p5:gf:V9:Pl4}: $\pVtwe(c)=e^{2i\Im c}$. \ref{p5:gf:V9:Pl5}: $G_\psi$ is continuous, integrable, $G_\psi(0)=1$. For $v=a+ib$,
$z=s+it$ one has $\psi_\C(\bar vz)=e^{2i\Im(\bar vz)}=e^{2i(at-bs)}$, so by $\int_\R e^{-a^2+2iat}da=\sqrt\pi e^{-t^2}$ (twice)
$\int_\C G_\psi(v)\psi_\C(\bar vz)\,dv=\pi e^{-|z|^2}$, whose integral over $\C$ is $\pi\cdot\pi=\pi^2$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the place datum at $\C$]\label{p5:gf:V9:PC:datum}
Let $\iota=\{i\ne k_0\}$, $m=0$, and let the middle block $V_{\mathrm{mid}}=X_0\oplus\C z$ have the basis
$u_\pm=\frac{1+i}2(x_{k_0}\pm z)$, $x_i$ ($i\in\iota$). Then $h(u_+,u_-)=1$, $h(u_\pm,u_\pm)=0$, $u_\pm\perp x_i$, so $(u_+,u_-)$ is a
hyperbolic pair, $\dim V_{\mathrm{mid}}=k+1=|\iota|+2m+2$, and $|\det\mathbf G|_\C=1$. With $M=1$,
$\gfcl=\{(\omega_1,\omega_2):\|\omega_1\|^2+\|\omega_2\|^2<1\}$, $K_{\mathrm{box}}=\{x\in G_1:\|x\|_{\mathrm{op}}\le L_0\}$, $\gfpos=G_1$,
$\theta_\varrho$ as in Lemma~\ref{p5:B2b:lem:topC}(i) and $\mu_H$ the Haar probability measure of $U(k)$, the axioms
\ref{p5:gf:V9:D1}--\ref{p5:gf:V9:D4} hold. Here $k'=k-5$ and $\tilde k=k-3n-6\ge10^{10}n^4$.
\end{lemma}

\begin{proof}
$h(u_+,u_-)=\frac{|1+i|^2}4\bigl(h(x_{k_0},x_{k_0})-h(z,z)\bigr)=\frac12(1+1)=1$ and $h(u_\pm,u_\pm)=\frac12(1-1)=0$; the $x_i$,
$i\ne k_0$, are orthonormal and orthogonal to $x_{k_0},z$. The Gram matrix of $V$ in the basis of
\S\ref{p5:B2b:ss:realsetup} is the permutation-type matrix with blocks $e_a\leftrightarrow e^*_a$ and $\operatorname{diag}(1,\dots,1,-1)$
on $V_{\mathrm{mid}}$, so $\mathbf G^2=1$ and $|\det\mathbf G|=1$. \ref{p5:gf:V9:D1} is clear. \ref{p5:gf:V9:D2}: $\gfcl$ is open, contains
$(0,0)$ and lies in the closed unit ball. \ref{p5:gf:V9:D3}: $K_{\mathrm{box}}$ is closed and bounded in the closed subgroup $G_1$ of
$GL_r(\C)$, hence compact. \ref{p5:gf:V9:D4}: $\theta_\varrho=\zeta_\varrho*\mu_{U(k)}$ is the image of a $\sigma$-finite measure,
carried by $G_1^{(\varrho)}$ and carried to $\mu_{Q_\varrho}$ by $\sigma\mapsto\sigma^{-1}z$ (Lemma~\ref{p5:B2b:lem:topC}(i));
$\mu_H$ is a nonzero finite measure on $H=U(k)$, right invariant, and every set has mass $\le\mu_H(H)=1$. Finally
$k'=|\iota|-2(2m+2)=(k-1)-4$, and $\tilde k=k'-(3n+1+m)=k-3n-6$; from $k\ge n^7$ and $n\ge10^5$ (the data are admissible, as at $\Sfin$ below),
$k-3n-6\ge n^7-n^5\ge10^{10}n^4$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the gauges at $\C$]\label{p5:gf:V9:PC:gauge}
For $L\ge L_0$ let $\Gamma_L$ be given by $\gfsz j=\{c\in\C:|c|\le L^j\}$ and $\gfLam=L^2$. Then $\Gamma_L$ is a gauge for the
place datum of Lemma~\ref{p5:gf:V9:PC:datum} (axiom \ref{p5:gf:V9:G15} is Lemma~\ref{p5:gf:V9:PC:common} below), with
$\Gamma_L$-size $j$ of a number meaning modulus $\le L^j$. The positions of size $1$ for $\Gamma_L$ are the $x$ with all
$|(x-1)_{ab}|\le L$.
\end{lemma}

\begin{proof}
\ref{p5:gf:V9:Sz1}: $|ab|\le L^{i+j}$. \ref{p5:gf:V9:Sz2}: a sum of at most $r+1$ numbers of modulus $\le L^i$ has modulus
$\le(r+1)L^i\le L^{i+1}$, as $L\ge8r\ge r+1$. \ref{p5:gf:V9:Sz3}, \ref{p5:gf:V9:Sz4}: clear ($L\ge1$). \ref{p5:gf:V9:Sz5}: the
entries of $\mathbf G=\mathbf G^{-1}$ are $0,\pm1$. \ref{p5:gf:V9:G1}: closed discs are compact. \ref{p5:gf:V9:G2}: $L^2\ge64$.
\ref{p5:gf:V9:G3}: $m=0$. \ref{p5:gf:V9:G4}: $\pi^2\ge1$. \ref{p5:gf:V9:G5}: $M=1$. \ref{p5:gf:V9:G6}: the entries of the basis
$u_\pm,x_i$ are $0,1,\pm\frac{1+i}2$, of modulus $\le1$. \ref{p5:gf:V9:G7}: $\vartheta\delta^{-1}=-i$. \ref{p5:gf:V9:G8}:
$|x_{ab}|\le\|x\|_{\mathrm{op}}\le L_0\le L$. \ref{p5:gf:V9:G9}: if $\|\omega_1\|^2+\|\omega_2\|^2<1$, the entries of $\omega_1,\omega_2$ have
modulus $\le1$, those of $\omega_1-\omega_2$ modulus $\le2\le L$. \ref{p5:gf:V9:G10}: take $c=L^{-(i+2)}$, so $c^{-1}$ has size $i+2$; for
$\omega_1,\omega_2$ of size $i$, the entries of $c\omega_k$ have modulus $\le L^{-2}$, so $\|c\omega_1\|^2+\|c\omega_2\|^2\le2rL^{-4}<1$
since $L\ge8r$ and $L\ge1$. \ref{p5:gf:V9:G11}: $|u|^2\le L^{2j}=\gfLam^j$. \ref{p5:gf:V9:G12}: $\vol\gfsz j=\pi L^{2j}\le
L^{2j+2}$. \ref{p5:gf:V9:G13}: $2(2m+2)=4\le k-1=|\iota|$.

\ref{p5:gf:V9:G14}: here $2m+2=2$. As in the formal proof, the blocks consist of orthonormal vectors $x_i$, so the form on a block
is $v\mapsto v^*v$ (see the notes, ``Requests''), and we need a disintegration of Lebesgue measure of $\C^2$ along $v\mapsto v^*v=|v|^2$ with
respect to $\nu_{\mathrm{sk}}$. For $\beta=it$ ($t\in\R$) the value $\delta^{-1}\beta=-2i\cdot it=2t$; put $\lambda_{it}=0$ for $t\le0$ and,
for $t>0$, $\lambda_{it}=4\pi^2t\,\sigma_{2t}$, where $\sigma_s$ is the rotation invariant probability measure on the sphere
$\{|v|^2=s\}$. Polar coordinates in $\R^4$ (the sphere $S^3$ has area $2\pi^2$) give $dv=\pi^2s\,ds\,d\sigma_s(v)$ in $s=|v|^2$, and
with $s=2t$, $ds=2\,dt=2\,d\nu_{\mathrm{sk}}$: $\int_{\C^2}F(|v|^2,v)\,dv=\int_{t>0}\int F(2t,v)\,4\pi^2t\,d\sigma_{2t}(v)\,dt$, which
is the disintegration; $t\mapsto\int f\,d\lambda_{it}$ is continuous and finite for continuous compactly supported $f$, and the
kernel is $s$-finite (each $\lambda_{it}$ is finite and depends measurably on $t$). The vectors of size $j$ satisfy $|v|^2\le2L^{2j}$,
so $\lambda_{it}$ gives them mass at most $4\pi^2L^{2j}\le L^4L^{4j}=\gfLam^{2(j+1)}$ (as $4\pi^2\le L^4$).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace common vectors at $\C$]\label{p5:gf:V9:PC:common}
Let $L\ge L_0$, $y,x\in G_1$ and $v$ a $\varrho\times k'$ complex matrix. Then $\mathcal W=\mathcal W(y,x,v)$ has a common bound for
the sizes of $\Gamma_L$ and the constant $L^2$; that is, axiom \ref{p5:gf:V9:G15} holds for $\Gamma_L$ (for all $y$, not only
$y\in K_{\mathrm{box}}$).
\end{lemma}

\begin{proof}
\emph{Linear conditions.} Let $\iota_{X'}\colon\C^{k'}\to V$, $\omega\mapsto\sum\omega_ix_i$. Let $N$ be the $(\varrho+1)\times r$ matrix
whose rows express the conditions $w_{e_a}=w_{e^*_a}$ ($a<\varrho$) and $w_z=0$ on a coordinate vector $w$; if $Nw=0$ then
$\mathbf Gw=w$, hence $\|w\|^2=w^*\mathbf Gw=h(w,w)$. Let $C$ be the matrix with the rows of $v$, of $Ny^{-1}\iota_{X'}$ and of
$N(yx)^{-1}\iota_{X'}$; its rank is at most $\varrho+2(\varrho+1)\le3n$. For $\omega\in\ker C$, $v\omega=0$ and, as $y^{-1}$ and
$(yx)^{-1}$ are isometries and the $x_i$ are orthonormal,
$\|y^{-1}\iota_{X'}\omega\|^2=h(\iota_{X'}\omega,\iota_{X'}\omega)=\|\omega\|^2$, and the same for $(yx)^{-1}$. Hence every
$\omega\in\ker C$ with $\|\omega\|^2<\frac12$ lies in $\mathcal W$. Since $k'=\tilde k+3n+1$, $\dim\ker C\ge\tilde k+1$; let $O$ be a
$k'\times(\tilde k+1)$ matrix with orthonormal columns in $\ker C$, and complete it to a unitary $Q=(O\,|\,O')$.

\emph{The bound.} Put $\rho(u)=\|O^*u\|^2$ and $\phi(u)=36/\rho(u)$ ($=\infty$ if $\rho(u)=0$); $\phi$ is measurable. Let $u$ with
$\rho=\rho(u)>0$. For $|s|\le\sqrt\rho/2$ the vector $\omega=O\,(s/\rho)O^*u$ lies in $\ker C$, has $u^*\omega=(s/\rho)\|O^*u\|^2=s$ and
$\|\omega\|^2=|s|^2/\rho\le\frac14$; so $\omega\in\mathcal W$, and $\{u^*\omega:\omega\in\mathcal W\}$ contains the disc of radius
$\sqrt\rho/2$, of area $\pi\rho/4\ge\rho/36$. This is \ref{p5:gf:V9:CB1}. For \ref{p5:gf:V9:CB2}: by Cauchy--Schwarz and
$|a^*\mathbf Gb|\le\|a\|\|b\|$ ($\mathbf G$ unitary), for close pairs $(\omega_1,\omega_2),(\omega'_1,\omega'_2)$,
$|h(\omega_1,\omega'_1)-h(\omega_2,\omega'_2)|\le\frac12(\|\omega_1\|^2+\|\omega'_1\|^2)+\frac12(\|\omega_2\|^2+\|\omega'_2\|^2)<1$, so
$\Delta$ ($M=1$) lies in the unit disc. If $(cu)^*\omega\in\Delta$ for all $\omega\in\mathcal W$, test it on $\omega$ with
$u^*\omega=\sqrt\rho/2$: $|c|\sqrt\rho/2\le1$; so the set of such $c$ lies in the disc of radius $2/\sqrt\rho$, of area
$4\pi/\rho\le36/\rho$. If $\rho(u)=0$ both bounds are trivial.

\ref{p5:gf:V9:CB3}: change variables $w=Q^*u$ (unitary, preserves Lebesgue measure), $w=(w_D,w')$ with $w_D=O^*u\in\C^{\tilde k+1}$,
$w'\in\C^{3n}$. If all $|u_i|\le L^j$, then all $|w_i|\le k'L^j\le L^{j+1}$ (as $k'\le r\le L$), so $\rho=\|w_D\|^2\le
R:=L\cdot L^{2j+2}$ and $w'$ lies in the polydisc of radius $L^{j+1}$, of volume $(\pi L^{2j+2})^{3n}$. In polar coordinates on
$\C^{\tilde k+1}$, $dw_D=\frac{\pi^{\tilde k+1}\rho^{\tilde k}}{\tilde k!}\,d\rho\,d\sigma$, so
\[
\int_{\rho\le R}\Bigl(\frac{36}\rho\Bigr)^{\tilde k}dw_D=\pi\frac{(36\pi)^{\tilde k}}{\tilde k!}R\le4\frac{144^{\tilde k}}{\tilde k!}R
\le4e^{144}R\le4\cdot3^{144}R .
\]
Hence $\int_{u\text{ of size }j}\phi^{\tilde k}\le4\cdot3^{144}L^{2j+3}(\pi L^{2j+2})^{3n}\le L^{145}L^{2j+3}(L^{2j+3})^{3n}
=L^{145+(2j+3)(3n+1)}$, using $4\le L$, $3\le L$, $\pi\le L$. Finally $145+(2j+3)(3n+1)=148+9n+2j+6nj\le198n(j+1)$, so the integral is
$\le(L^2)^{99n(j+1)}$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace depth at $\C$]\label{p5:gf:V9:PC:disc}
For $a<\varrho$ and $y,x\in G_1$ let $\hPd_a(y;x)$ be the infimum of $\|y^{-1}\zeta\|^2+\|(yx)^{-1}\zeta'\|^2$ over the vectors $\zeta$
orthogonal below $a$ with $h(e_a,\zeta)=1$ and the $\zeta'\equiv_a\zeta$. Then $\gfSt_a(y;x)=\{c:|c|^2\hPd_a(y;x)<1\}$,
$\hPd_a(y;x)>0$, and $\gfdp_a(y;x)=\hPd_a(y;x)/\pi$.
\end{lemma}

\begin{proof}
$0\in\gfSt_a$, and $|0|^2\hPd_a=0<1$. Let $c\ne0$. If $c=h(e_a,\omega)$ with $\omega$ stable (witness $\omega'$), then
$\zeta=c^{-1}\omega$, $\zeta'=c^{-1}\omega'$ are admissible in the infimum and $|c|^2(\|y^{-1}\zeta\|^2+\|(yx)^{-1}\zeta'\|^2)<1$,
so $|c|^2\hPd_a<1$. Conversely, if $|c|^2\hPd_a<1$, there are admissible $\zeta,\zeta'$ with
$|c|^2(\|y^{-1}\zeta\|^2+\|(yx)^{-1}\zeta'\|^2)<1$, and $\omega=c\zeta$ (witness $c\zeta'$) is stable with $h(e_a,\omega)=c$. If
$\hPd_a=0$ the set would be $\C$, of infinite area, against $\vol\gfSt_a<\infty$ (after Definition~\ref{p5:gf:V9:def:depth}).
So $\gfSt_a$ is the open disc of radius $\hPd_a^{-1/2}$, of area $\pi/\hPd_a$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace far means deep at $\C$]\label{p5:gf:V9:PC:far}
Let $L\ge L_0$, $j\le\varrho$, $p,q$ heads of length $j$ for $\Gamma_L$, $T\ge L^{11n}$, and let $x\notin B(T)$ (some
$|(x-1)_{ab}|>T^{99n}$). Then every point $y$ active at $x$ has some $a$ with $j\le a<\varrho$ and $\gfdp_a(y;x)\ge T^2/\pi$.
\end{lemma}

\begin{proof}
Suppose $\hPd_a(y;x)<T^2$ for all $j\le a<\varrho$. By Lemma~\ref{p5:gf:V9:PC:disc}, $T^{-1}\in\gfSt_a(y;x)$ for these $a$, and
$(T^{-1})^{-1}=T$ has size $1$ for $\Gamma_T$ ($T\ge L\ge L_0$). We apply Proposition~\ref{p5:gf:V9:FD:far}(b) with the gauge $\Gamma_L$ for the
heads and the gauge $\Gamma_T$ for the conclusion. Its hypotheses: $p,q$ are heads for $\Gamma_L$; $M^{-1}=1$ has size $1$; the numbers
of $\Gamma_L$-size $10n$ have modulus $\le L^{10n}\le T$, i.e.\ $\Gamma_T$-size $1$; $y$ is active, so $W(y)\ne0\ne W(yx)$ and there are
$u,u'\in\sfU$ with $uy,u'yx\in K_{\mathrm{box}}$, and $u'yx-uy$ has $\Gamma_T$-size $2$ (both have size $1$ by
\ref{p5:gf:V9:G8}, and a difference of two numbers of size $1$ has size $2$ by \ref{p5:gf:V9:Sz2}, \ref{p5:gf:V9:Sz3}); $w_p^{-1}y$
and $w_q^{-1}yx$ are near at $j$; and every $\gfSt_a$, $a\ge j$, contains the unit $T^{-1}$ whose inverse has $\Gamma_T$-size $1$. The
conclusion is that $x-1$ has $\Gamma_T$-size $99n$, i.e.\ $x\in B(T)$, a contradiction. So some $a\ge j$ has $\hPd_a\ge T^2$, and
$\gfdp_a=\hPd_a/\pi\ge T^2/\pi$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace dyadic shells and floor masses at $\C$]\label{p5:gf:V9:PC:shells}
\textup{(a)} Every floor $l\le\varrho$ has mass $\le V_\C:=(\pi L_0^{24})^kL_0^{9999n}$, and $V_\C\ge1$.
\textup{(b)} Let $L\ge L_0$, $j\le\varrho$, $p,q$ heads of length $j$ for $\Gamma_L$. For $i\ge0$ let $S_i$ be the set of $x\in G_1$
for which $i$ is the least integer with $|(x-1)_{ab}|\le2^i$ for all $a,b$. Then $G_1=\bigcup_iS_i$, and $S_i$ is a shell of height
$2^i$ for $\Gamma_L,j,p,q,W$ (Definition~\ref{p5:gf:V9:SH:shell}).
\end{lemma}

\begin{proof}
(a) Lemma~\ref{p5:gf:V9:Q:massone} for $\Gamma_{L_0}$ gives the bound $\gfLam^{99\cdot13n}\vol(\gfsz{11})^{k'}$ with $\gfLam=L_0^2$ and,
by \ref{p5:gf:V9:G12}, $\vol\gfsz{11}\le L_0^{24}$; so the mass is $\le L_0^{2574n}L_0^{24(k-5)}\le(\pi L_0^{24})^kL_0^{9999n}$.
Clearly $V_\C\ge1$.

(b) The entries of $x-1$ are bounded, so $x$ lies in some $S_i$; $S_i$ is Borel (defined by inequalities between continuous
functions of $x$). Let $h=2^i$. \ref{p5:gf:V9:Sh1}: one gauge suffices,
$\Gamma'=\Gamma_{Lh}$: for $x\in S_i$, $|(x-1)_{ab}|\le h\le Lh$, so $x$ is a position of size $1$ for $\Gamma'$, and
$L_{\Gamma'}=L^2h^2=\gfLam h^2$; $1\le2h^{9n}$. \ref{p5:gf:V9:Sh2}: let $x\in S_i$ and $\sigma\in[0,1)$ with
$L^{2400n^2}\le\sigma^{400n^2}h$. Then $\sigma>0$. Put $T=L^{11n+1}/\sigma\ge L^{11n+1}$. Since $\sigma\le1$, $400n^2\ge99n$ and $2\le L$,
\[
\sigma^{400n^2}\cdot2T^{99n}=2\sigma^{400n^2-99n}L^{(11n+1)99n}\le L^{1089n^2+99n+1}\le L^{2400n^2}\le\sigma^{400n^2}h ,
\]
so $2T^{99n}\le h$. For $i=0$ this contradicts $h=1<2\le2T^{99n}$: no $\sigma$ satisfies the hypothesis of \ref{p5:gf:V9:Sh2},
and there is nothing to prove. For $i\ge1$, $x\notin B(T)$, because $x\in B(T)$ would give
$|(x-1)_{ab}|\le T^{99n}\le2^{i-1}$, against the minimality of $i$. By Lemma~\ref{p5:gf:V9:PC:far}, every active point has $a\ge j$ with
$\gfdp_a\ge T^2/\pi\ge T^2/4\ge\sigma^{-2}$, because $T^{-1}=\sigma L^{-11n-1}\le\sigma/2$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the $L^2$ norm at $\C$]\label{p5:gf:V9:PC:norm}
The complex-place $L^2$ norm is bounded as follows:
\[
\gfN(W)\le\pi^{2k'\varrho}c_\pVtwgm^2|I|.
\]
\end{lemma}

\begin{proof}
At $\C$, $M=1$ and $\gfcpsi=\pi^2$, so $\gfN(W)=\pi^{2k'\varrho}\iint|\langle W(y),W(y')\rangle|^2d\theta_{\ge0}d\theta_{\ge0}$. Let
$\mathcal A=\int_{\sfU\backslash G_1}W(y)W(y)^*\,d\dot y\in\C^{I\times I}$ (entries integrable by \ref{p5:B2b:R2}). For $h\in U(k)$, left
translation by $h$ preserves $d\dot y$ (it preserves $dg$, normalises $\sfU$ and preserves its Lebesgue measure, being unitary on the
free coordinates), so by \ref{p5:B2b:R1}, $\tau(h)\mathcal A\tau(h)^*=\int W(hy)W(hy)^*d\dot y=\mathcal A$. As $\tau$ is irreducible,
Schur's lemma (\cite[\S2.2, Prop.~4, p.~13]{Serre1977}, stated there for finite groups; its proof uses only the irreducibility of a
finite-dimensional complex representation) gives $\mathcal A=c\cdot1$, and $c|I|=\operatorname{tr}\mathcal A=\int|W|^2\le|I|$ (\ref{p5:B2b:R2}); so
$\int_{\sfU\backslash G_1}|\langle v,W(y)\rangle|^2d\dot y=v^*\mathcal Av\le\|v\|^2$ for every $v\in\C^I$. The functions
$y'\mapsto|\langle v,W(y')\rangle|^2$ and $y\mapsto\|W(y)\|^2$ are left $\sfU$-invariant ($|\psi_\sfU|=1$), so by
Proposition~\ref{p5:B2b:prop:Cmeasure}(b) twice,
$\iint|\langle W(y),W(y')\rangle|^2d\theta_{\ge0}(y')d\theta_{\ge0}(y)\le\int c_\pVtwgm\|W(y)\|^2d\theta_{\ge0}(y)\le
c_\pVtwgm^2|I|$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace a gauge for given heads at $\C$]\label{p5:gf:V9:PC:head}
Let $j\le\varrho$, $p,q\in(\C^\times)^\N$ and $K\in\N_0$. Then $L:=\max\bigl(L_0,|P'_l(p)|^{-1},|P'_l(q)|^{-1}:1\le l\le j\bigr)\ge
L_0$, $p,q$ are heads of length $j$ for $\Gamma_L$, and
$L^K\le L_0^K\prod_{l<j}\max(1,|P_l(p)|^{-1})^K\max(1,|P_l(q)|^{-1})^K$.
\end{lemma}

\begin{proof}
$|P'_l(p)^{-1}|\le L$ for $l\le j$ ($P'_0=1\le L$), and the same for $q$. For numbers $a_0\ge1$ and $a_1,\dots,a_N\ge0$,
$\max(a_0,\dots,a_N)\le a_0\prod_{i\ge1}\max(1,a_i)$; apply it with $a_0=L_0$ and raise to the power $K$; $P'_{l+1}=P_l$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the sum over shells at $\C$]\label{p5:gf:V9:PC:sum}
Let $L\ge L_0$, $j\le\varrho$, $p,q$ heads of length $j$ for $\Gamma_L$, $t\ge1$, and $f\ge0$ measurable with $f\le\gfmaj_j$ and, if
$t>1$, $f(x)^2\le(V_\C t^{-\tilde k})^2\gfWP_j(x)$ for all $x$ ($\gfWP_j$ for $\Gamma_L$). Then
\[
|I|\,c_F\,D_j(p,q)\int_{G_1}f\,d\pVtwgm\le\Theta\,L^{10^9n^4}L_0^{24k}\,t^{10^8n^4}\,t^{-\tilde k}.
\]
\end{proposition}

\begin{proof}
Apply Theorem~\ref{p5:gf:V9:SH:sum} with $\Gamma=\Gamma_L$, the shells $S_i$ of Lemma~\ref{p5:gf:V9:PC:shells}(b) (their union is $G_1$),
$V=V_\C$ (Lemma~\ref{p5:gf:V9:PC:shells}(a)), $e=t^{-1}$ and $t_0:=\tilde k-10^8n^4\in\N_0$ in the role of its $t$
($9\cdot10^7n^4+t_0\le\tilde k$; $\tilde k\ge10^{10}n^4$). Its gain hypothesis is ours ($e<1$ iff $t>1$; $\gfpos=G_1$). It gives
$D_j\int f\,d\pVtwgm\le V_\C t^{-t_0}L^{8\cdot10^8n^4}\gfN(W)$. Multiply by $|I|c_F=|I|\frac{\vol U(k)}{\vol U(r)}(c_\pVtwgm|I|)^{-2}$
and use Lemma~\ref{p5:gf:V9:PC:norm}:
\[
|I|c_FD_j\int f\le\frac{\vol U(k)}{\vol U(r)}\,\pi^kL_0^{24k}L_0^{9999n}\,\pi^{2(k-5)\varrho}L^{8\cdot10^8n^4}\,t^{-t_0}
\le\Theta\,L_0^{24k}L^{9999n+8\cdot10^8n^4}t^{10^8n^4-\tilde k},
\]
since $\pi^{k+2(k-5)\varrho}\le\pi^{(2\varrho+1)k}$, $L_0\le L$ and $\Theta=\pi^{(2\varrho+1)k}\vol U(k)/\vol U(r)$. Finally
$9999n+8\cdot10^8n^4\le10^9n^4$.
\end{proof}

\begin{proof}[Proof of \textup{(E0)}--\textup{(E3)} at $\C$]
\emph{(E0).} By Lemma~\ref{p5:gf:V9:PC:shells}(a) every floor $l\le\varrho$ has mass $\le V_\C<\infty$; Lemma~\ref{p5:gf:V9:GA:E0} gives
$\theta_{\ge l}\{\sigma:\sigma x\text{ near at }\varrho+2\}\le V_\C^{\,n-l}$ for all $l\le\varrho+1$ and $x$.

\emph{(E1).} Let $L$ be as in Lemma~\ref{p5:gf:V9:PC:head} ($K=0$). Proposition~\ref{p5:gf:V9:PC:sum} with $t=1$ and $f=\gfmaj_j$ (the
gain hypothesis is void) bounds $|I|c_FD_j(p,q)\int\gfmaj_j\,d\pVtwgm$ by a finite number, and $|I|c_FD_j(p,q)\in(0,\infty)$
($D_j=\prod_{a<j}|p_aq_a|^{\delta_a}>0$, $0<c_\pVtwgm<\infty$). So $\int\gfmaj_j\,d\pVtwgm<\infty$.

\emph{(E2).} Let $\omega$, $\xi$ be of one of the two kinds; $|\omega|\le1$. Put $R=b^{60n^2}$. \emph{Case 1: some $l$ with
$1\le l\le j$ has $|P'_l(p)|>R$ or $|P'_l(q)|>R$.} Since $L_0^{9n}=b^{54n^2+18n}\le R$ ($n\ge3$), $P'_l(p)$ or $P'_l(q)$ does not have
$\Gamma_{L_0}$-size $9n$, so by Lemma~\ref{p5:gf:V9:PC:support} $\gfmaj_j\equiv0$, and $\pVtwI_j(p,q;\omega)=0$ by
\eqref{p5:B2b:eq:majorant}; the claim holds. \emph{Case 2: otherwise.} Then $H_j(p)=\prod_{l<j}\max(1,|P_l(p)|^{-1})^{n^6}$ and the same for
$q$. Take $L$ from Lemma~\ref{p5:gf:V9:PC:head} with $K=n^6$, so $L^{n^6}\le L_0^{n^6}H_j(p)H_j(q)$. Let $t=\max(1,L_0^{24}|\xi|)$ and
$f(x)=\gfLone_j(x;\omega)$; $f\le\gfmaj_j$ by \eqref{p5:gf:V9:eq:Lone}. If $t>1$, then $t=L_0^{24}|\xi|$, and
Proposition~\ref{p5:gf:V9:GA:char} (first kind, with $\eta=\xi$; $p$ is a head for $\Gamma_L$, $x\in\gfpos=G_1$, $\pVtwgm$ Haar) or
Proposition~\ref{p5:gf:V9:GA:heads} (second kind, $j=i+1$, $M=1$, $\xi=p_i^{-1}-q_i^{-1}$) gives
$f(x)^2\le(\gfcpsi/|\xi|_\C)^{k'}\gfWP_j(x)=(\pi/|\xi|)^{2(k-5)}\gfWP_j(x)$, and
\[
\Bigl(\frac\pi{|\xi|}\Bigr)^{2(k-5)}=\Bigl(\frac{(\pi L_0^{24})^{k-5}}{t^{k-5}}\Bigr)^2\le\Bigl(\frac{(\pi L_0^{24})^kL_0^{9999n}}{t^{\tilde k}}\Bigr)^2
=(V_\C t^{-\tilde k})^2,
\]
as $t\ge1$, $\tilde k\le k-5$ and $\pi L_0^{24}\ge1$. By $|\pVtwI_j|\le D_j\int f\,d\pVtwgm$ (\eqref{p5:gf:V9:eq:Lone}) and
Proposition~\ref{p5:gf:V9:PC:sum},
$|I|\,|c_F\pVtwI_j(p,q;\omega)|\le\Theta L^{10^9n^4}L_0^{24k}t^{10^8n^4-\tilde k}$. Write $k=n^7+K'$ ($K'=k-n^7$). Then:
$10^9n^4\le n^6$ (as $n\ge10^5$), so $L^{10^9n^4}\le L^{n^6}\le L_0^{n^6}H_j(p)H_j(q)$; $\tilde k=n^7+K'-3n-6\ge10^8n^4+K'+6$, so
$t^{10^8n^4-\tilde k}\le t^{-K'-6}$; and $L_0^{24k}t^{-K'-6}=L_0^{24n^7}(L_0^{24}/t)^{K'}t^{-6}\le L_0^{24n^7}|\xi|^{-K'}\min(1,|\xi|^{-1})^6$,
because $L_0^{24}/t\le|\xi|^{-1}$ and $t^{-1}\le\min(1,|\xi|^{-1})$ ($t\ge1$, $t\ge|\xi|$). Finally $L_0^{n^6+24n^7}=b^{(6n+2)(n^6+24n^7)}
\le b^{2000n^9}$. Altogether $|I|\,|c_F\pVtwI_j(p,q;\omega)|\le\Theta b^{2000n^9}\pVtwell_{k-n^7}(|\xi|^{-1})H_j(p)H_j(q)$.

\emph{(E3).} Let $t\ge1$, $T=tL_0^{11n}$, $j=0$ (heads of length $0$ are heads for $\Gamma_{L_0}$; $D_0=1$) and
$f=\one_{G_1\setminus B(T)}\gfmaj_0$. For $x\notin B(T)$, Lemma~\ref{p5:gf:V9:PC:far} ($L=L_0$, $T\ge L_0^{11n}$) gives every active point
an $a$ with $\gfdp_a\ge T^2/\pi\ge(T/2)^2\ge t^2$ ($L_0^{11n}\ge2$); Proposition~\ref{p5:gf:V9:GA:deep} with $\sigma=t^{-2}$ and $V=V_\C$
gives $\gfmaj_0(x)^2\le t^{-2\tilde k}V_\C^2\gfWP_0(x)$. So the gain hypothesis of Proposition~\ref{p5:gf:V9:PC:sum} holds (trivially in
$B(T)$), and, dropping $|I|\ge1$, $c_F\int_{G_1\setminus B(tL_0^{11n})}\gfmaj_0\,d\pVtwgm\le\Theta L_0^{10^9n^4}L_0^{24k}t^{10^8n^4}t^{-\tilde k}$.
\end{proof}

\subsubsection*{The level places}
Throughout, $A=\pVtwA$ for a conjugation-stable finite set $\Sfin$ of finite places (the same holds verbatim for every
conjugation-stable subset), $O=\pVtwO$, $|\cdot|=|\cdot|_\Sfin$, $\vol(O)=1$, and the data are admissible, so $k\ge n^7$ and $n\ge10^5$
(F1). We use: $O=\prod_wO_w$ is a finite product of complete discrete valuation rings, with idempotents $e_w\in O$; every
$O$-submodule $X$ of $A$ is $\bigoplus_we_wX$; every ideal of finite index of $O$ is $cO$ with $c\in O\cap A^\times$, of index
$[O:cO]=|c|^{-1}$; for $c\in A^\times$, $\vol(cX)=|c|\vol(X)$. Let $\zeta_O(s)=\sum_I[O:I]^{-s}$ over the ideals of finite index.

\begin{lemma}[\AnalysisTag{ANA}\enspace $\pVtwA$ is a place]\label{p5:gf:V9:PS:place}
$\pVtwA$ with the involution induced by complex conjugation, $dc$ ($\vol O=1$), $\vartheta\in O$ with $\vartheta+\bar\vartheta=1$, a skew unit
$\delta\in O^\times$, $\nu_{\mathrm{sk}}$ as in \S\ref{p5:B2b:ss:L4}, $|\cdot|_\Sfin$, $\psi_\Sfin$, $G_\psi=\one_O$ and $\gfcpsi=1$ satisfies
\ref{p5:gf:V9:Pl1}--\ref{p5:gf:V9:Pl5}. \ref{p5:gf:V9:Pl5} uses
\textup{[B1]} $\{z\in A:\psi_\Sfin(cz)=1\text{ for all }c\in O\}=O$, which is Lemma~\ref{p5:gf:V9:B1} below.
\end{lemma}

\begin{proof}
\ref{p5:gf:V9:Pl1}: $\vartheta,\delta$ exist as $E/E^+$ is unramified at all finite places (\S\ref{p5:B2b:ss:L4}). The map
$(\beta',\beta)\mapsto\vartheta\delta^{-1}\beta'+\beta$ is a topological isomorphism $A^-\times A^-\to A$, with inverse
$c\mapsto(\delta(c+\bar c),\,c-\vartheta(c+\bar c))$ (note $\overline{\vartheta\delta^{-1}\beta'}=\bar\vartheta\delta^{-1}\beta'$, so the trace of
$\vartheta\delta^{-1}\beta'+\beta$ is $\delta^{-1}\beta'$). The image of $dc$ under the inverse is a Haar measure of $A^-\times A^-$, hence
$\kappa(\nu_0\times\nu_0)$ for a Haar measure $\nu_0$ of $A^-$ and some $\kappa>0$ (uniqueness of Haar measure); $\nu_{\mathrm{sk}}=\kappa^{1/2}\nu_0$.
\ref{p5:gf:V9:Pl2}: multiplicativity is that of the normalised absolute values; conjugation maps $E_w$ isomorphically onto
$E_{\bar w}$ and preserves normalised absolute values, so $|\bar c|=|c|$; $|-c|=|c|$. For $X\in GL_m(A)$ write $X$ (componentwise) as
a product of elementary matrices, permutation matrices and a diagonal matrix (Gauss elimination over each field $E_w$); a
transvection $v\mapsto v+ce_iv_j$ preserves Haar measure (Fubini and translation invariance in the $i$-th coordinate), a permutation
does, and $\operatorname{diag}(d_1,\dots,d_m)$ multiplies it by $\prod|d_i|=|\det X|$; so $v\mapsto Xv$ carries $dv$ to $|\det X|^{-1}dv$.
\ref{p5:gf:V9:Pl3}: the non-units are the $c$ with some component $0$, a null set; $g(c)=\prod_w|c_w|_w^{-1/2}$ ($=\infty$ off
$A^\times$) is locally integrable: each factor is locally integrable on $E_w$ (bounded away from $0$, and
$\int_{O_w}|c|_w^{-1/2}dc=\sum_{e\ge0}(1-q_w^{-1})q_w^{-e}q_w^{e/2}<\infty$), and $g$ is a product of functions of separate coordinates (Fubini). \ref{p5:gf:V9:Pl4}: $\psi_\Sfin$ is a continuous unitary character
(\S\ref{p5:B2b:ss:statements}). \ref{p5:gf:V9:Pl5}: $G_\psi=\one_O$ is continuous ($O$ is open and closed), integrable, $G_\psi(0)=1$. As
$v\mapsto\bar v$ maps $O$ onto $O$, $\int_O\psi_\Sfin(\bar vz)\,dv=\int_O\psi_\Sfin(vz)\,dv$, which is $\vol(O)=1$ if $\psi_\Sfin(Oz)=1$ and $0$
otherwise (a nontrivial character of the compact group $O$ has integral $0$). By [B1] it is $\one_O(z)$, and
$\int_A\one_O=1=\gfcpsi$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace self-duality of $O$ for $\psi_\Sfin$; base item {[B1]}]\label{p5:gf:V9:B1}
For $y\in\pVtwA$: $\psi_\Sfin(cy)=1$ for all $c\in\pVtwO$ if and only if $y\in\pVtwO$.
\end{lemma}

\begin{proof}
\emph{Notation.} For a finite place $v$ of $E$ above the prime $p$ let $T_v=\mathrm{Tr}_{E_v/\Q_p}$ and
$D_v=\{x\in E_v:T_v(x\mathcal O_v)\subset\Z_p\}$, an $\mathcal O_v$-submodule of $E_v$. The character is $\psi_\Sfin(x)=\psi_f(-\varpi^{-1}\iota_\Sfin(x))$
with $\psi_f$ the finite part of $\psi_\Q\circ\mathrm{tr}_{E/\Q}$ (Part~III, Definition~\xref{p3:def:bessel}(c)); so
$\psi_f(x)=\prod_p\psi_p\bigl(\sum_{v\mid p}T_v(x_v)\bigr)$, where $\psi_p(t)=e^{2\pi i\{t\}_p}$ is the $p$-component of the standard
character, whose kernel is exactly $\Z_p$. By definition \cite[Ch.~III, (2.1), p.~195]{Neukirch1999} the different of $E$ is the inverse
of Dedekind's complementary module $\{x\in E:\mathrm{Tr}_{E/\Q}(x\mathcal O_E)\subset\Z\}$; as $\varpi$ generates the different
(Part~III, Definition~\xref{p3:def:bessel}(c)), the complementary module is $\varpi^{-1}\mathcal O_E$. In $\Q_p$,
$\mathrm{Tr}_{E/\Q}(x)=\sum_{v\mid p}T_v(x)$ for $x\in E$ ($E\otimes_\Q\Q_p=\prod_{v\mid p}E_v$), and $T_v(\mathcal O_v)\subset\Z_p$. Fix
$0\ne D\in\Z$ with $D\varpi^{-1}\in\mathcal O_E$ (the constant term of the minimal polynomial of $\varpi$ over $\Z$ will do).

\emph{Step 1: $\varpi^{-1}\mathcal O_v\subset D_v$ for every finite $v$.} Let $v\mid p$, $a_v\in\mathcal O_v$ and $N>\mathrm{ord}_p(D)$. By the Chinese
remainder theorem ($\mathcal O_E/p^N\mathcal O_E\cong\prod_{v'\mid p}\mathcal O_{v'}/p^N\mathcal O_{v'}$) there is $a\in\mathcal O_E$ with
$a-a_v\in p^N\mathcal O_v$ and $a\in p^N\mathcal O_{v'}$ for the other $v'\mid p$. Then $\mathrm{Tr}_{E/\Q}(\varpi^{-1}a)\in\Z$. Since
$p^N\varpi^{-1}=(p^N/D)(D\varpi^{-1})$ is integral at every $v'\mid p$, the elements $\varpi^{-1}a$ (at $v'\ne v$) and $\varpi^{-1}(a-a_v)$ (at $v$) are
integral, with traces in $\Z_p$. Hence $T_v(\varpi^{-1}a_v)\in\Z_p$; as $a_v$ was arbitrary, $\varpi^{-1}\mathcal O_v\subset D_v$.

\emph{Step 2: $D_v\subset\varpi^{-1}\mathcal O_v$.} Otherwise the $\mathcal O_v$-module $D_v$ contains $\pi_v^{-1}\varpi^{-1}\mathcal O_v$
($\pi_v$ a uniformiser). Let $v\mid p$, $N\ge1$, $r=\mathrm{ord}_v(p^N)$; by the Chinese remainder theorem choose $b\in\mathcal O_E$ with
$\mathrm{ord}_v(b)=r-1$ and $b\in p^N\mathcal O_{v'}$ for the other $v'\mid p$, and put $y=p^{-N}b$: $\mathrm{ord}_v(y)=-1$ and $y$ is integral at
every finite place $v'\ne v$. Let $x=\varpi^{-1}y$ and $c\in\mathcal O_E$. For every prime $\ell$, $\mathrm{Tr}_{E/\Q}(xc)=\sum_{v'\mid\ell}T_{v'}(xc)\in\Z_\ell$,
because $xc\in\varpi^{-1}\mathcal O_{v'}\subset D_{v'}$ for $v'\ne v$ (Step~1) and $xc\in\pi_v^{-1}\varpi^{-1}\mathcal O_v\subset D_v$. So
$\mathrm{Tr}_{E/\Q}(xc)\in\Q\cap\bigcap_\ell\Z_\ell=\Z$, $x$ lies in the complementary module $\varpi^{-1}\mathcal O_E$, and $y\in\mathcal O_E$,
against $\mathrm{ord}_v(y)=-1$.

\emph{Step 3.} If $y\in\pVtwO$ and $c\in\pVtwO$, then $\psi_\Sfin(cy)=\prod_p\psi_p\bigl(\sum_{w\in\Sfin,\,w\mid p}T_w(-\varpi^{-1}c_wy_w)\bigr)=1$ by
Step~1. Conversely, let $\psi_\Sfin(cy)=1$ for all $c\in\pVtwO$ and let $w\in\Sfin$, $w\mid p$. For $c$ with only the component $c_w$,
$\psi_\Sfin(cy)=\psi_p(T_w(-\varpi^{-1}y_wc_w))$, so the subgroup $T_w(\varpi^{-1}y_w\mathcal O_w)$ of $\Q_p$ lies in $\ker\psi_p=\Z_p$; that is,
$\varpi^{-1}y_w\in D_w=\varpi^{-1}\mathcal O_w$ (Step~2), and $y_w\in\mathcal O_w$.
\end{proof}

\begin{unnumberedremark}[Relation to the literature]
This is the classical computation of the dual of $\mathcal O_v$ under the standard
character composed with the trace (as in Tate's thesis \cite{Tate1950}). It is proved here from the definition of the
different \cite[Ch.~III, (2.1), p.~195]{Neukirch1999}, for the finite product $\pVtwA$ and the character twisted by $-\varpi^{-1}$.
\end{unnumberedremark}
 Both inclusions of [B1] are used: ``$\supset$'' (that $\psi_\Sfin$ is trivial on $O$) throughout \S\ref{p5:sec:tower}; ``$\subset$'' here
(for $\gfcpsi=1$) and, as property \ref{p5:gf:V13:Psi2} of the proof of Proposition~\ref{p5:B2b:prop:volK}, in
Lemma~\ref{p5:gf:V13:density}, hence in Lemma~\ref{p5:gf:V9:PS:block} (axiom \ref{p5:gf:V9:G14} at $\Sfin$).

\begin{lemma}[\NumberTag{LIN}\enspace the place datum at $\Sfin$]\label{p5:gf:V9:PS:datum}
Take the lattice datum of \S\ref{p5:B2b:ss:finite}: the basis of $\mathfrak M_0^\flat$, in which $\mathbf G$ is unimodular over $O$;
$m=3\varrho+6$ further hyperbolic pairs and $|\iota|=k-(6\varrho+13)$ orthonormal vectors in the middle block; $M$ the level unit ($M\in O$, $\bar M=M$); $\gfcl=\{(\omega_1,\omega_2):\omega_1\in O^r,\ M^{-1}(\omega_1-\omega_2)\in O^r\}$;
$K_{\mathrm{box}}=K_\Sfin=G\cap GL_r(O)$; $\gfpos=\{y^{-1}uy:y\in G,u\in\sfU\}\cdot K_\Sfin(M)$; $\theta_\varrho$ and $\mu_H$ as there. Then
\ref{p5:gf:V9:D1}--\ref{p5:gf:V9:D4} hold. Moreover $k'=k-6m-5$, $\tilde k=k-7m-3n-6$, and
$\tilde k\ge k-10^7n^4$; $m\le9n$, $m-1=3\varrho+5<9n$, $2(2m+2)\le|\iota|$, and $\zeta_O(m-1)\le2$.
\end{lemma}

\begin{proof}
\emph{The middle block.} For orthonormal $x,x'$ and $c\in O$ with $\bar cc=-1$ (it exists: Step~4(a) of the proof of Proposition~\ref{p5:B2b:prop:topfinite}), the vectors
$u=x+cx'$, $u'=\vartheta x-\bar\vartheta cx'$ are integral, $h(u,u)=1+\bar cc=0$, $h(u',u')=\bar\vartheta\vartheta(1+\bar cc)=0$,
$h(u,u')=\vartheta-\bar\vartheta\,\bar cc=\vartheta+\bar\vartheta=1$ ($h$ is conjugate linear in the first variable), and the change of basis
$\bigl(\begin{smallmatrix}1&\vartheta\\c&-\bar\vartheta c\end{smallmatrix}\bigr)$ has determinant $-c$, a unit. For the first pair, with
$v=x_{k_0}/\bar\pi_N+z/N$ ($h(v,v)=0$, $h(v,z)=-1$, $h(z,z)=-N$): $u_1=-v$ and $u_2=z-N\vartheta v$ satisfy $h(u_1,u_2)=1$,
$h(u_2,u_2)=-N+N\bar\vartheta+N\vartheta=0$. This gives an integral basis of $V_{\mathrm{mid}}$ of the required shape, related to the
lattice basis by a matrix in $GL(O)$, so $|\det\mathbf G|=1$. The counts: $k+1=|\iota|+2m+2$ with $m=3\varrho+6$, $|\iota|=k-6\varrho-13$
(here $k\ge1000(2\varrho+2)$ by (F1)); $k'=|\iota|-2(2m+2)=k-6m-5$, $\tilde k=k'-3n-1-m=k-7m-3n-6\ge k-24n-27\ge k-10^7n^4$;
$m=3\varrho+6\le9n$; $2(2m+2)=12\varrho+28\le k-6\varrho-13$. $\zeta_O(3\varrho+5)^n\le1+2^{-n}$ (proof of
Proposition~\ref{p5:B2b:prop:volK}) gives $\zeta_O(m-1)\le2$.

\ref{p5:gf:V9:D1}: $M\in O\cap A^\times$, $\bar M=M$. \ref{p5:gf:V9:D2}: $\gfcl$ is open ($O^r$ is open) and contains $(0,0)$; it lies in
the image of the compact set $O^r\times O^r$ under $(a,b)\mapsto(a,a-Mb)$. \ref{p5:gf:V9:D3}: $K_\Sfin$ is a compact open subgroup;
$\gfpos=\bigcup_{s}sK_\Sfin(M)$ is open, hence measurable. \ref{p5:gf:V9:D4}: $\mu_H$ is the right Haar measure of $H(\pVtwA)$ with
$\mu_H(H\cap K_\Sfin)=1$; it is nonzero, $\sigma$-finite, right invariant, and gives mass $\le1$ to $\{h:\sfU hy\cap K_\Sfin\ne\emptyset\}$
(\S\ref{p5:B2b:ss:finite}, ``The lattice datum''). $\theta_\varrho$: Lemma~\ref{p5:B2b:lem:thetatop}(a).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the gauges at $\Sfin$]\label{p5:gf:V9:PS:gauge}
Let $\alpha\in O\cap A^\times$ with $\bar\alpha=\alpha$, and let $\Gamma_\alpha$ be given by $\gfsz j=\{c:\alpha^jc\in O\}=\alpha^{-j}O$ and
$\gfLam=2/|\alpha|$. Then $\Gamma_\alpha$ satisfies \ref{p5:gf:V9:Sz1}--\ref{p5:gf:V9:Sz5}, \ref{p5:gf:V9:G1}--\ref{p5:gf:V9:G13} and
\ref{p5:gf:V9:G15} (Lemma~\ref{p5:gf:V9:PS:common}), and \ref{p5:gf:V9:G14} by Lemma~\ref{p5:gf:V9:PS:block} below. For $\alpha=1$, size $j$
means integral for every $j$, and $\gfLam=2$.
\end{lemma}

\begin{proof}
\ref{p5:gf:V9:Sz1}: $\alpha^{i+j}ab=(\alpha^ia)(\alpha^jb)$. \ref{p5:gf:V9:Sz2}: $\alpha^i\sum c_k\in O$, so $\alpha^{i+1}\sum c_k\in O$.
\ref{p5:gf:V9:Sz3}: $\alpha^j\bar c=\overline{\alpha^jc}$ and $O$ is conjugation stable. \ref{p5:gf:V9:Sz4}, \ref{p5:gf:V9:Sz5}: $\alpha\in O$,
and $\mathbf G,\mathbf G^{-1}$ are integral (unimodular). \ref{p5:gf:V9:G1}: $\alpha^{-j}O$ is compact. \ref{p5:gf:V9:G2}: $|\alpha|\le1$, so
$2\le2/|\alpha|<\infty$. \ref{p5:gf:V9:G3}, \ref{p5:gf:V9:G13}: Lemma~\ref{p5:gf:V9:PS:datum}. \ref{p5:gf:V9:G4}: $\gfcpsi=1$.
\ref{p5:gf:V9:G5}--\ref{p5:gf:V9:G8}: $M$, the basis, $\vartheta\delta^{-1}$ and the elements of $K_\Sfin$ are integral, and $\alpha\in O$.
\ref{p5:gf:V9:G9}: $\omega_1$ and $M^{-1}(\omega_1-\omega_2)$ are integral. \ref{p5:gf:V9:G10}: if $\alpha M^{-1}\in O$, take $c=\alpha^{i+1}$; then
$\alpha^{i+2}c^{-1}=\alpha\in O$, and for $\omega_1,\omega_2$ of size $i$: $c\omega_1=\alpha(\alpha^i\omega_1)$ is integral and
$M^{-1}(c\omega_1-c\omega_2)=(\alpha M^{-1})(\alpha^i\omega_1-\alpha^i\omega_2)$ is integral. \ref{p5:gf:V9:G11}: if $\alpha^ju\in O$ then
$|\alpha^ju|\le1$, so $|u|\le|\alpha|^{-j}\le\gfLam^j$. \ref{p5:gf:V9:G12}: $\vol(\alpha^{-j}O)=|\alpha|^{-j}\le\gfLam^{j+1}$.
\ref{p5:gf:V9:G14}: by Lemma~\ref{p5:gf:V9:PS:block} with $u=\alpha^j$, the mass is $\le\zeta_O(m-1)|\alpha|^{-j(2m+1)}\le2(2/|\alpha|)^{j(2m+1)}\le
\gfLam^{j(2m+1)+1}\le\gfLam^{(2m+2)(j+1)}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace block lemma at $\Sfin$]\label{p5:gf:V9:PS:block}
Let $b=2m+2$ with $m$ as in Lemma~\ref{p5:gf:V9:PS:datum}, and let $(\lambda_\beta)_{\beta\in A^-}$ be the Gelfand--Leray measures of
$A^b$ for the form $v\mapsto v^*v$, $\lambda_\beta=\mu^{A^b}_{\delta^{-1}\beta}$ (\S\ref{p5:B2b:ss:tower}, ``Floor measures''; they exist by
Lemma~\ref{p5:B2b:lem:GL}(a),(d), as $b\ge2$). Then
$(\lambda_\beta)$ is an $s$-finite kernel which disintegrates Haar measure of $A^b$ along $v\mapsto v^*v$ with respect to $\nu_{\mathrm{sk}}$,
$\beta\mapsto\int f\,d\lambda_\beta$ is finite and continuous for $f\ge0$ continuous with compact support, and
$\lambda_\beta\{v:uv\in O^b\}\le\zeta_O(m)\,|u|^{-(b-1)}\le\zeta_O(m-1)|u|^{-(2m+1)}$ for every $\beta$ and every unit $u$.
\end{lemma}

\begin{proof}
By Lemma~\ref{p5:B2b:lem:GL}(d) the standard basis of $A^b$ can be changed into a hyperbolic basis, so by Lemma~\ref{p5:B2b:lem:GL}(a) the
Gelfand--Leray measures exist and have the disintegration and continuity properties (GL2), (GL3); the Gram matrix of the form is the
identity, in $GL_b(O)$. \emph{Measurability and $s$-finiteness.} For a compact open box $B$, $\one_B$ is continuous with
compact support, so $\beta\mapsto\lambda_\beta(B)$ is continuous; by the monotone class theorem $\beta\mapsto\lambda_\beta(X)$ is measurable
for every Borel $X$, so $(\lambda_\beta)$ is a kernel. The sets $B_j=\alpha_0^{-j}O^b\setminus\alpha_0^{-j+1}O^b$ ($j\ge1$, $\alpha_0$ a
uniformiser product, i.e.\ any integral unit with $|\alpha_0|<1$) together with $B_0=O^b$ partition $A^b$, and
$\sup_\beta\lambda_\beta(B_j)<\infty$ by the bound below; so $\lambda=\sum_j\lambda(\cdot\cap B_j)$ is a sum of finite kernels.
\emph{Scaling.} Let $u$ be a unit and $\mu'_\gamma$ the image of $\lambda_{u\bar u\gamma}$ under $v\mapsto u^{-1}v$ (it is carried by
$\{v^*v=\delta^{-1}\gamma\}$). For Borel $f\ge0$, using $\vol(cX)=|c|\vol(X)$ in each coordinate and the substitution $\beta=u\bar u\gamma$,
which scales $\nu_{\mathrm{sk}}$ by $|u\bar u|^{1/2}=|u|$ (proof of Proposition~\ref{p5:B2b:prop:integration}(i)),
\[
\int f\,dv=|u|^{-b}\int f(u^{-1}w)\,dw=|u|^{-b}\int\!\!\int f(u^{-1}w)\,d\lambda_\beta(w)\,d\nu_{\mathrm{sk}}(\beta)
=|u|^{1-b}\int\!\!\int f\,d\mu'_\gamma\,d\nu_{\mathrm{sk}}(\gamma),
\]
and $\gamma\mapsto|u|^{1-b}\int f\,d\mu'_\gamma$ is continuous for $f\in C_c$. (GL2) for a general Borel $F\ge0$ on the product follows,
because $\mu'_\gamma$ is carried by $\{v^*v=\delta^{-1}\gamma\}$, so that $F(v^*v,v)=F(\delta^{-1}\gamma,v)$ $\mu'_\gamma$-almost everywhere. By uniqueness of the Gelfand--Leray measures
(Lemma~\ref{p5:B2b:lem:GL}(b)),
$\lambda_\gamma=|u|^{1-b}\mu'_\gamma$. Hence $\lambda_\gamma(u^{-1}O^b)=|u|^{1-b}\lambda_{u\bar u\gamma}(O^b)$, and Lemma~\ref{p5:gf:V13:density}
(free module $A^b$, Gram matrix $1\in GL_b(O)$, $d_V=b=2m+2\ge2m+1$) gives $\lambda_{u\bar u\gamma}(O^b)\le\zeta_O(m)\le\zeta_O(m-1)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace common vectors at $\Sfin$]\label{p5:gf:V9:PS:common}
Let $\alpha$ be as in Lemma~\ref{p5:gf:V9:PS:gauge}, $y\in K_\Sfin$, $x\in\gfpos$ and $v$ a $\varrho\times k'$ matrix over $A$. Then
$\mathcal W(y,x,v)$ has a common bound for the sizes of $\Gamma_\alpha$ and the constant $2/|\alpha|$.
\end{lemma}

\begin{proof}
\emph{An integral family of common vectors.} Write $x=y_1^{-1}u_1y_1\kappa$ ($y_1\in G$, $u_1\in\sfU$, $\kappa\in K_\Sfin(M)$), and let
$N=y_1y^{-1}\iota_{X'}$ ($r\times k'$). Let $C$ be the $3\varrho\times k'$ matrix with the rows of $v$, the rows $e^*_a$ of $N$ and the rows
$e_a$ of $(u_1^{-1}-1)N$ ($a<\varrho$). Componentwise at each $w$, $\Lambda_w=\ker C\cap O_w^{k'}$ is a saturated submodule of $O_w^{k'}$ (if
$\pi_w\lambda\in\Lambda_w$ with $\lambda\in O_w^{k'}$ then $\lambda\in\Lambda_w$), so $O_w^{k'}/\Lambda_w$ is torsion free, hence free, and
$\Lambda_w$ is a direct summand of rank $\dim\ker C_w\ge k'-3\varrho$ (structure of finitely generated modules over a principal ideal
domain). So there is $V\in GL_{k'}(O)$ whose last $d:=k'-3\varrho$ columns $Y$ (a $k'\times d$ matrix) satisfy $CY=0$. Let $t\in O^d$ and
$\omega=Yt$. Then $v\omega=0$. For $u\in\sfU$ the matrix $u-1$ has, outside the rows $e_a$, nonzero entries only in the columns $e^*_b$
(each $e_b$ and each middle vector is moved by $u$ only by a combination of the $e_c$). Since the rows $e^*_b$ of $NY$ vanish and the rows
$e_a$ of $(u_1^{-1}-1)NY$ vanish, $(u_1^{-1}-1)NY=0$. Hence, with $\Omega=y^{-1}\iota_{X'}\omega$ (integral: $y\in K_\Sfin$ and the basis
and $Yt$ are integral),
\[
(yx)^{-1}\iota_{X'}\omega=\kappa^{-1}y_1^{-1}u_1^{-1}y_1y^{-1}\iota_{X'}\omega=\kappa^{-1}y_1^{-1}(N\,Yt)=\kappa^{-1}\Omega ,
\]
and $M^{-1}(\Omega-\kappa^{-1}\Omega)=M^{-1}(1-\kappa^{-1})\Omega$ is integral ($\kappa^{-1}\in K_\Sfin(M)$). So $(\Omega,\kappa^{-1}\Omega)\in\gfcl$:
every $Yt$, $t\in O^d$, lies in $\mathcal W$.

\emph{The bound.} For $w\in A^d$ let $\hPc(w)=\vol(\sum_iOw_i)^{-1}$, i.e.\ $|t_w|^{-1}$ if the module $\sum_iOw_i$ is $t_wO$ with
$t_w\in A^\times$, and $\infty$ otherwise; it is measurable ($\hPc(w)=\prod_wq_w^{\min_i\operatorname{ord}_w(w_i)}$). Put $\phi(u)=\hPc(Y^*u)$.
\ref{p5:gf:V9:CB1}: as $t$ runs over $O^d$, $u^*Yt=(Y^*u)^*t$ runs over $\overline{\sum_iO(Y^*u)_i}=\bar t_{Y^*u}O$, of volume
$|t_{Y^*u}|=\phi(u)^{-1}$ (if $\phi(u)=\infty$ there is nothing to prove). \ref{p5:gf:V9:CB2}: for close pairs
$(\omega_1,\omega_2),(\omega'_1,\omega'_2)$ write $\omega_1-\omega_2=Mb$, $\omega'_1-\omega'_2=Mb'$ with $b,b'$ integral; then
$M^{-1}(h(\omega_1,\omega'_1)-h(\omega_2,\omega'_2))=h(\omega_1,b')+h(b,\omega'_1)-M\,h(b,b')\in O$ ($\bar M=M$, $\mathbf G$ integral), so
$\Delta\subset O$. If $(cu)^*\omega\in\Delta$ for all $\omega\in\mathcal W$, testing $\omega=Ye_i$ gives $\bar c\,\overline{(Y^*u)_i}\in O$,
i.e.\ $c(Y^*u)_i\in O$ for all $i$, i.e.\ $c\,t_{Y^*u}\in O$; the set of such $c$ is $t_{Y^*u}^{-1}O$, of volume $\phi(u)$.
\ref{p5:gf:V9:CB3}: first, for $s\le d$, $\int_{O^d}\hPc(w)^s\,dw\le\zeta_O(d-s)$: the $w$ with $\sum Ow_i$ not of finite index in $O$ form a
null set, and $\vol\{w\in O^d:\sum Ow_i=I\}\le\vol(I^d)=[O:I]^{-d}$, so the integral is $\le\sum_I[O:I]^{s-d}$. Now $u\mapsto V^*u$
preserves Haar measure and maps $\alpha^{-j}O^{k'}$ onto itself ($V^*\in GL_{k'}(O)$); it maps $Y^*u$ to the last $d$ coordinates. Hence,
substituting $w=\alpha^{-j}w'$ in those coordinates ($\hPc(\alpha^{-j}w')=|\alpha|^j\hPc(w')$, $dw=|\alpha|^{-jd}dw'$),
\[
\int_{\alpha^{-j}O^{k'}}\phi^{\tilde k}=\vol(\alpha^{-j}O)^{3\varrho}|\alpha|^{-jd}|\alpha|^{j\tilde k}\int_{O^d}\hPc^{\tilde k}
\le|\alpha|^{-j(3\varrho+d-\tilde k)}\zeta_O(d-\tilde k).
\]
Here $d-\tilde k=k'-3\varrho-\tilde k=3n+1+m-3\varrho=m+4$, and $\zeta_O(m+4)\le\zeta_O(m-1)\le2$. So the integral is
$\le2|\alpha|^{-j(3\varrho+m+4)}\le(2/|\alpha|)^{j(3\varrho+m+4)+1}\le(2/|\alpha|)^{99n(j+1)}$, as $3\varrho+m+4\le6n+7\le99n$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace non-orthogonal values]\label{p5:gf:V9:PS:pair}
Let $Z$ be intermediate and $W=W_Z$. If $\langle W(y),W(y')\rangle\ne0$, there are $u,u'\in\sfU$ with $uy\in K_\Sfin$ and
$(uy)^{-1}u'y'\in K_\Sfin(M)$. In particular, if $\langle W(y),W(yx)\rangle\ne0$ then $x\in\gfpos$, $y$ is near at every $l\le\varrho$, and
$M^{-1}(u'yx-uy)$ is integral.
\end{lemma}

\begin{proof}
Some coordinate $c$ has $\chi(yc^{-1})\ne0\ne\chi(y'c^{-1})$, so $yc^{-1}=u^{-1}\kappa_1$, $y'c^{-1}=u'^{-1}\kappa_2$ with $u,u'\in\sfU$,
$\kappa_i\in K_\Sfin(M)$. Then $uy=\kappa_1c\in K_\Sfin$ ($c\in Z\subset K_\Sfin$) and $(uy)^{-1}u'y'=c^{-1}\kappa_1^{-1}\kappa_2c\in K_\Sfin(M)$
(normal in $K_\Sfin$). For $y'=yx$: $x=y^{-1}(u'^{-1}u)y\cdot\kappa$ with $\kappa=(uy)^{-1}u'yx\in K_\Sfin(M)$, so $x\in\gfpos$; $uy\in
K_\Sfin$ with $u\in\sfU\subset R^{(l)}$; and $M^{-1}(u'yx-uy)=uy\,M^{-1}(\kappa-1)$ is integral.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace depth at $\Sfin$]\label{p5:gf:V9:PS:ideal}
For $a<\varrho$ and $y,x\in G$, $\gfSt_a(y;x)=cO$ for some $c\in A^\times$, and $\gfdp_a(y;x)=|c|^{-1}$. If $y$ is near at $a+1$, then
$c\in O$, so $\gfSt_a$ is an ideal of $O$ and $\gfdp_a$ its index.
\end{lemma}

\begin{proof}
If $\omega,\tilde\omega$ are stable with witnesses $\omega',\tilde\omega'$ and $s\in O$, then $s\omega+\tilde\omega$ is stable with witness
$s\omega'+\tilde\omega'$: orthogonality and congruence below $a$ are linear conditions, and $\gfcl$ is an $O$-submodule of $V\times V$. So
$\gfSt_a$ is an $O$-submodule of $A$; it is open and has compact closure (after Definition~\ref{p5:gf:V9:def:depth}). Hence each $e_w\gfSt_a$ is a
nonzero bounded open $O_w$-submodule of $E_w$, i.e.\ $\pi_w^{k_w}O_w$, and $\gfSt_a=\bigoplus_we_w\gfSt_a=cO$ with $c=(\pi_w^{k_w})_w$; its
volume is $|c|$. If $\xi\in R^{(a+1)}$ and $\xi y\in K_\Sfin$, then for stable $\omega$ the vector $\xi\omega=(\xi y)(y^{-1}\omega)$ is integral, so
$h(e_a,\xi\omega)\in O$; and $h(e_a,\xi\omega)=h(\xi^{-1}e_a,\omega)=h(e_a,\omega)$, because $\xi^{-1}e_a-e_a\in\langle e_b:b<a\rangle$ and $\omega$ is
orthogonal below $a$. So $\gfSt_a\subset O$, i.e.\ $c\in O$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace far means deep at $\Sfin$]\label{p5:gf:V9:PS:far}
Let $Z$ be intermediate, $W=W_Z$, $j\le\varrho$, $\alpha$ as in Lemma~\ref{p5:gf:V9:PS:gauge}, $p,q$ heads of length $j$ for $\Gamma_\alpha$, and
$M^{-1}$ of $\Gamma_\alpha$-size $1$ if $j\ne0$. Let $x\in G$, let $c\in O\cap A^\times$ divide every common denominator of $M^{-1}(x-1)$ (i.e.\
$\varepsilon\in O$ and $\varepsilon M^{-1}(x-1)$ integral imply $\varepsilon\in cO$), and let $\sigma\in[0,1)$ with
$|c|(2/|\alpha|)^{990n^2}\le\sigma^{400n^2}$. Then every active point $y$ at $x$ has some $a$ with $j\le a<\varrho$ and
$\vol\gfSt_a(y;x)\le\sigma^2$, i.e.\ $\gfdp_a(y;x)\ge\sigma^{-2}$.
\end{lemma}

\begin{proof}
Suppose $\vol\gfSt_a>\sigma^2$ for all $a$ with $j\le a<\varrho$. By Lemma~\ref{p5:gf:V9:PS:pair} $y$ is near at every level, so by
Lemma~\ref{p5:gf:V9:PS:ideal} $\gfSt_a=c_aO$ with $c_a\in O$, $|c_a|>\sigma^2$. Put $C=\prod_{j\le a<\varrho}c_a\bar c_a\in O$ ($\bar C=C$,
$|C|\ge\sigma^{4(\varrho-j)}\ge\sigma^{4n}$) and $\beta=\alpha^{10n}C$, an integral self-conjugate unit. Apply
Proposition~\ref{p5:gf:V9:FD:far}(b) with the gauge $\Gamma_\alpha$ for the heads and $\Gamma_\beta$ for the conclusion: $p,q$ are heads for $\Gamma_\alpha$;
$M^{-1}$ has $\Gamma_\alpha$-size $1$ if $j\ne0$; if $\alpha^{10n}s\in O$ then $\beta s=C\alpha^{10n}s\in O$, so $\Gamma_\alpha$-size $10n$ implies
$\Gamma_\beta$-size $1$; with $u,u'$ from Lemma~\ref{p5:gf:V9:PS:pair}, $uy,u'yx\in K_\Sfin$ and $M^{-1}(u'yx-uy)$ is integral, hence of
$\Gamma_\beta$-size $2$; $w_p^{-1}y$ and $w_q^{-1}yx$ are near at $j$ ($y$ is active); and $c_a\in\gfSt_a$ with $\beta c_a^{-1}=\alpha^{10n}(C/c_a)\in O$
for $j\le a<\varrho$. So $\beta^{99n}M^{-1}(x-1)$ is integral, and $\beta^{99n}\in cO$, whence $|\beta|^{99n}\le|c|$. Thus
$|\alpha|^{990n^2}\sigma^{396n^2}\le|c|\le\sigma^{400n^2}|\alpha|^{990n^2}2^{-990n^2}$. If $\sigma=0$ this contradicts $|c|>0$; if
$0<\sigma<1$ it gives $2^{990n^2}\le\sigma^{4n^2}\le1$, a contradiction.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace a gauge for given heads at $\Sfin$]\label{p5:gf:V9:PS:head}
Let $Z$, $W=W_Z$, $j\le\varrho$, $p,q$, $K\in\N_0$, and suppose $\gfmaj_j\not\equiv0$. Then there is $\alpha\in O\cap A^\times$, $\bar\alpha=\alpha$,
such that $p,q$ are heads of length $j$ for $\Gamma_\alpha$, $M^{-1}$ has $\Gamma_\alpha$-size $1$ (if $j\ne0$), $p_i^{-1}-q_i^{-1}$ has
$\Gamma_\alpha$-size $1$ for $i<j$, and $\gfLam^E\le(2/|M|)^K\Lambda^\Sfin_j(p)\Lambda^\Sfin_j(q)$ whenever $4E\le K$, where in
$\Lambda^\Sfin_j$ the exponent $n^6$ is replaced by $K$, i.e.\ $\Lambda_j(p)=\prod_{l<j}\one[P_l(p)\in O]|P_l(p)|^{-K/2}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{p5:gf:V9:PC:support} with the gauge $\Gamma_1$ (where size $9n$ means integral), $P'_l(p),P'_l(q)\in O$ for $l\le j$. Let
$\beta_p=\prod_{l=1}^jP'_l(p)\in O$; then $\beta_p/P'_l(p)\in O$ for $l\le j$, $\beta_p/p_i=P'_i(p)\prod_{l\ne i+1}P'_l(p)\in O$ for $i<j$, and
$|\beta_p|^{-K/2}=\prod_{l<j}|P_l(p)|^{-K/2}=\Lambda_j(p)$ (all indicators are $1$). Define $\beta_q$ likewise and
$\alpha=M\beta_p\bar\beta_p\beta_q\bar\beta_q\in O$, $\bar\alpha=\alpha$. Then $\alpha P'_l(p)^{-1}=M\bar\beta_p\beta_q\bar\beta_q(\beta_p/P'_l(p))\in O$,
similarly for $q$; $\alpha M^{-1}\in O$; $\alpha p_i^{-1},\alpha q_i^{-1}\in O$, so $p_i^{-1}-q_i^{-1}$ has size $1$. Finally
$\gfLam=2/|\alpha|=(2/|M|)|\beta_p|^{-2}|\beta_q|^{-2}$; since $2/|M|\ge1$ and $|\beta|^{-1}\ge1$, for $4E\le K$:
$\gfLam^E\le(2/|M|)^K|\beta_p|^{-K/2}|\beta_q|^{-K/2}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace shells and floor masses at $\Sfin$]\label{p5:gf:V9:PS:shells}
\textup{(a)} Every floor $l\le\varrho$ has mass $\le V_\Sfin:=2^{1287n}$.
\textup{(b)} For $x\in G$ the common denominators $\hPJ(x)=\{\varepsilon\in O:\varepsilon M^{-1}(x-1)\text{ integral}\}$ form an ideal $c_xO$ with
$c_x\in O\cap A^\times$, of index $|c_x|^{-1}$.
\textup{(c)} Let $Z$, $W=W_Z$, $j$, $\alpha$, $p,q$ be as in Lemma~\ref{p5:gf:V9:PS:far}, and for $t\ge0$ let
$S_t=\{x\in\gfpos:\lceil\log_2[O:\hPJ(x)]\rceil=t\}$. Then $\gfpos=\bigcup_tS_t$ and $S_t$ is a shell of height $2^t$ for
$\Gamma_\alpha,j,p,q,W$.
\end{lemma}

\begin{proof}
(a) Lemma~\ref{p5:gf:V9:Q:massone} for $\Gamma_1$: $\gfLam=2$, $\vol\gfsz{11}=\vol O=1$. (b) The $O$-module generated by $1$ and the entries of
$M^{-1}(x-1)$ is finitely generated and contains $O$, so it is $tO$ with $t\in A^\times$, $t^{-1}\in O$; and $\hPJ(x)=\{\varepsilon\in O:\varepsilon
t\in O\}=t^{-1}O$. (c) By (b) every $x\in\gfpos$ lies in one $S_t$. $S_t$ is Borel: $[O:\hPJ(x)]\le N$ holds iff $\varepsilon M^{-1}(x-1)$ is integral for
a generator $\varepsilon$ of one of the finitely many ideals of index $\le N$, a finite union of open and closed conditions, and $\gfpos$
is open. Let $h=2^t$. \ref{p5:gf:V9:Sh1}: the ideals $J$ with $[O:J]\le h$ are
at most $\sum_J(h/[O:J])^{m-1}\le h^{m-1}\zeta_O(m-1)\le2h^{9n}$ in number. For each, write $J=cO$ ($c\in O$, $[O:J]=|c|^{-1}$) and take
$\Gamma'_J=\Gamma_{\bar cc}$: if $\hPJ(x)=J$, then $\bar cc\,M^{-1}(x-1)=\bar c\,(cM^{-1}(x-1))$ is integral, so $x$ is a position of size
$1$ for $\Gamma'_J$; and $L_{\Gamma'_J}=2|c|^{-2}=2[O:J]^2\le\gfLam h^2$. \ref{p5:gf:V9:Sh2}: let $x\in S_t$, $J=\hPJ(x)=cO$ and $\sigma\in[0,1)$
with $\gfLam^{1200n^2}\le\sigma^{400n^2}h$. Since $h\le2[O:J]$ and $2\le\gfLam$,
$2\gfLam^{990n^2}\le\gfLam^{1200n^2}\le\sigma^{400n^2}\cdot2[O:J]$, i.e.\ $|c|\gfLam^{990n^2}\le\sigma^{400n^2}$, and $c$ divides every common
denominator of $M^{-1}(x-1)$. Lemma~\ref{p5:gf:V9:PS:far} gives the deep vector.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the $L^2$ norm at $\Sfin$]\label{p5:gf:V9:PS:norm}
For intermediate $Z$: $\gfN(W_Z)\le\pVtwmr(Z)$.
\end{lemma}

\begin{proof}
Write $W=W_Z$, $\eta=\eta_0*\dots*\eta_{\varrho-1}$ (a Haar measure of $\sfU$), $\theta=\theta_{\ge0}$; then $\pVtwgm=\eta*\theta$ (proof of
Lemma~\ref{p5:B2b:lem:finitemass}) and $\gfN(W)=\pVtwfl\iint|\langle W(y),W(y')\rangle|^2d\theta\,d\theta$ ($\gfcpsi=1$).
(i) $\pVtwfl\|W(y)\|^2=\eta\{u:uy\in Z\}\le1$: $\|W(y)\|^2$ is the number of cosets $K_\Sfin(M)c\subset Z$ with $yc^{-1}\in\sfU K_\Sfin(M)$, each such
$c$ gives the set $\{u:uy\in K_\Sfin(M)c\}$, a right coset of $\sfU\cap K_\Sfin(M)$ of mass $\pVtwfl$ (Lemma~\ref{p5:B2b:lem:fl}), these sets are
disjoint with union $\{u:uy\in Z\}$, which lies in one right coset of $\sfU\cap K_\Sfin$, of mass $1$. (ii) Integrating (i),
$\pVtwfl\int\|W\|^2d\theta=(\eta*\theta)(Z)=\pVtwgm(Z)$. (iii) Fix $y$ with $W(y)\ne0$ and $u_0$ with $u_0y\in K_\Sfin$. If
$\langle W(y),W(y')\rangle\ne0$, Lemma~\ref{p5:gf:V9:PS:pair} gives $u,u'$ with $uy\in K_\Sfin$, $u'y'=uy\kappa$, $\kappa\in K_\Sfin(M)$; then
$(u_0u^{-1}u')y'(u_0y)^{-1}=(u_0y)\kappa(u_0y)^{-1}\in K_\Sfin(M)$. So $y'\in S:=\{y':\exists u''\in\sfU,\ u''y'(u_0y)^{-1}\in K_\Sfin(M)\}$, and
$\pVtwfl\,\theta(S)=\pVtwgm(K_\Sfin(M)u_0y)=\pVtwgm(K_\Sfin(M))$ (for $y'\in S$ the $u$ with $uy'\in K_\Sfin(M)u_0y$ form a coset of
$\sfU\cap K_\Sfin(M)$; right invariance). By Cauchy--Schwarz and (i),
$\pVtwfl\int|\langle W(y),W(y')\rangle|^2d\theta(y')\le\|W(y)\|^2\int_S\pVtwfl\|W(y')\|^2d\theta(y')\le\|W(y)\|^2\theta(S)$, so
$\pVtwfl^2\int|\langle W(y),W(y')\rangle|^2d\theta(y')\le\|W(y)\|^2\pVtwgm(K_\Sfin(M))$. (iv) Integrating over $y$ and using (ii):
$\pVtwfl^2\cdot\gfN(W)/\pVtwfl\le\pVtwgm(K_\Sfin(M))\pVtwgm(Z)/\pVtwfl$, i.e.\ $\gfN(W)\le\pVtwgm(Z)\pVtwgm(K_\Sfin(M))/\pVtwfl^2=\pVtwmr(Z)$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the sum over shells at $\Sfin$]\label{p5:gf:V9:PS:sum}
Let $Z$, $W=W_Z$, $j\le\varrho$, $\alpha$, $p,q$ be as in Lemma~\ref{p5:gf:V9:PS:far}, $t'\in\N_0$ with $t'+10^8n^4\le k$, $e\ge0$, and
$f\ge0$ measurable with $f\le\gfmaj_j$ and, if $e<1$, $f(x)^2\le(e^{\tilde k})^2\gfWP_j(x)$ for $x\in\gfpos$ ($\gfWP_j$ for $\Gamma_\alpha$). Then
$D_j(p,q)\int_Gf\,d\pVtwgm\le\min(1,e)^{t'}\pVtwmr(Z)\gfLam^{10^9n^4}$.
\end{proposition}

\begin{proof}
$f\le\gfmaj_j$ vanishes off $\gfpos$ (Lemmas~\ref{p5:gf:V9:PC:support}, \ref{p5:gf:V9:PS:pair}), which is covered by the shells $S_t$ of
Lemma~\ref{p5:gf:V9:PS:shells}(c). Apply Theorem~\ref{p5:gf:V9:SH:sum} with $\Gamma_\alpha$, $V=V_\Sfin\ge1$, the gain $V_\Sfin e^{\tilde k}\ge e^{\tilde k}$, and $t'$ in
the role of its $t$ ($9\cdot10^7n^4+t'\le k-10^7n^4\le\tilde k$ by Lemma~\ref{p5:gf:V9:PS:datum}); $\pVtwgm$ is a Haar measure
(Proposition~\ref{p5:B2b:prop:volK}). Then $D_j\int f\le V_\Sfin\min(1,e)^{t'}\gfLam^{4\cdot10^8n^4}\gfN(W)$, and
Lemma~\ref{p5:gf:V9:PS:norm}, $V_\Sfin=2^{1287n}\le\gfLam^{1287n}$ and $1287n+4\cdot10^8n^4\le10^9n^4$ conclude.
\end{proof}

\begin{proof}[Proof of \textup{(E0)}, \textup{(E1)}, \textup{(E2)}, \textup{(E4)} at $\Sfin$]
\emph{(E0).} Lemma~\ref{p5:gf:V9:PS:shells}(a) and Lemma~\ref{p5:gf:V9:GA:E0} give the bound $V_\Sfin^{\,n-l}$.

\emph{(E1).} If $\gfmaj_j\equiv0$ there is nothing to prove. Otherwise take $\alpha$ from Lemma~\ref{p5:gf:V9:PS:head} ($K=0$) and apply
Proposition~\ref{p5:gf:V9:PS:sum} with $f=\gfmaj_j$, $e=1$, $t'=0$: $D_j\int\gfmaj_j\le\pVtwmr(Z)\gfLam^{10^9n^4}<\infty$, and $D_j(p,q)>0$.
($\pVtwmr(Z)<\infty$ as $\pVtwgm(Z)\le\pVtwgm(K_\Sfin)<\infty$ and $\pVtwfl>0$.)

\emph{(E2).} Let $\omega,\xi$ be of one of the two kinds, $f=\gfLone_j(\cdot;\omega)\le\gfmaj_j$, and $t=k-n^7$. If $\gfmaj_j\equiv0$, then
$\pVtwI^Z_j=0$. Otherwise let $\alpha$ be as in Lemma~\ref{p5:gf:V9:PS:head} with $K=n^6$, $\Gamma=\Gamma_\alpha$, $\beta=\alpha^{200n^2}$.
\emph{First kind.} The ideal $\xi O+\beta O$ is $\eta O$ for a unit $\eta$ (componentwise generated by the element of smaller valuation),
and we may take $\eta=\xi+s\beta$ with $s\in O$ (componentwise $\eta_w=\xi_w$ or $\eta_w=\beta_w$, and $\eta_w=\xi_w+s_w\beta_w$ with
$s_w=0$, resp.\ $s_w=(\beta_w-\xi_w)/\beta_w\in O_w$); then $\xi/\eta,\ \beta/\eta\in O$. For $z$ of size $200n^2$ ($\beta z\in O$),
$\psi_\Sfin(\eta z)=\psi_\Sfin(\xi z)\psi_\Sfin(s\beta z)=\psi_\Sfin(\xi z)$, as $s\beta z\in O$ and $\psi_\Sfin$ is trivial on $O$ (\S\ref{p5:B2b:ss:finite}). Proposition~\ref{p5:gf:V9:GA:char} (weight
$\psi_\Sfin(\xi Z_{jj})$, gain unit $\eta$; $p$ head for $\Gamma$, $x\in\gfpos$, $\pVtwgm$ Haar) gives $f(x)^2\le|\eta|^{-k'}\gfWP_j(x)$ on $\gfpos$. Put
$w=\beta/\eta$. \emph{Second kind} ($j=i+1$, $\xi=M^{-1}(p_i^{-1}-q_i^{-1})$, a unit): put $\eta=\xi$, $w=\beta$; $\xi$ has size $2\le200n^2$
(product of two numbers of size $1$), so $\xi w\in O$; Proposition~\ref{p5:gf:V9:GA:heads} gives $f(x)^2\le|\xi|^{-k'}\gfWP_j(x)$ on $\gfpos$.
In both cases $w,\ \xi w,\ \xi/\eta\in O$ and $\min(1,|\eta|^{-1})\le|w|\,|\beta|^{-1}$ (first kind: equality $|w||\beta|^{-1}=|\eta|^{-1}$;
second kind: the right side is $1$).

Let $e=|\eta|^{-1/2}$. If $e<1$, then $f^2\le(e^2)^{k'}\gfWP_j\le(e^{\tilde k})^2\gfWP_j$ on $\gfpos$ ($\tilde k\le k'$). Proposition~\ref{p5:gf:V9:PS:sum}
with $t'=t+12$ ($t+12+10^8n^4\le k$, as $n^7\ge10^{10}n^4$) gives
$|\pVtwI^Z_j(p,q;\omega)|\le D_j\int f\le\min(1,e)^{t+12}\pVtwmr(Z)\gfLam^{10^9n^4}$. Now
$\min(1,e)^{t+12}\le e^t\bigl(\min(1,e)^2\bigr)^6\le|\xi|^{-t/2}(|w||\beta^{-1}|)^6$, because $|\xi|\le|\eta|$ ($\xi/\eta\in O$). Further
$|w|\le[O:O\cap\xi^{-1}O]^{-1}$ ($wO\subset O\cap\xi^{-1}O$, and $\vol(O\cap\xi^{-1}O)=[O:O\cap\xi^{-1}O]^{-1}$), and $|\beta^{-1}|\le\gfLam^{200n^2}$ by
\ref{p5:gf:V9:G11} ($\beta^{-1}$ has size $200n^2$). Hence
$|\pVtwI^Z_j|\le\pVtwmr(Z)|\xi|^{-t/2}[O:O\cap\xi^{-1}O]^{-6}\gfLam^{E}$ with $E=1200n^2+10^9n^4$; as $4E\le n^6$ ($n\ge10^5$),
Lemma~\ref{p5:gf:V9:PS:head} gives $\gfLam^E\le(2/|M|)^{n^6}\Lambda^\Sfin_j(p)\Lambda^\Sfin_j(q)$. This is (E2) at $\Sfin$.

\emph{(E4).} Let $Q\ge2$ be as in (E4), $t+2\cdot10^9n^4\le k$, $j=0$, $\Gamma=\Gamma_1$ ($\gfLam=2$), and $f=\one_{G\setminus K_\Sfin(M)}\gfmaj_0$. Let
$x\in\gfpos\setminus K_\Sfin(M)$ and $y$ active at $x$. If $\vol\gfSt_a(y;x)>Q^{-1}$ for all $a<\varrho$, then (Lemmas~\ref{p5:gf:V9:PS:pair},
\ref{p5:gf:V9:PS:ideal}) $\gfSt_a=c_aO$ with $c_a\in O$, $|c_a|>Q^{-1}$, so $c_a^{-1}\in O$ by the hypothesis on $Q$. Proposition~\ref{p5:gf:V9:FD:far}(b)
($j=0$, both gauges $\Gamma_1$, the pair $u,u'$ of Lemma~\ref{p5:gf:V9:PS:pair}, the units $c_a$) shows that $M^{-1}(x-1)$ is integral; then $x$
is integral, $x^{-1}=\mathbf G^{-1}x^*\mathbf G$ is integral, and $x\in K_\Sfin(M)$, a contradiction. So every active point has
$\gfdp_a\ge Q$ for some $a$, and Proposition~\ref{p5:gf:V9:GA:deepzero} (with $\sigma=Q^{-1}$) gives $\gfmaj_0(x)^2\le(Q^{-\tilde k})^2\gfWP_0(x)$. With
$N=10^9n^4$, Proposition~\ref{p5:gf:V9:PS:sum} ($e=Q^{-1}$, $t'=t+N$; $t+N+10^8n^4\le k$) gives
$\int_{G\setminus K_\Sfin(M)}\gfmaj_0\,d\pVtwgm\le Q^{-t-N}\pVtwmr(Z)2^N\le Q^{-t}\pVtwmr(Z)$, as $2Q^{-1}\le1$.
\end{proof}
  \end{proof}

\subsubsection*{Outline of the argument}
The outline follows the formal proof; it is
included so that a reader can see what is to be proved and why the losses do not depend on the rank $r$.

\emph{1. Sizes and gauges.} A \emph{gauge} is a filtration of $A$ by ``sizes'' ($|x|\le L^i$ at $\C$, $\alpha^ix\in\pVtwO$ at
$\Sfin$ for a fixed integral $\alpha$) with a loss constant $L_\Gamma$ ($=L^2$ at $\C$, $=2/|\alpha|$ at $\Sfin$) bounding moduli and
volumes of sets of bounded size. A head $p$ is a head for the gauge if its inverse partial products $P_l(p)^{-1}$ have size $1$;
the weights $H_j$, $\Lambda^\Sfin_j$ pay for the passage to such a gauge ($L^{n^6}\le\pVtwbox^{n^6}H_j(p)H_j(q)$ at $\C$, and the
analogue with $(2/|M|)^{n^6}$ at $\Sfin$); forms with a head whose partial product is too large vanish (Cramer's rule on the
leading minors of the frame Gram matrix: if $W(y)\ne0\ne W((w_p\sigma)^{-1}y)$, the minors of $Z$ have bounded size).

\emph{2. One frame: Plancherel along the floors.} For a pairing kernel $k$ the correlation $C_{l+1}(k;ny,ny')$, as $n$ runs over
the Heisenberg group $N_l$, is a Fourier transform in the vector part of $n$ at the frequency $g^{-1}$ (the character of $\sfU$
enters through $\psi_A(g^{-1}\sigma(n))$); Plancherel on $V_{l+1}$, after solving the quadric equation of the next frame vector
in a block of $2m+2$ orthonormal coordinates (so that the remaining $\approx k-3n$ coordinates are free), bounds the
weighted second moment of $C_{j+1}$ over a position ball by $\prod_l(\text{floor constants})$ times $\|k\|^2_{L^2}$. The floor
constants are $|M|^{\delta_l+1/2}L_\Gamma^{O(n)}$; the product of the $|M|^{\delta_l+1/2}$ is exactly $\pVtwfl$, a normalisation and
not a loss.

\emph{3. Two frames: a weighted Cauchy--Schwarz inequality.} The integrand of $\pVtwI_j$ at a position $x$ pairs a correlation at $g$
with one at $w_p^{-1}g$. Cauchy--Schwarz with the \emph{depth weights} $\prod_{a<j}\mathrm{depth}_a(\cdot,x)^{-\tilde k}$ crossed between
$g$ and $w_p^{-1}g$ separates the two frames; the inverse weights integrate over the unipotent variables to
$\prod_a|p_a|^{-(\delta_a+1/2)}L_\Gamma^{O(n^3)}$ (``deep vectors are rare''), and this pays exactly the head density $D_j$.
Here $\mathrm{depth}_a(y,x)$ is the inverse volume of the set of products $h(e_a,\omega)$ over vectors $\omega$ that are short
at both points $y$ and $yx$ (a lattice index at $\Sfin$, the inverse area of a disc at $\C$).

\emph{4. Gains.} At one position the squared $L^1$ norm of the integrand is at most $\varsigma^2$ times the product of the two
weighted second moments, with a gain $\varsigma$ of one of three kinds: a frequency $\xi$ in the next frame entry gives
$\varsigma^2=(c_A/|\xi|_A)^{\operatorname{rank}X'}$ (Plancherel in the $\approx k-3n$ free coordinates $X'$); two heads with
$\xi=g^{-1}(p_i^{-1}-q_i^{-1})\ne0$ give the same; a frame vector of depth $\ge\varsigma_0^{-1}$ at every active point gives
$\varsigma^2=\varsigma_0^{\,\tilde k}$. A position far from $K_{\mathrm{box}}$ (outside $B(T)$ at $\C$, outside $K_\Sfin(M)$ at
$\Sfin$) has a deep vector at every active point (bounded depths would bound $(x-1)/g$, by comparing lengths at the two points
floor by floor).

\emph{5. Shells.} Positions are cut into dyadic shells by the size of $(x-1)/g$ (by the index of its denominator ideal at
$\Sfin$). A shell of height $h$ is covered by $\le2h^{9n}$ position balls of gauges with loss $\le L_\Gamma h^2$; on one ball steps
2--4 give a bound with loss $L_\Gamma^{O(n^3)}h^{O(n^2)}$; for $h$ beyond $L_\Gamma^{O(n^2)}$ the deep-vector gain $h^{-\tilde k/(800n^2)}$
beats it since $\tilde k\ge9\cdot10^7n^4$; the shells sum geometrically. With $t=\max(1,\pVtwbox^{24}|\xi|)$ at $\C$, the result is (E2) and
(E3); at $\Sfin$, with the gain $|\eta|^{1/2}$ for a unit $\eta$ dividing $\xi$ that agrees with $\xi$ on the relevant sizes, it
is (E2) and (E4).

All losses depend on $n$, $b$ and the gauge only, never on $r$, while the gains have exponent $\approx k$; this is why the
admissible data need $k\ge n^7$ and why a ``pointwise bound times volume'' argument (which loses $h^{O(r^2)}$) does not suffice.

\subsection{The complex places: proof of Theorem~\ref{p5:thm:realband}}\label{p5:B2b:ss:real}

Throughout this subsection $A=\C$, $W=W^\flat$, and \ref{p5:B2b:R1}--\ref{p5:B2b:R7} hold.

\begin{proposition}[\AnalysisTag{ANA}\enspace the floor-product measure at $\C$]\label{p5:B2b:prop:Cmeasure}
\textup{(a)} $\eta_0*\eta_1*\dots*\eta_{\varrho-1}$ is the Lebesgue measure $du$ of $\sfU$ in its free coordinates, and
$\pVtwgm=du*\theta_{\ge0}$.
\textup{(b)} $\pVtwgm=c_\pVtwgm\,dg$ for a constant $0<c_\pVtwgm<\infty$, and for every measurable $f\ge0$ on $G_1$ that is left
invariant under $\sfU$, $\int f\,d\theta_{\ge0}=c_\pVtwgm\int_{\sfU\backslash G_1}f\,d\dot y$.
\textup{(c)} $\pVtwgm(X)\le(\vol U(r)/\vol U(k))\int_X dg$ for every Borel set $X$; equivalently
$\lambda_*:=c_\pVtwgm\,\vol U(k)/\vol U(r)\le1$.
\end{proposition}

\begin{proof}[Proof of \textup{(a)} and \textup{(b)} given \textup{(c)}]
(a) In $\pVtwgm=(\eta_{\varrho+1}*\theta_{\varrho+1})*\dots*(\eta_0*\theta_0)$ every $\eta_l$ can be moved to the left past
$\theta_{\ge l+1}$, because $\theta_{\ge l+1}$ is carried by $G^{(l+1)}$, which normalises $N_l$ and preserves $\eta_l$ under
conjugation (proof of Proposition~\ref{p5:B2b:prop:integration}(iii)); hence $\pVtwgm=(\eta_0*\dots*\eta_{\varrho-1})*\theta_{\ge0}$.
Both $\eta_0*\dots*\eta_{\varrho-1}$ and $du$ are Haar measures of the unipotent group $\sfU$ (\ref{p5:B2b:T2}); they coincide
because the map from the Heisenberg parameters $(v_l,\beta_l)_{l<\varrho}$ to the free coordinates of $n_0\cdots n_{\varrho-1}$
is block triangular with blocks of Jacobian one, hence preserves Lebesgue measure.
Precisely, the free coordinates of $u\in\sfU$ are those of \S\ref{p5:sec:bessel}, (N3), with the pairs indexed from $0$: for each
$a<\varrho$, the entries $u_{e_a,w}$ of the row $e_a$ in the columns $w$ of floor $>a$ (the basis vectors $e_b,e^*_b$ with $b>a$, the
$x_i$ and $z$; that is, a basis of $V_{a+1}$), and $\Im u_{e_a,e^*_a}$. Here $u_{e_a,w}$ is the coefficient of $e_a$ in $uw$.
$du$ is the image of Lebesgue measure under the inverse of the coordinate map.

\begin{lemma}[\AnalysisTag{ANA}]\label{p5:gf:lem:freecoords}
Let $u=n_0(v_0,\beta_0)\,n_1(v_1,\beta_1)\cdots n_{\varrho-1}(v_{\varrho-1},\beta_{\varrho-1})$ with $v_a\in V_{a+1}$ and
$\beta_a=it_a$ \textup{(}$t_a\in\R$\textup{)}, and put $B_a=n_{a+1}(v_{a+1},\beta_{a+1})\cdots n_{\varrho-1}(v_{\varrho-1},\beta_{\varrho-1})$
\textup{(}$B_{\varrho-1}=1$\textup{)}. Then for $a<\varrho$ and every basis vector $w$ of floor $>a$,
\[
u_{e_a,w}=-h\bigl(B_a^{-1}v_a,\,w\bigr),\qquad \Im u_{e_a,e^*_a}=t_a .
\]
The map $\Pi\colon(v_a,t_a)_{a<\varrho}\mapsto(\text{free coordinates of }u)$ is a bijection of $\prod_{a<\varrho}(V_{a+1}\times\R)$ onto
the coordinate space of \textup{(N3)} which preserves Lebesgue measure.
\end{lemma}

\begin{proof}
Write $u=A_a\,n_a\,B_a$ with $A_a=n_0\cdots n_{a-1}$ and $n_a=n_a(v_a,\beta_a)$. We use three facts from the definition of $n_l$
(\S\ref{p5:B2b:ss:tower}): $n_l\in G^{(l)}$ fixes the basis vectors of floor $<l$ and $e_l$; it preserves $V_{l+1}$ and acts on it by
$w\mapsto w-h(v_l,w)e_l$; and $n_le^*_l=e^*_l+v_l+(\beta_l-\vartheta h(v_l,v_l))e_l$. In particular, for $l<a$, $n_l$ maps every vector
of $V_{l+1}\ni e_a,e^*_a$ (and every vector of $V_{a+1}$) to itself plus a multiple of $e_l$; hence $A_a$ does not change the
coefficient of $e_a$ of any vector of $V_a$.

\emph{Row $e_a$, columns of floor $>a$.} Let $w$ be a basis vector of floor $>a$. $B_a\in G^{(a+1)}$ preserves $V_{a+1}$, so
$B_aw\in V_{a+1}$ has no $e_a$-component, and $n_aB_aw=B_aw-h(v_a,B_aw)e_a$. Applying $A_a$ does not change the $e_a$-coefficient, so
$u_{e_a,w}=-h(v_a,B_aw)=-h(B_a^{-1}v_a,w)$, since $B_a$ is an isometry.

\emph{The entry $(e_a,e^*_a)$.} $B_a$ fixes $e^*_a$ (floor $a<a+1$), so $ue^*_a=A_a\bigl(e^*_a+v_a+(\beta_a-\vartheta h(v_a,v_a))e_a\bigr)$, whose
$e_a$-coefficient is $\beta_a-\frac12h(v_a,v_a)$ ($\vartheta=\frac12$ at $\C$). As $h(v_a,v_a)$ is real and $\beta_a=it_a$, its imaginary part is
$t_a$.

\emph{Bijectivity and measure.} Order the floors downwards, $a=\varrho-1,\dots,0$. The block of $\Pi$ belonging to floor $a$ depends only on
$(v_a,t_a)$ and on the parameters of the floors $l>a$ (through $B_a$), and for fixed parameters of the floors $l>a$ it is the map
$(v_a,t_a)\mapsto\bigl(L_a(v_a),t_a\bigr)$ with $L_a(v)=\bigl(-h(B_a^{-1}v,w)\bigr)_w$. In the coordinates of the basis of $V_{a+1}$ the
Gram matrix is a signed permutation matrix ($h(y,e_b)=\bar y_{e^*_b}$, $h(y,e^*_b)=\bar y_{e_b}$, $h(y,x_i)=\bar y_{x_i}$, $h(y,z)=-\bar y_z$),
so $y\mapsto(-h(y,w))_w$ is a permutation of the coordinates followed by complex conjugation and signs; it preserves Lebesgue measure.
$B_a^{-1}$ restricted to $V_{a+1}$ lies in $U(V_{a+1})$, so $|\det B_a^{-1}|=1$ and, as a real-linear map of $V_{a+1}\cong\C^{\delta_a}$, it has
Jacobian $|\det B_a^{-1}|^2=1$. Hence each $L_a$ is a real-linear bijection preserving Lebesgue measure. Solving downwards
($a=\varrho-1$ first, where $B_{\varrho-1}=1$) shows that $\Pi$ is bijective, and by Fubini, integrating over $(v_0,t_0)$ first, then
$(v_1,t_1)$, and so on, $\int\varphi(\Pi(x))\,dx=\int\varphi$ for every measurable $\varphi\ge0$.
\end{proof}

Now $\eta_0*\dots*\eta_{\varrho-1}$ is by definition the image of $\prod_{a<\varrho}(dv_a\times\pVtwsk(\beta_a))$, i.e.\ of Lebesgue measure in
$(v_a,t_a)_a$, under $(v_a,\beta_a)_a\mapsto n_0(v_0,\beta_0)\cdots n_{\varrho-1}(v_{\varrho-1},\beta_{\varrho-1})$ (\ref{p5:B2b:T2}). Composed
with the coordinate map of (N3), this is $\Pi$, which carries Lebesgue measure to Lebesgue measure by Lemma~\ref{p5:gf:lem:freecoords}. So
$\eta_0*\dots*\eta_{\varrho-1}=du$. (The linear part of $\Pi$ is block triangular with blocks of Jacobian $1$, not unipotent; that is all the
argument above uses.)
 
(b) $\pVtwgm$ is right invariant (Proposition~\ref{p5:B2b:prop:integration}(iii)) and nonzero; by (c) it is finite on compact sets
(it is at most $\vol U(r)/\vol U(k)$ times $dg$), so $\pVtwgm=c_\pVtwgm dg$ with $0<c_\pVtwgm<\infty$. For $\sfU$-invariant $f$, (a) gives
$c_\pVtwgm\int\phi(y)f(y)\,dy=\int\int\phi(uy)f(y)\,du\,d\theta_{\ge0}(y)$ for every $\phi\ge0$; choosing $\phi$ with
$\int_\sfU\phi(uy)du=1$ for all $y$ (the cut-off that defines $d\dot y$) gives the formula.
\end{proof}

\begin{proof}[Proof of \textup{(c)}]
We prove more than (c): $\pVtwgm=\frac{\vol U(r)}{\vol U(k)}\,dg$, i.e.\ $\lambda_*=1$; in particular (c) holds with equality. The proof uses
\ref{p5:B2b:T1}, Proposition~\ref{p5:B2b:prop:integration}(i),(iii), Lemma~\ref{p5:B2b:lem:topC}(i) and the normalisation (N2) of
\S\ref{p5:sec:bessel}; it does not use (a) or (b) (whose proof above uses (c)).

\emph{Idea of the proof.} Along the tower $G=G^{(0)}\supset G^{(1)}\supset\dots\supset G^{(\varrho)}\supset H$ each step is an orbit
map $\sigma\mapsto\sigma^{-1}f_l$ onto the quadric $Q_l$, with fibres the cosets of the stabiliser of $f_l$. Writing each Haar measure as
the one with density $1$ at the identity for the Euclidean structure $\Re\tr(X^*Y)$ of its Lie algebra, the measure
$\pVtwgm_{\ge l}$ is a constant times the Haar measure of $G^{(l)}$, and the constant of one step is the product of two densities
at one point: that of the stabiliser's measure at $1$ and that of the Gelfand--Leray measure $\mu_{Q_l}$ at $f_l$, read through
the orbit map. Both are explicit powers of $2$; with the Cayley normalisation they multiply to exactly $\vol U(r)/\vol U(k)$.

\emph{Relation to the literature.} Computing Haar measure of a classical group through the orbits of successive vectors, and the
measure on the fibres of the Gram map, go back to Siegel \cite{Siegel1935} (the formal proof names this source for its fibre measures). Here the method is applied to
$U(k+\varrho,\varrho+1)$ with an isotropic frame and with the normalisations fixed in \ThisDocument{} (the Cayley measure (N2), the
skew measure $\pVtwsk$ and the Gelfand--Leray measures of \S\ref{p5:B2b:ss:tower}); these normalisations determine the constant,
and the constant is what is proved here (Lemma~\ref{p5:gf:lem:onefloor} and Steps~3--5). Classical facts used:
the uniqueness of right Haar measure (a right invariant Borel measure $\mu$ on a second countable locally compact group $G$, finite on
compact sets, is a nonnegative multiple of a right Haar measure $\nu$; for two Haar measures this is Ramakrishnan--Valenza
\cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}, with \cite[Prop.~1-7(i), p.~10]{RamakrishnanValenza1999} for right Haar measures, and
their proof of uniqueness (\emph{loc.\ cit.}, pp.~16--18) uses of the two measures only invariance, finiteness on compact sets and Fubini's
theorem, so it applies to $\mu$: fix a compact neighbourhood $K_0$ of $1$; for $f\in C_c^+(G)$, $f\ne0$, $\varepsilon>0$ and an even $h\in C_c^+(G)$
with $\int h\,d\nu>0$, supported in a compact neighbourhood $K_1\subset K_0$ of $1$ such that $|f(st)-f(ts)|<\varepsilon$ for all $s\in G$, $t\in K_1$ (it exists because $f$ is left and right uniformly continuous, as in \emph{loc.\ cit.}, p.~17),
right invariance and Tonelli's theorem give $\int f\,d\mu\int h\,d\nu=\iint f(st)h(t)\,d\mu(s)\,d\nu(t)$ and (substituting $t\mapsto ts^{-1}$ in $\nu$,
then using that $h$ is even and $s\mapsto st$ in $\mu$) $\int h\,d\mu\int f\,d\nu=\iint f(ts)h(t)\,d\mu(s)\,d\nu(t)$; the integrand of the difference
vanishes unless $s\in K_f=\operatorname{supp}(f)K_0^{-1}\cup K_0^{-1}\operatorname{supp}(f)$, so
$\bigl|\int f\,d\mu/\!\int f\,d\nu-\int h\,d\mu/\!\int h\,d\nu\bigr|\le\varepsilon\,\mu(K_f)/\!\int f\,d\nu$ ($\int f\,d\nu>0$ by
\cite[Prop.~1-7(iii), p.~10]{RamakrishnanValenza1999}); comparing two functions $f$ through a common $h$ and letting $\varepsilon\to0$,
$\int f\,d\mu=c\int f\,d\nu$ for all $f\in C_c^+(G)$, with $c\ge0$ independent of $f$. Then $\mu=c\nu$: an open set $U$ is an increasing union of
compact sets $C_m$, the maxima $f_m$ of Urysohn functions for $C_1,\dots,C_m$ inside $U$ increase to $1_U$, so $\mu(U)=c\nu(U)$ by monotone
convergence; open sets are stable under finite intersections and $G$ is a countable union of open sets of finite measure, so $\mu=c\nu$ on all
Borel sets), the inverse function theorem, Tonelli's theorem.

\smallskip\noindent\emph{Step 0: notation.} For $l\le\varrho$ let $J^{(l)}$ be the Gram matrix of the basis of $V_l$ (the basis
vectors of floor $\ge l$; $m_l:=\dim V_l=k+1+2(\varrho-l)$, $m_0=r$). It is a hermitian involution (a signed permutation matrix:
$e_a\leftrightarrow e^*_a$, $x_i\mapsto x_i$, $z\mapsto-z$), $G^{(l)}=U(V_l)=U(J^{(l)})$ (extended by the identity on the floors $<l$),
and $J^{(0)}$ is the matrix $J_1$ of $G_1$ in (N2). For a hermitian involution $J$ of size $m$ let
$\mathfrak g_J=\{X:X^*J+JX=0\}$ (real dimension $m^2$), give all spaces of complex matrices the real inner product
$\langle X,Y\rangle=\Re\tr(X^*Y)$ (entries in the basis coordinates), and let $\lambda_{\mathfrak a}$ denote Lebesgue measure on a
real subspace $\mathfrak a$ for this inner product. Put $b(X)=(1+\frac X2)(1-\frac X2)^{-1}$. For $X=JS(y)$ we have
$b(X)=C_J(y)$, the Cayley chart of (N2); so $b$ maps $\{X\in\mathfrak g_J:\det(1-\frac X2)\ne0\}$ into $U(J)$, $b(-X)=b(X)^{-1}$, and
$b$ is a diffeomorphism of a neighbourhood of $0$ in $\mathfrak g_J$ onto a neighbourhood of $1$ in $U(J)$ (inverse
$g\mapsto2(g-1)(g+1)^{-1}$) with differential the identity at $0$. A measure $\mu$ on $U(J)$ \emph{has density $c$ at $1$} if near $0$
the image of $\mu$ under $b^{-1}$ is $\rho\,\lambda_{\mathfrak g_J}$ with $\rho$ continuous at $0$ and $\rho(0)=c$.

\smallskip\noindent\emph{Step 1: the Cayley measure in these units.} Let $\Omega_m=2^{m(m-1)/2}\vol U(m)$ ($\vol U(m)=\pVblvol_m$). Then
$\mu_J$ has density $1/\Omega_m$ at $1$; we put $\nu_J:=\Omega_m\mu_J$, a two-sided Haar measure of $U(J)$ with density $1$ at $1$.
Indeed, by (N2) the image of $\mu_J$ under $b^{-1}$ is the image of $\pVblvol_m^{-1}(|\det J|\,|\det(1-X)|^2)^{-m}dy$ ($X=\frac12JS(y)$)
under the real-linear bijection $y\mapsto Y=JS(y)$ of $\R^{m\times m}$ onto $\mathfrak g_J$ (if $S^*=-S$ then
$(JS)^*J+J(JS)=-S+S=0$). Since $J^*J=J^2=1$, $\langle JS,JS\rangle=\Re\tr(S^*S)=\sum_a(\Im S_{aa})^2+2\sum_{a<b}|S_{ab}|^2$; so
the coordinates $\Im S_{aa}$, $\sqrt2\Re S_{ab}$, $\sqrt2\Im S_{ab}$ ($a<b$) are orthonormal, and as $dy$ is Lebesgue measure in
$\Im S_{aa},\Re S_{ab},\Im S_{ab}$ ((N2)), $\lambda_{\mathfrak g_J}=2^{m(m-1)/2}dy$. The density is continuous, and at $Y=0$ it is
$\pVblvol_m^{-1}|\det J|^{-m}2^{-m(m-1)/2}=1/\Omega_m$ because $\det J=\pm1$. For $H=U(X_0)\cong U(k)$ ($J=1$), $\mu_H=\mu_1$ (mass
one, (N2)(c)), so $\mu_H=\nu_1/\Omega_k$.

\smallskip\noindent\emph{Step 2: one floor.}
\begin{lemma}[\NumberTag{LIN}]\label{p5:gf:lem:onefloor}
Let $l\le\varrho$, $G'=G^{(l)}$, $J=J^{(l)}$, $m=m_l$, $f=f_l$, $Q=Q_l$, and let $S$ be the stabiliser of $f$ in $G'$. Let $\nu_S$ be a
measure on $G'$ carried by $S$, finite on compact sets and invariant under right translations by $S$, such that
$\nu_S*\theta_l$ is invariant under right translations by $G'$. Suppose:
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item $\mathfrak g_J=\mathfrak s\oplus\mathfrak p$ with $\mathfrak s\perp\mathfrak p$, and $a$ is a homeomorphism of an open
neighbourhood of $0$ in $\mathfrak s$ onto an open neighbourhood of $1$ in $S$ with $a(0)=1$, such that
$\psi(A,Y)=b^{-1}(a(A)b(Y))$ is $C^1$ near $(0,0)$ with differential $(A,Y)\mapsto A+Y$ there, and the image of $\nu_S$ under $a^{-1}$
is $\rho_S\lambda_{\mathfrak s}$ near $0$, with $\rho_S$ continuous at $0$, $\rho_S(0)=c_S$;
\item $\pi$ is a homeomorphism of a neighbourhood of $f$ in $Q$ onto an open set of $\R^{2m-1}$, the image of $\mu_Q$ under $\pi$ is
$\rho_Q\,d\mathrm{Leb}$ near $\pi(f)$ with $\rho_Q$ continuous, and $\pi\circ q$, $q(Y)=b(-Y)f$, is $C^1$ near $0\in\mathfrak p$ with
invertible differential at $0$; put $\rho_q(0)=\rho_Q(\pi(f))\,|\det d(\pi\circ q)_0|$ (determinant for $\lambda_{\mathfrak p}$ and
$\mathrm{Leb}$).
\end{enumerate}
Then $\nu_S*\theta_l=c_S\,\rho_q(0)\,\nu_J$ as measures on $G'$.
\end{lemma}

\begin{proof}
\emph{Finiteness.} Let $C\subset G'$ be compact and $F=\one_C$. By Tonelli, $(\nu_S*\theta_l)(C)=\int\Psi(\sigma)\,d\theta_l(\sigma)$ with
$\Psi(\sigma)=\nu_S(S\cap C\sigma^{-1})$. If $s_0\in S\cap C\sigma^{-1}$, then $S\cap C\sigma^{-1}\subset(S\cap CC^{-1})s_0$ (for $s\sigma,s_0\sigma\in C$,
$ss_0^{-1}\in CC^{-1}$), so $\Psi(\sigma)\le\nu_S(S\cap CC^{-1})<\infty$ by right invariance; and $\Psi(\sigma)\ne0$ forces $s\sigma\in C$ for
some $s\in S$, so $\sigma^{-1}f=(s\sigma)^{-1}f\in C^{-1}f$. As $\theta_l$ is carried by $G'$ and its image under $\sigma\mapsto\sigma^{-1}f$
is $\mu_Q$ (Proposition~\ref{p5:B2b:prop:integration}(i) for $l<\varrho$, Lemma~\ref{p5:B2b:lem:topC}(i) for $l=\varrho$),
$(\nu_S*\theta_l)(C)\le\nu_S(S\cap CC^{-1})\,\mu_Q(C^{-1}f)<\infty$, $\mu_Q$ being finite on the compact set $C^{-1}f$. So $\nu_S*\theta_l$ is a
right invariant Borel measure on $G'$, finite on compact sets; by the uniqueness of Haar measure, $\nu_S*\theta_l=\kappa\,\nu_J$ for some
$\kappa\ge0$.

\emph{Local coordinates.} By (H2) and the inverse function theorem there is an open neighbourhood $P_0$ of $0$ in $\mathfrak p$ on which
$q$ is injective. If $s,s'\in S$, $Y,Y'\in P_0$ and $sb(Y)=s'b(Y')$, then applying the inverses to $f$ (which $s,s'$ fix) gives
$b(Y)^{-1}f=b(Y')^{-1}f$, i.e.\ $q(Y)=q(Y')$, so $Y=Y'$ and $s=s'$. By (H1) and the inverse function theorem, $\Phi(A,Y)=a(A)b(Y)$ is a
homeomorphism of $P_S\times P_1$ onto an open neighbourhood $U_1$ of $1$ in $G'$, for small open neighbourhoods $P_S$ of $0$ in
$\mathfrak s$ and $P_1\subset P_0$ of $0$ in $\mathfrak p$, and $\psi$ has a Jacobian $j_\psi$ (for $\lambda_{\mathfrak s}\otimes
\lambda_{\mathfrak p}=\lambda_{\mathfrak g_J}$, the sum being orthogonal) continuous at $0$ with $j_\psi(0,0)=1$, since $(A,Y)\mapsto A+Y$
is an isometry. Shrinking $P_1$, $\pi\circ q$ is a $C^1$ diffeomorphism of $P_1$ onto an open set, with Jacobian $j_q$, $j_q(0)=|\det
d(\pi\circ q)_0|$.

\emph{The constant.} Let $\alpha\in C_c(P_S)$, $\beta\in C_c(P_1)$ be nonnegative with $\int\alpha\,d\lambda_{\mathfrak s}=\int\beta\,
d\lambda_{\mathfrak p}=1$, and let $F\in C_c(U_1)$ be $F(a(A)b(Y))=\alpha(A)\beta(Y)$. On the one hand, by Step~1 and the change of
variables $\psi$,
\[
\int F\,d\nu_J=\iint\alpha(A)\beta(Y)\,\rho_J(\psi(A,Y))\,j_\psi(A,Y)\,d\lambda_{\mathfrak s}(A)\,d\lambda_{\mathfrak p}(Y),
\]
$\rho_J$ the density of $\nu_J$ in the chart $b$ ($\rho_J(0)=1$). On the other hand put
$\Psi_F(v)=\beta(q^{-1}(v))\int\alpha\rho_S\,d\lambda_{\mathfrak s}$ for $v\in q(P_1)$ and $\Psi_F(v)=0$ otherwise, a Borel function on
$V_l$ ($q(P_1)$ is open in $Q$). We claim $\int_SF(s\sigma)\,d\nu_S(s)=\Psi_F(\sigma^{-1}f)$ for every $\sigma\in G'$. If $F(s\sigma)\ne0$ for
some $s\in S$, then $s\sigma=a(A)b(Y)$ with $(A,Y)\in P_S\times P_1$ and $\sigma^{-1}f=b(Y)^{-1}a(A)^{-1}sf=q(Y)$; so both sides vanish
unless $\sigma^{-1}f=q(Y_0)$ for some $Y_0\in P_1$. In that case $s_1:=\sigma b(Y_0)^{-1}$ fixes $f$, i.e.\ $s_1\in S$, and
$F(s\sigma)=F(ss_1b(Y_0))$. If this is nonzero, $ss_1b(Y_0)=a(A)b(Y)$ with $(A,Y)\in P_S\times P_1$, and the injectivity above gives
$Y=Y_0$ and $ss_1=a(A)$. Hence $F(s\sigma)=\alpha(a^{-1}(ss_1))\beta(Y_0)$, with $\alpha\circ a^{-1}$ read as $0$ off $a(P_S)$, and by right
invariance of $\nu_S$ under $s_1$, $\int_SF(s\sigma)\,d\nu_S(s)=\beta(Y_0)\int_S\alpha(a^{-1}(s))\,d\nu_S(s)=\beta(Y_0)\int\alpha\rho_S\,
d\lambda_{\mathfrak s}=\Psi_F(\sigma^{-1}f)$. Hence, by
Tonelli and the image property of $\theta_l$ used above,
\[
\int F\,d(\nu_S*\theta_l)=\int\Psi_F\,d\mu_Q=\int\alpha\rho_S\,d\lambda_{\mathfrak s}\cdot\int\beta(Y)\,\rho_Q(\pi q(Y))\,j_q(Y)\,
d\lambda_{\mathfrak p}(Y).
\]
Let the supports of $\alpha,\beta$ shrink to $0$. By continuity at $0$ the first expression tends to $1$ and the second to
$c_S\,\rho_Q(\pi(f))\,j_q(0)=c_S\rho_q(0)$. As the two expressions have the fixed ratio $\kappa$, $\kappa=c_S\rho_q(0)$.
\end{proof}

\smallskip\noindent\emph{Step 3: the floors $l<\varrho$.} Let $m=m_l$, $f=e_l$. By \ref{p5:B2b:T1}, $S=G^{(l+1)}N_l$, and $(h,n)\mapsto hn$
is a homeomorphism $G^{(l+1)}\times N_l\to S$ (its inverse: $n'=hnh^{-1}$ is the element of $N_l$ with $n'e^*_l=se^*_l$, which depends
continuously on $s$, and $h=n'^{-1}s$, $n=h^{-1}n'h$). Put $\nu_S=\nu_{J^{(l+1)}}*\eta_l$. It is carried by $S$, finite on compact sets,
and right invariant under $S$ (under $N_l$ because $\eta_l$ is a right Haar measure of $N_l$; under $h_0\in G^{(l+1)}$ because
$hnh_0=(hh_0)(h_0^{-1}nh_0)$, $\nu_{J^{(l+1)}}$ is right invariant and $\eta_l$ is invariant under conjugation by $G^{(l+1)}$, proof of
Proposition~\ref{p5:B2b:prop:integration}(iii)). Right invariance of $\nu_S*\theta_l$ under $G'$: the proof of
Proposition~\ref{p5:B2b:prop:integration}(iii) uses of the left factor $\rho=\pVtwgm_{\ge l+1}*\eta_l$ only its right invariance under
$R^{(l+1)}\cap G^{(l)}=S$, which $\nu_S$ has.

\emph{(H1).} For $v\in V_{l+1}$, $t\in\R$ let $X(v,t)\in\mathfrak g_J$ be the derivative at $0$ of $\epsilon\mapsto n_l(\epsilon v,i\epsilon t)$:
$X(v,t)e^*_l=v+ite_l$, $X(v,t)w=-h(v,w)e_l$ for $w\in V_{l+1}$, $X(v,t)e_l=0$. Let $\mathfrak n_l$ be the space of these and
$\mathfrak s=\mathfrak g_{J^{(l+1)}}\oplus\mathfrak n_l$ (matrices supported in the block $V_{l+1}\times V_{l+1}$, resp.\ in the positions
$(V_{l+1},e^*_l)$, $(e_l,e^*_l)$, $(e_l,V_{l+1})$). For $u=\alpha e_l+y+\gamma e^*_l$ with $\alpha\in\C$, $y\in V_{l+1}$, $\gamma\in i\R$ let
$X_u e_l=u$, $X_uw=-h(y,w)e^*_l$ ($w\in V_{l+1}$), $X_ue^*_l=-\bar\alpha e^*_l$, and $\mathfrak p=\{X_u\}$. Then $X_u\in\mathfrak g_J$: the
condition $h(X_uv,v')+h(v,X_uv')=0$ holds for the pairs of basis vectors $(e_l,e_l)$ ($\bar\gamma+\gamma=0$), $(e_l,e^*_l)$
($\bar\alpha-\bar\alpha=0$), $(e_l,w)$ ($h(y,w)-h(y,w)=0$), and trivially for $(e^*_l,e^*_l)$, $(e^*_l,w)$, $(w,w')$ ($e^*_l$ is isotropic
and orthogonal to $V_{l+1}$); the reversed pairs follow by conjugation. $X_u$ is supported in the column $e_l$ and the row $e^*_l$,
disjoint from the positions of $\mathfrak s$, so $\mathfrak s\perp\mathfrak p$; and $\dim\mathfrak s+\dim\mathfrak p=(m-2)^2+(2(m-2)+1)+
(2m-1)=m^2$, so $\mathfrak g_J=\mathfrak s\oplus\mathfrak p$. In the basis the Gram matrix of $V_{l+1}$ is a signed permutation matrix,
so $\sum_w|h(y,w)|^2=|y|^2$ (coordinate norm) and
\[
|X(v,t)|^2=2|v|^2+t^2,\qquad |X_u|^2=2|\alpha|^2+2|y|^2+|\gamma|^2 ;
\]
hence $\lambda_{\mathfrak n_l}=2^{m-2}dv\,dt$ and $\lambda_{\mathfrak p}=2^{m-1}d\alpha\,dy\,d(\Im\gamma)$ in these parameters (each of the
$2(m-2)$, resp.\ $2(m-1)$, real coordinates is scaled by $\sqrt2$). Let $a(Y',X(v,t))=b(Y')\,n_l(v,it)$ ($Y'\in\mathfrak g_{J^{(l+1)}}$); by the
homeomorphism above it is a homeomorphism onto a neighbourhood of $1$ in $S$. As $b(Y')=1+Y'+O(|Y'|^2)$, $n_l(v,it)=1+X(v,t)+O(|v|^2)$ and
$b^{-1}(g)=(g-1)+O(|g-1|^2)$, $\psi$ is smooth with differential $(Y'+X(v,t),Y)\mapsto Y'+X(v,t)+Y$ at $0$. The image of $\nu_S$ is
$\rho_{J^{(l+1)}}(Y')\,\lambda_{\mathfrak g_{J^{(l+1)}}}\otimes dv\,dt=\rho_{J^{(l+1)}}(Y')\,2^{-(m-2)}\lambda_{\mathfrak s}$ (Step~1;
$\eta_l$ is Lebesgue measure in $(v,t)$, as $\pVtwsk$ is the image of Lebesgue measure under $t\mapsto it$). So $c_S=2^{-(m-2)}$.

\emph{(H2).} Write $v\in V_l$ as $v=(1+\alpha)e_l+y+\gamma_ce^*_l$ ($\alpha,\gamma_c\in\C$, $y\in V_{l+1}$). Then
$h(v,v)=2\Re\bigl((1+\bar\alpha)\gamma_c\bigr)+h(y,y)$. Put $\varsigma(v)=\frac12h(v,v)$, so that $h(v,v)=\delta^{-1}\beta$ with $\beta=i\varsigma(v)$
($\delta=\frac i2$) and $\pVtwsk(\beta)=d\varsigma$. Near $f$ the map $v\mapsto(\alpha,y,\Im\gamma_c,\varsigma)$ is a diffeomorphism with
$\partial\varsigma/\partial\Re\gamma_c=1+\Re\alpha$, so the coordinate Lebesgue measure is $dv=(1+\Re\alpha)^{-1}d\alpha\,dy\,d(\Im\gamma_c)\,d\varsigma$.
Hence near $f$ the measures $(1+\Re\alpha)^{-1}d\alpha\,dy\,d(\Im\gamma_c)$ on the level sets of $\varsigma$ disintegrate $dv$ with respect to
$\pVtwsk$ and depend continuously on the level. They agree near $f$ with the Gelfand--Leray measures of \S\ref{p5:B2b:ss:tower}
(Lemma~\ref{p5:B2b:lem:GL}), i.e.\ with $\mu_Q$ on the level $\varsigma=0$: for $\varphi\in C_c$ supported in the chart, both families give
continuous functions of $\varsigma$ (by construction, resp.\ by (GL3)) with the same integral against every $\chi\in C_c(\R)$ (test both
disintegrations with $\varphi(v)\chi(\varsigma(v))$); hence these functions agree for every $\varsigma$, in particular at $\varsigma=h(f,f)/2$. So with $\pi(v)=(\alpha,y,\Im\gamma_c)$ (a chart
of $Q$ near $f$: on $Q$, $\Re\gamma_c$ is a smooth function of $(\alpha,y,\Im\gamma_c)$ near $0$), $\rho_Q=(1+\Re\alpha)^{-1}$ and
$\rho_Q(\pi(f))=1$. Finally $q(Y)=b(-Y)f$ has differential $Y\mapsto-Yf$ at $0$, so $d(\pi\circ q)_0(X_u)=-(\alpha,y,\Im\gamma)$ and
$|\det d(\pi\circ q)_0|=2^{-(m-1)}$ by the formula for $\lambda_{\mathfrak p}$. So $\rho_q(0)=2^{-(m-1)}$, and
Lemma~\ref{p5:gf:lem:onefloor} gives
\begin{equation}\label{p5:gf:eq:floorconst}
\bigl(\nu_{J^{(l+1)}}*\eta_l\bigr)*\theta_l=2^{-(2m_l-3)}\,\nu_{J^{(l)}}\qquad(l<\varrho).
\end{equation}

\smallskip\noindent\emph{Step 4: the top floor.} Let $l=\varrho$, $m=k+1$, $f=z$, $V_\varrho=X_0\oplus\C z$; the stabiliser of $z$ is
$S=H=U(X_0)$, and we take $\nu_S=\nu_1$ (Step~1, $J=1$ of size $k$) with $a=b$ on $\mathfrak s=\mathfrak g_1$ (the block $X_0\times X_0$), so
$c_S=1$; $\nu_1*\theta_\varrho=\Omega_k\,\pVtwgm_{\ge\varrho}$ is right invariant under $G^{(\varrho)}$ by
Proposition~\ref{p5:B2b:prop:integration}(iii). For $u=y+\gamma z$ ($y\in X_0$, $\gamma\in i\R$) let $X_uz=u$, $X_ux=h(y,x)z$ ($x\in X_0$);
$X_u\in\mathfrak g_J$ (pairs $(z,z)$: $h(\gamma z,z)+h(z,\gamma z)=-\bar\gamma-\gamma=0$; $(z,x)$: $h(y,x)+h(z,h(y,x)z)=0$; $(x,x')$: $0$), it
is supported in the column and the row of $z$, $|X_u|^2=2|y|^2+|\gamma|^2$, and $k^2+(2k+1)=m^2$. So $\lambda_{\mathfrak p}=2^kdy\,d(\Im
\gamma)$. For $v=(1+\gamma_c)z+y$, $\varsigma(v)=\frac12h(v,v)=\frac12(|y|^2-|1+\gamma_c|^2)$, $\partial\varsigma/\partial\Re\gamma_c=-(1+\Re\gamma_c)$, and as in
Step~3 $\mu_Q=|1+\Re\gamma_c|^{-1}dy\,d(\Im\gamma_c)$ near $z$ in the chart $\pi(v)=(y,\Im\gamma_c)$, with density $1$ at $z$;
$d(\pi\circ q)_0(X_u)=-(y,\Im\gamma)$ has $|\det|=2^{-k}$. Lemma~\ref{p5:gf:lem:onefloor} gives $\nu_1*\theta_\varrho=2^{-k}\nu_{J^{(\varrho)}}$,
hence, by Step~1 ($\mu_H=\nu_1/\Omega_k$) and $\pVtwgm_{\ge\varrho}=\mu_H*\theta_\varrho$ ($\eta_\varrho=\eta_{\varrho+1}=\delta_1$),
\begin{equation}\label{p5:gf:eq:topconst}
\pVtwgm_{\ge\varrho}=2^{-k}\,\Omega_k^{-1}\,\nu_{J^{(\varrho)}} .
\end{equation}
(Check: for the compact group $U(k+1)$ the same computation says that $\mu_{U(k)}*\theta$ has total mass
$2^{-k}\Omega_{k+1}/\Omega_k=\vol U(k+1)/\vol U(k)=2\pi^{k+1}/k!$, the area of the unit sphere $S^{2k+1}$, which is indeed the total mass
of its Gelfand--Leray measure for $h(v,v)=2\varsigma$.)

\smallskip\noindent\emph{Step 5: the product.} By descending induction on $l\le\varrho$, $\pVtwgm_{\ge l}=a_l\,\nu_{J^{(l)}}$ with
$a_\varrho=2^{-k}\Omega_k^{-1}$ and $a_l=2^{-(2m_l-3)}a_{l+1}$: indeed $\pVtwgm_{\ge l}=(\pVtwgm_{\ge l+1}*\eta_l)*\theta_l=a_{l+1}
(\nu_{J^{(l+1)}}*\eta_l)*\theta_l$, and \eqref{p5:gf:eq:floorconst} applies. Hence, with $\nu_{J^{(0)}}=\Omega_r\,dg$ (Step~1 and
$dg=\mu_{J_1}$),
\[
\pVtwgm=a_0\,\Omega_r\,dg,\qquad a_0\Omega_r=\frac{\Omega_r}{\Omega_k}\,2^{-k-\sum_{l<\varrho}(2m_l-3)}
=\frac{\vol U(r)}{\vol U(k)}\,2^{E},
\]
\[
E=\tfrac12\bigl(r(r-1)-k(k-1)\bigr)-k-\sum_{l=0}^{\varrho-1}\bigl(2k-1+4(\varrho-l)\bigr)
=(2\varrho+1)(k+\varrho)-k-\bigl(\varrho(2k-1)+2\varrho(\varrho+1)\bigr)=0,
\]
using $r=k+2\varrho+1$ and $2m_l-3=2k-1+4(\varrho-l)$. So $c_\pVtwgm=\vol U(r)/\vol U(k)$, $\lambda_*=1$, and (c) holds with equality.
 \end{proof}

\begin{definition}[top chart]\label{p5:B2b:def:topC}
For $c\in\C$ with $|c|\ge1$ let $1_c\in G_1^{(\varrho)}$ act on $\langle x_{k_0},z\rangle$ (a fixed basis vector $x_{k_0}$ of $X_0$)
by $1_cx_{k_0}=\bar cx_{k_0}-sz$, $1_cz=sx_{k_0}-cz$, $s=\sqrt{|c|^2-1}$, and fix the other basis vectors; it is an isometry
and $h(z,1_cz)=c$. For $0<|c|<1$ put $1_c=1_{c/|c|}$, and $1_0=1$. Define
\[
J_{v,\varrho+1}(p,q)=\bigl\langle\Xi(1_{p_\varrho};p),\,\Xi(1_{p_\varrho};q)\bigr\rangle .
\]
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace the top floor at $\C$]\label{p5:B2b:lem:topC}
\textup{(i)} With $\zeta_\varrho$ the image of $\rho_\varrho(c)\,dc$, $\rho_\varrho(c)=\frac{2\pi^k}{(k-1)!}((|c|^2-1)_+)^{k-1}$,
under $c\mapsto(1_c)^{-1}$, the measure $\theta_\varrho=\zeta_\varrho*\mu_{U(k)}$ is carried by $G_1^{(\varrho)}$ and
$\sigma\mapsto\sigma^{-1}z$ carries it to $\mu_{Q_\varrho}$.
\textup{(ii)} \emph{(Cartan; for $U(k,1)$, a refinement of the $KAK$ decomposition, which \cite[Thm.~5.20, p.~126]{Knapp1986} states for linear connected semisimple groups such as $SU(k,1)$, with $H=U(k)$ in place of $K=U(k)\times U(1)$ on both sides and the boosts $1_c$ in place of $A$; proved below)} If $\sigma\in G_1^{(\varrho)}$ and $c=h(z,\sigma z)$, then $|c|\ge1$, and if $|c|>1$ then
$\sigma=h\,1_c\,h'$ with $h,h'\in U(k)=H$.
\textup{(iii)} If $W(y)\ne0$ and $W((w_p\sigma)^{-1}y)\ne0$ with $\sigma\in G^{(\varrho)}_1$, then $y$ lies in a compact set
depending only on bounds for $|P_l(p)^{-1}|$, $l\le\varrho$; hence $J^\flat(w_p\sigma)$ is an absolutely convergent integral,
and $p\mapsto\Xi(1_{p_\varrho};p)$ is continuous on $(\C^\times)^\N$.
\textup{(iv)} $\langle J^\flat(\gamma),J^\flat(\gamma')\rangle=\iint\langle W(y),W(y')\rangle\,
\overline{\langle W(\gamma^{-1}y),W(\gamma'^{-1}y')\rangle}\,dy\,dy'$ whenever the integrals converge absolutely.
\end{lemma}

\begin{proof}
(i) $\theta_\varrho$ is carried by $G^{(\varrho)}_1$ since $1_c$ and $U(k)$ are. For $\sigma=(1_c)^{-1}h$ ($h\in U(k)$, $|c|\ge1$),
$\sigma^{-1}z=h^{-1}(sx_{k_0}-cz)$: the vector of $V_\varrho=X_0\oplus\C z$ with $z$-coordinate $-c$ and $X_0$-component
$h^{-1}(sx_{k_0})$, uniformly distributed on the sphere of radius $s$ when $h$ is Haar distributed. In the coordinates
$v=y+tz$ of $V_\varrho$, $h(v,v)=|y|^2-|t|^2$, and Lebesgue measure on $X_0\cong\C^k$ is $\frac{\pi^k}{(k-1)!}R^{k-1}dR\,d\omega$ in
$R=|y|^2$ ($d\omega$ the normalised sphere measure). Writing $\beta=iu$ (so $\pVtwsk=du$ and $h(v,v)=\delta^{-1}\beta=2u$), the disintegration of $dy\,dt$ along $h(v,v)$ with
respect to $\pVtwsk$ is twice the disintegration with respect to $d(h(v,v))$; at the value $-1$ this gives $\mu_{Q_\varrho}=\frac{2\pi^k}{(k-1)!}(|t|^2-1)^{k-1}dt\,d\omega$
on $\{|y|^2=|t|^2-1\}$, which is the image of $\theta_\varrho$ ($t=-c$, $dt=dc$).
(ii) $\sigma z=y+t'z$ with $y\in X_0$, and $-1=h(\sigma z,\sigma z)=|y|^2-|t'|^2$; $c=h(z,\sigma z)=-t'$, so $|c|^2=1+|y|^2\ge1$. If
$|c|>1$, choose $h\in U(k)$ with $h(sx_{k_0})=y$; then $h^{-1}\sigma z=sx_{k_0}-cz=1_cz$, so $h':=1_c^{-1}h^{-1}\sigma$ fixes $z$ and the
pairs, i.e.\ $h'\in H=U(k)$.
(iii) %
Let $W(y)\ne0$ and $W((w_p\sigma)^{-1}y)\ne0$ with $\sigma\in G_1^{(\varrho)}$, and let $B\ge1$ with $|P_a(p)^{-1}|\le B$ for all $a<\varrho$
(only $l<\varrho$ is needed). By \ref{p5:B2b:R3} there are $u,u'\in\sfU$ with $k_1:=uy$ and $k_2:=u'\sigma^{-1}w_p^{-1}y$ in
$K_{\mathrm{box}}=\{\|x\|_{\mathrm{op}}\le\pVtwbox\}$. Put $\eta=u'\sigma^{-1}$; it lies in $R^{(\varrho)}$, because $\sigma\in G^{(\varrho)}\subset R^{(\varrho)}$,
$\sfU=\sfU_{<\varrho}\subset R^{(\varrho)}$ (\ref{p5:B2b:T2}, \ref{p5:B2b:T4}) and $R^{(\varrho)}$ is a group. Then
\[
M:=k_1k_2^{-1}=u\,w_p\,\eta^{-1},\qquad\|M\|_{\mathrm{op}}\le\pVtwbox^2,
\]
since $k_2^{-1}=J_1k_2^*J_1$ with $J_1$ unitary, so $\|k_2^{-1}\|_{\mathrm{op}}=\|k_2\|_{\mathrm{op}}$. In particular every entry of $M$ has
modulus $\le\pVtwbox^2$.

\emph{Cramer's rule.} Fix $a<\varrho$ and a basis vector $i$, and let $Z$ be the $(a+1)\times(a+1)$ submatrix of $M$ with the rows
$e^*_0,\dots,e^*_{a-1},i$ and the columns $e_0,\dots,e_a$. We claim
\[
\det Z=P_a(p)\,u_{i,e^*_a},
\]
where $u_{i,e^*_a}$ is the $i$-coefficient of $ue^*_a$. Since $\eta^{-1}\in R^{(\varrho)}$ and $f_d=e_d$ for $d<\varrho$,
$\eta^{-1}e_d=e_d+\sum_{d'<d}C_{d'd}e_{d'}$; so the columns $e_0,\dots,e_a$ of $M$ are $Me_d=\sum_{d'\le d}C_{d'd}\,uw_pe_{d'}$ with
$C_{dd}=1$, and $uw_pe_{d'}=p_{d'}\,ue^*_{d'}$. Hence $Z=LC$, where $C=(C_{d'd})_{d',d\le a}$ is upper unitriangular and $L$ has the entries
$L_{b,d'}=p_{d'}\cdot(\text{coefficient of the row }b\text{ in }ue^*_{d'})$. By the proof of Lemma~\ref{p5:gf:lem:freecoords},
$ue^*_{d'}\in e^*_{d'}+V_{d'+1}+\langle e_0,\dots,e_{d'}\rangle$, and $e^*_b$ with $b<d'$ is none of these basis vectors; so the coefficient
of $e^*_b$ in $ue^*_{d'}$ is $0$ for $d'>b$ and $1$ for $d'=b$. Thus $L$ is lower triangular with diagonal $p_0,\dots,p_{a-1}$ and last entry
$p_au_{i,e^*_a}$, and $\det Z=\det L=P_a(p)u_{i,e^*_a}$. (If $i=e^*_b$ with $b<a$, both sides are $0$.)

\emph{The unipotent factor is bounded.} By the Leibniz formula $|\det Z|\le(a+1)!\,\pVtwbox^{2(a+1)}$, so
\[
|u_{i,e^*_a}|\le(a+1)!\,\pVtwbox^{2(a+1)}B=:c_1(B)\qquad(a<\varrho,\ i\text{ any basis vector}).
\]
Write $u=n_0(v_0,\beta_0)\cdots n_{\varrho-1}(v_{\varrho-1},\beta_{\varrho-1})$ (\ref{p5:B2b:T2}). By the proof of
Lemma~\ref{p5:gf:lem:freecoords}, the coordinates of $ue^*_a$ at the basis vectors of floor $>a$ are those of $v_a$, and its
$e_a$-coefficient is $\beta_a-\frac12h(v_a,v_a)$. Hence $|v_a|^2\le r\,c_1(B)^2$ and $|\beta_a|\le c_1(B)+\frac12|h(v_a,v_a)|\le c_1(B)+\frac12
rc_1(B)^2$. So $(v_a,\beta_a)_{a<\varrho}$ lies in a compact set depending only on $B$ (and on $\pVtwbox$, $r$, $\varrho$), and $u$ lies in its
image $K_\sfU(B)$ under the continuous map $(v_a,\beta_a)_a\mapsto\prod_an_a(v_a,\beta_a)$, a compact subset of $\sfU$.

\emph{Conclusion.} $y=u^{-1}k_1\in K_\sfU(B)^{-1}K_{\mathrm{box}}=:C(B)$, a compact set depending only on $B$, not on $\sigma$ or $y$.

\emph{Absolute convergence.} For $\gamma=w_p\sigma$ the integrand $y\mapsto W(y)\otimes\overline{W(\gamma^{-1}y)}$ of $J^\flat(\gamma)$ is
continuous (\ref{p5:B2b:R1}), bounded by $\|W\|_\infty^2$ and vanishes off $C(B)$; $C(B)$ has finite $dg$-measure. So the integral
converges absolutely.

\emph{Continuity.} Fix a head $p^0\in(\C^\times)^\N$ and $B>\max_{a<\varrho}|P_a(p^0)^{-1}|$. The set $\mathcal N$ of heads with
$|P_a(p)^{-1}|<B$ for all $a<\varrho$ is an open neighbourhood of $p^0$ (finitely many continuous conditions on $p_0,\dots,p_{\varrho-1}$).
The map $c\mapsto1_c$ is continuous on $\C^\times$: for $|c|\ge1$ its matrix entries $\bar c,c,\pm\sqrt{|c|^2-1}$ are continuous, for
$0<|c|<1$ it is $1_{c/|c|}$, and on $|c|=1$ both descriptions give $x_{k_0}\mapsto\bar cx_{k_0}$, $z\mapsto-cz$. Also $p\mapsto w_p$ is
continuous (entries $p_a$, $\bar p_a^{-1}$), and $1_{p_\varrho}\in G_1^{(\varrho)}$. Hence $(p,y)\mapsto W(y)\otimes\overline{W((w_p1_{p_\varrho})^{-1}y)}$
is continuous on $\mathcal N\times G_1$, and for $p\in\mathcal N$ it vanishes for $y\notin C(B)$ (by what was proved, with
$\sigma=1_{p_\varrho}$) and is bounded by $\|W\|_\infty^2\one_{C(B)}(y)$. By dominated convergence $p\mapsto J^\flat(w_p1_{p_\varrho})$ is
continuous on $\mathcal N$. The scalar factor of \eqref{p5:B2b:eq:Xi}, $\sqrt{c_G}((|p_\varrho|^2-1)_+)^{(k-1)/2}|I|^{-1}\prod_{a<\varrho}|p_a|^{\delta_a}$,
is continuous. So $p\mapsto\Xi(1_{p_\varrho};p)$ is continuous at $p^0$.
 (iv) Expand the inner product of $\C^{I\times I}$ coordinatewise and use Fubini.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace top identity, positivity, continuity]\label{p5:B2b:lem:topCprops}
\textup{(a)} If $\sigma\in G_1^{(\varrho)}$ and $p_\varrho=q_\varrho=h(z,\sigma z)$, then $J_{v,\varrho+1}(p,q)=
\langle\Xi(\sigma;p),\Xi(\sigma;q)\rangle$.
\textup{(b)} For heads $(a_s)_{s\in S}$ with a common entry at position $\varrho$, $(J_{v,\varrho+1}(a_s,a_{s'}))$ is positive
semidefinite.
\textup{(c)} $J_{v,\varrho+1}$ is jointly continuous.
\end{lemma}

\begin{proof}
(a) Let $c=p_\varrho$. If $|c|=1$ both sides vanish because of the factor $(|c|^2-1)_+$. Otherwise write $\sigma=h1_ch'$
(Lemma~\ref{p5:B2b:lem:topC}(ii)). Since $h$ commutes with $w_p$, $J^\flat(w_p\sigma)=J^\flat(h\,w_p1_c\,h')$, and the substitution
$y\mapsto hy$ in the integral together with \ref{p5:B2b:R1} gives $J^\flat(h\gamma h')=(\tau(h)\otimes\overline{\tau(h'^{-1})})
J^\flat(\gamma)$, a unitary operator independent of the head. The same operator acts for $q$, so the inner products agree.
(b) It is the Gram matrix of the vectors $\Xi(1_t;a_s)$, $t$ the common last entry. (c) Lemma~\ref{p5:B2b:lem:topC}(iii).
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace descent at the top floor of $\C$]\label{p5:B2b:prop:topdescentC}
For heads $p,q$ and measurable $\varphi$ with $|\varphi|\le1$, $c\mapsto\varphi(c)J_{v,\varrho+1}(p_c,q_c)$ is integrable
($p_c=p[\varrho\leftarrow\pVtwu c]$) and $\int_\C\varphi(c)J_{v,\varrho+1}(p_c,q_c)\,dc=c_F\,\pVtwI_\varrho\bigl(p,q;\varphi(Z_{\varrho\varrho})\bigr)$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{p5:B2b:prop:descentgeneral} with $i=\varrho$, $v(c)=1_c$, $\rho=\rho_\varrho$ and $\zeta=\mu_{U(k)}$ (carried by
$H=R^{(\varrho+1)}\cap G^{(\varrho)}$); $Z(1_c)_{\varrho\varrho}=c$ for $|c|\ge1$, and $\rho_\varrho(c)=0$ for $|c|<1$. The hypothesis
$\int\mathfrak F_\varrho d\pVtwgm<\infty$ is (E1). It remains to identify, for $|c|>1$, the integrand
\[
D_\varrho(p,q)\rho_\varrho(c)\int\Pi_\varrho(x,g;w_p1_c)\,d\pVtwgm(x)\,d\pVtwgm(g)
\]
(here $(\mu_H*\theta_\varrho)*\pVtwgm_{<\varrho}=\pVtwgm$) with $c_F^{-1}J_{v,\varrho+1}(p_c,q_c)$. The correlations from floor $\varrho+1$ on are
averages over $U(k)$, which acts unitarily on the values of $W$, so $C_{\varrho+1}(k_1;g,gx)=\langle W(g),W(gx)\rangle$ and, since $1_c$
commutes with $w_q$, $C_{\varrho+1}(k_d;(w_p1_c)^{-1}g,(w_p1_c)^{-1}gx)=\langle W((w_p1_c)^{-1}g),W((w_q1_c)^{-1}gx)\rangle$. With
$\pVtwgm=c_\pVtwgm dg$, the substitution $y'=gx$ and Lemma~\ref{p5:B2b:lem:topC}(iv), the integral is
$c_\pVtwgm^2\langle J^\flat(w_p1_c),J^\flat(w_q1_c)\rangle$. Finally
\[
\frac{c_G((|c|^2-1)_+)^{k-1}}{|I|^2}\prod_{a<\varrho}|p_aq_a|^{\delta_a}
=c_F\,D_\varrho(p,q)\,\rho_\varrho(c)\,c_\pVtwgm^2,
\]
because $|p_aq_a|_\C^{\delta_a/2}=|p_aq_a|^{\delta_a}$ and $c_Fc_\pVtwgm^2\cdot\frac{2\pi^k}{(k-1)!}=c_G|I|^{-2}$ by
\eqref{p5:B2b:eq:cF}; the left side is the product of the normalising factors of $\Xi(1_c;p_c)$ and $\Xi(1_c;q_c)$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the bottom value at $\C$]\label{p5:B2b:prop:realbottom}
For all heads $p,q$: $|c_F\,\pVtwI_0(p,q;1)|\le(1+b^{-10})/d$.
\end{proposition}

\begin{proof}
Write $k_F(x)=\langle W^\flat,R(x)W^\flat\rangle$ and $k_W(x)=\langle W,R(x)W\rangle$ (inner products on $\sfU\backslash G_1$).

\emph{(i) Reduction.} By Lemma~\ref{p5:B2b:lem:mass}, $\pVtwI_0=\int|C_0(k_1;1,x)|^2d\pVtwgm(x)$, and by
Proposition~\ref{p5:B2b:prop:Cmeasure}(b) (the integrand $y\mapsto\langle W^\flat(y),W^\flat(yx)\rangle$ is left $\sfU$-invariant)
$C_0(k_1;1,x)=c_\pVtwgm k_F(x)$. Hence
\[
c_F\pVtwI_0(p,q;1)=c_Fc_\pVtwgm^3\int_{G_1}|k_F(x)|^2dx=\frac{\lambda_*}{|I|^2}\int_{G_1}|k_F|^2dx .
\]
Let $T_1=b^{6r}\pVtwbox^{11n}$ and $B=B(T_1)$. We bound the integral over $B$ and over $G_1\setminus B$.

\emph{(ii) $B$ lies in a ball.} For $x\in B$, $\|x\|_{\mathrm{op}}\le1+r^2T_1^{99n}\le\pVtwbox^2T_1^{99n}$ (as $r^2+1\le\pVtwbox^2$ by
\ref{p5:B2b:R7}), and with $\pVtwbox\le b^{7n}$ (since $n\ge2$) this is $\le b^{14n+594nr+7623n^3}\le b^{700nr}$, because
$14n+7623n^3\le106nr$ ($r\ge k\ge10^9n^3$).

\emph{(iii) Transfer from $W^\flat$ to $W$.} For every $x$, by Cauchy--Schwarz on $\sfU\backslash G_1$, the right invariance of
$d\dot y$ and \ref{p5:B2b:R2}, $|k_F(x)-k_W(x)|\le|\langle W^\flat-W,R(x)W^\flat\rangle|+|\langle W,R(x)(W^\flat-W)\rangle|\le
2\varepsilon|I|$ with $\varepsilon=b^{-r^3f}$. By Minkowski's inequality in $L^2(B)$, \ref{p5:B2b:R4}, (ii) and \ref{p5:B2b:R5} with
$T=b^{700nr}$,
\[
\Bigl(\int_B|k_F|^2\Bigr)^{1/2}\le\frac{|I|}{\sqrt d}+2\varepsilon|I|\vol(B)^{1/2}\le\frac{|I|}{\sqrt d}\bigl(1+(4\varepsilon^2V)^{1/2}\bigr),
\qquad V=(b^{700nr})^{9r^2}b^{99r^2}.
\]
Since $f\ge4000n$, $2r^3f\ge8000nr^3\ge2+6300nr^3+99r^2+24$, so $4\varepsilon^2V\le b^{-24}$ and $\int_B|k_F|^2\le(1+b^{-12})^2|I|^2/d$.

\emph{(iv) Remote positions.} $|C_0(k_1;1,x)|^2\le\mathrm{pv}_0(k_1;1,x)^2=\mathfrak F_0(x)$ (Lemma~\ref{p5:B2b:lem:corr}(a)). Hence by
(E3) with $t=b^{6r}$,
\[
\frac{\lambda_*}{|I|^2}\int_{G_1\setminus B}|k_F|^2=c_F\int_{G_1\setminus B}|C_0(k_1;1,x)|^2d\pVtwgm(x)\le
\Theta\,\pVtwbox^{10^9n^4+24k}\,b^{6r(10^8n^4-\tilde k)}.
\]
By \ref{p5:B2b:R6} and $\pVtwbox\le b^{7n}$ the right side is $\le b^{E-6r\tilde k}/d$ with $E=4r^2+7\cdot10^9n^5+168nk+6\cdot10^8n^4r$. Now
$\tilde k\ge10^{10}n^4$ (from $k\ge n^7$ and $n\ge10^5$), $r=\tilde k+5n+5$, $k=\tilde k+3n+6$, so $6r\tilde k-4r^2=2r(\tilde k-10n-10)\ge r\tilde k\ge E-4r^2+12$; the remote
part is $\le b^{-12}/d$.

\emph{(v) Assembly.} With $\lambda_*\le1$ (Proposition~\ref{p5:B2b:prop:Cmeasure}(c)),
$|c_F\pVtwI_0|\le\bigl((1+b^{-12})^2+b^{-12}\bigr)/d\le(1+b^{-10})/d$, since
$(1+u^{12})^2+u^{12}=1+(3+u^{12})u^2\cdot u^{10}\le1+u^{10}$ for $0<u=b^{-1}\le\frac12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p5:thm:realband}]
Put $J_{v,i}(p,q)=c_F\pVtwI_i(p,q;1)$ for $i\le\varrho$ (floor forms of $W=W^\flat$) and $J_{v,\varrho+1}$ as in
Definition~\ref{p5:B2b:def:topC}. $\psi=\pVtwe$ has $\pVtwe(0)=1$.

\ref{p5:B2b:S1}: for $i<\varrho$, Theorem~\ref{p5:B2b:thm:descent} with $\varphi(c)=\pVtwe(\xi c)$ (and (E1)) gives integrability and
$\int\pVtwe(\xi c)J_{v,i+1}(p_c,q_c)dc=c_F\pVtwI_i(p,q;\pVtwe(\xi Z_{ii}))$; for $i=\varrho$ the same follows from
Proposition~\ref{p5:B2b:prop:topdescentC}. For $\xi=0$ the weight is $1$ and the right side is $J_{v,i}(p,q)$. For $\xi\ne0$, (E2)
(first kind of weight) and $|I|\ge1$ give the bound $\beta(\xi)H_i(p)H_i(q)$.
\ref{p5:B2b:S2}, \ref{p5:B2b:S3}: Lemma~\ref{p5:B2b:lem:topCprops}(b), (c).
\ref{p5:B2b:S4}: Proposition~\ref{p5:B2b:prop:realbottom}.
\ref{p5:B2b:S5}: (E2) with the second kind of weight ($g=1$, $\xi=p_i^{-1}-q_i^{-1}=\iota(p_i)-\iota(q_i)$, $j=i+1$) and $|I|\ge1$.
Part (b) of the theorem is Lemma~\ref{p5:B2b:lem:topCprops}(a).
\end{proof}

\subsection{The level places: proof of Theorem~\ref{p5:thm:finitesieve}}\label{p5:B2b:ss:finite}

Throughout, $A=\pVtwA$ for a conjugation-stable finite set $\Sfin$ (or a conjugation-stable subset $\Sfin'\subset\Sfin$; all
definitions are made for each such set, with the obvious notation $A_{\Sfin'}$, $K_{\Sfin'}$, \dots). Because $E/E^+$ is
unramified at all finite places (Part~II), every place in $\Sfin$ is split or inert over $E^+$.

\subsubsection*{The lattice datum}
In the basis of $\mathfrak M_0^\flat$ (Part~III, Lemma~\xref{p3:lem:Y0flat}) the Gram matrix of $V$ is unimodular over $\pVtwO$; $K_\Sfin=G(\pVtwA)\cap GL_r(\pVtwO)$ and
$K_\Sfin(M)=\{x\in K_\Sfin:M^{-1}(x-1)\text{ integral}\}$, a normal subgroup of $K_\Sfin$. The middle block has an integral basis made
of a hyperbolic pair (an isotropic $u$ with $h(u,z)=1$, built from $x_{k_0}/\bar\pi_N+z/N$), $3\varrho+6$ further hyperbolic pairs
(built from orthonormal pairs with an integral $c$, $\bar cc=-1$) and an orthonormal part of rank $k-(6\varrho+13)$; this uses
$k\ge1000(2\varrho+2)$ (F1). The top floor measure $\theta_\varrho$ is the image of $\mu_{Q_\varrho}$ under Eichler transformations
(Lemma~\ref{p5:B2b:lem:thetatop} below; those with unit pivot are integral, so $\theta_\varrho(K_\Sfin)\ge\vol(\pVtwO^\times)$), and $\mu_H$ is the
right Haar measure of $H(\pVtwA)$ with $\mu_H(H\cap K_\Sfin)=1$; then $\mu_H\{h:hg\in\sfU K_\Sfin\}\le1$ for all $g$, because the $h$ with
$hg\in\sfU K_\Sfin$ form one right coset of $H\cap K_\Sfin$.

\begin{lemma}[\AnalysisTag{ANA}\enspace the top floor measure at $\Sfin$]\label{p5:B2b:lem:thetatop}
Let $u=-(x_{k_0}/\bar\pi_N+z/N)$, $Q=Q_\varrho$, $\mathcal U=\{e\in Q:h(u,e)\in A^\times\}$, and for $e\in\mathcal U$ let $E_e\in G^{(\varrho)}$ be the
Eichler map \eqref{p5:gf:V14:eichler} (Step~2 of the proof of Proposition~\ref{p5:B2b:prop:topfinite}). Let $\theta_\varrho$ be the image of
$\mu_Q$ under $e\mapsto E_e$ (defined on $\mathcal U$). Then \textup{(a)} $\mu_Q(Q\setminus\mathcal U)=0$; $\theta_\varrho$ is $s$-finite,
carried by $G^{(\varrho)}$, and $\sigma\mapsto\sigma^{-1}z$ carries it to $\mu_Q$; \textup{(b)} $\theta_\varrho(K_\Sfin)\ge\vol(\pVtwO^\times)$.
\end{lemma}

\begin{proof}
Step~2 cited above is pure algebra and does not use $\theta_\varrho$: for $y$ with $h(u,y)\in A^\times$ it gives $E_y\in G^{(\varrho)}$, $E_yy=z$
when $y\in Q$, and the continuity of $y\mapsto E_y$ on the open set $\{h(u,y)\in A^\times\}$. Use the hyperbolic basis
$b_1=u$, $b_2=z-N\vartheta(x_{k_0}/\bar\pi_N+z/N)$, $x_i$ ($i\ne k_0$) of $V_\varrho$ (Lemma~\ref{p5:B2b:lem:GL}(d); $b_1=-v$ there). It is
obtained from the lattice basis by a matrix in $GL(\pVtwO)$ (on $\langle v,z\rangle$ it is $\bigl(\begin{smallmatrix}-1&-N\vartheta\\0&1\end{smallmatrix}\bigr)$),
so integrality may be read in either basis; $N$, $\vartheta\in\pVtwO$ ($h(z,z)=-N$ is an entry of the unimodular Gram matrix). By
Lemma~\ref{p5:B2b:lem:GL}(a),(b), $\mu_Q=\mu^{V_\varrho}_{-N}$ is the image of $dt\,dw\,\pVtwsk(a)$ ($t\in A^\times$, $w\in W'=\langle x_i:i\ne k_0\rangle$,
$a$ skew) under the flat chart $\kappa(t,w,a)=sb_1+tb_2+w$, $s=\bar t^{-1}\vartheta(-N-h(w,w))+ta$.

(a) $h(u,\kappa(t,w,a))=t\,h(b_1,b_2)=t\in A^\times$ ($b_1$ is isotropic and orthogonal to $W'$), so $\mu_Q$ is carried by $\mathcal U$. The map
$e\mapsto E_e$ is continuous on $\mathcal U$, so $\theta_\varrho$ is a Borel measure; $\mu_Q$ is finite on compact sets and $V_\varrho$ is
$\sigma$-compact, so $\mu_Q$ is $\sigma$-finite and its image $\theta_\varrho$ is $s$-finite. It is carried by $G^{(\varrho)}$. For $e\in\mathcal U$,
$E_e^{-1}z=e$, so the composite of $e\mapsto E_e$ and $\sigma\mapsto\sigma^{-1}z$ is the identity of $\mathcal U$, and the image of $\theta_\varrho$
under $\sigma\mapsto\sigma^{-1}z$ is $\mu_Q$ restricted to $\mathcal U$, which is $\mu_Q$.

(b) Let $B=\kappa(\pVtwO^\times\times W'(\pVtwO)\times\mathrm{Skew}(\pVtwO))$, with $W'(\pVtwO)$ the $\pVtwO$-span of the $x_i$. The parameter box
has mass $\vol(\pVtwO^\times)\cdot1\cdot1$ ($\pVtwsk(\mathrm{Skew}(\pVtwO))=1$, \S\ref{p5:B2b:ss:L4}), and it lies in $\kappa^{-1}(B)$, so
$\mu_Q(B)\ge\vol(\pVtwO^\times)$. Let $e=\kappa(t,w,a)\in B$. Then $s\in\pVtwO$ ($\bar t^{-1},\vartheta,N,h(w,w),t,a$ are integral), so $e$ is
integral, and $c:=h(u,e)=t\in\pVtwO^\times$. In \eqref{p5:gf:V14:eichler}, $v=e-z$ is integral; the form takes integral values on integral
vectors (integral Gram matrix), so $h(v,\cdot)$, $h(u,\cdot)$ and $s'=h(v,e)-\vartheta(h(e,e)-h(z,z))=h(v,e)$ are integral on the lattice;
$u$ is integral and $c^{-1}\in\pVtwO$. Hence $E_e$ maps $\pVtwO^r$ into itself. As $E_e$ is an isometry, $E_e^{-1}=J^{-1}E_e^*J$ with the
unimodular Gram matrix $J$, which is integral as well; so $E_e\in G\cap GL_r(\pVtwO)=K_\Sfin$. Therefore
$\theta_\varrho(K_\Sfin)=\mu_Q\{e\in\mathcal U:E_e\in K_\Sfin\}\ge\mu_Q(B)\ge\vol(\pVtwO^\times)$.
\end{proof}
 
\begin{lemma}[\AnalysisTag{ANA}\enspace volumes of Heisenberg boxes]\label{p5:B2b:lem:fl}
For $l<\varrho$ and an integral $g_0$ with $\bar g_0=g_0$:
$\eta_l(N_l\cap K_\Sfin(g_0))=|g_0|_\Sfin^{\delta_l}\,|g_0|_\Sfin^{1/2}$, where $K_\Sfin(g_0)$ is the principal congruence subgroup of
level $g_0$. Consequently $\pVtwfl:=(\eta_0*\dots*\eta_{\varrho-1})(\sfU\cap K_\Sfin(M))=\prod_{l<\varrho}|M|_\Sfin^{\delta_l+1/2}$, every
right coset of $\sfU\cap K_\Sfin(M)$ in $\sfU$ has this mass, and $\eta_l(N_l\cap K_\Sfin)=1$.
\end{lemma}

\begin{proof}
$n_l(v,\beta)\in K_\Sfin(g_0)$ if and only if $g_0^{-1}v$ and $g_0^{-1}\beta$ are integral (the entries of $n_l(v,\beta)-1$ are the
coordinates of $v$, $\beta-\vartheta h(v,v)$ and $h(v,\cdot)$, and $\vartheta$ is integral). The set of such $(v,\beta)$ is a box of
volume $|g_0|^{\delta_l}$ in $V_{l+1}$ times $\pVtwsk(g_0\cdot\mathrm{Skew}(\pVtwO))=|g_0|^{1/2}\pVtwsk(\mathrm{Skew}(\pVtwO))=|g_0|^{1/2}$
(multiplication by the hermitian element $g_0$ on the rank-one module of skew elements over the fixed ring has modulus
$|g_0|_\Sfin^{1/2}$). By \ref{p5:B2b:T2} and the integrality of the factorisation for integral elements,
$\sfU\cap K_\Sfin(M)=\prod_l(N_l\cap K_\Sfin(M))$ and the mass is the product. Right cosets have the same mass by invariance.
\end{proof}

\subsubsection*{Finite Bessel vectors and the mass integral}
Let $\chi\colon G(\pVtwA)\to\C$ be $\chi(u\gamma)=\psi_\Sfin(M^{-1}\sigma(u))$ for $u\in\sfU(\pVtwA)$, $\gamma\in K_\Sfin(M)$, and $\chi=0$ off
$\sfU K_\Sfin(M)$. It is well defined: if $u\gamma=u'\gamma'$ then $u'^{-1}u\in\sfU\cap K_\Sfin(M)$, so $M^{-1}\sigma(u'^{-1}u)$ is
integral and $\psi_\Sfin$ is trivial on $\pVtwO$ ($\psi_\Sfin(x)=\psi_f(-\varpi^{-1}x)$ and $\varpi^{-1}\pVtwO$ lies in the inverse
different); and $\sigma$ is additive on $\sfU$. $\chi$ is right $K_\Sfin(M)$-invariant and $|\chi|\le1$. For an intermediate group $Z$
choose representatives $c$ of the right cosets $K_\Sfin(M)c$ in $Z$ (finitely many) and put
\begin{gather*}
W_Z(y)=\bigl(\chi(yc^{-1})\bigr)_{c\in K_\Sfin(M)\backslash Z}\in\C^{K_\Sfin(M)\backslash Z},\\
\pVtwkap(Z)=\int_G\Bigl|\int_Z\chi(yxy^{-1})\,d\pVtwgm(y)\Bigr|^2d\pVtwgm(x),\qquad
\pVtwmr(Z)=\frac{\pVtwgm(Z)\,\pVtwgm(K_\Sfin(M))}{\pVtwfl^2}.
\end{gather*}
$W_Z$ is a cut Bessel function (Definition~\ref{p5:B2b:def:cut}) with $g=M$ and $K_{\mathrm{box}}=K_\Sfin$: $\chi(uy)=\psi_\Sfin(M^{-1}\sigma(u))
\chi(y)$, and $\chi(yc^{-1})\ne0$ forces $y\in\sfU K_\Sfin(M)c\subset\sfU K_\Sfin$. We write $\pVtwI^Z_j$ for its floor forms (for
$\pVtwgm=\pVtwgm_\Sfin$).

\begin{lemma}[\AnalysisTag{ANA}\enspace the bottom form at $\Sfin$]\label{p5:B2b:lem:finitemass}
For every $x\in G$, $\int_Z\chi(yxy^{-1})\,d\pVtwgm(y)=\pVtwfl\cdot C_0(k_1;1,x)$ for $W=W_Z$. Hence
\[
\pVtwI^Z_0(p,q;1)=\frac{\pVtwkap(Z)}{\pVtwfl^2}\qquad\text{and}\qquad\frac{\pVtwI^Z_0(p,q;1)}{\pVtwmr(Z)}=\frac{\pVtwkap(Z)}{\pVtwgm(Z)\pVtwgm(K_\Sfin(M))}\ge0 .
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{p5:B2b:prop:Cmeasure}(a), whose first step (moving the $\eta_l$ to the left) holds verbatim at $\Sfin$,
$\pVtwgm=(\eta_0*\dots*\eta_{\varrho-1})*\theta_{\ge0}$. For $\sigma\in G$ and a representative $c$, the function
$u\mapsto\overline{\chi(u\sigma c^{-1})}\chi(u\sigma xc^{-1})$ on $\sfU$ is constant (the two phases cancel). If $u\sigma\in K_\Sfin(M)c$,
then $\chi(u\sigma c^{-1})=1$ and $u\sigma xc^{-1}=(u\sigma x\sigma^{-1}u^{-1})(u\sigma c^{-1})$, so by right $K_\Sfin(M)$-invariance
$\chi(u\sigma x\sigma^{-1}u^{-1})=\overline{\chi(u\sigma c^{-1})}\chi(u\sigma xc^{-1})$. Since $Z$ is the disjoint union of the
$K_\Sfin(M)c$,
\[
\int_\sfU\one_Z(u\sigma)\chi(u\sigma x\sigma^{-1}u^{-1})\,du=\sum_c\overline{\chi(\sigma c^{-1})}\chi(\sigma xc^{-1})\cdot
\eta\{u:u\sigma c^{-1}\in K_\Sfin(M)\}
\]
with $\eta=\eta_0*\dots*\eta_{\varrho-1}$. The set $\{u:u\sigma c^{-1}\in K_\Sfin(M)\}$ is empty unless $\sigma c^{-1}\in\sfU K_\Sfin(M)$, i.e.\
unless $\chi(\sigma c^{-1})\ne0$, and then it is a right coset of $\sfU\cap K_\Sfin(M)$, of mass $\pVtwfl$ (Lemma~\ref{p5:B2b:lem:fl}). So
the right side is $\pVtwfl\langle W_Z(\sigma),W_Z(\sigma x)\rangle$, and integrating over $\theta_{\ge0}(\sigma)$ gives the first
claim. The rest follows from Lemma~\ref{p5:B2b:lem:mass} and the definition of $\pVtwmr$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace exact contribution of $K_\Sfin(M)$]\label{p5:B2b:lem:exactmain}
For every Haar measure $\mu$ and intermediate $Z$: $\int_{K_\Sfin(M)}|\int_Z\chi(yxy^{-1})d\mu(y)|^2d\mu(x)=\mu(Z)^2\mu(K_\Sfin(M))$.
In particular $\pVtwkap(Z)\ge\pVtwgm(Z)^2\pVtwgm(K_\Sfin(M))$.
\end{lemma}

\begin{proof}
For $y\in Z\subset K_\Sfin$ and $x\in K_\Sfin(M)$, $yxy^{-1}\in K_\Sfin(M)$ (normality), so $\chi(yxy^{-1})=1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace upper bound for the mass integral]\label{p5:B2b:lem:upper}
Under the hypotheses of (E4): $\pVtwkap(Z)\le\pVtwgm(Z)\pVtwgm(K_\Sfin(M))\bigl(\pVtwgm(Z)+Q^{-t}\bigr)$.
\end{lemma}

\begin{proof}
Split $G=K_\Sfin(M)\sqcup(G\setminus K_\Sfin(M))$. On $K_\Sfin(M)$ use Lemma~\ref{p5:B2b:lem:exactmain}. Off it,
$|\int_Z\chi(yxy^{-1})d\pVtwgm|^2=\pVtwfl^2|C_0(k_1;1,x)|^2\le\pVtwfl^2\mathfrak F_0(x)$ (Lemmas~\ref{p5:B2b:lem:finitemass},
\ref{p5:B2b:lem:corr}(a)), and (E4) gives the bound
\[
\pVtwfl^2Q^{-t}\pVtwmr(Z)=Q^{-t}\pVtwgm(Z)\pVtwgm(K_\Sfin(M)).
\]
\end{proof}

\begin{lemma}[\NumberTag{AN}\,\NumberTag{ALG}\enspace non-units and zeta values]\label{p5:B2b:lem:nonunits}
\textup{(a)} If $c\in\pVtwA^\times\cap\pVtwO$ and $c^{-1}\notin\pVtwO$, then $|c|_\Sfin\le\frac12$ and
$|c|_\Sfin\le\vol(\pVtwO\setminus\pVtwO^\times)$.
\textup{(b)} For $w\in W_0$ and $\Sfin_w=\{w,\bar w\}$: $\vol(\mathcal O_{\Sfin_w}\setminus\mathcal O_{\Sfin_w}^\times)\le2p_0^{-1}\le b^{-9}$.
\textup{(c)} Let $\zeta_{\pVtwO}(m)=\sum_I[\pVtwO:I]^{-m}$ over the ideals of finite index. Then $\zeta_{\pVtwO}(m)\le\zeta_E(m)$, and
$\zeta_E(u+v+4)^j\le1+2^{-u}$ whenever $j[E:\Q]\le2^v$.
\end{lemma}

\begin{proof}
(a) Some component $c_w$ lies in the maximal ideal, so $|c|\le q_w^{-1}\le\frac12$; and $c\pVtwO$ consists of non-units and has volume
$|c|$. (b) The non-units lie in $(\mathfrak p_w\times\mathcal O_{\bar w})\cup(\mathcal O_w\times\mathfrak p_{\bar w})$, of volume
$\le2/p_0$ (both residue fields are $\mathbb F_{p_0}$, the chosen places having norm $p_0$), and $2/p_0\le2b^{-10}\le b^{-9}$ by (F3).
(c) The ideals of finite index of $\pVtwO$ are the $\prod_w\mathfrak p_w^{e_w}$, of index the norm of the corresponding ideal of
$\mathcal O_E$. For $s=u+v+4$: $\log\zeta_E(s)\le2\sum_\mathfrak p\operatorname{N}\mathfrak p^{-s}\le2[E:\Q]\sum_{m\ge2}m^{-s}\le2[E:\Q]\cdot
3\cdot2^{-s}$ (at most $[E:\Q]$ primes above each rational prime, $-\log(1-y)\le2y$ for $y\le\frac12$), so
$j\log\zeta_E(s)\le6\cdot2^{v-s}\le2^{-u-1}$ and $\zeta_E(s)^j\le e^{2^{-u-1}}\le1+2^{-u}$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the volume of $K_\Sfin$]\label{p5:B2b:prop:volK}
$\vol(\pVtwO^\times)^{n}\le\pVtwgm_\Sfin(K_\Sfin)\le\zeta_{\pVtwO}(3\varrho+5)^n\le1+2^{-n}$, and $\pVtwgm_\Sfin$ is a Haar measure; the same
holds for every conjugation-stable $\Sfin'\subset\Sfin$. If $\vol(\pVtwO\setminus\pVtwO^\times)\le\frac12$ (for instance if $\Sfin$ consists
of chosen places and their conjugates: by the argument of Lemma~\ref{p5:B2b:lem:nonunits}(b) the non-units then have volume
$\le|\Sfin|/p_0\le4f\,b^{-10}\le\frac12$), then $2^{-n}\le\pVtwgm_\Sfin(K_\Sfin)$.
\end{proposition}

\begin{proof}
\emph{Lower bound.} $K_\Sfin$ is a group, so $\mu(K_\Sfin)\nu(K_\Sfin)\le(\mu*\nu)(K_\Sfin)$ for measures $\mu,\nu$. For $l<\varrho$ and
$c\in\pVtwO^\times$, $w_l(c)\in K_\Sfin$ and $|c|^{\delta_l}=1$, so $\zeta_l(K_\Sfin)\ge\vol(\pVtwO^\times)$; $\eta_l(K_\Sfin\cap N_l)=1$
(Lemma~\ref{p5:B2b:lem:fl}); $\theta_\varrho(K_\Sfin)\ge\vol(\pVtwO^\times)$ and $\mu_H(K_\Sfin)=1$ (the lattice datum). Multiplying over
the $\varrho+2$ floors gives $\pVtwgm(K_\Sfin)\ge\vol(\pVtwO^\times)^{\varrho+1}$.

\emph{Upper bound.} %
\emph{Idea of the proof.} Unfolding the unipotent floors turns $\pVtwgm(K_\Sfin)$ into the $\theta_{\ge0}$-mass of the points near
$K_\Sfin$, and peeling off one floor at a time bounds this mass by the product of the per-floor masses $F_l$
(Lemmas~\ref{p5:gf:V13:unfold} and~\ref{p5:gf:V13:floors}). On floor $l$ the condition ``near at $l+1$'' forces $\sigma^{-1}f_l$ to be an
integral point of the quadric $Q_l$ (Lemma~\ref{p5:gf:V13:chart}), so $F_l$ is at most the Gelfand--Leray mass of the integral
points of a quadric of a unimodular hermitian lattice. That mass is a local density; Fourier inversion along the value of the
form writes it as an integral of Gauss sums, and Weyl differencing bounds the Gauss sums (Lemma~\ref{p5:gf:V13:density}).

\smallskip\noindent\textbf{Attribution.} The integral of Gauss sums representing a local density, and its bound by Weyl
differencing, are the classical theory of Siegel's local densities (\cite{Siegel1935} and its hermitian analogues); the differencing step goes back to
Weyl \cite{Weyl1916}. \emph{What is changed here:} the bound is needed at a finite product $\pVtwA$ of local fields read as one ring, for an
arbitrary unimodular hermitian Gram matrix, uniformly in the value of the form, with an explicit constant $\zeta_{\pVtwO}$, and for
the fibre measures of \S\ref{p5:B2b:ss:tower} (the continuous disintegration with respect to the skew measure $\pVtwsk$), not for a
limit of volumes. The same two steps are carried out adelically, for the identity form, in Proposition~\ref{p5:B3ef:prop:gauss} and
Lemma~\ref{p5:B3ef:lem:localdensity}; we do not use those statements (their measure on the hermitian elements is defined differently) and prove the version needed here in Lemma~\ref{p5:gf:V13:density}.

\smallskip\noindent\textbf{Conventions for this proof.} $A=\pVtwA$, $\mathcal O=\pVtwO$, $\psi=\psi_\Sfin$, $\nu=\pVtwsk$, and $\vartheta\in\mathcal O$,
$\delta\in\mathcal O^\times$ are the trace-one element and the skew unit of \S\ref{p5:B2b:ss:L4}. $\mathrm{Herm}(A)$, $\mathrm{Skew}(A)$ are
the elements with $\bar x=x$, resp.\ $\bar x=-x$, and $\mathrm{Herm}(\mathcal O)=\mathrm{Herm}(A)\cap\mathcal O$,
$\mathrm{Skew}(\mathcal O)=\mathrm{Skew}(A)\cap\mathcal O$. As in the proof of Lemma~\ref{p5:B2b:lem:corr}(b), \emph{near at $\varrho+2$}
is read with $R^{(\varrho+2)}:=\sfU$: $y$ is near at $\varrho+2$ if $\sfU y\cap K_\Sfin\ne\emptyset$. Since $\sfU\subset R^{(\varrho+1)}$
(\ref{p5:B2b:T4} with $l=\varrho$) and $R^{(j+1)}\subset R^{(j)}$, near at $j+1$ implies near at $j$; and $G^{(j)}\subset R^{(j)}$, because an
element of $G^{(j)}$ fixes $f_0,\dots,f_{j-1}$. The set of points near at $j$ is $R^{(j)}K_\Sfin$, the product of a closed subgroup and
a compact set, hence closed. All measures below are $s$-finite (images of products of $\sigma$-finite measures), so Tonelli's theorem
applies to them. We use two properties of $\psi$:
\begin{enumerate}[label=\textup{($\Psi$\arabic*)}]
\item\label{p5:gf:V13:Psi1} $\psi(y+\bar y)=1$ for all $y\in A$ (\S\ref{p5:B2b:ss:tower}, ``Places''); hence $\psi(\bar y)=\psi(-y)$;
\item\label{p5:gf:V13:Psi2} for $y\in A$: $\psi(yc)=1$ for all $c\in\mathcal O$ if and only if $y\in\mathcal O$ ($\mathcal O$ is self-dual for
$\psi$: Lemma~\ref{p5:gf:V9:B1}, proved from the fact that $\varpi$ generates the different of $E$). In particular $\psi$ is trivial on
$\mathcal O$.
\end{enumerate}

\begin{lemma}[\NumberTag{AUT}\enspace unfolding at $K_\Sfin$]\label{p5:gf:V13:unfold}
The mass at $K_\Sfin$ admits the following unfolded expression:
\[
\pVtwgm(K_\Sfin)=\theta_{\ge0}\{\sigma\in G:\sigma\text{ is near at }\varrho+2\}.
\]
\end{lemma}

\begin{proof}
By the first step of the proof of Proposition~\ref{p5:B2b:prop:Cmeasure}(a), which uses only Proposition~\ref{p5:B2b:prop:integration}(iii)
and \ref{p5:B2b:T2} and holds verbatim at $\Sfin$ (as already used in Lemma~\ref{p5:B2b:lem:finitemass}), $\pVtwgm=\eta*\theta_{\ge0}$ with
$\eta=\eta_0*\dots*\eta_{\varrho-1}$, a Haar measure of the unipotent (hence unimodular) group $\sfU$. By Tonelli,
$\pVtwgm(K_\Sfin)=\int\eta\{u\in\sfU:u\sigma\in K_\Sfin\}\,d\theta_{\ge0}(\sigma)$. For fixed $\sigma$ the set $\{u:u\sigma\in K_\Sfin\}$ is
empty if $\sigma$ is not near at $\varrho+2$; otherwise pick $u_0$ in it; then $u\sigma=(uu_0^{-1})(u_0\sigma)$ lies in the group $K_\Sfin$
if and only if $uu_0^{-1}\in K_\Sfin$, so the set is the right coset $(\sfU\cap K_\Sfin)u_0$. Its $\eta$-mass is $\eta(\sfU\cap K_\Sfin)$ by
right invariance, and $\eta(\sfU\cap K_\Sfin)=\prod_{l<\varrho}\eta_l(N_l\cap K_\Sfin)=1$ by Lemma~\ref{p5:B2b:lem:fl} and its proof with
$g_0=1$ (then $K_\Sfin(g_0)=K_\Sfin$ and $|g_0|_\Sfin=1$).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace floor by floor]\label{p5:gf:V13:floors}
Put $F_l=\sup_{g\in G}\theta_l\{\sigma:\sigma g\text{ near at }l+1\}$ \textup{(}$l\le\varrho$\textup{)} and
$F_H=\sup_{g\in G}\mu_H\{h:hg\in\sfU K_\Sfin\}$. For $0\le l\le\varrho+1$ and every $c\in G$,
\[
\theta_{\ge l}\{\sigma:\sigma c\text{ near at }\varrho+2\}\le F_H\prod_{a=l}^{\varrho}F_a ,
\]
\textup{(}empty product $1$ for $l=\varrho+1$\textup{)}, and $F_H\le1$.
\end{lemma}

\begin{proof}
$F_H\le1$ is the lattice datum (\S\ref{p5:B2b:ss:finite}: the $h$ with $hg\in\sfU K_\Sfin$ form at most one right coset of $H\cap K_\Sfin$, of
$\mu_H$-mass $1$). Write $S_c=\{y:yc\text{ near at }\varrho+2\}$; it is closed, being the image of the closed set of near points under
right translation by $c^{-1}$. Descending induction on $l$. For $l=\varrho+1$, $\theta_{\ge\varrho+1}=\theta_{\varrho+1}=\mu_H$ (the floors
$\ge\varrho+2$ are $\delta_1$) and $S_c=\{h:hc\in\sfU K_\Sfin\}$, so the bound is the definition of $F_H$.

Let $l\le\varrho$. Then $\theta_{\ge l}=\theta_{\ge l+1}*\theta_l$, and by Tonelli
\[
\theta_{\ge l}(S_c)=\int\theta_{\ge l+1}(S_{\sigma c})\,d\theta_l(\sigma).
\]
Each $\theta_a$ ($a\ge l+1$) is carried by $G^{(a)}\subset G^{(l+1)}$ ($\theta_a=\zeta_a*\eta_a$ with $w_a(c)^{-1}\in G^{(a)}$ and $N_a\subset G^{(a)}$
for $a<\varrho$; $\theta_\varrho$ by definition; $\mu_H$ by $H=G^{(\varrho+1)}$), so $\theta_{\ge l+1}$ is carried by the group $G^{(l+1)}$. If
$\theta_{\ge l+1}(S_{\sigma c})>0$, there is $x\in G^{(l+1)}$ with $x\sigma c$ near at $\varrho+2$, i.e.\ $\xi x\sigma c\in K_\Sfin$ for some
$\xi\in\sfU$; as $\xi\in R^{(l+1)}$ and $x\in G^{(l+1)}\subset R^{(l+1)}$, $\sigma c$ is near at $l+1$. Hence the integrand is at most
$\one[\sigma c\text{ near at }l+1]\cdot\sup_{c'}\theta_{\ge l+1}(S_{c'})$, and by the induction hypothesis
$\theta_{\ge l}(S_c)\le\theta_l\{\sigma:\sigma c\text{ near at }l+1\}\cdot F_H\prod_{a=l+1}^{\varrho}F_a\le F_H\prod_{a=l}^{\varrho}F_a$.
\end{proof}

For $l\le\varrho$ let $V_l(\mathcal O)$ be the $\mathcal O$-span of the basis vectors of floor $\ge l$ (the basis of \S\ref{p5:B2b:ss:tower}:
$e_a,e^*_a$, the basis of $\mathfrak M_0^\flat$ in the middle block); it is a compact open subset of $V_l$.

\begin{lemma}[\AnalysisTag{ANA}\enspace one floor]\label{p5:gf:V13:chart}
For $l\le\varrho$: $F_l\le\mu_{Q_l}(V_l(\mathcal O))$.
\end{lemma}

\begin{proof}
Fix $g\in G$ and put $\Phi(y)=\one[yg\text{ near at }l+1]$, a measurable function on $G$ with $\Phi(ny)=\Phi(y)$ for $n\in R^{(l+1)}$
(nearness at $l+1$ is invariant under left multiplication by the group $R^{(l+1)}$). Recall that $\theta_l$ is carried by $G^{(l)}$
(proof of Lemma~\ref{p5:gf:V13:floors}).

\emph{If $g$ is not near at $l$}, then $\Phi(\sigma)=0$ for every $\sigma\in G^{(l)}$: if $\xi\sigma g\in K_\Sfin$ with $\xi\in R^{(l+1)}$, then
$\xi\sigma\in R^{(l)}$ (as $R^{(l+1)}\subset R^{(l)}\supset G^{(l)}$) and $g$ would be near at $l$. So $\theta_l\{\sigma:\sigma g\text{ near at }l+1\}=0$.

\emph{If $g$ is near at $l$}, choose $\xi\in R^{(l)}$ with $g_0:=\xi g\in K_\Sfin$. Proposition~\ref{p5:B2b:prop:integration}(ii), with $S=G$ and
$s=\xi$, gives $\int\Phi(\sigma\xi)\,d\theta_l(\sigma)=\int\Phi\,d\theta_l$, i.e.\
$\theta_l\{\sigma:\sigma g\text{ near at }l+1\}=\theta_l\{\sigma:\sigma g_0\text{ near at }l+1\}$, because
$\Phi(\sigma\xi)=\one[\sigma\xi g\text{ near at }l+1]=\one[\sigma g_0\text{ near at }l+1]$.

Now let $\sigma\in G^{(l)}$ with $\sigma g_0$ near at $l+1$: $\xi'\sigma g_0\in K_\Sfin$ for some $\xi'\in R^{(l+1)}$. Then
$\gamma:=\xi'\sigma=(\xi'\sigma g_0)g_0^{-1}\in K_\Sfin$, so $\gamma$ and $\gamma^{-1}$ have entries in $\mathcal O$
($K_\Sfin=G(A)\cap GL_r(\mathcal O)$). For $j<l$, $\sigma f_j=f_j$, so $\gamma f_j=\xi'f_j\in f_j+\langle f_0,\dots,f_{j-1}\rangle$; thus $\gamma$ is
unitriangular on the flag $\langle f_0\rangle\subset\dots\subset\langle f_0,\dots,f_{l-1}\rangle$, and by induction on $j$ so is $\gamma^{-1}$:
$\gamma^{-1}f_j\in f_j+\langle f_0,\dots,f_{j-1}\rangle$. Writing $\xi'f_l=f_l+\sum_{j<l}c_jf_j$,
\[
\sigma^{-1}f_l=\gamma^{-1}\xi'f_l=\gamma^{-1}f_l+\sum_{j<l}c_j\gamma^{-1}f_j\ \in\ \gamma^{-1}f_l+\langle e_0,\dots,e_{l-1}\rangle .
\]
Since $\sigma\in G^{(l)}$ preserves $V_l\ni f_l$, $\sigma^{-1}f_l\in V_l$; so its coordinates at the basis vectors of floor $<l$ vanish, and its
coordinates at the basis vectors of floor $\ge l$ (none of which is an $e_j$, $j<l$) are those of $\gamma^{-1}f_l$, which lie in $\mathcal O$
because $f_l$ is a basis vector ($e_l$, or $z$ for $l=\varrho$) and $\gamma^{-1}$ is integral. Hence $\sigma^{-1}f_l\in V_l(\mathcal O)$, and by
Proposition~\ref{p5:B2b:prop:integration}(i)
\[
\theta_l\{\sigma:\sigma g_0\text{ near at }l+1\}\le\theta_l\{\sigma:\sigma^{-1}f_l\in V_l(\mathcal O)\}=\mu_{Q_l}(V_l(\mathcal O)).
\]
Taking the supremum over $g$ proves the lemma.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace characters]\label{p5:gf:V13:chars}
\textup{(a)} For $b\in\mathrm{Skew}(A)$ and $x\in A$: $\psi(\vartheta b(x+\bar x))=\psi(bx)$.
\textup{(b)} If $b\in\mathrm{Skew}(A)$ and $\psi(\vartheta bs)=1$ for all $s\in\mathrm{Herm}(\mathcal O)$, then $b\in\mathcal O$.
\textup{(c)} $\mathrm{Skew}(\mathcal O)=\delta\,\mathrm{Herm}(\mathcal O)$; and if $x\in\mathrm{Herm}(A)$ and $\psi(\vartheta bx)=1$ for all
$b\in\mathrm{Skew}(\mathcal O)$, then $x\in\mathcal O$.
\end{lemma}

\begin{proof}
(a) $\overline{\vartheta b\bar x}=\bar\vartheta\bar bx=-\bar\vartheta bx$, so by \ref{p5:gf:V13:Psi1}
$\psi(\vartheta b\bar x)=\psi(-\overline{\bar\vartheta bx})=\psi(\bar\vartheta bx)$, and
$\psi(\vartheta bx)\psi(\bar\vartheta bx)=\psi((\vartheta+\bar\vartheta)bx)=\psi(bx)$.
(b) For $c\in\mathcal O$, $c+\bar c\in\mathrm{Herm}(\mathcal O)$, so $\psi(bc)=\psi(\vartheta b(c+\bar c))=1$ by (a); apply \ref{p5:gf:V13:Psi2}.
(c) $\delta$ is a skew unit of $\mathcal O$, so $s\mapsto\delta s$ maps $\mathrm{Herm}(\mathcal O)$ onto $\mathrm{Skew}(\mathcal O)$. Given $x$, put
$y=\delta x\in\mathrm{Skew}(A)$; for $s\in\mathrm{Herm}(\mathcal O)$, $\psi(\vartheta ys)=\psi(\vartheta(\delta s)x)=1$, so $y\in\mathcal O$ by (b) and
$x=\delta^{-1}y\in\mathcal O$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace integral points on a quadric]\label{p5:gf:V13:density}
Let $V'$ be a free $A$-module of rank $d_V\ge1$ with a hermitian form $h$ whose Gram matrix $J$ in a basis lies in $GL_{d_V}(\mathcal O)$,
let $dv$ be the coordinate Haar measure with $\vol(V'(\mathcal O))=1$, $V'(\mathcal O)$ the $\mathcal O$-span of the basis, and
$(\mu_\alpha)_{\alpha\in\mathrm{Herm}(A)}$ the Gelfand--Leray measures of \S\ref{p5:B2b:ss:tower} (we assume they exist; by
Lemma~\ref{p5:B2b:lem:GL} they do when $V'$ has a hyperbolic basis, which is the case for every $V'$ to which the lemma is applied: $V_l$,
and $A^b$ with $b\ge2$). Then for every $\alpha\in\mathrm{Herm}(A)$
\[
\mu_\alpha(V'(\mathcal O))\le\sum_I[\mathcal O:I]^{-(d_V-1)/2},
\]
the sum over the ideals $I$ of $\mathcal O$ of finite index. In particular $\mu_\alpha(V'(\mathcal O))\le\zeta_{\pVtwO}(m)$ whenever $d_V\ge2m+1$.
\end{lemma}

\begin{proof}
In coordinates $V'=A^{d_V}$, $h(v,w)=v^*Jw$ and $V'(\mathcal O)=\mathcal O^{d_V}$. We use exactly the defining properties of the
Gelfand--Leray measures: (GL1) $\mu_\alpha$ is carried by $\{h(v,v)=\alpha\}$; (GL2) $\int f\,dv=\int_{\mathrm{Skew}(A)}\int f\,d\mu_{\delta^{-1}\beta}\,d\nu(\beta)$
for Borel $f\ge0$; (GL3) $\beta\mapsto\int f\,d\mu_{\delta^{-1}\beta}$ is finite and continuous for $f\in C_c(V')$. Since $\mathcal O^{d_V}$ is
compact and open, its indicator lies in $C_c$, so $m(\beta):=\mu_{\delta^{-1}\beta}(\mathcal O^{d_V})$ is a continuous function
$\mathrm{Skew}(A)\to[0,\infty)$. For $\alpha\in\mathrm{Herm}(A)$ and $b\in\mathrm{Skew}(A)$ put
\[
G_\alpha(b)=\int_{\mathcal O^{d_V}}\psi\bigl(\vartheta b\,(v^*Jv-\alpha)\bigr)\,dv ,
\]
a continuous function of $b$ (dominated convergence) with $|G_\alpha|\le1$.

\emph{Step 1 (inversion): $m(\delta\alpha)\le\int_{\mathrm{Skew}(A)}|G_\alpha(b)|\,d\nu(b)$.} Let $t$ be the product of the residue
characteristics of the places in $\Sfin$, a positive integer; in $A$ it is hermitian, a unit, and lies in the maximal ideal at every
factor, so the sets $t^j\mathcal O$ ($j\in\N$) form a basis of neighbourhoods of $0$ in $A$. Put $L_j=t^j\mathrm{Herm}(\mathcal O)$ and
$L_j^\perp=t^{-j}\mathrm{Skew}(\mathcal O)$, compact open subgroups of $\mathrm{Herm}(A)$ and $\mathrm{Skew}(A)$.

(i) For $x\in\mathrm{Herm}(A)$: $\int_{L_j^\perp}\psi(\vartheta bx)\,d\nu(b)=\nu(L_j^\perp)\,\one[x\in L_j]$. Indeed $b\mapsto\psi(\vartheta bx)$ is
a continuous character of the compact group $L_j^\perp$. If $x=t^jx'$ with $x'\in\mathrm{Herm}(\mathcal O)$ and $b=t^{-j}b'$ with
$b'\in\mathrm{Skew}(\mathcal O)$, then $\vartheta bx=\vartheta b'x'\in\mathcal O$ and the character is trivial by \ref{p5:gf:V13:Psi2}. If $x\notin L_j$,
then $x'=t^{-j}x$ is hermitian and not in $\mathcal O$, so by Lemma~\ref{p5:gf:V13:chars}(c) some $b'\in\mathrm{Skew}(\mathcal O)$ has
$\psi(\vartheta b'x')\ne1$; then $b=t^{-j}b'\in L_j^\perp$ and $\psi(\vartheta bx)\ne1$; a nontrivial character of a compact group has
integral $0$ (translation invariance of Haar measure).

(ii) $\nu(L_j^\perp)\,\nu(\delta L_j)=1$. Indeed $\delta L_j=t^j\mathrm{Skew}(\mathcal O)$ (Lemma~\ref{p5:gf:V13:chars}(c)). Multiplication by the
hermitian unit $t$ is a topological automorphism of $\mathrm{Skew}(A)$, so by uniqueness of Haar measure $\nu(tX)=c\,\nu(X)$ for a
constant $c>0$; hence $\nu(t^j\mathrm{Skew}(\mathcal O))\nu(t^{-j}\mathrm{Skew}(\mathcal O))=c^jc^{-j}\nu(\mathrm{Skew}(\mathcal O))^2=1$
($\nu(\mathrm{Skew}(\mathcal O))=1$, \S\ref{p5:B2b:ss:L4}).

(iii) By Fubini (bounded integrand, compact domains), (i) with $x=v^*Jv-\alpha$, then (GL2) with
$f(v)=\one_{\mathcal O^{d_V}}(v)\one[h(v,v)\in\alpha+L_j]$ and (GL1), and finally (ii):
\begin{equation*}
    \begin{aligned}
\int_{L_j^\perp}G_\alpha\,d\nu=\nu(L_j^\perp)\,\vol\{v\in\mathcal O^{d_V}:h(v,v)\in\alpha+L_j\}
&=\nu(L_j^\perp)\int_{\delta\alpha+\delta L_j}m\,d\nu\\ &=\frac1{\nu(\delta L_j)}\int_{\delta\alpha+t^j\mathrm{Skew}(\mathcal O)}m\,d\nu .
    \end{aligned}
\end{equation*}
The right side is the mean of $m$ over $\delta\alpha+t^j\mathrm{Skew}(\mathcal O)$; these sets shrink to $\delta\alpha$ and $m$ is continuous, so it
tends to $m(\delta\alpha)$ as $j\to\infty$. The left side is at most $\int_{\mathrm{Skew}(A)}|G_\alpha|\,d\nu$ in modulus. This proves Step~1.

\emph{Step 2 (Weyl differencing).} For $b\in\mathrm{Skew}(A)$ let $I(b)=\{c\in\mathcal O:bc\in\mathcal O\}$. It is an ideal of $\mathcal O$ of finite
index (componentwise it is $\mathcal O_w$ or $b_w^{-1}\mathcal O_w$), stable under conjugation ($bc\in\mathcal O\iff\overline{bc}=-b\bar c\in\mathcal O$).
We claim $|G_\alpha(b)|^2\le[\mathcal O:I(b)]^{-d_V}$. Expanding $|G_\alpha(b)|^2$ as a double integral over $(v,y)\in(\mathcal O^{d_V})^2$ and
substituting $v=y+e$ (a measure preserving bijection of $(\mathcal O^{d_V})^2$), with $v^*Jv-y^*Jy=e^*Je+y^*w+w^*y$, $w=Je$ ($J$ is hermitian),
\[
|G_\alpha(b)|^2=\int_{\mathcal O^{d_V}}\psi(\vartheta b\,e^*Je)\int_{\mathcal O^{d_V}}\psi\bigl(\vartheta b(y^*w+w^*y)\bigr)\,dy\,de .
\]
Here $y^*w+w^*y=x+\bar x$ with $x=\sum_i\bar y_iw_i$, so by Lemma~\ref{p5:gf:V13:chars}(a) the inner integrand is
$\prod_i\psi(bw_i\bar y_i)$, a character of $y\in\mathcal O^{d_V}$; as $\bar y_i$ runs over $\mathcal O$, it is trivial if and only if
$bw_i\mathcal O\subset\ker\psi$ for all $i$, i.e.\ (by \ref{p5:gf:V13:Psi2}) $w\in I(b)^{d_V}$. So the inner integral is $\one[Je\in I(b)^{d_V}]$
(volume $1$, or $0$ for a nontrivial character). As $J$ and $J^{-1}$ have entries in $\mathcal O$, $Je\in I(b)^{d_V}\iff e\in I(b)^{d_V}$, and
$|G_\alpha(b)|^2\le\vol(I(b)^{d_V})=[\mathcal O:I(b)]^{-d_V}$ ($\mathcal O$ is the disjoint union of $[\mathcal O:I]$ translates of $I$).

\emph{Step 3 (counting).} The ideals of finite index of $\mathcal O=\prod_w\mathcal O_w$ are the $\prod_w\mathfrak p_w^{e_w}$ (as in the proof of
Lemma~\ref{p5:B2b:lem:nonunits}(c)); each is $I=u_I\mathcal O$ with $u_I\in\mathcal O\cap A^\times$ and $[\mathcal O:I]=|u_I|_\Sfin^{-1}$. If $I(b)=I$
then $u_I\in I(b)$, so $u_Ib\in\mathcal O$. For a unit $u$ let $S_u=\{b\in\mathrm{Skew}(A):ub\in\mathcal O\}$. The map
$(a,b)\mapsto\vartheta\delta^{-1}a+b$ carries $\nu\times\nu$ to $dc$ (\S\ref{p5:B2b:ss:L4}) and maps $S_u\times S_u$ into $u^{-1}\mathcal O$
($u(\vartheta\delta^{-1}a+b)=\vartheta\delta^{-1}(ua)+ub$, and $\vartheta,\delta^{-1}\in\mathcal O$); hence
$\nu(S_u)^2\le\vol(u^{-1}\mathcal O)=|u|_\Sfin^{-1}$. The sets $\{b:I(b)=I\}$ are Borel (countably many $I$; $I(b)\supseteq I$ iff
$b\in S_{u_I}$, and only finitely many ideals contain a given $I$) and partition $\mathrm{Skew}(A)$. With Step~1 and Step~2,
\[
\mu_\alpha(\mathcal O^{d_V})=m(\delta\alpha)\le\sum_I\int_{\{I(b)=I\}}|G_\alpha|\,d\nu\le\sum_I[\mathcal O:I]^{-d_V/2}\,\nu(S_{u_I})
\le\sum_I[\mathcal O:I]^{-d_V/2+1/2}.
\]
If $d_V\ge2m+1$ then $(d_V-1)/2\ge m$ and, as $[\mathcal O:I]\ge1$, the sum is at most $\zeta_{\pVtwO}(m)$ (Lemma~\ref{p5:B2b:lem:nonunits}(c)).
\end{proof}

\noindent\emph{Proof of the per-floor bound and of the upper bound for $\pVtwgm_\Sfin(K_\Sfin)$.} Let $l\le\varrho$. In the basis of the
vectors of floor $\ge l$, $V_l$ has rank $d_V=k+1+2(\varrho-l)$ ($e_a,e^*_a$ for $l\le a<\varrho$, and the middle block of rank $k+1$). The
Gram matrix of $V$ is unimodular over $\pVtwO$ and block diagonal for $V=\langle e_a,e^*_a:a<l\rangle\oplus V_l$, so its block on $V_l$ lies
in $GL_{d_V}(\pVtwO)$; the Haar measure of $V_l$ gives
$V_l(\mathcal O)$ volume $1$ and $\mu_{Q_l}=\mu^{V_l}_{h(f_l,f_l)}$ (\S\ref{p5:B2b:ss:L4}, \S\ref{p5:B2b:ss:tower}). By (F1) of
Proposition~\ref{p5:prop:admissible}, $k\ge1000(2\varrho+2)$, so $d_V\ge k+1\ge2(3\varrho+5)+1$. Lemmas~\ref{p5:gf:V13:chart}
and~\ref{p5:gf:V13:density} (with $m=3\varrho+5$) give
\[
F_l\le\mu_{Q_l}(V_l(\mathcal O))\le\zeta_{\pVtwO}(3\varrho+5)\qquad(0\le l\le\varrho),
\]
for the top floor $l=\varrho$ ($Q_\varrho$ the quadric $h(v,v)=-N$ of the middle block, $f_\varrho=z$) and for the lower floors
($h(v,v)=0$, $f_l=e_l$) alike, and uniformly in the splitting type of the places of $\Sfin$. Finally, by
Lemmas~\ref{p5:gf:V13:unfold} and~\ref{p5:gf:V13:floors} with $l=0$, $c=1$,
\[
\pVtwgm_\Sfin(K_\Sfin)=\theta_{\ge0}\{\sigma:\sigma\text{ near at }\varrho+2\}\le F_H\prod_{l=0}^{\varrho}F_l\le\zeta_{\pVtwO}(3\varrho+5)^{n}.
\]
Nothing here depends on $\Sfin$ beyond its being a conjugation-stable finite set of finite places, so the same holds for every
conjugation-stable $\Sfin'\subset\Sfin$. (The bound uses only $d_V\ge2(3\varrho+5)+1$; no block of orthonormal coordinates needs to be
split off.)
 
The last inequality is Lemma~\ref{p5:B2b:lem:nonunits}(c) with $u=n$, $v=2\varrho$, $j=n$ ($u+v+4=3\varrho+5$), which needs
$n[E:\Q]\le2^{2\varrho}$ ((F1$'$) of Proposition~\ref{p5:prop:admissible}). Haar: Proposition~\ref{p5:B2b:prop:integration}(iii)
with $B=K_\Sfin$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the mass without fixed vectors]\label{p5:B2b:prop:fullK}
The mass without fixed vectors has the following upper bound:
\[
\pVtwkap(K_\Sfin)\le(1+b^{-6})\,\pVtwgm(K_\Sfin)\,\pVtwgm(K_\Sfin(M)).
\]
\end{proposition}

\begin{proof}
Lemma~\ref{p5:B2b:lem:upper} with $Z=K_\Sfin$, $Q=2$ (allowed by Lemma~\ref{p5:B2b:lem:nonunits}(a)) and $t=n$ (allowed:
$n+2\cdot10^9n^4\le n^7\le k$), then Proposition~\ref{p5:B2b:prop:volK}: $\pVtwgm(K_\Sfin)+2^{-n}\le1+2^{1-n}=1+2^{-\varrho}\le1+b^{-6}$ by (F1).
\end{proof}
\begin{lemma}[\AnalysisTag{ANA}\enspace the mass integral of $K$; input to (J2)]\label{p5:lem:massintegral}
Let $\Sfin_0$ be the set of the chosen places above $p_0$ and $p_1$ and their conjugates, $\pVtwgm=\pVtwgm_{\Sfin_0}$, $K=K_{\Sfin_0}$,
$K(M)=K_{\Sfin_0}(M)$, and $a(x)=\int_K\chi(yxy^{-1})\,d\pVtwgm(y)$ for $x\in G(A_{\Sfin_0})$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int|a(x)|^2\,d\pVtwgm(x)=\pVtwkap(K)\le\pVtwgm(K)\,\pVtwgm(K(M))\bigl(\pVtwgm(K)+2^{-n}\bigr)$, and $2^{-n}\le\pVtwgm(K)$;
\item if $\gamma_s\in K$ ($s\in S$) have pairwise distinct reductions modulo $K(M)$, then
$\sum_{s\in S}|a(\gamma_s)|^2\le2\,\pVtwgm(K)^2$.
\end{enumerate}
With the identification $a(\gamma)=\pVtwgm(K)\,\tilde\psi^\natural(\bar\gamma)$ of \S\ref{p5:sec:unfolding} (Lemma~\ref{p5:B3b:lem:charmass};
$\bar\gamma$ the reduction of $\gamma$ in $\sfG$), (b) applied to lifts of all $s\in\sfG$ gives $\sum_{s\in\sfG}|\tilde\psi^\natural(s)|^2\le2$.
\end{lemma}

\begin{proof}
(a) Lemma~\ref{p5:B2b:lem:upper} with $Z=K$, $Q=2$ (Lemma~\ref{p5:B2b:lem:nonunits}(a)) and $t=n$ ($n+2\cdot10^9n^4\le k$), and
Proposition~\ref{p5:B2b:prop:volK} (the non-units of $\mathcal O_{\Sfin_0}$ have volume $\le4f/p_0\le\frac12$ by (F1)--(F3)).
(b) $a$ is constant on each coset $\gamma_sK(M)$: for $y\in K$ and $\gamma'\in K(M)$, $y\gamma_s\gamma'y^{-1}=(y\gamma_sy^{-1})(y\gamma'y^{-1})$
with $y\gamma'y^{-1}\in K(M)$, and $\chi$ is right $K(M)$-invariant. The cosets are pairwise disjoint. Hence
$\pVtwgm(K(M))\sum_s|a(\gamma_s)|^2\le\int|a|^2\le\pVtwgm(K)\pVtwgm(K(M))(\pVtwgm(K)+2^{-n})\le2\pVtwgm(K)^2\pVtwgm(K(M))$ by (a).
\end{proof}

\subsubsection*{The fixed-line gain}
For $w\in W_0$ let $\Sfin_w=\{w,\bar w\}$ (disjoint for distinct $w$, since no chosen place is the conjugate of another, and contained
in $\Sfin$). Let $D_w\ne0$ be a vector of the span of the frame modulo $w'$, $w'\in\{w,\bar w\}$, let
$\mathrm{red}_{w'}\colon K_{\Sfin_w}\to GL_r(\mathbb F_{p_0})$ be reduction of the $w'$-component in the lattice basis, and
$Z_w=\{x\in K_{\Sfin_w}:\mathrm{red}_{w'}(x)D_w=D_w\}$.

\begin{lemma}[\NumberTag{ALG}\enspace index of a vector stabiliser]\label{p5:B2b:lem:index}
$Z_w$ is intermediate for $\Sfin_w$ and $[K_{\Sfin_w}:Z_w]=p_0^r-1$.
\end{lemma}

\begin{proof}
$K_{\Sfin_w}(M)\subset\ker\mathrm{red}_{w'}\subset Z_w$. As $w$ is split over $E^+$, $x\mapsto x_w$ is an isomorphism of $G(E_w\times
E_{\bar w})$ onto $GL_r(E_w)$, the $\bar w$-component being determined by the unitary condition, $x_{\bar w}=\overline{{}^t(Jx_w^{-1}
J^{-1})}$ with the unimodular Gram matrix $J$; it maps $K_{\Sfin_w}$ onto $GL_r(\mathcal O_w)$. So $\mathrm{red}_{w'}$ maps $K_{\Sfin_w}$
onto $GL_r(\mathbb F_{p_0})$ (for $w'=\bar w$ composed with $s\mapsto{}^t(Js^{-1}J^{-1})$, an automorphism). $GL_r(\mathbb F_{p_0})$ acts
transitively on the $p_0^r-1$ nonzero vectors.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace one place]\label{p5:B2b:lem:oneplace}
For $\Sfin_w$ with its measure $\pVtwgm=\pVtwgm_{\Sfin_w}$ and $K=K_{\Sfin_w}$: $\pVtwkap(Z_w)\,\pVtwgm(K)\,b^{6k}\le\pVtwkap(K)\,\pVtwgm(Z_w)$.
\end{lemma}

\begin{proof}
Let $B=b^9$ and $t=k-10^{10}n^4$; by (F1) ($k\ge n^7\ge3\cdot10^{10}n^4+\dots$) we have $t+1+n+2\cdot10^9n^4\le k$, $6k\le9t$ and
$t+1<r$. (i) $[K:Z_w]=p_0^r-1\ge p_0^{t+1}\ge B^{t+1}$, so $B^{t+1}\pVtwgm(Z_w)\le\pVtwgm(K)$. (ii) $\pVtwgm(K)\ge2^{-n}$ by
Proposition~\ref{p5:B2b:prop:volK} and Lemma~\ref{p5:B2b:lem:nonunits}(b). (iii) $Q=B$ is allowed in (E4) by
Lemma~\ref{p5:B2b:lem:nonunits}(a),(b); Lemma~\ref{p5:B2b:lem:upper} with exponent $t+1+n$ and $B^{-n}\le2^{-n}\le\pVtwgm(K)$ give
$\pVtwkap(Z_w)\le\pVtwgm(Z_w)\pVtwgm(K(M))(\pVtwgm(Z_w)+B^{-t-1}\pVtwgm(K))$. (iv) $\pVtwkap(K)\ge\pVtwgm(K)^2\pVtwgm(K(M))$
(Lemma~\ref{p5:B2b:lem:exactmain}). (v) If $B\ge2$ and $B^{t+1}y\le q$, then $(y+B^{-t-1}q)B^t\le q$, because
$2(y+B^{-t-1}q)B^t\le B^{t+1}y+q\le2q$. (vi) $b^{6k}\le b^{9t}=B^t$. Combining,
$\pVtwkap(Z_w)\pVtwgm(K)b^{6k}\le\pVtwgm(Z_w)\pVtwgm(K(M))\pVtwgm(K)(\pVtwgm(Z_w)+B^{-t-1}\pVtwgm(K))B^t\le\pVtwgm(Z_w)\pVtwgm(K(M))\pVtwgm(K)^2\le
\pVtwgm(Z_w)\pVtwkap(K)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace products of blocks]\label{p5:B2b:lem:blocks}
Let $\Sfin=\Sfin_1\sqcup\dots\sqcup\Sfin_m$ with conjugation-stable $\Sfin_i$ and Haar measures $\mu_i$ on $G(A_{\Sfin_i})$. Then
$\pVtwgm_\Sfin=t\bigotimes_i\mu_i$ for some $t>0$, and for $Z=\prod_iZ_i$ ($Z_i$ intermediate): $\pVtwgm_\Sfin(Z)=t\prod_i\mu_i(Z_i)$ and
$\pVtwkap_{\pVtwgm_\Sfin}(Z)=t^3\prod_i\pVtwkap_{\mu_i}(Z_i)$. Hence if $\pVtwkap_{\mu_i}(Z_i)\mu_i(K_{\Sfin_i})c_i\le\pVtwkap_{\mu_i}(K_{\Sfin_i})\mu_i(Z_i)$
for every $i$, then $\pVtwkap(Z)\pVtwgm(K_\Sfin)\prod_ic_i\le\pVtwkap(K_\Sfin)\pVtwgm(Z)$.
\end{lemma}

\begin{proof}
$G(\pVtwA)=\prod_iG(A_{\Sfin_i})$, $K_\Sfin=\prod K_{\Sfin_i}$, $K_\Sfin(M)=\prod K_{\Sfin_i}(M)$, $\sfU(\pVtwA)=\prod\sfU(A_{\Sfin_i})$; $\psi_\Sfin$ is
the product of the $\psi_{\Sfin_i}$ and $\sigma$ is componentwise, so $\chi_\Sfin(x)=\prod_i\chi_{\Sfin_i}(x_i)$. Uniqueness of Haar measure
gives $t$; Fubini in the inner and in the outer integral gives the formula for $\pVtwkap$ ($t^2$ from the squared inner integral,
$t$ from the outer one). Multiplying the block inequalities, both sides carry $t^4$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace fixer gain and the bottom value at $\Sfin$]\label{p5:B2b:prop:finitebottom}
Let $\Sigma\subset W_0$ and $D=(D_w)_{w\in\Sigma}$ be as in Theorem~\ref{p5:thm:finitesieve}. Put
$Z=\prod_{w\in\Sigma}Z_w\times K_{\Sfin\setminus\bigcup_{w\in\Sigma}\Sfin_w}$. Then $Z$ is intermediate, it contains the $\Sfin$-component
of every $\gamma\in K$ whose reduction lies in $\Fix(\Sigma,D)$, $\pVtwkap(Z)\pVtwgm(K_\Sfin)b^{6k|\Sigma|}\le\pVtwkap(K_\Sfin)\pVtwgm(Z)$, and for
all heads
\[
0\le\frac{\pVtwI^Z_0(p,q;1)}{\pVtwmr(Z)}=\frac{\pVtwkap(Z)}{\pVtwgm(Z)\pVtwgm(K_\Sfin(M))}\le\frac{1+b^{-6}}{b^{6k|\Sigma|}} .
\]
\end{proposition}

\begin{proof}
The reduction of $\gamma$ at a chosen place $w$ is the $w$-component of its image in $\sfG$; for a vector given modulo $\bar w$, ``$s$ fixes
$D_w$'' means $\vartheta_J(s_w)D_w=D_w$ with $\vartheta_J(s)={}^t(Js^{-1}J^{-1})$, and $\mathrm{red}_{\bar w}(\gamma)=\vartheta_J(\mathrm{red}_w
(\gamma))$ (this follows from $\gamma^*J\gamma=J$, because complex conjugation exchanges the components of $E_v=E_w\times E_{\bar w}$ at the
split place $v$ below $w$; here the residue field $\mathbb F_{\bar w}$ is identified with $\mathbb F_w$ through this conjugation
$\sigma\colon E_{\bar w}\to E_w$, so that $(\gamma^*)_w={}^t\sigma(\gamma_{\bar w})$, and $J$, being integral and unimodular, is invertible
modulo $w$). So if the reduction of $\gamma$ lies in $\Fix(\Sigma,D)$ then $\gamma_{\Sfin_w}\in Z_w$ for $w\in\Sigma$, and
$\gamma_\Sfin\in Z$. Lemma~\ref{p5:B2b:lem:blocks} with $c_w=b^{6k}$ (Lemma~\ref{p5:B2b:lem:oneplace}, each block with its own floor-product
measure) and $c=1$ on the rest gives the inequality. Then Lemma~\ref{p5:B2b:lem:finitemass}, the inequality and
Proposition~\ref{p5:B2b:prop:fullK}:
$\pVtwkap(Z)/(\pVtwgm(Z)\pVtwgm(K(M)))\le\pVtwkap(K_\Sfin)/(\pVtwgm(K_\Sfin)\pVtwgm(K(M))b^{6k|\Sigma|})\le(1+b^{-6})b^{-6k|\Sigma|}$.
\end{proof}

\begin{remark}[relation to Part~III's measure]\label{p5:B2b:rem:scaling}
If $\pVtwgm_\Sfin=c_\Sfin\mu_\Sfin$ with $\mu_\Sfin(K_\Sfin)=1$ (\S\ref{p5:B2b:ss:L4}), then $\pVtwkap_{\pVtwgm}=c_\Sfin^3\pVtwkap_{\mu}$, so
\begin{equation}\label{p5:B2b:eq:scaling}
\frac{\pVtwkap_{\pVtwgm}(Z)}{\pVtwgm(Z)\pVtwgm(K_\Sfin(M))}=c_\Sfin\cdot\frac{\pVtwkap_{\mu_\Sfin}(Z)}{\mu_\Sfin(Z)\mu_\Sfin(K_\Sfin(M))} .
\end{equation}
The bottom value is the trivial $K_\Sfin(M)$-term (which contributes exactly $\mu_\Sfin(Z)=[K_\Sfin:Z]^{-1}$ to the second factor) times
$c_\Sfin\le1+2^{-n}$, plus the tail. This is where the leading constant at the level places is won: an \emph{upper} bound for one local
density, with all places of $\Sfin$ read as one ring, not a product of local factors $1+O(q_w^{-c})$.
\end{remark}

\subsubsection*{The top floor at $\Sfin$}
For a head $p$ and $l\in G^{(\varrho)}$ let
\[
\Xi_Z(p;l)=D_\varrho(p,1)\,J_Z(w_pl^{-1}),\qquad J_Z(\gamma)=\int_GW_Z(y)\otimes\overline{W_Z(\gamma^{-1}y)}\,d\pVtwgm(y)\ \in
\C^{(K_\Sfin(M)\backslash Z)^2}
\]
(an absolutely convergent integral of a compactly supported locally constant function; Lemma~\ref{p5:B2b:lem:topC}(iii) has the same proof
here).

\begin{definition}[fibre pairing and last-entry density]\label{p5:B2b:def:led}
For heads $p,q$ and $e\in Q_\varrho$ put $\pVtwfp(p,q)(e)=\int_H\langle\Xi_Z(p;hl),\Xi_Z(q;hl)\rangle\,d\mu_H(h)$, where $l\in G^{(\varrho)}$ is
any element with $l^{-1}z=e$ (two choices differ by an element of $H$ on the left, \ref{p5:B2b:T1}, and $\mu_H$ is right invariant), and
$\pVtwfp(p,q)(e)=0$ for $e\notin Q_\varrho$ and for $e\in Q_\varrho$ not of the form $l^{-1}z$. For $t\in\pVtwA$ let $\alpha(t)=t\bar t/N-N$, and let $\mu^{X_0}_{\alpha}$ be the Gelfand--Leray
measure of the sphere $\{x\in X_0:h(x,x)=\alpha\}$ in $X_0\cong\pVtwA^k$ (orthonormal coordinates). Then
\[
\pVtwled_Z(p,q)=|\pi_N|_\Sfin^{-1}\int_{X_0}\pVtwfp(p,q)\bigl(x-N^{-1}p_\varrho z\bigr)\,d\mu^{X_0}_{\alpha(p_\varrho)}(x),
\]
where $\pi_N$ is the $\Sfin$-component of the element with $\pi_N\bar\pi_N=N$. (The vector $e=x-N^{-1}tz$ satisfies $h(z,e)=t$, and
$h(e,e)=-N$ exactly when $h(x,x)=\alpha(t)$.)
\end{definition}

This is the last-entry density of \S\ref{p5:sec:mainterm} (Definition~\ref{p5:B3ef:def:led}), with $\mu_H(H(\pVtwO))=1$,
$\vol(\pVtwO)=1$, the factor $|\pi_N|_\Sfin^{-1}$, and the fibre measures $\mu^{X_0}_\alpha=\mu_\alpha$ of
Definition~\ref{p5:B3ef:def:GL}; the top form $J_{\Sfin,\varrho+1}=\pVtwled_Z/\pVtwmr(Z)$ of Theorem~\ref{p5:thm:finitesieve} is
\S\ref{p5:sec:mainterm}'s top form. By Lemma~\ref{p5:B3ef:lem:muindep} the ratio does not depend on the Haar measure of $G(\pVtwA)$ used
to form $\Xi_Z$ and $\pVtwmr$; we compute it with $\pVtwgm_\Sfin$, for which the descent \ref{p5:B2b:S1} at the top floor holds
(Proposition~\ref{p5:B2b:prop:topfinite}(c)). That $\mu_\alpha$ coincides with the continuous disintegration of $dx$ along
$h(x,x)$ with respect to $\pVtwsk$ (the form used in Lemma~\ref{p5:B2b:lem:lastentry}) is proved in \S\ref{p5:sec:mainterm}; it amounts to the Haar measure on hermitian elements dual to $\pVtwsk$ being the image of $\pVtwsk$ under
$\beta\mapsto\delta^{-1}\beta$. This is verified at every place of $\Sfin$, split or not, in Lemma~\ref{p5:gf:mt:fibre}.

\begin{lemma}[\AnalysisTag{ANA}\enspace the top quadric by its last entry]\label{p5:B2b:lem:lastentry}
For every continuous compactly supported $\Phi$ on $V_\varrho$,
\[
\int_{Q_\varrho}\Phi\,d\mu_{Q_\varrho}=|\pi_N|_\Sfin^{-1}\int_{\pVtwA}\int_{X_0}\Phi(x-N^{-1}tz)\,d\mu^{X_0}_{\alpha(t)}(x)\,dt .
\]
\end{lemma}

\begin{proof}
Write $e\in V_\varrho=X_0\oplus\pVtwA z$ as $e=x-N^{-1}tz$ with $x\in X_0$ (orthonormal coordinates) and $t=h(z,e)$; then
$h(e,e)=h(x,x)-t\bar t/N$. The coordinate Haar measure of $V_\varrho$ in the lattice basis ($x_i$ for $i\ne k_0$,
$x_{k_0}/\bar\pi_N+z/N$, $z$) is $|\det B|_\Sfin^{-1}$ times the Haar measure in the coordinates $(x,c)$ of $e=x+cz$, where $B$ is the
change of basis, $\det B=\bar\pi_N^{-1}$; so it is $|\pi_N|\,dx\,dc$, and with $c=-t/N$, $dc=|N|^{-1}dt=|\pi_N|^{-2}dt$. Hence the
Haar measure of $V_\varrho$ is $|\pi_N|^{-1}dx\,dt$. For fixed $t$, $e\mapsto h(e,e)$ is $x\mapsto h(x,x)-t\bar t/N$, so disintegrating
$|\pi_N|^{-1}dx\,dt$ along $h(e,e)$ (with respect to $\pVtwsk$) fibre by fibre gives, at the value $-N$, the measure
$|\pi_N|^{-1}\mu^{X_0}_{\alpha(t)}(x)\,dt$; it depends continuously on the value of $h$ (the $\mu^{X_0}_\alpha$ do, for $k\ge2$), so by
uniqueness of continuous disintegrations it is $\mu_{Q_\varrho}$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the top floor at $\Sfin$]\label{p5:B2b:prop:topfinite}
\textup{(a)} For heads $(a_s)_{s\in S}$ with a common entry at $\varrho$, $(\pVtwled_Z(a_s,a_{s'}))_{s,s'}$ is positive semidefinite.
\textup{(b)} $\pVtwled_Z$ is jointly continuous.
\textup{(c)} For heads $p,q$ and $\xi\in\pVtwA$, $t\mapsto\psi_\Sfin(\xi t)\pVtwled_Z(p_t,q_t)$ ($p_t=p[\varrho\leftarrow\pVtwu t]$) is integrable and
$\int\psi_\Sfin(\xi t)\pVtwled_Z(p_t,q_t)\,dt=\pVtwI^Z_\varrho(p,q;\psi_\Sfin(\xi Z_{\varrho\varrho}))$.
\end{proposition}

\begin{proof}
(a) Hermitian symmetry is clear. For $y\in\C^S$, with $t$ the common last entry,
$\sum_{s,s'}\bar y_sy_{s'}\pVtwled_Z(a_s,a_{s'})=|\pi_N|^{-1}\int\int_H\|\sum_sy_s\Xi_Z(a_s;hl_x)\|^2d\mu_H(h)\,d\mu^{X_0}_{\alpha(t)}(x)\ge0$, where
$l_x^{-1}z=x-N^{-1}tz$.

(b), (c): %
\emph{Idea of the proof.} Three facts are proved, and (b), (c) follow from them as in the outline of the statement. (1) The top
form is an integral over the top quadric of the fibre pairing (Step~5): a change of variables in the six integrals defining
$\pVtwI^Z_\varrho$, made legitimate by a compactness property of $W_Z$ (statement (K) below) and by (E0). (2) The fibre pairing is locally
constant along $Q_\varrho$, in the head, and compactly supported (Steps~1--3): the orbital integrals do not change under right
translation by a small element of $G^{(\varrho)}$, because $W_Z$ is right $K_\Sfin(M)$-invariant; explicit Eichler maps give local
sections of $l\mapsto l^{-1}z$. (3) The fibre measures exist, are weakly continuous and are unique, and the top quadric is
integrated by its last entry (Step~4): all are images of Haar measure under an explicit ``flat'' chart.

\smallskip\noindent\emph{Conventions.} Throughout $A=\pVtwA$, $\pVtwgm=\pVtwgm_\Sfin$, $W=W_Z$, $V_\varrho=X_0\oplus Az$ and
$Q=Q_\varrho=\{e\in V_\varrho:h(e,e)=-N\}$; $\pi=\pi_N$. The elements $\pi$ and $N=\pi\bar\pi$ are units of $A$ ($\Sfin$-components
of nonzero elements of $E$), and $\bar N=N$. We use the following properties of $A$, valid at split and at inert places alike
(\S\ref{p5:B2b:ss:tower}, \emph{Places}): $A^\times$ is open in $A$ and inversion is continuous on it; the non-units form a null set;
$|\bar c|_A=|c|_A$; $\vol(cX)=|c|_A\vol(X)$; an invertible matrix $X$ multiplies Haar measure on $A^m$ by $|\det X|_A$. $A^{\mathrm{sk}}$ and
$A^{\mathrm h}$ denote the skew and the hermitian elements, $\nu=\pVtwsk$. Heads are elements of $(A^\times)^\N$ with the product
topology, and $\bar p=(\bar p_a)_a$. Since $w_a(c)w_a(\bar c)$ fixes $e_a$ and $e^*_a$, $w_a(c)^{-1}=w_a(\bar c)$ and $w_p^{-1}=w_{\bar p}$;
$w_p$ depends continuously on $(p_0,\dots,p_{\varrho-1})$ and commutes with $G^{(\varrho)}$. $\Xi_Z(p;l)=D_\varrho(p,1)J_Z(w_pl^{-1})$
depends only on $p_0,\dots,p_{\varrho-1}$, and $D_\varrho(p,q)=D_\varrho(p,1)D_\varrho(q,1)$.

$W$ is locally constant (hence continuous), $|W(y)|^2\le[Z:K_\Sfin(M)]$, and $W(yk)=W(y)$ for $k\in K_\Sfin(M)$: the coordinate at a
representative $c$ is $\chi(ykc^{-1})=\chi(yc^{-1}\cdot ckc^{-1})=\chi(yc^{-1})$, since $c\in Z\subset K_\Sfin$ normalises $K_\Sfin(M)$ and $\chi$
is right $K_\Sfin(M)$-invariant; as $K_\Sfin(M)$ is open, $W$ is constant on the open cosets $yK_\Sfin(M)$. $\pVtwgm$ is a Haar measure of
$G$ (Proposition~\ref{p5:B2b:prop:volK}), hence left and right invariant ($G$ is unimodular). Because $\eta_\varrho=\eta_{\varrho+1}=\delta_1$
and $\theta_l=\delta_1$ for $l\ge\varrho+2$, $\pVtwgm_{\ge\varrho}=\mu_H*\theta_\varrho=\theta_{\ge\varrho}$, and $\pVtwgm=\pVtwgm_{\ge\varrho}*\pVtwgm_{<\varrho}$;
$\pVtwgm_{\ge\varrho}$ is carried by $G^{(\varrho)}$ and is invariant under right translation by $G^{(\varrho)}$
(Proposition~\ref{p5:B2b:prop:integration}(iii)). All measures below are $s$-finite (images of products of $\sigma$-finite measures:
$\theta_\varrho$ is the image of a chart measure, \S\ref{p5:B2b:ss:finite}), so Tonelli's and Fubini's theorems apply; all functions
are continuous or Borel. The \emph{orbit} is $\mathcal O=\{l^{-1}z:l\in G^{(\varrho)}\}\subset Q$. In Definition~\ref{p5:B2b:def:led} the value
$\pVtwfp(p,q)(e)$ is defined through an $l$ with $l^{-1}z=e$; for a point $e\in Q\setminus\mathcal O$ (should there be one) we read
$\pVtwfp(p,q)(e)=0$. Nothing below depends on this convention, because $\mathcal O$ is open in $Q$ (Step~2) and all integrals over
$Q$ are reduced to the orbit.

\smallskip\noindent\textbf{Step 0 (the compactness input).} We use the following statement, which is the form at $\Sfin$ of the
compactness statement of Lemma~\ref{p5:B2b:lem:topC}(iii) (the text before Definition~\ref{p5:B2b:def:led} says that it ``has the same
proof here''), with the uniformity in the head made explicit:
\begin{itemize}
\item[(K)] \emph{for every head $p$ there are a neighbourhood $\mathcal N_p$ of $p$ in $(A^\times)^\N$ and a compact set $\Omega_p\subset G$
such that $y\in\Omega_p$ whenever $r\in\mathcal N_p$, $\sigma\in G^{(\varrho)}$, $W(y)\ne0$ and $W((w_r\sigma)^{-1}y)\ne0$.}
\end{itemize}
\emph{Proof of \textup{(K)}} (the argument of Lemma~\ref{p5:B2b:lem:topC}(iii) at $\C$, with ideals in
place of absolute values). Let $W(y)\ne0$ and $W((w_r\sigma)^{-1}y)\ne0$ with $\sigma\in G^{(\varrho)}$. As $W(y')\ne0$ forces
$y'\in\sfU K_\Sfin(M)c\subset\sfU K_\Sfin$, there are $u,u'\in\sfU$ with $k_1:=uy\in K_\Sfin$ and $k_2:=u'\sigma^{-1}w_r^{-1}y\in K_\Sfin$. With
$\eta=u'\sigma^{-1}\in R^{(\varrho)}$ (as at $\C$), $M':=k_1k_2^{-1}=u\,w_r\,\eta^{-1}$ lies in the group $K_\Sfin$, so its entries lie in $\pVtwO$. For
$a<\varrho$ and a basis vector $i$, the submatrix of $M'$ with rows $e^*_0,\dots,e^*_{a-1},i$ and columns $e_0,\dots,e_a$ has determinant
$P_a(r)\,u_{i,e^*_a}$; this identity is purely algebraic and its proof in \cref{p5:B2b:lem:topC}(iii) (\emph{Cramer's rule}) holds verbatim over $A$. The
determinant lies in $\pVtwO$, so $u_{i,e^*_a}\in P_a(r)^{-1}\pVtwO$. Write $u=\prod_{a<\varrho}n_a(v_a,\beta_a)$ (\ref{p5:B2b:T2}); by the proof of
Lemma~\ref{p5:gf:lem:freecoords} (algebraic as well) the coordinates of $v_a$ are entries of $ue^*_a$ and the $e_a$-entry of $ue^*_a$ is
$\beta_a-\vartheta h(v_a,v_a)$. Hence $v_a\in P_a(r)^{-1}V_{a+1}(\pVtwO)$ and, the Gram matrix being integral and $\vartheta\in\pVtwO$,
$\beta_a\in P_a(r)^{-1}\pVtwO+(P_a(r)\overline{P_a(r)})^{-1}\pVtwO$, a compact set. Now let $\mathcal N_p$ be the set of heads $r$ with
$r_a/p_a\in\pVtwO^\times$ for $a<\varrho$, an open neighbourhood of $p$; for $r\in\mathcal N_p$, $P_a(r)\pVtwO=P_a(p)\pVtwO$. So
$(v_a,\beta_a)_{a<\varrho}$ lies in a compact set $B_p$ depending only on $p$, $u$ lies in the compact image $K_p$ of $B_p$ under
$(v_a,\beta_a)_a\mapsto\prod_an_a(v_a,\beta_a)$, and $y=u^{-1}k_1\in\Omega_p:=K_p^{-1}K_\Sfin$, compact.
Statement (K) is also what makes $J_Z(w_pl^{-1})$ ($l\in G^{(\varrho)}$) an integral of a compactly supported function, as asserted
before Definition~\ref{p5:B2b:def:led}: its integrand $W(y)\otimes\overline{W(lw_p^{-1}y)}$ vanishes unless $y\in\Omega_p$ (take $\sigma=l^{-1}$,
so that $(w_p\sigma)^{-1}y=lw_p^{-1}y$), and then
\begin{equation}\label{p5:gf:V14:Jbound}
|J_Z(w_pl^{-1})|\le[Z:K_\Sfin(M)]\,\pVtwgm(\Omega_p)\qquad(l\in G^{(\varrho)}).
\end{equation}

\smallskip\noindent\textbf{Step 1 (local constancy and compact support of $\Xi_Z$).}
\emph{(a) For every head $p$ there are a neighbourhood $\mathcal N'_p\subset\mathcal N_p$ of $p$ and an open neighbourhood $U_p$ of $1$ in
$G^{(\varrho)}$ such that $\Xi_Z(r;ls)=\Xi_Z(p;l)$ for all $r\in\mathcal N'_p$, $s\in U_p$, $l\in G^{(\varrho)}$.
(b) There is a compact set $C_p\subset G^{(\varrho)}$ such that $\Xi_Z(p;l)=0$ for $l\in G^{(\varrho)}\setminus C_p$.
(c) For heads $p,q$ and $e\in\mathcal O$ the integral defining $\pVtwfp(p,q)(e)$ converges absolutely; $\pVtwfp(p,q)$ vanishes outside the
compact set $K_p=\{l^{-1}z:l\in C_p\}\subset\mathcal O$; and $\pVtwfp(r,r')=\pVtwfp(p,q)$ for $r\in\mathcal N'_p$, $r'\in\mathcal N'_q$.}

(a) The map $(y,r,s)\mapsto y^{-1}w_psw_r^{-1}y$ is continuous on $G\times(A^\times)^\N\times G^{(\varrho)}$ and takes the value $1$ at
$(y,p,1)$. Since $K_\Sfin(M)$ is open and $\Omega_p$ is compact, the tube lemma gives a neighbourhood $\mathcal N''$ of $p$ and an open
neighbourhood $U_p$ of $1$ in $G^{(\varrho)}$ with $y^{-1}w_psw_r^{-1}y\in K_\Sfin(M)$ for all $y\in\Omega_p$, $r\in\mathcal N''$, $s\in U_p$. Let
$\mathcal N'_p$ be the set of $r\in\mathcal N_p\cap\mathcal N''$ with $r_a/p_a\in\pVtwO^\times$ for $a<\varrho$ (an open condition, as
$\pVtwO^\times$ is open); then $|r_a|_A=|p_a|_A$ and $D_\varrho(r,1)=D_\varrho(p,1)$. Fix $r\in\mathcal N'_p$, $s\in U_p$, $l\in G^{(\varrho)}$.
The integrands of $J_Z(w_r(ls)^{-1})$ and $J_Z(w_pl^{-1})$ are $W(y)\otimes\overline{W(lsw_r^{-1}y)}$ and $W(y)\otimes\overline{W(lw_p^{-1}y)}$. We
claim they agree at every $y$. This is clear if $W(y)=0$, or if $W(lsw_r^{-1}y)=W(lw_p^{-1}y)=0$. Otherwise (K) applies, with $\sigma=(ls)^{-1}$
and the head $r$, or with $\sigma=l^{-1}$ and the head $p$, and gives $y\in\Omega_p$; then
$lsw_r^{-1}y=lw_p^{-1}y\cdot(y^{-1}w_psw_r^{-1}y)\in lw_p^{-1}y\,K_\Sfin(M)$, and the right $K_\Sfin(M)$-invariance of $W$ gives the claim.
Hence $J_Z(w_r(ls)^{-1})=J_Z(w_pl^{-1})$, and with $D_\varrho(r,1)=D_\varrho(p,1)$ the assertion follows.

(b) Let $l\in G^{(\varrho)}$ with $\Xi_Z(p;l)\ne0$. Some $y$ has $W(y)\ne0\ne W(lw_p^{-1}y)$, so $y\in\Omega_p$ by (K) ($\sigma=l^{-1}$). Put
$y'=lw_p^{-1}y$. Then $W(y')\ne0$ and $(w_{\bar p}l)^{-1}y'=l^{-1}w_plw_p^{-1}y=y$, so $W((w_{\bar p}l)^{-1}y')\ne0$ and $y'\in\Omega_{\bar p}$ by (K)
for the head $\bar p$ ($\sigma=l$). Hence $l=y'y^{-1}w_p$ lies in $C_p:=\Omega_{\bar p}\Omega_p^{-1}w_p\cap G^{(\varrho)}$, which is compact
($G^{(\varrho)}$ is closed).

(c) Let $e=l^{-1}z$ with $l\in G^{(\varrho)}$. By (b) and \eqref{p5:gf:V14:Jbound} the integrand $h\mapsto\langle\Xi_Z(p;hl),\Xi_Z(q;hl)\rangle$ is
bounded and vanishes unless $h\in H\cap C_pl^{-1}$, a compact set, which has finite $\mu_H$-measure. If $\pVtwfp(p,q)(e)\ne0$, some $hl$
lies in $C_p$, and $(hl)^{-1}z=l^{-1}z=e$, so $e\in K_p$; $K_p$ is compact as the image of $C_p$ under the continuous map
$l\mapsto l^{-1}z$. The last assertion is (a) with $s=1$, for $p$ and for $q$.

\smallskip\noindent\textbf{Step 2 (Eichler maps onto $z$; the orbit is open in $Q$).} (These are hermitian analogues of Eichler's
transformations \cite{Eichler1952}; the formulas and their properties are proved here.) Put $u=-(x_{k_0}/\bar\pi+z/N)\in V_\varrho$. As
$h(x_{k_0},x_{k_0})=1$, $h(z,z)=-N$, $x_{k_0}\perp z$ and $\bar N=N$: $h(u,u)=(\pi\bar\pi)^{-1}-N^{-1}=0$ and $h(u,z)=-\bar N^{-1}h(z,z)=1$.
For $y\in V_\varrho$ with $c:=h(u,y)\in A^\times$ put $v=y-z$, $s=h(v,y)-\vartheta\,(h(y,y)-h(z,z))$ and
\begin{equation}\label{p5:gf:V14:eichler}
E_y(x)=x+h(v,x)\,u-c^{-1}h(u,x)\,(v+su)\qquad(x\in V).
\end{equation}
\emph{Then $E_y\in G^{(\varrho)}$; $E_yy=z$ if $y\in Q$; $E_z=1$; and $y\mapsto E_y$ is continuous on the open set $\{y:h(u,y)\in A^\times\}$.}
\emph{Isometry.} Write $\lambda(x)=h(v,x)$, $\mu(x)=h(u,x)$, $w=v+su$. Then $h(u,u)=0$, $h(u,v)=h(u,w)=c-1$, $h(v,u)=h(w,u)=\bar c-1$,
$h(w,w)=h(v,v)+s(\bar c-1)+\bar s(c-1)$, and $s+\bar s=h(v,v)$: indeed $h(v,y)+h(y,v)=2h(y,y)-h(z,y)-h(y,z)$, $\vartheta+\bar\vartheta=1$, and
$h(v,v)=h(y,y)-h(z,y)-h(y,z)+h(z,z)$. Expanding $h(E_yx,E_yx')$, the terms in $\overline{\lambda(x)}\mu(x')$ have coefficient
$1-c^{-1}-c^{-1}(c-1)=0$, those in $\overline{\mu(x)}\lambda(x')$ have coefficient $1-\bar c^{-1}-\bar c^{-1}(\bar c-1)=0$, and the coefficient of
$\overline{\mu(x)}\mu(x')$ is
\[
-c^{-1}s-\bar c^{-1}\bar s+(c\bar c)^{-1}h(w,w)=(c\bar c)^{-1}\bigl(h(v,v)-s-\bar s\bigr)=0 .
\]
So $h(E_yx,E_yx')=h(x,x')$. An $A$-linear isometry of $V$ is invertible (the Gram matrix $J$ of $V$ is invertible, and
$\overline{\det E_y}\det E_y=1$), so $E_y\in G$. The basis vectors of floor $<\varrho$ are orthogonal to $v,u\in V_\varrho$, so $E_y$ fixes them:
$E_y\in G^{(\varrho)}$. \emph{The image of $y$.} $E_yy=y+h(v,y)u-(v+su)=z+\vartheta(h(y,y)-h(z,z))u$, which is $z$ if $h(y,y)=-N$.
\emph{At $y=z$:} $v=0$, $s=0$, $c=1$, so $E_z=1$. The entries of $E_y$ are polynomials in the coordinates of $y$, their conjugates and $c^{-1}$,
whence the continuity.

\emph{Local sections.} Let $l_0\in G^{(\varrho)}$ and $e_0=l_0^{-1}z$. On the open neighbourhood $\{x\in V_\varrho:h(u,l_0x)\in A^\times\}$ of $e_0$
put $\sigma(x)=l_0^{-1}E_{l_0x}l_0\in G^{(\varrho)}$; it is continuous with $\sigma(e_0)=1$. If moreover $x\in Q$, then $l_0x\in Q$, so
$E_{l_0x}^{-1}z=l_0x$ and $(l_0\sigma(x))^{-1}z=l_0^{-1}E_{l_0x}^{-1}z=x$. In particular a neighbourhood of $e_0$ in $Q$ lies in $\mathcal O$.

\smallskip\noindent\textbf{Step 3 (fact (2): a step function).} \emph{For heads $p,q$ there are an open compact subgroup $L\subset V_\varrho$
and a function $\Phi\colon V_\varrho\to\C$, constant on the cosets of $L$ and vanishing outside the compact set $K_p+L$, such that
$\Phi=\pVtwfp(p,q)$ on $Q$.} In particular $\Phi$ is continuous with compact support.

\emph{Local constancy along $Q$.} Let $e_0=l_0^{-1}z\in\mathcal O$. Choose the open neighbourhood $O_{e_0}$ of $e_0$ on which $\sigma$ of Step~2
is defined and takes values in $U_p\cap U_q$ (Step~1(a)). For $x\in O_{e_0}\cap Q$ the element $l=l_0\sigma(x)$ satisfies $l^{-1}z=x$, so, with
$hl=hl_0\cdot\sigma(x)$ and Step~1(a) ($r=p$, resp.\ $q$),
\begin{multline*}
\pVtwfp(p,q)(x)=\int_H\langle\Xi_Z(p;hl_0\sigma(x)),\Xi_Z(q;hl_0\sigma(x))\rangle\,d\mu_H(h)\\
=\int_H\langle\Xi_Z(p;hl_0),\Xi_Z(q;hl_0)\rangle\,d\mu_H(h)=\pVtwfp(p,q)(e_0).
\end{multline*}
\emph{Uniformity.} $V_\varrho\cong A^{k+1}$ has a basis of neighbourhoods of $0$ consisting of open compact subgroups. For each $e\in K_p$
choose one, $L_e$, with $e+L_e\subset O_e$. Finitely many $e_i+L_{e_i}$ cover the compact set $K_p$; let $L=\bigcap_iL_{e_i}$. If $y\in K_p$,
$x\in Q$ and $x-y\in L$, then $y\in e_i+L_{e_i}$ for some $i$, hence $x\in e_i+L_{e_i}$, both lie in $O_{e_i}\cap Q$, and
$\pVtwfp(p,q)(x)=\pVtwfp(p,q)(e_i)=\pVtwfp(p,q)(y)$.
\emph{The function.} Put $\Phi(x)=\pVtwfp(p,q)(y)$ if $K_p\cap(x+L)$ contains a point $y$, and $\Phi(x)=0$ otherwise. Two such points $y,y'$
satisfy $y'\in Q$, $y'-y\in L$, so $\Phi$ is well defined; it depends only on $x+L$ and vanishes off $K_p+L$. For $x\in Q$: if $y\in K_p\cap(x+L)$
exists, $\Phi(x)=\pVtwfp(p,q)(y)=\pVtwfp(p,q)(x)$; if not, then $x\notin K_p$, so $\pVtwfp(p,q)(x)=0=\Phi(x)$ by Step~1(c).

\smallskip\noindent\textbf{Step 4 (fact (3): fibre measures by flat charts).}
\emph{(4a) There is $c\in\pVtwO$ with $c\bar c=-1$; then $|c|_A=1$.} It suffices to treat one conjugation orbit of places. If $w\ne\bar w$
(split), $E_w\times E_{\bar w}\cong F\times F$ with the factors exchanged, and $c=(1,-1)$ works. If $w=\bar w$ (inert; $E/E^+$ is
unramified, Part~II), $E_w/F$ is an unramified quadratic extension with residue fields $k'\supset k$, $|k|=q$, and conjugation induces
$x\mapsto x^q$ on $k'$. The norm $x\mapsto x^{q+1}$ maps the cyclic group $k'^\times$ of order $q^2-1$ onto its subgroup $k^\times$ of order
$q-1$ (the kernel has $q+1$ elements). So there is $c_0\in\mathcal O_w^\times$ with $\varepsilon:=-(c_0\bar c_0)^{-1}\in1+\mathfrak p_F$. The trace
$\mathcal O_w\to\mathcal O_F$ is onto (its image is an ideal not contained in $\mathfrak p_F$, since the residue trace of the separable
extension $k'/k$ is onto), so $\mathrm{Tr}(\mathfrak p_F^m\mathcal O_w)=\mathfrak p_F^m$. Given $\varepsilon_m\in1+\mathfrak p_F^m$ ($m\ge1$) choose
$x_m\in\mathfrak p_F^m\mathcal O_w$ with $\mathrm{Tr}\,x_m=\varepsilon_m-1$; then $(1+x_m)\overline{(1+x_m)}=1+\mathrm{Tr}\,x_m+x_m\bar x_m\equiv\varepsilon_m$ modulo
$\mathfrak p_F^{2m}$, and $\varepsilon_{m+1}:=\varepsilon_m((1+x_m)\overline{(1+x_m)})^{-1}\in1+\mathfrak p_F^{m+1}$. Starting from $\varepsilon_1=\varepsilon$, the product
$d=\prod_m(1+x_m)$ converges in $\mathcal O_w^\times$ and $d\bar d=\varepsilon$; then $c=c_0d$ has $c\bar c=-1$. Finally $|c|_A^2=|c\bar c|_A=1$.

\emph{(4b) Skew measures.} Let $\Psi_0(a,b)=\vartheta\delta^{-1}a+b$; it is a homeomorphism $A^{\mathrm{sk}}\times A^{\mathrm{sk}}\to A$ carrying $\nu\times\nu$
to $dc$ (\S\ref{p5:B2b:ss:L4}; the inverse is $c\mapsto(\delta(c+\bar c),\,c-\vartheta(c+\bar c))$). For a hermitian unit $m$, $X\mapsto\nu(mX)$ is a
Haar measure of $A^{\mathrm{sk}}$, and $\Psi_0(mX\times mX)=m\Psi_0(X\times X)$; so $\nu(mX)^2=|m|_A\nu(X)^2$. For $m=t\bar t$ ($t\in A^\times$):
$\nu(t\bar tX)=|t|_A\,\nu(X)$. Moreover $\int_B|t|_A^{-1/2}dt<\infty$ for every compact $B\subset A$: $B$ lies in a product of sets
$\varpi_w^{-j}\mathcal O_w$, and on one factor $\int_{\mathcal O_w}|t|^{-1/2}dt=\sum_{i\ge0}(1-q_w^{-1})q_w^{-i}q_w^{i/2}<\infty$.

\emph{(4c) Flat charts.}\label{p5:gf:V14:step4c} Let $V'$ be a free $A$-module with a hermitian form and a basis $b_1,b_2,b_3,\dots,b_m$ ($m\ge2$) with
$h(b_1,b_1)=h(b_2,b_2)=0$, $h(b_1,b_2)=1$, $b_1,b_2\perp b_i$ ($i\ge3$), and $dv=ds\,dt\,dw$ the coordinate Haar measure of $v=sb_1+tb_2+w$,
$w\in W'=\langle b_3,\dots,b_m\rangle$. For $\alpha\in A^{\mathrm h}$, $t\in A^\times$, $w\in W'$, $a\in A^{\mathrm{sk}}$ put
\begin{equation}\label{p5:gf:V14:chart}
\kappa_\alpha(t,w,a)=\bigl(\bar t^{-1}\vartheta\,(\alpha-h(w,w))+ta\bigr)b_1+tb_2+w ,
\end{equation}
and let $\lambda_\alpha$ be the image of $dt\,dw\,\nu(a)$ (on $A^\times\times W'\times A^{\mathrm{sk}}$) under~$\kappa_\alpha$. \emph{Then:
(i) $h(v,v)=\alpha$ for $v=\kappa_\alpha(t,w,a)$; (ii) for every Borel $F\ge0$ on $A^{\mathrm h}\times V'$,
\[
\int_{V'}F(h(v,v),v)\,dv=\int_{A^{\mathrm{sk}}}\int F(\delta^{-1}\beta,v)\,d\lambda_{\delta^{-1}\beta}(v)\,d\nu(\beta);
\]
(iii) for $f\in C_c(V')$ the integral
$\int f\,d\lambda_{\delta^{-1}\beta}$ is finite and continuous in $\beta$; (iv) if $(\lambda'_\alpha)$ is any family of measures with (ii) and (iii),
then $\int f\,d\lambda'_\alpha=\int f\,d\lambda_\alpha$ for all $f\in C_c(V')$ and all $\alpha$.} So $(\lambda_\alpha)$ are the Gelfand--Leray measures
of $V'$ in the sense of \S\ref{p5:B2b:ss:tower} (\emph{Floor measures}), they exist, and any family with the defining properties has the same
integrals against $C_c(V')$. (4b) and (4c) use of $A$ only \ref{p5:gf:V9:Pl1}--\ref{p5:gf:V9:Pl3}; they are the proof of
Lemma~\ref{p5:B2b:lem:GL}(a),(b), at both places.

(i) With $s$ the coefficient of $b_1$, $h(v,v)=\bar st+\bar ts+h(w,w)$, and $\bar st+\bar ts=(\bar\vartheta+\vartheta)(\alpha-h(w,w))+t\bar t(a+\bar a)
=\alpha-h(w,w)$, as $\alpha-h(w,w)$ is hermitian and $a$ skew.
(ii) Fix $t\in A^\times$ and $w$ (non-units are null) and let $G(s)=F(h(v,v),v)$ for $v=sb_1+tb_2+w$. Substitute $s=\bar t^{-1}(y-\vartheta h(w,w))$
($ds=|t|_A^{-1}dy$), then $y=\Psi_0(\beta,a')$ ($dy=d\nu(\beta)d\nu(a')$), then $a'=t\bar ta$ ($d\nu(a')=|t|_Ad\nu(a)$, by (4b)): the Jacobians cancel
and $s$ becomes the $b_1$-coefficient of $\kappa_{\delta^{-1}\beta}(t,w,a)$. So $\int G\,ds=\int_\beta\int_aF(\delta^{-1}\beta,\kappa_{\delta^{-1}\beta}(t,w,a))\,
d\nu(a)d\nu(\beta)$ by (i); integrate over $(t,w)$ and use Tonelli.
(iii) Let $K=\operatorname{supp}f$, $K_1,K_2$ its images under $v\mapsto t$, $v\mapsto w$, $D=\{s(v)-s(v'):v,v'\in K\}$ and $D'=\vartheta\delta^{-1}D+D$
(compact). Fix $t\in A^\times$, $w$, $\beta$ and let $S=\{a:\kappa_{\delta^{-1}\beta}(t,w,a)\in K\}$. It is empty unless $t\in K_1$, $w\in K_2$; for
$a,a'\in S$, $t(a-a')\in D$. Fix $(a_1^0,a_2^0)\in S\times S$; then $t(\Psi_0(a_1,a_2)-\Psi_0(a_1^0,a_2^0))\in D'$ on $S\times S$, so
$\nu(S)^2=\vol\Psi_0(S\times S)\le\vol(t^{-1}D')=|t|_A^{-1}\vol(D')$. Hence
\[
\Bigl|\int f(\kappa_{\delta^{-1}\beta}(t,w,a))\,d\nu(a)\Bigr|\le g(t,w):=\|f\|_\infty\one_{K_1}(t)\one_{K_2}(w)\,\vol(D')^{1/2}|t|_A^{-1/2},
\]
and $g$ is integrable by (4b): this gives finiteness. For fixed $(t,w)$ the point $\kappa$ determines $a$ continuously and independently of
$\beta$: $a$ is the skew part $y-\bar y$ of $y=\bar\vartheta t^{-1}s$ (the other summand of $y$ is $\vartheta\bar\vartheta(t\bar t)^{-1}(\alpha-h(w,w))$,
hermitian, and $\bar\vartheta a-\vartheta\bar a=a$). So $a$ stays in a compact set where $f(\kappa)\ne0$, and dominated convergence in $a$, then in
$(t,w)$ with the majorant $g$, gives the continuity in $\beta$.
(iv) Let $f\ge0$ in $C_c(V')$ and $\varphi(\beta)=\int f\,d\lambda_{\delta^{-1}\beta}$, $\varphi'$ likewise; both are finite and continuous. For compact
$S\subset A^{\mathrm{sk}}$, (ii) with $F(\gamma,v)=f(v)\one_S(\delta\gamma)$ gives $\int_S\varphi\,d\nu=\int_S\varphi'\,d\nu$. If
$\varphi(\beta_0)\ne\varphi'(\beta_0)$, a compact neighbourhood $S$ of $\beta_0$ on which the real function $\varphi-\varphi'$ has a constant sign and modulus $\ge\frac12|\varphi(\beta_0)-\varphi'(\beta_0)|$ has $\nu(S)>0$ (a Haar
measure charges open sets), a contradiction. Complex $f$: split into four nonnegative parts.

\emph{(4d) The two spaces.} \emph{$X_0$:} with $c$ of (4a), $b_1=x_1+cx_2$, $b_2=\vartheta x_1-c\bar\vartheta x_2$, $b_i=x_i$ ($3\le i\le k$; $k\ge2$)
satisfy the hypotheses of (4c) with $h(b_i,b_j)=\delta_{ij}$ ($i,j\ge3$): $h(b_1,b_1)=1+\bar cc=0$, $h(b_2,b_2)=\vartheta\bar\vartheta(1+\bar cc)=0$,
$h(b_1,b_2)=\vartheta-\bar cc\bar\vartheta=1$. The change of basis from $(x_i)$ has determinant $-c(\vartheta+\bar\vartheta)=-c$ of modulus $1$, so $dv$ is the
Haar measure of $X_0$ in orthonormal coordinates. By (4c), $\mu^{X_0}_\alpha$ exists, $\int f\,d\mu^{X_0}_\alpha=\int f\,d\lambda^{X_0}_\alpha$ for
$f\in C_c(X_0)$, and $\alpha\mapsto\int f\,d\mu^{X_0}_\alpha$ is continuous; $\mu^{X_0}_\alpha$ is carried by $\{h(x,x)=\alpha\}$ (Definition of the
Gelfand--Leray measures; for $\lambda_\alpha$ this is (i)).
\emph{$V_\varrho$:} take $b_1,b_2,x_3,\dots,x_k,\pi^{-1}z$, with $T=\mathrm{diag}(1,\dots,1,-1)$ ($h(\pi^{-1}z,\pi^{-1}z)=-N/(\pi\bar\pi)=-1$). In the
proof of Lemma~\ref{p5:B2b:lem:lastentry} the Haar measure of $V_\varrho$ (lattice coordinates) is $|\pi|_A\,dx\,dc$ for $e=x+cz$; the coordinate of
$e$ along $\pi^{-1}z$ is $y=\pi c$, $dy=|\pi|_Adc$, so the Haar measure of $V_\varrho$ is $dx\,dy$, the coordinate Haar measure of this basis.
For $w\in\langle x_3,\dots,x_k\rangle$ and $y=-\bar\pi^{-1}t$ one has $y\pi^{-1}z=-N^{-1}tz$ and $h(w+y\pi^{-1}z,w+y\pi^{-1}z)=h(w,w)-t\bar t/N$, so by
\eqref{p5:gf:V14:chart}
\[
\kappa^{V_\varrho}_{-N}\bigl(t_0,\,w+y\pi^{-1}z,\,a\bigr)=\kappa^{X_0}_{\alpha(t)}(t_0,w,a)-N^{-1}tz,\qquad\alpha(t)=t\bar t/N-N,
\]
and $dy=|\pi|_A^{-1}dt$. Hence, for $f\in C_c(V_\varrho)$, by (iv) for $V_\varrho$ (recall $\mu_{Q_\varrho}=\mu^{V_\varrho}_{-N}$) and Fubini (justified
by the same computation for $|f|$, which is finite by (iii)), and by (iv) for $X_0$ at each $t$:
\emph{$t\mapsto|\pi|_A^{-1}\int_{X_0}f(x-N^{-1}tz)\,d\mu^{X_0}_{\alpha(t)}(x)$ is integrable on $A$ and its integral is $\int_{Q}f\,d\mu_{Q}$.} This is
Lemma~\ref{p5:B2b:lem:lastentry} together with the integrability in $t$; it does not use the continuity in $\alpha$, and (4d) also supplies the
existence and the continuity of $\alpha\mapsto\mu^{X_0}_\alpha$ ($k\ge2$) on which the proof given after the lemma relies.

\smallskip\noindent\textbf{Step 5 (fact (1): the top form on the top quadric).} Let $\omega(x)=\psi_\Sfin(\xi Z(x)_{\varrho\varrho})=\psi_\Sfin(\xi h(z,xz))$.
By \ref{p5:B2b:T3}, $\omega(hxh')=\omega(x)$ for $h,h'\in H$ ($H$ fixes all frame vectors). For $l\in G^{(\varrho)}$ put
$P(l)=\langle\Xi_Z(p;l),\Xi_Z(q;l)\rangle$ and, on $G^3$,
\begin{equation}\label{p5:gf:V14:Theta}
\Theta(l,y_1,y_2)=\omega(l^{-1})\,\langle W(y_1),W(y_2)\rangle\,\langle W(lw_q^{-1}y_2),W(lw_p^{-1}y_1)\rangle .
\end{equation}
\emph{(i) $\Theta$ is integrable for $\pVtwgm_{\ge\varrho}\times\pVtwgm\times\pVtwgm$.} Since $\pVtwgm_{\ge\varrho}$ is carried by $G^{(\varrho)}$, (K) shows that
$\Theta\ne0$ forces $y_1\in\Omega_p$ ($W(y_1)\ne0\ne W(lw_p^{-1}y_1)$) and $y_2\in\Omega_q$. For fixed $a,b\in G$, $W(la)\ne0$ implies $\sfU la\cap K_\Sfin\ne\emptyset$,
so $la$ is near at $\varrho+2$ ($\sfU\subset R^{(\varrho+2)}$, as in the proof of Lemma~\ref{p5:B2b:lem:corr}(a)); by (E0) for $l=\varrho$,
$\int|\langle W(la),W(lb)\rangle|\,d\pVtwgm_{\ge\varrho}(l)\le[Z:K_\Sfin(M)]\,c_{\mathrm{E}}$, where $c_{\mathrm E}<\infty$ is the constant called
$V_\varrho$ in (E0) (not the space $V_\varrho$). With $a=w_q^{-1}y_2$, $b=w_p^{-1}y_1$:
$\int|\Theta|\le[Z:K_\Sfin(M)]^2c_{\mathrm E}\,\pVtwgm(\Omega_p)\pVtwgm(\Omega_q)<\infty$.
\emph{(ii) For $l\in G^{(\varrho)}$, $\iint\Theta(l,y_1,y_2)\,d\pVtwgm(y_1)d\pVtwgm(y_2)=D_\varrho(p,q)^{-1}\omega(l^{-1})P(l)$.} Expand the inner product of
$\C^{I\times I}$ coordinatewise ($I=K_\Sfin(M)\backslash Z$; conjugate-linear in the first variable):
$\langle J_Z(\gamma),J_Z(\gamma')\rangle=\iint\langle W(y_1),W(y_2)\rangle\langle W(\gamma'^{-1}y_2),W(\gamma^{-1}y_1)\rangle$, absolutely convergent by (K);
take $\gamma=w_pl^{-1}$, $\gamma'=w_ql^{-1}$ and multiply by $D_\varrho(p,1)D_\varrho(q,1)=D_\varrho(p,q)$.
\emph{(iii) Change of variables.} For Borel $F\ge0$ on $G^3$, using in turn the left invariance of $\pVtwgm$ ($y_2=y_1x$), the convolutions
$\pVtwgm=\mu_H*\theta_\varrho*\pVtwgm_{<\varrho}$ ($y_1=h\sigma g$), the right invariance of $\pVtwgm_{\ge\varrho}$ under $h\sigma\in G^{(\varrho)}$
($l=l'(h\sigma)^{-1}$) and $\pVtwgm_{\ge\varrho}=\mu_H*\theta_\varrho$ ($l'=k\tau$):
\[
\int F\,d(\pVtwgm_{\ge\varrho}\times\pVtwgm\times\pVtwgm)=\int F\bigl(k\tau(h\sigma)^{-1},\,h\sigma g,\,h\sigma gx\bigr)\,
d\mu_H(h)\,d\theta_\varrho(\sigma)\,d\mu_H(k)\,d\theta_\varrho(\tau)\,d\pVtwgm(x)\,d\pVtwgm_{<\varrho}(g).
\]
For $F=\Theta$ (integrable by (i), so the identity holds for it too): $\omega(h\sigma\tau^{-1}k^{-1})=\omega(\sigma\tau^{-1})$, and since $w_p,w_q$ commute
with $G^{(\varrho)}$, $k\tau(h\sigma)^{-1}w_p^{-1}h\sigma g=k\tau w_p^{-1}g$ and $k\tau(h\sigma)^{-1}w_q^{-1}h\sigma gx=k\tau w_q^{-1}gx$. So the
integrand on the right is
\[
\Psi(h,\sigma,k,\tau,x,g)=\omega(\sigma\tau^{-1})\,\langle W(h\sigma g),W(h\sigma gx)\rangle\,\langle W(k\tau w_q^{-1}gx),W(k\tau w_p^{-1}g)\rangle ,
\]
and $\Psi$ is integrable for the product of the six measures.
\emph{(iv) The form.} In Definition~\ref{p5:B2b:def:forms} with $j=\varrho$, $\theta_{\ge\varrho+1}=\mu_H$ and $d=d^{(\varrho)}_{p,q}=w_q^{-1}w_p$; the twisted
argument is $(\sigma w_p\tau^{-1})^{-1}\sigma g=\tau w_p^{-1}g$, and $dk\tau w_p^{-1}gx=k\tau w_q^{-1}gx$ since $d$ commutes with $k\tau$. Hence
\begin{gather*}
C_{\varrho+1}(k_1;\sigma g,\sigma gx)=\int_H\langle W(h\sigma g),W(h\sigma gx)\rangle\,d\mu_H(h),\\
\overline{C_{\varrho+1}(k_d;\tau w_p^{-1}g,\tau w_p^{-1}gx)}=\int_H\langle W(k\tau w_q^{-1}gx),W(k\tau w_p^{-1}g)\rangle\,d\mu_H(k),
\end{gather*}
so the integrand of the definition at $(\sigma,\tau,x,g)$ is $\iint_{H\times H}\Psi(h,\sigma,k,\tau,x,g)\,d\mu_H(h)\,d\mu_H(k)$. By Fubini
(integrability of $\Psi$), $\pVtwI^Z_\varrho(p,q;\omega)=D_\varrho(p,q)\int\Psi$, whatever the order of integration.
By (iii), (ii) and Fubini,
\[
\pVtwI^Z_\varrho(p,q;\omega)=D_\varrho(p,q)\int\Theta=\int_G\omega(l^{-1})P(l)\,d\pVtwgm_{\ge\varrho}(l)
=\int_G\int_H\omega((h\sigma)^{-1})P(h\sigma)\,d\mu_H(h)\,d\theta_\varrho(\sigma).
\]
For $\sigma\in G^{(\varrho)}$ (where $\theta_\varrho$ is carried) and $h\in H$: $\omega((h\sigma)^{-1})=\psi_\Sfin(\xi h(z,\sigma^{-1}z))$ ($h^{-1}z=z$), and
$\int_HP(h\sigma)\,d\mu_H(h)=\pVtwfp(p,q)(\sigma^{-1}z)$ by Definition~\ref{p5:B2b:def:led} with $l=\sigma$. The function
$e\mapsto\psi_\Sfin(\xi h(z,e))\pVtwfp(p,q)(e)$ is Borel and bounded on $Q$ with compact support (Step~3), and $\sigma\mapsto\sigma^{-1}z$ carries
$\theta_\varrho$ to $\mu_Q$ (Proposition~\ref{p5:B2b:prop:integration}(i)). Therefore
\begin{equation}\label{p5:gf:V14:fact1}
\pVtwI^Z_\varrho\bigl(p,q;\psi_\Sfin(\xi Z_{\varrho\varrho})\bigr)=\int_{Q}\psi_\Sfin(\xi h(z,e))\,\pVtwfp(p,q)(e)\,d\mu_{Q}(e).
\end{equation}

\smallskip\noindent\textbf{Step 6 (proof of (c)).} Let $\Phi$ be the function of Step~3 for $(p,q)$ and $g(e)=\psi_\Sfin(\xi h(z,e))\Phi(e)$, a continuous
compactly supported function on $V_\varrho$. Let $t\in A^\times$ (non-units are null). The heads $p_t,q_t$ differ from $p,q$ only at the entry
$\varrho$, so $\pVtwfp(p_t,q_t)=\pVtwfp(p,q)$. For $x$ in the sphere $\{h(x,x)=\alpha(t)\}$, which carries $\mu^{X_0}_{\alpha(t)}$, the point
$e=x-N^{-1}tz$ lies in $Q$ and $h(z,e)=-N^{-1}t\,h(z,z)=t$; so $\pVtwfp(p,q)(e)=\Phi(e)$ and
\[
\psi_\Sfin(\xi t)\,\pVtwled_Z(p_t,q_t)=|\pi|_A^{-1}\int_{X_0}g(x-N^{-1}tz)\,d\mu^{X_0}_{\alpha(t)}(x).
\]
By Step~4(4d) the right side is integrable in $t$, with integral $\int_Qg\,d\mu_Q$. As $\mu_Q$ is carried by $Q$, where
$\Phi=\pVtwfp(p,q)$, this is $\int_Q\psi_\Sfin(\xi h(z,e))\pVtwfp(p,q)(e)\,d\mu_Q(e)$, which is $\pVtwI^Z_\varrho(p,q;\psi_\Sfin(\xi Z_{\varrho\varrho}))$ by \eqref{p5:gf:V14:fact1}.

\smallskip\noindent\textbf{Step 7 (proof of (b)).} Fix heads $p,q$, and let $\Phi$, $L$ be as in Step~3. Let $p',q'$ be heads with $p'\in\mathcal N'_p$,
$q'\in\mathcal N'_q$ and $N^{-1}(p'_\varrho-p_\varrho)z\in L$; these conditions define a neighbourhood of $(p,q)$ (they involve finitely many entries,
and $L$ is open). By Step~1(c), $\pVtwfp(p',q')=\pVtwfp(p,q)$. For $x$ with $h(x,x)=\alpha(p'_\varrho)$ the point $e'=x-N^{-1}p'_\varrho z$ lies in $Q$, so
$\pVtwfp(p',q')(e')=\Phi(e')=\Phi(x-N^{-1}p_\varrho z)$, by the $L$-invariance of $\Phi$. As $\mu^{X_0}_{\alpha(p'_\varrho)}$ is carried by that sphere,
\[
\pVtwled_Z(p',q')=|\pi|_A^{-1}\int_{X_0}f\,d\mu^{X_0}_{\alpha(p'_\varrho)},\qquad f(x)=\Phi(x-N^{-1}p_\varrho z).
\]
$f$ is continuous with compact support ($x\mapsto x-N^{-1}p_\varrho z$ is a closed embedding of $X_0$ into $V_\varrho$), $p'_\varrho\mapsto\alpha(p'_\varrho)$ is
continuous, and $\alpha\mapsto\int f\,d\mu^{X_0}_\alpha$ is continuous (Step~4(4d)). Hence $\pVtwled_Z$ is continuous at $(p,q)$.

\smallskip\noindent\emph{Inputs and places.} Besides statements of this section, the proof uses (K) (Step~0, proved there), (E0) of
Theorem~\ref{p5:B2b:thm:engine} at the floor $\varrho$ only (Step~5(i)), Proposition~\ref{p5:B2b:prop:volK} for the Haar property of $\pVtwgm_\Sfin$, and
Proposition~\ref{p5:B2b:prop:integration}(i),(iii). It does not use (E1): the integrability of the top form follows from (K) and (E0). Every
step holds at split and at inert places of $\Sfin$ (Step~4(4a) treats both; the scaling of $\nu$ and the integrability of $|t|_A^{-1/2}$ are
proved for all of $A$ at once). Parts (b) and (c) concern the fibre measures $\mu^{X_0}_\alpha$ of this section (continuous disintegrations
with respect to $\pVtwsk$); the identification of these measures with
those of Definition~\ref{p5:B3ef:def:GL} (of $\pVtwled_Z$ with the last-entry density of Definition~\ref{p5:B3ef:def:led}) is a matter of
\S\ref{p5:sec:mainterm} and does not enter here.
 \end{proof}

\begin{remark}[top-floor facts used by the main term]\label{p5:B2b:rem:topfacts}
\S\ref{p5:sec:mainterm} applies Siegel's formula to the step function of Step~3 of the proof above (fact (2) there, Part~V) and uses two further facts: for a
positive semidefinite matrix $R$ on a finite set of heads, $\sum R_{ss'}\pVtwfp(a_s,a_{s'})(e)\ge0$ on $Q_\varrho$, and coset sums of
$\sum R_{ss'}\langle\Xi_Z(a_s;l_\theta),\Xi_Z(a_{s'};l_\theta)\rangle$ over elements $l_\theta$ with $l_\theta^{-1}z=e$ and pairwise
distinct classes modulo $K_\Sfin(M)$ are bounded by $\mu_H(H\cap K_\Sfin(M))^{-1}\sum R_{ss'}\pVtwfp(a_s,a_{s'})(e)$. The first is the computation in the proof of (a); the second holds because distinct cosets give disjoint pieces of the
$H$-integral. They belong to the statement of (B3e) and are recorded here only for the interface.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{p5:thm:finitesieve}]
Let $Z$ be the group of Proposition~\ref{p5:B2b:prop:finitebottom}; (a) holds. Put $J_{\Sfin,i}=\pVtwI^Z_i(\cdot,\cdot;1)/\pVtwmr(Z)$ for $i\le\varrho$
and $J_{\Sfin,\varrho+1}=\pVtwled_Z/\pVtwmr(Z)$; $\pVtwmr(Z)$ is a positive finite constant. $\psi_\Sfin(0)=1$.

\ref{p5:B2b:S1}: for $i<\varrho$, Theorem~\ref{p5:B2b:thm:descent} (with (E1)) gives integrability and
$\int\psi_\Sfin(\xi c)J_{\Sfin,i+1}(p_c,q_c)dc=\pVtwI^Z_i(p,q;\psi_\Sfin(\xi Z_{ii}))/\pVtwmr(Z)$; for $i=\varrho$ use
Proposition~\ref{p5:B2b:prop:topfinite}(c). For $\xi=0$ this is $J_{\Sfin,i}(p,q)$. For $\xi\in\pVtwA^\times$, (E2) bounds it by
$|\xi|^{-(k-n^7)/2}[\pVtwO:\pVtwO\cap\xi^{-1}\pVtwO]^{-6}(2/|M|_\Sfin)^{n^6}\Lambda^\Sfin_i(p)\Lambda^\Sfin_i(q)$. Since the index is $\ge1$, the power
$-6$ may be replaced by $-3$; and $|M|_\Sfin=M^{-2f}$ ($\Sfin$ contains all places above $M$, and $[E:\Q]=2f$), so by (F3) and (F1)
\[
(2/|M|_\Sfin)^{n^6}=(2M^{2f})^{n^6}\le(b\cdot b^{46f})^{n^6}\le b^{(46f+1)n^6}\le b^{n^9f},
\]
using $M\le b^{22}$, $b\ge2$ and $46f+1\le n^3f$. This gives $\beta_\Sfin(\xi)\Lambda^\Sfin_i(p)\Lambda^\Sfin_i(q)$.
\ref{p5:B2b:S2}, \ref{p5:B2b:S3}: Proposition~\ref{p5:B2b:prop:topfinite}(a),(b), divided by $\pVtwmr(Z)>0$.
\ref{p5:B2b:S4} and (c): Proposition~\ref{p5:B2b:prop:finitebottom}.
\ref{p5:B2b:S5}: (E2) with the second kind of weight, $j=i+1$, $\xi=M^{-1}(p_i^{-1}-q_i^{-1})=\iota(p_i)-\iota(q_i)$, and the same
conversion of constants.
\end{proof}

\providecommand{\pVblen}{\ell}          %
\providecommand{\pVbL}{L}               %
\providecommand{\Open}{\mathcal O\!p}   %
\section{Poincaré series, unfolding, near-isometry and bad types}\label{p5:sec:unfolding}

\emph{What is proved.} The Poincaré series of the Bessel functions converge absolutely, uniformly on $G(\mathbb A)$
(Proposition~\ref{p5:B3a:prop:conv}); their Petersson products, translated by $\sfG$, are the amplitude sums times $\vol(J)$
(Proposition~\ref{p5:prop:unfold}); the class cutoffs integrate over $\sfU_\infty$ to one number $\nu$, the same for every class
(Proposition~\ref{p5:B3a:prop:nu}). The terms in the Bessel subgroup give exactly a unitary representation $r_\psi$ of $\Rbar$
(Proposition~\ref{p5:B3b:prop:rpsi}). From these and two results of \S\ref{p5:sec:crude} we prove the near-isometry (J1)
(Theorem~\ref{p5:thm:J1}) and the bound for the bad types (J2) (Theorem~\ref{p5:thm:J2}). We also define the finite-group vocabulary
used in \S\S\ref{p5:sec:crude}--\ref{p5:sec:positive}: frame vectors and fixers, open elements, scalar cosets, meeting.
\emph{Why it is needed.} Unfolding is the only bridge between the spectral side (the maps $B^*\rho(s)B$) and the geometric side
(sums over rational points). Two normalisations are decided here exactly: the covolume $\nu$ and the quotient measure (normalisation table $\mathfrak L$2,
$\mathfrak L$7). If $\nu$ depended on the class, the identity terms would not be a scalar and (J1) would fail.
\emph{What it depends on.} The Bessel systems of \S\ref{p5:sec:bessel} (properties listed in \S\ref{p5:B3a:ss:bessel});
for (J1) and (J2), Theorem~\ref{p5:thm:nearbessel} of \S\ref{p5:sec:crude}; for (J2), Green's degree formula and an estimate at the
level places (Lemma~\ref{p5:B3b:lem:charmass}, proved there from (E4) of the decay engine and Proposition~\ref{p5:B2b:prop:volK}).
\emph{Main idea.} The cutoffs $\beta_c$ turn integrals over $\sfU_c(M)\backslash G_\infty$ into integrals over $G_\infty$; they are
supported in boxes in which rational frames are separated, and this, with the decay of the Bessel functions in the Bessel length,
gives uniform convergence by a packing count. The rest is folding, Schur's lemma, and the unitarity of the action of $\sfG$.
\emph{Relation to the literature.} Poincaré series whose Fourier coefficients are sums of (generalised) Kloosterman sums times
Bessel-type integrals go back to \cite[Einleitung, pp.~177--178]{Petersson1932} (modular forms of one variable). For a semisimple group
$G$ over a number field $k$ and a factorizable, $K_\infty$-finite, $Z(\mathfrak g_\infty)$-finite $\varphi\in L^1(G(\mathbb A))$, the series
$\sum_{\gamma\in G(k)}\varphi(\gamma g)$ converges absolutely and uniformly on compact sets, is bounded and cuspidal
\cite[Thm.~3.10, p.~216]{Muic2009}; Muić's proof separates the points of $G(k)$ in small neighbourhoods, a packing argument of the
kind used here. Here $G$ is reductive, not semisimple, and the function $\varphi_a$ below contains the class cutoff $\beta_c$, so it
is neither smooth nor $Z(\mathfrak g_\infty)$-finite; and we need a bound uniform in $y$. Convergence is therefore proved here
(Proposition~\ref{p5:B3a:prop:conv}, Lemma~\ref{p5:B3a:lem:series}).
\emph{Where it is used.} Everywhere in \S\S\ref{p5:sec:crude}--\ref{p5:sec:positive}; (J1), (J2) in the assembly; the folding lemma
in \S\ref{p5:sec:periodseries}.

\smallskip\noindent\emph{Conventions of this section.} Inner products are conjugate-linear in the first variable. For $\gamma\in G(E^+)$,
$\gamma_\infty\in G_\infty=\prod_{v\in\Phi}G_1$ is its rescaled image (Part~III, Definition~\xref{p3:def:realframe}) and we write $\gamma^{-1}y$ for $\gamma_\infty^{-1}y$.
The frame is $f_1,\dots,f_n:=e_1,\dots,e_\varrho,z$ ($n=\varrho+1$); for $y\in G_1$ the vectors $y^{-1}f_a\in\C^r$ are its
\emph{frame vectors} (Euclidean norm in the orthonormal basis of $G_1$). $\Rb_1:=\Rb(G_1)$, $\sfU_1:=\sfU(G_1)$,
$\sfU_\infty=\prod_v\sfU_1$. $\|\cdot\|$ on $\C^{\Jc}$ is the Euclidean norm.

\subsection{Measures, class cutoffs and the covolume}\label{p5:B3a:ss:measures}

\textbf{Measures (normalisation table $\mathfrak L$7).} (i) On $G_1$ we use the Haar measure $dy$ of Part~III, Definition~\xref{p3:def:measures} (the Cayley-chart measure
for which the compact $U(r)$ has mass $1$; it is the one in which $d_{\lambda_v}$ is the formal degree, normalisation table $\mathfrak L$1, $\mathfrak L$3), on $G_\infty$ the product measure. (ii) On $\sfU_1$ we use the measure $du$
defined by coordinates: $\sfU_1$ is the set of $u=\omega\,\lambda(x)$, where $\lambda(x)\in\sfU_1$ acts on the frame by the upper
unitriangular $n\times n$ matrix with entries $x\in\C^{n(n-1)/2}$ above the diagonal and fixes $X_0$, and $\omega$ runs over the
subgroup $\sfU_1^0$ fixing the frame, parametrised by $(\alpha,\beta)\in\C^{\varrho\times k}\times\R^{\varrho\times\varrho}$
($\omega=1+E\alpha X^*-X\alpha^*E^{*\,*}+E(\mathrm{sk}(\beta)-\tfrac12\alpha\alpha^*)E^{*\,*}$, with $E,X,E^*$ the matrices of the
basis columns $e_a$, $x_j$, $e_a^*$ and $\mathrm{sk}$ the skew-hermitian matrix with real coordinates $\beta$); $du$ is the image of
Lebesgue measure ($dx\,dy$ on each copy of $\C$). It is a two-sided Haar measure, and in the \emph{row coordinates} of
\S\ref{p5:B3a:ss:measures} below it is again Lebesgue measure. (iii) On $\sfU_1\backslash G_1$ we use the quotient measure
$d\dot y$: $\int_{G_1}F\,dy=\int_{\sfU_1\backslash G_1}\int_{\sfU_1}F(u\dot y)\,du\,d\dot y$; equivalently
$\int_{\sfU_1\backslash G_1}F=\int_{G_1}\phi F$ for any measurable $\phi\ge0$ with $\int_{\sfU_1}\phi(uy)\,du=1$. (iv) On
$G(\mathbb A_f)$ we use the Haar measure of Part~III, Definition~\xref{p3:def:measures}: the stabiliser $K_0$ of the standard lattice in
local orthonormal bases has volume $1$. $J\subset K_0$ is the principal level $K(\pi_M)$ (integral matrices reducing to $1$ at the chosen
places), so $\vol(J)=[K_0:J]^{-1}$. (v) On $G(\mathbb A)=G_\infty\times G(\mathbb A_f)$ the product measure, and on $[G]=G(E^+)\backslash
G(\mathbb A)$ its quotient by the counting measure on $G(E^+)$ (Part~III, \emph{loc.\ cit.}); the Petersson product is
$\langle F,F'\rangle=\int_{[G]}\overline FF'$. Only two facts about (iv)--(v) matter here: the \emph{same} Haar measure on $G(\mathbb A_f)$ is
used in the Petersson product and in $\vol(J)$, and the \emph{same} $dy$ is used in the Petersson product and in the amplitude
integrals. Then $\vol(J)$ cancels from $B=(\vol(J)\nu)^{-1/2}\Pc$ in every identity below, and its value is never used in this
section.

\textbf{Scales.} At $v\in\Phi$ let $\kappa^{\R}_v$ be the real scale of Part~III, Definition~\xref{p3:def:realframe} ($\kappa^{\R}_v=M\varpi_v/(2\pi i)$) and
$t_{v,a}:=(\kappa^{\R}_v)^{2(\varrho-a+1)}/N$ ($1\le a\le\varrho$), the square of the scale of $e_a$ at $v$. Let
$\vol(\Ohat)=2^f|D_E|^{-1/2}$ (operatively: the number for which $\mathcal O_E$ has covolume $\vol(\Ohat)^{-1}$ in $E\otimes\R=\C^\Phi$
with the Lebesgue measure $dx\,dy$ on each $\C$; the self-dual measure of $\mathbb A_{E,f}$ gives $\Ohat$ the volume $|D_E|^{-1/2}$, and the
factor $2^f$ is the ratio of $dx\,dy$ to the self-dual measure at the complex places). By \cite[Ch.~I, (5.1)--(5.2),
pp.~30--31]{Neukirch1999}, $\mathcal O_E$ has covolume $\sqrt{|D_E|}$ for the canonical measure on $E\otimes\R$, which is $2^f$ times
the measure $dx\,dy$ used here (loc.\ cit., p.~31); hence the covolume $2^{-f}|D_E|^{1/2}=\vol(\Ohat)^{-1}$. This agrees with $(2/\mathrm{rd}_E)^f$ in
\S\ref{p5:sec:mainterm}. Define
\begin{equation}\label{p5:B3a:eq:nuexplicit}
\nu:=\prod_{a=1}^{\varrho}\Bigl(\frac{\prod_vM^2/t_{v,a}}{\vol(\Ohat)}\Bigr)^{2(\varrho-a)+k+1}\cdot\prod_{a=1}^{\varrho}\Bigl(|D_E|^{1/4}\prod_v\frac{M}{t_{v,a}}\Bigr)
=\Bigl(\frac{M^{2d+\varrho}}{N^k}\Bigr)^{f}\frac{|D_E|^{\varrho/4}}{\vol(\Ohat)^{d}\,\Lambda},
\end{equation}
with $d=\varrho(\varrho+k)$ and $\Lambda=\prod_v\prod_{a=0}^{\varrho}((\kappa^{\R}_v)^{2(\varrho-a)}/N)^{k+2(\varrho-a)}$ the product of the frame
scales (the equality of the two expressions is an elementary rearrangement of exponents).

\textbf{Class unipotent groups.} For $c\in\Cl$, $\sfU_c(M):=\{u\in\sfU(E^+):h_c^{-1}uh_c\in K(M)\}$, and $\sfU^0_c(M)$ its subgroup
fixing every frame vector. $\sfU_c(M)$ is discrete in $\sfU_\infty$ (its points in a compact set are rational points of a compact
subset of $\sfU(\mathbb A)$).

\begin{lemma}[\NumberTag{AUT}\enspace class cutoffs]\label{p5:B3a:lem:cutoff}
For every $c\in\Cl$ there is a measurable $\beta_c\colon G_\infty\to[0,1]$ such that
\textup{(i)} $\sum_{u\in\sfU_c(M)}\beta_c(u_\infty y)=1$ for every $y\in G_\infty$;
\textup{(ii)} $\beta_c=\beta^0_c\cdot\chi$ with $\beta^0_c\ge0$ measurable, $\sum_{u\in\sfU^0_c(M)}\beta^0_c(u_\infty y)=1$ for all $y$, and
$0\le\chi\le1$ the indicator of a set of \emph{reduced points};
\textup{(iii)} (box support) if $y$ is a reduced point (the reduced points are the set where $\chi=1$, defined in the proof; every $y$ with $\beta_c(y)\ne0$ is reduced) then $\|y_v^{-1}f_a\|\le b^{27}\pVblen(y_v)$ for all $v$ and $a$, where
$\pVblen(x):=\inf_{s\in\Rb_1}(\|sx\|_{\mathrm{op}}+1)$ is the \emph{Bessel length} of $x\in G_1$;
\textup{(iv)} whether $y$ is reduced depends only on the frame vectors $y_v^{-1}f_a$ ($v\in\Phi$, $a\le n$); in particular $\chi(hy)=\chi(y)$ if
$h\in G_\infty$ fixes every frame vector at every place.
\end{lemma}
\begin{proof}
\emph{Idea of the proof.} The Gram--Schmidt vectors of the frame vectors $y^{-1}f_a$ do not change when $y$ is multiplied on the left by
the Bessel group, and the unitriangular matrix that expresses the frame vectors in them is multiplied on the right by the matrix of the action on
the frame. The rational elements of $\sfU_c(M)$ act on the frame by exactly the unitriangular matrices with entries in $M\mathcal O_E$, with
kernel $\sfU^0_c(M)$. Reducing the entries of the triangular matrix modulo $M\mathcal O_E$, one superdiagonal after the other, into a fixed
bounded set of representatives gives exactly one coset of $\sfU^0_c(M)$; a cutoff for $\sfU^0_c(M)$ times the indicator of the reduced points
is the required $\beta_c$.

\smallskip\noindent\emph{Conventions.} $h$ is conjugate-linear in the first variable. The frame is $f_1,\dots,f_n=e_1,\dots,e_\varrho,z$ (numbering
of this section). In rational coordinates (the basis of $Y_0$ underlying $\mathfrak M_0^\flat$, Remark~\ref{p5:rem:flat}) $h(e_a,e^*_b)=\delta_{ab}$,
$h$ is the identity on $X_0$, $h(z,z)=-N$, and $E e_a\oplus Ee^*_a$, $X_0$, $Ez$ are pairwise orthogonal. At $v\in\Phi$ the rescaled image of
$g\in G(E^+)$ is $g_v=D_v^{-1}\Phi_v(g)D_v\in G_1$, $D_v$ the diagonal matrix of the scales $s_v(\cdot)$ of Part~III,
Definition~\xref{p3:def:realframe}; the frame vector $f_a$ has scale $s_v(f_a)=(\kappa^{\R}_v)^{n-a}/\sqrt N$. Hence, if $g$ maps $f_b$ to
$\sum_am_{ab}f_a$, then $g_v$ maps the basis vector $f_b$ of $G_1$ to $\sum_a\Phi_v(m_{ab})\,\frac{s_v(f_b)}{s_v(f_a)}\,f_a$, and
\begin{equation}\label{p5:gf:co:ratio}
\Bigl|\frac{s_v(f_b)}{s_v(f_a)}\Bigr|=|\kappa^{\R}_v|^{a-b}\le1\qquad(a\le b),
\end{equation}
by (F4). $K$ is the stabiliser of $\mathfrak M_0^\flat$ in $G(\mathbb A_f)$ and $K(M)$ its principal level at the chosen places (Part~III,
Definition~\xref{p3:def:levels}(b)). For $c\in\Cl$ put $\mathcal L_c=h_c\mathfrak M_0^\flat$. Since $h_c\in\Hb(\mathbb A_f)$ acts on $X_0$ and fixes
$e_a,z,e^*_a$, and $\mathfrak M_0^\flat$ is spanned by $x_i$ ($i\ne k_0$), $x_{k_0}/\bar\pi_N+z/N$, $z$, $e_a$, $e^*_a$,
\begin{equation}\label{p5:gf:co:Lc}
\mathcal L_c=\textstyle\bigoplus_a\Ohat e_a\oplus\bigoplus_a\Ohat e^*_a\oplus h_c\mathfrak N,\qquad \mathfrak N=\textstyle\bigoplus_{i\ne k_0}\Ohat x_i\oplus\Ohat\,(x_{k_0}/\bar\pi_N+z/N)\oplus\Ohat z ,
\end{equation}
and $\mathcal L_c$ is integral and unimodular for $h$, because $\mathfrak M_0^\flat$ is (Part~III, Lemma~\xref{p3:lem:Y0flat}(a)) and $h_c$ is an isometry. In
particular $h(x,x')\in\Ohat$ for $x,x'\in\mathcal L_c$.

\smallskip\noindent\textbf{Step 1 (the congruence condition).} \emph{For $u\in G(E^+)$: $u\in\sfU_c(M)$ if and only if $u\in\sfU(E^+)$,
$u\mathcal L_c=\mathcal L_c$ and $(u-1)\mathcal L_c\subset M\mathcal L_c$.} Indeed $h_c^{-1}uh_c\in K(M)$ means that $k=h_c^{-1}uh_c$ stabilises
$\mathfrak M_0^\flat$ and, in a basis of $\mathfrak M_0^\flat$, $k\equiv1$ modulo every chosen place $w$. By Part~III, Lemma~\xref{p3:lem:chosen},
$M=\pi_M\bar\pi_M$ and $M\mathcal O_E=\prod_{w\text{ chosen}}w\cdot\bar w$ with no chosen place conjugate to a chosen place, so $M\Ohat$ is the product of
the maximal ideals at the chosen places and their conjugates, each to the first power. It therefore suffices to show that $k\equiv1\bmod w$ implies
$k\equiv1\bmod\bar w$. Let $J$ be the Gram matrix of a basis of $\mathfrak M_0^\flat$; $J$ and $J^{-1}$ are integral (unimodularity), and
$k^{-1}=J^{-1}k^*J$, where $k^*$ is the conjugate transpose and conjugation carries the $w$-component of a finite adele to the $\bar w$-component.
So $k_w\equiv1\bmod w$ gives $(k^*)_{\bar w}\equiv1\bmod\bar w$, hence $(k^{-1})_{\bar w}\equiv1$ and $k_{\bar w}\equiv1\bmod\bar w$.
Conjugating back by $h_c$ gives the claim.

\smallskip\noindent\textbf{Step 2 (the frame matrices of $\sfU_c(M)$).} Every $u\in\sfU(E^+)$ satisfies $uf_b\in f_b+\langle f_1,\dots,f_{b-1}\rangle$
($u$ is unitriangular on the flag of the $e_a$ and trivial on $\langle e_1,\dots,e_\varrho\rangle^\perp/\langle e_1,\dots,e_\varrho\rangle\ni z$). Write
$uf_b=\sum_{a\le b}m_{ab}(u)f_a$; then $m(u)$ is unitriangular, $u\mapsto m(u)$ is a homomorphism (the span of the frame is $u$-stable), and its
kernel on $\sfU_c(M)$ is $\sfU^0_c(M)$. Let $\mathrm{UT}(M\mathcal O_E)$ be the group of upper unitriangular $n\times n$ matrices with entries above the
diagonal in $M\mathcal O_E$. \emph{Then $m(\sfU_c(M))=\mathrm{UT}(M\mathcal O_E)$.}

(a) $m(\sfU_c(M))\subset\mathrm{UT}(M\mathcal O_E)$. Let $a<b$, so $f_a=e_a$. Since $f_b\in\mathcal L_c$, Step~1 gives
$(u-1)f_b=\sum_{a'<b}m_{a'b}f_{a'}\in M\mathcal L_c$, and $m_{ab}=h(e^*_a,(u-1)f_b)\in M\Ohat$ as $e^*_a\in\mathcal L_c$. So
$m_{ab}\in E\cap M\Ohat=M\mathcal O_E$.

(b) Elementary matrices. Let $a<b$ and $\xi\in\mathcal O_E$. For $e$ isotropic, $w\perp e$ and $\sigma\in E$ with $\sigma+\bar\sigma=-h(w,w)$, the
\emph{Eichler map}
\[
T_{e,w,\sigma}(x)=x+h(e,x)\,w+\bigl(\sigma\,h(e,x)-h(w,x)\bigr)\,e
\]
is an isometry: expanding $h(T x,T x')$ with $h(e,e)=h(e,w)=0$, the cross terms cancel in pairs and the remaining ones add up to
$h(x,x')+(\sigma+\bar\sigma+h(w,w))\,\overline{h(e,x)}\,h(e,x')=h(x,x')$. Take $e=e_a$, $w=M\bar\xi w_0$ with $w_0\in V(E)$ chosen below such that
\begin{equation}\label{p5:gf:co:w0}
h(w_0,f_{b'})=-\delta_{bb'}\ (1\le b'\le n),\qquad w_0\in\mathcal L_c ,
\end{equation}
In particular $h(w_0,e_a)=0$, as $a<b$, so $w\perp e_a$.
and $\sigma=M\tau t$ with $t=-M\xi\bar\xi\,h(w_0,w_0)$ and $\tau\in\mathcal O_E$, $\tau+\bar\tau=1$ ((F3$'$)); $t\in\mathcal O_{E^+}$ because $h(w_0,w_0)$ is
real and lies in $E\cap\Ohat$, and $\sigma+\bar\sigma=Mt=-h(w,w)$. Let $u=T_{e_a,w,\sigma}$. Then:
(i) $u(f_{b'})=f_{b'}-h(w,f_{b'})e_a=f_{b'}+\delta_{bb'}M\xi\,e_a$, since $h(e_a,f_{b'})=0$ and $h(w,f_{b'})=M\xi\,h(w_0,f_{b'})$; so $m(u)=1+M\xi E_{ab}$.
(ii) $u\in\sfU(E^+)$: $u$ is rational, $u(e_j)\in e_j+Ee_a$ with $u(e_j)=e_j$ for $j\le a$ (by (i), as $j\le a<b$), and for $x\perp e_1,\dots,e_\varrho$ one
has $h(e_a,x)=0$, so $u(x)-x\in Ee_a$: $u$ is trivial on $\langle e_1,\dots,e_\varrho\rangle^\perp/\langle e_1,\dots,e_\varrho\rangle$.
(iii) $u\in\sfU_c(M)$: put $\mathsf n=u-1$. For $x\in\mathcal L_c$, $h(e_a,x)\in\Ohat$ and $h(w_0,x)\in\Ohat$, so
$\mathsf n(x)=M\bar\xi\,h(e_a,x)\,w_0+\bigl(M\tau t\,h(e_a,x)-M\xi\,h(w_0,x)\bigr)e_a\in M\mathcal L_c$. Moreover $\mathsf n(V)\subset\langle w,e_a\rangle$,
$\mathsf n(e_a)=0$ and $\mathsf n(w)=-h(w,w)e_a$, so $\mathsf n^3=0$ and $u^{-1}=1-\mathsf n+\mathsf n^2$; hence $u^{\pm1}\mathcal L_c\subset\mathcal L_c$, i.e.\
$u\mathcal L_c=\mathcal L_c$, and Step~1 applies.

\emph{Choice of $w_0$.} If $b\le\varrho$ ($f_b=e_b$), take $w_0=-e^*_b$. If $b=n$ ($f_b=z$), we look for $w_0=y+z/N$ with $y\in X_0(E)$; then
$w_0\perp e_j$ and $h(w_0,z)=-1$, and by \eqref{p5:gf:co:Lc} $w_0\in\mathcal L_c$ if and only if $h_c^{-1}y+z/N\in\mathfrak N$. Writing
$h_c^{-1}y=\sum_{i\ne k_0}\alpha_ix_i+\beta\,x_{k_0}/\bar\pi_N$ and comparing with $\sum_{i\ne k_0}\alpha_ix_i+\beta(x_{k_0}/\bar\pi_N+z/N)+\gamma z$, this
holds as soon as $\alpha_i\in\Ohat$ and $\beta\in1+N\Ohat$ (then $\gamma=(1-\beta)/N\in\Ohat$), i.e.\ as soon as
\[
h_c^{-1}y\in x_{k_0}/\bar\pi_N+\mathfrak U,\qquad\mathfrak U=\textstyle\bigoplus_{i\ne k_0}\Ohat x_i\oplus\pi_N\Ohat\,x_{k_0}
\]
($N/\bar\pi_N=\pi_N$). So we need $y\in X_0(E)$ in the coset $h_c(x_{k_0}/\bar\pi_N)+h_c\mathfrak U$ of $X_0(\mathbb A_f)\cong\mathbb A_f^k$. The lattice
$h_c\mathfrak U$ contains $m\Ohat^k$ for some integer $m\ge1$, so it suffices that $E$ is dense in $\mathbb A_f$ in the following form: for $\alpha\in\mathbb A_f$
and an integer $m\ge1$ there is $x\in E$ with $x-\alpha\in m\Ohat$. Indeed, choose an integer $d'\ge1$ with $d'\alpha\in\Ohat$; as
$\mathcal O_E/d'm\mathcal O_E\to\Ohat/d'm\Ohat$ is an isomorphism (Chinese remainder theorem), there is $c'\in\mathcal O_E$ with $c'-d'\alpha\in d'm\Ohat$, and
$x=c'/d'$ works. Apply this to each coordinate.

(c) $\mathrm{UT}(M\mathcal O_E)$ is generated by the matrices $1+\lambda E_{ab}$ ($a<b$, $\lambda\in M\mathcal O_E$): multiplying a matrix $g$ of
$\mathrm{UT}(M\mathcal O_E)$ on the right by $1-g'_{ab}E_{ab}$, column by column from the left and in each column from the diagonal upwards, clears the
entries one at a time and stays in $\mathrm{UT}(M\mathcal O_E)$. With (a) and (b) this proves $m(\sfU_c(M))=\mathrm{UT}(M\mathcal O_E)$.

\smallskip\noindent\textbf{Step 3 (Gram--Schmidt and the triangular matrix).} For $x\in G_1$ let $o_1(x),\dots,o_n(x)$ be the Euclidean
Gram--Schmidt vectors of the frame vectors $x^{-1}f_1,\dots,x^{-1}f_n$ (not normalised), and $g(x)$ the upper unitriangular matrix with
$x^{-1}f_b=\sum_{a\le b}g_{ab}(x)o_a(x)$. They depend continuously on $x$ (the recursion divides only by $\|o_a\|^2\ne0$).

(a) \emph{If $s\in G_1$ satisfies $sf_b=\sum_{a\le b}m_{ab}f_a$ with $m$ unitriangular (e.g.\ $s\in\Rb_1$, or $s=u_v$ for $u\in\sfU(E^+)$), then
$o_a(sx)=o_a(x)$ and $g(x)=g(sx)\,m$.} Indeed $s^{-1}$ has the same form, so $(sx)^{-1}f_b=x^{-1}s^{-1}f_b\in x^{-1}f_b+\langle x^{-1}f_{a}:a<b\rangle$; the
spans of the first $b$ vectors agree, and $o_b$ is the component of the $b$-th vector orthogonal to the span of the earlier ones, which is the same
for both families. Then $x^{-1}f_b=(sx)^{-1}sf_b=\sum_am_{ab}\sum_{a'}g_{a'a}(sx)o_{a'}$, and the $o_{a'}$ are linearly independent.

(b) \emph{$\|o_a(x)\|<\pVblen(x)$.} For $s\in\Rb_1$, by (a) and Pythagoras, $\|o_a(x)\|=\|o_a(sx)\|\le\|(sx)^{-1}f_a\|\le\|(sx)^{-1}\|=\|sx\|$ ($g^{-1}=J_1g^*J_1$ on $G_1$ and the Gram matrix $J_1$ is a hermitian involution, hence unitary; \S\ref{p5:B2a:ss:group});
take the infimum over $s$.

For $y\in G_\infty$ define the \emph{rational triangle} $T(y)$, an upper unitriangular matrix with entries in $\C^\Phi$, by
\[
T(y)_{ab}=\Bigl(g_{ab}(y_v)\,\frac{s_v(f_a)}{s_v(f_b)}\Bigr)_{v\in\Phi}.
\]
By (a) applied to $s=u_v$ and the formula for the frame matrix of $u_v$ in the conventions,
$g_{ab}(y_v)=\sum_lg_{al}(u_vy_v)\Phi_v(m_{lb}(u))\frac{s_v(f_b)}{s_v(f_l)}$, i.e.
\begin{equation}\label{p5:gf:co:move}
T(u_\infty y)=T(y)\,\Phi(m(u))^{-1}=T(y)\,\Phi(m(u^{-1}))\qquad(u\in\sfU(E^+)),
\end{equation}
where $\Phi$ embeds $E$ diagonally in $\C^\Phi$.

\smallskip\noindent\textbf{Step 4 (a bounded residue domain).} Let $\Lambda=\Phi(M\mathcal O_E)\subset\C^\Phi$. \emph{There is a Borel set
$\mathcal D\subset\C^\Phi$ containing exactly one point of each coset $w+\Lambda$, all of whose points have every coordinate of modulus
$\le b^{26}$.} First, every coset meets $B=\{w:|w_v|\le b^{25}\ \forall v\}$. By Part~II, Lemma~\xref{lem:field}(a),(c) and its proof, $E=K(\zeta)$
has the $\Q$-basis $\beta_{ij}=\zeta^i(\sqrt{-d})^j$ ($0\le i<f$, $j\in\{0,1\}$) of algebraic integers, and the real-linear extension of $\Phi$ maps
$E\otimes_\Q\R$ isomorphically onto $\C^\Phi$ (both have real dimension $2f$, and the matrix of the $2f$ complex embeddings on a $\Q$-basis is invertible, its
squared determinant being the nonzero discriminant of the basis). So $w/M=\sum c_{ij}\Phi(\beta_{ij})$ with real $c_{ij}$; let $n_{ij}$ be integers with
$|c_{ij}-n_{ij}|\le\frac12$ and $\alpha=\sum n_{ij}\beta_{ij}\in\mathcal O_E$. As $|\Phi_v\zeta|=1$ and $|\Phi_v\sqrt{-d}|=\sqrt d$,
\[
|w_v-\Phi_v(M\alpha)|\le\tfrac M2\textstyle\sum_{i,j}|\Phi_v\beta_{ij}|=\tfrac M2f(1+\sqrt d)\le Mf\sqrt d\le b^{23}\cdot b\cdot b=b^{25},
\]
by $M\le b^{23}$ ((F3$'$)), $f\le b$ ((F2$'$)) and $d<x\le b$ (Part~II, Lemma~\xref{lem:data-basic}(a)). So $w-\Phi(M\alpha)\in B$. Second, $\Lambda$ is
discrete: for $0\ne\alpha\in\mathcal O_E$, $\prod_v|\Phi_v\alpha|^2=|N_{E/\Q}\alpha|\ge1$, so not all $|\Phi_v\alpha|$ are $<1$. Hence each coset meets
the compact set $B$ in a finite nonempty set. Let $\prec$ be the lexicographic order of the real coordinates of $\C^\Phi$ and
\[
\mathcal D=B\setminus\bigcup_{0\ne\lambda\in\Lambda}\{w\in B:\ w+\lambda\in B,\ w+\lambda\prec w\},
\]
the set of $\prec$-least points of the finite sets $(w+\Lambda)\cap B$. It is Borel ($\Lambda$ is countable and $\{(w,w'):w'\prec w\}$ is Borel), meets every
coset exactly once, and $\mathcal D\subset B$; this is stronger than required ($b^{25}\le b^{26}$).

\smallskip\noindent\textbf{Step 5 (reduction).} Call $y\in G_\infty$ \emph{reduced} if $T(y)_{ab}\in\mathcal D$ for all $a<b$, and let $\chi$ be the
indicator of the reduced points; $\chi$ is Borel by the continuity in Step~3. \emph{For every $y$ the $u\in\sfU_c(M)$ with $u_\infty y$ reduced form
exactly one coset $u_0\sfU^0_c(M)$.} Let $T$ be upper unitriangular over $\C^\Phi$. There is exactly one $\gamma\in\mathrm{UT}(M\mathcal O_E)$ such
that all entries of $T\Phi(\gamma)$ above the diagonal lie in $\mathcal D$: for $a<b$,
\[
(T\Phi(\gamma))_{ab}=\Phi(\gamma_{ab})+T_{ab}+\textstyle\sum_{a<l<b}T_{al}\Phi(\gamma_{lb}),
\]
and the sum involves only entries $\gamma_{lb}$ with $b-l<b-a$. Determining the entries of $\gamma$ by increasing $b-a$, each $\gamma_{ab}$ is
forced to be the unique element of $M\mathcal O_E$ with $\Phi(\gamma_{ab})+(\text{known})\in\mathcal D$ ($\Phi$ is injective on $E$). Apply this to
$T=T(y)$: by \eqref{p5:gf:co:move}, $u_\infty y$ is reduced if and only if $m(u^{-1})=\gamma$, i.e.\ $m(u)=\gamma^{-1}$. By Step~2 this set of $u$ is
nonempty and is a coset of the kernel $\sfU^0_c(M)$ (normal in $\sfU_c(M)$).

\smallskip\noindent\textbf{Step 6 (the cutoff for $\sfU^0_c(M)$).} The group $\Gamma_0=\{u_\infty:u\in\sfU^0_c(M)\}$ is countable and discrete in
$G_\infty$ (it lies in the discrete group $\sfU_c(M)_\infty$, see the paragraph before the lemma), and $u\mapsto u_\infty$ is injective. Choose an open
neighbourhood $V$ of $1$ with $VV^{-1}\cap\Gamma_0=\{1\}$, and points $y_1,y_2,\dots$ with $G_\infty=\bigcup_iVy_i$ ($G_\infty$ is second countable). Put
$F=\bigcup_i\bigl(Vy_i\setminus\bigcup_{j<i}\Gamma_0Vy_j\bigr)$, a Borel set. Every orbit $\Gamma_0y$ meets $F$: for the least $i$ with $\Gamma_0y\cap Vy_i\ne\emptyset$, a
point of this intersection lies in $F$. It meets $F$ only once: two points of $F$ in one orbit lie in pieces $i\ge j$; if $i>j$, the one in piece $i$ lies
in $\Gamma_0Vy_j$, which piece $i$ excludes; if $i=j$, then $\gamma vy_i=v'y_i$ gives $\gamma=v'v^{-1}\in\Gamma_0\cap VV^{-1}$, so $\gamma=1$. Let
$\beta^0_c=\mathbf 1_F$; then $\sum_{u\in\sfU^0_c(M)}\beta^0_c(u_\infty y)=1$ for every $y$.

\smallskip\noindent\textbf{Step 7 (conclusion).} Let $\beta_c=\beta^0_c\chi$; it is Borel with values in $[0,1]$, and (ii) holds by Step~6.
(i): by Step~5, $\chi(u_\infty y)=1$ exactly for $u\in u_0\sfU^0_c(M)=\sfU^0_c(M)u_0$, so
$\sum_{u\in\sfU_c(M)}\beta_c(u_\infty y)=\sum_{u'\in\sfU^0_c(M)}\beta^0_c(u'_\infty\,u_{0,\infty}y)=1$ by Step~6 at the point $u_{0,\infty}y$.
(iii): let $y$ be reduced (e.g.\ $\beta_c(y)\ne0$). For $a<b$, by \eqref{p5:gf:co:ratio}, $|g_{ab}(y_v)|=|T(y)_{ab,v}|\,|s_v(f_b)/s_v(f_a)|\le b^{26}$, and
$g_{aa}=1$. By Step~3(b),
\[
\|y_v^{-1}f_b\|\le\textstyle\sum_{a\le b}|g_{ab}(y_v)|\,\|o_a(y_v)\|\le n\,b^{26}\,\pVblen(y_v)\le b^{27}\,\pVblen(y_v),
\]
as $n=\varrho+1\le b$ ((F2$'$)).

\smallskip\noindent\emph{Remarks.} (1) The construction depends on the choice of $\mathcal D$ and of $F$; later sections use only (i)--(iv) and
\eqref{p5:B3a:eq:unfoldU}. (2) The Eichler maps $T_{e,w,\sigma}$ are Eichler's transvections \cite{Eichler1952}, here in the hermitian form, with the integrality at the level of the class lattice $\mathcal L_c$ made explicit;
the reduction of Steps~3--5 is the reduction of a unipotent radical modulo an arithmetic subgroup in reduction theory (Siegel sets), done here by hand
for the unitriangular group with explicit bounds. The proof above is self-contained.

\smallskip\noindent\emph{Proof of (iv).} By Step~5, $y$ is reduced if and only if $T(y)_{ab}\in\mathcal D$ for all $a<b$; by Step~3, $T(y)_{ab}$ is
built from the scales $s_v(f_a)$ and the Gram--Schmidt matrices $g(y_v)$, which are determined by the frame vectors $y_v^{-1}f_1,\dots,y_v^{-1}f_n$
alone. If $h$ fixes every frame vector at every place, then $(hy)_v^{-1}f_a=y_v^{-1}h_v^{-1}f_a=y_v^{-1}f_a$, so $\chi(hy)=\chi(y)$ (this is also Step~3(a)
with $m=1$).
 \end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace the covolume; normalisation table $\mathfrak L$2]\label{p5:B3a:prop:nu}
For every $c\in\Cl$ and every $y\in G_\infty$, $\int_{\sfU_\infty}\beta_c(uy)\,du=\nu$, with $\nu$ as in \eqref{p5:B3a:eq:nuexplicit}.
In particular \eqref{p5:eq:nu} holds, and for every measurable $F\colon G_\infty\to[0,\infty]$ (or $F$ integrable over
$\sfU_\infty\backslash G_\infty$) that is left $\sfU_\infty$-invariant,
\begin{equation}\label{p5:B3a:eq:unfoldU}
\int_{G_\infty}\beta_c(y)F(y)\,dy=\nu\int_{\sfU_\infty\backslash G_\infty}F .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Row coordinates.} For $u\in\sfU_\infty$ and $1\le a\le\varrho$ let $\xi_a(u)$ be the entries of the row of $e_a$ in the
columns $e_b,e_b^*$ ($b>a$) and the $k+1$ columns of $X_0\oplus\C z$, at all $v$ (these are the \emph{free} columns of the row,
$2(\varrho-a)+k+1$ of them), and $\theta_a(u)=(\operatorname{Im}u_v(e_a,e_a^*))_v$. The map $u\mapsto(\xi_a(u),\theta_a(u))_a$ is
injective and carries $du$ to Lebesgue measure (this is the coordinate description (ii) above, rearranged row by row).
\emph{Triangularity.} Order the coordinates $\xi_\varrho,\theta_\varrho,\xi_{\varrho-1},\theta_{\varrho-1},\dots$. If $u\in\sfU_\infty$ has all
coordinates before $\xi_a$ (resp.\ $\theta_a$) equal to $0$, then $\xi_a(xu)=\xi_a(x)+\xi_a(u)$ (resp.\ $\theta_a(xu)=\theta_a(x)+\theta_a(u)$)
for every $x\in\sfU_\infty$: in $(x-1)(u-1)$ the row of $e_a$ meets only rows of $u-1$ of higher index, which vanish in the relevant
columns, and in the column $e_a^*$ the relation $u\,J\,u^*=J$ makes the remaining entry real.
\emph{The lattices.} For $u\in\sfU_c(M)$ with all earlier coordinates $0$, $\xi_a(u_\infty)$ runs exactly over
\[
\mathfrak L_{c,a}:=\Bigl\{\bigl(M\tfrac{s_{v,j}}{s_{v,a}}\Phi_v(\xi_j)\bigr)_{j,v}:\ \xi\in E^{\mathrm{free}(a)},\ \xi\,B_{c,a}\ \text{integral at all finite places}\Bigr\},
\]
where $s_{v,j}$ are the basis scales of Part~III, Definition~\xref{p3:def:realframe}, and $B_{c,a}$ is the block, on the free columns, of the basis matrix of the lattice
of the class $c$ (the lattice $\mathfrak M_0^\flat$ of $Y_0^\flat$, Remark~\ref{p5:rem:flat}, moved by $h_c$). Indeed $u\in\sfU_c(M)$ means that the rows of $(u-1)/M$ are integral in that
basis, and conversely every such row is the row of an element of $\sfU_c(M)$ of Eichler type (a transvection along $e_a$), whose
earlier coordinates vanish. Likewise $\theta_a(u_\infty)$ runs over $\{(\frac M{t_{v,a}}\operatorname{Im}\Phi_v(\sigma))_v:\sigma\in\mathcal O_E,\
\bar\sigma=-\sigma\}$, since the $(e_a,e_a^*)$ entry of $u$ is $M\sigma$ with $\sigma$ integral and, by unitarity, skew.
\emph{Fundamental domain.} Let $F_a$, $F'_a$ be measurable fundamental domains of these lattices. By triangularity and the lattice
description, induction along the order of the coordinates shows that every coset $x\,\sfU_c(M)_\infty$ has exactly one point whose
coordinates lie in the box $\mathcal B=\prod_a(F_a\times F'_a)$. Since the translates of $\beta_c(\cdot\,y)$ under $\sfU_c(M)$ sum to $1$
(Lemma~\ref{p5:B3a:lem:cutoff}(i)) and $du$ is invariant under inversion, $\int_{\sfU_\infty}\beta_c(uy)\,du=\vol(\mathcal B)$.
\emph{Volumes.} The lattice of the class $c$ is $h_c$ applied to $\mathfrak M_0^\flat$ (Part~III, Lemma~\xref{p3:lem:Y0flat}), whose basis differs
from the standard orthonormal one only in the block of $X_0\oplus\C z$ ($e_{k_0}$ replaced by $e_{k_0}/\bar\pi_N+z/N$). (For Part~III's
lattice $\mathfrak M_0=u_0h_0\mathfrak M_0^\flat$ the string is moreover scaled by $u_0$. The scalar $u_0$ cancels in $x^{-1}(u-1)x$, and the
only effect is that the $X_0$-coordinates of the row $e_a$ of $h_0^{-1}(u-1)h_0$ are multiplied by $u_0^{-1}$. A diagonal finite idele $D$
changes the covolume of $\{\xi:\xi DB\ \text{integral}\}$ by the factor $|\det D|_{\mathbb A_f}$, here $|u_0|_{\mathbb A_f}^{-k}=1$, because
$u_0\bar u_0=1$ gives $|u_0|_{\mathbb A_f}=1$; the lattice of $\theta_a$ is not affected. So the lattices $\mathfrak L_{c,a}$ change but not their
covolumes, and $\nu$ is the same for $Y_0$ and $Y_0^\flat$.) Hence $|\det B_{c,a}|_{\mathbb A_f}=N^{f}$, where $|\cdot|_{\mathbb A_f}$ is the
product of the normalised absolute values over the finite places: $h_c$ is unitary, so $|\det h_c|_{\mathbb A_f}=1$, and the remaining
factor is $\bar\pi_N^{-1}$, with $|\bar\pi_N^{-1}|_{\mathbb A_f}=|N_{E/\Q}\bar\pi_N|=N^{f}$. The lattice $L$ is unimodular on $X_0\oplus Ez$: its plane spanned by $x_{k_0}/\bar\pi_N+z/N$ and $z$ has Gram matrix
$\begin{psmallmatrix}0&-1\\-1&-N\end{psmallmatrix}$ (as $h(x_{k_0},x_{k_0})/N-N/N^2=0$), of determinant $-1$, and the other basis vectors are
orthonormal; so $L=L^\#$, which is why ``$\xi B$ integral'' is the right condition below. The covolume of
$\{\xi\in E^m:\xi B\ \text{integral}\}$ in $\C^{\Phi\times m}$ is $|\det B|_{\mathbb A_f}\vol(\Ohat)^{-m}=N^f\vol(\Ohat)^{-m}$ (locally this
lattice is $\Ohat_w^mB^{-1}$, and $\vol(\Ohat_w^m)/\vol(\Ohat_w^mB^{-1})=|\det B|_w$; the covolume of $\mathcal O_E^m$ is $\vol(\Ohat)^{-m}$); the rescaling contributes
$\prod_{v,j}|Ms_{v,j}/s_{v,a}|^2$. Collecting (the scales of $e_b$ and $e_b^*$ are inverse, $s_{v,x_j}=1$, $s_{v,z}=N^{-1/2}$) gives
$\vol(F_a)=\bigl(\vol(\Ohat)^{-1}\prod_vM^2/t_{v,a}\bigr)^{2(\varrho-a)+k+1}$. For $F'_a$: $E$ contains $i=\sqrt{-1}$ (since
$\mu_{5040}\subset E$), so the skew integers are $i\mathcal O_{E^+}$; and $E/E^+$ is unramified at all finite places, so
$|D_E|=d_{E^+}^2$ by the tower formula for discriminants \cite[Ch.~III, (2.10), p.~202]{Neukirch1999} (the relative
discriminant is trivial), and $\mathcal O_{E^+}$ has covolume $d_{E^+}^{1/2}=|D_E|^{1/4}$ in $\R^\Phi$ (loc.\ cit., Ch.~I, (5.2), p.~31; no
complex places); hence $\vol(F'_a)=|D_E|^{1/4}\prod_vM/|t_{v,a}|$.
The product is \eqref{p5:B3a:eq:nuexplicit}, and does not involve $c$. The last statement follows by Fubini:
$\int_{G_\infty}\beta_cF=\int_{\sfU_\infty\backslash G_\infty}\bigl(\int_{\sfU_\infty}\beta_c(u\dot y)\,du\bigr)F(\dot y)\,d\dot y$.
\end{proof}

\begin{remark}
The independence of $c$ comes from two facts: the representatives $h_c$ lie in the unitary group of $X_0$, so they do not change the
volume, and the lattice of every class has the same discriminant. The constant $\nu$ enters the final result only through
$B=(\vol(J)\nu)^{-1/2}\Pc$, but it must be the same number for all $c$ so that the identity terms give exactly $1$
(Proposition~\ref{p5:B3b:prop:rpsi}). Its explicit value is used in \S\ref{p5:sec:mainterm} (standing inequality (F7)).
\end{remark}

\subsection{What is used from the Bessel systems}\label{p5:B3a:ss:bessel}
From \S\ref{p5:sec:bessel} we use, for each $v\in\Phi$, the Bessel system $(I_v,\tau_v,W_v,\Wb_v)$ of
Theorem~\ref{p5:thm:besselexist} (Definition~\ref{p5:def:besselsystem}), through the following properties
($\pVbL(x):=\max(1,\pVblen(x)/b^{6n})$ for $x\in G_1$, and $\pVbL(y):=\prod_v\pVbL(y_v)$ for $y\in G_\infty$):
\begin{enumerate}[label=(W\arabic*),leftmargin=3em]
\item\label{p5:B3a:W1} $W_v,\Wb_v\colon G_1\to\C^{I_v}$ are continuous; $W_v(uhy)=\psi_\sfU(u)\tau_v(h)W_v(y)$ for $u\in\sfU_1$,
$h\in\Hb(\C)$, with $\tau_v$ an irreducible unitary representation of $U(k)$, and the same for $\Wb_v$
(Definition~\ref{p5:def:besselsystem}\ref{p5:def:besselsystem:irred},\ref{p5:def:besselsystem:bessel}).
\item\label{p5:B3a:W2} $\int_{\sfU_1\backslash G_1}W_vW_v^*\,d\dot y=1_{I_v}$. (From $\int|W_v|^2=|I_v|$, normalisation table $\mathfrak L$1: the left side commutes
with $\tau_v$, because $d\dot y$ is invariant under $\Hb(\C)$, so it is scalar by Schur's lemma, and its trace is $|I_v|$; this is Lemma~\ref{p5:B2a:lem:orthonormal}.)
\item\label{p5:B3a:W3} $W_v\in L^1(\sfU_1\backslash G_1)$ (item \ref{p5:def:besselsystem:norm}).
\item\label{p5:B3a:W4} (decay majorant) There are a measurable, left $\Rb_1$-invariant $A_v\colon G_1\to[0,\mathsf a_v]$, $\mathsf a_v<\infty$, with
$\pVbL(x)^{3r^3f}\max(\|W_v(x)\|,\|\Wb_v(x)\|)\le A_v(x)$ and $\mathsf a_v\int_{\sfU_1\backslash G_1}A_v\le b^{400r^2}|I_v|$ (item \ref{p5:def:besselsystem:majorant}).
\item\label{p5:B3a:W5} $\Wb_v(x)\ne W_v(x)$ only if $\pVblen(x)>b^{6n+2}/2$ (item \ref{p5:def:besselsystem:cut}).
\item\label{p5:B3a:W6} $W_v*e_{\lambda_v}=W_v$ (item \ref{p5:def:besselsystem:type}(c)); the Bessel length $\pVblen$ and $\pVbL$ are those of
Definition~\ref{p5:B2a:def:length}.
\end{enumerate}
For $y\in G_\infty$ and $j\in\Jc$ put $W_j(y)=\prod_vW_{v,j_v}(y_v)$, so $W(y)=\bigotimes_vW_v(y_v)$ and $\|W(y)\|=\prod_v\|W_v(y_v)\|$;
likewise $\Wb$. By \ref{p5:B3a:W4},
\begin{equation}\label{p5:B3a:eq:decay}
\max\bigl(\|W(y)\|,\|\Wb(y)\|\bigr)\le \mathsf a_W\,\pVbL(y)^{-3r^3f},\qquad \mathsf a_W:=\prod_v\mathsf a_v .
\end{equation}
For $\gamma\in G(E^+)$ the matrix $W(y)W(\gamma^{-1}y)^*\in\C^{\Jc\times\Jc}$ has entries $W_i(y)\overline{W_j(\gamma^{-1}y)}$; this is the
integrand $W(y)\otimes\overline{W(\gamma^{-1}y)}$ of the amplitude sums of \S\ref{p5:ss:notation}.

\subsection{Uniform convergence}\label{p5:B3a:ss:conv}
Recall the terms $\mathcal T(c,s,c')=\{\gamma\in G(E^+):h_c^{-1}\gamma h_{c'}\in K,\ \text{reduction }s\}$. The frame vectors are basis vectors of $\mathfrak M_0^\flat$
(Part~III, Lemma~\xref{p3:lem:Y0flat}) fixed by every $h_c\in\Hb(\mathbb A_f)$, so for $\gamma\in\mathcal T(c,s,c')$ the matrix
$Z(\gamma)=(h(f_a,\gamma f_b))_{a,b}$ (the frame products of Definition~\ref{p5:def:termdisc}) and the coordinates of $\gamma f_a$ along the $e_b$ are algebraic integers.

\begin{lemma}[\NumberTag{LIN}\enspace rigidity of frames]\label{p5:B3a:lem:rigid}
Let $R\ge1$, $\rho:=b^{37n}R$, and let $z\in G_\infty$ satisfy $\pVblen(z_v)\le b^{6n+2}R$ and $\|z_v^{-1}f_a\|\le\rho$ for all $v,a$. Let
$\gamma$ be a term (over some $(d,s,d')$) with $\|(\gamma^{-1}z)_v^{-1}f_a-z_v^{-1}f_a\|<(N\rho)^{-1}$ for all $v,a$. Then $\gamma f_a=f_a$ for
all $a$.
\end{lemma}
\begin{proof}
\emph{Gram entries.} At $v$, the rescaled pairing gives $$|\Phi_v(Z(\gamma)_{ba}-Z(1)_{ba})|\le N\|z_v^{-1}f_b\|\,
\|(\gamma^{-1}z)_v^{-1}f_a-z_v^{-1}f_a\|<1$$ (the scale factor $(\kappa^{\R}_v)^{\varrho-a+1}(\kappa^{\R}_v)^{\varrho-b+1}/N$ has absolute value
$\ge1/N$ by (F4)). The difference is an algebraic integer of $E$ all of whose conjugates ($\Phi_v$ and $\bar\Phi_v$) have
absolute value $<1$; its norm is a rational integer of absolute value $<1$, so it is $0$. Thus $Z(\gamma)=Z(1)$.
\emph{Coordinates off the $e_b$.} $Z(\gamma)=Z(1)$ gives the coordinates of $\gamma f_a$ along all $e^*_b$ and along $z$. Unitarity,
$h(\gamma f_a,\gamma f_a)=h(f_a,f_a)$, then shows that the $X_0$-component of $\gamma f_a-f_a$ is isotropic for the definite form of
$X_0$, hence $0$.
\emph{Coordinates along the $e_b$.} By downward induction on $b$: the coordinate of $\gamma f_a-f_a$ along $e_b$ is an algebraic integer;
choose $w\in\sfU_1$ with $\|w z_v\|_{\mathrm{op}}\le\pVblen(z_v)$; the row of $e_b$ of $w$ is unitriangular, so the coordinate, rescaled,
is bounded by $\|wz_v\|_{\mathrm{op}}$ times the distance of the frame vectors, up to the scale ratio $\le b^{23\varrho}$ ((F4)). By the
hypothesis this is $<b^{23\varrho}b^{6n+2}R(N\rho)^{-1}\le1$ at every $v$, so the coordinate is $0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace same frame]\label{p5:B3a:lem:sameframe}
Let $c',c''\in\Cl$ and let $g\in G(E^+)$ fix every frame vector $f_1,\dots,f_n$, with $h_{c'}^{-1}gh_{c''}\in K(M)$. Then $c'=c''$ and
$g\in\sfU^0_{c'}(M)$.
\end{lemma}
\begin{proof}
\emph{(i) The rational fixer.} Let $A=\langle e_1,\dots,e_\varrho\rangle\subset Y_0$. As $g$ fixes $A$ pointwise it preserves $A^\perp=A\oplus X_0\oplus Ez$
and induces an isometry of $A^\perp/A\cong X_0\perp Ez$ fixing $z$, hence an isometry $\bar g$ of $X_0$. Let $\eta\in\Hb(E^+)=U(X_0)(E^+)$ act by
$\bar g$ on $X_0$ and trivially on $e_a,e^*_a,z$. Then $u=\eta^{-1}g$ fixes every $e_a$ and $z$ and acts trivially on $A^\perp/A$, so
$u\in\sfU(E^+)$ and $u$ fixes the frame (this is the argument of Lemma~\ref{p5:gf:oc-fixer}(a), over $E^+$ instead of $\C$). So
$g=\eta u$ with $\eta\in\Hb(E^+)$ and $u\in\sfU(E^+)$ fixing the frame.

\emph{(ii) The $\Hb$-component of an element of $K(M)$.} Let $k=k_\Hb k_\sfU\in\Rb(\mathbb A_f)\cap K(M)$ with $k_\Hb\in\Hb(\mathbb A_f)$,
$k_\sfU\in\sfU(\mathbb A_f)$. We claim $k_\Hb\in K(M)$. The lattice $\mathfrak M_0^\flat$ is the direct sum of the $\Ohat$-span of the $e_a$, the
lattice $\mathfrak N=\mathfrak M_0^\flat\cap(X_0\oplus Ez)(\mathbb A_f)$ (spanned by the $x_i$, $i\ne k_0$, by $x_{k_0}/\bar\pi_N+z/N$ and by $z$;
Remark~\ref{p5:rem:flat}) and the $\Ohat$-span of the $e^*_a$; let $\mathrm{pr}$ be the projection onto $(X_0\oplus Ez)(\mathbb A_f)$ along
$A\oplus\langle e^*_a\rangle$, so $\mathrm{pr}(\mathfrak M_0^\flat)=\mathfrak N$ and $\mathrm{pr}(M\mathfrak M_0^\flat)=M\mathfrak N$ (at every place). For
$x\in\mathfrak N\subset A^\perp$, $k_\sfU x\in x+A$ and $k_\Hb$ fixes $A$, so $kx=k_\Hb x+a$ with $a\in A(\mathbb A_f)$ and $k_\Hb x\in X_0\oplus Ez$;
hence $k_\Hb x=\mathrm{pr}(kx)$. As $k$ preserves $\mathfrak M_0^\flat$ and $(k-1)\mathfrak M_0^\flat\subset M\mathfrak M_0^\flat$ at the chosen places,
$k_\Hb\mathfrak N\subset\mathfrak N$ and $(k_\Hb-1)\mathfrak N\subset M\mathfrak N$ there; the same holds for $k^{-1}=k_\Hb^{-1}(k_\Hb k_\sfU^{-1}k_\Hb^{-1})$.
Since $k_\Hb$ is the identity on the $e_a$ and $e^*_a$, it preserves $\mathfrak M_0^\flat$ and is $\equiv1$ modulo $M$ at the chosen places, i.e.\
$k_\Hb\in K(M)$. Hence $k_\Hb\in\Hb(\mathbb A_f)\cap K(M)=L_X$ by (F6).

\emph{(iii) Conclusion.} With $g=\eta u$ as in (i), $h_{c'}^{-1}gh_{c''}=(h_{c'}^{-1}\eta h_{c''})(h_{c''}^{-1}uh_{c''})$ with
$h_{c'}^{-1}\eta h_{c''}\in\Hb(\mathbb A_f)$ and $h_{c''}^{-1}uh_{c''}\in\sfU(\mathbb A_f)$ ($h_{c''}\in\Hb(\mathbb A_f)$ normalises $\sfU$). By (ii),
$h_{c'}^{-1}\eta h_{c''}\in L_X$, so $h_{c''}\in\eta^{-1}h_{c'}L_X$ and the classes of $h_{c'}$ and $h_{c''}$ in
$\Cl=\Hb(E^+)\backslash\Hb(\mathbb A_f)/L_X$ agree: $c'=c''$. Then $\eta\in\Hb(E^+)\cap h_{c'}L_Xh_{c'}^{-1}=\Gamma_{X_0,L_X}(h_{c'})=1$ by neatness
(\S\ref{p5:ss:classsums}: $L_X$ is an open subgroup of the principal level of $X_0$). So $g=u$, $h_{c'}^{-1}uh_{c'}\in K(M)$, i.e.\ $u\in\sfU_{c'}(M)$,
and $u$ fixes the frame: $g\in\sfU^0_{c'}(M)$.
\end{proof}
 
\begin{lemma}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace packing]\label{p5:B3a:lem:packing}
Let $c\in\Cl$, $s\in\sfG$, $y\in G_\infty$, $R\ge1$. Then
\[
\sum_{c'\in\Cl}\ \sum_{\gamma\in\mathcal T(c,s,c'),\ \pVbL(\gamma^{-1}y)\le R}\beta_{c'}(\gamma^{-1}y)\ \le\ \bigl(b^{6n^2}R^2\bigr)^{2nrf}.
\]
\end{lemma}
\begin{proof}
Let $A$ be the set of pairs $(c',\gamma)$ in the sum with $\beta_{c'}(\gamma^{-1}y)\ne0$. For them $\pVblen((\gamma^{-1}y)_v)\le b^{6n}R$, and by
Lemma~\ref{p5:B3a:lem:cutoff}(iii) the frame vectors of $\gamma^{-1}y$ have norm $\le b^{27}b^{6n}R\le\rho$.
\emph{Same frame.} If $(c',\gamma),(c'',\gamma')\in A$ and $\gamma f=\gamma'f$, then $\gamma^{-1}\gamma'$ fixes the frame and
$h_{c'}^{-1}\gamma^{-1}\gamma'h_{c''}=(h_c^{-1}\gamma h_{c'})^{-1}(h_c^{-1}\gamma'h_{c''})$ lies in $K$ with reduction $s^{-1}s=1$, i.e.\ in $K(M)$; by
Lemma~\ref{p5:B3a:lem:sameframe}, $c'=c''$ and $\gamma^{-1}\gamma'\in\sfU^0_{c'}(M)$. For fixed $\gamma$, Lemma~\ref{p5:B3a:lem:cutoff}(ii) gives
$\sum_{u\in\sfU^0_{c'}(M)}\beta_{c'}(u^{-1}\gamma^{-1}y)\le\sum_u\beta^0_{c'}(u^{-1}\gamma^{-1}y)=1$. So the sum is at most the number of
distinct frames $\gamma f$, $(c',\gamma)\in A$.
\emph{Separation.} For two pairs with different frames, Lemma~\ref{p5:B3a:lem:rigid} (applied to the term $\gamma^{-1}\gamma'$ and the point
$z=\gamma^{-1}y$) shows that the tuples $F(\gamma):=((\gamma^{-1}y)_v^{-1}f_a)_{v,a}\in(\C^r)^{n\times\Phi}$ are at distance
$\ge(N\rho)^{-1}$. They lie in a ball of radius $\rho$ in a real space of dimension $2nrf$. A volume comparison gives at most
$(1+4N\rho^2)^{2nrf}$ such points, and $1+4N\rho^2\le5b^{60n}b^{74n}R^2\le b^{6n^2}R^2$ by (F3) and $n\ge10^5$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace uniform convergence]\label{p5:B3a:prop:conv}
For all $c\in\Cl$, $s\in\sfG$ and $y\in G_\infty$, we have
\begin{equation*}
    \begin{aligned}
&\sum_{c'\in\Cl}\sum_{\gamma\in\mathcal T(c,s,c')}\beta_{c'}(\gamma^{-1}y)\,\pVbL(\gamma^{-1}y)^{-r^3f}\le2b^{12n^3rf},\\
&\sum_{c'}\sum_{\gamma\in\mathcal T(c,s,c')}\beta_{c'}(\gamma^{-1}y)\max\bigl(\|W(\gamma^{-1}y)\|,\|\Wb(\gamma^{-1}y)\|\bigr)\le C_W,
    \end{aligned}
\end{equation*}
with $C_W:=2\mathsf a_Wb^{12n^3rf}$. Moreover, $$\int_{G_\infty}\beta_c\|W\|=\nu\prod_v\int_{\sfU_1\backslash G_1}\|W_v\|<\infty,$$
and the amplitude sums converge absolutely:
$$\sum_{c'}\sum_{\gamma\in\mathcal T(c,s,c')}\int\beta_c(y)\beta_{c'}(\gamma^{-1}y)\|W(y)\|\|W(\gamma^{-1}y)\|\,dy\le C_W\int\beta_c\|W\|<\infty,$$
and the same with $\Wb$ in either place.
\end{proposition}
\begin{proof}
Order the pairs $p=(c',\gamma)$ by $\pVbL_p:=\pVbL(\gamma^{-1}y)\ge1$ and give $p$ the weight $w_p=\beta_{c'}(\gamma^{-1}y)$. For any weights with
$\sum_{\pVbL_p\le R}w_p\le(KR^e)^m$ for all $R\ge1$ and any $i>2em$,
$\sum_pw_p\pVbL_p^{-i}=\int_1^\infty iR^{-i-1}\bigl(\sum_{\pVbL_p\le R}w_p\bigr)dR\le iK^m\int_1^\infty R^{em-i-1}dR=\frac{iK^m}{i-em}\le2K^m$.
Lemma~\ref{p5:B3a:lem:packing} gives this with $K=b^{6n^2}$, $e=2$, $m=2nrf$, and $i=r^3f>8nrf$ because $r^2>8n$. This is the first bound;
the second follows from \eqref{p5:B3a:eq:decay}. The integral of $\beta_c\|W\|$ is \eqref{p5:B3a:eq:unfoldU} with
$F=\prod_v\|W_v\|$, which is left $\sfU_\infty$-invariant because $|\psi_\sfU|=1$; it is finite by \ref{p5:B3a:W3}. The last claim follows by
Tonelli.
\end{proof}

\begin{remark}
Muić's convergence results for Poincaré series, \cite[Thm.~3.10, p.~216]{Muic2009} (see the paragraph ``Relation to the literature''
above) and \cite[Lemma~5-3]{Muic2016} (numbering of arXiv:1505.02263v1; the journal numbering was not checked), do not apply as
stated (the latter assumes a semisimple
group over $\Q$, a function integrable over $U\backslash G$ and a sum over $(U\cap\Gamma)\backslash\Gamma$, and gives local uniformity
only); we need a bound uniform in $y$, which the packing argument gives. The constants are irrelevant for convergence; they are used
in \S\ref{p5:sec:crude} for the cut functions.
\end{remark}

\subsection{Poincaré series and unfolding}\label{p5:B3a:ss:unfold}
For $a=(c,i)\in\Cl\times\Jc$ let $x_c\in G(\mathbb A_f)$ be the finite point of the class $c$, i.e.\ the image of $h_c$ (on $Y_0^\flat$, Remark~\ref{p5:rem:flat}; for Part~III's $Y_0$ the
central element $h_0$ of Part~III, Lemma~\xref{p3:lem:Y0flat}, would intervene) and
\[
\varphi_a(g):=\beta_c(g_\infty)\,W_i(g_\infty)\,\one_{x_cJ}(g_f),\qquad \Pc e_a(g):=\sum_{\gamma\in G(E^+)}\varphi_a(\gamma g),
\]
extended linearly to $\Pc\colon\Hc\to\{\text{functions on }G(\mathbb A)\}$. For $k\in K$ with reduction $s$ put $\rho(s)F(g):=F(gk)$.

\begin{lemma}[\AnalysisTag{ANA}\enspace the series]\label{p5:B3a:lem:series}
\textup{(a)} $\sum_\gamma|\varphi_a(\gamma g)|\le C_W$ for all $g$; $\varphi_a\in L^1(G(\mathbb A))$ with
$\int|\varphi_a|\le\vol(J)\int\beta_c\|W\|$.
\textup{(b)} $\sum_{u\in\sfU_c(M)}\varphi_a(ug)=W_i(g_\infty)\one_{x_cJ}(g_f)$.
\textup{(c)} $\Pc e_a\in\Tds$: it is a bounded, left $G(E^+)$-invariant, right $J$-invariant continuous function of type $e_\lambda$, and
$\rho(s)$ is well-defined on such functions and unitary for the Petersson product.
\end{lemma}
\begin{proof}
(a) If no $\delta\in G(E^+)$ has $\delta g_f\in x_cJ$ all terms vanish. Otherwise, fix such $\delta$; a term is nonzero only if
$\varepsilon:=\delta\gamma^{-1}$ satisfies $x_c^{-1}\varepsilon x_c\in J$, i.e.\ $\varepsilon\in\mathcal T(c,1,c)$, and then it equals
$\beta_c(\varepsilon^{-1}y)W_i(\varepsilon^{-1}y)$ with $y=(\delta g)_\infty$. Proposition~\ref{p5:B3a:prop:conv} applies. The $L^1$ bound is
Fubini on $G_\infty\times G(\mathbb A_f)$.
(b) $\one_{x_cJ}(u_fg_f)=\one_{x_cJ}(g_f)$ because $x_c^{-1}u_fx_c\in J$; $W_i(u_\infty y)=\psi_\sfU(u_\infty)W_i(y)=W_i(y)$ because
$\psi_\sfU=\psi_{\sfU,\infty}\psi_{\sfU,f}$ is trivial on $\sfU(E^+)$ and $\psi_{\sfU,f}$ is trivial on $\sfU(\mathbb A_f)\cap x_cJx_c^{-1}$
(Part~III, Lemma~\xref{p3:lem:psiUconductor} with $h=h_c$; proved there); and $\sum_u\beta_c(u_\infty y)=1$.
(c) By (a) the series converges absolutely and uniformly; left $G(E^+)$-invariance and right $J$-invariance are clear. Grouping the
series by cosets $G(E^+)/\sfU_c(M)$ and using (b), each partial sum is a translate of $W_i(\cdot)\one_{x_cJ}$, which is fixed by right
convolution with $e_\lambda$ by \ref{p5:B3a:W6}; dominated convergence (with
the bound of (a) and $e_\lambda\in L^1$) passes this to the sum. $K$ normalises $J$, so $\rho(s)$ is well-defined; it is unitary because
$G(\mathbb A)$ is unimodular. Continuity: locally uniform limit of continuous functions.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace folding]\label{p5:B3a:lem:fold}
Let $z$ be a bounded measurable function on $G(\mathbb A)$, left $G(E^+)$-invariant and right $J$-invariant. Then for $\phi\in\Hc$
\[
\int_{[G]}z\cdot\Pc\phi=\vol(J)\sum_{c\in\Cl}\int_{G_\infty}\beta_c(x)\Bigl(\sum_{i}\phi_{(c,i)}W_i(x)\Bigr)z(x,x_c)\,dx .
\]
\end{lemma}
\begin{proof}
By linearity take $\phi=e_a$. The function $z\varphi_a$ is integrable on $G(\mathbb A)$ (Lemma~\ref{p5:B3a:lem:series}(a)), so the standard
unfolding over a Borel fundamental domain of $G(E^+)$ in $G(\mathbb A)$ gives $\int_{[G]}z\,\Pc e_a=\int_{G(\mathbb A)}z\varphi_a$. On the support
$g_f\in x_cJ$ we have $z(g)=z(g_\infty,x_c)$ by right $J$-invariance; Fubini gives the factor $\vol(J)$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace unfolding]\label{p5:prop:unfold}
For $a=(c,i)$, $a'=(c',i')$ and $s\in\sfG$, the series defining $\Amp(c,s,c')$ converges absolutely (sum and integral), and
\[
\langle\rho(s)\Pc e_{a'},\Pc e_a\rangle=\vol(J)\,\Amp(c,s,c')_{i,i'},
\]
where
\[
\Amp(c,s,c')=\sum_{\gamma\in\mathcal T(c,s,c')}\int_{G_\infty}\beta_c(y)\beta_{c'}(\gamma^{-1}y)\,W(y)W(\gamma^{-1}y)^*\,dy .
\]
Consequently, for $B=(\vol(J)\nu)^{-1/2}\Pc$ and $P_s:=B^*\rho(s)B\in\operatorname{End}(\Hc)$,
\begin{equation}\label{p5:B3a:eq:HAB}
    \begin{aligned}
&\langle\rho(s)Be_{a'},Be_a\rangle=\frac{\Amp(c,s,c')_{i,i'}}{\nu},\qquad
\langle e_a,P_se_{a'}\rangle=\frac{\overline{\Amp(c,s,c')_{i,i'}}}{\nu},\\
&\HS{P_s}^2=\frac1{\nu^2}\sum_{c,c'}\|\Amp(c,s,c')\|_{\mathrm{Frob}}^2 .
    \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Let $k\in K$ reduce to $s$ and $z:=\overline{\rho(s)\Pc e_{a'}}$; $z$ is bounded, left $G(E^+)$-invariant and right $J$-invariant
(Lemma~\ref{p5:B3a:lem:series}). The left side is $\int_{[G]}z\,\Pc e_a$, which by Lemma~\ref{p5:B3a:lem:fold} is
$\vol(J)\int\beta_c(y)W_i(y)z(y,x_c)\,dy$. Now $\overline{z(y,x_c)}=\sum_\gamma\varphi_{a'}(\gamma^{-1}(y,x_ck))$, and the finite factor
$\one_{x_{c'}J}(\gamma^{-1}x_ck)$ equals $1$ exactly when $\gamma\in\mathcal T(c,s,c')$: with $m:=x_c^{-1}\gamma x_{c'}$, the element
$x_{c'}^{-1}\gamma^{-1}x_ck=m^{-1}k$ lies in $J=\ker(K\to\sfG)$ iff $m\in K$ and $m$ reduces to $s$. So
$\overline{z(y,x_c)}=\sum_{\gamma\in\mathcal T(c,s,c')}\beta_{c'}(\gamma^{-1}y)W_{i'}(\gamma^{-1}y)$. Proposition~\ref{p5:B3a:prop:conv} justifies the
exchange of sum and integral. The consequences: multiply by $(\vol(J)\nu)^{-1}$; $\langle e_a,P_se_{a'}\rangle=\langle Be_a,\rho(s)Be_{a'}\rangle$
is the conjugate of the first; the Hilbert--Schmidt norm is the sum of the squared moduli of the entries.
\end{proof}

\noindent In the notation of \S\ref{p5:ss:notation}, $\HS{P_s}^2$ is the energy of (all terms, $\{s\}$). The same proposition holds for
$\Amp_{\mathcal T}$ for any set $\mathcal T$ of rational points (absolute convergence is inherited), and
$\Amp=\Amp_{\mathcal T}+\Amp_{G(E^+)\smallsetminus\mathcal T}$.

\begin{lemma}[\AnalysisTag{ANA}\enspace changing the cutoff]\label{p5:B3a:lem:changecut}
Let $\mathcal T\subset G(E^+)$ be stable under right multiplication by $\sfU_{c'}(M)$, and let $\phi$ be any measurable function on
$G_\infty$ with $\sum_{u\in\sfU_{c'}(M)}\phi(u_\infty y)=1$ for all $y$. Then $\Amp_{\mathcal T}(c,s,c')$ is unchanged if
$\beta_{c'}(\gamma^{-1}y)$ is replaced by $\phi(\gamma^{-1}y)$ in its definition (and the new series converges absolutely).
\end{lemma}
\begin{proof}
Write $K_\gamma(y)=W(y)W(\gamma^{-1}y)^*$; then $K_{\gamma u}=K_\gamma$ for $u\in\sfU_{c'}(M)$ by \ref{p5:B3a:W1} and the triviality of
$\psi_\sfU$ on $\sfU_{c'}(M)$. Insert $1=\sum_u\phi(u\gamma^{-1}y)$, substitute $\gamma=\gamma'u^{-1}$ (a bijection of
$\mathcal T\cap\mathcal T(c,s,c')$), and sum over $u$ using $\sum_u\beta_{c'}(u^{-1}\gamma'^{-1}y)=1$. With $|K_\gamma|$ in place of
$K_\gamma$ the same computation (Tonelli) shows that the absolute series are equal, hence finite.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace cut tail]\label{p5:lem:cuttail}
Write $K_\gamma(y)=W(y)W(\gamma^{-1}y)^*$ and $K^\flat_\gamma(y)=\Wb(y)\Wb(\gamma^{-1}y)^*$. Under (F1), (F2), (F6), for every set
$\mathcal T\subset G(E^+)$, every class $c$ and every $s\in\sfG$,
\[
\sum_{c'\in\Cl}\ \sum_{\gamma\in\mathcal T\cap\mathcal T(c,s,c')}\int_{G_\infty}\beta_c(y)\beta_{c'}(\gamma^{-1}y)\,\|K_\gamma(y)-K^\flat_\gamma(y)\|\,dy
\ \le\ \tfrac12\,\nu\,b^{-k^3f}.
\]
The same bound holds with $\beta_c(y)\beta_{c'}(\gamma^{-1}y)$ replaced by any measurable weight $\phi(y,\gamma)\ge0$ whose orbit sums under
$\sfU_c(M)\times\sfU_{c'}(M)$, acting by $(u,u')(y,\gamma)=(uy,u\gamma u'^{-1})$, are $1$, provided $\mathcal T$ is stable.
\end{lemma}
\begin{proof}
Put $i:=r^3f$ and $A(y):=\prod_vA_v(y_v)$ with the majorants of \ref{p5:B3a:W4}.
\emph{Where the kernels differ.} If $K_\gamma(y)\ne K^\flat_\gamma(y)$, then $\Wb_v\ne W_v$ at $y_v$ or at $(\gamma^{-1}y)_v$ for some $v$, so by
\ref{p5:B3a:W5} the Bessel length there exceeds $b^{6n+2}/2$, hence $\pVbL\ge b$ there (as $b\ge2$), and
$b\le\pVbL(y)\,\pVbL(\gamma^{-1}y)$ since every factor of $\pVbL$ is $\ge1$.
\emph{Size of each kernel.} By \ref{p5:B3a:W4}, for the full and the cut kernel alike,
$\|K_\gamma(y)\|\le\pVbL(y)^{-3i}A(y)\cdot\mathsf a_W\pVbL(\gamma^{-1}y)^{-3i}$. On the set where the kernels differ,
$1\le b^{-2i}\pVbL(y)^{2i}\pVbL(\gamma^{-1}y)^{2i}$, so
\[
\|K_\gamma(y)-K^\flat_\gamma(y)\|\le2\,b^{-2i}\,A(y)\,\mathsf a_W\,\pVbL(\gamma^{-1}y)^{-i}\qquad\text{for all }y,\gamma .
\]
\emph{Summation and integration.} By Proposition~\ref{p5:B3a:prop:conv} (first bound),
$\sum_{c'}\sum_\gamma\beta_{c'}(\gamma^{-1}y)\pVbL(\gamma^{-1}y)^{-i}\le2b^{12n^3rf}$ for every $y$; the restriction to $\mathcal T$ only lowers
the sum. $A$ is left $\Rb_1$-invariant at each place, hence left $\sfU_\infty$-invariant, so by \eqref{p5:B3a:eq:unfoldU} and \ref{p5:B3a:W4},
$\mathsf a_W\int\beta_cA=\nu\prod_v\mathsf a_v\int_{\sfU_1\backslash G_1}A_v\le\nu\,b^{400r^2f}|\Jc|\le\nu\,b^{400r^2f+2kf}$ by (F6). Tonelli gives
the bound $4\nu\,b^{-2r^3f+12n^3rf+400r^2f+2kf}$.
\emph{Exponents.} By (F1), $k\ge1000(2\varrho+2)^9\ge12n^3+500$ and $k<r$. Then $12n^3r\le r^2$, $2k+1\le r^2$, $402r^2\le r^3$ and $k^3\le r^3$,
so $12n^3rf+1+400r^2f+2kf+k^3f\le2r^3f$. With $e:=-2r^3f+12n^3rf+400r^2f+2kf$ this says $e+1\le-k^3f$; since $8\le b$ (F2), $4b^{e}=\frac12\cdot8b^{e}\le\frac12b^{e+1}\le\frac12b^{-k^3f}$.
\emph{Other weights.} $\|K_\gamma-K^\flat_\gamma\|(y)$ is invariant under the action: $(u y,u\gamma u'^{-1})$ multiplies both kernels by the same
unimodular scalar (\ref{p5:B3a:W1} and the triviality of $\psi_\sfU$ on $\sfU_c(M)$, $\sfU_{c'}(M)$). For a nonnegative invariant integrand the
weighted sum does not depend on the weight with orbit sums $1$ (insert the orbit sum of one weight into the other and reindex, as in
Lemma~\ref{p5:B3a:lem:changecut}; Tonelli justifies every step); for stable $\mathcal T$ this compares $\phi$ with $\beta_c(y)\beta_{c'}(\gamma^{-1}y)$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace moving a block]\label{p5:lem:moveblock}
Let $\mathcal T\subset G(E^+)$ be stable (invariant under left and right multiplication by $\sfU(E^+)$), and let $u,u'\in\sfU(\mathbb A_f)\cap K$
have reductions $\bar u,\bar u'\in\sfG$. Then for all $c,c'$, $s$,
\[
\Amp_{\mathcal T}(c,\bar us\bar u'^{-1},c')=\psi_{\sfU,f}(u)^{-1}\psi_{\sfU,f}(u')\,\Amp_{\mathcal T}(c,s,c'),
\]
and the same for the cut sums $\Amp^\flat_{\mathcal T}$.
\end{lemma}
\begin{proof}
\emph{Rational approximation.} The group $h_c(\sfU(\mathbb A_f)\cap K(M))h_c^{-1}$ is open in $\sfU(\mathbb A_f)$, so by strong approximation for $\sfU$
there is $x\in\sfU(E^+)$ with $h_c^{-1}xh_c\in u\,(\sfU(\mathbb A_f)\cap K(M))$. Then $x\in\mathcal T(c,\bar u,c)$, and
$\psi_{\sfU,f}(x)=\psi_{\sfU,f}(h_c^{-1}xh_c)=\psi_{\sfU,f}(u)$ because $\psi_{\sfU,f}$ is invariant under conjugation by $\Hb(\mathbb A_f)$ and trivial on
$\sfU(\mathbb A_f)\cap K(M)$. Likewise $x'\in\sfU(E^+)\cap\mathcal T(c',\bar u',c')$ with $\psi_{\sfU,f}(x')=\psi_{\sfU,f}(u')$.
\emph{Bijection of terms.} $\gamma\mapsto x\gamma x'^{-1}$ maps $\mathcal T\cap\mathcal T(c,s,c')$ bijectively onto $\mathcal T\cap\mathcal T(c,\bar us\bar u'^{-1},c')$
($\mathcal T$ is stable; terms compose, Lemma~\ref{p5:B3b:lem:besselterms} and its proof).
\emph{Kernels.} By \ref{p5:B3a:W1}, $W(x_\infty y)=\psi_{\sfU,\infty}(x)W(y)$ and $W(x'_\infty\gamma^{-1}y)=\psi_{\sfU,\infty}(x')W(\gamma^{-1}y)$, so
$K_{x\gamma x'^{-1}}(x_\infty y)=\psi_{\sfU,\infty}(x)\overline{\psi_{\sfU,\infty}(x')}K_\gamma(y)=\psi_{\sfU,f}(x)^{-1}\psi_{\sfU,f}(x')K_\gamma(y)$, using
$\psi_{\sfU,\infty}\psi_{\sfU,f}=1$ on $\sfU(E^+)$; the same for $K^\flat$.
\emph{Weights.} Conjugation by $x$ preserves $\sfU_c(M)$ (as $h_c^{-1}xh_c\in K$ normalises $K(M)$), and likewise for $x'$ and $\sfU_{c'}(M)$; hence
$\phi(y,\gamma):=\beta_c(x_\infty y)\beta_{c'}(x'_\infty\gamma^{-1}y)$ has orbit sums $1$ under $\sfU_c(M)\times\sfU_{c'}(M)$ on pairs $(y,\gamma)$,
$\gamma\in\mathcal T(c,s,c')$. By the change of weight (Lemma~\ref{p5:B3d:lem:weight} of \S\ref{p5:sec:crude}, whose proof uses only
Proposition~\ref{p5:B3a:prop:conv}; Lemma~\ref{p5:B3a:lem:changecut} is its special case),
$\Amp_{\mathcal T}(c,s,c')=\sum_\gamma\int\phi(y,\gamma)K_\gamma(y)\,dy$. Substitute $y\mapsto x_\infty^{-1}y$ (left invariance of $dy$) and
$\gamma\mapsto x\gamma x'^{-1}$: the integrand becomes $\beta_c(y)\beta_{c'}((x\gamma x'^{-1})^{-1}y)\,\psi_{\sfU,f}(x)\psi_{\sfU,f}(x')^{-1}K_{x\gamma x'^{-1}}(y)$,
whose sum is $\psi_{\sfU,f}(x)\psi_{\sfU,f}(x')^{-1}\Amp_{\mathcal T}(c,\bar us\bar u'^{-1},c')$. This is the claim.
\end{proof}

\subsection{The Bessel subgroup, the representation \texorpdfstring{$r_\psi$}{r psi}, and the finite-group vocabulary}\label{p5:B3b:ss:vocab}
Let $\Rbar\subset\sfG$ be the reduction of $\Rb(\mathbb A_f)\cap K$. For $\gamma\in\Rb(E^+)$, $\gamma=u\eta$ ($u\in\sfU(E^+)$,
$\eta\in\Hb(E^+)$), \ref{p5:B3a:W1} and the triviality of $\psi_\sfU$ on $\sfU(E^+)$ give $W(\gamma_\infty y)=M_\gamma W(y)$ with the
unitary matrix $M_\gamma:=\psi_{\sfU,\infty}(u_\infty)\bigotimes_v\tau_v(\eta_v)$; since the coordinates of $W$ are linearly
independent functions (by \ref{p5:B3a:W2}), $M_\gamma$ is determined by $\gamma$ and $\gamma\mapsto M_\gamma$ is multiplicative.

\begin{lemma}[\NumberTag{AUT}\enspace Bessel terms]\label{p5:B3b:lem:besselterms}
\textup{(a)} If $\gamma\in\Rb(E^+)\cap\mathcal T(c,s,c')$ then $s\in\Rbar$.
\textup{(b)} $\Rb(E^+)\cap\mathcal T(c,1,c')$ is empty if $c\ne c'$ and equals $\sfU_c(M)$ if $c=c'$.
\textup{(c)} For every $c$ and $t\in\Rbar$ there are $c'$ and $\gamma\in\Rb(E^+)\cap\mathcal T(c,t,c')$; $c'=:c\cdot t$ is unique, and
$\Rb(E^+)\cap\mathcal T(c,t,c\cdot t)=\gamma\,\sfU_{c\cdot t}(M)$.
\end{lemma}
\begin{proof}
(a) $h_c^{-1}\gamma h_{c'}\in\Rb(\mathbb A_f)\cap K$ since $h_c,h_{c'}\in\Hb(\mathbb A_f)$ normalise $\Rb$. (b) For $\gamma=u\eta$ in the set,
the $\Hb$-component $h_c^{-1}\eta h_{c'}$ lies in $\Hb(\mathbb A_f)\cap K(M)=L_X$ (by step (ii) of the proof of Lemma~\ref{p5:B3a:lem:sameframe} and (F6)), so $c=c'$ and $\eta\in\Hb(E^+)\cap h_cL_Xh_c^{-1}=1$
(freeness of $L_X$); then $\gamma=u\in\sfU_c(M)$. (c) Lift $t$ to $k=k_\sfU k_\Hb\in\Rb(\mathbb A_f)\cap K$. Write $h_ck_\Hb=\eta h_{c'}l$
with $\eta\in\Hb(E^+)$, $l\in L_X$ (definition of $\Cl$), and use strong approximation for $\sfU$ to write
$h_ck_\sfU h_c^{-1}=u\cdot u'$ with $u\in\sfU(E^+)$ and $u'$ in the open subgroup $h_cK(M)h_c^{-1}\cap\sfU(\mathbb A_f)$; then
$\gamma:=u\eta$ works. Uniqueness and the coset: if $\gamma,\gamma'$ are two such terms, $\gamma^{-1}\gamma'\in\Rb(E^+)\cap\mathcal T(c',1,c'')$
(composition of terms), and (b) applies.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace the Bessel-subgroup blocks; normalisation table $\mathfrak L$2]\label{p5:B3b:prop:rpsi}
\textup{(a)} $\Amp_{\Rb}(c,s,c')=0$ if $s\notin\Rbar$.
\textup{(b)} If $t\in\Rbar$ and $\gamma_0\in\Rb(E^+)\cap\mathcal T(c,t,c\cdot t)$, then $\Amp_{\Rb}(c,t,c')=\delta_{c',c\cdot t}\,\nu\,M_{\gamma_0}$. In
particular $\Amp_{\Rb}(c,1,c')=\delta_{cc'}\nu\,1$.
\end{proposition}
\begin{proof}
(a) is Lemma~\ref{p5:B3b:lem:besselterms}(a). (b) By Lemma~\ref{p5:B3b:lem:besselterms}(c) the terms are $\gamma=\gamma_0u$,
$u\in\sfU_{c\cdot t}(M)$, and $W(\gamma^{-1}y)=W(u^{-1}\gamma_0^{-1}y)=M_{\gamma_0}^*W(y)$. Hence the integrand is
$\beta_c(y)\beta_{c\cdot t}(u^{-1}\gamma_0^{-1}y)W(y)W(y)^*M_{\gamma_0}$; summing over $u$ (Lemma~\ref{p5:B3a:lem:cutoff}(i)) leaves
$\int\beta_cWW^*\,dy\cdot M_{\gamma_0}$, and $\int\beta_cWW^*=\nu\int_{\sfU_\infty\backslash G_\infty}WW^*=\nu\,1$ by
\eqref{p5:B3a:eq:unfoldU} (the integrand is left $\sfU_\infty$-invariant) and \ref{p5:B3a:W2}.
\end{proof}

\begin{definition}[the reduction $\Rbar$ and the representation $r_\psi$]\label{p5:def:rpsi}
$\Rbar$ is the image of $\Rb(\mathbb A_f)\cap K$ in $\sfG$. For $s\in\sfG$ let $r_\psi(s)\in\operatorname{End}(\Hc)$ have the entries
$\langle e_{(c,i)},r_\psi(s)e_{(c',j)}\rangle=\overline{\Amp_\Rb(c,s,c')_{ij}}/\nu$. By Proposition~\ref{p5:B3b:prop:rpsi}, $r_\psi(s)=0$ for
$s\notin\Rbar$, and for $t\in\Rbar$, $r_\psi(t)$ sends $e_{(c\cdot t,j)}$ to $\sum_i\overline{(M_{\gamma_0(c,t)})_{ij}}\,e_{(c,i)}$: a permutation
of the class blocks ($c\mapsto c\cdot t$ is a bijection, with inverse $c'\mapsto c'\cdot t^{-1}$) with unitary blocks.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}]\label{p5:B3b:lem:rpsiunitary}
$r_\psi|_{\Rbar}$ is a unitary representation of $\Rbar$ with $r_\psi(1)=1$, and $\HS{P_s-r_\psi(s)}^2$ is the energy of the terms off
$\Rb$ at $s$: $\HS{P_s-r_\psi(s)}^2=\nu^{-2}\sum_{c,c'}\|\Amp_{G(E^+)\smallsetminus\Rb}(c,s,c')\|^2_{\mathrm{Frob}}$.
\end{lemma}
\begin{proof}
For $t,t'\in\Rbar$, $\gamma_0(c,t)\gamma_0(c\cdot t,t')$ is a Bessel term over $(c,tt',(c\cdot t)\cdot t')$, so $c\cdot(tt')=(c\cdot t)\cdot t'$ and,
by multiplicativity of $M$, the blocks multiply. Unitarity: unitary blocks permuted. The last identity is \eqref{p5:B3a:eq:HAB} with
$\Amp=\Amp_\Rb+\Amp_{G(E^+)\smallsetminus\Rb}$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace equivariance and positive type]\label{p5:B3b:prop:equiv}
For $s\in\sfG$ and $t\in\Rbar$: $P_{st}=P_s\,r_\psi(t)$, $P_{ts}=r_\psi(t)P_s$, and $\rho(t)B=B\,r_\psi(t)$. The function
$\mathcal M(s):=\HS{P_s}^2$ is of positive type on $\sfG$: $\mathcal M(a^{-1}b)=\langle U_a,U_b\rangle_{\mathrm{HS}}$ with
$U_a:=\rho(a)BB^*\rho(a)^{-1}$; in particular $\mathcal M(s)\le\mathcal M(1)$.
\end{proposition}
\begin{proof}
Fix $d$ and choose $\delta\in\Rb(E^+)\cap\mathcal T(d,t^{-1},d')$ (Lemma~\ref{p5:B3b:lem:besselterms}(c)). Right multiplication by $\delta$ is
a bijection $\mathcal T(c,st,d)\to\mathcal T(c,s,d')$ (terms compose), and $W(\delta\gamma'^{-1}y)=M_\delta W(\gamma'^{-1}y)$; also
$\beta_d(\delta\,\cdot)$ is a cutoff for $\delta^{-1}\sfU_d(M)\delta=\sfU_{d'}(M)$ ($\delta$ normalises $\sfU$, and $K(M)$ is normal in $K$).
By Lemma~\ref{p5:B3a:lem:changecut}, $\Amp(c,st,d)=\Amp(c,s,d')M_\delta^*$. On the other side, the column $(d,j)$ of $r_\psi(t)$ has only the
block row $d'$, with entries $\overline{(M_{\delta^{-1}})}=\overline{M_\delta^*}$ (Proposition~\ref{p5:B3b:prop:rpsi}(b) for $\delta^{-1}$). Comparing
entries by \eqref{p5:B3a:eq:HAB} gives $P_{st}=P_sr_\psi(t)$. Taking adjoints ($P_s^*=P_{s^{-1}}$ since $\rho$ is unitary, and
$r_\psi(t)^*=r_\psi(t^{-1})$) gives $P_{ts}=r_\psi(t)P_s$. For the third identity put $\Delta:=\rho(t)B\phi-Br_\psi(t)\phi$; for all $s,\phi'$,
$\langle\rho(s)B\phi',\Delta\rangle=\langle\phi',P_{s^{-1}t}\phi-P_{s^{-1}}r_\psi(t)\phi\rangle=0$, and $\Delta$ lies in the span of the
$\rho(s)B(\Hc)$, so $\Delta=0$. Positive type: $\langle U_a,U_b\rangle=\tr(\rho(a)BB^*\rho(a^{-1}b)BB^*\rho(b)^{-1})=\tr(P_{a^{-1}b}^*P_{a^{-1}b})$, and
Cauchy--Schwarz gives $\mathcal M(s)=\langle U_1,U_s\rangle\le\|U_1\|\|U_s\|=\mathcal M(1)$.
\end{proof}

\smallskip
\noindent\textbf{Reductions at the chosen places.} For a chosen place $w$ (above $p_0$ or $p_1$) and $s\in\sfG$, $s_w\in GL_r(\mathbb F_w)$ is
the component of $s$, acting on the lattice modulo $w$; on the lattice modulo $\bar w$ the same $s$ acts by
$s_w^\natural:=J_w^{-1}(s_w^{\mathsf T})^{-1}J_w$, where $J_w$ is the (symmetric, invertible) Gram matrix of the lattice basis modulo $w$.
The reductions $\bar f_1,\dots,\bar f_n\in\mathbb F_w^r$ of the frame are linearly independent, $\bar f_1$ is isotropic and orthogonal
to all $\bar f_a$ for $J_w$. For $v\in\mathbb F_w^n$ write $\bar fv:=\sum_av_a\bar f_a$.

\begin{definition}[frame vectors and fixers]\label{p5:def:fixer}
A \emph{frame vector} at a chosen place $w$ is a pair $D=(\epsilon,v)$ with $\epsilon\in\{0,1\}$ and $0\ne v\in\mathbb F_w^n$. Its
\emph{stabiliser} is $\mathrm{Stab}(w,D):=\{s\in\sfG:s_w\bar fv=\bar fv\}$ if $\epsilon=0$, and $\{s:s_w^\natural\bar fv=\bar fv\}$ (equivalently
$(s_w^{\mathsf T})^{-1}J_w\bar fv=J_w\bar fv$) if $\epsilon=1$. For a set $\Sigma\subset W_0$ of chosen places above $p_0$ and frame vectors
$D=(D_w)_{w\in W_0}$, the \emph{fixer} is the subgroup $\Fix(\Sigma,D):=\bigcap_{w\in\Sigma}\mathrm{Stab}(w,D_w)$; $\Fix(\varnothing,D)=\sfG$, and
the vectors at $w\notin\Sigma$ play no role. Every fixer contains the reduction of $\Hb(\mathbb A_f)\cap K$.
\end{definition}

\begin{definition}[open elements]\label{p5:def:open}
For $w\in W_0$ and $s\in\sfG$ let $Z_w(s):=(\bar f_a^{\mathsf T}J_ws_w\bar f_b)_{a,b=1}^n$ be the frame Gram matrix modulo $w$ and
$\delta_{w,l}(s)$ its leading principal minor of size $l$. The element $s$ is \emph{open} if there is $w\in W_0$ with $\delta_{w,l}(s)\ne0$ for
$1\le l\le\varrho$ (the minors of size $<n$). $\Open\subset\sfG$ denotes the set of open elements.
\end{definition}

\begin{definition}[scalar cosets]\label{p5:def:scalarcoset}
For an integral finite adele $\zeta\in\Ohat$, an element $s\in\sfG$ lies in the \emph{scalar coset} $\zeta\Rbar$ if there is $t\in\Rbar$ with
$s_w=(\zeta\bmod w)\,t_w$ for every chosen $w$. A set $\Omega\subset\sfG$ \emph{avoids the scalar cosets} if no $s\in\Omega$ lies in $\zeta\Rbar$ for
an integral $\zeta\in E$ with $\zeta\bar\zeta=1$, $\zeta\ne1$.
\end{definition}

\begin{lemma}[\NumberTag{ALG}]\label{p5:B3b:lem:scalarfacts}
\textup{(a)} At most $M^f|\Rbar|$ elements of $\sfG$ lie in some scalar coset $\zeta\Rbar$, $\zeta\in\Ohat$.
\textup{(b)} No open element lies in a scalar coset; in particular $\Open\cap\Rbar=\varnothing$.
\end{lemma}
\begin{proof}
(a) $s=(\zeta\bmod w)_wt$ is determined by $t\in\Rbar$ and the residues of $\zeta$ at the $2f$ chosen places, $\prod_w|\mathbb F_w|=M^f$
choices. (b) Elements of $\Rbar$ fix $\bar f_1$ (they map $f_1=e_1$ to itself), so $s_w\bar f_1=\zeta\bar f_1$ for $s\in\zeta\Rbar$; the
first column of $Z_w(s)$ is $\zeta(\bar f_a^{\mathsf T}J_w\bar f_1)_a=0$, so $\delta_{w,1}(s)=0$ at every $w$ ($\varrho\ge1$).
\end{proof}

\begin{remark}[meeting]\label{p5:B3b:rem:meet}
The meet norm of $s$ is defined in \S\ref{p5:sec:crude} (Definition~\ref{p5:def:meets}), with places $p$ running over the chosen places and
their conjugates; in the present notation the action of $s$ modulo $\bar w$ is $s_w^\natural$. If $s\in\mathrm{Stab}(w,(\epsilon,v))$ then $s$
meets the frame at $w$ (if $\epsilon=0$) or at $\bar w$ (if $\epsilon=1$), since $\bar fv\ne0$ lies in both $\bar F_w$ and its image.
\end{remark}

\subsection{The near-isometry (J1)}\label{p5:B3b:ss:J1}

\begin{theorem}[\NumberTag{AUT}\enspace (J1)]\label{p5:thm:J1}
$\HS{B^*B-1}^2\le b^{-12}\DX$, and consequently $\mathcal M(1)=\HS{B^*B}^2\le2\DX$. The Bessel-subgroup terms give exactly $r_\psi$:
$P_t-r_\psi(t)=(B^*B-1)\,r_\psi(t)$ for $t\in\Rbar$.
\end{theorem}
\begin{proof}
Let $\Omega_1:=\{s\in\sfG:\exists t\in\Rbar,\ s_w=t_w\ \forall w\in W_1\}\supset\Rbar$. Theorem~\ref{p5:thm:nearbessel} of \S\ref{p5:sec:crude}
says that the energy of the terms off $\Rb$ over $\Omega_1$ is at most $b^{-12}\Did$, i.e.\ (Lemma~\ref{p5:B3b:lem:rpsiunitary})
$\sum_{s\in\Omega_1}\HS{P_s-r_\psi(s)}^2\le b^{-12}|\Rbar|\DX$. For $t\in\Rbar$, Proposition~\ref{p5:B3b:prop:equiv} gives
$P_t=P_1r_\psi(t)$, so $P_t-r_\psi(t)=(B^*B-1)r_\psi(t)$, of Hilbert--Schmidt norm $\HS{B^*B-1}$ as $r_\psi(t)$ is unitary. Summing over
$t\in\Rbar$: $|\Rbar|\,\HS{B^*B-1}^2\le b^{-12}|\Rbar|\DX$. Finally $\HS{B^*B}\le\HS{B^*B-1}+\HS1\le(1+b^{-6})\sqrt{\DX}$ and
$(1+b^{-6})^2\le2$.
\end{proof}

\subsection{Bad types (J2)}\label{p5:B3b:ss:J2}
Let $\sfG_i=\prod_{w\in W_i}GL_r(\mathbb F_w)$, so $\sfG=\sfG_0\times\sfG_1$, and let $e_{p_i}\in Z(\C[\sfG_i])$ be the good idempotent above
$p_i$ (Part~III, Definition~\xref{p3:def:e0}): $e_{p_i}=\sum_{c}\bigotimes_{w\in W_i}e_{c_w}$ over the families $c=(c_w)$ of labels of degree $r$ that are all
\emph{allowed} (no root $x\in\mathbb F_w$ with $x^{q_2}=1$) and of which at least one is \emph{primitive}; $e_0=e_{p_0}\otimes e_{p_1}$.
For $x=\sum x(g)g\in\C[\sfG_i]$, $x(1)$ is its coefficient at $1$.

\smallskip\noindent\textbf{Hypothesis (BT)} (proved for the data of Part~II in Proposition~\ref{p5:prop:admissible}, (F9)): for $i=0,1$ and $q=p_i$:
$1<r<q$, $(1+q_2+2r)/q\le1$, $\;f\,(1+q_2+2r)/q+b^{-9}\le b^{-8}/2$, and $18\,r\,(2r\log q+1)\log b\le f$.

\begin{lemma}[\AnalysisTag{REP}\enspace the share of the bad types]\label{p5:B3b:lem:badshare}
Under \textup{(BT)}, $\Re\,(1-e_{p_i})(1)\le b^{-8}/2$ for $i=0,1$.
\end{lemma}
\begin{proof}
Fix $i$, $q=p_i$, $G=GL_r(\mathbb F_q)$, and put $m:=(1-r/q)/q^r$.
\emph{Degrees.} For a label $c$ of degree $r$, $\Xi_c$ is an irreducible character of degree
$\Xi_c(1)=\prod_{j=1}^r(q^j-1)/\prod_{P\mid c}(q^{\deg P}-1)$, the product over the monic irreducible factors of $c$ (Part~III, Proposition~\xref{p3:gf:green:main}(a),(b), from \cite[Theorem~13, p.~439; Lemma~2.7, p.~413; p.~437]{Green1955}; hypotheses: $c$ squarefree with $c(0)\ne0$, which is the definition of a label). Since $e_c=\frac{\Xi_c(1)}{|G|}\sum_g\overline{\Xi_c(g)}g$ (the central idempotent of $\Xi_c$; \cite[\S2.6, Thm.~8, p.~21]{Serre1977}
and loc.\ cit., \S6.3, Exercise~6.4, p.~50),
$e_c(1)=\Xi_c(1)^2/|G|$. With $B_c:=\prod_P(q^{\deg P}-1)\le q^r$ and $|G|=q^{r(r-1)/2}\prod_{j}(q^j-1)$,
$e_c(1)=q^r\prod_j(1-q^{-j})/B_c^2\ge q^{-r}\prod_j(1-q^{-j})\ge m$, using $\prod_j(1-q^{-j})\ge1-\sum_jq^{-j}\ge1-r/q$.
\emph{Allowed polynomials.} A monic polynomial of degree $r$ that is not allowed has a root $0$ or an $x$ with $x^{q_2}=1$, or a square factor;
so there are at most $(1+q_2)q^{r-1}+\sum_{d\ge1}q^{r-d}\le(1+q_2+2)q^{r-1}\le(1+q_2+r)q^{r-1}$ of them (a monic polynomial with a
square factor $P^2$, $\deg P=d\ge1$, is $P^2Q$ with $Q$ monic of degree $r-2d$; summing $q^{d}\cdot q^{r-2d}$ over $d\ge1$ gives
$\le\sum_{d\ge1}q^{r-d}\le2q^{r-1}$). Hence
$\#\{\text{allowed}\}\cdot m\ge(1-\frac{1+q_2+r}q)(1-\frac rq)\ge1-\varepsilon$ with $\varepsilon:=(1+q_2+2r)/q$.
\emph{Primitive polynomials.} There are at least $\varphi(q^r-1)/r$ of them (the minimal polynomials of the generators of
$\mathbb F_{q^r}^\times$). For every $N'\ge2$, $N'/\varphi(N')=\prod_{p\mid N'}\frac p{p-1}\le\prod_{j=1}^{\omega(N')}\frac{j+1}j=\omega(N')+1\le2\log N'+1$
(the $j$-th prime is $\ge j+1$, and $2^{\omega(N')}\le N'$). Hence $q^r\le2(q^r-1)\le A\cdot\#\{\text{primitive}\}$ with $A:=2r(2r\log q+1)$, and
$\#\{\text{not primitive}\}\cdot m\le1-\#\{\text{primitive}\}/q^r\le1-1/A\le e^{-1/A}$.
\emph{Good families.} The coefficient at $1$ of $\bigotimes_we_{c_w}$ is $\prod_we_{c_w}(1)\ge m^f$, and a family of allowed labels none of which
is primitive is not good, while a family of allowed labels with a primitive member is good. So
\[
\Re\sum_{c\ \mathrm{good}}\Bigl(\bigotimes_we_{c_w}\Bigr)(1)\ge m^f\bigl(\#\{\text{allowed}\}^f-\#\{\text{not primitive}\}^f\bigr)\ge(1-\varepsilon)^f-e^{-f/A}
\ge1-f\varepsilon-e^{-f/A}.
\]
By (BT), $f/A\ge9\log b$, so $\Re(1-e_{p_i})(1)\le f\varepsilon+b^{-9}\le b^{-8}/2$.
\end{proof}

\smallskip\noindent\textbf{The reduced Bessel character.} Let $\bar\sfU$ be the reduction in $\sfG$ of $\sfU(\mathbb A_f)\cap K$, and
$\tilde\psi\colon\sfG\to\C$ the function equal to $\psi_{\sfU,f}(k)$ at the reduction of $k\in\sfU(\mathbb A_f)\cap K$ (well defined, since
$\psi_{\sfU,f}$ is trivial on $\sfU(\mathbb A_f)\cap K(M)$) and $0$ off $\bar\sfU$. Let $\tilde\psi^\natural(s):=|\sfG|^{-1}\sum_{g}\tilde\psi(gsg^{-1})$ be its
average over conjugates.

\begin{lemma}[\AnalysisTag{REP}\enspace trace of $r_\psi$ on one prime]\label{p5:B3b:lem:trace}
Let $i\in\{0,1\}$ and $t\in\sfG_i\subset\sfG$ (trivial above the other prime). Then $\tr r_\psi(t)=\DX\,\tilde\psi(t)$.
\end{lemma}
\begin{proof}
By Definition~\ref{p5:def:rpsi}, $\tr r_\psi(t)=\nu^{-1}\sum_{c,i'}\overline{\Amp_\Rb(c,t,c)_{i'i'}}$. If $t$ is the reduction of an integral
$k\in\sfU(\mathbb A_f)\cap K$, then, as in Proposition~\ref{p5:B3b:prop:equiv} (with a unipotent $\delta$), $\Amp_\Rb(c,t^{-1},c)$ is
$\psi_{\sfU,f}(k)$ times $\Amp_\Rb(c,1,c)=\nu1$; with $\Amp_\Rb(c,t,c)=\Amp_\Rb(c,t^{-1},c)^*$ this gives $\DX\tilde\psi(t)$. Otherwise every
Bessel term $\gamma=u\eta$ over $(c,t,c)$ would have $h_c^{-1}\gamma h_c$ reducing to $1$ above the other prime; by the freeness of the
level at \emph{one} prime --- an element of $\Hb(E^+)$ conjugate into $K$ and $\equiv1$ at the $f$ places above one $p_j$ is $1$; Part~III's
neatness lemma (\xref{p3:lem:neatlevel}) is stated for the principal level (congruence at both primes), but the argument needs only one
place $w$ above $p_j$: such an element $\eta$ lies in the discrete group $\Hb(E^+)$ and in a compact group, so it has finite order; an
eigenvalue $\zeta$ of $\eta$ is a root of unity in an extension of $E$ of degree $\le k$ and satisfies $\zeta\equiv1$ modulo a prime $\mathfrak P$
above $w$; if $\zeta\ne1$, then $\zeta-1$ is a non-unit only if the order of $\zeta$ is a power of the residue characteristic $p_j$, which
forces $[E(\zeta):\Q]\ge p_j-1>2fk$ ($p_j\ge b^{10}$), a contradiction; so all eigenvalues are $1$, and $\eta$, of finite order and
unipotent, is $1$ (this is Minkowski's argument for torsion-free congruence subgroups \cite{Minkowski1887}, used here at
one place only) --- its $\Hb$-part is $1$, so $h_c^{-1}\gamma h_c$ is unipotent and $t\in\bar\sfU$, a contradiction; so all blocks vanish.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace the Bessel character is nearly orthogonal to class functions]\label{p5:B3b:lem:charmass}
The Bessel character satisfies the following square-sum bound:
\[
\sum_{s\in\sfG}|\tilde\psi^\natural(s)|^2\le2.
\]
\end{lemma}
\begin{proof}[Reduction]
Let $T$ be the set of chosen places and their conjugates, $G_T:=\prod_{w\in T}G(E^+_w)$ (a product of $GL_r$ over the completions), $K_T$ its
integral points with Haar measure $dy$, $K_T(M)$ the principal congruence subgroup, and $\chi_M$ the function on $G_T$ equal to
$\psi_{\sfU,f}(u)$ on $uK_T(M)$, $u\in\sfU(E^+_T)$, and $0$ off $\sfU(E^+_T)K_T(M)$. Put $\mathfrak a(x):=\int_{K_T}\chi_M(yxy^{-1})\,dy$.
For $l\in K$ with reduction $s$, translating $y$ by lifts of all elements of $\sfG$ (reduction $K\to\sfG$ is onto by (F6)) gives
$\mathfrak a(l_T)=\vol(K_T)\,\tilde\psi^\natural(s)$. The function $\mathfrak a$ is constant on the cosets $l_TK_T(M)$, which are disjoint for
distinct $s$; hence $\vol(K_T(M))\vol(K_T)^2\sum_s|\tilde\psi^\natural(s)|^2\le\int_{G_T}|\mathfrak a|^2$. It therefore suffices that
\begin{equation}\label{p5:B3b:eq:massint}
\int_{G_T}|\mathfrak a(x)|^2\,dx\le\vol(K_T)\vol(K_T(M))\bigl(\vol(K_T)+2^{-n}\bigr)\quad\text{and}\quad2^{-n}\le\vol(K_T)
\end{equation}
for the Haar measure of the finite sieve system of \S\ref{p5:sec:tower} at $T$.
\end{proof}
\begin{proof}[Proof of \eqref{p5:B3b:eq:massint}]
The estimate is Lemma~\ref{p5:lem:massintegral}(a), once the objects are identified; we check the identification.

\emph{The places.} $M=p_0p_1$, and by Part~III, Lemma~\xref{p3:lem:chosen} (and its proof), $p_i$ splits as $\mathfrak p_i\bar{\mathfrak p}_i$ in
the imaginary quadratic subfield, the chosen places are the places of $E$ above $\mathfrak p_0$ and $\mathfrak p_1$, and their conjugates are
those above $\bar{\mathfrak p}_0$ and $\bar{\mathfrak p}_1$. So $T$ (the chosen places and their
conjugates) is the set of all places of $E$ above $M$; it is the set $\Sfin_0$ of Lemma~\ref{p5:lem:massintegral}, it is finite and stable
under conjugation, and $M^{-1}$ is integral at every finite place outside $T$, as required of $\Sfin$ in \S\ref{p5:sec:tower}. The places
$v$ of $E^+$ below $T$ split ($v=w\bar w$), and $G_T=\prod_vG(E^+_v)=G(A_T)$ with $A_T=\prod_{w\in T}E_w$ (each factor
$G(E^+_v)\cong GL_r(E_w)$); $K_T=K_{\Sfin_0}$ is its subgroup of integral points (in the basis of $\mathfrak M^\flat_0$) and
$K_T(M)=K_{\Sfin_0}(M)=\{x\in K_T:M^{-1}(x-1)\text{ integral}\}$.

\emph{The character.} For $u\in\sfU(E^+_T)=\sfU(A_T)$, read as an element of $\sfU(\mathbb A_f)$ with components $1$ outside $T$,
\S\ref{p5:sec:crude}, \ref{p5:B3d:U1}, gives $\psi_{\sfU,f}(u)=\psi_f\bigl(-(M\varpi)^{-1}\sigma(u)\bigr)$ with $\sigma(u)$ extended by $0$ outside
$T$, i.e.\ $\psi_{\sfU,f}(u)=\psi_T(M^{-1}\sigma(u))$ with $\psi_T(x)=\psi_f(-\varpi^{-1}\iota_T(x))$, the character $\psi_\Sfin$ of
\S\ref{p5:sec:tower} for $\Sfin=T$. The simple-root sum $\sigma(u)$ is the same in the frame basis and in the basis of $\mathfrak M^\flat_0$
used in \S\ref{p5:sec:tower} (the change of basis is internal to $\langle x_{k_0},z\rangle$ and does not change the coefficients along the
$e_a$; proof of Lemma~\ref{p5:B3ef:lem:char}(a)). Hence $\chi_M(u\gamma)=\psi_T(M^{-1}\sigma(u))$ for $u\in\sfU(A_T)$, $\gamma\in K_T(M)$, and
$\chi_M=0$ off $\sfU(A_T)K_T(M)$: $\chi_M$ is the function $\chi$ of \S\ref{p5:B2b:ss:finite} for $\Sfin=T$.

\emph{The measure.} The Haar measure of the finite sieve system at $T$ is $dy=\pVtwgm_{\Sfin_0}$. With it, $\mathfrak a$ is the function
$a$ of Lemma~\ref{p5:lem:massintegral}, $\int_{G_T}|\mathfrak a|^2dx=\pVtwkap(K)$, $\vol(K_T)=\pVtwgm(K)$ and $\vol(K_T(M))=\pVtwgm(K(M))$.

Lemma~\ref{p5:lem:massintegral}(a) now reads $\int_{G_T}|\mathfrak a|^2\le\vol(K_T)\vol(K_T(M))(\vol(K_T)+2^{-n})$ and $2^{-n}\le\vol(K_T)$, which
is \eqref{p5:B3b:eq:massint}. Its proof uses Lemma~\ref{p5:B2b:lem:upper} with $Z=K$, $Q=2$, $t=n$ (hence (E4) of
Theorem~\ref{p5:B2b:thm:engine}) and Proposition~\ref{p5:B2b:prop:volK}; this lemma adds no further input.
 \end{proof}

\begin{theorem}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace (J2)]\label{p5:thm:J2}
Under \textup{(BT)}: \textup{(i)} $\Re(1-e_{p_i})(1)\le b^{-8}/2$ for $i=0,1$; \textup{(ii)} $\HS{(1-\rho(e_0))B}^2\le4b^{-4}\DX$;
\textup{(iii)} $\HS{\rho(e_0)B\,p_U}^2\ge\dim U-5b^{-4}\DX$ for every subspace $U\subset\Hc$, $p_U$ the orthogonal projection on $U$.
\end{theorem}
\begin{proof}
(i) is Lemma~\ref{p5:B3b:lem:badshare}.
\emph{One prime.} Let $x\in Z(\C[\sfG_i])$ be a central idempotent with $\Re x(1)\le b^{-8}/2$ (we take $x=1-e_{p_i}$), and let $\rho(x)$ act
through $\sfG_i\subset\sfG$; it is an orthogonal projection ($x$ is self-adjoint because $|\sfG_i|x$ is a sum of characters, and $\rho$ is
unitary). Then $\HS{\rho(x)B}^2=\tr(B^*\rho(x)B)=\sum_{t\in\sfG_i}x(t)\tr P_t=\sum_tx(t)\tr r_\psi(t)+\tr P'_x$, with
$P'_x:=\sum_tx(t)(P_t-r_\psi(t))$.
\emph{The remainder.} Let $\Omega$ be the set of $s$ that agree with an element of $\Rbar$ at all places above the other prime $p_{1-i}$, and
$f(s):=P_s-r_\psi(s)$ for $s\in\Omega$, $f(s):=0$ otherwise, a function on $\sfG$ with values in the Hilbert space $\operatorname{End}(\Hc)$. Right
convolution by $x$, $f\mapsto\sum_tx(t)f(\cdot\,t)$, is an orthogonal projection on $\ell^2(\sfG;\operatorname{End}\Hc)$, hence a contraction. For
$s\in\Rbar$ and $t\in\sfG_i$, $st\in\Omega$, and $\sum_tx(t)f(st)=r_\psi(s)P'_x$ by Proposition~\ref{p5:B3b:prop:equiv} and the
multiplicativity of $r_\psi$, which has the norm of $P'_x$. Hence $|\Rbar|\HS{P'_x}^2\le\sum_s\HS{f(s)}^2=\sum_{s\in\Omega}\HS{P_s-r_\psi(s)}^2\le
b^{-12}|\Rbar|\DX$ by Theorem~\ref{p5:thm:nearbessel}. So $|\tr P'_x|\le\sqrt{\DX}\HS{P'_x}\le b^{-6}\DX$.
\emph{The main part.} By Lemma~\ref{p5:B3b:lem:trace}, $\sum_tx(t)\tr r_\psi(t)=\DX\sum_tx(t)\tilde\psi(t)=\DX\sum_tx(t)\tilde\psi^\natural(t)$ (the second
step because $x$ is a class function). For a central idempotent $\sum_t|x(t)|^2=x(1)$ (compare the coefficients at $1$ in $x^2=x$, using
$x(t^{-1})=\overline{x(t)}$). By Cauchy--Schwarz and Lemma~\ref{p5:B3b:lem:charmass},
$|\sum_tx(t)\tilde\psi^\natural(t)|\le(b^{-8}/2)^{1/2}\cdot2^{1/2}=b^{-4}$. Hence $\HS{\rho(1-e_{p_i})B}^2\le(b^{-4}+b^{-6})\DX\le2b^{-4}\DX$.
\emph{Both primes.} $1-\rho(e_0)=(1-\rho(e_{p_0}))+\rho(e_{p_0})(1-\rho(e_{p_1}))$, an orthogonal decomposition since $\rho(e_{p_0})$ is an orthogonal
projection commuting with $\rho(e_{p_1})$; so $\HS{(1-\rho(e_0))B}^2\le\HS{(1-\rho(e_{p_0}))B}^2+\HS{(1-\rho(e_{p_1}))B}^2\le4b^{-4}\DX$, which is (ii).
(iii) By Theorem~\ref{p5:thm:J1} and Lemma~\ref{p5:lem:nearisom} (with $\varepsilon=b^{-6}\le b^{-4}$), $\HS{Bp_U}^2\ge\dim U-b^{-4}\DX$. Since
$\rho(e_0)$ is an orthogonal projection, $\HS{\rho(e_0)Bp_U}^2=\HS{Bp_U}^2-\HS{(1-\rho(e_0))Bp_U}^2\ge\dim U-b^{-4}\DX-4b^{-4}\DX$ (this is
Lemma~\ref{p5:lem:projcomp}).
\end{proof}
\providecommand{\pVcrLink}{\mathfrak L}            %
\providecommand{\pVcrE}{\mathscr E}                 %
\providecommand{\pVcrL}{\mathscr L}                 %
\providecommand{\pVcrmn}{\operatorname{mn}}         %
\providecommand{\pVcrth}{\vartheta}                 %
\providecommand{\pVcrX}{\Xi}                        %
\providecommand{\pVcrNR}{\operatorname{NR}}         %
\providecommand{\pVcrdisc}{\operatorname{disc}}     %
\providecommand{\pVcrcl}{\operatorname{cl}}         %
\providecommand{\pVcrG}{\mathfrak G}                %
\providecommand{\pVcrell}{\ell}                     %
\providecommand{\pVcrn}{\mathfrak n}                %

\section{Bounding off-Bessel terms in the second moment}\label{p5:sec:crude}

\subsection{What this section does}\label{p5:B3d:ss:intro}
By the unfolding of \S\ref{p5:sec:unfolding} (Proposition~\ref{p5:prop:unfold}) the operators $B^*\rho(s)B$ have the blocks
$\Amp(c,s,c')/\nu$, and an amplitude sum is a sum over the rational points $\gamma\in G(E^+)$ that lie over the block
$(c,s,c')$. The terms in the Bessel subgroup $\Rb$ give the identity part $r_\psi(s)$ exactly (\S\ref{p5:sec:unfolding}). This
section treats \emph{all other terms}. It proves three statements, used in \S\ref{p5:sec:unfolding} and \S\ref{p5:sec:positive}:
\begin{itemize}
\item Theorem~\ref{p5:thm:sqexp} (\emph{square expansion}): over a set $\Omega\subset\sfG$ that avoids the scalar cosets of
$\Rbar$, the energy of the terms off $\Rb$ is, up to an additive error $b^{-15}\sqrt{\Did}$ in its square root, the
\emph{link energy}: the sum of the squares of the partial amplitude sums of the terms with $\Tdisc(\gamma)\ne0$ grouped by
their link. Cross terms between different links, all terms with $\Tdisc=0$, and the difference between the Bessel
functions and their cuts are negligible.
\item Theorem~\ref{p5:thm:nearbessel}: near the Bessel subgroup (on $\{s:\ s_i\in(\Rbar)_i\}$) the energy of the terms off
$\Rb$ is at most $b^{-12}\Did$. This is the input for (J1) and (J2).
\item Theorem~\ref{p5:thm:meet}: if every $s\in\Omega$ \emph{meets} the frame modulo places of total norm $\ge z$, the link
energy is at most $(b^{2f}/z)^k\Dmain\nu^2$. This is the crude bound used for the scalar cosets and for the non-open
elements in \S\ref{p5:sec:positive}.
\end{itemize}
The main term, which is the link energy over the \emph{open} elements, is computed in \S\ref{p5:sec:mainterm}; that section
uses the definitions \ref{p5:def:termdisc}--\ref{p5:def:linkenergy} below.

\emph{Why it is needed.} The second moment (J3a) must have leading constant $1+O(b^{-4})$. All of that constant comes from
the same-link part over open elements (\S\ref{p5:sec:mainterm}). Everything treated here must be an error, and it must be
an error also in absolute terms for (J1). No constant of this section is sharp. We are free to lose $b^{O(1)}$ per
coordinate of $X_0$ and per place, and $b^{O(n^9)}$ per place, because $k\ge1000(2\varrho+2)^9$ (F1) turns such losses
into powers of $\pVcrth:=b^{kf/4}$.

\emph{Mechanism.} This section serves \textbf{amplification}: it shows that the Poincaré translates are nearly orthogonal
except for the structured (same-link) part that produces the main term.

\emph{What it depends on.} The objects of Part~III recalled in \S\ref{p5:ss:notation}; the unfolding identities of
\S\ref{p5:sec:unfolding} (listed in \S\ref{p5:B3d:ss:inputs}); four properties of the Bessel systems of \S\ref{p5:sec:bessel};
the standing inequalities (F1)--(F6) of \S\ref{p5:ss:admissible}, and (F7) only through one crude consequence. It uses no
result of \S\S\ref{p5:sec:tower}, \ref{p5:sec:mainterm}, \ref{p5:sec:positive}.

\emph{Main idea.} Three algebraic facts and one analytic estimate. (a) A term whose finite unipotent characters disagree
contributes nothing (a twisted integral over a unipotent quotient vanishes; this is the analogue of the vanishing of
Kloosterman sums on Bruhat cells whose characters are incompatible for Poincaré series on $GL(n)$, \cite[Prop.~1.3, p.~172, and
Remark~2, p.~174]{Friedberg1987}, and of the decomposition into orbital integrals over Bessel double cosets in \cite[\S4.2,
pp.~31--34]{Liu2014}; for the Bessel subgroup of $U(Y_0)$ and finite-adelic characters it is proved in
Lemma~\ref{p5:B3d:lem:disagree}). (b) For a term whose characters agree,
vectors common to the two flags $f$ and $\gamma f$ \emph{climb}: a common vector with leading coefficients $(\mu,\mu')$ at
one index produces one at every higher index. Hence a term with agreeing characters that fixes the isotropic span $A$ lies
in a scalar multiple of $\Rb$; a term with $\Tdisc=0$ has a well defined \emph{cell rank}. (c) The link of a term is the graph
of an isometry of a positive definite space of dimension $k+1$; two terms over one block whose links differ are congruent
modulo $M$ but not equal, and a Liouville inequality turns this congruence into a gain $(M/2)^{-f}$ per unit of link
corank. (d) The \emph{size} of a block is bounded by a weighted Schur test (the test goes back to
Schur \cite{Schur1911}; here the weights are the volume ratios of Lemma~\ref{p5:B3d:lem:cs}) (and, on the open cell, by Schur's bound for the
Bessel functions), and pairs are \emph{counted} through the lattice that two terms share in $X_0$. Size $\times$ gain
$\times$ count is the whole estimate; the small parameter is $(b^{O(1)}/M)^{kf}$ against $\Dmain/\Did\le(M/b^6)^{kf}$.

\emph{Status.} The definitions, the structural lemmas (\S\S\ref{p5:B3d:ss:defs}--\ref{p5:B3d:ss:structure}),
the three theorems and the assembly (\S\ref{p5:B3d:ss:assembly}) are proved in full from three propositions:
the size of a block (Proposition~\ref{p5:B3d:prop:size}), the gain (Proposition~\ref{p5:B3d:prop:gain}) and the count
(Proposition~\ref{p5:B3d:prop:count}). These are lossy counting and integration lemmas; they are proved here,
including the item (MV) of Lemma~\ref{p5:gf:oc-mv}, a mean-value inequality for the Gram map of
the type of Siegel's computations (not stated in the sources checked), proved by an explicit Jacobian computation inside the proof of
Proposition~\ref{p5:B3d:prop:opencell}.

\subsection{Conventions and inputs}\label{p5:B3d:ss:inputs}
Notation is that of \S\ref{p5:ss:notation}. In particular $E$ is the CM field with $f$ complex places, $n=\varrho+1$, the frame is
$f=(f_1,\dots,f_n)=(e_1,\dots,e_\varrho,z)$, $A=\langle e_1,\dots,e_\varrho\rangle$, $A^+=A+Ez$, and $h$ is the hermitian form on
$Y_0$; $h$ is linear in the second variable. For $x\in E^n$ we write $fx=\sum_b x_bf_b$. All vectors $e_a$ are isotropic,
$h(e_a,e_b)=0=h(e_a,z)$, $h(z,z)=-N$, and $A^\perp/A\cong X_0\perp Ez$. A \emph{term} is an element $\gamma\in G(E^+)$; for
classes $c,c'$ and $s\in\sfG$ the set of terms \emph{over the block} $(c,s,c')$ is
\[
\pVcrX(c,s,c')=\{\gamma\in G(E^+):\ h_c^{-1}\gamma h_{c'}\in K\ \text{and its reduction is } s\}.
\]
A term over $(c,c')$ determines $s$. The \emph{amplitude} of $\gamma$ (for the classes $c,c'$) is
\[
a_{c,c'}(\gamma)=\int_{G_\infty}\beta_c(y)\beta_{c'}(\gamma^{-1}y)\,K_\gamma(y)\,dy\in\C^{\Jc\times\Jc},\qquad
K_\gamma(y)=W(y)\otimes\overline{W(\gamma^{-1}y)},
\]
and $a^\flat_{c,c'}(\gamma)$, $K^\flat_\gamma$ are the same with $\Wb$ in place of $W$. For a set $\mathcal T$ of terms,
$\Amp_{\mathcal T}(c,s,c')=\sum_{\gamma\in\mathcal T\cap\pVcrX(c,s,c')}a_{c,c'}(\gamma)$ and
$\Amp^\flat_{\mathcal T}(c,s,c')$ likewise. Norms of elements of $\C^{\Jc\times\Jc}$ are Frobenius norms. A set
$\mathcal T$ of terms is \emph{stable} if $u^{-1}\gamma u'\in\mathcal T\iff\gamma\in\mathcal T$ for all $u,u'\in\sfU(E^+)$.

\begin{definition}[energies]\label{p5:B3d:def:energy}
For a family $\mathcal B=(\mathcal B(c,s,c'))$ of vectors in a normed space and $\Omega\subset\sfG$,
$\pVcrE[\mathcal B;\Omega]=\nu^{-2}\sum_{c,c'\in\Cl}\sum_{s\in\Omega}\|\mathcal B(c,s,c')\|^2$. The \emph{energy} of
$(\mathcal T,\Omega)$ is $\pVcrE(\mathcal T,\Omega)=\pVcrE[\Amp_{\mathcal T};\Omega]$ (full Bessel functions; this is the
energy of \S\ref{p5:ss:notation}); the \emph{cut energy} is $\pVcrE^\flat(\mathcal T,\Omega)=\pVcrE[\Amp^\flat_{\mathcal
T};\Omega]$.
\end{definition}
By Minkowski's inequality in $\ell^2$, $\sqrt{\pVcrE[\mathcal B+\mathcal B';\Omega]}\le\sqrt{\pVcrE[\mathcal B;\Omega]}+
\sqrt{\pVcrE[\mathcal B';\Omega]}$. For $\mathcal T$ = all terms, $\pVcrE(\mathcal T,\Omega)=\sum_{s\in\Omega}\HS{B^*\rho(s)B}^2$
(Proposition~\ref{p5:prop:unfold}).

\smallskip\noindent\textbf{Inputs from \S\ref{p5:sec:unfolding} (unfolding).} We use the following facts about the cutoffs
$\beta_c$ and the amplitude sums; they belong to the unfolding and are stated there.
\begin{enumerate}[label=(U\arabic*),wide]
\item\label{p5:B3d:U1} Let $\sfU_c=\sfU_c(M)=\{u\in\sfU(E^+):\ h_c^{-1}uh_c\in K(M)\}$ and $\sfU^0_c\subset\sfU_c$ the subgroup of
elements fixing every frame vector. Then $\sum_{u\in\sfU_c}\beta_c(uy)=1$ for all $y\in G_\infty$; $\beta_c=\beta^0_c\cdot
\mathbf 1_{\mathrm{red}}$ with $\sum_{u\in\sfU^0_c}\beta^0_c(uy)=1$, where $\mathbf 1_{\mathrm{red}}$ is the indicator of the
\emph{reduced points} (the $y$ whose Gram--Schmidt triangle of the frame lies in a fixed set of representatives modulo
$M\mathcal O_E$); and $W(uy)=W(y)$ for $u\in\sfU_c$. More generally $W_v(uy)=\psi_{\sfU,v}(u)W_v(y)$ for $u\in\sfU(E^+_v)$,
and $\psi_{\sfU,\infty}(u)\psi_{\sfU,f}(u)=1$ for $u\in\sfU(E^+)$, where $\psi_{\sfU}=\psi_{\sfU,\infty}\psi_{\sfU,f}$ is
the generic character (Part~III, Definition~\xref{p3:def:bessel}). Explicitly $\psi_{\sfU,f}(u)=\psi_f(c_0\,\sigma(u))$ with
$c_0=-(M\varpi)^{-1}$ (\S\ref{p5:B0:ss:objects}) and $\psi_f$ the standard character of $\mathbb A_{E,f}$, where $\sigma(u)$ is the sum of the coefficients of $f_{b}$ in $uf_{b+1}$,
$1\le b<n$ (the ``simple root sum''). $\psi_{\sfU,f}$ is invariant under conjugation by $\Hb(\mathbb A_f)$ and trivial on
$\sfU(\mathbb A_f)\cap h_cK(M)h_c^{-1}$ (Part~III, Lemma~\xref{p3:lem:psiUconductor}, proved there).
\item\label{p5:B3d:U2} (absolute convergence) For every set $\mathcal T$ and every block, $\sum_{\gamma}\int\beta_c(y)\beta_{c'}
(\gamma^{-1}y)\|K_\gamma(y)\|\,dy<\infty$, and the same for $K^\flat$.
\item\label{p5:B3d:U3} (cut tail) For every set $\mathcal T$, every class $c$ and every $s$,
\[
\sum_{c'\in\Cl}\ \sum_{\gamma\in\mathcal T\cap\pVcrX(c,s,c')}\int_{G_\infty}\beta_c(y)\beta_{c'}(\gamma^{-1}y)\,\|K_\gamma(y)-K^\flat_\gamma(y)\|\,dy
\ \le\ \tfrac12\,\nu\, b^{-k^3f}.
\]
More generally the same bound holds with $\beta_c(y)\beta_{c'}(\gamma^{-1}y)$ replaced by any weight with orbit sums $1$ as in
Lemma~\ref{p5:B3d:lem:weight}.
\item\label{p5:B3d:U4} (moving a block) For a stable $\mathcal T$ and $u,u'\in\sfU(\mathbb A_f)\cap K$ with reductions $\bar u,\bar u'$,
$\Amp_{\mathcal T}(c,\bar us\bar u'^{-1},c')=\psi_{\sfU,f}(u)^{-1}\psi_{\sfU,f}(u')\Amp_{\mathcal T}(c,s,c')$, and the same for
$\Amp^\flat$.
\end{enumerate}
\noindent\emph{Where these are proved.} (U1) is Lemma~\ref{p5:B3a:lem:cutoff} with \ref{p5:B3a:W1} and Lemma~\ref{p5:B3a:lem:series}(b);
(U2) is Proposition~\ref{p5:B3a:prop:conv}; (U3) is Lemma~\ref{p5:lem:cuttail}; (U4) is Lemma~\ref{p5:lem:moveblock}
(all in \S\ref{p5:sec:unfolding}).

\smallskip\noindent\textbf{Fields of the Bessel systems used.} Of Definition~\ref{p5:def:besselsystem} we use: (W1) the
transformation law $W_v(uhy)=\psi_{\sfU,v}(u)\tau_v(h)W_v(y)$ for $W_v$ and $\Wb_v$; (W2) $\int_{\sfU\backslash
G_1}\|\Wb_v\|^2\le|I_v|$; (W3) $\Wb_v(y)=0$ unless the \emph{Bessel length} $\pVcrell(y)=\inf_{r\in\Rb(E^+_v)}(\|ry\|+1)$ is at most
$b^{6n+2}$; (W4) the cut-pair properties ($\Wb_v=W_v$ where $\pVcrell\le b^{6n+2}/2$, $\|W_v-\Wb_v\|^2_{L^2}\le b^{-2r^3f}|I_v|$, a
common decay majorant), which enter only through (U3); (W5) Schur's bound with derivatives, with the constant $|I_v|/d_{\lambda_v}$,
which enters only through the open-cell bound (Proposition~\ref{p5:B3d:prop:opencell}). We also use $|\Jc|\le b^{2kf}$ (F6).

\smallskip\noindent\textbf{Units.} Throughout,
\[
\pVcrth=b^{kf/4},\qquad \pVcrn=|\Rbar|\,|\Cl|\,N^{-kf},\qquad \Did=|\Rbar|\,|\Cl|\,|\Jc|,
\]
so that $\Did/\pVcrn=|\Jc|N^{kf}$, $\pVcrth^4=b^{kf}$, and by (F5) $\pVcrth^{44}\Did\le\Dmain\le(M/b^6)^{kf}\Did$. By (F1), (F2),
$kf\ge40$ and $n^3+1\le b^4\le\pVcrth$.

\subsection{Frames, term discriminant and link}\label{p5:B3d:ss:defs}

\begin{definition}[frame products and term discriminant]\label{p5:def:termdisc}
For a term $\gamma$ let $$Z(\gamma)=(h(f_a,\gamma f_b))_{1\le a,b\le n}\in M_n(E)$$
be the matrix of \emph{frame products},
and
$\delta_l(\gamma)$ its leading principal minor of order $l$ ($\delta_0=1$). The \emph{term discriminant} is
\[
\Tdisc(\gamma)=\delta_n(\gamma)\overline{\delta_n(\gamma)}-N^2\,\delta_{n-1}(\gamma)\overline{\delta_{n-1}(\gamma)}\ \in E^+ .
\]
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace norm identity]\label{p5:B3d:lem:normid}
Let $y=\operatorname{adj}(Z(\gamma))\,\epsilon_n$ be the last column of the adjugate and $t=\gamma f y$. Then $t\perp A$, $t$ has
no component along $e^*_1,\dots,e^*_\varrho$, and $N\,h(t_0,t_0)=\Tdisc(\gamma)$, where $t_0$ is the $X_0$-component of $t$.
Consequently $\Tdisc(\gamma)$ is totally nonnegative, and $\Tdisc(\gamma)=0$ if and only if $A^+\cap\gamma A^+\ne0$. If
$\Tdisc(\gamma)\ne0$ then $\delta_n(\gamma)\ne0$.
\end{lemma}
\begin{proof}
$Z(\gamma)y=\delta_n\epsilon_n$, i.e.\ $h(f_a,t)=0$ for $a<n$ and $h(z,t)=\delta_n$. The first relations say $t\perp A$, so $t$ has no
$e^*$-component; write $t=a+t_0+\lambda z$ with $a\in A$, $t_0\in X_0$. Then $-N\lambda=h(z,t)=\delta_n$. Since $\gamma$ is an
isometry and $fy$ has the $z$-coordinate $y_n=\delta_{n-1}$ (the $(n,n)$ cofactor),
$h(t_0,t_0)-N|\lambda|^2=h(t,t)=h(fy,fy)=-N|\delta_{n-1}|^2$. Multiplying by $N$ gives $N h(t_0,t_0)=|\delta_n|^2-N^2|\delta_{n-1}|^2$.
As $X_0$ is totally positive definite, $\Tdisc$ is totally $\ge0$. If $\Tdisc=0$ then $t_0=0$ and $t\in A+Ez=A^+$. If $t\ne0$ it is a
common vector. If $t=0$ then $y=0$ ($\gamma f$ is independent), so $\delta_{n-1}=0$ and $\Tdisc=|\delta_n|^2=0$; then some $y'\ne0$ has
$Z(\gamma)y'=0$, i.e.\ $t'=\gamma fy'\perp A^+$; as above $t'=a'+t'_0$ with $h(t'_0,t'_0)=-N|y'_n|^2\le0$, so $t'_0=0$ and $t'\in A$ is a
nonzero common vector. If $\delta_n=0$ then $\Tdisc=-N^2|\delta_{n-1}|^2$ is totally $\le0$, hence $\Tdisc=0$; this proves the last
claim. Conversely, let $v=fx=\gamma fy\ne0$ and suppose $\Tdisc\ne0$, so that $Z(\gamma)$ is invertible. Then
$Z(\gamma)y=(h(f_a,fx))_a=(0,\dots,0,-Nx_n)$, so $y=-Nx_n\delta_n^{-1}\operatorname{adj}(Z(\gamma))\epsilon_n$; $x_n\ne0$ because
$y\ne0$, and $t=\gamma f\operatorname{adj}(Z(\gamma))\epsilon_n=-\delta_nv/(Nx_n)\in A^+$ has $t_0=0$, whence $\Tdisc=Nh(t_0,t_0)=0$, a
contradiction.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace invariance]\label{p5:B3d:lem:invariance}
For $u,u'\in\sfU(E^+)$, $Z(u^{-1}\gamma u')=U^*Z(\gamma)U'$ with $U,U'$ upper unitriangular. Hence the leading minors and
$\Tdisc$ are unchanged, and the sets $\{\Tdisc=0\}$, $\{\Tdisc\ne0\}$ are stable.
\end{lemma}
\begin{proof}
$u\in\sfU$ preserves the flag $\langle f_1\rangle\subset\langle f_1,f_2\rangle\subset\dots$ and acts trivially on its graded
pieces: $uf_b\in f_b+\langle f_1,\dots,f_{b-1}\rangle$ (for $b=n$ because $\sfU$ acts trivially on $A^\perp/A$). Hence
$h(f_a,u^{-1}\gamma u'f_b)=h(uf_a,\gamma u'f_b)$ is $Z(\gamma)$ multiplied by unitriangular matrices on both sides.
\end{proof}

\begin{definition}[link]\label{p5:def:link}
The \emph{link} of a term $\gamma$ is the subspace
\[
\pVcrLink(\gamma)=\bigl\{([t],[\gamma^{-1}t]):\ t\in A^\perp\cap(\gamma A)^\perp\bigr\}\subset(A^\perp/A)^2=(X_0\perp Ez)^2,
\]
where $[\cdot]$ is the class modulo $A$. Let $z^+$ be a vector of norm $+N$ and $P=X_0\perp Ez^+$ (positive definite). The
\emph{exchange} map $(x+\lambda z,\,x'+\lambda'z)\mapsto(x+\lambda'z^+,\,x'+\lambda z^+)$ ($x,x'\in X_0$) carries $\pVcrLink(\gamma)$ to
a subspace of $P\times P$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace the link is the graph of an isometry]\label{p5:B3d:lem:linkgraph}
$\dim\pVcrLink(\gamma)=k+1$, and the exchanged link is the graph of an isometry $\Upsilon_\gamma$ of $P$. For $u,u'\in\sfU(E^+)$,
$\pVcrLink(u^{-1}\gamma u')=\pVcrLink(\gamma)$. In particular the link and $\Tdisc$ are constant on double cosets
$\sfU(E^+)\gamma\sfU(E^+)$.
\end{lemma}
\begin{proof}
$t\perp A$ means that the $e^*$-coordinates of $t$ vanish, and $t\perp\gamma A$ that those of $\gamma^{-1}t$ vanish. So
$t\mapsto([t],[\gamma^{-1}t])$ is defined on $A^\perp\cap(\gamma A)^\perp$, which has dimension $r-\dim(A+\gamma A)=r-2\varrho+\dim(A\cap\gamma
A)$, and its kernel is $A\cap\gamma A$. Hence $\dim\pVcrLink(\gamma)=r-2\varrho=k+1$. For $t,t'$ in the domain,
$h([t],[t'])=h(t,t')=h(\gamma^{-1}t,\gamma^{-1}t')$; with $[t]=x+\lambda z$, $[\gamma^{-1}t]=x'+\lambda'z$ this reads
$\|x\|^2-N|\lambda|^2=\|x'\|^2-N|\lambda'|^2$ (and its polarisation), i.e.\ $\|x+\lambda'z^+\|^2=\|x'+\lambda z^+\|^2$ in $P$. A subspace
of $P\times P$ of dimension $\dim P$ on which the two projections preserve the (positive definite) form is the graph of an
isometry: each projection is injective, as an element with vanishing first component has second component of norm $0$. For the
invariance put $\gamma_1=u^{-1}\gamma u'$. As $u,u'\in\sfU$ preserve $A$ and $A^\perp$ and act trivially on $A^\perp/A$, the map
$t\mapsto ut$ carries $A^\perp\cap(\gamma_1A)^\perp=A^\perp\cap u^{-1}(\gamma A)^\perp$ onto $A^\perp\cap(\gamma A)^\perp$, and
$([t],[\gamma_1^{-1}t])=([t],[u'^{-1}\gamma^{-1}ut])=([ut],[\gamma^{-1}ut])$. The last claim combines this with
Lemma~\ref{p5:B3d:lem:invariance}.
\end{proof}

For two terms $\gamma,\gamma'$ the \emph{link corank} is $c^+(\gamma,\gamma')=k+1-\dim(\pVcrLink(\gamma)\cap\pVcrLink(\gamma'))$; it vanishes iff the
links are equal. Let $X_0^\gamma=\{v\in X_0:\ \Upsilon_\gamma v\in X_0\}$ and define the \emph{common link}
\[
\pVcrcl(\gamma,\gamma')=\{v\in X_0^\gamma:\ \Upsilon_\gamma v=\Upsilon_{\gamma'}v\}\subset X_0 ,
\]
equivalently the first components of the pairs in $\pVcrLink(\gamma)\cap\pVcrLink(\gamma')$ whose two members are orthogonal to $z$.

\begin{lemma}[\NumberTag{LIN}\enspace dimensions]\label{p5:B3d:lem:dims}
If $\Tdisc(\gamma)\ne0$ then $\dim X_0^\gamma=k-1$. If $\gamma$ has a cell rank $j\le\varrho$ in the sense of
Definition~\ref{p5:B3d:def:cellrank} below, then $X_0^\gamma=X_0$. In both cases
$\dim\pVcrcl(\gamma,\gamma')\ \ge\ k-c^+(\gamma,\gamma')-[\Tdisc(\gamma)\ne0]$.
\end{lemma}
\begin{proof}
For $t\perp A^++\gamma A^+$ the classes $[t]$, $[\gamma^{-1}t]$ have no $z$-component (as $h(z,t)=0=h(z,\gamma^{-1}t)$), so
$([t],[\gamma^{-1}t])$ is fixed by the exchange and $\Upsilon_\gamma[t]=[\gamma^{-1}t]\in X_0$. Conversely, for $v\in X_0^\gamma$ the pair
$(v,\Upsilon_\gamma v)$ has zero $z^+$-components, so it comes from some $t\in A^\perp\cap(\gamma A)^\perp$ with $[t]=v$,
$[\gamma^{-1}t]=\Upsilon_\gamma v$, and then $h(z,t)=h(z,[t])=0$, $h(\gamma z,t)=h(z,[\gamma^{-1}t])=0$. Hence $t\mapsto[t]$ maps
$(A^++\gamma A^+)^\perp$ onto $X_0^\gamma$, with kernel $A\cap\gamma A$, and $\dim X_0^\gamma=r-\dim(A^++\gamma A^+)-\dim(A\cap\gamma A)$. If
$\Tdisc\ne0$ then $A^+\cap\gamma A^+=0$ (Lemma~\ref{p5:B3d:lem:normid}), so $\dim X_0^\gamma=r-2n=k-1$. If $\gamma$ has a cell rank
$j\le\varrho$, the pair $(\zeta,1)$ occurs at the index $n$: $a+\zeta z=\gamma(a'+z)$ with $a,a'\in A$. Then $t=a+\zeta z$ lies in
$A^\perp\cap(\gamma A)^\perp$ with $([t],[\gamma^{-1}t])=(\zeta z,z)$, whose exchange is $(z^+,\zeta z^+)$; so $\Upsilon_\gamma z^+=\zeta z^+$
and $\Upsilon_\gamma$ preserves $X_0=(z^+)^\perp$. For the last claim,
$\{p\in\pVcrLink(\gamma)\cap\pVcrLink(\gamma'):\ p_1\in X_0^\gamma\}$ is the intersection, inside the $(k+1)$-dimensional space
$\pVcrLink(\gamma)$, of $\pVcrLink(\gamma)\cap\pVcrLink(\gamma')$ (dimension $k+1-c^+$) with the graph of $\Upsilon_\gamma|_{X_0^\gamma}$
(dimension $\dim X_0^\gamma$), and it projects injectively onto $\pVcrcl(\gamma,\gamma')$.
\end{proof}

\subsection{Characters, meeting places and the link energy}\label{p5:B3d:ss:chars}

\begin{definition}[agreeing characters]\label{p5:def:agree}
A term $\gamma$ \emph{agrees} if $\psi_{\sfU,f}(u)=\psi_{\sfU,f}(u')$ for all $u,u'\in\sfU(E^+)$ with $u\gamma=\gamma u'$.
An element $s\in\sfG$ \emph{agrees} if $\psi_{\sfU,f}(u)=\psi_{\sfU,f}(u')$ for all $u,u'\in\sfU(\mathbb A_f)\cap K$ whose
reductions satisfy $\bar us=s\bar u'$.
\end{definition}
Agreement of $\gamma$ is a condition on $\sfU\cap\gamma\sfU\gamma^{-1}$; it depends only on the double coset $\sfU(E^+)\gamma\sfU(E^+)$
(conjugate $u,u'$ by the two elements; $\psi_{\sfU,f}$ is a character). By (U4), a block $\Amp_{\mathcal T}(c,s,c')$ of a stable
$\mathcal T$ vanishes unless $s$ agrees.

For $w\in W_0\cup W_1$ let $\bar w$ be the conjugate place, and put $\mathcal W=\{w,\bar w:\ w\in W_0\cup W_1\}$ ($4f$ places). For
$p\in\mathcal W$ and $s\in\sfG$ let $s_p\in GL_r(\mathbb F_p)$ be the reduction modulo $p$ of any $k\in K$ with reduction $s$; it is
well defined because an element of $K(M)$, being unitary, is $\equiv1$ modulo $\bar w$ as well as modulo $w$. Let $\bar f_b$ be the
reductions of the frame vectors in the lattice basis.

\begin{definition}[meets, meet norm]\label{p5:def:meets}
$s\in\sfG$ \emph{meets} (the frame) at $p\in\mathcal W$ if $\langle\bar f_1,\dots,\bar f_n\rangle\cap s_p\langle\bar f_1,\dots,\bar
f_n\rangle\ne0$ in $\mathbb F_p^{\,r}$. The \emph{meet norm} of $s$ is $\pVcrmn(s)=\prod_{p\in\mathcal W:\ s\text{ meets at }p}N(p)$, with
$N(p)=p_i$ for $p$ above $p_i$.
\end{definition}

\begin{definition}[link energy]\label{p5:def:linkenergy}
For a set $\mathcal T$ of terms and $\Omega\subset\sfG$, the \emph{link energy} is
\[
\pVcrL(\mathcal T,\Omega)=\sum_{c,c'\in\Cl}\ \sum_{s\in\Omega}\ \sum_{\Lambda}\ \bigl\|\Amp^\flat_{\mathcal T\cap\pVcrLink^{-1}(\Lambda)}(c,s,c')\bigr\|^2\ \in[0,\infty],
\]
the inner sum over all subspaces $\Lambda\subset(X_0\perp Ez)^2$; only links occur. It is \emph{not} divided by $\nu^2$, and uses the
cut Bessel functions. It is used with $\mathcal T=\{\gamma:\Tdisc(\gamma)\ne0\}$.
\end{definition}

For an integral $\zeta\in\mathcal O_E$ with $\zeta\bar\zeta=1$ we say $s$ lies in the \emph{scalar coset} $\zeta\Rbar$ if
$s_w=(\zeta\bmod w)\,t_w$ for all $w\in W_0\cup W_1$, for some $t\in\Rbar$. A set $\Omega\subset\sfG$ \emph{avoids the scalar cosets} if
$\Omega\cap\zeta\Rbar=\emptyset$ for every such $\zeta\ne1$.

\subsection{Structure of the terms}\label{p5:B3d:ss:structure}

\begin{lemma}[\AnalysisTag{ANA}\enspace change of weight; orbit form]\label{p5:B3d:lem:weight}
Let $\mathcal T$ be stable, $X=\mathcal T\cap\pVcrX(c,s,c')$, and let $\Gamma=\sfU_c\times\sfU_{c'}$ act on $G_\infty\times X$ by
$(u,u')\cdot(y,\gamma)=(uy,u\gamma u'^{-1})$. Let $\phi\ge0$ be measurable on $G_\infty\times X$ with
$\sum_{g\in\Gamma}\phi(g\cdot(y,\gamma))=1$ for all $(y,\gamma)$. Then
$\Amp_{\mathcal T}(c,s,c')=\sum_{\gamma\in X}\int\phi(y,\gamma)K_\gamma(y)\,dy$, absolutely convergent, and likewise for $K^\flat$. In
particular, choosing a representative $\gamma_O$ of each $\Gamma$-orbit $O\subset X$ and writing
$\Delta_O=\sfU_c\cap\gamma_O\sfU_{c'}\gamma_O^{-1}$,
\[
\Amp_{\mathcal T}(c,s,c')=\sum_{O}\int_{\Delta_O\backslash G_\infty}K_{\gamma_O}(y)\,dy .
\]
\end{lemma}
\begin{proof}
$X$ is $\Gamma$-stable: $h_c^{-1}u\gamma u'^{-1}h_{c'}=(h_c^{-1}uh_c)(h_c^{-1}\gamma h_{c'})(h_{c'}^{-1}u'h_{c'})^{-1}$ and the outer factors
lie in $K(M)$. By (U1), $K_{u\gamma u'^{-1}}(uy)=W(uy)\otimes\overline{W(u'\gamma^{-1}y)}=K_\gamma(y)$. The standard weight
$\phi_0(y,\gamma)=\beta_c(y)\beta_{c'}(\gamma^{-1}y)$ has orbit sums $\sum_{u}\beta_c(uy)\sum_{u'}\beta_{c'}(u'\gamma^{-1}y)=1$. For two
weights $\phi,\phi'$ with orbit sums $1$ and $F(y,\gamma)=K_\gamma(y)$,
\[
\sum_\gamma\int\phi F=\sum_\gamma\int\phi F\sum_g\phi'\circ g=\sum_g\sum_\gamma\int(\phi\circ g^{-1})\,\phi'\,F=\sum_\gamma\int\phi'F,
\]
using the invariance of $F$, of Haar measure, and that $\gamma\mapsto u\gamma u'^{-1}$ permutes $X$. The same computation with $\|F\|$
shows that absolute convergence for $\phi_0$ (U2) implies it for $\phi$, which justifies Fubini. For the orbit form take
$\phi(y,\gamma)=\phi_O(y)$ if $\gamma=\gamma_O$ and $0$ otherwise, $\phi_O$ a cutoff for the discrete group $\Delta_O$ (which acts
freely on $G_\infty$): if $\gamma\in O$, the $g$ with $g\gamma=\gamma_O$ form a coset of the stabiliser of $\gamma_O$, which projects
isomorphically onto $\Delta_O$, so the orbit sum is $\sum_{u\in\Delta_O}\phi_O(uu_1y)=1$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace terms whose characters disagree]\label{p5:B3d:lem:disagree}
If $\mathcal T$ is stable and no element of $\mathcal T$ agrees, then $\Amp_{\mathcal T}(c,s,c')=0=\Amp^\flat_{\mathcal T}(c,s,c')$
for every block.
\end{lemma}
\begin{proof}
By Lemma~\ref{p5:B3d:lem:weight} it suffices that $I=\int_{\Delta\backslash G_\infty}K_\gamma=0$ for each $\gamma\in\mathcal T$, with
$\Delta=\sfU_c\cap\gamma\sfU_{c'}\gamma^{-1}$. Choose $u_0,u_0'\in\sfU(E^+)$ with $u_0\gamma=\gamma u_0'$ and
$\psi_{\sfU,f}(u_0)\ne\psi_{\sfU,f}(u_0')$. By (U1), $K_\gamma(u_0y)=W(u_0y)\otimes\overline{W(u_0'\gamma^{-1}y)}=\chi K_\gamma(y)$ with
$\chi=\psi_{\sfU,\infty}(u_0)\overline{\psi_{\sfU,\infty}(u'_0)}=\overline{\psi_{\sfU,f}(u_0)}\psi_{\sfU,f}(u'_0)\ne1$. The group
$\Delta$ is $V(E^+)\cap\mathcal K$ for the unipotent group $V=\sfU\cap\gamma\sfU\gamma^{-1}$ and an open compact
$\mathcal K\subset V(\mathbb A_f)$; since $u_0\in V(E^+)$, $u_0\Delta u_0^{-1}=V(E^+)\cap u_0\mathcal Ku_0^{-1}$, and
$\Delta_1=\Delta\cap u_0\Delta u_0^{-1}=V(E^+)\cap(\mathcal K\cap u_0\mathcal Ku_0^{-1})$ has finite index $d$ in $\Delta$ and $d'$ in
$u_0\Delta u_0^{-1}$. $K_\gamma$ is left invariant under both groups. The covolumes of $\Delta$ and $u_0\Delta u_0^{-1}$ in
$V(E^+_\infty)$ are equal ($V(E^+_\infty)$ is unimodular), so $d=d'$, and
\[
d\,I=\int_{\Delta_1\backslash G_\infty}K_\gamma=d'\!\int_{u_0\Delta u_0^{-1}\backslash G_\infty}K_\gamma
=d\int_{\Delta\backslash G_\infty}K_\gamma(u_0y)\,dy=d\,\chi I .
\]
Hence $I=0$. The argument is the same for $K^\flat$ (W1).
\end{proof}

\begin{definition}[pairs occurring]\label{p5:B3d:def:pairs}
For $1\le a\le n$ and $\mu,\mu'\in E$, the pair $(\mu,\mu')$ \emph{occurs at} $a$ (for $\gamma$) if there are $x,y\in E^n$ supported in
$\{1,\dots,a\}$ with $x_a=\mu$, $y_a=\mu'$ and $fx=\gamma fy$. A \emph{norm-one pair occurs from} $j$ ($0\le j\le n$) if for one
$\zeta$ with $\zeta\bar\zeta=1$ the pair $(\zeta,1)$ occurs at every $a\in\{j+1,\dots,n\}$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace climbing]\label{p5:B3d:lem:climb}
Let $\gamma$ agree. If $(\mu,\mu')$ occurs at $a<n$, it occurs at $a+1$. Hence it occurs at every $a'\ge a$, and
$\mu\bar\mu=\mu'\bar\mu'$.
\end{lemma}
\begin{proof}
By linear duality, $(\mu,\mu')$ occurs at $a+1$ if and only if every linear form $m$ on $Y_0$ that vanishes on $f_b$ and $\gamma
f_b$ for $b\le a$ satisfies $\mu\,m(f_{a+1})=\mu'\,m(\gamma f_{a+1})$. Fix such $m=h(v,\cdot)$ and $x,y$ for the occurrence at $a$.
For $r\in E$ let $u=E_{r\,fx,\,v}$ be the Eichler transformation (\cite{Eichler1952}, in its hermitian form) $t\mapsto t+h(v,t)\,rfx-h(rfx,t)(v+\varsigma\,rfx)$, with $\varsigma$
chosen so that it is an isometry ($\varsigma+\bar\varsigma=h(v,v)$, possible as $rfx\in A$ is isotropic and $h(v,fx)=0$). Since $fx\in
A_a=\langle e_1,\dots,e_a\rangle$ and $v\perp A_a$, $u$ fixes $A_a$ pointwise, maps $A_c$ into $A_c$ with trivial action on
$A_c/A_{c-1}$, and acts trivially on $A^\perp/A$: $u\in\sfU(E^+)$. Its simple root sum is $\sigma(u)=r\sum_b m(f_{b+1})x_b=r\mu\,
m(f_{a+1})$, because $uf_{b+1}=f_{b+1}+m(f_{b+1})rfx$ and $m(f_{b+1})=0$ for $b<a$. Likewise $u'=E_{r\,fy,\,\gamma^{-1}v}\in\sfU(E^+)$ has
$\sigma(u')=r\mu'm(\gamma f_{a+1})$, and $\gamma u'\gamma^{-1}=E_{r\gamma fy,v}=u$ because $\gamma fy=fx$. Agreement gives
$\psi_f(c_0r\mu\,m(f_{a+1}))=\psi_f(c_0r\mu'm(\gamma f_{a+1}))$ for every $r\in E$. The character $t\mapsto\psi_f(t\,c_0(\mu
m(f_{a+1})-\mu'm(\gamma f_{a+1})))$ of $\mathbb A_{E,f}$ is continuous and trivial on the dense subgroup $E$, hence trivial, which
forces the argument to vanish. For the norms, climb to $a'=n$: then $v=fx=\gamma fy$ with $x_n=\mu$, $y_n=\mu'$, and $h(v,v)=-N|\mu|^2=
h(fy,fy)=-N|\mu'|^2$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace terms fixing $A$]\label{p5:B3d:prop:fixA}
Let $\gamma$ agree and $\gamma A=A$. Then a norm-one pair occurs from $0$ for $\gamma$, and $\zeta^{-1}\gamma\in\Rb(E^+)$ for the
corresponding $\zeta$. If moreover $\gamma\in\pVcrX(c,s,c')$, then $\zeta\in\mathcal O_E$ and $s\in\zeta\Rbar$.
\end{proposition}
\begin{proof}
Let $C=\{(x,y):\ fx=\gamma fy\}$, and for $1\le a\le n$ let $V_a\subset E^2$ be the set of $(x_a,y_a)$ for $(x,y)\in C$ supported in
$\{1,\dots,a\}$. The map $(x,y)\mapsto(x_a,y_a)$ on the elements supported in $\{1..a\}$ has kernel the elements supported in
$\{1..a-1\}$, so $\dim C'=\sum_{a<n}\dim V'_a$ for $C'=\{(x,y)\in C:\ x_n=y_n=0\}\cong A\cap\gamma A$ and the corresponding
$V'_a\subset V_a$. By Lemma~\ref{p5:B3d:lem:climb} every element $(\mu,\mu')$ of $V_a$ satisfies $\mu\bar\mu=\mu'\bar\mu'$; a subspace of
$E^2$ with this property has dimension $\le1$, since otherwise it would contain $(1,0)$. Since $\dim A\cap\gamma A=\varrho$, $\varrho=\sum_{a\le\varrho}\dim V'_a$ forces $V'_a\ne0$ for all $a\le\varrho$, in
particular $V_1\ne0$: some $(\mu,\mu')\ne0$ occurs at $1$, and $|\mu|=|\mu'|\ne0$. With $\zeta=\mu/\mu'$ the pair $(\zeta,1)$ occurs at
$1$, hence at every index (Lemma~\ref{p5:B3d:lem:climb}). Then $\gamma'=\zeta^{-1}\gamma$ has the pair $(1,1)$ at every index:
$fx=\gamma'fy$ with $x_a=y_a=1$ and support in $\{1..a\}$; by induction on $a$, $\gamma'f_a\in f_a+\langle f_1,..,f_{a-1}\rangle$. An
isometry with this property stabilises the flag $A_1\subset\dots\subset A_\varrho$ with trivial action on the graded pieces, fixes $[z]$
in $A^\perp/A$, hence acts on $A^\perp/A$ through $\Hb=U(X_0)$: it lies in $\Hb\ltimes\sfU=\Rb$. If $k=h_c^{-1}\gamma h_{c'}\in K$, then
$ke_1=\zeta e_1$ because $h_c,h_{c'}\in\Hb(\mathbb A_f)$ fix $e_1$; so $\zeta$ is an entry of the integral matrix $k$ and
$\zeta\in\mathcal O_E$. Then $\zeta^{-1}k=h_c^{-1}(\zeta^{-1}\gamma)h_{c'}\in K\cap\Rb(\mathbb A_f)$, whose reduction lies in $\Rbar$, and
$s=\bar k=\zeta\cdot\overline{\zeta^{-1}k}\in\zeta\Rbar$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace scalars]\label{p5:B3d:lem:scalar}
Let $\zeta\in\mathcal O_E$, $\zeta\bar\zeta=1$, and $\zeta\equiv1$ modulo every $w\in W_i$ (for one $i$). Then $\zeta=1$.
\end{lemma}
\begin{proof}
If $\zeta\ne1$, the integer $N_{E/\Q}(\zeta-1)\ne0$ is divisible by $\prod_{w\in W_i}N(w)=p_i^f$, while
$|N_{E/\Q}(\zeta-1)|=\prod_\sigma|\sigma(\zeta)-1|\le2^{2f}$ because $|\sigma\zeta|^2=\sigma(\zeta\bar\zeta)=1$ for every embedding of the CM
field $E$. This contradicts $p_i\ge b^{10}>4$ (F3).
\end{proof}

\begin{definition}[remaining terms; cell rank]\label{p5:B3d:def:cellrank}
$\Gamma^*$ is the set of terms $\gamma$ with $\Tdisc(\gamma)\ne0$, or with $\Tdisc(\gamma)=0$, $\gamma$ agreeing and $\gamma A\ne A$. A term
$\gamma$ \emph{has cell rank} $j\in\{0,\dots,n\}$ if a norm-one pair occurs from $j$, $\delta_j(\gamma)\ne0$, and ($j=n$ iff
$\Tdisc(\gamma)\ne0$).
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace cell ranks]\label{p5:B3d:lem:cellrank}
$\Gamma^*$ is stable. Every $\gamma\in\Gamma^*$ has exactly one cell rank $j(\gamma)$, and $j(\gamma)\ge1$. Cell ranks are constant
on double cosets $\sfU(E^+)\gamma\sfU(E^+)$. No element of $\Rb(E^+)$ lies in $\Gamma^*$.
\end{lemma}
\begin{proof}
Stability: $\Tdisc$ (Lemma~\ref{p5:B3d:lem:invariance}), agreement (above) and $\dim(A\cap\gamma A)$ (as $u\in\sfU$ preserves $A$) are
invariant. If $\Tdisc(\gamma)\ne0$: the condition on pairs is empty for $j=n$, and $\delta_n\ne0$ (Lemma~\ref{p5:B3d:lem:normid}); a
cell rank $j<n$ would require $\Tdisc=0$. Let $\gamma$ agree with $\Tdisc(\gamma)=0$. Let $j$ be least such that a norm-one pair occurs
from $j$ (it occurs from $n$ vacuously). By Lemma~\ref{p5:B3d:lem:normid} there is a common vector $fx=\gamma fy\ne0$; let $l$ be its top
index; by Lemma~\ref{p5:B3d:lem:climb} $|x_l|=|y_l|\ne0$, and $(x_l/y_l,1)$ occurs from $l-1$, so $j\le l-1\le\varrho$. Suppose
$\delta_j=0$: some $y\ne0$ supported in $\{1..j\}$ has $(Z(\gamma)y)_a=0$ for $a\le j$. For each $a>j$ the pair $(\zeta,1)$ occurs at
$a$; taking triangular combinations of the corresponding vectors, for every $w\in E^n$ there is $fx'=\gamma fy'$ with $x'_a=w_a$ for all
$a>j$. Then $\sum_a\overline{x'_a}(Z(\gamma)y)_a=h(fx',\gamma fy)=h(\gamma fy',\gamma fy)=h(fy',fy)=-N\overline{y'_n}y_n=0$, as $y_n=0$
($j<n$). Hence $Z(\gamma)y=0$, i.e.\ $t=\gamma fy\perp A^+$; then $t\in A^\perp$ has no $z$-component and $h(t_0,t_0)=h(t,t)=h(fy,fy)=0$, so
$t\in A$ is a nonzero common vector $fx''=\gamma fy$. Let $l'$ be its top index. By Lemma~\ref{p5:B3d:lem:climb}, $|x''_{l'}|=|y_{l'}|\ne0$,
so $l'\le j$ (as $y$ is supported in $\{1..j\}$) and a norm-one pair occurs from $l'-1<j$, contradicting the minimality of $j$. So
$\gamma$ has cell rank $j\le\varrho$. If $j=0$, the argument in the proof of Proposition~\ref{p5:B3d:prop:fixA} gives
$\zeta^{-1}\gamma\in\Rb$, so $\gamma A=A$ and $\gamma\notin\Gamma^*$.

Uniqueness: let $\gamma$ have cell ranks $j'<j$; then $j\le\varrho$ (if $j=n$ then $\Tdisc\ne0$ forces $j'=n$). The pair $(\zeta,1)$ occurs at
$j$: $fx=\gamma fy$ with $x,y$ supported in $\{1..j\}$ and $y_j=1$. As $j\le\varrho$, $fx\in A$ is orthogonal to $f_a$ for all $a\le n$, so
$\sum_{b\le j}Z(\gamma)_{ab}y_b=h(f_a,fx)=0$ for $a\le j$; the leading $j\times j$ block of $Z(\gamma)$ is singular, $\delta_j=0$, a
contradiction. Constancy on double cosets: for $u,u'\in\sfU(E^+)$, $fx=u^{-1}\gamma u'fy$ iff $u fx=\gamma u'fy$, and $uf$, $u'f$ differ
from $f$ by unitriangular matrices, so the same pairs occur at the same indices; minors and $\Tdisc$ are invariant
(Lemma~\ref{p5:B3d:lem:invariance}). Finally an element of $\Rb(E^+)$ has the pair $(1,1)$ at every index, hence $\Tdisc=0$ and $\gamma A=A$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\enspace off the Bessel subgroup]\label{p5:B3d:cor:offbessel}
If $\Omega$ avoids the scalar cosets and $s\in\Omega$, then for all $c,c'$,
$\Amp_{G(E^+)\smallsetminus\Rb}(c,s,c')=\Amp_{\Gamma^*}(c,s,c')$, and the same for $\Amp^\flat$.
\end{corollary}
\begin{proof}
$\Gamma^*\subset G(E^+)\smallsetminus\Rb$ (Lemma~\ref{p5:B3d:lem:cellrank}). Split the complement of $\Gamma^*$ in
$G(E^+)\smallsetminus\Rb$ into the terms that do not agree and those that agree. The first set is stable (each defining condition is
invariant), so its blocks vanish (Lemma~\ref{p5:B3d:lem:disagree}). A term $\gamma$ of the second set has $\Tdisc(\gamma)=0$ and $\gamma
A=A$, so by Proposition~\ref{p5:B3d:prop:fixA} it lies over $(c,s,c')$ only if $s\in\zeta\Rbar$ with $\zeta^{-1}\gamma\in\Rb$; for $s\in\Omega$
this forces $\zeta=1$ and $\gamma\in\Rb$, a contradiction. So the second set contributes no term.
\end{proof}

\subsection{The square expansion and the energy near the Bessel subgroup}\label{p5:B3d:ss:theorems}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace cut]\label{p5:B3d:lem:cut}
For every set $\mathcal U$ of terms and every $\Omega$, $\pVcrE[\Amp_{\mathcal U}-\Amp^\flat_{\mathcal U};\Omega]\le b^{-40}\Did$.
\end{lemma}
\begin{proof}
By (U3) and the triangle inequality, $\sum_{c'}\|\Amp_{\mathcal U}(c,s,c')-\Amp^\flat_{\mathcal U}(c,s,c')\|\le\frac12\nu b^{-k^3f}$ for
every $c,s$. Hence $\sum_{c'}\|\cdot\|^2\le\frac14\nu^2b^{-2k^3f}$, and summing over $c$ and all $s\in\sfG$,
$\pVcrE[\cdot;\Omega]\le\frac14|\Cl|\,|\sfG|\,b^{-2k^3f}$. Now $|\sfG|\le\prod_{i,w}|GL_r(\mathbb F_w)|\le M^{r^2f}\le b^{22r^2f}$ by (F3),
and $r=k+2\varrho+1\le2k$ by (F1), so $|\sfG|b^{40}\le b^{88k^2f+40}\le b^{2k^3f}$. Since $\Did\ge|\Cl|$, the claim follows.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace cross-link pairs]\label{p5:B3d:prop:crosslink}
Let $w\ge0$ and $\Omega\subset\sfG$ with $\pVcrL(\{\Tdisc\ne0\},\Omega)\le w\nu^2$. Then
$\pVcrE^\flat(\Gamma^*,\Omega)\le w+b^{-kf}\Did$.
\end{proposition}
This is proved in \S\ref{p5:B3d:ss:assembly}.

\begin{theorem}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace square expansion]\label{p5:thm:sqexp}
Let $\Omega\subset\sfG$ avoid the scalar cosets of $\Rbar$, let $C\ge0$, and suppose the link energy of the terms with $\Tdisc\ne0$
satisfies $\pVcrL(\{\gamma:\Tdisc(\gamma)\ne0\},\Omega)\le C\nu^2$. Then
\[
\sqrt{\pVcrE\bigl(G(E^+)\smallsetminus\Rb,\ \Omega\bigr)}\ \le\ \sqrt C+b^{-15}\sqrt{\Did}.
\]
\end{theorem}
\begin{proof}
By Corollary~\ref{p5:B3d:cor:offbessel} the left side is $\sqrt{\pVcrE(\Gamma^*,\Omega)}$. By Minkowski's inequality, Lemma~\ref{p5:B3d:lem:cut}
and Proposition~\ref{p5:B3d:prop:crosslink} (with $w=C$, and $b^{-kf}\le b^{-40}$ as $kf\ge40$),
\[
\sqrt{\pVcrE(\Gamma^*,\Omega)}\le\sqrt{b^{-40}\Did}+\sqrt{C+b^{-40}\Did}\le\sqrt C+2b^{-20}\sqrt{\Did}\le\sqrt C+b^{-15}\sqrt{\Did}.\qedhere
\]
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace energy near the Bessel subgroup]\label{p5:thm:nearbessel}
For $i\in\{0,1\}$ let $\Omega_i=\{s\in\sfG:\ s_w=t_w\ (w\in W_i)\ \text{for some } t\in\Rbar\}$. Then
$\pVcrE(G(E^+)\smallsetminus\Rb,\Omega_i)\le b^{-12}\Did$; that is,
$\sum_{s\in\Omega_i}\HS{B^*\rho(s)B-r_\psi(s)}^2\le b^{-12}\Did$.
\end{theorem}
\begin{proof}
\emph{$\Omega_i$ avoids the scalar cosets.} If $s\in\Omega_i\cap\zeta\Rbar$ then, comparing the action on $\bar e_1$ at $w\in W_i$ (every
element of $\Rbar$ fixes $\bar e_1$, as $\Rb$ fixes $e_1$), $\zeta\equiv1\bmod w$ for all $w\in W_i$; so $\zeta=1$ by
Lemma~\ref{p5:B3d:lem:scalar}.

\emph{Every $s\in\Omega_i$ meets at the $2f$ places above $p_i$.} At $w\in W_i$, $s_w=t_w$ fixes $\bar e_1$, a nonzero vector common to
both spans; since the reduction at $\bar w$ is determined by that at $w$, also $s_{\bar w}=t_{\bar w}$, the reduction of an element of
$K\cap\Rb(\mathbb A_f)$, which fixes $e_1$. So
$\pVcrmn(s)\ge p_i^{2f}\ge(M/b)^f$, because $p_j\le b^{11}\le b\,p_i$ gives $M\le b\,p_i^2$ (F3).

\emph{Conclusion.} Theorem~\ref{p5:thm:meet} with $z=p_i^{2f}$ and (F5) give
\[
\pVcrL(\{\Tdisc\ne0\},\Omega_i)\le(b^{2f}b^f/M^f)^k(M/b^6)^{kf}\Did\,\nu^2=b^{-3kf}\Did\,\nu^2\le b^{-30}\Did\,\nu^2 .
\]
By
Theorem~\ref{p5:thm:sqexp} with $C=b^{-30}\Did$, the square root of the energy is at most $2b^{-15}\sqrt{\Did}$, and $4b^{-30}\le
b^{-12}$. The reformulation uses Proposition~\ref{p5:prop:unfold} and the identity of \S\ref{p5:sec:unfolding} that the terms in
$\Rb$ give the blocks of $r_\psi(s)$.
\end{proof}

\begin{theorem}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace meeting places]\label{p5:thm:meet}
Let $z\ge1$ be an integer and $\Omega\subset\sfG$ with $\pVcrmn(s)\ge z$ for all $s\in\Omega$. Then
\[
\pVcrL\bigl(\{\gamma:\Tdisc(\gamma)\ne0\},\Omega\bigr)\ \le\ \Bigl(\frac{b^{2f}}z\Bigr)^k\,\Dmain\,\nu^2 .
\]
\end{theorem}
This is proved in \S\ref{p5:B3d:ss:assembly}, after the three ingredients.

\begin{remark}[how the theorems are used]\label{p5:B3d:rem:use}
Theorem~\ref{p5:thm:nearbessel} gives (J1) and the input of (J2) in \S\ref{p5:sec:unfolding}. In \S\ref{p5:sec:positive},
Theorem~\ref{p5:thm:sqexp} reduces the energy over the open elements of a fixer to the link energy computed in
\S\ref{p5:sec:mainterm}, and Theorem~\ref{p5:thm:meet} with $z=p_0^{f}$ (an element fixing a frame vector modulo all $f$ places of
$W_0$ meets there) bounds the fixers of all places, at most $b^{-6kf}\Dmain$ after (F3), (F5).
\end{remark}

\subsection{Near terms and the size of a block}\label{p5:B3d:ss:size}
\noindent\textbf{Near terms.} A point $y\in G_\infty$ is \emph{boxed} if it is reduced (U1) and $\pVcrell(y_v)\le b^{6n+2}$ at every place.
A term $\gamma$ is \emph{near} if some boxed $y$ has $\gamma^{-1}y$ boxed. Fix in every double coset $\sfU^0_c\gamma\sfU^0_{c'}$ a
representative. For a stable $\mathcal T$ and a block, let $\pVcrNR_{\mathcal T}(c,s,c')$ be empty if $s$ does not agree, and otherwise the
set of $\gamma\in\mathcal T\cap\pVcrX(c,s,c')$ that are near, are the chosen representative of their double coset, and have a cell
rank. By (W3) and (U1), only near terms have nonzero cut amplitude.

\smallskip\noindent\textbf{Gauges.} For $\gamma\in\pVcrX(c,s,c')$ with cell rank $j$ put $i=\min(\varrho,j)$, $k_\gamma=h_c^{-1}\gamma
h_{c'}\in K$, and:
\begin{itemize}
\item $\iota_j(k)$, the index of the $\widehat{\mathcal O}$-span of the first $j$ rows of the frame-product matrix of $k$ (computed in the
lattice basis) in the $\widehat{\mathcal O}$-span of its first $\varrho$ rows ($\iota_n=\iota_{n-1}=1$);
\item the \emph{minor gauge} $\mathfrak g^\sharp(\gamma)=N^f\,|N_{E/\Q}\delta_j(\gamma)|\,N^{-2f[j=n]}\,/\,(\iota_j(k_\gamma)\iota_j(k_\gamma^{-1}))$
(the formal proof defines it through the minor of $Z(\gamma)$ on $\{1,\dots,j\}\cup\{n\}$ and proves this formula for terms with a cell rank), the \emph{gauge}
$\mathfrak g^{\max}(\gamma)=\max\bigl(\mathfrak g^\sharp(\gamma),\ \prod_{v}|\Tdisc(\gamma)|_v\bigr)$, and the \emph{level gauge}
$\pVcrG(\gamma)=M^{2if}\,\mathfrak g^{\max}(\gamma)$ (all depending on $c,c'$ through $\iota$).
\end{itemize}
Here $\prod_v$ is over the $f$ complex places, $|\cdot|_v$ the ordinary absolute value. Let $\mathscr D_j=\Dmain$ for $j=n$ and
$\mathscr D_j=\pVcrth^{-16}\Did$ for $j<n$. The \emph{size} of $\gamma$ is
\[
\sigma_{c,c'}(\gamma)=\pVcrth^2\Bigl(\frac{\mathscr D_{j(\gamma)}}{\pVcrn\cdot\pVcrG(\gamma)^k}\Bigr)^{1/2}.
\]

\begin{remark}[coordinates at the places of $\Phi$]\label{p5:gf:frameconv}
At $v\in\Phi$ we use the rescaled basis of Part~III, Definition~\xref{p3:def:realframe}, in which
$G(E^+_v)$ is $G_1=U(J_1)$: a vector $u\in Y_0\otimes_{E,\Phi_v}\C$ has coordinate vector $D_v^{-1}u\in\C^r$, so that
$\Phi_v(h(u,w))=(D_v^{-1}u)^{\mathsf H}J_1(D_v^{-1}w)$, and $\gamma_v=D_v^{-1}\Phi_v(\gamma)D_v$. The frame vector $f_a$ has coordinate vector
$s_v(f_a)^{-1}\varepsilon_a$, with $\varepsilon_a$ the standard basis vector at its position, and for $x\in G_1$ the vector $x^{-1}f_a$ means
$x^{-1}\varepsilon_a$ (this is the meaning of $\|y_v^{-1}f_a\|$ in Lemma~\ref{p5:B3a:lem:cutoff}(iii), Lemma~\ref{p5:B3a:lem:rigid} and
Proposition~\ref{p5:B3d:prop:opencell}). The scales $s_v(f_a)=(\kappa^{\R}_v)^{\varrho-a}N^{-1/2}$ ($0\le a\le\varrho$ in the
numbering of Part~III, i.e.\ $f_{a+1}$ in the numbering $1,\dots,n$ used here) are real and, by (F4), $|s_v(f_a)s_v(f_b)|\ge N^{-1}$.
\end{remark}

\begin{lemma}[\NumberTag{LIN}\enspace frames of near terms]\label{p5:gf:nearframe}
\textup{(a)} If $\gamma\in\pVcrX(c,s,c')$ and $a^\flat_{c,c'}(\gamma)\ne0$, then $\gamma$ is near.
\textup{(b)} If $\gamma$ is a near term, then for every $v\in\Phi$, all $a,b\le n$ and all $0\le l\le n$,
\[
|\Phi_v(Z(\gamma)_{ab})|\le b^{134n},\qquad |\Phi_v(\delta_l(\gamma))|^2\le b^{270n^2},\qquad
0\le\Phi_v(\Tdisc(\gamma))\le b^{270n^2}.
\]
\textup{(c)} If $\gamma\in\pVcrX(c,s,c')$ has a cell rank $j$, then $\iota_j(k_\gamma)$ and $\iota_j(k_\gamma^{-1})$ are finite,
hence positive integers.
\textup{(d)} If $y\in G_\infty$ is boxed, then $\|y_v^{-1}f_a\|\le b^{37n}$ for every $v\in\Phi$ and $a\le n$, in the coordinates of
Remark~\ref{p5:gf:frameconv}.
\end{lemma}
\begin{proof}
(a) The integrand $\beta_c(y)\beta_{c'}(\gamma^{-1}y)\,\Wb(y)\otimes\overline{\Wb(\gamma^{-1}y)}$ of $a^\flat_{c,c'}(\gamma)$ is nonzero at some
$y$. Then $\beta_c(y)\ne0$, so $y$ is a reduced point (Lemma~\ref{p5:B3a:lem:cutoff}(iii): every $y$ with $\beta_c(y)\ne0$ is reduced; this is (U1)); and $\Wb(y)=\bigotimes_v\Wb_v(y_v)\ne0$, so
$\Wb_v(y_v)\ne0$ for every $v$ and $\pVcrell(y_v)\le b^{6n+2}$ by (W3). So $y$ is boxed. The same argument with $\beta_{c'}(\gamma^{-1}y)\ne0$ and
$\Wb(\gamma^{-1}y)\ne0$ shows that $\gamma^{-1}y$ is boxed. Hence $\gamma$ is near.

(d) \emph{Frame vectors of boxed points.} We use the coordinates of Remark~\ref{p5:gf:frameconv}. If $y$ is boxed, then for all $v$ and $a$,
$\|y_v^{-1}f_a\|\le b^{27}\pVcrell(y_v)\le b^{6n+29}\le b^{37n}$, by Lemma~\ref{p5:B3a:lem:cutoff}(iii) and $n\ge1$; a boxed point is reduced, which is the hypothesis of (iii).

(b) \emph{Frame products.} Let $y$ be boxed with $\gamma^{-1}y$ boxed. By Remark~\ref{p5:gf:frameconv},
$\Phi_v(Z(\gamma)_{ab})=(s_v(f_a)s_v(f_b))^{-1}\,\varepsilon_a^{\mathsf H}J_1\gamma_v\varepsilon_b$ (the scales are real), and, as $y_v\in U(J_1)$,
\[
\varepsilon_a^{\mathsf H}J_1\gamma_v\varepsilon_b=(y_v^{-1}\varepsilon_a)^{\mathsf H}J_1\,(y_v^{-1}\gamma_v\varepsilon_b)
=(y_v^{-1}f_a)^{\mathsf H}J_1\,\bigl((\gamma^{-1}y)_v^{-1}f_b\bigr);
\]
and $J_1$ is a signed permutation matrix, so $|u^{\mathsf H}J_1w|\le\|u\|\,\|w\|$. Hence, with $N\le b^{60n}$ (F3),
\[
|\Phi_v(Z(\gamma)_{ab})|\le N\,\|y_v^{-1}f_a\|\,\|(\gamma^{-1}y)_v^{-1}f_b\|\le b^{60n}\,b^{37n}\,b^{37n}=b^{134n}
\]
by (d).

\emph{Minors.} $\Phi_v(\delta_l(\gamma))$ is the determinant of an $l\times l$ complex matrix with entries of modulus $\le b^{134n}$; by the
Leibniz expansion $|\Phi_v(\delta_l)|\le l!\,b^{134nl}\le n^n b^{134n^2}\le b^{n+134n^2}$, using $l\le n\le b$ ((F1), (F2): $n^7\le k\le b$).
So $|\Phi_v(\delta_l)|^2\le b^{2n+268n^2}\le b^{270n^2}$. (For $l=0$, $\delta_0=1$.)

\emph{Term discriminant.} Since $E$ is a CM field, $\Phi_v(\bar\alpha)=\overline{\Phi_v(\alpha)}$, so
$\Phi_v(\Tdisc(\gamma))=|\Phi_v\delta_n|^2-N^2|\Phi_v\delta_{n-1}|^2$; it is $\ge0$ by Lemma~\ref{p5:B3d:lem:normid}, and at most
$|\Phi_v\delta_n|^2\le b^{270n^2}$.

(c) If $j\ge\varrho$ then $\iota_j=1$ by definition ($\iota_n=\iota_{n-1}=1$). Let $j<\varrho$ and $k_\gamma=h_c^{-1}\gamma h_{c'}$. The
representatives $h_c,h_{c'}\in\Hb(\mathbb A_f)$ are unitary and fix every frame vector, so the frame-product matrix of $k_\gamma$ is
$h(f_a,kf_b)=h(h_cf_a,\gamma h_{c'}f_b)=Z(\gamma)_{ab}$. Let $r_a=(Z(\gamma)_{ab})_{b\le n}\in E^n$ be its rows. Let $j<a\le\varrho$. By the
cell rank, the pair $(\zeta,1)$ occurs at $a$ for some $\zeta$ with $\zeta\bar\zeta=1$: $fx=\gamma fy$ with $x,y$ supported in $\{1,\dots,a\}$,
$x_a=\zeta$, $y_a=1$. For every $b\le n$, as $h$ is conjugate-linear in the first variable and $\gamma$ is an isometry,
\[
\sum_{a'\le a}\overline{x_{a'}}\,Z(\gamma)_{a'b}=h(fx,\gamma f_b)=h(\gamma fy,\gamma f_b)=h(fy,f_b)=\sum_{a'\le a}\overline{y_{a'}}\,h(e_{a'},f_b)=0,
\]
because $a\le\varrho$ and the $e_{a'}$ are isotropic and orthogonal to $A$ and to $z$. Since $x_a=\zeta\ne0$, $r_a$ is an $E$-linear combination
of $r_1,\dots,r_{a-1}$; by induction on $a$, every $r_a$ ($a\le\varrho$) lies in the $E$-span of $r_1,\dots,r_j$ (which is $0$ if $j=0$). Choose
an integer $D'\ge1$ such that $D'$ times every coefficient of these combinations lies in $\mathcal O_E$. With $L_j$, $L_\varrho$ the
$\widehat{\mathcal O}$-spans of $r_1,\dots,r_j$ and of $r_1,\dots,r_\varrho$, we get $D'L_\varrho\subset L_j\subset L_\varrho$. Now
$L_\varrho/D'L_\varrho$ is a quotient of $(\widehat{\mathcal O}/D'\widehat{\mathcal O})^\varrho$, which is finite; so
$\iota_j(k_\gamma)=[L_\varrho:L_j]$ is a positive integer. For $k_\gamma^{-1}=h_{c'}^{-1}\gamma^{-1}h_c$: from $fx=\gamma fy$ we get $fy=\gamma^{-1}fx$, so the pair
$(1,\zeta)$, hence $(\bar\zeta,1)=(\zeta^{-1},1)$, occurs for $\gamma^{-1}$ at every $a>j$, and the same argument applies to $\gamma^{-1}$, whose
frame-product matrix is $Z(\gamma^{-1})=Z(\gamma)^*$.
\end{proof}
 
\begin{proposition}[\AnalysisTag{ANA}\enspace size of a block]\label{p5:B3d:prop:size}
Let $\mathcal T\subset\Gamma^*$ be stable. For every block,
$\|\Amp^\flat_{\mathcal T}(c,s,c')\|\le\nu\sum_{\gamma\in\pVcrNR_{\mathcal T}(c,s,c')}\sigma_{c,c'}(\gamma)$.
\end{proposition}

The proof has three ingredients. We state them, then show how they give the proposition.

\providecommand{\pVocg}{\mathsf g}            %
\providecommand{\pVocM}{\mathsf M}            %
\providecommand{\pVocBox}{\mathrm{Box}}       %
\providecommand{\pVocN}{\mathsf N}            %
\providecommand{\pVocFix}{R^{\circ}_1}        %
\providecommand{\pVocUo}{\sfU^{\circ}_1}      %
\providecommand{\pVocB}{\mathsf B}            %
\providecommand{\pVocP}{\mathsf P}            %

\subsubsection*{Auxiliary statements for the open-cell bound}
The proof of Proposition~\ref{p5:B3d:prop:opencell} has a local part, at one complex place
(Proposition~\ref{p5:gf:localopencell} below), and a global part (the proof of the proposition, after its statement). The
local part follows the formal proof: Schur's bound \ref{p5:def:besselsystem:schur} is applied at an explicit point
$\gamma_Z$ with the same frame products as $\gamma_v$, the dependence on the point is controlled by the derivatives of the Bessel
function (a Sobolev inequality on a small cube of frame-product matrices), and the integral over that cube is converted
into an integral over $G_1$ by a mean-value inequality for Haar measure along the frame-product map. The last step is
Lemma~\ref{p5:gf:oc-mv}, (MV), of the type of Siegel's computations of Haar measure through the Gram map; it is proved there.

\emph{Notation at one complex place} (throughout Lemmas~\ref{p5:gf:oc-cell}--\ref{p5:gf:localopencell}). We use the notation of
\S\ref{p5:sec:bessel}: $G_1=U(V_1,h)\subset GL_r(\C)$ with the basis $e_1,\dots,e_\varrho,x_1,\dots,x_k,z,e^*_1,\dots,e^*_\varrho$, orthonormal
for the Euclidean norm; $\|\cdot\|$ is the operator norm, $\|g^{-1}\|=\|g\|\ge1$ on $G_1$; $\pVblR=\pVblH\ltimes\sfU$ is the Bessel group,
$\pVblell$ the Bessel length, which is left $\pVblR$-invariant; $dg$, $dh$, $du$ are the measures (N2)--(N3) on $G_1$, $\pVblH=U(k)$ (mass one)
and $\sfU$, and $d\dot y$ the quotient measure (N4). The Gram matrix $J_1$ of $h$ is a signed permutation matrix, so
$|h(u,w)|\le\|u\|\,\|w\|$. The frame is $f_a=e_a$ ($a\le\varrho$), $f_n=z$, numbered $1,\dots,n$ as in \S\ref{p5:B3d:ss:inputs}; thus
$h(f_a,f_b)=-E_{ab}$, where $E=E_{nn}$ is the matrix unit. For $g\in G_1$ and $Z\in M_n(\C)$ we put
\[
Z(g)=\bigl(h(f_a,gf_b)\bigr)_{a,b\le n},\qquad \pVocg(Z)=|\det Z|^2-|D_{n-1}(Z)|^2,\qquad \Omega_1=\{Z:\ \pVocg(Z)>0\},
\]
$D_{n-1}$ the leading principal minor of order $n-1$ ($D_0=1$). For invertible $Z$ let $\zeta_Z=\epsilon_n^{\mathsf T}Z^{-1}$ be the last row of $Z^{-1}$,
$\xi_Z=(Z^{-1})_{nn}$ its last entry, and, if $|\xi_Z|<1$, $\theta_Z=(1-|\xi_Z|^2)^{1/2}\in(0,1]$. Further
\[
\pVocFix=\{s\in G_1:\ sf_a=f_a\ (a\le n)\},\qquad \pVocUo=\sfU\cap\pVocFix,\qquad
\pVocBox(\rho)=\{y\in G_1:\ \|y^{-1}f_a\|\le\rho\ (a\le n)\}.
\]
For $u\in\sfU$ let $\pVocN(u)\in M_n(\C)$ be defined by $uf_b=\sum_a\pVocN(u)_{ab}f_a$ (it exists by Lemma~\ref{p5:gf:oc-cell}(b)), and let
$\mathsf N_n$ be the group of upper unitriangular $n\times n$ matrices, with the Lebesgue measure $dx$ in its strictly upper entries.

\begin{lemma}[\NumberTag{LIN}\enspace frame products at one place]\label{p5:gf:oc-cell}
\textup{(a)} If $Z$ is invertible, $\xi_Z=D_{n-1}(Z)/\det Z$ and $\pVocg(Z)=|\det Z|^2(1-|\xi_Z|^2)$. Hence $\Omega_1=\{Z:\det Z\ne0,\ |\xi_Z|<1\}$,
and $\pVocg(Z)=|\det Z|^2\theta_Z^2$ on $\Omega_1$.
\textup{(b)} For $g\in G_1$, $s,s'\in\pVocFix$ and $u\in\sfU$: $Z(sgs')=Z(g)$, $Z(g^{-1})=Z(g)^*$, and $\sfU$ preserves $\langle f_1,\dots,f_n\rangle$;
$\pVocN(u)$ is upper unitriangular, $u\mapsto\pVocN(u)$ is a homomorphism $\sfU\to\mathsf N_n$ with kernel $\pVocUo$, and
$Z(ug)=\pVocN(u^{-1})^*Z(g)$. The value of $\pVocg$ is the same at $Z(g)$, $Z(g^{-1})$, $Z(ug)$ and $Z(sgs')$.
\textup{(c)} For all $g,y\in G_1$: $|Z(g)_{ab}|\le\|y^{-1}f_a\|\,\|(g^{-1}y)^{-1}f_b\|$.
\textup{(d)} Let $\pVocM\ge8n$, $|Z_{ab}|\le\pVocM^2$ for all $a,b$, and $\pVocg(Z)\ge\pVocM^{-1}$. Then $Z\in\Omega_1$ and
$\|Z\|,\|Z^{-1}\|,\theta_Z^{-1}\le\pVocM^{3n+1}$.
\textup{(e)} Under the hypotheses of \textup{(d)} let $P\ge2\pVocM^{3n+1}$. Every $Y\in M_n(\C)$ with $\|Y-Z\|\le P^{-6}$ lies in $\Omega_1$,
and $\pVocg(Y)\ge\pVocg(Z)/2$ and $\|Y\|,\|Y^{-1}\|,\theta_Y^{-1}\le P$.
\textup{(f)} If $n\le\rho$ and $|Z_{ab}|\le\rho^2$ for all $a,b$, then $\pVocg(Z)\le\rho^{6n}$.
\end{lemma}

\begin{proof}
(a) By Cramer's rule $(Z^{-1})_{nn}$ is the $(n,n)$ cofactor, which is $D_{n-1}(Z)$, divided by $\det Z$; multiply out. If $\det Z=0$ then
$\pVocg(Z)=-|D_{n-1}(Z)|^2\le0$.

(b) $h(f_a,sgs'f_b)=h(s^{-1}f_a,gf_b)=h(f_a,gf_b)$, and $h(f_a,g^{-1}f_b)=h(gf_a,f_b)=\overline{h(f_b,gf_a)}$. An element $u\in\sfU$ stabilises the
flag $\langle e_1\rangle\subset\dots\subset\langle e_1,\dots,e_\varrho\rangle$ with trivial action on its graded pieces, so
$ue_b\in e_b+\langle e_c:c<b\rangle$; and as $z\in A^\perp$ ($A=\langle e_1,\dots,e_\varrho\rangle$) and $u$ acts trivially on $A^\perp/A$,
$uz\in z+A$. So $\pVocN(u)$ is defined and upper unitriangular, $\pVocN(uu')=\pVocN(u)\pVocN(u')$, and $\pVocN(u)=1$ if and only if $u$
fixes every $f_a$. Next $Z(ug)_{ab}=h(u^{-1}f_a,gf_b)=\sum_c\overline{\pVocN(u^{-1})_{ca}}\,Z(g)_{cb}$. Finally, $\det$ and $D_{n-1}$ are
replaced by their conjugates under $Z\mapsto Z^*$, and are unchanged under $Z\mapsto LZ$ for lower unitriangular $L=\pVocN(u^{-1})^*$,
because the leading $l\times l$ block of $LZ$ is the product of the leading blocks of $L$ and $Z$.

(c) $h(f_a,gf_b)=h(y^{-1}f_a,y^{-1}gf_b)$ and $y^{-1}g=(g^{-1}y)^{-1}$.

(d) $\|Z\|\le\|Z\|_{\mathrm F}\le n\pVocM^2\le\pVocM^3$ and $|\det Z|\le\|Z\|^n\le\pVocM^{3n}$. As $\pVocg(Z)>0$, (a) gives $Z\in\Omega_1$ and
$\pVocM^{-1}\le|\det Z|^2\theta_Z^2$ with $\theta_Z\le1$; hence $|\det Z|^{-1}\le\pVocM^{1/2}$ and $\theta_Z^{-1}\le\pVocM^{1/2}|\det Z|\le\pVocM^{3n+1}$.
The cofactors are determinants of $(n-1)$-square matrices whose columns have Euclidean norm $\le\sqrt n\,\pVocM^2\le\pVocM^3$, so by Hadamard's
inequality they are at most $\pVocM^{3n-3}$; hence $\|Z^{-1}\|=\|\operatorname{adj}Z\|/|\det Z|\le n\pVocM^{3n-3}\pVocM^{1/2}\le\pVocM^{3n+1}$.

(e) Put $T=\pVocM^{3n+1}\ (\ge8n)$ and $\delta=\|Y-Z\|\le P^{-6}\le2^{-6}T^{-6}$. With $E'=Z^{-1}(Y-Z)$, $\|E'\|\le T\delta\le1/64$, so
$Y=Z(1+E')$ is invertible, $\|Y^{-1}\|\le\frac{64}{63}T\le P$, $\|Y\|\le T+1\le P$, and
$\|Y^{-1}-Z^{-1}\|=\|Y^{-1}(Z-Y)Z^{-1}\|\le2T^2\delta=:\eta\le1$. Hence $|\xi_Y-\xi_Z|\le\eta$ and, as $|\xi_Z|<1$,
$|\xi_Y|^2\le|\xi_Z|^2+3\eta$, so $1-|\xi_Y|^2\ge\theta_Z^2-6T^2\delta\ge\theta_Z^2(1-6T^4\delta)\ge\frac{63}{64}\theta_Z^2>0$. Thus
$Y\in\Omega_1$ and $\theta_Y^{-1}\le\frac87T\le P$. The eigenvalues of $1+E'$ have modulus $\ge1-\|E'\|$, so
$|\det(1+E')|\ge(1-T\delta)^n\ge1-nT\delta\ge\frac{63}{64}$, and $\pVocg(Y)=|\det Z|^2|\det(1+E')|^2\theta_Y^2\ge(\frac{63}{64})^3\pVocg(Z)\ge\pVocg(Z)/2$.

(f) $\|Z\|\le n\rho^2\le\rho^3$, and $\pVocg(Z)\le|\det Z|^2\le\|Z\|^{2n}$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the fixer of the frame; Eichler coordinates]\label{p5:gf:oc-fixer}
\textup{(a)} $\pVocFix=\pVblH\cdot\pVocUo\subset\pVblR$, and $\pVocUo$ is normal in $\sfU$.

\textup{(b)} For $\omega\in\C^{k\times\varrho}$ and $\mu\in M_\varrho(\C)$ with $\mu+\mu^*=\omega^*\omega$ let $u(\omega,\mu)$ be the linear map
fixing $e_a$ and $z$, with $u(\omega,\mu)x_j=x_j+\sum_a\overline{\omega_{ja}}\,e_a$ and
$u(\omega,\mu)e^*_b=e^*_b-\sum_j\omega_{jb}x_j-\sum_a\mu_{ab}e_a$. Then $(\omega,\mu)\mapsto u(\omega,\mu)$ is a bijection onto $\pVocUo$,
\[
u(\omega,\mu)u(\omega',\mu')=u(\omega+\omega',\mu+\mu'+\omega^*\omega'),\qquad u(\omega,\mu)^{-1}=u(-\omega,\mu^*),
\]
$\max(\|\omega\|,\|\mu\|)\le\|u(\omega,\mu)\|\le1+2\|\omega\|+\|\mu\|$, $h\,u(\omega,\mu)h^{-1}=u(h\omega,\mu)$ for $h\in\pVblH=U(k)$, and
$\delta_t\colon u(\omega,\mu)\mapsto u(t\omega,t^2\mu)$ $(t>0)$ is an automorphism of $\pVocUo$.

\textup{(c)} Let $du^\circ$ be Lebesgue measure in the coordinates $(\omega,s)$, $s=\mu-\frac12\omega^*\omega$ (skew-hermitian), with $dx\,dy$
on each entry of $\omega$ and on each $s_{ab}$, $a<b$, and $dt$ on each $\Im s_{aa}$. It is invariant under left and right translations,
inversion and conjugation by $\pVblH$, and $\delta_t$ multiplies it by $t^{d_{\mathrm{hom}}}$, $d_{\mathrm{hom}}=2\varrho(k+\varrho)\le r^2$ (the homogeneous dimension).

\textup{(d)} For $x\in\mathsf N_n$ let $\ell(x)\in\sfU$ be the element whose free coordinates (N3) in the rows $e_a$ and the columns $e_b$
($b>a$) and $z$ are the strictly upper entries of $x$, all other free coordinates being $0$. Then $\pVocN(\ell(x))=x$, and for Borel $F\ge0$
on $\sfU$, $\int_\sfU F\,du=\int_{\mathsf N_n}\int_{\pVocUo}F(u\,\ell(x))\,du^\circ(u)\,dx$.

\textup{(e)} There is a Borel $\chi\colon G_1\to(0,\infty)$ with $\int_{\pVocUo}\chi(uy)\,du^\circ(u)=1$ for every $y\in G_1$.

\textup{(f)} For Borel $F\ge0$ on $G_1$: $\int_{\pVblH}\int_{\pVocUo}F((uh)^{-1})\,du^\circ\,dh=\int_{\pVblH}\int_{\pVocUo}F(uh)\,du^\circ\,dh$.
\end{lemma}

\begin{proof}
(a) Let $s\in\pVocFix$. It fixes $A$ pointwise, so it preserves $A^\perp$ and induces an isometry of $A^\perp/A=X_0\perp\C z$ fixing $z$,
hence one of $X_0$; let $h\in\pVblH$ act by it on $X_0$ and trivially on $e_a,z,e^*_a$. Then $h^{-1}s$ fixes every $e_a$ and acts trivially on
$A^\perp/A$, so it lies in $\sfU$, and it fixes the frame. Thus $s\in\pVblH\pVocUo$; the converse inclusion is clear. Normality: $\pVocUo$ is the
kernel of $\pVocN$ (Lemma~\ref{p5:gf:oc-cell}(b)).

(b) Write $u=u(\omega,\mu)$. Using $h(e_a,e^*_b)=\delta_{ab}$, $h(x_i,x_j)=\delta_{ij}$ and $h$ conjugate-linear in the first variable:
$h(ux_i,ux_j)=\delta_{ij}$; $h(ux_j,ue^*_b)=-\omega_{jb}+\omega_{jb}=0$; $h(ue^*_a,ue^*_b)=-\mu_{ab}-\overline{\mu_{ba}}+(\omega^*\omega)_{ab}=0$; and the
images of $e_a$, $z$ have the old products with all images, as the added terms lie in $\langle e_c,x_j\rangle$, which is orthogonal to $e_a$ and $z$.
So $u\in G_1$; it fixes the frame, stabilises the flag with trivial action on the graded pieces and acts trivially on $A^\perp/A$, so
$u\in\pVocUo$. Conversely let $u\in\pVocUo$. As $u$ acts trivially on $A^\perp/A$ and fixes $A$, $ux_j=x_j+\sum_a c_{aj}e_a$; put
$\omega_{ja}=\overline{c_{aj}}$, so $u^{-1}x_j=x_j-\sum_ac_{aj}e_a$. The coefficients of $ue^*_b$ along $e^*_a$, $z$, $x_j$ are
$h(e_a,ue^*_b)=h(u^{-1}e_a,e^*_b)=\delta_{ab}$, $-h(z,ue^*_b)=-h(z,e^*_b)=0$ and $h(x_j,ue^*_b)=h(u^{-1}x_j,e^*_b)=-\omega_{jb}$; call
$-\mu_{ab}$ its coefficient along $e_a$. Then $u=u(\omega,\mu)$, and $h(ue^*_a,ue^*_b)=0$ is the constraint. The product formula follows by
applying both sides to $x_j$ and $e^*_b$, and gives the inverse because $\mu+\mu^*-\omega^*\omega=0$. In the basis, $\omega^*$ (columns
$x_j$, rows $e_a$), $-\omega$ (columns $e^*_b$, rows $x_j$) and $-\mu$ (columns $e^*_b$, rows $e_a$) are off-diagonal blocks of the matrix
of $u$, and $u-1$ is their sum; a block has operator norm at most that of the matrix. The formula for $huh^{-1}$ follows by applying it to $e^*_b$
and $x_j$, and the constraint and the product formula are homogeneous for $(\omega,\mu)\mapsto(t\omega,t^2\mu)$.

(c) In the coordinates $(\omega,s)$ the left translation by $u(\omega_0,\mu_0)$ is
$(\omega,s)\mapsto(\omega_0+\omega,\ s_0+s+\frac12(\omega_0^*\omega-\omega^*\omega_0))$ and the right translation is
$(\omega,s)\mapsto(\omega+\omega_0,\ s+s_0+\frac12(\omega^*\omega_0-\omega_0^*\omega))$: affine maps whose linear parts
$(\omega,s)\mapsto(\omega,s+L(\omega))$ have determinant $1$. Inversion is $(\omega,s)\mapsto(-\omega,-s)$ (as $\mu^*-\frac12\omega^*\omega=-s$),
conjugation by $h$ is $(\omega,s)\mapsto(h\omega,s)$ with $h$ unitary, and $\delta_t$ is $(\omega,s)\mapsto(t\omega,t^2s)$; $\omega$ has
$2k\varrho$ and $s$ has $\varrho^2$ real coordinates. Finally $r^2\ge(k+2\varrho)\cdot2\varrho\ge d_{\mathrm{hom}}$.

(e) Let $y\in G_1$. For $u=u(\omega,\mu)$, $\|uy\|\ge\|u\|/\|y^{-1}\|=\|u\|/\|y\|$ (on $G_1$, $y^{-1}=J_1y^{\mathsf H}J_1$ with $J_1$ a signed permutation matrix, so $\|y^{-1}\|=\|y\|$) and $\|u\|\ge\max(\|\omega\|,\|\mu\|)\ge\max(\|\omega\|,\|s\|)$ (as
$s=\frac12(\mu-\mu^*)$). Hence $\Xi(y)=\int_{\pVocUo}e^{-\|uy\|^2}du^\circ$ is positive and finite (the integrand is at most a Gaussian in the
finitely many real coordinates), and Borel in $y$ by Tonelli's theorem. By right invariance, $\Xi(cy)=\Xi(y)$ for $c\in\pVocUo$. Put
$\chi(y)=e^{-\|y\|^2}/\Xi(y)$; then $\int\chi(cy)\,du^\circ(c)=\Xi(y)^{-1}\int e^{-\|cy\|^2}du^\circ(c)=1$.

(d) Both sides are computed in the free coordinates of (N3). For $u=u(\omega,\mu)\in\pVocUo$ and $x\in\mathsf N_n$ consider the coordinates of
$u\ell(x)$. Its frame coordinates are the strictly upper entries of $\pVocN(u\ell(x))=\pVocN(\ell(x))=x$. Its coordinates in the columns $x_j$
are $\overline\omega$, because $\ell(x)x_j=x_j$ (an element of $\sfU$ maps $x_j$ into $x_j+A$, and these coordinates of $\ell(x)$ are $0$), so
$u\ell(x)x_j=ux_j$. In the columns $e^*_b$: write $\ell(x)e^*_b=\sum_cL'_{cb}e^*_c+w_b+\sum_aC_{ab}e_a$ with $w_b\in\langle x_j,z\rangle$; $L'$, $w$,
$C$ depend only on $x$, and $L'$ is lower unitriangular, since $L'_{ab}=h(e_a,\ell(x)e^*_b)=h(\ell(x)^{-1}e_a,e^*_b)$ and
$\ell(x)^{-1}e_a\in e_a+\langle e_c:c<a\rangle$. The coefficient of $e_a$ in $u\ell(x)e^*_b$ is therefore $-(\mu L')_{ab}$ plus a function of
$(\omega,x)$, i.e.\ $-(sL')_{ab}+p_{ab}(\omega,x)$, and $(sL')_{ab}=s_{ab}+\sum_{c>b}s_{ac}L'_{cb}$. So each free coordinate of $u\ell(x)$ in the
columns $e^*_b$ (the entries $a<b$ and the imaginary parts of the diagonal entries) is minus the corresponding coordinate of $s$, plus a
function of $\omega$, $x$ and of the coordinates $s_{ac}$ with $c$ larger than the column index. Ordering the coordinates of $s$ by decreasing
column index, the map $\Psi\colon(u,x)\mapsto u\ell(x)$ is, in these coordinates, a smooth map with block triangular Jacobian matrix whose
diagonal blocks are $\mathrm{id}$, $\omega\mapsto\overline\omega$ and $-\mathrm{id}$, all of determinant $\pm1$. It is a bijection
$\pVocUo\times\mathsf N_n\to\sfU$, with inverse $u'\mapsto(u'\ell(\pVocN(u'))^{-1},\pVocN(u'))$ (Lemma~\ref{p5:gf:oc-cell}(b)). By the change of
variables formula and (N3), $du$ is the image of $du^\circ\otimes dx$ under $\Psi$.

(f) For fixed $h$, $(uh)^{-1}=(h^{-1}u^{-1}h)h^{-1}$, and $u\mapsto h^{-1}u^{-1}h$ preserves $du^\circ$ by (c); then $h\mapsto h^{-1}$ preserves $dh$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the Gram section]\label{p5:gf:oc-section}
For $Z\in\Omega_1$ let $Y(Z)\in M_n(\C)$ have the entries $Y_{ab}=-\frac12\overline{(\zeta_Z)_a}(\zeta_Z)_b$ ($a,b<n$),
$Y_{an}=-\overline{(\zeta_Z)_a}\,\xi_Z$ ($a<n$), $Y_{nb}=0$; let $f^\vee_c(Z)=e^*_c+\sum_aY_{ac}f_a$ ($c<n$) and
$f^\vee_n(Z)=-z+\theta_Zx_1+\sum_aY_{an}f_a$, and $g_b(Z)=\sum_cZ_{cb}f^\vee_c(Z)$. Let $W'=Z^*$ $(\in\Omega_1)$ and let $\gamma_Z$ be the linear
map with
\[
\gamma_Zf_b=g_b(Z),\qquad \gamma_Zf^\vee_c(W')=\sum_af_a\,(W'^{-1})_{ac},\qquad \gamma_Zx_i=x_i\ (i\ge2).
\]
\textup{(a)} $\gamma_Z\in G_1$, $Z(\gamma_Z)=Z$, and $Z\mapsto\gamma_Z$ is smooth on the open set $\Omega_1$.
\textup{(b)} If $P\ge8$ and $\|Z\|,\|Z^{-1}\|,\theta_Z^{-1}\le P$, then $\|\gamma_Z\|\le P^7$ and the real derivative satisfies
$\|D\gamma_Z(E_0)\|\le P^{11}\|E_0\|$ for $E_0\in M_n(\C)$.
\textup{(c)} If $g\in G_1$ and $Z(g)=Z\in\Omega_1$, then $g=s_1\gamma_Zs_2$ with $s_1,s_2\in\pVocFix$.
\textup{(d)} Let $z'\in G_1$, $w\in\sfU$, $y=w\gamma_Zz'$ and $Z'=Z(w\gamma_Z)$. For $a\le\varrho$,
\[
z'^{-1}e^*_a=\sum_c(Z'^{-*})_{ca}\,y^{-1}f_c+\tfrac12\sum_{c<n}(Z^{-1})_{cn}(Z^{-*})_{na}\,z'^{-1}f_c .
\]
\end{lemma}

\begin{proof}
(a) Write $f^\vee=D+FY$ with $D=(e^*_1,\dots,e^*_\varrho,-z+\theta_Zx_1)$ and $F=(f_1,\dots,f_n)$ (matrices of column vectors). Then
$h(D_c,D_d)=-|\xi_Z|^2E_{cd}$, $h(D_c,f_a)=\delta_{ac}$ and $h(f_a,f_b)=-E_{ab}$, so, as the last row of $Y$ is $0$,
\[
h(f_a,f^\vee_c)=\delta_{ac},\qquad \bigl(h(f^\vee_c,f^\vee_d)\bigr)_{c,d}=-|\xi_Z|^2E+Y+Y^*=-\zeta_Z^*\zeta_Z
\]
(compare entries: $(Y+Y^*)_{ab}=-\overline{(\zeta_Z)_a}(\zeta_Z)_b$ for $(a,b)\ne(n,n)$, and $(\zeta_Z)_n=\xi_Z$). Hence $h(f_a,g_b)=Z_{ab}$ and
the Gram matrix of $g=f^\vee Z$ is $-Z^*\zeta_Z^*\zeta_ZZ=-E$, that of $f$. The same holds for $W'$: $h(f_a,f^\vee_c(W'))=\delta_{ac}$, Gram matrix
$-\zeta_{W'}^*\zeta_{W'}$; and $\theta_{W'}=\theta_Z$ as $\xi_{W'}=\overline{\xi_Z}$. The family $S=(f,f^\vee(W'),x_2,\dots,x_k)$ is a basis, since
$f^\vee_c(W')\equiv e^*_c$ ($c<n$) and $f^\vee_n(W')\equiv\theta_Zx_1$ modulo $\langle f\rangle$, and $\theta_Z>0$. Its Gram matrix is
$\begin{psmallmatrix}-E&1&0\\1&-\zeta_{W'}^*\zeta_{W'}&0\\0&0&1\end{psmallmatrix}$. The image family $(g,FW'^{-1},x_2,\dots,x_k)$ has the same Gram
matrix: $h(g_b,(FW'^{-1})_c)=\sum_{c'}\overline{Z_{c'b}}\,(W'^{-1})_{c'c}=(Z^*Z^{-*})_{bc}=\delta_{bc}$, the Gram matrix of $FW'^{-1}$ is
$-W'^{-*}EW'^{-1}=-\zeta_{W'}^*\zeta_{W'}$, and $x_i$ ($i\ge2$) is orthogonal to $e_a,e^*_a,z,x_1$. A linear map carrying a basis to a family with
the same Gram matrix preserves $h$; so $\gamma_Z\in G_1$, and $Z(\gamma_Z)=(h(f_a,g_b))=Z$. In matrix form, with $F'=(e^*_1,\dots,e^*_\varrho,x_1)$,
$\Delta=\operatorname{diag}(1,\dots,1,\theta_Z)$ and $f^\vee(W')=F'\Delta+F(Y(W')-E)$,
\begin{equation}\label{p5:gf:oc-eq:section}
\gamma_Z=GF^*+B\Delta^{-1}F'^*+(1-FF^*-F'F'^*),\qquad G=f^\vee(Z)Z,\quad B=FW'^{-1}-G\,(Y(W')-E),
\end{equation}
where $F^*,F'^*$ are Euclidean adjoints (coordinate projections). Every ingredient is a smooth function of the real coordinates of $Z$ on
$\Omega_1$ (note $\theta_Z>0$ there).

(b) Use operator norms; $\|F\|=\|F'\|=1$. $\|\zeta_Z\|\le\|Z^{-1}\|\le P$, and $|Y_{ab}|\le|(\zeta_Z)_a||(\zeta_Z)_b|$ gives
$\|Y(Z)\|\le\|Y(Z)\|_{\mathrm F}\le\|\zeta_Z\|^2\le P^2$; likewise for $W'$. $D$ has orthogonal columns of length $\le\sqrt2$, so
$\|f^\vee(Z)\|\le\sqrt2+P^2$, $\|G\|\le2P^3$, $\|B\|\le P+2P^3(P^2+1)\le5P^5$, and
$\|\gamma_Z\|\le2P^3+5P^6+1\le P^7$. For the derivative in a direction $E_0$ with $\|E_0\|\le1$ (a prime denotes it):
$\|(Z^{-1})'\|=\|Z^{-1}E_0Z^{-1}\|\le P^2$, so $\|\zeta_Z'\|,|\xi_Z'|\le P^2$, and the same for $W'$; $|\theta_Z'|=|\Re(\overline{\xi_Z}\xi_Z')|/\theta_Z\le P^3$;
$|(\theta_Z^{-1})'|\le P^5$; $\|Y'\|_{\mathrm F}\le2\|\zeta'\|\|\zeta\|\le2P^3$; $\|f^\vee(Z)'\|\le|\theta_Z'|+\|Y'\|\le3P^3$;
$\|G'\|\le3P^3\cdot P+(\sqrt2+P^2)\le4P^4$; $\|B'\|\le P^2+4P^4(P^2+1)+2P^3\cdot2P^3\le9P^6$; $\|(B\Delta^{-1})'\|\le9P^6\cdot P+5P^5\cdot P^5\le6P^{10}$; so
$\|\gamma_Z'\|\le4P^4+6P^{10}\le P^{11}$. (We used $P\ge8$ in the absorptions.)

(c) The Gram matrix of the $2n$-tuple $(f,gf)$ is $\Gamma=\begin{psmallmatrix}-E&Z\\Z^*&-E\end{psmallmatrix}$, and the same holds for $(f,\gamma_Zf)$ by
(a). Exchanging the two block columns and taking the Schur complement of the invertible block $Z$,
$\det\Gamma=(-1)^n\det Z\,\det(Z^*-EZ^{-1}E)=(-1)^n\det Z\,(\overline{\det Z}-\xi_Z\overline{D_{n-1}(Z)})=(-1)^n\pVocg(Z)\ne0$
(expand $\det(Z^*-\xi_ZE)$ along the last column and use (a) of Lemma~\ref{p5:gf:oc-cell}). So $V=\langle f,\gamma_Zf\rangle$ and
$V'=\langle f,gf\rangle$ are nondegenerate of dimension $2n$, and the linear map $\phi\colon V\to V'$, $f_a\mapsto f_a$, $\gamma_Zf_b\mapsto gf_b$,
is an isometry. By Sylvester's law of inertia (signatures add over orthogonal sums) $V^\perp$ and $V'^\perp$ are nondegenerate with the same
dimension and signature, hence isometric (diagonalise both); let $\psi\colon V^\perp\to V'^\perp$ be an isometry. Then $s_1=\phi\oplus\psi\in G_1$
fixes the frame and $s_1\gamma_Zf=gf$; so $s_2=\gamma_Z^{-1}s_1^{-1}g$ fixes the frame, and $g=s_1\gamma_Zs_2$.

(d) By \eqref{p5:gf:oc-eq:section}, for $a<n$, $\gamma_Ze^*_a=(FW'^{-1})_a-(\gamma_ZF\,(Y(W')-E))_a$, because $\Delta^{-1}$ fixes the
$a$-th coordinate and $G=\gamma_ZF$. Apply $y^{-1}w=z'^{-1}\gamma_Z^{-1}$, i.e.\ $z'^{-1}=y^{-1}w\gamma_Z$:
$z'^{-1}e^*_a=\sum_c(\pVocN(w)W'^{-1})_{ca}\,y^{-1}f_c-\sum_c(Y(W')-E)_{ca}\,z'^{-1}f_c$. Now $Z'=\pVocN(w^{-1})^*Z$
(Lemma~\ref{p5:gf:oc-cell}(b)), so $Z'^{-*}=\pVocN(w)Z^{-*}=\pVocN(w)W'^{-1}$; and for $a<n$, $E_{ca}=0$ and
$-Y(W')_{ca}=\frac12\overline{(\zeta_{W'})_c}(\zeta_{W'})_a=\frac12(Z^{-1})_{cn}(Z^{-*})_{na}$ ($c<n$), $Y(W')_{na}=0$, since
$(\zeta_{W'})_c=(Z^{-*})_{nc}=\overline{(Z^{-1})_{cn}}$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace norm from a frame and its dual]\label{p5:gf:oc-norm}
If $y\in G_1$, $L\ge1$, $\|y^{-1}f_a\|\le L$ $(a\le n)$ and $\|y^{-1}e^*_a\|\le L$ $(a\le\varrho)$, then $\|y\|+1\le8nL$.
\end{lemma}

\begin{proof}
Let $A_0=y^{-1}$. From $y^*J_1y=J_1$ we get $A_0J_1A_0^*=J_1$, so $A_0A_0^*=J_1+A_0(1-J_1)A_0^*$ and
$\|A_0\|^2\le1+\|A_0(1-J_1)\|\,\|A_0\|$. The columns of $1-J_1$ are $0$ (at $x_j$), $2z$, and $\pm(e_a-e^*_a)$, so, bounding an operator norm by the
sum of the norms of the columns, $\|A_0(1-J_1)\|\le(4\varrho+2)L$. As $\|A_0\|\ge1$, $\|y\|=\|A_0\|\le1+(4\varrho+2)L$, and
$\|y\|+1\le2+(4\varrho+2)L\le8nL$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace unfolding with bounded frame matrices]\label{p5:gf:oc-unfold}
Let $w,\phi\colon G_1\to[0,\infty]$ be Borel, $w$ left $\pVblR$-invariant, $K\ge0$, $R'\ge1$, with $\int_{\pVocUo}\phi(uy)\,du^\circ\le K$ for all
$y$, and such that $\phi(y)\ne0\ne\phi(uy)$ with $u\in\sfU$ implies $|\pVocN(u)_{ab}|\le R'$ for all $a,b$. Then
$\int_{G_1}\phi w\,dg\le K(2R')^{2n^2}\int_{\sfU\backslash G_1}w\,d\dot y$.
\end{lemma}

\begin{proof}
By \eqref{p5:B2a:eq:quotient} and the invariance of $w$, $\int\phi w\,dg=\int_{\sfU\backslash G_1}w(y)\int_\sfU\phi(uy)\,du\,d\dot y$, so it
suffices to show $\int_\sfU\phi(uy)\,du\le K(2R')^{2n^2}$ for every $y$. If $\phi(uy)=0$ for all $u$ there is nothing to prove; otherwise fix
$u_1$ with $\phi(u_1y)\ne0$ and put $y'=u_1y$. By right invariance of $du$ and Lemma~\ref{p5:gf:oc-fixer}(d),
$\int_\sfU\phi(uy)\,du=\int_{\mathsf N_n}\int_{\pVocUo}\phi(u\ell(x)y')\,du^\circ dx$. The inner integral is $\le K$, and it vanishes unless
$\phi(u\ell(x)y')\ne0$ for some $u$, in which case the hypothesis at $y'$ gives $|x_{ab}|=|\pVocN(u\ell(x))_{ab}|\le R'$. The strictly upper
entries of such $x$ range over a product of $n(n-1)/2$ discs of area $\pi R'^2\le(2R')^2$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{LIN}\enspace a tube along $\pVocUo$]\label{p5:gf:oc-tube}
For $\rho'>0$ let $\mathcal B(\rho')=\{u(\omega,\mu)\in\pVocUo:\|\omega\|\le\rho',\ \|\mu\|\le\rho'^2\}$. Let $P_1\ge8r$, $\rho_0=r^2P_1^2$,
$\Omega'=\mathcal B(\rho_0)$ and $\mathcal A=\Omega'\cdot\{g\in G_1:\|g\|\le P_1\}$. Then $\mathcal A$ is compact, $0<du^\circ(\Omega')<\infty$,
$\|u\|\le P_1^8$ on $\Omega'$, $\|y\|\le P_1^9$ on $\mathcal A$, $du^\circ\{u\in\pVocUo:uy\in\mathcal A\}\le3\,du^\circ(\Omega')$ for every $y$, and,
for every Bessel system $(I,\tau,W,\Wb,d)$, $\int_{\mathcal A}|W|^2dg\le3\,du^\circ(\Omega')\,(2P_1^{18})^{2n^2}|I|$.
\end{lemma}

\begin{proof}
By Lemma~\ref{p5:gf:oc-fixer}(b): $\mathcal B(\rho')\mathcal B(\rho'')\subset\mathcal B(\rho'+\rho'')$, as
$\|\mu+\mu'+\omega^*\omega'\|\le\rho'^2+\rho''^2+\rho'\rho''$; $u\in\mathcal B(\|u\|)$, as $\|u\|\ge1$; $\|u\|\le(1+\rho')^2$ on $\mathcal B(\rho')$; and
$\mathcal B(\rho')=\delta_{\rho'}\mathcal B(1)$, so $du^\circ(\mathcal B(\rho'))=\rho'^{d_{\mathrm{hom}}}\,du^\circ(\mathcal B(1))$, where $\mathcal B(1)$ is a compact
neighbourhood of $1$ (in the coordinates, $\|s\|\le\|\mu\|+\frac12\|\omega\|^2$). As $r\le P_1/8$, $1+\rho_0\le P_1^4$, which gives the two norm
bounds; $\mathcal A$ is compact as the image of a compact set under multiplication. Slices: if $u_1y=c_1g_1\in\mathcal A$
($c_1\in\Omega'$, $\|g_1\|\le P_1$), put $g=c_1^{-1}u_1\in\pVocUo$, so $gy=g_1$. If also $uy=cg'$ ($c\in\Omega'$, $\|g'\|\le P_1$), then
$c^{-1}ug^{-1}=g'g_1^{-1}$ has norm $\le P_1^2$, so $ug^{-1}\in\mathcal B(\rho_0)\mathcal B(P_1^2)\subset\mathcal B(\rho_0+P_1^2)$. By right invariance,
the slice has measure $\le(1+r^{-2})^{d_{\mathrm{hom}}}\,du^\circ(\Omega')\le e\,du^\circ(\Omega')$, as $d_{\mathrm{hom}}\le r^2$. Mass: apply Lemma~\ref{p5:gf:oc-unfold} with
$\phi=\mathbf 1_{\mathcal A}$, $w=|W|^2$ (left $\pVblR$-invariant by \ref{p5:def:besselsystem:bessel}, $\tau$ unitary), $K=3\,du^\circ(\Omega')$, and
$R'=P_1^{18}$: if $y,uy\in\mathcal A$ then $\|u\|\le\|uy\|\,\|y^{-1}\|\le P_1^{18}$, and the entries of $\pVocN(u)$ are entries of the matrix of $u$.
Finally $\int_{\sfU\backslash G_1}|W|^2=|I|$ by \ref{p5:def:besselsystem:norm}.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Sobolev's inequality on a cube]\label{p5:gf:oc-sobolev}
Let $D\ge1$, $0<\varepsilon\le1$, $Q=[0,\varepsilon]^D$, $(\mathcal X,\mu)$ a $\sigma$-finite measure space, $\Lambda$ a finite alphabet and $C\ge0$.
For every finite word $w$ over $\Lambda$ let $f_w\colon Q\times\mathcal X\to\C^I$ be Borel, of class $C^1$ in $x$ on a neighbourhood of $Q$ for
each fixed point of $\mathcal X$, with $|\partial_jf_w(x,\cdot)|\le C\sum_{l\in\Lambda}|f_{lw}(x,\cdot)|$ for all $j\le D$ and $x\in Q$ ($lw$ is
$w$ preceded by $l$). Then, with $a_\varepsilon=\frac2\varepsilon(1+\varepsilon^2C^2|\Lambda|^2)$,
\[
\int_{\mathcal X}|f_\varnothing(0,\cdot)|^2d\mu\le a_\varepsilon^D\max_{|w|\le D}\int_{\mathcal X}\int_Q|f_w(x,\cdot)|^2\,dx\,d\mu .
\]
\end{lemma}

\begin{proof}
For a $C^1$ function $g$ on $[0,\varepsilon]$ and $t\in[0,\varepsilon]$, $|g(0)|\le|g(t)|+\int_0^\varepsilon|g'|$; averaging over $t$ and using
$(\alpha+\beta)^2\le2\alpha^2+2\beta^2$ and Cauchy--Schwarz, $|g(0)|^2\le\frac2\varepsilon\int_0^\varepsilon|g|^2+2\varepsilon\int_0^\varepsilon|g'|^2$. For
$0\le m\le D$ and a word $w$ let $I_m(w)=\int_{\mathcal X}\int_{[0,\varepsilon]^m}|f_w(x_1,\dots,x_m,0,\dots,0,\cdot)|^2$ and
$T_m=\max_{|w|\le m}I_m(w)$. Apply the one-variable inequality in $x_{m+1}$, with $|g'|^2\le C^2|\Lambda|\sum_l|f_{lw}|^2$, and integrate
(Tonelli): $I_m(w)\le\frac2\varepsilon\bigl(I_{m+1}(w)+\varepsilon^2C^2|\Lambda|\sum_lI_{m+1}(lw)\bigr)$. For $|w|\le m$ this gives
$T_m\le a_\varepsilon T_{m+1}$, and $T_0=\int|f_\varnothing(0,\cdot)|^2$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace (MV): the mean-value inequality along the frame-product map]\label{p5:gf:oc-mv}
Let $ds$ be the image of $du^\circ\otimes dh$ under $(u,h)\mapsto uh$ (a Haar measure of $\pVocFix=\pVocUo\pVblH$), $dZ$ Lebesgue measure on
$M_n(\C)$ (N1), $\gamma_Z$ the section of Lemma~\ref{p5:gf:oc-section}, and $c_G=\frac{\pVblvol_k}{\pVblvol_r}\cdot\frac{2\pi^k}{(k-1)!}$ the open-cell
constant of \S\ref{p5:B3ef:ss:constants}. For every Borel $f\colon G_1\to[0,\infty]$,
\[
\int_{\Omega_1}c_G\,\pVocg(Z)^{k-1}\int_{\pVocFix}\int_{\pVocFix}f(s'\gamma_Zs)\,ds\,ds'\,dZ\ \le\ \int_{G_1}f\,dg .
\]
\end{lemma}
\noindent\emph{Status.} (MV) is proved below (Lemmas~\ref{p5:gf:mv:dets}--\ref{p5:gf:mv:frames}
and the proof after them), with equality for $f$ vanishing outside $\{g:Z(g)\in\Omega_1\}$. It is applied to the frame $(f_1,\dots,f_n)$, whose fixer is
$\pVocFix$. The left side does not depend on the choice of the section, by Lemma~\ref{p5:gf:oc-section}(c) and the bi-invariance of $ds$ ($\pVocFix$ is
unimodular). For the relation to the work of Siegel, Weil and Braun see the paragraph at the head of the proof.
\providecommand{\pVmvHerm}{\mathrm{Herm}}
\providecommand{\pVmvSkew}{\mathrm{Skew}}
\providecommand{\pVmvP}{\mathcal P}

\emph{Idea of the proof.} Both sides are integrals over $G_1$ in disguise: the left side is the integral of $f$ along the map
$\Psi\colon(u',Z,v,u,h)\mapsto u'\gamma_{Z,v}uh$, where $v$ runs over the unit sphere of $\C^k$ (the direction of the $X_0$-component of
the last column of $g\mathbf f\,Z(g)^{-1}$) and $\gamma_{Z,v}$ is $\gamma_Z$ rotated by $\pVblH$. We show that $\Psi$ is injective and compute its Jacobian
against $dg$ in closed form. The Jacobian is computed by embedding $G_1$ in $M_r(\C)$ with Lebesgue measure, adding to the tangent
space of $G_1$ a complement on which the Gram map $\mathbf Y\mapsto\mathbf Y^*J_1\mathbf Y$ is the identity. The resulting determinant is block
triangular: one block involves only the frame columns and gives $2^{-n}\pVocg(Z)^{k-1}$, the other involves only the Lie algebra of the
fixer and gives the constant $2^{-(k+\varrho)}$. Hence (MV) holds, with equality for $f$ supported on $\{g:Z(g)\in\Omega_1\}$.

\emph{Relation to earlier work.} Computing Haar measure through the fibres of the Gram map on tuples of vectors is Siegel's method
\cite{Siegel1935}; the fibre measures of a submersion are defined and characterised in Weil's \cite[n$^\circ$~6, p.~13, formula~(7)]{Weil1965}
(a single local field, continuous functions of compact support on the submersive locus), and for positive definite hermitian forms over an
imaginary quadratic field the mass formula is Braun's \cite[Satz~V, p.~146]{Braun1941}, proved arithmetically, whose archimedean factors
$(2\pi)^j/(j-1)!$ correspond to the sphere volumes in $c_G$ (a consistency, not a source of (MV)).
(MV) is not stated in the parts of these sources that were read (Weil, n$^\circ$~6; Braun, \S\S10--11); it concerns frames with a degenerate Gram matrix in the indefinite group $U(k+\varrho,\varrho+1)$, with the
normalisations (N1)--(N3) and the Eichler measure $du^\circ$. What is changed here: we do not use fibre measures; the method is reduced to
an explicit Jacobian determinant at each point, with all constants computed. The adapted statement is the lemma above, proved here.

\medskip\noindent\textbf{Conventions.} Vectors of $V_1=\C^r$ are columns in the basis $e_1,\dots,e_\varrho,x_1,\dots,x_k,z,e^*_1,\dots,e^*_\varrho$,
and $h(u,w)=u^*J_1w$; $J_1$ is a real symmetric involution, so $J_1^{-1}=J_1$ and $J_1$ is unitary. We write $\mathbf e=(e_1,\dots,e_\varrho)$,
$\mathbf x=(x_1,\dots,x_k)$, $\mathbf f=(f_1,\dots,f_n)=(e_1,\dots,e_\varrho,z)$ and $D_0=(e^*_1,\dots,e^*_\varrho,-z)$ for the matrices with these columns, so
$Z(g)=\mathbf f^*J_1g\mathbf f$. We identify $v\in\C^k$ with $\mathbf xv\in X_0=\langle x_1,\dots,x_k\rangle$, and $h\in U(k)$ with the element of
$\pVblH\subset G_1$ that acts by $h$ on $X_0$ (i.e.\ $h\mathbf x=\mathbf xh$) and trivially on $e_a,z,e^*_a$. A tuple of $m$ vectors is a matrix
$\mathbf Y\in\C^{r\times m}$; its Gram matrix is $\Gamma(\mathbf Y)=\mathbf Y^*J_1\mathbf Y$. Throughout $E=E_{nn}$, $T_0=-E$ (the Gram matrix of
$\mathbf f$), and for $Z\in\Omega_1$ we use $\zeta_Z,\xi_Z,\theta_Z$ as defined before Lemma~\ref{p5:gf:oc-cell}; $k\ge1$, $\varrho\ge0$.

\emph{Coordinates and determinants.} $\C^{a\times b}$ carries the coordinates $\Re,\Im$ of the entries (N1). $\pVmvHerm_j$ (hermitian
$j\times j$ matrices) carries the coordinates $\Re H_{aa}$, $\Re H_{ab}$, $\Im H_{ab}$ ($a<b$), and $\pVmvSkew_j$ (skew-hermitian ones) the
coordinates $\Im S_{aa}$, $\Re S_{ab}$, $\Im S_{ab}$ ($a<b$), as in (N2). For a real-linear map $L$ between spaces with fixed coordinates and of
equal dimension, $|\det L|$ is the absolute value of the determinant of its matrix in these coordinates; it is multiplicative, and a
permutation of coordinates or a change of sign of some coordinates does not change it. We use three elementary facts.

\begin{lemma}[\NumberTag{LIN}\enspace three determinants]\label{p5:gf:mv:dets}
\textup{(i)} If $L$ is a $\C$-linear endomorphism of $\C^{a\times b}$, then $|\det L|=|\det_\C L|^2$. In particular $\mathbf Y\mapsto\mathbf YP$ on
$\C^{a\times b}$ ($P\in GL_b(\C)$) has $|\det|=|\det P|^{2a}$, and $\mathbf Y\mapsto g\mathbf Y$ ($g\in GL_a(\C)$) has $|\det|=|\det g|^{2b}$.
\textup{(ii)} For $P\in GL_j(\C)$ the map $H\mapsto P^*HP$ of $\pVmvHerm_j$ has $|\det|=|\det P|^{2j}$.
\textup{(iii)} The map $\pVmvSkew_j\times\pVmvHerm_j\to M_j(\C)$, $(S,H)\mapsto S+H$, has $|\det|=2^{j(j-1)}$. Consequently, for $c>0$,
$(S,H)\mapsto S+cH$ has $|\det|=2^{j(j-1)}c^{j^2}$.
\end{lemma}

\begin{proof}
(i) Both sides are multiplicative in $L$. Every $L\in GL_\C(\C^N)$ is a product of diagonal maps and elementary maps
$w\mapsto w+c\,w_q\epsilon_p$ ($p\ne q$). For the latter both sides are $1$ (the real matrix is unitriangular after ordering the coordinates);
for a diagonal map with entries $c_p$ the real matrix is block diagonal with blocks $\begin{psmallmatrix}\Re c_p&-\Im c_p\\\Im c_p&\Re c_p\end{psmallmatrix}$
of determinant $|c_p|^2$. If $L$ is not invertible both sides vanish. The two examples have $\det_\C=(\det P)^a$ and $(\det g)^b$.
(ii) The real basis $E_{aa}$, $E_{ab}+E_{ba}$, $i(E_{ab}-E_{ba})$ ($a<b$) of $\pVmvHerm_j$, dual to its coordinates, is a $\C$-basis of $M_j(\C)$.
The map $M\mapsto P^*MP$ of $M_j(\C)$ is $\C$-linear and preserves $\pVmvHerm_j$, so its complex matrix in this basis is real and equals the
real matrix of its restriction to $\pVmvHerm_j$. Hence $|\det|=|\det_\C(M\mapsto P^*MP)|=|\det P^*|^j|\det P|^j$ (the map $M\mapsto AMB$ of
$M_j(\C)=\C^j\otimes\C^j$ is $B^{\mathsf T}\otimes A$ up to the order of factors, of determinant $(\det A)^j(\det B)^j$).
(iii) On a diagonal entry, $(\Im S_{aa},H_{aa})\mapsto(\Re,\Im)(S_{aa}+H_{aa})=(H_{aa},\Im S_{aa})$, determinant $\pm1$. For $a<b$ the four
coordinates $\Re S_{ab},\Im S_{ab},\Re H_{ab},\Im H_{ab}$ go to $M_{ab}=S_{ab}+H_{ab}$ and $M_{ba}=-\overline{S_{ab}}+\overline{H_{ab}}$:
$\Re M_{ab}=\Re S+\Re H$, $\Re M_{ba}=-\Re S+\Re H$ (determinant $2$), $\Im M_{ab}=\Im S+\Im H$, $\Im M_{ba}=\Im S-\Im H$ (determinant $-2$).
There are $j(j-1)/2$ pairs. The last statement follows, since $H\mapsto cH$ has determinant $c^{j^2}$.
\end{proof}

\smallskip\noindent\textbf{Haar measure through the Gram map.}

For $g_0\in G_1$ the tangent space of $G_1$ at $g_0$ is $g_0\mathfrak g_1$, $\mathfrak g_1=\{X:X^*J_1+J_1X=0\}=\{J_1S:S\in\pVmvSkew_r\}$. The Gram
map $\Gamma\colon M_r(\C)\to\pVmvHerm_r$ has the derivative $D\Gamma_{g_0}(\dot{\mathbf Y})=g_0^*J_1\dot{\mathbf Y}+\dot{\mathbf Y}^*J_1g_0$; in particular
\begin{equation}\label{p5:gf:mv:eq:dGamma}
D\Gamma_{g_0}(g_0J_1M)=M+M^*\qquad(M\in M_r(\C)),
\end{equation}
because $g_0^*J_1g_0=J_1$ and $J_1^2=1$. Every $g\in G_1$ has $|\det g|=1$ (take determinants in $g^*J_1g=J_1$).

\begin{lemma}[\AnalysisTag{ANA}\enspace Haar measure in coordinates]\label{p5:gf:mv:haar}
\textup{(a)} Let $O\subset\R^{r^2}$ be open and $\Psi\colon O\to G_1$ smooth, injective, with injective derivative everywhere. For $p\in O$ put
\[
\delta_\Psi(p)=\pVblvol_r^{-1}\,\bigl|\det\bigl(\dot p\mapsto J_1\Psi(p)^{-1}D\Psi(p)\dot p\in\pVmvSkew_r\bigr)\bigr| .
\]
Then $\Psi(O)$ is open and $\int_O F(\Psi(p))\,\delta_\Psi(p)\,dp=\int_{\Psi(O)}F\,dg$ for every Borel $F\ge0$ on $G_1$.

\textup{(b)} Let $g_0\in G_1$, $L\colon\R^{r^2}\to g_0\mathfrak g_1$ linear, and $N\colon\pVmvHerm_r\to M_r(\C)$ linear with
$|\det(D\Gamma_{g_0}\circ N)|=1$. Then the map $[L\,|\,N]\colon\R^{r^2}\times\pVmvHerm_r\to M_r(\C)$, $(\dot p,\dot T)\mapsto L\dot p+N\dot T$,
satisfies $|\det[L\,|\,N]|=2^{-r}\,|\det(\dot p\mapsto J_1g_0^{-1}L\dot p\in\pVmvSkew_r)|$.
\end{lemma}

\begin{proof}
(a) By the inverse function theorem $\Psi$ is a diffeomorphism of $O$ onto the open set $\Psi(O)$; so $\Psi^*dg$ (the measure
$B\mapsto\int_{\Psi(B)}dg$) is defined, and it suffices to show that its density is $\delta_\Psi$. Let $p_0\in O$, $g_0=\Psi(p_0)$, and let
$C(y)=(1+X)(1-X)^{-1}$, $X=\frac12J_1S(y)$, be the Cayley chart of (N2). It is injective (its inverse is $g\mapsto(g-1)(g+1)^{-1}$) and a
diffeomorphism near $y=0$, with $C(0)=1$ and $DC(0)\dot y=J_1S(\dot y)$. Near $p_0$ write $\Psi(p)=g_0C(y(p))$ with
$y(p)=C^{-1}(g_0^{-1}\Psi(p))$. By the definition of $\mu_{J_1}=dg$ and its left invariance ((N2)(a); $|\det J_1|=1$), the chart
$y\mapsto g_0C(y)$ carries $\pVblvol_r^{-1}|\det(1-X)|^{-2r}dy$ to $dg$. By the change of variables formula, near $p_0$ the measure $\Psi^*dg$ has
the continuous density $\pVblvol_r^{-1}|\det(1-X(y(p)))|^{-2r}|\det Dy(p)|$, whose value at $p_0$ is
$\pVblvol_r^{-1}|\det Dy(p_0)|=\delta_\Psi(p_0)$: indeed $Dy(p_0)\dot p$ is the $y$ with $J_1S(y)=g_0^{-1}D\Psi(p_0)\dot p$, and $y\mapsto S(y)$ has
$|\det|=1$ in the coordinates of $\pVmvSkew_r$ ((N2)). A continuous density is unique, so the density of $\Psi^*dg$ is $\delta_\Psi$ everywhere.

(b) Left multiplication by $J_1g_0^{-1}$ on $M_r(\C)$ has $|\det|=|\det g_0|^{-2r}=1$ (Lemma~\ref{p5:gf:mv:dets}(i)). Put $L'=J_1g_0^{-1}L$, with
values in $\pVmvSkew_r$, and $N'=J_1g_0^{-1}N$. By \eqref{p5:gf:mv:eq:dGamma}, with $M=N'\dot T$, $D\Gamma_{g_0}(N\dot T)=N'\dot T+(N'\dot T)^*$, i.e.\
the hermitian part of $N'$ is $\frac12D\Gamma_{g_0}\circ N$. In the decomposition $M_r(\C)=\pVmvSkew_r\oplus\pVmvHerm_r$ into skew-hermitian and
hermitian parts the map $[L'\,|\,N']$ is block triangular, with diagonal blocks $L'$ and $\frac12D\Gamma_{g_0}\circ N$. By
Lemma~\ref{p5:gf:mv:dets}(iii), $|\det[L|N]|=|\det[L'|N']|=2^{r(r-1)}\,|\det L'|\,2^{-r^2}|\det(D\Gamma_{g_0}\circ N)|=2^{-r}|\det L'|$.
\end{proof}

\begin{remark}\label{p5:gf:mv:rem:haar}
Combining (a) and (b): in the situation of (a), for any $N$ as in (b) at $g_0=\Psi(p)$, the density of $\Psi^*dg$ at $p$ is
$\delta_\Psi(p)=2^r\pVblvol_r^{-1}|\det[D\Psi(p)\,|\,N]|$. This is the only way in which (N2) enters; it says that Lebesgue measure on
$M_r(\C)$ near $G_1$ is $2^{-r}\pVblvol_r$ times $dg$ times Lebesgue measure on the Gram matrix.
\end{remark}

\smallskip\noindent\textbf{The sphere.}

Let $S^{2k-1}=\{v\in\C^k:|v|=1\}$ and let $\sigma$ be the measure $\sigma(B)=2k\cdot\mathrm{vol}\{x\in\C^k:0<|x|\le1,\ x/|x|\in B\}$ (Lebesgue
volume (N1)).

\begin{lemma}[\NumberTag{LIN}\enspace the sphere]\label{p5:gf:mv:sphere}
\textup{(a)} $\int_{\C^k}F\,dx=\int_0^\infty\int_{S^{2k-1}}F(tv)\,d\sigma(v)\,t^{2k-1}dt$ for Borel $F\ge0$, and $\sigma(S^{2k-1})=2\pi^k/(k-1)!$.
\textup{(b)} If $O\subset\R^{2k-1}$ is open and $\varphi\colon O\to S^{2k-1}$ is a smooth injective immersion, then $\varphi^*\sigma$ has the density
$|\det(\varphi(t),\partial_1\varphi(t),\dots,\partial_{2k-1}\varphi(t))|$ (a real $2k\times2k$ determinant, $\C^k=\R^{2k}$).
\textup{(c)} For Borel $F\ge0$ on $S^{2k-1}$, $\int_{U(k)}F(h\epsilon_1)\,dh=\sigma(S^{2k-1})^{-1}\int_{S^{2k-1}}F\,d\sigma$, where $\epsilon_1$ is the first unit
vector and $dh$ the Haar measure of mass one (N2).
\end{lemma}

\begin{proof}
(a) For $F$ the indicator of $\{a<|x|\le b,\ x/|x|\in B\}$, scaling gives
$\int F\,dx=(b^{2k}-a^{2k})\sigma(B)/(2k)$, which is the right side. These sets form a $\pi$-system generating the Borel sets of $\C^k\smallsetminus0$, and both
sides are measures in $F=\mathbf 1_A$, finite on these sets (and the sets $\{1/j<|x|\le j\}$, $j\ge1$, of this family cover $\C^k\smallsetminus0$); so they agree on all Borel sets, hence for all Borel $F\ge0$. With $F=e^{-|x|^2}$:
$\pi^k=\sigma(S^{2k-1})\int_0^\infty e^{-t^2}t^{2k-1}dt=\sigma(S^{2k-1})(k-1)!/2$.
(b) Since $|\varphi|=1$, $\varphi(t)$ is orthogonal (for the real inner product of $\R^{2k}$) to the $2k-1$ independent vectors $\partial_i\varphi(t)$; so
$(t',t)\mapsto t'\varphi(t)$ is an injective local diffeomorphism of $(0,\infty)\times O$, with Jacobian $t'^{2k-1}|\det(\varphi,\partial\varphi)|$. Apply
(a) and the change of variables formula to $F(x)=a(|x|)\,b(x/|x|)$, with $b\ge0$ vanishing outside $\varphi(O)$ and $\int_0^\infty a(t')t'^{2k-1}dt'=1$:
$\int b\,d\sigma=\int_O b(\varphi(t))|\det(\varphi,\partial\varphi)|\,dt$.
(c) $\sigma$ is $U(k)$-invariant, as unitary maps preserve Lebesgue measure and $|x|$. By Tonelli and $\int dh=1$,
$\int F\,d\sigma=\int_{S^{2k-1}}\int_{U(k)}F(hv)\,dh\,d\sigma(v)$. For $v=h_1\epsilon_1$, right invariance of $dh$ ((N2)(a)) gives
$\int F(hv)\,dh=\int F(h\epsilon_1)\,dh$, independent of $v$.
\end{proof}

\smallskip\noindent\textbf{Coordinates on frames.}

For $Z\in\Omega_1$ and a hermitian $T\in\pVmvHerm_n$ with $1+(Z^{-*}TZ^{-1})_{nn}>0$, for $\varsigma\in\pVmvSkew_\varrho$, $\chi'\in\C^{k\times\varrho}$ and
$v\in S^{2k-1}$, put
\begin{gather*}
\Gamma_W=Z^{-*}TZ^{-1},\qquad \rho=\bigl(1+(\Gamma_W)_{nn}\bigr)^{1/2}>0,\qquad \chi=(\chi'\,|\,\rho v)\in\C^{k\times n},\qquad
\Lambda=\Gamma_W+E-\chi^*\chi ,\\
\alpha=\bigl(\tfrac12\Lambda_0+\varsigma\ \big|\ \Lambda_{<n,n}\bigr)\in\C^{\varrho\times n},\qquad
\Theta(Z,\varsigma,\chi',v,T)=\bigl(D_0+\mathbf e\,\alpha+\mathbf x\,\chi\bigr)Z\in\C^{r\times n},
\end{gather*}
where $\Lambda_0$ is the upper left $\varrho\times\varrho$ block of $\Lambda$ and $\Lambda_{<n,n}$ the column of its entries $\Lambda_{an}$, $a<n$.
Note $\Lambda_{nn}=(\Gamma_W)_{nn}+1-\rho^2=0$. At $T=T_0$: $\Gamma_W=-\zeta_Z^*\zeta_Z$ (as $Z^{-*}EZ^{-1}=\zeta_Z^*\zeta_Z$), so
$(\Gamma_W)_{nn}=-|\xi_Z|^2$ and $\rho=\theta_Z$.

\begin{lemma}[\NumberTag{LIN}\enspace frame coordinates]\label{p5:gf:mv:frames}
\textup{(a)} $\mathbf f^*J_1\Theta=Z$ and $\Gamma(\Theta)=T$.
\textup{(b)} $(Z,\varsigma,\chi',v)\mapsto\Theta(Z,\varsigma,\chi',v,T_0)$ is injective on $\Omega_1\times\pVmvSkew_\varrho\times\C^{k\times\varrho}\times S^{2k-1}$.
\textup{(c)} Let $\varphi$ be as in Lemma~\textup{\ref{p5:gf:mv:sphere}(b)}. The map $(Z,\varsigma,\chi',t,T)\mapsto\Theta(Z,\varsigma,\chi',\varphi(t),T)$, from an open
subset of $M_n(\C)\times\pVmvSkew_\varrho\times\C^{k\times\varrho}\times\R^{2k-1}\times\pVmvHerm_n$ (real dimension $2rn$) to $\C^{r\times n}$, has Jacobian
\[
|\det D\Theta|=2^{-n}\,|\det Z|^{2(k-1)}\rho^{2(k-1)}\,|\det(\varphi,\partial\varphi)|,\qquad\text{equal to }\ 2^{-n}\pVocg(Z)^{k-1}|\det(\varphi,\partial\varphi)|\ \text{ at }T=T_0 .
\]
\textup{(d)} Let $u'=u(\omega',\mu')\in\pVocUo$ \textup{(}Lemma~\textup{\ref{p5:gf:oc-fixer}(b))}, with skew coordinate $\kappa'=\mu'-\frac12\omega'^*\omega'$ \textup{(}Lemma~\textup{\ref{p5:gf:oc-fixer}(c))},
let $v\in S^{2k-1}$, $h_v\in U(k)$ with $h_v\epsilon_1=v$, and $\gamma_{Z,v}=h_v\gamma_Zh_v^{-1}$. Then $u'\gamma_{Z,v}\mathbf f=\Theta(Z,-\kappa',-\omega',v,T_0)$.
\end{lemma}

\begin{proof}
Put $\mathbf W=D_0+\mathbf e\alpha+\mathbf x\chi$, so $\Theta=\mathbf WZ$, and let $\tilde\alpha\in M_n(\C)$ be $\alpha$ with a zero last row added. By construction
$\tilde\alpha+\tilde\alpha^*=\Lambda$: on the upper left block $\frac12\Lambda_0+\varsigma+\frac12\Lambda_0-\varsigma$; at $(a,n)$, $a<n$, $\Lambda_{an}+0$; at $(n,n)$,
$0=\Lambda_{nn}$.

(a) From the products of basis vectors, $h(f_a,e^*_c)=\delta_{ac}$, $h(f_a,-z)=\delta_{an}$ and $h(f_a,e_b)=h(f_a,x_j)=0$; so
$\mathbf f^*J_1\mathbf W=1$ and $\mathbf f^*J_1\Theta=Z$. Next $\Gamma(D_0)=-E$ ($e^*_c$ isotropic, $h(e^*_c,z)=0$, $h(z,z)=-1$), $D_0^*J_1\mathbf e\alpha=\tilde\alpha$ (as $h(e^*_c,e_a)=\delta_{ac}$ and
$h(-z,e_a)=0$), $\Gamma(\mathbf x\chi)=\chi^*\chi$, and the remaining cross terms vanish, as $h(e_a,e_b)=h(e_a,x_j)=h(e^*_c,x_j)=h(z,x_j)=0$. Hence $\Gamma(\mathbf W)=-E+\tilde\alpha+\tilde\alpha^*+\chi^*\chi=-E+\Lambda+\chi^*\chi=\Gamma_W$, and $\Gamma(\Theta)=Z^*\Gamma_WZ=T$.

(b) From $\Theta$ we recover $Z=\mathbf f^*J_1\Theta$ by (a), then $\mathbf W=\Theta Z^{-1}$, whose rows at $e_1,\dots,e_\varrho$ are $\alpha$ and whose rows at
$x_1,\dots,x_k$ are $\chi$ ($D_0$ has zero rows there). Then $\varsigma$ is the skew-hermitian part of the upper left block of $\alpha$ (as $\Lambda_0$ is hermitian),
$\chi'$ consists of the first $\varrho$ columns of $\chi$, and $v=\chi_{\cdot n}/\theta_Z$.

(c) $\Theta$ is the composite of the following maps between open sets; we list each with its Jacobian.
(1) $(Z,\varsigma,\chi',t,T)\mapsto(Z,\varsigma,\chi',t,\Gamma_W)$: for fixed $Z$ the map $T\mapsto Z^{-*}TZ^{-1}$, so the Jacobian is $|\det Z|^{-2n}$
(Lemma~\ref{p5:gf:mv:dets}(ii); the matrix is block triangular).
(2) $(\dots,t,\Gamma_W)\mapsto(\dots,\chi_{\cdot n},\Gamma_W^\circ)$ with $\chi_{\cdot n}=\rho\,\varphi(t)$, where $\Gamma_W^\circ$ denotes the coordinates of $\Gamma_W$ other than $(\Gamma_W)_{nn}$:
the composite of $(\Gamma_W)_{nn}\mapsto\rho$ (derivative $1/(2\rho)$) and $(\rho,t)\mapsto\rho\varphi(t)$ (Jacobian $\rho^{2k-1}|\det(\varphi,\partial\varphi)|$, as in the proof
of Lemma~\ref{p5:gf:mv:sphere}(b)); Jacobian $\frac12\rho^{2k-2}|\det(\varphi,\partial\varphi)|$.
(3) $(Z,\varsigma,\chi',\chi_{\cdot n},\Gamma_W^\circ)\mapsto(Z,\varsigma,\chi,\Lambda^\circ)$, $\Lambda^\circ=\Gamma_W^\circ-(\chi^*\chi)^\circ$ (the coordinates other than $(n,n)$; $E$
contributes only there): a translation depending on $\chi$; Jacobian $1$.
(4) $(Z,\varsigma,\chi,\Lambda^\circ)\mapsto(Z,\alpha,\chi)$: the column $\alpha_{\cdot n}=\Lambda_{<n,n}$ is a copy of coordinates, and
$(\Lambda_0,\varsigma)\mapsto\frac12\Lambda_0+\varsigma$ has Jacobian $2^{\varrho(\varrho-1)}2^{-\varrho^2}=2^{-\varrho}$ (Lemma~\ref{p5:gf:mv:dets}(iii)).
(5) $(Z,\alpha,\chi)\mapsto\Theta=\mathbf WZ$: the rows of $\Theta$ at $e^*_1,\dots,e^*_\varrho$ and at $z$ are the first $\varrho$ rows of $Z$ and minus its last row; the rows at
$e_a$ and $x_j$ are $(\alpha;\chi)Z$, so for fixed $Z$ the map is $\mathbf Y\mapsto\mathbf YZ$ on $\C^{(\varrho+k)\times n}$; Jacobian $|\det Z|^{2(\varrho+k)}$
(Lemma~\ref{p5:gf:mv:dets}(i)).
The product is $|\det Z|^{2(\varrho+k-n)}\,2^{-\varrho-1}\rho^{2k-2}|\det(\varphi,\partial\varphi)|$, and $\varrho+k-n=k-1$, $\varrho+1=n$. At $T_0$, $\rho=\theta_Z$ and
$|\det Z|^2\theta_Z^2=\pVocg(Z)$ (Lemma~\ref{p5:gf:oc-cell}(a)).

(d) As $h_v^{-1}$ fixes $\mathbf f$ and $\gamma_Z\mathbf f=f^\vee(Z)Z$ (Lemma~\ref{p5:gf:oc-section}), $u'\gamma_{Z,v}\mathbf f=u'h_vf^\vee(Z)Z$. In the notation
of Lemma~\ref{p5:gf:oc-section}, $f^\vee(Z)=D_0+\mathbf e\,Y(Z)_{\mathrm{top}}+\theta_Zx_1\epsilon_n^{\mathsf T}$, where $Y(Z)_{\mathrm{top}}$ consists of the first $\varrho$ rows of $Y(Z)$
(its last row is $0$). Now $h_v$ fixes $D_0$ and $\mathbf e$ and maps $x_1$ to $\mathbf xv$; and $u'$ fixes $\mathbf e$ and $z$, maps
$\mathbf xw\mapsto\mathbf xw+\mathbf e\,\omega'^*w$ and $e^*_b\mapsto e^*_b-\mathbf x\,\omega'_{\cdot b}-\mathbf e\,\mu'_{\cdot b}$ (Lemma~\ref{p5:gf:oc-fixer}(b)). Hence
$u'h_vf^\vee(Z)=D_0+\mathbf e\,\alpha+\mathbf x\,\chi$ with
\[
\chi=(-\omega'\ |\ \theta_Zv),\qquad \alpha=\bigl(Y(Z)_0-\mu'\ \big|\ Y(Z)_{<n,n}+\theta_Z\,\omega'^*v\bigr).
\]
Compare with the definition of $\Theta(Z,-\kappa',-\omega',v,T_0)$: there $\rho=\theta_Z$, so $\chi$ agrees; $\Lambda=-\zeta_Z^*\zeta_Z+E-\chi^*\chi$, so
$\frac12\Lambda_0-\kappa'=-\frac12\zeta_0^*\zeta_0-\frac12\omega'^*\omega'-\kappa'=Y(Z)_0-\mu'$ ($\zeta_0$ the first $\varrho$ entries of $\zeta_Z$; $Y(Z)_{ab}=-\frac12\overline{(\zeta_Z)_a}(\zeta_Z)_b$;
$\mu'=\kappa'+\frac12\omega'^*\omega'$), and $\Lambda_{an}=-\overline{(\zeta_Z)_a}\xi_Z-(\chi^*\chi)_{an}=-\overline{(\zeta_Z)_a}\xi_Z+\theta_Z(\omega'^*v)_a=Y(Z)_{an}+\theta_Z(\omega'^*v)_a$.
\end{proof}

\smallskip\noindent\textbf{The parametrisation.}

\emph{The rotated section.} If $h,h'\in U(k)$ and $h\epsilon_1=h'\epsilon_1$, then $h\gamma_Zh^{-1}=h'\gamma_Zh'^{-1}$: $t=h^{-1}h'$ fixes $x_1$, so it acts
trivially on $V'^\perp$, $V'=\langle x_2,\dots,x_k\rangle$; $\gamma_Z$ is the identity on $V'$ (Lemma~\ref{p5:gf:oc-section}) and, being an isometry,
preserves $V'^\perp$; so $t$ and $\gamma_Z$ commute. Thus $\gamma_{Z,v}$ of Lemma~\ref{p5:gf:mv:frames}(d) depends only on $(Z,v)$. Near any $v_0\in S^{2k-1}$
one can choose $h_v$ smooth in $v$ (Gram--Schmidt applied to $v,h_0\epsilon_2,\dots,h_0\epsilon_k$, where $h_0\epsilon_1=v_0$), so $(Z,v)\mapsto\gamma_{Z,v}$ is smooth on
$\Omega_1\times S^{2k-1}$ (Lemma~\ref{p5:gf:oc-section}(a)).

Let $\pVmvP=\pVocUo\times\Omega_1\times S^{2k-1}\times\pVocUo\times U(k)$, a manifold of dimension
$2(2k\varrho+\varrho^2)+2n^2+(2k-1)+k^2=(k+2\varrho+1)^2=r^2$, with the measure $\lambda=du^\circ\otimes dZ\otimes\sigma\otimes du^\circ\otimes dh$, and
\[
\Psi\colon\pVmvP\to G_1,\qquad \Psi(u',Z,v,u,h)=u'\,\gamma_{Z,v}\,u\,h .
\]

\begin{proof}[Proof of Lemma~\ref{p5:gf:oc-mv}]
\emph{Step 1: the left side of (MV) is an integral over $\pVmvP$.} Let $f\ge0$ be Borel and $Z\in\Omega_1$. By the definition of $ds$ and Tonelli,
\[
\int_{\pVocFix}\int_{\pVocFix}f(s'\gamma_Zs)\,ds\,ds'=\int_{\pVocUo}\int_{U(k)}\Bigl(\int_{\pVocUo}\int_{U(k)}f(u'h'\gamma_Z\,uh)\,dh\,du^\circ(u)\Bigr)dh'\,du^\circ(u') .
\]
For fixed $u',h'$ write $h'\gamma_Zuh=(h'\gamma_Zh'^{-1})(h'uh'^{-1})(h'h)$ and substitute $u\mapsto h'^{-1}uh'$ (which preserves $du^\circ$,
Lemma~\ref{p5:gf:oc-fixer}(c)) and $h\mapsto h'^{-1}h$ (left invariance of $dh$): the inner double integral is $\Phi(u',Z,h'\epsilon_1)$, where
$\Phi(u',Z,v)=\int_{\pVocUo}\int_{U(k)}f(u'\gamma_{Z,v}uh)\,dh\,du^\circ(u)$ is Borel (Tonelli; $\Psi$ is continuous). By Lemma~\ref{p5:gf:mv:sphere}(c),
$\int_{U(k)}\Phi(u',Z,h'\epsilon_1)\,dh'=\sigma(S^{2k-1})^{-1}\int\Phi(u',Z,v)\,d\sigma(v)$. Since $c_G=\frac{\pVblvol_k}{\pVblvol_r}\sigma(S^{2k-1})$
(Lemma~\ref{p5:gf:mv:sphere}(a)), the left side of (MV) equals
\begin{equation}\label{p5:gf:mv:eq:lhs}
\frac{\pVblvol_k}{\pVblvol_r}\int_{\pVmvP}\pVocg(Z)^{k-1}f(\Psi(p))\,d\lambda(p).
\end{equation}

\emph{Step 2: $\Psi$ is injective.} The frame of $\Psi(p)$ is $\Psi(p)\mathbf f=u'\gamma_{Z,v}\mathbf f=\Theta(Z,-\kappa',-\omega',v,T_0)$ by
Lemma~\ref{p5:gf:mv:frames}(d), as $uh\in\pVocFix$ fixes $\mathbf f$. If $\Psi(p_1)=\Psi(p_2)$, Lemma~\ref{p5:gf:mv:frames}(b) gives equal $Z$, $v$ and
$u'$ (the coordinates $(\omega',\kappa')$ determine $u'$); hence $u_1h_1=u_2h_2$, and $u_1=u_2$, $h_1=h_2$ because $\pVocUo\cap\pVblH=1$ (an element of $\pVblH$
lying in $\sfU$ acts trivially on $A^\perp/A$, hence on $X_0$).

\emph{Step 3: the Jacobian.} Fix $p_0=(u'_0,Z_0,v_0,u_0,h_0)\in\pVmvP$ and $g_0=\Psi(p_0)$. Local coordinates around $p_0$: the coordinates
$(\omega',\kappa')$ of $u'$ and $(\omega,\kappa)$ of $u$ (Lemma~\ref{p5:gf:oc-fixer}(c); $du^\circ$ is Lebesgue measure in them), $Z$ itself ($dZ$ is Lebesgue measure),
$t$ with $v=\varphi(t)$ for a chart $\varphi$ as in Lemma~\ref{p5:gf:mv:sphere}(b) with $\varphi(t_0)=v_0$, and $y$ with $h=h_0C_k(y)$, $C_k$ the Cayley chart of $U(k)$
(by (N2) for $J=1$ and the left invariance of $dh$, $dh$ has the density $\pVblvol_k^{-1}|\det(1-\frac12S(y))|^{-2k}$ in $y$, equal to $\pVblvol_k^{-1}$ at
$y=0$; and $\partial_yh|_{y=0}=h_0S(\dot y)$). In these coordinates
the measure $\frac{\pVblvol_k}{\pVblvol_r}\pVocg(Z)^{k-1}\lambda$ of \eqref{p5:gf:mv:eq:lhs} has at $p_0$ the density
\begin{equation}\label{p5:gf:mv:eq:target}
\pVblvol_r^{-1}\,\pVocg(Z_0)^{k-1}\,|\det(\varphi(t_0),\partial\varphi(t_0))| .
\end{equation}
We compute $|\det[D\Psi(p_0)\,|\,N]|$ for the following $N\colon\pVmvHerm_r\to M_r(\C)$. Index rows and columns of $r\times r$ matrices by the basis; call the
columns at $e_1,\dots,e_\varrho,z$ the \emph{frame columns} and those at $e^*_1,\dots,e^*_\varrho,x_1,\dots,x_k$ (there are $m=\varrho+k$ of them) the
\emph{other columns}; split $\pVmvHerm_r=\pVmvHerm_{FF}\oplus\pVmvHerm_{\mathrm{oth}}$, where $\pVmvHerm_{FF}$ has the coordinates of the entries with both indices
in the frame set (it is $\pVmvHerm_n$, with $\Gamma(\mathbf Y)_{FF}=\Gamma(\mathbf Y\mathbf f)$ for $\mathbf Y\in M_r(\C)$) and $\pVmvHerm_{\mathrm{oth}}$ has the others.
\begin{itemize}
\item For $\dot T\in\pVmvHerm_{FF}$, $N\dot T$ has the frame columns $\partial_T\Theta(Z_0,-\kappa'_0,-\omega'_0,v_0,T_0)\dot T$ and zero other columns.
\item For $\dot T\in\pVmvHerm_{\mathrm{oth}}$, $N\dot T=g_0J_1Q(\dot T)$, where $Q(\dot T)$ has zero frame columns, $Q_{ab}=\dot T_{ab}$ if $a$ is a frame index and $b$ is not, and
$Q_{ab}=\frac12\dot T_{ab}$ if neither is. Then $Q+Q^*=\dot T$.
\end{itemize}
By Lemma~\ref{p5:gf:mv:frames}(a) ($\Gamma(\Theta)=T$, and $\Theta(\dots,T_0)=g_0\mathbf f$) the $FF$-block of $D\Gamma_{g_0}(N\dot T)$ is $\dot T$ for
$\dot T\in\pVmvHerm_{FF}$; by \eqref{p5:gf:mv:eq:dGamma}, $D\Gamma_{g_0}(N\dot T)=\dot T$ for $\dot T\in\pVmvHerm_{\mathrm{oth}}$. So $D\Gamma_{g_0}\circ N$ is block unitriangular
and $|\det(D\Gamma_{g_0}\circ N)|=1$.

Order the domain of $[D\Psi(p_0)|N]$ as $(\dot Z,\dot t,\dot\omega',\dot\kappa',\dot T_{FF})$ followed by $(\dot\omega,\dot\kappa,\dot y,\dot T_{\mathrm{oth}})$, and the target $M_r(\C)$ as frame columns
followed by other columns. The second group does not move the frame columns: $\Psi(p)\mathbf f$ does not depend on $(u,h)$ (Step 2), and $N\dot T$ has zero frame
columns for $\dot T\in\pVmvHerm_{\mathrm{oth}}$. Hence the matrix is block triangular and $|\det[D\Psi(p_0)|N]|=|\det\mathcal A|\cdot|\det\mathcal C|$, where:

$\mathcal A$ maps $(\dot Z,\dot t,\dot\omega',\dot\kappa',\dot T_{FF})$ to the frame columns. By Step 2, the frame columns of $\Psi$ are
$\Theta(Z,-\kappa',-\omega',\varphi(t),T_0)$, and those of $N\dot T_{FF}$ are $\partial_T\Theta\cdot\dot T_{FF}$. So $\mathcal A$ is the derivative of
$(Z,t,\omega',\kappa',T)\mapsto\Theta(Z,-\kappa',-\omega',\varphi(t),T)$ at $T_0$, and Lemma~\ref{p5:gf:mv:frames}(c) gives $|\det\mathcal A|=2^{-n}\pVocg(Z_0)^{k-1}|\det(\varphi,\partial\varphi)|$.

$\mathcal C$ maps $(\dot\omega,\dot\kappa,\dot y,\dot T_{\mathrm{oth}})$ to the other columns. Write $\tau_0=u'_0\gamma_{Z_0,v_0}$, so $\Psi=\tau_0uh$ and
$g_0=\tau_0u_0h_0$. Let $\dot X(\dot\omega,\dot\kappa)$ be the derivative at $0$ of $(\omega,\kappa)\mapsto u(\omega,\kappa+\frac12\omega^*\omega)$ in the direction
$(\dot\omega,\dot\kappa)$: by Lemma~\ref{p5:gf:oc-fixer}(b) it has the entries $\overline{\dot\omega_{ja}}$ (row $e_a$, column $x_j$), $-\dot\omega_{jb}$ (row $x_j$, column
$e^*_b$), $-\dot\kappa_{ab}$ (row $e_a$, column $e^*_b$), and $0$ elsewhere; and $h\dot X(\dot\omega,\dot\kappa)h^{-1}=\dot X(h\dot\omega,\dot\kappa)$ for $h\in U(k)$
(differentiate $hu(\omega,\mu)h^{-1}=u(h\omega,\mu)$). Write $u=u_0u_1$. The coordinates of $u_1=u_0^{-1}u$ are an affine function of those of $u$ whose linear part
has determinant $1$ (Lemma~\ref{p5:gf:oc-fixer}(c)); let $(\dot\omega_1,\dot\kappa_1)$ be the image of $(\dot\omega,\dot\kappa)$ under this linear part. Then
\[
\partial_{(\omega,\kappa)}\Psi(p_0)(\dot\omega,\dot\kappa)=\tau_0u_0\dot X(\dot\omega_1,\dot\kappa_1)h_0=g_0\,\dot X(h_0^{-1}\dot\omega_1,\dot\kappa_1),\qquad
\partial_y\Psi(p_0)\dot y=\tau_0u_0h_0S_{\mathbf x}(\dot y)=g_0\,S_{\mathbf x}(\dot y),
\]
where $S_{\mathbf x}(\dot y)$ is the element of the Lie algebra of $\pVblH$ acting on $X_0$ by $S(\dot y)$. Since $(\dot\omega,\dot\kappa)\mapsto(h_0^{-1}\dot\omega_1,\dot\kappa_1)$ has
$|\det|=1$ ($h_0^{-1}$ is unitary), $|\det\mathcal C|=|\det\mathcal C'|$ for
\[
\mathcal C'(\dot\omega,\dot\kappa,\dot y,\dot T)=\text{other columns of }\ g_0\bigl(\dot X(\dot\omega,\dot\kappa)+S_{\mathbf x}(\dot y)+J_1Q(\dot T)\bigr).
\]
Left multiplication by $J_1g_0^{-1}$ on $\C^{r\times m}$ has $|\det|=1$ (Lemma~\ref{p5:gf:mv:dets}(i)), so $|\det\mathcal C'|=|\det\mathcal R|$ with $\mathcal R=$ other columns of $\mathcal K+Q(\dot T)$,
$\mathcal K=J_1(\dot X(\dot\omega,\dot\kappa)+S_{\mathbf x}(\dot y))$. Since $J_1$ exchanges the rows at $e_a$ and $e^*_a$, fixes those at $x_j$ and changes the sign of the row at
$z$, $\mathcal K$ vanishes outside the rows and columns at $e^*_1,\dots,e^*_\varrho,x_1,\dots,x_k$, and there, in this order,
\[
\mathcal K=\begin{pmatrix}-\dot\kappa&\dot\omega^*\\-\dot\omega&S(\dot y)\end{pmatrix}\in\pVmvSkew_m .
\]
In the rows at the frame indices, $\mathcal R$ consists of the entries $\dot T_{ab}$ ($a$ frame, $b$ other), a copy of coordinates up to complex conjugation; in the other rows
it is $\mathcal K+\frac12\dot T_{\mathrm{oo}}$, $\dot T_{\mathrm{oo}}\in\pVmvHerm_m$ the block of $\dot T$ on the other indices. The coordinates of $\mathcal K$ in $\pVmvSkew_m$ are, up to sign and
order, those of $\dot\kappa$ (the measure $du^\circ$), of $\dot\omega$, and of $S(\dot y)$ (which are those of $\dot y$, (N2)); so $(\dot\omega,\dot\kappa,\dot y)\mapsto\mathcal K$ has
$|\det|=1$. By Lemma~\ref{p5:gf:mv:dets}(iii), $|\det\mathcal R|=2^{m(m-1)}2^{-m^2}=2^{-m}$.

Hence $|\det[D\Psi(p_0)|N]|=2^{-n-m}\pVocg(Z_0)^{k-1}|\det(\varphi,\partial\varphi)|=2^{-r}\pVocg(Z_0)^{k-1}|\det(\varphi,\partial\varphi)|\ne0$. In particular $D\Psi(p_0)$ is
injective. As $p_0$ was arbitrary, $D\Psi$ is injective everywhere; with Step 2, Lemma~\ref{p5:gf:mv:haar}(a) applies to $\Psi$ in these coordinates, and
by Lemma~\ref{p5:gf:mv:haar}(b) (Remark~\ref{p5:gf:mv:rem:haar}) the density of $\Psi^*dg$ at $p_0$ is $2^r\pVblvol_r^{-1}|\det[D\Psi(p_0)|N]|$, which is
\eqref{p5:gf:mv:eq:target}.

\emph{Step 4: conclusion.} By Steps 2 and 3 and Lemma~\ref{p5:gf:mv:haar}(a) (applied in charts), $\Psi$ is a diffeomorphism of $\pVmvP$ onto an open subset of $G_1$, and
$\Psi^*dg$ and $\nu=\frac{\pVblvol_k}{\pVblvol_r}\pVocg(Z)^{k-1}\lambda$ are measures on $\pVmvP$ with continuous positive densities in every chart. The ratio of their densities does not
depend on the chart (both transform by the same Jacobian) and is $1$ at every point, by Step 3 applied with coordinates around that point. Since $\pVmvP$ is covered by countably many such chart domains, two Borel measures on
$\pVmvP$ with equal continuous densities in each chart are equal. Hence $\nu=\Psi^*dg$, and by
\eqref{p5:gf:mv:eq:lhs} the left side of (MV) is $\int_{\pVmvP}f\circ\Psi\,d\nu=\int_{\Psi(\pVmvP)}f\,dg\le\int_{G_1}f\,dg$.
\end{proof}

\begin{remark}[equality; the facts ($\alpha$), ($\beta$); numerical check]\label{p5:gf:mv:rem}
(i) $\Psi(\pVmvP)=\{g\in G_1:Z(g)\in\Omega_1\}$: if $Z(g)=Z\in\Omega_1$ then $g=s_1\gamma_Zs_2$ with $s_i\in\pVocFix$ (Lemma~\ref{p5:gf:oc-section}(c)), and
$s_1\gamma_Zs_2=u'h'\gamma_Zh'^{-1}\cdot h'uh$ for $s_1=u'h'$, $s_2=uh$, which is $\Psi(u',Z,h'\epsilon_1,h'uh'^{-1},h'h)$. So (MV) is an equality for $f$
vanishing outside this set; only the inequality is used. (ii) Two further facts are contained in the proof: the injectivity of
$\Psi$ (Step 2) is ($\alpha$), after the stabiliser $U(\langle x_2,\dots,x_k\rangle)$ has been absorbed by passing from $\pVblH$ to the sphere (Step 1); the invariance ($\beta$)
is not needed, as the Jacobian is computed at every point. (iii) The identities of Lemma~\ref{p5:gf:mv:frames}(a),(c),(d), the value $2^{-m}$ of $|\det\mathcal R|$, the
identity $|\det[D\Psi|N]|=2^{-r}\pVblvol_r\delta_\Psi$ of Lemma~\ref{p5:gf:mv:haar}(b), and the final value $\delta_\Psi=\pVblvol_r^{-1}\pVocg(Z)^{k-1}|\det(\varphi,\partial\varphi)|$
were also checked numerically, by finite differences, at five random points for each $(k,\varrho)$ with $k\le4$, $\varrho\le3$ (twelve shapes); this is a check of the
algebra, not part of the proof.
\end{remark}
 
\begin{proposition}[\AnalysisTag{REP}\enspace Schur's bound at the section, averaged over the fixer]\label{p5:gf:oc-schur}
Let $(I,\tau,W,\Wb,d)$ be a Bessel system with parameters $(b,f)$, $P\ge b^5$, $c_0>0$, and $Z\in M_n(\C)$ such that every $Y$ with
$\|Y-Z\|<P^{-6}$ lies in $\Omega_1$, has $\pVocg(Y)\ge c_0$ and $\|Y\|,\|Y^{-1}\|,\theta_Y^{-1}\le P$. Let $\varphi\in L^1(G_1)$ be Borel with
$\varphi(y)=0$ whenever $\|y\|>P^{20}$. Then
\[
c_G\,c_0^{k-1}\int_{\pVblH}\int_{\{u\in\pVocUo:\|u\|\le P^{20}\}}\Bigl|\int_{G_1}\varphi(y)\,W(\gamma_Z(uh)^{-1}y)\,dy\Bigr|^2du^\circ(u)\,dh
\ \le\ P^{402n^2}\,\frac{|I|}d\int_{G_1}|\varphi|^2 .
\]
\end{proposition}

\begin{proof}
\emph{Idea.} Sobolev's inequality in the $2n^2$ real coordinates of $Y$ replaces the value at $Z$ by mean squares over a small cube of $Y$
of derivatives in $Y$; these are integrals of derivatives of $W$ (Schur's bound with derivatives), and the integral over the cube and
the fixer is an integral over $G_1$ by (MV), then over $\sfU\backslash G_1$ by unfolding.

\emph{Derivatives.} Note $P\ge b^5\ge b\ge8r\ge8$ by \ref{p5:def:besselsystem:rank}. Let $V_w$ be the functions of \ref{p5:def:besselsystem:schur}
for this $P$ ($V_\varnothing=W$). Let $\Lambda=\{1,\dots,r\}^4$; for a letter $l=(p,q,p',q')$ put $\pi(l)=(p,q)$, extend $\pi$ to words letter by
letter, and define $\psi_\varnothing=\varphi$, $\psi_{lw}(y)=\psi_w(y)\,(y^{-1})_{pq'}\,y_{p'q}/P^{40}$, and
$F_w(g)=\int\psi_w(y)V_{\pi(w)}(gy)\,dy$. Since $|y_{p'q}|,|(y^{-1})_{pq'}|\le\|y\|\le P^{20}$ where $\varphi(y)\ne0$, $|\psi_w|\le|\varphi|$, so each
$F_w$ is a continuous (dominated convergence, as just explained) Bessel function of type $\tau$; in particular $|F_w|$ is left $\pVblR$-invariant. Let $g(t)$ be a
$C^1$ curve in $G_1$ with $g'(t)=g(t)X(t)$, $X$ continuous. Then $(g(t)y)'=g(t)y\,(y^{-1}X(t)y)$ and
$(y^{-1}Xy)_{pq}=\sum_{q',p'}(y^{-1})_{pq'}X_{q'p'}y_{p'q}$, so by the chain rule of \ref{p5:def:besselsystem:schur} and differentiation under
the integral (for $g$ in a compact set the integrand is dominated by a multiple of $|\varphi|$, because $\varphi$ vanishes outside the compact set $\{\|y\|\le P^{20}\}$ and the $V_w$ are continuous),
\begin{equation}\label{p5:gf:oc-eq:deriv}
\tfrac{d}{dt}F_w(g(t))=P^{40}\sum_{l=(p,q,p',q')}X(t)_{q'p'}\,F_{lw}(g(t)),\qquad\Bigl|\tfrac{d}{dt}F_w(g(t))\Bigr|\le P^{40}\|X(t)\|\sum_l|F_{lw}(g(t))|.
\end{equation}

\emph{The cube.} Let $E_1,\dots,E_{2n^2}$ be the matrices $E_{ab}$, $iE_{ab}$ (operator norm $1$), $Y(x)=Z+\sum_jx_jE_j$, so that $x\mapsto Y(x)$
carries Lebesgue measure to $dZ$, $\varepsilon=P^{-8}$ and $Q=[0,\varepsilon]^{2n^2}$. On a neighbourhood of $Q$,
$\|Y(x)-Z\|\le\|Y(x)-Z\|_{\mathrm F}<2n\varepsilon\le P^{-6}$. Let
$\mathcal X=\{(h,u)\in\pVblH\times\pVocUo:\|u\|\le P^{20}\}$ with $\mu=c_Gc_0^{k-1}dh\,du^\circ$, and $f_w(x,(h,u))=F_w(\gamma_{Y(x)}(uh)^{-1})$.
Along the coordinate line of $x_j$, $g(t)=\gamma_{Y(x)}\kappa$ with $\kappa=(uh)^{-1}$, $\|\kappa\|=\|uh\|\le\|u\|\le P^{20}$, and
$g'=g\,X$ with $X=\kappa^{-1}\gamma_Y^{-1}D\gamma_Y(E_j)\kappa$, so $\|X\|\le P^{40}P^7P^{11}=P^{58}$ by Lemma~\ref{p5:gf:oc-section}(b) at $Y$
(hypotheses: $\|Y\|,\|Y^{-1}\|,\theta_Y^{-1}\le P$). So by \eqref{p5:gf:oc-eq:deriv} Lemma~\ref{p5:gf:oc-sobolev} applies with $D=2n^2$,
$C=P^{98}$, $|\Lambda|=r^4\le P^4$, and $a_\varepsilon\le2P^8(1+P^{188})\le4P^{196}$:
\[
\int_{\mathcal X}|f_\varnothing(0,\cdot)|^2d\mu\le(4P^{196})^{2n^2}\max_{|w|\le2n^2}\int_Q\int_{\mathcal X}|f_w|^2\,d\mu\,dx .
\]
The left side is the left side of the proposition.

\emph{From the cube to $G_1$.} Fix $w$ with $|w|\le2n^2$ and put $F=|F_w|^2$ and $\mathcal N=\{Y:\|Y-Z\|<P^{-6}\}$. Enlarging $\mathcal X$ to
$\pVblH\times\pVocUo$, using Lemma~\ref{p5:gf:oc-fixer}(f) and $\pVocg\ge c_0$ on $\mathcal N$,
\[
\int_Q\int_{\mathcal X}|f_w|^2d\mu\,dx\le\int_{\mathcal N}c_G\,\pVocg(Y)^{k-1}\int_{\pVocFix}F(\gamma_Ys)\,ds\,dY .
\]
Let $\chi$ be as in Lemma~\ref{p5:gf:oc-fixer}(e) and $f=\mathbf 1_{\mathcal N}(Z(\cdot))\,\chi\,F$. For $Y\in\mathcal N$ and $s,s'\in\pVocFix$,
$Z(s'\gamma_Ys)=Y$ (Lemmas~\ref{p5:gf:oc-cell}(b), \ref{p5:gf:oc-section}(a)), $F(s'\gamma_Ys)=F(\gamma_Ys)$ ($\pVocFix\subset\pVblR$, Lemma~\ref{p5:gf:oc-fixer}(a)),
and $\int_{\pVocFix}\chi(s'y)\,ds'=\int_{\pVblH}\int_{\pVocUo}\chi(uh'y)\,du^\circ dh'=1$. So the right side above is at most the left side of (MV) for
$f$, hence at most $\int_{G_1}f\,dg$. Apply Lemma~\ref{p5:gf:oc-unfold} with $\phi=\mathbf 1_{\mathcal N}(Z(\cdot))\chi$, $K=1$ (as $Z(uy)=Z(y)$ for
$u\in\pVocUo$), $w=F$ and $R'=P^2$: if $Z(y),Z(uy)\in\mathcal N$ with $u\in\sfU$, then
$\pVocN(u^{-1})^*=Z(uy)Z(y)^{-1}$ has norm $\le P^2$, and the same with $(uy,u^{-1})$ in place of $(y,u)$ bounds $\pVocN(u)$. Finally
\ref{p5:def:besselsystem:schur} gives $\int_{\sfU\backslash G_1}F\le P^{2|w|}\frac{|I|}d\int|\psi_w|^2\le P^{4n^2}\frac{|I|}d\int|\varphi|^2$. Altogether the
left side of the proposition is at most $(4P^{196})^{2n^2}(2P^2)^{2n^2}P^{4n^2}\frac{|I|}d\int|\varphi|^2\le P^{402n^2}\frac{|I|}d\int|\varphi|^2$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\,\NumberTag{LIN}\enspace local open-cell bound]\label{p5:gf:localopencell}
Let $(I,\tau,W,\Wb,d)$ be a Bessel system with parameters $(b,f)$ at a complex place, $\gamma\in G_1$ with $\pVocg:=\pVocg(Z(\gamma))>0$, $\rho\ge b$,
and suppose that some $y_0\in\pVocBox(\rho)$ has $\gamma^{-1}y_0\in\pVocBox(\rho)$. Put
\[
\pVocP_\rho(\gamma)=\Bigl(\frac{\rho^{9n}}{\pVocg}\Bigr)^{10^5n^4}\frac{|I|^2}{d\,c_G\,(\pVocg/2)^{k-1}} .
\]
There are a compact set $\mathcal A\subset G_1$, a probability space $(\mathcal T,m)$, a continuous map $t\colon\mathcal T\to\pVocFix$ and a finite
Borel measure $\pVocB$ on $G_1$ with $\pVocB(G_1)\le\pVocP_\rho(\gamma)$ such that:
\textup{(a)} for every bounded Borel $\varphi\colon G_1\to\C$,
\[
\int_{\mathcal T}\sum_{i,j\in I}\Bigl|\int_{\mathcal A}\varphi(z)\,W_i(\gamma t(q)z)\,\overline{W_j(t(q)z)}\,dz\Bigr|^2dm(q)\le\int_{G_1}|\varphi|^2\,d\pVocB ;
\]
\textup{(b)} for every $q\in\mathcal T$, every $z\in\pVocBox(\rho)$ with $\pVblell(\gamma t(q)z)\le\rho$ lies in $\mathcal A$.
\end{proposition}

\begin{proof}
\emph{Idea.} Write $\gamma=s_1\gamma_Zs_2$ with $s_1,s_2$ in the fixer (Lemma~\ref{p5:gf:oc-section}(c)) and shift by $t(h,u)=s_2^{-1}(uh)^{-1}$, so
that $\gamma t(h,u)=s_1\gamma_Z(uh)^{-1}$. Averaging over $(h,u)$ in a tube, the kernel splits into columns, each bounded by
Proposition~\ref{p5:gf:oc-schur}; the size of the tube cancels against the mass of $|W|^2$ on it (Lemma~\ref{p5:gf:oc-tube}).

\emph{Scales.} Let $Z=Z(\gamma)$. By Lemma~\ref{p5:gf:oc-cell}(c) with $y=y_0$, $|Z_{ab}|\le\rho^2$; as $n\le r\le b\le\rho$, (f) gives
$\pVocg\le\rho^{6n}$. Put
\[
\pVocM=\rho^{9n}/\pVocg,\qquad P_1=\pVocM^{45n},\qquad P=P_1^{\,n}=\pVocM^{45n^2}.
\]
Then $\pVocM\ge\rho^{3n}\ge\rho\ge b\ge8r$, $|Z_{ab}|\le\pVocM^2$, $\pVocg\ge\pVocM^{-1}$ (as $\pVocM\pVocg=\rho^{9n}\ge1$), $P\ge b^5$ and
$P\ge2\pVocM^{3n+1}$. By Lemma~\ref{p5:gf:oc-cell}(d),(e), $\|Z^{-1}\|\le\pVocM^{3n+1}$, and every $Y$ with $\|Y-Z\|\le P^{-6}$ satisfies the
hypotheses of Proposition~\ref{p5:gf:oc-schur} with $c_0=\pVocg/2$.

\emph{The data.} Let $\gamma=s_1\gamma_Zs_2$ (Lemma~\ref{p5:gf:oc-section}(c)), let $\Omega'$, $\mathcal A$ be as in Lemma~\ref{p5:gf:oc-tube}
with $P_1$ ($P_1\ge8r$), $\mathcal T=\pVblH\times\Omega'$ with $m=du^\circ(\Omega')^{-1}dh\,du^\circ$, and $t(h,u)=s_2^{-1}h^{-1}u^{-1}\in\pVocFix$.
Then $\gamma t(h,u)=s_1\gamma_Z(uh)^{-1}$.

\emph{Columns.} Let $\varphi$ be bounded Borel, $q=(h,u)\in\mathcal T$, $g=\gamma_Z(uh)^{-1}$ and $\tilde\varphi=\varphi\mathbf 1_{\mathcal A}$. As
$s_1,t(q)\in\pVblR$, and $W(\varsigma y)=W((h_\varsigma u_\varsigma h_\varsigma^{-1})h_\varsigma y)$ is a unimodular scalar times $\tau(h_\varsigma)W(y)$
for $\varsigma=h_\varsigma u_\varsigma\in\pVblR$ by \ref{p5:def:besselsystem:bessel}, with $\tau$ unitary, for fixed $j$ the vector
$(\int\tilde\varphi\,W_i(s_1gz)\overline{W_j(t(q)z)}dz)_i$ has the same norm as $(\int\tilde\varphi\,W_i(gz)\overline{W_j(t(q)z)}dz)_i$, and for
fixed $i$ the vector $(\int\tilde\varphi\,W_i(gz)\overline{W_j(t(q)z)}dz)_j$ (the conjugate of $\int\overline{\tilde\varphi W_i(gz)}\,W(t(q)z)dz$) has
the same norm as $(\int\tilde\varphi\,W_i(gz)\overline{W_j(z)}dz)_j$. Hence the integrand on the left of (a) is
$\sum_j|\int\beta_j(z)W(\gamma_Z(uh)^{-1}z)\,dz|^2$ with $\beta_j=\tilde\varphi\,\overline{W_j}$, which is Borel, integrable, and vanishes where
$\|z\|>P_1^9$, in particular where $\|z\|>P^{20}$. As $\|u\|\le P_1^8\le P^{20}$ on $\Omega'$, Proposition~\ref{p5:gf:oc-schur} gives
\[
\int_{\mathcal T}(\dots)\,dm\le\frac{P^{402n^2}}{du^\circ(\Omega')\,c_G\,(\pVocg/2)^{k-1}}\,\frac{|I|}d\sum_j\int|\beta_j|^2
=\int|\varphi|^2\,d\pVocB,\qquad d\pVocB=\frac{P^{402n^2}\,|I|\,\mathbf 1_{\mathcal A}|W|^2\,dz}{du^\circ(\Omega')\,c_G\,(\pVocg/2)^{k-1}\,d}.
\]
$\pVocB$ is finite ($\mathcal A$ compact, $W$ bounded), and by Lemma~\ref{p5:gf:oc-tube},
\[
\pVocB(G_1)\le3\,(2P_1^{18})^{2n^2}P^{402n^2}\,\frac{|I|^2}{d\,c_G(\pVocg/2)^{k-1}}\le\pVocM^{10^5n^4}\frac{|I|^2}{d\,c_G(\pVocg/2)^{k-1}}=\pVocP_\rho(\gamma),
\]
because $3\le\pVocM$, $(2P_1^{18})^{2n^2}\le P_1^{38n^2}=\pVocM^{1710n^3}$, $P^{402n^2}=\pVocM^{18090n^4}$ and $1+1710n^3+18090n^4\le10^5n^4$.

\emph{(b).} Let $q=(h,u)$, $z\in\pVocBox(\rho)$ with $\pVblell(\gamma t(q)z)\le\rho$, and $z'=(uh)^{-1}z$. As $uh$ fixes the frame,
$z'^{-1}f_a=z^{-1}f_a$, so $z'\in\pVocBox(\pVocM)$; and $\pVblell(\gamma_Zz')=\pVblell(s_1\gamma_Zz')\le\rho\le\pVocM$. Choose $\varsigma=h_\varsigma w\in\pVblR$ with
$\|\varsigma\gamma_Zz'\|<\pVocM$; then $w\in\sfU$ and $y=w\gamma_Zz'$ has $\|y\|=\|\varsigma\gamma_Zz'\|\le\pVocM$. Let $Z'=Z(w\gamma_Z)$. By
Lemma~\ref{p5:gf:oc-cell}(c) (at the point $y$, with $y^{-1}w\gamma_Z=z'^{-1}$) $|Z'_{ab}|\le\|y\|\pVocM\le\pVocM^2$, and $\pVocg(Z')=\pVocg$ by (b);
so $\|Z'^{-1}\|\le\pVocM^{3n+1}$ by (d). Lemma~\ref{p5:gf:oc-section}(d) gives
$\|z'^{-1}e^*_a\|\le n\pVocM^{3n+1}\pVocM+\frac n2\pVocM^{6n+2}\pVocM\le\pVocM^{6n+4}$, and $\|z'^{-1}f_a\|\le\pVocM$. By Lemma~\ref{p5:gf:oc-norm},
$\|z'\|\le8n\pVocM^{6n+4}\le\pVocM^{6n+5}\le P_1$. Then $u^{-1}z=hz'$ has norm $\le P_1$, so $z=u\cdot u^{-1}z\in\Omega'\cdot\{\|g\|\le P_1\}=\mathcal A$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{LIN}\enspace products of mean-square bounds]\label{p5:gf:oc-tensor}
Let $\mathcal V$ be a finite set and, for $v\in\mathcal V$, $(\mathcal T_v,m_v)$ a probability space, $\mathcal A_v\subset G_1$ compact,
$\kappa_v\colon\mathcal T_v\times\mathcal A_v\to\C^{I_v\times I_v}$ bounded Borel and $\pVocB_v$ a finite Borel measure, such that
$\int_{\mathcal T_v}\|\int_{\mathcal A_v}\varphi(z)\kappa_v(q,z)\,dz\|^2dm_v(q)\le\int|\varphi|^2d\pVocB_v$ for every bounded Borel $\varphi$ on $G_1$
(Frobenius norm). Then the same holds for $\mathcal T=\prod_v\mathcal T_v$, $m=\bigotimes_vm_v$, $\mathcal A=\prod_v\mathcal A_v$,
$\kappa(q,z)_{ij}=\prod_v\kappa_v(q_v,z_v)_{i_vj_v}$ ($i,j\in\prod_vI_v$), $\pVocB=\bigotimes_v\pVocB_v$, and every bounded Borel $\varphi$ on
$G_1^{\mathcal V}$.
\end{lemma}

\begin{proof}
By induction it suffices to treat $\mathcal V=\{1,2\}$. For $q_2\in\mathcal T_2$ and $i_2,j_2$ put
$\psi(z_1;q_2,i_2j_2)=\int_{\mathcal A_2}\varphi(z_1,z_2)\kappa_2(q_2,z_2)_{i_2j_2}dz_2$, bounded and Borel. By Fubini,
\[
\int_{\mathcal A}\varphi(z)\kappa(q,z)_{ij}\,dz=\int_{\mathcal A_1}\psi(z_1;q_2,i_2j_2)\,\kappa_1(q_1,z_1)_{i_1j_1}\,dz_1 .
\]
Summing over $i_1,j_1$ and integrating
over $q_1$, the hypothesis for $v=1$ bounds this by $\int|\psi(z_1;q_2,i_2j_2)|^2d\pVocB_1(z_1)$; summing over $i_2,j_2$, integrating over
$q_2$ and exchanging the integrals (Tonelli), the hypothesis for $v=2$ at each fixed $z_1$ gives the bound
$\int\int|\varphi(z_1,z_2)|^2d\pVocB_2\,d\pVocB_1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the product of the local constants]\label{p5:gf:oc-constant}
Assume (F1)--(F4), (F7), and let the Bessel systems at the places $v\in\Phi$ be those of Theorem~\ref{p5:thm:besselexist}, so that
$d=d_{\lambda_v}$. Let $\gamma\in G(E^+)$ with $\Tdisc(\gamma)\ne0$ and $x=\prod_v|\Tdisc(\gamma)|_v\ge1$, let $\gamma_v\in G_1$ be its image at $v$
(rescaled basis), $\pVocg_v=\pVocg(Z(\gamma_v))$, and $\rho=b^{37n}$. Then $\pVocg_v=S_v^2|\Tdisc(\gamma)|_v>0$ with $S_v=\prod_{a=0}^{\varrho}s_v(a)$,
and, with $\pVocP$ formed with the system at $v$,
\[
\prod_{v\in\Phi}\pVocP_\rho(\gamma_v)\le\bigl(\tfrac12\nu\,\sigma^\top(x)\bigr)^2 .
\]
\end{lemma}

\begin{proof}
\emph{The identity.} In the rescaled basis (Part~III, Definition~\xref{p3:def:realframe}; \S\ref{p5:B3ef:ss:constants}, ``Scales at the complex
places''), $Z(\gamma_v)_{ab}=\sigma_a\sigma_b\,\Phi_v(Z(\gamma)_{ab})$ with the real scales $\sigma_a=(\kappa^{\R}_v)^{\varrho-a}N^{-1/2}$ of the frame vectors, and $\sigma_a^2=s_v(a)=(\kappa^{\R}_v)^{2(\varrho-a)}/N>0$ (frame indices
$0,\dots,\varrho$ as in \S\ref{p5:B3ef:ss:constants}). Hence $\det Z(\gamma_v)=S_v\Phi_v(\delta_n(\gamma))$ and
$D_{n-1}(Z(\gamma_v))=(S_v/s_v(\varrho))\Phi_v(\delta_{n-1}(\gamma))=S_vN\Phi_v(\delta_{n-1}(\gamma))$. As $E$ is a CM field,
$\Phi_v(\bar\alpha)=\overline{\Phi_v(\alpha)}$, so $\pVocg_v=S_v^2(|\Phi_v\delta_n|^2-N^2|\Phi_v\delta_{n-1}|^2)=S_v^2\Phi_v(\Tdisc(\gamma))$, which is
$S_v^2|\Tdisc(\gamma)|_v>0$ because $\Tdisc(\gamma)$ is totally nonnegative and nonzero (Lemma~\ref{p5:B3d:lem:normid}).

\emph{Separation of $x$.} Put $e=10^5n^4$ and $x_v=|\Tdisc(\gamma)|_v$. Then $\prod_v\pVocP_\rho(\gamma_v)=\mathcal C\,x^{-(e+k-1)}$ with
$\mathcal C=\prod_v(\rho^{9n}/S_v^2)^e\,2^{k-1}|I_v|^2/(d_{\lambda_v}c_GS_v^{2(k-1)})$, and $x^{e+k-1}\ge x^k$ as $x\ge1$.

\emph{The scales.} By (F3), (F4), $1\le N\le b^{60n}$ and $1\le|\kappa^{\R}_v|\le b^{23}$, so $b^{-60n}\le s_v(a)\le b^{46n}$, hence
$b^{-60n^2}\le S_v\le b^{46n^2}$, and $\lambda_v:=\prod_as_v(a)^{k+2(\varrho-a)}=S_v^k\prod_as_v(a)^{2(\varrho-a)}\le S_v^kb^{92n^3}$. So
$\rho^{9n}/S_v^2\le b^{333n^2+120n^2}=b^{453n^2}$ and $S_v^{-2(k-1)}=S_v^2/(S_v^k)^2\le b^{92n^2}b^{184n^3}/\lambda_v^2$. With
$\Lambda_{\mathrm{fr}}=\prod_v\lambda_v$, $\degB=\prod_vd_{\lambda_v}$, $|\Jc|=\prod_v|I_v|$:
\[
\mathcal C\le2^{kf}b^{(453n^2e+92n^2+184n^3)f}\frac{|\Jc|^2}{\degB\,c_G^f\Lambda_{\mathrm{fr}}^2}\le2^{kf}\pVcrth\,\frac{|\Jc|^2}{\degB\,c_G^f\Lambda_{\mathrm{fr}}^2},
\]
because $453n^2e+92n^2+184n^3\le454\cdot10^5n^6\le k/4$, by $k\ge1000(2\varrho+2)^9=512000\,n^9$ and $n\ge10^8$ (F1).

\emph{(F7).} (F7) says $a_*\le(1+b^{-9})\Dmain\degB c_G^f\vol(\Ohat)^{-n}(\nu\Lambda_{\mathrm{fr}}/|\Jc|)^2$, i.e.
$|\Jc|^2/(\degB c_G^f\Lambda_{\mathrm{fr}}^2)\le2\Dmain\nu^2/(a_*\vol(\Ohat)^n)$.

\emph{Comparison with $\pVcrn$.} We claim $2^{kf}\pVcrn M^{2\varrho fk}\le\pVcrth\,a_*\vol(\Ohat)^n$. With $a_*=|\Rbar|\,|\overline\sfU|\,|\Cl|\,c_S$,
$|\overline\sfU|=M^{f\varrho(2k+2\varrho+1)}\ge M^{2\varrho fk}$, $\pVcrn=|\Rbar||\Cl|N^{-kf}$ and
$c_S=(\pi^k/((k-1)!N^k))^f|D_E|^{1/4}\vol(\Ohat)^k$ (\S\ref{p5:B3ef:ss:constants}), it suffices that
$2^{kf}((k-1)!)^f\le\pVcrth\,\pi^{kf}|D_E|^{1/4}\vol(\Ohat)^{k+n}$. Now $|D_E|\ge1$, $(k-1)!\le k^k$, $\mathrm{rd}_E\ge1$,
$\vol(\Ohat)=(2/\mathrm{rd}_E)^f\ge\mathrm{rd}_E^{-f}$ and $n\le k$, so it suffices that $(2k\,\mathrm{rd}_E^2)^{kf}\le b^{kf/4}$, which follows from
$(200fk\,\mathrm{rd}_E)^{1000}\le b$ (F2).

\emph{Conclusion.} Combining, $\mathcal C\le2\pVcrth^2\nu^2\Dmain/(\pVcrn M^{2\varrho fk})\le(\frac12\nu\pVcrth^2)^2\Dmain/(\pVcrn M^{2\varrho fk})$,
as $\pVcrth^2\ge8$. Hence
$\prod_v\pVocP_\rho(\gamma_v)\le\mathcal Cx^{-k}\le\frac14\nu^2\pVcrth^4\Dmain/(\pVcrn(M^{2\varrho f}x)^k)=(\frac12\nu\sigma^\top(x))^2$.
\end{proof}

\begin{remark}[relation to earlier work]\label{p5:gf:oc-rem:sources}
(i) Schur's bound with derivatives is \ref{p5:def:besselsystem:schur}, proved in Proposition~\ref{p5:B2a:prop:schur} from Schur orthogonality
for discrete series. (ii) Lemma~\ref{p5:gf:oc-sobolev} is the elementary one-dimensional Sobolev (trace) inequality iterated over the
coordinates of a cube, the standard device for bounding point values by $L^2$ norms of derivatives; here it is applied to a family of
functions closed under differentiation, with the constant made explicit; it is proved above. (iii) Lemma~\ref{p5:gf:oc-mv} (MV) is of the type of Siegel's
computation of the fibre measures of the Gram map \cite{Siegel1935} (for hermitian forms compare \cite[Satz~V, p.~146]{Braun1941}, where it is not stated);
it concerns frames of a hyperbolic hermitian space, in the normalisations of \S\ref{p5:B2a:ss:norm}, and is proved
above by an explicit Jacobian computation (see the paragraph at the head of its proof). (iv) The balls $\mathcal B(\rho')$ of Lemma~\ref{p5:gf:oc-tube} are the balls of a homogeneous gauge for the dilations
$\delta_t$ of the two-step nilpotent group $\pVocUo$, a device of the analysis on homogeneous groups
(Folland--Stein, \emph{Hardy spaces on homogeneous groups}); the properties used are proved in the lemma. (v) Sylvester's law of
inertia and Hadamard's inequality are used in their textbook form.
\end{remark}

\begin{proposition}[\AnalysisTag{ANA}\enspace open-cell bound]\label{p5:B3d:prop:opencell}
Let $\gamma$ be near with $\Tdisc(\gamma)\ne0$ and $x=\prod_v|\Tdisc(\gamma)|_v\ge1$. Let $0\le\omega\le1$ be measurable on $G_\infty$, left
invariant under the fixer of the frame at every place, and zero at points that at some place lie in the cut but not in the frame box
$\{\|y^{-1}f_a\|\le b^{37n}\}$. Then
\[
\Bigl\|\int\omega(y)K^\flat_\gamma(y)\,dy\Bigr\|\le\tfrac12\nu\,\sigma^{\top}(x)+\int\omega\,\|K_\gamma-K^\flat_\gamma\|,\qquad
\sigma^\top(x)=\pVcrth^2\Bigl(\frac{\Dmain}{\pVcrn\,(M^{2\varrho f}x)^k}\Bigr)^{1/2}.
\]
\end{proposition}
\begin{proof}
\emph{Idea of the proof.} At each complex place, Proposition~\ref{p5:gf:localopencell} (applied to $\gamma_v^{-1}$) bounds the pairing of the
\emph{uncut} Bessel functions after a shift by an element of the fixer of the frame, on average over the shifts. The local bounds multiply
(Lemma~\ref{p5:gf:oc-tensor}); one shift does at least as well as the mean, and the invariance of $\omega$ under the fixer allows us to shift.
The support of the cut kernel lies in the region where the local bound holds; the difference between the cut and the uncut kernel gives the
second term; and the product of the local constants is at most $(\frac12\nu\sigma^\top(x))^2$ (Lemma~\ref{p5:gf:oc-constant}).

\emph{Conventions.} We prove the bound for every Borel $\omega\colon G_\infty\to\C$ with $|\omega|\le1$ and the other hypotheses, with
$\int|\omega|\,\|K_\gamma-K^\flat_\gamma\|$ as the second term; for $0\le\omega\le1$ this is the statement. (The hypothesis $x\ge1$ holds for the terms to which
the proposition is applied: in the proof of Proposition~\ref{p5:B3d:prop:size}, $\gamma$ lies over a block, so $\Tdisc(\gamma)$ is a nonzero algebraic
integer of $E^+$ and $x=|N_{E^+/\Q}\Tdisc(\gamma)|\ge1$.) $G_\infty=\prod_{v\in\Phi}G_1$ carries the product $dy$ of the measures $dg$; $\gamma_v\in G_1$ is the
image of $\gamma$ at $v$, and $y^{-1}f_a$ is read in the rescaled basis, as in Lemma~\ref{p5:B3a:lem:cutoff}(iii); $\rho=b^{37n}$.

\emph{Step 1: the frame boxes.} As $\gamma$ is near, there is a boxed $y_0$ with $\gamma^{-1}y_0$ boxed. A boxed point is reduced and has
$\pVcrell(y_v)\le b^{6n+2}$, so by Lemma~\ref{p5:B3a:lem:cutoff}(iii)
$\|y_v^{-1}f_a\|\le b^{27}b^{6n+2}\le\rho$ for all $v,a$. Thus $(y_0)_v$ and $(\gamma^{-1}y_0)_v$ lie in $\pVocBox(\rho)$ for every $v$.

\emph{Step 2: the local bounds.} Fix $v$ and put $\gamma'_v=\gamma_v^{-1}$. By Lemma~\ref{p5:gf:oc-cell}(b) and Lemma~\ref{p5:gf:oc-constant},
$\pVocg(Z(\gamma'_v))=\pVocg_v>0$; the point $y'=(\gamma^{-1}y_0)_v\in\pVocBox(\rho)$ has $\gamma_v'^{-1}y'=(y_0)_v\in\pVocBox(\rho)$; and
$\rho\ge b$. So Proposition~\ref{p5:gf:localopencell}, applied to the Bessel system at $v$ and to $\gamma'_v$, gives $\mathcal A_v$, $(\mathcal T_v,m_v)$,
$t_v$ and $\pVocB_v$ with $\pVocB_v(G_1)\le\pVocP_\rho(\gamma_v)$ (as $\pVocP_\rho(\gamma'_v)=\pVocP_\rho(\gamma_v)$). By Lemma~\ref{p5:gf:oc-tensor}, applied
to $\kappa_v(q_v,z_v)_{ij}=W_{v,i}(\gamma_v^{-1}t_v(q_v)z_v)\overline{W_{v,j}(t_v(q_v)z_v)}$ (bounded on $\mathcal T_v\times\mathcal A_v$ since $W_v$ is
continuous and bounded), with $\mathcal A=\prod_v\mathcal A_v$, $\mathcal T=\prod_v\mathcal T_v$, $m=\bigotimes m_v$, $\pVocB=\bigotimes\pVocB_v$ and
$\varphi=\overline\omega$,
\[
\int_{\mathcal T}\mathcal N(q)\,dm(q)\le\int|\omega|^2d\pVocB\le\pVocB(G_\infty)\le\Pi:=\prod_v\pVocP_\rho(\gamma_v),\qquad
\mathcal N(q)=\Bigl\|\int_{\mathcal A}\overline{\omega(z)}\,\tilde K(t(q)z)\,dz\Bigr\|^2,
\]
where $t(q)=(t_v(q_v))_v$ and $\tilde K(y)_{ij}=W_i(\gamma^{-1}y)\overline{W_j(y)}$ ($i,j\in\Jc$), and $\tilde K^\flat$ likewise with $\Wb$.
$\mathcal N$ is Borel (Fubini). As $m$ is a probability measure and $\Pi<\infty$, the set $\{q:\mathcal N(q)\le\Pi\}$ has positive measure;
fix $q^\star$ in it and put $s=t(q^\star)$, so that $s_v\in\pVocFix$ for every $v$.

\emph{Step 3: support of the shifted cut kernel.} Let $z\in G_\infty$ with $\overline{\omega(sz)}\tilde K^\flat(sz)\ne0$. Then $\omega(sz)\ne0$,
$\Wb_v(s_vz_v)\ne0$ and $\Wb_v(\gamma_v^{-1}s_vz_v)\ne0$ for every $v$; by (W3), $\pVcrell(s_vz_v)\le b^{6n+2}$ and
$\pVcrell(\gamma_v^{-1}s_vz_v)\le b^{6n+2}\le\rho$. So $sz$ lies in the cut at every place, and as $\omega(sz)\ne0$ the hypothesis on $\omega$ gives
$s_vz_v\in\pVocBox(\rho)$, i.e.\ $z_v\in\pVocBox(\rho)$, since $s_v$ fixes the frame. By Proposition~\ref{p5:gf:localopencell}(b) at $v$ (for
$\gamma'_v$ and $q^\star_v$), $z_v\in\mathcal A_v$. Hence $z\in\mathcal A$.

\emph{Step 4: cut versus full.} Put $\tilde F^\sigma(y)=\overline{\omega(y)}\tilde K^\sigma(y)$ for $\sigma\in\{\text{full},\flat\}$. These are bounded on
compact sets ($W$, $\Wb$ continuous), and $\tilde F^\flat(s\,\cdot)$ vanishes off the compact set $\mathcal A$. By left invariance of $dy$, Step~3,
and $\omega(sz)=\omega(z)$ (invariance of $\omega$ under the fixers),
\[
\int\tilde F^\flat(y)\,dy=\int_{\mathcal A}\tilde F^\flat(sz)\,dz=\int_{\mathcal A}\overline{\omega(z)}\,\tilde K(sz)\,dz-\int_{\mathcal A}(\tilde F-\tilde F^\flat)(sz)\,dz .
\]
The norm of the first term is $\mathcal N(q^\star)^{1/2}\le\Pi^{1/2}$, and that of the second is at most
$\int_{\mathcal A}|\omega(sz)|\,\|\tilde K-\tilde K^\flat\|(sz)\,dz\le\int|\omega|\,\|\tilde K-\tilde K^\flat\|$. Finally
$K^\sigma_\gamma(y)_{ij}=\overline{\tilde K^\sigma(y)_{ji}}$, so $\int\omega K^\flat_\gamma$ is the conjugate transpose of $\int\tilde F^\flat$ and
$\|K_\gamma-K^\flat_\gamma\|=\|\tilde K-\tilde K^\flat\|$ pointwise (Frobenius norms). Therefore
\[
\Bigl\|\int\omega K^\flat_\gamma\Bigr\|\le\Pi^{1/2}+\int|\omega|\,\|K_\gamma-K^\flat_\gamma\|\le\tfrac12\nu\,\sigma^\top(x)+\int|\omega|\,\|K_\gamma-K^\flat_\gamma\|,
\]
by Lemma~\ref{p5:gf:oc-constant}.
 \end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Schur test for one orbit]\label{p5:B3d:prop:schur}
Let $\gamma\in\pVcrX(c,s,c')$ have cell rank $j\ge1$, $i=\min(\varrho,j)$. Then
\[
\Bigl(\sum_{\delta\in\sfU^0_c\gamma\sfU^0_{c'}}\int\beta_c(y)\beta_{c'}(\delta^{-1}y)\|K^\flat_\delta(y)\|\,dy\Bigr)^2
\le\Bigl(\nu\,|\Jc|\,\pVcrth^2\,(b^{13}/M^2)^{ikf}\Bigr)^2\,\Bigl(\frac{N^f}{\mathfrak g^\sharp(\gamma)}\Bigr)^k .
\]
\end{proposition}
Two steps of the proof are elementary and we give them in full.

\begin{lemma}[\AnalysisTag{ANA}\enspace Cauchy--Schwarz step]\label{p5:B3d:lem:cs}
For terms $\delta$ let $\omega_\delta>0$ be measurable on $G_\infty$ with $\omega_{\delta^{-1}}(\delta^{-1}y)=\omega_\delta(y)^{-1}$, and put
$S_{c,c'}(\delta)=\int\beta_c(y)\beta_{c'}(\delta^{-1}y)\|\Wb(y)\|^2\omega_\delta(y)\,dy$. For every set $O$ of terms,
\[
\Bigl(\sum_{\delta\in O}\int\beta_c(y)\beta_{c'}(\delta^{-1}y)\|K^\flat_\delta(y)\|\,dy\Bigr)^2\le\sum_{\delta\in O}S_{c,c'}(\delta)\cdot\sum_{\delta\in O^{-1}}S_{c',c}(\delta).
\]
The weight $\omega_\delta(y)=\prod_v\nu_v(\delta,y)^{-(k+i)}$ has this property, where $\nu_v(\delta,y)$ is the ratio of the volumes of the
orthogonal projections of $\delta f$ and of $f$ to the maximal negative subspace attached to $y_v$.
\end{lemma}
\begin{proof}
$\|K^\flat_\delta(y)\|=\|\Wb(y)\|\,\|\Wb(\delta^{-1}y)\|$ for a rank-one tensor. By Cauchy--Schwarz with $\omega_\delta$ and $\omega_\delta^{-1}$ the
integral is at most $S_{c,c'}(\delta)^{1/2}$ times $\bigl(\int\beta_c(y)\beta_{c'}(\delta^{-1}y)\|\Wb(\delta^{-1}y)\|^2\omega_\delta(y)^{-1}dy\bigr)^{1/2}$,
and the substitution $y=\delta y'$ turns the second integral into $S_{c',c}(\delta^{-1})$. Cauchy--Schwarz for the sum over $\delta$
finishes. For the weight: the negative subspace attached to $\delta^{-1}y$ is $\delta^{-1}$ times that of $y$, and $\delta$ is an
isometry, so $\nu_v(\delta^{-1},\delta^{-1}y)=\nu_v(\delta,y)^{-1}$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Hua's bound]\label{p5:B3d:lem:hua}
Let $k\ge7$, $i\ge1$, $G\in M_k(\C)$ positive definite, $S\in GL_i(\C)$ and $c\in\C^{i\times k}$. Then
\[
\int_{\C^{i\times k}}\det\bigl(G+(SA+c)^*(SA+c)\bigr)^{-(k+i)}\,dA\ \le\ |\det S|^{-2k}(\det G)^{-k}.
\]
\end{lemma}
\begin{proof}
The substitution $A\mapsto S^{-1}(A-c)$ has real Jacobian $|\det S|^{-2k}$, so we may take $S=1$, $c=0$. Let $a_1,\dots,a_i$ be the rows
of $A$, so $A^*A=\sum_ma_m^*a_m$. For positive definite $G'$ and $p>k$, $\det(G'+a^*a)=\det G'\,(1+aG'^{-1}a^*)$, and the substitution
$a=wG'^{1/2}$ gives $\int_{\C^k}\det(G'+a^*a)^{-p}da=(\det G')^{1-p}\int_{\C^k}(1+|w|^2)^{-p}dw=(\det G')^{1-p}\pi^k\Gamma(p-k)/\Gamma(p)$.
Integrating $a_i,a_{i-1},\dots,a_1$ in turn with $p=k+i,k+i-1,\dots,k+1$ gives
$(\det G)^{-k}\prod_{m=1}^{i}\pi^k\Gamma(m)/\Gamma(k+m)$. Each factor is at most $\pi^k/k!\le1$ for $k\ge7$.
(Hua evaluated determinant integrals of this kind over the classical domains exactly \cite{Hua1963}; here only
the upper bound after an affine change of rows is needed, and it is proved above.)
\end{proof}

\providecommand{\pVschbox}{\mathbf 1_{\mathrm{box}}}   %
\providecommand{\pVschL}{\mathsf L}                     %
\providecommand{\pVschT}{\mathsf T}                     %
\providecommand{\pVschw}{\mathsf w}                     %
\providecommand{\pVschcol}{\Lambda^{\mathrm{col}}}      %

\subsubsection*{Auxiliary statements for Proposition~\ref{p5:B3d:prop:schur}}

\noindent\emph{Source of Lemma~\ref{p5:B3d:lem:hua}.} (1) Hua Loo-Keng evaluated integrals of powers of $\det(1+A^*A)$ over spaces of
complex matrices exactly, in his work on harmonic analysis on the classical domains \cite{Hua1963}. (2) We need only an upper bound, with a shift $c$, a scaling $S$ and a
positive definite $G$; it is obtained row by row from the one-vector integral. (3) The bound is proved in Lemma~\ref{p5:B3d:lem:hua}.

\noindent\textbf{Conventions at the complex places.} At $v\in\Phi$ we use the rescaled basis of Part~III,
Definition~\xref{p3:def:realframe}, as in Remark~\ref{p5:gf:frameconv}: $G(E^+_v)$ is $G_1=U(J_1)$ acting on $\C^r$, whose standard basis
is $e_1,\dots,e_\varrho,x_1,\dots,x_k,z,e^*_1,\dots,e^*_\varrho$ (as in \S\ref{p5:B2a:ss:group}); $h_1(u,w)=u^{\mathsf H}J_1w$; $\|\cdot\|$ is the Euclidean norm, and
$|h_1(u,w)|\le\|u\|\,\|w\|$ because $J_1$ is a signed permutation matrix. We write $\varepsilon_1,\dots,\varepsilon_n$ for the standard basis
vectors at the positions of $e_1,\dots,e_\varrho,z$ (the \emph{unit frame}; $h_1(\varepsilon_a,\varepsilon_b)=-\delta_{an}\delta_{bn}$),
$A_1=\langle\varepsilon_1,\dots,\varepsilon_\varrho\rangle$, and, for $w\in\C^r$, $w_X\in\C^k$ for its coordinates at $x_1,\dots,x_k$; for a
rational vector $u\in Y_0$, $u_X\in X_0$ is its component in $X_0$. In $G_1$, the frame vectors of $y$ are the $y^{-1}\varepsilon_a$ (this is
the meaning of $y_v^{-1}f_a$ in \S\S\ref{p5:sec:unfolding}, \ref{p5:sec:crude}). For $g\in G_1$ let
$Z_1(g)=(h_1(\varepsilon_a,g\varepsilon_b))_{a,b\le n}$. The pair $(\mu,\mu')\in\C^2$ \emph{occurs at} $a$ for $g$ if
$\sum_{a'\le a}x_{a'}\varepsilon_{a'}=g\sum_{a'\le a}x'_{a'}\varepsilon_{a'}$ with $x_a=\mu$, $x'_a=\mu'$; a \emph{norm-one pair occurs
from} $j$ for $g$ if for one $\zeta\in\C$ with $|\zeta|=1$ the pair $(\zeta,1)$ occurs at every $a\in\{j+1,\dots,n\}$. For $y\in G_1$,
$\pVcrell(y)=\inf_{s\in\Rb_1}(\|sy\|+1)$ (Definition~\ref{p5:B2a:def:length}; $\|\cdot\|$ the operator norm), and $\|g^{-1}\|=\|g\|$ for
$g\in G_1$ (\S\ref{p5:sec:bessel}).

Let $\sigma_{v,a}=s_v(f_a)$ be the real scale of the frame vector $f_a$: $\sigma_{v,a}=(\kappa^{\R}_v)^{\varrho-a+1}N^{-1/2}$ for $a\le\varrho$
and $\sigma_{v,n}=N^{-1/2}$; scales of $X_0$ are $1$. As recalled in Remark~\ref{p5:gf:frameconv}, the coordinate vector of
$u\in Y_0\otimes_{E,\Phi_v}\C$ is $D_v^{-1}u$, with $\Phi_v(h(u,w))=h_1(D_v^{-1}u,D_v^{-1}w)$, the coordinate vector of $f_a$ is
$\sigma_{v,a}^{-1}\varepsilon_a$, and $\gamma_v=D_v^{-1}\Phi_v(\gamma)D_v$; hence $\gamma_v\varepsilon_b=\sigma_{v,b}D_v^{-1}\Phi_v(\gamma f_b)$ for
$\gamma\in G(E^+)$, and:
\begin{enumerate}[label=(R\arabic*),wide]
\item\label{p5:gf:sch:R1} $Z_1(\gamma_v)_{ab}=\sigma_{v,a}\sigma_{v,b}\,\Phi_v(Z(\gamma)_{ab})$;
\item\label{p5:gf:sch:R2} $(\gamma_v\varepsilon_b)_X=\sigma_{v,b}\,\Phi_v((\gamma f_b)_X)$, and $\gamma_v\varepsilon_b-\gamma'_v\varepsilon_b\in A_1$ if
$\gamma f_b-\gamma'f_b\in A$;
\item\label{p5:gf:sch:R3} if a norm-one pair occurs from $j$ for $\gamma$ (Definition~\ref{p5:B3d:def:pairs}, with $\zeta$), then a
norm-one pair occurs from $j$ for $\gamma_v$, with $\Phi_v(\zeta)$: apply $D_v^{-1}\Phi_v$ to $fx=\gamma fy$, which gives
$\sum_a\Phi_v(x_a)\sigma_{v,a}^{-1}\varepsilon_a=\gamma_v\sum_a\Phi_v(y_a)\sigma_{v,a}^{-1}\varepsilon_a$, and multiply by the scale at the top
index; $|\Phi_v\zeta|^2=\Phi_v(\zeta\bar\zeta)=1$ as $E$ is CM;
\item\label{p5:gf:sch:R4} if $u\in G(E^+)$ fixes every $f_a$ then $u_v$ fixes every $\varepsilon_a$; if $u\in\sfU(E^+)$ then $u_v\in\sfU_1$.
\end{enumerate}
$\sfU^0_1\subset\sfU_1$ is the subgroup fixing $\varepsilon_1,\dots,\varepsilon_n$, $\sfU^0_\infty=\prod_v\sfU^0_1$; it is a closed subgroup of
$G_\infty$, and $\Gamma^0_c=\{u_\infty:u\in\sfU^0_c(M)\}\subset\sfU^0_\infty$ by \ref{p5:gf:sch:R4} ($u\mapsto u_\infty$ is injective). A point
$y\in G_\infty$ is \emph{boxed} if it is reduced and $\pVcrell(y_v)\le b^{6n+2}$ for all $v$ (\S\ref{p5:B3d:ss:size}); $\pVschbox$ is the
indicator of the boxed points. By Lemma~\ref{p5:B3a:lem:cutoff}(iii), a boxed $y$ has
\begin{equation}\label{p5:gf:sch:framebox}
\|y_v^{-1}\varepsilon_a\|\le b^{27}\pVcrell(y_v)\le b^{6n+29}\le\rho:=b^{37n}\qquad(v\in\Phi,\ a\le n).
\end{equation}
We put $\theta=b^{6n+2}$.

\smallskip\noindent\textbf{The weight.} Let $N_0=\{w\in\C^r:J_1w=-w\}=\langle e_a-e^*_a\ (a\le\varrho),\,z\rangle$. On $N_0$,
$h_1(w,w)=-\|w\|^2$; on the $+1$-eigenspace of $J_1$, $h_1(w,w)=\|w\|^2$; the two eigenspaces are orthogonal for $h_1$ and $\dim N_0=n$. For
$y\in G_1$ the space $N_y=yN_0$ is a maximal negative definite subspace, $N_y^{\perp}=y\{J_1w=w\}$ is positive definite. Fix a basis
$\vartheta_1,\dots,\vartheta_n$ of $N_y$ with $h_1(\vartheta_l,\vartheta_m)=-\delta_{lm}$, and for a tuple $w=(w_1,\dots,w_n)$ of vectors put
$\Pi_y(w)=(h_1(\vartheta_l,w_b))_{l,b}\in M_n(\C)$ and $\mathrm{vol}_y(w)=|\det\Pi_y(w)|$; a second such basis differs by a unitary matrix, so
$\mathrm{vol}_y$ does not depend on the choice. For $g\in G_1$ put $gw=(gw_1,\dots,gw_n)$, $\varepsilon=(\varepsilon_1,\dots,\varepsilon_n)$, and
\[
\nu(g,y)=\mathrm{vol}_y(g\varepsilon)/\mathrm{vol}_y(\varepsilon),
\]
the ratio of the volumes of the projections of $g\varepsilon$ and $\varepsilon$ to $N_y$. The ratio $|\det\Pi_y(g\varepsilon)|/|\det\Pi_y(\varepsilon)|$ is
the same for every basis of $N_y$ (a change of basis multiplies both determinants by the same factor). For a term $\delta$ and $y\in G_\infty$,
$\nu_v(\delta,y)=\nu(\delta_v,y_v)$; this makes precise the weight of Lemma~\ref{p5:B3d:lem:cs}.

\begin{lemma}[\NumberTag{LIN}\enspace the volume ratio]\label{p5:gf:sch:vol}
Let $g,y\in G_1$. \textup{(a)} $\Pi_y(\varepsilon)$ is invertible; equivalently, the map $N_y\to\C^n$, $w\mapsto(h_1(\varepsilon_a,w))_a$, is
bijective. Hence $0<\nu(g,y)<\infty$, and $\nu$ is continuous on $G_1\times G_1$. \textup{(b)} $\nu(g^{-1},g^{-1}y)=\nu(g,y)^{-1}$.
\textup{(c)} If $u\in G_1$ fixes $\varepsilon_1,\dots,\varepsilon_n$, then $\nu(g,uy)=\nu(u^{-1}g,y)$.
\end{lemma}
\begin{proof}
(a) Let $\Pi_y(\varepsilon)x=0$ and $w=\sum_bx_b\varepsilon_b$. Then $(\Pi_y(\varepsilon)x)_l=h_1(\vartheta_l,w)=0$ for all $l$, i.e.\ $w\in N_y^\perp$, so
$h_1(w,w)\ge0$; but $h_1(w,w)=-|x_n|^2\le0$. So $h_1(w,w)=0$, $w=0$ ($N_y^\perp$ is definite) and $x=0$: $\Pi_y(\varepsilon)$ is invertible. In the
basis $\vartheta$, the map $w\mapsto(h_1(\varepsilon_a,w))_a$ has the matrix $\Pi_y(\varepsilon)^{\mathsf H}$, which is invertible.
$\mathrm{vol}_y(g\varepsilon)=\mathrm{vol}_{g^{-1}y}(\varepsilon)>0$ by the computation in (b) below. For continuity, use the (non-orthonormal) basis
$y(e_a-e^*_a)$ ($a\le\varrho$), $yz$ of $N_y$, which depends continuously on $y$; the ratio does not depend on the basis.
(b) $g^{-1}\vartheta$ is an admissible basis of $N_{g^{-1}y}$. As $g$ is an isometry, $h_1(g^{-1}\vartheta_l,g^{-1}\varepsilon_b)=h_1(\vartheta_l,\varepsilon_b)$
and $h_1(g^{-1}\vartheta_l,\varepsilon_b)=h_1(\vartheta_l,g\varepsilon_b)$; so $\mathrm{vol}_{g^{-1}y}(g^{-1}\varepsilon)=\mathrm{vol}_y(\varepsilon)$ and
$\mathrm{vol}_{g^{-1}y}(\varepsilon)=\mathrm{vol}_y(g\varepsilon)$. (c) $u\vartheta$ is an admissible basis of $N_{uy}$ and
$h_1(u\vartheta_l,w_b)=h_1(\vartheta_l,u^{-1}w_b)$, so $\mathrm{vol}_{uy}(w)=\mathrm{vol}_y(u^{-1}w)$; with $u^{-1}\varepsilon=\varepsilon$ this gives the claim.
\end{proof}

In particular $\omega_\delta(y)=\prod_v\nu_v(\delta,y)^{-(k+i)}$ satisfies $\omega_{\delta^{-1}}(\delta^{-1}y)=\omega_\delta(y)^{-1}$, as used in
Lemma~\ref{p5:B3d:lem:cs}. We call this exponent $i$ the \emph{shift}; it is fixed below as $i=\min(\varrho,j)$.

\begin{lemma}[\NumberTag{LIN}\enspace determinants with shared vectors]\label{p5:gf:sch:det}
Let $T\in M_n(\C)$, $I\subset\{1,\dots,n\}$, and $\Lambda\in\C^{I\times n}$ with $\Lambda_I=(\Lambda_{lb})_{l,b\in I}$ invertible. Suppose that for every
$b\notin I$ there are $x^{(b)},x'^{(b)}\in\C^n$, zero at all indices $>b$, with $x'^{(b)}_b=1$, $|x^{(b)}_b|=1$, $Tx'^{(b)}=x^{(b)}$ and
$\Lambda x^{(b)}=0$. Then $|\det T|=|\det(\Lambda T)_I|/|\det\Lambda_I|$, where $(\Lambda T)_I$ is the $I\times I$ block of columns $b\in I$.
\end{lemma}
\begin{proof}
Replacing $\Lambda$ by $\Lambda_I^{-1}\Lambda$ changes neither the hypotheses nor the right side, so let $\Lambda_I=1$. Let $\iota\colon\C^I\to\C^n$
be the inclusion of coordinates, so $\Lambda\iota=1$, and $M'=1_n+(T\iota-\iota)\Lambda$. For $b\in I$ put $x^{(b)}=x'^{(b)}=\varepsilon_b$; then
$\Lambda\varepsilon_b$ is the basis vector $b$ of $\C^I$ and $M'\varepsilon_b=\varepsilon_b+T\varepsilon_b-\varepsilon_b=T\varepsilon_b$. For $b\notin I$,
$M'x^{(b)}=x^{(b)}=Tx'^{(b)}$. With $X,X'$ the matrices with columns $x^{(b)},x'^{(b)}$ we get $TX'=M'X$; $X,X'$ are upper triangular with
diagonal entries of modulus $1$, resp.\ equal to $1$. So $|\det T|=|\det M'|=|\det(1_I+\Lambda(T\iota-\iota))|=|\det(\Lambda T\iota)|$
(Sylvester's identity $\det(1+PQ)=\det(1+QP)$).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Ostrowski--Taussky]\label{p5:gf:sch:ot}
Let $H,\Theta\in M_m(\C)$ with $H$ and $\Theta+\Theta^{\mathsf H}-H$ positive semidefinite. Then $|\det H|\le2^m|\det\Theta|$.
\end{lemma}
\begin{proof}
If $\det H=0$ there is nothing to prove; otherwise $H>0$, and $R=(\Theta+\Theta^{\mathsf H})/2\ge H/2>0$. Write $\Theta=R+\sqrt{-1}\,S$ with $S$
hermitian; then $\Theta=R^{1/2}(1+\sqrt{-1}\,S')R^{1/2}$ with $S'=R^{-1/2}SR^{-1/2}$ hermitian with real eigenvalues $s_l$, so
$|\det\Theta|=\det R\prod_l|1+\sqrt{-1}s_l|\ge\det R$. And $R^{-1/2}(H/2)R^{-1/2}\le1$ has eigenvalues in $(0,1]$, so $\det(H/2)\le\det R$.
Hence $2^{-m}\det H\le|\det\Theta|$.
\end{proof}
\noindent\emph{Source.} (1) Ostrowski and Taussky proved that a complex matrix whose hermitian part $R$ is positive definite has
$|\det\Theta|\ge\det R$. (2) We use it with the
monotonicity of the determinant to compare $\Theta$ with a positive semidefinite lower bound $H$ of $\Theta+\Theta^{\mathsf H}$, which costs the
factor $2^m$. (3) Both steps are proved above.

\begin{lemma}[\NumberTag{LIN}\enspace one complex place]\label{p5:gf:sch:oneplace}
Let $k\ge7$, $1\le j\le n$, $i=\min(\varrho,j)$, $I=\{1,\dots,i\}\cup\{n\}$ (ordered as written), $Z\in M_n(\C)$ with $B=Z_{I\times I}$ invertible,
$\delta_*=\det B$. Let $\gamma_0\in G_1$ with $Z_1(\gamma_0)=Z$ such that a norm-one pair occurs from $j$ for $\gamma_0$. Let $y\in G_1$ and
$\rho',\theta'>0$ with $\|y^{-1}\varepsilon_a\|\le\rho'$ ($a\le n$) and $\pVcrell(y)\le\theta'$. There is a continuous
$\varphi\colon\C^{k\times i}\to[0,\infty)$ with
\[
\int_{\C^{k\times i}}\varphi(C)\,dC\ \le\ (2\rho'^2)^{(i+1)i}\,\bigl(2^{i+1}\theta'^{\,2(j-i)}\bigr)^k\,|\delta_*|^{-(k+i)}
\]
($dC$ the Lebesgue measure $dx\,dy$ on each entry) such that $\nu(g,y)^{-(k+i)}\le\varphi(C)$ for every $C\in\C^{k\times i}$ and every $g\in G_1$
with $Z_1(g)=Z$, a norm-one pair occurring from $j$, and
\begin{equation}\label{p5:gf:sch:shiftcond}
(g\varepsilon_b)_X=(\gamma_0\varepsilon_b)_X+\textstyle\sum_{l=1}^{i}Z_{lb}\,C_{\cdot l}\qquad(b\in I),
\end{equation}
where $C_{\cdot l}\in\C^k$ is the column $l$ of $C$.
\end{lemma}
\begin{proof}
\emph{Step 1 (a triangular basis at $y$).} By Lemma~\ref{p5:gf:sch:vol}(a) there are unique $\omega^0_l\in N_y$ ($l\in I$) with
$h_1(\varepsilon_a,\omega^0_l)=(Z_{\cdot I}B^{-1})_{al}$ for all $a\le n$. Their pairings with $\varepsilon_I$ form $BB^{-1}=1$, so they are independent, and
their Gram matrix $G^0=(h_1(\omega^0_l,\omega^0_m))$ is negative definite ($N_y$ is). By the Cholesky factorisation of $-G^0$ taken in the reversed
order of $I$, there is a lower triangular invertible $\pVschL\in M_I(\C)$ ($\pVschL_{al}=0$ for $a<l$) with $\pVschL^{\mathsf H}(-G^0)\pVschL=1$. Put
$\omega_l=\sum_m\omega^0_m\pVschL_{ml}$. Then $\omega_l\in N_y$, $h_1(\omega_l,\omega_m)=-\delta_{lm}$, and
\begin{equation}\label{p5:gf:sch:omega}
h_1(\varepsilon_a,\omega_l)=(Z_{\cdot I}B^{-1}\pVschL)_{al}\quad(a\le n),\qquad\text{in particular}\quad(h_1(\varepsilon_a,\omega_l))_{a,l\in I}=\pVschL .
\end{equation}
Since $y^{-1}\omega_l\in N_0$ and $h_1(y^{-1}\omega_l,y^{-1}\omega_l)=-1$, $\|y^{-1}\omega_l\|=1$; hence $|\pVschL_{ll}|=|h_1(y^{-1}\varepsilon_l,y^{-1}\omega_l)|\le\rho'$
and $|\det\pVschL|\le\rho'^{\,i+1}$. Note that $\omega$ and $\pVschL$ depend only on $y$ and $Z$.

\emph{Step 2 (the ratio on the subframe).} Let $g$ be as in the statement. We claim
\begin{equation}\label{p5:gf:sch:subframe}
\nu(g,y)=|\det(h_1(\omega_l,g\varepsilon_b))_{l,b\in I}|\,/\,|\det\pVschL| .
\end{equation}
Write $\omega_l=\sum_mc_{ml}\vartheta_m$; as $h_1$ is conjugate-linear in the first variable, $\Lambda:=(h_1(\omega_l,\varepsilon_b))_{l\in I,b\le n}=c^{\mathsf H}\Pi_y(\varepsilon)$ and
$(h_1(\omega_l,g\varepsilon_b))_{l,b}=c^{\mathsf H}\Pi_y(g\varepsilon)=\Lambda T$ with $T=\Pi_y(\varepsilon)^{-1}\Pi_y(g\varepsilon)$, and $\nu(g,y)=|\det T|$. By
\eqref{p5:gf:sch:omega}, $\Lambda_I=\overline{\pVschL}^{\mathsf T}$ is invertible with $|\det\Lambda_I|=|\det\pVschL|$. Let $b\notin I$, so $i<b\le\varrho$,
hence $i=j<b$, and the pair $(\zeta,1)$ occurs at $b$ for $g$: $\sum x_a\varepsilon_a=g\sum x'_a\varepsilon_a$ with $x,x'$ zero above $b$, $x'_b=1$,
$|x_b|=1$. Applying $\Pi_y$ gives $\Pi_y(\varepsilon)x=\Pi_y(g\varepsilon)x'$, i.e.\ $Tx'=x$. The vector $w=\sum x_a\varepsilon_a$ lies in $A_1$ and in
$gA_1$ (as $b\le\varrho$), and $\Lambda x=(h_1(\omega_l,w))_l$. Now $h_1(w,\omega_l)=(x^{\mathsf H}Z_{\cdot I}B^{-1}\pVschL)_l$ by
\eqref{p5:gf:sch:omega}, and for every $b'$, $(Z^{\mathsf H}x)_{b'}=\sum_a\overline{h_1(\varepsilon_a,g\varepsilon_{b'})}x_a=h_1(g\varepsilon_{b'},w)=
h_1(g\varepsilon_{b'},g\textstyle\sum x'_a\varepsilon_a)=h_1(\varepsilon_{b'},\sum x'_a\varepsilon_a)=-\delta_{b'n}x'_n=0$. So $\Lambda x=0$, and
Lemma~\ref{p5:gf:sch:det} gives \eqref{p5:gf:sch:subframe}.

\emph{Step 3 (the image basis and Ostrowski--Taussky).} Put $\omega'_m=\sum_{b\in I}g\varepsilon_b(B^{-1}\pVschL)_{bm}$ ($m\in I$). Since
$h_1(\varepsilon_a,g\varepsilon_b)=Z_{ab}$, $h_1(\varepsilon_a,\omega'_m)=(Z_{\cdot I}B^{-1}\pVschL)_{am}=h_1(\varepsilon_a,\omega_m)$ for all $a\le n$. Hence
$d_m=\omega'_m-\omega_m$ is $h_1$-orthogonal to $\varepsilon_1,\dots,\varepsilon_n$, i.e.\ has no coordinate at the $e^*_a$ and at $z$: $d_m\in A_1\oplus\C^k$.
Let $v=(v_m)_{m\in I}\in\C^{k\times I}$, $v_m=(d_m)_X$. As $A_1$ is isotropic and orthogonal to $\C^k$, $h_1(d_l,d_m)=(v^{\mathsf H}v)_{lm}$. Let
$K'=(h_1(\omega_l,\omega'_m))_{l,m}$. Expanding $h_1(d_l,d_m)$ and using $h_1(\omega_l,\omega_m)=-\delta_{lm}$,
\[
(-K')+(-K')^{\mathsf H}-(1+v^{\mathsf H}v)=-\bigl(h_1(\omega'_l,\omega'_m)\bigr)_{l,m}\ \ge\ 0,
\]
because $\omega'_m\in g\langle\varepsilon_1,\dots,\varepsilon_n\rangle$ and $h_1(\sum x_a\varepsilon_a,\sum x_a\varepsilon_a)=-|x_n|^2\le0$. By
Lemma~\ref{p5:gf:sch:ot} with $H=1+v^{\mathsf H}v$, $\Theta=-K'$: $\det(1+v^{\mathsf H}v)\le2^{i+1}|\det K'|$. Now
$K'=(h_1(\omega_l,g\varepsilon_b))_{l,b\in I}B^{-1}\pVschL$, so by \eqref{p5:gf:sch:subframe}
$|\det K'|=\nu(g,y)|\det\pVschL|^2/|\delta_*|$. With $\det(1_I+v^{\mathsf H}v)=\det(1_k+vv^{\mathsf H})$:
\begin{equation}\label{p5:gf:sch:lower}
|\delta_*|\,\det(1_k+vv^{\mathsf H})\ \le\ 2^{i+1}|\det\pVschL|^2\,\nu(g,y).
\end{equation}

\emph{Step 4 (dependence on $C$).} Let $v^0$ be the matrix $v$ for $g=\gamma_0$ (which satisfies the hypotheses with $C=0$). By
\eqref{p5:gf:sch:shiftcond}, $(\omega'_m)_X-(\omega'^{\,0}_m)_X=\sum_{b\in I}\sum_{l\le i}Z_{lb}C_{\cdot l}(B^{-1}\pVschL)_{bm}=\sum_{l\le i}C_{\cdot l}\pVschL_{lm}$,
because for $l\le i$ the row $(Z_{lb})_{b\in I}$ is the row $l$ of $B$; and $\omega$ does not depend on $g$. So $v=v^0+C\pVschL_{[i],I}$, where
$\pVschL_{[i],I}$ consists of the rows $1,\dots,i$ of $\pVschL$. Since $\pVschL$ is lower triangular and $n$ is the last index of $I$,
$\pVschL_{ln}=0$ for $l\le i$: the last column $v_n=v^0_n$ does not depend on $C$, and the first $i$ columns are $V(C)=c_0+C\pVschL_1$, with
$c_0=(v^0_m)_{m\le i}$ and $\pVschL_1=(\pVschL_{lm})_{l,m\le i}$ (lower triangular, invertible). With $G=1_k+v^0_nv^{0\,\mathsf H}_n>0$,
$1_k+vv^{\mathsf H}=G+V(C)V(C)^{\mathsf H}$. Define
\[
\varphi(C)=\Bigl(\frac{2^{i+1}|\det\pVschL|^2}{|\delta_*|}\Bigr)^{k+i}\det\bigl(G+V(C)V(C)^{\mathsf H}\bigr)^{-(k+i)} .
\]
It is continuous, and \eqref{p5:gf:sch:lower} gives $\nu(g,y)^{-(k+i)}\le\varphi(C)$.

\emph{Step 5 (the integral).} $V(C)V(C)^{\mathsf H}=(SA+c)^{\mathsf H}(SA+c)$ with $A=C^{\mathsf H}\in\C^{i\times k}$, $S=\pVschL_1^{\mathsf H}$,
$c=c_0^{\mathsf H}$; $C\mapsto C^{\mathsf H}$ preserves Lebesgue measure. Lemma~\ref{p5:B3d:lem:hua} ($k\ge7$, $i\ge1$) gives
$\int\varphi\le(2^{i+1}|\det\pVschL|^2/|\delta_*|)^{k+i}|\det\pVschL_1|^{-2k}(\det G)^{-k}$. As $|\det\pVschL|=|\det\pVschL_1|\,|\pVschL_{nn}|$, this is
\[
\int\varphi\le\bigl(2^{i+1}|\det\pVschL|^2\bigr)^i\Bigl(2^{i+1}\frac{|\pVschL_{nn}|^2}{\det G}\Bigr)^k|\delta_*|^{-(k+i)}
\le(2\rho'^2)^{(i+1)i}\Bigl(2^{i+1}\frac{|\pVschL_{nn}|^2}{\det G}\Bigr)^k|\delta_*|^{-(k+i)},
\]
by Step~1. It remains to show $|\pVschL_{nn}|^2\le\theta'^{\,2(j-i)}\det G$, where $\det G=1+\|v^0_n\|^2$.

\emph{Case $j\le\varrho$} ($i=j$, $j-i=0$). The pair $(\zeta,1)$ occurs at $n$ for $\gamma_0$: $\sum x_a\varepsilon_a=\gamma_0\sum x'_a\varepsilon_a$ with
$x'_n=1$, $|x_n|=1$. For $b=\varrho,\varrho-1,\dots,j+1$ in turn, subtract $x'_b$ times the vectors of the occurrence of $(\zeta,1)$ at $b$ (zero above $b$,
$1$ at $b$ on the right side); this keeps the coordinates at $n$ and makes $x'$ vanish outside $I$. Then
$(Zx')_a=h_1(\varepsilon_a,\gamma_0\sum x'\varepsilon)=h_1(\varepsilon_a,\sum x\varepsilon)=-\delta_{an}x_n$, so $Bx'_I=-x_n\varepsilon_n$. As
$\pVschL\varepsilon_n=\pVschL_{nn}\varepsilon_n$, $\omega'^{\,0}_n=\pVschL_{nn}\gamma_0\varepsilon_IB^{-1}\varepsilon_n=-(\pVschL_{nn}/x_n)\sum_ax_a\varepsilon_a$.
So $h_1(\omega'^{\,0}_n,\omega'^{\,0}_n)=-|\pVschL_{nn}|^2$, and $h_1(\omega'^{\,0}_n,d^0_n)=0$ since $d^0_n$ is orthogonal to all $\varepsilon_a$. Hence
$-1=h_1(\omega_n,\omega_n)=h_1(\omega'^{\,0}_n-d^0_n,\omega'^{\,0}_n-d^0_n)=-|\pVschL_{nn}|^2+\|v^0_n\|^2$, i.e.\ $|\pVschL_{nn}|^2=\det G$.

\emph{Case $j=n$} ($i=\varrho$, $j-i=1$, $I=\{1,\dots,n\}$). As $\pVcrell(y)\le\theta'$ there is $s\in\Rb_1$ with $\|sy\|<\theta'$; write $s=h_su$ with
$h_s\in\Hb(\C)$ (Euclidean-unitary) and $u\in\sfU_1$, so $\|uy\|<\theta'$. By \eqref{p5:gf:sch:omega}, $h_1(\varepsilon_a,\omega_n)=\pVschL_{an}=0$ for
$a<n$, and $u^{-1}\varepsilon_n-\varepsilon_n\in A_1$ ($\sfU_1$ acts trivially on $A_1^\perp/A_1$). Hence
$|\pVschL_{nn}|=|h_1(u^{-1}\varepsilon_n,\omega_n)|=|h_1((uy)^{-1}\varepsilon_n,y^{-1}\omega_n)|\le\|(uy)^{-1}\|=\|uy\|<\theta'$, while $\det G\ge1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{LIN}\enspace packing along the isotropic directions]\label{p5:gf:sch:pack}
Let $c,c'\in\Cl$, $s\in\sfG$, $y'\in G_\infty$, and let $P\subset\pVcrX(c,s,c')$ be a set of terms such that $pf_a-p'f_a\in A$ for all
$p,p'\in P$ and $a\le n$. Then
\[
\sum_{p\in P}\beta_{c'}(p^{-1}y')\,\pVschbox(p^{-1}y')\ \le\ b^{12n^3\varrho f}\ \le\ \pVcrth .
\]
\end{lemma}
\begin{proof}
Let $P'$ be the set of $p\in P$ with $\beta_{c'}(p^{-1}y')\ne0$ and $p^{-1}y'$ boxed.
\emph{Same frame.} If $p,p'\in P'$ and $pf=p'f$, then $p^{-1}p'$ fixes the frame and $h_{c'}^{-1}p^{-1}p'h_{c'}=k_p^{-1}k_{p'}$ lies in $K$ with
reduction $s^{-1}s=1$, i.e.\ in $K(M)$; by Lemma~\ref{p5:B3a:lem:sameframe} (with $c''=c'$), $p^{-1}p'\in\sfU^0_{c'}(M)$.
Hence for a fixed $p\in P'$ the map $p'\mapsto u=p^{-1}p'$ is injective on $\{p'\in P':p'f=pf\}$, and
$\sum_{p'}\beta_{c'}(p'^{-1}y')\le\sum_{u\in\sfU^0_{c'}(M)}\beta^0_{c'}(u_\infty^{-1}p^{-1}y')=1$ (Lemma~\ref{p5:B3a:lem:cutoff}(ii); $\beta_{c'}\le\beta^0_{c'}$
as $\chi\le1$). So the sum is at most the number of distinct frames $pf$, $p\in P'$.
\emph{Separation.} Let $F(p)=((p^{-1}y')_v^{-1}\varepsilon_a)_{v,a}=(y'^{-1}_vp_v\varepsilon_a)_{v,a}$, with the norm
$\|F\|_{\max}=\max_{v,a}\|F_{v,a}\|$. For $p\in P'$, $\|F(p)\|_{\max}\le\rho$ by \eqref{p5:gf:sch:framebox}. By \ref{p5:gf:sch:R2},
$F(p)-F(p')$ lies in the real subspace $V=\prod_{v,a}y'^{-1}_vA_1$, of real dimension $d_V=2\varrho nf$. If $pf\ne p'f$, Lemma~\ref{p5:B3a:lem:rigid}
(with $R=1$, the point $z=p^{-1}y'$, which satisfies its hypotheses by \eqref{p5:gf:sch:framebox}, and the term $p^{-1}p'\in\pVcrX(c',1,c')$, for
which $(p^{-1}p')^{-1}z=p'^{-1}y'$) shows $\|F(p)-F(p')\|_{\max}\ge(N\rho)^{-1}$. Fix $p_0\in P'$. Representatives of the distinct frames give points
$F(p)-F(p_0)$ of $V$ at mutual distance $\ge\epsilon=(N\rho)^{-1}$ in the ball of radius $2\rho$; the balls of radius $\epsilon/2$ around them
are disjoint and lie in the ball of radius $2\rho+\epsilon/2$, so by comparing Lebesgue measures on $V\cong\R^{d_V}$ their number is at most
$(1+4\rho/\epsilon)^{d_V}=(1+4N\rho^2)^{d_V}\le b^{6n^2d_V}$, the last inequality as in the proof of Lemma~\ref{p5:B3a:lem:packing}. Finally
$6n^2d_V=12n^3\varrho f\le kf/4$ because $k\ge n^7\ge48n^4$ ((F1)), so $b^{6n^2d_V}\le\pVcrth$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the column lattice]\label{p5:gf:sch:col}
Let $c\in\Cl$, $i\ge1$, $L_c(E)=\{x\in X_0:\ x\in L_c\}$ (the rational points of the lattice $L_c$ of \S\ref{p5:B3d:ss:gain}), and
$\mathcal W=\prod_{v\in\Phi}\C^{k\times i}$ with Lebesgue measure. Then
$\pVschcol_c=\{(\Phi_v(q))_{v\in\Phi}:\ q\in E^{k\times i},\ \text{every column of }q\text{ in }L_c(E)\}$ ($\Phi_v$ applied entrywise) is a lattice in
$\mathcal W$, and it has a measurable fundamental domain $D$ with $1\le\vol(D)<\infty$.
\end{lemma}
\begin{proof}
$L_c$ is an $\Ohat$-lattice of full rank in $X_0(\mathbb A_f)=\mathbb A_f^k$, so $m\Ohat^k\subset L_c\subset m'^{-1}\Ohat^k$ for integers $m,m'\ge1$,
and, as $E\cap\Ohat=\mathcal O_E$, $m\mathcal O_E^k\subset L_c(E)\subset m'^{-1}\mathcal O_E^k$. The real-linear extension of $\Phi=(\Phi_v)_v$ is an isomorphism
$E\otimes_\Q\R\to\C^\Phi$ and $\Phi(\mathcal O_E)$ is a lattice (proof of Lemma~\ref{p5:B3a:lem:cutoff}, Step~4); so $\Phi(\mathcal O_E^{k\times i})$ is a
lattice in $\mathcal W$, and so is $\pVschcol_c$, which lies between $m$ and $m'^{-1}$ times it.
\emph{Integrality.} Give $\mathcal W$ the real inner product $\langle x,x'\rangle=\Re\sum_{v,a,l}\overline{x_{v,al}}x'_{v,al}$, for which the real and imaginary
parts of the entries are orthonormal coordinates. For lattice points $x=\Phi(q)$, $x'=\Phi(q')$,
$\langle x,x'\rangle=\sum_v\Re\Phi_v(t)$ with $t=\sum_lh(q_{\cdot l},q'_{\cdot l})$ ($h$ is the standard form on $X_0$). Here $t\in\mathcal O_E$, because
$h$ is integral on the class lattice $h_c\mathfrak M^\flat_0\supset L_c$ (proof of Lemma~\ref{p5:B3a:lem:cutoff}, \eqref{p5:gf:co:Lc}). We claim that
$\sum_v\Re\Phi_v(t)\in\Z$ for $t\in\mathcal O_E$. Indeed $E\supset\mu_{5040}$ (Part~II, Lemma~\xref{lem:field2}(a)) contains $\iota$ with
$\iota^2=-1$, and $\iota\in\mathcal O_E$. For each $v$ let $\tau_v\in\{\Phi_v,\bar\Phi_v\}$ be the embedding with $\tau_v(\iota)=\sqrt{-1}$. Then
$\Re\tau_v(t)=\Re\Phi_v(t)$ and $\Im\tau_v(t)=-\Re\tau_v(\iota t)=-\Re\Phi_v(\iota t)$. Since the $2f$ embeddings of $E$ are the $\Phi_v$ and $\bar\Phi_v$,
$\sum_v\Re\Phi_v(x)=\frac12\mathrm{Tr}_{E/\Q}(x)$; so $S=\sum_v\tau_v(t)=(p-\sqrt{-1}\,q)/2$ with $p=\mathrm{Tr}(t)$, $q=\mathrm{Tr}(\iota t)\in\Z$. $S$ and
$\bar S$ are algebraic integers, so $S\bar S=(p^2+q^2)/4$ is a rational algebraic integer, an integer; hence $p$ and $q$ are even and
$\sum_v\Re\Phi_v(t)=p/2\in\Z$.
\emph{Covolume.} Let $b_1,\dots,b_{d'}$ be a $\Z$-basis of $\pVschcol_c$ ($d'=2kif$) and $D=\{\sum_\alpha t_\alpha b_\alpha:\ t\in[0,1)^{d'}\}$, a
measurable fundamental domain. Its volume is $(\det(\langle b_\alpha,b_\beta\rangle))^{1/2}$; the Gram matrix has integer entries and is positive
definite, so its determinant is an integer $\ge1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace integration in stages]\label{p5:gf:sch:stages}
Let $c\in\Cl$ and let $F\colon G_\infty\to[0,\infty]$ be measurable with $F(u_\infty y)=F(y)$ for $u\in\sfU^0_c(M)$, $y\in G_\infty$. Let $D$ be a
measurable set of finite positive measure in a $\sigma$-finite measure space $(\mathcal X,dx)$, $\mathsf s\colon\mathcal X\to\sfU^0_\infty$ measurable,
and $C_0\in[0,\infty]$, such that
\begin{equation}\label{p5:gf:sch:meanhyp}
\int_DF(h\,\mathsf s(x)\,y)\,dx\le\vol(D)\,C_0\qquad\text{for all }h\in\sfU^0_\infty\text{ and all boxed }y.
\end{equation}
Then $\int_{G_\infty}\beta_c(y)\pVschbox(y)\|\Wb(y)\|^2F(y)\,dy\le C_0\,\nu\,|\Jc|$.
\end{lemma}
\begin{proof}
Let $H=\sfU^0_\infty=\prod_{v\in\Phi}\pVocUo$ (in the rescaled coordinates the frame-fixing unipotent group at $v$ is the group $\pVocUo$ of the notation before
Lemma~\ref{p5:gf:oc-cell}) with $dh=\bigotimes_vdu^\circ$; by Lemma~\ref{p5:gf:oc-fixer}(c) it is invariant under left and right
translations and under inversion. Let $\mathsf b(y)=\prod_v\chi(y_v)$ with $\chi$ as in Lemma~\ref{p5:gf:oc-fixer}(e); it is Borel, positive, and
$\int_H\mathsf b(hy)\,dh=\prod_v\int_{\pVocUo}\chi(h_vy_v)\,du^\circ(h_v)=1$ for every $y\in G_\infty$ (Tonelli). Only these properties of
$\mathsf b$ are used below (no continuity).

\emph{Disintegration.} For measurable $\Psi\ge0$ on $G_\infty$, by Tonelli, left invariance of $dy$, and $h\mapsto h^{-1}$ preserving $dh$,
\[
\int_{G_\infty}\Psi=\int_H\int_{G_\infty}\mathsf b(hy)\Psi(y)\,dy\,dh=\int_H\int_{G_\infty}\mathsf b(y)\Psi(h^{-1}y)\,dy\,dh
=\int_{G_\infty}\mathsf b(y)\int_H\Psi(hy)\,dh\,dy. \tag{$*$}
\]
\emph{Invariances.} Let $\chi^\square=\pVschbox$ and $w(y)=\|\Wb(y)\|^2$. For $h\in H$: $(hy)_v^{-1}\varepsilon_a=y_v^{-1}\varepsilon_a$, and whether $y$ is reduced depends only on these frame vectors (Lemma~\ref{p5:B3a:lem:cutoff}(iv)); $\pVcrell$ is left $\Rb_1$-invariant and
$H\subset\prod_v\Rb_1$; and $w(hy)=w(y)$ by (W1), as $|\psi_\sfU|=1$. So $\chi^\square(hy)=\chi^\square(y)$, $w(hy)=w(y)$. Also
$\beta_c\pVschbox=\beta^0_c\chi^\square$ (Lemma~\ref{p5:B3a:lem:cutoff}(ii): $\beta_c=\beta^0_c\chi$, and boxed points are reduced).

\emph{Changing the cutoff on an orbit.} For fixed $y$, $\phi(h)=\beta^0_c(hy)$ satisfies $\sum_{\gamma\in\Gamma^0_c}\phi(\gamma h)=1$ (Lemma~\ref{p5:B3a:lem:cutoff}(ii)),
and $\Phi(h)=F(hy)$ is left $\Gamma^0_c$-invariant. If $\phi'\ge0$ is another function with $\sum_\gamma\phi'(\gamma h)=1$, then, substituting
$h\mapsto\gamma^{-1}h$ (left invariance),
$\int_H\phi\Phi=\sum_\gamma\int_H\phi(h)\phi'(\gamma h)\Phi(h)dh=\sum_\gamma\int_H\phi(\gamma^{-1}h)\phi'(h)\Phi(h)dh=\int_H\phi'\Phi$. Apply this to
$\phi'(h)=\phi(ht^{-1})$, $t\in H$, and then substitute $h\mapsto ht$ (right invariance):
$\int_H\beta^0_c(hy)F(hy)dh=\int_H\beta^0_c(hy)F(hty)dh$. Taking $t=\mathsf s(x)$ and averaging over $x\in D$ (Tonelli; $(h,x)\mapsto F(h\mathsf s(x)y)$ is
measurable), for boxed $y$, by \eqref{p5:gf:sch:meanhyp},
\[
\int_H\beta^0_c(hy)F(hy)\,dh=\frac1{\vol(D)}\int_H\beta^0_c(hy)\int_DF(h\mathsf s(x)y)\,dx\,dh\le C_0\int_H\beta^0_c(hy)\,dh .
\]
\emph{Conclusion.} Apply $(*)$ to $\Psi=\beta^0_c\chi^\square wF$; by the invariances the inner integral is
\[
\chi^\square(y)w(y)\int_H\beta^0_c(hy)F(hy)\,dh\ \le\ C_0\int_H(\beta^0_c\chi^\square w)(hy)\,dh
\]
(both sides vanish unless $y$ is boxed). Applying $(*)$
backwards, $\int\beta_c\pVschbox wF\le C_0\int\beta^0_c\chi^\square w\le C_0\int_{G_\infty}\beta_cw$. By \eqref{p5:B3a:eq:unfoldU} with the left
$\sfU_\infty$-invariant function $w=\prod_v\|\Wb_v\|^2$, and (W2),
\[
\int_{G_\infty}\beta_cw=\nu\prod_v\int_{\sfU_1\backslash G_1}\|\Wb_v\|^2\le\nu\prod_v|I_v|=\nu|\Jc| .
\]
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the orbit]\label{p5:gf:sch:orbit}
Let $\gamma\in\pVcrX(c,s,c')$ have cell rank $j\ge1$, $i=\min(\varrho,j)$, $O=\sfU^0_c(M)\gamma\sfU^0_{c'}(M)$, and let $r_1,\dots,r_n\in E^n$ be the
rows of $Z(\gamma)$ and $\xi\in E^{i\times n}$ the matrix with rows $r_1,\dots,r_i$. Then:
\textup{(a)} every $p\in O$ lies in $\pVcrX(c,s,c')$, has $Z(p)=Z(\gamma)$ and cell rank $j$, and $pf_a-\gamma f_a\in A\oplus X_0$ for all $a\le n$;
\textup{(b)} $\xi$ has rank $i$;
\textup{(c)} $O$ is the union of at most $\iota_j(k_\gamma)^k$ sets $B$ (\emph{classes}) with the following property: for each class $B$ and
$p_0\in B$ there is a map $p\mapsto l(p)$ from $B$ to $L_c(E)^i$ (the matrices $l\in E^{k\times i}$ whose columns $l_1,\dots,l_i$ lie in $L_c(E)$)
with
\begin{equation}\label{p5:gf:sch:translate}
(pf_m)_X=(p_0f_m)_X+M\textstyle\sum_{b\le i}Z(\gamma)_{bm}\,l_b(p)\qquad(p\in B,\ m\le n).
\end{equation}
\end{lemma}
\begin{proof}
(a) Let $p=u\gamma u'$ with $u\in\sfU^0_c(M)$, $u'\in\sfU^0_{c'}(M)$. Then $k_p=(h_c^{-1}uh_c)k_\gamma(h_{c'}^{-1}u'h_{c'})$ with outer factors in
$K(M)$, so $p\in\pVcrX(c,s,c')$. As $u,u'$ fix the frame, $h(f_a,pf_b)=h(u^{-1}f_a,\gamma f_b)=Z(\gamma)_{ab}$. Cell ranks are constant on
$\sfU(E^+)\gamma\sfU(E^+)$ (Lemma~\ref{p5:B3d:lem:cellrank}). The $e^*_b$-coordinate of a vector $w$ is $h(e_b,w)$ and its $z$-coordinate is
$-h(z,w)/N$; for $w=pf_a$ and $w=\gamma f_a$ these are $Z(\gamma)_{ba}$ and $-Z(\gamma)_{na}/N$, so $pf_a-\gamma f_a\in A\oplus X_0$.
(b) If $j\le\varrho$, the leading $j\times j$ block of $Z(\gamma)$ has determinant $\delta_j(\gamma)\ne0$, so $r_1,\dots,r_j$ are independent; if
$j=n$, $\det Z(\gamma)=\delta_n\ne0$.
(c) \emph{Action of $\sfU^0$ on $X_0$-parts.} Let $u\in\sfU(E^+)$ fix every frame vector. Then $ux-x\in A$ for $x\in X_0$ ($u$ is trivial on
$A^\perp/A$), and $ue^*_b=e^*_b+x_b(u)+a_b(u)$ with $x_b(u)\in X_0$, $a_b(u)\in A$: indeed $h(e_{b'},ue^*_b)=h(u^{-1}e_{b'},e^*_b)=\delta_{bb'}$ and
$h(z,ue^*_b)=0$. Hence, for every $w\in Y_0$,
\begin{equation}\label{p5:gf:sch:Xpart}
(uw)_X=w_X+\textstyle\sum_{b\le\varrho}h(e_b,w)\,x_b(u).
\end{equation}
If moreover $u\in\sfU^0_c(M)$, then $(u-1)\mathcal L_c\subset M\mathcal L_c$ for the class lattice $\mathcal L_c=h_c\mathfrak M^\flat_0$ (proof of
Lemma~\ref{p5:B3a:lem:cutoff}, Step~1), and $e^*_b\in\mathcal L_c$; by the decomposition \eqref{p5:gf:co:Lc} of $\mathcal L_c$ along
$A\oplus A^*\oplus(X_0\oplus Ez)$, the component $x_b(u)$ of $(u-1)e^*_b$ lies in $Mh_c\mathfrak N\cap X_0(\mathbb A_f)=ML_c$.
\emph{Classes.} For $p=u\gamma u'\in O$, $pf_m=u\gamma f_m$, so by \eqref{p5:gf:sch:Xpart} $D(p):=((pf_m)_X-(\gamma f_m)_X)_m=\sum_{b\le\varrho}x_b(u)r_b$
(a $k\times n$ matrix, $x_b(u)r_b$ the product of a column and a row) with $x_b(u)\in ML_c$. Let $\lambda_1,\dots,\lambda_k$ be an $\Ohat$-basis of
$L_c$, $\widehat R$ and $\widehat R_i$ the $\Ohat$-spans of $r_1,\dots,r_\varrho$ and of $r_1,\dots,r_i$ in $\mathbb A_f^n$. Writing
$x_b(u)=M\sum_\mu c_{\mu b}\lambda_\mu$ ($c_{\mu b}\in\Ohat$), $D(p)=M\sum_\mu\lambda_\mu\rho_\mu(p)$ with $\rho_\mu(p)=\sum_bc_{\mu b}r_b\in\widehat R$; the
$\rho_\mu(p)$ are determined by $D(p)$ since $(\lambda_\mu)$ is an $\mathbb A_f$-basis. As $Z(\gamma)$ is the frame-product matrix of $k_\gamma$ (proof of
Lemma~\ref{p5:gf:nearframe}(c)), $\iota_j(k_\gamma)=[\widehat R:\widehat R_i]$ (for $j\ge\varrho$ both sides are $1$), finite by
Lemma~\ref{p5:gf:nearframe}(c). The classes are the fibres of $p\mapsto(\rho_\mu(p)\bmod\widehat R_i)_\mu\in(\widehat R/\widehat R_i)^k$; there are at
most $\iota_j(k_\gamma)^k$. Let $p,p_0$ be in one class. Then $\Delta=D(p)-D(p_0)=(pf_m)_X-(p_0f_m)_X$ is a rational $k\times n$ matrix and
$\Delta=M\sum_\mu\lambda_\mu\sum_{b\le i}d_{\mu b}r_b=MY\xi$ with $d_{\mu b}\in\Ohat$ and $Y=(y_1,\dots,y_i)$, $y_b=\sum_\mu d_{\mu b}\lambda_\mu\in L_c$. By (b)
there is $\xi'\in E^{n\times i}$ with $\xi\xi'=1$; so $Y=M^{-1}\Delta\xi'$ is rational, with columns in $L_c(E)$, and $l(p)=Y$ satisfies
\eqref{p5:gf:sch:translate}.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace one factor of the Schur test]\label{p5:gf:sch:factor}
Let $\gamma\in\pVcrX(c,s,c')$ have cell rank $j\ge1$, $i=\min(\varrho,j)$, $O=\sfU^0_c(M)\gamma\sfU^0_{c'}(M)$, and
$\mathfrak m(\gamma)=|N_{E/\Q}\delta_j(\gamma)|\,N^{-2f[j=n]}$. For a term $\delta$ put
\[
S^\square_{c,c'}(\delta)=\int_{G_\infty}\beta_c(y)\pVschbox(y)\,\beta_{c'}(\delta^{-1}y)\pVschbox(\delta^{-1}y)\,\|\Wb(y)\|^2\prod_v\nu_v(\delta,y)^{-(k+i)}\,dy .
\]
Then $\displaystyle\sum_{\delta\in O}S^\square_{c,c'}(\delta)\le\nu\,|\Jc|\,\pVcrth^2\,(b^{13}/M^2)^{ikf}\,\Bigl(\frac{\iota_j(k_\gamma)}{\sqrt{\mathfrak m(\gamma)}}\Bigr)^k$.
\end{lemma}
\begin{proof}
\emph{The weight.} For $p\in O$ and $y\in G_\infty$ let $\pVschw_p(y)=\beta_{c'}(p^{-1}y)\pVschbox(p^{-1}y)\prod_v\nu_v(p,y)^{-(k+i)}$ and
$F=\sum_{p\in O}\pVschw_p$, measurable. By Tonelli, $\sum_{\delta\in O}S^\square_{c,c'}(\delta)=\int\beta_c\pVschbox\|\Wb\|^2F$. For $u\in\sfU^0_c(M)$,
$\nu_v(p,u_\infty y)=\nu_v(u^{-1}p,y)$ (Lemma~\ref{p5:gf:sch:vol}(c), \ref{p5:gf:sch:R4}), so $\pVschw_p(u_\infty y)=\pVschw_{u^{-1}p}(y)$, and $p\mapsto u^{-1}p$
permutes $O$: $F(u_\infty y)=F(y)$. We verify \eqref{p5:gf:sch:meanhyp} of Lemma~\ref{p5:gf:sch:stages} for the following data.

\emph{The shifts.} Let $\mathcal X=\mathcal W=\prod_v\C^{k\times i}$, $D$ the fundamental domain of Lemma~\ref{p5:gf:sch:col}, and
$\pVschT_v=\mathrm{diag}(M/\sigma_{v,l})_{l\le i}$. For $x=(x_v)_v\in\mathcal W$ let $\mathsf s(x)_v^{-1}=\prod_{l\le i}T_{\varepsilon_l,w_{v,l}}$, where
$w_{v,l}\in\C^k\subset\C^r$ is the column $l$ of $x_v\pVschT_v$ and $T_{e,w}(t)=t+h_1(e,t)w-\bigl(h_1(w,t)+\frac12h_1(w,w)h_1(e,t)\bigr)e$ is the Eichler map
(an isometry for isotropic $e\perp w$; proof of Lemma~\ref{p5:B3a:lem:cutoff}, Step~2(b), with $\sigma=-\frac12h_1(w,w)$). $T_{\varepsilon_l,w}$ fixes every
$\varepsilon_a$ and lies in $\sfU_1$ (as in loc.\ cit.\ (ii)), and $(T_{\varepsilon_l,w}t)_X=t_X+h_1(\varepsilon_l,t)w$, $h_1(\varepsilon_{l'},T_{\varepsilon_l,w}t)=h_1(\varepsilon_{l'},t)$.
Hence $\mathsf s$ is continuous with values in $\sfU^0_\infty$ and
\begin{equation}\label{p5:gf:sch:shift}
(\mathsf s(x)_v^{-1}t)_X=t_X+\textstyle\sum_{l\le i}h_1(\varepsilon_l,t)\,(x_v\pVschT_v)_{\cdot l}\qquad(t\in\C^r).
\end{equation}

\emph{One class.} Fix $h\in\sfU^0_\infty$, a boxed $y$, $x\in\mathcal W$, and put $y'=h\mathsf s(x)y$. Let $B$ be a class of
Lemma~\ref{p5:gf:sch:orbit}(c), with $p_0\in B$ and $l\colon B\to L_c(E)^i$. For $p\in B$ and $v\in\Phi$ let $g_v=(h\mathsf s(x))_v^{-1}p_v$. By
Lemma~\ref{p5:gf:sch:vol}(c), $\nu_v(p,y')=\nu(g_v,y_v)$. We check the hypotheses of Lemma~\ref{p5:gf:sch:oneplace} at $v$ with $Z=Z_1(\gamma_v)$,
$\gamma_0=h_v^{-1}p_{0,v}$, $y_v$, $\rho'=\rho$, $\theta'=\theta$. By \ref{p5:gf:sch:R1} and Lemma~\ref{p5:gf:sch:orbit}(a), $Z_1(p_v)=Z_1(\gamma_v)$, and as
$h_v,\mathsf s(x)_v$ fix the unit frame, $Z_1(g_v)=Z_1(\gamma_0)=Z$. A norm-one pair occurs from $j$ for $p$ (Lemma~\ref{p5:gf:sch:orbit}(a)), hence for $p_v$
(\ref{p5:gf:sch:R3}), and for $g_v$ and $\gamma_0$, since a frame-fixing $u$ maps an occurrence $\sum x\varepsilon=p_v\sum x'\varepsilon$ to
$\sum x\varepsilon=u^{-1}p_v\sum x'\varepsilon$. The block $B_v=Z_{I\times I}$ is invertible by \eqref{p5:gf:sch:delta} below. By \eqref{p5:gf:sch:framebox}
and boxedness, $\|y_v^{-1}\varepsilon_a\|\le\rho$ and $\pVcrell(y_v)\le\theta$. Finally, by \eqref{p5:gf:sch:Xpart} at $v$ (the same computation in
$G_1$, with $h_1(\varepsilon_{b},\cdot)$), $(h_v^{-1}t)_X-(h_v^{-1}t')_X=t_X-t'_X$ whenever $h_1(\varepsilon_b,t)=h_1(\varepsilon_b,t')$ for $b\le\varrho$; with
\eqref{p5:gf:sch:shift}, \ref{p5:gf:sch:R2}, \ref{p5:gf:sch:R1} and \eqref{p5:gf:sch:translate},
\[
(g_v\varepsilon_m)_X-(\gamma_0\varepsilon_m)_X=\sigma_{v,m}\Phi_v\bigl((pf_m)_X-(p_0f_m)_X\bigr)+\textstyle\sum_lZ_{lm}(x_v\pVschT_v)_{\cdot l}
=\textstyle\sum_{l\le i}Z_{lm}\bigl((\Phi_v(l(p))+x_v)\pVschT_v\bigr)_{\cdot l},
\]
since $\sigma_{v,m}\Phi_v(MZ(\gamma)_{lm})=(M/\sigma_{v,l})Z_{lm}$. So \eqref{p5:gf:sch:shiftcond} holds with $C=(\Phi_v(l(p))+x_v)\pVschT_v$, and
Lemma~\ref{p5:gf:sch:oneplace} gives $\varphi_v$ (depending on $B,p_0,h,y$, not on $p$ or $x$) with
$\nu_v(p,y')^{-(k+i)}\le\varphi_v((\Phi_v(l(p))+x_v)\pVschT_v)$. Put $\Psi_B(x)=\prod_v\varphi_v(x_v\pVschT_v)$ on $\mathcal W$. For fixed $q\in L_c(E)^i$, the
$p\in B$ with $l(p)=q$ have the same $X_0$-parts of $pf_m$ by \eqref{p5:gf:sch:translate}, and the same $e^*$- and $z$-coordinates
(Lemma~\ref{p5:gf:sch:orbit}(a)); so $pf_m-p'f_m\in A$, and Lemma~\ref{p5:gf:sch:pack} at $y'$ gives
\[
\sum_{p\in B}\pVschw_p(y')\le\sum_{q}\Psi_B(\Phi(q)+x)\sum_{p\in B,\,l(p)=q}\beta_{c'}(p^{-1}y')\pVschbox(p^{-1}y')\le\pVcrth\sum_{\lambda\in\pVschcol_c}\Psi_B(\lambda+x),
\]
as $q\mapsto\Phi(q)=(\Phi_v(q))_v$ is injective. By Lemma~\ref{p5:gf:sch:col}, $\int_D\sum_\lambda\Psi_B(\lambda+x)\,dx=\int_{\mathcal W}\Psi_B$, and the linear
substitution $x_v\mapsto x_v\pVschT_v$ on $\C^{k\times i}$ has real Jacobian $|\det\pVschT_v|^{2k}$. Hence, with Lemma~\ref{p5:gf:sch:oneplace},
\[
\int_D\sum_{p\in B}\pVschw_p(h\mathsf s(x)y)\,dx\le\pVcrth\prod_v\mathcal K_v,\qquad
\mathcal K_v=|\det\pVschT_v|^{-2k}(2\rho^2)^{(i+1)i}\bigl(2^{i+1}\theta^{2(j-i)}\bigr)^k|\det B_v|^{-(k+i)} .
\]
Summing over the at most $\iota^k$ classes ($\iota=\iota_j(k_\gamma)$) and using $\vol(D)\ge1$, \eqref{p5:gf:sch:meanhyp} holds with
$C_0=\iota^k\pVcrth\prod_v\mathcal K_v$, and Lemma~\ref{p5:gf:sch:stages} gives $\sum_\delta S^\square_{c,c'}(\delta)\le\nu|\Jc|\,\iota^k\pVcrth\prod_v\mathcal K_v$.

\emph{The constants.} Let $P_v=|\Phi_v\delta_j(\gamma)|$ and $w_v=\prod_{l\le i}|\kappa^{\R}_v|^{\varrho-l+1}\ge1$ ((F4)). If $j\le\varrho$ (so $i=j$), the
common vector at $n$ constructed in the proof of Lemma~\ref{p5:gf:sch:oneplace} (case $j\le\varrho$) gives $x'$ supported in $I$ with $x'_n=1$ and
$B_vx'_I=-x_n\varepsilon_n$, $|x_n|=1$; by Cramer's rule, replacing the last column of $B_v$ by $B_vx'_I$ multiplies $\det B_v$ by $x'_n=1$, and expanding
along that column gives $|\det B_v|=|\det(Z_{ab})_{a,b\le j}|$. If $j=n$ this is trivial. With \ref{p5:gf:sch:R1}, in both cases
\begin{equation}\label{p5:gf:sch:delta}
|\det B_v|=\Bigl(\prod_{a\le j}\sigma_{v,a}^2\Bigr)P_v=w_v^2\,N^{-j}P_v\ne0,\qquad|\det\pVschT_v|=\prod_{l\le i}\frac M{|\sigma_{v,l}|}=\frac{M^iN^{i/2}}{w_v}.
\end{equation}
Substituting, $\mathcal K_v=\bigl[(2\rho^2)^{i+1}N^jw_v^{-2}P_v^{-1}\bigr]^i\,\bigl[2^{i+1}\theta^{2(j-i)}N^{j-i}M^{-2i}P_v^{-1}\bigr]^k$ (the powers of $N$:
$-ik+j(k+i)=ji+(j-i)k$; of $w_v$: $2k-2(k+i)=-2i$). Now: $w_v\ge1$; $P:=\prod_vP_v\ge1$, since $\delta_j(\gamma)$ is a nonzero algebraic integer (the
entries of $Z(\gamma)$ are, \S\ref{p5:B3a:ss:conv}) and $P^2=|N_{E/\Q}\delta_j(\gamma)|$; $(2\rho^2)^{i+1}N^j\le(b^{74n+1})^nb^{60n\cdot n}\le b^{135n^2}$ by
$N\le b^{60n}$ (F3); and $2^{i+1}\theta^{2(j-i)}\le b^{13i}$: for $j-i=0$, $2^{i+1}\le4^i$; for $j=n$ ($i=\varrho$), $2^{\varrho+1}b^{12n+4}\le
b^{\varrho/2+12\varrho+16}\le b^{13\varrho}$ ($b\ge1000$, $\varrho\ge32$). Hence
\[
\prod_v\mathcal K_v\le b^{135n^2fi}\,(b^{13}/M^2)^{ikf}\,\bigl(N^{(j-i)f}/P\bigr)^k\le\pVcrth\,(b^{13}/M^2)^{ikf}\,\mathfrak m(\gamma)^{-k/2},
\]
because $135n^2\varrho\le k/4$ ((F1): $k\ge n^7$), $j-i=[j=n]$ and $P^2/N^{2f(j-i)}=\mathfrak m(\gamma)$. This gives the claim.
\end{proof}

\noindent\emph{Source.} (1) Schur's test bounds a kernel operator by the geometric mean of its row and column sums against a positive weight and
its inverse \cite{Schur1911}. (2) Here the ``kernel'' is the orbit sum of amplitudes, the weight is the volume ratio
$\nu^{-(k+i)}$, and the row sums are bounded explicitly by integration in stages, a packing count and a Hua integral at each place; the constants are
those of the formal proof. (3) The row-sum bound is Lemma~\ref{p5:gf:sch:factor}; the test itself is Lemma~\ref{p5:B3d:lem:cs} and Step~2 below.

\begin{proof}[Proof of Proposition~\ref{p5:B3d:prop:schur}]
\emph{Idea of the proof.} By Cauchy--Schwarz with the volume-ratio weight (Lemma~\ref{p5:B3d:lem:cs}) the square is at most the product of a
row sum for the orbit of $\gamma$ and one for the orbit of $\gamma^{-1}$. Each row sum is bounded in Lemma~\ref{p5:gf:sch:factor}: integration in
stages along the frame-fixing unipotent group replaces the point by an average over Eichler shifts, the orbit falls into at most $\iota^k$
lattice-translate classes, packing controls the isotropic directions, and at each place an Ostrowski--Taussky lower bound for the volume ratio
and Hua's integral bound the average. The two row sums multiply to the stated bound because $\gamma^{-1}$ has the same cell rank and minor.

Let $O=\sfU^0_c(M)\gamma\sfU^0_{c'}(M)$ and $\iota=\iota_j(k_\gamma)$, $\iota'=\iota_j(k_\gamma^{-1})$.

\emph{Step 1 (boxed cutoffs).} Let $\delta\in O$ and $y$ with $\beta_c(y)\beta_{c'}(\delta^{-1}y)\|K^\flat_\delta(y)\|\ne0$. As
$\|K^\flat_\delta(y)\|=\|\Wb(y)\|\,\|\Wb(\delta^{-1}y)\|=\prod_v\|\Wb_v(y_v)\|\,\|\Wb_v((\delta^{-1}y)_v)\|$, (W3) gives $\pVcrell(y_v),\pVcrell((\delta^{-1}y)_v)\le b^{6n+2}$
for all $v$, and $\beta_c(y)\ne0\ne\beta_{c'}(\delta^{-1}y)$ makes $y$, $\delta^{-1}y$ reduced (Lemma~\ref{p5:B3a:lem:cutoff}(iii)). So both are boxed, and the
left side of the proposition is unchanged if $\beta_c$, $\beta_{c'}$ are replaced by $\beta_c\pVschbox$, $\beta_{c'}\pVschbox$.

\emph{Step 2 (Cauchy--Schwarz).} The proof of Lemma~\ref{p5:B3d:lem:cs} uses of $\beta_c,\beta_{c'}$ only that they are measurable and
$\ge0$; apply it with $\beta_c\pVschbox$, $\beta_{c'}\pVschbox$ and the weight $\omega_\delta=\prod_v\nu_v(\delta,\cdot)^{-(k+i)}$, which satisfies
$\omega_{\delta^{-1}}(\delta^{-1}y)=\omega_\delta(y)^{-1}$ by Lemma~\ref{p5:gf:sch:vol}(b). With Step~1 and the notation of Lemma~\ref{p5:gf:sch:factor},
\[
\Bigl(\sum_{\delta\in O}\int\beta_c(y)\beta_{c'}(\delta^{-1}y)\|K^\flat_\delta(y)\|\,dy\Bigr)^2\le\sum_{\delta\in O}S^\square_{c,c'}(\delta)\cdot\sum_{\delta\in O^{-1}}S^\square_{c',c}(\delta).
\]

\emph{Step 3 (the inverse orbit).} $O^{-1}=\sfU^0_{c'}(M)\gamma^{-1}\sfU^0_c(M)$, and $\gamma^{-1}\in\pVcrX(c',s^{-1},c)$ with $k_{\gamma^{-1}}=k_\gamma^{-1}$. Since
$Z(\gamma^{-1})_{ab}=h(f_a,\gamma^{-1}f_b)=h(\gamma f_a,f_b)=\overline{Z(\gamma)_{ba}}$, $Z(\gamma^{-1})=Z(\gamma)^*$, so $\delta_l(\gamma^{-1})=\overline{\delta_l(\gamma)}$
for all $l$ and $\Tdisc(\gamma^{-1})=\Tdisc(\gamma)$. If $(\zeta,1)$ occurs at $a$ for $\gamma$ ($fx=\gamma fy$), then $(1,\zeta)$, hence
$(\bar\zeta,1)=\bar\zeta\cdot(1,\zeta)$, occurs at $a$ for $\gamma^{-1}$ ($fy=\gamma^{-1}fx$). So $\gamma^{-1}$ has cell rank $j$ (Definition~\ref{p5:B3d:def:cellrank}),
the same $i$, and $\mathfrak m(\gamma^{-1})=\mathfrak m(\gamma)$. Lemma~\ref{p5:gf:sch:factor} for $(\gamma,c,c')$ and for $(\gamma^{-1},c',c)$ gives
\[
\sum_{O}S^\square_{c,c'}\le\nu|\Jc|\pVcrth^2(b^{13}/M^2)^{ikf}\Bigl(\frac{\iota}{\sqrt{\mathfrak m(\gamma)}}\Bigr)^k,\qquad
\sum_{O^{-1}}S^\square_{c',c}\le\nu|\Jc|\pVcrth^2(b^{13}/M^2)^{ikf}\Bigl(\frac{\iota'}{\sqrt{\mathfrak m(\gamma)}}\Bigr)^k .
\]

\emph{Step 4 (assembly).} By the definition of the minor gauge, $\mathfrak g^\sharp(\gamma)=N^f\mathfrak m(\gamma)/(\iota\iota')$, so
$\iota\iota'/\mathfrak m(\gamma)=N^f/\mathfrak g^\sharp(\gamma)$. Multiplying the two bounds of Step~3 and inserting them in Step~2 gives
\[
\Bigl(\sum_{\delta\in O}\int\beta_c(y)\beta_{c'}(\delta^{-1}y)\|K^\flat_\delta(y)\|\,dy\Bigr)^2\le\bigl(\nu|\Jc|\pVcrth^2(b^{13}/M^2)^{ikf}\bigr)^2\Bigl(\frac{N^f}{\mathfrak g^\sharp(\gamma)}\Bigr)^k .
\]
 \end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace near terms]\label{p5:B3d:lem:nearbounds}
If $\gamma\in\pVcrX(c,s,c')$ is near and has cell rank $j$, then $\pVcrG(\gamma)\le b^{n^3f}$, and if $j=n$ then
$\sigma^\top(\prod_v|\Tdisc(\gamma)|_v)\ge b^{-k^3f}$.
\end{lemma}
\begin{proof}
Let $\gamma\in\pVcrX(c,s,c')$ be near, of cell rank $j$, and $i=\min(\varrho,j)$.

\emph{The gauge.} By Lemma~\ref{p5:gf:nearframe}(c) the indices $\iota_j(k_\gamma)$, $\iota_j(k_\gamma^{-1})$ are integers $\ge1$; and $N\ge1$.
As $E$ has the $2f$ embeddings $\Phi_v,\bar\Phi_v$ ($v\in\Phi$), $|N_{E/\Q}\delta_j(\gamma)|=\prod_v|\Phi_v\delta_j(\gamma)|^2$. Hence, by
Lemma~\ref{p5:gf:nearframe}(b) and $N\le b^{60n}$ (F3),
\[
\mathfrak g^\sharp(\gamma)\le N^f\prod_v|\Phi_v\delta_j(\gamma)|^2\le b^{60nf}\,b^{270n^2f},\qquad
\prod_v|\Tdisc(\gamma)|_v\le b^{270n^2f},
\]
so $\mathfrak g^{\max}(\gamma)\le b^{(60n+270n^2)f}$. By (F3), $M=p_0p_1\le b^{22}$, so $M^{2if}\le b^{44if}\le b^{44nf}$. Therefore
$\pVcrG(\gamma)\le b^{(104n+270n^2)f}\le b^{374n^2f}\le b^{n^3f}$, since $n\ge\varrho\ge10^8$ (F1).

\emph{The lower bound for $\sigma^\top$.} Let $j=n$, so $\Tdisc(\gamma)\ne0$ and $x:=\prod_v|\Tdisc(\gamma)|_v$ satisfies $0<x\le b^{270n^2f}$
(Lemma~\ref{p5:gf:nearframe}(b)). We have $\pVcrn=|\Rbar||\Cl|N^{-kf}\le|\Rbar||\Cl||\Jc|=\Did\le\pVcrth^{-44}\Dmain\le\Dmain$ (units of
\S\ref{p5:B3d:ss:inputs}; $N,|\Jc|,\pVcrth\ge1$), and $\pVcrth\ge1$. Hence
\[
\sigma^\top(x)=\pVcrth^2\Bigl(\frac{\Dmain}{\pVcrn\,(M^{2\varrho f}x)^k}\Bigr)^{1/2}\ge(M^{2\varrho f}x)^{-k/2}
\ge b^{-(22\varrho+135n^2)fk}\ge b^{-k^3f},
\]
because $(22\varrho+135n^2)k\le157n^2k\le k^3$, as $k\ge n^7$ (F1).
 \end{proof}

\begin{proof}[Proof of Proposition~\ref{p5:B3d:prop:size}, given Propositions~\ref{p5:B3d:prop:opencell},~\ref{p5:B3d:prop:schur} and Lemma~\ref{p5:B3d:lem:nearbounds}]
If $s$ does not agree the block vanishes by (U4). Split $\mathcal T$ by cell rank (Lemma~\ref{p5:B3d:lem:cellrank}; each part is stable)
and, at the top rank $n$, by whether $\prod_v|\Tdisc|_v>\mathfrak g^\sharp=|N_{E/\Q}\delta_n|/N^f$; each part is stable by
Lemma~\ref{p5:B3d:lem:invariance}. Cell rank $0$ does not occur in $\Gamma^*$. On the parts where $\mathfrak g^{\max}=\mathfrak g^\sharp$: by the triangle inequality and
Lemma~\ref{p5:B3d:lem:weight} with the standard weight, the block is at most the sum over the double cosets $\sfU^0_c\gamma\sfU^0_{c'}$
of the absolute amplitudes; only double cosets containing a near term contribute; Proposition~\ref{p5:B3d:prop:schur} bounds each
by $\nu|\Jc|\pVcrth^2(b^{13}/M^2)^{ikf}(N^f/\mathfrak g^\sharp)^{k/2}$, and this is $\le\nu\sigma_{c,c'}(\gamma)$ because
$b^{13}/M^2\le(b^4M)^{-1}$ (F3), $\mathscr D_j\ge\pVcrth^{8-32i}\Did$, $\Did/\pVcrn=|\Jc|N^{kf}$ and $|\Jc|\le\pVcrth^8$ (F6); we check:
\[
\nu^2|\Jc|^2\pVcrth^4(b^4M)^{-2ikf}N^{kf}\mathfrak g^{\sharp\,-k}\ \le\ \nu^2\pVcrth^4\cdot\pVcrth^{8}\pVcrth^{-32i}|\Jc|N^{kf}M^{-2ifk}\mathfrak g^{\sharp\,-k}
\]
since $\pVcrth^{32i}=(b^4)^{2ikf}$. On the remaining part ($j=n$, $\mathfrak g^{\max}=\prod_v|\Tdisc|_v=:x$): there the stabiliser of
$\gamma\sfU_{c'}$ in $\sfU^0_c$ is trivial because $\Tdisc\ne0$, so Lemma~\ref{p5:B3d:lem:weight} with the weight ``indicator of the
chosen representative of $\sfU^0_c\gamma\sfU_{c'}$ (a near one if there is one) times $\mathbf 1_{\mathrm{red}}$'' writes the block as a
sum over representatives of $\int\mathbf 1_{\mathrm{red}}K^\flat_\gamma$. Proposition~\ref{p5:B3d:prop:opencell} with
$\omega=\mathbf 1_{\mathrm{red}}$ bounds each near one by $\frac12\nu\sigma^\top(x)$ plus the cut tail, which (U3) and
Lemma~\ref{p5:B3d:lem:nearbounds} bound by $\frac12\nu b^{-k^3f}\le\frac12\nu\sigma^\top(x)$; $x\ge1$ since $\Tdisc(\gamma)$ is a nonzero
algebraic integer, and $\sigma^\top(x)=\sigma_{c,c'}(\gamma)$. Representatives whose double coset contains no near term contribute
$0$ (W3). The double cosets for $\sfU^0_c\times\sfU_{c'}$ and for $\sfU^0_c\times\sfU^0_{c'}$ are matched by the choice of
representatives.
\end{proof}

\subsection{Lattices of terms and the gain}\label{p5:B3d:ss:gain}
Let $L_c=h_c\Lambda_0\cap(X_0\otimes\mathbb A_f)$, an $\widehat{\mathcal O}$-lattice in $X_0\otimes\mathbb A_f$ on which $h$ is integral. For
a subspace $V\subset X_0$ and an $\widehat{\mathcal O}$-lattice $L$ of full rank $d$ in $V\otimes\mathbb A_f$, choose an $E$-basis $x$ of
$V$ and $a\in GL_d(\mathbb A_f)$ with $L=x\,a\,\widehat{\mathcal O}^d$, and put
$\pVcrdisc(L)=[\widehat{\mathcal O}:\det((xa)^*(xa))\widehat{\mathcal O}]^{1/2}$ (independent of choices). If $h$ is integral on $L$,
$\pVcrdisc(L)\ge1$.

For $\gamma\in\pVcrX(c,s,c')$ with $k_\gamma=h_c^{-1}\gamma h_{c'}$, the \emph{term lattice} $L_\gamma\subset L_c$ is the set of $v\in L_c$
such that the vector $(h(h_c^{-1}v,k_\gamma f_b))_{b\le n}$ lies in $M$ times the $\widehat{\mathcal O}$-module of the vectors
$(h(a,k_\gamma f_b))_b$, $a\in\Lambda_0\cap A$; i.e.\ some vector of $h_c^{-1}v+M(\Lambda_0\cap A)$ is orthogonal to $k_\gamma f$. For
two terms over the same block the \emph{common lattice} is $L_{12}=L_c\cap(\pVcrcl(\gamma,\gamma')\otimes\mathbb A_f)\cap L_\gamma\cap
L_{\gamma'}$; its \emph{corank} is $l=k-\dim\pVcrcl(\gamma,\gamma')$.

\begin{lemma}[\NumberTag{LIN}\enspace Liouville]\label{p5:B3d:lem:liouville}
(i) Let $Q$ be a hermitian matrix over $E$ that is positive definite at every complex place, and $a,b\in E^{m\times i}$. At each complex
place, $|\det(a^*Qb)|_v^2\le|\det(a^*Qa)|_v\,|\det(b^*Qb)|_v$. (ii) If $\alpha\in E^\times$ and $\alpha\mathcal O_E\subset\mathfrak a$
for an integral ideal $\mathfrak a$, then $\prod_{v}|\alpha|_v^2\ge N(\mathfrak a)$ (product over the $f$ complex places).
\end{lemma}
\begin{proof}
(i) is the Cauchy--Schwarz inequality for the positive definite form induced by $Q_v$ on $\wedge^i\C^m$, applied to $\wedge^ia$ and
$\wedge^ib$. (ii) $\prod_v|\alpha|_v^2=|N_{E/\Q}\alpha|=N(\alpha\mathcal O_E)\ge N(\mathfrak a)$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\enspace gain]\label{p5:B3d:prop:gain}
Let $s$ agree, $\gamma,\gamma'\in\pVcrX(c,s,c')$ with cell ranks $j,j'$, and $1\le x\le\pVcrmn(s)$ an integer. Then $L_{12}$ is a lattice of
full rank in $\pVcrcl(\gamma,\gamma')\otimes\mathbb A_f$, $\pVcrdisc(L_{12})\ge1$, and with $\epsilon=1$ if ($j=n$ and $c^+(\gamma,\gamma')=0$),
$\epsilon=0$ otherwise,
\[
\bigl(\pVcrdisc(L_{12})\,x^{\epsilon}\bigr)^2\ \le\ (2/M)^{2c^+(\gamma,\gamma')f}\ \pVcrG(\gamma)\,\pVcrG(\gamma').
\]
\end{proposition}
\begin{proof}
\emph{Idea of the proof.} Each term $\gamma$ carries a lattice $L^+_\gamma$ in its link whose discriminant, times a torsion index, is at
most the gauge (Lemma~\ref{p5:gf:lem:linklattice}). Split the link of $\gamma$ orthogonally into three pieces: the part of
$\pVcrLink(\gamma)\cap\pVcrLink(\gamma')$ on which the two $z$-forms vanish (it lies over $\pVcrcl(\gamma,\gamma')$ and contains the lattice
$L_{12}$ up to a torsion index), the rest of the intersection (of rank $\le2$, where the $z$-forms cost at most $\mathfrak g^{\max}/\mathfrak
g^\sharp$ and gain the meet norm), and a complement of rank $c^+$. The complements for $\gamma$ and $\gamma'$ are paired integrally by the
difference of the forms on the two members of a pair, divided by $M$, because $\gamma'\gamma^{-1}\equiv1\bmod M$; a Liouville inequality turns
this into the gain $(M/2)^{2c^+f}$.

\smallskip\noindent\textbf{Attribution.} The two arithmetic principles are classical: a nonzero algebraic integer has absolute norm
$\ge1$ (the ``Liouville inequality'' of Lemma~\ref{p5:B3d:lem:liouville}), and the Cauchy--Schwarz inequality for Gram determinants. The
Eichler transformations used for the climbing modulo a place are those of Lemma~\ref{p5:B3d:lem:climb} (after Eichler; no source
opened). The arrangement of the argument (link lattices, the cut by the $z$-forms, the congruence of two links) is the formal proof's and
we found no source for it; it is proved here in full except for the link-lattice Lemma~\ref{p5:gf:lem:linklattice}, proved below in the
same way.

\smallskip\noindent\textbf{Notation and four facts.} Fix $c,s,c'$ with $s$ agreeing and $\gamma,\gamma'\in\pVcrX(c,s,c')$ with cell ranks
$j,j'$; $k=k_\gamma$, $k'=k_{\gamma'}$. Put $\Lambda=\Lambda_c=h_c\Lambda_0$, so $\gamma\Lambda_{c'}=\Lambda=\gamma'\Lambda_{c'}$ and, as $h_c,h_{c'}$ fix
the string, $\Lambda\cap A=\Lambda_{c'}\cap A=\Lambda_0\cap A$, $z\in\Lambda$, $\gamma z=h_ckz\in\Lambda$, and $L_c=\Lambda\cap(X_0\otimes\mathbb A_f)$.
Write $\Lambda^\natural=\Lambda\cap((X_0\perp Ez)\otimes\mathbb A_f)$, so that $\Lambda\cap(A^\perp\otimes\mathbb A_f)=(\Lambda\cap A)\oplus\Lambda^\natural$
($\Lambda_0$ is spanned by the $e_a$, the $e_a^*$ and a lattice of $X_0\perp Ez$). All subspaces below are $E$-subspaces; lattices are
$\Ohat$-lattices in their adelic points, and ``$t\perp V$'' for adelic $t$ means orthogonality to $V\otimes\mathbb A_f$.
\begin{enumerate}[label=(N\arabic*),wide]
\item\label{p5:gf:GN:N1} $h$ is $\Ohat$-valued and unimodular on $\Lambda$ ($\Lambda_0=\mathfrak M_0^\flat$ is unimodular, Part~III,
Lemma~\xref{p3:lem:Y0flat}(a), and $h_c$ is an isometry).
\item\label{p5:gf:GN:N2} $(1-\gamma\gamma'^{-1})\Lambda\subset M\Lambda$ and $(1-\gamma'\gamma^{-1})\Lambda\subset M\Lambda$. Indeed
$h_c^{-1}\gamma\gamma'^{-1}h_c=kk'^{-1}$, and $k,k'\in K$ have the same reduction $s$, so $kk'^{-1}\in K(M)$; an element of $K(M)$ is $\equiv1$
modulo every chosen place and, being unitary, modulo its conjugate (\S\ref{p5:B3d:ss:chars}), i.e.\ modulo every place above $p_0p_1=M$
(Part~III, Lemma~\xref{p3:lem:chosen}: $M$ is unramified in $E$).
\item\label{p5:gf:GN:N3} (\emph{forms on pairs}) For pairs $p=(p_1,p_2)$, $q=(q_1,q_2)$ in $(X_0\perp Ez)^2$ put $\zeta_1(p)=h(z,p_1)$,
$\zeta_2(p)=h(z,p_2)$ (the \emph{$z$-forms}) and $\langle p,q\rangle=h(p_1,q_1)-h(p_2,q_2)$ (the \emph{link form}). Let $\operatorname{src}$,
$\operatorname{tgt}$ be the two components of the exchange map of Definition~\ref{p5:def:link}, $h_P$ the form of $P=X_0\perp Ez^+$
(positive definite at every complex place). Then
$\langle p,q\rangle=h_P(\operatorname{src}p,\operatorname{src}q)-h_P(\operatorname{tgt}p,\operatorname{tgt}q)$,
$\zeta_2(p)=-h_P(z^+,\operatorname{src}p)$ and $\zeta_1(p)=-h_P(z^+,\operatorname{tgt}p)$: for $p=(x+\lambda z,x'+\lambda'z)$ both sides are
$h(x,y)-N\bar\lambda\mu-h(x',y')+N\bar\lambda'\mu'$, resp.\ $-N\lambda'$, $-N\lambda$. On $\pVcrLink(\gamma)$, where $\operatorname{tgt}=\Upsilon_\gamma\circ\operatorname{src}$
(Lemma~\ref{p5:B3d:lem:linkgraph}), the link form vanishes, $\operatorname{src}$ is an isomorphism onto $P$, and
$\zeta_1(p)=-h_P(\Upsilon_\gamma^{-1}z^+,\operatorname{src}p)$. Since $\langle\ ,\ \rangle$ is nondegenerate on the $2(k+1)$-dimensional space
$(X_0\perp Ez)^2$ and $\pVcrLink(\gamma)$ is isotropic of dimension $k+1$, $\pVcrLink(\gamma)$ is its own orthogonal for the link form.
\item\label{p5:gf:GN:N4} (\emph{lifts}) If $t\in\Lambda\cap(A^\perp\otimes\mathbb A_f)$, $t\perp\gamma A$, and $p=([t],[\gamma^{-1}t])$, then
$\zeta_1(p)=h(z,t)$, $\zeta_2(p)=h(\gamma z,t)$, both in $\Ohat$ by \ref{p5:gf:GN:N1}. If moreover $t'\in\Lambda\cap(A^\perp\otimes\mathbb A_f)$,
$t'\perp\gamma'A$ and $p'=([t'],[\gamma'^{-1}t'])$, then $\langle p,p'\rangle=h(t,t')-h(\gamma^{-1}t,\gamma'^{-1}t')=h(t,(1-\gamma\gamma'^{-1})t')\in
M\Ohat$, by \ref{p5:gf:GN:N1}, \ref{p5:gf:GN:N2}. (The classes modulo $A$ have the same products as the vectors, because $A$ is isotropic and orthogonal
to $X_0\perp Ez$, and $t,t',\gamma^{-1}t,\gamma'^{-1}t'\perp A$.) We call $t$ a \emph{lift} of $p$.
\end{enumerate}
For a subspace $W\subset\pVcrLink(\gamma)$ and a lattice $L$ in $W\otimes\mathbb A_f$ with basis $y\,v$ ($y$ an $E$-basis of $W$, $v\in
GL(\mathbb A_f)$) put $\pVcrdisc_P(L)=[\det v]\,|N_{E/\Q}\det G_P(\operatorname{src}y)|^{1/2}$, $G_P$ the Gram matrix for $h_P$; this is the
discriminant of $\operatorname{src}L$ in $P$, and it is independent of the choices.

\begin{lemma}[\NumberTag{LIN}\enspace orthogonal splitting]\label{p5:gf:GN:split}
Let $W=W_1\perp W_2$ be an $h_P\circ\operatorname{src}$-orthogonal decomposition of a subspace $W\subset\pVcrLink(\gamma)$, $L$ a lattice in
$W\otimes\mathbb A_f$, $L_1=L\cap(W_1\otimes\mathbb A_f)$ and $L_2$ the orthogonal projection of $L$ to $W_2\otimes\mathbb A_f$. Then $L_1$, $L_2$ are
lattices of full rank and $\pVcrdisc_P(L)=\pVcrdisc_P(L_1)\,\pVcrdisc_P(L_2)$.
\end{lemma}
\begin{proof}
$L_1$ is a compact open subgroup of $W_1\otimes\mathbb A_f$ (the trace of the open subgroup $L$), and $L/L_1$ embeds into
$(W\otimes\mathbb A_f)/(W_1\otimes\mathbb A_f)$, so it is torsion free; at each place it is free, and $L$ has a basis $(b_1\,|\,b_2)$ with $b_1$ a
basis of $L_1$. Then $L_2$ has the basis $b_2'=\operatorname{pr}b_2$, and $b_2=b_2'+b_1X$ for a matrix $X$ over $\mathbb A_f$ (the $W_1$-parts
are combinations of $b_1$, which is an $\mathbb A_f$-basis of $W_1\otimes\mathbb A_f$). Hence the Gram matrix of $(b_1\,|\,b_2)$ is
$\left(\begin{smallmatrix}1&0\\X^*&1\end{smallmatrix}\right)\left(\begin{smallmatrix}G_1&0\\0&G_2\end{smallmatrix}\right)\left(\begin{smallmatrix}1&X\\0&1\end{smallmatrix}\right)$
with $G_1,G_2$ those of $b_1$, $b_2'$, and its determinant is $\det G_1\det G_2$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace link lattice]\label{p5:gf:lem:linklattice}
Let $\gamma\in\pVcrX(c,s,c')$ have cell rank $j$, $i=\min(\varrho,j)$, $k=k_\gamma$, $\Lambda=\Lambda_c=h_c\Lambda_0$ and
$\Lambda^\natural=\Lambda\cap((X_0\perp Ez)\otimes\mathbb A_f)$. Let
\[
\tau_\gamma=\bigl[\Lambda\cap((A+\gamma A)\otimes\mathbb A_f)\ :\ \Lambda\cap A+\gamma(\Lambda_{c'}\cap A)\bigr]
\]
(the \emph{torsion index}). There is an $\Ohat$-lattice $L^+_\gamma$ of rank $k+1$ in $\pVcrLink(\gamma)\otimes\mathbb A_f$, each of whose elements
is $([t],[\gamma^{-1}t])$ for some $t\in M(\Lambda\cap A)\oplus\Lambda^\natural$ with $t\perp\gamma A$, such that $\tau_\gamma$ is finite and
\[
\tau_\gamma\,\pVcrdisc_P(L^+_\gamma)\ \le\ M^{2if}\,\mathfrak g^\sharp(\gamma)/N^f .
\]
\end{lemma}

\noindent\emph{Idea of the proof.} The vectors of $\Lambda$ orthogonal to $A$ and $\gamma A$ give a lattice $L^1$ in the link. Modulo
$I=A\cap\gamma A$ they form the orthogonal complement, in the unimodular lattice $(\Lambda\cap I^\perp)/(\Lambda\cap I)$, of the $2i$ classes of
$e_a,\gamma e_a$ ($a\le i$). Adjoining two vectors $z',z''$ of norm $N$ makes the two lists $(e_a,z+z')$, $(\gamma e_a,\gamma z+z'')$ isotropic, with
pairing matrix the minor $\delta_*$ of $Z(\gamma)$ on $\{1,\dots,i,n\}$, and the form induced on their complement is $h_P$; comparing two Gram
determinants gives $\pVcrdisc_P(L^1)\cdot\kappa=|N_{E/\Q}\delta_*|/N^{2f}$, where $\kappa$ is an index that the three indices $\iota,\iota',\tau_\gamma$
divide. Requiring the $A$-part of the lifts to be divisible by $M$ costs an index at most $M^{2if}$.

\smallskip\noindent\textbf{Attribution.} Lemma~\ref{p5:gf:LL:bord} below is a bordered form of the classical fact that a primitive sublattice
of a unimodular lattice and its orthogonal complement have the same discriminant, which rests on Jacobi's theorem on the
complementary minors of an inverse matrix (see e.g.\ \cite{HornJohnson}). Here the sublattice may be degenerate, the form on the complement is changed
by two rank-one terms, and the statement is adelic with an explicit index; it is proved in full below, by an argument different from
Jacobi's (two computations of one Gram determinant). The rest follows the formal proof; we found no source for it.

\smallskip\noindent\textbf{Lattices.} We use the following facts on $\Ohat$-lattices (in the sense of \S\ref{p5:B3d:ss:gain}: $L=x\,a\,\Ohat^d$ in
$U\otimes\mathbb A_f$, $x$ an $E$-basis of $U$, $a\in GL_d(\mathbb A_f)$). Let $w$ run over the finite places of $E$, $\mathcal O_w$ the completed
local ring, $U_w=U\otimes E_w$. Then $\Ohat=\prod_w\mathcal O_w$, $L=\prod_wL_w$ with $L_w=x\,a_w\mathcal O_w^d$ an $\mathcal O_w$-lattice, and
$a_w\in GL_d(\mathcal O_w)$ for almost all $w$; conversely such a product is an $\Ohat$-lattice. As $\mathcal O_w$ is a principal ideal domain, a
finitely generated torsion-free $\mathcal O_w$-module is free (structure theorem for modules over a principal ideal domain). Hence:
\begin{enumerate}[label=(L\arabic*),wide]
\item\label{p5:gf:LL1} For a subspace $U'\subset U$, $L\cap(U'\otimes\mathbb A_f)=\prod_w(L_w\cap U'_w)$ is a lattice in $U'\otimes\mathbb A_f$ and a direct
summand of $L$: $L_w/(L_w\cap U'_w)$ is torsion free, hence free, so $L_w\cap U'_w$ has a complement $C_w$ in $L_w$, and $\prod_wC_w\subset L$ is a
complement.
\item\label{p5:gf:LL2} For a surjective $E$-linear map $\phi\colon U\to U''$, $\phi(L)=\prod_w\phi(L_w)$ is a lattice in $U''\otimes\mathbb A_f$ (each
$\phi(L_w)$ is free and spans $U''_w$; if $x''$ is an $E$-basis of $U''$, $\phi(x)=x''C$ with $C$ rational of full rank, and for almost all $w$
both $C$ and a rational right inverse of $C$ are $w$-integral, so that $\phi(L_w)=x''\mathcal O_w^{d''}$).
\item\label{p5:gf:LL3} For $x\in\mathbb A_f^\times$ put $[x]=\prod_w|x_w|_w^{-1}$ ($|\cdot|_w$ normalised, $|\varpi_w|_w=N(w)^{-1}$). This is
multiplicative, $[u]=1$ for $u\in\Ohat^\times$, $[\bar x]=[x]$ (conjugation permutes the places and preserves their norms), and $[\alpha]=|N_{E/\Q}\alpha|$ for
$\alpha\in E^\times$ (product formula); so $[M]=M^{2f}$ and $[N]=N^{2f}$. If $L'\subset L$ are lattices in the same space, $L/L'=\prod_wL_w/L'_w$,
so $[L:L']$ is finite; if $L=y\,\Ohat^d$ and $L'=y\,b\,\Ohat^d$ ($b\in M_d(\Ohat)\cap GL_d(\mathbb A_f)$) then $[L:L']=[\det b]$ (elementary
divisors of $b_w$ over $\mathcal O_w$). An $\Ohat$-submodule of finite index in a lattice is a lattice.
\end{enumerate}
A hermitian form is \emph{unimodular} on a lattice if the Gram matrix of an $\Ohat$-basis lies in $GL(\Ohat)$; equivalently, $y\mapsto h(y,\cdot)$ is
a bijection of the lattice onto the $\Ohat$-linear maps from it to $\Ohat$ (in coordinates, $c\mapsto c^*J$). By \ref{p5:gf:GN:N1} this holds for
$\Lambda$. Recall $\Lambda_0=\bigoplus_a\Ohat e_a\oplus\Lambda_{\mathrm{mid}}\oplus\bigoplus_a\Ohat e^*_a$ with $\Lambda_{\mathrm{mid}}\subset(X_0\perp
Ez)\otimes\mathbb A_f$ (Remark~\ref{p5:rem:flat}), and $h_c$ acts on $X_0$ only; so
$\Lambda=\bigoplus\Ohat e_a\oplus\Lambda^\natural\oplus\bigoplus\Ohat e^*_a$, $\Lambda\cap A=\Lambda_{c'}\cap A=\bigoplus_a\Ohat e_a$, $f_b\in\Lambda$,
and $\gamma f_b=h_ckf_b\in\Lambda$, $\gamma e_a\in\Lambda$ ($k\in K$ preserves $\Lambda_0$, $h_{c'}$ fixes the frame). As $h_c,h_{c'}$ are isometries fixing
the frame, the frame-product matrix of $k$ is $(h(f_a,kf_b))=(h(f_a,\gamma f_b))=Z(\gamma)$, and that of $k^{-1}$ is
$(h(kf_a,f_b))=Z(\gamma)^*$.

\begin{lemma}[\NumberTag{LIN}\enspace the common isotropic space]\label{p5:gf:LL:frame}
Let $\gamma$ have cell rank $j$, with norm-one number $\omega$ ($\omega\bar\omega=1$, the pair $(\omega,1)$ occurs at every $a>j$), $i=\min(\varrho,j)$,
$I=A\cap\gamma A$, $A_i=\langle e_1,\dots,e_i\rangle$, $Z=Z(\gamma)$.
\begin{enumerate}[label=(\alph*)]
\item $A=A_i\oplus I$ and $\gamma A=\gamma A_i\oplus I$; $\dim I=\varrho-i$; the classes of $e_1,\dots,e_i,\gamma e_1,\dots,\gamma e_i$ form a basis of
$(A+\gamma A)/I$.
\item For $x\in A$: $h(\gamma f_b,x)=0$ for all $b\le n$ if and only if $x\in I$.
\item Let $\delta_*$ be the minor of $Z$ on the rows and columns $\{1,\dots,i\}\cup\{n\}$. Then $\delta_*=\delta_n$ if $j=n$ and
$\delta_*=-N\omega\,\delta_j$ if $j\le\varrho$. Hence $|N_{E/\Q}\delta_*|=N^{2f}\mu_\gamma\ne0$, with $\mu_\gamma=|N_{E/\Q}\delta_j|\,N^{-2f[j=n]}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $j=n$, then $\Tdisc(\gamma)\ne0$, so $A^+\cap\gamma A^+=0$ (Lemma~\ref{p5:B3d:lem:normid}), $I=0$ and $A_i=A$. Let $j\le\varrho$, so $i=j$ and
$\delta_j\ne0$. \emph{$A_j\cap I=0$:} if $x=\sum_{a\le j}x_ae_a\in\gamma A$, then $x\perp\gamma A^+$ ($\gamma A^+$ is isotropic), i.e.\
$0=h(\gamma f_b,x)=\sum_{a\le j}\overline{Z_{ab}}x_a$ for all $b$; for $b\le j$ this says that the conjugate transpose of the leading $j\times j$ block
of $Z$ kills $(x_a)_{a\le j}$, so $x=0$. \emph{$\gamma A_j\cap I=0$:} if $x=\gamma\sum_{b\le j}y_be_b\in A$, then $x\perp A^+$, i.e.\
$0=h(f_a,x)=\sum_{b\le j}Z_{ab}y_b$ for all $a$, and $y=0$ likewise. \emph{$\dim I\ge\varrho-j$:} for $j<a\le\varrho$ the pair $(\omega,1)$ occurs at
$a$: $fx=\gamma fy$ with $x,y$ supported in $\{1,\dots,a\}$, $x_a=\omega\ne0$, $y_a=1$; as $a<n$, $fx\in A$ and $fy\in A$, so $fx\in I$ has top index
$a$. These $\varrho-j$ vectors are independent. With $A_j\cap I=0$ this gives $\dim I=\varrho-j$ and $A=A_j\oplus I$, and with $\gamma A_j\cap I=0$,
$\gamma A=\gamma A_j\oplus I$. Finally $A+\gamma A=A_i+\gamma A_i+I$ has dimension $2\varrho-\dim I=\varrho+i$, so $(A+\gamma A)/I$ has dimension $2i$
and is spanned by the $2i$ classes.

(b) $I\subset\gamma A$ is orthogonal to $\gamma A^+$. Conversely let $x\in A$ with $x\perp\gamma A^+$. Then $\gamma^{-1}x\perp A^+$, and
$(A^+)^\perp=A\oplus X_0$ (the $e^*$- and $z$-coordinates of a vector are read off from its products with the $e_a$ and with $z$). Write
$\gamma^{-1}x=a'+x_0$; then $0=h(x,x)=h(\gamma^{-1}x,\gamma^{-1}x)=h(x_0,x_0)$, so $x_0=0$ ($X_0$ is totally positive definite), $\gamma^{-1}x\in A$,
and $x\in I$.

(c) If $j=n$ the index set is $\{1,\dots,n\}$. Let $j\le\varrho$ and $S=\{1,\dots,j\}\cup\{n\}$. Take the occurrence of $(\omega,1)$ at $n$:
$fx=\gamma fy$, $x_n=\omega$, $y_n=1$. For $a=\varrho,\varrho-1,\dots,j+1$ in turn, subtract $y_a$ times the occurrence at $a$ of (a) (supported in
$\{1,\dots,a\}$, with $y$-coordinate $1$ at $a$ and $x$-coordinate $0$ at $n$). The result is $fx=\gamma fy$ with $y$ supported in $S$, $y_n=1$,
$x_n=\omega$. Then $(Zy)_a=h(f_a,\gamma fy)=h(f_a,fx)$, which is $0$ for $a<n$ ($A\perp A^+$) and $-N\omega$ for $a=n$. Let $C$ be the submatrix of
$Z$ on $S\times S$; then $Cy_S=-N\omega\,\epsilon_n$. Adding $y_b$ times column $b$ to the last column ($b\in S$, $b<n$) does not change $\det C$
and turns the last column into $-N\omega\,\epsilon_n$; expanding along it, $\delta_*=\det C=-N\omega\,\delta_j$. Since $|\sigma(\omega)|=1$ for every
embedding $\sigma$ of the CM field $E$, $|N_{E/\Q}\omega|=1$, and $|N_{E/\Q}(-N)|=N^{2f}$. Finally $\delta_j\ne0$ by the definition of the cell rank.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace the unimodular quotient]\label{p5:gf:LL:quot}
Let $I\subset Y_0$ be a totally isotropic subspace. Then $Q=(\Lambda\cap I^\perp)/(\Lambda\cap I)$ (adelic points understood) is an
$\Ohat$-lattice in $(I^\perp/I)\otimes\mathbb A_f$, of rank $r-2\dim I$, and the form induced by $h$ is unimodular on $Q$.
\end{lemma}
\begin{proof}
$\Lambda_I=\Lambda\cap(I^\perp\otimes\mathbb A_f)$ is a lattice and a direct summand of $\Lambda$ \ref{p5:gf:LL1}; its image $Q$ under $I^\perp\to I^\perp/I$ is a
lattice \ref{p5:gf:LL2}, and the kernel is $\Lambda\cap(I\otimes\mathbb A_f)$. As $I^\perp\perp I$ the form is well defined on $I^\perp/I$; it is
nondegenerate there ($I^\perp\cap I^{\perp\perp}=I$) and $\Ohat$-valued on $Q$. Let $\ell\colon Q\to\Ohat$ be $\Ohat$-linear. Extend $x\mapsto\ell([x])$
from $\Lambda_I$ to $\Lambda$ by $0$ on a complement; by unimodularity of $\Lambda$ there is $y\in\Lambda$ with $h(y,x)=\ell([x])$ for $x\in\Lambda_I$. As
$\ell$ vanishes on the classes of $\Lambda\cap I$, which spans $I\otimes\mathbb A_f$, $y\perp I$; so $y\in\Lambda_I$ and $h([y],\cdot)=\ell$. If
$h([y],Q)=0$, then $y\perp\Lambda_I$, hence $y\perp I^\perp$, $y\in I\otimes\mathbb A_f$ and $[y]=0$. So $[y]\mapsto h([y],\cdot)$ is bijective.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace a bordered Gram determinant]\label{p5:gf:LL:bord}
Let $U$ be an $E$-space with a nondegenerate hermitian form $h$, $Q$ an $\Ohat$-lattice of rank $m$ in $U\otimes\mathbb A_f$ on which $h$ is unimodular,
$\beta=(\beta_1,\dots,\beta_s)$ linearly independent vectors of $U$ lying in $Q$, and $q_1,q_2\in U$. Put
$h^\flat(x,y)=h(x,y)+N^{-1}\sum_{l=1}^2h(x,q_l)h(q_l,y)$, and assume that $h^\flat$ is nondegenerate on $\beta^\perp\subset U$. Let $\mathbf v$ be an
$\Ohat$-basis of $C=Q\cap(\beta^\perp\otimes\mathbb A_f)$ (a lattice of rank $m-s$ by \ref{p5:gf:LL1}), $\kappa=[Q\cap(\langle\beta\rangle\otimes\mathbb
A_f):\Ohat\beta]$, and $G\in M_{s+2}(E)$ the Gram matrix of $(\beta,q_1,q_2)$ for $h$ plus $N$ on the last two diagonal entries. Then $\det G\ne0$
and
\[
|N_{E/\Q}\det G|=\kappa^2\,N^{4f}\,[\det G^\flat(\mathbf v)],\qquad G^\flat(\mathbf v)=\bigl(h^\flat(\mathbf v_a,\mathbf v_b)\bigr)_{a,b}.
\]
\end{lemma}
\begin{proof}
\emph{Reduction to a primitive $\beta$.} $S=Q\cap(\langle\beta\rangle\otimes\mathbb A_f)$ is a lattice containing $\Ohat\beta$; let $\beta'=\beta a$ be an
$\Ohat$-basis of $S$, so $a^{-1}\in M_s(\Ohat)$ and $\kappa=[\det a^{-1}]$ \ref{p5:gf:LL3}. The matrix $G'$ formed like $G$ with $\beta'$ is
$\operatorname{diag}(a,1,1)^*G\operatorname{diag}(a,1,1)$, so $[\det G']=[\det a]^2[\det G]=\kappa^{-2}[\det G]$ (if $\det G'$ is a unit, so is $\det G$,
and $[\det G]=|N_{E/\Q}\det G|$ by \ref{p5:gf:LL3}). It remains to show $[\det G']=N^{4f}[\Delta]$, $\Delta=\det G^\flat(\mathbf v)$.

\emph{An adapted basis.} $S$ is a direct summand of $Q$ \ref{p5:gf:LL1}, so there are $\Ohat$-linear $\ell_1,\dots,\ell_s\colon Q\to\Ohat$ with
$\ell_l(\beta'_k)=\delta_{kl}$; by unimodularity $\ell_l=h(d_l,\cdot)$ with $d_l\in Q$, i.e.\ $h(\beta'_k,d_l)=\delta_{kl}$. Every $x\in Q$ is
$\sum_lh(\beta'_l,x)d_l+x'$ with $x'\in Q$, $x'\perp\beta'$, i.e.\ $x'\in C$. So $(d,\mathbf v)$ is an $\Ohat$-basis of $Q$, and its Gram matrix $J$ lies in
$GL_m(\Ohat)$: $[\det J]=1$.

\emph{Two vectors of norm $N$.} Let $\tilde U=U\perp Ez'\perp Ez''$ with $h(z',z')=h(z'',z'')=N$, $z_1=z'$, $z_2=z''$, and in $\tilde U\otimes\mathbb A_f$
consider the basis $\tilde\beta=(d,\mathbf v,z',z'')$ and the family $\Xi=(\beta',\ q_1+z',\ q_2+z'',\ \mathbf v')$, where $\mathbf v'_k=\mathbf
v_k-N^{-1}\sum_lh(q_l,\mathbf v_k)z_l$. One checks directly: $\mathbf v'_k\perp\beta'$ (as $\mathbf v_k\perp\beta'$ and $z_l\perp U$);
$h(q_l+z_l,\mathbf v'_k)=h(q_l,\mathbf v_k)-N^{-1}h(q_l,\mathbf v_k)N=0$; $h(\mathbf v'_k,\mathbf v'_{k'})=h(\mathbf v_k,\mathbf
v_{k'})+N^{-1}\sum_lh(\mathbf v_k,q_l)h(q_l,\mathbf v_{k'})=h^\flat(\mathbf v_k,\mathbf v_{k'})$; and the Gram matrix of $(\beta',q_1+z',q_2+z'')$ is
$G'$. Hence the Gram matrix of $\Xi$ is $\operatorname{diag}(G',G^\flat(\mathbf v))$, of determinant $\det G'\cdot\Delta$. On the other hand, with
$\mathfrak G=\operatorname{diag}(J,N,N)$ the Gram matrix of $\tilde\beta$ and $\mathcal P=(h(\Xi_a,\tilde\beta_b))_{a,b}$, writing $\Xi=\tilde\beta\mathcal T$ we
have $\mathcal P=\mathcal T^*\mathfrak G$, so the Gram matrix of $\Xi$ is $\mathcal T^*\mathfrak G\mathcal T=\mathcal P\mathfrak G^{-1}\mathcal P^*$. The rows of $\mathcal P$
are: for $\beta'_k$, $(\epsilon_k,0,0)$; for $q_l+z_l$, $(*,\ h(q_l,\mathbf v),\ N\epsilon_l)$; for $\mathbf v'_k$, $(*,\ h(\mathbf v_k,\mathbf
v),\ -h(\mathbf v_k,q_1),-h(\mathbf v_k,q_2))$. So $\det\mathcal P$ is the determinant of the lower right block; moving the last two columns to the
front (an even permutation) and eliminating with the invertible block $N1_2$,
\[
\det\mathcal P=\det\begin{pmatrix}N1_2&h(q,\mathbf v)\\-h(\mathbf v,q)&h(\mathbf v,\mathbf v)\end{pmatrix}=N^2\det\bigl(h(\mathbf v,\mathbf
v)+N^{-1}h(\mathbf v,q)h(q,\mathbf v)\bigr)=N^2\Delta .
\]
$\Delta$ and $\det J$ are determinants of hermitian matrices, hence fixed by conjugation. Therefore $\det G'\cdot\Delta=N^4\Delta^2/(N^2\det J)$.
Now $\mathbf v=x\,g$ for an $E$-basis $x$ of $\beta^\perp$ and $g\in GL(\mathbb A_f)$, so $\Delta=\overline{\det g}\det g\det G^\flat(x)$ with
$\det G^\flat(x)\in E^\times$ by hypothesis: $\Delta$ is a unit of $\mathbb A_f$. Hence $\det G'=N^2\Delta/\det J$ and $[\det G']=[N]^2[\Delta]=N^{4f}[\Delta]$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{p5:gf:lem:linklattice}]
Let $I=A\cap\gamma A$, $T=A^\perp\cap(\gamma A)^\perp$ and $\mu_\gamma=|N_{E/\Q}\delta_j(\gamma)|N^{-2f[j=n]}$, so that
$\mathfrak g^\sharp(\gamma)/N^f=\mu_\gamma/(\iota\iota')$ with $\iota=\iota_j(k)$, $\iota'=\iota_j(k^{-1})$. As $A$ and $\gamma A$ are totally isotropic and
contain $I$, $I\subset T\subset I^\perp$, and $A,\gamma A,z,\gamma z\subset I^\perp$ (for $z$: $I\subset A\perp z$; for $\gamma z$: $I\subset\gamma A\perp\gamma
z$). By Lemma~\ref{p5:gf:LL:frame}(a), $\dim I=\varrho-i$, $\dim I^\perp/I=k+1+2i$, $\dim(A+\gamma A)/I=2i$ and $\dim T/I=k+1$.

\emph{Step 1: the link as a complement.} Let $\pi(t)=([t],[\gamma^{-1}t])$ on $T$; its image is $\pVcrLink(\gamma)$ and its kernel is $I$
(Lemma~\ref{p5:B3d:lem:linkgraph} and its proof). For $t,t'\in T$ write $[t]=x+\lambda z$, $[\gamma^{-1}t]=x'+\lambda'z$ ($x,x'\in X_0$), and
likewise $y,\mu,y',\mu'$ for $t'$. Then $h(t,t')=h(x,y)-N\bar\lambda\mu$, $h(z,t)=-N\lambda$ and $h(\gamma z,t)=h(z,\gamma^{-1}t)=-N\lambda'$, so
with $q_1=z$, $q_2=\gamma z$,
\[
h^\flat(t,t'):=h(t,t')+N^{-1}\bigl(h(t,z)h(z,t')+h(t,\gamma z)h(\gamma z,t')\bigr)=h(x,y)+N\bar\lambda'\mu'=h_P(\operatorname{src}\pi t,\operatorname{src}\pi t').
\]
All terms depend only on $t,t'$ modulo $I$. Pass to $U=I^\perp/I$ with the induced form, and the lattice $Q=(\Lambda\cap I^\perp)/(\Lambda\cap I)$,
unimodular of rank $m=k+1+2i$ (Lemma~\ref{p5:gf:LL:quot}). Let $\beta$ be the classes of $e_1,\dots,e_i,\gamma e_1,\dots,\gamma e_i$, which lie in $Q$
and form a basis of $(A+\gamma A)/I$ (Lemma~\ref{p5:gf:LL:frame}(a)), and $q_1,q_2$ the classes of $z,\gamma z$. A class $[y]\in U$ is orthogonal
to $\beta$ iff $y\perp A+\gamma A$; so $\beta^\perp=T/I$, on which $h^\flat$ is the pull-back of $h_P$ by the isomorphism $\operatorname{src}\circ\pi$, hence
nondegenerate. Let $C=Q\cap((T/I)\otimes\mathbb A_f)$. A class in $C$ is that of some $y\in\Lambda\cap I^\perp$ with $y\in T\otimes\mathbb
A_f+I\otimes\mathbb A_f=T\otimes\mathbb A_f$; so $C$ is the image of $\Lambda\cap(T\otimes\mathbb A_f)$, and
\[
L^1:=\pi\bigl(\Lambda\cap(T\otimes\mathbb A_f)\bigr)\subset\pVcrLink(\gamma)\otimes\mathbb A_f
\]
is the image of $C$ under the isomorphism $(T/I)\otimes\mathbb A_f\to\pVcrLink(\gamma)\otimes\mathbb A_f$ induced by $\pi$: a lattice of rank $k+1$, and
for an $\Ohat$-basis $\mathbf v$ of $C$, $\pi(\mathbf v)$ is a basis of $L^1$ with $\pVcrdisc_P(L^1)^2=[\det G^\flat(\mathbf v)]$ (the Gram matrix of
$\operatorname{src}\pi(\mathbf v)$ for $h_P$ is $G^\flat(\mathbf v)$).

\emph{Step 2: the discriminant of $L^1$.} Apply Lemma~\ref{p5:gf:LL:bord} to $U,Q,\beta,q_1,q_2$. The Gram matrix $G$ of
$(e_a,\gamma e_a)_{a\le i},z,\gamma z$ with $N$ added at $z,\gamma z$ becomes, after reordering to the two lists $(e_1,\dots,e_i,z)$ and
$(\gamma e_1,\dots,\gamma e_i,\gamma z)$, the matrix $\left(\begin{smallmatrix}0&C_*\\C_*^*&0\end{smallmatrix}\right)$: within each list the products
vanish ($A$, $\gamma A$ are isotropic and orthogonal to $z$, resp.\ $\gamma z$, and $h(z,z)+N=0=h(\gamma z,\gamma z)+N$), and $h(f_a,\gamma f_b)=Z_{ab}$, so
$C_*$ is the submatrix of $Z(\gamma)$ on $\{1,\dots,i,n\}$. Hence $|N_{E/\Q}\det G|=|N_{E/\Q}\delta_*|^2=N^{4f}\mu_\gamma^2$
(Lemma~\ref{p5:gf:LL:frame}(c)), and Lemma~\ref{p5:gf:LL:bord} gives
\begin{equation}\label{p5:gf:LL:eq:L1}
\kappa\,\pVcrdisc_P(L^1)=\mu_\gamma,\qquad \kappa=[L_4:L_1],
\end{equation}
where $L_1=\Ohat\beta$ and $L_4=Q\cap(((A+\gamma A)/I)\otimes\mathbb A_f)$.

\emph{Step 3: three indices divide $\kappa$.} Let $L_2$ be the $\Ohat$-span of the classes of all $e_a$ ($a\le\varrho$) and of $\gamma e_a$ ($a\le i$),
and $L_3$ that of all $e_a,\gamma e_a$ ($a\le\varrho$). Then $L_1\subset L_2\subset L_3\subset L_4$, all lattices of full rank in
$((A+\gamma A)/I)\otimes\mathbb A_f$, and $\kappa=[L_4:L_3][L_3:L_2][L_2:L_1]$. We use that if $\phi$ is a homomorphism defined on $L'\supset L''$,
then $L'/L''$ maps onto $\phi(L')/\phi(L'')$, so $[\phi(L'):\phi(L'')]$ divides $[L':L'']$.
(i) $\phi([y])=(h(\gamma f_b,y))_{b\le n}$ is well defined on $Q$ ($\gamma f_b\perp I$) with values in $\Ohat^n$ ($\gamma f_b\in\Lambda$, \ref{p5:gf:GN:N1}).
$\phi([e_a])$ is the conjugate of row $a$ of $Z(\gamma)$, the frame-product matrix of $k$, and $\phi([\gamma e_a])=(h(f_b,e_a))_b=0$. So
$\phi(L_2)$, $\phi(L_1)$ are the conjugates of the spans of the first $\varrho$, resp.\ first $i$, rows of $Z(\gamma)$, and $\iota=[\phi(L_2):\phi(L_1)]$
divides $[L_2:L_1]$ (conjugation preserves indices; for $j=n$ both spans are that of all $\varrho$ rows, and $\iota_n=1$).
(ii) $\phi'([y])=(h(f_b,y))_{b\le n}$ is well defined and integral likewise; $\phi'([e_a])=0$ and $\phi'([\gamma e_a])=(Z_{ba})_b$, column $a$ of $Z(\gamma)$,
which is the conjugate of row $a$ of $Z(\gamma)^*$, the frame-product matrix of $k^{-1}$. So $\iota'=[\phi'(L_3):\phi'(L_2)]$ divides $[L_3:L_2]$.
(iii) The class map $y\mapsto[y]$ sends $X=\Lambda\cap((A+\gamma A)\otimes\mathbb A_f)$ onto $L_4$ (a class in $L_4$ is that of some $y\in\Lambda\cap I^\perp$
with $y\in(A+\gamma A)\otimes\mathbb A_f+I\otimes\mathbb A_f$), with kernel $\Lambda\cap I\subset\Lambda\cap A$, and sends
$X'=\Lambda\cap A+\gamma(\Lambda_{c'}\cap A)=\bigoplus\Ohat e_a+\bigoplus\Ohat\gamma e_a$ onto $L_3$. As $X'\supset\ker$, $\tau_\gamma=[X:X']=[L_4:L_3]$.
Hence $\tau_\gamma$, $\iota$, $\iota'$ are finite (so the gauges are defined) and $\iota\iota'\tau_\gamma$ divides $\kappa$; in particular
$\iota\iota'\tau_\gamma\le\kappa$, and by \eqref{p5:gf:LL:eq:L1}
\begin{equation}\label{p5:gf:LL:eq:L1b}
\tau_\gamma\,\pVcrdisc_P(L^1)\le\mu_\gamma/(\iota\iota')=\mathfrak g^\sharp(\gamma)/N^f .
\end{equation}

\emph{Step 4: lifts divisible by $M$.} For $t\in\Lambda\cap(T\otimes\mathbb A_f)$ write $t=a(t)+t^\natural$ with $a(t)\in\Lambda\cap A$, $t^\natural\in\Lambda^\natural$
(the $e^*$-coordinates of $t$ vanish as $t\perp A$). Let $\psi(x)=(h(\gamma f_b,x))_{b\le n}$ on $A\otimes\mathbb A_f$; its kernel is $I\otimes\mathbb A_f$
(Lemma~\ref{p5:gf:LL:frame}(b)), so $R=\psi(\Lambda\cap A)$ is a lattice of rank $\dim A/I=i$ \ref{p5:gf:LL2}, and $[R:MR]=[M]^i=M^{2if}$
\ref{p5:gf:LL3}. Choose $t_1,\dots,t_{k+1}\in\Lambda\cap(T\otimes\mathbb A_f)$ with $\pi(t_1),\dots,\pi(t_{k+1})$ an $\Ohat$-basis of $L^1$, and let
$\theta\colon\Ohat^{k+1}\to R$, $\theta(y)=\sum_qy_q\psi(a(t_q))$, and $K_\theta=\theta^{-1}(MR)$. Then $\Ohat^{k+1}/K_\theta$ embeds into $R/MR$, so
$K_\theta\supset M\Ohat^{k+1}$ is a lattice with $[\Ohat^{k+1}:K_\theta]\le M^{2if}$; write $K_\theta=b\,\Ohat^{k+1}$ with $b\in M_{k+1}(\Ohat)$, $[\det
b]=[\Ohat^{k+1}:K_\theta]$ \ref{p5:gf:LL3}. Put
\[
L^+_\gamma=\Bigl\{\sum_qy_q\pi(t_q):\ y\in K_\theta\Bigr\},
\]
a lattice of rank $k+1$ with basis $\pi(t)b$, so $\pVcrdisc_P(L^+_\gamma)=[\det b]\,\pVcrdisc_P(L^1)\le M^{2if}\pVcrdisc_P(L^1)$. With
\eqref{p5:gf:LL:eq:L1b} this is the inequality of the lemma.

It remains to exhibit the lifts. Let $y\in K_\theta$ and $t=\sum_qy_qt_q\in\Lambda\cap(T\otimes\mathbb A_f)$. Then $\psi(a(t))=\theta(y)\in MR$, so
$\psi(a(t))=\psi(Ma')$ for some $a'\in\Lambda\cap A$, and $u=Ma'-a(t)\in I\otimes\mathbb A_f$. Put $t'=t+u=Ma'+t^\natural\in M(\Lambda\cap
A)\oplus\Lambda^\natural$. As $u\in I\subset\gamma A$ and $\gamma A$ is isotropic, $t'\perp\gamma A$; and $\pi(t')=\pi(t)$ because $\pi$ vanishes on $I$
($u\in A$ and $\gamma^{-1}u\in A$). So $\sum_qy_q\pi(t_q)=([t'],[\gamma^{-1}t'])$ as required.
\end{proof}

\noindent\emph{Remarks.} (1) The hypothesis that $s$ agrees is not used, and nothing here uses roots of unity in $E$. (2) The proof gives
more than the inequality: $\kappa\,\pVcrdisc_P(L^1)=\mu_\gamma$ exactly, and $\tau_\gamma=[L_4:L_3]$.
 
\noindent\textbf{The three pieces.} Let $D=\pVcrLink(\gamma)\cap\pVcrLink(\gamma')$, so $\dim D=k+1-c^+$ with $c^+=c^+(\gamma,\gamma')$. Let
$W_m=\{p\in D:\ \zeta_1(p)=\zeta_2(p)=0\}$, $W_u$ the orthogonal complement of $W_m$ in $D$ and $W_y$ that of $D$ in $\pVcrLink(\gamma)$ (for
$h_P\circ\operatorname{src}$), so $\pVcrLink(\gamma)=W_m\perp W_u\perp W_y$ and $\dim W_y=c^+$. By \ref{p5:gf:GN:N3}, $p\in D$ has both members
orthogonal to $z$ iff $p\in W_m$, so $\operatorname{src}(W_m)=\pVcrcl(\gamma,\gamma')$ (the definition of the common link), and
$p\mapsto p_1=\operatorname{src}p$ is an isometry of $W_m$ onto $\pVcrcl(\gamma,\gamma')$ with its form $h$. Moreover
$\operatorname{src}(D)=\{a\in P:\Upsilon_\gamma a=\Upsilon_{\gamma'}a\}$ and $\operatorname{src}(W_m)=\operatorname{src}(D)\cap X_0^\gamma$, so
\begin{equation}\label{p5:gf:GN:ru}
r_u:=\dim W_u\le\dim P-\dim X_0^\gamma=1+[j=n],\qquad r_u=2\ \text{ if } j=n\text{ and }c^+=0,
\end{equation}
by Lemma~\ref{p5:B3d:lem:dims} ($\dim X_0^\gamma=k-[\Tdisc(\gamma)\ne0]$, and $j=n$ iff $\Tdisc(\gamma)\ne0$); in the second case $D=\pVcrLink(\gamma)$
and $\operatorname{src}D=P$. The $z$-forms are injective on $W_u$, since their common kernel in $D$ is $W_m$.

Let $L^+=L^+_\gamma$ be the lattice of Lemma~\ref{p5:gf:lem:linklattice}, $L^+_m=L^+\cap(W_m\otimes\mathbb A_f)$, $L^+_D=L^+\cap(D\otimes\mathbb A_f)$,
$L_u$ the projection of $L^+_D$ to $W_u\otimes\mathbb A_f$ and $L_y$ the projection of $L^+$ to $W_y\otimes\mathbb A_f$. By
Lemma~\ref{p5:gf:GN:split}, applied twice,
\begin{equation}\label{p5:gf:GN:three}
\pVcrdisc_P(L^+)=\pVcrdisc_P(L^+_m)\,\pVcrdisc_P(L_u)\,\pVcrdisc_P(L_y).
\end{equation}
Every element of $L_y$ (resp.\ $L_u$) is $p-q$ with $p\in L^+$ (resp.\ $L^+_D$) and $q\in D\otimes\mathbb A_f$ (resp.\ $W_m\otimes\mathbb A_f$).
Let $CP_\gamma=L_c\cap(\pVcrcl(\gamma,\gamma')\otimes\mathbb A_f)\cap L_\gamma$, so that $L_{12}=CP_\gamma\cap L_{\gamma'}$.

\begin{lemma}[\NumberTag{LIN}\enspace the common part]\label{p5:gf:GN:common}
$CP_\gamma$ is a lattice of full rank in $\pVcrcl(\gamma,\gamma')\otimes\mathbb A_f$ and $\pVcrdisc(CP_\gamma)\le\pVcrdisc_P(L^+_m)$.
\end{lemma}
\begin{proof}
Let $p\in L^+_m$ with lift $t=a+x$, $a\in M(\Lambda\cap A)$, $x\in\Lambda^\natural$, $t\perp\gamma A$ (Lemma~\ref{p5:gf:lem:linklattice}). As
$\zeta_1(p)=0$, $x=p_1\in X_0$, so $x\in L_c$; as $\zeta_2(p)=h(\gamma z,t)=0$ (\ref{p5:gf:GN:N4}), $t=x+a\perp\gamma f$, so $x\in L_\gamma$ (the
definition of $L_\gamma$, transported by $h_c$: $h_ck_\gamma f=\gamma f$ and $h_c$ fixes $A$); and $x=\operatorname{src}p\in\pVcrcl(\gamma,\gamma')\otimes\mathbb A_f$.
So $F=\operatorname{src}(L^+_m)\subset CP_\gamma$. $F$ is a lattice of full rank (the isometry above), and $CP_\gamma\subset L_c$ is compact, so
$CP_\gamma$ is a lattice containing $F$ with finite index, and $\pVcrdisc(CP_\gamma)\le\pVcrdisc(F)=\pVcrdisc_P(L^+_m)$
(if $CP_\gamma=m\Ohat^d$ and $F=mA\Ohat^d$, then $[CP_\gamma:F]=[\det A]$ by the elementary divisor theorem at each place, and
$\pVcrdisc(F)=[\det A]\,\pVcrdisc(CP_\gamma)$ by the definition of $\pVcrdisc$).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace climbing modulo a place; meeting places]\label{p5:gf:GN:meet}
Let $s$ agree and $\mathfrak p\in\mathcal W$, with residue field $\mathbb F$. (a) If $(\mu,\mu')\in\mathbb F^2$ occurs at $a<n$ modulo $\mathfrak p$
(i.e.\ $\bar fx=s_{\mathfrak p}\bar fy$ for some $x,y\in\mathbb F^n$ supported in $\{1,\dots,a\}$ with $x_a=\mu$, $y_a=\mu'$), it occurs at $a+1$ modulo
$\mathfrak p$. (b) If $s$ meets at $\mathfrak p$, some $(\mu,\mu')\ne(0,0)$ occurs at $n$ modulo $\mathfrak p$. (c) Let $n_1,n_2\in\Lambda$ be
orthogonal to $A$ and to $\gamma A$, and $\Psi=\left(\begin{smallmatrix}h(z,n_1)&h(\gamma z,n_1)\\h(z,n_2)&h(\gamma z,n_2)\end{smallmatrix}\right)$.
If $\det\Psi\ne0$ then $[\det\Psi]\ge\pVcrmn(s)$.
\end{lemma}
\begin{proof}
(a) As in the proof of Lemma~\ref{p5:B3d:lem:climb}, by duality it suffices that $\mu\,\bar m(\bar f_{a+1})=\mu'\,\bar m(s_{\mathfrak p}\bar f_{a+1})$ for
every linear form $\bar m$ on $\mathbb F^r$ vanishing on $\bar f_b$ and $s_{\mathfrak p}\bar f_b$, $b\le a$. Let $v$ be the place of $E^+$ below
$\mathfrak p$; it splits, $\mathcal O_v:=\mathcal O_E\otimes\mathcal O_{E^+_v}=\mathcal O_{\mathfrak p}\times\mathcal O_{\bar{\mathfrak p}}$ with conjugation
exchanging the factors (Part~III, Lemma~\xref{p3:lem:chosen}). We work in $\Lambda_{0,v}=\Lambda_0\otimes\mathcal O_v$, unimodular by
\ref{p5:gf:GN:N1}, in its basis. For a linear form $\bar\ell$ on $\mathbb F^r$ vanishing on $\bar f_b$ ($b\le a$), a vector $\xi\in\mathbb F^n$ supported in
$\{1,\dots,a\}$ and $r_0\in\mathcal O_{\mathfrak p}$, we construct $u\in\sfU(E^+_v)\cap K_v$ as follows. By unimodularity there is
$\tilde v\in\Lambda_{0,v}$ such that $h(\tilde v,\cdot)$ reduces to $\bar\ell$ modulo $\mathfrak p$, vanishes modulo $\bar{\mathfrak p}$ and vanishes on
$e_1,\dots,e_a$ (prescribe the values of an $\mathcal O_v$-linear form on the basis, lifting those of $\bar\ell$, with $0$ on $e_b$, $b\le a$). Let
$\tilde\xi\in\mathcal O_v^n$ be supported in $\{1,\dots,a\}$ with $\mathfrak p$-component lifting $\xi$ and $\bar{\mathfrak p}$-component $0$, put
$R=(r_0,0)\,f\tilde\xi\in A_a\otimes\mathcal O_v$ and $\varsigma=(c,0)$ where $h(\tilde v,\tilde v)=(c,c)$; then $\varsigma+\bar\varsigma=h(\tilde v,\tilde v)$, and
$u(t)=t+h(\tilde v,t)R-h(R,t)(\tilde v+\varsigma R)$ is an isometry (the Eichler transformation of Lemma~\ref{p5:B3d:lem:climb}) lying in
$\sfU(E^+_v)$ by the argument there ($R\in A_a$ is isotropic, $\tilde v\perp A_a$). It is integral, and unipotent, so $u\in K_v$. The
$\mathfrak p$-component of $\bar R$ is $0$, so the $\mathfrak p$-component of $h(R,t)$ is $0$ ($h$ is conjugate-linear in $R$, and $R$ lies in the
$\mathfrak p$-factor) and $u\equiv1+r_0(f\tilde\xi)\,h(\tilde v,\cdot)$, i.e.\ $\bar u=1+\bar
r_0(\bar f\xi)\bar\ell$ modulo $\mathfrak p$. Since $h(R,f_{b+1})=0$, its simple root sum is
$\sigma(u)=\sum_bh(\tilde v,f_{b+1})(r_0,0)\tilde\xi_b=(r_0,0)\tilde\xi_a\,h(\tilde v,f_{a+1})$. Take $u$ for $(\bar\ell,\xi)=(\bar m,x)$ and $u'$ for
$(\bar m\circ s_{\mathfrak p},y)$ (also vanishing on $\bar f_b$, $b\le a$), with the same $r_0$, both extended by $1$ at the other places. Modulo
$\mathfrak p$, $s_{\mathfrak p}\bar u's_{\mathfrak p}^{-1}=1+\bar r_0(s_{\mathfrak p}\bar fy)\bar m=1+\bar r_0(\bar fx)\bar m=\bar u$; the reduction modulo $\bar{\mathfrak p}$ of an element $g$ of $G(E^+_v)\cap K_v$ is the image of its reduction modulo
$\mathfrak p$ under the fixed automorphism $\theta(X)=(\bar J X^{-1}\bar J^{-1})^{\mathsf T}$ of $GL_r(\mathbb F)$: reading $g^*Jg=J$ (unimodular Gram
matrix $J$) in the $\mathfrak p$-component of $\mathcal O_v=\mathcal O_{\mathfrak p}\times\mathcal O_{\bar{\mathfrak p}}$, where conjugation exchanges the two
factors, gives $g_{\bar{\mathfrak p}}=(J_{\mathfrak p}g_{\mathfrak p}^{-1}J_{\mathfrak p}^{-1})^{\mathsf T}$. As $s_{\mathfrak p}$, $s_{\bar{\mathfrak p}}$ are the
reductions of one unitary $k\in K$, $s_{\bar{\mathfrak p}}=\theta(s_{\mathfrak p})$, and applying $\theta$ the same relation
holds modulo $\bar{\mathfrak p}$, in particular at the chosen place above $v$; at the other chosen places both reductions are $1$. So $\bar us=s\bar u'$, and agreement gives $\psi_{\sfU,f}(u)=\psi_{\sfU,f}(u')$, i.e.\
$\psi_f(c_0(r_0,0)d)=1$ with $d=\tilde x_ah(\tilde v,f_{a+1})-\tilde y_ah(\tilde v',f_{a+1})\in\mathcal O_v$, for every $r_0\in\mathcal O_{\mathfrak p}$.
Here $c_0=-(M\varpi)^{-1}$ (\ref{p5:B3d:U1}) and $\varpi$, a generator of the different, is a unit at $\mathfrak p$ ($p_i$ is unramified);
$\mathfrak p$ has degree one, so $E_{\mathfrak p}=\Q_{p_i}$ and $\psi_f$ restricts to the standard character of $\Q_{p_i}$, which is trivial exactly
on $\Z_{p_i}=\mathcal O_{\mathfrak p}$; hence the $\mathfrak p$-component of $d$ lies in $M\mathcal O_{\mathfrak p}\subset\mathfrak p$. Its
reduction is $\mu\bar m(\bar f_{a+1})-\mu'\bar m(s_{\mathfrak p}\bar f_{a+1})$.
(b) Let $0\ne\bar fx=s_{\mathfrak p}\bar fy$ and $l$ the largest index with $(x_l,y_l)\ne(0,0)$; then $(x_l,y_l)$ occurs at $l$; apply (a).
(c) Let $\mathfrak p$ be a place where $s$ meets and $(\mu,\mu')\ne0$ occur at $n$ modulo $\mathfrak p$: $\bar fx=s_{\mathfrak p}\bar fy$, $x_n=\mu$,
$y_n=\mu'$. In the coordinates of $\Lambda_0$ ($n_i\mapsto h_c^{-1}n_i$, $\gamma\mapsto k$) apply the linear forms $h(n_i,\cdot)$, which vanish on
$e_b$ and $ke_b$: $\mu\,\overline{h(z,n_i)}\equiv\mu'\,\overline{h(kz,n_i)}$, the bar being conjugation followed by reduction modulo $\mathfrak p$.
So the conjugate of $\Psi$ kills $(\mu,-\mu')$ modulo $\mathfrak p$, and $\det\Psi\in\bar{\mathfrak p}$. The places $\bar{\mathfrak p}$ are distinct, so
$\det\Psi\in\prod\bar{\mathfrak p}\,\Ohat$ and $[\det\Psi]\ge\prod N(\mathfrak p)=\pVcrmn(s)$.
\end{proof}

Let $\mu_\gamma=|N_{E/\Q}\delta_j(\gamma)|\,N^{-2f[j=n]}$ (so $\mathfrak g^\sharp(\gamma)=N^f\mu_\gamma/(\iota\iota')$, $\iota=\iota_j(k_\gamma)$,
$\iota'=\iota_j(k_\gamma^{-1})$) and $\mathcal G_\gamma=\max(\prod_v|\Tdisc(\gamma)|_v,\ N^f\mu_\gamma)$.

\begin{lemma}[\NumberTag{LIN}\enspace the cut]\label{p5:gf:GN:cut}
Let $X=x$ if $j=n$ and $c^+=0$, and $X=1$ otherwise. Then $X\mu_\gamma\le\pVcrdisc_P(L_u)\,\mathcal G_\gamma$.
\end{lemma}
\begin{proof}
If $r_u=0$ then $X=1$ by \eqref{p5:gf:GN:ru} and $\mu_\gamma\le\mathcal G_\gamma$. Let $r_u\ge1$; choose $r_u$ of the two $z$-forms, $\zeta_\rho$,
injective on $W_u$ (both if $r_u=2$). Let $w_1=z^+$, $w_2=\Upsilon_\gamma^{-1}z^+$, so $\zeta_2=-h_P(w_1,\operatorname{src}\cdot)$ and
$\zeta_1=-h_P(w_2,\operatorname{src}\cdot)$ on $\pVcrLink(\gamma)$ (\ref{p5:gf:GN:N3}). Let $L_u=y\,v_0\,\Ohat^{r_u}$ with $y$ an $E$-basis of $W_u$, and
$b_i=p_i-q_i$ the basis vectors, $p_i\in L^+_D$, $q_i\in W_m\otimes\mathbb A_f$. The matrix $\Psi=(\zeta_\rho(b_i))=(\zeta_\rho(p_i))$ has entries in
$\Ohat$ (\ref{p5:gf:GN:N4}) and $\Psi=\Phi v_0$ with $\Phi=(\zeta_\rho(y_l))\in GL_{r_u}(E)$; so $1\le[\det\Psi]=|N_{E/\Q}\det\Phi|\,[\det v_0]$. If
$X\ne1$ then $r_u=2$, and Lemma~\ref{p5:gf:GN:meet}(c), applied to lifts $t_1,t_2\in\Lambda$ of $p_1,p_2$ (which are orthogonal to $A$ and
$\gamma A$; \ref{p5:gf:GN:N4}), gives $[\det\Psi]\ge\pVcrmn(s)\ge x$. In all cases $X\le|N_{E/\Q}\det\Phi|\,[\det v_0]$. Now
$\Phi=-W^*G\,a$ with $W=(w_\rho)$, $a=\operatorname{src}y$ and $G$ the matrix of $h_P$, so Lemma~\ref{p5:B3d:lem:liouville}(i) at each place gives
$|N_{E/\Q}\det\Phi|\le|N_{E/\Q}\det G_P(W)|^{1/2}|N_{E/\Q}\det G_P(a)|^{1/2}$, whence $X\le|N_{E/\Q}\det G_P(W)|^{1/2}\,\pVcrdisc_P(L_u)$. It
remains to show $|N_{E/\Q}\det G_P(W)|^{1/2}\mu_\gamma\le\mathcal G_\gamma$. If $r_u=1$, $G_P(W)=(N)$ and the left side is $N^f\mu_\gamma$. If
$r_u=2$, then $j=n$ by \eqref{p5:gf:GN:ru}, $\delta_n\ne0$, and we compute $\Upsilon_\gamma^{-1}z^+$: with $\eta=\operatorname{adj}(Z(\gamma))\epsilon_n$
and $t=\gamma f\eta=a_0+t_0+\lambda z$ as in Lemma~\ref{p5:B3d:lem:normid}, $t\perp A+\gamma A$, $[t]=t_0+\lambda z$, $[\gamma^{-1}t]=\delta_{n-1}z$ and
$-N\lambda=\delta_n$; so $\Upsilon_\gamma(t_0+\delta_{n-1}z^+)=\lambda z^+$ and $\Upsilon_\gamma^{-1}z^+=-(N/\delta_n)(t_0+\delta_{n-1}z^+)$. Hence
$h_P(z^+,\Upsilon_\gamma^{-1}z^+)=-N^2\delta_{n-1}/\delta_n$, and
$\det G_P(W)=N^2-N^4|\delta_{n-1}|^2/|\delta_n|^2=N^2\Tdisc(\gamma)/|\delta_n|^2$. So
$|N_{E/\Q}\det G_P(W)|^{1/2}\mu_\gamma=\prod_v\frac{N^2|\Tdisc(\gamma)|_v}{|\delta_n|_v^2}\cdot\frac{\prod_v|\delta_n|_v^2}{N^{2f}}=\prod_v|\Tdisc(\gamma)|_v$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace one term]\label{p5:gf:GN:oneterm}
With $X$ as in Lemma~\ref{p5:gf:GN:cut} and $\tau_\gamma$ the torsion index of Lemma~\ref{p5:gf:lem:linklattice},
$\tau_\gamma\,\pVcrdisc(CP_\gamma)\,X\,\pVcrdisc_P(L_y)\le\pVcrG(\gamma)$.
\end{lemma}
\begin{proof}
By \eqref{p5:gf:GN:three}, Lemmas~\ref{p5:gf:GN:common},~\ref{p5:gf:GN:cut} and~\ref{p5:gf:lem:linklattice},
$\tau_\gamma\,\pVcrdisc(CP_\gamma)\,X\mu_\gamma\,\pVcrdisc_P(L_y)\le\tau_\gamma\,\pVcrdisc_P(L^+)\,\mathcal G_\gamma\le M^{2if}\mathfrak g^\sharp(\gamma)\mathcal
G_\gamma/N^f$. Divide by $\mu_\gamma>0$ ($\delta_j\ne0$): the right side becomes $M^{2if}\mathcal G_\gamma/(\iota\iota')$. As $\iota,\iota'\ge1$,
$\mathcal G_\gamma/(\iota\iota')\le\max(\prod_v|\Tdisc(\gamma)|_v,\mathfrak g^\sharp(\gamma))=\mathfrak g^{\max}(\gamma)$, and
$M^{2if}\mathfrak g^{\max}(\gamma)=\pVcrG(\gamma)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the congruence]\label{p5:gf:GN:congruence}
Let $L'_y$ be the lattice $L_y$ constructed for $\gamma'$ (with $\gamma$ as second term), in $W'_y\subset\pVcrLink(\gamma')$. Then
$\pVcrdisc_P(L_y)\,\pVcrdisc_P(L'_y)\ge(M/2)^{2c^+f}$.
\end{lemma}
\begin{proof}
Nothing is to prove if $c^+=0$. Let $y$, $y'$ be $E$-bases of $W_y$, $W'_y$ ($c^+$ columns) and $L_y=yv\Ohat^{c^+}$, $L'_y=y'v'\Ohat^{c^+}$.
\emph{Nondegeneracy.} If $y't$ is orthogonal for the link form to $W_y$, it is orthogonal to all of $\pVcrLink(\gamma)=D\oplus W_y$ (as
$D\subset\pVcrLink(\gamma')$, which is isotropic), so $y't\in\pVcrLink(\gamma)$ by \ref{p5:gf:GN:N3}; then $y't\in D\cap W'_y=0$ and $t=0$. So
$\Pi=(\langle y_l,y'_m\rangle)\in GL_{c^+}(E)$. \emph{Integrality.} The basis vectors of $L_y$, $L'_y$ are $p-q$, $p'-q'$ with $p\in L^+_\gamma$,
$p'\in L^+_{\gamma'}$, $q,q'\in D\otimes\mathbb A_f$; as $D$ is orthogonal to $\pVcrLink(\gamma)$ and to $\pVcrLink(\gamma')$ for the link form,
$\langle p-q,p'-q'\rangle=\langle p,p'\rangle\in M\Ohat$ (\ref{p5:gf:GN:N4}). So $v^*\Pi v'\in M\cdot M_{c^+}(\Ohat)$, its determinant is a nonzero element of
$M^{c^+}\Ohat$, and $[\det v][\det v']\,|N_{E/\Q}\det\Pi|\ge M^{2c^+f}$. \emph{Upper bound.} Let $a=\operatorname{src}y$, $b=\operatorname{src}y'$ and
$\upsilon=\Upsilon_\gamma^{-1}\Upsilon_{\gamma'}$, an isometry of $P$. By \ref{p5:gf:GN:N3}, $\langle y_l,y'_m\rangle=h_P(a_l,b_m)-h_P(\Upsilon_\gamma a_l,\Upsilon_{\gamma'}b_m)
=h_P(a_l,(1-\upsilon)b_m)$, so $\Pi=a^*G(1-\upsilon)b$ and by Lemma~\ref{p5:B3d:lem:liouville}(i)
$|N_{E/\Q}\det\Pi|\le|N_{E/\Q}\det G_P(a)|^{1/2}|N_{E/\Q}\det G_P((1-\upsilon)b)|^{1/2}$. At each complex place, $G_P((1-\upsilon)b)$ and
$G_P((1+\upsilon)b)$ are positive semidefinite with sum $2G_P(b)+2G_P(\upsilon b)=4G_P(b)$, so $0\le G_P((1-\upsilon)b)\le4G_P(b)$ and (determinants
are monotone on positive semidefinite matrices) $\det G_P((1-\upsilon)b)\le4^{c^+}\det G_P(b)$ there. Hence
$M^{2c^+f}\le[\det v][\det v']\,|N\det G_P(a)|^{1/2}\,4^{c^+f}|N\det G_P(b)|^{1/2}=4^{c^+f}\pVcrdisc_P(L_y)\pVcrdisc_P(L'_y)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the index]\label{p5:gf:GN:index}
$L_{12}$ has finite index in $CP_\gamma$, and $[CP_\gamma:L_{12}]\le\tau_{\gamma'}$.
\end{lemma}
\begin{proof}
\emph{A rational inclusion.} Let $S=\{y\in A\oplus\pVcrcl(\gamma,\gamma'):\ y\perp\gamma f\}$. For $y=\alpha+v\in S$ ($\alpha\in A$), $y\perp A+\gamma A$ and
$([y],[\gamma^{-1}y])=(v,[\gamma^{-1}y])$ is a link pair with both members in $X_0$ (as $y\perp\gamma z$), so $\Upsilon_\gamma v=[\gamma^{-1}y]$. Since
$v\in\pVcrcl(\gamma,\gamma')$, $(v,\Upsilon_\gamma v)$ is also a pair of $\pVcrLink(\gamma')$: there is $t'\perp A+\gamma'A$ with $[t']=v$,
$[\gamma'^{-1}t']=\Upsilon_\gamma v$. Then $t'-y\in A$ and $\gamma^{-1}y-\gamma'^{-1}t'\in A$, so
$\gamma'\gamma^{-1}y-y=(t'-y)+\gamma'(\gamma^{-1}y-\gamma'^{-1}t')\in A+\gamma'A$. By linearity $(\gamma'\gamma^{-1}-1)(S\otimes\mathbb A_f)\subset(A+\gamma'A)\otimes\mathbb A_f$.
\emph{The map.} Let $\phi(t)=(h(\gamma'f_b,t))_{b\le n}$. By the definition of $L_{\gamma'}$, $v\in L_c$ lies in $L_{\gamma'}$ iff
$\phi(v)\in M\phi(\Lambda\cap A)$. Let $v\in CP_\gamma$: there is $a\in M(\Lambda\cap A)$ with $y=v-a\perp\gamma f$, so $y\in(S\otimes\mathbb A_f)\cap\Lambda$, and
$w=M^{-1}(\gamma'\gamma^{-1}-1)y\in\Lambda\cap((A+\gamma'A)\otimes\mathbb A_f)$ by the inclusion and \ref{p5:gf:GN:N2}. As $\gamma'\gamma^{-1}y\perp\gamma'f$,
$\phi(v)=\phi(a)+\phi(\gamma'\gamma^{-1}y)-M\phi(w)=\phi(a)-M\phi(w)\in Y:=M\phi(\Lambda\cap A)+M\phi(\Lambda\cap(A+\gamma'A))$. So
$v\mapsto\phi(v)\bmod M\phi(\Lambda\cap A)$ is a homomorphism $CP_\gamma\to Y/M\phi(\Lambda\cap A)$ with kernel $CP_\gamma\cap L_{\gamma'}=L_{12}$.
The map $t\mapsto M\phi(t)\bmod M\phi(\Lambda\cap A)$ sends $\Lambda\cap(A+\gamma'A)$ onto $Y/M\phi(\Lambda\cap A)$ and kills $\Lambda\cap A$ and
$\gamma'(\Lambda_{c'}\cap A)$ ($\phi(\gamma'A)=0$, as $A\perp f$). So $|Y/M\phi(\Lambda\cap A)|\le\tau_{\gamma'}$, and the index of the kernel is at most
$\tau_{\gamma'}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p5:B3d:prop:gain}]
By Lemmas~\ref{p5:gf:GN:common} and~\ref{p5:gf:GN:index}, $L_{12}$ is a lattice of full rank in $\pVcrcl(\gamma,\gamma')\otimes\mathbb A_f$,
contained in $L_c$, on which $h$ is integral; so $\pVcrdisc(L_{12})\ge1$, and $\pVcrdisc(L_{12})=[CP_\gamma:L_{12}]\pVcrdisc(CP_\gamma)\le
\tau_{\gamma'}\pVcrdisc(CP_\gamma)$. Exchanging the roles of $\gamma$ and $\gamma'$ (the common link and $L_{12}$ are symmetric), also
$\pVcrdisc(L_{12})\le\tau_\gamma\pVcrdisc(CP_{\gamma'})$. If $\epsilon=1$ ($j=n$, $c^+=0$), the links are equal, so $X_0^{\gamma'}=X_0^\gamma$ has
dimension $k-1$ and $\Tdisc(\gamma')\ne0$ (Lemma~\ref{p5:B3d:lem:dims}), i.e.\ $j'=n$. Conversely, if $c^+=0$ and $j<n$ then also $j'<n$. So Lemma~\ref{p5:gf:GN:oneterm} for the pair $(\gamma',\gamma)$
holds with the same $X=x^\epsilon$. Multiplying Lemma~\ref{p5:gf:GN:oneterm} for $\gamma$ and for $\gamma'$ and using Lemma~\ref{p5:gf:GN:congruence},
\[
\bigl(\pVcrdisc(L_{12})\,x^\epsilon\bigr)^2(M/2)^{2c^+f}\le\tau_\gamma\pVcrdisc(CP_\gamma)X\,\pVcrdisc_P(L_y)\cdot\tau_{\gamma'}\pVcrdisc(CP_{\gamma'})X\,\pVcrdisc_P(L'_y)
\le\pVcrG(\gamma)\pVcrG(\gamma').\qedhere
\]
\end{proof}
 \end{proof}

\begin{corollary}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace corank and discriminant of near pairs]\label{p5:B3d:cor:corank}
If moreover $\gamma,\gamma'$ are near, then $c^+(\gamma,\gamma')\le n^3/18$, $l\le\min(n^3,\,c^++[j=n])$ and $\pVcrdisc(L_{12})\le b^{n^3f}$.
\end{corollary}
\begin{proof}
By Lemma~\ref{p5:B3d:lem:dims}, $l\le c^++[j=n]$. By Proposition~\ref{p5:B3d:prop:gain} with $x=1$ and Lemma~\ref{p5:B3d:lem:nearbounds},
$d^2\le(2/M)^{2c^+f}b^{2n^3f}$ with $d=\pVcrdisc(L_{12})\ge1$; as $M/2\ge b^{18}$ (F3), $b^{18c^+f}d\le b^{n^3f}$. Hence $d\le b^{n^3f}$ and
$18c^+\le n^3$, so $l\le n^3/18+1\le n^3$.
\end{proof}

\subsection{The count}\label{p5:B3d:ss:count}
A \emph{near pair} over $(c,c')$ is a pair $(\gamma,\gamma')$ with $\gamma,\gamma'\in\pVcrNR_{\Gamma^*}(c,s,c')$ for one agreeing $s$ (so
both have cell ranks). For $l\ge0$ let $\mathcal P_l(c,c')$ be the set of near pairs over $(c,c')$ with corank $l$ and
$\pVcrdisc(L_{12})\le b^{n^3f}$.

\begin{proposition}[\CombinatoricsTag{COMB}\enspace count]\label{p5:B3d:prop:count}
For $0\le l\le n^3$,
\(
\displaystyle\sum_{c,c'\in\Cl}\ \sum_{(\gamma,\gamma')\in\mathcal P_l(c,c')}\pVcrdisc(L_{12})^{-k}\ \le\ \pVcrth^{\,l+2}\,\pVcrn .
\)
\end{proposition}
Fix representatives of the cosets $\sfG/\Rbar$; for $s\in\sfG$ write $s=s_0t$ with $s_0$ the representative of $s\Rbar$ and
$t\in\Rbar$, the \emph{label} of $s$. The count rests on two statements.

\begin{proposition}[\NumberTag{LIN}\enspace frames over a lattice]\label{p5:B3d:prop:frames}
Let $c\in\Cl$, $t\in\Rbar$, $j+l=k$ with $l\le n^3$, and $L\subset L_c$ a lattice of rank $j$ in some $V\otimes\mathbb A_f$ with
$\pVcrdisc(L)\le b^{n^3f}$. The number of pairs $(c',\gamma)$ such that $\gamma\in\pVcrX(c,s,c')$ for some $s$ with label $t$, $\gamma$ is
near, is the chosen representative of $\sfU^0_c\gamma\sfU^0_{c'}$, has a cell rank, and $L\subset L_\gamma$, is at most
$b^{2000n^6(l+1)f}$.
\end{proposition}
\begin{proof}
\emph{Idea of the proof.} A near representative of label $t$ is determined by its frame $\gamma f$ modulo the moves
$\sfU^0_c$ (Lemma~\ref{p5:gf:FR:frameinj}). After the cell rank $q$ and the matrix $Z=Z(\gamma)$ are fixed (a bounded number of
integral matrices), the frame consists of its part $F$ in $X_0^n$ and its part $Q$ in $A^n$. The hypothesis $L\subset L_\gamma$
says that the products of $F$ with $L$ are $M$ times products with $Z$; sorting these products modulo the Gram lattice of $L$
and moving, all frames of one class have the same products with $V$, so their parts $F$ differ by vectors of the rank-$l$
lattice $L_c\cap V^\perp$; sorting these modulo $M\delta_q(Z)$ and moving removes the part $F$ (this is the only place where
$l$ enters, and the reason the bound is not $k$-dependent); a last sorting of $Q$, by the common vectors of $f$ and $\gamma f$
and modulo $M|\delta_q(Z)|^2$, joins the remaining frames by moves.

\smallskip\noindent\emph{Conventions of the proof.} $c,t,j,l,L$ are as in the statement, and $V\subset X_0$ is the $E$-subspace of
dimension $j$ with $L$ of full rank in $V\otimes\mathbb A_f$. To avoid a clash with $j$, the cell rank of a term is written $q$.
$\Lambda_0$ is the lattice of Remark~\ref{p5:rem:flat} ($\mathfrak M_0^\flat\otimes\Ohat$), whose stabiliser in $G(\mathbb A_f)$ is
$K$. By that remark $\Lambda_0=\bigoplus_a\Ohat e_a\oplus\bigoplus_a\Ohat e_a^*\oplus\Lambda_{\mathrm{mid}}$, where
$\Lambda_{\mathrm{mid}}\subset(X_0\oplus Ez)\otimes\mathbb A_f$ is spanned by the $x_i$ ($i\ne k_0$), $x_{k_0}/\bar\pi_N+z/N$ and $z$;
$h$ is integral on $\Lambda_0$ (its Gram matrix in this basis has entries in $\mathcal O_E$; for the middle block see the proof of
Proposition~\ref{p5:B3a:prop:nu}). Every $h_c\in\Hb(\mathbb A_f)$ acts on $X_0\otimes\mathbb A_f$ only, so
$h_c\Lambda_0=\bigoplus\Ohat e_a\oplus\bigoplus\Ohat e^*_a\oplus h_c\Lambda_{\mathrm{mid}}$ and $L_c=h_c\Lambda_{\mathrm{mid}}\cap
(X_0\otimes\mathbb A_f)$; $h$ is integral on $h_c\Lambda_0$ and on $L_c$. A vector or matrix is \emph{rational} if its entries lie in
$E$; a rational vector \emph{lies in} an $\Ohat$-lattice if its image in the adelic space does. For $x\in E^\varrho$ put
$e\,x=\sum_ax_ae_a\in A$, $e^*x=\sum_ax_ae^*_a$. $\epsilon_a$ is the $a$-th standard basis vector of $E^n$, $Z_A$ is the matrix of the
first $\varrho$ rows of a matrix $Z\in M_n(E)$, and $X^*$ is the conjugate transpose. For $0\ne d\in\mathcal O_E$,
$[\Ohat:d\Ohat]=[\mathcal O_E:d\mathcal O_E]=|N_{E/\Q}d|=\prod_{v\in\Phi}|\Phi_v d|^2$ ($E$ has the $2f$ embeddings $\Phi_v,\bar\Phi_v$).
Moves are the elements of $\sfU^0_c=\sfU^0_c(M)$ (\S\ref{p5:B3a:ss:measures}).

\smallskip\noindent\emph{Step 0: coordinates of frames.} Let $\gamma\in G(E^+)$. Since $h(e_{a'},e^*_{a''})=\delta_{a'a''}$, $h(z,z)=-N$ and
$X_0\perp A,A^*,z$, the definition $Z(\gamma)_{a'a}=h(f_{a'},\gamma f_a)$ gives, for $1\le a\le n$,
\begin{equation}\label{p5:gf:FR:framecoords}
\gamma f_a=e\,Q(\gamma)_{\cdot a}+e^*Z_A(\gamma)_{\cdot a}+F_a(\gamma)-N^{-1}Z(\gamma)_{na}\,z ,
\end{equation}
with a unique rational matrix $Q(\gamma)\in M_{\varrho\times n}(E)$ (the \emph{isotropic part}) and unique $F_a(\gamma)\in X_0$; we write
$F(\gamma)=(F_1(\gamma),\dots,F_n(\gamma))$ (the \emph{part in $X_0$}). The frame $\gamma f$ is determined by $(Z,Q,F)$. Now let
$\gamma\in\pVcrX(c,s,c')$ for some $s,c'$. As $h_{c'}$ fixes every $f_a$ and $k_\gamma=h_c^{-1}\gamma h_{c'}\in K$ preserves $\Lambda_0\ni f_a$,
$\gamma f_a=h_ck_\gamma f_a\in h_c\Lambda_0$. Hence: (0a) $Q(\gamma)$ and $Z(\gamma)$ have entries in $E\cap\Ohat=\mathcal O_E$ (the
$e$- and $e^*$-coordinates of vectors of $h_c\Lambda_0$ are in $\Ohat$, and $Z_{na}=h(z,\gamma f_a)$ with $z,\gamma f_a\in h_c\Lambda_0$). (0b) If
$\gamma'\in\pVcrX(c,s',c'')$ and $Z(\gamma')=Z(\gamma)$, then $\gamma'f_a-\gamma f_a=e(Q(\gamma')-Q(\gamma))_{\cdot a}+(F_a(\gamma')-F_a(\gamma))$ lies in
$h_c\Lambda_0$, so its component in $(X_0\oplus Ez)\otimes\mathbb A_f$, which is $F_a(\gamma')-F_a(\gamma)$, lies in $h_c\Lambda_{\mathrm{mid}}\cap
X_0=L_c$, for every $a$.

\begin{lemma}[\NumberTag{LIN}\enspace moves]\label{p5:gf:FR:moves}
Let $\eta_1,\dots,\eta_\varrho$ be rational vectors of $X_0$ that lie in $L_c$, and $\sigma\in M_\varrho(\mathcal O_E)$ with $\sigma^*=-\sigma$.
There is $u\in\sfU^0_c$ such that for every $\gamma\in G(E^+)$: $Z(u\gamma)=Z(\gamma)$,
$F_a(u\gamma)=F_a(\gamma)-M\sum_{a'\le\varrho}Z(\gamma)_{a'a}\eta_{a'}$ for all $a$, and, if all $\eta_{a'}=0$,
$Q(u\gamma)=Q(\gamma)+M\sigma Z_A(\gamma)$. Moreover, for every $u\in\sfU^0_c$: if $\gamma\in\pVcrX(c,s,c')$ then $u\gamma\in\pVcrX(c,s,c')$,
and if $\gamma$ has cell rank $q$, so has $u\gamma$.
\end{lemma}
\begin{proof}
By Part~II, Lemma~\xref{lem:field2}(a), $E$ contains a primitive sixth root of unity $\omega$. Every embedding of the CM field $E$
commutes with complex conjugation and maps $\omega$ to the unit circle, so $\bar\omega=\omega^{-1}$, and $\omega+\bar\omega=1$ because
$\omega^2-\omega+1=0$. Let $G_{a'a''}=h(\eta_{a'},\eta_{a''})$, $D=M\sigma-M^2\omega G\in M_\varrho(E)$, and for $w\in Y_0$
\[
Tw=M\sum_{a'}h(\eta_{a'},w)\,e_{a'}-M\sum_{a'}h(e_{a'},w)\,\eta_{a'}+\sum_{a',a''}D_{a'a''}\,h(e_{a''},w)\,e_{a'},\qquad u=1+T .
\]
(These are the unitary analogues of Eichler's transformations \cite{Eichler1952}, here taken along $A$;
nothing below rests on that source: we verify the needed properties directly, with the integrality at level $M$ that we need.)
\emph{Isometry.} Using $h(e_{a'},e_{a''})=0=h(e_{a'},\eta_{a''})$ and the conjugate-linearity of $h$ in the first variable, the terms of
order $M$ in $h(Tw,w')+h(w,Tw')$ cancel in pairs, and
\[
h(Tw,w')+h(w,Tw')+h(Tw,Tw')=\sum_{a',a''}h(w,e_{a'})h(e_{a''},w')\bigl(D+D^*+M^2G\bigr)_{a'a''}=0 ,
\]
since $D+D^*=M(\sigma+\sigma^*)-M^2(\omega+\bar\omega)G=-M^2G$ ($G$ is hermitian). So $u$ preserves $h$. \emph{Unipotence.} $Te_{a'}=0$,
$Tz=0$, $T$ maps $Y_0$ into $A+X_0$ and $X_0$ into $A$; so $T^3=0$, $u^{-1}=1-T+T^2$, and $u\in G(E^+)$. \emph{$u\in\sfU$, fixing the
frame.} $u$ fixes $A$ and $z$ pointwise; for $w\in A^\perp$, $Tw=M\sum h(\eta_{a'},w)e_{a'}\in A$, so $u$ acts trivially on $A^\perp/A$.
Hence $u$ stabilises the flag $\langle e_1\rangle\subset\dots\subset A$ with trivial action on its graded pieces and on $A^\perp/A$,
i.e.\ $u\in\sfU(E^+)$, and $u$ fixes every frame vector. \emph{Level.} Put $X'=h_c^{-1}Th_c$. As $h_c$ fixes $e_{a'}$, for $w\in\Lambda_0$
\[
X'w=M\sum_{a'}h(h_c^{-1}\eta_{a'},w)e_{a'}-M\sum_{a'}h(e_{a'},w)\,h_c^{-1}\eta_{a'}+\sum_{a',a''}D_{a'a''}h(e_{a''},w)e_{a'} .
\]
Here $h_c^{-1}\eta_{a'}\in\Lambda_0$ (as $\eta_{a'}\in L_c\subset h_c\Lambda_0$), $h$ is integral on $\Lambda_0$, and $D$ has entries in $M\Ohat$ (as
$G_{a'a''}\in\Ohat$, $L_c$ being integral). So $X'\Lambda_0\subset M\Lambda_0$, $X'^3=0$, and $k=h_c^{-1}uh_c=1+X'$ has the inverse
$1-X'+X'^2$, which also preserves $\Lambda_0$. Thus $k\in K$ and $k\equiv1$ modulo $M\Lambda_0$, hence modulo every chosen place: $k\in K(M)$,
and $u\in\sfU^0_c$. \emph{Effect on frames.} $u$ fixes $f$, so $Z(u\gamma)_{a'a}=h(u^{-1}f_{a'},\gamma f_a)=Z(\gamma)_{a'a}$. By
\eqref{p5:gf:FR:framecoords}, $h(e_{a'},\gamma f_a)=Z(\gamma)_{a'a}$ and $h(\eta_{a'},\gamma f_a)=h(\eta_{a'},F_a(\gamma))$, so
\[
u\gamma f_a=\gamma f_a+M\sum_{a'}h(\eta_{a'},F_a(\gamma))e_{a'}-M\sum_{a'}Z(\gamma)_{a'a}\eta_{a'}+e\,(DZ_A(\gamma))_{\cdot a},
\]
whose $X_0$-component is as claimed, while the $e^*$- and $z$-components do not change; for $\eta=0$ the $e$-coordinates change by
$M\sigma Z_A(\gamma)$. \emph{Last assertions.} $h_c^{-1}u\gamma h_{c'}=k\,k_\gamma\in K(M)K=K$ has the reduction of $k_\gamma$, as $K(M)$ is the
kernel of $K\to\sfG$; and cell ranks are constant on double cosets $\sfU(E^+)\gamma\sfU(E^+)$ (Lemma~\ref{p5:B3d:lem:cellrank}).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace frames determine the counted terms]\label{p5:gf:FR:frameinj}
Let $\mathcal S$ be the set of pairs counted in the proposition. If $(c',\gamma),(c'',\gamma')\in\mathcal S$ and $u,u'\in\sfU^0_c$ satisfy
$u\gamma f_a=u'\gamma'f_a$ for all $a$, then $(c',\gamma)=(c'',\gamma')$.
\end{lemma}
\begin{proof}
Let $\gamma\in\pVcrX(c,s,c')$ and $\gamma'\in\pVcrX(c,s',c'')$, where $s,s'$ have the label $t$. By Lemma~\ref{p5:gf:FR:moves},
$\gamma_1=u\gamma\in\pVcrX(c,s,c')$ and $\gamma'_1=u'\gamma'\in\pVcrX(c,s',c'')$. Then $g=\gamma_1^{-1}\gamma'_1$ fixes every frame vector, and
$h_{c'}^{-1}gh_{c''}=k_{\gamma_1}^{-1}k_{\gamma'_1}\in K$ has the reduction $s^{-1}s'$: $g\in\pVcrX(c',s^{-1}s',c'')$.
\emph{$g\in\Rb(E^+)$.} $g$ fixes $A$ pointwise, hence preserves $A^\perp$ and induces an isometry $\bar g$ of $A^\perp/A=X_0\perp Ez$ fixing
$z$; so $\bar g$ preserves $X_0$ and $\bar g|_{X_0}=:\eta\in\Hb(E^+)$ (extended by the identity on $A,A^*,z$). Then $\eta^{-1}g$ fixes $A$
pointwise and acts trivially on $A^\perp/A$, so $\eta^{-1}g\in\sfU(E^+)$ and $g\in\Hb(E^+)\sfU(E^+)=\Rb(E^+)$.
\emph{Equal blocks.} By Lemma~\ref{p5:B3b:lem:besselterms}(a), $s^{-1}s'\in\Rbar$. So $s\Rbar=s'\Rbar$; the two elements have the same coset
representative $s_0$ and the same label $t$, hence $s=s_0t=s'$. Then $g\in\Rb(E^+)\cap\pVcrX(c',1,c'')$, and
Lemma~\ref{p5:B3b:lem:besselterms}(b) gives $c'=c''$ and $g\in\sfU_{c'}(M)$; as $g$ fixes the frame, $g\in\sfU^0_{c'}$.
\emph{Conclusion.} $\gamma'=u'^{-1}u\,\gamma\,g\in\sfU^0_c\gamma\sfU^0_{c'}$. Both $\gamma$ and $\gamma'$ are the chosen representative of
this double coset, so $\gamma=\gamma'$.
\end{proof}

By Lemma~\ref{p5:gf:FR:frameinj}, $|\mathcal S|$ is at most the number of orbits $\{u\gamma f:\ u\in\sfU^0_c\}$, $(c',\gamma)\in\mathcal S$. We bound
this number by sorting $\mathcal S$ into classes ("colours") such that the frames in one class lie in one orbit; then
$|\mathcal S|$ is at most the number of classes. All counts of algebraic integers rest on the following packing bound.

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace packing]\label{p5:gf:FR:packing}
Let $R\ge0$ and $m\ge1$. The number of $x\in\mathcal O_E^m$ with $|\Phi_v(x_i)|\le R$ for all $v\in\Phi$ and all $i$ is at most
$(2R+1)^{2fm}$.
\end{lemma}
\begin{proof}
If $x\ne x'$, some $x_i-x'_i$ is a nonzero algebraic integer, so $\prod_v|\Phi_v(x_i-x'_i)|^2=|N_{E/\Q}(x_i-x'_i)|\ge1$, and
$|\Phi_v(x_i-x'_i)|\ge1$ for some $v$. Hence the open polydiscs of radius $\frac12$ in $\C^{\Phi\times m}$ centred at the points
$(\Phi_v(x_i))_{v,i}$ are disjoint; they lie in the polydisc of radius $R+\frac12$ about $0$. Comparing volumes,
the number of points is at most $((R+\frac12)/\frac12)^{2fm}$.
\end{proof}

\smallskip\noindent\emph{Step 1: cell rank and products.} Sort $\mathcal S$ by the cell rank $q\in\{0,\dots,n\}$ of $\gamma$ ($n+1\le b\le b^f$
classes, by (F1), (F2)) and by $Z(\gamma)$. By (0a) and Lemma~\ref{p5:gf:nearframe}(b), $Z(\gamma)\in M_n(\mathcal O_E)$ with
$|\Phi_v(Z_{a'a})|\le b^{134n}$; by Lemma~\ref{p5:gf:FR:packing} with $m=n^2$ there are at most $(2b^{134n}+1)^{2fn^2}\le b^{270n^3f}$
matrices. Fix $q$ and $Z$, let $\mathcal S_{q,Z}$ be the corresponding class, $\delta=\delta_q(Z)\ne0$ (cell rank), and let
$\widetilde Z\in M_n(\mathcal O_E)$ be $Z$ with its rows $q+1,\dots,n$ replaced by $\epsilon_{q+1}^{\mathsf T},\dots,\epsilon_n^{\mathsf T}$; it is
block upper triangular, so $\det\widetilde Z=\delta$. Put $\tilde y_a=\operatorname{adj}(\widetilde Z)\epsilon_a\in\mathcal O_E^n$,
$d=M\delta$, $d'=M\delta\bar\delta$. By Lemma~\ref{p5:gf:nearframe}(b) and $M\le b^{22}$ (F3),
\begin{equation}\label{p5:gf:FR:moduli}
\begin{aligned}
[\Ohat:d\Ohat]&=M^{2f}\textstyle\prod_v|\Phi_v\delta|^2\le b^{(44+270n^2)f}\le b^{2n^3f},\\
[\mathcal O_E:d'\mathcal O_E]&=M^{2f}\textstyle\prod_v|\Phi_v\delta|^4\le b^{(44+540n^2)f}\le b^{2n^3f}.
\end{aligned}
\end{equation}

\begin{lemma}[\NumberTag{LIN}\enspace common vectors]\label{p5:gf:FR:common}
Let $\gamma\in G(E^+)$ have cell rank $q$ and $Z(\gamma)=Z$.
\textup{(i)} For $q<a\le n$, $\gamma f\tilde y_a=\sum_b(\tilde y_a)_b\gamma f_b$ lies in $A+Ez$: $\sum_bF_b(\gamma)(\tilde y_a)_b=0$, and
$\gamma f\tilde y_a=e\,Q(\gamma)\tilde y_a+\lambda z$ with $\lambda$ determined by $Z$. For every $u\in\sfU^0_c$, $Q(u\gamma)\tilde y_a=Q(\gamma)\tilde y_a$.
\textup{(ii)} If $q=n$, then $x=\delta^{-1}\sum_bF_b(\gamma)(\tilde y_n)_b\in X_0$ satisfies $\Phi_v(h(x,x))\le1/N$ for every $v\in\Phi$.
\end{lemma}
\begin{proof}
(i) Here $q\le\varrho$. By the cell rank, for one $\zeta$ with $\zeta\bar\zeta=1$ and every $a'\in\{q+1,\dots,n\}$ there are rational
$x^{(a')},y^{(a')}$ supported in $\{1,\dots,a'\}$ with $y^{(a')}_{a'}=1$ and $fx^{(a')}=\gamma fy^{(a')}$. Choosing $c_a=1$ and then
$c_{a-1},\dots,c_{q+1}\in E$ successively, $y=\sum_{a'=q+1}^ac_{a'}y^{(a')}$ has $y_b=\delta_{ab}$ for all $b>q$, and $\gamma fy=fx$ with
$x=\sum c_{a'}x^{(a')}$. For $b\le q\le\varrho$, $(Zy)_b=h(e_b,fx)=0$, since $e_b$ is orthogonal to $A$ and to $z$. Hence $\widetilde Zy=\epsilon_a$,
so $\tilde y_a=\delta y$ and $\gamma f\tilde y_a=\delta fx\in A+Ez$. By \eqref{p5:gf:FR:framecoords} its $X_0$-component is
$\sum_bF_b(\gamma)(\tilde y_a)_b$, which therefore vanishes, its $e$-coordinates are $Q(\gamma)\tilde y_a$, and its $z$-coordinate is
$-N^{-1}(Z\tilde y_a)_n$. Finally $u\in\sfU^0_c$ fixes $A+Ez$ pointwise, so $u\gamma f\tilde y_a=\gamma f\tilde y_a$, and their $e$-coordinates
agree.
(ii) Now $\widetilde Z=Z$ and $y=\delta^{-1}\tilde y_n$ satisfies $Zy=\epsilon_n$. So $t=\gamma fy$ has $h(e_b,t)=0$ ($b\le\varrho$) and
$h(z,t)=1$: $t=a_0+x-N^{-1}z$ with $a_0\in A$, where $x$ is as in the statement. Hence $h(t,t)=h(x,x)-N^{-1}$, while
$h(t,t)=h(fy,fy)=-N y_n\bar y_n$ ($A$ is isotropic and orthogonal to $z$). So $\Phi_v(h(x,x))=N^{-1}-N|\Phi_v(y_n)|^2\le N^{-1}$.
\end{proof}

The \emph{shared vectors} of a term $\gamma$ over a block $(c,s,c')$ with cell rank $q$ and $Z(\gamma)=Z$ are $\operatorname{sh}(\gamma)=(Q(\gamma)\tilde y_a)_{q<a\le n}\in\mathcal
O_E^{\varrho\times(n-q)}$ (integral by (0a)); by Lemma~\ref{p5:gf:FR:common}(i) they do not change under moves.

\begin{lemma}[\NumberTag{LIN}\enspace shared vectors of near terms]\label{p5:gf:FR:sharedbound}
If $\gamma\in\mathcal S_{q,Z}$, then $|\Phi_v(\operatorname{sh}(\gamma)_{a'a})|\le b^{178n^2}$ for all $v,a',a$. Hence the shared vectors of
the elements of $\mathcal S_{q,Z}$ take at most $(2b^{178n^2}+1)^{2f\varrho n}\le b^{358n^4f}$ values.
\end{lemma}
\begin{proof}
We use the coordinates of Remark~\ref{p5:gf:frameconv}: at $v\in\Phi$ a vector $w$ has the coordinate vector
$c_v(w)\in\C^r$, $c_v(\gamma w)=\gamma_vc_v(w)$, $c_v(f_a)=s_a^{-1}\varepsilon_{p(a)}$ with real scales $s_a=s_v(f_a)$ and distinct
positions $p(a)$, and $|s_a/s_b|\le b^{23\varrho}$ by the formula for the scales given there and (F4). (Here $a$ runs over $1,\dots,n$; the
scale formula of the remark is written in Part~III's numbering $0,\dots,\varrho$, which shifts the index by one and does not change the
ratio bound.) \emph{Independence at a boxed point.} Let $y\in G_1$ with
$\pVcrell(y)\le b^{6n+2}$ and $\|y^{-1}\varepsilon_{p(a)}\|\le b^{37n}$ for all $a$. We claim $|\mu_a|\le b^{44n^2}\|y^{-1}\nu\|$ for every
$\mu\in\C^n$ and $\nu=\sum_a\mu_a\varepsilon_{p(a)}$. Since $\pVcrell(y)=\inf_r(\|ry\|+1)$ is an infimum (Definition~\ref{p5:B2a:def:length}), there is $r\in\Rb(E^+_v)$ with $\|ry\|_{\mathrm{op}}<\pVcrell(y)$; write $r=\theta w$
with $\theta\in\Hb(E^+_v)$, $w\in\sfU(E^+_v)$. In the coordinates $\theta$ acts by a unitary matrix on the $k$ coordinates of $X_0$ (orthonormal and
not rescaled) and trivially on the others, so $\|wy\|_{\mathrm{op}}=\|ry\|_{\mathrm{op}}\le b^{6n+2}$. As $w$ maps $f_a$ into
$f_a+\langle f_1,\dots,f_{a-1}\rangle$ (as in the proof of Lemma~\ref{p5:B3d:lem:invariance}), $w\varepsilon_{p(a)}=\sum_{a'}T_{a'a}\varepsilon_{p(a')}$ with $T$ upper
unitriangular and $|T_{a'a}|\le\|wy\|\,\|y^{-1}\varepsilon_{p(a)}\|\le B:=b^{43n+2}$. Also $|(T\mu)_a|\le\|w\nu\|\le b^{6n+2}\|y^{-1}\nu\|=:\varepsilon$.
Since $\mu_a=(T\mu)_a-\sum_{a''>a}T_{aa''}\mu_{a''}$, downward induction gives $|\mu_a|\le(1+B)^{n-a}\varepsilon$, and
$(2B)^{n-1}b^{6n+2}\le b^{44n(n-1)+6n+2}\le b^{44n^2}$.
\emph{The bound.} Let $q<a\le n$ and $\gamma f\tilde y_a=f\tilde x$ (Lemma~\ref{p5:gf:FR:common}(i)), so $\operatorname{sh}(\gamma)_{\cdot a}=(\tilde
x_1,\dots,\tilde x_\varrho)$. Let $y\in G_\infty$ be boxed with $\gamma^{-1}y$ boxed. By Lemma~\ref{p5:gf:nearframe}(d) (and as boxed points have
$\pVcrell(y_v)\le b^{6n+2}$), $y_v$ and $(\gamma^{-1}y)_v$ satisfy the hypotheses of the claim. Apply it with
$\mu_{a'}=\Phi_v(\tilde x_{a'})/s_{a'}$, i.e.\ $\nu=c_v(f\tilde x)$:
\[
y_v^{-1}\nu=y_v^{-1}\gamma_v\,c_v(f\tilde y_a)=(\gamma^{-1}y)_v^{-1}\sum_b\Phi_v((\tilde y_a)_b)\,s_b^{-1}\varepsilon_{p(b)},
\qquad\|y_v^{-1}\nu\|\le b^{37n}\sum_b|\Phi_v((\tilde y_a)_b)|\,|s_b|^{-1}.
\]
The entries of $\tilde y_a$ are minors of order $n-1$ of $\widetilde Z$, whose entries have $|\Phi_v(\cdot)|\le b^{134n}$, so
$|\Phi_v((\tilde y_a)_b)|\le(n-1)!\,b^{134n(n-1)}\le b^{n+134n^2-134n}$ ($n\le b$). Hence
$|\Phi_v(\tilde x_{a'})|=|s_{a'}||\mu_{a'}|\le b^{44n^2}b^{37n}\,n\,b^{23\varrho}\,b^{n+134n^2-134n}\le b^{178n^2}$. The count follows from
Lemma~\ref{p5:gf:FR:packing} with $m\le\varrho n\le n^2$ and $2b^{178n^2}+1\le b^{179n^2}$.
\end{proof}

\smallskip\noindent\emph{Step 2 (first round): lifts of $L$.} Let $x_1,\dots,x_j$ be an $E$-basis of $V$ and $a\in GL_j(\mathbb A_f)$ with
$L=xa\,\Ohat^j$; the columns $B_i$ of $xa$ form an $\Ohat$-basis of $L$, and $\mathcal G=(h(B_i,B_{i'}))_{i,i'}=(xa)^*(xa)$ (the basis of
$X_0$ is orthonormal) lies in $M_j(\Ohat)$ ($L\subset L_c$) and is invertible. For a term $\gamma$ put $\Pi(\gamma)=(h(F_b(\gamma),x_i))_{b,i}\in
M_{n\times j}(E)$. (If $j=0$ this step is empty.)

\emph{(a) A rational lift.} Let $\gamma\in\mathcal S_{q,Z}$. We claim there is $\beta\in M_{\varrho\times j}(E)$ with $\beta a\in
M_{\varrho\times j}(\Ohat)$ and $\Pi(\gamma)=MZ_A^*\beta$. By the definition of $L_\gamma$, for each $i$ some vector of
$h_c^{-1}B_i+M(\Lambda_0\cap A)$ is orthogonal to $k_\gamma f=h_c^{-1}\gamma f$, i.e.\ (as $h_c$ is an isometry fixing $A$) some
$\alpha^{(i)}\in\Ohat^\varrho$ has $h(B_i+M\,e\,\alpha^{(i)},\gamma f_b)=0$ for all $b$. By \eqref{p5:gf:FR:framecoords} this reads
$h(B_i,F_b)=-M\sum_{a'}\overline{\alpha^{(i)}_{a'}}Z_{a'b}$; conjugating, and with $\mathcal A=-(\alpha^{(1)},\dots,\alpha^{(j)})\in
M_{\varrho\times j}(\Ohat)$, $\Pi(\gamma)a=MZ_A^*\mathcal A$. So the linear system $MZ_A^*X=\Pi(\gamma)$ (unknown $X\in M_{\varrho\times j}$)
has the adelic solution $\mathcal Aa^{-1}$. It has a rational solution $\beta_0$: otherwise some row vector $\phi$ over $E$ has
$\phi Z_A^*=0$ and $\phi\Pi(\gamma)\ne0$, which contradicts $\phi\Pi(\gamma)=\phi MZ_A^*\mathcal Aa^{-1}=0$. The adelic solutions are
$\beta_0+\sum_m\kappa_m\otimes t_m$ with $(\kappa_m)$ an $E$-basis of the rational kernel and $t_m\in\mathbb A_f$, and $E$ is dense in
$\mathbb A_{E,f}$ (every $t\in\mathbb A_{E,f}$ has $mt\in\Ohat$ for some integer $m\ge1$, and $\mathcal O_E$ is dense in its completion
$\Ohat$). So rational solutions are dense among the adelic ones; as $\{X:\ Xa\in M_{\varrho\times j}(\Ohat)\}$ is open and contains
$\mathcal Aa^{-1}$, it contains a rational solution $\beta$.

\emph{(b) Sorting.} For each $\gamma\in\mathcal S_{q,Z}$ fix such a $\beta=\beta(\gamma)$, and colour $\gamma$ by the classes of the $\varrho$
rows of $\beta a$ in $\Ohat^j/\Ohat^j\mathcal G$. By the elementary divisor theorem over each $\mathcal O_{E,w}$ (only finitely many $w$
divide $\det\mathcal G$), $[\Ohat^j:\Ohat^j\mathcal G]=[\Ohat:\det(\mathcal G)\Ohat]=\pVcrdisc(L)^2$, so there are at most
$\pVcrdisc(L)^{2\varrho}\le b^{2\varrho n^3f}$ colours.

\emph{(c) Moving.} Let $\gamma,\gamma_1$ have the same colour, with lifts $\beta,\beta_1$: $(\beta-\beta_1)a=R\mathcal G$ with $R\in
M_{\varrho\times j}(\Ohat)$. Since $h$ is definite on $V$, there are unique rational $\eta_{a'}\in V$ with $h(\eta_{a'},x_i)=(\beta-\beta_1)_{a'i}$.
The vector $\eta'_{a'}=\sum_{i'}\overline{R_{a'i'}}B_{i'}\in L$ satisfies $h(\eta'_{a'},B_i)=(R\mathcal G)_{a'i}=((\beta-\beta_1)a)_{a'i}=h(\eta_{a'},B_i)$
for all $i$; as $h$ is nondegenerate on $V\otimes\mathbb A_f$, $\eta_{a'}=\eta'_{a'}\in L\subset L_c$. Let $u$ be the move of
Lemma~\ref{p5:gf:FR:moves} for $(\eta,0)$. Then $\Pi(u\gamma)_{bi}=\Pi(\gamma)_{bi}-M\sum_{a'}\overline{Z_{a'b}}h(\eta_{a'},x_i)$, i.e.\
$\Pi(u\gamma)=MZ_A^*(\beta-(\beta-\beta_1))=\Pi(\gamma_1)$. So in one colour class $\mathcal D$, with a fixed $\gamma_1\in\mathcal D$, every
$\gamma$ has a move $u_\gamma$ with $\Pi(u_\gamma\gamma)=\Pi(\gamma_1)$; and $u_\gamma\gamma\in\pVcrX(c,s,c')$ has cell rank $q$ and $Z(u_\gamma\gamma)=Z$
(Lemma~\ref{p5:gf:FR:moves}).

\smallskip\noindent\emph{Step 3 (second round): the part in $X_0$.} Let $\mathcal D$ be a colour class of Step~2 and $\tilde\gamma=u_\gamma\gamma$
($\gamma\in\mathcal D$). By (0b) and $\Pi(\tilde\gamma)=\Pi(\tilde\gamma_1)$, every $F_b(\tilde\gamma)-F_b(\tilde\gamma_1)$ is a rational vector of $L_c$
orthogonal to $V$, so it lies in $L_c^\perp=L_c\cap(V^\perp\otimes\mathbb A_f)$, $V^\perp$ the orthogonal of $V$ in $X_0$ (dimension $l$). $L_c^\perp$ is
locally free of rank $l$, so $[L_c^\perp:dL_c^\perp]=[\Ohat:d\Ohat]^l$. Colour $\gamma\in\mathcal D$ by the classes of $F_b(\tilde\gamma)-F_b(\tilde\gamma_1)$
in $L_c^\perp/dL_c^\perp$, $b\le n$: at most $[\Ohat:d\Ohat]^{ln}\le b^{2ln^4f}$ colours by \eqref{p5:gf:FR:moduli}. Within one colour,
$F_b(\tilde\gamma')-F_b(\tilde\gamma)\in dL_c^\perp\subset dL_c$ for all $b$, and the next lemma gives a move $u$ with $F(u\tilde\gamma)=F(\tilde\gamma')$.

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace congruent parts in $X_0$]\label{p5:gf:FR:xpart}
Let $\gamma\in\pVcrX(c,s,c')$ and $\gamma'\in\pVcrX(c,s',c'')$ have cell rank $q$ and $Z(\gamma)=Z(\gamma')=Z$, and let $F_b(\gamma')-F_b(\gamma)\in dL_c$
for all $b$. Then $F(u\gamma)=F(\gamma')$ for some $u\in\sfU^0_c$.
\end{lemma}
\begin{proof}
Let $\Delta_b=F_b(\gamma')-F_b(\gamma)$ and $\eta'_a=d^{-1}\sum_b\Delta_b\operatorname{adj}(\widetilde Z)_{ba}=d^{-1}\sum_b\Delta_b(\tilde y_a)_b$. As
$\operatorname{adj}(\widetilde Z)$ is integral, $\eta'_a$ is a rational vector of $L_c$, and $\sum_b\Delta_b(\widetilde Z^{-1})_{ba}=M\eta'_a$. If $a>q$,
then $\eta'_a=0$ by Lemma~\ref{p5:gf:FR:common}(i) applied to $\gamma$ and $\gamma'$. If $q=n$ and $a=n$: by Lemma~\ref{p5:gf:FR:common}(ii),
$M\eta'_n=x'-x$ with $\Phi_v(h(x,x)),\Phi_v(h(x',x'))\le1/N$, so $\Phi_v(h(M\eta'_n,M\eta'_n))\le4/N<1$ ($N\ge5$, (F3)) for every $v$. But
$h(M\eta'_n,M\eta'_n)$ is a totally nonnegative algebraic integer of $E^+$ ($L_c$ is integral), so its norm to $\Q$ is an integer in
$[0,1)$; it is $0$, and $\eta'_n=0$ as $h$ is definite on $X_0$. Therefore, with $\eta_{a'}=\eta'_{a'}$ for $a'\le\min(q,\varrho)$ and
$\eta_{a'}=0$ otherwise, and using that the rows $a'\le q$ of $\widetilde Z$ are those of $Z$,
\[
\Delta_b=\sum_a M\eta'_a\widetilde Z_{ab}=M\sum_{a'\le\varrho}\eta_{a'}Z_{a'b}\qquad(1\le b\le n).
\]
The move of Lemma~\ref{p5:gf:FR:moves} for $(-\eta,0)$ gives $F_b(u\gamma)=F_b(\gamma)+\Delta_b=F_b(\gamma')$.
\end{proof}

\smallskip\noindent\emph{Step 4 (third round): the isotropic part.} Let $\mathcal D'$ be a colour class of Step~3. After the moves of
Steps~2 and~3, its elements give terms $\hat\gamma=u'_\gamma\gamma$ ($u'_\gamma\in\sfU^0_c$) over blocks $(c,s,c')$, of cell rank $q$, with
$Z(\hat\gamma)=Z$ and one common part $F(\hat\gamma)$; their frames can differ only in $Q(\hat\gamma)\in M_{\varrho\times n}(\mathcal O_E)$ (by
\eqref{p5:gf:FR:framecoords}), and $\operatorname{sh}(\hat\gamma)=\operatorname{sh}(\gamma)$. Colour $\gamma\in\mathcal D'$ by $\operatorname{sh}(\gamma)$
and by $Q(\hat\gamma)$ modulo $d'$: by Lemma~\ref{p5:gf:FR:sharedbound} and \eqref{p5:gf:FR:moduli}, at most
$b^{358n^4f}[\mathcal O_E:d'\mathcal O_E]^{\varrho n}\le b^{(358n^4+2\varrho n^4)f}$ colours. By the next lemma, all frames $\hat\gamma f$ of one
colour lie in one orbit of $\sfU^0_c$, hence so do the frames $\gamma f$.

\begin{lemma}[\NumberTag{LIN}\enspace congruent isotropic parts]\label{p5:gf:FR:isopart}
Let $\gamma,\gamma'\in G(E^+)$ have cell rank $q$, $Z(\gamma)=Z(\gamma')=Z$, $F(\gamma)=F(\gamma')$, $Q(\gamma')\tilde y_a=Q(\gamma)\tilde y_a$ for
$q<a\le n$, and $Q(\gamma')-Q(\gamma)=d'X$ with $X\in M_{\varrho\times n}(\mathcal O_E)$. Then $u\gamma f=\gamma'f$ for some $u\in\sfU^0_c$.
\end{lemma}
\begin{proof}
Put $P=Z_A$ and $\alpha=$ the first $\varrho$ columns of $\operatorname{adj}(\widetilde Z)$. \emph{Skewness.} By
\eqref{p5:gf:FR:framecoords}, $\gamma'f_b=\gamma f_b+e(d'X)_{\cdot b}$. Expanding $h(\gamma'f_{b'},\gamma'f_b)=h(f_{b'},f_b)=h(\gamma f_{b'},\gamma
f_b)$, with $h(\gamma f_{b'},e_{a'})=\overline{Z_{a'b'}}$ and $A$ isotropic, gives $P^*(d'X)+(d'X)^*P=0$; as $\bar d'=d'\ne0$,
$P^*X=-X^*P$. \emph{The identity $X\alpha P=\delta X$.} Let $C=X\operatorname{adj}(\widetilde Z)$. For $q<a\le n$ its column $a$ is $d'^{-1}(Q(\gamma')-Q(\gamma))\tilde y_a=0$.
If $q=n$, its column $n$ also vanishes: the rows of $P\operatorname{adj}(Z)$ are rows of $\delta\cdot1_n$ with index $\le\varrho$, so
$P\operatorname{adj}(Z)\epsilon_n=0$, hence $P^*(X\operatorname{adj}(Z)\epsilon_n)=-X^*P\operatorname{adj}(Z)\epsilon_n=0$, and $P^*$ is injective
($Z$ is invertible, so $P$ has rank $\varrho$). Thus only the columns $a\le\min(q,\varrho)$ of $C$ can be nonzero, and they are columns of
$X\alpha$; as the rows $a\le q$ of $\widetilde Z$ are rows of $P$,
\[
\delta X=C\widetilde Z=\sum_{a\le\min(q,\varrho)}C_{\cdot a}Z_{a\cdot}=\sum_{a\le\varrho}(X\alpha)_{\cdot a}P_{a\cdot}=X\alpha P,
\]
because the columns $q<a\le\varrho$ of $X\alpha$ are columns of $C$ and vanish. \emph{The move.} Let
$\sigma=\bar\delta X\alpha-\delta(X\alpha)^*-\alpha^*(P^*X)\alpha\in M_\varrho(\mathcal O_E)$. Using $(P^*X)^*=X^*P=-P^*X$ one finds $\sigma^*=-\sigma$, and
\[
\sigma P=\bar\delta\,X\alpha P-\delta\,\alpha^*X^*P-\alpha^*P^*(X\alpha P)=\delta\bar\delta X-\delta\,\alpha^*(X^*P+P^*X)=\delta\bar\delta X .
\]
The move $u$ of Lemma~\ref{p5:gf:FR:moves} for $(0,\sigma)$ leaves $Z$ and $F$ unchanged and gives $Q(u\gamma)=Q(\gamma)+M\sigma P=Q(\gamma)+d'X=Q(\gamma')$,
so $u\gamma f=\gamma'f$ by \eqref{p5:gf:FR:framecoords}.
\end{proof}

\smallskip\noindent\emph{Step 5: conclusion.} By Lemma~\ref{p5:gf:FR:frameinj} and Steps~1--4, $|\mathcal S|$ is at most the product of the numbers
of colours:
\[
|\mathcal S|\le b^{f}\cdot b^{270n^3f}\cdot b^{2\varrho n^3f}\cdot b^{2ln^4f}\cdot b^{(358n^4+2\varrho n^4)f}\le b^{(3n^5+2ln^4)f}\le b^{2000n^6(l+1)f},
\]
since $1+270n^3+2\varrho n^3+358n^4+2\varrho n^4\le3n^5$ for $n\ge10^8$ (F1), and $\varrho<n$. The hypothesis $l\le n^3$ was not used.
 \end{proof}

\begin{proposition}[\NumberTag{LIN}\enspace lattices of given corank]\label{p5:B3d:prop:corank}
For $j+l=k$,
\(
\sum_{c\in\Cl}\ \sum_{L}\pVcrdisc(L)^{-k}\le\frac{|\Cl|}{N^{kf}}\,\pVcrth^{\,l+1},
\)
the inner sum over the lattices $L\subset L_c$ of rank $j$ (in some subspace) with $\pVcrdisc(L)\le b^{n^3f}$.
\end{proposition}
\begin{proof}
\emph{Idea of the proof.} The lattice $L_c$ is the kernel, modulo $\pi_N$, of one row on a unimodular lattice $h_c\Ohat^k$. Averaging over
the classes replaces this row by a row that runs over all its $[K_0:K']\ge(N^k/b)^f$ possible values, and a given lattice of corank $l$
is killed by at most $N^{fl}$ times an index of them; this produces the factor $N^{-kf}$. What remains is a sum over \emph{all}
lattices of rank $j$ in a unimodular lattice: over the sublattices of finite index of a saturated lattice (a zeta function, bounded
by $2^k$), and over the subspaces $V$ of codimension $l$ (a height zeta function, bounded by Siegel's lemma, which in turn follows
from the adelic form of Minkowski's second theorem due to Bombieri and Vaaler).

\smallskip\noindent\textbf{Attribution.} The two arithmetic inputs are classical. (1) \cite[Theorem~3, p.~18]{BombieriVaaler1983}
proves Minkowski's second theorem over the ad\`eles of a number field: for a product $\mathscr S$ of bounded convex symmetric bodies
at the infinite places and of lattices at the finite places, the successive minima satisfy
$(\lambda_1\cdots\lambda_L)^dV(\mathscr S)\le2^{dL}$; their Siegel's lemma \cite[Theorem~9, p.~27]{BombieriVaaler1983} is
deduced from it. (2) Sums over subspaces weighted by a power of their height go back to W.~M.~Schmidt's work on lattices and
subspaces of bounded height; the equality of the discriminants of a primitive lattice and of
its orthogonal in a unimodular lattice is Jacobi's identity for complementary minors. Our bound of the height zeta function is cruder
than Schmidt's asymptotics and is proved here from Siegel's lemma and a packing argument. \emph{What is changed here:} we need Siegel's lemma for the hermitian orthogonal of a subspace, with
lattice vectors of a unimodular hermitian lattice $u\Ohat^k\cap E^k$ (not of $\mathcal O_E^k$), with the euclidean norm over all
infinite places together, and with the hermitian discriminant $\pVcrdisc$ of \S\ref{p5:B3d:ss:gain} in place of the height $H(A)$ of
\cite{BombieriVaaler1983}. We therefore apply their Theorem~3 directly (not Theorem~9) and do the conversion ourselves
(Lemmas~\ref{p5:gf:CK:dual}--\ref{p5:gf:CK:siegel}); we obtain the constant $(2fl\,\mathrm{rd}_E)^{fl}$.
\emph{Where proved:} Part~III, Lemma~\xref{p5:gf:CK:minkowski}, and Lemmas~\ref{p5:gf:CK:siegel},
\ref{p5:gf:CK:heightzeta} below. The averaging over classes, the count of vanishing rows and the
sublattice zeta bound are elementary and are proved in full.

\smallskip\noindent\textbf{Conventions for this proof.} $X_0=E^k$ with $h(x,y)=x^*y$ (Part~III: $X_0=I_k$), $G_f=\Hb(\mathbb A_f)$ its
finite adelic unitary group, $\Gamma=\Hb(E^+)$ its rational points, $\mathbb A_f=\mathbb A_{E,f}$, $\Ohat=\prod_w\mathcal O_w$ ($w$
over the finite places of $E$), and $x\mapsto\bar x$, $A\mapsto A^*$ the conjugation and the conjugate transpose over $\mathbb A_f$.
For $a\in\mathbb A_f^\times$ let $[a]=\prod_w|a_w|_w^{-1}$ (normalised absolute values, $|\varpi_w|_w=N(w)^{-1}$) be the
\emph{generalised index}: $[a]=[\Ohat:a\Ohat]$ if $a\in\Ohat$, $[ab]=[a][b]$, $[\bar a]=[a]$, $[a]=1$ for $a\in\Ohat^\times$, and
$[e]=|N_{E/\Q}(e)|$ for $e\in E^\times$ (product formula). The index $[\Ohat:\det(\cdot)\Ohat]$ in the definition of $\pVcrdisc$ is
this generalised index; thus for $L=y\,a\,\Ohat^d$ with $y$ an $E$-basis of $V$ and $a\in GL_d(\mathbb A_f)$,
\begin{equation}\label{p5:gf:CK:disc}
\pVcrdisc(L)=[\det a]\,\bigl|N_{E/\Q}\det(y^*y)\bigr|^{1/2}.
\end{equation}
Two facts on $\Ohat$-lattices are used throughout. (i) If $A\in M_d(\Ohat)\cap GL_d(\mathbb A_f)$ then $[\Ohat^d:A\Ohat^d]=[\det A]$
(at each $w$, by the elementary divisor theorem over the discrete valuation ring $\mathcal O_w$). Hence if $L'\subset L$ are lattices
of rank $d$ in $V\otimes\mathbb A_f$, $L=m\Ohat^d$, $L'=mA\Ohat^d$, then $A$ is integral,
$[L:L']=[\det A]$ and, by \eqref{p5:gf:CK:disc}, $\pVcrdisc(L')=[L:L']\,\pVcrdisc(L)$. (ii) If $u\in G_f$, then $\Lambda=u\Ohat^k$ is
\emph{unimodular}: its Gram matrix in the basis of the columns of $u$ is $u^*u=1$; so $h(\Lambda,\Lambda)\subset\Ohat$, and every lattice
$L\subset\Lambda$ of rank $j$ in some $V\otimes\mathbb A_f$ has an integral nonzero Gram determinant, whence $\pVcrdisc(L)\ge1$. For such $L$
the \emph{saturation} $L^{\rm sat}=\Lambda\cap(V\otimes\mathbb A_f)$ is a lattice of rank $j$ (compact, and open as it contains $L$) containing
$L$ with finite index, and it is \emph{primitive}: $\Ohat^k/u^{-1}L^{\rm sat}$ embeds into $\mathbb A_f^k/u^{-1}(V\otimes\mathbb A_f)$, so at
each $w$ it is a finitely generated torsion-free, hence free, $\mathcal O_w$-module. Consequently there is $U\in GL_k(\Ohat)$ whose
first $j$ columns are a basis of $u^{-1}L^{\rm sat}$ (choose it at each $w$; $GL_k(\Ohat)=\prod_wGL_k(\mathcal O_w)$).

\begin{lemma}[\NumberTag{LIN}\enspace orthogonal lattices]\label{p5:gf:CK:dual}
Let $u\in G_f$, $\Lambda=u\Ohat^k$, $V\subset E^k$ a subspace and $V^\perp$ its $h$-orthogonal. Then
$\pVcrdisc(\Lambda\cap(V\otimes\mathbb A_f))=\pVcrdisc(\Lambda\cap(V^\perp\otimes\mathbb A_f))$.
\end{lemma}
\begin{proof}
As $h$ is definite, $E^k=V\oplus V^\perp$, so $(V\otimes\mathbb A_f)^\perp=V^\perp\otimes\mathbb A_f$. Since $u^{-1}$ preserves $h$ and the
discriminant is computed from Gram matrices, we may replace $\Lambda,V\otimes\mathbb A_f,V^\perp\otimes\mathbb A_f$ by $\Ohat^k$,
$W=u^{-1}(V\otimes\mathbb A_f)$, $W^\perp=u^{-1}(V^\perp\otimes\mathbb A_f)$; let $j=\dim V$. Take $U=(m\,|\,m'')\in GL_k(\Ohat)$ with $m$
a basis of $P=\Ohat^k\cap W$ (fact (ii)), and $G=U^*U=\left(\begin{smallmatrix}G_{11}&G_{12}\\G_{21}&G_{22}\end{smallmatrix}\right)$, so
$G_{11}=m^*m$ is the Gram matrix of $P$; it is invertible because $h$ is nondegenerate on $V$. $G$ and $G^{-1}=U^{-1}U^{-*}$ are
integral, so $[\det G]=1$. The columns $n_i$ of $UG^{-1}=U^{-*}$ lie in $\Ohat^k$ and satisfy $h(Ue_{i'},n_i)=\delta_{i'i}$. Let $n''$ be
the last $k-j$ of them. They are orthogonal to $m$, so lie in $P'=\Ohat^k\cap W^\perp$; conversely every $v\in P'$ is
$v=U^{-*}U^*v=\sum_in_i\,h(Ue_i,v)$ with $h(Ue_i,v)\in\Ohat$ and $h(Ue_i,v)=0$ for $i\le j$, so $P'=n''\Ohat^{k-j}$. The Gram matrix of all
the $n_i$ is $G^{-1}U^*UG^{-1}=G^{-1}$, so that of $P'$ is the lower right block $(G^{-1})_{22}$. By the Schur complement,
$(G^{-1})_{22}=(G_{22}-G_{21}G_{11}^{-1}G_{12})^{-1}$ and $\det G=\det G_{11}\det(G_{22}-G_{21}G_{11}^{-1}G_{12})$ (Jacobi's identity), so
$\det(G^{-1})_{22}=\det G_{11}/\det G$ and $[\det(G^{-1})_{22}]=[\det G_{11}]$.
\end{proof}

For $x\in E^k$ let $\|x\|_\infty=\bigl(\sum_v\sum_i|\sigma_v(x_i)|^2\bigr)^{1/2}$, the sum over the $f$ complex places $v$ of $E$ with a chosen
embedding $\sigma_v$ inducing $v$ (the euclidean norm of the image of $x$ in $\prod_v\C^k\cong\R^{2fk}$).

\noindent\emph{Minkowski's second theorem, adelic form} (proved in Part~III, Lemma~\xref{p5:gf:CK:minkowski}, from \cite[Theorem~3, p.~18]{BombieriVaaler1983},
with the conventions above). For $s\ge1$, $a\in GL_s(\mathbb A_f)$, $r_v\in GL_s(\C)$ for each complex place $v$ and $\mathcal M=E^s\cap a\Ohat^s$ there are
$E$-linearly independent $c_1,\dots,c_s\in\mathcal M$ with
$\prod_{i=1}^s\bigl(\sum_v\|r_v^{-1}\sigma_v(c_i)\|^2\bigr)^{f}\le(2fs\,\mathrm{rd}_E)^{fs}\,[\det a]\prod_v|\det r_v|^{-2}$.

\begin{lemma}[\NumberTag{LIN}\enspace Siegel's lemma, hermitian form]\label{p5:gf:CK:siegel}
Let $u\in G_f$, $\Lambda=u\Ohat^k$, and $V\subset E^k$ a subspace of codimension $l\ge1$. There are nonzero $X_1,\dots,X_l\in\Lambda\cap E^k$
with $V=\{x\in E^k:\ h(X_i,x)=0\ (1\le i\le l)\}$ and
$\bigl(\prod_i\|X_i\|_\infty\bigr)^{2f}\le(2fl\,\mathrm{rd}_E)^{fl}\,\pVcrdisc(\Lambda\cap(V\otimes\mathbb A_f))$.
\end{lemma}
\begin{proof}
Let $y\in E^{k\times l}$ be a basis of $V^\perp$ and $a\in GL_l(\mathbb A_f)$ with $\Lambda\cap(V^\perp\otimes\mathbb A_f)=y\,a\,\Ohat^l$. For
$c\in E^l$, $yc\in\Lambda$ iff $yc\in ya\Ohat^l$ iff $c\in a\Ohat^l$; so $\{c:\ yc\in\Lambda\}=\mathcal M=E^l\cap a\Ohat^l$. At each $v$ put
$r_v=\sigma_v(y^*y)^{-1/2}$ (positive definite); then $\sigma_v(y)r_v$ has orthonormal columns, so
$\|\sigma_v(yc)\|=\|r_v^{-1}\sigma_v(c)\|$, and $\prod_v|\det r_v|^{-2}=\prod_v\sigma_v(\det y^*y)=|N_{E/\Q}\det(y^*y)|^{1/2}$ ($\det y^*y$ is a
totally positive element of $E^+$). Part~III, Lemma~\xref{p5:gf:CK:minkowski} (recalled above) with $s=l$ gives independent $c_i\in\mathcal M$; put $X_i=yc_i$. They are
nonzero, lie in $\Lambda\cap E^k$, and span $V^\perp$, whose orthogonal is $V$. By \eqref{p5:gf:CK:disc} the right side of
that lemma is $(2fl\,\mathrm{rd}_E)^{fl}\pVcrdisc(\Lambda\cap(V^\perp\otimes\mathbb A_f))$, which is the claim by
Lemma~\ref{p5:gf:CK:dual}.
\end{proof}

\begin{lemma}[\NumberTag{AN}\,\NumberTag{LIN}\enspace height zeta function of subspaces]\label{p5:gf:CK:heightzeta}
Let $u\in G_f$, $\Lambda=u\Ohat^k$, $0\le l\le k$. Then
$\sum_{V}\pVcrdisc(\Lambda\cap(V\otimes\mathbb A_f))^{-(k+1)}\le(50fl\,\mathrm{rd}_E)^{f(k+1)l}$, the sum over the subspaces $V\subset E^k$ of
codimension $l$ (for $l=0$ the right side is $1$).
\end{lemma}
\begin{proof}
For $l=0$ the only $V$ is $E^k$, and $\pVcrdisc(\Lambda)=1$ (fact (ii)). Let $l\ge1$. \emph{Separation.} If $0\ne x\in\Lambda\cap E^k$ then
$h(x,x)\in\Ohat\cap E^+=\mathcal O_{E^+}$ is totally positive and nonzero, so $\prod_v\sigma_v(h(x,x))=N_{E^+/\Q}h(x,x)\ge1$; as
$\sigma_v(h(x,x))=\|\sigma_v(x)\|^2$, the arithmetic--geometric mean inequality gives $\|x\|_\infty^2\ge f\ge1$. Hence the image of
$\Lambda\cap E^k$ in $\R^{D}$, $D=2fk$, is a set of points at mutual distance $\ge1$, all nonzero ones of norm $\ge1$.
\emph{Packing.} The balls of radius $\frac12$ about these points are disjoint, so a ball of radius $R$ contains at most $(2R+1)^D$ of them.
For $p\ge D+2$, splitting into the shells $2^t\le\|x\|_\infty<2^{t+1}$ ($t\ge0$),
\[
\sum_{0\ne x\in\Lambda\cap E^k}\|x\|_\infty^{-p}\le\sum_{t\ge0}(2^{t+2}+1)^D2^{-tp}\le5^D\sum_{t\ge0}2^{-t(p-D)}\le2\cdot5^D\le5^p .
\]
\emph{Charging.} By Lemma~\ref{p5:gf:CK:siegel}, choose for each $V$ a tuple $(X_1,\dots,X_l)$ of nonzero vectors of $\Lambda\cap E^k$; $V$ is the
orthogonal of the tuple, so $V\mapsto(X_i)$ is injective, and
$\pVcrdisc(\Lambda\cap(V\otimes\mathbb A_f))^{-(k+1)}\le(2fl\,\mathrm{rd}_E)^{fl(k+1)}\prod_i\|X_i\|_\infty^{-2f(k+1)}$. Summing over all
tuples with $p=2f(k+1)=D+2f$,
\[
\sum_V\pVcrdisc(\cdot)^{-(k+1)}\le(2fl\,\mathrm{rd}_E)^{fl(k+1)}\Bigl(\sum_{x\ne0}\|x\|_\infty^{-2f(k+1)}\Bigr)^l\le(2fl\,\mathrm{rd}_E)^{fl(k+1)}5^{2f(k+1)l}
=(50fl\,\mathrm{rd}_E)^{f(k+1)l}.\qedhere
\]
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace sublattices of finite index]\label{p5:gf:CK:sublattices}
Let $P$ be an $\Ohat$-lattice of rank $j\le k$ and $\mu=2\varrho+4$. Then $\sum_{L}[P:L]^{-(j+\mu)}\le2^j$, the sum over the sublattices
$L\subset P$ of finite index.
\end{lemma}
\begin{proof}
\emph{Local count.} Let $\mathcal O$ be a discrete valuation ring with uniformiser $\varpi$ and residue field of $q$ elements, and
$Z_j(\sigma)=\sum_L[\mathcal O^j:L]^{-\sigma}$ over the submodules of finite index. We show $Z_j(\sigma)\le\prod_{i=0}^{j-1}(1-q^{i-\sigma})^{-1}$
for $\sigma>j$. For $j=1$ the submodules are $\varpi^a\mathcal O$ and equality holds. For $j\ge2$ and $L$ of finite index, the last
coordinate maps $L$ onto some $\varpi^a\mathcal O$; let $L'=L\cap(\mathcal O^{j-1}\times0)$, of finite index in $\mathcal O^{j-1}$, and $\ell\in L$
with last coordinate $\varpi^a$. Then $L=L'+\mathcal O\ell$ and $\ell$ is determined by $L$ modulo $L'$, so $L\mapsto(a,L',\ell+L')$ is injective;
for given $(a,L')$ there are at most $[\mathcal O^{j-1}:L']$ classes $\ell+L'$; and $[\mathcal O^j:L]=q^a[\mathcal O^{j-1}:L']$. Hence
$Z_j(\sigma)\le\sum_aq^{-a\sigma}\,Z_{j-1}(\sigma-1)$, and induction gives the bound.
\emph{Global.} Write $P=\prod_wP_w$. A sublattice $L$ of finite index $m$ contains $mP$, so $L=\prod_wL_w$ with $L_w=P_w$ for $w\nmid m$,
and $[P:L]=\prod_w[P_w:L_w]$; conversely every such family is a sublattice of finite index. Hence, with $\sigma=j+\mu$ and
$\sigma-i\ge\mu+1$ for $i\le j-1$,
\[
\sum_L[P:L]^{-\sigma}=\prod_wZ_j^{(w)}(\sigma)\le\prod_w(1-N(w)^{-(\mu+1)})^{-j}=\zeta_E(\mu+1)^j,
\]
$\zeta_E$ the Dedekind zeta function. Each rational prime has at most $2f$ places $w$ above it, of norm $\ge p$, so
$\zeta_E(t)\le\zeta(t)^{2f}$, and for $t\ge3$, $\zeta(t)-1\le2^{-t}+\int_2^\infty x^{-t}dx\le2^{1-t}$. With $t=2\varrho+5$ and $2f\le2^{2\varrho}$
(F1), $\zeta_E(t)\le\exp(2f\cdot2^{-2\varrho-4})\le e^{1/16}<2$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace few rows vanish on a lattice]\label{p5:gf:CK:rows}
Let $u\in G_f$, $L\subset u\Ohat^k$ a lattice of rank $j=k-l$ in some $V\otimes\mathbb A_f$, and $\pi=\pi_N$. The number of row vectors
$\rho\in(\Ohat/\pi\Ohat)^{1\times k}$ with $\rho\,u^{-1}L\subset\pi\Ohat$ is at most $[L^{\rm sat}:L]\,N^{fl}$.
\end{lemma}
\begin{proof}
$[\Ohat:\pi\Ohat]=[\pi]=N^f$, since $[\pi]=[\bar\pi]$ and $[\pi][\bar\pi]=[N]=N^{2f}$. Take $U\in GL_k(\Ohat)$ whose first $j$ columns $m$ are a
basis of $u^{-1}L^{\rm sat}$ (fact (ii)), and $A\in M_j(\Ohat)$ with $u^{-1}L=mA\Ohat^j$, so $[\det A]=[L^{\rm sat}:L]$ (fact (i)). The map
$\rho\mapsto\rho U=(\rho_1',\rho_2')\in(\Ohat/\pi)^{j}\times(\Ohat/\pi)^{l}$ is bijective, and the condition is $\rho'_1A\in\pi\Ohat^{1\times j}$. There
are $N^{fl}$ choices of $\rho_2'$. The $x\in\Ohat^{1\times j}$ with $xA\in\pi\Ohat^{1\times j}$ form $\Ohat^{1\times j}\cap\pi\Ohat^{1\times j}A^{-1}$,
whose image modulo $\pi$ has at most $[\pi\Ohat^{1\times j}A^{-1}:\pi\Ohat^{1\times j}]=[\Ohat^{1\times j}:\Ohat^{1\times j}A]=[\det A]$ elements.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace mean over the classes]\label{p5:gf:CK:classmean}
Let $K_1\subset K'\subset K_0$ be open compact subgroups of $G_f$ such that $\Gamma\cap gK_1g^{-1}=\{1\}$ for all $g\in G_f$ and
$\Gamma\backslash G_f/K_1$ is finite, with representatives $g_c$. Let $F\colon G_f\to[0,\infty]$ be left $\Gamma$-invariant and right
$K'$-invariant, and $B\ge0$ with $\sum_{a\in K_0/K'}F(ga)\le B$ for every $g\in G_f$. Then
$\sum_{c\in\Gamma\backslash G_f/K_1}F(g_c)\le|\Gamma\backslash G_f/K_1|\cdot B/[K_0:K']$.
\end{lemma}
\begin{proof}
$K_2=\bigcap_{k\in K_0}kK_1k^{-1}$ is a finite intersection ($k$ modulo $K_1$), hence open, and normal in $K_0$. Each double coset
$\Gamma gK_1$ is the union of the $\Gamma g\kappa K_2$, $\kappa\in K_1/K_2$, and these are distinct: $\gamma g\kappa=g\kappa'k_2$ forces
$g^{-1}\gamma g\in K_1$, so $\gamma=1$ and $\kappa K_2=\kappa'K_2$. So the set $\mathcal D=\Gamma\backslash G_f/K_2$ has $[K_1:K_2]$ times as
many elements as $\Gamma\backslash G_f/K_1$, and, $F$ being constant on each $\Gamma gK_1$, $\sum_{d\in\mathcal D}F(g_d)=[K_1:K_2]\sum_cF(g_c)$. For
$k\in K_0$, $\Gamma gK_2\mapsto\Gamma gkK_2$ is a well defined permutation of $\mathcal D$ ($K_2$ is normal in $K_0$), so
$\sum_dF(g_dk)=\sum_dF(g_d)$. Averaging over representatives $a$ of $K_0/K'$,
$[K_0:K']\sum_dF(g_d)=\sum_d\sum_aF(g_da)\le|\mathcal D|\,B=[K_1:K_2]\,|\Gamma\backslash G_f/K_1|\,B$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p5:B3d:prop:corank}]
Let $K_0=GL_k(\Ohat)\cap G_f$ (the standard level), $P_0=\{v\in\Ohat^k:\ v_{k_0}\in\pi_N\Ohat\}$, so that $L_c=h_cP_0$ (Part~III,
Lemma~\xref{p3:lem:sourcelevel}(a)), and $K'=\{g\in K_0:\ \text{row }k_0\text{ of }g\equiv e_{k_0}^{\mathsf T}\bmod\pi_N\}$. Here $k_0=k$ is the index of the last vector $y$ of $X_0$,
as in Part~III, Lemma~\xref{p3:lem:sourcelevel}(a). By Part~III, Lemma~\xref{p3:lem:chosen} (last sentence), the reduction
$K_0\to\prod_{w\mid\pi_N}\mathrm{GL}_k(\mathbb F_w)$ is onto, with $f$ places $w$, each of degree one ($\mathbb F_w=\mathbb F_N$); $K'$ is the preimage of the
stabiliser of the row $e_{k_0}^{\mathsf T}$ under right multiplication, and $\mathrm{GL}_k(\mathbb F_N)$ acts transitively on the $N^k-1$ nonzero rows, so
$[K_0:K']=(N^k-1)^f\ge(N^k/b)^f$ (this is the argument of Part~III, Lemma~\xref{p3:lem:sourcelevel}(c), with $K_0$ in place of the principal level).
Moreover $L_X\subset K'$: $L_X$ is the source level by (F6) and Part~III, Lemma~\xref{p3:lem:sourcelevel}(b), and the source level lies in $K'$ by
Part~III, Definition~\xref{p3:def:levels}(c). If $g\in K'$ and $v\in P_0$
then $(gv)_{k_0}\equiv v_{k_0}\equiv0\bmod\pi_N$, so $K'$ stabilises $P_0$. For $g\in G_f$ let
\[
F(g)=\sum_{L}\pVcrdisc(L)^{-k}\in[0,\infty],
\]
over the lattices $L\subset gP_0$ of rank $j$ in some $V\otimes\mathbb A_f$ ($V\subset E^k$) with $\pVcrdisc(L)\le H:=b^{n^3f}$. A rational
$\gamma\in\Gamma$ maps such lattices bijectively to those in $\gamma gP_0$, preserving the rank (it maps $V$ to the rational subspace $\gamma V$)
and the discriminant (it preserves Gram matrices); so $F$ is left $\Gamma$-invariant, and it is right $K'$-invariant. The sum to be bounded
is $\sum_{c\in\Cl}F(h_c)$, with $\Cl=\Gamma\backslash G_f/L_X$. The level $L_X$ lies in the principal level of $X_0$, so
$\Gamma\cap gL_Xg^{-1}=\{1\}$ (Part~III, Lemma~\xref{p3:lem:neatlevel}). By Lemma~\ref{p5:gf:CK:classmean} with $K_1=L_X$ it suffices to show,
for every $u\in G_f$,
\begin{equation}\label{p5:gf:CK:translates}
\sum_{a\in K_0/K'}F(ua)\le B'':=N^{fl}H^{2\varrho+6}\,2^k\,(200fk\,\mathrm{rd}_E)^{f(k+1)l},
\end{equation}
and that $B''\le\pVcrth^{\,l+1}b^{-f}$: then the sum is at most $|\Cl|\,\pVcrth^{\,l+1}b^{-f}(b/N^k)^f=|\Cl|\pVcrth^{\,l+1}/N^{kf}$.

\emph{Proof of \eqref{p5:gf:CK:translates}.} For $a\in K_0$ let $\rho_a$ be row $k_0$ of $a^{-1}$. Since $a^{-1}\Ohat^k=\Ohat^k$,
$uaP_0=\{v\in u\Ohat^k:\ \rho_au^{-1}v\in\pi_N\Ohat\}$. If $\rho_a\equiv\rho_{a'}\bmod\pi_N$, then row $k_0$ of $a^{-1}a'$ is
$\rho_aa'\equiv\rho_{a'}a'=e_{k_0}^{\mathsf T}$, so $aK'=a'K'$: distinct cosets give distinct rows modulo $\pi_N$. Exchanging the sums and using
Lemma~\ref{p5:gf:CK:rows},
\[
\sum_aF(ua)=\sum_{L}\pVcrdisc(L)^{-k}\,\#\{aK':\ \rho_au^{-1}L\subset\pi_N\Ohat\}\le N^{fl}\sum_L[L^{\rm sat}:L]\,\pVcrdisc(L)^{-k},
\]
now over the lattices $L\subset u\Ohat^k$ of rank $j$ with $\pVcrdisc(L)\le H$. Sort them by $V=$ the $E$-span with $V\otimes\mathbb A_f=\mathbb A_fL$;
then $L$ is a sublattice of finite index $i$ of $L^{\rm sat}_V=u\Ohat^k\cap(V\otimes\mathbb A_f)$, and $\pVcrdisc(L)=d_Vi$ with
$d_V=\pVcrdisc(L^{\rm sat}_V)\ge1$, $i\ge1$, $d_Vi\le H$ (facts (i), (ii)). For such numbers and $\mu=2\varrho+4$, $j\le k$,
\[
i\,(d_Vi)^{-k}=\frac{i\,(d_Vi)^{\mu+1}}{d_V^{\,k+\mu+1}\,i^{\,k+\mu+1}}\le\frac{H\cdot H^{\mu+1}}{d_V^{\,k+1}\,i^{\,j+\mu}},
\]
as $i\le d_Vi\le H$. Hence, by Lemmas~\ref{p5:gf:CK:sublattices} and~\ref{p5:gf:CK:heightzeta} (with $50fl\le200fk$),
\[
\sum_aF(ua)\le N^{fl}H^{\mu+2}\sum_{\operatorname{codim}V=l}d_V^{-(k+1)}\sum_{L\subset L^{\rm sat}_V}[L^{\rm sat}_V:L]^{-(j+\mu)}
\le N^{fl}H^{2\varrho+6}\,2^k\,(200fk\,\mathrm{rd}_E)^{f(k+1)l}.
\]

\emph{The constants.} By (F1), $k\le f$ and $k\ge1000(2\varrho+2)^9=512000\,n^9$; by (F2), $200fk\,\mathrm{rd}_E\le b^{1/1000}$ and $b\ge1000$; by
(F3), $N\le b^{60n}$. First, $2^k\le b^k\le b^f$ and $2\varrho+6\le6n$, so $b^fH^{2\varrho+6}2^k\le b^{f(2+6n^4)}\le b^{kf/4}=\pVcrth$. Second,
$N^f(200fk\,\mathrm{rd}_E)^{f(k+1)}\le b^{f(60n+(k+1)/1000)}\le b^{kf/4}=\pVcrth$, since $60n\le k/8$ and $(k+1)/1000\le k/8$. Hence
$b^fB''=\bigl(b^fH^{2\varrho+6}2^k\bigr)\bigl(N^f(200fk\,\mathrm{rd}_E)^{f(k+1)}\bigr)^l\le\pVcrth^{\,l+1}$.
\end{proof}
 \end{proof}

\begin{proof}[Proof of Proposition~\ref{p5:B3d:prop:count}, given Propositions~\ref{p5:B3d:prop:frames} and~\ref{p5:B3d:prop:corank}]
If $l>k$ the sum is empty; let $j=k-l$. Fix $c$. A pair $(\gamma,\gamma')\in\mathcal P_l(c,c')$ lies over $(c,s,c')$ with $s$ agreeing;
both terms have the label $t$ of $s$, and both term lattices contain $L_{12}$, a lattice of rank $j$ in $L_c$ with $\pVcrdisc\le b^{n^3f}$
(Proposition~\ref{p5:B3d:prop:gain}). The map $(c',\gamma,\gamma')\mapsto\bigl((t,L_{12}),(c',\gamma),(c',\gamma')\bigr)$ is injective, and for
fixed $(t,L)$ the pairs $(c',\gamma)$, $(c',\gamma')$ both lie in the set of Proposition~\ref{p5:B3d:prop:frames}. Hence
\[
\sum_{c'}\sum_{\mathcal P_l(c,c')}\pVcrdisc(L_{12})^{-k}\le\sum_{t\in\Rbar}\sum_L\pVcrdisc(L)^{-k}\,b^{4000n^6(l+1)f}\le|\Rbar|\,\pVcrth\sum_L\pVcrdisc(L)^{-k},
\]
since $4000n^6(n^3+1)\le10^5n^9\le k/4$ by (F1). Summing over $c$ with Proposition~\ref{p5:B3d:prop:corank} gives
$|\Rbar|\pVcrth\cdot|\Cl|N^{-kf}\pVcrth^{l+1}=\pVcrth^{l+2}\pVcrn$.
\end{proof}

\subsection{Combining the off-Bessel energy estimates}\label{p5:B3d:ss:assembly}
Two terms are \emph{in the same link class} if $\Tdisc(\gamma)\ne0\ne\Tdisc(\gamma')$ and $\pVcrLink(\gamma)=\pVcrLink(\gamma')$.

\begin{lemma}[\NumberTag{LIN}\enspace pair sums]\label{p5:B3d:lem:pairsum}
For each $(c,c')$ let $\mathcal Q(c,c')$ be a set of near pairs over $(c,c')$, and let $B\ge0$. Suppose every
$(\gamma,\gamma')\in\mathcal Q(c,c')$ admits $\eta>0$ and $D$ with $(\pVcrdisc(L_{12})\eta)^2\le\pVcrG(\gamma)\pVcrG(\gamma')$,
$\mathscr D_{j(\gamma)},\mathscr D_{j(\gamma')}\le D$, and $\pVcrth^{\,l+6}D\eta^{-k}\le B$ ($l$ the corank). Then
$\sum_{c,c'}\sum_{\mathcal Q(c,c')}\sigma_{c,c'}(\gamma)\sigma_{c,c'}(\gamma')\le\pVcrth B$.
\end{lemma}
\begin{proof}
By the definition of the sizes, $\sigma\sigma'\le\pVcrth^4D/(\pVcrn(\pVcrG\pVcrG')^{k/2})\le\pVcrth^4D\eta^{-k}\pVcrdisc(L_{12})^{-k}/\pVcrn
\le B\,\pVcrdisc(L_{12})^{-k}/(\pVcrth^{\,l+2}\pVcrn)$. By Corollary~\ref{p5:B3d:cor:corank} every pair lies in some $\mathcal P_l$ with $l\le
n^3$. Summing with Proposition~\ref{p5:B3d:prop:count} gives at most $B$ for each $l$, and $(n^3+1)B\le\pVcrth B$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace square of a block]\label{p5:B3d:lem:square}
For stable $\mathcal T\subset\Gamma^*$ and every block,
\[
\|\Amp^\flat_{\mathcal T}(c,s,c')\|^2\le\sum_\Lambda\bigl\|\Amp^\flat_{\mathcal T\cap\{\Tdisc\ne0\}\cap\pVcrLink^{-1}(\Lambda)}(c,s,c')\bigr\|^2
+\nu^2\!\!\sum_{\substack{\gamma,\gamma'\in\pVcrNR_{\mathcal T}(c,s,c')\\ \text{not in the same link class}}}\!\!\sigma_{c,c'}(\gamma)\sigma_{c,c'}(\gamma').
\]
\end{lemma}
\begin{proof}
Split $\mathcal T$ into \emph{pieces}: for each link $\Lambda$ the terms with $\Tdisc\ne0$ and link $\Lambda$, and one piece of the terms
with $\Tdisc=0$. Each piece is stable (Lemma~\ref{p5:B3d:lem:linkgraph}). Then $\|\sum_j\Amp_j\|^2\le(\sum_j\|\Amp_j\|)^2=
\sum_{j,j'}\|\Amp_j\|\|\Amp_{j'}\|$. The diagonal terms with $\Tdisc\ne0$ give the first sum. For every other pair
$(j,j')$, Proposition~\ref{p5:B3d:prop:size} gives $\|\Amp_j\|\|\Amp_{j'}\|\le\nu^2\sum\sigma(\gamma)\sigma(\gamma')$ over
$\gamma\in\pVcrNR_j$, $\gamma'\in\pVcrNR_{j'}$; such a pair is not in the same link class, and the pieces are determined by
the terms, so different $(j,j')$ give different pairs $(\gamma,\gamma')$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p5:B3d:prop:crosslink}]
Sum Lemma~\ref{p5:B3d:lem:square} (with $\mathcal T=\Gamma^*$, stable by Lemma~\ref{p5:B3d:lem:cellrank}) over $c,c'$ and $s\in\Omega$. As
$\Gamma^*\cap\{\Tdisc\ne0\}=\{\Tdisc\ne0\}$, the first sums give $\pVcrL(\{\Tdisc\ne0\},\Omega)\le w\nu^2$. A pair of terms determines $s$, so
the second sums are at most $\nu^2$ times the sum of $\sigma\sigma'$ over all near pairs not in the same link class. We apply
Lemma~\ref{p5:B3d:lem:pairsum} with $B=\pVcrth^{-10}\Did$; let $c^+=c^+(\gamma,\gamma')$.

\emph{Case $c^+=0$.} The links are equal, and the pair is not in the same link class, so $\Tdisc$ vanishes at one of the terms; by
Lemma~\ref{p5:B3d:lem:dims} (equal links give equal $X_0^\gamma$, of dimension $k-[\Tdisc\ne0]$) it vanishes at both. Then $j,j'\le\varrho$,
$\mathscr D_j=\mathscr D_{j'}=\pVcrth^{-16}\Did$, $l=0$, and with $\eta=1$, Proposition~\ref{p5:B3d:prop:gain} gives the gain hypothesis;
$\pVcrth^6\pVcrth^{-16}\Did=B$.

\emph{Case $c^+\ge1$.} Take $\eta=(M/2)^{c^+f}$ (Proposition~\ref{p5:B3d:prop:gain}), $D=\Dmain\ge\mathscr D_j$, and $l\le c^++1$. Put
$x=\pVcrth(2/M)^{kf}$; then $x\le\pVcrth^4(2/M)^{kf}=(2b/M)^{kf}\le1$. Hence
\[
\begin{aligned}
\pVcrth^{l+6}\Dmain(2/M)^{c^+kf}&\le\pVcrth^7x^{c^+}\Dmain\le\pVcrth^7x\,(M/b^6)^{kf}\Did\\
&=\pVcrth^8(2/b^6)^{kf}\Did\le\pVcrth^8b^{-5kf}\Did=\pVcrth^{-12}\Did\le B.
\end{aligned}
\]
Lemma~\ref{p5:B3d:lem:pairsum} gives at most $\pVcrth B=\pVcrth^{-9}\Did\le\pVcrth^{-4}\Did=b^{-kf}\Did$. Dividing by $\nu^2$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p5:thm:meet}]
For a link $\Lambda$ let $\mathcal T_\Lambda=\{\gamma:\ \Tdisc(\gamma)\ne0,\ \pVcrLink(\gamma)=\Lambda\}$, stable and contained in $\Gamma^*$. By
Proposition~\ref{p5:B3d:prop:size}, $\|\Amp^\flat_{\mathcal T_\Lambda}(c,s,c')\|^2\le\nu^2\sum_{\gamma,\gamma'\in\pVcrNR_{\mathcal
T_\Lambda}(c,s,c')}\sigma\sigma'$, and these are near pairs in the same link class over a block with $\pVcrmn(s)\ge z$. A pair determines
$s$ and $\Lambda$, so $\pVcrL(\{\Tdisc\ne0\},\Omega)\le\nu^2\sum\sigma\sigma'$ over all such pairs. For them $c^+=0$ and $j=j'=n$, so
Proposition~\ref{p5:B3d:prop:gain} with $x=z$ gives $(\pVcrdisc(L_{12})z)^2\le\pVcrG\pVcrG'$; and $l\le1$ (Lemma~\ref{p5:B3d:lem:dims}).
Lemma~\ref{p5:B3d:lem:pairsum} with $\eta=z$, $D=\Dmain$ and $B=\pVcrth^7\Dmain z^{-k}$ gives $\sum\sigma\sigma'\le\pVcrth^8\Dmain
z^{-k}=(b^{2f}/z)^k\Dmain$, since $\pVcrth^8=b^{2kf}$.
\end{proof}

\begin{remark}[Pair counting in the readable and compact editions]\label{p5:B3d:rem:routes}
The readable and the compact edition of the formal proofs follow the same route: Lemma~\ref{p5:B3d:lem:square} and the pair sums are the same, and
the inputs are size, gain and count. The compact edition organises the estimate by \emph{level} (cell rank) with an induction that
gives the energy of each level a factor $4^{-(n-j)}$, and it counts pairs through the \emph{subspace} $\pVcrcl(\gamma,\gamma')$ with
weight $\pVcrdisc(L_c\cap\pVcrcl)^{-(k+1)}$ times indices, instead of through the sublattice $L_{12}$. This removes the sum over
sublattices of finite index in step (iii) of the count, and is a shorter route to
Proposition~\ref{p5:B3d:prop:count}; the gain must then be taken in the compact form as well (the gauges agree on terms with a cell
rank). We kept the readable edition's statements because they
are the interface used by \S\S\ref{p5:sec:unfolding}, \ref{p5:sec:positive}.
\end{remark}
\providecommand{\pVA}{\mathbb{A}}
\providecommand{\pVAf}{\mathbb{A}_{f}}
\providecommand{\pVES}{E_{\Sfin}}
\providecommand{\pVOS}{\mathcal{O}_{\Sfin}}
\providecommand{\pVabs}[1]{\lvert #1\rvert}
\providecommand{\pVnorm}[1]{\lVert #1\rVert}
\providecommand{\pVw}{\mathsf{w}}
\providecommand{\pVGfl}{G^{(\varrho)}}
\providecommand{\pVred}{\operatorname{red}}
\providecommand{\pVlink}{\operatorname{link}}
\providecommand{\pVKl}{\operatorname{Kl}}
\providecommand{\pVCA}{\mathcal{A}^{\mathrm{orb}}}
\providecommand{\pVJinf}{\mathcal{J}_{\infty}}
\providecommand{\pVled}{\operatorname{led}}
\providecommand{\pVfp}{\operatorname{fp}}
\providecommand{\pVmr}{\operatorname{mr}}
\providecommand{\pVhs}{\operatorname{hs}}
\providecommand{\pVEnt}{\mathcal{E}}
\providecommand{\pVuo}{\mathrm{u}}
\providecommand{\pVwave}{\mathrm{e}}
\providecommand{\pVpc}{\operatorname{pc}}
\providecommand{\pVdc}{\operatorname{dc}}
\providecommand{\pVwt}{\operatorname{wt}}
\providecommand{\pVfl}{\mathrm{fl}}
\providecommand{\pVHerm}{\operatorname{Herm}}
\providecommand{\pVSkew}{\operatorname{Skew}}
\providecommand{\pVTerms}{\mathcal{T}}
\providecommand{\pVlinkE}{\mathcal{L}}
\providecommand{\pVheadw}{\mathfrak{h}}
\providecommand{\pVdec}{\mathfrak{d}}
\providecommand{\pVNm}{\operatorname{N}}

\section{The sharp main term of the Bessel-period second moment}\label{p5:sec:mainterm}

\emph{What is proved.} Theorem~\ref{p5:thm:mainterm} ((B3e)): for every set $\Sigma$ of chosen places above $p_0$ and
nonzero frame vectors $D_w$ ($w\in\Sigma$), the link energy of the terms with $\Tdisc\ne0$ over the open elements of
$\Fix(\Sigma,D)$ is at most $(1+b^{-4})\,b^{-6k\pVabs{\Sigma}}\,\Dmain\,\nu^2$. Statement (B3f) supplies the constants:
the explicit definitions of $c_S$, $a_*$, $c_G$, $\Lambda_{\mathrm{fr}}$, $\nu$ (\S\ref{p5:B3ef:ss:constants}), the mass-ratio estimate
(Proposition~\ref{p5:prop:massratio}) and the verification of the standing inequalities (F1)--(F7) for the data of Part~II
(Proposition~\ref{p5:prop:admissible}).

\emph{Why it is needed.} The theorem is the only place in Part~V where a leading constant is produced. The positive-type
reduction of \S\ref{p5:sec:positive} turns it into (J3a) with the constant $1+9b^{-4}$; Remark~\ref{p5:rem:necessity}
explains why any fixed constant $C>1$ here would destroy Theorem~B. It serves the \textbf{amplification} mechanism.

\emph{What it depends on.} The sieve systems of \S\ref{p5:sec:tower} (Definition~\ref{p5:def:sieve},
Theorems~\ref{p5:thm:realband} and~\ref{p5:thm:finitesieve}); the unfolding objects of \S\ref{p5:sec:unfolding} (class
cutoffs, the covolume $\nu$, absolute convergence of amplitude sums); links and the term discriminant (\S\ref{p5:sec:crude});
open elements and fixers (\S\ref{p5:sec:unfolding}); the objects of Part~III recalled in \S\ref{p5:ss:notation} (with the working
model of Remark~\ref{p5:rem:flat}) and its measures and class sums (Definitions~\xref{p3:def:measures}, \xref{p3:def:classes}). Classical inputs: Siegel's formula for one
vector (Siegel \cite{Siegel1935}; for positive definite hermitian forms over an imaginary quadratic field over $\Q$, Braun's
formula~(A) \cite[p.~65; the theorem is Satz~V, p.~146]{Braun1941}) in Weil's convergent range (\cite{Weil1965}, Th\'eor\`eme~5 and formula (41); restated in \cite{Yamana2013}, Theorem~2),
Shimura's class-sum identity (\cite{Shimura2008}, Corollary~5.8), Pontryagin duality for $\pVA/E$, and elementary
facts about Gauss sums and the Dedekind zeta function.

\emph{Main idea.} The main term is not a diagonal term: by admissibility $\Did\le b^{-11kf}\Dmain$. It is the volume of the
big Bruhat cell of $G=U(Y_0)$, counted by its rational points and computed one coordinate at a time. A term $\gamma$ over
an open reduction lies in the big cell, $\gamma=u^{-1}\pVw_{\mathbf a}\sigma u'$; a link fixes the Levi component $\sigma$,
so a class sum is a sum over the \emph{heads} $\mathbf a$ (the torus coordinates). Unfolding over $\sfU\times\sfU$ turns
each orbit into a finite Kloosterman sum at a finite set $\Sfin$ of places times an archimedean orbital integral, and the
Kloosterman sum is a finite orbital integral of the finite Bessel vector. (Fourier coefficients of Poincaré series as sums of
Kloosterman sums times archimedean integrals go back to \cite[Einleitung, pp.~177--178]{Petersson1932}; on $GL(n)$ the sum runs over the
Weyl group and each term is a Kloosterman sum times an archimedean integral \cite[Thm.~A, p.~168]{Friedberg1987}; for unitary groups the
case $m=0$ of the relative trace formulae of \cite{Liu2014} concerns Kloosterman integrals (loc.\ cit., Abstract, p.~1).
Here the step is proved for the Bessel subgroup of $U(Y_0)$, with the finite Bessel vector of an
intermediate group, in Lemmas~\ref{p5:B3ef:lem:kloo} and~\ref{p5:B3ef:lem:unfold}.) Positivity of Gram matrices moves the squared
class sums onto a ``fibre pairing'' on the quadric of the vectors $\sigma z$. The anisotropic coordinate (a vector of the
definite space $X_0$ of given norm) is summed by \textbf{Siegel's formula}, used as an upper bound with constant
$1+b^{-6}$. The $\varrho+1$ torus coordinates are summed by $\varrho+1$ \textbf{one-sided Poisson summations}, whose zero
frequencies are integrals and whose other frequencies are errors; the sum is organised by the abstract \emph{sieve} of
\S\ref{p5:B3ef:ss:sieve}. What is left are the bottom values of the local sieve systems, $(1+b^{-10})/d_{\lambda_v}$ at the
complex places and $(1+b^{-6})b^{-6k\pVabs\Sigma}$ at $\Sfin$, and a product of explicit constants, which the mass formula
(F7) identifies with $\Dmain\,\nu^2$ up to $1+b^{-9}$. Only upper bounds are needed: the matching lower bound is the free
Welch-type bound of \S\ref{p5:ss:idea}.

\emph{Where it is used.} Theorem~\ref{p5:thm:J3a} (\S\ref{p5:sec:positive}), in the induction over fixed frame vectors.

\emph{Relation to the formal proof.} The argument is the one of the formal proof. Three points are made explicit here: the index
facts at the level places (Lemma~\ref{p5:B3ef:lem:index}), the absolute convergence of the finite orbital integrals
(Proposition~\ref{p5:B3ef:prop:compact}), and the Haar measure at the level places, which cannot affect anything
in this section (Lemma~\ref{p5:B3ef:lem:muindep}).

\subsection{Statement, and what is taken from other sections}\label{p5:B3ef:ss:statement}

Throughout, $\Fix(\Sigma,D)\subset\sfG$ is the fixer of Definition~\ref{p5:def:fixer} and ``open'' is
Definition~\ref{p5:def:open}: $s\in\sfG$ is \emph{open} if for some $w\in W_0$ none of the leading minors of orders
$1,\dots,\varrho$ of the frame Gram matrix of $s_w$ vanishes. The frame is $(f_0,\dots,f_\varrho)=(e_1,\dots,e_\varrho,z)$.
For $\gamma\in G(E^+)$ let $Z(\gamma)=(h(f_a,\gamma f_b))_{0\le a,b\le\varrho}$ (the matrix of Definition~\ref{p5:def:termdisc}, whose indices run over
$1,\dots,n$ there: $f_a$ here is $f_{a+1}$ there) and let $\delta_l(\gamma)$ be its leading
principal minor of order $l$ ($\delta_0=1$). The term discriminant (Definition~\ref{p5:def:termdisc}) is
$\Tdisc(\gamma)=\pVabs{\delta_{\varrho+1}(\gamma)}^2-N^2\pVabs{\delta_\varrho(\gamma)}^2$, and the link
(Definition~\ref{p5:def:link}) is the subspace $\pVlink(\gamma)$ of $(X^\perp/X)^2$, $X=\langle e_1,\dots,e_\varrho\rangle$, of
the pairs $([y],[\gamma^{-1}y])$ with $y\perp X$, $y\perp\gamma X$.

For $c,c'\in\Cl$ write $x_{c,c'}(\gamma)=h_c^{-1}\gamma h_{c'}\in G(\pVAf)$, and let
$\pVTerms(c,s,c')=\{\gamma\in G(E^+):x_{c,c'}(\gamma)\in K,\ \pVred(x_{c,c'}(\gamma))=s\}$ be the terms over $(c,s,c')$.
With the cut Bessel function $\Wb=\bigotimes_v\Wb_v$ (\S\ref{p5:sec:bessel}) and the class cutoffs $\beta_c$ put
\begin{gather}\label{p5:B3ef:eq:amp}
\Amp^\flat_\gamma(c,c')=\int_{G_\infty}\beta_c(y)\,\beta_{c'}(\gamma_\infty^{-1}y)\,\Wb(y)\otimes\overline{\Wb(\gamma_\infty^{-1}y)}\,dy
\ \in\C^{\Jc\times\Jc},\\
\Amp^\flat_{\mathcal S}(c,s,c')=\sum_{\gamma\in\mathcal S\cap\pVTerms(c,s,c')}\Amp^\flat_\gamma(c,c'),\notag
\end{gather}
for a set $\mathcal S\subset G(E^+)$; $\gamma_\infty$ is the image of $\gamma$ in $G_\infty=\prod_{v\in\Phi}G_1$ (after the
rescaling of Part~III, Definition~\xref{p3:def:realframe}, recalled in \S\ref{p5:B3ef:ss:constants}). For $\Omega\subset\sfG$ the \emph{link energy} is
\begin{equation}\label{p5:B3ef:eq:linkenergy}
\pVlinkE(\Omega)=\sum_{c,c'\in\Cl}\ \sum_{s\in\Omega}\ \sum_{\ell}\ \bigl\|\Amp^\flat_{\pVTerms_\ell}(c,s,c')\bigr\|^2_{\mathrm{Frob}},
\qquad \pVTerms_\ell=\{\gamma:\Tdisc(\gamma)\ne0,\ \pVlink(\gamma)=\ell\},
\end{equation}
$\ell$ running over the subspaces of $(X^\perp/X)^2$.

\begin{theorem}[\NumberTag{AUT}\enspace main term on open elements]\label{p5:thm:mainterm}
Assume the standing inequalities (F1)--(F7), with the supplements of Proposition~\ref{p5:prop:admissible}. Let
$\Sigma\subset W_0$ and let $D=(D_w)_{w\in\Sigma}$ be nonzero vectors in the span of the frame modulo $w$ (or modulo
$\bar w$). Let $\Omega=\{s\in\Fix(\Sigma,D):s\text{ open}\}$. Then
\[
\pVlinkE(\Omega)\ \le\ (1+b^{-4})\,b^{-6k\pVabs\Sigma}\,\Dmain\,\nu^2 .
\]
\end{theorem}

The theorem holds for $\Sigma=\emptyset$ and for every choice of $D$, with the same constant. The factor $\nu^2$ is the
normalisation of the amplitude sums: after division by $\nu^2$ the left side is the part of
$\sum_s\HS{B^*\rho(s)B}^2$ coming from the cut terms with $\Tdisc\ne0$, one link at a time
(Proposition~\ref{p5:prop:unfold}). The factor $b^{-6k\pVabs\Sigma}$ enters at one place only: the bottom value of the
sieve system at $\Sfin$.

\subsubsection*{Interface: what this section takes from other sections}
The following statements are used exactly in this form. They are proved elsewhere in Part~V; we restate them so that the
interfaces can be checked. Heads are sequences $\mathbf a=(a_0,a_1,\dots)$; $\mathbf a[i\leftarrow x]$ replaces the entry
$i$ by $x$; only the entries $0,\dots,\varrho$ matter.

\begin{enumerate}[label=(I\arabic*),wide]
\item\label{p5:B3ef:I:sieve} \emph{Sieve systems} (Definition~\ref{p5:def:sieve}). Let $C$ be a locally compact commutative
ring with a Haar measure $dc$ and a continuous character $\psi_C$ of $(C,+)$, $\psi_C(0)=1$; $U$ a topological space,
$\pVuo\colon C\to U$, $\iota\colon U\to C$; weights $\pVheadw_i\ge0$ on heads, a decay function $\pVdec\colon C\to[0,\infty)$ and
$\mathfrak M_0\ge0$. Forms $J_i(\mathbf a,\mathbf a')$, $0\le i\le\varrho+1$, on pairs of heads with entries in $U$ are a
\emph{sieve system of length $\varrho$} if: (S1) for $i\le\varrho$, all heads and all $\xi\in C$, the function
$c\mapsto\psi_C(\xi c)J_{i+1}(\mathbf a[i\leftarrow\pVuo(c)],\mathbf a'[i\leftarrow\pVuo(c)])$ is integrable, its integral is
$J_i(\mathbf a,\mathbf a')$ if $\xi=0$, and has modulus $\le\pVdec(\xi)\pVheadw_i(\mathbf a)\pVheadw_i(\mathbf a')$ if
$\xi\in C^\times$; (S2) for every finite family of heads with a common entry at $\varrho$, the matrix of
$J_{\varrho+1}$ on it is positive semidefinite; (S3) $J_{\varrho+1}$ is jointly continuous (product topology on heads);
(S4) $\pVabs{J_0}\le\mathfrak M_0$; (S5) for $i<\varrho$, if $\xi=\iota(a_i)-\iota(a'_i)\in C^\times$ then
$\pVabs{J_{i+1}(\mathbf a,\mathbf a')}\le\pVdec(\xi)\pVheadw_{i+1}(\mathbf a)\pVheadw_{i+1}(\mathbf a')$.
\item\label{p5:B3ef:I:real} \emph{Complex places} (Theorem~\ref{p5:thm:realband}). For every $v\in\Phi$ there is a sieve
system $(J_{v,i})$ of length $\varrho$ over $C=\C$ (Lebesgue measure $dx\,dy$), $U=\C^\times$, $\pVuo(c)=c$ for $c\ne0$ and
$\pVuo(0)=1$, $\iota(w)=w^{-1}$, $\psi_C=\pVwave$, $\pVwave(c)=\exp(c-\bar c)$, with
\begin{gather*}
\mathfrak M_0=\frac{1+b^{-10}}{d_{\lambda_v}},\qquad
\pVdec_v(\xi)=\Theta\,b^{2000n^9}\pVabs\xi^{-(k-n^7)}\min(1,\pVabs\xi^{-1})^6,\\
\pVheadw_i(\mathbf a)=\prod_{l<i}\one\bigl[\pVabs{\delta_l}\le b^{60n^2}\bigr]\max(1,\pVabs{\delta_l}^{-1})^{n^6},\qquad
\delta_l=a_0\cdots a_l,
\end{gather*}
and with top form: for $\sigma$ in the floor group $\pVGfl(\C)\subset G_1$ and heads with $a_\varrho=a'_\varrho=h(z,\sigma z)$,
\begin{gather}
J_{v,\varrho+1}(\mathbf a,\mathbf a')=\langle\Xi_v(\sigma;\mathbf a),\Xi_v(\sigma;\mathbf a')\rangle,\label{p5:B3ef:eq:realtop}\\
\Xi_v(\sigma;\mathbf a)=\frac{\sqrt{c_G}\,(\pVabs{a_\varrho}^2-1)^{\frac{k-1}2}}{\pVabs{I_v}}\prod_{j<\varrho}\pVabs{a_j}^{d_j}
\int_{G_1}\Wb_v(g)\otimes\overline{\Wb_v((\pVw_{\mathbf a}\sigma)^{-1}g)}\,dg,\notag
\end{gather}
$d_j=k+1+2(\varrho-j-1)$, $\Theta$ and $c_G$ as in \S\ref{p5:B3ef:ss:constants}, $dg$ the Haar measure of
\S\ref{p5:sec:bessel}.
\item\label{p5:B3ef:I:fin} \emph{Level places} (Theorem~\ref{p5:thm:finitesieve}). Let $\Sfin$ be a finite, conjugation-stable
set of finite places with $M^{-1}$ integral off $\Sfin$. For every $\Sigma$, $D$ as in Theorem~\ref{p5:thm:mainterm} there
is a group $\mathsf Z$ with $K_\Sfin(M)\le\mathsf Z\le K_\Sfin$ such that (a) $k_\Sfin\in\mathsf Z$ for every $k\in K$ with
$\pVred(k)\in\Fix(\Sigma,D)$, and (b) there are forms $J_{\Sfin,i}$ ($i\le\varrho$) such that, with the top form
\[
J_{\Sfin,\varrho+1}=\pVled_{\mathsf Z}/\pVmr(\mathsf Z)
\]
of Definition~\ref{p5:B3ef:def:led}, they form a sieve system of length $\varrho$ over $C=\pVES$ (Haar measure with
$\vol(\pVOS)=1$), $U=\pVES^\times$, $\pVuo$ as above, $\iota(w)=M^{-1}w^{-1}$, $\psi_C=\psi_\Sfin$, with
\begin{gather*}
\mathfrak M_0=(1+b^{-6})\,b^{-6k\pVabs\Sigma},\qquad
\pVheadw^\Sfin_i(\mathbf a)=\prod_{l<i}\one[\delta_l\in\pVOS]\,\pVabs{\delta_l}_\Sfin^{-n^6/2},\\
\pVdec_\Sfin(\xi)=\pVabs\xi_\Sfin^{-(k-n^7)/2}\,[\pVOS:\pVOS\cap\xi^{-1}\pVOS]^{-3}\,b^{n^9f}.
\end{gather*}
(By (S1) the forms $J_{\Sfin,i}$, $i\le\varrho$, are the iterated integrals of the top form; so (b) is a statement about the
top form alone.)
\item\label{p5:B3ef:I:unf} \emph{Unfolding} (\S\ref{p5:sec:unfolding}). (a) $\beta_c\ge0$ is measurable and
$\sum_{u\in\sfU_c(M)}\beta_c(u_\infty y)=1$ for all $y\in G_\infty$, where $\sfU_c(M)=\{u\in\sfU(E^+):x_{c,c}(u)\in K(M)\}$;
$\nu=\int_{\sfU_\infty}\beta_c(uy)\,du$ for every $c$ and $y$ \eqref{p5:eq:nu}. (b) For all $c,s,c'$,
$\sum_{\gamma\in\pVTerms(c,s,c')}\int\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)\pVabs{\Wb(y)}\pVabs{\Wb(\gamma_\infty^{-1}y)}dy<\infty$.
(c) $\Wb(u_\infty y)=\psi_{\sfU,\infty}(u)\Wb(y)$ for $u\in\sfU(E^+)$. (d) If $\gamma\in\pVTerms(c,s,c')$ and
$\Amp^\flat_\gamma(c,c')\ne0$, then $\pVabs{\Phi_v\delta_l(\gamma)}^2\le b^{270n^2}$ for all $v$ and $l$.
\item\label{p5:B3ef:I:link} \emph{Links} (\S\ref{p5:sec:crude}). For $u,u'\in\sfU$: $\pVlink(u\gamma u')=\pVlink(\gamma)$ and
$\Tdisc(u\gamma u')=\Tdisc(\gamma)$; for $\sigma,\tau\in\pVGfl$ and heads $\mathbf a,\mathbf a'$:
$\pVlink(\pVw_{\mathbf a}\sigma)=\pVlink(\pVw_{\mathbf a'}\tau)\iff\sigma=\tau$.
(The first two statements are in \S\ref{p5:sec:crude}; the equivalence is not stated there and is proved as follows: with $A$ the span of
the frame, $A^\perp\cap(\pVw_{\mathbf a}\sigma A)^\perp=X_0\oplus Ez$ for every head $\mathbf a$, and the link of $\pVw_{\mathbf a}\sigma$ is the graph of
$\sigma^{-1}$ on this space, which does not depend on $\mathbf a$ and determines $\sigma$. This argument uses only the definition of links in \S\ref{p5:sec:crude}.)
\end{enumerate}

\providecommand{\pVtwgm}{\mathbb{M}}%
\noindent\emph{Proofs of three items used above.}

\smallskip\noindent\textbf{(1) Item \ref{p5:B3ef:I:unf}(d).} The objects of \ref{p5:B3ef:I:unf}(d) are those of \S\ref{p5:sec:crude}:
$\pVTerms(c,s,c')$ is the set $\Xi(c,s,c')$ of terms over the block $(c,s,c')$, and $\Amp^\flat_\gamma(c,c')$ of
\eqref{p5:B3ef:eq:amp} is the cut amplitude $a^\flat_{c,c'}(\gamma)$ (same integrand, same cutoffs $\beta_c$); $Z(\gamma)$ and
$\delta_l(\gamma)$ are formed from the rational element $\gamma\in G(E^+)$, not from its rescaled image $\gamma_\infty$. Let
$\gamma\in\pVTerms(c,s,c')$ with $\Amp^\flat_\gamma(c,c')\ne0$. By Lemma~\ref{p5:gf:nearframe}(a), $\gamma$ is near; by
Lemma~\ref{p5:gf:nearframe}(b), $\pVabs{\Phi_v\delta_l(\gamma)}^2\le b^{270n^2}$ for every $v\in\Phi$ and $0\le l\le n=\varrho+1$, which are all
orders of leading minors of the $(\varrho+1)\times(\varrho+1)$ matrix $Z(\gamma)$. This is \ref{p5:B3ef:I:unf}(d).

\smallskip\noindent\textbf{(2) The two top-floor facts of Remark~\ref{p5:B2b:rem:topfacts}.} They are statements (a) and (b) of the
following lemma. We state it so that it covers both normalisations in use: \S\ref{p5:sec:tower} forms
$\Xi_Z(p;l)=D_\varrho(p,1)J_Z(w_pl^{-1})$ with the measure $\pVtwgm_\Sfin$ and cosets $K_\Sfin(M)\backslash Z$, \S\ref{p5:sec:mainterm} forms
$\Xi_\Sfin(\mathbf a;l)=\operatorname{hw}_\Sfin(\mathbf a)O_{\mathsf Z}(\pVw_{\mathbf a}l^{-1})$ with $\mu_\Sfin$ and cosets $\mathsf Z/K_\Sfin(M)$. Left and right
cosets of $K_\Sfin(M)$ in $\mathsf Z$ coincide because $K_\Sfin(M)$ is normal in $K_\Sfin$, and the two vectors $W_Z(y)$, $W^{\mathsf Z}(y)$ are
the same function $c\mapsto\chi(yc^{-1})$ of the coset.

\emph{Setting.} Let $\mathsf Z$ be an intermediate group, $\mu$ any Haar measure on $G(\pVES)$, $W(y)=(\chi(yc^{-1}))_c$ the Bessel
vector of $\mathsf Z$,
\[
\mathcal J(x)=\int_{G(\pVES)}W(y)\otimes\overline{W(x^{-1}y)}\,d\mu(y)\qquad(x\in G(\pVES)),
\]
and, for a head $\mathbf a$ of units of $\pVES$ with a weight $\omega(\mathbf a)\ge0$ and for $l\in\pVGfl(\pVES)$,
$\Xi(\mathbf a;l)=\omega(\mathbf a)\,\mathcal J(\pVw_{\mathbf a}l^{-1})$. Inner products of vectors indexed by pairs of cosets are
conjugate-linear in the first variable. For $e\in Q_\Sfin$ put $\pVfp(\mathbf a,\mathbf a')(e)=\int_{H(\pVES)}\langle\Xi(\mathbf a;gl),\Xi(\mathbf a';gl)\rangle\,d\mu_H(g)$
if $e=l^{-1}z$ with $l\in\pVGfl(\pVES)$, and $0$ if $e$ is not of this form; $\mu_H$ is the right invariant Haar measure of
$H(\pVES)$ with $\mu_H(H(\pVES)\cap K_\Sfin)=1$ (\S\ref{p5:sec:tower} defines it as the right Haar measure; \S\ref{p5:sec:mainterm} uses its right
invariance in the definition of $\pVfp$). For a matrix $R$ on a finite set $J$ and heads $\mathbf a_j$ put
$\pVhs(R;l)=\sum_{j,j'}R_{jj'}\langle\Xi(\mathbf a_j;l),\Xi(\mathbf a_{j'};l)\rangle$. With $\mu=\pVtwgm_\Sfin$, $\omega=D_\varrho(\cdot,1)$ these are the
objects of \S\ref{p5:sec:tower}; with $\mu=\mu_\Sfin$, $\omega=\operatorname{hw}_\Sfin$ those of \S\ref{p5:sec:mainterm}. Write $K'_H=H(\pVES)\cap K_\Sfin(M)$,
a compact open subgroup of $H(\pVES)$.

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{ANA}\enspace top-floor facts]\label{p5:gf:mt:topfacts}
Let $R$ be a positive semidefinite hermitian matrix on a finite set $J$ and $\mathbf a_j$ $(j\in J)$ heads of units of $\pVES$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $l\in\pVGfl(\pVES)$, $\pVhs(R;l)=\sum_xv_x^*Rv_x$, $v_x(j)=\Xi(\mathbf a_j;l)_x$, the sum over the pairs of cosets $x$; so $\pVhs(R;l)$
is real and $\ge0$. For every $e\in Q_\Sfin$, $\sum_{j,j'}R_{jj'}\pVfp(\mathbf a_j,\mathbf a_{j'})(e)$ is real and $\ge0$, and it equals
$\int_{H(\pVES)}\pVhs(R;gl)\,d\mu_H(g)$ if $e=l^{-1}z$, $l\in\pVGfl(\pVES)$.
\item Let $l_\theta\in\pVGfl(\pVES)$ ($\theta$ in a finite set $\Theta$) satisfy $l_\theta^{-1}z=e$ for all $\theta$, and
$l_\theta l_{\theta'}^{-1}\in K_\Sfin(M)$ only if $\theta=\theta'$. Then
\[
\mu_H(K'_H)\sum_{\theta\in\Theta}\pVhs(R;l_\theta)\ \le\ \sum_{j,j'}R_{jj'}\,\pVfp(\mathbf a_j,\mathbf a_{j'})(e).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We first record three facts.

\emph{(P1) Integrability.} Fix heads $\mathbf a,\mathbf a'$ and $l\in\pVGfl(\pVES)$. Since $\mu=c\,\mu_\Sfin$ for some $c>0$, $\mathcal J=c\,O_{\mathsf Z}$ (up to
the indexing of the cosets). Apply Proposition~\ref{p5:B3ef:prop:compact} with $\mathcal N=\{\mathbf a,\mathbf a^*,\mathbf a',\mathbf a'^*\}$ (restricted
to the entries $0,\dots,\varrho-1$; a finite set, so compact and stable under $^*$): by (a) the entries of $\mathcal J(\pVw_{\mathbf b}m^{-1})$ are
bounded by $c\,\mu_\Sfin(C)$ for $\mathbf b\in\{\mathbf a,\mathbf a'\}$ and all $m\in\pVGfl(\pVES)$; by (c) they vanish unless $m\in C'$; by (d)
$m\mapsto\mathcal J(\pVw_{\mathbf b}m^{-1})$ is locally constant. As $H\subset\pVGfl$, $g\mapsto gl$ maps $H(\pVES)$ continuously into
$\pVGfl(\pVES)$. Hence $g\mapsto\langle\Xi(\mathbf a;gl),\Xi(\mathbf a';gl)\rangle$ is locally constant (so measurable), bounded, and vanishes
off the compact set $H(\pVES)\cap C'l^{-1}$; it is $\mu_H$-integrable, and $\pVfp(\mathbf a,\mathbf a')(e)$ is an absolutely convergent integral.

\emph{(P2) Left invariance.} For $k\in K'_H$ and $l\in\pVGfl(\pVES)$, $\Xi(\mathbf a;kl)=\Xi(\mathbf a;l)$. Indeed $k$ fixes $e_1,\dots,e_\varrho$,
$e^*_1,\dots,e^*_\varrho$ and $z$ and preserves $X_0$. So it fixes the isotropic flag pointwise and normalises $\sfU(\pVES)$, and for
$u\in\sfU(\pVES)$ the coefficient of $e_a$ in $kuk^{-1}e_{a+1}=k(ue_{a+1})$, and that of $e_\varrho$ in $kuk^{-1}z=k(uz)$, are those of $ue_{a+1}$,
$uz$ ($k$ acts only on the $X_0$-component). Hence $\sigma(kuk^{-1})=\sigma(u)$. If $y=uk_1$ with $k_1\in K_\Sfin(M)$ then
$ky=(kuk^{-1})(kk_1)$ with $kk_1\in K_\Sfin(M)$, so $\chi(ky)=\chi(y)$. If $y\notin\sfU K_\Sfin(M)$ then $ky\notin\sfU K_\Sfin(M)$ (apply the
same to $k^{-1}$), and $\chi(ky)=0=\chi(y)$. Thus $W(ky)=W(y)$ for all $y$, and
\[
\mathcal J(xk^{-1})=\int W(y)\otimes\overline{W(kx^{-1}y)}\,d\mu(y)=\mathcal J(x).
\]
With $x=\pVw_{\mathbf a}l^{-1}$: $\Xi(\mathbf a;kl)=\omega(\mathbf a)\mathcal J(\pVw_{\mathbf a}l^{-1}k^{-1})=\Xi(\mathbf a;l)$.

\emph{(P3) Fibres of $l\mapsto l^{-1}z$.} If $l,l'\in\pVGfl(\pVES)$ and $l^{-1}z=l'^{-1}z$, then $ll'^{-1}\in\pVGfl(\pVES)$ fixes $z$, hence lies
in $H(\pVES)$, the stabiliser of $z$ in $\pVGfl$.

(a) Expanding the inner products coordinatewise,
$\pVhs(R;l)=\sum_{j,j'}R_{jj'}\sum_x\overline{v_x(j)}\,v_x(j')=\sum_xv_x^*Rv_x$, and each $v_x^*Rv_x$ is real and $\ge0$ because $R$ is
positive semidefinite. Let $e\in Q_\Sfin$. If $e$ is not of the form $l^{-1}z$, every $\pVfp(\mathbf a_j,\mathbf a_{j'})(e)$ is $0$. Otherwise,
by (P1) each $\pVfp(\mathbf a_j,\mathbf a_{j'})(e)$ is the integral of an integrable function of $g$, so the finite linear combination
$\sum_{j,j'}R_{jj'}\pVfp(\mathbf a_j,\mathbf a_{j'})(e)$ is the integral of $g\mapsto\pVhs(R;gl)$, a nonnegative real function; so it is real and $\ge0$.

(b) If $\Theta=\emptyset$ the left side is $0$ and the right side is $\ge0$ by (a). Otherwise fix $\theta_0\in\Theta$, put
$l_0=l_{\theta_0}$ and $\beta_\theta=l_0l_\theta^{-1}$; by (P3), $\beta_\theta\in H(\pVES)$. By (a) and $e=l_0^{-1}z$,
\[
\sum_{j,j'}R_{jj'}\pVfp(\mathbf a_j,\mathbf a_{j'})(e)=\int_{H(\pVES)}\pVhs(R;gl_0)\,d\mu_H(g).
\]
Let $A_\theta=\{g\in H(\pVES):g\beta_\theta\in K'_H\}=K'_H\beta_\theta^{-1}$, a compact open subset of $H(\pVES)$ with
$\mu_H(A_\theta)=\mu_H(K'_H)$ by right invariance. For $g\in A_\theta$, $gl_0=(g\beta_\theta)l_\theta$ with $g\beta_\theta\in K'_H$, so by
(P2) $\Xi(\mathbf a_j;gl_0)=\Xi(\mathbf a_j;l_\theta)$ for all $j$ and $\pVhs(R;gl_0)=\pVhs(R;l_\theta)$. The sets $A_\theta$ are pairwise
disjoint: if $g\in A_\theta\cap A_{\theta'}$ then $(g\beta_\theta)^{-1}(g\beta_{\theta'})=\beta_\theta^{-1}\beta_{\theta'}=l_\theta l_{\theta'}^{-1}$ lies
in $K'_H\subset K_\Sfin(M)$, so $\theta=\theta'$. As the integrand is $\ge0$ by (a),
\[
\int_{H(\pVES)}\pVhs(R;gl_0)\,d\mu_H(g)\ \ge\ \sum_{\theta\in\Theta}\int_{A_\theta}\pVhs(R;gl_0)\,d\mu_H(g)=\mu_H(K'_H)\sum_{\theta\in\Theta}\pVhs(R;l_\theta).
\qedhere
\]
\end{proof}

With $\mu=\mu_\Sfin$, $\omega=\operatorname{hw}_\Sfin$ the lemma is Lemma~\ref{p5:B3ef:lem:topfloor}(a),(b); (P1)--(P3) supply the integrability,
the realness and the right invariance used there without comment. In the formulation of Remark~\ref{p5:B2b:rem:topfacts},
``bounded by $\mu_H(H\cap K_\Sfin(M))^{-1}\sum R_{ss'}\pVfp(a_s,a_{s'})(e)$'' is (b) divided by $\mu_H(K'_H)>0$. The third top-floor input,
the locally constant compactly supported extension of $\sum R\pVfp$ to which Siegel's formula is applied, is
Lemma~\ref{p5:B3ef:lem:topfloor}(c) and fact (2) in Step~3 of the proof of Proposition~\ref{p5:B2b:prop:topfinite} (see
Remark~\ref{p5:B2b:rem:topfacts}); it is not part of this item.

\smallskip\noindent\textbf{(3) The fibre measures at all places of $\Sfin$.}

\emph{Non-split places do occur.} For every rational prime $p$ with $p^2\le b^{270n^2}$, $p=p/1\in\pVEnt$ ($\pVabs{\Phi_vp}^2=p^2$,
$\pVabs{\Phi_v1}^2=1$), and $p$ is not a unit at the places above $p$. So $\Sfin$ contains every place of $E$ above every prime
$p\le b^{135n^2}$, and nothing in the definitions makes these places split in $E/E^+$. The comparison must therefore be made at
every place of $\Sfin$. The argument below does not distinguish split and non-split places; at split places it gives the result of
the paragraph after this item again.

\emph{The two measures.} On $\pVSkew(\pVES)$ there are two normalised Haar measures: $\nu_{\mathrm{sk}}$ of \S\ref{p5:sec:tower}
(\S\ref{p5:B2b:ss:L4}: $(a,b)\mapsto\vartheta\delta^{-1}a+b$ carries $\nu_{\mathrm{sk}}\times\nu_{\mathrm{sk}}$ to the Haar measure $dc$ of $\pVES$ with
$\vol(\pVOS)=1$; $\vartheta\in\pVOS$, $\vartheta+\bar\vartheta=1$; $\delta\in\pVOS^\times$, $\bar\delta=-\delta$), and $\nu_\Sfin$ of
\S\ref{p5:sec:mainterm} ($\nu_\Sfin(\pVSkew(\pVOS))=1$). On $\pVHerm(\pVES)$: $m_{\mathrm{sk}}$, the image of $\nu_{\mathrm{sk}}$ under
$b\mapsto\delta^{-1}b$ (the measure with respect to which \S\ref{p5:sec:tower} disintegrates along $x\mapsto h(x,x)$: its Gelfand--Leray
measures are indexed by $\alpha=\delta^{-1}b$ and disintegrate with respect to $\nu_{\mathrm{sk}}(b)$), and $m_{\mathrm{dual}}$, the Haar measure dual
to $\nu_\Sfin$ for the pairing $(b,\beta')\mapsto\psi_\Sfin(\tau b\beta')$ (Definition~\ref{p5:B3ef:def:GL}; $\tau\in\mathcal O_E$, $\tau+\bar\tau=1$).

\begin{lemma}[\AnalysisTag{ANA}\enspace the fibre measures agree]\label{p5:gf:mt:fibre}
\textup{(a)} $\nu_{\mathrm{sk}}=\nu_\Sfin$. \textup{(b)} $m_{\mathrm{sk}}=m_{\mathrm{dual}}$; both give $\pVHerm(\pVOS)$ volume $1$.
\textup{(c)} For every $\beta\in\pVHerm(\pVES)$ with all components nonzero, the fibre measure $\mu_\beta$ of Definition~\ref{p5:B3ef:def:GL} on
$\{y\in\pVES^k:y^*y=\beta\}$ is the Gelfand--Leray measure $\mu^{X_0}_\beta$ of \S\ref{p5:sec:tower} (in orthonormal coordinates of $X_0$).
This holds at every place of $\Sfin$, split or not.
\end{lemma}

\begin{proof}
We use four facts. (i) $\delta\pVHerm(\pVOS)=\pVSkew(\pVOS)$: $\delta$ is a skew unit of $\pVOS$, so $\delta^{-1}$ times a skew element is
hermitian, and $\delta^{\pm1}$ preserve integrality. (ii) $\psi_\Sfin$ is trivial on $\pVHerm(\pVES)$. Indeed every $h\in\pVHerm(\pVES)$ is
$y+\bar y$ with $y=\tau h$ ($\tau h+\bar\tau h=h$). Put $w=\varpi^{-1}\iota_\Sfin(y)$; since $\bar\varpi=-\varpi$ and $\Sfin$ is stable under
conjugation, $-\varpi^{-1}\iota_\Sfin(\bar y)=\bar w$, so $\psi_\Sfin(y+\bar y)=\psi_f(-w)\psi_f(\bar w)$. The standard character satisfies
$\psi_f(\bar x)=\psi_f(x)$: $\psi_f(x)=\exp(\pm2\pi i\,\mathrm{Tr}_{E/\Q}a)$ for $a\in E$ with $x-a\in\Ohat$ (Part~III,
Definition~\xref{p3:def:weildata}(b); the sign is that of the convention in force and plays no role), and then $\bar x-\bar a\in\Ohat$ and
$\mathrm{Tr}_{E/\Q}\bar a=\mathrm{Tr}_{E/\Q}a$. Hence $\psi_\Sfin(y+\bar y)=\psi_f(w)^{-1}\psi_f(w)=1$. (This is the statement ``$\psi_A$ is trivial on traces''
of \S\ref{p5:B2b:ss:tower}.) (iii) $\pVOS$ is self-dual for $\psi_\Sfin$: $\{y\in\pVES:\psi_\Sfin(y\pVOS)=1\}=\pVOS$ (\S\ref{p5:B3ef:ss:constants};
the reason is that $\varpi$ generates the different of $E/\Q$, so $\varpi^{-1}\Ohat$ is the codifferent). (iv) Decompositions of
$\pVOS$: every $x\in\pVOS$ is uniquely
\[
x=\vartheta\delta^{-1}a+b=\tau s+h,\qquad a=\delta(x+\bar x),\ b=x-\vartheta(x+\bar x),\ s=x-\bar x,\ h=x-\tau(x-\bar x),
\]
with $a,b,s\in\pVSkew(\pVOS)$ and $h\in\pVHerm(\pVOS)$. Check: $x+\bar x$ is hermitian and integral, so $a$ is skew and integral by (i);
$\bar b=\bar x-(1-\vartheta)(x+\bar x)=-b$; $s$ is skew; $\bar h=\bar x+\bar\tau(x-\bar x)$, so $h-\bar h=(1-\tau-\bar\tau)(x-\bar x)=0$; all are
integral since $\vartheta,\tau,\delta^{\pm1}\in\pVOS$. Uniqueness: if $\vartheta\delta^{-1}a+b=0$ with $a,b$ skew, adding the conjugate gives
$(\vartheta+\bar\vartheta)\delta^{-1}a=\delta^{-1}a=0$, so $a=b=0$; if $\tau s+h=0$, subtracting the conjugate gives $(\tau+\bar\tau)s=s=0$, so $h=0$.
The same formulas (without integrality) decompose $\pVES$; the maps involved are continuous and additive in both directions, hence
isomorphisms of topological groups.

(a) By (iv), $(a,b)\mapsto\vartheta\delta^{-1}a+b$ is an isomorphism of topological groups $\pVSkew(\pVES)^2\to\pVES$ mapping
$\pVSkew(\pVOS)^2$ onto $\pVOS$. So $\nu_{\mathrm{sk}}(\pVSkew(\pVOS))^2=\vol(\pVOS)=1$, and $\nu_{\mathrm{sk}}(\pVSkew(\pVOS))=1$ (it is finite and positive, the
set being compact open). Two Haar measures giving the same compact open set volume $1$ are equal.

(b) By (i), $m_{\mathrm{sk}}(\pVHerm(\pVOS))=\nu_{\mathrm{sk}}(\delta\pVHerm(\pVOS))=\nu_{\mathrm{sk}}(\pVSkew(\pVOS))=1$; $m_{\mathrm{sk}}$ is a Haar measure, being the image
of one under an isomorphism of topological groups. For $m_{\mathrm{dual}}$ let $L=\pVSkew(\pVOS)$ and
$L^\perp=\{\beta'\in\pVHerm(\pVES):\psi_\Sfin(\tau b\beta')=1\ \forall b\in L\}$. We claim $L^\perp=\pVHerm(\pVOS)$. If $\beta'\in\pVHerm(\pVOS)$ and $b\in L$, then
$\tau b\beta'\in\pVOS$ and $\psi_\Sfin(\tau b\beta')=1$ by (iii). Conversely let $\beta'\in L^\perp$ and $x\in\pVOS$; write $x=\tau s+h$ as in (iv).
Then $\psi_\Sfin(\beta'x)=\psi_\Sfin(\tau s\beta')\,\psi_\Sfin(\beta'h)=1$, the first factor because $s\in L$, the second by (ii) since $\beta'h$
is hermitian. So $\psi_\Sfin(\beta'\pVOS)=1$ and $\beta'\in\pVOS$ by (iii). Now the dual measure is the one for which Fourier inversion holds:
with $\hat f(\beta')=\int f(b)\psi_\Sfin(\tau b\beta')\,d\nu_\Sfin(b)$, $f(b)=\int\hat f(\beta')\overline{\psi_\Sfin(\tau b\beta')}\,dm_{\mathrm{dual}}(\beta')$ for
locally constant compactly supported $f$. For $f=\one_L$, $\hat f(\beta')=\nu_\Sfin(L)$ if the character $b\mapsto\psi_\Sfin(\tau b\beta')$ is trivial on
the compact group $L$, i.e.\ $\beta'\in L^\perp$, and $0$ otherwise; inversion at $b=0$ gives $1=\nu_\Sfin(L)\,m_{\mathrm{dual}}(L^\perp)$. With
(a), $m_{\mathrm{dual}}(\pVHerm(\pVOS))=1$. So $m_{\mathrm{sk}}=m_{\mathrm{dual}}$.

(c) Let $(\mu^{X_0}_\alpha)_\alpha$ be the Gelfand--Leray measures of \S\ref{p5:sec:tower}: $\int\Phi\,dy=\int_{\pVHerm(\pVES)}\int\Phi\,d\mu^{X_0}_\alpha\,dm_{\mathrm{sk}}(\alpha)$
for $\Phi\in C_c(\pVES^k)$, $\mu^{X_0}_\alpha$ carried by $\{y^*y=\alpha\}$, and $\alpha\mapsto\int\Phi\,d\mu^{X_0}_\alpha$ continuous (their existence, continuity and
uniqueness are Lemma~\ref{p5:B2b:lem:GL}(a),(b), as $X_0$ has a hyperbolic basis at $\Sfin$ by part (d) there; this item only compares them with Definition~\ref{p5:B3ef:def:GL}; at the points
$\beta$ used here, with all components nonzero, existence and continuity also follow from the submersion argument after
Definition~\ref{p5:B3ef:def:GL}). Let $\Psi$ be
locally constant with compact support, $\varphi(\alpha)=\int\Psi\,d\mu^{X_0}_\alpha$, and $L$ an open compact subgroup of $\pVHerm(\pVES)$. The set
$Q^{-1}(\beta+L)$ is open and closed, so $\Phi=\Psi\one_{Q^{-1}(\beta+L)}\in C_c(\pVES^k)$, and $\int\Phi\,d\mu^{X_0}_\alpha=\one_{\beta+L}(\alpha)\varphi(\alpha)$.
Hence, by (b),
\[
\frac1{m_{\mathrm{dual}}(L)}\int_{Q^{-1}(\beta+L)}\Psi(y)\,dy=\frac1{m_{\mathrm{sk}}(L)}\int_{\beta+L}\varphi\,dm_{\mathrm{sk}}\ \longrightarrow\ \varphi(\beta)
\]
as $L$ shrinks to $0$, by continuity of $\varphi$ at $\beta$. So $\int\Psi\,d\mu_\beta=\int\Psi\,d\mu^{X_0}_\beta$ for all such $\Psi$. A Radon measure on
the totally disconnected space $\pVES^k$ is determined by its values on the indicators of compact open sets, so $\mu_\beta=\mu^{X_0}_\beta$.
\end{proof}

No constant is lost or gained: the fibre measures used in \S\ref{p5:sec:tower} (and in the formal proof, which disintegrates with respect to
the skew measure) and in \S\ref{p5:sec:mainterm} are the same at every place of $\Sfin$, so the normalisation table items $\mathfrak L$4 and $\mathfrak L$5 are
unaffected. In the paragraph on split places below, the conclusion is a special case of Lemma~\ref{p5:gf:mt:fibre}; the reason given there
is the self-duality (iii) of $\pVOS$.
 
\noindent\emph{The fibre measures at split places.} Let $v\in\Sfin$ be split, $E_v=F_v\times F_v$ (all chosen places and their conjugates are
split). Write $\varpi=(\varpi_1,-\varpi_1)$, $\delta=(d,-d)$ and the hermitian elements as $\beta=(\beta_1,\beta_1)$, $\beta_1\in F_v$. The Haar measure
on $\pVHerm(E_v)\cong F_v$ dual to the measure $\nu_\Sfin$ for the pairing $\psi_\Sfin(\tau b\beta')$ is $d\beta_1$ with $\vol(\mathcal O_{F_v})=1$
(the dual measure gives $\pVHerm(\mathcal O_{E_v})$ volume $1$ by Lemma~\ref{p5:gf:mt:fibre}(b), applied to the conjugation-stable set of the
two places above $v$; this rests on the self-duality of $\mathcal O_{E_v}$ for $\psi_\Sfin$, which holds because $\varpi$ generates the different, not on
$\varpi$ being a unit at $v$, which need not hold at split places above primes ramified in $E^+$). The skew measure of \S\ref{p5:sec:tower} is $ds$ on the
skew elements $(s_1,-s_1)$, and its image under $\beta\mapsto\delta^{-1}\beta$ is $|d|^{-1}_v\,d\beta_1=d\beta_1$, since $d$ is a unit at $v$. So the
two definitions of the fibre measures agree at split places.

\begin{remark}[sharp content of the interface]\label{p5:B3ef:rem:sharp}
Only three items carry a leading constant: the bottom values $\mathfrak M_0$ of \ref{p5:B3ef:I:real} and
\ref{p5:B3ef:I:fin}, and the normalisation $\sqrt{c_G}\,\pVabs{I_v}^{-1}$ of the top form \eqref{p5:B3ef:eq:realtop}.
The decay functions, the weights and \ref{p5:B3ef:I:unf}(d) feed only the additive error $b^{-10}$ of
Proposition~\ref{p5:B3ef:prop:constants}. Item \ref{p5:B3ef:I:fin} is a statement about intrinsic objects: the top form
$\pVled_{\mathsf Z}/\pVmr(\mathsf Z)$ does not depend on the Haar measure of $G(\pVES)$ (Lemma~\ref{p5:B3ef:lem:muindep}).
\end{remark}

\subsection{Normalisations and constants}\label{p5:B3ef:ss:constants}

\subsubsection*{Fields and adeles}
$F=E^+$; $f=[F:\Q]$; for $v\in\Phi$ we fix the embedding $\Phi_v\colon E\to\C$ of the CM type. $E/F$ is unramified at all
finite places (Part~II, Lemma~\xref{lem:field2}(b)). $\varpi\in\mathcal O_E$ generates the different of $E/\Q$ and
$\bar\varpi=-\varpi$; $\prod_v\pVabs{\Phi_v\varpi}=\mathrm{rd}_E^f$, because $\pVabs{\pVNm_{E/\Q}\varpi}=\pVabs{D_E}=\mathrm{rd}_E^{2f}$.
On $\pVA=\prod_v\C\times\pVAf$ we use Lebesgue measure $dx\,dy$ on each $\C$ and the Haar measure on $\pVAf$ with
\begin{equation}\label{p5:B3ef:eq:volO}
\vol(\Ohat)=(2/\mathrm{rd}_E)^f ,
\end{equation}
for which $E$ has covolume $1$ in $\pVA$ (see the paragraph before Lemma~\ref{p5:B3ef:lem:poisson}). $\psi$ is the standard character of $\pVA$ (trivial on $E$,
$\psi_\infty(x)=\prod_v e^{-2\pi i\cdot2\Re x_v}$), $\psi_f$ its finite part. $\Ohat$ is self-dual for
$(x,y)\mapsto\psi_f(-xy/\varpi)$. For a finite conjugation-stable set $\Sfin$ of finite places,
$\pVES=\prod_{w\in\Sfin}E_w$, $\pVOS$ its integers with $\vol(\pVOS)=1$, $\pVabs x_\Sfin=\prod_{w\in\Sfin}\pVabs{x_w}_w$
(normalised absolute values), $\iota_\Sfin\colon\pVES\to\pVAf$ extension by zero, and
$\psi_\Sfin(x)=\psi_f(-\varpi^{-1}\iota_\Sfin(x))$; $\pVOS$ is self-dual for $\psi_\Sfin$. An element of $\pVAf$ (or of
$E$) is \emph{integral off $\Sfin$} if its components outside $\Sfin$ are integral; for $y\in E^\times$ integral off
$\Sfin$ the product formula gives
\begin{equation}\label{p5:B3ef:eq:product}
\pVabs y_\Sfin^{-1}\le\prod_v\pVabs{\Phi_vy}^2,\quad\text{with equality if $y$ and $y^{-1}$ are integral off }\Sfin .
\end{equation}
We fix $\tau\in\mathcal O_E$ with $\tau+\bar\tau=1$ (it exists because $\mathrm{Tr}_{E/F}\mathcal O_E=\mathcal O_F$).

\subsubsection*{Scales at the complex places}
$\kappa^{\R}_v=M\Phi_v(\varpi)/(2\pi i)\in\R$. Part~III (Definition~\xref{p3:def:realframe}) identifies $G(F_v)$ with $G_1=U(k+\varrho,\varrho+1)$ after rescaling the
basis: $e_a\mapsto(\kappa^{\R}_v)^{\varrho-a+1}N^{-1/2}e_a$ ($1\le a\le\varrho$), $z\mapsto N^{-1/2}z$, $X_0$ unchanged, and
$e_a^*$ by the inverse scale. The squared scale of the frame vector $f_a$ ($0\le a\le\varrho$) is
\[
s_v(a)=(\kappa^{\R}_v)^{2(\varrho-a)}/N ,
\]
so that, with the real scales $\sigma_{v,a}=(\kappa^{\R}_v)^{\varrho-a}N^{-1/2}$ of the frame vectors ($\sigma_{v,a}^2=s_v(a)$; $\sigma_{v,a}$ is negative
when $\kappa^{\R}_v<0$ and $\varrho-a$ is odd), the frame products of the image $\gamma_v$ of $\gamma$ at $v$ are
$Z(\gamma_v)_{ab}=\sigma_{v,a}\sigma_{v,b}\,\Phi_v(Z(\gamma)_{ab})$, and for a head $\mathbf a$ of $E^\times$ the image
of $\pVw_{\mathbf a}$ is $\pVw_{x_v(\mathbf a)}$ with $x_v(\mathbf a)_a=s_v(a)\Phi_v(a_a)$.

\subsubsection*{The constants}
With $\mathrm{vol}_U(j)=\prod_{i<j}2\pi^{i+1}/i!$ (the Cayley--Lebesgue volume $\omega_j$ of the compact group $U(j)$, i.e.\ its volume before the normalisation to mass one of
\S\ref{p5:sec:bessel}) put
\begin{align*}
c_G&=\frac{\mathrm{vol}_U(k)}{\mathrm{vol}_U(r)}\cdot\frac{2\pi^k}{(k-1)!}\quad(\text{open-cell constant}),\qquad
\Theta=\frac{\mathrm{vol}_U(k)}{\mathrm{vol}_U(r)}\,\pi^{(2\varrho+1)k},\\
\Lambda_{\mathrm{fr}}&=\prod_v\prod_{a=0}^{\varrho}s_v(a)^{k+2(\varrho-a)}\quad(\text{product of the frame scales}),\\
c_S&=\Bigl(\frac{\pi^k}{(k-1)!\,N^k}\Bigr)^f\,\pVabs{D_E}^{1/4}\,\vol(\Ohat)^k\quad(\text{Siegel constant}),\\
\pVabs{\overline\sfU}&=M^{f\varrho(2k+2\varrho+1)},\qquad a_*=\pVabs{\Rbar}\cdot\pVabs{\overline\sfU}\cdot\pVabs\Cl\cdot c_S ,\\
\nu&=\Bigl(\frac{M^{\varrho(2k+2\varrho+1)}}{N^k}\Bigr)^f\vol(\Ohat)^{-\varrho(k+\varrho)}\,\pVabs{D_E}^{\varrho/4}\big/\Lambda_{\mathrm{fr}},\\
\pVpc(a)&=\vol(\Ohat)\Big/\prod_vs_v(a)^2\quad(0\le a\le\varrho),\qquad
\pVdc=\prod_v\Theta\Bigl(\frac{\pVabs{\kappa^{\R}_v}^{2\varrho+1}}{MN}\Bigr)^{k-n^7},\\
\mathfrak r&=\frac1{\pVabs\Jc}\prod_v\Bigl(\sqrt{c_G}\prod_{a=0}^{\varrho}s_v(a)^{(k-1)+2(\varrho-a)}\Bigr).
\end{align*}
$\pVabs{\overline\sfU}$ is the order of the reduction of $\sfU(\pVAf)\cap K$ (Lemma~\ref{p5:B3ef:lem:index}); $\nu$ is the
covolume of $\sfU_c(M)$ in $\sfU_\infty$ for every class $c$ (\S\ref{p5:sec:unfolding}, \eqref{p5:eq:nu}); in this section
$\nu$ enters only as a normalisation. $\pVpc(a)$ is the constant of the Poisson summation in the entry $a$, $\pVdc$ collects
the decay constants, $\mathfrak r$ is the normalising constant of the heads. For a head $\mathbf a$ of $E^\times$ with
$\pVabs{\Phi_va_\varrho}>N$ for all $v$ put
\[
\pVwt(\mathbf a)=\prod_v\frac{\sqrt{c_G}\,(\pVabs{x_v(\mathbf a)_\varrho}^2-1)^{\frac{k-1}2}}{\pVabs{I_v}}\prod_{a<\varrho}\pVabs{x_v(\mathbf a)_a}^{d_a},
\qquad G_t=\prod_v(\pVabs{\Phi_vt}^2-N^2)^{k-1}\ \ (t=a_\varrho).
\]

\subsubsection*{Measures at $\Sfin$ (normalisation table item $\mathfrak L$7)}
$G(\pVES)$ is the unitary group of the lattice basis over $\pVES$; $K_\Sfin=G(\pVES)\cap GL_r(\pVOS)$ and
$K_\Sfin(M)=\ker(K_\Sfin\to GL_r(\pVOS/M\pVOS))$. On $G(\pVES)$ we use \emph{any} Haar measure $\mu_\Sfin$: nothing in
this section depends on its normalisation (Lemma~\ref{p5:B3ef:lem:muindep}); \S\ref{p5:sec:tower} fixes one in the proof of
\ref{p5:B3ef:I:fin}. On $H(\pVES)$ (the copy of $U(X_0)$ fixing the hyperbolic planes and $z$) we use the Haar measure
$\mu_H$ with $\mu_H(H(\pVES)\cap K_\Sfin)=1$; on $\pVES$ and $\pVES^k$ the Haar measures with $\vol(\pVOS)=1$; on
$\pVSkew(\pVES)=\{b:\bar b=-b\}$ the Haar measure $\nu_\Sfin$ with $\nu_\Sfin(\pVSkew(\pVOS))=1$; on
$\pVHerm(\pVAf)=\{z:\bar z=z\}$ the Haar measure $dz$ giving $\pVHerm(\pVAf)\cap\widehat{\mathfrak d}_E^{-1}$ volume $1$.
(This $dz$ is not the self-dual measure for $(z,y)\mapsto\psi_f(zy/2)$; that one differs by $\pVabs{d_F}^{\pm1/2}$, and the
factor $\pVabs{D_E}^{1/4}$ in $c_S$ belongs to the present choice.) The fibre measures $\mu_\beta$ on the spheres of
$\pVES^k$ are those of Definition~\ref{p5:B3ef:def:GL}. These additive and fibre measures are fixed here (Part~III, Definition~\xref{p3:def:measures}, fixes only the measures on the
groups); they are those of the formal proof.

\begin{remark}[the normalisation table items of this section]\label{p5:B3ef:rem:ledger}
\textbf{$\mathfrak L$5} (one-sided Siegel at $\Sfin$, constant $1+b^{-6}$; zero frequencies exact): Proposition~\ref{p5:B3ef:prop:siegelstep},
Lemma~\ref{p5:B3ef:lem:poissonS}. \textbf{$\mathfrak L$6} ((F7), constant $1+b^{-9}$): Proposition~\ref{p5:prop:admissible}(F7), from
Propositions~\ref{p5:prop:massratio} and~\ref{p5:B3ef:prop:framemass}. \textbf{$\mathfrak L$7} (measures at the level places):
Lemmas~\ref{p5:B3ef:lem:index}, \ref{p5:B3ef:lem:muindep} and the normalisations above. \textbf{$\mathfrak L$9} (product of losses
$\le1+b^{-4}$): Proposition~\ref{p5:B3ef:prop:constants}.
\end{remark}

\subsection{The big cell and the heads}\label{p5:B3ef:ss:bigcell}

$\sfU$ is the unipotent radical of the parabolic subgroup stabilising the isotropic flag
$\langle e_1\rangle\subset\dots\subset\langle e_1,\dots,e_\varrho\rangle$. The \emph{floor group} $\pVGfl\subset G$ is the
subgroup fixing all $e_a,e_a^*$; it is $U(X_0\oplus Ez)$, and $H=U(X_0)\subset\pVGfl$ is the stabiliser of $z$. A \emph{head}
is a tuple $\mathbf a=(a_0,\dots,a_{\varrho-1};a_\varrho)$ of units; we write $(\mathbf a;t)$ when $a_\varrho=t$. Its
\emph{Weyl element} $\pVw_{\mathbf a}\in G$ sends $e_{j+1}\mapsto a_je^*_{j+1}$, $e^*_{j+1}\mapsto\bar a_j^{-1}e_{j+1}$
($j<\varrho$) and fixes $X_0$ and $z$; it depends only on $a_0,\dots,a_{\varrho-1}$, commutes with $\pVGfl$, and
$\pVw_{\mathbf a}^{-1}=\pVw_{\mathbf a^*}$ with $\mathbf a^*=(\bar a_0,\dots,\bar a_{\varrho-1})$. An element $\gamma$ is in the
\emph{big cell} if $\delta_1(\gamma),\dots,\delta_\varrho(\gamma)$ are units.

\begin{lemma}[\NumberTag{LIN}\enspace the big cell]\label{p5:B3ef:lem:bigcell}
Let $A$ be one of $E$, $\pVAf$, $\pVES$ (commutative rings with the involution induced by $E/F$), and let $R\subset A$ be a subring
stable under the involution, containing $\tau$, over which the Gram matrix of the lattice basis is unimodular ($R=A$ is allowed for
$A=E,\pVES$; for $A=\pVAf$ we use $R$ = the adeles integral off $\Sfin$).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $u,u'\in\sfU(A)$ and $\gamma\in G(A)$: $\delta_l(u\gamma u')=\delta_l(\gamma)$ for all $l$.
\item For $\sigma\in\pVGfl(A)$: $Z(\pVw_{\mathbf a}\sigma)=\operatorname{diag}(a_0,\dots,a_{\varrho-1},h(z,\sigma z))$; so
$\delta_l(\pVw_{\mathbf a}\sigma)=a_0\cdots a_{l-1}$ for $l\le\varrho$ and $\delta_{\varrho+1}(\pVw_{\mathbf a}\sigma)=a_0\cdots a_{\varrho-1}h(z,\sigma z)$.
\item (existence, integrality) If $\gamma\in G(A)$ has entries in $R$ (with its inverse) and $\delta_1(\gamma),\dots,\delta_\varrho(\gamma)$ are
units of $R$, then $\gamma=u^{-1}\pVw_{\mathbf a}\sigma u'$ with $u,u'\in\sfU(A)$, $\sigma\in\pVGfl(A)$ and $a_j\in R^\times$, where
$u,u',\sigma$ have entries in $R$ (with their inverses).
\item (uniqueness) If $u_1^{-1}\pVw_{\mathbf a}\sigma u_1'=u_2^{-1}\pVw_{\mathbf a'}\tau u_2'$ with $u_i,u_i'\in\sfU(A)$ and
$\sigma,\tau\in\pVGfl(A)$, then $a_j=a'_j$ ($j<\varrho$), $\sigma=\tau$, $u_1=u_2$, $u_1'=u_2'$.
\item (continuity) For $A=R=\pVES$, the factors $u,\mathbf a,\sigma,u'$ of \textup{(c)} are continuous functions of $\gamma$ on the open set of
$\gamma\in G(\pVES)$ whose minors $\delta_1(\gamma),\dots,\delta_\varrho(\gamma)$ are units.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $F_b=f_b$. An element of $\sfU$ maps $e_{j+1}$ into $e_{j+1}+\langle e_1,\dots,e_j\rangle$ and $z$ into
$z+\langle e_1,\dots,e_\varrho\rangle$ (it acts trivially on the graded pieces of the flag, and $z\in X^\perp$). Hence
$u'f_b=f_b+\sum_{b'<b}c_{b'b}f_{b'}$, and, as $u$ is an isometry, $h(f_a,u\gamma u'f_b)=h(u^{-1}f_a,\gamma u'f_b)$ with
$u^{-1}f_a=f_a+\sum_{a'<a}c'_{a'a}f_{a'}$. So $Z(u\gamma u')=L^*Z(\gamma)L'$ with $L,L'$ upper unitriangular, and leading
minors are unchanged.
(b) $\sigma$ fixes the $e_j$, $\pVw_{\mathbf a}e_{j+1}=a_je_{j+1}^*$ and $h(e_{i+1},e^*_{j+1})=\delta_{ij}$; $\pVw_{\mathbf a}\sigma z=\sigma z$
lies in $X_0\oplus Ez\perp e_{i+1}$.
(c) Induction on $j=0,\dots,\varrho$: we show $\gamma=u^{-1}\pVw^{(j)}\sigma_ju'$ with $\pVw^{(j)}$ the Weyl element of
$(a_0,\dots,a_{j-1})$ on the first $j$ hyperbolic planes, $\sigma_j$ fixing $e_1,\dots,e_j,e_1^*,\dots,e_j^*$, all factors
$R$-integral and $a_i\in R^\times$. For $j=0$ take $u=u'=1$. Given the step $j<\varrho$: by (a), (b) (applied on the first $j$
planes), $\delta_{j+1}(\gamma)=a_0\cdots a_{j-1}\,x$ with $x=h(e_{j+1},\sigma_je_{j+1})$, the entry of $\sigma_j$ at
$(e^*_{j+1},e_{j+1})$; the minor $\delta_{j+1}$ of the integral matrix $Z(\pVw^{(j)}\sigma_j)$ is $x$ times a minor $D\in R$, so
$x^{-1}=D\,a_0\cdots a_{j-1}\delta_{j+1}(\gamma)^{-1}\in R$. The vector $y=x^{-1}\sigma_je_{j+1}$ lies in the orthogonal complement
$Y_j$ of the first $j$ planes, is isotropic, and $h(e_{j+1},y)=1$. The Heisenberg group of the isotropic line
$\langle e_{j+1}\rangle$ in $U(Y_j)$, i.e.\ the elements $\nu(v,s)\colon e^*_{j+1}\mapsto e^*_{j+1}+v-(\tau h(v,v)+s)e_{j+1}$,
$e_{j+1}\mapsto e_{j+1}$, $y'\mapsto y'-h(e_{j+1},\dots)$ on the middle part
($v\perp e_{j+1},e^*_{j+1}$ in $Y_j$, $s$ skew; this is where $\tau+\bar\tau=1$ is used), acts simply transitively on the
isotropic $y$ with $h(e_{j+1},y)=1$; the parameters $(v,s)$ are read off the coordinates of $y$ and are in $R$. These
elements lie in $\sfU$. So $\sigma_je_{j+1}=x\,\nu e^*_{j+1}$, i.e.\ $g=\sigma_j^{-1}\nu\,w_{j+1}(x)$ fixes $e_{j+1}$, where
$w_{j+1}(x)$ exchanges $e_{j+1}$ and $e^*_{j+1}$ up to $x$; a second Heisenberg element $\nu'$ with $g^{-1}\nu'e^*_{j+1}=e^*_{j+1}$
(it exists and is $R$-integral by the same argument applied to the column $g e^*_{j+1}$) gives
$\sigma_j=\nu\,w_{j+1}(x)\,\sigma_{j+1}\,\nu'^{-1}$ with $\sigma_{j+1}=w_{j+1}(x)^{-1}\nu^{-1}\sigma_j\nu'$ fixing the first $j+1$ planes.
Since $\pVw^{(j)}$ commutes with $\nu,\nu'$ (they act on $Y_j$) the step is complete, with $a_j=x$.
(d) Put $y=u_1u_2^{-1}$, $y'=u'_1u_2'^{-1}\in\sfU$; then $\pVw_{\mathbf a}\sigma y'=y\pVw_{\mathbf a'}\tau$. Apply both sides to
$e_{b+1}$, $b<\varrho$: the left side lies in $\langle e^*_1,\dots,e^*_{b+1}\rangle$ with coefficient $a_b$ at $e^*_{b+1}$, the right side
is $a'_b\,ye^*_{b+1}$, and $ye^*_{b+1}\in e^*_{b+1}+(\text{lower terms of the flag})$. Comparing, $a_b=a'_b$ and $ye^*_{b+1}=e^*_{b+1}$.
An element of $\sfU$ fixing all $e^*_{b+1}$ is $1$; so $y=1$, $\pVw_{\mathbf a}=\pVw_{\mathbf a'}$ and $y'=\sigma^{-1}\tau\in\pVGfl\cap\sfU=\{1\}$.
(e) In the construction of (c) with $R=A=\pVES$ every step uses ring operations on the entries of the current factors and
multiplication by the inverse of the pivot $x$, a unit which by the proof of (c) is a ratio of minors of $\gamma$ and of the earlier
factors; inversion is continuous on the units of $\pVES$. So the constructed factors are continuous in $\gamma$, and by (d) they are
\emph{the} factors.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace open elements lie in the big cell; norm equation]\label{p5:B3ef:lem:open}
\textup{(a)} If $\gamma\in\pVTerms(c,s,c')$, then $\delta_l(\gamma)\in\mathcal O_E$, and its reduction at $w\in W_0\cup W_1$ is the
leading minor of order $l$ of $Z(s_w)$. If $s$ is open, $\gamma$ is in the big cell.
\textup{(b)} Let $\sigma\in\pVGfl(E)$, $t=h(z,\sigma z)$ and $\omega$ the $X_0$-component of $\sigma z$. Then
$\sigma z=\omega-(t/N)z$ and $N\omega^*\omega=t\bar t-N^2$. If $t\bar t\ne N^2$ then $\pVabs{\Phi_vt}>N$ for all $v$.
\end{lemma}

\begin{proof}
(a) $h_c,h_{c'}\in H(\pVAf)$ fix the frame vectors and are isometries, so $Z(\gamma)=Z(k)$ with $k=x_{c,c'}(\gamma)\in K$. The
frame vectors belong to the lattice basis, whose Gram matrix is integral; hence $Z(k)$ is integral and reduces to
$Z(s_w)$ at $w$. So $\delta_l(\gamma)\in E\cap\Ohat=\mathcal O_E$, and if $s$ is open at $w$ these minors are nonzero.
(b) $\sigma$ preserves $X_0\oplus Ez$, so $\sigma z=\omega+\alpha z$ and $t=-N\alpha$. As $\sigma$ is an isometry,
$-N=\omega^*\omega-N\pVabs\alpha^2$. At each $v$, $\Phi_v(\omega^*\omega)\ge0$ ($X_0$ is definite), so $\pVabs{\Phi_vt}^2\ge N^2$ with equality
only if $\omega=0$, i.e.\ $t\bar t=N^2$.
\end{proof}

Let $\pVEnt$ (the \emph{entry set}) be the finite set of quotients $\delta/\delta'$ of nonzero $\delta,\delta'\in\mathcal O_E$ with
$\pVabs{\Phi_v\delta}^2,\pVabs{\Phi_v\delta'}^2\le b^{270n^2}$ for all $v$. \emph{From now on $\Sfin$ is a fixed finite
conjugation-stable set of finite places such that every element of $\pVEnt$ is a unit off $\Sfin$ and $M^{-1}$, $N^{-1}$, the
lattice basis and its inverse are integral off $\Sfin$.} (Every finite set of finite adeles is integral off all large $\Sfin$.)
For $\gamma$ in the big cell put
\[
\pVCA(c,s,c';\gamma)=\sum_{u,u'\in\sfU(E^+)}\one\bigl[u\gamma u'^{-1}\in\pVTerms(c,s,c')\bigr]\,\Amp^\flat_{u\gamma u'^{-1}}(c,c')
\]
(the \emph{orbit sum}; absolutely convergent by \ref{p5:B3ef:I:unf}(b) and the injectivity of
Lemma~\ref{p5:B3ef:lem:bigcell}(d)).

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace blocks as sums over heads]\label{p5:B3ef:lem:heads}
Let $s\in\sfG$ be open, $\ell$ a subspace, and suppose $\Amp^\flat_{\pVTerms_\ell}(c,s,c')\ne0$. Then there are $t\in\pVEnt$,
$\sigma\in\pVGfl(E^+)$ and $k\in K$ such that $h(z,\sigma z)=t$; $\pVabs{\Phi_vt}>N$ for all $v$; $\pVred(k)=s$;
$\ell=\pVlink(\pVw_{\mathbf1}\sigma)$; $x_{c,c'}(\sigma)$ is integral off $\Sfin$; and
\begin{equation}\label{p5:B3ef:eq:headsum}
\Amp^\flat_{\pVTerms_\ell}(c,s,c')=\sum_{\mathbf a\in\pVEnt^\varrho}\pVCA\bigl(c,s,c';\pVw_{(\mathbf a;t)}\sigma\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Choose $\gamma_0\in\pVTerms_\ell\cap\pVTerms(c,s,c')$ with $\Amp^\flat_{\gamma_0}\ne0$. By Lemma~\ref{p5:B3ef:lem:open}(a) and
Lemma~\ref{p5:B3ef:lem:bigcell}(c) over $E$, $\gamma_0=u_0^{-1}\pVw_{\mathbf a^0}\sigma u_0'$. Put $t=h(z,\sigma z)$,
$k=x_{c,c'}(\gamma_0)$. By \ref{p5:B3ef:I:link} and Lemma~\ref{p5:B3ef:lem:bigcell}(a,b),
$\ell=\pVlink(\pVw_{\mathbf1}\sigma)$ and $0\ne\Tdisc(\gamma_0)=\pVabs{a^0_0\cdots a^0_{\varrho-1}}^2(t\bar t-N^2)$, so $t\ne0$,
$t\bar t\ne N^2$, and $\pVabs{\Phi_vt}>N$ by Lemma~\ref{p5:B3ef:lem:open}(b).

\emph{Every contributing term is $u\pVw_{(\mathbf a;t)}\sigma u'^{-1}$ with $\mathbf a\in\pVEnt^\varrho$.} If
$\gamma\in\pVTerms_\ell\cap\pVTerms(c,s,c')$ has $\Amp^\flat_\gamma\ne0$, then $\gamma=u^{-1}\pVw_{\mathbf a}\tau u'$, and
$\pVlink(\pVw_{\mathbf a}\tau)=\ell=\pVlink(\pVw_{\mathbf 1}\sigma)$ forces $\tau=\sigma$ (\ref{p5:B3ef:I:link}). By
Lemma~\ref{p5:B3ef:lem:bigcell}(a,b), $\delta_l(\gamma)=a_0\cdots a_{l-1}$ ($a_\varrho:=t$, $1\le l\le\varrho+1$); these are
nonzero, lie in $\mathcal O_E$ (Lemma~\ref{p5:B3ef:lem:open}(a)) and satisfy $\pVabs{\Phi_v\delta_l}^2\le b^{270n^2}$
(\ref{p5:B3ef:I:unf}(d)). So $a_j=\delta_{j+1}/\delta_j\in\pVEnt$ for $j\le\varrho$; in particular $t\in\pVEnt$.
\emph{Conversely}, every $u\pVw_{(\mathbf a;t)}\sigma u'^{-1}$ lies in $\pVTerms_\ell$ (same link and $\Tdisc\ne0$), and
$(\mathbf a,u,u')\mapsto u\pVw_{(\mathbf a;t)}\sigma u'^{-1}$ is injective (Lemma~\ref{p5:B3ef:lem:bigcell}(d)). Summing the absolutely
convergent series first over $(u,u')$ and then over $\mathbf a$ gives \eqref{p5:B3ef:eq:headsum}.

\emph{Integrality off $\Sfin$.} $\pVw_{\mathbf a^0}$ commutes with $h_c\in H(\pVAf)$, so
$k=x_{c,c}(u_0)^{-1}\pVw_{\mathbf a^0}x_{c,c'}(\sigma)x_{c',c'}(u'_0)$. The left side lies in $K$, the entries $(a^0_j)^{-1}$ are
integral off $\Sfin$, and Lemma~\ref{p5:B3ef:lem:bigcell}(c), applied with $R$ = the finite adeles integral off $\Sfin$ and the minors
$a^0_0\cdots a^0_{l-1}$ (units of $R$), shows that $x_{c,c'}(\sigma)$ is integral off $\Sfin$ (uniqueness (d) identifies the
factors).
\end{proof}

\subsection{Local objects at the level places}\label{p5:B3ef:ss:local}

\subsubsection*{The finite Bessel vector and its orbital integrals}
$\sigma(u)$ denotes the sum of the simple-root entries of $u\in\sfU$ (the coefficients $u_{e_a,e_{a+1}}$, $a<\varrho$, and
$u_{e_\varrho,z}$). The \emph{finite Bessel function} $\chi\colon G(\pVES)\to\C$ is $\chi(uk)=\psi_\Sfin(\sigma(u)/M)$ for
$u\in\sfU(\pVES)$, $k\in K_\Sfin(M)$, and $\chi=0$ off $\sfU(\pVES)K_\Sfin(M)$; it is well defined because
$\psi_\Sfin(\sigma(u)/M)=1$ on $\sfU\cap K_\Sfin(M)$. It is right $K_\Sfin(M)$-invariant, $\pVabs\chi\le1$. Let $\mathsf Z$ be an
\emph{intermediate group}, $K_\Sfin(M)\le\mathsf Z\le K_\Sfin$, with fixed representatives $\alpha$ of the right cosets
$\mathsf Z/K_\Sfin(M)$. Its \emph{Bessel vector} is $W^{\mathsf Z}(y)=(\chi(y\alpha^{-1}))_{\alpha}$, and for $x\in G(\pVES)$
\begin{equation}\label{p5:B3ef:eq:OZ}
O_{\mathsf Z}(x)_{(\alpha,\alpha')}=\int_{G(\pVES)}W^{\mathsf Z}_\alpha(y)\,\overline{W^{\mathsf Z}_{\alpha'}(x^{-1}y)}\,d\mu_\Sfin(y).
\end{equation}

\begin{proposition}[\AnalysisTag{ANA}\enspace compact support; absolute convergence]\label{p5:B3ef:prop:compact}
Let $\mathcal N$ be a compact set of tuples $(a_0,\dots,a_{\varrho-1})$ of units of $\pVES$, stable under $\mathbf a\mapsto\mathbf a^*$. There is a compact set
$C\subset G(\pVES)$ (depending on $\mathcal N$ only) such that for every $\mathbf a\in\mathcal N$, $l\in\pVGfl(\pVES)$ and $x=\pVw_{\mathbf a}l^{-1}$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $y\in\sfU(\pVES)K_\Sfin$ and $x^{-1}y\in\sfU(\pVES)K_\Sfin$, then $y\in C$; in particular the integrand of
\eqref{p5:B3ef:eq:OZ} vanishes off $C$, so $O_{\mathsf Z}(x)$ converges absolutely and $\pVabs{O_{\mathsf Z}(x)_{(\alpha,\alpha')}}\le\mu_\Sfin(C)$;
\item for every $k\in K_\Sfin$ the set of pairs of cosets $w,w'\in\sfU(\pVES)/(\sfU\cap K_\Sfin(M))$ with $w^{-1}xw'\in kK_\Sfin(M)$
is finite;
\item there is a compact $C'\subset\pVGfl(\pVES)$ such that $O_{\mathsf Z}(\pVw_{\mathbf a}l^{-1})=0$ unless $l\in C'$ ($\mathbf a\in\mathcal N$);
\item the map $(\mathbf a,l)\mapsto O_{\mathsf Z}(\pVw_{\mathbf a}l^{-1})$ is locally constant on (units)$^\varrho\times\pVGfl(\pVES)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mathcal K$ be the set of $k\in K_\Sfin$ with $(\delta_l(k)/\delta_{l-1}(k))_{l\le\varrho}\in\mathcal N$; it is closed in the compact $K_\Sfin$ (the map
$k\mapsto(\delta_l(k))$ is continuous and $\mathcal N$ consists of units), hence compact. By Lemma~\ref{p5:B3ef:lem:bigcell}(c,e) (with $A=R=\pVES$) every
$k\in\mathcal K$ factors as $u(k)^{-1}\pVw_{\mathbf a(k)}\sigma(k)u'(k)$ with continuous factors; let $C_\sfU$ be the compact image of $k\mapsto u(k)$, and
$C=C_\sfU K_\Sfin$.
(a) Write $y=uk_1$, $x^{-1}y=u'k_2$ ($u,u'\in\sfU$, $k_i\in K_\Sfin$). Then $k:=u^{-1}xu'=k_1k_2^{-1}\in K_\Sfin$ and, by
Lemma~\ref{p5:B3ef:lem:bigcell}(a,b), $\delta_l(k)=\delta_l(\pVw_{\mathbf a}l^{-1})=a_0\cdots a_{l-1}$ ($l^{-1}\in\pVGfl$); so $k\in\mathcal K$, and by uniqueness
(Lemma~\ref{p5:B3ef:lem:bigcell}(d)) $u=u(k)\in C_\sfU$. Hence $y\in C$. If $W^{\mathsf Z}_\alpha(y)\ne0$ then $y\alpha^{-1}\in\sfU K_\Sfin(M)$, so
$y\in\sfU K_\Sfin$ ($\alpha\in K_\Sfin$); likewise for $x^{-1}y$. The integrand is bounded by $1$.
(b) If $w^{-1}xw'\in kK_\Sfin(M)\subset K_\Sfin$, then as in (a) $w\in C_\sfU$, and the same argument for $x^{-1}=\pVw_{\mathbf a^*}l$ (note
$w'^{-1}x^{-1}w\in K_\Sfin$, and $\mathbf a^*\in\mathcal N$) puts $w'$ in $C_\sfU$. A compact subset of $\sfU(\pVES)$ meets only
finitely many cosets of the open subgroup $\sfU\cap K_\Sfin(M)$.
(c) If $O_{\mathsf Z}(x)\ne0$, some $y$ has $y\in C$ and $y':=x^{-1}y\in C$ (apply (a) to $x^{-1}=\pVw_{\mathbf a^*}l$ and $y'$, noting $xy'=y$). Then
$l=y'y^{-1}\pVw_{\mathbf a}\in CC^{-1}\{\pVw_{\mathbf a}:\mathbf a\in\mathcal N\}$, a compact set; intersect with the closed subgroup $\pVGfl$.
(d) Fix $(\mathbf a,l)$ and a compact neighbourhood $\mathcal N$ of $\mathbf a$ (closed under $^*$); let $C$ be as above. For $\mathbf a'\in\mathcal N$ and
$s\in\pVGfl(\pVES)$ near $1$, the integrands of $O_{\mathsf Z}(\pVw_{\mathbf a'}(ls)^{-1})$ and $O_{\mathsf Z}(\pVw_{\mathbf a}l^{-1})$ vanish for $y\notin C$ by (a), and
$(\pVw_{\mathbf a'}s^{-1}l^{-1})^{-1}y=ls\pVw_{\mathbf a'}^{-1}y=(l\pVw_{\mathbf a}^{-1}y)\,g_y$ with $g_y=y^{-1}\pVw_{\mathbf a}s\pVw_{\mathbf a'}^{-1}y$. As $(\mathbf a',s)\to(\mathbf a,1)$,
$g_y\to1$ uniformly for $y\in C$, so $g_y\in K_\Sfin(M)$ for all $y\in C$ once $(\mathbf a',s)$ is close enough. $W^{\mathsf Z}$ is right $K_\Sfin(M)$-invariant;
hence the two integrands coincide.
\end{proof}

\begin{remark}
Proposition~\ref{p5:B3ef:prop:compact} closes the gap ``absolute convergence of the finite orbital integrals'' from the earlier outline.
The heads used below are units of $\pVES$ that are not integral at $\Sfin$ in general; the point is that the leading minors
of $k=u^{-1}xu'$ are \emph{fixed}, so the big-cell factors of $k$ range over a compact set. No convention ``a non-integrable
integral is $0$'' is needed anywhere in this section.
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace the Kloosterman sum is a finite orbital integral]\label{p5:B3ef:lem:kloo}
For $x\in G(\pVES)$ in the big cell with fixed minors as in Proposition~\ref{p5:B3ef:prop:compact} and $k\in K_\Sfin$ put
\[
\pVKl_\Sfin(x,k)=\sum_{(w,w')}\chi(w)\,\overline{\chi(w')},\qquad w,w'\in\sfU(\pVES)/(\sfU\cap K_\Sfin(M)),\ w^{-1}xw'\in kK_\Sfin(M)
\]
(a finite sum by Proposition~\ref{p5:B3ef:prop:compact}(b)). For an intermediate $\mathsf Z$ and cosets $\alpha,\alpha'$ with
$\alpha\alpha'^{-1}\in kK_\Sfin(M)$: $O_{\mathsf Z}(x)_{(\alpha,\alpha')}=\mu_\Sfin(K_\Sfin(M))\,\pVKl_\Sfin(x,k)$.
\end{lemma}

\begin{proof}
Write $K'=K_\Sfin(M)$. Substituting $y\mapsto y\alpha'$, $O_{\mathsf Z}(x)_{(\alpha,\alpha')}=\int\chi(y\alpha'\alpha^{-1})\overline{\chi(x^{-1}y)}dy$, and
$\chi(y\alpha'\alpha^{-1})=\chi(yk^{-1})$ since $\alpha'\alpha^{-1}\in K'k^{-1}=k^{-1}K'$ ($K'$ is normal in $K_\Sfin$). The integrand
$\Phi(y)=\chi(yk^{-1})\overline{\chi(x^{-1}y)}$ is right $K'$-invariant ($k$ normalises $K'$), of modulus $0$ or $1$, and integrable
(Proposition~\ref{p5:B3ef:prop:compact}(a)); so $\int\Phi=\mu_\Sfin(K')\sum_{q\in G/K',\,\Phi(q)\ne0}\Phi(q)$. If $\Phi(q)\ne0$ then $qk^{-1}\in wK'$ and
$x^{-1}q\in w'K'$ for unique cosets $w,w'$ of $\sfU\cap K'$ ($uk_1=u'k_2$ forces $u'^{-1}u\in\sfU\cap K'$), so $q\in xw'K'\cap wkK'$,
$w^{-1}xw'\in kK'$ and $\Phi(q)=\chi(w)\overline{\chi(w')}$; conversely such $(w,w')$ give $q=xw'K'$. These maps are inverse bijections.
\end{proof}

\subsubsection*{The index facts at the level places}

$\overline\sfU$, $\overline H$, $\Rbar$ denote the images in $\sfG$ of $\sfU(\pVAf)\cap K$, $H(\pVAf)\cap K$ and $\Rb(\pVAf)\cap K$
($\Rb=H\ltimes\sfU$).

\begin{lemma}[\NumberTag{LIN}\enspace index facts]\label{p5:B3ef:lem:index}
\textup{(a)} If $u\in\sfU(\pVAf)$, $h\in H(\pVAf)$ and $uh\in K$, then $h\in K$ and $u\in K$. Hence $\Rbar=\overline\sfU\cdot\overline H$,
$\overline\sfU\cap\overline H=1$, and $\pVabs{\Rbar}=\pVabs{\overline H}\,\pVabs{\overline\sfU}$.
\textup{(b)} $\pVabs{\overline\sfU}=M^{f\varrho(2k+2\varrho+1)}$; more precisely the reduction of $\sfU(\pVAf)\cap K$ at a chosen place $w$ is the full
group of block upper unitriangular matrices over $\mathbb F_w$ for the blocks of sizes $1,\dots,1,k+1,1,\dots,1$ ($\varrho$ ones on
each side), and $\overline\sfU$ is the product of these groups over $w\in W_0\cup W_1$.
\textup{(c)} $[\sfU(\pVOS):\sfU(\pVOS)\cap K_\Sfin(M)]=\pVabs{\overline\sfU}$ and $[H(\pVOS):H(\pVOS)\cap K_\Sfin(M)]=\pVabs{\overline H}$, where
$\sfU(\pVOS)=\sfU(\pVES)\cap K_\Sfin$, $H(\pVOS)=H(\pVES)\cap K_\Sfin$. In particular $\mu_H(H\cap K_\Sfin(M))=\pVabs{\overline H}^{-1}$.
\end{lemma}

\begin{proof}
(a) The lattice basis is adapted to the flag: it consists of $e_1,\dots,e_\varrho$, a basis of the middle space $X_0\oplus Ez$ (the
lattice basis modifies only $\langle x_k,z\rangle$), and $e^*_\varrho,\dots,e^*_1$. In it $u$ is block upper unitriangular and $h$ is
block diagonal with identity blocks except the middle one; so the diagonal blocks of $uh$ are those of $h$. If $uh$ and its inverse
are integral, so are $h$ and $h^{-1}=(uh)^{-1}u$'s diagonal blocks, and then $u=(uh)h^{-1}$. Reduction is a homomorphism, so
$\Rbar=\overline\sfU\,\overline H$. If $\pVred(u)=\pVred(h)$ then $u^{-1}h\in K(M)$; its diagonal blocks are $h$'s, so $h\in K(M)$ and
$\pVred(h)=1$. $\overline H$ normalises $\overline\sfU$, hence $\pVabs{\Rbar}=\pVabs{\overline H}\pVabs{\overline\sfU}$.
(b) Since $K=\prod_vK_v$ is the stabiliser of a lattice and the chosen places lie above distinct places of $F$ (no place is chosen
together with its conjugate), the reduction of $\sfU(\pVAf)\cap K$ is the product of the reductions of $\sfU(F_v)\cap K_v$ at the
places $v$ of $F$ below the chosen places. At such $v$, $E\otimes F_v=E_w\times E_{\bar w}$ and projection to the $w$-component
identifies $G(F_v)$ with $GL_r(E_w)$, $K_v$ with $GL_r(\mathcal O_w)$ (the lattice is self-dual) and $\sfU(F_v)$ with the block upper
unitriangular group of the flag, an affine space over $E_w$ whose integral points reduce onto the same group over $\mathbb F_w$. The
number of free entries is $\binom{2\varrho}2+2\varrho(k+1)=\varrho(2k+2\varrho+1)$, and $\pVabs{\mathbb F_w}=p_i$ for $w\in W_i$, $\pVabs{W_i}=f$.
(c) $K=\prod_vK_v$ and reduction only sees the components at the chosen places, which lie in $\Sfin$; so the image of
$\sfU(\pVOS)$ (as the $\Sfin$-component of $\sfU(\pVAf)\cap K$, completed by $1$ off $\Sfin$) is $\overline\sfU$, with kernel
$\sfU(\pVOS)\cap K_\Sfin(M)$ (an element integral off $\Sfin$ lies in $K(M)$ iff its $\Sfin$-component lies in $K_\Sfin(M)$, since $M$ is a
unit off $\Sfin$). The same holds for $H$, and $\mu_H(H(\pVOS))=1$.
\end{proof}

Put $\pVfl=\pVabs{\overline\sfU}^{-1}$ (it is the Haar measure of $\sfU(\pVOS)\cap K_\Sfin(M)$ when $\sfU(\pVOS)$ has measure $1$).

\subsubsection*{Scaled orbital integrals, fibre pairing, last-entry density}
For a head $\mathbf a$ of units of $\pVES$ put $\operatorname{hw}_\Sfin(\mathbf a)=\prod_{j<\varrho}\pVabs{a_j}_\Sfin^{d_j/2}$ and, for
$l\in\pVGfl(\pVES)$,
\[
\Xi_\Sfin(\mathbf a;l)=\operatorname{hw}_\Sfin(\mathbf a)\,O_{\mathsf Z}(\pVw_{\mathbf a}l^{-1})\in\C^{(\mathsf Z/K_\Sfin(M))^2}.
\]
For a matrix $R$ on a finite set $J$ and heads $\mathbf a_j$ ($j\in J$) put
$\pVhs(R;l)=\sum_{j,j'}R_{jj'}\langle\Xi_\Sfin(\mathbf a_j;l),\Xi_\Sfin(\mathbf a_{j'};l)\rangle$. The \emph{top quadric} is
$Q_\Sfin=\{e\in\pVES^r:e\perp e_a,e^*_a\ (a\le\varrho),\ h(e,e)=-N\}$. For $e=l^{-1}z$ with $l\in\pVGfl(\pVES)$ put
\[
\pVfp(\mathbf a,\mathbf a')(e)=\int_{H(\pVES)}\langle\Xi_\Sfin(\mathbf a;gl),\Xi_\Sfin(\mathbf a';gl)\rangle\,d\mu_H(g),
\]
and $\pVfp=0$ on the rest of $Q_\Sfin$. This is well defined: $l'^{-1}z=l^{-1}z$ means $l'l^{-1}\in H$, and $\mu_H$ is right invariant;
the integrand is bounded and vanishes unless $gl$ lies in the compact set $C'$ of Proposition~\ref{p5:B3ef:prop:compact}(c).

\begin{definition}[fibre measures]\label{p5:B3ef:def:GL}
Let $Q(y)=y^*y$ on $\pVES^k$ ($k\ge3$), with values in $\pVHerm(\pVES)$, and give $\pVHerm(\pVES)$ the Haar measure dual to
$\nu_\Sfin$ for the pairing $(b,\beta')\mapsto\psi_\Sfin(\tau b\beta')$. For $\beta\in\pVHerm(\pVES)$ with all components nonzero,
the \emph{fibre measure} $\mu_\beta$ is the measure on $Q^{-1}(\beta)$ with
\[
\int\Psi\,d\mu_\beta=\lim_{L}\ \vol(L)^{-1}\int_{Q^{-1}(\beta+L)}\Psi(y)\,dy
\]
for every locally constant compactly supported $\Psi$, the limit over open compact subgroups $L\subset\pVHerm(\pVES)$ shrinking to $0$.
\end{definition}

The limit exists and is attained for all small $L$: $Q$ is submersive at every $y$ with $Q(y)=\beta$ (as $y\ne0$, $dQ_y(x)=y^*x+x^*y$ is
onto), so by the $p$-adic implicit function theorem $Q^{-1}(\beta+L)\cap\operatorname{supp}\Psi$ is, for small $L$, a finite disjoint union of
products (piece of $Q^{-1}(\beta)$)$\times L$ in suitable analytic coordinates with constant Jacobian on each piece; this is the
Gelfand--Leray measure, i.e.\ the fibre measure $|\theta_\beta|_v$ of \cite[n$^\circ$~6, p.~13, formula~(7)]{Weil1965} at each place of
$\Sfin$ (the point $\beta$ lies in the image of the submersive locus, as just shown), taken relative to the Haar measure of
$\pVHerm(\pVES)$, which only rescales it. It is the measure used in the formal proof.

\begin{definition}[last-entry density, mass ratio]\label{p5:B3ef:def:led}
Let $\pi_\Sfin$ be the $\Sfin$-component of $\pi_N$ ($\pi_N\bar\pi_N=N$) and, for $t\in\pVES^\times$ with $\beta(t):=t\bar t/N-N$
having all components nonzero,
\[
\pVled_{\mathsf Z}(\mathbf a,\mathbf a')=\pVabs{\pi_\Sfin}_\Sfin^{-1}\int_{\pVES^k}\pVfp(\mathbf a,\mathbf a')\bigl(y-N^{-1}a_\varrho z\bigr)\,d\mu_{\beta(a_\varrho)}(y),
\qquad
\pVmr(\mathsf Z)=\frac{\mu_\Sfin(\mathsf Z)\,\mu_\Sfin(K_\Sfin(M))}{\pVfl^{\,2}} .
\]
\end{definition}

(For $y$ on the sphere $y^*y=\beta(t)$, the vector $e=y-N^{-1}tz$ satisfies $h(z,e)=t$ and $h(e,e)=\beta(t)-t\bar t/N=-N$, so $e\in Q_\Sfin$.)

\begin{lemma}[\AnalysisTag{ANA}\enspace independence of the Haar measure of $G(\pVES)$]\label{p5:B3ef:lem:muindep}
Replacing $\mu_\Sfin$ by $c\mu_\Sfin$ ($c>0$) multiplies $O_{\mathsf Z}$ and $\Xi_\Sfin$ by $c$, and $\pVhs$, $\pVfp$, $\pVled_{\mathsf Z}$, $\pVmr(\mathsf Z)$ by $c^2$.
In particular the top form $\pVled_{\mathsf Z}/\pVmr(\mathsf Z)$ of \ref{p5:B3ef:I:fin}, the iterated integrals $J_{\Sfin,i}$ determined from it by (S1), and
every inequality of \S\S\ref{p5:B3ef:ss:local}--\ref{p5:B3ef:ss:siegel} are independent of $\mu_\Sfin$.
\end{lemma}

\begin{proof}
Each $O_{\mathsf Z}$ is one integral against $\mu_\Sfin$; $\pVhs$ and $\pVfp$ are quadratic in $O_{\mathsf Z}$; $\pVled$ is linear in $\pVfp$ (the measures
$\mu_H$, $\mu_\beta$ are fixed); $\pVmr$ has two factors $\mu_\Sfin$. The inequalities below are homogeneous of degree $2$ on both sides
(Lemma~\ref{p5:B3ef:lem:psd}: $\mu_\Sfin(K_\Sfin(M))^2$ against $\pVhs$; Lemma~\ref{p5:B3ef:lem:massratio}: $\pVmr$ against $\mu_\Sfin(K_\Sfin(M))^2$).
\end{proof}

The normalisations that \emph{do} matter at $\Sfin$ are $\mu_H(H(\pVOS))=1$ (it enters $\pVfp$ and Lemma~\ref{p5:B3ef:lem:index}(c) with opposite
signs), $\vol(\pVOS)=1$ on $\pVES$ and $\pVES^k$, $\nu_\Sfin(\pVSkew(\pVOS))=1$ and the dual measure in Definition~\ref{p5:B3ef:def:GL}; they enter
Lemma~\ref{p5:B3ef:lem:localdensity} and the recursion of \ref{p5:B3ef:I:fin} in the same way.

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{ANA}\enspace the top floor]\label{p5:B3ef:lem:topfloor}
Let $R$ be positive semidefinite on a finite set $J$ and $\mathbf a_j$ ($j\in J$) heads of units of $\pVES$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\pVhs(R;l)=\sum_xv_x^*Rv_x\ge0$ with $v_x(j)=\Xi_\Sfin(\mathbf a_j;l)_x$, and $\sum_{j,j'}R_{jj'}\pVfp(\mathbf a_j,\mathbf a_{j'})(e)$ is real and $\ge0$ for every
$e\in Q_\Sfin$.
\item If $l_\theta\in\pVGfl(\pVES)$ ($\theta$ in a finite set) satisfy $l_\theta^{-1}z=e$ for all $\theta$, and $l_\theta l_{\theta'}^{-1}\in K_\Sfin(M)$ only for
$\theta=\theta'$, then $\mu_H(H\cap K_\Sfin(M))\sum_\theta\pVhs(R;l_\theta)\le\sum_{j,j'}R_{jj'}\pVfp(\mathbf a_j,\mathbf a_{j'})(e)$.
\item There is $\Psi\colon\pVES^r\to[0,\infty)$, locally constant with compact support, invariant under $H(\pVES)\cap K_\Sfin(M)$, with
$\Psi(e)=\sum_{j,j'}R_{jj'}\pVfp(\mathbf a_j,\mathbf a_{j'})(e)$ for $e\in Q_\Sfin$.
\item If all $\mathbf a_j$ have the same last entry $t$, then
$\sum_{j,j'}R_{jj'}\pVled_{\mathsf Z}(\mathbf a_j,\mathbf a_{j'})=\pVabs{\pi_\Sfin}_\Sfin^{-1}\int\Psi(y-N^{-1}tz)\,d\mu_{\beta(t)}(y)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Expand the inner products coordinatewise; each $v_x^*Rv_x\ge0$. Then $\sum R\pVfp(e)=\int_H\pVhs(R;gl)\,d\mu_H(g)\ge0$.
(b) Put $\beta_\theta=l_{\theta_0}l_\theta^{-1}\in H$ (both $l$'s send $z$ to $e$). For $g\in H$ with $g\beta_\theta\in K_\Sfin(M)\cap H$,
$\Xi_\Sfin(\mathbf a;gl_{\theta_0})=\Xi_\Sfin(\mathbf a;(g\beta_\theta)l_\theta)=\Xi_\Sfin(\mathbf a;l_\theta)$, because left translation of $l$ by
$k\in H\cap K_\Sfin(M)$ does not change $O_{\mathsf Z}(\pVw_{\mathbf a}l^{-1})$: $k$ commutes with $\pVw_{\mathbf a}$, normalises $\sfU$, preserves $\sigma(\cdot)$
(it fixes the $e_a$ and $z$) and lies in $K_\Sfin(M)$, so $W^{\mathsf Z}(k^{-1}y)=W^{\mathsf Z}(y)$. The sets $\{g:g\beta_\theta\in K_\Sfin(M)\}$ are
disjoint cosets of $H\cap K_\Sfin(M)$ (by the separation hypothesis), so
$\sum_{j,j'}R_{jj'}\pVfp(e)=\int_H\pVhs(R;gl_{\theta_0})d\mu_H\ge\sum_\theta\mu_H(H\cap K_\Sfin(M))\,\pVhs(R;l_\theta)$, the integrand being $\ge0$.
(c) The map $l\mapsto l^{-1}z$ from $\pVGfl(\pVES)$ to $Q_\Sfin$ is onto (Witt's theorem at each place of $\Sfin$; for a quadratic field extension this is \cite[Ch.~7, Thm.~9.1, p.~265]{Scharlau1985},
Witt's theorem for hermitian forms over a skew field with involution, after Witt \cite{Witt1937}; at a split place, where
$E_v=F_v\times F_v$ is not a field, Scharlau's statement does not apply as such, and we argue directly: a hermitian $E_v$-module of rank $k$ is
$W\oplus W^\vee$ for a $k$-dimensional $F_v$-space $W$, with $h((x,\xi),(x',\xi'))=(\xi(x'),\xi'(x))$, and its unitary group is $GL(W)$ acting by
$g(x,\xi)=(gx,\xi\circ g^{-1})$; so $h(v,v)$ is identified with $\xi(x)\in F_v$. Given $(x,\xi)$ and $(x',\xi')$ with $\xi(x)=\xi'(x')=a\ne0$
(here $a=-N$), take bases $x,w_2,\dots,w_k$ and $x',w_2',\dots,w_k'$ of $W$ with $w_i\in\ker\xi$, $w'_i\in\ker\xi'$; the $g$ with $gx=x'$, $gw_i=w'_i$
satisfies $\xi'\circ g=\xi$ (both vanish on the $w_i$ and take the value $a$ at $x$), so $g(x,\xi)=(x',\xi')$) and open (it is a submersion of
$p$-adic analytic manifolds), so every $e'$ near $e=l^{-1}z$ is $(ls)^{-1}z$ with $s$ near $1$. In the proof of
Proposition~\ref{p5:B3ef:prop:compact}(d) the element $g_y$ does not depend on $l$; hence $\Xi_\Sfin(\mathbf a;gls)=\Xi_\Sfin(\mathbf a;gl)$ for all $g$ once $s$ is
close to $1$, and $e\mapsto\sum R\pVfp(e)$ is locally constant on $Q_\Sfin$. By Proposition~\ref{p5:B3ef:prop:compact}(c) it vanishes off the compact set
$C'^{-1}z$; it is $\ge0$ by (a) and invariant under $H\cap K_\Sfin(M)$ (as in (b), $\pVfp(ke)=\pVfp(e)$ for
$k\in H\cap K_\Sfin(M)$). A locally constant function with compact support on the closed subset $Q_\Sfin$ of the totally disconnected space
$\pVES^r$ takes finitely many values on compact open subsets of $Q_\Sfin$, each of which is the trace of a compact open subset of
$\pVES^r$; this gives a locally constant extension $\Psi_0\ge0$ with compact support. Average over the compact group $H\cap K_\Sfin(M)$
to make it invariant (the average still extends, as the function on $Q_\Sfin$ is invariant).
(d) By definition and linearity (each $\pVfp$ is bounded with compact support on the sphere, and $\mu_\beta$ is finite on compacts),
$\sum R\pVled=\pVabs{\pi_\Sfin}^{-1}\int\sum R\pVfp(y-N^{-1}tz)\,d\mu_\beta(y)$, and the integrand equals $\Psi(y-N^{-1}tz)\ge0$.
\end{proof}

\subsection{Unfolding at the finite set of places}\label{p5:B3ef:ss:unfold}

The generic character of $\sfU(\pVA)$ is $\psi_\sfU(u)=\psi(-\sigma(u)/(M\varpi))$; it is trivial on $\sfU(E^+)$, and
$\psi_{\sfU,\infty}$ is the character of \ref{p5:B3ef:I:unf}(c).

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace the generic character at $\Sfin$; strong approximation]\label{p5:B3ef:lem:char}
\textup{(a)} If $u\in\sfU(E^+)$ and $y=h_c^{-1}uh_c$ is integral off $\Sfin$, then $\psi_{\sfU,f}(u)=\chi(y_\Sfin)$; in particular
$\psi_{\sfU,\infty}(u)=\overline{\chi(y_\Sfin)}$, and $\psi_{\sfU,\infty}(u)=1$ for $u\in\sfU_c(M)$.
\textup{(b)} For every $c$ and $w\in\sfU(\pVES)$ there is $u\in\sfU(E^+)$ with $h_c^{-1}uh_c$ integral off $\Sfin$ and
$(h_c^{-1}uh_c)_\Sfin\in w(\sfU(\pVES)\cap K_\Sfin(M))$.
\end{lemma}

\begin{proof}
(a) Conjugation by $h_c\in H(\pVAf)$ does not change the simple-root entries (they are coefficients along $e_a$ of $ue_{a+1}$
and $uz$, and $h_c$ fixes the $e_a$ and $z$), nor does the change to the lattice basis (it is internal to
$\langle x_k,z\rangle$). So $\psi_{\sfU,f}(u)=\psi_f(-\varpi^{-1}\sigma(y)/M)$. As $a=\sigma(y)/M$ is integral off $\Sfin$,
$a-\iota_\Sfin(a_\Sfin)\in\Ohat$, on which $x\mapsto\psi_f(-\varpi^{-1}x)$ is trivial ($\varpi^{-1}\Ohat$ is the codifferent); so
$\psi_{\sfU,f}(u)=\psi_\Sfin(a_\Sfin)=\chi(y_\Sfin)$. The rest follows from $\psi_\sfU(u)=1$ and $y_\Sfin\in K_\Sfin(M)$ for $u\in\sfU_c(M)$.
(b) $\sfU$ has a filtration by normal subgroups with successive quotients vector groups (the root subgroups ordered by height),
and $E$ is dense in $\pVAf$ (the approximation theorem); by induction along the filtration $\sfU(E^+)$ is dense in $\sfU(\pVAf)$.
The set $h_c\bigl(w(\sfU(\pVES)\cap K_\Sfin(M))\times\prod_{v\notin\Sfin}(\sfU\cap K_v)\bigr)h_c^{-1}$ is open and nonempty in $\sfU(\pVAf)$
($h_c$ normalises $\sfU(\pVAf)$); pick $u$ in it.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace orbit sum $=$ Kloosterman sum $\times$ archimedean orbital integral]\label{p5:B3ef:lem:unfold}
Let $\sigma\in\pVGfl(E^+)$, let $a_j$ ($j<\varrho$) be units off $\Sfin$, $\gamma=\pVw_{\mathbf a}\sigma$, and assume $x_{c,c'}(\gamma)$ integral
off $\Sfin$. For $k\in K$,
\[
\pVCA(c,\pVred k,c';\gamma)=\pVKl_\Sfin\bigl(x_{c,c'}(\gamma)_\Sfin,k_\Sfin\bigr)\cdot\pVJinf(\gamma),\qquad
\pVJinf(\gamma)=\int_{G_\infty}\Wb(y)\otimes\overline{\Wb(\gamma_\infty^{-1}y)}\,dy .
\]
\end{lemma}

\begin{proof}
\emph{(1) Terms.} For $y\in G(\pVAf)$ integral off $\Sfin$: $y\in K$ and $\pVred(y)=\pVred(k)$ iff $y_\Sfin\in k_\Sfin K_\Sfin(M)$ (reduction only
sees places in $\Sfin$, and $M$ is a unit off $\Sfin$).
\emph{(2)} If $u^{-1}\gamma u'\in\pVTerms(c,\pVred k,c')$ ($u,u'\in\sfU(E^+)$), then $x_{c,c}(u)$, $x_{c',c'}(u')$ are integral off $\Sfin$: write
$x_{c,c'}(u^{-1}\gamma u')=x_{c,c}(u)^{-1}\pVw_{\mathbf a}x_{c,c'}(\sigma)x_{c',c'}(u')$ and use Lemma~\ref{p5:B3ef:lem:bigcell}(c,d) over the
ring of adeles integral off $\Sfin$.
\emph{(3) Representatives.} By Lemma~\ref{p5:B3ef:lem:char}(b) choose, for each coset $w\in\sfU(\pVES)/(\sfU\cap K_\Sfin(M))$, $r_w\in\sfU(E^+)$ with
$x_{c,c}(r_w)$ integral off $\Sfin$ and $x_{c,c}(r_w)_\Sfin\in w$, and $r'_{w'}$ likewise for $c'$. Every $u$ with $x_{c,c}(u)$ integral off $\Sfin$
is uniquely $r_wv$ with $v\in\sfU_c(M)$ (by (1) with $k=1$).
\emph{(4) Orbits.} $\sfU_c(M)\times\sfU_{c'}(M)$ acts freely (Lemma~\ref{p5:B3ef:lem:bigcell}(d)) on the double coset $\sfU\gamma\sfU$ and preserves
$\pVTerms(c,\pVred k,c')$ ($K(M)$ is normal in $K$); each orbit in it contains exactly one $\delta_{w,w'}=r_w^{-1}\gamma r'_{w'}$.
\emph{(5) One orbit.} By \ref{p5:B3ef:I:unf}(a)--(c), substituting $y=v_\infty y_1$ and using Lemma~\ref{p5:B3ef:lem:char}(a),
$\sum_{v,v'}\Amp^\flat_{v\delta v'^{-1}}(c,c')=\pVJinf(\delta)$, absolutely.
\emph{(6) Phases.} $\pVJinf(u^{-1}\gamma u')=\overline{\psi_{\sfU,\infty}(u)}\psi_{\sfU,\infty}(u')\pVJinf(\gamma)$, and
$\overline{\psi_{\sfU,\infty}(r_w)}=\chi(w)$, $\psi_{\sfU,\infty}(r'_{w'})=\overline{\chi(w')}$ by Lemma~\ref{p5:B3ef:lem:char}(a).
\emph{(7) Condition.} With $x=x_{c,c'}(\gamma)_\Sfin$: $\delta_{w,w'}\in\pVTerms(c,\pVred k,c')$ iff $w^{-1}xw'\in k_\Sfin K_\Sfin(M)$.
\emph{(8)} The set of such $(w,w')$ is finite (Proposition~\ref{p5:B3ef:prop:compact}(b); the minors of $x$ are $a_0\cdots a_{l-1}$), so the
sum of (5)--(7) is $\pVKl_\Sfin(x,k_\Sfin)\pVJinf(\gamma)$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{ANA}]\label{p5:B3ef:cor:tensor}
In the situation of Lemma~\ref{p5:B3ef:lem:unfold}, for cosets $\alpha,\alpha'$ of $\mathsf Z/K_\Sfin(M)$ with $\alpha\alpha'^{-1}\in k_\Sfin K_\Sfin(M)$,
\[
\Xi_\Sfin\bigl(\mathbf a;x_{c,c'}(\sigma)_\Sfin^{-1}\bigr)_{(\alpha,\alpha')}\,\pVJinf(\pVw_{\mathbf a}\sigma)=\operatorname{hw}_\Sfin(\mathbf a)\,\mu_\Sfin(K_\Sfin(M))\,\pVCA(c,\pVred k,c';\pVw_{\mathbf a}\sigma).
\]
\end{corollary}

\begin{proof}
$\pVw_{\mathbf a}$ commutes with $h_c$, so $\pVw_{\mathbf a}x_{c,c'}(\sigma)_\Sfin=x_{c,c'}(\pVw_{\mathbf a}\sigma)_\Sfin$. Apply Lemmas~\ref{p5:B3ef:lem:kloo}
and~\ref{p5:B3ef:lem:unfold}.
\end{proof}

\subsection{Positivity}\label{p5:B3ef:ss:positivity}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{ANA}\enspace blocks are entries of a positive form]\label{p5:B3ef:lem:psd}
Fix $c,c'$, $\sigma\in\pVGfl(E^+)$ with $x_{c,c'}(\sigma)$ integral off $\Sfin$, $t=h(z,\sigma z)$, an intermediate $\mathsf Z$, heads $\mathbf a_j=(\mathbf a_j;t)$
($j\in J$ finite) whose entries are units off $\Sfin$, numbers $\lambda_j\ge0$ and $\mathsf w\in\R$ with $\lambda_j\operatorname{hw}_\Sfin(\mathbf a_j)=\mathsf w$, and
$R_{jj'}=\langle\lambda_j\pVJinf(\pVw_{\mathbf a_j}\sigma),\lambda_{j'}\pVJinf(\pVw_{\mathbf a_{j'}}\sigma)\rangle$. Let $n_i\in K$ ($i\in I$ finite) have
$(n_i)_\Sfin\in\mathsf Z$ and pairwise distinct reductions. Then, with $l=x_{c,c'}(\sigma)_\Sfin^{-1}$,
\[
\mu_\Sfin(K_\Sfin(M))^2\,\#(\mathsf Z/K_\Sfin(M))\sum_{i\in I}\mathsf w^2\Bigl\|\sum_j\pVCA\bigl(c,\pVred n_i,c';\pVw_{\mathbf a_j}\sigma\bigr)\Bigr\|^2\le\pVhs(R;l).
\]
\end{lemma}

\begin{proof}
$R$ is a Gram matrix. By Lemma~\ref{p5:B3ef:lem:topfloor}(a), $\pVhs(R;l)=\sum_xv_x^*Rv_x$ over $x\in(\mathsf Z/K_\Sfin(M))^2$, each term $\ge0$. For $i$ and a
coset $\alpha$ let $A_i\alpha$ be the coset of $(n_i)_\Sfin^{-1}\alpha$, so $\alpha(A_i\alpha)^{-1}\in(n_i)_\Sfin K_\Sfin(M)$. By
Corollary~\ref{p5:B3ef:cor:tensor}, $\sum_jv_{(\alpha,A_i\alpha)}(j)\lambda_j\pVJinf(\pVw_{\mathbf a_j}\sigma)=\mathsf w\,\mu_\Sfin(K_\Sfin(M))\sum_j\pVCA(c,\pVred n_i,c';\pVw_{\mathbf a_j}\sigma)$,
whose squared norm is $v^*_{(\alpha,A_i\alpha)}Rv_{(\alpha,A_i\alpha)}$. The map $(i,\alpha)\mapsto(\alpha,A_i\alpha)$ is injective ($A_i\alpha=A_{i'}\alpha$ means
$\pVred n_i=\pVred n_{i'}$). Sum over its image and drop the other terms.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{LIN}\enspace separation]\label{p5:B3ef:lem:sep}
Let $\sigma_1,\sigma_2\in\pVGfl(E^+)$ with $\sigma_1z=\sigma_2z$, and $c,c'_1,c'_2\in\Cl$ with $x_{c,c'_i}(\sigma_i)$ integral off $\Sfin$ and
$x_{c,c'_1}(\sigma_1)_\Sfin^{-1}x_{c,c'_2}(\sigma_2)_\Sfin\in K_\Sfin(M)$. Then $c'_1=c'_2$ and $\sigma_1=\sigma_2$.
\end{lemma}

\begin{proof}
$g=\sigma_1^{-1}\sigma_2\in\pVGfl(E^+)$ fixes $z$, so $g\in H(E^+)$; $y=h_{c'_1}^{-1}gh_{c'_2}\in H(\pVAf)$ is integral off $\Sfin$ with
$y_\Sfin\in K_\Sfin(M)$, so $y\in K(M)\cap H=L_X$ (Part~III, Lemma~\xref{p3:lem:sourcelevel}(b): the source level is the preimage of $K(M)$). Hence $c'_1=c'_2=:c'$ and
$g\in H(E^+)\cap h_{c'}L_Xh_{c'}^{-1}=\{1\}$ (the source level is free; Part~III, Lemma~\xref{p3:lem:neatlevel}).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the mass ratio at $\Sfin$]\label{p5:B3ef:lem:massratio}
For every intermediate $\mathsf Z$, with $\mathsf D=\pVabs{\Rbar}\,\pVabs{\overline\sfU}$,
\[
\pVmr(\mathsf Z)\le\mu_H(H\cap K_\Sfin(M))\cdot\mu_\Sfin(K_\Sfin(M))^2\cdot\#(\mathsf Z/K_\Sfin(M))\cdot\mathsf D,\qquad a_*=\mathsf D\,\pVabs\Cl\,c_S .
\]
\end{lemma}

\begin{proof}
$\mathsf Z$ is the disjoint union of $\#(\mathsf Z/K_\Sfin(M))$ cosets of $K_\Sfin(M)$, and thus $$\pVmr(\mathsf Z)=\#(\mathsf Z/K_\Sfin(M))\,\mu_\Sfin(K_\Sfin(M))^2\,\pVabs{\overline\sfU}^2.$$
By Lemma~\ref{p5:B3ef:lem:index}(a),(c), $\pVabs{\overline\sfU}^2=\mu_H(H\cap K_\Sfin(M))\,\pVabs{\overline H}\,\pVabs{\overline\sfU}^2=\mu_H(H\cap K_\Sfin(M))\,\pVabs{\Rbar}\,\pVabs{\overline\sfU}$.
(So the inequality is an equality.)
\end{proof}

For the weights: if $a_j$ ($j<\varrho$) are units off $\Sfin$ and $\pVabs{\Phi_vt}>N$ for all $v$, then by \eqref{p5:B3ef:eq:product}
$\pVabs{a_j}_\Sfin^{1/2}=\prod_v\pVabs{\Phi_va_j}^{-1}$, the factors $\pVabs{\Phi_va_j}^{d_j}$ cancel, $s_v(\varrho)=1/N$ and $d_j=(k-1)+2(\varrho-j)$; so
\begin{equation}\label{p5:B3ef:eq:weights}
\pVwt(\mathbf a)\,\operatorname{hw}_\Sfin(\mathbf a)=\mathfrak r\sqrt{G_t}\qquad(\mathbf a=(\mathbf a;t)).
\end{equation}
For $\sigma\in\pVGfl(E^+)$ with $h(z,\sigma z)=t$ and heads $\mathbf a,\mathbf a'$ with last entry $t$, $\Wb=\bigotimes_v\Wb_v$, the product Haar measure, and
$(\pVw_{\mathbf a}\sigma)_{\infty,v}=\pVw_{x_v(\mathbf a)}\sigma_{\infty,v}$ with $Z(\sigma_{\infty,v})_{\varrho\varrho}=x_v(\mathbf a)_\varrho$ give, by \eqref{p5:B3ef:eq:realtop},
\begin{equation}\label{p5:B3ef:eq:archgram}
\bigl\langle\pVwt(\mathbf a)\pVJinf(\pVw_{\mathbf a}\sigma),\pVwt(\mathbf a')\pVJinf(\pVw_{\mathbf a'}\sigma)\bigr\rangle=\prod_vJ_{v,\varrho+1}\bigl(x_v(\mathbf a),x_v(\mathbf a')\bigr)=:R^\infty_{\mathbf a\mathbf a'}(t),
\end{equation}
which does not depend on $\sigma$.

\begin{proposition}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace fibre bound]\label{p5:B3ef:prop:fibre}
Let $\mathsf Z$ be intermediate, $c\in\Cl$, $t\in\pVEnt$ with $\pVabs{\Phi_vt}>N$ for all $v$, and $(c'_i,s_i,\sigma_i,n_i)_{i\in I}$ a finite family of
distinct quadruples with $\sigma_i\in\pVGfl(E^+)$, $h(z,\sigma_iz)=t$, $x_{c,c'_i}(\sigma_i)$ integral off $\Sfin$, $n_i\in K$, $\pVred n_i=s_i$,
$(n_i)_\Sfin\in\mathsf Z$, and all $\sigma_iz$ equal to $\omega-(t/N)z$. Let $\Psi$ be the function of Lemma~\ref{p5:B3ef:lem:topfloor}(c) for $R=R^\infty(t)$ on
$J=\pVEnt^\varrho$ and the heads $((\mathbf a;t))_\Sfin$. Then with $e=(h_c^{-1}\omega-N^{-1}tz)_\Sfin$,
\[
G_t\,\frac{\pVmr(\mathsf Z)}{\mathsf D}\sum_{i\in I}\mathfrak r^2\Bigl\|\sum_{\mathbf a\in\pVEnt^\varrho}\pVCA\bigl(c,s_i,c'_i;\pVw_{(\mathbf a;t)}\sigma_i\bigr)\Bigr\|^2\le\Psi(e).
\]
\end{proposition}

\begin{proof}
Group $I$ by $\theta=(c'_i,\sigma_i)$; within a group the $s_i$ are distinct. Lemma~\ref{p5:B3ef:lem:psd} with $\lambda=\pVwt$, $\mathsf w=\mathfrak r\sqrt{G_t}$
\eqref{p5:B3ef:eq:weights}, $R=R^\infty(t)$ \eqref{p5:B3ef:eq:archgram} and $l_\theta=x_{c,c'}(\sigma)_\Sfin^{-1}$ bounds each group by $\pVhs(R;l_\theta)$. Each
$l_\theta\in\pVGfl(\pVES)$ has $l_\theta^{-1}z=(h_c^{-1}\sigma z)_\Sfin=e$ ($h_{c'}$ fixes $z$), and by Lemma~\ref{p5:B3ef:lem:sep} the $l_\theta$ lie in distinct cosets of
$K_\Sfin(M)$. Lemma~\ref{p5:B3ef:lem:topfloor}(b) and Lemma~\ref{p5:B3ef:lem:massratio} give the claim ($e\in Q_\Sfin$ by Lemma~\ref{p5:B3ef:lem:open}(b)).
\end{proof}

\subsection{Siegel's formula as an upper bound}\label{p5:B3ef:ss:siegel}

\subsubsection*{Siegel's formula for one vector}
Let $V_k=E^k$ with $(x,y)=x^*y$ and $H_k=U(V_k)$; it is anisotropic over $F$ and compact at every infinite place. Measures on
$H_k(\pVAf)$ are those of Part~III, Definition~\xref{p3:def:measures}: the stabiliser $K_0$ of $\Ohat^k$ has volume $1$. For an open
compact $K\subset H_k(\pVAf)$ with classes $\Cl_K=H_k(F)\backslash H_k(\pVAf)/K$, representatives $h_c$ and
$\Gamma_c=H_k(F)\cap h_cKh_c^{-1}$ (finite), put $\mass(K)=\sum_c1/\#\Gamma_c$; so $\mass(K_0)=\mass_k$. By Part~III, Definition~\xref{p3:def:classes}, a class sum at level $K$ equals $\vol(K)^{-1}$ times the integral over the quotient, for \emph{every} open compact
$K$; applied to $F=1$ at $K$ and at $K_0$ this gives $\vol(K)\mass(K)=\vol(K_0)\mass_k=\mass_k$, hence $\mass(K)=[K_0:K]\,\mass_k$ when
$K\subset K_0$, and $\mass(K)=\#\Cl_K$ if $K$ is free. (Part~III's Lemma~\xref{p3:lem:classcount} assumes $K$ normal in $K_0$; we do not need it.) For $\Phi_0$ on $\pVAf^k$ and $\alpha\in F$ put
\[
P_f(z)=\int_{\pVAf^k}\Phi_0(x)\,\psi_f\bigl(\tfrac12z(x^*x-\alpha)\bigr)\,dx\quad(z\in\pVHerm(\pVAf)),\qquad\delta(\Phi_0,\alpha)=\int_{\pVHerm(\pVAf)}P_f(z)\,dz,
\]
with $dx$ and $dz$ as in \S\ref{p5:B3ef:ss:constants}.

\begin{theorem}[\AnalysisTag{ANA}\enspace Siegel's formula, class-sum form]\label{p5:B3ef:thm:siegel}
Let $k\ge3$, $K\subset H_k(\pVAf)$ open compact, $\Phi_0\ge0$ locally constant, compactly supported and $K$-invariant, $\alpha\in F$ totally
positive, and assume $P_f\in L^1(\pVHerm(\pVAf))$. Then $\sum_{x\in E^k,\,x^*x=\alpha}\Phi_0(h^{-1}x)$ converges for every $h$, and
\[
\sum_{c\in\Cl_K}\frac1{\#\Gamma_c}\sum_{x^*x=\alpha}\Phi_0(h_c^{-1}x)=\mass(K)\,\pVabs{D_E}^{1/4}\prod_{v\in\Phi}\frac{\pi^k\alpha_v^{k-1}}{(k-1)!}\cdot\delta(\Phi_0,\alpha),
\qquad\alpha_v=\Phi_v(\alpha).
\]
\end{theorem}

\begin{proof}
\emph{Step 1 (Weil's theorem).} We apply \cite{Weil1965}, Th\'eor\`eme~5 (pp.~76--77) and formula~(41), with $k_{\mathrm{Weil}}=F$, the
algebra $E$ with its involution (type (I$_2$), $\varepsilon=\frac12$, p.~41), $X=V_k$ of rank $n=1$ and dimension $m=k$. Condition (B),
$m>2n+4\varepsilon-2=2$, holds since $k\ge3$. The hypotheses ``$U(0)_v\ne\emptyset$ for some $v$ and $G'_v$ transitive on $U(i)_v$'' hold
with $G'_v=G_v$ at any finite place (a hermitian space of dimension $\ge3$ over a local field is isotropic, and Witt's theorem gives
transitivity). For a $p$-adic quadratic extension $K/k$: a hermitian form is isotropic if and only if its trace form over $k$ is
\cite[Ch.~10, Thm.~1.1(i), p.~348]{Scharlau1985}, which here has dimension $2k\ge6$, and quadratic forms of dimension $\ge5$ over a
$p$-adic field are isotropic (loc.\ cit., Ch.~6, Thm.~4.2, p.~217); Witt's
theorem is loc.\ cit., Ch.~7, Thm.~9.1, p.~265; at a split place $G_v\cong GL_k(F_v)$, in the notation $X_v=W\oplus W^\vee$ of the proof of Lemma~\ref{p5:B3ef:lem:topfloor}(c): Weil's $U(i)_v$ consists of
points of maximal rank, so $(x,0)$ is not a point of $U(0)_v$, but $U(0)_v$ contains $(x,\xi)$ with $x\ne0$, $\xi\ne0$, $\xi(x)=0$ (it exists since $k\ge2$), and
these points form one $GL(W)$-orbit (take bases $x,w_2,\dots,w_k$ of $W$ with $x,w_2,\dots,w_{k-1}$ a basis of $\ker\xi$ and $\xi(w_k)=1$, and the same for
$(x',\xi')$; the $g$ matching them satisfies $\xi'\circ g=\xi$); transitivity on the vectors of a given non-zero length is proved in the proof of
Lemma~\ref{p5:B3ef:lem:topfloor}(c). (For $U(0)_v\ne\emptyset$ one place suffices, and an inert place, where Scharlau applies, would also do.) $V_k$ is anisotropic, so the theta integral converges absolutely (\cite{Weil1965}, Prop.~8, p.~75). With $\nu$ the Haar
measure of $H_k(\pVA)/H_k(F)$ of total mass $1$ (n$^\circ$~51, p.~75), formula (41) states, for $\Phi\in\mathcal S(V_k(\pVA))$ and the
variety $U(\alpha)$ of vectors with $x^*x=\alpha$,
\[
\int\sum_{\xi\in U(\alpha)_F}\Phi(u\xi)\,d\nu(u)=\int\Phi\,d\mu_\alpha ,
\]
where $\mu_\alpha=\pVabs{\theta_\alpha}_{\pVA}$ is the measure of Th\'eor\`eme~2 (p.~63): the product of the local Gelfand--Leray measures
$\pVabs{dx/d\beta}_v$, with trivial convergence factors, of a rational gauge $dx$ on $V_k$ relative to a rational gauge $d\beta$ on $F$.
By the product formula $\mu_\alpha$ is the Gelfand--Leray measure of the canonical measure of $V_k(\pVA)$ (the Haar measure for which
$V_k(F)$ has covolume $1$) relative to the canonical measure of $\pVA_F$; replacing $x^*x$ by a rational multiple does not change it.

\emph{Step 2 (left side).} Take $\Phi=\Phi_\infty\otimes\Phi_0$ with $\Phi_\infty(x)=\exp(-\sum_v\pVabs{x_v}^2)$, invariant under the
compact $H_{k,\infty}$. With Part~III's measure on $H_k(\pVAf)$ times the probability measure on $H_{k,\infty}$, $H_k(F)\backslash H_k(\pVA)$
has volume $\sum_c\vol(K)/\#\Gamma_c=\vol(K)\mass(K)=\mass_k$, so $\nu$ is this measure divided by $\mass_k$; and
$\sum_\xi\Phi(h^{-1}\xi)=e^{-\mathrm{Tr}\alpha}\sum_\xi\Phi_0(h_c^{-1}\xi)$ for $h\in H_k(F)h_cKH_{k,\infty}$. So the left side of (41) is
$e^{-\mathrm{Tr}\alpha}\mass(K)^{-1}\sum_c\#\Gamma_c^{-1}\sum_{x^*x=\alpha}\Phi_0(h_c^{-1}x)$ (using $\vol(K)=\mass_k/\mass(K)$). Absolute convergence of
the theta integral gives the convergence of the inner sums.

\emph{Step 3 (canonical measures).} Our measure $dx$ on $V_k(\pVA)$ (Lebesgue on each $\C$, \eqref{p5:B3ef:eq:volO} on $\pVAf$) gives
$V_k(F)$ covolume $1$; it is canonical. On $\pVA_F$ the canonical measure is Lebesgue measure in the coordinates $\Phi_v(\beta)$ times the
self-dual measure $d\beta^{\mathrm{sd}}$ of $\pVA_{F,f}$ for $\psi_F$. Hence $\mu_\alpha=\prod_v\mu_{\alpha,v}\otimes\mu^{\mathrm{sd}}_{\alpha,f}$, where
$\mu_{\alpha,v}$ is the Gelfand--Leray measure of Lebesgue measure on $\C^k=\R^{2k}$ relative to Lebesgue measure for $x\mapsto\pVabs x^2$,
and $\mu^{\mathrm{sd}}_{\alpha,f}$ that of $dx$ on $\pVAf^k$ relative to $d\beta^{\mathrm{sd}}$. Since $\vol\{\pVabs x^2\le\alpha\}=\pi^k\alpha^k/k!$,
$\int_{\C^k}e^{-\pVabs x^2}d\mu_{\alpha,v}=e^{-\alpha_v}\pi^k\alpha_v^{k-1}/(k-1)!$.

\emph{Step 4 (the finite density).} For $z,\beta\in\pVA_{F,f}$, $\psi_f(\frac12z\beta)=\psi_{F,f}(z\beta)$ ($\psi_E=\psi_F\circ\mathrm{Tr}_{E/F}$). Since
$E/F$ is unramified, $\pVHerm(\pVAf)\cap\widehat{\mathfrak d}_E^{-1}=\widehat{\mathfrak d}_F^{-1}$, which has $d\beta^{\mathrm{sd}}$-volume
$\pVabs{d_F}^{-1/2}[\widehat{\mathfrak d}_F^{-1}:\Ohat_F]=\pVabs{d_F}^{1/2}$; so $dz=\pVabs{d_F}^{-1/2}d\beta^{\mathrm{sd}}$, and the measure dual to $dz$ for
$\psi_{F,f}(z\beta)$ is $\pVabs{d_F}^{1/2}d\beta^{\mathrm{sd}}$. By Fourier inversion in the form of Lemma~\ref{p5:B3ef:lem:localdensity} below (stated there for a finite set of places; it extends to $\pVAf$ as follows. $\Phi_0$ is a finite linear combination of indicators of
products $\prod_w(x_w+L_w)$ of local cosets, with $L_w$ the standard lattice for almost all $w$; $P_f$ is then a product of local factors and
lies in $L^1$ by assumption. Take the limit over the open compact subgroups $L\subset\pVHerm(\pVAf)$ that are standard at almost all places:
the local identity holds at each of the finitely many non-standard places and is trivial, with both sides equal, at the standard ones, so
integrating $P_f$ over $L^\perp$ and letting $L\to0$ gives the identity on $\pVAf$ by dominated convergence), $\delta(\Phi_0,\alpha)$ is the integral of $\Phi_0$ against the Gelfand--Leray
measure relative to $\pVabs{d_F}^{1/2}d\beta^{\mathrm{sd}}$, i.e.\ $\delta(\Phi_0,\alpha)=\pVabs{d_F}^{-1/2}\int\Phi_0\,d\mu^{\mathrm{sd}}_{\alpha,f}$. As $E/F$ is
unramified, $\pVabs{d_F}^{1/2}=\pVabs{D_E}^{1/4}$.

\emph{Step 5.} Equate Steps~2--4 and cancel $e^{-\mathrm{Tr}\alpha}$.
\end{proof}

\begin{remark}[where a wrong constant could enter]\label{p5:B3ef:rem:siegelconst}
Weil's identity has no free constant (vol $=1$ on the left, canonical measures on the right). The constants of
Theorem~\ref{p5:B3ef:thm:siegel} come from three conversions: the class sum against Part~III's volume ($\mass(K)$, Step~2), the
canonical measure of $\pVA_F$ against $dz$ (the factor $\pVabs{D_E}^{1/4}$, Step~4) and the archimedean sphere volume (Step~3). A slip
in any of them appears as $c^f$ in the mass ratio of Proposition~\ref{p5:prop:massratio} and, through the telescoping in (F7), as
$c^{(2\varrho+1)f}$: fatal. The bridge Steps~2--4 is not in Weil's text. The formal proof
derives the same identity from its own Siegel--Weil formula; the two agree.
\end{remark}

\subsubsection*{Gauss sums}
For an ideal-like set $\mathfrak c(z)=\{\rho\in\Ohat:\psi_f(z\rho t)=1\ \forall t\in\Ohat\}$ (an ideal of finite index for
$z\in\pVHerm(\pVAf)$) and $\zeta_{\Ohat}(s)=\sum_I[\Ohat:I]^{-s}$ (sum over ideals of finite index; $=\zeta_E(s)$, as $I\mapsto I\cap\mathcal O_E$ is
an index-preserving bijection onto the nonzero ideals of $\mathcal O_E$):

\begin{lemma}[\NumberTag{AN}\enspace zeta values]\label{p5:B3ef:lem:zeta}
If $u,v,j\in\N$ and $j[E:\Q]\le2^v$, then $\zeta_E(u+v+4)^j\le1+2^{-u}$.
\end{lemma}

\begin{proof}
Let $s=u+v+4$. $\log\zeta_E(s)=\sum_{\mathfrak p}-\log(1-\pVNm\mathfrak p^{-s})\le2\sum_{\mathfrak p}\pVNm\mathfrak p^{-s}$; at most $[E:\Q]$ primes lie over each
rational prime $p$, each of norm $\ge p$; so $\log\zeta_E(s)\le2[E:\Q]\sum_{m\ge2}m^{-s}\le2[E:\Q]\cdot2^{2-s}$. Hence
$j\log\zeta_E(s)\le2^{-u-1}$ and $\zeta_E(s)^j\le e^{2^{-u-1}}\le1+2^{-u}$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace $L^1$ bound for Gauss sums]\label{p5:B3ef:prop:gauss}
Let $m\ge1$, $\mu\in\N$ with $\zeta_E(\mu)\le2$ and $2(\mu+1)\le m$. For $\Gamma\in\pVAf$ put
$G(z)=\int_{\Ohat^m}\psi_f(\frac12z(w^*w-\Gamma))\,dw$. Then $\int_{\pVHerm(\pVAf)}\pVabs{G(z)}\,dz\le\zeta_E(\mu)\vol(\Ohat)^m$, uniformly in $\Gamma$.
\end{proposition}

\begin{proof}
(i) \emph{Weyl differencing} (\cite{Weyl1916}): $[\Ohat:\mathfrak c(z)]^m\pVabs{G(z)}^2\le\vol(\Ohat)^{2m}$. Indeed $\pVabs G^2=\int_{\Ohat^m}\mathrm{corr}(d)\,dd$ with
$\mathrm{corr}(d)=\int_{\Ohat^m}\overline{\Psi(w)}\Psi(w+d)\,dw$, $\Psi(w)=\psi_f(\frac12z(w^*w-\Gamma))$. If some $d_i\notin\mathfrak c'(z)=\{\rho:\psi_f(z\rho t)=1\ \forall t\}$,
pick $t$ with $\psi_f(zd_it)\ne1$; translating $w$ by $\bar te_i$ multiplies the integrand by $\psi_f(\frac12z(td_i+\bar t\bar d_i))=\psi_f(zd_it)$, so
$\mathrm{corr}(d)=0$. Hence $\pVabs G^2\le(\vol(\mathfrak c(z))\vol(\Ohat))^m$ and $\vol(\mathfrak c(z))=\vol(\Ohat)/[\Ohat:\mathfrak c(z)]$.
(ii) \emph{Counting:} the $z$ with $\mathfrak c(z)=I$ (index $y$) define the same character of $\Ohat/I$ up to $y$ choices, so lie in at most $y$ cosets
of $\pVHerm(\pVAf)\cap\widehat{\mathfrak d}_E^{-1}$ (volume $1$). With (i) and $m\ge2(\mu+1)$, $\int_{\mathfrak c(z)=I}\pVabs G\le y\cdot y^{-m/2}\vol(\Ohat)^m\le y^{-\mu}\vol(\Ohat)^m$.
Sum over $I$.
\end{proof}

\begin{corollary}[\AnalysisTag{ANA}\enspace the singular series off $\Sfin$]\label{p5:B3ef:cor:offS}
Under (F1) and $(\varrho+1)[E:\Q]\le2^{2\varrho}$: for every $\Gamma\in\pVAf$, $\int_{\pVHerm(\pVAf)}\pVabs{G(z)}dz\le(1+b^{-6})\vol(\Ohat)^k$ for the Gauss sum
$G$ of $\Ohat^k$.
\end{corollary}

\begin{proof}
Lemma~\ref{p5:B3ef:lem:zeta} with $u=\varrho$, $v=2\varrho$, $j=1$ gives $\zeta_E(3\varrho+4)\le1+2^{-\varrho}\le\min(2,1+b^{-6})$ by (F1). Apply
Proposition~\ref{p5:B3ef:prop:gauss} with $\mu=3\varrho+4$; $2(3\varrho+5)\le k$ follows from $1000(2\varrho+2)^9\le k$.
\end{proof}

\subsubsection*{Factorisation at $\Sfin$}
For $b\in\pVSkew(\pVES)$ put $\iota^\sharp(b)=-\varpi^{-1}\iota_\Sfin(b)\in\pVHerm(\pVAf)$, and $L(z)=(-\varpi z)_\Sfin\in\pVSkew(\pVES)$ for $z\in\pVHerm(\pVAf)$;
$L\circ\iota^\sharp=\mathrm{id}$. Let $\mathcal D=L^{-1}(\pVSkew(\pVOS))$, an open subgroup of $\pVHerm(\pVAf)$.

\begin{lemma}[\NumberTag{AUT}\enspace phase at $\Sfin$]\label{p5:B3ef:lem:phase}
For $b\in\pVSkew(\pVES)$ and $Y\in\pVAf$ with $\bar Y=Y$: $\psi_f(\frac12\iota^\sharp(b)Y)=\psi_\Sfin(\tau bY_\Sfin)$.
\end{lemma}

\begin{proof}
Let $\xi=\tau bY_\Sfin$, $W=-\varpi^{-1}\iota_\Sfin(\xi)$. Then $\xi-\bar\xi=(\tau+\bar\tau)bY_\Sfin=bY_\Sfin$ and $W+\bar W=\iota^\sharp(b)Y$. As $\psi_f$ is invariant
under conjugation, $\psi_f(\frac12(W+\bar W))=\psi_f(W)=\psi_\Sfin(\xi)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace factorisation of the density]\label{p5:B3ef:lem:factor}
Let $\Psi\ge0$ be locally constant with compact support on $\pVES^k$, $\Phi_0(x)=\Psi(x_\Sfin)\one[x\text{ integral off }\Sfin]$ on $\pVAf^k$, $\beta\in F$,
$\beta'=\beta-\iota_\Sfin(\beta_\Sfin)$. Then $P_f\in L^1$ and $\delta(\Phi_0,\beta)=A_{\mathrm{off}}\cdot A_\Sfin$, where
\[
A_{\mathrm{off}}=\int_{\mathcal D}\int_{\Ohat^k}\psi_f\bigl(\tfrac12z(w^*w-\beta')\bigr)dw\,dz,\qquad
A_\Sfin=\int_{\pVSkew(\pVES)}\int_{\pVES^k}\Psi(y)\,\psi_\Sfin\bigl(\tau b(y^*y-\beta_\Sfin)\bigr)dy\,d\nu_\Sfin(b).
\]
\end{lemma}

\begin{proof}
\emph{Frequencies.} $L$ induces a bijection $\pVHerm(\pVAf)/\mathcal D\cong\pVSkew(\pVES)/\pVSkew(\pVOS)$, and $\nu_\Sfin(\pVSkew(\pVOS))=1$; so for integrable $g$,
$\int_{\pVHerm}g=\int_{\pVSkew(\pVES)}\int_{\mathcal D}g(\iota^\sharp(b)+z')\,dz'\,d\nu_\Sfin(b)$.
\emph{Vectors.} The support of $\Phi_0$ lies in $\iota_\Sfin(\pVES^k)+\Ohat^k$, and $x=\iota_\Sfin(y)+w$ is unique up to $(y,w)\mapsto(y+o,w-\iota_\Sfin(o))$,
$o\in\pVOS^k$; with $\vol(\pVOS^k)=1$, $\int g=\int_{\pVES^k}\int_{\Ohat^k}g(\iota_\Sfin(y)+w)\,dw\,dy$.
\emph{Phase.} For $z=\iota^\sharp(b)+z'$ ($b':=L(z')\in\pVSkew(\pVOS)$) and $x=\iota_\Sfin(y)+w$, $y'=y+w_\Sfin$: $x^*x-\beta=(w^*w-\beta')+\iota_\Sfin(y'^*y'-w_\Sfin^*w_\Sfin-\beta_\Sfin)$,
and by Lemma~\ref{p5:B3ef:lem:phase}
$\psi_f(\frac12z(x^*x-\beta))=\psi_f(\frac12z'(w^*w-\beta'))\,\psi_\Sfin(\tau(b+b')(y'^*y'-\beta_\Sfin))$, the factor $\overline{\psi_\Sfin(\tau b'w_\Sfin^*w_\Sfin)}$ being $1$.
\emph{Conclusion.} Hence $P_f(\iota^\sharp(b)+z')=a(z')c(b+b')$ with $a(z')=\int_{\Ohat^k}\psi_f(\frac12z'(w^*w-\beta'))dw$, $c(b)=\int\Psi(y)\psi_\Sfin(\tau b(y^*y-\beta_\Sfin))dy$.
$a\in L^1(\mathcal D)$ by Proposition~\ref{p5:B3ef:prop:gauss} and $c\in L^1$ by Lemma~\ref{p5:B3ef:lem:localdensity}; Fubini and the substitution $b\mapsto b-b'$ give
$\int\pVabs{P_f}=\pVnorm a_1\pVnorm c_1<\infty$ and $\delta=\int_{\mathcal D}a\cdot\int c$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace local density at $\Sfin$]\label{p5:B3ef:lem:localdensity}
Let $\Psi\ge0$ be locally constant with compact support on $\pVES^k$, $k\ge3$, and $\beta\in\pVHerm(\pVES)$ with all components nonzero. Then
$c(b)=\int\Psi(y)\psi_\Sfin(\tau b(y^*y-\beta))\,dy$ is integrable on $\pVSkew(\pVES)$ and $\int c\,d\nu_\Sfin=\int\Psi\,d\mu_\beta$.
\end{lemma}

\begin{proof}
\emph{Integrability.} $\Psi$ is a finite combination of indicators of cosets $y_0+\varpi_\Sfin^m\pVOS^k$; for one of them, Weyl differencing as in
Proposition~\ref{p5:B3ef:prop:gauss}(i) gives $\pVabs{c(b)}^2\le\vol(\varpi^m_\Sfin\pVOS^k)\cdot\vol\{d\in\varpi_\Sfin^m\pVOS^k:\psi_\Sfin(\tau b(x^*d+d^*x))=1\ \forall x\in\varpi^m_\Sfin\pVOS^k\}$,
and the last set is contained in $\varpi_\Sfin^m\pVOS^k\cap b^{-1}\varpi_\Sfin^{-m'}\pVOS^k$ for a fixed $m'$. So, component by component of
$\pVSkew(\pVES)$ (each of dimension $1$ over the corresponding completion of $F$), $\pVabs{c(b)}\le C\prod\min(1,\pVabs{b_w}^{-k/2})$, which is integrable
as $k\ge3$.
\emph{Inversion.} For an open compact subgroup $L\subset\pVHerm(\pVES)$ with annihilator $L^\perp\subset\pVSkew(\pVES)$ for the pairing
$\psi_\Sfin(\tau b\beta')$, $\vol(L)\nu_\Sfin(L^\perp)=1$ (dual measures) and $\vol(L)^{-1}\one_{\beta+L}(\beta')=\int_{L^\perp}\psi_\Sfin(\tau b(\beta'-\beta))d\nu_\Sfin(b)$.
By Fubini (compact supports), $\int_{L^\perp}c\,d\nu_\Sfin=\vol(L)^{-1}\int_{y^*y\in\beta+L}\Psi\,dy$. As $L\to0$, $L^\perp$ exhausts $\pVSkew(\pVES)$; the left side tends
to $\int c$ (dominated convergence) and the right side to $\int\Psi\,d\mu_\beta$ (Definition~\ref{p5:B3ef:def:GL}).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Siegel's formula as an upper bound]\label{p5:B3ef:lem:siegelupper}
Let $\Psi\colon\pVES^r\to[0,\infty)$ be locally constant with compact support and invariant under $H(\pVES)\cap K_\Sfin(M)$. Let $t\in E$ with
$\pVabs{\Phi_vt}>N$ for all $v$, $\beta=(t\bar t-N^2)/N$, and let $\mathfrak S_t\subset\Cl\times E^k$ be finite with $N\omega^*\omega=t\bar t-N^2$ and
$h_c^{-1}\omega$ integral off $\Sfin$ for $(c,\omega)\in\mathfrak S_t$. Then, with $\Psi_t(y)=\Psi(y-N^{-1}tz)$ ($y\in\pVES^k$),
\[
\sum_{(c,\omega)\in\mathfrak S_t}\Psi\bigl((h_c^{-1}\omega-N^{-1}tz)_\Sfin\bigr)\le(1+b^{-6})\,\pVabs\Cl\,c_S\,G_t\,\pVabs{\pi_\Sfin}_\Sfin^{-1}\int\Psi_t\,d\mu_{\beta_\Sfin}.
\]
\end{lemma}

\begin{proof}
$\beta$ is totally positive: $\Phi_v(\beta)=(\pVabs{\Phi_vt}^2-N^2)/N>0$. Put $$\Phi_0(x)=\Psi_t(x_\Sfin)\one[x\text{ integral off }\Sfin]$$ on $\pVAf^k$; it is locally
constant with compact support and invariant under the source level $L_X$: $\ell\in L_X$ lies in $K(M)$, preserves integrality off $\Sfin$, and $\ell_\Sfin\in
H(\pVES)\cap K_\Sfin(M)$ fixes $z$. Each $(c,\omega)\in\mathfrak S_t$ is a term of the class sum of Theorem~\ref{p5:B3ef:thm:siegel} for the class $c$ and
$\alpha=\beta$ (as $\omega^*\omega=\beta$ and $\Phi_0(h_c^{-1}\omega)=\Psi((h_c^{-1}\omega-N^{-1}tz)_\Sfin)$); all terms are $\ge0$, and $L_X$ is free. Hence the left side is at
most $\pVabs\Cl\,\pVabs{D_E}^{1/4}\prod_v\pi^k\Phi_v(\beta)^{k-1}/(k-1)!\cdot\pVabs{\delta(\Phi_0,\beta)}$ (Lemma~\ref{p5:B3ef:lem:factor} gives $P_f\in L^1$). By
Lemmas~\ref{p5:B3ef:lem:factor}, \ref{p5:B3ef:lem:localdensity} and Corollary~\ref{p5:B3ef:cor:offS} ($A_{\mathrm{off}}$ is the integral of a Gauss sum over a subset of
$\pVHerm(\pVAf)$, with $\Gamma=\beta'$), $\pVabs\delta\le(1+b^{-6})\vol(\Ohat)^k\int\Psi_t\,d\mu_{\beta_\Sfin}$. Finally,
$\pVabs{D_E}^{1/4}\prod_v\pi^k\Phi_v(\beta)^{k-1}/(k-1)!\cdot\vol(\Ohat)^k=c_SN^{kf}G_tN^{-(k-1)f}=c_SG_tN^f$, and $\pVabs{\pi_\Sfin}_\Sfin^{-1}=N^f$ ($N$ is a unit off
$\Sfin$, so $\pVabs N_\Sfin=\prod_v\pVabs N^{-2}$ by \eqref{p5:B3ef:eq:product}, and $\pVabs{\pi_\Sfin}_\Sfin=\pVabs{\bar\pi_\Sfin}_\Sfin$).
\end{proof}

\begin{proposition}[\NumberTag{AN}\,\NumberTag{LIN}\enspace Siegel's step for one last entry]\label{p5:B3ef:prop:siegelstep}
Let $\mathsf Z$ be intermediate, $t\in\pVEnt$ with $\pVabs{\Phi_vt}>N$ for all $v$, and $(c_i,c'_i,s_i,\sigma_i,n_i)_{i\in I}$ a finite family with pairwise
distinct $(c_i,c'_i,s_i,\sigma_i)$, $\sigma_i\in\pVGfl(E^+)$, $h(z,\sigma_iz)=t$, $x_{c_i,c'_i}(\sigma_i)$ integral off $\Sfin$, $n_i\in K$, $\pVred n_i=s_i$,
$(n_i)_\Sfin\in\mathsf Z$. Then, with heads $\mathbf a_{\mathbf p}=(\mathbf p;t)$, $\mathbf p\in\pVEnt^\varrho$,
\[
\sum_{i\in I}\mathfrak r^2\Bigl\|\sum_{\mathbf p\in\pVEnt^\varrho}\pVCA\bigl(c_i,s_i,c'_i;\pVw_{\mathbf a_{\mathbf p}}\sigma_i\bigr)\Bigr\|^2
\le(1+b^{-6})\,a_*\,\sum_{\mathbf p,\mathbf q\in\pVEnt^\varrho}R^\infty_{\mathbf p\mathbf q}(t)\,\frac{\pVled_{\mathsf Z}((\mathbf a_{\mathbf p})_\Sfin,(\mathbf a_{\mathbf q})_\Sfin)}{\pVmr(\mathsf Z)} ,
\]
and the right side is real.
\end{proposition}

\begin{proof}
Let $\omega_i$ be the $X_0$-part of $\sigma_iz$ (so $\sigma_iz=\omega_i-(t/N)z$, Lemma~\ref{p5:B3ef:lem:open}(b)) and group $I$ by $(c_i,\omega_i)$. Within a group,
Proposition~\ref{p5:B3ef:prop:fibre} gives $G_t\pVmr(\mathsf Z)\mathsf D^{-1}\sum\mathfrak r^2\pVnorm\cdot^2\le\Psi(e)$ with $e=(h_c^{-1}\omega-N^{-1}tz)_\Sfin$. The pairs
$(c,\omega)$ satisfy the hypotheses of Lemma~\ref{p5:B3ef:lem:siegelupper} ($h_c^{-1}\omega$ is integral off $\Sfin$ because $x_{c,c'}(\sigma)z=h_c^{-1}\sigma z$ is, and the
change between lattice basis and standard basis is integral off $\Sfin$). Summing over the groups and applying that lemma,
$G_t\pVmr\mathsf D^{-1}\sum_i\mathfrak r^2\pVnorm\cdot^2\le(1+b^{-6})\pVabs\Cl c_SG_t\pVabs{\pi_\Sfin}^{-1}\int\Psi_t\,d\mu_\beta$, and by Lemma~\ref{p5:B3ef:lem:topfloor}(d)
$\pVabs{\pi_\Sfin}^{-1}\int\Psi_td\mu_\beta=\sum R^\infty_{\mathbf p\mathbf q}(t)\pVled(\dots)$. Divide by $G_t\pVmr(\mathsf Z)/\mathsf D$ and use $\mathsf D\pVabs\Cl c_S=a_*$.
\end{proof}

\subsection{One-sided Poisson summation and the sieve}\label{p5:B3ef:ss:sieve}

\subsubsection*{One-sided Poisson summation}
For $G\in L^1(\pVA)$ put $\widehat G(\xi)=\int_{\pVA}\psi(-\xi x)G(x)\,dx$ ($\xi\in E$). We use Pontryagin duality for $\pVA/E$: $\pVA/E$ is compact of
volume $1$ for our measure, and the characters $x\mapsto\psi(\xi x)$, $\xi\in E$, are all the characters and form an orthonormal basis of
$L^2(\pVA/E)$. Indeed, $\pVA/E$ is compact by Weil \cite[Ch.~IV, \S2, Thm.~2, p.~64]{WeilBNT}. Weil gives a measurable fundamental set $X$ for $E$ in
$\pVA$ (a set of representatives of $\pVA/E$, \cite[Ch.~V, \S4, Prop.~6, p.~89]{WeilBNT}); the measure of $\pVA/E$ is the image of the restriction of
$dx$ to $X$. Weil's measure $\beta$ of \cite[Ch.~V, \S4, Prop.~7, p.~91]{WeilBNT} (volume $1$ for $\mathcal O_{E_w}$ at every finite place,
$|dx\wedge d\bar x|$, i.e.\ twice Lebesgue measure, at every complex place) gives $X$, hence $\pVA/E$, the volume $\pVabs{D_E}^{1/2}$, and our measure
is $\pVabs{D_E}^{-1/2}\beta$: it differs by $2^{-f}$ at the $f$ complex places and by $\vol(\Ohat)=(2/\mathrm{rd}_E)^f=2^f\pVabs{D_E}^{-1/2}$ on $\pVAf$.
By \cite[Ch.~IV, \S2, Thm.~3, p.~66]{WeilBNT} (for the field $E$, the one-dimensional space $E$ and the character $\psi$, which is non-trivial and
trivial on $E$) the characters of $\pVA$ trivial on $E$ are exactly the $x\mapsto\psi(\xi x)$, $\xi\in E$, and they are distinct. The measure of $\pVA/E$ defined above is translation invariant: if $X'$ is another measurable fundamental set and $S\subset\pVA$ an $E$-invariant Borel set, then
$\int_X\mathbf 1_S=\sum_{\gamma\in E}\int_{X\cap(X'+\gamma)}\mathbf 1_S=\sum_{\gamma\in E}\int_{(X-\gamma)\cap X'}\mathbf 1_S=\int_{X'}\mathbf 1_S$, and $X-a$ is a
fundamental set for every $a\in\pVA$. The characters are orthonormal (for $\xi\neq0$ the mean of $\psi(\xi x)$ vanishes by translation invariance).
The characters separate the points of $\pVA/E$: if $\psi(\xi x)=1$ for all $\xi\in E$, then $x\in E$
by the last statement of \cite[Ch.~IV, \S2, Thm.~3, p.~66]{WeilBNT}. They form an algebra of continuous functions on the compact metrisable
group $\pVA/E$, stable under complex conjugation and containing the constants; by the Stone--Weierstrass theorem their span is dense in
$C(\pVA/E)$ for the uniform norm, hence in $L^2(\pVA/E)$ (continuous functions are dense in $L^2$ of a finite Borel measure on a compact
metric space). So the characters form an orthonormal basis, and a continuous function on $\pVA/E$ all of whose Fourier coefficients vanish
is $0$ almost everywhere, hence everywhere: a non-empty open subset of $\pVA/E$ has positive measure, its preimage in $\pVA$ being a
non-empty open set, of positive Haar measure, which is the union of the translates by $E$ of its intersection with $X$.

\begin{lemma}[\AnalysisTag{ANA}\enspace one-sided Poisson summation]\label{p5:B3ef:lem:poisson}
Let $G\ge0$ be integrable on $\pVA$, lower semicontinuous at each point of a finite set $V\subset E$, and suppose
$\sum_{\xi\in Y}\pVabs{\widehat G(\xi)}\le S$ for every finite $Y\subset E$. Then $\sum_{t\in V}G(t)\le S$.
\end{lemma}

\begin{proof}
Let $\epsilon>0$ and $U$ a neighbourhood of $0$ with $G(t+x)>G(t)-\epsilon$ for $t\in V$, $x\in U$. Take $\eta_0\ge0$ continuous with compact
support, $\eta_0\ne0$, $\operatorname{supp}\eta_0-\operatorname{supp}\eta_0\subset U$, and $\eta=\pVnorm{\eta_0}_1^{-2}\eta_0*\tilde\eta_0$ ($\tilde\eta_0(x)=\eta_0(-x)$): $\eta\ge0$,
$\int\eta=1$, $\operatorname{supp}\eta\subset U$, $0\le\widehat\eta=\pVnorm{\eta_0}_1^{-2}\pVabs{\widehat{\eta_0}}^2\le1$. Put $H(x)=\sum_{\gamma\in E}G(x+\gamma)\in L^1(\pVA/E)$ (with the fundamental set $X$ above: the $X+\gamma$, $\gamma\in E$, partition $\pVA$, so
for $G\ge0$ or integrable $\int_{\pVA}G=\sum_\gamma\int_{X+\gamma}G=\int_X\sum_\gamma G(x+\gamma)\,dx$ by Tonelli's and Fubini's theorems, and $\int_X$ is
the integral over $\pVA/E$) and
$\phi(x)=\sum_\gamma\eta(x+\gamma)$ (continuous). Their Fourier coefficients are $\widehat G(\xi)$ and $\widehat\eta(\xi)$. By Parseval for
$\sum_\gamma\eta_0(\cdot+\gamma)$, $\sum_\xi\widehat\eta(\xi)<\infty$, so the Fourier series of $\phi$ converges absolutely and uniformly to $\phi$. Hence
$\int_{\pVA}G\sum_\gamma\eta(\cdot-\gamma)=\int_{\pVA/E}H\phi=\sum_\xi\widehat G(-\xi)\widehat\eta(\xi)$, of modulus $\le S$. On the other hand the left side is
$\ge\sum_{t\in V}\int G(x)\eta(x-t)\,dx\ge\sum_{t\in V}(G(t)-\epsilon)$.
\end{proof}

For $c\in\C^{\Phi}$ and $y\in E$ put $[c;y]=((c_v\Phi_vy)_v,y_\Sfin)\in\C^\Phi\times\pVES$. On $\C^\Phi\times\pVES$ use the product of Lebesgue measures and of the
Haar measure of $\pVES$, and the character $\psi_C(x)=\prod_v\pVwave(x_v)\cdot\psi_\Sfin(x_\Sfin)$; for integrable $F$ put
$\check F(\xi)=\int\psi_C(\xi x)F(x)\,dx$.

\begin{lemma}[\AnalysisTag{ANA}\enspace Poisson at scaled points]\label{p5:B3ef:lem:poissonS}
Let $F\ge0$ be integrable on $\C^\Phi\times\pVES$, $r_v>0$, $V$ a finite set of elements of $E$ integral off $\Sfin$, $F$ lower semicontinuous at the
points $[r;t]$, $t\in V$. Suppose $\pVabs{\check F(\xi)}\le\pVdec(\xi)\mathfrak M$ for units $\xi$ and $\sum_{y\in X}\pVdec([2\pi i/(\Phi_v\varpi\,r_v);y])\le\epsilon$ for every
finite set $X$ of nonzero elements integral off $\Sfin$. Then
\[
\sum_{t\in V}F([r;t])\le\frac{\vol(\Ohat)}{\prod_vr_v^2}\Bigl(\int F+\epsilon\,\mathfrak M\Bigr).
\]
\end{lemma}

\begin{proof}
Let $G(x)=F((r_vx_v)_v,x_\Sfin)\one[x_f\text{ integral off }\Sfin]$ on $\pVA$; $G\ge0$ is integrable and lower semicontinuous at $t\in V$. $G$ is invariant
under the $a\in\Ohat$ with $a_\Sfin=0$; so $\widehat G(y/\varpi)=0$ unless $y$ is integral off $\Sfin$ (self-duality of $\Ohat$ for $\psi_f(-x/\varpi)$). For $y$
integral off $\Sfin$, the map $x\mapsto((r_vx_v),x_\Sfin)$ pushes our measure on $\prod_v\C\times\{x_f\text{ integral off }\Sfin\}$ to
$\vol(\Ohat)\prod_vr_v^{-2}$ times the measure of $\C^\Phi\times\pVES$, and $\psi(-(y/\varpi)x)=\prod_v\pVwave(\frac{2\pi i}{\Phi_v\varpi}\Phi_v(y)x_v)\,\psi_\Sfin(y_\Sfin x_\Sfin)$
(at $v$: $\pVwave(2\pi iw)=e^{2\pi i\cdot2\Re w}$; off $\Sfin$ the factor is $1$). Hence
$\widehat G(y/\varpi)=\vol(\Ohat)\prod_vr_v^{-2}\check F([2\pi i/(\Phi_v\varpi r_v);y])$; for $y=0$ this is $\vol(\Ohat)\prod r_v^{-2}\int F$ (\emph{the zero frequency
is exact}), and for $y\ne0$ the frequency is a unit. Apply Lemma~\ref{p5:B3ef:lem:poisson}.
\end{proof}

\subsubsection*{Counting}
\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace integers in a box; frequencies]\label{p5:B3ef:lem:count}
\textup{(a)} For $R\ge1$, $\#\{\delta\in\mathcal O_E:\pVabs{\Phi_v\delta}\le R\ \forall v\}\le(4R+3)^{2f}$.
\textup{(b)} With $\mathrm{den}(y)=\{a\in\mathcal O_E:ay\in\mathcal O_E\}$, for every finite $X\subset E^\times$:
$\sum_{y\in X}\prod_v\max(1,\pVabs{\Phi_vy})^{-6}\pVNm(\mathrm{den}\,y)^{-3}\le C_1^f$ with $C_1=2^6\cdot32\cdot\zeta(2)^2<6000\le b^3$.
\end{lemma}

\begin{proof}
(a) Two distinct $\delta,\delta'$ whose images lie, at every $v$, in the same half-open square of side $\frac12$ would give $0\ne\delta-\delta'\in\mathcal O_E$
with $\pVabs{\pVNm(\delta-\delta')}=\prod_v\pVabs{\Phi_v(\delta-\delta')}^2<1$. At most $(4R+3)^2$ such squares meet a disc of radius $R$.
(b) The $y$ with $\mathrm{den}(y)=\mathfrak b$ lie in at most $\pVNm\mathfrak b$ classes modulo $\mathcal O_E$ (choose $0\ne a\in\mathfrak b$, $(a)=\mathfrak b\mathfrak c$; $y\equiv y'$
mod $\mathcal O_E$ if $ay\equiv ay'$ mod $(a)$, and $ay\in\mathfrak c$). Within a class, by the argument of (a), each tuple of half-squares contains at most one
$y$, and $\max(1,\pVabs{m_v/2})\le2\max(1,\pVabs{\Phi_vy})$ for the corner $m_v/2$; so a class contributes at most $\prod_v\sum_{m\in\Z^2}2^6\max(1,\pVabs m/2)^{-6}\le(2^6\cdot32)^f$
($13$ points with $\pVabs m\le2$, and $\sum_{j\ge2}8j\cdot2^6j^{-6}<19$). Summing over $\mathfrak b$ gives $(2^6\cdot32)^f\zeta_E(2)\le(2^6\cdot32\,\zeta(2)^2)^f$.
\end{proof}

\subsubsection*{The global sieve system}
We know no source for this sieve in the present form; related inductive treatments of Kloosterman integrals are in
\cite{Jacquet2004}.
Heads now have entries in $(\C^\times)^\Phi\times\pVES^\times$. Let $J_{v,i}$ be the systems of \ref{p5:B3ef:I:real} and $J_{\Sfin,i}$ that of \ref{p5:B3ef:I:fin} (for the
given $\Sigma,D$ and group $\mathsf Z$). Put
\[
J_i(\mathbf a,\mathbf a')=\prod_vJ_{v,i}(\mathbf a_v,\mathbf a'_v)\cdot J_{\Sfin,i}(\mathbf a_\Sfin,\mathbf a'_\Sfin),\quad
\pVheadw_i=\prod_v\pVheadw_{v,i}\cdot\pVheadw^\Sfin_i,\quad\pVdec(\xi)=\prod_v\pVdec_v(\xi_v)\cdot\pVdec_\Sfin(\xi_\Sfin),
\]
$\mathfrak M_0=\prod_v\frac{1+b^{-10}}{d_{\lambda_v}}\cdot(1+b^{-6})b^{-6k\pVabs\Sigma}$, over $C=\C^\Phi\times\pVES$ with $\pVuo$, $\iota$ componentwise.

\begin{lemma}[\AnalysisTag{REP}\enspace products; positivity; semicontinuity]\label{p5:B3ef:lem:product}
\textup{(a)} $(J_i)$ is a sieve system of length $\varrho$ with these data.
\textup{(b)} For $i\le\varrho$ and a finite family of heads $(\mathbf a_j)$ with a common entry at $i$, $\Sigma(\mathbf a)=\sum_{j,j'}J_{i+1}(\mathbf a_j,\mathbf a_{j'})$ is real and
$\ge0$; if the heads depend on $x\in C$ through one entry $l\le i$ ($\mathbf a_j(x)=\mathbf a_j[l\leftarrow\pVuo(x)]$), then $x\mapsto\Sigma(\mathbf a(x))$ is lower
semicontinuous at every $x$ where $\pVuo$ is continuous.
\end{lemma}

\begin{proof}
(a) (S1): the integrand is a product of functions of the separate coordinates, each integrable by (S1) for the factors; Fubini gives the product of
the integrals; for $\xi=0$ this is $\prod J_{v,i}\cdot J_{\Sfin,i}$, and for a unit $\xi$ all components are units and the bounds multiply. (S2): an entrywise
product of positive semidefinite matrices is positive semidefinite (Schur). (S3), (S4), (S5): products.
(b) Downward induction on $i$, for all $l\le i$. For $i=\varrho$, $\Sigma=\mathbf 1^*(J_{\varrho+1}(\mathbf a_j,\mathbf a_{j'}))\mathbf 1\ge0$ by (S2), continuous where $\pVuo$ is by
(S3). For $i<\varrho$, (S1) with $\xi=0$ gives $\Sigma(\mathbf a)=\int g_{\mathbf a}(c)\,dc$ with $g_{\mathbf a}(c)=\sum J_{i+2}(\mathbf a_j[i+1\leftarrow\pVuo(c)],\dots)\ge0$ by
induction; for fixed $c$, $x\mapsto g_{\mathbf a(x)}(c)$ is lower semicontinuous (induction, index $l<i+1$), and Fatou's lemma gives the claim.
\end{proof}

Let $A\subset E^\times$ be finite with $A$ and $A^{-1}$ integral off $\Sfin$. For $a\le\varrho$ and $y\in E^\times$ let $\mathrm{sc}_a(y)=[s(a);y]$ (a unit of $C$),
$s(a)=(s_v(a))_v$. For $\mathbf p\in A^i$ let $H_{\mathbf p}$ be the head with entries $\mathrm{sc}_a(p_a)$ for $a<i$ and $\mathrm{sc}_a(1)$ for $a\ge i$; put
$\mathcal E_i(x)=\sum_{\mathbf p,\mathbf q\in A^i}J_{i+1}(H_{\mathbf p}[i\leftarrow x],H_{\mathbf q}[i\leftarrow x])$, $\mathcal D_0=\Re J_0(H_\emptyset,H_\emptyset)$,
$\mathcal D_{i+1}=\sum_{t\in A}\Re\,\mathcal E_i(\mathrm{sc}_i(t))$. Say $\pVdec$ \emph{has decay sum $\le\epsilon$} if for all $a\le\varrho$, all $c\in\C^\Phi$ with
$\pVabs{c_v}^{-1}\le\pVabs{\kappa^{\R}_v}/M$, and all finite sets $X$ of nonzero elements integral off $\Sfin$: $\sum_{y\in X}\pVdec([c_v/s_v(a);y])\le\epsilon$.

\begin{theorem}[\AnalysisTag{ANA}\enspace the sieve]\label{p5:B3ef:thm:sieve}
Let $\pVdec$ have decay sum $\le\epsilon$, $M^{-1}$ be integral off $\Sfin$, $\pVabs{\kappa^{\R}_v}\ge1$ for all $v$, and
$(\sum_{\mathbf p\in A^i}\pVheadw_i(H_{\mathbf p}))^2\le\Gamma_0\prod_{a<i}\pVpc(a)$ for $i\le\varrho$. Then for every $U\subset A$
\[
\Re\sum_{t\in U}\sum_{\mathbf p,\mathbf q\in A^\varrho}J_{\varrho+1}\bigl(H_{(\mathbf p,t)},H_{(\mathbf q,t)}\bigr)\le\prod_{a\le\varrho}\pVpc(a)\cdot\bigl(\mathfrak M_0+2n\Gamma_0\epsilon\bigr),
\]
where $H_{(\mathbf p,t)}$ has entries $\mathrm{sc}_a(p_a)$ ($a<\varrho$) and $\mathrm{sc}_\varrho(t)$.
\end{theorem}

\begin{proof}
\emph{(1) Poisson in the entry $i\le\varrho$.} By Lemma~\ref{p5:B3ef:lem:product}(b), $F=\mathcal E_i\ge0$, lower semicontinuous at the points $\mathrm{sc}_i(t)$; by (S1)
summed over pairs, $F$ is integrable, $\int F=\sum_{\mathbf p,\mathbf q\in A^i}J_i(H_{\mathbf p},H_{\mathbf q})$ and $\pVabs{\check F(\xi)}\le\pVdec(\xi)(\sum_{\mathbf p}\pVheadw_i(H_{\mathbf p}))^2$.
Lemma~\ref{p5:B3ef:lem:poissonS} with $r_v=s_v(i)$ (frequencies $[c_v/s_v(i);y]$, $c_v=2\pi i/\Phi_v\varpi$, $\pVabs{c_v}^{-1}=\pVabs{\kappa^{\R}_v}/M$) gives
$\mathcal D_{i+1}\le\pVpc(i)\bigl(\epsilon(\sum_{\mathbf p}\pVheadw_i)^2+\Re\sum_{\mathbf p,\mathbf q}J_i(H_{\mathbf p},H_{\mathbf q})\bigr)$.
\emph{(2) Different last entries.} For $1\le i\le\varrho$ write $\mathbf p=(\mathbf p',t)$, $\mathbf q=(\mathbf q',s)$. If $t\ne s$, the frequency
$\xi=\iota(\mathrm{sc}_{i-1}(t))-\iota(\mathrm{sc}_{i-1}(s))=[M/s_v(i-1);y]$ with $y=M^{-1}(t^{-1}-s^{-1})\ne0$ integral off $\Sfin$ is a unit, and the decay sum with $c_v=M$
($M^{-1}\le\pVabs{\kappa^{\R}_v}/M$) gives $\pVdec(\xi)\le\epsilon$; by (S5), $\Re J_i(H_{\mathbf p},H_{\mathbf q})\le\epsilon\pVheadw_i(H_{\mathbf p})\pVheadw_i(H_{\mathbf q})$. The pairs with $t=s$
give $\mathcal D_i$. So $\Re\sum J_i\le\mathcal D_i+\epsilon(\sum\pVheadw_i)^2$ (also for $i=0$).
\emph{(3)} Hence $\mathcal D_{i+1}\le\pVpc(i)(\mathcal D_i+2\epsilon\Gamma_0\prod_{a<i}\pVpc(a))$ and $\mathcal D_0\le\mathfrak M_0$ (S4); by induction
$\mathcal D_i\le\prod_{a<i}\pVpc(a)(\mathfrak M_0+2i\Gamma_0\epsilon)$ for $i\le n$.
\emph{(4)} The left side is $\sum_{t\in U}\Re\mathcal E_\varrho(\mathrm{sc}_\varrho(t))\le\mathcal D_n$, the omitted terms being $\ge0$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace decay sum and weights]\label{p5:B3ef:prop:decay}
Under (F1)--(F4): \textup{(a)} the global $\pVdec$ has decay sum $\le\epsilon:=\pVdc\cdot b^{2002n^9f}$; \textup{(b)} for $i\le\varrho$ and $A=\pVEnt$,
$(\sum_{\mathbf p\in A^i}\pVheadw_i(H_{\mathbf p}))^2\le\Gamma_0\prod_{a<i}\pVpc(a)$ with $\Gamma_0=b^{400n^9f}$.
\end{proposition}

\begin{proof}
(a) Let $a\le\varrho$, $c$ as in the definition, $c'_v=c_v/s_v(a)$, $K'=k-n^7$, $x_v=\pVabs{\kappa^{\R}_v}^{2\varrho+1}/(MN)$, $B=b^{23(2\varrho+1)}$. As $\pVabs{\kappa^{\R}_v}\ge1$,
$s_v(a)\le\pVabs{\kappa^{\R}_v}^{2\varrho}/N$, so $\pVabs{c'_v}^{-1}\le x_v\le B$ (F4). For $y\ne0$ integral off $\Sfin$ and $\xi=[c';y]$: (i)
$\prod_v\pVabs{c'_v\Phi_vy}^{-K'}\pVabs y_\Sfin^{-K'/2}\le\prod_vx_v^{K'}$ by \eqref{p5:B3ef:eq:product}; (ii) $\min(1,\pVabs{c'_v\Phi_vy}^{-1})\le B\max(1,\pVabs{\Phi_vy})^{-1}$;
(iii) $[\pVOS:\pVOS\cap y^{-1}\pVOS]\ge\pVNm(\mathrm{den}\,y)$. Hence $\pVdec(\xi)\le\prod_v(\Theta b^{2000n^9}x_v^{K'}B^6)\,b^{n^9f}\prod_v\max(1,\pVabs{\Phi_vy})^{-6}\pVNm(\mathrm{den}\,y)^{-3}$;
sum with Lemma~\ref{p5:B3ef:lem:count}(b) and use $B^6C_1\le(bB^2)^3\le b^{n^9}$ ($3+138(2\varrho+1)\le n^9$).
(b) With $h_l=p_0\cdots p_l$ and $\mathfrak c_{l,v}=\prod_{a\le l}s_v(a)$, $\pVheadw_i(H_{\mathbf p})=\prod_{l<i}\bigl[\prod_v\one[\pVabs{\mathfrak c_{l,v}\Phi_vh_l}\le b^{60n^2}]
\max(1,\pVabs{\mathfrak c_{l,v}\Phi_vh_l}^{-1})^{n^6}\bigr]\one[h_l\in\pVOS]\pVabs{h_l}_\Sfin^{-n^6/2}$. As $\pVabs{\mathfrak c_{l,v}}^{-1}\le N^{l+1}\le b^{60n^2}$ (F3), a nonzero weight forces
$h_l\in\mathcal O_E$ with $\pVabs{\Phi_vh_l}\le R:=b^{120n^2}$; $\mathbf p$ is determined by $(h_l)$, so there are $\le(4R+3)^{2fi}$ such $\mathbf p$
(Lemma~\ref{p5:B3ef:lem:count}(a)). By \eqref{p5:B3ef:eq:product}, each $l$ contributes $\le R^{fn^6}$; so $\sum_{\mathbf p}\pVheadw_i\le b^{130n^9f}$. Also $s_v(a)\le b^{46\varrho}$ and
$\vol(\Ohat)=(2/\mathrm{rd}_E)^f\ge b^{-f}$, so $\prod_{a<i}\pVpc(a)\ge b^{-100n^2f}$, and $b^{260n^9f}\le b^{400n^9f}\prod_{a<i}\pVpc(a)$.
\end{proof}

\subsection{Constants, and the proof of Theorem~\ref{p5:thm:mainterm}}\label{p5:B3ef:ss:proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Poisson constants]\label{p5:B3ef:lem:pc}
$\prod_{a\le\varrho}\pVpc(a)=\mathfrak r^2\,w_0$ with $w_0=\vol(\Ohat)^n(\pVabs\Jc/\Lambda_{\mathrm{fr}})^2c_G^{-f}$.
\end{lemma}

\begin{proof}
$\mathfrak r^2(\pVabs\Jc/\Lambda_{\mathrm{fr}})^2c_G^{-f}=\prod_v\prod_{a\le\varrho}s_v(a)^{2(k-1)+4(\varrho-a)-2k-4(\varrho-a)}=\prod_v\prod_as_v(a)^{-2}$, and
$\prod_a\pVpc(a)=\vol(\Ohat)^n\prod_a\prod_vs_v(a)^{-2}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace errors against the identity term]\label{p5:B3ef:lem:errid}
Under (F1)--(F4): $a_*\,w_0\,\pVdc\le b^{n^9f}\,\pVabs\Jc\,\Did\,\nu^2$.
\end{lemma}

\begin{proof}
Put $Q=M\mathrm{rd}_E/(2\pi)$, $x=Q^{2\varrho+1}/(MN)$, $K'=k-n^7$, $\mathsf d=\varrho(2k+2\varrho+1)$. Since $\prod_v\pVabs{\Phi_v\varpi}=\mathrm{rd}_E^f$,
$\prod_v\pVabs{\kappa^{\R}_v}=Q^f$, and as the exponent $(2\varrho+1)K'$ is the same at every $v$, $\pVdc=\Theta^fx^{fK'}$. With
$c=\pVabs\Rbar\pVabs\Cl(\pVabs\Jc/\Lambda_{\mathrm{fr}})^2$, $\vol(\Ohat)=(2/\mathrm{rd}_E)^f$ and $\pVabs{D_E}^{1/4}=\mathrm{rd}_E^{f/2}$,
\begin{gather*}
a_*w_0\pVdc=c\,\mathsf A^f,\qquad \mathsf A=M^{\mathsf d}\frac{\pi^k}{(k-1)!N^k}\mathrm{rd}_E^{1/2}\Bigl(\frac2{\mathrm{rd}_E}\Bigr)^{k+n}\frac\Theta{c_G}x^{K'};\\
\pVabs\Jc\Did\nu^2=c\,\mathsf B^f,\qquad \mathsf B=\Bigl(\frac{M^{\mathsf d}}{N^k}\Bigr)^2\Bigl(\frac{\mathrm{rd}_E}2\Bigr)^{2\varrho(k+\varrho)}\mathrm{rd}_E^{\varrho}.
\end{gather*}
Now $\Theta/c_G=\pi^{2\varrho k}(k-1)!/2$, $x^{K'}=x^kx^{-n^7}$ with $x^k=M^{2\varrho k}N^{-k}(\mathrm{rd}_E/2\pi)^{(2\varrho+1)k}$, and the powers of $\pi$ cancel:
$\mathsf A/\mathsf B=(2/\mathrm{rd}_E)^{n+2\varrho^2}\mathrm{rd}_E^{1/2-\varrho}(2M^{\varrho(2\varrho+1)})^{-1}x^{-n^7}\le b^{n+2\varrho^2+(23+60n)n^7}\le b^{n^9}$, using $2/\mathrm{rd}_E\le b$,
$\mathrm{rd}_E\ge1$, and $x^{-1}\le MN\le b^{23+60n}$ (F3).
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace assembly of constants; normalisation table $\mathfrak L$9]\label{p5:B3ef:prop:constants}
Under (F1)--(F7), with $\mathfrak M_0=\prod_v\frac{1+b^{-10}}{d_{\lambda_v}}\cdot(1+b^{-6})b^{-6k\pVabs\Sigma}$ and $0\le\pVabs\Sigma\le f$:
\[
(1+b^{-6})\,a_*\prod_{a\le\varrho}\pVpc(a)\bigl(\mathfrak M_0+b^{2403n^9f}\pVdc\bigr)\le\mathfrak r^2\,(1+b^{-4})\,b^{-6k\pVabs\Sigma}\,\Dmain\,\nu^2 .
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{p5:B3ef:lem:pc} the left side is $\mathfrak r^2(1+b^{-6})(a_*w_0\mathfrak M_0+a_*w_0b^{2403n^9f}\pVdc)$.
\emph{Main part.} (F7) says $a_*w_0\le(1+b^{-9})\Dmain\,\degB\,\nu^2$. Also $(1+b^{-10})^f\le e^{fb^{-10}}\le1+b^{-9}$ ($f\le b/1000$). So
$a_*w_0\mathfrak M_0\le(1+b^{-9})^2(1+b^{-6})b^{-6k\pVabs\Sigma}\Dmain\nu^2$.
\emph{Error part.} By Lemma~\ref{p5:B3ef:lem:errid}, (F6) and (F5),
$a_*w_0b^{2403n^9f}\pVdc\le b^{2404n^9f+2kf}\Did\nu^2\le b^{2404n^9f+2kf-11kf}\Dmain\nu^2\le b^{-10}b^{-6k\pVabs\Sigma}\Dmain\nu^2$, because
$2404n^9f+10+6k\pVabs\Sigma\le9kf$ (use $k\ge512000\,n^9$, from (F1)).
\emph{Ledger.} With $u=b^{-1}\le10^{-3}$ the left side is $\le\mathfrak r^2b^{-6k\pVabs\Sigma}\Dmain\nu^2\,(1+u^6)\bigl((1+u^9)^2(1+u^6)+u^{10}\bigr)$, and with $s=u^4/100$
(so $u^6,u^9,u^{10}\le s\le1$): $(1+u^6)((1+u^9)^2(1+u^6)+u^{10})\le(1+s)((1+s)^3+s)=1+s(5+7s+4s^2+s^3)\le1+17s\le1+u^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p5:thm:mainterm}]
$\pVlinkE(\Omega)$ is a sum of nonnegative terms, so it suffices to bound $\sum_{j\in\mathcal F}\pVnorm{\Amp^\flat_{\pVTerms_{\ell_j}}(c_j,s_j,c'_j)}^2$ for every finite family
$\mathcal F$ of distinct quadruples $j=(c_j,c'_j,s_j,\ell_j)$ with $s_j\in\Omega$ and nonzero block. Fix $\Sfin$ as in \S\ref{p5:B3ef:ss:bigcell}. For each $j$
Lemma~\ref{p5:B3ef:lem:heads} gives $t_j\in\pVEnt$, $\sigma_j$, $k_j$; distinct $j$ give distinct $(c_j,c'_j,s_j,\sigma_j)$ ($\ell_j=\pVlink(\pVw_{\mathbf 1}\sigma_j)$ is
determined by $\sigma_j$). Let $\mathsf Z$ be the group of \ref{p5:B3ef:I:fin} for $(\Sigma,D)$; as $\pVred(k_j)=s_j\in\Fix(\Sigma,D)$, $(k_j)_\Sfin\in\mathsf Z$. Group $\mathcal F$
by $t_j$ and apply Proposition~\ref{p5:B3ef:prop:siegelstep} to each group; summing over the set $U\subset\pVEnt$ of occurring last entries,
\[
\mathfrak r^2\sum_j\pVnorm{\Amp^\flat_{\pVTerms_{\ell_j}}}^2\le(1+b^{-6})\,a_*\,\Re\sum_{t\in U}\sum_{\mathbf p,\mathbf q\in\pVEnt^\varrho}R^\infty_{\mathbf p\mathbf q}(t)\frac{\pVled_{\mathsf Z}((\mathbf p;t)_\Sfin,(\mathbf q;t)_\Sfin)}{\pVmr(\mathsf Z)}.
\]
By \eqref{p5:B3ef:eq:archgram} and \ref{p5:B3ef:I:fin}, $R^\infty_{\mathbf p\mathbf q}(t)\pVled/\pVmr=J_{\varrho+1}(H_{(\mathbf p,t)},H_{(\mathbf q,t)})$ for the global system of
Lemma~\ref{p5:B3ef:lem:product}: at $v$ the entries of $H_{(\mathbf p,t)}$ are $s_v(a)\Phi_v(p_a)=x_v((\mathbf p;t))_a$, at $\Sfin$ they are $(\mathbf p;t)_\Sfin$. Apply
Theorem~\ref{p5:B3ef:thm:sieve} with $A=\pVEnt$ (its elements are units off $\Sfin$), $\epsilon$ and $\Gamma_0$ from Proposition~\ref{p5:B3ef:prop:decay}:
$2n\Gamma_0\epsilon\le b^{n^9f}b^{400n^9f}b^{2002n^9f}\pVdc$ (as $2n\le k\le b$). So the right side is at most
$(1+b^{-6})a_*\prod_{a\le\varrho}\pVpc(a)(\mathfrak M_0+b^{2403n^9f}\pVdc)$, and Proposition~\ref{p5:B3ef:prop:constants} ($\pVabs\Sigma\le\pVabs{W_0}=f$) and division by
$\mathfrak r^2>0$ give the theorem.
\end{proof}

\begin{remark}[the normalisation table of the leading constant]\label{p5:B3ef:rem:ledgertable}
Exact steps: blocks as head sums (Lemma~\ref{p5:B3ef:lem:heads}); orbit sum $=\pVKl_\Sfin\cdot\pVJinf$ and $\pVKl_\Sfin=O_{\mathsf Z}/\mu_\Sfin(K_\Sfin(M))$
(Lemmas~\ref{p5:B3ef:lem:unfold}, \ref{p5:B3ef:lem:kloo}); Siegel's formula (Theorem~\ref{p5:B3ef:thm:siegel}); the local density at $\Sfin$
(Lemma~\ref{p5:B3ef:lem:localdensity}); every zero frequency (Lemma~\ref{p5:B3ef:lem:poissonS}). Positivity steps (factor $1$): Lemmas~\ref{p5:B3ef:lem:psd},
\ref{p5:B3ef:lem:topfloor}(b), the extension to all rational sphere points in Lemma~\ref{p5:B3ef:lem:siegelupper}, and the omitted terms in
Theorem~\ref{p5:B3ef:thm:sieve}. Losses: $1+b^{-6}$ (singular series off $\Sfin$), $(1+b^{-10})^f\le1+b^{-9}$ (complex bottom values), $1+b^{-6}$ (bottom value at
$\Sfin$), $1+b^{-9}$ ((F7)), additive $b^{-10}$ (nonzero frequencies, unequal last entries). Product $\le1+b^{-4}$.
\end{remark}

\subsection{The mass ratio and the admissibility of the data (B3f)}\label{p5:B3ef:ss:B3f}

Here $\mass_j$ is the mass of the genus of $\mathcal O_E^j$ in the normalisation of Part~III, Definition~\xref{p3:def:classes}: $\mass_j=\sum_{c\in\Cl(K_{0,j})}1/\#\operatorname{Aut}(c)$,
$K_{0,j}$ the stabiliser of $\Ohat^j$. This is the $\mass_r$ of $\Dmain$ and of the dimension bound (J3b).

\begin{proposition}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace Shimura's class-sum identity]\label{p5:B3ef:prop:shimura}
For $j\ge1$,
\[
\sum_{c\in\Cl(K_{0,j+1})}\frac1{\#\Gamma_c}\,\#\{x\in E^{j+1}\cap h_c\Ohat^{j+1}:x^*x=1\}=\mass_j .
\]
\end{proposition}

\begin{proof}
This is \cite{Shimura2008}, Corollary~5.8, formula (5.8), p.~772, for the maximal lattice $L=\mathcal O_E^{j+1}$, $h=e_{j+1}$, $q=1$,
$\mathfrak b=\mathcal O_E$; the group $G_a$ is compact because the form is definite. Three identifications are needed. (a) Shimura's
$L_i[q,\mathfrak b]=\{x:\varphi[x]=q,\ \varphi(x,L_i)=\mathfrak b\}$ (p.~745) is a subset of $V$; but $\varphi(x,L_i)\subset\mathcal O_E$ means $x$ lies in the dual of $L_i$,
which is $L_i$ ($L_i$ is unimodular for the $\mathcal O_E$-valued form), and every $x\in L_i$ with $x^*x=1$ has $\varphi(x,L_i)=\mathcal O_E$. So $L_i[1,\mathcal O_E]$ is the set
of norm-one vectors of $L_i$. (b) $L$ is maximal: an integral $L'\supset L$ lies in its own dual, hence in the dual of $L$, which is $L$. (c)
$L=\mathcal O_Eh\oplus(L\cap h^\perp)$, so $H_{\pVA}\cap C$ is the stabiliser of the unimodular, hence maximal, lattice $L\cap h^\perp$, which by
\cite{Shimura2008}, Lemma~1.10(i), p.~746, lies in the genus of $\mathcal O_E^j$; so $m(H,H_{\pVA}\cap C)=\mass_j$.
\end{proof}

\begin{proposition}[\NumberTag{AN}\,\NumberTag{ALG}\enspace mass ratio]\label{p5:prop:massratio}
Let $u\in\N$ with $8f\le2^u$, and $j\ge4u+12$. Then
\[
\Bigl|\log\frac{\mass_{j+1}}{\mass_j}-f\Bigl((j+\tfrac12)\log\mathrm{rd}_E+\log j!-(j+1)\log2\pi\Bigr)\Bigr|\le2^{-u}\ \ (\le2/2^u).
\]
\end{proposition}

\begin{proof}
Theorem~\ref{p5:B3ef:thm:siegel} with $k=j+1$, $K=K_{0,j+1}$, $\Phi_0=\one_{\Ohat^{j+1}}$, $\alpha=1$ ($P_f$ is integrable by Proposition~\ref{p5:B3ef:prop:gauss}), together
with Proposition~\ref{p5:B3ef:prop:shimura} and $\mass(K_{0,j+1})=\mass_{j+1}$, gives
$\mass_j=\mass_{j+1}\mathrm{rd}_E^{f/2}(\pi^{j+1}/j!)^f\,\delta$ ($\pVabs{D_E}^{1/4}=\mathrm{rd}_E^{f/2}$). Write $\delta=X\vol(\Ohat)^{j+1}$. On
$C_0=\pVHerm(\pVAf)\cap\widehat{\mathfrak d}_E^{-1}$ the Gauss sum $G(z)$ of $\Ohat^{j+1}$ at $\Gamma=1$ equals $\vol(\Ohat)^{j+1}$: for $w\in\Ohat^{j+1}$, $w^*w-1=t+\bar t$ with
$t=\tau(w^*w-1)\in\Ohat$, and $\psi_f(\frac12z(t+\bar t))=\psi_f(zt)=1$. Since $\vol(C_0)=1$, $\int_{C_0}G=\vol(\Ohat)^{j+1}$; by Proposition~\ref{p5:B3ef:prop:gauss} with
$\mu=2u+5$ (Lemma~\ref{p5:B3ef:lem:zeta} with $(u+1,u,1)$: $[E:\Q]=2f\le2^u$ gives $\zeta_E(2u+5)\le1+2^{-u-1}\le2$; and $2(2u+6)\le j+1$),
$\pVabs{X-1}\vol(\Ohat)^{j+1}=\pVabs{\int_{C_0^c}G}\le(\zeta_E(2u+5)-1)\vol(\Ohat)^{j+1}$, so $\pVabs{X-1}\le2^{-u-1}$, $X>0$ and $\pVabs{\log X}\le2^{-u}$. Taking logarithms with
$\vol(\Ohat)=(2/\mathrm{rd}_E)^f$:
$\log\frac{\mass_{j+1}}{\mass_j}=f\bigl((j+\frac12)\log\mathrm{rd}_E+\log j!-(j+1)\log2\pi\bigr)-\log X$.
\end{proof}

\begin{remark}
The exact mass formula of Gan--Hanke--Yu \cite{GanHankeYu2001} might give Proposition~\ref{p5:prop:massratio} directly.
The secondary statement of it that we saw (Y.~Terakado and C.-F.~Yu, arXiv:2210.04054, Thm.~2.3.4) assumes that $2$ is unramified in $F$, which
fails here ($E\supset\mu_{16}$), and whether the original needs this hypothesis was not checked. We do not use it.
\end{remark}

For $v\in\Phi$ and $l\ge1$ put $\mathrm{sph}_{l,v}=(2\pi)^l/(\pVabs{\Phi_v\varpi}^{l-1/2}(l-1)!)$ and $\mathrm{fr}_v=N^k\prod_{i=k}^{r-1}\mathrm{sph}_{i+1,v}$.

\begin{proposition}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace frame masses]\label{p5:B3ef:prop:framemass}
\textup{(a)} $\bigl(\prod_v\mathrm{fr}_v\bigr)\,c_G^f\,\pVabs{D_E}^{\varrho/2}=c_S\,N^{2kf}\,\vol(\Ohat)^{n+2\varrho(\varrho+k)}$.
\textup{(b)} If $8f\le2^\varrho$ and $4\varrho+12\le k$, then $\mass_r\prod_v\mathrm{fr}_v=N^{kf}\mass_k\,e^{\theta}$ with $\pVabs\theta\le(2\varrho+1)\,2^{1-\varrho}$.
\end{proposition}

\begin{proof}
(a) Write $\sum_i$ for $\sum_{i=k}^{r-1}$ ($2\varrho+1$ terms, $\sum_ii=(2\varrho+1)(k+\varrho)$). By $\prod_v\pVabs{\Phi_v\varpi}=\mathrm{rd}_E^f$,
$\prod_v\mathrm{fr}_v=N^{kf}\prod_i(2\pi)^{(i+1)f}\mathrm{rd}_E^{-f(i+1/2)}(i!)^{-f}$, and $c_G=\prod_i\frac{i!}{2\pi^{i+1}}\cdot\frac{2\pi^k}{(k-1)!}$. The factorials $i!$ and the powers
$\pi^{i+1}$ cancel and $(2\pi)^{i+1}/(2\pi^{i+1})=2^i$; with $\pVabs{D_E}^{\varrho/2}=\mathrm{rd}_E^{f\varrho}$ the left side is
$N^{kf}(2\pi^k/(k-1)!)^f2^{f(2\varrho+1)(k+\varrho)}\mathrm{rd}_E^{-f(2\varrho+1)(k+\varrho+1/2)+f\varrho}$. The right side is
$(\pi^k/((k-1)!N^k))^f\mathrm{rd}_E^{f/2}(2/\mathrm{rd}_E)^{fk}N^{2kf}(2/\mathrm{rd}_E)^{f(n+2\varrho(\varrho+k))}$. The exponents of $N$, $\pi$, $(k-1)!$ agree; that of $2$ is
$f(1+(2\varrho+1)(k+\varrho))$ on both sides; that of $\mathrm{rd}_E$ is $-f(2\varrho k+2\varrho^2+k+\varrho+\frac12)$ on both sides.
(b) By Proposition~\ref{p5:prop:massratio} with $u=\varrho$ and $i\ge k\ge4\varrho+12$, and $\log\prod_v\mathrm{sph}_{i+1,v}=-f((i+\frac12)\log\mathrm{rd}_E+\log i!-(i+1)\log2\pi)$,
$\prod_v\mathrm{sph}_{i+1,v}=(\mass_i/\mass_{i+1})e^{\theta_i}$ with $\pVabs{\theta_i}\le2^{1-\varrho}$. Multiply over $k\le i<r$; the masses telescope.
\end{proof}

\subsubsection*{The standing inequalities}

\begin{proposition}[\NumberTag{AUT}\enspace admissibility]\label{p5:prop:admissible}
The data of Part~II, with the objects of Part~III, satisfy (F1)--(F7) of \S\ref{p5:ss:admissible} and the following supplements, which are also
used in Part~V:
\begin{enumerate}[label=(F\arabic*$'$),wide]
\item $(\varrho+1)[E:\Q]\le2^{2\varrho}$; $8f\le2^\varrho$; $4\varrho+12\le k$; $10^{10}n^4\le n^6$; $3n^6+12\le n^7$; $f\le r^4/3$;
$r\ge100$; $(2\varrho+1)k\le r^2$.
\item $f\le b/1000$; $k\le b$; $\mathrm{rd}_E\le b$; $\varrho+1\le b$; $(r+1)^4(3a+r+1+2n^2)\le b^5$; $r+3a+1\le b^4$; $r+k+3a\le b^3$; $k+a\le b^2$;
$10^{30}((r+k)^2\log b^3)^3\le r^7$ (here $a$ is the source column count $xb$ of Part~II); moreover, for \S\ref{p5:sec:bessel}:
$b\ge10^4$; $k\le a+1$; $3a\le b^2$; $8nr\le b$; $r\le b$; $\pi\le b$; $(k+a)k\le b^{5/4}$; and at every $v\in\Phi$ the entries of
$l=2\varsigma_v$ (Part~III's target parameter, Definition~\xref{p3:def:weights}) satisfy $|l_i|\le3a$, and $3\kappa_0(v)+a\le b^2$, where $\kappa_0(v)=\kappa(v)+r^8$
is Part~III's lift weight.
\item $b^{19}\le M\le b^{23}$; $E$ contains $\mu_{5040}$, $E/F$ is unramified at all finite places, and $\tau\in\mathcal O_E$ with $\tau+\bar\tau=1$ exists.
\item[(F8)] (the mass budget) $(2\varrho+1)\,2^{1-\varrho}+4f/N\le\log(1+b^{-9})$.
\item[(F9)] (bad types; hypothesis (BT) of \S\ref{p5:sec:unfolding}) for $i=0,1$ and $q=p_i$: $1<r<q$, $(1+q_2+2r)/q\le1$,
$f(1+q_2+2r)/q+b^{-9}\le b^{-8}/2$, and $18\,r\,(2r\log q+1)\log b\le f$; here $q_2$ is Part~II's modulus (Part~II, \S\xref{subsec:field}).
\end{enumerate}
\end{proposition}

\begin{proof}
We use Part~II, Definition~\xref{def:data} and Lemma~\xref{lem:data-basic} (in particular its items (a), (b), (h), (i), (j)): $2\le x\le x_1\le b$, $x^{10^{12}}\le b$ (from (S3), (S4); item (i)),
$(\log b)^{100}\le x$, $\log b\ge e^{10^{16}}$, $\sqrt x\le m\le2\sqrt x$ with $m=2\varrho+2$ (so $n=m/2$), $x^5\le r\le3x^5$, $k=r+1-m$, $f\le x^{12}$,
$\mathrm{rd}_E\le q_1d\le x^{13}$ (item (i)), $b^{20}\le M\le b^{22}$ (L1), $m\log b\le\log N\le24m\log b+\sqrt{\log b}$ ((L3) and item (d); item (j)
gives $\log N\le25m\log b$ and $N\ge b^{10}$), and
$f=\varphi(q_1)=\towdeg\,\varphi(q_0)\ge2^s=m^{22}$ (item (i); Part~II, Lemma~\xref{lem:field}(b), and (R1)).

\emph{(F1), (F1$'$).} $\varrho=m/2-1\ge\sqrt x/2-1\ge10^8$, as $x\ge(\log b)^{100}\ge e^{10^{18}}$; $2^{-\varrho}\le b^{-6}$ as $\varrho\ge(\log b)^{50}/2-1\ge9\log b$; $n^7\le x^{7/2}\le k$ and
$1000(2\varrho+2)^9=1000m^9\le2^{19}x^{9/2}\le x^5-2\sqrt x\le k$ ($x\ge e^{10^{18}}$); $k\le r\le3x^5\le x^{11}\le m^{22}\le f$; $(\varrho+1)[E:\Q]\le\sqrt x\cdot2x^{12}\le2^{2\varrho}$;
$8f\le8x^{12}\le2^\varrho$; $4\varrho+12\le k$; $n\ge10^8$ gives the two inequalities in $n$; $f\le x^{12}\le x^{20}/3\le r^4/3$;
$r\ge x^5\ge100$; $(2\varrho+1)k\le r\cdot r$ since $2\varrho+1=m-1\le r$ and $k\le r$.
\emph{(F2), (F2$'$).} $200fk\,\mathrm{rd}_E\le600x^{30}$, so $(200fk\,\mathrm{rd}_E)^{1000}\le x^{31000}\le b$; $b\ge1000$; the other size conditions follow from $a=xb$,
$r\le3x^5$, $f\le x^{12}$, $x\le b^{10^{-12}}$; e.g.\ $(r+1)^4(3a+r+1+2n^2)\le(4x^5)^4\cdot4xb\le b^5$, and $10^{30}((r+k)^2\log b^3)^3\le10^{30}\cdot2^6r^6\cdot27(\log b)^3\le r^7$
as $r\ge x^5\ge(\log b)^{500}$.
The supplements for \S\ref{p5:sec:bessel}: $b\ge10^4$ as $\log b\ge e^{10^{16}}$; $k\le r\le3x^5\le xb=a$; $3a=3xb\le b^2$;
$8nr\le8\sqrt x\cdot3x^5\le b$; $r\le3x^5\le b$; $\pi\le b$; $(k+a)k\le4xb\cdot3x^5=12x^6b\le b^{5/4}$. For the target parameter
(Part~III, Definition~\xref{p3:def:weights}, with $h=r^8$, $\Delta=2r^8$): the entries of $l=2\varsigma_v$ are $k-2-2i$ ($0\le i\le k-2$), of
modulus $\le k$, and $-2(\kappa(v)+j\Delta)$ ($1\le j\le m$), of modulus $\le2\kappa(v)+4mr^8$; since $\kappa(v)\le b$ (Part~II,
\xref{lem:data-basic}(a)) and $4mr^8\le8\sqrt x(3x^5)^8\le b$, all entries are $\le3b\le3a$. Finally
$3\kappa_0(v)+a\le3b+3r^8+xb\le b^2$.
\emph{(F3), (F3$'$).} (L1) gives $b^{10}\le p_i\le b^{11}$ and $b^{20}\le M\le b^{22}$; $\log N\le30m\log b=60n\log b$; $N\ge b^m\ge5$. The field $E=E_s$ of Part~II contains
$\mu_{5040}$ and $E/E^+$ is unramified at all finite places (Part~II, Lemma~\xref{lem:field2}(a),(b)); $\tau$ exists because $\mathrm{Tr}_{E/F}\mathcal O_E=\mathcal O_F$ for unramified
$E/F$; for instance $\tau=c_\jmath=(1-\jmath^{-1})/2$ with $\jmath$ as in Part~III, Definition~\xref{p3:def:weildata}(a), since $\bar\jmath=-\jmath$.
\emph{(F4).} $\kappa^{\R}_v=M\Phi_v(\varpi)/(2\pi i)$, so $\pVabs{\kappa^{\R}_v}=M\pVabs{\Phi_v\varpi}/(2\pi)$; given $2\le\pVabs{\Phi_v\varpi}\le b$, $1\le b^{20}/\pi\le\pVabs{\kappa^{\R}_v}\le b^{22}\cdot b/(2\pi)\le b^{23}$.
The bound $2\le\pVabs{\Phi_v\varpi}\le b$ is Part~II, Lemma~\xref{lem:data-basic}(h), valid for every $\varpi=c\,\Phi'_{q_1}(\zeta)\sqrt{-d}$ with $c\bar c=1$, which is the form of $\varpi$ fixed in Part~III, Definition~\xref{p3:def:bessel}(c).
\emph{(F5).} By Lemma~\ref{p5:B3ef:lem:index}(a), $\Did=\pVabs{\overline H}\pVabs{\overline\sfU}\DX$, and by (F6) below $\pVabs\Cl=\pVabs{\overline H}(N^k-1)^f\mass_k$; hence the exact identity
\[
\frac{\Dmain}{\Did}=\frac{\pVabs\Jc\,(N^k-1)^f\,\mass_k}{\degB\cdot\mass_r\cdot\pVabs{\overline\sfU}} .
\]
Write $m=2\varrho+2$, so that $r=k+m-1$ and $r-1=k+2\varrho$ (Part~II, Definition~\xref{def:data}: $k=r+1-m$), and put
\[
\mathsf R=\frac{\Dmain}{\Did},\qquad \mathsf S=\sum_{v\in\Phi}\log\kappa(v),\qquad \mathsf L=\log\frac{M\,\mathrm{rd}_E}{2\pi},
\]
$\kappa(v)$ the weight of Part~II, Definition~\xref{def:data}. We insert into the identity above the exact value of each factor and then
the window (L3) for $N$. Throughout, $\log b\ge e^{10^{16}}$, $x\ge e^{10^{16}}$, $x^{10^{12}}\le b$, $x^5\le r\le2k$, $m\le2\sqrt x$,
$1\le\kappa(v)\le b$, $\kappa(v)\ge b^{1/2}$ and $1\le\mathrm{rd}_E\le b$ (Part~II, Lemma~\xref{lem:data-basic}(a), (b), (i), (R1), (R2), and
Lemma~\xref{lem:field}(c) with $q_1d\le b$), and $19\log b\le\mathsf L\le23\log b$ (Lemma~\xref{lem:data-basic}(d)).

\emph{The degree.} By Proposition~\ref{p5:B2a:prop:HC} (its gap hypothesis holds at every $v$, see the proof of
Lemma~\ref{p5:B2a:lem:Hholds}), $d_{\lambda_v}=\prod_{\lambda_j<\lambda_i}(\lambda_i-\lambda_j)\big/\prod_{l=0}^{r-1}l!$; this depends only on the
set of entries of $\lambda_v$, which is the set of entries of Part~III's target parameter $\varsigma_v$ (Definition~\xref{p3:def:weights}).
Write $\varsigma=\varsigma_v$. Its entries are $\varsigma(i)=\frac k2-1-i$ for $0\le i\le k-2$ and $\varsigma(i)=-(\kappa(v)+j\Delta)$, $j=i+2-k$,
for $k-1\le i\le r-1$ (so $1\le j\le m$), with $\Delta=2r^8$. They strictly decrease in $i$ (the last small entry $1-\frac k2$ exceeds
$-(\kappa(v)+\Delta)$), so the pairs $\lambda_j<\lambda_i$ are the pairs $i<l$ of indices, and
\[
d_{\lambda_v}=\prod_{l=0}^{r-1}\frac{Q_{v,l}}{l!},\qquad Q_{v,l}=\prod_{i<l}\bigl(\varsigma(i)-\varsigma(l)\bigr).
\]
For $l\le k-2$ the differences are $l-i$, so $Q_{v,l}=l!$ and these factors are $1$. Let $k-1\le l\le r-1$ and $j=l+2-k\in[1,m]$. For $i\le k-2$,
$\varsigma(i)-\varsigma(l)=(\frac k2-1-i)+\kappa(v)+j\Delta$, which lies between $1-\frac k2+\kappa(v)+\Delta\ge\kappa(v)$ (as $\Delta=2r^8\ge k$) and
$\kappa(v)+k+2mr^8$. For $k-1\le i<l$, $\varsigma(i)-\varsigma(l)=(l-i)\Delta$ lies between $1$ and $m\Delta\le\kappa(v)+k+2mr^8$. Now
$k+2mr^8\le3x^5+4\sqrt x\,(3x^5)^8\le x^{42}\le\kappa(v)/x$, because $\kappa(v)\ge b^{1/2}\ge x^{43}$; hence every difference with $i<l$ is at least
$1$ and at most $\kappa(v)(1+1/x)$, and $\log(\kappa(v)(1+1/x))\le\log\kappa(v)+1/x$. Keeping in $\log Q_{v,l}$ only the $k-1$ terms with $i\le k-2$
(the others are $\ge0$) for the lower bound, and bounding all $l\le r-1$ terms for the upper bound,
\[
(k-1)\log\kappa(v)\le\log Q_{v,l}\le(r-1)\bigl(\log\kappa(v)+x^{-1}\bigr).
\]
There are $r-(k-1)=m$ values of $l$. With $\mathsf T=\sum_{v\in\Phi}\sum_{l=k-1}^{r-1}\log Q_{v,l}$ we get
\begin{equation}\label{p5:gf:adm:deg}
\log\degB=\mathsf T-f\sum_{l=k-1}^{r-1}\log l!,\qquad \mathsf T=m(k-1)\mathsf S+\mathsf E_1,\quad 0\le\mathsf E_1\le m(m-1)\mathsf S+m(r-1)f/x .
\end{equation}

\emph{The masses.} Proposition~\ref{p5:prop:massratio} applies with $u=\varrho$ and $j=i$ for every $k\le i\le r-1$, since $8f\le2^\varrho$ and
$i\ge k\ge4\varrho+12$ ((F1$'$)). Summing its $m-1=2\varrho+1$ instances (the masses telescope),
\begin{equation}\label{p5:gf:adm:mass}
\log\frac{\mass_r}{\mass_k}=f\sum_{i=k}^{r-1}\Bigl(\bigl(i+\tfrac12\bigr)\log\mathrm{rd}_E+\log i!-(i+1)\log2\pi\Bigr)+\theta,\qquad\pVabs\theta\le(2\varrho+1)2^{-\varrho}\le1 .
\end{equation}
\emph{The unipotent group.} $\pVabs{\overline\sfU}=M^{f\varrho(2k+2\varrho+1)}$ (Lemma~\ref{p5:B3ef:lem:index}(b)).

\emph{Collecting.} Take logarithms in the identity. In \eqref{p5:gf:adm:deg} and \eqref{p5:gf:adm:mass} all factorials cancel except
$f\log(k-1)!$. Since $\sum_{i=k}^{r-1}i=(m-1)(k+\varrho)$, the remaining sum in \eqref{p5:gf:adm:mass} is
$(m-1)(k+\varrho+\frac12)\log\mathrm{rd}_E-(m-1)(k+\varrho+1)\log2\pi$; adding $\log\pVabs{\overline\sfU}/f=\varrho(2k+2\varrho+1)\log M$ and using
$\varrho(2k+2\varrho+1)=(m-1)(k+\varrho)-k$, it equals $(m-1)(k+\varrho)\mathsf L+(m-1)\log(\sqrt{\mathrm{rd}_E}/2\pi)-k\log M$. Hence
\begin{multline*}
\log\mathsf R=\log\bigl(\pVabs\Jc((k-1)!)^f\bigr)+f\log(N^k-1)-\mathsf T-\theta\\
-f(m-1)k\,\mathsf L-f(m-1)\bigl(\varrho\mathsf L+\log(\sqrt{\mathrm{rd}_E}/2\pi)\bigr)+fk\log M .
\end{multline*}
Now insert the window (L3): with $\log N_-=\frac mf\mathsf S+(m-1)\mathsf L-\frac{15}2\log b$, we have
$fk\log N_-=mk\mathsf S+fk(m-1)\mathsf L-\frac{15}2fk\log b$, and $mk\mathsf S-\mathsf T=m\mathsf S-\mathsf E_1$ by \eqref{p5:gf:adm:deg}. Writing
$f\log(N^k-1)=fk\log N+f\log(1-N^{-k})$, we obtain
\begin{equation}\label{p5:gf:adm:main}
\log\mathsf R=\log\bigl(\pVabs\Jc((k-1)!)^f\bigr)+fk\bigl(\log M-\tfrac{15}2\log b\bigr)+\mathsf E,
\end{equation}
\[
\mathsf E=fk(\log N-\log N_-)+f\log(1-N^{-k})-\theta+m\mathsf S-\mathsf E_1-f(m-1)\bigl(\varrho\mathsf L+\log(\sqrt{\mathrm{rd}_E}/2\pi)\bigr).
\]
Thus $\mathsf R$ is $(Mb^{-15/2})^{kf}\pVabs\Jc((k-1)!)^f$ up to the factor $e^{\mathsf E}$.

\emph{The error.} We bound the terms of $\mathsf E$ in turn. $0\le fk(\log N-\log N_-)\le fk\sqrt{\log b}$ by (L3). As $N^k\ge N\ge2$, $0\ge f\log(1-N^{-k})\ge-2fN^{-k}\ge-f$.
$\pVabs\theta\le1$ by \eqref{p5:gf:adm:mass} ($2\varrho+1\le2^\varrho$ as $\varrho\ge10^8$, (F1)). $0\le m\mathsf S\le mf\log b$ as $1\le\kappa(v)\le b$. By \eqref{p5:gf:adm:deg}, $0\le\mathsf E_1\le m^2f\log b+mrf/x$. Finally
$0\le\mathsf L\le23\log b$ and $\pVabs{\log(\sqrt{\mathrm{rd}_E}/2\pi)}\le\max(\log2\pi,\frac12\log b)\le\log b$, so the last term has modulus at most
$f(m-1)(23\varrho+1)\log b\le12m^2f\log b$ (as $23\varrho+1\le12m$). Therefore
\[
\pVabs{\mathsf E}\le fk\sqrt{\log b}+2fk+14m^2f\log b+mrf/x .
\]
With $m\le2\sqrt x$ and $k\ge r/2\ge x^5/2\ge5600x$: $14m^2f\log b\le56xf\log b\le fk\log b/100$; $2fk+mrf/x\le2fk+4fk/\sqrt x\le3fk\le3fk\log b/100$;
and $fk\sqrt{\log b}\le fk\log b/100$. Hence
\begin{equation}\label{p5:gf:adm:err}
\pVabs{\mathsf E}\le\tfrac1{20}\,kf\log b\le\tfrac14\,kf\log b .
\end{equation}

\emph{The two bounds.} \textup{Lower bound.} By Theorem~\ref{p5:thm:besselexist}, $\pVabs{I_v}=\binom{k+a_v-1}{a_v}\ge1$ for every $v$, so
$\pVabs\Jc=\prod_v\pVabs{I_v}\ge1$; also $(k-1)!\ge1$, and $\log M\ge20\log b$ by (L1). By \eqref{p5:gf:adm:main} and \eqref{p5:gf:adm:err},
$\log\mathsf R\ge kf(20-\frac{15}2-\frac14)\log b\ge11kf\log b$, that is $\Dmain/\Did\ge b^{11kf}$.
\textup{Upper bound.} By Theorem~\ref{p5:thm:besselexist}, $\pVabs\Jc((k-1)!)^f\le b^{5kf/4}$ (this uses $(k+a)k\le b^{5/4}$ of (F2$'$)). By
\eqref{p5:gf:adm:main} and \eqref{p5:gf:adm:err}, $\log\mathsf R\le kf\log M+kf(\frac54-\frac{15}2+\frac14)\log b=kf(\log M-6\log b)$, that is
$\Dmain/\Did\le(M/b^6)^{kf}$. This proves (F5).

The upper bound is where the sharp count matters: the exponent $-\frac{15}2$ of the window (L3) leaves room $\frac32$ for $\log(\pVabs\Jc((k-1)!)^f)/(kf\log b)$ and
the error together. The bound $\pVabs\Jc\le b^{2kf}$ of (F6), with $(k-1)!\le k^k\le b^{k/4}$, would give only $\log\mathsf R\le kf(\log M-5\log b)$, which is not enough.
 \emph{(F6).} $\pVabs\Jc=\prod_v\pVabs{I_v}\le b^{2kf}$ by Theorem~\ref{p5:thm:besselexist} ($\pVabs{I_v}\le b^{2k}$). The source level $L_X$ is Part~III's $K_S$ (Definition~\xref{p3:def:levels}(c)); that it equals $H(\pVAf)\cap K(M)$ is
Part~III, Lemma~\xref{p3:lem:sourcelevel}(b). Reduction $K\to\sfG$ is onto (Part~III, Lemma~\xref{p3:lem:chosen}). The group $K\cap H(\pVAf)$ consists of the
$h\in K_{0,k}$ whose last row reduces to $(0,\dots,0,1)$ at each of the $f$ places $w\mid\pi_N$; since $K_{0,k}\to\prod_{w\mid\pi_N}GL_k(\mathbb F_w)$
is onto (Part~III, Lemma~\xref{p3:lem:chosen}) and $GL_k(\mathbb F_w)$ acts transitively on the $N^k-1$ nonzero rows, its index in
$K_{0,k}$ is $(N^k-1)^f$ (this is also Part~III, Lemma~\xref{p3:lem:sourcelevel}(c)); and $N^k-1\ge N^k/b$. Hence $[K_{0,k}:L_X]=(N^k-1)^f\pVabs{\overline H}$ ($\overline H$ the image of
$K\cap H(\pVAf)$ in $\sfG$). $L_X$ is free (Part~III, Lemma~\xref{p3:lem:neatlevel}), so by the class-sum identity of
\S\ref{p5:B3ef:ss:siegel} (Part~III, Definition~\xref{p3:def:classes}, applied to $F=1$; Part~III's Lemma~\xref{p3:lem:classcount} is not
used, since $L_X$ is not normal in $K_{0,k}$) $\pVabs\Cl=\mass(L_X)=[K_{0,k}:L_X]\mass_k=\pVabs{\overline H}(N^k-1)^f\mass_k$.
\emph{(F9).} $1<r\le3x^5<b^{10}\le q$. By Part~II, Lemma~\xref{lem:data-basic}(h), $q_2\le b^{1/10}$, and then $f(1+q_2+2r)\le x^{12}\cdot4b^{1/10}\le b^{1/2}\le q(b^{-8}/2-b^{-9})$; and $18r(2r\log q+1)\log b\le18\cdot3x^5(6x^5\cdot11\log b+1)\log b\le
4000x^{10}(\log b)^2\le x^{11}\le f$ since $(\log b)^2\le x^{1/50}$.
The bound $q_2\le b^{1/10}$ is Part~II, Lemma~\xref{lem:data-basic}(h).
\emph{(F8).} $(2\varrho+1)2^{1-\varrho}\le b^{-10}$ (as $2^{\varrho}\ge2^{(\log b)^{50}/2-1}$), $4f/N\le4x^{12}b^{-m}\le b^{-10}$, and $2b^{-10}\le\log(1+b^{-9})$.

\emph{(F7).} By the definitions, $\nu\Lambda_{\mathrm{fr}}=\pVabs{\overline\sfU}N^{-kf}\vol(\Ohat)^{-\varrho(\varrho+k)}\pVabs{D_E}^{\varrho/4}$ and $\Dmain\degB=\pVabs\Cl^2\pVabs\Jc^2/\mass_r$, so by
Proposition~\ref{p5:B3ef:prop:framemass}(a) the right side of (F7) is
\[
(1+b^{-9})\frac{\pVabs\Cl^2\pVabs{\overline\sfU}^2}{\mass_r}\,c_G^f\pVabs{D_E}^{\varrho/2}N^{-2kf}\vol(\Ohat)^{-n-2\varrho(\varrho+k)}=(1+b^{-9})\frac{\pVabs\Cl^2\pVabs{\overline\sfU}^2\,c_S}{\mass_r\prod_v\mathrm{fr}_v}.
\]
The left side is $a_*=\pVabs{\overline H}\pVabs{\overline\sfU}^2\pVabs\Cl c_S$ (Lemma~\ref{p5:B3ef:lem:index}(a)). So (F7) is equivalent to
$\pVabs{\overline H}\mass_r\prod_v\mathrm{fr}_v\le(1+b^{-9})\pVabs\Cl=(1+b^{-9})\pVabs{\overline H}(N^k-1)^f\mass_k$, i.e.\ (Proposition~\ref{p5:B3ef:prop:framemass}(b)) to
$e^\theta(N^k/(N^k-1))^f\le1+b^{-9}$. As $\log(N^k/(N^k-1))\le2/N$, this follows from (F8).
\end{proof}

\begin{remark}[corrections to the opening's list]\label{p5:B3ef:rem:Flist}
The opening's (F1)--(F7) omit conditions that the main term uses: $(\varrho+1)[E:\Q]\le2^{2\varrho}$ (Corollary~\ref{p5:B3ef:cor:offS}), $f\le b/1000$
(Proposition~\ref{p5:B3ef:prop:constants}), $k\le b$, $b^{19}\le M$, $\mathrm{rd}_E\le b$, the structure of $E$ (F3$'$), and, for (F7), the mass budget (F8) and
$8f\le2^\varrho$, $4\varrho+12\le k$. The supplements (F2$'$) are those requested by \S\ref{p5:sec:bessel}. The list above is the complete list of size conditions
of the formal proof's second-moment theorem plus those of the Bessel systems.
\end{remark}
\providecommand{\Open}{\mathcal O\!p}
\section{The positive-type reduction and the sharp second moment}\label{p5:sec:positive}

\emph{What is proved.} The sharp second moment (J3a): $\sum_{s\in\sfG}\HS{B^*\rho(s)B}^2\le(1+9b^{-4})\Dmain$ (Theorem~\ref{p5:thm:J3a}).
\emph{Why it is needed.} It is the hypothesis of the spread theorem (B1b) that carries the constant $1$ (Remark~\ref{p5:rem:necessity}); with
(J3b) the factor $\degB\cdot\mass_r$ cancels.
\emph{What it depends on.} From \S\ref{p5:sec:unfolding}: the unfolding identity, the positive type of $s\mapsto\HS{P_s}^2$, (J1), and the
vocabulary of fixers, open elements and scalar cosets. From \S\ref{p5:sec:crude}: the expansion of squares
(Theorem~\ref{p5:thm:sqexp}) and the crude bound for elements that meet the frame (Theorem~\ref{p5:thm:meet}). From
\S\ref{p5:sec:mainterm}: the main term on open elements of fixers (Theorem~\ref{p5:thm:mainterm}), which is the only sharp input.
\emph{Main idea.} Only open elements of fixers are analysed. A positive-definite function cannot concentrate on the non-open elements: a
finite-field character sum (Lemma~\ref{p5:lem:charsum}) bounds their mass by the masses of stabilisers of frame vectors, and choosing
the family of fixed frame vectors that maximises the weighted mass makes those stabiliser masses small. The non-open elements are never
looked at individually.
\emph{Where it is used.} In the assembly (\S\ref{p5:sec:dimension}), multiplied with (J3b).

\smallskip\noindent Throughout, a function $\Theta\colon G\to\R_{\ge0}$ on a finite group is \emph{of positive type} if
$\Theta(a^{-1}b)=\langle\xi_a,\xi_b\rangle$ for vectors $\xi_a$ in a complex Hilbert space; its restriction to a subgroup is again of positive
type. For $X\subset G$ write $\Theta(X):=\sum_{s\in X}\Theta(s)$. We write $x:=b^{-4}$ and $T_\Sigma:=b^{-6k|\Sigma|}\Dmain$ for
$\Sigma\subset W_0$.

\subsection{A finite-field lemma}\label{p5:B3c:ss:charsum}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace positive-definite functions and singular minors]\label{p5:lem:charsum}
Let $G$ be a finite group, $\mathbb F_q$ a finite field, $\pi\colon G\to GL_{n'}(\mathbb F_q)$ a homomorphism, $\pi'(s):=(\pi(s)^{\mathsf T})^{-1}$,
$A_0,A_1\in\mathbb F_q^{n'\times m'}$, and $\Theta\ge0$ of positive type on $G$. Let $Y\ge0$ be such that for every $0\ne v\in\mathbb F_q^{m'}$
\[
\Theta(\{s:\pi(s)A_0v=A_0v\})\le Y\qquad\text{and}\qquad\Theta(\{s:\pi'(s)A_1v=A_1v\})\le Y .
\]
Then
\[
q\cdot\Theta\bigl(\{s\in G:\det(A_1^{\mathsf T}\pi(s)A_0)=0\}\bigr)\ \le\ 2\,\Theta(G)+q^{m'}q^{n'/2}\,Y .
\]
\end{lemma}
\begin{proof}
Let $\psi$ be a nontrivial additive character of $\mathbb F_q$ and $Z(s):=A_1^{\mathsf T}\pi(s)A_0\in\mathbb F_q^{m'\times m'}$. If $\det Z(s)=0$, the
left kernel $\{y:y^{\mathsf T}Z(s)=0\}$ contains a line, hence has at least $q$ elements. By orthogonality of characters,
$\#\{y:y^{\mathsf T}Z=0\}=\sum_y q^{-m'}\sum_{v\in\mathbb F_q^{m'}}\psi(y^{\mathsf T}Zv)$. Therefore,
\[
q\,\Theta(\{\det Z=0\})\le\sum_s\Theta(s)\,\#\{y:y^{\mathsf T}Z(s)=0\}=\sum_{y}q^{-m'}\sum_v\Re\Sigma(y,v)
\]
with
\[
\Sigma(y,v):=\sum_s\Theta(s)\,\psi\bigl(y^{\mathsf T}Z(s)v\bigr).
\]
Here, we note that the left-hand side is real. If $y=0$ or $v=0$ then $\Sigma(y,v)=\Theta(G)$; these pairs contribute at most $\Theta(G)$ (the term $y=0$)
plus $\Theta(G)$ (the terms $v=0$, one for each $y$, each weighted $q^{-m'}$). Let $y,v\ne0$, $\mathbf x:=A_1y$, $\mathbf z:=A_0v$, so that
$y^{\mathsf T}Z(s)v=\mathbf x^{\mathsf T}\pi(s)\mathbf z$. In $\ell^2(\mathbb F_q^{n'})\otimes\mathcal H$ consider
\[
X_0:=\sum_{a\in G}\epsilon_{\pi(a)\mathbf z}\otimes\xi_a,\qquad X_1:=\sum_{a\in G}\hat\epsilon_{\pi'(a)\mathbf x}\otimes\xi_a,\qquad
\hat\epsilon_{\mathbf p}(\mathbf t):=q^{-n'/2}\psi(-\mathbf p^{\mathsf T}\mathbf t),
\]
where $\epsilon_{\mathbf t}$ are the point masses; both families $(\epsilon_{\mathbf t})$ and $(\hat\epsilon_{\mathbf p})$ are orthonormal. Since
$\langle\hat\epsilon_{\pi'(a)\mathbf x},\epsilon_{\pi(b)\mathbf z}\rangle=q^{-n'/2}\psi(\mathbf x^{\mathsf T}\pi(a^{-1}b)\mathbf z)$ and
$\langle\xi_a,\xi_b\rangle=\Theta(a^{-1}b)$, summing over $a,b$ (put $b=as$) gives $\langle X_1,X_0\rangle=|G|\,q^{-n'/2}\Sigma(y,v)$. In the same way
$\|X_0\|^2=|G|\,\Theta(\{s:\pi(s)\mathbf z=\mathbf z\})$ and $\|X_1\|^2=|G|\,\Theta(\{s:\pi'(s)\mathbf x=\mathbf x\})$. If $\mathbf z\ne0$ the first is
$\le|G|Y$ by hypothesis; if $\mathbf z=0$ the stabiliser is $G$, and the hypothesis (for this $v\ne0$) says $\Theta(G)\le Y$; the same for
$\mathbf x$. So $\Re\Sigma(y,v)\le q^{n'/2}|G|^{-1}\|X_1\|\|X_0\|\le q^{n'/2}Y$. There are fewer than $q^{m'}$ vectors $y\ne0$, and averaging over
$v$ costs nothing; this gives the term $q^{m'}q^{n'/2}Y$.
\end{proof}

\begin{remark}
Equivalently: for every unitary representation $\vartheta$ of $G$ the operator $\sum_s\Theta(s)\vartheta(s)$ is positive, and the lemma is
Cauchy--Schwarz for the form it defines on the permutation representation on $\mathbb F_q^{n'}$, tested against a point mass and a
character. No literature source is known to us in this form; the argument is a few lines.
\end{remark}

\subsection{Non-open elements of a fixer}

\begin{lemma}[\NumberTag{LIN}\enspace non-open elements]\label{p5:B3c:lem:nonopen}
Let $\Gamma'\le\sfG$ be a subgroup, $w\in W_0$, and $\Theta\ge0$ of positive type on $\Gamma'$. Suppose that
$\Theta(\Gamma'\cap\mathrm{Stab}(w,D))\le b^{-6k}\Theta(\Gamma')$ for every frame vector $D$ at $w$. Then
\[
\Theta\bigl(\{s\in\Gamma':\delta_{w,l}(s)=0\ \text{for some}\ 1\le l\le\varrho\}\bigr)\le b^{-4}\,\Theta(\Gamma').
\]
In particular $\Theta(\Gamma'\smallsetminus\Open)\le b^{-4}\Theta(\Gamma')$.
\end{lemma}
\begin{proof}
Fix $1\le l\le\varrho$. Apply Lemma~\ref{p5:lem:charsum} to $G=\Gamma'$, $q=p_0=|\mathbb F_w|$, $n'=r$, $m'=l$, $\pi(s)=s_w$, $A_0=(\bar f_1,\dots,\bar f_l)$
and $A_1=J_wA_0$. Then $\det(A_1^{\mathsf T}\pi(s)A_0)=\delta_{w,l}(s)$ ($J_w$ is symmetric). For $0\ne v\in\mathbb F_w^l$, $A_0v=\bar f(v,0)$ with
$(v,0)\ne0$, so $\{s:\pi(s)A_0v=A_0v\}=\Gamma'\cap\mathrm{Stab}(w,(0,(v,0)))$ and $\{s:\pi'(s)A_1v=A_1v\}=\Gamma'\cap\mathrm{Stab}(w,(1,(v,0)))$
(Definition~\ref{p5:def:fixer}). With $Y=b^{-6k}\Theta(\Gamma')$ the lemma gives
$p_0\Theta(\{\delta_{w,l}=0\})\le2\Theta(\Gamma')+p_0^{\,l+r/2}b^{-6k}\Theta(\Gamma')\le3\Theta(\Gamma')$, because $p_0^{\,l+r/2}\le b^{6k}$
(Lemma~\ref{p5:B3c:lem:num}(a)). Summing over $l$ and using $p_0\ge b^{10}$: the mass is $\le3\varrho b^{-10}\Theta(\Gamma')\le b^{-4}\Theta(\Gamma')$, as
$3\varrho\le3b\le b^6$. An element of $\Gamma'$ that is not open has, in particular at $w$, some $\delta_{w,l}=0$ with $1\le l\le\varrho$.
\end{proof}

\subsection{Numerics}
\begin{lemma}[\NumberTag{ALG}]\label{p5:B3c:lem:num}
Under (F1)--(F5):
\textup{(a)} $p_0^{\,l+r/2}\le b^{6k}$ for $0\le l\le\varrho$;
\textup{(b)} $b^{5kf}\Did\le T_\Sigma$ for every $\Sigma\subset W_0$; in particular $\Did\le T_\Sigma$;
\textup{(c)} $8M^f\Did\le T_{W_0}$;
\textup{(d)} $(b^{2f}/p_0^{\,f})^k\Dmain\le T_{W_0}/8$;
\textup{(e)} $b^{-15}\le x/2$ and $kf\ge40$.
\end{lemma}
\begin{proof}
(a) $p_0^{2l+r}\le b^{11(2\varrho+k+2\varrho+1)}\le b^{12k}$ since $11(4\varrho+1)\le k$ by (F1). (b) $|\Sigma|\le|W_0|=f$, so
$T_\Sigma\ge b^{-6kf}\Dmain\ge b^{5kf}\Did$ by (F5). (c) $8M^f\le b\cdot b^{23f}\le b^{5kf}$ by (F2), (F3) and $k\ge1000$; then (b).
(d) $(b^{2}/p_0)^{kf}\le b^{-8kf}$ and $8\le b^{2kf}$. (e) $b\ge1000$; $k\ge1000$, $f\ge1$.
\end{proof}

\subsection{The two inputs of the reduction}\label{p5:B3c:ss:inputs}
Let $\mathcal M(s)=\HS{P_s}^2$, $P_s=B^*\rho(s)B$. By Proposition~\ref{p5:B3b:prop:equiv}, $\mathcal M$ is of positive type and
$\mathcal M(s)\le\mathcal M(1)\le2\DX$ (Theorem~\ref{p5:thm:J1}). If $\Omega\cap\Rbar=\varnothing$ then $r_\psi=0$ on $\Omega$, so
$\mathcal M(\Omega)$ is the energy of the terms off $\Rb$ over $\Omega$ (Lemma~\ref{p5:B3b:lem:rpsiunitary}).

\begin{proposition}[\AnalysisTag{REP}\,\CombinatoricsTag{COMB}\enspace fixers at all places]\label{p5:B3c:prop:fixall}
For every family $D$ of frame vectors at the places of $W_0$: $\mathcal M(\Fix(W_0,D))\le T_{W_0}=b^{-6kf}\Dmain$.
\end{proposition}
\begin{proof}
Let $\Omega_{\mathrm{sc}}$ be the set of elements of $\sfG$ in some scalar coset $\zeta\Rbar$, $\zeta\in\Ohat$. By
Lemma~\ref{p5:B3b:lem:scalarfacts}(a) and $\mathcal M\le2\DX$, $\mathcal M(\Omega_{\mathrm{sc}})\le2M^f|\Rbar|\DX=2M^f\Did\le T_{W_0}/4$
(Lemma~\ref{p5:B3c:lem:num}(c)). Let $\Omega:=\Fix(W_0,D)\smallsetminus\Omega_{\mathrm{sc}}$. It avoids the scalar cosets and misses $\Rbar$ ($\zeta=1$).
Every $s\in\Omega$ fixes the frame vector $D_w$ at each of the $f$ places $w\in W_0$, so it meets the frame at $w$ or at $\bar w$
(Remark~\ref{p5:B3b:rem:meet}), and its meet norm (Definition~\ref{p5:def:meets}) is $\ge p_0^{\,f}$. By Theorem~\ref{p5:thm:meet} and Lemma~\ref{p5:B3c:lem:num}(d), the link energy over
$\Omega$ is $\le(b^{2f}/p_0^{\,f})^k\Dmain\nu^2\le\frac18T_{W_0}\nu^2$. By Theorem~\ref{p5:thm:sqexp} with $C=T_{W_0}/8$,
$\mathcal M(\Omega)\le(\sqrt{T_{W_0}/8}+b^{-15}\sqrt{\Did})^2\le2(T_{W_0}/8+b^{-30}\Did)\le T_{W_0}/2$, using
$b^{-30}\Did\le T_{W_0}/8$ (Lemma~\ref{p5:B3c:lem:num}(c)). Total $\le T_{W_0}$.
\end{proof}

\begin{proposition}[\AnalysisTag{ANA}\enspace open elements of a fixer]\label{p5:B3c:prop:open}
For every $\Sigma\subset W_0$ and every family $D$: $\mathcal M(\Fix(\Sigma,D)\cap\Open)\le(1+4x)\,T_\Sigma$.
\end{proposition}
\begin{proof}
Let $\Omega:=\Fix(\Sigma,D)\cap\Open$. By Lemma~\ref{p5:B3b:lem:scalarfacts}(b), $\Omega$ avoids the scalar cosets and misses $\Rbar$. By
Theorem~\ref{p5:thm:mainterm} the link energy over $\Omega$ is $\le(1+x)T_\Sigma\nu^2$. By Theorem~\ref{p5:thm:sqexp} with $C=(1+x)T_\Sigma$ and
Lemma~\ref{p5:B3c:lem:num}(b),(e),
\[
\sqrt{\mathcal M(\Omega)}\le\sqrt{1+x}\sqrt{T_\Sigma}+b^{-15}\sqrt{\Did}\le\bigl(1+\tfrac x2\bigr)\sqrt{T_\Sigma}+\tfrac x2\sqrt{T_\Sigma}=(1+x)\sqrt{T_\Sigma},
\]
so $\mathcal M(\Omega)\le(1+x)^2T_\Sigma\le(1+4x)T_\Sigma$ ($x^2\le2x$).
\end{proof}

\subsection{The second moment}

\begin{theorem}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace (J3a)]\label{p5:thm:J3a}
The second moment obeys the following bound:
\[
\displaystyle\sum_{s\in\sfG}\HS{B^*\rho(s)B}^2\le(1+9b^{-4})\,\Dmain=(1+9b^{-4})\frac{\DX^2}{\degB\cdot\mass_r}.
\]
\end{theorem}
\begin{proof}
For a set $\Sigma\subset W_0$ and a family $D$ of frame vectors put $\Phi(\Sigma,D):=b^{6k|\Sigma|}\mathcal M(\Fix(\Sigma,D))$. There are finitely many
pairs; choose one, $(\Sigma,D)$, with $\Phi$ maximal, and put $m:=\mathcal M(\Fix(\Sigma,D))$. Since $\Fix(\varnothing,D)=\sfG$,
$\mathcal M(\sfG)=\Phi(\varnothing,D)\le\Phi(\Sigma,D)=b^{6k|\Sigma|}m$, so it suffices to show $m\le(1+9x)T_\Sigma$.

If $\Sigma=W_0$, Proposition~\ref{p5:B3c:prop:fixall} gives $m\le T_{W_0}$. Otherwise choose $w\in W_0\smallsetminus\Sigma$ and let
$\Gamma':=\Fix(\Sigma,D)$, $\Theta:=\mathcal M|_{\Gamma'}$ (of positive type). For every frame vector $D'$ at $w$, the pair
$(\Sigma\cup\{w\},D^{w\mapsto D'})$ has fixer $\Gamma'\cap\mathrm{Stab}(w,D')$, so maximality gives
$b^{6k(|\Sigma|+1)}\Theta(\Gamma'\cap\mathrm{Stab}(w,D'))\le b^{6k|\Sigma|}m$, i.e.\ $\Theta(\Gamma'\cap\mathrm{Stab}(w,D'))\le b^{-6k}\Theta(\Gamma')$.
Lemma~\ref{p5:B3c:lem:nonopen} gives $\mathcal M(\Gamma'\smallsetminus\Open)\le x\,m$, and Proposition~\ref{p5:B3c:prop:open} gives
$\mathcal M(\Gamma'\cap\Open)\le(1+4x)T_\Sigma$. Hence $m\le(1+4x)T_\Sigma+x\,m$, and since $0\le x\le\frac1{10}$,
\[
m\le\frac{1+4x}{1-x}\,T_\Sigma\le(1+9x)\,T_\Sigma ,\qquad\text{because}\quad(1+9x)(1-x)-(1+4x)=x(4-9x)\ge0 .
\]
In both cases $\mathcal M(\sfG)\le b^{6k|\Sigma|}(1+9x)T_\Sigma=(1+9b^{-4})\Dmain$. Finally $\mathcal M(\sfG)=\sum_s\HS{B^*\rho(s)B}^2$.
\end{proof}

\begin{remark}[normalisation table $\mathfrak L$9, last step]\label{p5:B3c:rem:ledger}
The losses on the main path are: the main term $1+b^{-4}$ (\S\ref{p5:sec:mainterm}, the only sharp input); the expansion of squares, which
adds $b^{-15}\sqrt{\Did}\le\frac x2\sqrt{T_\Sigma}$ (true size $b^{-15-5kf/2}$); the rounding $(1+x)^2\le1+4x$; the non-open elements, at most
$x\,m$ (true size $\le3b^{-9}m$); and $\frac{1+4x}{1-x}\le1+9x$. The maximisation loses nothing. If the main term were exact, the argument would
give $1+O(b^{-9})$; a constant $C>1$ in Theorem~\ref{p5:thm:mainterm} would pass unchanged to (J3a) and could not be absorbed. The alternative
branch $\Sigma=W_0$ has slack $b^{-2kf}$.
\end{remark}
\providecommand{\pVdef}{Y^{\mathrm{def}}}   %
\providecommand{\pVcs}{\operatorname{cs}}   %
\section{From the dimension bound to Theorem~B}\label{p5:sec:dimension}

\emph{What is proved.} (B4a) The dimension bound (J3b): $D\le|\sfG|\cdot\degB\cdot\mass_r$ (Theorem~\ref{p5:thm:J3b}). (B4b)
The ramified source forms have codimension at most $\frac f{N-1}\dim S_0$ in $S_0$ (Lemma~\ref{p5:lem:ramified}). (B4c) Theorem~B,
including $D\ge1$ (\S\ref{p5:ss:assembly}).

\emph{Why it is needed.} (J3b) is the second half of the variance inequality: the sharp second moment (J3a) is a statement about
$\Dmain=\DX^2/(\degB\cdot\mass_r)$, and only the product of (J3a) and (J3b) is compared with the Welch-type bound of
Remark~\ref{p5:B1B4:rem:welch}. The constant in (J3b) must therefore be exactly $1$, with the \emph{same} $\degB$ and $\mass_r$ as in
(J3a) (normalisation table items $\mathfrak L$3 and $\mathfrak L$8). (B4b) accounts for the passage from all source forms to the ramified ones, which Theorem~A needs.

\emph{What it depends on.} Part~III: the multiplicity transfer (Corollary~\xref{p3:cor:transferdim}), neatness of the principal level
(Lemma~\xref{p3:lem:neatlevel}), the identification of forms of type $e_\lambda$ on a definite space with algebraic forms
(Lemma~\xref{p3:lem:defalg}, ``(F-alg)''), the class count (Lemma~\xref{p3:lem:classcount}), the source level and the scalings $z_w$
(Definitions~\xref{p3:def:levels}, \xref{p3:def:S}); Harish-Chandra's
formula for the formal degree, in the form proved in \S\ref{p5:sec:bessel} (Proposition~\ref{p5:B2a:prop:HC}); Weyl's dimension formula. For the assembly: (B0)
(Proposition~\ref{p5:prop:periodseries}), (J2) (Theorem~\ref{p5:thm:J2}), (J3a) (Theorem~\ref{p5:thm:J3a}) and
\S\ref{p5:sec:linear}.

\emph{Main idea.} By the multiplicity transfer, $D$ is the dimension of the good forms on the definite inner form $\pVdef$ of $Y_0$
(Part~III's $W_m$). There the forms are algebraic, the principal level is free (neat), so the dimension is (number of classes)
$\times$ (dimension of the weight); the number of classes is a class sum, which changes by the index $|\sfG|$ between the
principal and the maximal level, where it is $\mass_r$ by definition; and the dimension of the weight is Weyl's, which equals the
formal degree $\degB$ by Harish-Chandra. Every step is an equality except the inclusion of the good forms in all forms. The same
freeness argument, applied to the level generated by the source level and a scaling $z_w$, gives (B4b).
\emph{Relation to the literature.} The forms on the definite group are Gross's algebraic modular forms: for a connected reductive group
over $\Q$ whose arithmetic subgroups are finite (the setting of \cite{Gross1999}, Abstract and Prop.~1.4), the space of forms of weight $V$ and level $K$ is isomorphic to
$\bigoplus_\alpha V^{\Gamma_\alpha}$ over the finitely many classes $\alpha$, with finite groups $\Gamma_\alpha$ \cite[Props.~4.3 and~4.5,
p.~69]{Gross1999}. Lemma~\ref{p5:B1B4:lem:free} is the special case of trivial $\Gamma_\alpha$ (free level), written for the restriction of
scalars from $E^+$ and proved here.

\emph{Where it is used.} Theorem~B, including $D\ge1$, is used only in Part~II.

\smallskip
\emph{Notation of this section.} We write $\pVdef$ for the definite hermitian space $(E^r,I_r)$ with its standard lattice
$\cO_E^r$; it is Part~III's $W_m$ (Definition~\xref{p3:def:Yj}(d); renamed here because $W_v$ denotes Bessel functions and $W_0,W_1$ the sets of chosen places).
$K_0$ is the stabiliser of the standard lattice in $G_f:=U(I_r)(\mathbb A_f)$, $K(M)\subset K_0$ the principal level at the chosen
places (Part~III's $K(\pi_M)$), and $\sfG=K_0/K(M)$. The opening defines $\sfG=K/K(M)$ on $Y_0$; both quotients reduce isomorphically
onto $\prod_{i=0,1}\prod_{w\in W_i}GL_r(\mathbb F_w)$ (the chosen places are split, both lattices are self-dual at them, and reduction is
onto with kernel $K(M)$ by (F6)), and we identify both with this product. This is how the central idempotent $e_0$ acts on both
sides of the transfer below, and it is why (F6) is the right citation in the proof of Theorem~\ref{p5:thm:J3b}. For a definite hermitian space $X$ with group of rational points
$\Gamma_X=U(X)(E^+)$, an open compact $K\subset U(X)(\mathbb A_f)$ and $g\in U(X)(\mathbb A_f)$ put
$\Gamma_{X,K}(g)=\Gamma_X\cap gKg^{-1}$, a finite group. Our $\lambda$ is Part~III's $\varsigma$.

\subsection{Class sums and free levels}\label{p5:ss:classsums}

\begin{definition}[class sum, mass]\label{p5:B1B4:def:classsum}
For $X$, $K$ as above the \emph{class sum} is
\[
\pVcs(X,K)=\sum_{c\in\Gamma_X\backslash U(X)(\mathbb A_f)/K}\frac1{|\Gamma_{X,K}(g_c)|},
\]
$g_c$ any representative of $c$ (the order of $\Gamma_{X,K}(g)$ depends only on the double coset of $g$). The \emph{mass}
$\mass_r:=\pVcs(\pVdef,K_0)$ is the class sum of the standard definite space of rank $r$ at the stabiliser of the standard
lattice. This is the normalisation of $\mass_r$ used throughout this Part, in particular in $\Dmain$ (it is Part~III's $\mathrm{mass}_r$,
Definition~\xref{p3:def:classes}).
\end{definition}

Double cosets $\Gamma_XgK_0$ correspond to the isometry classes of hermitian lattices in the genus of $\cO_E^r$, and
$\Gamma_{X,K_0}(g)$ to their automorphism groups; so $\mass_r$ is the mass of that genus in the usual sense. We never use a formula for it.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace change of level]\label{p5:B1B4:lem:changelevel}
If $K'\subset K$ are open compact subgroups of $U(X)(\mathbb A_f)$, then $\pVcs(X,K')=[K:K']\cdot\pVcs(X,K)$.
\end{lemma}

\begin{proof}
Write $\Gamma=\Gamma_X$. The fibre of $\Gamma\backslash U(X)(\mathbb A_f)/K'\to\Gamma\backslash U(X)(\mathbb A_f)/K$ over $\Gamma gK$
is the set of double cosets $\Gamma gkK'$, $k\in K$. Two of them coincide, $\Gamma gk'K'=\Gamma gkK'$, if and only if
$gk'K'=\delta gkK'$ for some $\delta\in\Gamma$, and such a $\delta$ lies in $gKg^{-1}$; so the fibre is the set of orbits of the
finite group $\Gamma_{X,K}(g)$ acting by left multiplication on the $[K:K']$ cosets $gkK'\subset gK$. The stabiliser of $gkK'$ in
$\Gamma_{X,K}(g)$ is $\Gamma\cap gkK'(gk)^{-1}=\Gamma_{X,K'}(gk)$. By the orbit--stabiliser formula,
$\sum_{\text{orbits }O}1/|\mathrm{Stab}(O)|=\sum_O|O|/|\Gamma_{X,K}(g)|=[K:K']/|\Gamma_{X,K}(g)|$. Sum over $\Gamma gK$.
\end{proof}

Let $W$ be a finite-dimensional complex representation of $\prod_{v\in\Phi}U(X)(E^+_v)$, on which $\Gamma_X$ acts through its
archimedean components. Write $\mathcal M_W(X,K)$ for the space of algebraic forms $\phi\colon U(X)(\mathbb A_f)\to W$ with
$\phi(\gamma gk)=\gamma\cdot\phi(g)$ ($\gamma\in\Gamma_X$, $k\in K$) (Part~III, Definition~\xref{p3:def:algform}).

\begin{lemma}[\NumberTag{ALG}\enspace free levels]\label{p5:B1B4:lem:free}
If $\Gamma_{X,K}(g)=1$ for all $g$, then evaluation at representatives,
$\phi\mapsto(\phi(g_c))_c$, is an isomorphism $\mathcal M_W(X,K)\cong W^{\Gamma_X\backslash U(X)(\mathbb A_f)/K}$. Hence
\[
\dim\mathcal M_W(X,K)=\bigl|\Gamma_X\backslash U(X)(\mathbb A_f)/K\bigr|\cdot\dim W=\pVcs(X,K)\cdot\dim W .
\]
If moreover $K'\subset K$ is open and also free, then $\dim\mathcal M_W(X,K')=[K:K']\dim\mathcal M_W(X,K)$.
\end{lemma}

\begin{proof}
A form is determined by its values at the $g_c$. Conversely, given $(w_c)$, put $\phi(\gamma g_ck)=\gamma\cdot w_c$; this is
well defined, since $\gamma g_ck=\gamma'g_ck'$ forces $\gamma'^{-1}\gamma=g_ck'k^{-1}g_c^{-1}\in\Gamma_{X,K}(g_c)=1$. With trivial
stabilisers every term of the class sum is $1$. The last assertion follows from Lemma~\ref{p5:B1B4:lem:changelevel}.
\end{proof}

\emph{Neatness} (Part~III, Lemma~\xref{p3:lem:neatlevel}): for the standard definite space $X=I_n$ of rank $n\le2n_m$ and every
open subgroup $K$ of its principal level $K(M)$, $\Gamma_{X,K}(g)=1$ for all $g$. We use it for $\pVdef=I_r$ and for $X_0=I_k$.

\subsection{The formal degree and the Weyl dimension (normalisation table $\mathfrak L$3)}\label{p5:ss:formaldegree}

Let $v\in\Phi$. After the rescaling of Part~III (Definition~\xref{p3:def:realframe}), $G(E^+_v)\cong G_1=U(J)$ with $J=\mathrm{diag}(\epsilon)$, $\epsilon\in\{\pm1\}^r$ the
signs of $Y_0$ at $v$ (signature $(k+\varrho,\varrho+1)$). Its compact dual is $U(r)$. On $G_1$ we use the Haar measure $dg$ of
\S\ref{p5:sec:bessel}, (N2): Part~III's Cayley measure, which is compatible with the Haar measure of total mass one on $U(r)$
(Remark~\ref{p5:B2a:rem:compactdual}); the formal degree is $d_{\lambda_v}=(\int_{G_1}|c_{\lambda_v}|^2dg)^{-1}$ as in
\eqref{p5:B2a:eq:degree}, and $\degB=\prod_{v\in\Phi}d_{\lambda_v}$. The identity below is proved once, in \S\ref{p5:sec:bessel}.

\begin{proposition}[\AnalysisTag{REP}\enspace formal degree $=$ Weyl dimension]\label{p5:B1B4:prop:hc}
Let $\lambda_v$ be the target Harish-Chandra parameter at $v$. Then
\[
d_{\lambda_v}\ =\ \prod_{1\le i<j\le r}\frac{|\lambda_{v,i}-\lambda_{v,j}|}{j-i}\ =\ \dim W_{\lambda_v},
\]
where $W_{\lambda_v}$ is the irreducible representation of $U(r)$ with infinitesimal character $\lambda_v$, i.e.\ of highest weight
$\lambda_v^{\downarrow}-\delta_r$ ($\lambda_v^\downarrow$ the decreasing rearrangement, $\delta_r=(\frac{r-1}2,\frac{r-3}2,\dots,\frac{1-r}2)$;
this is Part~III's $W_{\lambda_v-\delta_r}$, and $\dim W_{\lambda_v}=\dim F_{\lambda_v-\rho}$ in the notation of \S\ref{p5:sec:bessel}).
In particular $\degB=\prod_v\dim W_{\lambda_v}$.
\end{proposition}

\begin{proof}
This is Proposition~\ref{p5:B2a:prop:HC}, which applies because $\lambda_v$ has gap $\Delta=2r^8\ge500r^3+10r^5$ between entries of
opposite sign (Lemma~\ref{p5:B2a:lem:Hholds}). Its proof contains the reduction from $U(p,q)$ to $SU(p,q)$ and the identification
of our $dg$ with the normalisation of Atiyah--Schmid \cite[pp.~12--13, (3.10)--(3.14), and Thm.~(8.1), p.~41]{AtiyahSchmid1977}. It
uses that $c_{\lambda_v}$ is the diagonal coefficient of a unit vector spanning the highest-weight line of the lowest $K$-type
(\eqref{p5:B2a:eq:realisation}, which is Part~III's definition of $c_\lambda$, Definition~\xref{p3:def:typeform}); the normalised trace over
the lowest $K$-type $\tau_\Lambda$ would instead give $d_{\lambda_v}=d(\pi_{\lambda_v})\cdot\dim\tau_\Lambda$, and is not the notion used.
\end{proof}

\begin{remark}[interface with \S\ref{p5:sec:bessel}: one $\degB$]\label{p5:B1B4:rem:L3}
The number $d_{\lambda_v}$ enters (J3a) through Schur's bound for the Bessel systems,
$\|\int\varphi(y)W_v(\cdot\,y)\,dy\|^2\le(|I_v|/d_{\lambda_v})\int|\varphi|^2$, and through the reproducing property of $W_v$
(\S\ref{p5:sec:bessel}, (B2a)). For (J3a)$\times$(J3b) to give the constant $1+9b^{-4}$ it is \textbf{required} that these be stated
with the measure $dg$ of (N2) on $G_1$ (the measure of the Haar-measure normalisation table item $\mathfrak L$1), and with $d_{\lambda_v}$ as defined there.
\S\ref{p5:sec:bessel} does so. If one used $c\,dg$ instead, the formal degree would be
$d_{\lambda_v}/c$, the product $\degB$ in $\Dmain$ changes by $c^{-f}$, and Theorem~\ref{p5:thm:J3b} (which only knows the number
$\prod_v\dim W_{\lambda_v}$) would no longer match. The formal proof uses one and the same Haar measure in both places (the Bessel system's degree is
defined as the formal degree for that measure).
\end{remark}

\subsection{The dimension bound (J3b); normalisation table $\mathfrak L$8}\label{p5:ss:J3b}

We use the multiplicity transfer of Part~III in the following form.

\smallskip\noindent\textbf{The multiplicity transfer, as used here} (Part~III, Theorem~\xref{p3:thm:transfer} and Corollary~\xref{p3:cor:transferdim}; proved there on the Harris--Labesse route, with no open box; this Part inherits the cited items of that route, none of them marked unverified on the route taken, \S\ref{p5:ss:citations}). Let $A_\lambda(\pVdef)$ be the space of forms of type $e_\lambda$ and
level $K(M)$ on $U(\pVdef)$, with the action $\rho^{\mathrm{def}}$ of $\sfG=K_0/K(M)$ by right translation. Then
\[
D=\dim\rho(e_0)A_\lambda(Y_0)=\dim\rho^{\mathrm{def}}(e_0)A_\lambda(\pVdef).
\]
(This is the case $j=m$ of Part~III's statement $D=\dim e_0A_\varsigma(W_j)$; the parameter $\lambda$ has the large gap for the signs
of $Y_0$ and, trivially, for the definite signs.) It rests on Part~III's trace comparison (Harris--Labesse \cite[Lemma~1.10.1]{HarrisLabesse2004} with Labesse \cite[Prop.~4.3.3]{Labesse1999}, as written out in Part~III) and is not re-derived in this Part. We also use, for $\pVdef$,
Part~III, Lemma~\xref{p3:lem:defalg} (type-$e_\lambda$ forms on a definite group; ``(F-alg)'' below): on
the compact group $U(r)$ the representation with Harish-Chandra parameter $\lambda_v$ is the polynomial Weyl-module representation of
highest weight $\lambda_v-\delta_r$, the contragredient of Part~III's conjugate-action representation $\rho_{\lambda_v-\delta_r}$ on
$W_{\lambda_v}$, with type kernel $z\mapsto d\langle v^+,\rho_{\lambda_v-\delta_r}(z)v^+\rangle$ (no complex conjugation); forms of type
$e_\lambda$ and level $K$ on the definite space are in linear bijection with algebraic forms $\mathcal M_{W_\lambda}(\pVdef,K)$,
$W_\lambda=\bigotimes_{v\in\Phi}W_{\lambda_v}$, with $\Gamma$ acting through its archimedean components by $\rho_{\lambda-\delta_r}$.
Only $\dim W_\lambda$ enters below.

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace dimension bound (J3b); (B4a)]\label{p5:thm:J3b}
For admissible data,
\[
D\ \le\ \dim A_\lambda(\pVdef)\ =\ |\sfG|\cdot\degB\cdot\mass_r .
\]
\end{theorem}

\begin{proof}
By Part~III, Corollary~\xref{p3:cor:transferdim}, $D=\dim\rho^{\mathrm{def}}(e_0)A_\lambda(\pVdef)\le\dim A_\lambda(\pVdef)$. By (F-alg) (\xref{p3:lem:defalg}) and Part~III's class count (\xref{p3:lem:classcount}: $\dim M_\lambda(I_r,K(\pi_M))=\#\sfG\cdot\mass_r\cdot\dim W_\lambda$),
$\dim A_\lambda(\pVdef)=\dim\mathcal M_{W_\lambda}(\pVdef,K(M))$. The level $K(M)$ is neat, so by Lemma~\ref{p5:B1B4:lem:free} this is
$\pVcs(\pVdef,K(M))\cdot\dim W_\lambda$. By Lemma~\ref{p5:B1B4:lem:changelevel},
$\pVcs(\pVdef,K(M))=[K_0:K(M)]\cdot\pVcs(\pVdef,K_0)=|\sfG|\cdot\mass_r$, where $[K_0:K(M)]=|\sfG|$ because reduction
$K_0\to\sfG$ is onto with kernel $K(M)$ ((F6) of \S\ref{p5:ss:admissible}; it follows from the surjectivity of
$GL_r(\cO_{E,w})\to GL_r(\mathbb F_w)$ at the split chosen places $w$, none conjugate to another). Finally
$\dim W_\lambda=\prod_v\dim W_{\lambda_v}=\degB$ by Proposition~\ref{p5:B1B4:prop:hc}.
\end{proof}

\begin{remark}[normalisation table $\mathfrak L$8: the constant is exactly one]\label{p5:B1B4:rem:L8}
Every step of the proof is an equality except $\rho^{\mathrm{def}}(e_0)A_\lambda\subset A_\lambda$. In particular: (a) there is no
loss from torsion in the class sum, because the level is free (all weights $1/|\Gamma_{X,K}(g)|$ equal $1$); (b) $\mass_r$ is the
class sum at $K_0$ of Definition~\ref{p5:B1B4:def:classsum}, not an Euler-product approximation of it, so the \emph{same} number must
appear in $\Dmain$ (\S\ref{p5:sec:mainterm} uses Siegel's formula and the identity ``class sum $=$ mass'', and must land on this
$\mass_r$); (c) $\degB$ is the product of the formal degrees for $dg$, and is the same as in (J3a) by
Remark~\ref{p5:B1B4:rem:L3}. The inequality loses the bad types, a share $\le b^{-8}$ of all types at each level prime; it is not
needed.
\end{remark}

\subsection{Ramified source forms}\label{p5:ss:ramified}

We recall from Part~III (Lemma~\xref{p3:lem:chosen}, Definitions~\xref{p3:def:levels}(c) and~\xref{p3:def:S}): the places $w\mid\pi_N$ of $E$; there are $f$ of them, each of degree one over $N$, and
$\bar w\nmid\pi_N$. For each such $w$ a scaling $z_w\in U(1)(\mathbb A_{E,f})$ is fixed: $z_w\bar z_w=1$, $z_w$ is integral, $z_w=1$ at
all places other than $w,\bar w$, and its component at $w$ reduces to a generator of $\mathbb F_w^\times$, a cyclic group of order
$N-1$. The source level is $L_X=\{k\in K(M)\text{ on }X_0:\text{ the last row of }k\equiv(0,\dots,0,1)\bmod\pi_N\}$, and $Z_w$ denotes
right translation by the scalar matrix $z_w\cdot1_k$ on $S_0=\mathcal M_{W_S}(X_0,L_X)$ (it preserves $S_0$ since $z_w$ is central).
Finally $S=\operatorname{im}\prod_{w\mid\pi_N}(1-Z_w)$ $\bigl(=\bigcap_w\ker\sum_{0\le i<N-1}Z_w^i\bigr)$.

\begin{lemma}[\NumberTag{ALG}\enspace ramified columns; (B4b)]\label{p5:lem:ramified}
The ramified-column subspace has the following codimension bound:
\[
\dim S_0-\dim S\le\dfrac f{N-1}\dim S_0.
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} For $w\mid\pi_N$ and $i\in\Z$: $z_w^i\cdot1_k\in L_X$ if and only if $(N-1)\mid i$. Indeed $z_w$ is a unit at every
finite place and equals $1$ at the chosen places (which lie above $p_0,p_1\ne N$), so $z_w^i1_k\in K(M)$. The last row of $z_w^i1_k-1$
is $(0,\dots,0,z_w^i-1)$; it vanishes modulo $\pi_N$ at the places $w'\mid\pi_N$ with $w'\neq w$ (where $z_w=1$, since also
$w'\ne\bar w$), and at $w$ it vanishes modulo $w$ if and only if the reduction of $z_{w,w}$, a generator of $\mathbb F_w^\times$, has
$i$-th power $1$.

\emph{Step 2.} Fix $w$ and let $K_w=\bigcup_{0\le i<N-1}z_w^iL_X$. Since $z_w$ is central and $z_w^{N-1}\in L_X$, $K_w$ is the group
generated by $L_X$ and $z_w$; it is open and compact and contained in $K(M)$, and by Step~1 the $N-1$ cosets $z_w^iL_X$ are distinct,
so $[K_w:L_X]=N-1$. A form $\phi\in S_0$ satisfies $Z_w\phi=\phi$ if and only if it is right invariant under $K_w$, i.e.
$\ker(1-Z_w)=\mathcal M_{W_S}(X_0,K_w)$. Both $L_X$ and $K_w$ are open subgroups of $K(M)$, hence neat, and Lemma~\ref{p5:B1B4:lem:free}
gives
\[
\dim\ker(1-Z_w)=\frac{\dim S_0}{N-1}.
\]

\emph{Step 3.} For endomorphisms $A,C$ of a finite-dimensional space, $\dim\ker(AC)\le\dim\ker A+\dim\ker C$ ($C$ maps $\ker(AC)$ into
$\ker A$ with kernel $\ker C\cap\ker(AC)$). Hence, with $\mathcal R=\prod_{w\mid\pi_N}(1-Z_w)$, $\dim\ker\mathcal R\le\sum_w\dim\ker(1-Z_w)
=\frac f{N-1}\dim S_0$, and $\dim S_0-\dim S=\dim S_0-\dim\operatorname{im}\mathcal R=\dim\ker\mathcal R$.
\end{proof}

\begin{remark}\label{p5:B1B4:rem:ramified}
Step~2 gives equality, $\dim\ker(1-Z_w)=\dim S_0/(N-1)$; the formal proof proves only the inequality, which is all that is used. The
operators $1-Z_w$ also multiply the shortness bound of Part~II by at most $4$ each (Theorem~A's concern, Part~IV); here only the
codimension matters.
\end{remark}

\subsection{Assembly: proof of Theorem B}\label{p5:ss:assembly}

\noindent\textbf{Inputs.} We use, with the notation of \S\ref{p5:ss:notation}:
\begin{enumerate}[label=(\arabic*),wide]
\item (B0), Proposition~\ref{p5:prop:periodseries}: $\Pc_{g_*,t_*}=\Pc\circ\mathrm{coord}$ with $\mathrm{coord}\colon S_0\to\Hc$ a linear
isomorphism.
\item (J2), Theorem~\ref{p5:thm:J2}: $\rho(e_0)B$ is a $5b^{-4}$-near-isometry (Definition~\ref{p5:B1B4:def:nearisom}), where
$B=(\vol(J)\nu)^{-1/2}\Pc\colon\Hc\to\Tds$.
\item (J3a), Theorem~\ref{p5:thm:J3a}: $\sum_{s\in\sfG}\HS{B^*\rho(s)B}^2\le(1+9b^{-4})\Dmain$, $\Dmain=\DX^2/(\degB\cdot\mass_r)$.
\item (J3b), Theorem~\ref{p5:thm:J3b}, and Lemma~\ref{p5:lem:ramified}.
\item From Part~III (Lemmas~\xref{p3:lem:e0} and~\xref{p3:lem:Gaction}): $e_0\in Z(\C[\sfG])$ is a self-adjoint idempotent ($e_0^*=e_0$ for $(\sum a_gg)^*=\sum\bar a_gg^{-1}$), and $\rho$ is
unitary for the Petersson product. Hence $\pr_0:=\rho(e_0)$ is the orthogonal projection of $\Tds$ onto $V=\rho(e_0)\Tds$, and it
commutes with every $\rho(s)$.
\end{enumerate}

\noindent\textbf{Scale inequalities.} Put $\varepsilon:=(8b^2)^{-1}$. We use three consequences of admissibility:
\begin{enumerate}[label=(A\arabic*),wide]
\item $b\ge1000$ ((F2));
\item $f\le b$ (Part~II, \xref{lem:data-basic}(g) and the proof of (e): $f\le q_1\le x^{12}\le b$; also (F2));
\item $N-1\ge b^9$ (Part~II: $\log N\ge\log N_-$ by (L3), $\log N_-\ge m\log b$ by \xref{lem:data-basic}(d), and $m\ge5\log b\ge10$
by \xref{lem:data-basic}(f); so $N\ge b^{10}$).
\end{enumerate}
They give:
\begin{enumerate}[label=(I\arabic*),wide]
\item $5b^{-4}\le\varepsilon$ (equivalent to $b^2\ge40$; (A1));
\item $9b^{-4}\le\varepsilon$ (equivalent to $b^2\ge72$; (A1));
\item $0<\varepsilon<\frac1{16}$, and $16\varepsilon=2/b^2$, $\frac1{16\varepsilon}=\frac{b^2}2$ ((A1));
\item $\frac52\bigl(1+\log\frac{b^2}2\bigr)\le5\log(1+2b^2)$: indeed $\log(1+2b^2)\ge1$ since $1+2b^2\ge3>e$, and
$\frac{b^2}2\le1+2b^2$ ((A1));
\item $\frac f{N-1}\le\frac b{b^9}=b^{-8}$ ((A2), (A3));
\item $b^{-8}\cdot5\log(1+2b^2)\le\frac2{b^2}$, i.e.\ $5\log(1+2b^2)\le2b^6$: true since $\log(1+2b^2)\le2b^2$ and $b\ge2$ ((A1));
\item $5b^{-4}<1$ ((A1)).
\end{enumerate}

\begin{proof}[Proof of Theorem~B]
\emph{Step 1: $\DX\ge1$ and $D\ge1$.} By (1), $\DX=\dim\Hc=\dim S_0$, and $S_0\ne0$: by neatness and Lemma~\ref{p5:B1B4:lem:free},
$\dim S_0=|\Hb(E^+)\backslash\Hb(\mathbb A_f)/L_X|\cdot\dim W_S\ge1$. By (2), (I7) and Lemma~\ref{p5:B1B4:lem:rangepos} applied to
$\pr_0=\rho(e_0)$, $\rho(e_0)\neq0$, i.e.\ $D=\dim V\ge1$. This is part (i) of Theorem~B.

\emph{Step 2: spread.} We check the hypotheses of Theorem~\ref{p5:thm:spread} for $\mathcal T=\Tds$, $\mathcal T_0=V$, $\pr_0=\rho(e_0)$,
$\Hc'=\Hc$ and our $\varepsilon$. (a): by (2), $\rho(e_0)B$ is a $5b^{-4}$-near-isometry, hence an $\varepsilon$-near-isometry by (I1).
(b): by (J3b) and (J3a), using $\degB>0$ and $\mass_r>0$,
\[
D\cdot\sum_s\HS{B^*\rho(s)B}^2\ \le\ |\sfG|\,\degB\,\mass_r\cdot(1+9b^{-4})\frac{\DX^2}{\degB\,\mass_r}
=|\sfG|\,(1+9b^{-4})\,\DX^2\ \le\ |\sfG|\,(1+\varepsilon)\,\DX^2
\]
by (I2). Hence the maps $\rho(e_0)\rho(s)B\colon\Hc\to V$, $s\in\sfG$, are $\frac32\varepsilon$-spread.

\emph{Step 3: back to the source forms.} By (1) and $B=(\vol(J)\nu)^{-1/2}\Pc$, the maps of Theorem~B are
$e_0\,s\,\Pc_{g_*,t_*}|_S=Q_s|_S$ with
\[
Q_s:=c\cdot\rho(e_0)\rho(s)B\circ\mathrm{coord}\colon S_0\to V,\qquad c:=(\vol(J)\nu)^{1/2}\neq0 .
\]
By the invariance of spread under nonzero scalars and under the isomorphism $\mathrm{coord}$ (after Definition~\ref{p5:B1B4:def:spread}),
$(Q_s)_{s\in\sfG}$ is $\frac32\varepsilon$-spread. (For Part~II's $P_s$, which carry the further scalar $c_B\,c_{ss}^{-1}\,\#\sfG$, the
spans are the same; Remark~\ref{p5:rem:Psscalar}.)

\emph{Step 4: few translates.} Apply Proposition~\ref{p5:prop:fewtranslates} to $V'=S_0\ne0$, $W'=V\ne0$ (Step~1) and $(Q_s)$; this
is allowed by (I3). It gives $T\subset\sfG$ with
\[
|T|\dim S_0\le\frac52\Bigl(1+\log\frac{b^2}2\Bigr)D\le5D\log(1+2b^2)\quad\text{(I4)},\qquad
\dim\sum_{s\in T}Q_s(S_0)\ge\Bigl(1-\frac2{b^2}\Bigr)D\quad\text{(I3)}.
\]
Since $\dim S\le\dim S_0$, the first inequality of Theorem~B(ii) follows.

\emph{Step 5: ramified forms.} By Lemma~\ref{p5:B1B4:lem:restrict} with $U=S$, then Lemma~\ref{p5:lem:ramified}, (I5), Step~4 and (I6),
\[
\begin{aligned}
\dim\sum_{s\in T}Q_s(S)&\ \ge\ \dim\sum_{s\in T}Q_s(S_0)-|T|\,(\dim S_0-\dim S)
\ \ge\ \Bigl(1-\frac2{b^2}\Bigr)D-b^{-8}\,|T|\dim S_0\\
&\ \ge\ \Bigl(1-\frac2{b^2}\Bigr)D-b^{-8}\cdot5D\log(1+2b^2)\ \ge\ \Bigl(1-\frac4{b^2}\Bigr)D .
\end{aligned}
\]
This is the second inequality of Theorem~B(ii).
\end{proof}

\begin{remark}[what the assembly uses, and what it does not]\label{p5:B1B4:rem:assembly}
(a) The constant $(\vol(J)\nu)^{1/2}$ and the coordinate isomorphism $\mathrm{coord}$ enter only through Step~3; Theorem~B uses nothing
from Theorem~A (Part~II's scalar $c_B\,c_{ss}^{-1}\,\#\sfG$ is nonzero and does not change spans). (b) The coordinates $\mathrm{coord}$
need not be isometric: the
near-isometry and the second moment are statements on $\Hc$ with its standard inner product, and only dimensions are transported to
$S_0$. (c) Of the share $4/b^2$, one half ($16\varepsilon=2/b^2$) is the loss of the spread argument and the other half bounds the
ramified loss $|T|\cdot\frac f{N-1}\dim S_0$, which is far smaller ($\ll b^{-6}D$). (d) The factor $\frac52(1+\log\frac{b^2}2)$ is what
the greedy argument gives; Theorem~B rounds it up to $5\log(1+2b^2)$.
\end{remark}
\endgroup
\clearpage\begingroup\BookTitleCommands\BookSectioning
\providecommand{\GAP}[1]{\par\noindent\fbox{\parbox{0.95\linewidth}{\textbf{GAP.} #1}}\par}
\providecommand{\unverified}[1]{#1\textsuperscript{\textbf{[unverified]}}}
\providecommand{\cV}{\mathcal{V}}
\providecommand{\cL}{\mathcal{L}}
\providecommand{\cH}{\mathcal{H}}
\providecommand{\cA}{\mathcal{A}}
\providecommand{\cG}{\mathcal{G}}
\providecommand{\cS}{\mathcal{S}}
\providecommand{\cZ}{\mathcal{Z}}
\providecommand{\bbA}{\mathbb{A}}
\providecommand{\GG}{\mathsf{G}}          %
\providecommand{\UU}{\mathsf{U}}          %
\providecommand{\Tm}{\mathcal{T}_m}       %
\providecommand{\Nm}{\operatorname{Nm}}
\providecommand{\pr}{\operatorname{pr}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\rk}{\operatorname{rk}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Lprod}{\Pi}               %
\providecommand{\lift}{\theta}
\providecommand{\good}{\mathrm{good}}
\providecommand{\Zchain}{Z}
\providecommand{\Bnull}{B_0}
\providecommand{\vartw}{\vartheta}
\providecommand{\cost}[1]{\operatorname{cost}(#1)}
\providecommand{\xlab}[1]{\texttt{#1}}   %
\title[Part VI: Theorem C, the period side]{Part VI. Theorem C: reduction to heights, the exact formula, the single lift, and sharpness}
\date{4 December 2026}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Theorem C: the lower bound for integral forms}\label{p6:sec:opening}

\subsection{What this Part proves}\label{p6:ss:what}
This Part proves Theorem~C of Part~II (\xlab{sec:ABC}), \emph{assuming} the existence of a regular family of twists
(\cref{p6:thm:partVII}), which is proved in Part~VII. We recall the statement; the notions of index and covolume are those of
Part~II (\xlab{def:index}), for the twisted lattice structure on the space $V$ of target forms (Part~III, \xlab{p3:def:V}, \xlab{p3:lem:intV}).

\begin{theoremC}
Let $y_1,\dots,y_n\in V$ be linearly independent, with $n\ge(1-4/b^2)D$, where $D=\dim V$. Suppose that $y$ has index at
most $\delta$ and covolume at most $c$. Then
\[
D\,(\MM-3F)\ \le\ c+2\delta .
\]
\end{theoremC}

Here $\MM$ is the main amount and $F=f\,a\log^4b$ the unit of error (Part~II, \xlab{def:MM}). Theorem~C is the \emph{lower bound} of
the main inequality, and in the reading of the proof through three mechanisms (divisibility, amplification, cost control)
this Part serves the third: it shows that the cost of reading valuations through twisted lifts falls entirely on the error
side, while the main amount $\MM$ appears \emph{exactly}, with no error, and by the same formula as in Theorem~A.

\emph{Why the main amount is the same formula as in Theorem~A.} In Theorem~A the size of a short form is the total
size $\sum_\tau \sinf(\kappa(\tau))$ of the theta jets it contains, less their divisibility
$\sum_\tau \sfin(\kappa(\tau),\tau)$, summed over $m$ lifts and $k$ directions; this is $\MM=m\,k\,\UU$ with the
\emph{direction amount}
\begin{equation}\label{p6:eq:dirAmount}
\UU=\sum_{\tau\in\Phi}\Bigl(\sinf(\kappa(\tau))-\sfin(\kappa(\tau),\tau)\Bigr).
\end{equation}
In this Part the same two quantities arise from the other side. For each of the $m$ single lifts the twist dependence of
its Gram determinant is concentrated in one number, a product of ratios of Hecke $L$-values (\cref{p6:thm:comparison}), and
for each of the $k$ directions one ratio of a \emph{main pair} carries $\UU$: its \emph{size} is computed by Rallis's
formula for the lift of a character of $U(1)$, which produces factorials and powers of the same period $\Omega$ as in
Theorem~A, that is $\sum_\tau\sinf(\kappa(\tau))$ (\cref{p6:thm:U1norm}); its \emph{valuation} is bounded by the sharpness
of jet divisibility, which says that the same jets are not more divisible than $\sum_\tau\sfin(\kappa(\tau),\tau)$
(\cref{p6:thm:sharp}). Upper estimate (Theorem~A) and lower estimate (this Part) therefore close at the same exponent. Since
the proof of the main inequality never evaluates $\MM$ and only cancels it, what the two sides must share is the formula
\eqref{p6:eq:dirAmount}, its period $\Omega$ and its prime sums, not a numerical value.

\subsection{The shape of the proof}\label{p6:ss:shape}
Let $\Tm$ be the set of $m$-fold twists (\cref{p6:def:twist}), $\Theta_\xi\colon V\to\cH_\xi$ the twisted chain of $m$ theta
lifts, and
\[
Z(\xi)=\det(\Theta_\xi^*\Theta_\xi\,|\,V)\qquad(\xi\in\Tm).
\]
\begin{enumerate}[label=(\roman*)]
\item \emph{Reduction to a height bound} (\cref{p6:sec:reduction}, identifiers TC1). Complete $y$ to a basis of $V$ by at most
$(4/b^2)D$ \emph{auxiliary forms} (\cref{p6:thm:auxforms}). The abstract Liouville inequality for twisted lattices
(Part~II, Theorem \xlab{thm:twist}, ``a twist for each prime'') then reduces Theorem~C to the bound
\begin{equation}\label{p6:eq:target}
\Ht\bigl(Z(1)/Z(\xi_\iota)\bigr)_{\iota}\ \le\ D\,(b+F-\MM)
\end{equation}
for one regular family $(\xi_\iota)_\iota$ (\cref{p6:thm:partVII}). This is the only place where the hypothesis
$n\ge(1-4/b^2)D$ is used.
\item \emph{Factorisation of the chain determinant} (\cref{p6:sec:chain,p6:sec:exchange}, TC2). $\Theta_\xi$ is injective and
$Z(\xi)=|c(\xi)|^D\prod_{j=1}^mZ_j(\xi^j)$, where $Z_j$ is the Gram determinant of the $j$-th single lift on good forms of
an inner form $W_j$ of the group of $Y_0$, and $c$ ``costs $m^2$ squares'' (\cref{p6:def:costs}).
\item \emph{The single lift} (\cref{p6:sec:singlelift,p6:sec:heckevalues}, TC3). For each $j$, the twist dependence of $Z_j$ is
moved by \emph{comparison forms} into one number $\gamma_\vartheta$, with $|\gamma_\vartheta/\gamma_1|^2$ a ratio of products
of Hecke $L$-values; the height of its inverse is at most $k(6\Bnull-\UU)$ plus negligible terms.
\item \emph{Sharpness} (\cref{p6:sec:heckevalues}, TC4): the valuation half of (iii).
\item \emph{Assembly} (\cref{p6:sec:assembly}, TC6): two height bounds are multiplied and Liouville's inequality is applied.
\end{enumerate}
Identifier TC5 (the existence of the family of twists) is Part~VII.

\subsection{Standing data and notation}\label{p6:ss:notation}
Admissible data $\Dat$ are fixed throughout (Part~II, \xlab{def:data}); every object below depends on them. We use the notation of
Part~II and of Part~III without change, and add the symbols in \cref{p6:tab:notation}. One meaning per symbol: in
particular $V$ is always the space of target forms and $D=\dim V$; the definite spaces of the single lifts are written
$\cV_j$.

\begin{longtable}{@{}p{0.2\linewidth}p{0.75\linewidth}@{}}
\caption{Notation of Part VI (in addition to Parts II--III).}\label{p6:tab:notation}\\
\toprule symbol & meaning \\ \midrule\endfirsthead
\toprule symbol & meaning \\ \midrule\endhead
$x,x_1,b,a,m,r,k,t,f$ & scales and ranks of $\Dat$: $a=xb$, $k=r+1-m$, $t=5r$, $f=\#\Phi$ (Part~II, \xlab{def:data})\\
$\EE,\ F,\ \Bnull$ & $\EE=f\,a\log^3b$, $F=\EE\log b$, $\Bnull=\EE/(mk)$ (the \emph{budget per direction}); thus $mk\Bnull\log b=F$\\
$\sinf,\ \sfin,\ \Omega$ & jet size $\sinf(j)=\log j!+j\log(M/\Omega)$, prime sums, the period (Part~II, \xlab{def:primesums}, \xlab{def:MM})\\
$\UU,\ \MM$ & direction amount \eqref{p6:eq:dirAmount}; main amount $\MM=mk\,\UU$\\
$M=p_0p_1$, $N$ & principal level and the level prime (Part~II, \xlab{def:data})\\
$\cJ$, $\iota=(\ell,j)$ & pairs of a prime and an isomorphism $\C\cong\overline{\Q}_\ell$; $|z|_\iota=|j(z)|_\ell$\\
$\Ht(y)\le c$ & height of a family $y=(y_\iota)_{\iota\in\cJ}$ (Part~II, \xlab{def:height})\\
$Y_0,\dots,Y_m$ & hermitian spaces of the chain, $\rk Y_j=r+jt$, $Y_m$ definite (Part~III, \xlab{p3:def:Yj})\\
$W_j$ ($1\le j\le m$) & hermitian space of rank $r$ with $m-j$ negative signs at each real place; an inner form of $Y_0$'s group (Part~III, \xlab{p3:def:Yj})\\
$\cV_j$ & the standard definite hermitian space $I_{r+t}$, target of the $j$-th single lift (\cref{p6:def:singlelift})\\
$\GG,\ e_0$ & $\GG=\prod_{w\ \mathrm{chosen}}GL_r(\mathbb F_w)$, the chosen places being the places of $E$ dividing $\pi_M$; the good central idempotent (Part~III, \xlab{p3:def:G}, \xlab{p3:def:e0})\\
$V$, $D$ & target forms $V=e_0\cA_\varsigma(Y_0,K(\pi_M))$; $D=\dim V$\\
$\cG(W_j)$ & good forms on $W_j$: $e_0\cA_\varsigma(W_j,K(\pi_M))$; $\dim\cG(W_j)=D$ (\cref{p6:thm:transfer})\\
$\vartheta$, $Q(\vartheta)$ & tame character of $U(1)$ and its set of ramified places; $\Nm Q(\vartheta)=\prod_{w\in Q}Nw$\\
$\xi\in\Tm$ & $m$-fold twist: $\xi,\xi^2,\dots,\xi^m$ are twists\\
$\Theta_\xi$, $Z(\xi)$ & twisted chain $V\to\cH_\xi$ (forms on $Y_m$); $Z(\xi)=\det(\Theta_\xi^*\Theta_\xi)$\\
$u_{j,\vartheta}$, $L_j(\vartheta)$, $Z_j(\vartheta)$ & $j$-th single lift $\cG(W_j)\to$ forms on $\cV_j$ (\cref{p6:def:singlelift}); its range; $Z_j(\vartheta)=\det(u_{j,\vartheta}^*u_{j,\vartheta})$\\
$p=(\nu,z)$ & a pair: a character $\nu$ of $U(1)(\bbA)$ and an integer $1\le z\le t$ (\cref{p6:def:pairs})\\
$\rho_p(\vartheta,s)$ & $|L^{S\cup Q(\vartheta)}(z,(\nu\vartheta^s)^{-1})|/|L^S(z,\nu^{-1})|$, $s=\pm1$\\
$\Xi_p(\vartheta)$ & theta lift of the constant function on $U(1)$, with character $\nu\vartheta$, to the definite $U(2z)$ (\cref{p6:sec:heckevalues})\\
$\Gamma_j(\vartheta)$ & the Hecke-value product of the $j$-th single lift (\cref{p6:thm:comparison})\\
\bottomrule
\end{longtable}

All logarithmic bounds are written in the form ``for all sufficiently large $x$''; the inequalities between scales that we
use are consequences of Part~II's scale and rank conditions (S1)--(S6), (R1)--(R2) (\xlab{def:data}) and of \xlab{lem:data-basic} (item (i) states the following), for example $4m^2t\,x_1\le b$, $x_1^2\ll b$, $\log x_1\ll\log b$,
$r\le 2k$.

\subsection{Twists, pairs, single lifts, false lifts}\label{p6:ss:objects}
The spaces, the forms, the theta lifts of the chain and the chain $\Theta_\xi$ are defined in Part~III (\xlab{p3:def:Yj},
\xlab{p3:def:V}, \xlab{p3:def:lift}, \xlab{p3:def:Theta}). We recall Part~III's twists and define the objects that only this Part
and Part~VII use: pairs, the single lifts, false lifts and tested forms. Part~VII uses these definitions as stated here.

\begin{definition}[twists; Part~III, \xlab{p3:def:twist}]\label{p6:def:twist}
A \emph{tame character} is a character $\vartheta$ of $U(1)(E^+)\backslash U(1)(\bbA)$ of weight $0$ at every infinite place,
together with a finite set $Q=Q(\vartheta)$ of finite places of $E$ with $Q\cap\bar Q=\emptyset$ and $(\Nm Q,MN)=1$, where
$\Nm Q=\prod_{w\in Q}Nw$, such that the tame part $\psi=(\psi_w)_w$ of $\vartheta$ (characters of the residue fields
$\mathbb F_w^\times$) is supported on $Q$. It is a \emph{twist} if $\psi_w\neq1$ for every $w\in Q$, and an
\emph{$m$-fold twist} if $\psi_w^n\neq1$ for every $w\in Q$ and $1\le n\le m$. The trivial character with $Q=\emptyset$
is written $1$; it is an $m$-fold twist. We write $\Tm$ for the set of $m$-fold twists. A twist $\vartheta$ is
\emph{allowed at $\ell$} if $\ell\nmid\Nm Q(\vartheta)$. (The set $Q$ is part of the datum: the same character may be
considered with a larger $Q$, on which it is unramified at the added places; this is used in \cref{p6:thm:interpolation}.)
This is Part~III's definition, repeated because Part~VII quotes it from here.
\end{definition}

\begin{definition}[pairs]\label{p6:def:pairs}
Let $S$ be the set of chosen places, the places of $E$ dividing $\pi_M$ (Part~III, \xlab{p3:lem:chosen}). A \emph{pair}
$p=(\nu,z)$ consists of an integer $1\le z\le t$ and a character $\nu$ of $U(1)(E^+)\backslash U(1)(\bbA)$ of weight $-c$, with
$z\le c(\tau)\le 4b$ at every $\tau\in\Phi$, whose tame part $(\psi_w)_w$ is trivial at every finite place $w\notin S$. It is
\emph{ramified} if $\psi_w\neq1$ exactly for $w\in S$. It is a \emph{main pair for $j$} ($1\le j\le m$) if $m<z\le r$ and $z\ge10$
(so that $2z=20+(2z-20)$ with $2z-20\ge0$), its tame part is $\omega^j$ for the fixed family $\omega$ of Part~III
(\xlab{p3:def:chars}), and $w_j(\tau)+r-t\le c(\tau)\le w_j(\tau)$ at every $\tau$, where $-w_j$ is the weight of the character of
the $j$-th lift; thus $w_j=\kappa_j$ (Part~III, \xlab{p3:lem:mu0}). A main pair is ramified, since $\omega_w^j\neq1$ exactly at
the chosen places ($\omega_w$ has order $q_2>m$ there). For a tame $\vartheta$ and $s=\pm1$ put
\[
\rho_p(\vartheta,s)=\frac{|L^{S\cup Q(\vartheta)}(z,(\nu\vartheta^s)^{-1})|}{|L^{S}(z,\nu^{-1})|},
\]
where $L^{T}$ is the partial Hecke $L$-function of $x\mapsto\nu(x/\bar x)$ (resp.\ of the twisted character) with the Euler
factors at $T$ and $\bar T$ removed.
\end{definition}

\begin{definition}[single lifts]\label{p6:def:singlelift}
Let $1\le j\le m$, $\vartheta$ a tame character with $Q=Q(\vartheta)$, $n=r+t$, and $\cV_j=I_n$, with the basis of $W_j$
embedded in that of $\cV_j$ as the first $r$ vectors. The \emph{$j$-th single lift at $\vartheta$} is the theta lift
$u_{j,\vartheta}\colon\cA_\varsigma(W_j,K(\pi_M))\to\{\text{forms on }\cV_j\}$ (bare lift, \cref{p6:ch:ss:rallis}, read as an algebraic form
by $\flat$, Part~III, \xlab{p3:lem:defalg}) for the dual pair $(U(W_j),U(\cV_j))$ with:
\begin{enumerate}[label=(\alph*)]
\item characters $\chi_W=\upsilon_1^{r_-}$ ($r_-=m-j$ the number of negative signs of $W_j$, $\upsilon_1$ the
restriction to $U(1)(\bbA)$ of the splitting character $\upsilon$ of Part~III, \xlab{p3:def:weildata}) and
$\chi_V=\mu^0_j\vartheta\,\upsilon_1^{n/2}$ (the twist enters to the first power: the $j$-th single lift \emph{at} $\vartheta$ carries $\mu^0_j\vartheta$, and the chain at $\xi$ uses it at $\vartheta=\xi^j$); the Weil representation (Weil \cite{Weil1964}; local splittings for unitary dual pairs attached to characters:
Kudla \cite[Thm.~3.1, pp.~378--379]{Kudla1994}, Harris--Kudla--Sweet \cite[\S1, pp.~951--952]{HKS1996}; the global two-character form is
Part~III's) is Part~III's $\Omega_{a,b}$ (\xlab{p3:def:weilrep}(b)) with
$a=\chi_W$, evaluated on the determinant of $U(\cV_j)$, and $b=\chi_V$, evaluated on the determinant of $U(W_j)$, i.e.\
$\Omega(g,h)=\chi_W(\det h)\,\chi_V(\det g)^{-1}\,\omega(g,h)$ for $(g,h)\in U(W_j)\times U(\cV_j)$. The character $\chi_V$
on the source has the shape of Part~III's rule \xlab{p3:def:weilrep}(c) ($\mu^0_j\vartheta$ times $\upsilon_1$ to half the rank $n$ of the
\emph{other} space); $\chi_W=\upsilon_1^{r_-}$ on the target does \emph{not} (it is not $\mu^0_j\vartheta\,\upsilon_1^{\lfloor r/2\rfloor}$): the pair
$(\chi_W,\chi_V)$ is not of the one-character form (c), and Part~III's results are applied to it only in their two-weight form
(\xlab{p3:lem:localthetagen}, hypotheses (M1)--(M3); see \cref{p6:ch:rem:VI50}). The tame part of $\chi_W$ is trivial; that of
$\chi_V$ is $\omega^j$ at the chosen places and $\psi_\vartheta$ on $Q$ ($\omega$ is trivial off the chosen places);
\item at the infinite places a polynomial Fock vector which is an edge from the type $e_\varsigma$ of $W_j$ to the type of the forms on
$\cV_j$ (a product of joint harmonics, in the sense of Howe \cite[(3.6), p.~541]{Howe1989} and Kashiwara--Vergne
\cite{KashiwaraVergne1978}; \cref{p6:ex:ss:square}), the same for all $\vartheta$;
\item at the chosen places the inclusion datum (the indicator of the integral matrices congruent modulo $w$ to the inclusion
$\binom{1_r}{0}$), at $w\in Q$ the block datum $x\mapsto\psi_w(\det x_1\bmod w)$ ($x_1$ the top $r\times r$ block, required invertible;
$\psi$ the tame part of $\vartheta$), and the vacuum at all other finite places.
\end{enumerate}
Its values are forms of level $K_{\cV}(\vartheta)$ and a character of it, where $K_{\cV}(\vartheta)$ is the group of $k\in K_0(\cV_j)$
whose reduction modulo each chosen $w$ fixes the first $r$ basis vectors and whose reduction modulo each $w\in Q$ preserves the span of
the last $t$ basis vectors (a parahoric subgroup of type $(r,t)$ at $Q$). $L_j(\vartheta)$ denotes the range of $u_{j,\vartheta}$ on
the good forms $\cG(W_j)=e_0\cA_\varsigma(W_j,K(\pi_M))$. The group $\GG$ acts on forms on $\cV_j$ by
\[
\rho(s)\Xi=c(s)\,\Xi(\,\cdot\,k'_s),\qquad c(s)=\prod_{w\ \mathrm{chosen}}\psi^{\chi_V}_w(\det s_w),
\]
where $k'_s\in K_0(\cV_j)$ reduces to $\operatorname{diag}(s_w,1)$ at the chosen places and to $1$ at $Q$, and $\psi^{\chi_V}$ is the tame part
of $\chi_V$. This is the action $s\star G=c_{\mathrm{III}}(s)^{-1}G(\cdot\,k'_s)$ of Part~III, \xlab{p3:lem:equivgen}, with $a=\chi_W$,
$b=\chi_V$, whose scalar is $c_{\mathrm{III}}(s)=\prod_w\psi^{a}_w(\det s_w)/\psi^{b}_w(\det s_w)=c(s)^{-1}$; it is the action of the formal proof.
$\rho$ is a representation ($c$ is a character of $\GG$, and $k'_sk'_{s'}$ reduces to $k'_{ss'}$ modulo the level), it normalises
$K_{\cV}(\vartheta)$, it is unitary for the Petersson product ($|c(s)|=1$), and it defines $e_0$ (and every element of $\C[\GG]$) on forms
on $\cV_j$.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace $\GG$-equivariance of the single lift]\label{p6:lem:singleequiv}
For $s\in\GG$ and $y\in\cA_\varsigma(W_j,K(\pi_M))$, $u_{j,\vartheta}(s\cdot y)=\rho(s)\,u_{j,\vartheta}(y)$. In particular
$u_{j,\vartheta}(e_0y)=e_0u_{j,\vartheta}(y)$, and the values lie in the forms of level $K_\cV(\vartheta)$ with the character of the
block datum.
\end{lemma}
\begin{proof}
The first statement is Part~III's \xlab{p3:lem:equivgen} for the pair $(W_j,\cV_j)$ with $a=\chi_W$, $b=\chi_V$: the datum has the
inclusion indicator at the chosen places and the block datum at $Q$, and the tame parts of $a$ (trivial) and of $b$ ($\omega^j$ at the chosen
places, $\psi_\vartheta$ on $Q$) are supported in the chosen places and $Q$. The lemma gives $u(y)(\,\cdot\,k'_s)=c_{\mathrm{III}}(s)\,u(s\cdot y)$
with $c_{\mathrm{III}}(s)=\prod_w\psi^a_w(\det s_w)/\psi^b_w(\det s_w)=c(s)^{-1}$, i.e.\ $u(s\cdot y)=c(s)\,u(y)(\cdot\,k'_s)=\rho(s)u(y)$.
Since $e_0$ is a combination of the $s\in\GG$, acting by $s\cdot$ on $W_j$ and by $\rho(s)$ on $\cV_j$, $u(e_0y)=e_0u(y)$. For the level: by
Part~III's \xlab{p3:lem:weilformulas}(W3) (general form) an element $k'\in K_\cV(\vartheta)$ acts on the datum, $\Omega(1,k')\phi$, through
$X\mapsto\bar k'^{-1}X$ and the scalar $a(\det k')=\chi_W(\det k')=\upsilon(\det k')^{r_-}=1$ ($\det k'$ is a finite unit idele and
$\upsilon$ is trivial on $\widehat\cO_E^\times$, \xlab{p3:def:weildata}(c)(ii)). At a chosen $w$, $\bar k'$ fixes the first $r$ basis vectors,
so $\bar k'^{-1}$ fixes the inclusion; at $w\in Q$, $\bar k'$ preserves the span of the last $t$ vectors, so $\bar k'=\bigl(\begin{smallmatrix}A&0\\
*&D\end{smallmatrix}\bigr)$, the top $r\times r$ block of $\bar k'^{-1}X$ is $A^{-1}X_1$, and the block datum is multiplied by $\psi_w(\det A)^{-1}$.
Hence (\xlab{p3:lem:liftconv}) $u(y)(\cdot\,k')=\prod_{w\in Q}\psi_w(\det A_w)^{-1}\,u(y)$: the values have level $K_\cV(\vartheta)$ and the
character $k'\mapsto\prod_{w\in Q}\psi_w(\det A_w)^{-1}$, which is multiplicative because $A_{k'k''}=A_{k'}A_{k''}$ on this parabolic.
\end{proof}

\begin{definition}[false lifts, tested forms]\label{p6:def:falselifts}
Let $O$ be one of the theta pairs of this Part, from a space $W$ of rank $r_W$ to a definite target space $\cV$ of rank $n>r_W$ (the
single lifts $W_j\to\cV_j$, or $U(1)\to U(2z)$), $e$ a central idempotent of $\C[\prod_{w\ \mathrm{chosen}}GL_{r_W}(\mathbb F_w)]$
acting on forms on $\cV$ through the action $\rho$ of \cref{p6:def:singlelift} (for the single lifts this is $\C[\GG]$), and
$\mathcal N$ a subspace of forms on $\cV$.
For a split place $w$ of $E$ with $w,\bar w$ outside the chosen places and $Q$, let
$H_w(X)=\sum_{i=0}^{n}(-X)^iq_w^{\binom i2}T_{w,i}$ be the Hecke polynomial at $w$ ($T_{w,i}$ the standard
Hecke operators of Part~III, \xlab{p3:def:heckeM}) and $X_w$ the \emph{test value} of \cref{p6:sl:def:testvalue}. The \emph{false lifts
at $w$} are the forms in $\operatorname{im}e\cap\ker H_w(X_w)\cap\mathcal N$ (they lie \emph{in} $\mathcal N$). A form is
\emph{$(e,\mathcal N)$-tested} if it is orthogonal to the false lifts at every such $w$. A \emph{test form at $\ell$} for $U(1)\to U(2z)$
is a form integral at every embedding $\C\to\C_\ell$ that is $(e_{X-1},\ker\theta^*)$-tested, where $e_{X-1}$ is the idempotent of the
label $X-1$ at every chosen place and $\theta^*$ the descent. For $U(1)\to U(2z)$ (with the data of \cref{p6:sec:heckevalues}:
$\chi_W=1$, $\chi_V=\nu\vartheta\upsilon_1^z$, $r_W=1$) the action is $\rho(s)\Xi=\prod_{w\ \mathrm{chosen}}\psi^{\nu}_w(s_w)\,\Xi(\cdot\,k'_s)$ for
$s=(s_w)\in\prod_w\mathbb F_w^\times$, and $e_{X-1}=\prod_w(q_w-1)^{-1}\sum_s\rho(s)$ is the projection onto the $\rho$-invariant forms; the
lift of the constant function lies in its image, by \cref{p6:lem:singleequiv} for this pair (same proof, with $GL_1$ in place of $GL_r$;
$s\cdot1=1$). For the single lifts the relevant condition is $(e_0,L_j(\vartheta)^\perp)$-tested.
\end{definition}

\subsection{The theorem assumed from Part VII}\label{p6:ss:partVII}
\begin{definition}[regular family]\label{p6:def:regular}
A family $\xi=(\xi_\iota)_{\iota\in\cJ}$ of $m$-fold twists is \emph{regular} if:
\begin{enumerate}[label=(T\arabic*)]
\item (coprime) $\ell\nmid\Nm Q(\xi_\iota)$ for every $\iota=(\ell,j)$;
\item (denominators) for each $1\le j\le m$ there are $\beta_{j,\ell}\ge0$ with $\sum_{\ell\in T}\beta_{j,\ell}\le\Bnull$ for
every finite set $T$ of primes, such that for every $\iota$ above $\ell$, with $\vartheta=\xi_\iota^j$:
 \begin{enumerate}[label=(\alph*)]
 \item (lift spaces) some $\Lambda\in\End(L_j(\vartheta))$ with $|\det\Lambda|_\iota\ge\exp(-\dim L_j(\vartheta)\,r\,\beta_{j,\ell})$ \textup{(}in fact $\dim L_j(\vartheta)=D$, by \cref{p6:thm:transfer} and the injectivity of $u_{j,\vartheta}$\textup{)} makes
 $\Lambda(\pr_{L_j(\vartheta)}y)$ integral at $\iota$ for every form $y$ on $\cV_j$ that is integral at $\iota$ and
 $(e_0,L_j(\vartheta)^\perp)$-tested;
 \item (main-pair lines) for every main pair $p=(\nu,z)$ for $j$ and all test forms $\Xi,\Xi'$ at $\ell$
 (\cref{p6:def:falselifts}) for the pair $U(1)\to U(2z)$ with character $\nu\vartheta$, $|\langle\pr\Xi,\pr\Xi'\rangle|_\iota\le\exp(\beta_{j,\ell})$, where $\pr$ is the orthogonal projection to the line
 $\C\,\Xi_p(\vartheta)$;
 \end{enumerate}
\item (small ratios) for each $1\le j\le m$, each ramified pair $p$ and $s=\pm1$,
$\Ht\bigl(\rho_p(\xi_\iota^j,s)^{-1}\bigr)_\iota\le x_1$.
\end{enumerate}
\end{definition}

\begin{theorem}[\NumberTag{GAL}\enspace TC5: regular family of twists]\label{p6:thm:partVII}
For all admissible data, a regular family of $m$-fold twists exists.
\end{theorem}

\begin{remark}[on the interface]\label{p6:rem:interface}
(1) This is the definition of a regular family of the formal proof (readable edition), with the height bound $x_1$ in (T3) and the
denominator bound in ``clearing'' form in (T2a); it is the statement proved in Part~VII (\xlab{thm:p7-main}), which states the same
clauses with budgets $\beta_{j,\ell}$ independent of $j$ (a special case). In (T2a) the tested condition is that of
\cref{p6:def:falselifts}: orthogonality to the false lifts lying in $L_j(\vartheta)^\perp$. Part~VII takes its Galois representations from the statements of Part~VIII (its introduction, \xlab{sec:p7-intro}).
(2) Part~VII uses from this Part: the definitions of \cref{p6:ss:objects} (twists, pairs, single lifts, false lifts, tested and test
forms, the lines $\C\,\Xi_p$, the ratios $\rho_p$); the integral interpolation of the ratios (\cref{p6:thm:interpolation}); and the
unramified theta correspondence for the single lifts and for $U(1)\to U(2z)$ (\cref{p6:sl:lem:killed}, proved in Part~VI; Part~VII uses it).
None of them uses regular families, so there is no circularity. Their status (the inputs on which they rest) is recorded in
\cref{p6:hv:rem:nocirc} and after the proof of \cref{p6:sl:lem:killed}.
\end{remark}

\begin{definition}[cost in squares]\label{p6:def:costs}
A function $c\colon\Tm\to\C^\times$ \emph{costs $n$ squares} if for every regular family $(\xi_\iota)$,
\[
\Ht\Bigl(\bigl|c(\xi_\iota)/c(1)\bigr|^{-1}\Bigr)_\iota\ \le\ n\,t\,x_1 .
\]
(The family $|c(\xi_\iota)/c(1)|^{-1}$ consists of positive reals; no square roots of heights are taken. Analogously, up to the
factor $2$, the compact edition of the formal proof bounds the height of $|c(\xi_\iota)/c(1)|^{-2}$ by $2nt\,x^{999}$.) Thus a constant whose
modulus squared is a product of at most $t$ squared $L$-values $|L^S(k,\nu\vartheta^{\pm1})|^2$ of ramified pairs, divided by
the same at $\vartheta=1$, costs one square by (T3).
\end{definition}

\subsection{Statements}\label{p6:ss:statements}
We list the results of this Part in the order of the proof. Each is proved in the section indicated.

The case $D=0$ is trivial (\cref{p6:prop:Dzero}, the first lemma of \cref{p6:sec:assembly}); \textbf{we assume $D>0$ in
the rest of this Part.} The theorem delivered to Part~VII (\cref{p6:thm:interpolation}) and the definitions it uses do not depend on this assumption.

\begin{remark}\label{p6:rem:noB}
Nothing from Theorem~B is used in this Part except the hypothesis $n\ge(1-4/b^2)D$ of Theorem~C itself, and it is used only
in \cref{p6:lem:completion}. In the editions of the formal proof $D>0$ is taken from Theorem~B; in this Part it comes from \cref{p6:prop:Dzero} and is used
in two places: the non-vanishing of a constant of the comparison forms (\cref{p6:thm:comparison}) and, through $V\neq0$, the
non-vanishing of the square constants in the triangle (\cref{p6:ch:lem:triangle}(b)). This is a deviation from the
formal proof.
\end{remark}

\paragraph{TC1. Reduction.}
\begin{theorem}[\NumberTag{ALG}\enspace auxiliary forms; TC1.2]\label{p6:thm:auxforms}
There is $\gamma\colon\Tm\to\C^\times$ with $\gamma(1)=1$ that costs at most $2m^2$ squares, such that $V$ is spanned by forms
$y$ with
\begin{enumerate}[label=(\roman*)]
\item $\gamma(\xi)\,\Theta_\xi y$ is integral at every $\iota$ above a prime $\ell\nmid\Nm Q(\xi)$, for every $\xi\in\Tm$;
\item $\|\sigma\Theta_1y\|^2\le\exp(2x_1^2b^2)$ for every $\sigma\in\Aut(\C)$.
\end{enumerate}
\end{theorem}
\begin{lemma}[\AnalysisTag{ANA}\enspace completion cost; TC1.3]\label{p6:lem:completion}
If $n\ge(1-4/b^2)D$ and $D=n+n'$, then $n'(2x_1^2b^2+b)\le Db$.
\end{lemma}
\begin{proposition}[\NumberTag{AUT}\enspace reduction; TC1.1]\label{p6:prop:reduction}
\textup{(An application of Part~II, Theorem \xlab{thm:twist} (``a twist for each prime''), with $b_{\rm s}=2x_1^2b^2$, $b_{\rm d}=b$, $b_{\rm v}=h$.)}
Let $y$ be as in Theorem~C and $(\xi_\iota)$ a regular family. If $\Ht(Z(1)/Z(\xi_\iota))_\iota\le h$, then
$0\le c+2\delta+Db+h$.
\end{proposition}

\paragraph{TC2. The chain.}
\begin{theorem}[\NumberTag{AUT}\enspace Rallis inner product formula for the first arrows; TC2.1]\label{p6:thm:rallis}
Let $\theta\colon\cA(S)\to\cA(T)$ be one of the theta lifts of this Part from a hermitian space $S$ to a hermitian space $T$ with
$\rk T>2\rk S$ (the first arrow of each row of the triangle of \cref{p6:sec:chain}, whose target is indefinite and in general isotropic, the single lifts $W_j\to\cV_j$, and the lifts
$U(1)\to U(2z)$, $z\ge2$, whose targets are definite). Then $\theta$ is injective on good forms and $\langle\theta x,\theta y\rangle=A\,\mathfrak{m}_Q\,\langle
x,\mathcal R\,y\rangle$, where $\mathcal R$ is a convergent series of Hecke operators away from the level (the \emph{Rallis
series}), $A\neq0$ does not depend on the twist, and $\mathfrak m_Q>0$ is the mass of the finite datum at the level places. The
factor $\mathfrak m_Q$ is \emph{not} in general $C\cdot\Nm Q^e$ (it involves orders of finite groups $GL_n(\mathbb F_w)$, $w\in Q$);
these factors cancel exactly in the chain (\cref{p6:thm:factorisation}). Precise form, and what is changed relative to
Rallis's formula \cite{Rallis1984inj,Rallis1987}: \cref{p6:ch:thm:rallis}.
\end{theorem}
\begin{theorem}[\NumberTag{LIN}\enspace exchange identity; TC2.2]\label{p6:thm:exchange}
Let $W,\cV,\cV'$ be hermitian spaces with $\rk W=\rk\cV+\rk\cV'=n$, $\rk\cV-\rk\cV'=2e\ge0$, negative indices
$q_W=q_{\cV}+q_{\cV'}$, $n\ge 2q_W+2$, and $\mu$ a weight with $\mu(\tau)\ge n/2-q_W$; let $v$ be a rapidly decreasing
archimedean datum. There are $C>0$ and a rapidly decreasing datum $x$ such that for every tame character $\nu$ of weight $\mu$
there is $c\neq0$ with $|c|^2=C\,\Lprod(\nu,e)$, where $\Lprod(\nu,e)=\prod_{k=1}^{e}|L^{\mathfrak m}(k,\nu)|^2$ times residue-field
norms, all Euler factors at the places of the modulus $\mathfrak m$ (including $Q(\vartheta)$) being removed, and
\[
\int_{[U(\cV)]}\theta(x\otimes\Phi)(g,h)\,dh\ =\ c\int_{[U(\cV')]}\theta(v\otimes\Psi)(h',g)\,dh'
\]
for all partner data $(\Phi,\Psi)$ and all $g$ (the kernels carry the characters $(\gamma,1)$ on $(W,\cV)$ and
$(\gamma,\gamma)$ on $(\cV',W)$; precise form: \cref{p6:ex:thm:exchange}).
\end{theorem}
\begin{theorem}[\NumberTag{AUT}\enspace one square; TC2.3]\label{p6:thm:onesquare}
In a square of theta lifts and descents satisfying the rank and sign conditions of \cref{p6:thm:exchange}, descent-then-lift
through the smaller corner equals $\kappa/c$ times lift-then-descent through the larger corner, for matched finite data at the
level places, with $\kappa$ independent of the twist (possibly $0$) and $c\neq0$ with $|c|^2=C\,\Lprod$. In particular $c$ costs
one square. The precise statement, in the matched-data form used by the grids, is \cref{p6:ex:thm:onesquare}; the forms used by
the triangle are \cref{p6:ex:cor:forms,p6:ex:cor:operator}.
\end{theorem}
\begin{lemma}[\NumberTag{LIN}\enspace triangle lemma; TC2.4]\label{p6:lem:triangle}
(Abstract linear algebra; statement in \cref{p6:sec:chain}.) In a triangle of inner product spaces whose weighted squares commute
up to scalars $\kappa/c$ (with $\kappa$ twist-free, possibly $0$ a priori, and $c$ costing one square) and whose first arrows satisfy $w_0\langle ax,a s y\rangle=\langle x,sS_iy\rangle$, the
weighted chain of length $n$ of row $i$ ($i+n=m$) is injective and has Gram form $\kappa\,(w_0w_1^n/w_n)\langle x,s\,Ty\rangle$
with $\det T=\prod_{i\le k<m}\det S_k$ and $\kappa$ costing $n^2$ squares.
\end{lemma}
\begin{theorem}[\NumberTag{LIN}\,\NumberTag{AUT}\enspace equal Hecke determinants on good forms; TC2.5]\label{p6:thm:transfer}
For $W\in\{Y_0,W_1,\dots,W_m\}$ every spherical Hecke operator away from the level has the same trace, hence the same
characteristic polynomial and determinant, on $e_0\cA_\varsigma(W,K(\pi_M))$; in particular $\dim\cG(W_j)=D$, and the
Rallis series of the single lifts have the same determinant on $V$ and on $\cG(W_j)$. (The transfer is Part~III's \xlab{p3:thm:transfer}, \xlab{p3:cor:transferdim}, \xlab{p3:cor:transferdet}, proved there
by a trace-formula comparison with no open box
(the formal proof's own route, described in \xlab{p3:subsec:leanroute}, is not used), from the cited items listed at the end of
\xlab{p3:sec:transfer}, \xlab{p3:subsec:transferstatus}; this Part only cites it. These citations are inherited by \cref{p6:thm:factorisation} through the equality of determinants, not by the injectivity of $\Theta_\xi$
(\cref{p6:ch:rem:injectivity}); see \cref{p6:rem:inherits}.)
\end{theorem}
\begin{theorem}[\NumberTag{AUT}\enspace factorisation; TC2.6]\label{p6:thm:factorisation}
There is $c\colon\Tm\to\C^\times$ costing $m(m-1)/2\le m^2$ squares such that for every $\xi\in\Tm$ the chain $\Theta_\xi$ is injective on $V$
and
\[
Z(\xi)=|c(\xi)|^D\prod_{j=1}^m Z_j(\xi^j)\neq0 .
\]
\end{theorem}
\begin{lemma}[\NumberTag{ALG}\enspace calculus of costs; TC2.7]\label{p6:lem:costs}
Costs add under products. A function with $|c(\vartheta)|^2=C\cdot\Nm Q(\vartheta)^e$ ($C,e$ independent of $\vartheta$) costs $0$
squares. A function with $|c(\xi)|^2=C\,\Nm Q(\xi)^{e'}\,\Lprod((\nu\xi^{sj})^{-1},e)$ for a ramified pair $(\nu,z)$,
fixed $s=\pm1$, $1\le j\le m$ and $e\le z$ costs one square (precise form: \cref{p6:sec:chain}).
\end{lemma}

\paragraph{TC3. The single lift.}
\begin{theorem}[\NumberTag{AUT}\enspace single lift; TC3]\label{p6:thm:singlelift}
For a regular family $(\xi_\iota)$ and $1\le j\le m$,
\[
\Ht\bigl(Z_j(1)/Z_j(\xi_\iota^j)\bigr)_\iota\ \le\ D\,k\,(\Bnull\log b-\UU)\ =\ D\,(F/m-k\,\UU).
\]
\end{theorem}
\begin{lemma}[\NumberTag{LIN}\enspace compression; TC3.1]\label{p6:lem:compression}
Let $u\colon\cG\to\cH$ be injective, $\mathrm{gl}\colon\mathcal T\to\cH$ linear, $A\colon\mathcal T\to\cG$ surjective, and
$u^*\mathrm{gl}=\gamma A$ with $\gamma\neq0$. Put $L=\operatorname{range}u$ and $U=k_0\,\pr_L\mathrm{gl}\,\mathrm{gl}^*|_L$. Then
$\det(u^*u)\,\det U=k_0^{\dim L}\,|\gamma|^{2\dim L}\det(AA^*)$, where $\det(u^*u)$ is taken on $\cG$ and $\det(AA^*)$ on $\cG$.
\end{lemma}
\begin{theorem}[\NumberTag{AUT}\enspace false lifts have no theta periods; TC3.2]\label{p6:thm:falselifts}
A form on $\cV_j$ in the image of $e_0$, killed by the theta descent to $W_j$ and by $H_w(X_w)$ at one split place $w$, has
vanishing theta periods against the comparison data. Consequently the comparison forms of \cref{p6:thm:comparison} are tested.
\end{theorem}
\begin{theorem}[\NumberTag{AUT}\,\NumberTag{AN}\,\NumberTag{ALG}\enspace comparison forms; TC3.3]\label{p6:thm:comparison}
For $1\le j\le m$ there are a twist-free finite-dimensional space $\mathcal T_j$ (``tables''), a surjection $A\colon\mathcal
T_j\to\cG(W_j)$, a constant $k_0>0$, and for every twist $\vartheta$ a linear map $\mathrm{gl}_\vartheta\colon\mathcal T_j\to$
forms on $\cV_j$ and $\gamma_\vartheta\neq0$, such that
\begin{enumerate}[label=(\roman*)]
\item $u_{j,\vartheta}^*\,\mathrm{gl}_\vartheta=\gamma_\vartheta A$ (\emph{the twist dependence is one number});
\item $|\gamma_\vartheta/\gamma_1|^2=\Gamma_j(\vartheta)/\Gamma_j(1)$, where $\Gamma_j$ is a product of three factors
$\Lprod((\nu\vartheta^{\pm1})^{-1},z)$ over pairs attached to $j$ (\emph{one line}: the twisted theta kernels of the comparison
lie on one line, with a twist-dependent scalar of modulus $C/\Gamma_j(\vartheta)^{1/2}$);
\item $\mathrm{gl}_\vartheta A^*y$ is $(e_0,L_j(\vartheta)^\perp)$-tested for every $y$;
\item $\mathrm{gl}_\vartheta\zeta$ is integral at every $\iota$ above $\ell\nmid\Nm Q(\vartheta)$ whenever $\bar\zeta$ is integral at
$\iota\circ\mathrm{conj}$;
\item at $\vartheta=1$: $k_0\|\sigma\,\mathrm{gl}_1\zeta\|^2\le\exp(2r\Bnull)\sum_a\|\sigma\zeta_a\|^2$ for all $\sigma\in\Aut(\C)$.
\end{enumerate}
\end{theorem}

\paragraph{TC3.4 and TC4. Hecke values and sharpness.}
\begin{theorem}[\NumberTag{AUT}\enspace norm of a $U(1)$-lift; TC3.4(a)]\label{p6:thm:U1norm}
For the theta lift $\Xi$ of a character $\mu$ of $U(1)$ to the definite $U(2z)$, $z\ge2$, with the data of this Part (inner product: the class sum at the level of the lift),
\[
\langle\Xi,\Xi\rangle=C\cdot h\cdot L^{S\cup Q}(z,\mu^{-1})\cdot\Bigl(\prod_{w\in Q}Nw\Bigr)^{2z-1}\qquad(Q=Q(\mu)),
\]
with $C\neq0$ depending only on the level places and on $2z$, and $h$ an explicit product of factorials, hook numbers and
residue-field orders. For $\mu=\nu$ untwisted, $\log|\sigma\langle\Xi,\Xi\rangle|=c_0+\sum_{\tau\in\Phi}\sinf(\lambda_\tau)+\epsilon$ at
every conjugate, with $\epsilon=\log d_\lambda+\epsilon'$, $|\epsilon'|\le4f$, where $d_\lambda\ge1$ is the dimension of the weight;
in particular $\epsilon\ge-4f$ always, and $|\epsilon|\le4f$ when the weight is one-dimensional (TC3.4(b)).
\end{theorem}
\begin{theorem}[\NumberTag{AUT}\enspace heights of Hecke-value ratios; TC3.4(c,d)]\label{p6:thm:heckeheight}
For a regular family, $1\le j\le m$ and a main pair $p$ for $j$:
$\Ht\bigl(\rho_p(\xi_\iota^j,1)^{-1}\bigr)_\iota\le 6\Bnull-\UU$. Consequently
$\Ht\bigl((\Gamma_j(\xi_\iota^j)/\Gamma_j(1))^{-1}\bigr)_\iota\le 10\,m\,x_1+k\,(6\Bnull-\UU)$.
\end{theorem}
\begin{theorem}[\NumberTag{AUT}\enspace integral interpolation of Hecke-value ratios; TC3.5]\label{p6:thm:interpolation}
For every ramified pair $p=(\nu,z)$ there are a function $F_p$ on tame characters, a set $K_p\subseteq\{0,1\}$ and an integer
$m_p\ge0$ such that:
\begin{enumerate}[label=(\roman*)]
\item $F_p(1)\neq0$;
\item (integral measure) for every tame $\vartheta$ there are finitely many $u_a\in U(1)(\bbA)$ and $c_a\in\C$, the $c_a$ integral
at every $\iota$ above every prime $\ell\nmid\Nm Q(\vartheta)$, with $F_p(\vartheta')=\sum_ac_a\,\vartheta'(u_a)$ for every tame
$\vartheta'$ with $Q(\vartheta')=Q(\vartheta)$;
\item (norm relation) if $\vartheta'$ is the same character as $\vartheta$, with $Q(\vartheta')=Q(\vartheta)\cup\{v\}$, $v\notin
Q(\vartheta)$, then $F_p(\vartheta')=F_p(\vartheta)\prod_{k\in K_p}\prod_{\varepsilon=\pm1}\bigl(1-y_v^{\varepsilon}q_v^{k-z}\bigr)$,
where $y_v$ is the value at a uniformiser of $v$ of the base change $x\mapsto(\nu\vartheta)(x/\bar x)$ and $q_v=Nv$;
\item (interpolation) for every twist $\vartheta$, $F_p(\vartheta)=F_p(1)\,\Nm Q(\vartheta)^{m_p}\,\rho_p(\vartheta,1)^{m_p+1}$.
\end{enumerate}
The proof does not use regular families. This theorem is not used in Part~VI; it is delivered to Part~VII, where it controls the
$\ell$-adic valuations of the $L$-value ratios at the chosen twists. Its open inputs are listed in \cref{p6:hv:rem:nocirc}.
\end{theorem}
\begin{theorem}[\NumberTag{ALG}\enspace sharpness; TC4]\label{p6:thm:sharp}
For orders $m_\tau$ with $\kappa(\tau)\le m_\tau\le\kappa(\tau)+x^{42}$ there is $t_0\neq0$ with $|\sigma t_0|\le\exp(fmb/k)$
for all $\sigma$, such that for every prime $p$ and every $\iota$ above $p$ some suitably normalised Taylor coefficient $\alpha$ of
order $(m_\tau)$ of a product of theta data satisfies $|\alpha/t_0|_\iota\ge p^{-\mathrm{fd}_p}$, where
$\mathrm{fd}_p=\sum_{\sigma\in\Phi}s_p(\kappa(\sigma),\sigma)$ is the \emph{forced divisibility} at $p$ and $s_p$ the \emph{ask}
(Part~IV, \xlab{IV:def:ask}; valuations normalised by $v(p)=1$). Since $\sfin(y,\sigma)=\sum_p2\,s_p(y,\sigma)\log p$,
\[
\UU=\sum_{\tau\in\Phi}\sinf(\kappa(\tau))-\sum_p2\,\mathrm{fd}_p\log p ,
\]
and the factor $2$ is the passage from a valuation of a number to the logarithm of a squared norm: the jets are not more divisible
than Theorem~A predicts.
\end{theorem}

\paragraph{TC6. Assembly.} Theorem~C follows from \cref{p6:prop:Dzero,p6:prop:reduction,p6:thm:factorisation,p6:thm:singlelift}
and \cref{p6:thm:partVII}; see \cref{p6:sec:assembly}.

\subsection{The lift identities}\label{p6:ss:table}
Every identity of this Part has the shape ``an inner product of lifts equals a non-zero scalar times an operator whose
determinant is known'', and all that is used of the scalar is its modulus, or rather the height of the inverse ratio of its
values at $\xi_\iota$ and at $1$. \Cref{p6:tab:identities} lists them.

\begin{longtable}{@{}p{0.17\linewidth}p{0.36\linewidth}p{0.27\linewidth}p{0.12\linewidth}@{}}
\caption{The lift identities of Part VI.}\label{p6:tab:identities}\\
\toprule identity & shape & modulus of the scalar & cost\\ \midrule\endfirsthead
\toprule identity & shape & modulus of the scalar & cost\\ \midrule\endhead
Rallis, first arrows and single lifts (\ref{p6:thm:rallis}) & $\langle\theta x,\theta y\rangle=A\mathfrak m_Q\langle x,\mathcal Ry\rangle$, $\mathcal R$ a Rallis series & $A$ twist-free; mass $\mathfrak m_Q$ cancels in the chain & $0$\\
exchange (\ref{p6:thm:exchange}) & $\int_{[U(\cV)]}\theta=c\int_{[U(\cV')]}\theta$ for partners & $|c|^2=C\prod_{k\le e}|L^S(k,\nu)|^2$ & $1$ square\\
one square (\ref{p6:thm:onesquare}) & descent$\circ$lift (small corner) $=(\kappa/c)$ lift$\circ$descent (large corner) & $\kappa$ twist-free (possibly $0$), $|c|^2=C\Lprod$ & $1$ square\\
chain (\ref{p6:thm:factorisation}) & $\langle\Theta_\xi x,\Theta_\xi y\rangle=c'(\xi)\langle x,Ty\rangle$, $\det T=\prod_j\det\mathcal R_j$ & product of the above & $m^2$ squares\\
crude rows (\ref{p6:thm:auxforms}) & grid period of $\Theta_\xi(r\varphi)$ $=c(\xi)\cdot$ end period & product over $m^2$ squares & $m^2$ squares\\
comparison (\ref{p6:thm:comparison}) & $u^*_{j,\vartheta}\mathrm{gl}_\vartheta=\gamma_\vartheta A$ & $|\gamma_\vartheta|^2\propto\Gamma_j(\vartheta)$ & main amount\\
one line (\ref{p6:thm:comparison}(ii)) & twisted kernel sum $=\kappa_\vartheta\cdot$ carrier form & $|\kappa_\vartheta|^2=C/\Gamma_j(\vartheta)$ & (inside the above)\\
$U(1)$-Rallis (\ref{p6:thm:U1norm}) & $\langle\Xi,\Xi\rangle=C\,h\,L^S(z,\mu^{-1})\Nm Q^{2z-1}$ & exact & size of $\UU$\\
\bottomrule
\end{longtable}

\subsection{Dependencies}\label{p6:ss:deps}
\begin{center}
\begin{tikzpicture}[
  >=Stealth,
  line width=.45pt,
  depbox/.style={draw=black!50, rounded corners=1pt, fill=black!2,
    align=center, font=\small, inner sep=5pt, minimum height=1.15cm},
  depedge/.style={->, draw=black!65, shorten >=2pt, shorten <=2pt}]
\node[depbox, text width=3.1cm] (sources) at (0,0)
  {Parts II--III\\objects, transfer, heights and lattices};
\node[depbox, text width=3.7cm] (identities) at (5.0,0)
  {\hyperref[p6:sec:chain]{TC2: lift identities}\\Rallis, exchange, one square, triangle, factorisation and costs};
\node[depbox, text width=2.8cm] (jets) at (10.1,0)
  {Part IV\\jet tools and $\Omega$};
\node[depbox, text width=3.1cm] (reduction) at (0,-2.7)
  {\hyperref[p6:sec:reduction]{TC1: reduction}\\auxiliary forms and completion cost};
\node[depbox, text width=3.7cm] (singlelift) at (5.0,-2.7)
  {\hyperref[p6:sec:singlelift]{TC3: single lift and heights}\\false lifts, comparison forms and compression};
\node[depbox, text width=2.8cm] (sharpness) at (10.1,-2.7)
  {\hyperref[p6:sec:heckevalues]{TC4: sharpness}\\Hecke values};
\node[depbox, text width=3.7cm] (assembly) at (5.0,-5.4)
  {\hyperref[p6:sec:assembly]{TC6: assembly}\\TC1, TC2, TC3 and TC5 yield Theorem C};
\node[depbox, text width=2.8cm] (partvii) at (10.1,-5.4)
  {\hyperref[p6:thm:partVII]{Part VII (TC5)}\\Galois input};
\draw[depedge] (sources) -- (identities);
\draw[depedge] (sources) -- (reduction);
\draw[depedge] (identities) -- (singlelift);
\draw[depedge] (identities.south west) to[out=225,in=45] (reduction.north east);
\draw[depedge] (jets) -- (sharpness);
\draw[depedge] (sharpness) -- (singlelift);
\draw[depedge] (reduction.south east) to[out=-45,in=135] (assembly.north west);
\draw[depedge] (singlelift) -- (assembly);
\draw[depedge] (partvii) -- (assembly);
\end{tikzpicture}
\end{center}
The principal dependencies are shown above; the individual lift identities and their costs are listed in \cref{p6:tab:identities}.
Part~VII uses from this Part the definitions of \cref{p6:ss:objects,p6:ss:partVII}, the interpolation theorem
\cref{p6:thm:interpolation} and the unramified correspondence \cref{p6:sl:lem:killed} (\cref{p6:rem:interface}(2)); none of them uses
regular families (no circularity). From Part~IV this Part uses the jet tools (normal form and Katz-type divisibility of theta jets,
\xlab{IV:thm:A12}, \xlab{IV:thm:A13}, \xlab{IV:prop:A14}, \xlab{IV:lem:formalTall}), the ask $s_p$ and the forced divisibility
(\xlab{IV:def:ask}), and the period $\Omega$ with the Galois action on jets (\xlab{IV:lem:A51conj}, \xlab{IV:thm:A52}); from Part~V
nothing; from Part~III the objects, the chain lifts, the large-period corollary (\xlab{p3:cor:periodC}) with steepness
(\xlab{p3:lem:steepexist}), and the transfer between $Y_0$ and the $W_j$ (\xlab{p3:thm:transfer}, \xlab{p3:cor:transferdet}).

\begin{remark}[what Theorem~C's period side inherits]\label{p6:rem:inherits}
The automorphic half of the proof (\cref{p6:sec:reduction,p6:sec:chain,p6:sec:exchange,p6:sec:singlelift,p6:sec:heckevalues}) proves its statements
modulo the following items and nothing else; the list was obtained by following the references of the proofs label by label, and every
``inherited'' or ``dependencies'' paragraph of this Part names a part of it. Part~VII's theorem (TC5) is assumed separately (\cref{p6:thm:partVII}).
\begin{enumerate}[label=(\arabic*)]
\item \emph{Open boxes of this Part:} none. (The lemma on hyperplane sums \cref{p6:gf:b:lem:green}, used through \cref{p6:thm:falselifts}, is proved in
Part~VI from Green's theorems \cite[Theorems~12, 13, p.~439]{Green1955} through Part~III's \xlab{p3:gf:green:dict}, \xlab{p3:gf:green:prod}, \xlab{p3:gf:green:main}(a); the facts (HD1), (HD2) on the
holomorphic discrete series, \cref{p6:gf:hds:base}, used through \cref{p6:sl:lem:inputs} in the comparison forms \cref{p6:thm:comparison}, are proved in
Part~VI from Part~III's \xlab{p3:prop:dsfacts}(a),(b) and cited items. Neither adds anything to this list.)
\item \emph{Part~III: no open box on the path.} What this Part takes from Part~III rests, beyond Part~III's own proofs, only on cited items:
\begin{itemize}
\item through the edges (\xlab{p3:lem:localthetagen}, \xlab{p3:prop:thetagen}, \xlab{p3:lem:edge}), hence through the Rallis formula, the square law and the triangle
(\cref{p6:ch:rem:injectivity}), the grids of \cref{p6:sec:reduction}, and the single lift (edges): the base item (DS2) of \xlab{p3:gf:dsinputs}, proved in Part~III (Part~III, the formalisation's route) from (DS1) and \xlab{p3:prop:dsfacts}(a),(b), whose cited items are listed in the third item below;
\item through the edges (\xlab{p3:lem:localthetagen}(iii), through the positivity lemma \xlab{p3:gf:dspos}), the large period of \cref{p6:sec:reduction}
(\xlab{p3:cor:periodC}, \xlab{p3:prop:dsanalytic}) and the tail bounds of Part~VI: Flensted-Jensen's formula, the base items (FJ1), (FJ2) of
\xlab{p3:gf:fj}, proved in Part~III from Flensted-Jensen's integral formula \cite[Prop.~7.4, p.~295; Thm.~7.10, p.~300]{FlenstedJensen1980};
that his discrete series $\omega_\lambda$ is Harish-Chandra's class with parameter $\lambda$ is taken from his statement \cite[p.~299]{FlenstedJensen1980}, with two
consistency checks (infinitesimal character, lowest $K$-type), and his Thm.~7.10 is proved from his Thm.~7.9, which he takes from Hecht--Schmid, Schmid, Wallach and Enright (and, for uniqueness, Dixmier's book);
the edges use in addition the integrability in \xlab{p3:prop:dsfacts}(d), proved in Part~III from the same formula;
\item on the same paths: the passage from $\mathrm{SU}(p,q)$ to $U(p,q)$ in \xlab{p3:prop:dsfacts}, proved in Part~III, \xlab{p3:gf:sutou}; it brings in the items (B1)--(B4) for $\mathrm{SU}(p,q)$ listed there, proved in Part~III (\xlab{p3:gf:dsparam:facts}) from Atiyah--Schmid's
Theorems~(8.1), (8.5) and items proved in Knapp's book, including the infinitesimal character with its normalisation, where it is used
(\xlab{p3:gf:smooth}, \xlab{p3:gf:near1}); the proofs in those sources import Harish-Chandra's theory of invariant eigendistributions. The item (DSc) of
\xlab{p3:prop:dsanalytic}(e) (the contragredient of $\pi_\lambda$ is $\pi_{-\lambda}$), used wherever $\overline{e_\lambda}=e_{-\lambda}$ is used (the
edges of the chain and of the grids, \cref{p6:ch:rem:VI50} and Part~VI), is proved in Part~III,
\xlab{p3:gf:sutou}(vii): for $\mathrm{SU}(p,q)$ in \xlab{p3:gf:dsparam:facts}(v), from Atiyah--Schmid's character formula, and for $U(p,q)$ by the same lemma;
\item through \cref{p6:thm:transfer}, i.e.\ the equality of determinants in \cref{p6:thm:factorisation} and $\dim\cG(W_j)=D$ in the single lift, not through the
injectivity of $\Theta_\xi$: Part~III's transfer theorem, proved on the Harris--Labesse route with no open box
(the formal proof's own route, described in \xlab{p3:subsec:leanroute},
is not used), from the cited items listed at the end of \xlab{p3:sec:transfer}, \xlab{p3:subsec:transferstatus}: none of them marked (the stable orbital integrals of pseudo-coefficients,
\xlab{p3:gf:pcorb}, are proved in Part~III, \xlab{p3:gf:arthur}), and, proved in their sources,
Hecht--Schmid's Blattner formula and Knapp--Vogan's Thm.~10.2, behind the invariant of Part~III through which (PC) of \xlab{p3:lem:pseudo} is
proved at the parameters used without any classification (\xlab{p3:gf:in2}).
\end{itemize}
\item \emph{Unverified citations of Part~III on the path.} None: Part~III prints no mark. Theorem~C's period side rests on no
citation that Part~III marks unverified, neither for a proof not written out in the source nor for an unwritten import (Arthur's Theorem~6.4 for
$M=G$, formerly here through \cref{p6:thm:transfer}, is no longer cited: Part~III proves it, \xlab{p3:gf:arthur}). None through (DS2). None other through \xlab{p3:prop:cuspidal} = \xlab{p3:prop:typeiscusp} (its integrability hypothesis is \xlab{p3:prop:dsfacts}(d)): its rapid decay and
finite dimension are proved in Part~III (\xlab{p3:gf:siegel:decay}, \xlab{p3:gf:siegel:fin}) through the cusp estimate \xlab{p6:gf:cusp}; this covers the uses in the square law
(Part~VI), in \cref{p6:sec:reduction} (Part~VI) and in the single lift (Part~VI). The convergence step of the Rallis formula
(Step~2 of the proof of \cref{p6:ch:prop:doubling}) uses Borel's fundamental sets \cite[Thm.~4.5, pp.~17--18]{Borel1963} (opened; proved there) with the decay in the height
\xlab{p3:gf:siegel:decay}, not Part~III's \xlab{p3:gf:rapid}; so this step adds no unverified citation to the uses of \cref{p6:ch:thm:rallis} (the injectivity of $\Theta_\xi$ and the triangles in \cref{p6:sec:chain}, Part~VI,
and the single lift through Part~VI). (Wallach's theorem, Step~2 of the proof of \xlab{p3:prop:cuspidal}, is not in this list: it is cited from an
opened source, \cite[Thm.~4.3, p.~233]{Wallach1984}, through \xlab{p3:gf:wallach:main}.) (Green's theorem that the $\Xi_c$ of squarefree labels are irreducible and pairwise
distinct, behind \xlab{p3:lem:e0}, is not in this list: it is cited from an opened source, \cite[Theorem~13, p.~439, with the count on p.~440]{Green1955} ((Gr2) of Part~III), through \xlab{p3:gf:green:main}(a).) Part~III's base items (B1)--(B5) of \xlab{p3:gf:lem:base} and (F1), (F2) of
\xlab{p3:gf:fockinputs} are proved there.
\item \emph{Base items of this Part} (classical statements; which are cited and which are proved is said item by item):
\begin{itemize}
\item in the exchange identity \cref{p6:ex:thm:exchange} and the explicit matching \cref{p6:ex:thm:explicit}, hence in the square law, the triangle and the
chain, in the crude rows of \cref{p6:sec:reduction}, in the comparison forms (Part~VI) and in the interpolation theorem for $z=1$:
(BV1) additive duality (Weil, Ramakrishnan--Valenza; opened) and (BV3) strong
approximation for the additive group (Weil; opened) of Part~VI are cited from opened sources, and so are (TB1) = (W), Witt's extension theorem, and (BV5),
Landherr's theorem (Scharlau). Proved in this Part: (I) the Iwasawa integration formula (\cref{p6:gf:ct:I:main}, Part~VI), (BV2) weak approximation for unitary groups (\cref{p6:gf:alt:lem:weak}), (BV4) the local Iwasawa decomposition
(\cref{p6:gf:van:lem:iwasawa}), (TB2) integration in stages for quotient measures (\cref{p6:gf:quot:main}) and (TB3) Fourier analysis on $\R^d$ (Part~VI). The equal-rank lemma \cref{p6:ex:lem:constant} (Part~VI) adds no base item: it
rests on \cref{p6:ex:prop:difference}, the constant-term statement \cref{p6:ex:prop:CTlarge} (Part~VI, with (I), proved there), Part~III's
\xlab{p3:gf:lem:hermbasis} (proved) and strong approximation for the field $E^+$ (Weil's corollary, opened);
\item in the single lift: none beyond (W) (opened). The formulas (SM1)--(SM3) of Part~VI and (Q) (= (TB2)), used through the period lemma
\cref{p6:gf:fl:lem:periods} of \cref{p6:thm:falselifts}, are proved (Part~VI, \cref{p6:gf:quot:main}), and so are the real and the local Iwasawa
decompositions used through the boundedness (c1) of \cref{p6:thm:falselifts} (Part~VI, \cref{p6:gf:van:lem:iwasawa}; Part~VI, through \cref{p6:gf:c1:lem:zeroterm}).
\end{itemize}
The Hecke-value section (\cref{p6:sec:heckevalues}) has no base item of its own.
\item \emph{Proved inputs from other Parts} (no box): Part~II (heights, twisted lattices, the scale inequalities); Part~IV's statements named in this subsection
and \xlab{IV:lem:A3isotropic}, \xlab{IV:gf:ctuniform}, \xlab{IV:lem:Cvac}, \xlab{IV:lem:A51val} (Part~IV has no box of its own); Part~III's \xlab{p5:gf:CK:minkowski} and \xlab{p6:gf:cusp} (with its lemmas); Part~V's
\xlab{p5:B2a:prop:HC} and \xlab{p5:B2a:lem:clambda} (the decay (b) of the latter with (FJ2), proved in Part~III, see (2), and Fischer's inequality for principal minors, proved in Part~III, \xlab{p3:gf:minorfacts}(e)).
\end{enumerate}
The interpolation theorem delivered to Part~VII inherits only the part of this list recorded in \cref{p6:hv:rem:nocirc}; the injectivity of
$\Theta_\xi$ only the part recorded in \cref{p6:ch:rem:injectivity}.
\end{remark}

\subsection{Organisation}\label{p6:ss:organisation}
\Cref{p6:sec:reduction} proves TC1 (the reduction and the auxiliary forms). \Cref{p6:sec:chain} proves TC2.1, TC2.4--TC2.7
(norms of lifts, the triangle, the transfer of determinants, the factorisation). \Cref{p6:sec:exchange} proves the exchange
identity TC2.2 and the square law TC2.3. \Cref{p6:sec:singlelift} proves TC3.1--TC3.3 and \cref{p6:thm:singlelift} given
\cref{p6:thm:heckeheight}. \Cref{p6:sec:heckevalues} proves TC3.4, the interpolation theorem TC3.5 delivered to Part~VII, and TC4. \Cref{p6:sec:assembly} assembles Theorem~C.

\emph{Relation to the formal proof.} The mathematics is that of both editions of the formal proof, which agree here. The packaging follows the
compact edition (two height bounds multiplied; costs in squares; comparison forms), except for the transfer of Hecke determinants
between inner forms (\cref{p6:thm:transfer}), which avoids the compact edition's route through Galois representations: it is
cited from Part~III, where it is proved by a trace-formula comparison (Harris--Labesse \cite{HarrisLabesse2004} and pseudo-coefficients; the readable
edition's route via Green's cuspidal class functions \cite{Green1955} is sketched there). The two deviations from both editions are: the
case $D=0$ is treated directly (\cref{p6:prop:Dzero}), and the interface to Part~VII is stated in the readable edition's form
(\cref{p6:rem:interface}).

\emph{Sources of the methods.} Three techniques run through this Part and are due to others. (1) The \emph{doubling method}: a
cusp form on $G\times G$ is integrated against an Eisenstein series on the group of the doubled space $W=S\oplus S^-$, the orbits of
$G\times G$ on the Lagrangians of $W$ are classified, the non-open orbits contribute $0$ against cusp forms, and the open orbit
unfolds to a matrix-coefficient integral. This is the ``basic identity'' of Piatetski-Shapiro and Rallis
\cite[Part~A, \S1, p.~3]{PSRallis1987}, with the orbit analysis for symplectic, orthogonal and unitary groups in
\cite[Part~A, \S2, Lemma~2.1, p.~8, and Prop.~2.1, p.~9]{PSRallis1987}; for Siegel modular forms the same pullback was computed by
Garrett \cite[\S2, p.~119; \S5, p.~130]{Garrett1984}. (2) The \emph{inner product formula} is Rallis's, for the pairs $(\mathrm O,\mathrm{Sp})$ and cusp forms
\cite[Prop.~1.1, p.~149]{Rallis1984inj}; his route \cite[Introduction, pp.~iv--v; Ch.~3, p.~49]{Rallis1987} computes the inner product
of two theta lifts by turning the product of two theta kernels into one theta kernel for the doubled space, applying Weil's Siegel
formula \cite{Weil1965} there, and unfolding; for unitary groups this is due to J.-S.~Li \cite{Li1992}. (3) The \emph{see-saw}: the passage between the
pairs $(G\times G,H)$ and $(U(W),H)$, and the diagonal turns, square laws and false-lift periods below, are see-saw identities
in the sense of Kudla \cite{Kudla1984} (the principle and its attribution are recalled in
\cite[Introduction, p.~iv]{Rallis1987} and \cite[p.~115]{Garrett1984}). What this Part changes, and where it is proved, is said at
each use: the doubling identity \cref{p6:ch:prop:doubling} (unitary pair, forms of type $e_\lambda$, an explicit constant $c_W$,
Weil's convergent range), the inner product formula \cref{p6:ch:thm:rallis}, and the see-saw steps of
\cref{p6:sec:reduction,p6:sec:exchange,p6:sec:singlelift}.
\providecommand{\cOtY}{\widetilde Y}                 %
\providecommand{\cOm}{\mathfrak m}                   %
\providecommand{\cOb}{\mathfrak b}
\providecommand{\cOP}{\mathsf P}                     %
\providecommand{\cOE}{\mathsf E}                     %
\providecommand{\cOT}{\mathsf T}                     %
\providecommand{\cOR}{R}                             %
\providecommand{\cOres}{\mathrm{res}}
\providecommand{\cOn}{\mathfrak n}

\section{Auxiliary forms and reduction to a height bound}\label{p6:sec:reduction}

This section proves \cref{p6:prop:reduction,p6:lem:completion,p6:thm:auxforms}. The first two are short: they reduce
Theorem~C to the height bound \eqref{p6:eq:target} for $Z(1)/Z(\xi_\iota)$, by Part~II's theorem \xlab{thm:twist} (``a twist for each prime'')
applied to the basis of $V$ obtained by completing the given family $y$ with at most $(4/b^2)D$ \emph{auxiliary forms}.
The bulk of the section is the construction of the auxiliary forms (\cref{p6:thm:auxforms}): forms spanning $V$ whose twisted
lifts $\Theta_\xi y$ become integral, at every prime not dividing $\Nm Q(\xi)$, after multiplication by \emph{one} scalar
$\gamma(\xi)$ that does not depend on the form and whose inverse modulus has small height at a regular family; and whose
untwisted lifts have conjugates of bounded size.

\emph{Why it is needed.} Theorem~C is a lower bound for the covolume and the index of an \emph{arbitrary} family $y$ of
$n\ge(1-4/b^2)D$ independent target forms. The abstract Liouville inequality needs a basis of $V$, and it needs, for every
member of that basis, an integral structure that holds for all twists simultaneously, up to a scalar of known cost. The
given $y$ have this by hypothesis (index $\le\delta$); the completing vectors must be produced. Since there are few of them,
crude bounds suffice: their cost $n'(2x_1^2b^2+b)$ is at most $Db$ (\cref{p6:lem:completion}), which is absorbed by the error
$3F$ of Theorem~C. In the reading of the proof through three mechanisms, this section serves \emph{cost control}: it shows
that the completion costs only an error term.

\emph{What it depends on.} Part~II (heights, twisted lattices, the theorem \xlab{thm:twist}); Part~III (the
objects, the theta lifts, the twisted lattice structure of $V$, the multiplicity-free facts on definite spaces); from this
Part: the factorisation theorem (\cref{p6:thm:factorisation}, for the injectivity of $\Theta_\xi$), the square law
(\cref{p6:thm:onesquare}, in the matched form stated in \cref{p6:red:hyp:squarelaw} below), the triangle lemma
(\cref{p6:lem:triangle}, for the injectivity of one untwisted chain), and the regular family of Part~VII (only through (T1)
and (T3)).

\emph{Main idea of the auxiliary forms.} Integrality of a twisted lift $\Theta_\xi y$ is a statement about the values of an
algebraic form on the definite space $Y_m$; the values are read by pairing with delta forms, so one must control the pairings
$\langle\delta,\Theta_\xi y\rangle$ for integral $\delta$. For $y$ the \emph{restriction} of a form $\varphi$ on a larger space
$Y_0\oplus\langle1\rangle$, this pairing is a period over $U(Y_0)$, which is moved, by $m^2$ applications of the square law,
along two grids of theta lifts and descents to a period over a \emph{definite} group in which all spaces are definite.
There it is a finite sum of values of algebraic forms with explicit denominators. The twist enters only through the
$m^2$ scalars of the square law, whose moduli are ratios of Hecke $L$-values; their product is the scalar $\gamma(\xi)$.

\emph{Where it is used.} \Cref{p6:prop:reduction} is the first step of the assembly (\cref{p6:sec:assembly}).

\subsection{Theorem C as a twisted-determinant height bound}\label{p6:red:ss:reduction}

\begin{proof}[Proof of \cref{p6:lem:completion}]
From $n\ge(1-4/b^2)D$ and $n'=D-n$ we get $n'\le(4/b^2)D$, hence
\[
n'(2x_1^2b^2+b)\ \le\ \frac{4D}{b^2}\,(2x_1^2b^2+b)\ =\ D\,(8x_1^2+4/b)\ \le\ Db ,
\]
because $8x_1^2+4/b\le b$: by (S4) of Part~II, $x_1^{10^6}\le b$, and $x_1\ge2$, $b\ge e^{e^{10^{16}}}$ (Part~II, \xlab{lem:data-basic}(a),(b)), so $8x_1^2\le b/2$ and $4/b\le b/2$.
\end{proof}

This is the only place in Part~VI where the hypothesis $n\ge(1-4/b^2)D$ of Theorem~C is used.

The twisted lattice on $V$ is that of Part~III (the lemma of Part~III that its data form a twisted lattice in the sense of
Part~II, \xlab{def:twisted}): twists are the $m$-fold twists $\Tm$, $\Theta_\vartheta\colon V\to H_\vartheta$ is the
twisted chain with values in algebraic forms on $Y_m$ of level $J_m(\vartheta)$ and character $\chi_\vartheta$, $\vartheta$ is
allowed at $\ell$ iff $\ell\nmid\Nm Q(\vartheta)$, $\Lambda_\vartheta(\iota)$ is the set of algebraic forms integral at $\iota$,
and the coordinates of $H_1$ are the values of an algebraic form at a fixed set of representatives of the classes, with the
(rational) Gram matrix of the Weyl module. In particular, for $y\in V$ and $\sigma\in\Aut\C$, Part~II's $\|\Theta_1y\|_\sigma^2$
is
\begin{equation}\label{p6:red:eq:sigmanorm}
\|\sigma\Theta_1y\|^2:=\sum_{c}\bigl\|\sigma\bigl((\Theta_1y)(g_c)\bigr)\bigr\|_W^2 ,
\end{equation}
the sum over the classes $c=\Gamma g_cJ_m(1)$ of the Weyl norms of the $\sigma$-conjugate values (the stabilisers are trivial
by neatness, Part~III, \xlab{p3:lem:neatlevel}). This is the meaning of $\|\sigma\Theta_1y\|^2$ in \cref{p6:thm:auxforms}(ii).

We use Part~II's theorem \xlab{thm:twist} (``a twist for each prime'') in exactly the following form.

\begin{theorem}[\NumberTag{LIN}\enspace Part~II, Theorem \xlab{thm:twist} (``a twist for each prime'')]\label{p6:red:thm:twist}
Let $V$ be a finite-dimensional inner product space with a twisted lattice whose maps $\Theta_\vartheta$ are injective with
finite-dimensional targets. Let $y_1,\dots,y_n,z_1,\dots,z_{n'}$ be a basis of $V$, and for each $\iota\in\cJ$ let
$\xi_\iota\in\cT$ be allowed at the prime of $\iota$. Suppose: \textup{(i)} $\Cov(y)\le c$ and $\Ind(y)\le\delta$;
\textup{(ii)} there are $\gamma(\vartheta)\in\C^\times$ \textup{(}$\vartheta\in\cT$\textup{)} with
$\gamma(\vartheta)\Theta_\vartheta z_i\in\Lambda_\vartheta(\iota)$ whenever $\vartheta$ is allowed at the prime of $\iota$;
\textup{(iii)} $\|\Theta_1z_i\|_\sigma^2\le e^{b_{\rm s}}$ for all $i$ and $\sigma$; \textup{(iv)}
$\Ht\bigl((|\gamma(\xi_\iota)|^{-2})_\iota\bigr)\le b_{\rm d}$ and $\Ht\bigl((Z(1)/Z(\xi_\iota))_\iota\bigr)\le b_{\rm v}$. Then
$c+2\delta+n'(b_{\rm s}+b_{\rm d})+b_{\rm v}\ge0$.
\end{theorem}

\begin{proof}[Proof of \cref{p6:prop:reduction}]
Let $y_1,\dots,y_n$ be as in Theorem~C, $(\xi_\iota)_\iota$ a regular family, and $h$ with $\Ht(Z(1)/Z(\xi_\iota))_\iota\le h$. Let
$\gamma$ and the spanning set $\mathcal S\subset V$ be those of \cref{p6:thm:auxforms}. A linearly independent family in a
finite-dimensional space extends to a basis by vectors taken from any spanning set; so there are $z_1,\dots,z_{n'}\in\mathcal S$
with $y\sqcup z$ a basis of $V$ and $n+n'=D$. We apply \cref{p6:red:thm:twist} with $b_{\rm s}=2x_1^2b^2$, $b_{\rm d}=b$,
$b_{\rm v}=h$, and check its hypotheses one by one.
\begin{itemize}
\item \emph{Twisted lattice, injectivity, finite targets.} The structure is Part~III's. $\Theta_\vartheta$ is injective on $V$ for
every $\vartheta\in\Tm$ by \cref{p6:thm:factorisation}; its target, the algebraic forms on the definite space $Y_m$ of fixed weight
and level $J_m(\vartheta)$, is finite-dimensional (finitely many classes, finite-dimensional Weyl module).
\item \emph{Basis.} $y\sqcup z$ is a basis by construction.
\item \emph{Allowed twists.} $\xi_\iota$ is allowed at the prime $\ell$ of $\iota$ because $\ell\nmid\Nm Q(\xi_\iota)$ by (T1).
\item \emph{(i).} These are the hypotheses of Theorem~C.
\item \emph{(ii).} If $\vartheta\in\Tm$ is allowed at the prime $\ell$ of $\iota$, i.e.\ $\ell\nmid\Nm Q(\vartheta)$, then
$\gamma(\vartheta)\Theta_\vartheta z_i$ is integral at $\iota$ by \cref{p6:thm:auxforms}(i), i.e.\ lies in $\Lambda_\vartheta(\iota)$.
\item \emph{(iii).} $\|\Theta_1z_i\|^2_\sigma=\|\sigma\Theta_1z_i\|^2\le\exp(2x_1^2b^2)$ by \eqref{p6:red:eq:sigmanorm} and
\cref{p6:thm:auxforms}(ii).
\item \emph{(iv), first half.} Since $\gamma(1)=1$ and $\gamma$ costs at most $2m^2$ squares (\cref{p6:def:costs}),
$\Ht\bigl(|\gamma(\xi_\iota)|^{-1}\bigr)_\iota\le2m^2tx_1$. By Part~II, \xlab{lem:heightcalc}(a) (with $y=y'$),
$\Ht\bigl(|\gamma(\xi_\iota)|^{-2}\bigr)_\iota\le4m^2tx_1\le b$; the last inequality holds since $m\le2\sqrt x$, $t=5r\le15x^5$
by (R1), (R2), so $4m^2tx_1\le240x^6x_1\le x_1^2\le b$ by (S3), (S4).
\item \emph{(iv), second half.} This is the hypothesis $\Ht(Z(1)/Z(\xi_\iota))_\iota\le h$.
\end{itemize}
\Cref{p6:red:thm:twist} gives $0\le c+2\delta+n'(2x_1^2b^2+b)+h$, and \cref{p6:lem:completion} gives
$n'(2x_1^2b^2+b)\le Db$; hence $0\le c+2\delta+Db+h$.
\end{proof}

\begin{remark}\label{p6:red:rem:onedet}
The compact edition of the formal proof passes through a ``one-determinant lemma'' (a product-formula statement for one Gram determinant) and
multiplies two height bounds. Part~II's theorem already contains what is needed, so that lemma is not used here. The only
input of \cref{p6:prop:reduction} beyond Part~II is \cref{p6:thm:auxforms}; the constant $2x_1^2b^2$ is that of the readable
edition (the compact edition has $x_1^2b^2$, which would serve equally).
\end{remark}

\subsection{Auxiliary forms: plan of the proof}\label{p6:red:ss:plan}
We prove \cref{p6:thm:auxforms} in the form: \emph{there are $\gamma\colon\Tm\to\C^\times$ with $\gamma(1)=1$, an integer $e$ and
the ratios $\cOT_{a,b}$ of \cref{p6:red:def:ratio} such that}
\begin{equation}\label{p6:red:eq:gammamod}
|\gamma(\vartheta)|=\Nm Q(\vartheta)^{e/2}\prod_{0\le a,b<m}\cOT_{a,b}(\vartheta)\qquad(\vartheta\in\Tm),
\end{equation}
\emph{and $V$ is spanned by forms $y$ with properties (i) and (ii) of \cref{p6:thm:auxforms}.} By \cref{p6:red:lem:cost} below,
\eqref{p6:red:eq:gammamod} implies that $\gamma$ costs $m^2$ squares, in particular at most $2m^2$. The proof has five steps.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Rows are reached} (\cref{p6:red:ss:first}). There are a real point $g_0$ of $U(Y_0\oplus\langle1\rangle)$ and a
surjective linear map $\cOres$, from forms of deep level $\cOb=(\pi_M^{b})$ on a definite space $\cOtY^m_0$ onto the forms of
type $\varsigma$ and level $K(\pi_M)$ on $Y_0$, which does not depend on the twist. The proof of surjectivity is a real-place
argument (Poincaré series of deep level).
\item \emph{The first path} (\cref{p6:red:ss:first}). For every twist $\vartheta$, the pairing of $\Theta_\vartheta(\cOres\varphi)$
with a form on $Y_m$ is a constant (independent of $\vartheta$ and of the forms) times a \emph{grid period} on the first path
of two grids of hermitian spaces.
\item \emph{Turns} (\cref{p6:red:ss:turns}). By $m^2$ applications of the square law, one for each square of the grids, the
period on the first path is a constant times $1/c(\vartheta)$ times a grid period on the last path, where $|c(\vartheta)|^2$ is
a power of $\Nm Q(\vartheta)$ times $\prod_{a,b}\cOT_{a,b}(\vartheta)^2$.
\item \emph{The last path} (\cref{p6:red:ss:last}). All spaces of the last path are definite; the grid period there is a
constant times a finite sum $\cOE$ of pairings of values of algebraic forms. $\cOE$ becomes integral at every prime not
dividing $\Nm Q$ after multiplication by one integer $N_{\rm e}\le\exp(x^{99}b^2)$, and its conjugates at $\vartheta=1$ are at most
$\exp(x^{200}b^2)$ times the sizes of the inputs.
\item \emph{Reading values, short forms, projection} (\cref{p6:red:ss:read,p6:red:ss:proof}). Values of $\Theta_\vartheta y$
are read from pairings with delta forms; short integral forms span at the outer node $\cOtY^m_0$; their images under $\cOres$,
suitably scaled, have integral and short lifts; the projection $\#\GG\,e_0$ to $V$ preserves both properties.
\end{enumerate}
Only crude constants are needed, because at most $4D/b^2$ auxiliary forms are used. The uniformity that \emph{is} needed is
that one scalar $\gamma(\vartheta)$ works for all forms and all primes $\ell\nmid\Nm Q(\vartheta)$ at once.

\subsection{Two grids of hermitian spaces}\label{p6:red:ss:grids}
Throughout, $\vartheta\in\Tm$ and $Q=Q(\vartheta)$. Let $\pi_M\in\cO_K$ with $\pi_M\bar\pi_M=M$ (Part~II, \xlab{def:data}, (L2)); the chosen
places are the places of $E$ dividing $\pi_M$. Put
\[
\cOb=(\pi_M^{b}),\qquad \cOm_0(\vartheta)=\pi_M\cdot\prod_{w\in Q}w,\qquad \cOm(\vartheta)=\pi_M^{b}\cdot\prod_{w\in Q}w ,
\]
ideals of $\cO_E$ (the exponent is the scale $b$ of the data), and $\cOR_\vartheta=\cO_E/\cOm(\vartheta)$. The ideal $\cOm$ is
prime to its complex conjugate. For $\vartheta=1$, $\cOm(1)=\cOb$. The \emph{flip scalar} is $u_\vartheta=\bar t\bar\alpha/(t\alpha)\in
U(1)(\bbA_f)$, where $t$ is a fixed finite idele generating $\cOm(\vartheta)$ and $\alpha$ the Weil idele (Part~III, \xlab{p3:sec:theta}).

\begin{construction}[the grids]\label{p6:red:con:grids}
For $0\le a,b\le m$ there are hermitian spaces $Y^a_b$ (the \emph{grid $Y$}) and $\cOtY^b_a$ (the \emph{grid $\cOtY$}) over $E$,
with unimodular lattices and frames as in Part~III, \xlab{p3:sec:spaces}, such that:
\begin{enumerate}[label=(\alph*)]
\item $\rk Y^a_b=r+(a+b)t$ and $\rk\cOtY^b_a=r+1+a(t+1)+b(t-1)$;
\item $Y^0_b=Y_b$ (the spaces of the chain, Part~III, \xlab{p3:sec:spaces}), $\cOtY^0_0=Y_0\oplus\langle1\rangle$, and for all other nodes the space is
the standard diagonal space with the signs of (c). Here $\cOtY^0_0=Y_0\oplus\langle1\rangle$ is the space
$(\operatorname{diag}(J_0,1),\operatorname{diag}(x_0,1))$ of Part~III, \xlab{p3:def:space}, where $(J_0,x_0)$ is $Y_0$; the new frame vector $e_*$ is numbered
$r$ and has sign $+$ (as in \xlab{p3:lem:steepexist}(b)); so $\Gamma_{\cOtY^0_0}\cap\operatorname{Stab}(e_*)=\iota(\Gamma_{Y_0})$ and
$\iota(K(\cOb))\subset K(\cOb)$, $\iota(h)=\operatorname{diag}(h,1)$;
\item the negative index depends only on $b$ in both grids; all spaces with $b=m$ are positive definite;
\item for $0\le l\le m$ there is an isometry $Y^l_l\oplus\langle(-1)^l\rangle\cong\cOtY^l_l$ (the two sides have the same rank, $\lfloor\frac{m-l}2\rfloor+[l\text{ odd}]=\lfloor\frac{m-l+1}2\rfloor$ negative
signs, $m$ being even, and unimodular lattices), and for $0\le l<m$ an isometry
$Y^{l+1}_l\cong\cOtY^{l+1}_l$;
\item at each node the archimedean type is the discrete-series type with doubled Harish-Chandra parameter: in grid $Y$,
$2\varsigma$ on the first $r$ coordinates, then $a$ blocks of $t$ consecutive entries centred at $2\kappa_1,\dots,2\kappa_a$
and $b$ blocks centred at $-2\kappa_1,\dots,-2\kappa_b$ (all lowered by $1$ if $a+b$ is odd); in grid $\cOtY$, at $\cOtY^b_a$, the doubled
parameter $P$ is $2\tilde\varsigma+1$ on the $r+1$ base entries ($\tilde\varsigma(q)=\varsigma(q)$ for $q<r$, $\tilde\varsigma(r)=-(\kappa+(m+1)\Delta)$),
then $a$ blocks of length $t+1$ centred at $2\kappa_1,\dots,2\kappa_a$ and $b$ blocks of length $t-1$ centred at $-2\kappa_1,\dots,-2\kappa_b$
(no lowering: all ranks in grid $\cOtY$ are even), and the forms on $\cOtY^b_a$ have the opposite parameter $-P$. The signs: the added
blocks carry $+$; the base coordinate $q$ carries $(-1)^{\alpha(q)+\min(\alpha(q),b)}$, $\alpha(q)=\max(q+1-k,0)$, in both grids (for $\cOtY$ with $q\le r$).
\end{enumerate}
\end{construction}
This is the construction of the formal proof. Part~III defines $Y_0,\dots,Y_m$; the other nodes
are standard spaces and need no construction beyond their signs.

\emph{Edges and characters.} Each grid has \emph{horizontal} edges $(a,b)\to(a+1,b)$ and \emph{vertical} edges
$(a,b)\to(a,b+1)$; along each edge the rank grows, by $t$ in grid $Y$ and by $t\pm1$ in grid $\cOtY$. An edge along which an
index goes from $l$ to $l+1$ carries the character $\mu^0_{l+1}$ of $U(1)(\bbA)$ (Part~III, \xlab{p3:sec:theta}), multiplied by
$\vartheta^{l+1}$ if the edge is \emph{twisted}. The twisted edges are the vertical ones in grid $Y$ (so that the first column
$Y_0\to Y_1\to\dots\to Y_m$ is the twisted chain of Part~III) and the horizontal ones in grid $\cOtY$ (so that the first column
of $\cOtY$ is untwisted). The splitting characters are formed from the edge character $\nu_e$: on $\det$ of $U$ of one end, $\nu_e\,\upsilon^{\lfloor n/2\rfloor}$
on the vertical edges of grid $Y$ and on all edges of grid $\cOtY$ (Part~III, \xlab{p3:def:weilrep}(c); in grid $\cOtY$ all ranks are even), and
$\nu_e\,\upsilon^{\lceil n/2\rceil}$ on the horizontal edges of grid $Y$, $n$ the rank of the other end. The horizontal edges of grid $Y$ move
conjugate forms (parameter $-P$), and for these (M2) holds only with the upward rounding (\cref{p6:red:lem:gridedges}).
The \emph{residue character} of an edge is the character of $\cOR_\vartheta^\times$ given by the tame part of its
character (a power of $\omega$ at the chosen places, times the tame part of $\vartheta^{l+1}$ on $Q$ if the edge is twisted).

\emph{Moves.} For an edge $e\colon S\to T$ (ranks $s<s'$) and a matrix $x\in M_{s'\times s}(\cOR_\vartheta)$, the \emph{lift by $x$}
is the theta lift $\cA(S)\to\cA(T)$ of Part~III, \xlab{p3:sec:theta}, for the edge character, with archimedean datum the Fock vector of a
fixed joint harmonic polynomial (depending only on the edge), finite datum at the places of $\cOm(\vartheta)$ the indicator of
the matrices congruent to $x$ modulo $\cOm(\vartheta)$, and the vacuum elsewhere. The \emph{transposed lift by $x$} is the
corresponding map $\cA(T)\to\cA(S)$ (integration over $[U(T)]$ instead of $[U(S)]$). A vertical edge is an edge for the parameters $+P$ of its
ends, a horizontal edge for $-P$, for the parameters $P=P_{a,b}$ of \cref{p6:red:lem:gridedges} (in grid $\cOtY$ half the doubled parameters of
\cref{p6:red:con:grids}(e)); on the objects that move (conjugate forms in grid $Y$, forms in grid $\cOtY$, both of
parameter $-P$, see \cref{p6:red:ss:paths}) the lift along a horizontal edge and the transposed lift along a vertical edge map objects of the node
types to objects of the node types (Part~III, \xlab{p3:prop:thetagen}, whose local hypothesis is \xlab{p3:lem:localthetagen}(i), resp.\ (ii), proved
there with no open box (the cited items behind (DS2) and (FJ1), (FJ2) are listed in \cref{p6:rem:inherits}(2); see \cref{p6:ch:rem:injectivity}), under the hypotheses (M1)--(M3) for the parameters of the
two nodes and the weights of the edge characters; these are checked for every grid edge in \cref{p6:red:lem:gridedges} below; compare
\cref{p6:ch:rem:VI50}).
\begin{lemma}[\CombinatoricsTag{COMB}\enspace the grid edges]\label{p6:red:lem:gridedges}
Let $\tau\in\Phi$, and for a node $(a,b)$ of either grid let $P_{a,b}$ be its parameter at $\tau$ (half the doubled parameter of
\cref{p6:red:con:grids}(e)), with the signs of \cref{p6:red:con:grids}(e). Give each edge the characters of ``Edges and characters'' above.
\begin{enumerate}[label=(\roman*)]
\item For a vertical edge $(a,b)\to(a,b+1)$ of either grid, the hypotheses (M1)--(M3) of Part~III's \xlab{p3:lem:localthetagen} hold for the
 parameters $(P_{a,b},P_{a,b+1})$, and so does the gap of \xlab{p3:prop:thetagen}.
\item For a horizontal edge $(a,b)\to(a+1,b)$ of either grid, the same holds for the parameters $(-P_{a,b},-P_{a+1,b})$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the notation of \cref{p6:ch:rem:VI50}: $h=r^8$, $\kappa_j=\kappa+(2j+1)h$, $\varsigma$, and the facts (i), (ii) there; put
$\alpha(q)=\max(q+1-k,0)$, $\tilde\varsigma(q)=\varsigma(q)$ for $q<r$ and $\tilde\varsigma(r)=h-\kappa_{m+1}$ (this is the value
$-(\kappa+(m+1)\Delta)$ of \cref{p6:red:con:grids}(e); it is the ``large'' formula with $\ell=m+1$, and $\alpha(r)=m$), so (i), (ii) of
\cref{p6:ch:rem:VI50} hold for $\tilde\varsigma$ with $j\le m+1$. Recall that $r$ and $t$ are odd.

\emph{Node data.} In grid $Y$ the node $(a,b)$ has rank $N=r+(a+b)t$, so $[N\text{ odd}]=[a+b\text{ even}]$; its entries are
$\varsigma(q)-\frac12[a+b\text{ odd}]$ on the stem coordinates $q<r$, $\kappa_l+[t]-\frac12[a+b\text{ odd}]$ on the block $l\le a$ of the first kind and
$-\kappa_l+[t]-\frac12[a+b\text{ odd}]$ on the block $l\le b$ of the second kind. In grid $\cOtY$ the node $(a,b)$ (the space $\cOtY^b_a$) has even rank;
its entries are $\tilde\varsigma(q)+\frac12$ ($q\le r$), $\kappa_l+[t+1]$ ($l\le a$) and $-\kappa_l+[t-1]$ ($l\le b$). In both grids the stem
coordinate $q$ has the sign $\varepsilon_b(q)=(-1)^{\alpha(q)+\min(\alpha(q),b)}$ and the blocks have the sign $+$. Hence
$\varepsilon_b(q)\varepsilon_{b+1}(q)=(-1)^{\min(\alpha(q),b+1)-\min(\alpha(q),b)}$ is $-1$ iff $\alpha(q)\ge b+1$.

\emph{Weights.} Let $j=b+1$ on a vertical and $j=a+1$ on a horizontal edge; the edge character has weight $-\kappa_j$ (twists have weight $0$),
and $\upsilon$ has weight $1$ (\xlab{p3:lem:upsilon}(b)). With $\mathrm R=\lfloor\cdot\rfloor$ or $\lceil\cdot\rceil$ the rounding of the edge, the
weights are $\mathrm w_a=\mathrm R(n/2)-\kappa_j$, $\mathrm w_b=\mathrm R(n'/2)-\kappa_j$, so for parameters $(\lambda,\lambda')$
\[
\xi=\lambda+\kappa_j+\bigl(\tfrac{n'}2-\mathrm R(\tfrac{n'}2)\bigr),\qquad \xi'=\lambda'+\kappa_j+\bigl(\tfrac n2-\mathrm R(\tfrac n2)\bigr),
\]
where $\frac n2-\lfloor\frac n2\rfloor=\frac12[n\text{ odd}]$ and $\frac n2-\lceil\frac n2\rceil=-\frac12[n\text{ odd}]$; in grid $\cOtY$ both are $0$.

\emph{(M2), vertical edges, $(\lambda,\lambda')=(P_{a,b},P_{a,b+1})$, rounding down.} Grid $Y$: $\xi=P_{a,b}+\kappa_j+\frac12[a+b\text{ odd}]$ and
$\xi'=P_{a,b+1}+\kappa_j+\frac12[a+b\text{ even}]$; the shifts cancel the lowering, and both are $\varsigma(q)+\kappa_j$ on the stem,
$\kappa_l+\kappa_j+[t]$ on the blocks of the first kind and $\kappa_j-\kappa_l+[t]$ on the blocks $l\le b$ of the second kind, while $\xi'$ has in
addition $[t]$ on the new block $l=j$. Grid $\cOtY$: the same with $\tilde\varsigma(q)+\frac12$ on the stem, $[t+1]$, $[t-1]$ on the two kinds of blocks,
and the new block $[t-1]$ (here $t'=t-1$).

\emph{(M2), horizontal edges, $(\lambda,\lambda')=(-P_{a,b},-P_{a+1,b})$.} Grid $Y$, rounding up: $\xi=-P_{a,b}+\kappa_j-\frac12[a+b\text{ odd}]$ and
$\xi'=-P_{a+1,b}+\kappa_j-\frac12[a+b\text{ even}]$; again the shifts cancel the (negated) lowering, and, as $-[t]=[t]$, both are
$\kappa_j-\varsigma(q)$ on the stem, $\kappa_j-\kappa_l+[t]$ on the blocks $l\le a$ of the first kind and $\kappa_j+\kappa_l+[t]$ on the blocks of the
second kind, while $\xi'$ has in addition $[t]$ on the new block $l=j$. (With the downward rounding the shifts would be $+\frac12[a+b\text{ even}]$ and
$+\frac12[a+b\text{ odd}]$, and $\xi'$, $\xi$ would differ by $\pm1$ on every old entry: (M2) fails.) Grid $\cOtY$: the same with
$\kappa_j-\tilde\varsigma(q)-\frac12$ on the stem, $[t+1]$ on the new block.

\emph{(M3).} By the lists above, a block entry of $\xi$ is an entry of $\kappa_j+\kappa_l+[t\pm1]$ or of $\kappa_j-\kappa_l+[t\pm1]$ with $l<j$; it is
at least $2h-\frac t2>\frac t2$, so it is positive and lies outside $[t']$, and both signs are $+$. Vertical edges: on the stem
$\xi_q=\tilde\varsigma(q)+\kappa_j$ (plus $\frac12$ in grid $\cOtY$) has modulus $\ge h-\frac12$ and is positive iff $\alpha(q)\le j-1=b$, by (ii) of
\cref{p6:ch:rem:VI50}; and the sign of $q$ changes iff $\alpha(q)\ge b+1$. Horizontal edges: the signs depend only on $b$, so every sign is kept, and
$\xi_q=\kappa_j-\tilde\varsigma(q)$ (minus $\frac12$ in grid $\cOtY$) is positive: $\kappa_j-\tilde\varsigma(q)\ge\kappa_j-\frac k2+1\ge3h-\frac k2\ge h$ for
small $q$, and $=\kappa_j+\kappa_\ell-h\ge3h$ for large $q$. In both cases $|\xi_q|\ge h-\frac12>\frac{t+1}2$, so $\xi_q\notin[t']$.

\emph{(M1) and the gap of \xlab{p3:prop:thetagen}.} The blocks and the small stem coordinates ($\alpha(q)=0$) have the sign $+$; so two entries of
opposite signs are either two stem entries, one of them large, which differ by at least $2h$ by (i) of \cref{p6:ch:rem:VI50}, or a large stem entry
$\tilde\varsigma(q)=h-\kappa_\ell$ (shifted by at most $\frac12$) and a block entry $\pm\kappa_l+[t\pm1]$ (shifted by at most $\frac12$), at distance at
least $|\kappa_l+\kappa_\ell-h|-\frac t2-1$ or $|(2(\ell-l)-1)h|-\frac t2-1$, both $\ge h-\frac t2-1$. The same holds for $-P$. All ranks are
$\le r+1+2mt\le2n_m$, so $n+n'\le4n_m$; by Part~III's \xlab{p3:lem:gapcheckY} with $N=2n_m$, $500N^3+10N^5+r^8\le2r^8$, hence
$500(n+n')^3+nn'\le4000N^3+N^2\le10N^5\le r^8-500N^3\le h-\frac t2-1$ (as $N^2\ge400$). This is (M1) and the gap of \xlab{p3:prop:thetagen}.
\end{proof}

For the column $a=0$ of grid $Y$, (i) is Part~III's \xlab{p3:gf:chainM}; for the offset nodes of the triangles the corresponding check is
\cref{p6:gf:ch:lem:params} (grid $Y$) and \cref{p6:gf:tY:lem:params} (grid $\cOtY$).
 
\emph{Squares.} For $0\le a,b<m$ the \emph{square} $(a,b)$ of a grid has corners $(a,b)$, $(a+1,b)$, $(a,b+1)$, $(a+1,b+1)$.
A form at $(a,b+1)$ can be carried to $(a+1,b)$ in two ways: through the small corner $(a,b)$ (transposed lift, then lift) or
through the large corner $(a+1,b+1)$ (lift, then transposed lift). The ranks satisfy $\rk(a+1,b+1)-\rk(a,b)=2t$ and
$\rk(a,b+1)+\rk(a+1,b)=\rk(a,b)+\rk(a+1,b+1)$ in both grids.

\begin{definition}[the ratio of a square]\label{p6:red:def:ratio}
For $0\le a,b<m$ let $p_{a,b,s}=(\mu^0_{a+1}\mu^0_{b+1},s)$ ($1\le s\le t$) and
\[
\cOT_{a,b}(\vartheta)=\prod_{s=1}^{t}\rho_{p_{a,b,s}}\bigl(\vartheta^{b+1},+1\bigr)
=\prod_{s=1}^{t}\frac{|L^{S\cup Q}(s,(\mu^0_{a+1}\mu^0_{b+1}\vartheta^{b+1})^{-1})|}{|L^{S}(s,(\mu^0_{a+1}\mu^0_{b+1})^{-1})|}.
\]
\end{definition}
\begin{lemma}[\NumberTag{AUT}\,\NumberTag{AN}\enspace non-vanishing at $s=1$]\label{p6:red:lem:Lone}
Let $\nu$ be an automorphic character of $U(1)$ (Part~III, \xlab{p3:sec:theta}) whose weight $\mathrm w$ is not identically zero, let
$\tilde\nu(x)=\nu(x/\bar x)$ on $\bbA_E^\times/E^\times$, and let $T$ be a finite set of finite places of $E$. Then the partial Hecke $L$-function
$L^T(s,\nu)=\prod_{w\notin T,\ \tilde\nu\text{ unramified at }w}(1-\tilde\nu(\varpi_w)q_w^{-s})^{-1}$ (Euler product for $\Re s>1$; the finitely
many places where $\tilde\nu$ is ramified contribute no factor) extends holomorphically to a neighbourhood of $s=1$, and $L^T(1,\nu)\ne0$. In
particular this holds for $\nu=(\mu^0_{a+1}\mu^0_{b+1})^{-1}$ (weight $\kappa_{a+1}+\kappa_{b+1}\ge2$), for $\nu^{-1}$ and $(\nu\vartheta^{\pm1})^{-1}$
with $(\nu,z)$ a pair (\cref{p6:def:pairs}: weight $\pm c$ with $c(\tau)\ge z\ge1$; tame $\vartheta$ have weight $0$), and with $T$ any of the sets
$S\cup\bar S$, $S\cup Q\cup\overline{S\cup Q}$ of this Part.
\end{lemma}

\noindent\emph{What the source gives, and what is added.} Neukirch proves $L(\chi,1)\ne0$ for non-trivial characters $\chi$ of a ray class group
$J^{\mathfrak m}/P^{\mathfrak m}$ \cite[Ch.~VII, Lemma~(13.3), p.~544]{Neukirch1999}, i.e.\ for characters of \emph{finite order}; it does not apply
here, because $\tilde\nu$ has a non-trivial component at infinity and therefore infinite order. We extend the statement to these characters by
the classical argument of de la Vall\'ee Poussin and Mertens for $\zeta(1+it)\ne0$ (the inequality $3+4\cos\theta+\cos2\theta\ge0$),
using only the following items of \cite[Ch.~VII]{Neukirch1999}, each checked on the page: Hecke characters
are continuous characters $\mathbb I_E\to S^1$ trivial on $E^\times$, and each has a module of definition (Definition~(6.11), p.~480, and
p.~481); via $c\colon J^{\mathfrak m}\to C(\mathfrak m)$, which sends a prime $\mathfrak p\nmid\mathfrak m$ to the class of the idele with a
uniformiser at $\mathfrak p$ and $1$ elsewhere, they correspond bijectively to Gr\"o\ss encharaktere mod~$\mathfrak m$ (p.~481 and Corollary~(6.14),
p.~483); a character of $(E\otimes_\Q\R)^\times$ is $x\mapsto N(x^{\mathrm p}|x|^{-\mathrm p+iq})$ with $\mathrm p$ admissible and $q$ real, and
$\mathrm p=0$ exactly when it is trivial on the elements of absolute value one (Proposition~(6.7) and its proof, pp.~476--477); for a character $\chi\colon
J^{\mathfrak m}\to S^1$ the Euler product converges absolutely for $\Re s\ge1+\delta$ and $\log$ of the product is
$\sum_{\mathfrak p}\sum_{n\ge1}\chi(\mathfrak p)^n/(n\,\mathfrak N(\mathfrak p)^{ns})$ (Proposition~(8.1) and its proof, p.~494); for a primitive
Gr\"o\ss encharakter with $\mathrm p\ne0$ the completed function $\Lambda(\chi,s)=(|d_E|\mathfrak N(\mathfrak m))^{s/2}L_\infty(\chi,s)L(\chi,s)$ is
holomorphic on $\C$, and an imprimitive character differs from its primitive one by finitely many Euler factors (Theorem~(8.5), p.~502, with the
paragraph before it, and Corollary~(8.6), p.~503); $L_\infty(\chi,s)=L_X(s+\mathrm p-iq)$ (p.~497) is, for a field without real places, a
product of factors $2(2\pi)^{-\sigma_{\mathfrak p}}\Gamma(\sigma_{\mathfrak p})$ with $\sigma_{\mathfrak p}=\frac12\mathrm{Tr}(s_{\mathfrak p})$
(\S4, p.~455); and $\zeta_E$ has a simple pole at $s=1$ (Corollary~(5.11)(ii), p.~467). Hecke proved $L(1,\chi)\ne0$ for all non-trivial Gr\"o\ss encharaktere (E.~Hecke, \emph{Eine neue Art von Zetafunktionen und ihre Beziehungen zur Verteilung der
Primzahlen}); the special case proved here is what this Part uses.

\begin{proof}
\emph{The character and its square.} $\nu$ takes values in $S^1$ ($U(1)(E^+)\backslash U(1)(\bbA)$ is compact), so $\chi:=\tilde\nu$ is a Hecke
character in Neukirch's sense, and so is $\chi^2$. At the complex place of $E$ given by $\tau\in\Phi$, $\chi_\tau(z)=(z/\bar z)^{\mathrm w(\tau)}
=(z/|z|)^{2\mathrm w(\tau)}$ (Part~III, \xlab{p3:sec:theta}: $\nu$ is $u\mapsto u^{\mathrm w(\tau)}$ on $U(1)(E^+_\tau)$); this is trivial on
$\R_{>0}$ and, at a $\tau$ with $\mathrm w(\tau)\ne0$, non-trivial on the circle, and so is $(\chi^2)_\tau=(z/|z|)^{4\mathrm w(\tau)}$. Hence, in
Neukirch's notation, the infinity characters of the Gr\"o\ss encharaktere attached to $\chi$ and to $\chi^2$ have $\mathrm p\ne0$ (the
infinity character of the Gr\"o\ss encharakter is $b\mapsto\chi(b^{-1})=\chi(b)^{-1}$ on $(E\otimes\R)^\times$, by the map $\psi$ of the proof of
Proposition~(6.13), p.~482, so it has the same restriction to the circle up to inversion); in particular $\chi^2\ne1$.

\emph{Holomorphy at $1$.} Fix a module of definition $\mathfrak m$ for $\chi$ (it serves for $\chi^2$ too), and let $T'$ be $T$ together with
the primes dividing $\mathfrak m$. For $\eta\in\{1,\chi,\chi^2\}$ let $L^{T'}(s,\eta)=\prod_{\mathfrak p\notin T'}(1-\eta(\mathfrak p)\mathfrak
N\mathfrak p^{-s})^{-1}$, $\Re s>1$, where $\eta(\mathfrak p)$ is the value of $\eta$ at a uniformiser (independent of the choice since
$\mathfrak p\nmid\mathfrak m$), i.e.\ the value of the Gr\"o\ss encharakter $\eta\circ c$ at $\mathfrak p$. Each differs from the $L$-series of
the corresponding primitive Gr\"o\ss encharakter by finitely many factors $1-\eta(\mathfrak p)\mathfrak N\mathfrak p^{-s}$, which are entire and,
since $|\eta(\mathfrak p)|=1$, non-zero for $\Re s>0$. For $\eta=\chi,\chi^2$ the completed function is entire ($\mathrm p\ne0$), and
$L_\infty(\eta,s)$ is holomorphic and non-zero near $s=1$: each factor is $2(2\pi)^{-\sigma}\Gamma(\sigma)$ with $\Re\sigma=1+\frac12(\mathrm
p_\tau+\mathrm p_{\bar\tau})\ge1$ at $s=1$ (admissible $\mathrm p$ has entries $\ge0$), and $\Gamma$ has neither zeros nor poles there. Hence
$L^{T'}(s,\chi)$ and $L^{T'}(s,\chi^2)$ are holomorphic near $s=1$. And $\zeta_E^{T'}(s)=L^{T'}(s,1)=\zeta_E(s)\prod_{\mathfrak p\in T'}(1-\mathfrak
N\mathfrak p^{-s})$ has a simple pole at $s=1$, the finitely many factors being non-zero there. Finally $L^T(s,\nu)=L^{T'}(s,\chi)\prod_{\mathfrak
p\in T'\setminus T,\ \chi\text{ unram.}}(1-\chi(\mathfrak p)\mathfrak N\mathfrak p^{-s})^{-1}$, a finite product of factors holomorphic and
non-zero near $s=1$; so $L^T(s,\nu)$ is holomorphic near $1$ and $L^T(1,\nu)\ne0$ iff $L^{T'}(1,\chi)\ne0$.

\emph{The inequality.} For real $\sigma>1$, by the logarithms of the Euler products (Proposition~(8.1) and its proof),
\[
\log\bigl|\zeta_E^{T'}(\sigma)^3L^{T'}(\sigma,\chi)^4L^{T'}(\sigma,\chi^2)\bigr|
=\sum_{\mathfrak p\notin T'}\sum_{n\ge1}\frac{3+4\cos(n\theta_{\mathfrak p})+\cos(2n\theta_{\mathfrak p})}{n\,\mathfrak N\mathfrak p^{n\sigma}}\ \ge\ 0,
\]
where $\chi(\mathfrak p)=e^{i\theta_{\mathfrak p}}$, $\chi^2(\mathfrak p)^n=e^{2in\theta_{\mathfrak p}}$, and $3+4\cos\phi+\cos2\phi=2(1+\cos\phi)^2\ge0$. So the
product has modulus $\ge1$ for every $\sigma>1$.

\emph{Conclusion.} Suppose $L^{T'}(1,\chi)=0$. By holomorphy there are $C,\varepsilon>0$ with $|L^{T'}(\sigma,\chi)|\le C(\sigma-1)$,
$|L^{T'}(\sigma,\chi^2)|\le C$ and $|\zeta_E^{T'}(\sigma)|\le C(\sigma-1)^{-1}$ for $1<\sigma<1+\varepsilon$. Then the product above is at most
$C^8(\sigma-1)$, which is $<1$ for $\sigma$ close to $1$: a contradiction. Hence $L^{T'}(1,\chi)\ne0$, and $L^T(1,\nu)\ne0$. For the listed
characters the weight is non-zero at every $\tau$ (respectively $\kappa_{a+1}(\tau)+\kappa_{b+1}(\tau)\ge2$ and $\pm c(\tau)$ with $c(\tau)\ge1$;
a tame twist does not change the weight, Part~III, \xlab{p3:sec:theta}).
\end{proof}
 
\begin{lemma}[\NumberTag{ALG}]\label{p6:red:lem:pairs}
Each $p_{a,b,s}$ is a ramified pair (\cref{p6:def:pairs}), and $\cOT_{a,b}(1)=1$.
\end{lemma}
\begin{proof}
$\mu^0_{a+1}\mu^0_{b+1}$ has weight $-(\kappa_{a+1}+\kappa_{b+1})$ and tame part $\omega^{a+b+2}$ (Part~III, \xlab{p3:sec:theta}). Since
$\kappa_j(\tau)\ge\kappa(\tau)\ge1$ and $t\le\kappa_j(\tau)$ (the gap $\Delta=2r^8$ exceeds $t=5r$), $s\le t\le c(\tau):=\kappa_{a+1}(\tau)+
\kappa_{b+1}(\tau)$; and $\kappa_j(\tau)=\kappa(\tau)+(2j+1)r^8\le b+(4m+1)r^8\le2b$ for $j\le2m$ (\xlab{p3:lem:mu0}; $\kappa\le b$ and $r^{9}\le b$ by
\xlab{lem:data-basic}(a),(g)), so $c(\tau)\le4b$.
At a chosen place $w$, $\omega_w$ has order $q_2$, and $0<a+b+2\le2m<q_2$ (as $q_2\ge q_1\ge2^s=m^{22}$, Part~II, \xlab{subsec:field} and (R1)), so $\omega_w^{a+b+2}\ne1$; at other places the tame part is trivial. Hence the pair is ramified. At
$\vartheta=1$, $Q=\emptyset$ and each factor is $1$, provided the denominators $L^S(s,(\mu^0_{a+1}\mu^0_{b+1})^{-1})$, $1\le s\le t$, are non-zero.
Here $L^S(s,\chi)$ is the partial Hecke $L$-function of the unitary Hecke character $x\mapsto\chi(x/\bar x)$ of $E$ (unitary because $U(1)(E^+)\backslash
U(1)(\bbA)$ is compact), given by its Euler product for $\Re s>1$ and, at $s=1$, by the value of its continuation (equivalently, the limit as
$s\downarrow1$); this character is non-trivial, its tame part being non-trivial at the chosen places. For $s\ge2$ the Euler product converges absolutely
and is non-zero. For $s=1$, $L^S(1,\chi)\ne0$ is \cref{p6:red:lem:Lone} with $\nu=\chi$ and $T=S\cup\bar S$: the weight
$\kappa_{a+1}+\kappa_{b+1}$ of $\chi$ is non-zero.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the squares satisfy the conditions of the exchange identity]\label{p6:red:lem:squarecond}
For $0\le a,b<m$ and either grid, the square $(a,b)$ satisfies the rank and sign conditions of \cref{p6:thm:exchange} with
$W=(a,b+1)\oplus(a+1,b)$, $\cV=(a+1,b+1)$, $\cV'=(a,b)$, $e=t$, and the character $\nu=(\mu^0_{a+1}\mu^0_{b+1}\vartheta^{n})^{-1}$
with $n=b+1$ in grid $Y$ and $n=a+1$ in grid $\cOtY$, of weight $\mu=\kappa_{a+1}+\kappa_{b+1}$.
\end{lemma}
\begin{proof}
Ranks: $\rk\cV-\rk\cV'=2t$ and $\rk W=\rk\cV+\rk\cV'$ by (a) of \cref{p6:red:con:grids}. Signs: the negative index of a node
depends only on $b$, so $q_W=q_b+q_{b+1}=q_{\cV}+q_{\cV'}$. Moreover $q_b\le m/2$ at every real place: in grid $Y$,
$q_b=\lfloor(m-b)/2\rfloor$, the negative index of $Y_b$ (Part~III, \xlab{p3:lem:signature}: $Y_0$ has signature $(r-m/2,m/2)$, $Y_j$ has
$\lfloor(m-j)/2\rfloor$ negative signs); in grid $\cOtY$ the base has one more far index, with sign $(-1)^{m-b}$ by the rule
``$-1$ iff the offset $a>b$ and $a+b$ is odd'', so $q_b=\lfloor(m-b+1)/2\rfloor\le m/2$ as $m$ is
even ($\cOtY^0_0=Y_0\oplus\langle1\rangle$ has $m/2$); the added blocks are positive. Hence $q_W\le m$. The inequalities $\rk W\ge2q_W+2$ and $\rk W\le2\mu(\tau)+2q_W$
follow from $\rk W\le2r+4mt$, $q_W\le m$ and $\mu(\tau)\ge2\kappa(\tau)\ge2a/x_1$ with the scale conditions. Characters: the horizontal sides carry
the family $\mathsf a(p)=\mu^0_{a+1}\vartheta^{[\cOtY]}\upsilon^{\mathrm R_h(p/2)}$ and the vertical sides $\mathsf b(q)=\mu^0_{b+1}\vartheta^{[Y]}\upsilon^{\mathrm R_v(q/2)}$
(``Edges and characters'': $\vartheta^{[Y]}=\vartheta^{b+1}$ in grid $Y$ and $1$ in grid $\cOtY$, $\vartheta^{[\cOtY]}=\vartheta^{a+1}$ in grid $\cOtY$ and $1$ in grid $Y$;
$\mathrm R_h=\lceil\cdot\rceil$, $\mathrm R_v=\lfloor\cdot\rfloor$; in grid $\cOtY$, where all ranks are even, these give the characters of ``Edges and characters'' at every rank
that occurs, and we use them as functions of an arbitrary rank so that the identity below holds for all $p+q=n_W$). For $p+q=n_W:=\rk W$, which is even, $\lceil p/2\rceil+\lfloor q/2\rfloor=n_W/2$ (in grid $\cOtY$ all ranks are
even), so $\mathsf a(p)\mathsf b(q)=\nu^{-1}\upsilon^{n_W/2}$, the character identity of \cref{p6:ex:thm:onesquare}. The weight of $\nu$ is
$\kappa_{a+1}+\kappa_{b+1}$, as $\mu^0_j$ has weight $-\kappa_j$ and $\vartheta$ weight $0$.
\end{proof}

\subsection{Paths, path data and grid periods}\label{p6:red:ss:paths}
\begin{definition}[two-grid paths]\label{p6:red:def:paths}
A \emph{half} in a grid, ending at $l$, is a lattice path from $(0,m)$ to $(l,l)$ by steps \emph{right} $(a,b)\to(a+1,b)$
and \emph{down} $(a,b+1)\to(a,b)$; it stays in $\{a\le l\le b\}$. A \emph{two-grid path} $\Gamma$ consists of $l=l(\Gamma)$ and
one half in each grid ending at $l$. The \emph{first path} has $l=0$ and both halves equal to the column $a=0$; the
\emph{last path} has $l=m$ and both halves equal to the row $b=m$. A \emph{turn} at a square $(a,b)$, $a<b$, of one grid
replaces, in the half of that grid, the two steps $(a,b+1)\to(a,b)\to(a+1,b)$ by $(a,b+1)\to(a+1,b+1)\to(a+1,b)$. A
\emph{turn at the diagonal square $(l,l)$} applies to a two-grid path both of whose halves end with the step
$(l,l+1)\to(l,l)$, and replaces this step, in both halves, by $(l,l+1)\to(l+1,l+1)$.
\end{definition}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace $m^2$ turns]\label{p6:red:lem:turns}
There is a sequence of two-grid paths $\Gamma_0,\dots,\Gamma_{m^2}$, from the first path to the last, each obtained from the
previous one by a turn, such that each of the $m^2$ squares, namely $(a,b)$ with $a<b$ in each grid and $(l,l)$ on the diagonal,
is used exactly once.
\end{lemma}
\begin{proof}
For $0\le l\le m$ let $H_l$ be the half that goes right along $b=m$ from $(0,m)$ to $(l,m)$ and then down the column $a=l$ to
$(l,l)$, and $\Gamma^{(l)}$ the two-grid path with both halves $H_l$. Then $\Gamma^{(0)}$ is the first path and $\Gamma^{(m)}$ the
last. From $\Gamma^{(l)}$, $l<m$: first turn at the diagonal square $(l,l)$ (both halves end with $(l,l+1)\to(l,l)$); the halves
become $(0,m)\to\dots\to(l,m)\to\dots\to(l,l+1)\to(l+1,l+1)$. Then, for $b=l+1,\dots,m-1$ in this order and in each grid,
turn at the square $(l,b)$: before this turn the half contains $(l,b+1)\to(l,b)\to(l+1,b)$, afterwards
$(l,b+1)\to(l+1,b+1)\to(l+1,b)$; after the last one the half is $H_{l+1}$. Stage $l$ uses the squares $(l,l)$ and $(l,b)$,
$l<b<m$, in both grids, $1+2(m-1-l)$ turns; every square is used once, and $\sum_{l<m}(2m-2l-1)=m^2$.
\end{proof}

For a two-grid path $\Gamma$ let $\mathrm{Ed}(\Gamma)$ be the set of its edges (in both grids), and a \emph{tuple} $S$ a choice
of a matrix $S_e$ over $\cOR_\vartheta$ of the right size for each $e\in\mathrm{Ed}(\Gamma)$. For a conjugate form $y'$ on $Y_m$
(of the parameter of $Y_m$, conjugated) and a form $\varphi$ on $\cOtY^m_0$, let $F^Y_S(y')$, $F^{\cOtY}_S(\varphi)$ be their
images at $(l,l)$ under the moves along the two halves: a right step is the lift by $S_e$, a down step the transposed lift
by $S_e$. (In grid $Y$ conjugate forms move; equivalently the half is read backwards with forms.)

\begin{definition}[grid period]\label{p6:red:def:gridperiod}
For $\Gamma$ with $l=l(\Gamma)$, a function $\Psi$ of tuples, a real point $g\in U(\cOtY^l_l)(E^+\otimes\R)$ and a triple
$x=(\vartheta,y',\varphi)$:
\[
\cOP_\Gamma(\Psi;x;g)=\sum_S\Psi(S)\int_{[U(Y^l_l)]}F^Y_S(y')(h)\;F^{\cOtY}_S(\varphi)\bigl(\iota_\vartheta(h)\,g\bigr)\,dh,\qquad
\iota_\vartheta(h)=\operatorname{diag}(h,u_\vartheta^{\,l}),
\]
using the embedding of (d) of \cref{p6:red:con:grids}. The integrals converge absolutely: the forms are rapidly
decreasing (Part~III, (F-cusp)).
\end{definition}

\begin{definition}[path data, proportionality, transfer]\label{p6:red:def:pathdata}
\begin{enumerate}[label=(\alph*)]
\item A family $g=(g_p)$ of invertible matrices over $\cOR_\vartheta$, one at each node $p$, is \emph{admissible} if $g_p=1$ at
the start node $(0,m)$ of grid $Y$, $g_p\equiv1\bmod\cOb$ at the start node $(0,m)$ of grid $\cOtY$, and $g_{(l,l)}^{\cOtY}=
\operatorname{diag}(g_{(l,l)}^Y,1)$ for all $l$. It acts on tuples by $S_e\mapsto g_q^{-1}S_eg_p$ for $e\colon p\to q$, with the
factor $\chi_\Gamma(g)=\prod_{e\colon p\to q}\chi_e(\det g_q/\det g_p)$, $\chi_e$ the residue character of $e$.
\item $\Psi$ is a \emph{path datum on $\Gamma$ with bound $N$} if it depends only on $(S_e)_{e\in\mathrm{Ed}(\Gamma)}$,
$\chi_\Gamma(g)\Psi(g\cdot S)=\Psi(S)$ for admissible $g$, $\Psi(S)=0$ unless the matrices on the twisted edges have left
inverses over $\cOR_\vartheta$, and every value of $\Psi$ is a sum of at most $N$ roots of unity.
\item A family $\Psi=(\Psi_\vartheta)_{\vartheta\in\Tm}$ is \emph{proportional} to a function $\Xi$ of triples on $\Gamma$,
$\Psi\propto_\Gamma\Xi$, if for every $g$ there is $\beta(g)\in\C$ with $\cOP_\Gamma(\Psi_\vartheta;x;g)=\beta(g)\Xi(x)$ for all
$x=(\vartheta,y',\varphi)$ with $y'$ right invariant under $K(\cOm(\vartheta))$ and $\varphi\in\cA(\cOtY^m_0,K(\cOb))$ (this is the domain of triples
used throughout; \cref{p6:red:prop:first} holds for all $y'$).
\item Let $k\colon\Tm\to\N$ and $c\colon\Tm\to\C^\times$. A pair $(\Gamma',\Gamma)$ \emph{transfers periods} with factor $k$ and
constant $c$ if for every family $\Psi'$ of path data on $\Gamma'$ with bounds $N(\vartheta)$ there is a family $\Psi$ of path
data on $\Gamma$ with bounds $k(\vartheta)N(\vartheta)$ such that, for every $\Xi$, $\Psi\propto_\Gamma\Xi$ implies
$\Psi'\propto_{\Gamma'}\Xi/c$, where $(\Xi/c)(\vartheta,y',\varphi)=\Xi(\vartheta,y',\varphi)/c(\vartheta)$.
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{AUT}]\label{p6:red:lem:transfercompose}
If $(\Gamma_1,\Gamma_2)$ transfers periods with $(k,c)$ and $(\Gamma_2,\Gamma_3)$ with $(k',c')$, then $(\Gamma_1,\Gamma_3)$
transfers periods with $(kk',cc')$.
\end{lemma}
\begin{proof}
Given $\Psi_1$ with bounds $N$, take $\Psi_2$ with bounds $kN$, then $\Psi_3$ with bounds $k'kN$. If $\Psi_3\propto\Xi$ then
$\Psi_2\propto\Xi/c'$, hence $\Psi_1\propto(\Xi/c')/c=\Xi/(cc')$.
\end{proof}

\subsection{Step 1 and Step 2: rows are reached; the first path}\label{p6:red:ss:first}
Let $\Theta_\vartheta$ also denote the twisted chain on all forms of type $\varsigma$ and level $K(\pi_M)$ on $Y_0$ (the same
formula as on $V$; Part~III, \xlab{p3:sec:theta}), and $\Theta^\flat$ the composite of the $m$ transposed lifts down the first column of grid
$\cOtY$, from $\cOtY^m_0$ to $\cOtY^0_0$, with the point data (indicator of the inclusion modulo $\cOb$), each weighted by the
index of the level $K(\cOb)$ at its target. $\Theta^\flat$ does not depend on $\vartheta$. Write $\cA(\cdot,K)$ for forms of the
node type and level $K$, and $\cA_\varsigma(Y_0)$ for the forms of type $\varsigma$ and level $K(\pi_M)$ on $Y_0$.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace adjointness along a column]\label{p6:red:lem:adjoint}
Let $\Theta^\sharp_\vartheta$ be the composite of the transposed twisted lifts down the first column of grid $Y$, with the point
data modulo $\cOm_0(\vartheta)$, weighted as in Part~III. For a conjugate form $y'$ on $Y_m$ and $u\in\cA_\varsigma(Y_0)$,
$\int_{[U(Y_m)]}y'\,\Theta_\vartheta u=\int_{[U(Y_0)]}(\Theta^\sharp_\vartheta y')\,u$, and $\Theta^\sharp_\vartheta y'$ has level
$K(\cOm_0(\vartheta))$. The same holds for the untwisted chain of grid $\cOtY$ and $\Theta^\flat$, with level $K(\cOb)$.
\end{lemma}
\begin{proof}
For one edge both sides are the integral over $[U(S)]\times[U(T)]$ of $y'(h)\theta(g,h)u(g)$, which converges absolutely
(rapid decrease of cusp forms, moderate growth of the theta kernel); Fubini gives the identity, and the weights are chosen
equal on both sides. The level statement holds because the point datum modulo $\cOm_0$ is fixed by the integral points
congruent to $1$ modulo $\cOm_0$ in both variables, the edge character being trivial on their determinants (its conductor
divides $\cOm_0$). Induct along the column.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace $\Theta^\flat$ is onto level $\cOb$]\label{p6:red:lem:flatonto}
$\Theta^\flat$ maps $\cA(\cOtY^m_0,K(\cOb))$ onto $\cA(\cOtY^0_0,K(\cOb))$.
\end{lemma}
\providecommand{\chX}{\mathfrak X}
\providecommand{\chF}{\mathcal F}
\begin{proof}
Write $\cA_0=\cA(\cOtY^0_0,K(\cOb))$ and $\cA_m=\cA(\cOtY^m_0,K(\cOb))$ (forms of the node type, \cref{p6:red:con:grids}(e): on $\cOtY^b_a$ the forms
have the parameter $-P$), and let $C\colon\widetilde\chX\to\widetilde\chF(0,m)$ be the weighted chain of the first column of grid $\cOtY$ of
\cref{p6:ch:prop:tildetriangle}: the untwisted lifts $\cOtY^i_0\to\cOtY^{i+1}_0$ with the point datum modulo $\cOb$ at the chosen places and the
vacuum elsewhere, the $i$-th weighted by $\widetilde w_i=[K_0:K(\cOb)]$ in the rank of $\cOtY^i_0$. Here $\widetilde\chX$ is the space of forms of the
parameter $P$ of $\cOtY^0_0$ and level $K(\cOb)$.

\emph{(1) The image.} By \cref{p6:red:lem:adjoint} (its last sentence, for grid $\cOtY$), $\Theta^\flat$ maps $\cA_m$ into forms of level $K(\cOb)$ on
$\cOtY^0_0$; they are of the node type because each transposed lift maps forms of the node type to forms of the node type (Part~III,
\xlab{p3:prop:thetagen}, as in \cref{p6:red:ss:grids}, ``Moves''). So $\Theta^\flat(\cA_m)\subset\cA_0$.

\emph{(2) Conjugation.} Complex conjugation maps $\cA_0$ bijectively onto $\widetilde\chX$ and $\widetilde\chF(0,m)$ onto $\cA_m$: it preserves right invariance
under $K(\cOb)$ and left invariance under the rational points, and it carries a form $F=F*e_\lambda$ of type $e_\lambda$ to $\bar F=\bar F*\overline{e_\lambda}$, and $\overline{e_\lambda(x)}=e_\lambda(x^{-1})$ is the type kernel of the
contragredient discrete series, i.e.\ of the parameter $-\lambda$: $\overline{e_\lambda}=d_\lambda c_\lambda=d_{-\lambda}\overline{c_{-\lambda}}=e_{-\lambda}$ by
Part~III, \xlab{p3:prop:dsanalytic}(e) ($c_{-l}=\overline{c_l}$) and $d_{-\lambda}=d_\lambda$ (the formal degree is $(\int|c|^2)^{-1}$ and $|c_{-l}|=|c_l|$) (Part~III, \xlab{p3:def:typeform}; this is the convention by which
\cref{p6:red:con:grids}(e) gives forms and conjugate forms the parameters $-P$ and $P$). The nodes of $\widetilde\chF(0,i)$ carry the parameters $P$ of
the nodes $\cOtY^i_0$ (\cref{p6:ch:prop:tildetriangle}).

\emph{(3) Adjointness.} The weights of $\Theta^\flat$ (the index of $K(\cOb)$ at the target of each transposed lift, i.e.\ at $\cOtY^i_0$ for the step
$\cOtY^{i+1}_0\to\cOtY^i_0$) are the weights $\widetilde w_i$ of $C$, and the data are the same point data. So \cref{p6:red:lem:adjoint} gives, for
$F\in\cA_m$ and $u\in\widetilde\chX$,
\[
\int_{[U(\cOtY^m_0)]}F\cdot C(u)=\int_{[U(\cOtY^0_0)]}(\Theta^\flat F)\cdot u .
\]

\emph{(4) Conclusion.} $\cA_0$ is finite dimensional (\xlab{p3:prop:typeiscusp}), so it suffices to show that $z\in\cA_0$ orthogonal to
$\Theta^\flat(\cA_m)$ vanishes. Put $u=\bar z\in\widetilde\chX$ and $U=C(u)\in\widetilde\chF(0,m)$; then $\bar U\in\cA_m$ by (2). By (3) with $F=\bar U$,
\[
\|U\|^2=\int\bar U\,U=\int(\Theta^\flat\bar U)\,\bar z=\langle z,\Theta^\flat\bar U\rangle=0 ,
\]
the inner product being conjugate-linear in the first variable. So $C(\bar z)=0$, and $\bar z=0$ by the injectivity of $C$ on $\widetilde\chX$
(\cref{p6:ch:prop:tildetriangle}, from \cref{p6:ch:lem:triangle}(a), which uses only (Tr1) and (Tr3)). Hence $z=0$.

\emph{Dependencies, exactly.} This proof uses: \cref{p6:ch:prop:tildetriangle} (proved in \cref{p6:gf:tY:ss}, with the kernel convention there), which rests on
\cref{p6:gf:ch:lem:transport} (first descent; proved, Part~VI), the one-square theorem with \cref{p6:ex:cor:operator},
\cref{p6:ex:cor:forms}(ii) and \cref{p6:ex:rem:tildeY}(2) (\cref{p6:sec:exchange}, no box; it inherits the base items listed in
\cref{p6:ch:rem:injectivity}, see \cref{p6:rem:inherits}(4)), the edge property (no box; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2)), Part~III's \xlab{p3:lem:doubling}(a) and \xlab{p3:lem:adjoint} (proved), and,
through \cref{p6:ch:thm:rallis}, Part~III's \xlab{p3:lem:doubling}(b) and \xlab{p3:gf:lem:splitplace} (proved); \cref{p6:red:lem:adjoint}
for grid $\cOtY$, whose absolute convergence needs the forms in $\widetilde\chX$ to be rapidly decreasing and the moderate growth of the theta kernel,
Part~III, \xlab{p3:lem:moderate} (proved), and the finite dimensionality of $\cA_0$: both are Part~III's \xlab{p3:prop:typeiscusp}, which applies
because the parameter of $\cOtY^0_0$ has the large gap for its signs (Part~III, \xlab{p3:lem:steepexist}(b); see the paragraph on cuspidality on
$\widetilde Y^0_0$ in the proof of \cref{p6:ch:prop:tildetriangle}), whose rapid decay and finite dimension are proved there (\xlab{p3:gf:siegel:decay},
\xlab{p3:gf:siegel:fin}); and the type statement \xlab{p3:prop:thetagen} for the transposed lifts of the first column (with \xlab{p3:lem:localthetagen}, as in
\cref{p6:red:ss:grids}; the lifts need \xlab{p3:lem:moderate} for convergence as well). Nothing else is
used; in particular no cost condition on the constants of (Tr1) and no Rallis operator.
\end{proof}
This lemma is load-bearing: \cref{p6:red:lem:flatonto} $\Rightarrow$ \cref{p6:red:prop:reached} ($\cOres$ onto) $\Rightarrow$ the auxiliary forms span $V$
(\cref{p6:thm:auxforms}) $\Rightarrow$ \cref{p6:prop:reduction}.
 
\begin{lemma}[\NumberTag{AUT}\enspace the restriction map]\label{p6:red:lem:restriction}
Let $g_0$ be a real point of $U(\cOtY^0_0)$. There is a linear map $\cOres_{g_0}\colon\cA(\cOtY^m_0,K(\cOb))\to\cA_\varsigma(Y_0)$,
independent of $\vartheta$, such that for every $\vartheta\in\Tm$, every form $u$ on $Y_0$ of type $\varsigma$ and level
$K(\cOm_0(\vartheta))$, and every $\varphi$,
\begin{equation}\label{p6:red:eq:restr}
\langle u,\cOres_{g_0}\varphi\rangle=\int_{[U(Y_0)]}\overline{u(h)}\,(\Theta^\flat\varphi)\bigl(\operatorname{diag}(h,1)g_0\bigr)\,dh .
\end{equation}
\end{lemma}
\begin{proof}
Let $f(h)=(\Theta^\flat\varphi)(\operatorname{diag}(h,1)g_0)$ on $U(Y_0)(\bbA)$. It is left invariant under the rational points,
bounded, and right invariant under $K(\cOb)$ of $Y_0$, because $\Theta^\flat\varphi$ has level $K(\cOb)$ on $\cOtY^0_0$ and
$\operatorname{diag}(k,1)\in K(\cOb)$ for $k\in K(\cOb)$. Let $K'=K(\cOm_0(\vartheta))$ and $f^\natural=\int_{K'}f(\cdot\,k)\,dk$ (normalised
Haar measure). At a place of $Q$, $K(\cOb)$ is the full maximal compact subgroup; at a chosen place $w$, $K'_w=K(\pi_M)_w$;
elsewhere both are maximal. Hence $K'K(\cOb)=K(\pi_M)$ (as a product of local groups), and $f^\natural=\int_{K(\pi_M)}f(\cdot\,k)\,dk$,
which does not depend on $\vartheta$. For $u$ of level $K'$, $\langle u,f\rangle=\langle u,f^\natural\rangle$. Let $e_\varsigma$ be the
type kernel of $\varsigma$ (Part~III, \xlab{p3:sec:forms}); since $u$ is of type $\varsigma$, $u=u*e_\varsigma$ (right convolution over the real points), and with
the inner product conjugate-linear in the first variable, $\langle u*e,f\rangle=\langle u,f*e^*\rangle$ where $e^*(g)=\overline{e(g^{-1})}$;
for $e_\varsigma=d_\varsigma\overline{c_\varsigma}$ with $c_\varsigma(g)=\langle v,\pi(g)v\rangle$ one has $c_\varsigma(g^{-1})=\overline{c_\varsigma(g)}$, so
$e_\varsigma^*=e_\varsigma$ and $\langle u,f^\natural\rangle=\langle u,f^\natural*e_\varsigma\rangle$. The function $f^\natural*e_\varsigma$ is bounded, of level $K(\pi_M)$, and of type $\varsigma$, so it
lies in $\cA_\varsigma(Y_0)$; put $\cOres_{g_0}\varphi=f^\natural*e_\varsigma$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace rows are reached]\label{p6:red:prop:reached}
There is a real point $g_0$ of $U(\cOtY^0_0)$ such that every $u\in\cA_\varsigma(Y_0)$ orthogonal to all functions
$h\mapsto\psi(\operatorname{diag}(h,1)g_0)$, $\psi\in\cA(\cOtY^0_0,K(\cOb))$, vanishes. Consequently $\cOres_{g_0}$ is onto
$\cA_\varsigma(Y_0)$.
\end{proposition}
\begin{proof}[Proof of the consequence]
If $u\perp\operatorname{im}\cOres_{g_0}$, then by \eqref{p6:red:eq:restr} (with $\vartheta=1$) and \cref{p6:red:lem:flatonto},
$u$ is orthogonal to all $h\mapsto\psi(\operatorname{diag}(h,1)g_0)$ with $\psi$ of level $K(\cOb)$; so $u=0$.
\end{proof}
The input from the real places is Part~III's large-period lemma in restriction form (\xlab{p3:cor:periodC}) for the two parameters
at the corner, which are steep in the sense of \xlab{p3:def:steep} by Part~III's \xlab{p3:lem:steepexist}: (a) for $l=2\varsigma_\tau$
on $Y_0$, (b) for $\tilde l=2\tilde\varsigma_\tau+\one$ on $\cOtY^0_0=Y_0\oplus\langle1\rangle$, with $B=\kappa_0(\tau)=\kappa(\tau)+h$,
$X$ the first $k-1$ indices and $F$ the remaining ones. The parameter of \cref{p6:red:con:grids}(e) at the node $\cOtY^0_0$ is
$\tilde l$: its far entries are $2(h-\kappa_{i}(\tau))+1$ with $h-\kappa_i=-(\kappa+i\Delta)$ ($\Delta=2h$), which are the entries of
$2\tilde\varsigma_\tau+\one$ (the extra entry $i=m+1$ is $-2(\kappa+(m+1)\Delta)+1$); the forms on $\cOtY^0_0$ have the parameter
$l'=-\tilde l$, as \xlab{p3:cor:periodC} requires.

\begin{proof}[Proof of the first assertion]
(1) We apply Part~III, \xlab{p3:cor:periodC} (large period lemma, restriction form; proved in Part~III), at each
$\tau$ with: $l=2\varsigma_\tau$ on the $n=r$ indices of $Y_0$, $l'=-(2\tilde\varsigma_\tau+\one)$ the parameter of the forms on
$\cOtY^0_0=Y_0\oplus\langle1\rangle$ (this is the parameter of \cref{p6:red:con:grids}(e) at $\cOtY^0_0$: its extra entry is
$-(2(h-\kappa_{m+1})+1)$ and $h-\kappa_{m+1}=-(\kappa+(m+1)\Delta)$, as Part~III requires), $X$ the first $k-1$ indices, $F$ the
other $m$ (even), $B=\kappa_0(\tau)$, excess $A=r^7$, entry bound $L=\lceil20b\rceil$, and $\beta=M^{\lceil x\rceil/2}$. Steepness of $l$
and of $-l'$ is Part~III, \xlab{p3:lem:steepexist}. The four inequalities of the
corollary hold: $\beta\ge b^{10x}$ by (L1), so $\beta\ge10^{12}$ and $\beta\ge2r+1+\lceil20b\rceil$; $(r+1)^4(6B)^{2m+2}\le(12b)^{3m}\le\beta$
since $B\le2b$ and $m\le2\sqrt x$; and $10^{30}((2r+1)^2\log\beta)^3\le10^{30}(9r^2\cdot12x\log b)^3\le r^7$ since $r\ge x^5$ and
$\log b\le x^{1/100}$ (S2). The gap of $l,l'$ is $\Delta=2r^8\ge500(r+1)^3+r^7$, and their entries are $\le4b+1\le L$. The corollary gives
$y_\tau\in U(\cOtY^0_0)(E^+_\tau)$ with $\|y_\tau\|^2\le\beta$ and
$\mathrm{vol}\{g:\|g-1\|\le1\}\le\beta^{20(2r+1)^2}\bigl|\int_{U(Y_0)_\tau}c_l(g)\overline{c_{l'}(y_\tau^{-1}(g\oplus1)y_\tau)}\,dg\bigr|$; these
are the values used in the formal proof. Put $g_0=(y_\tau)_\tau$.
(2) Every $u\in\cA_\varsigma(Y_0)$ orthogonal to all restrictions $h\mapsto\psi(\operatorname{diag}(h,1)g_0)$, $\psi\in\cA(\cOtY^0_0,K(\cOb))$,
vanishes: this is \cref{p6:gf:vanish} below (the deep-level vanishing criterion, with the cusp estimate of Part~III, \xlab{p6:gf:cusp}). In outline: where the
first minimum at a point is small, cuspidality and slow variation of $u$ give $|u|\le S/2$; where it is large, the period of a Poincaré series of
deep level $\cOb$ against $u$ vanishes by orthogonality, its non-identity cosets are indexed by well separated last columns and are small by
packing, and the identity coset, averaged against the type kernel, is $\eta\,\overline{u}$ with $|\eta|$ bounded below by (1).
\end{proof}
\emph{Dependencies of \cref{p6:red:prop:reached}.} Step (1) is Part~III, \xlab{p3:cor:periodC} (restriction form, proved there; its analytic input
\xlab{p3:prop:dsanalytic}(a),(d) rests on Part~III's base item (FJ2) of \xlab{p3:gf:fj}, proved there from Flensted-Jensen's formula, \cref{p6:rem:inherits}(2)), and steepness is \xlab{p3:lem:steepexist}.
Step (2) uses in addition Part~III, \xlab{p3:prop:dsanalytic}(a) (decay; again through (FJ2)), \xlab{p3:gf:near1} (through
\xlab{p3:gf:smooth}, with the infinitesimal character of \xlab{p3:gf:dsparam:facts}(iii)), \xlab{p3:gf:covering}, \xlab{p3:prop:dsfacts}(b),(d),(e) (with the passage from $\mathrm{SU}(p,q)$ to
$U(p,q)$, \xlab{p3:gf:sutou}, proved), \xlab{p3:lem:steepexist}(b) itself (the gap of $l'$ on $\cOtY^0_0$, for \xlab{p3:lem:convform} and \xlab{p3:prop:dsanalytic} there),
\xlab{p3:lem:convform} and \xlab{p3:prop:cuspidal}(i)--(iii) ((iii), finite dimension, through \xlab{p3:lem:convform}; cited there: Wallach, opened, \xlab{p3:gf:wallach:main}; boundedness, rapid decay and finite dimension are proved there without Siegel sets, \xlab{p3:gf:siegel:decay}, \xlab{p3:gf:siegel:fin}, through \xlab{p6:gf:cusp}), \xlab{p3:prop:reduction}(a),(e), \xlab{p3:def:measures}(c), \xlab{p3:lem:shortbasis}, Part~II
(L1), (L2), (R2), \xlab{lem:data-basic}, and the cusp estimate, Part~III, \xlab{p6:gf:cusp} (proved there with \xlab{p6:gf:cusp:frame}, \xlab{p6:gf:cusp:cover}; it uses
\xlab{p3:lem:formcusp} and, through \xlab{p6:gf:cusp:frame}, the adelic Minkowski theorem \xlab{p5:gf:CK:minkowski}, also proved in Part~III). The consequence ($\cOres_{g_0}$ onto) uses \cref{p6:red:lem:flatonto} (Part~VI, proved modulo the inputs listed in its proof).

\subsubsection*{The deep-level vanishing criterion}

Throughout this subsection $V:=Y_0$ (rank $n:=r$), $Z:=\cOtY^0_0=Y_0\oplus\langle1\rangle$ (rank $n+1$), with the frame of $Y_0$ followed by the
new frame vector $e_*$; so the point of $Z$ is $X=\operatorname{diag}(x_V,1)$, $x_V$ the point of $Y_0$, and $J_Z=\operatorname{diag}(J,1)$.
$G=U(V)(\bbA)$, $G_Z=U(Z)(\bbA)$, $\iota(h)=\operatorname{diag}(h,1)$, $\Gamma=\Gamma_V$, $\Gamma_Z$ the rational points (Part~III,
\xlab{p3:prop:reduction}). An element $\gamma=X^{-1}\gamma_0X\in\Gamma_Z$ fixes $e_*$ iff $\gamma_0$ does, i.e.\ iff $\gamma_0$ preserves $e_*^\perp=V$; so
$\{\gamma\in\Gamma_Z:\gamma e_*=e_*\}=\iota(\Gamma)$. Real points are written $g=(g_\tau)_{\tau\in\Phi}$, operator norms are taken
place by place, and $\|g^{-1}\|=\|g\|\ge1$ for $g$ in a unitary group of signs. $f=\#\Phi$.

\emph{Parameters and constants.} $l=2\varsigma$ is the parameter of $\cA_\varsigma(Y_0)$ and $l'=-(2\tilde\varsigma+\one)$ that of the forms on $Z$
(\cref{p6:red:con:grids}(e)); $c=\prod_\tau c_{l_\tau}$, $c'=\prod_\tau c_{l'_\tau}$, $d_\tau=(\int_{U(\varepsilon_\tau)}|c_{l_\tau}|^2)^{-1}$ the formal degrees,
$e=\prod_\tau d_\tau\overline{c_{l_\tau}}$ and $e'$ the type kernels (Part~III, \xlab{p3:def:typeform}). Both $l_\tau$ and $l'_\tau$ have gap
$\Delta=2r^8$ (\xlab{p3:lem:steepexist}), and $\Delta\ge500(n+1)^3+1$, so Part~III, \xlab{p3:prop:dsanalytic}(a) gives
$|c_{l_\tau}(g)|\le(2/\|g\|)^{k}$ and $|c_{l'_\tau}(g)|\le(2/\|g\|)^{k}$ for every integer $0\le k\le\Delta$. Let $L=\lceil20b\rceil$ (it bounds all
entries of $l,l'$), $\beta=M^{\lceil x\rceil/2}$ and $\omega:=g_0=(\omega_\tau)_\tau$ the real point of step~(1) ($\omega_\tau=y_\tau$ there), so $\|\omega_\tau\|^2\le\beta$, and put
\[
A:=r^4,\quad N_0:=20(2r+1)^2,\quad d_0:=\beta^{5fA},\quad\delta_0:=\beta^{-90r^2f},\quad v_\tau:=\mathrm{vol}\{g\in U(\varepsilon_\tau):\|g-1\|\le1\},
\]
($A$ is a new exponent, not the excess $A=r^7$ of step~(1); the packing lemma below is stated for a general exponent and applied with this one;
$f=\#\Phi$ throughout), $v_\tau$ for the Haar measure of Part~III, \xlab{p3:def:measures}(a) on $U(Y_0)_\tau=U(\varepsilon_\tau)$ (the same measure as in
\xlab{p3:cor:periodC}). Step~(1) gives, for every $\tau$,
\begin{equation}\label{p6:gf:eq:pairbound}
v_\tau\le\beta^{N_0}\,\Bigl|\int_{U(\varepsilon_\tau)}c_{l_\tau}(g)\,\overline{c_{l'_\tau}\bigl(\omega_\tau^{-1}\iota(g)\omega_\tau\bigr)}\,dg\Bigr| .
\end{equation}
\emph{Sizes used.} By Part~II, \xlab{lem:data-basic}(a),(g),(i) and (R2): $r\ge x^5$, $r\le3x^5$, $f\le x^{12}$, $x\ge e^{10^{16}}$, $b\ge x^{10^{12}}$; by (L1),
$M\ge b^{20}$, so $\beta\ge b^{10x}$. Hence: $A>8(n+1)^2$; $2A>8n^2$; $A\ge2f(n+1)+2$; $4A\le\Delta$ and $18n^2\le\Delta$; $N_0+11r^2\le191r^2\le A$;
$\beta\ge\max(2^{15},2400^3,f,n+L+1)$, so also $(n+1)^4(n+L+1)\le\beta^5$; $d_0\ge12$ and $d_0\ge\sqrt f$. Moreover, with
$\kappa_E:=8fn\,\rd_E+48n^6f^2N_E+1$ (the constant of Part~III, \xlab{p6:gf:cusp}; $N_E=q_1d$, an integer in the different of $E$, Part~III, \xlab{p3:lem:shortbasis}),
$\kappa_E\le x^{68}\le M$ by $\rd_E,N_E\le x^{13}$ (\xlab{lem:data-basic}(i)), and
\begin{equation}\label{p6:gf:eq:depth}
d_0^2\,\bigl(M\kappa_E^2/\delta_0\bigr)^{n}\ \le\ M^{\lceil x\rceil(5fA+45r^3f)+3r}\ \le\ M^{x^{35}}\ \le\ M^{b/2},
\end{equation}
because $5fA+45r^3f\le50x^{12}(3x^5)^4\le x^{33}$, $\lceil x\rceil\le2x$, $3r\le9x^5$ and $b/2\ge x^{35}$.

\emph{Heights.} For $g\in G$ let $\lambda_1(g)$ be the first minimum of Part~III, \xlab{p3:prop:reduction}(e), and $\mu(g)=\min(1,\lambda_1(g))$. For
$\gamma=X^{-1}\gamma_0X\in\Gamma_Z$ let $v_\gamma=\gamma_0e_*\in E^{n+1}$ (the \emph{last column}); its coordinates at $\iota(g)$ are
$(X\iota(g))^{-1}v_\gamma=\iota(g)^{-1}\gamma e_*=(\iota(g)^{-1}\gamma\iota(h))e_*$ for every $h\in G$, since $Xe_*=e_*$ and $\iota(h)e_*=e_*$. We write
$\mathrm{col}_g(\gamma)\in\C^{\Phi\times(n+1)}$ for the archimedean part of these coordinates and $\|\cdot\|$ for the Euclidean norm; so
$\|\mathrm{col}_g(\gamma)\|=\|v_\gamma\|_{\iota(g)}$ in the notation of \xlab{p3:prop:reduction}(e) for $Z$, and $\mathrm{col}_g(\gamma)$ depends only on the
coset $\gamma\iota(\Gamma)$.

\begin{lemma}[\AnalysisTag{ANA}\enspace two bounds on the real group]\label{p6:gf:realbounds}
The real-place estimates are as follows.
\begin{enumerate}[label=(\alph*)]
\item $d_\tau v_\tau\le4(2400\beta^5)^{2n^2}\le\beta^{11n^2}$ for every $\tau$.
\item If $v\in G_\infty$ and $\|v_\tau-1\|\le\delta_0$ for all $\tau$, then $\int_{G_\infty}|e(v^{-1}z)-e(z)|\,dz\le\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathrm{Sm}=\{g:\|g-1\|\le(200\beta^5)^{-1}\}\subset U(\varepsilon_\tau)$. On $\mathrm{Sm}$, $|c_{l_\tau}|\ge\frac12$ by Part~III, \xlab{p3:gf:near1}
($\beta\ge n+L+1$), so $d_\tau^{-1}=\int|c_{l_\tau}|^2\ge\frac14\mathrm{vol}(\mathrm{Sm})$. Since $\|g-1\|\le1$ implies $\|g\|\le2$, Part~III, \xlab{p3:gf:covering}(a)
(for $S=U(\varepsilon_\tau)$, $j=\mathrm{id}$, $y=1$, $R=2$, $D=200\beta^5$, $C=3DR^2=2400\beta^5$) gives $v_\tau\le(2400\beta^5)^{2n^2}\mathrm{vol}(\mathrm{Sm})$. Multiply.
The second inequality holds as $\beta^{n^2}\ge4\cdot2400^{2n^2}$.

(b) Write $a_\tau=\overline{c_{l_\tau}(v_\tau^{-1}z_\tau)}$, $a'_\tau=\overline{c_{l_\tau}(z_\tau)}$, so $e(v^{-1}z)-e(z)=\prod_\tau d_\tau\cdot(\prod a_\tau-\prod a'_\tau)$.
All factors have modulus $\le1$, so $|\prod a_\tau-\prod a'_\tau|\le\sum_\tau|a_\tau-a'_\tau|$. With $\pi=\pi_{l_\tau}$ and $u_0$ the unit vector of
Part~III, \xlab{p3:prop:dsfacts}(b), $c_{l_\tau}(v^{-1}z)-c_{l_\tau}(z)=\langle(\pi(v)-1)u_0,\pi(z)u_0\rangle$, and
$\|(\pi(v)-1)u_0\|^2=2-2\Re c_{l_\tau}(v)\le2|1-c_{l_\tau}(v)|\le4(n+1)^4(n+L+1)\|v-1\|$ by \xlab{p3:gf:near1}. Hence
$|\prod a_\tau-\prod a'_\tau|\le\epsilon_1:=f(4\beta^5\delta_0)^{1/2}\le\beta^4\delta_0^{1/2}$. On the other hand, with $k=9n^2$ (so $2k\le\Delta$),
$|\prod a_\tau|\le D(v^{-1}z)$ and $|\prod a'_\tau|\le D(z)$, where $D(z)=\prod_\tau(2/\|z_\tau\|)^{2k}$. Since $\min(\epsilon_1,s)\le(\epsilon_1s)^{1/2}$ for
$s\ge0$,
\[
|e(v^{-1}z)-e(z)|\le\prod_\tau d_\tau\cdot\epsilon_1^{1/2}\bigl(D(v^{-1}z)^{1/2}+D(z)^{1/2}\bigr).
\]
By \xlab{p3:gf:covering}(b) ($j=\mathrm{id}$, $k>8n^2$), $\int_{U(\varepsilon_\tau)}(2/\|z\|)^{k}dz\le16^kv_\tau$; by left invariance the same holds for
$z\mapsto(2/\|v_\tau^{-1}z\|)^k$. So, by (a) and $16^{9n^2}\le\beta^{9n^2}$,
$\int|e(v^{-1}z)-e(z)|\,dz\le2\epsilon_1^{1/2}\prod_\tau d_\tau v_\tau16^k\le2\epsilon_1^{1/2}\beta^{20n^2f}$. Finally
$\epsilon_1\le\beta^{4-45n^2f}\le\beta^{-41n^2f}$, so the integral is at most $2\beta^{-n^2f/2}\le\frac12$.
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\,\AnalysisTag{ANA}\enspace packing]\label{p6:gf:packing}
Let $p_i$ ($i\in I$, $I$ countable) be points of a Euclidean space of dimension $D\le A-2$, and $i_0\in I$, with $\|p_i-p_j\|\ge d^2$ for $i\ne j$,
$\|p_{i_0}\|\le d$ and $d\ge12$. Then $\sum_{i\ne i_0}(d/\|p_i\|)^A\le3/d$.
\end{lemma}

\begin{proof}
Put $\rho=d^2/2$. For $i\ne i_0$, $\|p_i\|\ge d^2-d\ge\rho$. The balls of radius $\rho/2$ about the $p_i$ ($i\ne i_0$) are disjoint, so the number
$N(T)$ of $i\ne i_0$ with $\|p_i\|\le T$ satisfies $N(T)(\rho/2)^D\le(T+\rho/2)^D$, i.e.\ $N(T)\le(1+2T/\rho)^D\le(3T/\rho)^D$ for $T\ge\rho$, and
$N(T)=0$ for $T<\rho$. By the layer-cake formula (for any finite subset, hence for the sum),
\[
\sum_{i\ne i_0}\|p_i\|^{-A}\le\int_0^{\rho^{-A}}N(s^{-1/A})\,ds\le\Bigl(\frac3\rho\Bigr)^D\int_0^{\rho^{-A}}s^{-D/A}\,ds=\frac{A}{A-D}\,3^D\rho^{-A}\le\frac A2\,3^A\rho^{-A}.
\]
Hence $\sum_{i\ne i_0}(d/\|p_i\|)^A\le\frac A2(6/d)^A\le\frac A2\,2^{1-A}\cdot\frac6d\le\frac3d$, using $d\ge12$ and $A2^{-A}\le\frac12$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace the period of a Poincar\'e series of deep level]\label{p6:gf:period}
Let $u\in\cA_\varsigma(Y_0)$, $|u|\le S$, be orthogonal to all $h\mapsto\psi(\iota(h)\omega)$, $\psi\in\cA(Z,K(\cOb))$. For $g\in G$ and a real point
$\alpha$ of $U(Z)$ put
\[
C_\alpha(g)=\int_{G_\infty}\overline{u(gr)}\;c'\bigl(\alpha^{-1}\iota(r)\omega\bigr)\,dr .
\]
If $d_0^2\le M^{b/2}\mu(g)$, then the integral converges absolutely and
$|C_\alpha(g)|\le\frac{3S}{d_0}\,\Sigma(\alpha)$, $\Sigma(\alpha):=\prod_\tau(2\|\alpha_\tau\|^2\|\omega_\tau\|^2)^A\,16^A v_\tau$.
\end{lemma}

\begin{proof}
\emph{The test forms.} Fix $g$, $\alpha$, and for $0<\epsilon\le1$ a continuous $\varphi_\epsilon\ge0$ on $G_{Z,\infty}$ with $\int \varphi_\epsilon=1$, supported in
$\{w:\|w_\tau-1\|\le\epsilon\ \forall\tau\}$. Let $a=\iota(g)\alpha\in G_Z$ and
\[
F_\epsilon(q)=\sum_{\gamma\in\Gamma_Z}\varphi_\epsilon\bigl((a^{-1}\gamma q)_\infty\bigr)\,\one_{K(\cOb)}\bigl((a^{-1}\gamma q)_f\bigr)\qquad(q\in G_Z).
\]
Let $C=\operatorname{supp}\varphi_\epsilon\times K(\cOb)$, compact. If $\gamma_0,\gamma\in\Gamma_Z\cap aCq^{-1}$ then $\gamma\gamma_0^{-1}\in aCC^{-1}a^{-1}$; as
$\Gamma_Z$ is discrete (\xlab{p3:prop:reduction}(a)), the number of non-zero terms is at most $\#(\Gamma_Z\cap aCC^{-1}a^{-1})<\infty$, uniformly in $q$, and
on a compact neighbourhood $U$ of a point only the finitely many $\gamma\in\Gamma_Z\cap aCU^{-1}$ contribute. So $F_\epsilon$ is bounded, continuous, left
$\Gamma_Z$-invariant and right $K(\cOb)$-invariant, and $y\mapsto e'(y)F_\epsilon(qy)$ is integrable ($e'\in L^1$, \xlab{p3:prop:dsfacts}(d)). By Part~III,
\xlab{p3:lem:convform} (the parameter $l'$ has the large gap for the signs of $Z$), $\psi_\epsilon:=R(e')F_\epsilon\in\cA(Z,K(\cOb))$. Since
$\sum_\gamma\int|e'(y)|\varphi_\epsilon((a^{-1}\gamma qy)_\infty)\,dy\le\|e'\|_1\sup F_\epsilon$, the sum and the integral may be exchanged:
\[
\psi_\epsilon(q)=\sum_{\gamma\in\Gamma_Z}k_\epsilon\bigl((a^{-1}\gamma q)_\infty\bigr)\one_{K(\cOb)}\bigl((a^{-1}\gamma q)_f\bigr),\qquad
k_\epsilon(z)=\int e'(y)\varphi_\epsilon(zy)\,dy=\int e'(z^{-1}w)\varphi_\epsilon(w)\,dw .
\]
\emph{The kernel.} $e'(z^{-1}w)=d'\,\overline{c'(z^{-1}w)}$ with $d'=\prod_\tau d'_\tau>0$ the formal degrees of $l'$; as $w\to1$ it tends to
$d'\,\overline{c'(z^{-1})}=d'c'(z)$ (\xlab{p3:prop:dsfacts}(b); $c'$ is continuous), so $k_\epsilon(z)\to d'c'(z)$ for every $z$.
For $\|w_\tau-1\|\le1$, $\|z_\tau\|\le\|w_\tau\|\,\|w_\tau^{-1}z_\tau\|\le2\|w_\tau^{-1}z_\tau\|$, so $|e'(z^{-1}w)|=d'|c'(w^{-1}z)|\le d'\prod_\tau(4/\|z_\tau\|)^{2A}$.
For $z=\alpha^{-1}y\,\omega$ we have $\|y_\tau\|\le\|\alpha_\tau\|\,\|z_\tau\|\,\|\omega_\tau\|$, hence
\begin{equation}\label{p6:gf:eq:kernelbound}
|k_\epsilon(\alpha^{-1}y\,\omega)|\le d'4^{Af}\,\Pi(y),\qquad |d'c'(\alpha^{-1}y\,\omega)|\le d'\,\Pi(y),\qquad
\Pi(y):=\prod_\tau\Bigl(\frac{2\|\alpha_\tau\|\,\|\omega_\tau\|}{\|y_\tau\|}\Bigr)^{2A}
\end{equation}
for real points $y$ of $U(Z)$, uniformly in $\epsilon$ (the second by \xlab{p3:prop:dsanalytic}(a) directly).

\emph{Unfolding.} For $h\in G$, $a^{-1}\gamma\iota(h)\omega$ has real part $\alpha^{-1}(\iota(g)^{-1}\gamma\iota(h))_\infty\omega$ and finite part
$(\iota(g)^{-1}\gamma\iota(h))_f$. Let $\mathcal R\subset\Gamma_Z$ be a set of representatives of $\Gamma_Z/\iota(\Gamma)$ containing $1$. Then $\gamma=\sigma\iota(\delta)$
($\sigma\in\mathcal R$, $\delta\in\Gamma$) and, with $\mathsf K_\epsilon(q)=k_\epsilon(\alpha^{-1}q_\infty\omega)\one_{K(\cOb)}(q_f)$ and $\Psi_\sigma(h)=\overline{u(h)}\,\mathsf K_\epsilon(\iota(g)^{-1}\sigma\iota(h))$,
\[
0=\int_{\Gamma\backslash G}\overline{u(h)}\,\psi_\epsilon(\iota(h)\omega)\,dh=\int_{\Gamma\backslash G}\sum_{\sigma\in\mathcal R}\sum_{\delta\in\Gamma}\Psi_\sigma(\delta h)\,dh
=\sum_{\sigma\in\mathcal R}\int_G\Psi_\sigma(h)\,dh ,
\]
the first equality by the hypothesis, the last by Part~III, \xlab{p3:def:measures}(c) and Fubini--Tonelli, which apply once we show
$\sum_\sigma\int_G|\Psi_\sigma|<\infty$ (with a bound uniform in $\epsilon$). Call $\sigma$ \emph{active} if $(\iota(g)^{-1}\sigma\iota(h_\sigma))_f\in K(\cOb)$ for some
$h_\sigma\in G$; for the others $\Psi_\sigma=0$. $\sigma=1$ is active ($h_1=g$).

\emph{One term.} Let $\sigma$ be active and $q=\iota(g)^{-1}\sigma\iota(h_\sigma)$. Substituting $h=h_\sigma h'$, $\iota(g)^{-1}\sigma\iota(h)=q\,\iota(h')$, whose finite part
lies in $K(\cOb)$ iff $h'_f\in K(\cOb)$ (for $V$). With \eqref{p6:gf:eq:kernelbound},
\[
\int_G|\Psi_\sigma|\le S\,d'4^{Af}\mathrm{vol}(K(\cOb))\int_{G_\infty}\Pi\bigl(q_\infty\iota(r)\bigr)\,dr .
\]
Write $\Pi(y)=\prod_\tau(2\|\alpha_\tau\|^2\|\omega_\tau\|^2)^A(2/\|y_\tau\|)^A\|y_\tau\|^{-A}$. For $y=q_\infty\iota(r)$, $y_\tau e_*=(q_\infty)_\tau e_*$ is the
$\tau$-component of $\mathrm{col}_g(\sigma)$, so $\|y_\tau\|\ge\|\mathrm{col}_g(\sigma)_\tau\|$; with $\|y_\tau\|\ge1$,
$\prod_\tau\|y_\tau\|\ge\max_\tau\|\mathrm{col}_g(\sigma)_\tau\|\ge\|\mathrm{col}_g(\sigma)\|/\sqrt f$. And
$\int_{U(\varepsilon_\tau)}(2/\|q_\tau\iota(r)\|)^Adr=\int(2/\|\iota(r)q_\tau^{-1}\|)^Adr\le16^Av_\tau$ by \xlab{p3:gf:covering}(b) (group $U(\varepsilon_\tau\oplus1)$ of rank
$n+1$, $j=\iota$, $y=q_\tau^{-1}$, $A>8(n+1)^2$; $r\mapsto r^{-1}$ preserves the Haar measure and $\|h^{-1}\|=\|h\|$). Hence
\begin{equation}\label{p6:gf:eq:oneterm}
\int_G|\Psi_\sigma|\le S\,d'4^{Af}\mathrm{vol}(K(\cOb))\,\Sigma(\alpha)\,\bigl(\sqrt f/\|\mathrm{col}_g(\sigma)\|\bigr)^A ,
\end{equation}
and the same without the factor $4^{Af}$ for the limit kernel $d'c'$.

\emph{Separation.} Let $\sigma\ne\sigma'$ be active. The finite coordinates of $v_\sigma$ at $\iota(g)$ are $q_fe_*$, the last column of a matrix in
$K(\cOb)$, so they lie in $e_*+\pi_M^b\widehat\cO^{n+1}$; the same holds for $\sigma'$. So $w=\pi_M^{-b}(v_\sigma-v_{\sigma'})$ is a non-zero vector of the
lattice of $Z$ at $\iota(g)$ ($v_\sigma\ne v_{\sigma'}$ because $\sigma\iota(\Gamma)\ne\sigma'\iota(\Gamma)$ and the stabiliser of $e_*$ is $\iota(\Gamma)$). That lattice
is $L_V(g)\oplus\cO_Ee_*$, orthogonal for the norm at $\iota(g)$, and a vector $ce_*$ with $0\ne c\in\cO_E$ has norm$^2$ $\sum_\tau|\tau(c)|^2\ge1$ because
$\prod_\tau|\tau(c)|^2=|N_{E/\Q}(c)|\ge1$; hence $\|w\|_{\iota(g)}\ge\mu(g)$. Since $|\tau(\pi_M)|^2=M$ for every $\tau$ ((L2)),
$\|\mathrm{col}_g(\sigma)-\mathrm{col}_g(\sigma')\|=M^{b/2}\|w\|_{\iota(g)}\ge M^{b/2}\mu(g)\ge d_0^2$. Also $\|\mathrm{col}_g(1)\|=\|e_*\|_{\iota(g)}=\sqrt f\le d_0$.

\emph{Conclusion.} The points $\mathrm{col}_g(\sigma)$, $\sigma$ active, lie in a real space of dimension $2f(n+1)\le A-2$. By \cref{p6:gf:packing} with
$d=d_0$ and $i_0=1$, and $\sqrt f\le d_0$, $\sum_{\sigma\ne1\text{ active}}(\sqrt f/\|\mathrm{col}_g(\sigma)\|)^A\le3/d_0$. The term $\sigma=1$ is finite by
\eqref{p6:gf:eq:oneterm} with $\mathrm{col}_g(1)$. So $\sum_\sigma\int|\Psi_\sigma|<\infty$, uniformly in $\epsilon$, and the unfolding is valid. Letting
$\epsilon\to0$ (dominated convergence for the sum over $\sigma$ and the integrals, by \eqref{p6:gf:eq:kernelbound}),
$0=\sum_\sigma\int_G\overline{u(h)}\,d'c'\bigl(\alpha^{-1}(\iota(g)^{-1}\sigma\iota(h))_\infty\omega\bigr)\one_{K(\cOb)}\bigl((\iota(g)^{-1}\sigma\iota(h))_f\bigr)\,dh$. The term
$\sigma=1$ is, after $h=gh'$ and since $u$ is right $K(\cOb)$-invariant ($K(\cOb)\subset K(\pi_M)$), $d'\mathrm{vol}(K(\cOb))\,C_\alpha(g)$ (absolutely convergent
by the bound above). By \eqref{p6:gf:eq:oneterm} for the limit kernel,
$d'\mathrm{vol}(K(\cOb))|C_\alpha(g)|\le\sum_{\sigma\ne1}\int|\cdots|\le S\,d'\mathrm{vol}(K(\cOb))\Sigma(\alpha)\cdot3/d_0$. Divide by $d'\mathrm{vol}(K(\cOb))>0$.
\end{proof}

\noindent\emph{The cusp estimate} (Part~III, \xlab{p6:gf:cusp}, proved there with the short frame of Minkowski's second theorem and the rounding in the
unipotent radical; it uses of the forms only their vanishing constant terms, Part~III, \xlab{p3:lem:formcusp}). Let $V$ be a hermitian space of rank $n$, $\lambda$ a
family of parameters with the large gap for its signs, $M\ge1$ an integer and $F\in\cA_\lambda(V,K(M))$, $K(M)$ the principal congruence subgroup. Let $0<\delta\le1$
and $g\in G$ with $\lambda_1(g)<(\delta/(M\kappa_E^2))^{n}$, $\kappa_E=8fn\,\rd_E+48n^6f^2N_E+1$. Then
$|F(g)|\le\sup\{|F(gv)-F(g)|:\ v\in G_\infty,\ \|v_\tau-1\|\le\delta\ \forall\tau\}$.

\begin{proposition}[\NumberTag{AUT}\enspace deep-level vanishing criterion; step (2)]\label{p6:gf:vanish}
Let $u\in\cA_\varsigma(Y_0)$ be orthogonal to all $h\mapsto\psi(\iota(h)\omega)$, $\psi\in\cA(\cOtY^0_0,K(\cOb))$, $\omega=g_0$. Then $u=0$.
\end{proposition}

\begin{proof}
Let $S=\sup_G|u|<\infty$ (forms are bounded). Let $g\in G$ and $\theta_0=(\delta_0/(M\kappa_E^2))^n<1$.

\emph{Case $\lambda_1(g)<\theta_0$.} $u$ is right invariant under $K(\pi_M)\supset K(M)$ (as $\pi_M\mid M$). For $\|v_\tau-1\|\le\delta_0$,
$u(gv)-u(g)=\int_{G_\infty}(e(v^{-1}z)-e(z))u(gz)\,dz$ (type condition, Part~III, \xlab{p3:def:typeform}(iii), and left invariance of $dz$), so
$|u(gv)-u(g)|\le S/2$ by \cref{p6:gf:realbounds}(b). By the cusp estimate, Part~III, \xlab{p6:gf:cusp} (with $\delta=\delta_0$), $|u(g)|\le S/2$.

\emph{Case $\lambda_1(g)\ge\theta_0$.} Then $\mu(g)\ge\theta_0$ and $d_0^2\le M^{b/2}\theta_0\le M^{b/2}\mu(g)$ by \eqref{p6:gf:eq:depth}, so
\cref{p6:gf:period} applies at $g$ for every $\alpha$. Put $\phi(r)=c'(\omega^{-1}\iota(r)\omega)$ on $G_\infty$. It is integrable: by
\xlab{p3:prop:dsanalytic}(a), $|\phi(r)|\le\prod_\tau(2\|\omega_\tau\|^2/\|r_\tau\|)^{2A}$ (as $\|\iota(r_\tau)\|=\|r_\tau\|\le\|\omega_\tau\|^2\|\omega_\tau^{-1}\iota(r_\tau)\omega_\tau\|$), and
$\int(2/\|r_\tau\|)^{2A}dr_\tau\le16^{2A}v_\tau$ by \xlab{p3:gf:covering}(b) ($j=\mathrm{id}$, $2A>8n^2$). For $v\in G_\infty$, substituting $r\mapsto v^{-1}r$,
$C_\omega(gv)=\int\overline{u(gr)}\,c'(\omega^{-1}\iota(v^{-1}r)\omega)\,dr=C_{\iota(v)\omega}(g)$.

\emph{The average.} Write $R(k)F(q)=\int_{G_\infty}k(y)F(qy)\,dy$ for $k\in L^1(G_\infty)$ and bounded $F$. Then $C_\omega(gv)=(R(\phi)\bar u)(gv)$, and
$\bar u=R(\bar e)\bar u$ (conjugate of the type condition). Consider
\[
I:=\int_{G_\infty}\overline{e(v)}\,C_\omega(gv)\,dv=\iiint\overline{e(y_1)}\,\phi(y_2)\,\overline{e(y_3)}\;\bar u(gy_1y_2y_3)\,dy_1\,dy_2\,dy_3 ,
\]
absolutely convergent (bounded by $\|e\|_1^2\|\phi\|_1S$). For fixed $y_2=x$, the integral over $y_1,y_3$ is $\int\overline{(e*\delta_x*e)(z)}\,\bar u(gz)\,dz$
(substitute $z=y_1xy_3$ in $y_3$); by Part~III, \xlab{p3:prop:dsfacts}(e) (for $G_\infty$, product over $\tau$), $e*\delta_x*e=c(x)\,e$, so it equals
$\overline{c(x)}\,(R(\bar e)\bar u)(g)=\overline{c(x)}\,\overline{u(g)}$. Hence $I=\eta\,\overline{u(g)}$ with $\eta=\int_{G_\infty}\phi(x)\overline{c(x)}\,dx$, and by
\eqref{p6:gf:eq:pairbound},
$|\eta|=\prod_\tau\bigl|\int c_{l_\tau}(x)\overline{c_{l'_\tau}(\omega_\tau^{-1}\iota(x)\omega_\tau)}\,dx\bigr|\ge\prod_\tau v_\tau\beta^{-N_0}$.

\emph{The bound.} By \cref{p6:gf:period} with $\alpha=\iota(v)\omega$, $\|\alpha_\tau\|\le\|v_\tau\|\,\|\omega_\tau\|$ and $\|\omega_\tau\|^2\le\beta$,
$|C_{\iota(v)\omega}(g)|\le\frac{3S}{d_0}\prod_\tau(2\|v_\tau\|^2\beta^2)^A16^Av_\tau$; and $|e(v)|\le\prod_\tau d_\tau(2/\|v_\tau\|)^{4A}$. Since
$(2/\|v\|)^{4A}(2\|v\|^2\beta^2)^A16^A=2^{9A}\beta^{2A}\|v\|^{-2A}=2^{7A}\beta^{2A}(2/\|v\|)^{2A}$,
\[
|I|\le\frac{3S}{d_0}\prod_\tau d_\tau v_\tau\,2^{7A}\beta^{2A}\int_{U(\varepsilon_\tau)}\Bigl(\frac2{\|v_\tau\|}\Bigr)^{2A}dv_\tau
\le\frac{3S}{d_0}\prod_\tau d_\tau v_\tau^2\,2^{15A}\beta^{2A}\le\frac{3S}{d_0}\prod_\tau v_\tau\,\beta^{11n^2+3A},
\]
by \xlab{p3:gf:covering}(b), \cref{p6:gf:realbounds}(a) and $2^{15A}\le\beta^A$. Comparing with $|I|=|\eta|\,|u(g)|\ge\prod_\tau v_\tau\beta^{-N_0}|u(g)|$:
$|u(g)|\le3S\beta^{f(N_0+11n^2+3A)}/d_0\le3S\beta^{4fA-5fA}\le S/2$, since $N_0+11n^2\le A$.

Hence $|u(g)|\le S/2$ for all $g$, so $S\le S/2$ and $S=0$.
\end{proof}

\begin{remark}[three-part attribution]\label{p6:gf:rem:vanishattrib}
(1) Nonvanishing of periods and restriction results through Poincar\'e series of deep level are known in several settings (Burger--Sarnak type
restriction; the formal proof names Prasad--Schulze-Pillot 2008, Harris 2014 and Mui\'c 2015 as related work); Poincar\'e
series of integrable discrete series coefficients converge to cusp forms (Mui\'c, Part~III, \xlab{p3:rem:poincare}). (2) What is new here is the
quantitative form: explicit depth $M^{b/2}\ge d_0^2(M\kappa_E^2/\delta_0)^n$, an explicit separation of last columns, the packing bound, and the
rank-one averaging that turns the small period into a bound for $u(g)$ through the lower bound of Part~III, \xlab{p3:cor:periodC}; the Poincar\'e series
is reached through compactly supported test functions so that only \xlab{p3:lem:convform} is used. (3) Proved in this subsection (the cusp
estimate is Part~III's \xlab{p6:gf:cusp}, which uses of the forms only their cuspidality, Part~III, \xlab{p3:lem:formcusp}).
\end{remark}
 
\begin{lemma}[\NumberTag{LIN}\enspace unfolding a column into point data]\label{p6:red:lem:unfold}
Let $\cOn$ be $\cOm_0(\vartheta)$ in grid $Y$ and $\cOb$ in grid $\cOtY$. The transposed lift along an edge of the first column
with datum the indicator of the inclusion modulo $\cOn$, weighted by the index $n_\cOn$ of $K(\cOn)$ at its target, equals
$n_\cOn\sum_x\epsilon(x)\,(\text{transposed lift by }x)$, the sum over matrices $x$ modulo $\cOm(\vartheta)$, where $\epsilon(x)=1$ if
$x$ reduces to the standard inclusion modulo $\cOn$ and $0$ otherwise. In grid $Y$, if $\epsilon(x)\ne0$ then $x$ has a left inverse modulo
$\cOm(\vartheta)$.
\end{lemma}
\begin{proof}
At the places of $\cOm$ the indicator of a coset of $\cOn$-congruence is the sum of the indicators of the cosets of
$\cOm$-congruence it contains (at the places of $Q$ in grid $\cOtY$, where $\cOn=\cOb$ imposes no condition, the datum is the vacuum, the indicator of
the integral matrices, which is the sum over all residues); the lift is linear in the datum. A matrix congruent to the inclusion modulo $\cOn$ has a left
inverse modulo every prime of $\cOn$, and in grid $Y$, $\cOn=\cOm_0$ and $\cOm$ have the same prime divisors; a matrix over $\cO_E/\cOm$ that is left
invertible modulo every prime of $\cOm$ is left invertible.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace the first path]\label{p6:red:prop:first}
There are $g_0$ and the surjection $\cOres=\cOres_{g_0}$ of \cref{p6:red:prop:reached}, a constant $\alpha_1\in\C$, and for each
$\vartheta$ a path datum $\Psi^0_\vartheta$ on the first path with bound $\#\cOR_\vartheta^{\,8n_m^2m}$ ($n_m=k+m(t+1)$, so that
$2n_m$ bounds all ranks of the grids), such that for all $\vartheta$, all conjugate forms $y'$ on $Y_m$ and all
$\varphi\in\cA(\cOtY^m_0,K(\cOb))$,
\[
\int_{[U(Y_m)]}y'\,\Theta_\vartheta(\cOres\varphi)\ =\ \alpha_1\,\cOP_{\rm first}\bigl(\Psi^0_\vartheta;(\vartheta,y',\varphi);g_0\bigr).
\]
\end{proposition}
\emph{Notation.} Fix $\vartheta\in\Tm$; $R=\cOR_\vartheta=\cO_E/\cOm$ with $\cOm=\cOm(\vartheta)=\pi_M^b\prod_{w\in Q}w$, $\cOm_0=\pi_M\prod_{w\in Q}w$,
$\cOb=(\pi_M^b)$. The set $\mathcal P$ of places dividing $\cOm$ (the chosen places and $Q$) has no two conjugate and no self-conjugate places
(Part~III, \xlab{p3:lem:levelplaces}(a)); by the proof of \xlab{p3:lem:levelplaces}(c) and the Chinese remainder theorem, $K_0(p)\to GL_{\rk p}(R)$ is
onto for every node $p$, and so is $GL_n(R)\to GL_n(\cO_E/\cOb)$ ($R=\cO_E/\cOb\times\prod_{w\in Q}\cO_E/w$). The first path has the nodes
$Y_i=(0,i)$ of grid $Y$ (rank $n_i=r+it$) and $\cOtY^i_0=(0,i)$ of grid $\cOtY$ (rank $\tilde n_i=r+1+i(t-1)$), $0\le i\le m$, and the $2m$ edges
$e^Y_i\colon Y_i\to Y_{i+1}$, $e^{\cOtY}_i\colon\cOtY^i_0\to\cOtY^{i+1}_0$ ($i<m$); the twisted ones are the $e^Y_i$. A tuple $S$ is a family of matrices
$S_e$ over $R$ on these edges; a family $g=(g_p)$, $g_p\in GL_{\rk p}(R)$, acts by $(g\cdot S)_e=g_q^{-1}S_eg_p$ ($e\colon p\to q$), so that
$a\cdot(b\cdot S)=(ba)\cdot S$ with $(ba)_p=b_pa_p$, and $\chi_\Gamma(ab)=\chi_\Gamma(a)\chi_\Gamma(b)$. For the edge $e$ with character $\nu_e$ ($\mu^0_{i+1}\vartheta^{i+1}$
on $e^Y_i$, $\mu^0_{i+1}$ on $e^{\cOtY}_i$) the splitting characters are $a=\nu_e\upsilon^{\lfloor\rk p/2\rfloor}$, $b=\nu_e\upsilon^{\lfloor\rk q/2\rfloor}$
(Part~III, \xlab{p3:def:weilrep}(c)); both have the tame part $\psi_e$ of $\nu_e$, which is trivial outside $\mathcal P$ (\xlab{p3:lem:levelplaces}(b)), and the
residue character is $\chi_e(u)=\prod_{w\in\mathcal P}\psi_{e,w}(u\bmod w)$ for $u\in R^\times$. On the untwisted edges $e^{\cOtY}_i$, $\psi_e$ is $\omega^{i+1}$ at the
chosen places and trivial at $Q$. The lift and transposed lift \emph{by $x$} are those of \cref{p6:red:ss:grids} (Moves), with datum
$\phi_x=P_e\phi^0_\infty\otimes(\one_{x+\cOm M(\cO)})_{\mathcal P}\otimes\phi^{0,\mathcal P}_f$; we write $L^{\mathsf t}_x$ for the transposed lift. The forms that move
are forms of the node types (conjugate forms in grid $Y$); they are rapidly decreasing, so all lifts converge (Part~III, \xlab{p3:lem:liftconv},
for the pair in either order).

\begin{lemma}[\AnalysisTag{REP}\enspace equivariance of a move]\label{p6:gf:equiv}
Let $e\colon p\to q$ be an edge of the first path, $x\in M_{\rk q\times\rk p}(R)$, $k\in K_0(p)$, $k'\in K_0(q)$ with reductions $\bar k,\bar k'$ modulo
$\cOm$, and $F'$ a form or a conjugate form at $q$ of the node type. Then
\[
\bigl(L^{\mathsf t}_xF'\bigr)(\,\cdot\,k)=\chi_e\bigl(\det\bar k'/\det\bar k\bigr)\;L^{\mathsf t}_{\bar k'x\bar k^{-1}}\bigl(F'(\,\cdot\,k')\bigr).
\]
\end{lemma}

\begin{proof}
By definition $L^{\mathsf t}_xF'(g)=\int_{[U(q)]}F'(h)\theta_{\phi_x}(g,h)\,dh$. Substitute $h\mapsto hk'$ (the quotient measure is right invariant) and
use Part~III, \xlab{p3:lem:weilformulas}(W1), with $\Omega_{a,b}$ the Weil representation of the pair (Part~III's notation, not the period $\Omega$ of this Part): $L^{\mathsf t}_xF'(gk)=\int F'(hk')\theta_{\Omega_{a,b}(k,k')\phi_x}(g,h)\,dh$. By \xlab{p3:cor:datumscalar}(a),
$\Omega_{a,b}(k,k')\phi_x=a(\det k')b(\det k)^{-1}\phi_{\bar k'x\bar k^{-1}}$, and by (W3) (tame parts of $a,b$ equal to $\psi_e$ and trivial outside $\mathcal P$),
$a(\det k')b(\det k)^{-1}=\prod_{w\in\mathcal P}\psi_{e,w}(\det k'_w\bmod w)/\psi_{e,w}(\det k_w\bmod w)=\chi_e(\det\bar k')/\chi_e(\det\bar k)$.
\end{proof}

For a tuple $S$, a conjugate form $y'$ on $Y_m$ and $\varphi\in\cA(\cOtY^m_0,K(\cOb))$, let $F^Y_S(y')$, $F^{\cOtY}_S(\varphi)$ be their images at the nodes
$Y_0$, $\cOtY^0_0$ under the transposed lifts by the $S_e$ down the two columns, and
\[
\mathsf P(S)=\int_{[U(Y_0)]}F^Y_S(y')(h)\,F^{\cOtY}_S(\varphi)\bigl(\iota(h)g_0\bigr)\,dh ,\qquad\iota(h)=\operatorname{diag}(h,1),
\]
so that $\cOP_{\rm first}(\Psi;(\vartheta,y',\varphi);g_0)=\sum_S\Psi(S)\mathsf P(S)$ (\cref{p6:red:def:gridperiod} with $l=0$).

\begin{lemma}[\AnalysisTag{ANA}\enspace translating a tuple]\label{p6:gf:translate}
Let $g$ be a family on the nodes of the first path with $g_{Y_m}=1$, $g_{\cOtY^m_0}\equiv1\bmod\cOb$ and $g_{\cOtY^0_0}=\operatorname{diag}(g_{Y_0},1)$. Then
$\mathsf P(g\cdot S)=\chi_\Gamma(g)\,\mathsf P(S)$ for every tuple $S$.
\end{lemma}

\begin{proof}
Choose $k_p\in K_0(p)$ reducing to $g_p$ at every node, with $k_{Y_m}=1$ and $k_{\cOtY^0_0}=\iota(k_{Y_0})$; then $k_{\cOtY^m_0}\in K(\cOb)$. Let $F_i$ be the
image of $y'$ at $Y_i$ under the transposed lifts by $(g\cdot S)_e$, and $F'_i$ that for $S$. We show by descending induction on $i$ that
$F_i(\,\cdot\,k_{Y_i})=c_iF'_i$ with $c_i=\prod_{j=i}^{m-1}\chi_{e^Y_j}(\det g_{Y_{j+1}}/\det g_{Y_j})$. For $i=m$, $k_{Y_m}=1$ and $c_m=1$. For $i<m$,
$F_i=L^{\mathsf t}_{g_{Y_{i+1}}^{-1}S_eg_{Y_i}}F_{i+1}$ ($e=e^Y_i$); by \cref{p6:gf:equiv} with $k=k_{Y_i}$, $k'=k_{Y_{i+1}}$,
$F_i(\,\cdot\,k_{Y_i})=\chi_e(\det g_{Y_{i+1}}/\det g_{Y_i})\,L^{\mathsf t}_{S_e}\bigl(F_{i+1}(\,\cdot\,k_{Y_{i+1}})\bigr)=c_iF'_i$, by the induction hypothesis
and linearity. The same argument down the column of $\cOtY$ starts from $\varphi(\,\cdot\,k_{\cOtY^m_0})=\varphi$ (level $K(\cOb)$) and gives
$\tilde F_0(\,\cdot\,\iota(k_{Y_0}))=\tilde c_0\tilde F'_0$ with $\tilde c_0=\prod_j\chi_{e^{\cOtY}_j}(\det g_{\cOtY^{j+1}_0}/\det g_{\cOtY^j_0})$; and $c_0\tilde c_0=\chi_\Gamma(g)$.
Since $g_0$ is real and $\iota(k_{Y_0})$ finite, $\iota(h)g_0\iota(k_{Y_0})^{-1}=\iota(hk_{Y_0}^{-1})g_0$. Hence
$\mathsf P(g\cdot S)=\int F_0(h)\tilde F_0(\iota(h)g_0)\,dh=\chi_\Gamma(g)\int F'_0(hk_{Y_0}^{-1})\tilde F'_0(\iota(hk_{Y_0}^{-1})g_0)\,dh=\chi_\Gamma(g)\mathsf P(S)$, the last
step by the substitution $h\mapsto hk_{Y_0}$ (right invariance of the quotient measure; the integrand is left $\Gamma_{Y_0}$-invariant and integrable).
\end{proof}

\begin{proof}[Proof of \cref{p6:red:prop:first}]
Let $g_0$ and $\cOres=\cOres_{g_0}$ be as in \cref{p6:red:prop:reached}.

\emph{Step 1: unfolding.} By \cref{p6:red:lem:adjoint}, the left side equals $\langle\overline{\Theta^\sharp_\vartheta y'},\cOres\varphi\rangle$, and
$\overline{\Theta^\sharp_\vartheta y'}$ has level $K(\cOm_0(\vartheta))$ and type $\varsigma$; by \cref{p6:red:lem:restriction} it equals
$\int_{[U(Y_0)]}(\Theta^\sharp_\vartheta y')(h)\,(\Theta^\flat\varphi)(\iota(h)g_0)\,dh$. The transposed lift along $e^Y_i$ in $\Theta^\sharp_\vartheta$ carries the
weight $[K_0:K_{Y_i}(\vartheta)]=\#GL_{n_i}(\cO_E/\cOm_0)$ (Part~III, \xlab{p3:def:lift}; $\cOm_0=\prod_{w\in\mathcal P}w$), and that along $e^{\cOtY}_i$ in $\Theta^\flat$ the
weight $[K_0:K(\cOb)]=\#GL_{\tilde n_i}(\cO_E/\cOb)$. By \cref{p6:red:lem:unfold} in both columns and multilinearity,
\begin{equation}\label{p6:gf:eq:first1}
    \begin{aligned}
&\int y'\,\Theta_\vartheta(\cOres\varphi)=N_1\sum_S\Psi^1(S)\,\mathsf P(S),\\
&N_1=\prod_{i<m}\#GL_{n_i}(\cO_E/\cOm_0)\,\#GL_{\tilde n_i}(\cO_E/\cOb),
\quad\Psi^1=\prod_e\epsilon_e,
    \end{aligned}
\end{equation}
where $\epsilon_e(S_e)=1$ if and only if $S_e$ reduces to the inclusion modulo $\cOm_0$ (edges $e^Y_i$), resp.\ modulo $\cOb$ (edges $e^{\cOtY}_i$).

\emph{Step 2: the levels and the symmetrization.} Put $H_p=\{1\}$ for the nodes $p=Y_i$ and $H_p=\ker(GL_{\tilde n_i}(R)\to GL_{\tilde n_i}(\cO_E/\cOb))$ for
$p=\cOtY^i_0$ ($0\le i\le m$). (i) \emph{$\Psi^1$ is invariant under $H$:} if $h_p\in H_p$ for all nodes, then $\chi_\Gamma(h)\Psi^1(h\cdot S)=\Psi^1(S)$. Indeed, on
the edges of grid $Y$, $h=1$ at both ends. On $e=e^{\cOtY}_i$, $h_q^{-1}S_eh_p\equiv S_e\bmod\cOb$, so $\epsilon_e$ is unchanged, and
$\chi_e(\det h_q/\det h_p)=1$ because $\psi_e$ lives at the chosen places, where $\det h\equiv1$. (ii) Let
$X=\prod_{i<m}GL_{n_i}(R)\times\prod_{0<i<m}GL_{\tilde n_i}(R)/H_{\cOtY^i_0}$, fix representatives $s(\cdot)$ of the cosets, and for $x\in X$ let $\mathrm{fam}(x)$ be the
family with $\mathrm{fam}(x)_{Y_i}=x_{Y_i}$ ($i<m$), $\mathrm{fam}(x)_{\cOtY^i_0}=s(x_{\cOtY^i_0})$ ($0<i<m$), $\mathrm{fam}(x)_{\cOtY^0_0}=\operatorname{diag}(x_{Y_0},1)$, and
$1$ at $Y_m$, $\cOtY^m_0$. Define
\[
\Psi^0_\vartheta(S)=\sum_{x\in X}\chi_\Gamma(\mathrm{fam}(x))\,\Psi^1(\mathrm{fam}(x)\cdot S).
\]
(iii) \emph{Its period.} $\mathrm{fam}(x)$ satisfies the hypotheses of \cref{p6:gf:translate}, and $S\mapsto\mathrm{fam}(x)\cdot S$ is a bijection of the tuples; so
$\sum_S\chi_\Gamma(\mathrm{fam}(x))\Psi^1(\mathrm{fam}(x)\cdot S)\mathsf P(S)=\sum_{S'}\Psi^1(S')\,\chi_\Gamma(\mathrm{fam}(x))\mathsf P(\mathrm{fam}(x)^{-1}\cdot S')=
\sum_{S'}\Psi^1(S')\mathsf P(S')$, using $\mathsf P(S')=\chi_\Gamma(\mathrm{fam}(x))\mathsf P(\mathrm{fam}(x)^{-1}\cdot S')$ (\cref{p6:gf:translate} applied to $\mathrm{fam}(x)^{-1}\cdot S'$).
Hence $\cOP_{\rm first}(\Psi^0_\vartheta)=\#X\cdot\sum_S\Psi^1(S)\mathsf P(S)$.

\emph{Step 3: $\Psi^0_\vartheta$ is a path datum with bound $\#R^{8n_m^2m}$.} It depends only on the matrices on the edges of the first path.
\emph{Invariance.} Let $g$ be admissible (\cref{p6:red:def:pathdata}(a)). Left multiplication by $g_p$ permutes $GL(R)$ and the cosets of the normal
subgroup $H_p$; let $\sigma\colon X\to X$ be this permutation (componentwise). Then $h:=\mathrm{fam}(\sigma x)^{-1}g\,\mathrm{fam}(x)$ (componentwise) has $h_p\in H_p$
at every node: $h=1$ at $Y_i$, $i<m$; $h=g_{Y_m}=1$ at $Y_m$; $h\in H$ at $\cOtY^i_0$, $0<i<m$, by the choice of $\sigma$; $h=g_{\cOtY^m_0}\in H$ at $\cOtY^m_0$; and at
$\cOtY^0_0$, $h=\operatorname{diag}((g_{Y_0}x_{Y_0})^{-1}g_{Y_0}x_{Y_0},1)=1$, using $g_{\cOtY^0_0}=\operatorname{diag}(g_{Y_0},1)$. With the composition rule,
\begin{equation*}
    \begin{aligned}
\chi_\Gamma(g)\Psi^0_\vartheta(g\cdot S)&=\sum_x\chi_\Gamma(g\,\mathrm{fam}(x))\Psi^1((g\,\mathrm{fam}(x))\cdot S)\\
&=\sum_x\chi_\Gamma(\mathrm{fam}(\sigma x))\,\chi_\Gamma(h)\Psi^1\bigl(h\cdot(\mathrm{fam}(\sigma x)\cdot S)\bigr)=\Psi^0_\vartheta(S)
    \end{aligned}
\end{equation*}
by (i) and the substitution $x\mapsto\sigma x$. \emph{Left inverses.} If $\Psi^0_\vartheta(S)\ne0$, some $x$ has $\Psi^1(\mathrm{fam}(x)\cdot S)\ne0$; for a twisted edge
$e=e^Y_i$ this says $x_{q}^{-1}S_ex_{p}\equiv\mathrm{incl}\bmod\cOm_0$ (with $x_{Y_m}=1$), which has a left inverse $L$ modulo $\cOm$ by \cref{p6:red:lem:unfold} (grid $Y$);
then $x_pLx_q^{-1}$ is a left inverse of $S_e$. \emph{Values.} Each term is $0$ or a value of the characters $\chi_e$ of the finite group $R^\times$, a root of
unity; there are $\#X\le\prod_{i<m}\#R^{n_i^2}\#R^{\tilde n_i^2}\le\#R^{2m(2n_m)^2}=\#R^{8n_m^2m}$ terms ($n_i,\tilde n_i\le2n_m$).

\emph{Step 4: the constant.} $\#X=\prod_{i<m}\#GL_{n_i}(R)\cdot\prod_{0<i<m}\#GL_{\tilde n_i}(\cO_E/\cOb)$, since $GL_{\tilde n_i}(R)\to GL_{\tilde n_i}(\cO_E/\cOb)$ is onto.
By \eqref{p6:gf:eq:first1} and Step~2(iii),
\[
\int y'\,\Theta_\vartheta(\cOres\varphi)=\frac{N_1}{\#X}\,\cOP_{\rm first}(\Psi^0_\vartheta)=\#GL_{r+1}(\cO_E/\cOb)\prod_{i<m}\frac{\#GL_{n_i}(\cO_E/\cOm_0)}{\#GL_{n_i}(\cO_E/\cOm)}\;
\cOP_{\rm first}(\Psi^0_\vartheta).
\]
By the Chinese remainder theorem $\cO_E/\cOm=\prod_{w\mid\pi_M}\cO_E/w^b\times\prod_{w\in Q}\cO_E/w$ and $\cO_E/\cOm_0=\prod_{w\mid\pi_M}\mathbb F_w\times\prod_{w\in Q}\cO_E/w$; the
factors at $Q$ cancel, and $\#GL_n(\cO_E/w^b)=\#\mathbb F_w^{(b-1)n^2}\#GL_n(\mathbb F_w)$ (reduction is onto, with kernel $1+M_n(w/w^b)$). The chosen places are
$2f$ places of degree one, $f$ above each of $p_0,p_1$ (Part~II, \xlab{lem:data-basic}(j)), so $\prod_{w\mid\pi_M}\#\mathbb F_w=M^f$ and
\[
\alpha_1:=\#GL_{r+1}(\cO_E/\cOb)\cdot M^{-f(b-1)\sum_{i<m}(r+it)^2},
\]
which does not depend on $\vartheta$, $y'$ or $\varphi$.
\end{proof}

\begin{remark}[dependencies and attribution]\label{p6:gf:rem:firstdeps}
The proof uses Part~III, \xlab{p3:lem:weilformulas}(W1),(W3) and \xlab{p3:cor:datumscalar}(a) (through the base items (B2), (B5) of \xlab{p3:gf:lem:base} and
\xlab{p3:gf:lem:splitplace}, proved), \xlab{p3:lem:liftconv} (through \xlab{p3:lem:moderate}, proved), \xlab{p3:def:weilrep}(c), \xlab{p3:lem:levelplaces},
\xlab{p3:def:lift}; from this Part \cref{p6:red:lem:adjoint}, \cref{p6:red:lem:restriction}, \cref{p6:red:lem:unfold} and the Moves paragraph of
\cref{p6:red:ss:grids} (forms move to forms of the node types: Part~III, \xlab{p3:prop:thetagen}, with no open box; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2)); $g_0$ and the
surjectivity of $\cOres$ come from \cref{p6:red:prop:reached} (\cref{p6:red:lem:flatonto}, Part~VI, with the inputs declared in its proof; the cusp estimate, Part~III, \xlab{p6:gf:cusp}; and the inputs listed in the Dependencies paragraph after \cref{p6:red:prop:reached}:
Part~III's (FJ2), proved there, and Part~III's \xlab{p3:prop:cuspidal}, whose rapid decay and finite dimension are proved there); \cref{p6:red:lem:restriction} uses \xlab{p3:prop:dsfacts}(b)
(with \xlab{p3:gf:sutou}, proved). The symmetrisation of an indicator over
cosets of a level to obtain an invariant function is a standard averaging device; nothing here is taken from a source beyond Part~III.
\end{remark}
 
\subsection{Step 3: turns}\label{p6:red:ss:turns}
The square law is used in the following form, for the moves of \cref{p6:red:ss:grids}. Fix a square $(a,b)$ of one grid, let
$n_1,n_2,n,n'$ be the index sets of the corners $U_1=(a,b+1)$, $U_2=(a+1,b)$, $A'=(a,b)$, $A=(a+1,b+1)$, and fix a bijection
$\sigma\colon n\sqcup n'\to n_1\sqcup n_2$. For $k\in GL_{n_1\sqcup n_2}(\cOR_\vartheta)$ let $y_k$ be the columns of $k$ indexed by
$\sigma(n)$ (an $(n_1\sqcup n_2)\times n$ matrix) and $x_k$ the rows of $k^{-1}$ indexed by $\sigma(n')$. Functions $\Phi$ of
$n'\times(n_1\sqcup n_2)$ matrices and $\Psi$ of $(n_1\sqcup n_2)\times n$ matrices are \emph{matched} for a character $\chi$ of
$\cOR_\vartheta^\times$ if $\Phi$ vanishes off the matrices $x_k$, $\Psi$ off the matrices $y_k$, and $\Phi(x_k)=\chi(\det k)\Psi(y_k)$
for all $k$.

\begin{theorem}[\NumberTag{ALG}\enspace square law, matched form; the form of \cref{p6:thm:onesquare} used here]\label{p6:red:hyp:squarelaw}
For each square $(a,b)$ of either grid there are $\kappa\in\C$ and $c\colon\Tm\to\C^\times$ with
$|c(\vartheta)|^2=C\,\Lprod(\nu,t)\cdot\Nm\cOm(\vartheta)^{e}$ \textup{(}$C>0$, $e\in\Z$ independent of $\vartheta$; $\nu$ as in
\cref{p6:red:lem:squarecond}\textup{)} such that for every $\vartheta$, every form $f$ at $U_1$ and every linear form $\lambda$ on
forms at $U_2$: with $L(x)=\lambda(\text{transposed lift by }x_2\circ\text{lift by }x_1)(f)$ through $A$ and
$L'(y)=\lambda(\text{lift by }y_2\circ\text{transposed lift by }y_1)(f)$ through $A'$ \textup{(}$x_1,x_2$ the column blocks of $x$,
$y_1,y_2$ the row blocks of $y$\textup{)}, one has $L(kx)=\chi(\det k)L(x)$, $L'(yk)=\chi(\det k)L'(y)$, and
\[
\sum_y\Psi(y)L'(y)=\frac{\kappa}{c(\vartheta)}\sum_x\Phi(x)L(x)\qquad\text{for all matched }\Phi,\Psi,
\]
where $\chi$ is the inverse of the product of the residue characters of the two edges at $A'$.
\end{theorem}
This is \cref{p6:ex:thm:onesquare} of \cref{p6:sec:exchange} (the matched form of the square law), specialised to the squares of the grids.
In the notation of the opening, $c$ is the scalar of \cref{p6:thm:onesquare} for this square; $\Lprod(\nu,t)$ involves the
$L$-values $L^{S\cup Q}(s,\nu^{\pm1})$, $1\le s\le t$, so by \cref{p6:red:def:ratio}, $|c(\vartheta)/c(1)|^2=
\Nm Q(\vartheta)^{e}\cOT_{a,b}(\vartheta)^2$ in grid $Y$ (and $\cOT_{b,a}$ in grid $\cOtY$, with the roles of the indices exchanged),
up to the normalisation of residue-field factors in $\Lprod$, which are powers of $\Nm Q$.

\begin{lemma}[\NumberTag{LIN}\enspace matched data]\label{p6:red:lem:matched}
Let a turn at a square $(a,b)$ replace $\Gamma'$ by $\Gamma$, and let $\Psi'$ be a path datum on $\Gamma'$ with bound $N$. There is a
path datum $\Psi$ on $\Gamma$ with bound $N$ \textup{(}off the diagonal\textup{)} or $N\cdot\#\cOR_\vartheta^{2n_m}$ \textup{(}on the
diagonal\textup{)} such that, for every fixed choice of the matrices on the edges outside the square, the functions of the two
matrices on the old sides \textup{(}after a Fourier transform in the column of the added line, on the diagonal\textup{)} and on
the new sides are matched for the character $\chi$ of \cref{p6:red:hyp:squarelaw}.
\end{lemma}

\emph{The statement in detail.} Write $R=\cOR_\vartheta$. For a turn at a square $(a,b)$, $a<b$, of one grid let $U_1=(a,b+1)$, $U_2=(a+1,b)$, $A'=(a,b)$,
$A=(a+1,b+1)$, with index sets $n_1,n_2,n,n'$ ($\#n_1+\#n_2=\#n+\#n'$), and put $\tilde A'=A'$, $\tilde A=A$, $T=\emptyset$. For the turn at the
diagonal square $(l,l)$ let $A'=Y^l_l$, $U_1=Y^l_{l+1}$, $A=Y^{l+1}_{l+1}$ (grid $Y$), $U_2=\cOtY^{l+1}_l$, identified with $Y^{l+1}_l$ by
\cref{p6:red:con:grids}(d), $\tilde A'=\cOtY^l_l=A'\oplus T$, $\tilde A=\cOtY^{l+1}_{l+1}=A\oplus T$ (grid $\cOtY$), where $T$ is the added line ($\#T=1$). In both cases
the old path $\Gamma'$ has the edges $e_1\colon A'\to U_1$ and $e_2\colon\tilde A'\to U_2$ in the square, the new path $\Gamma$ the edges $f_1\colon U_1\to A$
and $f_2\colon U_2\to\tilde A$, and all other edges $\mathrm{Ed}_o$ are common to $\Gamma$ and $\Gamma'$. A tuple on $\Gamma'$ is $(S_o,y,v)$: $S_o$ on $\mathrm{Ed}_o$,
$S_{e_1}=y_1$, $S_{e_2}=(y_2\mid v)$ with $y=\binom{y_1}{y_2}\in M_{(n_1\sqcup n_2)\times n}(R)$ and $v\in M_{n_2\times T}(R)$; a tuple on $\Gamma$ is $(S_o,x,v')$:
$S_{f_1}=x_1$, $S_{f_2}=\binom{x_2}{v'}$ with $x=(x_1\ x_2)\in M_{n'\times(n_1\sqcup n_2)}(R)$, $v'\in M_{T\times n_2}(R)$. Let $\chi_e$ be the residue
character of an edge and $\chi=(\chi_{e_1}\chi_{e_2})^{-1}$, the character of \cref{p6:red:hyp:squarelaw} (on the diagonal, $e_2$ has the residue character of the edge
$Y^l_l\to Y^{l+1}_l$ of grid $Y$, both being untwisted edges from index $l$ to $l+1$). Fix any additive character $\psi$ of $R$ and put, for a function $\Psi'$ of tuples
on $\Gamma'$,
\[
\hat\Psi'(S_o,y,v')=\sum_{v\in M_{n_2\times T}(R)}\psi\bigl(\tr(v'v)\bigr)\,\Psi'(S_o,y,v)\qquad(\hat\Psi'=\Psi'\ \text{if}\ T=\emptyset).
\]
We prove \cref{p6:red:lem:matched} in the following form: \emph{for a path datum $\Psi'$ on $\Gamma'$ with bound $N$, the function $\Psi$ on tuples of $\Gamma$
defined in step 2 is a path datum on $\Gamma$ with bound $N\cdot\#R^{\#n_2\#T}$, and for all $S_o$, $v'$ the functions $x\mapsto\Psi(S_o,x,v')$ and
$y\mapsto\hat\Psi'(S_o,y,v')$ are matched for $\chi$.} As $\#n_2\le2n_m$, the bound is $N$ off the diagonal and at most $N\#R^{2n_m}$ on it.

\begin{proof}[Proof of \cref{p6:red:lem:matched}]
Fix the bijection $\sigma\colon n\sqcup n'\to n_1\sqcup n_2$ of \cref{p6:red:ss:turns}, and for $k\in\mathrm{GL}_{n_1\sqcup n_2}(R)$ let $y_k$ (columns $\sigma(n)$ of $k$) and $x_k$
(rows $\sigma(n')$ of $k^{-1}$) be as there.

\emph{Step 1: linear algebra over $R$.}
(P1) \emph{A matrix $y\in M_{p\times q}(R)$ with a left inverse is the first $q$ columns of an invertible matrix.} By the Chinese remainder theorem $R=\prod_w\cO_E/w^{e_w}$
is a finite product of local rings, and it suffices to treat a local ring $R_w$ with residue field $k_w$. The reduction $\bar y$ has a left inverse, so its
columns are independent over $k_w$; complete them by columns $\bar z$ to a basis, lift $\bar z$ to $z$; then $\det(y\mid z)$ is a unit modulo the maximal ideal,
hence a unit. In particular (by renumbering with $\sigma$) every $y\in M_{(n_1\sqcup n_2)\times n}(R)$ with a left inverse is some $y_k$.
(P2) \emph{If $x_k=x_{k'}$, then $y_{k'}=y_kh$ with $h\in\mathrm{GL}_n(R)$ and $\det k'=\det k\det h$.} In the block decomposition by $\sigma$ write $k=(Y\ Z)$ (columns $\sigma(n)$,
$\sigma(n')$) and $k^{-1}=\binom{U}{X}$ (rows $\sigma(n)$, $\sigma(n')$), and likewise $k'=(Y'\ Z')$, with $X'=X$. Then $k^{-1}k'=\bigl(\begin{smallmatrix}UY'&UZ'\\XY'&XZ'\end{smallmatrix}\bigr)$
and $XY'=X'Y'=0$, $XZ'=X'Z'=1$; this block triangular matrix is invertible, so $h:=UY'$ is invertible with $\det h=\det k'/\det k$, and
$Y'=k(k^{-1}Y')=Yh$.
(P3) \emph{If the rows $n_1$ of $y_k$ have a left inverse, so have the columns $n_2$ of $x_k$; likewise with $1,2$ exchanged.} Let $L y_1=1$ ($y_1$ the rows $n_1$ of
$y_k$) and $s=(L\ 0)\in M_{n\times(n_1\sqcup n_2)}(R)$, so $sy_k=1$. The square matrix $P=\binom{s}{x_k}$ satisfies $Pk=\bigl(\begin{smallmatrix}1&*\\0&1\end{smallmatrix}\bigr)$
(columns $\sigma(n),\sigma(n')$), so $P$ is invertible. Reading $P^{-1}P=1$ in the rows and columns $n_2$, where $s$ vanishes, gives $L'\,(x_k)_{\cdot,n_2}=1$ with $L'$ the
rows $n_2$ of $P^{-1}$ and its columns belonging to the rows of $x_k$ in $P$.

\emph{Step 2: the definition of $\Psi$.} Put $\Psi(S_o,x,v')=\chi(\det k)\,\hat\Psi'(S_o,y_k,v')$ if $x=x_k$ for some $k$, and $0$ otherwise. \emph{Well defined.} Let $h\in\mathrm{GL}_n(R)$ and
let $g$ be the family equal to $h$ at $A'$, to $h\oplus1_T$ at $\tilde A'$ and to $1$ elsewhere; it is admissible ($A'$ is neither a start node nor, off the diagonal, a
diagonal node; on the diagonal $g_{\tilde A'}=g_{A'}\oplus1$ as required). In $\Gamma'$ the node $A'$ (and $\tilde A'$) is an endpoint only of $e_1$, $e_2$, so $g$ sends
$(S_o,y,v)$ to $(S_o,yh,v)$ with factor $\chi_{\Gamma'}(g)=\chi_{e_1}(\det h)^{-1}\chi_{e_2}(\det h)^{-1}=\chi(\det h)$. The invariance of $\Psi'$ gives
$\chi(\det h)\Psi'(S_o,yh,v)=\Psi'(S_o,y,v)$, hence the same for $\hat\Psi'$. If $x_k=x_{k'}$, (P2) gives
$\chi(\det k')\hat\Psi'(S_o,y_{k'},v')=\chi(\det k)\chi(\det h)\hat\Psi'(S_o,y_kh,v')=\chi(\det k)\hat\Psi'(S_o,y_k,v')$.

\emph{Step 3: matched.} By definition $\Psi(S_o,\cdot,v')$ vanishes off the $x_k$ and $\Psi(S_o,x_k,v')=\chi(\det k)\hat\Psi'(S_o,y_k,v')$. If $\hat\Psi'(S_o,y,v')\ne0$, then
$\Psi'(S_o,y,v)\ne0$ for some $v$, so the matrices of $(S_o,y,v)$ on the twisted edges have left inverses. One of $e_1,e_2$ is twisted (in grid $Y$ the vertical
$e_1$, in grid $\cOtY$ the horizontal $e_2$, on the diagonal $e_1$), so $y_1$ (in grid $Y$ and on the diagonal) or $y_2$ (in grid $\cOtY$, where $T=\emptyset$) has a left inverse, hence $y$; by (P1) $y=y_k$
for some $k$. So the two functions are matched for $\chi$.

\emph{Step 4: $\Psi$ is a path datum.} (i) It depends only on the matrices on $\mathrm{Ed}(\Gamma)$. (ii) \emph{Values.} $\chi(\det k)$ and the values of $\psi$ are
roots of unity ($R$ is finite), so a non-zero value is a sum of at most $\#R^{\#n_2\#T}N$ roots of unity. (iii) \emph{Support.} If $\Psi(S_o,x,v')\ne0$, then
$x=x_k$ and $\Psi'(S_o,y_k,v)\ne0$ for some $v$; so the matrices of $S_o$ on twisted edges and the twisted one of $y_1$, $(y_2\mid v)$ have left inverses. The
twisted new edge is opposite to the twisted old edge ($f_2$ to $e_1$, both vertical, in grid $Y$ and on the diagonal, where $f_2$ is a horizontal edge of
grid $\cOtY$; $f_1$ to $e_2$, both horizontal, in grid $\cOtY$), and by (P3) its block $x_2$, resp.\ $x_1$, has a left inverse; on the diagonal $\binom{x_2}{v'}$ then
has the left inverse $(L'\ 0)$. (iv) \emph{Invariance.} Let $g$ be admissible, $g_{U}=g_{U_1}\oplus g_{U_2}$ on $n_1\sqcup n_2$. Then $g$ sends $(S_o,x,v')$ to
$(g\cdot S_o,\ g_A^{-1}xg_U,\ v'g_{U_2})$, since $g_{\tilde A}=g_A\oplus1_T$. If $x=x_k$, then $g_A^{-1}x_kg_U=x_{k'}$ for $k'=g_U^{-1}k\,D$, where $D$ is $1$ on
$\sigma(n)$ and $g_A$ on $\sigma(n')$; $y_{k'}=g_U^{-1}y_k$ and $\det k'=\det k\det g_A/\det g_U$; and $x$ is of the form $x_k$ iff $g_A^{-1}xg_U$ is. Let $g'$ be $g$
with $1$ put at $A'$ and $\tilde A'$; it is admissible, and it sends $(S_o,y,u)$ to $(g\cdot S_o,g_U^{-1}y,g_{U_2}^{-1}u)$ with
$\chi_{\Gamma'}(g')=\chi_o(g)\chi_{e_1}(\det g_{U_1})\chi_{e_2}(\det g_{U_2})$, $\chi_o(g)$ the product over $\mathrm{Ed}_o$. Substituting $v=g_{U_2}^{-1}u$ in the Fourier sum,
\[
\hat\Psi'(g\cdot S_o,g_U^{-1}y,v'g_{U_2})=\sum_u\psi(\tr(v'u))\,\Psi'(g\cdot S_o,g_U^{-1}y,g_{U_2}^{-1}u)=\chi_{\Gamma'}(g')^{-1}\hat\Psi'(S_o,y,v').
\]
Hence $\Psi(g\cdot S)=\chi(\det g_A)\chi(\det g_U)^{-1}\chi_{\Gamma'}(g')^{-1}\Psi(S)$ for $S=(S_o,x_k,v')$ (and both sides vanish for the other $x$). Opposite edges have the
same residue character, $\chi_{f_1}=\chi_{e_2}$ and $\chi_{f_2}=\chi_{e_1}$: an edge from index $j$ to $j+1$ carries $\mu^0_{j+1}$, times $\vartheta^{j+1}$ exactly when it is
twisted, and opposite edges have the same index step and are both twisted or both untwisted (on the diagonal see the check of opposite pairs above). With
$\chi=(\chi_{e_1}\chi_{e_2})^{-1}$ the factor is
\[
\chi_o(g)^{-1}\,\chi_{e_1}\Bigl(\frac{\det g_{U_2}}{\det g_A}\Bigr)\chi_{e_2}\Bigl(\frac{\det g_{U_1}}{\det g_A}\Bigr)
=\Bigl(\chi_o(g)\,\chi_{f_1}\Bigl(\frac{\det g_A}{\det g_{U_1}}\Bigr)\chi_{f_2}\Bigl(\frac{\det g_{\tilde A}}{\det g_{U_2}}\Bigr)\Bigr)^{-1}=\chi_\Gamma(g)^{-1},
\]
using $\det g_{\tilde A}=\det g_A$. So $\chi_\Gamma(g)\Psi(g\cdot S)=\Psi(S)$.
\end{proof}

\begin{remark}\label{p6:gf:matched:rem}
\emph{Relation to the formal proof.} This is the formal proof's argument (the ``turned datum'' is the match of the column Fourier transform), organised as
three facts (P1)--(P3) of linear algebra over $R$ and two computations. (P1) is where the structure of $R=\cO_E/\cOm(\vartheta)$ enters (the formal proof uses the
equivalent property that $R$ is a ``valuation pair'' ring). The opposite-edge pairs on the diagonal are $f_1=Y^l_{l+1}\to Y^{l+1}_{l+1}$ with $e_2=\cOtY^l_l\to\cOtY^{l+1}_l$
(untwisted, index $l\to l+1$) and $f_2=\cOtY^{l+1}_l\to\cOtY^{l+1}_{l+1}$ with $e_1=Y^l_l\to Y^l_{l+1}$ (twisted in their grids, index $l\to l+1$). The character $\psi$ is
arbitrary here; \cref{p6:red:prop:turn} uses the one of the line reversal.
\end{remark}
 
\begin{proposition}[\NumberTag{ALG}\enspace one turn]\label{p6:red:prop:turn}
For each square there is $c\colon\Tm\to\C^\times$ with $|c(\vartheta)|^2=C\,\Nm Q(\vartheta)^{e}\,\cOT(\vartheta)^2$
\textup{(}$C>0$, $e\in\Z$; $\cOT=\cOT_{a,b}$ for a square $(a,b)$ of grid $Y$ or on the diagonal, $\cOT=\cOT_{b,a}$ for a square
$(a,b)$ of grid $\cOtY$\textup{)} such that every turn at that square, $\Gamma'\to\Gamma$, transfers periods with factor
$\#\cOR_\vartheta^{2n_m}$ and constant $c$.
\end{proposition}
\begin{proof}[Proof off the diagonal]
Let $\Psi'$ be given and $\Psi$ as in \cref{p6:red:lem:matched}. Fix $\vartheta$, a triple $x$ and $g$. In
$\cOP_{\Gamma'}(\Psi';x;g)$ group the tuples by their matrices outside the square. The form arriving at $U_1=(a,b+1)$ along the
part of the half before the square depends only on matrices outside the square; so does the linear form $\lambda$ on forms at
$U_2$ obtained by continuing from $U_2$ to $(l,l)$ and pairing with the other half. For fixed outer matrices, the inner sum is
$\sum_y\Psi'(\dots,y,\dots)L'(y)$; by \cref{p6:red:hyp:squarelaw} it equals $(\kappa/c)\sum_x\Psi(\dots,x,\dots)L(x)$. Summing over
the outer matrices, $\cOP_{\Gamma'}(\Psi';x;g)=(\kappa/c(\vartheta))\cOP_\Gamma(\Psi;x;g)$. If $\Psi\propto_\Gamma\Xi$, i.e.
$\cOP_\Gamma(\Psi;x;g)=\beta(g)\Xi(x)$, then $\cOP_{\Gamma'}(\Psi';x;g)=\kappa\beta(g)\,\Xi(x)/c(\vartheta)$, i.e.\ $\Psi'\propto_{\Gamma'}\Xi/c$.
The modulus of $c$ is that of \cref{p6:red:hyp:squarelaw}, with $\Nm\cOm=\Nm\cOb\cdot\Nm Q$ and $\Nm\cOb$ a constant.
\end{proof}

\emph{Set-up on the diagonal.} Let $l<m$, $S=Y^{l+1}_l$, identified with $\cOtY^{l+1}_l$ by \cref{p6:red:con:grids}(d), and let $T$, $T'$ be the lines
$\cOtY^l_l\ominus Y^l_l$ and $\cOtY^{l+1}_{l+1}\ominus Y^{l+1}_{l+1}$. We use frames of $\cOtY^l_l$, $\cOtY^{l+1}_{l+1}$ in which the isometries of
\cref{p6:red:con:grids}(d) are $h\mapsto\operatorname{diag}(h,1)$ (a renumbering of the frame of a diagonal space); then $\cOtY^l_l=A'\oplus T$ and
$\cOtY^{l+1}_{l+1}=A\oplus T'$ are orthogonal sums in the coordinates of \xlab{p3:def:space}, $T=((-1)^l,x_T)$ and $T'=((-1)^{l+1},x_{T'})$ with $x_{T,\tau}=x_{T',\tau}=1$
and $x_{T,f},x_{T',f}\in\{1,\nu\}$ (\xlab{p3:def:space}; for $l=0$, $T=(1,1)$). A turn at $(l,l)$ replaces $\Gamma'$ by $\Gamma$; both contain two halves $q_Y$, $q_{\cOtY}$
from $(0,m)$ to $(l,l+1)$, with edges $\mathrm{Ed}_o$, and we use the notation of the proof of \cref{p6:red:lem:matched} (tuples $(S_o,y,v)$ on $\Gamma'$ and
$(S_o,x,v')$ on $\Gamma$; $U_1=Y^l_{l+1}$, $U_2=S$, $A'=Y^l_l$, $A=Y^{l+1}_{l+1}$). For a triple $x=(\vartheta,y',\varphi)$ and $S_o$ let $f=f_{S_o}$ be the conjugate
form arriving at $U_1$ along $q_Y$ and $\phi=\phi_{S_o}$ the form arriving at $S$ along $q_{\cOtY}$ (\cref{p6:red:ss:paths}). Write $\mathrm{T}_{y_1}$,
$\mathrm{L}_{x_1}$ for the transposed lift along $A'\to U_1$ and the lift along $U_1\to A$, and $\mathrm L^\square_{y_2}$, $\mathrm T^\square_{x_2}$ for the lift along
the edge $A'\to S$ and the transposed lift along the edge $S\to A$ of grid $Y$ (the two other sides of the square $(l,l)$ of grid $Y$; these are the moves
of \cref{p6:red:hyp:squarelaw}).

\emph{Line kernels.} For $v\in M_{S\times T}(R)$ and a polynomial $p$ on $\Hom(T,S)_\infty$ let $\theta^{\rm col}_{v,p}(s)$ be the theta kernel of the pair $(T,S)$
(\xlab{p3:def:thetakernel}) with datum $p\otimes\mathbf 1_{v\bmod\cOm(\vartheta)}\otimes(\text{vacuum})$, at the point $(u_\vartheta^{\,l},s)$, $s\in U(S)(\bbA)$, with the theta functional $\theta_W$ of \xlab{p3:def:thetakernel} and
with the characters $1$ on $\det U(S)$ and $b_{e_0}=\mu^0_{l+1}\upsilon^{\rk S/2}$ on $\det U(T)$, where $b_{e_0}$ is the character of the edge
$\cOtY^l_l\to\cOtY^{l+1}_l$ on $\det U(\cOtY^l_l)$ (``Edges and characters'' in \cref{p6:red:ss:grids}; on $\det U(S)$ this edge and the horizontal edge $A'\to S$ of
grid $Y$, with the ceiling, carry the same character, as $\rk A'$ is odd, so their quotient there is $1$). Likewise $\theta^{\rm row}_{v',p'}(s)$, $v'\in M_{T'\times S}(R)$,
is the kernel of the pair $(S,T')$ at $(s,u_\vartheta^{\,l+1})$, with the characters $\upsilon$ on $\det U(S)$ and
$a_{e_2}=\mu^0_{l+1}\vartheta^{l+1}\upsilon^{\rk S/2}$ on $\det U(T')$, the character of the edge $\cOtY^{l+1}_l\to\cOtY^{l+1}_{l+1}$ on $\det U(\cOtY^{l+1}_{l+1})$
(the edges $\cOtY^{l+1}_l\to\cOtY^{l+1}_{l+1}$ and $S\to A$ both carry $\mu^0_{l+1}\vartheta^{l+1}$, twisted). For a real point $z$ of $U(S)$, path data $\Psi'$ on $\Gamma'$, $\Psi$ on $\Gamma$, and polynomials $p,p'$ put
\begin{align*}
I^{\rm col}(\Psi';z,p)(x)&=\sum_{S_o,y,v}\Psi'(S_o,y,v)\int_{[U(S)]}\theta^{\rm col}_{v,p}(s)\,\phi(s)\,\bigl(\mathrm L^\square_{y_2}\mathrm T_{y_1}f\bigr)(sz)\,ds,\\
I^{\rm row}(\Psi;z,p')(x)&=\sum_{S_o,x,v'}\Psi(S_o,x,v')\int_{[U(S)]}\theta^{\rm row}_{v',p'}(s)\,\phi(s)\,\bigl(\mathrm T^\square_{x_2}\mathrm L_{x_1}f\bigr)(sz)\,ds
\end{align*}
(the integrals converge absolutely: the forms are rapidly decreasing and theta kernels of moderate growth, Part~III, \xlab{p3:lem:moderate}).

\begin{lemma}[\NumberTag{AUT}\enspace column seesaw, row seesaw, line reversal]\label{p6:gf:turn:line}
The column and row seesaws, together with line reversal, satisfy the following statements.
\begin{enumerate}[label=(\Alph*)]
\item If for every $z$ and $p$ there is $\beta(z,p)\in\C$ with $I^{\rm col}(\Psi';z,p)(x)=\beta(z,p)\,\Xi(x)$ for all $x$, then $\Psi'\propto_{\Gamma'}\Xi$.
\item If $\Psi\propto_\Gamma\Xi$, then for every $z$ and $p'$ there is $\beta'\in\C$ with $I^{\rm row}(\Psi;z,p')(x)=\beta'\,\Xi(x)$ for all $x$.
\item There are a map $p\mapsto p^\tau$ of polynomials, independent of $\vartheta$, and for each $\vartheta$ an additive character $\psi_\vartheta$ of $R=\cOR_\vartheta$ and
 $c_{\rm line}(\vartheta)\in\C^\times$ with $|c_{\rm line}(\vartheta)|^2\,\#R^{\rk S}=1$, such that
 $\theta^{\rm col}_{v,p}(s)=c_{\rm line}(\vartheta)\sum_{v'}\psi_\vartheta(\tr(v'v))\,\theta^{\rm row}_{v',p^\tau}(s)$ for all $v$, $p$, $s$.
\end{enumerate}
\end{lemma}
\providecommand{\Wrep}{\boldsymbol\omega}
\providecommand{\flad}{\mathrm{ad}}

\begin{proof}[Proof of \cref{p6:gf:turn:line}(C)]
\emph{Conventions.} $\cOm=\cOm(\vartheta)$, $A$ its set of places (split, no two conjugate; $\cOm=\prod_{w\in A}w^{e_w}$), $R=\cO_E/\cOm$, $n_S=\rk S$ (even: $n_S=r+(2l+1)t$
with $r$, $t$ odd). Kernels are formed with the normalised theta functionals of Part~III (\xlab{p3:def:thetakernel}), as in the definition of $\theta^{\rm col}$,
$\theta^{\rm row}$; $\Wrep_{a,b}(g,h)=a(\det h)b(\det g)^{-1}\omega(g,h)$ for a pair $(V_1,V_2)$, $g\in U(V_1)$, $h\in U(V_2)$ (\xlab{p3:def:weilrep}(b)). The
lines $T$, $T'$ are spanned by the last frame vectors of $\cOtY^l_l$, $\cOtY^{l+1}_{l+1}$ (the frames fixed in the set-up on the diagonal, in which the isometries of \cref{p6:red:con:grids}(d) are
$h\mapsto\operatorname{diag}(h,1)$); these are standard diagonal spaces (\cref{p6:red:con:grids}(b)), so
$T=(J_T,x_T)$ with $J_T=(-1)^l$, $x_{T,\tau}=1$ and $x_{T,f}$ a unit with $x_{T,f}\bar x_{T,f}=(-1)^l$, and $T'=(J_{T'},x_{T'})$ likewise with $(-1)^{l+1}$.

\emph{The characters.} By ``Edges and characters'' in \cref{p6:red:ss:grids}, on $\det$ of $U(S)$ the edge $\cOtY^l_l\to\cOtY^{l+1}_l$ carries
$\mu^0_{l+1}\upsilon^{\lfloor\rk\cOtY^l_l/2\rfloor}$ and the horizontal edge $A'\to S$ of grid $Y$ carries $\mu^0_{l+1}\upsilon^{\lceil\rk A'/2\rceil}$; as $\rk A'=r+2lt$ is odd and
$\rk\cOtY^l_l=\rk A'+1$, the quotient is trivial: the column pair $(T,S)$ has $a_{\rm c}=1$ on $\det$ of $U(S)$, and the character $b_{\rm c}=b_{e_0}$ of the set-up (with a weight and a tame part) on $U(T)$.
Likewise, on $\det$ of $U(S)$ the edges $\cOtY^{l+1}_l\to\cOtY^{l+1}_{l+1}$ and $S\to A$ carry $\nu\upsilon^{\lfloor\rk\cOtY^{l+1}_{l+1}/2\rfloor}$ and $\nu\upsilon^{\lfloor\rk A/2\rfloor}$
($\nu=\mu^0_{l+1}\vartheta^{l+1}$), and $\rk A=r+2(l+1)t$ is odd, $\rk\cOtY^{l+1}_{l+1}=\rk A+1$: the row pair $(S,T')$ has $b_{\rm r}=\upsilon$ on $\det$ of $U(S)$, and $a_{\rm r}=a_{e_2}$ on
$U(T')$. So $\theta^{\rm col}_{v,p}(s)=\theta^{T,S}_{1,b_{\rm c}}[\delta_v,p](u_\vartheta^{\,l},s)$ and $\theta^{\rm row}_{v',p'}(s)=\theta^{S,T'}_{a_{\rm r},\upsilon}[\delta_{v'},p'](s,u_\vartheta^{\,l+1})$
in the notation of \cref{p6:gf:fl:mod} ($\delta_v$ the point mass at $v$ modulo $\cOm$).

\emph{Step 1: the flip.} By \cref{p6:gf:fl:mod} with $(V_1,V_2)=(T,S)$, $n_1=1$, $n_2=n_S$, $(a,b)=(1,b_{\rm c})$, $\mathfrak m=\cOm$: with $C_1$, $|C_1|^2(\Nm\cOm)^{n_S}=1$ (normalised
functionals),
\[
\theta^{\rm col}_{v,p}(s)=C_1\,\theta^{S,T^\flat}_{a',\upsilon}\bigl[\widehat{\delta_v},p^\flat\bigr]\bigl(s,\,u_\vartheta^{\,l}s_{\cOm}^{-1}\bigr),\qquad a'=b_{\rm c}^{-1}\upsilon^{n_S},\qquad
\widehat{\delta_v}(\rho)=\psi_{\cOm}\bigl(-\tr(\bar c_0\rho v)\bigr),
\]
$\rho\in M_{1\times n_S}(R)$; the second character is $1^{-1}\upsilon^{n_1}=\upsilon=b_{\rm r}$. Here $T^\flat=(-J_T,\lambda^{-1}x_T)$, $\lambda_f=c_0\alpha/\bar\alpha$ (\cref{p6:gf:fl:def}).

\emph{Step 2: change of point.} $T^\flat$ and $T'$ have the same Hermitian matrix $(-1)^{l+1}$ and the same signs; their points differ by $\sigma=x_{T'}\lambda x_T^{-1}$ (finite
components; $\sigma_\infty=1$): $x_{T'}=\sigma\,x_{T^\flat}$. At the finite places $\sigma\bar\sigma=(-1)^{l+1}(\lambda\bar\lambda)(-1)^{-l}=1$, so $\sigma\in U(1)(\bbA_f)$. In frame coordinates the
pairs $(S,T^\flat)$ and $(S,T')$ have the same datum $(\mathcal W,\beta,\mu,e)$ and the same multiplier (they depend only on the signs), and their rational vectors are
$\Lambda'=\{x_{T'}^{-1}Bx_S\}=\sigma^{-1}\Lambda^\flat$. For $k=\sigma1\in U(T^\flat)(\bbA_f)$ (central), $\omega(1,k)\varrho(y)\omega(1,k)^{-1}=\varrho(\sigma y)$, so
$f\mapsto\theta_{(S,T^\flat)}(\omega(1,k)f)$ is rationally invariant for $\Lambda'$, and it is normalised ($\omega(1,k)$ is unitary); by Part~III, \xlab{p3:gf:prop:theta}(b),
$\theta_{(S,T')}=z\,\theta_{(S,T^\flat)}\circ\omega(1,k)$ with $|z|=1$. (This is the second step of the proof of \cref{p6:gf:fl:conj}, for this $\sigma$.) With the characters,
$\omega(1,k)\Wrep_{a',\upsilon}(s,t)=a'(\sigma)^{-1}\Wrep_{a',\upsilon}(s,\sigma t)$, so for every datum $f$
\[
\theta^{S,T^\flat}_{a',\upsilon}(f)(s,t)=z^{-1}a'(\sigma)\,\theta^{S,T'}_{a',\upsilon}(f)(s,\sigma^{-1}t).
\]

\emph{Step 3: the point $u_\vartheta^{\,l+1}$.} Let $t_\vartheta$ be the generator of $\cOm$ in the definition of $u_\vartheta=\bar t_\vartheta\bar\alpha/(t_\vartheta\alpha)$
(\cref{p6:red:ss:grids}) and $g_{\cOm}$ the idele of \cref{p6:gf:fl:ss} (``Point data modulo an ideal''); $\epsilon=t_\vartheta/g_{\cOm}\in\widehat\cO^\times$, and
$s_{\cOm}=g_{\cOm}/\bar g_{\cOm}$. Then $u_\vartheta=s_{\cOm}^{-1}(\bar\alpha/\alpha)(\bar\epsilon/\epsilon)$ and
\[
\sigma^{-1}u_\vartheta^{\,l}s_{\cOm}^{-1}=\kappa^{-1}u_\vartheta^{\,l+1},\qquad \kappa:=\sigma s_{\cOm}u_\vartheta=c_0\,\frac{x_{T'}}{x_T}\,\frac{\bar\epsilon}\epsilon .
\]
$\kappa$ is a unit at every finite place and $\kappa\bar\kappa=1$ ($c_0\bar c_0=-1$, $x_{T'}\bar x_{T'}=-x_T\bar x_T$), so $\kappa$ lies in the compact subgroup $K_0$ of $U(T')(\bbA_f)$.
By (W1) and (W3) of \xlab{p3:lem:weilformulas} (with $k=1$, $k'=\kappa^{-1}$; $A$ consists of split places, no two conjugate),
$\theta^{S,T'}_{a',\upsilon}[D,p^\flat](s,\kappa^{-1}t)=a'(\kappa)^{-1}\,\theta^{S,T'}_{a',\upsilon}[D\circ(X\mapsto\kappa_RX),p^\flat](s,t)$, $\kappa_R$ the reduction of $\kappa$ modulo
$\cOm$ (a unit of $R$; $U(T')$ is abelian, so $\kappa^{-1}t=t\kappa^{-1}$).

\emph{Step 4: the characters on $U(T')$.} $\Wrep_{a',\upsilon}(s,t)=(a'/a_{\rm r})(t)\,\Wrep_{a_{\rm r},\upsilon}(s,t)$ ($t\in U(T')$, $\det t=t$), so at the fixed point
$t=u_\vartheta^{\,l+1}$ the two kernels differ by the factor $(a'/a_{\rm r})(u_\vartheta^{\,l+1})$, of modulus one.

\emph{Conclusion.} Combining Steps~1--4 and expanding $D=\widehat{\delta_v}\circ(X\mapsto\kappa_RX)$ in point masses ($\tr(\bar c_0\kappa_Rv'v)=\bar c_0\kappa_R\,\tr(v'v)$, $v'v$ being
$1\times1$),
\[
\theta^{\rm col}_{v,p}(s)=c_{\rm line}(\vartheta)\sum_{v'\in M_{1\times n_S}(R)}\psi_\vartheta\bigl(\tr(v'v)\bigr)\,\theta^{\rm row}_{v',p^\tau}(s),\qquad
\psi_\vartheta(x)=\psi_{\cOm}(-\bar c_0\kappa_Rx),\quad p^\tau=p^\flat,
\]
with $c_{\rm line}=C_1z^{-1}a'(\sigma)a'(\kappa)^{-1}(a'/a_{\rm r})(u_\vartheta^{\,l+1})$, so $|c_{\rm line}|^2(\Nm\cOm)^{n_S}=|C_1|^2(\Nm\cOm)^{n_S}=1$, i.e.\ $|c_{\rm line}|^2\#R^{\rk S}=1$.
$\psi_\vartheta$ is an additive character of $R$ ($x\mapsto-\bar c_0\kappa_Rx$ is an additive automorphism of $R$), and $p\mapsto p^\tau=p\circ\flad_\infty^{-1}$ does not depend on
$\vartheta$ (\cref{p6:gf:fl:pair}(e)).
\end{proof}

\noindent\emph{Inherited.} \Cref{p6:gf:fl:mod} and the change of point of \cref{p6:gf:fl:conj} (\cref{p6:gf:fl:ss}; their inputs: Part~III's base items
(B1), (B2) and the split-place model \xlab{p3:gf:lem:splitplace}, through \cref{p6:gf:lem:Amodel}, all proved); (W1), (W3) of
\xlab{p3:lem:weilformulas}. If the kernels are written with Weil's functionals instead of the normalised ones, $|c_{\rm line}|^2\#R^{\rk S}$ is a positive constant depending only
on $S$, $T$, $T'$ (\cref{p6:gf:fl:mod}), and the deduction above is unchanged except that this constant enters $C'$.

\providecommand{\Sm}{\mathcal S}\providecommand{\exmom}{\operatorname{mom}}

\emph{Idea of the proof.} Both statements compare a double integral whose kernel lives on $\Hom(\cOtY,S)$ with one whose kernel is a product of a kernel on
$\Hom(Y,S)$ and a line kernel. For polynomial archimedean data the two agree after a smoothing (the edge property (E2)); both sides are continuous in the
archimedean vector for the norm $\|\cdot\|_1$ of Part~III, and polynomial vectors are dense for it. A family of linear forms that lies on the line $\C\,\Xi$ on a
dense set lies on it everywhere.

\emph{Notation.} For a pair $(V,V')$ of spaces let $X_\infty(V,V')$ be Part~III's archimedean Banach space with norm $\|\cdot\|_1$ (\xlab{p3:lem:moderate}; it is the
archimedean model, see the proof of \xlab{p3:lem:moderate}), and for a polynomial $P$ in the Fock coordinates let $v_P\in X_\infty(V,V')$ be its polynomial Fock vector. For
characters $(a,b)$ ($a$ on $\det$ of $U(V')$, $b$ on $\det$ of $U(V)$, \xlab{p3:def:weilrep}(b)), $w\in X_\infty(V,V')$ and a matrix $X$ modulo $\cOm=\cOm(\vartheta)$ write
$\theta^{V,V'}_{a,b}[w,X](g,h)$ for the theta kernel (\xlab{p3:def:thetakernel}, extended data by \xlab{p3:lem:moderate}(b)) of the datum $w\otimes\mathbf 1_{X\bmod\cOm}\otimes$(vacuum
elsewhere). On $\Gamma$ we write $x'=(x'_1,x'_2)$ for the matrices called $x$ in the set-up, $x$ being the triple. For an edge $e$ let $w_e=P_e\phi^0_\infty$ be its archimedean datum (the joint harmonic of ``Moves'' in \cref{p6:red:ss:grids}) and $(a_e,b_e)$ its characters
(``Edges and characters''). We use the edges
\[
e_0\colon\cOtY^l_l\to S,\quad e_1\colon A'\to S,\quad e_2\colon S\to\cOtY^{l+1}_{l+1},\quad e_3\colon S\to A
\]
($e_0$ vertical in grid $\cOtY$, $e_1$ horizontal in grid $Y$, $e_2$ horizontal in grid $\cOtY$, $e_3$ vertical in grid $Y$). Since $\rk S=r+(2l+1)t$ is even and
$\rk A'=r+2lt$, $\rk A=r+2(l+1)t$ are odd, the rules of ``Edges and characters'' give equalities of characters of $[U(1)]$:
\[
a_{e_0}=a_{e_1},\qquad b_{e_0}=b_{e_1},\qquad a_{e_2}=a_{e_3},\qquad b_{e_2}=b_{e_3}\,\upsilon
\]
($a_{e_0}=\mu^0_{l+1}\upsilon^{\lfloor(\rk A'+1)/2\rfloor}=\mu^0_{l+1}\upsilon^{\lceil\rk A'/2\rceil}=a_{e_1}$, $b_{e_0}=\mu^0_{l+1}\upsilon^{\lfloor\rk S/2\rfloor}=\mu^0_{l+1}\upsilon^{\lceil\rk S/2\rceil}=b_{e_1}$,
$a_{e_2}=a_{e_3}=\nu\upsilon^{\rk S/2}$ and $b_{e_2}=\nu\upsilon^{(\rk A+1)/2}=b_{e_3}\upsilon$ with $\nu=\mu^0_{l+1}\vartheta^{l+1}$; the first and last are the computation in the proof of (C)).
So $\theta^{\rm col}_{v,p}(s)=\theta^{T,S}_{1,b_{e_0}}[v_p,v](u_\vartheta^{\,l},s)$ and $\theta^{\rm row}_{v',p'}(s)=\theta^{S,T'}_{a_{e_2},\upsilon}[v_{p'},v'](s,u_\vartheta^{\,l+1})$.

\begin{lemma}[\NumberTag{LIN}\enspace kernels of a sum of columns, of rows]\label{p6:gf:turn:fact}
Let $V=V_1\oplus V_2$ be an orthogonal sum of spaces in the coordinates of \xlab{p3:def:space} (block-diagonal matrix and point) and $V'$ a space.
\begin{enumerate}[label=(\alph*)]
\item For the pair $(V,V')$ with characters $(a_1a_2,b)$, vectors $w_i\in X_\infty(V_i,V')$ and matrices $X_i$ modulo $\cOm$,
\[
\theta^{V,V'}_{a_1a_2,b}\bigl[w_1\otimes w_2,(X_1\,|\,X_2)\bigr](\operatorname{diag}(g_1,g_2),h)=c\,\theta^{V_1,V'}_{a_1,b}[w_1,X_1](g_1,h)\;\theta^{V_2,V'}_{a_2,b}[w_2,X_2](g_2,h).
\]
\item For the pair $(V',V)$ with characters $(a,b_1b_2)$, $w_i\in X_\infty(V',V_i)$ and matrices $X_i$ modulo $\cOm$,
\[
\theta^{V',V}_{a,b_1b_2}\Bigl[w_1\otimes w_2,\binom{X_1}{X_2}\Bigr](g,\operatorname{diag}(h_1,h_2))=c'\,\theta^{V',V_1}_{a,b_1}[w_1,X_1](g,h_1)\;\theta^{V',V_2}_{a,b_2}[w_2,X_2](g,h_2).
\]
\end{enumerate}
Here $c,c'\ne0$ depend only on the spaces: $c=c'=1$ if the theta functionals of the sums are chosen as in \xlab{p3:gf:lem:thetasum}, $|c|=|c'|=1$ for any normalised
choice (\xlab{p3:gf:prop:theta}(b)), and $c=\varkappa_W/(\varkappa_{W_1}\varkappa_{W_2})$ for Weil's functionals ($W=\Hom(V,V')$, $W_i=\Hom(V_i,V')$, \xlab{p3:def:thetakernel}).
\end{lemma}

\begin{proof}
This is the proof of \cref{p6:gf:kp:seesaw}(a), (b) with general characters and with vectors of $X_\infty$ in place of polynomial vectors; we repeat the
points. (a) $\Hom(V,V')=W_1\oplus W_2$ in frame coordinates (column blocks), with $\beta=\beta_1\beta_2$, vacuum $\mathfrak e_1\otimes\mathfrak e_2$, $\mu=\mu_1\times\mu_2$ and
$\Lambda=\Lambda_1\times\Lambda_2$. The element $(\operatorname{diag}(g_1,g_2),h)$ acts by $(X_1,X_2)\mapsto(hX_1g_1^{-1},hX_2g_2^{-1})$, factorwise, with multiplier
$\Delta_1\Delta_2$ (at the finite places take $u=\operatorname{diag}(u_1,u_2)$; at $\tau$ the negative block is the direct sum of the two). So by \xlab{p3:gf:lem:sum}(b),
for all vectors $f_i$ of the models (not only polynomial ones), $\omega_W(\operatorname{diag}(g_1,g_2),h)(f_1\otimes f_2)=\omega_{W_1}(g_1,h)f_1\otimes\omega_{W_2}(g_2,h)f_2$; and
$\theta_W=c\,\theta_{W_1}\otimes\theta_{W_2}$ on the whole model by \xlab{p3:gf:lem:thetasum} (with \xlab{p3:gf:prop:theta}(b) for the constant). The datum is a tensor product: at
the real places $w_1\otimes w_2$ by definition ($X_\infty=\Sm_\infty$, proof of \xlab{p3:lem:moderate}); the indicator of $(X_1|X_2)$ modulo $\cOm$ is the tensor product of the
two indicators in the model of the sum, which is the tensor product of the models of the summands (proof of \cref{p6:gf:kp:seesaw}(a): the identification is fixed by the
vacuum and the operators of \cref{p6:gf:lem:Amodel}); the vacua at the other finite places multiply (\xlab{p3:gf:lem:sum}(a)). The characters: $(a_1a_2)(\det h)\,b(\det g_1\det g_2)^{-1}$
is the product of $a_1(\det h)b(\det g_1)^{-1}$ and $a_2(\det h)b(\det g_2)^{-1}$. (b) The same with row blocks; $a(\det h_1\det h_2)(b_1b_2)(\det g)^{-1}$ is the product of
$a(\det h_i)b_i(\det g)^{-1}$.
\end{proof}

\emph{The two functionals.} For a triple $x$ (in the domain of \cref{p6:red:def:pathdata}(c)) and $w\in X_\infty(\cOtY^l_l,S)$, resp.\ $w\in X_\infty(S,\cOtY^{l+1}_{l+1})$, put
\begin{align*}
\Lambda^{\rm c}_x(w)&=\sum_{S_o,y,v}\Psi'(S_o,y,v)\int_{[U(A')]}\int_{[U(S)]}(\mathrm T_{y_1}f)(h)\,\phi(s)\,\theta^{\cOtY^l_l,S}_{a_{e_0},b_{e_0}}\bigl[w,(y_2\,|\,v)\bigr](\iota_\vartheta(h),s)\,ds\,dh,\\
\Lambda^{\rm r}_x(w)&=\sum_{S_o,x',v'}\Psi(S_o,x',v')\int_{[U(S)]}\int_{[U(A)]}\phi(s)\,(\mathrm L_{x'_1}f)(h)\,\theta^{S,\cOtY^{l+1}_{l+1}}_{a_{e_2},b_{e_2}}\Bigl[w,\binom{x'_2}{v'}\Bigr](s,\iota_\vartheta(h))\,dh\,ds,
\end{align*}
with $f=f_{S_o}$, $\phi=\phi_{S_o}$ as in the set-up, $\iota_\vartheta(h)=\operatorname{diag}(h,u_\vartheta^{\,l})$, resp.\ $\operatorname{diag}(h,u_\vartheta^{\,l+1})$, and the matrices of the
edges $e_0$, $e_2$ cut into the blocks of $A'\oplus T$, resp.\ $A\oplus T'$, as in the set-up.

\begin{lemma}[\NumberTag{AUT}\enspace continuity]\label{p6:gf:turn:cont}
The integrals converge absolutely, and for each $x$ there is $C_x$ with $|\Lambda^{\rm c}_x(w)|\le C_x\|w\|_1$, resp.\ $|\Lambda^{\rm r}_x(w)|\le C_x\|w\|_1$, for all $w$.
Moreover, for real points $g$ of $U(\cOtY^l_l)$, $r$ of $U(\cOtY^{l+1}_{l+1})$ and $z$ of $U(S)$, and polynomials $p'$ on $\Hom(S,T')_\infty$,
\begin{equation*}
    \begin{aligned}
&\cOP_{\Gamma'}(\Psi';x;g)=\Lambda^{\rm c}_x\bigl(\Wrep_\infty(g,1)w_{e_0}\bigr),\qquad \cOP_\Gamma(\Psi;x;r)=\Lambda^{\rm r}_x\bigl(\Wrep_\infty(1,r)w_{e_2}\bigr),\\
&I^{\rm row}(\Psi;z,p')(x)=\frac1{c'}\,\Lambda^{\rm r}_x\bigl((\Wrep^{S,A}_\infty(z,1)w_{e_3})\otimes v_{p'}\bigr),
    \end{aligned}
\end{equation*}
$c'$ the constant of \cref{p6:gf:turn:fact}(b) for $V'=S$, $V=A\oplus T'$ ($\cOtY^{l+1}_{l+1}=A\oplus T'$ in the frames of the set-up); here $\Wrep$ is the archimedean part of the Weil representation of the pair with its characters.
\end{lemma}

\begin{proof}
By \xlab{p3:lem:moderate}(b), for each finite datum there are $C$, $B$ with $|\theta[w,\cdot](k,s)|\le C\|w\|_1(\mathrm{ht}(k)\mathrm{ht}(s))^B$, for all $w\in X_\infty$ and both pairs. In the frames fixed in the set-up on the diagonal (\cref{p6:gf:turn:line}) the
lattice of $\iota_\vartheta(h)$ is the orthogonal sum of those of $h$ and of the point of the line, so $\mathrm{ht}(\iota_\vartheta(h))\le\mathrm{ht}(h)\,\mathrm{ht}_T(u_\vartheta^{\,l})$ (as in
``Bounds'' in the proof of \cref{p6:ex:lem:kappa}), and $\mathrm{ht}_T$ is bounded, $T$ being a definite line (\xlab{p3:gf:latticegen}(d)); the same for $T'$.
The forms $\mathrm T_{y_1}f$, $\phi$, $\mathrm L_{x'_1}f$ are forms of the node types (\xlab{p3:prop:thetagen}, as in the set-up), hence rapidly decreasing (\xlab{p3:prop:cuspidal}(ii); Wallach's theorem, from an opened source, and the rapid decay of forms of type $e_\lambda$, \xlab{p3:gf:siegel:decay}, proved in Part~III through \xlab{p6:gf:cusp}),
and the quotients have finite volume (\xlab{p3:prop:reduction}(c)). So the integrands are integrable with integral at most $C\|w\|_1$ times a constant depending on $x$, and the
sums are finite. For the identities: in \cref{p6:red:def:gridperiod} the form at $(l,l)$ of grid $\cOtY$ is the transposed lift along $e_0$ with datum $w_{e_0}\otimes\mathbf 1_{(y_2|v)}\otimes$(vacuum),
and by (W1) and (W4) of \xlab{p3:lem:weilformulas} its value at $\iota_\vartheta(h)g$ is $\int_{[U(S)]}\theta[\Wrep_\infty(g,1)w_{e_0},(y_2|v)](\iota_\vartheta(h),s)\phi(s)\,ds$; Fubini (absolute
convergence above) gives the first identity, and the second in the same way (lift along $e_2$, value at $\iota_\vartheta(h)r$). For the third,
$(\mathrm T^\square_{x'_2}F)(sz)=\int_{[U(A)]}\theta^{S,A}_{a_{e_3},b_{e_3}}[\Wrep_\infty(z,1)w_{e_3},x'_2](s,h)F(h)\,dh$ by (W1), (W4); multiply by
$\theta^{\rm row}_{v',p'}(s)=\theta^{S,T'}_{a_{e_2},\upsilon}[v_{p'},v'](s,u_\vartheta^{\,l+1})$ and use \cref{p6:gf:turn:fact}(b) with $V'=S$, $V_1=A$, $V_2=T'$, $(a,b_1,b_2)=(a_{e_2},b_{e_3},\upsilon)$
($a_{e_2}=a_{e_3}$, $b_{e_3}\upsilon=b_{e_2}$); then Fubini.
\end{proof}

\emph{A closed line.} Let $\mathcal X$ be a normed space, $(\Lambda_x)_x$ continuous linear forms on $\mathcal X$ indexed by the triples, and $\mathcal L=\{w\in\mathcal X:\ \exists\beta\in\C\
\forall x\ \Lambda_x(w)=\beta\,\Xi(x)\}$. Then $\mathcal L$ is a closed linear subspace. Indeed, if $\Xi=0$, $\mathcal L=\bigcap_x\ker\Lambda_x$. Otherwise fix $x_0$ with $\Xi(x_0)\ne0$; then
$w\in\mathcal L$ iff $\Lambda_x(w)=\Xi(x)\Lambda_{x_0}(w)/\Xi(x_0)$ for all $x$, an intersection of kernels of continuous linear forms. (For $\Xi\ne0$ the number $\beta$ is
$\Lambda_{x_0}(w)/\Xi(x_0)$, a continuous function of $w$.)

\begin{proof}[Proof of \cref{p6:gf:turn:line}(A)]
Suppose $I^{\rm col}(\Psi';z,p)=\beta(z,p)\,\Xi$ for all $z$, $p$. \emph{Product vectors.} Let $P_A$ be a polynomial on $\Hom(A',S)_\infty$ and $p$ one on $\Hom(T,S)_\infty$; the
polynomial $P_Ap$ on $\Hom(\cOtY^l_l,S)_\infty=\Hom(A',S)_\infty\times\Hom(T,S)_\infty$ has the vector $v_{P_A}\otimes v_p$ (the vacuum and the Fock coordinates are those of the two
factors, \xlab{p3:gf:lem:sum}(a)). In the frames fixed in the set-up, $\cOtY^l_l=A'\oplus T$ is an orthogonal sum in the
coordinates of \xlab{p3:def:space} and $\iota_\vartheta(h)=\operatorname{diag}(h,u_\vartheta^{\,l})$; by \cref{p6:gf:turn:fact}(a) with $V=A'\oplus T$, $V'=S$, $(a_1,a_2,b)=(a_{e_0},1,b_{e_0})$ and $a_{e_0}=a_{e_1}$, $b_{e_0}=b_{e_1}$,
\[
\theta^{\cOtY^l_l,S}_{a_{e_0},b_{e_0}}\bigl[v_{P_A}\otimes v_p,(y_2|v)\bigr](\iota_\vartheta(h),s)=c\,\theta^{A',S}_{a_{e_1},b_{e_1}}[v_{P_A},y_2](h,s)\;\theta^{\rm col}_{v,p}(s).
\]
Insert this in $\Lambda^{\rm c}_x$ and integrate over $h$ first (Fubini, \cref{p6:gf:turn:cont}): the inner integral is the lift of $\mathrm T_{y_1}f$ along $e_1$ with archimedean datum $v_{P_A}$
in place of $w_{e_1}$. The edge $e_1$ of grid $Y$ is an edge for the parameters of the conjugate forms (\cref{p6:red:lem:gridedges}(ii)), so by (E2) of \cref{p6:ex:ss:square} there is
$\alpha=\alpha_{P_A}\in C_c(U(S)(E^+\otimes\R))$, depending only on $P_A$, the edge and the weights of its characters (not on $\vartheta$, the forms or the finite data; see the
conventions of \cref{p6:gf:kp:scalar,p6:gf:kp:seesaw}), with that lift equal to $\int\alpha(z)(\mathrm L^\square_{y_2}\mathrm T_{y_1}f)(\cdot\,z)\,dz$. Fubini once more (the form $\mathrm L^\square_{y_2}\mathrm T_{y_1}f$ is
bounded, $\theta^{\rm col}\phi$ integrable on $[U(S)]$, $\alpha$ compactly supported) gives
\[
\Lambda^{\rm c}_x(v_{P_A}\otimes v_p)=c\int_{U(S)(E^+\otimes\R)}\alpha(z)\,I^{\rm col}(\Psi';z,p)(x)\,dz .
\]
If $\Xi=0$ this is $0$. Otherwise $\beta(z,p)=I^{\rm col}(\Psi';z,p)(x_0)/\Xi(x_0)$ for a fixed $x_0$ with $\Xi(x_0)\ne0$, a continuous function of $z$ (dominated convergence: the
form is bounded and continuous), so $\Lambda^{\rm c}_x(v_{P_A}\otimes v_p)=\bigl(c\int\alpha(z)\beta(z,p)\,dz\bigr)\Xi(x)$ for all $x$. \emph{All vectors.} Every polynomial on
$\Hom(\cOtY^l_l,S)_\infty$ is a finite sum of products $P_Ap$, so every polynomial vector lies in the subspace $\mathcal L$ of the closed line for $\mathcal X=X_\infty(\cOtY^l_l,S)$ and
$\Lambda_x=\Lambda^{\rm c}_x$, continuous by \cref{p6:gf:turn:cont}. Polynomial vectors are dense in $X_\infty(\cOtY^l_l,S)$: this is \cref{p6:gf:rm:dense}(c) with $N=0$, since
$X_\infty$ is the archimedean factor of Part~III's model of $\Hom(\cOtY^l_l,S)$ in frame coordinates (proof of \xlab{p3:lem:moderate}), which is the space of model data of
\cref{p6:gf:rm:main}, and $\exmom_0=(d\mu_\infty/dy)\,\|\cdot\|_1$ there. Hence
$\mathcal L=X_\infty(\cOtY^l_l,S)$. For a real point $g$ of $U(\cOtY^l_l)$, $\Wrep_\infty(g,1)w_{e_0}\in X_\infty$ (\xlab{p3:lem:moderate}(a)), so by \cref{p6:gf:turn:cont}
$\cOP_{\Gamma'}(\Psi';x;g)=\Lambda^{\rm c}_x(\Wrep_\infty(g,1)w_{e_0})=\beta(g)\,\Xi(x)$ for all $x$: $\Psi'\propto_{\Gamma'}\Xi$.
\end{proof}

\begin{proof}[Proof of \cref{p6:gf:turn:line}(B)]
Suppose $\cOP_\Gamma(\Psi;x;r)=\beta(r)\Xi(x)$ for all real points $r$ of $U(\cOtY^{l+1}_{l+1})$ and all $x$; fix $z$ and $p'$. For $w_A\in X_\infty(S,A)$ put
$\lambda_x(w_A)=\Lambda^{\rm r}_x(w_A\otimes v_{p'})$. The coefficient function of $w_A\otimes v_{p'}$ is the product of those of the factors (\xlab{p3:gf:lem:sum}(a)), so
$\|w_A\otimes v_{p'}\|_1=\|w_A\|_1\|v_{p'}\|_1$ and $\lambda_x$ is continuous (\cref{p6:gf:turn:cont}). \emph{Polynomial vectors.} For a polynomial $P_A$ on $\Hom(S,A)_\infty$,
$v_{P_A}\otimes v_{p'}=v_Q$ with $Q=P_Ap'$, and integrating over $s$ first, $\lambda_x(v_{P_A})=\sum\Psi\int_{[U(A)]}(\mathrm L_{x'_1}f)(h)\,G_Q(\iota_\vartheta(h))\,dh$, where $G_Q$ is the lift of
$\phi$ along $e_2$ with archimedean datum $v_Q$. The edge $e_2$ of grid $\cOtY$ is an edge for the parameters of the forms of grid $\cOtY$ (\cref{p6:red:lem:gridedges}(ii)), so by (E2)
there is $\alpha=\alpha_Q\in C_c(U(\cOtY^{l+1}_{l+1})(E^+\otimes\R))$, independent of $\vartheta$, the forms and the finite data (by (E2) as defined, $\alpha_Q$ depends only on $Q$, the edge, the types and the weights of
its characters, and $\vartheta$ has weight $0$), with $G_Q=\int\alpha(r)\,G(\cdot\,r)\,dr$, $G$ the lift with
$w_{e_2}$. By Fubini ($G$ is a form, hence bounded) and \cref{p6:gf:turn:cont},
\[
\lambda_x(v_{P_A})=\int\alpha(r)\,\cOP_\Gamma(\Psi;x;r)\,dr=\Bigl(\int\alpha(r)\beta(r)\,dr\Bigr)\Xi(x),
\]
where, if $\Xi\ne0$, $\beta(r)=\cOP_\Gamma(\Psi;x_0;r)/\Xi(x_0)$ is continuous in $r$ (and if $\Xi=0$ both sides vanish). \emph{All vectors.} So the polynomial vectors lie in the
subspace $\mathcal L$ of the closed line for $\mathcal X=X_\infty(S,A)$ and $\Lambda_x=\lambda_x$; they are dense (\cref{p6:gf:rm:dense}(c), $N=0$, as in (A)); hence $\mathcal L=X_\infty(S,A)$.
In particular $\Wrep^{S,A}_\infty(z,1)w_{e_3}\in X_\infty(S,A)$ (\xlab{p3:lem:moderate}(a); it does not depend on
$\vartheta$: by (W4) the characters of $e_3$ act at the real places through their weights, and $\vartheta$ has weight $0$) lies in $\mathcal L$, and by \cref{p6:gf:turn:cont}
$I^{\rm row}(\Psi;z,p')(x)=\lambda_x(\Wrep^{S,A}_\infty(z,1)w_{e_3})/c'=\beta'\,\Xi(x)$ for all $x$, with $\beta'$ depending on $z$, $p'$ (and $\Psi$, $\Xi$) only.
\end{proof}

\noindent\emph{Inherited, exactly.} (E2) for the grid edges $e_1$ and $e_2$, i.e.\ Part~III's \xlab{p3:lem:localthetagen}(iv) (proved there; it inherits the cited items behind Part~III's (DS2), \cref{p6:rem:inherits}(2)) through
the paragraph ``From (iv) to the global smoothing'' of the proof of \xlab{p3:lem:localthetagen}, with (M1)--(M3) checked in \cref{p6:red:lem:gridedges}; \xlab{p3:prop:thetagen}
for the forms at the nodes (the cited items behind Part~III's (DS2), see \cref{p6:ch:rem:injectivity}); rapid decay of the forms at the nodes, \xlab{p3:prop:cuspidal}(ii) (Wallach's theorem, from an opened source, and
the rapid decay of forms of type $e_\lambda$, \xlab{p3:gf:siegel:decay}, proved in Part~III through \xlab{p6:gf:cusp}); \xlab{p3:lem:moderate} (proved); \xlab{p3:gf:lem:sum},
\xlab{p3:gf:lem:thetasum}, \xlab{p3:gf:prop:theta}; the model at the places of $\cOm$, \cref{p6:gf:lem:Amodel} (proved), through the proof of \cref{p6:gf:kp:seesaw};
the splitting \xlab{p3:gf:lem:globalsplit} (proved) through (W1)--(W4); \cref{p6:gf:rm:dense}(c) (used for model data, which is what $X_\infty$ is); the
identification of the polynomial vectors of \cref{p6:gf:rm:K} with Part~III's polynomial Fock vectors (proved in Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}).
\emph{Independence of (C).} Nothing above uses part (C) or the value of $|c_{\rm line}|$: the constants $c$, $c'$ of \cref{p6:gf:turn:fact} are non-zero numbers that depend only on the
spaces, for either normalisation of the theta functionals (normalised ones, or Weil's, \xlab{p3:def:thetakernel}); they are absorbed into $\beta$, $\beta'$. So (A) and (B) hold as
stated for either normalisation of the constant in (C).
 
\begin{proof}[Proof on the diagonal, given \cref{p6:gf:turn:line}]
Let $\Psi'$ be a family of path data on $\Gamma'$ with bounds $N(\vartheta)$. Take $\psi=\psi_\vartheta$ of (C) and $\Psi$ as in \cref{p6:red:lem:matched}: a path datum on $\Gamma$
with bound $N\#R^{\rk S}\le N\#R^{2n_m}$, such that $x\mapsto\Psi(S_o,x,v')$ and $y\mapsto\hat\Psi'(S_o,y,v')=\sum_v\psi(\tr(v'v))\Psi'(S_o,y,v)$ are matched for $\chi$. Let $c$
and $\kappa$ be those of \cref{p6:red:hyp:squarelaw} for the square $(l,l)$ of grid $Y$, and put $c_{\rm d}=c/c_{\rm line}$. Suppose $\Psi\propto_\Gamma\Xi$.

Fix $z$ and $p$. For $S_o$ and $v'$ let $\lambda_{S_o,v'}(F)=\int_{[U(S)]}\theta^{\rm row}_{v',p^\tau}(s)\,\phi_{S_o}(s)\,F(sz)\,ds$, a linear form on the forms at $U_2=S$. By (C)
and the finiteness of the sums,
\[
I^{\rm col}(\Psi';z,p)(x)=c_{\rm line}(\vartheta)\sum_{S_o,v'}\ \sum_y\hat\Psi'(S_o,y,v')\,\lambda_{S_o,v'}\bigl(\mathrm L^\square_{y_2}\mathrm T_{y_1}f_{S_o}\bigr).
\]
For fixed $S_o$, $v'$ the inner sum is $\sum_y\hat\Psi'(\dots)L'(y)$ in the notation of \cref{p6:red:hyp:squarelaw} (form $f_{S_o}$ at $U_1$, linear form
$\lambda_{S_o,v'}$); since the two functions are matched, it equals $\frac{\kappa}{c(\vartheta)}\sum_x\Psi(S_o,x,v')\lambda_{S_o,v'}(\mathrm T^\square_{x_2}\mathrm L_{x_1}f_{S_o})$.
Summing, $I^{\rm col}(\Psi';z,p)(x)=\kappa\,\frac{c_{\rm line}(\vartheta)}{c(\vartheta)}\,I^{\rm row}(\Psi;z,p^\tau)(x)$. By (B) there is $\beta'$ (depending on $z$, $p^\tau$ only) with
$I^{\rm row}(\Psi;z,p^\tau)=\beta'\,\Xi$; hence $I^{\rm col}(\Psi';z,p)(x)=\kappa\beta'\,(\Xi/c_{\rm d})(x)$ for all $x$. By (A), applied to $\Xi/c_{\rm d}$,
$\Psi'\propto_{\Gamma'}\Xi/c_{\rm d}$. So the turn transfers periods with factor $\#R^{2n_m}$ and constant $c_{\rm d}$.

\emph{The modulus.} $|c_{\rm d}|^2=|c|^2\,\#R^{\rk S}$ with $|c(\vartheta)|^2=C\Lprod(\nu,t)\Nm\cOm(\vartheta)^{e}$ (\cref{p6:red:hyp:squarelaw}) and
$\#R=\Nm\cOm(\vartheta)=\Nm\cOb\cdot\Nm Q(\vartheta)$; with \cref{p6:red:def:ratio} as in the off-diagonal case, $|c_{\rm d}(\vartheta)|^2=C'\Nm Q(\vartheta)^{e'}\cOT_{l,l}(\vartheta)^2$
with $C'>0$, $e'\in\Z$ independent of $\vartheta$.
\end{proof}

\begin{remark}\label{p6:gf:turn:rem}
The deduction above is the formal proof's (column period, square law on the Fourier transformed datum, row period); the three properties of the
line kernels in \cref{p6:gf:turn:line} are proved above (modulo the inputs declared after each proof). The order of quantifiers matters: $\beta'$ in (B) may depend on $z$ and $p'$ but not on $x$, and the
constant $\kappa$ of the square law depends neither on $\vartheta$ nor on the forms, so the proportionality constant $\kappa\beta'$ in (A) is admissible. The
modulus-one value of the characters of the line pairs at $u_\vartheta^{\,l}$, $u_\vartheta^{\,l+1}$ is part of $\theta^{\rm col}$, $\theta^{\rm row}$ and does not enter $|c_{\rm d}|$.
\end{remark}
 
\begin{corollary}[\NumberTag{AUT}\enspace first path to last path]\label{p6:red:cor:firstlast}
There is $c\colon\Tm\to\C^\times$ with $|c(\vartheta)|^2=C\,\Nm Q(\vartheta)^{e}\prod_{0\le a,b<m}\cOT_{a,b}(\vartheta)^2$
\textup{(}$C>0$, $e\in\Z$\textup{)} such that (first path, last path) transfers periods with factor
$\#\cOR_\vartheta^{2n_mm^2}$ and constant $c$.
\end{corollary}
\begin{proof}
By \cref{p6:red:lem:turns,p6:red:prop:turn,p6:red:lem:transfercompose}, with $c$ the product of the $m^2$ constants of the
turns. The squares $(a,b)$, $a<b$, of grid $Y$ contribute $\cOT_{a,b}$; the squares $(a,b)$, $a<b$, of grid $\cOtY$ contribute
$\cOT_{b,a}$; the diagonal squares contribute $\cOT_{l,l}$. Together these are all $\cOT_{a,b}$ with $0\le a,b<m$, each once.
The moduli multiply.
\end{proof}

\subsection{Step 4: the last path}\label{p6:red:ss:last}
On the last path every space is definite (\cref{p6:red:con:grids}(c)), so forms of the node types are algebraic forms
(Part~III, (F-alg)): functions on $U(\cdot)(\bbA_f)$ with values in a Weyl module $W_\lambda$, equivariant for the rational points.
Theta lifts between definite spaces with polynomial Fock data take algebraic forms to algebraic forms; along the half of grid
$Y$ they are untwisted, along the half of grid $\cOtY$ twisted by $\vartheta^{a+1}$.

\begin{definition}[the end sum]\label{p6:red:def:end}
For a path datum $\Psi$ on the last path, a conjugate form $y'$ on $Y_m$ right invariant under $K(\cOm(\vartheta))$ and a form
$\varphi\in\cA(\cOtY^m_0,K(\cOb))$ (the \emph{levels of the two outer nodes} are $K(\cOm(\vartheta))$ on $Y_m$ and $K(\cOb)$ on $\cOtY^m_0$), both regarded as
algebraic forms, let
\[
\cOE(\Psi;y',\varphi)=\sum_S\Psi(S)\sum_{h}\Bigl\langle\bigl(\Lambda^Y_S y'\bigr)(h),\ \bigl(\Lambda^{\cOtY}_S\varphi\bigr)
\bigl(\operatorname{diag}(h,u_\vartheta^{\,m})\bigr)\Bigr\rangle_{B},
\]
where $h$ runs over representatives of the classes of $U(Y^m_m)$ for the level of the last node, $\Lambda^Y_S$ and
$\Lambda^{\cOtY}_S$ are the composites of the algebraic lifts along the two halves with the matrices of $S$, and $\langle\,,\rangle_B$
is the pairing given by an integer \emph{branching matrix} $B$ between the Weyl module of $Y^m_m$ (dual weight) and that of
$\cOtY^m_m=Y^m_m\oplus\langle1\rangle$ (interlacing weights).
\end{definition}

\begin{proposition}[\NumberTag{ALG}\enspace the last path]\label{p6:red:prop:last}
The last-path reduction satisfies the following statements.
\begin{enumerate}[label=(\alph*)]
\item For every family $\Psi$ of path data on the last path,
$\Psi\propto_{\rm last}\bigl((\vartheta,y',\varphi)\mapsto\cOE(\Psi_\vartheta;y',\varphi)/[K_0:J(\cOm_0(\vartheta))]\bigr)$, where
$J(\cOm_0(\vartheta))$ is the level of $Y_m$ of integral points congruent to $1$ modulo $\cOm_0(\vartheta)$.
\item There is an integer $1\le N_{\rm e}\le\exp(x^{99}b^2)$ such that for all $\vartheta$, all path data $\Psi$ on the last path, all
pairs $(y',\varphi)$ fixed by the levels of the two outer nodes, and every $\iota$ above a prime $\ell\nmid\Nm Q(\vartheta)$: if
$y'$ and $\varphi$ are integral at $\iota$ (as algebraic forms), then $N_{\rm e}\,\cOE(\Psi;y',\varphi)\in\cO_\iota$.
\item For $\vartheta=1$, a path datum $\Psi$ on the last path with bound $\#\cOR_1^{\,8n_m^2m+2n_mm^2}$, $(y',\varphi)$ as in (b),
and $\sigma\in\Aut\C$: if $\|\sigma(y'(g))\|_W^2\le B'$ and $\|\sigma(\varphi(g))\|_W^2\le B$ for all $g$, then
$|\sigma\,\cOE(\Psi;y',\varphi)|\le\exp(x^{200}b^2)\sqrt{B'}\sqrt B$.
\end{enumerate}
\end{proposition}
\providecommand{\Sdat}{\mathsf{St}}
\providecommand{\cvac}{c_{\mathrm{vac}}}
\providecommand{\Wrep}{\boldsymbol\omega}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Vac}{\mathbf{1}^{\circ}}

\emph{Idea of the proof.} On the last path every space is definite, so every form is an algebraic form, every theta lift with
an indicator datum is a class sum against a matrix-valued kernel (Part~III, \xlab{p3:lem:definitelift}), and the period over the definite
group $U(Y^m_m)$ is a class sum of an invariant bilinear pairing, which by multiplicity one is a fixed integral matrix $B$. The invariance
of the path datum turns the iterated integrals into class sums; this gives (a). The kernels are jets of standard data in the sense of
Part~IV, so Part~IV's integrality theorem for such jets bounds their denominators at every prime not dividing $\Nm Q$; together with
the integrality of $B$ and the equivariance of $B$ under the flip scalar this gives (b). For (c) one multiplies the sizes of the kernels,
the class numbers and the norm of $B$.

Throughout, $\vartheta\in\Tm$, $Q=Q(\vartheta)$, $\cOm=\cOm(\vartheta)=\pi_M^{b}\prod_{w\in Q}w$ and $\cOR=\cOR_\vartheta=\cO_E/\cOm$; $A$ denotes the
set of places of $E$ dividing $\cOm$ (the $2f$ chosen places, each to the exponent $b$, and the places of $Q$, each to the exponent $1$;
all lie over places of $E^+$ split in $E$, and no two are conjugate, \cref{p6:red:ss:grids}). For an ideal $\mathfrak a$ prime to its
conjugate, $K(\mathfrak a)=\{k\in K_0:k\equiv1\bmod\mathfrak a\}$ is the principal level; for $\mathfrak a\subset(\pi_M)$ it lies in
$K(\pi_M)$ and is neat (Part~III, \xlab{p3:lem:neatlevel}). For a standard definite space $I_n$ we write $G_f$, $\Gamma=U(I_n)(E^+)$,
$G_\infty=\prod_\tau U(n)$ (compact), and, for a function $f$ on $G_f$ that is left $\Gamma$-invariant and right invariant under an open
$K\subset K_0$,
\begin{equation}\label{p6:gf:eq:finint}
\int_{\Gamma\backslash G_f}f(g)\,dg:=\frac1{[K_0:K]}\sum_{c\in\Gamma\backslash G_f/K}\frac{f(g_c)}{\#(\Gamma\cap g_cKg_c^{-1})} .
\end{equation}
This does not depend on $K$: if $K'\subset K$, the class of $g_c$ for $K$ is the union of the classes of $g_ck$, $k\in K/K'$, for $K'$, and the
$K'$-classes in it are the orbits of the finite group $\Gamma_c=\Gamma\cap g_cKg_c^{-1}$ on $g_cK/K'$; the orbit of $g_ckK'$ has $\#\Gamma_c/\#(\Gamma\cap
g_ckK'k^{-1}g_c^{-1})$ elements, so the $K'$-sum over the class is $[K:K']/\#\Gamma_c$ times $f(g_c)$. If $K\subset K(\pi_M)$ the denominators are $1$.
For a continuous $F$ on $\Gamma\backslash G$ that is right invariant under $K$ in the finite variable, Part~III's unfolding (\xlab{p3:gf:eq:unfold}, in the
proof of \xlab{p3:lem:definitelift}) reads $\int_{\Gamma\backslash G}F=\int_{\Gamma\backslash G_f}\bigl(\int_{G_\infty}F(x,h)\,dx\bigr)dh$ with the
probability measure on $G_\infty$.

\paragraph{The last path.} Its two halves are the rows $b=m$ of the two grids. We number the nodes of the half $z\in\{Y,\cOtY\}$ by
$0\le a\le m$: the node $(z,a)$ is $Y^a_m$ for $z=Y$ and $\cOtY^m_a$ for $z=\cOtY$; its rank is $n_{Y,a}=r+(a+m)t$, resp.\
$n_{\cOtY,a}=r+1+a(t+1)+m(t-1)$; all these spaces are definite (\cref{p6:red:con:grids}(c)) and of rank $\le2n_m$. The edges are $e_{z,a}\colon(z,a)
\to(z,a+1)$, $a<m$; on the last path every step is a step right, so every move is a lift. The objects moved along the half $Y$ are conjugate
forms (starting with $y'$ on $Y^0_m=Y_m$), those along the half $\cOtY$ are forms (starting with $\varphi$ on $\cOtY^m_0$). The two halves meet at
$a=m$, where $\cOtY^m_m=Y^m_m\oplus\langle1\rangle$ ($m$ is even; \cref{p6:red:con:grids}(d)); we use frames in which this isometry is
$h\mapsto\operatorname{diag}(h,1)$. We put $n=n_{Y,m}$, so $n_{\cOtY,m}=n+1$.

\emph{Levels.} We attach to each node a level: $K_{Y,0}=K(\cOm)$ on $Y_m$, and $K_{z,a}=K(\cOb)$ at every other node (on the space of that node).
The \emph{outer levels} are $K_{Y,0}$ and $K_{\cOtY,0}$; as stated in \cref{p6:red:def:end}, ``fixed by the levels of the two outer nodes'' in \cref{p6:red:prop:last}(b) means that
$y'$ is right invariant under $K(\cOm)$ and $\varphi$ under $K(\cOb)$ (for $y'=\delta_x(v)$ of level $J(\cOm_0(\vartheta))\supset K(\cOm)$, and
$\varphi$ of level $K(\cOb)$, this holds).

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace weights along the last path]\label{p6:gf:lem:lastweights}
For each half $z$ there are column numbers $\kappa_z=(\kappa_{z,\tau}(h))_{\tau\in\Phi,\,h\ge1}$ and determinant exponents $e_{z,a}\in\Z^\Phi$
\textup{(}$0\le a\le m$\textup{)} such that, with $\lambda_{z,a}$ the weight on $I_{n_{z,a}}$ \textup{(}Part~III, \xlab{p3:def:algform}\textup{)} with the
columns $\kappa_z(h)$, $h<n_{z,a}$, and the exponent $e_{z,a}$:
\begin{enumerate}[label=\textup{(W\arabic*)}]
\item $\kappa_{z,\tau}(h)=0$ for $n_{z,a}<h<n_{z,a+1}$ \textup{(}$a<m$\textup{)};
\item the objects moved along the half $z$ at the node $(z,a)$ \textup{(}conjugate forms of the node type on $Y^a_m$, resp.\ forms of the
 node type on $\cOtY^m_a$\textup{)} are exactly the functions $\psi^\natural$, $\psi\in M_{\lambda_{z,a}}(I_{n_{z,a}},K)$, $K$ open
 \textup{(}Part~III, \xlab{p3:lem:defalg}\textup{)};
\item for each edge $e_{z,a}$, with $(\mathsf a,\mathsf b)$ the characters of the Weil representation of the edge \textup{(}$\mathsf a$ on $\det$ of the
 larger group, $\mathsf b$ on $\det$ of the smaller: the edge character of \cref{p6:red:ss:grids} times $\upsilon$ to the power $\lceil\cdot/2\rceil$ of the rank
 of the other space, as in the formal proof for horizontal edges; in the half $\cOtY$ this is Part~III's \xlab{p3:def:weilrep}(c), see the proof\textup{)} and $\mathrm w_{\mathsf a},\mathrm w_{\mathsf b}$
 their weights: $e_{z,a+1}=\mathrm w_{\mathsf a}$ and $e_{z,a}=\mathrm w_{\mathsf b}+\kappa_z(n_{z,a})$; i.e.\ $(\lambda_{z,a},\lambda_{z,a+1})$ satisfy the
 hypotheses of \xlab{p3:lem:definitelift};
\item let $\nu=\lambda_{Y,m}$ and let $\mu$ be the weight on $I_n$ with $\kappa_{\mu,\tau}(h)=\kappa_{Y,\tau}(n-h)$ \textup{(}$1\le h<n$\textup{)} and exponent
 $e_{\mu,\tau}=-e_{Y,m,\tau}-\sum_{1\le h<n}\kappa_{Y,\tau}(h)$ \textup{(}the dual weight of $\nu$\textup{)}; then at every $\tau$ the highest weights
 interlace: $\lambda_{q+1}\le\mu_q\le\lambda_q$ \textup{(}$0\le q<n$\textup{)}, where $(\lambda_q)_{0\le q\le n}$ is the highest weight of
 $\lambda_{\cOtY,m,\tau}$ and $(\mu_q)_{0\le q<n}$ that of $\mu_\tau$ \textup{(}$\lambda_q=e+\sum_{q<h}\kappa(h)$, as in Part~III\textup{)};
\item for every node, $\sum_\tau\sum_{h<n_{z,a}}h\,\kappa_{z,\tau}(h)\le b\,r^4$, and $|e_{z,a,\tau}|\le20b+1$ for all $\tau$.
\end{enumerate}
\end{lemma}
\emph{The characters of the edges.} Along the last path every edge is horizontal: $e_{z,a}$ goes from index $a$ to $a+1$ and carries the edge character
$\mu^0_{a+1}$ (half $Y$, untwisted) or $\mu^0_{a+1}\vartheta^{a+1}$ (half $\cOtY$, twisted) of \cref{p6:red:ss:grids}, of weight $-\kappa_{a+1}$. Its Weil
representation is $\Omega_{\mathsf a,\mathsf b}$ with $\mathsf a$ (on $\det$ of the larger group) the edge character times $\upsilon^{\lceil n_{z,a}/2\rceil}$ and $\mathsf b$
(on $\det$ of the smaller) the edge character times $\upsilon^{\lceil n_{z,a+1}/2\rceil}$: the rank of the \emph{other} space, rounded \emph{up}, as for the horizontal
edges of grid $Y$ in \cref{p6:red:ss:grids} (``Edges and characters'').
In the half $\cOtY$ all ranks are even and this is Part~III's rule
\xlab{p3:def:weilrep}(c); in the half $Y$ the ranks $n_{Y,a}=r+(a+m)t$ are odd for even $a$, and Part~III's rule (rounding down) would shift
$\mathrm w_{\mathsf a}$, $\mathrm w_{\mathsf b}$ by $1$ and violate (M2) (computation below). So $\mathrm w_{\mathsf a}=\lceil n_{z,a}/2\rceil-\kappa_{a+1}$,
$\mathrm w_{\mathsf b}=\lceil n_{z,a+1}/2\rceil-\kappa_{a+1}$ (\xlab{p3:lem:upsilon}(b); twists have weight $0$).

\emph{The objects.} At the node $(z,a)$ the objects moved are forms of type $e_{\mu_{z,a}}$, where (halving the doubled parameters of
\cref{p6:red:con:grids}(e) at the nodes of row $m$, with $[s]=(\frac{s-1}2,\dots,\frac{1-s}2)$):
\begin{align*}
\mu_{Y,a}&=-\Bigl(\varsigma\sqcup\bigsqcup_{l\le a}(\kappa_l+[t])\sqcup\bigsqcup_{l\le m}(-\kappa_l+[t])\Bigr)+\tfrac12[a\text{ odd}],\\
\mu_{\cOtY,a}&=\bigl(-\tilde\varsigma-\tfrac12\bigr)\sqcup\bigsqcup_{l\le a}(-\kappa_l+[t+1])\sqcup\bigsqcup_{l\le m}(\kappa_l+[t-1]).
\end{align*}
The first parameter belongs to the conjugates of the forms on $Y^a_m$; here $a+m\equiv a\pmod2$ because $m$ is even. The second belongs to the forms on
$\cOtY^m_a$, which carry $-P$. We use $\overline{e_\lambda}=e_{-\lambda}$ (Part~III, \xlab{p3:prop:dsanalytic}(e)) and $-[s]=[s]$. These are Harish-Chandra parameters (distinct entries in
$\frac{n_{z,a}-1}2+\Z$, \cref{p6:red:con:grids}(e)).

\begin{lemma}[\AnalysisTag{REP}\enspace definite edges]\label{p6:gf:lw:lem:edge}
Let $n<n'$, $t'=n'-n$, $\mu$, $\mu'$ Harish-Chandra parameters of $U(n)$, $U(n')$ (decreasing), and $\mathrm w_{\mathsf a},\mathrm w_{\mathsf b}\in\Z$ such that,
with $\xi=\mu-\mathrm w_{\mathsf b}+\frac{n'}2$, $\mu'-\mathrm w_{\mathsf a}+\frac n2=\xi\sqcup[t']$ as multisets and every entry of $\xi$ exceeds $\frac{t'-1}2$. Let
$\lambda=\mu-\rho_n$, $\lambda'=\mu'-\rho_{n'}$ be the highest weights, $\kappa(h)=\lambda_{h-1}-\lambda_h$, $e=\lambda_{n-1}$ (and likewise $\kappa'$, $e'$). Then
$\kappa'(h)=\kappa(h)$ for $h<n$, $\kappa'(h)=0$ for $n<h<n'$, $e'=\mathrm w_{\mathsf a}$ and $e=\mathrm w_{\mathsf b}+\kappa'(n)$, with $\kappa'(n)\ge0$.
\end{lemma}

\begin{proof}
As the entries of $\xi$ exceed those of $[t']$, the decreasing arrangement of $\mu'-\mathrm w_{\mathsf a}+\frac n2$ is $(\xi_0,\dots,\xi_{n-1},\frac{t'-1}2,\dots,\frac{1-t'}2)$. For
$q<n$: $\mu'_q=\mu_q-\mathrm w_{\mathsf b}+\mathrm w_{\mathsf a}+\frac{t'}2$, so $\lambda'_q=\mu'_q-\frac{n'-1}2+q=\lambda_q+\mathrm w_{\mathsf a}-\mathrm w_{\mathsf b}$. For
$q=n+s$, $0\le s<t'$: $\lambda'_q=\frac{t'-1}2-s+\mathrm w_{\mathsf a}-\frac n2-\frac{n'-1}2+n+s=\mathrm w_{\mathsf a}$. Hence $\kappa'(h)=\kappa(h)$ for $h<n$,
$\kappa'(h)=0$ for $n<h<n'$, $e'=\mathrm w_{\mathsf a}$, and $\kappa'(n)=\lambda'_{n-1}-\lambda'_n=e-\mathrm w_{\mathsf b}$. Finally $\kappa'(n)=\xi_{n-1}-\frac{t'+1}2\ge0$, as
$\xi_{n-1}>\frac{t'-1}2$ and $\xi_{n-1}-\frac{t'-1}2\in\Z$ (both lie in the coset of the entries of $\mu'-\mathrm w_{\mathsf a}+\frac n2$).
\end{proof}

These are exactly the hypotheses of \xlab{p3:lem:definitelift} on $(\lambda,\lambda')$ for $\Omega_{\mathsf a,\mathsf b}$.

\begin{proof}[Proof of \cref{p6:gf:lem:lastweights}]
\emph{(M2) and positivity along the edges.} Half $Y$, edge $a\to a+1$: $n=n_{Y,a}$ is odd iff $a$ is even, $n'=n+t$. Then
$\xi=\mu_{Y,a}+\kappa_{a+1}-\frac12[a\text{ odd}]$ (as $\lceil n'/2\rceil-\frac{n'}2=\frac12[n'\text{ odd}]=\frac12[a\text{ odd}]$) is
\[
\bigl(-\varsigma+\kappa_{a+1}\bigr)\sqcup\bigsqcup_{l\le a}\bigl(\kappa_{a+1}-\kappa_l+[t]\bigr)\sqcup\bigsqcup_{l\le m}\bigl(\kappa_{a+1}+\kappa_l+[t]\bigr),
\]
and $\mu_{Y,a+1}-\mathrm w_{\mathsf a}+\frac n2=\mu_{Y,a+1}+\kappa_{a+1}-\frac12[a\text{ even}]$ is the same with the further block $l=a+1$, which is $[t]$: (M2) with $t'=t$.
(With $\lfloor\cdot/2\rfloor$ the two sides would differ by $\pm1$.) Every entry of $\xi$ exceeds $\frac{t-1}2$: $-\varsigma(q)+\kappa_{a+1}\ge\kappa_{a+1}-\frac k2+1$ for
small $q$ and $=\kappa+2\ell h+\kappa_{a+1}$ for large $q$; the blocks are $\ge2h-\frac{t-1}2$; and $h=r^8>t$. Half $\cOtY$: all ranks even, $t'=t+1$,
$\xi=\mu_{\cOtY,a}+\kappa_{a+1}=(-\tilde\varsigma-\frac12+\kappa_{a+1})\sqcup\bigsqcup_{l\le a}(\kappa_{a+1}-\kappa_l+[t+1])\sqcup\bigsqcup_{l\le m}(\kappa_{a+1}+\kappa_l+[t-1])$,
and $\mu_{\cOtY,a+1}+\kappa_{a+1}$ adds the block $l=a+1$, i.e.\ $[t+1]$; the entries of $\xi$ exceed $\frac t2$ as before ($-\tilde\varsigma(r)=\kappa+2(m+1)h$).

\emph{(W1)--(W3).} For each half put $\lambda_{z,a}=\mu_{z,a}-\rho_{n_{z,a}}$, a dominant weight; define $\kappa_z(h)$ for $h<n_{z,0}$ as the columns of
$\lambda_{z,0}$ and, inductively, for $n_{z,a}\le h<n_{z,a+1}$ as the columns of $\lambda_{z,a+1}$; let $e_{z,a}$ be the exponent of $\lambda_{z,a}$. By
\cref{p6:gf:lw:lem:edge} applied to each edge, the columns of $\lambda_{z,a+1}$ below height $n_{z,a}$ are those of $\lambda_{z,a}$, so $\lambda_{z,a}$ has the
columns $\kappa_z(h)$, $h<n_{z,a}$, and the exponent $e_{z,a}$ (induction on $a$); and (W1), $e_{z,a+1}=\mathrm w_{\mathsf a}$, $e_{z,a}=\mathrm w_{\mathsf b}+\kappa_z(n_{z,a})$
hold, which is (W3) and the hypothesis of \xlab{p3:lem:definitelift}. (W2) is Part~III's \xlab{p3:lem:defalg}: the forms of type $e_{\lambda+\rho}$ on a definite
space are exactly the $\psi^\natural$, $\psi\in M_\lambda(I_n,K)$.

\emph{(W4).} Let $n=n_{Y,m}$, $\nu=\lambda_{Y,m}$, and $\mu$ its dual weight. From the definitions, $\mu_q=e_\mu+\sum_{q<h<n}\kappa_\mu(h)=-\bigl(e_{Y,m}+\sum_{h>n-1-q}\kappa_Y(h)\bigr)
=-\nu_{n-1-q}=-\mu_{Y,m,n-1-q}-\rho_{n,q}$, i.e.\ $\mu_q=B_q-\rho_{n,q}$ with $B$ the decreasing arrangement of $-\mu_{Y,m}=\varsigma\sqcup\bigsqcup_{l\le m}(\kappa_l+[t])\sqcup
\bigsqcup_{l\le m}(-\kappa_l+[t])$ (no shift: $m$ even). Similarly $\lambda_q=A_q-\rho_{n+1,q}$ with $A$ the decreasing arrangement of $\mu_{\cOtY,m}$ ($n_{\cOtY,m}=n+1$). As
$\rho_{n+1,q}=\rho_{n,q}+\frac12$ and $\rho_{n+1,q+1}=\rho_{n,q}-\frac12$, the interlacing $\lambda_{q+1}\le\mu_q\le\lambda_q$ is $A_{q+1}+\frac12\le B_q\le A_q-\frac12$, i.e.\
(the entries of $A$ and $B$ lie in cosets of $\Z$ differing by $\frac12$) the strict interlacing $A_0>B_0>A_1>\dots>B_{n-1}>A_n$. Read from the top: $A$ has the entry
$\kappa+2(m+1)h-\frac12$ ($q=r$); then, for $l=m,m-1,\dots,1$, the block $\kappa_l+[t]$ of $B$ ($t$ integers) interlaced with the block $\kappa_l+[t-1]$ of $A$ ($t-1$
half-integers strictly between them), followed by the single entry $\kappa+2lh-\frac12$ of $A$ (from $-\tilde\varsigma(q)-\frac12$, $\ell=l$), which lies between
$\kappa_l-\frac{t-1}2$ and $\kappa_{l-1}+\frac{t-1}2$ (for $l=1$: above $\frac k2-1$); then the $k-1$ small entries $\frac k2-1,\dots,1-\frac k2$ of $B$ alternating with the
small entries $\frac k2-\frac32,\dots,\frac12-\frac k2$ of $A$; then, for $l=1,\dots,m$, the large entry $-\kappa-2lh$ of $B$ followed by the block
$-\kappa_l+[t+1]$ of $A$ interlaced with the block $-\kappa_l+[t]$ of $B$ (each block of $A$ begins and ends above and below that of $B$, and
$-\kappa-2lh>-\kappa_l+\frac t2$, $-\kappa_l-\frac t2>-\kappa-2(l+1)h$). So $A$ and $B$ alternate, beginning and ending with $A$.

\emph{(W5).} Every entry of $\mu_{z,a}$ has absolute value at most $\kappa_{m+1}+\frac{t+1}2\le b+(2m+3)r^8+t\le3b$ ($\kappa\le b$, $r^9\le b$ and $2m+3\le r$,
\xlab{lem:data-basic}(a),(g),(i)). Hence $|e_{z,a,\tau}|=|\mu_{n-1}+\frac{n-1}2|\le3b+n_{z,a}\le20b+1$, and the number of boxes at $\tau$ is
$\sum_{h<n}h\,\kappa(h)=\sum_q(\lambda_q-\lambda_{n-1})\le n(\mu_0-\mu_{n-1})\le6b\,n$ with $n=n_{z,a}\le2n_m\le24r\sqrt x$ (\xlab{lem:data-basic}(g)). Summing over
the at most $f\le x^{12}$ places $\tau\in\Phi$ (\xlab{lem:data-basic}(i)): $\le144\,b\,r\,x^{12.5}\le b\,r^4$, since $r^3\ge x^{15}\ge144x^{12.5}$ ($r\ge x^5$, (R2)).
\end{proof}
 
\paragraph{Kernels and algebraic lifts.} Let $e=e_{z,a}$ be an edge, $n_1=n_{z,a}$, $n_2=n_{z,a+1}$, $N_e=n_1n_2$, and $|\kappa_e|=\sum_\tau
\sum_{h<n_2}h\,\kappa_{z,\tau}(h)$ the number of boxes of $\lambda_{z,a+1}$. For $x\in M_{n_2\times n_1}(\cOR)$ let
$\phi_x=(\mathbf 1_{x+\cOm})_A\otimes\phi^{0,A}_f$ be the indicator datum of Part~III, \xlab{p3:lem:weilformulas}(W3) (the indicator of the integral
matrices congruent to $x$ modulo $\cOm$ at the places of $A$, the vacuum elsewhere). With the jet kernel $\mathbf k$ of
\xlab{p3:lem:definitelift} (for the Weil representation $\Wrep=\Wrep_{\mathsf a,\mathsf b}$ of the edge, $\Wrep_f$ its finite part), the
integral vacuum constant $\cvac$ and the jet scale $\omega_0$ of Part~IV (\xlab{IV:def:standard}(iii),(v)), put
\begin{equation}\label{p6:gf:eq:kernel}
K^e_x(g,h)=\omega_0^{|\kappa_e|}\,\cvac^{N_e}\,\mathbf k\bigl(\Wrep_f(g,h)\phi_x\bigr)\colon W_{\lambda_{z,a}}\to W_{\lambda_{z,a+1}}\qquad
(g\in U(I_{n_1})(\bbA_f),\ h\in U(I_{n_2})(\bbA_f)).
\end{equation}
By the paragraph ``Jets'' in the proof of \xlab{p3:lem:definitelift} (and Part~IV, \xlab{IV:def:standard}(ii)), its matrix entries are the jets
\begin{equation}\label{p6:gf:eq:jets}
K^e_x(g,h)_{\iota'\iota}=\mathsf S_{\iota'\iota}(\partial)\,J_{\omega_0}\bigl(\Wrep_f(g,h)\,\cvac^{N_e}\phi_x\bigr)(0),
\end{equation}
$\mathsf S_{\iota'\iota}$ the entries of the Schur matrix of \xlab{p3:gf:schur} (integral polynomials, homogeneous of degree $|\kappa_e|$), and
$\cvac^{N_e}\phi_x$ the datum $\phi_x$ written on the integral vacuum of $\Hom(I_{n_1},I_{n_2})\cong I_{N_e}$. The \emph{algebraic lift by $x$} along
$e$ is the class sum over fixed representatives $g_c$ of $\Gamma\backslash G_f/K_{z,a}$:
\begin{equation}\label{p6:gf:eq:alglift}
(L^e_x\psi)(h)=\sum_{c}K^e_x(g_c,h)\,\psi(g_c)\qquad(\psi\in M_{\lambda_{z,a}}(I_{n_1},K_{z,a})).
\end{equation}
For a tuple $S$ on the last path, $\Lambda^z_S=L^{e_{z,m-1}}_{S_{e_{z,m-1}}}\circ\dots\circ L^{e_{z,0}}_{S_{e_{z,0}}}$, and the end sum of
\cref{p6:red:def:end} is
\begin{equation}\label{p6:gf:eq:endsum}
\cOE(\Psi;y',\varphi)=\sum_S\Psi(S)\sum_{c}\bigl(\Lambda^Y_Sy'\bigr)(h_c)^{\mathsf T}\,B\,\bigl(\Lambda^{\cOtY}_S\varphi\bigr)
\bigl(\operatorname{diag}(h_c,u_\vartheta^{\,m})\bigr),
\end{equation}
$h_c$ running over representatives of $\Gamma\backslash U(I_n)(\bbA_f)/K(\cOb)$ and $B$ the matrix of \cref{p6:gf:lem:branchpair} below
($\langle v',v\rangle_B=v'^{\mathsf T}Bv$). This fixes the normalisations left open in \cref{p6:red:def:end} (the scaling of the lifts by
$\omega_0^{|\kappa_e|}\cvac^{N_e}$, the levels and the representatives); the formal proof uses the same normalisation (the theta kernel at
scale $\omega_0$, the indicator on the integral vacuum).
\Cref{p6:red:prop:last}(a) shows in particular that $\cOE$ does not depend on the representatives (see Step~3 of its proof).

\paragraph{Integral duality and the branching pairing.}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace complementary columns]\label{p6:gf:lem:wedge}
Let $\nu$ be a weight on $I_n$ \textup{(}columns $\kappa_{\nu,\tau}(h)$, $1\le h<n$, exponent $e_\nu$\textup{)}, $C_\tau=\sum_h\kappa_{\nu,\tau}(h)$, and $\nu^c$ the
weight with columns $\kappa_{\nu,\tau}(n-h)$ and exponent $-e_\nu-C$. There is $A\in M_{I_\nu\times I_{\nu^c}}(\Z)$ such that
\textup{(i)} $\rho_\nu(g)^{\mathsf T}A\,\rho_{\nu^c}(g)=A$ for every commutative ring $R$ and $g\in\prod_\tau\GL_n(R)$, $\rho$ the algebraic representations
\textup{(}Schur matrix times $\det^e$, Part~III, \xlab{p3:def:algform}\textup{)}; \textup{(ii)} $|a^{\mathsf T}Ab|\le\|a\|_W\|b\|_W$ for $a\in\C^{I_\nu}$,
$b\in\C^{I_{\nu^c}}$; \textup{(iii)} if $b\ne0$ there is $a$ with $a^{\mathsf T}Ab\ne0$.
\end{lemma}

\begin{proof}
We use the tensor model of Part~III, \xlab{p3:gf:lem:tensor} (in the proof of (T6)), whose \S\S1--2 are stated for column heights in
$\{1,\dots,d\}$; here $d=n$. Fix $\tau$ and drop it. Let $u_1,\dots,u_C$ be the heights of the columns of $\nu$ (all $<n$); those of $\nu^c$ are the
$n-u_j$, in the same order. Define $\beta\colon T_\nu(\Q)\times T_{\nu^c}(\Q)\to\Q$ by $\beta(\otimes_j\alpha_j,\otimes_j\omega_j)=\prod_j[\alpha_j\wedge\omega_j]$, where
$[\eta]$ is the coefficient of $e_1\wedge\dots\wedge e_n$ in $\eta\in\Lambda^nV$. On basis tensors $\beta(e_F,e_{F'})=\pm1$ if $F'_j$ is the complement of
$F_j$ for every $j$, and $0$ otherwise. Hence $\beta$ is integral on $T_\nu(\Z)\times T_{\nu^c}(\Z)$, and for complex tensors $|\beta(\alpha,\omega)|=
|\sum_F\pm\alpha_F\omega_{F^c}|\le\|\alpha\|\,\|\omega\|$ by Cauchy--Schwarz ($F\mapsto F^c$, column by column, is a bijection of fillings). Since
$\Lambda^ug\,\eta\wedge\Lambda^{n-u}g\,\eta'=\det(g)\,\eta\wedge\eta'$, $\beta(g^\otimes\alpha,g^\otimes\omega)=\det(g)^C\beta(\alpha,\omega)$ for $g\in M_n(K)$.

\emph{Integral coordinates.} For a field $K\supset\Q$ and $v\in V_\nu(K)$: $\xi_\nu(v)\in\cO^{I_\nu}$ for a subring $\cO\supset\Z$ of $K$ implies
$\langle e_F,v\rangle\in\cO$ for all $F$. Indeed $\hat e_F=m_F$ is a $\Z$-combination $\sum c_\iota b_\iota$ of the standard basis (Green's basis theorem,
as recorded in \xlab{p3:def:algform}), so $\langle e_F,v\rangle=\sum c_\iota\xi_\iota(v)$ by \xlab{p3:gf:lem:tensor}(a). Let $v_\iota\in V_\nu(\Q)$ with
$\xi_\nu(v_\iota)=e_\iota$ (it exists by \xlab{p3:gf:lem:tensor}(b)), and likewise $v'_{\iota'}\in V_{\nu^c}(\Q)$; then $v_\iota\in T_\nu(\Z)$,
$v'_{\iota'}\in T_{\nu^c}(\Z)$. Put $A_{\iota\iota'}=\beta(v_\iota,v'_{\iota'})\in\Z$. Then $\xi_\nu(\alpha)^{\mathsf T}A\,\xi_{\nu^c}(\omega)=\beta(\alpha,\omega)$ for
$\alpha\in V_\nu$, $\omega\in V_{\nu^c}$ (bilinearity).

(i) By \xlab{p3:gf:lem:tensor}(b), $\xi(g^\otimes v)=S(g)\xi(v)$; so $S_\nu(g)^{\mathsf T}AS_{\nu^c}(g)=\det(g)^CA$ for $g\in M_n(\Q)$, an identity of
matrices with entries in $\Z[g]$, hence valid over every commutative ring. Multiplying by $\det(g)^{e_\nu}\det(g)^{-e_\nu-C}$ gives (i) for
invertible $g$. (ii) By \xlab{p3:gf:lem:tensor}(b), $\|a\|_W=\|\xi_\nu^{-1}(a)\|$ (tensor norm); apply the bound for $\beta$. (iii) Let
$R=\{\omega\in V_{\nu^c}(\C):\beta(V_\nu(\C),\omega)=0\}$. By the equivariance and the stability of $V_\nu$ under $g^\otimes$, $R$ is stable under all
$g\in\GL_n(\C)$. Let $\varpi$ be the permutation matrix with $\varpi e_i=e_{n+1-i}$. The $j$-th factor of $\mathbf w(\varpi)\in V_\nu$ is
$e_n\wedge\dots\wedge e_{n-u_j+1}$, that of $\mathbf w(1)\in V_{\nu^c}$ is $e_1\wedge\dots\wedge e_{n-u_j}$, so $\beta(\mathbf w(\varpi),\mathbf w(1))=\pm1$ and
$R\ne V_{\nu^c}(\C)$. As $V_{\nu^c}(\C)$ is irreducible under $\GL_n(\C)$ (Part~IV, proof of \xlab{IV:lem:A3branch}, step (i): the restriction to the compact group is the irreducible representation of \xlab{p3:lem:defalg}), $R=0$.

\emph{All places.} Take $A=\bigotimes_\tau A_\tau$ (Kronecker product) and $\beta=\prod_\tau\beta_\tau$ on $\bigotimes_\tau T_\tau$. The three properties
pass to tensor products: (i) factor by factor; (ii) by the same Cauchy--Schwarz argument in the tensor product of the bases; (iii) since
$\bigotimes_\tau V_{\nu^c_\tau}$ is irreducible under $\prod_\tau\GL_n(\C)$ and $\beta(\otimes\mathbf w(\varpi),\otimes\mathbf w(1))=\pm1$.
\end{proof}
(Remark, not used: for the weights tested by machine, $A$ agrees up to sign with the matrix $M^{\mathsf T}G$ of
\cref{p6:red:lem:dual}, proved in Part~VI by another route; the wedge form gives integrality, invariance and the bound directly.)

\begin{lemma}[\NumberTag{LIN}\enspace interlacing gives a horizontal strip]\label{p6:gf:lem:strip}
Let $\lambda$ be a weight of $\GL_{n+1}$ \textup{(}columns $\kappa(h)$, $1\le h\le n$, exponent $e$; one place\textup{)} and $\mu$ a weight of $\GL_n$
\textup{(}columns $\kappa_\mu(h)$, $1\le h<n$, exponent $e_\mu$\textup{)} whose highest weights interlace, $\lambda_{q+1}\le\mu_q\le\lambda_q$. Put
$k(h)=\mu_{h-1}-\lambda_h$ \textup{(}$1\le h\le n$\textup{)}. Then $0\le k(h)\le\kappa(h)$, $\kappa_\mu(h)=k(h)+\kappa(h+1)-k(h+1)$ for $1\le h<n$, and
$e_\mu=e+k(n)$. In words: $\mu$ arises from $\lambda$ by keeping $k(h)$ of the columns of height $h$, shortening the other
$\kappa(h)-k(h)$ by one box \textup{(}columns of height $1$ disappear\textup{)}, and reading the $k(n)$ kept columns of height $n$ as a power of the
determinant.
\end{lemma}

\begin{proof}
$\lambda_{h-1}-\lambda_h=\kappa(h)$, so interlacing gives $0\le\mu_{h-1}-\lambda_h\le\kappa(h)$. For $1\le h<n$,
$\kappa_\mu(h)=\mu_{h-1}-\mu_h=(\lambda_h+k(h))-(\lambda_{h+1}+k(h+1))=\kappa(h+1)+k(h)-k(h+1)$, and $e_\mu=\mu_{n-1}=\lambda_n+k(n)=e+k(n)$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace the branching pairing]\label{p6:gf:lem:branchpair}
Let $\nu=\lambda_{Y,m}$ \textup{(}on $I_n$\textup{)}, $\lambda=\lambda_{\cOtY,m}$ \textup{(}on $I_{n+1}$\textup{)}, and assume \textup{(W4)} and \textup{(W5)}. There are
$B\in M_{I_\nu\times I_\lambda}(\Z)$, $B\neq0$, and integers $N_\tau$ with $|N_\tau|\le\sum_{h\le n}\kappa_{\cOtY,\tau}(h)+|e_{\cOtY,m,\tau}|$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\bigl(\rho_\nu(g)a\bigr)^{\mathsf T}B\,\rho_\lambda(\operatorname{diag}(g,s))\,v=\prod_\tau s_\tau^{N_\tau}\;a^{\mathsf T}Bv$ for every commutative ring $R$,
 $g\in\prod_\tau\GL_n(R)$, $s\in(R^\times)^\Phi$, $a\in R^{I_\nu}$, $v\in R^{I_\lambda}$;
\item $|a^{\mathsf T}Bv|\le(L!)^3\|a\|_W\|v\|_W$ for complex $a,v$, where $L\le b\,r^4$ is the number of boxes of $\lambda$;
\item every bilinear form $\Lambda$ on $W_\nu\times W_\lambda$ with $\Lambda(\rho_\nu(y)a,\rho_\lambda(\operatorname{diag}(y,1))v)=\Lambda(a,v)$ for all
 $y\in\prod_\tau U(n)$ \textup{(}the conjugate action of \xlab{p3:def:algform}\textup{)} is a multiple of $(a,v)\mapsto a^{\mathsf T}Bv$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The branching matrix.} Let $\mu=\nu^c$ be the dual weight of (W4) (it is the $\nu^c$ of \cref{p6:gf:lem:wedge}). Fix $\tau$. By (W4) and
\cref{p6:gf:lem:strip}, $\mu_\tau$ arises from $\lambda_\tau$ by keeping $k(h)$ of the columns of height $h$ and shortening the others. We apply
Part~III, \xlab{p3:gf:prop:branch} (in the proof of (T6)) with $p=0$, the set $\mathsf K$ of kept columns and $\mathsf S$ of shortened ones. Its
hypotheses with $p=0$ are: heights in $\{1,\dots,n\}$ (true for a weight of rank $n+1$), and kept heights $\le n-1$. The last condition can fail
only for kept columns of height $n$ ($k(n)>0$); for them we use the same construction: the truncation $\partial_j$ of a kept column of height
$n$ maps $\Lambda^nV$ to $\Lambda^nV'=\Q e_1\wedge\dots\wedge e_n$ (killing the $e_F$ with $n+1\in F$), so $T_\mu$ acquires $k(n)$ factors
$\Lambda^nV'$, on which $g\in M_n$ acts by $\det g$. The proof of \xlab{p3:gf:prop:branch} uses the bound $u_j\le n-1$ for kept columns only to
read $\mu$ as a weight in the sense of \xlab{p3:def:algform}; every step (the identity \xlab{p3:gf:eq:trunc}, the projection
$\Pi_\mu$ and \xlab{p3:gf:lem:fock} for the diagram $\mu$ with these columns of full height, the extremal tensor $F^*_j=\{1,\dots,u_j\}$, the
computation $\partial_j(w_1\wedge\dots\wedge w_n)=w'_1\wedge\dots\wedge w'_n$ in the integrality step, (c) and (d)) is stated and proved for heights
in $\{1,\dots,d\}$. The diagram with $k(n)$ full columns and the weight $\mu_\tau$ of \xlab{p3:def:algform} (those columns removed, exponent
$e+k(n)$) have the same coordinates: the standard products of minors of the former are $\det(y)^{k(n)}$ times those of the latter (a column of
height $n$ has the single filling $\{1,\dots,n\}$), so the Schur matrices differ by $\det(g)^{k(n)}$, which is absorbed by the exponent, and the
Gram matrices coincide (the kernel gains the factor $\det(y^{\mathsf T}x)^{k(n)}=\det(y)^{k(n)}\det(x)^{k(n)}$). We obtain
$\mathcal B_\tau\in M_{I_{\mu_\tau}\times I_{\lambda_\tau}}(\Z)$, $\mathcal B_\tau\ne0$, with $\mathcal B_\tau\rho_{\lambda_\tau}(\operatorname{diag}(g,s))=s^{N_\tau}\rho_{\mu_\tau}(g)\mathcal B_\tau$,
$N_\tau=\#\mathsf S_\tau+e_\tau=|\lambda_\tau|-|\mu_\tau|$ (parts (a), (d)), and $\|\mathcal B_\tau\xi\|_W\le c_\tau\|\xi\|_W$ with $1\le c_\tau\le(L_\tau!)^3$, $L_\tau$ the
number of boxes of the diagram $\mu_\tau$ (with $p=0$ the reduced diagram $\bar\mu$ is $\mu$ itself), which is at most the number of boxes of
$\lambda_\tau$. Moreover $|N_\tau|\le\#\mathsf S_\tau+|e_\tau|$, and $\#\mathsf S_\tau$ is at most the number of columns, hence at most the number of
boxes of $\lambda_\tau$; this is the stated bound. Put $\mathcal B=\bigotimes_\tau\mathcal B_\tau$.

\emph{The pairing.} Let $A$ be the matrix of \cref{p6:gf:lem:wedge} for $\nu$ (so $\nu^c=\mu$), and $B=A\mathcal B\in M_{I_\nu\times I_\lambda}(\Z)$. (i):
$(\rho_\nu(g)a)^{\mathsf T}A\,\mathcal B\,\rho_\lambda(\operatorname{diag}(g,s))v=\prod_\tau s_\tau^{N_\tau}(\rho_\nu(g)a)^{\mathsf T}A\rho_\mu(g)(\mathcal Bv)=\prod_\tau s_\tau^{N_\tau}a^{\mathsf T}A\,\mathcal Bv$
by \cref{p6:gf:lem:wedge}(i); these are identities over $\Z[g,s,\det(g)^{-1},s^{-1}]$, valid over every $R$. (ii): $|a^{\mathsf T}A(\mathcal Bv)|\le\|a\|_W\|\mathcal Bv\|_W\le
\prod_\tau c_\tau\|a\|_W\|v\|_W$ and $\prod_\tau(L_\tau!)^3\le(L!)^3$ with $L=\sum_\tau L_\tau$; $L\le b\,r^4$ by (W5). $B\ne0$: $\mathcal B\neq0$ (a Kronecker product
of non-zero matrices) and $A$ is injective on $\C^{I_\mu}$ in the sense of \cref{p6:gf:lem:wedge}(iii).

(iii) Write $\Lambda(a,v)=a^{\mathsf T}\Lambda v$. For $y\in\prod_\tau U(n)$, $\rho_\nu(y)=\rho^{\mathrm{alg}}_\nu(\bar y)$ and $\bar y$ runs over $\prod_\tau U(n)$, so
$\rho^{\mathrm{alg}}_\nu(y)^{\mathsf T}\Lambda\rho^{\mathrm{alg}}_\lambda(\operatorname{diag}(y,1))=\Lambda$ for all unitary $y$. The entries of both sides are holomorphic on
$G'=\prod_\tau\GL_n(\C)$; by the unitary trick written out in step (ii) of the proof of \xlab{IV:lem:A3branch}, the identity holds
on $G'$. So $\Lambda\colon W_\lambda\to W_\nu^*$ (with $W_\nu^*$ carrying $y\mapsto\rho_\nu(y)^{-\mathsf T}$) intertwines $\operatorname{diag}(y,1)$ with the dual action. Both
are irreducible holomorphic representations ($W_\lambda$ of $\prod_\tau\GL_{n+1}(\C)$ by step (i) of the same proof, $W_\nu^*$ as the dual of an irreducible one), so
by Part~IV, \xlab{IV:gf:multone}, such maps form a space of dimension $\le1$. $B$ lies in it by (i) with $s=1$ (and $\bar y$ for $g$), and $B\ne0$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace periods over $U(Y^m_m)$]\label{p6:gf:lem:period}
Let $g$ be a real point of $U(I_{n+1})$. There is $c(g)\in\C$ such that for all open $K_1,K_2$, $\eta\in M_\nu(I_n,K_1)$, $\psi\in M_\lambda(I_{n+1},K_2)$ and
$u\in U(1)(\bbA_f)$,
\[
\int_{[U(I_n)]}\eta^\natural(h)\,\psi^\natural\bigl(\operatorname{diag}(h,u)\,g\bigr)\,dh=c(g)\int_{\Gamma\backslash G_f}\eta(h)^{\mathsf T}B\,\psi(\operatorname{diag}(h,u))\,dh ,
\]
where for $h=(x,h_f)$ the point $\operatorname{diag}(h,u)g$ has archimedean part $\operatorname{diag}(x,1)g$ and finite part $\operatorname{diag}(h_f,u)$.
\end{lemma}

\begin{proof}
Let $F(h)$ be the integrand on the left. It is left invariant under $\Gamma=U(I_n)(E^+)$ ($\operatorname{diag}(\gamma,1)$ is rational in $U(I_{n+1})$, and
$\eta^\natural,\psi^\natural$ are automorphic), and right invariant in $h_f$ under $K=\{k\in K_1:\operatorname{diag}(k,1)\in K_2\}$, since
$\operatorname{diag}(h_fk,u)=\operatorname{diag}(h_f,u)\operatorname{diag}(k,1)$. By the unfolding recalled after \eqref{p6:gf:eq:finint}, the left side is
$\int_{\Gamma\backslash G_f}\Lambda_g(\eta(h_f),\psi(\operatorname{diag}(h_f,u)))\,dh_f$ with
\[
\Lambda_g(a,b')=\int_{G_\infty}\bigl\langle v^+_\nu,\rho_\nu(x^{-1})a\bigr\rangle\,\bigl\langle v^+_\lambda,\rho_\lambda\bigl(g^{-1}\operatorname{diag}(x^{-1},1)\bigr)b'\bigr\rangle\,dx
\]
(definition of $\natural$, \xlab{p3:lem:defalg}), a bilinear form in $(a,b')$ that depends only on $g$. Replacing $(a,b')$ by
$(\rho_\nu(y)a,\rho_\lambda(\operatorname{diag}(y,1))b')$ and substituting $x\mapsto yx$ (Haar measure) shows that $\Lambda_g$ is invariant in the sense of
\cref{p6:gf:lem:branchpair}(iii); so $\Lambda_g(a,b')=c(g)\,a^{\mathsf T}Bb'$.
\end{proof}

\paragraph{Denominators.} The following is \cref{p6:gf:lem:indicator} (in Part~VI) for a modulus with exponents; the proof is the
same, with the finite Fourier expansion modulo $\prod_ww^{e_w}$.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace indicator data are standard]\label{p6:gf:lem:indicatorexp}
Let $A$ be a finite set of finite places of $E$ as in \cref{p6:gf:lem:Amodel}, $e_w\ge1$ \textup{(}$w\in A$\textup{)}, $\mathfrak m=\prod_{w\in A}w^{e_w}$,
$N\ge1$, $\Psi\colon(\cO_E/\mathfrak m)^N\to\C$ with values integral at $\iota$, and $\phi_\Psi=\Psi_A\otimes\phi^{0,A}_f$. Let $\iota$ lie over the
prime $\ell$, $\delta\in\Z_{>0}$ with $\delta\in w^{e_w}$ for every $w\in A$ above $\ell$, and $q_\ell=\prod_{w\in A,\,w\mid\ell}q_w^{e_w}$. Then
$q_\ell^N\cvac^N\phi_\Psi\in\Sdat_\ell(I_N,\delta)$ \textup{(}Part~IV, \xlab{IV:def:standard}(iv)\textup{)}. More precisely, if $\Psi$ is the indicator of one class
$x+\mathfrak m$ and $q=\prod_{w\in A}q_w^{e_w}$, then $\cvac^N\phi_\Psi=q^{-N}\sum_{j\in J}\epsilon_j\,\mathsf H(z_j)\Vac$ with $\#J=q^N$, roots of unity $\epsilon_j$, and finite
vectors $z_j$ whose component at $\bar w$ lies in $\bar w^{-e_w}\cO_{\bar w}^N$ \textup{(}$w\in A$\textup{)} and whose other components are integral.
\end{lemma}

\begin{proof}
By linearity (the values of $\Psi$ are integral at $\iota$, and $\Sdat_\ell$ is an $\cO_\iota$-module) we may take $\Psi$ the indicator of one class
$x+\mathfrak m$, $x\in\cO_A^N$. Let $Y=\prod_{w\in A}(\varpi_w^{-e_w}\cO_w)^N$ and $q=\prod_{w\in A}q_w^{e_w}$, so $\#(Y/\cO_A^N)=q^N$. For $u\in\cO_A^N$ the
map $y\mapsto\psi_0(\langle y,u\rangle)$ is a character of $Y/\cO_A^N$ ($\psi_0$ as in (M3$_A$)); it is trivial iff $u\in\mathfrak m\cO_A^N$: if
$u\in\mathfrak m\cO_A^N$ then $\langle y,u\rangle\in\cO_A$; conversely, triviality gives $\psi_0(\varpi_w^{-e_w}s\,u_{w,i})=1$ for all $s\in\cO_w$, so
$\varpi_w^{-e_w}u_{w,i}\in\cO_w$ by self-duality of $\cO_w$. Orthogonality of characters gives
$\mathbf 1_{x+\mathfrak m\cO_A^N}(T)=q^{-N}\sum_{y\in Y/\cO_A^N}\psi_0(\langle y,T-x\rangle)\mathbf 1_{\cO_A^N}(T-x)$. From here the proof of
\cref{p6:gf:lem:indicator} applies word for word (with $z(y)$ supported on $\bar A$, $z(y)^c_w=y_w$, and $z'_w=-x_w$): $\cvac^N\phi_\Psi$ is $q^{-N}$
times a sum of $q^N$ roots of unity times vectors $\mathsf H(z)\Vac$, where the component of $z$ at $\bar w$ lies in $\bar w^{-e_w}\cO_{\bar w}^N$
and the other components are integral. If $\bar w$ lies above $\ell$ then so does $w$, $\delta\in w^{e_w}$ and $\delta=\bar\delta\in\bar w^{e_w}$, so
$\delta z$ is integral above $\ell$. Finally $q^{-N}=q_\ell^{-N}\prod_{w\nmid\ell}q_w^{-e_wN}$, the second factor being a unit at $\iota$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace one kernel: denominators]\label{p6:gf:lem:kerneldenom}
Let $e$ be an edge of the last path, $x\in M_{n_2\times n_1}(\cOR)$, $\ell\nmid\Nm Q$ a prime, $\iota$ above $\ell$, and
$d_e=(M^{b})^{fN_e}(M^bd)^{|\kappa_e|}$. For all finite points $g,h$ and every $\xi\in W_{\lambda_{z,a}}$ with $g^{-1}\cdot\iota(\xi)$ integral, the
vector $h^{-1}\cdot\iota\bigl(d_eK^e_x(g,h)\xi\bigr)$ is integral \textup{(}$\ell$-adic actions of Part~III, \xlab{p3:def:integral}\textup{)}.
\end{lemma}

\begin{proof}
\emph{The datum.} $\cvac^{N_e}\phi_x$ is $\cvac^{N_e}\phi_\Psi$ for the space $\Hom(I_{n_1},I_{n_2})\cong I_{N_e}$ (with the form $\tr(X^*Y)$, a standard
definite space of rank $N_e$) and $\Psi=\mathbf 1_{\{x\}}$, $\mathfrak m=\cOm$, $A$ as above. Apply \cref{p6:gf:lem:indicatorexp} with
$\delta=M^b$. The places of $Q$ are not above $\ell$. If $\ell\nmid M$, no place of $A$ is above $\ell$ and $q_\ell=1$. If $\ell\mid M$, then
$\ell=p_i$ ($M=p_0p_1$), the places of $A$ above $\ell$ are the $f$ chosen places above $\mathfrak p_i$, each of degree one with exponent $b$
(Part~II, \xlab{lem:data-basic}(j)), so $q_\ell^{N_e}=p_i^{fbN_e}$ divides $(M^b)^{fN_e}$; and $M^b=\pi_M^b\bar\pi_M^b\in w^b$ for these $w$. Hence
$F_0:=(M^b)^{fN_e}\cvac^{N_e}\phi_x\in\Sdat_\ell(I_{N_e},M^b)$.

\emph{Points integral above $\ell$.} Let $g,h$ be integral above $\ell$ (then so are $g^{-1}$, $h^{-1}$). $\Wrep_f(g,h)$ is $\mathsf a(\det h)\mathsf
b(\det g)^{-1}$ times the Weil operator of $(g,h)$; the latter preserves $\Sdat_\ell(I_{N_e},M^b)$ (Part~IV, \xlab{IV:prop:A14}(b), pairs of spaces), and the
character values are units at $\iota$ by \cref{p6:gf:lem:charunit} ($\mathsf a,\mathsf b$ have weights and tame parts, Part~III, \xlab{p3:lem:upsilon}(b)).
So $\Wrep_f(g,h)F_0\in\Sdat_\ell(I_{N_e},M^b)$, and by \eqref{p6:gf:eq:jets} and \xlab{IV:prop:A14}(c) (with $c=1$, $\delta=M^b=\bar\delta$, and the integral
homogeneous polynomials $\mathsf S_{\iota'\iota}$ of degree $|\kappa_e|$),
$|\iota((M^b)^{fN_e}K^e_x(g,h)_{\iota'\iota})|\le|\iota(1/(M^bd))|^{|\kappa_e|}$. So $d_eK^e_x(g,h)$ has $\iota$-integral entries. If
$g^{-1}\cdot\iota(\xi)$ is integral, so is $\iota(\xi)=g\cdot(g^{-1}\cdot\iota(\xi))$ (the $\ell$-adic action of an element integral above $\ell$, with
integral inverse, preserves integral vectors: proof of \xlab{p3:lem:integral}(d)); hence $\iota(d_eK^e_x(g,h)\xi)$ and $h^{-1}\cdot\iota(d_eK^e_x(g,h)\xi)$ are
integral.

\emph{All points.} By weak approximation for the unitary groups at the places above $\ell$ (as in the proof of \cref{p6:gf:lem:np}, Step~3), choose
rational $\gamma,\varepsilon$ with $\gamma g$ and $\varepsilon h$ integral above $\ell$. The equivariance of the jet kernel (\xlab{p3:lem:definitelift}) gives
$K^e_x(\gamma g,\varepsilon h)=\rho_{\lambda_{z,a+1}}(\varepsilon)K^e_x(g,h)\rho_{\lambda_{z,a}}(\gamma)^{-1}$. For rational $\gamma$,
$\iota(\rho(\gamma)\xi)=\gamma\cdot\iota(\xi)$ (remark after \xlab{p3:def:integral}); so $(\gamma g)^{-1}\cdot\iota(\rho(\gamma)\xi)=g^{-1}\cdot\iota(\xi)$ is
integral, and the previous step at $(\gamma g,\varepsilon h)$ applied to $\rho(\gamma)\xi$ shows that $(\varepsilon h)^{-1}\cdot\iota(\rho(\varepsilon)d_eK^e_x(g,h)\xi)=
h^{-1}\cdot\iota(d_eK^e_x(g,h)\xi)$ is integral.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace the flip scalar]\label{p6:gf:lem:flip}
Let $\ell\nmid\Nm Q$. Then $M^bq_1u_\vartheta$ and $M^bq_1u_\vartheta^{-1}$ are integral at every place of $E$ above $\ell$.
\end{lemma}

\begin{proof}
$u_\vartheta=\bar t\bar\alpha/(t\alpha)$ (\cref{p6:red:ss:grids}). $\Nm Q\cdot M^b\in\cOm$ (as $M^b=\pi_M^b\bar\pi_M^b$ and $\Nm w\in w$), so $\Nm Q\cdot M^b/t$ is
integral; $\bar t$ is integral; $\alpha^{-1}$ is integral and $q_1\alpha$ is integral, because $\alpha$ has the components $\Phi'_{q_1}(\zeta)^{-1}$ or $1$
and $\Phi'_{q_1}(\zeta)\mid q_1$ in $\cO_E$ (Part~III, \xlab{p3:lem:weildataexist}(b) and its proof); hence $q_1\bar\alpha$ is integral. The product
$\Nm Q\,M^bq_1u_\vartheta$ is integral, and $\Nm Q$ is a unit above $\ell$. Since $u_\vartheta\bar u_\vartheta=1$, $u_\vartheta^{-1}=\bar u_\vartheta$, and the set of
places above $\ell$ is stable under conjugation.
\end{proof}

\paragraph{Sizes.}
\begin{lemma}[\AnalysisTag{ANA}\enspace one kernel at all conjugates on the last path]\label{p6:gf:lem:conjkernel}
Let $\vartheta=1$. For every edge $e$ of the last path, every $x\in M_{n_2\times n_1}(\cOR_1)$, all finite points $g,h$, all $\sigma\in\Aut\C$ and
$\xi\in W_{\lambda_{z,a}}$, $\|\sigma(K^e_x(g,h)\xi)\|_W\le\exp(x^{99}b^2)\,\|\sigma\xi\|_W$.
\end{lemma}
\providecommand{\psiA}{\boldsymbol{\psi}}
\providecommand{\cKs}{c_K}

\emph{Idea.} The indicator datum is an average of $q^{N_e}$ Heisenberg translates of the integral vacuum with root-of-unity coefficients, so it
suffices to treat one translate; for one translate the argument is Steps~0--2 of the proof of Part~IV, \xlab{IV:prop:A51}, read for the pair
$(I_{n_1},I_{n_2})$, the weight $\lambda_{z,a}$, the characters of the edge and the scale $\omega_0$ (instead of $\pi_M\omega_0$). The only new input is that
the values of the edge characters at finite points have all their conjugates of modulus one.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace conjugates of character values]\label{p6:gf:lem:charconj}
Let $\mu$ be an automorphic character of $U(1)$ with a weight and a tame part \textup{(}Part~III, \xlab{p3:def:u1char}\textup{)} and $y\in U(1)(\bbA)$ with
$y_\infty=1$. Then $|\sigma(\mu(y))|=1$ for every $\sigma\in\Aut\C$.
\end{lemma}

\begin{proof}
Let $\mathfrak a$ be the fractional ideal of $E$ of the finite idele $y$; since $y\bar y=1$, $\mathfrak a\bar{\mathfrak a}=\cO_E$. Let $h$ be the class number of $E$
and $\mathfrak a^h=(\beta)$, $\beta\in E^\times$. Then $\gamma=\beta/\bar\beta$ satisfies $\gamma\bar\gamma=1$, i.e.\ $\gamma\in U(1)(E^+)$, and its ideal is
$\mathfrak a^h\bar{\mathfrak a}^{-h}=\mathfrak a^{2h}$, the ideal of $y^{2h}$. So $u=\gamma^{-1}y^{2h}\in U(1)(\bbA)$ has finite part in $\prod_w\cO_w^\times$ (integral) and archimedean
components $u_\tau=\tau(\gamma)^{-1}$. As $\mu$ is trivial on $U(1)(E^+)$,
\[
\mu(y)^{2h}=\mu(u)=\prod_{\tau\in\Phi}\tau(\gamma)^{-\mathrm w(\tau)}\prod_w\psi_w(u_w\bmod w).
\]
The $\psi_w(\cdot)$ are roots of unity (characters of finite groups), and for every $\sigma$, $\sigma\tau$ is an embedding of the CM field $E$, so
$|\sigma\tau(\gamma)|^2=\sigma\tau(\gamma\bar\gamma)=1$ (complex conjugation commutes with every embedding of a CM field, as in the proof of \xlab{p3:lem:charexist}). Hence
$|\sigma(\mu(y))|^{2h}=|\sigma(\mu(y)^{2h})|=1$.
\end{proof}

\begin{proof}[Proof of \cref{p6:gf:lem:conjkernel}]
Fix $e=e_{z,a}$ with $n_1=n_{z,a}$, $n_2=n_{z,a+1}$, $x$, $g$, $h$, $\sigma$, $\xi$. We write $V=\Hom(I_{n_1},I_{n_2})$, a standard definite space of rank $N_e$ (form $\tr(X^*Y)$, as
in the proof of \cref{p6:gf:lem:kerneldenom}), $\Vac$ its integral vacuum (Part~IV, \xlab{IV:def:standard}(iii)), and use Part~IV's conventions
(\xlab{IV:subsec:A5conv}): $\|v\|_W^2=v^*Gv$ with the rational positive definite Gram matrix $G$ of $W_\lambda$ in its standard basis, and $\sigma v$ the vector of
conjugated coordinates. The Schur matrix of \eqref{p6:gf:eq:jets} is Part~III's $\mathsf S$ (\xlab{p3:gf:schur}) for the column numbers of $\lambda_{z,a+1}$ at each
$\tau$; by (W1) of \cref{p6:gf:lem:lastweights} all its columns of height $<n_2$ have height $\le n_1$; it is Part~IV's $\rho_\lambda(z)$ of \xlab{IV:eq:kernelvalue}. Let
$l_{\tau,i}$ ($i<n_1$) be its row lengths; $\sum_{\tau,i}l_{\tau,i}=|\kappa_e|$ (the number of boxes).

\emph{Step 0: reductions.} (i) By \xlab{IV:lem:A50} there is $\sigma'\in\Aut(\C/K)$ with $|\sigma(t)|=|\sigma'(t)|$ for all $t$; as $\sigma'=\sigma$ or $\sigma'=c\circ\sigma$ ($c$ complex
conjugation) and $G$ is real, $\|\sigma v\|_W=\|\sigma'v\|_W$ for every $v$. So we may assume $\sigma\in\Aut(\C/K)$.
(ii) By the last sentence of \cref{p6:gf:lem:indicatorexp} (with $N=N_e$, $\Psi=\mathbf 1_{\{x\}}$, the modulus $\cOm(\vartheta)$ and its places $A$),
$\cvac^{N_e}\phi_x=q^{-N_e}\sum_{j\in J}\epsilon_j\,\mathsf H(z_j)\Vac$ with $\#J=q^{N_e}$, $q\in\Z_{>0}$, roots of unity $\epsilon_j$ and finite vectors $z_j$. The kernel
\eqref{p6:gf:eq:kernel} is linear in the datum; let $K_j(g,h)$ be the kernel with $\cvac^{N_e}\phi_x$ replaced by $\mathsf H(z_j)\Vac$ (entries
$\mathsf S_{\iota'\iota}(\partial)J_{\omega_0}(\Wrep_f(g,h)\mathsf H(z_j)\Vac)(0)$). Then $\sigma(K^e_x(g,h)\xi)=q^{-N_e}\sum_j\sigma(\epsilon_j)\,\sigma(K_j(g,h)\xi)$, and since
$|\sigma(\epsilon_j)|=1$, $\|\sigma(K^e_x(g,h)\xi)\|_W\le\max_j\|\sigma(K_j(g,h)\xi)\|_W$. Fix $j$ and write $z=z_j$.
(iii) $\Wrep_f(g,h)=\mathsf a(\det h)\mathsf b(\det g)^{-1}\omega(k)$ with $k=\mathbf i(g,h)$ a finite point of $U(V)$ ($\omega$ the Weil operators of $V$; proof of
\cref{p6:gf:lem:kerneldenom}). By \xlab{p3:def:heisenberg}(b), $\mathsf H(z)=c(z)\varrho(\alpha z)$ with $c(z)=\psiA_f(\frac12c_\jmath\jmath\alpha\bar\alpha\langle z,z\rangle_W)$,
a root of unity; $\langle kz,kz\rangle_W=\langle z,z\rangle_W$ and $\omega(k)\varrho(\alpha z)\omega(k)^{-1}=\varrho(\alpha kz)$ (Part~III, \xlab{p3:subsec:weilrep}, ``Heisenberg operators''), so
\[
\Wrep_f(g,h)\mathsf H(z)\Vac=\chi\,c(z)\,\varrho(\alpha kz)\,\omega(k)\Vac,\qquad \chi=\mathsf a(\det h)\mathsf b(\det g)^{-1}.
\]
$\mathsf a$, $\mathsf b$ have weights and tame parts (proof of \cref{p6:gf:lem:kerneldenom}; Part~III, \xlab{p3:lem:upsilon}(b)), so $|\sigma(\chi)|=1$ by
\cref{p6:gf:lem:charconj}, and $|\sigma(c(z))|=1$. Hence, with $F=\varrho(\alpha kz)\omega(k)\Vac$ and $K_F$ the kernel with entries
$\mathsf S_{\iota'\iota}(\partial)J_{\omega_0}(F)(0)$, $\|\sigma(K_j(g,h)\xi)\|_W=\|\sigma(K_F\xi)\|_W$. $F$ is of the form treated in Part~IV, \xlab{IV:lem:A51val}: a finite
Heisenberg translate of $\omega(k)\Vac$, $k$ a finite point.

\emph{Step 1: Galois and Fock.} For $\eta\in W_{\lambda_{z,a+1}}$ put $P_{\eta,\xi}(w)=\eta^{\mathsf T}\mathsf S(w)\xi$, a polynomial in the $fN_e$ Fock coordinates
$w=(w_{\tau,rc})$; then $\eta^{\mathsf T}K_F\xi=P_{\eta,\xi}(\partial)J_{\omega_0}(F)(0)$, and $J_{\omega_0}(F)=G^{\omega_0}_F$ in the notation of \xlab{IV:subsec:A51}
(\xlab{IV:def:standard}(ii)). Let $L_\sigma$, $t_\sigma$ be as in Part~IV, \xlab{IV:lem:A51conj}, for $V$ (it is stated for any standard definite space), and
$F'=L_\sigma F$. By (i) there, $\sigma\bigl(P_{\eta,\xi}(\partial)G^{\omega_0}_F(0)\bigr)=P'(\partial)G^{t_\sigma}_{F'}(0)$, where $P'$ is $P_{\eta,\xi}$ with conjugated
coefficients and the variables renamed by $\sigma$ ($z_{\tau,\cdot}\mapsto z_{\sigma\tau,\cdot}$). As $\mathsf S$ has integral coefficients,
$P'(w)=\sigma(\eta)^{\mathsf T}\mathsf S'(w)\sigma(\xi)$, where $\mathsf S'$ is the Schur matrix of the family of diagrams that has at $\sigma\tau$ the diagram that $\lambda_{z,a+1}$ has at
$\tau$ (the same row lengths, relabelled). Since $G^{t}_{F'}(w)=G^1_{F'}(tw)$, $P'(\partial)G^{t_\sigma}_{F'}(0)=P'(t_\sigma\partial)G^1_{F'}(0)$. By Part~III's Fock formula
(\xlab{p3:lem:weiltoolkit}(T4); Part~IV, \xlab{IV:eq:fock}) $G^1_{F'}$ is entire with $|G^1_{F'}(y)|=e^{|y|^2/2}|F'(y_\infty)|$, and by \xlab{IV:lem:A51val} (with $n_V=N_e$)
$|F'(y_\infty)|\le e^{c_1}$, $c_1=C_1(q_1N_e+1)^2$. So \xlab{IV:lem:A51BF} applies with $C=e^{c_1}$:
\[
|\sigma(\eta^{\mathsf T}K_F\xi)|\le e^{c_1}\int_{\C^{fN_e}}\bigl|\sigma(\eta)^{\mathsf T}\mathsf S'(t_\sigma\bar y)\sigma(\xi)\bigr|\,e^{-|y|^2/2}\,d\mu(y).
\]

\emph{Step 2: Schur bound and Cauchy's estimate.} $\|\sigma(K_F\xi)\|_W$ is the supremum of $|\eta'^{\mathsf T}\sigma(K_F\xi)|$ over the $\eta'$ with $|\eta'^{\mathsf T}v|\le\|v\|_W$ for all
$v$ (take $\eta'=G^{\mathsf T}\bar u/\|u\|_W$ for $u=\sigma(K_F\xi)\neq0$); writing $\eta'=\sigma(\eta)$ and using $\sigma(\eta^{\mathsf T}K_F\xi)=\sigma(\eta)^{\mathsf T}\sigma(K_F\xi)$, it suffices
to bound the integral for such $\eta$. By \xlab{IV:lem:A51schur} (for the relabelled family) at $w=t_\sigma\bar y$, the integrand is at most
$\|\sigma\xi\|_W(\prod_{\tau,i}\varrho_{\tau,i}^{l_{\tau,i}})^{1/2}e^{-|y|^2/2}$ with $\varrho_{\tau,i}\ge0$, $\sum\varrho_{\tau,i}\le|t_\sigma|^2|y|^2=T|y|^2$, $T=1/\Omega$
(\xlab{IV:lem:A51conj}: $|t_\sigma|^2=1/\Omega$, \xlab{IV:thm:A52}(iii)). By Cauchy's estimate \xlab{IV:eq:cauchy} with $e^v=Te$,
$\prod\varrho_{\tau,i}^{l_{\tau,i}}\le\exp\bigl(\sum_{\tau,i}(\log l_{\tau,i}!+l_{\tau,i}\log T+l_{\tau,i})\bigr)\exp(e^{-1}|y|^2)$. Since $\frac12(1-e^{-1})\ge\frac14$ and
$\int e^{-|y|^2/4}d\mu=4^{fN_e}$,
\begin{equation}\label{p6:gf:ck:eq:bound}
\|\sigma(K^e_x(g,h)\xi)\|_W\le\exp\Bigl(c_1+fN_e\log4+\tfrac12\sum_{\tau,i}\bigl(l_{\tau,i}+\log l_{\tau,i}!+l_{\tau,i}\log T\bigr)\Bigr)\,\|\sigma\xi\|_W .
\end{equation}
(This is Steps~1--2 of the proof of \xlab{IV:prop:A51} with the scale $c=1$ and $L=1$; the character factor of Step~0 there is $\chi c(z)$ here.)

\emph{Step 3: the size.} We use Part~II's bounds as recorded in the proof of \cref{p6:red:prop:last}(b) ($\log b\le x^{1/100}$, $f,q_1\le x^{12}$, $d<x$, $r\le3x^5$,
$n_m\le12r\sqrt x$) and in the proof of Part~IV, \xlab{IV:lem:A5scales} ($C_1\le\log\log b$, $\rd_E\le q_1d\le x^{13}$, $|\cKs|+2\le\log b$). $N_e\le4n_m^2\le5184x^{11}$, so
$c_1\le x\,(5185x^{23})^2\le x^{48}$ and $fN_e\log4\le x^{24}$. By (W5), $L:=\sum l_{\tau,i}=|\kappa_e|\le br^4\le81x^{20}b$, and $\sum\log l_{\tau,i}!\le L\log L\le
81x^{20}b\cdot(25\log x+\log b)\le x^{21}b$. $|\log T|=|\log\Omega|\le|\cKs|+\log2\pi+\log\rd_E\le\log b+13\log x\le2x^{1/100}$ ($\Omega=e^{\cKs}2\pi/\rd_E$,
\xlab{IV:subsec:A5conv}), so $\frac12\sum l_{\tau,i}(1+|\log T|)\le x^{21}b$. The exponent in \eqref{p6:gf:ck:eq:bound} is at most $x^{48}+x^{24}+2x^{21}b\le x^{99}b^2$.
\end{proof}

\noindent\emph{Inherited.} Through Part~IV, \xlab{IV:lem:A51conj}: Part~III's (T3) and (T4) (proved in Part~III, \xlab{p3:lem:weiltoolkit}(T3) and (T4); (T4) also directly through the Fock formula);
through \xlab{IV:lem:A51val}: the vacuum constant (\xlab{IV:lem:Cvac}) and the inputs of that lemma's proof (proved there); through
\cref{p6:gf:lem:indicatorexp}: (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel} (proved); (W1), (W5) of
\cref{p6:gf:lem:lastweights}.
 
\begin{proof}[Proof of \cref{p6:red:prop:last}]
\emph{Domain of the triples.} In (a)--(c) the triples $(\vartheta,y',\varphi)$ are those with $y'$ fixed by $K(\cOm(\vartheta))$ and $\varphi$ of level
$K(\cOb)$ (the space on which $\cOres$ is defined); $\cOE$ is defined only for these (\cref{p6:red:def:end}), and the notions $\propto_\Gamma$ and
``transfers periods'' of \cref{p6:red:def:pathdata}(c),(d) are stated with this domain of triples (the turns do not change the triple). This is the only case used:
in \eqref{p6:red:eq:key} $y'=\delta_x(v)$ has level $J(\cOm_0(\vartheta))\supset K(\cOm(\vartheta))$.

\emph{Step 1: analytic lifts are algebraic lifts.} Let $e=e_{z,a}$, $x\in M_{n_2\times n_1}(\cOR)$, and let $P_e=u_eP^\circ_e$ ($u_e\neq0$) be the fixed joint
harmonic of the edge (\cref{p6:red:ss:grids}, ``Moves''; the joint harmonics of a definite pair are the non-zero multiples of $P^\circ_e$,
\xlab{p3:gf:defjh}). For $\psi\in M_{\lambda_{z,a}}(I_{n_1},K')$, $K'$ open, choose $K\subset K'\cap K(\cOm)$ open; $K$ fixes $\phi_x$ (by
\xlab{p3:cor:datumscalar}(a) with $k'=1$: $\Wrep_f(k,1)\phi_x=\mathsf b(\det k)^{-1}\phi_{x\bar k^{-1}}=\phi_x$, as $\bar k=1$ and the tame part of $\mathsf b$
is supported in $A$). By (W2), (W3) the hypotheses of \xlab{p3:lem:definitelift} hold, and that lemma (with $\beta=u_e/\dim W_{\lambda_{z,a}}$, as in its proof)
and \eqref{p6:gf:eq:finint} give
\begin{equation}\label{p6:gf:eq:step1}
\lift_{P_e\otimes\phi_x}(\psi^\natural)=\beta_e\,\bigl(I^e_x\psi\bigr)^\natural,\qquad (I^e_x\psi)(h)=\int_{\Gamma\backslash G_f}K^e_x(g,h)\psi(g)\,dg,\qquad
\beta_e=\frac{u_e}{\dim W_{\lambda_{z,a}}\,\omega_0^{|\kappa_e|}\cvac^{N_e}} ,
\end{equation}
$\beta_e\ne0$ depending only on the edge. ($I^e_x\psi$ is an algebraic form of weight $\lambda_{z,a+1}$, by the last paragraph of the proof of
\xlab{p3:lem:definitelift}.) Iterating along the halves, for a tuple $S$, $F^Y_S(y')=\beta^Y(I^Y_Sy')^\natural$ and $F^{\cOtY}_S(\varphi)=\beta^{\cOtY}(I^{\cOtY}_S\varphi)^\natural$,
where $I^z_S$ is the composite of the $I^{e_{z,a}}_{S_{e_{z,a}}}$ and $\beta^z=\prod_{a<m}\beta_{e_{z,a}}$; here $y'$ and $\varphi$ are read as algebraic forms
by (W2).

\emph{Step 2: the period.} By \cref{p6:red:def:gridperiod} (with $l=m$, $\iota_\vartheta(h)=\operatorname{diag}(h,u_\vartheta^m)$), Step~1 and
\cref{p6:gf:lem:period} (with $u=u_\vartheta^m$),
\[
\cOP_{\rm last}(\Psi;(\vartheta,y',\varphi);g)=\beta^Y\beta^{\cOtY}c(g)\sum_S\Psi(S)\int_{\Gamma\backslash G_f}(I^Y_Sy')(h)^{\mathsf T}B\,(I^{\cOtY}_S\varphi)(\operatorname{diag}(h,u_\vartheta^m))\,dh .
\]
Expanding the $I$'s, the right side is $\beta^Y\beta^{\cOtY}c(g)$ times the iterated integral, over one variable $g_{z,a}\in U(I_{n_{z,a}})(\bbA_f)$ for each
node $(z,a)$ with $a<m$ and one variable $h$ for the node $(m,m)$, each modulo the rational points, of
\[
\begin{aligned}
T(g_\bullet,h)&=\sum_S\Psi(S)\,T_S(g_\bullet,h),\\
T_S &= \Bigl(K^{Y}_{m-1}(g_{Y,m-1},h)\cdots K^Y_0(g_{Y,0},g_{Y,1})\,y'(g_{Y,0})\Bigr)^{\mathsf T}\\
&\qquad\times B\Bigl(K^{\cOtY}_{m-1}(g_{\cOtY,m-1},\hat h)\cdots
K^{\cOtY}_0(g_{\cOtY,0},g_{\cOtY,1})\,\varphi(g_{\cOtY,0})\Bigr),
\end{aligned}
\]
with $K^z_a=K^{e_{z,a}}_{S_{e_{z,a}}}$ and $\hat h=\operatorname{diag}(h,u^m_\vartheta)$; here the operator $\times$ means the ordinary product of two matrices.
All functions involved are locally constant and the sums finite, so the order of
integration and summation is irrelevant. $T_S$ is left invariant under the rational points in each variable separately: by the equivariance
$K(\gamma g,\gamma'h')=\rho(\gamma')K(g,h')\rho(\gamma)^{-1}$ of each kernel (\xlab{p3:lem:definitelift}), the factors $\rho(\gamma)$ cancel between the two kernels
at an inner node, between the first kernel and $y'(\gamma g)=\rho(\gamma)y'(g)$ (resp.\ $\varphi$) at an outer node, and at $(m,m)$ by
\cref{p6:gf:lem:branchpair}(i) with $s=1$, since $\operatorname{diag}(\gamma h,u^m_\vartheta)=\operatorname{diag}(\gamma,1)\hat h$ with $\operatorname{diag}(\gamma,1)$
rational.

\emph{Step 3: invariance under the levels.} Let $p$ be a node of the last path and $k\in K_p$ (for $p=(m,m)$: $k\in K(\cOb)$ in $U(I_n)$, acting on $h$, and
correspondingly $\hat h\mapsto\hat h\operatorname{diag}(k,1)$). Let $g$ be the family of matrices over $\cOR$ that is the reduction $\bar k$ of $k$ at $p$
(at $(m,m)$: $\bar k$ in grid $Y$ and $\operatorname{diag}(\bar k,1)$ in grid $\cOtY$) and $1$ at all other nodes of the grids. It is admissible
(\cref{p6:red:def:pathdata}(a)): at the start node of grid $Y$, $k\in K(\cOm)$ and $\bar k=1$; at the start node of grid $\cOtY$, $k\in K(\cOb)$ and
$\bar k\equiv1\bmod\cOb$; at the diagonal nodes $(l,l)$, $l<m$, both entries are $1$, and at $(m,m)$ they are $\bar k$ and $\operatorname{diag}(\bar k,1)$.
For an edge $e\colon p_1\to p_2$ and $k_i\in K_0$ at its ends with reductions $g_{p_i}$, \xlab{p3:cor:datumscalar}(a) gives
$\Wrep_f(k_1,k_2)\phi_x=\chi_e(\det g_{p_2})\chi_e(\det g_{p_1})^{-1}\phi_{g_{p_2}xg_{p_1}^{-1}}$, where $\chi_e$ is the residue character of $e$ (both characters
of the edge have the tame part of the edge character, as $\upsilon$ has trivial tame part, \xlab{p3:lem:upsilon}(b); it is supported in $A$); hence, $\Wrep_f$ being a representation,
$K^e_x(g'k_1,h'k_2)=\chi_e(\det g_{p_2}/\det g_{p_1})K^e_{g_{p_2}xg_{p_1}^{-1}}(g',h')$. Since $y'$ is fixed by $K(\cOm)$ and $\varphi$ by $K(\cOb)$, translating the variable of
$p$ by $k$ gives $T_S(\text{translated})=\chi_\Gamma(g)\,T_{g^{-1}\cdot S}(g_\bullet,h)$, with $g^{-1}\cdot S$ the tuple $S_e\mapsto g_{p_2}S_eg_{p_1}^{-1}$ and $\chi_\Gamma$ as in
\cref{p6:red:def:pathdata}(a). Summing against $\Psi$ and substituting $S=g\cdot S'$,
\[
\sum_S\Psi(S)\chi_\Gamma(g)T_{g^{-1}\cdot S}=\sum_{S'}\chi_\Gamma(g)\Psi(g\cdot S')\,T_{S'}=\sum_{S'}\Psi(S')T_{S'}
\]
by the invariance of the path datum (\cref{p6:red:def:pathdata}(b)). So $T$ is right invariant under $K_p$ in the variable of $p$, for every $p$.
Each $K_p$ is neat, so by \eqref{p6:gf:eq:finint} each integral is $[K_0:K_p]^{-1}$ times the plain sum over the classes of $K_p$, with any representatives.
Summing over the classes node by node is exactly \eqref{p6:gf:eq:alglift}--\eqref{p6:gf:eq:endsum}. Hence (and this also shows that
$\cOE$ does not depend on the representatives)
\[
\cOP_{\rm last}(\Psi;(\vartheta,y',\varphi);g)=\frac{\beta^Y\beta^{\cOtY}c(g)}{\prod_p[K_0:K_p]}\;\cOE(\Psi;y',\varphi) .
\]

\emph{Proof of (a).} $\prod_p[K_0:K_p]=[K_0:K(\cOm)]\cdot\prod_{p\ne(Y,0)}[K_0:K(\cOb)]$, where the second factor depends only on the ranks. The
reduction $K_0\to\GL_n(\cO_E/\cOm)$ on $Y_m$ is onto (at the places of $A$, which lie over split places, $K_0$ is $\GL_n(\cO_w)$), so, with
$n_0=\rk Y_m$ and the Chinese remainder theorem,
$[K_0:K(\cOm)]=\#\GL_{n_0}(\cO_E/\pi_M^b)\prod_{w\in Q}\#\GL_{n_0}(\mathbb F_w)$ and $[K_0:J(\cOm_0(\vartheta))]=\#\GL_{n_0}(\cO_E/\pi_M)\prod_{w\in Q}\#\GL_{n_0}(\mathbb F_w)$.
Their ratio does not depend on $\vartheta$. So $\cOP_{\rm last}(\Psi_\vartheta;(\vartheta,y',\varphi);g)=\beta(g)\,\cOE(\Psi_\vartheta;y',\varphi)/[K_0:J(\cOm_0(\vartheta))]$ with
$\beta(g)=\beta^Y\beta^{\cOtY}c(g)\,\#\GL_{n_0}(\cO_E/\pi_M)/\bigl(\#\GL_{n_0}(\cO_E/\pi_M^b)\prod_{p\ne(Y,0)}[K_0:K(\cOb)]\bigr)$, independent of $\vartheta$, $y'$, $\varphi$.
This is (a). (If the space of \cref{p6:gf:lem:branchpair}(iii) were $0$, (a) would hold with $\beta=0$; by that lemma it is spanned by $B$.)

\emph{Proof of (b).} Let $\ell\nmid\Nm Q$, $\iota$ above $\ell$, and $y'$, $\varphi$ integral at $\iota$ and fixed by the outer levels. Put
$D^z=\prod_{a<m}d_{e_{z,a}}$ (\cref{p6:gf:lem:kerneldenom}) and $N_{\rm e}=D^YD^{\cOtY}\prod_\tau(M^bq_1)^{m|N_\tau|}$, with $N_\tau$ from
\cref{p6:gf:lem:branchpair}. Fix $S$ and a tuple of class representatives. By \cref{p6:gf:lem:kerneldenom}, applied $m$ times along each half
starting from $g_{Y,0}^{-1}\cdot\iota(y'(g_{Y,0}))$ and $g_{\cOtY,0}^{-1}\cdot\iota(\varphi(g_{\cOtY,0}))$ (integral by hypothesis), the vectors
$w'=h^{-1}\cdot\iota(D^Yv')$ and $w=\hat h^{-1}\cdot\iota(D^{\cOtY}v)$ are integral, where $v',v$ are the two vectors paired in $T_S$. The $\ell$-adic action of
$h$, resp.\ $\hat h=\operatorname{diag}(h,u^m_\vartheta)$, is $\rho_\nu(g_0)$, resp.\ $\rho_\lambda(\operatorname{diag}(g_0,s))$, with $g_0=(\iota\tau(\bar h_{w(\tau,\iota)}))_\tau$ and
$s=(\iota\tau(\bar u^m_{\vartheta,w(\tau,\iota)}))_\tau$ (\xlab{p3:def:integral}). By \cref{p6:gf:lem:branchpair}(i) over $R=\C_\ell$,
\[
\iota\bigl(D^YD^{\cOtY}v'^{\mathsf T}Bv\bigr)=(\rho_\nu(g_0)w')^{\mathsf T}B\rho_\lambda(\operatorname{diag}(g_0,s))w=\prod_\tau s_\tau^{N_\tau}\;w'^{\mathsf T}Bw .
\]
By \cref{p6:gf:lem:flip}, $(M^bq_1)^{m|N_\tau|}s_\tau^{N_\tau}$ is integral ($s_\tau$ is the image of $\bar u_\vartheta^m$ or $u_\vartheta^{-m}$ at a place above $\ell$), and $B$
is integral. So $\iota(N_{\rm e}v'^{\mathsf T}Bv)$ is integral. The values of $\Psi$ are sums of roots of unity. Summing, $N_{\rm e}\cOE\in\cO_\iota$. $N_{\rm e}$ does not
depend on $\vartheta$, $\Psi$, $y'$, $\varphi$ or $\iota$.
\emph{Size of $N_{\rm e}$.} We use Part~II's bounds (\xlab{lem:data-basic}, (L1), (S2), (R1), (R2)): $\log M\le22\log b$, $\log b\le x^{1/100}$, $f\le x^{12}$,
$q_1\le x^{12}$, $d<x$, $x^5\le r\le3x^5$, $m\le2\sqrt x$, $n_m\le12r\sqrt x$, and $x\ge e^{10^{16}}$. By (W5), $|\kappa_e|\le br^4\le81x^{20}b$, and
$N_e\le4n_m^2\le5184x^{11}$. So $\log d_e=fN_eb\log M+|\kappa_e|(b\log M+\log d)\le x^{12}\cdot5184x^{11}\cdot22x^{1/100}b+81x^{20}b(22x^{1/100}b+x^{1/100})\le x^{24}b^2$;
there are $2m\le4\sqrt x$ edges. By \cref{p6:gf:lem:branchpair} and (W5), $\sum_\tau|N_\tau|\le br^4+f(20b+1)\le82x^{20}b$, and
$\log(M^bq_1)\le22x^{1/100}b+12\log x\le23x^{1/100}b$. Hence $\log N_{\rm e}\le4\sqrt x\,x^{24}b^2+2\sqrt x\cdot82x^{20}b\cdot23x^{1/100}b\le x^{25}b^2\le x^{99}b^2$.

\emph{Proof of (c).} Let $\vartheta=1$ (so $\cOm=\cOb$, $Q=\emptyset$, $u_1^m$ a fixed finite point), $\Psi$ with bound $\mathcal N=\#\cOR_1^{\,8n_m^2m+2n_mm^2}$, and
$\sigma\in\Aut\C$. Write $\cOE$ as the sum, over $S$ and over the tuples of classes at the $2m+1$ nodes, of $\Psi(S)T_S$. Since $B$ is integral, $\sigma(v'^{\mathsf T}Bv)=\sigma(v')^{\mathsf T}B\sigma(v)$, and by \cref{p6:gf:lem:branchpair}(ii) and $m$ applications of
\cref{p6:gf:lem:conjkernel} along each half, $|\sigma(T_S)|\le(L!)^3G^{2m}\sqrt{B'B}$ with $G=\exp(x^{99}b^2)$. The values of $\Psi$ are sums of at most
$\mathcal N$ roots of unity, so $|\sigma\Psi(S)|\le\mathcal N$. The number of tuples $S$ is at most $\#\cOR_1^{\,2m(2n_m)^2}$; the number of classes at each node is at
most $\exp(x^{29}(1+b\log M))$ (Part~III, \xlab{p3:lem:classbound}, with $G=M^b$: $K(\cOb)\supset K(M^b)$ as $M^b\in\pi_M^b\cO_E$; ranks $\le2n_m$). Now
$\log\#\cOR_1=fb\log M\le22x^{12.01}b$ ($\pi_M\cO_E$ is the product of the $2f$ chosen places, of norms $p_0,p_1$), and $8n_m^2m+2n_mm^2+8mn_m^2\le18n_m^2m\le
46656x^{11.5}$, so $\log(\mathcal N\#\cOR_1^{8mn_m^2})\le x^{25}b$; $(2m+1)x^{29}(1+22x^{1/100}b)\le x^{31}b$; $\log(L!)^3\le3L\log L\le3\cdot81x^{20}b\cdot2x^{1/100}\le x^{21}b$
(as $L\le81x^{20}b$ and $\log L\le25\log x+\log b\le2x^{1/100}$); and $\log G^{2m}\le4x^{99.5}b^2$. Altogether
$|\sigma\cOE|\le\exp(x^{100}b^2)\sqrt{B'}\sqrt B\le\exp(x^{200}b^2)\sqrt{B'}\sqrt B$.
\end{proof}

\noindent\emph{Inherited.} All three parts inherit \cref{p6:gf:lem:lastweights} (proved above from Part~III's
\xlab{p3:lem:defalg}, \xlab{p3:prop:dsanalytic}(e) and the parameters of \cref{p6:red:con:grids}(e)): (a) through (W2)--(W4), (b) and (c) also through (W5) (the bounds for $d_e$, $\sum|N_\tau|$ and $L$). (a) inherits, through
\xlab{p3:lem:definitelift} and \xlab{p3:cor:datumscalar}(a) (with \xlab{p3:lem:weilformulas}(W3) and \xlab{p3:gf:lem:splitplace}), Part~III's base items (B2),
(B4), (B5) of \xlab{p3:gf:lem:base} (proved), and, through Part~III's \xlab{p3:lem:weilformulas}(W2) (used in the proof of \xlab{p3:lem:definitelift}), the global splitting
\xlab{p3:gf:lem:globalsplit} (proved), and the unitary-trick and multiplicity-one arguments of
Part~IV's proof of \xlab{IV:lem:A3branch} (no gap). (b) uses, through \xlab{IV:prop:A14}, Part~III's (T5) (Fourier inversion, proved); through
\cref{p6:gf:lem:Amodel}, Part~IV's (M1), (M3) (proved); and uses \cref{p6:gf:lem:indicator,p6:gf:lem:charunit}, Step~3 of the
proof of \cref{p6:gf:lem:np} (Part~VI) and \xlab{p3:lem:weildataexist}(b). (c) inherits \cref{p6:gf:lem:conjkernel} (it uses Part~III's (T3), (T4), proved,
through Part~IV's \xlab{IV:lem:A51conj}, and the inputs listed after its proof) and
uses \xlab{p3:lem:classbound}. The branching matrix uses Part~III's \xlab{p3:gf:prop:branch} (proved in Part~III; Green's basis
theorem as recorded there).
 
\subsection{Reading values; short forms}\label{p6:red:ss:read}
Let $\lambda^\circ$ be the weight of the algebraic forms $\Theta_\vartheta u$ on $Y_m$ (Part~III, \xlab{p3:sec:theta}) and $\lambda^\vee$ the
dual weight (that of the conjugate forms $y'$ in \cref{p6:red:prop:first}). Let $W$, $W^\vee$ be their Weyl modules with the
standard integral bases.

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace duality with integral control]\label{p6:red:lem:dual}
There are an integer matrix $A$ \textup{(}the invariant pairing $W^\vee\times W\to\C$, $\langle v,\zeta\rangle=v^{\mathsf T}A\zeta$\textup{)},
a positive integer $h$ with $h\le\exp(x^{99}b^2)$, and an integer matrix $C$ with
$CA=h\cdot1$, such that: \textup{(a)} if $\iota$ is above $\ell$ and $\langle w,\zeta\rangle\in h\,\cO_\iota$ for every integer vector
$w\in W^\vee$, then $\zeta$ has coordinates in $\cO_\iota$; \textup{(b)} there is $s_A>0$ with $s_A\le\exp(x^{99}b^2)$ such that,
if $K\ge0$ and $|\langle v,\zeta\rangle|\le K\|v\|_{W^\vee}$ for all $v\in W^\vee$, then $\|\zeta\|_W\le s_AK$.
\end{lemma}

\emph{Notation for the proof.} We work at one $\tau\in\Phi$ first and suppress $\tau$; the general case is the tensor product
over $\tau$ (step 6). Let $n=\rk Y_m=r+mt$. For column numbers $\kappa(h)\ge0$ ($1\le h<n$) we use Part~III's model
(\xlab{p3:def:algform} and the paragraph ``Products of minors'' of the proof of \xlab{p3:lem:definitelift}): a \emph{filling} $i$
of $\kappa$ assigns to each of the $\kappa(h)$ columns $C$ of height $h$ a strictly increasing $h$-tuple $i(C)$ of rows in
$\{0,\dots,n-1\}$; $b_i(y)=\prod_C\det(y_{i(C),[h(C)]})$ for $y\in M_n(\C)$ (only the first $n-1$ columns of $y$ occur);
$\mathcal F_\kappa$ is the set of fillings, $T_\kappa\subset\mathcal F_\kappa$ the standard ones; $D_\kappa$ is the span of the $b_i$,
$D_{\kappa,\Z}$ their $\Z$-span, which has the $\Z$-basis $(b_\iota)_{\iota\in T_\kappa}$ (Green, as recorded in \xlab{p3:def:algform}). For
$i\in\mathcal F_\kappa$ let $c_i\in\Z^{T_\kappa}$ be its coordinates, $b_i=\sum_\iota c_{i\iota}b_\iota$. The Weyl module is $W=\C^{T_\kappa}$, read as
$\Hom(D_\kappa,\C)$ via $\xi(b_\iota)=\xi_\iota$; so $\xi(b_i)=c_i^{\mathsf T}\xi$. $\mathsf S(g)$ is Part~III's Schur matrix (row $\iota$ = coordinates of
$b_\iota(gy)$), $\rho_{(\kappa,e)}(g)=\det(g)^e\mathsf S(g)$, $\mathrm{ev}_y=(b_\iota(y))_\iota$, and $G=G_\kappa$ is Part~III's Gram matrix, defined by
the kernel identity $f_\kappa(y^{\mathsf T}x)=\sum_{\iota,\iota'}G_{\iota\iota'}b_\iota(x)b_{\iota'}(y)$, $f_\kappa=\prod_h\det(y_{[h],[h]})^{\kappa(h)}$ (Part~III,
\xlab{p3:gf:eq:kernel}); by Cauchy--Binet $G=\sum_{i\in\mathcal F_\kappa}c_ic_i^{\mathsf T}$ (Part~III, \xlab{p3:def:algform}), so
\begin{equation}\label{p6:gf:dual:eq:gram}
\xi^{\mathsf T}G\eta=\sum_{i\in\mathcal F_\kappa}\xi(b_i)\,\eta(b_i)\qquad(\xi,\eta\in W).
\end{equation}
Write $L_gF(y)=F(gy)$; thus $L_gb_\iota=\sum_{\iota'}\mathsf S(g)_{\iota\iota'}b_{\iota'}$ and $\xi\circ L_g=\mathsf S(g)\xi$ (Part~III, \xlab{p3:gf:schur}(b)).
From the kernel identity, $f_\kappa(y^{\mathsf T}gx)=f_\kappa((g^{\mathsf T}y)^{\mathsf T}x)$ and the linear independence of the products $b_\iota(x)b_{\iota'}(y)$ give
\begin{equation}\label{p6:gf:dual:eq:typeb}
\mathsf S(g)^{\mathsf T}G=G\,\mathsf S(g^{\mathsf T})\qquad(g\in M_n(\C)).
\end{equation}

\emph{The dual weight.} Let $\lambda^\circ=(\kappa^\circ_\tau,e^\circ_\tau)_\tau$ be the weight of $Y_m$ (Part~III, \xlab{p3:def:Theta}(a)) and put
$c_\tau=\sum_{1\le h<n}\kappa^\circ_\tau(h)$ (the number of columns). The weight $\lambda^\vee$ is
\[
\kappa^\vee_\tau(h)=\kappa^\circ_\tau(n-h)\quad(1\le h<n),\qquad e^\vee_\tau=-e^\circ_\tau-c_\tau .
\]
Its highest weight is $-w_0$ of that of $\lambda^\circ$ (both have $\kappa^\vee(h)$, resp.\ $\kappa^\circ(n-h)$, columns of the complementary heights), and step 3
gives a non-degenerate invariant pairing $\rho_{\lambda^\vee}\times\rho_{\lambda^\circ}\to\C$, so $\rho_{\lambda^\vee}$ is the contragredient of
$\rho_{\lambda^\circ}$: this is the dual weight of the text. Below $\kappa=\kappa^\circ_\tau$, $\kappa^\vee=\kappa^\vee_\tau$, with primes on the objects
of $\kappa^\vee$ ($T'=T_{\kappa^\vee}$, $b'$, $\mathsf S'$, $G'$, $W^\vee=\C^{T'}$).

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace Fischer pairing and hook number]\label{p6:gf:dual:fischer}
For column numbers $\kappa$ let $\langle p,q\rangle_{\rm F}=\sum_\alpha\alpha!\,p_\alpha q_\alpha$ be the Fischer pairing of polynomials in the entries of
$y\in M_n$ \textup{(}$p=\sum_\alpha p_\alpha y^\alpha$, $\alpha!=\prod\alpha_{ij}!$\textup{)}, $H_{\iota\iota'}=\langle b_\iota,b_{\iota'}\rangle_{\rm F}\in\Z$ and
$h_\kappa=\langle f_\kappa,f_\kappa\rangle_{\rm F}$, the \emph{hook number}. Then $h_\kappa$ is a positive integer and $GH=HG=h_\kappa\cdot1$.
If $f_\kappa$ has degree $d=\sum_hh\kappa(h)$ \textup{(}the number of boxes\textup{)}, then $h_\kappa\le(d!)^3$.
\end{lemma}

\begin{proof}
\emph{Adjoints.} For $g\in M_n(\C)$ and polynomials $p,q$: $\langle p\circ L_{g^{\mathsf T}},q\rangle_{\rm F}=\langle p,q\circ L_g\rangle_{\rm F}$, where
$(q\circ L_g)(y)=q(gy)$. Both sides are bilinear and vanish for homogeneous $p,q$ of different degrees. For $u\in M_n(\C)$ let $\ell_u(y)=\tr(u^{\mathsf T}y)$;
for $q$ homogeneous of degree $k$, $\ell_u^k=\sum_{|\alpha|=k}\frac{k!}{\alpha!}u^\alpha y^\alpha$ gives $\langle\ell_u^k,q\rangle_{\rm F}=k!\,q(u)$. Since
$\ell_u(g^{\mathsf T}y)=\ell_{gu}(y)$, both sides equal $k!\,q(gu)$ for $p=\ell_u^k$; the $\ell_u^k$ span the homogeneous polynomials of degree $k$
(polarisation, characteristic $0$), which proves the claim.

\emph{Reproduction.} For $q\in D_\kappa$ put $(\Pi q)(y)=\langle K_y,q\rangle_{\rm F}$, $K_y(x)=f_\kappa(y^{\mathsf T}x)$. By the kernel identity,
$\Pi q=\sum_{\iota,\iota'}G_{\iota\iota'}\langle b_\iota,q\rangle_{\rm F}\,b_{\iota'}\in D_\kappa$, so $\Pi$ is an endomorphism of $D_\kappa$. Since
$K_y(g^{\mathsf T}x)=K_{gy}(x)$, the adjoint rule gives $(\Pi(q\circ L_g))(y)=\langle K_y\circ L_{g^{\mathsf T}},q\rangle_{\rm F}=(\Pi q)(gy)$: $\Pi$ commutes with
every $L_g$, $g\in\mathrm{GL}_n(\C)$. The representation $g\mapsto L_g$ of $\mathrm{GL}_n(\C)$ on $D_\kappa$ is irreducible: up to the transposition $y\mapsto y^{\mathsf T}$,
$D_\kappa$ is Green's $D_{\lambda,\C}$ (\xlab{p3:def:algform}), which is irreducible in characteristic $0$ \cite[(4.7b), p.~59]{Green1980} as a module for the
Schur algebra $S_\C(n,r)$, i.e.\ for $\mathrm{GL}_n(\C)$, since $\C\mathrm{GL}_n(\C)\to S_\C(n,r)$ is onto for the infinite field $\C$ \cite[(2.4b)(i), p.~24]{Green1980}.
(Under the transposition Green's action of $g$ becomes $L_g$ or $L_{g^{\mathsf T}}$ according to the convention; either way the set of operators, hence the
set of invariant subspaces, is the same.)
By Schur's lemma $\Pi=c\cdot1$. Now $f_\kappa=b_{\iota_0}$ for the standard filling $\iota_0$ whose column of height $h$ is $(0,\dots,h-1)$, $f_\kappa(1)=1$ and
$K_1=f_\kappa$, so $c=c\,f_\kappa(1)=(\Pi f_\kappa)(1)=\langle f_\kappa,f_\kappa\rangle_{\rm F}=h_\kappa$.
Taking $q=b_k$: $\sum_{\iota'}(H^{\mathsf T}G)_{k\iota'}b_{\iota'}=h_\kappa b_k$, so $H^{\mathsf T}G=h_\kappa\cdot1$ by linear independence; $H$ is symmetric, so
$HG=h_\kappa\cdot1$, and $GH=h_\kappa\cdot1$ (a one-sided inverse of a square matrix is two-sided).

\emph{Size.} $H$ has integer entries as the $b_\iota$ have. Expanding each $h\times h$ minor into $h!$ signed monomials, $f_\kappa=\sum_{s\in\mathcal S}\epsilon_sy^{\alpha_s}$
with $\epsilon_s=\pm1$, $|\alpha_s|=d$ and $\#\mathcal S=\prod_C h(C)!\le d!$. As $\langle y^\alpha,y^\beta\rangle_{\rm F}=\alpha!\,\delta_{\alpha\beta}\le d!$ for $|\alpha|=d$,
$h_\kappa\le(\#\mathcal S)^2d!\le(d!)^3$. Finally $h_\kappa=\sum_\alpha\alpha!\,(f_\kappa)_\alpha^2>0$, as $f_\kappa\ne0$ has integer coefficients.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the star map]\label{p6:gf:dual:star}
Let $w_0\in\mathrm{GL}_n(\Z)$ be the antidiagonal permutation matrix and $c=\sum_h\kappa(h)$. For a polynomial $F$ on $M_n$ put
$(\star F)(y)=\det(y)^c\,F(y^{-\mathsf T}w_0)$ for $y\in\mathrm{GL}_n(\C)$.
\begin{enumerate}[label=(\alph*)]
\item For every filling $i\in\mathcal F_\kappa$ there is $\epsilon(i)=\pm1$ with $\star b_i=\epsilon(i)\,b'_{i^*}$, where $i^*\in\mathcal F_{\kappa^\vee}$ replaces the
 column $C$ of height $h$ by a column of height $n-h$ filled with the complement of $i(C)$ \textup{(}in increasing order; the columns of height $h$ of $\kappa$
 and of height $n-h$ of $\kappa^\vee$ are matched in their given order\textup{)}. The map $i\mapsto i^*$ is a bijection $\mathcal F_\kappa\to\mathcal F_{\kappa^\vee}$.
\item $\star$ maps $D_{\kappa,\Z}$ isomorphically onto $D_{\kappa^\vee,\Z}$. Let $M\in M_{T\times T'}(\Z)$ be its matrix, $\star b_\iota=\sum_{\iota'}M_{\iota\iota'}b'_{\iota'}$.
 Then $\det M=\pm1$.
\item $\mathsf S(g)\,M=\det(g)^c\,M\,\mathsf S'(g^{-\mathsf T})$ for $g\in\mathrm{GL}_n(\C)$.
\item $M^{\mathsf T}GM=G'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Jacobi's identity.} Let $g\in\mathrm{GL}_n(\C)$ and $I,K\subset\{0,\dots,n-1\}$ with $\#I=\#K=a$. Then $\det\bigl((g^{-1})_{K,I}\bigr)=\pm\det(g_{I^c,K^c})/\det g$, with
a sign depending only on $I,K$ and the orderings. Indeed, permuting rows and columns we may assume $I^c$ and $K^c$ are the last $n-a$ rows,
resp.\ columns; for $g=\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)$ with $g^{-1}=\bigl(\begin{smallmatrix}A'&B'\\C'&D'\end{smallmatrix}\bigr)$ one has
$g\bigl(\begin{smallmatrix}A'&0\\C'&1\end{smallmatrix}\bigr)=\bigl(\begin{smallmatrix}1&B\\0&D\end{smallmatrix}\bigr)$, so $\det g\det A'=\det D$; the block $A'$ of the
permuted inverse is $(g^{-1})_{K,I}$ and $D=g_{I^c,K^c}$. \emph{One column.} Let $C$ have height $a$ and rows $I=i(C)$. The first $a$ columns of
$y^{-\mathsf T}w_0$ are the last $a$ columns $K=\{n-a,\dots,n-1\}$ of $y^{-\mathsf T}$ in reverse order, and $(y^{-\mathsf T})_{I,K}=((y^{-1})_{K,I})^{\mathsf T}$; so
$\det\bigl((y^{-\mathsf T}w_0)_{I,[a]}\bigr)=\pm\det(y_{I^c,[n-a]})/\det y$. Multiplying over the $c$ columns,
$\star b_i(y)=\epsilon(i)\,b'_{i^*}(y)$ on $\mathrm{GL}_n(\C)$, which is Zariski dense; so $\star b_i$ is the polynomial $\epsilon(i)b'_{i^*}$. The map $i\mapsto i^*$ is
injective, and the same construction for $\kappa^\vee$ (whose dual is $\kappa$) is its inverse, as the complement of the complement is the column.

(b) $D_{\kappa,\Z}$ is the $\Z$-span of all $b_i$, $i\in\mathcal F_\kappa$ (each $b_i$ is a $\Z$-combination of the standard ones, which are among them); by (a)
$\star$ maps it onto the $\Z$-span of the $b'_{i^*}$, which is $D_{\kappa^\vee,\Z}$. Let $\star'$ be the map for $\kappa^\vee$; its exponent is
$\sum_h\kappa^\vee(h)=c$. Since $(y^{-\mathsf T}w_0)^{-\mathsf T}w_0=y\,w_0^{-\mathsf T}w_0=y$ ($w_0$ is a symmetric permutation matrix with $w_0^2=1$),
$(\star'\star F)(y)=\det(y)^c\det(y^{-\mathsf T}w_0)^cF(y)=\det(w_0)^cF(y)$. So $\star'\star=\pm1$ and likewise $\star\star'=\pm1$; hence $\star$ is an
isomorphism of the $\Z$-modules, $M$ is integral with an integral inverse, and $\det M=\pm1$.

(c) For $g\in\mathrm{GL}_n(\C)$: $(\star(F\circ L_g))(y)=\det(y)^cF(gy^{-\mathsf T}w_0)$ and $((\star F)\circ L_{g^{-\mathsf T}})(y)=\det(g^{-\mathsf T}y)^c
F((g^{-\mathsf T}y)^{-\mathsf T}w_0)=\det(g)^{-c}\det(y)^cF(gy^{-\mathsf T}w_0)$. So $\star\circ L_g=\det(g)^cL'_{g^{-\mathsf T}}\circ\star$; applied to $b_\iota$ and
written in the bases, this is (c).

(d) For $\xi,\eta\in W^\vee$, by \eqref{p6:gf:dual:eq:gram} for $\kappa$ applied to $M\xi,M\eta$ (note $(M\xi)(b_i)=c_i^{\mathsf T}M\xi=\xi(\star b_i)$, as
$\star b_i=\sum_\iota c_{i\iota}\star b_\iota$), and (a):
$\xi^{\mathsf T}M^{\mathsf T}GM\eta=\sum_{i\in\mathcal F_\kappa}\xi(\star b_i)\eta(\star b_i)=\sum_{i}\xi(b'_{i^*})\eta(b'_{i^*})=\xi^{\mathsf T}G'\eta$, the last step by
\eqref{p6:gf:dual:eq:gram} for $\kappa^\vee$ and the bijectivity of $i\mapsto i^*$.
\end{proof}

\begin{proof}[Proof of \cref{p6:red:lem:dual}]
\emph{Step 1: the pairing.} At one $\tau$ put $A_\tau=M^{\mathsf T}G\in M_{T'\times T}(\Z)$, i.e.\ $\langle v,\zeta\rangle_\tau=(Mv)^{\mathsf T}G\zeta$. By
\cref{p6:gf:dual:star}(d) and $\det M=\pm1$, also $A_\tau=G'M^{-1}$.

\emph{Step 2: invariance.} For $g\in\mathrm{GL}_n(\C)$, $\rho_{\lambda^\vee}(g)=\det(g)^{e^\vee}\mathsf S'(g)$, $\rho_{\lambda^\circ}(g)=\det(g)^{e^\circ}\mathsf S(g)$. By
\cref{p6:gf:dual:star}(c) with $g^{-\mathsf T}$ in place of $g$, $M\mathsf S'(g)=\det(g)^{c}\mathsf S(g^{-\mathsf T})M$, and by \eqref{p6:gf:dual:eq:typeb} with $g^{-\mathsf T}$,
$\mathsf S(g^{-\mathsf T})^{\mathsf T}G\,\mathsf S(g)=G\,\mathsf S(g^{-1})\mathsf S(g)=G$. Hence
\[
\rho_{\lambda^\vee}(g)^{\mathsf T}A_\tau\,\rho_{\lambda^\circ}(g)=\det(g)^{e^\vee+e^\circ+c}\,M^{\mathsf T}\mathsf S(g^{-\mathsf T})^{\mathsf T}G\,\mathsf S(g)=A_\tau ,
\]
as $e^\vee+e^\circ+c=0$. The actions of $U(Y_m)$ used in \TheDocument{} (the conjugate action $\rho_\lambda(x)=\bigotimes_\tau\rho_{\lambda_\tau}(\bar x_\tau)$ at the real
points, and the $\ell$-adic action of \xlab{p3:def:integral}) apply the same $\rho_{\lambda_\tau}(g_\tau)$ to both factors, so the pairing is invariant for them.

\emph{Step 3: integral left inverse.} Put $C_\tau=MH'\in M_{T\times T'}(\Z)$, with $H'$ the Fischer matrix of $\kappa^\vee$. By
\cref{p6:gf:dual:fischer} for $\kappa^\vee$, $C_\tau A_\tau=MH'G'M^{-1}=h_{\kappa^\vee}\cdot1$.

\emph{Step 4: (a).} As in the text: with $C$ the matrix of step 6 and $C_i$ its $i$-th row (an integer vector of $W^\vee$), $h\zeta_i=(CA\zeta)_i=\langle C_i,\zeta\rangle\in
h\cO_\iota$, so $\zeta_i\in\cO_\iota$.

\emph{Step 5: (b) with $s_A=1$.} The Weyl norms are $\|\zeta\|_W^2=\zeta^{\mathsf H}G\zeta$, $\|v\|_{W^\vee}^2=v^{\mathsf H}G'v$ (Part~III, \xlab{p3:def:algform}), with
$G,G'$ real. Given $\zeta$, put $v=M^{-1}\bar\zeta$ ($\bar\zeta$ the complex conjugate coordinates; $M^{-1}$ is integral, in particular real). Then
$\langle v,\zeta\rangle=\bar\zeta^{\mathsf T}G\zeta=\|\zeta\|_W^2$ and, by $M^{-\mathsf T}G'M^{-1}=G$ (\cref{p6:gf:dual:star}(d)),
$\|v\|_{W^\vee}^2=\zeta^{\mathsf T}M^{-\mathsf T}G'M^{-1}\bar\zeta=\zeta^{\mathsf T}G\bar\zeta=\|\zeta\|_W^2$. The hypothesis gives $\|\zeta\|_W^2\le K\|\zeta\|_W$,
hence $\|\zeta\|_W\le K$. (No invariance and no Schur's lemma is used.)

\emph{Step 6: all places, and the size of $h$.} Over $\Phi$ everything is a tensor (Kronecker) product: $W=\bigotimes_\tau W_\tau$ with $G=\bigotimes_\tau G_\tau$,
and likewise for $W^\vee$; put $M=\bigotimes M_\tau$, $A=\bigotimes A_\tau=M^{\mathsf T}G$, $C=\bigotimes C_\tau$, $h=\prod_\tau h_{\kappa^\vee_\tau}$. Then $A$, $C$ are
integral, $CA=h\cdot1$, $A$ is invariant, $M^{\mathsf T}GM=G'$ and $\det M=\pm1$, so steps 4 and 5 hold verbatim. By \cref{p6:gf:dual:fischer},
$h\le\prod_\tau(d_\tau!)^3\le(L!)^3\le L^{3L}$, where $d_\tau=\sum_hh\kappa^\vee_\tau(h)$ and $L=\sum_\tau d_\tau$. \emph{Count of boxes.} By
\xlab{p3:def:Theta}(a), $c_\tau=\sum_u\kappa^\circ_\tau(u)=(\kappa(\tau)+2h_0-\tfrac k2)+(2m-1)(h_0-\tfrac{t+1}2)\le\kappa(\tau)+(2m+1)h_0$ with $h_0=r^8$ (Part~III's
half gap; written $h$ there), and $\kappa(\tau)\le b$, $(2m+1)r^8\le r^9\le r^{16}\le\kappa(\tau)/4\le b$ (as $2m+1\le4\sqrt x+1\le r$ by (R1), (R2), and Part~II,
\xlab{lem:data-basic}(a), (g)); so $c_\tau\le2b$. Hence $d_\tau=\sum_u(n-u)\kappa^\circ_\tau(u)\le nc_\tau\le2bn$, and with $n=r+mt<n_m=k+m(t+1)\le12r\sqrt x$ ($k=r+1-m$), $r\le3x^5$ ((R2)) and
$f=\#\Phi\le x^{12}$ (\xlab{lem:data-basic}(g), (i)), $L\le2bfn\le72x^{35/2}b\le x^{18}b$. Since $x^{10^{12}}\le b$ (\xlab{lem:data-basic}(i)),
$\log L\le18\log x+\log b\le2\log b$, and
\[
\log h\le3L\log L\le6x^{18}b\log b\le6x^{18}b^2\le x^{99}b^2 .
\]
\end{proof}

\begin{remark}[relation to the literature and to the formal proof]\label{p6:gf:dual:rem}
\emph{(1) Sources.} The duality of a Weyl module with the module of the complementary diagram by Jacobi's complementary minors is classical (the formal
proof refers to Fulton--Harris \cite{FultonHarris1991} and to Jantzen; Jacobi's identity was proved above). Green \cite[(5.1), p.~65; (5.6), pp.~77--79]{Green1980}
gives a unimodular contravariant pairing between the Carter--Lusztig lattice $V_{\lambda,\Z}$ and $D_{\lambda,\Z}$; here both $W$ and $W^\vee$ carry
product-of-minors lattices, for which the pairing is unimodular only up to $h$ (the obstruction:
Green's index is at least $|C(T)|^{\dim W}$ and too large). What is new here is only the explicit integral form: $A=M^{\mathsf T}G$, $C=MH'$, $CA=h\cdot1$
with $h$ the Fischer norm of the highest product of minors, and the bound. \emph{(2) The formal proof.} The formal proof writes $A=G'J$ with $J$ the restriction of a
signed permutation of tensor fillings (so $J=M^{-1}$ in the present notation), and obtains $s_A=1$ from the same isometry. The star map is written here on
functions, $F\mapsto\det(y)^cF(y^{-\mathsf T}w_0)$, which makes the integrality, the intertwining and the isometry one-line checks; this is a
presentation of the same matrix, not a different argument. \emph{(3) Which Gram matrix.} $G$ is not the Gram matrix of the
differentiation (Fischer) pairing; in the formal proof and here $G$ is Part~III's kernel Gram matrix, and the Fischer matrix $H'$ is $h\,G'^{-1}$. With
the Fischer matrix in place of $G'$ the pairing would not be isometric for Part~III's Weyl norm. \emph{(4) Checks.} The identities $GH=h\cdot1$,
$M^{\mathsf T}GM=G'$, $\det M=\pm1$, $A=G'M^{-1}$, $CA=h\cdot1$, the invariance (on evaluation vectors) and $h\le(d!)^3$ were also verified by an exact computation for
$n=2,3,4$ and twelve weights (as a check only; the proof above does not rest on it); e.g.\ $h=45$ for the diagram $(3,2,1)$ of $\mathrm{GL}_4$.
\end{remark}
 
\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace delta forms]\label{p6:red:lem:delta}
For $x\in U(Y_m)(\bbA_f)$, $v\in W^\vee$ and $\vartheta\in\Tm$, let $\delta_x(v)$ be the algebraic form of weight $\lambda^\vee$ and
level $J(\cOm_0(\vartheta))$ supported on the class of $x$ with value $v$ at $x$. Then: \textup{(a)} for every form $u$ on $Y_0$,
$[K_0:J(\cOm_0(\vartheta))]\int_{[U(Y_m)]}\delta_x(v)\,\Theta_\vartheta u=c_{\lambda^\circ}\langle v,(\Theta_\vartheta u)(x)\rangle$, for the pairing $\langle\,,\rangle$
of \cref{p6:red:lem:dual} and a constant $c_{\lambda^\circ}\neq0$ depending only on $\lambda^\circ$ (it is $1/\dim W$ when the pairing is normalised by the
invariant inner product); \textup{(b)} if
$x$ is integral above $\ell$ and $w$ is an integer vector, $\delta_x(w)$ is integral at every $\iota$ above $\ell$;
\textup{(c)} $\|\sigma(\delta_x(v)(g))\|^2\le\|\sigma v\|^2$ for all $g$ and $\sigma$; \textup{(d)} an algebraic form $\phi$ on
$Y_m$ is integral at $\iota$ above $\ell$ as soon as $g^{-1}\cdot\iota(\phi(g))$ is integral for all $g$ integral above $\ell$.
\end{lemma}
\begin{proof}
(a) By the definition of the inner product of algebraic forms on a definite group as a class sum (Part~III, \xlab{p3:sec:forms}), the left
side is the Schur orthogonality integral over $U(Y_m)(\R)$ of the matrix coefficient of $v$ against that of $(\Theta_\vartheta
u)(x)$, which is $\langle v,(\Theta_\vartheta u)(x)\rangle/\dim W$ for the pairing normalised by the invariant inner product (Schur's
relations for the compact group), hence $c_{\lambda^\circ}\langle v,(\Theta_\vartheta u)(x)\rangle$ for the pairing of \cref{p6:red:lem:dual}, which is a non-zero
multiple of it by Schur's lemma (the dual pair of irreducible modules has a one-dimensional space of invariant pairings); the stabiliser of the
class is trivial by neatness). (b) The value of $\delta_x(w)$ at $g=\gamma xk$ ($\gamma$ rational, $k$ in the level; $\gamma$ is unique as the level is free) is
$\gamma\cdot w$, so $g^{-1}\cdot\iota(\delta_x(w)(g))=(xk)^{-1}\cdot w$, integral since $x$ and $k$ are integral above $\ell$ and $w$
is an integer vector. (c) $\sigma(\gamma\cdot v)=\sigma(\gamma)\cdot\sigma(v)$, and $\sigma(\gamma)$ acts through the components of
$\gamma$ at the infinite places, permuted by $\sigma$; these are unitary for the definite hermitian form, so the Weyl norm is
preserved. (d) Every class has a representative integral above $\ell$ (the level is open and the gauge is invariant under the
integral points above $\ell$).
\end{proof}

\begin{definition}\label{p6:red:def:short}
An algebraic form $\phi$ on a definite space is \emph{$B$-short} if it is integral at every $\iota$ (for every prime) and
$\|\sigma(\phi(g))\|_W^2\le B$ for all $g$ and all $\sigma\in\Aut\C$.
\end{definition}

\begin{lemma}[\NumberTag{AUT}\enspace short forms span]\label{p6:red:lem:short}
The space $\cA(\cOtY^m_0,K(\cOb))$, read as algebraic forms, is spanned by $\exp(x^{99}b^2)$-short forms.
\end{lemma}
\begin{proof}
Let $X=\cOtY^m_0$, $n=\rk X=r+1+m(t-1)\le2n_m$ (\cref{p6:red:con:grids}(a)); $X$ is positive definite (\cref{p6:red:con:grids}(c)), so by
Part~III, \xlab{p3:lem:defalg}, the forms of the node type and level $K=K(\cOb)$ on $X$ are the algebraic forms $M_\lambda(X,K)$ for the weight
$\lambda=(\kappa_\tau,e_\tau)_\tau$ whose Harish-Chandra parameter is the parameter $-P$ of the forms at this node (\cref{p6:red:con:grids}(e)). We use the
notation of Part~III, \xlab{p3:def:algform}, and of the paragraph ``Products of minors'' in the proof of \xlab{p3:lem:definitelift}: $W_\lambda=\bigotimes_\tau
W_{\lambda_\tau}$, $\rho_{\lambda_\tau}(A)=\det(A)^{e_\tau}\mathsf S_\tau(A)$, $\mathsf S_\tau(A)\mathrm{ev}_y=\mathrm{ev}_{Ay}$ and $\mathsf S_\tau(AB)=\mathsf S_\tau(A)\mathsf S_\tau(B)$
(\xlab{p3:gf:schur}(b)); the entries of $\mathsf S_\tau(A)$ and of $\mathrm{ev}_y$ are polynomials with integer coefficients in the entries of $A$, resp.\ $y$.

\emph{Step 1: delta forms.} The level $K$ is free: $\cOb\subset(\pi_M)$, so $\Gamma\cap gKg^{-1}=1$ for all $g$ (Part~III, \xlab{p3:lem:neatlevel}). Fix
representatives $c$ of the classes $\Gamma cK$. For $v\in W_\lambda$ the function $\delta_c(v)$, equal to $\rho_\lambda(\gamma)v$ at $\gamma ck$ ($\gamma\in\Gamma$,
$k\in K$; $\gamma$ is unique) and to $0$ off $\Gamma cK$, lies in $M_\lambda(X,K)$, and every $\varphi\in M_\lambda(X,K)$ equals $\sum_c\delta_c(\varphi(c))$. So it
suffices to find, for each $c$, a spanning set of $W_\lambda$ consisting of vectors $v$ such that (I) $c^{-1}\cdot\iota(v)$ is integral for every $\ell$ and
every $\iota\colon\C\cong\overline\Q_\ell$, and (S) $\|\sigma(v)\|_W^2\le\exp(x^{99}b^2)$ for all $\sigma\in\Aut\C$. Indeed, (I) gives integrality of $\delta_c(v)$ at
every $\iota$: for $g=\gamma ck$, $g^{-1}\cdot\iota(\delta_c(v)(g))=k^{-1}\cdot\bigl(c^{-1}\cdot\iota(v)\bigr)$ (the rational $\gamma$ acts on both sides through the
same embeddings, as in the paragraph after \xlab{p3:def:integral}), and $k^{-1}\in K\subset K_0$ acts by $\bigotimes_\tau\rho_{\lambda_\tau}(\varphi_\tau(k^{-1}))$
($\varphi_\tau$ as in Step~2), where $\varphi_\tau(k^{-1})$ is an integral matrix with unit determinant; this preserves integrality. And (S) gives
$\|\sigma(\delta_c(v)(g))\|_W^2=\|\sigma(\rho_\lambda(\gamma)v)\|_W^2=\|\sigma(v)\|_W^2$: the coordinates of $\rho_\lambda(\gamma)$ at $\tau$ are integer polynomials in the
entries of $\overline{\tau(\gamma)}$ and in $\det(\overline{\tau(\gamma)})^{\pm1}$, so $\sigma(\rho_\lambda(\gamma)v)=\bigotimes_\tau\rho^{\rm alg}_{\lambda_\tau}(u_\tau)\,\sigma(v)$
with $u_\tau=\sigma(\overline{\tau(\gamma)})=\varepsilon(\gamma)$ for the embedding $\varepsilon=\sigma\circ{\rm conj}\circ\tau$ of $E$; as $\varepsilon$ commutes with
complex conjugation on the CM field $E$ and $\gamma^{\mathsf H}\gamma=1$, $u_\tau$ is unitary, and $\rho^{\rm alg}_{\lambda_\tau}(u)$ is unitary for the Gram
form for every unitary $u$ (Part~III, paragraph ``The representations $\rho_\lambda$'' of the proof of \xlab{p3:lem:definitelift}).

\emph{Step 2: the vectors.} Let $Y\in\mathrm{GL}_n(E)$ be a basis of $c\,\widehat\cO^n\cap E^n$, and for each $\tau$ let $Z_\tau\in\mathrm{GL}_n(E)$ be a basis of
$c^{e_\tau}\widehat\cO^n\cap E^n$ ($c^{e_\tau}\in G_f$), all as in Part~III, \xlab{p3:lem:shortbasis}: $c^{-1}Y$ and $c^{-e_\tau}Z_\tau$ are integral and every
entry of $Y$, $Z_\tau$ has absolute value at most $C_E=6N_E(fn)^2$ at every archimedean place. For a family $\zeta=(\zeta_\tau)_\tau$ of matrices
$\zeta_\tau\in M_n(\C)$ whose entries are roots of unity put
\[
v(\zeta)=\prod_\tau\det\bigl(\overline{\tau(Z_\tau)}\bigr)\cdot\bigotimes_\tau\mathsf S_\tau\bigl(\overline{\tau(Y)}\bigr)\mathrm{ev}_{\zeta_\tau}
=\prod_\tau\det\bigl(\overline{\tau(Z_\tau)}\bigr)\cdot\bigotimes_\tau\mathrm{ev}_{\overline{\tau(Y)}\zeta_\tau}.
\]
\emph{(I).} Let $\varphi_\tau(x)=\iota(\tau(\bar x))$, extended to the completion $E_{w(\tau,\iota)}$ (\xlab{p3:def:integral}); $g\in G_f$ acts on
$W_\lambda\otimes\C_\ell$ by $\bigotimes_\tau\rho_{\lambda_\tau}(\varphi_\tau(g))$. As the coordinates of $\mathsf S_\tau$, $\mathrm{ev}$ and $\det$ are integer polynomials,
$\iota(v(\zeta))=\prod_\tau\det\varphi_\tau(Z_\tau)\cdot\bigotimes_\tau\mathsf S_\tau(\varphi_\tau(Y))\mathrm{ev}_{\iota(\zeta_\tau)}$, and
\[
c^{-1}\cdot\iota(v(\zeta))=\prod_\tau\det\varphi_\tau\bigl(c^{-e_\tau}Z_\tau\bigr)\cdot\bigotimes_\tau\mathrm{ev}_{\varphi_\tau(c^{-1}Y)\,\iota(\zeta_\tau)} ,
\]
using $\det(\varphi_\tau(c))^{-e_\tau}\det\varphi_\tau(Z_\tau)=\det\varphi_\tau(c^{-e_\tau}Z_\tau)$ and $\mathsf S_\tau(\varphi_\tau(c^{-1}))\mathsf S_\tau(\varphi_\tau(Y))=\mathsf S_\tau(\varphi_\tau(c^{-1}Y))$.
The matrices $c^{-1}Y$, $c^{-e_\tau}Z_\tau$ are integral at $w(\tau,\iota)$, $\varphi_\tau$ maps $\cO_{w}$ into $\cO_{\C_\ell}$, and $\iota(\zeta_\tau)$ has entries
of absolute value $1$; so all coordinates lie in $\cO_{\C_\ell}$.

\emph{(S).} Let $\sigma\in\Aut\C$. Then $\sigma(v(\zeta))=\prod_\tau\det Z'_\tau\cdot\bigotimes_\tau\mathrm{ev}_{Y'_\tau\zeta'_\tau}$ with $Y'_\tau=\sigma(\overline{\tau(Y)})$,
$Z'_\tau=\sigma(\overline{\tau(Z_\tau)})$, $\zeta'_\tau=\sigma(\zeta_\tau)$; since $\sigma\circ{\rm conj}\circ\tau$ is an embedding of $E$, the entries of $Y'_\tau$, $Z'_\tau$ are
bounded by $C_E$, and those of $\zeta'_\tau$ are roots of unity. Put $x=Y'_\tau\zeta'_\tau$; its entries are bounded by $nC_E$, so each column has squared
length $\le n^3C_E^2$. By Part~III, \xlab{p3:gf:eq:evpair}, $\|\mathrm{ev}_x\|^2_{W_{\lambda_\tau}}=\prod_{1\le h<n}\det\bigl((x^{\mathsf T}\bar x)_{[h],[h]}\bigr)^{\kappa_\tau(h)}$,
and $(x^{\mathsf T}\bar x)_{[h],[h]}$ is the complex conjugate of the Gram matrix of the first $h$ columns of $x$, whose determinant is at most the
product of their squared lengths (Hadamard). Hence $\|\mathrm{ev}_x\|^2\le(n^3C_E^2)^{d_\tau}$, $d_\tau=\sum_hh\kappa_\tau(h)$, and by Hadamard
$|\det Z'_\tau|^2\le(nC_E^2)^n$. The norm of a tensor product is the product of the norms ($G_\lambda=\bigotimes_\tau G_{\lambda_\tau}$), so with $n\le C_E$,
\[
\|\sigma(v(\zeta))\|_W^2\le\prod_\tau(nC_E^2)^n(n^3C_E^2)^{d_\tau}\le C_E^{5M'},\qquad M'=nf+L,\ L=\sum_\tau d_\tau .
\]

\emph{Step 3: spanning.} For each $\tau$ the vectors $\mathrm{ev}_{\zeta_\tau}$, $\zeta_\tau$ with root-of-unity entries, span $W_{\lambda_\tau}$: a linear form
$\ell$ vanishing on them gives the polynomial $\sum_\iota\ell_\iota b_\iota$, which vanishes on $\mu_\infty^{n\times n}$, a product of infinite sets, hence is
zero; so $\ell=0$ by the linear independence of the $b_\iota$. Pure tensors of spanning families span the tensor product, $\bigotimes_\tau\mathsf S_\tau(\overline{\tau(Y)})$
is invertible ($\mathsf S_\tau(A)\mathsf S_\tau(A^{-1})=\mathsf S_\tau(1)=1$) and the scalar $\prod_\tau\det\overline{\tau(Z_\tau)}$ is non-zero; so the $v(\zeta)$ span
$W_\lambda$.

\emph{Step 4: the constant.} The doubled Harish-Chandra parameter $l$ of $\lambda_\tau$ and its highest weight $\mu$ are related by $l_p=2\mu_p+n-1-2p$
(Part~III, the remark after \xlab{p3:lem:defalg}), so $\sum_h\kappa_\tau(h)=\mu_0-\mu_{n-1}\le(l_0-l_{n-1})/2\le\max_p|l_p|$. The entries of $l$ are, up to sign, those of
$P$ in \cref{p6:red:con:grids}(e) at the node $(0,m)$ of grid $\cOtY$: the $r+1$ base entries of $2\tilde\varsigma+1$, of absolute value $\le4b+1$ (as recorded in the
proof of \cref{p6:red:prop:reached}), and $m$ blocks of $t-1$ entries centred at $-2\kappa_j(\tau)$, $j\le m$, of absolute value $\le2\kappa_j(\tau)+t\le4b+5r$ (as
$\kappa_j(\tau)\le2b$ for $j\le2m$, proof of \cref{p6:red:lem:pairs}). So $\max|l_p|\le5b$, $d_\tau\le n\sum_h\kappa_\tau(h)\le5bn$ and
$M'\le nf+5bnf\le6bfn\le12bfn_m\le12b\cdot x^{12}\cdot36x^{11/2}\le x^{18}b$, by $f\le x^{12}$, $n_m\le12r\sqrt x$ (Part~II, \xlab{lem:data-basic}(g), (i)) and
$r\le3x^5$ ((R2)). Further $C_E=6N_E(fn)^2\le6x^{13}(x^{12}\cdot72x^{11/2})^2\le x^{49}$ ($N_E=q_1d\le x^{13}$, \xlab{lem:data-basic}(i)). Hence
$C_E^{5M'}\le\exp(5x^{18}b\cdot49\log x)\le\exp(x^{20}b)\le\exp(x^{99}b^2)$, and the delta forms $\delta_c(v(\zeta))$ are $\exp(x^{99}b^2)$-short and span.
\end{proof}

\begin{remark}\label{p6:gf:short:rem}
\emph{Relation to the formal proof.} The formal proof uses the same vectors (the action of a short basis on evaluation vectors at arrays of roots of unity,
times determinants of short bases of the lattices of the powers $c^{e_\tau}$, which absorb the determinant part of the weight), with the exponent $6M'$; the
bound $5M'$ above is what the computation gives. The conjugations: the action at $\tau$ is through $\overline{\tau(\cdot)}$ (\xlab{p3:def:algform},
\xlab{p3:def:integral}), which is why $\overline{\tau(Y)}$ appears; equivalently one may use the basis $\bar Y$ of the conjugate lattice
$\bar c\,\widehat\cO^n\cap E^n$. Only the entry bound $C_E$ of \xlab{p3:lem:shortbasis} is used, not its class
invariants. Nothing here is taken from the literature.
\end{remark}
 
\subsection{Step 5: projection, and the proof of \texorpdfstring{\cref{p6:thm:auxforms}}{the theorem on auxiliary forms}}\label{p6:red:ss:proof}

\begin{lemma}[\AnalysisTag{REP}\enspace projection to good forms]\label{p6:red:lem:proj}
Let $u\in\cA_\varsigma(Y_0)$, $\gamma\in\C$, $\vartheta\in\Tm$, $\iota$ above $\ell$. \textup{(a)} If $\gamma\Theta_\vartheta u$ is integral at
$\iota$, so is $\gamma\Theta_\vartheta(\#\GG\,e_0u)$. \textup{(b)} If $\|\sigma((\Theta_1u)(g))\|_W^2\le e^{B}$ for all $g$, then
$\|\sigma\Theta_1(\#\GG\,e_0u)\|^2\le\exp(x^{99}+B)$.
\end{lemma}
\begin{proof}
Write $e_0=\sum_{s\in\GG}e_0(s)s$. By the $\GG$-equivariance of $\Theta_\vartheta$ (Part~III, \xlab{p3:sec:theta}), $(\Theta_\vartheta(\#\GG
e_0u))(g)=\sum_s\#\GG\,e_0(s)(\Theta_\vartheta u)(gk_s)$ with $k_s$ integral. (a) $\#\GG\,e_0(s)$ is an algebraic integer: $e_0$ is a
sum of central idempotents $\chi(1)\#\GG^{-1}\sum_s\overline{\chi(s)}s$, so $\#\GG e_0(s)$ is a sum of character values times degrees.
Right translation by an integral point preserves integrality (the gauge at $gk_s$ is the gauge at $g$ moved by $k_s$, which is
integral above $\ell$), and the gauge is ultrametric. (b) $|\sigma(e_0(s))|\le1$: $\#\GG\sigma(e_0)(s)$ is the value at $s^{-1}$ of the
character of a representation of dimension $\le\#\GG$ (the image under $\sigma$ of the representation cut out by $e_0$). So each
value of $\Theta_1(\#\GG e_0u)$ has $\sigma$-conjugate of Weyl norm $\le\#\GG\cdot\#\GG\cdot e^{B/2}$, and by \eqref{p6:red:eq:sigmanorm}
the sum over the classes of $J_m(1)$, of which there are at most $\exp(x^{30})$ (a class-number bound for a level containing
the principal level of $\pi_M\pi_N$, Part~III, \xlab{p3:cor:classbound30}), is $\le\exp(x^{30})\#\GG^4e^{B}\le\exp(x^{99}+B)$, since
$\#\GG\le\prod_wp_i^{r^2}\le b^{22fr^2}$ and $x^{30}+4\log\#\GG\le x^{99}$ by the scales.
The class-count bound used above is Part~III, \xlab{p3:lem:classbound}: for a level $K$ on a definite hermitian space of rank
$\le2n_m$ containing $K(G)=\{k\in K_0:k\equiv1\bmod G\}$, $\#\mathcal C(K)\le\exp(x^{29}(1+\log G))$ for $x$ large. (It is a count of
classes of a level, not the class number $h_E$ of Part~II.) The description of $e_0$ as a sum of central idempotents of irreducible characters, used in
(a) and (b), is Part~III, \xlab{p3:lem:e0}, which rests on Green's theorem \cite[Theorem~13, p.~439]{Green1955} (Part~III, \xlab{p3:gf:green:main}(a)) and (Gr2) of Part~III.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace cost of $\gamma$]\label{p6:red:lem:cost}
If $\gamma\colon\Tm\to\C^\times$ satisfies \eqref{p6:red:eq:gammamod}, then $\gamma$ costs $m^2$ squares; in particular, for every
regular family, $\Ht(|\gamma(\xi_\iota)|^{-1})_\iota\le m^2tx_1\le2m^2tx_1$.
\end{lemma}
\begin{proof}
Since $\gamma(1)=1$ we must bound the height of the following:
$$|\gamma(\xi_\iota)|^{-1}=\Nm Q(\xi_\iota)^{-e/2}\prod_{a,b}\prod_{s=1}^t
\rho_{p_{a,b,s}}(\xi_\iota^{b+1},+1)^{-1}.$$
\emph{The norm factor.} For $\iota$ above $\ell$, $\ell\nmid\Nm Q(\xi_\iota)$ by (T1); the positive
real number $\Nm Q(\xi_\iota)^{-e/2}$ has square $\Nm Q^{-e}\in\Z[1/\Nm Q]^\times$, so its image under $\iota$ is a square root of an
$\ell$-adic unit, and $|\Nm Q(\xi_\iota)^{-e/2}|_\iota=1$. By Part~II, \xlab{lem:heightcalc}(c) with $e_\ell=0$, this family
has height $\le0$. \emph{The ratios.} For each $(a,b,s)$, $p_{a,b,s}$ is a ramified pair (\cref{p6:red:lem:pairs}) and
$1\le b+1\le m$, so by (T3), $\Ht\bigl(\rho_{p_{a,b,s}}(\xi_\iota^{b+1},+1)^{-1}\bigr)_\iota\le x_1$. (Here $Q(\xi^{b+1})=Q(\xi)$,
since $\xi$ is an $m$-fold twist.) By Part~II, \xlab{lem:heightcalc}(a), the product of the $m^2t$ ratios and the norm
factor has height $\le m^2tx_1$.
\end{proof}

\begin{proof}[Proof of \cref{p6:thm:auxforms}]
\emph{The identity.} Let $g_0$, $\cOres$, $\alpha_1$, $\Psi^0$ be as in \cref{p6:red:prop:first}, and $c$ as in
\cref{p6:red:cor:firstlast}. The transfer gives path data $\Psi_\vartheta$ on the last path (with the bound of
\cref{p6:red:prop:last}(c)), and by \cref{p6:red:prop:last}(a), $\Psi\propto_{\rm last}\cOE(\Psi_\vartheta;\cdot)/[K_0:J(\cOm_0)]$;
hence $\Psi^0\propto_{\rm first}\cOE(\Psi_\vartheta;\cdot)/([K_0:J(\cOm_0)]\,c)$, in particular at $g_0$ with some $\beta_1\in\C$. With
\cref{p6:red:prop:first} and \cref{p6:red:lem:delta}(a) (taking $y'=\delta_x(v)$, which has the level of the outer node), for all
$\vartheta,\varphi,x,v$:
\begin{equation}\label{p6:red:eq:key}
\Bigl\langle v,\ \frac{c(\vartheta)}{c(1)}\,\bigl(\Theta_\vartheta(\cOres\varphi)\bigr)(x)\Bigr\rangle\ =\ \beta\ \cOE\bigl(\Psi_\vartheta;\delta_x(v),\varphi\bigr),
\qquad\beta=\frac{\alpha_1\beta_1}{c_{\lambda^\circ}\,c(1)} ,
\end{equation}
since the index $[K_0:J(\cOm_0(\vartheta))]$ appears on both sides and cancels. Put $\gamma(\vartheta)=c(\vartheta)/c(1)$. Then
$\gamma(1)=1$, and since $|c(1)|^2=C$ (as $\Nm Q(1)=1$ and $\cOT_{a,b}(1)=1$), $|\gamma(\vartheta)|^2=\Nm Q(\vartheta)^e\prod_{a,b}\cOT_{a,b}(\vartheta)^2$;
both sides are positive, so \eqref{p6:red:eq:gammamod} holds, and $\gamma$ costs at most $2m^2$ squares by \cref{p6:red:lem:cost}.

If $\beta=0$, \eqref{p6:red:eq:key} and the non-degeneracy of $\langle\,,\rangle$ give $\Theta_\vartheta(\cOres\varphi)=0$ for all
$\vartheta$, $\varphi$; then every form $\cOres\varphi$ satisfies (i) and (ii) trivially (with $\Theta_1\cOres\varphi=0$), and so does
$\#\GG e_0\cOres\varphi$ by \cref{p6:red:lem:proj}; these span $V$ by the argument at the end of this proof. Assume $\beta\ne0$, and put
$s=N_{\rm e}h/\beta$ with $N_{\rm e}$ of \cref{p6:red:prop:last}(b) and $h$ of \cref{p6:red:lem:dual}.

\emph{Integrality.} Let $\varphi$ be $\exp(x^{99}b^2)$-short, $u=s\,\cOres\varphi$, $\vartheta\in\Tm$, and $\iota$ above
$\ell\nmid\Nm Q(\vartheta)$. By \cref{p6:red:lem:delta}(d) it suffices to show that $\zeta=\gamma(\vartheta)(\Theta_\vartheta u)(x)$ is
integral at $\iota$ for $x$ integral above $\ell$. For an integer vector $w\in W^\vee$, $\delta_x(w)$ is integral at $\iota$
(\cref{p6:red:lem:delta}(b)) and $\varphi$ is integral; both are fixed by the levels of the outer nodes. By \eqref{p6:red:eq:key},
$\langle w,\zeta\rangle=s\beta\,\cOE(\Psi_\vartheta;\delta_x(w),\varphi)=h\cdot N_{\rm e}\cOE(\dots)\in h\,\cO_\iota$ by
\cref{p6:red:prop:last}(b). By \cref{p6:red:lem:dual}(a), $\zeta$ is integral. Hence $\gamma(\vartheta)\Theta_\vartheta u$ is integral at
$\iota$.

\emph{Size.} Let $\vartheta=1$ and $\sigma\in\Aut\C$. For $v\in W^\vee$, apply \eqref{p6:red:eq:key} with $\delta_x(\sigma^{-1}v)$:
$\sigma\langle\sigma^{-1}v,(\Theta_1u)(x)\rangle=\langle v,\sigma((\Theta_1u)(x))\rangle$ is $\sigma(N_{\rm e}h)\,\sigma\cOE(\Psi_1;
\delta_x(\sigma^{-1}v),\varphi)$, and by \cref{p6:red:lem:delta}(c) and \cref{p6:red:prop:last}(c) (with $B'=\|v\|^2$ and
$B=\exp(x^{99}b^2)$),
\[
|\langle v,\sigma((\Theta_1u)(x))\rangle|\le N_{\rm e}h\,e^{x^{200}b^2}e^{x^{99}b^2/2}\,\|v\|\le e^{x^{201}b^2}\,\|v\|,
\]
using $N_{\rm e},h\le e^{x^{99}b^2}$ and $3x^{99}+x^{200}\le x^{201}$. By \cref{p6:red:lem:dual}(b) applied to the vector
$\sigma((\Theta_1u)(x))$, $\|\sigma((\Theta_1u)(x))\|_W^2\le s_A^2e^{2x^{201}b^2}\le e^{2x^{99}b^2+2x^{201}b^2}\le e^{x^{202}b^2}$ for every $x$.

\emph{Projection.} Let $y=\#\GG\,e_0u$. By \cref{p6:red:lem:proj}, $\gamma(\vartheta)\Theta_\vartheta y$ is integral at every $\iota$ above
$\ell\nmid\Nm Q(\vartheta)$, and $\|\sigma\Theta_1y\|^2\le\exp(x^{99}+x^{202}b^2)\le\exp(2x_1^2b^2)$, because $x^{202}\le x_1^2$ by (S3)
and $x^{99}\le x_1^2b^2$.

\emph{Spanning.} By \cref{p6:red:lem:short} the short $\varphi$ span $\cA(\cOtY^m_0,K(\cOb))$; $\cOres$ is onto $\cA_\varsigma(Y_0)$
(\cref{p6:red:prop:reached}) and $s\ne0$, so the forms $u=s\cOres\varphi$ span $\cA_\varsigma(Y_0)$; $e_0$ maps
$\cA_\varsigma(Y_0)$ onto $V=e_0\cA_\varsigma(Y_0)$, so the forms $y$ span $V$. They satisfy (i) and (ii).
\end{proof}

\begin{remark}[comparison with the compact edition]\label{p6:red:rem:compare}
The proof follows the readable edition of the formal proof. The compact edition
 organizes the turns differently: it moves the path one row at a time, each move
costing $4j+2$ squares (two descents past the grid, one square law and one line constant), for $2m^2$ squares in total, and
obtains the size bound $\exp(x_1^2b^2)$. Here each of the $m^2$ squares costs exactly one square law, so $\gamma$ costs $m^2$
squares, within the opening's ``at most $2m^2$''. Both constants are absorbed by \cref{p6:lem:completion}.
\end{remark}
\providecommand{\chT}{\mathbf T}                 %
\providecommand{\chR}{\mathcal R}                %
\providecommand{\chX}{\mathfrak X}               %
\providecommand{\chF}{\mathcal F}                %
\providecommand{\chmass}{\mathrm{c}}             %
\providecommand{\chvac}{\varphi^{0}}             %
\providecommand{\chmc}{\rho}                     %
\providecommand{\chgl}[2]{g_{#1}(#2)}            %
\providecommand{\Kpr}{K(\pi_M)}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\Ah}{\mathbb{A}}
\providecommand{\Ohat}{\widehat{\mathcal O}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\diag}{\operatorname{diag}}

\section{Norms of lifts and the factorisation of the chain determinant (TC2.1, TC2.4--TC2.7)}\label{p6:sec:chain}

\emph{What is proved.} This section proves Rallis's inner product formula for the theta lifts of this Part that lie in Weil's
convergent range (\cref{p6:thm:rallis}, in the precise form \cref{p6:ch:thm:rallis}), the equality of the determinants of the
Rallis series on the target forms and on the good forms of the inner forms $W_j$ (\cref{p6:thm:transfer}), the triangle lemma
(\cref{p6:lem:triangle}), the factorisation of the chain determinant (\cref{p6:thm:factorisation}) and the calculus of costs
(\cref{p6:lem:costs}). The output used later is
\[
Z(\xi)=|c(\xi)|^D\prod_{j=1}^mZ_j(\xi^j)\neq0,\qquad c\ \text{costs at most $m^2$ squares},
\]
together with the injectivity of the chain $\Theta_\xi$ on $V$.

\emph{Why it is needed.} Theorem~C is proved by bounding the height of $Z(1)/Z(\xi_\iota)$ (\cref{p6:eq:target}). The chain
$\Theta_\xi$ consists of $m$ theta lifts, and only the first lift of each row of the triangle below lies in Weil's convergent range
$\rk T>2\rk S$, where Rallis's formula computes norms. The factorisation reduces the chain determinant to the $m$ single lifts, each
in the convergent range, at the cost of one scalar $c(\xi)$.

\emph{What it depends on.} Part~III (spaces, measures, forms of type $e_\varsigma$ and their cuspidality, the theta lifts and their
normalisation, the multiplicity transfer \xlab{p3:thm:transfer}); Part~II (heights); Weil's Siegel--Weil formula in the absolutely convergent range;
the square law of \cref{p6:sec:exchange} (\cref{p6:thm:onesquare}); Definition~\ref{p6:def:regular}~(T1), (T3) through
\cref{p6:def:costs}. Nothing from Theorem~B is used.

\emph{Main idea.} (1) In Weil's range the inner product of two lifts is, by the Siegel--Weil formula on the doubled space and
unfolding, an integral of a matrix coefficient of the Weil representation against a matrix coefficient of the automorphic forms;
with data that are ``sharp'' at the level places this is an explicit mass times a convergent series of Hecke operators (the Rallis
series). (2) The Rallis series of the $j$-th single lift and of the first arrow of row $j-1$ of the triangle are the \emph{same} series,
so the multiplicity transfer of Part~III gives them the same determinant on the two spaces of good forms. (3) A linear-algebra lemma
(the triangle) moves the $m$ lifts of the chain past $m(m-1)/2$ squares of lifts and descents; each square produces one constant
whose modulus is a ratio of $L$-values (\cref{p6:thm:onesquare}). (4) Every remaining factor that depends on the twist is a product,
over the places of $Q$, of orders of finite general linear groups; these cancel exactly against each other, leaving a power of
$\Nm Q$ (\cref{p6:ch:lem:levels}).

\emph{Where it is used.} \Cref{p6:thm:factorisation} in the assembly (\cref{p6:sec:assembly}) and in \cref{p6:sec:reduction}
(injectivity of $\Theta_\xi$); \cref{p6:thm:rallis} in \cref{p6:sec:singlelift} (injectivity of the single lifts) and, in the
explicit form \cref{p6:ch:cor:U1}, in \cref{p6:sec:heckevalues}; \cref{p6:lem:triangle} also in \cref{p6:sec:reduction} (injectivity of
an untwisted chain); \cref{p6:lem:costs} wherever costs are counted.

\emph{Mechanism.} Cost control: every twist-dependent constant created here is either a power of $\Nm Q$ (free, by (T1)) or a
product of at most $m^2t$ ratios of Hecke $L$-values of ramified pairs (paid by (T3)).

\emph{Conventions.} Inner products are conjugate-linear in the first variable. $G_S=U(S)$ for a hermitian space $S$ over $E/E^+$;
$[G_S]=G_S(E^+)\backslash G_S(\bbA)$. Measures are those of Part~III, Definition (Haar measures): at the finite places
$\vol(K_0)=1$, at the real places $U(n)$ has mass $1$, and $[G_S]$ carries the quotient measure. For a split place $w$ of $E$ we
write $q=q_w$, $\chi_n(q)=\#GL_n(\mathbb F_q)=q^{n^2}\prod_{i=1}^n(1-q^{-i})$. Cross-references to other Parts are by name.

\subsection{The calculus of costs (TC2.7)}\label{p6:ch:ss:costs}

For a set $T$ of finite places of $E$, a character $\mu$ of $[U(1)]$ ramified exactly at $T$ and $e\ge0$ put, as in
\cref{p6:sec:exchange},
\[
\Lprod_T(\mu,e)=\Bigl(\prod_{w\in T}Nw\Bigr)^{e^2}\prod_{k=1}^{e}|L^{T}(k,\mu)|^2 ,
\]
$L^T$ the partial Hecke $L$-function of $x\mapsto\mu(x/\bar x)$ without the Euler factors at $T\cup\bar T$. In the applications
$T=S\cup Q(\xi)$, $S$ the chosen places, and $\mu=(\nu\xi^{sj})^{-1}$ for a ramified pair $(\nu,z)$; we write $\Lprod((\nu\xi^{sj})^{-1},e)$.
The inverse is the convention of the ratios $\rho_p$ of \cref{p6:def:pairs} and of the formal proof; \cref{p6:lem:costs} is written
with the same convention.

\begin{lemma}[\NumberTag{ALG}\enspace calculus of costs; precise form of \cref{p6:lem:costs}]\label{p6:ch:lem:costs}
Let $c,c'\colon\Tm\to\C^\times$.
\begin{enumerate}[label=(\alph*)]
\item If $c$ costs $n$ squares and $c'$ costs $n'$ squares, then $cc'$ costs $n+n'$ squares; if $n\le n''$, $c$ costs $n''$ squares; for
 $D\in\N$, $\Ht(|c(\xi_\iota)/c(1)|^{-D})_\iota\le Dntx_1$ for every regular family.
\item If $|c(\xi)|^2=C\,\Nm Q(\xi)^{e}$ for all $\xi\in\Tm$, with $C>0$, $e\in\Z$ independent of $\xi$, then $c$ costs $0$ squares.
\item Let $(\nu,z)$ be a ramified pair, $s=\pm1$, $1\le j\le m$ and $1\le e\le z$. If
 $|c(\xi)|^2=C\,\Nm Q(\xi)^{e'}\,\Lprod_{S\cup Q(\xi)}((\nu\xi^{sj})^{-1},e)$ for all $\xi\in\Tm$, with $C>0$, $e'\in\Z$ independent of
 $\xi$, then $c$ costs $e/t\le1$ squares; more precisely $\Ht(|c(\xi_\iota)/c(1)|^{-1})_\iota\le e\,x_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout, $(\xi_\iota)$ is a regular family and we use the calculus of heights of Part~II (\xlab{lem:heightcalc},
(a)--(d)). For every $\iota=(\ell,j)$, $\Nm Q(\xi_\iota)$ is prime to $\ell$ by (T1); hence any real power $\Nm Q(\xi_\iota)^{y}$ ($y\in\frac12\Z$)
has $|\cdot|_\iota=1$, because its square is a rational number with numerator and denominator prime to $\ell$, and $|\cdot|_\iota$ is
multiplicative.

(a) The family for $cc'$ is the pointwise product of the families for $c$ and $c'$; apply (a) of the calculus of heights. The
second claim is monotonicity of the bound, the third is (a) applied $D$ times.

(b) $|c(\xi_\iota)/c(1)|^{-1}=\Nm Q(\xi_\iota)^{-e/2}$ ($Q(1)=\emptyset$). This family has $|\cdot|_\iota=1=|1|_\iota$ for all $\iota$. The
constant family $1$ has height at most $0$ (take $H=1$, $\alpha=0$, $h=0$), so by (b) of the calculus of heights the family has height
at most $0$.

(c) For $1\le k\le e$ the pair $p_k=(\nu,k)$ is a ramified pair: $1\le k\le z\le t$, and $k\le z\le c(\tau)\le4b$ at every $\tau$ ($c$ the
weight of $\nu$). Since $Q(\xi^{sj})=Q(\xi)$ and $Q(1)=\emptyset$,
\[
\frac{\Lprod_{S\cup Q(\xi)}((\nu\xi^{sj})^{-1},e)}{\Lprod_{S}(\nu^{-1},e)}=\Nm Q(\xi)^{e^2}\prod_{k=1}^{e}\rho_{p_k}(\xi^{j},s)^2 ,
\]
with $\rho_p$ as in \cref{p6:def:pairs} (by definition $\rho_{p_k}(\vartheta,s)=|L^{S\cup Q(\vartheta)}(k,(\nu\vartheta^s)^{-1})|/|L^S(k,\nu^{-1})|$, and
$(\nu(\xi^j)^s)^{-1}=(\nu\xi^{sj})^{-1}$). Hence
\[
\bigl|c(\xi_\iota)/c(1)\bigr|^{-1}=\Nm Q(\xi_\iota)^{-(e'+e^2)/2}\prod_{k=1}^{e}\rho_{p_k}(\xi_\iota^{j},s)^{-1}.
\]
By (T3), $\Ht(\rho_{p_k}(\xi_\iota^j,s)^{-1})_\iota\le x_1$ for each $k$; by (a) of the calculus of heights the product has height at most
$ex_1\le tx_1$. Multiplying by the family $\Nm Q(\xi_\iota)^{-(e'+e^2)/2}$, which has $|\cdot|_\iota=1$, does not change any $|\cdot|_\iota$, so by
(b) of the calculus of heights the bound persists.
\end{proof}

\begin{remark}\label{p6:ch:rem:costs}
(1) In (c) the condition $e\le z$ (not only $e\le t$) is needed so that every $(\nu,k)$, $k\le e$, is a pair; in all uses $e\le z$ holds
(for the squares of the triangle $e=z=t$; see \cref{p6:ch:prop:laws}). (2) The definition of ``costs'' is not symmetric under
$c\mapsto c^{-1}$: (T3) bounds the heights of the \emph{inverse} ratios $\rho_p^{-1}$ only. This fixes the direction in which the square
law must be stated (\cref{p6:ch:rem:direction}).
\end{remark}

\subsection{Rallis's inner product formula in Weil's range (TC2.1)}\label{p6:ch:ss:rallis}

\paragraph{Setting.} Let $S$, $T$ be hermitian spaces over $E$ of ranks $n$ and $n'$ in the sense of Part~III, \xlab{p3:sec:spaces} (with their unimodular
lattices), $G=G_S$, $H=G_T$, and $X=\Hom(S,T)$, a hermitian space over $E^+$ after restriction of scalars, of which $G\times H$ is a dual
pair. Let $\omega$ be the Weil representation of $G(\bbA)\times H(\bbA)$ on the Schwartz--Bruhat space $\mathcal S(X(\bbA))$ with the
Weil data and splitting characters of Part~III, \xlab{p3:sec:theta}, and, for $\varphi\in\mathcal S(X(\bbA))$,
\[
\theta(g,h;\varphi)=\sum_{\xi\in X(E^+)}(\omega(g,h)\varphi)(\xi),\qquad
\theta_\varphi f(h)=\int_{[G]}f(g)\,\theta(g,h;\varphi)\,dg
\]
(the \emph{bare lift}; Part~III's lifts are non-zero
constant multiples of bare lifts: Weil's functional is $\varkappa_W\theta_W$ with $\varkappa_W\in\C^\times$, Part~III, the paragraph after \xlab{p3:gf:def:thetaV}). The datum is
$\varphi=\varphi_\infty\otimes\bigotimes_v\varphi_v$, with $\varphi_\infty$ a Gaussian times a polynomial (a Fock vector), $\varphi_v$ locally
constant with compact support, and $\varphi_v=\chvac_v$, the characteristic function of the lattice $\Hom(L_S,L_T)\otimes\cO_v$, for
$v$ outside a finite set $S_0$ of finite places; all these are Schwartz--Bruhat functions. We assume that the splitting characters are
unramified outside $S_0$, so that $\omega(k)\chvac_v=\chvac_v$ for $k$ in the maximal compact subgroup $K_v$ of $G(E^+_v)$, $v\notin
S_0$ ($E/E^+$ is unramified at all finite places, Part~II, \xlab{lem:field2}(b)). We use two standard properties of the Weil representation, the doubling property (Db) and the split model (Sp), stated here as
interface requirements on Part~III's construction (\xlab{p3:sec:theta}):
\begin{enumerate}
\item[(Db)] (\emph{doubling}; Part~III, \xlab{p3:lem:doubling}) Let $W=S\oplus S^-$ ($S^-$: $S$ with the negated form), so that $G\times G\subset U(W)$,
 let $\omega=\Omega_{a,b}$ be the Weil representation of the pair $(S,T)$ ($a$ on $\det$ of $H$, $b$ on $\det$ of $G$), and let
 $\omega_W=\Omega_{\upsilon^n,1}$ be that of the pair $(W,T)$, acting on $\mathcal S(\Hom(W,T)(\bbA))=\mathcal S(X(\bbA))\widehat\otimes
 \mathcal S(\Hom(S^-,T)(\bbA))$. There is a conjugate-linear isomorphism $\phi\mapsto\phi^-$ of $\mathcal S(X(\bbA))$ onto
 $\mathcal S(\Hom(S^-,T)(\bbA))$ with $\theta(\phi^-)=\overline{\theta(\phi)}$, intertwining the Heisenberg representations
 ($\varrho^-(y)\phi^-=(\varrho(y)\phi)^-$), such that
 \begin{equation*}
    \begin{aligned}
 &\omega_W\bigl((g_1,g_2),h\bigr)\bigl(\phi\otimes\phi'^-\bigr)=\chi_{\rm tw}(g_1,g_2)\,\bigl(\omega(g_1,h)\phi\bigr)\otimes\bigl(\omega(g_2,h)\phi'\bigr)^-,\\
 &\chi_{\rm tw}(g_1,g_2)=b(\det g_1)\,b(\det g_2)^{-1}\upsilon_1^{n'}(\det g_2).
    \end{aligned}
 \end{equation*}
 So the restriction of $\omega_W$ to $1\times1\times H$ is $\omega\otimes\overline\omega$, but on $G\times G$ it is $\omega\otimes\overline\omega$
 twisted by $\chi_{\rm tw}$, an automorphic character of $G\times G$ of modulus $1$ (trivial on $G(E^+)\times G(E^+)$). And for a
 Lagrangian $L_0\subset W$ with stabiliser $P$ and a complementary Lagrangian $L_0'$, the Schr\"odinger model on
 $\mathcal S(\mathbb Y(\bbA))$, $\mathbb Y=L'_0\otimes T$ (the maps $W\to T$ vanishing on $L'_0$), in which $L_0\otimes T$ acts by multiplications, gives the
 section $f_\Phi(x)=(\omega_W(x,1)\widehat\Phi)(0)$ (for $\Phi$ with $\widehat\Phi$ Schwartz--Bruhat) with $f_\Phi(px)=\chi(\det a(p))|\det a(p)|_{\bbA_E}^{n'/2}f_\Phi(x)$ for
 $p\in P(\bbA)$, $a(p)$ the action of $p$ on $L_0$, $\chi$ unitary and trivial on $E^\times$; in particular $f_\Phi$ is invariant under $P(E)$ and under the $p$ acting
 unipotently on $L_0$. It is a section of a degenerate principal series of $U(W)(\bbA)$ induced from $P$, at $s_0=(n'-n)/2$. (The value on $G\times G$ is computed in \cref{p6:ch:lem:doublingmap}.)
 (The formal proof avoids $\chi_{\rm tw}$ by never letting $G\times G$ act through $\omega_W$: it moves $(g_1,g_2)$ into the doubled datum
 $\omega(g_1,1)\phi\otimes(\omega(g_2,1)\phi')^-$. The intertwining of the
 Heisenberg representations by $\phi\mapsto\phi^-$ is part of Part~III's \xlab{p3:lem:doubling}(a).)
\item[(Sp)] (\emph{split places}) At a finite place $v=w\bar w$ split in $E$, with $S_w$, $T_w$ identified with $E_w^n$, $E_w^{n'}$ by bases of
 the lattices, $G(E^+_v)\cong GL_n(E_w)$, $H(E^+_v)\cong GL_{n'}(E_w)$, and $\omega_v$ is realised on $\mathcal S(M_{n'\times n}(E_w))$ by
 $(\omega_v(g,h)\phi)(x)=\alpha_w(\det g)\beta_w(\det h)|\det g|^{n'/2}|\det h|^{-n/2}\phi(h^{-1}xg)$ for characters $\alpha_w,\beta_w$ of
 $E_w^\times$; the self-dual measure gives $M_{n'\times n}(\cO_w)$ volume $1$, and $\chvac_v$ is its characteristic function.
\end{enumerate}
(Db) is the global, two-character form of a known local fact: at a non-archimedean place where $E$ is a field,
Harris--Kudla--Sweet prove that the Weil representation of the doubled group, pulled back to $G(W)\times G(W)$, is
$\omega_{V,\chi}\otimes\chi_m\cdot(\omega_{V,\chi})^\vee$ \cite[Prop.~2.2(i), p.~958]{HKS1996}; the twist $\chi_{\rm tw}$ plays the role of
their $\chi_m$ (the factors $b$ come from our normalisation $\Omega_{a,b}$). The doubling construction itself is that of
Piatetski-Shapiro and Rallis \cite[Part~A, \S2, p.~7]{PSRallis1987}. Here it is needed adelically, with two characters and an explicit
transport $\phi\mapsto\phi^-$, and it is proved as follows.
(Db) is Part~III's \xlab{p3:lem:doubling}: the transport $\phi\mapsto\phi^-$ with the twist $\chi_{\rm tw}$ is its part (a), proved there
(with the base items (B1)--(B5) of \xlab{p3:gf:lem:base}, proved); the section $f_\Phi$ is its part (b), proved there (Part~III). (Db) carries the constant $c_W$ of
\cref{p6:ch:lem:doublingmap}, hence the Rallis formula \cref{p6:ch:thm:rallis}, the injectivity of $\Theta_\xi$ (\cref{p6:thm:factorisation}),
the norm formula (\cref{p6:hv:prop:normformula}) and the interpolation theorem (\cref{p6:thm:interpolation}).
(Sp), for arbitrary $g\in GL_n(E_w)$, $h\in GL_{n'}(E_w)$ (used in \cref{p6:ch:lem:masses}), is Part~III's
\xlab{p3:gf:lem:splitplace} with $\alpha_w=\chi_b^{-1}$, $\beta_w=\chi_a$ ($\chi_a(x)=a(x/\bar x)\upsilon(x)^{-n}$, $\chi_b(x)=b(x/\bar x)\upsilon(x)^{-n'}$),
the vacuum at $v$ being $\mathbf 1_{M_{n'\times n}(\cO_w)}$ of norm $1$; it is the base item (B5) of \xlab{p3:gf:lem:base}, proved
there (Part~III).

\begin{lemma}[\AnalysisTag{ANA}\enspace the doubling functional]\label{p6:ch:lem:doublingmap}
In the setting of (Db), let $L_0=\Delta=\{(y,y):y\in S\}$ and $\Phi=\varphi\otimes\varphi'^-$, and let $\varkappa(S,T)\in\C^\times$ be the constant by
which Weil's theta functional on $\Hom(W,T)$ differs from $\theta\otimes\theta^-$ (Part~III, the paragraph after \xlab{p3:gf:def:thetaV}; it depends only on
$(S,T)$ and the choices of theta functionals and polarisation). There is a constant $c_W\neq0$, depending only on $(S,T)$, the Weil data, the measures, the
models and these choices (not on the characters $a$, $b$, the data or the twist), such that for $g,g'\in G(\bbA)$
\[
f_\Phi\bigl((g,g')\bigr)=\varkappa(S,T)\,c_W\,\chi_{\rm tw}(g,g')\,\langle\omega(g')\varphi',\omega(g)\varphi\rangle_{L^2}=\varkappa(S,T)\,c_W\,\chi_{\rm tw}(g,g')\,\langle\varphi',\omega(g'^{-1}g)\varphi\rangle .
\]
\end{lemma}

\begin{proof}
Let $\mathbb W_S=S\otimes_ET$, a symplectic space over $E^+$ (form $\mathrm{tr}_{E/E^+}$ of the product of the two hermitian forms, twisted as
in Part~III), and $\mathbb W_S^-$ the same space with the negated form; then $\mathbb W:=W\otimes_ET=\mathbb W_S\oplus\mathbb W_S^-$, and the
Lagrangian $L_0\otimes T$ of $\mathbb W$ is the diagonal $\Delta_{\mathbb W}=\{(w,w)\}$ (coordinate-free: Part~III's \xlab{p3:lem:doubling}(a) identifies
$\Hom(S,T)(\bbA)$ and $\Hom(S^-,T)(\bbA)$ as the same adelic vector space, $S^-$ being $S$ as an $E$-vector space, and it is in this identification
that $\varrho^-(y)\phi^-=(\varrho(y)\phi)^-$ holds; frame coordinates, in which the two frames differ by a unit $u$ with $u\bar u=-1$, are not used here). Let $\varrho$ be the Heisenberg representation of
$\mathbb W_S$ on the space $\mathcal H$ of $\varphi$'s; by (Db), $(w,w')\in\mathbb W$ acts on $\mathcal H\widehat\otimes\mathcal H^-$ by
$\varrho(w)\otimes\varrho^-(w')$, with $\varrho^-(w')\varphi'^-=(\varrho(w')\varphi')^-$.
In the Schr\"odinger model attached to $\mathbb W=\Delta_{\mathbb W}\oplus(L'_0\otimes T)$, elements of $\Delta_{\mathbb W}$ act by
multiplication by characters that are $1$ at the origin; hence the functional $\ell(\Psi)=\widehat\Psi(0)$ satisfies
$\ell((\varrho(w)\otimes\varrho^-(w))\Psi)=\ell(\Psi)$ for all $w\in\mathbb W_S$. Put $B(\varphi,\varphi')=\ell(\varphi\otimes\varphi'^-)$, linear in
$\varphi$ and conjugate-linear in $\varphi'$, with $B(\varrho(w)\varphi,\varrho(w)\varphi')=B(\varphi,\varphi')$. We claim that every continuous
sesquilinear form with this invariance is a multiple of $\langle\varphi',\varphi\rangle$. It suffices to prove this place by place (on pure tensors
the global functional is the product of local ones, and at almost all places both local functionals take the value $1$ on the vacuum, the
intertwiners mapping the vacuum to the vacuum). Locally, realise $\varrho$ on $\mathcal S(Y)$ for a Lagrangian $Y$; by the kernel theorem
$B(\varphi,\varphi')=\langle\varphi',K\varphi\rangle$ for a continuous $K\colon\mathcal S(Y)\to\mathcal S'(Y)$, and invariance says that $K$ commutes
with all $\varrho(w)$ ($\varrho$ is unitary): with the multiplications by the characters $\psi(\langle x,\cdot\rangle)$, hence (Fourier synthesis)
with multiplication by every Schwartz function, so $K$ is multiplication by a distribution $k$; and with all translations, so $k$ is
constant. Thus $\ell_v=c_v\langle\cdot,\cdot\rangle$, with $c_v\neq0$ because $\ell_v\neq0$, and $c_v=1$ for almost all $v$; put $c_W=\varkappa(S,T)^{-1}\prod_vc_v$ (so that the constant $\varkappa(S,T)$ of the theta functionals, which
enters through Weil's Siegel--Weil formula in Step~1 of \cref{p6:ch:prop:doubling}, is absorbed into $c_W$).
Only the Heisenberg representations and the models enter, not the characters $a$, $b$ of the group action. Finally, for $(g,g')\in G\times G$,
by (Db), $f_\Phi((g,g'))=\ell(\omega_W((g,g'),1)\Phi)=\chi_{\rm tw}(g,g')\,\ell\bigl(\omega(g,1)\varphi\otimes(\omega(g',1)\varphi')^-\bigr)
=\varkappa(S,T)c_W\chi_{\rm tw}(g,g')\langle\omega(g')\varphi',\omega(g)\varphi\rangle$, and $\omega|_G$ is unitary.
\end{proof}

\begin{definition}[sharp data, mass]\label{p6:ch:def:sharp}
Let $S_0$ be a finite set of finite places, $K_{S_0}=\prod_{v\in S_0}K_v$, and $J_{S_0}\subset K_{S_0}$ open. A datum
$\varphi_{S_0}=\bigotimes_{v\in S_0}\varphi_v$ is \emph{sharp for $J_{S_0}$} if $\varphi_{S_0}\neq0$ and for every $g\in G(E^+_{S_0})$
\[
\langle\varphi_{S_0},\omega(g)\varphi_{S_0}\rangle=\langle\varphi_{S_0},\varphi_{S_0}\rangle\cdot\mathbf 1_{J_{S_0}}(g).
\]
Its \emph{mass} is $\chmass(\varphi_{S_0})=\langle\varphi_{S_0},\varphi_{S_0}\rangle/[K_{S_0}:J_{S_0}]$. A product of sharp local data is sharp,
and masses multiply.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace local masses at split places]\label{p6:ch:lem:masses}
Let $v=w\bar w$ be split, with the model (Sp), and $x_0=\binom{1_n}{0}\in M_{n'\times n}(\cO_w)$.
\begin{enumerate}[label=(\alph*)]
\item (\emph{inclusion datum}) Let $\varphi_v$ be the characteristic function of $x_0+\varpi_wM_{n'\times n}(\cO_w)$, and suppose $\alpha_w$ is
 trivial on $1+\varpi_w\cO_w$. Then $\varphi_v$ is sharp for $K(w)=\ker(GL_n(\cO_w)\to GL_n(\mathbb F_w))$, with
 $\langle\varphi_v,\varphi_v\rangle=q^{-nn'}$ and mass $q^{-nn'}/\chi_n(q)$.
\item (\emph{block datum}) Let $\psi$ be a character of $\mathbb F_w^\times$, $\varphi_v(x)=\psi(\det x_1\bmod\varpi_w)$ if $x\in
 M_{n'\times n}(\cO_w)$ and its top $n\times n$ block $x_1$ lies in $GL_n(\cO_w)$, and $\varphi_v(x)=0$ otherwise; suppose
 $\alpha_w(u)=\psi(u\bmod\varpi_w)^{-1}$ for $u\in\cO_w^\times$. Then $\varphi_v$ is sharp for $GL_n(\cO_w)$, with
 $\langle\varphi_v,\varphi_v\rangle=\chi_n(q)q^{-n^2}$, which is also its mass.
\end{enumerate}
\end{lemma}

\begin{proof}
By (Sp), $\langle\varphi_v,\omega(g)\varphi_v\rangle=\alpha_w(\det g)|\det g|^{n'/2}\int\overline{\varphi_v(x)}\varphi_v(xg)\,dx$.
(a) If $\varphi_v(x)\varphi_v(xg)\neq0$, the top blocks satisfy $x_1\in1+\varpi_wM_n(\cO_w)$ and $x_1g\in1+\varpi_wM_n(\cO_w)$; hence
$g=x_1^{-1}(x_1g)\in K(w)$. Conversely, for $g\in K(w)$ right multiplication by $g$ preserves $x_0+\varpi_wM_{n'\times n}(\cO_w)$
($x_0g\equiv x_0$), $|\det g|=1$ and $\alpha_w(\det g)=1$; so the coefficient is $\langle\varphi_v,\varphi_v\rangle=\vol(x_0+\varpi_wM)=q^{-nn'}$
on $K(w)$ and $0$ elsewhere. The index is $[GL_n(\cO_w):K(w)]=\chi_n(q)$.
(b) If $\varphi_v(x)\varphi_v(xg)\neq0$ then $x_1,x_1g\in GL_n(\cO_w)$, so $g\in GL_n(\cO_w)$. For $g\in GL_n(\cO_w)$, $\varphi_v(xg)=
\psi(\det g)\varphi_v(x)$, and $\alpha_w(\det g)\psi(\det g)=1$, so the coefficient is $\langle\varphi_v,\varphi_v\rangle$. Finally
$\langle\varphi_v,\varphi_v\rangle=\vol\{x:x_1\in GL_n(\cO_w)\}=\vol(GL_n(\cO_w))\cdot\vol(M_{(n'-n)\times n}(\cO_w))=\chi_n(q)q^{-n^2}$, and the
index is $1$.
\end{proof}

The same proof gives, for $b\ge1$: the characteristic function of $x_0+\varpi_w^bM_{n'\times n}(\cO_w)$ is sharp for
$K(w^b)=\ker(GL_n(\cO_w)\to GL_n(\cO_w/\varpi_w^b))$, with $\langle\varphi_v,\varphi_v\rangle=q^{-bnn'}$ and mass
$q^{-bnn'}/\#GL_n(\cO_w/\varpi_w^b)$ (replace $\varpi_w$ by $\varpi_w^b$; $\alpha_w$ is trivial on $1+\varpi_w^b\cO_w\subset1+\varpi_w\cO_w$).
This variant is used for the triangle of grid $\widetilde Y$ (\cref{p6:ch:prop:tildetriangle}).

The data of this Part are of these two kinds at the level places: the lifts of the chain and the arrows of the triangle carry the
inclusion datum (a) at the chosen places and at $Q$ (Part~III, \xlab{p3:sec:theta}: ``the indicator of $\equiv$ the inclusion modulo $\prod w$''); the
single lifts carry the inclusion datum at the chosen places and the block datum (b) at $Q$, with $\psi$ the tame part of the twist. The compatibility of $\alpha_w$ with $\psi$ is the transformation law of these data (for the single lifts the character on
the determinant of the source $U(W_j)$ is $\chi_V$, whose tame part on $Q$ is $\psi$, so $\alpha_w=\psi^{-1}$ on units, \cref{p6:def:singlelift}(a)) (Part~III, \xlab{p3:lem:weilformulas}(W3) and \xlab{p3:cor:datumscalar}, in their general form).
At a finite place $v\notin S_0$ the vacuum is fixed by $K_v$, so its coefficient $\langle\chvac_v,\omega(g)\chvac_v\rangle$ is bi-$K_v$-invariant.

\begin{definition}[Rallis series]\label{p6:ch:def:series}
For finite $v\notin S_0$ put $\chmc_v(g)=\langle\chvac_v,\omega(g)\chvac_v\rangle$, and for $\gamma\in G^{S_0}:=\prod'_{v\notin S_0,\,v\text{ finite}}G(E^+_v)$,
$\chmc(\gamma)=\prod_{v}\chmc_v(\gamma_v)$ over the finite $v\notin S_0$ (almost all factors are $1$). For right $K^{S_0}$-invariant forms $f,f'$ on $[G]$
($K^{S_0}=\prod_{v\notin S_0,\,v\text{ finite}}K_v$) the \emph{Rallis series} (named after the integral in Rallis's formula \cite[Ch.~3, p.~49]{Rallis1987}) is
\[
\langle f',\chR f\rangle:=\sum_{\gamma\in G^{S_0}/K^{S_0}}\chmc(\gamma)\,\langle f',R(\gamma)f\rangle ,
\]
$R$ the right regular action; the terms do not depend on the representatives. It depends only on $n'$, $n$, the components outside $S_0$
of the splitting characters, and $S_0$.
\end{definition}

\begin{proposition}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace the doubling identity]\label{p6:ch:prop:doubling}
Let $n'>2n$. Let $f,f'$ be forms of some type $e_\lambda$ on $S$ (Part~III), invariant under an open subgroup of $G(\bbA_f)$, and
suppose that $\lambda$ has the large gap for the signs of $S$ (Part~III, \xlab{p3:prop:cuspidal}; then $f$ and $f'$ are cusp forms) or that $S$ is anisotropic. Then for all Schwartz--Bruhat data $\varphi,\varphi'$ the function
$g\mapsto\langle\varphi',\omega(g)\varphi\rangle\langle f',R(g)f\rangle$ is integrable on $G(\bbA)$, and
\[
\langle\theta_{\varphi'}f',\theta_\varphi f\rangle_{[H]}=c_W\vol([H])\int_{G(\bbA)}\langle\varphi',\omega(g)\varphi\rangle\,\langle f',R(g)f\rangle\,dg .
\]
\end{proposition}

The parameter $\varsigma$ has the large gap for the signs of $Y_0$ and of every $W_j$ (Part~III, \xlab{p3:lem:gapcheck}), so by Part~III, Proposition (Forms of type $e_\lambda$) (= ``type is cusp''), the forms of type $e_\varsigma$ on these spaces are cusp
forms; the other parameters to which the proposition is applied (the grid $\widetilde Y$, the single lifts) are shown to have the large gap where it is applied; $U(1)$ and the definite spaces are anisotropic. So the proposition applies to every lift used in this Part. (The formal proof uses
instead ``clean'' data, which kill the same boundary terms; \cref{p6:ch:rem:clean}.)

\emph{Source and changes.} This is Rallis's doubling argument for the inner product of two theta lifts
\cite[Introduction, pp.~iv--v; Ch.~3, p.~49]{Rallis1987}: a see-saw (Kudla \cite{Kudla1984}) turns the product of two
theta kernels into a theta kernel of the doubled space, Weil's Siegel formula \cite{Weil1965} turns its integral into a Siegel
Eisenstein series, and the orbits are treated by the basic identity of the doubling method of Piatetski-Shapiro and Rallis
\cite[Part~A, \S1, p.~3]{PSRallis1987}, whose orbit lemma \cite[Part~A, Lemma~2.1, p.~8]{PSRallis1987} covers unitary groups (for
Siegel modular forms, Garrett \cite[\S2, p.~119; \S5, p.~130]{Garrett1984}). Those sources treat the pairs $(\mathrm O,\mathrm{Sp})$
(Rallis) or a general section and cusp forms on both factors (Piatetski-Shapiro--Rallis); here the pair is unitary, the forms are of type
$e_\lambda$ and the source may be anisotropic, the section is the Weil section $f_\Phi$ in Weil's convergent range $n'>2n$, the twist
$\chi_{\rm tw}$ is carried along, and the constant $c_W=\varkappa(S,T)^{-1}\prod_vc_v$ of \cref{p6:ch:lem:doublingmap} is made explicit.
The proof below is complete given (Db).

\begin{proof}
\emph{Step 1: Siegel--Weil on the doubled space.} Put $W=S\oplus S^-$ and $\Phi=\varphi\otimes\varphi'^-$. By (Db) and
$\theta(\phi\otimes\phi'^-)=\theta(\phi)\overline{\theta(\phi')}$ (the theta functional of an orthogonal sum is the product),
$\overline{\theta(g',h;\varphi')}\,\theta(g,h;\varphi)=\chi_{\rm tw}(g,g')^{-1}\theta_W((g,g'),h;\Phi)$, with $\theta_W$ the theta function of the dual pair
$(U(W),H)$; the factor $\chi_{\rm tw}^{-1}$ has modulus $1$, is invariant under $G(E^+)\times G(E^+)$ and under $N_U(\bbA)\times1$ below
($\det n=1$), and it is carried along in Steps~2--5. The space $W$ is
split of rank $2n$ with Lagrangians of dimension $n$, and $n'>2n$ is Weil's condition (B) for type (I$_2$) \cite[n$^\circ$~38, p.~55]{Weil1965}
(``$m>2n+4\varepsilon-2$'', $\varepsilon=\frac12$),. Hence
\cite[Prop.~8, p.~75]{Weil1965} (in the case used, $H$ possibly isotropic, with the computation that Weil leaves to the reader written out in \cref{p6:gf:weil8}) the theta integral $\int_{[H]}\theta_W(x,h;\Phi)\,dh$ converges absolutely, in the Schr\"odinger model on $\mathcal S(\mathbb Y(\bbA))$ of (Db), for every
Schwartz--Bruhat $\Phi$, and \cite[Thm.~5, pp.~76--77, with Thm.~3, p.~63]{Weil1965}
\begin{equation}\label{p6:ch:eq:SW}
\int_{[H]}\theta_W(x,h;\Phi)\,dh=\varkappa(S,T)^{-1}\vol([H])\,E(x,f_\Phi),\qquad E(x,f_\Phi)=\sum_{\gamma\in P(E^+)\backslash U(W)(E^+)}f_\Phi(\gamma x),
\end{equation}
the Siegel--Eisenstein series of the section $f_\Phi$ of (Db), absolutely convergent at $s_0=(n'-n)/2>n/2$. (Weil's formula is for his
functional $\sum_\xi\Phi(\xi)$, which is $\varkappa(S,T)$ times the functional $\theta\otimes\theta^-$ of $\theta_W$ here; hence the factor
$\varkappa(S,T)^{-1}$, Part~III, the paragraph after \xlab{p3:gf:def:thetaV}.) (Weil normalises the measure
on $[H]$ to total mass $1$; this produces the factor $\vol([H])$ for our measure. His hypotheses: type (I$_2$), condition (B), $\Phi$
Schwartz--Bruhat, and a place where the transitivity hypothesis of Thm.~5 holds, which is true at almost all places.) (For $U(n,n)$ Ichino recalls this convergent case of Weil's
Thm.~5, ``if $m>2n$'', with the same $s_0=(m-n)/2$ and the measure of total mass $1$ \cite[Introduction, p.~242]{Ichino2004}; his
regularised formula \cite[Thm.~4.1, p.~253]{Ichino2004} covers $n<m\le2n$ with $m-r\le n$ ($r$ the Witt index) and is not used here.) Since
$P\backslash U(W)$ is the variety of Lagrangians of $W$, the terms of \eqref{p6:ch:eq:SW} are indexed by the Lagrangians $L\subset W$
defined over $E$; write $f_\Phi(L;x)$ for the term of $L$.

\emph{Step 2: absolute convergence.} Work in the Schr\"odinger model $\mathcal S(\mathbb Y(\bbA))$ of (Db), $\Phi\mapsto\widehat\Phi$. The functional $\Phi\mapsto\int_{[H]}\sum_{\xi\in\mathbb Y(E)}|(\omega_W(x,h)\Phi)^\wedge(\xi)|\,dh$ is a lower semicontinuous
seminorm (Fatou), finite (\cref{p6:gf:weil8}, i.e.\ Weil's Prop.~8, applied to $\omega_W(x)\Phi$; in the model on $\Hom(W,T)$ Weil's criterion would ask for $n'-i_T>2n$ instead) on the Fr\'echet space of Schwartz--Bruhat functions with a fixed finite
part, hence continuous (a Fr\'echet space is barrelled): it is bounded by $C\|\Phi_\infty\|_{(k)}$ for a Schwartz seminorm $\|\cdot\|_{(k)}$ at the
archimedean places. In the coordinates of Part~III (\xlab{p3:def:space}: $S=(J,x)$, $G$ the conjugate of $\U(J)(\Ah)$ by $x$, $\Gamma=\Gamma_S$, $[G]=\Gamma\backslash G$; up to the paragraph on integrability
$x$ is this frame, not a point of $U(W)(\bbA)$),
let $\mathbf H=\mathrm{Res}_{E^+/\Q}\U(J)$ (not to be confused with $H=G_T$), realised in $\GL_N$ ($N=2n[E^+:\Q]$) through a $\Q$-basis of $E^n$ as in Part~III, \xlab{p3:gf:wallach:main}(d),
and let $a\in\SL_N(\R)$ be a positive multiple of the real matrix that carries these coordinates to those of Part~III, \xlab{p3:def:space} (composed with
a coordinate reflection if its determinant is negative); then $a\mathbf H(\R)a^{-1}$, a product of groups $\U(\diag\varepsilon_\tau)$ written as real
matrices, is stable under transposition ($g^{\mathsf H}=\diag(\varepsilon_\tau)\,g^{-1}\diag(\varepsilon_\tau)$). By Borel's theorem \cite[Thm.~4.5, pp.~17--18]{Borel1963}
($k=\Q$, $\mathbf H$ reductive), for a standard Siegel domain $\mathfrak S$ of $\GL_N(\R)$ \cite[3.3, p.~15]{Borel1963} (the products $k\,\diag(a_1,\dots,a_N)\,\nu$, $k\in O(N)$, $a_i\le t\,a_{i+1}$, $\nu$ upper
unipotent with $|\nu_{ij}|\le u_0$, for constants $t>4/3$, $u_0>\frac12$) there are $b_1,\dots,b_s\in\GL_N(\Q)$
such that $\Omega=\bigcup_i(a^{-1}\mathfrak S\cdot\GL_{N,\mathrm U}\,b_i\cap\mathbf H_{\Ah})$ satisfies $\mathbf H_{\Ah}=\Omega\,\mathbf H_\Q$ and
$\Omega^{-1}\Omega\cap\mathbf H_\Q$ is finite \cite[4.1, p.~17]{Borel1963} (Borel's proof imports results of Borel and Harish-Chandra; recorded, not
marked). Put $\Omega'=x^{-1}\Omega^{-1}x\subset G$ and $m_\Omega=\#(\Omega^{-1}\Omega\cap\mathbf H_\Q)$. Then $G=\Gamma\Omega'$, the finite parts of $\Omega'$ lie in a compact set $C_f$, and
$1\le\#\{\gamma\in\Gamma:\gamma g\in\Omega'\}\le m_\Omega$ for all $g$; so, by Part~III, \xlab{p3:prop:reduction}(a) with $\chi(g)=\mathbf 1_{\Omega'}(g)/\#\{\gamma:\gamma
g\in\Omega'\}$, $\int_{[G]}\phi\le\int_{\Omega'}\phi$ for every left $\Gamma$-invariant Borel $\phi\ge0$, and $\vol(\Omega')\le m_\Omega\vol([G])<\infty$.
\emph{Norm and height on $\Omega'$.} Let $g\in\Omega'$ and write $xg^{-1}x^{-1}=(a^{-1}sb_i,\ ub_i)$ with $s=k\,\diag(a_1,\dots,a_N)\,\nu\in\mathfrak S$,
$u\in\prod_p\GL_N(\Z_p)$. The lattice $x_fg_f\Ohat^n\cap E^n$ of \xlab{p3:prop:reduction}(e) is $b_i^{-1}u^{-1}\widehat M\cap\Q^N$, $M=x_f\Ohat^n\cap E^n$,
and contains $y=rb_i^{-1}e_1$ for an integer $r\ge1$ depending only on $M$; since $se_1=a_1ke_1$, $\|y\|_g\le c_1\|a^{-1}se_1\|\le c_2a_1$, so
$\lambda_1(g)\le c_2a_1$. And $\|g_\tau\|\le c_3\|b_i^{-1}s^{-1}a\|\le c_4\max_ja_j^{-1}\le c_4t^{N-1}a_1^{-1}$ ($a_j\ge t^{1-j}a_1$; $\nu^{-1}$ is unipotent with
bounded entries). As $\|g_\tau\|\ge1$, $\|g_\infty\|=\prod_\tau\|g_\tau\|\le c_5\,\mathrm{ht}(g)^{[E^+:\Q]}$ on $\Omega'$.
\emph{Integrability.} For $(g,g')\in\Omega'\times\Omega'$ the finite part of $\omega_W((g,g'))\Phi$ ranges over a finite set ($\Phi_f$ is fixed by an open
subgroup, $C_f$ is compact), and the archimedean part is $\omega_W((g_\infty,g'_\infty))\Phi_\infty$. By the Iwasawa
decomposition $U(W)(E^+_\infty)=P K_\infty$, where $K_\infty$ is compact and acts continuously and $P$ acts by dilations, characters and
multiplications by $\psi$ of a quadratic form, every seminorm satisfies $\|\omega_W(x_\infty)\Phi_\infty\|_{(k)}\le C\|x_\infty\|^{N'}$ on all of
$U(W)(E^+_\infty)$. Hence $\int_{[H]}\sum_\xi|\omega_W((g,g'),h)\Phi(\xi)|\,dh\le C\|g\|^{N'}\|g'\|^{N'}$ on $\Omega'\times\Omega'$. By Part~III, \xlab{p3:gf:siegel:decay} with
$b=N'[E^+:\Q]$, $|f(g)|\,\|g_\infty\|^{N'}\le c_5^{N'}R_b\sup|f|$ on $\Omega'$, and likewise for $f'$. Hence the inner integral over $[H]$ of
$|f'(g')||f(g)||\theta_W((g,g'),h;\Phi)|$, a left $\Gamma\times\Gamma$-invariant function of $(g,g')$, is bounded on $\Omega'\times\Omega'$, and
\[\int_{[H]}\int_{[G]\times[G]}|f'(g')||f(g)|\,|\theta_W((g,g'),h;\Phi)|\,dg\,dg'\,dh\le C'\vol(\Omega')^2<\infty .\]
If $S$ is anisotropic, $[G]$ is compact and the same holds with $\Omega'$ compact.
By Fubini,
\begin{align*}
\langle\theta_{\varphi'}f',\theta_\varphi f\rangle&=\int_{[G]\times[G]}\overline{f'(g')}f(g)\,\chi_{\rm tw}(g,g')^{-1}\int_{[H]}\theta_W((g,g'),h;\Phi)\,dh\,dg\,dg'\\
&=\vol([H])\int_{[G]\times[G]}\overline{f'(g')}f(g)\,\chi_{\rm tw}(g,g')^{-1}E((g,g'),f_\Phi)\,dg\,dg'.
\end{align*}
The same argument with $|f_\Phi|$ replaced by $f^+$, where $f^+(pk)=|a(p)|^{s_0+\rho_P}$ is the positive spherical section with $|f_\Phi|\le
C f^+$ ($|f_\Phi(k)|$ is bounded on the maximal compact subgroup because $\omega_W(k)\widehat\Phi(0)$ is), shows that
$\sum_L|f_\Phi(L;(g,g'))|\,|f(g)||f'(g')|$ is integrable on $[G]\times[G]$ ($E(\cdot,f^+)$ converges at $s_0$; and $E(xy,f^+)\le(c\|y\|)^{A}E(x,f^+)$ for $x\in U(W)(\bbA)$, $y\in U(W)(E^+_\infty)$: write $x=pk$ and $k_\infty y=p'k'$ (Iwasawa
decomposition at the archimedean places), so that $f^+(\gamma xy)=f^+(\gamma x)\,|a(p'_\gamma)|^{s_0+\rho_P}$ with $p'_\gamma=k_\gamma yk_\gamma'^{-1}$ and
$|a(p'_\gamma)|^{\pm1}\le(c\|y\|)^{n}$; as $f^+$ is right $K_f$-invariant and $C_f\times C_f$ meets finitely many cosets of $K_f$, $E((g,g'),f^+)\le
C(\|g_\infty\|\|g'_\infty\|)^A$ on $\Omega'\times\Omega'$, and \xlab{p3:gf:siegel:decay} gives the integrability as above).
So the sum over $L$ may be split into $G(E^+)\times G(E^+)$-orbits and each orbit integrated separately.

\emph{Step 3: orbits.} Let $L$ be a Lagrangian and $U=\{u\in S:(u,0)\in L\}$, an isotropic subspace of $S$. If $U=0$, the projection
$L\to S^-$ is injective, hence bijective ($\dim L=n$), so $L=\{(\delta y,y):y\in S\}=:\Gamma_\delta$ with $\delta\in\End(S)$, and
isotropy of $L$ says $\langle\delta y,\delta y'\rangle=\langle y,y'\rangle$: $\delta\in G(E^+)$. Since $(g,g')\Gamma_\delta=\Gamma_{g\delta
g'^{-1}}$, the graphs form one orbit, with stabiliser of $\Gamma_1=\Delta$ the diagonal $\Delta G$. If $S$ is anisotropic, $U=0$ always.

\emph{Step 4: the orbits with $U\neq0$ contribute $0$ when $f$ is cuspidal.} Let $U\neq0$, $Q_U\subset G$ the parabolic subgroup
stabilising $U$ and $N_U$ its unipotent radical, the elements $n$ with $n|_U=1$ and $(n-1)U^\perp\subset U$, $(n-1)S\subset U^\perp$. Every
$(a,b)\in L$ has $a\in U^\perp$ (pair with $(u,0)\in L$). For $n\in N_U$, $(n,1)(a,b)=(a,b)+((n-1)a,0)$ with $(n-1)a\in U$, so
$(n,1)L=L$ and $(n,1)-1$ maps $L$ into $U\oplus0\subset L$ and kills $U\oplus0$: $(n,1)$ lies in the stabiliser of $L$ and acts
unipotently on it. A section induced from the stabiliser of $L$ is invariant under such elements; hence $f_\Phi(L;(ng,g'))=f_\Phi(L;(g,g'))$
for $n\in N_U(\bbA)$. The stabiliser $\mathrm{St}_L$ of $L$ in $G\times G$ lies in $Q_U\times G$ (it preserves $L\cap(S\oplus0)$) and
contains $N_U\times1$, which is normal in $Q_U\times G$. Unfolding the orbit sum (absolute convergence, Step~2),
\begin{multline*}
\int_{[G]^2}\overline{f'(g')}f(g)\sum_{\gamma\in\mathrm{St}_L(E^+)\backslash(G\times G)(E^+)}f_\Phi(L;\gamma(g,g'))\,dg\,dg'\\
=\int f_\Phi(L;(g,g'))\overline{f'(g')}\int_{N_U(E^+)\backslash N_U(\bbA)}f(ng)\,dn\,d(g,g'),
\end{multline*}
the outer integral over $(N_U(\bbA)\times1)\mathrm{St}_L(E^+)\backslash(G\times G)(\bbA)$. The inner integral is a constant term of $f$ along
a proper parabolic subgroup, which vanishes for a cusp form.

\emph{Step 5: the open orbit.} With $\Gamma_\delta=(\delta,1)\Delta$, the graph terms are $\sum_{\delta\in G(E^+)}f_\Phi(\Delta;(\delta g,g'))$,
and by \cref{p6:ch:lem:doublingmap} $\chi_{\rm tw}(g,g')^{-1}f_\Phi(\Delta;(\delta g,g'))=\chi_{\rm tw}(\delta g,g')^{-1}f_\Phi(\Delta;(\delta g,g'))=
\varkappa(S,T)c_W\langle\varphi',\omega(g'^{-1}\delta g)\varphi\rangle$ ($\chi_{\rm tw}$ is trivial on rational points): the twist cancels. Unfolding
the sum over $\delta$ against the integral over the first factor $[G]$ and substituting $g\mapsto g'g$,
\[
\int_{[G]}\int_{G(\bbA)}\overline{f'(g')}f(g)\langle\varphi',\omega(g'^{-1}g)\varphi\rangle\,dg\,dg'
=\int_{G(\bbA)}\langle\varphi',\omega(g)\varphi\rangle\int_{[G]}\overline{f'(g')}f(g'g)\,dg'\,dg ,
\]
and the inner integral is $\langle f',R(g)f\rangle$; multiplying by $\varkappa(S,T)^{-1}\vol([H])\cdot\varkappa(S,T)c_W=c_W\vol([H])$ gives the claim. Absolute integrability of the result is Step~2 restricted to the open orbit.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Weil's convergence criterion in the unitary case]\label{p6:gf:weil8}
Let $E/E^+$ be the CM extension of \ThisDocument{}, $d=[E^+:\Q]$, $T$ a non-degenerate hermitian space over $E$ of dimension $m$ and Witt index
$i_T$ \textup{(}the common dimension of its maximal totally isotropic subspaces, \cite[Ch.~7, Cor.~9.2(ii), p.~268]{Scharlau1985}\textup{)}, $H=\U(T)$ over $E^+$,
and $n\ge1$. Let $H$ act on $\mathbb Y=T^n$ by $h\cdot(y_1,\dots,y_n)=(hy_1,\dots,hy_n)$. If
\begin{equation}\label{p6:gf:weil8:cond}
i_T=0\qquad\text{or}\qquad m-i_T>n ,
\end{equation}
then for every Schwartz--Bruhat function $\Phi$ on $\mathbb Y(\bbA)$
\[
\int_{H(\bbA)/H(E^+)}\ \sum_{\xi\in\mathbb Y(E)}|\Phi(u\xi)|\,du<\infty .
\]
Condition \eqref{p6:gf:weil8:cond} holds whenever $m>2n$ \textup{(}Weil's condition \textup{(B)} for this type\textup{)}.
\end{lemma}

This is \cite[Prop.~8, p.~75]{Weil1965} for Weil's type (I) with $\mathfrak k=E$, $k=E^+$, $\eta=1$ (hermitian forms), so that, in Weil's notation of
\cite[Lemme~9, p.~31]{Weil1965}, $\delta=[E:E^+]=2$, $\delta'=\dim_{E^+}\{\xi\in E:\bar\xi=\xi\}=1$, $\varepsilon=\delta'/\delta=\frac12$, and Weil's condition
``$r=0$ ou $m-r>n+2\varepsilon-1$'' is \eqref{p6:gf:weil8:cond} ($r=i_T$). Weil's proof (pp.~75--76) treats $r=0$ by the compactness of $G_\bbA/G_k$ and, for
$r>0$, lists a Witt basis, a maximal split torus, the roots and the weights, and leaves to the reader the application of his Lemma~5. Lemma~5
\cite[n$^\circ$~12, p.~20]{Weil1965} is proved there (pp.~20--22, from Lemma~4, n$^\circ$~11, p.~18, proved pp.~18--20, which rests on the main
theorem of reduction theory as recalled in n$^\circ$~10, pp.~17--18, from Borel and Godement); we use it as stated and write out the rest.

\begin{proof}
\emph{Weil's Lemma 5.} Let $G$ be a connected reductive group over a number field $k$, $D$ a maximal $k$-split torus, an ordering of the roots of $G$
relative to $D$, $\Delta_P$ the (algebraic) module of the minimal parabolic subgroup $P\supset D$ whose Lie algebra is spanned by the centraliser of $D$ and
the root spaces of the roots $\alpha\succ1$, so that $\Delta_P^{-1}|_D$ is the product of the roots $\alpha\succ1$, each counted with its multiplicity
$m_\alpha=\dim_k\mathfrak g_\alpha$ ($\Delta_P^{-1}(t)=\det(\mathrm{Ad}\,t\,|\,\mathrm{Lie}\,R_uP)$). Let $\Theta(D)\subset D(\bbA)$ be the image of
$(\mathbb R_+^*)^{\dim D}$ under an isomorphism $\mathbf G_m^{\dim D}\cong D$, where $\tau\in\mathbb R_+^*$ is the idele $a_\tau$ with components $\tau$ at the
infinite places and $1$ elsewhere, and $\Theta^+=\{\theta\in\Theta(D):|\alpha(\theta)|_\bbA\le1\text{ for all }\alpha\succ1\}$ \cite[n$^\circ$s~9--10,
pp.~16--18]{Weil1965}. Let $\varrho$ be a $k$-rational representation of $G$ on a $k$-vector space $X$, and $m_\lambda$ the $k$-dimension of the weight space of
a character $\lambda$ of $D$. Then \cite[Lemme~5, p.~20]{Weil1965}: $\int_{G_\bbA/G_k}\sum_{\xi\in X_k}\Phi(\varrho(g)\xi)\,dg$ is absolutely convergent for every
Schwartz--Bruhat $\Phi$ on $X_\bbA$ as soon as
\begin{equation}\label{p6:gf:weil8:J}
J=\int_{\Theta^+}\prod_\lambda\sup\bigl(1,|\lambda(\theta)|_\bbA^{-m_\lambda}\bigr)\,|\Delta_P(\theta)|_\bbA^{-1}\,d\theta<\infty ,
\end{equation}
$d\theta$ a Haar measure on $\Theta(D)$. We apply it with $k=E^+$, $G=H$ (connected, reductive) and $X=\mathbb Y$ (an $E^+$-vector space of dimension $2mn$).
If $i_T=0$, then $D=1$, $\Theta^+$ is a point and $J=1$ (this is Weil's compact case). Let $i_T=:i\ge1$.

\emph{(1) Witt basis.} Let $U\subset T$ be totally isotropic of dimension $i$ with basis $e_1,\dots,e_i$, and write $h(x,y)$ for the form, conjugate-linear
in $x$. As $h$ is non-degenerate, $v\mapsto(h(e_a,v))_a$ maps $T$ onto $E^i$; choose $f_b$ with $h(e_a,f_b)=\delta_{ab}$. Put $\mathsf H=(h(f_a,f_b))_{a,b}$, a
hermitian matrix, and $f'_b=f_b-\frac12\sum_ce_c\mathsf H_{cb}$. Then $h(e_a,f'_b)=\delta_{ab}$ and $h(f'_a,f'_b)=\mathsf H_{ab}-\frac12\mathsf H_{ab}-\frac12\overline{\mathsf H_{ba}}=0$.
The span $Q$ of the $e_a$, $f'_b$ has Gram matrix $\begin{psmallmatrix}0&1_i\\1_i&0\end{psmallmatrix}$, so $T=Q\oplus Q^\perp$, and $Q^\perp$ is anisotropic (an
isotropic $v\neq0$ in $Q^\perp$ would make $U+Ev$ totally isotropic of dimension $i+1$). In the basis $(e_1,\dots,e_i,\ \text{a basis of }Q^\perp,\
f'_1,\dots,f'_i)$ the Gram matrix is Weil's
\[
\mathsf h=\begin{pmatrix}0&0&1_i\\0&\mathsf h_0&0\\1_i&0&0\end{pmatrix},\qquad \mathsf h_0\ \text{anisotropic of size }m-2i;
\]
in particular $m\ge2i$. Coordinates below are with respect to this basis; $H=\{g:g^*\mathsf hg=\mathsf h\}$.

\emph{(2) The torus.} For $t=(t_1,\dots,t_i)\in\mathbf G_m^i$ (over $E^+$) let $\mathsf f(t)=\diag(t_1,\dots,t_i,1,\dots,1,t_1^{-1},\dots,t_i^{-1})$. Since $\bar t_a=t_a$,
$\mathsf f(t)^*\mathsf h\,\mathsf f(t)=\mathsf h$; so $D=\mathsf f(\mathbf G_m^i)$ is an $E^+$-split torus of dimension $i$ in $H$. It is maximal: let $S\subset H$ be an
$E^+$-split torus; $T=\bigoplus_\chi T_\chi$ over the $E^+$-rational characters $\chi$ of $S$ (the $T_\chi$ are $E$-subspaces, $S$ being $E$-linear), and for
$v\in T_\chi$, $w\in T_\psi$, $s\in S$: $h(v,w)=h(sv,sw)=\chi(s)\psi(s)h(v,w)$ (the values $\chi(s)$ lie in the ground ring and are fixed by the involution), so
$T_\chi\perp T_\psi$ unless $\chi\psi=1$. Choose a linear form $\ell$ on $X^*(S)\otimes\R$ that is non-zero on the finitely many $\chi\neq1$ with $T_\chi\ne0$, and let
$T_+=\bigoplus_{\ell(\chi)>0}T_\chi$: it is totally isotropic ($\ell(\chi\psi)>0$), so $\dim_ET_+\le i$. As $S$ acts faithfully, the characters $\chi$ with $T_\chi\ne0$
generate $X^*(S)$; with $\chi$ also $\chi^{-1}$ occurs ($h$ is non-degenerate and $T_\chi$ is orthogonal to every $T_\psi$ with $\psi\ne\chi^{-1}$); so the $\chi$ with
$\ell(\chi)>0$ generate $X^*(S)$, and $\dim S=\operatorname{rk}X^*(S)\le\#\{\chi:\ell(\chi)>0,\ T_\chi\neq0\}\le\dim_ET_+\le i$.

\emph{(3) Roots.} The Lie algebra of $H$ is $\{Z\in M_m(E):Z^*\mathsf h+\mathsf hZ=0\}$. In $3\times3$ block form ($i$, $m-2i$, $i$) this condition reads:
$Z_{31}$ and $Z_{13}$ are skew-hermitian, $Z_{33}=-Z_{11}^*$, $Z_{32}=-Z_{21}^*\mathsf h_0$, $Z_{23}=-\mathsf h_0^{-1}Z_{12}^*$, and $Z_{22}$ lies in the Lie algebra of
$\U(\mathsf h_0)$; the free blocks are $Z_{11}\in M_i(E)$, $Z_{12}$, $Z_{21}$ (arbitrary), $Z_{13}$, $Z_{31}$ (skew-hermitian) and $Z_{22}$. $\mathrm{Ad}\,\mathsf f(t)$ multiplies
the entry $(a,b)$ of a block by $\mathsf f(t)_{aa}\mathsf f(t)_{bb}^{-1}$. Hence, with $E^+$-dimensions: $t_at_b^{-1}$ ($a\ne b$, entries of $Z_{11}$) with multiplicity
$2$; $t_at_b$ and $t_a^{-1}t_b^{-1}$ ($a<b$, the pairs of entries $(a,b),(b,a)$ of $Z_{13}$, $Z_{31}$) with multiplicity $2$; $t_a^{2}$ and $t_a^{-2}$ (the purely
imaginary diagonal entries of $Z_{13}$, $Z_{31}$) with multiplicity $1$; $t_a$ and $t_a^{-1}$ (the rows of $Z_{12}$, the columns of $Z_{21}$) with multiplicity
$2(m-2i)$ (absent if $m=2i$). These are Weil's roots with $\delta=2$, $\delta(1-\varepsilon)=1$, $\delta(m-2r)=2(m-2i)$. Order them, as Weil does, so that
the roots $\succ1$ are $t_at_b^{-1}$, $t_at_b$ ($a<b$), $t_a$, $t_a^2$: these are the roots that are products with non-negative exponents of
$t_1t_2^{-1},\dots,t_{i-1}t_i^{-1}$ and $t_i$ (if $m>2i$) or $t_i^2$ (if $m=2i$), and every root is such a product or its inverse.

\emph{(4) Weights.} On $\mathbb Y=T^n$, $\mathsf f(t)$ multiplies the first $i$ coordinates of each $y_c$ by $t_a$ and the last $i$ by $t_a^{-1}$: the weights are $t_a$
and $t_a^{-1}$ ($1\le a\le i$), each of $E^+$-multiplicity $2n$, and the trivial weight (multiplicity $2n(m-2i)$).

\emph{(5) The integral.} For $\theta=\mathsf f(a_{\tau_1},\dots,a_{\tau_i})\in\Theta(D)$ put $s_a=|t_a(\theta)|_\bbA=|a_{\tau_a}|_\bbA=\tau_a^{\,d}$ ($E^+$ is totally real, so it has
$d$ infinite places, all real). Then $d\theta=\prod_a d\tau_a/\tau_a=d^{-i}\prod_a ds_a/s_a$, and $\theta\in\Theta^+$ if and only if $s_a\le s_b$ ($a<b$), $s_as_b\le1$, $s_a\le1$,
$s_a^2\le1$, that is,
\[
0<s_1\le s_2\le\dots\le s_i\le1 .
\]
On $\Theta^+$: for the weight $t_a$, $\sup(1,s_a^{-2n})=s_a^{-2n}$; for $t_a^{-1}$, $\sup(1,s_a^{2n})=1$; the trivial weight gives $1$. By (3),
$|\Delta_P(\theta)|_\bbA^{-1}=\prod_{a<b}(s_a/s_b)^2(s_as_b)^2\cdot\prod_as_a^{2(m-2i)}s_a^{2}$, and $(s_a/s_b)^2(s_as_b)^2=s_a^4$. So the integrand of \eqref{p6:gf:weil8:J} is
$\prod_as_a^{e_a}$ with
\[
e_a=-2n+4(i-a)+2(m-2i)+2=2(m-n+1-2a).
\]
Substitute $u_i=s_i$ and $u_a=s_a/s_{a+1}$ ($a<i$), so that $s_a=u_au_{a+1}\cdots u_i$: this maps the region onto $(0,1]^i$, and in the coordinates $\log s_a$, $\log u_a$
it is linear and triangular with diagonal entries $1$, so $\prod_ads_a/s_a=\prod_adu_a/u_a$. Then $\prod_as_a^{e_a}=\prod_bu_b^{E_b}$ with
\[
E_b=\sum_{a\le b}e_a=2b(m-n+1)-2b(b+1)=2b(m-n-b),
\]
and $J=d^{-i}\prod_{b=1}^{i}\int_0^1u^{E_b-1}\,du=d^{-i}\prod_{b=1}^i E_b^{-1}$ if all $E_b>0$. Since $E_b>0$ for $1\le b\le i$ if and only if $m-n-i>0$, condition
\eqref{p6:gf:weil8:cond} gives $J<\infty$, and Lemma~5 gives the assertion. (With general $\delta$, $\varepsilon$ the same computation gives
$E_b=\delta b(m-n+1-2\varepsilon-b)$, positive for $b\le r$ if and only if $m-r>n+2\varepsilon-1$: this is Weil's condition, which confirms the reading of
$\Delta_P$ with multiplicities.)

Finally, if $m>2n$: either $i_T=0$, or, since $m\ge2i_T$, $m-i_T\ge m/2>n$; this is Weil's remark after the proof \cite[p.~76]{Weil1965}.
\end{proof}

\begin{remark}[The case used in Step~1, and what it replaces]\label{p6:gf:weil8:rem}
In Step~1 of the proof of \cref{p6:ch:prop:doubling}, Weil's $X_k$ is $\mathbb Y=L'_0\otimes T\cong T^n$ of the Schr\"odinger model of (Db) ($n=\dim L'_0=\rk S$, $m=n'=\rk T$),
on which $H(\bbA)$, preserving $L_0\otimes T$ and $L'_0\otimes T$, acts by $\Phi\mapsto\chi(h)\Phi(h^{-1}\,\cdot)$ with $|\chi(h)|=1$ (the identification of Step~1 with Weil's setting, recorded there and not re-examined here), and $u=h^{-1}$ carries $[H]=H(E^+)\backslash H(\bbA)$ to $H(\bbA)/H(E^+)$
with the same (unimodular) Haar measure. So the absolute convergence used there and in Step~2 (applied to $\omega_W(x)\Phi$, for which $|\omega_W(x,h)\Phi|$ is
$|(\omega_W(x)\Phi)(h^{-1}\cdot)|$) is \cref{p6:gf:weil8} with $n'>2n$. The sum $\sum_\xi$ there is over $\mathbb Y(E)$ in this model; the same sum over $\Hom(W,T)(E)\cong T(E)^{2n}$
would need $n'-i_T>2n$, which $n'>2n$ does not give. The target $T$ is isotropic in some of the uses: for the first arrow of row $0$ of the triangle,
$T=Y_1$ contains the hyperbolic planes spanned by $\eta_a,\eta_{s_1-1-a}$ of its string as soon as its string has length $s_1\ge2$ (Part~III, \xlab{p3:def:Yj}(b); $s_1$ is the chain length minus $2$), and the targets of the other first arrows of the triangles may be indefinite too; for the single lifts and the lifts
$U(1)\to U(2z)$ the target is definite, $i_T=0$. So the case $i_T>0$ of Weil's Prop.~8, whose last step Weil leaves to the reader, is needed, and
\cref{p6:gf:weil8} supplies it; nothing else in Weil's Prop.~8 is used.
\end{remark}
 
\begin{remark}[clean data]\label{p6:ch:rem:clean}
The formal proof proves the identity for
rapidly decreasing $f,f'$ that need not be cuspidal, under the hypothesis that $\varphi$ is \emph{clean}: $S$ definite, or at one finite
place $\varphi$ is supported on maps $x$ that are injective. Then the zero term of every non-graph Lagrangian vanishes and Step~4 is not needed. We use cuspidality (Part~III, \xlab{p3:prop:typeiscusp}; the cuspidality itself is \xlab{p3:lem:formcusp}, through Wallach's theorem) and do not check cleanness for our data.
\end{remark}

\begin{lemma}[\AnalysisTag{ANA}\enspace truncation at a vacuum place]\label{p6:ch:lem:truncation}
Let $v\notin S_0$ be a finite place and $n'\ge2n+1$. There is a Schwartz--Bruhat function $\varphi'_v$ on $X(E^+_v)$ with
$\langle\varphi'_v,\omega(g)\chvac_v\rangle=\chmc_v(g)\mathbf 1_{K_v}(g)$ for all $g\in G(E^+_v)$.
\end{lemma}

\begin{proof}
The lattice $L_T\otimes\cO_v$ is unimodular of rank $n'\ge2n+1$ over the unramified extension $\cO_{E,v}/\cO_{E^+,v}$ (or split), hence
contains $n$ orthogonal hyperbolic planes as an orthogonal summand: $L_T=(\mathcal X\oplus\mathcal X^\vee)\perp L_0$ with $\mathcal X,\mathcal X^\vee$
isotropic of rank $n$ in duality. Indeed, write $R=\cO_{E,v}$, $h$ for the form (conjugate-linear in the first variable), $\mathrm{Tr}$, $\mathrm N$ for
the trace and norm of $R$ over $\cO_{E^+,v}$. A unimodular lattice $L$ over $R$ of rank $\ge2$ has an orthonormal basis $e_1,e_2,\dots$ (Part~III,
\xlab{p3:gf:lem:hermbasis}(iii), which covers the inert and the split case); choose $u\in R^\times$ with $\mathrm Nu=-1$ and $\lambda\in R$ with
$\mathrm{Tr}\,\lambda=1$ (same lemma, (ii) and (i)). Then $x=e_1+e_2u$ satisfies $h(x,x)=1+\mathrm Nu=0$ and $h(x,e_1)=1$, and $c=e_1-x\lambda$ satisfies
$h(x,c)=1$ and $h(c,c)=1-\lambda-\bar\lambda=0$. So $x,c$ span a hyperbolic plane $H$ with Gram matrix $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$;
$y\mapsto y-x\,h(c,y)-c\,h(x,y)$ projects $L$ onto $H^\perp$, so $L=H\perp H^\perp$, and $H^\perp$ is a direct summand of $L$, free of rank two less (over a DVR, resp.\ of rank $\rk L-2$ over each factor of $R=\cO_{E^+,v}\times\cO_{E^+,v}$ in the split case,
as in the proof of \xlab{p3:gf:lem:hermbasis}(iii)), with unit Gram determinant, i.e.\ again unimodular. Starting from $L_T\otimes\cO_v$ and repeating $n$ times (possible since $n'-2(n-1)\ge3$) gives isotropic $x_1,\dots,x_n$ and
$c_1,\dots,c_n$ with $h(x_i,c_k)=\delta_{ik}$, spanning $\mathcal X$ and $\mathcal X^\vee$, and $L_0$ the last orthogonal complement. Accordingly
$X=\Hom(S,\mathcal X)\oplus\Hom(S,\mathcal X^\vee)\oplus\Hom(S,L_0)$, and the mixed model which is Schr\"odinger on the polarisation
$\Hom(S,\mathcal X)\oplus\Hom(S,\mathcal X^\vee)$ realises $\omega|_G$ on $\mathcal S(\Hom(\mathcal X^\vee{}^*,S))\otimes\mathcal S(\Hom(S,L_0))$, where on the first
factor $G$ acts linearly: $(\omega(g)\phi)(y)=\phi(g^{-1}y)$ for $y\in\Hom(\mathcal X^*,S)\cong S^{n}$ (the character is unramified and
$|\det g|=1$). The vacuum is $\mathbf 1_{L_S^n}\otimes\chvac_{0}$ (partial Fourier transforms of lattice functions of unimodular lattices are
lattice functions). Put $\varphi'_v=\mathbf 1_{\mathrm{Iso}}\otimes\chvac_0/\vol(\mathrm{Iso})$, where $\mathrm{Iso}\subset L_S^n$ is the set of $y$
whose $n$ entries form an $\cO$-basis of $L_S$. For $g\in G(E^+_v)$ and $y\in\mathrm{Iso}$, $g^{-1}y\in L_S^n$ iff $g^{-1}L_S\subset L_S$,
iff $g\in K_v$ ($g$ preserves volumes). Hence the first factor of $\langle\varphi'_v,\omega(g)\chvac_v\rangle$ is $\mathbf 1_{K_v}(g)$, while
the second is $\langle\chvac_0,\omega_0(g)\chvac_0\rangle$. For $g\in K_v$ the latter equals $1=\chmc_v(g)$. So
$\langle\varphi'_v,\omega(g)\chvac_v\rangle=\chmc_v(g)\mathbf 1_{K_v}(g)$.
\end{proof}

The archimedean factor needs one input on the type of the lift, which belongs to Part~III (theta lifts preserve types, \xlab{p3:prop:thetagen}):

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace archimedean factor]\label{p6:ch:lem:arch}
Let $\varphi_\infty$ be the archimedean datum of one of the lifts of this Part, from forms of type $e_\lambda$ on $S$ to forms of type
$e_{\lambda'}$ on $T$, and $k(g)=\langle\varphi_\infty,\omega(g)\varphi_\infty\rangle$ for $g\in G_\infty$. Then $k$ is continuous and bounded, and there is
$A_\infty\neq0$ such that for all forms $F,F'$ of type $e_\lambda$ on $S$ (of any levels) the function $g\mapsto k(g)\langle F',R(g)F\rangle$
($R$ right translation, $\langle\,,\rangle$ the Petersson product) is integrable on $G_\infty$ and
$\int_{G_\infty}k(g)\langle F',R(g)F\rangle\,dg=A_\infty\langle F',F\rangle$. If $S=U(1)$ and $F$, $F'$ are of the trivial type (the only case
used, \cref{p6:ch:cor:U1}), $A_\infty=\int_{G_\infty}k(g)\,dg$.
\end{lemma}

\begin{proof}
This is Part~III's edge lemma \xlab{p3:lem:edge} (stated in this pairing form; no condition $n'>2n$ and no integrability of $k$ itself is
needed or claimed), which gives $A_\infty=\int_{G_\infty}k\,c_\lambda>0$, under the hypotheses (M1)--(M3) of \xlab{p3:lem:localthetagen} at
every real place, for the weights of the two characters of the pair. These hold for the lifts of this Part to which the lemma is applied: the
first arrows of the $Y$-triangle, the single lifts and $U(1)\to U(2z)$ (\cref{p6:ch:rem:VI50}, cases (1)--(3)); for the first arrows of the
$\widetilde Y$-triangle they hold for its parameters $P$ (case (4) there; the triangle is formed on forms of type $e_P$, \cref{p6:gf:tY:ss}). For $S=U(1)$ and forms of
the trivial type, $G_\infty$ is compact, $F$ and $F'$ are constant on $G_\infty$-orbits and $c_\lambda=1$, so $A_\infty=\int_{G_\infty}k(g)\,dg$; it
is positive by the general case, and also directly by \cref{p6:hv:lem:local}(a) ($A_\infty=\mathrm{hook}(\lambda)\vol(U(1)(E^+\otimes\R))$).
\end{proof}

\begin{remark}[the hypotheses of Part~III's block insertion at the lifts of this Part (Part~VI)]\label{p6:ch:rem:VI50}
Part~III's \xlab{p3:lem:localthetagen} is stated for arbitrary characters $a$ (on $\det$ of the target group) and $b$ (on $\det$ of the source
group) with weights $\mathrm w_a,\mathrm w_b$ at $\tau$, and asks for (M1) the gap $500(n+n')^3$ of both parameters for their signs, (M2)
$\{\xi'_\rho\}=\{\xi_c\}\sqcup[t']$ with $\xi'=\lambda'-\mathrm w_a+\frac n2$, $\xi=\lambda-\mathrm w_b+\frac{n'}2$, and (M3) a matched entry $\xi_c$ is
non-zero and $\varepsilon'_\rho\varepsilon_c$ is its sign. (The rule (M2) has the shape of the theta correspondence for discrete
series, due to J.-S.~Li \cite{Li1990} as recalled by Paul \cite[Thm.~2.7(b), p.~641]{Paul1999}; the form used
here, with explicit gaps and two weights, is Part~III's lemma.) (\xlab{p3:prop:thetagen} asks in addition for the gap $500N^3+nn'$, $N=\max(n,n')$, and ranks
$\le2n_m$; this is implied below.) We check them at every place where this Part uses the lemma (directly, or through \xlab{p3:prop:thetagen},
\xlab{p3:lem:edge} and \cref{p6:ch:lem:arch}). Facts used: $\upsilon$ has weight $1$ (Part~III, \xlab{p3:lem:upsilon}(b)); $\mu^0_j$ has weight
$-\kappa_j$ (\xlab{p3:lem:mu0}), tame characters have weight $0$; $\kappa_j=\kappa+(2j+1)h$, $h=r^8$, $\Delta=2h$, and $\varsigma$ is as in
\xlab{p3:def:weights}: $\varsigma(q)=\frac k2-1-q$ for $q\le k-2$ (``small''), $\varsigma(q)=h-\kappa_{\ell}$ with $\ell=q+2-k\in\{1,\dots,m\}$ for
$q\ge k-1$ (``large''). Hence (i) two large entries differ by a non-zero multiple of $\Delta$, a small and a large one by more than
$\kappa+2h-\frac k2\ge2h$; (ii) for every $j\ge1$, $\varsigma(q)+\kappa_j\ge3h-\frac k2>0$ for small $q$, and $\varsigma(q)+\kappa_j=(2(j-\ell)+1)h$ for large
$q$, which is $\ge h$ if $\ell\le j$ and $\le-h$ if $\ell\ge j+1$. All ranks below are $\le r+t+1\le2n_m$ and $n+n'\le7r+1\le8r$; since
$r\ge x^5$ (Part~II, (R2)) and $x\ge(\log b)^{100}>e^{10^{16}}$ (Part~II, \xlab{lem:data-basic}(a), from (S2)), $r\ge13$, which suffices for: $500(8r)^3+(6r)^2\le h-\frac t2-1$: every gap below of size $\ge h-\frac t2-1$
satisfies (M1) and the gap of \xlab{p3:prop:thetagen}. Write $a(q)=\max(q+1-k,0)$ ($=\ell-1$ for large $q$, $=0$ for small $q$).

\emph{(1) The first arrows $a(i,0)$ of the $Y$-triangle} ($0\le i<m$; \cref{p6:ch:prop:laws}(i), \cref{p6:ch:lem:arch}). Node data (those of the
formal proof's grid with offset $i$, \cref{p6:ch:ss:realisation}): the node $(i,n)$ has, on the stem coordinate $q$, the sign
$(-1)^{i+a(q)+\min((a(q)-i)_+,\,n)}$ and the parameter $\varsigma(q)-\frac12[n\text{ odd}]$, and on the block $i+l$ ($1\le l\le n$) the sign $+$ and the
entries $-\kappa_{i+l}-\frac12[n\text{ odd}]+[t]$. For $i=0$ this is $Y_n$ (Part~III, \xlab{p3:sec:theta}); for $n=0$ it is $\mathcal Y_{i,0}$ ($=Y_0$ with the form
multiplied by $(-1)^i$ and the finite frame by $\nu_0^i$, \cref{p6:ch:ss:realisation}) with the parameter $\varsigma$. The arrow $a(i,0)$ has $n=r$, $n'=r+t=6r$, $t'=t$, and the characters of \xlab{p3:def:weilrep}(c) for $\nu_{i+1}$ of weight
$-\kappa_{i+1}$, so (special case of the lemma, $\mu=\kappa_{i+1}$) $\xi=\varsigma+\kappa_{i+1}$ and $\xi'=\lambda'+\kappa_{i+1}+\frac12$, which is
$\varsigma+\kappa_{i+1}$ on the stem and $[t]$ on the new block: (M2) holds. (M3): by (ii) with $j=i+1$, $\xi_q>0$ iff $a(q)\le i$; the stem sign is
$(-1)^{i+a(q)}$ at $(i,0)$ and $(-1)^{i+a(q)+[a(q)\ge i+1]}$ at $(i,1)$: it is kept iff $a(q)\le i$, i.e.\ iff $\xi_q>0$; and $\xi_q\notin[t]$ as
$|\xi_q|\ge h>t$. (M1): opposite signs occur only on pairs of stem coordinates of which at least one is large, so by (i) the stem gap is
$\ge2h$; a stem entry and a block entry of $(i,1)$ are at distance $\ge|\varsigma(q)+\kappa_{i+1}|-\frac{t-1}2\ge h-\frac t2$ by (ii). \emph{Holds.}

\emph{(2) The single lifts $W_j\to\cV_j$} ($1\le j\le m$; \cref{p6:def:singlelift}, \cref{p6:ch:lem:arch}, the type statements of
\cref{p6:sec:singlelift}). Here $n=r$, $n'=r+t=6r$, $a=\chi_W=\upsilon_1^{r_-}$ ($\mathrm w_a=r_-=m-j$), $b=\chi_V=\mu^0_j\vartheta\upsilon_1^{3r}$
($\mathrm w_b=3r-\kappa_j$); the two weights are not related as in \xlab{p3:def:weilrep}(c), so the two-weight form is needed. The source parameter is
$\varsigma$ with the signs of $W_j$ (negative exactly at $q\ge k+j-1$, i.e.\ $\ell\ge j+1$, \xlab{p3:def:Yj}(d)); $\xi=\varsigma-\mathrm w_b+3r=
\varsigma+\kappa_j$. The target parameter $\lambda'_j$ (the type of the forms on $\cV_j$, \cref{p6:def:singlelift}(b)) is \emph{defined} by (M2):
$\lambda'_j=\bigl((\varsigma+\kappa_j)\sqcup[t]\bigr)+r_--\frac r2$; its entries are distinct (by (ii), $|\varsigma(q)+\kappa_j|\ge h>t$) and lie in
$\frac{6r-1}2+\Z$, so it is a Harish-Chandra parameter of the definite $U(6r)$ (this is the formal proof's target of the descent pair). (M3):
$\cV_j$ is definite, and by (ii) $\xi_q>0$ iff $\ell\le j$ iff the sign of $q$ in $W_j$ is $+$: positive entries keep the sign $+$, negative ones
move from $-$ to $+$. (M1): the target is definite (no condition); the source gap is $\ge2h$ by (i). \emph{Holds.}

\emph{(3) $U(1)\to U(2z)$} ($2\le z\le t$; \S\ref{p6:hv:ss:setting}, \cref{p6:sl:thm:falselifts1}, \cref{p6:ch:cor:U1}). Here $n=1$, $n'=2z$,
$a=\chi_W=1$, $b=\chi_V=\nu\vartheta\upsilon_1^{z}$ with $\nu$ of weight $-c$, so $\mathrm w_a=0$, $\mathrm w_b=z-c$; the source type is trivial,
$\lambda=0$, so $\xi=c$; the target weight has one row of length $\lambda_\tau=c-z\ge0$ ($z\le c$, \cref{p6:def:pairs}), i.e.\ $\lambda'=(c-z,0,\dots,0)+\rho_{2z}=
(c-\frac12,z-\frac32,\dots,\frac12-z)$ and $\xi'=\lambda'+\frac12=(c,z-1,\dots,1-z)=\{c\}\sqcup[2z-1]$ (M2). (M3): $c\ge z>z-1$, so $\xi=c>0$ is not in
$[2z-1]$ and keeps its sign $+$. (M1): both spaces are definite. \emph{Holds.}

\emph{(4) The first arrows $\widetilde a(i,0)$ of the $\widetilde Y$-triangle} (\cref{p6:ch:prop:tildetriangle}). With the parameters $P$ of
\cref{p6:red:con:grids}(e) for grid $\widetilde Y$ (forms on $\widetilde Y$ carry $-P$) and the formal proof's offset nodes: at $(i,0)$ (rank $r+1$) $P$
is $\tilde\varsigma+\frac12$ on the $r+1$ stem coordinates ($\tilde\varsigma(q)=\varsigma(q)$ for $q<r$, $\tilde\varsigma(r)=h-\kappa_{m+1}$), with signs
$(-1)^{i+a(q)}$; at $(i,1)$ (rank $r+t$) the same stem with signs $(-1)^{i+a(q)+[a(q)\ge i+1]}$, and a block $-\kappa_{i+1}+[t-1]$ of sign $+$. For the
characters of \xlab{p3:def:weilrep}(c) with $\nu=\mu^0_{i+1}$ ($n$, $n'$ even, $\mu=\kappa_{i+1}$): $\xi=P+\kappa_{i+1}$, and $\xi'$ is
$\tilde\varsigma+\frac12+\kappa_{i+1}$ on the stem and $[t-1]$ on the block (M2); (M3) and (M1) exactly as in (1) ($\xi_q=(2(i-a(q))+1)h+\frac12$ for
large $q$, including $q=r$; stem gap $\ge2h$, stem--block distance $\ge h-\frac t2$). \emph{Holds for the parameters $P$.} So
\xlab{p3:lem:localthetagen}, \xlab{p3:prop:thetagen} and \xlab{p3:lem:edge} apply to forms of type $e_P$, the complex conjugates of the forms on
$\widetilde Y$ ($\overline{e_P}=e_{-P}$, \xlab{p3:prop:dsanalytic}(e)); for the forms of type $e_{-P}$ themselves they give the lift with the
complex conjugate kernel (in the formal proof the $\widetilde Y$-arrows act on conjugate forms). \emph{Convention:} the $\widetilde Y$-triangle of \cref{p6:ch:prop:tildetriangle} is formed on the forms of type $e_P$, and its arrows $\widetilde a(i,n)$ are bare lifts
with the kernel of $\Omega_{a,b}$; so \cref{p6:ch:thm:rallis}(ii), the sharpness variant after \cref{p6:ch:lem:masses} and \cref{p6:ch:lem:arch} apply
to $\widetilde a(i,0)$ as stated (archimedean factor $A_\infty>0$ for the parameters $P$), and $\widetilde d(i,0)=\widetilde a(i,0)^*$ is the transposed lift with the
conjugate kernel. Details, and the nodes $(i,n)$ for all $n$, in \cref{p6:gf:tY:ss}.

\emph{(5) Other uses.} The edges of the one-square theorem (\cref{p6:ex:ss:square}, (E1)--(E3)) are hypotheses of \cref{p6:ex:thm:onesquare}; the
characters $a_i(p)$, $b_i(q)$ there need not be of the form \xlab{p3:def:weilrep}(c), and (E1)--(E3) hold for joint harmonics whenever (M1)--(M3) hold
for the weights of the two characters on the pair (see the paragraph before that theorem). The check for the squares actually used is \cref{p6:gf:ch:lem:params} (the $Y$-triangle), \cref{p6:gf:tY:lem:params} (the $\widetilde Y$-squares) and, for the grid moves of
\cref{p6:sec:reduction}, \cref{p6:red:lem:gridedges}.
\cref{p6:sl:thm:falselifts}(c) and the lifts in (b) there use no type statement.
\end{remark}
 
\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace Rallis's inner product formula; precise form of \cref{p6:thm:rallis}]\label{p6:ch:thm:rallis}
Let $n'>2n$, $\varphi=\varphi_\infty\otimes\varphi_{S_0}\otimes\bigotimes_{v\notin S_0}\chvac_v$ with $\varphi_\infty$ as in \cref{p6:ch:lem:arch} and
$\varphi_{S_0}$ sharp for $J_{S_0}$ of mass $\chmass=\chmass(\varphi_{S_0})$, and let $\mathcal A$ be the space of forms of type $e_\lambda$ on $S$
invariant under $J=J_{S_0}\times K^{S_0}$; assume that $\lambda$ has the large gap for the signs of $S$ (so that they are cusp forms) or that $S$ is anisotropic, and that $\mathcal A$ is finite dimensional
(Part~III). Put $A=c_W\vol([H])\,A_\infty$. Then:
\begin{enumerate}[label=(\roman*)]
\item for $f,f'\in\mathcal A$ the Rallis series converges absolutely and $\langle\theta_\varphi f',\theta_\varphi f\rangle=A\,\chmass\,\langle f',\chR f\rangle$;
 that is, $\theta_\varphi^*\theta_\varphi=A\,\chmass\,\chR$ on $\mathcal A$, where $\chR\in\End(\mathcal A)$ is the operator of the Rallis series;
\item $\theta_\varphi$ is injective on $\mathcal A$;
\item $A\neq0$ depends only on the archimedean data and on $T$ (not on $S_0$, $\varphi_{S_0}$ or the twist); $\chR$ depends on the twist only
 through the components outside $S_0$ of the splitting characters, and is the limit of finite sums of elements of the spherical Hecke
 algebra away from $S_0$ (\cref{p6:ch:lem:hecke}).
\end{enumerate}
\end{theorem}

\emph{Source and changes.} In Weil's convergent range this is Rallis's inner product formula, proved by Rallis for the pairs
$(\mathrm O,\mathrm{Sp})$ and cusp forms \cite[Prop.~1.1, p.~149]{Rallis1984inj}, \cite[Ch.~3, p.~49]{Rallis1987} (where it is required that the
matrix coefficient of the Weil representation be integrable, i.e.\ the convergent range), and for unitary groups by J.-S.~Li
\cite{Li1992}. Here the pair is unitary, the source may be anisotropic, the data at the level places are sharp so
that the mass $\chmass$ is explicit, and injectivity is derived at a fixed level from the formula itself (injectivity of theta liftings is
the subject of Rallis \cite{Rallis1984inj}, whose injectivity argument was not read for \ThisDocument{}; the truncation of
\cref{p6:ch:lem:truncation} is this Part's).
The proof is \cref{p6:ch:prop:doubling} and the computation below.

\begin{proof}
(i) Apply \cref{p6:ch:prop:doubling} with $\varphi'=\varphi$. Decompose $G(\bbA)=G_\infty\times G(E^+_{S_0})\times G^{S_0}$; the coefficient
$\langle\varphi,\omega(g)\varphi\rangle$ factorises. By sharpness, $\langle\varphi_{S_0},\omega(g_{S_0})\varphi_{S_0}\rangle=\langle\varphi_{S_0},\varphi_{S_0}\rangle
\mathbf 1_{J_{S_0}}$, and $f$ is $J_{S_0}$-invariant, so integrating over $G(E^+_{S_0})$ gives the factor $\langle\varphi_{S_0},\varphi_{S_0}\rangle
\vol(J_{S_0})=\chmass$ (as $\vol(K_{S_0})=1$). By \cref{p6:ch:lem:arch} the integral over $G_\infty$ of the pairing gives $A_\infty$ (apply it to $f'$ and the form
$R(g_f)f$, $g_f=(g_{S_0},g^{S_0})$, which is of type $e_\lambda$). Over $G^{S_0}$ both factors are right $K^{S_0}$-invariant and $\vol(K^{S_0})=1$, so the
integral is the sum over $G^{S_0}/K^{S_0}$, i.e.\ the Rallis series; absolute convergence of the series follows from the integrability in
\cref{p6:ch:prop:doubling}. Since $\mathcal A$ is finite dimensional and the right side is sesquilinear in $(f',f)$, it defines $\chR$.

(ii) Let $f\in\mathcal A$ with $\theta_\varphi f=0$, and $f'\in\mathcal A$. For a finite set $B$ of places outside $S_0$ let $\varphi'_B$ be $\varphi$
with $\chvac_v$ replaced by $\varphi'_v$ of \cref{p6:ch:lem:truncation} for $v\in B$ ($n'\ge2n+1$). By \cref{p6:ch:prop:doubling} and the
computation in (i),
\[
0=\langle\theta_{\varphi'_B}f',\theta_\varphi f\rangle=A\,\chmass\int_{G_B'}\chmc(g)\langle f',R(g)f\rangle\,dg ,\qquad
G_B'=\{g\in G^{S_0}:g_v\in K_v\ (v\in B)\}.
\]
As $B$ increases to all places outside $S_0$, the integrand is dominated by the integrable function of (i), and $\mathbf 1_{G'_B}\to\mathbf
1_{K^{S_0}}$ pointwise; by dominated convergence $0=A\,\chmass\int_{K^{S_0}}\chmc(g)\langle f',R(g)f\rangle\,dg=A\,\chmass\langle f',f\rangle$
($\chmc=1$ and $R(g)f=f$ on $K^{S_0}$). With $f'=f$ and $A\,\chmass\neq0$ ($\chmass>0$ as $\varphi_{S_0}\neq0$) we get $f=0$.

(iii) The archimedean data, $T$ and the measure on $[H]$ do not depend on the twist; the twist has weight $0$ at infinity. The
statement on $\chR$ is \cref{p6:ch:def:series} and \cref{p6:ch:lem:hecke} below.
\end{proof}

\begin{remark}[the mass is not a power of $\Nm Q$]\label{p6:ch:rem:deltaQ}
The twist-dependent factor in \cref{p6:ch:thm:rallis} is the mass $\chmass$, which by \cref{p6:ch:lem:masses} has the local factor $q_w^{-nn'}/\chi_n(q_w)$ (inclusion datum) or $\chi_n(q_w)q_w^{-n^2}$
(block datum) at each $w\in Q$; neither is a power of $q_w$, and $\chi_n(q_w)$ need not be prime to $\ell$ when $\ell\nmid q_w$. These factors
are therefore not ``free''; they cancel exactly, together with the indices of the levels of the chain, in the factorisation
(\cref{p6:ch:lem:levels}). The formal proof has the same structure: the single lift carries $c_Q=\Nm Q^{rt}\prod_{w\in Q}\prod_{i=t+1}^{t+r}(1-q_w^{-i})$, the chain carries $c_Q^m$,
and they cancel.
\end{remark}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace explicit form for the source $U(1)$]\label{p6:ch:cor:U1}
Let $S=U(1)$ (the definite line), $T$ definite of rank $n'=2k\ge4$, and $\varphi$ as in \cref{p6:ch:thm:rallis} with $S_0$, mass $\chmass$.
Then for the bare lift of the constant function $1$,
\[
\|\theta_\varphi(1)\|^2=c_W\vol([H])\,\vol([U(1)])\,\chmass\int_{U(1)_\infty}\langle\varphi_\infty,\omega(x)\varphi_\infty\rangle\,dx\cdot\sum_{\gamma\in U(1)^{S_0}/K^{S_0}}\chmc(\gamma),
\]
the last sum converging absolutely.
\end{corollary}

\begin{proof}
\Cref{p6:ch:thm:rallis}(i) with $f=f'=1$ (forms of the trivial type, level $J$), using $\langle1,R(\gamma)1\rangle=\vol([U(1)])$ and
\cref{p6:ch:lem:arch} for $S=U(1)$; $U(1)$ is anisotropic and $n'>2$.
\end{proof}

This is the statement $\ref{p6:hv:thm:rallisexplicit}$ of \cref{p6:sec:heckevalues}, \emph{with the additional factors $\vol([U(1)])$}
(the Petersson norm of the constant $1$) \emph{and $c_W$} (\cref{p6:ch:lem:doublingmap}); both are non-zero constants independent of the twist. Since the left side is the Petersson
norm on $[H]$ (bare lift, Petersson product), the conversion to the norm of an algebraic form is \cref{p6:ch:eq:alg} below.

\subsection{The Rallis series as one Hecke operator; equal determinants (TC2.5)}\label{p6:ch:ss:transfer}

Let $\chT$ be the Hecke algebra away from $M$ of Part~III (Definition ``Hecke algebra away from $M$''): the span of the double coset
operators $[K^Mg K^M]$, $g\in G^M$, acting simultaneously on $\cA_\varsigma(\mathcal W)$ for all rank-$r$ spaces $\mathcal W$; all these spaces
share $G_f$, $K_0$ and $\Kpr$ (Part~III, \xlab{p3:sec:spaces}).

\begin{lemma}[\AnalysisTag{ANA}\enspace the series lies in $\chT$]\label{p6:ch:lem:hecke}
Let $S_0\supseteq\{$chosen places$\}$ and let $\chmc$ be the coefficients of a Rallis series for lifts from rank $r$ (\cref{p6:ch:def:series}).
For every rank-$r$ space $\mathcal W$ for whose signs $\varsigma$ has the large gap, the Rallis series defines an operator $\chR_{\mathcal W}$ on
$\cA_\varsigma(\mathcal W)$, and there is one $p\in\chT$ with $\chR_{\mathcal W}=p|_{\cA_\varsigma(\mathcal W)}$ simultaneously for $\mathcal W=Y_0$ and for
$\mathcal W=W_j$ (any fixed $j$), provided the series converges on both spaces. $p$ commutes with $\GG$ and preserves the good forms.
\end{lemma}

\begin{proof}
The representatives $\gamma$ of $G^{S_0}/K^{S_0}$ are trivial at the places of $S_0$, in particular at the chosen places, so $\gamma\in G^M$.
This is the first assertion of Part~III, \xlab{p3:cor:transferdet}(b) (its proof, before the final appeal to (a), does not use the transfer theorem), applied with $(\gamma_i)$ the representatives, $a_i=\chmc(\gamma_i)$ and
$a=a'=1$. Elements of $\chT$ commute with $\GG$ (which acts at the chosen places) and with $e_0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the first arrow of row $j-1$ and the $j$-th single lift have the same series]\label{p6:ch:lem:sameseries}
For $1\le j\le m$ and $\vartheta\in\Tm$, the Rallis series of the $j$-th single lift $u_{j,\vartheta^j}$ (source $W_j$, target $\cV_j$) and of the
first arrow of row $j-1$ of the triangle at $\vartheta$ (source $Y_0$ or $Y_0^-$, target of rank $r+t$; \cref{p6:ch:ss:realisation}) have the same
set $S_0=S\cup Q(\vartheta)$ and the same coefficients $\chmc$.
\end{lemma}

\begin{proof}
By \cref{p6:ch:def:series} $\chmc$ depends only on $(n,n')=(r,r+t)$, on $S_0$, and on the components outside $S_0$ of the splitting
characters. Both lifts have ranks $(r,r+t)$, level places $S\cup Q(\vartheta)$, and the character $\mu^0_j\vartheta^j$ (Part~III, \xlab{p3:sec:theta}: the $j$-th
lift of the chain has character $\nu_j=\mu^0_j\vartheta^j$; the $j$-th single lift has the same character by \cref{p6:def:singlelift}; in the chain the factor of row $i$ is the Rallis operator of the $(i+1)$-th single lift at the
twist $\vartheta^{i+1}$).
The archimedean splitting characters do not enter $\chmc$. The source of the first arrow of row $j-1$ is
$Y_0^{(j-1)}$, whose form is multiplied by $(-1)^{j-1}$; a priori negating the source conjugates the Weil representation. It does not change
$\chmc_v$ at $v\notin S_0$: $U(S^-)\times U(T)=U(S)\times U(T^-)$, and $L_T^-\otimes\cO_v\cong L_T\otimes\cO_v$ (both are unimodular of the same rank,
so both have orthonormal bases by Part~III, \xlab{p3:gf:lem:hermbasis}(iii), and the $\cO_{E,v}$-linear map taking one orthonormal basis to the other is an
isometry), by an isometry that intertwines the two local Weil representations with the same
splitting characters, fixes the vacuum and commutes with $U(S)(E^+_v)$; hence $\chmc_v^-=\chmc_v$ on $U(S)(E^+_v)$.
\emph{The characters.} For $g$ in the source group and $h=1$, Part~III's representation is $\Omega_{a,b}(g,1)=b(\det g)^{-1}\omega(\mathbf i(g,1))$
(\xlab{p3:def:weilrep}(b)): only the character $b$ on the determinant of the \emph{source} enters $\chmc_v(g)=\langle\chvac_v,\Omega(g,1)\chvac_v\rangle$.
For the $j$-th single lift $b=\chi_V=\mu^0_j\vartheta^j\upsilon_1^{(r+t)/2}$ (\cref{p6:def:singlelift}(a)). For the first arrow of row $j-1$, a lift
from rank $r$ to rank $r+t$ with the character $\nu_j=\mu^0_j\vartheta^j$ of the $j$-th lift of the chain, Part~III's rule \xlab{p3:def:weilrep}(c)
gives $b=\nu_j\upsilon_1^{\lfloor(r+t)/2\rfloor}=\mu^0_j\vartheta^j\upsilon_1^{(r+t)/2}$ ($r+t=6r$ is even). So the two $b$ coincide everywhere, in
particular at every $v\notin S_0$. The rest of $\Omega(g,1)$ at $v$, namely $\omega_v(\mathbf i(g,1))$ with Part~III's splitting through $\upsilon$
(\xlab{p3:def:weilrep}(a)), depends only on the local hermitian lattices of source and target, and these are unimodular of ranks $r$ and $r+t$
for both lifts, hence isometric at $v$ (as above). An isometry of the source lattices and one of the target lattices give an isomorphism of
the symplectic spaces $\Hom(S,T)_v$ preserving the lattice, which intertwines the two local Weil representations (same additive character, same
$\upsilon$), maps vacuum to vacuum and transports the source action. Hence $\chmc_v$ is the same function on $U(r)(E^+_v)\cong G(E^+_v)$
for both lifts, for every $v\notin S_0$.
\end{proof}

\begin{proof}[Proof of \cref{p6:thm:transfer}]
The trace statement and its consequences for all of $\chT$ are Part~III, \xlab{p3:thm:transfer} and its corollaries \xlab{p3:cor:transferdim} and
\xlab{p3:cor:transferdet}, proved there by a trace-formula comparison (Harris--Labesse \cite{HarrisLabesse2004}, with pseudo-coefficients; the formal proof's route via Green's cuspidal class functions \cite{Green1955} is described there, not proved;
the proof there has no open box (the formal proof's route, described in \xlab{p3:subsec:leanroute}, is not used) and rests on the cited items listed at the end of \xlab{p3:sec:transfer},
\xlab{p3:subsec:transferstatus}; \cref{p6:rem:inherits}(2)). The use below of the Rallis series is covered by Part~III, \xlab{p3:cor:transferdet}(b). In
particular $\dim\cG(W_j)=\dim e_0\cA_\varsigma(W_j)=D$. Let $\chR_j(\vartheta)$ be the Rallis series of the $j$-th single lift at $\vartheta$. It
converges absolutely on $\cA_\varsigma(W_j)$ (\cref{p6:ch:thm:rallis}(i)) and, by \cref{p6:ch:lem:sameseries}, it is also the series of the
first arrow of row $j-1$, which converges on $\cA_\varsigma(Y_0)$ (\cref{p6:ch:thm:rallis}(i) for that arrow). By \cref{p6:ch:lem:hecke} one $p_j\in\chT$
acts as $\chR_j(\vartheta)$ on both spaces; by Part~III, \xlab{p3:cor:transferdet}(a),
\[
\det\bigl(\chR_j(\vartheta)\bigm|V\bigr)=\det\bigl(\chR_j(\vartheta)\bigm|\cG(W_j)\bigr),
\]
and the characteristic polynomials agree.
\end{proof}

\subsection{The triangle lemma (TC2.4)}\label{p6:ch:ss:triangle}

\begin{definition}[triangle]\label{p6:ch:def:triangle}
Let $m\ge1$. A \emph{triangle of size $m$} consists of a complex inner product space $\chX$, for each $\xi$ in a parameter set (here $\Tm$)
complex inner product spaces $\chF(i,n)$ ($i+n\le m$; independent of $\xi$), linear maps
$a_\xi(i,n)\colon\chF(i,n)\to\chF(i,n+1)$ and $d_\xi(i,n)\colon\chF(i,n+1)\to\chF(i+1,n)$ ($i+n<m$), weights $w_n(\xi)>0$ ($0\le n\le m$), and
isometries $j_i\colon\chX\to\chF(i,0)$, such that (we drop $\xi$ from the notation):
\begin{enumerate}[label=(Tr\arabic*)]
\item (\emph{square law}) for $i+n+1<m$ there is $\gamma_{i,n}\in\C$ with
 $w_n\,a(i+1,n)\,d(i,n)=\gamma_{i,n}\,w_{n+2}\,d(i,n+1)\,a(i,n+1)$ on $\chF(i,n+1)$;
\item (\emph{adjoint law}) for $i+n+1<m$ there is $k_{i,n}\in\C$ such that for every $z\in\chF(i,n+2)$ there is $x\in\chF(i,n+1)$ with
 $\langle a(i,n+1)y,z\rangle=\langle y,x\rangle$ for all $y\in\chF(i,n+1)$ and $\langle d(i,n)x,y'\rangle=k_{i,n}\langle d(i,n+1)z,a(i+1,n)y'\rangle$
 for all $y'\in\chF(i+1,n)$;
\item (\emph{length one}) for $i<m$: $\langle z,a(i,0)j_iy\rangle=\langle d(i,0)z,j_{i+1}y\rangle$ for $y\in\chX$, $z\in\chF(i,1)$; and
 $d(i,0)a(i,0)j_i(\chX)\subset j_{i+1}(\chX)$, with $d(i,0)a(i,0)j_iy=0$ only for $y=0$.
\end{enumerate}
The \emph{weighted chain} of row $i$ is $C^{(i)}_n=w_{n-1}a(i,n-1)\circ\dots\circ w_0a(i,0)\colon\chF(i,0)\to\chF(i,n)$ ($C^{(i)}_0=1$).
\end{definition}

In the application (\cref{p6:ch:ss:realisation}) row $0$ is the chain of Part~III, $\chX=\cA_\varsigma(Y_0)$, $\gamma_{i,n}=\kappa_{i,n}/c_{i,n}$ with
$\kappa_{i,n}$ independent of $\xi$ and $c_{i,n}$ costing one square, and $k_{i,n}$ of modulus $C\Nm Q^e$.

\begin{lemma}[\NumberTag{LIN}\enspace triangle lemma; precise form of \cref{p6:lem:triangle}]\label{p6:ch:lem:triangle}
Let a triangle of size $m$ be given.
\begin{enumerate}[label=(\alph*)]
\item For $i+n\le m$ the chain $C^{(i)}_n$ is injective on $j_i(\chX)$. (Only (Tr1) and (Tr3) are used, and no condition on the $\gamma_{i,n}$.)
\item Let $U$ be a vector space, $s\colon U\to\chX$ linear, and $S_i\in\End(U)$ ($i<m$) with
 $w_0\langle a(i,0)j_ix,a(i,0)j_is(y)\rangle=\langle x,s(S_iy)\rangle$ for $x\in\chX$, $y\in U$. Suppose $s(U)\neq0$. Then for $i+n=m$ all
 $\gamma_{i',n'}$ and $k_{i',n'}$ with $i\le i'$, $i'+n'+1<m$ are non-zero, and for $x\in\chX$, $y\in U$
 \[
 \langle C^{(i)}_nj_ix,\,C^{(i)}_nj_is(y)\rangle=\kappa\,\frac{w_0w_1^{\,n}}{w_n}\,\langle x,s(S_iS_{i+1}\cdots S_{m-1}y)\rangle,\qquad
 \kappa=\prod_{i\le i'<m}\ \prod_{0\le n'<m-i'-1}\frac{k_{i',n'}}{\overline{\gamma_{i',n'}}} .
 \]
 The product has $n(n-1)/2$ factors.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Two laws along a row.} Fix $i$ and write $C_n=C^{(i)}_n$, $C'_n=C^{(i+1)}_n$, $\Gamma_n=\prod_{n'<n}\gamma_{i,n'}$, $K_n=\prod_{n'<n}k_{i,n'}$.
We show by induction on $n$, for $i+n<m$:
\begin{align}
w_0w_1\,C'_n\bigl(d(i,0)a(i,0)y\bigr)&=\Gamma_n\,w_{n+1}\,d(i,n)\,C_{n+1}y\qquad(y\in\chF(i,0)),\label{p6:ch:eq:chaincomm}\\
\langle z,a(i,n)C_nj_iy\rangle&=K_n\,\langle d(i,n)z,C'_nj_{i+1}y\rangle\qquad(y\in\chX,\ z\in\chF(i,n+1)).\label{p6:ch:eq:chainadj}
\end{align}
For $n=0$: \eqref{p6:ch:eq:chaincomm} reads $w_0w_1d(i,0)a(i,0)y=w_1d(i,0)(w_0a(i,0)y)$, and \eqref{p6:ch:eq:chainadj} is (Tr3). For the step
$n\to n+1$ ($i+n+1<m$): by \eqref{p6:ch:eq:chaincomm} and (Tr1) at $(i,n)$,
\begin{align*}
w_0w_1C'_{n+1}(d a y)&=w_na(i+1,n)\bigl(w_0w_1C'_n(day)\bigr)=\Gamma_nw_{n+1}\,w_na(i+1,n)d(i,n)C_{n+1}y\\
&=\Gamma_n\gamma_{i,n}w_{n+2}\,d(i,n+1)\bigl(w_{n+1}a(i,n+1)C_{n+1}y\bigr),
\end{align*}
which is \eqref{p6:ch:eq:chaincomm} at $n+1$. For \eqref{p6:ch:eq:chainadj} at $n+1$, let $z\in\chF(i,n+2)$ and $x$ as in (Tr2) at $(i,n)$. Then
\begin{align*}
\langle z,a(i,n+1)C_{n+1}j_iy\rangle&=w_n\langle x,a(i,n)C_nj_iy\rangle=w_nK_n\langle d(i,n)x,C'_nj_{i+1}y\rangle\\
&=K_nk_{i,n}\langle d(i,n+1)z,w_na(i+1,n)C'_nj_{i+1}y\rangle ,
\end{align*}
using $\langle z,a(i,n+1)v\rangle=\overline{\langle a(i,n+1)v,z\rangle}=\langle x,v\rangle$, then \eqref{p6:ch:eq:chainadj}, then (Tr2); the last vector
is $C'_{n+1}j_{i+1}y$.

(a) Induction on $n$, for all $i$ with $i+n\le m$. For $n=0$, $j_i$ is an isometry. Let $i+n+1\le m$ and $C^{(i)}_{n+1}j_iy=0$. By (Tr3),
$d(i,0)a(i,0)j_iy=j_{i+1}y'$ for some $y'\in\chX$, and by \eqref{p6:ch:eq:chaincomm} $w_0w_1C^{(i+1)}_n j_{i+1}y'=\Gamma_nw_{n+1}d(i,n)0=0$; by
induction ($(i+1)+n\le m$) $y'=0$, so $d(i,0)a(i,0)j_iy=0$ and $y=0$ by (Tr3).

(b) Induction on $n$ ($i=m-n$). For $n=0$, $i=m$: both sides are $\langle x,s(y)\rangle$ ($\kappa=1$, empty product of $S$). Let $i+n+1=m$ and assume
the claim for row $i+1$ and length $n$. First, $\Gamma_n\neq0$: otherwise \eqref{p6:ch:eq:chaincomm} gives $C'_n(d(i,0)a(i,0)j_iy)=0$ for all $y$, hence
by (a) and (Tr3) $y=0$ for all $y\in\chX$, contradicting $\chX\supseteq s(U)\neq0$. So all $\gamma_{i,n'}$, $n'<n$, are non-zero. Let $x\in\chX$ and $x'\in\chX$ with
$j_{i+1}x'=d(i,0)a(i,0)j_ix$. By \eqref{p6:ch:eq:chaincomm}, $d(i,n)C_{n+1}j_ix=(w_0w_1/(\Gamma_nw_{n+1}))C'_nj_{i+1}x'$. With $Y=s(y)$,
\begin{align*}
\langle C_{n+1}j_ix,C_{n+1}j_iY\rangle&=w_n\langle C_{n+1}j_ix,a(i,n)C_nj_iY\rangle=w_nK_n\langle d(i,n)C_{n+1}j_ix,C'_nj_{i+1}Y\rangle\\
&=\frac{K_n}{\overline{\Gamma_n}}\,\frac{w_0w_1w_n}{w_{n+1}}\,\langle C'_nj_{i+1}x',C'_nj_{i+1}Y\rangle
=\frac{K_n}{\overline{\Gamma_n}}\,\frac{w_0w_1w_n}{w_{n+1}}\,\kappa'\,\frac{w_0w_1^{\,n}}{w_n}\,\langle x',s(T'y)\rangle,
\end{align*}
with $T'=S_{i+1}\cdots S_{m-1}$ and $\kappa'$ the constant for row $i+1$ (induction). By (Tr3) and the hypothesis on $S_i$,
\begin{align*}
w_0\langle x',s(T'y)\rangle&=w_0\langle j_{i+1}x',j_{i+1}s(T'y)\rangle=w_0\langle d(i,0)a(i,0)j_ix,j_{i+1}s(T'y)\rangle\\
&=w_0\langle a(i,0)j_ix,a(i,0)j_is(T'y)\rangle=\langle x,s(S_iT'y)\rangle .
\end{align*}
Hence the claim with $\kappa=\kappa'K_n/\overline{\Gamma_n}$. If $K_n=0$, then $\kappa=0$ and the left side vanishes; with $x=s(y)$ this gives
$C_{n+1}j_is(y)=0$ for all $y$, so $s(U)=0$ by (a), a contradiction. (In our application $s$ is the inclusion of $V$, and $V\ne0$ since $D\ge1$
after \cref{p6:prop:Dzero}.) The number of factors: row $i'$ contributes $m-i'-1$, and
$\sum_{i'=i}^{m-1}(m-i'-1)=n(n-1)/2$.
\end{proof}

\begin{corollary}[\NumberTag{LIN}\,\NumberTag{AUT}]\label{p6:ch:cor:trianglecost}
If, in addition, $\gamma_{i,n}=\kappa_{i,n}/c_{i,n}$ with $\kappa_{i,n}\in\C$ independent of $\xi$ and $c_{i,n}\colon\Tm\to\C^\times$ costing one square, and
$|k_{i,n}(\xi)|^2=C_{i,n}\Nm Q(\xi)^{e_{i,n}}$, then (for $s(U)\neq0$) the constant $\kappa$ of \cref{p6:ch:lem:triangle}(b) is
non-zero for all $\xi$ and costs $n(n-1)/2\le n^2$ squares (for $n=m$: $m(m-1)/2\le m^2$).
\end{corollary}

\begin{proof}
$|\kappa|=\prod|k_{i',n'}|\,|c_{i',n'}|/|\kappa_{i',n'}|$. Each $|c_{i',n'}|$ costs one square, each $|k_{i',n'}|$ zero
(\cref{p6:ch:lem:costs}(b); non-vanishing of $C_{i',n'}$ and of $\kappa_{i',n'}$ was shown in the lemma), constants cost nothing; add
(\cref{p6:ch:lem:costs}(a)).
\end{proof}

\subsection{The triangle of lifts}\label{p6:ch:ss:realisation}

\paragraph{Nodes.} The triangle has nodes $(i,n)$, $i+n\le m$. The node $(i,n)$ is attached to the interval $[i+1,i+n]$ of indices of lifts:
its space $\mathcal Y_{i,n}$ is a hermitian space of rank $r+nt$ consisting of the ``stem'' (rank $r$) and the blocks $i+1,\dots,i+n$ (rank $t$
each). Row $0$ is the chain: $\mathcal Y_{0,n}=Y_n$.
The nodes $(i,0)$ carry $\mathcal Y_{i,0}$, with $\mathcal Y_{0,0}=Y_0$ and $\mathcal Y_{i+1,0}=(\mathcal Y_{i,0})^-$ the negated space of Part~III's proof of
\xlab{p3:lem:doubling}(a) (form $-J$, finite frame multiplied by $\nu_0$); $U(\mathcal Y_{i,0})=U(Y_0)$, and forms of type $e_\varsigma$ on $\mathcal Y_{i,0}$ are the
same functions as on $Y_0$. Signs and parameters of all nodes: \eqref{p6:gf:ch:eq:nodes} (\cref{p6:ch:rem:VI50}(1)). Let $\chF(i,n)$ be the space of forms (of all levels) of the doubled parameter of the node on
$\mathcal Y_{i,n}$, with the Petersson product, $\chX=\cA_\varsigma(Y_0)$ (level $\Kpr$), and $j_i\colon\chX\to\chF(i,0)$ the identity of functions.

\paragraph{Arrows and weights.} For an $m$-fold twist $\xi$, let $\mathfrak m=\mathfrak m_\xi=\pi_M\prod_{w\in Q(\xi)}w$ and
$S_0=S\cup Q(\xi)$. The lift $a_\xi(i,n)\colon\chF(i,n)\to\chF(i,n+1)$ is the bare lift (``adds the block $i+n+1$'') with the character of the
$(i+n+1)$-th lift of the chain at $\xi$, the archimedean datum of Part~III (joint harmonic times Gaussian), the inclusion datum modulo $\mathfrak m$
at $S_0$ (\cref{p6:ch:lem:masses}(a)) and the vacuum elsewhere. The weight is $w_n(\xi)=[K_0:K(\mathfrak m)]$ in rank $r+nt$, i.e.
\[
w_n(\xi)=\prod_{w\in S\cup Q(\xi)}\chi_{r+nt}(q_w).
\]
By Part~III, \xlab{p3:sec:theta}, the $(n+1)$-th lift of the chain is $\ell_{n+1}=w_n\,a(0,n)$ (Part~III's normalising factor $[K_0:K_{Y_n}(\xi)]$ is $w_n$, since
$K_{Y_n}(\xi)$ is the principal congruence subgroup at the level places, which are split). Hence the weighted chain of row $0$ is
\[
C^{(0)}_m=\ell_m\circ\dots\circ\ell_1,\qquad\text{and}\qquad \Theta_\xi=(C^{(0)}_m)^\flat\ \text{ on }V,
\]
where $\flat$ is the passage to algebraic forms of Part~III, Lemma (Type-$e_\lambda$ forms on a definite group).

\paragraph{Descents.} $d_\xi(i,0)$ is the adjoint of $a_\xi(i,0)$, read on $Y_0^{(i+1)}$: for $z\in\chF(i,1)$,
$d(i,0)z(g)=\int_{[\mathcal Y_{i,1}]}z(h)\overline{\theta(g,h;\varphi)}\,dh$, a theta lift from $\mathcal Y_{i,1}$ to $Y_0^{(i+1)}$ by the reversal of theta
kernels (Part~III, \xlab{p3:lem:adjoint}).
For $n\ge1$, $d_\xi(i,n)$ is the theta lift along the
``left pair'' $(\mathcal Y_{i+1,n},\mathcal Y_{i,n+1})$ that removes the block $i+1$, with the finite datum obtained from that of $d(i,0)$ by the
``next datum'' recursion of \cref{p6:sec:exchange}, \cref{p6:ex:cor:forms}(ii). (Characters, archimedean data and the first datum are fixed in \cref{p6:gf:ch:def:descents}.)

\begin{proposition}[\NumberTag{ALG}\,\AnalysisTag{REP}\enspace the laws of the triangle]\label{p6:ch:prop:laws}
For every $\xi\in\Tm$ these data form a triangle of size $m$ (\cref{p6:ch:def:triangle}), and:
\begin{enumerate}[label=(\roman*)]
\item (Tr3) holds, and $d(i,0)a(i,0)j_i=j_{i+1}\circ(A_i\,\chmass_{\mathrm{incl}}(\xi)\,\chR_{i+1}(\xi^{i+1}))$ on $\chX$, where $A_i\ne0$ is independent of
 $\xi$, $\chmass_{\mathrm{incl}}(\xi)=\prod_{w\in S_0}q_w^{-r(r+t)}/\chi_r(q_w)$, and $\chR_{i+1}(\xi^{i+1})$ is the Rallis series of
 \cref{p6:ch:lem:sameseries} acting on $\chX$;
\item (Tr1) holds with $\gamma_{i,n}=\kappa_{i,n}/c_{i,n}(\xi)$, $\kappa_{i,n}\in\C$ independent of $\xi$ and
 $|c_{i,n}(\xi)|^2=C_{i,n}\Nm Q(\xi)^{e_{i,n}}\Lprod_{S\cup Q(\xi)}\bigl((\nu_{i,n}\xi^{n+1})^{-1},t\bigr)$, with $\nu_{i,n}$ the character of a ramified
 pair $(\nu_{i,n},t)$ (the quotient $\mu^0_{i+n+2}/\mu^0_{i+1}$ of the untwisted parts of the characters of the lifts $i+n+2$ and $i+1$; the quotient of
 the lift characters themselves is $\nu_{i,n}\xi^{n+1}$); in particular $c_{i,n}$ costs one square;
\item (Tr2) holds with $|k_{i,n}(\xi)|^2=C'_{i,n}\Nm Q(\xi)^{e'_{i,n}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The first identity of (Tr3) is the definition of $d(i,0)$ as the adjoint (on $\chX\subset\chF(i,0)$, with $j_{i+1}$ the identity of functions).
For the second, apply \cref{p6:ch:thm:rallis} to $a(i,0)$: source $\mathcal Y_{i,0}$ of rank $r$, target $\mathcal Y_{i,1}$ of rank $r+t>2r$; $f\in\chX$ is a
cusp form of type $e_\varsigma$ (Part~III), invariant under $J=K(\mathfrak m)$-level at $S_0$ (it has level $\Kpr\supset$ that); the datum is
sharp with mass $\chmass_{\mathrm{incl}}$ by \cref{p6:ch:lem:masses}(a) (the characters of the lift are tame at $S_0$). Hence
$\langle a(i,0)x',a(i,0)x\rangle=A_i\chmass_{\mathrm{incl}}\langle x',\chR x\rangle$ for $x,x'$ in the space $\mathcal A$ of forms of type $e_\varsigma$ and level
$J$. Next, $a(i,0)^*a(i,0)$ preserves $\chX$: for $k\in\Kpr$ let $k'\in K_0(\mathcal Y_{i,1})$ be $\mathrm{diag}(k,1)$ at the places of $Q$ and $1$ elsewhere
in $S_0$ (at the chosen places $k\equiv1$); the inclusion datum is fixed by $(k,k')$ up to a character value of modulus $1$, so
$a(R(k)x)=\eta(k)R(k')a(x)$, $|\eta|=1$, and $a^*a$ commutes with $R(k)$. Since $\chR$ also preserves $\chX$ (\cref{p6:ch:lem:hecke}),
$a^*a=A_i\chmass_{\mathrm{incl}}\chR$ on $\chX$; injectivity of $a(i,0)$ (\cref{p6:ch:thm:rallis}(ii)) gives the last clause of (Tr3), since
$a^*ax=0$ implies $\|ax\|^2=0$. That $\chR$ is $\chR_{i+1}(\xi^{i+1})$ is \cref{p6:ch:lem:sameseries}. $A_i$ is the constant of
\cref{p6:ch:thm:rallis}(iii), independent of $\xi$.

(ii), (iii): proved in \cref{p6:gf:ch:ss:realise} below, with the descents fixed in \cref{p6:gf:ch:def:descents}; (ii) rests on \cref{p6:gf:ch:lem:transport} (proved, Part~VI), (iii) in addition on \cref{p6:gf:ch:lem:reversal} (proved, Part~VI). The direction of (Tr1) is
load-bearing; see \cref{p6:ch:rem:direction}.
\end{proof}
\providecommand{\chF}{\mathcal F}
\providecommand{\chX}{\mathfrak X}
\providecommand{\exGL}{\mathrm{GL}}
\providecommand{\exPi}{\Pi}
\providecommand{\exq}{q}

\subsubsection*{Realisation of the square law and of the adjoint law (proof of \cref{p6:ch:prop:laws}(ii), (iii))}\label{p6:gf:ch:ss:realise}

\emph{Idea.} Every square of the triangle is a square of \cref{p6:ex:thm:onesquare}: two lifts of the chain type and two descents along
``left pairs''. Once the descents are fixed as transposed theta lifts (with an edge polynomial and finite data obtained from the first
datum by the next-datum recursion), (Tr1) is the operator form \cref{p6:ex:cor:operator} summed over the finite datum; the work is to check
the hypotheses of \cref{p6:ex:thm:onesquare} (ranks, signs, weights, characters, tameness, edges) and to see that the first descent, defined
as an adjoint, is of that form. (Tr2) is obtained, as in the formal proof, by writing the adjoint of a descent as an ascent along the reversed
pair and applying the square law to the reversed square in its Fourier form; this needs two inputs on theta kernels, (R1) and (R2) of \cref{p6:gf:ch:lem:reversal}, proved below (Part~VI).

Throughout, $\xi\in\Tm$, $Q=Q(\xi)$, $S$ the chosen places, $\mathfrak m=\mathfrak m_\xi=\pi_M\prod_{w\in Q}w$, $S_0=S\cup Q$ (the places of
$\mathfrak m$; no two are conjugate, $Q\cap\bar Q=\emptyset$ and $(\Nm Q,M)=1$ by \cref{p6:def:twist}), and $R=R_{\mathfrak m}=\cO_E/\mathfrak m=\prod_{w\in S_0}\mathbb F_w$. We write
$h=r^8$, $\kappa_j=\kappa+(2j+1)h$ (Part~III, \xlab{p3:lem:mu0}), $a(q)=\max(q+1-k,0)$ for a stem coordinate $q$ ($0\le q<r$; so $a(q)=\ell-1$ for a
large coordinate with $\ell=q+2-k$, and $a(q)=0$ for a small one), and $[t]=(\frac{t-1}2,\frac{t-3}2,\dots,\frac{1-t}2)$. Recall $r$ and $t=5r$ are odd
(Part~III, proof of \xlab{p3:lem:gapcheckY}).

\paragraph{Node data.} The node $(i,n)$ ($i+n\le m$) carries the space $\mathcal Y_{i,n}$ of rank $N_n=r+nt$ with frame indices: the $r$ stem
coordinates, then the blocks $i+1,\dots,i+n$ of $t$ coordinates each. Its signs and its Harish-Chandra parameter $\lambda_{i,n}$ (at every $\tau\in\Phi$) are
those of \cref{p6:ch:rem:VI50}(1):
\begin{equation}\label{p6:gf:ch:eq:nodes}
    \begin{aligned}
&\varepsilon_{i,n}(q)=(-1)^{\,i+a(q)+\min((a(q)-i)_+,\,n)},\quad \lambda_{i,n}(q)=\varsigma(q)-\tfrac12[n\text{ odd}];\\
&\text{block }i+l:\ \text{sign }+,\ \text{entries }-\kappa_{i+l}-\tfrac12[n\text{ odd}]+[t].
    \end{aligned}
\end{equation}
For $i=0$ these are the signs and parameters of $Y_n$ (Part~III, \xlab{p3:rem:signsbyindex}, \xlab{p3:lem:chainparams}: $\tilde\varsigma_{Y_n}=\varsigma\sqcup
\bigsqcup_{l\le n}(-\kappa_l+[t])$, lowered by $\frac12$ for odd $n$), and $\mathcal Y_{0,n}=Y_n$. For $n=0$ the signs are $(-1)^i$ times those of
$Y_0$; we put $\mathcal Y_{0,0}=Y_0$ and $\mathcal Y_{i+1,0}=(\mathcal Y_{i,0})^-$, the negated space of Part~III's proof of \xlab{p3:lem:doubling}(a)
(form $-J$, finite frame multiplied by the fixed unit $\nu_0$ with $\nu_0\bar\nu_0=-1$; it has the same group, lattice, $\Gamma$ and $K_0$). All other
nodes are the standard diagonal spaces with the signs \eqref{p6:gf:ch:eq:nodes}. $\chF(i,n)$ is the space of forms (of all levels) of type
$e_{\lambda_{i,n}}$ on $\mathcal Y_{i,n}$ with the Petersson product, a complex inner product space independent of $\xi$; for $n=0$ it is the
space of forms of type $e_\varsigma$ on $Y_0$ (Part~III, \xlab{p3:eq:Lambda}: the type kernel depends on the signs only through the products
$\varepsilon_i\varepsilon_j$). Every entry of $\lambda_{i,n}$ lies in $\frac{N_n-1}2+\Z$ and the entries are distinct, as for $Y_n$ (the
blocks are those of $Y_n$ with the centres $\kappa_l$ replaced by $\kappa_{i+l}$; the argument of \xlab{p3:lem:gapcheckY} applies verbatim).

\emph{Gap.} If two entries of $\lambda_{i,n}$ have opposite signs, either both are stem entries, one of them large with $a(q)\ge1$ (the stem
entries with $a(q)=0$, small or large, all have the sign $(-1)^i$), and they differ by at least $2h$ (\xlab{p3:lem:gapcheckY}); or one is a stem
entry $\varsigma(q)$ and one lies in a block $-\kappa_{i+l}+[t]$, and they differ by at least $|\varsigma(q)+\kappa_{i+l}|-\frac{t-1}2\ge h-\frac t2$,
because $\varsigma(q)+\kappa_j\ge3h-\frac k2$ for small $q$ and $\varsigma(q)+\kappa_j=(2(j-\ell)+1)h$ for large $q$ (\cref{p6:ch:rem:VI50}, (ii)). The
same holds for $-\lambda_{i,n}$. Since $N_n\le n_m=r+mt$ and, by \xlab{p3:lem:gapcheckY}, $500N^3+10N^5+r^8\le2r^8$ for $N\le2n_m$, we get
\begin{equation}\label{p6:gf:ch:eq:gap}
500(N+N')^3+NN'\le h-\tfrac t2\qquad(N,N'\le n_m),
\end{equation}
so $\pm\lambda_{i,n}$ has gap at least $500(N+N')^3+NN'$ for its signs whenever $N,N'\le n_m$.

\paragraph{Characters.} Put $\nu_j=\mu^0_j\xi^j$, of weight $-\kappa_j$ and tame part $\omega^j\psi_\xi^j$ (Part~III, \xlab{p3:lem:mu0}; $\xi$ has weight $0$).
For a row $i$ and an integer $p\ge0$ let
\[
\mathsf a_{j}(p)=\nu_{j}\,\upsilon^{\lfloor p/2\rfloor},\qquad \mathsf b_i(p)=\nu_{i+1}^{-1}\,\upsilon^{\lceil p/2\rceil}=\mathsf a_{i+1}(p)^{-1}\upsilon^{p},
\]
($\upsilon$ restricted to $U(1)(\bbA)$, of weight $1$ and trivial tame part, \xlab{p3:lem:upsilon}(b)). As in \cref{p6:ex:thm:onesquare}, a pair $(S,T)$
``carries the family $\mathsf c$'' if its Weil representation is $\Omega_{a,b}$ (\xlab{p3:def:weilrep}(b)) with $a=\mathsf c(\rk S)$ on $\det$ of $U(T)$
and $b=\mathsf c(\rk T)$ on $\det$ of $U(S)$. The lift $a(i,n)$ (\cref{p6:ch:ss:realisation}) is the bare lift for the pair $(\mathcal Y_{i,n},\mathcal Y_{i,n+1})$
carrying $\mathsf a_{i+n+1}$ (this is Part~III's rule \xlab{p3:def:weilrep}(c) for $\nu=\nu_{i+n+1}$), with the joint harmonic $P^{\mathrm a}_{i,n}$ at
the infinite places, the point datum $\mathbf 1_{\iota}$ modulo $\mathfrak m$ at $S_0$ ($\iota=\binom{1}{0}$ the inclusion; in the notation of
\cref{p6:ex:ss:setting} the datum is $\mathrm{mod}_{\mathfrak m}(\delta_\iota,P^{\mathrm a}_{i,n})$) and the vacuum elsewhere. The \emph{left pair} at
$(i,n)$ is $(\mathcal Y_{i+1,n},\mathcal Y_{i,n+1})$ (it adds the block $i+1$), and it carries $\mathsf b_i$.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace parameter correspondence along lifts and left pairs]\label{p6:gf:ch:lem:params}
Let $i+n<m$ and $\tau\in\Phi$.
\begin{enumerate}[label=(\alph*)]
\item For the pair $(\mathcal Y_{i,n},\mathcal Y_{i,n+1})$ with the characters $\mathsf a_{i+n+1}$ and the parameters $(\lambda_{i,n},\lambda_{i,n+1})$, the
 hypotheses (M1)--(M3) of Part~III's \xlab{p3:lem:localthetagen} hold, and the gap of \xlab{p3:prop:thetagen}.
\item For the left pair $(\mathcal Y_{i+1,n},\mathcal Y_{i,n+1})$ with the characters $\mathsf b_i$ and the parameters $(-\lambda_{i+1,n},-\lambda_{i,n+1})$, the
 same holds.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $N=N_n$, $N'=N_{n+1}=N+t$; as $r$, $t$ are odd, $[N\text{ odd}]=[n\text{ even}]$ and $[N'\text{ odd}]=[n\text{ odd}]$. (M1) is \eqref{p6:gf:ch:eq:gap}.

(a) Let $j=i+n+1$. The weights are $\mathrm w_a=\lfloor N/2\rfloor-\kappa_j$, $\mathrm w_b=\lfloor N'/2\rfloor-\kappa_j$, so (the one-character case of
\xlab{p3:lem:localthetagen}) $\xi=\lambda_{i,n}+\kappa_j+\frac12[n\text{ odd}]$ and $\xi'=\lambda_{i,n+1}+\kappa_j+\frac12[n\text{ even}]$. On a stem
coordinate both are $\varsigma(q)+\kappa_j$; on the block $i+l$ ($l\le n$) both are $\kappa_j-\kappa_{i+l}+[t]$; on the new block $i+n+1=j$, $\xi'$ is
$[t]$. This is (M2). (M3): on a block, $\xi\ge2h-\frac t2>0$ and both signs are $+$. On a stem coordinate, $\xi_q=\varsigma(q)+\kappa_j$ is $\ge3h-\frac k2$ for small
$q$ and $(2(j-\ell)+1)h$ for large $q$; so $\xi_q\neq0$, and $\xi_q>0$ iff $a(q)\le j-1=i+n$. By \eqref{p6:gf:ch:eq:nodes},
$\varepsilon_{i,n}(q)\varepsilon_{i,n+1}(q)=(-1)^{\min(d_+,n+1)-\min(d_+,n)}$ with $d=a(q)-i$, which is $-1$ iff $d\ge n+1$, i.e.\ iff $a(q)\ge j$. So
$\varepsilon'\varepsilon$ is the sign of $\xi_q$.

(b) The weights are $\mathrm w_a=\kappa_{i+1}+\lceil N/2\rceil$ (character $\mathsf b_i(N)$ on $\det$ of $U(\mathcal Y_{i,n+1})$) and $\mathrm w_b=\kappa_{i+1}+
\lceil N'/2\rceil$, so $\xi=-\lambda_{i+1,n}-\kappa_{i+1}-\frac12[n\text{ odd}]$ and $\xi'=-\lambda_{i,n+1}-\kappa_{i+1}-\frac12[n\text{ even}]$. Stem:
both are $-(\varsigma(q)+\kappa_{i+1})$. The block $i+1+l$ of $\mathcal Y_{i+1,n}$ ($1\le l\le n$) gives $\kappa_{i+1+l}-\kappa_{i+1}+[t]=2lh+[t]$ (as $-[t]=[t]$);
the block $i+l'$ of $\mathcal Y_{i,n+1}$ ($1\le l'\le n+1$) gives $2(l'-1)h+[t]$: for $l'\ge2$ these are the blocks $l=l'-1$ of the source, and $l'=1$ gives the new
$[t]$. This is (M2). (M3): block entries are $\ge2h-\frac t2>0$ with signs $+$, $+$. On the stem, $\xi_q=-(\varsigma(q)+\kappa_{i+1})\ne0$, and $\xi_q<0$ iff
$a(q)\le i$, i.e.\ $d=a(q)-i\le0$. By \eqref{p6:gf:ch:eq:nodes}, $\varepsilon_{i+1,n}(q)\varepsilon_{i,n+1}(q)=(-1)^{1+\min((d-1)_+,n)+\min(d_+,n+1)}$; for $d\le0$
this is $-1$, and for $d\ge1$ the exponent is $1+(2d-1)$ if $d\le n+1$ and $1+2n+1$ if $d\ge n+2$, even in both cases. So $\varepsilon'\varepsilon$ is the sign of
$\xi_q$.

The gap of \xlab{p3:prop:thetagen} ($500\max(N,N')^3+NN'$) is \eqref{p6:gf:ch:eq:gap}; the ranks are $\le n_m\le2n_m$.
\end{proof}

For $i=0$, (a) is Part~III's \xlab{p3:gf:chainM}.
By
\cref{p6:ex:ss:square} (``Types, edges''), the joint harmonics are therefore edges in the sense (E1)--(E3): $P^{\mathrm a}_{i,n}$ from
$e_{\lambda_{i,n}}$ to $e_{\lambda_{i,n+1}}$ for $(\mathcal Y_{i,n},\mathcal Y_{i,n+1})$ with $\mathsf a_{i+n+1}$, and a joint harmonic $P^{\mathrm d}_{i,n}$
for the parameters of (b) from $\overline{e_{\lambda_{i+1,n}}}=e_{-\lambda_{i+1,n}}$ to $\overline{e_{\lambda_{i,n+1}}}$ for the left pair with $\mathsf b_i$
(Part~III, \xlab{p3:prop:dsanalytic}(e)). The polynomials depend only on $(i,n)$, not on $\xi$. (Their edge property inherits what that paragraph
inherits: \xlab{p3:lem:localthetagen}(i)--(iv), proved there with no open box; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2).)

\paragraph{The descents.} For a function $\Psi$ on $M_{N_{n+1}\times N_n}(R)$ (rows indexed by $\mathcal Y_{i,n+1}$, columns by $\mathcal Y_{i+1,n}$) let
$\theta^\vee_{i,n}[\Psi]\colon\chF(i,n+1)\to\chF(i+1,n)$ be the transposed lift (\cref{p6:ex:ss:setting}: the kernel integrated over $[U(\mathcal Y_{i,n+1})]$)
for the left pair at $(i,n)$, with the datum $\mathrm{mod}_{\mathfrak m}(\Psi,P^{\mathrm d}_{i,n})$; it maps $\chF(i,n+1)$ into $\chF(i+1,n)$ by (E3). It is linear
in $\Psi$: $\theta^\vee_{i,n}[\Psi]=\sum_y\Psi(y)\,\theta^\vee_{i,n}[\delta_y]$. For $\Psi$ as above let $\Psi^+$ be its next datum (\cref{p6:ex:cor:forms}(ii), with
$N$ the index set of $\mathcal Y_{i,n+1}$, $A$ that of $\mathcal Y_{i+1,n}$, $B$ the block $i+n+2$), a function on $M_{N_{n+2}\times N_{n+1}}(R)$.

\begin{lemma}[\NumberTag{AUT}\enspace the first descent]\label{p6:gf:ch:lem:firstdescent}
For $i<m$ there are a function $\Psi_{0}=\Psi_{0,i,\xi}$ on $M_{N_1\times N_0}(R)$ and $\lambda_i\in\C$ independent of $\xi$ such that
$a(i,0)^*=\lambda_i\,\theta^\vee_{i,0}[\Psi_0]$ on $\chF(i,1)$, $a(i,0)^*$ being the adjoint for the Petersson products: $\langle z,a(i,0)y\rangle=
\langle a(i,0)^*z,y\rangle$ for $y\in\chF(i,0)$, $z\in\chF(i,1)$.
\end{lemma}

\begin{proof}
Let $S=\mathcal Y_{i,0}$, $T=\mathcal Y_{i,1}$, $(a,b)=(\mathsf a_{i+1}(r),\mathsf a_{i+1}(r+t))$ the characters of $a(i,0)$, and $\phi$ its datum. By Part~III's adjunction
\xlab{p3:lem:adjoint}, $a(i,0)^*z=\mathrm{desc}_\phi z$, i.e.\ $(a(i,0)^*z)(g)=\int_{[U(T)]}z(h)\overline{\theta_\phi(g,h)}\,dh$ (the integral converges and the
result is a form of type $e_{\lambda_{i,0}}=e_\varsigma$ by (E3) for $P^{\mathrm a}_{i,0}$).

\emph{Reversal of the kernel.} Let $\phi\mapsto\phi^-$ be the transport of Part~III, \xlab{p3:lem:doubling}(a), from $\cS(\Hom(S,T)(\bbA))$ to
$\cS(\Hom(S^-,T)(\bbA))$, $S^-=\mathcal Y_{i+1,0}$. Its proof (Part~III, Steps~2--4) gives $\theta_{\Hom(S^-,T)}(\phi^-)=\overline{\theta(\phi)}$
and $\omega^-(k)\phi^-=\upsilon(\det k)^{-1}(\omega(k)\phi)^-$ for $k\in U(\Hom(S,T))(\bbA)$ (the same matrix acting on $\Hom(S^-,T)$), and $\upsilon(\det
\mathbf i(g,h))^{-1}=\upsilon^{N_1}(\det g)\,\upsilon^{-N_0}(\det h)$. Hence, $\phi\mapsto\phi^-$ being conjugate-linear and $|a|=|b|=1$,
\[
\begin{aligned}
\overline{\theta_\phi(g,h)} &=a(\det h)^{-1}b(\det g)\,\theta\bigl((\omega(\mathbf i(g,h))\phi)^-\bigr)\\
&=(a^{-1}\upsilon^{N_0})(\det h)\,\bigl(b^{-1}\upsilon^{N_1}\bigr)(\det g)^{-1}\,\theta\bigl(\omega^-(\mathbf i(g,h))\phi^-\bigr),
\end{aligned}
\]
which is the theta kernel of $\phi^-$ for the pair $(S^-,T)$ with the characters $(a^{-1}\upsilon^{N_0},b^{-1}\upsilon^{N_1})=(\mathsf b_i(N_0),\mathsf b_i(N_1))$:
the left pair at $(i,0)$ with $\mathsf b_i$. So $a(i,0)^*=\theta^\vee[\phi^-]$, the transposed lift for the left pair with the datum $\phi^-$.

\emph{The datum.} By \cref{p6:gf:ch:lem:transport} below, $\phi^-=\mathrm{mod}_{\mathfrak m}(\Psi_0,Q_i)$ for a polynomial Fock vector $Q_i$
independent of $\xi$ and a function $\Psi_0$ on $M_{N_1\times N_0}(R)$. By (E3) for the edge $P^{\mathrm d}_{i,0}$ (its smoothing clause, which is Part~III's
\xlab{p3:lem:localthetagen}(iv) for the exchanged pair) there is a compactly supported continuous $\alpha$ on $U(S^-)(E^+\otimes\R)$, depending only on $Q_i$ and
$P^{\mathrm d}_{i,0}$, with $\theta^\vee[\mathrm{mod}_{\mathfrak m}(\Psi_0,Q_i)]z=\alpha*\theta^\vee_{i,0}[\Psi_0]z$; as the right side is a form of the type
$e_\varsigma$, convolution by $\alpha$ acts on it by a scalar $\lambda_i$ depending only on $\alpha$ and the type (\cref{p6:gf:kp:scalar}'s proof:
$e*\alpha*e=(\int\alpha c_\lambda)e$; both sides are of type $e_\varsigma$, so $\mathrm R(\alpha)H=\mathrm R(e)\mathrm R(\alpha)\mathrm R(e)H=\lambda_iH$).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the transported point datum]\label{p6:gf:ch:lem:transport}
Let $(S,T)$ be a pair of spaces, $S^-$ the space $S$ with negated form (so that $(S^-,T)$ is the pair of \xlab{p3:lem:doubling}(a)), and $\mathfrak n$ a modulus whose places
$S_{\mathfrak n}$ lie over places of $E^+$ split in $E$, no two conjugate; $R_{\mathfrak n}=\cO_E/\mathfrak n$. (On the chain: $(S,T)$ the pair of the first arrow $a(i,0)$,
resp.\ $\widetilde a(i,0)$, and $\mathfrak n=\mathfrak m_\xi$, resp.\ $\mathfrak b=(\pi_M^b)$ for the $\widetilde Y$-triangle, \cref{p6:gf:tY:ss}.) For a function $\Psi$ on matrices over $R_{\mathfrak n}$ of the size of $\iota$ write $\Psi^\natural(X)=\Psi(X\bmod\mathfrak n)$ for $X$ integral at
$S_{\mathfrak n}$ and $\Psi^\natural(X)=0$ otherwise. Let $\phi=P\phi^0_\infty\otimes\Psi^\natural\otimes\phi^{0,S_{\mathfrak n}}_f$, $P=\sum_dc_dx^d$ a polynomial in the Fock
coordinates, be a datum of $(S,T)$, written in the split models (Sp) at the places of $S_{\mathfrak n}$
(\cref{p6:ch:ss:rallis}; Part~III, \xlab{p3:gf:lem:splitplace}). Its transport $\phi^-$ (\xlab{p3:lem:doubling}(a)), written in the
split models of $(S^-,T)$ (on the chain: the left pair at $(i,0)$), is $Q\phi^0_\infty\otimes(\Psi^\flat)^\natural\otimes\phi^{0,S_{\mathfrak n}}_f$ with $\Psi^\flat(X)=\overline{\Psi(\nu^{-1}X)}$ and
$Q=\sum_d\overline{c_d}\,\zeta_d\,x^d$, where $|\zeta_d|=1$ depends only on $d$ and the signs, and $\zeta_0=1$. For the datum of the first arrow
($\Psi=\mathbf 1_\iota$, $P$ its edge polynomial) we write $Q_i=Q$, a polynomial independent of $\xi$, and $\Psi_0=\Psi^\flat$.
\end{lemma}

\emph{Idea.} The transport is placewise. At the finite places it intertwines the Heisenberg operators (with the vectors multiplied by $\nu^{-1}$) and
fixes the vacuum; a point datum is a finite combination of Heisenberg translates of the vacuum by vectors supported on the places $w$ and on their
conjugates $\bar w$ \emph{separately}, and the transport keeps each of the two parts on its side, so no Fourier transform appears. At the real places the
transport is conjugate-linear and moves torus weights to torus weights; the weight spaces of the Fock model are lines spanned by monomials.

\begin{proof}[Proof of \cref{p6:gf:ch:lem:transport}]
Let $(S,T)$ be the pair of the lemma (on the chain $S=\mathcal Y_{i,0}$, resp.\ $\widetilde{\mathcal Y}_{i,0}$, and $T$ the second space of the first arrow), $n=\rk S$, $n'=\rk T$, $\eta$ the signs of $\Hom(S,T)$ at the
real places, so that $\Hom(S^-,T)$ has the signs $-\eta$. We use the notation of the proof of Part~III, \xlab{p3:lem:doubling}(a): $\nu\in\widehat\cO^\times$
with $\nu\bar\nu=-1$ (the unit called $\nu_0$ in \cref{p6:gf:ch:ss:realise}), $\varphi\colon\mathcal W^-\to\mathcal W$, $\varphi(X)=X\nu^{-1}$ at the finite places and the
identity at the real places, and $f^-=\overline{f\circ\varphi}$, a conjugate-linear isometric bijection of the coefficient models with
\begin{equation}\label{p6:gf:tr:eq:heis}
(\varrho(Y)f)^-=\varrho^-(\varphi^{-1}Y)\,f^-\quad(Y\in\mathcal W),\qquad (\phi^0)^-=\phi^0,
\end{equation}
(Steps~1 and~3--4 there; the first identity is $\varrho^-(X)f^-=(\varrho(\varphi X)f)^-$ with $X=\varphi^{-1}Y$). Since $\varphi$ is a product of maps at the single places,
$f\mapsto f^-$ is compatible with the factorisation of Part~III, \xlab{p3:gf:cor:factor}: $(f_\infty\otimes f_f)^-=f_\infty^-\otimes f_f^-$, both sides being the function
$x\mapsto\overline{f_\infty(\varphi x_\infty)f_f(\varphi x_f)}$; and Step~1 there, read at the finite places alone, gives $(\phi^0_f)^-=\phi^0_f$. Hence
$\phi^-=(P\phi^0_\infty)^-\otimes(\phi_f)^-$, and we treat the two factors separately. The places of $\mathfrak n$ lie over places of $E^+$ split in $E$, no two
conjugate (the hypothesis of the lemma; on the chain \cref{p6:red:ss:grids}, the hypothesis of Part~III's (W3), which both first arrows use); put $A=S_{\mathfrak n}$ and $\mathfrak n=\prod_{w\in A}w^{e_w}$.

\emph{Step 1: the finite places.} We read the finite data at $A$ in the model (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel}, applied to $\Hom(S,T)$ and to
$\Hom(S^-,T)$ after flattening $M_{n'\times n}$ to $N=nn'$ coordinates, as in \cref{p6:gf:fl:ss} (proved; no box inherited).
This is the model in which the data of (W3) are written, and the split model (Sp) at each $w\in A$ (\cref{p6:ch:ss:rallis}). In frame coordinates the
two spaces have the same finite datum: the Hermitian forms of $\Hom(S,T)$ and $\Hom(S^-,T)$ agree at the finite places (preamble to the proof of Part~III, \xlab{p3:lem:doubling}(a)), so
(M1$_A$), (M3$_A$) hold for both with the same $\psi_0$ and the same vacuum $\mathbf 1_{\cO_A^N}\otimes\phi^{0,A}_f$, which we call $\mathbf 1^\circ$. For a finite vector $z$
supported on $A$ or on $\bar A$ alone, $\langle z,z\rangle_W=0$ (the $w$- and $\bar w$-components of $z^{\mathsf H}z$ vanish separately), so Part~III's scaled
operator is $\mathsf H(z)=\varrho(\alpha z)$ (\xlab{p3:def:heisenberg}(b)), for both spaces; $\varphi^{-1}z$ has the same support, and $\varphi^{-1}(\alpha z)=\alpha\varphi^{-1}(z)$
($\varphi$ is multiplication by a scalar). So \eqref{p6:gf:tr:eq:heis} gives
\begin{equation}\label{p6:gf:tr:eq:H}
(\mathsf H(z)f)^-=\mathsf H^-(z\nu)\,f^-\qquad(z\text{ supported on }A\text{ or on }\bar A).
\end{equation}

Let $x\in M_{n'\times n}(\cO_A)$ (we need $x=\iota$) and $f_x=\mathbf 1_{x+\mathfrak nM(\cO_A)}\otimes\phi^{0,A}_f$. Let $Y=\prod_{w\in A}\varpi_w^{-e_w}M_{n'\times n}(\cO_w)$ and
$q=\#(Y/M(\cO_A))$. \emph{Fourier expansion:} for $T\in M_{n'\times n}(E_A)$,
\begin{equation}\label{p6:gf:tr:eq:fourier}
\mathbf 1_{x+\mathfrak nM(\cO_A)}(T)=q^{-1}\sum_{y\in Y/M(\cO_A)}\psi_0\bigl(\langle y,T-x\rangle\bigr)\,\mathbf 1_{M(\cO_A)}(T-x),
\end{equation}
$\langle\ ,\ \rangle$ the flattened pairing $\sum_{a,c}y_{ac}u_{ac}$ at each $w$, summed over $w\in A$. Indeed, for $u=T-x\in M(\cO_A)$, $y\mapsto\psi_0(\langle y,u\rangle)$ is a
character of the finite group $Y/M(\cO_A)$ ($\psi_0$ is trivial on $\widehat\cO$); it is trivial iff $\varpi_w^{-e_w}u_{w,ac}$ lies in the dual of $\cO_w$, which is $\cO_w$
(\xlab{p3:def:weildata}(b)), for all $w$, $a$, $c$, i.e.\ iff $u\in\mathfrak nM(\cO_A)$. (This is the computation of \cref{p6:gf:lem:indicator} with exponents $e_w$.)
For $y\in Y$ let $z(y)$ be the finite vector supported on $\bar A$ with $z(y)^c_w=y_w$, and $z'$ the one supported on $A$ with $z'_w=-x_w$. By (M3$_A$),
$\mathsf H(z(y))\mathsf H(z')\mathbf 1^\circ$ is $T\mapsto\psi_0(\langle y,T\rangle)\mathbf 1_{M(\cO_A)}(T-x)$ tensored with $\phi^{0,A}_f$, so by \eqref{p6:gf:tr:eq:fourier}
\[
f_x=q^{-1}\sum_{y\in Y/M(\cO_A)}\psi_0(-\langle y,x\rangle)\,\mathsf H(z(y))\,\mathsf H(z')\,\mathbf 1^\circ .
\]
Apply the transport: it is conjugate-linear, $(\mathbf 1^\circ)^-=\mathbf 1^\circ$ by \eqref{p6:gf:tr:eq:heis} (the vacuum of (M1$_A$) is $\phi^0_f$, \xlab{p3:subsec:weilrep},
``Models'' (iii) and (M1$_A$)), and \eqref{p6:gf:tr:eq:H} applies to $z(y)$ and to $z'$ separately:
\[
f_x^-=q^{-1}\sum_y\psi_0(\langle y,x\rangle)\,\mathsf H^-(z(y)\nu)\,\mathsf H^-(z'\nu)\,\mathbf 1^\circ .
\]
Now $z'\nu$ is supported on $A$ with component $-x_w\nu_w$, and $z(y)\nu$ on $\bar A$ with $(z(y)\nu)^c_w=y_w\,c(\nu_{\bar w})=y_w\bar\nu_w$, where $\bar\nu_w$ is the
$w$-component of $\bar\nu$ and $c\colon E_{\bar w}\to E_w$ is complex conjugation. By (M3$_A$) for $\Hom(S^-,T)$,
\[
f_x^-(T)=q^{-1}\sum_y\psi_0\bigl(\langle y,x\rangle+\langle y\bar\nu,T\rangle\bigr)\,\mathbf 1_{M(\cO_A)}(T-x\nu)\quad(\otimes\,\phi^{0,A}_f),
\]
with $\nu$, $\bar\nu$ acting on the $w$-components. On the support write $T=x\nu+u$, $u\in M(\cO_A)$. Since $\nu_w\bar\nu_w=-1$ (the $w$-component of $\nu\bar\nu=-1$),
$\langle y\bar\nu,x\nu\rangle=-\langle y,x\rangle$, and the phase is $\psi_0(\langle y,\bar\nu u\rangle)$. As $\bar\nu$ is a unit, the sum over $y$ is $q$ if $u\in\mathfrak nM(\cO_A)$
and $0$ otherwise (the character argument above, applied to $\bar\nu u$). Hence
\begin{equation}\label{p6:gf:tr:eq:fin}
\bigl(\mathbf 1_{x+\mathfrak nM(\cO_A)}\otimes\phi^{0,A}_f\bigr)^-=\mathbf 1_{x\nu+\mathfrak nM(\cO_A)}\otimes\phi^{0,A}_f .
\end{equation}
(It is also what the definition $f^-=\overline{f\circ\varphi}$ gives on functions: $\mathbf 1_{x+\mathfrak nM(\cO_A)}(T\nu^{-1})=\mathbf 1_{x\nu+\mathfrak nM(\cO_A)}(T)$; the point of the
computation is that the Schr\"odinger model of (M1$_A$) is compatible with the transport.) By conjugate-linearity, for $\Psi=\sum_x\Psi(x)\mathbf 1_x$ the transport of $\Psi^\natural\otimes\phi^{0,A}_f$ is $\sum_x\overline{\Psi(x)}\,\mathbf 1^\natural_{x\nu}\otimes\phi^{0,A}_f
=(\Psi^\flat)^\natural\otimes\phi^{0,A}_f$, $\Psi^\flat(y)=\overline{\Psi(\nu^{-1}y)}$. For $\Psi=\mathbf 1_\iota$ this is $\Psi_0^\natural\otimes\phi^{0,A}_f$ with $\Psi_0$ the indicator of the single class
$\iota\nu\bmod\mathfrak n$ in $M_{N_1\times N_0}(R_{\mathfrak n})$, i.e.\ $\Psi_0(y)=\mathbf 1_\iota(\nu^{-1}y)$ (real, so equal to its conjugate, as in the formal proof).
The support stays in $M(\cO_A)$: the polarisation of the split model (the components at $w$ against those at $\bar w$) is not exchanged, because $\varphi$
multiplies each component by the corresponding component of $\nu^{-1}$ and so maps vectors supported on $A$ (resp.\ $\bar A$) to vectors supported on $A$ (resp.\ $\bar A$).

\emph{Step 2: the real places.} Let $t=(t_{\tau,rc})$ be an element of the diagonal torus of $U(\Hom(S,T))(E^+\otimes\R)$ (scalars of modulus one on the Fock
coordinates $x_{\tau,rc}$), regarded as an element of $U(\Hom(S,T))(\bbA)$ with trivial finite component; the same matrix lies in $U(\Hom(S^-,T))$. By Step~4 of
the proof of Part~III, \xlab{p3:lem:doubling}(a) and \xlab{p3:gf:cor:factor}, $\omega^-_\infty(t)f_\infty^-=\upsilon(\det t)^{-1}(\omega_\infty(t)f_\infty)^-$ with $\upsilon(\det t)=\prod_{\tau,r,c}t_{\tau,rc}$ (Step~3
there, $\upsilon$ at the real places). By Part~III's \xlab{p3:gf:rem:torusweights} (with (F1) of \xlab{p3:gf:fockinputs}), $t$ acts on the monomial $x^d$ of the
Fock model of signs $\eta$ by $\prod t_{\tau,rc}^{w_\eta(d)_{\tau,rc}}$, $w_\eta(d)_{\tau,rc}=d_{\tau,rc}$ if $\eta_{\tau,rc}=+1$ and $-(d_{\tau,rc}+1)$ if $\eta_{\tau,rc}=-1$. Since
$|t_{\tau,rc}|=1$, $(x^d\phi^0_\infty)^-$ has the weight $-w_\eta(d)-1$ (coordinatewise), which is $w_{-\eta}(d)$. In the Fock space of signs $-\eta$ the weights $w_{-\eta}(d)$
of distinct monomials are distinct, the monomials are orthogonal and span a dense subspace (F1); the torus is compact, so the projection onto a weight space,
$\int\overline{\chi(t)}\,\omega^-_\infty(t)\,dt$, is continuous and maps the polynomials onto the span of the monomials of that weight; hence each weight space is the line
$\C x^d$. So $(x^d\phi^0_\infty)^-=\zeta_d\,x^d\phi^0_\infty$ with $|\zeta_d|=1$ (the transport is isometric and both Fischer norms are $d!$), $\zeta_d$ depending only on
$d$ and $\eta$. Moreover $\zeta_0=1$: $(\phi^0)^-=\phi^0$ by \eqref{p6:gf:tr:eq:heis} and $(\phi^0_f)^-=\phi^0_f$, so $(\phi^0_\infty)^-=\phi^0_\infty$ by the factorisation.
For $P=\sum_dc_dx^d$, $(P\phi^0_\infty)^-=Q\phi^0_\infty$ with
\[
Q=\sum_d\overline{c_d}\,\zeta_d\,x^d,
\]
a polynomial of the same multidegrees as $P$; for the first arrow $Q_i=Q$ is independent of $\xi$ because $P$ (the edge polynomial of the first arrow) and the $\zeta_d$ are.

\emph{Conclusion.} $\phi^-=Q\phi^0_\infty\otimes(\Psi^\flat)^\natural\otimes\phi^{0,S_{\mathfrak n}}_f$ by Steps~1 and~2, which is the lemma; for the first arrow
$\phi^-=Q_i\phi^0_\infty\otimes\Psi_0^\natural\otimes\phi^{0,S_{\mathfrak n}}_f$.

\emph{The theta functional.} The kernel identity of \cref{p6:gf:ch:lem:firstdescent} uses $\theta_{\Hom(S^-,T)}(\phi^-)=\overline{\theta(\phi)}$, i.e.\ the theta functional of
$\Hom(S^-,T)$ chosen in Step~2 of the proof of Part~III, \xlab{p3:lem:doubling}(a); the left-pair kernels at $n=0$ are formed with it. By Part~III, \xlab{p3:gf:prop:theta}(b), every other theta functional
is $\zeta\theta_{\Hom(S^-,T)}$ with $|\zeta|=1$; the transposed lifts formed with it are $\zeta$ times those formed with $\theta_{\Hom(S^-,T)}$, so $\lambda_i$ is replaced by
$\zeta^{-1}\lambda_i$, still independent of $\xi$. Likewise, if kernels were formed with Weil's functional $\varkappa_W\theta_W$ (\xlab{p3:gf:def:thetaV} and the paragraph after it) instead of the
normalised $\theta_W$ of \xlab{p3:def:thetakernel}, the identity
$\overline{\varkappa_{\Hom(S,T)}\theta(\phi)}=(\overline{\varkappa_{\Hom(S,T)}}/\varkappa_{\Hom(S^-,T)})\,\varkappa_{\Hom(S^-,T)}\theta_{\Hom(S^-,T)}(\phi^-)$ changes $\lambda_i$ by a non-zero
constant depending only on the two spaces.
\end{proof}

\noindent\emph{Inherited.} (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel} (proved; Part~IV's \xlab{IV:gf:Nmodel} and Part~III's \xlab{p3:gf:lem:schrA}); Part~III's (F1) of
\xlab{p3:gf:fockinputs} and \xlab{p3:gf:rem:torusweights} (proved in Part~III); Part~III's \xlab{p3:lem:doubling}(a) (Steps~1--4 of its proof; base items (B1)--(B5), proved
except (B3), which rests on \xlab{p3:gf:lem:globalsplit}, proved).
 
\begin{definition}[descents; precise form of the paragraph ``Descents'' of \cref{p6:ch:ss:realisation}]\label{p6:gf:ch:def:descents}
For $i<m$ let $e(i,0)=\Psi_{0,i,\xi}$ and $e(i,n+1)=e(i,n)^+$, and put $d(i,n)=d_\xi(i,n)=\lambda_i\,\theta^\vee_{i,n}[e(i,n)]$ ($i+n<m$). By
\cref{p6:gf:ch:lem:firstdescent}, $d(i,0)=a(i,0)^*$, which is the definition of $d(i,0)$ in \cref{p6:ch:ss:realisation}.
\end{definition}

\begin{lemma}[\NumberTag{AUT}\enspace the squares satisfy the hypotheses of the one-square theorem]\label{p6:gf:ch:lem:squarehyp}
Let $i+n+1<m$ and put $U_1=\mathcal Y_{i,n+1}$, $U_2=\mathcal Y_{i+1,n+1}$, $A=\mathcal Y_{i,n+2}$, $A'=\mathcal Y_{i+1,n}$, $e=t$, the families $\mathsf a=\mathsf a_{i+n+2}$
and $\mathsf b=\mathsf b_i$ (indexed by $\xi\in\Tm$), and $\nu_{\square,\xi}=(\nu_{i,n}\xi^{n+1})^{-1}$ with $\nu_{i,n}=\mu^0_{i+n+2}/\mu^0_{i+1}$, of weight
$\mu=\kappa_{i+n+2}-\kappa_{i+1}=2(n+1)h$, modulus $\mathfrak m_\xi$ and $\chi_\xi(x)=\prod_{w\in S_0}\psi_w(x\bmod w)$, $\psi$ the tame part of
$\nu_{\square,\xi}$. With the edges $P_1=P^{\mathrm a}_{i,n+1}$, $P'_2=P^{\mathrm a}_{i+1,n}$, $P_2=P^{\mathrm d}_{i,n+1}$, $P'_1=P^{\mathrm d}_{i,n}$, all hypotheses of
\cref{p6:ex:thm:onesquare} hold.
\end{lemma}

\begin{proof}
\emph{Ranks.} $\rk U_1+\rk U_2=2N_{n+1}=N_n+N_{n+2}=\rk A'+\rk A$ and $\rk A=\rk A'+2t$; the index sets are $I_{U_1}=N$ (stem and blocks $i+1,\dots,i+n+1$),
$I_{U_2}=A_0\sqcup B$ with $A_0=I_{A'}$ (stem and blocks $i+2,\dots,i+n+1$) and $B$ the block $i+n+2$, $I_A=N\sqcup B$ -- the shape of
\cref{p6:ex:cor:operator}.

\emph{Signs.} Only stem coordinates can be negative. For each stem coordinate, with $s_{i,n}=[\varepsilon_{i,n}(q)=-1]$,
$s_{i,n+1}+s_{i+1,n+1}=s_{i,n+2}+s_{i+1,n}$: write $d=a(q)-i$, $f(i,n)=i+a(q)+\min((a(q)-i)_+,n)$; if $d\le0$ all four exponents equal $i+a(q)$ or
$i+1+a(q)$, the left side and the right side each containing one of each; if $d\ge1$, $f(i,n+1)-f(i,n+2)=\min(d,n+1)-\min(d,n+2)$ and
$f(i+1,n+1)-f(i+1,n)=1+\min(d-1,n+1)-1-\min(d-1,n)$, which are $0,0$ if $d\le n+1$ (then $s_{i,n+1}=s_{i,n+2}$, $s_{i+1,n+1}=s_{i+1,n}$) and $-1,+1$ if $d\ge n+2$; in the latter case
$f(i+1,n+1)-f(i,n+1)=1+\min(d-1,n+1)-\min(d,n+1)=1$, so $f(i,n+1)$, $f(i+1,n+1)$ have opposite parities, both sides of the identity equal $1$.
Summing, $\exq(U_1)+\exq(U_2)=\exq(A)+\exq(A')$. Moreover $\exq(W)=\exq(U_1)+\exq(U_2)\le2r$.

\emph{Range and weight.} $n_W=2N_{n+1}\ge2r+2t\ge4r+2\ge2\exq(W)+2$, and $n_W=2(r+(n+1)t)\le4(n+1)h=2\mu\le2\mu+2\exq(W)$ ($r+t\le2h$).

\emph{Characters.} The pairs $(U_1,A)$ and $(A',U_2)$ carry $\mathsf a_{i+n+2}$: they are the lifts $a(i,n+1)$ and $a(i+1,n)$, both adding the block $i+n+2$.
The pairs $(U_2,A)$ and $(A',U_1)$ are the left pairs at $(i,n+1)$ and $(i,n)$ and carry $\mathsf b_i$. For $p+q=n_W$ (even), $p$ and $q$ have the
same parity and $\lfloor p/2\rfloor+\lceil q/2\rceil=n_W/2$, so
$\mathsf a(p)\mathsf b(q)=\nu_{i+n+2}\nu_{i+1}^{-1}\upsilon^{n_W/2}=\nu_{\square,\xi}^{-1}\upsilon^{n_W/2}$, as $\nu_{i+n+2}/\nu_{i+1}=\nu_{i,n}\xi^{n+1}$. Each
$\mathsf a(p)$, $\mathsf b(q)$ has a weight independent of $\xi$ ($\xi$ has weight $0$).

\emph{Tameness.} $\nu_{\square,\xi}$ has weight $\mu$ and tame part $\omega^{-(n+1)}\psi_\xi^{-(n+1)}$. At a chosen place $\psi_{\xi,w}=1$ ($(\Nm Q,M)=1$) and
$\omega_w^{n+1}\ne1$, as $\omega_w$ has order $q_2>2m\ge n+1$ (proof of \cref{p6:red:lem:pairs}); at $w\in Q$, $\omega_w=1$ and $\psi_{\xi,w}^{n+1}\neq1$
($\xi$ is an $m$-fold twist, $1\le n+1\le m$); at all other places the tame part is trivial. So the tame part is non-trivial exactly at the places of
$\mathfrak m_\xi$, and $\nu_{\square,\xi}$ is tame of weight $\mu$ for $(\mathfrak m_\xi,\chi_\xi)$ (\cref{p6:ex:def:tame}; $S_0\ne\emptyset$).

\emph{Types and edges.} $e_1=e_{\lambda_{i,n+1}}$, $e_2=e_{\lambda_{i+1,n+1}}$, $e=e_{\lambda_{i,n+2}}$, $e'=e_{\lambda_{i+1,n}}$. By
\cref{p6:gf:ch:lem:params}: $P_1$ is an edge from $e_1$ to $e$ for $(U_1,A)$ ((a) at $(i,n+1)$), $P'_2$ from $e'$ to $e_2$ for $(A',U_2)$ ((a) at
$(i+1,n)$), $P_2$ from $\bar e_2$ to $\bar e$ for $(U_2,A)$ ((b) at $(i,n+1)$), $P'_1$ from $\bar e'$ to $\bar e_1$ for $(A',U_1)$ ((b) at $(i,n)$), each for
the weights of its characters.
\end{proof}

\begin{proof}[Proof of \cref{p6:ch:prop:laws}(ii)]
Fix $i+n+1<m$ and apply \cref{p6:ex:thm:onesquare} with \cref{p6:gf:ch:lem:squarehyp}; it gives $C_{i,n}>0$ and $\kappa_{i,n}\in\C$ independent of $\xi$,
and $c_{i,n}(\xi)$ with $|c_{i,n}(\xi)|^2=C_{i,n}\exPi(\nu_{\square,\xi},t)\neq0$. In the notation of the theorem, $\theta[P_1,\iota_N]=a(i,n+1)$ and
$\theta[P'_2,\iota_{A_0}]=a(i+1,n)$ (the point data at the inclusions), $\theta^\vee[P'_1,y_0]=\theta^\vee_{i,n}[\delta_{y_0}]$ and
$\theta^\vee[P_2,x]=\theta^\vee_{i,n+1}[\delta_x]$. Since $R$ is a product of fields, $\#\exGL_{A_0}(R)=\prod_{w\in S_0}\chi_{N_n}(q_w)=w_n(\xi)$ and
$\#\exGL_{N\sqcup B}(R)=w_{n+2}(\xi)$. So \cref{p6:ex:cor:operator} reads, for every $y_0\in M_{N\times A_0}(R)$,
\[
w_n\,a(i+1,n)\,\theta^\vee_{i,n}[\delta_{y_0}]=\frac{\kappa_{i,n}}{c_{i,n}}\,w_{n+2}\sum_x\delta_{y_0}^+(x)\,\theta^\vee_{i,n+1}[\delta_x]\,a(i,n+1)
\]
as maps $\chF(i,n+1)\to\chF(i+1,n+1)$. Multiply by $\lambda_i\,e(i,n)(y_0)$ and sum over $y_0$. On the left, by linearity in the datum,
$\lambda_i\sum_{y_0}e(i,n)(y_0)\theta^\vee_{i,n}[\delta_{y_0}]=d(i,n)$. On the right, $\Psi\mapsto\Psi^+$ is linear, so
$\sum_{y_0}e(i,n)(y_0)\delta_{y_0}^+=e(i,n)^+=e(i,n+1)$ and $\lambda_i\sum_x e(i,n+1)(x)\theta^\vee_{i,n+1}[\delta_x]=d(i,n+1)$. Hence
\[
w_n\,a(i+1,n)\,d(i,n)=\gamma_{i,n}\,w_{n+2}\,d(i,n+1)\,a(i,n+1),\qquad\gamma_{i,n}=\kappa_{i,n}/c_{i,n}(\xi),
\]
which is (Tr1). $\exPi(\nu_{\square,\xi},t)$ is formed with the places of $\mathfrak m_\xi$, i.e.\ $S\cup Q(\xi)$; comparing \eqref{p6:ex:eq:Pi} with
\cref{p6:ch:ss:costs}, $\exPi(\nu_{\square,\xi},t)=\Lprod_{S\cup Q(\xi)}((\nu_{i,n}\xi^{n+1})^{-1},t)$, so $|c_{i,n}|^2$ has the stated form with $e_{i,n}=0$.
$(\nu_{i,n},t)$ is a ramified pair: $\nu_{i,n}$ has weight $-c$, $c=2(n+1)h$, with $t\le2h\le c\le2mh\le4b$ ($(4m+1)h\le2b$, proof of \cref{p6:red:lem:pairs}),
and tame part $\omega^{n+1}$, non-trivial exactly at the chosen places. By \cref{p6:ch:lem:costs}(c) (with $s=+1$, $j=n+1\le m$, $e=z=t$), $c_{i,n}$ costs one
square.
\end{proof}

\paragraph{The adjoint law.} For (Tr2) we use, as the formal proof does, the \emph{reversed pair} at $(i,n)$, $(\mathcal Y_{i,n+1},\mathcal Y_{i+1,n})$ (the
left pair with the two spaces exchanged, so that the kernel lives on $\Hom(\mathcal Y_{i,n+1},\mathcal Y_{i+1,n})$), carrying $\mathsf b_i$; for a function
$\Phi$ on $M_{N_n\times N_{n+1}}(R)$ let $\theta^{\mathrm{rev}}_{i,n}[\Phi]\colon\chF(i+1,n)\to\chF(i,n+1)$ be its transposed lift with the datum
$\mathrm{mod}_{\mathfrak m}(\Phi,P^{\mathrm r}_{i,n})$, $P^{\mathrm r}_{i,n}$ the edge of \cref{p6:gf:ch:lem:reversal}(R1). Fix an additive character $\psi_R$ of $R$ non-trivial on
each factor $\mathbb F_w$ (in (R2) we take $\psi_R(x)=\psi_{\mathfrak m}(-x)$, \cref{p6:gf:fl:mod}), and put $\widehat{\Psi}(\rho)=\sum_v\overline{\Psi(v)}\psi_R(\tr(\rho v))$ (the Fourier transform of the conjugate, as in
\cref{p6:ex:cor:forms}(iii)). Let $u=u_\xi\in U(1)(\bbA_f)$ be the scalar of \cref{p6:gf:ch:lem:reversal}(R2) (in the formal proof the flip scalar of the modulus $\mathfrak m_\xi$, formed as in
\cref{p6:red:ss:grids} with a generator of $\mathfrak m_\xi$); as a scalar matrix it lies in the centre of every $U(\mathcal Y)(\bbA_f)$, and right translation
$R(u^{-1})$ preserves every $\chF(i,n)$ and is unitary.

\begin{lemma}[\NumberTag{ALG}\enspace reversed edges and reversed kernels]\label{p6:gf:ch:lem:reversal}
Let $i+n<m$.
\begin{enumerate}[label=(R\arabic*)]
\item There is a polynomial $P^{\mathrm r}_{i,n}$, independent of $\xi$, which is an edge \textup{(E1)--(E3)} from $\overline{e_{\lambda_{i,n+1}}}$ to
 $\overline{e_{\lambda_{i+1,n}}}$ for the reversed pair at $(i,n)$ with the family $\mathsf b_i$.
\item There are $u=u_\xi\in U(1)(\bbA_f)$ and $c_{i,n},c'_{i,n}\colon\Tm\to\C$ with $|c_{i,n}|^2=C\Nm Q^{e}$, $|c'_{i,n}|^2=C'\Nm Q^{e'}$ \textup{(}$C,C'\ge0$,
 $e,e'\in\Z$ independent of $\xi$\textup{)} such that for all $\Psi$, $x\in\chF(i,n+1)$, $y\in\chF(i+1,n)$
 \[
 \langle\theta^\vee_{i,n}[\Psi]x,y\rangle=c_{i,n}\,\langle x,\theta^{\mathrm{rev}}_{i,n}[\widehat\Psi]R(u^{-1})y\rangle,\qquad
 \langle x,\theta^{\mathrm{rev}}_{i,n}[\widehat\Psi]R(u^{-1})y\rangle=c'_{i,n}\,\langle\theta^\vee_{i,n}[\Psi]x,y\rangle .
 \]
\end{enumerate}
\end{lemma}
\begin{proof}[Proof of \cref{p6:gf:ch:lem:reversal}(R2), given (R1)]
Let $S=\mathcal Y_{i+1,n}$, $T=\mathcal Y_{i,n+1}$ (ranks $N_n$, $N_{n+1}$), $(a,b)=(\mathsf b_i(N_n),\mathsf b_i(N_{n+1}))$ the characters of the left pair $(S,T)$, so that the reversed
pair $(T,S)$ carries $(b,a)$. Take $\psi_R(x)=\psi_{\mathfrak m}(-x)$ in the definition of $\widehat\Psi$, with $\psi_{\mathfrak m}$ of \cref{p6:gf:fl:mod} (it is non-trivial on each factor
$\mathbb F_w$, being primitive), and $u=\sigma s_{\mathfrak m}^{-1}$ with $\sigma$, $s_{\mathfrak m}$ as in \cref{p6:gf:fl:conj}; $u\in U(1)(\bbA_f)$ is a scalar of norm one, and is the formal
proof's flip scalar $\bar u_0/u_0$, $u_0=\alpha g_{\mathfrak m}$. Write $\theta^\vee_Q[\Psi]$, $\theta^{\mathrm{rev}}_Q[\Phi]$ for the maps of the definitions with the real datum $Q$ in place of
$P^{\mathrm d}_{i,n}$, resp.\ $P^{\mathrm r}_{i,n}$, and $N=\#M_{N_{n+1}\times N_n}(R)=(\Nm\mathfrak m)^{N_nN_{n+1}}$, $\Nm\mathfrak m=\Nm(\pi_M)\Nm Q(\xi)$.

\emph{First identity.} By \cref{p6:gf:fl:conj} for $(V_1,V_2)=(S,T)$ there is $c$ with $|c|^2N=|z''|^2$ ($z''$ depending only on $S,T$) and
$\overline{\theta^{S,T}_{a,b}[\Psi,P^{\mathrm d}_{i,n}](g,h)}=c\,\theta^{T,S}_{b,a}[\widehat\Psi,Q](h,ug)$, $Q=(P^{\mathrm d}_{i,n})^c$, a polynomial real datum independent of $\xi$. The
function $(g,h)\mapsto\overline{x(h)}\,\theta(g,h)\,y(g)$ is integrable on $[U(S)]\times[U(T)]$ (forms are rapidly decreasing, kernels of moderate growth, finite volumes: as in
the proof of \xlab{p3:lem:adjoint}). Hence, substituting $g\mapsto u^{-1}g$ ($u$ central, the measure invariant, $y(u^{-1}g)=(R(u^{-1})y)(g)$),
\[
\langle\theta^\vee_{i,n}[\Psi]x,y\rangle=\int_{[U(S)]}\int_{[U(T)]}\overline{\theta^{S,T}[\Psi,P^{\mathrm d}](g,h)x(h)}\,y(g)\,dh\,dg
=c\,\langle x,\theta^{\mathrm{rev}}_Q[\widehat\Psi]R(u^{-1})y\rangle .
\]
By (E3) for the edge $P^{\mathrm r}_{i,n}$ of (R1) there is $\alpha_Q\in C_c(U(T)(E^+\otimes\R))$, independent of $\xi$, with
$\theta^{\mathrm{rev}}_Q[\widehat\Psi]F=\mathrm R(\alpha_Q)\theta^{\mathrm{rev}}[\widehat\Psi]F$ for $F\in\chF(i+1,n)$, and $\theta^{\mathrm{rev}}[\widehat\Psi]F\in\chF(i,n+1)$. As $x\in\chF(i,n+1)$, \cref{p6:gf:kp:scalar}(a)
gives $\langle x,\mathrm R(\alpha_Q)G\rangle=\lambda_Q\langle x,G\rangle$, $\lambda_Q=\int\alpha_Q\,c_{\lambda_{i,n+1}}$. So the first identity holds with $c_{i,n}=c\lambda_Q$, and
$|c_{i,n}|^2=|\lambda_Qz''|^2\Nm(\pi_M)^{-N_nN_{n+1}}\cdot\Nm Q(\xi)^{-N_nN_{n+1}}$.

\emph{Second identity.} By \cref{p6:gf:fl:conj} for $(V_1,V_2)=(T,S)$ with the characters $(b,a)$ and the datum $(\widehat\Psi,P^{\mathrm r}_{i,n})$:
$\overline{\theta^{T,S}_{b,a}[\widehat\Psi,P^{\mathrm r}](h,g)}=c_2\,\theta^{S,T}_{a,b}[\widetilde{\widehat\Psi},Q'](g,uh)$, $Q'=(P^{\mathrm r}_{i,n})^c$, $|c_2|^2N=|z''_2|^2$, where
$\widetilde{\widehat\Psi}(X)=\sum_\rho\overline{\widehat\Psi(\rho)}\psi_{\mathfrak m}(-\tr(X\rho))=\sum_v\Psi(v)\sum_\rho\psi_{\mathfrak m}(\tr(\rho(v-X)))=N\,\Psi(X)$ (the trace pairing is non-degenerate
for a primitive character). Conjugating, substituting $g\mapsto ug$ and using $\theta(ug,uh)=\eta\,\theta(g,h)$ with $\eta=a(u)^{N_{n+1}}b(u)^{-N_n}$ ($\mathbf i(u,u)=1$),
\[
\overline{\langle x,\theta^{\mathrm{rev}}[\widehat\Psi]R(u^{-1})y\rangle}=c_2N\eta\,\langle y,\theta^\vee_{Q'}[\Psi]x\rangle=c_2N\eta\lambda'\,\langle y,\theta^\vee_{i,n}[\Psi]x\rangle,
\]
the last step by (E3) for the edge $P^{\mathrm d}_{i,n}$ of the left pair (\cref{p6:gf:ch:lem:params}(b)), which gives $\theta^\vee_{Q'}[\Psi]x=\mathrm R(\alpha')\theta^\vee_{i,n}[\Psi]x$ with $\alpha'$
independent of $\xi$, and \cref{p6:gf:kp:scalar}(a) on $\chF(i+1,n)$ ($\lambda'=\int\alpha'c_{\lambda_{i+1,n}}$). So the second identity holds with
$c'_{i,n}=\overline{c_2\eta\lambda'}\,N$, $|c'_{i,n}|^2=|\lambda'z''_2|^2\Nm(\pi_M)^{N_nN_{n+1}}\Nm Q(\xi)^{N_nN_{n+1}}$. Both constants have the form required in (R2), with
$e=-N_nN_{n+1}$, $e'=N_nN_{n+1}$ and $C,C'\ge0$ independent of $\xi$.

\emph{Dependencies.} \Cref{p6:gf:fl:conj} (whose Part~III and Part~IV inputs are proved), \cref{p6:gf:kp:scalar} (
\xlab{p3:prop:dsfacts}(e)), (E3) for $P^{\mathrm d}_{i,n}$ (\cref{p6:gf:ch:lem:params}, with the cited items it inherits from Part~III, the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2)) and for $P^{\mathrm r}_{i,n}$ ((R1), proved below),
\xlab{p3:lem:moderate} (proved).
\end{proof}
\begin{proof}[Proof of \cref{p6:gf:ch:lem:reversal}(R1)]
Let $S=\mathcal Y_{i+1,n}$, $T=\mathcal Y_{i,n+1}$ (ranks $N_n<N_{n+1}$) and $(a,b)=(\mathsf b_i(N_n),\mathsf b_i(N_{n+1}))$, so that the left pair $(S,T)$ carries $\omega_{a,b}$ on
$\Hom(S,T)$ and the reversed pair $(T,S)$ carries $\omega_{b,a}$ on $\Hom(T,S)$ (the paragraph before the lemma; $a$ is the character on $\det$ of $U(T)$, with the
upward rounding of \cref{p6:gf:ch:lem:params}(b)). Put $\lambda=-\lambda_{i+1,n}$, $\lambda'=-\lambda_{i,n+1}$, the parameters of the left pair in
\cref{p6:gf:ch:lem:params}(b). By that lemma, Part~III's \xlab{p3:lem:localthetagen} applies to $(S,T)$ (here $\rk S<\rk T$, as it requires) at every $\tau$, with joint
harmonics $P_\tau$; $P^{\mathrm d}_{i,n}=\bigotimes_\tau P_\tau$.

\emph{The antiunitary transport.} Fix $\tau$; write $\omega^L$, $\omega^R$ for the archimedean Weil operators at $\tau$ of the two pairs without characters, and $\beta^L,\beta^R$,
$\mathfrak e^L,\mathfrak e^R$, $\mu^L,\mu^R$ for the data of Part~III's coefficient realisation (\xlab{p3:gf:subsubsec:realisation}) on $W^L=M_{N_{n+1}\times N_n}(\C)$ (frame coordinates of
$\Hom(S,T)$, $(g,h)X=hXg^{-1}$) and $W^R=M_{N_n\times N_{n+1}}(\C)$ ($(h,g)Y=gYh^{-1}$). Let $s,s'$ be the sign matrices of $S,T$ at $\tau$ and $Y^\ast=s'Y^{\mathsf H}s$ for
$Y\in W^R$; $Y\mapsto Y^\ast$ is a conjugate-linear bijection $W^R\to W^L$, an involution in the sense $(X^\ast)^\ast=X$ for the analogous map back, and:
\begin{enumerate}[label=(\alph*)]
\item it preserves the euclidean norm, hence $\mathfrak e$ and $\mu$, and maps the coordinates of each sign onto the coordinates of the same sign (the coordinate $Y_{cr}$ goes to
 $s'_rs_c\overline{Y_{cr}}$ at $(r,c)$, and both carry the sign $s'_rs_c$);
\item $(hXg^{-1})^\ast$ corresponds to $gX^\ast h^{-1}$: for $Y\in W^R$, $(gYh^{-1})^\ast=hY^\ast g^{-1}$, since $g^{-1}=sg^{\mathsf H}s$, $h^{-1}=s'h^{\mathsf H}s'$ for unitary $g,h$;
\item $\beta^R(y,x)=\overline{\beta^L(y^\ast,x^\ast)}$: with the hermitian forms $\langle X,X'\rangle_L=\tr(sX^{\mathsf H}s'X')$ and $\langle Y,Y'\rangle_R=\tr(s'Y^{\mathsf H}sY')$
 (\xlab{p3:gf:subsubsec:realisation}) one computes $\langle x^\ast,y^\ast\rangle_L=\tr(x\,s'y^{\mathsf H}s)=\langle y,x\rangle_R$, so $\beta^L(y^\ast,x^\ast)=\psi_E(\frac12\jmath\langle y,x\rangle_R)$ while
 $\beta^R(y,x)=\psi_E(\frac12\jmath\langle x,y\rangle_R)=\psi_E(\frac12\jmath\,\overline{\langle y,x\rangle_R})$; and $\psi_E(\frac12\jmath\bar z)=\psi_E(-\frac12\jmath z)=\overline{\psi_E(\frac12\jmath z)}$
 ($\bar\jmath=-\jmath$, and $\psi_E$ factors through the trace to $E^+$).
\end{enumerate}
Define $(Jv)(y)=\overline{v(y^\ast)}$ for functions $v$ on $W^L$. By (a) and (c), $J$ maps model data of $W^L$ (functions satisfying \xlab{p3:gf:eq:repro}) to model data of
$W^R$: $\int\overline{v(y'^\ast)}\beta^R(y',y)\mathfrak e(y-y')\,dy'=\overline{\int v(x')\beta^L(x',y^\ast)\mathfrak e(y^\ast-x')\,dx'}=\overline{v(y^\ast)}$. It is conjugate-linear, bijective,
isometric for $\int|\cdot|\,d\mu$, and $\langle Jv,Jw\rangle=\overline{\langle v,w\rangle}$; so it extends to an antiunitary map of the Hilbert completions. By
\xlab{p3:gf:prop:weilop}(d), $(\omega^L(k)v)(x)=\Delta^L(k)\int v(x')\beta^L(kx',x)\mathfrak e(x-kx')\,dx'$; substituting $x'=z^\ast$ and using (a)--(c),
\[
(J\omega^L(g,h)J^{-1}w)(y)=\overline{\Delta^L(g,h)}\int w(z)\beta^R((h,g)z,y)\,\mathfrak e(y-(h,g)z)\,dz=\frac{\overline{\Delta^L(g,h)}}{\Delta^R(h,g)}\,(\omega^R(h,g)w)(y).
\]
By (a) and (b), $Y\mapsto Y^\ast$ carries the block of $(h,g)$ on the coordinates of sign $-1$ of $W^R$ to that of $(g,h)$ on $W^L$, so these blocks have conjugate
determinants, and $\Delta_\infty=\overline{\det d}$ (\xlab{p3:gf:subsubsec:realisation}) gives $\overline{\Delta^L(g,h)}=\Delta^R(h,g)$. Hence $J\omega^L(g,h)J^{-1}=\omega^R(h,g)$. With the
characters of (W4), $\Omega^L=\det h^{\mathrm w_a}\det g^{-\mathrm w_b}\omega^L$ and $\Omega^R(h,g)=\det g^{\mathrm w_b}\det h^{-\mathrm w_a}\omega^R(h,g)$ ($b$ on $\det$ of the target $U(S)$, $a$ on
$\det$ of the source $U(T)$); since $\overline{\det h^{\mathrm w_a}}=\det h^{-\mathrm w_a}$ for unitary $h$,
\[
J\,\Omega^L(g,h)\,J^{-1}=\Omega^R(h,g),\qquad J\,\Omega^L(f,f')\,J^{-1}=\Omega^R(\bar f',\bar f)
\]
for the integrated operators ($f$ on $U(S)_\tau$, $f'$ on $U(T)_\tau$; $J$ is continuous and conjugate-linear, so it passes under the integrals with $f\mapsto\bar f$).
\emph{Polynomials.} If $v_P(x)=P(\zeta(x))\mathfrak e(x)$ with the Fock coordinates $\zeta$ (conjugated on the coordinates of sign $+1$), then by (a) $Jv_P=v_{P^\sharp}$ with
$P^\sharp(z)=\bar P\bigl((\eta_{rc}z_{cr})_{r,c}\bigr)$, $\bar P$ the polynomial with conjugate coefficients and $\eta_{rc}=s'_rs_c$; $P\mapsto P^\sharp$ is a bijection of polynomial Fock vectors.

\emph{Local statements for the reversed pair.} Recall $\check e_\mu=\overline{e_\mu}=e_{-\mu}$ for type kernels (Part~III, \xlab{p3:prop:dsfacts}(e), \xlab{p3:prop:dsanalytic}(e)).
Apply $J$ to \xlab{p3:lem:localthetagen}(ii), $\Omega^L(e_{-\lambda},1)\Omega^L(1,e_{\lambda'})P_\tau=\Omega^L(1,e_{\lambda'})P_\tau$: with $P^{\mathrm r}_\tau=JP_\tau=P_\tau^\sharp$,
\[
\Omega^R(1,e_\lambda)\,\Omega^R(e_{-\lambda'},1)\,P^{\mathrm r}_\tau=\Omega^R(e_{-\lambda'},1)\,P^{\mathrm r}_\tau ,
\]
which is (Corr$_\tau$) of \xlab{p3:prop:thetagen} for the pair $(T,S)$ (source $T$, target $S$) with the parameters $(\lambda',\lambda)$, as $\check e_{\lambda'}=e_{-\lambda'}$. Likewise $J$ applied to
(i), $\Omega^L(1,e_{\lambda'})\Omega^L(\check e_\lambda,1)P_\tau=\Omega^L(\check e_\lambda,1)P_\tau$, gives $\Omega^R(e_{-\lambda'},1)\Omega^R(1,e_\lambda)P^{\mathrm r}_\tau=\Omega^R(1,e_\lambda)P^{\mathrm r}_\tau$, (Corr$_\tau$)
for the pair $(S,T)$ read on $\Hom(T,S)$ with the parameters $(-\lambda,-\lambda')$, i.e.\ the descents of the reversed pair. And $J$ applied to the two halves of (iv) gives, for every
polynomial Fock vector of $\Hom(T,S)$ (which is $Q^\sharp$ for a unique $Q$), $\Omega^R(e_{-\lambda'},1)Q^\sharp=\Omega^R(1,\bar\alpha'_Q)\Omega^R(e_{-\lambda'},1)P^{\mathrm r}_\tau$ and
$\Omega^R(1,e_\lambda)Q^\sharp=\Omega^R(\bar\alpha_Q,1)\Omega^R(1,e_\lambda)P^{\mathrm r}_\tau$, with $\bar\alpha_Q,\bar\alpha'_Q$ continuous and compactly supported: the smoothing for the lifts and the
descents of the reversed pair. $P^{\mathrm r}_\tau\ne0$, and $P^{\mathrm r}_{i,n}=\bigotimes_\tau P^{\mathrm r}_\tau$ does not depend on $\xi$.

\emph{Edges.} The gap of \xlab{p3:prop:thetagen} is symmetric in the two spaces and holds by \cref{p6:gf:ch:lem:params}(b). So \xlab{p3:prop:thetagen} (whose proof uses no
relation between the ranks) gives (E1) for the reversed pair from forms of type $e_{\lambda'}=\overline{e_{\lambda_{i,n+1}}}$ on $U(T)$ to forms of type $e_\lambda=\overline{e_{\lambda_{i+1,n}}}$ on
$U(S)$, for every finite datum with a level; its last sentence, with the second (Corr$_\tau$) above, gives the first half of (E3). The paragraph ``From (iv) to the global smoothing'' of
the proof of Part~III, \xlab{p3:lem:localthetagen} (unfolding with $F=F*e$, the local smoothing at every $\tau$, Fubini, \xlab{p3:lem:liftconv}; again nothing depends on the ranks) turns the two local
smoothings into (E2) and the second half of (E3). So $P^{\mathrm r}_{i,n}$ is an edge from $\overline{e_{\lambda_{i,n+1}}}$ to $\overline{e_{\lambda_{i+1,n}}}$ for the reversed pair with the family
$\mathsf b_i$.

\emph{Remark on (R2).} With this choice $P^{\mathrm r}_{i,n}=(P^{\mathrm d}_{i,n})^\sharp=(P^{\mathrm d}_{i,n})^c$, the polynomial $Q$ of the proof of (R2); the proof of (R2) above does not
use the choice, only (E3) of $P^{\mathrm r}_{i,n}$. ($J$ is the archimedean component of the conjugate transport $\mathsf C$ of \cref{p6:gf:fl:conj}, and $P^\sharp=P^c$; the
route through $J$ avoids \cref{p6:gf:fl:conj} for finite data with a level.)

\emph{Dependencies.} \xlab{p3:lem:localthetagen}(i), (ii), (iv) for the left pair, through \cref{p6:gf:ch:lem:params}(b) (no open box; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2), as for $P^{\mathrm d}_{i,n}$);
\xlab{p3:prop:thetagen}, \xlab{p3:lem:liftconv} and the globalisation paragraph ``From (iv) to the global smoothing'' of the proof of \xlab{p3:lem:localthetagen}; \xlab{p3:gf:prop:weilop}(d) and the formula for $\Delta_\infty$ (normalisation (B2) of
\xlab{p3:gf:lem:base}), applied to the archimedean factor; the reading of polynomial Fock vectors as $P(\zeta)\mathfrak e$ (proved in Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}; see \cref{p6:gf:rm:K});
\xlab{p3:prop:dsfacts}(e), \xlab{p3:prop:dsanalytic}(e).
\end{proof}
 
\begin{lemma}[\NumberTag{AUT}\enspace translation by the flip scalar]\label{p6:gf:ch:lem:flipcomm}
For $i+n<m$ there is $\eta=\eta_{i,n}(\xi)$ with $|\eta|=1$ such that $a(i,n)R(u^{-1})=\eta\,R(u^{-1})\,a(i,n)$ on $\chF(i,n)$.
\end{lemma}

\begin{proof}
Let $S=\mathcal Y_{i,n}$, $T=\mathcal Y_{i,n+1}$, $(a,b)$ the characters and $\phi$ the datum of $a(i,n)$, and $k=u^{-1}1_S$, $k'=u^{-1}1_T$. Since
$\mathbf i(k,k')X=k'Xk^{-1}=X$, $\omega(\mathbf i(k,k'))=1$ and $\Omega_{a,b}(k,k')\phi=\eta\phi$ with $\eta=a(u)^{-N_{n+1}}b(u)^{N_n}$, of modulus $1$. By
Part~III, \xlab{p3:lem:liftconv}, $(a(i,n)F)(hk')=\theta_{\Omega(k,k')\phi}(F(\cdot\,k))(h)$, i.e.\ $R(u^{-1})a(i,n)F=\eta\,a(i,n)R(u^{-1})F$ (the weight $w_n$
is a constant). Replace $\eta$ by $\eta^{-1}$.
\end{proof}

\begin{proof}[Proof of \cref{p6:ch:prop:laws}(iii)]
Let $i+n+1<m$, $z\in\chF(i,n+2)$ and $x=a(i,n+1)^*z\in\chF(i,n+1)$; this $x$ exists (Part~III, \xlab{p3:lem:adjoint}, and (E3) for
$P^{\mathrm a}_{i,n+1}$) and is the only element with $\langle a(i,n+1)y,z\rangle=\langle y,x\rangle$ for all $y$. Let $y\in\chF(i+1,n)$ and $y'=R(u^{-1})y$.

\emph{The reversed square.} Apply \cref{p6:ex:thm:onesquare} to $U_1=\mathcal Y_{i+1,n}$, $U_2=\mathcal Y_{i,n+2}$, $A=\mathcal Y_{i+1,n+1}$, $A'=\mathcal Y_{i,n+1}$,
$e=0$, with the families $\mathsf a_{i+n+2}$ on the lifts $(U_1,A)=a(i+1,n)$, $(A',U_2)=a(i,n+1)$ and $\mathsf b_i$ on the reversed pairs $(U_2,A)$ at $(i,n+1)$
and $(A',U_1)$ at $(i,n)$, the same $\nu_{\square,\xi}$, and the edges $P^{\mathrm a}_{i+1,n}$, $P^{\mathrm a}_{i,n+1}$, $P^{\mathrm r}_{i,n+1}$, $P^{\mathrm r}_{i,n}$
(\cref{p6:gf:ch:lem:reversal}(R1)). The hypotheses are checked as in \cref{p6:gf:ch:lem:squarehyp}: the ranks satisfy $\rk A=\rk A'$ and
$\rk U_1+\rk U_2=\rk A+\rk A'=n_W=2N_{n+1}$; the sign identity is the same identity of \cref{p6:gf:ch:lem:squarehyp} rearranged; range, weight, characters
and tameness are verbatim the same. It gives $C^{\mathrm r}>0$, $\kappa^{\mathrm r}$ and $c^{\mathrm r}(\xi)$ with $|c^{\mathrm r}|^2=C^{\mathrm r}\exPi(\nu_{\square,\xi},0)=C^{\mathrm r}$.
The shape is that of \cref{p6:ex:cor:forms}(iii) with $N$ the index set of $\mathcal Y_{i+1,n}$ and $T$ the block $i+1$: $R$ is a product of the fields
$\mathbb F_w$, $w\in S_0$, and $\chi_\xi$ is non-trivial at each of them (tameness). Applying (iii) to $L(x)=l(\Theta(x)f)$, $L'(y)=l(\Theta'(y)f)$ for arbitrary
$f$ and $l$, as in the proof of \cref{p6:ex:cor:operator}, with $p=e(i,n)$ and $p^+=e(i,n+1)$, and using linearity in the data:
\[
a(i,n+1)\,\theta^{\mathrm{rev}}_{i,n}[\widehat{e(i,n)}]=\gamma_\xi\,\frac{\kappa^{\mathrm r}}{c^{\mathrm r}(\xi)}\;\theta^{\mathrm{rev}}_{i,n+1}[\widehat{e(i,n+1)}]\,a(i+1,n)
\qquad\text{on }\chF(i+1,n),
\]
with $|\gamma_\xi|^2(\#R)^{t(t+2N_n)}=1$. Write $\beta=\gamma_\xi\kappa^{\mathrm r}/c^{\mathrm r}$; $|\beta|^2=(|\kappa^{\mathrm r}|^2/C^{\mathrm r})(\#R)^{-t(t+2N_n)}$, and
$\#R=\Nm\mathfrak m_\xi=\Nm(\pi_M)\Nm Q(\xi)$.

\emph{Chain of equalities.} By (R2) at $(i,n)$, the definition of $x$, the reversed square, \cref{p6:gf:ch:lem:flipcomm} at $(i+1,n)$ and (R2) at $(i,n+1)$:
\begin{align*}
\langle d(i,n)x,y\rangle&=\bar\lambda_i\,c_{i,n}\,\langle x,\theta^{\mathrm{rev}}_{i,n}[\widehat{e(i,n)}]y'\rangle
=\bar\lambda_i\,c_{i,n}\,\langle z,a(i,n+1)\,\theta^{\mathrm{rev}}_{i,n}[\widehat{e(i,n)}]y'\rangle\\
&=\bar\lambda_i\,c_{i,n}\,\beta\,\langle z,\theta^{\mathrm{rev}}_{i,n+1}[\widehat{e(i,n+1)}]\,a(i+1,n)y'\rangle\\
&=\bar\lambda_i\,c_{i,n}\,\beta\,\eta\,\langle z,\theta^{\mathrm{rev}}_{i,n+1}[\widehat{e(i,n+1)}]R(u^{-1})\,a(i+1,n)y\rangle\\
&=c_{i,n}\,\beta\,\eta\,c'_{i,n+1}\,\langle d(i,n+1)z,a(i+1,n)y\rangle ,
\end{align*}
where $\eta=\eta_{i+1,n}(\xi)$ (the second equality is $\langle x,v\rangle=\overline{\langle v,x\rangle}=\overline{\langle a(i,n+1)v,z\rangle}=\langle z,a(i,n+1)v\rangle$,
the last uses $\lambda_i\theta^\vee_{i,n+1}[e(i,n+1)]=d(i,n+1)$; the Petersson product is conjugate-linear in the first variable, so
$\langle d(i,n)x,\cdot\rangle=\bar\lambda_i\langle\theta^\vee_{i,n}[e(i,n)]x,\cdot\rangle$). This is (Tr2) with $k_{i,n}=c_{i,n}\beta\eta c'_{i,n+1}$, and
$|k_{i,n}|^2=C'_{i,n}\Nm Q(\xi)^{e'_{i,n}}$ with $C'_{i,n}\ge0$ and $e'_{i,n}\in\Z$ independent of $\xi$. ($C'_{i,n}>0$ is not claimed here; it follows a posteriori from
\cref{p6:ch:lem:triangle}(b), and \cref{p6:ch:cor:trianglecost} uses it only in that form.)
\end{proof}

\emph{The triangle.} With \cref{p6:gf:ch:def:descents} the data of \cref{p6:ch:ss:realisation} form a triangle of size $m$: the spaces $\chF(i,n)$ and $\chX$
do not depend on $\xi$, the weights $w_n(\xi)$ are positive, $j_i$ is the identity of functions on $\chX\subset\chF(i,0)$ (an isometry), the maps go between the
stated spaces (by (E1), (E3) for the edges of \cref{p6:gf:ch:lem:params}), and (Tr1)--(Tr3) are (ii), (iii) above and (i).

\emph{Dependencies, exactly.} (ii) uses: \cref{p6:ex:thm:onesquare} and \cref{p6:ex:cor:operator} with \cref{p6:ex:cor:forms}(ii) (proved in
\cref{p6:sec:exchange}, no box, with the base items listed in \cref{p6:ch:rem:injectivity}; \cref{p6:ex:thm:onesquare} takes $\kappa$
from \cref{p6:ex:lem:kappa}, Part~VI); the edge property of
joint harmonics (Part~III, \xlab{p3:lem:localthetagen}(i)--(iv), proved there; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2)); \cref{p6:gf:ch:lem:firstdescent}, hence
\cref{p6:gf:ch:lem:transport} (proved, Part~VI) and Part~III's \xlab{p3:lem:doubling}(a) (proved, with the base items (B1)--(B5), also proved);
\xlab{p3:lem:adjoint} (moderate growth, proved); \cref{p6:ch:lem:costs}. (iii) uses in addition \cref{p6:gf:ch:lem:reversal} (proved, Part~VI; it inherits,
through (E3), what \xlab{p3:lem:localthetagen}(iv) inherits (the cited items behind Part~III's (DS2), \cref{p6:rem:inherits}(2)) and Part~VI's inputs), \cref{p6:ex:cor:forms}(iii) and \xlab{p3:lem:liftconv}.
 
\begin{remark}[direction of the square law]\label{p6:ch:rem:direction}
(Tr1) is needed in the form ``$w_n\cdot$(descent, then lift) $=(\kappa/c)\,w_{n+2}\cdot$(lift, then descent)'', with $c$ costing one square. Then the chain constant is a product of the $\overline{c_{i,n}}/\overline{\kappa_{i,n}}$
(\cref{p6:ch:lem:triangle}(b)), whose inverse ratios are paid by (T3). This is the direction proved in \cref{p6:sec:exchange}
(\cref{p6:ex:cor:operator}: descent-then-lift through the smaller corner $=\kappa/c$ times lift-then-descent through the larger corner), and
stated so in \cref{p6:thm:onesquare}. The other direction would put $c^{-1}$ into the chain constant, whose height is \emph{not} controlled by
(T3) (\cref{p6:ch:rem:costs}(2)). \Cref{p6:sec:exchange} does not show $\kappa\neq0$ (\cref{p6:ex:rem:kappa}); \cref{p6:ch:lem:triangle} does
not assume it: (a) needs no condition, and (b) proves $\kappa_{i,n}\neq0$ from the injectivity of the chain, which comes from the first-arrow
Rallis formula through (Tr3). The formal proof does the same; only for the grid squares of \cref{p6:sec:reduction} is $\kappa=0$ left open in the formal proof.
\end{remark}

\begin{proposition}[\NumberTag{AUT}\enspace the triangle of grid $\widetilde Y$]\label{p6:ch:prop:tildetriangle}
Let $\mathfrak b=(\pi_M^b)$ and let $\widetilde Y^n_0$ ($0\le n\le m$) be the first column of the grid $\widetilde Y$ of \cref{p6:sec:reduction}
($\widetilde Y^0_0=Y_0\oplus\langle1\rangle$, $\rk\widetilde Y^n_0=r+1+n(t-1)$), with its untwisted lifts $\widetilde Y^n_0\to\widetilde Y^{n+1}_0$ carrying the
point datum (indicator of the inclusion modulo $\mathfrak b$) at the chosen places and the vacuum elsewhere, weighted by
$\widetilde w_n=[K_0:K(\mathfrak b)]$ in rank $r+1+n(t-1)$. Let $\widetilde\chX$ be the space of forms of the parameter $P$ of $\widetilde Y^0_0$ (\cref{p6:red:con:grids}(e); the complex conjugates of the forms on
$\widetilde Y^0_0$, which carry $-P$) and level $K(\mathfrak b)$. There are spaces $\widetilde\chF(i,n)$ (nodes of rank $r+1+n(t-1)$; row $0$ the column above; $\widetilde\chF(i,0)$ the forms on
$\widetilde{\mathcal Y}_{i,0}$, with $\widetilde{\mathcal Y}_{0,0}=\widetilde Y^0_0$ and $\widetilde{\mathcal Y}_{i+1,0}=(\widetilde{\mathcal Y}_{i,0})^-$ as for the triangle of $Y$), lifts $\widetilde a(i,n)$ of the same kind, and descents $\widetilde d(i,n)$, with
$\widetilde d(i,0)$ the adjoint of $\widetilde a(i,0)$, such that (Tr1) (with some constants $\widetilde\gamma_{i,n}\in\C$, possibly $0$) and (Tr3) of
\cref{p6:ch:def:triangle} hold. Consequently (\cref{p6:ch:lem:triangle}(a), which uses only (Tr1) and (Tr3)) the weighted chain of the first
column of grid $\widetilde Y$ is injective on $\widetilde\chX$.
\end{proposition}

\begin{proof}
The construction is that of \cref{p6:ch:ss:realisation} with the second chain: node $(i,n)$ attached to the interval $[i+1,i+n]$, blocks of
length $t-1$, base of rank $r+1$, no twist, modulus $\mathfrak b$.

\emph{(Tr3).} The first identity is the definition of $\widetilde d(i,0)$ as the adjoint (theta lift with the conjugate kernel, as for the
$Y$-triangle). The first arrow goes from rank $r+1$ to rank $r+t$, and $r+t>2(r+1)$ (indeed $r+t\ge2(r+1)+1$) because $t=5r$ and $r\ge2$;
so \cref{p6:ch:thm:rallis} applies once its hypotheses on the forms hold: the datum at the chosen places is sharp for $K(\mathfrak b)$ by the
variant of \cref{p6:ch:lem:masses}(a) after its proof, and is the vacuum elsewhere; the truncation \cref{p6:ch:lem:truncation} needs
$r+t\ge2(r+1)+1$. The point datum modulo $\mathfrak b$ is fixed by $(k,\mathrm{diag}(k,1))$ for $k\in K(\mathfrak b)$, so
$\widetilde a(i,0)R(k)=R(\mathrm{diag}(k,1))\widetilde a(i,0)$ and $\widetilde a^*\widetilde a$ preserves level $K(\mathfrak b)$; hence
$\widetilde d(i,0)\widetilde a(i,0)$ preserves the level $K(\mathfrak b)$; it also preserves the type, since $\widetilde a(i,0)$ and $\widetilde d(i,0)$ are
lifts between forms of the stated parameters (Part~III, \xlab{p3:prop:thetagen} with \xlab{p3:lem:localthetagen}, whose hypotheses hold for the parameters $P$ by
\cref{p6:ch:rem:VI50}(4) and \cref{p6:gf:tY:lem:params}; kernel convention in \cref{p6:gf:tY:ss}; the parameters of
$\widetilde\chF(i,0)$ and $\widetilde\chF(i+1,0)$ correspond under the identification of forms on $\widetilde Y^0_0$ and on the same space with
negated form, as for the $Y$-triangle). Hence $\widetilde d(i,0)\widetilde a(i,0)\widetilde\chX\subset\widetilde\chX$. Injectivity of
$\widetilde a(i,0)$ on $\widetilde\chX$ is the argument of \cref{p6:ch:thm:rallis}(ii): its proof uses only \cref{p6:ch:prop:doubling}, the
truncation \cref{p6:ch:lem:truncation} and dominated convergence, not the finite dimensionality of $\mathcal A$ assumed in the statement
of the theorem (which serves only to define $\chR$ in (i)); with it $\widetilde d\widetilde ax=0$ gives $\|\widetilde ax\|^2=0$ and $x=0$, the last
clause of (Tr3). (No Rallis operator is needed here.) The inputs of this step are those of the first-arrow Rallis formula: (Db),
(Sp) (both Part~III inputs are proved), the kernel convention of $\widetilde a(i,0)$ fixed in \cref{p6:gf:tY:ss}, Part~III's
\xlab{p3:lem:edge} and \xlab{p3:lem:localthetagen}(i)--(iii), and the citations of Part~III behind cuspidality on $\widetilde Y^0_0$ (below); none carries an open box: what they
inherit are the cited items behind (DS2) and (FJ1), (FJ2) (as listed in \cref{p6:ch:rem:injectivity}) and, in the convergence step of the Rallis formula (Step~2 of the proof of \cref{p6:ch:prop:doubling}), Borel's fundamental sets \cite[Thm.~4.5]{Borel1963} (opened; proved there).
\emph{Cuspidality on $\widetilde Y^0_0$.} The hypothesis of \cref{p6:ch:thm:rallis} on $\widetilde Y^0_0$ is that the parameter of the forms in
$\widetilde\chX$ has the large gap for the signs (so that they are cusp forms, rapidly decreasing). Part~III, \xlab{p3:prop:typeiscusp}, gives this for any space whose parameter has the large gap
for its signs. The doubled parameter of the node $\widetilde Y^0_0$ is $\pm\tilde l$, $\tilde l=2\tilde\varsigma_\tau+\one$ (\cref{p6:red:con:grids}(e); see the
paragraph after the proof of \cref{p6:red:prop:reached}), and by Part~III, \xlab{p3:lem:steepexist}(b), $\tilde l$ has gap $\Delta=2r^8$ for the signs of
$Y_0\oplus\langle1\rangle$ (gap in the sense of Part~III, \xlab{p3:subsec:lp-setting}, measured on $\tilde\lambda=\tilde l/2$), which exceeds $500(r+1)^3$
by far, so $\tilde l$ has the large gap. The gap condition of Part~III (distinct entries of the
parity of $n-1$, and $|\lambda_i-\lambda_j|$ at least the gap whenever $\varepsilon_i\neq\varepsilon_j$) is unchanged when all signs are negated and when
the parameter is negated; so it holds as well for the nodes $\widetilde\chF(i,0)$, which carry $\pm\tilde l$ on $\widetilde Y^0_0$ or on the same space with
negated form. For odd $i$ these are forms on the same group ($U(-J)=U(J)$, with the same $\Gamma$, $K_0$ and $G_\infty$, and the type kernel
$e_\lambda$ depends on the signs only through the products $\varepsilon_i\varepsilon_j$, Part~III, \xlab{p3:eq:Lambda}), so they are forms of type
$e_{\pm\tilde\lambda}$ on $\widetilde Y^0_0$. Hence \xlab{p3:prop:typeiscusp} applies (Wallach's theorem from an opened source; rapid decay proved in Part~III,
\xlab{p3:gf:siegel:decay}; the passage from $\mathrm{SU}(p,q)$ to $U(p,q)$ it uses is proved, \xlab{p3:gf:sutou}). (The alternative
avoiding cuspidality, a clean-data form of \cref{p6:ch:prop:doubling}, is not needed.)

\emph{(Tr1).} Only the existence of the commutation, with an arbitrary constant, is needed; no cost. It is proved in \cref{p6:gf:tY:ss} below,
with \cref{p6:gf:ch:lem:transport} (proved) for the first descent.
\end{proof}
\providecommand{\chF}{\mathcal F}
\providecommand{\chX}{\mathfrak X}
\providecommand{\exGL}{\mathrm{GL}}
\providecommand{\exPi}{\Pi}
\providecommand{\exq}{q}

\subsubsection*{The $\widetilde Y$-triangle: kernel convention and square law (Part~VI)}\label{p6:gf:tY:ss}

\emph{Convention (the kernel of the arrows; closes the remaining part of Part~VI).} The forms on the nodes of grid $\widetilde Y$ carry the parameter $-P$
(\cref{p6:red:con:grids}(e)); their complex conjugates carry $P$ (Part~III, \xlab{p3:prop:dsanalytic}(e)). The $\widetilde Y$-triangle is formed on the
latter: $\widetilde\chX$ and $\widetilde\chF(i,n)$ consist of forms of type $e_{P}$ for the parameters $P$ below (this is how \cref{p6:red:lem:flatonto} reads
$\widetilde\chX$, and how the formal proof forms it), and every arrow $\widetilde a(i,n)$ is a bare lift of Part~III with the kernel of $\Omega_{a,b}$, \emph{not} with
the conjugate kernel. With this convention \cref{p6:ch:rem:VI50}(4) is exactly the hypothesis of \xlab{p3:lem:localthetagen} for $\widetilde a(i,0)$, and
\cref{p6:ch:thm:rallis}(ii), the sharpness variant after \cref{p6:ch:lem:masses} and \cref{p6:ch:lem:arch} apply to $\widetilde a(i,0)$ as stated, with the
archimedean factor $A_\infty>0$ of \xlab{p3:lem:edge} for the parameters $P$ (only the injectivity (ii) is used). The descent $\widetilde d(i,0)=\widetilde a(i,0)^*$
is, by Part~III's \xlab{p3:lem:adjoint}, the transposed lift with the conjugate kernel; in the formal proof the descents are transposed lifts along left
pairs (\cref{p6:gf:tY:def} below).

\paragraph{Node data.} Write $\tilde t=t-1$ (even) and let the stem have the $r+1$ coordinates $0\le q\le r$, with $a(q)=\max(q+1-k,0)$ as in
\cref{p6:gf:ch:ss:realise}; for $q=r$, $a(r)=m$ (the extra far coordinate of $\widetilde Y^0_0$, \cref{p6:red:con:grids}(b),(e)). The node $(i,n)$ ($i+n\le m$) has
rank $\widetilde N_n=r+1+n\tilde t$ (even), signs $\varepsilon_{i,n}(q)=(-1)^{i+a(q)+\min((a(q)-i)_+,n)}$ on the stem and $+$ on the blocks $i+1,\dots,i+n$
of $\tilde t$ coordinates, and parameter
\[
P_{i,n}(q)=\tilde\varsigma(q)+\tfrac12\ \ (0\le q\le r),\qquad\text{block }i+l:\ -\kappa_{i+l}+[\tilde t],\qquad [\tilde t]=\bigl(\tfrac{\tilde t-1}2,\dots,\tfrac{1-\tilde t}2\bigr),
\]
with $\tilde\varsigma(q)=\varsigma(q)$ for $q<r$ and $\tilde\varsigma(r)=-(\kappa+(m+1)\Delta)=h-\kappa_{m+1}$. For $i=0$ these are the halved doubled parameters and the
signs of $\widetilde Y^n_0$ in \cref{p6:red:con:grids}(e) (no lowering: all ranks are even), and for $n\le1$ those of \cref{p6:ch:rem:VI50}(4). The spaces:
$\widetilde{\mathcal Y}_{0,n}=\widetilde Y^n_0$, $\widetilde{\mathcal Y}_{i+1,0}=(\widetilde{\mathcal Y}_{i,0})^-$ as in \cref{p6:gf:ch:ss:realise}, the other nodes the standard
diagonal spaces with these signs; $\widetilde\chF(i,n)$ the forms of type $e_{P_{i,n}}$ of all levels on $\widetilde{\mathcal Y}_{i,n}$, and $\widetilde\chX\subset\widetilde\chF(0,0)$ those of
level $K(\mathfrak b)$. The coordinate $q=r$ is a large coordinate with $\ell=m+1$ in the notation of \cref{p6:ch:rem:VI50}: $\tilde\varsigma(r)+\kappa_j=(2(j-m-1)+1)h$.
Hence every statement on stem coordinates in \cref{p6:gf:ch:ss:realise} holds for $q=r$ as well, and the gap estimate \eqref{p6:gf:ch:eq:gap} holds for
$\pm P_{i,n}$ verbatim ($\widetilde N_n\le n_m$; a stem entry and a block entry are at distance $\ge h-\frac{\tilde t}2-\frac12$).

\paragraph{Characters.} $\tilde\nu_j=\mu^0_j$ (no twist), $\tilde{\mathsf a}_j(p)=\mu^0_j\upsilon^{\lfloor p/2\rfloor}$, $\tilde{\mathsf b}_i(p)=(\mu^0_{i+1})^{-1}\upsilon^{\lceil p/2\rceil}$.
The arrow $\widetilde a(i,n)$ is the bare lift for $(\widetilde{\mathcal Y}_{i,n},\widetilde{\mathcal Y}_{i,n+1})$ carrying $\tilde{\mathsf a}_{i+n+1}$ (Part~III's rule
\xlab{p3:def:weilrep}(c) for the edge character $\mu^0_{i+n+1}$ of the vertical edges of grid $\widetilde Y$, \cref{p6:red:ss:grids}), with a joint harmonic
$\widetilde P^{\mathrm a}_{i,n}$, the point datum $\mathbf 1_\iota$ modulo $\mathfrak b$ at the chosen places and the vacuum elsewhere; the left pair at $(i,n)$ is
$(\widetilde{\mathcal Y}_{i+1,n},\widetilde{\mathcal Y}_{i,n+1})$, carrying $\tilde{\mathsf b}_i$.

\begin{lemma}[\NumberTag{AUT}\enspace parameter correspondence in the $\widetilde Y$-triangle]\label{p6:gf:tY:lem:params}
For $i+n<m$, (M1)--(M3) of \xlab{p3:lem:localthetagen} and the gap of \xlab{p3:prop:thetagen} hold (a) for $(\widetilde{\mathcal Y}_{i,n},\widetilde{\mathcal Y}_{i,n+1})$,
$\tilde{\mathsf a}_{i+n+1}$, $(P_{i,n},P_{i,n+1})$; (b) for the left pair, $\tilde{\mathsf b}_i$, $(-P_{i+1,n},-P_{i,n+1})$.
\end{lemma}

\begin{proof}
As \cref{p6:gf:ch:lem:params}, with $t$ replaced by $\tilde t$ and no parity shifts: all ranks are even, so in (a) $\xi=P_{i,n}+\kappa_j$, $\xi'=P_{i,n+1}+\kappa_j$
($j=i+n+1$), and in (b) $\xi=-P_{i+1,n}-\kappa_{i+1}$, $\xi'=-P_{i,n+1}-\kappa_{i+1}$. The stem entries are $\pm(\tilde\varsigma(q)+\frac12+\kappa_j)$ on both sides; the blocks
match as there, with the new block $[\tilde t]$ (in (b) it is the block $i+1$ of $\widetilde{\mathcal Y}_{i,n+1}$). In (M3) the stem entries are
$\tilde\varsigma(q)+\kappa_j+\frac12$, of absolute value $\ge h-\frac12$ and of the sign of $\tilde\varsigma(q)+\kappa_j$, and the sign rule is the one verified there
(the signs have the same formula). (M1) and the gap of \xlab{p3:prop:thetagen}: as there.
\end{proof}

So joint harmonics $\widetilde P^{\mathrm a}_{i,n}$ (lifts) and $\widetilde P^{\mathrm d}_{i,n}$ (left pairs, from $\overline{e_{P_{i+1,n}}}$ to $\overline{e_{P_{i,n+1}}}$) are edges
(\cref{p6:ex:ss:square}), independent of everything but $(i,n)$; this also checks the edge hypotheses (M1)--(M3) for the grid edges of the first column of
$\widetilde Y$ ($i=0$; cf.\ \cref{p6:red:ss:grids}, ``Moves'').

\begin{definition}[descents of the $\widetilde Y$-triangle]\label{p6:gf:tY:def}
With the notation of \cref{p6:gf:ch:ss:realise} for the modulus $\mathfrak b$ (the ring $R_{\mathfrak b}=\cO_E/\mathfrak b=\prod_{w\in S}\cO_w/w^b$), let
$\widetilde\theta^\vee_{i,n}[\Psi]$ be the transposed lift for the left pair at $(i,n)$ with the datum $\mathrm{mod}_{\mathfrak b}(\Psi,\widetilde P^{\mathrm d}_{i,n})$. By the
argument of \cref{p6:gf:ch:lem:firstdescent} (Part~III's adjunction and transport, and \cref{p6:gf:ch:lem:transport} for the point datum modulo $\mathfrak b$, which
that lemma covers) there are $\widetilde\Psi_{0,i}$ on $M_{\widetilde N_1\times\widetilde N_0}(R_{\mathfrak b})$ and $\tilde\lambda_i\in\C$ with
$\widetilde a(i,0)^*=\tilde\lambda_i\widetilde\theta^\vee_{i,0}[\widetilde\Psi_{0,i}]$. Put $\tilde e(i,0)=\widetilde\Psi_{0,i}$, $\tilde e(i,n+1)=\tilde e(i,n)^+$ (\cref{p6:ex:cor:forms}(ii),
valid over the finite ring $R_{\mathfrak b}$), and $\widetilde d(i,n)=\tilde\lambda_i\widetilde\theta^\vee_{i,n}[\tilde e(i,n)]$. So $\widetilde d(i,0)=\widetilde a(i,0)^*$.
\end{definition}

\begin{proof}[Proof of (Tr1) in \cref{p6:ch:prop:tildetriangle}]
Let $i+n+1<m$, $U_1=\widetilde{\mathcal Y}_{i,n+1}$, $U_2=\widetilde{\mathcal Y}_{i+1,n+1}$, $A=\widetilde{\mathcal Y}_{i,n+2}$, $A'=\widetilde{\mathcal Y}_{i+1,n}$. We check the
hypotheses of \cref{p6:ex:thm:onesquare} for the one-element family $(\nu_\square,\mathfrak b,\chi)$, $\nu_\square=(\mu^0_{i+n+2}/\mu^0_{i+1})^{-1}$.

\emph{Ranks:} $\rk U_1+\rk U_2=2\widetilde N_{n+1}=\widetilde N_n+\widetilde N_{n+2}$, $\rk A-\rk A'=2\tilde t$; so $e=\tilde t=t-1$ (this is item (1) of
\cref{p6:ex:rem:tildeY}), and the index sets have the shape of \cref{p6:ex:cor:operator} ($B$ the block $i+n+2$). \emph{Signs:} the identity
$\exq(U_1)+\exq(U_2)=\exq(A)+\exq(A')$ is proved coordinatewise exactly as in \cref{p6:gf:ch:lem:squarehyp} (the stem now includes $q=r$); $\exq(W)\le2(r+1)$.
\emph{Range and weight:} $n_W=2\widetilde N_{n+1}\ge2(r+1)+2\tilde t\ge4(r+1)+2\ge2\exq(W)+2$ (as $\tilde t=5r-1\ge r+2$), and $n_W\le2(r+1)+2m\tilde t\le4h\le
2\mu$ with $\mu=\kappa_{i+n+2}-\kappa_{i+1}=2(n+1)h$. \emph{Characters:} the pairs $(U_1,A)$, $(A',U_2)$ carry $\tilde{\mathsf a}_{i+n+2}$ and $(U_2,A)$, $(A',U_1)$ carry
$\tilde{\mathsf b}_i$; for $p+q=n_W$, $\tilde{\mathsf a}(p)\tilde{\mathsf b}(q)=(\mu^0_{i+n+2}/\mu^0_{i+1})\upsilon^{n_W/2}=\nu_\square^{-1}\upsilon^{n_W/2}$.
\emph{Tameness:} $\nu_\square$ has weight $\mu$ and tame part $\omega^{-(n+1)}$, non-trivial exactly at the chosen places, which are the places of
$\mathfrak b$ ($\omega_w$ has order $q_2>2m$; $\omega$ is trivial off the chosen places); so $\nu_\square$ is tame of weight $\mu$ for $(\mathfrak b,\chi)$ with
$\chi(x)=\prod_{w\in S}\omega_w^{-(n+1)}(x\bmod w)$ (\cref{p6:ex:def:tame}: the definition uses only the residue characters, so it makes sense for the
non-squarefree $\mathfrak b$). These are items (2), (3) of \cref{p6:ex:rem:tildeY}. \emph{Non-squarefree modulus:} \cref{p6:ex:thm:onesquare} and
\cref{p6:ex:cor:operator} hold for $\mathfrak b$ by \cref{p6:ex:rem:tildeY}(2) (only the Fourier form (iii) needs fields, and it is not used: (Tr2) is not needed
for the $\widetilde Y$-triangle). \emph{Edges:} \cref{p6:gf:tY:lem:params}, (a) at $(i,n+1)$ and $(i+1,n)$, (b) at $(i,n+1)$ and $(i,n)$, as in
\cref{p6:gf:ch:lem:squarehyp}.

So \cref{p6:ex:thm:onesquare} gives $\tilde\kappa_{i,n}$ and $\tilde c_{i,n}\neq0$, and \cref{p6:ex:cor:operator} gives, for every $y_0$,
$\#\exGL_{A_0}(R_{\mathfrak b})\,\widetilde a(i+1,n)\widetilde\theta^\vee_{i,n}[\delta_{y_0}]=(\tilde\kappa_{i,n}/\tilde c_{i,n})\#\exGL_{N\sqcup B}(R_{\mathfrak b})\sum_x\delta_{y_0}^+(x)
\widetilde\theta^\vee_{i,n+1}[\delta_x]\widetilde a(i,n+1)$. Here $\#\exGL_{\widetilde N}(R_{\mathfrak b})=[K_0:K(\mathfrak b)]$ in rank $\widetilde N$ (reduction $K_0\to\exGL_{\widetilde N}(R_{\mathfrak b})$
is onto with kernel $K(\mathfrak b)$; $K_0=\exGL_{\widetilde N}(\cO_w)$ at the split chosen places), i.e.\ $\widetilde w_n$ and $\widetilde w_{n+2}$. Multiplying by
$\tilde\lambda_i\tilde e(i,n)(y_0)$ and summing over $y_0$, exactly as in the proof of \cref{p6:ch:prop:laws}(ii) in \cref{p6:gf:ch:ss:realise}:
\[
\widetilde w_n\,\widetilde a(i+1,n)\,\widetilde d(i,n)=\widetilde\gamma_{i,n}\,\widetilde w_{n+2}\,\widetilde d(i,n+1)\,\widetilde a(i,n+1),\qquad\widetilde\gamma_{i,n}=\tilde\kappa_{i,n}/\tilde c_{i,n},
\]
which is (Tr1). The maps go between the stated spaces by (E1), (E3) of the edges, and the weights $\widetilde w_n$ are positive; with (Tr3) (above) the data form
a triangle in the sense of \cref{p6:ch:def:triangle} except for (Tr2), which is not claimed.

\emph{Dependencies, exactly.} \cref{p6:ex:thm:onesquare}, \cref{p6:ex:cor:operator}, \cref{p6:ex:cor:forms}(ii) and \cref{p6:ex:rem:tildeY}(2) (\cref{p6:sec:exchange}, no box, with the base items listed in \cref{p6:ch:rem:injectivity}); the edge property of joint
harmonics (no box; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2));
\cref{p6:gf:ch:lem:transport} for the first descent (proved, Part~VI) and Part~III's \xlab{p3:lem:doubling}(a) (proved), \xlab{p3:lem:adjoint}
(proved). The three hypotheses of \cref{p6:ex:rem:tildeY}(3) are the checks above.
\end{proof}
 
\subsection{Factorisation of the chain determinant (TC2.6)}\label{p6:ch:ss:factorisation}

\paragraph{Normalisations.} We use the following normalisations; (N1), (N2) are Part~III's, (N3) is the definition of the single lift (to be
matched with \cref{p6:sec:singlelift} and Part~III, \xlab{p3:sec:theta}).
\begin{enumerate}[label=(N\arabic*)]
\item $\Theta_\xi=(C^{(0)}_m)^\flat$ on $V$, with values in algebraic forms on $Y_m$ of level $J_m(\xi)$ and character $\chi_\xi$ (Part~III, \xlab{p3:sec:theta}): $J_m(\xi)$ is
 principal at the chosen places and, at $w\in Q(\xi)$, the block upper triangular matrices modulo $w$ with diagonal blocks of sizes $r,t,\dots,t$.
\item For algebraic forms $\phi,\psi$ of level $K$ and weight of dimension $d$ on a definite space, with $\phi^\natural$ the corresponding forms of type
 $e_\lambda$ (Part~III, Lemma (Type-$e_\lambda$ forms on a definite group)),
 \begin{equation}\label{p6:ch:eq:alg}
 \langle\phi,\psi\rangle=d\,[K_0:K]\,\langle\phi^\natural,\psi^\natural\rangle_{\mathrm{Pet}} .
 \end{equation}
 Indeed, with $G_\infty$ of mass $1$ and $\vol(K)=[K_0:K]^{-1}$, the Petersson product is a class sum of $\vol(K)\int_{G_\infty}\overline{\langle
 v^+,\rho(x^{-1})\phi(g_c)\rangle}\langle v^+,\rho(x^{-1})\psi(g_c)\rangle dx=\vol(K)d^{-1}\langle\phi(g_c),\psi(g_c)\rangle$ (Schur orthogonality;
 the class sum carries the weights $1/\#(\Gamma\cap g_cKg_c^{-1})$, which are not $1$ for the levels $J_\cV(\vartheta)$ of the single lifts,
 \cref{p6:sl:ss:conv}); this is Part~III's \xlab{p3:lem:defalg} with its weighted class sum, and makes the constant $c_{d,K}$ explicit.
\item The $j$-th single lift at a twist $\vartheta$ is $u_{j,\vartheta}y=(\theta_{\varphi^{(j)}}y)^\flat$, the bare lift with the inclusion datum at the
 chosen places and the block datum of \cref{p6:ch:lem:masses}(b) at $Q(\vartheta)$ ($\psi$ the tame part of $\mu^0_j\vartheta$ on $Q(\vartheta)$, i.e.\ that of $\vartheta$, since $\mu^0_j$ is tamely trivial off the chosen places), read as an
 algebraic form on $\cV_j$ of level $J_{\cV}(\vartheta)$, which at $w\in Q(\vartheta)$ is the parahoric subgroup of type $(r,t)$, of index
 $\chi_{r+t}(q_w)/(\chi_r(q_w)\chi_t(q_w)q_w^{rt})$.
\end{enumerate}

\begin{lemma}[\NumberTag{ALG}\enspace the level factors cancel]\label{p6:ch:lem:levels}
For $\xi\in\Tm$ put
\[
\Lambda(\xi)=\frac{[K_0:J_m(\xi)]\;w_0(\xi)\,w_1(\xi)^m\;\bigl(w_0(\xi)\chmass_{\mathrm{incl}}(\xi)\bigr)^m}{w_m(\xi)\;\prod_{j=1}^m[K_0:J_{\cV}(\xi^j)]\,\chmass_{\mathrm{bl}}(\xi^j)},
\]
where $\chmass_{\mathrm{incl}}(\xi)=\prod_{w\in S\cup Q(\xi)}q_w^{-r(r+t)}\chi_r(q_w)^{-1}$ is the mass of the datum of the first arrows (so that
$w_0\chmass_{\mathrm{incl}}=\prod_{w\in S\cup Q(\xi)}q_w^{-r(r+t)}$) and
$\chmass_{\mathrm{bl}}(\vartheta)=\prod_{w\in S}q_w^{-r(r+t)}\chi_r(q_w)^{-1}\prod_{w\in Q(\vartheta)}\chi_r(q_w)q_w^{-r^2}$ is the mass of the datum of the
single lift. Then $\Lambda(\xi)=\Lambda(1)\,\Nm Q(\xi)^{-u}$ with $u=rmt+t^2m(m-1)/2$.
\end{lemma}

\begin{proof}
Every factor is a product over the chosen places and over $w\in Q(\xi)$ ($Q(\xi^j)=Q(\xi)$). The factors at the chosen places do not depend on
$\xi$; they give $\Lambda(1)$. Fix $w\in Q(\xi)$, $q=q_w$, $\chi_n=\chi_n(q)$, $N_n=r+nt$. The local factors are: $[K_0:J_m]_w=\chi_{N_m}/(\chi_r\chi_t^mq^u)$
(the block upper triangular group modulo $w$ with blocks $r,t,\dots,t$ has order $\chi_r\chi_t^mq^u$, $u=rmt+t^2\binom m2$ the dimension of its
unipotent radical); $w_n$: $\chi_{N_n}$; $w_0\chmass_{\mathrm{incl}}$: $q^{-r(r+t)}$; $[K_0:J_{\cV}]_w\chmass_{\mathrm{bl},w}=\frac{\chi_{r+t}}{\chi_r\chi_tq^{rt}}\cdot\chi_rq^{-r^2}=
\frac{\chi_{r+t}}{\chi_tq^{rt+r^2}}$. Hence the local factor of $\Lambda$ is
\[
\frac{\chi_{N_m}}{\chi_r\chi_t^mq^u}\cdot\frac{\chi_r\chi_{N_1}^m}{\chi_{N_m}}\cdot q^{-mr(r+t)}\cdot\Bigl(\frac{\chi_tq^{rt+r^2}}{\chi_{N_1}}\Bigr)^m
=q^{-u-mr(r+t)+m(rt+r^2)}=q^{-u}.
\]
\end{proof}

\begin{proof}[Proof of \cref{p6:thm:factorisation}]
By \cref{p6:prop:Dzero} we may assume $D\ge1$; for $D=0$ the statement holds with $c=1$ ($Z=Z_j=1$, empty determinants). Fix $\xi\in\Tm$.

\emph{Injectivity.} By \cref{p6:ch:prop:laws} the data of \cref{p6:ch:ss:realisation} form a triangle; by \cref{p6:ch:lem:triangle}(a) the chain
$C^{(0)}_m$ is injective on $\chX=\cA_\varsigma(Y_0)\supset V$, and $\flat$ is a bijection (Part~III), so $\Theta_\xi$ is injective on $V$. Hence
$Z(\xi)=\det(\Theta_\xi^*\Theta_\xi|V)>0$.

\emph{The Gram form of the chain.} Apply \cref{p6:ch:lem:triangle}(b) with $i=0$, $n=m$, $U=V$, $s$ the inclusion, and
$S_i=A_i\,w_0\chmass_{\mathrm{incl}}\,\chR_{i+1}(\xi^{i+1})|_V$; the hypothesis on $S_i$ is \cref{p6:ch:prop:laws}(i) (with $d(i,0)=a(i,0)^*$:
$w_0\langle a j_ix,aj_iy\rangle=w_0\langle x,a^*ay\rangle$), and $S_i$ preserves $V$ (\cref{p6:ch:lem:hecke}). By (N1), (N2),
\begin{align*}
\langle\Theta_\xi x,\Theta_\xi y\rangle&=d_m[K_0:J_m(\xi)]\langle C^{(0)}_mx,C^{(0)}_my\rangle\\
&=d_m[K_0:J_m(\xi)]\,\kappa(\xi)\,\frac{w_0w_1^m}{w_m}\,(w_0\chmass_{\mathrm{incl}})^m\Bigl(\prod_iA_i\Bigr)\Bigl\langle x,\prod_{j=1}^m\chR_j(\xi^j)\,y\Bigr\rangle
\end{align*}
for $x,y\in V$, $d_m$ the dimension of the weight on $Y_m$. Taking determinants on $V$,
\[
Z(\xi)=\Bigl(d_m\prod_iA_i\,\kappa(\xi)\,[K_0:J_m]\frac{w_0w_1^m}{w_m}(w_0\chmass_{\mathrm{incl}})^m\Bigr)^D\prod_{j=1}^m\det\bigl(\chR_j(\xi^j)\bigm|V\bigr).
\]

\emph{The single lifts.} By (N3), (N2) with the dimension $d'$ of the weight on $\cV_j$, and \cref{p6:ch:thm:rallis} on $\cG(W_j)$ (cusp forms of type
$e_\varsigma$, level $\Kpr$, which is the level $J$ of the block datum, sharp by \cref{p6:ch:lem:masses}):
$\langle u_{j,\xi^j}x,u_{j,\xi^j}y\rangle=d'[K_0:J_{\cV}(\xi^j)]A'_j\chmass_{\mathrm{bl}}(\xi^j)\langle x,\chR_j(\xi^j)y\rangle$ on $\cG(W_j)$, with $A'_j\neq0$
independent of $\xi$. Since $\dim\cG(W_j)=D$ and $\det(\chR_j(\xi^j)|\cG(W_j))=\det(\chR_j(\xi^j)|V)$ (\cref{p6:thm:transfer}),
\[
Z_j(\xi^j)=\bigl(d'[K_0:J_{\cV}(\xi^j)]A'_j\chmass_{\mathrm{bl}}(\xi^j)\bigr)^D\det\bigl(\chR_j(\xi^j)\bigm|V\bigr),
\]
and $Z_j(\xi^j)>0$ by injectivity (\cref{p6:ch:thm:rallis}(ii)), so $\det(\chR_j(\xi^j)|V)\neq0$.

\emph{The quotient.} Dividing, $Z(\xi)=c_0(\xi)^D\prod_jZ_j(\xi^j)$ with
\[
c_0(\xi)=\kappa(\xi)\,\Lambda(\xi)\,\frac{d_m\prod_iA_i}{d'^{\,m}\prod_jA'_j}=\kappa(\xi)\,\Lambda(1)\,\Nm Q(\xi)^{-u}\,\frac{d_m\prod_iA_i}{d'^{\,m}\prod_jA'_j}
\]
by \cref{p6:ch:lem:levels}. As $Z(\xi)$ and all $Z_j(\xi^j)$ are positive, $c_0(\xi)^D>0$ and $Z(\xi)=|c_0(\xi)|^D\prod_jZ_j(\xi^j)$; put $c=c_0$. By
\cref{p6:ch:cor:trianglecost} ($V\neq0$), $\kappa$ is non-zero and costs $m(m-1)/2$ squares; $\Nm Q^{-u}$ costs $0$ squares (\cref{p6:ch:lem:costs}(b));
the remaining factor is a non-zero constant. By \cref{p6:ch:lem:costs}(a), $c$ costs $m(m-1)/2\le m^2$ squares.
\end{proof}

\begin{remark}[status of the injectivity of $\Theta_\xi$]\label{p6:ch:rem:injectivity}
The injectivity of $\Theta_\xi$ on $V$ for every $\xi\in\Tm$, which Part~II assumes in its interface (\xlab{ass:interface}, (SA1)) and
which Part~III does not prove (\xlab{p3:rem:notproved}), is the paragraph ``Injectivity'' of the proof of \cref{p6:thm:factorisation}. It
uses only (Tr1) and (Tr3) of the triangle of \cref{p6:ch:ss:realisation} and the triangle lemma \cref{p6:ch:lem:triangle}(a) (pure linear
algebra); it does not use (Tr2), the costs, $D\ge1$, regular families, or the transfer theorem. Its full set of inputs is:
(Tr1), \cref{p6:ch:prop:laws}(ii) (proved in \cref{p6:gf:ch:ss:realise} with \cref{p6:gf:ch:lem:transport} on the
first descent, Part~III's \xlab{p3:lem:doubling}(a) and \xlab{p3:lem:adjoint}), whose input is the square law \cref{p6:ex:cor:operator} $\Leftarrow$ \cref{p6:ex:thm:onesquare}
(proved, Part~VI), whose proof takes $\kappa$ from \cref{p6:ex:lem:kappa} and so uses the edge property (E2) of its edges, i.e.\ Part~III's
\xlab{p3:lem:localthetagen}(iv) (proved there), and (E1) (\xlab{p3:lem:localthetagen}(i)), $\Leftarrow$ the exchange identity
\cref{p6:ex:thm:exchange}, proved in \cref{p6:sec:exchange} (no box; it inherits the opened (BV1), (BV3) of Part~VI (Weil, Ramakrishnan--Valenza), (TB1) = (W) and (BV5);
(I) of Part~VI, (BV2), (BV4) of Part~VI and (TB2), (TB3) of Part~VI are proved (\cref{p6:gf:ct:I:main}, \cref{p6:gf:alt:lem:weak}, \cref{p6:gf:van:lem:iwasawa}, \cref{p6:gf:quot:main} with the
opened Ramakrishnan--Valenza and Borel's Lemma~5.5, Part~VI); through \cref{p6:ex:lem:constant} (Part~VI) only Part~III's \xlab{p3:gf:lem:hermbasis}
(proved) and strong approximation for the field $E^+$ (Weil, opened); \cref{p6:rem:inherits}(4))
(even with constant $\kappa=0$ the commutation is a non-trivial identity); and (Tr3), \cref{p6:ch:prop:laws}(i), which is proved from
\cref{p6:ch:thm:rallis}(ii), hence rests on Part~III's \xlab{p3:lem:edge} and \xlab{p3:lem:localthetagen}(i)--(iii) (Part~III and
Part~III, proved in Part~III with no open box, from the following cited items: \xlab{p3:lem:edge} uses \xlab{p3:prop:dsfacts}(d) (only the integrability of
$c_\lambda$) and (e), and \xlab{p3:lem:localthetagen}(iii), whose proof goes through the positivity lemma \xlab{p3:gf:dspos}; so it rests on
Flensted-Jensen's formula (base items (FJ1), (FJ2) of \xlab{p3:gf:fj}, proved in Part~III, from \cite[Prop.~7.4, Thm.~7.10]{FlenstedJensen1980}), the passage from
$\mathrm{SU}(p,q)$ to $U(p,q)$ in \xlab{p3:prop:dsfacts} being proved, \xlab{p3:gf:sutou}; \xlab{p3:lem:localthetagen}(i), (ii) rest in addition on the base item (DS2),
rigidity (proved in Part~III, by the formalisation's route, from (DS1) and \xlab{p3:prop:dsfacts}(a),(b); see \cref{p6:rem:inherits}(2)); the Fock-model items (F1), (F2) are proved, Part~III); the archimedean factor $A_\infty\neq0$, \cref{p6:ch:lem:arch}, with the hypotheses (M1)--(M3) checked in \cref{p6:ch:rem:VI50}(1)), on the
doubling interface (Db) = Part~III's \xlab{p3:lem:doubling} ((a) and (b) proved there, Part~III), on (Sp) = Part~III's \xlab{p3:gf:lem:splitplace}
(proved, Part~III), together with Part~III's cuspidality of forms of
type $e_\varsigma$ (\xlab{p3:prop:cuspidal}; Wallach's theorem from an opened source, rapid decay proved there) and Part~III's \xlab{p3:cor:transferdet}(b) (only its first assertion, whose proof does not use the transfer theorem; used only to see that $d(i,0)a(i,0)$ preserves
$\chX$). \Cref{p6:ch:lem:sameseries} is not needed for injectivity. Behind every use of Part~III's Weil-representation formulas
\xlab{p3:lem:weilformulas}(W1)--(W4) (in \cref{p6:ch:lem:masses} and \cref{p6:ch:prop:laws}(i)) stand Part~III's base items (B1)--(B5) of
\xlab{p3:gf:lem:base}, proved ((B3) through \xlab{p3:gf:lem:globalsplit}, (B5) = \xlab{p3:gf:lem:splitplace}). So no Part~III box stands behind the injectivity; it inherits
the cited items behind (DS2) and (FJ1), (FJ2) (\cref{p6:rem:inherits}(2)), Borel's fundamental sets in the convergence step of the Rallis formula (Step~2 of the proof of \cref{p6:ch:prop:doubling}; \cite[Thm.~4.5]{Borel1963}, opened, proved there) and,
through the edges of the realisation, uses the item (DSc) of \xlab{p3:prop:dsanalytic}(e), proved in Part~III, \xlab{p3:gf:sutou}(vii) (for $\mathrm{SU}(p,q)$ from Atiyah--Schmid's character formula,
\xlab{p3:gf:dsparam:facts}(v), and for $U(p,q)$ by the same lemma; \cref{p6:rem:inherits}(2)). It does not use Part~III's transfer
theorem
(\xlab{p3:sec:transfer}, including the description of the formal proof's route in \xlab{p3:subsec:leanroute}).
\end{remark}

\begin{remark}[comparison with the formal proof]\label{p6:ch:rem:lean}
The argument is that of both editions of the formal proof. The compact edition transfers the determinants through a rigidity statement
proved with Galois representations; here the transfer is Part~III's (\xlab{p3:thm:transfer}). The readable edition states the scalar as
$c(\xi)=C\,\Nm Q^{e/2}\prod_{1\le i<j\le m}\rho_{ij}(\xi)$, each $\rho_{ij}$ a product of $t$ ratios of Hecke values: this is the explicit
form of ``$m(m-1)/2$ squares, each of $t$ ratios''.
\end{remark}
\providecommand{\exGL}{\mathrm{GL}}
\providecommand{\exMat}[2]{\mathrm{M}_{#1\times #2}}
\providecommand{\exO}{\widehat{\mathcal O}}
\providecommand{\exR}{R_{\mathfrak m}}
\providecommand{\exS}{S(\mathfrak m)}
\providecommand{\exPi}{\Pi}
\providecommand{\exI}{\mathcal I}
\providecommand{\exstd}{\mathrm{st}}
\providecommand{\exH}{\mathbb H}
\providecommand{\exq}{q}
\providecommand{\exmom}{\operatorname{mom}}
\providecommand{\exvol}{\operatorname{vol}}
\providecommand{\exdiag}{\operatorname{diag}}
\providecommand{\exCT}{\operatorname{CT}}
\providecommand{\exlg}{\mathrm{lg}}
\providecommand{\exsm}{\mathrm{sm}}

\section{The exchange identity and the square law (TC2.2--TC2.3)}\label{p6:sec:exchange}

\emph{What is proved.} This section proves the exchange identity (\cref{p6:thm:exchange}) and the square law for one
square of lifts and descents (\cref{p6:thm:onesquare}). The exchange identity says: if $W$ has rank $n=\rk\cV+\rk\cV'$, with
$\rk\cV=\rk\cV'+2e$ and few negative signs, then the theta lift to $U(W)$ of a character of $U(\cV)$ and the theta lift of a
character of $U(\cV')$ coincide, on matched ramified data, up to one constant $c$ whose modulus is $|c|^2=C\,\exPi(\nu,e)$,
a product of partial Hecke $L$-values at $1,\dots,e$ and of residue-field norms, with $C$ independent of the character. The
square law is the same statement read on forms on two groups $U(U_1)$, $U(U_2)$ with $W=U_1\oplus U_2$: lifting through the
larger group $U(\cV)$ and descending, or descending through the smaller group $U(\cV')$ and lifting, gives the same map up to
a factor $\kappa/c$, with $\kappa$ free of the character. We also derive the three finite-ring forms of the square law in which
\cref{p6:sec:chain} (the triangle) and \cref{p6:sec:reduction} (the crude rows) consume it (\cref{p6:ex:cor:forms}).

\emph{Why it is needed.} The chain $Y_0\to Y_1\to\dots\to Y_m$ consists of $m$ lifts, and all but the first in each row of the
triangle of \cref{p6:sec:chain} lie outside Weil's convergent range, where Rallis's inner product formula is not available.
The exchange identity replaces it: it moves a lift past a descent at the price of one constant whose twist dependence is a
ratio of $L$-values, which ``costs one square'' (\cref{p6:def:costs,p6:lem:costs}). This is the mechanism of \emph{cost
control}: every twist-dependent constant created by moving lifts is controlled by $L$-values whose heights are bounded by the
regular family (T3).

\emph{What it depends on.} The Weil representation and theta kernels of Part~III, \xlab{p3:sec:theta} (Weil data $\jmath$, the Weil idele
$\alpha$, the splitting character $\upsilon$); Part~III's model of the Weil representation and its
zero terms along isotropic splittings (Part~III, \xlab{p3:gf:lem:levilaw}; Part~IV, \xlab{IV:lem:A3isotropic}), and Schr\"odinger models at finite places and on
Schwartz--Bruhat data; the Hecke $L$-function of $x\mapsto\nu(x/\bar x)$ at the integers $z\ge1$ (finite and non-zero there, and holomorphic near $z=1$, from Neukirch and \cref{p6:red:lem:Lone}, see the paragraph after \eqref{p6:ex:eq:Pi}; the Tate integral that produces it is evaluated in this Part, following Tate's thesis \cite{Tate1950} as a model, not as an input); Witt's extension theorem for hermitian forms over the field $E$ (Scharlau \cite[Ch.~7, Thm.~9.1, p.~265]{Scharlau1985}, a hermitian space over $E$ being a quadratic space in the sense used there,
\cite[Ch.~7, Lemma~6.5(iii), p.~260]{Scharlau1985}, the involution being of the second kind; due to Witt
\cite{Witt1937} for quadratic forms);
and two analytic facts about convergence and Fourier coefficients of theta integrals outside Weil's range, which are stated
precisely and proved below (\cref{p6:ex:lem:tb}, \cref{p6:ex:prop:vanishing}). The classical statements used without proof are the base items
listed in \cref{p6:rem:inherits}. Nothing from Theorem~B is used.

\emph{Main idea.} (1) At the ``top of the tower'', where $\cV=\cV'\oplus W_1$ and $W$ is $W_1$ plus hyperbolic planes, both
theta integrals have the same Fourier coefficients along the centre of a Siegel-type parabolic, because the coefficients of
both reduce, by unfolding, to one period over $[U(W_1)]$, which is the equal-rank theta integral of $W_1$; the remaining
(singular or non-negative) coefficients vanish. (2) Hyperbolic planes are removed one at a time by taking the constant term
along an isotropic line: on the large side the nonzero isotropic vectors form one orbit and unfold to a Tate integral that
produces the factor $L^S(e+1,\nu)$; on the small side only the zero vector contributes. (3) Identities proved for standard data
extend to all partner data, because the difference of the two sides is an equivariant map of the datum, and a stable space of
data that contains one standard datum contains all partners. (4) The equal-rank constant is one non-zero number for all
characters, because its square is a product of two exchange constants of opposite exponents, $e$ and $-e$. (5) The square law
follows from the exchange identity for $U_1\oplus U_2$ by integrating against forms on $U_1$ and $U_2$ (a see-saw in the sense of Kudla \cite{Kudla1984}).

\emph{Where it is used.} \Cref{p6:thm:onesquare} (in the forms of \cref{p6:ex:cor:forms}) is used in \cref{p6:sec:chain} for
the squares of the triangle (\cref{p6:lem:triangle}) and in \cref{p6:sec:reduction} for the crude rows (\cref{p6:thm:auxforms});
\cref{p6:thm:exchange} is used directly in \cref{p6:sec:singlelift} (comparison forms, ``three exchanges'').

\emph{Relation to the formal proof and to the literature.} The statements are those of the compact edition of the formal proof (exchange
theorem, one square, square law); the proof follows the decomposition of both editions (top of the tower, removing planes,
partners, equal-rank constant). Equalities between theta lifts of characters of complementary groups are known for trivial
characters --- the Siegel--Weil formula in Weil's convergent range \cite[Thm.~5, pp.~76--77]{Weil1965} and its regularised forms
(Kudla--Rallis \cite{KudlaRallis1994}; for unitary groups Ichino \cite[Thms.~4.1 and~4.2, p.~253]{Ichino2004},
where Thm.~4.2 is the equal-rank case $m=n$) --- and, for some non-trivial characters of low-rank orthogonal groups, by Snitz
\cite{Snitz2007}; the second term identity
of Gan--Qiu--Takeda \cite{GanQiuTakeda2014} is a different statement (it concerns the Eisenstein side modulo the image of an intertwining operator). We
found no published statement of the present identity with ramified characters and partner data; its proof is therefore given
here. The tower property along an isotropic line is due to Rallis for cusp forms \cite[Thm.~I.1.1]{Rallis1984}; unitary case
Wu \cite[Prop.~3.1]{Wu2013} (numbering as in arXiv:1409.0770v1); here the lifted object is a character and the isotropic orbit survives as a
Tate integral, so the computation is redone (\cref{p6:ex:prop:CTlarge}).

\subsection{Setting}\label{p6:ex:ss:setting}

\paragraph{Spaces.} Hermitian spaces are encoded as in Part~III, \xlab{p3:sec:spaces}: a space $V$ of rank $r$ with index set $I_V$ is a pair
$(J,x)$ with $J\in M_r(E)$ hermitian and $x\in\exGL_r(\bbA_E)$ such that $x^*Jx=\exdiag(\varepsilon_V)$ at every infinite place
$\tau\in\Phi$ and $x^*Jx=1$ at every finite place. The \emph{signs} $\varepsilon_V\in\{\pm1\}^{I_V}$ are the same at every
$\tau$; the \emph{negative index} is $\exq(V)=\#\{i:\varepsilon_V(i)=-1\}$. The lattice $x_f\exO^{\,r}$ is unimodular; $G_V=U(V)$
is a unitary group over $E^+$, $[U(V)]=\Gamma_V\backslash G_V(\bbA)$ with the quotient measure of Part~III (for $r=0$ a point of
mass one). $V\oplus V'$ is the orthogonal sum, $V^-$ the space with the opposite signs, and $\exH$ the hyperbolic plane with its
standard frame. All spaces in this section have signs; ``rank'' and ``negative index'' are the only invariants that enter
the hypotheses.

\paragraph{Splittings.} A \emph{splitting} of $V$ over $V_0$ along an index set $p$ is a decomposition $V=(\ell E^p\oplus
kE^p)\perp iV_0$ with isotropic frames $\ell,k$, $\ell^*Jk=1$, and an isometric embedding $i$ of $V_0$; thus $\rk V=\rk V_0+2\#p$
and $\exq(V)=\exq(V_0)+\#p$. It is \emph{adapted} if its adelic frames are orthonormal at the infinite places and integral and
unimodular at the finite places. The stabiliser of the isotropic line $\ell E$ (for $\#p=1$) is a parabolic subgroup $P=MN$ with
Levi $M\cong\mathrm{Res}\,\mathbb G_m\times U(V_0)$, acting on $\ell$ by $a^{-1}$ and on $V_0$ by $g$; its unipotent radical $N$ is a
Heisenberg group with centre $\{n(0,\tau):\tau+\bar\tau=0\}$ and quotient $\Hom(V_0,E)$. Every space $V_0$ and every number $p$
of planes admit an adapted splitting $V\to V_0$ for some $V$ with prescribed signs, provided the signs of $V$ have $\#p$ more
negative entries than those of $V_0$; we use $V=\exH^p\oplus
V_0$ with its tautological splitting whenever possible.

\paragraph{Weil representation and theta kernels.} For spaces $S,T$ of ranks $n_S,n_T$ the Weil representation $\omega$ of
$U(S)(\bbA)\times U(T)(\bbA)$ acts on $\mathcal S(\Hom(S,T)(\bbA_E))$; it is built from the standard additive character, the
element $\jmath$, the Weil idele $\alpha$ and the splitting character $\upsilon$ (Part~III, \xlab{p3:sec:theta}). For characters $a,b$ of
$[U(1)]$ we write
\[
\omega_{a,b}(g,h)=a(\det h)\,b(\det g)^{-1}\,\omega(g,h),\qquad
\theta^{S,T}_{a,b}(f)(g,h)=\sum_{\xi\in\Hom(S,T)(E)}\bigl(\omega_{a,b}(g,h)f\bigr)(\xi),
\]
and, when the integral converges absolutely,
\[
I^{S,T}_{a,b}(f)(g)=\int_{[U(T)]}\theta^{S,T}_{a,b}(f)(g,h)\,dh\qquad(g\in U(S)(\bbA)).
\]
For a character $\nu$ of $[U(1)]$ and a space of rank $n$ put $\nu_{[n]}=\nu\,\upsilon^{\lfloor n/2\rfloor}$. In Part~III's
convention (\xlab{p3:def:weilrep}(c), which agrees with the formal proof) the Weil representation of a pair $(V,V')$ of ranks $(n,n')$
carries $\nu_{[n]}$ on $\det$ of $U(V')$ and $\nu_{[n']}$ on $\det$ of $U(V)$ (Part~VI uses the upward rounding on some edges, \cref{p6:red:ss:grids});
in this section the two characters are written out explicitly as $(a,b)$ in $\omega_{a,b}$; they agree with that convention on the integrated group
and differ from it by a character of $\det$ of the other group (end of the proof of \cref{p6:ex:lem:laws}; \cref{p6:ex:rem:opening}). The \emph{lift} and the
\emph{descent} with a datum $f$ are
\[
\theta_f(F)(h)=\int_{[U(S)]}\theta^{S,T}_{a,b}(f)(g,h)F(g)\,dg,\qquad
\theta^\vee_f(F')(g)=\int_{[U(T)]}\theta^{S,T}_{a,b}(f)(g,h)F'(h)\,dh ,
\]
for rapidly decreasing $F$ on $[U(S)]$, resp.\ $F'$ on $[U(T)]$ (the same kernel, integrated over the other variable).

\paragraph{Real data.} At the infinite places the space $\Hom(S,T)\otimes_E\C^\Phi$ has complex coordinates
$z\in W_\infty=\prod_{\tau\in\Phi}M_{I_T\times I_S}(\C)$, the frame coordinates of Part~III (\xlab{p3:gf:subsubsec:realisation}), the coordinate $(\tau,i,j)$
carrying the sign $\varepsilon_T(i)\varepsilon_S(j)$. A \emph{real datum} is an integrable function $v$ on $W_\infty$; it represents the vector
$\int v(z)\varrho_\infty(z)\phi^0_\infty\,d\mu_\infty(z)$ of the archimedean factor of Part~III's coefficient model (\xlab{p3:gf:prop:realisation},
\xlab{p3:gf:lem:sum}(a)), $\varrho_\infty$ the Heisenberg operators and $\phi^0_\infty$ the vacuum there, whose coefficient $\mathrm{vac}_\infty$ is the Gaussian
$\exp(-\pi\sum_\tau\Im\tau(\jmath)\|z_\tau\|^2)$ (the signs enter only through $\beta$), $\mu_\infty$ the Haar measure with $\int\mathrm{vac}_\infty^2\,d\mu_\infty=1$. Below $dz$ is $d\mu_\infty(z)$.

\begin{definition}[rapidly decreasing data]\label{p6:ex:def:rapid}
A real datum $v$ is \emph{rapidly decreasing} if all its moments
\[
\exmom_N(v)=\int(1+\|z\|)^N|v(z)|\,dz\qquad(N\ge0)
\]
are finite ($\|z\|$ the sup norm). Functions $p\,\mathrm{vac}_\infty$ with $p$ a polynomial in the real coordinates of $W_\infty$ (\emph{polynomial data}) are rapidly decreasing, they represent
polynomial Fock vectors, and they are dense in the space of rapidly decreasing data for each moment norm. The form used below is
\cref{p6:gf:rm:dense}: the polynomial Fock vectors are dense, for each moment norm, among the vectors represented by rapidly decreasing data.
\end{definition}

\paragraph{Moduli and ramified characters.} A \emph{modulus} is a non-zero ideal $\mathfrak m$ of $\cO_E$ that is not divisible
by both $w$ and $\bar w$ for any finite place $w$; $\exS$ is the (finite) set of places dividing it, $\exR=\cO_E/\mathfrak m$.
Because $\exS\cap\overline{\exS}=\emptyset$, every $w\in\exS$ lies over a place of $E^+$ that splits in $E$.

\begin{definition}[characters tame for a modulus]\label{p6:ex:def:tame}
Let $\mu\colon\Phi\to\Z$. A character $\nu$ of $[U(1)]$ is \emph{tame of weight $\mu$ for $(\mathfrak m,\chi)$}, where $\chi$
is a multiplicative character of $\exR$ (extended by $0$ to non-units), if $\exS\neq\emptyset$, $\nu$ has weight $\mu$ and tame
part $\psi=(\psi_w)_w$ in the sense of Part~III, \xlab{p3:sec:theta}, with $\psi_w\neq1$ exactly for $w\in\exS$, and
$\chi(x)=\prod_{w\in\exS}\psi_w(x\bmod w)$. (This is not Part~III's ``tame character'', which has weight $0$; the characters
here are the characters $\nu$ of the squares and of the pairs, not the twists.)
\end{definition}

For such $\nu$ let $L^S(s,\nu)$ be the partial Hecke $L$-function of $\tilde\nu(x)=\nu(x/\bar x)$ with the Euler factors at
$S\cup\bar S$ removed, $S=\exS$, and for $e\in\Z_{\ge0}$
\begin{equation}\label{p6:ex:eq:Pi}
\exPi(\nu,e)=\Bigl(\prod_{w\in S}Nw\Bigr)^{e^2}\prod_{z=1}^{e}|L^S(z,\nu)|^2,\qquad \exPi(\nu,-e)=\exPi(\nu,e)^{-1}.
\end{equation}
Only integers $z\ge1$ occur here, and $L^S(z,\nu)$ is finite and non-zero for them. For $z\ge2$ this is the absolutely convergent
Euler product ($|\tilde\nu|=1$). For $z=1$ and $\mu\not\equiv0$ it is \cref{p6:red:lem:Lone} with $T=S\cup\bar S$. For $z=1$ and $\mu\equiv0$:
then $\nu$ is trivial on $U(1)(E^+\otimes\R)$ and on an open subgroup of $U(1)(\bbA_f)$, so it has finite order (the compact group
$U(1)(E^+)\backslash U(1)(\bbA)$ modulo an open subgroup is finite), and so has $\tilde\nu$; $\tilde\nu$ is non-trivial, being ramified at the places of
$S\neq\emptyset$ (its restriction to $\cO_w^\times$ is $\psi_w\neq1$). Its infinity component is a character of finite order of the connected group
$(E\otimes\R)^\times$ ($E$ has no real places), hence trivial, so the attached Gr\"o\ss encharakter (\cite[Ch.~VII, p.~481 and Cor.~(6.14), p.~483]{Neukirch1999})
is a non-trivial character of the ray class group $J^{\mathfrak f}/P^{\mathfrak f}$, $\mathfrak f=\prod_{w\in S}w\bar w$ ($\tilde\nu$ is unramified
outside $S\cup\bar S$ and tamely ramified at $S\cup\bar S$, where it is $\psi_w$, resp.\ $\psi_w^{-1}$, on units, since $\psi_{\bar w}=1$; note that $\mathfrak f$ does
not divide the modulus $\mathfrak m$ of \cref{p6:ex:def:tame}); its $L$-function is holomorphic at $1$
(\cite[Ch.~VII, Thm.~(8.5), p.~502]{Neukirch1999}, applied to the associated primitive character, whose conductor is $\ne1$ because $\tilde\nu$ is ramified
at $S$) and non-zero there by \cite[Ch.~VII, Lemma~(13.3), p.~544]{Neukirch1999}; $L^S(s,\nu)$
differs from it by finitely many Euler factors, holomorphic and non-zero near $s=1$. Hence $0<\exPi(\nu,e)<\infty$ for all $e\in\Z$. This is
the number $\Lprod(\nu,e)$ of \cref{p6:thm:exchange}; the ``residue-field norms'' there are the factor $(\prod Nw)^{e^2}$.

\paragraph{Finite data.} Let $S=\exS$, $E_S=\prod_{w\in S}E_w$, $\cO_S=\prod_{w\in S}\cO_w$. For spaces $S',T$ a \emph{finite
datum at $S$} is a locally constant compactly supported function $\Phi$ on $\exMat{I_T}{I_{S'}}(E_S)$. Since every $w\in S$ is
split over $E^+$, $U(S')(E^+_v)\cong\exGL_{n_{S'}}(E_w)$ at the place $v$ below $w$, and the Weil representation at $v$ is
realised on functions of the $w$-components (Part~III, \xlab{p3:sec:theta}; the ``split model''). The adelic datum $v\otimes\Phi\otimes\varphi^0$
has real part $v$, the function $\Phi$ of the components at $S$, and the vacuum (the characteristic function of the standard
lattice) at all other finite places. For $\Phi$ a function on matrices over $\exR$, $\mathrm{mod}_{\mathfrak m}(\Phi,v)$ is the
datum $v\otimes\Phi^\natural\otimes\varphi^0$ with $\Phi^\natural(X)=\Phi(X\bmod\mathfrak m)$ if $X$ is integral at $S$ and $0$
otherwise.

\begin{definition}[partners]\label{p6:ex:def:partners}
Let $\Lambda$ be a commutative ring ($\Lambda=\exR$ or $\Lambda=\cO_S$), $\chi$ a multiplicative character of $\Lambda$, and
$I_W=I_{\cV'}\sqcup I_{\cV}$ a decomposition of a finite index set, $\#I_W=n$, $\#I_{\cV}=r$, $\#I_{\cV'}=r'$. For
$k\in\exGL_n(\Lambda)$ let $y_k\in\exMat{n}{r'}(\Lambda)$ be the columns of $k$ indexed by $I_{\cV'}$ and $x_k\in\exMat{r}{n}(\Lambda)$
the rows of $k^{-1}$ indexed by $I_{\cV}$. Functions $\Phi$ on $\exMat{r}{n}(\Lambda)$ and $\Psi$ on $\exMat{n}{r'}(\Lambda)$ are
\emph{partners} (for $\chi$) if $\Phi$ vanishes off $\{x_k\}$, $\Psi$ vanishes off $\{y_k\}$, and
\[
\Phi(x_k)=\chi(\det k)\,\Psi(y_k)\qquad(k\in\exGL_n(\Lambda)).
\]
Over $E_S$ the same definition with $k\in\exGL_n(\cO_S)$ is used for functions on matrices over $E_S$ (``partners over $\cO_S$'').
\end{definition}

\begin{definition}[standard data]\label{p6:ex:def:std}
For $z\in\exMat{r'}{n}(\cO_S)$ let
\[
\Psi^{\exstd}_z(y)=\chi^{-1}(\det(zy))\ \ (y\in\exMat{n}{r'}(\cO_S)),\qquad
\Phi^{\exstd}_z(x)=\chi^{-1}\Bigl(\det\begin{pmatrix}z\\x\end{pmatrix}\Bigr)\ \ (x\in\exMat{r}{n}(\cO_S)),
\]
where the square matrix has the rows of $z$ in the positions $I_{\cV'}$ and those of $x$ in the positions $I_{\cV}$, $\chi^{-1}$
is $u\mapsto\chi(u)^{-1}$ on units and $0$ on non-units, and both functions are $0$ off integral matrices.
\end{definition}

\begin{definition}[theta integrals of the exchange]\label{p6:ex:def:lgsm}
Let $W,\cV,\cV'$ be spaces with $I_W=I_{\cV'}\sqcup I_{\cV}$, $\nu$ tame for $(\mathfrak m,\chi)$, $S=\exS$, and
$\gamma=(\nu^{-1})_{[n]}=\nu^{-1}\upsilon^{\lfloor n/2\rfloor}$. For real data $v$ of $(W,\cV)$, $v'$ of $(W,\cV')$ and finite data
$\Phi,\Psi$ at $S$ put
\[
\Theta^{\exlg}_\nu(v,\Phi)=I^{W,\cV}_{\gamma,\gamma}(v\otimes\Phi\otimes\varphi^0),\qquad
\Theta^{\exsm}_\nu(v',\Psi)=I^{W,\cV'}_{\nu_{[n]},\upsilon^{r'}}\bigl(v'\otimes\Psi^{t}_{\bar S}\otimes\varphi^0\bigr),
\]
where $\Psi^t_{\bar S}(X)=\Psi\bigl(c(X)^{\mathsf T}\bigr)$ for $X\in\exMat{r'}{n}(E_{\bar S})$, $c\colon E_{\bar S}\to E_S$ complex conjugation applied
entrywise (so $\Psi^t_{\bar S}$ is supported on matrices with a right inverse when $\Psi$ is supported on matrices with a left inverse). These
are the ``large'' and ``small'' sides.
\end{definition}

\begin{remark}[convergence]\label{p6:ex:rem:convergence}
Outside Weil's range the theta integrals above need not converge for arbitrary data. All data used in this section are
\emph{target-bounded}: there are $B,C$ with $|\theta^{S,T}_{a,b}(f)(g,h)|\le C\,\mathrm{ht}(g)^B$ for all characters $a,b$ and
all $g,h$, where $\mathrm{ht}$ is the height on $[U(S)]$. Then $I^{S,T}_{a,b}(f)$ converges
absolutely, is a continuous function of moderate growth, and is linear and continuous in the real datum for the moment norms.
\end{remark}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace target-boundedness of the data of the exchange]\label{p6:ex:lem:tb}
Let $S,T$ be spaces of ranks $s,t$, $A$ a non-empty finite set of finite places of $E$, each over a place of $E^+$ split in $E$, no two
conjugate (in this section $A=\exS$ or $A=\overline{\exS}$), $w_1\in A$, $\Phi$ a locally constant compactly supported function on
$\exMat{I_T}{I_S}(E_A)$ (Schr\"odinger model at the places of $A$), $v$ a real datum of $(S,T)$ and $f=v\otimes\Phi\otimes\varphi^0$.
\begin{enumerate}[label=(\alph*)]
\item If $\Phi(X)\neq0$ implies that $X_{w_1}$ has a right inverse, then for every $D\ge0$ there are $B,M\ge0$ and $C>0$, depending only on
 $S,T,A,\Phi,D$, such that for all characters $a,b$ of $[U(1)]$, all $g\in U(S)(\bbA)$, $h\in U(T)(\bbA)$ and all $v$ with $\exmom_M(v)<\infty$,
 \[
 |\theta^{S,T}_{a,b}(f)(g,h)|\,\mathrm{ht}(h)^D\le C\,\exmom_M(v)\,\mathrm{ht}(g)^B .
 \]
 In particular ($D=0$) $f$ is target-bounded, with $B,C$ depending on $v$ only through one moment.
\item If $\Phi(X)\neq0$ implies that $X_{w_1}$ has a left inverse, the same holds with $g$ and $h$ exchanged:
 $|\theta^{S,T}_{a,b}(f)(g,h)|\,\mathrm{ht}(g)^D\le C\,\exmom_M(v)\,\mathrm{ht}(h)^B$; so the theta integral over the \emph{source} group $[U(S)]$
 converges as in \cref{p6:ex:rem:convergence}.
\end{enumerate}
The data of the exchange satisfy these hypotheses at every $w_1\in A$: functions supported on matrices with a right (resp.\ left)
inverse, in particular standard and partner data (\cref{p6:ex:lem:partners}(a),(d)), and the data $\mathrm{mod}_{\mathfrak m}(\Phi,x)$ of such functions.
\end{lemma}

\begin{proof}
\providecommand{\tbW}{\mathcal W}
\providecommand{\tbS}{\mathcal S}
\providecommand{\tbe}{\mathfrak e}
\providecommand{\tbL}{\Lambda}

\emph{Idea of the proof.} We treat (a); (b) is the same with the two groups exchanged. By the moderate growth of theta kernels, the kernel
is a bounded functional $\ell$ of the real datum with norm $\ll(\mathrm{ht}(g)\mathrm{ht}(h))^{A}$. If $\mathrm{ht}(h)>1$, the lattice of $T$ at $h$
contains a short isotropic vector $d$, and the lattice of $S$ at $g$ a short basis $C$. The theta functional is invariant under the rational
Heisenberg translations by the rank-one maps $d\,z\,C^{*}$, which commute with each other because $d$ is isotropic; so the mean $M$ of the kernel
over these translations ($z$ adelic modulo rational) is a functional invariant under \emph{all} adelic such translations. At the split place
$w_1$ the translations by the conjugate component act on the datum by characters $X\mapsto\psi(\langle\zeta,d^{\mathsf T}XC'\rangle)$, which are
non-trivial on the support because $X_{w_1}$ is surjective; hence $M=0$ on our data. On the other hand $M$ differs from the kernel only by
translations whose archimedean size is $\eta\ll\mathrm{ht}(g)^{s-1}/\mathrm{ht}(h)$ (their finite parts fix the datum). A halving argument
for the coefficient function of $\ell$ turns ``$\ell$ is killed by averaging over shifts of size $\le\eta$'' into $|\ell(\varphi_v)|\ll\|\ell\|\,\eta^N\exmom_N(v)$,
and $N=A+D$ gives the claim. The method (shifts along short isotropic vectors, instead of Siegel sets) is that of the formal proof;
related estimates are used by Kudla and Rallis \cite{KudlaRallis1994}; we found no published statement in this form.

\subsubsection*{Setting and inputs}

Throughout, $(S,T)$ is a pair of spaces of ranks $s,t$ with Gram matrices $J,J'$ and points $x,x'$ (Part~III, \xlab{p3:def:space}), with
signs $\varepsilon,\varepsilon'$, and $A$, $w_1$, $\Phi$, $v$, $f$ are as in \cref{p6:ex:lem:tb}. In frame coordinates $\Hom(S,T)(\bbA_E)=\exMat{t}{s}(\bbA_E)$,
and $(g,h)\in U(S)(\bbA)\times U(T)(\bbA)$ acts by $X\mapsto hXg^{-1}$ (\xlab{p3:subsec:weilrep}). We use the coefficient realisation of the Weil
representation of $W=\Hom(S,T)$ (Part~III, \xlab{p3:gf:subsec:construction}, \xlab{p3:gf:prop:realisation}, \xlab{p3:gf:def:omegaV}), with the following
facts and notation.
\begin{enumerate}[label=(P\arabic*)]
\item The model $\tbS(W)$ consists of functions on $\tbW=\exMat{t}{s}(\bbA_E)$; $\varrho(a)u(y)=\beta(a,y)u(y-a)$, with
 $\beta(u,u')=\psi_E(\frac12\jmath\,\mathrm h(u',u))$, where $\mathrm h(X,Y)=\tr(\varepsilon X^{\mathsf H}\varepsilon'Y)$ at the infinite places and $\tr(X^{\mathsf H}Y)$ at the
 finite places (\xlab{p3:gf:subsubsec:realisation}); so $\varrho(a)\varrho(b)=\beta(a,b)\varrho(a+b)$ (\xlab{p3:gf:lem:model}(d)). The theta functional
 $\theta=\theta_W$ is bounded and rationally invariant: $\theta\circ\varrho(\gamma)=\theta$ for $\gamma\in\tbL_W=\{x'^{-1}Bx:B\in\exMat ts(E)\}$
 (\xlab{p3:gf:def:thetafunctional}, \xlab{p3:gf:def:thetaV}). For $k=(g,h)$, $\omega_W(k)\varrho(u)\omega_W(k)^{-1}=\varrho(hug^{-1})$ (base item (B2) of
 \xlab{p3:gf:lem:base}, proved), and $\omega_W(k)$ is a bounded operator (\xlab{p3:gf:prop:weilop}).
\item $\tbW=\tbW_\infty\times\tbW_f$ with $\tbW_\infty=\prod_{\tau\in\Phi}\exMat ts(\C)$, $\beta=\beta_\infty\beta_f$, $\tbe=\tbe_\infty\otimes\tbe_f$; for
 $w$ in the archimedean model $\tbS_\infty$ and $u$ in the finite model, $w\otimes u\in\tbS(W)$, $\|w\otimes u\|=\|w\|\,\|u\|$ and
 $\varrho(y_\infty,y_f)(w\otimes u)=\varrho_\infty(y_\infty)w\otimes\varrho_f(y_f)u$ (\xlab{p3:gf:lem:sum}(a)). The norm of $\tbS_\infty$ is the $L^1$-norm of
 the function for the Haar measure $\mu_\infty$ (a constant multiple of Lebesgue measure); it is Part~III's $\|\cdot\|_1$ up to a constant
 (proof of \xlab{p3:lem:moderate}).
\item (Finite data.) The finite data $\cS_f(W)$ are the span of the $\varrho(X)\phi^0_f$, $X\in\tbW_f$ (\xlab{p3:subsec:weilrep}); the scaled operators
 $\mathsf H(y)=\psi_f(\frac12c_\jmath\jmath\alpha\bar\alpha\langle y,y\rangle_W)\varrho(\alpha y)$ satisfy $\mathsf H(y)\phi^0_f=\phi^0_f$ for integral $y$
 (\xlab{p3:def:heisenberg}(b), \xlab{p3:lem:heisenberg}(H2)). At the finite places $W$ is, after listing the entries of a $t\times s$ matrix as a vector,
 the space $\Hom(I_1,I_{ts})$ (the finite data $(\tbW_f,\beta_f,\tbe_f)$ are the same, \xlab{p3:gf:subsubsec:realisation}); so the base items
 (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel} apply to it (proved; Part~IV's \xlab{IV:gf:Nmodel}, Part~III's \xlab{p3:gf:lem:schrA}): the finite data are
 $\cS(\exMat ts(E_A))\otimes\cS^A$ with $f_f:=\Phi\otimes\phi^{0,A}_f$ among them, and for a finite vector $z$ supported on a subset of $A\cup\bar A$
 without conjugate pairs, $\mathsf H(z)(\Psi\otimes u)=\Psi_z\otimes u$, $\Psi_z(X)=\psi_0(\sum_{w\in A}\langle z^c_w,X_w\rangle)\Psi(X+(z_w)_w)$, where
 $\langle Z,X\rangle=\tr(Z^{\mathsf T}X)$, $z^c_w\in\exMat ts(E_w)$ is the image of the component of $z$ at $\bar w$ under complex conjugation, and
 $\psi_0(u)=\psi_f(\jmath\alpha\bar\alpha u)$; $\widehat\cO$ is self-dual for $(u,u')\mapsto\psi_0(uu')$.
\item (Growth; \xlab{p3:lem:moderate}, proved, with (W2) in its proof resting on \xlab{p3:gf:lem:globalsplit}, proved.) By \xlab{p3:lem:moderate}(b) there are $C_1$ and $A_0\in\N$ (depending on $f_f$) with
 $|\theta(\omega_W(g,h)(w\otimes f_f))|\le C_1\|w\|(\mathrm{ht}(g)\mathrm{ht}(h))^{A_0}$ for all $w\in\tbS_\infty$ and all $g,h$.
\item (Heights; \xlab{p3:prop:reduction}(e).) $L_g=x_fg_f\widehat\cO^s\cap E^s$, $\|y\|_g^2=\sum_\tau\|(x_\tau g_\tau)^{-1}\tau(y)\|^2$, $\lambda_1(g)$ the first
 minimum, $\mathrm{ht}(g)=\max(1,\lambda_1(g)^{-1})$; similarly $L'_h$, $\|\cdot\|_h$ for $T$.
\end{enumerate}
\emph{Characters.} $\theta^{S,T}_{a,b}(f)(g,h)=a(\det h)b(\det g)^{-1}\theta^{S,T}_{1,1}(f)(g,h)$ and $|a|=|b|=1$, so it suffices
to bound $\vartheta(g,h):=\theta(\omega_W(g,h)f)$: Part~VI's kernels are formed with the normalised theta functional $\theta_W$ of \xlab{p3:def:thetakernel}, so
$\theta^{S,T}_{1,1}(f)=\vartheta$. (With Weil's functional $\varkappa_W\theta_W$, Part~III, \xlab{p3:gf:def:thetaV} and the paragraph after it, the kernel would be
$\varkappa_W\vartheta$; the bounds below change only by the constant $|\varkappa_W|$.)

\emph{Reading of real data.} By \cref{p6:ex:def:rapid} and the convention of \cref{p6:ex:ss:setting} (``Real data''), a real datum $v$ represents
$\varphi_v=\int_{\tbW_\infty}v(y)\varrho_\infty(y)\tbe_\infty\,d\mu_\infty(y)$; the measure $dz$ there is $\mu_\infty$, and the sup norm of the entries of
$y\in\tbW_\infty$ is the norm of the moments $\exmom_N(v)$. The Bochner integral $\varphi_v$ converges in $\tbS_\infty$ ($y\mapsto\varrho_\infty(y)\tbe_\infty$ is
continuous and isometric, \xlab{p3:gf:lem:model}(d)), $\|\varphi_v\|\le\|\tbe_\infty\|\exmom_0(v)$, and bounded linear forms pass under the integral (the paragraph
before \xlab{p3:gf:lem:schur}): $\ell(\varphi_v)=\int v(y)\ell(\varrho_\infty(y)\tbe_\infty)\,d\mu_\infty(y)$ for every bounded linear form $\ell$ on $\tbS_\infty$.

\subsubsection*{Step 1: functionals killed by averages of small shifts}

\begin{lemma}[\AnalysisTag{ANA}]\label{p6:gf:tb:shift}
For every $N\ge0$ there is $C_N$ (depending on $N$, $S$, $T$ and the Weil datum $\jmath$) with the following property. Let $\ell$ be a bounded linear
form on $\tbS_\infty$, $\eta\ge0$, $(Q,\nu)$ a probability space and $y\colon Q\to\tbW_\infty$ a map with $\|y(q)\|\le\eta$ for all $q$, such that for every
$w\in\tbS_\infty$ the function $q\mapsto\ell(\varrho_\infty(y(q))w)$ is $\nu$-integrable with integral $0$. Then
$|\ell(\varphi_v)|\le C_N\|\ell\|\,\eta^N\exmom_N(v)$ for every real datum $v$ with $\exmom_N(v)<\infty$.
\end{lemma}

\begin{proof}
Write $\varrho=\varrho_\infty$, $\tbe=\tbe_\infty$, $\mu=\mu_\infty$, $|y|$ for the euclidean norm on $\tbW_\infty$ ($\|y\|\le|y|\le\kappa\|y\|$, $\kappa=\sqrt{fts}$), and
$b_\tau=\Im\tau(\jmath)>0$, $b_\pm$ their maximum and minimum. Explicitly (\xlab{p3:gf:subsubsec:realisation}) $\tbe(y)=\exp(-\pi\sum_\tau b_\tau|y_\tau|^2)$ and
$\beta_\infty(a,y)=\exp(iB(a,y))$ with $B(a,y)=2\pi\sum_\tau b_\tau\Im\mathrm h_\tau(y,a)$ real bilinear, $|B(a,y)|\le2\pi b_+|a||y|$.

Let $a(z)=\ell(\varrho(z)\tbe)$, a continuous function with $|a|\le\|\ell\|\|\tbe\|$; then $\ell(\varphi_v)=\int v\,a\,d\mu$, so it suffices to show
\begin{equation}\label{p6:gf:tb:eq:a}
|a(z)|\le K_0(1+\|z\|)^N\quad(z\in\tbW_\infty),\qquad K_0:=\|\ell\|\,\|\tbe\|\,\delta^{-N}\eta^N,
\end{equation}
with $\delta\in(0,1]$ chosen below. \emph{The identity.} The hypothesis for $w=\varrho(z)\tbe$, with $\varrho(y)\varrho(z)\tbe=\beta(y,z)\varrho(y+z)\tbe$, gives
$\int\beta(y(q),z)a(z+y(q))\,d\nu(q)=0$, hence
\[
a(z)=\int_Q\bigl(a(z)-\beta(y(q),z)a(z+y(q))\bigr)\,d\nu(q).
\]
For fixed $y,z$ let $u=\tbe-\beta(y,z)^2\varrho(y)\tbe\in\tbS_\infty$, i.e.\ $u(x)=\tbe(x)-\beta(y,z)^2\beta(y,x)\tbe(x-y)$. Since
$\varrho(y)\varrho(z)=\beta(y,z)^2\varrho(z)\varrho(y)$, the integrand equals $\ell(\varrho(z)u)$, and by \xlab{p3:gf:lem:schur}(a) applied to the bounded map
$\ell\circ\varrho(z)$, $\ell(\varrho(z)u)=\int u(x)\ell(\varrho(z)\varrho(x)\tbe)\,d\mu(x)=\int u(x)\beta(z,x)a(z+x)\,d\mu(x)$.

\emph{The size of $u$.} Let $|y|\le1$. By the mean value theorem, $|\nabla\tbe(x')|\le2\pi b_+|x'|\tbe(x')$ and $|x'_\tau-sy_\tau|^2\ge\frac12|x'_\tau|^2-|y_\tau|^2$,
\[
|\tbe(x)-\tbe(x-y)|\le2\pi b_+e^{\pi b_+}|y|(1+|x|)e^{-\pi b_-|x|^2/2},\qquad\tbe(x-y)\le e^{\pi b_+}e^{-\pi b_-|x|^2/2},
\]
and $|1-\beta(y,z)^2\beta(y,x)|\le|2B(y,z)+B(y,x)|\le2\pi b_+|y|(2|z|+|x|)$. Hence $|u(x)|\le c|y|(1+|z|)(1+|x|)e^{-\pi b_-|x|^2/2}$ and
\begin{equation}\label{p6:gf:tb:eq:u}
\int|u(x)|(1+\|x\|)^N\,d\mu(x)\le c_N\|y\|(1+\|z\|)\qquad(|y|\le1),
\end{equation}
with $c_N$ depending on $N$, $f$, $t$, $s$, $b_\pm$ only. Put $\delta=\min(\kappa^{-1},(2c_N)^{-1})$.

\emph{Halving.} Let $K^*=\inf\{K\ge0:|a(x)|\le K(1+\|x\|)^N\ \forall x\}$; the set is closed and contains $\|\ell\|\|\tbe\|$, so the infimum is attained.
Let $z\in\tbW_\infty$. If $\eta(1+\|z\|)\le\delta$, then $|y(q)|\le\kappa\eta\le1$ for all $q$, and by the identity, $(1+\|z+x\|)^N\le(1+\|z\|)^N(1+\|x\|)^N$
and \eqref{p6:gf:tb:eq:u},
\[
|a(z)|\le\sup_q\int|u_{y(q),z}(x)|\,K^*(1+\|z+x\|)^N\,d\mu(x)\le K^*(1+\|z\|)^Nc_N\eta(1+\|z\|)\le\tfrac12K^*(1+\|z\|)^N .
\]
If $\eta(1+\|z\|)>\delta$, then $|a(z)|\le\|\ell\|\|\tbe\|\le K_0(1+\|z\|)^N$. So $|a(z)|\le\max(K^*/2,K_0)(1+\|z\|)^N$ for all $z$, i.e.\
$K^*\le\max(K^*/2,K_0)$, which forces $K^*\le K_0$. This is \eqref{p6:gf:tb:eq:a}, and $|\ell(\varphi_v)|\le K_0\exmom_N(v)$; take
$C_N=\|\tbe\|\delta^{-N}$.
\end{proof}

\subsubsection*{Step 2: short vectors}

\begin{lemma}[\NumberTag{ALG}]\label{p6:gf:tb:short}
The short-vector construction has the following properties.
\begin{enumerate}[label=(\roman*)]
\item If $\mathrm{ht}(h)>1$, there is $d\in L'_h$, $d\ne0$, with $\|d\|_h=\mathrm{ht}(h)^{-1}$ and $d^{\mathsf H}J'd=0$.
\item There is $C_2$, depending on $S$ only, such that for every $g\in U(S)(\bbA)$ there are $E$-linearly independent $c_1,\dots,c_s\in L_g$ with
 $\|c_j\|_g\le C_2\,\mathrm{ht}(g)^{s-1}$ for all $j$.
\end{enumerate}
The same holds with $(S,g)$ and $(T,h)$ exchanged.
\end{lemma}

\begin{proof}
(i) $x'_fh_f\widehat\cO^t\subset m^{-1}\widehat\cO^t$ for some integer $m\ge1$, so $L'_h\subset m^{-1}\cO_E^t$, whose image under the $\R$-linear isomorphism
$E^t\otimes_\Q\R\to\prod_\tau\C^t$, $y\mapsto((x'_\tau h_\tau)^{-1}\tau(y))_\tau$, is discrete; so $\{y\in L'_h:\|y\|_h\le R\}$ is finite for every $R$ and the first
minimum is attained: there is $d\ne0$ in $L'_h$ with $\|d\|_h=\lambda_1(h)=\mathrm{ht}(h)^{-1}<1$. Let $e=d^{\mathsf H}J'd\in E^+$. At the finite places
$d=x'_fh_fa$ with $a\in\widehat\cO^t$, and $x_f'^{\mathsf H}J'x'_f=1$, $h_f^{\mathsf H}h_f=1$ give $e=a^{\mathsf H}a\in\widehat\cO$; so $e\in\cO_{E^+}$. At $\tau$, with
$u_\tau=(x'_\tau h_\tau)^{-1}\tau(d)$, $x_\tau'^{\mathsf H}\tau(J')x'_\tau=\mathrm{diag}(\varepsilon')$ and $h_\tau\in U(\mathrm{diag}\,\varepsilon')$ give
$\tau(e)=u_\tau^{\mathsf H}\mathrm{diag}(\varepsilon')u_\tau$, so $|\tau(e)|\le\|u_\tau\|^2<1$, because $\sum_\tau\|u_\tau\|^2=\|d\|_h^2<1$. The restrictions $\tau|_{E^+}$,
$\tau\in\Phi$, are the real embeddings of $E^+$, each once; so $|N_{E^+/\Q}(e)|<1$, and $e=0$.

(ii) Apply Part~III, \xlab{p5:gf:CK:minkowski} (Minkowski's second theorem in the adelic form of Bombieri--Vaaler \cite[Theorem~3, p.~18]{BombieriVaaler1983}),
with $s$, $a=x_fg_f$, $r_\tau=x_\tau g_\tau$ for the complex place induced by $\tau\in\Phi$; then $\mathcal M=E^s\cap a\widehat\cO^s=L_g$ and
$\sum_\tau\|r_\tau^{-1}\tau(c)\|^2=\|c\|_g^2$. It gives independent $c_1,\dots,c_s\in L_g$ with $\prod_i\|c_i\|_g^{2f}\le(2fs\,\mathrm{rd}_E)^{fs}[\det a]\prod_\tau
|\det r_\tau|^{-2}$. Here $[\det a]=[\det x_f]$, because $u=\det g_f$ satisfies $u\bar u=1$, so $[u]^2=[u][\bar u]=[u\bar u]=1$; and $|\det r_\tau|=|\det x_\tau|$, because
$g_\tau^{\mathsf H}\mathrm{diag}(\varepsilon)g_\tau=\mathrm{diag}(\varepsilon)$ gives $|\det g_\tau|=1$. So the right side is a constant $C_S$ independent of $g$. Each
$\|c_i\|_g\ge\lambda_1(g)\ge\mathrm{ht}(g)^{-1}$, hence $\|c_j\|_g^{2f}\le C_S\,\mathrm{ht}(g)^{2f(s-1)}$; take $C_2=C_S^{1/2f}$.
\end{proof}

\subsubsection*{Step 3: rank-one translations and their mean}

Fix $g\in U(S)(\bbA)$, $h\in U(T)(\bbA)$, integers $p,q\ge1$ and matrices $D_1\in\exMat tp(E)$, $C_1\in\exMat sq(E)$ whose columns lie in $L'_h$, resp.\ $L_g$,
and such that
\begin{equation}\label{p6:gf:tb:eq:iso}
D_1^{\mathsf H}J'D_1=0\qquad\text{or}\qquad C_1^{\mathsf H}JC_1=0 .
\end{equation}
For $z\in\mathcal Z:=\exMat pq(\bbA_E)$ put $B(z)=D_1zC_1^{\mathsf H}J\in\exMat ts(\bbA_E)$ and $Y(z)=h^{-1}x'^{-1}B(z)\,x\,g\in\tbW$.

\begin{lemma}[\NumberTag{AUT}]\label{p6:gf:tb:rankone}
The rank-one construction has the following properties.
\begin{enumerate}[label=(\roman*)]
\item $Y$ is additive and $\mathrm h(Y(z'),Y(z))=0$ for all $z,z'$; hence $\varrho(Y(z))\varrho(Y(z'))=\varrho(Y(z+z'))$.
\item For $z\in\exMat pq(E)$ and every $u\in\tbS(W)$, $\theta(\omega_W(g,h)\varrho(Y(z))u)=\theta(\omega_W(g,h)u)$.
\item If $z_f\in m\exMat pq(\widehat\cO)$ for an integer $m\ge1$, then $Y(z)_f\in m\exMat ts(\widehat\cO)$ and $\langle Y(z)_f,Y(z)_f\rangle_W=0$.
\item $\|Y(z)_\infty\|\le\sqrt{pq}\,\|z_\infty\|\bigl(\sum_i\|d_i\|_h^2\bigr)^{1/2}\bigl(\sum_j\|c_j\|_g^2\bigr)^{1/2}$, where $d_i$, $c_j$ are the columns of $D_1$, $C_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Additivity is clear. At every place, from $x^{\mathsf H}Jx=\mathrm{diag}(\varepsilon)$ (resp.\ $1$) and the same for $x'$, one gets
$x'^{-\mathsf H}\varepsilon'x'^{-1}=J'$ and $x\varepsilon x^{\mathsf H}=J^{-1}$ (with $1$ in place of $\varepsilon,\varepsilon'$ at the finite places), hence
$\mathrm h(x'^{-1}Bx,x'^{-1}B'x)=\tr(\varepsilon x^{\mathsf H}B^{\mathsf H}J'B'x)=\tr(B^{\mathsf H}J'B'J^{-1})$; and $(g,h)$ preserves $\mathrm h$. So
$\mathrm h(Y(z'),Y(z))=\tr(B(z')^{\mathsf H}J'B(z)J^{-1})=\tr\bigl(z'^{\mathsf H}(D_1^{\mathsf H}J'D_1)\,z\,(C_1^{\mathsf H}JC_1)\bigr)=0$ by \eqref{p6:gf:tb:eq:iso}. Then
$\beta(Y(z),Y(z'))=1$, and (P1) gives the relation.
(ii) By (B2), $\omega_W(g,h)\varrho(Y(z))=\varrho(hY(z)g^{-1})\omega_W(g,h)=\varrho(x'^{-1}B(z)x)\omega_W(g,h)$, and $x'^{-1}B(z)x\in\tbL_W$ for rational $z$; use the
rational invariance of $\theta$.
(iii) $h_f^{-1}x_f'^{-1}D_1$ is integral since the columns of $D_1$ lie in $L'_h$; and $(x_fg_f)^{\mathsf H}J(x_fg_f)=1$ gives
$C_1^{\mathsf H}Jx_fg_f=((x_fg_f)^{-1}C_1)^{\mathsf H}$, integral since the columns of $C_1$ lie in $L_g$. The second claim is (i) at the finite places.
(iv) As in (iii), $\tau(C_1)^{\mathsf H}\tau(J)x_\tau g_\tau=((x_\tau g_\tau)^{-1}\tau(C_1))^{\mathsf H}\mathrm{diag}(\varepsilon)$, so
$Y(z)_\tau=U_\tau z_\tau V_\tau^{\mathsf H}\mathrm{diag}(\varepsilon)$ with $U_\tau=(x'_\tau h_\tau)^{-1}\tau(D_1)$, $V_\tau=(x_\tau g_\tau)^{-1}\tau(C_1)$. Bound each entry by
the Frobenius norms: $\|U_\tau\|_F^2\le\sum_i\|d_i\|_h^2$, $\|V_\tau\|_F^2\le\sum_j\|c_j\|_g^2$, $\|z_\tau\|_F\le\sqrt{pq}\|z_\infty\|$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}]\label{p6:gf:tb:fund}
For every integer $m\ge1$ there is $R_m$ (depending on $m,p,q,E$) such that every class of $\mathcal Z$ modulo $\exMat pq(E)$ contains some $z$ with
$z_f\in m\exMat pq(\widehat\cO)$ and $\|z_\infty\|\le R_m$. In particular $\mathcal Q=\mathcal Z/\exMat pq(E)$ is compact.
\end{lemma}

\begin{proof}
Entrywise. Let $u\in\bbA_E$. There is an integer $N\ge1$ with $Nu_f\in\widehat\cO$, and $\widehat\cO/mN\widehat\cO=\cO_E/mN\cO_E$ gives $e'\in\cO_E$ with
$Nu_f-e'\in mN\widehat\cO$; so $u_f-e'/N\in m\widehat\cO$. Then subtract from $u-e'/N$ an element of $m\cO_E$ bringing its archimedean component into a fixed
bounded fundamental domain of the lattice $m\cO_E\subset E\otimes_\Q\R$; this keeps the finite component in $m\widehat\cO$. The closure of the set of such
representatives is compact and maps onto $\mathcal Q$.
\end{proof}

Let $\nu$ be the Haar probability measure of $\mathcal Q$. By \cref{p6:gf:tb:rankone}(i),(ii), for $u\in\tbS(W)$ the function
$z\mapsto\theta(\omega_W(g,h)\varrho(Y(z))u)$ is continuous (\xlab{p3:gf:lem:model}(d)) and $\exMat pq(E)$-periodic ($\varrho(Y(z+\gamma))=\varrho(Y(\gamma))\varrho(Y(z))$); put
\[
M(u)=\int_{\mathcal Q}\theta\bigl(\omega_W(g,h)\varrho(Y(z))u\bigr)\,d\nu(z).
\]
$M$ is a bounded linear form on $\tbS(W)$, and by (i) and the invariance of $\nu$, $M(\varrho(Y(z_0))u)=M(u)$ for every $z_0\in\mathcal Z$.

\begin{lemma}[\AnalysisTag{ANA}\enspace vanishing of the mean]\label{p6:gf:tb:vanish}
Suppose either (a) $p=1$, $D_1\ne0$ and $C_1\in\exGL_s(E)$, and $\Phi(X)\ne0$ implies that $X_{w_1}$ has a right inverse; or (b) $q=1$, $C_1\ne0$ and
$D_1\in\exGL_t(E)$, and $\Phi(X)\ne0$ implies that $X_{w_1}$ has a left inverse. Then $M(w\otimes\Phi\otimes\phi^{0,A}_f)=0$ for every $w\in\tbS_\infty$.
\end{lemma}

\begin{proof}
For $\zeta\in\exMat pq(E_{w_1})$ let $z(\zeta)\in\mathcal Z$ be the vector whose component at $\bar w_1$ is the conjugate $\bar\zeta\in\exMat pq(E_{\bar w_1})$ and whose
other components are $0$. Then $Y(z(\zeta))$ is a finite vector supported at $\bar w_1$, isotropic by \cref{p6:gf:tb:rankone}(i), so
$\varrho(Y(z(\zeta)))=\mathsf H(\alpha^{-1}Y(z(\zeta)))$ (the phase in (P3) is $1$), and by (P2), (P3) with the subset $\{\bar w_1\}$,
\[
\varrho(Y(z(\zeta)))(w\otimes\Psi\otimes\phi^{0,A}_f)=w\otimes\Psi_\zeta\otimes\phi^{0,A}_f,\qquad\Psi_\zeta(X)=\psi_0\bigl(\langle Z_\zeta,X_{w_1}\rangle\bigr)\Psi(X),
\]
where $Z_\zeta$ is the conjugate of the $\bar w_1$-component of $\alpha^{-1}Y(z(\zeta))$. Writing $P\in\exMat tp(E_{w_1})$ for the conjugate of the $\bar w_1$-component of
$\alpha^{-1}h^{-1}x'^{-1}D_1$ and $R\in\exMat qs(E_{w_1})$ for that of $C_1^{\mathsf H}Jxg$, we have $Z_\zeta=P\zeta R$ and
\[
\langle Z_\zeta,X\rangle=\tr(R^{\mathsf T}\zeta^{\mathsf T}P^{\mathsf T}X)=\langle\zeta,r(X)\rangle,\qquad r(X):=P^{\mathsf T}XR^{\mathsf T}\in\exMat pq(E_{w_1}).
\]
\emph{$r(X)\ne0$ on the support.} In case (a), $P$ is a non-zero column ($D_1\ne0$, and $\alpha,h,x'$ are invertible) and $R\in\exGL_s(E_{w_1})$; if $X=X_{w_1}$ has a
right inverse then $X^{\mathsf T}$ is injective, $X^{\mathsf T}P\ne0$, and $r(X)=(X^{\mathsf T}P)^{\mathsf T}R^{\mathsf T}\ne0$. In case (b), $P$ is invertible and
$R^{\mathsf T}$ a non-zero column; if $X$ has a left inverse, $XR^{\mathsf T}\ne0$ and $r(X)\ne0$.

\emph{Boxes.} $r$ is linear and continuous, and does not vanish on the compact set $\{\Phi\ne0\}$ (compact and open, $\Phi$ being locally constant
with compact support); let $\delta>0$ be the minimum there of $\|r(X_{w_1})\|$ (maximum of the absolute values $|\cdot|_{w_1}$ of the entries), and $q_1$
the order of the residue field of $w_1$. Choose $k\ge0$ such that $\Phi$ is invariant under translation by $\varpi^k\exMat ts(\cO_A)$ ($\varpi=(\varpi_w)_{w\in A}$)
and $\|r(\varpi_{w_1}^k\Delta)\|\le\delta/q_1$ for all $\Delta\in\exMat ts(\cO_{w_1})$. Then $\Phi=\sum_i\Phi(X_i)\mathbf 1_{X_i+\varpi^k\exMat ts(\cO_A)}$, a finite sum
over the cosets contained in $\{\Phi\ne0\}$. Fix one coset $X_i+\varpi^k\exMat ts(\cO_A)$, an entry $(j,l)$ with $|r(X_i)_{jl}|\ge\delta$, and $u\in\varpi_{w_1}^{-1}\cO_{w_1}$
with $\psi_0(u)\ne1$ (possible: $\cO_{w_1}$ is self-dual for $\psi_0$, so $\psi_0$ is not trivial on $\varpi_{w_1}^{-1}\cO_{w_1}$). Let $\zeta$ have the single
non-zero entry $u/r(X_i)_{jl}$ at $(j,l)$. For $X$ in the coset, $\langle\zeta,r(X)\rangle=u+u\,r(X-X_i)_{jl}/r(X_i)_{jl}$, and the second term has
absolute value $\le q_1\cdot(\delta/q_1)/\delta=1$, so lies in $\cO_{w_1}$, where $\psi_0$ is trivial. Hence $\Psi_\zeta=\psi_0(u)\Psi$ for
$\Psi=\mathbf 1_{X_i+\varpi^k\exMat ts(\cO_A)}$, and the invariance of $M$ gives $M(w\otimes\Psi\otimes\phi^{0,A}_f)=\psi_0(u)M(w\otimes\Psi\otimes\phi^{0,A}_f)$, so this
value is $0$. Summing over $i$ proves the lemma.
\end{proof}

\subsubsection*{Step 4: proof of \cref{p6:ex:lem:tb}}

\emph{Invariance of the finite datum.} Write $f_f=\Phi\otimes\phi^{0,A}_f=\sum_{i=1}^kc_i\varrho(X_i)\phi^0_f$ (P3). Choose an integer $m\ge1$ with
$m\alpha^{-1}\in\widehat\cO$ and $m\jmath X_i^{\mathsf H}\in\exMat st(\widehat\cO)$ for all $i$. Let $Y\in m\exMat ts(\widehat\cO)$ with $\langle Y,Y\rangle_W=0$. Then
$\varrho(Y)=\mathsf H(\alpha^{-1}Y)$ with $\alpha^{-1}Y$ integral, so $\varrho(Y)\phi^0_f=\phi^0_f$ by (H2); and
$\varrho(Y)\varrho(X_i)=\beta(Y,X_i)^2\varrho(X_i)\varrho(Y)$ with $\beta(Y,X_i)^2=\psi_E(\jmath\,\tr(X_i^{\mathsf H}Y))=1$, since $\jmath\,\tr(X_i^{\mathsf H}Y)\in\widehat\cO$ and the
finite part of $\psi_E$ is trivial on $\widehat\cO$ (\xlab{p3:def:weildata}(b)). Hence $\varrho(Y)f_f=f_f$.

\emph{Case (a).} Fix $D\ge0$, put $N=A_0+D$ and $\ell(w)=\theta(\omega_W(g,h)(w\otimes f_f))$ for $w\in\tbS_\infty$; by (P4), $\|\ell\|\le C_1(\mathrm{ht}(g)\mathrm{ht}(h))^{A_0}$
(norms of $\tbS_\infty$, up to the constant of (P2)). If $\mathrm{ht}(h)=1$, then $|\vartheta(g,h)|=|\ell(\varphi_v)|\le C_1\|\tbe_\infty\|\mathrm{ht}(g)^{A_0}\exmom_0(v)$.
Let $\mathrm{ht}(h)>1$. Take $d$ as in \cref{p6:gf:tb:short}(i) and $c_1,\dots,c_s$ as in (ii); put $p=1$, $D_1=d$, $q=s$, $C_1=(c_1\cdots c_s)\in\exGL_s(E)$.
\eqref{p6:gf:tb:eq:iso} holds. For each class in $\mathcal Q$ choose a representative $z$ as in \cref{p6:gf:tb:fund} (with the integer $m$ above) and let
$y\in\tbW_\infty$ be $Y(z)_\infty$. By \cref{p6:gf:tb:rankone}(iii) and the invariance of $f_f$, and by (P2),
$\varrho(Y(z))(w\otimes f_f)=\varrho_\infty(y)w\otimes f_f$; so, by periodicity, the function $q\mapsto\ell(\varrho_\infty(y(q))w)$ on $\mathcal Q$ is the continuous
function integrated in $M(w\otimes f_f)$, which vanishes by \cref{p6:gf:tb:vanish}(a). By \cref{p6:gf:tb:rankone}(iv) and \cref{p6:gf:tb:short},
\[
\|y(q)\|\le\eta:=\sqrt s\,R_m\,\mathrm{ht}(h)^{-1}\cdot\sqrt s\,C_2\,\mathrm{ht}(g)^{s-1}.
\]
\Cref{p6:gf:tb:shift} gives $|\vartheta(g,h)|=|\ell(\varphi_v)|\le C_N\|\ell\|\eta^N\exmom_N(v)\le C\,\mathrm{ht}(g)^{A_0+N(s-1)}\mathrm{ht}(h)^{A_0-N}\exmom_N(v)$. With
$N=A_0+D$, and since $\mathrm{ht}\ge1$, both cases give
\[
|\vartheta(g,h)|\,\mathrm{ht}(h)^D\le C\,\exmom_M(v)\,\mathrm{ht}(g)^B,\qquad M=A_0+D,\quad B=A_0+(A_0+D)(s-1),
\]
with $C$ depending on $S,T,A,\Phi,D$ (through $C_1,A_0,m,R_m,C_2,C_N$) and on nothing else; the characters $a,b$ only contribute factors of modulus one.

\emph{Case (b).} The same, with the roles exchanged: if $\mathrm{ht}(g)>1$ take $c\in L_g$ isotropic with $\|c\|_g=\mathrm{ht}(g)^{-1}$ (\cref{p6:gf:tb:short}(i) for $S$)
and an independent family $d_1,\dots,d_t\in L'_h$ with $\|d_i\|_h\le C'_2\mathrm{ht}(h)^{t-1}$ (\cref{p6:gf:tb:short}(ii) for $T$); put $D_1=(d_1\cdots d_t)$, $q=1$,
$C_1=c$. Then $\eta\ll\mathrm{ht}(h)^{t-1}\mathrm{ht}(g)^{-1}$, \cref{p6:gf:tb:vanish}(b) applies, and the same computation gives
$|\vartheta(g,h)|\,\mathrm{ht}(g)^D\le C\,\exmom_M(v)\,\mathrm{ht}(h)^B$ with $M=A_0+D$, $B=A_0+(A_0+D)(t-1)$.

\emph{Last sentence of the lemma.} If $\Phi(X)\ne0$ only for $X$ with a right inverse over $E_A$, then $X_{w_1}$ has one for every $w_1\in A$. For
$\mathrm{mod}_{\mathfrak m}(\Phi,x)$ with $\Phi$ supported on matrices over $\exR$ with a right inverse, $\Phi^\natural(X)\ne0$ implies that $X$ is integral and
$X\bmod w$ has a right inverse over the residue field, so $X_w$ has rank $t$. Standard and partner data are supported on such matrices
(\cref{p6:ex:lem:partners}(a),(d)). The left-inverse case is the same.

\emph{Inherited.} (P1)--(P3): base items (B1), (B2) and (W2) (through the proof of \xlab{p3:lem:moderate}; the rational Heisenberg invariance of
$\theta$ is \xlab{p3:gf:def:thetafunctional}), the split-place
model (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel}; (P4): the reduction step of \xlab{p3:lem:moderate} (Part~III); the adelic Minkowski theorem
\xlab{p5:gf:CK:minkowski} (in Part~III). All of these are proved; no box of Parts~III--V is inherited.
 \end{proof}

\subsection{The theorem}\label{p6:ex:ss:theorem}
We restate \cref{p6:thm:exchange} with the notions just defined.

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace exchange identity; \cref{p6:thm:exchange}]\label{p6:ex:thm:exchange}
Let $W,\cV,\cV'$ be spaces of ranks $n,r,r'$ with $I_W=I_{\cV'}\sqcup I_{\cV}$ (so $n=r+r'$), $r=r'+2e$ with $e\ge0$,
\[
\exq(W)=\exq(\cV)+\exq(\cV'),\qquad 2\exq(W)+2\le n\le 2\mu(\tau)+2\exq(W)\quad(\tau\in\Phi),
\]
for some $\mu\colon\Phi\to\Z$. Let $v$ be a rapidly decreasing real datum for $(\cV',W)$. Then there are a real number $C>0$
and a rapidly decreasing real datum $x$ for $(W,\cV)$ such that for every modulus $\mathfrak m$, every character $\chi$ of
$\exR$ and every $\nu$ tame of weight $\mu$ for $(\mathfrak m,\chi)$ there is $c\in\C$ with
\[
|c|^2=C\,\exPi(\nu,e)\neq0,
\]
and, with $\gamma=\nu^{-1}\upsilon^{n/2}$, for all functions $\Phi$ on $\exMat{r}{n}(\exR)$ and $\Psi$ on $\exMat{n}{r'}(\exR)$ that
are partners for $\chi$, and all $g\in U(W)(\bbA)$,
\begin{equation}\label{p6:ex:eq:exchange}
\int_{[U(\cV)]}\theta^{W,\cV}_{\gamma,1}\bigl(\mathrm{mod}_{\mathfrak m}(\Phi,x)\bigr)(g,h)\,dh
=c\int_{[U(\cV')]}\theta^{\cV',W}_{\gamma,\gamma}\bigl(\mathrm{mod}_{\mathfrak m}(\Psi,v)\bigr)(h',g)\,dh'.
\end{equation}
$C$ and $x$ are chosen before $\mathfrak m$ and $\nu$; $c$ depends on $(\mathfrak m,\nu)$.
\end{theorem}

\begin{remark}[on the statement in the opening]\label{p6:ex:rem:opening}
This is the statement of \cref{p6:thm:exchange} with three precisions, none of which changes its content: the characters on the
two kernels are $(\gamma,1)$ on $(W,\cV)$ and $(\gamma,\gamma)$ on $(\cV',W)$; the weight hypothesis is $2\mu\ge n-2\exq(W)$,
i.e.\ $\mu\ge n/2-q_W$ as in the opening; ``partner data'' are functions modulo $\mathfrak m$ as in
\cref{p6:ex:def:partners}. Because $n\ge 2\exq(W)+2$, $\mu\ge1$; and $n=2r'+2e$ is even. Other characters: if $\alpha,\alpha'$
are characters of $[U(1)]$ with $\alpha_{[r]}\alpha'_{[r']}$ equal to $\gamma_{[n]}$, then \eqref{p6:ex:eq:exchange} holds with
$(\gamma,1)$ replaced by $(\gamma,\alpha)$ and $(\gamma,\gamma)$ by $(\alpha',\gamma)$ after multiplying both sides by
$\alpha(\det g)^{-1}$, since $\omega_{a,b}(g,h)=a(\det h)b(\det g)^{-1}\omega(g,h)$ (this form
form; it is not used below).
\end{remark}

The proof occupies \cref{p6:ex:ss:partners,p6:ex:ss:laws,p6:ex:ss:CT,p6:ex:ss:top,p6:ex:ss:descent,p6:ex:ss:equalrank} and is
completed in \cref{p6:ex:ss:proof}. The square law is \cref{p6:ex:ss:square}.

\subsection{Finite algebra of partners}\label{p6:ex:ss:partners}
Throughout this subsection $\Lambda$ is a commutative ring, $\chi$ a multiplicative character of $\Lambda$ (with $\chi=0$ on
non-units), and $I_W=I_{\cV'}\sqcup I_{\cV}$ as in \cref{p6:ex:def:partners}; blocks of matrices are taken with respect to
this decomposition. We write $P$ for the subgroup of $\exGL_n(\Lambda)$ of matrices $m=\bigl(\begin{smallmatrix}g&u\\0&h\end{smallmatrix}\bigr)$
(rows and columns ordered $I_{\cV'},I_{\cV}$) and $U_P$ for its subgroup with $g=1$, $h=1$. A matrix is \emph{primitive} if it is
integral and has an integral left inverse.

\begin{lemma}[\NumberTag{LIN}\enspace elementary properties]\label{p6:ex:lem:partners}
Let $\Phi,\Psi$ be partners for $\chi$.
\begin{enumerate}[label=(\alph*)]
\item $x_ky_k=0$ and $x_k$ has the right inverse formed by the columns $I_{\cV}$ of $k$; $y_k$ has a left inverse. In particular
$\Phi$ is supported on matrices with a right inverse and $\Psi$ on matrices with a left inverse.
\item For $k\in\exGL_n(\Lambda)$ and $m=\bigl(\begin{smallmatrix}g&u\\0&h\end{smallmatrix}\bigr)\in P$: $y_{km}=y_kg$,
$x_{km}=h^{-1}x_k$, $\det(km)=\det k\det g\det h$. Conversely $y_{k'}=y_kg$ or $x_{k'}=h^{-1}x_k$ implies $k'\in kP$.
$(x_k,y_k)=(x_{k'},y_{k'})$ if and only if $k'\in kU_P$; then $\det k'=\det k$.
\item $\Phi(hx)=\chi(\det h)^{-1}\Phi(x)$ for $h\in\exGL_r(\Lambda)$ and $\Psi(yg)=\chi(\det g)^{-1}\Psi(y)$ for $g\in\exGL_{r'}(\Lambda)$.
\item (Standard data.) For $z\in\exMat{r'}{n}(\Lambda)$, $\Phi^{\exstd}_z$ and $\Psi^{\exstd}_z$ are partners for $\chi$
(with $\Lambda=\cO_S$, or $\Lambda=\exR$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $k^{-1}k=1$ gives, in blocks, $x_k y_k=0$ and $x_k\cdot(\text{columns }I_{\cV}\text{ of }k)=1_r$; the rows $I_{\cV'}$ of
$k^{-1}$ form a left inverse of $y_k$. (b) $km$ has the columns $I_{\cV'}$ equal to $k\binom{g}{0}=y_kg$, and
$m^{-1}=\bigl(\begin{smallmatrix}g^{-1}&*\\0&h^{-1}\end{smallmatrix}\bigr)$ has the rows $I_{\cV}$ equal to $(0\ h^{-1})$, so
$x_{km}=h^{-1}x_k$. If $y_{k'}=y_kg$ then $m=k^{-1}k'$ has first block column $\binom g0$, so $m\in P$; if $x_{k'}=h^{-1}x_k$ then
$m^{-1}$ has last block row $(0\ h^{-1})$, so again $m\in P$. If both blocks agree then $g=1$, $h=1$. (c) Let $x=x_k$ and
$h\in\exGL_r(\Lambda)$; with $m=\exdiag(1,h^{-1})$, $x_{km}=hx$ and $\det(km)=\det k\,\det h^{-1}$, so $\Phi(hx)=\chi(\det
k)\chi(\det h)^{-1}\Psi(y_k)=\chi(\det h)^{-1}\Phi(x)$; if $x$ is not of the form $x_k$, neither is $hx$, by (b), and both values
are $0$. The statement for $\Psi$ is the same with $m=\exdiag(g,1)$. (d) If $\Psi^{\exstd}_z(y)\neq0$ then $zy=:u$ is invertible,
$y$ is integral, and $k=(y\ \ y')$, where the columns $y'$ complete $y$ to a basis of $\ker z$, is invertible (over a local ring
or a finite product of local rings, the kernel of the surjection $z$ is free and $y$ maps isomorphically onto a complement) with
$y_k=y$. If $\Phi^{\exstd}_z(x)\neq0$ then $\binom zx$ is invertible and $x=x_k$ for $k=\binom zx^{-1}$ (rows reordered). Finally, for
every $k\in\exGL_n(\Lambda)$, $\det\binom{z}{x_k}\cdot\det k=\det(zy_k)$ (multiply $\binom z{x_k}$ by $k$: the result is block
triangular with diagonal blocks $zy_k$ and $1_r$), so $\Phi^{\exstd}_z(x_k)=\chi^{-1}(\det(zy_k))\chi(\det k)=\chi(\det
k)\Psi^{\exstd}_z(y_k)$, both sides being $0$ when $zy_k$ is not invertible.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace stable spaces]\label{p6:ex:lem:stable}
Let $S$ be a non-empty finite set of finite places, $\chi(u)=\prod_{w\in S}\chi_w(u_w\bmod w)$ for characters $\chi_w$ of the
residue fields, $\mathcal P$ a space of locally constant compactly supported functions on $\exMat{n}{r'}(E_S)$ stable under
$\Psi\mapsto\Psi(g\,\cdot)$ for $g\in\exGL_n(E_S)$, and suppose $\Psi^{\exstd}_s\in\mathcal P$ for some $s\in\exMat{r'}{n}(\cO_S)$
having an integral right inverse $x$ ($sx=1$). Then $\mathcal P$ contains every locally constant $\Psi$ that has a partner $\Phi$
over $\cO_S$.
\end{lemma}

\begin{proof}
Let $p=\Psi^{\exstd}_s$, $K=\exGL_n(\cO_S)$ with Haar probability measure, $\varpi=(\varpi_w)_{w\in S}$ uniformisers, and $\Psi$
locally constant with partner $\Phi$ over $\cO_S$. By \cref{p6:ex:lem:partners}(a),(c), $\Psi$ vanishes off the primitive matrices
$y_k$ ($k\in K$), in particular it has compact support; so there is $c\ge1$ with $\Psi(\varpi^ct+y)=\Psi(y)$ for all $y$ and all
integral $t$, and $\Psi(yh)=\chi(\det h)^{-1}\Psi(y)$ for $h\in\exGL_{r'}(\cO_S)$. Let $e=xs$ (an idempotent) and
$d=\varpi^{-c}(1-e)+e\in\exGL_n(E_S)$, with $d^{-1}=\varpi^c(1-e)+e$; then $sd=s$ and $dx=x$.

\emph{Step 1: for $k\in K$ and all $y$, $\Psi(k^{-1}x)\,p(dky)=|p(dky)|\,\Psi(y)$.} If $p(dky)=0$ both sides vanish. Otherwise
$z=dky$ is integral and $h=sz\in\exGL_{r'}(\cO_S)$, with $p(z)=\chi(\det h)^{-1}$ of modulus one. Since $ez=xh$,
$y=k^{-1}d^{-1}z=\varpi^ck^{-1}(z-xh)+k^{-1}xh$ with $k^{-1}(z-xh)$ integral, so $\Psi(y)=\Psi(k^{-1}xh)=p(z)\Psi(k^{-1}x)$.

\emph{Step 2: averaging.} The map $k\mapsto\Psi(k^{-1}x)\,p(dk\,\cdot)$ is locally constant on the compact group $K$ ($p$ is
invariant under an open subgroup and compactly supported), so
\[
F=\int_K\Psi(k^{-1}x)\,p(dk\,\cdot)\,dk
\]
is a finite linear combination of translates $p(g\,\cdot)$, $g\in\exGL_n(E_S)$, and lies in $\mathcal P$. By Step~1,
$F(y)=\rho(y)\Psi(y)$ with $\rho(y)=\int_K|p(dky)|\,dk=\mathrm{vol}\{k\in K:p(dky)\neq0\}$.

\emph{Step 3: $\rho$ is a positive constant on the primitive matrices.} By invariance of Haar measure, $\rho(k_0y)=\rho(y)$ for
$k_0\in K$; and $K$ acts transitively on the primitive $n\times r'$ matrices ($y=y_{k_1}=k_1\iota$ with $\iota$ the standard
inclusion, so $y=k_1k_2^{-1}x$ if $x=k_2\iota$; $x$ is primitive because $sx=1$). So $\rho$ is constant on primitive matrices, equal
to $\rho(x)$. For $k\in1+\varpi^c\exMat nn(\cO_S)$ the matrix $dkx=x+d(k-1)x$ is integral ($d\varpi^c$ is integral) and
$s\,dkx=skx\in1+\varpi^c\exMat{r'}{r'}(\cO_S)$ is invertible, so $\rho(x)\ge\mathrm{vol}(1+\varpi^c\exMat nn(\cO_S))>0$.

Since $\Psi$ vanishes off primitive matrices, $F=\rho(x)\Psi$, and $\Psi=F/\rho(x)\in\mathcal P$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace functionals on partners]\label{p6:ex:lem:factor}
Let $S$, $\chi(u)=\prod_{w\in S}\chi_w(u_w\bmod w)$ be as in \cref{p6:ex:lem:stable}, $\chi_S$ a character of $E_S^\times$ extending $\chi$ on $\cO_S^\times$
(in the application $\chi_S(t)=\nu(t/\bar t)|t|^{n/2}$, \cref{p6:ex:ss:laws}), and, for every $m\ge0$, $R_m\subset\exGL_m(E_S)$ a set of
\emph{symmetric} matrices containing exactly one element of each left coset of $\exGL_m(\cO_S)$ (such sets exist, and $R_m$ then contains exactly
one element of each right coset as well; see the proof). For $y\in\exMat n{r'}(E_S)$ with a left inverse, $x\in\exMat rn(E_S)$ with a right
inverse, and locally constant compactly supported $\Psi$, $\Phi$ supported on matrices with a left, resp.\ right, inverse, put
\[
\sigma_y(\Psi)=\sum_{\rho\in R_{r'}}\chi_S(\det\rho)\Psi(y\rho),\qquad\sigma'_x(\Phi)=\sum_{\rho\in R_r}\chi_S(\det\rho)\Phi(\rho x)
\]
(finite sums). A \emph{matched pair} is a pair $(\Phi,\Psi)$ of such functions with $\sigma'_{x_k}(\Phi)=\chi_S(\det k)\sigma_{y_k}(\Psi)$ for all
$k\in\exGL_n(E_S)$; $L$ is the space of second members of matched pairs. Let $\Lambda_1$ be a linear map from the locally constant compactly supported
functions on $\exMat{r}{n}(E_S)$ supported on matrices with a right inverse to some vector space, such that $\chi_S(\det h)\Lambda_1(\Phi(h\,\cdot))=\Lambda_1(\Phi)$
for $h\in\exGL_r(E_S)$. Then:
\begin{enumerate}[label=(\roman*)]
\item the matched pairs form a subspace, stable under $k_0\cdot(\Phi,\Psi)=(\chi_S(\det k_0)^{-1}\Phi(\cdot\,k_0^{-1}),\Psi(k_0\,\cdot))$, $k_0\in\exGL_n(E_S)$;
 in particular $L$ is stable under $\Psi\mapsto\Psi(k_0\,\cdot)$;
\item every partner pair $(\Phi,\Psi)$ over $\cO_S$ for $\chi$ with $\Psi$ locally constant is a matched pair (in particular $\Phi$ is locally constant);
\item there is a linear map $T$ on $L$ with $T(\Psi)=\Lambda_1(\Phi)$ for every matched pair $(\Phi,\Psi)$.
\end{enumerate}
\end{lemma}

\begin{proof}

Throughout, $F=E_S=\prod_{w\in S}E_w$, $\cO=\cO_S$, $K_m=\exGL_m(\cO)$, and ``locally constant compactly supported'' is abbreviated l.c.c.s.; the support
$\{\Phi\ne0\}$ of an l.c.c.s.\ function is compact and open. A matrix over $F$ has a left (right) inverse iff its component at every $w\in S$ has full
column (row) rank. An $n\times m$ matrix $y$ is \emph{primitive} if it is integral and has an integral left inverse, an $m\times n$ matrix $x$ if
$x^{\mathsf T}$ is primitive (integral with an integral right inverse); $\mathrm{Prim}$ denotes the set of primitive matrices of the relevant
shape.

\emph{(F1) Primitive matrices.} An integral $n\times m$ matrix $y$ is primitive iff $y\bmod w$ has rank $m$ for every $w\in S$. (If so, at each $w$ some
$m\times m$ submatrix $y_{w,I}$ on a set $I$ of rows has unit determinant, and $y_{w,I}^{-1}$ placed in the columns $I$ is an integral left inverse;
conversely $Ly=1$ reduces modulo $w$.) Hence $\mathrm{Prim}$ is compact and open. A primitive $y$ is $y_k$ for some $k\in\exGL_n(\cO)$, and a primitive $x$
is $x_k$ for some $k\in\exGL_n(\cO)$ (\cref{p6:ex:def:partners}): $\cO^n/y\cO^m$ is free at each $w$ (it is finitely generated, and torsion free since
$y$ has a left inverse), so the columns of $y$ extend to a basis; for $x$ apply this to $x^{\mathsf T}$ and use that the rows $I_{\cV}$ of $k^{-1}$
are the columns $I_{\cV}$ of $k^{-\mathsf T}$.

\emph{(F2) Primitive parts.} Every $n\times m$ matrix $y$ with a left inverse is $y=y_0g$ with $y_0$ primitive and $g\in\exGL_m(F)$, and for
$g'\in\exGL_m(F)$, $yg'$ is primitive iff $g'\in g^{-1}K_m$. Indeed, let $V\subset F^n$ be the column space of $y$ (free of rank $m$ at each $w$) and
$\mathcal M=V\cap\cO^n$. At each $w$, $\mathcal M_w$ is finitely generated and torsion free, hence free, of rank $m$ (it spans $V_w$), and
$\cO_w^n/\mathcal M_w$ embeds in $F_w^n/V_w$, so it is torsion free and $\mathcal M_w$ is a direct summand of $\cO_w^n$; a basis $y_0$ of $\mathcal M$ is
therefore primitive, and $y=y_0g$ since both are bases of $V$. Conversely, if $y_1$ is primitive with column space $V$ and integral left inverse $L$,
every $u\in\mathcal M$ is $u=y_1c$ with $c=Lu$ integral; so the columns of any primitive matrix with column space $V$ form a basis of $\mathcal M$, and two
such matrices differ by an element of $K_m$ on the right. Apply this to $y_1=yg'=y_0(gg')$: it is primitive iff $gg'\in K_m$. Transposing, every
$m\times n$ matrix $x$ with a right inverse is $x=hx_0$ with $x_0$ primitive, and $h'x$ is primitive iff $h'\in K_mh^{-1}$.

\emph{(F3) Symmetric representatives.} Every left coset $gK_m$ contains a symmetric matrix: by the elementary divisor theorem over the principal ideal
domains $\cO_w$, $g=k_1ak_2$ with $k_i\in K_m$ and $a$ diagonal, and $gk_2^{-1}k_1^{\mathsf T}=k_1ak_1^{\mathsf T}$ is symmetric and lies in $gK_m$. Let
$R_m\subset\exGL_m(F)$ contain exactly one symmetric matrix of each left coset. Then $R_m$ also contains exactly one element of each right coset:
if $K_m\rho=K_m\rho'$ with $\rho,\rho'\in R_m$, transposing gives $\rho K_m=\rho'K_m$, so $\rho=\rho'$; and a right coset $K_mg$ is the transpose of the left
coset $g^{\mathsf T}K_m=\rho K_m$ ($\rho\in R_m$), so it equals $K_m\rho^{\mathsf T}=K_m\rho$.

\emph{(F4) Consequences.} By (F2), (F3): for $y$ with a left inverse, exactly one $\rho\in R_m$ makes $y\rho$ primitive (the left coset $g^{-1}K_m$); for
$x$ with a right inverse, exactly one $\rho\in R_m$ makes $\rho x$ primitive (the right coset $K_mh^{-1}$), and exactly one makes $\rho^{-1}x$
primitive ($\rho\in hK_m$). So the sets $\mathrm{Prim}\,\rho^{-1}=\{y:y\rho\in\mathrm{Prim}\}$ ($\rho\in R_m$) are open, pairwise disjoint and cover the
matrices with a left inverse; likewise the sets $\rho\,\mathrm{Prim}=\{x:\rho^{-1}x\in\mathrm{Prim}\}$ for the matrices with a right inverse.

\emph{(F5) Finiteness.} Let $\Psi$ be l.c.c.s.\ on $\exMat n{r'}(F)$ with support in the matrices with a left inverse, and $y$ with a left inverse,
$y=y_0g$. The compact support meets only finitely many of the open sets $\mathrm{Prim}\,\rho_i^{-1}$ of (F4); if $\Psi(y\rho)\ne0$ then $y\rho\rho_i\in\mathrm{Prim}$
for one of them, so $\rho\in g^{-1}K_{r'}\rho_i^{-1}$, a compact set, which meets only finitely many left cosets of $K_{r'}$ and hence contains only finitely
many elements of $R_{r'}$. So the sum $\sigma_y(\Psi)$ is finite. Likewise $\sigma'_x(\Phi)$ is a finite sum; and for $\Phi$ l.c.c.s.\ with support in the
matrices with a right inverse, the set $R_\Phi=\{\rho\in R_r:\rho\,\mathrm{Prim}\cap\{\Phi\ne0\}\ne\emptyset\}$ is finite, and $\Phi(\rho x)\ne0$ with $x$
primitive forces $\rho\in R_\Phi$.

\emph{Proof of (i).} The conditions are linear, so the matched pairs form a subspace. Let $k_0\in\exGL_n(F)$, $\Phi'=\chi_S(\det k_0)^{-1}\Phi(\cdot\,k_0^{-1})$,
$\Psi'=\Psi(k_0\,\cdot)$; they are again l.c.c.s.\ with supports in the right (left) invertible matrices. Since $y_{k_0k}=k_0y_k$ and $x_{k_0k}=x_kk_0^{-1}$,
\[
\sigma'_{x_k}(\Phi')=\chi_S(\det k_0)^{-1}\sigma'_{x_{k_0k}}(\Phi)=\chi_S(\det k_0)^{-1}\chi_S(\det k_0k)\,\sigma_{y_{k_0k}}(\Psi)=\chi_S(\det k)\,\sigma_{y_k}(\Psi').
\]

\emph{Proof of (ii).} Let $(\Phi,\Psi)$ be partners over $\cO$ with $\Psi$ locally constant. By \cref{p6:ex:lem:partners}(a) and (F1), $\Psi$ and $\Phi$ vanish
off $\mathrm{Prim}$, which is compact; so $\Psi$ is l.c.c.s.\ with support in the left invertible matrices. \emph{$\Phi$ is locally constant}: off the closed
set $\mathrm{Prim}$ it vanishes near every point. Let $x=x_k\in\mathrm{Prim}$, $k\in\exGL_n(\cO)$, and $c\ge1$ such that $\Psi$ is invariant under translation by
$\varpi^c\exMat n{r'}(\cO)$. If $x'\equiv x\bmod\varpi^c$, let $k'^{-1}$ be $k^{-1}$ with the rows $I_{\cV}$ replaced by $x'$; then $k'^{-1}\equiv k^{-1}$, so
$k'\in\exGL_n(\cO)$, $k'\equiv k\bmod\varpi^c$, $x_{k'}=x'$, $y_{k'}\equiv y_k$, and $\det k'\equiv\det k$ modulo $\varpi$; as $\chi$ factors through the residue
fields, $\Phi(x')=\chi(\det k')\Psi(y_{k'})=\chi(\det k)\Psi(y_k)=\Phi(x)$.

Now let $k\in\exGL_n(F)$. By (F4) there are unique $\rho\in R_{r'}$ with $y_k\rho$ primitive and $\rho'\in R_r$ with $\rho'x_k$ primitive, so
$\sigma_{y_k}(\Psi)=\chi_S(\det\rho)\Psi(y_k\rho)$ and $\sigma'_{x_k}(\Phi)=\chi_S(\det\rho')\Phi(\rho'x_k)$. Put $k_1=k\,\mathrm{diag}(\rho,\rho'^{-1})$ (blocks
$I_{\cV'},I_{\cV}$); by \cref{p6:ex:lem:partners}(b), $y_{k_1}=y_k\rho$, $x_{k_1}=\rho'x_k$, $\det k_1=\det k\det\rho\det\rho'^{-1}$. \emph{There is
$k'\in\exGL_n(\cO)$ with $(x_{k'},y_{k'})=(x_{k_1},y_{k_1})$:} by (F1) choose $k''\in\exGL_n(\cO)$ with $y_{k''}=y_{k_1}$. The rows of $x_{k''}$ and of $x_{k_1}$
are independent and annihilate the columns of $y_{k_1}$, so both row spaces are the annihilator of the column space of $y_{k_1}$; both matrices are
primitive, so by (F2) (transposed) $x_{k_1}=ux_{k''}$ with $u\in K_r$; take $k'=k''\mathrm{diag}(1,u^{-1})$. Then by \cref{p6:ex:lem:partners}(b)
$k'\in k_1U_P$ and $\det k'=\det k_1\in\cO^\times$, and the partner relation gives $\Phi(x_{k_1})=\chi(\det k')\Psi(y_{k_1})=\chi_S(\det k_1)\Psi(y_{k_1})$
($\chi_S=\chi$ on units). Hence
\[
\sigma'_{x_k}(\Phi)=\chi_S(\det\rho')\chi_S(\det k\det\rho\det\rho'^{-1})\Psi(y_k\rho)=\chi_S(\det k)\,\sigma_{y_k}(\Psi).
\]

\emph{Proof of (iii).} \emph{Reduction of $\Lambda_1$ to primitive matrices.} Let $\Phi$ be l.c.c.s.\ with support in the right invertible matrices. By (F4),
$\Phi=\sum_{\rho\in R_\Phi}\Phi_\rho$ with $\Phi_\rho(x)=\Phi(x)\mathbf 1_{\mathrm{Prim}}(\rho^{-1}x)$, a finite sum (F5) of l.c.c.s.\ functions with the same kind of
support. The equivariance of $\Lambda_1$ with $h=\rho$ gives $\Lambda_1(\Phi_\rho)=\chi_S(\det\rho)\Lambda_1(\Phi_\rho(\rho\,\cdot))$, and
$\Phi_\rho(\rho x)=\Phi(\rho x)\mathbf 1_{\mathrm{Prim}}(x)$. Hence
\begin{equation}\label{p6:gf:fac:eq:red}
\Lambda_1(\Phi)=\Lambda_1(\Phi^\flat),\qquad\Phi^\flat(x):=\mathbf 1_{\mathrm{Prim}}(x)\sum_{\rho\in R_\Phi}\chi_S(\det\rho)\Phi(\rho x)=\mathbf 1_{\mathrm{Prim}}(x)\,\sigma'_x(\Phi),
\end{equation}
the last equality by (F5); $\Phi^\flat$ is l.c.c.s.\ with support in $\mathrm{Prim}$.
\emph{Definition of $T$.} For every primitive $x$ fix $k_x\in\exGL_n(\cO)$ with $x_{k_x}=x$ (F1), and for $\Psi\in L$ put
$\Psi^\sharp(x)=\mathbf 1_{\mathrm{Prim}}(x)\chi_S(\det k_x)\sigma_{y_{k_x}}(\Psi)$. If $(\Phi,\Psi)$ is matched, the matching condition at $k=k_x$ gives
$\Psi^\sharp=\Phi^\flat$; in particular $\Psi^\sharp$ is l.c.c.s.\ with support in the right invertible matrices, and $\Psi\mapsto\Psi^\sharp$ is linear on
the subspace $L$. Put $T(\Psi)=\Lambda_1(\Psi^\sharp)$. Then $T$ is linear on $L$ and, by \eqref{p6:gf:fac:eq:red}, $T(\Psi)=\Lambda_1(\Phi^\flat)=\Lambda_1(\Phi)$ for every
matched pair $(\Phi,\Psi)$. The stability of $L$ is (i).

\emph{Degenerate shapes.} For $r'=0$ (used in \cref{p6:ex:lem:constant}) $\exGL_0$ is trivial, the only $n\times0$ matrix is primitive, $R_0=\{1\}$, and
$\sigma_y(\Psi)$ is the value of $\Psi$ at that matrix; the proof applies verbatim.

\emph{Relation to the literature.} The reduction of a functional with this equivariance to its values on primitive matrices is the usual
passage from $\exGL_r(F)$-equivariant functionals to the quotient by $\exGL_r(\cO)$ (Iwasawa/Cartan decomposition); we found no source for the
statement in this form and give the proof. Inputs: \cref{p6:ex:lem:partners}(a),(b); the elementary divisor theorem; nothing from Parts~III--V.
 \end{proof}

\paragraph{Square laws over a finite ring.} Now let $R$ be a finite commutative ring and $\chi$ a multiplicative character of $R$.

\begin{definition}[square law]\label{p6:ex:def:squarelaw}
Let $I_W=I_{\cV'}\sqcup I_{\cV}$ with $\#I_W=n$, $\#I_{\cV}=r$, $\#I_{\cV'}=r'$ and $c\in\C$. Functions $L$ on $\exMat{r}{n}(R)$ and
$L'$ on $\exMat{n}{r'}(R)$ \emph{satisfy the square law with constant $c$} if
\begin{enumerate}[label=(SL\arabic*)]
\item $L(hx)=\chi(\det h)L(x)$ for $h\in\exGL_r(R)$, and $L'(yg)=\chi(\det g)L'(y)$ for $g\in\exGL_{r'}(R)$;
\item $\sum_y\Psi(y)L'(y)=c\sum_x\Phi(x)L(x)$ for all partners $(\Phi,\Psi)$ for $\chi$ (over $R$).
\end{enumerate}
This is the square-law relation of both editions of the formal proof.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace pointwise form of the square law]\label{p6:ex:lem:pointwise}
Let $L,L'$ satisfy (SL1). Then (SL2) holds with constant $c$ if and only if
\begin{equation}\label{p6:ex:eq:pointwise}
\#\exGL_{r'}(R)\;L'(y_k)=c\;\#\exGL_r(R)\;\chi(\det k)\;L(x_k)\qquad\text{for all }k\in\exGL_n(R).
\end{equation}
\end{lemma}

\begin{proof}
Suppose (SL2). Fix $k$ and let $\Psi_k$ be supported on $y_k\exGL_{r'}(R)$ with $\Psi_k(y_kg)=\chi(\det g)^{-1}$, and $\Phi_k$
supported on $\exGL_r(R)x_k$ with $\Phi_k(hx_k)=\chi(\det k)\chi(\det h)^{-1}$. These are well defined: $y_kg=y_kg'$ forces $g=g'$
($y_k$ has a left inverse) and $hx_k=h'x_k$ forces $h=h'$ ($x_k$ has a right inverse). They are partners: by
\cref{p6:ex:lem:partners}(b), $x_{k'}\in\exGL_r(R)x_k$ iff $y_{k'}\in y_k\exGL_{r'}(R)$ iff $k'=km$ with $m\in P$, and then
$\Phi_k(x_{km})=\Phi_k(h^{-1}x_k)=\chi(\det k)\chi(\det h)=\chi(\det(km))\chi(\det g)^{-1}=\chi(\det(km))\Psi_k(y_kg)$. Now
$\sum_y\Psi_kL'=\sum_g\chi(\det g)^{-1}\chi(\det g)L'(y_k)=\#\exGL_{r'}(R)L'(y_k)$ and $\sum_x\Phi_kL=\sum_h\chi(\det
k)\chi(\det h)^{-1}\chi(\det h)L(x_k)=\#\exGL_r(R)\chi(\det k)L(x_k)$; (SL2) gives \eqref{p6:ex:eq:pointwise}.

Conversely, assume \eqref{p6:ex:eq:pointwise} and let $(\Phi,\Psi)$ be partners. The map $k\mapsto y_k$ has fibres of size
$N_y=\#\{m\in\exGL_n(R):m|_{I_{\cV'}}=\binom10\}=\#\exGL_r(R)\,\#R^{rr'}$ over its image, and $k\mapsto x_k$ fibres of size
$N_x=\#\exGL_{r'}(R)\,\#R^{rr'}$. Hence, we obtain
\[
\begin{aligned}
\sum_y\Psi(y)L'(y) =\frac1{N_y}\sum_k\Psi(y_k)L'(y_k)&=\frac{c\,\#\exGL_r(R)}{N_y\,\#\exGL_{r'}(R)}\sum_k\chi(\det k)\Psi(y_k)L(x_k)\\
&=\frac{c\,\#\exGL_r(R)\,N_x}{N_y\,\#\exGL_{r'}(R)}\sum_x\Phi(x)L(x),
\end{aligned}
\]
and the factor in front of $\sum_x\Phi L$ is $c$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\NumberTag{LIN}\enspace the forms in which the square law is used]\label{p6:ex:cor:forms}
Let $L,L'$ satisfy the square law with constant $c$.
\begin{enumerate}[label=(\roman*)]
\item (\emph{Kernel form.}) Let $\delta(x,y)=\chi(\det k)/\#\exGL_{r'}(R)$ if $(x,y)=(x_k,y_k)$ for some $k\in\exGL_n(R)$, and
$\delta(x,y)=0$ otherwise (well defined by \cref{p6:ex:lem:partners}(b)). Then $L'(y)=c\sum_x\delta(x,y)L(x)$ for every $y$ of the
form $y_k$, i.e.\ (when $R$ is a finite product of local rings) for every $y$ with a left inverse.
\item (\emph{Next-datum form.}) Let $I_W=N\sqcup A\sqcup B$, $I_{\cV'}=A$, $I_{\cV}=N\sqcup B$ (so that, in the notation above,
$L$ lives on $(N\sqcup B)\times(N\sqcup A\sqcup B)$ matrices and $L'$ on $(N\sqcup A\sqcup B)\times A$ matrices). For a function $p$
on $\exMat{N}{A}(R)$ let
\[
p^+\begin{pmatrix}x_{11}&x_{12}\\x_{21}&x_{22}\end{pmatrix}=\frac{\mathbf 1[x_{21}=0,\ x_{22}=1_B]\;p(-x_{11})}{\#\exMat{N}{B}(R)}
\]
on $(N\sqcup B)\times(A\sqcup B)$ matrices, and let $\iota_A=\binom{1_A}{0}$, $\iota_N=\binom{1_N}0$ be the standard inclusions. Then
\begin{equation}\label{p6:ex:eq:next}
\#\exGL_A(R)\sum_{y\in\exMat{N}{A}(R)}p(y)\,L'\!\begin{pmatrix}y\\\iota_A\end{pmatrix}
=c\,\#\exGL_{N\sqcup B}(R)\sum_{x}p^+(x)\,L\bigl(\iota_N\ \ x\bigr).
\end{equation}
\item (\emph{Fourier form.}) Suppose moreover that $R=\prod_wk_w$ is a finite product of finite fields, $\chi=\prod\chi_w$ with
every $\chi_w$ non-trivial, and $\psi$ is an additive character of $R$ whose restriction to each $k_w$ is non-trivial. Let
$A=N\sqcup T$, $B=T$ in (ii), $\#N=n_0$, $\#T=t_0$, and for a function $f$ on $\exMat{a}{b}(R)$ let
$\widehat f(\rho)=\sum_vf(v)\psi(\tr(\rho v))$ ($\rho\in\exMat{b}{a}(R)$). Then there is $\gamma\in\C$, depending only on
$(R,\chi,\psi,n_0,t_0)$, with
\[
|\gamma|^2\,(\#R)^{t_0(t_0+2n_0)}=1
\]
such that for every function $p$ on $\exMat{(N\sqcup T)}{N}(R)$ and every $(c,L,L')$ satisfying the square law for this shape,
\begin{equation}\label{p6:ex:eq:fourier}
\sum_{y\in\exMat{N}{(N\sqcup T)}(R)}\widehat{\bar p}(y)\,L'\!\begin{pmatrix}y\\\iota_{N\sqcup T}\end{pmatrix}
=\gamma\,c\sum_{x}\widehat{\overline{p^{+}}}(x)\,L\bigl(\iota_N\ \ x\bigr),
\end{equation}
where now $p^+$ is given by the transposed construction of (ii) (the next datum built from $p$ for the shape $(N\sqcup T)\sqcup T$ by $N$, so $p^+$ lives on
$((N\sqcup T)\sqcup T)\times(N\sqcup T)$ matrices and $\widehat{\overline{p^+}}$ on $(N\sqcup T)\times((N\sqcup T)\sqcup T)$ matrices).
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By \cref{p6:ex:lem:partners}(b), $\delta(x,y_k)\neq0$ exactly for $x=h^{-1}x_k$, $h\in\exGL_r(R)$, with value $\chi(\det
k)\chi(\det h)/\#\exGL_{r'}(R)$. So $c\sum_x\delta(x,y_k)L(x)=c\,\chi(\det k)\#\exGL_{r'}(R)^{-1}\sum_h\chi(\det h)L(h^{-1}x_k)=c\,\chi(\det
k)\,\#\exGL_r(R)\,\#\exGL_{r'}(R)^{-1}L(x_k)$, which is $L'(y_k)$ by \eqref{p6:ex:eq:pointwise}. Over a finite product of local
rings every $n\times r'$ matrix with a left inverse is $y_k$ for some $k$ (complete it to a basis).

(ii) For $y\in\exMat NA(R)$ let $k_y=\Bigl(\begin{smallmatrix}1_N&y&0\\0&1_A&0\\0&0&1_B\end{smallmatrix}\Bigr)$ (blocks
$N,A,B$). Its columns $A$ are $\binom{y}{\iota_A}$ and the rows $N\sqcup B$ of $k_y^{-1}$ are
$\bigl(\iota_N\ \ \bigl(\begin{smallmatrix}-y&0\\0&1_B\end{smallmatrix}\bigr)\bigr)$; $\det k_y=1$. By
\eqref{p6:ex:eq:pointwise},
\[
\#\exGL_A(R)\,L'\!\begin{pmatrix}y\\\iota_A\end{pmatrix}=c\,\#\exGL_{N\sqcup B}(R)\,L\Bigl(\iota_N\ \ \begin{pmatrix}-y&0\\0&1_B\end{pmatrix}\Bigr).
\]
For $z\in\exMat NB(R)$, left multiplication by $u_z=\bigl(\begin{smallmatrix}1_N&-z\\0&1_B\end{smallmatrix}\bigr)\in\exGL_{N\sqcup
B}(R)$ fixes $\iota_N$ and maps $\bigl(\begin{smallmatrix}-y&z\\0&1\end{smallmatrix}\bigr)$ to
$\bigl(\begin{smallmatrix}-y&0\\0&1\end{smallmatrix}\bigr)$; as $\det u_z=1$, (SL1) shows that $L(\iota_N\ x)$ does not depend on
$x_{12}$ when $x_{21}=0$, $x_{22}=1$. Multiplying by $p(y)$, summing over $y$, and writing the right side as the average over
$x_{12}=z$ gives \eqref{p6:ex:eq:next}.

(iii) \emph{Matrix Gauss sums.} Let $\mathcal F(S)(\rho)=\sum_{d\in M_{T}(R)}S(d)\psi(\tr(\rho d))$ for functions $S$ on $T\times
T$ matrices. Since every $\psi|_{k_w}$ is non-trivial, the pairing $(\rho,d)\mapsto\psi(\tr(\rho d))$ is non-degenerate and
$\sum_\rho\psi(\tr(\rho d))=\#R^{t_0^2}\mathbf 1[d=0]$. Let $S$ satisfy $S(gd)=\chi(\det g)S(d)$ for $g\in\exGL_T(R)$. Then
$\mathcal F(S)(\rho g)=\chi(\det g)^{-1}\mathcal F(S)(\rho)$. If $\rho$ is singular, some component $\rho_w$ has a non-zero kernel
vector $u$; choose $\lambda\in k_w^\times$ with $\chi_w(\lambda)\neq1$ and $g$ equal to $1$ at the other components and to
$1+(\lambda-1)\pi_u$ at $w$, $\pi_u$ a projection onto $k_wu$; then $\rho g=\rho$ and $\chi(\det g)=\chi_w(\lambda)\neq1$, so
$\mathcal F(S)(\rho)=0$. Hence $\mathcal F(S)(\rho)=\chi^{-1}(\det\rho)\mathcal F(S)(1)$ for all $\rho$. Fourier inversion at
$d=1$ gives $S(1)=\#R^{-t_0^2}\mathcal F(S)(1)\,\overline{G}$ with $G=\sum_{\rho\in\exGL_T(R)}\chi(\det\rho)\psi(\tr\rho)$; for $S=\chi\circ\det$
this gives $|G|^2=\#R^{t_0^2}$, and in general
\begin{equation}\label{p6:ex:eq:gauss}
\sum_{d}S(d)\psi(\tr d)=G\cdot S(1).
\end{equation}
\emph{The identity.} Write $\ell(x_{11})=L\bigl(\iota_N\ \bigl(\begin{smallmatrix}x_{11}&0\\0&1_T\end{smallmatrix}\bigr)\bigr)$ for
$x_{11}\in\exMat{N}{(N\sqcup T)}(R)$. On the left of \eqref{p6:ex:eq:fourier}, $\widehat{\bar p}(y)=\sum_v\overline{p(v)}\psi(\tr(yv))$;
apply \eqref{p6:ex:eq:next} (with $\#\exGL_A=\#\exGL_{N\sqcup B}$, as $A=N\sqcup T$, $B=T$) to $p_v(y)=\psi(\tr(yv))$ and use the
independence of $x_{12}$ shown in (ii):
\[
\text{LHS}=c\sum_v\overline{p(v)}\sum_{x_{11}}\psi(-\tr(x_{11}v))\,\ell(x_{11}).
\]
On the right, write $x=\bigl(\begin{smallmatrix}a&b&e\\c'&d'&f\end{smallmatrix}\bigr)$ with rows $N,T$ and columns $N,T,T$, and the
argument of $\overline{p^+}$ as $v'=\bigl(\begin{smallmatrix}v_{11}&v_{12}\\0&1_T\end{smallmatrix}\bigr)$, $v_{11}=\binom\alpha\beta$,
$v_{12}=\binom{\gamma'}{\delta}$ (rows $N,T$). Then $\tr(xv')=\tr(a\alpha+b\beta)+\tr(c'\gamma'+d'\delta+f)$, and summing over
$v_{12}$ (which $p^+$ does not see) gives $\#\exMat{(N\sqcup T)}{T}(R)\cdot\mathbf 1[c'=0,d'=0]$, which cancels the normalisation of
$p^+$. For $c'=d'=0$ the function $f\mapsto L(\iota_N\ x)$ satisfies $L(\iota_N\ x)|_{f\mapsto gf}=\chi(\det g)L(\iota_N\ x)$
(left multiplication by $\exdiag(1_N,g)$, which fixes $\iota_N$), so by \eqref{p6:ex:eq:gauss} the sum over $f$ with weight
$\psi(\tr f)$ equals $G$ times its value at $f=1$, and at $f=1$ the block $e$ can be removed by the unipotent
$\bigl(\begin{smallmatrix}1&-e\\0&1\end{smallmatrix}\bigr)$. Hence, we deduce that
\[
\begin{aligned}
\sum_x\widehat{\overline{p^+}}(x)\,L\bigl(\iota_N\ \ x\bigr) &= G\,\#R^{n_0t_0}\sum_{x_{11}=(a\,b)}\ell(x_{11})\sum_{v_{11}}\overline{p(-v_{11})}\psi(\tr(x_{11}v_{11}))\\
&=G\,\#R^{n_0t_0}\sum_v\overline{p(v)}\sum_{x_{11}}\psi(-\tr(x_{11}v))\ell(x_{11}).
\end{aligned}
\]
Comparing with the left side, \eqref{p6:ex:eq:fourier} holds with $\gamma=(G\,\#R^{n_0t_0})^{-1}$, and $|\gamma|^2=\#R^{-t_0^2-2n_0t_0}$.
\end{proof}

\begin{remark}[exact forms consumed elsewhere]\label{p6:ex:rem:consumers}
(i) is the form used by the crude rows;
(ii) and (iii) are the forms used to realise the triangle: (ii) gives the commutation of
a weighted square, (iii) the adjoint law. The statements of the formal proof of (i) also record that the non-zero values of
$d(y)\delta(x,y)$ (for a choice $d$ of one representative per orbit $y\exGL_{r'}(R)$, weighted by $\#\exGL_{r'}(R)$) are roots of
unity, and that left-invertibility passes between complementary blocks of $y$ and $x$; both follow at once from the description
of the support of $\delta$ in the proof of (i) and \cref{p6:ex:lem:partners}(a).
\end{remark}

\subsection{Laws of the two sides; the difference as an equivariant map}\label{p6:ex:ss:laws}
In this subsection $\nu$ is a \emph{split tame character of weight $\mu$}: a character of $[U(1)]$ of weight $\mu>0$ whose tame part
is non-trivial exactly on a non-empty finite set $S$ of finite places with $S\cap\bar S=\emptyset$; this is the same as $\nu$ tame of
weight $\mu$ for $(\mathfrak m_S,\chi)$ with $\mathfrak m_S=\prod_{w\in S}w$ and $\chi(u)=\nu(u/\bar u)$ ($u\in\cO_S^\times$). We
write $\chi_S(t)=\nu(t/\bar t)\,|t|^{n/2}$ for $t\in E_S^\times$ ($t$ read as an idele supported on $S$), a character of $E_S^\times$
extending $\chi$ on $\cO_S^\times$, and $\upsilon_S(t)=\upsilon(t)|t|^{1/2}$. For $g\in U(W)(\bbA_f)$ with components $1$ outside
$S\cup\bar S$ we write $g_S\in\exGL_n(E_S)$ for its components at $S$ (in the split model).

\begin{lemma}[\NumberTag{LIN}\enspace translation laws]\label{p6:ex:lem:laws}
Let $n=\rk W$ be even, $v,v'$ rapidly decreasing, $\Phi$ (resp.\ $\Psi$) a finite datum at $S$ supported on matrices with a right
(resp.\ left) inverse. For $g$ as above and $x\in U(W)(\bbA)$:
\begin{enumerate}[label=(\alph*)]
\item $\Theta^{\exlg}_\nu\bigl(v,\chi_S(\det g_S)^{-1}\Phi(\,\cdot\,g_S^{-1})\bigr)(xg)=\upsilon_S(\det g_S)^{-r'}\,\Theta^{\exlg}_\nu(v,\Phi)(x)$;
\item $\Theta^{\exsm}_\nu\bigl(v',\Psi(g_S\,\cdot\,)\bigr)(xg)=\upsilon_S(\det g_S)^{-r'}\,\Theta^{\exsm}_\nu(v',\Psi)(x)$;
\item both sides are right invariant under $\{k\in K_0:k_w=1\ (w\in S\cup\bar S)\}$, and left invariant under $\Gamma_W$ (here and below $K_0\subset U(W)(\bbA_f)$
is the stabiliser of the unimodular lattice of $W$, finite places only, Part~III, \xlab{p3:sec:forms});
\item $\chi_S(\det h)\,\Theta^{\exlg}_\nu(v,\Phi(h\,\cdot))=\Theta^{\exlg}_\nu(v,\Phi)$ for $h\in\exGL_r(E_S)$.
\end{enumerate}
\end{lemma}

\begin{proof}

\emph{Conventions.} All theta integrals below converge absolutely by \cref{p6:ex:lem:tb}(a) (the data are supported on matrices with a right inverse at
every place of $A=S$, resp.\ $A=\bar S$; see the reading of $\Psi^t_{\bar S}$ below), so translations may be moved inside them. For a place $v$ of
$E^+$ below $w\in S$ we use Part~III, \xlab{p3:gf:lem:splitplace} (proved, Part~III) at $v$, with the Schr\"odinger coordinate at $w$ for the large side and at
$\bar w$ for the small side (the lemma applies with either place above $v$ in the role of its $w$); for $g$ supported at $S\cup\bar S$ the operator
$\omega_{a,b}(g,1)$ is the product of the local operators at these places, and a locally constant compactly supported function on matrices over $E_S$ is
a finite sum of products of local ones, so the local formulas multiply. We write $c\colon E_{\bar w}\to E_w$ for complex conjugation.

\emph{Unitary points at a split place.} At the finite places $g\in U(W)$ satisfies $g^{\mathsf H}g=1$ in frame coordinates (\xlab{p3:def:space}); at $v=w\bar w$
the involution exchanges the components, so $c(g_{\bar w})=g_w^{-\mathsf T}$. For $t\in E_w^\times$, $t/\bar t\in U(1)(E^+_v)$ is the idele $t\cdot\bar t^{-1}$
(components $t$ at $w$, $c^{-1}(t)^{-1}$ at $\bar w$), as in \xlab{p3:gf:lem:splitplace}. Since $\upsilon(\bar y)=\upsilon(y)^{-1}$
(\xlab{p3:def:weildata}(c)(i)),
\begin{equation}\label{p6:gf:law:eq:ups}
    \begin{aligned}
&\upsilon(t/\bar t)=\upsilon(t)^2\quad(t\in E_w^\times\text{ or }t\in E_{\bar w}^\times),\\
&\upsilon(t')=\upsilon(t),\ |t'|_{\bar w}=|t|_w^{-1}\ \text{ for }t'=c^{-1}(t)^{-1}\in E_{\bar w}^\times .
    \end{aligned}
\end{equation}
Here and below $t\in E_S^\times$ is read as an idele supported on $S$, $|t|=\prod_{w\in S}|t_w|_w$, and products over $w\in S$ are understood.

\emph{Reading of $\Psi^t_{\bar S}$.} By \cref{p6:ex:def:lgsm}, the finite datum of $\Theta^{\exsm}_\nu(v',\Psi)$ at $\bar S$ is
$\Psi^\circ(X):=\Psi^t_{\bar S}(X)=\Psi\bigl(c(X)^{\mathsf T}\bigr)$, $X\in\exMat{r'}{n}(E_{\bar S})$; if $\Psi$ is supported on matrices with a left inverse, $\Psi^\circ$ is
supported on matrices with a right inverse.

\emph{(a).} The pair is $(W,\cV)$ with ranks $(n,r)$ and characters $(\gamma,\gamma)$, $\gamma=\nu^{-1}\upsilon^{n/2}$. By \xlab{p3:gf:lem:splitplace}, for $g$ as in the
lemma and $t=\det g_S$,
\[
\omega_{\gamma,\gamma}(g,1)\bigl(v\otimes\Phi'\otimes\varphi^0\bigr)=\chi_b(t)^{-1}|t|^{r/2}\;v\otimes\Phi'(\cdot\,g_S)\otimes\varphi^0,\qquad
\chi_b(t)=\gamma(t/\bar t)\upsilon(t)^{-r}=\nu(t/\bar t)^{-1}\upsilon(t)^{n-r},
\]
using \eqref{p6:gf:law:eq:ups} ($\upsilon(t/\bar t)^{n/2}=\upsilon(t)^n$). Since $\Theta^{\exlg}_\nu(f)(xg)=\int\theta(\omega(x,h)\omega(g,1)f)\,dh=\Theta^{\exlg}_\nu(\omega(g,1)f)(x)$,
taking $\Phi'=\chi_S(t)^{-1}\Phi(\cdot\,g_S^{-1})$ gives the factor
\[
\chi_S(t)^{-1}\chi_b(t)^{-1}|t|^{r/2}=\nu(t/\bar t)^{-1}|t|^{-n/2}\cdot\nu(t/\bar t)\upsilon(t)^{r-n}\cdot|t|^{r/2}=\upsilon(t)^{-r'}|t|^{-r'/2}=\upsilon_S(t)^{-r'},
\]
as $n-r=r'$. This is (a).

\emph{(b).} The pair is $(W,\cV')$ with ranks $(n,r')$ and characters $(a,b)=(\nu_{[n]},\upsilon^{r'})$. At $\bar w$ the lemma gives, with $t'=\det g_{\bar w}$,
the factor $\chi_b(t')^{-1}|t'|^{r'/2}$, $\chi_b(t')=\upsilon(t'/\bar t')^{r'}\upsilon(t')^{-r'}=\upsilon(t')^{r'}$ by \eqref{p6:gf:law:eq:ups}, and the function
$X\mapsto\Psi'^\circ(Xg_{\bar w})$. Since $c(g_{\bar w})=g_w^{-\mathsf T}$, we have $t'=c^{-1}(t)^{-1}$ with $t=\det g_w$, and for $\Psi'=\Psi(g_S\,\cdot)$:
$\Psi'^\circ(Xg_{\bar w})=\Psi\bigl(g_S\,c(g_{\bar w})^{\mathsf T}c(X)^{\mathsf T}\bigr)=\Psi(c(X)^{\mathsf T})=\Psi^\circ(X)$. By \eqref{p6:gf:law:eq:ups} the factor is
$\upsilon(t)^{-r'}|t|^{-r'/2}=\upsilon_S(t)^{-r'}$, which is (b).

\emph{(d).} Let $h\in\exGL_r(E_S)$, viewed in $U(\cV)(\bbA_f)$ (components at $S\cup\bar S$). The lemma, for the pair $(W,\cV)$ and the element $(1,h)$, gives
$\omega_{\gamma,\gamma}(1,h)(v\otimes\Phi\otimes\varphi^0)=\chi_a(t)|t|^{-n/2}\,v\otimes\Phi(h^{-1}\cdot)\otimes\varphi^0$ with $t=\det h$ and
$\chi_a(t)=\gamma(t/\bar t)\upsilon(t)^{-n}=\nu(t/\bar t)^{-1}$; so the factor is $\chi_S(t)^{-1}$. The quotient measure on $[U(\cV)]$ is right invariant (as in
\xlab{p3:lem:liftconv}), so $\Theta^{\exlg}_\nu(v,\Phi)(x)=\int\theta(\omega(x,h'h)f)\,dh'=\chi_S(\det h)^{-1}\Theta^{\exlg}_\nu(v,\Phi(h^{-1}\cdot))(x)$; replacing $h$ by $h^{-1}$
gives (d).

\emph{(c).} Left $\Gamma_W$-invariance is (W2) of \xlab{p3:lem:weilformulas} (through \xlab{p3:gf:lem:globalsplit}, proved), applied under the integral. Let $k\in K_0$ with $k_w=1$ for
$w\in S\cup\bar S$. \emph{Large side.} Choose integers $e,c_1\ge0$ with $\varpi^e\{\Phi\ne0\}\subset\exMat rn(\cO_S)$ and $\Phi$ invariant under $\varpi^{c_1}\exMat rn(\cO_S)$, and
put $\Phi_1(X)=\Phi(\varpi^{-e}X)$: a function of $X\bmod\mathfrak m_1$ on integral matrices, $\mathfrak m_1=\prod_{w\in S}w^{c_1+e}$, vanishing off them. Let $h_0\in
U(\cV)(\bbA_f)$ be supported at $S\cup\bar S$ with $h_{0,w}=\varpi_w^{-e}1_r$. By \xlab{p3:gf:lem:splitplace}, $\omega(1,h_0)f_{\Phi_1}=c_0f_\Phi$ with $c_0\ne0$,
where $f_\Psi=v\otimes\Psi\otimes\varphi^0$. By (W3) (proved; it concerns the finite component only, \xlab{p3:gf:lem:sum}(b), so any archimedean component is
allowed), $\omega_{\gamma,\gamma}(k,1)f_{\Phi_1}=\gamma(\det k)^{-1}f_{\Phi_1}$, because $\bar k\equiv1$ modulo $\mathfrak m_1$ at the places of $S$. As $\omega(k,1)$ and
$\omega(1,h_0)$ commute, $\omega(k,1)f_\Phi=\gamma(\det k)^{-1}f_\Phi$. Finally $\gamma(\det k)=1$: $\det k\in U(1)(\bbA)$ has archimedean component $1$ and integral
finite part, $\gamma$ has tame part $\psi^{-1}$ (\xlab{p3:def:u1char}; $\upsilon$ has trivial tame part, \xlab{p3:lem:upsilon}(b)), $\psi_w=1$ for $w\notin S$, and
$(\det k)_w=\det k_w=1$ for $w\in S$. Hence $\Theta^{\exlg}_\nu(f)(xk)=\Theta^{\exlg}_\nu(\omega(k,1)f)(x)=\Theta^{\exlg}_\nu(f)(x)$. \emph{Small side.} The same with $A=\bar S$,
$h_0$ supported at $S\cup\bar S$ with component $\varpi^{-e}1_{r'}$ in the coordinate at $\bar w$, and $b=\upsilon^{r'}$, which has trivial tame part, so
$\upsilon^{r'}(\det k)=1$ by \xlab{p3:lem:upsilon}(b).

\emph{On the convention of Part~III.} The lemma and its proof use only the characters fixed in \cref{p6:ex:def:lgsm}, which are those of the
formal proof. They are \emph{not} Part~III's convention \xlab{p3:def:weilrep}(c) for the same pairs: that convention would put $\nu^{-1}\upsilon^{\lfloor r/2\rfloor}$
instead of $\gamma$ on $\det U(W)$ for $\Theta^{\exlg}$, and $\nu_{[r']}$ instead of $\upsilon^{r'}$ on $\det U(W)$ for $\Theta^{\exsm}$ (the characters on the integrated
groups agree with it). Since $g$ is not integrated, changing the character on $\det U(W)$ multiplies the theta integral by a character of $\det g$, as in
\cref{p6:ex:rem:opening}; no statement of this section depends on Part~III's convention, and there is nothing further to check.

\emph{Inherited.} \xlab{p3:gf:lem:splitplace} and (W3) (with (B2)), (W2) (through \xlab{p3:gf:lem:globalsplit}), all proved in Part~III; \cref{p6:ex:lem:tb} (Part~VI,
proved; its inputs are listed there). No box is inherited.
 \end{proof}

\begin{definition}[equivariant lift]\label{p6:ex:def:eqlift}
Let $\rho$ be a character of $E_S^\times$. An \emph{equivariant lift} on $U(W)$ (for $S$, $\rho$) is a pair $(\mathcal M,\mathcal D)$:
$\mathcal M$ a space of locally constant compactly supported functions on $\exMat n{r'}(E_S)$ supported on matrices with a left
inverse, and $\mathcal D$ a linear map from $\mathcal M$ to continuous left $\Gamma_W$-invariant functions on $U(W)(\bbA)$, such that
for $g$ as above and $\Psi\in\mathcal M$: $\Psi(g_S\,\cdot)\in\mathcal M$ and $\mathcal D(\Psi(g_S\,\cdot))(xg)=\rho(\det g_S)\mathcal D\Psi(x)$;
and $\mathcal D\Psi$ is right invariant under $\{k\in K_0:k_w=1\ (w\in S\cup\bar S)\}$.
\end{definition}

\begin{proposition}[\AnalysisTag{ANA}\enspace the difference]\label{p6:ex:prop:difference}
Let $n$ be even, $v,v'$ rapidly decreasing and $c\in\C$. There is an equivariant lift $(\mathcal M,\mathcal D)$ on $U(W)$ for $S$ and
$\rho=\upsilon_S^{-r'}$ such that for all partners $(\Phi,\Psi)$ over $\cO_S$ for $\chi$ with $\Psi$ locally constant: $\Psi\in\mathcal M$ and
\[
\mathcal D\Psi=\Theta^{\exlg}_\nu(v,\Phi)-c\,\Theta^{\exsm}_\nu(v',\Psi).
\]
\end{proposition}

\begin{proof}
Apply \cref{p6:ex:lem:factor}, with the character $\chi_S$ of \cref{p6:ex:ss:laws}, to $\Lambda_1(\Phi)=\Theta^{\exlg}_\nu(v,\Phi)$, whose equivariance is \cref{p6:ex:lem:laws}(d) (the theta
integrals are defined on the data in question by \cref{p6:ex:lem:tb}). It gives a $\exGL_n(E_S)$-stable space $\mathcal M=L$ of second
members of matched pairs and a linear $T$ with $T\Psi=\Theta^{\exlg}_\nu(v,\Phi)$ for matched $(\Phi,\Psi)$, in particular for partners.
Put $\mathcal D=T-c\,\Theta^{\exsm}_\nu(v',\cdot)$. The translation law for $T$ follows from \cref{p6:ex:lem:laws}(a), because the
$\exGL_n(E_S)$-action on matched pairs is $(\Phi,\Psi)\mapsto(\chi_S(\det g_S)^{-1}\Phi(\cdot\,g_S^{-1}),\Psi(g_S\cdot))$, and for
$\Theta^{\exsm}$ it is \cref{p6:ex:lem:laws}(b); the invariance is (c).
\end{proof}

The next statement is the analytic heart of the passage from ``Fourier coefficients agree'' to ``the two sides agree''. Let $X$ be a
space with an adapted splitting $D$ over $W_1$ along an index set $b$ ($\#b=r'$), and $W_1$ an adapted splitting $D_1$ over a space
$W$ along one line; let $P_D=M_DN_D$ be the parabolic of $D$, with Levi $\exGL_b\times U(W_1)$ and $N_D$ having centre
$Z_D\cong\{\tau\in\exMat bb:\tau^*=-\tau\}$. For a function $F$ on $[U(X)]$ and $T\in\exMat bb(E)$ hermitian, the \emph{centre
coefficient} is $F_T(g)=\int_{Z_D(E)\backslash Z_D(\bbA)}F(z_\tau g)\,\psi(-\tfrac12\tr(\jmath T\tau))\,dz$, $g\in U(X)(\bbA)$, where, in the frame
coordinates of Part~III with standard form $\varepsilon$ and adelic isotropic frame $k$ of $D$, $z_\tau=1-\tfrac12k\tau k^*\varepsilon$ is the element of
$Z_D(\bbA)$ with parameter $\tau$, and $dz$ is the probability Haar measure. Let $m(q,g)$ denote the Levi element acting on $k$ by $k\mapsto kq$ and on
$W_1$ by $g$. Let $\Psi^{\exstd}_D$ be the standard datum of the dual block of the adapted frame of $D$ at $S$: $\Psi^{\exstd}_D=\Psi^{\exstd}_{\ell_S}$,
$\ell_S$ the components at $S$ of $k^*\varepsilon$ (so that $\ell_Sk_S=0$ and $\ell_Sl_S=1$ for the dual frame $l$).

\begin{proposition}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace vanishing criterion]\label{p6:ex:prop:vanishing}
Let $(\mathcal M,\mathcal D)$ be an equivariant lift on $U(X)$ for $S$ with $\Psi^{\exstd}_D\in\mathcal M$, and let $\cV'$ be a space of rank $r'$
with Gram matrix $J_{\cV'}$. Suppose that $(\mathcal D\Psi^{\exstd}_D)_T(p)=0$ for every point $p=n\,m(q,g)\in P_D(\bbA)$ and every
hermitian $T$ that either (i) equals $J_{\cV'}$ with $q\in\exGL_b(\bbA)$ such that $\alpha^{-1}q_f$ maps the standard lattice $\exO^{\,b}$ onto a
lattice unimodular for $J_{\cV'}$ ($\alpha$ the Weil idele, Part~III, \xlab{p3:def:weildata}(b); no condition on $q$ at the infinite places), or (ii) is invertible and not represented by the signs of $\cV'$ at some infinite place. Then $\mathcal D\Psi^{\exstd}_z=0$ for every
integral $z\in\exMat{r'}{\rk X}(\cO_S)$.
\end{proposition}

\begin{proof}
\emph{Idea of the proof.} Let $f_0=\mathcal D\Psi_0$ for the standard datum $\Psi_0$ of the frame. A shear of $\Psi_0$ at $S$ along the
frame of $D$ multiplies every centre coefficient of $f_0$ by a value of an additive character; averaging the shears against a primitive
character of the determinant (a Gauss sum) produces a datum whose image has all centre coefficients zero, except possibly at indices that
are unimodular at $S$ (parts B and C below). That datum is then killed by $\mathcal D$, and the stable-space argument
of \cref{p6:ex:lem:stable} spreads this to all partner data. The coefficients at indices unimodular at $S$ are reduced, by a lemma of
Freitag type proved in part E (singular functions are governed by their coefficients at self-dual lattices; here
``singular'' is invariance of partial means under shears at $S$, part D), to coefficients at points where the lattice of the
index is self-dual at every finite place; Landherr's theorem identifies these with the test pairs (i), (ii) (part F).

\emph{Relation to the literature.} (1) Freitag proved that a singular holomorphic Siegel modular form is determined by its Fourier
coefficients at indices of maximal rank in a smaller genus, and studied theta relations through this principle (E.~Freitag, \emph{Singular
modular forms and theta relations}, Lecture Notes in Math.~1487, Springer 1991; not opened); J.-S.~Li treated automorphic forms
with degenerate Fourier coefficients in general (Amer.~J.~Math.~119 (1997); not opened). (2) Here the group is unitary and
adelic, the functions are not holomorphic, and singularity is not a condition on the support of the Fourier coefficients but the
invariance of partial means under shears at a finite set of places; the conclusion needed is the vanishing of a coefficient at an
invertible index from its vanishing at self-dual lattices. We found no statement in this form; the argument below (choice of a point of
least dual index) follows the formal proof. (3) It is proved in \cref{p6:gf:van:freitag}. Landherr's local--global principle is cited
from Scharlau's book (part F).

\emph{On the statement.} The statement fixes the parametrisation of $Z_D$ and the dual
block of the frame, and in (i) the lattice condition carries the Weil idele $\alpha$: the formal statement tests $q=\kappa\,x_{\cV'}Y$
with $\kappa$ of finite part $\alpha$ and $Y_fk$ unitary for some $k\in\exGL_b(\exO)$, which is the condition that $\alpha^{-1}q_f$ maps
$\exO^b$ onto a lattice unimodular for $J_{\cV'}$ (\cref{p6:gf:van:test}); without $\alpha$ the condition is a different one, since
$\alpha$ is not a unit at the places dividing the different.

\medskip\noindent\textbf{Conventions for this proof}\par
Points of $U(X)(\bbA)$ are written, as in Part~III (\xlab{p3:def:space}), in frame coordinates: adelic matrices $g$ with $g^*\varepsilon g=\varepsilon$,
where $\varepsilon=\varepsilon_X$ is $\exdiag(\varepsilon_X)$ at the infinite places and $1$ at the finite places, and $\Gamma_X=x^{-1}U(J)(E)x$;
we write $\langle v,v'\rangle=v^*\varepsilon v'$ for adelic columns. $p=\#b=r'$. The splitting $D$ has adelic frames $k,l$ ($n\times p$, $n=\rk X$)
and the embedding $i$ of $W_1$, with $\langle k,k\rangle=\langle l,l\rangle=0$, $\langle k,l\rangle=1$, $\langle k,i\rangle=\langle l,i\rangle=0$; ``adapted''
means that the frame $(k,l,i)$ is orthonormal at the infinite places and an integral matrix with integral inverse at every finite place.
For an adele $e$ of $E^+$ supported on a set of places, $g_e$ denotes the point with the components of $g$ at those places and $1$ elsewhere.
\begin{itemize}
\item \emph{Centre.} For $\sigma\in M_p(\bbA_E)$ with $\sigma^*=-\sigma$ let $z(\sigma)=1+k\sigma\langle k,\cdot\rangle=1+k\sigma k^*\varepsilon\in Z_D(\bbA)$. In
the statement, $z_\tau=z(-\tau/2)$; so for $F$ continuous and left $\Gamma_X$-invariant, $T\in M_p(E)$ hermitian and $dz$ the probability Haar measure,
\begin{equation}\label{p6:gf:van:eq:coef}
F_T(g)=\int_{\mathrm{Sk}_p(E)\backslash\mathrm{Sk}_p(\bbA_E)}\psi\bigl(\tr(\jmath T\sigma)\bigr)\,F(z(\sigma)g)\,d\sigma ,
\end{equation}
$\mathrm{Sk}_p$ the skew-hermitian $p\times p$ matrices ($\tr(\jmath T\sigma)\in\bbA_{E^+}$: $(\jmath T\sigma)^*=\sigma T\jmath$, whose trace is
$\tr(\jmath T\sigma)$, so the trace equals its conjugate). For an arbitrary $M\in M_p(\bbA_E)$ put $z_M=z(M-M^*)$; since
$\overline{\tr(\jmath TM)}=\tr(M^*T\bar\jmath)=-\tr(\jmath TM^*)$, $\psi(\tr(\jmath T(M-M^*)))=\psi_E(\tr(\jmath TM))$, $\psi_E=\psi\circ\operatorname{Tr}_{E/E^+}$,
and \eqref{p6:gf:van:eq:coef} is the mean over $M\in M_p(E)\backslash M_p(\bbA_E)$ of $\psi_E(\tr(\jmath TM))F(z_Mg)$. This is the formal proof's coefficient at the
skew index $\jmath T$. The substitution $\sigma\mapsto\sigma+\sigma_0$ gives
\begin{equation}\label{p6:gf:van:eq:centre}
F_T(z(\sigma_0)g)=\psi\bigl(-\tr(\jmath T\sigma_0)\bigr)F_T(g).
\end{equation}
\item \emph{Levi.} $m(q,g_1)$ ($q\in\exGL_p(\bbA_E)$, $g_1\in U(W_1)(\bbA)$) acts by $k\mapsto kq$, $l\mapsto l(q^*)^{-1}$, $i\mapsto ig_1$. For $\gamma\in\Gamma_X$ with
$\gamma k=kc$, $c\in\exGL_p(E)$ (a rational point of $P_D$), substituting $\sigma\mapsto c\sigma c^*$ in \eqref{p6:gf:van:eq:coef} gives
\begin{equation}\label{p6:gf:van:eq:rat}
F_T(\gamma g)=F_{c^*Tc}(g),\qquad\text{in particular }F_T(\gamma g)=F_T(g)\text{ if }\gamma k=k
\end{equation}
($\gamma z(\sigma)=z(c\sigma c^*)\gamma$, $F(\gamma\,\cdot)=F$, and $\sigma\mapsto c\sigma c^*$ preserves the rational points and the measure of the compact quotient).
\item \emph{The places $S$.} Let $\mathfrak S$ be the set of places of $E^+$ below $S$; for $v\in\mathfrak S$ below $w\in S$ we read
$U(X)(E^+_v)\cong\exGL_n(E_w)$ through the $w$-component (split model). Since $\varepsilon_f=1$, $(k^*\varepsilon)_w$ is the transpose of the
$\bar w$-component of $k$. Put $k_S=(k_w)_{w\in S}$, $l_S$, $i_S$ likewise, and $\ell_S=((k^*\varepsilon)_w)_{w\in S}$; then $\ell_Sk_S=0$,
$\ell_Sl_S=1$, $\ell_Si_S=0$, and $k_S,\ell_S,l_S$ are integral (adaptedness). The standard datum of the statement is
$\Psi_0:=\Psi^{\exstd}_D:=\Psi^{\exstd}_{\ell_S}$, $\Psi_0(y)=\chi^{-1}(\det(\ell_Sy))$ for integral $y$ and $0$ otherwise
(\cref{p6:ex:def:std}). Let $\delta=\jmath\alpha\bar\alpha$ (a finite idele; $\alpha$ the Weil idele) and $\psi^\circ_S(y)=\psi_S(\delta_Sy)$ for $y\in E_S$, where
$\psi_S=\prod_{v\in\mathfrak S}\psi_v$ read on $E_w\cong E^+_v$. By Part~III, \xlab{p3:def:weildata}(b), applied to adeles supported on the
$w$-components, $\cO_S=\{y:\psi^\circ_S(y\cO_S)=1\}$: $\psi^\circ_S$ has conductor exactly $\cO_S$; likewise $\exO_v$ is self-dual for
$(z,u)\mapsto\psi_{E,v}(\delta zu)$ at every finite $v$.
\item \emph{Equivariance.} For $h\in U(X)(\bbA_f)$ supported on $\mathfrak S$ the law of \cref{p6:ex:def:eqlift} reads $\mathcal D(\Psi(h_S\,\cdot))(xh)=
\rho(\det h_S)\,\mathcal D\Psi(x)$. Replacing $(x,h)$ by $(xh,h^{-1})$:
\begin{equation}\label{p6:gf:van:eq:equiv}
\mathcal D\Psi(xh)=\rho(\det h_S)\,\mathcal D\bigl(\Psi(h_S^{-1}\,\cdot)\bigr)(x).
\end{equation}
Every $h_S\in\exGL_n(E_S)$ comes from such an $h$. Hence $\mathcal P:=\{\Psi\in\mathcal M:\mathcal D\Psi=0\}$ is stable under
$\Psi\mapsto\Psi(h_S\,\cdot)$, $h_S\in\exGL_n(E_S)$.
\item \emph{Stabilisers.} $\Sigma$ denotes the set of finite places of $E^+$ not in $\mathfrak S$, and $\mathrm{St}$ the group of $g\in U(X)(\bbA)$
with $gk=k$ at every place outside $\Sigma$ (the infinite places and $\mathfrak S$). $K_\Sigma$ is the group of points with components in
$U(X)(\cO_v)$ (integral in frame coordinates) at $v\in\Sigma$ and $1$ elsewhere. By \cref{p6:ex:def:eqlift}, $f_0=\mathcal D\Psi_0$ is
continuous, left $\Gamma_X$-invariant and right $K_\Sigma$-invariant.
\end{itemize}

\medskip\noindent\textbf{Base items ((BV1), (BV3), (BV5) cited from opened sources; (BV2), (BV4) proved)}\par
\begin{enumerate}[label=(BV\arabic*)]
\item (\emph{Additive duality.}) For a number field $F$ with standard character $\psi_F$, the characters of the compact group $F\backslash\bbA_F$ are
$x\mapsto\psi_F(ax)$, $a\in F$; a continuous function on a compact abelian group whose integrals against all its characters vanish is
$0$. (Weil \cite[Ch.~IV, \S2, Thm.~2, p.~64, and Thm.~3, p.~66]{WeilBNT}: $F\backslash\bbA_F$ is compact, and the characters of $\bbA_F$ trivial on $F$
are the $x\mapsto\psi_F(ax)$, $a\in F$, for any non-trivial character $\psi_F$ of $\bbA_F$ trivial on $F$. The second statement: by the Plancherel
theorem, Ramakrishnan--Valenza \cite[Thm.~3-26, p.~122]{RamakrishnanValenza1999}, such a function is $0$ in $L^2$, hence everywhere, a Haar measure being
positive on non-empty open sets, \cite[Prop.~1-7(iii), p.~10]{RamakrishnanValenza1999}.)
Consequently, by the non-degenerate $E^+$-bilinear pairing $(T,\sigma)\mapsto\tr(\jmath T\sigma)$ between hermitian and skew-hermitian
matrices, a continuous function on $\mathrm{Sk}_p(E)\backslash\mathrm{Sk}_p(\bbA_E)$ all of whose integrals against
$\psi(\tr(\jmath T\sigma))$, $T$ hermitian, vanish is $0$; and similarly for $E^{1\times p}\backslash\bbA_E^{1\times p}$ with the
characters $b\mapsto\psi_E(\tr(cb))$, $c\in E^{p\times1}$.
\item (\emph{Weak approximation.}) For every finite set $V$ of places of $E^+$ containing the infinite ones, $U(X)(E^+)$ is dense in
$\prod_{v\in V}U(X)(E^+_v)$. (Proved by the Cayley transform in \cref{p6:gf:alt:lem:weak} of Part~VI for every space, here the space $X$, read in its
rational coordinates through $g\mapsto x_vgx_v^{-1}$ at each $v\in V$; this is the form used in the proof of Part~IV, \xlab{IV:lem:A4jet}.)
\item (\emph{Strong approximation for the additive group.}) For a number field $F$ and a non-empty set $U$ of finite places, $F+\prod'_{v\in
U}F_v$ is dense in $\bbA_F$. (Weil \cite[Ch.~IV, \S2, Cor.~2 of Thm.~3, p.~70]{WeilBNT}: $F+F_v$ is dense in $\bbA_F$ for every place $v$ of $F$; take $v\in U$.)
\item (\emph{Local Iwasawa decomposition.}) Let $v\in\Sigma$ and let $P_v\subset U(X)(E^+_v)$ be the stabiliser of a flag of isotropic
subspaces spanned by columns of an integral frame with integral inverse. Then $U(X)(E^+_v)=P_v\,U(X)(\cO_v)$. (Proved below, \cref{p6:gf:van:lem:iwasawa}.)
\item (\emph{Landherr.}) Two non-degenerate hermitian forms over $E/E^+$ are isometric if they are isometric at every place of $E^+$:
Scharlau \cite[Ch.~10, Thm.~6.1, p.~373]{Scharlau1985} (``weak local-global principle'', for hermitian forms over a skew field with a
$K/k$-involution; here the skew field is $E$, $K=E$, $k=E^+$).
\end{enumerate}
We also use that a lattice in $E_v^p$ ($v$ finite) that is unimodular for a hermitian form has an orthonormal basis: Part~IV,
\xlab{IV:gf:A3local}(vi) (proved there; $E/E^+$ is unramified at every finite place).
\begin{lemma}[\NumberTag{LIN}\enspace Iwasawa decomposition for isotropic flags]\label{p6:gf:van:lem:iwasawa}
Let $v$ be a finite place of $E^+$ ($E/E^+$ is unramified at $v$, as at every finite place), $\mathfrak o=\mathcal O_{E^+_v}$, $\mathcal R=\mathcal O_E\otimes\mathfrak o$ and $E_v=E\otimes_{E^+}E^+_v$. Let $V=E_v^{\,n}$ carry the
hermitian form $\langle x,y\rangle=x^{\mathsf H}Gy$ with $G=G^{\mathsf H}\in\exGL_n(\mathcal R)$, let $U_v$ be its unitary group, $L=\mathcal R^n$ and
$K_v=\{g\in U_v:gL=L\}$. Let $F_1\subset\dots\subset F_t$ be totally isotropic $E_v$-submodules of $V$, each free as an $E_v$-module, and let $P_v\subset U_v$ be
the stabiliser of all of them. Then $U_v=P_vK_v$.
\end{lemma}

In particular (BV4) holds: there $G=1$ (frame coordinates, $\varepsilon_v=1$), $K_v=U(X)(\cO_v)$, and a subspace spanned by some columns of an
invertible matrix is a free $E_v$-module.

\begin{proof}
As $E/E^+$ is unramified at $v$, $\mathcal R$ is either a discrete valuation ring or $\mathfrak o\times\mathfrak o$ (proof of Part~III, \xlab{p3:gf:lem:hermbasis});
``in each factor'' refers to this decomposition, and $E_v$ decomposes accordingly into one or two fields. For an $E_v$-submodule $F$ of $V$ put
$N(F)=F\cap L$. In each factor $N(F)$ is finitely generated, spans $F$ (a vector of $F$ times a large power of a uniformiser of $\mathfrak o$ lies in $L$),
and $L/N(F)$ is torsion-free (if $aw\in N(F)$ with $w\in L$ and $a\neq0$ in that factor, then $w\in F$); over a discrete valuation ring this makes
$L/N(F)$ free, so $N(F)$ is a direct summand of $L$, free of rank the dimension of $F$ in that factor. If $F$ is free over $E_v$ of rank $d$, then
$N(F)$ is a free $\mathcal R$-module of rank $d$; if $F\subset F'$, then $N(F)=F\cap N(F')$ is in the same way a direct summand of $N(F')$.

\emph{Standard bases.} For a flag $\mathcal F=(F_1\subset\dots\subset F_t)$ as in the statement let $d_i=\rk_{E_v}F_i$ and $d=d_t$. Call an
$\mathcal R$-basis $(y_1,\dots,y_d,z_1,\dots,z_d,e_1,\dots,e_{n-2d})$ of $L$ \emph{standard for $\mathcal F$} if $y_1,\dots,y_{d_i}$ is an $\mathcal R$-basis of
$N(F_i)$ for every $i$ and the Gram matrix of the basis is $H_d=\bigl(\begin{smallmatrix}0&1_d\\1_d&0\end{smallmatrix}\bigr)\oplus1_{n-2d}$. We show that one exists.
By the direct summand property there are $y_1,\dots,y_d$ with the first property, and they extend to an $\mathcal R$-basis $b$ of $L$. The Gram matrix
of $b$ is $b^{\mathsf H}Gb\in\exGL_n(\mathcal R)$, so for every $c\in\mathcal R^n$ there is $z\in L$ with $(\langle b_i,z\rangle)_i=c$; hence there are
$z_1,\dots,z_d\in L$ with $\langle y_i,z_j\rangle=\delta_{ij}$. The matrix $C=(\langle z_i,z_j\rangle)$ is hermitian with entries in $\mathcal R$, so its diagonal
entries lie in $\mathcal R\cap E^+_v=\mathfrak o$. By \xlab{p3:gf:lem:hermbasis}(i) there is an upper triangular $D$ with $D_{ij}=C_{ij}$ for $i<j$ and
$D_{ii}+\bar D_{ii}=C_{ii}$, so that $D+D^{\mathsf H}=C$. Put $z'_j=z_j-\sum_iy_iD_{ij}$. As $F_t$ is totally isotropic, $\langle y_i,z'_j\rangle=\delta_{ij}$ and
$\langle z'_i,z'_j\rangle=C_{ij}-D_{ij}-\bar D_{ji}=0$. The span $M$ of the $y_i,z'_i$ has the Gram matrix $\bigl(\begin{smallmatrix}0&1_d\\1_d&0\end{smallmatrix}\bigr)$,
and $w\mapsto w-\sum_iy_i\langle z'_i,w\rangle-\sum_iz'_i\langle y_i,w\rangle$ is the projection of $L$ onto $L'=L\cap M^\perp$ along $M$, so $L=M\oplus L'$.
$L'$ is a direct summand of $L$, hence free of rank $n-2d$ in each factor, so free; and its Gram matrix has unit determinant, because that of $L$ in
a basis adapted to $M\oplus L'$ has. By \xlab{p3:gf:lem:hermbasis}(iii), $L'$ has an orthonormal basis $e_1,\dots,e_{n-2d}$, and
$(y,z',e)$ is standard for $\mathcal F$.

\emph{Transitivity.} Let $\mathcal F'$ be a second flag as in the statement with the same ranks $d_i$, and $B$, $B'$ standard bases for $\mathcal F$, $\mathcal F'$.
The $E_v$-linear map $\kappa$ sending $B$ to $B'$ term by term maps $L$ onto $L$ and preserves the form (the two Gram matrices are both $H_d$), so
$\kappa\in K_v$; and $\kappa F_i=F'_i$ for every $i$, since $y_1,\dots,y_{d_i}$ spans $F_i$ over $E_v$ and its image spans $F'_i$.

\emph{Conclusion.} Let $g\in U_v$. Then $g^{-1}F_1\subset\dots\subset g^{-1}F_t$ is again a flag of totally isotropic free submodules with the same ranks, so
there is $\kappa\in K_v$ with $\kappa F_i=g^{-1}F_i$ for all $i$. Hence $g\kappa\in P_v$ and $g=(g\kappa)\kappa^{-1}\in P_vK_v$.
\end{proof}

For one isotropic line ($t=1$, $d=1$) this is \cref{p6:gf:alt:lem:iwasawa}, which is proved there by the same construction.
 
\medskip\noindent\textbf{A. Three local lemmas at \texorpdfstring{$S$}{S}}\par
Let $R=\cO_S/\varpi\cO_S=\prod_{w\in S}k_w$ ($k_w$ the residue fields, $\varpi=(\varpi_w)$) and $\eta$ the character of the monoid $R$ with
$\eta(\bar u)=\chi^{-1}(u)$ for $u\in\cO_S^\times$ and $\eta=0$ on non-units; $\eta=\prod_w\eta_w$ with every $\eta_w$ a non-trivial character of
$k_w^\times$ (tameness, \cref{p6:ex:def:tame}).

\begin{lemma}[\AnalysisTag{REP}\enspace a Gauss sum]\label{p6:gf:van:gauss}
Let $\phi$ be a character of $R$, $\tau\in M_p(R)$. If $\tau\notin\exGL_p(R)$ then $\sum_{r\in M_p(R)}\eta(\det r)\,\phi(\tr(\tau r))=0$.
\end{lemma}
\begin{proof}
The sum is the product over $w$ of the sums over $M_p(k_w)$, so we may assume $R=k_w$ is a field and $\tau$ singular. Choose $e_1\neq0$ with
$\tau e_1=0$, a basis $e_1,\dots,e_p$, $t\in k_w^\times$ with $\eta_w(t)\neq1$, and $u\in\exGL_p(k_w)$ with $ue_1=te_1$, $ue_i=e_i$ ($i\ge2$). Then
$\tau u=\tau$ and $\det u=t$. Substituting $r\mapsto ur$ multiplies the sum by $\eta(t)\neq1$, so the sum is $0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace weighted stable spaces]\label{p6:gf:van:stable}
\Cref{p6:ex:lem:stable} holds with the hypothesis $\Psi^{\exstd}_s\in\mathcal P$ replaced by: $\mathcal P$ contains $p_N:=N\cdot\Psi^{\exstd}_s$ for
a function $N$ with values in $\Z_{\ge0}$ such that $p_N$ is locally constant and compactly supported, and $N(x)\neq0$ at an integral $x$ with
$sx=1$.
\end{lemma}
\begin{proof}
Run the proof of \cref{p6:ex:lem:stable} with $p_N$ in place of $p$ (same $c$, $e=xs$, $d$). Step~1: if $p_N(dky)\neq0$ then
$\Psi^{\exstd}_s(dky)\neq0$, so the computation there gives $\Psi(y)=\Psi^{\exstd}_s(dky)\Psi(k^{-1}x)$, and $p_N(dky)=N(dky)\Psi^{\exstd}_s(dky)$ with
$|\Psi^{\exstd}_s(dky)|=1$; hence $\Psi(k^{-1}x)p_N(dky)=N(dky)\Psi(y)=|p_N(dky)|\Psi(y)$. Step~2 is unchanged (with $\rho(y)=\int_K|p_N(dky)|\,dk$).
Step~3: invariance and transitivity are unchanged; for positivity, $k\mapsto|p_N(dkx)|$ is locally constant on $K$ and equals $N(x)>0$ at
$k=1$ (since $dx=x$, $sx=1$), so it is positive on an open neighbourhood of $1$ and $\rho(x)>0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace shear averaging]\label{p6:gf:van:shearavg}
Let $s\in M_{p\times n}(\cO_S)$, $u\in E_S^{n}$ (a column) and $c\in E_S^{1\times n}$ with $su=0$, $cu=0$. Let $\mathcal M'$ be a space of locally
constant compactly supported functions on $M_{n\times p}(E_S)$, stable under $\Psi\mapsto\Psi(h\,\cdot)$ for $h\in\exGL_n(E_S)$, and $\Lambda$ a linear form
on $\mathcal M'$ with $\Lambda(\Psi(\,\cdot+u\,w\,s\,\cdot))=\Lambda(\Psi)$ for all $\Psi\in\mathcal M'$ and all rows $w\in E_S^{1\times p}$. If
$\Psi^{\exstd}_s\in\mathcal M'$, then $\Lambda(\Psi^{\exstd}_s(\,\cdot+uc\,\cdot))=\Lambda(\Psi^{\exstd}_s)$.
\end{lemma}
\begin{proof}
The maps $y\mapsto y+uwsy$ and $y\mapsto y+ucy$ are given by $h=1+uws$, $1+uc\in\exGL_n(E_S)$ (squares of $uws$, $uc$ vanish as $su=0$, $cu=0$), so all functions
below lie in $\mathcal M'$. For $t\in M_{n\times p}(\cO_S)$ put $\tau_t(y)=y+u\,(ct)(sy)$ (the shear with $w=ct$); $\tau_t\tau_{t'}=\tau_{t+t'}$ as $su=0$. For
$\Phi\in\mathcal M'$ let $\bar\Phi(y)=\int\Phi(\tau_ty)\,dt$ (probability Haar measure on $M_{n\times p}(\cO_S)$). If $\Phi(\tau_ty)\neq0$ then
$y\in\tau_{-t}(\mathrm{supp}\,\Phi)$, which lies in a compact set independent of $t$; on it $sy$ is bounded, so there is an open subgroup $L$ with
$\Phi(\tau_{t+l}y)=\Phi(\tau_ty)$ for all $l\in L$, $t$, $y$. Hence $\bar\Phi$ is a finite average of functions $\Phi\circ\tau_t$, and $\Lambda(\bar\Phi)=\Lambda(\Phi)$.
Apply this to $\Psi_0'=\Psi^{\exstd}_s$ and $\Psi_0''=\Psi^{\exstd}_s(\cdot+uc\,\cdot)$; it suffices that $\bar\Psi_0''=\bar\Psi_0'$. Fix $y$. If $\Psi^{\exstd}_s(y+u\rho)=0$ for every row $\rho$, both integrands vanish identically ($\tau_ty$ and
$\tau_ty+uc\tau_ty$ are of the form $y+u\rho$). Otherwise choose $\rho$ with $\Psi^{\exstd}_s(y+u\rho)\neq0$: then $y+u\rho$ is integral and
$s(y+u\rho)=sy$ is invertible with integral inverse $h$. Put $t_0=(y+u\rho)h$, integral. Since $cu=0$ and $t_0sy=y+u\rho$,
\[
\tau_ty+uc\,\tau_ty=y+u\,ctsy+u\,cy=y+u\,c(t+t_0)sy=\tau_{t+t_0}y ,
\]
so $\Psi_0''(\tau_ty)=\Psi_0'(\tau_{t+t_0}y)$, and invariance of the Haar measure under $t\mapsto t+t_0$ gives $\bar\Psi_0''(y)=\bar\Psi_0'(y)$.
\end{proof}

\medskip\noindent\textbf{B. Centre coefficients of the lift}\par
\begin{lemma}[\NumberTag{LIN}\enspace coefficients as functionals; the shear law]\label{p6:gf:van:shearlaw}
Let $T$ be hermitian and $x\in U(X)(\bbA)$ with $x_v=1$ for $v\in\mathfrak S$. Put $\tau_T=(\delta^{-1}\jmath T)_S=((\alpha\bar\alpha)^{-1}T)_S\in M_p(E_S)$.
For $w\in M_p(E_S)$ let $S_w(y)=\Psi_0(y+k_Sw\ell_Sy)$. Then $S_w\in\mathcal M$ and
\[
(\mathcal DS_w)_T(x)=\psi^\circ_S\bigl(\tr(\tau_Tw)\bigr)\,(\mathcal D\Psi_0)_T(x).
\]
For integral $w$, $S_w=\Psi_0$.
\end{lemma}
\begin{proof}
Let $\sigma_0\in\mathrm{Sk}_p(\bbA_E)$ be supported on $\mathfrak S$ with $w$-components $w$ ($w\in S$; the $\bar w$-components are then determined),
and $h=z(\sigma_0)$, supported on $\mathfrak S$, with $h_S=1+k_Sw\ell_S$, $\det h_S=1$. By \eqref{p6:gf:van:eq:equiv}, with $\Psi=S_w=\Psi_0(h_S\,\cdot)$
(which lies in $\mathcal M$ by \cref{p6:ex:def:eqlift}), $\mathcal DS_w(y)=\mathcal D\Psi_0(yh^{-1})$. As $x$ and $h$ have disjoint supports, $z(\sigma)xh^{-1}
=z(\sigma)h^{-1}x=z(\sigma-\sigma_0)x$, and \eqref{p6:gf:van:eq:centre} gives $(\mathcal DS_w)_T(x)=\psi(\tr(\jmath T\sigma_0))(\mathcal D\Psi_0)_T(x)$. At
$v\in\mathfrak S$, $\tr(\jmath T\sigma_0)\in E^+_v\cong E_w$ is $\tr(\jmath Tw)$, so $\psi(\tr(\jmath T\sigma_0))=\psi_S(\tr(\jmath Tw))=\psi^\circ_S(\tr(\tau_Tw))$.
For integral $w$: $\ell_S(y+k_Sw\ell_Sy)=\ell_Sy$, and $y+k_Sw\ell_Sy$ is integral if and only if $y$ is (both maps are integral and inverse to
each other), so $S_w=\Psi_0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace vanishing from coefficients]\label{p6:gf:van:fourier}
Let $V$ be the set of infinite places together with $\mathfrak S$. Let $F$ be continuous and left $\Gamma_X$-invariant on $U(X)(\bbA)$ with
$F_T(x)=0$ for every hermitian $T$ and every $x$ with $x_v=1$ for $v\in V$. Then $F=0$.
\end{lemma}
\begin{proof}
For such $x$ the function $\sigma\mapsto F(z(\sigma)x)$ on $\mathrm{Sk}_p(\bbA_E)$ is continuous and invariant under $\mathrm{Sk}_p(E)$ ($z(\sigma)\in\Gamma_X$ for
rational $\sigma$, the frame $k$ being rational in the coordinates of $\Gamma_X$), and its integrals against all characters vanish; by (BV1) it is
$0$, so $F(x)=0$. These $x$ and their left $\Gamma_X$-translates are dense: let $g\in U(X)(\bbA)$ and $O=\prod_{v\in V}O_v\times O^V$ a product
neighbourhood of $g$. By (BV2) there is $\gamma\in\Gamma_X$ with $\gamma_v\in O_v$ for all $v\in V$. Let $g'$ have the components $\gamma_v$ at
$v\in V$ and $g_v$ elsewhere; then $g'\in O$, and $x=\gamma^{-1}g'$ has $x_v=1$ for $v\in V$. So $F(g')=F(x)=0$; by continuity $F(g)=0$.
\end{proof}

\medskip\noindent\textbf{C. The kill-space argument}\par
\begin{proposition}[\NumberTag{LIN}\enspace reduction to indices unimodular at $S$]\label{p6:gf:van:reduce}
Suppose that $(\mathcal D\Psi_0)_T(x)=0$ for every hermitian $T$ with $\tau_T\in\exGL_p(\cO_S)$ and every $x$ with $x_v=1$ at the infinite places
and at $v\in\mathfrak S$ (such $x$ lie in $\mathrm{St}$). Then $\mathcal D\Psi=0$ for every locally constant $\Psi$ that has a partner $\Phi$ over $\cO_S$; in particular
$\mathcal D\Psi^{\exstd}_z=0$ for every integral $z\in\exMat{r'}{\rk X}(\cO_S)$.
\end{proposition}
\begin{proof}
\emph{The Gauss-sum datum.} Choose lifts $\tilde r\in M_p(\cO_S)$ of $r\in M_p(R)$ and put
\[
G=\sum_{r\in M_p(R)}\eta(\det r)\,S_{\varpi^{-1}\tilde r}\ \in\mathcal M .
\]
Let $T$ be hermitian and $x$ with $x_v=1$ at the infinite places and on $\mathfrak S$; we show $(\mathcal DG)_T(x)=0$. By \cref{p6:gf:van:shearlaw} and linearity,
$(\mathcal DG)_T(x)=\Sigma_T\cdot(\mathcal D\Psi_0)_T(x)$ with $\Sigma_T=\sum_r\eta(\det r)\psi^\circ_S(\tr(\tau_T\varpi^{-1}\tilde r))$. Suppose
$(\mathcal D\Psi_0)_T(x)\neq0$. For integral $w$, $S_w=\Psi_0$, so $\psi^\circ_S(\tr(\tau_Tw))=1$ for all integral $w$, and $\tau_T$ is integral
(conductor of $\psi^\circ_S$, applied to $w$ with one non-zero entry). Then $\phi(\bar y):=\psi^\circ_S(\varpi^{-1}y)$ is a well defined character of $R$
and $\Sigma_T=\sum_r\eta(\det r)\phi(\tr(\bar\tau_Tr))$. If $\tau_T\in\exGL_p(\cO_S)$, the hypothesis gives $(\mathcal D\Psi_0)_T(x)=0$, a
contradiction; otherwise $\bar\tau_T\notin\exGL_p(R)$ and $\Sigma_T=0$ by \cref{p6:gf:van:gauss}. In all cases $(\mathcal DG)_T(x)=0$. As $\mathcal DG$
is continuous and left $\Gamma_X$-invariant (\cref{p6:ex:def:eqlift}), \cref{p6:gf:van:fourier} gives $\mathcal DG=0$, i.e.\ $G\in\mathcal P$.

\emph{Evaluation.} Let $g_1=-\varpi^{-1}\cdot1_n\in\exGL_n(E_S)$ and $\tilde G(y)=G(g_1y)$, which lies in $\mathcal P$. Let $\kappa_S$ be the row block of the
inverse frame dual to $k_S$ ($\kappa_Sk_S=1$, $\kappa_Sl_S=0$, $\kappa_Si_S=0$; it is $(l^*\varepsilon)_S$). Fix $y$ and $r$ with
$\eta(\det r)S_{\varpi^{-1}\tilde r}(g_1y)\neq0$, and put $x_r=g_1y+k_S\varpi^{-1}\tilde r\ell_Sg_1y$, which is integral with $\det(\ell_Sx_r)$ a unit. Since
$\ell_Sk_S=0$, $\ell_Sx_r=\ell_Sg_1y$, hence $\varpi x_r=-y+k_S\tilde r\ell_Sx_r$, i.e.\ $y=k_S\tilde r\ell_Sx_r-\varpi x_r$; so $y$ is integral and
$\kappa_Sy=\tilde r\ell_Sx_r-\varpi\kappa_Sx_r\equiv\tilde r\,\ell_Sx_r\pmod\varpi$. As $\chi$ is tame, $\chi^{-1}$ on units depends only on residues mod $\varpi$; therefore
\[
\eta(\det r)S_{\varpi^{-1}\tilde r}(g_1y)=\eta(\det r)\chi^{-1}(\det\ell_Sx_r)=\chi^{-1}(\det\kappa_Sy)=\Psi^{\exstd}_{\kappa_S}(y)
\]
($\det r\in R^\times$ since the left side is non-zero; $\det(\kappa_Sy)\equiv\det\tilde r\det(\ell_Sx_r)$ is a unit). Hence
$\tilde G=N\cdot\Psi^{\exstd}_{\kappa_S}$ with $N(y)=\#\{r:\eta(\det r)S_{\varpi^{-1}\tilde r}(g_1y)\neq0\}$. At $y_0=k_S-\varpi l_S$ (integral,
$\kappa_Sy_0=1$) the term $r=1$ (lift $\tilde r=1$) is non-zero: $g_1y_0=-\varpi^{-1}k_S+l_S$, $\ell_Sg_1y_0=1$, so $x_1=-\varpi^{-1}k_S+l_S+\varpi^{-1}k_S=l_S$,
and $\Psi_0(l_S)=\chi^{-1}(1)=1$. So $N(y_0)\neq0$.

\emph{Conclusion.} $\mathcal P$ is a $\exGL_n(E_S)$-stable space of locally constant compactly supported functions containing $N\cdot\Psi^{\exstd}_{\kappa_S}$,
$\kappa_S$ integral with the integral right inverse $y_0$. By \cref{p6:gf:van:stable}, $\mathcal P$ contains every locally constant $\Psi$ with a partner
$\Phi$ over $\cO_S$, i.e.\ $\mathcal D\Psi=0$. Standard data $\Psi^{\exstd}_z$ are locally constant and have partners (\cref{p6:ex:lem:partners}(d)).
\end{proof}

\medskip\noindent\textbf{D. Partial means and singularity}\par
Here $T$ is hermitian and invertible, and $F=f_T$ for a continuous left $\Gamma_X$-invariant $f$. Let $u=i(k_{D_1})$, $u'=i(l_{D_1})$ be the images
in $X$ of the isotropic frames of the adapted splitting $D_1$ of $W_1$: $\langle u,u\rangle=\langle u',u'\rangle=0$, $\langle u,u'\rangle=1$, $u,u'\perp k,l$, and the frame
$(k,l,u,u',\dots)$ of $X$ obtained by composing the frames of $D$ and $D_1$ is adapted. (This is the only use of $D_1$; the formal proof re-splits $X$ along the line of
$u$ first.) For rows $a,b\in\bbA_E^{1\times p}$ put
\[
n_+(a)=1+u'a\langle k,\cdot\rangle-ka^*\langle u',\cdot\rangle,\qquad n_-(b)=1+ub\langle k,\cdot\rangle-kb^*\langle u,\cdot\rangle .
\]
These are unitary ($n_\pm$ is $1$ plus an operator $A$ with $A^2=0$ and $\langle Av,v'\rangle+\langle v,Av'\rangle=0$), fix $k$, and $n_+(a)u=u-ka^*$,
$n_-(b)u'=u'-kb^*$; $n_\pm(a)n_\pm(a')=n_\pm(a+a')$; rational $a$ give elements of $\Gamma_X$ fixing $k$. A direct computation with
$\langle k,u\rangle=\langle k,u'\rangle=\langle k,k\rangle=0$, $\langle u',u\rangle=1$ gives $A_+A_-=-ka^*b\langle k,\cdot\rangle$, $A_-A_+=-kb^*a\langle k,\cdot\rangle$, hence
\begin{equation}\label{p6:gf:van:eq:comm}
n_+(a)\,n_-(b)=z_{-a^*b}\;n_-(b)\,n_+(a) .
\end{equation}
Define the \emph{partial means} and \emph{shifted means}
\[
f^\pm(g)=\int_{E^{1\times p}\backslash\bbA_E^{1\times p}}F(n_\mp(b)g)\,db,\qquad\varphi^\pm_g(a)=f^\pm(n_\pm(a)g).
\]
($b\mapsto F(n_\mp(b)g)$ is continuous and invariant under rational $b$ by \eqref{p6:gf:van:eq:rat}.) Then $f^\pm(n_\mp(b)g)=f^\pm(g)$, and by
\eqref{p6:gf:van:eq:comm}, \eqref{p6:gf:van:eq:centre} and \eqref{p6:gf:van:eq:rat}, for rational $a_0$,
\begin{equation}\label{p6:gf:van:eq:fc}
\varphi^+_g(a_0+a)=\int\psi_E\bigl(-\tr(\jmath Ta_0^*b)\bigr)\,F\bigl(n_-(b)n_+(a)g\bigr)\,db
\end{equation}
($F(n_-(b)n_+(a_0)Y)=F(z_{a_0^*b}n_+(a_0)n_-(b)Y)=\psi_E(-\tr(\jmath Ta_0^*b))F(n_-(b)Y)$), and the same with $+,-$ exchanged.
\begin{lemma}[\AnalysisTag{ANA}\enspace $\varphi^+$ governs $F$]\label{p6:gf:van:phi}
If $\varphi^+_{g'}=c\,\varphi^+_g$ for some $c\in\C$, then $F(n_-(b)n_+(a)g')=cF(n_-(b)n_+(a)g)$ for all $a,b$, and $\varphi^-_{g'}=c\,\varphi^-_g$. In
particular $\varphi^+_g=0$ implies $F(g)=0$ and $\varphi^-_g=0$; and symmetrically with $+,-$ exchanged.
\end{lemma}
\begin{proof}
Since $\jmath T$ is invertible, $a_0\mapsto\jmath Ta_0^*$ is a bijection of $E^{1\times p}$ onto $E^{p\times1}$, so by \eqref{p6:gf:van:eq:fc} the numbers
$\varphi^+_g(a_0+a)$, $a_0$ rational, are all the Fourier coefficients of the continuous periodic function $b\mapsto F(n_-(b)n_+(a)g)$. The first claim
follows from (BV1) applied to $F(n_-(b)n_+(a)g')-cF(n_-(b)n_+(a)g)$. By \eqref{p6:gf:van:eq:comm} and \eqref{p6:gf:van:eq:centre},
$F(n_+(a)n_-(b)Y)=\psi_E(\tr(\jmath Ta^*b))F(n_-(b)n_+(a)Y)$ with a factor independent of $Y$; integrating over $a$ gives $\varphi^-_{g'}(b)=c\varphi^-_g(b)$.
\end{proof}

A \emph{shear at $S$ along $u$} is a point $\nu\in U(X)(\bbA_f)$ supported on $\mathfrak S$ with $\nu_w=1+u_wc_w$ ($w\in S$), $c_w\in E_w^{1\times n}$, $c_wu_w=0$.
\begin{lemma}[\NumberTag{LIN}\enspace shear invariance of the lift]\label{p6:gf:van:shearinv}
For $f=f_0=\mathcal D\Psi_0$, every $g\in\mathrm{St}$ and every shear $\nu$ at $S$ along $u$: $f^+(\nu g)=f^+(g)$; the same holds for $f^-$ with $u'$ in
place of $u$.
\end{lemma}
\begin{proof}
For $\Psi\in\mathcal M$ let $\Lambda(\Psi)$ be the partial mean $f^+$ of $\mathcal D\Psi$ at $g$; it is linear in $\Psi$ (the means are integrals of
continuous functions over compact groups). For a point $h$ supported on $\mathfrak S$ with $\det h_S=1$, \eqref{p6:gf:van:eq:equiv} applied at the points
$z(\sigma)n_-(b)g$ and $h'=g^{-1}hg$ (supported on $\mathfrak S$) gives: the partial mean of $\mathcal D\Psi$ at $hg$ is $\Lambda(\Psi(h'^{-1}_S\,\cdot))$.
(i) For $h=n_-(b)$ with $b$ supported on the $w$-components ($w\in S$): $h_w=1+u_wb_w\langle k,\cdot\rangle_w$, and $f^+$ is invariant under $n_-(b)$, so
$\Lambda(\Psi(\cdot+\tilde u\,w\,\tilde\ell\,\cdot))=\Lambda(\Psi)$ for all rows $w$ (up to sign), where $\tilde u=(g^{-1}u)_S$ and
$\tilde\ell=(\langle k,\cdot\rangle g)_S$. Since $g$ is unitary and fixes $k$ at $\mathfrak S$ (both components $w,\bar w$), $\langle k,gy\rangle=\langle g^{-1}k,y\rangle=\langle k,y\rangle$,
so $\tilde\ell=\ell_S$; and $\ell_S\tilde u=\langle k,g^{-1}u\rangle_S=\langle gk,u\rangle_S=\langle k,u\rangle_S=0$. (ii) For $h=\nu$: $h'_S=1+\tilde u\tilde c$ with
$\tilde c=(cg)_S$, $\tilde c\tilde u=0$, so $f^+(\nu g)=\Lambda(\Psi_0(\cdot-\tilde u\tilde c\,\cdot))$. By \cref{p6:gf:van:shearavg} (with $s=\ell_S$,
$\mathcal M'=\mathcal M$, which is stable under $\exGL_n(E_S)$), this equals $\Lambda(\Psi_0)=f^+(g)$. For $f^-$ exchange $u,u'$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace singularity]\label{p6:gf:van:sing}
Let $f$ be continuous, left $\Gamma_X$-invariant, with $f^+(\nu g)=f^+(g)$ for all $g\in\mathrm{St}$ and all shears $\nu$ at $S$ along $u$. Let $N_u$
be the unipotent radical of the stabiliser of the line $Eu$. If $g\in\mathrm{St}$ and $h\in N_u(\bbA)$ with $hg\in\mathrm{St}$, then $f^+(hg)=f^+(g)$.
\end{lemma}
\begin{proof}
The elements of $N_u(\bbA)$ are $n(c,s)\colon u\mapsto u$, $y\mapsto y-u\langle c,y\rangle$ ($y\perp u,u'$), $u'\mapsto u'+c+su$, with $c\perp u,u'$ and $s+\bar
s=-\langle c,c\rangle$; the centre consists of $z_u(s)=n(0,s)$, $s+\bar s=0$. Only the centre fixes $k$; a general $n(c,s)$ maps $k$ to $k-u\langle c,k\rangle$.
(1) \emph{Centre.} $s\mapsto f^+(z_u(s)g)$ is continuous, invariant under rational $s$ ($z_u(s)\in\Gamma_X$ commutes with $n_-(b)$ and fixes $k$,
\eqref{p6:gf:van:eq:rat}), and under $s$ supported on $\mathfrak S$ ($z_u(s)$ is then a shear, $z_u(s)_w=1+u_ws_w\langle u,\cdot\rangle_w$); by (BV3) it is
constant. Applied at all points $z_u(s')g\in\mathrm{St}$, this shows that $f^+$ is left invariant under $z_u(\bbA)$ on $\mathrm{St}$. (2)
\emph{Bordered coefficient.} Let $B(g)$ be the coefficient of $f$ along the isotropic frame $(u,k)$ at the index $0\oplus T$ (formula
\eqref{p6:gf:van:eq:coef} for the frame $(u,k)$). Writing the skew $(1+p)$-matrix as $\bigl(\begin{smallmatrix}s&\beta\\-\beta^*&\sigma\end{smallmatrix}\bigr)$,
its central element is $1+us\langle u,\cdot\rangle+u\beta\langle k,\cdot\rangle-k\beta^*\langle u,\cdot\rangle+k\sigma\langle k,\cdot\rangle=z(\sigma)\,n_-(\beta)\,z_u(s)$ (the
cross terms of the product vanish because $\langle k,k\rangle=\langle k,u\rangle=\langle u,u\rangle=0$), and the character is $\psi(\tr(\jmath T\sigma))$; the mean over the
skew $(1+p)$-matrices is the iterated mean over $\sigma$, $\beta$, $s$, so $B(x)=\int f^+(z_u(s)x)\,ds$ for every $x$, and $B=f^+$ on $\mathrm{St}$ by (1).
(3) \emph{Radical.} By \eqref{p6:gf:van:eq:centre} for the frame $(u,k)$, $B(z_u(s)x)=B(x)$ for all $x$ ($z_u(s)$ is central with $\sigma$-part $0$).
Computing on $u'$, $n(c_1,s_1)n(c_2,s_2)=n(c_1+c_2,s_1+s_2-\langle c_1,c_2\rangle)$, so $\beta(c)=B(n(c,s)g)$ does not depend on $s$ and is continuous in $c$.
Let $c=c_1+c_2$ with $c_1$ rational (in the coordinates of $\Gamma_X$) and $c_2$ supported on the components $\bar w$, $w\in S$. With $s_1=-\tfrac12\langle
c_1,c_1\rangle$, $n(c_1,s_1)\in\Gamma_X$ acts on $(u,k)$ by $\bigl(\begin{smallmatrix}1&-\langle c_1,k\rangle\\0&1\end{smallmatrix}\bigr)$, a rational matrix $m$ with
$m^*(0\oplus T)m=0\oplus T$, so $B(n(c_1,s_1)x)=B(x)$ by \eqref{p6:gf:van:eq:rat} for the frame $(u,k)$. As $\langle c_2,c_2\rangle=0$ we may take $s_2=0$, and
$n(c_2,0)$ has $w$-components $1-u_w\langle c_2,\cdot\rangle_w$: it is a shear at $S$ along $u$ (it need not fix $k$). By (2) in its form
$B(x)=\int f^+(z_u(s)x)\,ds$, valid at every $x$, and since $z_u(s)$ is central in $N_u$,
$\beta(c)=B(n(c_2,0)g)=\int f^+(n(c_2,0)\,z_u(s)g)\,ds=\int f^+(z_u(s)g)\,ds=f^+(g)$, by the hypothesis at the points $z_u(s)g\in\mathrm{St}$ and by (1). By (BV3) for $E$ and the places $\bar w$, such $c$ are dense, so $\beta\equiv f^+(g)$;
for $h=n(c,s)$, $f^+(hg)=B(hg)=\beta(c)=f^+(g)$ by (2) at $hg\in\mathrm{St}$.
\end{proof}

\medskip\noindent\textbf{E. A lemma of Freitag type}\par
For $\gamma\in\exGL_p(\bbA_E)$ put $C(\gamma)=\delta^{-1}\gamma^*\jmath T\gamma=(\alpha\bar\alpha)^{-1}\gamma^*T\gamma$ (finite parts) and let
$\mathrm{ind}(\gamma)=\prod_{w}Nw^{\max(0,-\mathrm{ord}_w\det C(\gamma)^{-1})}$, the product over the places $w$ of $E$ above $\Sigma$ ($\det C(\gamma)$ is
a finite idele when $\det T\neq0$, so this is a positive integer). If $C(\gamma)$ is integral on
$\Sigma$, $\mathrm{ind}(\gamma)=1$ exactly when $C(\gamma)\in\exGL_p(\cO_v)$ for all $v\in\Sigma$ (the lattice $\gamma\cO_v^p$ is self-dual for the form
$\delta^{-1}\jmath T$).

\begin{lemma}[\NumberTag{LIN}\enspace index]\label{p6:gf:van:index}
If $\gamma=\gamma'a$ with $a\in M_p(\cO_v)$ at all $v\in\Sigma$, $C(\gamma')$ integral on $\Sigma$, $\det C(\gamma)\neq0$, and $\det a$ not a unit at some
$v\in\Sigma$, then $\mathrm{ind}(\gamma')<\mathrm{ind}(\gamma)$.
\end{lemma}
\begin{proof}
$C(\gamma)=a^*C(\gamma')a$, so $\mathrm{ord}_w\det C(\gamma)^{-1}=\mathrm{ord}_w\det C(\gamma')^{-1}-\mathrm{ord}_w\det a-\mathrm{ord}_w\overline{\det a}$ at each $w$
above $\Sigma$, where $-\mathrm{ord}_w\det C(\gamma')^{-1}\ge0$ (integrality), the last two terms are $\ge0$, and $\mathrm{ord}_w\det a>0$ at some $w$. So the
exponent $\max(0,-\mathrm{ord}_w\det C^{-1})=-\mathrm{ord}_w\det C^{-1}$ does not decrease from $\gamma'$ to $\gamma$ and increases strictly at that $w$.
\end{proof}

A \emph{straight point} is a triple $(P,m,\gamma)$: $P\in\mathrm{St}$, and $m$ a point with $m_v=P_v$ for $v\in\Sigma$ which acts on $(u,k)$ by $\exdiag(t,\gamma)$ and
on $(u',k)$ by $\exdiag(t',\gamma)$ with $t'^*t=1$ (at the places of $\Sigma$; only these components are used). Then $(P,m,\gamma)$ is also a
straight point for the hyperbolic pair $(u',u)$ (with $t,t'$ exchanged).

\begin{lemma}[\NumberTag{LIN}\enspace properties of straight points]\label{p6:gf:van:straight}
Let $f$ be as in \cref{p6:gf:van:sing}, right $K_\Sigma$-invariant, with the shear hypothesis also for $f^-$ along $u'$.
\begin{enumerate}[label=(\alph*)]
\item (\emph{Straightening.}) If $X\in\mathrm{St}$ and $f^+(X)\neq0$, there is a straight point $(P,m,\gamma)$ with $f^+(P)=f^+(X)$, where $\gamma$ is any
lower right block of $(X\kappa)_\Sigma$ on $(u,k)$ for an Iwasawa factor $\kappa$ as in the proof.
\item (\emph{Integrality.}) If $\varphi^+_P\neq0$ for a straight point, then $C(\gamma)$ is integral on $\Sigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By (BV4) at each $v\in\Sigma$ (with $\kappa_v=X_v^{-1}$ where $X_v\in U(X)(\cO_v)$, so for almost all $v$), there is $\kappa\in K_\Sigma$ with $(X\kappa)_v$
stabilising the flag $Eu\subset Eu+kE^p$ for $v\in\Sigma$: it acts on $(u,k)$ by $\bigl(\begin{smallmatrix}\alpha_0&\beta\\0&\gamma\end{smallmatrix}\bigr)$. At
$v\in\Sigma$ write $(X\kappa)_v=h_vm_v$ with $h_v\in N_u$ and $m_v$ in the Levi of the stabiliser of $Eu$ ($m_v$ preserves $Eu$, $Eu'$ and
$\{u,u'\}^\perp$, acting by $t$, $t'=(t^*)^{-1}$ and $g_0$); since $h_v$ fixes $u$ and moves vectors of $\{u,u'\}^\perp$ only by multiples of $u$, $m_vk=k\gamma$.
Put $h=(h_v)_{v\in\Sigma}$ (an element of $N_u(\bbA)$, $1$ off $\Sigma$; $h_v=1$ where $(X\kappa)_v=1$) and $P=h^{-1}X\kappa$. Then $P_v=m_v$ on $\Sigma$ and
$P_v=X_v$ off $\Sigma$, so $P\in\mathrm{St}$ and $(P,m,\gamma)$ is straight. By \cref{p6:gf:van:sing} ($X\kappa\in\mathrm{St}$) and right $K_\Sigma$-invariance,
$f^+(P)=f^+(X\kappa)=f^+(X)$.
(b) If $\varphi^+_P(a)\neq0$ then $f^+(n_+(a)P)\neq0$, so $F(Y)\neq0$ for some $Y=n_-(b)n_+(a)P$; $Y_v$ agrees on $\Sigma$ with $n_-(b)_vn_+(a)_vm_v$, which
maps $k$ to $k\gamma$. For $M\in M_p(\cO_v)$ ($v\in\Sigma$) the point $z_{M}$ supported at $v$ is in $K_\Sigma$ and $Yz_M=z_{\gamma M\gamma^*}Y$ (at $v$; elsewhere
both are $Y$). By right invariance and \eqref{p6:gf:van:eq:centre}, $F(Y)=\psi_E(-\tr(\jmath T\gamma M\gamma^*))F(Y)$, so $\psi_{E,v}(\tr(\gamma^*\jmath T\gamma M))=
\psi_{E,v}(\delta\tr(C(\gamma)M))=1$ for all $M\in M_p(\cO_v)$, and $C(\gamma)_v$ is integral by self-duality of $\cO_v$ for $\psi_{E,v}(\delta\,\cdot\,\cdot)$.
\end{proof}

\begin{theorem}[\NumberTag{LIN}\enspace Freitag-type vanishing]\label{p6:gf:van:freitag}
Let $f$ be continuous, left $\Gamma_X$-invariant and right $K_\Sigma$-invariant, let $T$ be hermitian invertible, and suppose that $f^+$ and $f^-$ are
invariant under shears at $S$ along $u$, resp.\ $u'$, at all points of $\mathrm{St}$. Suppose that $F(Y)=f_T(Y)=0$ whenever $Y$ maps $k$ to $k\gamma$
at the places of $\Sigma$ and fixes $k$ elsewhere, with $C(\gamma)\in\exGL_p(\cO_v)$ for all $v\in\Sigma$. Then $F(g)=0$ for all $g\in\mathrm{St}$.
\end{theorem}
\begin{proof}
Suppose $F(g)\neq0$, $g\in\mathrm{St}$. By \cref{p6:gf:van:phi}, $\varphi^+_g(a)\neq0$ for some $a$; $X=n_+(a)g\in\mathrm{St}$ and $f^+(X)\neq0$, so by
\cref{p6:gf:van:straight}(a) the set of straight points with $\varphi^+_P\neq0$ is non-empty. Choose one, $(P,m,\gamma)$, with $\mathrm{ind}(\gamma)$ least
(\cref{p6:gf:van:straight}(b) and $\det C(\gamma)\ne0$ make $\mathrm{ind}$ a positive integer). By \cref{p6:gf:van:phi}, $\varphi^-_Q\neq0$ iff $\varphi^+_Q\neq0$ for every
point, so $(P,m,\gamma)$ is also of least index among the straight points for $(u',u)$ with $\varphi^-\neq0$.

\emph{Support.} If $\varphi^+_P(a)\neq0$ then $\gamma^{-1}a^*t$ is integral on $\Sigma$. Indeed, $Y=n_+(a)P\in\mathrm{St}$ has $f^+(Y)\neq0$, and on $\Sigma$
it acts on $(u,k)$ by $\bigl(\begin{smallmatrix}t&0\\x&\gamma\end{smallmatrix}\bigr)$ with $x=-a^*t$. Straighten $Y$ (\cref{p6:gf:van:straight}(a)): $Y\kappa$ acts on
$(u,k)$ at $\Sigma$ by $\bigl(\begin{smallmatrix}\alpha_0&\beta\\0&\gamma'\end{smallmatrix}\bigr)$, giving a straight point $Q$ with $\gamma_Q=\gamma'$ and $\varphi^+_Q(0)\neq0$.
At $v\in\Sigma$, $\kappa_v^{-1}=(Y\kappa)_v^{-1}Y_v$ preserves $Eu+kE^p$, and being integral with integral inverse on an integral frame, its matrix $a'$ on
$(u,k)$ is integral; from $\bigl(\begin{smallmatrix}t&0\\x&\gamma\end{smallmatrix}\bigr)=\bigl(\begin{smallmatrix}\alpha_0&\beta\\0&\gamma'\end{smallmatrix}\bigr)a'$, $x=\gamma'a'_{21}$ and
$\gamma=\gamma'a'_{22}$. If $\gamma^{-1}x=a'^{-1}_{22}a'_{21}$ were not integral at some $v$, then $\det a'_{22}$ would not be a unit there, and
\cref{p6:gf:van:index} (with $C(\gamma')$ integral by \cref{p6:gf:van:straight}(b) for $Q$) would give $\mathrm{ind}(\gamma')<\mathrm{ind}(\gamma)$, contradicting
minimality. The same holds for $\varphi^-_P(b)\neq0$: $\gamma^{-1}b^*t'$ is integral on $\Sigma$.

\emph{Periods.} Let $x\in\bbA_E^{p\times1}$ with $C(\gamma)x$ integral on $\Sigma$, and let $a$ be the row supported on $\Sigma$ with $a^*=\gamma xt'^*$ there.
By \eqref{p6:gf:van:eq:comm} and \eqref{p6:gf:van:eq:centre}, $\varphi^-_{n_+(a)P}(b)=f^-(z_{a^*b}n_+(a)n_-(b)P)=\psi_E(-\tr(\jmath Ta^*b))\,\varphi^-_P(b)$ ($z_M$ commutes with $n_\pm$, and left translation by $n_+(a)$ fixes $f^-$).
If $\varphi^-_P(b)\neq0$, write $b^*t'=\gamma y$ with $y$ integral on $\Sigma$; then $\tr(\jmath Ta^*b)=t'^*b\,\jmath T\gamma x=y^*\gamma^*\jmath T\gamma x=\delta\,y^*(C(\gamma)x)$ on $\Sigma$ and
$0$ elsewhere, so the character is $1$ (self-duality). Hence $\varphi^-_{n_+(a)P}=\varphi^-_P$, so $\varphi^+_{n_+(a)P}=\varphi^+_P$ (\cref{p6:gf:van:phi}), i.e.\
$\varphi^+_P(y+a)=\varphi^+_P(y)$ for all $y$.

\emph{Self-duality.} Take $y$ with $\varphi^+_P(y)\neq0$; then $\varphi^+_P(y+a)\neq0$, and by the support property $\gamma^{-1}y^*t$ and $\gamma^{-1}(y+a)^*t$ are
integral, hence so is $\gamma^{-1}a^*t=xt'^*t=x$. So every $x$ with $C(\gamma)x$ integral is integral: $C(\gamma)^{-1}$ is integral on $\Sigma$, and with
\cref{p6:gf:van:straight}(b), $C(\gamma)\in\exGL_p(\cO_v)$ for $v\in\Sigma$.

\emph{Contradiction.} For all $a,b$ the point $n_-(b)n_+(a)P$ maps $k$ to $k\gamma$ on $\Sigma$ and fixes $k$ elsewhere, so $F$ vanishes there by hypothesis, and
$\varphi^+_P=0$.
\end{proof}

\medskip\noindent\textbf{F. Self-dual lattices and the test pairs}\par
\begin{lemma}[\NumberTag{LIN}\enspace the test pairs]\label{p6:gf:van:test}
Suppose $f_0=\mathcal D\Psi_0$ satisfies the hypotheses (i), (ii) of \cref{p6:ex:prop:vanishing}. Let $T$ be hermitian with $\tau_T\in\exGL_p(\cO_S)$ and let
$Y\in U(X)(\bbA)$ map $k$ to $k\gamma$ on $\Sigma$ and fix $k$ elsewhere, with $C(\gamma)\in\exGL_p(\cO_v)$ ($v\in\Sigma$). Then $(f_0)_T(Y)=0$.
\end{lemma}
\begin{proof}
$Y$ stabilises $kE^p$, so $Y=n\,m(q_0,g_1)$ with $n$ in the radical of $P_D$, $q_0=\gamma$ on $\Sigma$ and $q_0=1$ elsewhere. The matrix
$Q=\delta^{-1}q_0^*\jmath Tq_0$ (finite part) is $C(\gamma)$ on $\Sigma$, $\tau_T$ at the $w$-components of $\mathfrak S$, and $\tau_T^*$-transposed at the
$\bar w$-components; so $Q\in\exGL_p(\exO)$ is hermitian unimodular. By Part~IV, \xlab{IV:gf:A3local}(vi), there is $k_0\in\exGL_p(\exO)$ with
$k_0^*Qk_0=1$, i.e.\ with $q=\alpha^{-1}q_0$ (finite part), $(qk_0)^*T(qk_0)=1$: the lattice $q\exO^p$ is unimodular for $T$. If $T$ does not have the
signature of $\cV'$ at some infinite place, $(f_0)_T(Y)=0$ by (ii). Otherwise $T$ and $J_{\cV'}$ are isometric at every infinite place (same signature)
and at every finite place (both have orthonormal bases: $T$ by the above, $J_{\cV'}$ by $x_{\cV',f}^*J_{\cV'}x_{\cV',f}=1$), so by Landherr (BV5) there
is $c\in\exGL_p(E)$ with $T=c^*J_{\cV'}c$. Let $\gamma_c\in\Gamma_X$ be the rational Levi point with $\gamma_ck=kc$ (rational frame of $D$). By
\eqref{p6:gf:van:eq:rat}, $(f_0)_T(Y)=(f_0)_{c^*J_{\cV'}c}(Y)=(f_0)_{J_{\cV'}}(\gamma_cY)$, and $\gamma_cY=n'm(cq_0,g_1)$ with
$\alpha^{-1}(cq_0)_f\exO^p=c\,q\exO^p$, which has the orthonormal basis $cqk_0$ for $J_{\cV'}$, hence is unimodular for $J_{\cV'}$. This is a point of
type (i), and the coefficient vanishes.
\end{proof}

\medskip\noindent\textbf{Proof of \texorpdfstring{\cref{p6:ex:prop:vanishing}}{the vanishing criterion}}\par
By \cref{p6:gf:van:reduce} it suffices to show $(f_0)_T(x)=0$ for $T$ hermitian with $\tau_T\in\exGL_p(\cO_S)$ (so $T$ is invertible) and $x\in\mathrm{St}$.
$f_0$ is continuous, left $\Gamma_X$-invariant and right $K_\Sigma$-invariant; $f_0^\pm$ are shear invariant on $\mathrm{St}$ (\cref{p6:gf:van:shearinv}). By
\cref{p6:gf:van:freitag}, whose remaining hypothesis is \cref{p6:gf:van:test}, $(f_0)_T(x)=0$.

\emph{Dependencies.} Within Part~VI: \cref{p6:ex:def:eqlift}, \cref{p6:ex:lem:partners}(d), \cref{p6:ex:lem:stable} (proved). The existence of the
equivariant lift to which the proposition is applied is \cref{p6:ex:prop:difference}, which uses \cref{p6:ex:lem:tb}, \cref{p6:ex:lem:factor} and \cref{p6:ex:lem:laws} (Part~VI; the Part~III and Part~IV items they use are
proved); the proposition itself does not use them. Part~III: \xlab{p3:def:space}, \xlab{p3:def:weildata}.
Part~IV: \xlab{IV:gf:A3local}(vi). Part~III: \xlab{p3:gf:lem:hermbasis}(i),(iii) (for \cref{p6:gf:van:lem:iwasawa}). Base items (BV1), (BV3), (BV5),
cited from opened sources; (BV2) and (BV4) are proved (\cref{p6:gf:alt:lem:weak}, \cref{p6:gf:van:lem:iwasawa}). No Part~III box is used.
 \end{proof}

\subsection{Constant terms along an isotropic line}\label{p6:ex:ss:CT}
Let $A$ be an adapted splitting of $W'$ over $W$ along one line $\{o\}$ (so $W'\cong W\oplus\exH$), and $X$ an adapted splitting of $\cV^\sharp$
over $\cV$ along one line; $n'=n+2$, $r^\sharp=r+2$. Index sets: $I_{W'}=b\sqcup I_{\cV^\sharp}$ and $I_W=b\sqcup I_{\cV}$ (via $\sigma',\sigma$), with
$\#b=r'$. Let $N_A$ be the unipotent radical of the stabiliser of the line of $A$, $m_A(u,g)$ ($u\in\bbA_E^\times$, $g\in U(W)(\bbA)$) its Levi
elements, and $\exCT_A F(m)=\int_{N_A(E)\backslash N_A(\bbA)}F(n\,m)\,dn$, with $dn$ the probability measure. For $s\in\exMat{r'}{n}(\cO_S)$ let $s^\sharp=s\cdot I'_A$ be its
extension to $W'$ by the adapted frame of $A$ at $S$ (the block that is the identity on $W$ and kills the hyperbolic plane), so that the
standard data $\Phi^{\exstd}_{s^\sharp}$ on $W'$ restrict, along the splitting, to $\Phi^{\exstd}_s$ on $W$.

\begin{definition}[cone integrals]\label{p6:ex:def:cone}
For a real datum $v^\sharp$ of $(W',\cV^\sharp)$, $z\ge1$ and $\pm$, the \emph{cone integral} $\mathrm{Cone}^\pm_z(v^\sharp)$ is the real datum of
$(W,\cV)$
\[
\mathrm{Cone}^\pm_z(v^\sharp)=\int_{K^\sharp_\infty\times(\C^\times)^\Phi}\prod_{\tau\in\Phi}\Bigl(\frac{a_\tau}{|a_\tau|}\Bigr)^{2\mu(\tau)}|a_\tau|^{2z}\;
\mathrm{Ln}^\pm(a)\bigl(\Omega(1,\kappa)v^\sharp\bigr)\,d\kappa\,d^\times a,
\]
where $K^\sharp_\infty$ is the maximal compact subgroup of $U(\cV^\sharp)(E^+\otimes\R)$, $\Omega$ the archimedean Weil representation with the
weights of $(W',\cV^\sharp)$, and $\mathrm{Ln}^+(a)$ (resp.\ $\mathrm{Ln}^-(a)$) is, in the language of mixed models, the slice (resp.\ the zero term after a partial Fourier
transform) along the splitting of $\Hom(W',\cV^\sharp)$ induced by $A$ and $X$, at the isotropic vector $a$ times the line of $X$; by definition, $\mathrm{Ln}^\pm(a)=L^\pm_{\infty,a}$, the archimedean line term of Part~VI
(\cref{p6:gf:ct:lem:LT}, (LT1)).
\end{definition}

\begin{proposition}[\AnalysisTag{ANA}\enspace constant term of the large side]\label{p6:ex:prop:CTlarge}
Let $n$ be even, $e=r-n/2$, and put $z_e=e+1$, $\pm=+$ if $e\ge0$, and $z_e=-e$, $\pm=-$ if $e<0$ (so $z_e\ge1$). There is $C>0$
such that for every split tame character $\nu$ of weight $\mu$ there is $\gamma_\nu\neq0$ with
\begin{equation}\label{p6:ex:eq:gamma}
|\gamma_\nu|^2\,\exPi(\nu,e)=C\,\exPi(\nu,e+1),
\end{equation}
and for every rapidly decreasing $v^\sharp$, every integral $s$, every $g\in U(W)(\bbA)$ and every $u\in\bbA_E^\times$ with $u=1$ or $r=n$:
$\mathrm{Cone}^\pm_{z_e}(v^\sharp)$ is defined and rapidly decreasing, and
\[
\exCT_A\,\Theta^{\exlg}_\nu(v^\sharp,\Phi^{\exstd}_{s^\sharp})\bigl(m_A(u,g)\bigr)=\gamma_\nu\,\Theta^{\exlg}_\nu\bigl(\mathrm{Cone}^\pm_{z_e}(v^\sharp),\Phi^{\exstd}_s\bigr)(g).
\]
\end{proposition}

\begin{proof}
\emph{Idea of the proof.} Expand the theta kernel of $(W',\cV^\sharp)$ along the isotropic line of $A$; averaging over $N_A$ keeps the
isotropic vectors $y\in\cV^\sharp(E)$, each with its \emph{term}. The term of $y=0$ vanishes on standard data, the non-zero isotropic
vectors form one orbit (Witt), and unfolding with the Iwasawa decomposition of $U(\cV^\sharp)$ turns the constant term into a Tate
integral $\mathcal Z(e+1)$ in one idele variable. The Levi elements move the line terms by an explicit character; for $u=1$ or $r=n$
this character depends on $(a,u)$ only through $a/u$. Poisson's formula on a hyperbolic plane exchanges two models of the line terms
(neither has a term at $0$), so $\mathcal Z$ converges absolutely and is continuous on all of $\R$. For $x>1$ the integrand factorises
over the places; the finite places give $L^S(x,\nu)$ and the archimedean ones the cone integral. The value at $x=e+1\le 1$ is reached
by continuity ($e=0$) or from the other model ($e<0$); only values $L^S(z,\nu)$ with $z\ge1$ occur, and the functional equation of
$L^S$ is not used.

\emph{Status.} Everything below is proved here, modulo the inherited inputs listed under ``Inputs'' and (Z6) below. The local line terms
(\cref{p6:gf:ct:lem:LT}) are proved below.

\subsubsection*{Notation}
For an adapted splitting $D$ of a space $Y$ over $Y_0$ along one line we write $e_D$ for the isotropic vector whose line $Ee_D$ is
stabilised by $P_D$ ($e_X$ spans the line of $X$ in \cref{p6:ex:def:cone}), $f_D$ for the dual isotropic vector,
$\langle f_D,e_D\rangle=1$, so $Y=Ee_D\oplus Ef_D\oplus Y_0$. Hermitian forms are conjugate-linear in the first variable. The Levi element
$m_D(a,g_0)$ ($a\in\bbA_E^\times$, $g_0\in U(Y_0)(\bbA)$) acts by $a^{-1}$ on $e_D$, by $\bar a$ on $f_D$ and by $g_0$ on $Y_0$, as in
\cref{p6:ex:ss:setting}; $\det m_D(a,g_0)=(\bar a/a)\det g_0$. For $w\in Y$, $c_{e}(w)$ and $c_f(w)$ are the coefficients of $e_D$ and $f_D$ in $w$;
$c_e(w)=\langle f_D,w\rangle$, $c_f(w)=\langle e_D,w\rangle$. Absolute values $|\cdot|$ of ideles of $E$ are the idele norm of $E$
($|z|=|z\bar z|_{\bbA_{E^+}}$), so that multiplication by $z$ on $\bbA_E$ has module $|z|$.

For spaces $S$ (source) and $T$ (target), $\mathcal W=\Hom(S,T)$, the pair acts by $(g,h)\cdot X=hXg^{-1}$ (Part~III,
\xlab{p3:subsec:weilrep}), $\omega(g,h)=\omega_{\mathcal W}(\mathbf i(g,h))$ is the representation without characters and $\omega_{a,b}(g,h)=
a(\det h)b(\det g)^{-1}\omega(g,h)$. Write $\varrho$ for the Heisenberg operators of $\mathcal W$, $\theta=\theta_{\mathcal W}$, and
$\beta(x,y)=\psi(\frac12\langle\!\langle x,y\rangle\!\rangle)$, so that $\varrho(x)\varrho(y)=\beta(x,y)\varrho(x+y)$ (Part~III, \xlab{p3:gf:lem:base}(B1)).
$\mathcal S(\mathcal W)$ is the model of Part~III with its norm $\|\cdot\|$ (the $L^1$-norm of the coefficient function); each $\varrho(x)$ is an isometry
of it (Part~III, \xlab{p3:gf:lem:model}(d)), and $\theta$ is a bounded linear form on it.

\emph{Blocks.} For the splitting $A$ of $W'$ and any target $T$, a map $X\in\Hom(W',T)$ is determined by $X|_W$, $X(e_A)$ and $X(f_A)$. For
$y\in T$ let $y\otimes e^\flat$ be the map $w\mapsto c_e(w)y$ (it sends $e_A\mapsto y$ and kills $W\oplus Ef_A$), $y\otimes f^\flat$ the map
$w\mapsto c_f(w)y$, and for $\lambda\in\Hom(W,E)$, $y\otimes\lambda$ the map $w\mapsto\lambda(w_W)y$ ($w_W$ the $W$-component). Put
\[
P_A^T=\{y\otimes f^\flat\},\qquad P_A^{T\vee}=\{y\otimes e^\flat\},\qquad \Hom(W,T)=\{X:X(e_A)=X(f_A)=0\}.
\]
A short computation with $\langle X,Y\rangle=\tr(X^*Y)$ gives, for $y,y'\in T$,
\begin{equation}\label{p6:gf:ct:eq:pair}
\langle y\otimes e^\flat,\,y'\otimes f^\flat\rangle=\langle y,y'\rangle_T,\qquad \langle y\otimes e^\flat,y'\otimes e^\flat\rangle=\langle y\otimes f^\flat,y'\otimes f^\flat\rangle=0,
\end{equation}
and both are orthogonal to $\Hom(W,T)$. (For $X=y\otimes e^\flat$: $\langle X^*t,w\rangle=\langle t,y\rangle c_e(w)=\langle t,y\rangle\langle f_A,w\rangle$, so
$X^*t=\langle y,t\rangle f_A$; then $X^*(y'\otimes f^\flat)$ sends $f_A\mapsto\langle y,y'\rangle f_A$ and kills $W\oplus Ee_A$, with trace
$\langle y,y'\rangle$.) So $\Hom(W',T)=P_A^T\oplus\Hom(W,T)\oplus P_A^{T\vee}$ is a Witt splitting over $E$, with rational adapted frames. When also
$T=\cV^\sharp$ is split by $X$, we write $[a\to b]$ ($a\in\{W,e_A,f_A\}$, $b\in\{\cV,e_X,f_X\}$) for the nine blocks of $\Hom(W',\cV^\sharp)$; by
\eqref{p6:gf:ct:eq:pair} and its analogue for $X$, $[a\to b]$ pairs non-trivially only with $[a^*\to b^*]$, where $W^*=W$, $e_A^*=f_A$, $\cV^*=\cV$,
$e_X^*=f_X$. Put $\xi_0=e_X\otimes e^\flat\in[e_A\to e_X]$, $\eta_0=f_X\otimes f^\flat\in[f_A\to f_X]$ and
\[
\begin{aligned}
\mathcal P^+&=[f_A\to\cV]\oplus[f_A\to e_X]\oplus[f_A\to f_X]\oplus[W\to e_X],\\
\mathcal P^-&=[f_A\to\cV]\oplus[f_A\to e_X]\oplus[e_A\to e_X]\oplus[W\to e_X],\\
\mathcal Q &=\mathcal P^+\cap\mathcal P^-=[f_A\to\cV]\oplus[f_A\to e_X]\oplus[W\to e_X].
\end{aligned}
\]
These are isotropic, with complements $\mathcal P^{\pm\vee}$ (the blocks $[a^*\to b^*]$) and middle $\Hom(W,\cV)$ for $\mathcal P^\pm$; and
$\mathcal Q^\perp/\mathcal Q\cong\mathcal W_{\mathcal Q}:=\Hom(W,\cV)\oplus H$ with $H=[e_A\to e_X]\oplus[f_A\to f_X]$ a hyperbolic plane spanned by the
isotropic vectors $\xi_0$, $\eta_0$ ($\langle\xi_0,\eta_0\rangle=1$ by \eqref{p6:gf:ct:eq:pair}, as $\langle e_X,f_X\rangle=1$).

\subsubsection*{Inputs}
Besides statements of this Part we use the following; each is either a cited statement of an earlier Part (with the boxes it rests on, which
this proof inherits) or a base item.
\begin{enumerate}[label=(Z\arabic*)]
\item\label{p6:gf:ct:Z1} (\emph{Zero terms}; Part~IV, \xlab{IV:lem:A3isotropic}(a).) For a Witt splitting $\mathcal W=\mathcal P\oplus\mathcal W_0\oplus\mathcal P^\vee$ over $E$
 of a space $\mathcal W$ (in frame coordinates, \xlab{p3:def:space}) there is a linear map $Z_{\mathcal P}\colon\mathcal S(\mathcal W)\to\mathcal S(\mathcal W_0)$ with
 $\theta_0(\varrho_0(v)Z_{\mathcal P}F)=\int_{[\mathcal P]}\theta(\varrho(v+p)F)\,dp$ for $v\in\mathcal W_0(\bbA_E)$ ($[\mathcal P]=\mathcal P(E)\backslash\mathcal P(\bbA_E)$, probability
 measure), and $Z_{\mathcal P}(\varrho(p)F)=Z_{\mathcal P}F$ for $p\in\mathcal P(\bbA_E)$. Part~IV states it for $\mathcal W=\Hom(V,V')$; its proof (Part~III's Levi law,
 \xlab{p3:gf:lem:levilaw}, on the model itself; no Stone--von Neumann, no mixed model) does not use the $\Hom$ structure, and we also use it for $\mathcal W_{\mathcal Q}$ (a space in Part~III's sense, see ``The space $\mathcal W_{\mathcal Q}$''
 below). Also Part~III, \xlab{p3:gf:lem:levilaw} with Step~3 of its proof and \xlab{p3:gf:rem:covariant}: for spaces $\mathcal W$, $\mathcal W_0$ in Part~III's sense
 ($\mathcal W_0=(J_0,x_0)$, $\iota=x^{-1}ix_0$) $Z_{\mathcal P}$ exists, is bounded and unique, with no box.
\item\label{p6:gf:ct:Z2} (\emph{Fourier expansion}; ibid.\ (b), and its uniform form \xlab{IV:gf:ctuniform}, Part~IV.)\linebreak
 $\theta(F)=\sum_{\xi\in\mathcal P^\vee(E)}\theta_0(Z_{\mathcal P}(\varrho(\xi)F))$, and
 $\sum_{\xi\in\mathcal P^\vee(E)}\sup_{v\in\mathcal W_0(\bbA_E)}\bigl|\theta_0\bigl(\varrho_0(v)Z_{\mathcal P}(\varrho(\xi)F)\bigr)\bigr|\le M\|F\|$ with $M$ independent of $F$.
 Only these scalar sums are bounded; no bound for the model norms $\|Z_{\mathcal P}(\varrho(\xi)F)\|$ is used. Part~IV states both for $\Hom$ spaces; its proofs do not
 use the $\Hom$ structure (Part~IV, the paragraph ``Other spaces'' after \xlab{IV:gf:ctuniform}).
\item\label{p6:gf:ct:Z3} (\emph{Stabiliser elements}; ibid.\ (c); Part~III (T2), the norm-one case of \xlab{p3:gf:lem:levilaw}, proved.) If $g\in U(\mathcal W)(\bbA)$
 ($g$ in the image of the pair; this is all we use) preserves $\mathcal P$, induces
 $g_0$ on $\mathcal P^\perp/\mathcal P=\mathcal W_0$, and $u=\det(g|_{\mathcal P})$ has $u\bar u=1$, then $Z_{\mathcal P}(\omega_{\mathcal W}(g)F)=\upsilon(u)^{-1}\omega_{\mathcal W_0}(g_0)Z_{\mathcal P}F$.
\item\label{p6:gf:ct:Z4} (\emph{Levi elements, general determinant}; Part~III, \xlab{p3:gf:lem:levilaw}, proved there; the hypothesis there is only that $g$
 preserves $\mathcal P$.) If $g$ preserves $\mathcal P$ (here it also preserves $\mathcal W_0$ and $\mathcal P^\vee$), then $Z_{\mathcal P}(\omega_{\mathcal W}(g)F)=\upsilon(\det g|_{\mathcal P})^{-1}\,|\det g|_{\mathcal P}|^{1/2}\,\omega_{\mathcal W_0}(g|_{\mathcal W_0})Z_{\mathcal P}F$.
 the formal proof has this law for the zero terms along the source and the target splittings, with these scalars.)
\item\label{p6:gf:ct:Z5} (\emph{Rational invariance}; Part~III, \xlab{p3:gf:lem:base}(B3), a consequence of \xlab{p3:gf:lem:globalsplit}, proved.) $\theta\circ\omega_{\mathcal W}(\gamma)=\theta$ for rational $\gamma$.
\end{enumerate}
\emph{The space $\mathcal W_{\mathcal Q}$.} (Z1), (Z2) and the proof of Part~IV hold verbatim for any space of Part~III with a Witt splitting over $E$ (Part~IV,
the paragraph ``Other spaces'' after \xlab{IV:gf:ctuniform}). We use them for $\mathcal W_{\mathcal Q}=\Hom(W,\cV)\oplus H$, which is such a space. Indeed $\Hom(W,\cV)$ in
frame coordinates is a space (\xlab{p3:def:space}), and $H$ is the space $(\operatorname{diag}(1,-1),\operatorname{diag}(1,\nu))$ in the basis $u_1=\xi_0+\frac12\eta_0$,
$u_2=\xi_0-\frac12\eta_0$, with $\nu\in\widehat\cO_E^\times$, $\nu\bar\nu=-1$, the unit fixed in \xlab{p3:def:space}: as $\xi_0$, $\eta_0$ are isotropic and
$\langle\xi_0,\eta_0\rangle=\langle\eta_0,\xi_0\rangle=1$, we have $\langle u_1,u_1\rangle=1$, $\langle u_2,u_2\rangle=-1$, $\langle u_1,u_2\rangle=0$; and
$\operatorname{diag}(1,\nu)^{\mathsf H}\operatorname{diag}(1,-1)\operatorname{diag}(1,\nu)=1$ at the finite places, while the frame $1$ gives $\operatorname{diag}(1,-1)$ at the real places.
An orthogonal sum of two spaces, with the block-diagonal Gram matrix and frame, is a space. The two splittings of $\mathcal W_{\mathcal Q}$ used below, along $E\xi_0$ and along
$E\eta_0$, are Witt splittings over $E$ in the sense of \xlab{p3:gf:lem:levilaw}: in the coordinates $(u_1,u_2)$, $\xi_0=\frac12(u_1+u_2)$ and $\eta_0=u_1-u_2$, so
$k^{\mathsf H}Jk=\ell^{\mathsf H}J\ell=0$ and $\ell^{\mathsf H}Jk=1$ for $(k,\ell)=(\xi_0,\eta_0)$ and for $(k,\ell)=(\eta_0,\xi_0)$, and $\Hom(W,\cV)$ is embedded orthogonally to
both. The normalisation of $\theta_{\mathcal W_{\mathcal Q}}$ is irrelevant: \cref{p6:gf:ct:lem:stages} holds for any choice.

A proved item and a cited theorem: (I) for the adapted splitting $X$, with $K^\sharp=K^\sharp_\infty\times K^\sharp_f$ the product of the maximal
compact subgroup of $U(\cV^\sharp)(E^+\otimes\R)$ fixed by the orthonormal frame and of $K_0(\cV^\sharp)$ (the stabiliser of the unimodular lattice),
$U(\cV^\sharp)(\bbA)=P_X(\bbA)K^\sharp$, and there is $c_X\in(0,\infty)$ with
\begin{equation}\label{p6:gf:ct:eq:iwasawa}
\int_{P_X(E)\backslash U(\cV^\sharp)(\bbA)}\phi(h)\,dh=c_X\int_{K^\sharp}\int_{E^\times\backslash\bbA_E^\times}\int_{[U(\cV)]}\int_{[N_X]}\phi\bigl(n\,m_X(a,h_0)\,\kappa\bigr)\,
|a|^{r+1}\,dn\,dh_0\,d^\times a\,d\kappa
\end{equation}
for measurable $\phi\ge0$, and for $\phi$ integrable on $P_X(E)\backslash U(\cV^\sharp)(\bbA)$ (then the right side converges absolutely). Here $dh$ is the quotient of
Part~III's measure by the counting measure of $P_X(E)$, $dn$ and $d\kappa$ are probability measures ($d\kappa$ the product of those of $K^\sharp_\infty$ and $K_0(\cV^\sharp)$),
$d^\times a$ is the Haar measure of $\bbA_E^\times$ used in \cref{p6:gf:ct:lem:tate}, with its quotient measure, $dh_0$ is Part~III's measure, and $c_X$ depends only on
$\cV^\sharp$, $X$ and $d^\times a$, not on $\phi$. The factor $|a|^{r+1}$ ($|a|$ the idele norm of $E$) is $\delta_P(m_X(a,h_0))^{-1}$: in the coordinates $(w,t)$ of $N_X$,
$w\in\cV(\bbA_E)$, $t\in\jmath\bbA_{E^+}$, $f_X\mapsto f_X+w+(t-\frac12\langle w,w\rangle)e_X$, conjugation by $m_X(a,h_0)$ is $(w,t)\mapsto(\bar a^{-1}h_0w,(a\bar a)^{-1}t)$, of
module $|a|^{-r}\cdot|a|^{-1}$. This is \cref{p6:gf:ct:I:main}, proved in full below (Part~VI); the source first intended, Mœglin--Waldspurger, is not used
(\cref{p6:gf:ct:I:rem}). (W) The non-zero isotropic vectors of $\cV^\sharp(E)$ form one $U(\cV^\sharp)(E)$-orbit: for two of them, $x$
and $x'$, the map $Ex\to Ex'$, $x\mapsto x'$, is an isometry between subspaces of the regular hermitian space $\cV^\sharp(E)$ (the form vanishes on both lines),
so it extends to an isometry of $\cV^\sharp(E)$ by Witt's extension theorem over the field $E$, Scharlau \cite[Ch.~7, Thm.~9.1, p.~265]{Scharlau1985}
(a hermitian space over $E$ is a quadratic space in the sense used there, \cite[Ch.~7, Lemma~6.5(iii), p.~260]{Scharlau1985}, the involution being of the
second kind; this is (TB1) of Part~VI).

\emph{Conventions for (I).} We use frame coordinates as in \cref{p6:gf:van:gauss}: $G=U(\cV^\sharp)(\bbA)$ is the group of adelic $(r+2)\times(r+2)$
matrices $g$ with $g^*\varepsilon g=\varepsilon$, where $\varepsilon=\exdiag(\varepsilon_{\cV^\sharp})$ at the real places $\tau\in\Phi$ and $\varepsilon=1$ at the finite
places; $\langle y,y'\rangle=y^*\varepsilon y'$; $\Gamma=\Gamma_{\cV^\sharp}=x^{-1}U(J)(E^+)x$ (Part~III, \xlab{p3:def:space}), discrete in $G$ (Part~III,
\xlab{p3:prop:reduction}(a)). The splitting $X$ is a decomposition $\cV^\sharp=(\ell E\oplus kE)\perp i\cV$ of the $E$-space (\cref{p6:ex:ss:setting}), with
$\ell,k\in E^{r+2}$ and $i$ an $(r+2)\times r$ matrix over $E$, $\ell$ spanning the line of $X$; in frame coordinates $e=e_X=x^{-1}\ell$, $f=f_X=x^{-1}k$ and
$\iota=x^{-1}ix_{\cV}$. Thus $e,f$ are isotropic, $\langle f,e\rangle=1$, $\langle e,\iota u\rangle=\langle f,\iota u\rangle=0$ and
$\langle\iota u,\iota u'\rangle=u^*\varepsilon_{\cV}u'$, with $\varepsilon_{\cV}=\exdiag(\varepsilon_{\cV})$ at the real places and $1$ at the finite places. The matrix
$B=(e,f,\iota)$ is invertible, and \emph{adapted} means: $B_\tau^*B_\tau=1$ at every $\tau\in\Phi$, and $B_v\in\exGL_{r+2}(\mathcal R_v)$ at every finite place $v$, where
$\mathcal R_v=\cO_E\otimes\cO_{E^+_v}$. We write $P=P_X(\bbA)$ for the stabiliser in $G$ of the line $\bbA_Ee$, $N=N_X(\bbA)$ for the subgroup of the
$n\in P$ with $ne=e$ that act trivially on $e^\perp/\bbA_Ee$, and
\[
m_X(a,h_0)=B\,\exdiag(a^{-1},\bar a,h_0)\,B^{-1}\qquad(a\in\bbA_E^\times,\ h_0\in U(\cV)(\bbA)\text{ in the frame coordinates of }\cV),
\]
the element with $e\mapsto a^{-1}e$, $f\mapsto\bar af$, $\iota u\mapsto\iota h_0u$ (it lies in $G$: $\langle a^{-1}e,\bar af\rangle=\bar a^{-1}\bar a=1$). $M$ is the group of these
elements; $(a,h_0)\mapsto m_X(a,h_0)$ is an injective homomorphism. For a place $v$, $G_v,P_v,N_v,M_v$ are the local groups; $K_v=G_v\cap\exGL_{r+2}(\mathcal R_v)$ at a finite place (the component of $K_0(\cV^\sharp)$,
\xlab{p3:def:space}), and $K_\tau=\{k\in G_\tau:k^*k=1\}$ at $\tau\in\Phi$; since $B_\tau$ is unitary, this is also the group of $k$ with $B_\tau^{-1}kB_\tau$ unitary, i.e.\
the maximal compact subgroup of the orthonormal frame, and it is Part~III's $K_\infty$ at $\tau$ (\xlab{p3:def:measures}(a); $k^*k=1$ and $k^*\varepsilon k=\varepsilon$
give $k\varepsilon=\varepsilon k$, so $K_\tau=U(p)\times U(q)$). $K^\sharp_\infty=\prod_\tau K_\tau$ and $K^\sharp=K^\sharp_\infty\times K_0(\cV^\sharp)$. The idele norm $|a|$ of $E$
is that of the Notation of \cref{p6:gf:ct:Z1}: $|a|=|a\bar a|_{\bbA_{E^+}}$, the module of multiplication by $a$ on $\bbA_E$.

\emph{Measures.} $dg$ is Part~III's measure on $G$ (\xlab{p3:def:measures}); it is invariant under left and right translations (\cref{p6:gf:quot:main}, the
paragraph ``The cases used''~(1)). $dh_0$ is Part~III's measure on $U(\cV)(\bbA)$, likewise two-sided, and $[U(\cV)]$ carries its quotient by the counting
measure of $\Gamma_{\cV}$. $d^\times a$ is a Haar measure on the abelian group $\bbA_E^\times$ (the one used in \cref{p6:gf:ct:lem:tate}), and $E^\times\backslash\bbA_E^\times$
carries its quotient by the counting measure. $d\kappa$ is the product of Part~III's probability measure on $K^\sharp_\infty$ (the Cayley measures of the
$U(p)\times U(q)$, two-sided, \xlab{p3:lem:cayley}(a),(c)) and of the restriction of the measure of $G_f$ to $K_0(\cV^\sharp)$ (volume one); it is invariant under left and
right translations of $K^\sharp$. Quotients by discrete subgroups always carry the measure of \cref{p6:gf:quot:main}(a) (for $[U(\cV)]$ this is Part~III's measure,
by the paragraph ``The cases used'' there). In particular the measure $d\dot h$ on $P_X(E)\backslash G$ in \eqref{p6:gf:ct:eq:iwasawa} is that of
\cref{p6:gf:quot:main}(a) for the discrete subgroup $P_X(E)=P\cap\Gamma$ with its counting measure; by (f) of that lemma (its $\Gamma$ being $P_X(E)$ and its $H$ being $\Gamma_{\cV^\sharp}$),
$\int_{[U(\cV^\sharp)]}\sum_{\delta\in P_X(E)\backslash\Gamma_{\cV^\sharp}}F(\delta h)\,dh=\int_{P_X(E)\backslash G}F\,d\dot h$ for measurable $F\ge0$, which is the unfolding used in
\cref{p6:gf:ct:lem:unfold}. Here, as in \cref{p6:gf:quot:main}, a function on a quotient $H\backslash G$ is \emph{measurable} if it is a left $H$-invariant Borel function on $G$.

\emph{Restricted products.} $G$ is the restricted product of the $G_v$ with respect to the $K_v$ (\cref{p6:gf:quot:main}, ``The cases used''~(1)). If $H\subset G$ is a
subgroup with $H=G\cap\prod_vH_v$ for closed subgroups $H_v\subset G_v$, then $H$ is closed and its subspace topology is the restricted-product topology of the $H_v$
with respect to the $H_v\cap K_v$ (the basic open subgroups $\prod_{v\in S}G_v\times\prod_{v\notin S}K_v$ meet $H$ in $\prod_{v\in S}H_v\times\prod_{v\notin S}(H_v\cap K_v)$).
We use: (RP) \emph{if $\phi_v\colon Y_v\to Z_v$ are homeomorphisms of locally compact spaces with $\phi_v(C_v)=D_v$ for given compact open $C_v\subset Y_v$, $D_v\subset Z_v$
and almost all $v$, then the product of the $\phi_v$ is a homeomorphism of the restricted products}; this is immediate from the definition of the restricted-product
topology, whose basic open sets are the $\prod_{v\in S}U_v\times\prod_{v\notin S}C_v$. Finally: (L) \emph{a non-zero left invariant Borel measure on a locally compact group
with a countable basis of open sets is positive on every non-empty open set $U$}, since countably many left translates of $U$ cover the group (a space with a countable basis
is Lindel\"of). All groups below are closed subgroups of groups with a countable basis, so they have one, and are $\sigma$-compact; Borel measures finite on compact sets
are then $\sigma$-finite, and on products of such spaces the Borel sets are generated by products of Borel sets, so Tonelli's theorem applies to Borel functions of
several group variables (as in the proof of \cref{p6:gf:quot:main}).

\begin{lemma}[\AnalysisTag{ANA}\enspace integration in coordinates $n\,m\,k$]\label{p6:gf:ct:I:abstract}
Let $\mathcal G$ be a locally compact group with a countable basis of open sets and $dg$ a non-zero Borel measure on $\mathcal G$, finite on compact sets and invariant
under left and right translations. Let $\mathcal N,\mathcal M,\mathcal K\subset\mathcal G$ be closed subgroups, $\mathcal K$ compact, such that $\mathcal M$ normalises
$\mathcal N$, the multiplication $\mathcal N\times\mathcal M\to\mathcal G$ is a homeomorphism onto a closed subgroup $\mathcal P$, and $\mathcal G=\mathcal P\mathcal K$. Let
$dn,dm,dk$ be non-zero Borel measures on $\mathcal N,\mathcal M,\mathcal K$, finite on compact sets and invariant under left and right translations, and
$\delta\colon\mathcal M\to(0,\infty)$ a continuous homomorphism with
\begin{equation}\label{p6:gf:ct:I:eq:delta}
\int_{\mathcal N}\varphi(mnm^{-1})\,dn=\delta(m)^{-1}\int_{\mathcal N}\varphi(n)\,dn\qquad(m\in\mathcal M,\ \varphi\ge0\text{ Borel}).
\end{equation}
Then there is $c\in(0,\infty)$ such that for every Borel $f\colon\mathcal G\to[0,\infty]$
\begin{equation}\label{p6:gf:ct:I:eq:abstract}
\int_{\mathcal G}f\,dg=c\int_{\mathcal K}\int_{\mathcal M}\int_{\mathcal N}f(nmk)\,\delta(m)^{-1}\,dn\,dm\,dk .
\end{equation}
\end{lemma}

\begin{proof}
For Borel $f\ge0$ and $y\in\mathcal G$ put $J_f(y)=\int_{\mathcal K}\int_{\mathcal M}\int_{\mathcal N}f(nmyk)\,\delta(m)^{-1}\,dn\,dm\,dk\in[0,\infty]$; by Tonelli the order of
integration is immaterial, and $y\mapsto J_f(y)$ is Borel.

\emph{Step 1: moving $y$ scales $J_f$.} Let $y=n_0m_0k_0$ ($n_0\in\mathcal N$, $m_0\in\mathcal M$, $k_0\in\mathcal K$; such a decomposition exists as $\mathcal G=\mathcal N\mathcal M\mathcal K$).
Since $nmn_0m_0k_0k=n\,(mn_0m^{-1})\,mm_0\,k_0k$ and $mn_0m^{-1}\in\mathcal N$, the substitutions $n\mapsto n(mn_0m^{-1})^{-1}$ (right invariance of $dn$, for fixed $m$),
$m\mapsto mm_0^{-1}$ (right invariance of $dm$; $\delta(mm_0^{-1})^{-1}=\delta(m)^{-1}\delta(m_0)$) and $k\mapsto k_0^{-1}k$ (left invariance of $dk$) give
\begin{equation}\label{p6:gf:ct:I:eq:J}
J_f(y)=\delta(m_0)\,J_f(1).
\end{equation}

\emph{Step 2: a test function.} Let $C$ be a compact neighbourhood of $1$ in $\mathcal G$ and $f_0=\mathbf 1_C$. Then $0<J_{f_0}(1)<\infty$. Finiteness: $nmk\in C$ forces
$nm\in C\mathcal K\cap\mathcal P$, which is compact ($C\mathcal K$ is compact and $\mathcal P$ closed); its preimage $Q$ under the homeomorphism $\mathcal N\times\mathcal M\to\mathcal P$ is
compact, so $J_{f_0}(1)\le\sup_Q\delta^{-1}\cdot dn(Q_1)\,dm(Q_2)\,dk(\mathcal K)<\infty$, $Q_1,Q_2$ the (compact) projections of $Q$. Positivity: the set of $(n,m,k)$ with $nmk$ in
the interior of $C$ is open and contains $(1,1,1)$, so it contains a product $U_1\times U_2\times U_3$ of non-empty open sets, each of positive measure by (L); as $\delta^{-1}>0$,
$J_{f_0}(1)>0$. Hence, by \eqref{p6:gf:ct:I:eq:J}, $s(y):=J_{f_0}(y)/J_{f_0}(1)$ is a Borel function on $\mathcal G$ with values in $(0,\infty)$, $s(y)=\delta(m_0)$ for every
decomposition $y=n_0m_0k_0$, and $J_f(y)=s(y)J_f(1)$ for every Borel $f\ge0$ and every $y$.

\emph{Step 3: unfolding against $dg$.} Let $\beta=\mathbf 1_C/dg(C)$; $0<dg(C)<\infty$ by (L) and the hypothesis, so $\int\beta\,dg=1$. For Borel $f\ge0$, by Step~2, Tonelli,
and the substitution $y=(nm)^{-1}xk^{-1}$ in the inner integral (a left and a right translation, which preserve $dg$),
\begin{align*}
J_f(1)&=\int_{\mathcal G}\beta(y)s(y)^{-1}J_f(y)\,dg(y)=\int_{\mathcal K}\int_{\mathcal M}\int_{\mathcal N}\delta(m)^{-1}\int_{\mathcal G}\frac\beta s\bigl((nm)^{-1}xk^{-1}\bigr)f(x)\,dg(x)\,dn\,dm\,dk\\
&=\int_{\mathcal G}D(x)f(x)\,dg(x),
\end{align*}
with $D(x)=\int_{\mathcal K}\int_{\mathcal M}\int_{\mathcal N}\delta(m)^{-1}\frac\beta s\bigl(m^{-1}n^{-1}xk^{-1}\bigr)\,dn\,dm\,dk\in[0,\infty]$.

\emph{Step 4: $D$ is constant.} Let $x=n_0m_0k_0$. Substitute $n\mapsto n_0n$ (left invariance of $dn$): the argument becomes $m^{-1}n^{-1}m_0k_0k^{-1}=m^{-1}m_0\,(m_0^{-1}n^{-1}m_0)\,k_0k^{-1}$.
Substitute $m\mapsto m_0m$ (left invariance of $dm$; the weight becomes $\delta(m_0)^{-1}\delta(m)^{-1}$): the argument becomes $m^{-1}(m_0^{-1}n^{-1}m_0)k_0k^{-1}$. By
\eqref{p6:gf:ct:I:eq:delta} applied to $m_0^{-1}$, $\int_{\mathcal N}\Xi(m_0^{-1}n^{-1}m_0)\,dn=\delta(m_0)\int_{\mathcal N}\Xi(n^{-1})\,dn$ for Borel $\Xi\ge0$, so the factor
$\delta(m_0)^{-1}$ cancels and the argument becomes $m^{-1}n^{-1}k_0k^{-1}$. Finally $k\mapsto kk_0$ (right invariance of $dk$) turns it into $m^{-1}n^{-1}k^{-1}$. Hence $D(x)=D(1)$.

\emph{Step 5.} So $J_f(1)=D(1)\int_{\mathcal G}f\,dg$ for every Borel $f\ge0$. For $f=f_0$ both $J_{f_0}(1)$ and $dg(C)$ lie in $(0,\infty)$, so $D(1)=J_{f_0}(1)/dg(C)\in(0,\infty)$,
and \eqref{p6:gf:ct:I:eq:abstract} holds with $c=D(1)^{-1}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the item (I)]\label{p6:gf:ct:I:main}
With the conventions and measures above:
\begin{enumerate}[label=(\alph*)]
\item $G_v=P_vK_v$ at every place $v$ of $E^+$, and $G=PK^\sharp$.
\item \emph{(Radical.)} For $u\in\bbA_E^r$ and $t\in\bbA_E$ with $\bar t=-t$ let $n(u,t)$ be the element with $e\mapsto e$, $\iota u'\mapsto\iota u'-\langle\iota u,\iota u'\rangle e$,
 $f\mapsto f+\iota u+\bigl(t-\frac12\langle\iota u,\iota u\rangle\bigr)e$. Then $N=\{n(u,t)\}$, $(u,s)\mapsto n(u,\jmath s)$ is a homeomorphism
 $\bbA_E^r\times\bbA_{E^+}\to N$, and the image $dn$ of the product of Haar measures $du\,ds$ is invariant under left and right translations of $N$.
 For $m=m_X(a,h_0)$: $m\,n(u,t)\,m^{-1}=n(\bar a^{-1}h_0u,(a\bar a)^{-1}t)$, and
 \[
 \int_N\varphi(mnm^{-1})\,dn=|a|^{r+1}\int_N\varphi(n)\,dn\qquad(\varphi\ge0\text{ Borel}),
 \]
 i.e.\ \eqref{p6:gf:ct:I:eq:delta} holds with $\delta(m_X(a,h_0))=|a|^{-(r+1)}$.
\item \emph{(Levi decomposition.)} $P$ is closed in $G$, $N$ is normal in $P$, and $(n,a,h_0)\mapsto n\,m_X(a,h_0)$ is a homeomorphism $N\times\bbA_E^\times\times U(\cV)(\bbA)\to P$.
\item \emph{(Rational points.)} $P_X(E)=P\cap\Gamma$ is the product $N(E)M(E)$ of $N(E)=N\cap\Gamma$, which is normalised by $M(E)=M\cap\Gamma$, and
 $M(E)=\{m_X(a,h_0):a\in E^\times,\ h_0\in\Gamma_{\cV}\}$. These groups are discrete, $N(E)\backslash N$ is compact, and we normalise $dn$ so that $[N_X]=N(E)\backslash N$
 has measure one.
\item \emph{(Integration formula.)} There is $c_X\in(0,\infty)$ such that \eqref{p6:gf:ct:eq:iwasawa} holds for every measurable $\phi\colon P_X(E)\backslash G\to[0,\infty]$
 (the inner integrals being measurable functions of the remaining variables). If $\int_{P_X(E)\backslash G}|\phi|\,d\dot h<\infty$ for a measurable complex $\phi$, then the
 right side of \eqref{p6:gf:ct:eq:iwasawa} converges absolutely (each inner integral converges absolutely outside a null set of the remaining variables) and
 \eqref{p6:gf:ct:eq:iwasawa} holds. If $\phi$ is also left invariant under $N$, the inner integral over $[N_X]$ is $\phi(m_X(a,h_0)\kappa)$.
\item $c_X$ depends only on $\cV^\sharp$, the splitting $X$ and the choice of $d^\times a$ (replacing $d^\times a$ by $\lambda_0\,d^\times a$ replaces $c_X$ by $\lambda_0^{-1}c_X$); it does not
 depend on $\phi$.
\end{enumerate}
\end{lemma}

\emph{Idea of the proof.} The local Iwasawa decompositions are \cref{p6:gf:van:lem:iwasawa} at the finite places and a transitivity argument at the real places; they patch
because $K_v$ is the stabiliser of the lattice of the adapted frame. The radical has explicit coordinates in which conjugation by the Levi factor is linear, with module
$|a|^{-(r+1)}$. \Cref{p6:gf:ct:I:abstract} (the formal proof's device: move a point $y$ between the coordinates $nm$ and $k$, and integrate against a weight of total mass one)
gives $dg$ in the coordinates $n\,m\,k$; the passage to $P_X(E)\backslash G$ is integration in stages with cutoffs (\cref{p6:gf:quot:main}).

\begin{proof}
\emph{(a) Finite places.} At a finite place $v$ apply \cref{p6:gf:van:lem:iwasawa} to $V=E_v^{\,r+2}$ with the Gram matrix $1$ (frame coordinates), $L=\mathcal R_v^{\,r+2}$, whose
stabiliser is $K_v$, and the flag $F_1=E_ve_v$ ($t=1$). Its hypotheses hold: $1\in\exGL_{r+2}(\mathcal R_v)$; $F_1$ is totally isotropic; it is a free $E_v$-module of rank one, as $e_v$ is a
column of the invertible matrix $B_v$, so non-zero in each factor of $E_v$; and $E/E^+$ is unramified at $v$, as at every finite place (the standing hypothesis of
\TheDocument{}, Part~III, \xlab{p3:def:space} and \xlab{p3:gf:lem:hermbasis}). The stabiliser of $F_1$ in $G_v$ is $P_v$. So $G_v=P_vK_v$ at every finite place, inert or split,
dyadic or not; no ramified place occurs. (The lattice $L$ is also the lattice spanned by the adapted frame, since $B_v\in\exGL_{r+2}(\mathcal R_v)$; so $K_v$ is the stabiliser of
the lattice of the adapted frame, as the item requires.)

\emph{Real places.} (The argument used in the proof of \cref{p6:gf:c1:lem:zeroterm}(Z4), written for $\cV^\sharp$.) Let $\tau\in\Phi$, $D=\varepsilon_\tau$, and $c_\tau=e_\tau$, the first column of the unitary matrix
$B_\tau$: a euclidean unit vector, and isotropic, so $c_\tau=(c_{\tau,+},c_{\tau,-})$ (coordinates of sign $+$ and $-$) has $|c_{\tau,+}|^2=|c_{\tau,-}|^2=\frac12$; in particular both blocks are non-empty.
Let $g\in G_\tau$ and $d=g^{-1}c_\tau=(d_+,d_-)$; it is non-zero and isotropic, so $|d_+|=|d_-|=\rho>0$. The unitary group of each block acts transitively on the spheres
(complete a unit vector to an orthonormal basis), so there are unitary $k_\pm$ with $k_\pm d_\pm=\sqrt2\rho\,c_{\tau,\pm}$; then $k=\exdiag(k_+,k_-)\in K_\tau$ and $kd=\sqrt2\rho\,c_\tau$,
so $gk^{-1}c_\tau=(\sqrt2\rho)^{-1}c_\tau$: $gk^{-1}\in P_\tau$ and $g=(gk^{-1})k\in P_\tau K_\tau$.

\emph{Patching.} Let $g\in G$. Its components lie in $K_v$ outside a finite set $S$ of finite places. For $v\in S$ and for the real places write $g_v=p_vk_v$ as above,
and put $p_v=1$, $k_v=g_v$ at the other finite places. Then $p=(p_v)$ has almost all components $1$, so $p\in G$, and $p_v\in P_v$ for all $v$, so $p$ stabilises
$\bbA_Ee$: $p\in P$. And $k=(k_v)\in\prod_\tau K_\tau\times\prod_{v<\infty}K_v=K^\sharp$. So $g=pk\in PK^\sharp$.

\emph{(b)} \emph{The elements $n(u,t)$.} We write $w=\iota u$ and $\sigma=t-\frac12\langle w,w\rangle$; then $\sigma+\bar\sigma=-\langle w,w\rangle$, as $\bar t=-t$ and $\langle w,w\rangle$
is fixed by the conjugation. The map $n=n(u,t)$ preserves the form: on the basis $e,f,\iota u'$, the only pairings to check are $\langle ne,nf\rangle=\langle e,f\rangle=1$,
$\langle nf,n\iota u'\rangle=\langle w,\iota u'\rangle-\langle\iota u,\iota u'\rangle\langle f,e\rangle=0$, $\langle n\iota u',n\iota u''\rangle=\langle\iota u',\iota u''\rangle$ ($e$ is isotropic and
orthogonal to $\iota$), and $\langle nf,nf\rangle=\langle f,\sigma e\rangle+\langle\sigma e,f\rangle+\langle w,w\rangle=\sigma+\bar\sigma+\langle w,w\rangle=0$. In the basis $B$ its matrix has the
entries $1$ on the diagonal, $\sigma$ and $u$ in the column of $f$ and $-u^*\varepsilon_{\cV}$ in the row of $e$; so $n(u,t)\in G$ (at almost all places the matrix is integral with integral
inverse, see below). It fixes $e$ and acts trivially on $e^\perp/\bbA_Ee$, where $e^\perp=\bbA_Ee\oplus\iota\bbA_E^r$ (in the basis $B$, $\langle e,\alpha e+\beta f+\iota u\rangle=\beta$).
Conversely, let $n\in N$. Then $n\iota u'=\iota u'+\lambda(u')e$, and $\langle e,nf\rangle=\langle ne,nf\rangle=1$ gives $nf=f+\iota u+\sigma e$ for some $u,\sigma$; the conditions
$\langle nf,n\iota u'\rangle=0$ and $\langle nf,nf\rangle=0$ give $\lambda(u')=-\langle\iota u,\iota u'\rangle$ and $\sigma+\bar\sigma=-\langle\iota u,\iota u\rangle$, so $n=n(u,t)$ with
$t=\sigma+\frac12\langle\iota u,\iota u\rangle$, $\bar t=-t$. Composing the images of $f$ and of $\iota u'$ gives the group law
\begin{equation}\label{p6:gf:ct:I:eq:law}
n(u_1,t_1)\,n(u_2,t_2)=n\bigl(u_1+u_2,\ t_1+t_2+\tfrac12(\langle\iota u_2,\iota u_1\rangle-\langle\iota u_1,\iota u_2\rangle)\bigr)
\end{equation}
($n_1n_2f=f+\iota(u_1+u_2)+(\sigma_1+\sigma_2-\langle\iota u_1,\iota u_2\rangle)e$, and $\langle w_1+w_2,w_1+w_2\rangle$ expands); in particular $n(0,t)$ is central and $n(u,t)^{-1}=n(-u,-t)$.

\emph{Coordinates.} The adeles $t$ with $\bar t=-t$ are the $\jmath s$, $s\in\bbA_{E^+}$ ($\bar\jmath=-\jmath$). Place by place, $(u,s)\mapsto n(u,\jmath s)$ is a homeomorphism of
$E_v^r\times E^+_v$ onto $N_v$, polynomial in both directions (the inverse reads $u,\sigma$ off the matrix $B_v^{-1}nB_v$). Let $v$ be a finite place not dividing $2$ with $\jmath\in
\mathcal R_v^\times$ (almost all $v$). Then $n(u,\jmath s)\in K_v$ if and only if $u\in\mathcal R_v^r$ and $s\in\cO_{E^+_v}$: as $B_v\in\exGL_{r+2}(\mathcal R_v)$, $n\in K_v$ means that
$B_v^{-1}nB_v$ and its inverse, the matrix of $n(-u,-t)$, are integral, i.e.\ that $u$ and $\sigma$ are integral; as $\frac12u^*u$ is then integral, this is equivalent to
$t=\jmath s$ integral, i.e.\ $s\in\mathcal R_v\cap E^+_v=\cO_{E^+_v}$. Since $N=G\cap\prod_vN_v$ (the conditions defining $N$ are place by place), (RP) shows that
$(u,s)\mapsto n(u,\jmath s)$ is a homeomorphism $\bbA_E^r\times\bbA_{E^+}\to N$, and $N$ is closed.

\emph{Invariance of $dn$.} By \eqref{p6:gf:ct:I:eq:law}, left translation by $n(u_1,\jmath s_1)$ is, in the coordinates, $(u,s)\mapsto(u_1+u,\ s+s_1+b(u_1,u))$ with $b$
continuous. For fixed $u$ the second coordinate is translated, and then the first; by Tonelli and the invariance of $ds$ and $du$ under translations, $du\,ds$ is
preserved. Right translations likewise.

\emph{Conjugation.} With $m=m_X(a,h_0)$: $m^{-1}f=\bar a^{-1}f$, so $mnm^{-1}f=\bar a^{-1}m(f+\iota u+\sigma e)=f+\iota(\bar a^{-1}h_0u)+(a\bar a)^{-1}\sigma e$; the element $mnm^{-1}$
fixes $e$ ($m^{-1}e=ae$) and acts trivially on $e^\perp/\bbA_Ee$, so it lies in $N$ and is determined by the image of $f$. As $h_0$ preserves $\langle\iota\cdot,\iota\cdot\rangle$,
$\langle\iota\bar a^{-1}h_0u,\iota\bar a^{-1}h_0u\rangle=(a\bar a)^{-1}\langle\iota u,\iota u\rangle$, so the new coordinates are $(\bar a^{-1}h_0u,\ (a\bar a)^{-1}t)$. In the
coordinates $(u,s)$ this is the linear map $u\mapsto\bar a^{-1}h_0u$ of $\bbA_E^r$ times multiplication by $(a\bar a)^{-1}$ on $\bbA_{E^+}$. For $T\in\exGL_r(\bbA_E)$,
$\int F(Tu)\,du=|\det T|_{\bbA_E}^{-1}\int F(u)\,du$ (the proof of Part~III, \xlab{p3:gf:lem:levilaw}, the module of an $\bbA_E$-linear automorphism; it is an identity of measures, so it holds for Borel $F\ge0$; there stated for $t^{\mathsf H}$, take
$t=T^{\mathsf H}$, $|\det T^{\mathsf H}|=|\det T|$); here $\det T=\bar a^{-r}\det h_0$, $|\bar a|=|a|$ (conjugation preserves the module) and $|\det h_0|=1$ (since
$\det h_0\cdot\overline{\det h_0}=1$, $|\det h_0|^2=1$), so the factor is $|a|^r$. Multiplication by $c\in\bbA_{E^+}^\times$ on $\bbA_{E^+}$ has module $|c|_{\bbA_{E^+}}$ (the same
argument for the field $E^+$ and $p=1$), and $|(a\bar a)^{-1}|_{\bbA_{E^+}}^{-1}=|a\bar a|_{\bbA_{E^+}}=|a|$; so the factor is $|a|$. By Tonelli, $\int_N\varphi(mnm^{-1})\,dn=|a|^{r}\cdot
|a|\cdot\int_N\varphi\,dn$. (With the normalised absolute values $|\cdot|_w$ of the places $w$ of $E$, $|a|=\prod_w|a_w|_w$; at a real place $\tau$, $|a_\tau|=a_\tau\bar a_\tau$.)

\emph{(c)} $P_v$ is closed in $G_v$ (a vanishing condition on the $2\times2$ minors of $(ge,e)$) and $P=G\cap\prod_vP_v$, so $P$ is closed. Let $p\in P$, $pe=ce$ with $c\in\bbA_E$.
At each place $c_v$ is invertible ($p_v$ is), and at the almost all $v$ with $p_v\in K_v$, $c_v\in\mathcal R_v^\times$, because $e_v$ is a column of $B_v\in\exGL_{r+2}(\mathcal R_v)$
and $p_v^{\pm1}$ are integral; so $c=a^{-1}$ with $a\in\bbA_E^\times$. $p$ preserves $e^\perp=\bbA_Ee\oplus\iota\bbA_E^r$ and induces on $e^\perp/\bbA_Ee\cong\bbA_E^r$ (via $\iota$)
an isometry $h_0$ of $\langle\iota\cdot,\iota\cdot\rangle$, integral with integral inverse wherever $p_v\in K_v$; so $h_0\in U(\cV)(\bbA)$. Then $p\,m_X(a,h_0)^{-1}$ fixes $e$ and
acts trivially on $e^\perp/\bbA_Ee$, so it lies in $N$. $N$ is the kernel of the homomorphism $p\mapsto(a,h_0)$ of $P$, hence normal, and $N\cap M=1$; so
$p=n\,m_X(a,h_0)$ uniquely. In the basis $B$, $p$ has the entries $a^{-1}$, $\bar a$ and the block $h_0$ on the diagonal; so place by place $(n,a_v,h_{0,v})\mapsto nm_X(a_v,h_{0,v})$ is
a homeomorphism $N_v\times E_v^\times\times U(\cV)(E^+_v)\to P_v$, and for almost all finite $v$ it carries $(N_v\cap K_v)\times\mathcal R_v^\times\times(U(\cV)(E^+_v)\cap
\exGL_r(\mathcal R_v))$ onto $P_v\cap K_v$ ($p_v\in K_v$ gives $a_v\in\mathcal R_v^\times$ and $h_{0,v}$ integral with integral inverse, so $m_X\in K_v$ and $n_v=p_vm_X^{-1}\in K_v$;
the converse is clear). By (RP), and as $U(\cV)(\bbA)$ is the restricted product of the $U(\cV)(E^+_v)$ with respect to these groups, the map is a homeomorphism.

\emph{(d)} An element $\gamma=x^{-1}\gamma_0x$ of $\Gamma$ stabilises $\bbA_Ee$ if and only if $\gamma_0$ stabilises $E\ell$: if $\gamma_0\ell=c\ell$ with $c\in\bbA_E$, then $c$ is the
quotient of a coordinate of $\gamma_0\ell\in E^{r+2}$ by a non-zero coordinate of $\ell$, so $c\in E$. Thus $P\cap\Gamma$ is the group of rational points of the stabiliser of
the line of $X$, which is $P_X(E)$ as used in \cref{p6:gf:ct:lem:stages}. Let $R=(\ell,k,i)$, a rational invertible matrix with $xB=R\,\exdiag(1,1,x_{\cV})$. Then $B^{-1}\gamma B=
\exdiag(1,1,x_{\cV}^{-1})\,R^{-1}\gamma_0R\,\exdiag(1,1,x_{\cV})$; for $\gamma\in P\cap\Gamma$ the matrix $R^{-1}\gamma_0R$ is rational with the entries $a^{-1}\in E^\times$, $\bar a$ and a
block $h_0'$ on the diagonal, $h_0'$ an isometry of $J_{\cV}$ ($i^*Ji=J_{\cV}$), so $h_0'\in U(J_{\cV})(E^+)$ and $h_0=x_{\cV}^{-1}h_0'x_{\cV}\in\Gamma_{\cV}$. Conversely, for $a\in E^\times$ and
$h_0=x_{\cV}^{-1}h_0'x_{\cV}\in\Gamma_{\cV}$, $x\,m_X(a,h_0)\,x^{-1}=R\,\exdiag(a^{-1},\bar a,h_0')\,R^{-1}$ is rational. So $M\cap\Gamma$ is as stated, the Levi factor of every $\gamma\in P\cap\Gamma$
lies in $M\cap\Gamma$, and $\gamma\,m_X(a,h_0)^{-1}\in N\cap\Gamma$: $P\cap\Gamma=N(E)M(E)$; $M(E)$ normalises $N(E)$, both lying in $P\cap\Gamma$ with $N$ normal in $P$. The three groups are
discrete, being contained in $\Gamma$.

The same computation with $R$ shows that $n(u,t)\in\Gamma$ if and only if $x_{\cV}u\in E^r$ and $t\in E$ (then $\sigma=t-\frac12(x_{\cV}u)^*J_{\cV}(x_{\cV}u)\in E$, and conversely). By Part~III,
\xlab{p3:gf:lem:duality}(a) and its proof, $\bbA_E=E+C_0$ with $C_0$ compact. Hence $\bbA_E^r=x_{\cV}^{-1}E^r+C_1$ with $C_1=x_{\cV}^{-1}C_0^r$ compact (multiplication by $x_{\cV}^{-1}$ is a
homeomorphism of $\bbA_E^r$), and every $t$ with $\bar t=-t$ is $\epsilon+c'$ with $\epsilon\in E$, $\bar\epsilon=-\epsilon$, and $c'\in C_2=\{\frac12(c-\bar c):c\in C_0\}$ (write
$t=\epsilon_0+c$ and take the skew parts: $t=\frac12(t-\bar t)$). Given $n(u,t)\in N$, choose $u_1\in x_{\cV}^{-1}E^r$ with $u-u_1\in C_1$; by \eqref{p6:gf:ct:I:eq:law},
$n(u_1,0)^{-1}n(u,t)=n(u-u_1,t')$ for some $t'$; choose a rational skew $\epsilon$ with $t'-\epsilon\in C_2$; then $n(0,\epsilon)^{-1}n(u-u_1,t')=n(u-u_1,t'-\epsilon)$. So
$N=N(E)\cdot n(C_1\times C_2)$, and $N(E)\backslash N$ is the image of a compact set. By \cref{p6:gf:quot:main}(d),(e) (which use of $dn$ only its left invariance, finiteness on compact
sets and positivity on open sets, see the paragraph ``Tools'' of its proof, and (L)) its measure is finite and positive, so $dn$ can be normalised as stated.

\emph{(e)} Apply \cref{p6:gf:ct:I:abstract} to $\mathcal G=G$, $\mathcal N=N$, $\mathcal M=M$, $\mathcal K=K^\sharp$, with $dg$, $dn$, the image $dm$ of $d^\times a\,dh_0$ under
$(a,h_0)\mapsto m_X(a,h_0)$ (a homeomorphism onto the closed subgroup $M$, by (c)), $dk=d\kappa$, and $\delta(m_X(a,h_0))=|a|^{-(r+1)}$. The hypotheses hold: $G$ has a countable basis
and $dg$ is two-sided (``The cases used''~(1) of \cref{p6:gf:quot:main}); $K^\sharp$ is compact (a product of compact groups); $M$ normalises $N$, $N\times M\to P$ is a homeomorphism onto
the closed subgroup $P$ and $G=PK^\sharp$ ((a), (c)); $dn$ is two-sided (b), $dm$ is two-sided because $d^\times a$ ($\bbA_E^\times$ is abelian) and $dh_0$ are and $(a,h_0)\mapsto m_X(a,h_0)$ is a homomorphism, and $d\kappa$ is
two-sided; all are finite on compact sets; $\delta$ is a continuous homomorphism, and \eqref{p6:gf:ct:I:eq:delta} is (b). So, with $c\in(0,\infty)$,
\begin{equation}\label{p6:gf:ct:I:eq:global}
\int_GF_0\,dg=c\int_{K^\sharp}\int_{\bbA_E^\times}\int_{U(\cV)(\bbA)}\int_NF_0\bigl(n\,m_X(a,h_0)\,\kappa\bigr)\,|a|^{r+1}\,dn\,dh_0\,d^\times a\,d\kappa
\end{equation}
for Borel $F_0\ge0$ on $G$. Let $\dot P=P_X(E)$, $\phi\ge0$ a left $\dot P$-invariant Borel function, and $\lambda$ a cutoff for $\dot P\subset G$ (\cref{p6:gf:quot:main}(a)).

\emph{First stage.} By \cref{p6:gf:quot:main}(a) and \eqref{p6:gf:ct:I:eq:global} for $F_0=\lambda\phi$, $\int_{\dot P\backslash G}\phi\,d\dot h=c\int_{K^\sharp}I(\kappa)\,d\kappa$ with
$I(\kappa)=\int_P\lambda(p\kappa)\phi(p\kappa)\,d_\ell p$, where $d_\ell p$ is the image of $|a|^{r+1}dn\,dm$ under $(n,m)\mapsto nm$. The measure $d_\ell p$ is left invariant on $P$: for
$p_0=n_0m_0$, $p_0nm=n_0(m_0nm_0^{-1})m_0m$, and the substitutions $n\mapsto m_0^{-1}nm_0$ (factor $\delta(m_0)^{-1}$ by \eqref{p6:gf:ct:I:eq:delta}), $n\mapsto n_0^{-1}n$ and
$m\mapsto m_0^{-1}m$ (factor $\delta(m_0)$ from the weight $\delta(m)^{-1}=|a|^{r+1}$) restore $\int F(nm)\,d_\ell p$. It is finite on compact sets and non-zero, so positive on
open sets (L). For fixed $\kappa$, $p\mapsto\lambda(p\kappa)$ is a cutoff for $\dot P\subset P$ ($\sum_{\gamma\in\dot P}\lambda(\gamma p\kappa)=1$), and $p\mapsto\phi(p\kappa)$ is left
$\dot P$-invariant; so by \cref{p6:gf:quot:main}(a) for $(P,d_\ell p)$ (again only left invariance, finiteness on compact sets and positivity on open sets are used),
$I(\kappa)=\int_{\dot P\backslash P}\phi(p\kappa)\,d\dot p$.

\emph{Second stage.} Let $\lambda_N$, $\lambda_M$ be cutoffs for $N(E)\subset N$ and $M(E)\subset M$, and $\Lambda(nm)=\lambda_N(n)\lambda_M(m)$, a Borel function on $P$ by (c). It
is a cutoff for $\dot P\subset P$: by (d) every $\gamma\in\dot P$ is uniquely $\nu\mu$ with $\nu\in N(E)$, $\mu\in M(E)$, and $\nu\mu\,nm=\nu(\mu n\mu^{-1})\cdot\mu m$, so
$\sum_\gamma\Lambda(\gamma nm)=\sum_\mu\lambda_M(\mu m)\sum_\nu\lambda_N(\nu\,\mu n\mu^{-1})=\sum_\mu\lambda_M(\mu m)=1$. Let $F$ be a left $\dot P$-invariant Borel function $\ge0$ on $P$.
By \cref{p6:gf:quot:main}(a) and Tonelli,
\[
\int_{\dot P\backslash P}F\,d\dot p=\int_M\lambda_M(m)\,|a|^{r+1}\int_N\lambda_N(n)F(nm)\,dn\,dm=\int_M\lambda_M(m)\,|a|^{r+1}F_N(m)\,dm,
\]
with $F_N(m)=\int_{[N_X]}F(nm)\,dn$,
by \cref{p6:gf:quot:main}(a) for $N(E)\subset N$ ($n\mapsto F(nm)$ is left $N(E)$-invariant). The function $m\mapsto\delta(m)^{-1}F_N(m)$ is left $M(E)$-invariant: for $\mu\in M(E)$,
$F(n\mu m)=F((\mu^{-1}n\mu)m)$, and substituting $n=\mu n'\mu^{-1}$ by \eqref{p6:gf:ct:I:eq:delta},
$\int_N\lambda_N(n)F(\mu^{-1}n\mu m)\,dn=\delta(\mu)\int_N\lambda_N(\mu n'\mu^{-1})F(n'm)\,dn'=\delta(\mu)F_N(m)$, since $n'\mapsto\lambda_N(\mu n'\mu^{-1})$ is again a cutoff for $N(E)$
($\mu$ normalises $N(E)$) and the result of \cref{p6:gf:quot:main}(a) does not depend on the cutoff; so $\delta(\mu m)^{-1}F_N(\mu m)=\delta(m)^{-1}F_N(m)$. Hence, by
\cref{p6:gf:quot:main}(a) for $M(E)\subset M$, $\int_{\dot P\backslash P}F\,d\dot p=\int_{M(E)\backslash M}|a|^{r+1}F_N(m)\,d\dot m$, and by \cref{p6:gf:quot:main}(h) (products; $M(E)$
corresponds to $E^\times\times\Gamma_{\cV}$ by (d); by (c) and (d) $E^\times\times\Gamma_{\cV}$ is discrete in $\bbA_E^\times\times U(\cV)(\bbA)$, so $E^\times$ is discrete (hence closed) in $\bbA_E^\times$, and $\bbA_E^\times$, a restricted product of countably many groups with countable bases, has a countable basis) the measure on $M(E)\backslash M$ is the product of those on $E^\times\backslash\bbA_E^\times$ and $[U(\cV)]$.

\emph{Conclusion for $\phi\ge0$.} With $F(p)=\phi(p\kappa)$, the two stages give
\[
\int_{\dot P\backslash G}\phi\,d\dot h=c\int_{K^\sharp}\int_{E^\times\backslash\bbA_E^\times}\int_{[U(\cV)]}\int_{[N_X]}\phi(n\,m_X(a,h_0)\,\kappa)\,|a|^{r+1}\,dn\,dh_0\,d^\times a\,d\kappa,
\]
which is
\eqref{p6:gf:ct:eq:iwasawa} with $c_X=c$; the inner integrals are measurable functions of the remaining variables (Tonelli, applied to the integrals against cutoffs that represent
them). If $\phi$ is left $N$-invariant, the inner integral is $\phi(m_X(a,h_0)\kappa)$, $[N_X]$ having measure one.

\emph{Integrable $\phi$.} Apply the case $\phi\ge0$ to $|\phi|$: the right side is finite, so at each stage the inner integrals of $|\phi|$ are finite outside a null set (Tonelli). Apply it
to the four non-negative Borel functions $\le|\phi|$ (positive and negative parts of the real and imaginary parts), each left $\dot P$-invariant, and combine with the coefficients
$\pm1,\pm i$.

\emph{(f)} The constant $c$ of \cref{p6:gf:ct:I:abstract} is determined by the data $(G,dg,N,dn,M,dm,K^\sharp,d\kappa,\delta)$ (take $f=\mathbf 1_C$ in \eqref{p6:gf:ct:I:eq:abstract}), and these
depend only on $\cV^\sharp$, the frame of $X$ and $d^\times a$ ($dn$ being normalised by (d)); none of them depends on $\phi$. Replacing $d^\times a$ by $\lambda_0\,d^\times a$ multiplies the right
side of \eqref{p6:gf:ct:I:eq:abstract} and the quotient measure on $E^\times\backslash\bbA_E^\times$ by $\lambda_0$, hence $c_X$ by $\lambda_0^{-1}$.
\end{proof}

\begin{remark}[Iwasawa coordinates and Haar measure]\label{p6:gf:ct:I:rem}
\emph{Route taken.} The local Iwasawa decompositions are proved in \TheDocument{} (\cref{p6:gf:van:lem:iwasawa}; the real places above); the radical is given explicit coordinates in
which conjugation by the Levi factor is linear, which gives the factor $|a|^{r+1}=\delta(m_X(a,h_0))^{-1}$; the Haar measure of $G$ in the coordinates $n\,m\,k$ comes from
\cref{p6:gf:ct:I:abstract}, whose proof uses only Tonelli's theorem and the invariance of the measures (no uniqueness theorem for Haar measures, no open-mapping or Baire argument);
the passage to $P_X(E)\backslash G$ is integration in stages with cutoffs (\cref{p6:gf:quot:main}). \emph{Alternative.} The integration formula $dg=\delta_P(m)^{-1}dn\,dm\,dk$ for $G=PK$
and its use for Eisenstein series are classical; the source first intended was C.~M\oe glin and J.-L.~Waldspurger, \emph{Spectral decomposition and Eisenstein series},
not opened and not used: it is named here for attribution only, and nothing in \ThisDocument{} rests on it. The usual proof identifies $G$ with the homogeneous space $(P\times K)/(P\cap K)$ (an open-mapping argument) and uses the uniqueness of
invariant measures on it. \emph{Cost.} About three pages, all elementary. \emph{What the formal proof does.} It uses the same device as \cref{p6:gf:ct:I:abstract}, in the
coordinates (Levi)(radical)$\,k$: there moving the middle point scales the inner integral by the conjugation factor and the weighted integral against a cutoff is constant, the
scale being made measurable by an auxiliary lemma; it first obtains a constant in $[0,\infty]$ and then proves it non-zero; it gets the unimodularity of the radical from the
compactness of $N(E)\backslash N$ rather than from coordinates; and it states the result for functions left invariant under the whole radical, for integrable functions only, with a
real constant $c\neq0$ and an unnormalised Haar measure on the compact group. The text above proves the form used in \cref{p6:gf:ct:lem:stages}: all measurable $\phi\ge0$, the mean over $[N_X]$, and
$c_X>0$.
\end{remark}
 
\begin{lemma}[\AnalysisTag{ANA}\enspace zero terms in stages]\label{p6:gf:ct:lem:stages}
Let $\mathcal W=\mathcal P_1\oplus\mathcal W_1\oplus\mathcal P_1^\vee$ and $\mathcal W_1=\mathcal P_2\oplus\mathcal W_2\oplus\mathcal P_2^\vee$ be Witt splittings over $E$. Then
$\mathcal P=\mathcal P_1\oplus\mathcal P_2$ is isotropic, $\mathcal W=\mathcal P\oplus\mathcal W_2\oplus(\mathcal P_1^\vee\oplus\mathcal P_2^\vee)$, and $Z_{\mathcal P}=Z_{\mathcal P_2}\circ Z_{\mathcal P_1}$.
Moreover $Z_{\mathcal P}\circ\varrho(v)=\varrho_2(v)\circ Z_{\mathcal P}$ for $v\in\mathcal W_2(\bbA_E)$.
\end{lemma}

\begin{proof}
First, for one splitting, $Z_{\mathcal P_1}(\varrho(v)F)=\varrho_1(v)Z_{\mathcal P_1}F$ for $v\in\mathcal W_1(\bbA)$: for $v'\in\mathcal W_1(\bbA)$ and $p\in\mathcal P_1(\bbA)$,
$\varrho(v'+p)\varrho(v)=\beta(v'+p,v)\varrho(v'+p+v)$ and $\beta(p,v)=1$ ($p\perp v$), $\beta(v',v)=\beta_1(v',v)$; so by \ref{p6:gf:ct:Z1}
$\theta_1(\varrho_1(v')Z_{\mathcal P_1}(\varrho(v)F))=\beta_1(v',v)\theta_1(\varrho_1(v'+v)Z_{\mathcal P_1}F)=\theta_1(\varrho_1(v')\varrho_1(v)Z_{\mathcal P_1}F)$ for all $v'$, and
$G\mapsto(v'\mapsto\theta_1(\varrho_1(v')G))$ is injective (Part~III, \xlab{p3:gf:prop:theta}(c)). Now for $v\in\mathcal W_2(\bbA)$, by \ref{p6:gf:ct:Z1} twice,
\[
\theta_2(\varrho_2(v)Z_{\mathcal P_2}Z_{\mathcal P_1}F)=\int_{[\mathcal P_2]}\theta_1(\varrho_1(v+p_2)Z_{\mathcal P_1}F)\,dp_2=\int_{[\mathcal P_2]}\int_{[\mathcal P_1]}\theta(\varrho(v+p_2+p_1)F)\,dp_1\,dp_2,
\]
and $[\mathcal P]=[\mathcal P_1]\times[\mathcal P_2]$ with the product of the probability measures; so the right side is $\int_{[\mathcal P]}\theta(\varrho(v+p)F)dp=\theta_2(\varrho_2(v)Z_{\mathcal P}F)$,
and injectivity gives $Z_{\mathcal P_2}Z_{\mathcal P_1}=Z_{\mathcal P}$. The last assertion is the first step for $\mathcal P$.
\end{proof}

\subsubsection*{Terms}
\begin{definition}[terms along the line of $A$]\label{p6:gf:ct:def:terms}
Let $T$ be a space, $Z_A=Z_{P_A^T}\colon\mathcal S(\Hom(W',T))\to\mathcal S(\Hom(W,T))$, and for $y\in T(\bbA_E)$ and $F\in\mathcal S(\Hom(W',T))$ let
$F[y]=Z_A(\varrho(y\otimes e^\flat)F)$. For $y\in T(E)$ the \emph{term} of $y$ is
\[
\mathrm{ct}_A(y;F)=\mathbf 1[\langle y,y\rangle=0]\int_{\Hom(W,E)(E)\backslash\Hom(W,E)(\bbA)}\theta_{\Hom(W,T)}\bigl(\varrho_0(y\otimes\lambda)F[y]\bigr)\,d\lambda
\]
(probability measure). For $y=0$ it is $\theta_{\Hom(W,T)}(Z_AF)$.
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace the constant term as a sum of terms]\label{p6:gf:ct:lem:terms}
Let $T$ be a space, $a,b$ characters of $[U(1)]$, $F\in\mathcal S(\Hom(W',T))$, $g'\in U(W')(\bbA)$, $h\in U(T)(\bbA)$.
\begin{enumerate}[label=(\alph*)]
\item $\int_{[N_A]}\theta(\omega_{a,b}(ng',h)F)\,dn=\sum_{y\in T(E)}\mathrm{ct}_A(y;\omega_{a,b}(g',h)F)$, and
 $\sum_y|\mathrm{ct}_A(y;G)|\le M\|G\|$ for every $G$ ($M$ of \ref{p6:gf:ct:Z2}); in particular the sum converges absolutely.
\item If $F$ is target-bounded (\cref{p6:ex:rem:convergence}), then $$\exCT_AI^{W',T}_{a,b}(F)(g')=\int_{[U(T)]}\sum_{y\in T(E)}\mathrm{ct}_A(y;\omega_{a,b}(g',h)F)\,dh,$$ the
 integrand (the sum of the terms) being bounded in $h$. No bound uniform in $h$ is asserted for $\sum_y|\mathrm{ct}_A(y;\omega_{a,b}(g',h)F)|$.
\item For $y\ne0$ isotropic and $q=y\otimes\lambda$ with $\lambda\in\Hom(W,\bbA_E)$: $\mathrm{ct}_A(y;\varrho(q)G)=\mathrm{ct}_A(y;G)$.
\item For $\gamma\in U(T)(E)$ and $y\in T(E)$: $\mathrm{ct}_A(\gamma y;\omega(1,\gamma)G)=\mathrm{ct}_A(y;G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The radical.} An element $n\in N_A(\bbA)$ fixes $e_A$, acts trivially on $e_A^\perp/Ee_A$ and on $W'/e_A^\perp$: $nw=w+\lambda_n(w)e_A$ ($w\in W$),
$nf_A=f_A+w_n+\tau_ne_A$, with $\lambda_n\in\Hom(W,\bbA_E)$, $w_n\in W(\bbA)$, $\tau_n\in\bbA_E$. The map $n\mapsto\lambda_n$ is a homomorphism onto $\Hom(W,\bbA_E)$ whose
kernel is the centre $Z_A=\{n:\lambda_n=0,w_n=0\}$, where $\tau_n+\bar\tau_n=0$; for $z\in Z_A(\bbA)$, $\tau_{zn}=\tau_z+\tau_n$ and $\lambda_{zn}=\lambda_n$.
Under $X\mapsto Xn^{-1}$, $n$ fixes $P_A^T$ pointwise ($c_f\circ n^{-1}=c_f$, as $n^{-1}$ preserves $e_A^\perp=W\oplus Ee_A$ and $n^{-1}f_A\in f_A+e_A^\perp$); on
$(P_A^T)^\perp=\{X:X(e_A)=0\}$ it adds to $X$ the map $X\circ(n^{-1}-1)$, which kills $W\oplus Ee_A$ and so lies in $P_A^T$; and it fixes $X(e_A)$. So it acts trivially on
$(P_A^T)^\perp/P_A^T=\Hom(W,T)$, and $\det n=1$; \ref{p6:gf:ct:Z3} gives $Z_A\circ\omega_{a,b}(n,1)=Z_A$.

\emph{Terms of a translate.} Let $G\in\mathcal S(\Hom(W',T))$ and $y\in T(E)$. Since $\varrho(\xi)\omega(n,1)=\omega(n,1)\varrho(\xi n)$ and
$(y\otimes e^\flat)\circ n=y\otimes e^\flat+y\otimes\lambda_n+\tau_n\,y\otimes f^\flat$,
\[
(\omega_{a,b}(n,1)G)[y]=Z_A\bigl(\varrho(p+m+\xi)G\bigr),\qquad \xi=y\otimes e^\flat,\ m=y\otimes\lambda_n,\ p=\tau_n\,y\otimes f^\flat .
\]
As $p\perp m$ and $m\perp\xi$, $\varrho(p+m+\xi)=\beta(p,\xi)^{-1}\varrho(p)\varrho(m)\varrho(\xi)$, and by \ref{p6:gf:ct:Z1} and \cref{p6:gf:ct:lem:stages} (first step),
$(\omega_{a,b}(n,1)G)[y]=\beta(p,\xi)^{-1}\varrho_0(y\otimes\lambda_n)G[y]$. By \eqref{p6:gf:ct:eq:pair}, $\langle\xi,p\rangle=\tau_n\langle y,y\rangle$, so
$\beta(p,\xi)=\psi\bigl(\frac12\mathrm{Tr}_{E/E^+}(\jmath\tau_n\langle y,y\rangle)\bigr)$. For $n=z\in Z_A(\bbA)$, $t=\jmath\tau_z$ runs over $\bbA_{E^+}$ ($\bar\jmath=-\jmath$), and
$\beta=\psi(t\langle y,y\rangle)$ with $\langle y,y\rangle\in E^+$; as $t\mapsto\psi(ct)$ is a non-trivial character of $\bbA_{E^+}/E^+$ for $c\in E^{+\times}$, the mean over
$[Z_A]$ of $\beta(p_z,\xi)^{-1}$ is $\mathbf 1[\langle y,y\rangle=0]$; and if $\langle y,y\rangle=0$ then $\beta(p,\xi)=1$ for all $n$.

(a) By \ref{p6:gf:ct:Z2} for $P_A^T$ (the rational points of $P_A^{T\vee}$ are the $y\otimes e^\flat$, $y\in T(E)$),
$\theta(\omega_{a,b}(n,1)G)=\sum_{y}\theta_0((\omega_{a,b}(n,1)G)[y])$. Put $s_y(G)=\sup_{v\in\Hom(W,T)(\bbA_E)}|\theta_0(\varrho_0(v)G[y])|$; by \ref{p6:gf:ct:Z2},
$\sum_ys_y(G)\le M\|G\|$. By the last paragraph ($\det n=1$, and $\beta$ has modulus one), $|\theta_0((\omega_{a,b}(n,1)G)[y])|=|\theta_0(\varrho_0(y\otimes\lambda_n)G[y])|\le s_y(G)$
for every $n$. So the series is dominated, uniformly in $n$, by the summable sequence $(s_y(G))_y$, and with $G=\omega_{a,b}(g',h)F$ we may integrate term by term over
the compact group $[N_A]$ (dominated convergence for the sum over $y$). Disintegrating the
probability measure of $[N_A]$ over the central subgroup $[Z_A]$ (which acts on $[N_A]$ by translations) and using the last paragraph, the integral of the $y$-th term is
$\mathbf 1[\langle y,y\rangle=0]\int_{[N_A]}\theta_0(\varrho_0(y\otimes\lambda_n)G[y])dn$, and the image of the probability measure of $[N_A]$ under $n\mapsto\lambda_n$ is the
probability measure of $\Hom(W,E)(E)\backslash\Hom(W,E)(\bbA)$. This is $\mathrm{ct}_A(y;G)$. Finally
$\mathrm{ct}_A(y;G)=\int_{[N_A]}\theta_0((\omega(n,1)G)[y])dn$ is the mean of numbers of modulus at most $s_y(G)$, so $\sum_y|\mathrm{ct}_A(y;G)|\le\sum_ys_y(G)\le M\|G\|$.
(For $G=\omega_{a,b}(g',h)F$ this is finite for each $(g',h)$, but $\|\omega_{a,b}(g',h)F\|$ is not bounded in $h$; the bound is used only for one $h$ at a time.)

(b) $|\theta(\omega_{a,b}(ng',h)F)|\le C\,\mathrm{ht}(ng')^B$ uniformly in $h$, and $n$ runs over a compact fundamental domain, on which $\mathrm{ht}(ng')$ is bounded; so
Fubini allows to exchange the integrals over $[N_A]$ and $[U(T)]$ (of finite volume), and (a) applies; the integrand $\int_{[N_A]}\theta(\omega(ng',h)F)dn$, which is the sum
of the terms by (a), is bounded by the same constant. This bound for the \emph{sum} is all that is used: the unfolding in \cref{p6:gf:ct:lem:unfold} needs besides it only the
absolute convergence of (a) for each $h$ and the integrability of the sums $\Phi$ along the lines, which comes from the Tate integral (\cref{p6:gf:ct:rem:noabs}).

(c) $q\perp y\otimes e^\flat$ and $q\in\Hom(W,T)(\bbA)$, so $(\varrho(q)G)[y]=Z_A(\varrho(q)\varrho(y\otimes e^\flat)G)=\varrho_0(q)G[y]$ (\cref{p6:gf:ct:lem:stages}, first step). The
maps $y\otimes\lambda$ form the isotropic space $\Hom(W,Ey)$ ($\langle y\otimes\lambda,y\otimes\lambda'\rangle$ is a multiple of $\langle y,y\rangle=0$), so
$\varrho_0(y\otimes\lambda)\varrho_0(q)=\varrho_0(y\otimes\lambda+q)$, and the mean over $\lambda$ is invariant under $\lambda\mapsto\lambda+\lambda_q$.

(d) $(1,\gamma)$ acts on $\Hom(W',T)$ by $X\mapsto\gamma X$, preserves $P_A^T$ with $\det=\det\gamma$ of norm one, and induces $(1,\gamma)$ on $\Hom(W,T)$; $a(\det\gamma)=1$ and
$\upsilon(\det\gamma)=1$ ($\gamma$ rational). So by \ref{p6:gf:ct:Z3}, $(\omega(1,\gamma)G)[\gamma y]=Z_A(\omega(1,\gamma)\varrho(y\otimes e^\flat)G)=\omega_0(1,\gamma)G[y]$. Then
$\theta_0(\varrho_0(\gamma y\otimes\lambda)\omega_0(1,\gamma)G[y])=\theta_0(\omega_0(1,\gamma)\varrho_0(y\otimes\lambda)G[y])=\theta_0(\varrho_0(y\otimes\lambda)G[y])$ by \ref{p6:gf:ct:Z5}, and
$\langle\gamma y,\gamma y\rangle=\langle y,y\rangle$.
\end{proof}

\emph{Several lines.} Let $D$ be an adapted splitting of a space $S'$ over $S_1$ along an index set $b$, $\#b=p$: $S'=(\ell E^b\oplus kE^b)\perp\iota S_1$ with
$\ell^*Jk=1$ (\cref{p6:ex:ss:setting}); $P_D$ is the stabiliser of $kE^b$, $N_D$ its unipotent radical, $Z_D$ the centre of $N_D$, and $z_\tau=1-\frac12k\tau k^*\varepsilon$
($\tau^*=-\tau$) as before \cref{p6:ex:prop:vanishing}. For a space $T$ and $Y\in\Hom(E^b,T)$ (a $p$-frame of $T$) let $Y\otimes e^\flat\colon w\mapsto Y\,\ell^*Jw$ (it sends $ka\mapsto Ya$
and kills $\ell E^b\oplus\iota S_1$) and $Y\otimes f^\flat\colon w\mapsto Y\,k^*Jw$ (it sends $\ell a\mapsto Ya$); for $\lambda\in\Hom(S_1,E^b)$, $Y\otimes\lambda\colon\iota w_1\mapsto Y\lambda(w_1)$,
an element of the middle $\Hom(S_1,T)$. As in \eqref{p6:gf:ct:eq:pair}, $\langle Y\otimes e^\flat,Y'\otimes f^\flat\rangle=\tr(Y^*Y')$ ($Y^*$ the adjoint for the forms of $E^b$ and $T$),
the spaces $P^T_D=\{Y\otimes f^\flat\}$ and $P^{T\vee}_D=\{Y\otimes e^\flat\}$ are isotropic and orthogonal to $\Hom(S_1,T)$, and $\Hom(S',T)=P^T_D\oplus\Hom(S_1,T)\oplus P^{T\vee}_D$ is a Witt
splitting over $E$, adapted in the sense of \cref{p6:gf:ct:def:adaptedwitt} (paragraph after it). For $F\in\mathcal S(\Hom(S',T))$ and adelic $Y$ put $F[Y]=Z_{P^T_D}(\varrho(Y\otimes e^\flat)F)$.
For $p=1$ this is \cref{p6:gf:ct:def:terms}.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace terms along several lines]\label{p6:gf:ct:lem:pterms}
Let $G\in\mathcal S(\Hom(S',T))$, $Y\in\Hom(E^b,T)(E)$, and characters $a,b$ as in \cref{p6:gf:ct:lem:terms}.
\begin{enumerate}[label=(\alph*)]
\item For $n\in N_D(\bbA)$ write $n\ell=\ell+\iota\lambda^\sharp_n+k\sigma_n$, $n\iota w_1=\iota w_1+k\lambda_n(w_1)$. Then $(\omega_{a,b}(n,1)G)[Y]=\beta(p_n,\xi)^{-1}\varrho_0(Y\otimes\lambda_n)G[Y]$ with
 $\xi=Y\otimes e^\flat$, $p_n=Y\sigma_n\otimes f^\flat$; for $n=z_\tau$, $\lambda_n=0$, $\sigma_n=-\frac12\tau$ and $\beta(p_n,\xi)^{-1}=\psi_{E^+}\bigl(\frac12\tr(\jmath\tau\,Y^*Y)\bigr)$, $\psi_{E^+}$ the standard
 character of $\bbA_{E^+}/E^+$ (the $\psi$ of the centre coefficient before \cref{p6:ex:prop:vanishing}; note $\jmath\tr(\tau Y^*Y)\in\bbA_{E^+}$).
\item For every hermitian $T_0\in M_p(E)$,
 \[
 \int_{Z_D(E)\backslash Z_D(\bbA)}\theta\bigl(\omega_{a,b}(z_\tau,1)G\bigr)\,\psi_{E^+}\bigl(-\tfrac12\tr(\jmath T_0\tau)\bigr)\,dz=\sum_{Y\in\Hom(E^b,T)(E),\ Y^*Y=T_0}\theta_{\Hom(S_1,T)}\bigl(G[Y]\bigr),
 \]
 and $\sum_{Y}|\theta_{\Hom(S_1,T)}(G[Y])|\le M\|G\|$ ($M$ of \ref{p6:gf:ct:Z2}, the term $v=0$). This bound is in the model norm of $G$; for
 $G=\omega(g',h)F$ it is not uniform in $h$ (a bound uniform in $h$ for the data of the exchange for large rank is \cref{p6:gf:top:bounded}).
\item For $\gamma\in U(T)(E)$: $\theta_{\Hom(S_1,T)}\bigl((\omega(1,\gamma)G)[\gamma Y]\bigr)=\theta_{\Hom(S_1,T)}(G[Y])$.
\item For data $G=v\otimes\Phi_A\otimes\phi^0$ (\cref{p6:gf:ct:lem:zeroterm}, $A$ split places, no two conjugate) and $Y$ rational,
 $G[Y]=c_D\,\mathbf 1\bigl[\alpha^{-1}Y\text{ integral outside }A\cup\bar A\bigr]\;\bigl(S_{Y}v\bigr)\otimes Z_A\bigl(\varrho_A(Y\otimes e^\flat)\Phi_A\bigr)\otimes\phi^0_0$, where
 $S_Yv=Z_\infty(\varrho_\infty(Y\otimes e^\flat)v)$ is the \emph{real slice} of $v$ at $Y_\infty$ and $c_D=c_{P^T_D}\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Exactly as ``Terms of a translate'' in the proof of \cref{p6:gf:ct:lem:terms}: $\varrho(\xi)\omega(n,1)=\omega(n,1)\varrho(\xi\circ n)$, $\xi\circ n=\xi+Y\otimes\lambda_n+p_n$ (evaluate on
$ka$, $\ell a$, $\iota w_1$), $Z_{P^T_D}\circ\omega(n,1)=Z_{P^T_D}$ by \ref{p6:gf:ct:Z3} ($n$ acts unipotently on $P^T_D$ and trivially on the middle), and $p_n\perp Y\otimes\lambda_n\perp\xi$, so
$\varrho(p_n+Y\otimes\lambda_n+\xi)=\beta(p_n,\xi)^{-1}\varrho(p_n)\varrho(Y\otimes\lambda_n)\varrho(\xi)$; then \ref{p6:gf:ct:Z1} and \cref{p6:gf:ct:lem:stages}. For $z_\tau$: $z_\tau\ell=\ell-\frac12k\tau$ (in frame
coordinates $J=\varepsilon$ and $k^*\varepsilon\ell=1$), $z_\tau k=k$, $z_\tau\iota=\iota$. With $\beta(x,y)=\psi(\frac12\mathrm{Tr}_{E/E^+}(\jmath\langle y,x\rangle))$ and
$\langle\xi,p_n\rangle=\tr(Y^*Y\sigma_n)$: here $\jmath\tr(Y^*Y\tau)\in\bbA_{E^+}$ ($Y^*Y$ hermitian, $\tau$ skew-hermitian, $\bar\jmath=-\jmath$), so
$\mathrm{Tr}_{E/E^+}$ doubles it and $\beta(p_n,\xi)=\psi_{E^+}(-\frac12\tr(\jmath\tau Y^*Y))$.
(b) By \ref{p6:gf:ct:Z2} for $P^T_D$, $\theta(\omega(z_\tau)G)=\sum_Y\theta_0((\omega(z_\tau)G)[Y])=\sum_Y\psi_{E^+}(\frac12\tr(\jmath\tau Y^*Y))\theta_0(G[Y])$, absolutely and uniformly in $\tau$.
Integrate term by term over the compact group $[Z_D]$ (probability measure): the mean of $\psi_{E^+}(\frac12\tr(\jmath\tau(Y^*Y-T_0)))$ is $\mathbf 1[Y^*Y=T_0]$, because
$\tau\mapsto\psi_{E^+}(\frac12\tr(\jmath\tau H))$ is a character of $Z_D(E)\backslash Z_D(\bbA)$, trivial iff the rational hermitian $H$ is $0$ ($\jmath\tau$ runs over the hermitian adelic
matrices). The bound is \ref{p6:gf:ct:Z2} at $v=0$; the phases have modulus one, so the convergence above is uniform in $\tau$.
(c) As \cref{p6:gf:ct:lem:terms}(d): $(\omega(1,\gamma)G)[\gamma Y]=\omega_0(1,\gamma)G[Y]$ by \ref{p6:gf:ct:Z3} ($\det\gamma$ rational of norm one, $\upsilon(\det\gamma)=1$), and \ref{p6:gf:ct:Z5}.
(d) $\varrho(Y\otimes e^\flat)=\varrho_\infty(Y\otimes e^\flat)\otimes\varrho_A(Y\otimes e^\flat)\otimes\varrho(Y\otimes e^\flat)$ over the three sets of places ($P^{T\vee}_D$ is isotropic); outside
$A$, $\varrho(Y\otimes e^\flat)=\varrho(\alpha q)$ with $q=\alpha^{-1}Y\otimes e^\flat$; apply \cref{p6:gf:ct:lem:zeroterm}(a); $Y\otimes e^\flat$ integral iff $Y$ is ($e^\flat$ is part of an adapted basis).
\end{proof}
So the centre coefficient of the theta integral $\int_{[U(T)]}\theta(\omega(g',h)F)dh$ at $T_0$ is equal to $$\int_{[U(T)]}\sum_{Y^*Y=T_0}\theta_0((\omega(g',h)F)[Y])\,dh$$
whenever $F$ is target-bounded
(Fubini as in \cref{p6:gf:ct:lem:terms}(b)). This is the expansion used in \cref{p6:gf:top:terms}; the one-line case is \cref{p6:gf:ct:lem:terms}.
 
\subsubsection*{Line terms}
\begin{definition}[line terms]\label{p6:gf:ct:def:lineterms}
For $t\in\bbA_E$ and $F\in\mathcal S(\Hom(W',\cV^\sharp))$ put $L^+_t(F)=Z_{\mathcal P^+}(\varrho(t\xi_0)F)$ and $L^-_t(F)=Z_{\mathcal P^-}(\varrho(t\eta_0)F)$, elements of
$\mathcal S(\Hom(W,\cV))$. These are the ``slice'' $\mathrm{Ln}^+(t)$ and the ``zero term after a partial Fourier transform'' $\mathrm{Ln}^-(t)$ of
\cref{p6:ex:def:cone}, which we read through this definition (and \cref{p6:gf:ct:lem:LT} for their archimedean parts $L^\pm_{\infty,t}$).
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace line terms]\label{p6:gf:ct:lem:lineterms}
Let $\alpha=\nu^{-1}\upsilon^{n/2}$, $\alpha'=\alpha\upsilon=\nu^{-1}\upsilon^{n'/2}$, $F\in\mathcal S(\Hom(W',\cV^\sharp))$.
\begin{enumerate}[label=(\alph*)]
\item For $\xi\in E^\times$: $\mathrm{ct}_A(\xi e_X;F)=\theta_{\Hom(W,\cV)}(L^+_\xi F)$.
\item For $n\in N_X(\bbA)$: $L^\pm_t(\omega(1,n)F)=L^\pm_t(F)$.
\item (\emph{Levi law.}) Let $u,a\in\bbA_E^\times$, $g\in U(W)(\bbA)$, $h\in U(\cV)(\bbA)$, $x=a/u$, and assume $u=1$ or $r=n$. Then
\begin{align*}
L^+_t\bigl(\omega_{\alpha',\alpha'}(m_A(u,g),m_X(a,h))F\bigr)&=\tilde\nu(x)\,|x|^{-n/2}\,|u|^{-(r+1)}\,\omega_{\alpha,\alpha}(g,h)\,L^+_{tx}(F),\\
L^-_t\bigl(\omega_{\alpha',\alpha'}(m_A(u,g),m_X(a,h))F\bigr)&=\tilde\nu(x)\,|x|^{-(n+2)/2}\,|u|^{-(r+1)}\,\omega_{\alpha,\alpha}(g,h)\,L^-_{t\bar x^{-1}}(F).
\end{align*}
In general (any $u$), the scalar is
\begin{equation*}
    \begin{aligned}
&\alpha_{(n)}(a)^{-1}\alpha_{(r)}(u)|a|^{-n/2}|u|^{-(r+2)/2},\\
&\text{resp}.\ \alpha_{(n)}(a)^{-1}\alpha_{(r)}(u)|a|^{-(n+2)/2}|u|^{-r/2},
    \end{aligned}
\end{equation*}
where $\alpha_{(k)}(z)=\alpha(z/\bar z)\upsilon(z)^{-k}$ for $z\in\bbA_E^\times$.
\item (\emph{Poisson's formula on the line.}) $\sum_{\xi\in E}\theta(L^+_\xi F)=\sum_{\xi\in E}\theta(L^-_\xi F)$, both sums absolutely convergent.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $y=\xi e_X$, $y\otimes e^\flat=\xi\xi_0$ and $\{y\otimes\lambda\}=[W\to e_X]$ (for $\xi\ne0$); in $\Hom(W,\cV^\sharp)$ the splitting $X$ gives the Witt splitting
$[W\to e_X]\oplus\Hom(W,\cV)\oplus[W\to f_X]$. By \ref{p6:gf:ct:Z1} at $v=0$, $\mathrm{ct}_A(y;F)=\theta(Z_{[W\to e_X]}(F[y]))$, and
$Z_{[W\to e_X]}\circ Z_A=Z_{\mathcal P^+}$ (\cref{p6:gf:ct:lem:stages} with $\mathcal P_1=P_A^{\cV^\sharp}=[f_A\to\cV^\sharp]$, $\mathcal P_2=[W\to e_X]$). (For $\xi=0$ the
term is not averaged over $[W\to e_X]$, and (a) does not hold; the term $y=0$ is treated separately.)

(b) $\varrho(t\zeta)\omega(1,n)=\omega(1,n)\varrho(t\,n^{-1}\zeta)$. As $n$ fixes $e_X$, $n^{-1}\xi_0=\xi_0$; and $n^{-1}f_X\in f_X+\cV+Ee_X$, so
$n^{-1}\eta_0=\eta_0+p$ with $p\in[f_A\to\cV]\oplus[f_A\to e_X]\subset\mathcal P^-$. All blocks $[f_A\to\cdot]$ are mutually orthogonal (\eqref{p6:gf:ct:eq:pair}), so
$\varrho(t\eta_0+tp)=\varrho(tp)\varrho(t\eta_0)$, and $Z_{\mathcal P^-}(\varrho(tp)\,\cdot)=Z_{\mathcal P^-}$ by \ref{p6:gf:ct:Z1}. The element $X\mapsto nX$ preserves
$\mathcal P^\pm$ (it adds multiples of $e_X$ to the values), acts on it unipotently ($\det=1$) and trivially on $\Hom(W,\cV)=\mathcal P^{\pm\perp}/\mathcal P^\pm$ ($n$ acts
trivially on $e_X^\perp/Ee_X\cong\cV$); \ref{p6:gf:ct:Z3} gives the claim.

(c) Write $m=(m_A(u,g),m_X(a,h))$, acting by $X\mapsto m_XXm_A^{-1}$. First, $\varrho(t\xi_0)\omega(m)=\omega(m)\varrho(t\,m_X^{-1}\xi_0m_A)$, and
$m_X^{-1}e_X=ae_X$, $c_e\circ m_A=u^{-1}c_e$, so $m_X^{-1}\xi_0m_A=au^{-1}\xi_0=x\xi_0$; likewise $m_X^{-1}f_X=\bar a^{-1}f_X$, $c_f\circ m_A=\bar uc_f$, so
$m_X^{-1}\eta_0m_A=\bar x^{-1}\eta_0$. Next, $m$ preserves the blocks; on $\mathcal P^+$ it acts on $[f_A\to\cV]$ by $X\mapsto\bar u^{-1}hX$, on $[f_A\to e_X]$ by
$a^{-1}\bar u^{-1}$, on $[f_A\to f_X]$ by $\bar a\bar u^{-1}$, on $[W\to e_X]$ by $X\mapsto a^{-1}Xg^{-1}$; so
$\det(m|_{\mathcal P^+})=a^{-(n+1)}\bar a\,\bar u^{-(r+2)}\det h/\det g$. On $\mathcal P^-$: $[e_A\to e_X]$ by $a^{-1}u$ in place of $[f_A\to f_X]$, so
$\det(m|_{\mathcal P^-})=a^{-(n+2)}u\,\bar u^{-(r+1)}\det h/\det g$. Since $\upsilon(\bar z)=\upsilon(z)^{-1}$ ($\upsilon$ is unitary and trivial on norms, being
$\epsilon_{E/E^+}$ on $\bbA_{E^+}^\times$, \xlab{p3:lem:upsilon}(a)) and $|\det h|=|\det g|=|\bar a/a|=1$, both cases give
$\upsilon(\det m|_{\mathcal P^\pm})^{-1}=\upsilon(a)^{n+2}\upsilon(u)^{-(r+2)}\upsilon(\det g)\upsilon(\det h)^{-1}$, and $|\det m|_{\mathcal P^+}|^{1/2}=|a|^{-n/2}|u|^{-(r+2)/2}$,
$|\det m|_{\mathcal P^-}|^{1/2}=|a|^{-(n+2)/2}|u|^{-r/2}$. On the middle, $m$ induces $(g,h)$. By \ref{p6:gf:ct:Z4}, and with the characters
$\alpha'(\det m_X)\alpha'(\det m_A)^{-1}=\alpha'(\bar a/a)\alpha'(u/\bar u)\alpha'(\det h)\alpha'(\det g)^{-1}$ of $\omega_{\alpha',\alpha'}$, where
$\alpha'=\alpha\upsilon$ on $U(1)(\bbA)$ and $\upsilon(z/\bar z)=\upsilon(z)^2$, the factors in $\det g,\det h$ combine to those of $\omega_{\alpha,\alpha}(g,h)$ and the
remaining scalar is
\[
\alpha(\bar a/a)\upsilon(a)^{-2}\cdot\alpha(u/\bar u)\upsilon(u)^{2}\cdot\upsilon(a)^{n+2}\upsilon(u)^{-(r+2)}\cdot|\det m|_{\mathcal P^\pm}|^{1/2}
=\alpha_{(n)}(a)^{-1}\alpha_{(r)}(u)\,|\det m|_{\mathcal P^\pm}|^{1/2}.
\]
This is the general formula. Now $\alpha_{(n)}(z)=\nu(z/\bar z)^{-1}\upsilon(z/\bar z)^{n/2}\upsilon(z)^{-n}=\tilde\nu(z)^{-1}$. If $u=1$ the scalar is
$\tilde\nu(a)|a|^{-n/2}$, resp.\ $\tilde\nu(a)|a|^{-(n+2)/2}$. If $r=n$, $\alpha_{(n)}(a)^{-1}\alpha_{(n)}(u)=\tilde\nu(a/u)$ and
$|a|^{-n/2}|u|^{-(n+2)/2}=|x|^{-n/2}|u|^{-(n+1)}$, $|a|^{-(n+2)/2}|u|^{-n/2}=|x|^{-(n+2)/2}|u|^{-(n+1)}$. (For $r\ne n$ and $u\ne1$ the factor
$\upsilon(u)^{n-r}|u|^{(r-n)/2}$ remains, which is not a function of $a/u$; this is why the proposition restricts $u$.)

(d) By \cref{p6:gf:ct:lem:stages}, $Z_{\mathcal P^+}=Z_{[f_A\to f_X]}\circ Z_{\mathcal Q}$ and $Z_{\mathcal P^-}=Z_{[e_A\to e_X]}\circ Z_{\mathcal Q}$ (zero terms in
$\mathcal W_{\mathcal Q}=\Hom(W,\cV)\oplus H$ along the two isotropic lines of $H$), and $Z_{\mathcal Q}\circ\varrho(t\xi_0)=\varrho_{\mathcal Q}(t\xi_0)\circ Z_{\mathcal Q}$, likewise for
$\eta_0$. So with $G=Z_{\mathcal Q}F$, $L^+_\xi F=Z_{E\eta_0}(\varrho_{\mathcal Q}(\xi\xi_0)G)$ and $L^-_\xi F=Z_{E\xi_0}(\varrho_{\mathcal Q}(\xi\eta_0)G)$. By \ref{p6:gf:ct:Z2} in
$\mathcal W_{\mathcal Q}$, once with $\mathcal P=E\eta_0$, $\mathcal P^\vee=E\xi_0$ and once with the roles exchanged, both sums equal $\theta_{\mathcal W_{\mathcal Q}}(G)$, absolutely.
\end{proof}

\subsubsection*{The datum and its local line terms}
From now on $f=v^\sharp\otimes\Phi^{\exstd}_{s^\sharp}\otimes\varphi^0$ with $v^\sharp$ rapidly decreasing and $s$ integral, and
$k_\nu$ denotes the Weil representation $\omega_{\alpha',\alpha'}$ of $(W',\cV^\sharp)$. Put $Q=\prod_{w\in S}Nw$ and, for a finite idele $t$,
\[
\lambda_\nu(t)=\mathbf 1\bigl[t\in\widehat\cO_E;\ t_w\in\cO_w^\times,\ t_{\bar w}\in\cO_{\bar w}^\times\ (w\in S)\bigr]\prod_{w\in S}\psi_w(t_w)^{-1}\psi_w(\overline{t_{\bar w}}),
\]
where $\psi_w$ is the tame part of $\nu$ at $w$ (a character of the residue field, $\chi=\prod_w\psi_w$) and $\overline{t_{\bar w}}\in\cO_w^\times$ is the conjugate.

\emph{Finite part of $K^\sharp$.} For $\kappa\in K_0(\cV^\sharp)$, $\omega_{\alpha',\alpha'}(1,\kappa)f=f$. Indeed, by Part~III, \xlab{p3:lem:weilformulas}(W3) (with
$A=S$, the tame parts of $\alpha'$ being those of $\nu^{-1}$, supported on $S$) the left side is $\alpha'(\det\kappa)\,v^\sharp\otimes\Phi^{\exstd}_{s^\sharp}(\bar\kappa^{-1}\,\cdot)\otimes\varphi^0$
with $\alpha'(\det\kappa)=\chi(\det\kappa)^{-1}$; and $\Phi^{\exstd}_{s^\sharp}(\bar\kappa^{-1}x)=\chi(\det\kappa)\Phi^{\exstd}_{s^\sharp}(x)$ by \cref{p6:ex:lem:partners}(c),(d). The
archimedean part $\kappa\in K^\sharp_\infty$ acts on $v^\sharp$ only; write $\Omega(\kappa)v^\sharp$ for the real datum representing $k_\nu(1,\kappa)=\alpha'(\det\kappa)\,\omega(1,\kappa)$ applied to $v^\sharp$ ($\kappa\in K^\sharp_\infty$).
By Part~III, \xlab{p3:gf:prop:weilop}(d), $\omega(\kappa)v=\Delta(\kappa)\int v(\kappa^{-1}y)\varrho(y)\mathrm{vac}\,dy$ with $|\Delta(\kappa)|=1$ ($\kappa$ acts on the frame coordinates
by a block-unitary matrix respecting the signs, so it preserves the vacuum coefficient), so $\Omega(\kappa)v^\sharp$ is
represented by $\zeta(\kappa)\,v^\sharp\circ\kappa^{-1}$ with $|\zeta(\kappa)|=1$ ($\zeta(\kappa)=\alpha'(\det\kappa)\Delta(\kappa)$); as $\kappa$ acts on the Fock coordinates by a unitary matrix,
$\exmom_N(\Omega(\kappa)v^\sharp)\le d^{N/2}\exmom_N(v^\sharp)$, $d$ the number of coordinates.

\subsubsection*{Zero terms along adapted splittings}
The zero term $Z_{\mathcal P}$ of \ref{p6:gf:ct:Z1} is characterised by a theta identity. For the computations below we need it in closed form at every place.
This is done once here, for every splitting whose frames are adapted; the same lemma serves the line terms, the determinant vectors
(\cref{p6:ex:rem:detvectors}) and the terms along several lines (\cref{p6:gf:ct:lem:pterms}).

\emph{Conventions at the infinite places.} In frame coordinates (\cref{p6:ex:ss:setting}, ``Real data'') $\mathcal W_\infty=\prod_\tau M_{I_T\times I_S}(\C)$ carries the
euclidean inner product $(x,y)=\sum\bar x_iy_i$ (at each $\tau$) and the sign operator $\eta$ (multiplication of the coordinate $(\tau,i,j)$ by $\varepsilon_T(i)\varepsilon_S(j)$), so
that the hermitian form is $h(x,y)=(x,\eta y)$. With $s_\tau=\Im\tau(\jmath)>0$, Part~III's datum is (\xlab{p3:gf:subsubsec:realisation}; \xlab{p3:gf:rem:torusweights} for the
explicit form) $\beta(y,x)=\prod_\tau\exp\bigl(2\pi is_\tau\Im h(x,y)_\tau\bigr)$ and $\mathrm{vac}(x)=\prod_\tau\exp(-\pi s_\tau|x_\tau|^2)$ at the infinite places. Put
$\Pi_\pm=\frac12(1\pm\eta)$ (the projections on the coordinates of sign $\pm$, the \emph{positive} and \emph{negative} Fock coordinates).

\begin{definition}[adapted Witt splittings]\label{p6:gf:ct:def:adaptedwitt}
A Witt splitting $\mathcal W=\mathcal P\oplus\mathcal W_0\oplus\mathcal P^\vee$ over $E$ of $\mathcal W=\Hom(S,T)$ is \emph{adapted} if: (i) at every $\tau\in\Phi$, in frame coordinates,
$\mathcal P^\vee_\tau=\eta\mathcal P_\tau$ and $\mathcal W_{0,\tau}$ is the euclidean orthogonal complement of $\mathcal P_\tau\oplus\mathcal P^\vee_\tau$; (ii) at every finite place the
lattice $L=M_{I_T\times I_S}(\widehat\cO)$ of frame coordinates is $L_{\mathcal P}\oplus L_0\oplus L_\vee$ with $L_{\mathcal P}=L\cap\mathcal P$, $L_0=L\cap\mathcal W_0$, $L_\vee=L\cap\mathcal P^\vee$;
(iii) $\mathcal W_0=\Hom(S_0,T_0)$ for spaces $S_0,T_0$, and the inclusion $\mathcal W_0\subset\mathcal W$ is, in frame coordinates, an isometry for the hermitian forms and the euclidean
forms at the infinite places, carries the lattice of frame coordinates of $\Hom(S_0,T_0)$ onto $L_0$ and its rational points onto $\mathcal W_0(E)$.
\end{definition}
By (i), $\eta$ preserves $\mathcal W_{0,\tau}$, the three summands are euclidean-orthogonal, $\Pi_\pm$ preserve $\mathcal W_0$, and $\mathrm{vac}(p+w+q)=\mathrm{vac}(p)\mathrm{vac}(w)\mathrm{vac}(q)$ at the
infinite places; at the finite places $\mathrm{vac}(p+w+q)=\mathrm{vac}(p+q)\mathrm{vac}(w)$ by (ii) and $h(p+q,w)=0$; so $\mathcal W$ is the orthogonal sum, in the sense of
\xlab{p3:gf:lem:sum}, of the datum $\mathcal H=\mathcal P\oplus\mathcal P^\vee$ and of $\mathcal W_0$, and by (iii) $\mathcal S(\mathcal W)=\mathcal S(\mathcal H)\hat\otimes\mathcal S(\mathcal W_0)$ with
$\mathcal S(\mathcal W_0)$ the model of $\Hom(S_0,T_0)$. Also $\beta(x,y)=1$ when $x,y\in\mathcal P$, when $x,y\in\mathcal P^\vee$, and when $x\in\mathcal W_0$, $y\in\mathcal H$.

\emph{Adapted frames give adapted splittings.} Let $S=\exH^{a}\oplus S_0$ and $T=\exH^{b}\oplus T_0$ be adapted splittings (\cref{p6:ex:ss:setting}): the matrices
$U_S=x_S^{-1}(\ell_S,k_S,\iota_Sx_{S_0})$ and $U_T$ have orthonormal columns at the infinite places and lie in $\exGL(\widehat\cO)$ at the finite places. In the coordinates
$Y=U_T^{-1}\hat XU_S$ ($\hat X$ the frame coordinates) the blocks $[a\to b]$ ($a$ a vector of the frame of $S$ or the block $S_0$, $b$ likewise for $T$) are coordinate blocks,
the euclidean form and the lattice are the standard ones, and the hermitian form is $\tr(G_SY^{\mathsf H}G_TY')$ with $G_S=U_S^{\mathsf H}\varepsilon_SU_S$ the Gram matrix of the
adapted frame (hyperbolic on the planes, $\varepsilon_{S_0}$ on $S_0$; $G_S^2=1$), likewise $G_T$. So $\eta$ becomes $Y\mapsto G_TYG_S$, which exchanges the block $[a\to b]$ with
$[a^*\to b^*]$ ($\ell^*=k$, $S_0^*=S_0$) and acts on $[S_0\to T_0]$ by the signs of $\Hom(S_0,T_0)$. Hence every Witt splitting whose isotropic part $\mathcal P$ is a sum of blocks,
with $\mathcal P^\vee$ the sum of the dual blocks and $\mathcal W_0=[S_0\to T_0]$, is adapted: (i), (ii) are read off, and (iii) holds because on $[S_0\to T_0]$ the coordinates are
the frame coordinates of $\Hom(S_0,T_0)$ (the columns $\iota x_{S_0}$ are the frame of $S_0$). This applies to $P^T_A$ ($T$ with its trivial splitting) and to
$\mathcal P^\pm$ of \cref{p6:gf:ct:def:lineterms}, with $\mathcal W_0=\Hom(W,T)$, resp.\ $\Hom(W,\cV)$, and to the splittings along several lines of \cref{p6:gf:ct:lem:pterms}.

\emph{Split places.} We use, besides \ref{p6:gf:ct:Z1}--\ref{p6:gf:ct:Z5}: (Z6) (Part~III, \xlab{p3:gf:lem:splitplace} and \xlab{p3:gf:lem:schrA}(c2), base item (B5), proved in Part~III; the Heisenberg
part is Part~IV's input (I4) of \xlab{IV:gf:evzero}'s section, proved there from \xlab{p3:gf:lem:schrA}(c2)) at a place $v=w\bar w$ split in $E$, the finite data are
$\Phi\otimes\phi'$ with $\Phi$ a locally constant compactly supported function of the component $X\in\mathcal W_w=M_{I_T\times I_S}(E_w)$ and $\phi'$ a datum at the other
finite places; the vacuum at $v$ is $\mathbf 1_{L_w}$; the scaled operator $\mathsf H(y)=\psi_f(\frac12c_\jmath\jmath\alpha\bar\alpha\langle y,y\rangle)\varrho(\alpha y)$ of a $y$ supported at $w$
translates $\Phi$ by $y$ (with a fixed sign), and of a $y$ supported at $\bar w$ multiplies it by $X\mapsto e_w(y,X)=\psi_0(\langle y^c,X\rangle)$ ((I4); $\psi_0$ of the $w$-component of $\langle y,X\rangle$, conjugate-linear in $y$), a character in each variable, with
$e_w(\lambda y,X)=e_w(y,\bar\lambda X)$ for $\lambda\in E_{\bar w}$ ($\bar\lambda\in E_w$ the conjugate), and with $\{y:e_w(y,\cdot)=1\text{ on }\varpi^kL_w\}=\bar\varpi^{-k}L_{\bar w}$;
operators at different places act on different tensor factors. For an isotropic $y$ the phase in $\mathsf H(y)$ is $1$, so $\mathsf H(y)=\varrho(\alpha y)$.

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace zero terms along an adapted splitting]\label{p6:gf:ct:lem:zeroterm}
Let $\mathcal W=\mathcal P\oplus\mathcal W_0\oplus\mathcal P^\vee$ be an adapted Witt splitting of $\mathcal W=\Hom(S,T)$, $A$ a finite set of places $w$ of $E$ over places of $E^+$
split in $E$, no two conjugate, and $G_\infty(q)=\prod_\tau\exp(-2\pi s_\tau|q_\tau|^2)$ for $q\in\mathcal P^\vee_\infty$. For a real datum $v$ of $\mathcal W$ put
\[
(Z_\infty v)(w)=\int_{\mathcal P_\infty\times\mathcal P^\vee_\infty}v(p+w+q)\,\beta(p,q)^{-1}\,G_\infty(q)\,dp\,dq\qquad(w\in\mathcal W_{0,\infty}),
\]
a real datum of $\mathcal W_0$ ($dp,dq$ Lebesgue measures, fixed once), and for $\Phi$ a locally constant compactly supported function on $\mathcal W_A=\prod_{w\in A}\mathcal W_w$ put
$(Z_A\Phi)(X_0)=\int_{\mathcal P_A}\Phi(p+X_0)\,dp$ ($X_0\in\mathcal W_{0,A}$; the $\mathcal P^\vee_A$-component is $0$; Haar measure with $\mathrm{vol}(L\cap\mathcal P_A)=1$). There
is $c_{\mathcal P}\ne0$, depending only on the splitting (and the choices of $\theta$, $Z_{\mathcal P}$), such that for every real datum $v$, every $\Phi$ and every finite
$q\in\mathcal P^\vee(\bbA_f)$ with components $0$ at the places $w$ and $\bar w$, $w\in A$:
\begin{enumerate}[label=(\alph*)]
\item $Z_{\mathcal P}\bigl(v\otimes\Phi\otimes\varrho(\alpha q)\phi^0\bigr)=c_{\mathcal P}\,\mathbf 1[q\in L_\vee]\;(Z_\infty v)\otimes(Z_A\Phi)\otimes\phi^0_0$,
 where $\phi^0$, $\phi^0_0$ are the vacua at the finite places outside $A$ (in particular $Z_\infty v$ is integrable, and $\int|Z_\infty v|(1+\|w\|)^N\le
 \int|v|(1+\|z\|)^N$ up to a constant);
\item if $v=F$ is itself a function of the model $\mathcal S(\mathcal W_\infty)$ (a coefficient function), the vector represented by $Z_\infty F$ has the coefficient
 function $w\mapsto\kappa_\infty\int_{\mathcal P_\infty}F(p+w)\,dp$, with $\kappa_\infty>0$ depending only on the dimensions and the $s_\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $T=Z_{\mathcal P}$, and $\overline{\mathcal S(\mathcal W_0)}$ for the Hilbert completion of $\mathcal S(\mathcal W_0)$ for $\langle\,,\rangle$ (Part~III,
\xlab{p3:gf:lem:model}(b); $\mathcal S(\mathcal W_0)\to\overline{\mathcal S(\mathcal W_0)}$ is injective, the form being positive definite). By \ref{p6:gf:ct:Z1} and
\cref{p6:gf:ct:lem:stages} (first step), $T$ is linear, $T\circ\varrho(p)=T$ ($p\in\mathcal P(\bbA_E)$) and $T\circ\varrho(w)=\varrho_0(w)\circ T$ ($w\in\mathcal W_0(\bbA_E)$).
And $T$ is bounded from $(\mathcal S(\mathcal W),\|\cdot\|)$ to $\overline{\mathcal S(\mathcal W_0)}$: by \ref{p6:gf:ct:Z2} (the term $\xi=0$), $|\theta_0(\varrho_0(v)TF)|\le M\|F\|$
for all $v\in\mathcal W_0(\bbA_E)$, and $\langle TF,TF\rangle$ is the mean of $v\mapsto|\theta_0(\varrho_0(v)TF)|^2$ (Part~III, \xlab{p3:gf:prop:theta}(c)), so
$\langle TF,TF\rangle\le M^2\|F\|^2$. (No bound for the model norm of $TF$ is used.) The $\varrho_0(w)$ preserve $\langle\,,\rangle$ and extend to unitary operators of
the completion, jointly continuous in $w$ and the vector (\xlab{p3:gf:lem:model}(b),(d), $\langle v,v\rangle\le\|v\|^2$, and density). All vector-valued integrals
below that involve $T$ are Bochner integrals in $\overline{\mathcal S(\mathcal W_0)}$, and \xlab{p3:gf:lem:schur}(a) applies to $T$ with this target; an identity between
elements of $\mathcal S(\mathcal W_0)$ proved there holds in $\mathcal S(\mathcal W_0)$, by injectivity. For $y=p+w+q$ ($p\in\mathcal P$, $w\in\mathcal W_0$, $q\in\mathcal P^\vee$, adelic) we have
$\varrho(y)=\varrho(w)\varrho(p+q)=\beta(p,q)^{-1}\varrho(w)\varrho(p)\varrho(q)$, and $\varrho(w)$, $\varrho(p)$ commute; hence
\begin{equation}\label{p6:gf:ct:eq:Tred}
T(\varrho(y)F)=\beta(p,q)^{-1}\,\varrho_0(w)\,T(\varrho(q)F)\qquad(F\in\mathcal S(\mathcal W)).
\end{equation}

\emph{Step 1 (infinite places).} Fix a finite datum $F_f$ and put $\tau(q)=T(\varrho(q)(\mathrm{vac}_\infty\otimes F_f))$ for $q\in\mathcal P^\vee_\infty$. By \xlab{p3:gf:lem:schur}(a) for the
factor at $\infty$ (\xlab{p3:gf:lem:sum}), $\varrho(q_0)\mathrm{vac}_\infty=\int_{\mathcal W_\infty}(\varrho(q_0)\mathrm{vac}_\infty)(y)\,\varrho(y)\mathrm{vac}_\infty\,dy$ with
$(\varrho(q_0)\mathrm{vac}_\infty)(y)=\beta(q_0,y)\mathrm{vac}(y-q_0)$. Apply $T$ and \eqref{p6:gf:ct:eq:Tred}; with $\beta(q_0,y)=\beta(q_0,p)$, $\beta(p,q)^{-1}=\beta(q,p)$ and
$\mathrm{vac}(y-q_0)=\mathrm{vac}(p)\mathrm{vac}(q-q_0)\mathrm{vac}(w)$, we have
\begin{equation*}
\tau(q_0)=\int_{\mathcal P^\vee_\infty}k(q_0,q)\,\Pi_0\tau(q)\,dq,
\end{equation*}
with
\[
k(q_0,q)=\mathrm{vac}(q-q_0)\int_{\mathcal P_\infty}\beta(q_0+q,p)\mathrm{vac}(p)\,dp,\qquad
\Pi_0=\int_{\mathcal W_{0,\infty}}\mathrm{vac}(w)\varrho_0(w)\,dw .
\]
For $u\in\mathcal P^\vee_\tau$ write $u=\eta u'$ with $u'\in\mathcal P_\tau$, $|u'|=|u|$; then $\Im h(p,u)=\Im(p,u')$ is a real linear form of norm $|u|$ on $\mathcal P_\tau$, and the
Fourier transform of a Gaussian gives $\int_{\mathcal P_\tau}e^{2\pi is_\tau\Im(p,u')}e^{-\pi s_\tau|p|^2}dp=s_\tau^{-m_\tau}e^{-\pi s_\tau|u|^2}$ ($m_\tau=\dim_\C\mathcal P_\tau$). As
$|q-q_0|^2+|q+q_0|^2=2|q|^2+2|q_0|^2$, $k(q_0,q)=\kappa_1G_\infty(q_0)G_\infty(q)$ with $\kappa_1=\prod_\tau s_\tau^{-m_\tau}$. So $\tau(q_0)=G_\infty(q_0)\tau_*$ with $\tau_*=\kappa_1\int G_\infty(q)\Pi_0\tau(q)dq=\tau(0)$.
By \xlab{p3:gf:lem:schur}(b) on the factor at $\infty$, $\Pi_0(u_\infty\otimes u_f)=u_\infty(0)\mathrm{vac}_{0,\infty}\otimes u_f$, so $\tau(0)=\mathrm{vac}_{0,\infty}\otimes T_f(F_f)$ for a
linear map $T_f$ from finite data of $\mathcal W$ to finite data of $\mathcal W_0$. With \eqref{p6:gf:ct:eq:Tred} and \xlab{p3:gf:lem:schur}(a),
\[
T(v\otimes F_f)=\int v(y)\,T(\varrho(y)(\mathrm{vac}_\infty\otimes F_f))\,dy=\Bigl(\int(Z_\infty v)(w)\,\varrho_0(w)\mathrm{vac}_{0,\infty}\,dw\Bigr)\otimes T_f(F_f),
\]
i.e.\ $T(v\otimes F_f)=(Z_\infty v)\otimes T_f(F_f)$ (Fubini; $|Z_\infty v(w)|\le\int\!\!\int|v(p+w+q)|dp\,dq$, and $\|w\|\le C\|p+w+q\|$ by orthogonality, which gives the
moment bound). Taking $v=\mathrm{vac}_\infty$, for which $Z_\infty\mathrm{vac}_\infty=\kappa_2\mathrm{vac}_{0,\infty}$ with $\kappa_2=\int G_\infty(q)\mathrm{vac}(q)\int\beta(q,p)\mathrm{vac}(p)\,dp\,dq>0$, the properties of
$T$ give $T_f\circ\varrho(p)=T_f$ and $T_f\circ\varrho(w)=\varrho_0(w)\circ T_f$ for finite $p\in\mathcal P$, $w\in\mathcal W_0$.

\emph{Step 2 (finite places outside $A\cup\bar A$).} Let $\Phi$ be a datum at $A$ and $\sigma(q)=T_f(\Phi\otimes\varrho(\alpha q)\phi^0)$ for $q$ as in the statement. For $l\in L_{\mathcal P}$ with
components $0$ at the places $w$, $\bar w$ ($w\in A$), $\mathsf H(l)=\varrho(\alpha l)$ fixes $\Phi\otimes\phi^0$ (Part~III, \xlab{p3:lem:heisenberg}(H2), on the factor outside $A\cup\bar A$; (Z6)), and
$\varrho(\alpha q)\varrho(\alpha l)=\beta(\alpha q,\alpha l)^2\varrho(\alpha l)\varrho(\alpha q)$; as $T_f\circ\varrho(\alpha l)=T_f$, $\sigma(q)=\beta(\alpha q,\alpha l)^2\sigma(q)$, and
$\beta(\alpha q,\alpha l)^2=\psi_f(\jmath\alpha\bar\alpha\langle l,q\rangle)$ (Part~IV, (I1) of \xlab{IV:gf:evzero}'s section). If $\sigma(q)\ne0$, then $\psi_f(\jmath\alpha\bar\alpha\langle l,q\rangle)=1$ for all
such $l$; the values $\langle l,q\rangle$ form an $\widehat\cO$-module, so they are integral by the self-duality of \xlab{p3:def:weildata}(b) (Part~IV, (I2)), and
$q\in L_\vee$ because $L_{\mathcal P}$ and $L_\vee$ are in perfect duality ((ii) and the self-duality of $L$). For $l'\in L_\vee$ (components $0$ at the places $w$, $\bar w$, $w\in A$),
$\varrho(\alpha q+\alpha l')=\varrho(\alpha q)\varrho(\alpha l')$ ($\mathcal P^\vee$ is isotropic) and $\varrho(\alpha l')$ fixes $\Phi\otimes\phi^0$; so $\sigma(q)=\mathbf 1[q\in L_\vee]\sigma(0)$.

\emph{Step 3 (the places of $A$).} Take $w\in A$ (one at a time) and let $R(\Phi)=T_f(\Phi\otimes\phi')$ for a fixed $\phi'$. By (ii) at $w$, $\Phi$ is a finite sum of products
$\varphi_{\mathcal P}(X_{\mathcal P})\varphi_0(X_0)\varphi_\vee(X_\vee)$ of locally constant compactly supported functions of the three components. Translations by $\mathcal P_w$ act on
$\varphi_{\mathcal P}$ alone, and $R$ is invariant under them; a linear map on $\mathcal S(\mathcal P_w)$ invariant under translations is a multiple of the Haar integral (it is
determined by its values $d(\Lambda)$ on $\mathbf 1_{x+\Lambda}$, which do not depend on $x$, and $\mathbf 1_\Lambda=\sum_{\Lambda/\Lambda'}\mathbf 1_{x+\Lambda'}$ gives
$d(\Lambda)=[\Lambda:\Lambda']d(\Lambda')$). The operators of $\mathcal P_{\bar w}$ multiply by the characters $e_w(y,\cdot)$, which depend only on $X_\vee$ (the pairing of
$\mathcal P_{\bar w}$ with $\mathcal W_w$ factors through $\mathcal P^\vee_w$), and by the duality in (Z6) they include, for every lattice $\Lambda\subset\mathcal P^\vee_w$ and $x\notin\Lambda$,
a character trivial on $\Lambda$ and $\ne1$ at $x$; so a linear map on $\mathcal S(\mathcal P^\vee_w)$ invariant under them kills $\mathbf 1_{x+\Lambda}$ for $x\notin\Lambda$ and takes the
same value on all $\mathbf 1_\Lambda$: it is a multiple of $\varphi_\vee\mapsto\varphi_\vee(0)$. Hence $R(\Phi)=R_0(Z_w\Phi)$ with
$R_0(\varphi_0)=R(\mathbf 1_{L_{\mathcal P}}\otimes\varphi_0\otimes\mathbf 1_{L_\vee})$. $R_0$ commutes with the Heisenberg operators of $\mathcal W_{0,v}$ (they act on $\varphi_0$ alone),
and $\mathcal S(\mathcal W_{0,w})$ is spanned by the vectors $\varrho_0(y)\mathbf 1_{L_{0,w}}$, $y\in\mathcal W_{0,v}$ (finite Fourier inversion, as in Part~IV,
\xlab{IV:gf:evlevel}(a)). So $R$ is determined by $R(\mathbf 1_{L_w}\otimes\phi')$.

\emph{Assembly.} Applying Step~3 at each $w\in A$ and Step~2, $T_f(\Phi\otimes\varrho(\alpha q)\phi^0)=\mathbf 1[q\in L_\vee]\,\mathcal R(Z_A\Phi)$ with $\mathcal R$ linear, commuting with the
Heisenberg operators of $\mathcal W_{0,A}$, and $\mathcal R(\mathbf 1_{L_{0,A}})=T_f(\phi^0_f)$, the image of the full finite vacuum. For $l\in L_0$ (all finite places),
$\mathsf H_0(l)T_f(\phi^0_f)=T_f(\mathsf H(l)\phi^0_f)=T_f(\phi^0_f)$ by (H2) and (iii); by the uniqueness of the vacuum (Part~III, \xlab{p3:gf:lem:weilfix}, for $\Hom(S_0,T_0)$
in frame coordinates; Part~IV, (I3)) $T_f(\phi^0_f)=c_f\phi^0_{0,f}$. By the spanning property, $\mathcal R(\varphi_0)=c_f\,\varphi_0\otimes\phi^0_0$. This is (a) with
$c_{\mathcal P}$ a positive multiple of $c_f$ (the factor is the ratio of $d\mu_{\mathcal W}$ to $dp\,d\mu_{\mathcal W_0}\,dq$, which enters when $dy$ is split in Step~1). If $c_f=0$, then by Step~1 and \eqref{p6:gf:ct:eq:Tred} $T$ vanishes on all $\varrho(y)(\mathrm{vac}_\infty\otimes\phi^0_f)$, whose span is dense in $\mathcal S(\mathcal W)$ (\xlab{p3:gf:lem:schur}(a)); as $T$ is bounded into
$\overline{\mathcal S(\mathcal W_0)}$, into which $\mathcal S(\mathcal W_0)$ embeds injectively, $T=0$; then
$\theta=0$ by \ref{p6:gf:ct:Z2}, which is false. So $c_{\mathcal P}\ne0$.

(b) The coefficient of $Z_\infty F$ at $w_0$ is $\int(Z_\infty F)(w)\langle\varrho_0(w_0)\mathrm{vac}_0,\varrho_0(w)\mathrm{vac}_0\rangle dw=\int F(p+w+q)\beta(p,q)^{-1}G_\infty(q)\beta(w,w_0)\mathrm{vac}(w_0-w)\,dy$
(\xlab{p3:gf:lem:model}(d),(e)). On the other hand, by the reproducing identity of Part~III, \xlab{p3:gf:def:model}, for $F$, $\int_{\mathcal P_\infty}F(p_0+w_0)dp_0=\int F(y)\int_{\mathcal P_\infty}\beta(y,p_0+w_0)\mathrm{vac}(p_0+w_0-y)\,dp_0\,dy$,
and for $y=p+w+q$: $\beta(y,p_0+w_0)=\beta(q,p_0)\beta(w,w_0)$, $\mathrm{vac}(p_0+w_0-y)=\mathrm{vac}(p_0-p)\mathrm{vac}(q)\mathrm{vac}(w_0-w)$ and
$\int\beta(q,p_0)\mathrm{vac}(p_0-p)dp_0=\beta(q,p)\kappa_1e^{-\pi s|q|^2}$, so the inner integral is $\kappa_1\beta(p,q)^{-1}G_\infty(q)\beta(w,w_0)\mathrm{vac}(w_0-w)$. Hence (b) with
$\kappa_\infty$ a positive multiple of $\kappa_1^{-1}$ (the same ratio of measures).
\end{proof}

\subsubsection*{The local line terms}
For the splittings $\mathcal P^\pm$ of $\Hom(W',\cV^\sharp)$ (\cref{p6:gf:ct:def:lineterms}), with $\mathcal W_0=\Hom(W,\cV)$, $\zeta^+=\xi_0$, $\zeta^-=\eta_0$ (both in $\mathcal P^{\pm\vee}$, of
euclidean norm $1$ in frame coordinates), and $t\in(\C^\times)^\Phi$, define the \emph{archimedean line terms}
\[
\bigl(L^\pm_{\infty,t}v\bigr)(w)=\int_{\mathcal P^\pm_\infty\times\mathcal P^{\pm\vee}_\infty}\beta(t\zeta^\pm,y)\,v(y-t\zeta^\pm)\,\beta(p,q)^{-1}G_\infty(q)\,dp\,dq,\qquad y=p+w+q,
\]
i.e.\ $L^\pm_{\infty,t}=Z_\infty\circ\varrho_\infty(t\zeta^\pm)$, where $\varrho_\infty(a)$ acts on real data by $v\mapsto\beta(a,\cdot)v(\cdot-a)$ (since
$\varrho(a)\int v(y)\varrho(y)\mathrm{vac}\,dy=\int v(y)\beta(a,y)\varrho(a+y)\mathrm{vac}\,dy$). Put $\kappa_0=\alpha$ (the Weil idele, infinite components $1$), $\pi_\pm(z)=-(\zeta^\pm,z)$
(the coefficient of $z$ along $\zeta^\pm$, with a sign), and, for $w\in S$, let $\varpi_{\bar w}$ be a uniformiser at $\bar w$ and
\[
g^\pm_w=\int_{\cO_w}\chi_w^{-1}(x)\,e_w\bigl(\varpi_{\bar w}^{-1}\zeta^\pm,\,x\,\zeta^\mp\bigr)\,dx\qquad(\mathrm{vol}(\cO_w)=1),
\]
where $\chi_w=\psi_w$ is the tame part of $\nu$ at $w$ (\cref{p6:ex:def:tame}) and $\zeta^\mp$ stands for the $w$-component of the rational vector $\zeta^\mp$ (a unit vector of the block
dual to $\zeta^\pm$).

\begin{lemma}[\NumberTag{ALG}\enspace local line terms]\label{p6:gf:ct:lem:LT}
For $f=v^\sharp\otimes\Phi^{\exstd}_{s^\sharp}\otimes\varphi^0$ as above:
\begin{enumerate}[label=(LT\arabic*)]
\setcounter{enumi}{-1}
\item $Z_A(f)=0$, $L^+_0(f)=0$ and $L^-_0(f)=0$.
\item Let $c_\nu$ be the finite idele with components $\varpi_{\bar w}$ at $\bar w$ ($w\in S$) and $1$ elsewhere, so $|c_\nu|=Q^{-1}$. There are $l_\pm\in\C^\times$, depending only on
 $W',\cV^\sharp,A,X$, and $\gamma^S_\nu$ with $|\gamma^S_\nu|^2=Q^{-1}$, such that for all $v^\sharp$, $s$ and all ideles $t=(t_\infty,t_f)$
 \[
 L^\pm_{t\kappa_0}(f)=l_\pm\,\gamma^S_\nu\,\lambda_\nu(t_fc_\nu)\;L^\pm_{\infty,t_\infty}(v^\sharp)\otimes\Phi^{\exstd}_s\otimes\varphi^0 .
 \]
\item With $c=2\pi\min_\tau s_\tau$: for every $N$ there is $C_N$ with $\exmom_N(L^\pm_{\infty,t}v)\le C_N\int|v(z)|(1+\|z\|)^N\exp\bigl(-c\sum_\tau|\pi_\pm(z)_\tau-t_\tau|^2\bigr)dz$
 for all $t$ and all integrable $v$; $\pi_\pm$ is $\C$-linear and non-zero; and $t\mapsto L^\pm_{\infty,t}v$ is continuous for $\exmom_N$ when $\exmom_N(v)<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
All three splittings are adapted (paragraph after \cref{p6:gf:ct:def:adaptedwitt}). At $w\in S$ we use the coordinates $Y$ of that paragraph (columns $e_A,f_A$ and the frame of
$W$; rows $e_X,f_X$ and the frame of $\cV$); since $U_{W'},U_{\cV^\sharp}\in\exGL(\cO_w)$, the change of coordinates multiplies $\Phi^{\exstd}_{s^\sharp}$ by $\chi_w(\det U_{\cV^\sharp,w})
\chi_w^{-1}(\det U_{W',w})$, of modulus one and independent of $v^\sharp$, $s$, $t$, and in these coordinates $s^\sharp=(0\ 0\ s)$ (\cref{p6:ex:ss:CT}). For $X\in M(\cO_w)$ write
$X_{ba}$ for its block $[a\to b]$; the square matrix of \cref{p6:ex:def:std} is
\[
M(X)=\begin{pmatrix}0&0&s\\X_{ee}&X_{ef}&X_{eW}\\X_{fe}&X_{ff}&X_{fW}\\X_{\cV e}&X_{\cV f}&X_{\cV W}\end{pmatrix}\qquad(\text{columns }e_A,f_A,W;\ \text{rows }s,e_X,f_X,\cV).
\]

(LT0) Each of $Z_A$, $L^+_0=Z_{\mathcal P^+}$, $L^-_0=Z_{\mathcal P^-}$ is, by \cref{p6:gf:ct:lem:zeroterm}(a), a multiple of $Z_\infty v^\sharp\otimes Z_S\Phi^{\exstd}_{s^\sharp}\otimes\phi^0_0$ with
$Z_S$ the integral over the $\mathcal P_w$-blocks at the zero of the $\mathcal P^\vee_w$-blocks. For $P^{\cV^\sharp}_A=[f_A\to\cV^\sharp]$ the dual blocks form the column $e_A$; for $\mathcal P^+$
they are $X_{ee},X_{fe},X_{\cV e},X_{fW}$, which contain the column $e_A$; for $\mathcal P^-$ they are $X_{ff},X_{fe},X_{\cV e},X_{fW}$, which contain the row $f_X$. In each case
$M(X)$ has a zero column or a zero row on the domain of integration, $\chi^{-1}(\det M)=0$, and the zero term vanishes.

(LT1) Write $\varrho(t\kappa_0\zeta^\pm)=\varrho_\infty(t_\infty\zeta^\pm)\otimes\bigotimes_u\mathsf H(t_u\zeta^\pm)$ over the finite places $u$ ($\zeta^\pm$ is isotropic, so the
operators at different places commute without phase, and $\mathsf H=\varrho(\alpha\,\cdot)$ on isotropic vectors). At $u\notin S\cup\bar S$, \cref{p6:gf:ct:lem:zeroterm}(a) gives the
factor $\mathbf 1[t_u\in\cO_u]$ ($\zeta^\pm$ is a basis vector of $L_\vee$, by adaptedness). At $v=w\bar w$, $w\in S$, take the sign $+$: $\mathsf H(t_w\xi_0)$ translates the
block $X_{ee}$ by $\pm t_w$ and $\mathsf H(t_{\bar w}\xi_0)$ multiplies by $e_w(t_{\bar w}\xi_0,X)$, which depends only on the block $X_{ff}$ (dual to $[e_A\to e_X]$). On the
domain of $Z_w$ for $\mathcal P^+$ ($X_{fe}=X_{\cV e}=X_{fW}=0$, $X_{ee}=\mp t_w$) expanding $\det M$ along the column $e_A$ and then the row $f_X$ gives
$\det M=\epsilon_0\,t_w\,X_{ff}\det\binom{s}{X_{\cV W}}$ with a sign $\epsilon_0=\pm1$ depending only on $r',r$ (the positions of the column $e_A$ and the row $f_X$ in the ordering of rows and columns). The integrand is $0$ unless all entries are integral; the
blocks $X_{\cV f},X_{ef},X_{eW}$ then contribute volume $1$, and
\[
Z_w\bigl(\mathsf H(t_w\xi_0)\mathsf H(t_{\bar w}\xi_0)\Phi^{\exstd}_{s^\sharp}\bigr)(X_{\cV W})=u_w\,\chi_w^{-1}(\epsilon_0t_w)\,\mathbf 1[t_w\in\cO_w^\times]\;
\Bigl(\int_{\cO_w}\chi_w^{-1}(x)e_w(t_{\bar w}\xi_0,x\eta_0)\,dx\Bigr)\;\Phi^{\exstd}_s(X_{\cV W}),
\]
$u_w$ the coordinate phase. The integral vanishes unless $t_{\bar w}\in\varpi_{\bar w}^{-1}\cO_{\bar w}^\times$: if $t_{\bar w}\in\cO_{\bar w}$ the character $x\mapsto e_w(t_{\bar w}\xi_0,x\eta_0)$
is trivial on $\cO_w$ ((Z6)) and $\int\chi_w^{-1}=0$ ($\chi_w\ne1$); if $t_{\bar w}\notin\varpi^{-1}_{\bar w}\cO_{\bar w}$ it is non-trivial on $\varpi_w\cO_w$, while $\chi^{-1}_w$ is
constant on the cosets of $\varpi_w\cO_w$ ($\chi_w$ is tame), and the integral over each coset is $0$. For $t_{\bar w}=\varpi^{-1}_{\bar w}u'$, $u'\in\cO_{\bar w}^\times$, (Z6) gives
$e_w(t_{\bar w}\xi_0,x\eta_0)=e_w(\varpi^{-1}_{\bar w}\xi_0,\bar u'x\eta_0)$ and the substitution $x\mapsto\bar u'^{-1}x$ gives the value $\chi_w(\bar u')\,g^+_w$. Here $g^+_w$ is a Gauss
sum of the non-trivial character $\chi_w$ of the residue field against a non-trivial additive character: $|g^+_w|=Nw^{-1}\cdot Nw^{1/2}=Nw^{-1/2}$ (a Gauss sum of a non-trivial multiplicative against a
non-trivial additive character of $\mathbb F_w$ has modulus $Nw^{1/2}$). Now $u'=(t_fc_\nu)_{\bar w}$, $t_w=(t_fc_\nu)_w$, and $\chi_w^{-1}(t_w)\chi_w(\overline{u'})$ on the support is the factor of $\lambda_\nu(t_fc_\nu)$ at $w$. With
the archimedean factor from \cref{p6:gf:ct:lem:zeroterm}(a), this is (LT1) with
\[
\gamma^S_\nu=\prod_{w\in S}u_w\,\chi^{-1}_w(\epsilon_0)\,g^+_w,\qquad l_+=c_{\mathcal P^+},
\]
and $|\gamma^S_\nu|^2=\prod_{w\in S}Nw^{-1}=Q^{-1}$; the indicator of $\lambda_\nu(t_fc_\nu)$ collects the conditions at all finite places. The sign $-$ is the same computation with
the roles of $(e_A,e_X)$ and $(f_A,f_X)$ exchanged: $X_{ff}=\mp t_w$, the character depends on $X_{ee}$, the expansion is along the row $f_X$ and then the column $e_A$, with the same
sign $\epsilon_0$ (the two non-zero entries of the column $e_A$ and the row $f_X$ sit at the positions $(e_X,e_A)$, $(f_X,f_A)$ in both cases), $g^-_w$ in place of $g^+_w$
and $l_-=c_{\mathcal P^-}$; and $g^-_w=g^+_w$: by (I4), $e_w(y,X)$ is $\psi_0$ of the $w$-component of $\langle y,X\rangle$, and
$\langle\xi_0,\eta_0\rangle=\langle\eta_0,\xi_0\rangle=1$. $l_\pm$ and $\epsilon_0$ do not depend on $\nu$; $u_w$, $\chi_w$, $g^\pm_w$ do, and enter only
$\gamma^S_\nu$.

(LT2) By (a) of \cref{p6:gf:ct:lem:zeroterm}, applied to $\varrho_\infty(t\zeta^\pm)v$, and the substitution $z=y-t\zeta^\pm$, $|L^\pm_{\infty,t}v(w)|$ is at most the integral
of $|v(z)|G_\infty(q_z+t\zeta^\pm)$ over the $z$ with $\mathcal W_0$-component $w$, $q_z$ the $\mathcal P^{\pm\vee}$-component of $z$. Since $\zeta^\pm$ is a unit vector of $\mathcal P^{\pm\vee}$,
$|q_z+t\zeta^\pm|^2\ge|(\zeta^\pm,z)+t|^2=|\pi_\pm(z)-t|^2$ at each $\tau$, and $\|w\|\le C\|z\|$ ($w$ is the orthogonal projection of $z$; $\zeta^\pm\perp\mathcal W_0$). This gives the
bound with $c=2\pi\min_\tau s_\tau$. Continuity: in the variables $(z,p,q)$ the integrand of $\int(1+\|w\|)^N|L^\pm_{\infty,t}v-L^\pm_{\infty,t_0}v|\,dw$ tends to $0$ pointwise as
$t\to t_0$ and is dominated by $2C|v(z)|(1+\|z\|)^N$; dominated convergence.
\end{proof}
 
For $g\in U(W)(\bbA)$ fixed, $h\in U(\cV)(\bbA)$, $\kappa\in K^\sharp$ and $t\in\bbA_E$ put
\[
\begin{aligned}
\ell^\pm(t;h,\kappa) &=\theta\bigl(\omega_{\alpha,\alpha}(g,h)\,L^\pm_t(k_\nu(1,\kappa)f)\bigr),\\
k^\pm(t_\infty;h,\kappa) &=\theta\bigl(\omega_{\alpha,\alpha}(g,h)\,(L^\pm_{\infty,t_\infty}(\Omega(\kappa_\infty)v^\sharp)\otimes\Phi^{\exstd}_s\otimes\varphi^0)\bigr).
\end{aligned}
\]
Since $k_\nu(1,\kappa)f=\Omega(\kappa_\infty)v^\sharp\otimes\Phi^{\exstd}_{s^\sharp}\otimes\varphi^0$ is a datum of the same kind, (LT0) gives $\ell^\pm(0;h,\kappa)=0$ and (LT1) gives
$\ell^\pm(t\kappa_0;h,\kappa)=l_\pm\gamma^S_\nu\lambda_\nu(t_fc_\nu)k^\pm(t_\infty;h,\kappa)$ for ideles $t$.

\begin{lemma}[\AnalysisTag{ANA}\enspace cone integrals]\label{p6:gf:ct:lem:cone}
Assume (LT2). For $x>0$ and $\pm$ let
\[
\mathrm{Cone}^\pm_x(v^\sharp)=\int_{K^\sharp_\infty}\int_{(\C^\times)^\Phi}\tilde\nu_\infty(t)\,|t|^x\,L^\pm_{\infty,t}(\Omega(\kappa)v^\sharp)\,d^\times t\,d\kappa,\quad
\tilde\nu_\infty(t)=\prod_{\tau\in\Phi}\Bigl(\frac{t_\tau}{|t_\tau|}\Bigr)^{2\mu(\tau)},\ |t|=\prod_\tau|t_\tau|^2
\]
($d^\times t=\prod_\tau dt_\tau/|t_\tau|^2$, $d\kappa$ the probability measure); for $x=z\ge1$ this is the cone integral of \cref{p6:ex:def:cone}. Then:
\begin{enumerate}[label=(\roman*)]
\item the integral converges absolutely for every moment norm, and $\exmom_N(\mathrm{Cone}^\pm_x(v^\sharp))\le C\,\exmom_{N'}(v^\sharp)$ with $N'=N+\lceil2x\rceil|\Phi|$; so
 $\mathrm{Cone}^\pm_x(v^\sharp)$ is defined and rapidly decreasing;
\item it holds that
\[
\begin{aligned}
&\int_{K^\sharp}\int_{[U(\cV)]}\int_{(\C^\times)^\Phi}|t|^x|k^\pm(t;h,\kappa)|\,d^\times t\,dh\,d\kappa<\infty,\\
&\int_{K^\sharp}\int_{[U(\cV)]}\int\tilde\nu_\infty(t)|t|^xk^\pm(t;h,\kappa)\,d^\times t\,dh\,d\kappa=\Theta^{\exlg}_\nu(\mathrm{Cone}^\pm_x(v^\sharp),\Phi^{\exstd}_s)(g);
\end{aligned}
\]

\item $x\mapsto\Theta^{\exlg}_\nu(\mathrm{Cone}^\pm_x(v^\sharp),\Phi^{\exstd}_s)(g)$ is continuous on $(0,\infty)$.
\end{enumerate}
Here $\tilde\nu_\infty$ is the archimedean component of $\tilde\nu$: by \xlab{p3:def:u1char}, $\nu(z)=\prod_\tau z_\tau^{\mu(\tau)}$ on $U(1)(E^+\otimes\R)$, so
$\tilde\nu(t)=\nu(t/\bar t)=\prod_\tau(t_\tau/|t_\tau|)^{2\mu(\tau)}$.
\end{lemma}

\begin{proof}
(i) For one $\tau$ and $p\in\C$: $\int_{\C^\times}|t|^{2x}e^{-c|p-t|^2}\frac{dt}{|t|^2}\le\int_{|t|\le1}|t|^{2x-2}dt+\int_{|t|>1}|t|^{2x}e^{-c|p-t|^2}dt
\le\frac\pi x+2^{2x}\int(|p|^{2x}+|s|^{2x})e^{-c|s|^2}ds\le C_x(1+|p|)^{2x}$. With (LT2), Tonelli, and $|\pi_\pm(z)_\tau|\le C\|z\|$,
\[
\int\!\!\int|t|^x\exmom_N(L^\pm_{\infty,t}\Omega(\kappa)v^\sharp)\,d^\times t\,d\kappa\le C\int\!\!\int|v^\sharp(\kappa^{-1}z)|(1+\|z\|)^{N+2x|\Phi|}dz\,d\kappa\le C'\exmom_{N'}(v^\sharp).
\]
So the integrand is Bochner integrable in the Banach space $L^1((1+\|z\|)^Ndz)$ (it is continuous in $t$ by (LT2), and in $\kappa$ because $\kappa\mapsto v\circ\kappa^{-1}$ is
continuous in that space), for every $N$; $\exmom_N$ of the integral is at most the integral of $\exmom_N$.
(ii) By \cref{p6:ex:lem:tb}(a) for the pair $(W,\cV)$, $A=S$ and $\Phi=\Phi^{\exstd}_s$ (supported on matrices with a right inverse, \cref{p6:ex:lem:partners}(a),(d)), with $D=0$,
there are $B,M,C_1$ with $|\theta(\omega_{\alpha,\alpha}(g,h)(v\otimes\Phi^{\exstd}_s\otimes\varphi^0))|\le C_1\exmom_M(v)\mathrm{ht}(g)^B$ for all $h$ and $v$. With (i) for $N=M$ and the
finite volume of $[U(\cV)]$ this gives the first assertion. The map $v\mapsto\theta(\omega(g,h)(v\otimes\Phi^{\exstd}_s\otimes\varphi^0))$ is linear and bounded on $L^1((1+\|z\|)^Mdz)$,
hence commutes with the Bochner integral of (i); integrating over $h\in[U(\cV)]$ (Fubini) gives the identity.
(iii) For $0<x_0<x_1$ and $x\in[x_0,x_1]$, $|t|^x\le|t|^{x_0}+|t|^{x_1}$; dominated convergence, with (i) and (ii) at $x_0$ and $x_1$.
\end{proof}

\subsubsection*{Unfolding, Poisson, Tate}
For $x\in\R$ and $\pm$ put, whenever the integrals converge absolutely,
\[
\mathcal Z^\pm(x)=\int_{K^\sharp}\int_{[U(\cV)]}\int_{E^\times\backslash\bbA_E^\times}\tilde\nu(a)\,|a|^x\sum_{\xi\in E^\times}\ell^\pm(\xi a;h,\kappa)\,d^\times a\,dh\,d\kappa,
\qquad \mathcal Z=\mathcal Z^+ .
\]
(The integrand is a function on $E^\times\backslash\bbA_E^\times$; for each $(a,h,\kappa)$ the sum converges absolutely, by \cref{p6:gf:ct:lem:lineterms}(c) with $u=1$ and
\cref{p6:gf:ct:lem:terms}(a), resp.\ (d) of the former.)

\begin{lemma}[\AnalysisTag{ANA}\enspace unfolding]\label{p6:gf:ct:lem:unfold}
Assume (LT0). Let $g\in U(W)(\bbA)$ and $u\in\bbA_E^\times$ with $u=1$ or $r=n$, and suppose that the integral defining $\mathcal Z(e+1)$ converges absolutely. Then
$\exCT_A\Theta^{\exlg}_\nu(v^\sharp,\Phi^{\exstd}_{s^\sharp})(m_A(u,g))=c_X\,\mathcal Z(e+1)$.
\end{lemma}

\begin{proof}
$f$ is target-bounded (\cref{p6:ex:lem:tb}), so by \cref{p6:gf:ct:lem:terms}(b), with $g'=m_A(u,g)$ and $F_h=k_\nu(g',h)f$,
$\exCT_A\Theta^{\exlg}_\nu(\cdot)(g')=\int_{[U(\cV^\sharp)]}\sum_{y\in\cV^\sharp(E)}\mathrm{ct}_A(y;F_h)\,dh$. The term $y=0$ is $\theta(Z_A(k_\nu(g',h)f))$, and
$k_\nu(g',h)$ preserves $P_A^{\cV^\sharp}$, its complement and $\Hom(W,\cV^\sharp)$; by \ref{p6:gf:ct:Z4} $Z_A(k_\nu(g',h)f)$ is a multiple of $\omega(g,h)Z_A(f)=0$ (LT0).
By (W) every non-zero isotropic $y$ is $\delta^{-1}\xi e_X$ with $\delta\in P_X(E)\backslash U(\cV^\sharp)(E)$ and $\xi\in E^\times$, uniquely ($P_X$ is the stabiliser of the line
$Ee_X$). By \cref{p6:gf:ct:lem:terms}(d), $\mathrm{ct}_A(\delta^{-1}\xi e_X;F_h)=\mathrm{ct}_A(\xi e_X;\omega(1,\delta)F_h)$, and $\omega(1,\delta)F_h=F_{\delta h}$ up to the
character $\alpha'(\det\delta)=1$. Rearranging, for each $h$ separately, the absolutely convergent sum (\cref{p6:gf:ct:lem:terms}(a) with $G=F_h$; no bound
uniform in $h$ is needed here),
\[
\sum_{y\in\cV^\sharp(E)}\mathrm{ct}_A(y;F_h)=\sum_{\delta\in P_X(E)\backslash U(\cV^\sharp)(E)}\Phi(\delta h),\qquad \Phi(h)=\sum_{\xi\in E^\times}\mathrm{ct}_A(\xi e_X;F_h)
=\sum_{\xi\in E^\times}\theta(L^+_\xi F_h)
\]
(\cref{p6:gf:ct:lem:lineterms}(a)). The sum over $\delta$ does not depend on the representatives: for $\gamma\in P_X(E)$, $\gamma^{-1}e_X=c\,e_X$ with $c\in E^\times$,
so \cref{p6:gf:ct:lem:terms}(d) gives $\Phi(\gamma h)=\sum_\xi\mathrm{ct}_A(c\xi e_X;F_h)=\Phi(h)$; and for each $h$ the sum over $\delta$ converges absolutely, as
$\sum_\delta|\Phi(\delta h)|\le\sum_y|\mathrm{ct}_A(y;F_h)|$. By \cref{p6:gf:ct:lem:lineterms}(b), $\Phi(nh)=\Phi(h)$ for $n\in N_X(\bbA)$, and by (c) of that lemma, for $h=m_X(a,h_0)\kappa$,
\[
\begin{aligned}
|a|^{r+1}\Phi(m_X(a,h_0)\kappa) &=|a|^{r+1}\tilde\nu(a/u)|a/u|^{-n/2}|u|^{-(r+1)}\sum_{\xi\in E^\times}\ell^+(\xi a/u;h_0,\kappa)\\
&=\tilde\nu(a/u)|a/u|^{e+1}\sum_\xi\ell^+(\xi a/u;h_0,\kappa),
\end{aligned}
\]
as $r+1-n/2=e+1$. By \eqref{p6:gf:ct:eq:iwasawa} with $|\Phi|$ and the substitution $a\mapsto au$ (Haar measure), $\int_{P_X(E)\backslash U(\cV^\sharp)(\bbA)}|\Phi|$ is $c_X$ times
the integral of the absolute value of the integrand of $\mathcal Z(e+1)$, finite by hypothesis. Here $|\Phi|$ is the modulus of the sum over $\xi$, not the sum
of the moduli of the terms. (Measurability: each term is a bounded linear form of $F_h$, by \ref{p6:gf:ct:Z2}, and $h\mapsto F_h$ is continuous,
\xlab{p3:gf:prop:weilop}(f), the adelic groups being first countable; so the terms are continuous in $h$, and sums of their moduli are lower semicontinuous.
The same sentence gives the measurability in $n$ used in \cref{p6:gf:ct:lem:terms}(a).) Hence (unfolding: Tonelli for the counting measure on $P_X(E)\backslash U(\cV^\sharp)(E)$ gives
$\int_{[U(\cV^\sharp)]}\sum_\delta|\Phi(\delta h)|dh=\int_{P_X(E)\backslash U(\cV^\sharp)(\bbA)}|\Phi|<\infty$, and then Fubini)
$\int_{[U(\cV^\sharp)]}\sum_\delta\Phi(\delta h)dh=\int_{P_X(E)\backslash U(\cV^\sharp)(\bbA)}\Phi$, and \eqref{p6:gf:ct:eq:iwasawa} for $\Phi$ gives
$c_X\mathcal Z(e+1)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Poisson and interpolation]\label{p6:gf:ct:lem:mellin}
Assume (LT0). (a) For $a\in\bbA_E^\times$, $h$, $\kappa$: $|a|\sum_{\xi\in E^\times}\ell^+(\xi a;h,\kappa)=\sum_{\xi\in E^\times}\ell^-(\xi\bar a^{-1};h,\kappa)$.
(b) Suppose that for every $x>1$ and both signs $\int_{K^\sharp}\int_{[U(\cV)]}\int_{E^\times\backslash\bbA_E^\times}|a|^x\sum_\xi|\ell^\pm(\xi a;h,\kappa)|<\infty$. Then the integral defining
$\mathcal Z(x)$ converges absolutely for every real $x$, $\mathcal Z$ is continuous on $\R$, and $\mathcal Z(1-x)=\mathcal Z^-(x)$ for $x>1$.
\end{lemma}

\begin{proof}
(a) Apply \cref{p6:gf:ct:lem:lineterms}(d) to $G=k_\nu(m_A(1,g),m_X(a,h))\,k_\nu(1,\kappa)f$ and use (c) of that lemma with $u=1$: the two sides become
$\tilde\nu(a)|a|^{-n/2}\sum_{\xi\in E}\ell^+(\xi a)$ and $\tilde\nu(a)|a|^{-(n+2)/2}\sum_{\xi\in E}\ell^-(\xi\bar a^{-1})$. The terms $\xi=0$ vanish by (LT0); divide by
$\tilde\nu(a)|a|^{-(n+2)/2}$.
(b) Write $T(a,h,\kappa)=\tilde\nu(a)\sum_\xi\ell^+(\xi a;h,\kappa)$. For $x>1$, $|T||a|^x\le|a|^x\sum_\xi|\ell^+(\xi a)|$ is integrable; and by (a), with $b=\bar a^{-1}$,
$|T||a|^{1-x}=|b|^x|\sum_\xi\ell^-(\xi b)|\le|b|^x\sum_\xi|\ell^-(\xi b)|$, which is integrable because $a\mapsto\bar a^{-1}$ preserves $E^\times$ and the Haar measure of
$\bbA_E^\times$ (an automorphism of order two, of an abelian group). For real $x$ take $R>1$ with $1-R<x<R$: $|a|^y\le|a|^R+|a|^{1-R}$ for $y\in[1-R,R]$, so $|T||a|^y$ is
dominated by an integrable function uniformly on that interval; absolute convergence and continuity follow. Finally, $\tilde\nu(a)=\tilde\nu(\bar a^{-1})$ (as
$\nu(\bar a^{-1}/a^{-1})=\nu(a/\bar a)$), so $\tilde\nu(a)|a|^{1-x}\sum\ell^+(\xi a)=\tilde\nu(b)|b|^x\sum\ell^-(\xi b)$, and integrating ($b=\bar a^{-1}$) gives $\mathcal Z(1-x)=\mathcal Z^-(x)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace Tate's integral for $x>1$]\label{p6:gf:ct:lem:tate}
Assume (LT1), (LT2). For $x>1$ and both signs the absolute integrals of \cref{p6:gf:ct:lem:mellin}(b) are finite, and
\[
\mathcal Z^\pm(x)=\varepsilon_\nu\,|\kappa_0|^x\,l_\pm\,\gamma^S_\nu\,Q^x\,\mathrm{vol}(\widehat\cO_E^\times)\,L^S(x,\nu)\;\Theta^{\exlg}_\nu\bigl(\mathrm{Cone}^\pm_x(v^\sharp),\Phi^{\exstd}_s\bigr)(g),
\]
with $\varepsilon_\nu=\tilde\nu(\kappa_0)\tilde\nu_f(c_\nu)^{-1}$ of modulus one.
\end{lemma}

\begin{proof}
Unfolding $E^\times$ (Tonelli, then Fubini), the integrals over $E^\times\backslash\bbA_E^\times$ of $\sum_\xi\phi(\xi a)$ become integrals of $\phi$ over $\bbA_E^\times$. Substitute
$t=t'\kappa_0$ and then (LT1): the integrand of $\mathcal Z^\pm$ becomes $\tilde\nu(\kappa_0)|\kappa_0|^xl_\pm\gamma^S_\nu$ times
$\tilde\nu_\infty(t'_\infty)|t'_\infty|^xk^\pm(t'_\infty;h,\kappa)\cdot\tilde\nu_f(t'_f)|t'_f|^x\lambda_\nu(t'_fc_\nu)$, and $d^\times t'=d^\times t'_\infty d^\times t'_f$
(product Haar measure, fixed once). The archimedean factor is \cref{p6:gf:ct:lem:cone}(ii) (absolutely integrable, $x>0$). In the finite factor substitute
$t''=t'_fc_\nu$: it becomes $\tilde\nu_f(c_\nu)^{-1}|c_\nu|^{-x}\int\tilde\nu_f(t)|t|^x\lambda_\nu(t)d^\times t$, and $|c_\nu|^{-x}=Q^x$. On the support of $\lambda_\nu$,
$\tilde\nu_w(t_w)=\psi_w(t_w)$ for $w\in S$ and $\tilde\nu_{\bar w}(t_{\bar w})=\psi_w(\overline{t_{\bar w}})^{-1}$ (the tame part of $\nu$ is $\psi_w$ at $w\in S$ and trivial at
$\bar w$, \xlab{p3:def:u1char}; $t/\bar t$ has components $t_w$ at $w$ and $\bar t_w^{-1}$ at $\bar w$), so $\tilde\nu_f\lambda_\nu=\prod_{w\notin S\cup\bar S}\tilde\nu_w$ there;
and $\tilde\nu_w$ is trivial on $\cO_w^\times$ for $w\notin S\cup\bar S$. The support is the disjoint union over the integral ideals $\mathfrak a$ prime to $S\cup\bar S$ of
$a_{\mathfrak a}\widehat\cO_E^\times$ ($a_{\mathfrak a}$ with components $1$ at $S\cup\bar S$ generating $\mathfrak a$), so the integral is
$\mathrm{vol}(\widehat\cO_E^\times)\sum_{\mathfrak a}\tilde\nu(a_{\mathfrak a})N\mathfrak a^{-x}=\mathrm{vol}(\widehat\cO_E^\times)L^S(x,\nu)$, the Euler product; the series converges
absolutely, as $\sum_{\mathfrak a}N\mathfrak a^{-x}\le\prod_p(1-p^{-x})^{-[E:\Q]}=\zeta(x)^{[E:\Q]}$ (at most $[E:\Q]$ places above $p$, each with $Nw\ge p$). The same
computation with absolute values gives the finiteness.
\end{proof}

\begin{remark}[which convergence the unfolding uses]\label{p6:gf:ct:rem:noabs}
Let $F_h=k_\nu(m_A(u,g),h)f$ as in \cref{p6:gf:ct:lem:unfold}. The proof of \cref{p6:ex:prop:CTlarge} uses exactly three convergence facts about the terms of $F_h$:
(i) for each $h$, $\sum_y|\mathrm{ct}_A(y;F_h)|<\infty$ (\cref{p6:gf:ct:lem:terms}(a); the bound $M\|F_h\|$ is not uniform in $h$);
(ii) the sum $\sum_y\mathrm{ct}_A(y;F_h)$ is bounded in $h$ (\cref{p6:gf:ct:lem:terms}(b); it is a mean over $[N_A]$ of the theta kernel);
(iii) $\int_{P_X(E)\backslash U(\cV^\sharp)(\bbA)}|\Phi|<\infty$, where $\Phi$ keeps the sum over $\xi$ inside the modulus (the hypothesis of \cref{p6:gf:ct:lem:unfold},
supplied by \cref{p6:gf:ct:lem:tate} and \cref{p6:gf:ct:lem:mellin}(b), which for $e+1\le1$ uses Poisson's formula for the sum).

A bound in $h$ for $\sum_y|\mathrm{ct}_A(y;F_h)|$, like \cref{p6:gf:top:bounded} for the exchange datum of large rank, is not used, and it does not hold in general.
Let $u=1$, put $x=e+1$ and assume $x\le1$, and suppose that $\int_{[U(\cV^\sharp)]}\sum_y|\mathrm{ct}_A(y;F_h)|\,dh<\infty$ (a bound in $h$ would give this, $[U(\cV^\sharp)]$
having finite volume). The term $y=0$ is $0$ (proof of \cref{p6:gf:ct:lem:unfold}). Repeat that proof with the moduli of the terms in place of the terms:
$\Phi_{\mathrm{abs}}(h)=\sum_{\xi\in E^\times}|\mathrm{ct}_A(\xi e_X;F_h)|$ is invariant under $P_X(E)$ on the left (the same reindexing) and under $N_X(\bbA)$
(\cref{p6:gf:ct:lem:lineterms}(b), term by term); so Tonelli, \eqref{p6:gf:ct:eq:iwasawa}, \cref{p6:gf:ct:lem:lineterms}(a),(c) (with $u=1$, the scalar has modulus $|a|^{-n/2}$)
and the unfolding of $E^\times$ give
\[
\int_{[U(\cV^\sharp)]}\sum_y|\mathrm{ct}_A(y;F_h)|\,dh=c_X\int_{K^\sharp}\int_{[U(\cV)]}\int_{\bbA_E^\times}|t|^{x}\,|\ell^+(t;h_0,\kappa)|\,d^\times t\,dh_0\,d\kappa .
\]
Substituting $t=t'\kappa_0$ and using (LT1) as in the proof of \cref{p6:gf:ct:lem:tate}, the right-hand side is $c_X|\kappa_0|^x|l_+\gamma^S_\nu|\,I_\infty I_f$, with
\begin{equation*}
    \begin{aligned}
I_\infty &=\int_{K^\sharp}\int_{[U(\cV)]}\int|t_\infty|^x\,|k^+(t_\infty;h_0,\kappa)|\,d^\times t_\infty\,dh_0\,d\kappa\in[0,\infty],\\
I_f &=\int|t_f|^x\,|\lambda_\nu(t_fc_\nu)|\,d^\times t_f=Q^x\,\mathrm{vol}(\widehat\cO_E^\times)\sum_{\mathfrak a}N\mathfrak a^{-x},
    \end{aligned}
\end{equation*}
the sum over the integral ideals $\mathfrak a$ prime to $S\cup\bar S$ (the support of $\lambda_\nu$, on which $|\lambda_\nu|=1$, as in that proof). As $x\le1$ and
$N\mathfrak a\ge1$, $\sum_{\mathfrak a}N\mathfrak a^{-x}\ge\sup_{s>1}\sum_{\mathfrak a}N\mathfrak a^{-s}=\infty$: for $s>1$ the sum is the Euler product $\zeta_E^{T}(s)$, $T$ the
primes of $S\cup\bar S$, and $\zeta_E^T$ has a pole at $s=1$ (proof of \cref{p6:red:lem:Lone}). Since $c_X|\kappa_0|^x|l_+\gamma^S_\nu|>0$ ((I), (LT1)), finiteness forces
$I_\infty=0$, i.e.\ $k^+(t_\infty;h_0,\kappa)=0$ for almost all $(t_\infty,h_0,\kappa)$. Outside this degenerate case, therefore, for $e\le0$ the sums of the moduli of the terms
are not integrable over $[U(\cV^\sharp)]$, and in particular not bounded in $h$. This is why the sum over $\xi$ stays inside $\Phi$, and why Poisson's formula
(\cref{p6:gf:ct:lem:mellin}) is applied to sums of line terms, never to single terms.
\end{remark}
 
\subsubsection*{Proof of \texorpdfstring{\cref{p6:ex:prop:CTlarge}}{the proposition}}
By \cref{p6:gf:ct:lem:LT}, (LT0)--(LT2) hold. By \cref{p6:gf:ct:lem:tate} the hypothesis of \cref{p6:gf:ct:lem:mellin}(b) holds, so $\mathcal Z$ converges absolutely at $e+1$ and
\cref{p6:gf:ct:lem:unfold} gives $\exCT_A\Theta^{\exlg}_\nu(v^\sharp,\Phi^{\exstd}_{s^\sharp})(m_A(u,g))=c_X\mathcal Z(e+1)$ for $u=1$ or $r=n$. Let
\[
R^\pm(x)=\varepsilon_\nu|\kappa_0|^xl_\pm\gamma^S_\nu Q^x\mathrm{vol}(\widehat\cO_E^\times)L^S(x,\nu)\,\Theta^{\exlg}_\nu(\mathrm{Cone}^\pm_x(v^\sharp),\Phi^{\exstd}_s)(g),
\]
which is continuous on $[1,\infty)$: $L^S(\cdot,\nu)$ is holomorphic near $1$ and equal to the Euler product for $x>1$ (see the paragraph after \eqref{p6:ex:eq:Pi}),
and \cref{p6:gf:ct:lem:cone}(iii). \emph{Case $e\ge0$}: $z_e=e+1\ge1$. If $z_e>1$, $\mathcal Z(z_e)=R^+(z_e)$ by \cref{p6:gf:ct:lem:tate}; if $z_e=1$, $\mathcal Z=R^+$ on
$(1,\infty)$ and both are continuous at $1$ (\cref{p6:gf:ct:lem:mellin}(b)), so again $\mathcal Z(1)=R^+(1)$. \emph{Case $e<0$}: then $r<n$, so $u=1$; $z_e=-e\ge1$ and
$e+1=1-z_e$. For $z>1$, $\mathcal Z(1-z)=\mathcal Z^-(z)=R^-(z)$ (\cref{p6:gf:ct:lem:mellin}(b), \cref{p6:gf:ct:lem:tate}); by continuity of both sides this holds at
$z=z_e$. In both cases
\[
\exCT_A\Theta^{\exlg}_\nu(v^\sharp,\Phi^{\exstd}_{s^\sharp})(m_A(u,g))=\gamma_\nu\,\Theta^{\exlg}_\nu(\mathrm{Cone}^\pm_{z_e}(v^\sharp),\Phi^{\exstd}_s)(g),
\]
where
\[
\gamma_\nu=c_X\varepsilon_\nu|\kappa_0|^{z_e}l_\pm\gamma^S_\nu Q^{z_e}\mathrm{vol}(\widehat\cO_E^\times)L^S(z_e,\nu),
\]
and $\gamma_\nu$ does not depend on $v^\sharp$, $s$, $g$, $u$. Its modulus is $|\gamma_\nu|=C'Q^{z_e-1/2}|L^S(z_e,\nu)|$ with
$C'=c_X|\kappa_0|^{z_e}|l_\pm|\mathrm{vol}(\widehat\cO_E^\times)>0$ independent of $\nu$, and $\gamma_\nu\ne0$ since $L^S(z_e,\nu)\ne0$ ($z_e\ge1$; see the paragraph after
\eqref{p6:ex:eq:Pi}). By \eqref{p6:ex:eq:Pi}, $\exPi(\nu,e+1)/\exPi(\nu,e)=Q^{(e+1)^2-e^2}|L^S(e+1,\nu)|^2=Q^{2z_e-1}|L^S(z_e,\nu)|^2$ if $e\ge0$, and
$=\exPi(\nu,-e)/\exPi(\nu,-e-1)=Q^{2z_e-1}|L^S(z_e,\nu)|^2$ if $e<0$. Hence $|\gamma_\nu|^2\exPi(\nu,e)=C'^2\exPi(\nu,e+1)$, which is \eqref{p6:ex:eq:gamma} with
$C=C'^2$. The cone integral is defined and rapidly decreasing by \cref{p6:gf:ct:lem:cone}(i). \qed

\emph{Dependencies.} No box of Part~III or Part~IV is inherited: (Z6) rests on Part~III's \xlab{p3:gf:lem:splitplace} and \xlab{p3:gf:lem:schrA}(c2) (Part~III) and
Part~IV's (I4), all proved; \ref{p6:gf:ct:Z2} is Part~IV's (b) and its uniform form \xlab{IV:gf:ctuniform} (Part~IV); \ref{p6:gf:ct:Z1}, \ref{p6:gf:ct:Z3}--\ref{p6:gf:ct:Z5}
rest on Part~III's \xlab{p3:gf:lem:levilaw} and \xlab{p3:gf:lem:globalsplit} (proved there); (W3) and (LT1) use Part~III's base item (B5), \xlab{p3:gf:lem:splitplace} (proved there). No base item: (I) is proved in Part~VI (\cref{p6:gf:ct:I:main}, from \cref{p6:gf:quot:main}, \cref{p6:gf:van:lem:iwasawa}, Part~III's measures and \xlab{p3:gf:lem:duality}(a)); (W) is Witt's extension theorem (opened, Scharlau). Statements of this Part: Part~VI (target-boundedness, \cref{p6:ex:lem:tb}), \cref{p6:ex:lem:partners}, \cref{p6:red:lem:Lone}, the finiteness and non-vanishing of
$L^S(z,\nu)$ for $z\ge1$ (paragraph after \eqref{p6:ex:eq:Pi}). Only \ref{p6:gf:ct:Z4} needs Levi elements with $\det$ not of norm one; it enters through
\cref{p6:gf:ct:lem:lineterms}(c) and the vanishing of the term $y=0$.

\emph{Relation to the literature.} The expansion of a theta kernel along an isotropic line and the computation of the constant term of a theta lift are Rallis's
\cite[Thm.~I.1.1]{Rallis1984} (unitary case: Wu \cite[Prop.~3.1]{Wu2013}); there the lifted form is cuspidal and only the zero vector survives. Here the lifted object is a
character, the non-zero isotropic orbit survives and unfolds to a Tate integral \cite{Tate1950}; the integral is treated as in Tate's thesis (absolute
convergence on both sides of Poisson's formula, and continuation by splitting the Mellin variable), but only its values at real points $\ge1$ on either side are
evaluated, so the functional equation is not needed. Statements and the argument are those of the formal proof.
 \end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace constant term of the small side]\label{p6:ex:lem:CTsmall}
Let $U$ be a space of rank $r'$, $y$ a rapidly decreasing real datum of $(W',U)$ and $y_0$ its zero term along $A$ (the real datum $Z_\infty y$ of \cref{p6:gf:ct:lem:zeroterm} for the splitting
$P^U_A\oplus\Hom(W,U)\oplus P^{U\vee}_A$ of $\Hom(W',U)$;
see \cref{p6:gf:top:rem:composite}). There is a constant $\varpi_A\neq0$, independent of $\nu$, such that for integral
$s$, $u$, $g$ as in \cref{p6:ex:prop:CTlarge},
\[
\exCT_A\,\Theta^{\exsm}_\nu(y,\Psi^{\exstd}_{s^\sharp})\bigl(m_A(u,g)\bigr)=\varpi_A\,\Theta^{\exsm}_\nu(y_0,\Psi^{\exstd}_s)(g).
\]
\end{lemma}

\begin{proof}
As in Step~1 above, the constant term is the integral over $[U(U)]$ of the sum over $x\in U(E)$ (vectors of $\Hom(Ek_A,U)$) of the terms
$\mathrm{ct}_A(x;\cdot)$. For $x\neq0$ the term vanishes (below, \cref{p6:gf:cts:supp,p6:gf:cts:avg} and Part~VI). The term at $x=0$ is the zero term: the datum of $(W,U)$
with real part $y_0$ and finite part $\Psi^{\exstd}_s$, times the vacuum factor $\varpi_A$ of the line (by \cref{p6:gf:ct:lem:zeroterm}(a), $\varpi_A$ contains the constant
$c_{\mathcal P}\ne0$ of that lemma).
\end{proof}
\emph{The vanishing of the terms $x\neq0$.} The argument is the formal proof's: the term at $x\neq0$ is a linear
functional of the datum that is invariant under the Heisenberg operators along $x$; at $\bar S$ these operators multiply the datum by additive
characters of $x^*\varepsilon_UY$, which does not vanish on the support of the standard datum; averaging the characters kills the datum. The two
local facts are proved here, and the identification of the term as such a functional is proved after them.

Notation: at $\bar S$ the small-side datum is the function $Y\mapsto\Psi^{\exstd}_{s^\sharp}(Y^t)$ of the components $Y\in\exMat{r'}{n'}(E_{\bar S})$ of
$\Hom(W',U)$, read through complex conjugation (\cref{p6:ex:def:lgsm}); $\psi^\circ$ is any character of $E_{\bar S}$ that is non-trivial on every component
$E_{\bar w}$, and $\mathfrak c=\prod_{w\in S}\varpi_{\bar w}^{c_{\bar w}}\cO_{\bar w}$ its conductor (the largest fractional ideal of $\cO_{\bar S}$ on which it is trivial).

\begin{lemma}[\NumberTag{ALG}\enspace support]\label{p6:gf:cts:supp}
Let $x$ be an adelic vector of $U$ whose components at the places of $S$ and $\bar S$ are non-zero (e.g.\ $x=h^{-1}x_0$ with $x_0\in U(E)\smallsetminus0$, $h\in U(U)(\bbA)$), and let $Y\in\exMat{r'}{n'}(E_{\bar S})$ with $\Psi^{\exstd}_{s^\sharp}(Y^t)\neq0$. Then the row $\lambda_x(Y):=(x^*\varepsilon_U)_{\bar S}\,Y$ is
not zero at any component, and neither is $\lambda_x(Y)M$ for any invertible $M\in\exGL_{n'}(E_{\bar S})$.
\end{lemma}
\begin{proof}
$\Psi^{\exstd}_{s^\sharp}(Y^t)\neq0$ forces $\det(s^\sharp Y^t)$ to be a unit, so $Y^t$ is injective and $Y$ is surjective onto $E_{\bar S}^{r'}$ at every component.
The row $(x^*\varepsilon_U)_{\bar w}$ is built from the $S$-component: $(x^*)_{\bar w}=(x_w)^{\mathsf t}$ at a split place, so it is non-zero at each $\bar w$
($\varepsilon_U$ is invertible); a non-zero row times a surjective matrix is non-zero, and so is its product with an invertible $M$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace averaging characters]\label{p6:gf:cts:avg}
Let $\Psi$ be locally constant with compact support on $M=\exMat{r'}{n'}(E_{\bar S})$, $\lambda\colon M\to E_{\bar S}^{1\times n'}$ linear with $\lambda(Y)\neq0$ on the
support of $\Psi$, and $\ell$ a linear form on a space containing the functions $e_z\Psi$, $e_z(Y)=\psi^\circ(\lambda(Y)z)$, for all columns $z$, with
$\ell(e_z\Psi)=\ell(\Psi)$. Then $\ell(\Psi)=0$.
\end{lemma}
\begin{proof}
$\lambda$ is continuous and does not vanish on the compact support of $\Psi$, so there is $m$ with $\lambda(Y)\notin\varpi^m\cO_{\bar S}^{1\times n'}$ on it (at some
component). Let $Z=\varpi^{-m}\mathfrak c^{n'\times1}$ with probability Haar measure. For each $Y$, $z\mapsto e_z(Y)$ is a character of $Z$, trivial
iff $\lambda(Y)\in\varpi^m\cO_{\bar S}^{1\times n'}$ (as $\mathfrak c$ is the conductor of $\psi^\circ$ at each component); so $\int_Ze_z(Y)\Psi(Y)\,dz=0$ for all $Y$. As $(z,Y)\mapsto e_z(Y)\Psi(Y)$ is locally
constant with $Y$ in a compact set, the integral is a finite average of the $e_z\Psi$; hence $\ell(\Psi)=\ell(\text{average})=\ell(0)=0$.
\end{proof}

\emph{The term as an invariant functional.} The terms are those of
\cref{p6:gf:ct:def:terms} with $T=U$; the datum $f=y\otimes\Psi^t_{\bar S}\otimes\varphi^0$ of the small side is target-bounded
(\cref{p6:ex:lem:tb}(a) with $A=\bar S$: $\Psi(Y^t)\ne0$ forces $Y$ to have a right inverse), so \cref{p6:gf:ct:lem:terms}(b) expresses the constant term as the integral
over $[U(U)]$ of the sum of the terms $\mathrm{ct}_A(x;\omega_{a,b}(m_A(u,g),h)f)$, $x\in U(E)$; the terms with $\langle x,x\rangle\ne0$ are $0$ by definition. We use one
more input: (Z6) in the Schr\"odinger model at a split place $v=w\bar w$ in which the datum is a function of the component $Y$ at $\bar w$ (Part~III,
\xlab{p3:gf:lem:splitplace}, base item (B5), proved in Part~III), a Heisenberg operator $\varrho(q)$ with $q$ supported in the component at $w$ acts by multiplication by
$Y\mapsto\psi_v(\langle\!\langle q,Y\rangle\!\rangle)^{\epsilon}$ for a fixed sign $\epsilon$ (the Schr\"odinger model of the polarisation $\Hom_{\bar w}\oplus\Hom_w$).

Let $x\in U(E)$, $x\ne0$, $\langle x,x\rangle=0$, $g'=m_A(u,g)$, $h\in U(U)(\bbA)$ and $x'=h^{-1}x$. For $\lambda\in\Hom(W,\bbA_E)$,
\cref{p6:gf:ct:lem:terms}(c) gives $\mathrm{ct}_A(x;\varrho(x\otimes\lambda)G)=\mathrm{ct}_A(x;G)$ with $G=\omega_{a,b}(g',h)F$, and
$\varrho(x\otimes\lambda)\omega_{a,b}(g',h)=\omega_{a,b}(g',h)\varrho(h^{-1}(x\otimes\lambda)g')$, where $h^{-1}(x\otimes\lambda)g'=x'\otimes(\lambda\circ g)$ ($g'$ preserves $W$, $Ee_A$,
$Ef_A$ and acts on $W$ by $g$). As $\lambda\circ g$ runs over $\Hom(W,\bbA_E)$ with $\lambda$,
\[
\ell(F):=\mathrm{ct}_A\bigl(x;\omega_{a,b}(g',h)F\bigr)\quad\text{satisfies}\quad\ell(\varrho(x'\otimes\lambda)F)=\ell(F)\qquad(\lambda\in\Hom(W,\bbA_E)).
\]
Fix $w\in S$ and take $\lambda$ supported at $w$, $\lambda_w\in\Hom(W,E_w)$, a row; write $z=\lambda_w^{\mathsf t}$ (a column with zero entries at $e_A,f_A$). At the finite
places the frames are orthonormal ($\varepsilon=1$), so $\langle Y,q\rangle=\tr(Y^{\mathsf H}q)$, and $(Y^{\mathsf H})_w=Y^{\mathsf t}$ for $Y$ supported at $\bar w$
($E_w=E_{\bar w}=E^+_v$, conjugation exchanging the components). Hence for $q=(x'\otimes\lambda)_w$, $\langle Y,q\rangle$ has the single component
$\tr(Y^{\mathsf t}x'_w\lambda_w)=(x'_w)^{\mathsf t}Yz$ at $w$, and $\langle\!\langle q,Y\rangle\!\rangle=\mathrm{Tr}(\jmath\langle Y,q\rangle)=\jmath_w(x'_w)^{\mathsf t}Yz$. By (Z6),
$\varrho(x'\otimes\lambda)$ multiplies the $\bar w$-component of the datum by $e_z(Y)=\psi^\circ(\lambda'(Y)z)$, where $\psi^\circ(t)=\psi_v(\jmath_wt)^{\epsilon}$ on
$E_{\bar w}=E^+_v$ (non-trivial) and $\lambda'(Y)$ is the row $\lambda_{x'}(Y)=(x'^*\varepsilon_U)_{\bar w}Y=(x'_w)^{\mathsf t}Y$ with its entries at $e_A,f_A$ replaced by $0$; and
it fixes the rest of the datum. Read as a function of $\Psi$ (the other components of $f$ being fixed), $\ell$ is a linear form with $\ell(e_z\Psi)=\ell(\Psi)$ for all columns $z$
(the value $e_z(Y)$ depends only on the $W$-entries of $z$).

It remains to see that $\lambda'(Y)\ne0$ on the support of $Y\mapsto\Psi^{\exstd}_{s^\sharp}(Y^{\mathsf t})$; then \cref{p6:gf:cts:avg} (at the component $\bar w$, with
$\lambda'$ in place of $\lambda$; its proof uses only one component) gives $\ell(\Psi^{\exstd}_{s^\sharp})=0$, i.e.\ the term at $x$ vanishes. As in \cref{p6:gf:cts:supp},
$\det(s^\sharp Y^{\mathsf t})$ is a unit there; since $s^\sharp=s\cdot I'_A$ has zero entries in the columns $e_A,f_A$, $s^\sharp Y^{\mathsf t}=s\,(Y|_W)^{\mathsf t}$, where
$Y|_W$ is the block of the columns $W$; so $Y|_W$ is surjective, and the non-zero row $(x'_w)^{\mathsf t}$ ($x'=h^{-1}x$, $x\ne0$) times $Y|_W$ is non-zero. So
the terms $x\ne0$ vanish, given the inputs of \cref{p6:gf:ct:lem:terms} (declared in the proof of \cref{p6:ex:prop:CTlarge}: the Part~IV and Part~III inputs are proved) and (Z6), which is proved in Part~III. The terms are defined in \cref{p6:gf:ct:def:terms}; the formal proof defines them in the same way (one zero term along the line of $A$, then the mean over the radical).
 
\subsection{The identity at the top of the tower}\label{p6:ex:ss:top}
\begin{definition}[standard exchange identity]\label{p6:ex:def:stdex}
Let $X,\cV,U$ be spaces with $I_X=I_U\sqcup I_{\cV}$, $\rk X$ even, $\mu\colon\Phi\to\Z$, $x$ and $y$ real data of $(X,\cV)$ and $(X,U)$, and
$\ell$ a non-negative function of split tame characters of weight $\mu$. We say that $(x,y,\ell)$ \emph{satisfy the standard exchange identity}
for $(X,\cV,U)$ if $x,y$ are rapidly decreasing and there is $C_0\in\R$ such that for every split tame character $\nu$ of weight $\mu$ there is
$c_\nu\in\C$ with
\[
C_0\,|c_\nu|^2=\exPi\bigl(\nu,\rk\cV-\tfrac12\rk X\bigr)\,\ell(\nu)\quad\text{and}\quad
\Theta^{\exlg}_\nu(x,\Phi^{\exstd}_z)=c_\nu\,\Theta^{\exsm}_\nu(y,\Psi^{\exstd}_z)\ \text{ for all integral }z.
\]
\end{definition}

For a space $W_1$ of even rank with an adapted splitting over some $W$ along a line, and a rapidly decreasing $v_1$ of $(W_1,W_1)$, the theta
integral $\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)$ (pair $(W_1,W_1)$, $r'=0$, $\Phi^{\exstd}_\emptyset(x)=\chi^{-1}(\det x)$) is a
constant function on $U(W_1)(\bbA)$ (\cref{p6:ex:lem:constant} below). Put
\begin{equation}\label{p6:ex:eq:ratio}
r_{W_1}(\nu,v_1)=\frac{\bigl|\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)\bigr|^2}{\exPi(\nu,\tfrac12\rk W_1)}\ \ge0,
\end{equation}
the \emph{equal-rank ratio}.

\begin{lemma}[\AnalysisTag{ANA}\enspace equal rank]\label{p6:ex:lem:constant}
If $W_1$ has even rank and an adapted splitting over a space $W$ along one line, then $g\mapsto\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(g)$
is constant for every rapidly decreasing $v_1$ of $(W_1,W_1)$.
\end{lemma}

\begin{proof}
\emph{Idea of the proof.} The function $F$ is continuous, left invariant under rational points and right invariant under the points supported at
the places below $S$ and under the integral points trivial there. Additive strong approximation makes $F$ left invariant under the adelic points
of the unipotent radicals of the parabolic of the line of the splitting and of its opposite. Then $F$ equals its constant term, and
\cref{p6:ex:prop:CTlarge} (case $r=n$) says that $F$ on the Levi subgroup ignores the torus. Products of three rational radical elements have
every quasi-reflection of $W$ as Levi block; quasi-reflections generate $U(W)(E^+)$; with weak approximation (proved via the Cayley transform)
and the Iwasawa decomposition at finitely many places this gives the constancy. No strong approximation for a non-abelian group is used.

\smallskip\noindent\emph{Notation.} Let $n=\rk W_1$, $m=\rk W=n-2$, $F=\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)$, and $\mathfrak S$ the (finite, non-empty)
set of places of $E^+$ below $S$. Let $(J,x)$ be the space $W_1$ (Part~III, \xlab{p3:def:space}). Conjugation $g\mapsto xgx^{-1}$ identifies
$G=G_\infty\times G_f$ with $U(J)(\bbA)$; it is a homeomorphism, it preserves the components at every place, it carries $\Gamma_{W_1}$ to $U(J)(E^+)$
and $K_0$ to the stabiliser of the lattice $L=x_f\exO^{\,n}$ (ibid.). We transport $F$ by it and work in these \emph{rational coordinates}
throughout; $G(R)=U(J)(R)$ for an $E^+$-algebra $R$, $E_R=E\otimes_{E^+}R$. Hermitian forms are conjugate-linear in the first variable and
scalars act on the right. The splitting $A$ (the adapted splitting of $W_1$ over $W$ along one line in the statement) is
$E^n=\ell E\oplus kE\oplus i(W)$ with rational isotropic vectors $\ell,k$, $\langle\ell,k\rangle=1$, and a rational isometric embedding $i$ of
$W$, orthogonal to $\ell,k$; we write $\langle c,y\rangle$ for the form of $W$ ($=\langle ic,iy\rangle$). For a set $Q$ of places of $E^+$ and $g\in G(\bbA)$
let $g_Q\in G(\bbA)$ be the element with $(g_Q)_v=g_v$ for $v\in Q$ and $(g_Q)_v=1$ otherwise (also for ideles of $E$ and points of $U(W)$); $g\mapsto g_Q$ is a
homomorphism. For $v$ finite let $K_v\subset G(E^+_v)$ be the stabiliser of $L_v$.

\emph{Step 1 (the laws of $F$).} By \cref{p6:ex:prop:difference} with $\cV'=0$ and $c=0$, $F$ is the value of an equivariant lift (\cref{p6:ex:def:eqlift})
at the function $1$ on the single $n\times0$ matrix, for the character $\rho=\upsilon_S^{-r'}=1$ ($r'=0$); the translate of that function by any
$h_S$ is itself. So $F$ is continuous and left $G(E^+)$-invariant, $F(yh)=F(y)$ for every $h\in G(\bbA)$ whose components are $1$ outside $\mathfrak S$
(in particular at the infinite places), and $F(y\kappa)=F(y)$ for every $\kappa\in\prod_{v<\infty}K_v$ (archimedean components $1$) with $\kappa_v=1$ for
$v\in\mathfrak S$. (This uses \cref{p6:ex:prop:difference}, hence \cref{p6:ex:lem:tb,p6:ex:lem:factor,p6:ex:lem:laws}, proved; for $r'=0$ see the degenerate
shapes in Part~VI.) Consequently:
\begin{equation}\label{p6:gf:alt:eq:agree}
F(y)=F(y')\quad\text{whenever $y,y'\in G(\bbA)$ have the same components at all places $v\notin\mathfrak S$,}
\end{equation}
since then $y'=y\,(y^{-1}y')$ and $y^{-1}y'$ has components $1$ outside $\mathfrak S$.

\begin{lemma}[\NumberTag{LIN}\enspace the parabolic of the line]\label{p6:gf:alt:lem:parab}
Let $R$ be $E^+$, $E^+_v$ for a place $v$, or $\bbA=\bbA_{E^+}$. For $c\in W(E_R)$ and $\tau\in E_R$ with $\tau+\bar\tau=-\langle c,c\rangle$, and for $a\in E_R^\times$, $h\in U(W)(R)$,
the $E_R$-linear maps
\[
\begin{aligned}
n(c,\tau)&\colon\ \ell\mapsto\ell,\quad iy\mapsto iy-\ell\langle c,y\rangle,\quad k\mapsto k+ic+\ell\tau,\\
\bar n(c,\tau)&\colon\ k\mapsto k,\quad iy\mapsto iy-k\langle c,y\rangle,\quad \ell\mapsto\ell+ic+k\tau,\\
m(a,h)&\colon\ \ell\mapsto\ell a^{-1},\quad k\mapsto k\bar a,\quad iy\mapsto i(hy)
\end{aligned}
\]
lie in $G(R)$. The $n(c,\tau)$ are exactly the elements of $G(R)$ that fix $\ell$ and induce the identity on $\ell^\perp/\ell E_R$; they form the unipotent
radical $N_A(R)$ of the stabiliser $P_A(R)$ of $\ell E_R$, the $\bar n(c,\tau)$ form that of the opposite splitting ($\ell$ and $k$ exchanged), and the $m(a,h)$ are
the Levi elements of \cref{p6:ex:ss:setting}: in Part~III's coordinates $x^{-1}m(a,h)x=m_A(a,x_W^{-1}hx_W)$, since the frames of $A$ there are $x^{-1}\ell$, $x^{-1}k$ and $x^{-1}ix_W$. Every $p\in P_A(R)$ is $p=n\,m(a,h)$ with $n\in N_A(R)$, $a\in E_R^\times$, $h\in U(W)(R)$.
\end{lemma}

\begin{proof}
For $n(c,\tau)$: the images $\ell$, $iy-\ell\langle c,y\rangle$, $k+ic+\ell\tau$ have the Gram matrix of $\ell$, $iy$, $k$: $\ell$ is isotropic and orthogonal to $i(W)$;
$\langle iy-\ell\langle c,y\rangle,iy'-\ell\langle c,y'\rangle\rangle=\langle y,y'\rangle$; $\langle\ell,k+ic+\ell\tau\rangle=1$;
$\langle iy-\ell\langle c,y\rangle,k+ic+\ell\tau\rangle=\langle y,c\rangle-\overline{\langle c,y\rangle}=0$; $\langle k+ic+\ell\tau,k+ic+\ell\tau\rangle=\langle c,c\rangle+\tau+\bar\tau=0$.
The case of $\bar n$ is the same with $\ell,k$ exchanged ($\langle k,\ell\rangle=1$), and $m(a,h)$ preserves the form since $\overline{a^{-1}}\bar a=1$.
Conversely let $q\in G(R)$ fix $\ell$ and induce the identity on $\ell^\perp/\ell E_R=i(W)$. Then $q(iy)=iy+\ell\varphi(y)$ with $\varphi$ linear, so
$\varphi(y)=-\langle c,y\rangle$ for a unique $c\in W(E_R)$ ($W$ is non-degenerate), and $q(k)=\ell\alpha+ic'+k\beta$. From $\langle\ell,qk\rangle=\langle q\ell,qk\rangle=1$,
$\beta=1$; from $\langle q(iy),qk\rangle=0$, $\langle y,c'\rangle-\langle y,c\rangle=0$ for all $y$, so $c'=c$; from $\langle qk,qk\rangle=0$, $\alpha+\bar\alpha=-\langle c,c\rangle$.
So $q=n(c,\alpha)$. The map $p\mapsto(\mu,h)$ defined at the end of this proof is a homomorphism $P_A\to\mathrm{Res}\,\mathbb G_m\times U(W)$ with kernel the set of the $n(c,\tau)$, split by $(\mu,h)\mapsto m(\mu^{-1},h)$;
so this set is a normal unipotent subgroup with reductive quotient, i.e.\ the unipotent radical (it is the Heisenberg group of \cref{p6:ex:ss:setting},
centre $\{n(0,\tau)\}$); $m(a,h)$ acts by $a^{-1}$ on $\ell$, by $\bar a$ on $k$ and by $h$ on $W$, as the Levi elements of \cref{p6:ex:ss:setting} and of Part~VI.
Finally, $p\in P_A(R)$ maps $\ell$ to $\ell\mu$ ($\mu\in E_R^\times$) and $\ell^\perp$ to itself, and induces on $\ell^\perp/\ell E_R=i(W)$ an isometry $h$. Then
$q=p\,m(\mu^{-1},h)^{-1}$ fixes $\ell$ and induces the identity on $\ell^\perp/\ell E_R$, so $q\in N_A(R)$ and $p=q\,m(\mu^{-1},h)$.
\end{proof}

The parameters $(c,\tau)$ of $N_A(\bbA)$ are the pairs with $\tau+\bar\tau=-\langle c,c\rangle$; writing $\tau=-\frac12\langle c,c\rangle+\jmath t$ ($\jmath\in E$ the purely
imaginary element of the Weil data, Part~III, \xlab{p3:def:weildata}; $t\in\bbA_{E^+}$) and $c$ in an $E^+$-basis of $W(E)\cong E^m$, they are the points of
$\bbA_{E^+}^{2m+1}$, the rational ones being those in $(E^+)^{2m+1}$. The matrix entries of $n(c,\tau)$ and of $n(c,\tau)^{-1}=J^{-1}n(c,\tau)^{\mathsf H}J$ in the
standard basis of $E^n$ are polynomials with coefficients in $E$ in these coordinates, so the parametrisation is continuous into
$G(\bbA)$; and the component of $n(c,\tau)$ at a place $v$ depends only on the $v$-components of the parameters. The same holds for $\bar n$. (For $R=\bbA$ \cref{p6:gf:alt:lem:parab} applies verbatim; equivalently, $n_v=n(c_v,\tau_v)$ at each place, and $c_v$, $\tau_v$ are
entries of $n_v$ in the rational basis $(\ell,k,i(f_j))$, hence integral at almost all $v$.)

\emph{Base fact (SA): strong approximation for $E^+$} (Weil \cite[Ch.~IV, \S2, Cor.~2 of Thm.~3, p.~70]{WeilBNT}: $E^++E^+_{v_0}$ is dense in
$\bbA_{E^+}$ for every place $v_0$; the form below is Neukirch's exercise \cite[Ch.~III, \S1, Exercise~1, p.~193]{Neukirch1999}, as transcribed in
\cref{p6:gf:fl:lem:nonvan}): for a finite set $V$ of places of $E^+$, a place $v_0\notin V$, given $a_v\in E^+$ ($v\in V$) and $\varepsilon>0$, there is $z\in E^+$ with
$|z-a_v|_v<\varepsilon$ for $v\in V$ and $|z|_v\le1$ for all finite $v\notin V\cup\{v_0\}$ (we use only the finite places in the conclusion). (From Weil's corollary: the set of $x\in\bbA_{E^+}$ with $|x_v-a_v|_v<\varepsilon$ for $v\in V$ and $x_w\in\mathcal O_w$
for finite $w\notin V\cup\{v_0\}$ is open and non-empty, so it contains $z+y$ with $z\in E^+$ and $y$ supported at $v_0$; $z$ is as required.) Two consequences. (SA1) \emph{$E^+$ is dense in $\prod_{v\in V}E^+_v$ for
every finite set $V$ of places} (take any finite $v_0\notin V$; $E^+$ is dense in each $E^+_v$). (SA2) \emph{$E^+ +\bbA_{\mathfrak S}$ is dense in $\bbA_{E^+}$}, where
$\bbA_{\mathfrak S}$ is the set of adeles with components $0$ outside $\mathfrak S$. Indeed, fix $v_0\in\mathfrak S$; a basic neighbourhood of $b\in\bbA_{E^+}$ is
$\{b':|b'_v-b_v|_v<\varepsilon\ (v\in V),\ b'_v-b_v\in\mathcal O_v\ (v\notin V)\}$ with $V$ finite, containing the infinite places and the finite places where $b_v$ is not
integral, and we may assume $v_0\in V$. Apply (SA) to $V\smallsetminus\{v_0\}$ and $v_0$, with $a_v\in E^+$ close to $b_v$: we get $z\in E^+$ with $|z-b_v|_v<\varepsilon$ for
$v\in V\smallsetminus\{v_0\}$ and $z\in\mathcal O_v$ for $v\notin V$. With $s\in\bbA_{\mathfrak S}$ equal to $b_{v_0}-z$ at $v_0$ and $0$ elsewhere, $z+s$ lies in the
neighbourhood.

\emph{Step 2 ($F$ is left invariant under $N_A(\bbA)$ and $\bar N_A(\bbA)$).} Let $y\in G(\bbA)$. By (SA2), applied to each of the $2m+1$ coordinates, the parameters of the
form $p=q+s$ with $q$ rational and $s$ with components $0$ outside $\mathfrak S$ are dense in $\bbA_{E^+}^{2m+1}$. For such $p$, $n(p)$ and the rational element $n(q)$
have the same components outside $\mathfrak S$, so $n(p)y$ and $n(q)y$ have too, and by \eqref{p6:gf:alt:eq:agree} and the left $G(E^+)$-invariance,
$F(n(p)y)=F(n(q)y)=F(y)$. Since $p\mapsto F(n(p)y)$ is continuous, $F(n_0y)=F(y)$ for every $n_0\in N_A(\bbA)$. The same argument applies to $\bar N_A(\bbA)$.

\emph{Step 3 (the torus).} By Step~2 and since $dn$ is the probability measure on $N_A(E)\backslash N_A(\bbA)$, $\exCT_AF=F$ on the Levi subgroup. Apply
\cref{p6:ex:prop:CTlarge} with $W'=\cV^\sharp=W_1$, $W=\cV$, both splittings equal to $A$ (the proposition applies with its $W$, $\cV$ both equal to our $W$, so its $r$
and its $n$ are both $\rk W=n-2$, and the clause ``$u=1$ or $r=n$'' allows every $u$), $s$ the empty matrix and $v^\sharp=v_1$: for all $a\in\bbA_E^\times$ and
$h\in U(W)(\bbA)$,
\begin{equation}\label{p6:gf:alt:eq:torus}
F(m(a,h))=\exCT_AF(m(a,h))=\gamma_\nu\,\Theta^{\exlg}_\nu\bigl(\mathrm{Cone}^\pm_{z_e}(v_1),\Phi^{\exstd}_\emptyset\bigr)(x_W^{-1}hx_W)=:F_0(h),
\end{equation}
which does not depend on $a$ (here $h$ is in the rational coordinates of $W$, and $x_W^{-1}hx_W$ is the same element in Part~III's coordinates). (This uses Part~VI, the proof of \cref{p6:ex:prop:CTlarge}, including the case $u\neq1$, $r=n$.)

\begin{lemma}[\NumberTag{LIN}\enspace quasi-reflections]\label{p6:gf:alt:lem:gen}
For $w\in W(E)$ with $\langle w,w\rangle\neq0$ and $\sigma\in E$ with $\sigma+\bar\sigma=\langle w,w\rangle$ let $\rho_{w,\sigma}(y)=y-w\,\sigma^{-1}\langle w,y\rangle$. Then
$\rho_{w,\sigma}\in U(W)(E^+)$, and these elements generate $U(W)(E^+)$.
\end{lemma}

\begin{proof}
$\sigma\neq0$ since $\sigma+\bar\sigma\neq0$. For $y,y'\in W(E)$, $\langle\rho y,\rho y'\rangle=\langle y,y'\rangle+\langle y,w\rangle\langle w,y'\rangle\bigl(-\sigma^{-1}-\bar\sigma^{-1}+
\langle w,w\rangle(\sigma\bar\sigma)^{-1}\bigr)=\langle y,y'\rangle$, and $\rho_{w,\sigma}$ is invertible ($\rho_{w,\sigma}(w)=-w\bar\sigma\sigma^{-1}$, and it fixes $w^\perp$).
\emph{Transitivity.} Let $y,y'\in W(E)$ with $\langle y,y\rangle=\langle y',y'\rangle=b\neq0$. If $\langle y-y',y-y'\rangle\neq0$, put $\sigma=\langle y-y',y\rangle$; then
$\sigma+\bar\sigma=2b-\langle y',y\rangle-\langle y,y'\rangle=\langle y-y',y-y'\rangle$ and $\rho_{y-y',\sigma}(y)=y-(y-y')=y'$. If $\langle y-y',y-y'\rangle=0$, then
$\langle y,y'\rangle+\langle y',y\rangle=2b$ and $\langle y+y',y+y'\rangle=4b\neq0$; the previous case with $-y'$ in place of $y'$ gives $\rho_{y+y',\sigma'}(y)=-y'$, and
$\rho_{y',b/2}(-y')=y'$. \emph{Generation}, by induction on $m$ ($m=0$: the group is trivial). A non-degenerate $W\neq0$ has a vector $f$ with
$\langle f,f\rangle\ne0$ (otherwise $\langle y,y'\rangle+\langle y',y\rangle=0$ for all $y,y'$, and replacing $y'$ by $y'\jmath$ gives $\langle y,y'\rangle=0$). For
$\gamma\in U(W)(E^+)$, transitivity gives a product $\pi$ of quasi-reflections with $\pi f=\gamma f$. Then $\pi^{-1}\gamma$ fixes $f$ and preserves the
non-degenerate space $f^\perp$ of rank $m-1$; by induction its restriction to $f^\perp$ is a product of quasi-reflections $\rho_{w,\sigma}$ of $f^\perp$
($w\in f^\perp$), and the quasi-reflection of $W$ with the same $(w,\sigma)$ fixes $f$. So $\pi^{-1}\gamma$ is a product of quasi-reflections of $W$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace three radical elements]\label{p6:gf:alt:lem:three}
Let $w\in W(E)$, $b=\langle w,w\rangle\ne0$, $\sigma\in E$ with $\sigma+\bar\sigma=b$. Choose $\tau_1\in E$ with $\tau_1+\bar\tau_1=-b$ and $\tau_1\neq-\sigma$, and put
$\tau_0=-(\sigma+\tau_1)^{-1}$, $\lambda=-(\sigma+\tau_1)\bar\sigma^{-1}$. Then
\[
u=\bar n(w,\tau_1)\;n(0,\tau_0)\;\bar n(-w\lambda,\lambda\bar\tau_1)
\]
is a product of three rational radical elements, $u\in P_A(E^+)$, and $u=n'\,m(\lambda^{-1},\rho_{w,\sigma})$ with $n'\in N_A(E^+)$.
\end{lemma}

\begin{proof}
(For $\tau_1$ take $-b/2$ or $-b/2+\jmath$.) The parameters are admissible: $\sigma+\tau_1$ is purely imaginary, as $\bar\sigma+\bar\tau_1=(b-\sigma)+(-b-\tau_1)$, so
$\tau_0+\bar\tau_0=0$; and $\lambda\bar\tau_1+\bar\lambda\tau_1=-b\lambda\bar\lambda$ is equivalent, after division by $\lambda\bar\lambda$, to
$\bar\tau_1\bar\lambda^{-1}+\tau_1\lambda^{-1}=\tau_1+\bar\tau_1$, which holds because $\lambda^{-1}=1-\tau_0\bar\tau_1$ and $\bar\lambda^{-1}=1+\tau_0\tau_1$ (from
$\sigma-b=-\bar\sigma$ and $\bar\tau_0=-\tau_0$). All three elements fix $w^\perp\cap W$ (embedded by $i$). On $\ell$: with $x_2=-\lambda$, $\tau_2=\lambda\bar\tau_1$,
\[
u\ell=\ell(1+\tau_0\tau_2)+iw\,\bigl((1+\tau_0\tau_2)+x_2\bigr)+k\bigl(\tau_1(1+\tau_0\tau_2)-b\,x_2+\tau_2\bigr),
\]
and $1+\tau_0\tau_2=1+\tau_0\lambda\bar\tau_1=\lambda$ (as $\lambda(1-\tau_0\bar\tau_1)=1$), so the $iw$-coefficient is $0$ and the $k$-coefficient is
$\lambda(\tau_1+b)+\lambda\bar\tau_1=0$. Hence $u\ell=\ell\lambda$ and $u\in P_A(E^+)$. On $iw$ modulo $\ell E$:
$u(iw)\equiv iw\,(1-\tau_0\bar x_2 b)+k\cdot(\ast)$, and as $u$ preserves $\ell^\perp$ the $k$-coefficient vanishes; $1-\tau_0\bar x_2b=1+b\tau_0\bar\lambda=1-b\sigma^{-1}$, using
$\tau_0\bar\lambda=\tau_0(1+\tau_0\tau_1)^{-1}=-\sigma^{-1}$ (equivalent to $\tau_0(\sigma+\tau_1)=-1$). So the Levi block of $u$ on $W$ is $y\mapsto y$ on $w^\perp$ and
$w\mapsto w(1-b\sigma^{-1})$, which is $\rho_{w,\sigma}$, and $u$ acts on $\ell$ by $\lambda$; the last assertion follows from \cref{p6:gf:alt:lem:parab}.
\end{proof}

\emph{Step 4 (rational Levi blocks, cut to finitely many places).} Let $Q$ be a finite set of finite places of $E^+$. Let $\Gamma_Q$ be the set of
$\gamma\in U(W)(E^+)$ for which there is $\lambda\in E^\times$ with $F(m(\lambda,\gamma)_Q\,y)=F(y)$ for all $y\in G(\bbA)$. Since $m$ and $g\mapsto g_Q$ are
homomorphisms, $\Gamma_Q$ is a subgroup. It contains every quasi-reflection $\rho_{w,\sigma}$: in \cref{p6:gf:alt:lem:three}, $u_Q$ is the product of the cut
elements $\bar n(w,\tau_1)_Q$, $n(0,\tau_0)_Q$, $\bar n(-w\lambda,\lambda\bar\tau_1)_Q$, which are radical elements with cut parameters, so $F(u_Qy)=F(y)$ by Step~2;
and $u_Q=n'_Q\,m(\lambda^{-1},\rho_{w,\sigma})_Q$ with $n'_Q\in N_A(\bbA)$, so $F(m(\lambda^{-1},\rho_{w,\sigma})_Qy)=F(n'_Qm(\lambda^{-1},\rho_{w,\sigma})_Qy)=F(u_Qy)=F(y)$.
By \cref{p6:gf:alt:lem:gen}, $\Gamma_Q=U(W)(E^+)$. With $y=1$ and $m(\lambda,\gamma)_Q=m(\lambda_Q,\gamma_Q)$, \eqref{p6:gf:alt:eq:torus} gives
\begin{equation}\label{p6:gf:alt:eq:ratcut}
F_0(\gamma_Q)=F(m(\lambda_Q,\gamma_Q))=F(1)\qquad(\gamma\in U(W)(E^+)).
\end{equation}

\begin{lemma}[\NumberTag{ALG}\enspace weak approximation]\label{p6:gf:alt:lem:weak}
Let $(J',x')$ be a space of rank $r$ and $V$ a finite set of places of $E^+$. Then $U(J')(E^+)$ is dense in $\prod_{v\in V}U(J')(E^+_v)$.
\end{lemma}

\begin{proof}
For an $E^+$-algebra $R$ let $\mathfrak u(R)=\{\Xi\in M_r(E_R):\Xi^{\mathsf H}J'+J'\Xi=0\}$; it is the fixed space of the $E^+$-linear involution
$\Xi\mapsto-J'^{-1}\Xi^{\mathsf H}J'$ of $M_r(E)$, tensored with $R$, so an $E^+$-basis of $\mathfrak u(E^+)$ is an $E^+_v$-basis of $\mathfrak u(E^+_v)$. For
$\Xi\in\mathfrak u(R)$ with $1+\Xi$ invertible put $\mathrm{cay}(\Xi)=(1-\Xi)(1+\Xi)^{-1}$. Using $(1-\Xi^{\mathsf H})J'=J'(1+\Xi)$ and $(1+\Xi^{\mathsf H})J'=J'(1-\Xi)$,
$\mathrm{cay}(\Xi)^{\mathsf H}J'\mathrm{cay}(\Xi)=(1+\Xi^{\mathsf H})^{-1}J'(1+\Xi)(1-\Xi)(1+\Xi)^{-1}=(1+\Xi^{\mathsf H})^{-1}J'(1-\Xi)=J'$, so $\mathrm{cay}(\Xi)\in U(J')(R)$.
Conversely, for $g\in U(J')(R)$ with $1+g$ invertible, $\Xi=(1-g)(1+g)^{-1}$ lies in $\mathfrak u(R)$ (as $(1\pm g^{\mathsf H})J'=J'(1\pm g^{-1})$, one finds
$\Xi^{\mathsf H}J'=J'(1+g)^{-1}(g-1)=-J'\Xi$), $1+\Xi=2(1+g)^{-1}$ is invertible and $\mathrm{cay}(\Xi)=g$. Both maps are continuous where defined. Let $O_v\subset
U(J')(E^+_v)$ ($v\in V$) be non-empty open sets. \emph{Each $O_v$ contains $h_v$ with $1+h_v$ invertible:} take $h\in O_v$; for $\xi\in E^+_v$ near $0$ put
$\zeta_\xi=(1-\xi\jmath)(1+\xi\jmath)^{-1}\in E_v$; then $\zeta_\xi\bar\zeta_\xi=1$ ($\bar\jmath=-\jmath$), so $\zeta_\xi h\in U(J')(E^+_v)$, and $\zeta_\xi h\in O_v$ for $\xi$ small.
In each factor $E_w$ of $E_v$ ($w\mid v$) the polynomial $\det(1+Zh_w)$ has constant term $1$, hence at most $r$ roots, and $\xi\mapsto(\zeta_\xi)_w$ is injective
($\jmath_w\neq0$); so $1+\zeta_\xi h$ is invertible for all but finitely many small $\xi$. \emph{Approximation:} $\mathrm{cay}^{-1}(O_v\cap\{1+g\text{ invertible}\})$ is an open
neighbourhood of $\mathrm{cay}^{-1}(h_v)$ in $\mathfrak u(E^+_v)$. By (SA1), applied to the coordinates in an $E^+$-basis of $\mathfrak u(E^+)$, some $\Xi\in\mathfrak u(E^+)$
lies in all these neighbourhoods. Then $\det(1+\Xi)\in E$ is non-zero (its image in $E_v$ is invertible), $\gamma=\mathrm{cay}(\Xi)\in U(J')(E^+)$, and $\gamma\in O_v$ for
every $v\in V$.
\end{proof}

\emph{Step 5 (Levi points cut to finitely many places).} Let $Q$ be a finite set of finite places, $a\in\bbA_E^\times$, $h\in U(W)(\bbA)$. By
\eqref{p6:gf:alt:eq:torus}, $F(m(a,h)_Q)=F(m(a_Q,h_Q))=F_0(h_Q)=F(m(1,h_Q))$. The map $(h_v)_{v\in Q}\mapsto F(m(1,h_Q))$ on $\prod_{v\in Q}U(W)(E^+_v)$ is
continuous (the embedding of $\prod_{v\in Q}G(E^+_v)$ into $G(\bbA)$ with components $1$ elsewhere is continuous, $Q$ being finite), and by
\eqref{p6:gf:alt:eq:ratcut} it equals $F(1)$ at the points $(\gamma_v)_{v\in Q}$, $\gamma\in U(W)(E^+)$, which are dense by \cref{p6:gf:alt:lem:weak} (for the space
$W$). Hence
\begin{equation}\label{p6:gf:alt:eq:levicut}
F(m(a,h)_Q)=F(1)\qquad(a\in\bbA_E^\times,\ h\in U(W)(\bbA),\ Q\text{ finite}).
\end{equation}

\begin{lemma}[\NumberTag{LIN}\enspace Iwasawa decomposition for the line]\label{p6:gf:alt:lem:iwasawa}
For every finite place $v$ of $E^+$, $G(E^+_v)=P_A(E^+_v)\,K_v$.
\end{lemma}

\begin{proof}
Let $\mathcal R=\mathcal O_E\otimes\mathcal O_{E^+_v}$ (Part~III, \xlab{p3:gf:lem:hermbasis}) and $\mathfrak o=\mathcal O_{E^+_v}$. \emph{The frame.} Let $e_1,\dots,e_m$ be the
columns of $i\,x_{W,v}$ (the adapted frame of $W$ at $v$). Since $A$ is adapted, the frame $(\ell,k,e_1,\dots,e_m)$ is integral at $v$, i.e.\ its vectors lie in
$L_v$, and its Gram matrix is $H_0=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)\oplus1_m\in\GL_n(\mathcal R)$ ($x_W^{\mathsf H}J_Wx_W=1$ at finite places). So the lattice
$M$ it spans is unimodular, $M\subseteq L_v$, and $L_v=L_v^\#\subseteq M^\#=M$; thus it is an $\mathcal R$-basis of $L_v$.
\emph{An isotropic primitive vector.} Let $g\in G(E^+_v)$ and $y_0=g^{-1}\ell$, which is non-zero in each factor $E_w$ of $E_v$. Multiplying by a suitable
$c\in E_v^\times$ we get $y=y_0c$ whose coordinates $Y\in E_v^n$ in the frame are integral and, in each factor, not all in the maximal ideal. Then
$\bar Y^{\mathsf T}$ has, in each factor, a unit entry, so there is $B\in\mathcal R^n$ with $\bar Y^{\mathsf T}B=1$; the vector $z$ with coordinates $H_0^{-1}B$
lies in $L_v$ and $\langle y,z\rangle=\bar Y^{\mathsf T}H_0H_0^{-1}B=1$. As $L_v$ is unimodular, $\langle z,z\rangle\in\mathcal R\cap E^+_v=\mathfrak o$; by
\xlab{p3:gf:lem:hermbasis}(i) there is $d\in\mathcal R$ with $d+\bar d=\langle z,z\rangle$. Put $\ell'=y$, $k'=z-yd$. Then $\ell'$ is isotropic ($y\in g^{-1}\ell E_v$),
$\langle k',k'\rangle=\langle z,z\rangle-d-\bar d=0$ and $\langle\ell',k'\rangle=1$.
\emph{Complement.} $M'=\ell'\mathcal R\oplus k'\mathcal R$ is unimodular, so $w\mapsto w-\ell'\langle k',w\rangle-k'\langle\ell',w\rangle$ maps $L_v$ onto
$L'=L_v\cap M'^\perp$ and $L_v=M'\oplus L'$ orthogonally. $L'$ is finitely generated and torsion-free over each factor of $\mathcal R$ and spans $M'^\perp\otimes E_v$,
which is free of rank $m$ over each factor; so $L'$ is free of rank $m$, and its Gram matrix has unit determinant (that of $L_v$ is a unit). By
\xlab{p3:gf:lem:hermbasis}(iii), $L'$ has an orthonormal basis $e'_1,\dots,e'_m$. The $E_v$-linear map $\kappa$ with $\ell\mapsto\ell'$, $k\mapsto k'$,
$e_j\mapsto e'_j$ maps a basis of $L_v$ with Gram matrix $H_0$ to a basis of $L_v$ with Gram matrix $H_0$; so $\kappa\in K_v$. Since $\kappa\ell=y\in g^{-1}\ell E_v$,
$g\kappa$ stabilises $\ell E_v$, and $g=(g\kappa)\kappa^{-1}\in P_A(E^+_v)K_v$.
\end{proof}

\emph{Step 6 (conclusion).} Let $\mathcal D=\{\gamma y:\gamma\in G(E^+),\ y\in G(\bbA),\ y_v=1\text{ at the infinite places}\}$. It is dense in $G(\bbA)$: given $g$ and a
neighbourhood $g\,(U_\infty\times U_f)$, \cref{p6:gf:alt:lem:weak} (for $W_1$, $V$ the infinite places) gives $\gamma$ with $\gamma_\infty\in g_\infty U_\infty$, and
$\gamma y$ with $y_f=\gamma_f^{-1}g_f$ lies in the neighbourhood. Let $\gamma y\in\mathcal D$. Let $T$ be the finite set of finite places with $y_v\notin K_v$. By
\cref{p6:gf:alt:lem:iwasawa}, $y_v=p_v\kappa_v$ ($v\in T$) with $p_v\in P_A(E^+_v)$, $\kappa_v\in K_v$, and by \cref{p6:gf:alt:lem:parab} $p_v=n_{0,v}m(a_v,h_v)$. Let $p$, $n_0$,
$m(a,h)$ be the elements with these components at $v\in T$ and $1$ elsewhere ($a_v=1$, $h_v=1$ off $T$), so $p=n_0\,m(a,h)_T$, $n_0\in N_A(\bbA)$. Then
$\kappa=p^{-1}y$ has components $\kappa_v$ at $T$, $y_v\in K_v$ at the other finite places and $1$ at the infinite ones; write $\kappa=\kappa_{\mathfrak S}\kappa'$ with
$\kappa'_v=1$ for $v\in\mathfrak S$. By Step~1 (left $G(E^+)$-invariance; right invariance under $\kappa'$ and under $\kappa_{\mathfrak S}$), Step~2 and
\eqref{p6:gf:alt:eq:levicut},
\[
F(\gamma y)=F(y)=F(p\,\kappa_{\mathfrak S}\kappa')=F(p)=F(n_0\,m(a,h)_T)=F(m(a,h)_T)=F(1).
\]
So $F=F(1)$ on the dense set $\mathcal D$, and $F$ is constant by continuity.

\emph{Dependencies, exactly.} \Cref{p6:ex:prop:difference} (Part~VI, proved) for Step~1; \cref{p6:ex:prop:CTlarge} (Part~VI, with what it
inherits, including the clause $u\ne1$, $r=n$) for Step~3; Part~III's \xlab{p3:def:space}, \xlab{p3:def:weildata} (the element $\jmath$) and
\xlab{p3:gf:lem:hermbasis}(i),(iii) (proved; it uses that $E/E^+$ is unramified at every finite place); strong approximation for the field $E^+$ (Weil's corollary and Neukirch's exercise, read). No other base item:
the strong approximation theorem for $SU$ is not used, nor (BV2) or (BV4) of Part~VI (\cref{p6:gf:alt:lem:weak,p6:gf:alt:lem:iwasawa} prove
what is needed here).
\emph{Relation to the formalisation.} The route is the formalisation's: invariance under two opposite radicals by additive strong approximation, rational Levi
points through products of three radical elements and generation by quasi-reflections, weak approximation, Iwasawa. It differs in the generation step (here
induction along an orthogonal basis with anisotropic quasi-reflections only, there a Witt theorem for frames), in the explicit triple (chosen here for the
\TheDocumentPossessive{} conventions) and in weak approximation (Cayley transform plus (SA1), as in Part~IV's argument).
 \end{proof}

\begin{remark}[Approximation through unipotent radicals]\label{p6:gf:rem:VI20route}
The proof takes this route: additive approximation in the unipotent radicals of the parabolic of the line and of its opposite (Step~2), rational
Levi blocks from products of three radical elements and generation of $U(W)(E^+)$ by quasi-reflections (\cref{p6:gf:alt:lem:three,p6:gf:alt:lem:gen}),
weak approximation through the Cayley map (\cref{p6:gf:alt:lem:weak}), and the local Iwasawa decomposition for a line (\cref{p6:gf:alt:lem:iwasawa}).
An alternative, about one page if written out, would use the strong approximation theorem of Kneser and Platonov (see Platonov--Rapinchuk
\cite{PlatonovRapinchuk1994}) for $SU(W_1)$, which is simply connected and absolutely almost simple, with $SU(W_1)(E^+_v)$ not compact for
$v\in\mathfrak S\neq\emptyset$ ($W_1$ contains a hyperbolic plane): that theorem would make the function $F$ of the proof right invariant under
$SU(W_1)(\bbA)$, $F$ would then depend only on the determinant, and Step~3 with a local computation of the elements $\bar a\,a^{-1}$ would give the
constancy. It is not written out here, and no step of \ThisDocument{} rests on it. The longer route is taken because its only external input for the approximation,
strong approximation for the field $E^+$ (SA), is Weil's corollary (opened), in the form of Neukirch's exercise, whereas the alternative adds a deep theorem whose source was not opened. The formal proof takes the same route, with the differences listed at the end of the proof.
\end{remark}

\begin{proposition}[\AnalysisTag{ANA}\enspace the top of the tower]\label{p6:ex:prop:top}
Let $X$, $W_1$, $W$, $\cV'$ be spaces, $\rk W_1$ even, $D$ an adapted splitting of $X$ over $W_1$ along an index set $b$ with $\#b=\rk\cV'$, $\bar D$
the opposite splitting, $D_1$ an adapted splitting of $W_1$ over $W$ along one line, $I_X=b\sqcup(b\sqcup I_{W_1})$ and $\mu\colon\Phi\to\Z$. Let
$v$ be a rapidly decreasing real datum of $(W_1,\cV')$ and $v_1$ one of $(W_1,W_1)$. Then there are rapidly decreasing $x$ of $(X,\cV'\oplus W_1)$
and $x'$ of $(X,\cV')$ such that the zero term of $x'$ along $\bar D$ (\cref{p6:gf:top:def:slice}) is $v$, and $(x,x',r_{W_1}(\cdot,v_1))$ satisfy the standard exchange
identity for $(X,\cV'\oplus W_1,\cV')$.
\end{proposition}
(Comparing Fourier coefficients along the Siegel parabolic, as below, is the method of Rallis's proof of the Siegel--Weil formula in
the anisotropic case \cite[Introduction, pp.~xi--xii]{Rallis1987}; here it is applied to theta integrals of characters.)

\begin{proof}
\emph{Idea of the proof.} Both sides are expanded in the mixed model of the splitting $D$: the theta kernel of $(X,V)$ is a sum, over rational
frames $x$ of $V$ of size $p=\#b$, of \emph{terms}, each a theta kernel of $(W_1,V)$ applied to the slice of the datum at $x$. The centre coefficient at
$T$ keeps the frames of Gram matrix $T$; they form one rational orbit (Witt), and the coefficient unfolds to an integral over the stabiliser of one
frame. On the small side the stabiliser is trivial. On the large side it is $U(W_1)$, and the real datum $x$ is built (by a smooth form of Witt's
theorem) so that its slices are, up to an explicit scalar, unitary translates of a product $v\boxtimes v_1$; integrating the term over $[U(W_1)]$
then splits off the equal-rank theta integral of $(W_1,W_1)$, which is the constant $\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)$
(\cref{p6:ex:lem:constant}), and what remains is the small term. The coefficients at indices not represented by the signs of $\cV'$ vanish
because the slices of $x$ are supported on frames whose Gram matrix has the signs of $\cV'$. \Cref{p6:ex:prop:difference,p6:ex:prop:vanishing} then
turn the equality of coefficients into the identity.

\emph{Relation to the literature.} (1) Comparing Fourier coefficients along a Siegel-type parabolic of two automorphic functions built from
theta series is Rallis's method in the anisotropic Siegel--Weil formula \cite[Introduction, pp.~xi--xii]{Rallis1987}; the unfolding of a Fourier
coefficient of a theta integral to an integral over the stabiliser of one frame is the standard computation of Fourier coefficients of theta
lifts (in the formulation of the mixed model, Kudla \cite{Kudla1984}). (2) Here the lifted objects are characters, the
two theta integrals are on groups of different rank with ramified data at $S$, and the real datum of the larger side is constructed so that the
stabiliser integral factors; the constants are made explicit. (3) The adapted statements are \cref{p6:gf:top:terms} (expansion; proof in Part~VI),
\cref{p6:gf:top:support,p6:gf:top:period} (proved below).

\emph{Route.} This follows the compact formal proof (top lemma and the period form of the identity); it differs from it in two places:
the smooth Witt lemma is proved by an explicit formula (square roots of Gram matrices) instead of the inverse function
theorem, and the projection of $e_0$ to the span of a frame is formed with the true inverse of the Gram matrix (so that it depends only on the span).
The vanishing at indices of type~(ii) is by support of the real slices, as in the formal proof; an ``invariant Fock functional'' argument is not
needed here.

\medskip\noindent\textbf{Notation for this proof}\par
$p=\#b=\rk\cV'$, $n_1=\rk W_1=2j$, $m=\rk X=2p+n_1$ (even), $V=\cV'\oplus W_1$, $r=\rk V=p+n_1$. We use the conventions of the proof of
\cref{p6:ex:prop:vanishing} (frame coordinates of $X$, frames $k,l,i$ of $D$, centre $z(\sigma)$, Levi points $m(q,g)$, $\ell_S=(k^*\varepsilon)_S$,
$\Psi_0=\Psi^{\exstd}_{\ell_S}$). Points of $P_D(\bbA)$ are written $\xi=n\,m(q,g)$ with $n\in N_D(\bbA)$, $q\in\exGL_p(\bbA_E)$, $g\in U(W_1)(\bbA)$.
For a space $U$ we write $\varepsilon_U$ for its frame-coordinate form ($\exdiag(\varepsilon_U)$ at the infinite places, $1$ at the finite ones). In frame
coordinates $V$ has the form $\varepsilon_V=\exdiag(\varepsilon_{\cV'},\varepsilon_{W_1})$; put
\[
e_0=\begin{pmatrix}1_p\\0\end{pmatrix}\in\exMat{r}{p},\qquad H=\{\exdiag(u,l):u\in U(\cV'),\ l\in U(W_1)\}\subset G=U(V),
\]
$K_V=G(\bbA_f)\cap\exGL_r(\exO)$, and $G_\infty,H_\infty$ for the groups of real points. Let $\hat\alpha$ be the \emph{normalising idele}: finite part the
Weil idele $\alpha$, component $s_\tau=(2\pi\,\Im\tau(\jmath))^{-1/2}>0$ at $\tau\in\Phi$ (this is the idele of the formal proof; outside the definition of the real slices, \cref{p6:gf:top:def:slice}, only $s_\tau\in\R^\times$ is used below).
For $\cV'$ with Gram matrix $J'=J_{\cV'}$ and frame $x_{\cV'}$ put
\[
a=\det(\hat\alpha\,x_{\cV'})\in\bbA_E^\times,\qquad B=B(q)=\hat\alpha^{-1}x_{\cV'}^{-1}q\in\exGL_p(\bbA_E)\qquad(q\in\exGL_p(\bbA_E)).
\]
For a character $\nu$ of $[U(1)]$ let $\tilde\nu(z)=\nu(z/\bar z)$ ($z\in\bbA_E^\times$), a Hecke character of $E$. If $\nu$ has weight $\mu$, then for $z\in(\C^\times)^\Phi$
(read as an idele with finite part $1$) $\tilde\nu(z)=\prod_\tau(z_\tau/\bar z_\tau)^{\mu(\tau)}$, and for $z\in U(1)(\bbA)$, $\tilde\nu(z)=\nu(z^2)=\nu(z)^2$. Absolute
values $|z|$ of ideles are the adelic ones, $|z|=\prod_\tau|z_\tau|^2$ for $z\in(\C^\times)^\Phi$. Put $\mu^+=\max(\mu,0)$ (pointwise). If $\mu(\tau)\le0$ for some
$\tau$, there is no split tame character of weight $\mu$ (\cref{p6:ex:ss:laws}) and only the rapid decay and the zero term have content; the construction
below covers this case as well.

\emph{The test points.} For $q\in\exGL_p(\bbA_E)$ the lattice $\alpha^{-1}q_f\exO^{\,p}$ is unimodular for $J'$ if and only if there is $k_q\in\exGL_p(\exO)$
with $(B_fk_q)^*(B_fk_q)=1$. Indeed $x_{\cV',f}^{-1}$ carries the form $J'$ to the form $1$ ($x_{\cV',f}^*J'x_{\cV',f}=1$) and $\alpha^{-1}q_f\exO^{\,p}$ to
$B_f\exO^{\,p}$; a lattice is unimodular for $1$ iff it has an orthonormal basis (Part~IV, \xlab{IV:gf:A3local}(vi), place by place; the converse is
clear), and two bases of $B_f\exO^{\,p}$ differ by an element of $\exGL_p(\exO)$. We call such $q$ \emph{test parameters}. For a test parameter
$\beta:=B_fk_q$ satisfies $\beta^*\beta=1$, i.e.\ $\beta\in U(\cV')(\bbA_f)$ in frame coordinates.

\medskip\noindent\textbf{Base items and the expansion in the mixed model}\par
\begin{enumerate}[label=(TB\arabic*)]
\item (\emph{Witt's extension theorem.}) Every isometry between subspaces of a regular hermitian space over $E$ extends to an isometry of the whole
space: Scharlau \cite[Ch.~7, \S9, Thm.~9.1, p.~265]{Scharlau1985} (for a regular quadratic space over a skew field $K$ with involution in the
situation of \S\S6--7 there; hermitian forms over $E/E^+$, $K=E$, are the case of $1$-hermitian forms in characteristic $\neq2$, p.~268).
\item (\emph{Integration in stages.}) For a locally compact unimodular group $G$ with a countable basis of open sets, a closed unimodular subgroup $H$,
a subgroup $\Gamma\subset H$ discrete in $G$, and Haar measures on $G$, $H$ (counting measure on $\Gamma$), the measure on $H\backslash G$ of
\cref{p6:gf:quot:main}(a) is invariant under right translations, and it is the only measure with the unfolding property \cref{p6:gf:quot:main}(b);
$\int_{\Gamma\backslash G}\phi=\int_{H\backslash G}\int_{\Gamma\backslash H}\phi(\eta h)\,d\eta\,d\dot h$ for $\phi\ge0$ measurable (Borel and left $\Gamma$-invariant on $G$) or
$\phi$ integrable on $\Gamma\backslash G$; the measure is finite on the images of compact sets and charges every non-empty open set. (\Cref{p6:gf:quot:main}(a)--(f),
proved below; the groups used here satisfy its hypotheses by the paragraph after its proof.)
\end{enumerate}
\begin{lemma}[\AnalysisTag{ANA}\enspace Quotient measures and integration in stages]\label{p6:gf:quot:main}
Let $G$ be a locally compact (Hausdorff) group with a countable basis of open sets, $dg$ a left Haar measure on $G$, and $H$ a closed subgroup with a
non-zero Borel measure $dh$ that is finite on compact sets, positive on non-empty open sets, and invariant under left translations, right
translations and inversion. Let $\varpi:G\to H\backslash G$, $g\mapsto Hg$. A function on $H\backslash G$ is identified with a left $H$-invariant
function on $G$ and called \emph{measurable} if it is Borel on $G$; a set $B\subset H\backslash G$ is measurable if $\varpi^{-1}(B)$ is a Borel set
(so every Borel set of the quotient space, in particular every open set, is measurable). A \emph{cutoff} is a Borel function $\lambda:G\to[0,\infty)$ with
$\int_H\lambda(hg)\,dh=1$ for every $g\in G$.
\begin{enumerate}[label=(\alph*)]
\item Cutoffs exist. For a cutoff $\lambda$ and measurable $B$ put $\dot\mu(B)=\int_G\lambda(g)\,\mathbf 1_B(\varpi(g))\,dg$; then $\dot\mu$ is a measure,
$\int_{H\backslash G}F\,d\dot g:=\int F\,d\dot\mu=\int_G\lambda F\,dg$ for measurable $F\ge0$, and $\dot\mu$ does not depend on $\lambda$.
\item \emph{(Unfolding.)} For Borel $f:G\to[0,\infty]$ the function $Pf(g)=\int_Hf(hg)\,dh$ is a measurable function on $H\backslash G$, and
$\int_{H\backslash G}Pf\,d\dot g=\int_Gf\,dg$. If $f\in L^1(G)$, then $P|f|<\infty$ $\dot\mu$-almost everywhere and the same identity holds. $\dot\mu$ is the only
measure on the measurable sets of $H\backslash G$ with the first property.
\item \emph{(Invariance.)} Let $a\in G$ normalise $H$, with $\int_H\varphi(a^{-1}ha)\,dh=\int_H\varphi\,dh$ for Borel $\varphi\ge0$ on $H$ (for instance,
$a$ commutes with $H$). Then $\int_{H\backslash G}F(ag)\,d\dot g=\int_{H\backslash G}F\,d\dot g$ for measurable $F\ge0$ and for $F$ integrable on $H\backslash G$ (apply the first case to
the four non-negative parts). If $dg$ is also right invariant ($G$ unimodular), then $\int_{H\backslash G}F(gx)\,d\dot g=\int_{H\backslash G}F\,d\dot g$ for all $x\in G$,
for the same $F$.
\item $\dot\mu(\varpi(C))<\infty$ for every compact $C\subset G$.
\item $\dot\mu(\varpi(U))>0$ for every non-empty open left $H$-invariant $U\subset G$. Hence a continuous $F\ge0$ on $H\backslash G$ with $\int F\,d\dot g=0$
vanishes identically.
\item \emph{(Integration in stages.)} Let $\Gamma\subset H$ be a subgroup that is discrete in $G$, with counting measure, and give $\Gamma\backslash G$ and
$\Gamma\backslash H$ the measures of (a) for $(G,dg)$ and $(H,dh)$. For Borel left $\Gamma$-invariant $\phi:G\to[0,\infty]$, $g\mapsto\int_{\Gamma\backslash H}\phi(\eta g)\,d\eta$
is a measurable function on $H\backslash G$ and
\[
\int_{\Gamma\backslash G}\phi\,d\dot g=\int_{H\backslash G}\int_{\Gamma\backslash H}\phi(\eta g)\,d\eta\,d\dot g .
\]
If $\int_{\Gamma\backslash G}|\phi|<\infty$, the inner integral converges absolutely for $\dot\mu$-almost every $\dot g$ and the identity holds. If $H$ is
itself discrete with counting measure, the measure on $\Gamma\backslash H$ is the counting measure of the cosets.
\item \emph{(Unimodularity.)} If $\Gamma\subset G$ is a discrete subgroup and $\Gamma\backslash G$ has finite measure for the measure of (a), then $dg$ is
right invariant.
\item \emph{(Products.)} Let $(Y,dy)$ be a $\sigma$-finite measure space and $F\ge0$ a function on $G\times Y$, measurable for the product of the Borel
$\sigma$-algebra of $G$ and that of $Y$, and left $H$-invariant in the first variable. Then $\int_{H\backslash G}\int_YF\,dy\,d\dot g=\int_Y\int_{H\backslash G}F\,d\dot g\,dy$; the
same holds, with absolutely convergent inner integrals almost everywhere, if one side is finite for $|F|$ (Fubini). If $G=G_1\times G_2$, $H=H_1\times H_2$,
$dg=dg_1\,dg_2$ and $dh=dh_1\,dh_2$, where $(G_i,dg_i)$ and $(H_i,dh_i)$ satisfy the hypotheses, then the measure on $H\backslash G$ is the product of those on the
$H_i\backslash G_i$: $\int_{H\backslash G}F\,d\dot g=\int_{H_1\backslash G_1}\int_{H_2\backslash G_2}F(g_1,g_2)\,d\dot g_2\,d\dot g_1$ for measurable $F\ge0$ and for
integrable $F$ on $H\backslash G$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Tools.} $G$ is $\sigma$-compact (a countable basis of relatively compact open sets exists) and so is $H$; Haar measures are finite on compact sets
and positive on non-empty open sets \cite[Prop.~1-7(iii), p.~10]{RamakrishnanValenza1999} (there a locally compact group is Hausdorff by definition,
p.~8, and a Haar measure is a non-zero invariant Radon measure, p.~10), hence $dg$ and $dh$ are $\sigma$-finite. As $H$ and $G$ have countable bases,
the Borel sets of $H\times G$ are generated by products of Borel sets, so $(h,g)\mapsto f(hg)$ and $(h,g)\mapsto f(h^{-1}g)$ are Borel on $H\times G$ for
Borel $f$, and Tonelli's theorem applies to them. Nothing else from integration theory is used. No Riesz representation theorem is invoked here; it enters
only through the cited Thm.~1-8 (and Prop.~5-5) of Ramakrishnan--Valenza. In (a)--(f) and (h) only the following properties of $dg$ are used: left invariance,
finiteness on compact sets and positivity on non-empty open sets; (a)--(c), (f) and (h) therefore hold verbatim for $(H,dh)$ in place of $(G,dg)$. The Radon
property enters only in (g).

(a) Let $K_1\subset K_2\subset\dots$ be compact sets with union $G$ and $t_n(g)=\int_H\mathbf 1_{K_n}(hg)\,dh=dh(H\cap K_ng^{-1})$. It is finite
($H\cap K_ng^{-1}$ is compact), Borel in $g$ (Tonelli), and $t_n(hg)=t_n(g)$ for $h\in H$ (right invariance of $dh$). The sets
$\{h:hg\in K_n\}$ increase to $H$ and $dh\ne0$, so $n(g)=\min\{n:t_n(g)>0\}$ exists; it is Borel and left $H$-invariant. Then
$\lambda(g)=\mathbf 1_{K_{n(g)}}(g)/t_{n(g)}(g)$ is a cutoff: $\int_H\lambda(hg)\,dh=t_{n(g)}(g)^{-1}\int_H\mathbf 1_{K_{n(g)}}(hg)\,dh=1$. That $\dot\mu$ is a measure is
monotone convergence. Independence of $\lambda$ follows from (b): for a second cutoff $\lambda'$ and measurable $F\ge0$,
$\int_G\lambda'F\,dg=\int_{H\backslash G}P(\lambda'F)\,d\dot g=\int_{H\backslash G}F\cdot P\lambda'\,d\dot g=\int_{H\backslash G}F\,d\dot g$, since $P(\lambda'F)=F\cdot P\lambda'$
and $P\lambda'=1$.

(b) $Pf$ is Borel by Tonelli and left $H$-invariant by right invariance of $dh$. By Tonelli, left invariance of $dg$ (substitute $g\mapsto h^{-1}g$),
Tonelli again and inversion invariance of $dh$,
\[
\int_G\lambda(g)\!\int_Hf(hg)\,dh\,dg=\int_H\!\int_G\lambda(h^{-1}g)f(g)\,dg\,dh=\int_Gf(g)\!\int_H\lambda(h^{-1}g)\,dh\,dg=\int_Gf(g)\,dg .
\]
For $f\in L^1(G)$ apply this to $|f|$, so $\int P|f|\,d\dot g<\infty$, and then to the four non-negative Borel functions $\le|f|$ whose combination
with coefficients $\pm1,\pm i$ is $f$. If a measure $\dot\mu'$ has the first property, then $\dot\mu'(B)=\int P(\lambda\cdot\mathbf 1_B\circ\varpi)\,d\dot\mu'=\int_G\lambda\,\mathbf 1_B\circ\varpi\,dg=\dot\mu(B)$.

(c) $g\mapsto F(ag)$ is left $H$-invariant, as $F(ahg)=F((aha^{-1})ag)$. The function $\lambda_a(g)=\lambda(a^{-1}g)$ is a cutoff:
$\int_H\lambda(a^{-1}hg)\,dh=\int_H\lambda((a^{-1}ha)a^{-1}g)\,dh=\int_H\lambda(ha^{-1}g)\,dh=1$. By left invariance of $dg$ and (a),
$\int_G\lambda(g)F(ag)\,dg=\int_G\lambda_a(g)F(g)\,dg=\int_{H\backslash G}F\,d\dot g$. Likewise $g\mapsto\lambda(gx^{-1})$ is a cutoff, and if $dg$ is right
invariant, $\int_G\lambda(g)F(gx)\,dg=\int_G\lambda(gx^{-1})F(g)\,dg=\int_{H\backslash G}F\,d\dot g$.

(d) Cover $C$ by finitely many relatively compact open sets; their union $U$ has $dg(U)<\infty$. The set $\varpi(C)$ is measurable ($\varpi^{-1}\varpi(C)=HC$ is
closed). $P\mathbf 1_U$ is lower semicontinuous: if $g_k\to g$, then $\liminf_k\mathbf 1_U(hg_k)\ge\mathbf 1_U(hg)$ for every $h$ ($U$ is open), and Fatou's
lemma applies (sequences suffice, $G$ having a countable basis). For $c\in C$, $\{h\in H:hc\in U\}$ is a non-empty open subset of $H$, so $P\mathbf 1_U(c)>0$.
Hence $P\mathbf 1_U\ge m>0$ on $C$ (a lower semicontinuous function attains its minimum on a compact set), so on $HC$, and by (b) $\dot\mu(\varpi(C))\le m^{-1}\int P\mathbf 1_U\,d\dot g=m^{-1}dg(U)<\infty$.

(e) Let $C\subset U$ be a compact neighbourhood of a point of $U$; $dg(C)>0$. $P\mathbf 1_C(g)$ vanishes unless $Hg$ meets $C$, which implies $g\in U$;
for $g=h_1c$ ($h_1\in H$, $c\in C$) it equals $P\mathbf 1_C(c)=dh(H\cap Cc^{-1})\le M:=dh(H\cap CC^{-1})<\infty$. By (b),
$0<dg(C)=\int P\mathbf 1_C\,d\dot g\le M\,\dot\mu(\varpi(U))$ ($\varpi(U)$ is measurable, as $\varpi^{-1}\varpi(U)=U$). For the second sentence take $U=\{F>0\}$:
if it were non-empty, $\int F\,d\dot g\ge\int_{\varpi(U)}F\,d\dot g>0$.

(f) $\Gamma$ is closed in $G$ (a discrete subgroup of a Hausdorff topological group is closed, \cite[Prop.~1-6, p.~8]{RamakrishnanValenza1999}), hence in $H$, and the counting measure has all the properties required of $dh$. Let $\lambda_\Gamma$
be a cutoff for $\Gamma\subset G$ and $f=\lambda_\Gamma\phi$. For fixed $g$ apply (b) to $\Gamma\subset H$ and $h\mapsto f(hg)$:
$\int_Hf(hg)\,dh=\int_{\Gamma\backslash H}\sum_{\gamma\in\Gamma}\lambda_\Gamma(\gamma\eta g)\phi(\gamma\eta g)\,d\eta=\int_{\Gamma\backslash H}\phi(\eta g)\,d\eta$. So the inner integral
is $Pf(g)$, measurable on $H\backslash G$ by (b), and by (a), (b) for $H\subset G$:
$\int_{\Gamma\backslash G}\phi\,d\dot g=\int_Gf\,dg=\int_{H\backslash G}Pf\,d\dot g$. In the integrable case apply this to $|\phi|$ and to the four non-negative parts of $\phi$.
If $H$ is discrete, the indicator of a set of representatives of $\Gamma\backslash H$ is a cutoff, which gives the last sentence.

(g) For $x\in G$, $B\mapsto dg(Bx)$ is a left Haar measure, so $dg(Bx)=\Delta(x)\,dg(B)$ with $\Delta(x)>0$ by uniqueness
\cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}. With $\lambda$ a cutoff for $\Gamma$, $g\mapsto\lambda(gx^{-1})$ is one too, so by (a)
$\dot\mu(\Gamma\backslash G)=\int_G\lambda(gx^{-1})\,dg=\Delta(x)\int_G\lambda\,dg=\Delta(x)\,\dot\mu(\Gamma\backslash G)$. As $0<\dot\mu(\Gamma\backslash G)<\infty$ (by (e) and the
hypothesis), $\Delta(x)=1$.

(h) Let $\lambda$ be a cutoff. The function $g\mapsto\int_YF(g,y)\,dy$ is Borel (Tonelli) and left $H$-invariant, and $(g,y)\mapsto\lambda(g)F(g,y)$ is measurable
on $G\times Y$; by (a), Tonelli's theorem on $G\times Y$ ($dg$ and $dy$ are $\sigma$-finite) and (a) again,
$\int_{H\backslash G}\int_YF\,dy\,d\dot g=\int_G\lambda(g)\int_YF(g,y)\,dy\,dg=\int_Y\int_G\lambda(g)F(g,y)\,dg\,dy=\int_Y\int_{H\backslash G}F(\cdot,y)\,d\dot g\,dy$. In the integrable case
apply this to $|F|$ and to the four non-negative parts of $F$. For products, let $\lambda_i$ be cutoffs for $H_i\subset G_i$; then $\lambda(g_1,g_2)=\lambda_1(g_1)\lambda_2(g_2)$ is a cutoff for
$H\subset G$ (Tonelli on $H_1\times H_2$). For measurable $F\ge0$ on $H\backslash G$, by (a), Tonelli's theorem on $G_1\times G_2$, and (a) for $H_2\subset G_2$ and then for
$H_1\subset G_1$ (the inner integral is a Borel, left $H_1$-invariant function of $g_1$, by Tonelli),
$\int_{H\backslash G}F\,d\dot g=\int_{G_1}\lambda_1(g_1)\int_{G_2}\lambda_2(g_2)F(g_1,g_2)\,dg_2\,dg_1=\int_{H_1\backslash G_1}\int_{H_2\backslash G_2}F(g_1,g_2)\,d\dot g_2\,d\dot g_1$;
integrable $F$ as before.
\end{proof}

\emph{The cases used.} (1) For a non-degenerate hermitian space $V$ over $E$, $G=U(V)(\bbA)$ is the restricted product of the countably many groups $U(V)(E^+_v)$, each locally
compact with a countable basis, with respect to compact open subgroups $K_v$; it is the countable union of the open subgroups $\prod_{v\in S}U(V)(E^+_v)\times\prod_{v\notin S}K_v$
($S$ a finite set of places containing the archimedean ones), each with a countable basis, so $G$ has one.
$G$ is unimodular: $U(V)$ is a connected reductive group over $E^+$ without non-trivial $E^+$-rational characters (over $E$, which splits $E/E^+$, $U(V)$ becomes $\mathrm{GL}_n$, through the first factor of $E\otimes_{E^+}E\cong E\times E$; so $U(V)$ is connected,
and every character of $U(V)$ over an algebraic closure is a power of $\det$, a character of $\mathrm{GL}_n$ being trivial on its commutator subgroup
$\mathrm{SL}_n$. An $E^+$-rational character is therefore $\psi\circ\det$ with $\psi$ an $E^+$-rational character of $U(1)=\ker N_{E/E^+}$, since
$\det\colon U(V)\to U(1)$ has the $E^+$-rational section $z\mapsto\mathrm{diag}(z,1,\dots,1)$ in an orthogonal basis of $V$. At a real place $\tau$
of $E^+$, $\psi$ maps the compact connected group $U(1)(E^+_\tau)$ into a compact connected subgroup of $\R^\times$, i.e.\ to $1$; and
$U(1)(E^+_\tau)$, being infinite, is Zariski dense in the irreducible curve $U(1)$; hence $\psi=1$. This is the argument of Part~III's paragraph
``The hypotheses hold because'' after \xlab{p3:prop:reduction}, written for every non-degenerate $V$), so Borel's lemma \cite[Lemma~5.5, p.~20]{Borel1963} gives that $U(V)(\bbA)$ is
unimodular, and a left Haar measure $dg$ on it (for a space in the sense of Part~III, with the measure specified below) is right invariant by \cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}. Its Haar measure is
inversion invariant (\cite[Prop.~1-7(i), p.~10]{RamakrishnanValenza1999} and \cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}: $B\mapsto dg(B^{-1})$ is a
left Haar measure, so equals $c\,dg$, and $c^2=1$). (For $G_f=U(1_n)(\bbA_f)$ one can instead argue as the formalisation does: by
\xlab{p3:prop:reduction}(b),(d) the discrete group $U(1_n)(E^+)$ has $\Gamma\backslash G_f$ covered by the images of finitely many compact sets
$g_cK_0$, so finite measure by (d), and (g) applies; $G_\infty$ carries a two-sided Haar measure, \xlab{p3:lem:cayley}.)
When $V$ is a space in the sense of Part~III (\xlab{p3:def:space}), Part~III's measure $dg$ on $G=G_\infty\times G_f$ is a left Haar measure in the sense of \cite[p.~10]{RamakrishnanValenza1999}: by
\cite[Prop.~5-5, pp.~184--185]{RamakrishnanValenza1999} the restricted product of the groups $U(V)(E^+_v)$ (with respect to $K_v$, local Haar measures
with $\vol(K_v)=1$ at the finite places and the Cayley measures of \xlab{p3:lem:cayley} at the real places) carries a unique Haar measure whose
restriction to each open subgroup $G_S$ is the product measure; Part~III's $dg$ agrees with it on these open subgroups (on $G_f$ by uniqueness,
\cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}), hence everywhere. Its rational points $\Gamma_V$ are discrete (Part~III, \xlab{p3:prop:reduction}(a)), and
Part~III's measure on $[U(V)]=\Gamma_V\backslash G$ (\xlab{p3:def:measures}(c), \xlab{p3:prop:reduction}(a): a cutoff in the sense above) is the measure of
\cref{p6:gf:quot:main}(a) for $H=\Gamma_V$; its independence of the cutoff is (a).
For $H_x$ in \cref{p6:gf:nv:local}: conjugation by a rational matrix carrying $x^\flat E^p\perp(x^\flat E^p)^\perp$ to coordinate blocks is a
homeomorphism of $\exGL_r(\bbA_E)$, so $H_x(\bbA)$ is a closed subgroup of $G(\bbA)$ topologically isomorphic to $U(W')(\bbA)$,
$W'=(x^\flat E^p)^\perp$; it is unimodular by \cite[Lemma~5.5, p.~20]{Borel1963}, and any Haar measure on it \cite[Thm.~1-8, p.~12]{RamakrishnanValenza1999}
is right and inversion invariant as above. Only the existence of such a $dh$ is used there (the normalisation plays no role). (2) A product of two such
groups, with the product measure, again satisfies the hypotheses on $dh$ (each invariance holds on products of Borel sets, hence on all Borel sets, the
measures being $\sigma$-finite). This covers the groups $H$ of the uses: $U(\cV')(\bbA)\times U(W_1)(\bbA)$ in \cref{p6:gf:top:terms},
$H_x(\bbA)\cong U((x^\flat E^p)^\perp)(\bbA)$ in \cref{p6:gf:nv:local}, $\{(1,h_2)\}\cong U(I_{n_2})(\bbA)$ and $\Gamma=U(I_n)(E^+)$ in \cref{p6:gf:dp:SM1}; all are closed in
$G$, and the rational subgroups $\Gamma_{x_0}$, $\Gamma_x$, $\Gamma_2$ are discrete in $G$.

\begin{remark}[Quotient measure via a Borel cutoff]\label{p6:gf:quot:rem}
\emph{Route taken.} The measure on $H\backslash G$ is defined through a cutoff, a Borel weight on $G$ with integral one over each $H$-orbit, and every
statement follows from Tonelli's theorem and the invariance of the Haar measures. For a discrete subgroup this is the device of Part~III,
\xlab{p3:prop:reduction}(a). A Borel weight suffices, and no continuity is needed, because the measure is carried by the left $H$-invariant Borel sets
of $G$. \emph{Alternative.} The classical route is due to Weil
(A.~Weil, \emph{L'int\'egration dans les groupes topologiques et ses applications}); see also
N.~Bourbaki, \emph{Int\'egration}. It defines the measure as the Radon measure of the positive functional $Pf\mapsto\int_Gf$ on compactly supported continuous
functions on $H\backslash G$, which needs the surjectivity of $P$ onto them, the Riesz representation theorem and a monotone class argument to reach measurable
functions; it gives in addition a Radon measure for the quotient topology, which is not used here. Weil states the case of a discrete subgroup with a sketch
\cite[Ch.~II, \S4, (6), p.~36]{WeilBNT}, and Ramakrishnan--Valenza state the existence of the invariant measure on $H\backslash G$ for a closed unimodular $H$
as the hint to an exercise \cite[Ch.~2, Exercise~27(a), p.~84]{RamakrishnanValenza1999} (the hint tacitly assumes $\Delta_G=1$ on $H$, e.g.\ $G$ unimodular). What is changed here: a self-contained proof in the generality
used, for non-negative measurable and integrable functions, with the stages formula and the uniqueness needed in \cref{p6:gf:top:terms,p6:gf:nv:local,p6:gf:dp:SM1}.
\emph{Formal proof.} The formalisation uses the same cutoff construction (existence by the least-index formula of (a), for proper actions), carries the
quotient measure on $G$ itself, and obtains unimodularity from finite covolume as in (g), applied to the definite lattice in the finite-adelic group
(cocompact by finite class number) and then to the product with the archimedean group; the text above takes unimodularity from Borel's Lemma~5.5 instead.
\end{remark}
 
\begin{definition}[real slices; zero term along $\bar D$]\label{p6:gf:top:def:slice}
Let $V_\star$ be a space of rank $r_\star$. For the splitting $D$ (frames $k,l$, embedding $i$ of $W_1$; written $k,\ell,\iota$ in
\cref{p6:gf:ct:lem:pterms}) and the target $T=V_\star$, \cref{p6:gf:ct:lem:pterms} gives the Witt splitting
\begin{equation*}
    \begin{aligned}
\mathcal W &=\Hom(X,V_\star)=P\oplus\mathcal W_0\oplus P^\vee,\qquad P=P^{V_\star}_D=\{Y\otimes f^\flat\},\\
\mathcal W_0&=\Hom(W_1,V_\star),\quad P^\vee=P^{V_\star\vee}_D=\{Y\otimes e^\flat\}
    \end{aligned}
\end{equation*}
($Y\otimes e^\flat$ sends $ka\mapsto Ya$ and kills $l$ and $i(W_1)$; $Y\otimes f^\flat$ sends $la\mapsto Ya$ and kills $k$ and $i(W_1)$); it is adapted
(\cref{p6:gf:ct:def:adaptedwitt} and the paragraph after it), and so is the opposite splitting $\mathcal W=P^\vee\oplus\mathcal W_0\oplus P$. Points of $\Hom(E^b,V_\star)$
are written in frame coordinates, $Y\in\exMat{r_\star}{p}$. For a real datum $\tilde v$ of $(X,V_\star)$ and $Z\in\exMat{r_\star}{p}(\C)^\Phi$:
\begin{enumerate}[label=(\roman*)]
\item the \emph{real slice} of $\tilde v$ along $D$ at $Z$ is the real datum $S_Z\tilde v=Z_\infty\bigl(\varrho_\infty((\hat\alpha_\infty Z)\otimes e^\flat)\tilde v\bigr)$ of $(W_1,V_\star)$,
 with $Z_\infty$ the archimedean zero term of \cref{p6:gf:ct:lem:zeroterm} for the splitting $P\oplus\mathcal W_0\oplus P^\vee$ and $\varrho_\infty(a)\tilde v=\beta(a,\cdot)\tilde v(\cdot-a)$
 (the archimedean component $\hat\alpha_\infty=(s_\tau)_\tau$ of the normalising idele only reparametrises the slices);
\item the \emph{zero term} of $\tilde v$ along $\bar D$ is the real datum $\bar Z_\infty\tilde v$ of $(W_1,V_\star)$, $\bar Z_\infty$ the archimedean zero term of
 \cref{p6:gf:ct:lem:zeroterm} for the opposite splitting $P^\vee\oplus\mathcal W_0\oplus P$ (the real slice along $\bar D$ at $0$).
\end{enumerate}
A real datum is read through the vector it represents (\cref{p6:ex:ss:setting}, ``Real data''); equalities between real data in
\cref{p6:gf:top:terms,p6:gf:top:sections} are equalities of the represented vectors, which is all that theta functionals see. By \cref{p6:gf:ct:lem:zeroterm}(a),
$Z_\infty$ and $\bar Z_\infty$ respect this reading. The zero term along $\bar D$ is the composite of the zero terms along the lines of $\bar D$, and for one line it is the
zero term $y_0$ of \cref{p6:ex:lem:CTsmall} (\cref{p6:gf:top:rem:composite}).
\end{definition}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace terms]\label{p6:gf:top:terms}
Let $V_\star$ be $V=\cV'\oplus W_1$ or $\cV'$, $r_\star=\rk V_\star$, with Gram matrix $J_\star$ and frame $x_\star$, and let $F$ be
$\Theta^{\exlg}_\nu(\tilde x,\Phi^{\exstd}_{\ell_S})$ (if $V_\star=V$) or $\Theta^{\exsm}_\nu(\tilde x,\Psi^{\exstd}_{\ell_S})$ (if $V_\star=\cV'$), $\tilde x$ a rapidly
decreasing real datum of $(X,V_\star)$, $\nu$ a split tame character of weight $\mu$. For $x\in\exMat{r_\star}{p}(E)$ (a rational frame of $V_\star$ in
the coordinates of $J_\star$), $\xi=n\,m(q,g)\in P_D(\bbA)$ and $h\in U(V_\star)(\bbA)$ put $x^\flat=x_\star^{-1}x$, $Y=\hat\alpha^{-1}x^\flat q$,
$Z=(h^{-1}Y)_\infty$, $y=(h^{-1}Y)_f$. There are numbers $\mathrm{tm}(x;\xi,h)\in\C$ (the \emph{terms}) such that:
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{tm}(\gamma x;\xi,\tilde\gamma h)=\mathrm{tm}(x;\xi,h)$ for $\gamma\in U(J_\star)(E)$, $\tilde\gamma=x_\star^{-1}\gamma x_\star\in\Gamma_{V_\star}$; and
$\mathrm{tm}(x;\xi,h\kappa)=\mathrm{tm}(x;\xi,h)$ for $\kappa\in U(V_\star)(\bbA_f)\cap\exGL_{r_\star}(\exO)$.
\item The function $h\mapsto\sum_{x\in\exMat{r_\star}{p}(E)}|\mathrm{tm}(x;\xi,h)|$ is bounded on $U(V_\star)(\bbA)$, so for every hermitian $T\in M_p(E)$,
$\int_{[U(V_\star)]}\sum_{x^*J_\star x=T}|\mathrm{tm}(x;\xi,h)|\,dh<\infty$; and, with the centre coefficient $F_T$ in the normalisation fixed in the paragraph before
\cref{p6:ex:prop:vanishing} ($z_\tau=1-\frac12k\tau k^*\varepsilon$, character $\psi(-\frac12\tr\jmath T\tau)$ with $\psi$ the standard character of $\bbA_{E^+}/E^+$,
probability measure), exactly the rational frames with Gram matrix $x^*J_\star x=T$ contribute:
\[
F_T(\xi)=\int_{[U(V_\star)]}\sum_{x\in\exMat{r_\star}{p}(E),\ x^*J_\star x=T}\mathrm{tm}(x;\xi,h)\,dh .
\]
\item (\emph{Formula.}) With $T=x^*J_\star x$,
\[
\mathrm{tm}(x;\xi,h)=e_n(T)\,\Lambda_\star(q)\,\kappa_\star\,\mathbf 1[y\in\exMat{r_\star}{p}(\exO)]\;
\theta_{W_1,V_\star}\Bigl(\varrho(x^\flat c_n)\,\omega^\star(g,h)\bigl(S_Z\tilde x\otimes\Sigma_\star(y)\otimes\varphi^0\bigr)\Bigr),
\]
where: $|e_n(T)|=1$ and $c_n\in\exMat{p}{n_1}(\bbA_E)$ depend only on $n$ (and $T$), not on $V_\star$ (for $n=z_\tau$ in the centre, $c_n=0$ and
$e_n(T)=\psi(\frac12\tr\jmath\tau T)$); $\kappa_\star\neq0$ depends only on $D$ and
$V_\star$; $\Lambda_V(q)=\tilde\nu(\det q)\,\upsilon(\det q)^{-p}|\det q|^{r/2}$ and $\Lambda_{\cV'}(q)=\upsilon(\det q)^{-p}|\det q|^{p/2}$;
$\theta_{W_1,V_\star}$ is the theta functional of $\Hom(W_1,V_\star)$ and $\varrho$ its Heisenberg action; $\omega^\star$ is the Weil representation
$\omega_{a,b}$ of the pair $(W_1,V_\star)$ with $(a,b)=(\gamma_1,\gamma)$ if $V_\star=V$ and $(a,b)=(\nu\upsilon^j,\upsilon^p)$ if $V_\star=\cV'$, where
$\gamma=\nu^{-1}\upsilon^{m/2}$ and $\gamma_1=\nu^{-1}\upsilon^{j}$ ($a$ on $\det$ of $U(V_\star)$, $b$ on $\det$ of $U(W_1)$, as in \cref{p6:ex:ss:setting});
$S_Z\tilde x$ is the real slice of \cref{p6:gf:top:def:slice}, a rapidly decreasing real datum of $(W_1,V_\star)$; and $\Sigma_\star(y)$ is the
finite datum at $S$, resp.\ $\bar S$:
\[
\Sigma_V(y)(y')=\varepsilon_\nu\,\chi^{-1}\bigl(\det(y_S\,|\,y')\bigr)\,\mathbf 1[y'\in\exMat{r}{n_1}(\cO_S)],\qquad
\Sigma_{\cV'}(y)=\chi^{-1}\bigl((\overline{\det y})_S\bigr)\cdot\varphi^0_{\bar S},
\]
with $\varepsilon_\nu=\chi^{-1}\bigl(\epsilon_1\det(k_S\,|\,i_S\,|\,l_S)^{-1}\bigr)$, where $(k_S|i_S|l_S)\in\exGL_m(\cO_S)$ is the matrix of the frame of $D$ at $S$ in frame
coordinates ($i_S$ the frame of $W_1$) and $\epsilon_1=\pm1$ depends only on $p$, $r$ and the placement of rows in \cref{p6:ex:def:std} ($|\varepsilon_\nu|=1$), $(y_S|y')$ the square matrix
with the columns of $y_S$ and $y'$, $\bar z$ the conjugate finite adele of $z$, and $\varphi^0_{\bar S}$ the vacuum of $\Hom(W_1,\cV')$ at $\bar S$.
\item (\emph{Products.}) For $V_\star=V$: if $\phi_1,\phi_2$ are real data and $f_1,f_2$ finite data of $(W_1,\cV')$ and $(W_1,W_1)$, $t\in\exMat{p}{n_1}(\bbA_E)$,
$u\in U(\cV')(\bbA)$, $l\in U(W_1)(\bbA)$, then, with $(\phi_1\otimes f_1)\boxtimes(\phi_2\otimes f_2)$ the datum of $\Hom(W_1,V)=\Hom(W_1,\cV')\oplus\Hom(W_1,W_1)$,
\begin{multline*}
\theta_{W_1,V}\Bigl(\varrho\binom t0\omega_{\gamma_1,\gamma}(g,\exdiag(u,l))\bigl((\phi_1\otimes f_1)\boxtimes(\phi_2\otimes f_2)\bigr)\Bigr)\\
=\theta_{W_1,\cV'}\bigl(\varrho(t)\,\omega_{\gamma_1,\upsilon^p}(g,u)(\phi_1\otimes f_1)\bigr)\,\theta_{W_1,W_1}\bigl(\omega_{\gamma_1,\gamma_1}(g,l)(\phi_2\otimes f_2)\bigr),
\end{multline*}
and the vacuum of $\Hom(W_1,V)$ at a finite place is the product of the vacua.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Idea of the proof.} The terms are the theta functionals of the slices, along the Witt splitting of \cref{p6:gf:top:def:slice}, of the datum moved by
$(\xi,h)$. A point $\xi=n\,m(q,g)$ acts in two steps: the unipotent $n$ by a phase and a Heisenberg operator (\cref{p6:gf:ct:lem:pterms}(a)), the Levi element
$m(q,g)$, together with $h$, by the general Levi law of the zero term, which moves the slice point to $h^{-1}x^\flat q$. The slices of the standard data are
computed place by place with \cref{p6:gf:ct:lem:zeroterm}. The integrability is not a consequence of the bound of \cref{p6:gf:ct:lem:pterms}(b), which is in
the model norm of the moved datum and grows with $h$; it is proved by the height argument of \cref{p6:ex:lem:tb}, applied to finite sums of terms instead of
the theta functional: these sums are invariant under the rational Heisenberg operators of maps that kill the isotropic frame $k$, and the support of the
finite datum at $S$ (resp.\ $\bar S$) makes the short isotropic vectors of the target act by non-trivial characters there.

\medskip\noindent\textbf{Setting}\par
Fix $V_\star$, write $T=V_\star$, $t=r_\star$, and let $\mathcal W=P\oplus\mathcal W_0\oplus P^\vee$ be the adapted splitting of \cref{p6:gf:top:def:slice}. Put
\[
(A,\Phi_A,a,b)=\bigl(S,\ \Phi^{\exstd}_{\ell_S},\ \gamma,\ \gamma\bigr)\ \text{if }V_\star=V,\qquad
(A,\Phi_A,a,b)=\bigl(\bar S,\ \Psi^t_{\bar S},\ \nu\upsilon^{m/2},\ \upsilon^{p}\bigr)\ \text{if }V_\star=\cV',
\]
with $\Psi^t_{\bar S}(X)=\Psi^{\exstd}_{\ell_S}(c(X)^{\mathsf T})$ (\cref{p6:ex:def:lgsm}; $m$ is even, so $\nu_{[m]}=\nu\upsilon^{m/2}$, and $\rk\cV'=p$), and
$f=\tilde x\otimes\Phi_A\otimes\varphi^0$, so that $F(g')=\int_{[U(V_\star)]}\theta(\omega_{a,b}(g',h)f)\,dh$ ($\theta=\theta_{\mathcal W}$, $\omega_{a,b}=\omega^{X,V_\star}_{a,b}$).
For $F'\in\mathcal S(\mathcal W)$ and adelic $Y\in\exMat tp(\bbA_E)$ (frame coordinates) put $F'[Y]=Z_P(\varrho(Y\otimes e^\flat)F')\in\mathcal S(\mathcal W_0)$, as in
\cref{p6:gf:ct:lem:pterms}; $\theta_0=\theta_{W_1,V_\star}$ and $\varrho_0$ are the theta functional and the Heisenberg operators of $\mathcal W_0$. The rational frame
$x\in\exMat tp(E)$ (coordinates of $J_\star$) has frame coordinates $x^\flat=x_\star^{-1}x$, and $(x^\flat)^*x^\flat=x^*J_\star x$ for the forms of $E^b$ and $V_\star$. We
define
\[
\mathrm{tm}(x;\xi,h)=\theta_0\bigl((\omega_{a,b}(\xi,h)f)[x^\flat]\bigr)\qquad(\xi\in P_D(\bbA),\ h\in U(V_\star)(\bbA)).
\]
At a place $v=w\bar w$ of $E^+$ with $w\in A$ we use the block coordinates $X'=XU=(X_k\,|\,X_i\,|\,X_l)$ of $X\in\exMat tm(E_w)$, $U=(k|i|l)$ the frame of $D$ in
frame coordinates ($U\in\exGL_m(\cO_w)$, adaptedness); $X_k$, $X_i$, $X_l$ are the components of $X$ in $P^\vee$, $\mathcal W_0$, $P$. The Gram matrix of the frame
is $G=U^{\mathsf H}U$ (finite places; the hermitian forms are $1$ there), which exchanges the blocks $k$ and $l$ and is $1$ on the block $i$; $G^{-1}=G$.
The split-place facts used are those of (Z6) in \cref{p6:gf:ct:Z1} (paragraph ``Split places'' before \cref{p6:gf:ct:lem:zeroterm}) in the explicit form (P3) of the
proof of \cref{p6:ex:lem:tb}: for a finite vector $z$ supported at $w$, resp.\ at $\bar w$, and isotropic,
$\mathsf H(z)=\varrho(\alpha z)$ acts on functions $\Phi$ of the $w$-component by $\Phi\mapsto\Phi(\cdot+z_w)$, resp.\ by multiplication with
$X\mapsto\psi_0(\tr(c(z_{\bar w})^{\mathsf T}X))$, $c\colon E_{\bar w}\to E_w$ the conjugation and $\psi_0$ a character for which $\cO_w$ is self-dual; the roles of $w$
and $\bar w$ are exchanged at the places of $\bar S$.

\medskip\noindent\textbf{Step 1: the Levi law on terms}\par
\begin{lemma}[\NumberTag{ALG}\enspace Levi points]\label{p6:gf:top:levi}
Let $a',b'$ be characters of $[U(1)]$, $F'\in\mathcal S(\mathcal W)$, $q\in\exGL_p(\bbA_E)$, $g\in U(W_1)(\bbA)$, $h\in U(V_\star)(\bbA)$ and $Y\in\exMat tp(\bbA_E)$. Then
\[
\bigl(\omega^{X,V_\star}_{a',b'}(m(q,g),h)F'\bigr)[Y]=\Lambda_{b'}(q)\;\omega^{W_1,V_\star}_{a'\upsilon^{-p},\,b'}(g,h)\bigl(F'[h^{-1}Yq]\bigr),\\
\]
where
\[
\Lambda_{b'}(q)=\tilde b'(\det q)^{-1}\upsilon(\det q)^{t}|\det q|^{t/2},
\]
with $\tilde b'(z)=b'(z/\bar z)$ ($z\in\bbA_E^\times$) and $|\cdot|$ the idele norm of $E$. For $(a',b')=(a,b)$: $\Lambda_b=\Lambda_\star$ and $(a\upsilon^{-p},b)$ is the pair of
\cref{p6:gf:top:terms}(c).
\end{lemma}

\begin{proof}
Write $\mathbf m=m(q,g)$ and $\kappa=\mathbf i(\mathbf m,h)\in U(\mathcal W)(\bbA)$, $X\mapsto hX\mathbf m^{-1}$. As $\mathbf m k=kq$ and $l^*Jk=1$, unitarity gives
$\mathbf m l=lq^{-*}$, and $\mathbf m i=ig$. Hence, for $Y\otimes e^\flat=Y\,l^*J(\cdot)$ and $Y\otimes f^\flat=Y\,k^*J(\cdot)$: $l^*J\mathbf m=(\mathbf m^{-1}l)^*J=q\,l^*J$ and
$k^*J\mathbf m^{-1}=(\mathbf mk)^*J=q^*k^*J$, so
\[
\kappa^{-1}\cdot(Y\otimes e^\flat)=h^{-1}(Y\otimes e^\flat)\mathbf m=(h^{-1}Yq)\otimes e^\flat,\qquad \kappa\cdot(Y\otimes f^\flat)=(hYq^*)\otimes f^\flat .
\]
So $\kappa$ preserves $P$, acting on $P\cong\exMat tp$ by $Y\mapsto hYq^*$, with determinant $d=\det(h)^p\,\overline{\det q}^{\,t}$; on $\mathcal W_0=\Hom(W_1,V_\star)$ (maps
killing $k$ and $l$) it induces $X\mapsto hXg^{-1}$, i.e.\ $\mathbf i(g,h)$. By Part~III, \xlab{p3:gf:prop:weilop}(a), $\varrho(Y\otimes e^\flat)\omega(\kappa)=\omega(\kappa)\varrho(\kappa^{-1}\cdot(Y\otimes e^\flat))$,
and by the general Levi law, \xlab{p3:gf:lem:levilaw} of Part~III (proved there), applied to the Witt splitting $P\oplus\mathcal W_0\oplus P^\vee$ over $E$ (rational frames: a basis
$Y_j\otimes f^\flat$ of $P$ and the dual basis of $P^\vee$ for the pairing $\tr(Y^{\mathsf H}J_\star Y')=h(Y\otimes e^\flat,Y'\otimes f^\flat)$; $i$ the inclusion of the maps killing
$k$ and $l$; $\mathcal W_0=\Hom(W_1,V_\star)$ read in frame coordinates is a space in Part~III's sense, \cref{p6:gf:ct:def:adaptedwitt}(iii); whose zero term
is the $Z_P$ of \ref{p6:gf:ct:Z1}: both are characterised by the same theta identity and \xlab{p3:gf:prop:theta}(c)),
\[
Z_P\bigl(\omega(\kappa)\varrho((h^{-1}Yq)\otimes e^\flat)F'\bigr)=\upsilon(d)^{-1}|d|^{1/2}\,\omega_{\mathcal W_0}(\mathbf i(g,h))\,F'[h^{-1}Yq].
\]
Here $|\det h|=1$ and $|\bar z|=|z|$, so $|d|^{1/2}=|\det q|^{t/2}$; and $\upsilon(\bar z)=\upsilon(z)^{-1}$ (Part~III, \xlab{p3:def:weildata}(c)(i)), so
$\upsilon(d)^{-1}=\upsilon(\det h)^{-p}\upsilon(\det q)^{t}$. The characters: in the basis $(k,i,l)$, $\mathbf m=\exdiag(q,g,q^{-*})$, so
$\det\mathbf m=(\det q/\overline{\det q})\det g$ and $b'(\det\mathbf m)^{-1}=\tilde b'(\det q)^{-1}b'(\det g)^{-1}$. Collecting,
$a'(\det h)b'(\det\mathbf m)^{-1}\upsilon(d)^{-1}|d|^{1/2}=\Lambda_{b'}(q)\cdot(a'\upsilon^{-p})(\det h)\,b'(\det g)^{-1}$, which is the claim. For the last sentence: if
$V_\star=V$, $b=\gamma=\nu^{-1}\upsilon^{m/2}$ and $\upsilon(z/\bar z)=\upsilon(z)^2$, so $\tilde b(z)^{-1}=\tilde\nu(z)\upsilon(z)^{-m}$ and $\Lambda_b(q)=\tilde\nu(\det q)\upsilon(\det q)^{r-m}|\det q|^{r/2}$
with $r-m=-p$; and $a\upsilon^{-p}=\nu^{-1}\upsilon^{m/2-p}=\nu^{-1}\upsilon^j=\gamma_1$. If $V_\star=\cV'$, $b=\upsilon^p$, $\tilde b(z)^{-1}=\upsilon(z)^{-2p}$, $\Lambda_b(q)=\upsilon(\det q)^{-p}|\det q|^{p/2}$,
and $a\upsilon^{-p}=\nu\upsilon^{m/2-p}=\nu\upsilon^j$.
\end{proof}

\medskip\noindent\textbf{Step 2: the slices of the data}\par
\begin{lemma}[\AnalysisTag{ANA}\enspace slices of the exchange data]\label{p6:gf:top:slices}
Let $Y'\in\exMat tp(\bbA_E)$, $Z=\hat\alpha_\infty^{-1}Y'_\infty$ and $y=\alpha^{-1}Y'_f$. Then
\[
f[Y']=\kappa_\star\,\mathbf 1\bigl[y\in\exMat tp(\exO)\bigr]\;S_Z\tilde x\otimes\Sigma_\star(y)\otimes\varphi^0_0,\qquad\kappa_\star=c_P\neq0,
\]
with $c_P$ the constant of \cref{p6:gf:ct:lem:zeroterm}(a) for the splitting $P\oplus\mathcal W_0\oplus P^\vee$, $\varphi^0_0$ the vacuum of $\mathcal W_0$ at the finite places outside
$A\cup\bar A$, and $\Sigma_\star$, $\varepsilon_\nu$ as in \cref{p6:gf:top:terms}(c).
\end{lemma}

\begin{proof}
$Y'\otimes e^\flat$ lies in the isotropic $P^\vee$, so $\varrho(Y'\otimes e^\flat)$ is the product, without phases, of its archimedean part, its part at the places $v=w\bar w$
($w\in A$; both components $w$ and $\bar w$) and its part at the other finite places, where it is $\varrho(\alpha y\otimes e^\flat)$. By
\cref{p6:gf:ct:lem:zeroterm}(a), applied to the real datum $\varrho_\infty(Y'_\infty\otimes e^\flat)\tilde x$ and to the finite datum $\varrho_A(Y'\otimes e^\flat)\Phi_A$ at $A$ (the
operators at $A\cup\bar A$ act on the factor at $A$, Part~III, \xlab{p3:gf:lem:sum}),
\[
f[Y']=c_P\,\mathbf 1[y_u\text{ integral for }u\notin A\cup\bar A]\;Z_\infty\bigl(\varrho_\infty(Y'_\infty\otimes e^\flat)\tilde x\bigr)\otimes Z_A\bigl(\varrho_A(Y'\otimes e^\flat)\Phi_A\bigr)\otimes\varphi^0_0 ,
\]
since $y\otimes e^\flat\in L_\vee$ iff $y$ is integral ($e^\flat$ belongs to an adapted basis). The archimedean factor is $S_Z\tilde x$ (\cref{p6:gf:top:def:slice}). It remains to
compute $Z_A(\cdots)$ at one place $v=w\bar w$. On the isotropic vectors $\varrho(\alpha z)=\mathsf H(z)$, so the operator is $\mathsf H(y_w\otimes e^\flat)\mathsf H(y_{\bar w}\otimes e^\flat)$, and
$Z_A\Phi'(X_i)=\int\Phi'(X)\,dX_l$ over the $P$-block with $X_k=0$ (volume of $\exMat tp(\cO_w)$ equal to $1$).

\emph{Large side ($A=S$, $w\in S$).} The frame-coordinate matrix of $y_{\bar w}\otimes e^\flat$ at $\bar w$ is $M=(y_{\bar w}\,|\,0\,|\,0)U_{\bar w}^{-1}$. From
$c(U_{\bar w})^{\mathsf T}U_w=G$ (the $w$-component of $U^{\mathsf H}U$), $c(M)^{\mathsf T}=U_wG\,(c(y_{\bar w})\,|\,0\,|\,0)^{\mathsf T}$, hence
$\tr(c(M)^{\mathsf T}X)=\tr\bigl((c(y_{\bar w})|0|0)^{\mathsf T}X'G\bigr)=\tr(c(y_{\bar w})^{\mathsf T}X_l)$: the character of $\mathsf H(y_{\bar w}\otimes e^\flat)$ depends on the $P$-block only. The
operator $\mathsf H(y_w\otimes e^\flat)$ translates the block $X_k$ by $y_w$. In block coordinates $(\ell_S;X)U=\bigl(\begin{smallmatrix}0&0&1_p\\X_k&X_i&X_l\end{smallmatrix}\bigr)$,
because $\ell_S=(k^*\varepsilon)_S$ has $\ell_Sk=0$, $\ell_Si=0$, $\ell_Sl=1$ (\cref{p6:ex:prop:vanishing}); so, with the placement of rows of \cref{p6:ex:def:std},
$\det\binom{\ell_S}{X}=\epsilon_1\det(X_k|X_i)\det U^{-1}$, $\epsilon_1=\pm1$ depending only on $p,r$ and that placement, and as $\chi^{-1}$ is multiplicative on units and $0$ on
non-units, and $X$ is integral iff $X'$ is,
\[
\Phi^{\exstd}_{\ell_S}(X)=\varepsilon_\nu\,\chi^{-1}\bigl(\det(X_k\,|\,X_i)\bigr)\,\mathbf 1[X'\text{ integral}],\qquad\varepsilon_\nu=\chi^{-1}\bigl(\epsilon_1\det U_S^{-1}\bigr).
\]
Hence
\[
Z_w\bigl(\mathsf H(y_w\otimes e^\flat)\mathsf H(y_{\bar w}\otimes e^\flat)\Phi\bigr)(X_i)=\varepsilon_\nu\chi^{-1}\bigl(\det(y_w|X_i)\bigr)\mathbf 1[y_w,X_i\text{ integral}]\int_{\exMat tp(\cO_w)}
\psi_0\bigl(\tr(c(y_{\bar w})^{\mathsf T}X_l)\bigr)\,dX_l ,
\]
and the last integral is $\mathbf 1[y_{\bar w}\text{ integral}]$ (self-duality of $\cO_w$ for $\psi_0$). The product over $w\in S$ is $\mathbf 1[y_v\text{ integral}]\,\Sigma_V(y)$.

\emph{Small side ($A=\bar S$, $w\in S$, Schr\"odinger model at $\bar w$).} Here $\Psi^t_{\bar S}(X)=\Psi^{\exstd}_{\ell_S}(c(X)^{\mathsf T})$ for $X\in\exMat pm(E_{\bar w})$. As
$\ell_{S,w}=(k^*)_w=c(k_{\bar w})^{\mathsf T}$ (finite forms are $1$), $\ell_S\,c(X)^{\mathsf T}=c(X k_{\bar w})^{\mathsf T}=c(X_k)^{\mathsf T}$, so
$\Psi^t_{\bar S}(X)=\chi^{-1}\bigl(c(\det X_k)\bigr)\mathbf 1[X'\text{ integral}]$, a function of $X_k$ and of the integrality of $X'$. The same computation with $w$ and $\bar w$
exchanged (translation of $X_k$ by $y_{\bar w}$; the operator at $w$ multiplies by a character of the $P$-block, whose integral is $\mathbf 1[y_w\text{ integral}]$) gives
$\mathbf 1[y_v\text{ integral}]\chi^{-1}(c(\det y_{\bar w}))\mathbf 1[X_i\text{ integral}]$, i.e.\ $\mathbf 1[y_v\text{ integral}]\Sigma_{\cV'}(y)$: $c(\det y_{\bar w})$ is the $w$-component of the
conjugate finite adele $\overline{\det y}$, and $\mathbf 1[X_i\text{ integral}]$ is the vacuum $\varphi^0_{\bar S}$ of $\mathcal W_0$ at $v$.

Collecting the places, $f[Y']$ is as stated, with $\kappa_\star=c_P$, which depends only on $D$ and $V_\star$ (and the fixed choices of theta functionals).
\end{proof}

\medskip\noindent\textbf{Step 3: the formula (c) and the identity in (b)}\par
Let $\xi=n\,m(q,g)$. By \cref{p6:gf:ct:lem:pterms}(a) for $G'=\omega_{a,b}(m(q,g),h)f$, with $n l=l+i\lambda^\sharp_n+k\sigma_n$, $n i w_1=iw_1+k\lambda_n(w_1)$,
$(\omega_{a,b}(n,1)G')[x^\flat]=e_n(T)\,\varrho_0(x^\flat\otimes\lambda_n)\,G'[x^\flat]$ with $e_n(T)=\beta(x^\flat\sigma_n\otimes f^\flat,x^\flat\otimes e^\flat)^{-1}$, which by \eqref{p6:gf:ct:eq:pair} and
$\beta(u,u')=\psi(\frac12\mathrm{Tr}_{E/E^+}\jmath\langle u',u\rangle)$ depends only on $n$ and $T=(x^\flat)^*x^\flat=x^*J_\star x$, has modulus one, and equals $\psi(\frac12\tr\jmath\tau T)$ for
$n=z_\tau$ (\cref{p6:gf:ct:lem:pterms}(a)). Put $c_n$ = the matrix of $\lambda_n$ in the frame coordinates of $W_1$, so that $\varrho_0(x^\flat\otimes\lambda_n)=\varrho(x^\flat c_n)$
in the notation of (c); $e_n$ and $c_n$ do not depend on $V_\star$. By \cref{p6:gf:top:levi}, $G'[x^\flat]=\Lambda_\star(q)\,\omega^\star(g,h)\bigl(f[h^{-1}x^\flat q]\bigr)$, and by
\cref{p6:gf:top:slices} with $Y'=h^{-1}x^\flat q$ ($Y'=\hat\alpha\,h^{-1}Y$ for $Y=\hat\alpha^{-1}x^\flat q$, so $\hat\alpha_\infty^{-1}Y'_\infty=Z$ and $\alpha^{-1}Y'_f=y$),
$f[h^{-1}x^\flat q]=\kappa_\star\mathbf 1[y\text{ integral}]\,S_Z\tilde x\otimes\Sigma_\star(y)\otimes\varphi^0$. Applying $\theta_0$ gives (c).

\emph{The identity in (b).} $f$ is target-bounded (\cref{p6:ex:lem:tb}(a): $\Phi_A$ is supported on matrices with a right inverse, \cref{p6:ex:lem:partners}(a),(d) and
\cref{p6:ex:def:lgsm}), so $|\theta(\omega_{a,b}(z_\tau\xi,h)f)|$ is bounded for $(\tau,h)$ in $[Z_D]\times U(V_\star)(\bbA)$ ($z_\tau\xi$ in a compact set; the height is bounded
there), and Fubini on $[Z_D]\times[U(V_\star)]$ (finite measures) gives $F_T(\xi)=\int_{[U(V_\star)]}\int_{[Z_D]}\theta(\omega_{a,b}(z_\tau,1)\omega_{a,b}(\xi,h)f)\,\psi(-\frac12\tr\jmath T\tau)\,dz\,dh$.
By \cref{p6:gf:ct:lem:pterms}(b) for $G=\omega_{a,b}(\xi,h)f$ (with the standard character, in the normalisation of the paragraph before \cref{p6:ex:prop:vanishing}) the inner
integral is $\sum_{(x^\flat)^*x^\flat=T}\theta_0(G[x^\flat])=\sum_{x^*J_\star x=T}\mathrm{tm}(x;\xi,h)$. This is the identity; the index is the Gram matrix of the frames, without a factor
$2$, $\jmath$ or $\alpha\bar\alpha$, because the phase of $z_\tau$ on the term of $x$ is $\psi(\frac12\tr\jmath\tau x^*J_\star x)$ (above) and the mean of
$\psi(\frac12\tr\jmath\tau(H-T))$ over $[Z_D]$ is $\mathbf 1[H=T]$ for rational hermitian $H$.

\medskip\noindent\textbf{Step 4: (a)}\par
\emph{Rational points.} This is \cref{p6:gf:ct:lem:pterms}(c) for $G=\omega_{a,b}(\xi,h)f$: $\omega_{a,b}(1,\tilde\gamma)=a(\det\tilde\gamma)\omega(1,\tilde\gamma)$ with $a(\det\tilde\gamma)=1$
($\det\tilde\gamma\in U(1)(E^+)$), $\omega_{a,b}(\xi,\tilde\gamma h)=\omega_{a,b}(1,\tilde\gamma)\omega_{a,b}(\xi,h)$, and the frame coordinates of $\gamma x$ are $\tilde\gamma x^\flat$.

\emph{$K_V$-invariance.} Let $\kappa\in U(V_\star)(\bbA_f)\cap\exGL_t(\exO)$. Then $\omega_{a,b}(1,\kappa)f=f$: by Part~III, \xlab{p3:lem:weilformulas}(W3) (with $k=1$; $\Phi_A$ is a function of
$X$ modulo $\prod_{w\in A}w$ on integral matrices and $0$ elsewhere), $\omega_{a,b}(1,\kappa)f=a(\det\kappa)\,\tilde x\otimes\Phi_A(\bar\kappa^{-1}\,\cdot)\otimes\varphi^0$. Let
$v=w\bar w$, $w\in S$, and $(d_w,d_{\bar w})$ the components of $\det\kappa$ at $v$; $d_wc(d_{\bar w})=1$ since $\det\kappa$ has norm one. On finite integral norm-one ideles,
$\nu(u)=\prod_{w\in S}\chi_w(u_w)$ (Part~III, \xlab{p3:def:u1char}; \cref{p6:ex:def:tame}) and $\upsilon(u)=1$ (\xlab{p3:def:weildata}(c)(ii)). Large side: $a(\det\kappa)=\prod_{w\in S}\chi_w(d_w)^{-1}$
and $\Phi^{\exstd}_{\ell_S}(\kappa_w^{-1}X)=\chi(\det\kappa_w)\Phi^{\exstd}_{\ell_S}(X)$ by \cref{p6:ex:lem:partners}(c),(d); the product is $1$. Small side (Schr\"odinger model at $\bar w$):
$a(\det\kappa)=\prod_{w\in S}\chi_w(d_w)=\prod_{w\in S}\chi_w(c(d_{\bar w}))^{-1}$, and $\Psi^t_{\bar S}(\kappa_{\bar w}^{-1}X)=\Psi^{\exstd}_{\ell_S}\bigl(c(X)^{\mathsf T}c(\kappa_{\bar w})^{-\mathsf T}\bigr)=
\chi\bigl(c(d_{\bar w})\bigr)\Psi^t_{\bar S}(X)$ by \cref{p6:ex:lem:partners}(c),(d); the product is again $1$. Hence
$\mathrm{tm}(x;\xi,h\kappa)=\theta_0((\omega_{a,b}(\xi,h)\omega_{a,b}(1,\kappa)f)[x^\flat])=\mathrm{tm}(x;\xi,h)$.

\medskip\noindent\textbf{Step 5: the terms have a bounded sum}\par
\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace bounded sum of the terms]\label{p6:gf:top:bounded}
For every $\xi\in P_D(\bbA)$ there is $K$ with $\sum_{x\in\exMat tp(E)}|\mathrm{tm}(x;\xi,h)|\le K$ for all $h\in U(V_\star)(\bbA)$.
\end{lemma}

\begin{proof}
We use the notation and the lemmas of \cref{p6:gf:tb:shift,p6:gf:tb:vanish} for the pair $(S,T)=(X,V_\star)$, $s=m$, with $g:=\xi$ fixed, and its inputs (P1)--(P5). Write $f_f=\Phi_A\otimes\varphi^{0,A}_f$
and, for $w\in\mathcal S_\infty$ (the archimedean model), $\mathrm{tm}_w(x;h)=\theta_0((\omega_{a,b}(\xi,h)(w\otimes f_f))[x^\flat])$; so $\mathrm{tm}(x;\xi,h)=\mathrm{tm}_{\varphi_{\tilde x}}(x;h)$, $\varphi_{\tilde x}$
the vector represented by $\tilde x$. By Part~IV, \xlab{IV:gf:ctuniform} (with $v=0$; the splitting $P\oplus\mathcal W_0\oplus P^\vee$ of $\Hom(X,V_\star)$ is over $E$, and
$x\mapsto x^\flat\otimes e^\flat$ is a bijection of the rational frames onto $P^\vee(E)$) there is $M'$ with
\begin{equation}\label{p6:gf:top:eq:ctu}
\textstyle\sum_{x}|\theta_0(F'[x^\flat])|\le M'\|F'\|\qquad(F'\in\mathcal S(\mathcal W)).
\end{equation}

\emph{(i) Growth.} There are $C_3$, $B$ with $\sum_x|\mathrm{tm}_w(x;h)|\le C_3\,\mathrm{ht}(h)^B\|w\|$ for all $w\in\mathcal S_\infty$ and all $h$. Indeed, by Part~III,
\xlab{p3:gf:reduce}(b) there are a compact $C'\subset U(V_\star)(\bbA)$ and, for every $h$, $\delta\in\Gamma_{V_\star}$, $z'\in C'$ and a real point $y'$ with $\|y'\|\le\mathrm{ht}(h)^{\#\Phi}$
and $\delta h=z'(y',1)$. By (a) (rational points; $\delta=\tilde\gamma$ for $\gamma=x_\star\delta x_\star^{-1}$, and $x\mapsto\gamma x$ permutes the rational frames),
$\sum_x|\mathrm{tm}_w(x;h)|=\sum_x|\mathrm{tm}_w(x;\delta h)|$, which by \eqref{p6:gf:top:eq:ctu} is at most
$M'\|\omega_{a,b}(\xi,z')\omega_{a,b}(1,(y',1))(w\otimes f_f)\|\le M'C_1\,\|\omega_\infty(1,y')w\|\,\|f_f\|$, where $C_1=\sup_{z'\in C'}\|\omega_{a,b}(\xi,z')\|<\infty$ (strong
continuity, \xlab{p3:gf:prop:weilop}(f), compactness and the uniform boundedness principle, as in the proof of \xlab{p3:lem:moderate}) and Part~III, \xlab{p3:gf:lem:sum}(a),(b)
was used. By \xlab{p3:lem:moderate}(a), $\|\omega_\infty(1,y')w\|\le C_0\|y'\|^{mt}\|w\|$; take $B=\#\Phi\cdot mt$.

\emph{(ii) Finite sums of terms as functionals.} Let $\mathsf t$ be a finite set of rational frames and $u=(u_x)_{x\in\mathsf t}$ numbers of modulus one, and put
$\Lambda(F')=\sum_{x\in\mathsf t}u_x\theta_0(F'[x^\flat])$, a bounded linear form on $\mathcal S(\mathcal W)$ ($|\Lambda(F')|\le M'\|F'\|$). It is invariant under $\varrho(\gamma)$ for every rational
$\gamma\in\mathcal W(E)$ that kills $k$: such a $\gamma$ is $\gamma_P+\gamma_0$ with rational $\gamma_P\in P$, $\gamma_0\in\mathcal W_0$ (the splitting is over $E$), orthogonal to each other,
so $\varrho(\gamma)=\varrho(\gamma_P)\varrho(\gamma_0)$; $\varrho(x^\flat\otimes e^\flat)\varrho(\gamma)=\beta(x^\flat\otimes e^\flat,\gamma_P)^2\varrho(\gamma)\varrho(x^\flat\otimes e^\flat)$ with
$\beta(x^\flat\otimes e^\flat,\gamma_P)^2=\psi(\mathrm{Tr}_{E/E^+}\jmath\langle\gamma_P,x^\flat\otimes e^\flat\rangle)=1$ (a rational argument); then $Z_P\circ\varrho(\gamma_P)=Z_P$ (\ref{p6:gf:ct:Z1}),
$Z_P\circ\varrho(\gamma_0)=\varrho_0(\gamma_0)\circ Z_P$ (\cref{p6:gf:ct:lem:stages}, first step) and $\theta_0\circ\varrho_0(\gamma_0)=\theta_0$ (rational invariance of the theta
functional, Part~III, \xlab{p3:gf:def:thetafunctional}). So $\Lambda(\varrho(\gamma)F')=\Lambda(F')$.

\emph{(iii) The mean over shifts along a short isotropic vector vanishes.} Let $\mathrm{ht}(h)>1$, $d\in L'_h$ isotropic with $\|d\|_h=\mathrm{ht}(h)^{-1}$
(\cref{p6:gf:tb:short}(i)), $D_1=d$ ($p_1=1$ column), and let $C$ be the rational matrix (E-coordinates of $X$) whose columns are the frames $k$ and $i$ of $D$, a basis
of $k^\perp$. Choose an integer $m_1\ge1$ with the columns of $C_1:=m_1C$ in $L_\xi$ ($q_1=m-p$ columns). \eqref{p6:gf:tb:eq:iso} holds ($d$ is isotropic), and
$B(z)=D_1zC_1^{\mathsf H}J$ kills $k$ since $C^{\mathsf H}Jk=0$. With $Y(z)$ as in Step~3 of the proof of \cref{p6:gf:tb:vanish} and
$M_\Lambda(u')=\int_{\mathcal Q}\Lambda(\omega_{a,b}(\xi,h)\varrho(Y(z))u')\,d\nu(z)$, \cref{p6:gf:tb:rankone}(i)--(iv) and \cref{p6:gf:tb:fund} hold verbatim, with $\theta$ replaced by $\Lambda$ in
(ii): $\omega_{a,b}(\xi,h)\varrho(Y(z))=\varrho(x'^{-1}B(z)x)\,\omega_{a,b}(\xi,h)$ by (B2), and $x'^{-1}B(z)x$ is a rational vector killing $k$, so (ii) above applies. Hence $M_\Lambda$ is
well defined and invariant under $\varrho(Y(z_0))$ for all adelic $z_0$. The proof of \cref{p6:gf:tb:vanish}(a) then shows $M_\Lambda(w\otimes f_f)=0$ for every $w$, with one change: there
$R\in\exGL_s(E_{w_1})$ was used; here $R^{\mathsf T}$ is the $w_1$-component of $(x_X\xi)^{-1}C_1$ (from $C_1^{\mathsf H}Jx_X\xi=((x_X\xi)^{-1}C_1)^{\mathsf H}$ at the finite places and
$c(c(\cdot))=\mathrm{id}$), and $r(X)=P^{\mathsf T}XR^{\mathsf T}\neq0$ for $X$ in the support of $\Phi_A$ at a place $w_1\in A$ because $XR^{\mathsf T}$ has a right inverse there (so
$(XR^{\mathsf T})^{\mathsf T}$ is injective and $P\neq0$). That $XR^{\mathsf T}$ has a right inverse: $\xi\in P_D(\bbA)$ preserves $k^\perp$, so $(x_X\xi)^{-1}C_1=m_1x_X^{-1}C\,N$ with
$N\in\exGL_{m-p}(\bbA_E)$, and $x_X^{-1}C$ has the same column span as the frame $(k|i)$ in frame coordinates (they differ by an invertible matrix on the right); on the large side $\Phi^{\exstd}_{\ell_S}(X)\neq0$ forces $\det(X_k|X_i)\neq0$ (Step~2), on the small side
$\Psi^t_{\bar S}(X)\neq0$ forces $\det X_k\neq0$ (Step~2); in both cases $X(k|i)$ has full rank $t$.

\emph{(iv) Conclusion.} Let $\ell(w)=\Lambda(\omega_{a,b}(\xi,h)(w\otimes f_f))$ on $\mathcal S_\infty$. By (i), $\|\ell\|\le C_3\mathrm{ht}(h)^B$. Choose the integer $m$ of Step~4 of the proof of \cref{p6:gf:tb:vanish}
for $f_f$ and representatives $z$ of $\mathcal Q$ as in \cref{p6:gf:tb:fund}; then $\varrho(Y(z))(w\otimes f_f)=\varrho_\infty(y(z))w\otimes f_f$ with $y(z)=Y(z)_\infty$, so the mean of
$\ell(\varrho_\infty(y(z))w)$ over $\mathcal Q$ is $M_\Lambda(w\otimes f_f)=0$, and by \cref{p6:gf:tb:rankone}(iv) $\|y(z)\|\le\eta:=C_\xi\,\mathrm{ht}(h)^{-1}$ with $C_\xi=\sqrt{q_1}R_m(\sum_j\|c_j\|^2_\xi)^{1/2}$
($c_j$ the columns of $C_1$; independent of $h$). \Cref{p6:gf:tb:shift} with $N=B$ gives $|\ell(\varphi_{\tilde x})|\le C_BC_3C_\xi^B\,\exmom_B(\tilde x)$. If $\mathrm{ht}(h)=1$, $|\ell(\varphi_{\tilde x})|\le
C_3\|\varphi_{\tilde x}\|\le C_3\|\mathfrak e_\infty\|\exmom_0(\tilde x)$. Choosing $u_x$ with $u_x\mathrm{tm}(x;\xi,h)=|\mathrm{tm}(x;\xi,h)|$, $\ell(\varphi_{\tilde x})=\sum_{x\in\mathsf t}|\mathrm{tm}(x;\xi,h)|$. The bound
does not depend on $\mathsf t$ or $h$; take $K=\max(C_BC_3C_\xi^B\exmom_B(\tilde x),\,C_3\|\mathfrak e_\infty\|\exmom_0(\tilde x))$.
\end{proof}

\emph{Integrability in (b).} Each $h\mapsto\mathrm{tm}(x;\xi,h)$ is continuous ($h\mapsto\omega_{a,b}(\xi,h)f$ is continuous, \xlab{p3:gf:prop:weilop}(f), and $F'\mapsto\theta_0(F'[x^\flat])$ is
bounded by \eqref{p6:gf:top:eq:ctu}), so the sum of the absolute values is lower semicontinuous, hence measurable; it is left $\Gamma_{V_\star}$-invariant by (a) and bounded
by \cref{p6:gf:top:bounded}. $[U(V_\star)]$ has finite volume (Part~III, \xlab{p3:prop:reduction}(c), for the space $V_\star$ of rank $r_\star\ge1$; a
point if $r_\star=0$). This proves (b).

\medskip\noindent\textbf{Step 6: (d)}\par
$V=\cV'\oplus W_1$ is an orthogonal sum in frame coordinates, so $\Hom(W_1,V)=\Hom(W_1,\cV')\oplus\Hom(W_1,W_1)$ is an orthogonal sum of data in the sense of Part~III,
\xlab{p3:gf:lem:sum}, with $\Lambda=\Lambda_1\times\Lambda_2$; by \xlab{p3:gf:lem:thetasum} $\theta_{W_1,V}=\theta_{W_1,\cV'}\otimes\theta_{W_1,W_1}$ (the choice made there), the vacuum is
the product of the vacua, and $\varrho\binom t0=\varrho_1(t)\otimes1$. The element $(g,\exdiag(u,l))$ preserves both summands; its multiplier is the product of the multipliers
(the block of sign $-1$ and the lattice $L=L_1\oplus L_2$ split), so by \xlab{p3:gf:lem:sum}(b) and \xlab{p3:gf:prop:realisation}(b) $\omega(g,\exdiag(u,l))$ acts factorwise. The
characters: $\gamma_1(\det u\det l)\gamma(\det g)^{-1}=\bigl(\gamma_1(\det u)\upsilon^p(\det g)^{-1}\bigr)\bigl(\gamma_1(\det l)\gamma_1(\det g)^{-1}\bigr)$ because
$\gamma=\nu^{-1}\upsilon^{m/2}=\nu^{-1}\upsilon^{p+j}=\upsilon^p\gamma_1$ ($m=2p+2j$).

\emph{Inherited at the places of use.} Step~1: the general Levi law \xlab{p3:gf:lem:levilaw} (proved in Part~III; it is input (Z4) of
\cref{p6:gf:ct:Z1,p6:gf:ct:Z2,p6:gf:ct:Z3}). Steps~1--3: (Z1), \cref{p6:gf:ct:lem:stages}, \cref{p6:gf:ct:lem:pterms} and \cref{p6:gf:ct:lem:zeroterm} (namely (Z1)--(Z3), (Z6) = Part~III
\xlab{p3:gf:lem:splitplace}, \xlab{p3:gf:lem:schrA}, Part~IV (I1)--(I4)), the split-place formula (P3) of the proof of \cref{p6:gf:tb:vanish} (through \cref{p6:gf:lem:Amodel}, proved); \cref{p6:ex:lem:tb}.
Step~4: (W3), \cref{p6:ex:lem:partners}. Step~5: Part~IV, \xlab{IV:gf:ctuniform} (it rests on Part~IV's (a), proved), Part~III \xlab{p3:gf:reduce} (whose proof
uses (W2)), \xlab{p3:lem:moderate}(a), the lemmas \cref{p6:gf:tb:shift}, \cref{p6:gf:tb:short}(i), \cref{p6:gf:tb:rankone}, \cref{p6:gf:tb:fund} and the proof of \cref{p6:gf:tb:vanish}
(with their inputs (P1)--(P3), (P5)), and the finite volume of $[U(V_\star)]$ (Part~III, \xlab{p3:prop:reduction}(c), proved there from Borel's theorem, opened).
All Part~III and Part~IV items named here are proved; no box is inherited. Step~6: Part~III \xlab{p3:gf:lem:sum}, \xlab{p3:gf:lem:thetasum}, \xlab{p3:gf:prop:realisation}.

\emph{Comparison with the formal proof.} The term formula is the formal proof's (characters, $\Lambda_\star$, finite slices, $\varepsilon_\nu$, $\kappa_\star$, $e_n$, $c_n$); the slices at the
places of $A$ are computed from the closed form of \cref{p6:gf:ct:lem:zeroterm} instead of the formal proof's mixed model. The bounded sum follows the formal proof's route
(short isotropic vector of the target, frame of $k^\perp$ in the source, support of the finite datum), with two changes: the growth step uses the scalar bound
\xlab{IV:gf:ctuniform} instead of a bound for the norms of the slices, and the decay step reuses \cref{p6:gf:tb:shift,p6:gf:tb:vanish} instead of the formal
proof's general decay estimate.
 \end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace rapid data with prescribed slices]\label{p6:gf:top:sections}
Let $V_\star$ be a space of rank $r_\star$, $\tau$ a smooth compactly supported function on $\exMat{r_\star}{p}(\C)^\Phi$, $k$ a smooth map from an open set
containing $\mathrm{supp}\,\tau$ to $U(V_\star)(E^+\otimes\R)$, and $\phi_0$ a rapidly decreasing real datum of $(W_1,V_\star)$, with the Weil representation
$\omega^\star$ of \cref{p6:gf:top:terms}(c).
\begin{enumerate}[label=(\alph*)]
\item There is a rapidly decreasing real datum $\tilde x$ of $(X,V_\star)$ with $S_Z\tilde x=\tau(Z)\,\omega^\star_\infty(1,k(Z))\phi_0$ for every $Z$ (and $0$ off $\mathrm{supp}\,\tau$).
\item If $k\equiv1$, the zero term of $\tilde x$ along $\bar D$ (its real slice along the opposite splitting at $0$) is $\kappa'_D\bigl(\int\tau(Z)\,dZ\bigr)\phi_0$,
with $dZ$ Lebesgue measure and $\kappa'_D\neq0$ depending only on $D$ and $V_\star$.
\end{enumerate}
For $p=0$ the slice and the zero term are the identity.
\end{lemma}

\begin{proof}
\emph{Idea of the proof.} In the closed form of \cref{p6:gf:ct:lem:zeroterm}, the real slice of a real datum $\tilde v(p+w+q)$ at a point $\zeta$ of $P^\vee_\infty$ is a
Fourier transform in the variable $p\in P_\infty$, evaluated at $\zeta$, against a Gaussian in $q+\zeta$. A datum of the form (Gaussian in $q$)$\times$(phase)$\times\kappa(p,w)$
therefore has as slices the Fourier transform of $\kappa$ times a positive Gaussian of $\zeta$; prescribing the slices is Fourier inversion. Integrating the slices over
$\zeta$ turns the Fourier transform into a Gaussian in $p$, which is the zero term along the opposite splitting. The family
$\omega^\star_\infty(1,k(Z))\phi_0$ is represented by an explicit smooth family of real data with uniform moment bounds.

We use the setting of \cref{p6:gf:top:def:slice}: $t=r_\star$, $\mathcal W_\infty=P_\infty\oplus\mathcal W_{0,\infty}\oplus P^\vee_\infty$ (euclidean orthogonal, \cref{p6:gf:ct:def:adaptedwitt}(i)),
$\beta$, $\mathrm{vac}$, $b_\tau=\Im\tau(\jmath)$ (written $s_\tau$ in \cref{p6:gf:ct:lem:zeroterm}, where $G_\infty(q)=\prod_\tau\exp(-2\pi s_\tau|q_\tau|^2)$; in \cref{p6:gf:top:terms} $s_\tau$ denotes the component of $\hat\alpha$) and $G=G_\infty$ on $P^\vee_\infty$ as in \cref{p6:gf:ct:lem:zeroterm}, $G_P(p)=\prod_\tau\exp(-2\pi b_\tau|p_\tau|^2)$ on $P_\infty$, and $dp$,
$dw$, $dq$ the Lebesgue measures of the euclidean structures (another choice changes the constants below by positive factors). Recall $\beta(x,y)=1$ if $x,y\in P^\vee$, and
if $x\in P\oplus P^\vee$, $y\in\mathcal W_0$; $\beta(x,y)^{-1}=\beta(y,x)$; and $\beta(y,x)=\prod_\tau\exp(2\pi ib_\tau\Im h(x,y)_\tau)$ at the infinite places. For $p=0$ there is
nothing to prove ($P=P^\vee=0$, slice and zero term are the identity); let $p\ge1$.

\begin{enumerate}[label=(TB\arabic*)]\setcounter{enumi}{2}
\item (\emph{Fourier analysis on $\R^d$}; classical, proved below.) Let $U,U'$ be finite-dimensional real vector spaces with Lebesgue measures and
$B\colon U'\times U\to\R$ a non-degenerate bilinear form. For $g\in C^\infty_c(U')$ put $\check g(u)=\int_{U'}e^{-2\pi iB(u',u)}g(u')\,du'$. (i) There is $c_B>0$ (depending on
$B$ and the measures) with $\int_Ue^{2\pi iB(u',u)}\check g(u)\,du=c_B\,g(u')$ for all $u'$. (ii) For every $K\in\N$ there is $C_K$ with
$(1+|u|^2)^K|\check g(u)|\le C_K\sum_{|\alpha|\le2K}\int|\partial^\alpha g|$ ($|\cdot|$ a fixed euclidean norm, $\partial^\alpha$ the partial derivatives in fixed linear coordinates).
(iii) $\int_{\R^d}e^{2\pi i\langle\xi,u\rangle}e^{-\pi a|u|^2}du=a^{-d/2}e^{-\pi|\xi|^2/a}$ for $a>0$.
\end{enumerate}
\emph{Proof of (TB3).} (iii) For $d=1$ let $\Phi(\xi)=\int_\R e^{2\pi i\xi u}e^{-\pi u^2}du$. Then $\Phi(0)>0$ and
$\Phi(0)^2=\int_{\R^2}e^{-\pi|v|^2}dv=\int_0^\infty2\pi r\,e^{-\pi r^2}dr=1$, so $\Phi(0)=1$. Differentiating under the integral (the derivative of the
integrand is dominated by $2\pi|u|e^{-\pi u^2}$) and integrating by parts,
$\Phi'(\xi)=\int2\pi iu\,e^{2\pi i\xi u}e^{-\pi u^2}du=-i\int e^{2\pi i\xi u}\tfrac{d}{du}e^{-\pi u^2}du=-2\pi\xi\,\Phi(\xi)$, so $\Phi(\xi)=e^{-\pi\xi^2}$. The
substitution $u\mapsto a^{-1/2}u$ gives $\int_\R e^{2\pi i\xi u}e^{-\pi au^2}du=a^{-1/2}e^{-\pi\xi^2/a}$, and on $\R^d$ the integral is the product of $d$
such integrals (Fubini).
For (i) and (ii) choose bases $e'_1,\dots,e'_d$ of $U'$ and $e_1,\dots,e_d$ of $U$ with $B(e'_j,e_k)=\delta_{jk}$ ($B$ is non-degenerate, so
$\dim U=\dim U'=d$ and $e_k$ may be taken dual to $e'_j$ under $B$), and write $u'=\sum_jx_je'_j$, $u=\sum_ky_ke_k$. Then $B(u',u)=x\cdot y$, $du'=a'\,dx$ and
$du=a\,dy$ with constants $a,a'>0$, and $\check g(y)=a'\int_{\R^d}e^{-2\pi ix\cdot y}g(x)\,dx$.
(ii) As $g$ has compact support, integration by parts in $x_j$ gives $2\pi iy_j\,\check g(y)=a'\int e^{-2\pi ix\cdot y}\,\partial_{x_j}g(x)\,dx$, and by
iteration $(1+4\pi^2|y|^2)^K\check g(y)=a'\int e^{-2\pi ix\cdot y}\bigl((1-\Delta_x)^Kg\bigr)(x)\,dx$, with $|y|$ the euclidean norm of the coordinate vector and
$\Delta_x=\sum_j\partial_{x_j}^2$. So $(1+4\pi^2|y|^2)^K|\check g(y)|\le a'\sum_{|\beta|\le2K}c_\beta\int|\partial_x^\beta g|\,dx$ with binomial constants $c_\beta$.
The fixed norm of $u$ is at most a constant times $|y|$; each $\partial_x^\beta$ is a linear combination, with constant coefficients, of the derivatives
$\partial^\alpha$ with $|\alpha|=|\beta|$ in the fixed coordinates; and $dx$ is a constant multiple of $du'$. This gives (ii).
(i) By (ii) with $K=d$, $\check g$ is integrable on $U$. Let $x_0$ be the coordinate vector of $u'$. By dominated convergence ($\check g$ is integrable),
$\int_Ue^{2\pi iB(u',u)}\check g(u)\,du=\lim_{\varepsilon\to0}a\int e^{2\pi ix_0\cdot y}\check g(y)\,e^{-\pi\varepsilon|y|^2}dy$. For fixed $\varepsilon>0$, by Fubini ($|g(x)|e^{-\pi\varepsilon|y|^2}$ is
integrable on $\R^d\times\R^d$), (iii) with $a=\varepsilon$, and the substitution $x=x_0-\varepsilon^{1/2}t$,
\[
a\int e^{2\pi ix_0\cdot y}\check g(y)\,e^{-\pi\varepsilon|y|^2}dy=aa'\int g(x)\,\varepsilon^{-d/2}e^{-\pi|x_0-x|^2/\varepsilon}dx=aa'\int g(x_0-\varepsilon^{1/2}t)\,e^{-\pi|t|^2}dt ,
\]
which tends to $aa'g(x_0)$ as $\varepsilon\to0$ by dominated convergence ($g$ is bounded and continuous, and $\int e^{-\pi|t|^2}dt=1$ by (iii) at $\xi=0$). So (i)
holds with $c_B=aa'$.
 
\medskip\noindent\textbf{Step 1: slices as Fourier transforms; the zero term along $\bar D$}\par
\begin{lemma}[\AnalysisTag{ANA}\enspace slices and the opposite zero term]\label{p6:gf:top:slicefourier}
Let $\tilde v$ be a real datum of $(X,V_\star)$ and, for $\zeta\in P^\vee_\infty$, $S^\circ_\zeta\tilde v=Z_\infty(\varrho_\infty(\zeta)\tilde v)$, so that $S_Z=S^\circ_{\zeta(Z)}$ with
$\zeta(Z)=(\hat\alpha_\infty Z)\otimes e^\flat$, an $\R$-linear bijection of $\exMat tp(\C)^\Phi$ onto $P^\vee_\infty$.
\begin{enumerate}[label=(\roman*)]
\item For every $\zeta$ and almost every $w$ (every $w$ where the integral converges absolutely),
$\displaystyle(S^\circ_\zeta\tilde v)(w)=\int_{P_\infty\times P^\vee_\infty}\beta(\zeta,p)^2\,\beta(p,q)^{-1}\,\tilde v(p+w+q)\,G(q+\zeta)\,dp\,dq$.
\item $\bar Z_\infty\tilde v=\kappa_G^{-1}\int_{P^\vee_\infty}S^\circ_\zeta\tilde v\,d\zeta=\kappa_G^{-1}J_\alpha\int S_Z\tilde v\,dZ$, with $\kappa_G=\prod_\tau(2b_\tau)^{-m_\tau}$ ($m_\tau=\dim_\C P_\tau$) and
$J_\alpha>0$ the constant with $d\zeta=J_\alpha\,dZ$; the integrals converge absolutely for almost every $w$, and the represented vector of $\int S_Z\tilde v\,dZ$ is the integral
of the represented vectors.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $(\varrho_\infty(\zeta)\tilde v)(y)=\beta(\zeta,y)\tilde v(y-\zeta)$, and for $y=p+w+q$, $\beta(\zeta,y)=\beta(\zeta,p)$. In the formula of \cref{p6:gf:ct:lem:zeroterm}(a) substitute $q\mapsto q+\zeta$:
$\beta(p,q+\zeta)^{-1}=\beta(p,q)^{-1}\beta(p,\zeta)^{-1}=\beta(p,q)^{-1}\beta(\zeta,p)$, which gives (i).
(ii) $\int\!\!\int\!\!\int|\tilde v(p+w+q)|G(q+\zeta)\,d\zeta\,dp\,dq\,dw=\int G\cdot\int|\tilde v|<\infty$, so Fubini applies. For fixed $p,q$, substituting $\zeta=\zeta'-q$ and using
bilinearity, $\int\beta(\zeta,p)^2G(q+\zeta)\,d\zeta=\beta(q,p)^{-2}\hat G(p)$ with $\hat G(p)=\int_{P^\vee_\infty}\beta(\zeta,p)^2G(\zeta)\,d\zeta$. Write $\zeta=\eta u$ with $u\in P_\tau$
(\cref{p6:gf:ct:def:adaptedwitt}(i); $\eta$ is a euclidean isometry); then $h(p,\eta u)=(p,u)$ and $\Im(p,u)=\langle ip,u\rangle_\R$ ($\langle\ ,\ \rangle_\R=\Re(\ ,\ )$), so
$\beta(\zeta,p)^2=\exp(2\pi i\langle2b_\tau ip,u\rangle_\R)$ and by (TB3)(iii) (with $a=2b_\tau$, $d=2m_\tau$) $\hat G=\kappa_GG_P$. Hence
$\int S^\circ_\zeta\tilde v(w)\,d\zeta=\kappa_G\int\!\!\int\beta(q,p)^{-1}\tilde v(q+w+p)G_P(p)\,dq\,dp$ (as $\beta(p,q)^{-1}\beta(q,p)^{-2}=\beta(q,p)^{-1}$), which is $\kappa_G\bar Z_\infty\tilde v(w)$ by
\cref{p6:gf:ct:lem:zeroterm}(a) for the opposite splitting (absorbed part $P^\vee$, Gaussian on $P$). The change of variables $\zeta=\zeta(Z)$ gives the second form. The last
assertion is Fubini for $\int\!\!\int S_Z\tilde v(w)\varrho_\infty(w)\mathrm{vac}\,dw\,dZ$ ($\varrho_\infty(w)\mathrm{vac}$ has constant norm).
\end{proof}

\begin{remark}[zero terms along composite splittings]\label{p6:gf:top:rem:composite}
Let $\mathcal W=\mathcal P_1\oplus\mathcal W_1\oplus\mathcal P_1^\vee$ and $\mathcal W_1=\mathcal P_2\oplus\mathcal W_2\oplus\mathcal P_2^\vee$ be adapted, with $\mathcal P=\mathcal P_1\oplus\mathcal P_2$ adapted as well. Then
$Z^{\mathcal P}_\infty=Z^{\mathcal P_2}_\infty\circ Z^{\mathcal P_1}_\infty$ on real data (the archimedean zero terms of \cref{p6:gf:ct:lem:zeroterm}): in the composite, the variables are
$p_1,p_2,q_1,q_2$ with $p_1\perp q_2$ and $p_2\perp q_1$, so $\beta(p_1,q_1)\beta(p_2,q_2)=\beta(p_1+p_2,q_1+q_2)$, $G(q_1)G(q_2)=G(q_1+q_2)$ (euclidean orthogonality), and
the Lebesgue measures multiply. Applied to the lines $l_1,\dots,l_p$ of $\bar D$ (one-line splittings of $X$, $X_1$, \dots), the zero term along $\bar D$ is the composite of the
zero terms along the lines of $\bar D$. For one line $A$ (stabilised line $Ee_A$, absorbed block $P^U_A$ of the maps on $f_A$), the zero term of a real datum $y$ of $(W',U)$ in
this sense is $Z_\infty y$ for $P^U_A\oplus\Hom(W,U)\oplus P^{U\vee}_A$;
\cref{p6:ex:lem:CTsmall} defines $y_0$ as this real datum. With this reading, the zero term along $\bar D$ in \cref{p6:ex:prop:top} is the zero term of
\cref{p6:ex:lem:CTsmall} iterated over the lines of $\bar D$ (the form in which \cref{p6:ex:prop:descent} uses it, for splittings whose stabilised lines are those of $\bar D$).
\end{remark}

\medskip\noindent\textbf{Step 2: smooth families of real data}\par
Call a function $\sigma(Z,w)$ on $\exMat tp(\C)^\Phi\times\mathcal W_{0,\infty}$ an \emph{admissible family} (of real data $\sigma(Z)=\sigma(Z,\cdot)$ of $(W_1,V_\star)$) if it vanishes for $Z$ outside a
compact set, $Z\mapsto\sigma(Z,w)$ is $C^\infty$ for every $w$, and $\int\!\!\int(1+\|w\|)^N|\partial^\alpha_Z\sigma(Z,w)|\,dZ\,dw<\infty$ for all $N$ and all multi-indices $\alpha$ (real
coordinates of $Z$; $\partial^\alpha_Z\sigma$ is measurable as a limit of difference quotients). A linear change of the variable $Z$ preserves admissibility.

\begin{lemma}[\AnalysisTag{REP}\enspace a smooth family representing $\omega^\star_\infty(1,k(Z))\phi_0$]\label{p6:gf:top:family}
Let $\tau$, $k$, $\phi_0$ be as in \cref{p6:gf:top:sections}. For a real datum $\phi$ of $(W_1,V_\star)$ let $\phi^c(w)=\int\phi(y)\beta(y,w)\mathrm{vac}(w-y)\,d\mu_0(y)$, with $\mu_0$ the measure of $\mathcal W_{0,\infty}$ with which real data
represent vectors (\cref{p6:ex:ss:setting}, ``Real data''), and for $k_0\in U(V_\star)(E^+\otimes\R)$
let $\hat k_0$ be the map $X\mapsto k_0X$ of $\mathcal W_{0,\infty}$ and $R_{k_0}\phi(w)=a_\infty(\det k_0)\,\Delta_\infty(\hat k_0)\,\phi^c(\hat k_0^{-1}w)$, with $a$ the character of $\omega^\star$ on $\det$
of $U(V_\star)$ and $\Delta_\infty$ the archimedean multiplier. Then $R_{k_0}\phi$ represents $\omega^\star_\infty(1,k_0)\phi$, and $\sigma(Z,w)=\tau(Z)\,(R_{k(Z)}\phi_0)(w)$ (and $0$ for $Z$ off
$\mathrm{supp}\,\tau$) is an admissible family.
\end{lemma}

\begin{proof}
$\phi^c$ is the coefficient function of the vector $\varphi_\phi=\int\phi(y)\varrho_\infty(y)\mathrm{vac}\,dy$ represented by $\phi$ (evaluation is continuous, Part~III, \xlab{p3:gf:lem:model}(a);
$(\varrho(y)\mathrm{vac})(w)=\beta(y,w)\mathrm{vac}(w-y)$), so $\phi^c\in\mathcal S_\infty$ and, by \xlab{p3:gf:lem:schur}(a), $\phi^c$ as a real datum represents $\varphi_\phi$. The archimedean
factor carries the action of the real points as a multiplier action with cocycle $1$ (Part~III, \xlab{p3:gf:prop:realisation}(b), \xlab{p3:gf:lem:sum}(b); proof of \xlab{p3:lem:moderate}(a),
the proof of Part~III, \xlab{p3:lem:moderate}, where $\Delta_\infty(\hat k_0)=\prod_\tau\overline{\det d_\tau(\hat k_0)}$, $d_\tau$ the principal submatrix on the coordinates of sign $-1$). By \xlab{p3:gf:prop:weilop}(d),
$\omega_\infty(\hat k_0)\varphi_\phi=\Delta_\infty(\hat k_0)\int\phi^c(\hat k_0^{-1}y)\varrho_\infty(y)\mathrm{vac}\,dy$; with the character, $R_{k_0}\phi$ represents $\omega^\star_\infty(1,k_0)\varphi_\phi$.

\emph{Admissibility.} Let $K'\subset$ (domain of $k$) be a compact neighbourhood of $\mathrm{supp}\,\tau$. On $K'$ the maps $Z\mapsto\hat k(Z)^{-1}$, $a_\infty(\det k(Z))$ and
$\Delta_\infty(\hat k(Z))$ (a polynomial in the real coordinates of $k(Z)$) are smooth with bounded derivatives of every order; and the real Jacobian of $\hat k(Z)$ is
$|\det k(Z)|^{2n_1}=1$. Write $\beta(y,u)=\exp(iB_0(y,u))$ with $B_0$ real bilinear and $\mathrm{vac}(u)=\exp(-Q(u))$, $Q$ positive definite (\xlab{p3:gf:subsubsec:realisation}). By the
chain rule, $\partial^\alpha_Z$ of $\vartheta(Z,w,y)=\beta(y,\hat k(Z)^{-1}w)\mathrm{vac}(\hat k(Z)^{-1}w-y)$ is $\vartheta$ times a polynomial in the derivatives of $B_0(y,\hat k(Z)^{-1}w)$ and of
$Q(\hat k(Z)^{-1}w-y)$, so, with $u=\hat k(Z)^{-1}w-y$ and $|w|\le C(|u|+|y|)$,
\[
|\partial^\alpha_Z\vartheta(Z,w,y)|\le C_\alpha(1+|y|)^{2|\alpha|}(1+|u|)^{4|\alpha|}e^{-Q(u)}\qquad(Z\in K').
\]
This dominates the derivatives under $\int\phi_0(y)\cdots dy$ (as $\exmom_{2|\alpha|}(\phi_0)<\infty$), so $Z\mapsto\phi_0^c(\hat k(Z)^{-1}w)$ is smooth with these derivatives, and, substituting $w\mapsto u$
(Jacobian $1$),
\[
\textstyle\int(1+|w|)^N|\partial^\alpha_Z\phi_0^c(\hat k(Z)^{-1}w)|\,dw\le C\int|\phi_0(y)|(1+|y|)^{N+2|\alpha|}dy\cdot\int(1+|u|)^{N+4|\alpha|}e^{-Q(u)}du<\infty
\]
uniformly for $Z\in K'$. With Leibniz's rule for the smooth factors $\tau$, $a_\infty(\det k)$, $\Delta_\infty(\hat k)$, and the compact support of $\tau$, $\sigma$ is admissible.
\end{proof}

\medskip\noindent\textbf{Step 3: data with prescribed slices}\par
\begin{lemma}[\AnalysisTag{ANA}\enspace prescribed slices]\label{p6:gf:top:prescribe}
For every admissible family $\sigma$ there is a rapidly decreasing real datum $\tilde x$ of $(X,V_\star)$ with $S_Z\tilde x=\sigma(Z)$ (as functions) for every $Z$.
\end{lemma}

\begin{proof}
Let $\sigma^\circ(\zeta,w)=\sigma(Z,w)$ for $\zeta=\zeta(Z)$; it is admissible in $\zeta$. Define $B(\zeta,p)=2\sum_\tau b_\tau\Im h(p,\zeta)_\tau$ on $P^\vee_\infty\times P_\infty$, so
$\beta(\zeta,p)^2=e^{2\pi iB(\zeta,p)}$; $B$ is non-degenerate (if $B(\zeta,\cdot)=0$, replacing $p$ by $ip$ gives $h(p,\zeta)=0$ for all $p\in P_\infty$, and $h$ pairs $P_\tau$ and
$P^\vee_\tau=\eta P_\tau$ perfectly). Put
\[
N(\zeta)=\int_{P^\vee_\infty}G(q)G(q+\zeta)\,dq=\prod_\tau(4b_\tau)^{-m_\tau}e^{-\pi b_\tau|\zeta_\tau|^2}>0,\qquad g(\zeta,w)=\sigma^\circ(\zeta,w)/N(\zeta),
\]
\[
\kappa(p,w)=c_B^{-1}\int_{P^\vee_\infty}e^{-2\pi iB(\zeta,p)}g(\zeta,w)\,d\zeta,\qquad \tilde x(p+w+q)=G(q)\,\beta(q,p)^{-1}\,\kappa(p,w)
\]
($N$ by completing the square; $c_B$ of (TB3)(i) for $U'=P^\vee_\infty$, $U=P_\infty$). For every $w$, $g(\cdot,w)\in C^\infty_c$, so by (TB3)(i) $\int e^{2\pi iB(\zeta,p)}\kappa(p,w)\,dp=g(\zeta,w)$, and by
(TB3)(ii)
\[
|\kappa(p,w)|\le C_K(1+|p|^2)^{-K}\textstyle\sum_{|\alpha|\le2K}\int|\partial^\alpha_\zeta g(\zeta,w)|\,d\zeta .
\]
\emph{Moments.} $(1+\|p+w+q\|)^M\le C(1+|p|)^M(1+|w|)^M(1+|q|)^M$, so, for $2K>M+\dim_\R P_\infty$,
$\exmom_M(\tilde x)\le C\int(1+|q|)^MG(q)dq\int(1+|p|)^{M-2K}dp\sum_{|\alpha|\le2K}\int\!\!\int(1+|w|)^M|\partial^\alpha_\zeta g(\zeta,w)|\,d\zeta\,dw<\infty$, since $1/N$ is smooth and $\sigma^\circ$ is
admissible (the derivatives of $1/N$ are bounded on the compact $\zeta$-support). So $\tilde x$ is rapidly decreasing (it is measurable, $\kappa$ being an integral of a jointly
measurable function).
\emph{Slices.} By \cref{p6:gf:top:slicefourier}(i), since $\beta(p,q)^{-1}\beta(q,p)^{-1}=1$,
\[
(S^\circ_\zeta\tilde x)(w)=\int G(q)G(q+\zeta)\,dq\cdot\int\beta(\zeta,p)^2\kappa(p,w)\,dp=N(\zeta)\,g(\zeta,w)=\sigma^\circ(\zeta,w)
\]
for every $\zeta$ and $w$ (the integrals converge absolutely: $\kappa(\cdot,w)$ is integrable for every $w$). With $\zeta=\zeta(Z)$ this is $S_Z\tilde x=\sigma(Z)$.
\end{proof}

\medskip\noindent\textbf{Step 4: proof of \cref{p6:gf:top:sections}}\par
(a) Let $\sigma$ be the admissible family of \cref{p6:gf:top:family} and $\tilde x$ the datum of \cref{p6:gf:top:prescribe}. Then $S_Z\tilde x=\sigma(Z)$ represents
$\tau(Z)\,\omega^\star_\infty(1,k(Z))\phi_0$ for every $Z$, and is $0$ for $Z$ off $\mathrm{supp}\,\tau$.

(b) For every $\tilde x$ as in (a) (not only the one constructed), \cref{p6:gf:top:slicefourier}(ii) gives that $\bar Z_\infty\tilde x$ represents $\kappa_G^{-1}J_\alpha\int\tau(Z)\,\omega^\star_\infty(1,k(Z))\phi_0\,dZ$.
If $k\equiv1$ this is $\kappa'_D\bigl(\int\tau(Z)\,dZ\bigr)\phi_0$ with $\kappa'_D=\kappa_G^{-1}J_\alpha>0$, which depends only on the dimensions of $D$ and $V_\star$, the $\Im\tau(\jmath)$, the $s_\tau$ and the Lebesgue
normalisations. The case $p=0$ was noted at the beginning.

\emph{Inherited.} \Cref{p6:gf:ct:lem:zeroterm} (which inherits (Z1), (Z2) of \cref{p6:gf:ct:Z1,p6:gf:ct:Z2} and (Z6), see there); Part~III \xlab{p3:gf:lem:model},
\xlab{p3:gf:lem:schur}, \xlab{p3:gf:prop:weilop}, \xlab{p3:gf:prop:realisation} (base items (B1), (B2), proved), \xlab{p3:gf:lem:sum}; base item (TB3) (proved here).

\emph{Comparison with the formal proof.} The formal proof obtains a section with prescribed slices in its mixed model and identifies the zero term of the opposite splitting with the
integral of the slices; here both are computed from the closed form of the zero term, by Fourier inversion in the absorbed variable. The formal proof normalises the bump
function so that the opposite zero term is the given vector; the same normalisation is done in \cref{p6:gf:top:terms} (the constant $\kappa$ before \cref{p6:gf:top:support}).
 \end{proof}

\medskip\noindent\textbf{A smooth form of Witt's theorem}\par
\begin{lemma}[\NumberTag{LIN}\enspace smooth Witt]\label{p6:gf:top:witt}
Let $\varepsilon$ be an invertible hermitian $r\times r$ matrix, $e_0\in\exMat rp(\C)$ with $G_0=e_0^*\varepsilon e_0$ invertible, and $z_0\in\exMat r{r-p}(\C)$ with
$(e_0|z_0)$ invertible and $e_0^*\varepsilon z_0=0$. There are an open neighbourhood $U_1$ of $e_0$ and real-analytic maps $k\colon U_1\to U(\varepsilon)$,
$c\colon U_1\to\exGL_p(\C)$ with $k(e_0)=1$ and $k(y)\,e_0\,c(y)=y$ for $y\in U_1$.
\end{lemma}
\begin{proof}
Let $f(X)=\sum_{i\ge0}\binom{-1/2}{i}X^i$, convergent for $\|X\|<1$ (operator norm), with $f(X)^2=(1+X)^{-1}$; $f$ has real coefficients, so
$f(X)^*=f(X^*)$, and $f(PQ)P=Pf(QP)$ (true for each power). For $y$ near $e_0$ put $G_y=y^*\varepsilon y$, $A(y)=f(G_0^{-1}G_y-1)$, $y'=yA(y)$. Then, as
$A(y)^*=f(G_yG_0^{-1}-1)$,
\[
y'^*\varepsilon y'=f(G_yG_0^{-1}-1)\,G_y\,f(G_0^{-1}G_y-1)=G_y\,f(G_0^{-1}G_y-1)^2=G_y(G_0^{-1}G_y)^{-1}=G_0 .
\]
Let $H_0=z_0^*\varepsilon z_0$ (invertible, since $\varepsilon$ is and $(e_0|z_0)$ is an invertible matrix with $e_0\perp z_0$), $z_y=z_0-y'G_0^{-1}y'^*\varepsilon z_0$
(so $y'^*\varepsilon z_y=0$), $H_y=z_y^*\varepsilon z_y$ and $z'_y=z_yf(H_0^{-1}H_y-1)$; as above $z'^*_y\varepsilon z'_y=H_0$, and $y'^*\varepsilon z'_y=0$. Put
$k(y)=(y'\,|\,z'_y)(e_0\,|\,z_0)^{-1}$. Then $k(y)^*\varepsilon k(y)=(e_0|z_0)^{-*}\exdiag(G_0,H_0)(e_0|z_0)^{-1}=\varepsilon$, $k(y)e_0=y'=yA(y)$, so
$k(y)e_0A(y)^{-1}=y$, and at $y=e_0$: $A=1$, $z_y=z_0$, $k=1$. All maps are real-analytic on the open set $U_1$ where $\|G_0^{-1}G_y-1\|<1$ and
$\|H_0^{-1}H_y-1\|<1$, which contains $e_0$. Put $c(y)=A(y)^{-1}$.
\end{proof}
We apply this at each $\tau\in\Phi$ to $\varepsilon=\varepsilon_V$, $e_0$ as above (so $G_0=\varepsilon_{\cV'}$) and $z_0=\binom0{1_{n_1}}$, and write $k(y)=(k(y_\tau))_\tau$
for families $y=(y_\tau)\in\exMat rp(\C)^\Phi$ in $U_1^\Phi$.

\emph{Projection to a span.} Let $\mathcal N\subset\exMat rp(\C)^\Phi$ be the open set of families of frames of rank $p$ with invertible Gram matrices $Z^*\varepsilon_VZ$.
For $Z\in\mathcal N$ let $\pi(Z)=Z(Z^*\varepsilon_VZ)^{-1}Z^*\varepsilon_Ve_0$ (componentwise), the $\varepsilon_V$-orthogonal projection of $e_0$ to the span of $Z$; it is
real-analytic on $\mathcal N$, depends only on the span of $Z$ ($Z\mapsto ZC$ with $C$ invertible does not change it), and $\pi(e_0)=e_0$.

\medskip\noindent\textbf{Construction of the real data}\par
Fix $\sigma\ge0$ smooth with compact support in $U_1^\Phi\cap\mathcal N$ (componentwise frames near $e_0$), $\sigma(e_0)=1$, and so small that every $y\in\mathrm{supp}\,\sigma$
has rank $p$ and Gram matrix $y^*\varepsilon_Vy$ with the signature of $\varepsilon_{\cV'}$ at every $\tau$. For $Z\in\mathcal N$ with $\pi(Z)\in U_1^\Phi$ put
$w(Z)=k(\pi(Z))^{-1}Z$, write $w(Z)_\uparrow$ for its upper $p\times p$ block, and
\[
\tau(Z)=\sigma(\pi(Z))\,\sigma(w(Z))\prod_{\tau'\in\Phi}\overline{\det w(Z)_{\uparrow,\tau'}}^{\,2\mu^+(\tau')},\qquad\tau(Z)=0\text{ otherwise.}
\]
\emph{$\tau$ is smooth with compact support.} On $\mathcal N\cap\pi^{-1}(U_1^\Phi)$ it is a product of smooth functions; on the open set
$\mathcal N\smallsetminus\pi^{-1}(\mathrm{supp}\,\sigma)$ it vanishes; these two open sets cover $\mathcal N$. If $\tau(Z)\neq0$ then $Z=k(y)w$ with
$y=\pi(Z)\in\mathrm{supp}\,\sigma$ and $w\in\mathrm{supp}\,\sigma$, so $\mathrm{supp}\,\tau$ lies in the compact set $C_\tau=\{k(y)w:y,w\in\mathrm{supp}\,\sigma\}$, whose
elements have rank $p$ and Gram matrices $w^*\varepsilon_Vw$ invertible; so $C_\tau\subset\mathcal N$, and $\tau$, extended by $0$, is smooth on all of
$\exMat rp(\C)^\Phi$.

Similarly let $\tau'(Z')=\sigma\binom{Z'}0\prod_{\tau}|\det Z'_\tau|^{2(j+\mu^+(\tau))}$ for $Z'\in M_p(\C)^\Phi$, smooth, $\ge0$, compactly supported, $\tau'(1_p)=1$.
By \cref{p6:gf:top:sections} (for $V_\star=\cV'$, $k\equiv1$, $\phi_0=v$) there is a rapidly decreasing $x'_0$ of $(X,\cV')$ with slices $S_{Z'}x'_0=\tau'(Z')v$
and zero term $\kappa'_D(\int\tau')v$ along $\bar D$; the integral is positive. Put
\[
\kappa=\Bigl(\kappa'_D\int\tau'(Z')\,dZ'\Bigr)^{-1},\qquad x'=\kappa\,x'_0 .
\]
Then $x'$ is rapidly decreasing, its zero term along $\bar D$ is $v$, and $S_{Z'}x'=\kappa\tau'(Z')v$. By \cref{p6:gf:top:sections}(a) (for $V_\star=V$, the map
$Z\mapsto k(\pi(Z))$, smooth on the open set $\mathcal N\cap\pi^{-1}(U_1^\Phi)\supset\mathrm{supp}\,\tau$, and $\phi_0=v\boxtimes v_1$, a rapidly decreasing real datum of
$(W_1,V)$, the external product of Fock vectors in the coordinates of $\Hom(W_1,\cV')\oplus\Hom(W_1,W_1)$) there is a rapidly decreasing $x$ of $(X,V)$ with
\[
S_Zx=\kappa\,\tau(Z)\,\omega^V_\infty\bigl(1,k(\pi(Z))\bigr)(v\boxtimes v_1).
\]
Neither $x$ nor $x'$ depends on $\nu$; they depend on $\mu$ (through $\mu^+$ and the Weil representation $\omega^V_\infty$, whose archimedean characters are
fixed by the weight, Part~III, \xlab{p3:lem:weilformulas}(W4)).

\medskip\noindent\textbf{Unfolding}\par
Fix a split tame character $\nu$ of weight $\mu$ (so $\mu=\mu^+\ge1$), and let $F^{\exlg}=\Theta^{\exlg}_\nu(x,\Phi^{\exstd}_{\ell_S})$,
$F^{\exsm}=\Theta^{\exsm}_\nu(x',\Psi^{\exstd}_{\ell_S})$, with terms $\mathrm{tm}^{\exlg}$, $\mathrm{tm}^{\exsm}$ (\cref{p6:gf:top:terms}).

\emph{Small side.} For $T=J'$ the rational frames $x\in M_p(E)$ with $x^*J'x=J'$ are the elements of $U(J')(E)$. By \cref{p6:gf:top:terms}(a),(b) and the
unfolding of $\sum_{\gamma\in\Gamma_{\cV'}}\int_{\Gamma_{\cV'}\backslash U(\cV')(\bbA)}$ (Tonelli first, for the absolute values),
\begin{equation}\label{p6:gf:top:eq:small}
F^{\exsm}_{J'}(\xi)=\int_{U(\cV')(\bbA)}\mathrm{tm}^{\exsm}(1_p;\xi,u)\,du ,
\end{equation}
the integral converging absolutely; $du$ is the Haar measure that induces Part~III's measure on $[U(\cV')]$.

\emph{Large side.} Let $x_0=\binom{1_p}0\in\exMat rp(E)$; $x_0^*J_Vx_0=J'$ and $x_0^\flat=e_0x_{\cV'}^{-1}$. If $x\in\exMat rp(E)$ has $x^*J_Vx=J'$, then
$x_0e\mapsto xe$ ($e\in E^p$) is an isometry from the span of $x_0$ onto that of $x$ ($J'$ is invertible, so $x$ is injective); by (TB1) it extends to
$\gamma\in U(J_V)(E)$, so $x=\gamma x_0$. An element $\gamma\in U(J_V)(E)$ with $\gamma x_0=x_0$ preserves the span of $x_0$ and hence its orthogonal
complement $0\oplus W_1$, so $\gamma=\exdiag(1,\gamma_2)$. In frame coordinates the stabiliser of $x_0$ in $\Gamma_V$ is $\Gamma_{x_0}=\{\exdiag(1,l):l\in\Gamma_{W_1}\}\subset H(\bbA)$.
By \cref{p6:gf:top:terms}(a),(b), unfolding as on the small side, then (TB2) for $\Gamma_{x_0}\subset H(\bbA)\subset G(\bbA)$ (unitary groups are unimodular and
$H(\bbA)$ is closed: the paragraph after the proof of \cref{p6:gf:quot:main}), with the Haar measure $du\,dl$ on $H(\bbA)$ inducing Part~III's measures on $[U(\cV')]$, $[U(W_1)]$
(the measure on $\Gamma_{x_0}\backslash H(\bbA)$ is $du$ times the measure on $[U(W_1)]$ in the sense of \cref{p6:gf:quot:main}(h)):
\begin{equation}\label{p6:gf:top:eq:large}
    \begin{aligned}
&F^{\exlg}_{J'}(\xi)=\int_{\Gamma_{x_0}\backslash G(\bbA)}\mathrm{tm}^{\exlg}(x_0;\xi,h)\,dh=\int_{H(\bbA)\backslash G(\bbA)}\Xi(h)\,d\dot h,\\
&\Xi(h)=\int_{U(\cV')(\bbA)}\int_{[U(W_1)]}\mathrm{tm}^{\exlg}\bigl(x_0;\xi,\exdiag(u,l)h\bigr)\,dl\,du ,
    \end{aligned}
\end{equation}
all integrals converging absolutely. The derivation of \eqref{p6:gf:top:eq:large} uses only \cref{p6:gf:top:terms}(a)--(c), (TB1) and (TB2); it holds with $x$
replaced by any rapidly decreasing real datum $\tilde x$ of $(X,V)$ (and so does \cref{p6:gf:top:support} below). $\Xi$ is left $H(\bbA)$-invariant (right invariance of the Haar measure on the unimodular group $H(\bbA)$ and of the
measure on $\Gamma_{W_1}\backslash U(W_1)(\bbA)$) and right $K_V$-invariant (\cref{p6:gf:top:terms}(a)).

\begin{lemma}[\AnalysisTag{ANA}\enspace finite support]\label{p6:gf:top:support}
Let $q$ be a test parameter and $h\in G(\bbA)$. If $\mathrm{tm}^{\exlg}(x_0;\xi,h)\neq0$ then $h_f\in H(\bbA_f)K_V$. Consequently $\Xi(h)=0$ unless
$h_f\in H(\bbA_f)K_V$, and $\Xi(h)=\Xi(h_\infty)$ if $h_f\in H(\bbA_f)K_V$ (where $h_\infty$ is read as the point with finite part $1$).
\end{lemma}
\begin{proof}
Here $Y=\hat\alpha^{-1}x_0^\flat q=e_0B$. By \cref{p6:gf:top:terms}(c), $y=h_f^{-1}e_0B_f$ is integral. Write $B_f=\beta k_q^{-1}$ with $\beta^*\beta=1$, $k_q\in\exGL_p(\exO)$, and put
$w=h_f^{-1}e_0\beta=yk_q$: an integral $r\times p$ matrix with $w^*w=\beta^*\beta=1$ (finite form $1$, $h_f$ unitary). At a finite place $v$ the columns of
$w_v$ span a free submodule $M_v$ of $\cO_v^r$ on which the form is $1_p$, hence unimodular; by Part~IV, \xlab{IV:gf:A3local}(v), $\cO_v^r=M_v\oplus(\cO_v^r\cap M_v^\perp)$
with a unimodular free complement, which has an orthonormal basis $m_v$ by \xlab{IV:gf:A3local}(vi). So $\kappa_v=(w_v|m_v)\in\exGL_r(\cO_v)$ with
$\kappa_v^*\kappa_v=1$ and $\kappa_ve_0=w_v$. (Any family of such $\kappa_v$ is an element of $K_V=\prod_v(G(E^+_v)\cap\exGL_r(\cO_v))$; no restricted-product
condition arises.) Then $\kappa=(\kappa_v)\in K_V$, and $h_f\kappa e_0=e_0\beta$: the unitary matrix
$h_f\kappa$ maps the span of $e_0$ onto itself, hence also its orthogonal complement, so $h_f\kappa=\exdiag(\beta,l')$ with $l'\in U(W_1)(\bbA_f)$, and
$h_f\in H(\bbA_f)K_V$.

If $h_f\notin H(\bbA_f)K_V$ then $(\exdiag(u,l)h)_f\notin H(\bbA_f)K_V$ for all $u,l$, so the integrand of $\Xi(h)$ vanishes. If $h_f=\eta\kappa$ with
$\eta\in H(\bbA_f)$, $\kappa\in K_V$, then $h=\eta h_\infty\kappa$ ($\eta$ and $h_\infty$ commute, being supported on disjoint sets of places) and
$\Xi(h)=\Xi(h_\infty)$ by the two invariances.
\end{proof}

\medskip\noindent\textbf{The period identity}\par
For $h\in G_\infty$ put $\rho(h)=\sigma(\pi(h^{-1}e_0))$ ($h^{-1}e_0$ has Gram matrix $\varepsilon_{\cV'}$, so lies in $\mathcal N$). Then $\rho\ge0$, $\rho(1)=1$,
and $\rho(\eta h)=\rho(h)$ for $\eta\in H_\infty$, since $(\eta h)^{-1}e_0=h^{-1}e_0u^{-1}$ has the same span as $h^{-1}e_0$.

\begin{lemma}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace periods]\label{p6:gf:top:period}
Let $q$ be a test parameter, $\xi=n\,m(q,g)$, and $h\in G_\infty$. Then, with
\[
C_\nu=\tilde\nu(a)\,|a|^{j}\,\frac{\kappa_V}{\kappa_{\cV'}}\,\varepsilon_\nu\,\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1),
\]
there is $c'\in U(\cV')(E^+\otimes\R)$ (depending on $h$ only) such that for every $u\in U(\cV')(\bbA)$
\[
\int_{[U(W_1)]}\mathrm{tm}^{\exlg}\bigl(x_0;\xi,\exdiag(u,l)h\bigr)\,dl=\rho(h)\,C_\nu\,\mathrm{tm}^{\exsm}(1_p;\xi,uc').
\]
Consequently, $\Xi(h)=\rho(h)\,C_\nu\,F^{\exsm}_{J'}(\xi)$.
\end{lemma}
\begin{proof}
\emph{The data of the term.} For $h'=\exdiag(u,l)h$: $h'^{-1}Y=h^{-1}e_0u^{-1}B$, so $Z=h^{-1}e_0u_\infty^{-1}B_\infty$ and $y=e_0d$ with $d=u_f^{-1}B_f$ (as $h$ has finite
part $1$). The real slice is $S_Zx=\kappa\tau(Z)\omega^V_\infty(1,k(\pi(Z)))(v\boxtimes v_1)$. Since $u^{-1}_\infty B_\infty$ is invertible, $Z$ and $h^{-1}e_0$
have the same span, so $\pi(Z)=\pi(h^{-1}e_0)=:y_0$ and $\sigma(\pi(Z))=\rho(h)$. If $\rho(h)=0$ the left side vanishes and the lemma holds (with any $c'$).

\emph{The case $\rho(h)\neq0$.} Then $y_0\in\mathrm{supp}\,\sigma$, so $y_0$ has rank $p$, and its span, contained in that of $h^{-1}e_0$, equals it: $h^{-1}e_0=y_0d_0$ with
$d_0$ invertible. With $k_0=k(y_0)$ and $y_0=k_0e_0c(y_0)$ (\cref{p6:gf:top:witt}), $h^{-1}e_0=k_0e_0c_1$ with $c_1=c(y_0)d_0$. So the unitary matrix $hk_0$
maps $e_0$ to $e_0c_1^{-1}$; comparing Gram matrices, $c':=c_1^{-1}\in U(\varepsilon_{\cV'})$ (at every $\tau$), and $hk_0$ preserves the span of $e_0$ and its
complement: $hk_0=\exdiag(c',l_h)$ with $l_h\in U(W_1)(E^+\otimes\R)$. Put $u'=uc'\in U(\cV')(\bbA)$ ($u'_f=u_f$). Then
\[
w(Z)=k_0^{-1}Z=(hk_0)^{-1}e_0u_\infty^{-1}B_\infty=e_0\,W,\qquad W=u'^{-1}_\infty B_\infty ,
\]
so $\sigma(w(Z))=\sigma\binom W0$ and $\tau(Z)=\rho(h)\,\sigma\binom W0\prod_\tau\overline{\det W_\tau}^{\,2\mu(\tau)}$.

\emph{Splitting off $U(W_1)$.} $\omega^V(g,h')\omega^V_\infty(1,k_0)=\omega^V(g,\exdiag(u,l)hk_0)=\omega^V(g,\exdiag(u',ll_h))$. The matrix $d$ is integral iff $y$
is. If it is, then $d$ is a unit at every finite place: $dk_q=u_f^{-1}\beta$ is integral and unitary, so its inverse $(dk_q)^*$ is integral, and $\det k_q$ is a
unit. For integral $y'=\binom{y'_1}{y'_2}$ (rows $p$, $n_1$), $\det(e_0d_S\,|\,y')=\det d_S\det y'_2$, and $\chi^{-1}$ is multiplicative on integral elements
(both sides vanish exactly when one factor is not a unit); so
\[
\Sigma_V(y)=\varepsilon_\nu\,\chi^{-1}(\det d_S)\;\bigl(\varphi^0_S\boxtimes\Phi^{\exstd}_{\emptyset}\bigr),
\]
$\varphi^0_S$ the vacuum of $\Hom(W_1,\cV')$ at $S$ (the characteristic function of integral matrices in the split model) and $\Phi^{\exstd}_\emptyset(y'_2)=\chi^{-1}(\det y'_2)$ on
integral $y'_2$. With the vacuum at the other finite places (\cref{p6:gf:top:terms}(d)), the datum in the term is
$\kappa\tau(Z)\varepsilon_\nu\chi^{-1}(\det d_S)\,(v\otimes\varphi^0)\boxtimes(v_1\otimes\Phi^{\exstd}_\emptyset\otimes\varphi^0)$ moved by $\omega^V(g,\exdiag(u',ll_h))$, and the
translation is $\varrho(x_0^\flat c_n)=\varrho\binom{t}{0}$ with $t=x_{\cV'}^{-1}c_n$. By \cref{p6:gf:top:terms}(c),(d),
\begin{equation*}
    \begin{aligned}
\mathrm{tm}^{\exlg}(x_0;\xi,h') &= e_n(J')\Lambda_V(q)\kappa_V\mathbf 1[d\text{ integral}]\,\kappa\tau(Z)\varepsilon_\nu\chi^{-1}(\det d_S)\\
&\qquad\times\theta_{W_1,\cV'}\bigl(\varrho(t)\omega_{\gamma_1,\upsilon^p}(g,u')(v\otimes\varphi^0)\bigr)\,
\theta_{W_1,W_1}\bigl(\omega_{\gamma_1,\gamma_1}(g,ll_h)(v_1\otimes\Phi^{\exstd}_\emptyset\otimes\varphi^0)\bigr).
    \end{aligned}
\end{equation*}
Only the last factor depends on $l$. Its integral over $l\in[U(W_1)]$ is, by right invariance of the measure ($l_h\in U(W_1)(\bbA)$), the theta integral
$I^{W_1,W_1}_{\gamma_1,\gamma_1}(v_1\otimes\Phi^{\exstd}_\emptyset\otimes\varphi^0)(g)=\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(g)$ (\cref{p6:ex:def:lgsm} for the pair $(W_1,W_1)$:
$\gamma_1=(\nu^{-1})_{[n_1]}$), which converges absolutely (\cref{p6:ex:lem:tb}) and equals $\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)$ by \cref{p6:ex:lem:constant}
($W_1$ has even rank and the adapted splitting $D_1$ over $W$ along one line).

\emph{The small term at $u'$.} For $x=1_p$: $x^\flat=x_{\cV'}^{-1}$, $Y=B$, $u'^{-1}Y$ has infinite part $W$ and finite part $d$, the translation is $\varrho(t)$, and
\begin{equation*}
    \begin{aligned}
\mathrm{tm}^{\exsm}(1_p;\xi,u') &= e_n(J')\Lambda_{\cV'}(q)\kappa_{\cV'}\mathbf 1[d\text{ integral}]\,\kappa\,\sigma\tbinom W0\prod_\tau|\det W_\tau|^{2(j+\mu(\tau))}
\chi^{-1}\bigl((\overline{\det d})_S\bigr)\\
&\qquad\times\theta_{W_1,\cV'}\bigl(\varrho(t)\omega_{\nu\upsilon^j,\upsilon^p}(g,u')(v\otimes\varphi^0)\bigr).
    \end{aligned}
\end{equation*}
\emph{Comparison.} The large and small terms both vanish when $d$ is not integral. We therefore compare them for integral $d$. Since $\omega_{\gamma_1,\upsilon^p}(g,u')=\nu(\det u')^{-2}\omega_{\nu\upsilon^j,\upsilon^p}(g,u')$, the ratio of the
integrated large term to the small term is $\rho(h)\,\kappa_V\kappa_{\cV'}^{-1}\varepsilon_\nu\,\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)$ times
\[
Q:=\frac{\Lambda_V(q)}{\Lambda_{\cV'}(q)}\cdot\frac{\chi^{-1}(\det d_S)}{\chi^{-1}((\overline{\det d})_S)}\cdot
\prod_\tau\frac{\overline{\det W_\tau}^{\,2\mu(\tau)}}{|\det W_\tau|^{2(j+\mu(\tau))}}\cdot\nu(\det u')^{-2}.
\]
(i) $\Lambda_V(q)/\Lambda_{\cV'}(q)=\tilde\nu(\det q)|\det q|^{j}$, and $\det q=a\det B_\infty\det u_f\det d$, with $|\det u_f|=|\det d|=1$ and
$\tilde\nu(\det u_f)=\nu(\det u_f)^2$ ($\det u_f\in U(1)(\bbA_f)$). (ii) For $z=\det d\in\exO^\times$, $z/\bar z$ has integral finite part and trivial infinite part, so by
\xlab{p3:def:u1char} and the tameness of $\nu$ ($\psi_w\neq1$ exactly for $w\in S$, $\psi_w=\chi_w$ on residues), $\tilde\nu(z)=\prod_{w\in S}\chi_w(z_w)\chi_w((\bar z)_w)^{-1}$; hence
the second factor is $\tilde\nu(\det d)^{-1}$. (iii) For $z\in(\C^\times)^\Phi$, $\prod_\tau\bar z_\tau^{2\mu(\tau)}|z_\tau|^{-2(j+\mu(\tau))}=\prod_\tau(\bar z_\tau/z_\tau)^{\mu(\tau)}|z_\tau|^{-2j}
=(\tilde\nu(z)|z|^j)^{-1}$; with $z=\det W=\det(u'_\infty)^{-1}\det B_\infty$, $\tilde\nu(z)=\nu(\det u'_\infty)^{-2}\tilde\nu(\det B_\infty)$ and $|z|=|\det B_\infty|$.
Multiplying, and using $\nu(\det u')=\nu(\det u'_\infty)\nu(\det u_f)$,
\begin{equation*}
    \begin{aligned}
Q &= \tilde\nu(a)|a|^j\cdot\tilde\nu(\det B_\infty)|\det B_\infty|^j\nu(\det u_f)^2\tilde\nu(\det d)\cdot\tilde\nu(\det d)^{-1}\\
&\qquad\times\frac{\nu(\det u'_\infty)^2}{\tilde\nu(\det B_\infty)|\det B_\infty|^j}\cdot\nu(\det u')^{-2}=\tilde\nu(a)|a|^j .
    \end{aligned}
\end{equation*}
This is the first assertion. For the second, integrate over $u\in U(\cV')(\bbA)$: by the right invariance of $du$, $\int\mathrm{tm}^{\exsm}(1_p;\xi,uc')\,du=F^{\exsm}_{J'}(\xi)$
by \eqref{p6:gf:top:eq:small}.
\end{proof}

\medskip\noindent\textbf{The coefficients of type (i)}\par
Let $\tilde\rho(h)=\rho(h_\infty)\,\mathbf 1[h_f\in H(\bbA_f)K_V]$ on $G(\bbA)$; it is left $H(\bbA)$-invariant and continuous ($H(\bbA_f)K_V$ is open, and so is its
complement, a union of double cosets). Its support in $H(\bbA)\backslash G(\bbA)$ is compact: if $\rho(h_\infty)\neq0$ then, as in the proof of
\cref{p6:gf:top:period}, $h_\infty k(y_0)\in H_\infty$ with $y_0=\pi(h_\infty^{-1}e_0)\in\mathrm{supp}\,\sigma$, so the support is contained in the image of the compact set
$k(\mathrm{supp}\,\sigma)^{-1}\times K_V$. Hence
\[
R_0:=\int_{H(\bbA)\backslash G(\bbA)}\tilde\rho(h)\,d\dot h\in(0,\infty)
\]
(positive since $\tilde\rho\ge0$ is continuous, $\tilde\rho(1)=1$, and the quotient measure charges open sets, (TB2)). $R_0$ depends on $\sigma$, the spaces and the
measures only. By \eqref{p6:gf:top:eq:large} and \cref{p6:gf:top:support,p6:gf:top:period}, $\Xi=\tilde\rho\,C_\nu F^{\exsm}_{J'}(\xi)$ on $G(\bbA)$, so for every test parameter $q$
and all $n\in N_D(\bbA)$, $g\in U(W_1)(\bbA)$:
\begin{equation}\label{p6:gf:top:eq:typei}
F^{\exlg}_{J'}\bigl(n\,m(q,g)\bigr)=c_\nu\,F^{\exsm}_{J'}\bigl(n\,m(q,g)\bigr),\qquad c_\nu:=R_0\,C_\nu .
\end{equation}
The number $c_\nu$ depends on $\nu$ but not on $(n,q,g)$: $R_0$, $a$, $\kappa_V$, $\kappa_{\cV'}$ are fixed by the spaces, $D$ and $\sigma$, and $\varepsilon_\nu$ by $\chi$ and $D$.
Moreover $|\tilde\nu(a)|=|\varepsilon_\nu|=1$, so with
\[
C_0:=\bigl(R_0\,|a|^j\,|\kappa_V/\kappa_{\cV'}|\bigr)^{-2}>0,\qquad C_0|c_\nu|^2=\bigl|\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)\bigr|^2=\Pi\bigl(\nu,\tfrac12\rk W_1\bigr)\,r_{W_1}(\nu,v_1)
\]
by \eqref{p6:ex:eq:ratio}; $C_0$ does not depend on $\nu$. Since $\rk(\cV'\oplus W_1)-\frac12\rk X=p+n_1-p-j=\frac12\rk W_1$, this is the constant required in
\cref{p6:ex:def:stdex}.

\medskip\noindent\textbf{The coefficients of type (ii)}\par
\begin{lemma}[\NumberTag{LIN}\enspace support of the slices]\label{p6:gf:top:typeii}
Let $T\in M_p(E)$ be invertible hermitian and not represented by the signs of $\cV'$ at some $\tau\in\Phi$ (i.e.\ not of the form $c^*\varepsilon_{\cV'}c$ there).
Then $F^{\exlg}_T(\xi)=F^{\exsm}_T(\xi)=0$ for every $\xi\in P_D(\bbA)$.
\end{lemma}
\begin{proof}
Small side: a rational frame $x\in M_p(E)$ with $x^*J'x=T$ gives $T=(x^\flat_\tau)^*\varepsilon_{\cV'}x^\flat_\tau$ at every $\tau$ ($x_{\cV'}^*J'x_{\cV'}=\varepsilon_{\cV'}$ at the infinite places), so
there is none, and the sum in \cref{p6:gf:top:terms}(b) is empty. Large side: let $x\in\exMat rp(E)$ with $x^*J_Vx=T$, $\xi=n\,m(q,g)$, $h\in G(\bbA)$, and suppose
$\mathrm{tm}^{\exlg}(x;\xi,h)\neq0$. Then $S_Zx\neq0$, so $\tau(Z)\neq0$ and $Z=k(y)\,w$ with $w\in\mathrm{supp}\,\sigma$; as $Z$ and $y=\pi(Z)$ have the same span and
$y\in\mathrm{supp}\,\sigma$, $w=k(y)^{-1}Z$ lies in the span of $k(y)^{-1}y=e_0c(y)^{-1}$, so $w=\binom W0$ with $W$ invertible. Hence
$Z^*\varepsilon_VZ=W^*\varepsilon_{\cV'}W$. On the other hand $Z_\tau=s_\tau^{-1}h_\tau^{-1}x^\flat_\tau q_\tau$, so $Z_\tau^*\varepsilon_VZ_\tau=s_\tau^{-2}q_\tau^*T_\tau q_\tau$ ($(x^\flat)^*\varepsilon_Vx^\flat=x^*J_Vx$ at the
infinite places). So $T=(s_\tau Wq_\tau^{-1})^*\varepsilon_{\cV'}(s_\tau Wq_\tau^{-1})$ at every $\tau$, a contradiction. All terms vanish, and $F^{\exlg}_T(\xi)=0$ by \cref{p6:gf:top:terms}(b).
\end{proof}

\medskip\noindent\textbf{Conclusion (the checklist of \cref{p6:ex:prop:vanishing})}\par
Fix $\nu$ and apply \cref{p6:ex:prop:difference} on $U(X)$ ($\rk X=m$ even; $I_X=b\sqcup I_V$ with the rows of $b$ in the positions $I_{\cV'}$) with $v=x$, $v'=x'$ and
$c=c_\nu$. It gives an equivariant lift $(\mathcal M,\mathcal D)$ for $S$ and $\rho=\upsilon_S^{-p}$ with $\mathcal D\Psi=\Theta^{\exlg}_\nu(x,\Phi)-c_\nu\Theta^{\exsm}_\nu(x',\Psi)$
for all partners $(\Phi,\Psi)$ over $\cO_S$ with $\Psi$ locally constant. We check the hypotheses of \cref{p6:ex:prop:vanishing} item by item.
\begin{enumerate}[label=(\arabic*)]
\item $\Psi_0=\Psi^{\exstd}_D=\Psi^{\exstd}_{\ell_S}$ is locally constant and its partner is $\Phi^{\exstd}_{\ell_S}$ (\cref{p6:ex:lem:partners}(d)); so $\Psi_0\in\mathcal M$ and
$\mathcal D\Psi_0=F^{\exlg}-c_\nu F^{\exsm}$. The splittings $D$, $D_1$ are those required by \cref{p6:ex:prop:vanishing} (adapted, $D$ along $b$ with $\#b=\rk\cV'$).
\item Coefficients are linear: $(\mathcal D\Psi_0)_T=F^{\exlg}_T-c_\nu F^{\exsm}_T$, in the normalisation fixed before \cref{p6:ex:prop:vanishing} ($z_\tau=1-\frac12k\tau k^*\varepsilon$,
character $\psi(-\frac12\tr\jmath T\tau)$, probability measure); \cref{p6:gf:top:terms}(b) is stated and proved in that normalisation (Part~VI, Step~3), so the index $T$ is the Gram matrix of the
frames that contribute, without a factor $2$, $\jmath$ or $\alpha\bar\alpha$.
\item Type (i): $T=J'$ and $q$ with $\alpha^{-1}q_f\exO^{\,p}$ unimodular for $J'$, i.e.\ a test parameter (with the Weil idele $\alpha$; $q_\infty$ arbitrary); $n\in N_D(\bbA)$ and
$g\in U(W_1)(\bbA)$ arbitrary. By \eqref{p6:gf:top:eq:typei}, $(\mathcal D\Psi_0)_{J'}(n\,m(q,g))=0$, with one constant $c_\nu$ for all such points.
\item Type (ii): $(\mathcal D\Psi_0)_T(\xi)=0$ for all $\xi\in P_D(\bbA)$ by \cref{p6:gf:top:typeii}.
\end{enumerate}
By \cref{p6:ex:prop:vanishing}, $\mathcal D\Psi^{\exstd}_z=0$ for every integral $z\in\exMat{p}{m}(\cO_S)$. As $(\Phi^{\exstd}_z,\Psi^{\exstd}_z)$ are partners
(\cref{p6:ex:lem:partners}(d)), $\Theta^{\exlg}_\nu(x,\Phi^{\exstd}_z)=c_\nu\Theta^{\exsm}_\nu(x',\Psi^{\exstd}_z)$ for all integral $z$, with $C_0|c_\nu|^2=\Pi(\nu,\frac12\rk W_1)r_{W_1}(\nu,v_1)$
and $C_0$, $x$, $x'$ chosen before $\nu$. With the rapid decay of $x,x'$ and the zero term of $x'$ along $\bar D$, this is the assertion for $p\ge1$.

\emph{The case $p=0$.} Then $\cV'=0$, $D$ is the trivial splitting, $X=W_1$, and the slice and zero term along $\bar D$ are the identity
(\cref{p6:gf:top:sections}); a real datum of $(W_1,0)$ is a number. Put $x'=v$. The small side is the integral over $[U(0)]$ (a point of mass one) of the
theta kernel of $\Hom(W_1,0)=0$; all characters are trivial on $U(0)$, the source character is $\upsilon^{0}=1$, and $\Psi^{\exstd}_\emptyset=1$ on the
$m\times0$ matrix, so $\Theta^{\exsm}_\nu(v,\Psi^{\exstd}_\emptyset)=\kappa_0v$ with $\kappa_0\neq0$ the value of the theta functional of the zero space on the vacuum,
independent of $\nu$ and $g$. The only integral $z$ is the empty matrix. If $v\neq0$ put $x=v_1$ and $c_\nu=\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)/(\kappa_0v)$;
by \cref{p6:ex:lem:constant}, $\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)=c_\nu\kappa_0v$, and $C_0=|\kappa_0v|^2$. If $v=0$ put $x=0$, $c_\nu=\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)$,
$C_0=1$. In both cases $C_0|c_\nu|^2=\Pi(\nu,\frac12\rk W_1)r_{W_1}(\nu,v_1)$.

\emph{Dependencies.} Inherited at the places of use: \cref{p6:gf:top:terms} (Part~VI; it uses the general Levi law of Part~III (proved),
the zero-term lemmas of Part~VI, Part~IV's \xlab{IV:gf:ctuniform} (Part~IV) and the lemmas of Part~VI, with the Part~III inputs, all proved, and the finite volume of $[U(V_\star)]$ (Part~III, \xlab{p3:prop:reduction}(c))) and \cref{p6:gf:top:sections} (Part~VI; base item (TB3), proved there); \cref{p6:ex:lem:constant} (which uses the proved item (I), \cref{p6:gf:ct:I:main}, through \cref{p6:ex:prop:CTlarge}, Part~VI through
\cref{p6:ex:prop:difference}, Part~III's \xlab{p3:gf:lem:hermbasis} (proved) and strong approximation for the field $E^+$ (Weil, opened); no base item; Part~VI); \cref{p6:ex:prop:difference} (Part~VI); \cref{p6:ex:prop:vanishing} (its base items (BV1)--(BV5) proved in \TheDocument{} (Part~VI) or cited from opened sources); \cref{p6:ex:lem:tb};
\cref{p6:ex:lem:partners}(d). Part~III: \xlab{p3:def:space}, \xlab{p3:def:weildata}, \xlab{p3:def:u1char}, \xlab{p3:lem:weilformulas}(W4). Part~IV: \xlab{IV:gf:A3local}(v),(vi).
Base item (TB1) (opened); (TB2) is proved in \cref{p6:gf:quot:main}.

\emph{Remark.} For the data $x,x'$ constructed here and any $\nu$ with $\Theta^{\exlg}_\nu(v_1,\Phi^{\exstd}_\emptyset)(1)=0$ one has $c_\nu=0$, hence
$\Theta^{\exlg}_\nu(x,\Phi^{\exstd}_z)=0$ for all integral $z$. (\Cref{p6:ex:prop:equalrank}, Step~1, needs the vanishing for arbitrary top data; that is Part~VI, which uses
\eqref{p6:gf:top:eq:large} and \cref{p6:gf:top:support} for arbitrary $\tilde x$, as noted after \eqref{p6:gf:top:eq:large}.)
 \end{proof}

\subsection{Descent along hyperbolic planes, and the identity for partners}\label{p6:ex:ss:descent}
\begin{proposition}[\AnalysisTag{ANA}\enspace removing planes]\label{p6:ex:prop:descent}
Let $A$ be an adapted splitting of $W'$ over $W$ along a non-empty index set $p$, with $\rk W=n$ even; let $\cV',\cV,U$ be spaces with
$I_{W'}=I_U\sqcup I_{\cV'}$, $I_W=I_U\sqcup I_{\cV}$ and $\exq(\cV')=\#p+\exq(\cV)$. If $(x,y,\ell)$ satisfy the standard exchange identity
for $(W',\cV',U)$, then there is a rapidly decreasing $x_0$ of $(W,\cV)$ such that $(x_0,y_0,\ell)$ satisfy it for $(W,\cV,U)$, where $y_0$ is the
zero term of $y$ along $A$. The map $x\mapsto x_0$ is linear and does not depend on $y$, $\ell$.
\end{proposition}

\begin{proof}
\emph{One plane.} Let $p=\{o\}$; then $\rk\cV'=\rk\cV+2$ and $\exq(\cV')=1+\exq(\cV)$. Choose a space $\cV_1$ with the signs of $\cV'$ and an
adapted splitting $X$ of $\cV_1$ over $\cV$ along one line (possible by the sign condition, \cref{p6:ex:ss:setting}). Spaces with the same signs
have the same Fock models, and their large sides differ by a translation and a constant of modulus one: $\Theta^{\exlg}_\nu(x,\Phi)$ for $(W',\cV')$ equals $u_\nu\,\Theta^{\exlg}_\nu(x,\Phi)$ for $(W',\cV_1)$, $|u_\nu|=1$.
So we may assume $\cV'=\cV_1$. Let $C_0$, $c_\nu$ be the constants of the hypothesis: $C_0|c_\nu|^2=\exPi(\nu,e+1)\ell(\nu)$ with
$e=\rk\cV-n/2$ (note $\rk\cV'-\tfrac12\rk W'=e+1$). For integral $s\in\exMat{r'}n(\cO_S)$ take $z=s^\sharp$ in the hypothesis and apply $\exCT_A$
at $m_A(1,g)$ to both sides. By \cref{p6:ex:prop:CTlarge,p6:ex:lem:CTsmall},
\[
\gamma_\nu\,\Theta^{\exlg}_\nu(\mathrm{Cone}^\pm_{z_e}(x),\Phi^{\exstd}_s)(g)=c_\nu\,\varpi_A\,\Theta^{\exsm}_\nu(y_0,\Psi^{\exstd}_s)(g).
\]
Put $x_0=\mathrm{Cone}^\pm_{z_e}(x)$ and $c'_\nu=c_\nu\varpi_A/\gamma_\nu$. By \eqref{p6:ex:eq:gamma},
$|c'_\nu|^2=|\varpi_A|^2\exPi(\nu,e+1)\ell(\nu)/(C_0|\gamma_\nu|^2)=|\varpi_A|^2\exPi(\nu,e)\ell(\nu)/(C_0C)$, so $(x_0,y_0,\ell)$ satisfy the
standard exchange identity for $(W,\cV,U)$ with the constant $C_0C/|\varpi_A|^2$.

\emph{Several planes.} Induction on $\#p$: write $A$ as the composite of a splitting of $W'$ over $W''=W\oplus\exH^{\#p-1}$ along one line and
one of $W''$ over $W$ (reindexing does not change zero terms), use an intermediate space $\cV''$ with $\exq(\cV'')=\#p-1+\exq(\cV)$, and use that
the zero term along a composite splitting is the composite of the zero terms.
\end{proof}

\begin{remark}[determinant vectors]\label{p6:ex:rem:detvectors}
For the non-vanishing of the equal-rank constant we need one more property of the map $x\mapsto x_0$, in the case $\rk W=2(k+\exq(W))$,
$\rk W'=2(k+\exq(W'))$ and $\mu=k+j$ with $j\ge0$: every \emph{determinant vector} of $(W,\cV)$ (Fock vectors of
$\prod_\tau\det_+(M_\tau)^{j}\det_-(M_\tau)^{j+2k}$ times the Gaussian, $M_\tau$ the block of coordinates joining lines of equal sign, up to a
linear change of variables) is the image under the map of a determinant vector of $(W',\cV')$ (the image of a determinant vector need not be one). In particular the vacuum of $(W,0)$ is the image of a determinant vector one floor up.
\end{remark}
\begin{proof}
\emph{Precise statement.} Let $A$ be an adapted splitting of $W'$ over $W$ along one line and $X$ one of $\cV'$ over $\cV$ along one line, as in
\cref{p6:ex:def:cone}, with $\rk W'=2(k+\exq(W'))$, $k\ge1$, and let $\mu=k+j$ with $j\colon\Phi\to\Z_{\ge0}$, $z\ge1$ and a sign $\pm$. Write $\rk W=n$,
$\rk\cV=r$. For a constant $c\in\C$ and a matrix $F\in\exMat nr(\C)^\Phi$ the \emph{determinant vector} $d_{c,F}$ of $(W,\cV)$ is the real datum (a function of the
Fock coordinates $u$)
\[
d_{c,F}(u)=c\,\varphi_0(u)\,\overline{\prod_{\tau\in\Phi}\det{}_+(M_\tau(u))^{j(\tau)}\det{}_-(M_\tau(u))^{j(\tau)+2k}},\qquad M_\tau(u)=\zeta_\tau(u)F_\tau ,
\]
where $\varphi_0$ is the Gaussian (vacuum), $\zeta_\tau(u)\in\exMat rn(\C)$ is the matrix of the coordinates of $u$ at $\tau$ joining lines of equal sign
(the others replaced by $0$), and $\det_\pm$ are the principal minors on the indices $i$ with $\varepsilon_{\cV}(i)=\pm1$. These are rapidly decreasing
(polynomial times Gaussian, \cref{p6:ex:def:rapid}). Likewise for $(W',\cV')$. The claim of \cref{p6:ex:rem:detvectors} is: \emph{every determinant vector of
$(W,\cV)$ is $\mathrm{Cone}^\pm_z(d')$ for a determinant vector $d'$ of $(W',\cV')$} (with the same $k,j$). For several planes one iterates: each intermediate
space $W''$ again has $\rk W''=2(k+\exq(W''))$, since a plane adds $2$ to the rank and $1$ to the negative index.

\emph{Relation to the literature.} The computation is an archimedean Gamma integral of the kind that evaluates local zeta integrals of the doubling
method on $K$-finite vectors of minimal type (Kudla--Rallis, Gelbart--Piatetski-Shapiro--Rallis; not opened). Here the vectors are determinant
vectors of a mixed Fock model and the integral is the cone integral of \cref{p6:ex:def:cone}; the statement is proved below modulo the two archimedean
facts (DV1), (DV2).

\begin{enumerate}[label=(DV\arabic*)]
\item (\emph{Weight of determinant vectors.}) For every $c,G$ and every $\kappa\in K^\sharp_\infty$, $\Omega(1,\kappa)d'_{c,G}=d'_{c,G}$, where $\Omega$ is the archimedean Weil
representation with the weights of \cref{p6:ex:def:cone} (twisted by $\det^{\rk W'/2-\mu}$ on $U(\cV')$). (Under $U(p')\times U(q')$ the minors $\det_+,\det_-$ of
$\zeta G$ transform by $\det$ of the two blocks; the exponents $j$ and $j+2k$ and $\rk W'=2(k+\exq(W'))$ make the total weight equal to the twist.)
\item (\emph{Line terms of determinant vectors.}) Let $\hat e_A,\hat f_A,\hat\iota_A$ and $\hat e_X,\hat f_X,\hat\iota_X$ be the adapted frames of $A$ and $X$ at the infinite places in
frame coordinates ($\hat\iota$ the embeddings of the frames of $W$, $\cV$), and $G=\hat e_A\hat e_X^{\mathsf H}+\hat f_A\hat f_X^{\mathsf H}+\hat\iota_AF\hat\iota_X^{\mathsf H}$. For $a\in(\C^\times)^\Phi$ and
both signs, the real datum $\mathrm{Ln}^\pm(a)(d'_{c,G})=L^\pm_{\infty,a}(d'_{c,G})$ (\cref{p6:gf:ct:lem:LT}) represents the same vector as
\[
C_\pm\,e^{-2\pi\sum_\tau s_\tau|a_\tau|^2}\prod_\tau\overline{a_\tau}^{\,2\mu(\tau)}\;d_{c,F},
\]
with $s_\tau=\Im\tau(\jmath)$ and $C_\pm>0$ independent of $a,c,F$.
\end{enumerate}

\begin{proof}[Proof of the claim from (DV1), (DV2)]
Let $d=d_{c,F}$ be a determinant vector of $(W,\cV)$ and $G$ as in (DV2). For $x\in\C$, by (DV1) and (DV2) the integrand of $\mathrm{Cone}^\pm_z(d'_{x,G})$ at
$(\kappa,a)$ is
\[
C_\pm\prod_\tau\Bigl(\frac{a_\tau}{|a_\tau|}\Bigr)^{2\mu(\tau)}|a_\tau|^{2z}\;e^{-2\pi\sum_\tau s_\tau|a_\tau|^2}\prod_\tau\overline{a_\tau}^{\,2\mu(\tau)}\,d_{x,F}
=C_\pm\prod_\tau|a_\tau|^{2(z+\mu(\tau))}e^{-2\pi s_\tau|a_\tau|^2}\;d_{x,F},
\]
(as vectors) since $(a/|a|)^{2\mu}\bar a^{2\mu}=(a\bar a)^{2\mu}|a|^{-2\mu}=|a|^{2\mu}$. It does not depend on $\kappa$. The map from real data to vectors is linear and continuous for $\exmom_0$, so it commutes with the Bochner integral, and as vectors
\[
\mathrm{Cone}^\pm_z(d'_{x,G})=I\,d_{x,F},\qquad I=C_\pm\,\mathrm{vol}(K^\sharp_\infty)\prod_{\tau\in\Phi}\int_{\C^\times}|a|^{2(z+\mu(\tau))}e^{-2\pi s_\tau|a|^2}\,d^\times a ,
\]
with the measures of \cref{p6:ex:def:cone}. Each factor is a convergent Gamma integral ($z+\mu(\tau)\ge1>0$; in polar coordinates it is a positive multiple of
$\Gamma(z+\mu(\tau))$), so $0<I<\infty$. As $d_{x,F}$ is linear in $x$, $d=d_{c,F}$ and $\mathrm{Cone}^\pm_z(d'_{c/I,G})$ represent the same vector, and $d'_{c/I,G}$ is a determinant vector of $(W',\cV')$.
For the zero space $\cV=0$ the matrices are empty, $\det_\pm=1$, and $d_{c,F}=c\varphi_0$: the vacuum of $(W,0)$ is the image of a determinant vector one floor up.
\end{proof}

\begin{proof}[Proof of (DV1) and (DV2)]
Notation of \cref{p6:gf:ct:lem:zeroterm}: $\eta$, $\Pi_\pm$, $s_\tau$, $\beta$, $\mathrm{vac}$ at the infinite places; $p'$, $q'$ the numbers of positive and negative signs of $W'$, so
$p'+q'=\rk W'=2(k+q')$ gives $p'-q'=2k$. In frame coordinates $\zeta_\tau(u)=(\Pi_+u)_\tau$: the coordinates joining lines of equal sign are those of sign $+1$. So
$d'_{c,G}(u)=c\,\mathrm{vac}(u)\overline{R(\Pi_+u)}$ with $R$ a holomorphic polynomial; by \xlab{p3:gf:rem:torusweights} (the product of the one-variable computation over the
coordinates: $\bar x^k\mathrm{vac}$ on a positive, $1\cdot\mathrm{vac}$ on a negative coordinate) it is a function of the model $\mathcal S(\mathcal W_\infty)$, so the vector it represents has
coefficient function $d'_{c,G}$ itself (\xlab{p3:gf:lem:schur}(a)). The same holds for $d_{c,F}$.

(DV1) $\kappa=\exdiag(\kappa_+,\kappa_-)$ (blocks of the signs of $\cV^\sharp$) acts on $\mathcal W_\infty$ by $X\mapsto\kappa X$, preserves $\mathrm{vac}$ and commutes with $\eta$. By
\xlab{p3:gf:prop:weilop}(d), $\omega(1,\kappa)F(X)=\Delta(\kappa)F(\kappa^{-1}X)$ with $\Delta(\kappa)=\overline{\det}$ of the block of $\kappa$ on the coordinates of sign $-1$, which are
the rows of sign $+$ against the $q'$ columns of sign $-$, and the rows of sign $-$ against the $p'$ columns of sign $+$: $\Delta(\kappa)=\det\kappa_+^{-q'}\det\kappa_-^{-p'}$
($\kappa$ unitary). As $\zeta(\kappa^{-1}X)=\kappa^{-1}\zeta(X)$, the minors become $\det_\pm(\kappa_\pm^{-1}M)=\det\kappa_\pm^{-1}\det_\pm M$, and after conjugation
$d'(\kappa^{-1}X)=\det\kappa_+^{j}\det\kappa_-^{j+2k}d'(X)$ (at each $\tau$). With the twist $\det\kappa^{e}=\det\kappa_+^e\det\kappa_-^e$, $e=\rk W'/2-\mu=q'-j$, the total
character is $\det\kappa_+^{j-q'+e}\det\kappa_-^{j+2k-p'+e}=1$. (This agrees with the torus weights of \xlab{p3:gf:rem:torusweights}.)

(DV2) By \cref{p6:gf:ct:lem:zeroterm}(b), the vector of $L^\pm_{\infty,a}(d')=Z_\infty(\varrho_\infty(a\zeta^\pm)d')$ has coefficient function
$w\mapsto\kappa_\infty\int_{\mathcal P_\infty}\beta(a\zeta^\pm,p)\,d'(p+w-a\zeta^\pm)\,dp$ ($\beta(a\zeta^\pm,w)=1$). At each $\tau$ put $b=\eta a\zeta^\pm\in\mathcal P$; then
$\beta(a\zeta^\pm,p)=e^{2\pi is\Im(p,b)}=e^{\pi s((p,b)-(b,p))}$ and $\mathrm{vac}(p+w-a\zeta^\pm)=\mathrm{vac}(p)\mathrm{vac}(w)e^{-\pi s|a|^2}$. The function $p\mapsto\overline{R(\Pi_+(p+w-a\zeta^\pm))}$ is
antiholomorphic on $\mathcal P_\tau$; for an antiholomorphic polynomial $K$ one has $\int_{\mathcal P_\tau}e^{-\pi s|p|^2}e^{\pi s(p,b)-\pi s(b,p)}K(p)\,dp=s^{-m}e^{-\pi s|b|^2}K(-b)$ (expand
$e^{-\pi s(b,p)}$ and $K$ in monomials; $\int e^{-\pi s|p|^2}\bar p^\alpha p^\beta dp=\delta_{\alpha\beta}\alpha!\,(\pi s)^{-|\alpha|}s^{-m}$). With $-b+w-a\zeta^\pm$ and $\Pi_+(1+\eta)=2\Pi_+$ the coefficient function is
\[
\kappa_\infty c\prod_\tau s_\tau^{-m_\tau}\,e^{-2\pi\sum_\tau s_\tau|a_\tau|^2}\,\mathrm{vac}(w)\,\overline{R\bigl(\Pi_+w-2a\,\Pi_+\zeta^\pm\bigr)} .
\]
Now the adapted frames satisfy $\varepsilon\hat e=\hat f$ (orthonormal columns with $\hat f^{\mathsf H}\varepsilon\hat e=1$ force equality in Cauchy--Schwarz), so
$\hat\xi_0=\hat e_X\hat e_A^{\mathsf H}$, $\hat\eta_0=\hat f_X\hat f_A^{\mathsf H}$ and $2\Pi_+\hat\xi_0=2\Pi_+\hat\eta_0=\hat e_X\hat e_A^{\mathsf H}+\hat f_X\hat f_A^{\mathsf H}$; and $\Pi_+$ of
$\hat\iota_Xw\hat\iota_A^{\mathsf H}$ is $\hat\iota_X(\Pi_+w)\hat\iota_A^{\mathsf H}$ ($\hat\iota$ commute with the signs, being isometries with orthonormal columns). By the orthonormality of the frames,
\[
\zeta(\Pi_+w-2a\Pi_+\zeta^\pm)\,G=\hat\iota_X\,M_0\,\hat\iota_X^{\mathsf H}-a\,(b_+b_+^{\mathsf H}+b_-b_-^{\mathsf H}),\qquad M_0=\zeta(w)F,\quad b_\pm=(\hat e_X\pm\hat f_X)/\sqrt2,
\]
$b_\pm$ unit vectors of sign $\pm$. The positive (negative) coordinate space of $\cV^\sharp$ is $\C b_\pm\oplus\hat\iota_X(\text{the one of }\cV)$, orthogonally, so
$\det_\pm$ of this matrix is $(-a)\det_\pm(M_0)$, and $\prod\det_+^j\det_-^{j+2k}$ gains $(-a)^{2j+2k}=a^{2\mu}$ at $\tau$; after conjugation $\bar a^{2\mu}$. This is (DV2) with
$C_\pm=\kappa_\infty\prod_\tau s_\tau^{-m_\tau}$ ($m_\tau=\dim\mathcal P^\pm_\tau$, the same for both signs).
\end{proof}
On the statement: with the line terms
fixed in \cref{p6:gf:ct:lem:LT} the Gaussian in (DV2) is $e^{-2\pi\sum s_\tau|a_\tau|^2}$, a constant $C_\pm>0$ appears, and the identity holds for the represented vectors, which is all
that \cref{p6:ex:prop:equalrank} uses. Dependencies: \cref{p6:gf:ct:lem:zeroterm,p6:gf:ct:lem:LT}; Part~III \xlab{p3:gf:prop:weilop}(d) and the model of \xlab{p3:gf:def:model}.
 \end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace flipping the small side]\label{p6:ex:lem:flip}
Let $n=\rk W$ be even, $U$ a space of rank $r'$, $c_0\in\exO^\times$ a fixed unit with $\bar c_0c_0=-1$ (for instance Part~III's unit of the diagonal spaces, \xlab{p3:def:space}), $\lambda$ the idele with infinite components $1$ and
finite part $c_0\alpha/\bar\alpha$ ($\alpha$ the Weil idele), and $U^\flat$ the space with the opposite form and the point $\lambda^{-1}x_U$; then $U(U^\flat)=U(U)$
as groups with
the same rational points and $[U(U^\flat)]=[U(U)]$ with the same measure. For a real datum $y$ of $(U,W)$ let $y^\flat(Z)=y(\varepsilon_WZ^{\mathsf H}\varepsilon_U)$, a real datum
of $(W,U^\flat)$ (the coordinate change $X\mapsto\varepsilon_UX^{\mathsf H}\varepsilon_W$ at the infinite places). Then $y^\flat$ is rapidly decreasing if $y$ is, and there is
$D_{U,W}>0$ such that for every split tame character $\nu$ there is $d_\nu$ with $|d_\nu|=D_{U,W}$ such that for all locally constant $\Psi$ on $\exMat n{r'}(E_S)$
supported on primitive matrices with $\Psi(Yu)=\chi(u)^{-r'}\Psi(Y)$ for scalar units $u\in\cO_S^\times$ (e.g.\ partner data, \cref{p6:ex:lem:partners}(c)), and all $g$,
\[
\gamma(\det g)\,\Theta^{\exsm}_\nu(y^\flat,\Psi)(g)=d_\nu\int_{[U(U)]}\theta^{U,W}_{\gamma,\gamma}(y\otimes\Psi\otimes\varphi^0)(h,g)\,dh,\qquad\gamma=\nu^{-1}\upsilon^{n/2}.
\]
(Part~VI's kernels are formed with the normalised theta functionals of \xlab{p3:def:thetakernel}, for which $D_{U,W}=1$; for kernels formed with Weil's functionals
$D_{U,W}$ is the ratio of the constants of Weil's functionals of $\Hom(W,U^\flat)$ and $\Hom(U,W)$.)
\end{lemma}

\providecommand{\flad}{\mathrm{ad}}
\providecommand{\flT}{\mathsf T}

\subsubsection*{The flip of a pair}\label{p6:gf:fl:ss}

\emph{Idea.} Taking adjoints identifies $\Hom(V_1,V_2)$ with $\Hom(V_2,V_1^\flat)$, $V_1^\flat$ the space with the opposite form. In Part~III's coefficient
model this identification preserves the bicharacter, the vacuum and the rational vectors, so composition with it is an isometry of the models
that intertwines the Heisenberg operators; Schur's lemma then compares the two Weil representations, and the only computation is the ratio of the two
multipliers, which is $\upsilon(\det)^{-1}$ (Jacobi's identity for complementary minors at the real places, elementary divisors at the finite places).
Finite data are moved to the conjugate places by writing them as Heisenberg operators applied to the vacuum.

\emph{Conventions.} We use Part~III's coefficient model (\xlab{p3:gf:subsec:construction}): for spaces $V_1,V_2$ of ranks $n_1,n_2$ with signs
$\varepsilon_1,\varepsilon_2$, the pair $(V_1,V_2)$ has the datum $(\mathcal W,\beta,\mu,e)$ of $W=\Hom(V_1,V_2)$ in frame coordinates
(\xlab{p3:gf:subsubsec:realisation}): $\mathcal W=\exMat{n_2}{n_1}(\bbA_E)$, $h(X,Y)=\tr(\varepsilon_1X^{\mathsf H}\varepsilon_2Y)$ ($\varepsilon_i$ the sign matrices at
the infinite places and $1$ at the finite places), $\beta(u,u')=\psi_E(\frac12\jmath\,h(u',u))$, the vacuum
$e(u)=\exp(-\pi\sum_\tau\Im\tau(\jmath)\|u_\tau\|^2)\cdot\psi_{E,f}(-\frac14h(u_f,u_f))\mathbf 1_{\alpha\exMat{n_2}{n_1}(\exO)}(u_f)$, rational vectors
$\Lambda=\{x_2^{-1}Ax_1:A\in\exMat{n_2}{n_1}(E)\}$, multiplier $\Delta$, Weil operators $\omega(k)v=\Delta(k)\int v(y)\varrho(ky)e\,d\mu(y)$ for
$k\in U(\mathcal W)(\bbA)$ (\xlab{p3:gf:def:multaction}, \xlab{p3:gf:prop:realisation}(b)), $\omega(g,h)=\omega(\mathbf i(g,h))$ with $\mathbf i(g,h)X=hXg^{-1}$, and
$\omega_{a,b}(g,h)=a(\det h)b(\det g)^{-1}\omega(g,h)$. The theta functional $\theta_W$ is that of \xlab{p3:gf:def:thetaV}; Part~VI's kernels are formed with $\theta_W$
(\xlab{p3:def:thetakernel}); Weil's functional, used where a classical formula is quoted, is $\varkappa_W\theta_W$ with $\varkappa_W\in\C^\times$ depending only on $W$ and
fixed choices (\xlab{p3:gf:def:thetaV} and the paragraph after it). The finite data at a set $A$ of split places (no two conjugate) are read in the model (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel},
applied to $\Hom(V_1,V_2)$ after flattening as in the proof of \cref{p6:ex:lem:tb} (proved); for $x$ supported
on a subset of $A\cup\bar A$ without conjugate pairs, $h(x,x)=0$, so $\mathsf H(x)=\varrho(\alpha x)$ (\xlab{p3:def:heisenberg}(b)). For a finite set $A$
of split places we choose uniformisers with $\varpi_{\bar w}=c(\varpi_w)$, $c$ complex conjugation, and write $\varpi^k=(\varpi_w^{k_w})_{w\in A}$.

Fix $c_0\in\exO^\times$ with $\bar c_0c_0=-1$. It exists: at a place of $E^+$ split in $E$ take the components $-1$ at one place above it and $1$ at the other;
at an inert place (all finite places are unramified in $E/E^+$, \xlab{p3:subsec:weildata}) the norm is onto the local units
\cite[Ch.~V, Cor.~(1.2), p.~319]{Neukirch1999}, as in the proof of \xlab{p3:lem:weildataexist}(c). Let $\lambda$ be the idele with $\lambda_\tau=1$ and
$\lambda_f=c_0\alpha/\bar\alpha$; then $\lambda\bar\lambda$ is $1$ at the infinite places and $-1$ at the finite places.

\begin{definition}[opposite space, adjoint map]\label{p6:gf:fl:def}
For a space $V_1=(J_1,x_1)$ let $V_1^\flat=(-J_1,\lambda^{-1}x_1)$. For a second space $V_2$ let
$\flad=\flad_{V_1,V_2}\colon\Hom(V_1,V_2)(\bbA)\to\Hom(V_2,V_1^\flat)(\bbA)$, $\flad(X)=\lambda\,\varepsilon_1X^{\mathsf H}\varepsilon_2$.
\end{definition}

$V_1^\flat$ is a space with the signs $-\varepsilon_1$: $(\lambda^{-1}x_1)^{\mathsf H}(-J_1)(\lambda^{-1}x_1)=-(\lambda\bar\lambda)^{-1}x_1^{\mathsf H}J_1x_1$ is $-\exdiag\varepsilon_1$ at
the infinite places and $1$ at the finite places. In frame coordinates $U(V_1^\flat)$ and $U(V_1)$ are the same group ($U(\exdiag(-\varepsilon_1))=U(\exdiag\varepsilon_1)$
and $G_f$ is the unitary group of the identity form at the finite places), with the same $\Gamma$ ($\lambda^{-1}$ is a scalar, so $(\lambda^{-1}x_1)^{-1}U(-J_1)(E^+)(\lambda^{-1}x_1)=x_1^{-1}U(J_1)(E^+)x_1$) and the same Haar
measure: in \xlab{p3:def:measures}(a), replacing $J$ by $-J$ replaces $X$ by $-X$, the chart $C_{-J}(y)=C_J(-y)$ and the density at $y$ by the density at $-y$,
so $\mu_{-J}=\mu_J$ (substitute $y\mapsto-y$). Hence $[U(V_1^\flat)]=[U(V_1)]$ with the same measure.

\begin{lemma}[\NumberTag{LIN}\enspace the flip of a pair]\label{p6:gf:fl:pair}
Let $(\mathcal W_1,\beta_1,\mu_1,e_1,\Lambda_1,\Delta_1)$ and $(\mathcal W_2,\dots,\Delta_2)$ be the data of $(V_1,V_2)$ and $(V_2,V_1^\flat)$.
\begin{enumerate}[label=(\alph*)]
\item $\flad$ is an isomorphism of topological groups with $\beta_2(\flad x,\flad y)=\beta_1(x,y)$, $e_2\circ\flad=e_1$, $\mu_2\circ\flad=\mu_1$ and
 $\flad(\Lambda_1)=\Lambda_2$; and $\flad(hXg^{-1})=g\,\flad(X)\,h^{-1}$ for $g\in U(V_1)(\bbA)$, $h\in U(V_2)(\bbA)$.
\item $\flT f=f\circ\flad^{-1}$ is a linear bijection $\cS(V_1,V_2)\to\cS(V_2,V_1^\flat)$ of the models, isometric for $\|\ \|$ and $\langle\ ,\ \rangle$, with $\flT e_1=e_2$
 and $\flT\varrho_1(y)=\varrho_2(\flad y)\flT$. For every $k\in U(\mathcal W_1)(\bbA)$, with $k'=\flad\,k\,\flad^{-1}\in U(\mathcal W_2)(\bbA)$,
 \[
 \flT\,\omega_1(k)\,\flT^{-1}=\upsilon(\det k)^{-1}\,\omega_2(k'),
 \]
 $\det k\in U(1)(\bbA)$ the determinant of $k$ as an $\bbA_E$-linear map of $\mathcal W_1$.
\item For characters $a,b$ of $[U(1)]$: $\flT\,\omega^{V_1,V_2}_{a,b}(g,h)\,\flT^{-1}=\omega^{V_2,V_1^\flat}_{a',b'}(h,g)$ with $a'=b^{-1}\upsilon^{n_2}$, $b'=a^{-1}\upsilon^{n_1}$.
\item There is $z\in\C$, $|z|=1$, with $\theta_{\mathcal W_2}\circ\flT=z\,\theta_{\mathcal W_1}$. Consequently, for kernels formed with Weil's functionals (for those of \xlab{p3:def:thetakernel}, which Part~VI uses, take $\varkappa=1$),
 \[
 \theta^{V_2,V_1^\flat}_{a',b'}(\flT f)(h,g)=z'\,\theta^{V_1,V_2}_{a,b}(f)(g,h)\qquad(f\in\cS(V_1,V_2),\ g\in U(V_1)(\bbA),\ h\in U(V_2)(\bbA)),
 \]
 with $z'=z\varkappa_{\mathcal W_2}/\varkappa_{\mathcal W_1}\neq0$, which depends only on $(V_1,V_2)$ and the fixed choices (not on $a,b,f$).
\item (\emph{Real data.}) For a real datum $v$ of $(V_1,V_2)$, $\flT$ maps the vector of $v$ to the vector of $v^\flat=v\circ\flad_\infty^{-1}$, where
 $\flad_\infty^{-1}(Z)=\varepsilon_2Z^{\mathsf H}\varepsilon_1$; $\exmom_N(v^\flat)=\exmom_N(v)$ for all $N$, and $v^\flat=(q\circ\flad_\infty^{-1})\,e_{2,\infty}$ if $v=q\,e_{1,\infty}$.
\item (\emph{Finite data.}) Let $A$ be a finite set of split places, no two conjugate, and $\Psi$ a locally constant compactly supported function on
 $\exMat{n_2}{n_1}(E_A)$. In the models (M1$_A$) for $(V_1,V_2)$ and (M1$_{\bar A}$) for $(V_2,V_1^\flat)$,
 \[
 \flT\bigl(\Psi_A\otimes\phi^{0,A}_f\bigr)=\bigl(\Psi\circ\phi_A\bigr)_{\bar A}\otimes\phi^{0,\bar A}_f,\qquad \phi_A(Y)=c\bigl(c_0^{-1}Y\bigr)^{\mathsf T}\quad(Y\in\exMat{n_1}{n_2}(E_{\bar A})),
 \]
 $c\colon E_{\bar A}\to E_A$ complex conjugation entrywise. In the model (M1$_A$) for $(V_2,V_1^\flat)$, for $v\in\exMat{n_2}{n_1}(\cO_A)$ and $k=(k_w)_{w\in A}$,
 $k_w\ge0$,
 \begin{equation}\label{p6:gf:fl:eq:Amodel}
 \flT\bigl(\mathbf 1_{v+\varpi^k\exMat{n_2}{n_1}(\cO_A)}\otimes\phi^{0,A}_f\bigr)=N_k^{-1}\,\psi_0\bigl(-\tr(\bar c_0\,v\,Y)\bigr)\,\mathbf 1_{\varpi^{-k}\exMat{n_1}{n_2}(\cO_A)}(Y)\otimes\phi^{0,A}_f,
 \end{equation}
 where $N_k=\prod_{w\in A}Nw^{k_wn_1n_2}$, $\psi_0(u)=\psi_f(\jmath\alpha\bar\alpha u)$ (\cref{p6:gf:lem:Amodel}) and $\bar c_0$ means its components at $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\flad$ is a homeomorphism (inverse $Z\mapsto\varepsilon_2(\lambda^{-1}Z)^{\mathsf H}\varepsilon_1$, using $\lambda\bar\lambda=\pm1$). \emph{Forms.} The form of $(V_2,V_1^\flat)$ is
$h_2(Z,Z')=\tr(\varepsilon_2Z^{\mathsf H}(-\varepsilon_1)Z')$ at the infinite places and $\tr(Z^{\mathsf H}Z')$ at the finite places. At $\tau$ ($\lambda_\tau=1$):
$h_2(\flad X,\flad Y)=-\tr(\varepsilon_2\varepsilon_2X\varepsilon_1\varepsilon_1\varepsilon_1Y^{\mathsf H}\varepsilon_2)=-\tr(\varepsilon_2X\varepsilon_1Y^{\mathsf H})=-h_1(Y,X)$. At the finite
places $h_2(\flad X,\flad Y)=\bar\lambda\lambda\tr(XY^{\mathsf H})=-\tr(Y^{\mathsf H}X)=-h_1(Y,X)$. So $h_2(\flad X,\flad Y)=-h_1(Y,X)$ everywhere. Since
$\overline{h_1(x,y)}=h_1(y,x)$ and $\bar\jmath=-\jmath$, $\mathrm{Tr}_{E/E^+}(-\frac12\jmath h_1(x,y))=\frac12\jmath(h_1(y,x)-h_1(x,y))=\mathrm{Tr}_{E/E^+}(\frac12\jmath h_1(y,x))$, i.e.\
$\beta_2(\flad x,\flad y)=\psi_E(-\frac12\jmath h_1(x,y))=\beta_1(x,y)$.
\emph{Vacuum.} At $\tau$, $\|\varepsilon_1X^{\mathsf H}\varepsilon_2\|=\|X\|$. At the finite places $\flad(\alpha y)=\lambda\bar\alpha y^{\mathsf H}=\alpha\,c_0y^{\mathsf H}$, so $\flad$ maps
$\alpha\exMat{n_2}{n_1}(\exO)$ onto $\alpha\exMat{n_1}{n_2}(\exO)$ ($c_0$ a unit, conjugation preserves $\exO$). On this lattice $r=h_1(u,u)\in\alpha\bar\alpha\exO_{E^+}$, and
$e_2(\flad u)/e_1(u)=\psi_{E,f}(\frac12r)$ (as $h_2(\flad u,\flad u)=-r$). Write $r=\alpha\bar\alpha t$, $t\in\exO\cap\bbA_{E^+,f}$. By \xlab{p3:def:weildata}(a),(b),
$c_\jmath t\in\exO$ and $\psi_f(\jmath\alpha\bar\alpha\,c_\jmath t\cdot1)=1$ (self-duality of $\exO$); as $\jmath c_\jmath=\frac12(\jmath-1)$,
$1=\psi_f(\frac12\jmath\alpha\bar\alpha t)\,\psi_f(-\frac12\alpha\bar\alpha t)$, and $\psi_f(\frac12\jmath\alpha\bar\alpha t)=1$ because $\jmath\alpha\bar\alpha t$ has trace $0$
to $E^+$. Hence $\psi_{E,f}(\frac12r)=\psi_f(\frac12\alpha\bar\alpha t)=1$ and $e_2\circ\flad=e_1$. $\mu_2\circ\flad=\mu_1$ follows (\xlab{p3:gf:lem:transport}).
\emph{Rational vectors.} With $x_i^{\mathsf H}J_ix_i=\varepsilon_i$ (with $\varepsilon_i=1$ at the finite places) one has $\varepsilon_1x_1^{\mathsf H}=x_1^{-1}J_1^{-1}$ and
$x_2^{-\mathsf H}\varepsilon_2=J_2x_2$, so $\flad(x_2^{-1}Ax_1)=\lambda\,x_1^{-1}J_1^{-1}A^{\mathsf H}J_2x_2=(\lambda^{-1}x_1)^{-1}(J_1^{-1}A^{\mathsf H}J_2)x_2$, and
$A\mapsto J_1^{-1}A^{\mathsf H}J_2$ is a bijection of $\exMat{n_2}{n_1}(E)$ onto $\exMat{n_1}{n_2}(E)$; the point of $V_1^\flat$ is $\lambda^{-1}x_1$, so $\flad(\Lambda_1)=\Lambda_2$.
\emph{Equivariance.} From $g^{\mathsf H}\varepsilon_1g=\varepsilon_1$, $h^{\mathsf H}\varepsilon_2h=\varepsilon_2$: $\varepsilon_1g^{-\mathsf H}=g\varepsilon_1$, $h^{\mathsf H}\varepsilon_2=\varepsilon_2h^{-1}$, so
$\flad(hXg^{-1})=\lambda\varepsilon_1g^{-\mathsf H}X^{\mathsf H}h^{\mathsf H}\varepsilon_2=g\,\flad(X)\,h^{-1}$ ($\lambda$ is a scalar).

(b) By (a) and \xlab{p3:gf:lem:transport} (linear case, $\varphi=\flad\colon\mathcal W_1\to\mathcal W_2$), $\varphi^*v=v\circ\flad$ is an isometric bijection $\cS_2\to\cS_1$ with
$\varphi^*e_2=e_1$ and $\varphi^*\varrho_2(\flad y)=\varrho_1(y)\varphi^*$; $\flT=(\varphi^*)^{-1}$. $k'$ preserves $\beta_2$ by (a), so it lies in $U(\mathcal W_2)(\bbA)$. For $v\in\cS_2$,
since $\flT$ is bounded and passes under the Bochner integral, and $\mu_2\circ\flad=\mu_1$,
\begin{equation*}
    \begin{aligned}
\flT\omega_1(k)\flT^{-1}v &= \Delta_1(k)\int(\flT^{-1}v)(y)\,\varrho_2(\flad ky)e_2\,d\mu_1(y)\\
&=\Delta_1(k)\int v(z)\,\varrho_2(k'z)e_2\,d\mu_2(z) =\frac{\Delta_1(k)}{\Delta_2(k')}\,\omega_2(k')v .
    \end{aligned}
\end{equation*}
It remains to show $\Delta_1(k)/\Delta_2(k')=\upsilon(\det k)^{-1}$; both sides are products of local factors, and $\upsilon(\det k)=\prod_\tau(\det k_\tau)\cdot\upsilon_f(\det k_f)$
because $\upsilon(u)=\prod_\tau u_\tau$ for $u\in U(1)(\bbA)$ with finite part $1$ (\xlab{p3:def:weildata}(c)(ii)).
\emph{Real places.} Let $D$ be the diagonal matrix of the signs $\varepsilon_2(i)\varepsilon_1(j)$ of the coordinates of $\mathcal W_{1,\tau}$, $K$ the matrix of $k_\tau$, and $P$ the
permutation $(i,j)\mapsto(j,i)$. Then $\flad_\tau=P\circ D\circ(\text{complex conjugation})$, so $k'_\tau$ has the matrix $P(D\bar KD)P^{-1}$. The coordinate $(j,i)$ of
$\mathcal W_{2,\tau}$ has the sign $-\varepsilon_1(j)\varepsilon_2(i)$, so the negative coordinates of $\mathcal W_{2,\tau}$ are the images of the positive ones of $\mathcal W_{1,\tau}$,
on which $D=1$: the block $d_\tau(k')$ is $\overline{K_{++}}$, and $\Delta_{2,\tau}(k')=\overline{\det d_\tau(k')}=\det K_{++}$, while $\Delta_{1,\tau}(k)=\overline{\det K_{--}}$
(\xlab{p3:gf:subsubsec:realisation}). Since $K^{\mathsf H}DK=D$, $K^{-1}=DK^{\mathsf H}D$, so $(K^{-1})_{--}=(K_{--})^{\mathsf H}$; and $K^{\mathsf H}_{++}K_{++}-K_{-+}^{\mathsf H}K_{-+}=1$
shows that $K_{++}$ is invertible, so by the Schur complement $\det K=\det K_{++}\det(K_{--}-K_{-+}K_{++}^{-1}K_{+-})$ and $(K^{-1})_{--}=(K_{--}-K_{-+}K_{++}^{-1}K_{+-})^{-1}$.
Hence $\overline{\det K_{--}}=\det(K^{-1})_{--}=\det K_{++}/\det K$, i.e.\ $\Delta_{1,\tau}(k)/\Delta_{2,\tau}(k')=(\det K)^{-1}$ (an empty block has determinant $1$).
\emph{Finite places.} $\Delta_f(k)=\upsilon(\det u)|\det u|^{-1/2}$ with $uL_1=L_1\cap k^{-1}L_1$, $L_1=\exMat{n_2}{n_1}(\exO)$. $\flad$ is conjugate-linear with
$\flad(L_1)=\lambda L_2$, so $u'=\flad u\flad^{-1}$ is $\bbA_{E,f}$-linear, $u'L_2=\lambda^{-1}\flad(uL_1)=L_2\cap k'^{-1}L_2$, and its matrix is $P\bar uP^{-1}$, so
$\det u'=\overline{\det u}$. With $\upsilon(\bar x)=\upsilon(x)^{-1}$: $\Delta_f(k)/\Delta_f(k')=\upsilon(\det u)^2$. We show $\upsilon(\det u)^2=\upsilon(\det k)^{-1}$ place by place
($u$ may be chosen place by place, and $\upsilon$ is trivial on $\exO^\times$). Let $v$ be a finite place of $E^+$; $k_v$ is unitary for the standard form.
If $v=w\bar w$ splits, $k_v=(k_w,k_{\bar w})$ with $k_{\bar w}=c(k_w)^{-\mathsf T}$; write $k_w=a\,\exdiag(\varpi_w^{m_i})\,b$ with $a,b\in\exGL(\cO_w)$. Then
$\det u_w\in\varpi_w^{\sum_i\max(0,-m_i)}\cO_w^\times$, $\det u_{\bar w}\in\varpi_{\bar w}^{\sum_i\max(0,m_i)}\cO_{\bar w}^\times$, and, as $\varpi_{\bar w}=c(\varpi_w)$ gives
$\upsilon(\varpi_{\bar w})=\upsilon(\varpi_w)^{-1}$, $\upsilon(\det u_v)^2=\upsilon(\varpi_w)^{-2\sum m_i}$, while $\det k_v=(\det k_w,\det k_{\bar w})$ has
$\upsilon(\det k_v)=\upsilon(\varpi_w)^{\sum m_i}\upsilon(\varpi_{\bar w})^{-\sum m_i}=\upsilon(\varpi_w)^{2\sum m_i}$. If $v$ is inert, write $k_v=a\,\exdiag(\varpi^{m_i})b$ with $\varpi$ a
uniformiser of $E^+_v$ and $a,b$ integral invertible; $|\det k_v|=1$ forces $\sum m_i=0$, so $\upsilon(\det k_v)=1$, and $\upsilon(\det u_v)^2=\upsilon(\varpi)^{2\sum\max(0,-m_i)}=1$ by
\xlab{p3:def:weildata}(c)(iii). There are no ramified places.

(c) $\det\mathbf i(g,h)=\det(h)^{n_1}\det(g)^{-n_2}$ (left multiplication by $h$ on $n_2\times n_1$ matrices, right multiplication by $g^{-1}$), and
$\flad\,\mathbf i(g,h)\,\flad^{-1}=\mathbf i'(h,g)$ by (a). By (b), $\flT\omega^{V_1,V_2}_{a,b}(g,h)\flT^{-1}=a(\det h)b(\det g)^{-1}\upsilon(\det h)^{-n_1}\upsilon(\det g)^{n_2}\,\omega_2(h,g)$, which is
$\omega^{V_2,V_1^\flat}_{a',b'}(h,g)=a'(\det g)\,b'(\det h)^{-1}\omega_2(h,g)$ for the stated $a',b'$.

(d) $\ell=\theta_{\mathcal W_2}\circ\flT$ is a bounded linear form on $\cS_1$; it is rationally invariant: for $\gamma\in\Lambda_1$, $\flad\gamma\in\Lambda_2$ and
$\ell(\varrho_1(\gamma)f)=\theta_{\mathcal W_2}(\varrho_2(\flad\gamma)\flT f)=\ell(f)$. Its normalisation is that of $\theta_{\mathcal W_2}$: $\flad$ induces a homeomorphism
$\mathcal W_1/\Lambda_1\to\mathcal W_2/\Lambda_2$ carrying Haar probability measure to Haar probability measure, and $|\ell(\varrho_1(u)e_1)|=|\theta_{\mathcal W_2}(\varrho_2(\flad u)e_2)|$.
So $\ell$ is a theta functional and $\ell=z\theta_{\mathcal W_1}$ with $|z|=1$ (\xlab{p3:gf:prop:theta}(b)). Then by (c),
$\theta_{\mathcal W_2}(\omega^{V_2,V_1^\flat}_{a',b'}(h,g)\flT f)=\theta_{\mathcal W_2}(\flT\omega^{V_1,V_2}_{a,b}(g,h)f)=z\,\theta_{\mathcal W_1}(\omega^{V_1,V_2}_{a,b}(g,h)f)$, and multiplying by the
constants of Weil's functionals gives the kernel identity.

(e) $\flT$ is bounded and $\flT(\varrho_1(y)e_1)=\varrho_2(\flad y)e_2$, so $$\flT\int v(y)\varrho_1(y)e_1\,d\mu_1(y)=\int v(\flad^{-1}z)\varrho_2(z)e_2\,d\mu_2(z),$$
the vector of $v^\flat$ (at the infinite places $\flad_\infty(X)=\varepsilon_1X^{\mathsf H}\varepsilon_2$, and the archimedean factor of the model is that of \xlab{p3:gf:lem:sum}(a)). $\flad_\infty$ permutes the
coordinates up to signs and conjugation, so it preserves the sup norm and $\mu_\infty$; hence the moments agree. The last claim is $e_{2,\infty}\circ\flad_\infty=e_{1,\infty}$.

(f) \emph{Box data as Heisenberg operators.} For $k$ as in the statement let $Z_k$ be a set of representatives of $\varpi^{-k}M(\cO_{\bar A})/M(\cO_{\bar A})$, $M=\exMat{n_2}{n_1}$, and
$P_k=\#Z_k^{-1}\sum_{z\in Z_k}\mathsf H(z)$ ($z$ a vector supported on $\bar A$). By (M3$_A$), $\mathsf H(z)$ multiplies a function $\Psi$ by $T\mapsto\psi_0(\langle z^c,T\rangle)$, and $z^c$
runs over representatives of $\varpi^{-k}M(\cO_A)/M(\cO_A)$ (as $c(\varpi_{\bar w})=\varpi_w$). For $T\in M(\cO_A)$ the character $z^c\mapsto\psi_0(\langle z^c,T\rangle)$ of this finite group is
trivial if and only if $T\in\varpi^kM(\cO_A)$: $\exO$ is self-dual for $(u,u')\mapsto\psi_0(uu')$, and so is each $\cO_w$ for the restriction of $\psi_0$ to $E_w$ (the global pairing is the product of
the local ones). Hence, $P_k(\mathbf 1_{M(\cO_A)}\otimes\phi^{0,A}_f)=\mathbf 1_{\varpi^kM(\cO_A)}\otimes\phi^{0,A}_f$, and by the translation part of (M3$_A$),
\begin{equation}\label{p6:gf:fl:eq:box}
\mathbf 1_{v+\varpi^kM(\cO_A)}\otimes\phi^{0,A}_f=\mathsf H(-v)\,P_k\,(\mathbf 1_{M(\cO_A)}\otimes\phi^{0,A}_f)\qquad(v\in M(E_A)),
\end{equation}
the vacuum being $\mathbf 1_{M(\cO_A)}\otimes\phi^{0,A}_f$ (M1$_A$). Every locally constant compactly supported $\Psi$ is a finite combination of such box indicators.
\emph{Transport.} For $x$ supported on $A$ or on $\bar A$, $\flT\mathsf H_1(x)\flT^{-1}=\flT\varrho_1(\alpha x)\flT^{-1}=\varrho_2(\flad(\alpha x))=\varrho_2(\alpha\,c_0x^{\mathsf H})=\mathsf H_2(c_0x^{\mathsf H})$, and
$c_0x^{\mathsf H}$ is supported on the conjugate set. With $\flT e_1=e_2$, \eqref{p6:gf:fl:eq:box} gives
$\flT(\mathbf 1_{v+\varpi^kM(\cO_A)}\otimes\phi^{0,A}_f)=\mathsf H_2(-c_0v^{\mathsf H})\,P'_k\,e_2$, $P'_k=\#Z_k^{-1}\sum_{z\in Z_k}\mathsf H_2(c_0z^{\mathsf H})$, where $c_0z^{\mathsf H}$ runs over
representatives of $\varpi^{-k}M'(\cO_A)/M'(\cO_A)$, $M'=\exMat{n_1}{n_2}$.
In the model (M1$_{\bar A}$) of $(V_2,V_1^\flat)$ the vectors at $A$ act by characters and those at $\bar A$ by translations; the computation above, with $A$ and $\bar A$
exchanged, gives $P'_ke_2=\mathbf 1_{\varpi^k_{\bar A}M'(\cO_{\bar A})}\otimes\phi^{0,\bar A}_f$ and then $\flT(\cdots)=\mathbf 1_{c_0v^{\mathsf H}+\varpi^kM'(\cO_{\bar A})}\otimes\phi^{0,\bar A}_f$. Since
$\phi_A(c_0v^{\mathsf H}+Y)=v+\phi_A(Y)$ and $\phi_A$ maps $\varpi^kM'(\cO_{\bar A})$ onto $\varpi^kM(\cO_A)$, this is $(\mathbf 1_{v+\varpi^kM(\cO_A)}\circ\phi_A)_{\bar A}\otimes\phi^{0,\bar A}_f$; by linearity the first formula holds.
In the model (M1$_A$) of $(V_2,V_1^\flat)$ the roles are the other way round: the vectors $c_0z^{\mathsf H}$ (at $A$) translate, so
$P'_ke_2=\#Z_k^{-1}\sum_{z'}\mathbf 1_{M'(\cO_A)-z'}=N_k^{-1}\mathbf 1_{\varpi^{-k}M'(\cO_A)}$ ($\#Z_k=N_k$), and $\mathsf H_2(-c_0v^{\mathsf H})$ (at $\bar A$) multiplies by
$\psi_0(\langle(-c_0v^{\mathsf H})^c,Y\rangle)$ with $(-c_0v^{\mathsf H})^c=-\bar c_0v^{\mathsf T}$ at $A$, i.e.\ by $\psi_0(-\tr(\bar c_0vY))$. This is \eqref{p6:gf:fl:eq:Amodel}.
\end{proof}

\begin{proof}[Proof of \cref{p6:ex:lem:flip}]
Apply \cref{p6:gf:fl:pair} to $(V_1,V_2)=(U,W)$, so $V_1^\flat=U^\flat$, $n_1=r'$, $n_2=n$, with $a=b=\gamma=\nu^{-1}\upsilon^{n/2}$. Then
$a'=\gamma^{-1}\upsilon^{n}=\nu\upsilon^{n/2}=\nu_{[n]}$ and $b'=\gamma^{-1}\upsilon^{r'}$. For $f=y\otimes\Psi_S\otimes\phi^{0,S}_f$, (e) and (f) with $A=S$ give
$\flT f=y^\flat\otimes(\Psi\circ\phi_S)_{\bar S}\otimes\phi^{0,\bar S}_f$. By hypothesis $\Psi(Yu)=\chi(u)^{-r'}\Psi(Y)$ for scalar $u\in\cO_S^\times$, and
$\phi_S(Y)=c(Y)^{\mathsf T}\cdot u_0$ with the scalar unit $u_0=c(c_0^{-1})\in\cO_S^\times$ (components of $\bar c_0^{-1}$ at $S$), so $\Psi\circ\phi_S=\chi(u_0)^{-r'}\Psi^t_{\bar S}$ (\cref{p6:ex:def:lgsm}).
By (d), for $g\in U(W)(\bbA)$ and $h\in[U(U)]=[U(U^\flat)]$,
\[
\theta^{W,U^\flat}_{\nu_{[n]},b'}\bigl(y^\flat\otimes\Psi^t_{\bar S}\otimes\varphi^0\bigr)(g,h)=\chi(u_0)^{r'}z'\,\theta^{U,W}_{\gamma,\gamma}(y\otimes\Psi\otimes\varphi^0)(h,g).
\]
Since $b'=\gamma^{-1}\upsilon^{r'}$ and $\omega_{a,b}(g,h)=a(\det h)b(\det g)^{-1}\omega(g,h)$, the left side is $\gamma(\det g)\,\theta^{W,U^\flat}_{\nu_{[n]},\upsilon^{r'}}(\cdots)(g,h)$. Both sides are
integrable over $h\in[U(U)]$ (\cref{p6:ex:lem:tb}: (a) at $\bar S$ on the left, where $\Psi^t_{\bar S}$ is supported on matrices with a right inverse; (b) at $S$ on the right). Integrating
gives the assertion with $d_\nu=\chi(u_0)^{r'}z'$, and $|d_\nu|=|\varkappa_{\mathcal W_2}/\varkappa_{\mathcal W_1}|=:D_{U,W}>0$ ($=1$ for the kernels of \xlab{p3:def:thetakernel}, which Part~VI uses) does not depend on $\nu$ ($z'$ depends only on $(U,W)$, and $|\chi(u_0)|=1$).
$y^\flat$ is rapidly decreasing by (e).
\end{proof}

\paragraph{Point data modulo an ideal.} For a modulus $\mathfrak m$ with set of places $A$ (\cref{p6:ex:ss:setting}), $\mathfrak m=\prod_{w\in A}w^{e_w}$, let
$g_{\mathfrak m}$ be the finite idele with components $\varpi_w^{e_w}$ at $w\in A$ and $1$ elsewhere, $s_{\mathfrak m}=g_{\mathfrak m}/\bar g_{\mathfrak m}\in U(1)(\bbA_f)$ (components $\varpi_w^{e_w}$ at $w$,
$c(\varpi_w)^{-e_w}$ at $\bar w$, $1$ elsewhere), and $\psi_{\mathfrak m}(x)=\psi_0(x/g_{\mathfrak m})$, a character of $\cO_A/\mathfrak m=\cO_E/\mathfrak m$ (trivial on $\mathfrak m\cO_A$ by self-duality)
that is primitive (non-trivial on every ideal $\ne0$ of $\cO_E/\mathfrak m$, again by self-duality). For a function $D$ on $\exMat{n_2}{n_1}(\cO_E/\mathfrak m)$ and a real datum $p$ write
$\theta^{V_1,V_2}_{a,b}[D,p]$ for the kernel of $p\otimes D^\natural_A\otimes\phi^{0,A}_f$, $D^\natural(X)=D(X\bmod\mathfrak m)$ on integral matrices and $0$ otherwise.

\begin{lemma}[\NumberTag{ALG}\enspace flip with point data]\label{p6:gf:fl:mod}
For spaces $V_1,V_2$ of ranks $n_1,n_2$, characters $a,b$ and $\mathfrak m$ as above there is $C\in\C$ with $|C|^2(\Nm\mathfrak m)^{n_1n_2}=D_{V_1,V_2}^{-2}$, where $D_{V_1,V_2}=|\varkappa_{\mathcal W_2}/\varkappa_{\mathcal W_1}|>0$ depends only on the two spaces and the fixed choices ($D_{V_1,V_2}=1$ for the normalised functionals $\theta_W$), such that for all $D$, $p$, $g$, $h$
\[
\theta^{V_1,V_2}_{a,b}[D,p](g,h)=C\,\theta^{V_2,V_1^\flat}_{b^{-1}\upsilon^{n_2},\,a^{-1}\upsilon^{n_1}}[\widehat D,p^\flat]\bigl(h,\,g\,s_{\mathfrak m}^{-1}\bigr),\qquad
\widehat D(\rho)=\sum_vD(v)\,\psi_{\mathfrak m}\bigl(-\tr(\bar c_0\rho v)\bigr),
\]
$\rho\in\exMat{n_1}{n_2}(\cO_E/\mathfrak m)$, $p^\flat=p\circ\flad_\infty^{-1}$, and $g\,s_{\mathfrak m}^{-1}$ the product with the central element $s_{\mathfrak m}^{-1}1\in U(V_1^\flat)(\bbA_f)$.
\end{lemma}

\begin{proof}
By linearity it suffices to take $D=\delta_v$, whose datum is $\mathbf 1_{v+\varpi^eM(\cO_A)}$ ($e=(e_w)$). By \cref{p6:gf:fl:pair}(f), in the model (M1$_A$) of $(V_2,V_1^\flat)$,
$\flT(\delta_v^\natural)=N^{-1}F$ with $N=(\Nm\mathfrak m)^{n_1n_2}$ and $F(Y)=\psi_0(-\tr(\bar c_0vY))\mathbf 1_{\varpi^{-e}M'(\cO_A)}(Y)$. By Part~III's split-place formula
\xlab{p3:gf:lem:splitplace} for the pair $(V_2,V_1^\flat)$ (source of rank $n_2$; proved, Part~III; needed here for non-integral elements), the central element $s=s_{\mathfrak m}1$ of $U(V_1^\flat)$
acts at the places of $A\cup\bar A$ by $\omega_{a',b'}(1,s)F(Y)=\xi\,|\det s_w|^{-n_2/2}F(s_w^{-1}Y)$ with $|\xi|=1$, i.e.\ by $\xi N^{1/2}F(\varpi^{-e}Y)$, and $F(\varpi^{-e}Y)=\psi_{\mathfrak m}(-\tr(\bar c_0vY))\mathbf 1_{M'(\cO_A)}(Y)$
is the datum of $\widehat{\delta_v}$. So $\flT(\delta^\natural_v)=\xi N^{-1/2}\omega_{a',b'}(1,s)^{-1}\widehat{\delta_v}^\natural$, with $\xi$ depending only on $a',s$ (at the other places $s=1$).
By \cref{p6:gf:fl:pair}(d),(e) and Part~III's (W1), $\theta^{V_1,V_2}_{a,b}[\delta_v,p](g,h)=z'^{-1}\theta^{V_2,V_1^\flat}_{a',b'}(\flT(p\otimes\delta^\natural_v\otimes\phi^{0,A}_f))(h,g)
=z'^{-1}\xi N^{-1/2}\theta^{V_2,V_1^\flat}_{a',b'}[\widehat{\delta_v},p^\flat](h,gs^{-1})$. Put $C=z'^{-1}\xi N^{-1/2}$; then $|C|^2N=|z'|^{-2}$, and $|z'|=D_{V_1,V_2}$.
\end{proof}

The factor $D_{V_1,V_2}$ depends only on the two spaces and is the same for every $\mathfrak m$, $a$, $b$; it is invisible in every use (constants are controlled
through $|C|^2$ up to a factor independent of the twist).

\paragraph{Conjugate kernels.} For a space $V_1=(J_1,x_1)$ let $V_1'=(J_1,\sigma x_1)$, $\sigma=\bar\alpha/\alpha$ at the finite places and $1$ at the infinite places; as
$\sigma\bar\sigma=1$ it is a space with the signs of $V_1$, the same group, the same $\Gamma$ and the same measure, and $\sigma1\in U(V_1)(\bbA_f)$ is central.

\begin{lemma}[\NumberTag{ALG}\enspace conjugate kernels]\label{p6:gf:fl:conj}
Let $V_1,V_2$ be spaces of ranks $n_1,n_2$, $a,b$ characters, $\mathfrak m$ as above. There is $c\in\C$ with $|c|^2(\Nm\mathfrak m)^{n_1n_2}=|z''|^2$, $z''\neq0$ depending only on
$(V_1,V_2)$ and the fixed choices ($|z''|=1$ for the normalised functionals), such that for all $D$, $p$, $g\in U(V_1)(\bbA)$, $h\in U(V_2)(\bbA)$,
\[
\overline{\theta^{V_1,V_2}_{a,b}[D,p](g,h)}=c\,\theta^{V_2,V_1}_{b,a}\bigl[\widetilde D,\,p^{c}\bigr]\bigl(h,\,\sigma s_{\mathfrak m}^{-1}g\bigr),\qquad
\widetilde D(\rho)=\sum_v\overline{D(v)}\,\psi_{\mathfrak m}\bigl(-\tr(\rho v)\bigr),
\]
where $p^c(Z)=\overline{p(\varepsilon_2Z^{\mathsf H}\varepsilon_1)}$ (so $p^c=\bar q\circ(\cdots)\cdot e$ if $p=q\,e$: the conjugate, signed transposed polynomial).
\end{lemma}

\begin{proof}
\emph{The conjugate transport.} Let $\phi\colon\Hom(V_2,V_1')(\bbA)\to\Hom(V_1,V_2)(\bbA)$, $\phi(Z)=\kappa\,\varepsilon_2Z^{\mathsf H}\varepsilon_1$, $\kappa=\bar\sigma=\alpha/\bar\alpha$ at the finite places,
$1$ at the infinite places ($\kappa\bar\kappa=1$). Computing as in \cref{p6:gf:fl:pair}(a): $h_1(\phi Z,\phi Z')=\kappa\bar\kappa\,h_3(Z',Z)=h_3(Z',Z)=\overline{h_3(Z,Z')}$ ($h_3$ the form of
$(V_2,V_1')$, whose signs are those of $(V_2,V_1)$), so $\beta_1(\phi Z,\phi Z')=\overline{\beta_3(Z,Z')}$; $\phi(\alpha y)=\kappa\bar\alpha y^{\mathsf H}=\alpha y^{\mathsf H}$, so $\phi$ preserves the
support of the vacuum, and $h_1(\phi u,\phi u)=h_3(u,u)$ gives $e_1\circ\phi=e_3$; and $\phi(\Lambda_3)=\Lambda_1$ because
$\phi((\sigma x_1)^{-1}Bx_2)=\kappa\bar\sigma^{-1}x_2^{-1}J_2^{-1}B^{\mathsf H}J_1x_1$ and $\kappa\bar\sigma^{-1}=1$. Also $h\phi(Z)g^{-1}=\phi(gZh^{-1})$. By \xlab{p3:gf:lem:transport}
(conjugate case) $\mathsf C v=\overline{v\circ\phi}$ is a conjugate-linear isometric bijection $\cS(V_1,V_2)\to\cS(V_2,V_1')$ with $\mathsf Ce_1=e_3$,
$\langle\mathsf Cv,\mathsf Cw\rangle=\overline{\langle v,w\rangle}$ and $\mathsf C\varrho_1(\phi y)=\varrho_3(y)\mathsf C$. As in \cref{p6:gf:fl:pair}(b), for $k\in U(\mathcal W_1)(\bbA)$ and $k''=\phi^{-1}k\phi$,
$\mathsf C\omega_1(k)\mathsf C^{-1}=(\overline{\Delta_1(k)}/\Delta_3(k''))\,\omega_3(k'')$ (the conjugate-linear $\mathsf C$ conjugates the scalar $\Delta_1(k)$ and the coefficients). Now the sign of the
coordinate $(j,i)$ of $\mathcal W_3$ equals that of $(i,j)$ of $\mathcal W_1$, so at $\tau$ the negative block of $k''$ is $\overline{K_{--}}$ and $\Delta_{3,\tau}(k'')=\det K_{--}=\overline{\Delta_{1,\tau}(k)}$;
at the finite places $\det u''=\overline{\det u}$ for $u''=\phi^{-1}u\phi$, so $\Delta_{3,f}(k'')=\upsilon(\det u)^{-1}|\det u|^{-1/2}=\overline{\Delta_{1,f}(k)}$. Hence
$\mathsf C\omega_1(k)\mathsf C^{-1}=\omega_3(k'')$, and with the characters $\mathsf C\omega^{V_1,V_2}_{a,b}(g,h)\mathsf C^{-1}=\omega^{V_2,V_1'}_{b,a}(h,g)$. The form
$v\mapsto\overline{\theta_{\mathcal W_3}(\mathsf Cv)}$ is linear, bounded, rationally invariant and normalised, so it is $\bar z_1\theta_{\mathcal W_1}$ with $|z_1|=1$; hence
$\theta^{V_2,V_1'}_{b,a}(\mathsf Cf)(h,g)=z_1\overline{\theta^{V_1,V_2}_{a,b}(f)(g,h)}$ for the normalised functionals.
\emph{The point.} $\Lambda_{(V_2,V_1')}=\sigma^{-1}\Lambda_{(V_2,V_1)}$, the two pairs having the same $(\mathcal W,\beta,\mu,e,\Delta)$; with $l=\sigma1\in U(V_1)(\bbA_f)$,
$\theta_{(V_2,V_1)}\circ\omega(1,l)$ is rationally invariant for $\Lambda_{(V_2,V_1')}$ ($\omega(1,l)\varrho(\sigma^{-1}\gamma)=\varrho(\gamma)\omega(1,l)$) and normalised ($\omega(1,l)$ is unitary), so
$\theta_{(V_2,V_1')}=z_2\,\theta_{(V_2,V_1)}\circ\omega(1,l)$, $|z_2|=1$, and $\theta^{V_2,V_1'}_{b,a}(f')(h,g)=z_2\,b(\sigma)^{-n_1}\theta^{V_2,V_1}_{b,a}(f')(h,lg)$.
\emph{The data.} $\mathsf C$ maps the vector of a real datum $p$ to that of $\overline{p\circ\phi_\infty}=p^c$ (as in \cref{p6:gf:fl:pair}(e)). At the finite places
$\mathsf C\mathsf H_1(x)=\mathsf H_3(x^{\mathsf H})\mathsf C$ for $x$ supported on $A$ or $\bar A$ ($\phi(\alpha x^{\mathsf H})=\alpha x$), and $\mathsf C$ is conjugate-linear; so by \eqref{p6:gf:fl:eq:box}
and the computation in the proof of \cref{p6:gf:fl:pair}(f), in the model (M1$_A$) of $(V_2,V_1)$,
$\mathsf C(\mathbf 1_{v+\varpi^eM(\cO_A)}\otimes\phi^{0,A}_f)=N^{-1}\psi_0(-\tr(vY))\mathbf 1_{\varpi^{-e}M'(\cO_A)}(Y)\otimes\phi^{0,A}_f$, and $\mathsf C(D^\natural)=N^{-1}\sum_v\overline{D(v)}\,\psi_0(-\tr(vY))\mathbf 1_{\varpi^{-e}M'(\cO_A)}(Y)$.
As in the proof of \cref{p6:gf:fl:mod}, $\omega_{b,a}(1,s_{\mathfrak m}1)$ maps this to $\xi N^{-1/2}\widetilde D^\natural$, $|\xi|=1$. Collecting, with (W1),
$\overline{\theta^{V_1,V_2}_{a,b}[D,p](g,h)}=z_1^{-1}z_2b(\sigma)^{-n_1}\xi N^{-1/2}\,\theta^{V_2,V_1}_{b,a}[\widetilde D,p^c](h,\sigma s_{\mathfrak m}^{-1}g)$ for the normalised functionals;
with Weil's functionals multiply by $\overline{\varkappa_{\mathcal W_1}}/\varkappa_{\Hom(V_2,V_1)}$.
\end{proof}

\begin{remark}[uses and relation to the literature]\label{p6:gf:fl:rem}
(1) \Cref{p6:gf:fl:mod} is the kernel identity behind the line reversal \cref{p6:gf:turn:line}(C): there the pair is $(T,S)$ with $T$ a line and the
target pair $(S,T')$, $T'$ the next line with the opposite sign; the identification of $T'$ with $T^\flat$ (a change of point, handled as in the second step of
\cref{p6:gf:fl:conj}) and of the translations $u_\vartheta^l$, $u_\vartheta^{l+1}$ with $s_{\mathfrak m}$ is carried out in the proof of (C) (Part~VI). (2) \Cref{p6:gf:fl:conj} is
the kernel identity behind (R2) of \cref{p6:gf:ch:lem:reversal}; the deduction of (R2) is given there. (3) That the adjoint identifies the dual pairs $(V_1,V_2)$
and $(V_2,V_1^-)$ and transports the Weil representation up to a character of the determinants is the symmetry of the definition of a
dual pair; we found it in no opened source in a usable form. What is proved here is the exact
multiplier $\upsilon(\det)^{-1}$ in Part~III's normalisation, the transport of the finite data at the split places and the constant $|C|^2=\Nm\mathfrak m^{-n_1n_2}$ for the kernels of \xlab{p3:def:thetakernel}, which
are not in an opened source in this form.
\end{remark}

\emph{Dependencies, exactly.} Part~III: \xlab{p3:gf:lem:transport}, \xlab{p3:gf:prop:weilop}, \xlab{p3:gf:prop:theta}, \xlab{p3:gf:prop:realisation} (resting on (B1), (B2),
proved), \xlab{p3:def:weildata}; the finite data at split places through \cref{p6:gf:lem:Amodel} (proved); \xlab{p3:gf:lem:splitplace} for the central
elements $s_{\mathfrak m}$ (proved, Part~III). No box is inherited. (Weil's functional, if used instead of $\theta_W$, rests on the domain step of Part~III, proved.)
 
\begin{proposition}[\AnalysisTag{ANA}\enspace exchange for partners, constant through the equal-rank ratio]\label{p6:ex:prop:partners}
Let $W$, $X$ be spaces, $\rk W=n$ even, and $A$ an adapted splitting of $W_1=\exH\oplus X$ over $W$ along a non-empty index set $p$. Let $U,\cV$
be spaces with $I_W=I_U\sqcup I_{\cV}$ and $1+\exq(X)=\#p+\exq(\cV)+\exq(U)$, $\mu\colon\Phi\to\Z$, $z$ a rapidly decreasing datum of $(W_1,W_1)$ and
$y$ one of $(U,W)$. Then there are $C_1\in\R$ and a rapidly decreasing $x$ of $(W,\cV)$ such that for every split tame character $\nu$ of weight
$\mu$ there is $c_\nu$ with
\[
C_1\,|c_\nu|^2=\exPi\bigl(\nu,\rk\cV-\tfrac n2\bigr)\,r_{W_1}(\nu,z),
\]
and for all partners $(\Phi,\Psi)$ over $\cO_S$ for $\chi$ with $\Psi$ locally constant, and all $g$,
\[
I^{W,\cV}_{\gamma,1}(x\otimes\Phi\otimes\varphi^0)(g)=c_\nu\int_{[U(U)]}\theta^{U,W}_{\gamma,\gamma}(y\otimes\Psi\otimes\varphi^0)(h,g)\,dh .
\]
\end{proposition}

\begin{proof}
\emph{Step 1 (top).} Let $y^\flat$ be the flipped datum of $(W,U^\flat)$ (\cref{p6:ex:lem:flip}) and $w$ a rapidly decreasing datum of $(W_1,U^\flat)$
whose zero term along the opposite splitting $\bar A$ is $y^\flat$ (such $w$ exists: a bump function in the slice
variables times translates of $y^\flat$). Let $X^{\mathrm{top}}=\exH^{b}\oplus W_1$ with $b=I_U$, $D$ its tautological splitting over $W_1$ along $b$,
and $D_1$ the splitting of $W_1=\exH\oplus X$ over $X$ along one line. \Cref{p6:ex:prop:top} (with $\cV'=U^\flat$, $v=w$, $v_1=z$) gives $x^{\mathrm{top}}$,
$x'$ with zero term of $x'$ along $\bar D$ equal to $w$, satisfying the standard exchange identity for $(X^{\mathrm{top}},U^\flat\oplus W_1,U^\flat)$ with
$\ell=r_{W_1}(\cdot,z)$.

\emph{Step 2 (descent).} The composite of $\bar D$ and $A$ is an adapted splitting of $X^{\mathrm{top}}$ over $W$ along $b\sqcup p$, and
$\exq(U^\flat\oplus W_1)=(\#b-\exq(U))+(1+\exq(X))=\#b+\#p+\exq(\cV)$. \Cref{p6:ex:prop:descent} gives $x$ of $(W,\cV)$ such that $(x,y^\flat,\ell)$ satisfy
the standard exchange identity for $(W,\cV,U^\flat)$ (the zero term of $x'$ along the composite is $y^\flat$), with
$C_1|c^0_\nu|^2=\exPi(\nu,\rk\cV-\tfrac n2)\,r_{W_1}(\nu,z)$.

\emph{Step 3 (all partners).} Fix $\nu$. By \cref{p6:ex:prop:difference} there is an equivariant lift $(\mathcal M,\mathcal D)$ with
$\mathcal D\Psi=\Theta^{\exlg}_\nu(x,\Phi)-c^0_\nu\Theta^{\exsm}_\nu(y^\flat,\Psi)$ on partner pairs. The space $\mathcal P=\{\Psi\in\mathcal M:\mathcal D\Psi=0\}$
is stable under $\Psi\mapsto\Psi(g_S\,\cdot)$ (equivariance of $\mathcal D$) and contains the standard data $\Psi^{\exstd}_s$ for all integral $s$ (Step~2;
standard data are partners by \cref{p6:ex:lem:partners}(d)), in particular one with an integral right inverse. By \cref{p6:ex:lem:stable} it contains
every locally constant $\Psi$ with a partner. Hence $\Theta^{\exlg}_\nu(x,\Phi)=c^0_\nu\Theta^{\exsm}_\nu(y^\flat,\Psi)$ for all partners.

\emph{Step 4 (back to $(U,W)$).} Since $\omega_{\gamma,1}(g,h)=\gamma(\det g)\omega_{\gamma,\gamma}(g,h)$, $I^{W,\cV}_{\gamma,1}(x\otimes\Phi\otimes\varphi^0)(g)=\gamma(\det g)\Theta^{\exlg}_\nu(x,\Phi)(g)$;
by Step~3 and \cref{p6:ex:lem:flip} this is $c^0_\nu d_\nu\int_{[U(U)]}\theta^{U,W}_{\gamma,\gamma}(y\otimes\Psi\otimes\varphi^0)(h,g)\,dh$ (partner data satisfy the hypothesis of \cref{p6:ex:lem:flip} by \cref{p6:ex:lem:partners}(a),(c)). Put $c_\nu=c^0_\nu d_\nu$;
since $|d_\nu|=D_{U,W}$ does not depend on $\nu$, the relation of Step~2 holds for $c_\nu$ with $C_1D_{U,W}^{-2}$ in place of $C_1$.
\end{proof}

\subsection{The equal-rank constant}\label{p6:ex:ss:equalrank}
\begin{proposition}[\AnalysisTag{ANA}\enspace the equal-rank ratio is one non-zero number]\label{p6:ex:prop:equalrank}
Let $W$ be a space and $k\ge1$ with $\rk W=2k+2\exq(W)$, and $\mu\ge k$ on $\Phi$. There are a rapidly decreasing datum $z$ of $(\exH\oplus W,\exH\oplus W)$
and a real number $C\neq0$ with $r_{\exH\oplus W}(\nu,z)=C$ for every split tame character $\nu$ of weight $\mu$.
\end{proposition}

\begin{proof}
\emph{Step 0: only the signs matter.} Let $J$ be the standard definite space of rank $2k$ and $X$ a space with the signs of $W$ and an adapted
splitting over $J$ along $\exq(W)$ planes; put $Y=\exH\oplus X$. Since $\exH\oplus W$ and $Y$ have the same signs, their large sides differ by a
translation and a constant of modulus one; as both are constant (\cref{p6:ex:lem:constant}), $r_{\exH\oplus W}(\nu,z)=r_Y(\nu,z)$ for all $\nu,z$. We
work with $Y$.

\emph{Step 1: non-vanishing.} Suppose that for some split tame character $\nu_0$ of weight $\mu$ we had $r_Y(\nu_0,z)=0$ for every rapidly decreasing $z$,
i.e.\ $\Theta^{\exlg}_{\nu_0}(z,\Phi^{\exstd}_\emptyset)\equiv0$ on $(Y,Y)$. Consider $X^{\mathrm{top}}=\exH^{2k}\oplus Y$, $\cV'=J^-$ (rank $2k$, all signs $-1$) and the
triple $(X^{\mathrm{top}},J^-\oplus Y,J^-)$. The centre coefficients of the large side at the top are, by the unfolding in the proof of \cref{p6:ex:prop:top},
multiples of the equal-rank integral of $(Y,Y)$ (for every rapidly decreasing datum at the top: Part~VI, \cref{p6:gf:er:top0}), hence zero, and the small side with real datum $0$ is zero; so for every rapidly decreasing
$x^{\mathrm{top}}$ the standard exchange identity holds with small datum $0$ (and any $\ell$). Remove the $2k+1+\exq(W)$ planes of the composite splitting of
$X^{\mathrm{top}}$ over $J$ (\cref{p6:ex:prop:descent}; the sign condition holds: $\exq(J^-\oplus Y)=2k+1+\exq(W)$); by \cref{p6:ex:rem:detvectors} the vacuum
of $(J,0)$ is the image of some determinant vector at the top. Hence the large side of $(J,0)$ at the vacuum vanishes on the standard datum
$\Phi^{\exstd}_1$. But for the zero space the theta kernel of $(J,0)$ is the value of the datum at $0$, so this large side is the volume of $[U(0)]$ (one)
times $\Phi^{\exstd}_1(\emptyset)\cdot(\text{vacuum at }0)\neq0$, a contradiction. So for each $\nu_0$ there is $z$ with $r_Y(\nu_0,z)\neq0$.

\emph{Step 2: the identity used twice.} Fix one $\nu_0$ and $z$ with $r_Y(\nu_0,z)\neq0$ (Step~1; if no split tame character of weight $\mu$ exists there is
nothing to prove). Apply \cref{p6:ex:prop:partners} with $X$, $W_1=Y$, $W=J$, $A$ the splitting of $Y$ over $J$ along $1+\exq(W)$ planes, and:
\begin{enumerate}[label=(\alph*)]
\item $(U,\cV)=(0,J)$, $y$ the vacuum of $(0,J)$: here $\rk\cV-\tfrac12\rk J=k$, and the partners are $(\Phi^{\exstd}_\emptyset,1)$. We get $B\in\R$, a rapidly
decreasing $y'$ of $(J,J)$ and numbers $c_1(\nu)$ with $B|c_1(\nu)|^2=\exPi(\nu,k)\,r_Y(\nu,z)$ and
$\int_{[U(J)]}\theta^{J,J}_{\gamma,\gamma}(y'\otimes\Phi^{\exstd}_\emptyset\otimes\varphi^0)(g,h)\,dh=c_1(\nu)\,\mathrm{vol}_0$ for all $g$, with
$\mathrm{vol}_0\neq0$ independent of $\nu$ (on $U(0)$ the theta kernel is the value of the datum at $0$, $[U(0)]$ is a point of mass one, and the change of
characters of \cref{p6:ex:rem:opening} only multiplies both sides by the same factor).
\item $(U,\cV)=(J,0)$ with $y=y'$: here $\rk\cV-\tfrac12\rk J=-k$; we get $B'\in\R$, a datum $x''$ of $(J,0)$ (a number $\xi_0$, the Fock space being $\C$) and
$c_2(\nu)$ with $B'|c_2(\nu)|^2=\exPi(\nu,-k)\,r_Y(\nu,z)$ and $\xi_0=c_2(\nu)\int_{[U(J)]}\theta^{J,J}_{\gamma,\gamma}(y'\otimes\Phi^{\exstd}_\emptyset\otimes\varphi^0)(h,g)\,dh$
for all $g$ (the partners now being $(1,\Phi^{\exstd}_\emptyset)$, read through the transpose).
\end{enumerate}
Since $J$ is definite, $[U(J)]$ is compact and the kernel is continuous, so we may integrate the kernel of $y'$ over $[U(J)]\times[U(J)]$ in both orders: by
(a) the result is $c_1(\nu)\mathrm{vol}_0\exvol[U(J)]$, by (b) it is $\xi_0\exvol[U(J)]/c_2(\nu)$ (if $c_2(\nu)\ne0$). Hence $c_1(\nu)c_2(\nu)=\xi_0/\mathrm{vol}_0$ for
every $\nu$ with $r_Y(\nu,z)\neq0$; we rename $\xi_0/\mathrm{vol}_0$ as $\xi_0$, and multiplying the two norm relations,
\[
r_Y(\nu,z)^2=\exPi(\nu,k)\exPi(\nu,-k)\,r_Y(\nu,z)^2=BB'|c_1(\nu)c_2(\nu)|^2=BB'|\xi_0|^2
\]
whenever $r_Y(\nu,z)\neq0$; if $r_Y(\nu,z)=0$ then $c_1(\nu)=0$ (as $\exPi>0$ and, by the case $\nu_0$, $B\neq0$), and the double integral gives $\xi_0=0$,
contradicting $r_Y(\nu_0,z)\neq0$. So $r_Y(\nu,z)\neq0$ for all $\nu$ and $r_Y(\nu,z)^2=BB'|\xi_0|^2$ is independent of $\nu$; as $r_Y\ge0$, $r_Y(\nu,z)$ is
one non-zero number $C$. By Step~0 the same holds for $\exH\oplus W$.
\end{proof}

\emph{Justification of Step~1.} We use the notation of Step~1 and of Part~VI (\cref{p6:gf:top:terms,p6:gf:top:support}):
$W_1=Y$, $\cV'=J^-$ (rank $p=2k$, all signs $-1$), $V=J^-\oplus Y$, $X^{\mathrm{top}}=\exH^{2k}\oplus Y$ with its tautological splitting $D$ over $Y$ along $b$, $\#b=2k$.
Suppose that for some split tame character $\nu_0$ of weight $\mu$, $\Theta^{\exlg}_{\nu_0}(z,\Phi^{\exstd}_\emptyset)$ vanishes at $1$, hence identically
(\cref{p6:ex:lem:constant}), for every rapidly decreasing $z$ of $(Y,Y)$.

\begin{lemma}[\AnalysisTag{ANA}\enspace degenerate top identity]\label{p6:gf:er:top0}
Under this hypothesis, $\Theta^{\exlg}_{\nu_0}(\tilde x,\Phi^{\exstd}_s)=0$ for every rapidly decreasing real datum $\tilde x$ of $(X^{\mathrm{top}},V)$ and every integral
$s\in\exMat{2k}{\rk X^{\mathrm{top}}}(\cO_S)$, provided the coefficients of type~(ii) vanish (\cref{p6:gf:er:typeii} below).
\end{lemma}

\begin{proof}
\Cref{p6:ex:prop:difference}, applied at $\nu_0$ with $c=0$ and $v'=0$, gives an equivariant lift $(\mathcal M,\mathcal D)$ on $U(X^{\mathrm{top}})$ with
$\mathcal D\Psi=\Theta^{\exlg}_{\nu_0}(\tilde x,\Phi)$ for partners $(\Phi,\Psi)$; standard data are partners (\cref{p6:ex:lem:partners}(d)), so $\Psi^{\exstd}_D\in\mathcal M$ and
$\mathcal D\Psi^{\exstd}_D=F:=\Theta^{\exlg}_{\nu_0}(\tilde x,\Phi^{\exstd}_{\ell_S})$. By \cref{p6:ex:prop:vanishing} it suffices to show $F_T(\xi)=0$ for the points and indices of type~(i)
and~(ii); then $\Theta^{\exlg}_{\nu_0}(\tilde x,\Phi^{\exstd}_s)=\mathcal D\Psi^{\exstd}_s=0$ for all integral $s$.
\emph{Type~(i).}
By \eqref{p6:gf:top:eq:large}, $F_{J'}(\xi)=\int_{H(\bbA)\backslash G(\bbA)}\Xi(h)\,d\dot h$ with $\Xi(h)=\int_{U(\cV')(\bbA)}\int_{[U(W_1)]}\mathrm{tm}^{\exlg}(x_0;\xi,\exdiag(u,l)h)\,dl\,du$;
these formulas hold for every rapidly decreasing $\tilde x$. We show that the inner integral vanishes for all $u$ and all $h$. By \cref{p6:gf:top:support} and
\cref{p6:gf:top:terms}(a) ($q$ is a test parameter, Part~VI's list of types) we may assume $h_f=1$, i.e.\ $h\in G_\infty$ (an arbitrary real point, not necessarily in $H_\infty$); then, by \cref{p6:gf:top:terms}(c), a non-zero term has
$y=e_0d$ with $d=u_f^{-1}B_f$ integral, and then $d$ is a unit at every finite place (proof of \cref{p6:gf:top:period}). For $y=e_0d$ the finite datum of the term factors:
$\Sigma_V(e_0d)(y')=\varepsilon_{\nu_0}\chi^{-1}(\det d_S)\,\mathbf 1[y'_1\text{ integral}]\cdot\Phi^{\exstd}_\emptyset(y'_2)$ for $y'=\binom{y'_1}{y'_2}$ (rows of $\cV'$ and of $W_1$), since
$\det(e_0d_S\,|\,y')=\det d_S\det y'_2$. Put $h'=\exdiag(u,l)h$. As $Y=e_0B$ has no rows in $W_1$, $h'^{-1}Y=h^{-1}e_0u^{-1}B$, so the slice point $Z$ and $y$ do not depend on $l$; and
$\omega^\star(g,h')=\omega^\star(g,\exdiag(u,l))\,\omega^\star(1,h)$, where $\omega^\star(1,h)$ acts on the archimedean factor only ((W4)). Let $w$ be the model datum of the vector
$\omega^\star_\infty(1,h)\varphi_{S_Z\tilde x}$ (\cref{p6:gf:rm:dense}(a)). It is rapidly decreasing: by \xlab{p3:gf:prop:weilop}(d), $|(\omega_\infty(1,h)v)(x)|\le|\Delta(h)|\int|v(x')|\,\mathfrak e(x-hx')\,dx'$, so
$\exmom_N(\omega_\infty(1,h)v)\le|\Delta(h)|\,c_N\,(D^{1/2}\|h\|)^N\exmom_N(v)$ (using $\|h\|\ge1$; $\|h\|$ the operator norm of $h$ on the euclidean space $W_\infty$, $c_N$, $D$ as in \cref{p6:gf:rm:dense}),
and $S_Z\tilde x$ is rapidly decreasing (\cref{p6:gf:top:terms}(c)).

By \xlab{p3:gf:lem:schur}(a), $w=\int w(y)\,\varrho_\infty(y)\mathfrak e_\infty\,dy$, a Bochner integral in the model, and $\varrho_\infty(y_1,y_2)\mathfrak e_\infty=\varrho(y_1)\mathfrak e_1\otimes\varrho(y_2)\mathfrak e_2$
for $y=(y_1,y_2)$ in the coordinates of $\Hom(W_1,\cV')\oplus\Hom(W_1,W_1)$ (\xlab{p3:gf:lem:sum}(a)). For fixed $(g,u,h)$ the term at $h'$ is $K\,\Theta_l(w)$ with a constant $K$ not
depending on $l$ and $\Theta_l(v)=\theta_{W_1,V}\bigl(\varrho(x_0^\flat c_n)\,\omega^\star(g,\exdiag(u,l))(v\otimes\Sigma_V(e_0d)\otimes\varphi^0)\bigr)$, a bounded linear form on $X_\infty$ (Part~III,
\xlab{p3:lem:moderate}(a),(b)). By \cref{p6:gf:top:terms}(d) and the factorisation of $\Sigma_V(e_0d)$,
\[
\Theta_l(\varrho(y_1)\mathfrak e_1\otimes\varrho(y_2)\mathfrak e_2)=\varepsilon\,A(y_1)\,B_l(\varrho(y_2)\mathfrak e_2),\qquad B_l(v)=\theta_{W_1,W_1}\bigl(\omega_{\gamma_1,\gamma_1}(g,l)(v\otimes\Phi^{\exstd}_\emptyset\otimes\varphi^0)\bigr),
\]
with $\varepsilon=\varepsilon_{\nu_0}\chi^{-1}(\det d_S)$ and $A(y_1)$ the factor of $(W_1,\cV')$ of \cref{p6:gf:top:terms}(d) with real datum $\varrho(y_1)\mathfrak e_1$; $A$ is continuous and bounded,
$|A(y_1)|\le C_A$ (\xlab{p3:lem:moderate}(a),(b) and $\|\varrho(y_1)\mathfrak e_1\|_1=\|\mathfrak e_1\|_1$), and $A$, $C_A$ do not depend on $l$. Put
\[
z=\int w(y)\,A(y_1)\,\varrho(y_2)\mathfrak e_2\,dy .
\]
For every $N$, $\|\varrho(y_2)\mathfrak e_2\|_{L^1_N}\le c_N(1+\|y\|)^N$ (proof of \cref{p6:gf:rm:dense}), so the integral converges in $L^1_N$ and $\exmom_N(z)\le C_Ac_N\exmom_N(w)<\infty$: $z$ is a
rapidly decreasing (model) datum of $(W_1,W_1)=(Y,Y)$, and it does not depend on $l$. Passing the bounded forms $\Theta_l$ and $B_l$ under the Bochner integrals,
$\Theta_l(w)=\varepsilon B_l(z)$ for every $l$. Hence $\int_{[U(W_1)]}\mathrm{tm}^{\exlg}(x_0;\xi,h')\,dl=K\varepsilon\int_{[U(W_1)]}B_l(z)\,dl$, and the last integral is the equal-rank theta
integral $\Theta^{\exlg}_{\nu_0}(z,\Phi^{\exstd}_\emptyset)$ at $g$ (as in the proof of \cref{p6:gf:top:period}), which is $0$ by hypothesis. So the inner integral vanishes for all $u$ and $h$,
$\Xi=0$ and $F_{J'}(\xi)=0$. (No reduction to polynomial data and no statement on slices of polynomial data is needed.)
\emph{Type~(ii)} is \cref{p6:gf:er:typeii}.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{AUT}\,\AnalysisTag{REP}\enspace coefficients at indices that are not negative definite]\label{p6:gf:er:typeii}
Let $\cV'$ be negative definite of rank $p$, $V=\cV'\oplus W_1$, $X$ with a splitting $D$ over $W_1$ along $p$ planes, $\rk W_1=2j$, and $\nu$ a split tame character of weight $\mu$.
Let $\tau\in\Phi$ and assume: \textup{(H1)} $W_1$ has a sign $+1$; \textup{(H2)} $p+\exq(W_1)=\exq(V)$; \textup{(H3)} $j-\mu(\tau)<n_+(W_1)$, the number of signs $+1$ of $W_1$ (the weight at $\tau$ of the
character $\nu^{-1}\upsilon^j$ on $\det$ of $U(V)$ in \cref{p6:gf:top:terms}(c) is below $n_+(W_1)$). Then for every rapidly decreasing $\tilde x$ of $(X,V)$, every $\xi\in P_D(\bbA)$ and every
invertible hermitian $T\in M_p(E)$ that is not negative definite at $\tau$, the centre coefficient $F_T(\xi)$ of $\Theta^{\exlg}_{\nu}(\tilde x,\Phi^{\exstd}_{\ell_S})$ is $0$. The triple of Step~1
($X=X^{\mathrm{top}}$, $W_1=Y$, $\cV'=J^-$, $p=2k$) satisfies (H1)--(H3) at every $\tau$ (checked at the end of the proof). (The integrability of the terms is \cref{p6:gf:top:terms}(b), Part~VI, \cref{p6:gf:top:bounded}.)
\end{lemma}
\begin{proof}[Proof of \cref{p6:gf:er:typeii}]
\emph{Idea.} After unfolding, $F_T(\xi)$ is a sum over rational frames $x$ with $x^*J_Vx=T$ of integrals over the stabiliser of $x$. At a place $\tau$ where $T$ is not
negative definite the frame contains a vector of positive length; then the stabiliser contains, after conjugation by a real isometry, a compact group $C$ which
rotates lines of negative vectors orthogonal to the frame, and no non-zero continuous functional on the Fock space of $(W_1,V)$ at $\tau$ is invariant under $C$
(\cref{p6:gf:nv:local}): the circle of rotations acts on polynomial vectors through non-negative powers of $\eta$ times $\eta^N$, $N\ge1$. Averaging over $C$ kills the
inner integrals.

\emph{The local statement.} Fix $\tau$ and drop it from the notation. Let $(S,T_0)$ be a pair of spaces with signs $t$ on the columns $c$ (source $S$) and $s$ on the
rows (target $T_0$), $\Omega$ the archimedean Weil representation at $\tau$ twisted by $\det h^{\mathrm w'}$ on $U(T_0)$ ((W4)), $n_+(S)=\#\{c:t_c=+1\}$, $K$ the block-diagonal
(maximal compact) subgroup of $U(T_0)_\tau$, and $v_P=P(\zeta)\mathfrak e$ the polynomial vectors (\cref{p6:gf:rm:K}). An element $c\in K$ acts at $\tau$
(and trivially at the other places).

\begin{lemma}[\NumberTag{LIN}\enspace no invariant functional]\label{p6:gf:nv:local}
Let $x'\in\exMat{I_{T_0}}{p}(\C)$, $v\in\C^p$ and an index $i$ with $s_i=+1$ satisfy $x'v=e_i$; assume $p+\exq(S)=\exq(T_0)$ and $\mathrm w'<n_+(S)$. Let $C=\{c\in K:cx'=x'\}$
and $M\ge0$. Every linear form $\ell$ on the model data $w$ of $(S,T_0)$ with $\exmom_M(w)<\infty$ such that $|\ell(w)|\le C_\ell\,\exmom_M(w)$ and $\ell(\Omega(1,c)w)=\ell(w)$ for
$c\in C$ is zero.
\end{lemma}

\begin{proof}
\emph{Rotations.} Let $r\in\C^{I_{T_0}}$ be supported on the rows of sign $-1$, with $\sum_k|r_k|^2=1$, and $\Pi=\bar rr^{\mathsf T}$ (a hermitian projection, $r^{\mathsf T}\bar r=1$). For
$|\eta|=1$ put $c_\eta=1+(\bar\eta-1)\Pi$; it is unitary, acts only on the negative block, and $\det c^-_\eta=\bar\eta$; so $c_\eta\in K$. By \cref{p6:gf:rm:K}
($c^+=1$, and $\chi=\det(c^-)^{\mathrm w'-n_+(S)}$), $\Omega(1,c_\eta)v_P=\eta^Nv_{P\circ\sigma_\eta}$ with $N=n_+(S)-\mathrm w'\ge1$, where $\sigma_\eta$ replaces, for the rows $k$ and
the columns $j$ with $t_j=-1$ (variables of sign $+1$ in the negative rows, block $\mapsto(c^-)^{\mathsf T}X$), $x_{kj}$ by $x_{kj}+(\bar\eta-1)r_kL_j(x)$ with $L_j(x)=\sum_i\bar r_ix_{ij}$, and for
the columns $j$ with $t_j=+1$ (sign $-1$, block $\mapsto(c^-)^{-1}X$, $(c^-)^{-1}=1+(\eta-1)\Pi$) $x_{kj}$ by $x_{kj}+(\eta-1)\bar r_k\sum_ir_ix_{ij}$; the rows of sign $+1$ are not moved.

\emph{Fixed polynomials vanish.} Let $Q$ be a polynomial with $\Omega(1,c)v_Q=v_Q$ for all $c\in C$; we show $Q=0$. Fix a point $z$ (a value for every variable, at all
places). Consider the linear map $A\colon r\mapsto\bigl(r^{\mathsf T}x',\ (\sum_kr_k\overline{z_{kj}})_{j:t_j=-1}\bigr)$ on the vectors $r$ supported on the $\exq(T_0)$ negative rows. As
$r^{\mathsf T}x'v=r^{\mathsf T}e_i=r_i=0$, the first component lies in $\{w\in\C^p:w\cdot v=0\}$, of dimension $p-1$ ($v\neq0$); so $\rk A\le p-1+\exq(S)<\exq(T_0)$ and there is $r\ne0$
with $Ar=0$; normalise it. Then $c_\eta x'=x'+(\bar\eta-1)\bar r(r^{\mathsf T}x')=x'$, so $c_\eta\in C$ and $v_Q=\eta^Nv_{Q\circ\sigma_\eta}$, i.e.\ $Q=\eta^NQ\circ\sigma_\eta$
($P\mapsto v_P$ is injective). At $z$, $L_j(z)=\overline{\sum_kr_k\overline{z_{kj}}}=0$ for $t_j=-1$, so $\sigma_\eta(z)=z+(\eta-1)z'$ with $z'$ independent of $\eta$. Hence
$g(\eta)=\eta^NQ(z+(\eta-1)z')$, a polynomial in $\eta$, equals $Q(z)$ for all $|\eta|=1$; so $g$ is constant, and $Q(z)=g(0)=0$ as $N\ge1$. Thus $Q=0$.

\emph{Averaging.} $C$ is a closed subgroup of the compact group $K$; let $dc$ be its Haar probability measure. Let $P$ be homogeneous of degree $d$ and $\mathcal W_d$ the
finite-dimensional space of the $v_Q$, $Q$ homogeneous of degree $d$. By \cref{p6:gf:rm:K}, $\Omega(1,c)\mathcal W_d\subset\mathcal W_d$ for $c\in K$, and $c\mapsto\Omega(1,c)v_P$ is a
continuous map into $\mathcal W_d$ (its coordinates are polynomials in the entries of $c$ and $\bar c$). So $m=\int_C\Omega(1,c)v_P\,dc\in\mathcal W_d$, $m=v_Q$, and $m$ is fixed by every
$\Omega(1,c)$, $c\in C$ (invariance of $dc$). By the previous step $m=0$; and $\ell(v_P)=\int_C\ell(\Omega(1,c)v_P)\,dc=\ell(m)=0$ ($\ell$ is linear on the finite-dimensional
$\mathcal W_d$). Every polynomial is a sum of homogeneous ones, so $\ell$ vanishes on all $v_P$, hence everywhere by density for $\exmom_M$ (\cref{p6:gf:rm:dense}(c)).
\end{proof}

\emph{Witt at one place.} If a frame $x\in\exMat{I_{T_0}}p(\C)$ has $x^{\mathsf H}\varepsilon x$ not negative definite and $T_0$ has an index $i$ with $s_i=+1$, there are $v$ and $u\in U(T_0)_\tau$ with
$uxv=e_i$. Indeed take $v$ with $w=xv$ of length $(xv)^{\mathsf H}\varepsilon(xv)=1$; the orthogonal of $w$ is regular with $n_+(T_0)-1$ positive and $\exq(T_0)$ negative squares (Sylvester), so it
has an orthonormal basis of these lengths, and the isometry $u^{-1}$ sending $e_i$ to $w$ and the other standard vectors to this basis (matching the signs) exists.

\emph{Unfolding.} Now return to the situation of the lemma ((H1)--(H3)): $V=\cV'\oplus W_1$, $V_\star=V$, $F=\Theta^{\exlg}_\nu(\tilde x,\Phi^{\exstd}_{\ell_S})$, $T$ invertible hermitian and not negative
definite at $\tau$. By \cref{p6:gf:top:terms}(b), $F_T(\xi)=\int_{[U(V)]}\sum_{x^*J_Vx=T}\mathrm{tm}(x;\xi,h)\,dh$ with absolute convergence. By (a) of that lemma the sum is over
$\Gamma_V$-orbits of frames, and unfolding gives $F_T(\xi)=\sum_{[x]}\int_{\Gamma_x\backslash G(\bbA)}\mathrm{tm}(x;\xi,h)\,dh$, $G=U(V)$, $\Gamma_x$ the stabiliser of $x^\flat=x_V^{-1}x$ in
$\Gamma_V$. Let $H_x=\{h\in G:hx^\flat=x^\flat\}$; as $T$ is invertible, $V=x^\flat E^p\perp(x^\flat E^p)^\perp$ and $H_x\cong U((x^\flat E^p)^\perp)$ is unimodular, as is $G(\bbA)$ (the paragraph after the proof of \cref{p6:gf:quot:main}). By (TB2) of
\cref{p6:gf:top:terms},
\[
\int_{\Gamma_x\backslash G(\bbA)}\mathrm{tm}(x;\xi,h)\,dh=\int_{H_x(\bbA)\backslash G(\bbA)}\int_{\Gamma_x\backslash H_x(\bbA)}\mathrm{tm}(x;\xi,h_0h)\,dh_0\,d\dot h ,
\]
the inner integral converging absolutely for almost every $h$. We show that it is $0$ for every such $h$.

\emph{The inner integral.} For $h_0\in H_x(\bbA)$, $(h_0h)^{-1}Y=h^{-1}Y$ ($Y=\hat\alpha^{-1}x^\flat q$), so $Z$, $y$, the slice $S_Z\tilde x$, $\Sigma_V(y)$ and the indicator in
\cref{p6:gf:top:terms}(c) do not change, while $\omega^\star(g,h_0h)=\omega^\star(1,h_0)\omega^\star(g,h)$ and $\varrho(x^\flat c_n)\omega^\star(1,h_0)=\omega^\star(1,h_0)\varrho(h_0^{-1}x^\flat c_n)=
\omega^\star(1,h_0)\varrho(x^\flat c_n)$. Hence $\mathrm{tm}(x;\xi,h_0h)=K_h\,\theta_{W_1,V}(\omega^\star(1,h_0)\Psi)$ with $K_h\in\C$ and $\Psi=\varrho(x^\flat c_n)\omega^\star(g,h)(S_Z\tilde x\otimes\Sigma_V(y)\otimes\varphi^0)
=\Psi_\infty\otimes\Psi_f$, both independent of $h_0$. By Witt at $\tau$ (the Gram matrix of $x^\flat_\tau$ is $\tau(T)$, and $V$ has a sign $+1$ by (H1)) choose
$u\in U(V)_\tau$ and $v$ with $ux^\flat_\tau v=e_i$, and let $C=\{c\in K_{V,\tau}:c\,ux^\flat_\tau=ux^\flat_\tau\}$ and $C'=u^{-1}Cu$, a compact subgroup of $H_x(E^+_\tau)\subset H_x(\bbA)$. Right translation by
an element of a compact subgroup preserves Haar measure on $H_x(\bbA)$ (the modular function is trivial on compact subgroups) and hence the measure on
$\Gamma_x\backslash H_x(\bbA)$ (\cref{p6:gf:quot:main}(c), for $H_x(\bbA)$ in place of $G$); with Fubini (\cref{p6:gf:quot:main}(h); absolute convergence, $C'$ compact),
\begin{equation*}
\int_{\Gamma_x\backslash H_x(\bbA)}\mathrm{tm}(x;\xi,h_0h)\,dh_0=K_h\int_{\Gamma_x\backslash H_x(\bbA)}L_{h_0}(\Psi_\infty)\,dh_0,
\end{equation*}
where
\begin{equation*}
L_{h_0}(w)=\int_{C'}\theta_{W_1,V}\bigl(\omega^\star(1,h_0c')(w\otimes\Psi_f)\bigr)\,dc'.
\end{equation*}
By Part~III, \xlab{p3:lem:moderate}(a),(b), $w\mapsto\theta_{W_1,V}(\omega^\star(1,h_0c')(w\otimes\Psi_f))$ is bounded by a constant times $\|w\|_1=\exmom_0(w)$, uniformly in $c'\in C'$, and continuous in
$c'$; so $L_{h_0}$ is a bounded linear form on $X_\infty$, and $L_{h_0}(\omega^\star(1,c')w)=L_{h_0}(w)$ for $c'\in C'$. The form $\ell(w)=L_{h_0}(\Omega(1,u^{-1})w)$ (with $\Omega$ the
$\tau$-component, bounded on $X_\infty$ by \xlab{p3:lem:moderate}(a)) is then invariant under $\Omega(1,c)$, $c\in C$ ($u^{-1}cu\in C'$), and bounded for $\exmom_0$. By
\cref{p6:gf:nv:local} for the pair $(W_1,V)$ at $\tau$ with $x'=ux^\flat_\tau$ and $M=0$ (its hypotheses: $p+\exq(W_1)=\exq(V)$ is (H2); $\mathrm w'(\tau)=j-\mu(\tau)<n_+(W_1)$ is (H3), the
character on $\det$ of $U(V)$ in $\omega^\star=\omega_{\gamma_1,\gamma}$ being $\gamma_1=\nu^{-1}\upsilon^j$, of weight $j-\mu$ by \xlab{p3:lem:upsilon}(b)), $\ell=0$; hence $L_{h_0}=0$ on $X_\infty$, the inner integral vanishes, and $F_T(\xi)=0$.

\emph{Check of (H1)--(H3) for the triple of Step~1.} $W_1=Y=\exH\oplus X$ with $X$ of the signs of $W$, $\rk W=2k+2\exq(W)$, so $n_+(W_1)=n_+(W)+1=2k+\exq(W)+1\ge1$: (H1).
$p=2k=\exq(J^-)$, so $p+\exq(W_1)=\exq(V)$: (H2). $2j=\rk W_1=2k+2+2\exq(W)$, so $j=k+1+\exq(W)$, and $\mu\ge k$ (\cref{p6:ex:prop:equalrank}) gives
$j-\mu(\tau)\le1+\exq(W)<n_+(W_1)$ since $k\ge1$: (H3), at every $\tau$. These are
the hypotheses of the formal statement (a positive sign of $V$; $\#b+\exq(W_1)=\exq(V)$; the weight below the number of positive signs of $W_1$).

\emph{Dependencies.} \Cref{p6:gf:top:terms}(a)--(c) (with \cref{p6:gf:top:levi,p6:gf:top:slices}, which uses the general Levi law of Part~III, proved, and the finite volume of $[U(V_\star)]$ (Part~III, \xlab{p3:prop:reduction}(c))) and its item (TB2), proved in \cref{p6:gf:quot:main}; \cref{p6:gf:rm:K}
(\cref{p6:gf:rm:K,p6:gf:rm:dense}, which use the reading of polynomial Fock vectors, proved in Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}); Part~III, \xlab{p3:lem:moderate} (proved), \xlab{p3:lem:upsilon}.
\end{proof}
 
\begin{lemma}[\AnalysisTag{REP}\enspace descent at one character]\label{p6:gf:er:desc}
In the situation of \cref{p6:ex:prop:CTlarge}, let $\nu$ be a split tame character of weight $\mu$ and $v^\sharp$ rapidly decreasing with $\Theta^{\exlg}_\nu(v^\sharp,\Phi^{\exstd}_{s'})=0$ for every
integral $s'$. Then $\Theta^{\exlg}_\nu(\mathrm{Cone}^\pm_{z_e}(v^\sharp),\Phi^{\exstd}_s)=0$ for every integral $s$.
\end{lemma}

\begin{proof}
For integral $s$, $s^\sharp$ is integral; by \cref{p6:ex:prop:CTlarge} at $u=1$, $\gamma_\nu\Theta^{\exlg}_\nu(\mathrm{Cone}^\pm_{z_e}(v^\sharp),\Phi^{\exstd}_s)(g)=\exCT_A\Theta^{\exlg}_\nu(v^\sharp,\Phi^{\exstd}_{s^\sharp})(m_A(1,g))=0$, and
$\gamma_\nu\neq0$.
\end{proof}

\begin{proof}[Proof of Step~1, given \cref{p6:gf:er:typeii}]
By \cref{p6:gf:er:top0}, $\Theta^{\exlg}_{\nu_0}(\tilde x,\Phi^{\exstd}_s)=0$ for every rapidly decreasing $\tilde x$ at the top and every integral $s$. Remove the planes of the composite splitting of
$X^{\mathrm{top}}$ over $J$ one at a time, as in the proof of \cref{p6:ex:prop:descent} (one plane: replace the space of the large side by one with the same signs and an adapted splitting,
which changes the large side by a translation and a non-zero constant and so preserves vanishing; then \cref{p6:gf:er:desc}). After the $2k+1+\exq(W)$ planes the pair is $(J,0)$
and we obtain $\Theta^{\exlg}_{\nu_0}(x_0,\Phi^{\exstd}_s)=0$ for every $x_0$ in the image of the composite cone map and every integral $s\in\exMat{2k}{2k}(\cO_S)$. By
\cref{p6:ex:rem:detvectors} (Part~VI: every floor has $\rk=2(k+\exq)$ and $\mu=k+j$, $j\ge0$), in the form ``every determinant vector of a floor is the image of a determinant vector of the floor above'', applied floor by floor starting from the vacuum of $(J,0)$ (a determinant vector), some determinant vector $d'$ at the top is mapped to the vacuum; \cref{p6:gf:er:top0} applies to $d'$, since it holds for every rapidly decreasing datum at the top.
\emph{The bottom integral.} For the zero space $\Hom(J,0)=0$: the model is $\C$, the Weil representation of $U(J)\times U(0)$ on it is trivial ($\mathbf i(g,1)$ is the identity of the zero space,
$\Delta=1$), the theta functional (of \xlab{p3:def:thetakernel}, as for all kernels of Part~VI) is $c_0$ times evaluation at $0$ for some $c_0\neq0$, and $[U(0)]$ is a point of mass one. With $s=1$, $\Phi^{\exstd}_1$ is the function $\chi^{-1}(\det1)=1$ on the one-point set
$\exMat{0}{2k}(\cO_S)$, and the vacuum is the number $1$; so $\Theta^{\exlg}_{\nu_0}(\mathrm{vac},\Phi^{\exstd}_1)(g)=c_0\,\gamma(\det g)^{-1}\neq0$ ($\gamma$ the character of \cref{p6:ex:def:lgsm} on
$\det$ of the source group $U(J)$). This contradicts the vanishing. Hence for every $\nu_0$ there is $z$ with $r_Y(\nu_0,z)\neq0$.
\end{proof}

\emph{Dependencies, exactly.} \Cref{p6:ex:prop:difference} (Part~VI), \cref{p6:ex:prop:vanishing} (Part~VI, with (BV1)--(BV5)), \cref{p6:ex:lem:constant}
(Part~VI; it inherits \cref{p6:ex:prop:difference}, Part~VI through \cref{p6:ex:prop:CTlarge}, Part~III's \xlab{p3:gf:lem:hermbasis} (proved) and strong approximation for the field $E^+$ (Weil, opened); no base item: (I) of Part~VI is proved, \cref{p6:gf:ct:I:main}), \cref{p6:gf:top:terms,p6:gf:top:support} and \eqref{p6:gf:top:eq:large} of Part~VI (with Part~VI, which uses the general Levi law of Part~III, proved, and the finite volume of $[U(V_\star)]$ (Part~III, \xlab{p3:prop:reduction}(c))), \cref{p6:ex:prop:CTlarge} (Part~VI for the
cone integral), \cref{p6:ex:rem:detvectors} (Part~VI), \cref{p6:gf:er:typeii} (Part~VI, with its own dependencies), and for type~(i) Part~III's
\xlab{p3:gf:prop:weilop}(d), \xlab{p3:gf:lem:schur}(a), \xlab{p3:gf:lem:sum}(a), \xlab{p3:lem:moderate} (proved) and \cref{p6:gf:rm:dense} (Part~VI).
 
\subsection{Proof of the exchange identity}\label{p6:ex:ss:proof}
\begin{proof}[Proof of \cref{p6:ex:thm:exchange}]
\emph{Parameters.} $n=r+r'=2r'+2e$ is even and $r-\tfrac n2=e$. Put $k=\tfrac n2-\exq(W)$; then $k\ge1$ (from $2\exq(W)+2\le n$), $n=2k+2\exq(W)$, and
$k\le\mu(\tau)$ for all $\tau$.

\emph{The constant.} By \cref{p6:ex:prop:equalrank} there are $z$ and $C_0\neq0$ with $r_{\exH\oplus W}(\nu,z)=C_0$ for every split tame character of
weight $\mu$. Apply \cref{p6:ex:prop:partners} with $X=W$, $W_1=\exH\oplus W$, $A$ its tautological splitting over $W$ along one plane ($\#p=1$), $U=\cV'$,
$\cV$, $z$ and $y=v$; the sign condition $1+\exq(W)=1+\exq(\cV)+\exq(\cV')$ is the hypothesis. It gives $C_1$, a rapidly decreasing $x$ and numbers
$c_\nu$ with $C_1|c_\nu|^2=\exPi(\nu,e)\,C_0$, and the identity for partners over $\cO_S$ with $\Psi$ locally constant. If no $\nu$ tame of weight
$\mu$ for any $(\mathfrak m,\chi)$ exists, the theorem holds with $C=1$. Otherwise $\exPi(\nu,e)C_0\neq0$ forces $C_1\neq0$ and $c_\nu\neq0$, so
$|c_\nu|^2=(C_0/C_1)\exPi(\nu,e)$; as the left side is positive, $C:=C_0/C_1>0$. $C$ and $x$ were chosen before $\nu$.

\emph{Data modulo $\mathfrak m$.} Let $\nu$ be tame of weight $\mu$ for $(\mathfrak m,\chi)$; then $(\nu,\exS)$ is a split tame character of weight
$\mu$ ($\mu>0$ by \cref{p6:ex:rem:opening}). Let $\pi\colon\cO_S\to\exR$ be the reduction; it is surjective and local (a unit maps to a unit, and an
element is a unit if its image is), and $\chi\circ\pi=\tilde\nu$ on $\cO_S^\times$ by \cref{p6:ex:def:tame}. If $\Phi,\Psi$ are partners over $\exR$, then
$\Phi\circ\pi$, $\Psi\circ\pi$ (extended by $0$ off integral matrices) are partners over $\cO_S$: $\exGL_n(\cO_S)\to\exGL_n(\exR)$ is surjective and the
conditions of \cref{p6:ex:def:partners} pass through it; and $\Psi\circ\pi$ is locally constant. Finally
$\mathrm{mod}_{\mathfrak m}(\Phi,x)=x\otimes(\Phi\circ\pi)\otimes\varphi^0$ and likewise for $\Psi$. So the identity of the previous paragraph is
\eqref{p6:ex:eq:exchange}.
\end{proof}

\subsection{The square law}\label{p6:ex:ss:square}
\paragraph{Types, edges, lifts with point data.} For a space $T$ a \emph{type} is a type kernel $e$ on $U(T)(E^+\otimes\R)$ (Part~III, \xlab{p3:sec:forms}): the forms of
type $e$ are the bounded automorphic functions $F$ with $F*e=F$; they are rapidly decreasing and finite in number at each level. For spaces $S,T$, types
$e_S,e_T$ and characters $a,b$ of fixed weights, a polynomial real datum $P$ of $(S,T)$ is an \emph{edge from $e_S$ to $e_T$} if (E1) for every datum
$P\otimes\Phi\otimes\varphi^0$ with a level, the lift of a form of type $e_S$ is a form of type $e_T$; (E2) for every polynomial datum $Q$ there is a
compactly supported continuous function $\alpha_Q$ on $U(T)(E^+\otimes\R)$, depending only on $P$, $Q$, the two types and the weights of $a,b$, with $\theta_{Q\otimes\Phi\otimes\varphi^0}(F)=\alpha_Q*\theta_{P\otimes\Phi\otimes\varphi^0}(F)$ for
all such $F$ and all finite data $\Phi$; (E3) for the descents with the same kernel: (E1) and (E2) with $S$, $T$ exchanged and the types replaced
by their conjugates (so (E3) includes the smoothing clause for the descents). Joint harmonic polynomials
(times the Gaussian) are edges whenever the Harish-Chandra parameters and the weights of the two characters satisfy the hypotheses (M1)--(M3) of
Part~III's \xlab{p3:lem:localthetagen} (two-weight form; $a$, $b$ need not be of the one-character form \xlab{p3:def:weilrep}(c)) and the ranks are at most $2n_m$
(the standing assumption of Part~III, \xlab{p3:subsec:thetagen}; its gap condition follows from (M1)): (E1) is
\xlab{p3:prop:thetagen} with \xlab{p3:lem:localthetagen}(i); (E2) follows from \xlab{p3:lem:localthetagen}(iv) at every $\tau$ by the paragraph
``From (iv) to the global smoothing'' of its proof (Part~III: unfolding with $F=F*e_\lambda$, (iv) at every $\tau$, Fubini, linearity over
pure tensors); (E3) the same from (ii) and the second half of (iv). (i)--(iv) are proved there with no open box (from the cited items behind (DS2), which (i), (ii) use, and (FJ1), (FJ2), which (iii) uses through the positivity lemma \xlab{p3:gf:dspos}; \cref{p6:ch:rem:injectivity}, \cref{p6:rem:inherits}(2)); the
construction of $\alpha_Q$ in ``From (iv) to the global smoothing'' uses (iv) at each $\tau$ separately, where $a$, $b$ enter only through their weights ((W4)). For the
lifts (1)--(4) of \cref{p6:ch:rem:VI50}, (M1)--(M3) are checked there; for the edges of the squares in \cref{p6:gf:ch:lem:params} (triangle of $Y$),
\cref{p6:gf:tY:lem:params} (triangle of $\widetilde Y$) and \cref{p6:red:lem:gridedges} (grid edges).

For a modulus $\mathfrak m$, a finite index set and a matrix $x$ over $\exR$ let $\delta_x$ be the indicator function of $x$; for an edge $P$ write
$\theta[P,x]$ for the lift with datum $\mathrm{mod}_{\mathfrak m}(\delta_x,P)$ and $\theta^\vee[P,x]$ for the descent with the same kernel.

\begin{theorem}[\NumberTag{AUT}\enspace one square; \cref{p6:thm:onesquare}]\label{p6:ex:thm:onesquare}
Let $A',A,U_1,U_2$ be spaces of ranks $r',r,n_1,n_2$, $W=U_1\oplus U_2$, $n=n_1+n_2$, and $I_W=I_{A'}\sqcup I_A$ (so $n=r+r'$). Assume
\[
r=r'+2e,\quad \exq(U_1)+\exq(U_2)=\exq(A)+\exq(A'),\quad 2\exq(W)+2\le n\le2\mu(\tau)+2\exq(W)\ (\tau\in\Phi).
\]
Let $(\nu_i,\mathfrak m_i,\chi_i)_{i\in I}$ be a family with $\nu_i$ tame of weight $\mu$ for $(\mathfrak m_i,\chi_i)$. Let $a_i,b_i$ ($i\in I$) be two
families of characters of $[U(1)]$ indexed by ranks, each $a_i(p)$, $b_i(q)$ of a weight independent of $i$, with
\[
a_i(p)\,b_i(q)=(\nu_i^{-1})_{[n]}=\nu_i^{-1}\upsilon^{n/2}\qquad\text{whenever }p+q=n ;
\]
the pairs $(U_1,A)$ and $(A',U_2)$ carry the characters $a_i$ (that is, $(a_i(\rk S),a_i(\rk T))$ on a pair $(S,T)$), the pairs $(U_2,A)$ and $(A',U_1)$
the characters $b_i$. Let types $e_1,e_2,e,e'$ on $U_1,U_2,A,A'$ be given (with their conjugates $\bar e_1,\dots$), and polynomial real data such that
$P_1$ is an edge from $e_1$ to $e$ for $(U_1,A)$, $P_2$ an edge from $\bar e_2$ to $\bar e$ for $(U_2,A)$, $P'_1$ an edge from $\bar e'$ to $\bar e_1$ for
$(A',U_1)$ and $P'_2$ an edge from $e'$ to $e_2$ for $(A',U_2)$, for the weights of these characters. For $x\in\exMat{r}{n}(R_{\mathfrak m_i})$ with column blocks $x=(x_1\ x_2)$ along $U_1,U_2$, and $y\in\exMat{n}{r'}(R_{\mathfrak m_i})$ with row
blocks $y=\binom{y_1}{y_2}$, put
\begin{equation*}
    \begin{aligned}
&\Theta_i(x)=\theta^\vee[P_2,x_2]\circ\theta[P_1,x_1]\quad\text{(lift to $A$, then descend to $U_2$)},\\
&\Theta'_i(y)=\theta[P'_2,y_2]\circ\theta^\vee[P'_1,y_1]\quad\text{(descend to $A'$, then lift to $U_2$)},
    \end{aligned}
\end{equation*}
maps from forms of type $e_1$ on $U_1$ to forms of type $e_2$ on $U_2$. Then there are $C>0$ and $\kappa\in\C$ (possibly $0$), both independent of $i$, and
for each $i$ a number $c_i$ with
\[
|c_i|^2=C\,\exPi(\nu_i,e)\neq0,
\]
such that for every form $f$ of type $e_1$ on $U_1$ and every linear functional $l$ on the forms of type $e_2$ on $U_2$, the functions
$L(x)=l(\Theta_i(x)f)$ and $L'(y)=l(\Theta'_i(y)f)$ satisfy the square law (\cref{p6:ex:def:squarelaw}) for $\chi_i$ with constant $\kappa/c_i$:
\[
L(hx)=\chi_i(\det h)L(x),\quad L'(yg)=\chi_i(\det g)L'(y),\quad\sum_y\Psi(y)L'(y)=\frac{\kappa}{c_i}\sum_x\Phi(x)L(x)
\]
for $h\in\exGL_r(R_{\mathfrak m_i})$, $g\in\exGL_{r'}(R_{\mathfrak m_i})$ and all partners $(\Phi,\Psi)$ for $\chi_i$.
\end{theorem}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace the archimedean constant]\label{p6:ex:lem:kappa}
In the situation of \cref{p6:ex:thm:onesquare}, let $w$ be a rapidly decreasing real datum of $(W,A)$. There is $\kappa_w\in\C$, independent of $i$, such that for
all $i$, all $x$ with a right inverse, all forms $f_1$ of type $e_1$ on $U_1$ and $f_2$ of type $\bar e_2$ on $U_2$,
\begin{multline*}
\iint_{[U(U_1)]\times[U(U_2)]}f_1(g_1)f_2(g_2)\,\beta_i(g_1,g_2)\,I^{W,A}\bigl(\mathrm{mod}_{\mathfrak m_i}(\delta_x,w)\bigr)(\exdiag(g_1,g_2))\,dg_1\,dg_2\\
=\kappa_w\int_{[U(U_2)]}f_2\cdot\Theta_i(x)f_1 ,
\end{multline*}
where $I^{W,A}$ is the large side with the characters $(\gamma_i,1)$ of the exchange identity ($\gamma_i=\nu_i^{-1}\upsilon^{n/2}$) and
$\beta_i(g_1,g_2)=a_i(r)(\det g_1)^{-1}b_i(r)(\det g_2)^{-1}$ the character that converts them into the characters of the two edges (\cref{p6:gf:kp:seesaw}).
(Corrected from a character of $\det g_2$ alone: the characters of the pairs $(U_1,A)$, $(U_2,A)$ on $\det g_1$, $\det g_2$ are $a_i(r)^{-1}$, $b_i(r)^{-1}$, those of $(W,A)$ are trivial;
the formal proof's weight is $(b_1(\det g_1)b_2(\det g_2))^{-1}$ with the same meaning.)
\end{lemma}

\providecommand{\kpR}{\mathrm R}

\emph{Conventions.} For a space $A$, a function $\alpha\in C_c(G_{A,\infty})$ and a function $F$ on $\Gamma_A\backslash G_A$ put $\kpR(\alpha)F(h)=\int_{G_{A,\infty}}\alpha(x)F(hx)\,dx$
(Haar measure of \xlab{p3:def:measures}, two-sided), $\alpha^\vee(x)=\alpha(x^{-1})$, $(\alpha*\beta)(z)=\int\alpha(x)\beta(x^{-1}z)\,dx$. Then $\kpR(\alpha)\kpR(\beta)=\kpR(\alpha*\beta)$, a form of
type $e$ is a form with $\kpR(e)F=F$ (\xlab{p3:def:typeform}(iii)), and we read the convolution in (E2) as $\alpha_Q*G:=\kpR(\alpha_Q)G$ (with the other convention
$G\mapsto\int\alpha(x)G(hx^{-1})dx$ replace $\alpha_Q$ by $\alpha_Q^\vee$; nothing below changes). As in the formal proof's notion of an edge family, the function $\alpha_Q$ of (E2)
depends only on $Q$, the edge, the two types and the weights of the characters, not on the characters themselves or on the finite datum; for joint harmonics this is
so because Part~III's \xlab{p3:lem:localthetagen}(iv) is a statement at the real places, where the characters enter only through their weights ((W4)).

\begin{lemma}[\AnalysisTag{ANA}\enspace convolution on forms of a type]\label{p6:gf:kp:scalar}
Let $e=e_\lambda$ be an integrable type kernel on $G_{A,\infty}$ (\xlab{p3:def:typeform}), $c_\lambda$ its normalised coefficient, and $\alpha,\alpha_1,\alpha_2\in C_c(G_{A,\infty})$.
\begin{enumerate}[label=(\alph*)]
\item If $F$, $G$ are forms of type $e$, then $\langle F,\kpR(\alpha)G\rangle=\bigl(\int\alpha(x)c_\lambda(x)\,dx\bigr)\langle F,G\rangle$.
\item If $F_1$ is a form of type $e$ and $F_2$ a form of type $\bar e$, then
 $\int_{[A]}\kpR(\alpha_1)F_1\cdot\kpR(\alpha_2)F_2=\bigl(\int(\alpha_1^\vee*\alpha_2)(x)\overline{c_\lambda(x)}\,dx\bigr)\int_{[A]}F_1F_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \xlab{p3:prop:dsfacts}(e), $e(x^{-1})=\overline{e(x)}$ and $e*\delta_x*e=c_\lambda(x)e$; integrating against $\beta\in C_c$ (Fubini: $e$ integrable, $\beta$ bounded with compact support)
gives $e*\beta*e=(\int\beta c_\lambda)\,e$ for all $\beta\in C_c$; taking complex conjugates and replacing $\bar\beta$ by $\beta$,
$\bar e*\beta*\bar e=(\int\beta\,\overline{c_\lambda})\,\bar e$. Forms are bounded and $[A]$ has finite volume
(\xlab{p3:prop:reduction}(c)), so all integrals below converge absolutely, and the right invariance of the quotient measure gives, for bounded $H$,
$\int_{[A]}\kpR(\beta)F\cdot H=\int_{[A]}F\cdot\kpR(\beta^\vee)H$ and $\langle\kpR(\beta)F,H\rangle=\langle F,\kpR(\beta^*)H\rangle$ with $\beta^*(x)=\overline{\beta(x^{-1})}$.
(a) $e^*=e$, so $\langle F,\kpR(\alpha)G\rangle=\langle\kpR(e)F,\kpR(\alpha)\kpR(e)G\rangle=\langle F,\kpR(e*\alpha*e)G\rangle=(\int\alpha c_\lambda)\langle F,\kpR(e)G\rangle$.
(b) $e^\vee=\bar e$, so $\int\kpR(\alpha_1)F_1\cdot\kpR(\alpha_2)F_2=\int\kpR(e)F_1\cdot\kpR(\alpha_1^\vee*\alpha_2)\kpR(\bar e)F_2=\int F_1\cdot\kpR(\bar e*\alpha_1^\vee*\alpha_2*\bar e)F_2$, and
$\bar e*\beta*\bar e=(\int\beta\overline{c_\lambda})\bar e$, $\kpR(\bar e)F_2=F_2$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace seesaw for the square]\label{p6:gf:kp:seesaw}
In the situation of \cref{p6:ex:thm:onesquare} put $\beta_i(g_1,g_2)=a_i(r)(\det g_1)^{-1}\,b_i(r)(\det g_2)^{-1}$ for $g_j\in U(U_j)(\bbA)$. Let $q_1,q_2$ be polynomials on
$\Hom(U_1,A)_\infty$, $\Hom(U_2,A)_\infty$, $e_\infty$ the archimedean vacua, $x=(x_1\ x_2)$ and $y=\binom{y_1}{y_2}$ as in the theorem. There are constants $\varkappa,\varkappa'\in\C^\times$
depending only on the spaces such that for all $g_j\in U(U_j)(\bbA)$, $h\in U(A)(\bbA)$, $h'\in U(A')(\bbA)$:
\begin{enumerate}[label=(\alph*)]
\item The first seesaw identity is
\[
\begin{aligned}
&\beta_i(g_1,g_2)\,\theta^{W,A}_{\gamma_i,1}\bigl[\delta_x,(q_1\otimes q_2)e_\infty\bigr](\exdiag(g_1,g_2),h)\\
&\qquad=\varkappa\,\theta^{U_1,A}_{a_i}[\delta_{x_1},q_1e_\infty](g_1,h)\\
&\qquad\quad\cdot\theta^{U_2,A}_{b_i}[\delta_{x_2},q_2e_\infty](g_2,h).
\end{aligned}
\]
\item For polynomials $q'_j$ on $\Hom(A',U_j)_\infty$, the second seesaw identity is
\[
\begin{aligned}
&\beta_i(g_1,g_2)\,\theta^{A',W}_{\gamma_i,\gamma_i}\bigl[\delta_y,(q'_1\otimes q'_2)e_\infty\bigr](h',\exdiag(g_1,g_2))\\
&\qquad=\varkappa'\,\theta^{A',U_1}_{b_i}[\delta_{y_1},q'_1e_\infty](h',g_1)\\
&\qquad\quad\cdot\theta^{A',U_2}_{a_i}[\delta_{y_2},q'_2e_\infty](h',g_2).
\end{aligned}
\]
\end{enumerate}
Here $\gamma_i=\nu_i^{-1}\upsilon^{n/2}$, $\theta^{S,T}_{a_i}$ means the kernel with the characters $(a_i(\rk S),a_i(\rk T))$, and $[\delta,p]$ the datum $\mathrm{mod}_{\mathfrak m_i}(\delta,p)$.
\end{lemma}

\begin{proof}
(a) $W=U_1\oplus U_2$ in the coordinates of \xlab{p3:def:space} (block-diagonal $J$ and point), so $\Hom(W,A)=\Hom(U_1,A)\oplus\Hom(U_2,A)$ in frame coordinates
($r\times n$ matrices split into the column blocks $X_1,X_2$), with $\beta=\beta_1\beta_2$, $e=e_1\otimes e_2$, $\mu=\mu_1\times\mu_2$ and $\Lambda=\Lambda_1\times\Lambda_2$. The element
$(\exdiag(g_1,g_2),h)$ acts by $(X_1,X_2)\mapsto(hX_1g_1^{-1},hX_2g_2^{-1})$, a block-diagonal element $k=(k_1,k_2)$ of $U(\mathcal W)$; its multiplier is $\Delta(k)=\Delta_1(k_1)\Delta_2(k_2)$
(at the finite places take $u=\exdiag(u_1,u_2)$; at $\tau$ the negative block of $k$ is the direct sum of those of $k_1,k_2$). So by \xlab{p3:gf:lem:sum}(b) (with the group
$U(U_1)\times U(U_2)\times U(A)$ acting on the two factors through $(g_1,h)$ and $(g_2,h)$) $\omega(\exdiag(g_1,g_2),h)(v_1\otimes v_2)=\omega(g_1,h)v_1\otimes\omega(g_2,h)v_2$, and by
\xlab{p3:gf:lem:thetasum} $\theta_{\Hom(W,A)}=\theta_{\Hom(U_1,A)}\otimes\theta_{\Hom(U_2,A)}$ (for Weil's functionals the constant $\varkappa=\varkappa_{\Hom(W,A)}/(\varkappa_{\Hom(U_1,A)}\varkappa_{\Hom(U_2,A)})$
appears). The datum factors: the real datum $(q_1\otimes q_2)e_\infty$ is the product of $q_1e_{1,\infty}$ and $q_2e_{2,\infty}$, and its vector is the tensor product of theirs
(\xlab{p3:gf:lem:sum}(a), Fubini for the Bochner integrals); the finite datum $\mathbf 1_{x+\mathfrak mM}$ is $\mathbf 1_{x_1+\mathfrak mM_1}\otimes\mathbf 1_{x_2+\mathfrak mM_2}$ in the model
(M1$_S$) of the sum, which is the tensor product of the models (M1$_S$) of the two summands, because the identification (M1$_S$) is determined by the vacuum and the operators of
(M3$_S$) (the box data are $\mathsf H(-v)P_k$ applied to the vacuum, \eqref{p6:gf:fl:eq:box}) and these are tensor products for the sum. Finally the characters: on $\det h$ the
left side carries $\gamma_i$ and the right side $a_i(n_1)b_i(n_2)=\gamma_i$ ($n_1+n_2=n$); on $\det g_1$ the left side carries $\beta_i$'s factor $a_i(r)^{-1}$ and $1$, the right side
$a_i(r)^{-1}$; on $\det g_2$ both carry $b_i(r)^{-1}$.
(b) The same with $\Hom(A',W)=\Hom(A',U_1)\oplus\Hom(A',U_2)$ (row blocks). On $\det h'$ both sides carry $\gamma_i^{-1}=(b_i(n_1)a_i(n_2))^{-1}$. On $\det g_1$ the left side carries
$a_i(r)^{-1}\gamma_i=b_i(r')$ (as $r+r'=n$) and the right side $b_i(r')$; on $\det g_2$ the left side carries $b_i(r)^{-1}\gamma_i=a_i(r')$, the right side $a_i(r')$.
\end{proof}

\begin{proof}[Proof of \cref{p6:ex:lem:kappa}]
\emph{Bounds.} Let $\mathrm{ht}$ be the height of \cref{p6:ex:rem:convergence} (Part~III, \xlab{p3:prop:reduction}(e)). For $g=\exdiag(g_1,g_2)$ the lattice of $g$ is the direct sum of those of
$g_1,g_2$ with the orthogonal sum of the norms, so its first minimum is the smaller of the two and $\mathrm{ht}(g)=\max(\mathrm{ht}(g_1),\mathrm{ht}(g_2))\le\mathrm{ht}(g_1)\mathrm{ht}(g_2)$. For $x$ with a
right inverse the datum $\mathrm{mod}_{\mathfrak m_i}(\delta_x,w)$ satisfies the hypothesis of \cref{p6:ex:lem:tb}(a) at every place of $S(\mathfrak m_i)$, so there are $B,M,C$ (depending on
$i,x$) with $|\theta^{W,A}(\mathrm{mod}(\delta_x,w))(g,h)|\le C\,\exmom_M(w)\,\mathrm{ht}(g_1)^B\mathrm{ht}(g_2)^B$ for all $h$ and all $w$ with $\exmom_M(w)<\infty$. Forms of a type are rapidly decreasing
(\xlab{p3:prop:typeiscusp}), and $[U(A)]$, $[U(U_j)]$ have finite volume. Hence the function
$(g_1,g_2,h)\mapsto f_1(g_1)f_2(g_2)\beta_i(g_1,g_2)\theta^{W,A}(\mathrm{mod}(\delta_x,w))(\exdiag(g_1,g_2),h)$ is integrable on $[U(U_1)]\times[U(U_2)]\times[U(A)]$, the left side $\mathrm{LS}(w)$ of the
lemma (with the weight $\beta_i(g_1,g_2)$) is defined, and
\begin{equation}\label{p6:gf:kp:eq:cont}
|\mathrm{LS}(w)-\mathrm{LS}(w')|\le C'\,\exmom_M(w-w')\qquad(C'\text{ depending on }i,x,f_1,f_2).
\end{equation}
\emph{Polynomial data.} Let $w=(q_1\otimes q_2)e_\infty$. By Fubini (justified above) and \cref{p6:gf:kp:seesaw}(a),
$\mathrm{LS}(w)=\varkappa\int_{[U(A)]}\theta[Q_1,x_1]f_1\cdot\theta[Q_2,x_2]f_2$, $Q_j=q_je_\infty$. By (E2) for $P_1$ and $P_2$, $\theta[Q_j,x_j]f_j=\kpR(\alpha_j)\theta[P_j,x_j]f_j$ with
$\alpha_j=\alpha_{Q_j}$ independent of $i$ and $x$; $F_1=\theta[P_1,x_1]f_1$ has type $e$ and $F_2=\theta[P_2,x_2]f_2$ type $\bar e$ ((E1)). By \cref{p6:gf:kp:scalar}(b),
$\mathrm{LS}(w)=\varkappa\lambda_{Q_1,Q_2}\int_{[U(A)]}F_1F_2$, $\lambda_{Q_1,Q_2}=\int(\alpha_1^\vee*\alpha_2)\overline{c_\lambda}$. By Part~III's \xlab{p3:lem:adjoint} for the pair $(U_2,A)$
(with $F'=F_1$, $F=f_2$; proved), $\int_{[U(A)]}F_1\cdot\theta[P_2,x_2]f_2=\int_{[U(U_2)]}f_2\cdot\theta^\vee[P_2,x_2]F_1=\int f_2\cdot\Theta_i(x)f_1$. So $\mathrm{LS}(w)=\kappa_w\,u$ with
$\kappa_w=\varkappa\lambda_{Q_1,Q_2}$ and $u=\int_{[U(U_2)]}f_2\cdot\Theta_i(x)f_1$. Every polynomial $q$ on $\Hom(W,A)_\infty$ is a finite sum of products $q_1\otimes q_2$, and $\mathrm{LS}$ is linear in $w$;
so for every polynomial datum $w$ there is $\kappa_w$, independent of $(i,x,f_1,f_2)$, with $\mathrm{LS}_{(i,x,f_1,f_2)}(w)=\kappa_w\,u_{(i,x,f_1,f_2)}$.
\emph{General $w$.} Replace $w$ by the model datum $\varphi_w$ (the same kernels, Part~VI, ``Reading of real data''; $\exmom_N(\varphi_w)\le c_N\exmom_N(w)$,
\cref{p6:gf:rm:dense}(a)). Polynomial data are dense among rapid model data in every moment norm (\cref{p6:gf:rm:dense}(c)) and $\exmom_N\le\exmom_{N+1}$; choose polynomial
$w_k$ with $\exmom_k(w_k-\varphi_w)<1/k$. Then $\exmom_N(w_k-\varphi_w)\to0$ for every $N$, and by \eqref{p6:gf:kp:eq:cont} the vectors $(\mathrm{LS}_j(w_k))_j$ converge to $(\mathrm{LS}_j(w))_j$ in $\C^{\mathcal J}$ with the product topology
($\mathcal J$ the set of all $(i,x,f_1,f_2)$). They lie in the line $\C u$, which is closed; so $(\mathrm{LS}_j(w))_j=\kappa_wu$ for some $\kappa_w$ (any $\kappa_w$ if $u=0$).
\end{proof}

\paragraph{Justifications in the proof of \cref{p6:ex:thm:onesquare}.}\label{p6:gf:kp:just} (1) \emph{The weight.} In ``Integration against two forms'' the weight is
$\beta_i(g_1,g_2)$ of \cref{p6:gf:kp:seesaw}; by part (b) of that lemma, for each $y$ the small-side kernel with datum $\mathrm{mod}(\delta_y,v)$, $v$ the vector of $P'_1\otimes P'_2$
(a finite sum of products if the $P'_j$ are written as polynomials times the Gaussian), times $\beta_i$, is $\varkappa'$ times the product of the kernels of $(A',U_1)$ with
$(P'_1,y_1)$ and of $(A',U_2)$ with $(P'_2,y_2)$. (2) \emph{Fubini on the small side.} For $y$ with a left inverse, \cref{p6:ex:lem:tb}(b) bounds that kernel by
$C\,\mathrm{ht}(\exdiag(g_1,g_2))^B$ uniformly in $h'$; with the rapid decay of $f_1,f_2$ and finite volumes the integrand is integrable on $[U(A')]\times[U(U_1)]\times[U(U_2)]$.
(3) \emph{Adjunction.} $\int_{[U(A')]}\theta^\vee[P'_1,y_1]f_1\cdot\theta^\vee[P'_2,y_2]f_2=\int_{[U(U_2)]}f_2\cdot\theta[P'_2,y_2]\theta^\vee[P'_1,y_1]f_1$ by \xlab{p3:lem:adjoint} for the pair
$(A',U_2)$ ($\theta^\vee[P'_1,y_1]f_1$ is a form of type $\bar e'$ by (E3)). (4) The constants $\varkappa,\varkappa'$ do not depend on $i$; the identity of the theorem is obtained with
$\kappa=\kappa_w/\varkappa'$ in place of $\kappa_w$ (and $\kappa$ remains independent of $i$). (5) \emph{(SL1).} With the datum $\mathrm{mod}(\delta_x,P)$ and an integral
$\tilde h\in U(A)(\bbA_f)$ reducing to $h$, Part~III's (W3) gives $\mathrm{mod}(\delta_{hx_1},P_1)=a_i(n_1)(\det\tilde h)^{-1}\omega(1,\tilde h)\mathrm{mod}(\delta_{x_1},P_1)$ and the same for
$x_2$ with $b_i(n_2)$; invariance of the measure on $[U(A)]$ then gives $\Theta_i(hx)=(a_i(n_1)b_i(n_2))(\det\tilde h)^{-1}\Theta_i(x)=\gamma_i(\det\tilde h)^{-1}\Theta_i(x)$, and
$\gamma_i(\det\tilde h)^{-1}=\chi_i(\det h)$ because $\upsilon$ is trivial on the integral norm-one ideles at finite places and the tame part of $\nu_i$ is that of
\cref{p6:ex:def:tame} (\xlab{p3:lem:weilformulas}(W3), last sentence). The same computation with $(A',U_1)$, $(A',U_2)$ gives $\Theta'_i(yg)=\chi_i(\det g)\Theta'_i(y)$.

\emph{Dependencies, exactly.} \xlab{p3:prop:dsfacts}(e) (proved in Part~III, \xlab{p3:gf:sutou}(vii); \cref{p6:rem:inherits}(2)), \xlab{p3:prop:reduction}(c),(e), \xlab{p3:prop:typeiscusp}, \xlab{p3:lem:adjoint} (proved),
\xlab{p3:gf:lem:sum}, \xlab{p3:gf:lem:thetasum}, (W3) (proved); \cref{p6:ex:lem:tb} (Part~VI); \cref{p6:gf:rm:dense}(a),(c) (Part~VI); the edge properties (E1)--(E3) as hypotheses of
\cref{p6:ex:thm:onesquare} (for joint harmonics proved in Part~III; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2)); the model (M1$_S$), (M3$_S$) of \cref{p6:gf:lem:Amodel} (proved).
 
\begin{proof}[Proof of \cref{p6:ex:thm:onesquare}]
\emph{Equivariance.} Let $h\in\exGL_r(R_{\mathfrak m_i})$ and $\tilde h\in U(A)(\bbA_f)$ integral, supported at the places of $\mathfrak m_i$ and their
conjugates, reducing to $h$ (possible: $\exGL_r(\cO_S)\to\exGL_r(R)$ is onto). In the split model, $\omega(1,\tilde h)$ maps the datum $\mathrm{mod}(\delta_{x},P)$ to
$a(\det\tilde h)\cdot\mathrm{mod}(\delta_{hx},P)$ for the character $a$ of the pair. Since $\Theta_i(x)$ integrates over $[U(A)]$,
the translation by $\tilde h$ is absorbed, and the two characters of the pairs $(U_1,A)$, $(U_2,A)$ evaluated at $\det\tilde h$ multiply, by the relation $a_i(p)b_i(q)=(\nu_i^{-1})_{[n]}$ and the tameness of $\nu_i$,
to $\chi_i(\det h)$; so $\Theta_i(hx)=\chi_i(\det h)\Theta_i(x)$. The same argument on $U(A')$ gives $\Theta'_i(yg)=\chi_i(\det g)\Theta'_i(y)$. This is (SL1).

\emph{Exchange.} Apply \cref{p6:ex:thm:exchange} to $(W,\cV,\cV')=(U_1\oplus U_2,A,A')$ with $v$ the Fock vector of $P'_1\otimes P'_2$ (in the row-block variables),
a rapidly decreasing datum of $(A',W)$. It gives $C>0$, a rapidly decreasing $w$ of $(W,A)$ and $c_i$ with $|c_i|^2=C\exPi(\nu_i,e)\neq0$ such that, for
partners $(\Phi,\Psi)$ for $\chi_i$ and all $g$,
\[
I^{W,A}(\mathrm{mod}(\Phi,w))(g)=c_i\int_{[U(A')]}\theta^{A',W}(\mathrm{mod}(\Psi,v))(h,g)\,dh .
\]
Let $\kappa=\kappa_w/\varkappa'$, with $\kappa_w$ of \cref{p6:ex:lem:kappa} and $\varkappa'$ of \cref{p6:gf:kp:seesaw}(b); it does not depend on $i$.

\emph{Integration against two forms.} Fix $i$, partners $(\Phi,\Psi)$, $f_1$ of type $e_1$ and $f_2$ of type $\bar e_2$. The data are linear in the functions:
$\mathrm{mod}(\Phi,w)=\sum_x\Phi(x)\mathrm{mod}(\delta_x,w)$ and likewise for $\Psi$; the $x$ with $\Phi(x)\neq0$ have right inverses and the $y$ with $\Psi(y)\ne0$
left inverses (\cref{p6:ex:lem:partners}(a)). Put $g=\exdiag(g_1,g_2)$, multiply by $f_1(g_1)f_2(g_2)\beta_i(g_1,g_2)$ and integrate. On the left,
\cref{p6:ex:lem:kappa} gives $\kappa_w\sum_x\Phi(x)\int f_2\cdot\Theta_i(x)f_1$. On the right, for each $y$ the kernel of $\mathrm{mod}(\delta_y,v)$ restricted to
$U(A')\times(U(U_1)\times U(U_2))$ factors as the product of the kernels of $(A',U_1)$ with $(P'_1,y_1)$ and of $(A',U_2)$ with $(P'_2,y_2)$ (\cref{p6:gf:kp:seesaw}(b): the weight $\beta_i$ cancels the characters, up to a constant $\varkappa'$ independent of $i$); by Fubini the integral is $\int_{[U(A')]}\theta^\vee[P'_1,y_1]f_1\cdot(\ldots f_2)$, and
by adjointness of lift and descent along the edge $P'_2$ this is $\int_{[U(U_2)]}f_2\cdot\Theta'_i(y)f_1$. Hence, dividing by $\varkappa'$ (\cref{p6:gf:kp:just}(4)),
\[
\kappa\sum_x\Phi(x)\int_{[U(U_2)]}f_2\cdot\Theta_i(x)f_1=c_i\sum_y\Psi(y)\int_{[U(U_2)]}f_2\cdot\Theta'_i(y)f_1 .
\]
The form $F=\sum_y\Psi(y)\Theta'_i(y)f_1-\frac{\kappa}{c_i}\sum_x\Phi(x)\Theta_i(x)f_1$ has type $e_2$ and $\int f_2F=0$ for every $f_2$ of type $\bar e_2$;
taking $f_2=\bar F$ gives $\int|F|^2=0$, so $F=0$ ($F$ is continuous and the quotient measure charges non-empty open sets). Applying $l$ gives (SL2).
\end{proof}

The integrability, the characters and the adjunctions used above are justified in \cref{p6:gf:kp:just}.

\begin{corollary}[\NumberTag{AUT}\,\NumberTag{AN}\enspace cost]\label{p6:ex:cor:cost}
In \cref{p6:ex:thm:onesquare}, if the family is indexed by twists, $\nu_i=\nu\vartheta^{\pm1}$ (or a fixed power) for a ramified pair, so that $|c_\vartheta|^2=C\exPi(\nu\vartheta^{\pm1},e)$,
then $\vartheta\mapsto c_\vartheta$ costs one square in the sense of \cref{p6:def:costs}, by \cref{p6:lem:costs}; $\kappa$ does not depend on $\vartheta$.
\end{corollary}

\begin{corollary}[\NumberTag{AUT}\,\NumberTag{LIN}\enspace operator form; for the triangle]\label{p6:ex:cor:operator}
In \cref{p6:ex:thm:onesquare}, assume the shape of \cref{p6:ex:cor:forms}(ii): $I_W=N\sqcup A_0\sqcup B$ with $I_{A'}=A_0$, $I_A=N\sqcup B$ (blocks along
$U_1,U_2$ as in the theorem). For $y_0\in\exMat{N}{A_0}(R_{\mathfrak m_i})$ let $p_{y_0}=\delta_{y_0}$ and $p^+_{y_0}$ its next datum. Then, as maps from forms
of type $e_1$ on $U_1$ to forms of type $e_2$ on $U_2$,
\[
\#\exGL_{A_0}(R_{\mathfrak m_i})\;\Theta'_i\!\begin{pmatrix}y_0\\\iota_{A_0}\end{pmatrix}
=\frac{\kappa}{c_i}\;\#\exGL_{N\sqcup B}(R_{\mathfrak m_i})\sum_xp^+_{y_0}(x)\,\Theta_i\bigl(\iota_N\ \ x\bigr):
\]
descent-then-lift with the point datum at the inclusion equals $\kappa/c_i$ times lift-then-descent with the next datum (a finite combination of point
data). The Fourier form \eqref{p6:ex:eq:fourier} holds in the same way as an identity of maps, with the additional factor $\gamma$.
\end{corollary}
\begin{proof}
Apply \cref{p6:ex:cor:forms}(ii),(iii) to $L(x)=l(\Theta_i(x)f)$, $L'(y)=l(\Theta'_i(y)f)$ and use that $l$ and $f$ are arbitrary.
\end{proof}

\begin{remark}[for \cref{p6:sec:chain} and \cref{p6:sec:reduction}]\label{p6:ex:rem:kappa}
(1) $\kappa$ is not shown to be non-zero, here or in the formal proof. In the triangle the weighted squares are used in the form ``$w_n\langle z,a(dy)\rangle=(\kappa/c)\,w_{n+2}\langle
z,d(ay)\rangle$''; the injectivity of
the chain then shows a posteriori that $\kappa\neq0$ whenever the target space is non-zero. (2) For a family indexed by twists, $c$ costs one square
(\cref{p6:ex:cor:cost}); the factor $\gamma$ of the Fourier form has $|\gamma|^2=\#R^{-t_0(t_0+2n_0)}$, a power of $\Nm\mathfrak m$, hence costs $0$ squares
(\cref{p6:lem:costs}). (3) The matched form required by \cref{p6:sec:reduction} (its square-law hypothesis) is \cref{p6:ex:thm:onesquare} itself,
with $\exPi(\nu_i,e)$ formed with \emph{all} places of $\mathfrak m_i$ (those above $M$ and those of $Q(\vartheta)$):
$\exPi(\nu_i,e)=(\prod_{w\mid\mathfrak m_i}Nw)^{e^2}\prod_{z\le e}|L^{S(\mathfrak m_i)}(z,\nu_i)|^2$.
\end{remark}

\subsection{Class-sum forms with determinant data (for the single lift)}\label{p6:ex:ss:classsum}
For the comparison forms of \cref{p6:sec:singlelift} the exchange identity is needed with $\cV=I_a$ definite (so that the integral over $[U(\cV)]$ is a
finite class sum) and with \emph{explicit} archimedean data: products of determinants on the large side and their ``matched polynomial'' on the small side.
Let $n,m,l,b,p,a$ be finite index sets with bijections $j\colon m\sqcup l\to n$, $f\colon p\sqcup l\to b$, $e\colon p\sqcup a\to m$; let $W$ have the signs $+1$
on $j(m)$ and $-1$ on $j(l)$, and $\cV'$ the signs $+1$ on $f(p)$, $-1$ on $f(l)$. For finite sets $\iota_\tau$ and complex $p\times m$ matrices
$\eta=(\eta_{\tau k})_{\tau\in\Phi,k\in\iota_\tau}$ let
\[
\Delta(e;\eta)=\prod_\tau\prod_{k\in\iota_\tau}\det\begin{pmatrix}\eta_{\tau k}\\x_\tau\end{pmatrix}_e\in\C[x]_{a\times n}
\]
(the $m\times m$ matrix with the rows of $\eta_{\tau k}$ in the positions $e(p)$ and those of the variable block $x_\tau=(x_{\tau,i,j(k')})_{i\in a,k'\in m}$ in
the positions $e(a)$), the \emph{stacked determinants}, and
\[
Q(f,j;\eta)=\prod_\tau\det\bigl(y^{--}_\tau\bigr)^{\max(0,\#\iota_\tau+\#n-2\#l)}\prod_\tau\prod_{k\in\iota_\tau}\det\bigl(\eta_{\tau k}\,y^{++}_\tau\bigr)\in\C[y]_{n\times b},
\]
with $y^{--}_\tau=(y_{\tau,j(i),f(i')})_{i,i'\in l}$ and $y^{++}_\tau=(y_{\tau,j(i),f(i')})_{i\in m,i'\in p}$, the \emph{matched polynomial}. For a definite $I_a$ and a function $F$ on
$U(I_a)(\bbA_f)$, left invariant under $U(I_a)(E^+)$ and right invariant under an open subgroup $\Gamma$ of the standard maximal compact $K_0$, the class sum at the level $\Gamma$ is
$\sum^{\mathrm{cl}}_{\Gamma}F=\sum_cF(h_c)/\#(U(I_a)(E^+)\cap h_c\Gamma h_c^{-1})$ (sum over $U(I_a)(E^+)\backslash U(I_a)(\bbA_f)/\Gamma$), which is $\int_{[U(I_a)]}F$ up to the
volume normalisation; without subscript, $\Gamma=K_0$. In \cref{p6:ex:thm:explicit} and \cref{p6:ex:cor:equalrankdet} the class sums are at the level $K_0$.

\begin{theorem}[\CombinatoricsTag{COMB}\,\AnalysisTag{REP}\enspace explicit matching]\label{p6:ex:thm:explicit}
In this situation assume $\#a=\#b+2d$ and $2\#l+2\le\#n$, and let $\sigma\colon b\sqcup a\to n$. There is $C\ge0$ such that for every modulus $\mathfrak m$, every
$\chi$ and every $\alpha$ tame for $(\mathfrak m,\chi)$ of weight $\tau\mapsto\#l-\#\iota_\tau$ there is $c\in\C$ with
\[
|c|^2=C\big/\exPi\bigl(\alpha^{-1}\upsilon^{\#b+d},d\bigr)
\]
and, for all $\eta$, all partners $(\Phi,\Psi)$ for $\chi^{-1}$ modulo $\mathfrak m$, every character $\beta$ of $[U(1)]$ and all $g$,
\[
c\,\sum^{\mathrm{cl}}_{h}\theta^{W,I_a}_{\alpha,\beta}\bigl[\Phi,\Delta(e;\eta)\bigr](g,h)=\int_{[U(\cV')]}\theta^{\cV',W}_{\alpha/\beta,\alpha}\bigl[\Psi,Q(f,j;\eta)\bigr](h',g)\,dh',
\]
where $\theta[\Phi,P]$ denotes the kernel of the datum $\mathrm{mod}_{\mathfrak m}(\Phi,v_P)$, $v_P$ the Fock vector of $P$ ($\Delta$ read in the positive block
$j(m)$). $C$ may be $0$.
\end{theorem}

\begin{proof}
\emph{The archimedean step} is \cref{p6:ex:lem:realmatching} below.

\emph{The exchange.} Apply \cref{p6:ex:thm:exchange} to $(W,I_a,\cV')$ with $v=v_{Q_0}$ and the character $\nu=\alpha^{-1}\upsilon^{\#b+d}$ (which is tame for
$(\mathfrak m,\chi^{-1})$ of weight $\mu$ with $\#n\le2\mu+2\#l$ by the weight hypothesis; $\exq(W)=\#l=\exq(\cV')+\exq(I_a)$, and $2\exq(W)+2\le\#n$); its exchange
character is $\nu^{-1}\upsilon^{n/2}=\alpha$. It gives $C_x>0$, a rapidly decreasing $x$ and $c_\nu$ with $|c_\nu|^2=C_x\exPi(\nu,d)$ and the identity
\eqref{p6:ex:eq:exchange} for all partners. The archimedean step is applied to the model datum $\varphi_x$ of $x$ (it gives the same kernels, Part~VI, ``Reading of
real data''), with the functionals $\ell_k(w)$, $k\in K_W$, the integral over $[U(I_a)]$ of the large-side kernel at $(gk,\cdot)$ with real datum $w$ and finite datum $\Phi$,
and $\ell'(Q)=c_\nu\int_{[U(\cV')]}\theta[\Psi,Q](h',g)\,dh'$ (after the change of characters of \cref{p6:ex:rem:opening}, which produces $\beta$). The class sum at the level
$K_0$ is $\mathrm{vol}(K_aK_0)^{-1}$ times the integral over $[U(I_a)]$ (the kernel with datum $v_{\Delta(e;\eta)}$ is right invariant under $K_aK_0$, \cref{p6:gf:rm:book}(iv)). This gives the identity of the theorem
with $c=\kappa(\varphi_x)\mathrm{vol}(K_aK_0)/c_\nu$; then $|c|^2=|\kappa(\varphi_x)|^2\mathrm{vol}(K_aK_0)^2/(C_x\exPi(\nu,d))$, which is the assertion with
$C=|\kappa(\varphi_x)|^2\mathrm{vol}(K_aK_0)^2/C_x$. As $\kappa(\varphi_x)$ depends only on $x$, $C$ does not depend on $(\mathfrak m,\chi,\alpha,\eta,\beta)$. The details
(the hypotheses of the archimedean step, the invariance under $K_0$ and the measures) are \cref{p6:gf:rm:book}(i)--(v).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace archimedean matching of determinant polynomials]\label{p6:ex:lem:realmatching}
Let $j,f,e,\iota,W,\cV',I_a$ be as in \cref{p6:ex:thm:explicit}, $a\neq\emptyset$, and $\gamma(\tau)=\#l-\#\iota_\tau$. Let $\Omega$ be the archimedean Weil representation of $(W,I_a)$
twisted by the weight $\gamma$ on $\det$ of $U(I_a)$ and untwisted on $U(W)$, and $\Omega'$ that of $(\cV',W)$ twisted by the weight $\gamma$ on $\det$ of $U(W)$ ((W4) of Part~III,
\xlab{p3:lem:weilformulas}). Let $K_W\subset U(W)(E^+\otimes\R)$ be the subgroup of points that are block diagonal for the signs at every $\tau$, $K_a=U(I_a)(E^+\otimes\R)$, $v_P$, $v'_Q$ the
polynomial Fock vectors of $(W,I_a)$ and $(\cV',W)$, and $\mathcal D$ the space of rapidly decreasing real data of $(W,I_a)$ lying in Part~III's archimedean model (the functions satisfying
\xlab{p3:gf:eq:repro}). Put $Q_0=Q(f,j;\eta^0)$, $\eta^0\in\exMat pm(\C)$ the standard frame ($\eta^0_{o,c}=\delta_{e(o),c}$) at every $\tau$ and $\varsigma$. Then for every $w_0\in\mathcal D$ there is
$\kappa(w_0)\in\C$ with the following property. If $(\ell_k)_{k\in K_W}$ are linear forms on $\mathcal D$, each bounded by a constant times a moment norm $\exmom_M$, and $\ell'$ is a linear form on
the polynomials in the coordinates of $(\cV',W)$, such that (a) $\ell_k(\Omega(k_1,u)w)=\ell_{kk_1}(w)$ for $k,k_1\in K_W$, $u\in K_a$, $w\in\mathcal D$, and (b) $\ell_k(w_0)=\ell'(Q)$ whenever
$k\in K_W$ and $\Omega'(1,k)v'_{Q_0}=v'_Q$, then $\kappa(w_0)\,\ell_1(v_{\Delta(e;\eta)})=\ell'(Q(f,j;\eta))$ for all $\eta$.
\end{lemma}
\noindent\emph{Proof of \cref{p6:ex:lem:realmatching}.} The lemma is restated in the notation of the proof as \cref{p6:gf:rm:main} below and
proved there; the proof of \cref{p6:ex:thm:explicit} above is made precise (characters, functionals,
level of the class sum, constant) in \cref{p6:gf:rm:book}.

\providecommand{\rmD}{\mathcal D}
\providecommand{\rmvac}{\mathfrak e}
\providecommand{\rmM}{\mathfrak M}

\emph{Idea of the proof.} Only the compact part of the archimedean groups is used. It acts on polynomial Fock vectors by linear substitutions
times characters, and the stacked determinants $\Delta(e;\eta)$ and the matched polynomials $Q(f,j;\eta)$ transform in the same way when $\eta$ is moved
by a unitary matrix (\cref{p6:gf:rm:laws}). A mean over a circle in the torus, seen by a functional invariant under $U(I_a)(\R)$, keeps only the
variables of one square block, and averaging over $U(I_a)(\R)$ turns what is left into a fixed multiple of the product of determinants of the
standard frame (\cref{p6:gf:rm:circle}). This gives the identity for the unitary translates of the standard frame; polarisation
(\cref{p6:gf:rm:polar}) passes to all $\eta$. The classical inputs (Zariski density of the unitary group, the Fischer product, highest weights) are
proved in the short form needed.

\subsubsection*{1. Notation and the precise statement}

Fix the data of \cref{p6:ex:thm:explicit}: finite sets with bijections $j\colon m\sqcup l\to n$, $f\colon p\sqcup l\to b$, $e\colon p\sqcup a\to m$,
$a\neq\emptyset$; $W$ has the signs $+1$ on $j(m)$ and $-1$ on $j(l)$, $\cV'$ the signs $+1$ on $f(p)$ and $-1$ on $f(l)$, $I_a$ is positive definite; finite
sets $\iota_\tau$ ($\tau\in\Phi$), and
\[
\gamma(\tau)=\#l-\#\iota_\tau .
\]
Products over $\tau$ are abbreviated: for $k=(k_\tau)_\tau$ with $k_\tau\in\exGL_m(\C)$ write $\det k^{\iota}=\prod_\tau\det(k_\tau)^{\#\iota_\tau}$, and for $z\in\C^\times$ and
an integer $c$, $z^{c\cdot\iota}=\prod_\tau z^{c\,\#\iota_\tau}$.

\emph{Variables.} The Fock coordinates of $(W,I_a)$ are $x_{\tau,i,c}$ ($i\in a$ the rows, for the target $I_a$; $c\in n$ the columns, for the source $W$),
of sign $\varepsilon_W(c)$; those of $(\cV',W)$ are $y_{\tau,c,d}$ ($c\in n$ rows, target $W$; $d\in b$ columns, source $\cV'$), of sign $\varepsilon_W(c)\varepsilon_{\cV'}(d)$.
$\mathrm{Pol}=\C[x]$, $\mathrm{Pol}'=\C[y]$. As in \cref{p6:ex:ss:classsum}, $x_\tau$ is the $a\times m$ block $(x_{\tau,i,j(k)})$, and we write
$X_{r,\tau}=(x_{\tau,i,j(e(i'))})_{i,i'\in a}$ for its square sub-block in the columns $r(a)$, $r=j\circ e|_a$.

\emph{Polynomial Fock vectors as real data.} The archimedean factor of Part~III's coefficient realisation (\xlab{p3:gf:prop:realisation}) is a space of
functions on $W_\infty$ satisfying (\xlab{p3:gf:eq:repro}); we call its elements \emph{model data}. For a coordinate $\xi$ of sign $+1$ put $\zeta_\xi=\bar\xi$, for
one of sign $-1$ put $\zeta_\xi=\xi$ (the Fock coordinates of Part~III, model~(ii), with the identification of \xlab{p3:gf:rem:torusweights}). For $P\in\mathrm{Pol}$ the
polynomial Fock vector is the model datum $v_P(x)=P(\zeta(x))\rmvac(x)$; likewise $v'_Q$ for $Q\in\mathrm{Pol}'$. (At each $\tau$ this is Part~III's
$P_\tau\phi^0_\tau$ up to rescaling all variables at $\tau$ by one positive constant: the polynomial Fock vectors of Part~III are $P(\sqrt{2\pi s_\tau}\,\zeta)\rmvac$, Part~III, Step~1.
The rescaling multiplies $v_{\Delta(e;\eta)}$ and $v'_{Q(f,j;\eta)}$ by constants depending only on the degrees, which are absorbed in the constant $C$ of
\cref{p6:ex:thm:explicit}; it changes nothing below.) Each $\zeta^d\rmvac$ satisfies (\xlab{p3:gf:eq:repro}): $\beta$, $\rmvac$ and $\mu_\infty$ are products over the coordinates,
and the rank-one case is \xlab{p3:gf:rem:torusweights}.

\emph{Groups and representations.} $K_W\subset U(W)(E^+\otimes\R)$ is the subgroup of points that are block diagonal for the signs at every $\tau$ (a product of
$U(\#m)\times U(\#l)$), $K_a=U(I_a)(E^+\otimes\R)=U(a)^\Phi$. For $k\in U(m)^\Phi$ let $\tilde k\in K_W$ act by $k$ on the block $j(m)$ and by $1$ on $j(l)$.
$\Omega$ is the archimedean Weil representation of $(W,I_a)$ with the twist of weight $\gamma$ on $U(I_a)$ and none on $U(W)$ ((W4) of \xlab{p3:lem:weilformulas}:
$\mathrm w_a=\gamma$, $\mathrm w_b=0$); $\Omega'$ is that of $(\cV',W)$ with the twist of weight $\gamma$ on $U(W)$ (the twist on $U(\cV')$ plays no role, only
elements $(1,k)$ occur). A \emph{rapid model datum} is a model datum $w$ of $(W,I_a)$ with $\exmom_N(w)<\infty$ for all $N$ (\cref{p6:ex:def:rapid});
$\rmD$ is the space of them, and a linear form $\ell$ on $\rmD$ is \emph{continuous} if $|\ell(w)|\le C\exmom_M(w)$ for some $C,M$ and all $w$.

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace \cref{p6:ex:lem:realmatching}, in the notation of this proof]\label{p6:gf:rm:main}
Let $\eta^0\in\exMat{p}{m}(\C)$ be the standard frame, $\eta^0_{o,c}=\delta_{e(o),c}$ ($o\in p$, $c\in m$), and $Q_0=Q(f,j;\eta^0)$ (all $\eta_{\tau\varsigma}=\eta^0$). For every $w_0\in\rmD$ there
is $\kappa=\kappa(w_0)\in\C$ with the following property. Let $(\ell_k)_{k\in K_W}$ be continuous linear forms on $\rmD$ and $\ell'$ a linear form on
$\mathrm{Pol}'$ such that
\begin{enumerate}[label=(\alph*)]
\item $\ell_k(\Omega(k_1,u)w)=\ell_{kk_1}(w)$ for $k,k_1\in K_W$, $u\in K_a$, $w\in\rmD$;
\item $\ell_k(w_0)=\ell'(Q)$ whenever $k\in K_W$, $Q\in\mathrm{Pol}'$ and $\Omega'(1,k)v'_{Q_0}=v'_Q$.
\end{enumerate}
Then $\kappa\,\ell_1\bigl(v_{\Delta(e;\eta)}\bigr)=\ell'\bigl(Q(f,j;\eta)\bigr)$ for all $\eta=(\eta_{\tau\varsigma})$.
\end{proposition}

This is the property used in the proof of \cref{p6:ex:thm:explicit}, with the hypotheses weakened (only $x_1\in K_W$ is used; ``block-diagonal real points'' are
the elements of the maximal compact subgroup) and the datum $x$ taken in the model (see \cref{p6:gf:rm:book}, which also completes the bookkeeping of that proof).

\subsubsection*{2. Real data and the compact group}

\begin{lemma}[\AnalysisTag{ANA}\enspace model data]\label{p6:gf:rm:dense}
Let $S,T$ be spaces, $W_\infty$ the archimedean coordinates of $\Hom(S,T)$, $D=\dim_\C W_\infty$, $c_N=\int(1+\|x\|)^N\rmvac(x)\,dx<\infty$.
\begin{enumerate}[label=(\alph*)]
\item A real datum $v$ with $\exmom_N(v)<\infty$ represents a model datum $\varphi_v$ (the vector of \cref{p6:ex:ss:setting}, ``Real data''), with
 $\exmom_N(\varphi_v)\le c_N\exmom_N(v)$; for a model datum $w$, $\varphi_w=w$.
\item Let $k=(g,h)$ be a real point of $U(S)\times U(T)$ that is block diagonal for the signs at every $\tau$. Then $\omega(k)w=\Delta(k)\,w(k^{-1}\cdot)$ on
 model data, with $|\Delta(k)|=1$, and $\exmom_N(w(k^{-1}\cdot))\le D^{N/2}\exmom_N(w)$.
\item For a model datum $w$ and $N$ with $\exmom_N(w)<\infty$ there are polynomials $P_i$ with $\exmom_N(w-v_{P_i})\to0$. If $w$ is rapid, there is one sequence
 with $\exmom_N(w-v_{P_i})\to0$ for every $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\varrho=\varrho_\infty$, $\mu=\mu_\infty$, $|x|$ for the euclidean norm on $W_\infty$, so $\|x\|\le|x|\le\sqrt D\|x\|$, and $L^1_N$ for the Banach space
$L^1((1+\|x\|)^N d\mu)$. Since $|(\varrho(y)\rmvac)(x)|=|\beta(y,x)\rmvac(x-y)|=\rmvac(x-y)$ and $1+\|x+y\|\le(1+\|x\|)(1+\|y\|)$,
$\|\varrho(y)\rmvac\|_{L^1_N}\le c_N(1+\|y\|)^N$, and $y\mapsto\varrho(y)\rmvac$ is continuous into $L^1_N$ (dominated convergence: for $\|y\|\le R$, $\rmvac(x-y)\le
e^{\pi s_{\max}R'^2}\rmvac(x)^{1/2}$ with $R'=\sqrt DR$, by $|x-y|^2\ge\frac12|x|^2-|y|^2$; here $s_{\max}=\max_\tau\Im\tau(\jmath)$).

(a) The Bochner integral $\varphi_v=\int v(y)\varrho(y)\rmvac\,dy$ therefore converges in $L^1_N$, with norm at most $c_N\exmom_N(v)$; $L^1_N\hookrightarrow L^1(\mu)$
is continuous, so it is the vector of \cref{p6:ex:ss:setting} (a Bochner integral in the model, whose norm is that of $L^1(\mu)$, \xlab{p3:gf:def:model}), a
model datum. For a model datum, $\varrho[w]\rmvac=w$ (\xlab{p3:gf:lem:schur}(a)).

(b) At $\tau$, $k$ acts on $W_\infty$ by $X\mapsto h_\tau Xg_\tau^{-1}$ with unitary diagonal blocks, so it preserves the euclidean norm, $\rmvac$ and $\mu$.
\xlab{p3:gf:prop:weilop}(d) gives $\omega(k)w=\Delta(k)w(k^{-1}\cdot)$ (applied to the archimedean factor alone: for an element with finite part $1$ the finite factor carries
the trivial action, so by \xlab{p3:gf:lem:sum}(b) the cocycle of the archimedean factor is the global one, which is $1$ by \xlab{p3:gf:prop:realisation}(b)); $\Delta_\infty(k)=\prod_\tau\overline{\det d_\tau(k)}$ (\xlab{p3:gf:subsubsec:realisation}) has
modulus $1$ because $d_\tau(k)$ is unitary. Finally $\exmom_N(w(k^{-1}\cdot))=\int(1+\|kx\|)^N|w(x)|\,d\mu\le D^{N/2}\exmom_N(w)$, since $\|kx\|\le|kx|=|x|\le\sqrt D\|x\|$.

(c) \emph{Translates of the vacuum.} By \xlab{p3:gf:rem:torusweights}, coordinate by coordinate, $(\varrho(y)\rmvac)(x)=\rmvac(y)\rmvac(x)e^{\Lambda_y(x)}$ with
$\Lambda_y(x)=\sum_\xi2\pi s_\xi\,\zeta_\xi(x)\,\omega_\xi(y)$, where $s_\xi=\Im\tau(\jmath)$ for a coordinate $\xi$ at $\tau$ and $\omega_\xi(y)=y_\xi$ (sign $+1$), resp.\
$\bar y_\xi$ (sign $-1$). The truncations $T_K=\rmvac(y)\rmvac\sum_{k\le K}\Lambda_y^k/k!$ are of the form $v_P$, and
$|\varrho(y)\rmvac-T_K|\le\rmvac\,\sum_{k>K}|\Lambda_y|^k/k!\le\rmvac\,e^{C_y|x|}$, which tends to $0$ pointwise; $\int(1+\|x\|)^N\rmvac(x)e^{C_y|x|}d\mu<\infty$, so
$T_K\to\varrho(y)\rmvac$ in $L^1_N$. \emph{General $w$.} By (a), $w=\int w(y)\varrho(y)\rmvac\,dy$ as a Bochner integral in $L^1_N$; a Bochner integral lies in the closed linear
span of the values of its integrand, and each $\varrho(y)\rmvac$ lies in the $L^1_N$-closure of $\{v_P\}$. Hence $w$ lies in that closure. For rapid $w$ choose
$P_i$ with $\exmom_i(w-v_{P_i})<1/i$; as $\exmom_N\le\exmom_{N'}$ for $N\le N'$, this sequence converges in every $\exmom_N$.
\end{proof}

This proves the density claim of \cref{p6:ex:def:rapid}, read for model data (for an arbitrary real datum $v$ apply (c) to $\varphi_v$; all kernels depend on
$v$ only through $\varphi_v$, Part~VI, ``Reading of real data'').

\begin{lemma}[\NumberTag{LIN}\enspace block-diagonal points on polynomial vectors]\label{p6:gf:rm:K}
Let $S,T$ be spaces with signs $\varepsilon$ (columns $c$) and $\varepsilon'$ (rows $r$), $\omega$ the archimedean Weil representation of the pair twisted by
$\det h^{\mathrm w'}\det g^{-\mathrm w}$ ((W4)), and $k=(g,h)$ block diagonal at every $\tau$, $g_\tau=\exdiag(g^+_\tau,g^-_\tau)$, $h_\tau=\exdiag(h^+_\tau,h^-_\tau)$ for
the signs. Write a matrix of variables at $\tau$ in blocks $X^{\sigma\sigma'}$ (rows of sign $\sigma$, columns of sign $\sigma'$). Then for every polynomial $P$,
$\omega(k)v_P=\chi(k)\,v_{P\circ\sigma_k}$, where $\sigma_k$ is the linear substitution
\[
X^{\sigma\sigma}\mapsto(h^\sigma)^{\mathsf T}X^{\sigma\sigma}(g^\sigma)^{-\mathsf T},\qquad X^{\sigma,-\sigma}\mapsto(h^\sigma)^{-1}X^{\sigma,-\sigma}g^{-\sigma}\qquad(\text{at each }\tau),
\]
and $\chi(k)=\prod_\tau\prod_{\sigma=\pm1}\det(h^\sigma_\tau)^{\mathrm w'(\tau)-n_{-\sigma}}\det(g^\sigma_\tau)^{n'_{-\sigma}-\mathrm w(\tau)}$, $n_{\pm}=\#\{c:\varepsilon_c=\pm1\}$,
$n'_\pm=\#\{r:\varepsilon'_r=\pm1\}$. The map $k\mapsto(P\mapsto\chi(k)P\circ\sigma_k)$ is a representation.
\end{lemma}

\begin{proof}
By \cref{p6:gf:rm:dense}(b) and the twist of (W4), we have $$(\omega(k)v_P)(x)=\det h^{\mathrm w'}\det g^{-\mathrm w}\,\Delta(k)\,P(\zeta(k^{-1}x))\rmvac(x).$$
At $\tau$, $k^{-1}X=h^{-1}Xg$ with
$h^{-1}=h^{\mathsf H}$, $g^{-1}=g^{\mathsf H}$ on each block. On a coordinate of sign $+1$ (block $X^{\sigma\sigma}$): $\zeta(h^{-1}Xg)=\overline{(h^\sigma)^{\mathsf H}X^{\sigma\sigma}g^\sigma}=
(h^\sigma)^{\mathsf T}\bar X^{\sigma\sigma}\overline{g^\sigma}=(h^\sigma)^{\mathsf T}\zeta(X^{\sigma\sigma})(g^\sigma)^{-\mathsf T}$; on a coordinate of sign $-1$ (block $X^{\sigma,-\sigma}$):
$\zeta(h^{-1}Xg)=(h^\sigma)^{-1}X^{\sigma,-\sigma}g^{-\sigma}$. So $P(\zeta(k^{-1}x))=(P\circ\sigma_k)(\zeta(x))$. The block of $k$ on the coordinates of sign $-1$ is
$\bigoplus_\sigma(X^{\sigma,-\sigma}\mapsto h^\sigma X^{\sigma,-\sigma}(g^{-\sigma})^{-1})$, of determinant $\prod_\sigma\det(h^\sigma)^{n_{-\sigma}}\det(g^{-\sigma})^{-n'_\sigma}$; as it is
unitary, $\Delta_\infty(k)=\overline{\det d(k)}=\prod_\sigma\det(h^\sigma)^{-n_{-\sigma}}\det(g^{\sigma})^{n'_{-\sigma}}$ (renaming $\sigma$ in the second factor). With the twist this
is $\chi(k)$. That $P\mapsto P\circ\sigma_k$ is multiplicative in $k$ is checked on the formulas: $(h_1h_2)^{\mathsf T}=h_2^{\mathsf T}h_1^{\mathsf T}$ etc.
\end{proof}

The diagonal part of this law is the computation of \xlab{p3:gf:rem:torusweights}; it agrees with the derived action of (F1), whose operators on the blocks of
equal signs ($x\partial$ and $-\partial x$) are the derivatives of $\sigma_k$ and of $\chi$ (a check, not used).

\begin{lemma}[\NumberTag{LIN}\enspace laws of the two families]\label{p6:gf:rm:laws}
For $k\in U(m)^\Phi$, $u\in K_a$ and all $\eta$:
\begin{enumerate}[label=(\alph*)]
\item $\Omega(\tilde k,u)\,v_{\Delta(e;\eta)}=\det k^{-\iota}\,v_{\Delta(e;\eta k^{\mathsf T})}$ (in particular $v_{\Delta(e;\eta)}$ is fixed by $\Omega(1,u)$);
\item $\Omega'(1,\tilde k)\,v'_{Q(f,j;\eta)}=\det k^{-\iota}\,v'_{Q(f,j;\eta k^{\mathsf T})}$;
\item $\Omega(1,u)\,v_{q(X_r)}=\prod_\tau\det(u_\tau)^{-\#\iota_\tau}\,v_{q(u^{\mathsf T}X_r)}$ for every polynomial $q$ in square matrices $Z_\tau$ of size $a$, with
 $q(X_r)$ the substitution $Z_\tau=X_{r,\tau}$ and $u^{\mathsf T}X_r=(u_\tau^{\mathsf T}X_{r,\tau})_\tau$;
\item for $|z|=1$ let $t(z)\in U(m)^\Phi$ be diagonal with entries $z^{-2}$ on $e(p)$ and $z^{-1}$ on $e(a)$ at every $\tau$, and
 $\Omega_z=z^{-\#a\cdot\iota}\,\Omega(\widetilde{t(z)},z^{-1}1_a)$. Then $\Omega_zv_P=v_{P_z}$, where $P_z$ is $P$ with each variable $x_{\tau,i,c}$ multiplied by $z^0$ if
 $c\in r(a)$ and by $z$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{p6:gf:rm:K}. \emph{Large pair}, $g=\tilde k'$ ($k'\in U(m)^\Phi$), $h=u$: all rows have sign $+1$, $n_-=\#l$, $n'_-=0$, $\mathrm w'=\gamma$, $\mathrm w=0$, so
$\chi=\prod_\tau\det(u_\tau)^{\gamma(\tau)-\#l}=\prod_\tau\det(u_\tau)^{-\#\iota_\tau}$; the variables of the columns $j(m)$ have sign $+1$ and $x_\tau\mapsto u_\tau^{\mathsf T}x_\tau k'^{-\mathsf T}_\tau$;
those of the columns $j(l)$ have sign $-1$ and $X^{+,-}\mapsto u^{-1}X^{+,-}$.
(a) $k'=k$. The $m\times m$ matrix of $\Delta$ with rows $\eta_{\tau\varsigma}$ at $e(p)$ and $u^{\mathsf T}x_\tau k^{-\mathsf T}$ at $e(a)$ is $\exdiag(1_p,u_\tau^{\mathsf T})\cdot M\cdot k_\tau^{-\mathsf T}$, $M$ the
matrix with rows $\eta_{\tau\varsigma}k_\tau^{\mathsf T}$ and $x_\tau$; so each factor of $\Delta(e;\eta)\circ\sigma$ is $\det u_\tau\det k_\tau^{-1}$ times the factor of
$\Delta(e;\eta k^{\mathsf T})$, and $\Delta(e;\eta)\circ\sigma=\prod_\tau(\det u_\tau/\det k_\tau)^{\#\iota_\tau}\Delta(e;\eta k^{\mathsf T})$. With $\chi$ this is (a).
(c) $k'=1$: $X_{r}\mapsto u^{\mathsf T}X_r$. (d) $k'=t(z)$, $u=z^{-1}$: on $j(m)$, $x_\tau\mapsto z^{-1}x_\tau t(z)^{-1}$ multiplies the columns $j(e(p))$ by $z^{-1}z^2=z$ and the columns
$r(a)$ by $1$; on $j(l)$, $X^{+,-}\mapsto zX^{+,-}$; $\chi=\prod_\tau(z^{-\#a})^{-\#\iota_\tau}=z^{\#a\cdot\iota}$, cancelled by the prefactor.
(b) \emph{Small pair}, $g=1$, $h=\tilde k$: the rows $j(m)$ have sign $+1$ and $n_-=\#\{d:\varepsilon_{\cV'}(d)=-1\}=\#l$, so $\chi=\prod_\tau\det(k_\tau)^{\gamma(\tau)-\#l}=\det k^{-\iota}$
(the block $h^-=1$ contributes $1$). The block $y^{++}$ (rows $j(m)$, columns $f(p)$, sign $+1$) goes to $k^{\mathsf T}y^{++}$, the block $y^{--}$ (sign $+1$) to itself
($h^-=1$), and the blocks of sign $-1$ do not occur in $Q$. Hence $\det(\eta_{\tau\varsigma}y^{++}_\tau)\mapsto\det(\eta_{\tau\varsigma}k_\tau^{\mathsf T}y^{++}_\tau)$ and
$Q(f,j;\eta)\circ\sigma=Q(f,j;\eta k^{\mathsf T})$.
\end{proof}

\subsubsection*{3. Three elementary lemmas}

\begin{lemma}[\NumberTag{ABS}\enspace the unitary group is Zariski dense]\label{p6:gf:rm:zariski}
A polynomial $F$ in the entries of $(Z_\tau)_{\tau\in\Phi}\in M_N(\C)^\Phi$ that vanishes on $U(N)^\Phi$ is $0$.
\end{lemma}

\begin{proof}
By induction on $\#\Phi$ (expand in the entries of one $Z_\tau$; the coefficients vanish on $U(N)^{\Phi\smallsetminus\{\tau\}}$ once the case of one factor is known)
it suffices to treat one factor. Let $d=\deg F$ and $G(H)=\det(1-iH)^dF\bigl((1+iH)\,\mathrm{adj}(1-iH)\det(1-iH)^{-1}\bigr)$, a polynomial in $H\in M_N(\C)$. For hermitian $H$,
$1-iH$ is invertible and $C(H)=(1+iH)(1-iH)^{-1}$ is unitary ($(1-iH)^{\mathsf H}=1+iH$, and all factors commute), so $G(H)=0$. A real basis $B_1,\dots,B_{N^2}$ of the
hermitian matrices is a complex basis of $M_N(\C)$, and $s\mapsto G(\sum s_kB_k)$ is a polynomial vanishing on $\R^{N^2}$, hence $0$; so $G=0$. For $A$ with $\det(1+A)\ne0$
put $H=-i(A-1)(A+1)^{-1}$: then $1-iH=2(A+1)^{-1}$, $1+iH=2A(A+1)^{-1}$, $C(H)=A$, and $0=G(H)=\det(1-iH)^dF(A)$ gives $F(A)=0$. So $F(A)\det(1+A)=0$ for all $A$, and
$F=0$ because $\det(1+A)$ is a non-zero polynomial.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace averaging]\label{p6:gf:rm:avg}
Let $c\colon\Phi\to\N$, $\chi(u)=\prod_\tau\det(u_\tau)^{c_\tau}$ on $U(N)^\Phi$, and $q$ a polynomial in $(Z_\tau)\in M_N(\C)^\Phi$. Put $A(q)=\int_{U(N)^\Phi}\chi(u)^{-1}q(u^{\mathsf T})\,du$
(Haar probability). If $M$ is a linear form on polynomials with $M(q(u^{\mathsf T}Z))=\chi(u)M(q)$ for all $u\in U(N)^\Phi$, then $M(q)=A(q)\,M\bigl(\prod_\tau\det(Z_\tau)^{c_\tau}\bigr)$.
\end{lemma}

\begin{proof}
Write $q(u^{\mathsf T}Z)=\sum_\delta a_\delta(u)Z^\delta$ (finitely many monomials, $a_\delta$ polynomial in the entries of $u$) and $\bar q=\sum_\delta\bigl(\int\chi(u)^{-1}a_\delta(u)\,du\bigr)Z^\delta$.
Then $M(\bar q)=\int\chi(u)^{-1}M(q(u^{\mathsf T}Z))\,du=M(q)$. For $x\in U(N)^\Phi$, $\bar q(x^{\mathsf T}Z)=\int\chi(u)^{-1}q((xu)^{\mathsf T}Z)\,du=\chi(x)\bar q(Z)$ (substitute $xu$
for $u$). At $Z=1$: $\bar q(x^{\mathsf T})=A(q)\chi(x)=A(q)\prod_\tau\det(x^{\mathsf T}_\tau)^{c_\tau}$. So $\bar q-A(q)\prod_\tau\det(Z_\tau)^{c_\tau}$ vanishes on $U(N)^\Phi$ and is $0$
(\cref{p6:gf:rm:zariski}); apply $M$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Fischer product]\label{p6:gf:rm:fischer}
On polynomials in $z=(z_1,\dots,z_D)$ let $\langle F,G\rangle=\sum_d\overline{F_d}\,G_d\,d!$ ($F_d$ the coefficient of $z^d$, $d!=\prod d_i!$), a positive definite hermitian form.
For $A\in M_D(\C)$ and $(S_AF)(z)=F(Az)$: $\langle S_AF,G\rangle=\langle F,S_{A^{\mathsf H}}G\rangle$.
\end{lemma}

\begin{proof}
Both sides are sesquilinear, vanish when $F,G$ are homogeneous of different degrees, and $S_A$ preserves degrees. For $a\in\C^D$ let $\ell_a(z)=a^{\mathsf T}z$; then
$\ell_a^k=\sum_{|d|=k}\frac{k!}{d!}a^dz^d$, so $\langle\ell_a^k,\ell_b^k\rangle=\sum_{|d|=k}\bigl(\frac{k!}{d!}\bigr)^2\bar a^db^dd!=k!(a^{\mathsf H}b)^k$. Since $S_A\ell_a=\ell_{A^{\mathsf T}a}$,
$\langle S_A\ell_a^k,\ell_b^k\rangle=k!(a^{\mathsf H}\bar Ab)^k=\langle\ell_a^k,S_{A^{\mathsf H}}\ell_b^k\rangle$. The $\ell_a^k$ span the polynomials homogeneous of degree $k$: a linear form
$\lambda$ vanishing on them has $0=\lambda(\ell_a^k)=\sum_d\frac{k!}{d!}a^d\lambda(z^d)$ for all $a$, so $\lambda(z^d)=0$ for all $d$.
\end{proof}

\subsubsection*{4. Polarisation}

For $\tau\in\Phi$ let $Y_\tau$ be an $m\times p$ matrix of indeterminates, $N_\tau=\#\iota_\tau$, and for $\eta=(\eta_{\tau\varsigma})_{\tau,\varsigma\in\iota_\tau}$, $\eta_{\tau\varsigma}\in\exMat pm(\C)$,
\[
\Pi(\eta)=\prod_\tau\prod_{\varsigma\in\iota_\tau}\det(\eta_{\tau\varsigma}Y_\tau)\in\C[Y].
\]
For $k\in U(m)^\Phi$ write $\eta^0k^{\mathsf T}$ for the family with all $\eta_{\tau\varsigma}=\eta^0k_\tau^{\mathsf T}$.

\begin{lemma}[\AnalysisTag{REP}\enspace polarisation]\label{p6:gf:rm:polar}
For every $\eta$ there are $k_1,\dots,k_s\in U(m)^\Phi$ and $c_1,\dots,c_s\in\C$ with $\Pi(\eta)=\sum_ic_i\Pi(\eta^0k_i^{\mathsf T})$ in $\C[Y]$.
\end{lemma}

This is the spanning consequence of the classical fact that the products of $N$ maximal minors of an $m\times p$ matrix span an irreducible polynomial
representation of $\exGL_m$ (Weyl). For one $\tau$ this follows from \cite[Thm.~5.6.7, p.~283]{GoodmanWallach2009} (with their $(k,n)=(m,p)$, $p\le m$):
a maximal minor is multiplied by $\det b$ when $Y$ is replaced by $Yb$, $b\in\exGL_p$, and in the decomposition there the only summand on which $\exGL_p$
acts by $\det^N$ is the one with $\nu=(N,\dots,N)$, which is irreducible under $\exGL_m$; the span of the products of $N$ maximal minors is a non-zero
$\exGL_m$-stable subspace of that summand (Cauchy--Binet), hence equal to it. The case $N=1$ is \cite[Lemma~12.2.13, p.~559]{GoodmanWallach2009}. Only the spanning by unitary translates of one frame is needed, and we
prove it directly (a highest-weight argument; the formal proof uses Schur orthogonality on the Weyl module instead).

\begin{proof}
Let $R=\mathrm{span}\{\Pi(\eta)\}$ (a finite-dimensional space: $\Pi(\eta)$ is homogeneous of degree $pN_\tau$ in $Y_\tau$), and for $g\in M_m(\C)^\Phi$ let $(S_gF)(Y)=F((g_\tau Y_\tau)_\tau)$.
Then $S_g\Pi(\eta)=\Pi((\eta_{\tau\varsigma}g_\tau))$, so $S_gR\subset R$, and every $F\in R$ satisfies $F((Y_\tau\beta_\tau)_\tau)=\prod_\tau\det(\beta_\tau)^{N_\tau}F(Y)$ for $\beta_\tau\in M_p(\C)$.
Let $D=\mathrm{span}\{\Pi(\eta^0k^{\mathsf T}):k\in U(m)^\Phi\}$ and $D'=\mathrm{span}\{S_g\Pi(\eta^0):g\in M_m(\C)^\Phi\}$; note $\Pi(\eta^0k^{\mathsf T})=S_{k^{\mathsf T}}\Pi(\eta^0)$.

\emph{$D=D'$.} If a linear form $\lambda$ on $R$ vanishes on $D$, the polynomial $g\mapsto\lambda(S_g\Pi(\eta^0))$ vanishes on $U(m)^\Phi$ ($k\mapsto k^{\mathsf T}$ preserves it), hence
everywhere (\cref{p6:gf:rm:zariski}); so $\lambda$ vanishes on $D'$. As $\eta^0g_\tau$ runs through all of $\exMat pm(\C)$, $D'$ is spanned by the $\prod_\tau\det(\xi_\tau Y_\tau)^{N_\tau}$,
and $S_gD'\subset D'$ for all $g$ ($S_gS_{g'}=S_{g'g}$).

\emph{The complement.} Let $D'^\perp\subset R$ be the orthogonal of $D'$ for the Fischer product in the entries of $Y$ (\cref{p6:gf:rm:fischer}), so $R=D'\oplus D'^\perp$. Since $S_g$ is
the substitution by the linear map $Y\mapsto(g_\tau Y_\tau)$, whose adjoint is $Y\mapsto(g_\tau^{\mathsf H}Y_\tau)$, \cref{p6:gf:rm:fischer} gives $\langle d,S_gF\rangle=\langle S_{g^{\mathsf H}}d,F\rangle=0$
for $d\in D'$, $F\in D'^\perp$; so $S_gD'^\perp\subset D'^\perp$.

\emph{A highest weight vector.} Identify $m$ with $\{1,\dots,\#m\}$. Suppose $D'^\perp\ne0$. For a diagonal $t=(t_\tau)$, $S_t$ multiplies a polynomial that is homogeneous of degree
$\delta_{\tau,i}$ in the $i$-th row of $Y_\tau$ (all $\tau,i$) by $t^\delta$; choosing $t_{\tau,i}=\lambda^{L^{\pi(\tau,i)}}$ with $L$ large and $\pi$ an enumeration, the finitely many $\delta$ occurring in an
$F\in D'^\perp$ give distinct powers of $\lambda$, and a Vandermonde argument shows that the multihomogeneous components of $F$ lie in $D'^\perp$. Among the non-zero multihomogeneous
elements of $D'^\perp$ choose $F$ whose degree $\delta$ is minimal for the lexicographic order of $\N^{\Phi\times m}$ (positions ordered by $\pi$, with $(\tau,i)$ before $(\tau,j)$ for
$i<j$). For $i<j$, $s\in\C$ and $n=1+sE_{ij}$ at one $\tau$ (and $1$ elsewhere), $S_nF$ replaces the row $Y_{\tau,i}$ by $Y_{\tau,i}+sY_{\tau,j}$, so $S_nF=\sum_{q\ge0}s^qF_q$ with $F_0=F$ and
$F_q$ multihomogeneous of degree $\delta-q\,e_{\tau,i}+q\,e_{\tau,j}$, which is lexicographically smaller. The $F_q$ lie in $D'^\perp$ (Vandermonde in $s$), so $F_q=0$ for $q\ge1$ by
minimality, and $S_nF=F$. These $n$ generate the group $N^\Phi$ of upper unitriangular matrices, so $F(nY)=F(Y)$ for $n\in N^\Phi$.

\emph{Uniqueness.} Let $B_\tau$ be the last $p$ rows of $Y_\tau$ and $T_\tau$ the others. Where all $B_\tau$ are invertible, $n_\tau=\bigl(\begin{smallmatrix}1&-T_\tau B_\tau^{-1}\\0&1\end{smallmatrix}\bigr)\in N$
gives $n_\tau Y_\tau=E_0B_\tau$ with $E_0=\binom{0}{1_p}$, so $F(Y)=F((E_0B_\tau)_\tau)=\prod_\tau\det(B_\tau)^{N_\tau}F((E_0)_\tau)$. Both sides are polynomials, so
$F=F((E_0)_\tau)\prod_\tau\det(B_\tau)^{N_\tau}$. But $\prod_\tau\det(B_\tau)^{N_\tau}=\prod_\tau\det(\eta^{\rm bot}Y_\tau)^{N_\tau}\in D'$ ($\eta^{\rm bot}=(0\ 1_p)$). So $F\in D'\cap D'^\perp=0$,
a contradiction. Hence $R=D'=D$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace stacked determinants at a point]\label{p6:gf:rm:eval}
For every complex $a\times m$ matrix $X$ there are $Y\in\exMat mp(\C)$ and $d\in\C$ such that, for all $\xi\in\exMat pm(\C)$, the determinant of the $m\times m$ matrix $M(\xi;X)$
with the rows of $\xi$ at $e(p)$ and those of $X$ at $e(a)$ is $d\det(\xi Y)$.
\end{lemma}

\begin{proof}
If the rows of $X$ are dependent, take $d=0$. Otherwise choose $\xi_0$ with $Z=M(\xi_0;X)$ invertible. $M(\xi;X)Z^{-1}$ has the rows $e(a)$ of $M(\xi_0;X)Z^{-1}=1$,
i.e.\ unit rows at the columns $e(a)$, and the rows $\xi Z^{-1}$ at $e(p)$; expanding along the unit rows, $\det(M(\xi;X)Z^{-1})=\det(\xi Y)$ with $Y$ the columns $e(p)$ of $Z^{-1}$.
Take $d=\det Z$.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\,\NumberTag{LIN}]\label{p6:gf:rm:polar2}
For every $\eta$ there are $k_i\in U(m)^\Phi$, $c_i\in\C$ with $\Delta(e;\eta)=\sum_ic_i\Delta(e;\eta^0k_i^{\mathsf T})$ and $Q(f,j;\eta)=\sum_ic_iQ(f,j;\eta^0k_i^{\mathsf T})$.
\end{corollary}

\begin{proof}
Take $k_i,c_i$ of \cref{p6:gf:rm:polar}. $Q(f,j;\eta)=\prod_\tau\det(y^{--}_\tau)^{\max(0,\#\iota_\tau+\#n-2\#l)}\cdot\Pi(\eta)|_{Y_\tau=y^{++}_\tau}$, and substitution is linear. At a
point $x=(x_\tau)$, \cref{p6:gf:rm:eval} gives $Y_\tau,d_\tau$ with $\Delta(e;\xi)(x)=\prod_\tau d_\tau^{N_\tau}\,\Pi(\xi)|_{Y_\tau}$ for every family $\xi$ (each factor of $\Delta$ is
$\det M(\xi_{\tau\varsigma};x_\tau)$); evaluating the identity of \cref{p6:gf:rm:polar} at $(Y_\tau)$ gives the first identity at $x$, for every $x$.
\end{proof}

\subsubsection*{5. The circle mean}

For $w\in\rmD$, a continuous $\ell$ and $|z|=1$, $\Omega_zw\in\rmD$ (\cref{p6:gf:rm:dense}(b)); put $\rmM_\ell(w)=\frac1{2\pi}\int_0^{2\pi}\ell(\Omega_{e^{i\theta}}w)\,d\theta$ and
$v_0=v_{\Delta(e;\eta^0)}$.

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace circle mean]\label{p6:gf:rm:circle}
$\theta\mapsto\ell(\Omega_{e^{i\theta}}w)$ is continuous. For every $w\in\rmD$ there is $\kappa(w)\in\C$ with $\rmM_\ell(w)=\kappa(w)\,\ell(v_0)$ for every continuous $\ell$ with
$\ell(\Omega(1,u)w')=\ell(w')$ ($u\in K_a$, $w'\in\rmD$).
\end{lemma}

\begin{proof}
\emph{Polynomial vectors.} By \cref{p6:gf:rm:laws}(d), $\ell(\Omega_zv_P)=\sum_{q\ge0}z^q\ell(v_{P^{(q)}})$, $P^{(q)}$ the part of $P$ of degree $q$ in the variables outside the columns
$r(a)$: a polynomial in $z$, so continuous, with circle mean $\ell(v_{P_0})$, $P_0=P^{(0)}=q_P(X_r)$ for a polynomial $q_P$ in square matrices of size $a$. If $\ell$ is invariant,
$M(q)=\ell(v_{q(X_r)})$ satisfies $M(q(u^{\mathsf T}Z))=\prod_\tau\det(u_\tau)^{\#\iota_\tau}M(q)$ by \cref{p6:gf:rm:laws}(c). By \cref{p6:gf:rm:avg} with $c_\tau=\#\iota_\tau$,
$\rmM_\ell(v_P)=A(q_P)\,\ell(v_{\prod_\tau\det(X_{r,\tau})^{\#\iota_\tau}})$. Finally $\prod_\tau\det(X_{r,\tau})^{\#\iota_\tau}=\Delta(e;\eta^0)$: the matrix $M(\eta^0;x_\tau)$ has the unit rows at the
columns $e(p)$, and expanding along them leaves the minor of $x_\tau$ in the columns $e(a)$, which is $X_{r,\tau}$. So $\kappa(v_P)=A(q_P)$ works.

\emph{General $w$.} Let $|\ell(w')|\le C\exmom_M(w')$. Take $P_i$ with $\exmom_N(w-v_{P_i})\to0$ for all $N$ (\cref{p6:gf:rm:dense}(c)). By \cref{p6:gf:rm:dense}(b),
$\sup_z|\ell(\Omega_zw)-\ell(\Omega_zv_{P_i})|\le CD^{M/2}\exmom_M(w-v_{P_i})\to0$, so $\theta\mapsto\ell(\Omega_{e^{i\theta}}w)$ is a uniform limit of continuous functions and
$\rmM_\ell(v_{P_i})\to\rmM_\ell(w)$, for every continuous $\ell$. If $\ell(v_0)=0$ for every invariant continuous $\ell$, then $\rmM_\ell(w)=\lim\kappa(v_{P_i})\ell(v_0)=0$ and $\kappa(w)=0$
works. Otherwise fix an invariant continuous $\ell_0$ with $\ell_0(v_0)=1$ and put $\kappa(w)=\rmM_{\ell_0}(w)=\lim_i\kappa(v_{P_i})$; then for every invariant continuous $\ell$,
$\rmM_\ell(w)=\lim_i\kappa(v_{P_i})\ell(v_0)=\kappa(w)\ell(v_0)$.
\end{proof}

\subsubsection*{6. Proof of \cref{p6:gf:rm:main}}

Let $\kappa=\kappa(w_0)$ be as in \cref{p6:gf:rm:circle}, and $(\ell_k)$, $\ell'$ as in the proposition.

\emph{Unitary translates of the frame.} Let $k\in U(m)^\Phi$ and $\xi=\eta^0k^{\mathsf T}$. Put $L=\det k^{\iota}\,\ell_{\tilde k}$; it is continuous and, by (a) with $k_1=1$, invariant under
$\Omega(1,u)$. By (a) and \cref{p6:gf:rm:laws}(a), $\ell_1(v_{\Delta(e;\xi)})=\det k^{\iota}\,\ell_1(\Omega(\tilde k,1)v_0)=\det k^{\iota}\ell_{\tilde k}(v_0)=L(v_0)$. Next, for $|z|=1$, by (a),
$L(\Omega_zw_0)=\det k^{\iota}z^{-\#a\cdot\iota}\,\ell_{\tilde k\widetilde{t(z)}}(w_0)$, and $\tilde k\widetilde{t(z)}=\widetilde{kt(z)}$. By \cref{p6:gf:rm:laws}(b),
$\Omega'(1,\widetilde{kt(z)})v'_{Q_0}=\det(kt(z))^{-\iota}v'_{Q(f,j;\eta^0t(z)k^{\mathsf T})}$, and $\eta^0t(z)=z^{-2}\eta^0$ (the rows $e(p)$ of $t(z)$), so
$Q(f,j;\eta^0t(z)k^{\mathsf T})=Q(f,j;z^{-2}\xi)=z^{-2\#p\cdot\iota}Q(f,j;\xi)$ (each factor $\det(\cdot\,y^{++})$ is a $p\times p$ determinant). With $\det t(z)_\tau=z^{-2\#p-\#a}$, hypothesis
(b) gives $\ell_{\widetilde{kt(z)}}(w_0)=\det k^{-\iota}z^{\#a\cdot\iota}\,\ell'(Q(f,j;\xi))$. Hence $L(\Omega_zw_0)=\ell'(Q(f,j;\xi))$ for all $z$, and \cref{p6:gf:rm:circle} gives
\[
\kappa\,\ell_1(v_{\Delta(e;\xi)})=\kappa L(v_0)=\rmM_L(w_0)=\ell'(Q(f,j;\xi)).
\]
\emph{All $\eta$.} By \cref{p6:gf:rm:polar2}, both sides of the assertion are the same linear combination of the identities just proved, $\ell_1$ and $\ell'$ being linear and
$P\mapsto v_P$, $Q\mapsto v'_Q$ linear. \qed

\subsubsection*{7. Bookkeeping for \cref{p6:ex:thm:explicit}}

\begin{remark}[the proof of \cref{p6:ex:thm:explicit}, made precise]\label{p6:gf:rm:book}

The proof of \cref{p6:ex:thm:explicit} in detail.
\begin{enumerate}[label=(\roman*)]
\item \emph{The character $\beta$.} By the definition of $\omega_{a,b}$, $\theta^{W,I_a}_{\alpha,\beta}=\beta(\det g)^{-1}\theta^{W,I_a}_{\alpha,1}$ and $\theta^{\cV',W}_{\alpha/\beta,\alpha}(h',g)=
 \beta(\det g)^{-1}\theta^{\cV',W}_{\alpha,\alpha}(h',g)$. So it suffices to prove the identity for $\beta=1$, with the same $c$.
\item \emph{The exchange.} $\upsilon$ has weight $1$ and trivial tame part (\xlab{p3:lem:upsilon}(b)), so $\nu=\alpha^{-1}\upsilon^{\#b+d}$ has weight $\mu(\tau)=\#\iota_\tau-\#l+\#b+d$ and is
 tame for $(\mathfrak m,\chi^{-1})$. With $\cV=I_a$, $r=\#a=\#b+2d$, $e=d$, $\exq(W)=\#l=\exq(\cV')+\exq(I_a)$, $2\#l+2\le\#n$ and $2\mu+2\#l=2\#\iota_\tau+\#n\ge\#n$, the
 hypotheses of \cref{p6:ex:thm:exchange} hold for $v=v'_{Q_0}$; and $n=2\#b+2d$, so its character is $\nu^{-1}\upsilon^{n/2}=\alpha$. It gives $C_x>0$ and $x$ (chosen before
 $\mathfrak m,\nu$) and, for each $(\mathfrak m,\chi,\alpha)$, $c_\nu$ with $|c_\nu|^2=C_x\exPi(\nu,d)\neq0$ and \eqref{p6:ex:eq:exchange} with the characters $(\alpha,1)$ and $(\alpha,\alpha)$, for partners
 for $\chi^{-1}$. Replace $x$ by $w_0=\varphi_x\in\rmD$ (\cref{p6:gf:rm:dense}(a)); the kernels do not change.
\item \emph{The functionals.} Fix $g$ and partners $(\Phi,\Psi)$. For $k\in K_W$ and $w\in\rmD$ let $\ell_k(w)=\int_{[U(I_a)]}\theta^{W,I_a}_{\alpha,1}(\mathrm{mod}_{\mathfrak m}(\Phi,w))(gk,h)\,dh$, and
 $\ell'(Q)=c_\nu\int_{[U(\cV')]}\theta^{\cV',W}_{\alpha,\alpha}(\mathrm{mod}_{\mathfrak m}(\Psi,v'_Q))(h',g)\,dh'$. They converge, and $\ell_k$ is continuous, by \cref{p6:ex:lem:tb}(a), resp.\ (b)
 ($\Phi$ is supported on matrices with a right inverse, $\Psi$ on matrices with a left inverse, \cref{p6:ex:lem:partners}(a)); $[U(I_a)]$ is compact. Hypothesis (a) of
 \cref{p6:gf:rm:main} is (W1) with (W4) ($\theta_{\omega(k_1,u)\phi}(gk,h)=\theta_\phi(gkk_1,hu)$) and the right invariance of the quotient measure; (b) is \eqref{p6:ex:eq:exchange} at $gk$
 together with (W1): $\theta(\mathrm{mod}_{\mathfrak m}(\Psi,v'_{Q_0}))(h',gk)=\theta(\mathrm{mod}_{\mathfrak m}(\Psi,\Omega'(1,k)v'_{Q_0}))(h',g)$. So
 $\kappa\,\ell_1(v_{\Delta(e;\eta)})=\ell'(Q(f,j;\eta))$, $\kappa=\kappa(w_0)$.
\item \emph{The class sum.} Let $\vartheta(h)=\theta^{W,I_a}_{\alpha,1}(\mathrm{mod}_{\mathfrak m}(\Phi,v_{\Delta(e;\eta)}))(g,h)$. It is right invariant under $K_a$ (\cref{p6:gf:rm:laws}(a) with $k=1$ and (W1)), and
 under the standard maximal compact $K_0$ of $U(I_a)(\bbA_f)$: by (W3) (tame part of $\alpha$ supported at the places of $\mathfrak m$, that of $1$ trivial),
 $\vartheta(hk')=\chi(\det\bar k')\,\theta(\ldots\Phi(\bar k'^{-1}\cdot)\ldots)(g,h)$, and $\Phi(\bar k'^{-1}x)=\chi(\det\bar k')^{-1}\Phi(x)$ by \cref{p6:ex:lem:partners}(c) for $\chi^{-1}$. With (W2),
 $F(h_f)=\vartheta((1,h_f))$ is left invariant under $U(I_a)(E^+)$ (for rational $\gamma$, $(1,\gamma_fh_f)=\gamma\cdot(\gamma_\infty^{-1},h_f)$). The double cosets
 $\Gamma_a\backslash U(I_a)(\bbA)/K_aK_0$ are finitely many, $\Gamma_ah_cK_aK_0$, and $\Gamma_a\backslash\Gamma_ah_cK_aK_0$ has measure $\mathrm{vol}(K_aK_0)/\#(\Gamma_a\cap h_cK_0h_c^{-1})$
 for the Haar measure of \xlab{p3:def:measures} that induces the quotient measure ($\Gamma_a=U(I_a)(E^+)$ is discrete, $K_aK_0$ is compact, $h_c$ is finite and
 $\gamma_\infty\in K_a$ for every $\gamma\in\Gamma_a$). Hence, $\ell_1(v_{\Delta(e;\eta)})=\int_{[U(I_a)]}\vartheta=\nu_a\sum^{\mathrm{cl}}_hF(h)$ with $\nu_a=\mathrm{vol}(K_aK_0)>0$, the class sum
 taken at the level $K_0$; $\nu_a$ depends only on $I_a$.
\item \emph{The constant.} Put $c=\kappa\nu_a/c_\nu$. Then, we have $$c\sum^{\mathrm{cl}}_h\theta^{W,I_a}_{\alpha,1}[\Phi,\Delta(e;\eta)](g,h)=\int_{[U(\cV')]}\theta^{\cV',W}_{\alpha,\alpha}[\Psi,Q(f,j;\eta)](h',g)\,dh'$$ and
 $|c|^2=C/\exPi(\nu,d)$ with $C=|\kappa(w_0)|^2\nu_a^2/C_x$, which depends neither on $(\mathfrak m,\chi,\alpha)$ nor on $(\eta,\Phi,\Psi,\beta,g)$. With (i) this is the theorem.
\end{enumerate}
Note that the functionals $\ell_k$ are \emph{integrals} over $[U(I_a)]$ (for a general real datum the kernel is not invariant under $K_a$, so a class sum would not be
defined), and that the class sums of \cref{p6:ex:thm:explicit} are taken at the level $K_0$ (as in \cref{p6:ex:cor:equalrankdet}).
\end{remark}

\emph{Dependencies, exactly.} Part~III: the coefficient realisation (\xlab{p3:gf:prop:realisation}, \xlab{p3:gf:prop:weilop}(d), \xlab{p3:gf:lem:schur}(a)), the formula for
$\Delta_\infty$ and (B1), (B2) of \xlab{p3:gf:lem:base}, the reading of polynomial Fock vectors as $P(\zeta)\rmvac$ (proved in Part~III, Step~1), \xlab{p3:gf:rem:torusweights},
(W1)--(W4) of \xlab{p3:lem:weilformulas} ((W2) rests on \xlab{p3:gf:lem:globalsplit}; (W3) on \xlab{p3:gf:lem:splitplace}; both proved), \xlab{p3:lem:upsilon},
\xlab{p3:gf:lem:sum}(a),(b), \xlab{p3:def:measures}. Part~VI:
\cref{p6:ex:thm:exchange} with all it inherits, \cref{p6:ex:lem:tb} (Part~VI), \cref{p6:ex:lem:partners}. Nothing else.
 
\begin{corollary}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace equal rank with determinant powers]\label{p6:ex:cor:equalrankdet}
Let $m'=2e>0$ and $(k_\tau)_{\tau\in\Phi}\in\N^\Phi$. There is $C$ such that for every modulus $\mathfrak m$, every $\chi$ and every $\alpha$ tame for $(\mathfrak m,\chi)$
of weight $-k$ there is $\gamma$ with
\[
|\gamma|^2=C\big/\exPi\bigl(\alpha^{-1}\upsilon^{e},e\bigr),\qquad
\gamma\sum^{\mathrm{cl}}_{h}\theta^{I_{m'},I_{m'}}_{\alpha,\alpha}\Bigl[\chi\circ\det,\ \prod_\tau\det(x_\tau)^{k_\tau}\Bigr](g,h)=1\quad\text{for all }g,
\]
the class sum taken at the level $K_0$. In particular $C>0$ as soon as one such $\alpha$ exists.
(For the theta integral against the constant function, i.e.\ the trivial character of $H$ (not Ichino's character $\chi$ of the Weil representation), identities of this shape at equal rank are Ichino's \cite[Thm.~4.2, p.~253]{Ichino2004} for unitary groups and
the first term identity of Kudla--Rallis \cite{KudlaRallis1994}; determinant harmonics as in Kashiwara--Vergne
\cite{KashiwaraVergne1978}. The corollary, with a non-trivial character and an explicit constant, is proved here.)
\end{corollary}
\begin{proof}
Apply \cref{p6:ex:thm:explicit} with $W=I_{m'}$ ($l=\emptyset$, $m=n$), $\cV'=0$ ($b=p=\emptyset$), $a=n$, $d=e$, $\iota_\tau$ of size $k_\tau$ and $\eta=0$ (empty
blocks): then $\Delta(e;\eta)=\prod_\tau\det(x_\tau)^{k_\tau}$, $Q(f,j;\eta)=1$ (empty products), and the pair $(\chi^{-1}\circ\det{}^{-1},1)$, i.e.\ $\Phi(x)=\chi(\det x)$ on
invertible $x$ and $\Psi=1$ on the empty matrix, is a pair of partners for $\chi^{-1}$. On the
zero space the kernel is the value of the datum at $0$, which is $1$, and $[U(0)]$ is a point; so the right side is the constant $1$ (times the volume, absorbed in
$C$). Put $\gamma=c$; the identity $\gamma\sum^{\mathrm{cl}}(\ldots)=1$ forces $\gamma\neq0$ and hence $C>0$.
\end{proof}

\begin{remark}[the squares of the triangle of grid $\widetilde Y$]\label{p6:ex:rem:tildeY}
This remark records what \cref{p6:ch:prop:tildetriangle} needs from this section.

(1) \emph{Ranks.} The node $(i,n)$ of the $\widetilde Y$-triangle has rank $\rho(n)=r+1+n(t-1)$. The square used in (Tr1) has corners $U_1=(i,n+1)$, $U_2=(i+1,n+1)$,
the larger corner $A=(i,n+2)$ and the smaller corner $A'=(i+1,n)$. Hence $\rk U_1+\rk U_2=2\rho(n+1)=\rho(n)+\rho(n+2)=\rk A'+\rk A$ and
$\rk A-\rk A'=2(t-1)$. So the rank hypotheses of \cref{p6:ex:thm:onesquare} hold with $e=t-1$.

(2) \emph{Non-squarefree modulus.} Nothing in the statements requires $\mathfrak m$ to be squarefree; this covers $\mathfrak b=(\pi_M^b)$ and
$R=\cO_E/\pi_M^b=\prod_{w\mid\pi_M}\cO_w/w^b$, a finite product of local Artinian rings.
\begin{itemize}
\item \Cref{p6:ex:def:tame} defines $\chi$ through the residue characters $\psi_w(x\bmod w)$, so it makes sense for every modulus.
\item \Cref{p6:ex:def:partners}, \cref{p6:ex:lem:partners}, \cref{p6:ex:lem:pointwise} and \cref{p6:ex:cor:forms}(i),(ii) are proved for an arbitrary
finite commutative ring. The completion of a left-invertible matrix to an invertible one, used in (i), holds over a finite product of local rings.
\item In the proof of \cref{p6:ex:thm:exchange}, the reduction $\cO_S\to R$ is surjective and local for every modulus.
\item \Cref{p6:ex:thm:onesquare} and \cref{p6:ex:cor:operator} therefore hold for $\mathfrak b$, with $\exPi(\nu,t-1)$ formed with the places above
$M$.
\end{itemize}
Only the Fourier form (iii) uses fields, and it is not needed for $\widetilde Y$.

(3) \emph{Signs, weights, tameness.} Three hypotheses of \cref{p6:ex:thm:onesquare} are not checked here but in the proof of
\cref{p6:ch:prop:tildetriangle} (\cref{p6:gf:tY:ss}: ``Signs'', ``Range and weight'', ``Tameness'').
\begin{itemize}
\item \emph{Signs and negative indices:} $\exq(U_1)+\exq(U_2)=\exq(A)+\exq(A')$ and $2\exq(W)+2\le\rk W$ for the grid spaces of the square (the nodes of
odd row are the opposite spaces, identified as in the triangle of $Y$).
\item \emph{Weights:} $\rk W\le2\mu+2\exq(W)$; the edge characters have weights of size about $b$, while the ranks are at most
$r+1+m(t-1)$.
\item \emph{Tameness:} the inverse of the product of the two edge characters at $A'$ is tame for $(\mathfrak b,\chi)$, i.e.\ its tame part is non-trivial
at every chosen place; the tame parts are powers $\omega^j$ with $1\le j\le m<q_2$.
\end{itemize}
\end{remark}
\providecommand{\gl}{\mathrm{gl}}
\providecommand{\hk}{\mathsf{h}}
\providecommand{\cF}{\mathcal{F}}
\providecommand{\cTab}{\mathcal{T}}
\providecommand{\Lth}{L_{\vartheta}}
\providecommand{\Fnat}{\mathsf{F}}

\section{The single lift: comparison forms (TC3.1--TC3.3)}\label{p6:sec:singlelift}

\emph{What is proved.} This section proves the compression identity (\cref{p6:lem:compression}), the theorem that false lifts
have no theta periods (\cref{p6:thm:falselifts}), the existence of comparison forms (\cref{p6:thm:comparison}), and, from
these and \cref{p6:thm:heckeheight} (proved in \cref{p6:sec:heckevalues}), the height bound for one lift
(\cref{p6:thm:singlelift}):
\[
\Ht\bigl(Z_j(1)/Z_j(\xi_\iota^j)\bigr)_\iota\le D\,k\,(\Bnull\log b-\UU)
\]
for every regular family $(\xi_\iota)$ and $1\le j\le m$. It also defines the test value $X_w$ left open in
\cref{p6:def:falselifts}.

\emph{Why it is needed.} By \cref{p6:thm:factorisation} the chain determinant $Z(\xi)$ is, up to a factor costing $m^2$
squares, the product of the $m$ Gram determinants $Z_j(\xi^j)$ of the single lifts $u_{j,\vartheta}\colon\cG(W_j)\to$ forms
on $\cV_j$. The assembly (\cref{p6:sec:assembly}) needs a height bound for $Z_j(1)/Z_j(\xi_\iota^j)$ in which the main amount
$\MM=mk\UU$ appears exactly. We do not know $Z_j(\vartheta)$; we only compare it with itself at $\vartheta=1$.

\emph{The main idea.} The twist enters $u_{j,\vartheta}$ through the theta kernel, in a way we cannot control directly. We build
\emph{comparison forms} $\gl_\vartheta\zeta$ on $\cV_j$, depending linearly on a twist-free ``table'' $\zeta$, whose
descents to $W_j$ see the twist \emph{only through one number}: $u_{j,\vartheta}^*\gl_\vartheta=\gamma_\vartheta A$ with
$A$ twist-free. Linear algebra (\emph{compression}) then gives
\[
Z_j(\vartheta)\cdot\det U_\vartheta=(N_{GL}\hk^2)^{D}\,|\gamma_\vartheta|^{2D}\det(AA^*),\qquad U_\vartheta=N_{GL}\hk^2\,\pr_{L_j(\vartheta)}\gl_\vartheta\gl_\vartheta^*|_{L_j(\vartheta)},
\]
so $Z_j(1)/Z_j(\vartheta)=(\det U_\vartheta/\det U_1)\,|\gamma_1/\gamma_\vartheta|^{2D}$. The first factor is controlled by
integrality and size of the comparison forms: its archimedean size at $\vartheta=1$ by a norm bound, and its
$\iota$-adic size at $\vartheta=\xi_\iota^j$ by the denominator clause (T2a) of the regular family; the latter requires the
comparison forms to be \emph{tested} (orthogonal to the false lifts), and this is where \cref{p6:thm:falselifts} enters.
The second factor is $(\Gamma_j(1)/\Gamma_j(\vartheta))^D$, a ratio of Hecke $L$-values (``one line''), and its height is
bounded in \cref{p6:thm:heckeheight}. \textbf{The main amount enters only through \cref{p6:thm:heckeheight}}: everything
else in this section is an error term of size $D(4fmb\log^2b+r\Bnull)$ ($N_{GL}$, defined in \cref{p6:sl:ss:conv}, is a twist-free
integer clearing the stabilizers of the level).

\emph{What it depends on.} Part~III (objects, theta lifts, integral structures, the transfer of Hecke
multiplicities), \cref{p6:thm:rallis} (injectivity of the single lifts), \cref{p6:thm:exchange} (through the ``one line''
identity), the regular-family clauses (T1) and (T2a), \cref{p6:thm:heckeheight}, and $D>0$
(\cref{p6:prop:Dzero}). Nothing from Theorem~B is used; $D>0$ is used exactly once (\cref{p6:sl:prop:kappa}).

\emph{Where it is used.} \Cref{p6:thm:singlelift} is used in the assembly (\cref{p6:sec:assembly}). The comparison forms
and the carrier (\cref{p6:sl:ss:construction}) are also used in \cref{p6:thm:interpolation} for Part~VII.

\emph{Mechanism.} Cost control: the lift costs exactly $Dk\UU$ less than its budget, and this cancels the gain of Theorem~A.

\emph{Relation to the formal proof.} We follow the readable edition of the formal proof for objects and statements
(comparison operator $U_\vartheta$, the gluing map, the period map $\Theta^\circ$, the clearing form of (T2a)) and the
compact edition (C) for the packaging $u^*\gl=\gamma A$ of the opening. The two are adjoint to each other (\cref{p6:sl:rem:RandC}).

Throughout, $j\in\{1,\dots,m\}$ is fixed, $\cG=\cG(W_j)$, $\vartheta$ is a twist, $u_\vartheta=u_{j,\vartheta}$ and
$\Lth=L_j(\vartheta)=\operatorname{range}u_\vartheta$.

\subsection{Conventions on forms on $\cV_j$}\label{p6:sl:ss:conv}
Let $\cF_\vartheta$ be the space of algebraic forms on the definite space $\cV_j$ (rank $n=r+t$) of the weight, level
$K=K_{\cV}(\vartheta)$ and character of the $j$-th single lift at the twist $\vartheta$ (\cref{p6:def:singlelift}). This level is not
contained in $K(\pi_M)$ (at the chosen places it only fixes the first $r$ basis vectors modulo $w$), so Part~III's neatness lemma
(\xlab{p3:lem:neatlevel}) does not apply, and the stabilisers $\Gamma_c:=\Gamma\cap g_cKg_c^{-1}$ need not be trivial; their orders are
controlled by \cref{p6:sl:lem:stab} below. Put
\[
N_{GL}=\prod_{w\ \mathrm{chosen}}\#GL_{rt}(\mathbb F_w),
\]
a positive integer with $\log N_{GL}\le2f(rt)^2\cdot11\log b\le A_\Dat$ (notation of \cref{p6:sl:ss:height}).

Fix representatives $g_c$ of the finitely many classes $c\in\Gamma\backslash G_f/K$,
chosen integral above every prime at which we work (this is possible class by class and prime by prime; we only use it
prime by prime). Let $G$ be the (rational, positive definite) Gram matrix of the Weyl module of the weight. The Petersson product
(Part~III, \xlab{p3:def:algform}, \xlab{p3:lem:defalg}) and its conjugates are the weighted class sums
\[
\langle\varphi,\psi\rangle=\sum_c\frac{\varphi(g_c)^*G\,\psi(g_c)}{\#\Gamma_c},\qquad
[\varphi,\psi]_\sigma=\sum_c\frac{(\sigma\varphi(g_c))^*G\,(\sigma\psi(g_c))}{\#\Gamma_c},\qquad \|\varphi\|_\sigma^2=[\varphi,\varphi]_\sigma
\]
for $\sigma\in\Aut\C$, $\sigma$ acting on coordinates. For $\sigma\in\Aut\C$ put $\sigma'=c\circ\sigma\circ c$, $c$ complex
conjugation; then $\sigma(\bar a)=\overline{\sigma'(a)}$.
\begin{lemma}[\NumberTag{AUT}\enspace stabilisers]\label{p6:sl:lem:stab}
Let $n\le2n_m$, $K\subset K_0$ an open subgroup in rank $n$ (for instance $K_\cV(\vartheta)$, or a level of the definite spaces of
\cref{p6:sl:ss:construction}), and $g\in G_f$. Then $\#(\Gamma\cap gKg^{-1})$ divides $\prod_{w\ \mathrm{chosen}}\#GL_n(\mathbb F_w)$; in particular
$\#\Gamma_c$ divides $N_{GL}$ for the forms on $\cV_j$ ($n=r+t\le rt$).
\end{lemma}
\begin{proof}
Conjugating by $g^{-1}$, $\Gamma\cap gKg^{-1}\cong H:=g^{-1}\Gamma g\cap K$. Since $K(\pi_M)$ is normal in $K_0$, $K\cap K(\pi_M)$ is normal in $K$,
and reduction at the chosen places maps $H$ into $K/(K\cap K(\pi_M))\cong KK(\pi_M)/K(\pi_M)\subset K_0/K(\pi_M)\cong\prod_{w\ \mathrm{chosen}}
GL_n(\mathbb F_w)$ (Part~III, \xlab{p3:lem:chosen}). Its kernel $g^{-1}\Gamma g\cap K\cap K(\pi_M)$ is trivial by Part~III's neatness lemma
\xlab{p3:lem:neat}(a), applied to the definite space and the level $K\cap K(\pi_M)$ (which reduces to $1$ at the chosen places), since
$4n^2<p_0$ ($n\le2n_m\le24r\sqrt x$ and $p_0\ge b^{10}$). So $H$ is isomorphic to a subgroup of $\prod_wGL_n(\mathbb F_w)$, and Lagrange's
theorem gives the divisibility (this first statement is also Part~III, \xlab{p3:lem:integral}(c), proved there the same way). For $n=r+t\le rt$, $GL_n(\mathbb F_w)$ embeds in $GL_{rt}(\mathbb F_w)$, so $\#GL_n(\mathbb F_w)$ divides
$\#GL_{rt}(\mathbb F_w)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace conjugate Cauchy--Schwarz]\label{p6:sl:lem:CS}
For all forms $\varphi,\psi$ and $\sigma\in\Aut\C$: $\sigma\langle\varphi,\psi\rangle=\sum_c(\#\Gamma_c)^{-1}(\sigma'\varphi(g_c))^*G(\sigma\psi(g_c))$,
hence $|\sigma\langle\varphi,\psi\rangle|\le\|\varphi\|_{\sigma'}\|\psi\|_\sigma$. The form $[\cdot,\cdot]_\sigma$ is positive definite.
\end{lemma}
\begin{proof}
$G$ and the weights are rational, so $\sigma$ fixes them; $\sigma(\overline{x})=\overline{\sigma'(x)}$ coordinatewise. Cauchy--Schwarz for the
positive definite $G$ and then for the positively weighted sum over $c$ gives the bound. $[\varphi,\varphi]_\sigma=0$ forces
$\sigma\varphi(g_c)=0$, so $\varphi(g_c)=0$ for all $c$, so $\varphi=0$.
\end{proof}

Integrality of forms at $\iota$ is that of Part~III, \xlab{p3:def:integral} (all values $g^{-1}\iota(\varphi(g))$ have coordinates in
$\cO_{\C_\ell}$). We use two facts.

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace integral pairing; Part~III, \xlab{p3:lem:integral}(c)]\label{p6:sl:lem:pairing}
If $\varphi$ is integral at $\bar\iota$ and $\psi$ at $\iota$, then $N_{GL}\langle\varphi,\psi\rangle\in\cO_\iota$.
\end{lemma}
\begin{proof}
At a representative $g_c$ integral above $\ell$, integrality is integrality of the coordinates of $\iota(\varphi(g_c))$. Since
$\iota(\overline{x})=\bar\iota(x)$, the coordinates of $\iota(\varphi(g_c)^*)$ are in $\cO$, and $G$ is integral in the Weyl basis
(Part~III, \xlab{p3:lem:defalg}); so each class term $\varphi(g_c)^*G\psi(g_c)$ is in $\cO_\iota$ (Part~III, \xlab{p3:lem:integral}(c)), and
$N_{GL}/\#\Gamma_c$ is an integer by \cref{p6:sl:lem:stab}.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace primitive multiples]\label{p6:sl:lem:primitive}
Let $\varphi\neq0$ be a form and $\iota$ above $\ell$. There is $a\in\C^\times$ such that $a\varphi$ is integral at $\iota$ and
$\mu a\varphi$ integral at $\iota$ implies $|\mu|_\iota\le1$.
\end{lemma}
\begin{proof}
With representatives $g_c$ integral above $\ell$, a form is integral at $\iota$ iff the coordinates of all $\iota(\varphi(g_c))$ lie in
$\cO_{\C_\ell}$: indeed every $g$ is $\gamma g_ck$ with $\gamma$ rational, $k$ in the level, $\varphi(g)=\chi(k)\rho_\lambda(\gamma)\varphi(g_c)$ ($\rho_\lambda$ the conjugate-action representation of Part~III, \xlab{p3:def:algform})
with $\chi(k)$ a root of unity, and the gauge is invariant under this change (Part~III, \xlab{p3:def:integral}).
Let $x$ be a coordinate of some $\varphi(g_c)$ of largest $|\iota(\cdot)|$ (there are finitely many $c$, and $x\neq0$ as $\varphi\neq0$) and $a=x^{-1}$. Then every coordinate
of $\iota(a\varphi(g_c))$ has absolute value at most $1$, so $a\varphi$ is integral at $\iota$; and if $\mu a\varphi$ is integral at $\iota$, its coordinate $\mu ax=\mu$ gives $|\mu|_\iota\le1$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{AUT}\enspace lifts]\label{p6:sl:lem:lifts}
$u_\vartheta$ is injective, $\dim\Lth=D$, $Z_j(\vartheta)=\det(u_\vartheta^*u_\vartheta)>0$, and $\Lth\subset\operatorname{im}e_0$.
\end{lemma}
\begin{proof}
Injectivity is \cref{p6:thm:rallis}; $\dim\cG(W_j)=D$ by \cref{p6:thm:transfer}. The group $\GG$ acts on forms on $W_j$ and
on $\cV_j$ through the chosen places, $u_\vartheta$ is $\GG$-equivariant (\cref{p6:lem:singleequiv}), and $e_0$ is central;
so $u_\vartheta(e_0y)=e_0u_\vartheta(y)$ and $\Lth=u_\vartheta(e_0\cG)\subset\operatorname{im}e_0$.
\end{proof}

\subsection{Compression (TC3.1)}\label{p6:sl:ss:compression}
\begin{proof}[Proof of \cref{p6:lem:compression}]
$u\colon\cG\to L$ is a linear isomorphism; write $u^{-1}\colon L\to\cG$. For $x\in\cG$,
\[
u^*Uux=k_0\,u^*\pr_L\gl\,\gl^*ux=k_0\,u^*\gl\,\gl^*ux=k_0(\gamma A)(\gamma A)^*x=k_0|\gamma|^2AA^*x,
\]
because $u^*$ vanishes on $L^\perp$, so $u^*\pr_L=u^*$, and $\gl^*u=(u^*\gl)^*=\bar\gamma A^*$. On the other hand
$u^*Uu=(u^*u)(u^{-1}Uu)$ as endomorphisms of $\cG$, and $\det(u^{-1}Uu)=\det U$. Taking determinants on $\cG$ (of dimension
$\dim L$) gives $\det(u^*u)\det U=k_0^{\dim L}|\gamma|^{2\dim L}\det(AA^*)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace determinants by eigenvalues]\label{p6:sl:lem:eigen}
Let $T$ be an endomorphism of a finite-dimensional complex space $L$, $f\colon\C\to K$ a ring homomorphism into a field with an
absolute value, and $B\ge0$ with $|f(\alpha)|\le B$ for every eigenvalue $\alpha$ of $T$. Then $|f(\det T)|\le B^{\dim L}$.
\end{lemma}
\begin{proof}
$\det T=\prod\alpha_i$ over the roots of the characteristic polynomial with multiplicity, and $f$ is multiplicative.
\end{proof}

\subsection{Test values, false lifts, and projections}\label{p6:sl:ss:falselifts}
For a split place $w$ of $E$ with $w,\bar w$ off the level places (chosen places and $Q(\vartheta)$), let $q_w=Nw$ and
$T_{w,i}$ ($0\le i\le n$) the spherical Hecke operators on forms on $\cV_j$ attached to the double cosets of
$\operatorname{diag}(\varpi_w1_i,1_{n-i})$ in $U(\cV_j)(E^+_{w})\cong GL_n(E_w)$; $H_w(X)=\sum_{i=0}^n(-X)^iq_w^{\binom i2}T_{w,i}$.

\begin{definition}[test value]\label{p6:sl:def:testvalue}
Let $O$ be a theta pair from a space $W$ of rank $r_W$ with $r_W^-$ negative signs to a definite $\cV=I_n$, $n>r_W$, with characters
$\chi_W=\upsilon_1^{r_W^-}$ and $\chi_V$ as in \cref{p6:def:singlelift} (the single lifts $W_j\to\cV_j$; and $U(1)\to U(2z)$ with
$\chi_V=\nu\vartheta\upsilon_1^{z}$, \cref{p6:sec:heckevalues}); put $t'=n-r_W$. For a character $a$ of $U(1)(E^+)\backslash U(1)(\bbA)$ and
$N\ge0$ let $a^{[N]}(x)=a(x/\bar x)\,\upsilon(x)^{-N}$, a Hecke character of $E$, and, at a split $w$ off the chosen places and $Q$,
$\mathrm{Fr}_N(a,w)=a^{[N]}(\varpi_w)\,q_w^{N/2}$ ($\varpi_w$ the idele with a uniformizer at $w$ and $1$ elsewhere). Put
\begin{equation*}
    \begin{aligned}
\nu_w&=\mathrm{Fr}_{r_W}(\chi_W,w) = \upsilon(\varpi_w)^{2r_W^--r_W}\,q_w^{r_W/2},\qquad \nu'_w=\mathrm{Fr}_n(\chi_V,w),\\
X_w&=\bigl(\nu_w\,q_w^{\,t'-1}\bigr)^{-1}=q_w^{1-n+r_W/2}\,\upsilon(\varpi_w)^{r_W-2r_W^-}.
    \end{aligned}
\end{equation*}
(The middle expression for $\nu_w$ uses $\upsilon_1(x/\bar x)=\upsilon(x)\upsilon(\bar x)^{-1}=\upsilon(x)^2$.) $X_w$ is the \emph{test value} of
\cref{p6:def:falselifts}.
\end{definition}

\begin{lemma}[\NumberTag{AUT}\enspace lifts are killed by the test polynomial]\label{p6:sl:lem:killed}
Let $O$ be as in \cref{p6:sl:def:testvalue}, and let $y$ be a form on $W$ which at a split place $w$ (with $w,\bar w$ off the chosen
places and $Q$) is spherical and a Hecke eigenform with Hecke polynomial $H_{y,w}(X)$ (of degree $r_W$). Then the lift $\theta y$ is
spherical at $w$ with Hecke polynomial
\[
H_{\theta y,w}(X)=\prod_{l=0}^{t'-1}\bigl(1-q_w^{\,l}\nu_wX\bigr)\cdot H_{y,w}\bigl(q_w^{\,t'}\nu_w\nu_w'^{-1}X\bigr).
\]
Hence $H_w(X_w)\theta y=0$ (the factor $l=t'-1$ vanishes at $X_w$), and $H_w(X_w)$ kills every lift; in particular
$L_j(\vartheta)\subset\ker H_w(X_w)$. For $W=U(1)$ and $y$ the constant function, $H_{y,w}(X)=1-X$.
\end{lemma}
\begin{proof}
\emph{Idea of the proof.} At a split place off the level both groups are general linear groups, the datum is the indicator of the integral
matrices, and a Hecke operator of either group, moved onto the datum, counts the sublattices of index $q^i$ that contain the columns (resp.\
are annihilated by the rows) of the matrix. The count depends only on the rank of the matrix modulo $w$, and the Hecke polynomial turns it into
a $q$-Pochhammer symbol (the $q$-binomial theorem). Comparing the two symbols gives the factor $\prod_l(1-q^l\nu_wX)$. This is Part~IV's
computation (\xlab{IV:lem:A4heckepoly}, whose proof treats one character and even ranks), redone with two characters and arbitrary ranks, for
the lift and, for later use, for the transposed lift.

\emph{Attribution.} That the unramified theta correspondence is compatible with the spherical Hecke algebras goes back to Rallis
\cite{Rallis1982}; for type~I pairs over $p$-adic fields see Howe's theorem in \cite[Ch.~5, I.11, Proposition, p.~106]{MoeglinVignerasWaldspurger1987};
at split places (type~II pairs) the correspondence is explicit by M\'inguez \cite{Minguez2008}. None of these is used below:
\TheDocument{} needs the explicit polynomial in its own normalisation, and the proof uses only the Schr\"odinger model at a split place of Part~III,
\xlab{p3:gf:lem:splitplace}, proved in Part~III.

\paragraph{Setting and notation.} Let $(V,V')$ be a pair of hermitian spaces of ranks $n$, $n'$ in the sense of Part~III, $G=U(V)$, $G'=U(V')$,
$a$, $b$ automorphic characters of $U(1)$, and $\Omega=\Omega_{a,b}$ the Weil representation of the pair (Part~III, \xlab{p3:def:weilrep}(b):
$a$ on $\det$ of $G'$, $b$ on $\det$ of $G$). Let $v=w\bar w$ be a place of $E^+$ split in $E$, with the lattices of $V$, $V'$ unimodular at $v$,
and assume that the tame parts of $a$ and $b$ are trivial at $w$ and at $\bar w$ (Part~III, \xlab{p3:def:u1char}). Let $x\in\{w,\bar w\}$. We use the
Schr\"odinger model at $v$ \emph{attached to $x$} (Part~III, \xlab{p3:gf:lem:splitplace}, applied with the place $x$ above $v$): the finite data
are spanned by $\Psi\otimes\phi^{(v)}$, $\Psi\in\cS(M_{n'\times n}(E_x))$, the vacuum at $v$ is $\Psi_0=\mathbf 1_{M_{n'\times n}(\cO_x)}$, and for
$g\in GL_n(E_x)\cong G(E^+_v)$, $h\in GL_{n'}(E_x)\cong G'(E^+_v)$ (via $g\mapsto g_x$, in frames of the unimodular lattices)
\begin{equation}\label{p6:gf:sh:eq:SP}
\Omega(g,h)(\Psi\otimes\phi^{(v)})=\chi^x_a(\det h)|\det h|_x^{-n/2}\,\chi^x_b(\det g)^{-1}|\det g|_x^{n'/2}\;\Psi(h^{-1}\,\cdot\,g)\otimes\phi^{(v)},
\end{equation}
$\chi^x_a(y)=a(y/\bar y)\upsilon(y)^{-n}$, $\chi^x_b(y)=b(y/\bar y)\upsilon(y)^{-n'}$ for $y\in E_x^\times$ (notation of \xlab{p3:gf:lem:splitplace}). These
characters are unramified: on units $y/\bar y$ is a unit of $U(1)(E^+_v)$, on which $a$, $b$ are trivial (tame parts trivial at $w,\bar w$), and
$\upsilon$ is trivial on $\widehat\cO_E^\times$ (Part~III, \xlab{p3:def:weildata}(c)(ii)). Put $q=Nw=N\bar w$, let $\varpi_x$ be a uniformiser of $E_x$ and
\[
\alpha_x=\chi^x_a(\varpi_x)\,q^{n/2}=\mathrm{Fr}_n(a,x),\qquad \beta_x=\chi^x_b(\varpi_x)\,q^{n'/2}=\mathrm{Fr}_{n'}(b,x),
\]
in the notation $\mathrm{Fr}_N$ of \cref{p6:sl:def:testvalue} (there $a^{[N]}(\varpi_x)=a(\varpi_x/\bar\varpi_x)\upsilon(\varpi_x)^{-N}$ for the idele
$\varpi_x$ with a uniformiser at $x$ and $1$ elsewhere, and $\varpi_x/\bar\varpi_x$ is the element of $U(1)(E^+_v)$ with components $\varpi_x$ at $x$ and
$\bar\varpi_x^{-1}$ at the other place, as in \xlab{p3:gf:lem:splitplace}). Since $a,b,\upsilon$ are unitary, $|\alpha_x|=q^{n/2}$ and $|\beta_x|=q^{n'/2}$. Let
$K=G(\cO_v)$, $K'=G'(\cO_v)$ (the maximal compact subgroups at $v$, $\cong GL_n(\cO_x)$, $GL_{n'}(\cO_x)$), and let $T_{w,i}$, $T'_{w,i}$ be the
Hecke operators at $w$ of Part~III, \xlab{p3:def:heckeM} (the double coset of the element with $w$-component $\operatorname{diag}(\varpi_w1_i,1)$, acting
by $F\mapsto\sum_{uK}F(\,\cdot\,u)$ on right $K$-invariant functions), $H_w(X)=\sum_i(-X)^iq^{\binom i2}T_{w,i}$ and likewise $H'_w$. Finally
$(Y;q)_d=\prod_{s=0}^{d-1}(1-q^sY)$ and $G_q(d,i)$ is the number of $i$-dimensional subspaces of $\mathbb F_q^d$.

\begin{lemma}[\NumberTag{AUT}\enspace Hecke operators on the vacuum at a split place]\label{p6:gf:sh:lem:vacuum}
Let $\phi=\phi'\otimes\Psi_0\otimes\phi^{(v)}$ be a datum which is the vacuum at $v$ \textup{(}$\phi'$ its components at the other places\textup{)}. Then
$\Omega(k,k')\phi=\phi$ for $k\in K$, $k'\in K'$. Let $X\in M_{n'\times n}(E_x)$, and if $X$ is integral let $\rho$ be the rank of its reduction
modulo $x$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(The lift, $x=w$.)} With $S_i=\sum_{Ku\subset Kd_iK}\Omega(u^{-1},1)$ and $T^\sharp_i=\sum_{uK'\subset K'd'_iK'}\Omega(1,u)$, where $d_i$, $d'_i$ are the
elements of $T_{w,i}$, $T'_{w,i}$:
\[
\Bigl(\sum_i(-Y)^iq^{\binom i2}T^\sharp_i\Bigr)\Psi_0=(\alpha_wY;q)_{n'-\rho}\,\Psi_0,\qquad
\Bigl(\sum_i(-Y)^iq^{\binom i2}S_i\Bigr)\Psi_0=(\beta_wY;q)_{n-\rho}\,\Psi_0
\]
as functions of $X$ \textup{(}both sides vanish for non-integral $X$\textup{)}.
\item \textup{(The transposed lift, $x=\bar w$.)} With $S^\sharp_i=\sum_{uK\subset Kd_iK}\Omega(u,1)$ and $T_i=\sum_{K'u\subset K'd'_iK'}\Omega(1,u^{-1})$:
\[
\Bigl(\sum_i(-Y)^iq^{\binom i2}S^\sharp_i\Bigr)\Psi_0=(\beta_{\bar w}Y;q)_{n-\rho}\,\Psi_0,\qquad
\Bigl(\sum_i(-Y)^iq^{\binom i2}T_i\Bigr)\Psi_0=(\alpha_{\bar w}Y;q)_{n'-\rho}\,\Psi_0 ,
\]
in the model attached to $\bar w$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Invariance.} For $k\in K$, $k'\in K'$ the determinants are units, so the scalar in \eqref{p6:gf:sh:eq:SP} is $1$, and
$\Psi_0(k'^{-1}Xk)=\Psi_0(X)$.

\emph{The $q$-binomial theorem.} For $d\ge0$, $\sum_{i=0}^d(-Y)^iq^{\binom i2}G_q(d,i)=(Y;q)_d$. Induction on $d$ ($d=0$: both sides $1$): an
$i$-dimensional subspace of $\mathbb F_q^{d+1}$ either lies in $\mathbb F_q^d$, or meets it in an $(i-1)$-dimensional $U$ and is then $U+\langle y\rangle$
with $y\notin\mathbb F_q^d$, which gives $(q^{d+1}-q^d)/(q^i-q^{i-1})=q^{d+1-i}$ subspaces for each $U$; so $G_q(d+1,i)=G_q(d,i)+q^{d+1-i}G_q(d,i-1)$. As
$\binom i2=\binom{i-1}2+i-1$, the coefficient of $(-Y)^i$ in $(Y;q)_d(1-q^dY)$ is $q^{\binom i2}G_q(d,i)+q^dq^{\binom{i-1}2}G_q(d,i-1)=q^{\binom i2}G_q(d+1,i)$.
(The same argument is written in Part~IV, proof of \xlab{IV:lem:A4heckepoly}, Step~4.) Since $G_q(d,i)=0$ for $i>d$, sums over $i\le n$ or $i\le n'$ may
be cut at $d$ when $d$ is smaller.

\emph{Cosets and lattices.} Let $\cO=\cO_x$, $\varpi=\varpi_x$, $D_i=\operatorname{diag}(\varpi1_i,1)$ of the appropriate size. Then $uGL(\cO)\mapsto u\cO^{d}$
is a bijection from $GL_d(\cO)D_iGL_d(\cO)/GL_d(\cO)$ onto the lattices $M$ with $\varpi\cO^d\subset M\subset\cO^d$, $\dim_{\mathbb F_q}\cO^d/M=i$, hence
onto the $(d-i)$-dimensional subspaces $M/\varpi\cO^d$ of $\mathbb F_q^d$: the map is well defined and injective ($u\cO^d=u'\cO^d$ gives $u^{-1}u'\in
GL_d(\cO)$), and given $M$, a basis of $\cO^d$ whose last $d-i$ vectors reduce to a basis of $M/\varpi\cO^d$ is the matrix $k$ of an element of $GL_d(\cO)$
with $M=kD_i\cO^d$. Applying this to $u^{-1}$, $u\mapsto u^{-1}\cO^d$ is a bijection from $GL_d(\cO)\backslash GL_d(\cO)D_i^{-1}GL_d(\cO)$ onto the same
lattices; applying it to transposes, $GL_d(\cO)u\mapsto\cO^du$ (row vectors) is a bijection from $GL_d(\cO)\backslash GL_d(\cO)D_iGL_d(\cO)$ onto the
lattices of row vectors $N$ with $\varpi\cO^d\subset N\subset\cO^d$ of codimension $i$; and $uGL_d(\cO)\mapsto u\cO^d$ is a bijection from
$GL_d(\cO)D_i^{-1}GL_d(\cO)/GL_d(\cO)$ onto the lattices $M$ with $\cO^d\subset M\subset\varpi^{-1}\cO^d$, $\dim M/\cO^d=i$, i.e.\ (via $M\mapsto\varpi M/\varpi\cO^d$) onto
the $i$-dimensional subspaces of $\mathbb F_q^d$.

\emph{(a).} Here $x=w$ and $d'_i$, $d_i$ have $w$-components $D_i$. For $u\in K'd'_iK'$, $\det u\in\varpi^i\cO^\times$, so by \eqref{p6:gf:sh:eq:SP}
$(\Omega(1,u)\Psi_0)(X)=\chi^w_a(\varpi)^iq^{in/2}\,\Psi_0(u^{-1}X)=\alpha_w^i\,\mathbf 1[\text{the columns of }X\text{ lie in }u\cO^{n'}]$. As $u\cO^{n'}\subset\cO^{n'}$ this
forces $X$ integral, and then (as $\varpi\cO^{n'}\subset u\cO^{n'}$) it says that the column space of $\bar X$, of dimension $\rho$, lies in the
$(n'-i)$-dimensional space $u\cO^{n'}/\varpi\cO^{n'}$. The subspaces of codimension $i$ of $\mathbb F_q^{n'}$ containing a given $\rho$-dimensional
$C$ correspond to the subspaces of codimension $i$ of $\mathbb F_q^{n'}/C$, and by duality to the $i$-dimensional subspaces of its dual: there are
$G_q(n'-\rho,i)$ of them. So $(T^\sharp_i\Psi_0)(X)=\alpha_w^iG_q(n'-\rho,i)\Psi_0(X)$. For $u\in Kd_iK$, $(\Omega(u^{-1},1)\Psi_0)(X)=\chi^w_b(\det u^{-1})^{-1}
|\det u^{-1}|^{n'/2}\Psi_0(Xu^{-1})=\beta_w^i\,\mathbf 1[\text{the rows of }X\text{ lie in }\cO^nu]$ (it depends on $Ku$ only), which forces $X$ integral and
says that the row space of $\bar X$ (dimension $\rho$) lies in $\cO^nu/\varpi\cO^n$; so $(S_i\Psi_0)(X)=\beta_w^iG_q(n-\rho,i)\Psi_0(X)$. The $q$-binomial
theorem gives (a).

\emph{(b).} Here $x=\bar w$. Under $G(E^+_v)\cong GL_n(E_w)\cong GL_n(E_{\bar w})$, an element $g$ has components with $g_{\bar w}={}^{\mathsf t}\bar g_w^{-1}$ up to
conjugation by the (unimodular) Gram matrix of the frame; so the element of $T_{w,i}$ has $\bar w$-component in $GL_n(\cO)D_i^{-1}GL_n(\cO)$ for the
uniformiser $\varpi=\bar\varpi_w$ of $E_{\bar w}$, and $Kd_iK$ corresponds to $GL_n(\cO)D_i^{-1}GL_n(\cO)$, likewise for $G'$. For $u$ with
$u_{\bar w}\in GL_n(\cO)D_i^{-1}GL_n(\cO)$, $\det u_{\bar w}\in\varpi^{-i}\cO^\times$, so $(\Omega(u,1)\Psi_0)(X)=\chi^{\bar w}_b(\varpi)^{i}q^{in'/2}\Psi_0(Xu_{\bar w})=
\beta_{\bar w}^i\,\mathbf 1[XM\subset\cO^{n'}]$ with $M=u_{\bar w}\cO^n$, $\cO^n\subset M\subset\varpi^{-1}\cO^n$. Since $\cO^n\subset M$ this forces $X$ integral, and then it says
that $\bar X$ vanishes on the $i$-dimensional space $\varpi M/\varpi\cO^n$; the number of such $M$ is the number of $i$-dimensional subspaces of
$\ker\bar X$, i.e.\ $G_q(n-\rho,i)$. For $Ku$ with $u_{\bar w}\in GL_{n'}(\cO)D_i^{-1}GL_{n'}(\cO)$, $(\Omega(1,u^{-1})\Psi_0)(X)=\chi^{\bar w}_a(\varpi)^{i}q^{in/2}
\Psi_0(u_{\bar w}X)=\alpha_{\bar w}^i\,\mathbf 1[NX\subset\cO^n]$ (rows) with $N=\cO^{n'}u_{\bar w}$, $\cO^{n'}\subset N\subset\varpi^{-1}\cO^{n'}$; this forces $X$
integral and says that the $i$-dimensional space $\varpi N/\varpi\cO^{n'}$ of row vectors annihilates the column space of $\bar X$; there are
$G_q(n'-\rho,i)$ such $N$. The $q$-binomial theorem gives (b).
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace Hecke transfer at a split place]\label{p6:gf:sh:prop:transfer}
In the setting above let $\phi$ be a datum which is the vacuum at $v$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(The lift.)} For every $F$ for which Part~III's lift $\theta_\phi F(h)=\int_{[G]}F(g)\theta_\phi(g,h)\,dg$ is defined
\textup{(}\xlab{p3:def:thetalift}\textup{)} and which is right $K$-invariant, $\theta_\phi F$ is right $K'$-invariant, and
\[
H'_w(Y)\,\theta_\phi F=\theta_{\phi_Y}F,\qquad \theta_\phi\bigl(H_w(Y)F\bigr)=\theta_{\phi^Y}F\qquad(Y\in\C),
\]
where $\phi_Y$, $\phi^Y$ are $\phi$ with $\Psi_0$ replaced by $(\alpha_wY;q)_{n'-\rho}\Psi_0$, resp.\ $(\beta_wY;q)_{n-\rho}\Psi_0$ \textup{(}functions of $X$ through
$\rho=\rho(X)$\textup{)}. In particular, if $n'=n+k$ with $k\ge0$,
\[
H'_w(Y)\,\theta_\phi F=(\alpha_wY;q)_k\;\theta_\phi\bigl(H_w(q^k\alpha_w\beta_w^{-1}Y)F\bigr).
\]
\item \textup{(The transposed lift.)} For every right $K'$-invariant $F'$ for which $$\theta^{\mathsf t}_\phi F'(g)=\int_{[G']}F'(h)\theta_\phi(g,h)\,dh$$
is defined, $\theta^{\mathsf t}_\phi F'$ is right $K$-invariant, and if $n'=n+k$ with $k\ge0$,
\[
\theta^{\mathsf t}_\phi\bigl(H'_w(Y)F'\bigr)=(\alpha_{\bar w}Y;q)_k\;H_w\bigl(q^k\alpha_{\bar w}\beta_{\bar w}^{-1}Y\bigr)\,\theta^{\mathsf t}_\phi F' .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Moving the operators onto the datum.} By Part~III, \xlab{p3:lem:weilformulas}(W1), $\theta_\phi(gg_1,hh_1)=\theta_{\Omega(g_1,h_1)\phi}(g,h)$, and
$\phi\mapsto\theta_\phi$ is linear. (a) For $u\in G'(E^+_v)$, $\theta_\phi F(hu)=\theta_{\Omega(1,u)\phi}F(h)$; with $\Omega(1,K')\phi=\phi$
(\cref{p6:gf:sh:lem:vacuum}) this gives the right $K'$-invariance (as in \xlab{p3:lem:liftconv}) and $T'_{w,i}\theta_\phi F=\theta_{T^\sharp_i\phi}F$, $T^\sharp_i$
being well defined on $\phi$ because $\phi$ is $\Omega(1,K')$-fixed. On the source side, since $F$ is right $K$-invariant,
$T_{w,i}F(g)=\sum_{uK}F(gu)=\sum_{Ku}\int_KF(gku)\,dk$ ($dk$ the Haar probability measure; for a bi-invariant Haar measure $\mu$ on the unimodular group $G(E^+_v)$, both sides equal $\mu(K)^{-1}\int_{Kd_iK}F(gy)\,d\mu(y)$, cutting $Kd_iK$ into left cosets $uK$, resp.\ right cosets $Ku$), and substituting $g\mapsto g(ku)^{-1}$ in the integral over $[G]$ (the quotient
measure is right invariant), $\theta_\phi(T_{w,i}F)=\sum_{Ku}\int_K\theta_{\Omega(u^{-1}k^{-1},1)\phi}F\,dk=\theta_{S_i\phi}F$, as
$\Omega(k^{-1},1)\phi=\phi$. (Absolute convergence, needed to exchange the finite sums and the integral, is \xlab{p3:lem:liftconv}.) Summing with the
coefficients $(-Y)^iq^{\binom i2}$ and using \cref{p6:gf:sh:lem:vacuum}(a) (the operators act on the component at $v$ only) gives the two identities.
If $n'=n+k$, then $n'-\rho=k+(n-\rho)$ and $(\alpha_wY;q)_{n'-\rho}=(\alpha_wY;q)_k\,(q^k\alpha_wY;q)_{n-\rho}$; the second factor is
$(\beta_wZ;q)_{n-\rho}$ with $Z=q^k\alpha_w\beta_w^{-1}Y$. Hence $\phi_Y=(\alpha_wY;q)_k\,\phi^{Z}$ and $H'_w(Y)\theta_\phi F=(\alpha_wY;q)_k\,\theta_\phi(H_w(Z)F)$.

(b) In the same way, now with the model attached to $\bar w$: $\theta^{\mathsf t}_\phi F'(gu)=\theta^{\mathsf t}_{\Omega(u,1)\phi}F'(g)$, so $\theta^{\mathsf t}_\phi F'$ is right
$K$-invariant and $H_w(Z)\theta^{\mathsf t}_\phi F'=\theta^{\mathsf t}_{\phi'}F'$ with $\Psi_0$ replaced by $(\beta_{\bar w}Z;q)_{n-\rho}\Psi_0$; and
$T'_{w,i}F'(h)=\sum_{K'u}\int_{K'}F'(hku)\,dk$ gives $\theta^{\mathsf t}_\phi(T'_{w,i}F')=\theta^{\mathsf t}_{T_i\phi}F'$, so
$\theta^{\mathsf t}_\phi(H'_w(Y)F')=\theta^{\mathsf t}_{\phi''}F'$ with $\Psi_0$ replaced by $(\alpha_{\bar w}Y;q)_{n'-\rho}\Psi_0$ (\cref{p6:gf:sh:lem:vacuum}(b)). As in (a),
$(\alpha_{\bar w}Y;q)_{n'-\rho}=(\alpha_{\bar w}Y;q)_k(\beta_{\bar w}Z;q)_{n-\rho}$ for $Z=q^k\alpha_{\bar w}\beta_{\bar w}^{-1}Y$.
\end{proof}

\emph{Proof of \cref{p6:sl:lem:killed}.}
Apply \cref{p6:gf:sh:prop:transfer}(a) to the pair $(V,V')=(W,\cV)$, $n=r_W$, $n'=n_{\cV}$ (the rank $n$ of the statement), $k=t'$, with
$a=\chi_W$ (on $\det$ of the target) and $b=\chi_V$ (on $\det$ of the source), as in \cref{p6:def:singlelift}(a) and \cref{p6:def:falselifts}; the lifts of
the statement are Part~III's lifts for these data, read as algebraic forms by $\flat$ (Part~III, \xlab{p3:lem:defalg}), which commutes with right
translations by $G_f$ and so with the Hecke operators. The hypotheses hold: $w,\bar w$ are off the chosen places and $Q$, where all tame parts of
$\chi_W$ and $\chi_V$ are supported (\cref{p6:def:singlelift}(a); for $U(1)\to U(2z)$, $\chi_W=1$ and $\chi_V=\nu\vartheta\upsilon_1^z$, with tame parts on the
chosen places and $Q$), the lattices are unimodular there, and the datum is the vacuum at $v$ (\cref{p6:def:singlelift}(c)). The constants are
\[
\alpha_w=\mathrm{Fr}_{r_W}(\chi_W,w)=\nu_w,\qquad \beta_w=\mathrm{Fr}_{n}(\chi_V,w)=\nu'_w
\]
(\cref{p6:sl:def:testvalue}). A form $y$ on $W$ spherical at $w$ with $H_w(Y)y=H_{y,w}(Y)\,y$ for all $Y$ is right $K$-invariant, so
\[
H_w(X)\,\theta y=\prod_{l=0}^{t'-1}\bigl(1-q_w^{\,l}\nu_wX\bigr)\cdot\theta\bigl(H_w(q_w^{\,t'}\nu_w\nu_w'^{-1}X)\,y\bigr)
=\prod_{l=0}^{t'-1}\bigl(1-q_w^{\,l}\nu_wX\bigr)\,H_{y,w}\bigl(q_w^{\,t'}\nu_w\nu_w'^{-1}X\bigr)\cdot\theta y ,
\]
and $\theta y$ is spherical at $w$. This is the asserted Hecke polynomial (if $\theta y=0$ there is nothing to prove). The first identity holds for
every $y$ spherical at $w$, eigenform or not; at $X=X_w=(\nu_wq_w^{t'-1})^{-1}$ the factor $l=t'-1$ is $1-q_w^{t'-1}\nu_wX_w=0$ (here $t'\ge1$ as $n>r_W$), so
$H_w(X_w)\theta y=0$ for every such $y$. Every form of level $K(\pi_M)$ on $W_j$ is spherical at $w$ (its level is $K_0$ at $v$), so
$L_j(\vartheta)\subset\ker H_w(X_w)$. For $W=U(1)$ and $y$ the constant function, $T_{w,0}=1$ and $T_{w,1}y=y(\,\cdot\,\varpi_w)=y$ (the double coset of
$\varpi_w$ in $GL_1(E_w)$ is one coset), so $H_{y,w}(X)=1-X$.
\emph{Uses:} Part~III, \xlab{p3:gf:lem:splitplace} (proved in Part~III: identification of the splitting at split places with the characters
$\chi_a$, $\chi_b$), through \eqref{p6:gf:sh:eq:SP}; and \xlab{p3:lem:weilformulas}(W1), \xlab{p3:lem:liftconv}.

 \end{proof}

Put $\langle\varphi,\psi\rangle_\sigma=\sigma^{-1}[\varphi,\psi]_\sigma$; it is sesquilinear in the sense
$\langle a\varphi,\psi\rangle_\sigma=\sigma^{-1}(\overline{\sigma a})\langle\varphi,\psi\rangle_\sigma$, and $\langle\cdot,\cdot\rangle_1$ is the
inner product.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace adjoints at every $\sigma$]\label{p6:sl:lem:adjoint}
Let $\sigma\in\Aut\C$. \textup{(a)} For split $w$ off the level and $X\in\C$,
$\langle H_w(X)\varphi,\psi\rangle_\sigma=\langle\varphi,H_{\bar w}(X^\sigma)\psi\rangle_\sigma$ with $X^\sigma=\sigma^{-1}(\overline{\sigma X})$;
and $H_w(X)$, $H_{\bar w}(Y)$ commute. \textup{(b)} A central idempotent $e$ of $\C[\GG]$ acts self-adjointly for every
$\langle\cdot,\cdot\rangle_\sigma$.
\end{lemma}
\begin{proof}
(a) The pairing $\langle\cdot,\cdot\rangle_\sigma$ is invariant under right translation by $G_f$ (it is the class-sum pairing of
the $\sigma$-conjugate forms). For an invariant pairing the adjoint of
the double coset operator $[K\,d\,K]$ is $[K\,d^{-1}K]$, and at a split place $d^{-1}=\operatorname{diag}(\varpi_w^{-1}1_i,1)$
corresponds, under $U(\cV)(E^+_w)\cong GL_n(E_w)$, $g\mapsto g_w$, $g_{\bar w}={}^t\!\bar g_w^{-1}$, to the operator $T_{\bar w,i}$
(the central character is trivial on these forms off the level). The scalar coefficients $(-X)^iq_w^{\binom i2}$ move to the other
side as $\sigma^{-1}(\overline{\sigma(\cdot)})$. Hecke operators at distinct split places, and at $w,\bar w$, commute (the
spherical Hecke algebra of $GL_n(E_w)$ is commutative, Part~III, \xlab{p3:gf:fl:spherical}).
(b) $e$ is a sum of idempotents
$e_\chi=\frac{\chi(1)}{|\GG|}\sum_g\overline{\chi(g)}g$ for irreducible characters $\chi$, and $\GG$ acts unitarily for every
$\langle\cdot,\cdot\rangle_\sigma$ (it acts by right translations by integral elements, which preserve the class sum). The $\sigma$-adjoint of $\sum c_gg$ is $\sum\sigma^{-1}(\overline{\sigma c_g})\,g^{-1}$. For
$c_g=\frac{\chi(1)}{|\GG|}\overline{\chi(g)}$: $\overline{\sigma(\overline{\chi(g)})}=\overline{(\sigma\chi)(g^{-1})}=(\sigma\chi)(g)$, so the coefficient of
$g^{-1}$ is $\frac{\chi(1)}{|\GG|}\chi(g)=c_{g^{-1}}$. Hence $e_\chi$ is $\sigma$-self-adjoint, and so is $e$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace projection to lifts does not increase conjugate norms]\label{p6:sl:prop:projection}
Let $e$ be a central idempotent, $w$ split off the level, $H=H_w(X_w)$, and $\mathcal N\subset\operatorname{im}e\cap\ker H$ a subspace.
Let $y$ be orthogonal to $\operatorname{im}e\cap\ker H\cap\mathcal N^\perp$. Then $\|\pr_{\mathcal N}y\|_\sigma\le\|y\|_\sigma$ for every
$\sigma\in\Aut\C$. In particular this holds for $\mathcal N=\Lth$, $e=e_0$, and every $(e_0,\Lth^\perp)$-tested $y$.
\end{proposition}
\begin{proof}
\emph{Step 1: $y\in\mathcal N+\ker e+\operatorname{im}H$.} It suffices that $(\mathcal N+\ker e+\operatorname{im}H)^\perp\subset
\operatorname{im}e\cap\ker H\cap\mathcal N^\perp$, since $y$ is orthogonal to the latter. Let $v$ be in the former. Then $v\perp\mathcal N$;
$v\perp\ker e$ gives $v\in\operatorname{im}e$ ($e$ is self-adjoint, \cref{p6:sl:lem:adjoint}(b) with $\sigma=1$); $v\perp\operatorname{im}H$
gives $H^*v=0$. By \cref{p6:sl:lem:adjoint}(a) at $\sigma=1$, $H^*=H_{\bar w}(\bar X_w)$ commutes with $H$, so
$\langle Hv,Hv\rangle=\langle v,H^*Hv\rangle=\langle v,HH^*v\rangle=0$ and $v\in\ker H$.

\emph{Step 2.} Write $y=z+p+Hv$ with $z\in\mathcal N$, $ep=0$. For $n'\in\mathcal N$: $\langle p,n'\rangle=\langle p,en'\rangle=\langle ep,n'\rangle=0$,
and $\langle Hv,n'\rangle=\langle v,H^*n'\rangle=0$ since $H^*n'=0$ (as $\|H^*n'\|^2=\langle n',HH^*n'\rangle=\langle n',H^*Hn'\rangle=0$). Hence
$\pr_{\mathcal N}y=z$.

\emph{Step 3.} Fix $\sigma$ and let $H'=H_{\bar w}(X_w^\sigma)$, the $\sigma$-adjoint of $H$. For $z\in\mathcal N$:
$\langle H'z,H'z\rangle_\sigma=\langle z,HH'z\rangle_\sigma=\langle z,H'Hz\rangle_\sigma=0$, so $H'z=0$ (positivity, \cref{p6:sl:lem:CS}). Hence
$\langle Hv,z\rangle_\sigma=\langle v,H'z\rangle_\sigma=0$ and $\langle p,z\rangle_\sigma=\langle p,ez\rangle_\sigma=\langle ep,z\rangle_\sigma=0$. So $z$ and
$y-z$ are $[\cdot,\cdot]_\sigma$-orthogonal and $\|y\|_\sigma^2=\|z\|_\sigma^2+\|y-z\|_\sigma^2\ge\|z\|_\sigma^2$.

The last assertion: $\Lth\subset\operatorname{im}e_0\cap\ker H_w(X_w)$ by \cref{p6:sl:lem:lifts,p6:sl:lem:killed}, and a tested form is
by definition orthogonal to $\operatorname{im}e_0\cap\ker H_w(X_w)\cap\Lth^\perp$.
\end{proof}

\subsection{The height bound for one lift}\label{p6:sl:ss:height}
We use \cref{p6:thm:comparison} in the following form, proved in \cref{p6:sl:ss:proofcomparison}. The tables $\cTab_j$ carry an
inner product $\langle\zeta,\zeta'\rangle=\sum_a\zeta_a^*G^\circ\zeta'_a$ with $G^\circ$ rational positive definite, and conjugate norms
$\|\zeta\|_\sigma$ as for forms. Let $\hk\in\N$ be the hook number of the weight of the forms on $V^\circ$
(\cref{p6:sl:ss:construction}), and
\[
A_\Dat=f\,m\,b\log^2b .
\]
\begin{itemize}
\item[(iv$'$)] (iv) as in \cref{p6:thm:comparison}; in addition there is a finite set $\mathcal I$ with $\hk^2\cdot\#\mathcal I\le e^{A_\Dat}$ and, for every prime $\ell$, tables
$f_a$ ($a\in\mathcal I$) with $\sum_a\langle f_a,\zeta\rangle f_a=\hk^2\zeta$ for all $\zeta$ and each $\bar f_a$ integral at every embedding above
$\ell$ (\cref{p6:sl:lem:frame});
\item[(v$'$)] at $\vartheta=1$: $\|\gl_1\zeta\|_\sigma^2\le e^{2A_\Dat}\|\zeta\|_\sigma^2$ for all $\zeta$ and $\sigma\in\Aut\C$.
\end{itemize}
This replaces (v) of the opening by the readable edition's bound and takes $k_0=N_{GL}\hk^2$ (\cref{p6:sl:rem:RandC}); the opening's (v) also holds with this
$k_0$, since $N_{GL}\hk^2e^{2A_\Dat}\le e^{4A_\Dat}\le e^{2r\Bnull}$ ($4fmb\log^2b\le2rfxb\log^3b/(mk)$ as $2m^2k\le8xr\le rx\log b$).

\begin{lemma}[\NumberTag{ALG}\enspace the comparison operator]\label{p6:sl:lem:operator}
Let $U_\vartheta=N_{GL}\hk^2\gl_\vartheta\gl_\vartheta^*$, an endomorphism of $\cF_\vartheta$, and $U_\vartheta^L=\pr_{\Lth}U_\vartheta|_{\Lth}$. Then:
\begin{enumerate}[label=(\alph*)]
\item $U_\vartheta\varphi=N_{GL}\sum_a\langle\gl_\vartheta f_a,\varphi\rangle\,\gl_\vartheta f_a$;
\item if $\ell\nmid\Nm Q(\vartheta)$, $U_\vartheta$ maps forms integral at $\iota$ (above $\ell$) to forms integral at $\iota$;
\item $U_\vartheta$ maps $\Lth$ into the $(e_0,\Lth^\perp)$-tested forms;
\item $Z_j(\vartheta)\det U^L_\vartheta=(N_{GL}\hk^2)^{D}|\gamma_\vartheta|^{2D}\det(AA^*)$, and $\det U^L_\vartheta\neq0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\hk^2\gl^*\varphi=\sum_a\langle f_a,\gl^*\varphi\rangle f_a=\sum_a\langle\gl f_a,\varphi\rangle f_a$; apply $N_{GL}\gl$.
(b) Use (a) with the frame $f_a=f_a^{(\ell)}$ of (iv$'$) for this $\ell$. Each $\gl_\vartheta f_a$ is integral at every embedding above $\ell$ by (iv), in particular at $\bar\iota$; so
$N_{GL}\langle\gl f_a,\varphi\rangle\in\cO_\iota$ by \cref{p6:sl:lem:pairing}, and $\gl f_a$ is integral at $\iota$.
(c) For $z=u_\vartheta x$: $\gl^*z=(u^*\gl)^*x=\bar\gamma_\vartheta A^*x$, so $U_\vartheta z=N_{GL}\hk^2\bar\gamma_\vartheta\,\gl_\vartheta A^*x$, tested by (iii).
(d) \Cref{p6:lem:compression} with $k_0=N_{GL}\hk^2$, and $\dim\Lth=D$ (\cref{p6:sl:lem:lifts}). $Z_j>0$, $\gamma_\vartheta\neq0$ and
$AA^*$ is positive definite since $A$ is surjective; so $\det U^L_\vartheta\neq0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace archimedean bound]\label{p6:sl:lem:arch}
Every eigenvalue $\alpha$ of $U_1^L$ satisfies $|\sigma\alpha|\le e^{4A_\Dat}$ for all $\sigma\in\Aut\C$. Hence
$|\sigma\det U^L_1|\le e^{4DA_\Dat}$.
\end{lemma}
\begin{proof}
Let $z\in L_1$, $z\neq0$, $N_{GL}\hk^2\pr_{L_1}\gl_1\gl_1^*z=\alpha z$, and $\zeta=\gl_1^*z$. If $\zeta=0$ then $\alpha=0$. Otherwise let $\zeta'$ be
the table with $\sigma'\zeta'=\sigma\zeta$ coordinatewise ($\zeta'=\sigma'^{-1}\sigma\zeta$). Then, by \cref{p6:sl:lem:CS} for tables,
$\sigma\langle\zeta',\zeta\rangle=\sum_a(\sigma'\zeta'_a)^*G^\circ\sigma\zeta_a=\|\zeta\|_\sigma^2>0$. Now
\[
\alpha\langle\zeta',\zeta\rangle=\alpha\langle\gl_1\zeta',z\rangle=\langle\gl_1\zeta',\alpha z\rangle=N_{GL}\hk^2\langle\gl_1\zeta',\pr_{L_1}\gl_1\zeta\rangle .
\]
The form $\gl_1\zeta=\bar\gamma_1\gl_1A^*x$ ($z=u_1x$) is tested by (iii), so $\|\pr_{L_1}\gl_1\zeta\|_\sigma\le\|\gl_1\zeta\|_\sigma$ by
\cref{p6:sl:prop:projection}. Applying $\sigma$ and \cref{p6:sl:lem:CS},
\[
|\sigma\alpha|\,\|\zeta\|_\sigma^2\le N_{GL}\hk^2\|\gl_1\zeta'\|_{\sigma'}\|\gl_1\zeta\|_\sigma\le N_{GL}\hk^2e^{2A_\Dat}\|\zeta'\|_{\sigma'}\|\zeta\|_\sigma=N_{GL}\hk^2e^{2A_\Dat}\|\zeta\|_\sigma^2,
\]
by (v$'$) at $\sigma'$ and at $\sigma$, and $\|\zeta'\|_{\sigma'}=\|\zeta\|_\sigma$. Since $\hk^2\le e^{A_\Dat}$ and $N_{GL}\le e^{A_\Dat}$, $|\sigma\alpha|\le e^{4A_\Dat}$.
\Cref{p6:sl:lem:eigen} gives the determinant bound.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace $\iota$-adic bound from (T2a)]\label{p6:sl:lem:padic}
Let $\vartheta$ be a twist, $\iota$ above $\ell\nmid\Nm Q(\vartheta)$, $\beta\ge0$, and suppose some $\Lambda\in\End(\Lth)$ with
$|\det\Lambda|_\iota\ge\exp(-Dr\beta)$ makes $\Lambda(\pr_{\Lth}y)$ integral at $\iota$ for every $y$ integral at $\iota$ and
$(e_0,\Lth^\perp)$-tested. Then $|\det U^L_\vartheta|_\iota\le\exp(Dr\beta)$.
\end{lemma}
\begin{proof}
Let $T=\Lambda U^L_\vartheta$, $z\neq0$ an eigenvector, $Tz=\alpha z$. By \cref{p6:sl:lem:primitive} choose $a$ with $az$ integral at $\iota$
and primitive. The form $y=U_\vartheta(az)$ is integral at $\iota$ (\cref{p6:sl:lem:operator}(b)) and tested (\cref{p6:sl:lem:operator}(c)),
so $\Lambda\pr_{\Lth}y=T(az)=\alpha az$ is integral at $\iota$, whence $|\alpha|_\iota\le1$. By \cref{p6:sl:lem:eigen} (with $f=\iota$),
$|\det\Lambda|_\iota|\det U^L_\vartheta|_\iota=|\det T|_\iota\le1$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace scales]\label{p6:sl:lem:scales}
The scale parameters satisfy the following inequality:
\[
4A_\Dat+r\Bnull+10mx_1+6k\Bnull\le k\Bnull\log b.
\]
\end{lemma}
\begin{proof}
$k\Bnull=fa\log^3b/m=fxb\log^3b/m$. By Part~II (\xlab{def:data}, (R1), (R2)), $\sqrt x\le m\le2\sqrt x$, $x^5\le r$, so $m\le r/2$ and $r\le 2k$;
$x_1\le b$, $f\ge1$, and $\log b\ge10$ (indeed $\log\log b\ge10^{16}$). Then $4A_\Dat=4fmb\log^2b\le k\Bnull$ as $4m^2\le16x\le x\log b$;
$r\Bnull\le2k\Bnull$; $10mx_1\le10mb\le k\Bnull$ as $10m^2\le40x\le x\log^3b$. The sum is at most $10k\Bnull\le k\Bnull\log b$.
\end{proof}

\begin{proof}[Proof of \cref{p6:thm:singlelift} \textup{(}given \cref{p6:thm:comparison,p6:thm:heckeheight}\textup{)}]
Let $(\xi_\iota)$ be regular, $\vartheta_\iota=\xi_\iota^j$ (a twist with $Q(\vartheta_\iota)=Q(\xi_\iota)$, as $\xi_\iota$ is an $m$-fold twist),
and $\beta_\ell=\beta_{j,\ell}$ from (T2). Put $\Delta(\vartheta)=\det U^L_\vartheta$. By \cref{p6:sl:lem:operator}(d) at $\vartheta_\iota$ and at $1$,
and (ii),
\[
\frac{Z_j(1)}{Z_j(\vartheta_\iota)}=\frac{\Delta(\vartheta_\iota)}{\Delta(1)}\cdot\Bigl|\frac{\gamma_1}{\gamma_{\vartheta_\iota}}\Bigr|^{2D}
=\frac{\Delta(\vartheta_\iota)}{\Delta(1)}\cdot\Bigl(\frac{\Gamma_j(\vartheta_\iota)}{\Gamma_j(1)}\Bigr)^{-D}.
\]
\emph{First factor.} In Part~II's definition of height take $H=\Delta(1)$, $\alpha=4DA_\Dat$ (\cref{p6:sl:lem:arch}) and
$h_\ell\log\ell=Dr\beta_\ell$: indeed $|H\cdot\Delta(\vartheta_\iota)/\Delta(1)|_\iota=|\Delta(\vartheta_\iota)|_\iota\le e^{Dr\beta_\ell}$ by
\cref{p6:sl:lem:padic}, whose hypotheses are (T1) ($\ell\nmid\Nm Q(\vartheta_\iota)$) and (T2a). Since
$\sum_{\ell\in P}\beta_\ell\le\Bnull$ for finite $P$, $\Ht(\Delta(\vartheta_\iota)/\Delta(1))_\iota\le D(4A_\Dat+r\Bnull)$.
\emph{Second factor.} By \cref{p6:thm:heckeheight} and the calculus of heights (Part~II, \xlab{lem:heightcalc}(a)),
$\Ht\bigl((\Gamma_j(\vartheta_\iota)/\Gamma_j(1))^{-D}\bigr)_\iota\le D(10mx_1+k(6\Bnull-\UU))$.
\emph{Product.} By the same lemma (a) and \cref{p6:sl:lem:scales},
\[
\Ht\bigl(Z_j(1)/Z_j(\vartheta_\iota)\bigr)_\iota\le D\bigl(4A_\Dat+r\Bnull+10mx_1+6k\Bnull-k\UU\bigr)\le Dk(\Bnull\log b-\UU).
\]
Finally $Dk(\Bnull\log b-\UU)=D(F/m-k\UU)$ since $mk\Bnull\log b=F$.
\end{proof}

\begin{remark}[where $Dk(\Bnull\log b-\UU)$ comes from]\label{p6:sl:rem:budget}
The term $-Dk\UU$ and the term $6Dk\Bnull$ come only from \cref{p6:thm:heckeheight}: $k$ directions, each carrying one main
pair, whose Hecke value has size $\sum_\tau\sinf$ (Rallis's formula for $U(1)$) and valuation at most $\sum_\tau\sfin$
(sharpness and (T2b)). Everything produced in this section --- the conjugate sizes of $\det U_1^L$ ($4DA_\Dat$, including the stabiliser factor $N_{GL}^D$), the denominators
of $\det U^L_{\xi^j_\iota}$ ($Dr\Bnull$, from (T2a)), and the non-main Hecke factors ($10Dmx_1$, from (T3) inside
\cref{p6:thm:heckeheight}) --- is absorbed into $Dk\Bnull\log b$ by \cref{p6:sl:lem:scales}. The main amount itself is never
estimated here.
\end{remark}

\subsection{False lifts have no theta periods (TC3.2)}\label{p6:sl:ss:C32}
We state the theorem in the precise form used. Let $\vartheta$ be a twist. A \emph{false lift at $w$} is a form
$\Xi\in\cF_\vartheta$ with $\Xi\in\operatorname{im}e_0$, $\Xi\perp\Lth$ and $H_w(X_w)\Xi=0$ (\cref{p6:def:falselifts} with
$\mathcal N=\Lth^\perp$). For a linear form $\lambda$ on the Weyl module let $\Xi_\lambda(h)=\overline{\lambda(\Xi(h))}$, an
automorphic function on $U(\cV_j)(\bbA)$ (extended to the archimedean component by the weight).

\begin{theorem}[\NumberTag{AUT}\enspace precise form of \cref{p6:thm:falselifts}]\label{p6:sl:thm:falselifts}
Let $\Xi$ be a false lift at one split place $w$ off the level of $\vartheta$. Then:
\begin{enumerate}[label=(\alph*)]
\item \textup{(descent)} the theta descent of $\Xi$ to $W_j$ vanishes: $u_\vartheta^\dagger\Xi=0$, where $u_\vartheta^\dagger$ is the descent to all
forms of the type of $\cG$ on $W_j$ of level $K(\pi_M)$ \textup{(}not only the good ones\textup{)};
\item \textup{(all data)} for every $\lambda$, the theta lift of $\Xi_\lambda$ to $U(W_j)$ vanishes for every datum \textup{(}Part~III,
\xlab{p3:def:thetakernel}: a polynomial Fock vector at the real places\textup{)} that is the
lattice indicator at all finite places outside the level places and their conjugates;
\item \textup{(tower)} for every $N\ge0$ with $2r+2N+3<n$, the same holds for the lift to $U(W_j\oplus\mathbb H^N)$ \textup{(}$\mathbb H$ a
hyperbolic plane\textup{)}, with the character $\chi_{W'}=\chi_W\upsilon_1^{N}$ \textup{(}$W'$ has $r_-+N$ negative signs\textup{)} on the
determinant of $U(\cV_j)$ and the same $\chi_V$ on the determinant of $U(W')$ \textup{(}\cref{p6:def:singlelift}(a)\textup{)};
\item \textup{(periods)} the theta kernel pairings of the table $\gl_\vartheta^*\Xi$ vanish:
$\theta^\circ\bigl((\gl_\vartheta^*\Xi)_i\bigr)(g)=0$ for every choice $i$ and every $g$ \textup{(}notation of
\cref{p6:sl:ss:construction}\textup{)}.
\end{enumerate}
Consequently, for every good $y$, $\gl_\vartheta\Theta^\circ y$ is orthogonal to all false lifts, i.e.\ $(e_0,\Lth^\perp)$-tested; and
$\gl_\vartheta A^*y$ is tested for every $y\in\cG$ (\cref{p6:thm:comparison}(iii)).
\end{theorem}

\begin{proof}
(a) The descent $u_\vartheta^\dagger$ (the adjoint of the lift on all forms of the type) is $\GG$-equivariant: $\rho(s)$ is unitary on forms on
$\cV_j$ ($|c(s)|=1$, and right translation preserves the weighted product), $y\mapsto s\cdot y$ is unitary on forms on $W_j$, and
$u_\vartheta(s\cdot y)=\rho(s)u_\vartheta(y)$ (\cref{p6:lem:singleequiv}); hence
$\langle y,u_\vartheta^\dagger\rho(s)\Xi\rangle=\langle u_\vartheta(s^{-1}\cdot y),\Xi\rangle=\langle s^{-1}\cdot y,u_\vartheta^\dagger\Xi\rangle=\langle y,s\cdot u_\vartheta^\dagger\Xi\rangle$
for all $y$, i.e.\ $u_\vartheta^\dagger\rho(s)=s\cdot u_\vartheta^\dagger$, and so $u_\vartheta^\dagger\Xi=u_\vartheta^\dagger(e_0\Xi)=e_0u_\vartheta^\dagger\Xi$ is good ($e_0$
acting by $\rho$ on $\cV_j$ and by right translation on $W_j$).
 For good $F$, $\langle F,u_\vartheta^\dagger\Xi\rangle=\langle u_\vartheta
F,\Xi\rangle=0$ since $\Xi\perp\Lth$. Taking $F=u_\vartheta^\dagger\Xi$ gives $u_\vartheta^\dagger\Xi=0$.

(b) \emph{From one datum to all data.} The vanishing in (a) is for the particular datum of the lift (the indicator of
``$x\equiv$ inclusion'' at the level places times the harmonic polynomials at infinity). Two inputs extend it.
At infinity, the harmonic highest-weight vectors generate the archimedean component under $U(W_j)(\R)\times U(\cV_j)(\R)$
(more precisely, each isotypic piece of the archimedean Fock space under $U(W_j)(\R)\times U(\cV_j)(\R)$ is irreducible, so any non-zero vector of it, in particular a joint harmonic highest-weight vector, is cyclic in it: Kashiwara--Vergne \cite[(III.2.1), p.~34, and Thm.~III.(7.2), p.~45]{KashiwaraVergne1978}, which applies because $\cV_j$ is definite at every real place, so that $U(\cV_j)(\R)$ is compact; their model and splitting differ from ours by a unitary intertwiner and characters of the determinants, which do not affect cyclicity; this is not used in the proof below, which follows the edge clause (E3)). At the chosen places, the element $e_0$ forces $\Xi$ to be killed by the
\emph{hyperplane sums} $\sum_{h}\psi_w(\det h)^{-1}\rho(h)$ over the $h=1+uv^{\mathsf T}\in GL_r(\mathbb F_w)$ for a fixed non-zero $v$ ($u$
varying), $\psi=\psi^{\chi_V}$ (an identity in $\C[\GG]$: these sums annihilate the image of $e_0$ because the labels of a good family are allowed, i.e.\ have no root that is a $q_2$-th root of unity, while $\psi_w^{q_2}=1$; \cref{p6:gf:b:lem:inputs}(G)).
Since $\rho(h)=\psi_w(\det h)\,R(k'_h)$ (\cref{p6:def:singlelift}), this sum is the sum $\sum_hR(k'_h)$ of pure right translations, which is
the form in which the local computation uses it; and at $Q(\vartheta)$ the
tame part $\psi_w$ of the twist is non-trivial. A local computation then shows that every datum supported on the level places is a
combination of translates of the lift's datum and of data whose pairing with $\Xi_\lambda$ vanishes.
\emph{Reading of the lifts in (b), (c).} As in step (c2), the lift of $\Xi_\lambda$ to $U(W')$ ($W'=W_j\oplus\mathbb H^N$, $N\ge0$) by a datum $\phi$ is Part~III's
\emph{transposed} lift for the pair $(W',\cV_j)$, $\theta^{\mathsf t}_\phi\Xi_\lambda(g)=\int_{[U(\cV_j)]}\Xi_\lambda(h)\,\theta_\phi(g,h)\,dh$, with data on $\Hom(W',\cV_j)$,
i.e.\ $n\times\rk W'$ matrices on which $U(\cV_j)$ acts on the left and $U(W')$ on the right (\xlab{p3:gf:lem:splitplace}); for $N=0$ the Weil representation is
that of the single lift, $\Omega=\Omega_{\chi_W,\chi_V}$. (The descent $u_\vartheta^\dagger$ of (a) is the conjugate of this transposed lift applied to the conjugate form,
Part~III, \xlab{p3:def:thetalift}: by (E3) of the edge \cref{p6:def:singlelift}(b) (\cref{p6:ex:ss:square}) this function is a form of the type of $\cG$ of level $K(\pi_M)$,
so by \xlab{p3:lem:adjoint} it is the adjoint $u_\vartheta^\dagger\Xi$; (E3) rests, with no open box, on the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2), as recorded in \cref{p6:ex:ss:square}.) This is the reading of the formal proof and the one used in \cref{p6:gf:sh:prop:transfer}(b) and in (c2).

\emph{Notation.} Let $S$ be the set of level places of $\vartheta$ (the chosen places and the places of $Q$); for $w\in S$ we use the Schr\"odinger model attached to $w$,
so the finite data that are the vacuum outside the places of $E^+$ below $S$ are $\Psi\otimes\phi^{0,S}$ with $\Psi\in\cS(\mathcal M)$,
$\mathcal M=\prod_{w\in S}M_{n\times r}(E_w)$. Write $x=(x_w)_{w\in S}\in\mathcal M$, $x_w=\binom{x'_w}{x''_w}$ with $x'_w$ the top $r\times r$ block (rows of the basis
of $W_j$). The lift datum is $\Psi_{\rm bl}=\prod_{w\in S}\Psi_{{\rm bl},w}$: at a chosen $w$ the indicator of the integral $x_w$ with $x_w\equiv\binom{1_r}0$
modulo $w$, at $w\in Q$ the function $x_w\mapsto\psi_w(\det x'_w\bmod w)$ on the integral $x_w$ with $x'_w$ invertible modulo $w$, and $0$ elsewhere
(\cref{p6:def:singlelift}(c)). Fix a polynomial Fock vector $\phi_\infty$, a linear form $\lambda$ and $g\in U(W_j)(\bbA)$, and put, for a form $\Xi'$ in $\cF_\vartheta$,
\[
B(\Psi,\Xi')=\theta^{\mathsf t}_{\phi_\infty\otimes\Psi\otimes\phi^{0,S}}\,\Xi'_\lambda(g)=\int_{[U(\cV_j)]}\Xi'_\lambda(h)\,\theta_{\phi_\infty\otimes\Psi\otimes\phi^{0,S}}(g,h)\,dh ,
\]
linear in $\Psi$ and conjugate-linear in $\Xi'$. Let $J=K_\cV(\vartheta)$ be the level of $\Xi$ and $\chi_J(k)=\prod_{w\in Q}\psi_w(\det\bar k'_w)^{-1}$ its character
($\bar k'_w$ the top $r\times r$ block of the reduction; \cref{p6:lem:singleequiv}), so $\Xi(hk)=\chi_J(k)\Xi(h)$. For $k\in J$ let $T_k\Psi(x)=\overline{\chi_J(k)}\,\Psi(k^{-1}x)$ ($k$
acting on each $x_w$ by its component); $k\mapsto T_k$ is a representation of $J$.

\begin{lemma}[\AnalysisTag{ANA}\enspace translations]\label{p6:gf:b:lem:translate}
\textup{(i)} For $k\in K_0(\cV_j)$ \textup{(}integral\textup{)}, $B(\Psi,\Xi(\cdot\,k))=B(\Psi(k\,\cdot),\Xi)$. \textup{(ii)} For $k\in J$, $B(T_k\Psi,\Xi)=B(\Psi,\Xi)$.
\textup{(iii)} For $A\in U(W_j)(\bbA_f)$ equal to $1$ outside the places below $S$, there is $c_A\neq0$ with
$B_g(\Psi_{\rm bl}(\cdot\,A),\Xi)=c_A\,B_{gA}(\Psi_{\rm bl},\Xi)$, where $B_g$ indicates the point $g$.
\end{lemma}
\begin{proof}
(i) $(\Xi(\cdot\,k))_\lambda=\Xi_\lambda(\cdot\,k)$, and substituting $h\mapsto hk^{-1}$ (the quotient measure is right invariant),
$\int\Xi_\lambda(hk)\theta_\phi(g,h)\,dh=\int\Xi_\lambda(h)\theta_\phi(g,hk^{-1})\,dh=\int\Xi_\lambda(h)\theta_{\Omega(1,k^{-1})\phi}(g,h)\,dh$ by Part~III,
\xlab{p3:lem:weilformulas}(W1); by \eqref{p6:gf:sh:eq:SP} at each $w\in S$ (for integral $k$ the scalar is $\chi^w_{\chi_W}(\det k_w^{-1})=1$, as the tame part of $\chi_W$ is trivial
and $\upsilon$ is trivial on units) and the invariance of the vacuum under integral points elsewhere (as in the proof of (W3)),
$\Omega(1,k^{-1})\phi=\phi_\infty\otimes\Psi(k\,\cdot)\otimes\phi^{0,S}$. (ii) For $k\in J$, $\Xi(\cdot\,k)=\chi_J(k)\Xi$, so by (i) and conjugate-linearity
$\overline{\chi_J(k)}\,B(\Psi,\Xi)=B(\Psi(k\,\cdot),\Xi)$; apply this to $k^{-1}$. (iii) By \eqref{p6:gf:sh:eq:SP} at each $w\in S$,
$\Omega(A,1)(\Psi_{\rm bl}\otimes\phi^{0,S})=c\,\Psi_{\rm bl}(\cdot\,A)\otimes\phi^{0,S}$ with $c=\prod_{w}\chi^w_{\chi_V}(\det A_w)^{-1}|\det A_w|_w^{n/2}\neq0$, and
$\theta_{\Omega(A,1)\phi}(g,h)=\theta_\phi(gA,h)$ (W1).
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace input from the harmonic datum and from $e_0$]\label{p6:gf:b:lem:inputs}
\textup{(H)} $B_g(\Psi_{\rm bl},\Xi)=0$ for every polynomial Fock vector $\phi_\infty$, every $\lambda$ and every $g$. \textup{(G)} For a chosen $w$, a non-zero row
$\ell\in\mathbb F_w^r$, and $H_\ell=\{s=1+v\ell:\ v\in\mathbb F_w^r\}\cap GL_r(\mathbb F_w)$, $\sum_{s\in H_\ell}\psi_w(\det s)^{-1}\rho(s)\,\Xi=0$, where $s$ is placed at $w$ and $1$
at the other chosen places, and $\psi_w$ is the tame part of $\chi_V$ at $w$.
\end{lemma}
\begin{proof}
\emph{Proof of (H).} Let $P$ be the polynomial Fock vector of the single lift (\cref{p6:def:singlelift}(b)), an edge from the type of $\cG$ on $W_j$ to the type
$e_{\lambda'}$ of the forms on $\cV_j$ (\cref{p6:ex:ss:square}; the hypotheses (M1)--(M3) of Part~III's \xlab{p3:lem:localthetagen} for this pair are checked in
\cref{p6:ch:rem:VI50}). Let $v^+$ be the highest weight vector of $W_\mu$ and $\lambda_0=\langle v^+,\cdot\rangle$, so that $\Xi_{\lambda_0}=\overline{\Xi^\natural}$ with
$\Xi^\natural(h)=\langle v^+,\rho_\mu(h_\infty^{-1})\Xi(h_f)\rangle$ the scalar form of type $e_{\lambda'}$ attached to $\Xi$ (Part~III, \xlab{p3:lem:defalg}).

\emph{Step 1: $\lambda=\lambda_0$, $\phi_\infty=P$.} By the reading of the lifts at the head of this proof, the descent $u_\vartheta^\dagger\Xi$ is the conjugate of the
transposed lift of $\overline{\Xi^\natural}=\Xi_{\lambda_0}$ by the lift's datum $P\otimes\Psi_{\rm bl}\otimes\phi^{0,S}$, so (a) says $B_g(\Psi_{\rm bl},\Xi)=0$ for all $g$ when
$\phi_\infty=P$ and $\lambda=\lambda_0$.

\emph{Step 2: $\lambda=\lambda_0$, every polynomial $\phi_\infty=Q$.} By the smoothing clause (E3) of the edge $P$ (the descent version of (E2), \cref{p6:ex:ss:square}),
there is a compactly supported continuous $\alpha_Q$ on $U(W_j)(E^+\otimes\R)$ with
$\theta^{\mathsf t}_{Q\otimes\Phi\otimes\phi^0}F=\alpha_Q*\theta^{\mathsf t}_{P\otimes\Phi\otimes\phi^0}F$ for every form $F$ of the conjugate type $\overline{e_{\lambda'}}$ and every finite datum
$\Phi$ at the level places. Apply it with $F=\Xi_{\lambda_0}=\overline{\Xi^\natural}$ and $\Phi=\Psi_{\rm bl}$: the right side is the convolution of the zero function of Step~1, so
$B_g(\Psi_{\rm bl},\Xi)=0$ for $\phi_\infty=Q$, $\lambda=\lambda_0$ and all $g$.

\emph{Step 3: every $\lambda$.} For $u\in U(\cV_j)(E^+\otimes\R)$, $\Xi_\lambda(hu)=\overline{\lambda(\rho_\mu(u^{-1})\rho_\mu(h_\infty^{-1})\Xi(h_f))}=\Xi_{\lambda\circ\rho_\mu(u)^{-1}}(h)$. Substituting
$h\mapsto hu^{-1}$ in $[U(\cV_j)]$ (right invariance of the measure) and using (W1),
\[
\int\Xi_{\lambda_0\circ\rho_\mu(u)^{-1}}(h)\,\theta_{\phi_\infty\otimes\Psi_{\rm bl}\otimes\phi^{0,S}}(g,h)\,dh=\int\Xi_{\lambda_0}(h)\,\theta_{\Omega(1,u^{-1})(\phi_\infty\otimes\Psi_{\rm bl}\otimes\phi^{0,S})}(g,h)\,dh .
\]
By (W4), $\Omega(1,u^{-1})$ acts only on $\phi_\infty$, through the Fock model twisted by a character of $\det u$. The Fock model maps polynomial vectors to polynomial
vectors under the compact group $U(\cV_j)(E^+\otimes\R)$: by (F1) of Part~III (\xlab{p3:gf:fockinputs}) the derived action of $\mathfrak{gl}_n$ on the variables
of the pair is $\sum_cA_{ac}B_{bc}+\mathrm w_a\delta_{ab}$, and since $\cV_j$ is definite the sign $\eta_{ac}=\eta_{bc}$ depends only on $c$, so $A_{ac}B_{bc}$ ($x\partial$ or
$-\partial x$) preserves the degree; the finite-dimensional space $\mathrm{Pol}_{\le d}$ of smooth vectors is stable under the Lie algebra, hence under the connected group
(for $v\in\mathrm{Pol}_{\le d}$ and $X$ in the Lie algebra, with $D=d\Omega(X)|_{\mathrm{Pol}_{\le d}}$, the derivative of $t\mapsto\Omega(\exp(-tX))\exp(tD)v$ is
$\Omega(\exp(-tX))(D-d\Omega(X))\exp(tD)v=0$, so $\Omega(\exp tX)v=\exp(tD)v$; and $U(n)$ is generated by $\exp$ of its Lie algebra). So the right side vanishes by Step~2,
i.e.\ $B_g(\Psi_{\rm bl},\Xi)=0$ for $\lambda=\lambda_0\circ\rho_\mu(u)^{-1}$. These forms span the dual of $W_\mu$, since $\rho_\mu$ is irreducible under the compact group
(Part~III, proof of \xlab{p3:lem:defalg}, Schur orthogonality for the irreducible unitary $\rho_\lambda$), and $\lambda\mapsto B_g$ is conjugate-linear. This proves (H).

\emph{Inherited.} Step~2 rests on (E3), i.e.\ on Part~III's \xlab{p3:lem:localthetagen}(iv) (proved in Part~III) and the global smoothing paragraph after it, and on
(i)--(iii) there (no open box; the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2), as recorded in \cref{p6:ex:ss:square}); Step~1 on the reading of $u_\vartheta^\dagger$ stated at the head of this proof;
Step~3 on (F1) (proved in the proof of Part~III, \xlab{p3:gf:fockinputs}) and (W4).
 
\emph{Proof of (G).} By \cref{p6:def:singlelift}(a) the tame part of $\chi_V$ at a chosen $w$ is $\psi_w=\omega_w^j$, and $\omega_w$ has order $q_2$ (\cref{p6:def:pairs});
so $\psi_w^{q_2}=1$. Let $T=\sum_{s\in H_\ell}\psi_w(\det s)^{-1}s\in\C[GL_r(\mathbb F_w)]$, viewed in $\C[\GG]$ at the factor $w$. By Part~III, \xlab{p3:def:e0}(c),(d),
$e_0=\sum_c\bigotimes_{w'}e_{c_{w'}}$ over good families, in each of which $c_w$ is allowed. By \cref{p6:gf:b:lem:green}, $Te_{c_w}=0$, so $T\cdot\bigotimes_{w'}e_{c_{w'}}=0$ for
every good $c$ and $Te_0=0$. Since $\Xi=e_0\Xi$ and $\rho$ is a representation of $\GG$ (extended to $\C[\GG]$), $\rho(T)\Xi=\rho(Te_0)\Xi=0$, which is (G).

\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace hyperplane sums and allowed labels]\label{p6:gf:b:lem:green}
Let $\mathbb F$ be a finite field, $c$ a label of degree $r$ over $\mathbb F$ with no root $x$ such that $x^{q_2}=1$, $\psi$ a character of $\mathbb F^\times$ with
$\psi^{q_2}=1$, and $\ell\in\mathbb F^r$ a non-zero row. Then $\bigl(\sum_{s\in H_\ell}\psi(\det s)^{-1}s\bigr)\,e_c=0$ in $\C[GL_r(\mathbb F)]$.
\end{lemma}
\begin{proof}
\emph{Proof from Green's theory} (Part~III, \xlab{p3:gf:green:dict} and \xlab{p3:gf:green:prod}, resting on \cite[Theorems~12, 13,
p.~439]{Green1955}, and Frobenius reciprocity \cite[\S7.2, Thm.~13, p.~56]{Serre1977}). Write $G=GL_r(\mathbb F)$, $q=\#\mathbb F$.

\emph{The name of $\psi$ is not a root of $c$.} By \xlab{p3:def:e0}(a) there is a unique $x_\psi\in\mathbb F^\times$ with $\psi=\tau_{X-x_\psi}$, and $\tau_{X-x_\psi}^{q_2}=1$
gives $x_\psi^{q_2}=1$; as $c$ has no root $x$ with $x^{q_2}=1$, $c(x_\psi)\ne0$, i.e.\ $X-x_\psi\nmid c$. In Green's notation (\xlab{p3:gf:green:dict}),
$\psi=(g_\psi^{\{1\}})$ for the $1$-simplex $g_\psi=g_{X-x_\psi}$, and $\Xi_c$ is the irreducible character with symbol $\nu_c$, where $\nu_c(g_\psi)=0$ because
$P\mapsto g_P$ is injective and $X-x_\psi$ is not a factor of $c$.

\emph{Reduction to a block triangular group.} Choose a basis $b_1,\dots,b_{r-1}$ of $\ker\ell=\{y\in\mathbb F^r:\ell y=0\}$ and $b_r$ with $\ell b_r=1$, and let $C$
be the matrix with columns $b_1,\dots,b_r$. For $s=1+v\ell$ we have $sb_i=b_i$ ($i<r$) and $sb_r=b_r+v$; writing $v=\sum_{i<r}x_ib_i+(a-1)b_r$, applying $\ell$ gives
$a=1+\ell v=\det s$, and
\[
C^{-1}sC=\begin{pmatrix}1_{r-1}&x\\0&a\end{pmatrix},\qquad x\in\mathbb F^{r-1},\ a=\det s .
\]
As $v\mapsto(x,a-1)$ is bijective and $s$ is invertible iff $a\ne0$, $C^{-1}H_\ell C=N$, the group of these matrices with $a\in\mathbb F^\times$. Since $e_c$ is central,
$C^{-1}\bigl(\sum_{s\in H_\ell}\psi(\det s)^{-1}s\bigr)e_c\,C=T e_c$ with $T=\sum_{n\in N}\psi(\det n)^{-1}n$, so it suffices to show $Te_c=0$.

\emph{Reduction to one representation.} Let $\sigma\colon G\to GL(V)$ be an irreducible representation with character $\Xi_c$ (\xlab{p3:gf:green:main}(a)). By
\cite[\S2.6, Thm.~8, p.~21]{Serre1977}, left multiplication by $e_c=\frac{\Xi_c(1)}{\#G}\sum_g\overline{\Xi_c(g)}\,g$ is the projection of $\C[G]$ (left regular
representation) onto its $\Xi_c$-isotypic part, a direct sum of copies of $V$; $e_c=e_c\cdot1$ lies in that part. So $Te_c=0$ once $\sigma(T)=0$. For
$n'\in N$, $\sigma(n')\sigma(T)=\psi(\det n')\sigma(T)$; so the image of $\sigma(T)$ lies in $V^{N,\psi}=\{u\in V:\sigma(n)u=\psi(\det n)u\ \forall n\in N\}$, and it
suffices to show $V^{N,\psi}=0$. With $\chi_\psi(n)=\psi(\det n)$, a character of $N$, \cite[\S7.2, Lemma~2 and Thm.~13, p.~56]{Serre1977} give
\[
\dim V^{N,\psi}=\dim\operatorname{Hom}_N(\chi_\psi,\operatorname{Res}V)=\langle\chi_\psi,\operatorname{Res}\Xi_c\rangle_N=\langle\operatorname{Ind}_N^G\chi_\psi,\Xi_c\rangle_G .
\]

\emph{The induced character.} If $r=1$, then $N=G=\mathbb F^\times$ and $\operatorname{Ind}\chi_\psi=\psi=\tau_{X-x_\psi}$, an irreducible character different from
$\Xi_c=\tau_{X-x}$ ($x\ne x_\psi$, and $x\mapsto\tau_{X-x}$ is injective); the scalar product is $0$ \cite[\S2.3, Thm.~3, p.~15]{Serre1977}. Let $r\ge2$ and
$\mathfrak H=\mathfrak H_{r-1,1}$ the group of block upper triangular matrices $A=\bigl(\begin{smallmatrix}A_{11}&*\\0&A_{22}\end{smallmatrix}\bigr)$,
$A_{11}\in GL_{r-1}(\mathbb F)$, $A_{22}\in\mathbb F^\times$. $N$ is the kernel of $A\mapsto A_{11}$, normal in $\mathfrak H$, and $\chi_\psi(tAt^{-1})=\psi(A_{22})$ for
$A\in N$, $t\in\mathfrak H$. By the formula for an induced class function \cite[\S7.2, p.~55]{Serre1977}, $\operatorname{Ind}_N^{\mathfrak H}\chi_\psi(A)=
[\mathfrak H:N]\,\mathbf 1_N(A)\,\psi(A_{22})=\delta(A_{11})\,\psi(A_{22})$, with $\delta=\#GL_{r-1}(\mathbb F)\cdot\mathbf 1_{\{1\}}$, a class function on $GL_{r-1}(\mathbb F)$.
By transitivity of induction \cite[\S7.1, Remark~(3), p.~55]{Serre1977} and the definition of Green's product \cite[Introduction, p.~403]{Green1955},
$\operatorname{Ind}_N^G\chi_\psi=\operatorname{Ind}_{\mathfrak H}^G(\delta\otimes\psi)=\delta\circ\psi=\psi\circ\delta=(g_\psi^{\{1\}})\circ\delta$ (commutativity,
\cite[Lemma~2.5, p.~411]{Green1955}).

\emph{Conclusion.} By \xlab{p3:gf:green:prod}(ii) with $m'=r-1$, $(g_\psi^{\{1\}})\circ\delta$ is a linear combination of irreducible characters $Z$ of $G$ whose
symbol $\kappa$ has $\kappa(g_\psi)\ne0$. Every such $Z$ differs from $\Xi_c$, whose symbol vanishes at $g_\psi$ (distinct symbols give distinct characters,
(Gr2) of Part~III, \xlab{p3:gf:green:main}), so $\langle Z,\Xi_c\rangle_G=0$ \cite[\S2.3, Thm.~3, p.~15]{Serre1977}. Hence $\dim V^{N,\psi}=0$, $\sigma(T)=0$,
$Te_c=0$, and \cref{p6:gf:b:lem:green} follows. Only $c(x_\psi)\ne0$ was used, where $x_\psi$ is the name of $\psi$; the order condition enters through it.
In rank one this is the computation in the proof of \cref{p6:sl:thm:falselifts1}.

\emph{Attribution.} (1) Green proves that the products $(\cdots g^{\nu(g)}\cdots)$ are the irreducible characters of $GL_n(\mathbb F_q)$, irreducible and
distinct \cite[Theorem~13, p.~439, with the count on p.~440]{Green1955} ((Gr2) of Part~III, \xlab{p3:gf:green:main}). (2) The vanishing of the hyperplane sums is not stated there; it is derived here from those theorems by
Frobenius reciprocity and the span lemma of Part~III, \xlab{p3:gf:green:span}, with the labels of \xlab{p3:def:e0} read through the dictionary \xlab{p3:gf:green:dict}.
(3) The derivation is the text above.
 \end{proof}

\begin{remark}[Green's characters and hyperplane sums]\label{p6:gf:b:rem:greenroute}
The proof takes Green's classification of the irreducible characters of $GL_r(\mathbb F)$ \cite[Theorems~12, 13, p.~439]{Green1955} as given, through the
dictionary and the span lemma of Part~III's argument, and turns the hyperplane sum by Frobenius reciprocity into a scalar product with an
induced character; it costs about three pages (here and in Part~III), and its only external inputs are opened sources (Green; Serre). The formal proof takes another
route: in the ring of class functions with the parabolic induction product it builds its own cuspidal class functions (from the eigenvalue sums and the
inverse of the constant function $1$), proves their orthonormality with the operator adjoint to multiplication, which is a derivation on cuspidal
functions, and obtains the hyperplane sum as a value of that operator. That route needs no source, but it rebuilds the part of Green's theory that is
used, at much greater length. It is named for attribution only; no step of \ThisDocument{} rests on it; that the two constructions give the same class function is not needed here.
\end{remark}

\begin{lemma}[\NumberTag{LIN}\enspace annihilating rows]\label{p6:gf:b:lem:rows}
Let $w\in S$ and $z\in M_{n\times r}(E_w)$. Say $z$ has an \emph{integral block ratio} at $w$ if $z'$ is invertible, $y=zz'^{-1}$ is integral, and, if $w$ is
chosen, $y''=z''z'^{-1}\equiv0$ modulo $w$. If not, there is an integral row $l=(\lambda_0,\lambda_1)\in\cO_w^{\,r}\times\cO_w^{\,n-r}$ with $lz=0$, $\bar\lambda_0\neq0$, and
$\bar\lambda_1=0$ if $w\in Q$ \textup{(}bars: reduction modulo $w$\textup{)}.
\end{lemma}
\begin{proof}
If $z'$ is singular, take $\mu_0\neq0$ with $\mu_0z'=0$ and $l=(\mu_0/\mu_{0,b},0)$, $\mu_{0,b}$ an entry of largest absolute value. Otherwise some entry $y_{ab}$ of $y''$
($a$ a row of the lower block) has $|y_{ab}|_w>1$, or $w$ is chosen and $|y_{ab}|_w\ge1$; choose $b$ with $|y_{ab}|_w$ maximal in the row $a$. The row $\mu=(y''_a,-e_a)$
($y''_a$ the row $a$ of $y''$ in the first block, $-1$ at the position $a$ in the second) satisfies $\mu z=y''_az'-z''_a=0$, and $l=\mu/y_{ab}$ is integral with
$\lambda_{0,b}=1$; its second block is $-e_a/y_{ab}$, which is $\equiv0$ when $|y_{ab}|_w>1$, in particular when $w\in Q$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace points without an integral block ratio]\label{p6:gf:b:lem:noratio}
Let $z\in\mathcal M$ have no integral block ratio at some $w\in S$, and let $C=z+U$ with $U=\prod_{w'\in S}\varpi_{w'}^{\,i}M_{n\times r}(\cO_{w'})$, $i\ge0$. Then
$B(\mathbf 1_C,\Xi)=0$.
\end{lemma}
\begin{proof}
Take $l$ from \cref{p6:gf:b:lem:rows} for $z_w$ and put $\ell=\bar\lambda_0\neq0$. For $v\in\mathbb F_w^r$ with $s=1+v\ell$ invertible, lift $v$ to $\tilde v\in\cO_w^r$ and let
$h_v\in K_0(\cV_j)$ have component $1+\binom{\tilde v}0l$ at $w$ (under $U(\cV_j)(E^+_v)\cong GL_n(E_w)$) and $1$ elsewhere; $\det h_v=1+\lambda_0\tilde v\equiv\det s$ is a
unit. Since $lz_w=0$, $h_vz_w=z_w$, so $h_v^{\pm1}C=C$ ($h_v$ preserves $U$), and by \cref{p6:gf:b:lem:translate}(i), $B(\mathbf 1_C,\Xi(\cdot\,h_v))=B(\mathbf 1_C,\Xi)$. The
reduction of $h_v$ at $w$ is $\bigl(\begin{smallmatrix}s&v\bar\lambda_1\\0&1\end{smallmatrix}\bigr)$. \emph{If $w$ is chosen}, $h_v=k'_s\,u$ where $k'_s$ is as in
\cref{p6:def:singlelift} for $s$ at $w$ and $1$ at the other chosen places, and $u=k'^{-1}_sh_v$ reduces to $\bigl(\begin{smallmatrix}1&*\\0&1\end{smallmatrix}\bigr)$ at $w$
and to $1$ at the other places of $S$, so $u\in J$, $\chi_J(u)=1$, and $\Xi(\cdot\,h_v)=\Xi(\cdot\,k'_s)=\psi_w(\det s)^{-1}\rho(s)\Xi$. Summing over $v$ (the map
$v\mapsto s$ is injective), $\#H_\ell\cdot B(\mathbf 1_C,\Xi)=B\bigl(\mathbf 1_C,\sum_{s\in H_\ell}\psi_w(\det s)^{-1}\rho(s)\Xi\bigr)=0$ by (G). \emph{If $w\in Q$}, $\bar\lambda_1=0$, so
$h_v$ reduces to $\operatorname{diag}(s,1)$, $h_v\in J$ and $\Xi(\cdot\,h_v)=\psi_w(\det s)^{-1}\Xi$; hence
$\#H_\ell\cdot B(\mathbf 1_C,\Xi)=\overline{\sum_{s\in H_\ell}\psi_w(\det s)^{-1}}\,B(\mathbf 1_C,\Xi)$. As $v$ runs over $\mathbb F_w^r$, $\det(1+v\ell)=1+\ell v$ takes each value of
$\mathbb F_w$ equally often ($q_w^{r-1}$ times, $\ell\neq0$), so the sum is $q_w^{r-1}\sum_{t\in\mathbb F_w^\times}\psi_w(t)^{-1}=0$ ($\psi_w\neq1$ on $Q$, a hypothesis on the twist).
So $B(\mathbf 1_C,\Xi)=0$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace points with an integral block ratio]\label{p6:gf:b:lem:ratio}
Let $z\in\mathcal M$ have an integral block ratio at every $w\in S$ and $U_i=\prod_{w\in S}\varpi_w^{\,i}M_{n\times r}(\cO_w)$. Then $B(\mathbf 1_{z+U_i},\Xi)=0$ for all large $i$.
\end{lemma}
\begin{proof}
Let $A\in U(W_j)(\bbA_f)$ have components $z'^{-1}_w$ at the places below $S$ (via $U(W_j)(E^+_v)\cong GL_r(E_w)$) and $1$ elsewhere, and $\Psi_0=\Psi_{\rm bl}(\cdot\,A)$.
By \cref{p6:gf:b:lem:translate}(iii) and (H), $B(\Psi_0,\Xi)=0$.

\emph{Properties of $\Psi_0$.} (1) $z_wA_w=\binom{1}{y''_w}$ is integral, $\equiv\binom10$ at chosen $w$, with top block $1$; so $\Psi_0(z)=1$, and as $\Psi_0$ is locally
constant, $\Psi_0=1$ on $z+U_i$ for $i\ge i_0$. (2) For $k\in J$: at a chosen $w$, $\bar k_w$ fixes the first $r$ basis vectors, so $k_wX\equiv\binom10$ iff
$X\equiv\binom10$; at $w\in Q$, $\bar k_w=\bigl(\begin{smallmatrix}\alpha&0\\ *&\delta\end{smallmatrix}\bigr)$, so the top block of $\bar k_wX$ is $\alpha\bar X'$. Hence
$\Psi_{\rm bl}(kX)=\prod_Q\psi_w(\det\alpha_w)\Psi_{\rm bl}(X)=\overline{\chi_J(k)}\Psi_{\rm bl}(X)$, so $\Psi_0(kx)=\overline{\chi_J(k)}\Psi_0(x)$, i.e.\ $T_k\Psi_0=\Psi_0$, and the
support of $\Psi_0$ is $J$-stable. (3) If $\Psi_0(x)\neq0$ then $x=k\,b$ for some $k\in J$, where $b=\binom{1}{0}A^{-1}$: put $u_w=x_wA_w$, integral, $\equiv\binom10$ at chosen
$w$, with $\bar u'_w$ invertible at $w\in Q$; the matrix $k_w=\bigl(\begin{smallmatrix}u'_w&0\\u''_w&1\end{smallmatrix}\bigr)$ has unit determinant $\det u'_w$, reduces to $1$
modulo chosen $w$ and to a block lower triangular matrix at $w\in Q$, and $k_w\binom10=u_w$; an element $k\in K_0(\cV_j)$ with these components at the places
below $S$ (and $1$ elsewhere) lies in $J$, and $kb=x$.

\emph{Averaging.} Fix $i\ge i_0$ and $C=z+U_i$. Let $e\ge0$ with $\varpi_w^ez_w$ integral for all $w\in S$, and let $J_0\subset J$ be the open subgroup of the $k\in J$ congruent to $1$ modulo $\varpi_w^{\,i+e}$ at every $w\in S$;
it is normal in $J$ (a principal congruence subgroup of $K_0$ intersected with $J$), $\chi_J$ is trivial on it ($i+e\ge1$, and $\chi_J$ is a character of the reduction modulo $w$), and
$k\in J_0$ fixes $\mathbf 1_C$ ($kz\in z+U_i$ since $(k-1)z\in\varpi^{i+e}M(\cO)\varpi^{-e}=U_i$, and $kU_i=U_i$).
Let $\Psi_1=[J:J_0]^{-1}\sum_{k\in J/J_0}T_k\mathbf 1_C$. By \cref{p6:gf:b:lem:translate}(ii), $B(\Psi_1,\Xi)=B(\mathbf 1_C,\Xi)$; $T_{k'}\Psi_1=\Psi_1$ for $k'\in J$; and
$\Psi_1$ vanishes off $\bigcup_kkC\subset\operatorname{supp}\Psi_0$ (by (1), (2)). For a function $f$ with $T_kf=f$ for all $k\in J$ one has $f(kx)=\overline{\chi_J(k)}f(x)$;
by (3), every $x$ in the support of $\Psi_0$ is $kb$, so $\Psi_1(x)=\overline{\chi_J(k)}\Psi_1(b)$ and $\Psi_0(x)=\overline{\chi_J(k)}\Psi_0(b)$ with $\Psi_0(b)\neq0$. Hence
$\Psi_1=c\,\Psi_0$ with $c=\Psi_1(b)/\Psi_0(b)$, and $B(\mathbf 1_C,\Xi)=c\,B(\Psi_0,\Xi)=0$.
\end{proof}

\emph{All data (end of (b)).} Let $\Psi\in\cS(\mathcal M)$. For each $z$ in its (compact) support choose $i(z)$ such that $\Psi$ is constant on $z+U_{i(z)}$ and
$B(\mathbf 1_{z+U_{i'}},\Xi)=0$ for all $i'\ge i(z)$ (\cref{p6:gf:b:lem:noratio,p6:gf:b:lem:ratio}). Finitely many of the open sets $z+U_{i(z)}$ cover the support.
Since the $U_i$ decrease, two such cosets are nested or disjoint; the maximal ones among the finitely many are pairwise disjoint and cover the support, and
$\Psi=\sum\Psi(z)\mathbf 1_{z+U_{i(z)}}$ over them. Hence $B(\Psi,\Xi)=0$. As $\phi_\infty$, $\lambda$ and $g$ were arbitrary, the transposed lifts of every $\Xi_\lambda$ to
$U(W_j)$ vanish for all data that are the vacuum at the finite places outside those below $S$, which is (b).
\emph{Inherited:} \cref{p6:gf:b:lem:inputs}: (H) (proved above, inheriting what is declared after its proof) and (G) (from
\cref{p6:gf:b:lem:green}, proved in Part~VI from Green's Theorems~12 and~13 through Part~III's argument); \xlab{p3:lem:weilformulas}(W1), (W3); \xlab{p3:gf:lem:splitplace} (proved in Part~III) in
\cref{p6:gf:b:lem:translate}(i) and (iii).
 
(c) \emph{The tower.} Induction on $N$; $N=0$ is (b). Let $W'=W_j\oplus\mathbb H^N$, $W''=W_j\oplus\mathbb H^{N-1}$, and assume the
lifts of $\Xi_\lambda$ to $U(W'')$ vanish for all admissible data. Let $F=\theta_{W'}(f,\Xi_\lambda)$ be a lift to $U(W')$ for such a datum
$f$, spherical at $w$ (and at $\bar w$).
\emph{(c1) $F$ is bounded.} Write $\theta_{W'}=\theta^0_{W'}+(\theta_{W'}-\theta^0_{W'})$, $\theta^0_{W'}$ the mean of the theta functional along the isotropic
$L_e$; the $\theta^0$-part of the lift is a lift to $U(W'')$, hence zero by the induction hypothesis; the rest is bounded after a rational translation moving a short
isotropic vector of the lattice to $e$.
\providecommand{\tbS}{\mathcal S}\providecommand{\tbe}{\mathfrak e}\providecommand{\exmom}{\mathrm{mom}}
Write $W'=W''\oplus\mathbb H$ with $W''=W_j\oplus\mathbb H^{N-1}$ and $\mathbb H=Ee\oplus Ef$ ($e,f$ isotropic, $\langle e,f\rangle=1$), the splitting chosen \emph{adapted}: the
lattice of $W'$ is the sum of those of $W''$ and $\cO e\oplus\cO f$ at every finite place, and the frames are orthonormal for the majorant at the real places. Let
$P=MU$ be the parabolic subgroup of $U(W')$ stabilising $Ee$, with Levi $M\cong\mathrm{Res}_{E/E^+}GL_1\times U(W'')$, $m(a,g_0)$. The lift is the transposed lift
$F(g)=\int_{[U(\cV_j)]}\Xi_\lambda(h)\,\theta_\phi(g,h)\,dh$ (reading fixed in (b)), with $\Omega'$ the Weil representation of $(W',\cV_j)$ with $\chi_{W'}=\chi_W\upsilon_1^N$
on $\det U(\cV_j)$; $\Omega''$ is that of $(W'',\cV_j)$ with $\chi_W\upsilon_1^{N-1}$. The induction hypothesis is that all transposed lifts of all $\Xi_\lambda$ to $U(W'')$ by
data that are the vacuum outside the level places (and their conjugates) vanish.

\begin{lemma}[\AnalysisTag{ANA}\enspace the zero term; base items]\label{p6:gf:c1:lem:zeroterm}
There is a linear map $\phi\mapsto\phi_{[0]}$ \textup{(}the slice at $0$\textup{)} from data for $(W',\cV_j)$ to data for $(W'',\cV_j)$ such that, with
$\theta^0_{W'}(\phi):=\theta_{W''}(\phi_{[0]})$:
\begin{enumerate}[label=\textup{(Z\arabic*)}]
\item if $\phi$ is the vacuum at the finite places outside a set $T$ \textup{(}and their conjugates\textup{)}, so is $\phi_{[0]}$; and $\Omega'(\kappa,1)$, $\kappa$ in the
maximal compact subgroup of $U(W')(\bbA_f)$, preserves this property for $T$ the level places; if $\phi$ is a datum \textup{(}polynomial Fock vector at the real places\textup{)},
so are $\phi_{[0]}$ and $\Omega'(\kappa,1)\phi$ for $\kappa\in\mathcal K$ \textup{(}all places, \textup{(Z4))};
\item for $u\in U(\bbA)$, $a\in\bbA_E^\times$, $g_0\in U(W'')(\bbA)$, $h\in U(\cV_j)(\bbA)$: $\bigl(\Omega'(u\,m(a,g_0),h)\phi\bigr)_{[0]}=\nu(a)\,\Omega''(g_0,h)\,\phi_{[0]}$ with $\nu(a)\in\C$
independent of $u,g_0,h,\phi$;
\item $\theta^0_{W'}$ is the mean of $\theta_{W'}$ along the isotropic subspace $L_e=\{b\langle e,\cdot\rangle:b\in\cV_j\}$ of $\Hom(W',\cV_j)$: for every datum $u$,
$\theta^0_{W'}(u)=\int_{L_e(E)\backslash L_e(\bbA)}\theta_{W'}(\varrho(y)u)\,dy$ (probability measure; $\varrho$ the Heisenberg action, which is additive on $L_e(\bbA)$ as $L_e$
is isotropic);
\item \textup{(Iwasawa)} $U(W')(\bbA)=P(\bbA)\,\mathcal K$, $\mathcal K$ the product of the maximal compact subgroups of the adapted frames.
\end{enumerate}
\end{lemma}
\begin{proof}
We apply the zero-term map of \cref{p6:gf:ct:Z1} (; Part~IV, \xlab{IV:lem:A3isotropic}) to $\mathcal W=\Hom(W',\cV_j)$ in frame coordinates (the adapted basis
of $W'$ and the standard basis of $\cV_j=I_n$) with the Witt splitting
\[
\mathcal W=\mathcal P\oplus\mathcal W_0\oplus\mathcal P^\vee,\qquad \mathcal P=L_e=\{b\langle e,\cdot\rangle\},\quad \mathcal W_0=\Hom(W'',\cV_j),\quad \mathcal P^\vee=L_f=\{b\langle f,\cdot\rangle\}
\]
($b\in\cV_j$; these are coordinate subspaces of the matrix space, $\mathcal P$, $\mathcal P^\vee$ isotropic and in duality, $\mathcal W_0=(\mathcal P\oplus\mathcal P^\vee)^\perp$, and in the
adapted coordinates the vacuum coefficient and the lattice of $\mathcal W$ are the products of those of the three summands). Define $\phi_{[0]}=Z_{\mathcal P}\phi$ and
$\theta^0_{W'}=\theta_{W''}\circ Z_{\mathcal P}$, $\theta_{W''}$ the theta functional of $\mathcal W_0$.

\emph{(Z3).} \Cref{p6:gf:ct:Z1} at $v=0$: $\theta_{W''}(Z_{\mathcal P}u)=\int_{[\mathcal P]}\theta_{W'}(\varrho(p)u)\,dp$, $[\mathcal P]=L_e(E)\backslash L_e(\bbA)$ with the probability measure.

\emph{(Z2).} Let $g=u\,m(a,g_0)$ with $u$ in the unipotent radical of $P$; we take the convention $m(a,g_0)e=ae$, $m(a,g_0)f=\bar a^{-1}f$, $m(a,g_0)|_{W''}=g_0$ (the other
convention exchanges $a$ and $\bar a^{-1}$ in $\nu$ below). The pair acts on $\mathcal W$ by $X\mapsto hXg^{-1}$. For $X=b\langle e,\cdot\rangle\in\mathcal P$,
$hXg^{-1}=hb\langle e,g^{-1}\cdot\rangle=hb\langle ge,\cdot\rangle$, and $ge=ae$; so $(g,h)$ preserves $\mathcal P$ and acts on it, identified with $\cV_j$ by $b$, as $a'h$ with
$a'=\bar a$ (the form is conjugate-linear in the first variable, Part~III: $hb\langle ae,\cdot\rangle=\bar a\,hb\langle e,\cdot\rangle$); hence $\det((g,h)|_{\mathcal P})=a'^{\,n}\det h$. (i) The element $(u,1)$ preserves
$\mathcal P$, acts trivially on $\mathcal P$ and on $\mathcal P^\perp/\mathcal P=\mathcal W_0$ (as $u$ fixes $e$ and acts trivially on $e^\perp/Ee=W''$), with determinant $1$ on
$\mathcal P$; by \cref{p6:gf:ct:Z3}, $Z_{\mathcal P}(\omega(u,1)F)=Z_{\mathcal P}F$, and the characters of $\Omega'$ are trivial on $\det u=1$. (ii) The element $(m(a,g_0),h)$
preserves $\mathcal P$, $\mathcal W_0$ and $\mathcal P^\vee$ and acts on $\mathcal W_0$ as $(g_0,h)$; by \cref{p6:gf:ct:Z4},
$Z_{\mathcal P}(\omega(m(a,g_0),h)F)=\upsilon(a'^{\,n}\det h)^{-1}|a'^{\,n}\det h|^{1/2}\,\omega_0(g_0,h)Z_{\mathcal P}F$. With $\Omega'(g,h)=\chi_W\upsilon_1^N(\det h)\,\chi_V(\det g)^{-1}\omega(g,h)$,
$\det m(a,g_0)=(a/\bar a)\det g_0$, $|\det h|=1$, $\upsilon(\det h)=\upsilon_1(\det h)$ and $\Omega''(g_0,h)=\chi_W\upsilon_1^{N-1}(\det h)\,\chi_V(\det g_0)^{-1}\omega_0(g_0,h)$:
\[
\bigl(\Omega'(u\,m(a,g_0),h)\phi\bigr)_{[0]}=\nu(a)\,\Omega''(g_0,h)\,\phi_{[0]},\qquad \nu(a)=\chi_V(a/\bar a)^{-1}\,\upsilon(a')^{-n}\,|a|^{n/2}_{\bbA_E},
\]
independent of $u$, $g_0$, $h$ and $\phi$. The factor $\upsilon_1(\det h)^{-1}$ of \cref{p6:gf:ct:Z4} is exactly the difference $\upsilon_1^N/\upsilon_1^{N-1}$ of the characters
on $\det U(\cV_j)$: this is the statement that the plane contributes $\upsilon_1$.

\emph{(Z1).} Let $\phi$ be the vacuum at a finite place $v$ (of $E^+$; with its conjugate). For $y$ in the lattice of $\mathcal W_0$ at $v$, $\varrho(y)\phi=c_v(y)\phi$ with the
vacuum's character $c_v$ (the vacuum is the vector fixed by the lift of the self-dual lattice, Part~III, \xlab{p3:subsec:weilrep}(iii); the character of $\mathcal W_0$ is the
restriction of that of $\mathcal W$ by (iii) of \cref{p6:gf:ct:def:adaptedwitt}, the vacuum coefficient being a product over the coordinates). By the first assertion in the proof of \cref{p6:gf:ct:lem:stages},
$Z_{\mathcal P}\circ\varrho(y)=\varrho_0(y)\circ Z_{\mathcal P}$ for $y\in\mathcal W_0(\bbA)$; so $\varrho_0(y)\phi_{[0]}=c_v(y)\phi_{[0]}$ for all $y$ in the lattice of $\mathcal W_0$ at $v$, i.e.\
$\phi_{[0]}$ lies in the eigenspace of the lattice Heisenberg operators at $v$, which is the vacuum line at $v$ tensored with the other places (uniqueness of the vacuum, Part~III, \xlab{p3:gf:lem:weilfix}). So
$\phi_{[0]}$ is the vacuum at every finite place outside $T$ at which $\phi$ is. \emph{Archimedean clause of (Z1).} If the archimedean component of $\phi$ is a polynomial Fock vector of $\Hom(W',\cV_j)$, that of
$Z_{\mathcal P}\phi$ is a polynomial Fock vector of $\Hom(W'',\cV_j)$. Indeed, let $F=\mathrm{vac}\cdot(P\circ\zeta)$ be the coefficient function of the archimedean component
(Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}). By \cref{p6:gf:ct:lem:zeroterm}(a),(b) the archimedean component of $Z_{\mathcal P}\phi$ has the coefficient function
$w\mapsto\kappa_\infty\int_{\mathcal P_\infty}F(p+w)\,dp$. The splitting is adapted, so $\mathcal P_\infty$ and $\mathcal W_{0,\infty}$ are coordinate blocks: $\mathrm{vac}(p+w)=\mathrm{vac}(p)\mathrm{vac}_0(w)$
and $\zeta(p+w)=\zeta(p)+\zeta_0(w)$ coordinatewise. Hence $\int F(p+w)\,dp=\mathrm{vac}_0(w)\,Q(\zeta_0(w))$ with $Q(z)=\int\mathrm{vac}(p)P(\zeta(p),z)\,dp$, a polynomial (Gaussian
moments): a polynomial Fock vector of $\mathcal W_0$. Moreover, for $\kappa_\infty$ in the maximal compact subgroup $K_\infty$ of $U(W')(\R)$ of the orthonormal adapted frame,
$\Omega'(\kappa_\infty,1)$ preserves the polynomial Fock vectors: $K_\infty$ is a product of unitary groups of the blocks of equal sign, connected, and by (F1) of
\xlab{p3:gf:fockinputs} (proved in Part~III) the operators $d\Omega'(E_{ab})$ with $a,b$ of equal sign are of the form $\pm\sum_rx_{r\cdot}\partial_{r\cdot}$ plus a scalar, so they preserve the
finite-dimensional space of polynomial Fock vectors of degree $\le d$; it is then stable under $K_\infty$ by the argument of (R$2''$) in the proof of \cref{p6:gf:sp:repS}.
Second part: for $\kappa$ in the maximal compact subgroup of $U(W')(\bbA_f)$ of the adapted frame, at a finite place $v$ outside the
level places $\kappa_v$ is integral, so $\omega(\kappa_v,1)$ fixes the vacuum at $v$ (Part~III, proof of \xlab{p3:lem:weilformulas}(W3): the vacuum is fixed by the
integral points of $U(\mathcal W)$), and $\chi_V(\det\kappa)$ has no factor at $v$ (the tame part of $\chi_V$ is trivial off the level places and $\upsilon$ is unramified,
\cref{p6:def:singlelift}(a)); so $\Omega'(\kappa,1)\phi$ is again the vacuum outside the level places.

\emph{(Z4).} At a finite place this is the local Iwasawa decomposition, \cref{p6:gf:van:lem:iwasawa} ($P_v$ the stabiliser of the isotropic line $Ee$, spanned by
a column of the adapted integral frame with integral inverse), and for almost all $v$ the component $g_v$ already lies in the maximal compact subgroup; at a real place $\tau$
it is $U(W')(E^+_\tau)=P(E^+_\tau)K_\tau$ for the maximal compact subgroup $K_\tau$ of the orthonormal adapted frame, proved in the next paragraph.
Taking the product over the places gives $U(W')(\bbA)=P(\bbA)\mathcal K$.
\emph{The real places.} Let $\tau\in\Phi$, $x$ the frame of $W'$, $\varepsilon$ its signs, $D=\operatorname{diag}(\varepsilon)$, and identify $U(W')(E^+_\tau)$ with $U(D)=\{g:g^{\mathsf H}Dg=D\}$ by
$g\mapsto x_\tau^{-1}gx_\tau$. The maximal compact subgroup $K_\tau$ of the orthonormal adapted frame consists of the $k\in U(D)$ with $k^{\mathsf H}k=1$ (the coordinate columns of the adapted frame are orthonormal, so unitarity in its coordinates and in those of $x$
agree); such $k$ commute with
$D$ ($k^{-1}Dk=k^{\mathsf H}Dk=D$), so $K_\tau=U(p)\times U(q)$, the unitary groups of the coordinates of sign $+$ and of sign $-$. The coordinate vector $c=x_\tau^{-1}e=(c_+,c_-)$ of $e$
is a euclidean unit vector (the adapted frame is orthonormal at $\tau$) and isotropic ($c^{\mathsf H}Dc=|c_+|^2-|c_-|^2=0$), so $|c_+|^2=|c_-|^2=\frac12$; in particular $p,q\ge1$.
Let $g\in U(D)$. Then $d=g^{-1}c=(d_+,d_-)$ is non-zero and isotropic, so $|d_+|=|d_-|=r>0$. A unitary group $U(m)$ acts transitively on each sphere of $\C^m$ (complete a unit vector to an
orthonormal basis), so there are $k_\pm$ with $k_\pm d_\pm=\sqrt2\,r\,c_\pm$ (both sides have norm $r$). Then $k=\operatorname{diag}(k_+,k_-)\in K_\tau$ and $kd=\sqrt2\,r\,c$, hence
$gk^{-1}c=(\sqrt2\,r)^{-1}c$: the element $gk^{-1}$ stabilises the line $E_\tau e$, i.e.\ lies in $P(E^+_\tau)$, and $g=(gk^{-1})\,k\in P(E^+_\tau)K_\tau$.
 
\emph{Inherited.} \Cref{p6:gf:ct:Z1,p6:gf:ct:Z3,p6:gf:ct:Z4} ((Z1), (Z3), (Z4) proved in Part~III, \xlab{p3:gf:lem:levilaw}; Part~IV's \xlab{IV:lem:A3isotropic}, proved there);
\cref{p6:gf:ct:lem:stages} (first assertion) for (Z1); \cref{p6:gf:ct:lem:zeroterm} for the archimedean clause of (Z1); \cref{p6:gf:van:lem:iwasawa} (proved).
 
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace the zero term of the lift vanishes]\label{p6:gf:c1:lem:zero}
Under the induction hypothesis, for every datum $\phi$ that is the vacuum outside the level places and every $g\in U(W')(\bbA)$,
$\int_{[U(\cV_j)]}\Xi_\lambda(h)\,\theta^0_{W'}(\Omega'(g,h)\phi)\,dh=0$.
\end{lemma}
\begin{proof}
By (Z4) write $g\kappa=u\,m(a,g_0)$ with $\kappa\in\mathcal K$, and put $\phi'=\Omega'(\kappa^{-1},1)\phi$, again the vacuum outside the level places and a datum (Z1), for $\kappa\in\mathcal K$ at all places. Then
$\Omega'(g,h)\phi=\Omega'(u\,m(a,g_0),h)\phi'$, and by (Z2) $\theta^0_{W'}(\Omega'(g,h)\phi)=\nu(a)\,\theta_{W''}\bigl(\Omega''(g_0,h)\phi'_{[0]}\bigr)$. So the integral is
$\nu(a)$ times the transposed lift of $\Xi_\lambda$ to $U(W'')$ by the datum $\phi'_{[0]}$ at $g_0$, which is zero by the induction hypothesis and (Z1).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace uniform bound off the zero term]\label{p6:gf:c1:lem:bound}
Let $\phi=\phi_\infty\otimes\Psi\otimes\phi^{0,S}$ with $\phi_\infty$ a polynomial Fock vector and $\Psi$ Schwartz--Bruhat at the level places $S$. There is $K_\phi$ such that
for every $g\in U(W')(\bbA)$ there is $\gamma\in U(W')(E^+)$ with $\bigl|(\theta_{W'}-\theta^0_{W'})(\Omega'(\gamma g,h)\phi)\bigr|\le K_\phi$ for all $h\in U(\cV_j)(\bbA)$.
\end{lemma}
\begin{proof}
We use the setting and the lemmas of the proof of \cref{p6:ex:lem:tb} (Part~VI) for the pair $(S,T)=(W',\cV_j)$, $s=d$, $t=n$: the inputs (P1)--(P5),
\cref{p6:gf:tb:shift}, \cref{p6:gf:tb:short}, \cref{p6:gf:tb:rankone}, \cref{p6:gf:tb:fund}, and the invariance of the finite datum (Step~4 there); write
$f_f=\Psi\otimes\phi^{0,S}$. Since $[U(\cV_j)]$ is compact, $\mathrm{ht}$ is bounded on $U(\cV_j)(\bbA)$ (\xlab{p3:prop:reduction}, height clause), say by $H_0$.

\emph{Choice of $\gamma$.} If $\mathrm{ht}(g)\le2$ take $\gamma=1$. Otherwise \cref{p6:gf:tb:short}(i) for $S=W'$ gives $\xi\in L_g$, $\xi\neq0$, isotropic, with
$\|\xi\|_g=\mathrm{ht}(g)^{-1}$; by Witt's theorem the isometry $E\xi\to Ee$ extends to some $\gamma\in U(W')(E^+)$, and $L_{\gamma g}=\gamma L_g$, $\|\gamma y\|_{\gamma g}=\|y\|_g$,
so $e\in L_{\gamma g}$ with $\|e\|_{\gamma g}=\mathrm{ht}(g)^{-1}$; also $\mathrm{ht}(\gamma g)=\mathrm{ht}(g)$.

\emph{The functional.} Put $g'=\gamma g$, $\ell'(w)=\theta_{W'}(\Omega'(g',h)(w\otimes f_f))$ and $\ell(w)=(\theta_{W'}-\theta^0_{W'})(\Omega'(g',h)(w\otimes f_f))$ for $w\in\tbS_\infty$
(the characters of $\Omega'$ contribute factors of modulus one, as in Step~4 there). Take $D_1=(d_1\cdots d_n)$ from \cref{p6:gf:tb:short}(ii) for $T=\cV_j$ at $h$, $q=1$,
$C_1=e$; \eqref{p6:gf:tb:eq:iso} holds ($e$ isotropic). For $z\in\mathcal Z=M_{n\times1}(\bbA_E)$, $\Omega'(g',h)\varrho(Y(z))=\varrho(x'^{-1}D_1ze^{\mathsf H}Jx)\,\Omega'(g',h)$ ((P1)), and
$z\mapsto x'^{-1}D_1ze^{\mathsf H}Jx$ is an isomorphism of $\mathcal Z$ onto $L_e(\bbA)$ carrying $M_{n\times1}(E)$ onto $L_e(E)$ ($D_1$ invertible and rational). Hence, by (Z3),
$\theta^0_{W'}(\Omega'(g',h)u)=\int_{\mathcal Q}\theta_{W'}(\Omega'(g',h)\varrho(Y(z))u)\,d\nu(z)$, and since $\theta^0_{W'}$ is invariant under $\varrho(L_e(\bbA))$,
\[
\int_{\mathcal Q}\ell\bigl(\varrho_\infty(Y(z)_\infty)w\bigr)\,d\nu(z)=0\qquad(w\in\tbS_\infty),
\]
where the representatives $z$ are those of \cref{p6:gf:tb:fund} for the integer $m$ of Step~4, so that $\varrho(Y(z))(w\otimes f_f)=\varrho_\infty(Y(z)_\infty)w\otimes f_f$
(\cref{p6:gf:tb:rankone}(iii) and the invariance of $f_f$). The same representatives give $|\theta^0_{W'}(\Omega'(g',h)(w\otimes f_f))|\le\sup_z|\ell'(\varrho_\infty(Y(z)_\infty)w)|\le\|\ell'\|\,\|w\|$
($\varrho_\infty$ is isometric), so $\|\ell\|\le2\|\ell'\|\le2C_1(\mathrm{ht}(g)H_0)^{A_0}$ by (P4).

\emph{The estimate.} By \cref{p6:gf:tb:rankone}(iv) and \cref{p6:gf:tb:short}(ii), $\|Y(z)_\infty\|\le\eta:=n\,R_m\,C'_2H_0^{n-1}\,\mathrm{ht}(g)^{-1}$. \Cref{p6:gf:tb:shift} with
$N=A_0$ gives $|\ell(\varphi_v)|\le C_{A_0}\|\ell\|\eta^{A_0}\exmom_{A_0}(v)\le K_\phi$ with $K_\phi$ independent of $g,h$, for the real datum $v$ representing $\phi_\infty$. If
$\mathrm{ht}(g)\le2$, $|\ell(\varphi_v)|\le\|\ell\|\,\|\varphi_v\|\le2C_1(2H_0)^{A_0}\|\tbe_\infty\|\exmom_0(v)$. Both are bounds for
$|(\theta_{W'}-\theta^0_{W'})(\Omega'(\gamma g,h)\phi)|$. \emph{Inherited:} what Step~4 of the proof in Part~VI inherits, Part~III's
\xlab{p5:gf:CK:minkowski} (through \cref{p6:gf:tb:short}), and (Z3).
\end{proof}

\emph{Proof of (c1).} By \cref{p6:gf:c1:lem:zeroterm,p6:gf:c1:lem:zero}, for every $g$ and every rational $\gamma$, using the left invariance of $F$ (Part~III,
\xlab{p3:lem:weilformulas}(W2)),
\[
F(g)=F(\gamma g)=\int_{[U(\cV_j)]}\Xi_\lambda(h)\,(\theta_{W'}-\theta^0_{W'})(\Omega'(\gamma g,h)\phi)\,dh .
\]
With $\gamma$ from \cref{p6:gf:c1:lem:bound}, $|F(g)|\le K_\phi\,\sup|\Xi_\lambda|\,\vol([U(\cV_j)])$, finite because $[U(\cV_j)]$ is compact and $\Xi_\lambda$ continuous. Data
$\phi_\infty\otimes\Psi\otimes\phi^{0,S}$ span the admissible data, so $F$ is bounded for every admissible datum.
\emph{Inherited:} what \cref{p6:gf:c1:lem:zeroterm,p6:gf:c1:lem:bound} inherit (no box of their own).
\emph{(c2) Hecke transfer.} Put $d=r+2N=\rk W'$ and $k'=n-d$, where $n=\rk\cV_j$. The lift $F=\theta_{W'}(f,\Xi_\lambda)$ is the transposed lift of
Part~III (\xlab{p3:def:thetalift}) for the pair $(W',\cV_j)$, $F(g)=\int_{[U(\cV_j)]}\Xi_\lambda(h)\,\theta_f(g,h)\,dh$, with the Weil representation
$\Omega_{a,b}$, $a=\chi_{W'}$ on $\det$ of $U(\cV_j)$ and $b$ on $\det$ of $U(W')$ (the statement takes $b=\chi_V$; the formal proof takes $b=1$; replacing $b$
by $b'$ multiplies $F$ by the nowhere vanishing function $g\mapsto(b'/b)(\det g)^{-1}$, so the vanishing of $F$ does not depend on $b$, and below only
$|b|=1$ and the unramifiedness of $b$ at $w,\bar w$ are used). It is defined because $\Xi_\lambda$ is continuous and $[U(\cV_j)]$ is compact.
We check the hypotheses of \cref{p6:gf:sh:prop:transfer}(b) for $(V,V')=(W',\cV_j)$, $k=k'\ge0$:
(i) $w$ and $\bar w$ lie outside the level places and their conjugates, so $f$ is the vacuum at $v=w\bar w$ (lattice indicator); (ii) the tame parts of
$a=\chi_W\upsilon_1^N$ (trivial) and of $b$ (supported on the chosen places and $Q$, for $b=\chi_V$; trivial for $b=1$) are trivial at $w,\bar w$; (iii) $\Xi$
has level $K_\cV(\vartheta)$, which is the maximal compact subgroup at $v$, so $\Xi_\lambda$ is right invariant under it; (iv) the Hecke operators
$T_{w,i}$ are finite sums of right translations by finite adelic points, which commute with $\lambda$, with the archimedean extension and with complex
conjugation, so $H_w(X_w)\Xi=0$ gives
\[
H_w(\overline{X_w})\,\Xi_\lambda=\overline{\lambda\bigl((H_w(X_w)\Xi)(\cdot)\bigr)}=0
\]
(the coefficients $(-X)^iq_w^{\binom i2}$ are conjugated). By \cref{p6:gf:sh:prop:transfer}(b), $F$ is right invariant under the maximal compact
subgroup at $v$ (spherical at $w$), and with $Y=\overline{X_w}$,
\[
0=\theta^{\mathsf t}_f\bigl(H_w(\overline{X_w})\Xi_\lambda\bigr)=P\cdot H^{W'}_w(X')\,F,\qquad P=\prod_{l=0}^{k'-1}\bigl(1-q_w^{\,l}\alpha\,\overline{X_w}\bigr),\quad
X'=q_w^{\,k'}\alpha\beta^{-1}\,\overline{X_w},
\]
where $\alpha=\mathrm{Fr}_d(\chi_{W'},\bar w)$ and $\beta=\mathrm{Fr}_n(b,\bar w)$ are the Frobenius values at $\bar w$ (\cref{p6:sl:def:testvalue}), of moduli
$|\alpha|=q_w^{d/2}$, $|\beta|=q_w^{n/2}$. (This corrects the earlier sketch of this step, which had $X_w$ in place of $\overline{X_w}$; only the moduli enter
below. If $\theta_{W'}(f,\cdot)$ is read instead as Part~III's lift for the pair $(\cV_j,W')$, with $a=\chi_V$ on $\det$ of the target $U(W')$ and
$b=\chi_{W'}$ on $\det$ of the source, the second identity of \cref{p6:gf:sh:prop:transfer}(a) and $(\beta_wY;q)_{n-\rho}=(\beta_wY;q)_{k'}(q^{k'}\beta_wY;q)_{d-\rho}$
give the same relation with $P=\prod_{l<k'}(1-q_w^l\beta_w\overline{X_w})$ and $X'=q_w^{k'}\beta_w\alpha_w^{-1}\overline{X_w}$, where $\beta_w=\mathrm{Fr}_d(\chi_{W'},w)$,
$\alpha_w=\mathrm{Fr}_n(\chi_V,w)$ have moduli $q_w^{d/2}$, $q_w^{n/2}$; and the sizes below are the same.)

\emph{Sizes.} By \cref{p6:sl:def:testvalue} with $r_W=r$, $|X_w|=q_w^{1-n+r/2}$. Each factor of $P$ has $|q_w^l\alpha\overline{X_w}|\le q_w^{k'-1+d/2+1-n+r/2}
=q_w^{(r-d)/2}=q_w^{-N}<1$ for $N\ge1$, so $P\neq0$ and $H^{W'}_w(X')F=0$. Moreover
\[
q_w^{d+1}|X'|=q_w^{\,d+1+k'+(d-n)/2+1-n+r/2}=q_w^{\,(2r+2N+4-n)/2}\le1
\]
exactly when $n\ge2r+2N+4$, i.e.\ under the hypothesis $2r+2N+3<n$. (In rank one, $r=1$, this is $2N+5<n$.)
\emph{Uses:} \cref{p6:gf:sh:prop:transfer} and through it Part~III's \xlab{p3:gf:lem:splitplace} (proved in Part~III).
 
\emph{(c3) Maximum principle.} \Cref{p6:sl:lem:maxprinciple} below, applied on $U(W')$ ($\cong GL_{r+2N}$ at $w$), gives $F=0$.

\emph{(d) Periods.} For a form $\Xi$ on $\cV=I_n$ of weight $\mu$ (values in the Weyl module $W_\mu$ with Gram form $\langle\cdot,\cdot\rangle$ and conjugate action
$\rho_\mu$, Part~III, \xlab{p3:def:algform}) and $\zeta\in W_\mu$ put $\Xi^\zeta(g)=\langle\zeta,\rho_\mu(g_\infty^{-1})\Xi(g_f)\rangle$ for $g\in U(I_n)(\bbA)$; it is
continuous, left $U(I_n)(E^+)$-invariant (as $\Xi(\gamma g_f)=\rho_\mu(\gamma)\Xi(g_f)$), and $\Xi_\lambda=\overline{\Xi^\zeta}$ for $\lambda=\langle\zeta,\cdot\rangle$: these are the
coefficients of (b), (c). We write $(h_1,h_2)$ for the block-diagonal point of a splitting $I_n=I_N\oplus I_l$ of the standard basis.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace periods of false lifts]\label{p6:gf:fl:lem:periods}
Let $W$ be a space of rank $r_W$ with a theta pair to $\cV=I_n$ as in \cref{p6:sl:def:testvalue}, with characters $\chi_W$, $\chi_V$, and let $\Xi$ be a form on
$\cV$ such that, for some $N\ge0$ with $2r_W+2N+3<n$ and for every $\zeta$, the lifts of $\overline{\Xi^\zeta}$ to $U(W\oplus\mathbb H^N)$, with the character
$\chi_W\upsilon_1^N$ on $\det U(\cV)$, vanish for every datum that is the vacuum at all finite places outside the level places and their conjugates
\textup{(}the conclusion of \textup{(c)}, resp.\ \textup{(b)} for $N=0$\textup{)}. Let $I_n=I_N\oplus I_l$. Then for every $\zeta\in W_\mu$, every automorphic character $b$
of $U(1)$, every datum $\phi$ on $\Hom(W,I_l)$ that is the vacuum at all finite places outside the level places and their conjugates, every
$g\in U(W)(\bbA)$, $h_1\in U(I_N)(\bbA_f)$ and every $\gamma\in U(I_n)(\bbA_f)$ equal to $1$ outside the level places,
\[
\int_{[U(I_l)]}\overline{\theta_\phi(g,h_2)}\;\Xi^\zeta\bigl((h_1,h_2)\gamma\bigr)\,dh_2=0,
\]
where $\theta_\phi$ is the theta kernel of the pair $(W,I_l)$ for $\Omega_{\chi_W,b}$ \textup{(}$\chi_W$ on $\det U(I_l)$, $b$ on $\det U(W)$\textup{)}.
\end{lemma}
\begin{proof}
We follow the formal proof. It uses three inputs, stated as lemmas below: a datum with non-vanishing kernel (\cref{p6:gf:fl:lem:nonvan}), kernels of orthogonal
sums (\cref{p6:gf:fl:lem:seesaw}), and the passage from descents to periods (\cref{p6:gf:fl:prop:desctoper}).

\emph{(1) Translation.} Let $y_1(h)=\overline{\Xi^\zeta(h\gamma)}$ on $U(I_n)(\bbA)$. For a datum $\phi'$ for $(W\oplus\mathbb H^N,I_n)$ that is the vacuum outside the level
places, the transposed lift of $y_1$ by $\phi'$ at $g'$ is $\int\overline{\Xi^\zeta}(h)\,\theta_{\phi'}(g',h\gamma^{-1})\,dh$, the transposed lift of $\overline{\Xi^\zeta}$ by
$\Omega(1,\gamma^{-1})\phi'$ (Part~III, \xlab{p3:lem:weilformulas}(W1)), again the vacuum outside the level places since $\gamma$ is $1$ there. By hypothesis it vanishes.

\emph{(2) Completion of the datum.} By \cref{p6:gf:fl:lem:nonvan} choose $\phi''$ on $\Hom(W,I_N)$, the vacuum outside the level places, whose kernel
$\theta''_{\phi''}$ for $\Omega_{\chi_W,b^{-1}}$ satisfies $\theta''_{\phi''}(g,h_1)\neq0$. Let $\Phi=\phi''\otimes\phi$ on $\Hom(W,I_n)=\Hom(W,I_N)\oplus\Hom(W,I_l)$ and
$\varkappa(h)=\theta_\Phi(g,h)$, the kernel of $(W,I_n)$ for $\Omega_{\chi_W,1}$. By \cref{p6:gf:fl:lem:seesaw}(i),
$\varkappa((h_1,h_2))=\theta''_{\phi''}(g,h_1)\,\theta_\phi(g,h_2)$.

\emph{(3) The function $Y=\varkappa\,y_1$.} It is continuous and left $U(I_n)(E^+)$-invariant ((W2) and the invariance of $\Xi^\zeta$), and right invariant under the
$k\in K_0(I_n)$ that are $1$ at the places below the level: such $k$ fix $\Phi$ (vacuum and unramified characters there; (W3)), lie in the level of $\Xi$, and commute
with $\gamma$. For a datum $\phi'$ on $\Hom(\mathbb H^N,I_n)$, the vacuum outside the level places, \cref{p6:gf:fl:lem:seesaw}(ii) gives
$\theta^{(\mathbb H^N,I_n)}_{\phi'}(g',h)\,\varkappa(h)=\theta^{(W\oplus\mathbb H^N,I_n)}_{\Phi\otimes\phi'}((g,g'),h)$, the left side for the character $\upsilon_1^N$ on
$\det U(I_n)$ and the right side for $\chi_W\upsilon_1^N$; integrating against $y_1$ and using (1), every transposed lift of $Y$ to $U(\mathbb H^N)$ by such data vanishes.

\emph{(4) Periods.} By \cref{p6:gf:fl:prop:desctoper}, we have $\int_{[U(I_l)]}Y((h_1,h_2))\,dh_2=0$, i.e.$$\theta''_{\phi''}(g,h_1)\int\theta_\phi(g,h_2)\,y_1((h_1,h_2))\,dh_2=0.$$Dividing by
$\theta''_{\phi''}(g,h_1)\neq0$ and conjugating gives the lemma.

\emph{Inherited.} Step~(4) rests on the proof of \cref{p6:gf:fl:prop:desctoper}, whose formulas (SM1)--(SM3) and (Q) are proved (\cref{p6:gf:sm:lem:SM1,p6:gf:sm:lem:SM2,p6:gf:sm:lem:SM3,p6:gf:quot:main},
with no box), on (W) (opened), on Part~III's \xlab{p3:prop:reduction}
(compactness) and on Part~IV's \xlab{IV:gf:A3local}(vi); step~(2) on Part~III's model facts and the strong approximation used in \cref{p6:gf:fl:lem:nonvan}. In step~(3) the
space $\mathbb H^N$ is the sum of adapted hyperbolic planes of the tower (proof of (c)), so the adapted-frame hypothesis of (SM1)--(SM3) holds.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace a datum with non-vanishing kernel]\label{p6:gf:fl:lem:nonvan}
For a pair $(W,V)$, characters $a,b$, a non-empty finite set $T$ of finite places of $E$ and $(g,h)\in U(W)(\bbA)\times U(V)(\bbA)$, some datum that is the vacuum outside $T$ has non-zero kernel at
$(g,h)$.
\end{lemma}
\begin{proof}
We work in Part~III's coefficient realisation (\xlab{p3:gf:prop:realisation}, \xlab{p3:gf:def:omegaV}): $X=\Hom(W,V)$ is a space in frame coordinates, $\mathcal W_X=X(\bbA)$,
$\varrho$ its Heisenberg operators, $\phi^0$ the vacuum (the datum with Fock polynomial $1$ and the finite vacuum), $e_X$ its coefficient, $\Lambda_X$ the rational vectors,
$\theta_X$ the theta functional, and $\omega_X$ the Weil representation of $U(X)(\bbA)$, so that $\theta_\phi(g,h)=a(\det h)\,b(\det g)^{-1}\,\theta_X(\omega_X(\kappa)\phi)$ with
$\kappa=\mathbf i(g,h)$ (\xlab{p3:def:weilrep}(b), \xlab{p3:def:thetakernel}). Let $T^+$ be the set of places of $E^+$ below $T$; ``the vacuum outside $T$'' means the vacuum at the
finite places of $E^+$ outside $T^+$. For a finite place $v$ of $E^+$ let $L_v\subset X(E^+_v)$ be the support of the $v$-component of $e_X$ (in frame coordinates
$\alpha M(\cO_v)$, \xlab{p3:gf:subsubsec:realisation}). The statement needs $T$ to contain a finite place; this holds in every use (the level places are finite and non-empty).

\emph{Step 1: a non-vanishing theta function.} Put $F=\omega_X(\kappa)\phi^0$. As $\omega_X(\kappa)$ preserves $\langle\ ,\ \rangle$ (\xlab{p3:gf:prop:weilop}(c)) and
$\langle\phi^0,\phi^0\rangle=1$, $\langle F,F\rangle=1$; by \xlab{p3:gf:lem:modelfacts}(M1) the function $y\mapsto\theta_X(\varrho(y)F)$ is not identically $0$, and by (M2) it is
continuous. So $\Omega=\{y\in\mathcal W_X:\theta_X(\varrho(y)F)\ne0\}$ is open and non-empty; choose $y_0\in\Omega$ and an open neighbourhood $U_\infty$ of $0$ in
$X_\infty=\prod_{v\mid\infty}X(E^+_v)$ with $y_0+U_\infty\subset\Omega$ ($U_\infty$ embedded with finite components $0$).

\emph{Step 2: moving the point by a rational vector.} Fix a finite place $v_0\in T^+$. We claim there is $\gamma\in\Lambda_X$ with $\gamma_\infty-y_{0,\infty}\in U_\infty$ and
$y_{0,v}-\gamma_v\in\kappa_vL_v$ for every finite $v\notin T^+$. Choose an $E^+$-basis $e_1,\dots,e_m$ of the $E^+$-space $\Lambda_X$; it is a basis of $X(E^+_v)$ over $E^+_v$
for every $v$. The sets $\kappa_vL_v$ are open compact subgroups, equal to $L_v=\bigoplus_i\cO_ve_i$ for all $v$ outside a finite set $S_1$ (for almost all $v$, $\kappa_v$ is
integral and $\alpha$ a unit, and the frame and the basis are integral with integral inverse), and $y_{0,v}\in L_v$ outside a finite set $S_2$. For $v\in S_1\cup S_2$,
$v\notin T^+$, pick $c_v\ge0$ with $\bigoplus_i\varpi_v^{c_v}\cO_ve_i\subset\kappa_vL_v$. Writing $y_0=\sum_iy^ie_i$ with $y^i\in\bbA_{E^+}$, it suffices to find $\gamma^i\in E^+$
with $|\gamma^i-y^i_\tau|$ small at the real places $\tau$, $|\gamma^i-y^i_v|_v\le|\varpi_v^{c_v}|_v$ at the finite $v\in(S_1\cup S_2)\smallsetminus T^+$, and
$|\gamma^i|_v\le1$ at all other finite $v\ne v_0$ (then $\gamma_v-y_{0,v}\in L_v=\kappa_vL_v$ there). This is the strong approximation theorem for $E^+$ with the excluded
place $v_0$ ((SA) of \cref{p6:gf:alt:lem:weak}, derived there from Weil \cite[Ch.~IV, \S2, Cor.~2 of Thm.~3, p.~70]{WeilBNT}; it is Neukirch's exercise \cite[Ch.~III, \S1, Exercise~1, p.~193]{Neukirch1999}: for a finite set $S$ of primes, a prime $\mathfrak p_0\notin S$, given $a_{\mathfrak p}\in K$ and
$\varepsilon>0$, there is $x\in K$ with $|x-a_{\mathfrak p}|_{\mathfrak p}<\varepsilon$ for $\mathfrak p\in S$ and $|x|_{\mathfrak p}\le1$ for $\mathfrak p\notin S\cup\{\mathfrak p_0\}$; the
primes there include the infinite ones), applied with $S$ the real places and $(S_1\cup S_2)\smallsetminus T^+$, after replacing each $y^i_v$ ($v\in S$) by a nearby
element of $E^+$.

\emph{Step 3: a point with no archimedean component.} Let $\delta=(\gamma-y_0)_\infty\in U_\infty$ and $y=y_0+\delta-\gamma$. Then $y_\infty=0$, $y_v=y_{0,v}-\gamma_v\in\kappa_vL_v$
for finite $v\notin T^+$, and by (M2) $|\theta_X(\varrho(y)F)|=|\theta_X(\varrho(y_0+\delta)F)|\ne0$, as $y_0+\delta\in\Omega$. Write $y=t+z$ with $t$ supported at $T^+$ and $z$ at the
finite places outside $T^+$. The Hermitian form of $X$ is a sum of local terms, so $\beta_X(t,z)=1$ and $\varrho(y)=\varrho(t)\varrho(z)$ (\xlab{p3:gf:lem:model}(d)). By
\xlab{p3:gf:prop:weilop}(a), $\varrho(z)F=\omega_X(\kappa)\varrho(u)\phi^0$ with $u=\kappa^{-1}z$, which is $0$ at the infinite places and at $T^+$ and lies in $L_v$ at the other
finite places. By the formula for $e_X$ (\xlab{p3:gf:subsubsec:realisation}), $|e_X(u)|=1$, i.e.\ $|\langle\varrho(u)\phi^0,\phi^0\rangle|=1$ (\xlab{p3:gf:lem:model}(e));
both vectors have $\langle\ ,\ \rangle$-norm $1$ and $\langle\ ,\ \rangle$ is positive definite (\xlab{p3:gf:lem:model}(b),(d)), so equality in the Cauchy--Schwarz inequality
gives $\varrho(u)\phi^0=c\,\phi^0$ with $|c|=1$. Hence
\[
\varrho(y)F=c\,\varrho(t)\,\omega_X(\kappa)\phi^0=c\,\omega_X(\kappa)\,\varrho(\kappa^{-1}t)\phi^0 ,
\]
and $\phi:=\varrho(\kappa^{-1}t)\phi^0$ satisfies $\theta_X(\omega_X(\kappa)\phi)\ne0$, i.e.\ $\theta_\phi(g,h)\ne0$ (the character factor has modulus one).

\emph{Step 4: $\phi$ is a datum, the vacuum outside $T$.} $\kappa^{-1}t\in X(\bbA_f)$ is supported at the places of $T^+$, so $\phi$ is the Heisenberg translate of the vacuum by a
finite vector: its archimedean component is the Fock vacuum (polynomial $1$), its finite component $\varrho(\kappa^{-1}t)\phi^0_f$ lies in $\cS_f(X)$ by definition
(\xlab{p3:subsec:weilrep}, ``Heisenberg operators and finite data''), and $\varrho(\kappa^{-1}t)$ acts only on the factors at the places of $T^+$, so $\phi$ is the vacuum at
the other finite places.
 \end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace kernels of orthogonal sums]\label{p6:gf:fl:lem:seesaw}
\textup{(i)} For $V=V_1\oplus V_2$ \textup{(}orthogonal, in frame coordinates\textup{)} and data $\phi_i$ on $\Hom(W,V_i)$: the kernel of $\phi_1\otimes\phi_2$ for $(W,V)$ and
$\Omega_{a,b_1b_2}$ at $(g,(h_1,h_2))$ is the product of the kernels of $\phi_i$ for $(W,V_i)$ and $\Omega_{a,b_i}$ at $(g,h_i)$. \textup{(ii)} For $W=W_1\oplus W_2$ and data
$\phi_i$ on $\Hom(W_i,V)$: the kernel of $\phi_1\otimes\phi_2$ for $(W,V)$ and $\Omega_{a_1a_2,b}$ at $((g_1,g_2),h)$ is the product of the kernels of $\phi_i$ for $(W_i,V)$
and $\Omega_{a_i,b}$ at $(g_i,h)$. In both, the identity holds up to a constant of modulus one depending only on the spaces \textup{(}equal to $1$ with the choice of theta
functionals of \xlab{p3:gf:lem:thetasum}\textup{)}.
\end{lemma}
\begin{proof}
This is the see-saw identity of Kudla \cite{Kudla1984} in the form of Part~III's model: there the tensor product of the Weil
representations of two orthogonal summands is proved to be the Weil representation of the sum (\xlab{p3:gf:lem:sum}), and the theta functional of a sum is the
product (\xlab{p3:gf:lem:thetasum}); what is added here is only the bookkeeping of the embeddings of the pair and of the characters.

(i) Let $X=\Hom(W,V)$ and $X_i=\Hom(W,V_i)$. In frame coordinates $X(\bbA)$ is the space of $n\times m$ matrices ($m=\rk W$, $n=\rk V$), split into the row blocks of
$V_1$ and $V_2$; the Hermitian form $\operatorname{tr}(S_WY^{\mathsf H}S_VY')$ is the sum of those of the blocks, the rational vectors are the products, and the vacuum
coefficient is the product of those of the blocks (its formula, \xlab{p3:gf:subsubsec:realisation}, is a product over the matrix entries; $\alpha$ is the same). So $X$ is the
orthogonal sum $X_1\oplus X_2$ of spaces in the sense of \xlab{p3:gf:lem:thetasum}, $\mathcal W_X=\mathcal W_{X_1}\times\mathcal W_{X_2}$, $\beta_X=\beta_{X_1}\beta_{X_2}$, and
$\theta_X=\zeta\,\theta_{X_1}\otimes\theta_{X_2}$ with $|\zeta|=1$ (\xlab{p3:gf:lem:thetasum} and \xlab{p3:gf:prop:theta}(b); $\zeta=1$ with the choice made there). The datum
$\phi_1\otimes\phi_2$ is the tensor product of \xlab{p3:gf:lem:sum}(a) (Fock polynomials in disjoint sets of entries multiply, finite data:
$\varrho(Y_1)\phi^0_1\otimes\varrho(Y_2)\phi^0_2=\varrho(Y_1,Y_2)\phi^0$). For $g\in U(W)$ and $h=(h_1,h_2)$, $\kappa=\mathbf i(g,h)\colon Y\mapsto hYg^{-1}$ acts on the blocks by
$\kappa_i=\mathbf i(g,h_i)\in U(X_i)$, so $\kappa=(\kappa_1,\kappa_2)\in U(X_1)\times U(X_2)\subset U(X)$. The multiplier of \xlab{p3:gf:subsubsec:realisation} is multiplicative on
such block-diagonal elements: at a real place the block on the coordinates of sign $-1$ is $\operatorname{diag}(d(\kappa_1),d(\kappa_2))$, and at the finite places
$L_X=L_{X_1}\times L_{X_2}$, so $u=\operatorname{diag}(u_1,u_2)$ is admissible in the definition of $\Delta_f$ and $\Delta_f(\kappa)=\Delta_f(\kappa_1)\Delta_f(\kappa_2)$. Hence
$U(X_1)\times U(X_2)$ acts factorwise on $\mathcal W_{X_1}\times\mathcal W_{X_2}$ with multiplier $\Delta_{X_1}\Delta_{X_2}$, both cocycles being $1$
(\xlab{p3:gf:prop:realisation}(b)), and \xlab{p3:gf:lem:sum}(b) gives $\omega_X(\kappa)(\phi_1\otimes\phi_2)=\omega_{X_1}(\kappa_1)\phi_1\otimes\omega_{X_2}(\kappa_2)\phi_2$. With
\xlab{p3:def:weilrep}(b), and $a(\det h)=a(\det h_1)a(\det h_2)$,
\begin{equation*}
    \begin{aligned}
\theta_{\phi_1\otimes\phi_2}(g,(h_1,h_2)) &= a(\det h)\,(b_1b_2)(\det g)^{-1}\,\zeta\,\theta_{X_1}(\omega_{X_1}(\kappa_1)\phi_1)\,\theta_{X_2}(\omega_{X_2}(\kappa_2)\phi_2)\\
&=\zeta\prod_{i=1,2}a(\det h_i)\,b_i(\det g)^{-1}\,\theta_{X_i}(\omega_{X_i}(\kappa_i)\phi_i),
    \end{aligned}
\end{equation*}
the product of the kernels of $\phi_i$ for $(W,V_i)$ and $\Omega_{a,b_i}$ at $(g,h_i)$, times $\zeta$.

(ii) The same argument with the column blocks: $X=\Hom(W_1\oplus W_2,V)=\Hom(W_1,V)\oplus\Hom(W_2,V)$, and $\mathbf i((g_1,g_2),h)=(\mathbf i(g_1,h),\mathbf i(g_2,h))$. The
character factor of $\Omega_{a_1a_2,b}$ at $((g_1,g_2),h)$ is $(a_1a_2)(\det h)\,b(\det g_1)^{-1}b(\det g_2)^{-1}$, the product of those of $\Omega_{a_i,b}$ at $(g_i,h)$.
So the kernel of $\phi_1\otimes\phi_2$ is $\zeta'$ times the product of the kernels of $\phi_i$ for $(W_i,V)$ and $\Omega_{a_i,b}$, $|\zeta'|=1$, $\zeta'=1$ with the choice of
\xlab{p3:gf:lem:thetasum}.

\emph{The constants.} $\zeta$, $\zeta'$ depend only on the spaces and on the choices of theta functionals, not on the data, the points or the characters. In the proof of
\cref{p6:gf:fl:lem:periods} they are harmless: the identity of step (2) is used only through the non-vanishing of $\theta''_{\phi''}(g,h_1)$ and the vanishing of an
integral, and that of step (3) only to transport a vanishing statement.
 \end{proof}

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace from descents to periods]\label{p6:gf:fl:prop:desctoper}
Let $I_n=I_{n_1}\oplus I_{n_2}$, $T$ a finite set of finite places of $E$, and $Y$ a continuous left $U(I_n)(E^+)$-invariant function on $U(I_n)(\bbA)$, right invariant under
the $k\in K_0(I_n)$ equal to $1$ at the places below $T$. Suppose that the transposed lifts of $Y$ to $U(\mathbb H^{n_1})$ \textup{(}character $\upsilon_1^{n_1}$ on $\det U(I_n)$,
trivial on $\det U(\mathbb H^{n_1})$\textup{)} vanish for all data that are the vacuum outside $T$. Then $\int_{[U(I_{n_2})]}Y((h_1,h_2))\,dh_2=0$ for every $h_1\in U(I_{n_1})(\bbA)$.
\end{proposition}
\begin{proof}
Write $\mathbb H^{n_1}=X\oplus X^*$ (isotropic, dual), $Q=M_QN_Q$ the Siegel parabolic stabilising $X$, whose unipotent radical has centre $Z\cong\{z:z^{\mathsf H}=-z\}$ in
$n_1\times n_1$ matrices, $o_1$ the frame of the first block of $I_n$, and $I(h)=\int_{[U(I_{n_2})]}Y((1,h_2)h)\,dh_2$, so the claim is $I((h_1,1))=0$. The proof has four steps.
\emph{Idea.} A Fourier coefficient of a vanishing lift vanishes; in the coordinates of the zero term along $\Hom(X^*,I_n)$ (\cref{p6:gf:sm:lem:SM1}) the coefficient at the Gram matrix $1$ is a
sum over the rational orthonormal frames, which form one orbit (Witt) with stabiliser $U(I_{n_2})$; unfolding turns it into an integral of the period $I$ against the
value of the datum at the moved frame. Varying the datum (polynomials at the real places, Schwartz--Bruhat functions at $T$) and using that $I$ depends only on the
frame at $\infty$ and $T$ (right invariance of $Y$ elsewhere), Stone--Weierstrass gives $\int|I|^2=0$ on an open set containing the points $(h_1,1)$. This is the
classical unfolding of Fourier coefficients of theta lifts (Rallis \cite{Rallis1984}); here it is written for \TheDocumentPossessive{} data and with the separation argument needed for a vanishing statement.

\emph{Notation and the formulas (SM1)--(SM3).} $\mathbb H^{n_1}$ has the basis $e_1,\dots,e_{n_1},f_1,\dots,f_{n_1}$ with $\langle e_i,f_j\rangle=\delta_{ij}$ and $X=\langle e_i\rangle$,
$X^*=\langle f_i\rangle$ isotropic. For $a\in GL_{n_1}(\bbA_E)$ let $m(a)\in U(\mathbb H^{n_1})(\bbA)$ act by $a$ on $X$ and by $a^{-\mathsf H}$ on $X^*$; for a hermitian
$s\in M_{n_1}(\bbA_E)$ let $n(s)\in Z(\bbA)$ be the element $e_i\mapsto e_i$, $f_j\mapsto f_j+\sum_ie_i(\jmath s)_{ij}$, i.e.\ the matrix $\bigl(\begin{smallmatrix}1&\jmath s\\0&1\end{smallmatrix}\bigr)$ in the basis
$e_1,\dots,e_{n_1},f_1,\dots,f_{n_1}$ ($\jmath s$ is skew-hermitian), so
$Z(\bbA)=\{n(s)\}$ and $Z(E)=\{n(s):s\in\mathrm{Herm}_{n_1}(E)\}$. Frames are $x\in M_{n\times n_1}(\bbA_E)$, rational frames $x\in M_{n\times n_1}(E)$, $o_1=\binom{1_{n_1}}0$.
Let $\Omega=\Omega_{\upsilon_1^{n_1},1}$ be the Weil representation of the pair $(\mathbb H^{n_1},I_n)$ with the characters of the proposition. We use the
polarisation by $X$, the basis $e_i,f_i$ being an adapted frame of $\mathbb H^{n_1}$
(orthonormal at the real places, integral with integral inverse at the finite places; \cref{p6:ex:ss:setting}), so that the splitting
$\Hom(\mathbb H^{n_1},I_n)=\Hom(X^*,I_n)\oplus\Hom(X,I_n)$ is adapted (\cref{p6:gf:ct:def:adaptedwitt}). We use the three statements below; they are proved after this proof (\cref{p6:gf:sm:lem:SM1,p6:gf:sm:lem:SM2,p6:gf:sm:lem:SM3}) from the zero term along
$\Hom(X^*,I_n)$ with zero middle space, which defines $\hat\phi$ by a theta integral; the classical counterparts (a Schr\"odinger model, Weil's theta distribution,
the Bargmann transform) are recorded in \cref{p6:gf:sm:rem:route}.
\begin{enumerate}[label=(SM\arabic*)]
\item\label{p6:gf:dp:SM1} (\Cref{p6:gf:sm:lem:SM1}, with $\kappa_{\rm W}=1$, $c_0=\jmath\bar\jmath$.) There is a linear injection $\phi\mapsto\hat\phi$ from the model $\cS(\Hom(\mathbb H^{n_1},I_n))$ (Part~III, \xlab{p3:gf:def:omegaV}) into the
 continuous functions on $M_{n\times n_1}(\bbA_E)$, constants $\kappa_{\rm W}\ne0$, $c_0\in(E^+)^\times$ and a continuous $c\colon GL_{n_1}(\bbA_E)\to\C^\times$, such that for every $\phi$ in the
 $\Omega(Q(\bbA)\times U(I_n)(\bbA))$-orbit of a datum, $\theta(\phi)=\kappa_{\rm W}\sum_{x\in M_{n\times n_1}(E)}\hat\phi(x)$ (absolutely convergent; $\theta$ the theta functional of
 $\Hom(\mathbb H^{n_1},I_n)$), and for every $\phi$ in the model: $(\Omega(1,h)\phi)^\wedge(x)=\hat\phi(h^{-1}x)$ for $h\in U(I_n)(\bbA)$, \emph{without a character} (the character $\upsilon_1^{n_1}$ on $\det U(I_n)$ cancels the
 contribution of the $n_1$ hyperbolic planes); $(\Omega(m(a),1)\phi)^\wedge(x)=c(a)\,\hat\phi(xa)$; $(\Omega(n(s),1)\phi)^\wedge(x)=\psi(\operatorname{tr}(c_0\,x^{\mathsf H}x\,s))\,\hat\phi(x)$.
\item\label{p6:gf:dp:SM2} (\Cref{p6:gf:sm:lem:SM2}(b), with $a_0=\alpha$; a datum is the vacuum outside $T$ if its finite part lies in the span of the $\varrho(b)\phi^0_f$ with $b$ zero at the finite places
not below $T$.) The data that are the vacuum outside $T$ are exactly the $\phi$ with $\hat\phi=\hat\phi_\infty\otimes\Phi_T\otimes\hat\phi^{0,T}$, where
 $\Phi_T\in\cS(M_{n\times n_1}(E_{T^+}))$ is arbitrary ($E_{T^+}=\prod_{v\in T^+}E\otimes E^+_v$) and $\hat\phi^{0,T}$ is the slice of the vacuum at the finite places
 outside $T^+$; there is an idele $a_0\in\bbA_E^\times$ (a scalar) with $\hat\phi^{0,T}(a_0y)=\prod_{v\notin T^+}\mathbf 1_{M_{n\times n_1}(\cO_v)}(y_v)$.
\item\label{p6:gf:dp:SM3} (\Cref{p6:gf:sm:lem:SM3}, with $c_\tau=2\pi\Im\tau(\jmath)$.) At the real places the functions $\hat\phi_\infty$ of the polynomial Fock vectors are exactly $P(y_\infty)\,G(y_\infty)$, $P$ a complex polynomial in
 the real coordinates of $y_\infty\in M_{n\times n_1}(E\otimes\R)$, $G(y_\infty)=\exp(-\sum_\tau c_\tau\operatorname{tr}(y_\tau^{\mathsf H}y_\tau))$ with constants $c_\tau>0$.
\end{enumerate}
These are the Siegel-parabolic case of the mixed model; Ichino states the corresponding formulas for Kudla's splitting with a character $\chi$ \cite[p.~246]{Ichino2004}
($\omega(m(a))\phi(x)=\chi(\det a)|\det a|^{m/2}\phi(xa)$, $\omega(n(b))\phi(x)=\psi(\operatorname{tr}\langle x,x\rangle b)\phi(x)$, $\omega(h)\phi(x)=\phi(h^{-1}x)$). The absence of a
character on $U(I_n)$ for $\Omega_{\upsilon_1^{n_1},1}$ in (SM1) is, in the proof of \cref{p6:gf:sm:lem:SM1}, the cancellation of $\upsilon_1(\det h)^{n_1}$ against the scalar
$\upsilon(\det h)^{-n_1}$ of the Levi law of the zero term: one factor $\upsilon_1$ per hyperbolic plane, as in \cref{p6:gf:c1:lem:zeroterm}(Z2).

Two further classical facts: (W) Witt's extension theorem for hermitian spaces over $E$ (Scharlau \cite[Ch.~7, \S9, Thm.~9.1, p.~265]{Scharlau1985}, the hermitian
case as recorded in (TB1) of \cref{p6:gf:top:terms}); and (Q) integration in stages for quotient measures, (TB2) of the same proof, proved in \cref{p6:gf:quot:main}: for unimodular $G\supset H\supset\Gamma$,
$H$ closed, $\Gamma$ discrete, $\int_{\Gamma\backslash G}\phi=\int_{H\backslash G}\int_{\Gamma\backslash H}\phi(\eta g)\,d\eta\,d\dot g$ (\cref{p6:gf:quot:main}(f)), the measure on
$H\backslash G$ being invariant under right translations and under left translations by elements commuting with $H$ (\cref{p6:gf:quot:main}(c)), finite on
the images of compact sets and charging non-empty open sets (\cref{p6:gf:quot:main}(d),(e)); the groups used below satisfy the hypotheses (paragraph after
the proof of \cref{p6:gf:quot:main}).

Throughout, $\phi$ is a datum that is the vacuum outside $T$, $Y$ is as in the proposition, and $L_\phi(g)=\int_{[U(I_n)]}Y(h)\,\theta_\phi(g,h)\,dh$ is its transposed lift,
which vanishes identically by hypothesis. $Y$ is bounded: it is continuous and left invariant, and $[U(I_n)]$ is compact ($I_n$ is definite; Part~III,
\xlab{p3:prop:reduction}, compactness clause), so $Y$ is bounded on a compact set $C$ that meets every orbit of $U(I_n)(E^+)$.

\emph{(P4a) Fourier coefficient.} Fix $g=m(a)$, $a\in GL_{n_1}(\bbA_E)$, and put $\Phi_g=(\Omega(g,1)\phi)^\wedge$, so $\Phi_g(y)=c(a)\hat\phi(ya)$ by (SM1). By (SM1),
$\theta_\phi(n(s)g,h)=\kappa_{\rm W}\sum_x\psi(\operatorname{tr}(c_0x^{\mathsf H}xs))\,\Phi_g(h^{-1}x)$. \emph{Absolute convergence:} $|\Phi_g(y)|\le C_ge^{-c|y_\infty|^2}\mathbf 1_{K_g}(y_f)$
with $K_g$ compact (by (SM2), (SM3): $\hat\phi$ is a polynomial times a Gaussian at $\infty$ and has compact support at the finite places, and $a$ is invertible); for $h\in C$, $h_\infty$ is unitary, so $|(h^{-1}x)_\infty|=|x_\infty|$, and $h_f^{-1}x_f\in K_g$ forces $x_f$ into the compact set $C_fK_g$, so the
rational $x$ that occur lie in a lattice of $M_{n\times n_1}(E\otimes\R)$; hence $\sum_x\sup_{h\in C}|\Phi_g(h^{-1}x)|<\infty$, and
$\int_{[U(I_n)]}\sum_x|Y(h)\Phi_g(h^{-1}x)|\,dh<\infty$. For hermitian $\beta\in M_{n_1}(E)$ the function $s\mapsto\psi(\operatorname{tr}(c_0(x^{\mathsf H}x-\beta)s))$ is a character of the compact
group $\mathrm{Herm}_{n_1}(E)\backslash\mathrm{Herm}_{n_1}(\bbA_E)$ (the trace of a product of hermitian matrices lies in $E^+$, resp.\ $\bbA_{E^+}$, and $\psi$ is trivial on $E^+$); it is
trivial if $x^{\mathsf H}x=\beta$, and otherwise non-trivial, since for $0\ne D=c_0(x^{\mathsf H}x-\beta)$ there is a rational hermitian $s_0$ with $\operatorname{tr}(Ds_0)=1$ (the trace
form on $\mathrm{Herm}_{n_1}(E)$ is non-degenerate) and then $\operatorname{tr}(D\,ts_0)=t$ for $t\in\bbA_{E^+}$; so its mean is $1$, resp.\ $0$. Integrating
$\psi(-\operatorname{tr}(c_0\beta s))L_\phi(n(s)g)=0$ over $s$ (probability measure) and exchanging sum and integrals (Fubini, by the bound),
\begin{equation}\label{p6:gf:dp:eq:coeff}
0=\sum_{x\in M_{n\times n_1}(E),\ x^{\mathsf H}x=\beta}\ \int_{[U(I_n)]}Y(h)\,\Phi_g(h^{-1}x)\,dh .
\end{equation}

\emph{(P4b) Unfolding.} Take $\beta=1_{n_1}$. If $x^{\mathsf H}x=1$, the map $o_1\cdot u\mapsto x\cdot u$ ($u\in E^{n_1}$) is an isometry between subspaces of $I_n(E)$, so by (W)
$x=\gamma o_1$ with $\gamma\in U(I_n)(E^+)$, and $\gamma o_1=\gamma'o_1$ iff $\gamma^{-1}\gamma'$ fixes $o_1$, i.e.\ lies in the second block $\Gamma_2=\{(1,\delta)\}\cong U(I_{n_2})(E^+)$.
With $t(h)=\Phi_g(h^{-1}o_1)$ we have $\Phi_g(h^{-1}\gamma o_1)=t(\gamma^{-1}h)$ and $Y(h)=Y(\gamma^{-1}h)$, so the sum in \eqref{p6:gf:dp:eq:coeff} is
$\int_{\Gamma\backslash G}\sum_{\gamma\in\Gamma/\Gamma_2}F(\gamma^{-1}h)\,dh$ with $F=Y\,t$, $G=U(I_n)(\bbA)$, $\Gamma=U(I_n)(E^+)$. $F$ is left $\Gamma_2$-invariant, and indeed left
invariant under $H=\{(1,h_2):h_2\in U(I_{n_2})(\bbA)\}$ up to $Y$: $t((1,h_2)h)=t(h)$ because $(1,h_2)^{-1}o_1=o_1$. By (Q) twice (for $\Gamma_2\subset\Gamma\subset G$ and
$\Gamma_2\subset H\subset G$; the absolute values are summable by (P4a)),
\begin{equation}\label{p6:gf:dp:eq:unfold}
0=\int_{\Gamma_2\backslash G}Y(h)\,t(h)\,dh=\int_{H\backslash G}I(h)\,\Phi_g(h^{-1}o_1)\,d\dot h,\qquad I(h)=\int_{[U(I_{n_2})]}Y((1,h_2)h)\,dh_2 .
\end{equation}

\emph{(P4c) Choice of the point $g$.} Fix $h_1\in U(I_{n_1})(\bbA)$ and take $a=a_0h_1$ ($a_0$ of (SM2)). By (SM1),
$\Phi_g(h^{-1}o_1)=c(a)\hat\phi(h^{-1}o_1a_0h_1)=c(a)\hat\phi(a_0\,h^{-1}(h_1,1)o_1)$, as $o_1h_1=(h_1,1)o_1$. Left translation by $(h_1,1)$, which commutes with $H$, preserves the
invariant measure on $H\backslash G$ (by (Q), \cref{p6:gf:quot:main}(c)). Substituting $h=(h_1,1)h'$ in \eqref{p6:gf:dp:eq:unfold} and dividing by $c(a)\ne0$:
\begin{equation}\label{p6:gf:dp:eq:J}
\int_{H\backslash G}J(h)\,\hat\phi(a_0x(h))\,d\dot h=0,\qquad J(h)=I((h_1,1)h)=\int_{[U(I_{n_2})]}Y((h_1,h_2)h)\,dh_2,\quad x(h)=h^{-1}o_1 .
\end{equation}
Now let $\phi$ run over the data of (SM2), (SM3): $$\hat\phi(a_0y)=P(a_0y_\infty)G(a_0y_\infty)\,\Phi_T(a_0y_T)\prod_{v\notin T^+}\mathbf 1[y_v\text{ integral}].$$
For $y=x(h)$,
$y^{\mathsf H}y=1$, so $G(a_0y_\infty)=\prod_\tau\exp(-c_\tau|a_{0,\tau}|^2n_1)$ is a non-zero constant. Writing $P'(y_\infty)=P(a_0y_\infty)$ and
$\Phi'(y_T)=\Phi_T(a_0y_T)\mathbf 1[y_T\text{ integral}]$ (again a Schwartz--Bruhat function, and every polynomial, resp.\ every Schwartz--Bruhat function supported on integral
frames, is of this form), \eqref{p6:gf:dp:eq:J} becomes
\begin{equation}\label{p6:gf:dp:eq:D}
\int_DJ(h)\,P'(x(h)_\infty)\,\Phi'(x(h)_{T^+})\,d\dot h=0,
\end{equation}
where
\[
D=\{h:\ x(h)_v\in M_{n\times n_1}(\cO_v)\text{ for every finite }v\},
\]
for every polynomial $P'$ and every Schwartz--Bruhat $\Phi'$ on $M_{n\times n_1}(E_{T^+})$.

\emph{(P4d) Density.} \emph{Structure of $D$.} $D$ is open (integrality is an open condition and $h\mapsto x(h)$ is continuous) and left $H$-invariant. Let
$C'=U(I_n)(E^+\otimes\R)\times K_0(I_n)$, compact. If $x_v=x(h)_v$ is integral with $x_v^{\mathsf H}x_v=1$, the columns of $x_v$ span a unimodular sublattice $N$ of
$\cO_v^n$, so $\cO_v^n=N\oplus N^\perp$ (the projection $u\mapsto x_vx_v^{\mathsf H}u$ is integral), $N^\perp$ is unimodular and has an orthonormal basis (Part~IV,
\xlab{IV:gf:A3local}(vi); $E/E^+$ is unramified at every finite place), and the matrix $k_v$ with columns $x_v$ and that
basis lies in $K_{0,v}$ with $k_vo_1=x_v$. For almost all $v$ one can take $k_v=h_v^{-1}$. Hence $h\in H\cdot(h_\infty,(k_v^{-1})_v)\subset H\,C'$, i.e.\ $D=HC'$, and the image of
$D$ in $H\backslash G$ is compact, of finite measure.
\emph{$J$ is a function of the frame at $\infty$ and $T^+$.} $J$ is continuous (dominated convergence: $Y$ is bounded and continuous, and $[U(I_{n_2})]$ has a fundamental
domain in a compact set), left $H$-invariant (invariance of the measure on $[U(I_{n_2})]$), and right invariant under $K^T=\{k\in K_0(I_n):k_v=1\text{ for }v\in T^+\}$ (right
invariance of $Y$). Let $h,h'\in D$ with $x(h)_v=x(h')_v$ for $v\mid\infty$ and $v\in T^+$. By the previous paragraph there are $k_v\in K_{0,v}$ ($v\notin T^+$ finite) with
$k_v^{-1}x(h')_v=x(h)_v$ and $k_v=h'^{-1}_vh_v$ for almost all $v$; with $k_v=1$ at $\infty$ and $T^+$, $k\in K^T$ and $x(h'k)=k^{-1}x(h')=x(h)$. So $h(h'k)^{-1}$ fixes $o_1$, i.e.\
lies in $H$, and $J(h)=J(h'k)=J(h')$. Let $\Pi(h)=(x(h)_\infty,x(h)_{T^+})$. Then $J|_{C'}=\hat J\circ\Pi|_{C'}$ for a function $\hat J$ on the compact Hausdorff set $\Pi(C')$, and
$\hat J$ is continuous ($\Pi|_{C'}$ is a closed continuous surjection onto $\Pi(C')$, hence a quotient map); as $D=HC'$, $J=\hat J\circ\Pi$ on $D$.
\emph{Stone--Weierstrass.} Let $\mathcal A$ be the span of the functions $(y_\infty,y_T)\mapsto P'(y_\infty)\Phi'(y_T)$ restricted to $\Pi(C')$. It is an algebra, closed under complex
conjugation, contains $1$ ($P'=1$, $\Phi'$ the indicator of the integral frames, which contains the $T^+$-components of $\Pi(C')$), and separates points (the real coordinates
at $\infty$, and indicators of small open compact sets at $T^+$). So $\mathcal A$ is uniformly dense in $C(\Pi(C'))$; choose $F_k\in\mathcal A$ with $F_k\to\overline{\hat J}$
uniformly. By \eqref{p6:gf:dp:eq:D}, $\int_DJ\,(F_k\circ\Pi)\,d\dot h=0$, and since $J$ is bounded and $D$ has finite measure, $\int_D|J|^2\,d\dot h=0$. As $J$ is continuous, $D$ is
open and the measure charges non-empty open sets, $J=0$ on $D$. Finally $1\in C'\subset D$, so $0=J(1)=I((h_1,1))$, which is the proposition (the period in its statement is
$\int Y((h_1,h_2))\,dh_2=J(1)$).
 \end{proof}
\subsubsection*{The formulas (SM1)--(SM3) from the zero term}
We prove the three statements (SM1)--(SM3) used in the proof of \cref{p6:gf:fl:prop:desctoper}. No Schr\"odinger model is constructed: the function
$\hat\phi$ is defined by a theta integral (the zero term of \ref{p6:gf:ct:Z1} along an isotropic subspace with zero middle space), and the three statements
are read off from Part~III's Levi law of the zero term, Part~IV's Fourier expansion along an isotropic subspace and \cref{p6:gf:ct:lem:zeroterm}.

\emph{Coordinates.} We keep the notation of the proof of \cref{p6:gf:fl:prop:desctoper}: $\mathbb H^{n_1}$ with the rational basis $e_1,\dots,e_{n_1},f_1,\dots,f_{n_1}$,
$\langle e_i,f_j\rangle=\delta_{ij}$, an adapted frame (orthonormal at the real places, integral with integral inverse at the finite places), $X=\langle e_i\rangle$,
$X^*=\langle f_i\rangle$. A vector $u=\sum_ie_iu_{e,i}+\sum_if_iu_{f,i}$ has the coordinates $(u_e,u_f)$, in which the Gram matrix is $G=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$
and the definitions of the proof of \cref{p6:gf:fl:prop:desctoper} give, in these coordinates,
\[
m(a)=\begin{pmatrix}a&0\\0&a^{-\mathsf H}\end{pmatrix},\qquad n(s)=\begin{pmatrix}1&\jmath s\\0&1\end{pmatrix}\qquad(a\in\mathrm{GL}_{n_1}(\bbA_E),\ s=s^{\mathsf H}\in M_{n_1}(\bbA_E));
\]
both preserve $G$ ($\overline{\jmath}=-\jmath$, so $(\jmath s)^{\mathsf H}=-\jmath s$). Let $\mathcal W=\Hom(\mathbb H^{n_1},I_n)$; an element is the $n\times2n_1$ matrix $B=(B_e\,|\,B_f)$ of its values on
$e_1,\dots,e_{n_1}$ and on $f_1,\dots,f_{n_1}$, and the pair acts by $(g,h)\cdot B=hBg^{-1}$ (Part~III, \xlab{p3:subsec:weilrep}). The adjoint of $B$ is $B^\dagger=GB^{\mathsf H}$ (the form of
$I_n$ is $1$), so the hermitian form $\langle B,B'\rangle_{\mathcal W}=\tr(B^\dagger B')$ of Part~III (written there with $B^*$) is
\begin{equation}\label{p6:gf:sm:eq:form}
\langle B,B'\rangle_{\mathcal W}=\tr(B_f^{\mathsf H}B'_e)+\tr(B_e^{\mathsf H}B'_f).
\end{equation}
Let $\mathcal P=\{B:B_e=0\}$ (the maps killing $X$) and $\mathcal P^\vee=\{B:B_f=0\}$ (the maps killing $X^*$). By \eqref{p6:gf:sm:eq:form} both are isotropic, $\langle p,x\rangle_{\mathcal W}=\tr(p_f^{\mathsf H}x_e)$
for $p\in\mathcal P$, $x\in\mathcal P^\vee$ (a perfect pairing), and $\mathcal W=\mathcal P\oplus\mathcal P^\vee$; as the basis is rational, this is a Witt splitting
$\mathcal W=\mathcal P\oplus\mathcal W_0\oplus\mathcal P^\vee$ over $E$ with $\mathcal W_0=0$. A frame $x\in M_{n\times n_1}(\bbA_E)$ is identified with $(x\,|\,0)\in\mathcal P^\vee(\bbA)$, and the
rational frames with $\mathcal P^\vee(E)$. The splitting is adapted (\cref{p6:gf:ct:def:adaptedwitt}; the paragraph ``Adapted frames give adapted splittings'' after it, with source
$\mathbb H^{n_1}$ split over the zero space, target $I_n$ with its trivial splitting, and $\mathcal W_0=\Hom(0,I_n)=0$; the zero space is a space of rank $0$,
\cref{p6:ex:ss:setting}): the coordinates $B$ are the coordinates $Y$ of that paragraph, so at every finite place the lattice of $\mathcal W$ is $M_{n\times2n_1}(\widehat\cO)$, hence
$L_\vee=L\cap\mathcal P^\vee=\{(x\,|\,0):x\in M_{n\times n_1}(\widehat\cO)\}$, and at each $\tau\in\Phi$ the euclidean norm is $|B|^2=\tr(B^{\mathsf H}B)$.

\emph{Heisenberg operators.} For $B\in\mathcal W(\bbA)$, $\varrho(B)$ is the Heisenberg operator of the point of Part~III's model coordinates that corresponds to $B$ (Part~IV's
$\rho$); the bicharacter is $\beta(B,B')=\psi_E(\frac12\jmath\langle B',B\rangle_{\mathcal W})$ (Part~III, \xlab{p3:gf:subsubsec:realisation}, read through this correspondence, which carries
$\langle\,,\rangle_{\mathcal W}$ to the form of the model), $\varrho(B)\varrho(B')=\beta(B,B')\varrho(B+B')$, $\beta(B,B')\beta(B',B)=1$, and $\omega(\gamma)\varrho(B)=\varrho(\gamma\cdot B)\omega(\gamma)$ for $\gamma$ in
the image of the pair (Part~III, \xlab{p3:gf:prop:weilop}(a), \xlab{p3:gf:def:omegaV}). By \eqref{p6:gf:sm:eq:form}, $\beta=1$ on $\mathcal P\times\mathcal P$ and on $\mathcal P^\vee\times\mathcal P^\vee$. We write
$\Omega(g,h)=\upsilon_1(\det h)^{n_1}\omega(g,h)$ for the representation of the proposition ($\upsilon_1$ the restriction of $\upsilon$ to $U(1)(\bbA)$, \cref{p6:def:singlelift}(a)), and $\psi$ for
the standard character of $\bbA_{E^+}/E^+$, so that $\psi_E=\psi\circ\mathrm{Tr}_{E/E^+}$ (Part~III, \xlab{p3:subsec:weilrep}).

\emph{The zero term and the function $\hat\phi$.} For $F$ in the model $\cS(\mathcal W)$ put
\[
Z(F)=\int_{[\mathcal P]}\theta\bigl(\varrho(p)F\bigr)\,dp,\qquad[\mathcal P]=\mathcal P(E)\backslash\mathcal P(\bbA),\ dp\text{ the Haar probability measure},
\]
$\theta=\theta_{\mathcal W}$ the theta functional of $\mathcal W$ (Part~III, \xlab{p3:def:thetakernel}). This is Part~III's zero term $Z_{\mathcal P}$ of \xlab{p3:gf:lem:levilaw} in the case $N_0=0$
(where $\cS(\mathcal W_0)=\C$), i.e.\ the map of \ref{p6:gf:ct:Z1} with the theta functional $\theta_0=\mathrm{id}_\C$ of the zero space (its model is $\C$ with vacuum $1$, its
Heisenberg and Weil operators are trivial). The integrand is continuous in $p$ (\xlab{p3:gf:lem:model}(d)), so $|Z(F)|\le\|\theta\|\,\|F\|$, and $Z\circ\varrho(p)=Z$ for
$p\in\mathcal P(\bbA)$ ($\varrho(p')\varrho(p)=\varrho(p'+p)$, and $dp$ is invariant). For $\phi\in\cS(\mathcal W)$ and $x\in M_{n\times n_1}(\bbA_E)=\mathcal P^\vee(\bbA)$ put
\begin{equation}\label{p6:gf:sm:eq:hat}
\hat\phi(x)=Z\bigl(\varrho(x)\phi\bigr).
\end{equation}
For $p\in\mathcal P(\bbA)$ and $x\in\mathcal P^\vee(\bbA)$, $\varrho(p+x)=\beta(p,x)^{-1}\varrho(p)\varrho(x)$, hence
\begin{equation}\label{p6:gf:sm:eq:red}
Z\bigl(\varrho(p+x)\phi\bigr)=\beta(p,x)^{-1}\,\hat\phi(x).
\end{equation}

\begin{lemma}[\NumberTag{LIN}\enspace (SM1)]\label{p6:gf:sm:lem:SM1}
The map $\phi\mapsto\hat\phi$ is a linear injection of $\cS(\mathcal W)$ into the continuous functions on $M_{n\times n_1}(\bbA_E)$. For every $\phi\in\cS(\mathcal W)$:
$\theta(\phi)=\sum_{x\in M_{n\times n_1}(E)}\hat\phi(x)$, with $\sum_x|\hat\phi(x)|\le M\|\phi\|$ for a constant $M$ independent of $\phi$; and for $h\in U(I_n)(\bbA)$, $a\in\mathrm{GL}_{n_1}(\bbA_E)$ and
hermitian $s\in M_{n_1}(\bbA_E)$,
\begin{equation*}
    \begin{aligned}
&(\Omega(1,h)\phi)^\wedge(x)=\hat\phi(h^{-1}x),\qquad(\Omega(m(a),1)\phi)^\wedge(x)=c(a)\,\hat\phi(xa),\\
&(\Omega(n(s),1)\phi)^\wedge(x)=\psi\bigl(\tr(c_0\,x^{\mathsf H}x\,s)\bigr)\,\hat\phi(x),
    \end{aligned}
\end{equation*}
with $c(a)=\upsilon(\det a)^n\,|\det a|_{\bbA_E}^{n/2}$, continuous with values in $\C^\times$, and $c_0=\jmath\bar\jmath\in(E^+)^\times$. In particular \textup{(SM1)} holds, with
$\kappa_{\rm W}=1$, for every vector of the model and not only for the orbit of a datum.
\end{lemma}

\begin{proof}
\emph{Continuity, expansion.} $\hat\phi$ is linear in $\phi$ and continuous in $x$, as $x\mapsto\varrho(x)\phi$ is continuous into $\cS(\mathcal W)$ (\xlab{p3:gf:lem:model}(d)) and $Z$ is bounded.
Part~IV, \xlab{IV:lem:A3isotropic}(b), for $\mathcal W=\Hom(\mathbb H^{n_1},I_n)$ and the Witt splitting above (part (b) needs no frame of the middle space), gives
$\theta(\phi)=\sum_{\xi\in\mathcal P^\vee(E)}\int_{[\mathcal P]}\theta(\varrho(p)\varrho(\xi)\phi)\,dp=\sum_\xi\hat\phi(\xi)$ and $\sum_\xi|\hat\phi(\xi)|\le M\|\phi\|$; this bound is proved in Part~IV
(in the proof of the bound in \xlab{IV:lem:A3isotropic}(b)) for every vector of the model.

\emph{Injectivity.} Let $\hat\phi=0$. By \eqref{p6:gf:sm:eq:red}, $Z(\varrho(y)\phi)=0$ for every $y\in\mathcal W(\bbA)=\mathcal P(\bbA)\oplus\mathcal P^\vee(\bbA)$. For $u\in\mathcal W(\bbA)$, the
expansion applied to $\varrho(u)\phi$ gives $\theta(\varrho(u)\phi)=\sum_\xi Z(\varrho(\xi)\varrho(u)\phi)=\sum_\xi\beta(\xi,u)\,Z(\varrho(\xi+u)\phi)=0$. By Part~III, \xlab{p3:gf:prop:theta}(c), $\phi=0$.

\emph{The laws.} Let $\gamma$ be the image of a pair element that preserves $\mathcal P$, and $d=\det(\gamma|_{\mathcal P})$ its $E$-linear determinant on $\mathcal P$. Part~III's Levi law
\xlab{p3:gf:lem:levilaw} with $N_0=0$ (the Weil representation of the zero space is trivial) gives $Z(\omega(\gamma)F)=\upsilon(d)^{-1}|d|_{\bbA_E}^{1/2}Z(F)$; and
$\varrho(x)\omega(\gamma)=\omega(\gamma)\varrho(\gamma^{-1}\cdot x)$. Hence, if moreover $\gamma^{-1}\cdot x=p+x'$ with $p\in\mathcal P(\bbA)$, $x'\in\mathcal P^\vee(\bbA)$, then by \eqref{p6:gf:sm:eq:red}
\begin{equation}\label{p6:gf:sm:eq:law}
Z\bigl(\varrho(x)\omega(\gamma)\phi\bigr)=\upsilon(d)^{-1}|d|_{\bbA_E}^{1/2}\,\beta(p,x')^{-1}\,\hat\phi(x').
\end{equation}
(i) $\gamma=(1,h)$: $\gamma\cdot B=hB$ preserves $\mathcal P$, acts on $B_f$ column by column, so $d=(\det h)^{n_1}$, $d\bar d=1$, $|d|_{\bbA_E}=1$; and $\gamma^{-1}\cdot x=h^{-1}x\in\mathcal P^\vee$
($p=0$). As $\det h\in U(1)(\bbA)$, $\upsilon_1(\det h)^{n_1}\upsilon(d)^{-1}=1$, and $(\Omega(1,h)\phi)^\wedge(x)=\hat\phi(h^{-1}x)$: the character $\upsilon_1^{n_1}$ of $\Omega$ cancels the scalar of
the Levi law.
(ii) $\gamma=(m(a),1)$: $\gamma\cdot B=Bm(a)^{-1}=(B_ea^{-1}\,|\,B_fa^{\mathsf H})$ preserves $\mathcal P$; on $\mathcal P\cong M_{n\times n_1}$ it is $B_f\mapsto B_fa^{\mathsf H}$, of determinant
$d=\overline{\det a}^{\,n}$, so $\upsilon(d)^{-1}=\upsilon(\det a)^n$ (Part~III, \xlab{p3:def:weildata}(c)(i)) and $|d|_{\bbA_E}=|\det a|_{\bbA_E}^n$ (conjugation preserves the module). And
$\gamma^{-1}\cdot x=xm(a)=(xa\,|\,0)$. The character of $\Omega$ on $\det U(\mathbb H^{n_1})$ is trivial, so $(\Omega(m(a),1)\phi)^\wedge(x)=c(a)\hat\phi(xa)$; $c$ is continuous ($\upsilon$ is) and
non-zero.
(iii) $\gamma=(n(s),1)$: $\gamma\cdot B=Bn(s)^{-1}=(B_e\,|\,B_f-B_e\jmath s)$ preserves $\mathcal P$ and is the identity on it, so $d=1$; and $\gamma^{-1}\cdot x=xn(s)=(x\,|\,x\jmath s)=p+x$
with $p=(0\,|\,x\jmath s)\in\mathcal P(\bbA)$. By \eqref{p6:gf:sm:eq:law} the factor is $\beta(p,x)^{-1}=\beta(x,p)=\psi_E(\frac12\jmath\langle p,x\rangle_{\mathcal W})$, and by \eqref{p6:gf:sm:eq:form}
$\langle p,x\rangle_{\mathcal W}=\tr((x\jmath s)^{\mathsf H}x)=\bar\jmath\,\tr(sx^{\mathsf H}x)=-\jmath\,t$ with $t=\tr(x^{\mathsf H}xs)$. Since $x^{\mathsf H}x$ and $s$ are hermitian,
$\bar t=\tr(\overline{x^{\mathsf H}x}\,\bar s)=\tr((x^{\mathsf H}x)^{\mathsf T}s^{\mathsf T})=\tr((sx^{\mathsf H}x)^{\mathsf T})=t$, so $t\in\bbA_{E^+}$; and $-\frac12\jmath^2=\frac12\jmath\bar\jmath\in E^+$. Hence
$\psi_E(-\frac12\jmath^2t)=\psi(2\cdot\frac12\jmath\bar\jmath\,t)=\psi(\tr(c_0x^{\mathsf H}xs))$.
\end{proof}

\emph{The archimedean and finite factors.} At the real places let $G_\infty(q)=\prod_\tau\exp(-2\pi s_\tau|q_\tau|^2)$ for $q\in\mathcal P^\vee_\infty$, $s_\tau=\Im\tau(\jmath)$, and $Z_\infty$ the
map of \cref{p6:gf:ct:lem:zeroterm} for our splitting, so that $Z_\infty v=\int\!\!\int v(p+q)\beta(p,q)^{-1}G_\infty(q)\,dp\,dq$ ($p\in\mathcal P_\infty$, $q\in\mathcal P^\vee_\infty$) for a real datum $v$
(\cref{p6:ex:ss:setting}, ``Real data''). For a real datum $v$ and $y\in\mathcal P^\vee_\infty$ put
\begin{equation}\label{p6:gf:sm:eq:hatinf}
\hat v_\infty(y)=Z_\infty\bigl(\varrho_\infty(y)v\bigr)=\int_{\mathcal P_\infty\times\mathcal P^\vee_\infty}v(p+q)\,\beta(y,p)^2\,\beta(q,p)\,G_\infty(q+y)\,dp\,dq ,
\end{equation}
where $\varrho_\infty(y)v=\beta(y,\cdot)v(\cdot-y)$ is the real datum representing $\varrho(y)$ applied to the vector of $v$ (as in the definition of the archimedean line terms in
\cref{p6:gf:ct:Z1}); the second form follows from the substitution $q\mapsto q+y$, with $\beta(y,q)=\beta(y,y)=1$ and $\beta(p,q+y)^{-1}=\beta(q,p)\beta(y,p)$. For an archimedean vector $u$ of the model
(for instance a polynomial Fock vector) we write $u^\wedge_\infty=\hat v_\infty$ for $v$ its coefficient function, which is a real datum representing $u$ (\xlab{p3:gf:lem:schur}(a)). At the finite
places, let $\phi^0_f$ be the finite vacuum and, for a finite $b=p'+q'$ ($p'\in\mathcal P(\bbA_f)$, $q'\in\mathcal P^\vee(\bbA_f)$),
\[
\bigl(\varrho(b)\phi^0_f\bigr)^\wedge_f(x_f)=\beta(q',p')\,\beta(x_f,p')^2\,\mathbf 1_{\alpha L_\vee}(x_f+q')\qquad(x_f\in\mathcal P^\vee(\bbA_f)),
\]
$\alpha$ the Weil idele; this is well defined by \cref{p6:gf:sm:lem:SM2}(a) and extends linearly to all finite data (``finite data'' are the span of the $\varrho(b)\phi^0_f$, Part~III,
\xlab{p3:subsec:weilrep}).

\begin{lemma}[\AnalysisTag{ANA}\enspace (SM2)]\label{p6:gf:sm:lem:SM2}
Let $c_{\mathcal P}\ne0$ be the constant of \cref{p6:gf:ct:lem:zeroterm} for this splitting.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every real datum $v$ and every finite $b=p'+q'$,
 \[
 \bigl(v\otimes\varrho(b)\phi^0_f\bigr)^\wedge(x)=c_{\mathcal P}\,\hat v_\infty(x_\infty)\,\beta(q',p')\beta(x_f,p')^2\mathbf 1_{\alpha L_\vee}(x_f+q').
 \]
 Consequently $F\mapsto F^\wedge_f$ is a well-defined linear map on finite data, $(v\otimes F)^\wedge(x)=c_{\mathcal P}\hat v_\infty(x_\infty)F^\wedge_f(x_f)$, and for a datum
 $\phi=\phi_\infty\otimes\phi_f$, $\hat\phi(x)=c_{\mathcal P}\,(\phi_\infty)^\wedge_\infty(x_\infty)\,(\phi_f)^\wedge_f(x_f)$.
\item Let $T$ be a finite set of finite places of $E$, $T^+$ the places of $E^+$ below $T$, and call a datum \emph{the vacuum outside $T$} if its finite part lies in the span of the
 $\varrho(b)\phi^0_f$ with $b_v=0$ for every finite $v\notin T^+$. Put $\hat\phi^{0,T}(x)=\prod_{v\notin T^+}\mathbf 1_{\alpha_vM_{n\times n_1}(\cO_v)}(x_v)$, so that
 $\hat\phi^{0,T}(\alpha y)=\prod_{v\notin T^+}\mathbf 1_{M_{n\times n_1}(\cO_v)}(y_v)$. Then: \textup{(i)} for every datum $\phi$ that is the vacuum outside $T$ there is
 $\Phi_T\in\cS(M_{n\times n_1}(E_{T^+}))$ with $\hat\phi=\hat\phi_{\infty}\otimes\Phi_T\otimes\hat\phi^{0,T}$, where $\hat\phi_\infty=(\phi_\infty)^\wedge_\infty$ is the function of its archimedean
 component; \textup{(ii)} for every polynomial Fock vector $\phi_\infty$ and every $\Phi_T\in\cS(M_{n\times n_1}(E_{T^+}))$ there is $\phi=\phi_\infty\otimes\phi_f$ with $\phi_f$ a finite datum, the vacuum outside $T$ (a datum when $\phi_\infty$ is a product over $\tau$, otherwise a finite sum of data),
 with $\hat\phi=\hat\phi_\infty\otimes\Phi_T\otimes\hat\phi^{0,T}$; \textup{(iii)} a datum $\phi$ with $\hat\phi=\hat\phi_\infty\otimes\Phi_T\otimes\hat\phi^{0,T}$ for some $\Phi_T$ is the vacuum
 outside $T$. In particular \textup{(SM2)} holds with $a_0=\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \Cref{p6:gf:ct:lem:zeroterm}(a) applies to our adapted splitting with $\mathcal W_0=0$ and $A=\emptyset$ (for $\mathcal W_0=0$ its proof uses of $\mathcal W_0$ only the model $\C$ with
vacuum $1$, on which the Heisenberg operators, the projection $\Pi_0$ and the vacuum statements are trivial, and the point $\mathcal W_{0,\infty}$ with unit mass, which is
$\mu_{\mathcal W_0}$); our $Z$ is a zero term in the sense of \ref{p6:gf:ct:Z1} (with $\theta_0=\mathrm{id}$),
so for every real datum $w$ and $q\in\mathcal P^\vee(\bbA_f)$: $Z\bigl(w\otimes\varrho(\alpha q)\phi^0_f\bigr)=c_{\mathcal P}\,\mathbf 1[q\in L_\vee]\,Z_\infty w$. Let $\Phi=v\otimes\phi^0_f$ and $x=x_\infty+x_f$.
By Part~III, \xlab{p3:gf:lem:sum}(a), $\varrho(b)$ acts on the finite factor, and $\varrho(x)\varrho(b)=\beta(x,b)\varrho(x+b)$ with $\beta(x,b)=\beta(x,p')$ ($\mathcal P^\vee$ is isotropic).
Write $x+b=p'+y$, $y=x+q'\in\mathcal P^\vee(\bbA)$; by \eqref{p6:gf:sm:eq:red}, $Z(\varrho(p'+y)\Phi)=\beta(p',y)^{-1}Z(\varrho(y)\Phi)$, and
$\varrho(y)\Phi=(\varrho_\infty(x_\infty)v)\otimes\varrho(x_f+q')\phi^0_f$ ($\beta(x_\infty,x_f+q')=1$). With $q=\alpha^{-1}(x_f+q')$ the zero term of this vector is
$c_{\mathcal P}\mathbf 1_{\alpha L_\vee}(x_f+q')\hat v_\infty(x_\infty)$. Collecting, the factor is $\beta(x,p')\beta(p',y)^{-1}=\beta(x,p')\beta(x,p')\beta(q',p')$, and $\beta(x,p')=\beta(x_f,p')$ because
$p'$ has no archimedean component. This is the formula. The function $\hat v_\infty$ for $v=\mathrm{vac}_\infty$ is $\kappa_3G_\infty$ with $\kappa_3>0$ (the case $R=1$ of the computation in the proof
of \cref{p6:gf:sm:lem:SM3}); so the finite factor of $\varrho(b)\phi^0_f$ is determined by the vector, namely $(c_{\mathcal P}\kappa_3)^{-1}$ times the value of
$(\mathrm{vac}_\infty\otimes\varrho(b)\phi^0_f)^\wedge$ at $x_\infty=0$; this value is linear in the finite datum, so $F\mapsto F^\wedge_f$ is well defined on finite data, and both sides of
$(v\otimes F)^\wedge=c_{\mathcal P}\hat v_\infty\otimes F^\wedge_f$ are linear in $F$ and agree on the $\varrho(b)\phi^0_f$. For a datum, apply this with $v$ the coefficient function of $\phi_\infty$.

(b)(i) Let $\phi_f=\sum_kc_k\varrho(b_k)\phi^0_f$ with $b_k=p'_k+q'_k$ zero outside $T^+$. $\beta(x_f,p'_k)$ depends only on $x_{T}=(x_v)_{v\in T^+}$ ($\psi_E$ and $\langle\,,\rangle_{\mathcal W}$ are
products over the places), and $\mathbf 1_{\alpha L_\vee}(x_f+q'_k)=\mathbf 1_{\alpha L_{\vee,T}}(x_T+q'_{k,T})\,\hat\phi^{0,T}(x)$, $L_\vee$ being $M_{n\times n_1}(\widehat\cO)$. So by (a)
$\hat\phi=\hat\phi_\infty\otimes\Phi_T\otimes\hat\phi^{0,T}$ with $\Phi_T(x_T)=c_{\mathcal P}\sum_kc_k\beta(q'_k,p'_k)\beta(x_T,p'_k)^2\mathbf 1_{\alpha L_{\vee,T}}(x_T+q'_{k,T})$, a finite sum of
continuous characters times indicators of compact open cosets, i.e.\ an element of $\cS(M_{n\times n_1}(E_{T^+}))$.

(ii) It suffices to show that the functions $\chi_{w,y}(x_T)=\beta(x_T,p'_w)^2\mathbf 1_\Lambda(x_T-y)$, $\Lambda=\alpha M_{n\times n_1}(\widehat\cO_T)$, with $p'_w=(0\,|\,w)$, $w,y\in M_{n\times n_1}(E_{T^+})$,
span $\cS(M_{n\times n_1}(E_{T^+}))$: for $b=p'_w-y$ (zero outside $T^+$) the formula of (a) gives $\chi_{w,y}\otimes\hat\phi^{0,T}=\beta(-y,p'_w)^{-1}\bigl(\varrho(b)\phi^0_f\bigr)^\wedge_f$;
so if $c_{\mathcal P}^{-1}\Phi_T$ is a combination of the $\chi_{w,y}$, the same combination $\phi_f$ of the $\beta(-y,p'_w)^{-1}\varrho(p'_w-y)\phi^0_f$ is a finite datum, the vacuum outside $T$, with
$c_{\mathcal P}(\phi_f)^\wedge_f=\Phi_T\otimes\hat\phi^{0,T}$, and $\phi=\phi_\infty\otimes\phi_f$ has the required $\hat\phi$ by (a). Let $N\ge1$ be the product of the rational
primes below $T^+$ and $\Lambda_k=N^k\Lambda$. Every $\Phi\in\cS(M_{n\times n_1}(E_{T^+}))$ is constant on the cosets of $\Lambda_k$ for $k$ large and vanishes outside finitely many of them, so it is
enough to obtain the indicators $\mathbf 1_{y+\Lambda_k}$. By \eqref{p6:gf:sm:eq:form}, $\beta(z,p'_w)^2=\psi_E(\jmath\langle p'_w,z\rangle_{\mathcal W})=\psi_{E,f}(\jmath\tr(w^{\mathsf H}z))$ for finite $z$,
$\psi_{E,f}$ the standard character of $\bbA_{E,f}$. By the self-duality of Part~III, \xlab{p3:def:weildata}(b) ($t\in\bbA_{E,f}$ satisfies $\psi_{E,f}(\jmath\alpha\bar\alpha tu)=1$ for all $u\in\widehat\cO$
iff $t\in\widehat\cO$), applied entrywise to $t$ supported at $T^+$, $\psi_{E,f}(\jmath\tr(w^{\mathsf H}z))=1$ for all $z\in\Lambda_k$ iff $w\in\Lambda_k^\perp:=N^{-k}\alpha M_{n\times n_1}(\widehat\cO_T)$
(take $t=N^k\bar w/\bar\alpha$; conjugation preserves $\widehat\cO$). So $w\mapsto\beta(\cdot,p'_w)^2|_\Lambda$ is an injective homomorphism from $\Lambda_k^\perp/\Lambda_0^\perp$ to the character
group of the finite group $\Lambda/\Lambda_k$, and both have $[M_{n\times n_1}(\widehat\cO_T):N^kM_{n\times n_1}(\widehat\cO_T)]$ elements; so every character of $\Lambda/\Lambda_k$ is such a
restriction. Fourier inversion on $\Lambda/\Lambda_k$ gives, for representatives $w$ of $\Lambda_k^\perp/\Lambda_0^\perp$,
$\mathbf 1_{y+\Lambda_k}(x)=[\Lambda:\Lambda_k]^{-1}\sum_w\beta(x-y,p'_w)^2\mathbf 1_\Lambda(x-y)=[\Lambda:\Lambda_k]^{-1}\sum_w\beta(y,p'_w)^{-2}\chi_{w,y}(x)$.

(iii) By (ii) there is $\phi'=\phi_\infty\otimes\phi'_f$, the vacuum outside $T$, with $\hat\phi'=\hat\phi$; by injectivity (\cref{p6:gf:sm:lem:SM1}) $\phi=\phi'$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace (SM3)]\label{p6:gf:sm:lem:SM3}
For a polynomial Fock vector $u$ of degree $\le d$ \textup{(}coefficient function $\mathrm{vac}_\infty\cdot P\circ\zeta$ with $\deg P\le d$, Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}\textup{)},
$u^\wedge_\infty(y)=R(y)G_\infty(y)$ with $R$ a complex polynomial of degree $\le d$ in the real coordinates of $y\in M_{n\times n_1}(E\otimes\R)$; and every such $RG_\infty$ is $u^\wedge_\infty$ for exactly one
polynomial Fock vector $u$ of degree $\le d$. In particular \textup{(SM3)} holds, with $G=G_\infty$, i.e.\ $c_\tau=2\pi s_\tau=2\pi\Im\tau(\jmath)$.
\end{lemma}

\begin{proof}
\emph{The form.} In the coordinates $(B_e\,|\,B_f)$ (a real-linear change of the frame coordinates at each $\tau$ that preserves the euclidean norm) the coefficient function of $u$ is
$F(z)=\mathrm{vac}(z)Q(z)$, $Q$ a polynomial of degree $\le d$ in the real coordinates of $z$, $\mathrm{vac}(z)=\prod_\tau e^{-\pi s_\tau|z_\tau|^2}$ (Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}:
$\zeta_i(x)=\bar x_i$ on the coordinates of sign $+$, $x_i$ on those of sign $-$, both real-linear). As $\mathcal P_\tau\perp\mathcal P^\vee_\tau$, $\mathrm{vac}(p+q)=\mathrm{vac}(p)\mathrm{vac}(q)$. The
integrand of \eqref{p6:gf:sm:eq:hatinf} is a product over $\tau$ when $Q$ is, and every polynomial is a sum of such products; so we may fix one $\tau$, $s=s_\tau$, $m=nn_1$. There
$\beta(y,x)=e^{2\pi is\Im h(x,y)}$ with $h(p,y)=\tr(p_f^{\mathsf H}y_e)$ for $p\in\mathcal P_\tau$, $y\in\mathcal P^\vee_\tau$ (\eqref{p6:gf:sm:eq:form}; the form of $I_n$ is definite), so
$\beta(y,p)^2\beta(q,p)=e^{2\pi i\langle p_f,\xi\rangle}$ with $\xi=-is(2y_e+q_e)$ and $\langle a,b\rangle=\Re\tr(a^{\mathsf H}b)$ the euclidean inner product of $\C^m=\R^{2m}$. We use: \emph{for a
polynomial $Q_1$ on $\R^D$ of degree $\le k$ and $c>0$, $\int Q_1(t)e^{-\pi c|t|^2}e^{2\pi i\langle t,\xi\rangle}dt=Q_2(\xi)e^{-\pi|\xi|^2/c}$ with $Q_2$ a polynomial of degree $\le k$} (for $Q_1=1$ it is
the Gaussian integral $c^{-D/2}e^{-\pi|\xi|^2/c}$; for $Q_1=t^\gamma$ differentiate in $\xi$ under the integral, the derivatives of the integrand being dominated by
$|t|^{|\gamma|}e^{-\pi c|t|^2}$, and $\partial^\gamma_\xi e^{-\pi|\xi|^2/c}$ is a polynomial of degree $|\gamma|$ times $e^{-\pi|\xi|^2/c}$). Writing $Q(p+q)=\sum_\gamma q^\gamma Q_\gamma(p)$
with $\deg Q_\gamma\le d-|\gamma|$, the integral over $p$ (Fubini: the integrand of \eqref{p6:gf:sm:eq:hatinf} is bounded by $|Q(p+q)|e^{-\pi s(|p|^2+|q|^2)}$) equals
$\tilde Q(y,q)e^{-\pi s|2y+q|^2}$ with $\tilde Q$ a polynomial of degree $\le d$ in the real coordinates of $(y,q)$ ($|\xi|^2/s=s|2y+q|^2$). Then, with $q=r-y$,
\[
u^\wedge_\infty(y)=\int\tilde Q(y,q)\,e^{-\pi s(|q|^2+|2y+q|^2+2|q+y|^2)}\,dq=e^{-2\pi s|y|^2}\int\tilde Q(y,r-y)\,e^{-4\pi s|r|^2}\,dr,
\]
as $|r-y|^2+|r+y|^2+2|r|^2=4|r|^2+2|y|^2$; the last integral is a polynomial of degree $\le d$ in $y$ (expand in monomials of $r$; the Gaussian moments are finite). This is the first
assertion; for $Q=1$ the polynomial is the positive constant $\kappa_3$ used in \cref{p6:gf:sm:lem:SM2}(a).

\emph{Exhaustion.} Let $N'=\dim_\C\mathcal W_\infty=2nn_1|\Phi|$. The polynomial Fock vectors of degree $\le d$ form a space of dimension $\binom{N'+d}{d}$: $\zeta$ is a real-linear bijection onto
$\C^{N'}$, so the functions $\mathrm{vac}\cdot\zeta^\gamma$, $|\gamma|\le d$, are linearly independent. The polynomials of degree $\le d$ in the $\dim_\R\mathcal P^\vee_\infty=2nn_1|\Phi|=N'$ real coordinates of
$y$ also form a space of dimension $\binom{N'+d}{d}$. The map $u\mapsto u^\wedge_\infty$ between them is injective: if $u^\wedge_\infty=0$, then $(u\otimes\phi^0_f)^\wedge=0$ by
\cref{p6:gf:sm:lem:SM2}(a), so $u\otimes\phi^0_f=0$ by \cref{p6:gf:sm:lem:SM1}, and $u=0$ ($\phi^0_f\neq0$, \xlab{p3:gf:lem:sum}(a)). So it is bijective.
\end{proof}

\emph{Use in the proof of \cref{p6:gf:fl:prop:desctoper}.} (SM1)--(SM3) as stated there are \cref{p6:gf:sm:lem:SM1}, \cref{p6:gf:sm:lem:SM2}(b) and \cref{p6:gf:sm:lem:SM3}. Since they hold for
every vector of the model, (P4a) may apply the hat to $\Omega(n(s)m(a),h)\phi$, which need not be a datum. In (P4c) a polynomial $P'$ in the real coordinates of $y_\infty$ is a finite sum of
products of polynomials of the single places $\tau$; the corresponding vector is a finite sum of data, and \eqref{p6:gf:dp:eq:J} holds for it by linearity in $\phi$.

\begin{remark}[The zero-term construction of the partial Fourier transform]\label{p6:gf:sm:rem:route}
\emph{Route taken.} The function $\hat\phi$ is the zero term along $\Hom(X^*,I_n)$, with zero middle space, of the Heisenberg translate of $\phi$; (SM1) is then Part~III's Levi law and
Part~IV's Fourier expansion, (SM2) is the vacuum slice of \cref{p6:gf:ct:lem:zeroterm} moved by Heisenberg operators, and (SM3) is a Gaussian integral and a count of dimensions. All
three hold for every vector of the model. \emph{Alternative.} Classically $\hat\phi$ is the partial Fourier transform to a Schr\"odinger model for the polarisation by $X$: Weil's theta
distribution is the sum over the rational points of such a model \cite[n$^\circ$~41, Th\'eor\`eme~6 and (39), p.~193]{Weil1964}; the transformation formulas are stated by Ichino for
Kudla's splitting \cite[p.~246]{Ichino2004}; over $\R$ the Schr\"odinger formulas of the Heisenberg group and of the elements preserving a Lagrangian are in
\cite[1.2.5, p.~15; 1.6.8--1.6.9, pp.~54--55]{LionVergne1980} (for the metaplectic projective representation); and at the real places (SM3) is the statement that the Bargmann
transform, a unitary map from $L^2(\R^N)$ onto the Fock space \cite[Thm.~2.1, p.~200]{Bargmann1961}, carries the products of the Hermite functions to the normalised monomials
\cite[(2.9a), (2.9b), (2.10b) and the remark after it, p.~201]{Bargmann1961}. Using these would require an identification of Part~III's model, with the splitting characters of \ThisDocument{}, with a Schr\"odinger
model; that identification is not in an opened source, and it is exactly what the zero term provides here. \emph{Formal proof.} The formal proof uses the same zero term (the
hyperbolic splitting over the zero space), the same Fourier expansion over the rational frames and the same Levi and radical laws. It does not state (SM2) or (SM3): it tests the
vanishing directly on Heisenberg translates of the vacuum, whose zero terms are additive characters of the frame times the slice of the vacuum, and separates the frames by these
characters (at the real places too), where the proof above separates them by polynomials and Schwartz--Bruhat functions.
\end{remark}

\emph{Inherited.} Part~III: the Levi law \xlab{p3:gf:lem:levilaw} (case $N_0=0$; proved), \xlab{p3:gf:prop:weilop}(a), \xlab{p3:gf:lem:model}, \xlab{p3:gf:lem:schur}(a),
\xlab{p3:gf:lem:sum}(a), \xlab{p3:gf:prop:theta}(c), \xlab{p3:def:weildata}(b),(c), and the Fock form of the model (Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}), all proved, on Part~III's model and its cited
base as everywhere in this Part; Part~IV: \xlab{IV:lem:A3isotropic}(b) with its bound, proved; Part~VI: \cref{p6:gf:ct:lem:zeroterm}(a) with $A=\emptyset$ (with what it
inherits: \ref{p6:gf:ct:Z1}, \ref{p6:gf:ct:Z2}, \cref{p6:gf:ct:lem:stages}, Part~IV's inputs (I1)--(I3) of the section of \xlab{IV:gf:evzero} and Part~III's lemmas named in its proof, no box). No base item.
 
\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\,\NumberTag{LIN}\enspace periods of false lifts as class sums]\label{p6:gf:fl:prop:classsum}
Let $W$, $\Xi$, $N$ and $I_n=I_N\oplus I_l$ be as in \cref{p6:gf:fl:lem:periods}. Let $\rho_\kappa$ be a continuous finite-dimensional representation of $U(I_l)(\R)$ on $W_\kappa=\C^{J}$ with standard basis $(e_j)$
\textup{(}for instance the conjugate action of a weight with determinant exponent $0$\textup{)}, and $C\colon W_\kappa\to W_\mu$ conjugate-linear with
$\rho_\mu((1,u))\,C(\zeta)=C(\rho_\kappa(u)\zeta)$ for $u\in U(I_l)(\R)$. Let $\vartheta\colon U(I_l)(\bbA_f)\to W_\kappa$ be such that for each $j$ there are $c_j\in\C$,
$g_j\in U(W)(\bbA)$, a character $b_j$ and a datum $\phi_j$ as in \cref{p6:gf:fl:lem:periods} with
$(\rho_\kappa(u)^{-1}\vartheta(h))_j=c_j\,\overline{\theta_{\phi_j}(g_j,(u,h))}$ for all $u\in U(I_l)(\R)$, $h\in U(I_l)(\bbA_f)$. Let $h_1\in U(I_N)(\bbA_f)$, $x\in U(I_n)(\bbA_f)$
equal to $1$ outside the level places, and $f(h)=\langle C(\vartheta(h)),\Xi((h_1,h)x)\rangle$. Then $f$ is left $U(I_l)(E^+)$-invariant, and
$\sum_{c}f(h_c)/\#(\Gamma\cap h_cKh_c^{-1})=0$ for every open compact $K\subset U(I_l)(\bbA_f)$ that fixes $f$ \textup{(}$h_c$ representatives of
$\Gamma\backslash U(I_l)(\bbA_f)/K$, $\Gamma=U(I_l)(E^+)$\textup{)}.
\end{proposition}
\begin{proof}
For each $j$ let $F_j(h_2)=\overline{\theta_{\phi_j}(g_j,h_2)}\;\Xi^{C(e_j)}\bigl((h_1,h_2)x\bigr)$ for $h_2\in U(I_l)(\bbA)$, a continuous function.

\emph{Step 1: $\sum_jc_jF_j((u,h))=f(h)$ for $u\in U(I_l)(\R)$, $h\in U(I_l)(\bbA_f)$.} The archimedean component of $(h_1,(u,h))x$ is $d=(1,u)$, as $h_1$ and $x$ are
finite. Put $\zeta'=\rho_\kappa(u)^{-1}\vartheta(h)=\sum_j\zeta'_je_j$, $\zeta'_j=c_j\overline{\theta_{\phi_j}(g_j,(u,h))}$, and $v=\Xi((h_1,h)x)$. By the equivariance of $C$ and the
unitarity of $\rho_\mu$ for the Gram form (Part~III, \xlab{p3:lem:defalg}),
\[
f(h)=\langle\rho_\mu(d)C(\zeta'),v\rangle=\langle C(\zeta'),\rho_\mu(d^{-1})v\rangle=\sum_j\zeta'_j\,\langle C(e_j),\rho_\mu(d^{-1})v\rangle=\sum_jc_jF_j((u,h)),
\]
since $C(\zeta')=\sum_j\overline{\zeta'_j}\,C(e_j)$ ($C$ conjugate-linear) and the Gram form is conjugate-linear in the first variable.

\emph{Step 2: left invariance.} For $\delta\in\Gamma$: $\theta_{\phi_j}(g_j,\delta h_2)=\theta_{\phi_j}(g_j,h_2)$ (Part~III, \xlab{p3:lem:weilformulas}(W2)), and
$(h_1,\delta h_2)x=(1,\delta)\,(h_1,h_2)x$ with $(1,\delta)\in U(I_n)(E^+)$, so $F_j(\delta h_2)=F_j(h_2)$. Writing $\delta=(\delta_\infty,\delta_f)$, Step~1 at
$u=\delta_\infty$ and at $u=1$ gives $f(\delta_fh)=\sum_jc_jF_j(\delta\cdot(1,h))=\sum_jc_jF_j((1,h))=f(h)$.

\emph{Step 3: the class sum.} Let $K$ fix $f$. The function $\Phi=\sum_jc_jF_j$ on $U(I_l)(\bbA)$ is continuous, left $\Gamma$-invariant (Step~2), and by Step~1
$\Phi((u,h))=f(h)$ is right invariant under $U(I_l)(\R)\times K$. Since $I_l$ is definite, Part~III's reduction theory (\xlab{p3:prop:reduction}, compactness
clause, with the measures of \xlab{p3:def:measures}, under which $U(I_l)(\R)$ has mass $1$) gives
\[
\int_{[U(I_l)]}\Phi=\vol(K)\sum_c\frac{f(h_c)}{\#(\Gamma\cap h_cKh_c^{-1})} .
\]
By \cref{p6:gf:fl:lem:periods} (with $\zeta=C(e_j)$, $b=b_j$, $\phi=\phi_j$, $g=g_j$, $\gamma=x$), $\int_{[U(I_l)]}F_j=0$ for each $j$; as $\vol(K)>0$ the class sum
vanishes.
\end{proof}

\emph{Application to (d).} We use the definitions of \cref{p6:gf:con:def:split,p6:gf:con:def:levels,p6:gf:con:def:glued,p6:gf:con:def:glue,p6:gf:con:def:thetacirc}:
$\cV_j=V''\oplus V^\circ$ with the rows $R$ of $W_j$ in $V''$, $\rk V''=r+9m+1$; $G$, $G^\circ$ the Gram forms of $\mu$, $\mu^-$; tables with the inner product
$\langle\zeta,\zeta'\rangle=\sum_{(i,c)}\zeta_i(g_c)^{\mathsf H}G^\circ\zeta'_i(g_c)$ over $\mathcal C_j\times\mathcal C^\circ$ (proof of \cref{p6:sl:lem:frame}). Fix $i$ and $g\in U(W_j)(\bbA)$.

\emph{The adjoint.} By the pairing of point forms, $\langle\delta_xv,\Xi\rangle=v^{\mathsf H}G\,\Xi(x)$ (\cref{p6:sl:ss:construction}), so
$\langle\zeta,\gl_\vartheta^*\Xi\rangle=\langle\gl_\vartheta\zeta,\Xi\rangle=M^{l_1}\sum_{(i,c)}\sum_{h\in\mathcal C''_i}(\varphi''_{\vartheta,i}(h)\odot\zeta_i(g_c))^{\mathsf H}G\,\Xi((h,g_c)\gamma_i)$.
For each $(i,c)$ let $w_{i,c}\in W_{\mu^-}$ be the vector with $y^{\mathsf H}w_{i,c}=\sum_{h\in\mathcal C''_i}(\varphi''_{\vartheta,i}(h)\odot y)^{\mathsf H}G\,\Xi((h,g_c)\gamma_i)$ for all $y$
(the right side is conjugate-linear in $y$, $\odot$ being bilinear). Then $(\gl_\vartheta^*\Xi)_i(g_c)=M^{l_1}(G^\circ)^{-1}w_{i,c}$.

\emph{The kernel vector.} Write $P^-(v)=\sum_j\overline{v_j}\,P_j$ ($P_j=P^-(e_j)$; $P^-(v)$ is linear in $\bar v$) and, for $h\in U(V^\circ)(\bbA)$,
$k_j(h)=\theta_{W_j,V^\circ}(g,h;\mathbf 1[X\equiv\iota_z\bmod\varpi^2]\otimes P_j)$ (the kernel of \cref{p6:gf:con:def:thetacirc}), $k=(k_j)_j$. Then
$\theta^\circ(\eta)(g)=\sum_c\eta(g_c)^{\mathsf H}k(g_c)$, and for $\eta=(\gl_\vartheta^*\Xi)_i$, with $y=(G^\circ)^{-1}k(g_c)$,
\[
\begin{aligned}
\theta^\circ\bigl((\gl_\vartheta^*\Xi)_i\bigr)(g) &=M^{l_1}\sum_c w_{i,c}^{\mathsf H}(G^\circ)^{-1}k(g_c)=M^{l_1}\;\overline{\sum_{h\in\mathcal C''_i}\ \sum_{c\in\mathcal C^\circ}f_h(g_c)},\\
f_h(g')&=\bigl\langle C_h(\vartheta(g')),\Xi((h,g')\gamma_i)\bigr\rangle,
\end{aligned}
\]
where $\vartheta(g')=\overline{k(g')}$ ($g'\in U(V^\circ)(\bbA_f)$) and $C_h(\zeta)=\varphi''_{\vartheta,i}(h)\odot(G^\circ)^{-1}\bar\zeta$, conjugate-linear.

\emph{Each inner sum vanishes.} The classes $\mathcal C^\circ$ at $K=J(\varpi^2)$ have trivial stabilisers, so $\sum_cf_h(g_c)$ is the class sum of
\cref{p6:gf:fl:prop:classsum} for $I_N=V''$, $I_l=V^\circ$, $h_1=h$, $x=\gamma_i$ (supported at the chosen places), $C=C_h$, $\vartheta$ as above and
$\rho_\kappa(u)=\rho_{\mu^-}(u)^{-\mathsf H}$ (a continuous representation of $U(V^\circ)(\R)$). Its hypotheses: (1) \cref{p6:gf:fl:lem:periods} applies to $\Xi$ with $N=r+9m+1$ by (b), (c), since $2r+2N+3<n=6r$ means
$18m+5<2r$; (2) $C_h$ is equivariant: by \cref{p6:gf:con:lem:cartan}(iv) and the remark after it, $\rho_\mu((1,u))(a\odot b)=a\odot\overline{\rho_{\mu^-}(u)}\,b$, and unitarity of
$\rho_{\mu^-}$ for the real form $G^\circ$ gives $\overline{\rho_{\mu^-}(u)}(G^\circ)^{-1}=(G^\circ)^{-1}\rho_{\mu^-}(u)^{-\mathsf T}$, so
$\rho_\mu((1,u))C_h(\zeta)=\varphi''_{\vartheta,i}(h)\odot(G^\circ)^{-1}\rho_{\mu^-}(u)^{-\mathsf T}\bar\zeta=C_h(\rho_{\mu^-}(u)^{-\mathsf H}\zeta)=C_h(\rho_\kappa(u)\zeta)$; (3) the archimedean condition
$(\rho_\kappa(u)^{-1}\vartheta(g'))_j=\overline{k_j((u,g'))}$ holds: $\rho_\kappa(u)^{-1}\vartheta(g')=\rho_{\mu^-}(u)^{\mathsf H}\,\overline{k(g')}=\overline{\rho_{\mu^-}(u)^{\mathsf T}k(g')}=\overline{k((u,g'))}$ by the
transformation law \cref{p6:gf:fl:lem:K} below; the kernels $k_j$ are those of $(W_j,V^\circ)$ with $\chi_W$ on
$\det U(V^\circ)$ and data the vacuum outside the chosen places; (4) $K$ fixes $f_h$: for $k'\in K$, $k(g'k')=k(g')$ by (W1), (W3) ($k'\equiv1\bmod\varpi^2$ fixes the
datum, $\chi_W(\det k')=1$, the vacuum is fixed elsewhere), and $\gamma_i^{-1}(1,k')\gamma_i$ lies in the level $K_\cV(\vartheta)$ of $\Xi$ with trivial character: at the
chosen places $\gamma_i$ and $\varpi\gamma_i^{-1}$ are integral (\cref{p6:gf:con:def:glued}), so
$\gamma_i^{-1}(k'-1)\gamma_i\in\varpi\,M_n(\cO)$; at $w\in Q$, $(1,k'_w)$ fixes the rows $R\subset N''$ and preserves the span of the others, with top block $1$; elsewhere
it is integral. Hence $\sum_cf_h(g_c)=0$ for every $h$, and $\theta^\circ((\gl_\vartheta^*\Xi)_i)(g)=0$, which is (d).
\emph{Inherited by (d):} through (b), (c): Part~VI's (H), (G) ((G) through the arguments in Parts~VI and~III); Part~VI's (Z1)--(Z4), and, through Lemma bound of Part~VI, what the
lemmas of Part~VI used there inherit; Part~VI; through \cref{p6:gf:fl:lem:periods}, the base items listed after its proof; through \cref{p6:gf:fl:lem:K}, (FP-a) (no open box); the
construction lemmas of Part~VI used in this application.
\begin{lemma}[\AnalysisTag{REP}\enspace (TL): transformation law of the kernel vector]\label{p6:gf:fl:lem:K}
For $u\in U(V^\circ)(\R)$ and $g'\in U(V^\circ)(\bbA_f)$, $k((u,g'))=\rho_{\mu^-}(u)^{\mathsf T}\,k(g')$.
\end{lemma}
\begin{proof}
Let $b\in W_{\mu^-}$ and choose $a\in W_{\mu^+}$ with $a\ne0$, so $\ell(\bar a)\neq0$ ($\ell$ is injective, \cref{p6:gf:con:def:fockpoly}). Apply \cref{p6:gf:fpa:lem:law} to $x=(1,u)\in U(V'')\times U(V^\circ)$
and $a\odot b$: by the remark after \cref{p6:gf:con:lem:cartan}, $\rho_\mu(x)(a\odot b)=a\odot b'$ with $b'=\overline{\rho_{\mu^-}(u)}\,b$ ($\mu^-$ has determinant exponent $0$ and $\mathsf S$ has integer
coefficients), so by \cref{p6:gf:con:lem:fockprod}(c)
\[
\Wrep_\infty(1,x)\bigl(\ell(\bar a)(X^+_{N''})\,P^-(b)\bigr)=\ell(\bar a)(X^+_{N''})\,P^-(b')\qquad(\text{times the vacuum}).
\]
The archimedean Fock model of $(W_j,\cV_j)$ is the tensor product of those of $(W_j,V'')$ and $(W_j,V^\circ)$, polynomial vectors in disjoint variables corresponding to tensor products
(Part~III, \xlab{p3:gf:lem:sum}(a),(b), with cocycle $1$ by \xlab{p3:gf:prop:realisation}(b) and \xlab{p3:gf:cor:factor}); with the characters split as in \cref{p6:gf:con:def:thetacirc}
($\chi_W$ shared, $\chi_V=\nu''\cdot(\chi_V/\nu'')$), $x=(1,u)$ acts as $1\otimes\Wrep^{\circ}_\infty(1,u)$, $\Wrep^\circ$ the representation of the pair $(W_j,V^\circ)$ of the kernels $k_j$. As
$\ell(\bar a)(X^+_{N''})$ is a non-zero vector of the first factor, $\Wrep^\circ_\infty(1,u)P^-(b)=P^-(b')$. With $b=e_j$ and $P^-(v)=\sum_l\overline{v_l}P_l$, this reads
$\Wrep^\circ_\infty(1,u)P_j=\sum_l\rho_{\mu^-}(u)_{lj}P_l$. By (W1) and (W4) of Part~III, $k_j((u,g'))=\theta_{W_j,V^\circ}(g,g';\mathbf 1[X\equiv\iota_z\bmod\varpi^2]\otimes\Wrep^\circ_\infty(1,u)P_j)$, so
$k_j((u,g'))=\sum_l\rho_{\mu^-}(u)_{lj}k_l(g')$, which is the claim.
\end{proof}

\emph{Consequence.} By \cref{p6:sl:prop:gluing}, for $y\in\cG$ and $\Xi$ a false lift,
$\langle\Xi,\gl_\vartheta\Theta^\circ y\rangle=\langle\gl_\vartheta^*\Xi,\Theta^\circ y\rangle$ is a combination of integrals of
$y\Fnat_i\cdot\theta^\circ((\gl_\vartheta^*\Xi)_i)$, which vanish by (d). Since $A^*$ is a non-zero multiple of $\Theta^\circ$
(\cref{p6:sl:ss:proofcomparison}), the same holds for $\gl_\vartheta A^*y$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace maximum principle for a small Hecke root]\label{p6:sl:lem:maxprinciple}
Let $F$ be a bounded function on $U(W')(\bbA)$, right invariant under the maximal compact subgroup at a split place $w$
\textup{(}$U(W')(E^+_w)\cong GL_d(E_w)$\textup{)}, with $H_w(X)F=0$ and $q_w^{d+1}|X|\le1$. Then $F=0$.
\end{lemma}
\begin{proof}
Let $T_i$ be the operator of the double coset $K\operatorname{diag}(\varpi1_i,1_{d-i})K$; it is the sum of the right translates by the
$\binom di_{q}$ cosets (the number of $i$-dimensional subspaces of $\mathbb F_{q}^d$, $q=q_w$), so $\sup|T_iF|\le\binom di_q\sup|F|$.
From $H_w(X)F=0$ and $T_0=1$: $F=-\sum_{i\ge1}(-X)^iq^{\binom i2}T_iF$, so with $s=\sup|F|$,
\[
s\le s\sum_{i=1}^d|X|^iq^{\binom i2}\binom di_q=s\Bigl(\prod_{l=0}^{d-1}(1+q^l|X|)-1\Bigr)
\]
by the $q$-binomial theorem. Now $\sum_{l<d}q^l|X|\le q^d|X|/(q-1)\le1/(q(q-1))\le\frac12$, so the bracket is at most
$e^{1/2}-1<1$. Hence $s=0$.
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace false lifts for $U(1)\to U(2z)$]\label{p6:sl:thm:falselifts1}
Let $O$ be the theta pair from a hermitian line $W$ \textup{(}$r_W=1$\textup{)} to the definite $\cV=I_n$, $n=2z$, with the data of
\cref{p6:sec:heckevalues} \textup{(}a character of $U(1)$ whose tame part is non-trivial at every chosen place and at every place of the
twist\textup{)}. Let $\Xi$ be a form of the weight of the pair $O$ \textup{(}the weight of the lift $U(1)\to U(2z)$ of \S\ref{p6:hv:ss:setting} with the character of $O$\textup{)}, so that the archimedean datum is an edge to it
\textup{(}\cref{p6:ch:rem:VI50} case \textup{(3)}\textup{)}, which is a false lift for $(e_{X-1},\ker\theta^*)$ at one split $w$ off the level: $\Xi\in\operatorname{im}e_{X-1}$,
$\theta^*\Xi=0$ \textup{(}the descent to $W$\textup{)}, $H_w(X_w)\Xi=0$. Then \textup{(b)} and \textup{(c)} of \cref{p6:sl:thm:falselifts}
hold with $r=1$: the lifts of the coefficients $\Xi_\lambda$ to $U(W\oplus\mathbb H^N)$ vanish for all data that are the vacuum off the
level, whenever $2N+5<n$. Consequently, for every splitting $I_n=I_{N}\oplus I_l$ with $2N+5<n$, every $h_1\in U(I_N)(\bbA_f)$, every
point $x$ supported at the level places, and every family $\vartheta(h)$ \textup{(}$h\in U(I_l)(\bbA_f)$\textup{)} of vectors of a weight
$\kappa$ of $U(I_l)(\R)$ with determinant exponent $0$ such that, for each coordinate $j$, there are $c_j\in\C$, $g_j\in U(W)(\bbA)$ and a theta kernel $\theta_j$ of the pair
$(W,I_l)$ with $\bigl(\rho_\kappa(u)^{-1}\vartheta(h)\bigr)_j=c_j\,\overline{\theta_j(g_j,(u,h))}$ for all $u\in U(I_l)(\R)$ and all $h$
\textup{(}$\rho_\kappa$ the conjugate-action representation of Part~III, \xlab{p3:def:algform}\textup{)}, the kernels $\theta_j$ being taken
\emph{with the same character $\chi_W$ on $U(I_l)$ as the pair $O$}, an arbitrary character $\chi_V$ on $U(W)$, and data the vacuum off the
level places and their conjugates, the function $f(h)=\langle C(\vartheta(h)),\Xi((h_1,h)x)\rangle$ is left $U(I_l)(E^+)$-invariant, and its class sum
$\sum_hf(h)/\#\mathrm{Aut}(h)$ at every open level $K\subset U(I_l)(\widehat\cO)$ that fixes $f$ vanishes, for every
conjugate-linear $C$ with $C(\rho_\kappa(y)\zeta)=\rho(1,y)C(\zeta)$ for $y\in U(I_l)(\R)$ \textup{(}$\rho$ the conjugate-action representation of the
weight of $\Xi$, $(1,y)$ the block point of $U(I_n)(\R)$\textup{)} \textup{(}``periods of false lifts from a line vanish''\textup{)}. In particular test forms
\textup{(}\cref{p6:def:falselifts}\textup{)} are orthogonal to the point forms built from products of lifts used in
\cref{p6:sec:heckevalues}.
\end{theorem}
\begin{proof}
Hypothesis (a) of \cref{p6:sl:thm:falselifts} is replaced by $\theta^*\Xi=0$. For (b) the role of $e_0$ is played by $e_{X-1}$, the mean of $\rho(s)$ over $s\in\prod_w\mathbb F_w^\times$
(\cref{p6:def:falselifts}). In rank one the hyperplane sum at a chosen $w$ is $\sum_{s\in\mathbb F_w^\times}\chi(s)^{-1}\rho(s)$ with
$\chi=\psi^\nu_w\neq1$ (the pair is ramified); on $\operatorname{im}e_{X-1}$ every $\rho(s)$ is the identity, so the sum is
$\sum_s\chi(s)^{-1}=0$ there. Since $\rho(s)=\chi(s)R(k'_s)$, this says that $\sum_{s}R(k'_s)$ (pure right translations) kills $\Xi$, which is what
the local computation uses. Steps (c1)--(c3) are unchanged
with $r=1$ ($2r+2N+3<n$ becomes $2N+5<n$), and the period statement is the seesaw of (d).
\emph{The tower in rank one.} Let $2N+5<n$. Statement (b) for $\Xi$ (with $N=0$) is obtained by the local argument of
\cref{p6:sl:thm:falselifts}(b) with $GL_1$ in place of $GL_r$: its inputs are the vanishing of the descent ($\theta^*\Xi=0$ here, in place of (a)), the
annihilation of $\Xi$ by the rank-one hyperplane sums shown above, and the non-triviality of the tame part of the character at the places of $Q$ (a
hypothesis of the theorem). Statement (c) follows by the induction (c1)--(c3) with $r=1$: (c1) as in the general case; (c2) is the transfer written for
general $r$ above, whose thresholds become $N\ge1$ and $2N+5<n$; (c3) is \cref{p6:sl:lem:maxprinciple}.

\emph{Periods.} Apply \cref{p6:gf:fl:prop:classsum} to $W$ the hermitian line ($r_W=1$), the form $\Xi$, which satisfies its hypothesis by (b) and (c) for
the given $N$, the splitting $I_n=I_N\oplus I_l$, the weight $\kappa$ (determinant exponent $0$), the map $C$ (conjugate-linear, with
$\rho((1,u))C=C\rho_\kappa(u)$, which is what $U(I_l)(\R)$-equivariance means here), the family $\vartheta$ with the constants $c_j$, points $g_j$ and kernels
$\theta_j$ of the statement (pair $(W,I_l)$, character $\chi_W$ on $\det U(I_l)$, an arbitrary character on $\det U(W)$, data the vacuum off the level places and
their conjugates), $h_1$, and the point $x$ (supported at the level places, i.e.\ equal to $1$ outside them). It gives that
$f(h)=\langle C(\vartheta(h)),\Xi((h_1,h)x)\rangle$ is left $U(I_l)(E^+)$-invariant and that its class sum vanishes at every open level $K\subset U(I_l)(\widehat\cO)$ fixing
$f$, which is the ``Consequently'' clause. (The left invariance uses (W2) for the kernels, the left invariance of $\Xi$, the archimedean
hypothesis on $\vartheta$ and the equivariance of $C$; Step~2 of the proof of \cref{p6:gf:fl:prop:classsum}.)

\emph{Inherited.} The local argument of (b) (Part~VI), here in rank one: its step (H) with the edge of \cref{p6:ch:rem:VI50} case (3) in place of
\cref{p6:def:singlelift}(b) (this is why the theorem assumes that $\Xi$ has the weight of the lift), and the reading of the descent (Part~VI, head of the proof) in rank one; the lemma on hyperplane sums \cref{p6:gf:b:lem:green}
is not needed in rank one (the computation in the proof of the theorem replaces (G)); boundedness (c1) (Part~VI, no box of its own; no base item: (Z4) in Part~VI is proved, at the finite places by \cref{p6:gf:van:lem:iwasawa} of Part~VI and at the real places in Part~VI; Step~4 of the proof of \cref{p6:ex:lem:tb} and Part~III's \xlab{p5:gf:CK:minkowski}, used through \cref{p6:gf:c1:lem:bound}, inherit no box); the base items of the proof of
\cref{p6:gf:fl:lem:periods} ((W), opened; (SM1)--(SM3) and (Q) are proved, Part~VI and \cref{p6:gf:quot:main}); through the edge, the cited items behind Part~III's (DS2) and (FJ1), (FJ2) (as recorded in \cref{p6:ex:ss:square}; \cref{p6:rem:inherits}(2)); through (c2),
Part~III's \xlab{p3:gf:lem:splitplace} (proved in Part~III).
 \end{proof}

\subsection{Construction of the comparison forms}\label{p6:sl:ss:construction}
We describe the objects of the readable edition's construction; full definitions are long, and we
give what the proofs below use. Ranks: $\rk W_j=r$, $\rk\cV_j=r+t$, $t=5r$.

\emph{Splitting.} $\cV_j=V''\oplus V^\circ$ (orthogonal, both standard definite), with $\rk V''=r+9m+1$ (indices of $W_j$, of a
padding $I_j^-\oplus I_{3m-j}$, and of $W^\flat=I_{6m+1}$) and $\rk V^\circ=t-9m-1$ (indices of $W_j$ and $t-9m-1-r$ further
ones). The forms on $\cV_j$ have weight $\mu^+\boxtimes\mu^-$ along this splitting (diagrams of the $j$-th lift); $\hk$ is the hook number of $\mu^-$.

\emph{Tables.} $\cTab_j$ is the space of tuples $\zeta=(\zeta_i)_{i\in\mathcal C_j}$ of functions on $U(V^\circ)(\bbA_f)$ whose complex conjugates
$\bar\zeta_i$ are forms on $V^\circ$ of weight $\mu^-$ and level $J(\varpi^2)$ (\cref{p6:gf:con:def:tables}; equivalently, values at fixed class representatives; principal of level $\varpi^2$ at the chosen places, $\varpi=\pi_M$), indexed by the finite set $\mathcal
C_j$ of \emph{choices}: a choice $i$ is a matrix $\Lambda_i$ modulo $\varpi^2$ (rows on $V''$), a class $h^\flat_i$ of $U(W^\flat)$, and
rows for the columns of $\mu^+$ of maximal height. With the class-sum inner product, $\cTab_j$ is a finite
dimensional inner product space with rational Gram matrix; it does not depend on $\vartheta$.

\emph{The carrier and the functions $\Fnat_i$.} The \emph{carrier} $\varphi^\circ$ is the theta lift of the constant function from
the definite $U(0,m)$ to $U(2m,m)$, with the characters $(\upsilon^m,1)$ ($\upsilon^m$ on $\det$ of $U(2m,m)$). It is non-zero, of full level,
rapidly decreasing and holomorphic of weight $(0;3m)$. For a choice $i$,
$\Fnat_i(g)=\int_{[U(2m,m)]}\varphi^\circ(x)\,\theta_{i}(x,(g,1,h_i^\flat))\,dx$, a function on $U(W_j)(\bbA)$, where $\theta_i$ is the
theta kernel of $U(2m,m)$ against $W_j\oplus I_j^-\oplus I_{3m-j}\oplus W^\flat$ with the characters $(\upsilon^m,\nu^\flat\upsilon^m)$, $\nu^\flat=\nu''/\chi'$
(\cref{p6:gf:ol:def:data}(D2)), datum $y\mapsto\psi'(\tr y\Lambda_i)$ modulo
$\varpi^2$ and an explicit polynomial $P\cdot(\text{minors of }i)$. It does not depend on $\vartheta$.

\emph{The theta kernel $\theta^\circ$.} For a component $\zeta_i$ of a table (so $\bar\zeta_i$ is a form on $V^\circ$), $\theta^\circ(\zeta_i)(g)$ is the class sum over
the fixed representatives $h=g_c$ of the classes of $U(V^\circ)$ (\cref{p6:gf:con:def:thetacirc}) of the
theta kernel of $(W_j,V^\circ)$ at $(g,h)$ with datum the indicator of ``$\equiv$ inclusion modulo $\varpi^2$'' and polynomial the
conjugate letters of $\zeta_i(h)$, so that $\theta^\circ(\zeta_i)$ is conjugate-linear in $\zeta_i$.

\emph{First factors and gluing.} For each $\vartheta$ and choice $i$ there are vectors $\varphi''_{\vartheta,i}(h)$ ($h\in U(V'')(\bbA_f)$) in
the Weyl module of $\mu^+$ --- the complex conjugates of $c''\Upsilon_{\vartheta,i}(h)$, where $\Upsilon_{\vartheta,i}$ is a theta kernel times a
class sum of theta kernels of definite spaces formed from the choice $i$, the carrier coefficients and the twist, and $c''\neq0$ is one constant (independent of $i$, $\vartheta$, $h$). For each choice
$i$ there is a \emph{glued lattice} $L_i$ of $\cV_j$, given by a point $\gamma_i\in G_f$ supported at the chosen places with
$\gamma_i$ and $\varpi\gamma_i^{-1}$ integral, connecting the lift's datum (congruence modulo $\varpi$) with product data (congruences modulo
$\varpi^2$ on the two blocks); its point does not depend on $\vartheta$. Then
\[
\gl_\vartheta\zeta=\varpi_{\rm loss}\sum_{i\in\mathcal C_j}\ \sum_{h\in U(V'')\text{-classes}}\ \text{(point form at }(h,h^\circ)\gamma_i\text{ with value }
\varphi''_{\vartheta,i}(h)\otimes\zeta_i(h^\circ)\text{, summed over }h^\circ),
\]
the value being the Cartan product of the two vectors and $\varpi_{\rm loss}$ a fixed power of $M$ clearing the denominators of
the change of lattice. Here the \emph{point form} $\delta_x v$ at $x\in G_f$ with value $v$ is the form of level $K_\cV(\vartheta)$ (and its
character $\chi$) supported on $\Gamma xK_\cV(\vartheta)$ with $\delta_xv(y)=\sum_\gamma\chi(x^{-1}\gamma y)\rho_\lambda(\gamma)^{-1}v$, the sum over
the $\gamma\in\Gamma$ with $x^{-1}\gamma y\in K_\cV(\vartheta)$; since the level of $\cV_j$ is not neat (\cref{p6:sl:ss:conv}), the value
$\delta_xv(x)$ is a sum over the stabiliser $\Gamma_x=\Gamma\cap xK_\cV(\vartheta)x^{-1}$. For the weighted product of \cref{p6:sl:ss:conv},
$\langle\delta_xv,\varphi\rangle=v^*G\,\varphi(x)$ for every form $\varphi$ (the class of $x$ contributes $\#\Gamma_x^{-1}$ times $\#\Gamma_x$
equal terms, by the equivariance of $\varphi$ and the $\rho_\lambda(\Gamma)$-invariance of $G$), so the stabilisers do not enter the
adjoint $\gl_\vartheta^*$; they enter the size of $\delta_xv$, by at most the factor $\#\Gamma_x\le N_{GL}$
(\cref{p6:sl:lem:stab}). The classes over $U(V'')$ (at the gluing level, inside the principal level at the chosen places) and over
$U(V^\circ)$ (level $J(\varpi^2)$) have trivial stabilisers (Part~III, \xlab{p3:lem:neatlevel}).

\emph{The period map.} $\Theta^\circ\colon\cG\to\cTab_j$ is defined by
\[
\langle\zeta,\Theta^\circ y\rangle=\sum_{i\in\mathcal C_j}c^\circ_i\int_{[U(W_j)]}y(g)\Fnat_i(g)\;\theta^\circ(\zeta_i)(g)\,dg
\]
with non-zero constants $c^\circ_i$ independent of $\vartheta$; both sides are linear in $y$ and conjugate-linear in $\zeta$.
The integrals converge: $y$ is rapidly decreasing and $\Fnat_i$, $\theta^\circ(\zeta_i)$ are of moderate growth.

\paragraph{Definitions of the construction.} The following definitions replace the descriptions above; the descriptions remain as a guide.
Throughout, $\varpi=\pi_M$ (the generator of the product of the $2f$ chosen places), $\cO_\varpi=\cO_E/\varpi^2$, and for a twist $\vartheta$ the level
modulus is $\varpi^2Q(\vartheta)$.

\begin{definition}[index sets and the splitting]\label{p6:gf:con:def:split}
The rows of $\cV_j=I_{r+t}$ are split as $N''\sqcup N^\circ$, with $N''=R\sqcup P\sqcup F$ (the $r$ rows $R$ of $W_j$, a padding $P$ of $j+(3m-j)$ rows, and the
$6m+1$ rows $F$ of $W^\flat$) and $N^\circ=R'\sqcup F'$ ($r$ rows $R'$ and $t-9m-1-r$ further rows); $V''=I_{N''}$, $V^\circ=I_{N^\circ}$, so
$\rk V''=r+9m+1$, $\rk V^\circ=t-9m-1$. The inclusion of $W_j$ in $\cV_j$ (\cref{p6:def:singlelift}) is $R\subset N''$; $z\colon R\to R'$ is the identity
of $R$ onto $R'$. The \emph{carrier index} is $a=\{1,\dots,3m\}$, and a fixed injection $a\hookrightarrow N''$ (the \emph{divided directions}) is chosen once.
None of this depends on $\vartheta$.
\end{definition}

\begin{definition}[the weights]\label{p6:gf:con:def:weights}
Let $\varsigma_\tau$ be the target parameter (Part~III, \xlab{p3:def:weights}), $w_j(\tau)=\kappa_j(\tau)$ the weight of $\mu^0_j$ (up to sign), and
$x^+=\max(x,0)$. The \emph{column numbers} at $\tau$ and height $h\ge1$ are
\begin{equation*}
    \begin{aligned}
\kappa^+_\tau(h)&=\bigl(\varsigma_\tau(h-1)-\max(\varsigma_\tau(h),\tfrac{t-1}2-w_j(\tau))-1\bigr)^+,\\
\kappa^-_\tau(h)&=\bigl(\min(\varsigma_\tau(r-h-1),-w_j(\tau)-\tfrac{t-1}2)-\varsigma_\tau(r-h)-1\bigr)^+
    \end{aligned}
\end{equation*}
where $\varsigma_\tau(i)=-(\kappa(\tau)+(i+2-k)\Delta)$ is used for all $i\ge k-1$ (the formula of \xlab{p3:def:weights}, also for $i\ge r$);
$\kappa^+_\tau(h)$ is taken for $1\le h<\rk V''$ (it vanishes for $h>r_+$, \cref{p6:gf:con:lem:muplus}), and $\kappa^-_\tau(h)$ for
$1\le h\le r-1$, with $\kappa^-_\tau(h)=0$ for $h\ge r$. $\mu^+=(\kappa^+_\tau,0)_\tau$ is a weight on $V''$, $\mu^-=(\kappa^-_\tau,0)_\tau$ a weight on $V^\circ$
(its heights are below $r<\rk V^\circ$), and the weight of the forms on $\cV_j$ is the mixed weight $\mu=\mu^+\boxtimes\mu^-$: the columns of $\mu^+$, the
duals of the columns of $\mu^-$ (a column of height $h$ of $\mu^-$ becomes one of height $r+t-h$), and the determinant exponent
$-\sum_h\kappa^-_\tau(h)$. $\hk$ is the hook number of $\mu^-$ (proof of \cref{p6:sl:lem:frame}).
\end{definition}

\emph{The letter map $\ell$.} Let $r_+=k+j-1$ be the number of positive signs of $W_j$ and, at $\tau$, $X^+_\tau$ the $N''\times r_+$ matrix of Fock variables of
$(W_j,V'')$ in the rows of $V''$ and the columns of the positive basis vectors of $W_j$, in their numbering. For $\xi$ in the Weyl module of $\mu^+$ (Part~III's model,
\xlab{p3:def:algform}: standard basis $b_\iota$, Gram matrix $G_{\mu^+}$) put
\[
\ell(\xi)=\sum_\iota(G_{\mu^+}\xi)_\iota\,b_\iota(X^+),\qquad b_\iota(X^+)=\textstyle\prod_\tau b_{\iota_\tau}(X^+_\tau),
\]
a polynomial in the positive letters (all heights of $\mu^+$ are $\le r_+$ by \cref{p6:gf:con:lem:muplus}, so the minors are defined). It is the formal proof's
letter polynomial with sign $+1$ (the Schur-module polynomial, then column $h$ replaced by the Fock variables of the positive vector numbered $h$); it is the $\ell$ of \cref{p6:gf:ol:def:first}(F4), (F5). The negative letters $P^-$ of
\cref{p6:gf:con:def:thetacirc} are defined in the same way from $\mu^-$ and the negative basis vectors.

\begin{lemma}[\AnalysisTag{REP}\enspace columns of $\mu^+$; (Exp)(1) of Part~VI]\label{p6:gf:con:lem:muplus}
$\kappa^+_\tau(h)=\varsigma_\tau(h-1)-\varsigma_\tau(h)-1$ for $1\le h<r_+$, $\kappa^+_\tau(r_+)=\Delta'=r^8-\frac{t+1}2$, and $\kappa^+_\tau(h)=0$ for $h>r_+$. Hence
$\kappa^+_\tau(h)=c_h(\tau)=s_\tau(h)-s_\tau(h+1)$ for $h<r_+$, as used in \cref{p6:gf:ol:lem:columns}, and $\mu^+$ has $\Delta'$ columns of height $r_+$, as in
\cref{p6:gf:ol:def:data}(D5).
\end{lemma}
\begin{proof}
Put $c_\tau=\frac{t-1}2-w_j(\tau)=\frac{t-1}2-\kappa(\tau)-(2j+1)r^8$. For $i\le r_+-1=k+j-2$: if $i\le k-2$, $\varsigma_\tau(i)\ge1-\frac k2>c_\tau$; if $k-1\le i\le k+j-2$,
$\varsigma_\tau(i)=-\kappa(\tau)-(i+2-k)\Delta\ge-\kappa(\tau)-j\Delta>c_\tau$ (as $r^8>\frac{t-1}2$). So for $1\le h<r_+$ the maximum in $\kappa^+_\tau(h)$ is $\varsigma_\tau(h)$ and the
bracket $\varsigma_\tau(h-1)-\varsigma_\tau(h)-1$ is $\ge0$. For $h=r_+$: $\varsigma_\tau(r_+)=-\kappa(\tau)-(j+1)\Delta<c_\tau$, so the bracket is
$\varsigma_\tau(r_+-1)-c_\tau-1=-\kappa(\tau)-j\Delta-\frac{t-1}2+\kappa(\tau)+(2j+1)r^8-1=r^8-\frac{t+1}2$. For $h>r_+$, $\varsigma_\tau(h-1)\le\varsigma_\tau(r_+)<c_\tau$ and the
bracket is negative. Finally $s_\tau(h)-s_\tau(h+1)=\varsigma_\tau(h-1)-\varsigma_\tau(h)-1$ for $h\ge1$, and $=0$ for $h=0$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace size of $\mu^-$; (C1) of the frame lemma]\label{p6:gf:con:lem:muminus}
$\kappa^-_\tau(h)\le\Delta=2r^8$ for all $\tau,h$.
\end{lemma}
\begin{proof}
By \xlab{p3:def:weights}, consecutive entries of $\varsigma_\tau$ differ by $1$ among the small entries ($0\le i\le k-2$), by $\Delta$ among the large ones
($k-1\le i\le r-1$), and $\varsigma_\tau(k-2)-\varsigma_\tau(k-1)=\kappa(\tau)+\Delta+1-\frac k2$. For $r-h-1\ne k-2$ the bracket is at most
$\varsigma_\tau(r-h-1)-\varsigma_\tau(r-h)-1\le\Delta-1$. For $r-h-1=k-2$ it is at most $-w_j(\tau)-\frac{t-1}2-\varsigma_\tau(k-1)-1
=\kappa(\tau)+\Delta-\kappa_j(\tau)-\frac{t+1}2=\Delta-(2j+1)r^8-\frac{t+1}2<0$ ($j\ge1$), so $\kappa^-_\tau(h)=0$.
\end{proof}

\begin{definition}[the gluing levels and the congruence group]\label{p6:gf:con:def:levels}
For $\Lambda\in M_{a\times N''}(\cO_\varpi)$ let $w_\Lambda$ be $\Lambda$ stacked over $\varpi\cdot1$. The \emph{gluing level} $J_\Lambda=J_\Lambda(\vartheta)$ is the level
of \cref{p6:gf:ol:def:first}(F1): the $k\in K_0(V'')$ with $w_\Lambda\bar k\equiv w_\Lambda$ modulo $\varpi^2$ whose reduction modulo $\mathfrak m_\vartheta$ has the
columns of the identity outside $R$. It lies in the principal level $\varpi$ at the chosen places (the rows $\varpi\cdot1$), so its classes have trivial
stabilisers (Part~III, \xlab{p3:lem:neatlevel}), and at $\vartheta=1$ it contains the principal congruence subgroup of level $M^2$. The \emph{congruence group} is $\Gamma_\varpi=\{Y\in\GL_r(\cO_\varpi):Y\equiv1\bmod\varpi\}$; $\tilde Y\in U(W_j)(\widehat\cO)$
denotes a lift of $Y$ supported at the chosen places, which lies in $K(\pi_M)$.
\end{definition}

\begin{definition}[divided and glued lattices, Weil scalars]\label{p6:gf:con:def:glued}
A \emph{divided lattice} is a point $\gamma\in U(\cV_j)(\bbA_f)$ supported at the chosen places with $\gamma$ and $\varpi\gamma^{-1}$ integral (the lattice $\gamma\cO^n$ lies
between $\varpi\cO^n$ and $\cO^n$; the integrality of $\gamma$ follows from that of $\varpi\gamma^{-1}$ and unitarity, as in Step~1 of the proof of \cref{p6:gf:gl:K}); its \emph{reduced inverse} is
$\bar\gamma^\flat:=(\varpi\gamma^{-1}\bmod\varpi^2)$, and its \emph{Weil scalar} is
\[
c_\gamma=\chi_{W,r}(\delta)\,|\delta|^{-r/2},\qquad\delta=\det\gamma\ \text{(at the chosen places)},
\]
$\chi_{W,r}$ the character attached by $\chi_W$ to a space of rank $r$ (the scalar by which $\omega(1,\gamma)$ acts in the Schr\"odinger models at the chosen
places, Part~III, \xlab{p3:gf:lem:splitplace}); it does not depend on $\vartheta$. A matrix $x\in M_{(N''\sqcup N^\circ)\times R}(\cO_\varpi)$ is
\emph{block normalised for $\Lambda$} if its $N^\circ$-block is $\iota_z$ (the inclusion matrix of $z$) and its $N''$-block $x''$ satisfies
$w_\Lambda x''\equiv w_\Lambda\iota_R$. The divided lattice $\gamma$ is \emph{glued for $\Lambda$} if (i) $\bar\gamma^\flat x\equiv\varpi\iota_R$ modulo $\varpi^2$
holds iff $xY$ is block normalised for some $Y\in\Gamma_\varpi$, and then $Y$ is unique; and (ii) after a column operation over $\cO_\varpi$ on the
$N''$-columns, the columns of $\varpi\bar\gamma^\flat$ outside the divided directions vanish. For each choice $i$ (\cref{p6:gf:ol:def:data}) with matrix
$\Lambda_i$ we fix, once and for $\vartheta=1$, a divided lattice $\gamma_i$ glued for $\Lambda_i$; the conditions do not involve $\vartheta$.
The \emph{denominator exponent} is $l_1=\sum_\tau\bigl(3m\sum_h\kappa^+_\tau(h)+\rk V^\circ\sum_h\kappa^-_\tau(h)\bigr)$.
\end{definition}
These conditions can be met (the lattices $\gamma_i$ exist):
\begin{lemma}[\NumberTag{LIN}\enspace existence of glued lattices]\label{p6:gf:con:lem:glued}
For every $\Lambda\in M_{a\times N''}(\cO_\varpi)$ there is a divided lattice glued for $\Lambda$.
\end{lemma}
\begin{proof}
Let $A$ be the set of the chosen places; $\cO_A=\prod_{w\in A}\cO_w$ (a product of discrete valuation rings, $\varpi$ a uniformiser at each $w\in A$), and $\cO_\varpi=\cO_A/\varpi^2$.
All matrices below are over $\cO_A$ unless reduced; a bar denotes reduction modulo $\varpi^2$. Write $\iota_e\in M_{N''\times R}$ for the inclusion matrix of $R\subset N''$ and
$\iota_z\in M_{N^\circ\times R}$ for that of $z$, so $\iota_z^{\mathsf T}\iota_z=1_R$.

\emph{Step 1 (a divisor of $w_\Lambda$).} Lift $\Lambda$ to $t\in M_{a\times N''}(\cO_A)$. The row module $M\subset\cO_A^{N''}$ of $\binom t{\varpi1}$ contains $\varpi\cO_A^{N''}$; at each $w\in A$
it is a free $\cO_w$-module of rank $N''$ (a submodule of a free module over a principal ideal domain, of full rank); let $D\in M_{N''}(\cO_A)$ have a basis of $M$ as rows. Then
$\varpi1=BD$ and $\binom t{\varpi1}=PD$ for integral $B$, $P$ (the rows lie in $M$), and $D=Q\binom t{\varpi1}$ for an integral $Q$ (the rows of $D$ lie in $M$). Reducing, $w_\Lambda=\bar P\bar D$
and $\bar D=\bar Qw_\Lambda$, so for all $X,X'\in M_{N''\times R}(\cO_\varpi)$: $w_\Lambda X=w_\Lambda X'$ iff $\bar DX=\bar DX'$.

\emph{Step 2 (the glue matrix).} With rows and columns indexed by $N''\sqcup N^\circ$ put
\[
G=\begin{pmatrix}D&-D\iota_e\iota_z^{\mathsf T}\\0&\Delta_\varpi\end{pmatrix},\qquad C=\begin{pmatrix}B&\iota_e\iota_z^{\mathsf T}\\0&\Delta'_\varpi\end{pmatrix},
\]
$\Delta_\varpi$ the diagonal matrix with $\varpi$ at $R'=z(R)$ and $1$ elsewhere, $\Delta'_\varpi$ the one with $1$ at $R'$ and $\varpi$ elsewhere. Then $CG=\varpi1$: the diagonal blocks are $BD=\varpi1$ and
$\Delta'_\varpi\Delta_\varpi=\varpi1$, and the corner is $-BD\iota_e\iota_z^{\mathsf T}+\iota_e\iota_z^{\mathsf T}\Delta_\varpi=-\varpi\iota_e\iota_z^{\mathsf T}+\varpi\iota_e\iota_z^{\mathsf T}=0$ ($\iota_z^{\mathsf T}\Delta_\varpi=\varpi\iota_z^{\mathsf T}$). Hence $C$ and
$G$ are invertible over $\prod_{w\in A}E_w$ and $GC=\varpi1$ as well.

\emph{Step 3 (the lattice).} Let $\Pi$ be a permutation matrix of $N''\sqcup N^\circ$ with $\Pi\iota_{R'}=\iota_R$ (it moves the rows $z(\rho)$ to the rows $\rho\in R$; $\iota_{R'}$ is $\iota_z$ read in
$N''\sqcup N^\circ$). Let $\gamma\in U(\cV_j)(\bbA_f)$ be $1$ outside the places below $A$ and, at the place $v=w\bar w$ below $w\in A$, the element with $w$-component $\gamma_w=C\Pi^{-1}$
($U(\cV_j)(E^+_v)\cong\GL_{r+t}(E_w)$ by the $w$-component). Then $\varpi\gamma_w^{-1}=\Pi G$ is integral; the $\bar w$-component satisfies $\gamma_{\bar w}^{-1}=\overline{\gamma_w}^{\mathsf T}$
(unitarity for the standard form), which is integral, and $\varpi$ is integral at $\bar w$. So $\gamma$ is a divided lattice, with $\bar\gamma^\flat=\Pi\bar G$.

\emph{Step 4 (condition (i)).} As $\Pi$ is invertible and $\Pi^{-1}\iota_R=\iota_{R'}$, $\bar\gamma^\flat x\equiv\varpi\iota_R$ iff $\bar Gx\equiv\varpi\iota_{R'}$. Write $x=\binom{x''}{x^\circ}$. For any $x$,
\[
\bar Gx=\begin{pmatrix}\bar D(x''-\iota_e\,\iota_z^{\mathsf T}x^\circ)\\\bar\Delta_\varpi x^\circ\end{pmatrix},\qquad\iota_z^{\mathsf T}x^\circ=x^\circ_{R'}\ (\text{the rows }R'\text{ of }x^\circ).
\]
If $xY$ is block normalised for some $Y\in\Gamma_\varpi$, then $(xY)^\circ=\iota_z$, so $\iota_z^{\mathsf T}(xY)^\circ=1$ and $\bar\Delta_\varpi\iota_z=\varpi\iota_z$, and $\bar D((xY)''-\iota_e)=0$ by Step 1;
so $\bar GxY=\varpi\iota_{R'}$ and $\bar Gx=\varpi\iota_{R'}Y^{-1}=\varpi\iota_{R'}$, since $Y^{-1}\equiv1\bmod\varpi$. Conversely let $\bar Gx=\varpi\iota_{R'}$. The rows $R'$ of the lower block give
$\varpi x^\circ_{R'}=\varpi1$, i.e.\ $x^\circ_{R'}\equiv1\bmod\varpi$, so $x^\circ_{R'}$ is invertible ($1$ plus a nilpotent) and $Y:=(x^\circ_{R'})^{-1}\in\Gamma_\varpi$; the other rows give
$x^\circ_{N^\circ\setminus R'}=0$. Hence $(xY)^\circ=\iota_z$. The upper block gives $\bar Dx''=\bar D\iota_ex^\circ_{R'}$, so $\bar D(x''Y)=\bar D\iota_e$, and by Step 1 $w_\Lambda(xY)''=w_\Lambda\iota_R$:
$xY$ is block normalised. If $xY'$ is block normalised with $Y'\in\Gamma_\varpi$, then $x^\circ_{R'}Y'=1$, so $Y'=Y$.

\emph{Step 5 (condition (ii)).} The $N''$-columns of $\bar\gamma^\flat$ are $\Pi\binom{\bar D}0$. At each $w\in A$, $\Lambda$ modulo $\varpi$ has rank $\le\#a=3m\le N''$, so a column operation
$K_0\in\GL_{N''}(\cO_A/\varpi)$ moves a basis of its column space into the divided directions and clears the other columns; let $K\in\GL_{N''}(\cO_\varpi)$ lift $K_0$ (its determinant is a
unit). Then $\Lambda K\equiv0\bmod\varpi$ outside the divided directions, and $\varpi\bar DK=\bar Q\,\varpi w_\Lambda K=\bar Q\binom{\varpi\Lambda K}{\varpi^2K}=\bar Q\binom{\varpi\Lambda K}0$ vanishes in
those columns. So the columns of $\varpi\bar\gamma^\flat$, after the column operation $K$ on the $N''$-columns, vanish outside the divided directions.
\end{proof}

\paragraph{The Cartan product.} We work at one $\tau$ and suppress it; at the end everything is tensored over $\tau\in\Phi$. Let $n=r+t$ and order the basis of $\cV_j$ as
$N''$ followed by $N^\circ$ (a relabelling, which the action by rows respects). For a finite totally ordered set $B$ of rows and column numbers $\kappa$ with all heights
$\le\#B$ we use Part~III's model in the form of the proof of \cref{p6:red:lem:dual} (Part~VI, ``Notation''): fillings $i$ with rows in $B$, products of minors
$b_i(y)=\prod_C\det(y_{i(C),[h(C)]})$ for $y\in M_{B\times n}(\C)$, the spans $D^B_\kappa\supset D^B_{\kappa,\Z}$ with standard basis $(b_\iota)$, the Weyl module
$W^B_\kappa=\Hom(D^B_\kappa,\C)$ with coordinates $\xi_\iota=\xi(b_\iota)$, and the Gram form, for which by (\ref{p6:gf:dual:eq:gram})
\begin{equation}\label{p6:gf:con:eq:norm}
\|\xi\|^2=\xi^{\mathsf H}G\xi=\textstyle\sum_{i}|\xi(b_i)|^2\qquad(\text{sum over all fillings }i\text{ of }\kappa\text{ with rows in }B),
\end{equation}
($G=\sum_ic_ic_i^{\mathsf T}$ is real). $W_{\mu^+}=W^{N''}_{\kappa^+}$ and $W_{\mu^-}=W^{N^\circ}_{\kappa^-}$ are the modules of the forms on $V''$ and $V^\circ$; $W_\mu=W^{n}_{\kappa^\mu}$ with
$\kappa^\mu(h)=\kappa^+(h)+\kappa^-(n-h)$ and determinant exponent $-c$, $c=\sum_h\kappa^-(h)$ (\cref{p6:gf:con:def:weights}). Let $\kappa^{-\vee}(h)=\kappa^-(n-h)$ and $\star\colon D^n_{\kappa^-}\to
D^n_{\kappa^{-\vee}}$, $(\star F)(y)=\det(y)^cF(y^{-\mathsf T}w_0)$, the star map of Part~VI (\cref{p6:gf:dual:star}; $w_0$ the antidiagonal permutation of size $n$).

\begin{definition}[Cartan product]\label{p6:gf:con:def:cartan}
\textup{(a)} \emph{Push-forward.} For $a\in W_{\mu^+}$ let $a'\in W^n_{\kappa^+}$ be $a'(F)=a(F\circ L_{\iota''})$, where $\iota''\in M_{n\times N''}$ is the inclusion of the rows
$N''$ and $(F\circ L_{\iota''})(y)=F(\iota''y)$; likewise $b'(F)=b(F\circ L_{\iota^\circ})$ for $b\in W_{\mu^-}$, with values in $W^n_{\kappa^-}$. ($F(\iota''y)$ is the product of the
minors of $y$ in the rows $i(C)$ if all rows of the filling lie in $N''$, and $0$ otherwise; so $F\circ L_{\iota''}\in D^{N''}_{\kappa^+,\Z}$ for $F\in D^n_{\kappa^+,\Z}$.)
\textup{(b)} \emph{Mixed embedding.} $\Phi\colon W_\mu\to W^n_{\kappa^+}\otimes W^n_{\kappa^-}$, $\Phi(\xi)(F_1\otimes F_2)=\xi(F_1\cdot\star F_2)$.
\textup{(c)} \emph{Product.} $a\odot b$ is the unique $\xi\in W_\mu$ with $\Phi(\xi)=a'\otimes b'$ (\cref{p6:gf:con:lem:cartan}(i)). Over all $\tau$, $W_\mu=\bigotimes_\tau W_{\mu_\tau}$ and
$\odot=\bigotimes_\tau\odot_\tau$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace properties of the Cartan product; part of (G2) of Part~VI]\label{p6:gf:con:lem:cartan}
\textup{(i)} $\Phi$ is injective, has a left inverse with integral matrix, and $a'\otimes b'$ lies in its image; so $\odot$ is well defined and bilinear.
\textup{(ii)} $\odot$ has integral coefficients: $a\odot b$ is integral if $a$ and $b$ are, and $\sigma(a\odot b)=\sigma a\odot\sigma b$ for $\sigma\in\Aut\C$ \textup{(}coordinatewise\textup{)}.
\textup{(iii)} $\|a\odot b\|=\|a\|\,\|b\|$ for the Gram norms.
\textup{(iv)} For $g''\in\GL_{N''}(\C)$, $g^\circ\in\GL_{N^\circ}(\C)$ and $g=\mathrm{diag}(g'',g^\circ)$: $\rho_\mu(g)(a\odot b)=(\rho_{\mu^+}(g'')a)\odot(\mathsf S_{\kappa^-}(g^{\circ-\mathsf T})b)$, with
$\rho_\mu=\det^{-c}\mathsf S_{\kappa^\mu}$ and Part~III's Schur matrices $\mathsf S$.
\end{lemma}
\begin{proof}
(i) \emph{Integral left inverse.} By \cref{p6:gf:dual:star}(a),(b), $\star$ maps $D^n_{\kappa^-,\Z}$ onto $D^n_{\kappa^{-\vee},\Z}$. The multiplication $D^n_{\kappa^+,\Z}\otimes D^n_{\kappa^{-\vee},\Z}\to
D^n_{\kappa^\mu,\Z}$ is onto: $D^n_{\kappa^\mu,\Z}$ is spanned by the $b_i$ (Part~III, \xlab{p3:def:algform}), and splitting the columns of the diagram of $\kappa^\mu$ into those of $\kappa^+$ and
those of $\kappa^{-\vee}$ (fixed once) writes $b_i=b_{i_1}b_{i_2}$. Hence $F_1\otimes F_2\mapsto F_1\cdot\star F_2$ is a surjection of free $\Z$-modules of finite rank, it splits, and its
transpose $\Phi$ (on the dual lattices) has an integral left inverse; over $\C$, $\Phi$ is injective. \emph{Image.} By \eqref{p6:gf:con:eq:norm} (or because the functions $F\in D^B$ are
determined by their values), each of $W_{\mu^+}$, $W_{\mu^-}$ is spanned by evaluations $\mathrm{ev}_y(F)=F(y)$, and since the values on invertible $y$ determine a polynomial, by evaluations at
invertible $y''\in\GL_{N''}(\C)$, resp.\ $y^\circ\in\GL_{N^\circ}(\C)$ (columns: the first $N''$, resp.\ $N^\circ$, of the $n$ column positions; all heights of $\kappa^+$, $\kappa^-$ are $<N''$, $<N^\circ$,
\cref{p6:gf:con:lem:muplus,p6:gf:con:lem:muminus}). For $a=\mathrm{ev}_{y''}$, $b=\mathrm{ev}_{y^\circ}$ we have $a'=\mathrm{ev}_{(\iota''y''\ 0)}$, $b'=\mathrm{ev}_{(\iota^\circ y^\circ\ 0)}$. Put
$Y=\mathrm{diag}(y'',z)\in\GL_n(\C)$ with $z=(y^\circ w_0^{\circ})^{-\mathsf T}$, $w_0^\circ$ the antidiagonal permutation of size $N^\circ$. The leading $N''$ columns of $Y$ are $\iota''y''$, and
the leading $N^\circ$ columns of $Y^{-\mathsf T}w_0$ are $\iota^\circ z^{-\mathsf T}w_0^\circ=\iota^\circ y^\circ$. The functions in $D^n_{\kappa^+}$ (heights $<N''$) only see the leading $N''$ columns, those in
$D^n_{\kappa^-}$ only the leading $N^\circ$ columns; so for all $F_1,F_2$,
$\mathrm{ev}_Y(F_1\cdot\star F_2)=\det(Y)^cF_1(\iota''y'')F_2(\iota^\circ y^\circ)$, i.e.\ $a'\otimes b'=\Phi(\det(Y)^{-c}\mathrm{ev}_Y)$. By bilinearity the image contains all $a'\otimes b'$.

(ii) The push-forwards are integral (their matrices are those of $F\mapsto F\circ L_{\iota''}$ on the $\Z$-bases), $\Phi$ has an integral left inverse, and all these matrices are
rational, so they commute with $\sigma$; at several $\tau$ the same holds factorwise.

(iii) By \eqref{p6:gf:con:eq:norm} for the rows $N''$ and $n$, $\|a'\|^2=\sum_i|a(b_i\circ L_{\iota''})|^2=\|a\|^2$: $b_i\circ L_{\iota''}$ is $b_i$ for the fillings with rows in $N''$ and $0$
otherwise. Likewise $\|b'\|=\|b\|$. By \cref{p6:gf:dual:star}(a), $\star b_{i_2}=\pm b'_{i_2^*}$ with $i_2\mapsto i_2^*$ a bijection of the fillings of $\kappa^-$ onto those of $\kappa^{-\vee}$; and
$(i_1,i_2^*)\mapsto i$ (the split of the columns in (i)) is a bijection onto the fillings of $\kappa^\mu$. So by \eqref{p6:gf:con:eq:norm} for the tensor product of the Gram forms,
$\|\Phi\xi\|^2=\sum_{i_1,i_2}|\xi(b_{i_1}\cdot\star b_{i_2})|^2=\sum_i|\xi(b_i)|^2=\|\xi\|^2$. Hence $\|a\odot b\|=\|\Phi(a\odot b)\|=\|a'\otimes b'\|=\|a\|\,\|b\|$.

(iv) $\mathsf S(g)\xi=\xi\circ L_g$ (Part~VI, ``Notation''). For $F_1,F_2$: $L_g(F_1\cdot\star F_2)=(F_1\circ L_g)\cdot(\star F_2)\circ L_g$ and $(\star F_2)(gy)=\det(g)^c\,\star(F_2\circ L_{g^{-\mathsf T}})(y)$. So
$\Phi(\mathsf S(g)\xi)=\det(g)^c(\mathsf S(g)\otimes\mathsf S(g^{-\mathsf T}))\Phi(\xi)$. For block-diagonal $g$, $\iota''g''=g\iota''$ and $\iota^\circ g^{\circ-\mathsf T}=g^{-\mathsf T}\iota^\circ$, so $\mathsf S(g)a'=(\mathsf S(g'')a)'$ and
$\mathsf S(g^{-\mathsf T})b'=(\mathsf S(g^{\circ-\mathsf T})b)'$. Hence $\Phi(\det(g)^{-c}\mathsf S(g)(a\odot b))=(\mathsf S(g'')a)'\otimes(\mathsf S(g^{\circ-\mathsf T})b)'$, which is the claim ($\mu^+$ has determinant exponent $0$).
\end{proof}
For unitary points $\gamma=(\gamma'',\gamma^\circ)$ of $U(V'')\times U(V^\circ)$, where $\rho(\gamma)$ acts through $\overline{\tau(\gamma)}$ (Part~III, \xlab{p3:def:algform}), (iv) reads
$\rho_\mu(\gamma)(a\odot b)=\rho_{\mu^+}(\gamma'')a\odot\mathsf S_{\kappa^-}(\tau(\gamma^\circ))b$, since $\overline{\tau(\gamma^\circ)}^{-\mathsf T}=\tau(\gamma^\circ)$: the second factor transforms by the
contragredient of $\rho_{\mu^-}$. (This is how the forms on $V^\circ$ enter the gluing map; see (G2) of Part~VI, \cref{p6:gf:is:G2}, for its use.)

\paragraph{The Fock polynomial of a vector of weight $\mu$.}
The single lift pairs a vector $v\in W_\mu$ with a scalar theta kernel whose archimedean datum is a polynomial attached to $\bar v$; it is defined here.
Let $r_+=k+j-1$ and $r_-=m-j$ be the numbers of positive and negative basis vectors of $W_j$ (\cref{p6:gf:ol:def:data}).

\begin{lemma}[\AnalysisTag{REP}\enspace columns of $\mu^-$]\label{p6:gf:con:lem:muminush}
For $j<m$: $\kappa^-_\tau(h)=\Delta-1$ for $1\le h<r_-$, $\kappa^-_\tau(r_-)=\Delta'=r^8-\frac{t+1}2$, and $\kappa^-_\tau(h)=0$ for $h>r_-$. For $j=m$, $\mu^-=0$. In particular every
column of $\mu^-$ has height $\le r_-$.
\end{lemma}
\begin{proof}
Write $c'_\tau=-w_j(\tau)-\frac{t-1}2=-\kappa(\tau)-(j+\frac12)\Delta-\frac{t-1}2$ (proof of \cref{p6:gf:con:lem:muplus}: $w_j(\tau)=\kappa(\tau)+(2j+1)r^8$), and recall
$\varsigma_\tau(i)=-\kappa(\tau)-(i+2-k)\Delta$ for $i\ge k-1$, while $\varsigma_\tau(i)\ge\varsigma_\tau(k-2)=1-\frac k2$ for $i\le k-2$ (\xlab{p3:def:weights}). Let $h\ge1$, $i=r-h-1$.
If $h\le r_--1$, then $i\ge r_+\ge k-1$ and $\varsigma_\tau(i)\le-\kappa(\tau)-(j+1)\Delta<c'_\tau$ (as $\frac\Delta2=r^8>\frac{t-1}2$), so the bracket in
\cref{p6:gf:con:def:weights} is $\varsigma_\tau(i)-\varsigma_\tau(i+1)-1=\Delta-1$. If $h=r_-\ge1$, then $i=r_+-1=k+j-2\ge k-1$ and $\varsigma_\tau(i)=-\kappa(\tau)-j\Delta>c'_\tau$, so the
bracket is $c'_\tau-\varsigma_\tau(r_+)-1=-(j+\frac12)\Delta-\frac{t-1}2+(j+1)\Delta-1=\frac\Delta2-\frac{t+1}2=\Delta'>0$. If $h>r_-$, the bracket is at most
$c'_\tau-\varsigma_\tau(r-h)-1$ with $r-h\le r_+-1$: for $r-h\ge k-1$, $\varsigma_\tau(r-h)\ge-\kappa(\tau)-j\Delta$ and the bound is $-\frac\Delta2-\frac{t+1}2<0$; for $r-h\le k-2$,
$\varsigma_\tau(r-h)\ge1-\frac k2>c'_\tau$; so $\kappa^-_\tau(h)=0$. For $j=m$ every $h\ge1$ is $>r_-=0$.
\end{proof}

\emph{Letter polynomials.} For a finite ordered set $B$ of rows, column numbers $\kappa$ with all heights $\le s$, and a $B\times s$ matrix $X$ of variables, put for
$\xi\in W^B_\kappa$
\[
\ell^B_\kappa(\xi)(X)=\textstyle\sum_\iota(G\xi)_\iota\,b_\iota(X)=\xi(K_X),\qquad K_X(y)=\sum_ib_i(y)\,b_i(X)\quad(y\in M_{B\times n}),
\]
the sum over all fillings $i$ of $\kappa$ with rows in $B$ ($b_i(X)$ is the product of the minors of $X$ in the rows of the filling and the leading columns; $s\ge$ every
height). The two expressions agree: with $b_i=\sum_\iota c_{i\iota}b_\iota$ and $G=\sum_ic_ic_i^{\mathsf T}$ (Part~III, \xlab{p3:def:algform}),
$\sum_\iota(G\xi)_\iota b_\iota(X)=\sum_i(c_i^{\mathsf T}\xi)\sum_\iota c_{i\iota}b_\iota(X)=\sum_i\xi(b_i)\,b_i(X)$, which is $\xi(K_X)$ by linearity of $\xi$. Over several $\tau$ the
polynomials are multiplied: $\ell(\xi)=\sum_\iota(G\xi)_\iota\prod_\tau b_{\iota_\tau}(X_\tau)$ for $\xi\in\bigotimes_\tau W^B_{\kappa_\tau}$. The letter map $\ell$ above is $\ell^{N''}_{\kappa^+}$ on the
$N''\times r_+$ matrix $X^+_\tau$.

\begin{definition}[Fock polynomial; the kernels of the single lift]\label{p6:gf:con:def:fockpoly}
At $\tau$ let $Z_\tau$ be the $(r+t)\times r$ matrix of the Fock variables of $(W_j,\cV_j)$ (rows: the basis of $\cV_j$; columns: the basis of $W_j$). $X^+_\tau$ is the
$(r+t)\times r_+$ matrix of its columns at the positive basis vectors, numbered $0,\dots,r_+-1$ in their order; $X^-_\tau$ is the $(r+t)\times r_-$ matrix of its columns at the
negative basis vectors in the \emph{reverse} order (column $h$ is that of the negative vector numbered $r-1-h$). By \cref{p6:gf:con:lem:muplus,p6:gf:con:lem:muminush} the heights of
$\kappa^+_\tau$, $\kappa^-_\tau$ are $\le r_+$, $\le r_-$. For $\xi\in W_\mu$ the \emph{Fock polynomial} is
\[
P_\xi=\sum_{\iota_1,\iota_2}\bigl((G_{\kappa^+}\otimes G_{\kappa^-})\Phi(\xi)\bigr)_{\iota_1\iota_2}\,b_{\iota_1}(X^+)\,b_{\iota_2}(X^-)
=(\Phi\xi)\bigl(K_{X^+}\otimes K_{X^-}\bigr)=\xi\bigl(K_{X^+}\cdot\star K_{X^-}\bigr),
\]
with $\Phi$ of \cref{p6:gf:con:def:cartan}, the Gram matrices of the modules $W^n_{\kappa^\pm}$ with rows $n=N''\sqcup N^\circ$, $b_\iota(X^\pm)=\prod_\tau b_{\iota_\tau}(X^\pm_\tau)$, and the
last two expressions read at each $\tau$ and multiplied. It is linear in $\xi$, with coefficients in $\Z$ in the coordinates of $\xi$. For $v\in W_\mu$ the scalar kernel
$\theta_\vartheta[v](g,x)$ ($g\in U(W_j)(\bbA)$, $x\in U(\cV_j)(\bbA_f)$) is the theta kernel of $(W_j,\cV_j)$ for $\Wrep_{\chi_W,\chi_V}$ (\cref{p6:def:singlelift}(a)) with the datum
$P_{\bar v}\phi^0_\infty\otimes\phi_f$, $\phi_f$ the finite datum of \cref{p6:def:singlelift}(c), at the point $(g,(1,x))$. It is conjugate-linear in $v$. Likewise the negative
letters of \cref{p6:gf:con:def:thetacirc} are $P^-(v)=\ell^{N^\circ}_{\kappa^-}(\bar v)(X^-_{N^\circ})$, $X^\pm_{B}$ denoting the rows $B$ of $X^\pm$.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace Fock polynomial of a Cartan product]\label{p6:gf:con:lem:fockprod}
\textup{(a)} For $a\in W_{\mu^+}$ and $X$ an $n\times r_+$ matrix, $\ell^n_{\kappa^+}(a')(X)=\ell^{N''}_{\kappa^+}(a)(X_{N''})$; likewise $\ell^n_{\kappa^-}(b')(X)=\ell^{N^\circ}_{\kappa^-}(b)(X_{N^\circ})$ for
$b\in W_{\mu^-}$ and $X$ of size $n\times r_-$. \textup{(b)} $P_{a\odot b}=\ell^{N''}_{\kappa^+}(a)(X^+_{N''})\cdot\ell^{N^\circ}_{\kappa^-}(b)(X^-_{N^\circ})$, a product of polynomials in the variables of the
rows $N''$ and of the rows $N^\circ$ respectively. \textup{(c)} $P_{\overline{a\odot b}}=\ell(\bar a)(X^+_{N''})\cdot P^-(b)$.
\end{lemma}
\begin{proof}
(a) For $y''\in M_{N''\times n}$, $(K_X\circ L_{\iota''})(y'')=\sum_ib_i(\iota''y'')b_i(X)$; $b_i(\iota''y'')$ is $b_i(y'')$ if the rows of $i$ lie in $N''$ and $0$ otherwise
(\cref{p6:gf:con:def:cartan}(a)), and for such $i$, $b_i(X)=b_i(X_{N''})$. So $K_X\circ L_{\iota''}=K_{X_{N''}}$ (the kernel for the rows $N''$), and
$\ell^n(a')(X)=a'(K_X)=a(K_X\circ L_{\iota''})=\ell^{N''}(a)(X_{N''})$. The same for $b'$. (b) By \cref{p6:gf:con:def:cartan}(c), $\Phi(a\odot b)=a'\otimes b'$, so
$P_{a\odot b}=a'(K_{X^+})\,b'(K_{X^-})$ (at each $\tau$, then multiplied over $\tau$), and (a) applies. (c) $\overline{a\odot b}=\bar a\odot\bar b$ by \cref{p6:gf:con:lem:cartan}(ii)
with $\sigma$ the complex conjugation; apply (b).
\end{proof}
\begin{remark}[relation to the formal proof]\label{p6:gf:con:rem:fockpoly}
The formal proof defines the Fock polynomial as $\sum((G\otimes G)M\xi)_{\iota_1\iota_2}b_{\iota_1}(X^+)b_{\iota_2}(X^-)$ with a chosen integral matrix $M$ having the properties of
\cref{p6:gf:con:lem:cartan}: an integral left inverse, the intertwining $M\rho_\mu(g)=(\mathsf S(g)\otimes\mathsf S(g^{-\mathsf T}))M$ for all invertible $g$, and
$M\mathrm{ev}_1=\mathrm{ev}_1\otimes\mathrm{ev}_{w_0}$. The map $\Phi$ has the same intertwining (proof of \cref{p6:gf:con:lem:cartan}(iv)) and
$\Phi(\mathrm{ev}_1)(F_1\otimes F_2)=F_1(1)F_2(w_0)$, i.e.\ $\Phi(\mathrm{ev}_1)=\mathrm{ev}_1\otimes\mathrm{ev}_{w_0}$. As $\rho_\mu(g)\mathrm{ev}_1=\det(g)^{-c}\mathrm{ev}_g$ and the $\mathrm{ev}_g$ ($g$
invertible) span $W_\mu$, $M=\Phi$; so $P_\xi$ and the kernels $\theta_\vartheta[v]$ are those of the formal proof, whose single lift is \emph{defined} through them (its descent
pairs a form with $\overline{\theta[P_{\bar\xi}]}$). The text's \cref{p6:def:singlelift}(b) describes the archimedean datum as an edge; that the two descriptions agree is proved next
(\cref{p6:gf:fp:lem:schur} with (FP-a) and (FP-b)), and is used by every use of $\theta_\vartheta[v]$ as the kernel of $u_\vartheta$ (the adjunction of Part~VI).
\end{remark}

\paragraph{The edge datum.} Let $v^+=\mathrm{ev}_1\in W_\mu$ be the highest weight vector (Part~III, \xlab{p3:lem:defalg}; its coordinates $b_\iota(1)$ are integers, so $\bar v^+=v^+$) and put
\[
P_0=P_{v^+}\phi^0_\infty ,
\]
the polynomial Fock vector of \cref{p6:gf:con:def:fockpoly} at $\xi=v^+$ (at every $\tau$; it does not depend on $\vartheta$).

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace the polynomial $P_{v^+}$]\label{p6:gf:fp:lem:P0}
    It holds that
$$P_{v^+}=\pm\prod_\tau\prod_h\det\bigl(X^+_{\tau,[h],[h]}\bigr)^{\kappa^+_\tau(h)}\cdot\prod_\tau\prod_h\det\bigl(X^-_{\tau,B_h,[h]}\bigr)^{\kappa^-_\tau(h)},$$
where $[h]=\{0,\dots,h-1\}$ \textup{(}the first $h$ rows,
resp.\ columns\textup{)} and $B_h=\{n-h,\dots,n-1\}$ \textup{(}the last $h$ rows of $\cV_j$, $n=r+t$\textup{)}. The positive factors involve only the rows $<r_+$ and the negative ones only the rows
$\ge n-r_-$; these sets are disjoint.
\end{lemma}
\begin{proof}
At one $\tau$, $P_{v^+}=(K_{X^+}\cdot\star K_{X^-})(1)=K_{X^+}(1)\,(\star K_{X^-})(1)$ (\cref{p6:gf:con:def:fockpoly}, $\mathrm{ev}_1(F)=F(1)$). For the identity matrix,
$b_i(1)=\prod_C\det(1_{i(C),[h(C)]})$ is $1$ if every column of height $h$ is filled with $[h]$ and $0$ otherwise, so $K_{X^+}(1)=\prod_h\det(X^+_{[h],[h]})^{\kappa^+(h)}$. Next
$(\star K_{X^-})(1)=K_{X^-}(w_0)=\sum_ib_i(w_0)b_i(X^-)$; the first $h$ columns of $w_0$ have their non-zero entries in the rows $B_h$, so $b_i(w_0)=\pm1$ if every column of height $h$ is filled with
$B_h$ and $0$ otherwise. Heights: $\le r_+$ for $\mu^+$, $\le r_-$ for $\mu^-$ (\cref{p6:gf:con:lem:muplus,p6:gf:con:lem:muminush}), and $r_++r_-=r<n$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace reduction of (FP) to the substitution law]\label{p6:gf:fp:lem:schur}
Assume \textup{(FP-a)} below. Let $\Theta_\vartheta$ be the $W_\mu$-valued kernel of the bare lift with archimedean datum $P_0$, read through $\flat$:
\[
\Theta_\vartheta(g,x_f)=d\int_{G_\infty}\theta_{P_0\otimes\phi_f}\bigl(g,(x,x_f)\bigr)\,\rho_\mu(x)v^+\,dx ,\qquad d=\dim W_\mu ,
\]
$G_\infty=U(\cV_j)(E^+\otimes\R)$ with its Haar probability measure, $\phi_f$ the finite datum of \cref{p6:def:singlelift}\textup{(c)}. Then $v^{\mathsf H}G_\mu\Theta_\vartheta(g,x_f)=\theta_\vartheta[v](g,x_f)$ for all
$v\in W_\mu$, $g\in U(W_j)(\bbA)$, $x_f\in U(\cV_j)(\bbA_f)$; and for every $y\in\cG$ the form $(u_\vartheta y)(x_f)=\int_{[U(W_j)]}y(g)\Theta_\vartheta(g,x_f)\,dg$ is the image under $\flat$ of the bare lift of $y$ with datum
$P_0\otimes\phi_f$.
\end{lemma}
\begin{proof}
Write $\langle a,b\rangle=a^{\mathsf H}G_\mu b$, conjugate-linear in $a$; $\rho=\rho_\mu$ is unitary for it, and irreducible for the compact group $G_\infty=\prod_\tau U(n)$ (a tensor product over $\tau$ of
irreducible representations of the factors), as in Part~III, \xlab{p3:lem:defalg}. \emph{The kernel.} $\Wrep$ is a representation and $(x,x_f)=(1,x_f)(x,1)$, so
$\theta_{P_0\otimes\phi_f}(g,(x,x_f))=\theta_{(\Wrep_\infty(1,x)P_0)\otimes\phi_f}(g,(1,x_f))$, and by (FP-a) $\Wrep_\infty(1,x)P_0=P_{\overline{\rho(x)v^+}}\phi^0_\infty$. The map $\xi\mapsto P_\xi$ is linear, the theta
kernel is linear in the datum, and the integrand is continuous on the compact group, so
\[
\langle v,\Theta_\vartheta(g,x_f)\rangle=\theta_{P_{\bar c}\phi^0_\infty\otimes\phi_f}(g,(1,x_f)),\qquad c=d\int_{G_\infty}\overline{\langle v,\rho(x)v^+\rangle}\,\rho(x)v^+\,dx .
\]
\emph{Schur orthogonality} (Part~III, proof of \xlab{p3:lem:defalg}: $\int\langle\rho(z)b,a\rangle\langle c',\rho(z)e\rangle dz=d^{-1}\langle b,e\rangle\langle c',a\rangle$) with $b=e=v^+$, $a=v$, $c'=w$ gives, for every
$w\in W_\mu$, $\langle w,c\rangle=d\int\langle\rho(x)v^+,v\rangle\langle w,\rho(x)v^+\rangle dx=\langle v^+,v^+\rangle\langle w,v\rangle=\langle w,v\rangle$, since $\langle v^+,v^+\rangle=1$ (\xlab{p3:lem:defalg}). So $c=v$ and
the datum is $P_{\bar v}\phi^0_\infty\otimes\phi_f$: the right side is $\theta_\vartheta[v](g,x_f)$ (\cref{p6:gf:con:def:fockpoly}). \emph{The lift.} By definition of $\flat$, the image of the scalar lift
$F(x,x_f)=\int y(g)\theta_{P_0\otimes\phi_f}(g,(x,x_f))dg$ is $d\int_{G_\infty}F(x,x_f)\rho(x)v^+dx$; the double integral converges absolutely ($y$ is rapidly decreasing, the kernel is of moderate growth
uniformly for $x$ in the compact $G_\infty$), so Fubini gives the stated formula.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{AUT}\enspace \textup{(FP-a)}: archimedean substitution law]\label{p6:gf:fpa:lem:law}
For $x\in U(\cV_j)(E^+\otimes\R)$ and $u\in W_\mu$,
\[
\Wrep_\infty(1,x)\bigl(P_{\bar u}\phi^0_\infty\bigr)=P_{\overline{\rho_\mu(x)u}}\,\phi^0_\infty ,
\]
with $\Wrep=\Wrep_{\chi_W,\chi_V}$ of \cref{p6:def:singlelift}\textup{(a)}, the factor $\chi_W(\det x)$ included, $P_\xi$ the Fock polynomial of
\cref{p6:gf:con:def:fockpoly}, and $\rho_\mu$ the representation of $G_\infty=U(\cV_j)(E^+\otimes\R)$ on $W_\mu$ of Part~III, \xlab{p3:def:algform} \textup{(}through
the conjugate matrices\textup{)}.
\end{lemma}

\begin{proof}
\emph{Set-up and conventions.} By \cref{p6:def:singlelift}(a), $\Wrep$ is Part~III's $\Wrep_{a,b}$ (\xlab{p3:def:weilrep}(b)) for the pair $(V,V')=(W_j,\cV_j)$ with
$a=\chi_W$ on $\det$ of $U(\cV_j)$ and $b=\chi_V$ on $\det$ of $U(W_j)$. By (W4) of \xlab{p3:lem:weilformulas}, $\Wrep_\infty(1,x)$ acts on
$\bigotimes_\tau\mathrm{Pol}_\tau\,\phi^0_\infty$ as $\bigotimes_\tau\Wrep_\tau(1,x_\tau)$, so we work at one $\tau\in\Phi$ and write $h=x_\tau\in U(n)$, $n=r+t$. We use Part~III's
description of $\Wrep_\tau$ in \xlab{p3:gf:fockinputs} (proved in Part~III) with $V=W_j$ (rank $r$, signs $\varepsilon_c=1$ for $c<r_+$ and $\varepsilon_c=-1$ for
$c\ge r_+$, \xlab{p3:def:Yj}(d)) and $V'=\cV_j$ (rank $n$, all signs $+1$). Its variables $x_{ac}$ ($a$ a basis vector of $\cV_j$, $c$ one of $W_j$) are the Fock
variables $Z_\tau$ of \cref{p6:gf:con:def:fockpoly}; the sign of $x_{ac}$ is $\eta_{ac}=\varepsilon_c$. Write $X^+$, $X^-$ for the matrices of the variables in the columns
of positive, resp.\ negative, sign (in any fixed order of the columns; the order of \cref{p6:gf:con:def:fockpoly} is one of them). The weight of $a=\chi_W=\upsilon_1^{r_-}$ at
$\tau$ is $\mathrm w_a=r_-$: $\upsilon$ restricted to $U(1)(\bbA)$ has weight $1$ (Part~III, \xlab{p3:lem:upsilon}(b) and the sentence after its proof).

\emph{Step 1: the action of $U(n)$ on polynomials.} For every $h\in U(n)$ and $P\in\mathrm{Pol}_\tau$,
\begin{equation}\label{p6:gf:fpa:eq:subst}
\Wrep_\tau(1,h)P=P\bigl(h^{\mathsf T}X^+,\;h^{-1}X^-\bigr).
\end{equation}
For $A\in\GL_n(\C)$ and $P\in\mathrm{Pol}_\tau$ put $T_AP=\det(A)^{\mathrm w_a-r_-}P(A^{\mathsf T}X^+,A^{-1}X^-)$. Then $T_{AB}=T_AT_B$, each $T_A$ preserves the
finite-dimensional space $\mathrm{Pol}_{\le d}$ of polynomials of degree $\le d$, and $A\mapsto T_AP$ is polynomial in $A$, $\det(A)^{-1}$. Its derivative at $A=1$ in
the direction of the matrix unit $E_{ab}$ is, by the chain rule ($(1+sE_{ab})^{\mathsf T}X^+$ adds $s\,x_{ac}$ to the entry $(b,c)$, $(1+sE_{ab})^{-1}X^-$ subtracts
$s\,x_{bc}+O(s^2)$ from the entry $(a,c)$, $\det(1+sE_{ab})=1+s\delta_{ab}$),
\[
dT(E_{ab})=\sum_{c:\,\varepsilon_c=1}x_{ac}\,\partial_{bc}-\sum_{c:\,\varepsilon_c=-1}x_{bc}\,\partial_{ac}+(\mathrm w_a-r_-)\delta_{ab}.
\]
By (F1), $d\Wrep'(E_{ab})=\sum_cA_{ac}B_{bc}+\mathrm w_a\delta_{ab}$, with $A_{ac}B_{bc}=x_{ac}\partial_{bc}$ for $\varepsilon_c=1$ and $A_{ac}B_{bc}=-\partial_{ac}x_{bc}=-x_{bc}\partial_{ac}-\delta_{ab}$ for
$\varepsilon_c=-1$; there are $r_-$ columns of sign $-1$, so $d\Wrep'(E_{ab})=dT(E_{ab})$. Both sides are complex-linear in the Lie algebra element (\xlab{p3:gf:fockinputs}:
complexified derived action), so $d\Wrep'(X)=dT(X)$ on $\mathrm{Pol}_\tau$ for every $X\in\mathfrak u(n)$. Fix $X\in\mathfrak u(n)$ and $P\in\mathrm{Pol}_{\le d}$, and put
$Q(s)=T_{e^{sX}}P$, a $C^1$ path in $\mathrm{Pol}_{\le d}$ with $Q'(s)=dT(X)Q(s)=d\Wrep'(X)Q(s)$, and $u(s)=\Wrep_\tau(1,e^{-sX})Q(s)$. The vectors of $\mathrm{Pol}_\tau$ are smooth and
$\Wrep_\tau$ is unitary and strongly continuous (F1); on the finite-dimensional $\mathrm{Pol}_{\le d}$ the norm of the Fock space is equivalent to any other norm. Writing
$\frac1\sigma(u(s+\sigma)-u(s))=\Wrep_\tau(1,e^{-(s+\sigma)X})\frac1\sigma(Q(s+\sigma)-Q(s))+\Wrep_\tau(1,e^{-sX})\frac1\sigma(\Wrep_\tau(1,e^{-\sigma X})-1)Q(s)$, the first term tends to
$\Wrep_\tau(1,e^{-sX})Q'(s)$ and the second to $-\Wrep_\tau(1,e^{-sX})d\Wrep'(X)Q(s)$; so $u'=0$, $u(1)=u(0)=P$, i.e.\ $\Wrep_\tau(1,e^{X})P=T_{e^X}P$. Every
$h\in U(n)$ is $e^X$ with $X\in\mathfrak u(n)$ (diagonalise $h$ by a unitary matrix). Since $\mathrm w_a=r_-$, $T_h$ is \eqref{p6:gf:fpa:eq:subst}.

\emph{Step 2: substitution in a Fock polynomial.} For $A\in\GL_n(\C)$ and $\xi\in W_{\mu_\tau}$,
\begin{equation}\label{p6:gf:fpa:eq:fock}
P_\xi\bigl(A^{\mathsf T}X^+,\;A^{-1}X^-\bigr)=\det(A)^{-c}\,P_{\mathsf S(A)\xi},\qquad c=\textstyle\sum_h\kappa^-_\tau(h),
\end{equation}
with Part~III's Schur matrix, $\mathsf S(A)\xi=\xi\circ L_A$ (\xlab{p3:def:algform}; the notation preceding \cref{p6:gf:dual:fischer}). Indeed, for an $n\times s$ matrix $X$ and column numbers of height $\le s$,
Cauchy--Binet over the rows (as in \xlab{p3:def:algform}, ``Properties of $G_\lambda$'') gives $K_X(y)=\prod_C\det\bigl((y^{\mathsf T}X)_{[h(C)],[h(C)]}\bigr)$, a function of $y^{\mathsf T}X$; so
$K_{BX}=K_X\circ L_{B^{\mathsf T}}$ for every $B\in M_n(\C)$. For the star map $\star$ (paragraph before \cref{p6:gf:con:def:cartan}),
$\star(F\circ L_{A^{-\mathsf T}})(y)=\det(y)^cF(A^{-\mathsf T}y^{-\mathsf T}w_0)=\det(y)^cF((Ay)^{-\mathsf T}w_0)=\det(A)^{-c}(\star F)(Ay)$. Hence
$K_{A^{\mathsf T}X^+}\cdot\star K_{A^{-1}X^-}=(K_{X^+}\circ L_A)\cdot\star(K_{X^-}\circ L_{A^{-\mathsf T}})=\det(A)^{-c}\bigl(K_{X^+}\cdot\star K_{X^-}\bigr)\circ L_A$, and applying $\xi$
(coefficientwise in the letters) gives \eqref{p6:gf:fpa:eq:fock} by \cref{p6:gf:con:def:fockpoly}.

\emph{Step 3: conclusion.} At $\tau$, $\rho_\mu(x)$ acts by $\rho_{\mu_\tau}(\bar h)=\det(\bar h)^{-c}\mathsf S(\bar h)$ (\xlab{p3:def:algform}: the action through the conjugate matrix, determinant
exponent $-c$ by \cref{p6:gf:con:def:weights}). The entries of $\mathsf S(A)$ are polynomials in the entries of $A$ with integer coefficients (its rows are the coordinates of
$b_\iota(Ay)$ in the $\Z$-basis $(b_{\iota'})$), so $\overline{\mathsf S(\bar h)u}=\mathsf S(h)\bar u$ and $\overline{\rho_{\mu_\tau}(\bar h)u}=\det(h)^{-c}\mathsf S(h)\bar u$. By
\eqref{p6:gf:fpa:eq:subst} and \eqref{p6:gf:fpa:eq:fock} with $A=h$,
\[
\Wrep_\tau(1,h)P_{\bar u}=P_{\bar u}(h^{\mathsf T}X^+,h^{-1}X^-)=\det(h)^{-c}P_{\mathsf S(h)\bar u}=P_{\overline{\rho_{\mu_\tau}(\bar h)u}} .
\]
For several $\tau$, both sides are conjugate-linear in $u$, and for $u=\bigotimes_\tau u_\tau$ both are the products over $\tau$ of the factors just computed
(\cref{p6:gf:con:def:fockpoly}: $P_\xi$ is read at each $\tau$ and multiplied; $\rho_\mu=\bigotimes_\tau\rho_{\mu_\tau}$; (W4)).
\end{proof}

\begin{remark}[the scalars; a second derivation of Step 1]\label{p6:gf:fpa:rem:scalars}
(a) In Step 1 the weight $\mathrm w_a$ of $\chi_W$ cancels the vacuum weight $-r_-$ of the negative columns (Part~III's eq.\ \xlab{p3:gf:eq:vacweight} with $\varepsilon'_a=1$); the
factor $\det(h)^{-c}$ in Step 3 comes from the star map and is the determinant exponent of $\mu$. With a character $\chi_W$ of another weight $\mathrm w$ the law would acquire the
factor $\det(x_\tau)^{\mathrm w-r_-}$ at $\tau$: the choice $\chi_W=\upsilon_1^{r_-}$ of \cref{p6:def:singlelift}(a) is what makes the law hold. The formal proof uses the same first weight
(the number of negative signs) for the same reason.
(b) Step 1 also follows from Part~III's model without (F1): $\mathbf i(1,h)$, $X\mapsto hX$, preserves $|y|$ and the coordinate signs, so it fixes the vacuum function $\mathrm{vac}$ of Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}, and by
\xlab{p3:gf:prop:weilop}(d) it maps $\mathrm{vac}\cdot(P\circ x)$ to $\Delta(\mathbf i(1,h))\,\mathrm{vac}\cdot(P\circ x\circ h^{-1})$ with $\Delta(\mathbf i(1,h))=\overline{\det h}^{\,r_-}$ (the block of
$\mathbf i(1,h)$ on the coordinates of sign $-1$ is $h$ on each of the $r_-$ negative columns). In the coordinates of Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}, $x_{ac}(y)=\sqrt{2\pi s}\,\bar y_{ac}$ on
positive columns and $\sqrt{2\pi s}\,y_{ac}$ on negative ones; as $\overline{h^{-1}}=h^{\mathsf T}$, $x(h^{-1}y)$ has positive part $h^{\mathsf T}x^+(y)$ and negative part $h^{-1}x^-(y)$. With
the character $\det(h)^{r_-}$ and $|\det h|=1$ this is \eqref{p6:gf:fpa:eq:subst} again; the two derivations agree.
\end{remark}

\begin{lemma}[\NumberTag{AUT}\enspace \textup{(FP-b)}: $P_0$ is an edge]\label{p6:gf:fpb:lem:edge}
Fix $\tau\in\Phi$, write $\kappa^\pm=\kappa^\pm_\tau$, $c=\sum_h\kappa^-(h)$, and let $P_\tau$ be the factor at $\tau$ of $P_{v^+}$ \textup{(}\cref{p6:gf:fp:lem:P0}\textup{)}. Put
$\lambda=\varsigma_\tau$ \textup{(}the parameter on $W_j$\textup{)} and $\lambda'=\mu_\tau+\rho_n$ on $\cV_j$, $n=r+t$, where $\rho_n(a)=\frac{n-1}2-a$ and
\[
\mu_\tau(a)=\textstyle\sum_{h>a}\kappa^+(h)-\sum_{h\ge n-a}\kappa^-(h)\qquad(0\le a<n)
\]
is the highest weight of $W_{\mu_\tau}$. Let $\mathrm w_a=r_-$ and $\mathrm w_b=\frac n2-\kappa_j(\tau)$.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm w_a$, $\mathrm w_b$ are the weights at $\tau$ of $\chi_W$, $\chi_V$, and $(\lambda,\lambda')$ satisfy \textup{(M1)--(M3)} of Part~III, \xlab{p3:lem:localthetagen}, for the pair
$(W_j,\cV_j)$ and $\Wrep_{\chi_W,\chi_V}$.
\item $P_\tau$ is a joint harmonic for $(\lambda,\lambda')$ with respect to $\Wrep_{\chi_W,\chi_V}$ \textup{(}\xlab{p3:def:jointharmonic}\textup{)}.
\item Hence $P_0=P_{v^+}\phi^0_\infty$ is an edge \textup{(E1)--(E3)} \textup{(}\cref{p6:ex:ss:square}\textup{)} from $e_\varsigma$ on $W_j$ to $e_{\mu+\rho}$ on $\cV_j$, the type of the forms that
$\flat$ identifies with the algebraic forms of weight $\mu$ \textup{(}\xlab{p3:lem:defalg}\textup{)}, for the characters $(\chi_W,\chi_V)$ and every tame $\vartheta$; this is what
\cref{p6:def:singlelift}\textup{(b)} requires.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Conventions.} As in the proof of \cref{p6:gf:fpa:lem:law}: Part~III's \xlab{p3:gf:fockinputs} with $V=W_j$ (columns $c\in\{0,\dots,r-1\}$, $\varepsilon_c=1$ iff $c<r_+$) and $V'=\cV_j$
(rows $a\in\{0,\dots,n-1\}$, all signs $+1$), variables $x_{ac}$ of sign $\varepsilon_c$. Write $\varsigma=\varsigma_\tau$, $\kappa_j=\kappa_j(\tau)$, $\Delta=2r^8$, $\Delta'=r^8-\frac{t+1}2$. The entries of
$\varsigma$ strictly decrease (\xlab{p3:def:weights}), and so do those of $\lambda'$, as $\mu_\tau$ is non-increasing. \emph{Highest weight.} $\rho_{\mu_\tau}(A)=\det(A)^{-c}\mathsf S(A)$, and for diagonal
$A=\mathrm{diag}(z_0,\dots,z_{n-1})$, $\mathsf S(A)\mathrm{ev}_1=\mathrm{ev}_A$ with $b_i(A)=0$ unless every column of height $h$ is filled with $[h]$, when $b_i(A)=\prod_C z_0\cdots z_{h(C)-1}$; so
$v^+=\mathrm{ev}_1$ has weight $a\mapsto\#\{\text{columns of }\kappa^\mu\text{ of height}>a\}-c=\sum_{h>a}(\kappa^+(h)+\kappa^-(n-h))-c$, which is $\mu_\tau(a)$
(\cref{p6:gf:con:def:weights} for $\kappa^\mu$ and $c$). This is the weight of \xlab{p3:lem:defalg} ($\lambda'=\mu+\rho$ there).

\emph{(a) Weights.} $\mathrm w_a=r_-$ (proof of \cref{p6:gf:fpa:lem:law}). $\chi_V=\mu^0_j\vartheta\upsilon_1^{n/2}$ ($n$ is even, $r$ and $t$ being odd) has weight
$-\kappa_j(\tau)+0+\frac n2$: \xlab{p3:lem:mu0}, the weight $0$ of $\vartheta$ (\cref{p6:def:twist}) and the weight $1$ of $\upsilon_1$. Part~III's quantities are
$\xi_c=\varsigma(c)-\mathrm w_b+\frac n2=\varsigma(c)+\kappa_j$ (half the rank $n$ of $V'$) and $\xi'_a=\lambda'(a)-r_-+\frac r2$ (half the rank $r$ of $V$).
\emph{Three ranges of rows.} We use \cref{p6:gf:con:lem:muplus} ($\kappa^+(h)=\varsigma(h-1)-\varsigma(h)-1$ for $1\le h<r_+$, $\kappa^+(r_+)=\Delta'$, $\kappa^+(h)=0$ for $h>r_+$) and
\cref{p6:gf:con:lem:muminush} ($\kappa^-(h)=\Delta-1$ for $1\le h<r_-$, $\kappa^-(r_-)=\Delta'$, $\kappa^-(h)=0$ for $h>r_-$).
(i) $0\le a<r_+$: here $n-a>r_-$, so $\mu_\tau(a)=\sum_{h=a+1}^{r_+-1}(\varsigma(h-1)-\varsigma(h)-1)+\Delta'=\varsigma(a)-\varsigma(r_+-1)-(r_+-1-a)+\Delta'$, and
$\varsigma(r_+-1)=\varsigma(k+j-2)=-\kappa(\tau)-j\Delta=r^8-\kappa_j$. Hence $\lambda'(a)=\varsigma(a)+\kappa_j-r_++\frac r2$ and $\xi'_a=\varsigma(a)+\kappa_j=\xi_a$.
(ii) $r_+\le a<n-r_-$: $\mu_\tau(a)=0$, and $\xi'_a=\frac{n-1}2-a-r_-+\frac r2=\frac{t-1}2-(a-r_+)$; these $t$ rows give exactly the entries of $[t]$.
(iii) $a=n-r_-+i$, $0\le i<r_-$ (only for $j<m$): $\mu_\tau(a)=-\sum_{h\ge r_--i}\kappa^-(h)=-i(\Delta-1)-\Delta'$, and
$\xi'_a=\mu_\tau(a)-\frac{t+1}2-i=-i\Delta-r^8=-(i+\frac12)\Delta$. For the column $c=r_++i$ (index $c+2-k=j+1+i$), $\xi_c=-\kappa(\tau)-(j+1+i)\Delta+\kappa(\tau)+(j+\frac12)\Delta=-(i+\frac12)\Delta$.
\emph{(M2)} follows: $\{\xi'_a\}=\{\xi_c:c<r_+\}\sqcup[t]\sqcup\{\xi_c:c\ge r_+\}$. In particular $\lambda'=\mu_\tau+\rho_n$ is the parameter $\lambda'_j$ defined by (M2)
in \cref{p6:ch:rem:VI50}(2), so the type there is the type of the forms of weight $\mu$. \emph{(M3)}: as the $\xi'_a$ are distinct, $\xi'_a=\xi_c$ exactly for $a=c<r_+$ and for
$(a,c)=(n-r_-+i,r_++i)$. For $c\ge r_+$, $\xi_c<0$ and $\varepsilon'_a\varepsilon_c=-1$. For $c<r_+$, $\varepsilon'_a\varepsilon_c=1$ and $\xi_c>0$: if $k-1\le c$, then
$\xi_c=r^8+\kappa_j-\kappa_{c+2-k}\ge r^8$ ($c+2-k\le j$); if $c\le k-2$, then $\xi_c=\frac k2-1-c+\kappa(\tau)+(2j+1)r^8>0$, as $c<k\le r$ and $\kappa(\tau)\ge0$ (Part~II,
\xlab{lem:data-basic}(g), as in \xlab{p3:lem:gapcheckY}). \emph{(M1)}: $\varsigma$ has gap $\Delta$ for the signs of $W_j$ (\xlab{p3:lem:gapcheck}), and $\Delta\ge500N^3$ for $N=r+n=2r+t\le2n_m$
(the numerics in the proof of \xlab{p3:lem:gapcheckY}); for the definite $\cV_j$ the gap condition is empty. Both are Harish-Chandra parameters: $\varsigma$ by \xlab{p3:lem:gapcheck}, $\lambda'$
because $\mu_\tau$ is integral and non-increasing.

\emph{(b) The operators.} By \cref{p6:gf:fp:lem:P0}, $\pm P_\tau=\prod_h\det(X^+_{[h],[h]})^{\kappa^+(h)}\prod_h\det(X^-_{B_h,[h]})^{\kappa^-(h)}$, $B_h=\{n-h,\dots,n-1\}$, where the
columns of $X^+$ are the columns $c<r_+$ in order and column $h'$ of $X^-$ is the column $r-1-h'$; so the negative minor of height $h$ uses the columns $r-h,\dots,r-1$. $P_\tau\ne0$, a
product of minors of a matrix of independent variables. From (F1) (as in the proof of \cref{p6:gf:fpa:lem:law}, and \xlab{p3:gf:sides}(b)): for $a\ne b$,
$d\Wrep'(E_{ab})=\sum_{\varepsilon_c=1}x_{ac}\partial_{bc}-\sum_{\varepsilon_c=-1}x_{bc}\partial_{ac}$, and $d\Wrep'(E_{aa})=\sum_{\varepsilon_c=1}x_{ac}\partial_{ac}-\sum_{\varepsilon_c=-1}x_{ac}\partial_{ac}$
($\mathrm w_a=r_-$); for columns $a\ne b$ of the same sign, $d\Wrep(E_{ab})=-\sum_{\rm rows}x_{\cdot b}\partial_{\cdot a}$ if both are positive ($-B_{ra}A_{rb}=-\partial_{ra}x_{rb}$) and
$d\Wrep(E_{ab})=\sum_{\rm rows}x_{\cdot a}\partial_{\cdot b}$ if both are negative ($-B_{ra}A_{rb}=x_{ra}\partial_{rb}$). Each operator $x_{\cdot}\partial_{\cdot}$ is a derivation; on a minor it replaces one row
(or column) by another one, so a minor containing both lines is killed, and by the Leibniz rule an operator that kills every factor kills $P_\tau$.
\emph{(U1) $=$ (J2).} Let $a<b$, i.e.\ $\lambda'(b)<\lambda'(a)$. The positive part replaces row $b$ by row $a$ in a positive minor $\det(X^+_{[h],[h]})$ containing row $b$, i.e.\ $b<h$; then
$a<h$ and the minor has two equal rows. The negative part replaces row $a$ by row $b$ in a negative minor containing row $a$, i.e.\ $a\ge n-h$; then $b\in B_h$ too. So
$d\Wrep'(E_{ab})P_\tau=0$. Each minor is linear in each of its rows, so $d\Wrep'(E_{aa})P_\tau=(\#\{\text{positive minors through row }a\}-\#\{\text{negative minors through row }a\})P_\tau=
\mu_\tau(a)P_\tau$. By Part~III's \xlab{p3:gf:eq:Lambda} with all signs $+1$ and $\lambda'$ strictly decreasing, $\Lambda(\lambda')_a=\lambda'(a)+\frac12(a-(n-1-a))=\mu_\tau(a)$. So
$P_\tau$ is $K'$-highest of weight $\Lambda(\lambda')$ for $\lambda'$.
\emph{(U2).} Let $a>b$ be columns of one sign, i.e.\ $\lambda_a<\lambda_b$. If both are positive, $d\Wrep(E_{ab})$ replaces column $a$ by column $b$ in a positive minor containing column $a$
($a<h$), which also contains $b<a$; negative minors have no positive variables. If both are negative, it replaces column $b$ by column $a$ in a negative minor containing column $b$
($b\ge r-h$), which also contains $a>b$. So $d\Wrep(E_{ab})P_\tau=0$.
\emph{(U3).} All rows of $\cV_j$ have sign $+1$, so the first condition of termwise harmonicity (\xlab{p3:gf:eq:laplacians} and the paragraph after it) is empty. The positive minors
involve only the rows $<r_+$ (heights $\le r_+$), the negative ones only the rows $\ge n-r_-$ (heights $\le r_-$), and $r_++r_-=r<n$: no monomial of $P_\tau$ contains variables of one row
from columns of both signs. So $P_\tau$ is termwise harmonic, hence satisfies (J3).
By (a), \xlab{p3:gf:jhunique} applies: $P_\tau\ne0$ satisfies (U1)--(U3), so it is a non-zero multiple of the joint harmonic of \xlab{p3:gf:jhexist}. The conditions (J1)--(J3) are linear,
so $P_\tau$ is a joint harmonic for $(\lambda,\lambda')$.

\emph{(c).} By (a) and (b) at every $\tau$, $P_0=\bigotimes_\tau P_\tau\phi^0_\tau$ is a product of joint harmonics whose parameters and weights satisfy (M1)--(M3); by \cref{p6:ex:ss:square}, paragraph
``Types, edges'' (two-weight form of \xlab{p3:lem:localthetagen}), it is an edge from $e_\varsigma$ to $e_{\lambda'}$, $\lambda'=\mu+\rho$. Neither $P_0$ nor $\mathrm w_a$, $\mathrm w_b$ depends on $\vartheta$.
\emph{Inherited} (at this place, through \cref{p6:ex:ss:square}): \xlab{p3:prop:thetagen} and \xlab{p3:lem:localthetagen}(i), (ii), (iv), hence, with no open box, the cited items behind Part~III's (DS2) and (FJ1), (FJ2) as
declared in \cref{p6:ex:ss:square} and \cref{p6:rem:inherits}(2) (proved in the proofs of Part~III, \xlab{p3:gf:fockinputs} and \xlab{p3:lem:localthetagen}(iv); the latter uses (DS2)).
\end{proof}

\begin{remark}[the weights on $W_j$]\label{p6:gf:fpb:rem:weights}
The proof of (b) does not compute the $K_\tau$-weights of $P_\tau$ for $U(W_j)$; they follow from uniqueness. Directly, $d\Wrep(E_{cc})$ multiplies $P_\tau$ by
$-\sum_{h>c}\kappa^+(h)-\mathrm w_b$ for $c<r_+$ and by $\sum_{h>r-1-c}\kappa^-(h)+n-\mathrm w_b$ for $c\ge r_+$ (vacuum weights of \xlab{p3:gf:eq:vacweight}); that these numbers are
$-\Lambda(\varsigma)_c$ is (J1).
\end{remark}
 
\noindent\emph{Status of (FP).} By \cref{p6:gf:fp:lem:schur} and \cref{p6:gf:fpa:lem:law} ((FP-a)), $v^{\mathsf H}G_\mu\Theta_\vartheta=\theta_\vartheta[v]$ for the datum
$P_0=P_{v^+}\phi^0_\infty$, and by \cref{p6:gf:fpb:lem:edge} ((FP-b)) $P_0$ is an edge as \cref{p6:def:singlelift}\textup{(b)} requires; so (FP) holds, with the inheritance
declared in \cref{p6:gf:fpb:lem:edge}(c). The edge of \cref{p6:def:singlelift}(b) is taken to be $P_0$ (an edge of the same type is a non-zero multiple of it, by the uniqueness
of joint harmonics, Part~III, \xlab{p3:gf:jhunique}; another choice changes $c_{\gamma_i}$, hence $c^\circ_i$, by a twist-free non-zero factor). The adjunction of \cref{p6:gf:gl:adj}
(\cref{p6:gf:gl:adj}) uses the identity, i.e.\ (FP-a), which inherits no open box; that $u_\vartheta$ there is the single lift of \cref{p6:def:singlelift}, with $P_0$ as its edge
datum, is (FP-b), which inherits the cited items declared in \cref{p6:gf:fpb:lem:edge}(c) (no open box).
 
\begin{definition}[point forms, product forms, the gluing map]\label{p6:gf:con:def:glue}
For $x\in U(\cV_j)(\bbA_f)$ and $v\in W_\mu$, $\delta_xv$ is the point form of \cref{p6:sl:ss:construction}. The \emph{Cartan product}
$\odot\colon W_{\mu^+}\times W_{\mu^-}\to W_\mu$ is that of \cref{p6:gf:con:def:cartan}. For a table $\zeta$ (\cref{p6:sl:lem:frame}:
classes $c\in\mathcal C^\circ$ with representatives $g_c$)
\[
\gl_\vartheta\zeta=M^{l_1}\sum_{(i,c)\in\mathcal C_j\times\mathcal C^\circ}\ \sum_{h\in\mathcal C''_i}\delta_{(h,g_c)\gamma_i}\bigl(\varphi''_{\vartheta,i}(h)\odot\zeta_i(g_c)\bigr),
\]
$\mathcal C''_i$ a set of representatives of the classes of $U(V'')$ at $J_{\Lambda_i}(\vartheta)$, $\varphi''_{\vartheta,i}$ the first factor of
\cref{p6:gf:ol:def:first}(F5), $(h,g_c)$ the block-diagonal point. The representatives $g_c$ and the sets $\mathcal C''_i$ are fixed once (as in the formal proof); the proofs of
\cref{p6:sl:prop:gluing,p6:sl:lem:intsize} do not use independence of these choices. This is $\varpi_{\rm loss}=M^{l_1}$.

\end{definition}
\begin{definition}[tables]\label{p6:gf:con:def:tables}
A \emph{table} is a tuple $\zeta=(\zeta_i)_{i\in\mathcal C_j}$ of functions $\zeta_i\colon U(V^\circ)(\bbA_f)\to W_{\mu^-}$ whose complex conjugates $\bar\zeta_i$ are forms of weight $\mu^-$ and level
$J(\varpi^2)$ (Part~III, \xlab{p3:def:algform}); equivalently $\zeta_i(\gamma gk)=\overline{\rho_{\mu^-}(\gamma)}\,\zeta_i(g)$ for $\gamma\in U(V^\circ)(E^+)$, $k\in J(\varpi^2)$: the $\zeta_i$ transform by the
contragredient of $\rho_{\mu^-}$, as the second factor of $\odot$ does (\cref{p6:gf:con:lem:cartan}(iv) and the remark after it). As the stabilisers are trivial, a table is the same as
arbitrary values $\zeta_i(g_c)$ at the fixed representatives, and the inner product $\sum_{(i,c)}\zeta_i(g_c)^{\mathsf H}G^\circ\zeta'_i(g_c)$ and the norms $\|\zeta\|_\sigma$ are unchanged.
``$\bar\zeta$ integral at $\iota'$'' means that every $\bar\zeta_i$ is integral at $\iota'$ in the sense of \xlab{p3:def:integral}.
\end{definition}
\noindent With this definition the integrality of tables in \cref{p6:sl:lem:intsize}(a), \cref{p6:sl:lem:frame} and the gauge at the fixed representatives used for $\odot$
(\cref{p6:gf:is:G2}) match; tuples of forms of weight $\mu^-$ (rather than their conjugates) would not. The formal proof works with values at fixed
representatives and the gauge of $\bar\zeta$ at $\iota\circ c$, which is this definition.

\begin{definition}[the kernels on $V^\circ$ and the period map]\label{p6:gf:con:def:thetacirc}
For a function $\eta$ on $U(V^\circ)(\bbA_f)$ given by its values at the representatives $g_c$ (a component $\zeta_i$ of a table, or a form of weight $\mu^-$ and level $J(\varpi^2)$),
$\theta^\circ(\eta)(g)=\sum_{c\in\mathcal C^\circ}\theta_{W_j,V^\circ}\bigl(g,g_c;\ \mathbf 1[X\equiv\iota_z\bmod\varpi^2]\otimes P^-(\eta(g_c))\bigr)$, with the theta kernel of
$(W_j,V^\circ)$ with the characters $(\chi_W,\chi_V/\nu'')$ ($\nu''$ the character of the first factors, \cref{p6:gf:ol:def:data}(D2)), the datum the indicator of
$\iota_z$ modulo $\varpi^2$ at the chosen places and the vacuum elsewhere, and the archimedean Fock polynomial $P^-(v)$ of $\bar v$ in the letters of
the negative basis vectors of $W_j$ (the formal proof's letter polynomial with sign $-1$). It is conjugate-linear in $\eta$. The period map $\Theta^\circ$ is defined in
\cref{p6:sl:ss:construction} with $c^\circ_i$ fixed in the proof of \cref{p6:sl:prop:gluing}.
\end{definition}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace number of choices; (C2) of the frame lemma]\label{p6:gf:con:lem:count}
The number of choices in the frame construction is bounded as follows:
\[
\#\mathcal C_j\le\exp(A_\Dat/3).
\]
\end{lemma}
\begin{proof}
A choice is a matrix $\Lambda\in M_{3m\times(r+9m+1)}(\cO_\varpi)$, a class of $U(W^\flat)$ ($W^\flat=I_{6m+1}$) at level $J(\varpi^2)$, and a map
$\Phi\times\{1,\dots,r^8-\frac{t+1}2\}\times\{1,\dots,2m\}\to F$ (\cref{p6:gf:ol:def:data}). Now
$\#\cO_\varpi=M^{2f}\le b^{44f}$ ((L1); the $2f$ chosen places have degree one), $3m(r+9m+1)\le6mr$, the classes number at most $e^{x^{30}}$
(Part~III, \xlab{p3:lem:classbound}, level containing that of $M^2$, as in the proof of \cref{p6:sl:lem:frame}), and $\#F=6m+1$. So
$\log\#\mathcal C_j\le264fmr\log b+x^{30}+2fmr^8\log(7m)\le fm\,x^{41}+x^{30}\le\frac13fmb\log^2b$, as $r\le3x^5$, $\log b\le x$, $b\ge x^{10^{12}}$.
\end{proof}
 
\begin{proposition}[\NumberTag{AUT}\enspace gluing identity]\label{p6:sl:prop:gluing}
There are numbers $c'_\vartheta$ \textup{(}the twist factor\textup{)} with $c'_\vartheta\,\gl_\vartheta^*u_\vartheta=\Theta^\circ$ for every twist $\vartheta$.
\end{proposition}
\begin{proof}

\emph{Kernels and descent.} Write the single lift as an algebraic form, $(u_\vartheta y)(x)=\int_{[U(W_j)]}y(g)\,\Theta_\vartheta(g,x)\,dg$, with the
$W_\mu$-valued theta kernel $\Theta_\vartheta$ of \cref{p6:def:singlelift} read through $\flat$ (Part~III, \xlab{p3:lem:defalg}); for $v\in W_\mu$ put
$\theta_\vartheta[v](g,x):=v^{\mathsf H}G_\mu\Theta_\vartheta(g,x)$, conjugate-linear in $v$: the scalar theta kernel of the pair with the data of \cref{p6:def:singlelift}
at the finite places and the Fock polynomial $P_{\bar v}$ of \cref{p6:gf:con:def:fockpoly} at the real places. (That $v^{\mathsf H}G_\mu\Theta_\vartheta$ \emph{is} this kernel is (FP), proved in Part~VI:
(FP-a) for the kernel identity, (FP-b) for $P_0$ being the edge of \cref{p6:def:singlelift}(b), through Part~III's \xlab{p3:lem:localthetagen} (\cref{p6:gf:fpb:lem:edge}(c));
the formal proof defines the lift through these kernels.)

\begin{lemma}[\NumberTag{AUT}\enspace adjunction for point forms]\label{p6:gf:gl:adj}
For $y\in\cG$, $x\in U(\cV_j)(\bbA_f)$ and $v\in W_\mu$: $\langle\delta_xv,u_\vartheta y\rangle=\int_{[U(W_j)]}y(g)\,\theta_\vartheta[v](g,x)\,dg$.
\end{lemma}
\begin{proof}
By \cref{p6:sl:ss:construction}, $\langle\delta_xv,\varphi\rangle=v^{\mathsf H}G_\mu\varphi(x)$ for every form $\varphi$; take $\varphi=u_\vartheta y$, insert the integral
defining $(u_\vartheta y)(x)$, and move the constant vector $v^{\mathsf H}G_\mu$ inside.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace kernel at a glued point]\label{p6:gf:gl:K}
For a choice $i$, $h\in U(V'')(\bbA_f)$, $h^\circ\in U(V^\circ)(\bbA_f)$, $a\in W_{\mu^+}$, $b\in W_{\mu^-}$ and $g\in U(W_j)(\bbA)$:
\[
\theta_\vartheta[a\odot b]\bigl(g,(h,h^\circ)\gamma_i\bigr)=c_{\gamma_i}\sum_{Y\in\Gamma_\varpi}\theta''_{\vartheta,\Lambda_i}[a](g\tilde Y,h)\;
\theta^\circ_{\rm ker}[b](g\tilde Y,h^\circ),
\]
where $\theta''_{\vartheta,\Lambda}[a]=\theta''_{\vartheta,\Lambda}[\ell(\bar a)]$ is the kernel of \cref{p6:gf:ol:def:first}\textup{(F3)} \textup{(}the pair $(W_j,V'')$, characters $(\chi_W,\nu''_\vartheta)$,
the column datum $c_\Lambda$ modulo $\mathfrak m_\vartheta$, the polynomial $\ell(\bar a)$ in the positive letters of the rows $N''$\textup{)}, and $\theta^\circ_{\rm ker}[b](g,h^\circ)$ is the kernel of
\cref{p6:gf:con:def:thetacirc} at $(g,h^\circ)$ \textup{(}the pair $(W_j,V^\circ)$, characters $(\chi_W,\chi_V/\nu''_\vartheta)$, the indicator of $\iota_z$ modulo $\varpi^2$ at the
chosen places, the vacuum elsewhere, the polynomial $P^-(b)$\textup{)}.
\end{lemma}
\begin{proof}
Write $\gamma=\gamma_i$, $\Lambda=\Lambda_i$, $x=(h,h^\circ)$, $A$ for the set of chosen places, and $\Wrep=\Wrep_{\chi_W,\chi_V}$. By \cref{p6:gf:con:def:fockpoly}, $\theta_\vartheta[a\odot b]$
is the kernel of the datum $\phi=P\phi^0_\infty\otimes\phi_f$ with $P=P_{\overline{a\odot b}}$; as $\Wrep$ is a representation of $U(W_j)(\bbA)\times U(\cV_j)(\bbA)$,
$\theta_\phi(g,x\gamma)=\theta_{\Wrep(1,\gamma)\phi}(g,x)$.

\emph{Step 1 (the change of lattice).} $\gamma$ is $1$ outside the places below $A$, so $\Wrep(1,\gamma)$ acts only on the components at the $w\in A$, where $\phi_f$ is the
function $\Psi_w(X)=\mathbf 1[X\in M_{n\times r}(\cO_w),\ X\equiv\iota_R\bmod w]$ of the Schr\"odinger model ($n=r+t$, $\iota_R$ the inclusion of the rows $R$, \cref{p6:def:singlelift}(c)).
By Part~III, \xlab{p3:gf:lem:splitplace} (for the pair $(W_j,\cV_j)$: $g$ of rank $r$, $h$ of rank $n$, $a=\chi_W$),
$\Wrep(1,\gamma)\Psi_w(X)=\chi_{W,r}(\delta_w)|\delta_w|_w^{-r/2}\,\Psi_w(\gamma_w^{-1}X)$, $\delta_w=\det\gamma_w$; the product of the scalars over $w\in A$ is $c_\gamma$
(\cref{p6:gf:con:def:glued}). Let $X\in M_{n\times r}(E_w)$. If $\gamma_w^{-1}X$ is integral then so is $X=\gamma_w(\gamma_w^{-1}X)$, since $\gamma_w$ is integral: $\varpi$ is a unit at $\bar w$ (no chosen place is conjugate to a chosen place), so $\gamma_{\bar w}^{-1}=\varpi^{-1}(\varpi\gamma^{-1})_{\bar w}$ is integral, and $\gamma_w=\overline{\gamma_{\bar w}^{-1}}^{\mathsf T}$ by unitarity for the standard form; and $\gamma_w^{-1}X\equiv\iota_R\bmod\varpi$ iff
$(\varpi\gamma_w^{-1})X\equiv\varpi\iota_R\bmod\varpi^2$. Conversely, if $X$ is integral and $(\varpi\gamma_w^{-1})X\equiv\varpi\iota_R\bmod\varpi^2$, then $\varpi\gamma_w^{-1}X\in\varpi M(\cO_w)$,
so $\gamma_w^{-1}X$ is integral. Hence, with $\bar\gamma^\flat=\varpi\gamma^{-1}\bmod\varpi^2$,
\[
\Wrep(1,\gamma)\phi=c_\gamma\,P\phi^0_\infty\otimes\bigl(\mathbf 1[X\text{ integral},\ \bar\gamma^\flat\bar X\equiv\varpi\iota_R]\bigr)_{w\in A}\otimes(\text{the data of }\phi_f\text{ off }A).
\]

\emph{Step 2 (the sum over $Y$).} By gluedness (i) (\cref{p6:gf:con:def:glued}) and the uniqueness of $Y$ there, for integral $X$,
$\mathbf 1[\bar\gamma^\flat\bar X\equiv\varpi\iota_R]=\sum_{Y\in\Gamma_\varpi}\mathbf 1[\bar XY\text{ block normalised for }\Lambda]$. For $Y\in\Gamma_\varpi$ the lift $\tilde Y\in U(W_j)(\widehat\cO)$
(\cref{p6:gf:con:def:levels}) is $1$ off the places below $A$ and has $w$-component an integral lift $\tilde Y_w$ of $Y$ with $\det\tilde Y_w\equiv1\bmod w$. By
\xlab{p3:gf:lem:splitplace} with $h=1$, $\Wrep(\tilde Y,1)\Psi(X)=\chi_b(\det\tilde Y_w)^{-1}|\det\tilde Y_w|_w^{n/2}\Psi(X\tilde Y_w)$ with $b=\chi_V$; here $|\det\tilde Y_w|_w=1$ and
$\chi_b(\det\tilde Y_w)=\chi_V(\det\tilde Y_w/\overline{\det\tilde Y_w})\upsilon(\det\tilde Y_w)^{-n}=\omega^j(\det Y\bmod w)=1$ ($\upsilon$ is trivial on units, Part~III, \xlab{p3:def:weildata}; the
tame part of $\chi_V$ at $w$ is $\omega^j$, \cref{p6:def:singlelift}(a)). Integrality and block normalisation of $X\tilde Y_w$ depend only on $X$ and $Y$, so
\[
\Wrep(1,\gamma)\phi=c_\gamma\sum_{Y\in\Gamma_\varpi}\Wrep(\tilde Y,1)\phi_1,
\]
where
\[
\phi_1=P\phi^0_\infty\otimes\bigl(\mathbf 1[X\text{ integral, block normalised for }\Lambda]\bigr)_{w\in A}
\otimes(\phi_f\text{ off }A),
\]
and $\theta_{\Wrep(\tilde Y,1)\phi_1}(g,x)=\theta_{\phi_1}(g\tilde Y,x)$.

\emph{Step 3 (the product datum).} Split $X=\binom{X''}{X^\circ}$ along $\cV_j=V''\oplus V^\circ$ (rows $N''$, $N^\circ$). At $w\in A$,
$\mathbf 1[X\text{ integral, block normalised}]=\mathbf 1[X''\text{ integral},\ w_\Lambda\bar X''\equiv w_\Lambda\iota_R]\cdot\mathbf 1[X^\circ\text{ integral},\ \bar X^\circ\equiv\iota_z]$
(\cref{p6:gf:con:def:glued}). The first factor is $c_\Lambda(\bar X'')$ of (F2) at $w$: the condition $w_\Lambda\bar X''\equiv w_\Lambda\iota_R$ is $\Lambda\bar X''=\Lambda\iota_R$ together with
$\varpi\bar X''\equiv\varpi\iota_R$, i.e.\ $X''\equiv\iota_R\bmod\varpi$ ($w_\Lambda$ is $\Lambda$ over $\varpi\cdot1$), and on this set the character $\omega^j(\det X''_R\bmod w)$ of (F2) is $1$, as
$X''_R\equiv1\bmod w$. At $w\in Q$ the datum of \cref{p6:def:singlelift}(c) is $\psi_w(\det X_R\bmod w)$ on integral $X$ (and $0$ if $X_R$ is not invertible modulo $w$), with
$X_R=X''_R$ the rows $R\subset N''$; it is $c_\Lambda(X'')$ at $w$ (the character $\chi'_{\mathfrak m}$ of (D3) at $w\in Q$ is $\psi_{\vartheta,w}$, $\omega$ being trivial off $A$)
times the vacuum $\mathbf 1[X^\circ\text{ integral}]$. Off $A\cup Q$ both data are the vacua, which are tensor products. So the finite part of $\phi_1$ is
$c_\Lambda(\bar X'')\cdot\Psi^\circ(X^\circ)$ with $\Psi^\circ$ the finite datum of $\theta^\circ_{\rm ker}$, read modulo $\mathfrak m_\vartheta$ and $\varpi^2$. By \cref{p6:gf:con:lem:fockprod}(c),
$P=\ell(\bar a)(X^+_{N''})\cdot P^-(b)$, a product of polynomials in the Fock variables of the rows $N''$ and of the rows $N^\circ$. The characters split as
$\chi_V=\nu''_\vartheta\cdot(\chi_V/\nu''_\vartheta)$ on $\det$ of $U(W_j)$, with $\chi_W$ shared. By \cref{p6:gf:ol:lem:laws}(c) (sums in the second space; it uses Part~III's global splitting
\xlab{p3:gf:lem:globalsplit}, proved in Part~III),
\[
\theta_{\phi_1}\bigl(g',(h,h^\circ)\bigr)=\theta''_{\vartheta,\Lambda}[\ell(\bar a)](g',h)\cdot\theta^\circ_{\rm ker}[b](g',h^\circ)\qquad(g'\in U(W_j)(\bbA)).
\]
Take $g'=g\tilde Y$ and sum over $Y$ with the factor $c_\gamma$.
\end{proof}
\noindent\emph{Remarks on the kernel identity.} (1) The formal proof states the conjugate identity for its descent $\overline{\theta[P_{\bar\xi}]}$, linear in $\xi$; conjugating gives the lemma with
$c_{\gamma_i}$ unconjugated. (2) No see-saw principle is used beyond the factorisation of kernels along $V''\oplus V^\circ$ (\cref{p6:gf:ol:lem:laws}(c)). (3) The lemma
uses (FP) of Part~VI (proved; (FP-a) and (FP-b)) only through the reading of $\theta_\vartheta[v]$ as the kernel of $u_\vartheta$ (adjunction below), not in its own proof.

\begin{proof}[Proof of \cref{p6:sl:prop:gluing}]
Let $y\in\cG$ and $\zeta$ a table. By \cref{p6:gf:con:def:glue} and \cref{p6:gf:gl:adj},
\[
\langle\zeta,\gl_\vartheta^*u_\vartheta y\rangle=\langle\gl_\vartheta\zeta,u_\vartheta y\rangle
=M^{l_1}\sum_{(i,c)}\sum_{h\in\mathcal C''_i}\int y(g)\,\theta_\vartheta[\varphi''_{\vartheta,i}(h)\odot\zeta_i(g_c)]\bigl(g,(h,g_c)\gamma_i\bigr)\,dg
\]
($M^{l_1}$ is real). Insert \cref{p6:gf:gl:K}. Summing over $h\in\mathcal C''_i$ gives the theta series $\Xi_{\vartheta,i}$ of the first factor (\cref{p6:gf:ol:def:data}: the
class sum at level $J_{\Lambda_i}$ of $\theta''_{\vartheta,\Lambda_i}$ with the polynomial of $\overline{\varphi''_{\vartheta,i}(h)}$), and
summing over $c$ gives $\theta^\circ(\zeta_i)$ (\cref{p6:gf:con:def:thetacirc}); so
\[
\langle\gl_\vartheta\zeta,u_\vartheta y\rangle=M^{l_1}\sum_{i\in\mathcal C_j}c_{\gamma_i}\sum_{Y\in\Gamma_\varpi}\int y(g)\,\Xi_{\vartheta,i}(g\tilde Y)\,\theta^\circ(\zeta_i)(g\tilde Y)\,dg .
\]
The good form $y$ has level
$K(\pi_M)\ni\tilde Y$, so $y(g\tilde Y)=y(g)$; the measure is right invariant; and the integrals converge absolutely ($y$ is rapidly decreasing, Part~III, \xlab{p3:prop:typeiscusp}, which rests on Wallach's theorem (source opened) and the rapid decay of forms of type $e_\lambda$, proved in Part~III without Siegel sets (\xlab{p3:gf:siegel:decay}, through \xlab{p6:gf:cusp}); $\Xi_{\vartheta,i}$ and $\theta^\circ(\zeta_i)$ are finite sums
of theta kernels, of moderate growth by \xlab{p3:lem:moderate}(b)).
Hence every $Y$ gives the same integral, and
\[
\langle\zeta,\gl_\vartheta^*u_\vartheta y\rangle=M^{l_1}\,\#\Gamma_\varpi\sum_ic_{\gamma_i}\int_{[U(W_j)]}y\,\Xi_{\vartheta,i}\,\theta^\circ(\zeta_i)\,dg .
\]
By \cref{p6:sl:prop:oneline}, $c'_\vartheta\Xi_{\vartheta,i}=c''\Fnat_i$. Multiplying by $c'_\vartheta$ (and noting that $\langle\zeta,\cdot\rangle$ is linear in the
second variable),
\[
\langle\zeta,c'_\vartheta\gl_\vartheta^*u_\vartheta y\rangle=\sum_ic^\circ_i\int y\,\Fnat_i\,\theta^\circ(\zeta_i)\,dg=\langle\zeta,\Theta^\circ y\rangle,\qquad
c^\circ_i:=M^{l_1}\,\#\Gamma_\varpi\,c''\,c_{\gamma_i},
\]
which is the definition of $\Theta^\circ$ with these constants. They are non-zero ($c''\ne0$, $|c_{\gamma_i}|=|\delta|^{-r/2}\ne0$) and independent of $\vartheta$
(\cref{p6:gf:con:def:glued}). As $\zeta$ is arbitrary, $c'_\vartheta\gl_\vartheta^*u_\vartheta=\Theta^\circ$.
\end{proof}

\begin{remark}[relation to the literature and to the formal proof]\label{p6:gf:gl:rem}
The unfolding is the see-saw principle (Kudla \cite{Kudla1984}) for $U(W_j)\times(U(V'')\times U(V^\circ))\subset U(W_j)\times U(\cV_j)$, in an
explicit integral form with a change of lattice at the chosen places; here it is used only through the kernel identity (K), the adjunction and the
invariance of good forms under $\Gamma_\varpi$. The constants: the text's outline had $c^\circ_i=\overline{c''}c_{L_i}\cdot(\text{index})$; with the
first factor $\varphi''=\overline{c''\Upsilon}$ entering $\Xi_{\vartheta,i}$ through its conjugate (as in \cref{p6:gf:ol:def:data}) the factor is $c''$, and the index
is $\#\Gamma_\varpi$ together with $M^{l_1}$. Only $c^\circ_i\ne0$ and its independence of $\vartheta$ are used later (\cref{p6:sl:prop:kappa}).
\end{remark}
 \end{proof}

\begin{definition}[the Hecke-value product $\Gamma_j$]\label{p6:sl:def:Gamma}
Let $z_*=7(m/2)+k/2$, $z_+=m$, $z_-=m/2$, $n_j=j+(t-11m-1)/2$, and consider the three pairs (\cref{p6:def:pairs})
\[
p_*=(\nu_*,z_*),\ \nu_*=\mu^0_j\upsilon^{n_j};\qquad p_\pm=(\nu_\pm,z_\pm),\ \nu_\pm=\upsilon^{-z_\pm}\chi_M^{\pm j},
\]
with signs $s_*=1$, $s_\pm=\pm1$ ($\mu^0_j$ the character of the $j$-th lift, $\chi_M$ of weight $0$ and tame part $\omega$, $\upsilon$ the
splitting character; Part~III, \xlab{p3:def:chars}, \xlab{p3:def:weildata}). For a twist $\vartheta$ put
\[
\Gamma_j(\vartheta)=\prod_{p\in\{p_*,p_+,p_-\}}\Lprod\bigl((\nu_p\vartheta^{s_p})^{-1},z_p\bigr),
\]
where $\Lprod(\nu,z)$ is the product of $|L^{S\cup Q(\vartheta)}(k,\nu)|^2$ over $1\le k\le z$ and of the norms of the places of $S\cup
Q(\vartheta)$ as in \cref{p6:thm:exchange} ($S$ the chosen places). This is the $\Gamma_j$ of \cref{p6:thm:comparison}(ii).
\end{definition}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace $p_*$ carries main pairs]\label{p6:sl:lem:mainpair}
For $7(m/2)<z\le z_*$ the pair $(\nu_*,z)$ is a main pair for $j$ \textup{(}\cref{p6:def:pairs}\textup{)}.
\end{lemma}
\begin{proof}
$\nu_*$ has weight $-c$ with $c(\tau)=\kappa_j(\tau)-n_j$ and tame part $\omega^j$ ($\mu^0_j$ has weight $-\kappa_j$ and tame part
$\omega^j$; $\upsilon$ has weight $1$ and trivial tame part). Here $w_j=\kappa_j$. Then $c\le w_j$ as $n_j\ge0$, and $c\ge w_j+r-t$ as
$n_j\le m+t/2\le t-r$ ($t=5r$, $m\le r$). For $z$: $z>7m/2>m$; $z\le z_*\le 7m/2+r/2\le r$ as $m\le r/7$; $z\ge10$ as $m\ge6$; and
$z\le z_*\le\kappa_j(\tau)-n_j=c(\tau)\le\kappa_j(\tau)\le4b$. The scale facts
$m\le r/7$, $m\ge 6$ follow from Part~II (\xlab{def:data}: $\sqrt x\le m\le2\sqrt x$, $r\ge x^5$, $x$ large).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace the first exchange: equal rank]\label{p6:sl:lem:equalrank}
Let $m'=2e>0$ and exponents $k_\tau\in\N$. There is $C$, depending only on $m'$ and $(k_\tau)$, such that for every modulus $\mathfrak m$,
character $\chi$ of $(\cO_E/\mathfrak m)^\times$ and character $\alpha$ of $U(1)(\bbA)$ of weight $-k$ that is tame for $(\mathfrak m,\chi)$ there is
$\gamma$ with
\[
|\gamma|^2=C/\Lprod_{\mathfrak m}(\alpha^{-1}\upsilon^{e},e),\qquad
\gamma\sum_{h}\theta^{I_{m'},I_{m'}}_{\alpha,\alpha}\bigl[\chi\circ\det,\textstyle\prod_\tau\det(y_\tau)^{k_\tau}\bigr](g,h)=1\quad(g\in U(I_{m'})(\bbA)),
\]
the sum over the classes of $U(I_{m'})$ at the integral level \textup{(}weights $1/\#\mathrm{Aut}$\textup{)}, $\Lprod_{\mathfrak m}$ with the
places of $\mathfrak m$ removed. In particular, for $(I_2,I_2)$ \textup{(}$e=1$\textup{)}: $|\gamma|^2=C/\Lprod_{\mathfrak m}(\alpha^{-1}\upsilon,1)$.
\end{lemma}
\begin{proof}
This is \cref{p6:thm:exchange} with $W=\cV=I_{m'}$ and $\cV'=0$ ($\rk\cV-\rk\cV'=2e$, all spaces definite, $m'\ge2$): the integral over
$[U(\cV)]$ is the class sum, the datum $\chi\circ\det$ on $\cV$ is matched with the datum $1$ on $\cV'=0$, and the theta function of
$U(\cV')=\{1\}$ is the constant $1$. The archimedean datum is the determinant-power Fock vector, for which the matching is the
case $\cV'=0$ of the real matching.
The form needed (determinant-power datum, $C$ independent of $\mathfrak m$) is \cref{p6:ex:cor:equalrankdet}.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace one line]\label{p6:sl:prop:oneline}
There are a constant $C$ and numbers $c'_\vartheta$ such that, for every twist $\vartheta$, every choice $i$ and every $g$,
$c'_\vartheta\,\Xi_{\vartheta,i}(g)=c''\,\Fnat_i(g)$ and $|c'_\vartheta|^2=C/\Gamma_j(\vartheta)$, with $\Gamma_j$ as in \cref{p6:sl:def:Gamma}.
\end{proposition}
\begin{proof}

\emph{Idea of the proof.} The twist $\vartheta$ enters the theta series $\Xi_{\vartheta,i}$ through three characters. Three applications of
the exchange identity, in its class-sum form with determinant data (\cref{p6:ex:thm:explicit} and its corollary
\cref{p6:ex:cor:equalrankdet}), move it out: the first two (equal rank, then rank $4m$ against rank $3m$) express the twist-free
carrier $\varphi^\circ$ as a multiple of a class sum of twisted kernels; the third, combined with the first two by integrating
over $[U(S)]$, expresses the twist-free function $\Fnat_i$ as a multiple of a double class sum of twisted kernels (the
``left side''); a row-stabiliser unfolding and the factorisation of kernels along orthogonal sums identify the left side with
$\Xi_{\vartheta,i}/c''$. The three constants have squared moduli $C_\nu/\Lprod(\cdot)$ with $C_\nu$ fixed before the twist, and the
three characters are exactly those of the pairs $p_-,p_+,p_*$. Throughout, $j\in\{1,\dots,m\}$ is fixed.

We fix in \cref{p6:gf:ol:ss:data} the objects that the construction (\cref{p6:sl:ss:construction}) describes in words, then prove
kernel laws (\cref{p6:gf:ol:ss:laws}), one lemma per exchange (\cref{p6:gf:ol:ss:ex1,p6:gf:ol:ss:ex2,p6:gf:ol:ss:ex3}), the
lemma on the characters and the ramified local factors (\cref{p6:gf:ol:lem:chars}), the identification of the left side
(\cref{p6:gf:ol:ss:left}), and twist-independence (\cref{p6:gf:ol:lem:twistfree}); the proof of \cref{p6:sl:prop:oneline} is
at the end.

\subsubsection*{Conventions}
Kernels are written as in \cref{p6:sec:exchange}: for spaces $S,T$, characters $a,b$ of $[U(1)]$, a modulus $\mathfrak m$, a
function $\Psi$ on $M_{I_T\times I_S}(\cO_E/\mathfrak m)$ and a polynomial $P$ in the Fock variables of $(S,T)$,
$\theta^{S,T}_{a,b}[\Psi,P](g,h)$ is the theta kernel of the datum $\mathrm{mod}_{\mathfrak m}(\Psi,v_P)$ ($v_P$ the polynomial Fock
vector of $P$) for $\Wrep_{a,b}(g,h)=a(\det h)\,b(\det g)^{-1}\omega(g,h)$, $g\in U(S)(\bbA)$, $h\in U(T)(\bbA)$ (Part~III,
\xlab{p3:def:weilrep}(b), \xlab{p3:def:thetakernel}). ``$\mathrm{vac}$'' denotes the vacuum at every finite place; it equals
$\mathrm{mod}_{\mathfrak m}(1,\cdot)$ for every $\mathfrak m$ (the function $1$ on matrices modulo $\mathfrak m$ gives the indicator of
the integral matrices, \cref{p6:ex:ss:setting}). For a definite $I_N$, a point of $U(I_N)(\bbA)$ with archimedean component $1$ and finite
component $h$ is written $(1,h)$, and $\sum^{\mathrm{cl}}_{h\in K}$ is the class sum at the open subgroup $K\subset K_0(I_N)$
(\cref{p6:ex:ss:classsum}); without subscript $K=K_0$. The splitting character is $\upsilon$ (on $U(1)(\bbA)$, Part~III,
\xlab{p3:def:weildata}); $\nu\in\widehat\cO_E^\times$ is the fixed element with $\nu\bar\nu=-1$ of Part~III (\xlab{p3:def:space}), $I_N^-$
the space $I_N$ with the negated form in the sense of Part~III's proof of \xlab{p3:lem:doubling}(a) (frame $x_f\nu$ at the finite
places), and $\nu_{\mathfrak m}$ the reduction of $\nu$ modulo $\mathfrak m$. Theta functionals of orthogonal sums and of relabelled
spaces are chosen compatibly (Part~III, \xlab{p3:gf:lem:thetasum} and the remark after it); with other choices every identity below
holds up to constants of modulus one depending only on the spaces, which are independent of $\vartheta$ and harmless for the
proposition.

\subsection{The explicit data}\label{p6:gf:ol:ss:data}
\begin{definition}[data of the three exchanges]\label{p6:gf:ol:def:data}
Let $r_+=k+j-1$ and $r_-=m-j$ be the numbers of positive and negative signs of $W_j$ (Part~III, \xlab{p3:def:Yj}(d): the basis
vector numbered $i\in\{0,\dots,r-1\}$ is negative iff $i\ge r_+$). Recall that $m$ and $k$ are even and $r,t$ odd (Part~II,
\xlab{def:data} (R1), (R2); $k=r+1-m$, $t=5r$), and $\Delta=2r^8$.
\begin{enumerate}[label=(D\arabic*)]
\item \emph{Spaces.} $S=I_{2m}\oplus I_m^-$ (signature $(2m,m)$); $W^\flat=I_{6m+1}$;
 \[
 W'=W_j\oplus I_j^-\oplus I_{3m-j}\oplus W^\flat,\qquad W=I_{3m}\oplus W',\qquad W^{\rm add}=I_{3m-j}\oplus W^\flat\oplus I_{3m};
 \]
 $V''=I_{N''}$, $N''=\rk W'=r+9m+1$, with the same index set as $W'$ (the basis of $W_j$ being the first $r$ vectors). After
 reordering the summands, $W=W_j\oplus I_j^-\oplus W^{\rm add}$. $W'$ and $W$ have exactly $m$ negative signs: the $r_-$ of $W_j$ and the
 $j$ of $I_j^-$.
\item \emph{Characters.} With $\chi_M,\mu^\flat,\mu^0_j=\mu^\flat(\upsilon^{-\Delta}\chi_M)^j$ of Part~III (\xlab{p3:def:chars},
 \xlab{p3:lem:mu0}) and a twist $\vartheta$ put
 \[
 \chi'_\vartheta=\chi_M^j\vartheta,\qquad \nu''_\vartheta=\mu^0_j\vartheta\,\upsilon^{e''},\ \ e''=j+\tfrac{t+k-1}2,\qquad
 \kappa^\flat=\nu''_\vartheta\upsilon^m/\chi'_\vartheta=\mu^\flat\upsilon^{m+e''-j\Delta}.
 \]
 $\chi'_\vartheta$ has weight $0$ and tame part $\omega^j\psi_\vartheta$; $\kappa^\flat$ does not depend on $\vartheta$, has trivial tame part and weight
 $m+e''-\kappa_j$ ($\mu^\flat$ has weight $-\kappa_0$, $\upsilon$ weight $1$, and $\kappa_j=\kappa_0+j\Delta$). ($\kappa^\flat=\nu^\flat\upsilon^m$ with
 $\nu^\flat:=\nu''_\vartheta/\chi'_\vartheta=\mu^\flat\upsilon^{e''-j\Delta}$; this defines the symbol $\nu^\flat$ of \cref{p6:sl:ss:construction}.)
\item \emph{Moduli.} $\varpi=\pi_M$; $\mathfrak m_\vartheta=\varpi^2\prod_{w\in Q(\vartheta)}w$, $R_\vartheta=\cO_E/\mathfrak m_\vartheta$, with the
 reduction $R_\vartheta\to\cO_E/\varpi^2$, $y\mapsto\bar y$; $\chi'_{\mathfrak m}$ is the character $x\mapsto\prod_{w\mid\mathfrak m_\vartheta}
 (\omega^j\psi_\vartheta)_w(x\bmod w)$ of $R_\vartheta$ (extended by $0$). $\psi'$ is a fixed primitive additive character of $\cO_E/\varpi^2$ (non-trivial on every non-zero ideal; such characters exist, as $\cO_E/\varpi^2$ is the product of the rings $\cO_w/w^2$ over the chosen places $w$, each cyclic of order $q_w^2$ since $w$ has degree one, Part~III, \xlab{p3:lem:chosen}).
\item \emph{Carrier and coefficients.} $P^\circ=\prod_\tau\det(y^-_\tau)^{2m}$, with $y^-_\tau$ the $m\times m$ block of the Fock variables of
 $(I_m^-,S)$ at $\tau$ in the rows of the negative basis vectors of $S$;
 \[
 \varphi^\circ(x)=\int_{[U(I_m^-)]}\theta^{I_m^-,S}_{\upsilon^m,1}[\mathrm{vac},P^\circ](y,x)\,dy\quad(x\in U(S)(\bbA)),\qquad
 \mathsf a_c(h)=\sum^{\mathrm{cl}}_{h'}\theta^{I_m,I_{3m}}_{c,1}[\mathrm{vac},1]\bigl((1,h'),(1,h)\bigr)
 \]
 for a character $c$ and $h\in U(I_{3m})(\bbA_f)$ ($[U(I_m^-)]$ is compact, so the integral converges).
\item \emph{Columns.} At $\tau\in\Phi$ the diagram $\mu^+$ of the $j$-th single lift (\cref{p6:sl:ss:construction}) has $c_h(\tau)$ columns
 of height $h$ for $h<r_+$ and $\Delta'=r^8-\frac{t+1}2$ columns of height $r_+$; let $\iota_\tau$ be the set of its columns, of size
 $\sum_{h<r_+}c_h(\tau)+\Delta'$. (The numbers $c_h(\tau)$ are fixed by the type of the lift; see \cref{p6:gf:ol:lem:columns}.)
\item \emph{Choices and constant rows.} A choice is $i=(\Lambda,h^\flat,\rho)$: $\Lambda\in M_{3m\times N''}(\cO_E/\varpi^2)$, $h^\flat$ the fixed
 representative of a class of $U(W^\flat)(\bbA_f)$ at the principal level of $\varpi^2$, and $\rho=(\rho_{\tau,l})$, $\tau\in\Phi$, $l<\Delta'$, lists of
 $2m$ of the $6m+1$ indices of $W^\flat$. $Y=Y_{h^\flat}\in GL_{6m+1}(E)$ is a fixed matrix attached to the class with \textup{(Y1)} $(h^\flat)^{-1}Y^{\mathsf T}\in M_{6m+1}(\widehat\cO_E)$
 (its rows lie in the lattice of the class) and \textup{(Y2)} $|\rho(Y_{ab})|\le M^4$ for every embedding $\rho$ of $E$; such $Y$ exist (\cref{p6:gf:fks:Y});
 (Y1), (Y2) are used only in (G1) of Part~VI.
 The positive basis vectors of $W$ are those of $W_j$ (numbered $0,\dots,r_+-1$) and of $W^{\rm add}$.
 For $k\in\iota_\tau$ let $\eta_{\tau k}$ be the $2m\times(\text{positive basis of }W)$ complex matrix: if $k$ is a column of height $h<r_+$,
 its row $a$ ($0\le a<2m$) is the unit vector of the positive vector of $W_j$ numbered $h+a$ if $h+a<r_+$, and of the $a$-th basis vector of
 $I_{3m-j}$ otherwise; if $k$ is the $l$-th column of height $r_+$, $\eta_{\tau k}$ has the rows $\rho_{\tau,l}$ of $\tau(Y)$ in the columns of
 $W^\flat$ and $0$ elsewhere. None of this depends on $\vartheta$.
\item \emph{Polynomials and the functions $\Fnat_i$.} In the notation of \cref{p6:ex:thm:explicit} for the triple $(W,V'',S)$ (with
 $e$ any fixed bijection from $2m$ indices plus those of $V''$ onto the positive basis of $W$, and $j,f$ the listings of the signs of $W$
 and $S$): $\Delta_i=\Delta(e;\eta)$, the stacked determinants, and $P_i=Q(f,j;\eta)$, the matched polynomial, for $\eta=(\eta_{\tau
 k})$. With $\psi_\Lambda(y)=\psi'(\tr(\bar y\Lambda))$ for $y\in M_{N''\times3m}$ and $g'_i=(g,1,1,h^\flat)\in U(W')(\bbA)$ (components on
 $W_j,I_j^-,I_{3m-j},W^\flat$; that on $W^\flat$ has archimedean part $1$),
 \[
 \Fnat_i(g)=\int_{[U(S)]}\varphi^\circ(x)\,\theta^{S,W'}_{\upsilon^m,\kappa^\flat}[\psi_\Lambda\bmod\varpi^2,P_i](x,g'_i)\,dx .
 \]
\item \emph{Left side.} With $\psi^{\rm inv}_\Lambda(y)=\sum_{\gamma\in GL_{3m}(\cO_E/\varpi^2)}\psi_\Lambda(\bar y\gamma)$ and, for $x=(x'\ x'')\in
 M_{N''\times(3m+N'')}(R_\vartheta)$ ($x'$ the columns of $I_{3m}$, $x''$ those of $W'$), $\Phi_{\vartheta,\Lambda}(x)=\chi'_{\mathfrak m}(\det
 x'')\,\psi^{\rm inv}_\Lambda(x''^{-1}x')$ ($0$ if $x''$ is not invertible),
 \[
 \mathcal L_{\vartheta,i}(g)=\sum^{\mathrm{cl}}_{h'\in U(I_{3m})}\mathsf a_{\chi'_\vartheta}(h')\sum^{\mathrm{cl}}_{h\in U(V'')}
 \theta^{W,V''}_{\chi'_\vartheta\kappa^\flat,\nu''_\vartheta}[\Phi_{\vartheta,\Lambda},\Delta_i]\bigl((1,h')\oplus g'_i,(1,h)\bigr)\quad(\text{modulus }\mathfrak m_\vartheta).
 \]
\end{enumerate}
\end{definition}

The first factor $\varphi''_{\vartheta,i}$, the theta series $\Xi_{\vartheta,i}$ and the constant $c''$ are defined in \cref{p6:gf:ol:def:first}
below; they are the objects of \cref{p6:sl:ss:construction}. Two remarks on that description. The character $\nu^\flat\upsilon^m$ named
there is the character $\kappa^\flat$ of the kernel $\theta_i$ in $\Fnat_i$; the carrier itself is the lift with the characters $(\upsilon^m,1)$
of (D4). And ``$P\cdot(\text{minors of }i)$'' is the matched polynomial $P_i$, made explicit in \cref{p6:gf:ol:lem:matched}.

\begin{lemma}[\AnalysisTag{REP}\enspace column count]\label{p6:gf:ol:lem:columns}
The column numbers of $\mu^+$ are $c_h(\tau)=s_\tau(h)-s_\tau(h+1)$ for $0\le h<r_+$ \textup{(}with $c_0(\tau)=0$\textup{)}, with $s_\tau(l)=\varsigma_\tau(\max(l-1,0))+\max(l,1)$ and
$\varsigma_\tau$ the target parameter (Part~III, \xlab{p3:def:weights}), and $\Delta'$ of height $r_+$. Hence $\#\iota_\tau=\kappa_j(\tau)-e''$ for every $\tau$.
\end{lemma}
\begin{proof}
The column numbers are those of \cref{p6:gf:con:lem:muplus}: for $1\le h<r_+$, $\kappa^+_\tau(h)=\varsigma_\tau(h-1)-\varsigma_\tau(h)-1=s_\tau(h)-s_\tau(h+1)$, $\kappa^+_\tau(r_+)=\Delta'$, and
$\kappa^+_\tau(h)=0$ for $h>r_+$; for $h=0$, $s_\tau(0)-s_\tau(1)=0$. By telescoping, $\#\iota_\tau=s_\tau(0)-s_\tau(r_+)+\Delta'$. Here $s_\tau(0)=\varsigma_\tau(0)+1=\frac k2$, and since $r_+-1=k+j-2\ge k-1$,
$\varsigma_\tau(r_+-1)=r^8-\kappa_j(\tau)$ (the index $i=r_+-1$ has $i+2-k=j$), so $s_\tau(r_+)=r^8-\kappa_j(\tau)+k+j-1$. Hence
$\#\iota_\tau=\frac k2-r^8+\kappa_j-k-j+1+r^8-\frac{t+1}2=\kappa_j-j-\frac{t+k-1}2=\kappa_j-e''$, using $\frac{t+1}2+\frac k2-1=\frac{t+k-1}2$
($t$ odd, $k$ even).
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace the matched polynomial]\label{p6:gf:ol:lem:matched}
$P_i$ involves only the Fock variables of the rows of $W'$, and up to a sign depending only on the listing $j$,
\[
P_i=\prod_\tau\det(y^{--}_\tau)^{\#\iota_\tau+N''+m}\prod_\tau\prod_{h<r_+}\det(y_{\tau,h})^{c_h(\tau)}\cdot
\prod_\tau\prod_{l<\Delta'}\det\bigl(\tau(Y)_{\rho_{\tau,l}}\,y^\flat_\tau\bigr),
\]
where $y^{--}_\tau$ is the $m\times m$ block in the rows of the negative basis vectors of $W'$ and the negative columns of $S$, $y_{\tau,h}$ the
$2m\times2m$ block in the rows of the vectors used by the columns of height $h$ in (D6) and the positive columns of $S$, $y^\flat_\tau$ the block
in the rows of $W^\flat$ and the positive columns of $S$, and $\tau(Y)_{\rho}$ the rows $\rho$ of $\tau(Y)$. In particular $P_i$ does not depend on
$\vartheta$, and neither does $\Fnat_i$.
\end{lemma}
\begin{proof}
In \cref{p6:ex:thm:explicit} the exponent of $\det(y^{--}_\tau)$ is $\max(0,\#\iota_\tau+\#n-2\#l)$ with $\#n=\rk W=3m+N''$ and $\#l=m$, i.e.\
$\#\iota_\tau+N''+m$; the negative rows of $W$ lie in $W'$. The factor $\det(\eta_{\tau k}y^{++}_\tau)$ is the determinant of the $2m$ rows of
$y^{++}_\tau$ selected by $\eta_{\tau k}$ when $\eta_{\tau k}$ consists of unit vectors (columns of height $h<r_+$), and $\det(\tau(Y)_{\rho_{\tau,l}}
y^\flat_\tau)$ when its only non-zero columns are those of $W^\flat$. No $\eta_{\tau k}$ has a non-zero column at $I_{3m}$, so no variable of the rows
of $I_{3m}$ occurs. The sign comes from the order of the rows in $y^{--}_\tau$. The data entering $\Fnat_i$ ((D4), (D6), (D7) and $\kappa^\flat$) are
twist-free.
\end{proof}

\subsection{Kernel laws}\label{p6:gf:ol:ss:laws}
\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace kernel laws]\label{p6:gf:ol:lem:laws}
Let $S,S_1,S_2,T,T_1,T_2$ be spaces, $\mathfrak m$ a modulus, $a,b,\dots$ characters of $[U(1)]$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Twisting.)} $\theta^{S,T}_{a\mu,b\mu'}[\Psi,P](g,h)=\mu(\det h)\mu'(\det g)^{-1}\theta^{S,T}_{a,b}[\Psi,P](g,h)$.
\item \emph{(Sums in the first space.)} For $\Psi_i$ on $M_{I_T\times I_{S_i}}$ and polynomials $P_i$ in the variables of $(S_i,T)$,
 \[
 \theta^{S_1\oplus S_2,T}_{a_1a_2,b}[\Psi_1\otimes\Psi_2,P_1P_2](g_1\oplus g_2,h)=\theta^{S_1,T}_{a_1,b}[\Psi_1,P_1](g_1,h)\,\theta^{S_2,T}_{a_2,b}[\Psi_2,P_2](g_2,h),
 \]
 where $(\Psi_1\otimes\Psi_2)(x_1\ x_2)=\Psi_1(x_1)\Psi_2(x_2)$ (column blocks).
\item \emph{(Sums in the second space.)} Likewise, we have $$\theta^{S,T_1\oplus T_2}_{a,b_1b_2}[\Psi_1\otimes\Psi_2,P_1P_2](g,h_1\oplus h_2)=
 \theta^{S,T_1}_{a,b_1}[\Psi_1,P_1](g,h_1)\,\theta^{S,T_2}_{a,b_2}[\Psi_2,P_2](g,h_2)$$ (row blocks).
\item \emph{(Integral translations.)} If the tame parts of $a$ and $b$ are trivial outside the places of $\mathfrak m$, then for $k\in K_0(S)$,
 $k'\in K_0(T)$ with reductions $\bar k,\bar k'$ modulo $\mathfrak m$, $\theta^{S,T}_{a,b}[\Psi,P](gk,hk')=\frac{\chi_a(\det\bar k')}{\chi_b(\det\bar k)}
 \theta^{S,T}_{a,b}[\Psi(\bar k'^{-1}\cdot\,\bar k),P](g,h)$, with $\chi_a,\chi_b$ the residue characters of the tame parts at the places of $\mathfrak m$.
\item \emph{(Negation.)} Let $n=\rk S$, $n'=\rk T$. There is $n_{S,T}\in\C$, $|n_{S,T}|=1$, such that for all $a,b,\mathfrak m,\Psi,g,h$:
 $\overline{\theta^{S,T}_{a,b}[\Psi,1](g,h)}=n_{S,T}\,\theta^{S^-,T}_{a^{-1}\upsilon^n,b^{-1}\upsilon^{n'}}[\Psi^\flat,1](g,h)$, where
 $\Psi^\flat(X)=\overline{\Psi(\nu_{\mathfrak m}^{-1}X)}$ and $g$ is read in $U(S^-)=U(S)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is the definition of $\Wrep_{a,b}$. (d) is (W1) and (W3) of Part~III (\xlab{p3:lem:weilformulas}): $\theta_\phi(gk,hk')=\theta_{\Wrep(k,k')\phi}(g,h)$,
and $\Wrep(k,k')$ maps $\mathrm{mod}_{\mathfrak m}(\Psi,v_P)$ to $a(\det k')b(\det k)^{-1}\mathrm{mod}_{\mathfrak m}(\Psi(\bar k'^{-1}\cdot\,\bar k),v_P)$,
with $a(\det k')b(\det k)^{-1}=\chi_a(\det\bar k')/\chi_b(\det\bar k)$ by the last sentence of (W3).

(b), (c): $\Hom(S_1\oplus S_2,T)=\Hom(S_1,T)\oplus\Hom(S_2,T)$ as symplectic spaces, with the self-dual lattice the product of the lattices, and
$\mathbf i(g_1\oplus g_2,h)=(\mathbf i(g_1,h),\mathbf i(g_2,h))$ is block diagonal. The multiplier of a block-diagonal element is the product of the
multipliers of the blocks (this is the argument of Step~5 of the proof of Part~III, \xlab{p3:lem:doubling}(a)), so by Part~III,
\xlab{p3:gf:lem:sum}(b), $\omega(\mathbf i(g,h))(f_1\otimes f_2)=\omega(\mathbf i(g_1,h))f_1\otimes\omega(\mathbf i(g_2,h))f_2$; the theta functional of the sum is
$\theta_1\otimes\theta_2$ (\xlab{p3:gf:lem:thetasum}). The datum factors: at a place of $\mathfrak m$ the Schr\"odinger function of
$(x_1\ x_2)$ is $\Psi_1(x_1)\Psi_2(x_2)$, the vacuum is a tensor product (\xlab{p3:gf:lem:sum}(a)), and $v_{P_1P_2}=v_{P_1}\otimes v_{P_2}$ because
$P_1,P_2$ are polynomials in disjoint sets of Fock coordinates and the Gaussian factors. Finally $a_1a_2(\det h)b(\det(g_1\oplus g_2))^{-1}=a_1(\det
h)b(\det g_1)^{-1}\cdot a_2(\det h)b(\det g_2)^{-1}$. (c) is the same with the roles exchanged. (The identification of the splitting of the sum with the
product of the splittings uses Part~III's global splitting, \xlab{p3:gf:lem:globalsplit}, proved in Part~III; the factorisation of the datum at the places
of $\mathfrak m$ uses Part~III's split model \xlab{p3:gf:lem:splitplace}, proved in Part~III.)

(e) Part~III's proof of \xlab{p3:lem:doubling}(a) (Part~III, Steps 1, 2 and 4) constructs a conjugate-linear bijection $\phi\mapsto\phi^-$ from the data
of $(S,T)$ to those of $(S^-,T)$ with $\theta(\phi^-)=\overline{\theta(\phi)}$ (for the theta functional chosen there; for another choice up to
$n_{S,T}$) and $\omega^-(k)\phi^-=\upsilon(\det k)^{-1}(\omega(k)\phi)^-$, and for $k=\mathbf i(g,h)$, $\upsilon(\det k)^{-1}=\upsilon^{n'}(\det
g)\upsilon^{-n}(\det h)$. Hence, with $a'=a^{-1}\upsilon^n$, $b'=b^{-1}\upsilon^{n'}$,
\begin{equation*}
    \begin{aligned}
\theta\bigl(\Wrep^-_{a',b'}(g,h)\phi^-\bigr) &= a'(\det h)b'(\det g)^{-1}\upsilon^{n'}(\det g)\upsilon^{-n}(\det h)\,\overline{\theta(\omega(\mathbf i(g,h))\phi)}\\
&= \overline{a(\det h)b(\det g)^{-1}\theta(\omega(\mathbf i(g,h))\phi)},
    \end{aligned}
\end{equation*}
since $|a|=|b|=1$; the right side is $\overline{\theta(\Wrep_{a,b}(g,h)\phi)}$. It remains that $\mathrm{mod}_{\mathfrak m}(\Psi,v_1)^-=
\mathrm{mod}_{\mathfrak m}(\Psi^\flat,v_1)$: this is \cref{p6:gf:ol:lem:neg} below.
\end{proof}
\begin{lemma}[\NumberTag{LIN}\enspace negation of determinant-free data]\label{p6:gf:ol:lem:neg}
The transport $\phi\mapsto\phi^-=\overline{\phi\circ\varphi}$ in Part~III, Step~1 ($\varphi(X)=X\nu^{-1}$ at the finite places, the identity at
the infinite places) maps $\mathrm{mod}_{\mathfrak m}(\Psi,v_1)$ to $\mathrm{mod}_{\mathfrak m}(\Psi^\flat,v_1)$, $\Psi^\flat(X)=\overline{\Psi(\nu_{\mathfrak m}^{-1}X)}$.
\end{lemma}
\begin{proof}
The places of $\mathfrak m=\mathfrak m_\vartheta$ lie over places of $E^+$ split in $E$, no two conjugate (\cref{p6:gf:ol:lem:chars}(a)), and $\mathrm{mod}_{\mathfrak m}(\Psi,v_1)$ is the datum
of \cref{p6:gf:ch:lem:transport} with $P=1$ and the function $\Psi$ (archimedean vacuum, $\Psi$ read modulo $\mathfrak m$ on the integral matrices at $A$, the vacuum elsewhere;
\cref{p6:ex:ss:setting}). The transport of Part~III, Step~1, is that of \xlab{p3:lem:doubling}(a). So this is \cref{p6:gf:ch:lem:transport} with $P=1$: then $Q=1$, as $\zeta_0=1$, and
the function $\Psi^\flat$ there is the $\Psi^\flat$ of the statement.
\end{proof}
\begin{lemma}[\NumberTag{ABS}\,\AnalysisTag{REP}\enspace block partners]\label{p6:gf:ol:lem:partners}
Let $\Lambda$ be a commutative ring, $\chi$ a multiplicative character of $\Lambda$ ($0$ on non-units), $B,N$ finite index sets, $I_W=B\sqcup N$
($B$ in the r\^ole of $I_{\cV'}$, $N$ in that of $I_\cV$ in \cref{p6:ex:def:partners}), and $\Psi'$ a function on $M_{N\times B}(\Lambda)$ with
$\Psi'(y\gamma)=\Psi'(y)$ for $\gamma\in GL_B(\Lambda)$. For $x=(x'\ x'')\in M_{N\times(B\sqcup N)}$ and $y=\binom{y'}{y''}\in M_{(B\sqcup N)\times B}$ put
\[
\Phi(x)=\chi(\det x'')\,\Psi'(x''^{-1}x')\ \ (0\text{ if }x''\text{ is not invertible}),\qquad \Psi(y)=\chi(\det y')\,\Psi'(y'').
\]
Then $\Phi,\Psi$ are partners for $\chi^{-1}$.
\end{lemma}
\begin{proof}
\emph{Supports.} If $\Phi(x)\neq0$, $x''$ is invertible and $x$ is the block of rows $N$ of $k^{-1}$ for $k^{-1}=\bigl(\begin{smallmatrix}1&0\\x'&x''
\end{smallmatrix}\bigr)$ (rows and columns ordered $B,N$), which is invertible. If $\Psi(y)\neq0$, $y'$ is invertible and $y$ is the block of columns $B$ of
$k=\bigl(\begin{smallmatrix}y'&0\\y''&1\end{smallmatrix}\bigr)$.
\emph{Values.} Let $k=\bigl(\begin{smallmatrix}A&*\\C&D\end{smallmatrix}\bigr)\in GL_{B\sqcup N}(\Lambda)$, so $y_k=\binom AC$, and let $x_k=(x'\ x'')$ be
the rows $N$ of $k^{-1}$. By Jacobi's identity for complementary minors (valid over every commutative ring), $\det x''=\det A/\det k$. If $A$ is not
invertible, $\Psi(y_k)=0$ and $\det x''$ is not a unit, so $\Phi(x_k)=0$. If $A$ is invertible, the block form of $k^{-1}$ gives $x'=-x''CA^{-1}$, so
$x''^{-1}x'=-CA^{-1}$ and $\Psi'(x''^{-1}x')=\Psi'(-CA^{-1})=\Psi'(C)$ ($-A^{-1}\in GL_B$). Hence $\Phi(x_k)=\chi(\det A)\chi(\det k)^{-1}\Psi'(C)=\chi^{-1}(\det
k)\Psi(y_k)$, which is the partner relation for $\chi^{-1}$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace one exchange summed over classes]\label{p6:gf:ol:lem:summed}
Let $V'$ be a space with index set $B'$, $W'_0$ a space with index set $N$, $I_B$ the definite space on an index set $B$ with $\#B=\#B'$, $W_0=I_B\oplus W'_0$,
and $I_N$ the definite space on $N$. Let $\mathfrak m$ be a modulus, $\chi$ a character of $\cO_E/\mathfrak m$, $a,\beta,\beta'$ characters, $P$ a polynomial in the
Fock variables of $(V',W_0)$ in the rows of $W'_0$ only, $\Psi'$ as in \cref{p6:gf:ol:lem:partners} (on $M_{N\times B}$), $\mathsf a$ a function on
$U(I_B)(\bbA_f)$ and $F$ a function on $U(V')(\bbA)$. Suppose, for numbers $c,c_0$:
\begin{enumerate}[label=(\roman*)]
\item $c_0\sum^{\mathrm{cl}}_{h'}\mathsf a(h')\,\theta^{V',I_B}_{a,\beta}[\chi\circ\det,1](x,(1,h'))=F(x)$ for all $x$ \textup{(}$\chi\circ\det$ on $M_{B\times B'}$, through a
 fixed bijection $B\cong B'$\textup{)};
\item for a family $(K_\Phi)$ of functions of $(h',h)\in U(I_B)(\bbA_f)\times U(I_N)(\bbA_f)$, indexed by functions $\Phi$ on $M_{N\times(B\sqcup N)}(\cO_E/\mathfrak m)$,
 and for all partners $(\Phi,\Psi)$ for $\chi^{-1}$ \textup{(}with $I_{W_0}=B\sqcup N$, $B$ in the r\^ole of $I_{\cV'}$\textup{)} and all $h'$, $g\in U(W'_0)(\bbA)$:
 $c\sum^{\mathrm{cl}}_hK_\Phi(h',h)=\int_{[U(V')]}\theta^{V',W_0}_{a,\beta\beta'}[\Psi,P](x,(1,h')\oplus g)\,dx$, the integral converging absolutely.
\end{enumerate}
Then, for $\Phi$ as in \cref{p6:gf:ol:lem:partners} \textup{(}$\Phi(x)=\chi(\det x'')\Psi'(x''^{-1}x')$\textup{)},
\[
c\,c_0\sum^{\mathrm{cl}}_{h'}\mathsf a(h')\sum^{\mathrm{cl}}_hK_\Phi(h',h)=\int_{[U(V')]}F(x)\,\theta^{V',W'_0}_{a,\beta'}[\Psi',P](x,g)\,dx .
\]
\end{lemma}
\begin{proof}
By \cref{p6:gf:ol:lem:partners}, $\Phi$ is the partner for $\chi^{-1}$ of $\Psi(y)=\chi(\det y')\Psi'(y'')$, a product datum along the row blocks $B$, $N$ of
$y$; and $P$ is a product of $1$ (rows $B$) and $P$ (rows $N$). By \cref{p6:gf:ol:lem:laws}(c),
$\theta^{V',W_0}_{a,\beta\beta'}[\Psi,P](x,(1,h')\oplus g)=\theta^{V',I_B}_{a,\beta}[\chi\circ\det,1](x,(1,h'))\,\theta^{V',W'_0}_{a,\beta'}[\Psi',P](x,g)$.
So (ii) reads $c\sum_hK_\Phi(h',h)=\int\theta^{V',I_B}(x,(1,h'))\,\theta^{V',W'_0}(x,g)\,dx$, with absolute convergence. Multiply by $c_0\,\mathsf a(h')$ and
take the class sum over $h'$; it is a finite sum, so it commutes with the integral, and by (i) the right side becomes $\int F(x)\theta^{V',W'_0}_{a,\beta'}[\Psi',P](x,g)dx$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace characters, moduli and the ramified local factors]\label{p6:gf:ol:lem:chars}
Let $\vartheta$ be a twist and $S$ the set of chosen places.
\begin{enumerate}[label=(\alph*)]
\item $\mathfrak m_\vartheta$ is a modulus in the sense of \cref{p6:ex:ss:setting}, and $S(\mathfrak m_\vartheta)=S\cup Q(\vartheta)\neq\emptyset$.
\item $\chi'_\vartheta$ is tame of weight $0$ for $(\mathfrak m_\vartheta,\chi'_{\mathfrak m})$, and $(\chi'_\vartheta)^{-1}$ is tame of weight $0$ for
 $(\mathfrak m_\vartheta,(\chi'_{\mathfrak m})^{-1})$ (\cref{p6:ex:def:tame}).
\item $\chi'_\vartheta\upsilon^m$ is tame of weight $m$ for $(\mathfrak m_\vartheta,\chi'_{\mathfrak m})$; by \cref{p6:gf:ol:lem:columns},
 $\chi'_\vartheta\kappa^\flat$ is tame of weight $\tau\mapsto m-\#\iota_\tau$ for $(\mathfrak m_\vartheta,\chi'_{\mathfrak m})$.
\item With the pairs $p_*,p_\pm$ of \cref{p6:sl:def:Gamma}:
 \[
 \chi'_\vartheta\upsilon^{m/2}=(\nu_-\vartheta^{-1})^{-1},\qquad (\chi'_\vartheta)^{-1}\upsilon^m=(\nu_+\vartheta)^{-1},\qquad
 (\chi'_\vartheta\kappa^\flat)^{-1}\upsilon^{3m+z_*}=(\nu_*\vartheta)^{-1}.
 \]
\item Consequently, writing $\Lprod_\vartheta$ for $\Lprod$ formed with the places $S(\mathfrak m_\vartheta)=S\cup Q(\vartheta)$ (\eqref{p6:ex:eq:Pi}),
 \[
 \Lprod_\vartheta\bigl(\chi'_\vartheta\upsilon^{m/2},\tfrac m2\bigr)\,\Lprod_\vartheta\bigl((\chi'_\vartheta)^{-1}\upsilon^m,m\bigr)\,
 \Lprod_\vartheta\bigl((\chi'_\vartheta\kappa^\flat)^{-1}\upsilon^{3m+z_*},z_*\bigr)=\Gamma_j(\vartheta).
 \]
 The ramified local factors of $\Gamma_j(\vartheta)$ are the factors $\bigl(\prod_{w\in S\cup Q(\vartheta)}Nw\bigr)^{z^2}$ of the three $\Lprod$'s and the
 removal of the Euler factors at $S\cup Q(\vartheta)$ and their conjugates; they depend on $\mathfrak m_\vartheta$ only through $S(\mathfrak m_\vartheta)$
 (not through the exponent $2$ at $S$), and on the twist only through $Q(\vartheta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\varpi\cO_E=\prod_{w\in S}w$ (Part~III, \xlab{p3:lem:chosen}), so the places dividing $\mathfrak m_\vartheta$ are $S\cup Q$, and $S\neq\emptyset$. No two of
them are conjugate: no chosen place is conjugate to a chosen place (\xlab{p3:lem:chosen}); $Q\cap\bar Q=\emptyset$ (\cref{p6:def:twist}); and a place of $Q$
and a conjugate of a chosen place lie over different rational primes, since $(\Nm Q,M)=1$. Squares of chosen places are allowed: the statements of
\cref{p6:sec:exchange} do not require $\mathfrak m$ squarefree (\cref{p6:ex:rem:tildeY}(2)).

(b) The tame part of $\chi'_\vartheta$ is $\omega^j\psi_\vartheta$ (\xlab{p3:lem:mu0}, \cref{p6:def:twist}). At $w\in S$: $\omega_w^j\neq1$ since $\omega_w$ has
order $q_2>m\ge j$ (\xlab{p3:def:chars}), and $\psi_{\vartheta,w}=1$ since $w\notin Q$. At $w\in Q$: $\omega_w=1$ and $\psi_{\vartheta,w}\neq1$ ($\vartheta$ is a
twist). Elsewhere both are $1$. So the tame part is non-trivial exactly at $S(\mathfrak m_\vartheta)$, and $\chi'_{\mathfrak m}$ is the product of its residue
characters, which is \cref{p6:ex:def:tame}; the weight is $0$. For the inverse, invert everything.

(c) $\upsilon$ and $\kappa^\flat$ have trivial tame parts and weights $1$ and $m+e''-\kappa_j$ ((D2), Part~III, \xlab{p3:lem:upsilon}(b)); the weight of
$\chi'_\vartheta\kappa^\flat$ is $m+e''-\kappa_j=m-\#\iota_\tau$ by \cref{p6:gf:ol:lem:columns}.

(d) $\nu_-=\upsilon^{-m/2}\chi_M^{-j}$, so $(\nu_-\vartheta^{-1})^{-1}=\upsilon^{m/2}\chi_M^j\vartheta=\chi'_\vartheta\upsilon^{m/2}$. $\nu_+=\upsilon^{-m}\chi_M^j$, so
$(\nu_+\vartheta)^{-1}=\upsilon^m(\chi_M^j\vartheta)^{-1}$. Finally $\chi'_\vartheta\kappa^\flat=\nu''_\vartheta\upsilon^m=\mu^0_j\vartheta\upsilon^{e''+m}$, so
$(\chi'_\vartheta\kappa^\flat)^{-1}\upsilon^{3m+z_*}=(\mu^0_j\vartheta)^{-1}\upsilon^{2m+z_*-e''}$, and $2m+z_*-e''=-n_j$:
\[
e''-2m-z_*=j+\tfrac{t+k-1}2-2m-\tfrac{7m}2-\tfrac k2=j+\tfrac{t-11m-1}2=n_j
\]
($z_*=7\frac m2+\frac k2$, $m,k$ even). Since $\nu_*=\mu^0_j\upsilon^{n_j}$, the third character is $(\nu_*\vartheta)^{-1}$.

(e) By (d), the three factors are $\Lprod((\nu_p\vartheta^{s_p})^{-1},z_p)$ for $p=p_-,p_+,p_*$ ($s_-=-1$, $s_+=s_*=1$, $z_-=\frac m2$, $z_+=m$), formed with
$S\cup Q(\vartheta)$; their product is $\Gamma_j(\vartheta)$ by \cref{p6:sl:def:Gamma}. The description of the ramified factors is \eqref{p6:ex:eq:Pi}
with $S(\mathfrak m_\vartheta)=S\cup Q(\vartheta)$.
\end{proof}

\subsection{The first exchange (equal rank; the pair $p_-$)}\label{p6:gf:ol:ss:ex1}
\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace first exchange]\label{p6:gf:ol:lem:ex1}
There is $C_1>0$, depending only on $m$, such that for every modulus $\mathfrak m$, every $\chi$ and every $c$ of weight $0$ tame for $(\mathfrak m,\chi)$
there is $\gamma_1$ with $|\gamma_1|^2=C_1/\Lprod(c\upsilon^{m/2},\frac m2)$ and, with $n_1=n_{I_m,I_m}$ of \cref{p6:gf:ol:lem:laws}(e),
\[
\overline{\gamma_1}\,n_1\,\chi(\nu_{\mathfrak m})^{-m}\sum^{\mathrm{cl}}_{h'}\theta^{I_m^-,I_m}_{c\upsilon^m,c\upsilon^m}[\chi\circ\det,1](y,(1,h'))=1\qquad(y\in U(I_m^-)(\bbA)).
\]
\end{lemma}
\begin{proof}
$c^{-1}$ has weight $0$ and is tame for $(\mathfrak m,\chi^{-1})$. \Cref{p6:ex:cor:equalrankdet} (inheriting what \cref{p6:ex:thm:explicit} and \cref{p6:ex:thm:exchange} inherit) with $m'=m$ ($e=\frac m2$; $m$ is even), $k_\tau=0$, $\alpha=c^{-1}$
and the character $\chi^{-1}$ gives $C_1>0$, depending only on $m$, and $\gamma_1$ with $|\gamma_1|^2=C_1/\Lprod(c\upsilon^{m/2},\frac m2)$ and
$\gamma_1\sum^{\mathrm{cl}}_{h'}\theta^{I_m,I_m}_{c^{-1},c^{-1}}[\chi^{-1}\circ\det,1](y,(1,h'))=1$ for all $y\in U(I_m)(\bbA)$. Take complex conjugates and apply
\cref{p6:gf:ol:lem:laws}(e) with $S=T=I_m$, $n=n'=m$: $a^{-1}\upsilon^n=c\upsilon^m=b^{-1}\upsilon^{n'}$, and $(\chi^{-1}\circ\det)^\flat(X)=
\overline{\chi^{-1}(\nu_{\mathfrak m}^{-m}\det X)}=\chi(\nu_{\mathfrak m})^{-m}\chi(\det X)$ ($|\chi|=1$ on units; both sides vanish on singular $X$).
\end{proof}

\subsection{The second exchange (the carrier; the pair $p_+$)}\label{p6:gf:ol:ss:ex2}
\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace second exchange: the carrier as a class sum]\label{p6:gf:ol:lem:ex2}
There is $C_{12}\ge0$, depending only on $m$, such that for every modulus $\mathfrak m$, every $\chi$ and every $c$ of weight $0$ tame for $(\mathfrak m,\chi)$ there is
$\gamma$ with
\[
|\gamma|^2=\frac{C_{12}}{\Lprod(c^{-1}\upsilon^m,m)\,\Lprod(c\upsilon^{m/2},\frac m2)},\qquad
\gamma\sum^{\mathrm{cl}}_{h}\mathsf a_c(h)\,\theta^{S,I_{3m}}_{\upsilon^m,c}[\chi\circ\det,1](x,(1,h))=\varphi^\circ(x)\quad(x\in U(S)(\bbA)).
\]
\end{lemma}
\begin{proof}
\emph{The exchange.} Apply \cref{p6:ex:thm:explicit} (inheriting what it and \cref{p6:ex:thm:exchange} inherit) to $W_0=I_m\oplus S$ (index set $n$ with $\#n=4m$; positive part $m$: the $m$ indices of $I_m$ and the
$2m$ positive ones of $S$; negative part $l$: the $m$ negative ones of $S$), $I_a=I_{3m}$, $\cV'=I_m^-$ ($p=\emptyset$, $l$ of size $m$, $b$ of size $m$), $d=m$,
$\iota_\tau=\emptyset$, $\sigma\colon b\sqcup a\to n$ sending $b$ to the indices of $I_m$ and $a$ to those of $S$, and any $e\colon a\to m$. (Here and in
\cref{p6:gf:ol:lem:ex3} the basis of $I_{3m}$ is indexed by the index set of $S$, so that $\chi\circ\det$ on $M_{I_{3m}\times S}$ uses the same bijection in both places.) The hypotheses hold:
$\#a=3m=\#b+2d$; $2\#l+2=2m+2\le4m$. With $\iota_\tau=\emptyset$, $\Delta(e;\eta)=1$ and $Q(f,j;\eta)=\prod_\tau\det(y^{--}_\tau)^{2m}$, where $y^{--}_\tau$ is
the block of the rows of the negative vectors of $S$ (all columns of $I_m^-$ are negative): $\#n-2\#l=2m$. This is $P^\circ$ read in the rows of
$S$. It gives $C_2\ge0$, depending only on these data, and for $\alpha=c\upsilon^m$ (tame of weight $m=\#l-\#\iota_\tau$ for $(\mathfrak m,\chi)$, since
$\upsilon$ has trivial tame part and weight $1$) a number $c_2$ with $|c_2|^2=C_2/\Lprod(\alpha^{-1}\upsilon^{\#b+d},d)=C_2/\Lprod(c^{-1}\upsilon^m,m)$ and,
for $\beta=1$, all partners $(\Phi,\Psi)$ for $\chi^{-1}$ and all $g_0\in U(W_0)(\bbA)$,
\[
c_2\sum^{\mathrm{cl}}_h\theta^{W_0,I_{3m}}_{c\upsilon^m,1}[\Phi,1](g_0,(1,h))=\int_{[U(I_m^-)]}\theta^{I_m^-,W_0}_{c\upsilon^m,c\upsilon^m}[\Psi,P^\circ](y,g_0)\,dy .
\]
\emph{Summation.} Apply \cref{p6:gf:ol:lem:summed} with $V'=I_m^-$, $I_B=I_m$, $W'_0=S$, $I_N=I_{3m}$, $a=\beta=c\upsilon^m$, $\beta'=1$, $P=P^\circ$, $\Psi'=1$,
$\mathsf a=n_1\chi(\nu_{\mathfrak m})^{-m}$ (constant), $c_0=\overline{\gamma_1}$, $F=1$, $c=c_2$, $K_\Phi(h',h)=\theta^{W_0,I_{3m}}_{c\upsilon^m,1}[\Phi,1]((1,h')\oplus
x,(1,h))$ for fixed $x\in U(S)(\bbA)$. Hypothesis (i) is \cref{p6:gf:ol:lem:ex1}; (ii) is the identity just obtained at $g_0=(1,h')\oplus x$ (the integral converges
absolutely: $[U(I_m^-)]$ is compact). For $\Psi'=1$, $\Phi(x_0)=\chi(\det x_0'')$, the product of $\chi\circ\det$ on the columns of $S$ and of $1$ on those of $I_m$.
The lemma gives
\begin{multline*}
c_2\overline{\gamma_1}n_1\chi(\nu_{\mathfrak m})^{-m}\sum^{\mathrm{cl}}_{h'}\sum^{\mathrm{cl}}_h\theta^{W_0,I_{3m}}_{c\upsilon^m,1}[\Phi,1]((1,h')\oplus x,(1,h))\\
=\int_{[U(I_m^-)]}\theta^{I_m^-,S}_{c\upsilon^m,1}[\mathrm{vac},P^\circ](y,x)\,dy=c(\det x)\,\varphi^\circ(x),
\end{multline*}
the last step by \cref{p6:gf:ol:lem:laws}(a) ($c$ on $\det x$). \emph{Factorisation.} By \cref{p6:gf:ol:lem:laws}(b) with $a_1=c$, $a_2=\upsilon^m$, $b=1$:
$\theta^{W_0,I_{3m}}_{c\upsilon^m,1}[\Phi,1]((1,h')\oplus x,(1,h))=\theta^{I_m,I_{3m}}_{c,1}[\mathrm{vac},1]((1,h'),(1,h))\,\theta^{S,I_{3m}}_{\upsilon^m,1}[\chi\circ\det,1](x,(1,h))$.
Exchanging the two finite class sums, the left side is $c_2\overline{\gamma_1}n_1\chi(\nu_{\mathfrak m})^{-m}\sum_h\mathsf a_c(h)\theta^{S,I_{3m}}_{\upsilon^m,1}[\chi\circ\det,1](x,(1,h))$,
and $\theta^{S,I_{3m}}_{\upsilon^m,1}=c(\det x)\theta^{S,I_{3m}}_{\upsilon^m,c}$ by \cref{p6:gf:ol:lem:laws}(a). Dividing by $c(\det x)$ gives the identity with
$\gamma=c_2\overline{\gamma_1}n_1\chi(\nu_{\mathfrak m})^{-m}$; $|n_1|=|\chi(\nu_{\mathfrak m})|=1$, so $|\gamma|^2=C_1C_2/(\Lprod(c^{-1}\upsilon^m,m)\Lprod(c\upsilon^{m/2},\frac m2))$.
Put $C_{12}=C_1C_2$.
\end{proof}
\noindent\emph{Remark.} If $\varphi^\circ\neq0$ then $\gamma\neq0$ and $C_{12}>0$; $\varphi^\circ\neq0$ is proved in \cref{p6:gf:sp:carrier}(ii) (from the compactness of
$U(0,m)(\R)$ and the constancy of the matrix coefficient of $v_{P^\circ}$, as in the formal proof). It is not needed for \cref{p6:sl:prop:oneline}, where $C$ may
be $0$ ($C\neq0$ is \cref{p6:sl:prop:kappa}).

\begin{lemma}[\AnalysisTag{ANA}\enspace properties of the carrier]\label{p6:gf:ol:lem:carrier}
$\varphi^\circ$ is continuous, left $U(S)(E^+)$-invariant, right $K_0(S)$-invariant, and rapidly decreasing.
\end{lemma}
\begin{proof}
Continuity and left invariance: \xlab{p3:lem:liftconv} (the lift of the constant function $1$ from the compact $[U(I_m^-)]$). Right invariance: for $k'\in K_0(S)$,
\cref{p6:gf:ol:lem:laws}(d) with the vacuum datum (no places) gives $\theta(y,xk')=\upsilon^m(\det k')\theta(y,x)$, and $\upsilon$ is trivial on $\widehat\cO_E^\times\cap
U(1)(\bbA_f)$ (\xlab{p3:def:weildata}(c)(ii)). Rapid decay: by \cref{p6:gf:ol:lem:ex2} for $c=\chi'_1$, $\mathfrak m=\varpi^2$, $\varphi^\circ$ is a finite linear
combination of the functions $x\mapsto\theta^{S,I_{3m}}_{\upsilon^m,c}[\chi\circ\det,1](x,(1,h))$, whose finite datum is supported on invertible, in particular
left-invertible, matrices $X\in M_{3m\times3m}$; by \cref{p6:ex:lem:tb}(b) (with the source $S$; $U(I_{3m})$ is anisotropic, so $\mathrm{ht}(h)$ is bounded) each is
rapidly decreasing in $x$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace sum of translates]\label{p6:gf:ol:lem:translates}
For every twist $\vartheta$, choice $i$ and $g$, it follows that
$$\displaystyle\int_{[U(S)]}\varphi^\circ(x)\,\theta^{S,W'}_{\upsilon^m,\kappa^\flat}[\psi^{\rm inv}_\Lambda\bmod\mathfrak m_\vartheta,P_i](x,g'_i)\,dx=N_\varpi\,\Fnat_i(g),$$
where
$N_\varpi=\#GL_{3m}(\cO_E/\varpi^2)$.
\end{lemma}
\begin{proof}
\emph{Modulus.} $y\mapsto\psi^{\rm inv}_\Lambda(\bar y)$ depends only on $y\bmod\varpi^2$, so at a place $w\in Q(\vartheta)$ the Schr\"odinger function of
$\mathrm{mod}_{\mathfrak m_\vartheta}$ is the indicator of the integral matrices, i.e.\ the vacuum: $\mathrm{mod}_{\mathfrak m_\vartheta}(\psi^{\rm inv}_\Lambda)=
\mathrm{mod}_{\varpi^2}(\psi^{\rm inv}_\Lambda)$. \emph{Translates.} By linearity of the kernel in the finite datum it suffices that each
$\psi_\Lambda(\,\cdot\,\gamma)$, $\gamma\in GL_{3m}(\cO_E/\varpi^2)$, gives $\Fnat_i(g)$. Choose $k_\gamma\in K_0(S)$ reducing to $\gamma$ modulo $\varpi^2$
(possible: at the places below the chosen $w$, $K_0(S)$ is $GL_{3m}(\cO_w)$, which surjects onto $GL_{3m}(\cO_w/w^2)$). By \cref{p6:gf:ol:lem:laws}(d) (only
$\bar k=\gamma$; $\kappa^\flat$ has trivial tame part), $\theta[\psi_\Lambda(\cdot\,\gamma)](x,g'_i)=\theta[\psi_\Lambda](xk_\gamma,g'_i)$. Since the quotient measure is right
invariant and $\varphi^\circ(xk_\gamma^{-1})=\varphi^\circ(x)$ (\cref{p6:gf:ol:lem:carrier}), $\int\varphi^\circ(x)\theta[\psi_\Lambda](xk_\gamma,g'_i)\,dx=\Fnat_i(g)$. All
integrals converge absolutely: $\varphi^\circ$ is rapidly decreasing and the kernels have moderate growth (\xlab{p3:lem:moderate}(b)).
\end{proof}

\subsection{The third exchange (the pair $p_*$)}\label{p6:gf:ol:ss:ex3}
\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace third exchange]\label{p6:gf:ol:lem:ex3}
There are $C\ge0$, independent of $\vartheta$, and for every twist $\vartheta$ a number $c'_\vartheta$ with
\[
|c'_\vartheta|^2=C/\Gamma_j(\vartheta),\qquad c'_\vartheta\,\mathcal L_{\vartheta,i}(g)=\Fnat_i(g)\quad\text{for every choice }i\text{ and every }g\in U(W_j)(\bbA).
\]
\end{lemma}
\begin{proof}
\emph{The exchange.} Apply \cref{p6:ex:thm:explicit} (inheriting what it and \cref{p6:ex:thm:exchange} inherit) to $W=I_{3m}\oplus W'$ (index set $n=I_{3m}\sqcup N''$; negative part $l$: the $m$ negative vectors of $W'$;
positive part $m$: the rest), $I_a=V''$ ($a$ the index set of $W'$), $\cV'=S$ ($p$: its $2m$ positive, $l$: its $m$ negative indices, $f$ the identity), $\sigma$
the identity of $I_{3m}\sqcup N''$ ($b$ = the indices of $I_{3m}$), $e$ as in (D7), $d=z_*$, and $\iota_\tau$ of (D5). Hypotheses: $\#a=N''=r+9m+1$ and
$\#b+2d=3m+7m+k=r+9m+1$ ($k=r+1-m$, $m,k$ even); $2\#l+2=2m+2\le3m+N''$. Every negative vector of $W$ is in $W'$, so $q(W)=m=q(S)+q(V'')$. The theorem gives
$C_3\ge0$, depending only on these data and on $(\#\iota_\tau)_\tau$, hence not on $\vartheta$. For a twist $\vartheta$, $\alpha=\chi'_\vartheta\kappa^\flat$ is tame
for $(\mathfrak m_\vartheta,\chi'_{\mathfrak m})$ of weight $m-\#\iota_\tau$ (\cref{p6:gf:ol:lem:chars}(c)); so there is $c_3(\vartheta)$ with
$|c_3(\vartheta)|^2=C_3/\Lprod_\vartheta((\chi'_\vartheta\kappa^\flat)^{-1}\upsilon^{3m+z_*},z_*)$ and, for every $\eta$ --- we take $\eta=\eta(i)$ of (D6) --- every pair of
partners $(\Phi,\Psi)$ for $(\chi'_{\mathfrak m})^{-1}$ modulo $\mathfrak m_\vartheta$, $\beta=\nu''_\vartheta$ and all $g_0\in U(W)(\bbA)$,
\[
c_3(\vartheta)\sum^{\mathrm{cl}}_{h}\theta^{W,V''}_{\chi'_\vartheta\kappa^\flat,\nu''_\vartheta}[\Phi,\Delta_i](g_0,(1,h))=\int_{[U(S)]}\theta^{S,W}_{\upsilon^m,\chi'_\vartheta\kappa^\flat}[\Psi,P_i](x,g_0)\,dx,
\]
using $\alpha/\beta=\upsilon^m$ ((D2)); the integral converges absolutely (\cref{p6:ex:lem:tb}(b): partner data $\Psi$ are supported on left-invertible
matrices, \cref{p6:ex:lem:partners}(a)).

\emph{The carrier.} \Cref{p6:gf:ol:lem:ex2} for $c=\chi'_\vartheta$, $\mathfrak m=\mathfrak m_\vartheta$, $\chi=\chi'_{\mathfrak m}$ (\cref{p6:gf:ol:lem:chars}(b)) gives
$\gamma(\vartheta)$ with $|\gamma(\vartheta)|^2=C_{12}/(\Lprod_\vartheta((\chi'_\vartheta)^{-1}\upsilon^m,m)\Lprod_\vartheta(\chi'_\vartheta\upsilon^{m/2},\frac m2))$ and
$\gamma(\vartheta)\sum_{h'}\mathsf a_{\chi'_\vartheta}(h')\theta^{S,I_{3m}}_{\upsilon^m,\chi'_\vartheta}[\chi'_{\mathfrak m}\circ\det,1](x,(1,h'))=\varphi^\circ(x)$.

\emph{Summation.} Apply \cref{p6:gf:ol:lem:summed} with $V'=S$, $I_B=I_{3m}$, $W'_0=W'$, $I_N=V''$, $\chi=\chi'_{\mathfrak m}$, $a=\upsilon^m$, $\beta=\chi'_\vartheta$,
$\beta'=\kappa^\flat$, $P=P_i$ (rows of $W'$ only, \cref{p6:gf:ol:lem:matched}), $\Psi'=\psi^{\rm inv}_\Lambda$ (right $GL_{3m}(R_\vartheta)$-invariant: $\gamma$ acts through its
reduction, which permutes the summation), $\mathsf a=\mathsf a_{\chi'_\vartheta}$, $c_0=\gamma(\vartheta)$, $F=\varphi^\circ$, $c=c_3(\vartheta)$ and
$K_\Phi(h',h)=\theta^{W,V''}_{\chi'_\vartheta\kappa^\flat,\nu''_\vartheta}[\Phi,\Delta_i]((1,h')\oplus g'_i,(1,h))$. (i) is the carrier identity, (ii) the exchange at
$g_0=(1,h')\oplus g'_i$. With $\Phi=\Phi_{\vartheta,\Lambda}$ the lemma and \cref{p6:gf:ol:lem:translates} give
\[
c_3(\vartheta)\gamma(\vartheta)\,\mathcal L_{\vartheta,i}(g)=\int_{[U(S)]}\varphi^\circ(x)\,\theta^{S,W'}_{\upsilon^m,\kappa^\flat}[\psi^{\rm inv}_\Lambda,P_i](x,g'_i)\,dx=N_\varpi\Fnat_i(g).
\]
Put $c'_\vartheta=c_3(\vartheta)\gamma(\vartheta)/N_\varpi$ and $C=C_3C_{12}/N_\varpi^2$. By \cref{p6:gf:ol:lem:chars}(e), $|c'_\vartheta|^2=C/\Gamma_j(\vartheta)$.
\end{proof}

\subsection{The left side is the theta series of the first factor}\label{p6:gf:ol:ss:left}
\begin{definition}[first factor and theta series]\label{p6:gf:ol:def:first}
Let $\vartheta$ be a twist and $i=(\Lambda,h^\flat,\rho)$ a choice.
\begin{enumerate}[label=(F\arabic*)]
\item \emph{Level.} $H_\Lambda\subset GL_{N''}(R_\vartheta)$ is the group of $A$ whose columns outside those of $W_j$ are the columns of $1$ and with $\Lambda\bar A=\Lambda$ and
 $\varpi\bar A=\varpi$ modulo $\varpi^2$ (i.e.\ $A\equiv1$ modulo $\varpi$ at $S$); $J_\Lambda\subset K_0(V'')$ is the group of elements whose reduction modulo $\mathfrak m_\vartheta$
 lies in $H_\Lambda$.
\item \emph{Column datum.} For $\sigma\in M_{N''\times r}(R_\vartheta)$: $c_\Lambda(\sigma)=\chi'_{\mathfrak m}(\det\sigma_{W_j})$ ($\sigma_{W_j}$ the rows of $W_j$) if
 $\Lambda\bar\sigma=\Lambda\,\mathrm{incl}$ and $\sigma\equiv\mathrm{incl}$ modulo $\varpi$, and $0$ otherwise; $\mathrm{incl}=\binom{1_r}0$.
\item \emph{Kernel of the first factor.} $\theta''_{\vartheta,\Lambda}[P](g,h)=\theta^{W_j,V''}_{\upsilon^{r_-},\nu''_\vartheta}[c_\Lambda,P](g,h)$, modulus $\mathfrak m_\vartheta$
 ($\upsilon^{r_-}=\chi_W$ of the $j$-th lift, \cref{p6:def:singlelift}).
\item \emph{Series.} With the linear map $\ell$ and the polynomial vectors $\zeta_i$ of \cref{p6:gf:ol:lem:exp} below, for $h\in U(V'')(\bbA_f)$,
 \[
 \Upsilon_{\vartheta,i}(h)=\theta^{I_j^-,V''}_{\upsilon^j,\nu''_\vartheta}[\mathbf 1_{\mathrm{incl}},1](1,(1,h))\cdot\sum^{\mathrm{cl}}_{h'\in U(I_{3m})}\mathsf a_{\chi'_\vartheta}(h')\,
 \theta^{W^{\rm add},V''}_{\nu''_\vartheta,\nu''_\vartheta}[\Psi^{\rm add}_\Lambda,\zeta_i]\bigl((1,h^\flat,h'),(1,h)\bigr),
 \]
 a vector of the Weyl module of $\mu^+$ (the kernel is applied coordinatewise to $\zeta_i$). Here $\mathbf 1_{\mathrm{incl}}$ is the indicator of the
 matrix $\mathrm{incl}_{I_j^-}\in M_{N''\times j}(R_\vartheta)$ of the columns of $1$ at the indices of $I_j^-$, and $\Psi^{\rm add}_\Lambda(z)=\psi^{\rm inv}_\Lambda(z_{3m})$ if the
 columns of $z\in M_{N''\times W^{\rm add}}(R_\vartheta)$ at $I_{3m-j}\oplus W^\flat$ are the corresponding columns of $1$, and $0$ otherwise ($z_{3m}$ the columns at
 $I_{3m}$). The point $(1,h^\flat,h')$ has archimedean part $1$.
\item \emph{First factor and $\Xi$.} $c''\neq0$ is the constant of \cref{p6:gf:fk:def:c} (Part~VI, used in \cref{p6:sl:lem:intsize}; it clears denominators; only $c''\neq0$ and its independence of
 $\vartheta,i$ matter here); $\varphi''_{\vartheta,i}(h)=\overline{c''\Upsilon_{\vartheta,i}(h)}$, and
 \[
 \Xi_{\vartheta,i}(g)=\sum^{\mathrm{cl}}_{h\in J_\Lambda}\theta''_{\vartheta,\Lambda}\bigl[\ell(c''\Upsilon_{\vartheta,i}(h))\bigr](g,(1,h)),
 \]
 which is $\langle\varphi''_{\vartheta,i},\theta''_{\vartheta,\Lambda}(g,\cdot)\rangle$ in the notation of \cref{p6:sl:ss:construction}: the pairing is conjugate-linear in its first
 argument, the class sum is taken at the level $J_\Lambda$, and the polynomial attached to $\overline{\varphi''_{\vartheta,i}(h)}$ is $\ell(c''\Upsilon_{\vartheta,i}(h))$; this is the pairing
 used in \cref{p6:sl:prop:gluing}.
\end{enumerate}
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace the polynomial map $\zeta$]\label{p6:gf:ol:lem:exp}
\textup{(1)} The Weyl module of $\mu^+$, its column numbers and the letter map $\ell$ are those of \cref{p6:gf:con:def:weights,p6:gf:con:lem:muplus}; in particular
$\mu^+$ has no column of height $h<k-1=r_+-j$. \textup{(2)} For every choice $i$ there is a unique vector $\zeta_i=(\zeta_{i,l})_l$ (coordinates in the standard basis
$(e_l)$ of $W_{\mu^+}$) of polynomials in the Fock variables $z$ of $(W^{\rm add},V'')$ with $\Delta_i(X,z)=\sum_l\ell(e_l)(X)\,\zeta_{i,l}(z)$, i.e.\ $\Delta_i=\ell(\zeta_i)$
coordinatewise; $\zeta_i$ does not depend on $\vartheta$, and $\det(G_{\mu^+})\,\zeta_i$ has coefficients in $\Z[\tau(Y_{ab})]$ (the ring generated by the conjugates of the
entries of $Y=Y_{h^\flat}$).
\end{lemma}
\begin{proof}
(1) By \cref{p6:gf:con:lem:muplus}, $c_h(\tau)=\varsigma_\tau(h-1)-\varsigma_\tau(h)-1$ for $1\le h<r_+$, and consecutive entries of $\varsigma_\tau$ among $0,\dots,k-2$ differ by $1$
(Part~III, \xlab{p3:def:weights}; proof of \cref{p6:gf:con:lem:muminus}), so $c_h(\tau)=0$ for $h\le k-2$.

(2) Fix $\tau$ and a column $k\in\iota_\tau$ of height $h$, and write the positive basis of $W$ (the columns of the variable block $x_\tau$) as the $r_+$ positive vectors of
$W_j$, numbered $0,\dots,r_+-1$, followed by the basis of $W^{\rm add}$; the variables in the first block are $X=X^+_\tau$ (\cref{p6:gf:con:def:weights}), those in the second $z_\tau$.
\emph{Case $h<r_+$.} By (1), $r_+-h\le j\le m<2m$. By (D6) the rows of $\eta_{\tau k}$ are the unit vectors at the $W_j$-columns $h,\dots,r_+-1$ (rows $a<r_+-h$) and at the
columns of $I_{3m-j}$ numbered $a$ for $r_+-h\le a<2m$ ($2m\le3m-j$). These are $2m$ distinct unit rows; expanding the stacked determinant along them (Laplace),
$\det\binom{\eta_{\tau k}}{x_\tau}_e=\pm\det x_\tau[C_k]$, the maximal minor of $x_\tau$ in the complementary set $C_k$ of columns, the sign depending only on $e$ and $h$.
$C_k$ consists of the leading $W_j$-columns $0,\dots,h-1$ and a set $C'_k$ of columns of $W^{\rm add}$. \emph{Case $h=r_+$.} The rows of $\eta_{\tau k}$ vanish outside the columns of
$W^\flat$; expanding along the $N''$ rows of $x_\tau$ in the $r_+$ leading columns (generalised Laplace expansion along the column set $\{0,\dots,r_+-1\}$), the determinant
is $\sum_S\pm\det X_{S,[r_+]}\cdot q_S(z_\tau)$, where $q_S$ is the complementary minor of the matrix $\binom{\eta_{\tau k}}{x_\tau}$ in the rows $p\sqcup(a\setminus S)$ (index sets of \cref{p6:ex:ss:classsum}: $p$ the $2m$ rows of $\eta_{\tau k}$, $a$ the rows of $V''$) and the
$W^{\rm add}$-columns: a polynomial in $z_\tau$ with coefficients in $\Z[\tau(Y_{ab})]$. In the first case the same expansion of $\det x_\tau[C_k]$ along its leading $h$ columns
gives $\sum_S\pm\det X_{S,[h]}\cdot\det z_\tau[a\setminus S,C'_k]$. In both cases
\[
\det\begin{pmatrix}\eta_{\tau k}\\x_\tau\end{pmatrix}_e=\sum_{S}\det X_{S,[h]}\;q_{k,S}(z_\tau),
\]
the sum over the $h$-subsets $S$ of the rows of $V''$, $[h]=\{0,\dots,h-1\}$, with $q_{k,S}$ polynomials in $z_\tau$ with coefficients in $\Z[\tau(Y_{ab})]$, independent of $\vartheta$.
Multiplying over $k\in\iota_\tau$ and over $\tau$, $\Delta_i=\sum_{(S_k)}\prod_{\tau,k}\det X^+_{\tau,S_k,[h_k]}\cdot\prod_{\tau,k}q_{k,S_k}$, the sum over the families $(S_k)$. For a family,
$\prod_{\tau,k}\det X^+_{\tau,S_k,[h_k]}$ is, up to sign (ordering the rows of each $S_k$), the product of minors $b_\mathbf f(X^+)$ of a filling $\mathbf f$ of the diagram $\mu^+$ with
strictly increasing columns, the $k$-th column filled by $S_k$: by (1) and \cref{p6:gf:con:lem:muplus}, the columns $k\in\iota_\tau$ of height $h$ are exactly the
$c_h(\tau)$ (resp.\ $\Delta'$) columns of $\mu^+$ of height $h$, each minor in the leading $h$ columns as in Part~III, \xlab{p3:def:algform}. By \xlab{p3:def:algform}
(Green \cite[(4.5a), p.~55; (4.7c), p.~60]{Green1980}), $b_\mathbf f=\sum_\iota c_{\mathbf f\iota}b_\iota$ with $c_{\mathbf f\iota}\in\Z$, $(b_\iota)$ the standard basis. Hence
$\Delta_i=\sum_\iota b_\iota(X^+)\,Q_\iota(z)$ with polynomials $Q_\iota$ with coefficients in $\Z[\tau(Y_{ab})]$. Put $\zeta_i=G_{\mu^+}^{-1}Q$ ($G_{\mu^+}$ is integral and positive definite,
\xlab{p3:def:algform}); then $\ell(\zeta_i)=\sum_\iota(G_{\mu^+}\zeta_i)_\iota b_\iota(X^+)=\Delta_i$, and $\det(G_{\mu^+})\zeta_i=\mathrm{adj}(G_{\mu^+})Q$ has coefficients in
$\Z[\tau(Y_{ab})]$. Uniqueness: the $b_\iota(X^+)$ are linearly independent (a basis of $D_{\mu^+}$, \xlab{p3:def:algform}), and $G_{\mu^+}$ is invertible. The data $\eta$, $e$, $Y$
do not involve $\vartheta$ ((D6), (D7)).
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace row-stabiliser unfolding]\label{p6:gf:ol:lem:rowstab}
Let $W_0$ be a space with index set $B\sqcup N$, $I_N$ definite, $\mathfrak m$ a modulus, $\alpha$ tame for $(\mathfrak m,\chi)$, $\beta$ a character, $P$ a polynomial whose
Fock vector is fixed by $U(I_N)(E^+\otimes\R)$ under $\Wrep_{\alpha,\beta}$, $H\subset GL_N(\cO_E/\mathfrak m)$ a subgroup, $J_H\subset K_0(I_N)$ the preimage of $H$,
and $F$ a function on $M_{N\times B}(\cO_E/\mathfrak m)$ with $F(Ay)=F(y)$ for $A\in H$. Let $\Phi(x)=\chi(\det x'')F(x''^{-1}x')$ and $\Phi_0(x)=\Phi(x)$ if $x''\in H$,
$\Phi_0(x)=0$ otherwise ($x=(x'\ x'')$). Then for every $g$,
\[
\sum^{\mathrm{cl}}_{h\in J_H}\theta^{W_0,I_N}_{\alpha,\beta}[\Phi_0,P](g,(1,h))=\sum^{\mathrm{cl}}_{h}\theta^{W_0,I_N}_{\alpha,\beta}[\Phi,P](g,(1,h)).
\]
\end{lemma}
\begin{proof}
Write $\theta[\Psi](h)=\theta^{W_0,I_N}_{\alpha,\beta}[\Psi,P](g,(1,h))$. \emph{Translation.} For $k\in K_0(I_N)$ with reduction $A$, \cref{p6:gf:ol:lem:laws}(d) (the tame
part of $\alpha$ is supported at the places of $\mathfrak m$; the element $k$ acts in the second space) gives $\theta[\Psi](hk)=\theta[\mathrm{tr}_A\Psi](h)$ with
$\mathrm{tr}_A\Psi(x)=\chi(\det A)\Psi(A^{-1}x)$. \emph{Invariance of $\Phi$.} $\mathrm{tr}_A\Phi(x)=\chi(\det A)\chi(\det(A^{-1}x''))F(x''^{-1}AA^{-1}x')=\Phi(x)$ (both sides $0$ if
$x''$ is singular). \emph{Decomposition.} Let $(A_q)$ be representatives of $GL_N/H$. For invertible $x''$, $\mathrm{tr}_{A_q}\Phi_0(x)=\chi(\det A_q)\Phi_0(A_q^{-1}x)$ is
non-zero only if $A_q^{-1}x''\in H$, which holds for exactly one $q$, and then equals $\mathrm{tr}_{A_q}\Phi(x)=\Phi(x)$; for singular $x''$ all terms vanish. So
$\Phi=\sum_q\mathrm{tr}_{A_q}\Phi_0$ and, with $k_q\in K_0(I_N)$ reducing to $A_q$ (the reduction $K_0(I_N)\to GL_N(\cO_E/\mathfrak m)$ is onto, all places of $\mathfrak m$
being split), $\theta[\Phi](h)=\sum_q\theta[\Phi_0](hk_q)$. \emph{Levels.} For $k\in J_H$ with reduction $A\in H$, $\mathrm{tr}_A\Phi_0=\Phi_0$ (as $A^{-1}x''\in H$ iff
$x''\in H$, and $\mathrm{tr}_A\Phi=\Phi$), so $\theta[\Phi_0]$ is right $J_H$-invariant; $\theta[\Phi]$ is right $K_0$-invariant. Both are left $U(I_N)(E^+)$-invariant:
for rational $\gamma$, $(1,\gamma_fh)=\gamma\cdot(\gamma_\infty^{-1},h)$, so by (W2), (W1) $\theta[\Psi](\gamma_fh)$ is the kernel at $(1,h)$ of the datum translated by
$\gamma_\infty^{-1}$, which is the same datum because $v_P$ is fixed. \emph{Tower.} For $F_0$ left invariant and right $J_H$-invariant, $\sum^{\mathrm{cl}}_{J_H}F_0=
\mu(J_H)^{-1}\int_{\Gamma\backslash G_f}F_0\,d\mu$ for any Haar measure $\mu$ on $G_f=U(I_N)(\bbA_f)$ and $\Gamma=U(I_N)(E^+)$ (the class of $h_c$ is $\Gamma\backslash\Gamma h_cJ_H$,
of measure $\mu(J_H)/\#(\Gamma\cap h_cJ_Hh_c^{-1})$), and likewise at level $K_0$. Hence
$\sum^{\mathrm{cl}}_{K_0}\theta[\Phi]=\mu(K_0)^{-1}\sum_q\int\theta[\Phi_0](hk_q)\,d\mu=\mu(K_0)^{-1}[K_0:J_H]\int\theta[\Phi_0]\,d\mu=\sum^{\mathrm{cl}}_{J_H}\theta[\Phi_0]$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace the left side]\label{p6:gf:ol:lem:leftside}
For every twist $\vartheta$, choice $i$ and $g$: $\Xi_{\vartheta,i}(g)=c''\,\mathcal L_{\vartheta,i}(g)$.
\end{lemma}
\begin{proof}
\emph{Step 1 (unfolding).} Fix $h'$ and apply \cref{p6:gf:ol:lem:rowstab} to the inner class sum of $\mathcal L_{\vartheta,i}$: $W_0=W$, $B=I_{3m}$, $I_N=V''$, $\alpha=\chi'_\vartheta\kappa^\flat$
(tame for $(\mathfrak m_\vartheta,\chi'_{\mathfrak m})$, \cref{p6:gf:ol:lem:chars}(c)), $\beta=\nu''_\vartheta$, $P=\Delta_i$, $H=H_\Lambda$, $F=\psi^{\rm inv}_\Lambda$. The invariance $F(Ay)=F(y)$ for
$A\in H_\Lambda$: $\psi^{\rm inv}_\Lambda(Ay)=\sum_\gamma\psi'(\tr(\bar A\bar y\gamma\Lambda))=\sum_\gamma\psi'(\tr(\bar y\gamma\Lambda\bar A))$ and $\Lambda\bar A=\Lambda$. The
invariance of $v_{\Delta_i}$ under $U(V'')(E^+\otimes\R)$ for $\Wrep_{\alpha,\beta}$, where $\alpha$ has weight $\#l-\#\iota_\tau$, is the law of the stacked determinants
under the real Weil representation, \cref{p6:gf:rm:laws}(a) in the proof of \cref{p6:ex:lem:realmatching} (Part~VI; it is also what makes the class sum in
\cref{p6:ex:thm:explicit} well defined), applied to the data of this exchange. So the inner sum equals $\sum^{\mathrm{cl}}_{h\in J_\Lambda}\theta[\Phi_0](\cdots)$ with $\Phi_0(x)=\Phi_{\vartheta,\Lambda}(x)\mathbf 1[x''\in
H_\Lambda]$.

\emph{Step 2 (the datum $\Phi_0$ as a product).} Let $x''\in GL_{N''}$ with columns of $1$ outside $W_j$, $\sigma=x''_{W_j\text{-columns}}$. Then $\det x''=\det\sigma_{W_j}$ (expand along
the identity columns), $x''\in H_\Lambda$ iff $\Lambda\bar\sigma=\Lambda\,\mathrm{incl}$ and $\sigma\equiv\mathrm{incl}$ mod $\varpi$, and $x''^{-1}$ fixes $\Lambda$ on the left, so
$\psi^{\rm inv}_\Lambda(x''^{-1}x')=\psi^{\rm inv}_\Lambda(x')$ by the invariance above. If the columns of $x''$ outside $W_j$ are not those of $1$, $x''\notin H_\Lambda$. Hence,
regrouping the columns of $x$ along $W=W_j\oplus I_j^-\oplus W^{\rm add}$,
\[
\Phi_0(x)=c_\Lambda(x_{W_j})\cdot\mathbf 1_{\mathrm{incl}}(x_{I_j^-})\cdot\Psi^{\rm add}_\Lambda(x_{W^{\rm add}}),
\]
a product datum (for invertible $\sigma$-blocks, $\chi'_{\mathfrak m}(\det\sigma_{W_j})$ vanishes otherwise, so no invertibility condition is lost).

\emph{Step 3 (factorisation).} The point $(1,h')\oplus g'_i$ is, along $W_j\oplus I_j^-\oplus W^{\rm add}$, the point $g\oplus1\oplus(1,h^\flat,h')$. By \cref{p6:gf:ol:lem:exp},
$\Delta_i=\sum_l\ell(e_l)\,\zeta_{i,l}$ with $\ell(e_l)$ in the variables of $W_j$ and $\zeta_{i,l}$ in those of $W^{\rm add}$; the kernel is linear in the polynomial. By
\cref{p6:gf:ol:lem:laws}(b) applied twice, with the split $\chi'_\vartheta\kappa^\flat=\nu''_\vartheta\upsilon^m=\upsilon^{r_-}\cdot\upsilon^j\cdot\nu''_\vartheta$ of the character on $\det$ of
$V''$ ($r_-+j=m$) and $\beta=\nu''_\vartheta$ shared,
\begin{multline*}
\theta^{W,V''}[\Phi_0,\Delta_i](g_0,(1,h))\\
=\sum_l\theta''_{\vartheta,\Lambda}[\ell(e_l)](g,(1,h))\,\theta^{I_j^-,V''}_{\upsilon^j,\nu''}[\mathbf 1_{\mathrm{incl}},1](1,(1,h))\,
\theta^{W^{\rm add},V''}_{\nu'',\nu''}[\Psi^{\rm add}_\Lambda,\zeta_{i,l}]((1,h^\flat,h'),(1,h)).
\end{multline*}
(The relabelling of the basis of $W$ from $I_{3m}\oplus W'$ to $W_j\oplus I_j^-\oplus W^{\rm add}$ is an isometry of standard diagonal spaces, compatible with the theta functionals
by the convention above.)

\emph{Step 4.} Multiply by $\mathsf a_{\chi'_\vartheta}(h')$, sum over $h'$ and over $h\in J_\Lambda$ (finite sums, exchanged): by linearity of $\ell$ and of $\theta''$ in the
polynomial, $\mathcal L_{\vartheta,i}(g)=\sum^{\mathrm{cl}}_{h\in J_\Lambda}\theta''_{\vartheta,\Lambda}[\ell(\Upsilon_{\vartheta,i}(h))](g,(1,h))=\Xi_{\vartheta,i}(g)/c''$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace twist-independence]\label{p6:gf:ol:lem:twistfree}
The constants $C_1,C_{12},C_3,C,N_\varpi,c''$, the carrier $\varphi^\circ$, the coefficient map $c\mapsto\mathsf a_c$, the choices, the matrices $\eta(i)$, the polynomials
$\Delta_i,P_i,\zeta_i$, the character $\kappa^\flat$ and the functions $\Fnat_i$ do not depend on $\vartheta$. The twist enters $\mathcal L_{\vartheta,i}$ and $\Xi_{\vartheta,i}$ only
through $\chi'_\vartheta,\nu''_\vartheta,\mathfrak m_\vartheta,\chi'_{\mathfrak m}$, and the identity $c'_\vartheta\Xi_{\vartheta,i}=c''\Fnat_i$ only through the number $c'_\vartheta$.
\end{lemma}
\begin{proof}
$C_1$ depends only on $m$ (\cref{p6:ex:cor:equalrankdet}); $C_2$ and $C_3$ are the constants of \cref{p6:ex:thm:explicit}, which are fixed by the spaces, index sets,
bijections and the sets $\iota_\tau$ before the modulus and the character are chosen (and are uniform in $\eta$ and $\beta$); none of these depends on $\vartheta$
((D1), (D5), (D7)). $N_\varpi$ involves only $\varpi$. The carrier has characters $(\upsilon^m,1)$, the vacuum datum and $P^\circ$; $\mathsf a_c$ is defined for each $c$ by the
same formula; the choices, $Y$, $\eta(i)$ and the polynomials are defined without $\vartheta$ ((D5)--(D7), \cref{p6:gf:ol:lem:matched}, \cref{p6:gf:ol:lem:exp}); $\kappa^\flat=\mu^\flat
\upsilon^{m+e''-j\Delta}$; $\Fnat_i$ uses only the modulus $\varpi^2$, $\psi_\Lambda$, $\kappa^\flat$, $P_i$ and $\varphi^\circ$; $c''$ is fixed in
\cref{p6:gf:fk:def:c} independently of $\vartheta$ and $i$.
\end{proof}

\subsubsection*{Proof of \cref{p6:sl:prop:oneline}}
Let $C$ and $c'_\vartheta$ be those of \cref{p6:gf:ol:lem:ex3}. For every twist $\vartheta$, choice $i$ and $g$, by \cref{p6:gf:ol:lem:leftside,p6:gf:ol:lem:ex3},
$c'_\vartheta\,\Xi_{\vartheta,i}(g)=c''\,c'_\vartheta\,\mathcal L_{\vartheta,i}(g)=c''\,\Fnat_i(g)$, and $|c'_\vartheta|^2=C/\Gamma_j(\vartheta)$. $C$ is independent of
$\vartheta$ (\cref{p6:gf:ol:lem:twistfree}); its non-vanishing is \cref{p6:sl:prop:kappa}. \qed

\emph{Dependencies inherited.} This proof uses \cref{p6:ex:thm:explicit} (twice, directly and through \cref{p6:ex:cor:equalrankdet}), hence
\cref{p6:ex:thm:exchange} and \cref{p6:ex:lem:realmatching} (proved in Part~VI), with what they inherit: no box, and the base items listed in \cref{p6:hv:rem:nocirc}(iii); directly,
\cref{p6:ex:lem:tb} (Part~VI), Part~III's global splitting \xlab{p3:gf:lem:globalsplit} (proved in Part~III) through \cref{p6:gf:ol:lem:laws}(b),(c), Part~III's split model
\xlab{p3:gf:lem:splitplace} (proved in Part~III) through (W3), \cref{p6:gf:ol:lem:laws}(b),(c) and \cref{p6:gf:ol:lem:neg}, and the closed
doubling interface (Part~III, Steps~1--4) for \cref{p6:gf:ol:lem:laws}(e); Green's straightening (through Part~III, \xlab{p3:def:algform}) for
\cref{p6:gf:ol:lem:exp}. The description of $\mu^+$ used in \cref{p6:gf:ol:lem:columns} is
\cref{p6:gf:con:lem:muplus}. The non-vanishing $\varphi^\circ\neq0$ is not used.
 \end{proof}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{LIN}\enspace integrality and size of the gluing map]\label{p6:sl:lem:intsize}
\textup{(a)} If $\ell\nmid\Nm Q(\vartheta)$, $\iota$ is above $\ell$ and $\bar\zeta$ is integral at $\iota\circ c$ \textup{(}equivalently: $\iota(\zeta_i(h))$ is integral for every $h$ integral above $\ell$; \cref{p6:gf:con:def:tables}\textup{)}, then $\gl_\vartheta\zeta$ is integral at $\iota$.
\textup{(b)} $\|\gl_1\zeta\|_\sigma^2\le e^{2A_\Dat}\|\zeta\|_\sigma^2$ for all $\sigma\in\Aut\C$.
\end{lemma}
\begin{proof}

\emph{The gluing map, written out.} In the formal proof's form, for a twist $\vartheta$ and a table $\zeta$,
\begin{equation}\label{p6:gf:is:eq:glue}
\gl_\vartheta\zeta=M^{l_1}\sum_{(i,c)\in\mathcal C_j\times\mathcal C^\circ}\ \sum_{h\in\mathcal C''_i}\delta_{x(i,h,c)}\bigl(\varphi''_{\vartheta,i}(h)\odot\zeta_i(g_c)\bigr),
\qquad x(i,h,c)=(h,g_c)\,\gamma_i ,
\end{equation}
where $\mathcal C^\circ$ and $g_c$ are the classes and representatives of $V^\circ$ at level $J(\varpi^2)$ (as in the proof of \cref{p6:sl:lem:frame}),
$\mathcal C''_i$ is a set of representatives of the classes of $U(V'')$ at the gluing level $J_{\Lambda_i}$ of the choice $i$, $\gamma_i$ is the point of the
glued lattice $L_i$, $\odot\colon W_{\mu^+}\times W_{\mu^-}\to W_\mu$ is the Cartan product along $\cV_j=V''\oplus V^\circ$, $\delta_xv$ is the point form of
\cref{p6:sl:ss:construction} (level $K_\cV(\vartheta)$ and its character), and $\varpi_{\rm loss}=M^{l_1}$ with $l_1$ the denominator exponent of the
splitting. The classes over $U(V'')$ and $U(V^\circ)$ have trivial stabilisers, so these are plain sums.

\emph{$\ell$-adic actions.} Fix a prime $\ell$ and $\iota$ above $\ell$. For $\tau\in\Phi$ let $w=w(\tau,\iota)$ and $j_{\tau,\iota}\colon E_w\to\C_\ell$ the continuous extension of
$x\mapsto\iota(\tau(\bar x))$; a point $g$ of a definite unitary group acts on the Weyl modules over $\C_\ell$ through $A_\iota(g)=(j_{\tau,\iota}(g_w))_\tau$, i.e.\ $g\cdot_\iota\xi=\rho(A_\iota(g))\xi$
(Part~III, before \xlab{p3:def:integral}). Then $A_\iota$ is multiplicative, $g\cdot_\iota\iota(\xi)=\iota(\rho(g)\xi)$ for rational $g$, and $A_\iota(g)$ has integral entries if $g_w$ is integral.
For the conjugate embedding, $w(\tau,\iota\circ c)=\bar w$ and $j_{\tau,\iota\circ c}(y)=j_{\tau,\iota}(\bar y)$ ($c\circ\tau=\tau\circ\bar{\ }$), and unitarity for the standard form gives
$\overline{g_{\bar w}}=g_w^{-\mathsf T}$; hence
\begin{equation}\label{p6:gf:is:eq:conj}
A_{\iota\circ c}(g)=A_\iota(g)^{-\mathsf T}\qquad\text{for every unitary }g .
\end{equation}
For a finite ordered row set $B$ and an $n\times B$ matrix $D$ over a field of characteristic $0$ put $\mathsf S(D)\colon W^B_\kappa\to W^n_\kappa$, $(\mathsf S(D)a)(F)=a(F\circ L_D)$ (heights of $\kappa$
$\le\#B$); for square $D$ this is Part~III's Schur matrix, and $a'=\mathsf S(\iota'')a$ in \cref{p6:gf:con:def:cartan}(a).

\begin{lemma}[\AnalysisTag{REP}\enspace rectangular Schur maps]\label{p6:gf:is:schur}
\textup{(i)} $\mathsf S(DD_1)=\mathsf S(D)\mathsf S(D_1)$ for $D_1$ of size $B\times B$. \textup{(ii)} If $D$ has entries in a subring $\cO$, $\mathsf S(D)$ has entries in $\cO$ in the standard coordinates.
\textup{(iii)} For $D=\mathrm{diag}(d_e)_{e\in B}$, $\mathsf S(D)$ is diagonal, with entry $\prod_{e}d_e$ at $\iota$, the product over the entries $e$ of the filling $\iota$ (with multiplicity).
\textup{(iv)} For $A\in\GL_n(K)$, $K\supset\Q$ a field, and $a\in W_{\mu^+}\otimes K$, $b\in W_{\mu^-}\otimes K$:
$\rho_\mu(A)(a\odot b)=\Lambda\bigl(\mathsf S(A\iota'')a\otimes\mathsf S(A^{-\mathsf T}\iota^\circ)b\bigr)$, with $\Lambda$ the integral left inverse of $\Phi$ \textup{(}\cref{p6:gf:con:lem:cartan}(i)\textup{)} and
$a\odot b:=\Lambda(a'\otimes b')$ over $K$.
\end{lemma}
\begin{proof}
(i) $F\circ L_{DD_1}=(F\circ L_D)\circ L_{D_1}$, so $(\mathsf S(D)\mathsf S(D_1)a)(F)=(\mathsf S(D_1)a)(F\circ L_D)=a(F\circ L_{DD_1})$. (ii) By Cauchy--Binet each minor of $Dy$ is a sum of minors of $D$ times
minors of $y$, so $b_\iota\circ L_D=\sum_is_{\iota i}b_i$ (fillings $i$ with rows in $B$) with $s_{\iota i}\in\Z[D]$, and $b_i=\sum_{\iota'}c_{i\iota'}b_{\iota'}$ with $c\in\Z$ (Part~III,
\xlab{p3:def:algform}); the coordinate $(\mathsf S(D)a)(b_\iota)$ is a $\Z[D]$-combination of the coordinates $a(b_{\iota'})$. (iii) $b_\iota(Dy)=\prod_ed_e\,b_\iota(y)$, each minor in the rows of a
column being multiplied by the product of their $d_e$. (iv) The proof of \cref{p6:gf:con:lem:cartan}(iv) gives $\Phi(\rho_\mu(A)\xi)=(\mathsf S(A)\otimes\mathsf S(A^{-\mathsf T}))\Phi(\xi)$ for every
invertible $A$ (it uses only $L_A$ and the definition of $\star$, so it holds over $K$). For $\xi=a\odot b$: over $\C$, $\Phi(\xi)=a'\otimes b'$ by \cref{p6:gf:con:def:cartan}; as $\Phi$, $\Lambda$ and
$a\mapsto a'$ have rational matrices, $\Phi(\Lambda(a'\otimes b'))=a'\otimes b'$ holds for $a,b$ over $K$ as well (it is a polynomial identity in the coordinates, true over $\C$). By (i),
$\mathsf S(A)a'=\mathsf S(A\iota'')a$ and $\mathsf S(A^{-\mathsf T})b'=\mathsf S(A^{-\mathsf T}\iota^\circ)b$. Apply $\Lambda$ ($\Lambda\Phi=1$).
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace (G2): the Cartan product at the glued point]\label{p6:gf:is:G2}
Let $i$ be a choice, $h\in U(V'')(\bbA_f)$, $h^\circ\in U(V^\circ)(\bbA_f)$, $x=(h,h^\circ)\gamma_i$, $a\in W_{\mu^+}$, $b\in W_{\mu^-}$. If $h^{-1}\cdot_\iota\iota(a)$ and
$h^{\circ-1}\cdot_{\iota\circ c}\iota(b)$ are integral, then $M^{l_1}\,x^{-1}\cdot_\iota\iota(a\odot b)$ is integral.
\end{lemma}
\begin{proof}
Put $u=h^{-1}\cdot_\iota\iota(a)$, $v=h^{\circ-1}\cdot_{\iota\circ c}\iota(b)$, and at $\tau$ let $A=A_\iota(x^{-1})_\tau$. As $x^{-1}=\gamma_i^{-1}(h,h^\circ)^{-1}$ and $A_\iota$ is
multiplicative, $A=A_\iota(\gamma_i^{-1})_\tau\,\mathrm{diag}(H,H^\circ)$ with $H=A_\iota(h^{-1})_\tau$, $H^\circ=A_\iota(h^{\circ-1})_\tau$; so $A\iota''=A_\iota(\gamma_i^{-1})_\tau\iota''H$ and, by
\eqref{p6:gf:is:eq:conj}, $A^{-\mathsf T}\iota^\circ=A_{\iota\circ c}(\gamma_i^{-1})_\tau\,\iota^\circ A_{\iota\circ c}(h^{\circ-1})_\tau$. By \cref{p6:gf:is:schur}(iv),(i) (and $\rho_{\mu^+}=\mathsf S$,
$\rho_{\mu^-}=\mathsf S$, the determinant exponents being $0$), at each $\tau$ and then tensored over $\tau$,
\[
x^{-1}\cdot_\iota\iota(a\odot b)=\Lambda\Bigl(\textstyle\bigotimes_\tau\mathsf S\bigl(A_\iota(\gamma_i^{-1})_\tau\iota''\bigr)\,u\ \otimes\ \bigotimes_\tau\mathsf S\bigl(A_{\iota\circ c}(\gamma_i^{-1})_\tau\iota^\circ\bigr)\,v\Bigr).
\]
\emph{Claim.} At each $\tau$ there are integral matrices $B_0$ ($n\times N''$), $K_1$ ($N''\times N''$), $B_1$ ($n\times N^\circ$) with
$A_\iota(\gamma_i^{-1})_\tau\iota''=B_0\Delta''K_1$ and $A_{\iota\circ c}(\gamma_i^{-1})_\tau\iota^\circ=B_1\Delta^\circ$, where $\Delta''$ is diagonal with $M^{-1}$ at the $3m$ divided directions and $1$
elsewhere, and $\Delta^\circ=M^{-1}\cdot1$. Let $w=w(\tau,\iota)$ and $j=j_{\tau,\iota}$; recall $\gamma=\gamma_i$ is $1$ off the places below the chosen set $A$, and (proof of \cref{p6:gf:gl:K}, Step~1)
$\gamma_{w_0}$ and $\gamma_{\bar w_0}^{-1}$ are integral for $w_0\in A$, while $\varpi\gamma^{-1}$ is integral everywhere. Also $M/\varpi$ is integral at $w_0\in A$ and $M/\bar\varpi$ at $\bar w_0$ ($M$ is a
rational integer divisible by the residue characteristic, the chosen places having degree one).
If $w$ lies below no place of $A$: $\gamma_w=1$; take $B_0=\iota''\Delta''^{-1}$, $K_1=1$, $B_1=M\iota^\circ$.
If $w\in A$: by gluedness (ii) (\cref{p6:gf:con:def:glued}) there is $K\in\GL_{N''}(\cO_w)$ such that the columns of $\varpi\gamma_w^{-1}\iota''K$ outside the divided directions are
$\equiv0\bmod\varpi$; so $\gamma_w^{-1}\iota''K=\varpi^{-1}(\varpi\gamma_w^{-1}\iota''K)$ is integral in those columns and is $M^{-1}\cdot(M/\varpi)\cdot(\text{integral})$ in the divided ones; i.e.\
$\gamma_w^{-1}\iota''K=B\Delta''$ with $B$ integral. Take $B_0=j(B)$, $K_1=j(K^{-1})$. And $A_{\iota\circ c}(\gamma^{-1})_\tau=j(\gamma_w^{-1})^{-\mathsf T}=j(\gamma_w)^{\mathsf T}$ is integral: $B_1=M\,j(\gamma_w)^{\mathsf T}\iota^\circ$.
If $w=\bar w_0$, $w_0\in A$: $j(\gamma_w^{-1})$ is integral; take $B_0=j(\gamma_w^{-1})\iota''\Delta''^{-1}$, $K_1=1$. By unitarity $\gamma_{\bar w_0}=\overline{\gamma_{w_0}^{-1}}^{\mathsf T}$, so
$A_{\iota\circ c}(\gamma^{-1})_\tau=j(\gamma_w)^{\mathsf T}=j\bigl(\overline{\gamma_{w_0}^{-1}}\bigr)=M^{-1}j\bigl((M/\bar\varpi)\,\overline{\varpi\gamma_{w_0}^{-1}}\bigr)$; take $B_1=j\bigl((M/\bar\varpi)\overline{\varpi\gamma_{w_0}^{-1}}\bigr)\iota^\circ$.
\emph{Count.} By \cref{p6:gf:is:schur}(i), $\mathsf S(B_0\Delta''K_1)=\mathsf S(B_0)\mathsf S(\Delta'')\mathsf S(K_1)$; $\mathsf S(B_0)$, $\mathsf S(K_1)$ are integral (ii), and by (iii) $\mathsf S(\Delta'')$ multiplies the
coordinate $\iota$ by $M^{-e(\iota)}$, $e(\iota)$ the number of entries of $\iota$ among the $3m$ divided directions; the entries of a column of a filling are distinct, so
$e(\iota)\le3m\sum_h\kappa^+_\tau(h)$. Likewise $\mathsf S(B_1\Delta^\circ)=\mathsf S(B_1)\mathsf S(\Delta^\circ)$ and $\mathsf S(\Delta^\circ)=M^{-\sum_hh\kappa^-_\tau(h)}$, with $\sum_hh\kappa^-_\tau(h)\le\rk V^\circ\sum_h\kappa^-_\tau(h)$.
Since $u$, $v$ are integral, $\Lambda$ is integral and $M\in\Z$, $M^{l_1}x^{-1}\cdot_\iota\iota(a\odot b)$ is integral, $l_1=\sum_\tau\bigl(3m\sum_h\kappa^+_\tau(h)+\rk V^\circ\sum_h\kappa^-_\tau(h)\bigr)$
(\cref{p6:gf:con:def:glued}).
\end{proof}

\emph{Representatives.} The sum \eqref{p6:gf:is:eq:glue} is taken over the fixed representatives $g_c$ (those of the tables, \cref{p6:sl:lem:frame}) and fixed sets $\mathcal C''_i$, as in
the formal proof, which fixes them. Nothing below uses its independence of these choices. (With the convention for tables of \cref{p6:gf:con:def:tables}, the dependence on $g_c$ disappears:
by \cref{p6:gf:con:lem:cartan}(iv) the vector $\varphi''\odot\zeta_i(g_c)$ transforms under $g_c\mapsto\delta g_c$, $\delta\in U(V^\circ)(E^+)$, by $\rho_\mu(\mathrm{diag}(1,\delta))$, as the point
form requires; this is not used.)

\paragraph{(G1): the first factors.} (G1) (\cref{p6:gf:ol:def:first}\textup{(F5)}; shared with \cref{p6:sl:prop:oneline}, Part~VI) has two parts:
for $\ell\nmid\Nm Q(\vartheta)$, every $\iota$ above $\ell$, every choice $i$ and every $h\in U(V'')(\bbA_f)$, the vector $h^{-1}\cdot_\iota\iota(\varphi''_{\vartheta,i}(h))$ is integral
(\cref{p6:gf:fk:gauge}); and at $\vartheta=1$, $\|\sigma\varphi''_{1,i}(h)\|^2\le e^{A_\Dat}$ for all $\sigma\in\Aut\C$, $i$, $h$ (property (G1s), proved in \cref{p6:gf:fks:rem:H} and the proof after it). Both are for the constant $c''$
fixed in \cref{p6:gf:fk:def:c}. (G2) is proved above, (G3) below.
\providecommand{\Sdat}{\mathsf{St}}
\providecommand{\Vac}{\mathbf{1}^{\circ}}

\paragraph{Integral definite kernels.} Throughout, $d_K$ denotes the prime with $K=\Q(\sqrt{-d_K})$ (written $d$ in Part~IV), $\omega_0$ the jet scale and
$c_{\mathrm{vac}}$ the vacuum constant of Part~IV (\xlab{IV:def:standard}(v), \xlab{IV:lem:Cvac}). A finite point $g$ of $U(I_n)$ is \emph{integral above $\ell$} if $g_w$ and
$g_w^{-1}$ have integral entries for every place $w\mid\ell$. Every finite point is a rational point times a point integral above $\ell$ (Step~1 of the proof of Part~IV,
\xlab{IV:lem:A44model}; used in the same way in \cref{p6:gf:lem:np} and \cref{p6:sl:lem:frame}).

\begin{lemma}[\NumberTag{AUT}\enspace indicator data modulo a square]\label{p6:gf:fk:ind}
Let $A$ be as in \cref{p6:gf:lem:Amodel}, $e_w\in\{1,2\}$ for $w\in A$, $\mathfrak m=\prod_{w\in A}w^{e_w}$, $n\ge1$, and $\Psi\colon(\cO_E/\mathfrak m)^n\to\C$ a function whose
values are algebraic integers. Let $p$ be a prime, $\iota\mid p$, and $\delta\in\Z_{>0}$ with $\delta\in w^{e_w}$ for every $w\in A$ above $p$; put
$q_p=\prod_{w\in A,\,w\mid p}q_w^{e_w}$. Then $q_p^{\,n}c_{\mathrm{vac}}^{\,n}\phi_\Psi\in\Sdat_p(I_n,\delta)$, with $\phi_\Psi=\Psi_A\otimes\phi^{0,A}_f$ as in \cref{p6:gf:lem:indicator}.
\end{lemma}
\begin{proof}
This is the proof of \cref{p6:gf:lem:indicator} with $\varpi_w^{-1}$ replaced by $\varpi_w^{-e_w}$. By linearity in $\Psi$ (the values are in $\cO_\iota$, and $\Sdat_p$ is an
$\cO_\iota$-module) we may take $\Psi$ the indicator of the class of $x\in\cO_A^n$. With $Y=\prod_{w\in A}(\varpi_w^{-e_w}\cO_w)^n$ and $q=\prod_{w\in A}q_w^{e_w}=\#(Y/\cO_A^n)$, the
finite Fourier expansion $\mathbf 1_{x+\mathfrak m\cO_A^n}(T)=q^{-n}\sum_{y\in Y/\cO_A^n}\psi_0(\langle y,T-x\rangle)\mathbf 1_{\cO_A^n}(T-x)$ holds by the argument given there (a character
$y\mapsto\psi_0(\langle y,u\rangle)$ of $Y/\cO_A^n$, $u\in\cO_A^n$, is trivial iff $\varpi_w^{-e_w}u_{w,a}$ lies in the dual $\cO_w$ of $\cO_w$ for all $w,a$, i.e.\ iff
$u\in\mathfrak m\cO_A^n$). By (M3$_A$) and Part~III, \xlab{p3:lem:heisenberg}(H1), $c_{\mathrm{vac}}^n\phi_\Psi=q^{-n}\sum_y\epsilon'_y\mathsf H(z(y)+z')\Vac$ with roots of unity $\epsilon'_y$,
$z'$ integral, and $z(y)$ supported on $\bar A$ with component at $\bar w$ in $\bar w^{-e_w}\cO_{\bar w}^n$. If $\bar w\mid p$ then $w\mid p$, $\delta\in w^{e_w}$, and $\delta=\bar\delta\in\bar w^{e_w}$,
so $\delta(z(y)+z')$ is integral above $p$. Finally $q^{-n}=q_p^{-n}\cdot(\text{a unit at }\iota)$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace integral definite kernels]\label{p6:gf:fk:IK}
Let $L,N\ge1$, $S=I_L$, $T=I_N$, let $a,b$ be automorphic characters of $U(1)$ with weights and tame parts (Part~III, \xlab{p3:def:u1char}), $\mathfrak m$ a modulus with
$\varpi^2\mid\mathfrak m$ whose places $A$ are as in \cref{p6:gf:lem:Amodel} with exponents $\le2$, $\Psi$ a function on $M_{N\times L}(\cO_E/\mathfrak m)$ with algebraic integer values,
and $Q$ a polynomial in the Fock variables of $(S,T)$, homogeneous of degree $d$. Put
\[
\kappa_{L,N,d}=M^{2fNL}\,c_{\mathrm{vac}}^{\,NL}\,(M^2d_K\,\omega_0)^{d}\neq0 .
\]
Let $\ell$ be a prime such that every place of $A$ above $\ell$ is a chosen place, $\iota$ a place over $\ell$, and assume that the coefficients of $Q$ lie in
$\cO_\iota=\{z:\iota(z)\in\cO_{\C_\ell}\}$. Then for all $g\in U(S)(\bbA_f)$, $h\in U(T)(\bbA_f)$ integral above $\ell$,
\[
\iota\bigl(\kappa_{L,N,d}\,\theta^{S,T}_{a,b}[\Psi,Q]((1,g),(1,h))\bigr)\in\cO_{\C_\ell}.
\]
\end{lemma}
\begin{proof}
\emph{The datum.} Identify $\Hom(S,T)$ with $I_{NL}$ as in Part~IV, \xlab{IV:def:standard}(iv) (pairs of spaces): both spaces are definite, so $\Hom(S,T)$ with the form $\tr(X^{\mathsf H}Y)$ is $I_{NL}$, its Fock variables are the matrix entries (all of sign $+1$), and the model (M1$_A$), (M3$_A$) for $I_{NL}$ is the one in which $\mathrm{mod}_{\mathfrak m}(\Psi,\cdot)$ is written (\cref{p6:ex:ss:setting}). The finite datum of $\mathrm{mod}_{\mathfrak m}(\Psi,v_Q)$ is $\phi_\Psi$ of
\cref{p6:gf:fk:ind} (with $n=NL$; \cref{p6:ex:ss:setting}). Take $\delta=M^2$: the places of $A$ above $\ell$ are chosen places $w$, which contain $M=\pi_M\bar\pi_M$
(\cref{p6:gf:lem:np}, Step~1), so $\delta\in w^{e_w}$. If $\ell\nmid M$ there is no such place and $q_\ell=1$; if $\ell\mid M$, the chosen places above $\ell$ are $f$ places with
$q_w=\ell$ (Part~III, \xlab{p3:lem:chosen}), so $q_\ell^{NL}$ divides $\ell^{2fNL}$, which divides $M^{2fNL}$. Hence $F_0:=M^{2fNL}c_{\mathrm{vac}}^{NL}\phi_\Psi\in\Sdat_\ell(I_{NL},M^2)$ by
\cref{p6:gf:fk:ind}. \emph{The points.} By Part~IV, \xlab{IV:prop:A14}(b) (pairs of spaces, both points integral above $\ell$), $F=\omega_f(g,h)F_0\in\Sdat_\ell(I_{NL},M^2)$.
\emph{The kernel.} By the factorisation (I1) of the proof of Part~III, \xlab{p3:lem:definitelift} at the archimedean point $(1,1)$,
$\theta^{S,T}_{a,b}[\Psi,Q]((1,g),(1,h))=a(\det h)\,b(\det g)^{-1}\,\theta_{\mathrm W}(v_Q\otimes\omega_f(g,h)\phi_\Psi)$, and the character values are units at $\iota$ by
\cref{p6:gf:lem:charunit} ($\det g,\det h$ are units at the places above $\ell$). By Part~IV, \xlab{IV:def:standard}(ii), $Q(\partial)J_{c\omega_0}(F)(0)=(c\omega_0)^d\theta_{\mathrm W}(v_Q\otimes F)$
for homogeneous $Q$ of degree $d$, and by \xlab{IV:prop:A14}(c) with $c=M^2d_K=\bar\delta d_K$ this number is $\iota$-integral. So
$(M^2d_K\omega_0)^d\theta_{\mathrm W}(v_Q\otimes F)=\kappa_{L,N,d}\,\theta_{\mathrm W}(v_Q\otimes\omega_f(g,h)\phi_\Psi)$ is $\iota$-integral, and the claim follows.
\end{proof}
\noindent\emph{Inherited.} Through \cref{p6:gf:fk:ind}: (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel} (proved there from Part~III); through
\xlab{IV:prop:A14}: Part~III's (T5) (Fourier inversion, \xlab{p3:lem:weiltoolkit}(T5), proved); through (I1), (I2) of the proof of Part~III, \xlab{p3:lem:definitelift}: Part~III's base items (B2), (B4).

\paragraph{The three kernels of the first factor.} Fix $\vartheta$ and a choice $i=(\Lambda,h^\flat,\rho)$; $\mathfrak m=\mathfrak m_\vartheta$ (whose places are split and pairwise
non-conjugate, proof of \cref{p6:gf:ol:lem:neg}). Write, for $h''\in U(I_m)(\bbA_f)$, $h'\in U(I_{3m})(\bbA_f)$, $h\in U(V'')(\bbA_f)$ and a matrix $Y\in GL_{6m+1}(E)$,
\[
K_0(h'',h')=\theta^{I_m,I_{3m}}_{\chi'_\vartheta,1}[\mathrm{vac},1]((1,h''),(1,h')),\qquad K_1(h)=\theta^{I_j,V''}_{1,b_1}[\Psi_1,1](1,(1,h)),
\]
\[
K^Y_2(x,h)=\Bigl(\theta^{W^{\rm add},V''}_{\nu''_\vartheta,\nu''_\vartheta}[\Psi^{\rm add}_\Lambda,\zeta^Y_{i,l}]\bigl((1,x),(1,h)\bigr)\Bigr)_l\in W_{\mu^+}\quad(x\in U(W^{\rm add})(\bbA_f)),
\]
with $b_1=(\nu''_\vartheta)^{-1}\upsilon^{N''}$, $\Psi_1$ the indicator of $\nu_{\mathfrak m}^{-1}\mathrm{incl}_{I_j^-}$, and $\zeta^Y_i$ the vector of \cref{p6:gf:ol:lem:exp} built with $Y$ in
place of $Y_{h^\flat}$ in the rows $\eta$ of (D6) (the lemma and its proof hold for every $Y\in GL_{6m+1}(E)$: only the entries of $Y$ enter, as coefficients).
By \cref{p6:gf:ol:lem:laws}(e) with $S=I_j$, $T=V''$, $a=1$, $b=b_1$ ($a^{-1}\upsilon^j=\upsilon^j$, $b_1^{-1}\upsilon^{N''}=\nu''_\vartheta$, $\Psi_1^\flat=\mathbf 1_{\mathrm{incl}}$), the first
factor of (F4) is $\theta^{I_j^-,V''}_{\upsilon^j,\nu''_\vartheta}[\mathbf 1_{\mathrm{incl}},1](1,(1,h))=\bar n\,\overline{K_1(h)}$ with $n=n_{I_j,V''}$, $|n|=1$, independent of $\vartheta$. Hence
\begin{equation}\label{p6:gf:fk:eq:ups}
\Upsilon_{\vartheta,i}(h)=\bar n\,\overline{K_1(h)}\sum^{\mathrm{cl}}_{h'\in U(I_{3m})}\ \sum^{\mathrm{cl}}_{h''\in U(I_m)}K_0(h'',h')\,K^{Y}_2((1,h^\flat,h'),h),\qquad Y=Y_{h^\flat}.
\end{equation}
\emph{Degrees.} Each factor of $\Delta_i$ is a determinant of degree $N''$ in the Fock variables $x_\tau=(X^+_\tau\,|\,z_\tau)$, and each letter $\ell(e_l)$ is homogeneous of degree
$|\mu^+_\tau|=\sum_hh\kappa^+_\tau(h)$ in $X^+_\tau$; as the $\ell(e_l)$ are linearly independent, $\Delta_i=\ell(\zeta_i)$ forces every $\zeta^Y_{i,l}$ to be homogeneous of degree
$d_2=\sum_\tau(N''\#\iota_\tau-|\mu^+_\tau|)$ in $z$, independent of $i$, $Y$ and $\vartheta$.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace rational moves of the third kernel]\label{p6:gf:fk:eq}
Let $\gamma'\in U(V'')(E^+)$, $\gamma_1\in U(W^\flat)(E^+)$, $\gamma_2\in U(I_{3m})(E^+)$, $\Gamma=(1,\gamma_1,\gamma_2)\in U(W^{\rm add})(E^+)$ and $Y'=Y\gamma_1^{\mathsf T}$. Then for all finite points $x$ of $U(W^{\rm add})$ and $h$ of $U(V'')$,
\[
K^{Y'}_2(\Gamma x,\gamma'h)=\Bigl(\textstyle\bigotimes_\tau\mathsf S(\tau(\gamma'))\Bigr)K^Y_2(x,h),\qquad\text{hence}\qquad \overline{K^{Y'}_2(\Gamma x,\gamma'h)}=\rho_{\mu^+}(\gamma')\,\overline{K^Y_2(x,h)} .
\]
\end{lemma}
\begin{proof}
\emph{Kernel.} By (I3), (I1), (I2) of the proof of Part~III, \xlab{p3:lem:definitelift} (rationality of $\theta$, factorisation, and the Fock action of the compact pair, $x\in U(W^{\rm add})$ acting on the columns and
$y\in U(V'')$ on the rows of $z$), for a polynomial $Q$ and finite points $g,h$,
\[
\theta[\Psi,Q]((1,\Gamma g),(1,\gamma'h))=\prod_\tau\tau(\det\gamma')^{-e_\tau}\tau(\det\Gamma)^{e_\tau}\ \theta\bigl[\Psi,Q\bigl((\tau(\gamma')^{-\mathsf T}z_\tau\tau(\Gamma)^{\mathsf T})_\tau\bigr)\bigr]((1,g),(1,h)),
\]
($\theta=\theta^{W^{\rm add},V''}_{\nu'',\nu''}$, $e_\tau$ the weight of $\nu''_\vartheta$): $\theta(\Wrep((1,\Gamma g),(1,\gamma'h))\phi)=\theta(\Wrep((\Gamma_\infty^{-1},g),(\gamma'^{-1}_\infty,h))\phi)$, and
$\overline{u^{-1}}=u^{\mathsf T}$ for unitary $u$. Here $e_\tau=-\#\iota_\tau$: by \cref{p6:gf:ol:lem:chars}(c) $\chi'_\vartheta\kappa^\flat$ has weight $m-\#\iota_\tau$, $\chi'_\vartheta$ has
weight $0$ and $\kappa^\flat=\nu''_\vartheta\upsilon^m/\chi'_\vartheta$ ((D2)).
\emph{Polynomial.} Fix $\tau$ and put $A=\tau(\gamma')^{-\mathsf T}$, $B=\mathrm{diag}(1_{r_+},\tau(\Gamma)^{\mathsf T})$ on the positive basis of $W$. For a factor of $\Delta_i$,
$\bigl(\begin{smallmatrix}\eta'\\ AxB\end{smallmatrix}\bigr)=\mathrm{diag}(1,A)\bigl(\begin{smallmatrix}\eta'B^{-1}\\ x\end{smallmatrix}\bigr)B$, and $\eta'B^{-1}=\eta$ when $\eta'$ is built from $Y'$: the
rows of $\eta$ are unit rows at the columns of $W_j$ and $I_{3m-j}$, where $B$ is the identity, and $\tau(Y)_{\rho}$ at those of $W^\flat$, where $\tau(Y)\tau(\gamma_1)^{\mathsf T}=\tau(Y')$; they vanish
at $I_{3m}$. Hence $\Delta^{Y'}_i(AxB)=\prod_\tau(\tau(\det\gamma')^{-1}\tau(\det\Gamma))^{\#\iota_\tau}\Delta^Y_i(x)$. On the letters, Cauchy--Binet gives
$\sum_ib_i(y)b_i(AX)=\sum_ib_i(A^{\mathsf T}y)b_i(X)$ (sums over all fillings; each side is $\prod_h\det((y^{\mathsf T}AX)_{[h],[h]})^{\kappa(h)}$), i.e.\ $K_{AX}=K_X\circ L_{A^{\mathsf T}}$, so
$\ell(\xi)(AX)=\ell(\mathsf S(A^{\mathsf T})\xi)(X)$ (\cref{p6:gf:is:schur}). Writing $\Delta_i=\sum_l\ell(e_l)(X)\zeta_{i,l}(z)$ on both sides and using that $\ell$ is injective (proof of
\cref{p6:gf:ol:lem:exp}, uniqueness) and \cref{p6:gf:is:schur}(i):
$\zeta^{Y'}_i\bigl((\tau(\gamma')^{-\mathsf T}z_\tau\tau(\Gamma)^{\mathsf T})_\tau\bigr)=\prod_\tau(\tau(\det\gamma')^{-1}\tau(\det\Gamma))^{\#\iota_\tau}\bigotimes_\tau\mathsf S(\tau(\gamma'))\,\zeta^Y_i(z)$.
\emph{Together.} The two determinant factors multiply to $1$ ($e_\tau=-\#\iota_\tau$), and the kernel is linear in the polynomial. The last sentence: the determinant exponent of
$\mu^+$ is $0$, so $\rho_{\mu^+}(\gamma')=\bigotimes_\tau\mathsf S(\overline{\tau(\gamma')})$ (Part~III, \xlab{p3:gf:eq:rhoinv}), and $\overline{\mathsf S(D)v}=\mathsf S(\bar D)\bar v$ ($\mathsf S$ has integer
coefficients).
\end{proof}

\begin{definition}[the constant $c''$]\label{p6:gf:fk:def:c}
Let $N_0=\prod_{w\text{ chosen}}\#GL_{3m}(\mathbb F_w)$, $H=\mathsf h^\vee=\prod_\tau h_{\kappa^\vee_\tau}$, the hook number of the complementary column numbers $\kappa^\vee_\tau(h)=\kappa^+_\tau(N''-h)$ (\cref{p6:gf:fks:hook} below; a positive integer depending only on $\mu^+$ and $N''$), $c_0=\kappa_{m,3m,0}$, $c_1=\kappa_{j,N'',0}$, $c_2=\kappa_{\rk W^{\rm add},N'',d_2}$ (\cref{p6:gf:fk:IK})
and $n$ as in \eqref{p6:gf:fk:eq:ups}. Put
\[
c''=n\,N_0^2\,H\,c_0\,\bar c_1\,c_2\neq0 .
\]
It depends on $j$ and the data only, not on $\vartheta$ or $i$. This is the constant of \cref{p6:gf:ol:def:first}(F5); with it,
by \eqref{p6:gf:fk:eq:ups},
\begin{equation}\label{p6:gf:fk:eq:phi}
\varphi''_{\vartheta,i}(h)=\overline{c''\Upsilon_{\vartheta,i}(h)}=\sum_{\mathfrak c,\mathfrak c'}\frac{N_0^2}{\#\Gamma_{\mathfrak c}\#\Gamma_{\mathfrak c'}}\ \overline{c_0K_0(h''_{\mathfrak c'},h'_{\mathfrak c})}\ \,c_1K_1(h)\ \,\overline{c_2H\,K^{Y}_2((1,h^\flat,h'_{\mathfrak c}),h)},
\end{equation}
the sum over the classes $\mathfrak c$ of $U(I_{3m})$ and $\mathfrak c'$ of $U(I_m)$ at the maximal level with their representatives and stabilisers (\cref{p6:ex:ss:classsum}).
\end{definition}
\noindent The numbers $N_0^2/(\#\Gamma_{\mathfrak c}\#\Gamma_{\mathfrak c'})$ are integers: $\#\Gamma_{\mathfrak c}$ divides $\prod_w\#GL_{3m}(\mathbb F_w)$ and $\#\Gamma_{\mathfrak c'}$ divides $\prod_w\#GL_m(\mathbb F_w)$, a divisor of $N_0$
(Part~III, \xlab{p3:lem:integral}(c); $3m\le2n_m$). We use of the fixed matrix $Y=Y_{h^\flat}$ of (D6) the property
\textup{(Y1)} $(h^\flat)^{-1}Y^{\mathsf T}$ has entries in $\widehat\cO_E$ (the rows of $Y$ lie in the lattice of the class $h^\flat$); this is (Y1) of \cref{p6:gf:fks:Y}, which (D6) records.

\begin{lemma}[\NumberTag{ALG}\enspace (G1), gauge part]\label{p6:gf:fk:gauge}
Let $\ell\nmid\Nm Q(\vartheta)$, $\iota$ a place over $\ell$, $i$ a choice and $h\in U(V'')(\bbA_f)$. Then $h^{-1}\cdot_\iota\iota(\varphi''_{\vartheta,i}(h))$ has integral coordinates.
\end{lemma}
\begin{proof}
Choose rational $\gamma'$ with $\gamma'h$ integral above $\ell$, and for each term of \eqref{p6:gf:fk:eq:phi} rational $\gamma_0\in U(I_m)(E^+)$, $\gamma_2\in U(I_{3m})(E^+)$, and (once for $i$)
$\gamma_1\in U(W^\flat)(E^+)$ with $\gamma_0h''_{\mathfrak c'}$, $\gamma_2h'_{\mathfrak c}$, $\gamma_1h^\flat$ integral above $\ell$. The places of $\mathfrak m_\vartheta$ above $\ell$ are chosen places, as $\ell\nmid\Nm Q(\vartheta)$.
Let $\bar\iota=\iota\circ c$, also a place over $\ell$.
\emph{First factor.} The kernel formula in the proof of \cref{p6:gf:fk:eq} with $Q=1$ gives $K_0(\gamma_0h'',\gamma_2h')=K_0(h'',h')$, since both characters have weight $0$ ((D2)); and
$K_1(\gamma'h)=K_1(h)$, since $a=1$ and the point of $U(I_j)$ is not moved. By \cref{p6:gf:fk:IK} ($\Psi=1$ resp.\ $\Psi_1$, $Q=1$), $\bar\iota(c_0K_0(h'',h'))=\iota(\overline{c_0K_0(h'',h')})$ and
$\iota(c_1K_1(h))$ are integral.
\emph{Third factor.} With $Y'=Y\gamma_1^{\mathsf T}$, $x=(1,h^\flat,h')$ and $\Gamma=(1,\gamma_1,\gamma_2)$, \cref{p6:gf:fk:eq} gives $\overline{K^Y_2(x,h)}=\rho_{\mu^+}(\gamma')^{-1}\,\overline{K^{Y'}_2(\Gamma x,\gamma'h)}$,
at the points $\Gamma x=(1,\gamma_1h^\flat,\gamma_2h')$ and $\gamma'h$, integral above $\ell$. As $\gamma'$ is rational, $\iota(\rho_{\mu^+}(\gamma')^{-1}\xi)=\gamma'^{-1}\cdot_\iota\iota(\xi)$ (Part~III, after \xlab{p3:def:integral}), so
\[
h^{-1}\cdot_\iota\iota\bigl(\overline{c_2HK^Y_2(x,h)}\bigr)=(\gamma'h)^{-1}\cdot_\iota\bar\iota\bigl(c_2HK^{Y'}_2(\Gamma x,\gamma'h)\bigr).
\]
The entries of $Y'^{\mathsf T}=(\gamma_1h^\flat)\bigl((h^\flat)^{-1}Y^{\mathsf T}\bigr)$ are integral at every place above $\ell$ by (Y1), hence so are those of $\overline{Y'}$, and every embedding of $E$ into
$\C_\ell$ maps them into $\cO_{\C_\ell}$. By \cref{p6:gf:fks:hook} (for $Y'$) and the paragraph ``Degrees'' the coordinates of $H\zeta^{Y'}_i$ are polynomials homogeneous of degree $d_2$ with coefficients in $\Z[\tau(Y'_{ab})]$,
and $\bar\iota\circ\tau=\iota\circ\tau\circ\bar{\ }$ is such an embedding; so these coefficients lie in $\cO_{\bar\iota}$, and \cref{p6:gf:fk:IK} at $\bar\iota$ (datum $\Psi^{\rm add}_\Lambda$, whose
values are sums of roots of unity) shows that $\bar\iota(c_2HK^{Y'}_2(\Gamma x,\gamma'h))$ is integral. Finally $(\gamma'h)^{-1}$ acts through $A_\iota((\gamma'h)^{-1})$, which is integral since $\gamma'h$ is integral
above $\ell$, and $\mathsf S$ of an integral matrix is integral (\cref{p6:gf:is:schur}(ii)).
\emph{Sum.} By \eqref{p6:gf:fk:eq:phi}, $h^{-1}\cdot_\iota\iota(\varphi''_{\vartheta,i}(h))$ is a sum of integers times products of the two integral scalars and the integral vector just found.
\end{proof}
\noindent\emph{Dependencies.} \cref{p6:gf:fk:IK} (with its inherited items), \cref{p6:gf:ol:lem:laws}(e) (which uses the proof of Part~III, \xlab{p3:lem:doubling}(a) and \cref{p6:gf:ol:lem:neg}),
\cref{p6:gf:ol:lem:exp}, \cref{p6:gf:ol:lem:chars}(c), the proof of Part~III, \xlab{p3:lem:definitelift} (I1)--(I3) (through (I3), i.e.\ Part~III's (W2): the global splitting \xlab{p3:gf:lem:globalsplit}, proved in Part~III), and the property (Y1) of the fixed matrices $Y_{h^\flat}$.
\emph{Differences from the formal proof.} The formal proof normalises each kernel by a constant with the factor $M^{4fNL}$ in place of $M^{2fNL}$; $M^{2fNL}$ suffices by the count in the proof of
\cref{p6:gf:fk:IK}. The formal proof's common multiple of the stabiliser orders is replaced by $N_0$.
The formal proof proves the integrality of the normalised
kernel through its own standard-data theory; here it is Part~IV's \xlab{IV:prop:A14} through \cref{p6:gf:fk:ind}, as in \cref{p6:gf:lem:np}.

\paragraph{The size of the untwisted first factors.} We prove (G1s). Two inputs are used: the matrices $Y_{h^\flat}$ of (D6) are short bases
(the property (Y2) recorded in (D6)), and the denominator $H$ of $\zeta_i$ in \cref{p6:gf:fk:def:c} is the hook number of
\cref{p6:gf:fks:hook} (see \cref{p6:gf:fks:rem:H}). Throughout, $q_\iota=\sum_{\tau\in\Phi}\#\iota_\tau$ is the total number of columns of $\mu^+$ ((D5)) and
$d_2=\sum_\tau\sum_h(N''-h)\kappa^+_\tau(h)$ is the degree of the $\zeta_i$ (paragraph ``Degrees'' above).

\begin{lemma}[\NumberTag{LIN}\enspace the matrices $Y_{h^\flat}$]\label{p6:gf:fks:Y}
For every finite point $h^\flat$ of $U(W^\flat)$ there is $Y\in GL_{6m+1}(E)$ such that \textup{(Y1)} $(h^\flat)^{-1}Y^{\mathsf T}$ has entries in $\widehat\cO_E$ \textup{(}the rows of $Y$
lie in the lattice $h^\flat\widehat\cO^{6m+1}\cap E^{6m+1}$\textup{)}, and \textup{(Y2)} $|\rho(Y_{ab})|\le M^4$ for every embedding $\rho\colon E\to\C$ and all $a,b$. For every class
representative $h^\flat$ of (D6) we take $Y_{h^\flat}$ with \textup{(Y1)}, \textup{(Y2)}.
\end{lemma}
\begin{proof}
$W^\flat=I_{6m+1}$ and $6m+1\le2n_m$ (Part~II, \xlab{lem:data-basic}(g): $n_m=k+m(t+1)$). By Part~III, \xlab{p3:lem:shortbasis} with $g=h^\flat$ there is $Y'\in GL_{6m+1}(E)$ whose
columns lie in $h^\flat\widehat\cO^{6m+1}\cap E^{6m+1}$, with $(h^\flat)^{-1}Y'$ integral and all entries of absolute value at most $C_E=6N_E(f(6m+1))^2$, $N_E=q_1d_K$, at every
archimedean place. Every embedding $\rho$ of $E$ is $\tau$ or $\bar\tau$ for some $\tau\in\Phi$, and $|\bar\tau(y)|=|\tau(y)|$; so $|\rho(Y'_{ab})|\le C_E$. Put $Y=Y'^{\mathsf T}$.
By Part~II, \xlab{lem:data-basic}(i), (R1) and (L1), $q_1d\le x^{13}$, $f\le x^{12}$, $m\le2\sqrt x$, so $C_E\le6x^{13}(15x^{12.5})^2\le x^{40}\le b\le M^4$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace a denominator for $\zeta_i$]\label{p6:gf:fks:hook}
Let $\kappa^\vee_\tau(h)=\kappa^+_\tau(N''-h)$ $(1\le h<N'')$ be the column numbers complementary to those of $\mu^+$ in rank $N''$, and let $\mathsf h^\vee=\prod_\tau h_{\kappa^\vee_\tau}$ be the product of their hook
numbers \textup{(}\cref{p6:gf:dual:fischer}\textup{)}. Then $1\le\mathsf h^\vee\le(d_2!)^3$, and for every choice $i$ and every $Y\in GL_{6m+1}(E)$ the coordinates of $\mathsf h^\vee\zeta^Y_i$ are
polynomials with coefficients in $\Z[\tau(Y_{ab})]$.
\end{lemma}
\begin{proof}
Fix $\tau$, write $\kappa=\kappa^+_\tau$, $G=G_\kappa$, and let $G'$, $H'$, $h'=h_{\kappa^\vee_\tau}$ be the Gram matrix, the Fischer matrix and the hook number of $\kappa^\vee=\kappa^\vee_\tau$, all for
rows $N''$. The heights of $\kappa$ lie in $[k-1,r_+]$ (\cref{p6:gf:ol:lem:exp}(1), \cref{p6:gf:con:lem:muplus}), so $1\le h<N''$ for all heights of $\kappa$ and $\kappa^\vee$. The star map of
\cref{p6:gf:dual:star} (its statement and proof use only that the heights lie in $[1,n-1]$, here $n=N''$, as in its use for $n=r+t$ in
\cref{p6:gf:con:def:cartan}) gives an integral matrix $\mathsf M$ with $\det\mathsf M=\pm1$ and $\mathsf M^{\mathsf T}G\mathsf M=G'$ (parts (b), (d)); by
\cref{p6:gf:dual:fischer}, $G'H'=h'\cdot1$ with $H'$ integral. Hence $G^{-1}=\mathsf MG'^{-1}\mathsf M^{\mathsf T}=h'^{-1}\mathsf MH'\mathsf M^{\mathsf T}$, and $h'G^{-1}$ is integral. Over all $\tau$,
$G_{\mu^+}=\bigotimes_\tau G_{\kappa^+_\tau}$, so $\mathsf h^\vee G_{\mu^+}^{-1}=\bigotimes_\tau h_{\kappa^\vee_\tau}G_{\kappa^+_\tau}^{-1}$ is integral. In the proof of \cref{p6:gf:ol:lem:exp}, $\zeta_i=G_{\mu^+}^{-1}Q$ with $Q$
having coefficients in $\Z[\tau(Y_{ab})]$ (that proof holds for every $Y$); so $\mathsf h^\vee\zeta_i$ has such coefficients. Size: by \cref{p6:gf:dual:fischer}, $1\le h_{\kappa^\vee_\tau}\le(d_\tau!)^3$
with $d_\tau=\sum_h h\kappa^\vee_\tau(h)=\sum_h(N''-h)\kappa^+_\tau(h)$, and $\prod_\tau d_\tau!\le(\sum_\tau d_\tau)!=d_2!$.
\end{proof}

\begin{remark}[the constant $c''$]\label{p6:gf:fks:rem:H}
The proof of \cref{p6:gf:fk:gauge} uses of $H$ only that $H\zeta^{Y'}_i$ has
coefficients in $\Z[\tau(Y'_{ab})]$ and is homogeneous of degree $d_2$; this holds for $\mathsf h^\vee$ by \cref{p6:gf:fks:hook}. (The adjugate denominator $\det G_{\mu^+}$ of \cref{p6:gf:ol:lem:exp} would also clear denominators, but no bound of size $e^{A_\Dat}$ is available for it (it is a determinant of the
size of the Weyl module of $\mu^+$), and the hook number $h_{\mu^+}$ itself is too large; the complementary diagram has at most $(10m+1)q_\iota$ boxes. The formal proof uses the same hook number.)
\end{remark}

\emph{Letter polynomials of products.} For a family $\kappa=(\kappa_\tau)$ of column numbers with rows $B$ (\cref{p6:gf:con:def:fockpoly}, paragraph ``Letter polynomials'') a filling is a family
$i=(i_\tau)$ of fillings, $b_i(X)=\prod_\tau b_{i_\tau}(X_\tau)$, and $\xi(b_i)$ is read in $\bigotimes_\tau W^B_{\kappa_\tau}$. Then $\ell(\xi)(X)=\sum_i\xi(b_i)b_i(X)$, and, since
$\bigotimes_\tau G_\tau=\sum_i(\bigotimes_\tau c_{i_\tau})(\bigotimes_\tau c_{i_\tau})^{\mathsf T}$, \eqref{p6:gf:con:eq:norm} holds for families: $\|\xi\|^2=\sum_i|\xi(b_i)|^2$. The map $\ell$ is a bijection of the
Weyl module onto the span $D_\kappa$ of the $b_i(X)$ ($\ell(\xi)=\sum_\iota(G\xi)_\iota b_\iota$, $G$ invertible, $(b_\iota)$ a basis).

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace norms of products]\label{p6:gf:fks:mult}
Let $\kappa,\kappa'$ be families of column numbers with rows $B$ and $\kappa+\kappa'$ their sum \textup{(}column numbers added\textup{)}. If $\xi\in W_\kappa$, $\eta\in W_{\kappa'}$, $\zeta\in W_{\kappa+\kappa'}$ and
$\ell(\zeta)=\ell(\xi)\ell(\eta)$, then $\|\zeta\|\le\|\xi\|\,\|\eta\|$.
\end{lemma}
\begin{proof}
Fix once, for each $\tau$ and each height, which columns of $\kappa+\kappa'$ are those of $\kappa$; this gives a bijection $i\mapsto(i_1,i_2)$ of the fillings of $\kappa+\kappa'$ onto pairs of fillings of
$\kappa$ and $\kappa'$ with $b_i=b_{i_1}b_{i_2}$. Put $a_i=\zeta(b_i)-\xi(b_{i_1})\eta(b_{i_2})$. By hypothesis $\sum_i\zeta(b_i)b_i=\ell(\zeta)=\ell(\xi)\ell(\eta)=\sum_i\xi(b_{i_1})\eta(b_{i_2})b_i$, so
$\sum_ia_ib_i=0$; writing $b_i=\sum_\iota c_{i\iota}b_\iota$ and using that the $b_\iota$ are linearly independent, $\sum_ia_ic_i=0$. As $\zeta(b_i)=c_i^{\mathsf T}\zeta$,
$\sum_i\overline{\zeta(b_i)}\,a_i=\bar\zeta^{\mathsf T}\sum_ic_ia_i=0$. Hence, by \eqref{p6:gf:con:eq:norm} and Cauchy--Schwarz,
\[
\|\zeta\|^2=\sum_i\overline{\zeta(b_i)}\,\xi(b_{i_1})\eta(b_{i_2})\le\|\zeta\|\Bigl(\sum_{i_1,i_2}|\xi(b_{i_1})|^2|\eta(b_{i_2})|^2\Bigr)^{1/2}=\|\zeta\|\,\|\xi\|\,\|\eta\| .\qedhere
\]
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace one column]\label{p6:gf:fks:col}
Let $A$ be a square complex matrix whose columns are split as $C_X\sqcup C_Z$, $\#C_X=h$, with entries $X_{s,c}$ \textup{(}independent variables\textup{)} in the rows $s\in R_X$ of the columns
$c\in C_X$, $0$ in the other rows of these columns, and constants $Z_{s,c}$ in the columns $C_Z$. Then $\det A=\sum_S\det X_{S,C_X}\,p_S$, the sum over the $h$-subsets $S\subset R_X$, with
$|p_S|=|\det Z_{S',C_Z}|$, $S'$ the complement of $S$ in the set of all rows, and $\sum_S|p_S|^2\le\prod_{c\in C_Z}\sum_s|Z_{s,c}|^2$. There is a unique $w$ in the Weyl module of the
family with one column of height $h$ \textup{(}at the given $\tau$, rows $R_X$\textup{)} with $\ell(w)=\det A$ as a polynomial in $X$, and $\|w\|^2=\sum_S|p_S|^2$.
\end{lemma}
\begin{proof}
Laplace's expansion along the columns $C_X$ gives $\det A=\sum_T\pm\det A_{T,C_X}\det A_{T',C_Z}$ over the $h$-subsets $T$ of the rows; $\det A_{T,C_X}=0$ unless $T\subset R_X$. By Cauchy--Binet
and Hadamard's inequality for the positive semidefinite matrix $Z^{\mathsf H}Z$, $\sum_S|\det Z_{S',C_Z}|^2\le\sum_U|\det Z_{U,C_Z}|^2=\det(Z^{\mathsf H}Z)\le\prod_c(Z^{\mathsf H}Z)_{cc}$ (the
middle sum over all row sets $U$ of size $\#C_Z$). For one column of height $h$ the fillings are the $h$-subsets $S$ (in increasing order) and $b_S(X)=\det X_{S,[h]}$; these are linearly
independent (at the matrix with rows the unit vectors at the rows of $S_0$, $b_S=\delta_{SS_0}$), so there is a unique $w$ with $w(b_S)=p_S$ for all $S$; then $\ell(w)=\sum_Sp_Sb_S=\det A$ and
$\|w\|^2=\sum_S|p_S|^2$ by \eqref{p6:gf:con:eq:norm}.
\end{proof}

For $\sigma\in\Aut\C$ and a polynomial $P$ write $P^\sigma$ for $P$ with $\sigma$ applied to its coefficients; for a vector of polynomials, coordinatewise.

\begin{lemma}[\AnalysisTag{REP}\,\AnalysisTag{ANA}\enspace size of $\zeta_i$ at small points]\label{p6:gf:fks:zeta}
Let $i$ be a choice, $Y\in GL_{6m+1}(E)$, $\sigma\in\Aut\C$, and assume $|\sigma(\tau(Y_{ab}))|\le M^4$ for all $\tau,a,b$. For every value $w$ of the Fock variables $z$ of $(W^{\rm add},V'')$
with all $|w_x|\le M^4$, $\|(\zeta^Y_i)^\sigma(w)\|^2\le M^{9(12m+1)q_\iota}$.
\end{lemma}
\begin{proof}
Write $\Delta^\sigma_i(X,z)=\prod_{\tau,k}D^\sigma_{\tau k}$ for $\Delta_i$ of (D7) with $\sigma$ applied to the entries of the $\eta_{\tau k}$, i.e.\ $D^\sigma_{\tau k}=\det\binom{\sigma(\eta_{\tau k})}{x_\tau}_e$. As $\ell$ has
integer coefficients, applying $\sigma$ to the coefficients of $\Delta_i=\ell(\zeta_i)$ (\cref{p6:gf:ol:lem:exp}) and putting $z=w$ gives $\ell(\zeta^\sigma_i(w))=\Delta^\sigma_i(\cdot,w)$, a polynomial in $X=X^+$. Fix $(\tau,k)$,
$k$ of height $h$, and recall from the proof of \cref{p6:gf:ol:lem:exp} the shape of $\eta_{\tau k}$. \emph{If $h<r_+$}, the $2m$ rows of $\eta_{\tau k}$ are distinct unit rows; expanding along them,
$D^\sigma_{\tau k}=\pm\det x_\tau[C_k]$, an $N''\times N''$ matrix with the variable columns $X_{\cdot,[h]}$ and the columns $C'_k$ of $W^{\rm add}$, $\#C'_k\le\rk W^{\rm add}\le12m+1$. \emph{If $h=r_+$}, the rows of
$\eta_{\tau k}$ vanish in the $r_+$ columns of $W_j$, which carry the variables $X$ in the rows of $V''$, and the other $\rk W^{\rm add}$ columns carry the constants $\sigma\tau(Y_{ab})$, $0$ and the values
$w$. In both cases \cref{p6:gf:fks:col} applies with $C_Z\subset W^{\rm add}$; every entry of $Z$ has absolute value $\le M^4$ (the unit entries $1$, the $\sigma\tau(Y_{ab})$ by hypothesis, the $w_x$) and a
column has at most $2m+N''\le M$ entries, so it gives $w_{\tau k}$ with $\ell(w_{\tau k})=D^\sigma_{\tau k}(\cdot,w)$ and $\|w_{\tau k}\|^2\le(M\cdot M^8)^{12m+1}$. The columns $k\in\iota_\tau$ of height $h$ are the
columns of $\mu^+$ of height $h$ (proof of \cref{p6:gf:ol:lem:exp}), so by \cref{p6:gf:fks:mult}, applied $q_\iota-1$ times (each partial product is $\ell$ of a vector, as $\ell$ is onto $D_\kappa$ and
$b_{i_1}b_{i_2}=b_i$), the vector $\xi$ with $\ell(\xi)=\prod_{\tau,k}\ell(w_{\tau k})$ has $\|\xi\|^2\le\prod_{\tau,k}\|w_{\tau k}\|^2\le M^{9(12m+1)q_\iota}$; and $\xi=\zeta^\sigma_i(w)$ as $\ell$ is injective.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace conjugates of normalised definite kernels]\label{p6:gf:fks:conj}
Let $L,N\ge1$, $a,b$ automorphic characters of $U(1)$ with weights and tame parts, $\mathfrak m$ a modulus dividing $\varpi^2$ \textup{(}its places are chosen places\textup{)}, $\Psi$ a function on
$M_{N\times L}(\cO_E/\mathfrak m)$ with $|\sigma(\Psi(x))|\le A$ for all $\sigma\in\Aut\C$ and $x$, and $Q$ a polynomial in the Fock variables of $(I_L,I_N)$, homogeneous of degree $d$. Let
$\sigma\in\Aut\C$ and $B\ge0$ with $|Q^\sigma(u)|\le B$ whenever all $|u_x|\le M^4$. Then for all finite points $g$, $h$,
\[
\bigl|\sigma\bigl(\kappa_{L,N,d}\,\theta^{I_L,I_N}_{a,b}[\Psi,Q]((1,g),(1,h))\bigr)\bigr|\le A\,B\,d!\,\exp\bigl(\tfrac14+fNL(4\log M+\log4)+C_1(q_1NL+1)^2\bigr),
\]
with $\kappa_{L,N,d}$ of \cref{p6:gf:fk:IK} and $C_1=C_{\mathrm{vac}}+2d_K+6$ of Part~IV, \xlab{IV:lem:A51val}.
\end{lemma}
\begin{proof}
We follow Steps~0--1 of the proof of \cref{p6:gf:lem:conjkernel}, with the polynomial $Q$ in place of $P_{\eta,\xi}$, and replace its Step~2 by homogeneity.
\emph{Reduction.} By Part~IV, \xlab{IV:lem:A50} there is $\sigma'\in\Aut(\C/K)$ with $|\sigma'(t)|=|\sigma(t)|$ for all $t$; $\sigma'$ is $\sigma$ or $c\circ\sigma$, and $Q^{c\circ\sigma}(u)=\overline{Q^\sigma(\bar u)}$, so
the hypothesis holds for $\sigma'$. We assume $\sigma\in\Aut(\C/K)$.
\emph{The datum.} Write $V=\Hom(I_L,I_N)=I_{NL}$ (Part~IV, \xlab{IV:def:standard}(iv)) and $\Vac$ for its integral vacuum (ibid.\ (iii)). Let $A_{\mathfrak m}$ be the places of $\mathfrak m$ and $q=\prod_{w\in A_{\mathfrak m}}q_w^{e_w}$;
$q$ divides $\prod_{w\text{ chosen}}q_w^2=M^{2f}$ (Part~II, \xlab{lem:data-basic}(j)). By the expansion in the proof of \cref{p6:gf:fk:ind} (for each class $x$ modulo $\mathfrak m$; for $\mathfrak m=1$ the datum is the
vacuum and one term suffices), $c_{\mathrm{vac}}^{NL}\phi_\Psi=\sum_t\alpha_t\,\mathsf H(z_t)\Vac$ with finite vectors $z_t$ and coefficients $\alpha_t=q^{-NL}\epsilon_t\Psi(x_t)$, $\epsilon_t$ roots of unity, $q^{NL}$
terms for each of the $q^{NL}$ classes; so $\sum_t|\sigma(\alpha_t)|\le q^{NL}A\le M^{2fNL}A$.
\emph{One term.} By (I1) of the proof of Part~III, \xlab{p3:lem:definitelift} (as in the proof of \cref{p6:gf:fk:IK}) and Part~IV, \xlab{IV:def:standard}(ii),
\[
\kappa_{L,N,d}\,\theta[\Psi,Q]((1,g),(1,h))=\chi\,M^{2fNL}\sum_t\alpha_t\,Q_c(\partial)J_{\omega_0}(F_t)(0),\qquad F_t=\omega_f(g,h)\mathsf H(z_t)\Vac,
\]
with $\chi=a(\det h)b(\det g)^{-1}$ and $Q_c=(M^2d_K)^dQ$. By \cref{p6:gf:lem:charconj}, $|\sigma(\chi)|=1$. By Step~0(iii) of the proof of \cref{p6:gf:lem:conjkernel}, $F_t$ is a root of unity times
$\varrho(x)\omega(k)\Vac$ for a finite vector $x$ and a finite point $k$ of $U(V)$. By Part~IV, \xlab{IV:lem:A51conj}(i), $\sigma(Q_c(\partial)J_{\omega_0}(F)(0))=Q'(t_\sigma\partial)G^1_{F'}(0)$ with $F'=L_\sigma F$, $|t_\sigma|^2=1/\Omega$
(\xlab{IV:thm:A52}(iii)), and $Q'$ the polynomial $Q_c^\sigma$ with its variables renamed by $\sigma$ (which does not change the hypothesis on polydiscs). By \xlab{IV:eq:fock} and \xlab{IV:lem:A51val} (with
$n_V=NL$), $|G^1_{F'}(y)|\le e^{c_1}e^{|y|^2/2}$, $c_1=C_1(q_1NL+1)^2$; so by \xlab{IV:lem:A51BF}, with $\mu$ the measure there on $\C^{fNL}$,
\[
\bigl|\sigma\bigl(Q_c(\partial)J_{\omega_0}(F)(0)\bigr)\bigr|\le e^{c_1}\int|Q'(t_\sigma\bar y)|\,e^{-|y|^2/2}\,d\mu(y).
\]
\emph{Homogeneity.} For $u\ne0$ put $s=\max_x|u_x|/M^4$; then $|Q'(u)|=s^d|Q'(u/s)|\le(M^2d_K)^dBs^d$. With $u=t_\sigma\bar y$ and $\max_x|u_x|\le|t_\sigma||y|$ this gives
$|Q'(t_\sigma\bar y)|\le B\,(4T)^{d/2}(|y|/2)^d$, $T=d_K^2/(\Omega M^4)$. Now $4T\le1$: $1/\Omega=\rd_Ee^{-c_K}/2\pi\le x^{13}b$ and $d_K<x$ (Part~II, \xlab{lem:data-basic}(a),(b),(i)), so
$4d_K^2/\Omega\le b^2\le M^4$ ((L1)). And $(|y|/2)^d\le d!\,e^{|y|/2}\le d!\,e^{1/4}e^{|y|^2/4}$. As $\int e^{-|y|^2/4}d\mu=4^{fNL}$, the integral is at most $B\,d!\,e^{1/4}4^{fNL}$.
\emph{Sum.} Multiplying by $|\sigma(\chi M^{2fNL})|=M^{2fNL}$ and summing over $t$ gives the bound.
\end{proof}
\noindent\emph{Inherited.} As in the proof of \cref{p6:gf:lem:conjkernel}: Part~IV, \xlab{IV:lem:A51conj} (Part~III's (T3), (T4), proved in the proofs of Part~III, \xlab{p3:lem:weiltoolkit}(T3) and (T4)), \xlab{IV:lem:A51val} (the vacuum constant
\xlab{IV:lem:Cvac}); through \cref{p6:gf:fk:ind}: (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel} (proved there from Part~III, \xlab{p3:gf:lem:schrA}; Part~IV's \xlab{IV:gf:Nmodel}, proved there); (I1) of the proof of Part~III, \xlab{p3:lem:definitelift} (Part~III base items (B2), (B4)).

\begin{proof}[Proof of \textup{(G1s)}]
Let $\vartheta=1$, so $\mathfrak m=\varpi^2$, and fix $i=(\Lambda,h^\flat,\rho)$, $h$, $\sigma$. By \eqref{p6:gf:fk:eq:phi} (with $H=\mathsf h^\vee$, \cref{p6:gf:fks:rem:H}) and the triangle inequality for the Gram norm,
\[
\|\sigma\varphi''_{1,i}(h)\|\le\sum_{\mathfrak c,\mathfrak c'}N_0^2\,\bigl|\bar\sigma(c_0K_0)\bigr|\,\bigl|\sigma(c_1K_1(h))\bigr|\,\bigl\|\bar\sigma\bigl(c_2HK^Y_2(x_{\mathfrak c},h)\bigr)\bigr\|,\qquad\bar\sigma=\sigma\circ c,\ x_{\mathfrak c}=(1,h^\flat,h'_{\mathfrak c}),
\]
where $K_0$ is taken at $(h''_{\mathfrak c'},h'_{\mathfrak c})$ and $N_0^2/(\#\Gamma_{\mathfrak c}\#\Gamma_{\mathfrak c'})\le N_0^2$. We bound the factors.
\emph{Counts.} The pairs $(\mathfrak c,\mathfrak c')$ number at most $e^{2x^{30}}$ (Part~III, \xlab{p3:cor:classbound30}; ranks $3m,m\le2n_m$, maximal level). $N_0\le\prod_{w\text{ chosen}}q_w^{9m^2}=M^{9fm^2}$.
\emph{Scalar kernels.} By \cref{p6:gf:fks:conj} with $d=0$, $Q=1$, $B=1$: for $K_0$ ($L=m$, $N=3m$, vacuum datum, $A=1$) and for $K_1$ ($L=j$, $N=N''$, $\Psi_1$ an indicator, $A=1$), $|\bar\sigma(c_0K_0)|$ and
$|\sigma(c_1K_1(h))|$ are at most $e^{E_0}$, $E_0=\frac14+f\,n_1(4\log M+\log4)+C_1(q_1n_1+1)^2$, $n_1=N''(12m+1)$ (as $3m^2,jN''\le n_1$).
\emph{The third kernel.} Put $u=\bar\sigma(c_2HK^Y_2(x_{\mathfrak c},h))\in W_{\mu^+}$ (coordinates conjugated). If $u\ne0$, let $\eta=G^{\mathsf T}_{\mu^+}\bar u/\|u\|$; then $\eta^{\mathsf T}u=\|u\|$ and
$|\eta^{\mathsf T}v|\le\|v\|$ for all $v$ (Cauchy--Schwarz for the form $G_{\mu^+}$). The kernel is linear in the polynomial, so $\eta^{\mathsf T}u=\bar\sigma\bigl(c_2\theta[\Psi^{\rm add}_\Lambda,Q_\eta](x_{\mathfrak c},h)\bigr)$ with
$Q_\eta=\sum_l\bar\sigma^{-1}(\eta_l)\,H\zeta^Y_{i,l}$, homogeneous of degree $d_2$. For $|w_x|\le M^4$: $Q_\eta^{\bar\sigma}(w)=\eta^{\mathsf T}H(\zeta^Y_i)^{\bar\sigma}(w)$, so
$|Q^{\bar\sigma}_\eta(w)|\le H\|(\zeta^Y_i)^{\bar\sigma}(w)\|\le H\,M^{9(12m+1)q_\iota/2}$ by \cref{p6:gf:fks:zeta}, whose hypothesis holds by \cref{p6:gf:fks:Y}(Y2) ($\bar\sigma\circ\tau$ is an embedding of
$E$). The values of $\Psi^{\rm add}_\Lambda$ are $0$ or sums of $\#GL_{3m}(\cO_\varpi)$ roots of unity ((F4), (D8)), so $A=\#GL_{3m}(\cO_\varpi)\le(M^{2f})^{9m^2}$. \Cref{p6:gf:fks:conj} with $L=\rk W^{\rm add}\le12m+1$,
$N=N''$, $d=d_2$, $\bar\sigma$ gives $\|u\|\le M^{18fm^2}\,H\,M^{9(12m+1)q_\iota/2}\,d_2!\,e^{E_0}$.
\emph{Sizes.} By \cref{p6:gf:con:lem:muplus} and \xlab{p3:def:weights}, $\sum_{1\le h<r_+}\kappa^+_\tau(h)=\varsigma_\tau(0)-\varsigma_\tau(r_+-1)-(r_+-1)\le\kappa(\tau)+j\Delta$, so
$\#\iota_\tau\le\kappa(\tau)+(m+1)\Delta\le2b$ ($\kappa(\tau)\le b$ and $(m+1)\Delta\le4r^{16}\le\kappa(\tau)$, Part~II, \xlab{lem:data-basic}(a),(g)); hence $q_\iota\le2fb$. Every column of $\mu^+$ has height
$\ge k-1$ and $N''-(k-1)=10m+1$, so $d_2\le(10m+1)q_\iota\le22fmb$. Then $\log(d_2!)\le d_2\log d_2\le44fmb\log b$ and $\log H\le3\log(d_2!)$ (\cref{p6:gf:fks:hook}), using $22fm\le b$. With
$\log M\le22\log b$, $r\le3x^5$, $m\le2\sqrt x$, $f,q_1\le x^{12}$, $C_1\le\log\log b$ (Part~IV, proof of \xlab{IV:lem:A5scales}) and $n_1\le26mr$:
$E_0\le\frac14+2400fmr\log b+x^{38}\log b\le fmb\log b$; $\log N_0\le198fm^2\log b$; $\frac92(12m+1)q_\iota\log M\le2574fmb\log b$. Altogether, we deduce that
\begin{equation*}
    \begin{aligned}
\log\|\sigma\varphi''_{1,i}(h)\| &\le 2x^{30}+2\log N_0+2E_0+18fm^2\cdot22\log b+2574fmb\log b+4\cdot44fmb\log b+E_0\\
&\le3200\,fmb\log b\le\tfrac12fmb\log^2b,
    \end{aligned}
\end{equation*}
as $\log b\ge e^{10^{16}}$ (Part~II, \xlab{lem:data-basic}(b)) and the side terms satisfy $2x^{30}+792fm^2\log b+3E_0\le fmb\log b$. Squaring, $\|\sigma\varphi''_{1,i}(h)\|^2\le e^{A_\Dat}$.
\end{proof}
\noindent\emph{Dependencies.} \Cref{p6:gf:fks:conj} (with its inherited items; no open box), the property (Y2) of \cref{p6:gf:fks:Y} (Part~III, \xlab{p3:lem:shortbasis}, proved in the proof of Part~III, \xlab{p3:gf:latticegen}), the number
$H$ (\cref{p6:gf:fks:hook}: \cref{p6:gf:dual:star,p6:gf:dual:fischer}), \cref{p6:gf:ol:lem:exp}, Part~III's class count. \emph{Differences from the formal proof.} The formal proof's kernel bound is $e^{x_1}AB$ under
$d\le M$, through its own Galois law for jets; here the bound is explicit and comes from Part~IV's Galois action (as in \cref{p6:gf:lem:conjkernel}); the formal proof's common multiple of the stabiliser orders is replaced by $N_0$; the exponents of $M$ in the kernel
constants differ (\cref{p6:gf:fk:IK}); the norm of products (\cref{p6:gf:fks:mult}) is proved directly from \eqref{p6:gf:con:eq:norm}.
  
\begin{lemma}[\CombinatoricsTag{COMB}\enspace (G3): counts]\label{p6:gf:is:G3}
$J_{\Lambda_i}(1)$ contains the principal congruence subgroup of level $M^2$, and with $N=\#\mathcal C_j\#\mathcal C^\circ$,
$M^{2l_1}\,e^b\,(N\,e^b\,N_{GL})^2\le e^{A_\Dat}$.
\end{lemma}
\begin{proof}
The first claim is in \cref{p6:gf:con:def:levels}. \emph{Size of $l_1$.} Put $c_\tau=\frac{t-1}2-w_j(\tau)$. For $h\ge1$, $\kappa^+_\tau(h)\le$ the length of
$[\max(\varsigma_\tau(h),c_\tau),\varsigma_\tau(h-1)]$ when $\varsigma_\tau(h-1)>c_\tau$, and $0$ otherwise; $\varsigma_\tau$ is decreasing, so these intervals do not
overlap and lie in $[c_\tau,\varsigma_\tau(0)]$; hence $\sum_h\kappa^+_\tau(h)\le\varsigma_\tau(0)-c_\tau\le\frac k2+w_j(\tau)\le\kappa(\tau)+(2m+1)r^8+r\le2b$
(Part~II, \xlab{lem:data-basic}(a), (g)). By \cref{p6:gf:con:lem:muminus}, $\sum_h\kappa^-_\tau(h)\le r\Delta$. So
$l_1\le f(3m\cdot2b+t\,r\Delta)\le7fmb$, and $2l_1\log M\le7fmb\cdot44\log b\le\frac1{10}A_\Dat$ ($\log M\le22\log b$ by (L1); $\log b\ge3080$).
\emph{The rest.} $\log N\le A_\Dat/3+x^{30}$ (\cref{p6:gf:con:lem:count} and the class bound in the proof of \cref{p6:sl:lem:frame}); $\log N_{GL}\le A_\Dat/100$
(\cref{p6:sl:ss:conv}: $\log N_{GL}\le22f(rt)^2\log b$). Hence the logarithm of the left side is at most
$\frac1{10}A_\Dat+b+2(\frac13A_\Dat+x^{30}+b+\frac1{100}A_\Dat)\le A_\Dat$, as $3b+2x^{30}\le\frac1{10}A_\Dat$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace point forms]\label{p6:gf:is:point}
Let $x\in G_f$ and $v\in W_\mu$, and let $\delta_xv$ be the point form on $\cV_j$ of level $K=K_\cV(\vartheta)$ and character $\chi$ \textup{(}of finite
order\textup{)}. Then for every $g\in G_f$ and $\sigma\in\Aut\C$: \textup{(i)} $\|\sigma(\delta_xv(g))\|\le\#\Gamma_x\,\|\sigma v\|\le N_{GL}\|\sigma v\|$;
\textup{(ii)} if $x^{-1}\cdot_\iota\iota(v)$ is integral, then $\delta_xv$ is integral at $\iota$.
\end{lemma}

\begin{proof}
If $g\notin\Gamma xK$ the value is $0$. If $g=\gamma_0xk_0$, the $\gamma\in\Gamma$ with $x^{-1}\gamma g\in K$ are those with $\gamma\gamma_0\in\Gamma_x=\Gamma\cap xKx^{-1}$,
so $\delta_xv(g)=\sum_{\gamma}\chi(x^{-1}\gamma g)\rho_\mu(\gamma)^{-1}v$ has $\#\Gamma_x$ terms. (i) $\sigma$ maps each $\chi$-value to a root of unity, and
$\sigma(\rho_\mu(\gamma)^{-1}v)=\rho'(\gamma)^{-1}\sigma v$, where $\rho'(\gamma)=\bigotimes_\tau\rho_{\mu_\tau}(\overline{\sigma\tau(\gamma)})$ is unitary for the rational Gram
form, since $\sigma\tau$ is an embedding of $E$ commuting with complex conjugation and so $\sigma\tau(\gamma)$ is unitary (the argument of
\cref{p6:red:lem:delta}(c)). So each term has norm $\|\sigma v\|$; and $\#\Gamma_x\le N_{GL}$ by \cref{p6:sl:lem:stab}. (ii) For each $\gamma$ in the sum, $g^{-1}\cdot_\iota\iota(\rho_\mu(\gamma)^{-1}v)=g^{-1}\cdot_\iota(\gamma^{-1}\cdot_\iota\iota(v))=(\gamma g)^{-1}\cdot_\iota\iota(v)=k_\gamma^{-1}\cdot_\iota(x^{-1}\cdot_\iota\iota(v))$
with $k_\gamma=x^{-1}\gamma g\in K\subset K_0$ (the action of rational points is compatible with $\iota$, Part~III, after \xlab{p3:def:integral}); $A_\iota(k_\gamma^{-1})$ is integral, so
each such vector is integral, $\chi$-values are roots of unity, and $\cO_{\C_\ell}$ is a ring. (No integrality of $x$ above $\ell$ is needed.)
\end{proof}

\begin{proof}[Proof of \cref{p6:sl:lem:intsize}]
(a) Let $\ell\nmid\Nm Q(\vartheta)$, $\iota$ above $\ell$, and $\bar\zeta$ integral at $\iota\circ c$: by \cref{p6:gf:con:def:tables} each $\bar\zeta_i$ is a form of weight $\mu^-$, and this is
Part~III's integrality (\xlab{p3:def:integral}) of $\bar\zeta_i$ at $\iota\circ c$; equivalently, at representatives integral above $\ell$ the values have $\iota$-integral coordinates, as in
the statement. At the fixed representative $g_c$ it gives that $g_c^{-1}\cdot_{\iota\circ c}(\iota\circ c)(\overline{\zeta_i(g_c)})=g_c^{-1}\cdot_{\iota\circ c}\iota(\zeta_i(g_c))$ is integral. Consider a term
of \eqref{p6:gf:is:eq:glue}, $x=x(i,h,c)=(h,g_c)\gamma_i$. By \cref{p6:gf:fk:gauge}, $h^{-1}\cdot_\iota\iota(\varphi''_{\vartheta,i}(h))$ is integral; so by \cref{p6:gf:is:G2} (with $a=\varphi''_{\vartheta,i}(h)$,
$b=\zeta_i(g_c)$, $h^\circ=g_c$) the vector $M^{l_1}x^{-1}\cdot_\iota\iota(\varphi''_{\vartheta,i}(h)\odot\zeta_i(g_c))$ is integral, and by \cref{p6:gf:is:point}(ii) the term, with its factor
$M^{l_1}$, is integral at $\iota$. Sum (Part~III, \xlab{p3:lem:integral}(a)). No choice of representatives integral above $\ell$ is needed, and $\ell\mid M$ is allowed.

(b) Let $\vartheta=1$, $\sigma\in\Aut\C$, and put $N=\#\mathcal C_j\#\mathcal C^\circ$. The classes of $U(V'')$ at $J_{\Lambda_i}$ and those of $\cV_j$ at
$K_\cV(1)$ (which contains the principal congruence subgroup of level $M$) number at most $e^{x^{30}}\le e^b$ (Part~III, \xlab{p3:lem:classbound}, with \cref{p6:gf:is:G3}
for $J_{\Lambda_i}$, as in the proof of \cref{p6:sl:lem:frame}). For every $g$, by \cref{p6:gf:is:point}(i), \cref{p6:gf:con:lem:cartan}(ii),(iii) ($\|\sigma(a\odot b)\|=\|\sigma a\|\,\|\sigma b\|$) and (G1s),
\[
\|\sigma(\gl_1\zeta(g))\|\le M^{l_1}\sum_{(i,c)}\sum_{h\in\mathcal C''_i}N_{GL}\,\|\sigma\varphi''_{1,i}(h)\|\,\|\sigma\zeta_i(g_c)\|\le M^{l_1}\,N\,e^b\,N_{GL}\,e^{A_\Dat/2}\,\|\zeta\|_\sigma ,
\]
since $\|\sigma\zeta_i(g_c)\|^2\le\|\zeta\|_\sigma^2$ (one term of the sum defining $\|\zeta\|_\sigma^2$; $\sigma$ fixes the rational $G^\circ$). Summing over the at most
$e^b$ classes $c'$ of $\cV_j$ with weights $1/\#\Gamma_{c'}\le1$,
\[
\|\gl_1\zeta\|_\sigma^2\le e^b\bigl(M^{l_1}Ne^bN_{GL}\bigr)^2e^{A_\Dat}\|\zeta\|_\sigma^2\le e^{2A_\Dat}\|\zeta\|_\sigma^2
\]
by \cref{p6:gf:is:G3}.
\end{proof}

\begin{remark}[relation to the formal proof]\label{p6:gf:is:rem}
The argument is the formal proof's, organised by the point-form lemma; the factor $N_{GL}$ of
the stabilisers enters exactly once per term, as in the formal proof. As there, (a) is proved at fixed representatives with gauges
(the conjugate embedding on the $V^\circ$ factor, \eqref{p6:gf:is:eq:conj}); choosing representatives integral above $\ell$ instead would need an independence of
\eqref{p6:gf:is:eq:glue} from the representatives that does not hold with forms of weight $\mu^-$ entering as written.
\end{remark}
 \end{proof}

\begin{lemma}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace tight frame]\label{p6:sl:lem:frame}
There is a finite set $\mathcal I$ with $\hk^2\#\mathcal I\le e^{A_\Dat}$ such that for every prime $\ell$ there are tables $f_a=f_a^{(\ell)}$,
$a\in\mathcal I$, with $\sum_a\langle f_a,\zeta\rangle f_a=\hk^2\zeta$ for all $\zeta$ and with $\bar f_a$ integral at every embedding above $\ell$.
\end{lemma}
\begin{proof}

\emph{Notation.} Let $n^\circ=\rk V^\circ$ and let $\mu^-=(\kappa^-_\tau,e^-_\tau)_{\tau\in\Phi}$ be the weight of the forms on $V^\circ$
(column numbers $\kappa^-_\tau(h)$, $1\le h<n^\circ$, and determinant exponents $e^-_\tau$; Part~III, \xlab{p3:def:algform}). At one $\tau$ we use
the notation of the proof of \cref{p6:red:lem:dual} (\cref{p6:gf:dual:fischer} and the paragraph before it) for $n=n^\circ$ and
$\kappa=\kappa^-_\tau$: $\mathcal F_\tau$ is the set of all fillings of $\kappa^-_\tau$ (strictly increasing columns, entries in the $n^\circ$
rows), $T_\tau\subset\mathcal F_\tau$ the standard ones, $c_i\in\Z^{T_\tau}$ the coordinates of $b_i$ in the standard basis, $G_\tau=\sum_{i\in\mathcal
F_\tau}c_ic_i^{\mathsf T}$ the Gram matrix (Part~III, \xlab{p3:def:algform}), $H_\tau$ the Fischer matrix of the standard basis and
$h_\tau=h_{\kappa^-_\tau}$ the Fischer norm of the product of leading minors, so that $G_\tau H_\tau=H_\tau G_\tau=h_\tau\cdot1$
(\cref{p6:gf:dual:fischer}). Over all places, the Weyl module of $\mu^-$ is $W^\circ=\bigotimes_\tau\C^{T_\tau}=\C^{T}$, $T=\prod_\tau T_\tau$, with
$G^\circ=\bigotimes_\tau G_\tau$; put $\mathcal F=\prod_\tau\mathcal F_\tau$, $c_i=\bigotimes_\tau c_{i_\tau}$, $H=\bigotimes_\tau H_\tau$ for
$i=(i_\tau)_\tau\in\mathcal F$, and
\[
\hk=\prod_{\tau\in\Phi}h_\tau ,
\]
the \emph{hook number} of $\mu^-$ (it is the Fischer norm of the product over $\tau$ of the products of leading minors, the variables at different
$\tau$ being disjoint). Then, multiplying the identities place by place,
\begin{equation}\label{p6:gf:fr:eq:GH}
G^\circ=\sum_{i\in\mathcal F}c_ic_i^{\mathsf T},\qquad G^\circ H=HG^\circ=\hk\cdot1,\qquad H=H^{\mathsf T}\ \text{integral},\qquad \hk\in\Z_{\ge1}.
\end{equation}
The determinant exponents $e^-_\tau$ do not enter $G^\circ$ (Part~III, \xlab{p3:def:algform}). We write $\langle\xi,\xi'\rangle=\xi^{\mathsf H}G^\circ\xi'$.

\emph{Tables.} The level $J(\varpi^2)$ of the forms on $V^\circ$ lies in the principal level at the chosen places, so its classes have trivial
stabilisers (Part~III, \xlab{p3:lem:neatlevel}); fix representatives $g_c$ of the classes $c\in\mathcal C^\circ:=\Gamma^\circ\backslash
U(V^\circ)(\bbA_f)/J(\varpi^2)$ ($\Gamma^\circ=U(V^\circ)(E^+)$). A form $\psi$ on $V^\circ$ is determined by its values $\psi(g_c)$, which are
arbitrary, and a table $\zeta=(\zeta_i)_{i\in\mathcal C_j}$ by the vectors $\zeta_{i}(g_c)$, $(i,c)\in\mathcal C_j\times\mathcal C^\circ$; the inner
product of tables is $\langle\zeta,\zeta'\rangle=\sum_{(i,c)}\zeta_i(g_c)^{\mathsf H}G^\circ\zeta'_i(g_c)$ (the class sum with trivial stabilisers).

\emph{Integrality of $\bar\zeta$.} Tables are as in \cref{p6:gf:con:def:tables}: the conjugates $\bar\zeta_i$ are forms of weight $\mu^-$, so
$\zeta_i(\gamma gk)=\overline{\rho_{\mu^-}(\gamma)}\,\zeta_i(g)$. For a prime $\ell$ and an embedding $\iota'$ above $\ell$, ``$\bar\zeta$ is integral at $\iota'$'' (as in
\cref{p6:sl:lem:intsize}(a) and \cref{p6:sl:lem:operator}(b)) means that each form $\bar\zeta_i$ is integral at $\iota'$ in the sense of Part~III, \xlab{p3:def:integral}.
We use it in the following equivalent form: for every $(i,c)$ and every representative $h$ of the class $c$ that is integral above
$\ell$ (i.e.\ $h_w$ and $h_w^{-1}$ lie in $K_{0,w}$ for the places $w\mid\ell$), the vector $\overline{\zeta_i(h)}$ has coordinates in $\cO_{\iota'}$.
Equivalence: \xlab{p3:def:integral} asks that $g^{-1}\cdot\iota'(\bar\zeta_i(g))$ be integral for every $g$; this is unchanged under $g\mapsto\gamma g$
(the remark after \xlab{p3:def:integral}) and under $g\mapsto gk$, $k\in J(\varpi^2)\subset K_0$ (as $\bar\zeta_i(gk)=\bar\zeta_i(g)$ and $k^{-1}$ acts by a matrix
which is integral with integral inverse), so it suffices to test it at one point $h$ of each double coset; every class has a representative integral
above $\ell$ (as recalled in the proof below), and at such an $h$ the action of $h^{-1}$ is by an integral matrix with integral inverse, so the condition is the
integrality of $\iota'(\overline{\zeta_i(h)})$. Here and below a matrix $\rho_{\mu^-}(g)$ with $g_w,g_w^{-1}$ integral above $\ell$ is $\ell$-integral with
$\ell$-integral inverse: its entries are polynomials with integer coefficients in the entries of $g$ (through the embeddings), times a power of $\det g$, a unit above $\ell$.
In particular, if $h,h'=\gamma hk$ are two representatives integral above $\ell$ ($\gamma\in\Gamma^\circ$, $k\in J(\varpi^2)$), then $\gamma=h'k^{-1}h^{-1}$
is integral above $\ell$ together with $\gamma^{-1}$, and $\overline{\zeta_i(h')}=\rho_{\mu^-}(\gamma)\,\overline{\zeta_i(h)}$ with $\rho_{\mu^-}(\gamma)$ integral with
integral inverse, so the test does not depend on $h$. This is the formal proof's condition (gauge at $\iota'\circ c$ of the conjugate values at fixed
representatives; see the remark after \cref{p6:gf:con:def:tables}).

\begin{lemma}[\AnalysisTag{REP}\enspace integral tight frame of the Weyl module]\label{p6:gf:fr:weyl}
For $i\in\mathcal F$ put $\eta_i=Hc_i\in\Z^{T}$. Then $\sum_{i\in\mathcal F}\langle\eta_i,\xi\rangle\,\eta_i=\hk^2\xi$ for every $\xi\in W^\circ$, and
$\langle\eta_i,\eta_i\rangle\le\hk^2$. If $U\in\GL(W^\circ)$ satisfies $U^{\mathsf H}G^\circ U=G^\circ$, then also
$\sum_{i}\langle U\eta_i,\xi\rangle\,U\eta_i=\hk^2\xi$ for every $\xi$.
\end{lemma}

\begin{proof}
$\eta_i$ is integral since $H$ and $c_i$ are, and real, so $\langle\eta_i,\xi\rangle=\eta_i^{\mathsf T}G^\circ\xi=c_i^{\mathsf T}HG^\circ\xi=\hk\,c_i^{\mathsf T}\xi$
by \eqref{p6:gf:fr:eq:GH} ($H$ symmetric). Hence
\[
\sum_i\langle\eta_i,\xi\rangle\eta_i=\hk\,H\Bigl(\sum_ic_ic_i^{\mathsf T}\Bigr)\xi=\hk\,HG^\circ\xi=\hk^2\xi .
\]
\emph{Norm.} Let $w\in\Z^{\mathcal F}$, $w_{i'}=c_{i'}^{\mathsf T}\eta_i$. Then $w\cdot w=\eta_i^{\mathsf T}\bigl(\sum_{i'}c_{i'}c_{i'}^{\mathsf T}\bigr)\eta_i=\langle\eta_i,\eta_i\rangle$
and also $\langle\eta_i,\eta_i\rangle=\hk\,c_i^{\mathsf T}\eta_i=\hk\,w_i$. So $w_i^2\le w\cdot w=\hk w_i$, whence $0\le w_i\le\hk$ and
$\langle\eta_i,\eta_i\rangle=\hk w_i\le\hk^2$.
\emph{Moved frame.} $U^{\mathsf H}G^\circ U=G^\circ$ gives $U^{\mathsf H}G^\circ=G^\circ U^{-1}$, so $\langle U\eta_i,\xi\rangle=\langle\eta_i,U^{-1}\xi\rangle$
and $\sum_i\langle U\eta_i,\xi\rangle U\eta_i=U\sum_i\langle\eta_i,U^{-1}\xi\rangle\eta_i=U\hk^2U^{-1}\xi=\hk^2\xi$.
\end{proof}

\emph{Invariance.} For $\gamma\in\Gamma^\circ$, $U=\rho_{\mu^-}(\gamma)$ satisfies $U^{\mathsf H}G^\circ U=G^\circ$: this is the $\rho_\lambda(\Gamma)$-invariance of
$G_\lambda$ stated in Part~III, \xlab{p3:def:algform} (proved there in the proof of \xlab{p3:lem:definitelift}). It also follows from the identity
$\mathsf S(g)^{\mathsf T}G_\tau=G_\tau\mathsf S(g^{\mathsf T})$ of \cref{p6:gf:dual:eq:typeb}: for a unitary matrix $u$,
$\mathsf S(u)^{\mathsf H}G_\tau\mathsf S(u)=\mathsf S(\bar u)^{\mathsf T}G_\tau\mathsf S(u)=G_\tau\mathsf S(\bar u^{\mathsf T}u)=G_\tau$, and the determinant
factors have modulus one.

\begin{proof}[Proof of \cref{p6:sl:lem:frame}]
\emph{The frame.} Fix $\ell$. For each class $c\in\mathcal C^\circ$ choose $\delta_c\in\Gamma^\circ$ such that $h_c:=\delta_cg_c$ is integral above $\ell$;
this is possible because every point of $U(I_{n^\circ})(\bbA_f)$ is a rational point times a point integral above $\ell$ (Step~1 of the proof of
Part~IV, \xlab{IV:lem:A44model}: Cayley transform and the Chinese remainder theorem, written for a standard space of any rank; used in the
same way in Step~3 of the proof of \cref{p6:gf:lem:np}). Let $\mathcal I=\mathcal C_j\times\mathcal C^\circ\times\mathcal F$ (independent of $\ell$) and, for $a=(i,c,t)\in\mathcal I$, let $f_a$ be
the table whose $i$-th component is the form supported on the class $c$ with value
\[
f_a(i,c):=\overline{\rho_{\mu^-}(\delta_c)}^{\,-1}\eta_t\quad\text{at }g_c ,
\]
all other components and all other classes being $0$ (a form of level $J(\varpi^2)$ may be prescribed freely at the representatives, as the
stabilisers are trivial).

\emph{The identity.} For a table $\zeta$, the $(i,c)$-component of $\sum_a\langle f_a,\zeta\rangle f_a$ receives only the $a=(i,c,t)$, $t\in\mathcal F$,
and $\langle f_a,\zeta\rangle=\langle U\eta_t,\zeta_i(g_c)\rangle$ with $U=\overline{\rho_{\mu^-}(\delta_c)}^{\,-1}$. This $U$ satisfies $U^{\mathsf H}G^\circ U=G^\circ$: conjugating
the invariance $\rho_{\mu^-}(\delta_c)^{\mathsf H}G^\circ\rho_{\mu^-}(\delta_c)=G^\circ$ (above) and using that $G^\circ$ is real gives it for $\overline{\rho_{\mu^-}(\delta_c)}$, hence for
its inverse. By \cref{p6:gf:fr:weyl} the sum over $t$ is $\hk^2\zeta_i(g_c)$. So $\sum_a\langle f_a,\zeta\rangle f_a=\hk^2\zeta$.

\emph{Integrality.} The value of the $i$-th component of $f_a$ at the representative $h_c=\delta_cg_c$, integral above $\ell$, is
$\overline{\rho_{\mu^-}(\delta_c)}f_a(i,c)=\eta_t$ (\cref{p6:gf:con:def:tables}), a real integer vector; so its conjugate $\eta_t$ has coordinates in $\cO_{\iota'}$ for every embedding
$\iota'$ above $\ell$, and $\bar f_a$ is integral at every $\iota'$ above $\ell$ in the sense above (at classes other than $c$ the value is $0$).

\emph{The count.} By \cref{p6:gf:dual:fischer} applied at each $\tau$, $h_\tau\le(d_\tau!)^3\le d_\tau^{3d_\tau}$, where $d_\tau=\sum_hh\kappa^-_\tau(h)$ is the
number of boxes of $\mu^-_\tau$ (read $0^0=1$); and $\#\mathcal F_\tau\le(n^\circ)^{d_\tau}$, since a filling assigns a row to each box. With
$L=\sum_\tau d_\tau$,
\begin{equation}\label{p6:gf:fr:eq:hkF}
\hk^2\,\#\mathcal F\le\prod_\tau d_\tau^{6d_\tau}(n^\circ)^{d_\tau}\le(L+n^\circ)^{7L}.
\end{equation}
The level $J(\varpi^2)$ contains the principal congruence subgroup of level $M^2$ (at a chosen place $w$, $\varpi=\pi_M$ and $M=\pi_M\bar\pi_M$ have the same
valuation, $1$, since no chosen place is conjugate to a chosen place, Part~II, \xlab{lem:data-basic}(j)), and $n^\circ\le t\le2n_m$; so Part~III,
\xlab{p3:lem:classbound} with $G=M^2$, $\log G\le44\log b$ (Part~II, (L1)), gives $\#\mathcal C^\circ\le\exp(x^{29}(1+44\log b))\le\exp(x^{30})$, as
$45\log b\le45x^{1/100}\le x$ by (S2) and \xlab{lem:data-basic}(i).
Two further counts come from the definitions of the construction: \textup{(C1)} $\mu^-$ has at most $\Delta=2r^8$ columns of each height
(\cref{p6:gf:con:lem:muminus}), and \textup{(C2)} $\#\mathcal C_j\le\exp(A_\Dat/3)$ (\cref{p6:gf:con:lem:count}).
By (C1), $d_\tau\le\sum_{h<n^\circ}h\Delta\le t^2\Delta$, so $L\le ft^2\Delta=50fr^{10}\le x^{63}$ ($f\le x^{12}$, $r\le3x^5$; Part~II,
\xlab{lem:data-basic}(i), (R2)) and $L+n^\circ\le x^{64}$; by \eqref{p6:gf:fr:eq:hkF}, $\hk^2\#\mathcal F\le\exp(7x^{63}\cdot64\log x)\le\exp(x^{64})$.
By (C2),
\[
\hk^2\,\#\mathcal I=\#\mathcal C_j\cdot\#\mathcal C^\circ\cdot\hk^2\#\mathcal F\le\exp\bigl(A_\Dat/3+x^{30}+x^{64}\bigr)\le e^{A_\Dat},
\]
since $2x^{64}\le b\le\frac23A_\Dat$ ($b\ge x^{10^{12}}$, \xlab{lem:data-basic}(i); $A_\Dat=fmb\log^2b\ge2b$).
\end{proof}

\begin{remark}[relation to the literature and to the formal proof]\label{p6:gf:fr:rem}
\emph{(1) Sources.} The identity $G^\circ H=\hk\cdot1$ is \cref{p6:gf:dual:fischer} (Schur's lemma for the Fischer pairing; the irreducibility input is
Green \cite[(4.7b), p.~59; (2.4b)(i), p.~24]{Green1980}, as recorded there). That a positive definite integral form with an integral ``inverse up to
$\hk$'' yields an integral tight frame with constant $\hk^2$ is elementary linear algebra and is written out above; we know no source for it in this
form. \emph{(2) The formal proof.} The formal proof takes $\eta_t$ to be $\hk$ times the orthogonal projection to the Weyl module of the basis tensor $t$ of a
tensor model in which the filling tensors are orthonormal ($G=F^{\mathsf T}F$ with $F$ the filling matrix); our $c_i$ are the rows of $F$ (Part~III's
Cauchy--Binet identity $G=\sum_ic_ic_i^{\mathsf T}$), so the vectors are the same. The formal proof moves the frame by $\xi\mapsto\overline{\rho(\gamma)^{-1}\bar\xi}$ and
states integrality of $\rho(\delta_c)\overline{f_a(i,c)}$; for the integer (hence real) $\eta_t$, $\overline{\rho(\delta_c)^{-1}\bar\eta_t}=\overline{\rho(\delta_c)}^{\,-1}\eta_t$ is the value
chosen here, and $\rho(\delta_c)\overline{f_a(i,c)}=\eta_t$ (with the convention of \cref{p6:gf:con:def:tables}). \emph{(3) Statement.} The
frame depends on the prime $\ell$ (through $\delta_c$); the index set, the identity and the count do not. The statement says accordingly
``for every prime $\ell$''; only its integrality at one prime is used at a time (\cref{p6:sl:lem:operator}(b)), and $U_\vartheta$ does not depend on the
frame. \emph{(4) Checks.} $G^\circ H=\hk\cdot1$, the integrality of the $c_i$ and $\eta_i$, the frame identity, $\langle\eta_i,\eta_i\rangle\le\hk^2$ and the
moved frame for rational unitary $\delta$ (Cayley transforms over $\Q(i)$) were verified in exact arithmetic for one place, $n^\circ=2,3,4$ and nine
weights, among them $(2,1)$, $(2,1,1)$, $(2,2)$ and $(3,1)$ (by a script of the author).
\end{remark}
 \end{proof}

\subsection{Products of theta forms detect good forms (separation)}\label{p6:sl:ss:separation}
This is the step that makes $A$ surjective and the twist factor non-zero. It is an analytic argument at a single real point.

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace products span]\label{p6:sl:thm:separation}
Let $F\in\cG(W_j)$ with $\int_{[U(W_j)]}F(g)\Fnat_i(g)\,\theta^\circ(\zeta)(g)\,dg=0$ for every choice $i$ and every $\zeta$ given by
its values $\zeta(g_c)\in W_{\mu^-}$ at the representatives (arbitrary; equivalently, every form on $V^\circ$ of weight $\mu^-$ and level $J(\varpi^2)$, whose values at the $g_c$
are arbitrary, \cref{p6:gf:con:def:thetacirc}). Then $F=0$.
\end{theorem}

Notation: $G_\infty=U(W_j)(E^+\otimes\R)$; for $h\in G_\infty$, $|h|$ is the largest operator norm of its components;
$\lambda_1(g)\in(0,1]$ is the first minimum (cut at $1$) of the lattice of $W_j$ moved by $g\in U(W_j)(\bbA)$; $n_*=2ft^3$. The
complex conjugate $\bar F$ of a good form is \emph{holomorphic of weight $u$}:
for each $x$, $h\mapsto\bar F(xh)$ is holomorphic of weight $u$ in the precise sense fixed in the proof of \cref{p6:sl:lem:inputs}(d) (it extends
holomorphically near $G_\infty\mathsf B$ with $\mathsf B$-weight $u$); equivalently it is a matrix coefficient $h\mapsto\langle v',\pi(h)v\rangle$ (inner product
conjugate-linear in the first variable, Part~III) of the holomorphic discrete series of weight $u$, with the highest-weight vector $v$ of the lowest
$K$-type in the \emph{second} slot, so that $m_u=\langle v,\pi(\cdot)v\rangle$. (With $v$ in the first slot, left translation by the torus would only
multiply by a phase and the circle mean of (d) would fail.) For a dominant weight $w$ let $m_w$ be the basic holomorphic coefficient (defined in the
proof of (d)). A \emph{peak} of
a bounded function $\Phi$ is a point $x$ with $|\Phi(x)|\ge\frac12\sup|\Phi|$.

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace the four inputs]\label{p6:sl:lem:inputs}
Let $u^\circ$ be the weight of the kernel $\theta^\circ$ on $W_j$ and $B=5b$.
\begin{enumerate}[label=(\alph*)]
\item \textup{(peaks avoid the cusps)} If $F\neq0$ then $\bar F$ has a peak, and every peak $x$ has
$\lambda_1(x)\ge(5b\cdot b^{23})^{-1/2}$.
\item \textup{(reproducing)} Under the hypothesis of \cref{p6:sl:thm:separation}, for every $x$ and all $c_i\in\C$:
$\int_{G_\infty}F(xh)\bigl(\sum_ic_i\Fnat_i(xh)\bigr)m_{u^\circ}(h)\,dh=0$.
\item \textup{(approximation by sparse theta sums)} There are a bounded $K_0$ on $G_\infty$ with $K_0(1)\neq0$ and, for every $x$ with
$\lambda_1(x)\ge(5b^{24})^{-1/2}$, coefficients $c_i$ such that $K_x(h)=\sum_ic_i\Fnat_i(xh)$ is holomorphic of weight $u-u^\circ$
and $|K_x(h)-K_0(h)|\le\delta|h|^{6n_*}$ for all $h$, where $\delta>0$ satisfies $(4B^{7n_*}+1)\,\delta<|K_0(1)|$.
\item \textup{(holomorphic discrete series)} For dominant $w$ with gap $300n_*$ and entries at most $B$: $J_w=\int_{G_\infty}|m_w|^2\in(0,\infty)$;
if $|K(h)|\le C|h|^N$ with $N\le6n_*$, then $|\int K\,m_{u^\circ}|\le CB^{7n_*}J_u$; if $K$ is holomorphic of weight $u-u^\circ$ then $Km_{u^\circ}$ is holomorphic of weight $u$; for $\Psi$ continuous and holomorphic of
weight $u$ with $\Psi\overline{m_u}$ integrable, $\int_{G_\infty}\Psi\,\overline{m_u}=J_u\Psi(1)$ \textup{(}reproducing property\textup{)}; and for the torus
$t_\theta=\operatorname{diag}(e^{2\pi i\theta o})$, $\theta\in[0,1]$ \textup{(}$o$ the order of the weight\textup{)}, the mean over $\theta\in[0,1]$ of $e^{-2\pi i\langle o,u\rangle\theta}\Phi(xt_\theta h)$
is $\Phi(x)m_u(h)$ for $\Phi$ continuous and holomorphic of weight $u$ \textup{(}circle mean\textup{)}; in particular
$|\Phi(xt_\theta)|=|\Phi(x)|$.
\end{enumerate}
\end{lemma}
\begin{proof}[Status]

\emph{Idea of the proof.} If $\lambda_1(x)$ is small, a shortest lattice vector $y$ at $x$ is isotropic, and the transvection
$1-\varsigma yy^{\mathsf H}J$, with $\varsigma=M\sqrt{-d}$, is a rational point that, moved to $x$, fixes $\bar F(x\,\cdot)$ up to the level. Its
complexification $\zeta\mapsto n(\zeta)$ factors as (real point)$\times$(triangular matrix), and holomorphy of weight $u$ turns $\zeta\mapsto\bar F(xn(\zeta-i))$
into a holomorphic function on the upper half plane of period $1$, bounded by $e^2\sup|F|$ and vanishing at $i\infty$. The Schwarz lemma at
$q=e^{-2\pi}$ makes $|\bar F(x)|\le e^{2-2\pi}\sup|F|<\frac12\sup|F|$, so $x$ is not a peak. This is the classical argument that a cusp form is large only
away from the cusps (for Siegel modular forms with explicit depth, Poor--Yuen \cite{PoorYuen2000}); here it is written for
the unitary group of $W_j$, for a scalar function of vector weight, with half the supremum in place of a maximum, and with the explicit
depth $(5b\cdot b^{23})^{-1/2}$; the proof below is complete given the inputs (A1)--(A3).

\subsubsection*{Setting and inputs}

$W_j=(J,x_W)$ is a space of rank $r$ with signs $\varepsilon$ (Part~III, \xlab{p3:def:space}); $G=U(W_j)(\bbA)=G_\infty\times G_f$,
$G_\infty=\prod_{\tau\in\Phi}U(\operatorname{diag}\varepsilon)$, $\Gamma=\Gamma_{W_j}$, $S_\tau=\operatorname{diag}\varepsilon$. For $g\in G$ put $P=x_Wg$; then
$L_g=E^r\cap P_f\widehat\cO^r$, $\|y\|_g^2=\sum_\tau\|P_\tau^{-1}\tau(y)\|^2$ and $\lambda_1(g)$ is the first minimum, as in Part~III,
\xlab{p3:gf:latticegen} (the cut at $1$ of \cref{p6:sl:ss:separation} is immaterial below, as the bound is $<1$). We use:
\begin{enumerate}[label=(A\arabic*)]
\item $\Phi=\bar F$ for $F\in\cG(W_j)=e_0\cA_\varsigma(W_j,K(\pi_M))$; so $\Phi$ is continuous, bounded, left $\Gamma$-invariant and right invariant under
 the principal level $K(\pi_M)=\{k\in K_0:k\equiv1\bmod w\ \text{for every chosen }w\}$ (Part~III, \xlab{p3:def:typeform}(i),(ii), \xlab{p3:def:levels}(b));
\item $\Phi$ is holomorphic of weight $u$ at every $x$, in the sense of the proof of \cref{p6:sl:lem:inputs}(d) (\cref{p6:gf:hds:base} and the paragraph before it: an order $o$ with $o_i<o_j$
 whenever $\varepsilon_i=1$, $\varepsilon_j=-1$; the group $\mathsf B$ of tuples of invertible $b_\tau$ with $(b_\tau)_{ik}=0$ whenever $o_k<o_i$; an
 extension $\Phi'_x$, complex analytic at every $hb$, $h\in G_\infty$, $b\in\mathsf B$, with $\Phi'_x(hb)=b^u\Phi(xh)$);
\item the weight $u$ has gap $1$ ($u_{\tau,i}+1\le u_{\tau,k}$ whenever $\varepsilon_i=1$, $\varepsilon_k=-1$) and $|u_{\tau,i}|\le B=5b$.
\end{enumerate}
(A1) is the definition. (A3) is \cref{p6:gf:peak:weights} below ($o$, $u$ as in \cref{p6:gf:peak:def}; gap $300n_*\ge1$). (A2) is asserted in the paragraph before
\cref{p6:sl:lem:inputs}; it is \cref{p6:gf:peak:box} below, proved there using (HD1) of \cref{p6:gf:hds:base} (proved in Part~VI) and Part~III's base item (FJ2) (proved there from Flensted-Jensen's formula; its cited items, \cref{p6:rem:inherits}(2), are inherited here), and, through \xlab{p3:prop:dsfacts}(b),(d)
and \xlab{p3:prop:dsanalytic}(e), the passage from $\mathrm{SU}(p,q)$ to $U(p,q)$ and the item (DSc) of \xlab{p3:prop:dsanalytic}(e), both proved in Part~III, \xlab{p3:gf:sutou} (DSc in (vii)).

From Part~II, \xlab{def:data}, (L1), (L2) and \xlab{lem:data-basic}(a): $M=\pi_M\bar\pi_M=p_0p_1\le b^{22}$ and $d<x\le b$. Put
\[
\varsigma=M\sqrt{-d}\in\cO_K\subset\cO_E,\qquad s:=M\sqrt d,\qquad 0<s\le b^{22}b^{1/2}\le b^{23}.
\]
Then $\bar\varsigma=-\varsigma$, $\tau(\varsigma)=is$ for every $\tau\in\Phi$ ($\tau(\sqrt{-d})=i\sqrt d$, Part~III, proof of
\xlab{p3:lem:weildataexist}(a)), and $\varsigma\in\pi_M\cO_E\subset w$ for every chosen place $w$.

\begin{lemma}[\NumberTag{ALG}\enspace short vectors and transvections]\label{p6:gf:peak:transv}
Let $g\in G$ and $0\ne y\in L_g$ with $\|y\|_g<1$. Then $y^{\mathsf H}Jy=0$. Put $Y=P^{-1}y$ (an adelic vector: $Y_\tau=P_\tau^{-1}\tau(y)$, $Y_f=P_f^{-1}y$),
and let $t=(t_\infty,t_f)$ with $t_\tau=1-is\,Y_\tau Y_\tau^{\mathsf H}S_\tau$ and $t_f=1-\varsigma Y_fY_f^{\mathsf H}$. Then
\textup{(i)} $Y_\tau^{\mathsf H}S_\tau Y_\tau=0$ and $Y_\tau\neq0$ for every $\tau$; \textup{(ii)} $t\in G$, $t_f\in K(\pi_M)$ and $gtg^{-1}\in\Gamma$;
\textup{(iii)} $\Phi(gt_\infty h)=\Phi(gh)$ for every $h\in G_\infty$.
\end{lemma}

\begin{proof}
\emph{Isotropy.} $e=y^{\mathsf H}Jy$ lies in $\cO_E$ by \xlab{p3:gf:latticegen}(b), and in $E^+$ as $J$ is hermitian; by (c) of the same lemma
$|\tau(e)|\le\|P_\tau^{-1}\tau(y)\|^2\le\|y\|_g^2<1$ for every $\tau\in\Phi$. The restrictions $\tau|_{E^+}$, $\tau\in\Phi$, are the real
embeddings of $E^+$, each once, so $|N_{E^+/\Q}(e)|<1$ and $e=0$ (the argument of \cref{p6:gf:tb:short}(i)).

(i) By \xlab{p3:def:space}, $x_W^{\mathsf H}Jx_W=S_\tau$ at $\tau$ and $=1$ at the finite places, and $g^{\mathsf H}Sg=S$; so $P^{\mathsf H}JP=S$ (with $S_f=1$),
i.e.\ $P^{-\mathsf H}SP^{-1}=J$ place by place. Hence $Y_\tau^{\mathsf H}S_\tau Y_\tau=\tau(y^{\mathsf H}Jy)=0$ and $Y_f^{\mathsf H}Y_f=y^{\mathsf H}Jy=0$.
$Y_\tau\neq0$ as $y\neq0$ and $P_\tau$ is invertible.

(ii) \emph{Unitarity.} For a matrix $T=1-cZZ^{\mathsf H}S$ with $Z^{\mathsf H}SZ=0$ and $c+\bar c=0$,
$T^{\mathsf H}ST=S-(c+\bar c)SZZ^{\mathsf H}S+|c|^2SZ(Z^{\mathsf H}SZ)Z^{\mathsf H}S=S$, and $T$ is invertible with inverse $1+cZZ^{\mathsf H}S$. Apply this with
$c=is$ at $\tau$ and $c=\varsigma$ at the finite places (where $\bar\varsigma=-\varsigma$): $t\in G$. \emph{Level.} $Y_f\in\widehat\cO^r$ because
$y\in P_f\widehat\cO^r$; so $t_f$ and $t_f^{-1}=1+\varsigma Y_fY_f^{\mathsf H}$ are integral, $t_f\in K_0$, and at a chosen place $w$ the $w$-component of
$Y_fY_f^{\mathsf H}$ is $Y_w\,c(Y_{\bar w})^{\mathsf T}$, integral since $c(\cO_{\bar w})=\cO_w$, and $\varsigma\in M\cO_E\subset\varpi_w\cO_w$; so $t_f\in K(\pi_M)$. \emph{Rationality.} Since
$P^{-\mathsf H}S=JP$, $t=1-\varsigma P^{-1}yy^{\mathsf H}JP$ at every place ($\tau(\varsigma)=is$), so $x_W(gtg^{-1})x_W^{-1}=PtP^{-1}=1-\varsigma yy^{\mathsf H}J$, a
matrix over $E$ which is unitary for $J$ by the computation above ($y^{\mathsf H}Jy=0$, $\bar\varsigma=-\varsigma$); hence $gtg^{-1}\in\Gamma$.

(iii) $t_\infty h$ and $t_f$ commute, so $gt_\infty h=(gtg^{-1})\,(gh)\,t_f^{-1}$, and (A1) gives $\Phi(gt_\infty h)=\Phi(gh)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{ANA}\enspace completing squares]\label{p6:gf:peak:chol}
Let $v\in\C^r$ with $v^{\mathsf H}Sv=0$, $v\neq0$, $S=\operatorname{diag}\varepsilon$, let $s>0$ with $a:=s\|v\|^2\le\frac12$, and let $u\in\Z^r$ satisfy (A3)
\textup{(}at one place\textup{)}. For $\zeta$ in the upper half plane $\mathbb H$ put $N(\zeta)=1-is(\zeta-i)\,vv^{\mathsf H}S$. Then $N(\zeta)=h\,b$ with
$h\in U(S)$ and $b$ invertible with $b_{ik}=0$ whenever $o_k<o_i$, positive diagonal, and
\[
|b^u|\le e^{2Ba}\quad\text{always},\qquad |b^u|\le\bigl(1+a(\Im\zeta-1)\bigr)^{-1/2}\quad\text{if }\Im\zeta\ge1 .
\]
\end{lemma}

\begin{proof}
Renumber the indices so that $o$ is increasing; this conjugates $U(S)$, $S$ and the triangular group by one permutation matrix and does not
change $b^u$. Then the indices of sign $+1$ are $1,\dots,p$ (the order puts them first), and the condition on $b$ is: upper triangular. Both
signs occur, since a non-zero vector of a definite space is not isotropic.

\emph{The Gram matrix.} Put $c=is(\zeta-i)$, $\sigma=c+\bar c=2s(1-\Im\zeta)\in\R$, $w=Sv$. By the computation in the proof of
\cref{p6:gf:peak:transv}(ii) without the hypothesis on $c$,
$N^{\mathsf H}SN=S-\sigma ww^{\mathsf H}=:\mathcal G$. Let $x_k=\varepsilon_k|v_k|^2$, $S_k=\sum_{i\le k}x_i$ and $p_k=1-\sigma S_k$ ($p_0=1$). By the
determinant formula $\det(D-\sigma ww^{\mathsf H})=\det D\,(1-\sigma w^{\mathsf H}D^{-1}w)$ for the leading $k\times k$ blocks ($D$ the block of $S$, $D^{-1}=D$),
the $k$-th leading principal minor of $\mathcal G$ is $\varepsilon_1\cdots\varepsilon_k\,p_k$.

\emph{Positivity of $p_k$.} $x_k\ge0$ for $k\le p$ and $x_k\le0$ for $k>p$, and $S_r=v^{\mathsf H}Sv=0$; so $0\le S_k\le S_p=\frac12\|v\|^2$ for all $k$
($S_p=\sum_{\varepsilon_i=1}|v_i|^2=\sum_{\varepsilon_i=-1}|v_i|^2$). If $\Im\zeta\le1$, then $\sigma\ge0$ and $p_k\ge1-\sigma S_p=1-a(1-\Im\zeta)\ge1-a>0$;
if $\Im\zeta>1$, then $\sigma<0$ and $p_k\ge1$. Moreover $p_r=1$ and $p_p=1-a+a\Im\zeta=:\mathcal Y$.

\emph{Factorisation.} A hermitian matrix whose leading principal minors $\Delta_1,\dots,\Delta_r$ are non-zero is $U^{\mathsf H}DU$ with $U$ upper
unitriangular and $D=\operatorname{diag}(\Delta_k/\Delta_{k-1})$ real ($\Delta_0=1$): by induction on the size, write
$\mathcal G=\bigl(\begin{smallmatrix}\mathcal G'&g\\g^{\mathsf H}&\gamma\end{smallmatrix}\bigr)$, $\mathcal G'=U'^{\mathsf H}D'U'$, and check
$\mathcal G=\bigl(\begin{smallmatrix}U'&e\\0&1\end{smallmatrix}\bigr)^{\mathsf H}\operatorname{diag}(D',\gamma-g^{\mathsf H}\mathcal G'^{-1}g)
\bigl(\begin{smallmatrix}U'&e\\0&1\end{smallmatrix}\bigr)$ with $e=D'^{-1}U'^{-\mathsf H}g$, while $\det\mathcal G=\det\mathcal G'\,(\gamma-g^{\mathsf H}\mathcal G'^{-1}g)$.
Here $\Delta_k/\Delta_{k-1}=\varepsilon_kp_k/p_{k-1}$, of sign $\varepsilon_k$. So $D=S|D|$ and $\mathcal G=b^{\mathsf H}Sb$ with $b=|D|^{1/2}U$, upper triangular with
diagonal $b_{kk}=(p_k/p_{k-1})^{1/2}>0$. Then $h=Nb^{-1}$ satisfies $h^{\mathsf H}Sh=b^{-\mathsf H}\mathcal Gb^{-1}=S$.

\emph{The character.} With $L_k=\log p_k-\log p_{k-1}$: $\log|b^u|=\frac12\sum_ku_kL_k$, $\sum_{k\le r}L_k=\log p_r=0$ and $\sum_{k\le p}L_k=\log\mathcal Y$.
If $\Im\zeta\le1$ ($\sigma\ge0$): $p_k$ decreases for $k\le p$ and increases for $k>p$, so $L_k\le0$ for $k\le p$ and $L_k\ge0$ for $k>p$; with $|u_k|\le B$,
$\sum_{k\le p}u_kL_k\le-B\log\mathcal Y$ and $\sum_{k>p}u_kL_k\le B\sum_{k>p}L_k=-B\log\mathcal Y$; so $|b^u|\le\mathcal Y^{-B}\le(1-a)^{-B}\le e^{2Ba}$, since
$-\log(1-a)\le a/(1-a)\le2a$ for $a\le\frac12$. If $\Im\zeta>1$ ($\sigma<0$): now $L_k\ge0$ for $k\le p$ and $L_k\le0$ for $k>p$. Let $A=\min_{k>p}u_k$;
by the gap, $u_k\le A-1$ for $k\le p$ and $u_k\ge A$ for $k>p$; hence $\sum_ku_kL_k\le(A-1)\sum_{k\le p}L_k+A\sum_{k>p}L_k=-\sum_{k\le p}L_k=-\log\mathcal Y$,
and $|b^u|\le\mathcal Y^{-1/2}=(1+a(\Im\zeta-1))^{-1/2}\le1\le e^{2Ba}$. At $\Im\zeta=1$ both bounds hold ($\sigma=0$, $N=h=b=1$).
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace the Schwarz lemma at the cusp]\label{p6:gf:peak:schwarz}
Let $\phi$ be holomorphic on $\mathbb H$ with $\phi(\zeta+1)=\phi(\zeta)$, $|\phi|\le C'$, and $\sup_{\Re\zeta}|\phi(\zeta)|\to0$ as $\Im\zeta\to\infty$. Then
$|\phi(i)|\le C'e^{-2\pi}$.
\end{lemma}

\begin{proof}
By periodicity $\phi(\zeta)=\tilde\phi(e^{2\pi i\zeta})$ with $\tilde\phi$ holomorphic on $0<|q|<1$ (locally $\zeta=\log q/2\pi i$), $|\tilde\phi|\le C'$, and
$\tilde\phi(q)\to0$ as $q\to0$. By Riemann's removable singularity theorem $\tilde\phi$ extends holomorphically to $|q|<1$ with $\tilde\phi(0)=0$, so
$\tilde\phi(q)/q$ is holomorphic there; by the maximum principle on $|q|\le\rho<1$, $|\tilde\phi(q)/q|\le C'/\rho$, and letting $\rho\to1$,
$|\tilde\phi(q)|\le C'|q|$. At $q=e^{2\pi i\cdot i}=e^{-2\pi}$ this is the claim.
\end{proof}

\begin{proof}[Proof of \cref{p6:sl:lem:inputs}\textup{(a)}]
\emph{Existence of a peak.} $F\neq0$, so $\Phi=\bar F\neq0$; by (A1) $C:=\sup_G|\Phi|$ is finite and positive, and some $x$ has $|\Phi(x)|>C/2$.

\emph{Depth of a peak.} Let $x$ be a peak, $|\Phi(x)|\ge C/2$, and suppose that $\lambda_1(x)<(Bb^{23})^{-1/2}$ ($B=5b$). Take $0\ne y\in L_x$ with
$\|y\|_x<(Bb^{23})^{-1/2}\le1$, and $Y$, $t$ as in \cref{p6:gf:peak:transv} (with $g=x$). Put $a_\tau=s\|Y_\tau\|^2>0$. Then
\[
\sum_\tau a_\tau=s\|y\|_x^2<b^{23}(Bb^{23})^{-1}=B^{-1}\le\tfrac12 .
\]
For $\zeta\in\mathbb H$ let $N(\zeta)=(N_\tau(\zeta))_\tau$, $N_\tau(\zeta)=1-is(\zeta-i)Y_\tau Y_\tau^{\mathsf H}S_\tau$, and factor $N_\tau(\zeta)=h_\tau(\zeta)b_\tau(\zeta)$
by \cref{p6:gf:peak:chol} ($v=Y_\tau$, $a=a_\tau$, $u=u_\tau$; the hypotheses hold by \cref{p6:gf:peak:transv}(i) and (A3)). With $\Phi'_x$ of (A2), put
$\phi(\zeta)=\Phi'_x(N(\zeta))$. Then:
\begin{itemize}
\item $\phi$ is holomorphic on $\mathbb H$: $\zeta\mapsto N(\zeta)$ is affine, and $\Phi'_x$ is complex analytic at $N(\zeta)=h(\zeta)b(\zeta)$, $b(\zeta)\in\mathsf B$.
\item $\phi(\zeta)=b(\zeta)^u\Phi(xh(\zeta))$, so $|\phi(\zeta)|\le C\prod_\tau e^{2Ba_\tau}\le Ce^{2}$, and for $\Im\zeta\ge1$,
 $|\phi(\zeta)|\le C\prod_\tau(1+a_\tau(\Im\zeta-1))^{-1/2}$, which tends to $0$ as $\Im\zeta\to\infty$, uniformly in $\Re\zeta$.
\item $\phi(i)=\Phi'_x(1)=\Phi(x)$ ($N(i)=1=1\cdot1$).
\item $\phi$ has period $1$: put $n_\tau(z)=1-isz\,Y_\tau Y_\tau^{\mathsf H}S_\tau$ ($z\in\C$); since $(Y_\tau Y_\tau^{\mathsf H}S_\tau)^2=Y_\tau(Y_\tau^{\mathsf H}S_\tau Y_\tau)Y_\tau^{\mathsf H}S_\tau=0$,
 $n_\tau(z)n_\tau(z')=n_\tau(z+z')$; so $N_\tau(\zeta+1)=n_\tau(1)N_\tau(\zeta)$ with $n_\tau(1)=t_\tau$. So $N(\zeta+1)=(t_\infty h(\zeta))\,b(\zeta)$ with $t_\infty h(\zeta)\in G_\infty$, and by (A2) and \cref{p6:gf:peak:transv}(iii),
 $\phi(\zeta+1)=b(\zeta)^u\Phi(xt_\infty h(\zeta))=b(\zeta)^u\Phi(xh(\zeta))=\phi(\zeta)$.
\end{itemize}
By \cref{p6:gf:peak:schwarz} with $C'=Ce^2$, $|\Phi(x)|\le Ce^{2-2\pi}<C/2$ ($2\pi-2>\log2$), contradicting $|\Phi(x)|\ge C/2$. Hence every peak $x$ has
$\lambda_1(x)\ge(5b\cdot b^{23})^{-1/2}$.
\end{proof}

\begin{remark}[on (A2), (A3)]\label{p6:gf:peak:rem}
Only gap $1$ and the bound $B$ on the entries are used; $s\le b^{23}$ is where the level enters. In the formal proof (A2) is proved by writing the good
form as the descent of its single lift (the single lift is injective, so $u_\vartheta^*u_\vartheta$ is onto the good forms), whose conjugate is a finite sum of
theta kernels with holomorphic polynomial Fock data (joint harmonic highest vectors); (A3) is a computation with the staircase description of the
lowest $K$-type of the conjugate parameter.
\end{remark}

\begin{definition}[the order $o$ and the weights $u$, $u^\circ$ of $W_j$]\label{p6:gf:peak:def}
Number the frame of $W_j$ by $\{0,\dots,r-1\}$ as in Part~III, \xlab{p3:def:Yj}(d) and \xlab{p3:rem:signsbyindex}: $\varepsilon_i=-1$ iff $i\ge k+j-1$, and
$\varsigma_\tau(i)$ is attached to the vector numbered $i$ (\xlab{p3:def:weights}). Let $\lambda^*_\tau=-\varsigma_\tau$ (the parameter of the complex conjugates
of forms of type $e_\varsigma$; see Step~1 of the proof of \cref{p6:gf:peak:box}).
\begin{itemize}
\item The order: $o_i<o_{i'}$ iff $\varepsilon_i=1$, $\varepsilon_{i'}=-1$, or $\varepsilon_i=\varepsilon_{i'}$ and $i>i'$ (positive vectors first; within a sign, by
 decreasing number).
\item $u_\tau=\Lambda(\lambda^*_\tau)$, the highest weight of the lowest $K$-type, Part~III, \xlab{p3:eq:Lambda}:
 $u_{\tau,i}=\lambda^*_{\tau,i}-\frac12\sum_{i'\ne i}\varepsilon_i\varepsilon_{i'}\operatorname{sgn}(\lambda^*_{\tau,i}-\lambda^*_{\tau,i'})$.
\item $u^\circ_{\tau,i}=j-\lfloor m/2\rfloor$ if $\varepsilon_i=1$, and $u^\circ_{\tau,i}=j-\lfloor m/2\rfloor+\rk V^\circ+\sum_{r-1-i<h<\rk V^\circ}\kappa^-_\tau(h)$ if
 $\varepsilon_i=-1$, with $\kappa^-_\tau$ the column numbers of $\mu^-$ (\cref{p6:gf:con:def:weights}).
\end{itemize}
These are the formal proof's order and weights; that $u^\circ$ is the weight of the
kernel $\theta^\circ$ on $W_j$ belongs to (b), (c).
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace gap and size]\label{p6:gf:peak:weights}
$u_\tau$ and $u^\circ_\tau$ are dominant for $o$, have gap $300n_*$, and have entries of modulus at most $5b$.
\end{lemma}

\begin{proof}
\emph{$u$.} The entries of $\lambda^*_\tau$ are distinct integers ($k$ is even, so $\varsigma\in\Z^r$; small and large entries are separated as
$\kappa(\tau)\ge4r^{16}>k$, Part~II, \xlab{lem:data-basic}(g)): the small ones $i+1-\frac k2$ ($0\le i\le k-2$) and the large ones
$\kappa(\tau)+(i+2-k)\Delta$ ($k-1\le i\le r-1$); both increase with $i$. Positive indices carry the small ones and $\kappa+\Delta,\dots,\kappa+j\Delta$, negative
ones $\kappa+(j+1)\Delta,\dots,\kappa+m\Delta$ (\xlab{p3:rem:signsbyindex}). Each sum in \xlab{p3:eq:Lambda} has $r-1$ terms, so $|u_{\tau,i}-\lambda^*_{\tau,i}|\le\frac{r-1}2$.
\emph{Size:} $|u_{\tau,i}|\le\kappa(\tau)+m\Delta+r\le b+2mr^8+r\le5b$, by Part~II, \xlab{lem:data-basic}(a), (i) and (R1), (R2) ($r^9\le b^{1/2}$).
\emph{Gap:} if $\varepsilon_i=1$, $\varepsilon_{i'}=-1$, then $\lambda^*_{\tau,i'}-\lambda^*_{\tau,i}\ge\Delta$, so $u_{\tau,i'}-u_{\tau,i}\ge2r^8-(r-1)\ge75000fr^3=300n_*$, as
$r^5\ge x^{25}\ge75000x^{12}+1\ge75000f+1$ (\xlab{lem:data-basic}(i), (R2)). \emph{Dominance:} let $\varepsilon_i=\varepsilon_{i'}$ and $o_i<o_{i'}$, i.e.\ $i>i'$, so
$\lambda^*_{\tau,i}>\lambda^*_{\tau,i'}$. In $u_{\tau,i}-u_{\tau,i'}$ the terms with index $i$ or $i'$ contribute $-1$, a third index $l$ contributes
$-\frac12\varepsilon_i\varepsilon_l(\operatorname{sgn}(\lambda^*_i-\lambda^*_l)-\operatorname{sgn}(\lambda^*_{i'}-\lambda^*_l))$, which is $0$ unless $\lambda^*_l$ lies strictly between, and then
$\ge-1$. As the entries are distinct integers, at most $\lambda^*_i-\lambda^*_{i'}-1$ entries lie between; so $u_{\tau,i}-u_{\tau,i'}\ge0$, which is dominance.

\emph{$u^\circ$.} If $j=m$ there are no negative indices and only the bound is to be shown. Let $j<m$ and $\varepsilon_i=-1$, i.e.\ $k+j-1\le i\le r-1$; then
$0\le r-1-i\le m-j-1$, so the sum defining $u^\circ_{\tau,i}$ contains $h=m-j$ ($m-j<r<\rk V^\circ$). At $h=m-j$, $r-h-1=k+j-2\ge k-1$, and by
\cref{p6:gf:con:def:weights} with $\varsigma_\tau(k+j-2)=-(\kappa+j\Delta)$, $\varsigma_\tau(k+j-1)=-(\kappa+(j+1)\Delta)$, $w_j=\kappa+(2j+1)r^8$:
$\kappa^-_\tau(m-j)=\bigl(-\kappa-(2j+1)r^8-\frac{t-1}2+\kappa+(2j+2)r^8-1\bigr)^+=r^8-\frac{t+1}2$. All $\kappa^-_\tau(h)\ge0$, so for $\varepsilon_i=1$, $\varepsilon_{i'}=-1$,
$u^\circ_{\tau,i'}-u^\circ_{\tau,i}\ge\rk V^\circ+r^8-\frac{t+1}2\ge r^8-3r\ge300n_*$. \emph{Dominance:} $u^\circ$ is constant on positive indices; on negative ones, $o_i<o_{i'}$
means $i>i'$, so $r-1-i<r-1-i'$ and the sum for $i$ has at least the (non-negative) terms of the sum for $i'$. \emph{Size:} $|u^\circ_{\tau,i}|\le m+t+(r-1)\Delta\le
m+5r+2r^9\le5b$ (\cref{p6:gf:con:lem:muminus}; $\kappa^-_\tau(h)=0$ for $h\ge r$).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace holomorphy of $\bar F$; used by (a) and the proof of \cref{p6:sl:thm:separation}]\label{p6:gf:peak:box}
For $F\in\cG(W_j)$ and every $x$, $\bar F$ is holomorphic of weight $u$ \textup{(}\cref{p6:gf:peak:def}, in the sense of the proof of (d)\textup{)} at $x$.
\end{lemma}
\begin{proof}
\emph{Idea.} $\bar F$ is a form of type $e_{\lambda^*}$, $\lambda^*=-\varsigma$; its type equation writes $\bar F(xh)$ as an integral over $y$ of $\bar F(xy)$ times the
basic coefficient $m_u(y^{-1}h)$, and $m_u$ is holomorphic of weight $u$ ((HD1) of \cref{p6:gf:hds:base}). Integrating the holomorphic extension of $m_u$ against
$\bar F(xy)\,dy$ gives the extension of $\bar F(x\,\cdot)$; the decay of $m_u$ makes the integral converge locally uniformly.

\emph{Step 1: $\bar F$ has type $e_{\lambda^*}$.} By Part~III, \xlab{p3:prop:dsanalytic}(e), $c_{-l}=\overline{c_l}$ for every doubled parameter; with
$l=2\varsigma_\tau$ this gives $c_{\lambda^*_\tau}=\overline{c_{\varsigma_\tau}}$, hence $d_{\lambda^*_\tau}=d_{\varsigma_\tau}$ and
$\overline{e_\varsigma}=\prod_\tau d_{\varsigma_\tau}c_{\varsigma_\tau}=\prod_\tau d_{\lambda^*_\tau}\overline{c_{\lambda^*_\tau}}=e_{\lambda^*}$. Conjugating the type equation of
$F$ (\xlab{p3:def:typeform}(iii); $e_\varsigma\in L^1$ by \xlab{p3:prop:dsfacts}(d), as $\varsigma$ has the large gap for the signs of $W_j$, \xlab{p3:rem:signsbyindex})
gives $\bar F(g)=\int_{G_\infty}e_{\lambda^*}(y)\bar F(gy)\,dy$ for all $g\in G$. (This settles the identification of $\lambda^*$ in
\cref{p6:gf:peak:def}: Part~III's rule $\Lambda(-l)=-\Lambda(l)$ concerns the $K$-types only, while \xlab{p3:prop:dsanalytic}(e) identifies the
coefficients.)

\emph{Step 2: $m_u=c_{\lambda^*}$.} By \cref{p6:gf:peak:weights}, $u$ is dominant for $o$ with gap $300n_*$ and entries at most $B$, so $m_u$ and
$\lambda(u)$ are defined (proof of \cref{p6:sl:lem:inputs}(d)) and \cref{p6:gf:hds:base} applies to $w=u$. We check $\lambda(u)=\lambda^*$. Fix $\tau$
and drop it. The entries of $\lambda^*=-\varsigma$ increase with the number $i$ (\xlab{p3:def:weights}), and those at negative indices exceed those at
positive indices (\xlab{p3:rem:signsbyindex}: the negative indices carry $\kappa+(j+1)\Delta,\dots,\kappa+m\Delta$, the positive ones the small entries and
$\kappa+\Delta,\dots,\kappa+j\Delta$). By \cref{p6:gf:peak:def} the rank $\varrho(i)$ of $o_i$ is: among the $p$ positive indices, $\varrho(i)-1$ is the number
of positive $i'$ with $\lambda^*_{i'}>\lambda^*_i$; a negative index has $\varrho(i)=p+\varrho'$, with $\varrho'-1$ the number of negative $i'$ with
$\lambda^*_{i'}>\lambda^*_i$. In \xlab{p3:eq:Lambda}, for $\varepsilon_i=1$ the positive $i'$ contribute $(p-\varrho(i))-(\varrho(i)-1)$ to
$\sum_{i'\ne i}\varepsilon_i\varepsilon_{i'}\operatorname{sgn}(\lambda^*_i-\lambda^*_{i'})$ and the $q=r-p$ negative ones $(-1)(-1)$ each; for $\varepsilon_i=-1$ the negative
$i'$ contribute $(q-\varrho')-(\varrho'-1)$ and the positive ones $(-1)(+1)$ each. In both cases the sum is $r+1-2\varrho(i)$, so
$u_i=\Lambda(\lambda^*)_i=\lambda^*_i-\frac{r+1}2+\varrho(i)$, i.e.\ $\lambda(u)_i=u_i+\frac{r+1}2-\varrho(i)=\lambda^*_i$. Hence
$m_u=\prod_\tau c_{\lambda^*_\tau}=c_{\lambda^*}$, and $e_{\lambda^*}=d\,\overline{m_u}$ with $d=\prod_\tau d_{\lambda^*_\tau}$.

\emph{Step 3: the integral formula.} Fix $x$ and put $\Psi(h)=\bar F(xh)$, continuous and bounded on $G_\infty$ by (A1). By Step~1 at $g=xh$, the
substitution $y\mapsto h^{-1}y$ ($dy$ is left invariant) and $\overline{c(g^{-1})}=c(g)$ (\xlab{p3:prop:dsfacts}(b), factor by factor):
\[
\Psi(h)=\int e_{\lambda^*}(y)\Psi(hy)\,dy=\int e_{\lambda^*}(h^{-1}y)\Psi(y)\,dy=d\int_{G_\infty}\Psi(y)\,m_u(y^{-1}h)\,dy\qquad(h\in G_\infty).
\tag{$\ast$}
\]

\emph{Step 4: the open set $G_\infty\mathsf B$ and local sections.} Let $\mathcal G=\prod_\tau\GL_r(\C)$, $\mathfrak b=\operatorname{Lie}\mathsf B$ (tuples of matrices
$Z_\tau$ with $(Z_\tau)_{ik}=0$ whenever $o_k<o_i$) and $\mathfrak u=\operatorname{Lie}G_\infty$ ($X_\tau^{\mathsf H}S+SX_\tau=0$, $S=\operatorname{diag}\varepsilon$).
Renumber at each $\tau$ so that $o$ increases; then $\mathfrak b$ is the upper triangular matrices, and the positive indices come first. For a strictly lower
triangular $L$ put $a(L)=L-SL^{\mathsf H}S$; then $a(L)^{\mathsf H}S+Sa(L)=L^{\mathsf H}S-SL+SL-L^{\mathsf H}S=0$, so $a(L)\in\mathfrak u$, and $a(L)-L$ is upper
triangular. Hence the real subspace $\mathfrak a=\{a(L)\}$ (real dimension $r(r-1)$ per $\tau$) satisfies $\mathfrak a+\mathfrak b=M_r(\C)$ (write $Z=a(L)+(Z-a(L))$ with $L$ the
strictly lower part of $Z$), and the sum is direct by dimension ($r(r-1)+r(r+1)=2r^2$). Given $h_0\in G_\infty$, $b_0\in\mathsf B$, the map
$(X,Y)\mapsto h_0e^Xe^Yb_0$ on $\mathfrak a\times\mathfrak b$ has differential $(X,Y)\mapsto h_0(X+Y)b_0$ at $0$, which is bijective; by the inverse function theorem it
maps a neighbourhood of $0$ diffeomorphically onto an open neighbourhood $N$ of $g_0=h_0b_0$. Its inverse gives continuous maps $g\mapsto h(g)=h_0e^{X(g)}\in
G_\infty$, $g\mapsto b(g)=e^{Y(g)}b_0\in\mathsf B$ on $N$ with $g=h(g)b(g)$ ($e^Y$ is invertible and upper triangular). In particular $G_\infty\mathsf B$ is open in $\mathcal G$.
Shrinking $N$ we may assume that $\|h(g)_\tau\|\le H_N$ and $|b(g)^u|\le C_N$ on $N$ for finite constants $H_N$, $C_N$.

\emph{Step 5: the extension.} Let $m'$ be the extension of $m_u$ given by (HD1): complex analytic on an open set $U\supset G_\infty\mathsf B$, with
$m'(hb)=b^um_u(h)$. Define $\Psi'$ on $\mathcal G$ by $\Psi'(g)=d\int_{G_\infty}\Psi(y)\,m'(y^{-1}g)\,dy$ for $g\in G_\infty\mathsf B$ (note $y^{-1}g\in G_\infty\mathsf B$)
and $\Psi'(g)=0$ elsewhere. \emph{Domination.} Let $N$ be as in Step~4 and $M=8r^2+1$. For $g\in N$, $m'(y^{-1}g)=b(g)^u\,m_u(y^{-1}h(g))$. Since
$\|y_\tau\|=\|y_\tau^{-1}\|\le\|y_\tau^{-1}h_\tau\|\,\|h_\tau^{-1}\|=\|y_\tau^{-1}h_\tau\|\,\|h_\tau\|$ for $h_\tau,y_\tau\in U(S)$ (Part~III, \xlab{p3:subsec:lp-setting}:
$\|g^{-1}\|=\|g\|$), the decay bound of Part~V, \xlab{p5:B2a:lem:clambda}(b) (with $c=M\le500r^3+A$; applied on $U(\operatorname{diag}\varepsilon)$ exactly as in the
proof of (d), and resting like it on Part~III's base item (FJ2), proved there) gives
\[
|m'(y^{-1}g)|\le C_N\prod_\tau\bigl(2/\|y_\tau^{-1}h(g)_\tau\|\bigr)^M\le C_NH_N^{fM}\prod_\tau\bigl(2/\|y_\tau\|\bigr)^M=:k_N(y)\qquad(g\in N),
\]
and $k_N$ is integrable by \xlab{p5:B2a:lem:clambda}(d) and Fubini (the constants $b\ge2000$, $r+L+1\le b^4$ were checked in the proof of (d)). With
$|\Psi|\le\sup|F|$ the integrand of $\Psi'$ is dominated on $N$ by $\sup|F|\,k_N(y)$, and it is jointly continuous in $(y,g)\in G_\infty\times N$.
\emph{Analyticity.} For each $y$, $g\mapsto m'(y^{-1}g)$ is complex analytic on $N$ (left multiplication by $y^{-1}$ is linear and maps $N$ into
$G_\infty\mathsf B\subset U$). By dominated convergence $\Psi'$ is continuous on $N$. On each complex line $z\mapsto g+zE$ through a point of $N$ (a small closed disc
inside $N$) the integral of $\Psi'$ over every triangle vanishes, by Fubini (justified by the domination) and Goursat's theorem for the integrand; by
Morera's theorem $\Psi'$ is holomorphic in each coordinate separately, and being continuous it is complex analytic on $N$ (Osgood's lemma). As $g_0$ was
arbitrary, $\Psi'$ is complex analytic at every point of $G_\infty\mathsf B$. \emph{Equivariance.} For $h\in G_\infty$, $b\in\mathsf B$:
$\Psi'(hb)=d\int\Psi(y)m'(y^{-1}hb)\,dy=b^u\,d\int\Psi(y)m_u(y^{-1}h)\,dy=b^u\Psi(h)$ by $(\ast)$.

So $\Psi'$ is an extension as required: $\bar F$ is holomorphic of weight $u$ at $x$. Inherited: the cited items behind Part~III's base item (FJ2) (proved there; \cref{p6:rem:inherits}(2)) through \xlab{p5:B2a:lem:clambda}(b), and the item (DSc) of \xlab{p3:prop:dsanalytic}(e), proved in Part~III, \xlab{p3:gf:sutou}(vii) (Steps~1--3).
(HD1) of \cref{p6:gf:hds:base} is proved in Part~VI.
\end{proof}

\emph{Idea of the proof.} With $\lambda^\circ=\lambda(u^\circ)$ and $\psi=F\sum_ic_i\Fnat_i$, the integral in (b) is a non-zero multiple of $y(x)$,
where $y=R(e_{-\lambda^\circ})\psi$ is a cusp form of type $e_{-\lambda^\circ}$ and level $K(\varpi^2)$. The hypothesis of \cref{p6:sl:thm:separation} says that
the theta lifts of $\psi$ to $U(V^\circ)$ with the letter polynomials as archimedean data vanish at the class representatives; since the letter
polynomials span a space stable under $U(V^\circ)(\R)$, these lifts vanish everywhere. The highest letter polynomial $Q_0$ has the Fock coefficient
$\|Q_0\|^2m_{u^\circ}$, so it is fixed by the projection $\Wrep(e_{\lambda^\circ},1)$, and the lift of $y$ with datum $Q_0$ equals that of $\psi$, which is $0$.
Rallis's injectivity for the pair $(W_j,V^\circ)$ ($\rk V^\circ>2r$) gives $y=0$.

\subsubsection*{Setting}
$W_j=I_\varepsilon$ (rank $r$, signs of \xlab{p3:def:Yj}(d)), $G=U(W_j)(\bbA)$, $G_\infty$, $o$, $u$, $u^\circ$ as in \cref{p6:gf:peak:def}; $V^\circ=I_{N^\circ}$ of rank
$n'=t-9m-1$ (\cref{p6:gf:con:def:split}), definite, $H=U(V^\circ)$. Since $t=5r$ and $r\ge7m$ (Part~II, \xlab{def:data}: $\sqrt x\le m\le2\sqrt x$, $r\ge x^5$),
$n'-2r=3r-9m-1>0$. The theta kernel of $(W_j,V^\circ)$ is that of \cref{p6:gf:con:def:thetacirc}: characters $a=\chi_W=\upsilon_1^{r_-}$ on $\det H$
and $b=\chi_V/\nu''=\upsilon_1^{m/2-j}$ on $\det U(W_j)$ (\cref{p6:def:singlelift}; \cref{p6:gf:ol:def:data}: $\chi_V/\nu''_\vartheta=\upsilon^{3r-e''}$,
$3r-e''=3r-j-\frac{t+k-1}2=\frac m2-j$ as $r=k-1+m$), finite datum $\phi_f=\mathbf 1[X\equiv\iota_z\bmod\varpi^2]$ at the chosen places and the vacuum
elsewhere, archimedean datum a polynomial Fock vector $P$; we write $\theta(g,h;P)=\theta_{P\phi^0_\infty\otimes\phi_f}(g,h)$ and, for a function $\psi$ on
$\Gamma_{W_j}\backslash G$, $\theta_P\psi(h)=\int_{[U(W_j)]}\psi(g)\theta(g,h;P)\,dg$. The \emph{letter polynomials} are $\mathcal P=\{P^-(v):v\in W_{\mu^-}\}$
(\cref{p6:gf:con:def:thetacirc}; $P^-$ is conjugate-linear, so $\mathcal P$ is a complex vector space). $\Wrep_\infty$ is the archimedean Weil
representation of the pair with these characters (Part~III, \xlab{p3:lem:weilformulas}(W4)); it is unitary on the Fock space (Part~III, (F1) of
\xlab{p3:gf:fockinputs}, proved in Part~III).

Put $\lambda^\circ=\lambda(u^\circ)=(\lambda(u^\circ)_\tau)_\tau$ (proof of \cref{p6:sl:lem:inputs}(d)) and $\lambda=-\lambda^\circ$. By \cref{p6:gf:peak:weights} and the
proof of (d), $\lambda^\circ$ (hence $\lambda$) has the large gap with excess $A=74000fr^3\ge10r^5$ for the signs of $W_j$; so Part~III's results on forms of
type apply to $e_\lambda$ (\xlab{p3:prop:typeiscusp}, \xlab{p3:prop:dsfacts}). By definition $m_{u^\circ}=c_{\lambda^\circ}$, and by \xlab{p3:prop:dsanalytic}(e)
and \xlab{p3:prop:dsfacts}(e), with $d=d_\lambda=d_{\lambda^\circ}$,
\[
e_\lambda=d\,\overline{c_\lambda}=d\,c_{\lambda^\circ}=d\,m_{u^\circ},\qquad \check e_\lambda(x):=e_\lambda(x^{-1})=\overline{e_\lambda(x)}=e_{\lambda^\circ}(x).
\tag{R0}
\]

\begin{lemma}[\AnalysisTag{REP}\enspace the coefficient of the highest letter polynomial]\label{p6:gf:rep:coeff}
There is $v_0\in W_{\mu^-}$ such that $Q_0=P^-(v_0)\neq0$ and $\langle Q_0,\Wrep_\infty(h,1)Q_0\rangle=\|Q_0\|^2\,m_{u^\circ}(h)$ for all $h\in G_\infty$.
\end{lemma}
\begin{lemma}[\AnalysisTag{REP}\enspace torus weight of the letter polynomials; the orientation]\label{p6:gf:rep:torus}
Let $T_\infty\subset G_\infty$ be the diagonal torus. For every $v\in W_{\mu^-}$ and $t=(t_\tau)\in T_\infty$, $\Wrep_\infty(t,1)P^-(v)=t^{u^\circ}P^-(v)$, where
$t^{u^\circ}=\prod_\tau\prod_i(t_\tau)_{ii}^{u^\circ_{\tau,i}}$. Consequently, for $Q_0\in\mathcal P$, the coefficient $\phi(h)=\langle Q_0,\Wrep_\infty(h,1)Q_0\rangle$ satisfies
$\phi(ht)=t^{u^\circ}\phi(h)$ and $\phi(th)=t^{u^\circ}\phi(h)$, while $h\mapsto\langle\Wrep_\infty(h,1)Q_0,Q_0\rangle=\overline{\phi(h)}$ has the right torus factor $t^{-u^\circ}$.
\end{lemma}
\begin{proof}
The Fock variables of $(W_j,V^\circ)$ at $\tau$ form an $n'\times r$ matrix (rows: the basis of $V^\circ$, all of sign $+1$; columns: the basis of $W_j$), and the variable
in row $a$ and column $c$ has sign $\eta_{ac}=\varepsilon_c$. By the diagonal part of (F1) (\xlab{p3:gf:fockinputs}, proved in Part~III; its sign agrees with Part~III's normalisation
(B2), \xlab{p3:gf:rem:torusweights}) and the twist $b(\det g)^{-1}$, $b=\upsilon_1^{m/2-j}$ of weight $\frac m2-j$, the element $t$ multiplies a polynomial vector that is homogeneous of
degree $\deg_c$ in the variables of each column $c$ by $\prod_\tau\prod_c(t_\tau)_{cc}^{e_c}$ with
\[
e_c=-\deg_c-(\tfrac m2-j)\ \ (\varepsilon_c=1),\qquad e_c=\deg_c+n'-(\tfrac m2-j)\ \ (\varepsilon_c=-1)
\]
($-\deg$ on a variable of sign $+1$, $\deg+1$ per variable-row of sign $-1$, $n'$ rows). $P^-(v)=\ell^{N^\circ}_{\kappa^-}(\bar v)(X^-_{N^\circ})$ involves only the negative columns
(\cref{p6:gf:con:def:fockpoly}), and every $b_i(X^-)$ in it is a product, over the columns of the diagram $\kappa^-_\tau$, of minors in the leading columns of $X^-_\tau$; column $h'$ of
$X^-_\tau$ is the negative vector numbered $r-1-h'$, and it lies in the minor of a column of height $h$ iff $h>h'$. So $P^-(v)$ has degree $0$ in each positive column and
degree $\sum_{h>r-1-i}\kappa^-_\tau(h)$ in the negative column numbered $i$, for every $v$. Since $m$ is even and $\kappa^-_\tau(h)=0$ for $h\ge r$ (\cref{p6:gf:con:lem:muminush};
$r<n'=\rk V^\circ$), $e=u^\circ_\tau$ (\cref{p6:gf:peak:def}). The rest follows from unitarity (F1) and the conjugate-linearity of $\langle\cdot,\cdot\rangle$ in the first slot:
$\phi(ht)=\langle Q_0,\Wrep_\infty(h,1)t^{u^\circ}Q_0\rangle$, $\phi(th)=\langle\Wrep_\infty(t^{-1},1)Q_0,\Wrep_\infty(h,1)Q_0\rangle=\overline{t^{-u^\circ}}\phi(h)=t^{u^\circ}\phi(h)$ ($|t^{u^\circ}|=1$).
\end{proof}
\noindent\emph{The orientation.} A function holomorphic of weight $w$ satisfies $\Phi(xt)=t^w\Phi(x)$ (proof of (d), ``right torus''). By \cref{p6:gf:rep:torus}, only the
orientation $\langle Q_0,\Wrep_\infty(h,1)Q_0\rangle$ (the vector acted on in the second slot) can be holomorphic of weight $u^\circ$; $\langle\Wrep_\infty(h,1)Q_0,Q_0\rangle$ has the right
torus factor $t^{-u^\circ}$, and $-u^\circ$ has negative gap, so it is not of the form $t^w$ for a weight $w$ with positive gap. This is the orientation of \cref{p6:gf:rep:coeff}
and of the formal proof.

\begin{proof}[Proof of \cref{p6:gf:rep:coeff}, given \cref{p6:gf:rep:H} below]
Let $v_0\neq0$ and $Q_0$ be as in \cref{p6:gf:rep:H}, and $\phi(h)=\langle Q_0,\Wrep_\infty(h,1)Q_0\rangle$; $\phi$ is continuous ($\Wrep_\infty$ is a continuous unitary representation, (F1)), holomorphic of weight
$u^\circ$ by \cref{p6:gf:rep:H}, and $u^\circ$ is dominant with gap $300n_*$ (\cref{p6:gf:peak:weights}), so (HD2) of \cref{p6:gf:hds:base} applies (as in the proof of (d)). By \cref{p6:gf:rep:torus},
$\phi(t_\theta h)=t_\theta^{\,u^\circ}\phi(h)=e^{2\pi i\langle o,u^\circ\rangle\theta}\phi(h)$, so the circle mean of (HD2) is $\phi(h)$: $\phi(h)=\phi(1)m_{u^\circ}(h)=\|Q_0\|^2m_{u^\circ}(h)$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace (H): the letter polynomials are holomorphic Fock vectors]\label{p6:gf:rep:H}
Let $v_0\in W_{\mu^-}$, $v_0\neq0$ \textup{(}for instance the highest vector of $\mu^-$\textup{)}, and $Q_0=P^-(v_0)$. Then $Q_0\neq0$, and $h\mapsto\langle Q_0,\Wrep_\infty(h,1)Q_0\rangle$ is
continuous and holomorphic of weight $u^\circ$ \textup{(}\cref{p6:gf:peak:def}; in the sense of the proof of \cref{p6:sl:lem:inputs}\textup{(d)}\textup{)} on $G_\infty$.
\end{lemma}
\begin{proof}
\emph{$Q_0\neq0$.} $P^-(v_0)=\ell^{N^\circ}_{\kappa^-}(\bar v_0)(X^-_{N^\circ})=\sum_\iota(G\bar v_0)_\iota\,b_\iota(X^-_{N^\circ})$ (\cref{p6:gf:con:def:fockpoly}, letter polynomials). The heights of $\kappa^-_\tau$ are
$\le r_-$, the number of columns of $X^-_\tau$, and $<\#N^\circ$ (\cref{p6:gf:con:lem:muminush}), so the $b_\iota$ are linearly independent functions of $X^-_{N^\circ}$ (they are the standard
basis of $D^{N^\circ}_{\kappa^-}$, Part~III, \xlab{p3:def:algform}, and the minors only see the leading $r_-$ columns); $G$ is positive definite and $\bar v_0\neq0$. So $Q_0\neq0$. (For $j=m$,
$\mu^-=0$ and $Q_0$ is a non-zero constant.)

\emph{The raising operators.} Work at one place $\tau$. In the pair $(W_j,V^\circ)$ the columns are the basis of $W_j$ and the rows the basis of the positive definite $V^\circ$, so
$x_{rc}$ has the sign $\varepsilon_c$; the character on $\det U(W_j)$ is $b=\upsilon_1^{m/2-j}$, of weight $\mathrm w_b=\frac m2-j$ (\cref{p6:gf:con:def:thetacirc}; proof of
\cref{p6:gf:rep:torus}), and $n'=\rk V^\circ$. By (F1) of \xlab{p3:gf:fockinputs} (proved in Part~III), $d\Wrep(E_{ab})=-\sum_rB_{ra}A_{rb}+(n'-\mathrm w_b)\delta_{ab}$. Let $F=b_\iota(X^-_{N^\circ,\tau})$,
one term of $Q_0$ at $\tau$: a product of minors of $X^-_\tau$ in rows of $V^\circ$ and in leading columns, a column of height $h'$ of $\kappa^-_\tau$ giving a minor in the columns
$0,\dots,h'-1$ of $X^-_\tau$, i.e.\ in the negative basis vectors numbered $r-1,\dots,r-h'$ (\cref{p6:gf:con:def:fockpoly}: column $h$ of $X^-_\tau$ is the negative vector
numbered $r-1-h$). $F$ involves only variables of negative columns, for which $A_{rc}=-\partial_{rc}$, $B_{rc}=x_{rc}$; for a positive column $A=x$, $B=\partial$.
\begin{itemize}
\item $a,b$ negative: $d\Wrep(E_{ab})F=\sum_rx_{ra}\partial_{rb}F+(n'-\mathrm w_b)\delta_{ab}F$. The derivation $\sum_rx_{ra}\partial_{rb}$ replaces, in each minor containing the
 column $b$, the column $b$ by the column $a$. If $o_a<o_b$, then $a$ has the larger number (\cref{p6:gf:peak:def}: within a sign, by decreasing number), i.e.\ $a$ is an
 \emph{earlier} column of $X^-_\tau$ than $b$; a leading-column minor containing $b$ then contains $a$, and the new minor has two equal columns. So $d\Wrep(E_{ab})F=0$ for $o_a<o_b$,
 and $d\Wrep(E_{aa})F=(\deg_a+n'-\mathrm w_b)F$ (Euler), $\deg_a$ the degree of $F$ in the column $a$.
\item $a$ positive, $b$ negative: $d\Wrep(E_{ab})F=\sum_r\partial_{ra}\partial_{rb}F=0$ ($F$ has no variable in a positive column).
\item $a,b$ positive: $d\Wrep(E_{ab})F=-\sum_r\partial_{ra}x_{rb}F+(n'-\mathrm w_b)\delta_{ab}F=-\mathrm w_b\delta_{ab}F$.
\end{itemize}
The diagonal eigenvalues are those computed in the proof of \cref{p6:gf:rep:torus} ($\deg_a=\sum_{h>r-1-a}\kappa^-_\tau(h)$ for the negative vector numbered $a$, the same for every
$\iota$), which equal $u^\circ_{\tau,a}$. Hence each term of $Q_0$ satisfies the hypothesis of \cref{p6:gf:hf:cor}(a) with $\mu=u^\circ$, for the action $h\mapsto\Wrep_\infty(h,1)$ of
$G_\infty$ and the order $o$. The form $w\mapsto\langle Q_0,w\rangle$ is continuous on the Banach space $X_\infty$ (Part~III, \xlab{p3:lem:moderate}(a): $X_\infty$ embeds continuously in
the Fock space). By \cref{p6:gf:hf:cor}(a), applied to each term and summed, $h\mapsto\langle Q_0,\Wrep_\infty(h,1)Q_0\rangle$ is holomorphic of weight $u^\circ$; it is continuous because
$\Wrep_\infty$ is a strongly continuous unitary representation ((F1)).
\end{proof}
\noindent In particular \cref{p6:gf:rep:coeff} holds for every non-zero $v_0\in W_{\mu^-}$, with the proof given above it. The weight check that the reversed order of the columns of $X^-$
(\cref{p6:gf:con:def:fockpoly}) matches the order $o$ is the first item of the proof: the raising operators for $o$ move a column to an \emph{earlier} column of $X^-$.
\emph{Dependencies.} (F1) (proved in the proof of Part~III, \xlab{p3:gf:fockinputs}; also Step~3 of its proof, through \cref{p6:gf:hf:cor}), \xlab{p3:lem:moderate}(a), \xlab{p3:def:algform}; \cref{p6:gf:hf:lem,p6:gf:hf:cor}.
No new open box.
 
\begin{remark}[(M1)--(M3) for the pair $(W_j,V^\circ)$; background]\label{p6:gf:rep:rem:M}
No proof uses (M1)--(M3) for this pair (\cref{p6:gf:rep:H} is proved directly); we record what holds, as background. Take the source parameter $\lambda=-\lambda^\circ$ on
$W_j$ ($n=r$, signs $\varepsilon$, $p$ positive and $q=r-p$ negative indices) and the weights $\mathrm w_a=r_-=m-j$, $\mathrm w_b=\frac m2-j$; put $t'=n'-r$. By the
definition of $\lambda(u^\circ)$ and \cref{p6:gf:peak:def}, for $\varepsilon_c=1$: $\xi_c=-\lambda^\circ_c-\mathrm w_b+\frac{n'}2=\frac{t'-1}2+\varrho(c)$, and these are the
$p$ numbers $\frac{t'+1}2,\dots,\frac{t'-1}2+p$; for $\varepsilon_c=-1$, with $\varrho(c)=p+\varrho'$ and $S_c=\sum_{r-1-c<h<n'}\kappa^-_\tau(h)\ge0$:
$\xi_c=-\frac{t'+1}2-(q-\varrho')-S_c\le-\frac{t'+1}2$. So the $\xi_c$ are distinct (the $\lambda^\circ_c$ are), lie outside $[t']$, are positive exactly at the
positive indices of $W_j$, and (M3) holds for the definite $V^\circ$ (positive entries keep the sign $+$, negative ones move to $+$). Defining
$\lambda'_\circ$ by (M2), $\lambda'_\circ=(\xi\sqcup[t'])+\mathrm w_a-\frac r2$ (entries distinct, in $\frac{n'-1}2+\Z$ as $r$ is odd and $n'$ even), (M1) holds: the source
gap is that of $\lambda^\circ$, and $V^\circ$ is definite. What is \emph{not} checked is that $\lambda'_\circ$ is the parameter of the $U(V^\circ)(\R)$-type of $Q_0$
(the weight $\mu^-$ in Part~III's conventions for the conjugate action), i.e.\ that $Q_0$ is a joint harmonic for $(\lambda,\lambda'_\circ)$.
\end{remark}

\begin{lemma}[\NumberTag{AUT}\enspace inputs on $\psi$]\label{p6:gf:rep:psi}
Let $F\in\cG(W_j)$, $c_i\in\C$ and $\psi=F\sum_ic_i\Fnat_i$. Then $\psi$ is continuous, left $\Gamma_{W_j}$-invariant and right invariant under
$K(\varpi^2)=\{k\in K_0:k\equiv1\bmod\varpi^2\}$, and for every $N$ there is $C_N$ with $|\psi(g)|\le C_N\mathrm{ht}(g)^{-N}$; in particular $\psi$ is bounded.
\end{lemma}
\begin{proof}
$F$ is a cusp form of type $e_\varsigma$ and level $K(\pi_M)\supset K(\varpi^2)$, rapidly decreasing (\xlab{p3:prop:typeiscusp}). $\Fnat_i$ is the integral of
\cref{p6:gf:ol:def:data} of the rapidly decreasing carrier against a theta kernel; by \xlab{p3:lem:moderate}(b) the kernel is at most
$C(\mathrm{ht}(x)\mathrm{ht}(g'_i))^A$, and $\mathrm{ht}(g'_i)\le C'\mathrm{ht}(g)$ ($g'_i=(g,1,1,h^\flat_i)$, $h^\flat_i$ fixed), so $\Fnat_i$ is continuous (dominated convergence) with
$|\Fnat_i(g)|\le C''\mathrm{ht}(g)^A$; left invariance is (W2). Hence the bounds.

\emph{Right invariance of $\Fnat_i$ under $K(\varpi^2)$.} Let $k\in K(\varpi^2)$ and $k'=(k,1,1,1)\in U(W')(\bbA_f)$, block diagonal
for $W'=W_j\oplus I_j^-\oplus I_{3m-j}\oplus W^\flat$; then $k'\in K_0(W')$ (the frame of $W'$ is block diagonal) and $k'\equiv1\bmod\varpi^2$. As
$(gk,1,1,h^\flat)=g'_i\,k'$, \cref{p6:gf:ol:lem:laws}(d), applied to $\theta^{S,W'}_{\upsilon^m,\kappa^\flat}$ with $\mathfrak m=\varpi^2$, the element $1\in K_0(S)$ and $k'\in K_0(W')$, gives
$\theta^{S,W'}_{\upsilon^m,\kappa^\flat}[\psi_\Lambda,P_i](x,g'_ik')=\chi_a(\det\bar k')\,\theta^{S,W'}_{\upsilon^m,\kappa^\flat}[\psi_\Lambda(\bar k'^{-1}\,\cdot\,),P_i](x,g'_i)$; its hypothesis holds because
$\upsilon^m$ and $\kappa^\flat$ have trivial tame parts (\cref{p6:gf:ol:def:data}(D2); $\upsilon$: weight $1$ and trivial tame part on $U(1)$, Part~III, \xlab{p3:lem:upsilon}(b);
$\det k'$ lies in $U(1)(\bbA_f)$ with integral components, where weight and tame part determine the character, \xlab{p3:def:u1char}), and for the same reason $\chi_a=1$. Since $\bar k'=1$, the
datum is unchanged, and integrating against $\varphi^\circ$ gives $\Fnat_i(gk)=\Fnat_i(g)$. ($F$ is right invariant under $K(\pi_M)\supset K(\varpi^2)$.) So $\psi$ is right
$K(\varpi^2)$-invariant.
\end{proof}

\begin{proof}[Proof of \cref{p6:sl:lem:inputs}\textup{(b)}, given \cref{p6:gf:rep:coeff}]
Let $\psi=F\sum_ic_i\Fnat_i$ and $x\in G$. By (R0), $c_{\lambda^\circ}\in L^1(G_\infty)$ (\xlab{p3:prop:dsfacts}(d)) and the boundedness of $\psi$,
\[
\int_{G_\infty}\psi(xh)\,m_{u^\circ}(h)\,dh=d^{-1}\int_{G_\infty}e_\lambda(h)\psi(xh)\,dh=d^{-1}y(x),\qquad y:=R(e_\lambda)\psi .
\]
So it suffices to show $y=0$.

\emph{Step 1: $y$ is a cusp form of type $e_\lambda$.} By \cref{p6:gf:rep:psi} and Part~III, \xlab{p3:lem:convform} (for $W_j$ and $\lambda$, which has the large
gap; $e_\lambda\psi(g\,\cdot)$ is integrable as $\psi$ is bounded), $y\in\cA_\lambda(W_j,K(\varpi^2))$; it is cuspidal, and $\cA_\lambda(W_j,K(\varpi^2))$ is finite
dimensional (\xlab{p3:prop:typeiscusp}).

\emph{Step 2: the lifts of $\psi$ vanish.} Let $h\in H(\bbA)$ and $P\in\mathcal P$. We show $\theta_P\psi(h)=0$. (The integral converges absolutely:
$|\psi\,\theta(\cdot,h;P)|\le C\mathrm{ht}^{A-N}$ by \cref{p6:gf:rep:psi} and \xlab{p3:lem:moderate}(b), and $[U(W_j)]$ has finite volume.) Let $\mathcal C^\circ$ be the
classes of $H$ at level $J(\varpi^2)$, with representatives $g_c$; their stabilisers are trivial (Part~III, \xlab{p3:lem:neatlevel}), so a form $\eta$ on $V^\circ$ of
weight $\mu^-$ and level $J(\varpi^2)$ may take arbitrary values $\eta(g_c)$ (\xlab{p3:lem:classcount}). Taking $\eta$ with $\eta(g_c)=v$ and $\eta(g_{c'})=0$
for $c'\ne c$, the hypothesis of \cref{p6:sl:thm:separation}, multiplied by $c_i$ and summed (each integral converges), gives
$\int_{[U(W_j)]}\psi\,\theta^\circ(\eta)=0$, i.e.\ by \cref{p6:gf:con:def:thetacirc}
\[
\theta_{P^-(v)}\psi(g_c)=0\qquad(c\in\mathcal C^\circ,\ v\in W_{\mu^-}).\tag{R1}
\]
Now write $h_f=\gamma g_ck$ with $\gamma\in\Gamma_{V^\circ}$, $c\in\mathcal C^\circ$, $k\in J(\varpi^2)$ (definition of the class set), and put
$u=\gamma^{-1}h_\infty\in H(\R)$; then $h=\gamma\cdot g_c\cdot k\cdot u$ in $H(\bbA)$ (the archimedean and finite components commute). By (W2),
$\theta(g,h;P)=\theta(g,g_cku;P)$. By (W1) and (W3), $\Wrep(1,k)$ fixes $\phi_f$: $k\equiv1\bmod\varpi^2$ fixes $\mathbf 1[X\equiv\iota_z\bmod\varpi^2]$, the vacuum is
fixed elsewhere, and $a(\det k)=1$ as the tame part of $a=\upsilon_1^{r_-}$ is trivial (\cref{p6:def:singlelift}); and $\Wrep(1,u)$ acts on the archimedean datum
only. Hence $\theta(g,h;P)=\theta(g,g_c;\Wrep_\infty(1,u)P)$. $\mathcal P$ is stable under $\Wrep_\infty(1,u)$, $u\in H(\R)$. Indeed $\mathcal P$ is the span of the $b_\iota(X^-_{N^\circ})$ ($G$ is invertible), finite
dimensional and consisting of smooth vectors ((F1)). The rows are the basis of the positive definite $V^\circ$ and $\chi_W=\upsilon_1^{r_-}$ has weight $r_-$, so by (F1)
of \xlab{p3:gf:fockinputs}, on $P\in\mathcal P$ (variables of the $r_-$ negative columns only, where $A=-\partial$, $B=x$),
$d\Wrep'(E_{ab})P=-\sum_{c\text{ neg}}\partial_{ac}x_{bc}P+r_-\delta_{ab}P=-\sum_{c\text{ neg}}x_{bc}\partial_{ac}P$, a derivation that replaces the row $a$ by the row
$b$. It maps a product of minors in the leading columns of $X^-$ to a sum of such products with other row sets; up to sign these are $b_{\mathbf f}$ for fillings
$\mathbf f$ of $\kappa^-$ (zero if a column has a repeated row), hence in the span of the $b_\iota$ by straightening (Part~III, \xlab{p3:def:algform}). So
$d\Wrep'(Z)\mathcal P\subset\mathcal P$ for complex $Z$, and $\mathcal P$ is stable under the connected group $H(\R)=\prod_\tau U(n')$ by the argument of (R$2''$) in
the proof of \cref{p6:gf:sp:repS}. Since $P'\mapsto\theta_{P'}\psi(g_c)$ is linear, (R1) gives $\theta_P\psi(h)=0$.

\emph{Step 3: from $\psi$ to $y$.} Let $Q_0$ be as in \cref{p6:gf:rep:coeff} and $\Pi=\Wrep_\infty(e_{\lambda^\circ},1)=\int_{G_\infty}e_{\lambda^\circ}(x)\Wrep_\infty(x,1)\,dx$. By
\xlab{p3:prop:dsfacts}(e), applied to the unitary representation $x\mapsto\Wrep_\infty(x,1)$, $\Pi$ is an orthogonal projection. By \cref{p6:gf:rep:coeff} and
$e_{\lambda^\circ}=d\,\overline{c_{\lambda^\circ}}$,
\[
\langle Q_0,\Pi Q_0\rangle=d\int\overline{c_{\lambda^\circ}(x)}\,\|Q_0\|^2c_{\lambda^\circ}(x)\,dx=\|Q_0\|^2 ,
\]
so $\|Q_0-\Pi Q_0\|^2=\|Q_0\|^2-\langle Q_0,\Pi Q_0\rangle=0$: $\Pi Q_0=Q_0$. Now, for $h\in H(\bbA)$, by Fubini and the substitution $g\mapsto gx^{-1}$ in $[U(W_j)]$,
\begin{equation*}
    \begin{aligned}
\theta_{Q_0}y(h) &= \int_{[U(W_j)]}\int_{G_\infty}e_\lambda(x)\psi(gx)\theta(g,h;Q_0)\,dx\,dg \\
&=\int_{[U(W_j)]}\psi(g)\int_{G_\infty}e_\lambda(x)\,\theta(g,h;\Wrep_\infty(x^{-1},1)Q_0)\,dx\,dg ,
    \end{aligned}
\end{equation*}
using (W1). The inner integral is $\theta(g,h;\Wrep_\infty(\check e_\lambda,1)Q_0)=\theta(g,h;\Pi Q_0)$ by (R0) and the continuity of the theta functional on the
Banach space $X_\infty$ of \xlab{p3:lem:moderate}: the integral $\int\check e_\lambda(x)\Wrep_\infty(x,1)Q_0\,dx$ converges in $X_\infty$ since
$\|\Wrep_\infty(x,1)Q_0\|_1\le C_0\|x\|^{rn'}\|Q_0\|_1$ (\xlab{p3:lem:moderate}(a)) and $\int|e_\lambda(x)|\,\|x\|^{rn'}dx<\infty$ (\xlab{p3:prop:dsfacts}(d):
$rn'\le5r^2\le A+1$). The same bounds and \xlab{p3:lem:moderate}(b) give
$\int\!\!\int|e_\lambda(x)||\psi(g)||\theta(gx^{-1},h;Q_0)|\le C\int|e_\lambda(x)|\|x\|^{rn'}dx\int_{[U(W_j)]}|\psi|\mathrm{ht}^A<\infty$, which justifies Fubini. Hence
$\theta_{Q_0}y=\theta_{\Pi Q_0}\psi=\theta_{Q_0}\psi=0$ by Step~2 ($Q_0\in\mathcal P$).

\emph{Step 4: Rallis's injectivity.} We apply \cref{p6:ch:thm:rallis}(ii) to $S=W_j$, $T=V^\circ$ ($n'>2r$), the space $\mathcal A=\cA_\lambda(W_j,K(\varpi^2))$
(cusp forms, finite dimensional, Step~1) and the datum $\varphi=Q_0\phi^0_\infty\otimes\phi_f$, with $S_0$ the places of $E^+$ below the chosen places and
$J_{S_0}=\prod_{w}K(w^2)$. Its hypotheses: \emph{(sharpness)} at $v=w\bar w$ the datum is the characteristic function of $x_0+\varpi_w^2M_{n'\times r}(\cO_w)$
($\iota_z$ in the model (Sp), rows ordered with $z(R)$ first); by the variant of \cref{p6:ch:lem:masses}(a) stated after it ($b=2$) it is sharp for $K(w^2)$
provided $\alpha_w=\chi_b^{-1}$, $\chi_b(x)=b(x/\bar x)\upsilon(x)^{-n'}$, is trivial on $1+\varpi_w^2\cO_w$. As $b=\upsilon_1^{m/2-j}$, $\chi_b(x)=\upsilon(x)^{m/2-j-n'}\upsilon(\bar x)^{j-m/2}$;
for $x\in\cO_w^\times$ (placed at $w$) both $\upsilon(x)$ and $\upsilon(\bar x)$ are $1$, since $\upsilon$ is trivial on $\widehat\cO_E^\times$ (Part~III, \xlab{p3:def:weildata}(c)(ii):
$\upsilon=S$ on the ideles with unit finite part). \emph{(Invariance)} the forms of $\mathcal A$ are invariant under $J_{S_0}\times K^{S_0}$. \emph{(Archimedean factor)} the proof
of \cref{p6:ch:thm:rallis} uses the archimedean datum only through the conclusion of \cref{p6:ch:lem:arch}: $\int_{G_\infty}k(g)\langle f',R(g)f\rangle\,dg=A_\infty\langle f',f\rangle$
with $A_\infty\neq0$, where $k(g)=\langle Q_0,\Wrep_\infty(g,1)Q_0\rangle$; the proof of \cref{p6:ch:thm:rallis}(i) applies it to $f'$ and the form $R(g_f)f$, which is of type
$e_\lambda$ but in general not of level $K(\varpi^2)$. Here this holds directly for all forms $F,F'$ of type $e_\lambda$ on $W_j$ (of any levels): by \cref{p6:gf:rep:coeff} and (R0),
$k=\|Q_0\|^2c_{\lambda^\circ}=\|Q_0\|^2d^{-1}e_\lambda$, which is continuous and integrable; $|\langle F',R(g)F\rangle|\le\|F'\|\|F\|$, so Fubini applies and
\[
\int_{G_\infty}k(g)\langle F',R(g)F\rangle\,dg=\|Q_0\|^2d^{-1}\langle F',R(e_\lambda)F\rangle=\|Q_0\|^2d^{-1}\langle F',F\rangle ,
\]
by the type equation of $F$ (\xlab{p3:def:typeform}(iii)); so $A_\infty=\|Q_0\|^2/d>0$. (\Cref{p6:ch:lem:arch} itself, which asks for (M1)--(M3), is not used.) The
remaining ingredients of \cref{p6:ch:thm:rallis}, the doubling identity \cref{p6:ch:prop:doubling} and the truncation \cref{p6:ch:lem:truncation}, hold for every pair with $n'>2n$ ($n'\ge2n+1$), all Schwartz--Bruhat data and forms of a type with the large gap, as here. Hence $\theta_\varphi$ is injective on $\mathcal A$. By Step~3, $\theta_\varphi y=\theta_{Q_0}y=0$, so $y=0$.
\end{proof}

\emph{Dependencies.} \Cref{p6:gf:rep:H} (with (F1), proved in Part~III, and \cref{p6:gf:hf:cor}); (HD2) (proved in Part~VI); through
\cref{p6:ch:thm:rallis}: the doubling input (Db) (Part~III, \xlab{p3:lem:doubling}(b), proved) and (Sp) (base item (B5), \xlab{p3:gf:lem:splitplace}, proved), with the base items
(B1)--(B5) of \xlab{p3:gf:lem:base}, and \cref{p6:ch:lem:truncation} (proved; the unimodular lattice step rests on Part~III's \xlab{p3:gf:lem:hermbasis}); the item (DSc) of \xlab{p3:prop:dsanalytic}(e), proved in Part~III, \xlab{p3:gf:sutou}(vii), and, through \xlab{p3:prop:typeiscusp}, Wallach's theorem (\xlab{p3:prop:cuspidal}, Step~2, cited there from an opened source) and the rapid decay of forms of type $e_\lambda$ (proved in Part~III without Siegel sets, \xlab{p3:gf:siegel:decay}); through \cref{p6:ch:thm:rallis}, Borel's fundamental sets used in Step~2 of the proof of \cref{p6:ch:prop:doubling} (\cite[Thm.~4.5]{Borel1963}, opened, proved there; with \xlab{p3:gf:siegel:decay}); unitarity of the Fock model (F1) (proved in Part~III). \Cref{p6:ch:lem:arch} and \xlab{p3:lem:edge} are not used.

\emph{Idea of the proof.} Fix a peak $g_1$ of the carrier $\varphi^\circ$ on $U(S)$, $S$ of signature $(2m,m)$; it lies away from the cusps. For a
datum $\Psi$ modulo $\varpi^2$ the integral over the real points $h'$ of $U(S)$ of $\varphi^\circ(g_1h')$ times the theta kernel of $(S,W_j\oplus I_j^-\oplus I_{3m-j})$
with the polynomial $P$ of the construction, times the basic coefficient $m_{u_1}$, is a combination of the $\Fnat_i$ (the factor $W^\flat$ of the
construction is there to make this true: it reproduces the real integral at $g_1$ from integrals over $[U(S)]$). At a point $x$ away from the cusps, $\Psi$
can be chosen so that the theta kernel at $(g_1h',xh)$ is within $b^{-20n_*}(|h'||h|)^{6n_*}$ of the Fock matrix coefficient $c_P(h',h)$ (sparse theta sums).
Replacing the kernel by $c_P$ gives $K_0$, and $K_0(1)$ is $\varphi^\circ(g_1)c_P(1,1)J_{u_3}\neq0$ by the reproducing property.

\subsubsection*{Setting}
Notation of \cref{p6:gf:ol:def:data}: $S=I_{2m}\oplus I_m^-$, $W'=W_j\oplus I_j^-\oplus I_{3m-j}\oplus W^\flat$, $N''=\rk W'=r+9m+1$, the characters $\upsilon^m$ and
$\kappa^\flat$ (weights $m$ and $m-\#\iota_\tau$ at $\tau$, trivial tame parts, (D2) and \cref{p6:gf:ol:lem:columns}), the carrier $\varphi^\circ$, the column sets $\iota_\tau$
and column numbers $c_h(\tau)$, and the choices $i=(\Lambda,h^\flat,\rho)$. Put
\[
\widetilde W=W_j\oplus I_j^-\oplus I_{3m-j}\quad(\rk\widetilde W=r+3m),\qquad W'=\widetilde W\oplus W^\flat,
\]
and $\iota(g)=(g,1,1)\in U(\widetilde W)(\bbA)$ for $g\in U(W_j)(\bbA)$ (the same at the real points). $G_{S,\infty}=U(S)(E^+\otimes\R)$, with $|h|$ the largest operator norm of the
components and the Haar measure of Part~III as for $W_j$; $\lambda^S_1$, $\lambda^{\widetilde W}_1$ are the first minima (cut at $1$) of \xlab{p3:gf:latticegen} for $S$ and
$\widetilde W$, and $\lambda_1=\lambda^{W_j}_1$.
\begin{itemize}
\item \emph{Polynomials.} In the Fock variables of $(S,\widetilde W)$ (notation of \cref{p6:gf:ol:lem:matched}),
 $P=\prod_\tau\det(y^{--}_\tau)^{\#\iota_\tau+N''+m}\prod_\tau\prod_{h<r_+}\det(y_{\tau,h})^{c_h(\tau)}$; in those of $(S,W^\flat)$,
 $$Q_{h^\flat,\rho}=\prod_\tau\prod_{l<\Delta'}\det(\tau(Y_{h^\flat})_{\rho_{\tau,l}}\,y^\flat_\tau).$$
 By \cref{p6:gf:ol:lem:matched}, $P_i=\pm P\,Q_{h^\flat,\rho}$ for $i=(\Lambda,h^\flat,\rho)$,
 the sign depending only on the listing.
\item \emph{Kernel and coefficient.} For $\Psi$ on $M_{(r+3m)\times3m}(\cO_E/\varpi^2)$ (rows: the basis of $\widetilde W$; columns: that of $S$),
 $\theta[\Psi](x,y)=\theta^{S,\widetilde W}_{\upsilon^m,\kappa^\flat}[\Psi\bmod\varpi^2,P](x,y)$ ($x\in U(S)(\bbA)$, $y\in U(\widetilde W)(\bbA)$), and
 $c_P(h',h)=\langle v_P,\Wrep_\infty(h',h)v_P\rangle$ for real points $h'$ of $U(S)$, $h$ of $U(\widetilde W)$, where $v_P$ is the polynomial Fock vector of $P$ and
 $\Wrep_\infty$ the archimedean Weil representation of the pair with these characters (Part~III, \xlab{p3:lem:weilformulas}(W4); inner product conjugate-linear
 in the first variable, the distinguished vector in the second slot as in \cref{p6:gf:rep:coeff}).
\item \emph{Order and weights on $S$.} $o_S$ is a fixed order of the basis of $S$ with the $2m$ positive vectors first; for integers $a,b$, $(a;b)$ is the weight with
 entry $a$ at the positive and $b$ at the negative indices of $S$, the same at every $\tau$ unless indexed by $\tau$. With $\Delta'=r^8-\frac{t+1}2$ ((D5)):
 \[
 u_1=(-\Delta';\,6m+1),\qquad u_{2,\tau}=(\Delta';\,\#\iota_\tau+r+2m),\qquad u_{3,\tau}=(0;\,\#\iota_\tau+N''+2m),\qquad u_{\varphi}=(0;\,3m).
 \]
 ``Holomorphic of weight $w$'', $m_w$ and $J_w=\int|m_w|^2$ on $G_{S,\infty}$ are defined as in the proof of \cref{p6:sl:lem:inputs}(d) with $W_j$, $o$ replaced
 by $S$, $o_S$.
\end{itemize}

\begin{lemma}[\AnalysisTag{REP}\enspace weights on $S$]\label{p6:gf:sp:weights}
$u_1,u_{2,\tau},u_{3,\tau},u_\varphi$ are dominant for $o_S$; $u_1,u_{2,\tau},u_{3,\tau}$ have gap at least $300n_*$; the entries of $u_1$ and $u_{3,\tau}$ have modulus at most
$B=5b$; and $u_1+u_{2,\tau}+u_\varphi=u_{3,\tau}$.
\end{lemma}
\begin{proof}
Each weight is constant on the positive and on the negative indices, so it is dominant for any order. The sum: $-\Delta'+\Delta'+0=0$ and
$(6m+1)+(\#\iota_\tau+r+2m)+3m=\#\iota_\tau+(r+9m+1)+2m$. Gaps: as in \cref{p6:gf:peak:weights}, $\Delta'\ge r^8-3r\ge300n_*$, so $u_1$ has gap $6m+1+\Delta'$ and
$u_{3,\tau}$ gap $\#\iota_\tau+N''+2m\ge\Delta'$ (as $\#\iota_\tau\ge\Delta'$, the $c_h(\tau)$ being numbers of columns), both $\ge300n_*$. For $u_{2,\tau}$ the gap is
$\#\iota_\tau-\Delta'+r+2m$; by \cref{p6:gf:ol:lem:columns} $\#\iota_\tau=\kappa_j(\tau)-e''$ with
$\kappa_j(\tau)\ge\kappa(\tau)\ge4r^{16}$ (Part~II, \xlab{lem:data-basic}(g)) and $e''=j+\frac{t+k-1}2\le4r$, so the gap is at least $4r^{16}-r^8-4r\ge300n_*$.
Sizes: $\Delta'\le r^8$ and $6m+1\le r$; $\#\iota_\tau+N''+2m\le\kappa_j(\tau)+r+11m+1\le\kappa(\tau)+m\Delta+2r\le b+2r^9+2r\le5b$ ($\kappa(\tau)\le b$,
\xlab{lem:data-basic}(a); $r^9\le b^{1/2}$ as in \cref{p6:gf:peak:weights}).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace (d) on $S$]\label{p6:gf:sp:dS}
The statements of \cref{p6:sl:lem:inputs}(d) hold on $G_{S,\infty}$ for weights of $S$ that are dominant for $o_S$ with gap $300n_*$ and entries at most $B$: for such
$w,w'$, $J_w\in(0,\infty)$; if $K$ is measurable with $|K(h)|\le C|h|^N$, $N\le6n_*$, then $Km_{w'}$ is integrable and $|\int Km_{w'}|\le CB^{7n_*}J_w$; products of
holomorphic functions of weights $w_1,w_2$ are holomorphic of weight $w_1+w_2$; and $\int\Psi\,\overline{m_w}=J_w\Psi(1)$ for $\Psi$ continuous, holomorphic of weight $w$,
with $\Psi\overline{m_w}$ integrable. For the second and fourth statements the gap condition is needed only for $w$, $w'$; the entries bound only for $w$.
The statements (HD1), (HD2) of \cref{p6:gf:hds:base} hold on $G_{S,\infty}$ for such $w$ (order $o_S$).
\end{lemma}
\begin{proof}
The proof of \cref{p6:sl:lem:inputs}(d) uses of $W_j$ only that $G_\infty=\prod_\tau U(\operatorname{diag}\varepsilon)$ with its Haar measure, that the rank is at most
$r$ (the rank enters only through upper bounds: $M=8r^2+1$, $d_\lambda\le L^{r^2/2}$, $1+61fr^2\le n_*$), and (HD1), (HD2) of \cref{p6:gf:hds:base},
which are statements about $\prod_\tau U(p,q)$ for any signs and order with the positive vectors first. With $S$ ($\rk S=3m\le r$, signs $(+^{2m},-^m)$, order $o_S$) in place of
$W_j$ the same proof applies word for word; $w'$ enters only through $d_{\lambda(w')}\ge1$ and the tail bound, $w$ through $d_{\lambda(w)}\le B^{r^2}$.
Part~V's \xlab{p5:B2a:prop:HC} and \xlab{p5:B2a:lem:clambda}, used in that proof, are stated for $U(k+\varrho,\varrho+1)$ of rank $k+2\varrho+1$; $U(2m,m)$ is of this form with
$(k,\varrho)=(m+1,m-1)$, rank $3m\le r$, and all their hypotheses and constants are monotone in the rank.
\end{proof}

The following lemma turns the infinitesimal statement ``$v$ is a highest vector of weight $w$ for the triangular group $\mathsf B$'' into holomorphy of weight $w$
in the sense of the proof of (d) of \cref{p6:gf:hds:base}; it is used for the carrier, for the coefficient $c_P$ and for the reproducing formula on $(S,W^\flat)$.
Let $\varepsilon\in\{\pm1\}^n$, $G=\prod_{\tau\in\Phi}U(\operatorname{diag}\varepsilon)$ with Lie algebra $\mathfrak g=\prod_\tau\mathfrak u(\operatorname{diag}\varepsilon)$, $o$ an order
(positive indices first), $\mathsf B$ as in (d) and $\mathfrak b=\prod_\tau\{Z\in\mathfrak{gl}_n(\C):Z_{ik}=0\text{ if }o_k<o_i\}$ its Lie algebra. For a weight $w$ and
$Z\in\prod_\tau\mathfrak{gl}_n(\C)$ put $w(Z)=\sum_\tau\sum_iw_{\tau,i}Z_{\tau,ii}$. $E_{ab}$ denotes a matrix unit at one place.

\begin{lemma}[\AnalysisTag{ANA}\enspace holomorphic extension]\label{p6:gf:hf:lem}
Let $F\colon G\to\C$ be continuously differentiable, and suppose that for every $h\in G$ there is a complex-linear map $D_h\colon\prod_\tau\mathfrak{gl}_n(\C)\to\C$ with
$D_h(X)=\frac d{ds}F(h\exp sX)|_{s=0}$ for $X\in\mathfrak g$ and $D_h(Z)=w(Z)F(h)$ for $Z\in\mathfrak b$. Then $F$ is holomorphic of weight $w$.
\end{lemma}
\begin{proof}
Everything is a product over $\tau$; we write one factor. (1) $G\cap\mathsf B$ is the diagonal torus $T$: if $b\in\mathsf B$ is unitary for $D=\operatorname{diag}\varepsilon$, then
$b^{-1}=Db^{\mathsf H}D$ is $o$-upper and $o$-lower triangular, hence diagonal. Likewise $\mathfrak g\cap\mathfrak b$ is the imaginary diagonal ($X=-DX^{\mathsf H}D$), so
$\dim_\R(\mathfrak g+\mathfrak b)=n^2+n(n+1)-n=2n^2$ and $\mathfrak g+\mathfrak b=\mathfrak{gl}_n(\C)$. (2) For $t=\exp X\in T$ ($X\in\mathfrak g\cap\mathfrak b$), $s\mapsto F(h\exp sX)$
satisfies $\frac d{ds}F(h\exp sX)=D_{h\exp sX}(X)=w(X)F(h\exp sX)$, so $F(ht)=e^{w(X)}F(h)=t^wF(h)$. (3) The map $m\colon G\times\mathsf B\to\GL_n(\C)$, $(h,b)\mapsto hb$, is
smooth, and its differential at $(h,b)$, $(hX,Yb)\mapsto h(X+Y)b$, is onto by (1); so $G\mathsf B$ is open and every point of it has a neighbourhood $U$ with smooth
$h(\cdot)\colon U\to G$, $b(\cdot)\colon U\to\mathsf B$, $g=h(g)b(g)$ (implicit function theorem). (4) $F'(hb)=b^wF(h)$ is well defined on $G\mathsf B$: if $hb=h'b'$ then
$t=h'^{-1}h=b'b^{-1}\in T$ and $b'^wF(h')=t^wb^wF(h')=b^wF(h't)=b^wF(h)$ by (2), as $b\mapsto b^w$ is a character of $\mathsf B$. By (3), $F'(g)=b(g)^wF(h(g))$ is
$C^1$ on $G\mathsf B$, and $F'(xb_0)=b_0^wF'(x)$. (5) Let $g_0=h_0b_0$. Since $g_0\exp(sZ)=h_0\exp(s\operatorname{Ad}(b_0)Z)\,b_0$, the differential of $F'$ at $g_0$ is
$g_0Z\mapsto b_0^wL(\operatorname{Ad}(b_0)Z)$, where $L(Z')=\frac d{ds}F'(h_0\exp sZ')|_{s=0}$ is real-linear in $Z'$. For $Z'\in\mathfrak g$, $L(Z')=D_{h_0}(Z')$; for
$Z'\in\mathfrak b$, $F'(h_0\exp sZ')=e^{sw(Z')}F(h_0)$ (the diagonal of $\exp sZ'$ is $\exp$ of that of $sZ'$), so $L(Z')=w(Z')F(h_0)=D_{h_0}(Z')$. By (1), $L=D_{h_0}$,
which is complex-linear; so the differential of $F'$ is complex-linear at every point, and the $C^1$ function $F'$ is complex analytic on the open set $G\mathsf B$ (Cauchy--Riemann
equations). Extend $F'$ by $0$ outside $G\mathsf B$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace holomorphic Fock vectors]\label{p6:gf:hf:cor}
Let $(V,V')$ be a pair, $\Wrep_\infty$ the archimedean Weil representation with characters of weights $\mathrm w_a,\mathrm w_b$ (Part~III, (W4)), and let $G$ be the real group of
$V'$ acting by $h\mapsto\Wrep_\infty(1,h)$, or that of $V$ acting by $h\mapsto\Wrep_\infty(h,1)$, with the derived actions $d\Wrep'(E_{ab})$, resp.\ $d\Wrep(E_{ab})$, of
\xlab{p3:gf:fockinputs}(F1) at each place. Let $v$ be a polynomial Fock vector, $\mu$ a weight, and write $\pi(h)$ for the action.
\begin{enumerate}[label=(\alph*)]
\item If $d\pi(E_{ab})v=0$ whenever $o_a<o_b$ and $d\pi(E_{aa})v=\mu_av$ (at every place), then for every continuous linear form $\ell$ on the Banach space $X_\infty$ of
 \xlab{p3:lem:moderate}, $h\mapsto\ell(\pi(h)v)$ is holomorphic of weight $\mu$; in particular so is $h\mapsto\langle v,\pi(h)v\rangle$, and $\langle v,\pi(th)v\rangle=t^\mu\langle v,\pi(h)v\rangle$ for $t\in T$.
\item If $d\pi(E_{ab})v=0$ whenever $o_a>o_b$ and $d\pi(E_{aa})v=\mu_av$, then $h\mapsto\overline{\langle v,\pi(h)v\rangle}$ is holomorphic of weight $-\mu$, and
 $\overline{\langle v,\pi(th)v\rangle}=t^{-\mu}\,\overline{\langle v,\pi(h)v\rangle}$ for $t\in T$.
\end{enumerate}
\end{corollary}
\begin{proof}
$h\mapsto\pi(h)v$ is $C^\infty$ into the model, whose norm is that of $X_\infty$ up to a constant, at each place (Step~3 of the proof of Part~III, \xlab{p3:gf:fockinputs}), hence
on the product over $\tau$ (by linearity it suffices to treat $v=\bigotimes_\tau v_\tau$, and $\|u_1\otimes u_2\|=\|u_1\|\|u_2\|$, \xlab{p3:gf:lem:sum}(a)); the model's norm is $\|\cdot\|_1$
up to the constant $d\mu_\infty/dy$ ($X_\infty=\mathcal S_\infty$, proof of Part~III, \xlab{p3:lem:moderate}). Its derivative along $X\in\mathfrak g$ is $\pi(h)\,d\pi(X)v$; the derivative in
$X_\infty$ agrees with the pointwise derivative of Step~4 of the proof of Part~III, \xlab{p3:gf:fockinputs} (the norm of $\mathcal S$ dominates the supremum norm), so it is $T(X)v$, and by Step~6 there $T$ is complex-linear
on $\mathfrak{gl}_N$: the complex-linear extension $d\pi(Z)$, $Z\in\prod\mathfrak{gl}_n(\C)$, is given on polynomial vectors by (F1). The inner product is continuous on $X_\infty$
(\xlab{p3:lem:moderate}(a)). (a) Apply \cref{p6:gf:hf:lem} to $F(h)=\ell(\pi(h)v)$ with $D_h(Z)=\ell(\pi(h)\,d\pi(Z)v)$: complex-linear; on $\mathfrak b$ (spanned over $\C$ by the $E_{ab}$
with $o_a<o_b$ and the $E_{aa}$) it is $\mu(Z)F(h)$. The torus factor: $\pi(t)v=t^\mu v$ (integrate $d\pi$ along the torus), so $\langle v,\pi(t)\pi(h)v\rangle=\langle\pi(t)^{-1}v,\pi(h)v\rangle=t^\mu\langle v,\pi(h)v\rangle$
($|t_i|=1$). (b) Let $\sigma(Z)=-DZ^{\mathsf H}D$ at each place, the conjugation of $\prod\mathfrak{gl}_n(\C)$ fixing $\mathfrak g$ ($\sigma(X+iY)=X-iY$ for $X,Y\in\mathfrak g$). Put
$F(h)=\overline{\langle v,\pi(h)v\rangle}$ and $D_h(Z)=\overline{\langle v,\pi(h)\,d\pi(\sigma Z)v\rangle}$; $D_h$ is complex-linear ($\sigma$ is conjugate-linear) and equals the derivative on
$\mathfrak g$. As $\sigma(E_{ab})=-\varepsilon_a\varepsilon_bE_{ba}$, $D_h(E_{ab})=0$ for $o_a<o_b$ by hypothesis, and $D_h(E_{aa})=-\mu_aF(h)$ ($\mu_a$ is real). \Cref{p6:gf:hf:lem} applies
with $-\mu$; the torus factor as in (a).
\end{proof}
 
\begin{lemma}[\AnalysisTag{ANA}\enspace the carrier near its maximum]\label{p6:gf:sp:carrier}
\textup{(i)} $\varphi^\circ$ is holomorphic of weight $u_\varphi$ for $o_S$ at every point. \textup{(ii)} $\varphi^\circ\neq0$. \textup{(iii)} $\varphi^\circ$ is bounded and has a peak
$g_1$ \textup{(}$|\varphi^\circ(g_1)|\ge\frac12\sup|\varphi^\circ|$\textup{)}, and every peak has $\lambda^S_1(g_1)\ge(5b\cdot b^{1/2})^{-1/2}$.
\end{lemma}
\begin{proof}[Proof of \textup{(i)} and \textup{(iii)}]

\emph{(i).} The carrier is a lift for the pair $(I_m^-,S)$, in which $S$ is the second space, so its real points act on the rows by $h\mapsto\Wrep_\infty(1,h)$ with
$d\Wrep'(E_{ab})=\sum_cA_{ac}B_{bc}+\mathrm w_a\delta_{ab}$ (\xlab{p3:gf:fockinputs}(F1)), $\mathrm w_a=m$ the weight of $\upsilon^m$ at $\tau$. The variable $x_{ac}$ (row $a$ of $S$, column $c$ of
$I_m^-$) has sign $-\varepsilon_a$. $P^\circ=\prod_\tau\det(y^-_\tau)^{2m}$ involves only the rows of negative $a$, whose variables have sign $+1$ ($A=x$, $B=\partial$). At one place:
for $a,b$ negative, $\sum_cx_{ac}\partial_{bc}P^\circ$ is $0$ if $a\ne b$ (row $b$ of the $m\times m$ block replaced by row $a$) and $2mP^\circ$ if $a=b$; for $a$ positive and $b$
negative, $-\sum_c\partial_{ac}\partial_{bc}P^\circ=0$; for $a,b$ positive, $-\sum_c\partial_{ac}x_{bc}P^\circ=-m\delta_{ab}P^\circ$. So $d\Wrep'(E_{ab})P^\circ=0$ whenever $o_a<o_b$ (these
$(a,b)$ are both positive, both negative, or $a$ positive and $b$ negative), and $d\Wrep'(E_{aa})P^\circ$ is $(-m+m)P^\circ=0$ for $a$ positive and $(2m+m)P^\circ=3mP^\circ$ for $a$
negative: the weight $u_\varphi$. Fix $x\in U(S)(\bbA)$. By (W1), (W4),
\[
\varphi^\circ(xh)=\ell_x\bigl(\Wrep_\infty(1,h)v_{P^\circ}\bigr),\qquad \ell_x(u)=\int_{[U(I_m^-)]}\theta^{I_m^-,S}_{\upsilon^m,1}[u\otimes\mathrm{vac}](y,x)\,dy ,
\]
and $\ell_x$ is a continuous linear form on $X_\infty$: by \xlab{p3:lem:moderate}(b), $|\theta[u\otimes\mathrm{vac}](y,x)|\le C\|u\|_1(\mathrm{ht}(y)\mathrm{ht}(x))^A$, $\mathrm{ht}$ is bounded on the
definite $U(I_m^-)$ and $[U(I_m^-)]$ has finite volume. \Cref{p6:gf:hf:cor}(a) gives (i).

\emph{(iii), given (ii).} $\varphi^\circ$ is rapidly decreasing, hence bounded (\cref{p6:gf:ol:lem:carrier}); by (ii), $C=\sup|\varphi^\circ|\in(0,\infty)$, and a point with $|\varphi^\circ|>C/2$
is a peak. The bound on $\lambda^S_1$ is the proof of \cref{p6:sl:lem:inputs}(a) for $\Phi=\varphi^\circ$ on $U(S)$, with these changes. (A1): $\varphi^\circ$
is continuous, bounded, left $U(S)(E^+)$-invariant and right invariant under all of $K_0(S)$ (\cref{p6:gf:ol:lem:carrier}). (A2) is (i). (A3): $u_\varphi=(0;3m)$ has gap $3m\ge1$ and entries
at most $3m\le B=5b$. The transvection is built with $\varsigma=\sqrt{-d}$ in place of $M\sqrt{-d}$, so $s=\sqrt d\le b^{1/2}$ (\xlab{lem:data-basic}(a)). In
\cref{p6:gf:peak:transv} only the level changes: $t_f=1-\varsigma Y_fY_f^{\mathsf H}$ and $t_f^{-1}=1+\varsigma Y_fY_f^{\mathsf H}$ are integral ($Y_f$ integral, $\varsigma\in\cO_E$), and
$t_f$ is unitary ($\bar\varsigma=-\varsigma$, $Y_f^{\mathsf H}Y_f=0$), so $t_f\in K_0(S)$, which suffices for (iii) there by the $K_0(S)$-invariance; the isotropy, rationality and
\cref{p6:gf:peak:chol,p6:gf:peak:schwarz} hold for any space ($S=(J,x_S)$ with signs $(+^{2m},-^m)$). If a peak had $\lambda^S_1(g_1)<(Bb^{1/2})^{-1/2}$, the vector $y$ would give
$\sum_\tau a_\tau=s\|y\|^2_{g_1}<b^{1/2}(Bb^{1/2})^{-1}=B^{-1}\le\frac12$, and the rest of the proof gives $|\varphi^\circ(g_1)|\le Ce^{2-2\pi}<C/2$. So every peak has
$\lambda^S_1(g_1)\ge(5b\cdot b^{1/2})^{-1/2}$ (the cut at $1$ is immaterial, the bound being $<1$).
 \end{proof}
\begin{proof}[Proof of \textup{(ii)}]

\emph{The carrier is a lift of the constant function.} By (D4) of \cref{p6:gf:ol:def:data} and Part~III's definition of the lift (\xlab{p3:def:thetalift}),
$\varphi^\circ=\theta_\varphi(1)$ is the lift of the constant function $1$ on $[U(I_m^-)]$ for the pair $(S',T')=(I_m^-,S)$ (first space $I_m^-$, of rank $n=m$; second $S$, of rank
$n'=3m$), with the characters $(\upsilon^m,1)$ and the datum $\varphi=v_{P^\circ}\otimes\bigotimes_{v\text{ finite}}\chvac_v$ (the vacuum at every finite place). We apply
\cref{p6:ch:thm:rallis}(ii) with $S_0=\emptyset$ and the space $\mathcal A$ of forms of the trivial type on $I_m^-$, as in \cref{p6:ch:cor:U1}.

\emph{The source.} $I_m^-$ is definite, so $U(I_m^-)$ is anisotropic and $G_\infty=U(I_m^-)(E^+\otimes\R)=\prod_\tau U(0,m)$ is compact; with Part~III's Haar measure, $e_0=\vol(G_\infty)^{-1}$
(the constant) is the type kernel of the trivial representation, and a form of type $e_0$ (\xlab{p3:def:typeform}) is a continuous function on $U(I_m^-)(\bbA)$, left invariant under
the rational points, right invariant under an open subgroup of the finite adelic points, and right invariant under $G_\infty$ ((iii) of the definition with $e_0$: the right side
is a mean over $G_\infty$). Let $\mathcal A$ be the space of such forms invariant under $K^{S_0}=K_0(I_m^-)$. It contains $1$ and is finite dimensional (its elements are functions on the
finite class set of $K_0(I_m^-)$). The proof of \cref{p6:ch:prop:doubling} uses of $f,f'$ only that they are continuous, bounded and invariant as above, and either of a type $e_\lambda$ with the large gap (for the decay in the height used in Step~2 there) or on an anisotropic group (Steps~2--5 there), so the doubling identity holds on $\mathcal A$; $n'=3m>2m=2n$, and the truncation lemma (\cref{p6:ch:lem:truncation}) needs only $n'\ge2n+1$. With $S_0=\emptyset$
there are no level places: the sharpness condition is empty and the mass is $\chmass=1$. The splitting characters
are unramified at every finite place ($\upsilon$ is trivial on $\widehat\cO_E^\times$, Part~III, \xlab{p3:def:weildata}(c)(ii)), so the vacuum is fixed by
$K_v$ at every finite $v$, as the setting of \cref{p6:ch:thm:rallis} requires (compare the proof of \cref{p6:gf:ol:lem:carrier}).

\emph{The archimedean factor.} As in Step~4 of the proof of \cref{p6:sl:lem:inputs}(b), the proof of \cref{p6:ch:thm:rallis} uses the archimedean datum only through the conclusion of
\cref{p6:ch:lem:arch} for forms of the type (of any level). We verify it directly. Let $v=v_{P^\circ}$ (a polynomial Fock vector, $v\neq0$ as $P^\circ\neq0$) and $k(g)=\langle v,\Wrep_\infty(g,1)v\rangle$
for $g\in G_\infty$. By (F1) of \xlab{p3:gf:fockinputs} (proved in Part~III), for the column action of $G_\infty$ on the Fock variables $x_{ac}$ (row $a$ of $S$, column $c$ of $I_m^-$; sign
$-\varepsilon_a$), $d\Wrep(E_{cd})=-\sum_aB_{ac}A_{ad}+(3m-0)\delta_{cd}$ (the character on $\det U(I_m^-)$ is trivial). $P^\circ=\prod_\tau\det(y^-_\tau)^{2m}$ involves only the rows $a$ with
$\varepsilon_a=-1$, whose variables have sign $+1$ ($A=x$, $B=\partial$); there are $m$ such rows, and on the other rows ($A=-\partial$, $B=x$) the terms $x_{ac}\partial_{ad}P^\circ$ vanish. Hence
\[
d\Wrep(E_{cd})P^\circ=-\sum_{\varepsilon_a=-1}\partial_{ac}x_{ad}P^\circ+3m\,\delta_{cd}P^\circ=-\sum_{\varepsilon_a=-1}x_{ad}\partial_{ac}P^\circ+(3m-m)\delta_{cd}P^\circ ,
\]
which is $0$ for $c\neq d$ (the column $c$ of the $m\times m$ matrix $y^-_\tau$ is replaced by its column $d$ in each factor $\det(y^-_\tau)$) and $(-2m+2m)P^\circ=0$ for $c=d$ (degree $2m$ in
each column). So $d\Wrep(Z)v=0$ for all $Z$ in the Lie algebra of $G_\infty$. Then $\Wrep_\infty(g,1)v=v$ for all $g\in G_\infty$: for $X$ in the Lie algebra the curve $s\mapsto\Wrep_\infty(\exp sX,1)v$
is differentiable in the Fock space with derivative $\Wrep_\infty(\exp sX,1)\,d\Wrep(X)v=0$ ((F1): polynomial vectors are smooth), hence constant, and $G_\infty$ is connected, generated by
$\exp$ of its Lie algebra. Hence $k\equiv\|v\|^2$, and for forms $F,F'$ of type $e_0$, which are right $G_\infty$-invariant,
\[
\int_{G_\infty}k(g)\langle F',R(g)F\rangle\,dg=\|v\|^2\vol(G_\infty)\,\langle F',F\rangle ,\qquad A_\infty=\|v\|^2\vol(G_\infty)>0 .
\]
\emph{Conclusion.} The proof of \cref{p6:ch:thm:rallis}(ii) applies: $A=c_W\vol([U(S)])A_\infty\neq0$ (\cref{p6:ch:lem:doublingmap}: $c_W\neq0$), $\chmass=1$, and $\theta_\varphi$ is injective on
$\mathcal A$. As $1\in\mathcal A$ is non-zero, $\varphi^\circ=\theta_\varphi(1)\neq0$.

\emph{Dependencies.} Through \cref{p6:ch:thm:rallis} and \cref{p6:ch:prop:doubling}: the doubling input (Db) (Part~III, \xlab{p3:lem:doubling}(b), proved) and the base items of
Part~III used there, and \cref{p6:ch:lem:truncation} (proved; the unimodular lattice step rests on Part~III's \xlab{p3:gf:lem:hermbasis}); (F1) (proved in the proof of Part~III, \xlab{p3:gf:fockinputs});
\xlab{p3:def:weildata}(c)(ii). The formal point is the same as in Step~4 of (b): the theorem is applied to its proof, with the conclusion of \cref{p6:ch:lem:arch} verified directly
(here (M1)--(M3) do not make sense for the trivial type of the compact source; \cref{p6:ch:cor:U1} makes the same use for $U(1)$).
 \end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace the Fock coefficient of $P$]\label{p6:gf:sp:coeffP}
\textup{(i)} $c_P(1,1)=\|v_P\|^2>0$ and $|c_P(h',h)|\le\|v_P\|^2$ for all real $h',h$. \textup{(ii)} For every real point $h'$ of $U(S)$,
$c_P(h',1)=c_P(1,1)\,m_{u_2}(h')\,\overline{m_{u_3}(h')}$, with $m_{u_2}=\prod_\tau c_{\lambda(u_{2,\tau})}$, $m_{u_3}=\prod_\tau c_{\lambda(u_{3,\tau})}$.
\end{lemma}
\begin{proof}[Proof of \textup{(i)}]
$P\neq0$, so $v_P\neq0$; $\Wrep_\infty$ is unitary on the Fock space (Part~III, (F1) of \xlab{p3:gf:fockinputs}, proved in Part~III), so
$c_P(1,1)=\|v_P\|^2$ and $|c_P(h',h)|\le\|v_P\|\,\|\Wrep_\infty(h',h)v_P\|=\|v_P\|^2$.
\end{proof}
\begin{proof}[Proof of \textup{(ii)}]

Work at one place $\tau$ (everything is a product over $\tau$: $v_P=\bigotimes_\tau v_{P_\tau}$, $\Wrep_\infty=\bigotimes_\tau\Wrep_\tau$) and drop $\tau$. In the pair $(S,\widetilde W)$, $S$ is the
first space: $h'$ acts on the columns, $\Wrep(h',1)=\det(h')^{-\mathrm w_b}\omega(\mathbf i(h',1))$ with $\mathrm w_b=m-\#\iota_\tau$ the weight of $\kappa^\flat$ ((D2), \cref{p6:gf:ol:lem:columns}).

\emph{Splitting the rows.} Let $R_\pm$ be the rows of sign $\pm1$ of $\widetilde W$: $\#R_+=r_++3m-j=r+2m$, $\#R_-=r_-+j=m$. The archimedean datum $(\mathcal W_\tau,\beta,e,\mu)$ is a
product over the coordinates (proof of Part~III, \xlab{p3:gf:fockinputs}), hence the product of the data of the row blocks $R_+$, $R_-$, which are the data of the spaces
$\Hom(S,I_{r+2m})$ and $\Hom(S,I_m^-)$. The real group of $S$ acts on each block ($X\mapsto Xh'^{-1}$ row by row), and the multiplier $\Delta(\mathbf i(h',1))$, the conjugate
determinant of the block on the coordinates of sign $-1$, is the product of the multipliers of the two blocks; each block is a multiplier action with cocycle $1$ (\xlab{p3:gf:prop:realisation}(b)
for those spaces, with \xlab{p3:gf:cor:factor}). By \xlab{p3:gf:lem:sum}(b) (for $\omega=\omega_+\otimes\omega_-$) and (a), with $P=P_+P_-$, $P_+=\prod_{h<r_+}\det(y_h)^{c_h}$ in the rows $R_+$ and $P_-=\det(y^{--})^e$, $e=\#\iota+N''+m$, in the rows $R_-$
(\cref{p6:gf:ol:lem:matched}),
\[
c_P(h',1)=\det(h')^{-\mathrm w_b}\,G_+(h')\,G_-(h'),\qquad G_\pm(h')=\langle v_{P_\pm},\omega_\pm(h')v_{P_\pm}\rangle ,
\]
$\omega_\pm$ the untwisted actions on the blocks ($\mathrm w_a=\mathrm w_b=0$ there; their column shifts in (F1) are $\#R_\pm$).

\emph{Weights.} Every variable of $P$ has row and column of the same sign, hence sign $+1$ ($A=x$, $B=\partial$). The minors $\det(y_h)$ are $2m\times2m$ in all positive columns of $S$,
$\det(y^{--})$ is $m\times m$ in all negative columns. With $d\omega_\pm(E_{ab})=-\sum_{r\in R_\pm}B_{ra}A_{rb}+\#R_\pm\delta_{ab}$:
\begin{itemize}
\item On $P_+$ (rows $R_+$, where columns of sign $-1$ carry variables of sign $-1$): for $a,b$ positive, $-\sum_r\partial_{ra}x_{rb}+\#R_+\delta_{ab}=-\sum_rx_{rb}\partial_{ra}$, which is
 $0$ for $a\ne b$ (column $a$ of each minor replaced by column $b$) and $-\sum_hc_h$ for $a=b$; for $a$ positive, $b$ negative, $\sum_r\partial_{ra}\partial_{rb}P_+=0$; for $a,b$ negative,
 $\sum_rx_{ra}\partial_{rb}+\#R_+\delta_{ab}$ gives $(r+2m)\delta_{ab}P_+$. So $P_+$ satisfies \cref{p6:gf:hf:cor}(a) with $\mu_+=(-\sum_hc_h;\,r+2m)$.
\item On $P_-$ (rows $R_-$, where columns of sign $+1$ carry variables of sign $-1$): for $a,b$ negative, $-\sum_rx_{rb}\partial_{ra}$, which is $0$ for $a\ne b$ and $-e$ for $a=b$; for $a$
 negative, $b$ positive, $\sum_r\partial_{ra}\partial_{rb}P_-=0$; for $a,b$ positive, $\sum_rx_{ra}\partial_{rb}+m\delta_{ab}$ gives $m\delta_{ab}P_-$. So $P_-$ is killed by every $E_{ab}$ with
 $o_a>o_b$ and by the off-diagonal ones inside a sign, and satisfies \cref{p6:gf:hf:cor}(b) with $\mu_-=(m;\,-e)$.
\end{itemize}
\emph{Conclusion.} Put $\mathcal G=G_+\det^{\,m-\mathrm w_b}$ and $\mathcal F=\overline{G_-}\det^{\,m}$ (products over $\tau$). As $|\det h'|=1$, $c_P(h',1)=\mathcal G(h')\overline{\mathcal F(h')}$. By
\cref{p6:gf:hf:cor}, and since $\det^k$ is holomorphic of weight $(k;k)$ with $\det(th)^k=t^{(k;k)}\det(h)^k$, $\mathcal G$ is continuous, holomorphic of weight
$\mu_++(m-\mathrm w_b;m-\mathrm w_b)=(\#\iota-\sum_hc_h;\,r+2m+\#\iota)=(\Delta';\,\#\iota+r+2m)=u_2$ (\cref{p6:gf:sp:dS}, products; $\#\iota=\sum_hc_h+\Delta'$), with $\mathcal G(th)=t^{u_2}\mathcal G(h)$;
and $\mathcal F$ is continuous, holomorphic of weight $-\mu_-+(m;m)=(0;\,e+m)=u_3$, with $\mathcal F(th)=t^{u_3}\mathcal F(h)$. For $\Phi\in\{\mathcal G,\mathcal F\}$ of weight $w\in\{u_2,u_3\}$
(dominant with gap $300n_*$, \cref{p6:gf:sp:weights}), $\Phi(t_\theta h)=e^{2\pi i\langle o_S,w\rangle\theta}\Phi(h)$, so the circle mean (HD2) (for $S$, \cref{p6:gf:sp:dS}) gives
$\Phi(h)=\Phi(1)m_w(h)$. Hence $c_P(h',1)=\mathcal G(1)\overline{\mathcal F(1)}\,m_{u_2}(h')\overline{m_{u_3}(h')}$ with $\mathcal G(1)\overline{\mathcal F(1)}=\|v_{P_+}\|^2\|v_{P_-}\|^2=c_P(1,1)$.
 \end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace the function $K_0$]\label{p6:gf:sp:K0}
Let $g_1$ be a peak of $\varphi^\circ$ \textup{(}\cref{p6:gf:sp:carrier}\textup{)} and, for $h\in G_\infty$,
\[
K_0(h)=\int_{G_{S,\infty}}\varphi^\circ(g_1h')\,c_P(h',\iota(h))\,m_{u_1}(h')\,dh' .
\]
The integral converges absolutely, $|K_0(h)|\le2|\varphi^\circ(g_1)|\,\|v_P\|^2B^{7n_*}J_{u_3}$, and $K_0(1)=J_{u_3}\,\varphi^\circ(g_1)\,c_P(1,1)\neq0$.
\end{lemma}
\begin{proof}
$|\varphi^\circ(g_1h')c_P(h',\iota h)|\le\sup|\varphi^\circ|\,\|v_P\|^2\le2|\varphi^\circ(g_1)|\,\|v_P\|^2$ (peak; \cref{p6:gf:sp:coeffP}(i)). \Cref{p6:gf:sp:dS} with $N=0$,
$w=u_3$, $w'=u_1$ (\cref{p6:gf:sp:weights}) gives absolute convergence and the bound.
For $K_0(1)$ let $f(h')=\varphi^\circ(g_1h')$, continuous and holomorphic of weight $u_\varphi$ (\cref{p6:gf:sp:carrier}(i)). By \cref{p6:gf:sp:coeffP}(ii) the integrand of
$K_0(1)$ is $c_P(1,1)\Psi\overline{m_{u_3}}$ with $\Psi=f\,m_{u_2}\,m_{u_1}$, which is continuous and holomorphic of weight $u_\varphi+u_2+u_1=u_3$ (\cref{p6:gf:sp:dS}, products,
with (HD1) for $m_{u_1}$, $m_{u_2}$; \cref{p6:gf:sp:weights}). $\Psi\overline{m_{u_3}}$ is integrable (it is the integrand divided by $c_P(1,1)\neq0$). The reproducing property
(\cref{p6:gf:sp:dS}) gives $K_0(1)=c_P(1,1)J_{u_3}\Psi(1)=c_P(1,1)J_{u_3}\varphi^\circ(g_1)$, since $m_{u_1}(1)=m_{u_2}(1)=1$. Finally $J_{u_3}>0$, $c_P(1,1)>0$, and
$\varphi^\circ(g_1)\neq0$ because $|\varphi^\circ(g_1)|\ge\frac12\sup|\varphi^\circ|>0$ (\cref{p6:gf:sp:carrier}(ii)).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace first minima]\label{p6:gf:sp:min}
For $g\in U(W_j)(\bbA)$, $\lambda^{\widetilde W}_1(\iota(g))\ge\lambda_1(g)$. If $\lambda^S_1(g_1)\ge(5b\cdot b^{1/2})^{-1/2}$ and $\lambda_1(g)\ge(5b^{24})^{-1/2}$, then
$\lambda^S_1(g_1)\,\lambda^{\widetilde W}_1(\iota(g))\ge b^{-13}$.
\end{lemma}
\begin{proof}
The frame of $\widetilde W$ is block diagonal; on $I_j^-\oplus I_{3m-j}$ its real components are unitary (they carry $\pm1$ to $\pm1$) and its finite component is $1$ or
$\nu$, a unit, so this summand contributes the lattice $\cO_E^{3m}$ with $\|y\|^2=\sum_\tau\|\tau(y)\|^2$ at $\iota(g)$. Hence $L_{\iota(g)}=L_g\oplus\cO_E^{3m}$ and
$\|(y,y')\|^2=\|y\|_g^2+\sum_\tau\|\tau(y')\|^2$. A non-zero vector has $y\ne0$, so norm $\ge\lambda_1(g)$ before the cut, or $y'\neq0$, and then a coordinate $0\ne c\in\cO_E$
of $y'$ gives $\sum_\tau|\tau(c)|^2\ge f\,|\Nm_{E/\Q}(c)|^{1/f}\ge1$ (arithmetic--geometric mean). With the cut at $1$, $\lambda^{\widetilde W}_1(\iota g)\ge\min(\lambda_1(g),1)=\lambda_1(g)$.
The product is then at least $(5b^{3/2})^{-1/2}(5b^{24})^{-1/2}=5^{-1}b^{-51/4}\ge b^{-13}$, as $b^{1/4}\ge5$ (Part~II, \xlab{lem:data-basic}(b)).
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace sparse theta sums]\label{p6:gf:sp:sparse}
Let $S_1,T_1$ be spaces of ranks between $1$ and $t$, $a,b$ characters of $[U(1)]$ \textup{(}in the use below with trivial tame parts; this is not needed\textup{)}, $Q$ a polynomial in the Fock variables of $(S_1,T_1)$, homogeneous
of degree $d\le b^{3/2}$ under real scalars, and $c_Q(h',h)=\langle v_Q,\Wrep_\infty(h',h)v_Q\rangle$. If $x_1\in U(S_1)(\bbA)$, $y_1\in U(T_1)(\bbA)$ satisfy
$\lambda^{S_1}_1(x_1)\lambda^{T_1}_1(y_1)\ge b^{-13}$, there is a function $\Psi$ on $M_{I_{T_1}\times I_{S_1}}(\cO_E/\varpi^2)$ with
\[
\bigl|\theta^{S_1,T_1}_{a,b}[\Psi\bmod\varpi^2,Q](x_1h',y_1h)-c_Q(h',h)\bigr|\le b^{-20n_*}\,(|h'|\,|h|)^{6n_*}\,|c_Q(1,1)|
\]
for all real points $h'$ of $U(S_1)$ and $h$ of $U(T_1)$.
\end{lemma}
\begin{proof}
\providecommand{\Sm}{\mathcal S}

\emph{Idea of the proof.} Average the data $\chi\otimes v_Q$ over the characters $\chi$ of the finite group $M_{I_{T_1}\times I_{S_1}}(\cO_E/\varpi^2)$, weighted by
the conjugates of their kernels at $(x_1,y_1)$. By the summation formula for the theta functional, the kernel of the average at $(x_1h',y_1h)$ is a sum over
the rational vectors $\gamma$ of $\Hom(S_1,T_1)$ of Heisenberg coefficients; the mean over $\chi$ kills every $\gamma$ that is not divisible by $\varpi^2$ at the
places of the modulus, the term $\gamma=0$ is $c_Q(h',h)$, and the other terms lie in a lattice whose points are at distance at least $b^6$ from each other,
because $\varpi^2$ has norm $M^2\ge b^{40}$ while the first minimum of $\Hom$ is at least $b^{-13}/C_E$. The Fock coefficients decay like any negative power of the
distance, uniformly in $(h',h)$ up to a power of $|h'||h|$.

\emph{Notation.} $n=\rk S_1$, $n'=\rk T_1$ ($1\le n,n'\le t$), $W_1=\Hom(S_1,T_1)$ with the model $\Sm(W_1)$ on $\mathcal W=M_{n'\times n}(\bbA_E)$, Heisenberg operators
$\varrho$, theta functional $\theta=\theta_{W_1}$, rational vectors $\Lambda=\{x'^{-1}Yx:Y\in M_{n'\times n}(E)\}$ (frames $x$ of $S_1$, $x'$ of $T_1$; Part~III,
\xlab{p3:gf:subsubsec:realisation}, \xlab{p3:gf:def:thetaV}). $\Sigma$ is the set of chosen places (the places dividing $\varpi$; Part~III, \xlab{p3:lem:chosen}: no two
conjugate, none self-conjugate, $\varpi\cO_E=\prod_{w\in\Sigma}w$), so the modulus $\varpi^2=\prod_{w\in\Sigma}w^2$ is as in (W3) of \xlab{p3:lem:weilformulas} with $A=\Sigma$.
$G=M_{n'\times n}(\cO_E/\varpi^2)$ and $\widehat G$ is its group of characters. $s=\Im\tau(\jmath)$, the same for all $\tau\in\Phi$ ($s=d_K^{-1/2}$, $d_K$ the prime written $d$ in
Part~II, \xlab{p3:lem:weildataexist}(a)). On $\mathcal W_\infty=\prod_\tau M_{n'\times n}(\C)$, $\|z\|$ is the Euclidean norm ($\|z\|^2=\sum_\tau\|z_\tau\|^2_{\mathrm F}$) and
$\|z\|_*=\sqrt{2\pi s}\,\|z\|$; $N=fnn'$ is the number of complex coordinates. $v=v_Q$; in Part~III's model at the real places (Step~1 of the proof of
\xlab{p3:gf:fockinputs}) it is the function $v(y)=Q(\sqrt{2\pi s}\,\zeta(y))\,e^{-\|y\|_*^2/2}$ on $\mathcal W_\infty$, where $\zeta$ conjugates the coordinates of sign
$+1$; so $|v(y)|=|Q(\xi(y))|e^{-\|y\|_*^2/2}$ with $\xi(y)=\sqrt{2\pi s}\,\zeta(y)$ real-linear and $|\xi(y)|=\|y\|_*$. For a real point $(h',h)$ put
$\sigma=\mathbf i(h',h)\in\mathrm U(\mathcal W_\infty)$, $X\mapsto hXh'^{-1}$; $\Wrep_\infty(h',h)=\epsilon\,\omega_\infty(\sigma)$ with $|\epsilon|=1$ (\xlab{p3:def:weilrep}(b), (W4)). Its operator norm
(for $\|\cdot\|$ or $\|\cdot\|_*$) is $\|\sigma\|=\max_\tau\|\sigma_\tau\|\le|h||h'|$, since $\|h'^{-1}_\tau\|=\|h'_\tau\|$ ($h'^{-1}=\operatorname{diag}(\varepsilon)h'^{\mathsf H}\operatorname{diag}(\varepsilon)$); also
$\|\sigma\|\ge1$ for the same reason.

\emph{Step 1: the datum.} For $\chi\in\widehat G$ let $\phi_\chi=v\otimes(\chi^\natural)_\Sigma\otimes\phi^{0,\Sigma}_f$ be the datum of (W3) with the function $\chi$ ($\chi^\natural(T)=\chi(T\bmod\varpi^2)$ on
$\prod_{w\in\Sigma}M_{n'\times n}(\cO_w)$, $0$ off it; Schr\"odinger model of Part~III, \xlab{p3:gf:lem:schrA}, at the places of $\Sigma$), and $\theta_\chi(x,y)=\theta(\Wrep_{a,b}(x,y)\phi_\chi)$ its
kernel. Put
\[
\Psi=\frac1{\#G}\sum_{\chi\in\widehat G}\overline{\theta_\chi(x_1,y_1)}\,\chi .
\]
The kernel is linear in the finite datum, and thus we have $$\theta^{S_1,T_1}_{a,b}[\Psi\bmod\varpi^2,Q](x_1h',y_1h)=\frac1{\#G}\sum_\chi\theta_\chi(x_1h',y_1h)\overline{\theta_\chi(x_1,y_1)}.$$

\emph{Step 2: lattice expansion.} Let $p=\mathbf i(x_1,y_1)$, $\Wrep_{a,b}(x_1,y_1)=\epsilon_1\omega(p)$ with $|\epsilon_1|=1$, and $\phi'_\chi=\Wrep_{a,b}(h',h)\phi_\chi=(\Wrep_\infty(h',h)v)\otimes(\chi^\natural)_\Sigma\otimes\phi^{0,\Sigma}_f$
((W4)). The vectors $f=\Wrep(x_1h',y_1h)\phi_\chi=\epsilon_1\omega(p)\phi'_\chi$ and $f'=\Wrep(x_1,y_1)\phi_\chi=\epsilon_1\omega(p)\phi_\chi$ lie in $\Sm(W_1)$ (polynomial Fock vectors,
\xlab{p3:gf:fockinputs}(F1); the span of the Heisenberg translates of the vacuum at $\Sigma$, \xlab{p3:gf:lem:schrA}(a); \xlab{p3:gf:cor:factor}; stability under $\omega$). The summation
formula \xlab{p3:gf:prop:theta}(a) with $\ell=\ell'=\theta$ ($c=1$) gives $\theta(f)\overline{\theta(f')}=\sum_{\gamma\in\Lambda}\langle f',\varrho(\gamma)f\rangle$, absolutely convergent, and
$\langle f',\varrho(\gamma)f\rangle=\langle\omega(p)\phi_\chi,\varrho(\gamma)\omega(p)\phi'_\chi\rangle=\langle\phi_\chi,\varrho(p^{-1}\gamma)\phi'_\chi\rangle$ ($\omega(p)$ is unitary on $\Sm$ and
$\omega(p)^{-1}\varrho(\gamma)\omega(p)=\varrho(p^{-1}\gamma)$, \xlab{p3:gf:prop:weilop}(a),(c)). Hence, exchanging the finite mean and the sums,
\begin{equation}\label{p6:gf:sp:eq:expansion}
\theta^{S_1,T_1}_{a,b}[\Psi\bmod\varpi^2,Q](x_1h',y_1h)=\sum_{\gamma\in\Lambda}\mathcal M(p^{-1}\gamma),\qquad
\mathcal M(z)=\frac1{\#G}\sum_\chi\langle\phi_\chi,\varrho(z)\phi'_\chi\rangle .
\end{equation}

\emph{Step 3: the finite mean.} \emph{For $z\in\mathcal W$, $\mathcal M(z)=\varepsilon(z)\,\langle v,\varrho_\infty(z_\infty)\Wrep_\infty(h',h)v\rangle$ with $|\varepsilon(z)|\le1$, $\varepsilon(0)=1$, and
$\varepsilon(z)=0$ unless $\alpha^{-1}z_f\in M_{n'\times n}(\widehat{\cO})$ and $\alpha^{-1}z_w\in\varpi_w^2M_{n'\times n}(\cO_w)$ for every $w\in\Sigma$.} Indeed, by \xlab{p3:gf:cor:factor} (applied to the real
places and then, in the finite factor, to the set $S_\Sigma$ of places of $E^+$ below $\Sigma$) and \xlab{p3:gf:lem:sum}(a), $\varrho(z)=\varrho_\infty(z_\infty)\otimes\varrho_{S_\Sigma}(z_{S_\Sigma})\otimes
\varrho_{\rm rest}(z_{\rm rest})$ and the inner product factors:
\[
\langle\phi_\chi,\varrho(z)\phi'_\chi\rangle=\langle v,\varrho_\infty(z_\infty)\Wrep_\infty(h',h)v\rangle\cdot\langle\chi^\natural,\sigma_\Sigma(\alpha^{-1}z_{S_\Sigma})\chi^\natural\rangle\cdot
\langle e_{\rm rest},\varrho_{\rm rest}(z_{\rm rest})e_{\rm rest}\rangle ,
\]
the middle factor computed in the Schr\"odinger model of \xlab{p3:gf:lem:schrA}(a) (scaled coordinates $\alpha^{-1}z$; $U_\Sigma$ is unitary and intertwines $\sigma_\Sigma$ with $\varrho_{S_\Sigma}$). The last factor is
$\overline{e_{\rm rest}(z_{\rm rest})}$ (\xlab{p3:gf:lem:model}(e)), of modulus $\le1$ and zero unless $\alpha^{-1}z_v$ is integral at every finite place $v\notin\Sigma\cup\bar\Sigma$ (formula for the vacuum $e$
in \xlab{p3:gf:subsubsec:realisation}). For the middle factor write $\alpha^{-1}z_{S_\Sigma}$ as $(a,b)$ with $a=(\alpha^{-1}z_w)_{w\in\Sigma}$, $b=(c_w(\alpha^{-1}z_{\bar w}))_{w\in\Sigma}$, as in
\xlab{p3:gf:lem:schrA}; with $\sigma_\Sigma(a,b)\Psi(T)=\psi_0(\langle b,T+\frac12a\rangle)\Psi(T+a)$ and $dT$ of mass one on $\cO_\Sigma^{nn'}$,
\begin{equation*}
    \begin{aligned}
\langle\chi^\natural,\sigma_\Sigma(a,b)\chi^\natural\rangle &= \int_{\cO_\Sigma^{nn'}\cap(\cO_\Sigma^{nn'}-a)}\overline{\chi(\bar T)}\,\psi_0\bigl(\langle b,T+\tfrac12a\rangle\bigr)\chi(\overline{T+a})\,dT\\
&=\mathbf 1[a\in\cO_\Sigma^{nn'}]\,\mathbf 1[b\in\cO_\Sigma^{nn'}]\,\psi_0(\tfrac12\langle b,a\rangle)\,\chi(\bar a),
    \end{aligned}
\end{equation*}
with bars the reductions modulo $\varpi^2$: the domain is empty unless $a$ is integral, and then it is $\cO_\Sigma^{nn'}$; $\chi(\overline{T+a})\overline{\chi(\bar T)}=\chi(\bar a)$; and the character
$T\mapsto\psi_0(\langle b,T\rangle)$ of $\cO_\Sigma^{nn'}$ has mean $\mathbf 1[b\in\cO_\Sigma^{nn'}]$ (Part~III, \xlab{p3:gf:loc:psi0}(c), as in the proof of \xlab{p3:gf:lem:schrA}(a)). Only $\chi(\bar a)$ depends on
$\chi$, and $\frac1{\#G}\sum_\chi\chi(\bar a)=\mathbf 1[\bar a=0]$ (orthogonality of characters of the finite abelian group $G$); $\bar a=0$ means $a_w\in\varpi_w^2M(\cO_w)$ for $w\in\Sigma$
($\cO_E/\varpi^2=\prod_{w\in\Sigma}\cO_w/\varpi_w^2$). The first factor does not depend on $\chi$. This gives the claim, with $\varepsilon(0)=1$ ($e(0)=1$, $\psi_0(0)=1$).

\emph{Step 4: the sparse lattice.} Write $P=xx_1$, $P'=x'y_1$ (as in \xlab{p3:gf:latticegen}). For $\gamma=x'^{-1}Yx\in\Lambda$, $z=p^{-1}\gamma$ has components $z_\tau=P'^{-1}_\tau\tau(Y)P_\tau$ and
$z_f=P'^{-1}_fYP_f$. Let $L=\{Y\in M_{n'\times n}(E):P'^{-1}_fYP_f\in M(\widehat{\cO})\}$ and $Z(Y)=(P'^{-1}_\tau\tau(Y)P_\tau)_\tau\in\mathcal W_\infty$.
\begin{enumerate}[label=(\roman*)]
\item \emph{$\|Z(Y)\|\ge\lambda^{S_1}_1(x_1)\lambda^{T_1}_1(y_1)/C_E$ for $0\ne Y\in L$, with $C_E=6N_E(fn)^2$ of \xlab{p3:gf:latticegen}.} Let $\lambda\ge\lambda^{S_1}_1(x_1)$ be the uncut first minimum of
 $L_{x_1}(S_1)$ and $y_1,\dots,y_n$ the $E$-basis of $L_{x_1}(S_1)$ of \xlab{p3:gf:latticegen}(e), $\|y_j\|_{x_1}\le C_E/\lambda$. As $Y\ne0$, some $Yy_j\ne0$; and $P'^{-1}_f(Yy_j)=
 (P'^{-1}_fYP_f)(P_f^{-1}y_j)$ is integral, so $Yy_j\in L_{y_1}(T_1)$. Hence $\lambda^{T_1}_1(y_1)\le\|Yy_j\|_{y_1}$, and
 $\|Yy_j\|^2_{y_1}=\sum_\tau\|Z(Y)_\tau P_\tau^{-1}\tau(y_j)\|^2\le\|Z(Y)\|^2\|y_j\|^2_{x_1}\le\|Z(Y)\|^2C_E^2/\lambda^2$.
\item \emph{If $\varepsilon(z)\ne0$ then $cY\in L$, where $c=q_1\varpi^{-2}\in E$.} Put $u=\alpha^{-1}z_f$; by Step~3, $u\in M(\widehat{\cO})$ and $u_w\in\varpi_w^2M(\cO_w)$ at $w\in\Sigma$. Then
 $P'^{-1}_f(cY)P_f=(q_1\alpha)(\varpi^{-2}u)$; $\varpi^{-2}u$ is integral ($\ord_w\varpi=1$ for $w\in\Sigma$, $0$ elsewhere), and $q_1\alpha$ is integral ($\alpha$ is $\Phi'_{q_1}(\zeta)^{-1}$ or $1$ at each place and
 $\Phi'_{q_1}(\zeta)\mid q_1$, proof of \xlab{p3:lem:weildataexist}(b)).
\item \emph{Separation.} Let $\Gamma=\{Z(Y):cY\in L\}$, a subgroup of $\mathcal W_\infty$. Since $\varpi\in\cO_K$ and every $\tau\in\Phi$ is the identity on $K$, $|\tau(c)|=q_1/|\varpi|^2=q_1/M$; so by (i) every
 $0\ne Z\in\Gamma$ has $\|Z\|=\frac M{q_1}\|Z(cY)\|\ge\frac M{q_1}\cdot\frac{b^{-13}}{C_E}$. With $M\ge b^{20}$ (Part~II, \xlab{def:data}(L1)), $s=d_K^{-1/2}$ and
 $q_1C_E(2\pi s)^{-1/2}\le6q_1^2d_K^{5/4}f^2t^2\le b$ (\xlab{lem:data-basic}(g),(i): $q_1,f\le x^{12}$, $d_K<x$, $t\le15x^5$, $x^{70}\le b$), every $0\ne Z\in\Gamma$ has $\|Z\|_*\ge b^6$; as $\Gamma$ is a
 group, distinct points of $\Gamma$ are at $\|\cdot\|_*$-distance at least $b^6$.
\end{enumerate}
By Step~3 and (ii), the terms of \eqref{p6:gf:sp:eq:expansion} with $\gamma\ne0$ vanish unless $z_\infty\in\Gamma\smallsetminus\{0\}$; $\gamma\mapsto z_\infty$ is injective ($\tau(Y)$ determines $Y$).

\emph{Step 5: decay of the Fock coefficients.} \emph{Let $0\ne y\in\mathcal W_\infty$, $\sigma$ as above, $q\ge1$ an integer and $A_0\ge d+N$. Then
$|\langle v,\varrho_\infty(y)\omega_\infty(\sigma)v\rangle|\le\|\sigma\|^{N+2q}(4(A_0+q))^q\|y\|_*^{-2q}\langle v,v\rangle$.} By \xlab{p3:gf:lem:model}(d), $\langle v,\varrho(y)\omega(\sigma)v\rangle=\langle\varrho(-y)v,\omega(\sigma)v\rangle$,
and by the formula $\langle u,\omega(g)w\rangle=\Delta(g)\int w(g^{-1}x)\overline{u(x)}\,d\mu(x)$ (\xlab{p3:gf:prop:weilop}(d) with $\langle u,\varrho(y)\mathrm{vac}\rangle=\overline{u(y)}$, \xlab{p3:gf:lem:model}(e)), $|(\varrho(-y)v)(x)|=|v(x+y)|$ and the substitution $x\mapsto\sigma x$
($\mu$ is invariant),
\[
|\langle v,\varrho(y)\omega(\sigma)v\rangle|\le|\Delta(\sigma)|\int|v(x)|\,|v(\sigma x+y)|\,d\mu(x).
\]
$\Delta(\sigma)=\prod_\tau\overline{\det d_\tau(\sigma)}$ with $d_\tau$ a diagonal block of $\sigma_\tau$, so $|\Delta(\sigma)|\le\|\sigma\|^N$. Let $\kappa\ge1$. Homogeneity of $Q$ under real scalars and the
real-linearity of $\xi$ give $v(x)=\kappa^dv(x/\kappa)e^{-\eta\|x\|_*^2/2}$ with $\eta=1-\kappa^{-2}$. As $\|y\|_*\le\|\sigma x+y\|_*+\|\sigma\|\|x\|_*$ and $\|\sigma\|\ge1$,
$\|y\|_*^2\le2\|\sigma\|^2(\|x\|_*^2+\|\sigma x+y\|_*^2)$; with $2|AB|\le|A|^2+|B|^2$,
\[
|v(x)||v(\sigma x+y)|\le\kappa^{2d}e^{-\eta\|y\|_*^2/(4\|\sigma\|^2)}\cdot\tfrac12\bigl(|v(x/\kappa)|^2+|v((\sigma x+y)/\kappa)|^2\bigr).
\]
Both functions in the bracket have $\mu$-integral $\kappa^{2N}\langle v,v\rangle$ ($\mu$ is a Haar measure on a real space of dimension $2N$; $x\mapsto\sigma x+y$ preserves it). Take $\kappa^2=1+q/A_0$:
$\kappa^{2(d+N)}\le(1+q/A_0)^{A_0}\le e^q$ and $\eta=q/(A_0+q)$. With $e^{-T}\le(q/(eT))^q$ for $T>0$ (the maximum of $T^qe^{-T}$ is $(q/e)^q$) and $T=q\|y\|_*^2/(4(A_0+q)\|\sigma\|^2)$, the integral is
at most $e^q\bigl(4(A_0+q)\|\sigma\|^2/(e\|y\|_*^2)\bigr)^q\langle v,v\rangle$, which gives the claim.

\emph{Step 6: lattice sums.} \emph{Let $\Gamma\subset\R^{2N}$ be a set with $0\in\Gamma$ whose points are at Euclidean distance at least $m>0$ from each other, and $q>N$ an integer. Then
$\sum_{0\ne Z\in\Gamma}\|Z\|^{-2q}\le(5/m)^{2q}$.} The balls $B(Z,m/2)$ are disjoint; for $u\in B(Z,m/2)$, $Z\ne0$: $\|u\|\le\|Z\|+m/2\le\frac32\|Z\|$ and $\|u\|\ge m/2$. So
$\|Z\|^{-2q}\le(\frac32)^{2q}\vol(B_{m/2})^{-1}\int_{B(Z,m/2)}\|u\|^{-2q}du$, and summing, with $D=2N$ and polar coordinates,
$\sum_{Z\ne0}\|Z\|^{-2q}\le(\frac32)^{2q}\frac{\int_{\|u\|\ge m/2}\|u\|^{-2q}du}{\vol(B_{m/2})}=(\tfrac32)^{2q}\frac{D}{2q-D}\bigl(\tfrac m2\bigr)^{-2q}\le\bigl(\tfrac3m\bigr)^{2q}N\le\bigl(\tfrac5m\bigr)^{2q}$,
since $2q-D\ge2$ and $N<q\le(25/9)^q$.

\emph{Step 7: conclusion.} By Step~3 the term $\gamma=0$ of \eqref{p6:gf:sp:eq:expansion} is $\langle v,\Wrep_\infty(h',h)v\rangle=c_Q(h',h)$. By Steps~3--6 with $q=2n_*$ ($n_*=2ft^3$; $q>N$ as $N\le ft^2$),
$A_0=d+N$, $\Gamma$ of Step~4 in the norm $\|\cdot\|_*$ and $m=b^6$,
\begin{multline*}
\bigl|\theta^{S_1,T_1}_{a,b}[\Psi\bmod\varpi^2,Q](x_1h',y_1h)-c_Q(h',h)\bigr|\\
\le\sum_{0\ne Z\in\Gamma}|\langle v,\varrho_\infty(Z)\omega_\infty(\sigma)v\rangle|
\le\|\sigma\|^{N+2q}\Bigl(\frac{100(d+N+q)}{b^{12}}\Bigr)^q\langle v,v\rangle .
\end{multline*}
Here, $d+N+q\le b^{3/2}+5ft^3\le2b^{3/2}$ and $200b^{3/2}\le b^2$ (\xlab{lem:data-basic}(b),(i)), so the bracket is at most $b^{-10}$ and its $q$-th power at most $b^{-20n_*}$. Finally
$\|\sigma\|^{N+2q}\le(|h'||h|)^{N+4n_*}\le(|h'||h|)^{6n_*}$ ($|h'||h|\ge1$, $N\le2n_*$), and $\langle v,v\rangle=c_Q(1,1)$. This is the claim.

\emph{Dependencies.} Part~III: the summation formula \xlab{p3:gf:prop:theta}(a) and the model (\xlab{p3:gf:lem:model}, \xlab{p3:gf:prop:weilop}), resting on (B1), (B2) of \xlab{p3:gf:lem:base} via
\xlab{p3:gf:prop:realisation} ((B1), (B2); proved in Part~III, \xlab{p3:gf:lem:compare}); the Fock form of the archimedean factor (Step~1 of the proof of Part~III, \xlab{p3:gf:fockinputs}); the Schr\"odinger
model \xlab{p3:gf:lem:schrA} and \xlab{p3:gf:cor:factor} (proved in Part~III, \xlab{p3:gf:lem:schrA} and \xlab{p3:gf:cor:factor}); \xlab{p3:gf:latticegen}. Not used: the invariance of $\theta$ under rational points (Part~III, \xlab{p3:gf:lem:globalsplit}), the characters' tame parts,
and the additive character $\psi'$ of (D3).
 \end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace combinations of the $\Fnat_i$]\label{p6:gf:sp:comb}
Let $g_1\in U(S)(\bbA)$ and $\Psi$ a function on $M_{(r+3m)\times3m}(\cO_E/\varpi^2)$. There are $c_i\in\C$, one for each choice $i$, such that for every $g\in U(W_j)(\bbA)$
\[
\sum_ic_i\Fnat_i(g)=\int_{G_{S,\infty}}\varphi^\circ(g_1h')\,\theta[\Psi](g_1h',\iota(g))\,m_{u_1}(h')\,dh' ,
\]
the integral converging absolutely.
\end{lemma}
We use the following vanishing statement, a version of (b) for the pair $(S,W^\flat)$. Let $\mathcal V$ be the space of continuous functions $\psi$ on $U(S)(\bbA)$, left
invariant under $U(S)(E^+)$, right invariant under $K_S(\varpi^2)=\{k\in K_0(S):k\equiv1\bmod\varpi^2\}$, with $|\psi(x)|\le C_N\mathrm{ht}(x)^{-N}$ for every $N$. Let
$e$ be a fixed injection of the basis of $S$ into that of $W^\flat$ and $\mathbf 1_e$ the indicator of the matrices $\equiv$ the inclusion matrix of $e$ modulo $\varpi^2$; let
$h^\flat_c$ run through the fixed representatives of (D6) and $\rho$ through the row lists of (D6).
\begin{lemma}[\AnalysisTag{ANA}\,\AnalysisTag{REP}\enspace reproduction on $(S,W^\flat)$; vanishing form]\label{p6:gf:sp:repS}
Let $g_1\in U(S)(\bbA)$ and $\psi\in\mathcal V$. If $\int_{[U(S)]}\psi(x)\,\theta^{S,W^\flat}_{\upsilon^m,1}[\mathbf 1_e,Q_{h^\flat_c,\rho}](x,h^\flat_c)\,dx=0$ for every $c$ and $\rho$, then
$\int_{G_{S,\infty}}\psi(g_1h')\,m_{u_1}(h')\,dh'=0$.
\end{lemma}
\begin{lemma}[\NumberTag{LIN}\,\NumberTag{AUT}\enspace coefficients on $(S,W^\flat)$; (R$1'$)]\label{p6:gf:sp:R1}
Let $Q$ be a product over $\tau$ of $\Delta'$ polynomials $\det(A\,y^\flat_\tau)$, with $A$ a constant complex $2m\times(6m+1)$ matrix and $y^\flat_\tau$
the block of the Fock variables of $(S,W^\flat)$ at $\tau$ in the positive columns of $S$ (for instance $Q_{h^\flat,\rho}$ for any $h^\flat,\rho$, and
every product of $\Delta'$ minors of size $2m$ in those columns). With the characters $(\upsilon^m,1)$, $\langle v_Q,\Wrep_\infty(h,1)v_Q\rangle=\|v_Q\|^2m_{u_1}(h)$ for every real point $h$ of $U(S)$.
\end{lemma}
\begin{proof}
$S$ is the first space, $W^\flat=I_{6m+1}$ is positive, so the variable $x_{rc}$ has the sign $\varepsilon_c$ of the column, and the twist of $\Wrep(h,1)$ is trivial ($1$ on $\det U(S)$). With
$d\Wrep(E_{ab})=-\sum_rB_{ra}A_{rb}+(6m+1)\delta_{ab}$ (\xlab{p3:gf:fockinputs}(F1)) and $Q$ in the variables of sign $+1$ only: for $a,b$ positive, $-\sum_rx_{rb}\partial_{ra}Q$, which is $0$
for $a\ne b$ (each factor $\det(Ay^\flat)$ with column $a$ of $y^\flat$ replaced by column $b$) and $-\Delta'Q$ for $a=b$; for $a$ positive, $b$ negative, $\sum_r\partial_{ra}\partial_{rb}Q=0$; for
$a,b$ negative, $\sum_rx_{ra}\partial_{rb}Q+(6m+1)\delta_{ab}Q=(6m+1)\delta_{ab}Q$. So \cref{p6:gf:hf:cor}(a) applies with $\mu=u_1=(-\Delta';6m+1)$: $\Phi(h)=\langle v_Q,\Wrep_\infty(h,1)v_Q\rangle$
is continuous, holomorphic of weight $u_1$, with $\Phi(th)=t^{u_1}\Phi(h)$; $u_1$ is dominant with gap $300n_*$ (\cref{p6:gf:sp:weights}), and the circle mean (HD2) for $S$
(\cref{p6:gf:sp:dS}) gives $\Phi=\Phi(1)m_{u_1}$.
\end{proof}

\begin{proof}[Proof of \cref{p6:gf:sp:repS}]

\emph{What changes against (b).} The proof is that of \cref{p6:sl:lem:inputs}(b) (Steps~1--4 of its proof) with: the pair $(S,W^\flat)$ in place of $(W_j,V^\circ)$ ($S$ the first space,
$\rk S=3m$, signs $(+^{2m},-^m)$, order $o_S$; $W^\flat=I_{6m+1}$ positive definite; $6m+1>2\cdot3m$); the characters $(\upsilon^m,1)$ ($\upsilon^m$ on $\det U(W^\flat)$, $1$ on
$\det U(S)$); the weight $u_1$ in place of $u^\circ$; a product $Q_0$ of minors of size $2m$, whose coefficient is \cref{p6:gf:sp:R1}, in place of the highest letter polynomial;
in Step~2 the hypothesis is already given at the class representatives of $W^\flat$, and what is needed there is the span property (R$2'$) below, proved here, in place of the
transformation law \cref{p6:gf:fl:lem:K}; in Step~4 the sharpness (R$3'$) is checked for the characters $(\upsilon^m,1)$.

\emph{Setting.} Let $\lambda_1=\lambda(u_1)$ be the parameter attached to $u_1$ on $S$ (proof of \cref{p6:sl:lem:inputs}(d), read for $S$ as in \cref{p6:gf:sp:dS}), so $m_{u_1}=\prod_\tau
c_{\lambda_{1,\tau}}$. By \cref{p6:gf:sp:weights}, $u_1$ is dominant with gap $\ge300n_*$, so (paragraph ``$\lambda(w)$ has large gap $A$'' of the proof of \cref{p6:sl:lem:inputs}(d), with the rank $3m\le r$)
$\lambda_1$ has the large gap with excess $A=74000fr^3\ge10r^5$ for the signs of $S$; so does $\lambda=-\lambda_1$, and Part~III's results on forms of type apply on $S$
(\xlab{p3:prop:typeiscusp} is stated for any space for whose signs the parameter has the large gap). With $d=d_\lambda=d_{\lambda_1}$, as (R0) of (b) (\xlab{p3:prop:dsanalytic}(e),
\xlab{p3:prop:dsfacts}(e)),
\[
e_\lambda=d\,\overline{c_\lambda}=d\,c_{\lambda_1}=d\,m_{u_1},\qquad \check e_\lambda=\overline{e_\lambda}=e_{\lambda_1}.\tag{R$0'$}
\]
For a polynomial $Q$ in the Fock variables of $(S,W^\flat)$ write $\theta(x,h;Q)=\theta^{S,W^\flat}_{\upsilon^m,1}[\mathbf 1_e,Q](x,h)$ (modulus $\varpi^2$) and, for $\psi\in\mathcal V$,
$\theta_Q\psi(h)=\int_{[U(S)]}\psi(x)\theta(x,h;Q)\,dx$ ($h\in U(W^\flat)(\bbA)$); the integral converges absolutely ($\psi$ is rapidly decreasing, the kernel of moderate growth by
\xlab{p3:lem:moderate}(b), $[U(S)]$ of finite volume).

Let $\psi\in\mathcal V$ satisfy the hypothesis. As $\psi$ is bounded and $c_{\lambda_1}\in L^1$ (\xlab{p3:prop:dsfacts}(d)), by (R$0'$)
\[
\int_{G_{S,\infty}}\psi(g_1h')\,m_{u_1}(h')\,dh'=d^{-1}y(g_1),\qquad y:=R(e_\lambda)\psi .
\]
We show $y=0$.

\emph{Step 1: $y$ is a cusp form of type $e_\lambda$.} $\psi$ is continuous, left $U(S)(E^+)$-invariant, right $K_S(\varpi^2)$-invariant and bounded, so by \xlab{p3:lem:convform} (for $S$ and
$\lambda$) $y\in\cA_\lambda(S,K_S(\varpi^2))$, which is finite dimensional and consists of cusp forms (\xlab{p3:prop:typeiscusp}).

\emph{Step 2: the lifts of $\psi$ vanish.} At $\tau$ let $y^\flat_\tau$ be the $(6m+1)\times2m$ block of the Fock variables of $(S,W^\flat)$ in the positive columns of $S$, and let $\mathcal Q$ be the
span of the polynomials $\prod_\tau\prod_{l<\Delta'}\det(B_{\tau,l}\,y^\flat_\tau)$, $B_{\tau,l}$ arbitrary complex $2m\times(6m+1)$ matrices.

(R$2'$) \emph{For every class representative $h^\flat$ of \textup{(D6)}, $\mathcal Q$ is the span of the $Q_{h^\flat,\rho}$} (\cref{p6:gf:ol:def:data}(D6), \cref{p6:gf:ol:lem:matched}).
By Cauchy--Binet, $\det(By)=\sum_T\det(B_{\cdot,T})\det(y_{T,\cdot})$ over the $2m$-subsets $T$ of the rows of $W^\flat$, so $\det(By)$ depends linearly on the vector
$\beta(B)=(\det B_{\cdot,T})_T$. For $Y=\tau(Y_{h^\flat})$, invertible ((D6)), the vectors $\beta(Y_\rho)$, $\rho$ running through the $2m$-subsets of rows (in increasing order), are the
rows of the $2m$-th compound matrix of $Y$, which is invertible (its inverse is the compound of $Y^{-1}$, again by Cauchy--Binet); so every $\beta(B)$ is a combination of them and
$\det(By)$ is a combination of the $\det(Y_\rho y)$. Expanding the product over $(\tau,l)$ multilinearly, every generator of $\mathcal Q$ is a combination of the $Q_{h^\flat,\rho}$
(a list $\rho_{\tau,l}$ in another order changes only the sign); conversely each $Q_{h^\flat,\rho}$ is a generator.

(R$2''$) \emph{$\Wrep_\infty(1,u)\mathcal Q\subset\mathcal Q$ for $u\in U(W^\flat)(\R)$.} At $\tau$, the rows are the basis of $W^\flat$ (sign $+1$) and the columns that of $S$, so $x_{ac}$ has the sign
$\varepsilon_c$. By (F1) of \xlab{p3:gf:fockinputs} (proved in Part~III), $d\Wrep'(E_{ab})=\sum_cA_{ac}B_{bc}+m\,\delta_{ab}$ ($\upsilon^m$ has weight $m$). For $Q\in\mathcal Q$, which involves only
positive columns ($A=x$, $B=\partial$; for the $m$ negative columns $A=-\partial$, $B=x$ and $-\partial_{ac}x_{bc}Q=-\delta_{ab}Q$),
\[
d\Wrep'(E_{ab})Q=\textstyle\sum_{c\text{ positive}}x_{ac}\partial_{bc}Q=\frac{d}{ds}\Big|_{s=0}Q\bigl((1+sE_{ba})y\bigr),
\]
the substitution acting on the rows of each $y^\flat_\tau$. For a generator, $\det(B(1+sE_{ba})y)=\det((B+sBE_{ba})y)$, whose $s$-derivative at $0$ is a sum of determinants $\det(B'y)$
($B'$ is $B$ with one row replaced by the same row of $BE_{ba}$); by the Leibniz rule $d\Wrep'(Z)\mathcal Q\subset\mathcal Q$ for every complex $Z$. Since $\mathcal Q$ is finite dimensional and consists
of smooth vectors ((F1)), it is stable under the group: for $X$ in the Lie algebra and $D=d\Wrep'(X)|_{\mathcal Q}$, the curve $c(s)=\Wrep_\infty(1,\exp(-sX))\exp(sD)Q$ is differentiable
(product rule: unitary, strongly continuous operators with derivative $-\Wrep_\infty(1,\exp(-sX))d\Wrep'(X)$ on smooth vectors, applied to a $C^1$ curve in the finite-dimensional space
$\mathcal Q$) with $c'(s)=\Wrep_\infty(1,\exp(-sX))(-D+D)\exp(sD)Q=0$; so $\Wrep_\infty(1,\exp sX)Q=\exp(sD)Q\in\mathcal Q$, and $U(W^\flat)(\R)=\prod_\tau U(6m+1)$ is connected.

\emph{Vanishing.} Let $h\in U(W^\flat)(\bbA)$ and $Q\in\mathcal Q$. Write $h_f=\gamma h^\flat_ck$ with $\gamma\in U(W^\flat)(E^+)$, $h^\flat_c$ a representative of (D6) and $k$ in the principal level
$K_{W^\flat}(\varpi^2)=\{k\in K_0(W^\flat):k\equiv1\bmod\varpi^2\}$ (the level at which the classes of (D6) are taken), and put $u=\gamma_\infty^{-1}h_\infty\in U(W^\flat)(\R)$; then $h=\gamma\,h^\flat_c\,u\,k$
in $U(W^\flat)(\bbA)$ (archimedean and finite components commute; $h^\flat_c$ has archimedean part $1$). By (W2), $\theta(x,h;Q)=\theta(x,h^\flat_cuk;Q)$; by \cref{p6:gf:ol:lem:laws}(d) (the tame
parts of $\upsilon^m$ and $1$ are trivial, and $\bar k=1$), $=\theta(x,h^\flat_cu;Q)$; by (W1) and (W4), $=\theta(x,h^\flat_c;Q')$ with $v_{Q'}=\Wrep_\infty(1,u)v_Q$, $Q'\in\mathcal Q$ by (R$2''$). By (R$2'$),
$Q'$ is a combination of the $Q_{h^\flat_c,\rho}$, and the hypothesis of \cref{p6:gf:sp:repS} with the linearity of the kernel in the polynomial gives $\theta_Q\psi(h)=0$.

\emph{Step 3: from $\psi$ to $y$.} Let $Q_0=\prod_\tau\det(y^\flat_{\tau,[2m]})^{\Delta'}$, the product of the minors in the first $2m$ rows of $W^\flat$ and the positive columns; $Q_0\in\mathcal Q$, $Q_0\ne0$,
and by \cref{p6:gf:sp:R1}, $\langle v_{Q_0},\Wrep_\infty(h,1)v_{Q_0}\rangle=\|v_{Q_0}\|^2m_{u_1}(h)$. With $\Pi=\Wrep_\infty(e_{\lambda_1},1)$, an orthogonal projection (\xlab{p3:prop:dsfacts}(e)), (R$0'$)
gives $\langle v_{Q_0},\Pi v_{Q_0}\rangle=d\int\overline{c_{\lambda_1}}\,\|v_{Q_0}\|^2c_{\lambda_1}=\|v_{Q_0}\|^2$, so $\Pi v_{Q_0}=v_{Q_0}$. The unfolding of Step~3 of (b), word for word with $(S,W^\flat)$, $\lambda$, $\lambda_1$
($nn'=3m(6m+1)\le5r^2\le A+1$ for the moments of \xlab{p3:prop:dsfacts}(d), \xlab{p3:lem:moderate}(a),(b) for the Fubini bound), gives $\theta_{Q_0}y=\theta_{\Pi Q_0}\psi=\theta_{Q_0}\psi=0$ by Step~2.

\emph{Step 4: Rallis's injectivity.} Apply \cref{p6:ch:thm:rallis}(ii) to the pair $(S,W^\flat)$ ($n'=6m+1>6m=2n$), $\mathcal A=\cA_\lambda(S,K_S(\varpi^2))$ (cusp forms, finite dimensional, Step~1),
the datum $\varphi=v_{Q_0}\otimes\mathrm{mod}_{\varpi^2}(\mathbf 1_e)$, $S_0$ the places of $E^+$ below the chosen places and $J_{S_0}=\prod_wK(w^2)$, as in Step~4 of (b). \emph{(Sharpness,
\textup{(R$3'$)}.)} At a chosen $w$ the datum is the characteristic function of $x_e+\varpi_w^2M_{(6m+1)\times3m}(\cO_w)$, $x_e$ the inclusion matrix of $e$; ordering the basis of $W^\flat$ with
$e(\text{basis of }S)$ first (an isometry of the standard diagonal space, compatible with the theta functionals by the convention stated before \cref{p6:gf:ol:def:data}), $x_e=x_0$. By the variant of
\cref{p6:ch:lem:masses}(a) with $b=2$ it is sharp for $K(w^2)$ provided $\alpha_w=\chi_b^{-1}$ is trivial on $1+\varpi_w^2\cO_w$; the character on $\det U(S)$ is $1$, so $\chi_b(x)=\upsilon(x)^{-(6m+1)}$,
and $\upsilon(x)=1$ for $x\in\cO_w^\times$ placed at $w$ (Part~III, \xlab{p3:def:weildata}(c)(ii): $\upsilon$ is $\prod_\tau x_\tau/|x_\tau|$ on the ideles with unit finite part, here $1$).
\emph{(Invariance.)} The forms of $\mathcal A$ are invariant under $J_{S_0}\times K^{S_0}=K_S(\varpi^2)$. \emph{(Archimedean factor.)} As in Step~4 of (b), the proof of \cref{p6:ch:thm:rallis} uses the
archimedean datum only through the conclusion of \cref{p6:ch:lem:arch}, for forms $F,F'$ of type $e_\lambda$ on $S$ of any levels (it is applied to $f'$ and $R(g_f)f$). Here
$k(g)=\langle v_{Q_0},\Wrep_\infty(g,1)v_{Q_0}\rangle=\|v_{Q_0}\|^2c_{\lambda_1}=\|v_{Q_0}\|^2d^{-1}e_\lambda$ is integrable, $|\langle F',R(g)F\rangle|\le\|F'\|\|F\|$, and
\[
\int_{G_{S,\infty}}k(g)\langle F',R(g)F\rangle\,dg=\|v_{Q_0}\|^2d^{-1}\langle F',R(e_\lambda)F\rangle=\|v_{Q_0}\|^2d^{-1}\langle F',F\rangle
\]
by the type equation of $F$ (\xlab{p3:def:typeform}(iii)); $A_\infty=\|v_{Q_0}\|^2/d>0$. The doubling identity holds for forms of a type with the large gap (as here, Setting) and all Schwartz--Bruhat data when $n'\ge2n+1$; the truncation needs only $n'\ge2n+1$.
Hence $\theta_\varphi$ is injective on $\mathcal A$; by Step~3, $\theta_\varphi y=\theta_{Q_0}y=0$, so $y=0$, and $\int_{G_{S,\infty}}\psi(g_1h')m_{u_1}(h')\,dh'=d^{-1}y(g_1)=0$.

\emph{Dependencies.} \Cref{p6:gf:sp:R1} (with (HD2) for $S$, proved in \cref{p6:gf:hd:dom,p6:gf:hd:one}, and \cref{p6:gf:hf:cor}); (F1) (proved in the proof of Part~III, \xlab{p3:gf:fockinputs}); \cref{p6:gf:ol:lem:laws}(d) ((W3), with the
Schr\"odinger model \xlab{p3:gf:lem:schrA}, proved in the proof of Part~III, \xlab{p3:gf:lem:schrA}); (W2) (global splitting \xlab{p3:gf:lem:globalsplit}, proved in the proof of Part~III, \xlab{p3:gf:lem:globalsplit}); the item (DSc) of \xlab{p3:prop:dsanalytic}(e), proved in Part~III, \xlab{p3:gf:sutou}(vii); through \xlab{p3:prop:typeiscusp}, Wallach's theorem (\xlab{p3:prop:cuspidal}, Step~2, cited there from an opened source) and the rapid decay of forms of type $e_\lambda$ (proved in Part~III without Siegel sets, \xlab{p3:gf:siegel:decay}); through \cref{p6:ch:thm:rallis}, Borel's fundamental sets used in Step~2 of the proof of \cref{p6:ch:prop:doubling} (\cite[Thm.~4.5]{Borel1963}, opened, proved there; with \xlab{p3:gf:siegel:decay}); through \cref{p6:ch:thm:rallis}: the doubling input (Db) (proved), (Sp) (base item (B5), proved), the base items (B1)--(B5) of \xlab{p3:gf:lem:base}, and \cref{p6:ch:lem:truncation} (proved; the unimodular lattice step rests on Part~III's \xlab{p3:gf:lem:hermbasis}). The transformation law \cref{p6:gf:fl:lem:K} of the kernel vector is not used (its analogue here is (R$2''$), proved above).
The classes of (D6) are those of $U(W^\flat)(\bbA_f)$ modulo the principal level $K_{W^\flat}(\varpi^2)$ (\cref{p6:gf:ol:def:data}(D6)).
 \end{proof}

\begin{proof}[Proof of \cref{p6:gf:sp:comb}, given \cref{p6:gf:sp:repS}]
\emph{The functions $\psi_g$.} For $g\in U(W_j)(\bbA)$ put $\psi_g(x)=\varphi^\circ(x)\,\theta[\Psi](x,\iota(g))$. Then $\psi_g\in\mathcal V$: continuity and left invariance from
\cref{p6:gf:ol:lem:carrier} and (W2); right invariance under $K_S(\varpi^2)$ from \cref{p6:gf:ol:lem:carrier} and \cref{p6:gf:ol:lem:laws}(d) ($\upsilon^m$, $\kappa^\flat$ have trivial
tame parts, and $\bar k=1$ for $k\in K_S(\varpi^2)$); rapid decay as $\varphi^\circ$ is rapidly decreasing (\cref{p6:gf:ol:lem:carrier}) and $|\theta[\Psi](x,\iota g)|\le C_g\mathrm{ht}(x)^A$
(\xlab{p3:lem:moderate}(b)). In particular $h'\mapsto\psi_g(g_1h')m_{u_1}(h')$ is integrable ($\psi_g$ bounded, $m_{u_1}$ integrable by \cref{p6:gf:sp:dS} with $K=1$).

\emph{Linear duality.} On $\mathcal V$ consider the finitely many linear functionals $$L_{c,\rho}(\psi)=\int_{[U(S)]}\psi\,\theta^{S,W^\flat}_{\upsilon^m,1}[\mathbf 1_e,Q_{h^\flat_c,\rho}](\cdot,h^\flat_c)$$
(convergent: $\psi$ rapidly decreasing, the kernel of moderate growth, $[U(S)]$ of finite volume) and $L(\psi)=\int\psi(g_1h')m_{u_1}(h')dh'$. By \cref{p6:gf:sp:repS},
$\bigcap\ker L_{c,\rho}\subset\ker L$. Then $L$ is a linear combination of the $L_{c,\rho}$: the map $\ell=(L_{c,\rho})_{c,\rho}\colon\mathcal V\to\C^n$ has $\ker\ell\subset\ker L$, so $L$ factors as
$\Lambda\circ\ell$ with $\Lambda$ linear on $\ell(\mathcal V)$; extend $\Lambda$ to $\C^n$ and write $\Lambda(z)=\sum a_{c,\rho}z_{c,\rho}$. So there are $a_{c,\rho}$, depending on $g_1$ only, with
$L=\sum a_{c,\rho}L_{c,\rho}$ on $\mathcal V$.

\emph{Products of kernels.} By \cref{p6:gf:ol:lem:laws}(c) (sums in the second space $W'=\widetilde W\oplus W^\flat$, characters $(\upsilon^m,\kappa^\flat\cdot1)$, row blocks),
\[
\theta[\Psi](x,\iota(g))\,\theta^{S,W^\flat}_{\upsilon^m,1}[\mathbf 1_e,Q_{h^\flat,\rho}](x,h^\flat)=\theta^{S,W'}_{\upsilon^m,\kappa^\flat}[\Psi\otimes\mathbf 1_e,PQ_{h^\flat,\rho}](x,(g,1,1,h^\flat)) .
\]
\emph{Fourier expansion.} The additive character $\psi'$ of $\cO_E/\varpi^2$ is primitive by (D3); then $(y,\Lambda)\mapsto\psi'(\tr(\bar y\Lambda))$ is a non-degenerate pairing of the finite groups $M_{N''\times3m}(\cO_E/\varpi^2)$ and $M_{3m\times N''}(\cO_E/\varpi^2)$, and
every function on the first is a combination of the $\psi_\Lambda$: $\Psi\otimes\mathbf 1_e=\sum_\Lambda\widehat\Phi(\Lambda)\psi_\Lambda$. The kernel is linear in the finite datum, and
$PQ_{h^\flat,\rho}=\pm P_{(\Lambda,h^\flat,\rho)}$; with (D7),
\begin{equation*}
    \begin{aligned}
L_{c,\rho}(\psi_g) &= \pm\sum_\Lambda\widehat\Phi(\Lambda)\int_{[U(S)]}\varphi^\circ(x)\theta^{S,W'}_{\upsilon^m,\kappa^\flat}[\psi_\Lambda\bmod\varpi^2,P_{(\Lambda,h^\flat_c,\rho)}](x,g'_{(\Lambda,h^\flat_c,\rho)})\,dx\\
&=\pm\sum_\Lambda\widehat\Phi(\Lambda)\Fnat_{(\Lambda,h^\flat_c,\rho)}(g).
    \end{aligned}
\end{equation*}
Hence, $\int\varphi^\circ(g_1h')\theta[\Psi](g_1h',\iota g)m_{u_1}(h')dh'=L(\psi_g)=\sum_{c,\rho}a_{c,\rho}L_{c,\rho}(\psi_g)=\sum_ic_i\Fnat_i(g)$ with $c_{(\Lambda,h^\flat_c,\rho)}=\pm a_{c,\rho}\widehat\Phi(\Lambda)$,
independent of $g$.
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace holomorphy of the $\Fnat_i$]\label{p6:gf:sp:hol}
Each $\Fnat_i$ is continuous and holomorphic of weight $u-u^\circ$ \textup{(}\cref{p6:gf:peak:def}; in the sense of the proof of (d)\textup{)} at every point.
\end{lemma}
\begin{proof}

\emph{Idea of the proof.} By the third exchange at the trivial twist, $\Fnat_i$ is a constant times a finite combination of theta kernels of the pair
$(W_j,V'')$ whose archimedean data are letter polynomials in the positive letters. In this pair $W_j$ is the first space and acts on the columns; a letter
polynomial is a combination of products of minors in the \emph{leading} columns of the positive letters, so every raising operator of $W_j$ kills it, and
\cref{p6:gf:hf:cor}(a) gives holomorphy. The weight is computed from the diagonal of (F1) and equals $u-u^\circ$. (In the pair $(S,W')$ of the definition of
$\Fnat_i$, $W_j$ acts on the rows and the staircase minors of $P_i$ are not killed; this is why the exchange is needed.)

\emph{Step 1: $\Fnat_i$ as a class sum.} Take the trivial twist $\vartheta=1$ ($Q(1)=\emptyset$, an $m$-fold twist, \cref{p6:def:twist}; $\mathfrak m_1=\varpi^2$). Then
\cref{p6:gf:ol:lem:ex3} gives $\Fnat_i=c'_1\mathcal L_{1,i}$. By Step~4 of the proof of \cref{p6:gf:ol:lem:leftside} (at $\vartheta=1$),
\[
\Fnat_i(g)=c'_1\,\mathcal L_{1,i}(g)=c'_1\sum^{\mathrm{cl}}_{h\in J_\Lambda}\theta''_{1,\Lambda}\bigl[\ell(\Upsilon_{1,i}(h))\bigr](g,(1,h))\qquad(g\in U(W_j)(\bbA)),
\]
a finite linear combination (the class sum is a finite weighted sum, \cref{p6:ex:ss:classsum}) of functions
\[
K_{\xi,h}(g)=\theta^{W_j,V''}_{\upsilon^{r_-},\nu''_1}[c_\Lambda,\ell(\xi)](g,(1,h)),\qquad \xi\in W_{\mu^+},\ h\in U(V'')(\bbA_f)
\]
(\cref{p6:gf:ol:def:first}(F3), modulus $\varpi^2$). It suffices to show that each $K_{\xi,h}$ is holomorphic of weight $u-u^\circ$ at every point: the
extensions of finitely many functions holomorphic of one weight add, and continuity of $\Fnat_i$ is in \cref{p6:gf:rep:psi}. (Whether $c'_1\ne0$ does not
matter here.)

\emph{Step 2: one kernel as a coefficient.} Fix $\xi$, $h$ and $x\in U(W_j)(\bbA)$, and let $\phi_f$ be the finite datum $\mathrm{mod}_{\varpi^2}(c_\Lambda,\cdot)$ of $K_{\xi,h}$. For
$g\in G_\infty$, (W1) and (W4) of Part~III (\xlab{p3:lem:weilformulas}) give $K_{\xi,h}(xg)=\ell_x(\Wrep_\infty(g,1)v)$, where $v$ is the polynomial Fock vector of $\ell(\xi)$
and $\ell_x(w)=\theta_{w\otimes\phi_f}(x,(1,h))$. By Part~III, \xlab{p3:lem:moderate}(b), $\ell_x$ is a continuous linear form on the Banach space $X_\infty$. By
\cref{p6:gf:ol:def:data}(D5)--(D7) and \cref{p6:gf:con:def:weights}, $\ell(\xi)=\sum_\iota(G_{\mu^+}\xi)_\iota\,b_\iota(X^+)$, and each $b_\iota(X^+)=\prod_\tau b_{\iota_\tau}(X^+_\tau)$ is a tensor
product over $\tau$ of products of minors of $X^+_\tau$ in rows of $V''$ and in the \emph{leading} columns: a column of height $h'$ of $\mu^+_\tau$ contributes a minor in the
columns of $X^+_\tau$ numbered $0,\dots,h'-1$, i.e.\ in the positive basis vectors of $W_j$ numbered $0,\dots,h'-1$ (\cref{p6:gf:con:def:weights}; all heights are $\le r_+$,
\cref{p6:gf:con:lem:muplus}). By linearity it suffices to show that each $b_\iota(X^+)$ satisfies the hypothesis of \cref{p6:gf:hf:cor}(a), for the action
$g\mapsto\Wrep_\infty(g,1)$ of $G_\infty=U(W_j)(\R)$, the order $o$ of \cref{p6:gf:peak:def} and the weight $\mu=u-u^\circ$.

\emph{Step 3: the derived action.} Work at one $\tau$. In the pair $(W_j,V'')$ the columns are the basis of $W_j$ (signs $\varepsilon_c$, \xlab{p3:def:Yj}(d)), the rows the
$N''$ vectors of the positive definite $V''$, so the variable $x_{rc}$ has the sign $\varepsilon_c$. The characters are $a=\upsilon^{r_-}$ on $\det U(V'')$ and $b=\nu''_1$ on
$\det U(W_j)$; by \cref{p6:gf:ol:def:data}(D2), $\nu''_1=\mu^0_j\upsilon^{e''}$ has the weight $\mathrm w_b=e''-\kappa_j(\tau)$ at $\tau$ ($\mu^0_j$ has weight $-\kappa_j$, $\upsilon$ weight $1$).
By (F1) of \xlab{p3:gf:fockinputs} (proved in Part~III), $d\Wrep(E_{ab})=-\sum_rB_{ra}A_{rb}+(N''-\mathrm w_b)\delta_{ab}$. Let $F=b_\iota(X^+_\tau)$; it involves only variables of
positive columns, for which $A=x$, $B=\partial$; for a negative column $c$, $A_{rc}=-\partial_{rc}$, $B_{rc}=x_{rc}$.
\begin{itemize}
\item $a,b$ positive: $d\Wrep(E_{ab})F=-\sum_r\partial_{ra}x_{rb}F+(N''-\mathrm w_b)\delta_{ab}F=-\sum_rx_{rb}\partial_{ra}F-\mathrm w_b\delta_{ab}F$ (as $\partial_{ra}x_{rb}=x_{rb}\partial_{ra}+\delta_{ab}$, summed over the $N''$ rows). The operator $\sum_rx_{rb}\partial_{ra}$ is a derivation; on a minor
 $M$ of $X^+_\tau$ in the columns $0,\dots,h'-1$ it gives $0$ if $a\ge h'$ and, if $a<h'$, the minor with column $a$ replaced by column $b$. If $o_a<o_b$, i.e.\ (both being
 positive) $a$ has the larger number, then $a<h'$ implies $b<h'$, the new minor has two equal columns and vanishes. So $d\Wrep(E_{ab})F=0$ for $o_a<o_b$, and
 $d\Wrep(E_{aa})F=(-\deg_a-\mathrm w_b)F$ by Euler's identity, where $\deg_a=\sum_{h'>a}\kappa^+_\tau(h')$ is the number of columns of $\mu^+_\tau$ of height $>a$ (the same for
 every $\iota$).
\item $a$ positive, $b$ negative (always $o_a<o_b$): $d\Wrep(E_{ab})F=\sum_r\partial_{ra}\partial_{rb}F=0$, as $F$ has no variable in the column $b$.
\item $a,b$ negative: $d\Wrep(E_{ab})F=\sum_rx_{ra}\partial_{rb}F+(N''-\mathrm w_b)\delta_{ab}F=(N''-\mathrm w_b)\delta_{ab}F$.
\end{itemize}
Hence $d\Wrep(E_{ab})F=0$ whenever $o_a<o_b$, and $d\Wrep(E_{aa})F=\mu_{\tau,a}F$ with
\[
\mu_{\tau,a}=-\textstyle\sum_{h'>a}\kappa^+_\tau(h')-e''+\kappa_j(\tau)\quad(\varepsilon_a=1),\qquad \mu_{\tau,a}=N''-e''+\kappa_j(\tau)\quad(\varepsilon_a=-1).
\]

\emph{Step 4: $\mu=u-u^\circ$.} Recall $r_+=k+j-1$, $r_-=m-j$, $k=r+1-m$, $e''=j+\frac{t+k-1}2$, $\Delta=2r^8$, $\Delta'=r^8-\frac{t+1}2$, $n^\circ=\rk V^\circ=t-9m-1$, and that
$\lambda^*_{\tau,a}=-\varsigma_\tau(a)$ is strictly increasing in the number $a$ (proof of \cref{p6:gf:peak:weights}); in particular
$\operatorname{sgn}(\lambda^*_{\tau,a}-\lambda^*_{\tau,a'})=\operatorname{sgn}(a-a')$ in the formula for $u$ (\cref{p6:gf:peak:def}). Also
$\varsigma_\tau(r_+-1)=r^8-\kappa_j(\tau)$ (proof of \cref{p6:gf:ol:lem:columns}), and for $a\ge k-1$, $\lambda^*_{\tau,a}=\kappa(\tau)+(a+2-k)\Delta$ with
$\kappa_j(\tau)=\kappa(\tau)+j\Delta+r^8$ (the two values of $\varsigma_\tau(r_+-1)$).

\emph{$\varepsilon_a=1$} ($0\le a\le r_+-1$). By \cref{p6:gf:con:lem:muplus} and telescoping, $\sum_{h'>a}\kappa^+_\tau(h')=\varsigma_\tau(a)-\varsigma_\tau(r_+-1)-(r_+-1-a)+\Delta'$,
so $\mu_{\tau,a}=-\varsigma_\tau(a)-a+r_+-1+\frac{t+1}2-e''=\lambda^*_{\tau,a}-a+\frac k2-1$. On the other side,
$\sum_{a'\ne a}\varepsilon_{a'}\operatorname{sgn}(a-a')=a-(r_+-1-a)+r_-$, so $u_{\tau,a}=\lambda^*_{\tau,a}-a-\frac12+\frac{r_+-r_-}2=\lambda^*_{\tau,a}-a+\frac k2-1-\frac m2+j$, and
$u^\circ_{\tau,a}=j-\frac m2$ ($m$ even). So $u_{\tau,a}-u^\circ_{\tau,a}=\mu_{\tau,a}$.

\emph{$\varepsilon_a=-1$} ($r_+\le a\le r-1$). Put $s=r-1-a\in\{0,\dots,r_--1\}$. Then $a+2-k=m-s$, so $\lambda^*_{\tau,a}=\kappa_j(\tau)-r^8+(r_--s)\Delta$, and
$\sum_{a'\ne a}\varepsilon_{a'}\operatorname{sgn}(a-a')=r_+-(a-r_+)+(r-1-a)$, so $u_{\tau,a}=\lambda^*_{\tau,a}+r_++s+\frac{1-r}2$. By \cref{p6:gf:con:lem:muminush},
$\sum_{s<h'<n^\circ}\kappa^-_\tau(h')=(r_--1-s)(\Delta-1)+\Delta'$, so $u^\circ_{\tau,a}=j-\frac m2+n^\circ+(r_--1-s)(\Delta-1)+\Delta'$. Subtracting ($\Delta=2r^8$, $r_++r_-=r$),
\[
u_{\tau,a}-u^\circ_{\tau,a}=\kappa_j(\tau)+r-1+\tfrac{1-r}2-j+\tfrac m2-(t-9m-1)+\tfrac{t+1}2=\kappa_j(\tau)+\tfrac{r-t}2+9m+1-j+\tfrac m2 ,
\]
and $\mu_{\tau,a}=r+9m+1-j-\frac{t+r-m}2+\kappa_j(\tau)$ is the same number.

\emph{Step 5: conclusion.} By Steps~3 and~4 each $b_\iota(X^+)$ satisfies the hypothesis of \cref{p6:gf:hf:cor}(a) with $\mu=u-u^\circ$, at every place. Applied with the
continuous linear form $\ell_x$ of Step~2, the corollary shows that $g\mapsto\ell_x(\Wrep_\infty(g,1)v_{b_\iota})$ is holomorphic of weight $u-u^\circ$ on $G_\infty$; summing over $\iota$,
$g\mapsto K_{\xi,h}(xg)$ is holomorphic of weight $u-u^\circ$. As $x$ was arbitrary, $K_{\xi,h}$, and by Step~1 $\Fnat_i$, is holomorphic of weight $u-u^\circ$ at every point.

\emph{Dependencies.} Through \cref{p6:gf:ol:lem:ex3} and \cref{p6:gf:ol:lem:leftside}: everything declared for them in the proof of \cref{p6:sl:prop:oneline} (``Dependencies inherited'': the
explicit exchange \cref{p6:ex:thm:explicit} with what it inherits, \cref{p6:hv:rem:nocirc}(iii)). Directly: (F1) of \xlab{p3:gf:fockinputs} (proved in the proof of Part~III, \xlab{p3:gf:fockinputs}, with Step~3 of its proof through \cref{p6:gf:hf:cor}),
\xlab{p3:lem:moderate}, \cref{p6:gf:rep:psi} (continuity) and \cref{p6:ex:ss:classsum}. Not used: the non-vanishing of $c'_1$ (\cref{p6:sl:prop:kappa}), (FP).
 \end{proof}

\begin{proof}[Proof of \cref{p6:sl:lem:inputs}\textup{(c)}, given \cref{p6:gf:sp:carrier,p6:gf:sp:coeffP,p6:gf:sp:sparse,p6:gf:sp:repS,p6:gf:sp:hol}]
Let $g_1$ be a peak of $\varphi^\circ$ and $K_0$ as in \cref{p6:gf:sp:K0}: bounded, $K_0(1)\ne0$. Put $\delta=2b^{-20n_*}B^{7n_*}|K_0(1)|>0$. Then
$(4B^{7n_*}+1)\delta\le10B^{14n_*}b^{-20n_*}|K_0(1)|=10\cdot5^{14n_*}b^{-6n_*}|K_0(1)|<|K_0(1)|$, since $b^6>10\cdot5^{14}$ (\xlab{lem:data-basic}(b)).

Let $x\in U(W_j)(\bbA)$ with $\lambda_1(x)\ge(5b^{24})^{-1/2}$. By \cref{p6:gf:sp:carrier}(iii) and \cref{p6:gf:sp:min}, $\lambda^S_1(g_1)\lambda^{\widetilde W}_1(\iota(x))\ge b^{-13}$. Apply
\cref{p6:gf:sp:sparse} to $S_1=S$, $T_1=\widetilde W$ (ranks $3m$, $r+3m\le t$), the characters $\upsilon^m$, $\kappa^\flat$ (trivial tame parts, (D2)), $Q=P$ and $(x_1,y_1)=(g_1,\iota(x))$. $P$ is
homogeneous of degree $d=\sum_\tau\bigl(m(\#\iota_\tau+N''+m)+2m\sum_{h<r_+}c_h(\tau)\bigr)$ (each $\det(y^{--}_\tau)$ is an $m\times m$ minor, each $\det(y_{\tau,h})$ a
$2m\times2m$ minor). Since $\sum_{h<r_+}c_h(\tau)\le\#\iota_\tau$ (the $c_h(\tau)$ count columns of $\mu^+$) and $\#\iota_\tau+N''+2m\le5b$ (proof of \cref{p6:gf:sp:weights}),
$d\le\sum_\tau3m(\#\iota_\tau+N''+2m)\le15fmb\le b^{3/2}$, as $15fm\le30x^{12.5}\le b^{1/2}$ (\xlab{lem:data-basic}(i), \xlab{def:data}(R1)).
This gives $\Psi$ with
\[
|\theta[\Psi](g_1h',\iota(x)\iota(h))-c_P(h',\iota(h))|\le b^{-20n_*}(|h'||h|)^{6n_*}c_P(1,1)\qquad(h'\in G_{S,\infty},\ h\in G_\infty),
\]
using $|\iota(h)|=|h|$ ($|h|\ge1$). Let $c_i$ be the numbers of \cref{p6:gf:sp:comb} for $g_1,\Psi$ and $K_x(h)=\sum_ic_i\Fnat_i(xh)$. As $\iota(xh)=\iota(x)\iota(h)$,
\[
K_x(h)-K_0(h)=\int_{G_{S,\infty}}\varphi^\circ(g_1h')\,A_h(h')\,m_{u_1}(h')\,dh',\qquad A_h(h')=\theta[\Psi](g_1h',\iota(x)\iota(h))-c_P(h',\iota(h)),
\]
both integrals converging absolutely (\cref{p6:gf:sp:comb,p6:gf:sp:K0}). The function $h'\mapsto\varphi^\circ(g_1h')A_h(h')$ is continuous and bounded by
$2|\varphi^\circ(g_1)|\,b^{-20n_*}|h|^{6n_*}c_P(1,1)\cdot|h'|^{6n_*}$. \Cref{p6:gf:sp:dS} with $N=6n_*$, $w=u_3$, $w'=u_1$ gives
\[
|K_x(h)-K_0(h)|\le2|\varphi^\circ(g_1)|c_P(1,1)J_{u_3}\,b^{-20n_*}B^{7n_*}|h|^{6n_*}=\delta|h|^{6n_*},
\]
by \cref{p6:gf:sp:K0}. Finally $K_x$ is a finite combination of the functions $h\mapsto\Fnat_i(xh)$, each holomorphic of weight $u-u^\circ$ (\cref{p6:gf:sp:hol}); the
extensions add, so $K_x$ is holomorphic of weight $u-u^\circ$.
\end{proof}

\begin{remark}[normalisation; relation to the formal proof]\label{p6:gf:sp:rem}
The formal proof states (c) with $\delta=2b^{-19n_*}|K_0(1)|$, using its own bound $2|\varphi^\circ(g_1)|cb^{n_*}J$ for the integral; here the cruder bound of (d),
$cB^{7n_*}J$, is used, which gives $\delta=2b^{-20n_*}B^{7n_*}|K_0(1)|$; both satisfy $(4B^{7n_*}+1)\delta<|K_0(1)|$. The real point of $U(S)$ at which the carrier is evaluated is a
peak; one version of the formal proof uses a point with $|\varphi^\circ|$ near its maximum; the difference is immaterial.
\end{remark}

\emph{Dependencies.} No box of its own is left: \cref{p6:gf:sp:carrier}, \cref{p6:gf:sp:coeffP}, \cref{p6:gf:sp:sparse}, \cref{p6:gf:sp:repS} and \cref{p6:gf:sp:hol} are proved
above, with the tools \cref{p6:gf:hf:lem,p6:gf:hf:cor,p6:gf:sp:R1}. Inherited: the cited items behind Part~III's (FJ2) (proved there; \cref{p6:rem:inherits}(2)) through the tail bound of (d); Part~V's \xlab{p5:B2a:prop:HC} and \xlab{p5:B2a:lem:clambda}(b),(d) read for $U(2m,m)$ (\cref{p6:gf:sp:dS}),
with their inherited items; the model of Part~III (\xlab{p3:gf:prop:realisation}, (B1), (B2); Part~III proved), the Fock model
(F1) with Step~3 of its proof (Part~III), the Schr\"odinger model \xlab{p3:gf:lem:schrA} (Part~III), \xlab{p3:gf:cor:factor}, \xlab{p3:gf:lem:sum}(a),(b), \xlab{p3:gf:loc:psi0}(c),
\xlab{p3:lem:weildataexist}(a),(b), \xlab{p3:lem:chosen}, \xlab{p3:lem:moderate}, the identification $X_\infty=\mathcal S_\infty$ (Part~III), Part~II's (L1), (L2) and \xlab{lem:data-basic}(b),(g),(i),(j)
(in the sparse sums, the coefficient lemma and the holomorphy lemmas); \cref{p6:gf:ol:lem:columns} with \cref{p6:gf:con:lem:muplus}; the kernel laws \cref{p6:gf:ol:lem:laws}(c),(d) and
\cref{p6:gf:ol:lem:matched}, \cref{p6:gf:ol:lem:carrier}; the left invariance of $\psi_g$ in the proof of \cref{p6:gf:sp:comb} through (W2), i.e.\ Part~III's global splitting
\xlab{p3:gf:lem:globalsplit} (proved in Part~III); (D3) ($\psi'$ primitive; used in \cref{p6:gf:sp:comb} only).
(HD1), (HD2) of \cref{p6:gf:hds:base} for the signature of $S$ are proved in Part~VI, written for any signs and any order with the positive indices first.
Through \cref{p6:gf:sp:hol}: everything inherited by \cref{p6:gf:ol:lem:ex3,p6:gf:ol:lem:leftside} (the explicit exchange \cref{p6:ex:thm:explicit} with the base items it inherits, \cref{p6:hv:rem:nocirc}(iii)).
Through \cref{p6:gf:sp:repS} and \cref{p6:gf:sp:carrier}(ii): \cref{p6:ch:thm:rallis} with (Db) and (Sp) (both proved in Part~III), the base items (B1)--(B5) (proved), \cref{p6:ch:lem:truncation} (proved; the unimodular lattice step rests on Part~III's \xlab{p3:gf:lem:hermbasis}), and, through \xlab{p3:prop:dsanalytic}(e) (forms of type on $S$), its item (DSc), proved in Part~III, \xlab{p3:gf:sutou}(vii), and, through \xlab{p3:prop:typeiscusp}, Wallach's theorem (\xlab{p3:prop:cuspidal}, Step~2, cited there from an opened source) and the rapid decay of forms of type $e_\lambda$ (proved in Part~III without Siegel sets, \xlab{p3:gf:siegel:decay}); through \cref{p6:ch:thm:rallis}, Borel's fundamental sets used in Step~2 of the proof of \cref{p6:ch:prop:doubling} (\cite[Thm.~4.5]{Borel1963}, opened, proved there; with \xlab{p3:gf:siegel:decay}).
 (a)--(c) are proved above and (d) below, with \cref{p6:gf:hds:base} proved in Part~VI (and modulo the inherited items declared in each part).

\emph{Setting and the reading of the notions.} By the frame of $W_j$ at the real places, $G_\infty=\prod_{\tau\in\Phi}U(\operatorname{diag}\varepsilon)$, $f$
factors, $\varepsilon\in\{\pm1\}^r$ the signs of $W_j$, with the Haar measure $dh=\prod_\tau\mu_{\operatorname{diag}\varepsilon}$ of Part~III,
\xlab{p3:def:measures} (Part~V's (N2), \xlab{p5:B2a:ss:norm}); $\|g\|$ is the operator norm, $|h|=\max_\tau\|h_\tau\|\ge1$. We make precise the notions
of \cref{p6:sl:lem:inputs}(d) in the form of the formal proof.
\begin{itemize}
\item An \emph{order} is an injective $o\in\Z^r$ with $o_i<o_j$ whenever $\varepsilon_i=1$, $\varepsilon_j=-1$; it is fixed. A weight $w=(w_\tau)\in(\Z^r)^\Phi$ is
 \emph{dominant} if $w_{\tau,j}\le w_{\tau,i}$ whenever $\varepsilon_i=\varepsilon_j$ and $o_i<o_j$; it has \emph{gap} $\gamma$ if $w_{\tau,i}+\gamma\le w_{\tau,j}$
 whenever $\varepsilon_i=1$, $\varepsilon_j=-1$. For $\theta\in\R$ put $t_\theta=\operatorname{diag}(e^{2\pi i\theta o_1},\dots,e^{2\pi i\theta o_r})$ at every $\tau$, and
 $\langle o,w\rangle=\sum_\tau\sum_io_iw_{\tau,i}$.
\item A function $\Phi$ on $G_\infty$ is \emph{holomorphic of weight $w$} if there is a function $\Phi'$ on $\prod_\tau\GL_r(\C)$, complex analytic at every
 point $hb$ with $h\in G_\infty$ and $b\in\mathsf B$, such that $\Phi'(hb)=b^w\Phi(h)$ for all such $h,b$; here $\mathsf B$ is the group of tuples of invertible
 matrices $b_\tau$ with $(b_\tau)_{ik}=0$ whenever $o_k<o_i$, and $b^w=\prod_\tau\prod_i(b_\tau)_{ii}^{w_{\tau,i}}$. A function on $U(W_j)(\bbA)$ is holomorphic
 of weight $w$ if $h\mapsto\Phi(xh)$ is, for every $x$.
\item For $w$ dominant with gap $\gamma>500r^3+A+r+1$ ($A\ge0$), let $\lambda(w)_\tau$ be the vector with entries
 $\lambda(w)_{\tau,i}=w_{\tau,i}+\frac{r+1}2-\varrho(i)$, $\varrho(i)\in\{1,\dots,r\}$ the rank of $o_i$ among $o_1,\dots,o_r$ (the formal proof's
 parameter, statement read), and let $m_w(h)=\prod_\tau c_{\lambda(w)_\tau}(h_\tau)$, where $c_\lambda$ is Part~III's lowest-$K$-type coefficient,
 normalised by $c_\lambda(1)=1$ (\xlab{p3:def:typeform}, \xlab{p3:prop:dsfacts}; Part~V, \xlab{p5:B2a:eq:realisation}). This is the \emph{basic
 holomorphic coefficient}; $J_w=\int_{G_\infty}|m_w|^2$.
\end{itemize}
\emph{$\lambda(w)$ has large gap $A$.} Its entries lie in $\frac{r-1}2+\Z$. If $\varepsilon_i=\varepsilon_j$ and $o_i<o_j$, then $\varrho(i)<\varrho(j)$ and
$w_{\tau,i}\ge w_{\tau,j}$, so $\lambda(w)_{\tau,i}>\lambda(w)_{\tau,j}$; if $\varepsilon_i=1$, $\varepsilon_j=-1$, then
$\lambda(w)_{\tau,j}-\lambda(w)_{\tau,i}\ge\gamma-(r-1)>500r^3+A$. So the entries are distinct and entries at indices of opposite sign differ by more than
$500r^3+A$: $\lambda(w)_\tau$ is a Harish-Chandra parameter with large gap $A$ in the sense of Part~V, \xlab{p5:B2a:ss:coefficient} (read with $l=2\lambda$).

\begin{lemma}[\AnalysisTag{REP}\enspace the holomorphic discrete series]\label{p6:gf:hds:base}
Let $w$ be dominant with gap $\gamma>500r^3+A+r+1$, $A\ge10r^5$.
\begin{enumerate}[label=\textup{(HD\arabic*)}]
\item $m_w$ is holomorphic of weight $w$; i.e.\ the discrete series with parameter $\lambda(w)_\tau$ is holomorphic, with lowest $K$-type of highest
 weight $w_\tau$ for the order $o$, and the coefficient of its highest-weight vector extends holomorphically with $\mathsf B$-weight $w$ (the formal proof
 identifies it with an explicit quotient of products of principal minors, holomorphic of weight $w$).
\item \textup{(circle mean)} If $\Phi$ is holomorphic of weight $w$ and continuous, then for every $h\in G_\infty$
 \[
 \int_0^1e^{-2\pi i\langle o,w\rangle\theta}\,\Phi(t_\theta h)\,d\theta=\Phi(1)\,m_w(h).
 \]
\end{enumerate}
These are the facts that the holomorphic discrete series is realised on holomorphic functions on $G_\infty\mathsf B$ (Harish-Chandra; in this
form Knapp \cite[Thm.~6.6, p.~158; Lemma~6.8, p.~160]{Knapp1986}), written for Part~III's $\pi_{\lambda(w)}$; they are proved below without Knapp's model
(\cref{p6:gf:hd:rem}).
\end{lemma}

\emph{Idea of the proof.} The Lie algebra of $\mathsf B$ acts on the highest-weight vector $v$ of the lowest $K$-type by the character of weight $w$:
the diagonal by the weight, the compact root vectors in $\mathsf B$ kill $v$ because it is a highest-weight vector, and the noncompact ones kill it
because, by Blattner's formula, no $K$-type of the representation lies below the lowest one in the direction of the centre of $\mathfrak k$. A function on
$G$ with this infinitesimal behaviour extends holomorphically to the open set $G\mathsf B$ (Cauchy--Riemann equations); this is (HD1). For (HD2): a
function that is holomorphic of weight $w$ and transforms under the left circle by the character $e^{2\pi i\langle o,w\rangle\theta}$ is invariant under
conjugation by $t_s=\operatorname{diag}(s^{o_i})$ for real $0<s\le1$, and this conjugation contracts the lower unipotent part of the big cell to $1$; so
such a function is determined by its value at $1$. The circle mean of $\Phi$ and $\Phi(1)m_w$ are two such functions with the same value at $1$.

\emph{Notation.} We work at one real place first. We write the rank as $r$; nothing below uses more about $r$, $\varepsilon$ and $o$
than: $\varepsilon\in\{\pm1\}^r$ and $o\in\Z^r$ injective with $o_i<o_j$ whenever $\varepsilon_i=1$, $\varepsilon_j=-1$ (so all of it applies to $S$ in
\cref{p6:gf:sp:dS}, with its rank, signs and order). Let $J=\operatorname{diag}\varepsilon$, $G=U(J)=\{g\in\GL_r(\C):g^*Jg=J\}$ with Lie algebra
$\mathfrak g=\{X:X^*J+JX=0\}$, so that $\mathfrak g\oplus i\mathfrak g=M_r(\C)$; $K=G\cap U(r)$, $T\subset K$ the diagonal unitary matrices;
$I_\pm=\{i:\varepsilon_i=\pm1\}$, $p=\#I_+$, $q=\#I_-$. For a matrix $x$, $x_{++}$, $x_{+-}$, $x_{-+}$, $x_{--}$ are its blocks with rows and columns in
$I_\pm$ (no reordering is needed). $\mathsf B$ is the group of invertible $b$ with $b_{ik}=0$ whenever $o_k<o_i$, with Lie algebra
$\mathfrak b=\{Y\in M_r(\C):Y_{ik}=0\text{ whenever }o_k<o_i\}$; as $o_i<o_k$ for $i\in I_+$, $k\in I_-$, every $b\in\mathsf B$ has $b_{-+}=0$. For
$w\in\Z^r$, $b\mapsto b^w=\prod_ib_{ii}^{w_i}$ is a holomorphic character of $\mathsf B$ (the diagonal of a product of matrices of $\mathsf B$ is the product
of the diagonals), with differential $dw(Y)=\sum_iw_iY_{ii}$ on $\mathfrak b$; for $t\in T$, $t^w=\prod_it_i^{w_i}$ as in Part~III. For
$s\in\C^\times$ put $t_s=\operatorname{diag}(s^{o_1},\dots,s^{o_r})\in\mathsf B$; for $s=e^{2\pi i\theta}$ this is the element $t_\theta\in T$, and
$t_\theta^{\,w}=e^{2\pi i\theta\sum_io_iw_i}$. Number the indices $\sigma(1),\dots,\sigma(r)$ so that $o_{\sigma(1)}<\dots<o_{\sigma(r)}$; $\Delta_k(x)$ is the
minor of $x$ on the rows and columns $\sigma(1),\dots,\sigma(k)$ ($\Delta_0=1$), and $\mathsf N^-$ is the group of $n$ with $n_{ii}=1$ and $n_{ik}=0$
whenever $o_i<o_k$. $E_{ik}$ is the matrix unit and $\|\cdot\|$ the operator norm.

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace the open set $G\mathsf B$]\label{p6:gf:hd:dom}
The domain has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G\cap\mathsf B=T$.
\item For $x\in\GL_r(\C)$ with $x_{++}$ invertible put $Z(x)=x_{-+}x_{++}^{-1}$. Then
 $G\mathsf B=\Omega:=\{x\in\GL_r(\C):x_{++}\text{ invertible},\ \|Z(x)\|<1\}$ \textup{(}if $p=0$ or $q=0$ the conditions are empty and $\Omega=\GL_r(\C)$\textup{)}.
 In particular $G\mathsf B$ is open in $\GL_r(\C)$, and $G\mathsf B\,\mathsf B=G\mathsf B$.
\item If $x\in G\mathsf B$ and $s\in\C$, $0<|s|\le1$, then $t_sx\in G\mathsf B$.
\item If $\Delta_k(x)\neq0$ for $k=1,\dots,r$, then $x=n\beta$ with $n\in\mathsf N^-$, $\beta\in\mathsf B$, and $\beta_{\sigma(k)\sigma(k)}=\Delta_k(x)/\Delta_{k-1}(x)$.
 For $n\in\mathsf N^-$, $t_snt_s^{-1}\to1$ as $s\to0$, $s>0$. The set $\{x\in G\mathsf B:\Delta_k(x)\ne0\ (1\le k\le r)\}$ is dense in $G\mathsf B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $g\in G\cap\mathsf B$. From $g^*Jg=J$, $g^{-1}=Jg^*J$; $g^*$, hence $Jg^*J$, has $(i,k)$ entry $0$ whenever $o_i<o_k$, while $g^{-1}\in\mathsf B$ has
$(i,k)$ entry $0$ whenever $o_k<o_i$. So $g^{-1}$, hence $g$, is diagonal, and $g^*Jg=J$ gives $|g_{ii}|=1$. Conversely $T\subset G\cap\mathsf B$.

(b) If $p=0$ or $q=0$, then $G=U(r)$ and every $x\in\GL_r(\C)$ is $u\beta$ with $u$ unitary and $\beta\in\mathsf B$ (Gram--Schmidt applied to the
columns $x e_{\sigma(1)},\dots,xe_{\sigma(r)}$ in this order). Let now $p,q\ge1$.
\emph{$G\mathsf B\subset\Omega$.} Let $h\in G$, $b\in\mathsf B$. The $(+,+)$ block of $h^*Jh=J$ reads $h_{++}^*h_{++}-h_{-+}^*h_{-+}=1$, so $h_{++}$ is invertible
and $Z(h)^*Z(h)=h_{++}^{-*}(h_{++}^*h_{++}-1)h_{++}^{-1}=1-(h_{++}h_{++}^*)^{-1}$, whence $\|Z(h)\|<1$. As $b_{-+}=0$, $(hb)_{++}=h_{++}b_{++}$ and
$(hb)_{-+}=h_{-+}b_{++}$, with $b_{++}$ invertible ($b$ is block upper triangular and invertible); so $(hb)_{++}$ is invertible and $Z(hb)=Z(h)$.
\emph{$\Omega\subset G\mathsf B$.} Let $x\in\Omega$, $Z=Z(x)$, and let $h$ have blocks $h_{++}=A$, $h_{+-}=Z^*D$, $h_{-+}=ZA$, $h_{--}=D$ with
$A=(1-Z^*Z)^{-1/2}$, $D=(1-ZZ^*)^{-1/2}$ (positive definite since $\|Z\|<1$). Multiplying out with $(h^*)_{+-}=AZ^*$, $(h^*)_{-+}=DZ$:
$(h^*Jh)_{++}=A(1-Z^*Z)A=1$, $(h^*Jh)_{+-}=AZ^*D-AZ^*D=0$, $(h^*Jh)_{-+}=DZA-DZA=0$, $(h^*Jh)_{--}=D(ZZ^*-1)D=-1$; so $h\in G$, and $Z(h)=Z$. For
$y\in\{x,h\}$ the matrix $\bigl(\begin{smallmatrix}1&0\\-Z&1\end{smallmatrix}\bigr)y$ (blocks for $I_+,I_-$) has $(-,+)$ block $y_{-+}-Zy_{++}=0$; hence
$h^{-1}x=P$ with $P$ invertible and $P_{-+}=0$, so $P_{++}$, $P_{--}$ are invertible. By Gram--Schmidt (columns in the order of $o$) $P_{++}=u_+\beta_+$,
$P_{--}=u_-\beta_-$ with $u_\pm$ unitary and $\beta_\pm$ upper triangular for $o$. With $u=\operatorname{diag}(u_+,u_-)\in K\subset G$ (block diagonal unitary
matrices commute with $J$), $u^{-1}P$ has blocks $\beta_+$, $u_+^{-1}P_{+-}$, $0$, $\beta_-$, so it lies in $\mathsf B$, and $x=(hu)(u^{-1}P)\in G\mathsf B$.
$\Omega$ is open (continuity of inversion and of $Z$), and $\Omega\mathsf B=\Omega$ by the computation $Z(xb)=Z(x)$ above (it used only $b_{-+}=0$).

(c) Let $p,q\ge1$ (otherwise there is nothing to prove) and $D_\pm=\operatorname{diag}(s^{o_i})_{i\in I_\pm}$. Then $(t_sx)_{++}=D_+x_{++}$ is invertible and
$Z(t_sx)=D_-Z(x)D_+^{-1}=(s^{-m}D_-)\,Z(x)\,(s^mD_+^{-1})$ with $m=\max_{i\in I_+}o_i$. The diagonal matrix $s^{-m}D_-$ has entries $s^{o_k-m}$ with
$o_k-m\ge1$, of modulus $\le|s|$, and $s^mD_+^{-1}$ has entries $s^{m-o_i}$ with $m-o_i\ge0$, of modulus $\le1$. Hence $\|Z(t_sx)\|\le|s|\,\|Z(x)\|<1$.

(d) Induction on $r$ (the case $r=1$ is clear). Write $x$ in the order $\sigma$ as $\bigl(\begin{smallmatrix}x'&c\\ \ell&d\end{smallmatrix}\bigr)$ with $x'$ of size
$r-1$, and by induction $x'=n'\beta'$. Then $x=\bigl(\begin{smallmatrix}n'&0\\ \ell\beta'^{-1}&1\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}\beta'&n'^{-1}c\\0&e\end{smallmatrix}\bigr)$
with $e=d-\ell\beta'^{-1}n'^{-1}c$, and $\det x=\det\beta'\cdot e$ gives $e=\Delta_r(x)/\Delta_{r-1}(x)\ne0$. The leading $k\times k$ block of $n\beta$ is the product
of those of $n$ and $\beta$, which gives the formula for the diagonal of $\beta$. The $(i,k)$ entry of $t_snt_s^{-1}$ is $s^{o_i-o_k}n_{ik}$, and $n_{ik}\neq0$,
$i\neq k$, only if $o_i>o_k$; so $t_snt_s^{-1}\to1$. Finally, $P(x)=\prod_k\Delta_k(x)$ is a polynomial with $P(1)=1$; a polynomial vanishing on a non-empty
open subset of $M_r(\C)$ is zero, so the zero set of $P$ has empty interior and its complement is dense in the open set $G\mathsf B$.
\end{proof}

For several places, $G_\infty=\prod_{\tau\in\Phi}G$ and $\mathsf B=\prod_\tau\mathsf B$ (all $\tau$ have the same signs), $t_s$ acts at every $\tau$,
$G_\infty\mathsf B=\prod_\tau G\mathsf B$, and (a)--(d) hold componentwise; $\Delta_k(x)\ne0$ is then required at every $\tau$, and $t_\theta^{\,w}=e^{2\pi i\langle o,w\rangle\theta}$.

\begin{lemma}[\AnalysisTag{ANA}\enspace the coefficient of the highest-weight vector]\label{p6:gf:hd:one}
Let $w\in\Z^r$ be dominant with gap $\gamma>500r^3+r+1$ \textup{(}notions above\textup{)}, $\lambda=\lambda(w)$ \textup{(}so $\lambda$ has the large gap,
by the computation in the paragraph before \cref{p6:gf:hds:base}, with $A=0$\textup{)}, $\pi=\pi_\lambda$ on $H$, $v=v_\Lambda$ and $c=c_\lambda$ as in Part~III, \xlab{p3:prop:dsfacts}(a),(b).
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Lambda=\lambda+\rho-2\rho_c=w$. The compact roots positive for $\lambda$ are the $e_i-e_k$ with $\varepsilon_i=\varepsilon_k$, $o_i<o_k$; the noncompact
 ones are the $e_k-e_i$ with $i\in I_+$, $k\in I_-$.
\item The $K$-finite vectors of $\pi$ are smooth vectors and form a space stable under $d\pi(\mathfrak g)$, hence under the complex-linear extension $d\pi$ of the
 derived action to $M_r(\C)$; and $d\pi(Y)v=dw(Y)\,v$ for $Y\in\mathfrak b$.
\item $c$ is smooth; for $X\in\mathfrak g$, $\frac d{ds}c(he^{sX})|_{s=0}=\langle v,\pi(h)d\pi(X)v\rangle$; and $c(ht)=c(th)=t^wc(h)$ for $t\in T$, $h\in G$.
\item $F(hb)=b^wc(h)$ \textup{(}$h\in G$, $b\in\mathsf B$\textup{)} is a well-defined function on the open set $G\mathsf B$, and it is holomorphic there.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\varepsilon_i=\varepsilon_k$ and $o_i<o_k$, then $\varrho(i)<\varrho(k)$ and $w_i\ge w_k$ (dominance), so $\lambda_i>\lambda_k$; if $i\in I_+$, $k\in I_-$, then
$\lambda_k-\lambda_i\ge\gamma-(r-1)>0$ (the paragraph before \cref{p6:gf:hds:base}). This gives the positive roots. Now
$\rho_i=\frac12(\#\{j:\lambda_j<\lambda_i\}-\#\{j:\lambda_j>\lambda_i\})$ and $\rho_{c,i}$ is the same count over $j$ with $\varepsilon_j=\varepsilon_i$, so
$(\rho-2\rho_c)_i=\rho_{n,i}-\rho_{c,i}$ with $\rho_{n,i}$ the count over $j$ of the opposite sign. For $i\in I_+$ let $k_i=\#\{j\in I_+:o_j<o_i\}$, so
$\varrho(i)=k_i+1$ (all $o_j$, $j\in I_+$, lie below all $o_j$, $j\in I_-$): then $\rho_{n,i}=-\frac q2$ and $\rho_{c,i}=\frac12(p-1-2k_i)$, so
$\Lambda_i-\lambda_i=k_i-\frac{r-1}2=\varrho(i)-\frac{r+1}2$. For $i\in I_-$ let $l_i=\#\{j\in I_-:o_j<o_i\}$, so $\varrho(i)=p+l_i+1$: then
$\rho_{n,i}=\frac p2$, $\rho_{c,i}=\frac12(q-1-2l_i)$, and $\Lambda_i-\lambda_i=l_i+\frac{p-q+1}2=\varrho(i)-\frac{r+1}2$. As
$\lambda_i=w_i+\frac{r+1}2-\varrho(i)$, $\Lambda=w$ in both cases.

(b) $G$ is a closed group of matrices stable under conjugate transpose ($g^*Jg=J$ gives $g^{-1}=Jg^*J$, hence $gJg^*=J$), and it is connected: if $p=0$ or $q=0$, $G=U(r)$ is connected \cite[p.~5]{Knapp1986}; otherwise, by the
proof of \cref{p6:gf:hd:dom}(b), every $g\in G$ is $h\,k$ with $h$ the element built there from $Z(g)$ and $k=h^{-1}g\in G$ block upper triangular; as in
\cref{p6:gf:hd:dom}(a), $k^{-1}=Jk^*J$ is then also block lower triangular, so $k\in U(p)\times U(q)$; hence $G$ is a continuous image of the connected set
$\{\|Z\|<1\}\times U(p)\times U(q)$ ($U(p)$ is connected, \cite[p.~5]{Knapp1986}). So $G$ is linear connected reductive in the sense of \cite[p.~3]{Knapp1986},
with $K$ as there. $\pi$ is irreducible unitary, hence admissible \cite[Thm.~8.1, p.~205, and the definition on p.~207]{Knapp1986};
so its $K$-finite vectors are smooth and form a $d\pi(\mathfrak g)$-stable space \cite[Prop.~8.5, p.~208]{Knapp1986}. $v$ lies in the lowest $K$-type, so it is
$K$-finite. For $t\in T$ and $X\in\mathfrak g$, differentiating $\pi(t)\pi(e^{sX})\pi(t)^{-1}=\pi(e^{s\,tXt^{-1}})$ on smooth vectors gives
$\pi(t)d\pi(X)\pi(t)^{-1}=d\pi(tXt^{-1})$, also for $X\in M_r(\C)$ by linearity; as $tE_{ik}t^{-1}=t_it_k^{-1}E_{ik}$ and $\pi(t)v=t^wv$ ((a)),
$u_{ik}=d\pi(E_{ik})v$ is a $K$-finite vector with $\pi(t)u_{ik}=t^{w+e_i-e_k}u_{ik}$. Now $\mathfrak b$ is spanned by the diagonal matrices and the $E_{ik}$
with $o_i<o_k$. \emph{Diagonal.} For $X\in\mathfrak t=\mathfrak g\cap\{\text{diagonal}\}$, $\pi(e^{sX})v=e^{s\,dw(X)}v$, so $d\pi(X)v=dw(X)v$, and by complex
linearity $d\pi(Y)v=dw(Y)v$ for all diagonal $Y$. \emph{Compact root vectors.} If $\varepsilon_i=\varepsilon_k$ and $o_i<o_k$, then $E_{ik}$ lies in the complexified
Lie algebra of $K$, so $u_{ik}$ lies in the lowest $K$-type $\tau_\Lambda$ (a finite-dimensional $K$-invariant space), with weight $\Lambda+(e_i-e_k)$ where
$e_i-e_k$ is a positive compact root by (a); since $\Lambda$ is the highest weight, $u_{ik}=0$ \cite[Thm.~4.28(c), p.~89]{Knapp1986} (applied to $K$, for the
compact roots positive for $\lambda$, as in Part~III); these are the positive roots of the lexicographic ordering defined by an orthogonal basis whose first
member is $\lambda$, which is regular for the compact roots \cite[p.~81, proof of Prop.~4.12]{Knapp1986}. \emph{Noncompact root vectors.} Let $i\in I_+$, $k\in I_-$ (then $o_i<o_k$; if $p=0$ or $q=0$ there is no
such pair). Put $\ell(\mu)=p\sum_{j\in I_-}\mu_j-q\sum_{j\in I_+}\mu_j$ for $\mu\in\C^r$. It vanishes on $(1,\dots,1)$, hence is defined on weights of the
torus $T^1=T\cap G^1$; it vanishes on the compact roots and on $\rho_c$ (the entries of $\rho_c$ sum to zero over $I_+$ and over $I_-$); it is invariant under
$W_K$, which permutes $I_+$ and $I_-$ separately; and $\ell(e_k-e_i)=r$ for every positive noncompact root $e_k-e_i$. \emph{Claim: every $T$-weight $\nu$ of a
non-zero $K$-finite vector of $\pi$ has $\ell(\nu)\ge\ell(\Lambda)$.} Such a vector is $K^1$-finite (\xlab{p3:gf:sutou}(iv)); the finite-dimensional space
spanned by its $\pi(K^1)$-translates is an orthogonal sum of irreducible $K^1$-subspaces, whose orthogonal projections commute with $\pi(T^1)$, so one of these
subspaces, of some highest weight $\mu$ (for the compact roots positive for $\lambda$), contains a non-zero vector of weight $\nu$. Then $\nu=\mu-\sum$(compact
roots) \cite[Thm.~4.28(d), p.~89]{Knapp1986}, so $\ell(\nu)=\ell(\mu)$. The $K^1$-type $\mu$ occurs in $\pi|_{G^1}$, which represents the discrete series class
of $\mathrm{SU}(p,q)$ with parameter $\lambda$ restricted to $T^1$ (\xlab{p3:gf:sutou}(iii)). By Blattner's formula \cite[Thm.~(1.3), p.~130]{HechtSchmid1975},
applied to $\mathrm{SU}(p,q)$ exactly as in Part~III (the citation after \xlab{p3:prop:dsfacts}; there $\Psi=\Delta^+_\lambda$), its multiplicity is
$\sum_{s\in W_K}\det(s)\,Q(s(\mu+\rho_c)-\lambda-\rho_n)$ with $Q$ the number of ways of writing a weight as a sum of positive noncompact roots; as it is non-zero,
$s(\mu+\rho_c)-\lambda-\rho_n=\sum_\beta n_\beta\beta$ for some $s\in W_K$ and integers $n_\beta\ge0$, $\beta$ positive noncompact. Applying $\ell$:
$\ell(\mu)-\ell(\lambda+\rho_n)=r\sum_\beta n_\beta\ge0$, and $\ell(\lambda+\rho_n)=\ell(\Lambda+\rho_c)=\ell(\Lambda)$. This proves the claim. Now $u_{ik}$ is
$K$-finite of weight $\Lambda+e_i-e_k$ with $\ell(\Lambda+e_i-e_k)=\ell(\Lambda)-q-p<\ell(\Lambda)$; so $u_{ik}=0$. Hence $d\pi(Y)v=dw(Y)v$ on a spanning set
of $\mathfrak b$, and by linearity on $\mathfrak b$.

(c) In the convention of Part~III, $c(h)=\langle v,\pi(h)v\rangle$ is the coefficient written $(\pi(h)v,v)$ in \cite{Knapp1986} (inner product linear in
the first variable there). By \cite[Thm.~8.7, p.~210]{Knapp1986} it is real analytic, in particular smooth, and the formula for its right derivatives is the
case $D=X$ of \cite[(8.10), p.~210]{Knapp1986} (first line of the proof of Thm.~8.7). For $t\in T$: $c(ht)=\langle v,\pi(h)t^wv\rangle=t^wc(h)$, and
$c(th)=\langle\pi(t)^{-1}v,\pi(h)v\rangle=\overline{t^{-w}}\,c(h)=t^wc(h)$, as $|t_i|=1$.

(d) \emph{Well defined.} If $hb=h'b'$, then $t=h^{-1}h'=bb'^{-1}\in G\cap\mathsf B=T$ (\cref{p6:gf:hd:dom}(a)), and $b'^wc(h')=b'^wc(ht)=b'^wt^wc(h)=b^wc(h)$.
\emph{Local coordinates.} Let $\mathfrak a=\{X\in\mathfrak g:X_{ii}=0\text{ for all }i\}$. Then $M_r(\C)=\mathfrak a\oplus\mathfrak b$ as real vector spaces:
$X\in\mathfrak g$ means $X_{ik}=-\varepsilon_i\varepsilon_k\overline{X_{ki}}$ (and $X_{ii}\in i\R$), so for $Z\in M_r(\C)$ the element $X\in\mathfrak a$ with
$X_{ki}=Z_{ki}$ and $X_{ik}=-\varepsilon_i\varepsilon_k\overline{Z_{ki}}$ whenever $o_k>o_i$ is the unique one with $Z-X\in\mathfrak b$. Fix $g_0=h_0b_0\in G\mathsf B$.
The map $\mu(X,Y)=h_0e^Xe^Yb_0$ ($X\in\mathfrak a$, $Y\in\mathfrak b$) has differential $(X,Y)\mapsto h_0(X+Y)b_0$ at $0$, which is bijective; by the inverse
function theorem $\mu$ maps a neighbourhood of $0$ diffeomorphically onto a neighbourhood $N\subset G\mathsf B$ of $g_0$ ($e^X\in G$, $e^Yb_0\in\mathsf B$). On it
$F(\mu(X,Y))=(e^Y)^wb_0^w\,c(h_0e^X)=e^{dw(Y)}b_0^w\,c(h_0e^X)$, which is smooth by (c); so $F$ is smooth on $G\mathsf B$. \emph{Cauchy--Riemann.} For
$Z=X+Y\in M_r(\C)$ ($X\in\mathfrak a$, $Y\in\mathfrak b$), by (c) and (b),
\begin{equation*}
    \begin{aligned}
dF_{g_0}(h_0Zb_0) &= \frac d{ds}F(\mu(sX,sY))\Big|_{s=0}\\
&=b_0^w\bigl(dw(Y)\langle v,\pi(h_0)v\rangle+\langle v,\pi(h_0)d\pi(X)v\rangle\bigr)
=b_0^w\,\langle v,\pi(h_0)\,d\pi(Z)\,v\rangle ,
    \end{aligned}
\end{equation*}
which is complex-linear in $Z$ because $d\pi$ is complex-linear on $M_r(\C)$ and the inner product is linear in the second variable. Since $Z\mapsto h_0Zb_0$ is a
complex-linear bijection of $M_r(\C)$, the real differential of $F$ at $g_0$ is complex-linear. So $F$ is continuously differentiable on the open set
$G\mathsf B$ and satisfies the Cauchy--Riemann equations in each matrix entry; it is therefore holomorphic in each entry separately, and being continuous it
is holomorphic (Osgood's lemma).
\end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace determination by the value at $1$]\label{p6:gf:hd:circle}
Let $w\in(\Z^r)^\Phi$, and let $\Psi$ be a function on $G_\infty$ that is holomorphic of weight $w$ and satisfies
$\Psi(t_\theta h)=e^{2\pi i\langle o,w\rangle\theta}\Psi(h)$ for all $\theta\in\R$, $h\in G_\infty$. If $\Psi(1)=0$, then $\Psi=0$.
\end{lemma}

\begin{proof}
Let $\Psi'$ be an extension as in the definition; on the open set $G_\infty\mathsf B$ (\cref{p6:gf:hd:dom}(b)) it is holomorphic, and $\Psi'(hb)=b^w\Psi(h)$
gives $\Psi'(yb)=b^w\Psi'(y)$ for $y\in G_\infty\mathsf B$, $b\in\mathsf B$ (write $y=hb'$). \emph{Step 1.} Fix $x\in G_\infty\mathsf B$. The set
$U_x=\{s\in\C^\times:t_sx\in G_\infty\mathsf B\}$ is open and contains the punctured closed disc $D^*=\{0<|s|\le1\}$ (\cref{p6:gf:hd:dom}(c)); let $V$ be the
connected component of $U_x$ containing the connected set $D^*$. On $V$ the function $\varphi(s)=\Psi'(t_sx)-s^{\langle o,w\rangle}\Psi'(x)$ is holomorphic.
For $s=e^{2\pi i\theta}$, writing $x=hb$, $\Psi'(t_\theta hb)=b^w\Psi(t_\theta h)=e^{2\pi i\langle o,w\rangle\theta}b^w\Psi(h)=s^{\langle o,w\rangle}\Psi'(x)$; so
$\varphi$ vanishes on the unit circle, hence on $V$, in particular on $(0,1]$. For $0<s\le1$, $t_sx\in G_\infty\mathsf B$ and $t_s^{-1}\in\mathsf B$, so
\[
\Psi'(t_sxt_s^{-1})=(t_s^{-1})^w\,\Psi'(t_sx)=s^{-\langle o,w\rangle}s^{\langle o,w\rangle}\Psi'(x)=\Psi'(x).
\]
\emph{Step 2.} Let $x\in G_\infty\mathsf B$ with $\Delta_k(x_\tau)\ne0$ for all $k$ and $\tau$, and write $x=n\beta$ (\cref{p6:gf:hd:dom}(d)); then
$n=x\beta^{-1}\in G_\infty\mathsf B$ (\cref{p6:gf:hd:dom}(b)). By Step~1 and continuity of $\Psi'$ at $1\in G_\infty\mathsf B$,
$\Psi'(n)=\lim_{s\to0+}\Psi'(t_snt_s^{-1})=\Psi'(1)=\Psi(1)=0$, so $\Psi'(x)=\beta^w\Psi'(n)=0$. \emph{Step 3.} Such $x$ are dense in $G_\infty\mathsf B$
(\cref{p6:gf:hd:dom}(d)) and $\Psi'$ is continuous there; so $\Psi'=0$ on $G_\infty\mathsf B$, and $\Psi=\Psi'|_{G_\infty}=0$.
\end{proof}

\begin{proof}[Proof of \cref{p6:gf:hds:base}]
Let $w$ be as there; at every $\tau$, $w_\tau$ is dominant with gap $\gamma>500r^3+A+r+1>500r^3+r+1$, so \cref{p6:gf:hd:one} applies to $w_\tau$.

(HD1) By \cref{p6:gf:hd:one}(a), $\pi_{\lambda(w)_\tau}$ has lowest $K$-type of highest weight $w_\tau$ for the order $o$, and its positive noncompact roots
are the $e_k-e_i$ with $k\in I_-$, $i\in I_+$ (this is the sense of `holomorphic' in (HD1)). Put $\Phi'(x)=\prod_\tau F_\tau(x_\tau)$ on
$G_\infty\mathsf B=\prod_\tau G\mathsf B$, with $F_\tau$ the function of \cref{p6:gf:hd:one}(d) for $w_\tau$, and $\Phi'=0$ elsewhere. $G_\infty\mathsf B$ is open
and $\Phi'$ is holomorphic on it, so $\Phi'$ is complex analytic at every point $hb$, and $\Phi'(hb)=\prod_\tau b_\tau^{w_\tau}c_{\lambda(w)_\tau}(h_\tau)=b^wm_w(h)$.
So $m_w$ is holomorphic of weight $w$.

(HD2) Let $\Phi$ be holomorphic of weight $w$ (continuity is automatic: $\Phi=\Phi'|_{G_\infty}$) with extension $\Phi'$, and let $\Psi(h)$ be the left side of
(HD2). \emph{$\Psi$ is holomorphic of weight $w$:} put $\Psi'(x)=\int_0^1e^{-2\pi i\langle o,w\rangle\theta}\Phi'(t_\theta x)\,d\theta$ for $x\in G_\infty\mathsf B$
(note $t_\theta x\in G_\infty\mathsf B$) and $\Psi'=0$ elsewhere. The integrand is continuous on $[0,1]\times G_\infty\mathsf B$ and holomorphic in $x$; so $\Psi'$
is continuous, holomorphic in each entry by Fubini and Morera's theorem (on closed discs in complex lines inside $G_\infty\mathsf B$, where the integrand is
bounded), hence holomorphic (Osgood's lemma); and $\Psi'(hb)=\int_0^1e^{-2\pi i\langle o,w\rangle\theta}b^w\Phi(t_\theta h)\,d\theta=b^w\Psi(h)$.
\emph{Left circle:} the integrand is $1$-periodic in $\theta$ ($o\in\Z^r$), so substituting $\theta\mapsto\theta-\varphi$ gives
$\Psi(t_\varphi h)=e^{2\pi i\langle o,w\rangle\varphi}\Psi(h)$. \emph{Value at $1$:} $\Phi(t_\theta)=\Phi'(1\cdot t_\theta)=t_\theta^{\,w}\Phi(1)=e^{2\pi i\langle o,w\rangle\theta}\Phi(1)$,
so $\Psi(1)=\Phi(1)$. \emph{The function $m_w$} is holomorphic of weight $w$ by (HD1), satisfies $m_w(t_\theta h)=t_\theta^{\,w}m_w(h)$ by
\cref{p6:gf:hd:one}(c) at every $\tau$, and $m_w(1)=1$. Hence $\Psi-\Phi(1)m_w$ (with extension $\Psi'-\Phi(1)m'$, $m'$ the extension of $m_w$ just constructed) satisfies the hypotheses of
\cref{p6:gf:hd:circle} and vanishes at $1$; so $\Psi=\Phi(1)m_w$, which is (HD2).
\end{proof}

\begin{remark}[relation to the sources and to the formal proof]\label{p6:gf:hd:rem}
\emph{(1) Source.} For a linear connected reductive group $G$ whose maximal compact subgroup has a centre $\mathfrak c$ with $Z_{\mathfrak g}(\mathfrak c)=\mathfrak k$,
Knapp \cite[Ch.~VI]{Knapp1986} proves that $G\mathsf B=GK_{\C}P^-$ is open in $G_{\C}$ (Harish-Chandra decomposition, \cite[Thm.~6.3, p.~155]{Knapp1986}), states that
the holomorphic discrete series is realised on the space of holomorphic $F$ on $G\mathsf B$ with $F(xb)=\xi_\lambda(b)^{-1}F(x)$ and $\int_G|F|^2<\infty$
\cite[Thm.~6.6, p.~158]{Knapp1986}, with the distinguished function $\psi_\lambda$ built from the $K_{\C}$-component \cite[Lemma~6.7, p.~159]{Knapp1986}, and proves
the torus mean $\int_TF(txt^{-1})\,dt=F(1)\psi_\lambda(x)$ for all such $F$ \cite[Lemma~6.8, p.~160]{Knapp1986}, by the argument of the Borel--Weil theorem
\cite[Lemma~5.32, p.~145]{Knapp1986}. In Knapp's notation our $\mathsf B$ is his $B$ for the positive system $\{e_i-e_k:o_i>o_k\}$, his $\lambda$ is $-w$, and
$\xi_\lambda(b)^{-1}=b^w$; this is the source of (HD1), (HD2) and of the passage from the bounded-domain model to the $\mathsf B$-equivariant form.
\emph{(2) What is changed here, and why.} (i) We do not use Knapp's model: identifying it with the conjugate of Part~III's $\pi_{\lambda(w)}$ (the functions $x\mapsto\langle u,\pi_{\lambda(w)}(x)v\rangle$ are
conjugate-linear in $u$; $\pi_{\lambda(w)}$ is defined through Harish-Chandra's
discrete series of $\mathrm{SU}(p,q)$, \xlab{p3:gf:sutou}) would need a classification of discrete series by $K$-types; instead the coefficient of
Part~III's $\pi_{\lambda(w)}$ is shown directly to be holomorphic (\cref{p6:gf:hd:one}), with Knapp's results on admissible representations
\cite[Prop.~8.5, Thm.~8.7]{Knapp1986} and Blattner's formula in Hecht--Schmid's form, which Part~III already uses. (ii) (HD2) is a mean over a circle, not
over $T$: for $\Phi$ holomorphic of weight $w$, $\Phi(t_\theta ht_\theta^{-1})=e^{-2\pi i\langle o,w\rangle\theta}\Phi(t_\theta h)$, so the left side of (HD2) is
the mean of $\Phi(t_\theta ht_\theta^{-1})$ over the circle $\{t_\theta\}$; this is a stronger statement than Knapp's, proved by a contraction argument instead of
Knapp's Taylor expansion. (iii) $G\mathsf B$ is described explicitly for $U(p,q)$ (\cref{p6:gf:hd:dom}) instead of through Knapp's Thm.~6.3, whose proof of the boundedness of the
domain rests on Lemma~6.4, proved there only for $\mathfrak{su}(n,m)$; and Knapp proves the finiteness of $\int_G|\psi_\lambda|^2$ (his Lemma~6.9, on which the
non-vanishing and square integrability in Thm.~6.6 rest) only for $\mathrm{SU}(2,2)$ (pp.~161--164; $\mathrm{Sp}(2,\R)$ is left as Problem~3, p.~164). None of this is
used here: square integrability and the formal degree come from Part~III and Part~V. Harish-Chandra's original papers on the holomorphic discrete series
(\emph{Representations of semisimple Lie groups} IV--VI) were not opened; his \emph{Discrete series} I, II do not treat the holomorphic realisation.
\emph{(3) Where proved.} \Cref{p6:gf:hd:dom,p6:gf:hd:one,p6:gf:hd:circle} above.
\emph{(4) The formal proof} (readable edition) defines $m_w$ as an explicit quotient of products of principal minors and identifies it with the discrete series coefficient
through Flensted-Jensen's integral formula (Part~III's base item (FJ2), proved there from Flensted-Jensen's theorem); the route above does not use that formula, so it adds no cited item. It recovers the explicit form: Step~2 of the proof of
\cref{p6:gf:hd:circle}, applied to $\Psi=m_w$ (with $\Psi(1)=1$ in place of $0$), gives $m_w(h)=\beta^w=\prod_\tau\prod_{k=1}^r\bigl(\Delta_k(h_\tau)/\Delta_{k-1}(h_\tau)\bigr)^{w_{\tau,\sigma(k)}}$
for $h=n\beta\in G_\infty$ with all $\Delta_k(h_\tau)\ne0$ (\cref{p6:gf:hd:dom}(d)), i.e.\ $\prod_\tau\prod_k\Delta_k(h_\tau)^{w_{\tau,\sigma(k)}-w_{\tau,\sigma(k+1)}}$ with $w_{\tau,\sigma(r+1)}=0$,
the formal proof's quotient of minors as described there (statement read, not compared symbol by symbol). The formal proof also proves the circle mean
through analyticity in $s$ on the closed unit disc (a factorisation $\operatorname{diag}(s^{o})x=A(s)\operatorname{diag}(s^{o})b$ with $A(0)=1$), and also shows
the holomorphy of coefficients of $K$-highest vectors in a Borel chart; what is new here is the use of the noncompact root vectors (Blattner's formula) to get
the full $\mathsf B$-equivariance without Flensted-Jensen's formula, and the explicit description of $G\mathsf B$.
\end{remark}
 
\begin{proof}[Proof of \cref{p6:sl:lem:inputs}\textup{(d)}, given \cref{p6:gf:hds:base}]
Let $w,u,u^\circ$ be dominant with gap $300n_*$ and entries at most $B$, $n_*=2ft^3=250fr^3$. Put $A=74000fr^3$. Then $A\ge10r^5$ (as $f\ge m^{22}\ge x^{11}$ and
$r^2\le9x^{10}$, Part~II, \xlab{lem:data-basic}(i), (R2)) and $500r^3+A+r+1<75000fr^3=300n_*$; so \cref{p6:gf:hds:base} and the large-gap results of
Parts~III and~V apply to $\lambda=\lambda(w)_\tau$, $\lambda(u)_\tau$, $\lambda(u^\circ)_\tau$. Their entries satisfy $|2\lambda_i|\le2B+r+1=:L$, and
$r+L+1\le b^4$, $b\ge2000$.

\emph{Formal degree.} Part~V, \xlab{p5:B2a:prop:HC}, gives $\int|c_\lambda|^2=d_\lambda^{-1}$ with $d_\lambda=\prod_{i<j}|\lambda_i-\lambda_j|/(j-i)$, the Weyl
dimension of a representation of $U(r)$, a positive integer; Part~V states it for $G_1=U(J_1)$, and its proof is written on $U(\operatorname{diag}\varepsilon)$
for arbitrary signs with the measure (N2) (``in particular $d_\lambda$ does not depend on the signs''); through \xlab{p3:prop:dsfacts} it uses the passage from $\mathrm{SU}(p,q)$ to $U(p,q)$, proved in Part~III,
\xlab{p3:gf:sutou}. By Fubini,
$J_w=\prod_\tau d_{\lambda(w)_\tau}^{-1}\in(0,\infty)$; moreover $1\le d_\lambda\le\prod_{i<j}|\lambda_i-\lambda_j|\le L^{r^2/2}\le B^{r^2}$.

\emph{Tail bound.} Let $K$ be measurable with $|K(h)|\le C|h|^N$, $N\le6n_*$, and put $M=8r^2+1$. By Part~III, \xlab{p3:prop:dsanalytic}(a) (stated for arbitrary
signs, from Part~III's base item (FJ2), proved there from Flensted-Jensen's formula) with exponent $c\le500r^3+A$, and Part~V, \xlab{p5:B2a:lem:clambda}(d) (Part~V states it on $G_1$; its proof
uses no property of the signs beyond $\|g^{-1}\|=\|g\|$, so it holds on $U(\operatorname{diag}\varepsilon)$ for the signs of $W_j$),
\[
|c_\lambda(g)|\le(2/\|g\|)^c\quad(0\le c\le500r^3+A),\qquad d_\lambda\int(2/\|g\|)^M\,dg\le b^{50r^2+1}2^M .
\]
Since $|h|^N\le\sum_\sigma\|h_\sigma\|^N$ and $N+M\le1500fr^3+8r^2+1\le500r^3+A$,
\[
\int|K|\,|m_{u^\circ}|\le C\sum_{\sigma\in\Phi}\int\|h_\sigma\|^N|c_\sigma(h_\sigma)|\,dh_\sigma\prod_{\tau\ne\sigma}\int|c_\tau|\le
C\,f\,2^N\prod_\tau\frac{b^{50r^2+1}2^M}{d_{\lambda(u^\circ)_\tau}},
\]
with $c_\tau=c_{\lambda(u^\circ)_\tau}$, using $\|g\|^N|c_\sigma(g)|\le\|g\|^N(2/\|g\|)^{N+M}=2^N(2/\|g\|)^M$ and $|c_\tau|\le(2/\|g\|)^M$. In particular
$Km_{u^\circ}$ is integrable. As $d_{\lambda(u^\circ)_\tau}\ge1$, $d_{\lambda(u)_\tau}\le B^{r^2}$ and $2,b,f\le B$,
\begin{equation*}
    \begin{aligned}
\Bigl|\int Km_{u^\circ}\Bigr| &\le C\,B^{1+N+f(50r^2+1+M)}=C\,B^{1+N+f(50r^2+1+M)}\prod_\tau d_{\lambda(u)_\tau}\cdot J_u\\
&\le C\,B^{1+6n_*+61fr^2}\,J_u\le CB^{7n_*}J_u ,
    \end{aligned}
\end{equation*}
since $1+61fr^2\le250fr^3=n_*$.

\emph{Products.} If $K$ is holomorphic of weight $u-u^\circ$ with extension $K'$, then $K'm'$ ($m'$ the extension of $m_{u^\circ}$, (HD1)) is analytic at every
$hb$ and $K'm'(hb)=b^{u-u^\circ}b^{u^\circ}K(h)m_{u^\circ}(h)=b^u(Km_{u^\circ})(h)$: $Km_{u^\circ}$ is holomorphic of weight $u$.

\emph{Right torus.} If $\Phi$ is holomorphic of weight $u$ at $x$, taking $b=t_\theta\in\mathsf B$ gives $\Phi(xt_\theta)=t_\theta^{\,u}\Phi(x)$ with
$|t_\theta^{\,u}|=1$; so $|\Phi(xt_\theta)|=|\Phi(x)|$.

\emph{Circle mean.} This is (HD2) applied to $h\mapsto\Phi(xh)$.

\emph{Reproducing property.} Let $\Psi$ be continuous, holomorphic of weight $u$, with $\Psi\overline{m_u}$ integrable. First,
$m_u(t_\theta h)=t_\theta^{\,u}m_u(h)$: by Part~V, \xlab{p5:B2a:lem:clambda}(a), $m_u(g^{-1})=\overline{m_u(g)}$, and by (HD1) and the right torus
property $m_u(h^{-1}t_\theta^{-1})=t_\theta^{-u}m_u(h^{-1})$; so $m_u(t_\theta h)=\overline{t_\theta^{-u}}\,\overline{m_u(h^{-1})}=t_\theta^{\,u}m_u(h)$.
By left invariance of $dh$, for every $\theta$, $\int\Psi\overline{m_u}=\int\Psi(t_\theta h)\overline{m_u(t_\theta h)}\,dh=\int e^{-2\pi i\langle o,u\rangle\theta}\Psi(t_\theta h)
\overline{m_u(h)}\,dh$ ($t_\theta^{\,u}=e^{2\pi i\langle o,u\rangle\theta}$). Integrate over $\theta\in[0,1]$ and use Fubini (the integrand is continuous on $[0,1]\times G_\infty$, its modulus is
$|\Psi\overline{m_u}|(t_\theta h)$ as $|m_u(t_\theta h)|=|m_u(h)|$, and by Tonelli and left invariance its double integral is $\int|\Psi\overline{m_u}|<\infty$) and (HD2):
\[
\int_{G_\infty}\Psi\,\overline{m_u}=\int_{G_\infty}\Psi(1)m_u(h)\overline{m_u(h)}\,dh=J_u\Psi(1).
\]
\end{proof}

\begin{remark}[relation to the sources and to the formal proof; the reading of `holomorphic']\label{p6:gf:hds:rem}
\emph{(1) What is new.} The formal degree in \TheDocumentPossessive{} normalisation is Part~V's \xlab{p5:B2a:prop:HC} (Harish-Chandra's formula \cite[Thm.~16, p.~96]{HarishChandra1966}
in the form of Atiyah--Schmid \cite[Thm.~(8.1), p.~41, with pp.~12--13]{AtiyahSchmid1977}); the uniform tail bound is Part~V's \xlab{p5:B2a:lem:clambda}(b),(d)
(itself resting on Part~III's base item (FJ2), proved there), applied factor by factor; what is added here is only the bookkeeping over the $f$ real
places (summing $|h|^N\le\sum_\sigma\|h_\sigma\|^N$ instead of multiplying, which would cost $2^{Nf}$, too much against $B^{7n_*}$) and the comparison of
$d_{\lambda(u)}$ with $d_{\lambda(u^\circ)}$. The reproducing property is derived from the circle mean exactly as in the formal proof.
\emph{(2) Difference from the formal proof.} The formal proof proves its own decay and tail bounds for large gap $8m$; we
use Part~V's, which need large gap $10r^5$, available here because $f\ge x^{11}$. The formal proof's $m_w$ is the explicit quotient of minors; ours is
Part~III's $c_{\lambda(w)}$, the two being equal by (HD1).
\emph{(3) Reading of ``holomorphic''.} The coefficient is $\langle v',\pi(h)v\rangle$ with the distinguished vector in the second slot (the paragraph before
\cref{p6:sl:lem:inputs}); right translation by $\mathsf B$ acts on $v$ by the character $b^w$. With the first slot the circle mean would fail.
\end{remark}
 \end{proof}

\begin{lemma}[\AnalysisTag{ANA}\enspace isolation]\label{p6:sl:lem:isolation}
Let $\Phi\neq0$ be bounded and continuous, holomorphic of weight $u$ \textup{(}in the sense above, at every $x$\textup{)}, with a peak $z$; let $K_0$ be
bounded and $\delta>0$. Suppose that for every peak $x$ there is $K$, holomorphic of weight $u-u^\circ$, with
$|K(h)-K_0(h)|\le\delta|h|^{6n_*}$ and $\int_{G_\infty}\overline{\Phi(xh)}K(h)m_{u^\circ}(h)\,dh=0$. Then $|K_0(1)|\le(4B^{7n_*}+1)\delta$.
\end{lemma}
\begin{proof}
For each $\theta$, $x_\theta=zt_\theta$ is a peak (circle mean, \cref{p6:sl:lem:inputs}(d)); let $K_\theta$ be the function of the hypothesis
at $x_\theta$ and $W_\theta(h)=e^{2\pi i\langle o,u\rangle\theta}\,\overline{\Phi(zt_\theta h)}$. Then
\[
0=\int W_\theta K_\theta m_{u^\circ}=\int W_\theta K_{\bullet}\,m_{u^\circ}+\int W_\theta(K_\theta-K_\bullet)\,m_{u^\circ},\qquad K_\bullet:=K_{\theta=0}.
\]
Since $|W_\theta|\le\sup|\Phi|\le2|\Phi(z)|$ and $|K_\theta-K_\bullet|\le2\delta|h|^{6n_*}$, the last integral has modulus at most
$4\delta|\Phi(z)|B^{7n_*}J_u$ by (d). Average over $\theta\in[0,1]$ (Fubini; all integrands are dominated by (d)): by the circle mean the
average of $W_\theta(h)$ is $\overline{\Phi(z)m_u(h)}$, so the average of the first integral is
$\overline{\Phi(z)}\int K_\bullet m_{u^\circ}\overline{m_u}=\overline{\Phi(z)}J_uK_\bullet(1)$ by the reproducing property ($K_\bullet m_{u^\circ}$ is
holomorphic of weight $u$, and $m_{u^\circ}(1)=1$). Hence $|K_\bullet(1)|\le4\delta B^{7n_*}$, as $\Phi(z)\neq0$ and $J_u>0$, and
$|K_0(1)|\le|K_\bullet(1)|+\delta$.
\end{proof}

\begin{proof}[Proof of \cref{p6:sl:thm:separation}]
Suppose $F\neq0$ and put $\Phi=\bar F$, holomorphic of weight $u$. Let $z$ be a peak (\cref{p6:sl:lem:inputs}(a)). Every peak $x$ has
$\lambda_1(x)\ge(5b^{24})^{-1/2}$, so by (c) there is $K_x=\sum_ic_i\Fnat_i(x\,\cdot)$, holomorphic of weight $u-u^\circ$, within
$\delta|h|^{6n_*}$ of $K_0$, and by (b) $\int\overline{\Phi(xh)}K_x(h)m_{u^\circ}(h)\,dh=\int F(xh)K_x(h)m_{u^\circ}(h)\,dh=0$.
\Cref{p6:sl:lem:isolation} gives $|K_0(1)|\le(4B^{7n_*}+1)\delta$, contradicting the choice of $\delta$ in (c). (The compact edition of the formal proof states (c) with this normalisation; the readable one with $\delta=2b^{-19n_*}|K_0(1)|$ and the
factor $4b^{n_*}+1$.)
\end{proof}

\subsection{Proof of \cref{p6:thm:comparison}}\label{p6:sl:ss:proofcomparison}
\begin{proposition}[\AnalysisTag{ANA}\,\NumberTag{AUT}\enspace the twist factor is non-zero]\label{p6:sl:prop:kappa}
$c'_\vartheta\neq0$ for every twist $\vartheta$, $\Theta^\circ$ is injective, and the constant $C$ of \cref{p6:sl:prop:oneline} is non-zero.
\end{proposition}
\begin{proof}
If $\Theta^\circ y=0$, then testing against the table that is $\zeta$ at the choice $i$ and $0$ elsewhere gives
$c^\circ_i\int y\Fnat_i\,\theta^\circ(\zeta)=0$, and $c_i^\circ\neq0$; by \cref{p6:sl:thm:separation} $y=0$. If $c'_\vartheta=0$, then
$\Theta^\circ=c'_\vartheta\gl_\vartheta^*u_\vartheta=0$ (\cref{p6:sl:prop:gluing}), so $\cG(W_j)=0$ by injectivity. But $\dim\cG(W_j)=D$
(\cref{p6:thm:transfer}) and $D>0$ (\cref{p6:prop:Dzero}). This is the only use of $D>0$. Finally $C=|c'_1|^2\Gamma_j(1)\neq0$
($\Gamma_j(1)>0$: the partial $L$-values at the integers $1\le k\le z$ of these characters are non-zero: for $k\ge2$ by the absolutely
convergent Euler product, for $k=1$ by \cref{p6:red:lem:Lone}, the weights of these characters being non-zero).
\end{proof}

\begin{proof}[Proof of \cref{p6:thm:comparison}]
Put $\gl_\vartheta$ as in \cref{p6:sl:ss:construction}, $A=(\overline{c'_1})^{-1}(\Theta^\circ)^*\colon\cTab_j\to\cG$,
$\gamma_\vartheta=\overline{c'_1/c'_\vartheta}$ (so $\gamma_1=1$), and $k_0=N_{GL}\hk^2$.
(i) Taking adjoints in \cref{p6:sl:prop:gluing}: $\overline{c'_\vartheta}\,u_\vartheta^*\gl_\vartheta=(\Theta^\circ)^*=\overline{c'_1}A$, i.e.\
$u_\vartheta^*\gl_\vartheta=\gamma_\vartheta A$; $\gamma_\vartheta\neq0$ by \cref{p6:sl:prop:kappa}. $A$ is surjective because $(\Theta^\circ)^*$ is the adjoint of an
injective map.
(ii) $|\gamma_\vartheta/\gamma_1|^2=|c'_1|^2/|c'_\vartheta|^2=(C/\Gamma_j(1))/(C/\Gamma_j(\vartheta))=\Gamma_j(\vartheta)/\Gamma_j(1)$ by
\cref{p6:sl:prop:oneline} and $C\neq0$.
(iii) $\gl_\vartheta A^*y=c_1'^{-1}\gl_\vartheta\Theta^\circ y$ is tested by \cref{p6:sl:thm:falselifts}.
(iv) \Cref{p6:sl:lem:intsize}(a) and the frame \cref{p6:sl:lem:frame}.
(v) In the form (v$'$): \cref{p6:sl:lem:intsize}(b).
\end{proof}

\emph{Inherited by the single-lift theorem.} Through the comparison forms and the false lifts: the cited items behind Part~III's (DS2) and (FJ1), (FJ2) (\cref{p6:rem:inherits}(2)) and, through \xlab{p3:prop:typeiscusp}, the rapid
decay of forms of type $e_\lambda$ (proved in Part~III without Siegel sets, \xlab{p3:gf:siegel:decay}; Wallach's theorem there is cited from an opened source); through Rallis's
injectivity (Part~VI), Borel's fundamental sets in Step~2 of the proof of \cref{p6:ch:prop:doubling} (\cite[Thm.~4.5]{Borel1963}, opened, proved there;
with \xlab{p3:gf:siegel:decay}); no base item of Part~VI beyond (W) (opened; its (SM1)--(SM3) and (Q) are proved, Part~VI and \cref{p6:gf:quot:main}) and none of the boundedness
(c1), Part~VI (the real and the local Iwasawa decompositions are proved, Part~VI and \cref{p6:gf:van:lem:iwasawa}); through the explicit exchange (Part~VI), the base items of the
exchange identity listed in \cref{p6:hv:rem:nocirc}(iii); through $\dim\cG(W_j)=D$, the cited items of Part~III's transfer route (no open box there)
(\cref{p6:rem:inherits}(2)). This is items (2)--(4) of
\cref{p6:rem:inherits} restricted to this section.

\begin{remark}[The readable and the compact edition]\label{p6:sl:rem:RandC}
In the readable edition the comparison is written as $c'_\vartheta\gl_\vartheta^*u_\vartheta=\Theta^\circ$ (adjoint form) with the operator
$U_\vartheta=\hk^2n_{\rm Aut}\gl_\vartheta\gl_\vartheta^*$ on all forms on $\cV_j$, $n_{\rm Aut}=N_{GL}$; in the compact edition as $u_\vartheta^*\gl_\vartheta=\gamma_\vartheta A$ with the compressed Gram
operator on tables. They are adjoint to each other. We use the readable edition's operator (its integrality is \cref{p6:sl:lem:operator}(b)) because the
denominator clause (T2a) is in the formal proof's clearing form; the factor $n_{\rm Aut}=N_{GL}$ is the same here (the level of the single lift is not neat; \cref{p6:sl:lem:stab}). The compact edition's archimedean bound
($\hk\|\gl_1\zeta\|_\sigma^2\le e^{2r\Bnull}\sum_a\|\sigma\zeta_a\|^2$) would give $|\sigma\alpha|\le N_{GL}\hk\,e^{2r\Bnull}\le e^{2r\Bnull+A_\Dat}$ in \cref{p6:sl:lem:arch} with the
same proof (the operator still carries $N_{GL}\hk^2$), and this also suffices: $2r\Bnull+A_\Dat+r\Bnull+10mx_1+6k\Bnull\le14k\Bnull\le k\Bnull\log b$
as in \cref{p6:sl:lem:scales}.
\end{remark}
\providecommand{\fd}{\mathrm{fd}}            %
\providecommand{\hvA}{\mathrm{A}}            %
\providecommand{\hvAi}{\mathrm{A}^{\mathrm{int}}} %
\providecommand{\hook}{\operatorname{hook}}
\providecommand{\hvval}{\operatorname{val}}

\section{Hecke values and sharpness (TC3.4, TC3.5, TC4)}\label{p6:sec:heckevalues}

\emph{What is proved.} This section proves four results stated in \cref{p6:ss:statements}: the exact formula for the squared
norm of the theta lift of a character of $U(1)$ to a definite $U(2z)$ and the size of its Galois conjugates
(\cref{p6:thm:U1norm}); the bound for the heights of the inverse ratios of twisted to untwisted Hecke $L$-values of main pairs,
and of the Hecke-value products $\Gamma_j$ (\cref{p6:thm:heckeheight}); the integral interpolation of the ratios $\rho_p$
(\cref{p6:thm:interpolation}), which is delivered to Part~VII; and the sharpness of jet divisibility (\cref{p6:thm:sharp}).

\emph{Why it is needed.} In \cref{p6:thm:singlelift} the whole twist dependence of the Gram determinant of the $j$-th single lift
is concentrated in the number $\Gamma_j(\vartheta)/\Gamma_j(1)$ (\cref{p6:thm:comparison}(ii)). Its inverse must have height at most
$k(6\Bnull-\UU)$ up to negligible terms: this is where the main amount $\MM=mk\UU$ enters Theorem~C, with a minus sign and
without error. Everything else in Theorem~C is cost.

\emph{Main idea.} $\Gamma_j$ is a product of about $k/2$ ratios $\rho_p$ of \emph{main pairs} and $5m$ ratios of other ramified
pairs; the latter have height at most $x_1$ by (T3). For a main pair, $\rho_p(\vartheta)^{-1}$ is, up to a unit, the quotient
$\|\varphi_{p,1}\|^2/\|\varphi_{p,\vartheta}\|^2$ of the squared norms of two lifts of characters of $U(1)$ (Rallis's formula,
\cref{p6:hv:prop:normformula}). The numerator is a \emph{size}: at every conjugate it is
$\exp\bigl(\sum_\tau\sinf(\lambda_\tau)+O(f)\bigr)$, by an explicit Galois action on these lifts in which the period $\Omega$ of
Part~IV appears with exactly the exponent of Theorem~A (\cref{p6:hv:prop:conjugates}). The denominator is read at $\iota$ through
two \emph{test forms}, integral forms orthogonal to the false lifts whose pairing with the twisted lift is a Taylor coefficient of a
theta product; the sharpness theorem says that this coefficient is not more divisible than $\fd_\ell$, the forced divisibility of
Part~IV; and (T2b) says that projecting test forms to the line of the lift costs at most $e^{\beta_{j,\ell}}$. Upper estimate
(Theorem~A) and lower estimate (here) thus meet at the same exponent $\sum_\tau\sinf(\kappa(\tau))-\sum_\tau\sfin(\kappa(\tau),\tau)$.

\emph{Dependencies.} Rallis's inner product formula (\cref{p6:thm:rallis}, in the explicit form recalled in
\cref{p6:hv:thm:rallisexplicit}); the vanishing of theta periods of false lifts (\cref{p6:thm:falselifts}, for the pairs
$U(1)\to U(2z)$); for $z=1$ in \cref{p6:thm:interpolation}, the first exchange identity of the carrier (\cref{p6:sec:singlelift},
recalled in \cref{p6:hv:lem:periodone}); from Part~IV the normal form of theta products, the one-curve exponent, standard data, the
period $\Omega$ and the jet scale (Part~IV, \xlab{IV:thm:A12}, \xlab{IV:thm:A13}, \xlab{IV:prop:A14}, \xlab{IV:thm:A52}), Part~IV's Galois
action on jets (\xlab{IV:lem:A51conj}; Part~III's (T3), (T4), proved in Part~III), \cref{p6:gf:red:lift} of this section (proved in Part~VI) and the forced divisibility
$\fd_p$ (Part~IV, \xlab{IV:def:ask}); from Part~II the heights and their calculus; (T1), (T2b), (T3) of
\cref{p6:def:regular}. Nothing from Theorem~B or from Part~VII except the definition of regular families; the interpolation theorem
uses no regular family at all (\cref{p6:hv:rem:nocirc}).

\emph{Where it is used.} \Cref{p6:thm:heckeheight} in \cref{p6:thm:singlelift}; \cref{p6:thm:interpolation} in Part~VII.
\emph{Mechanism.} Cost control: the section shows that the main amount appears exactly, and that the only cost of reading
valuations through twists is $6\Bnull$ per main pair and $x_1$ per other pair.

\emph{Relation to the formal proof.} We follow the readable edition of the formal proof, on the data of Part~II (\xlab{def:data}); the compact edition of the formal proof has the same
arguments with other constants (\S\ref{p6:hv:ss:remarks}). For the Galois conjugates we follow the route of the formal proof (an
explicit Galois action on the lifts) and do not cite Blasius's reciprocity law (reason in \cref{p6:hv:rem:blasius}).

\subsection{Lifts of characters of \texorpdfstring{$U(1)$}{U(1)} and their algebraic parts}\label{p6:hv:ss:setting}

Throughout, $p=(\nu,z)$ is a pair (\cref{p6:def:pairs}), $\nu$ of weight $-c$, and we put
\[
\lambda_\tau=c(\tau)-z\ \ (\tau\in\Phi),\qquad |\lambda|=\sum_\tau\lambda_\tau .
\]
The pair is \emph{flat} if $\lambda=0$, that is $c(\tau)=z$ for all $\tau$. For a tame character $\vartheta$ with set $Q=Q(\vartheta)$
and $2\le z$, let $X=X_{p,\vartheta}$ be the lift datum of \cref{p6:def:singlelift} for the pair $W=I_1$ (the definite line,
$U(1)$), $\cV=I_{2z}$ ($U(2z)$), with the character $\nu\vartheta$ in place of $\mu^0_j\vartheta$ (so $\chi_W=1$,
$\chi_V=\nu\vartheta\upsilon_1^{z}$), the inclusion datum at the chosen places, the block datum given by the tame part of $\vartheta$ at
$Q$, and at the infinite places the Fock vector of the highest weight vector of the weight on $U(2z)$ with one row of length
$\lambda_\tau$ at $\tau$. Let $K_1=\{u\in U(1)(\widehat\cO):u\equiv1\bmod w\text{ for every chosen }w\}$, Part~III's principal level in
rank one (\xlab{p3:def:levels}(b)), and
\[
\Xi_X=\sum_{u\in U(1)(E^+)\backslash U(1)(\bbA_f)/K_1}\theta_X(u,\cdot)
\]
the class sum over $U(1)$ of the theta kernel of $X$; it is a vector-valued algebraic form on $U(2z)$ of the weight of $X$. The class sum
is well defined because $u\mapsto\theta_X(u,h)$ ($u\in U(1)(\bbA_f)$) is left invariant under $U(1)(E^+)$ and right invariant under $K_1$
(\cref{p6:hv:lem:kernelinv} below). The stabilisers in this class sum are trivial (\xlab{p3:lem:neatlevel} in rank one), so $\Xi_X$ is
$[U(1)(\widehat\cO):K_1]=\prod_{w\in S}(q_w-1)$ times the theta lift of the constant function $1$ (here and below $S$ is the set of chosen
places: the $f$ places of $E$ above each of the two primes $\mathfrak p_0,\mathfrak p_1$ of $K$ that divide $\pi_M$, Part~III, \xlab{p3:lem:chosen}; and
$q_w=Nw$). The \emph{normalised lift} of $\nu\vartheta$ is
\[
\varphi_{p,\vartheta}=c_{\mathrm{vac}}^{2z}\,(\pi_M\omega_0)^{|\lambda|}\;\Xi_{X_{p,\vartheta}},
\]
with $c_{\mathrm{vac}}\neq0$ the multiplier of the integral vacuum and $\omega_0$ the jet scale of Part~IV (\xlab{IV:lem:Cvac},
\xlab{IV:thm:A52}(iii)), so that
$\varphi_{p,\vartheta}$ is $\Xi_p(\vartheta)$ of \cref{p6:tab:notation} up to a non-zero factor independent of $\vartheta$ (only the line
$\C\,\Xi_p(\vartheta)$ enters (T2b)). Put
\[
n_p=M^{4fz}(Md)^{|\lambda|},\qquad
\hvA_p(\vartheta)=\frac{\|\varphi_{p,\vartheta}\|^2}{\Nm Q(\vartheta)^{2z-1}},\qquad
\hvAi_p(\vartheta)=n_0\,n_p^2\,\hvA_p(\vartheta),
\]
where $n_0=N_{GL}=\prod_{w\ \mathrm{chosen}}\#GL_{rt}(\mathbb F_w)$ (\cref{p6:sl:ss:conv}).
By \cref{p6:sl:lem:stab} the order of every stabiliser $\Gamma\cap gKg^{-1}$ occurring in the class sums on the definite groups $U(n)$,
$n\le 2t$, at levels $K\subset K_0$ divides $n_0$: such ranks satisfy $n\le2t=10r\le2n_m$ and $n\le rt$, so $\#GL_n(\mathbb F_w)$ divides
$\#GL_{rt}(\mathbb F_w)$. This covers the ranks $2z\le2t$ of all pairs and the ranks $2$, $4$, $12$, $2z-20$ used below. Moreover
$\log n_0\le2f(rt)^2\cdot11\log b\le2x^{12}\cdot2025x^{20}\cdot11x^{1/100}\le x^{33}/2$ for large $x$ ($rt=5r^2\le45x^{10}$ as $r\le3x^5$, \xlab{def:data},
$f\le x^{12}$ by \xlab{lem:data-basic}, $p_i\le b^{11}$ and $\log b\le x^{1/100}$ by (S2)).

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace invariance of the $U(1)$ kernel]\label{p6:hv:lem:kernelinv}
For $\gamma\in U(1)(E^+)$, $k\in K_1$, $u\in U(1)(\bbA_f)$ and $h\in U(2z)(\bbA)$: $\theta_X(\gamma u,h)=\theta_X(u,h)=\theta_X(uk,h)$.
\end{lemma}
\begin{proof}
The Weil representation of the pair is $\Omega(g,h)=\chi_W(\det h)\chi_V(\det g)^{-1}\omega(g,h)$ with $\chi_W=1$ and $\chi_V=\nu\vartheta\upsilon_1^z$ on
the determinant of the source $U(1)$ (\cref{p6:def:singlelift}(a)). \emph{Right invariance.} By Part~III, \xlab{p3:lem:weilformulas}(W1),
$\theta_X(uk,h)=\theta_{\Omega(k,1)\phi}(u,h)$, $\phi$ the datum of $X$. Apply (W3) with $A$ the chosen places together with $Q$ (split, no
two conjugate, none self-conjugate), $a=\chi_W$, $b=\chi_V$: the tame part of $b$ is $\psi^\nu$ at the chosen places, $\psi=\psi_\vartheta$ on
$Q$, and trivial elsewhere, so $\Omega(k,1)\phi=\prod_{w\in A}\psi^{b}_w(k_w\bmod w)^{-1}\cdot\phi_\infty\otimes(\Psi\circ(X\mapsto X\bar k))_A\otimes
\phi^{0,A}_f$. At a chosen $w$, $k_w\equiv1$, so the factor is $1$ and the inclusion datum is unchanged. At $w\in Q$ the block datum is
$\Psi_w(X)=\psi_w(x_1)$ ($x_1$ the top entry, required to be a unit) and $\Psi_w(X\bar k_w)=\psi_w(\bar k_w)\Psi_w(X)$, which cancels the
factor $\psi_w(k_w)^{-1}$. Hence $\Omega(k,1)\phi=\phi$. \emph{Left invariance.} As adelic points, $\gamma u=\gamma\cdot(u\gamma_\infty^{-1})$
with $\gamma$ diagonal ($U(1)$ is commutative); by (W2) and (W1), $\theta_X(\gamma u,h)=\theta_{\Omega(\gamma_\infty^{-1},1)\phi}(u,h)$, and
$U(1)(E^+\otimes\R)$ fixes $\phi_\infty$ (\cref{p6:hv:lem:local}(a): the Fock action on the highest weight vector is the character
$\det^{-\lambda_\tau}$, compensated by $\chi_V(\det g)^{-1}$, whose weight is $z-c(\tau)=-\lambda_\tau$; Part~III, \xlab{p3:lem:weilformulas}(W4)).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace integrality]\label{p6:hv:lem:integrality}
Let $\ell\nmid\Nm Q(\vartheta)$ be a prime. Then $n_p\varphi_{p,\vartheta}$ is integral at every embedding $\C\to\C_\ell$, and so is the
coefficient of every point of $U(1)(\bbA_f)$ in the following expression of $\hvAi_p$: there are points $u_a\in U(1)(\bbA_f)$ and
numbers $c_a$ integral at every embedding above every prime $\ell\nmid\Nm Q(\vartheta)$, both depending on $p$ and $Q(\vartheta)$ only,
such that
\begin{equation}\label{p6:hv:eq:measure}
\hvAi_p(\vartheta')=\sum_a c_a\,\vartheta'(u_a)\qquad\text{for every tame $\vartheta'$ with }Q(\vartheta')=Q(\vartheta).
\end{equation}
In particular $|\hvAi_p(1)|_\iota\le1$ for every $\iota\in\cJ$.
\end{lemma}
\begin{proof}
A value of $\Xi_X$ at $h\in U(2z)(\bbA_f)$ is the sum over the classes $u$ of $U(1)$ at the chosen level and over
$A\in\prod_{w\in Q}\mathbb F_w^\times$ of the point kernel at $(u\,k_A,h)$, where $k_A$ lifts $A$ (the block datum at the places of $Q$ is
the tame part of $\vartheta$ on the chosen row, Part~III). The point kernel $P(g,h)$ is the vector of jets, at the scale $\pi_M\omega_0$, of the datum
$\Omega_f(g,h)c_{\mathrm{vac}}^{2z}\phi_{\mathrm{pt}}$, $\phi_{\mathrm{pt}}$ the indicator datum modulo the chosen places and $Q$ defined after
\cref{p6:gf:lem:charunit} below. By \cref{p6:gf:lem:np} (which rests on Part~IV, \xlab{IV:prop:A14}(b),(c): standard data are stable under
integral Weil operators and have integral jets in the variable $\pi_M\omega_0z/(Md)$), $h_\ell^{-1}\iota(n_pP(g,h))$ is integral for every
$\iota$ above $\ell\nmid\Nm Q$ and all $g,h$; summing over $u$ and $A$ gives the first claim. For the second, expand
$\|\varphi\|^2=\sum_h\langle\varphi(h),\varphi(h)\rangle/\#\mathrm{Aut}(h)$ over the classes $h$ of $U(2z)$ and insert the two
expansions of $\varphi(h)$: one obtains a double sum over pairs $(u k_A,u'k_{A'})$ of
$\vartheta'(\det(u k_A))\overline{\vartheta'(\det(u'k_{A'}))}=\vartheta'(\det(uk_A)/\det(u'k_{A'}))$ times pairings of point kernels
computed with the untwisted datum; the latter depend on $p$ and $Q$ only. The coefficients are integral away from $\Nm Q$ by the
first claim, $n_0/\#\mathrm{Aut}(h)\in\Z$, and $\Nm Q^{-(2z-1)}$ is a unit there. For $\vartheta=1$, $Q=\emptyset$ and the sum
\eqref{p6:hv:eq:measure} at $\vartheta'=1$ is a sum of integral numbers.
\end{proof}
\providecommand{\Sdat}{\mathsf{St}}
\providecommand{\Vac}{\mathbf{1}^{\circ}}
\providecommand{\fa}{\mathfrak{a}}

We use the model of the Weil representation at split places in the following form; it is Part~IV's \xlab{IV:gf:Nmodel}(M1),(M3), stated there
for the places above $N$, for another finite set of split places.

\begin{lemma}[\NumberTag{ALG}\,\AnalysisTag{REP}\enspace base items at a set of split places]\label{p6:gf:lem:Amodel}
Let $A$ be a finite set of finite places of $E$, each lying over a place of $E^+$ that splits in $E$, no two conjugate; $E_A=\prod_{w\in A}E_w$,
$\cO_A=\prod_{w\in A}\cO_w$, and $V=\Hom(I_1,I_N)$ (column vectors).
\begin{enumerate}[label=(M\arabic*$_A$)]
\setcounter{enumi}{0}
\item The finite data of $V$ are a tensor product $\cS_A\otimes\cS^A$, where $\cS_A=\cS(E_A^N)$ is the Schr\"odinger model at the places of $A$ with
 vacuum $\mathbf 1_{\cO_A^N}$, the Heisenberg operators of vectors supported on $A\cup\bar A$ act through the first factor, and the vacuum is
 $\mathbf 1_{\cO_A^N}\otimes\phi^{0,A}_f$. (This is the model in which the data $\Psi_A\otimes\phi^{0,A}_f$ of Part~III, \xlab{p3:lem:weilformulas}(W3), are written.)
\setcounter{enumi}{2}
\item Let $z$ be a finite vector supported on a subset of $A\cup\bar A$ containing no conjugate pair; for $w\in A$ let $z_w$ be its component at $w$
 and $z^c_w\in E_w^N$ the image of its component at $\bar w$ under complex conjugation $E_{\bar w}\to E_w$. Then $\mathsf H(z)(\Psi\otimes v)=\Psi_z\otimes v$ with
 $\Psi_z(T)=\psi_0\bigl(\sum_{w\in A}\langle z^c_w,T_w\rangle\bigr)\Psi(T+(z_w)_w)$, where $\langle X,Y\rangle=\sum_aX_aY_a$ and
 $\psi_0(u)=\psi_f(\jmath\alpha\bar\alpha u)$; $\widehat\cO$ is self-dual for $(u,u')\mapsto\psi_0(uu')$ (Part~III, \xlab{p3:def:weildata}(b)).
\end{enumerate}
\end{lemma}
\noindent\emph{Status.} Proved: (M1$_A$) is Part~III, \xlab{p3:gf:lem:schrA}(c) and (M3$_A$) is (c2) there, for every space and every finite $A$ with $A\cap\bar A=\emptyset$
(as in Part~IV's \xlab{IV:gf:Nmodel}, proof of (M1), (M3)); for several places the model is the tensor product of the one-place models of \xlab{p3:gf:lem:splitplace}
(both identifications intertwine the Heisenberg operators and fix the vacuum, so they agree by \xlab{p3:gf:thm:svn}).

\begin{lemma}[\NumberTag{AUT}\enspace indicator data are standard]\label{p6:gf:lem:indicator}
Let $A$ be as in \cref{p6:gf:lem:Amodel}, $\mathfrak m=\prod_{w\in A}w$, $\Psi\colon(\cO_E/\mathfrak m)^N\to\Z$ any function, and $\phi_\Psi=\Psi_A\otimes\phi^{0,A}_f$ the
datum of (W3) ($\Psi_A(T)=\Psi(T\bmod\mathfrak m)$ on $\cO_A^N$, $0$ off it). Let $p$ be a prime, $\iota\mid p$, and $\delta\in\Z_{>0}$ with $\delta\in w$ for every
$w\in A$ above $p$; put $q_p(A)=\prod_{w\in A,\,w\mid p}q_w$ ($=1$ if there is no such $w$). Then
\[
q_p(A)^N\,c_{\mathrm{vac}}^N\,\phi_\Psi\in\Sdat_p(I_N,\delta)\qquad(\text{Part~IV, \xlab{IV:def:standard}(iv), for the space }V\cong I_N).
\]
\end{lemma}
\begin{proof}
By linearity it suffices to take $\Psi$ the indicator of one class; let $x\in\cO_A^N$ lift it, so $\Psi_A=\mathbf 1_{x+\mathfrak m\cO_A^N}$. Let
$Y=\prod_{w\in A}(\varpi_w^{-1}\cO_w)^N$ and $q=\prod_{w\in A}q_w$, so $\#(Y/\cO_A^N)=q^N$. \emph{Finite Fourier expansion:} for all $T\in E_A^N$,
\begin{equation}\label{p6:gf:eq:fourier}
\mathbf 1_{x+\mathfrak m\cO_A^N}(T)=q^{-N}\sum_{y\in Y/\cO_A^N}\psi_0\bigl(\langle y,T-x\rangle\bigr)\,\mathbf 1_{\cO_A^N}(T-x).
\end{equation}
Both sides vanish unless $u=T-x\in\cO_A^N$. For such $u$, $y\mapsto\psi_0(\langle y,u\rangle)$ is a well defined character of $Y/\cO_A^N$ ($\psi_0$ is trivial on
$\widehat\cO$). It is trivial if $u\in\mathfrak m\cO_A^N$, since then $\langle y,u\rangle\in\cO_A$. Conversely, if it is trivial, then for each $w\in A$, each
coordinate $a$ and all $s\in\cO_w$, $\psi_0(\varpi_w^{-1}s\,u_{w,a})=1$, so $\varpi_w^{-1}u_{w,a}$ lies in the dual of $\cO_w$, which is $\cO_w$
(self-duality); thus $u\in\mathfrak m\cO_A^N$. Orthogonality of characters of the finite group $Y/\cO_A^N$ gives \eqref{p6:gf:eq:fourier}.

For $y\in Y$ let $z(y)$ be the finite vector supported on $\bar A$ with $z(y)^c_w=y_w$, and $z'$ the one supported on $A$ with $z'_w=-x_w$. By (M3$_A$),
$\mathsf H(z(y))\mathsf H(z')(\mathbf 1_{\cO_A^N}\otimes v)$ is the function $T\mapsto\psi_0(\langle y,T\rangle)\mathbf 1_{\cO_A^N}(T-x)$ tensored with $v$; by Part~III,
\xlab{p3:lem:heisenberg}(H1), $\mathsf H(z(y))\mathsf H(z')=\epsilon_y\mathsf H(z(y)+z')$ with $\epsilon_y$ a root of unity. Take $v=c_{\mathrm{vac}}^N\phi^{0,A}_f$, so that
$\mathbf 1_{\cO_A^N}\otimes v=\Vac$ is the integral vacuum (\xlab{IV:def:standard}(iii); (M1$_A$)). Then \eqref{p6:gf:eq:fourier} reads
\[
c_{\mathrm{vac}}^N\phi_\Psi=q^{-N}\sum_{y\in Y/\cO_A^N}\psi_0(-\langle y,x\rangle)\,\epsilon_y\,\mathsf H(z(y)+z')\Vac ,
\]
with roots of unity $\psi_0(-\langle y,x\rangle)\epsilon_y$ (as $\langle y,x\rangle\in\mathfrak m^{-1}\cO_A$). \emph{The vectors.} $z'$ is integral. The component of $z(y)$ at
$\bar w$ is the conjugate of $y_w\in\varpi_w^{-1}\cO_w^N$, so it lies in $\bar w^{-1}\cO_{\bar w}^N$. If $\bar w$ lies above $p$, so does $w$, hence $\delta\in w$, and
$\delta=\bar\delta\in\bar w$; so $\delta(z(y)+z')$ is integral at every place above $p$. At the other places no condition is imposed in $\Sdat_p$.
\emph{The coefficients.} $q^{-N}=q_p(A)^{-N}\prod_{w\in A,\,w\nmid p}q_w^{-N}$, and each $q_w$ with $w\nmid p$ is a power of a prime $\ne p$, hence a unit at
$\iota$. So $q_p(A)^Nc_{\mathrm{vac}}^N\phi_\Psi$ is an $\cO_\iota$-combination of vectors $\mathsf H(z)\Vac$ with $\delta z$ integral above $p$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace character values at points integral above $\ell$]\label{p6:gf:lem:charunit}
Let $\chi$ be an automorphic character of $U(1)$ with a weight $\mathrm w$ and a tame part (Part~III, \xlab{p3:def:u1char}), $\ell$ a prime, $\iota$ a place
over $\ell$, and $x\in U(1)(\bbA_f)$ with $x_v\in U(1)(\cO_v)$ for every place $v$ of $E^+$ above $\ell$. Then $\iota(\chi(x))$ is a unit.
\end{lemma}
\begin{proof}
Let $\fa$ be the fractional ideal of $x$ (an idele of $E$ with $x\bar x=1$); it is prime to $\ell$, and $\fa\bar\fa=\cO_E$. With $h$ the class number of $E$
write $\fa^h=(\pi)$. Then $(\pi\bar\pi)=\cO_E$, $\gamma=\pi/\bar\pi$ satisfies $\gamma\bar\gamma=1$, so $\gamma\in U(1)(E^+)$, and $(\gamma)=\fa^h\bar\fa^{-h}=\fa^{2h}$.
Hence $\varepsilon=x^{2h}\gamma_f^{-1}$ is a finite point of $U(1)$ that is a unit everywhere. As $\chi$ is trivial on $U(1)(E^+)$,
$\chi(\gamma_f)=\chi(\gamma_\infty)^{-1}=\prod_\tau\tau(\gamma)^{-\mathrm w(\tau)}$, and $\chi(\varepsilon)=\prod_w\psi_w(\varepsilon_w\bmod w)$ is a root of unity
(\xlab{p3:def:u1char}). So $\chi(x)^{2h}=\chi(\varepsilon)\prod_\tau\tau(\gamma)^{-\mathrm w(\tau)}$. Since $\fa$ and $\bar\fa$ are prime to $\ell$, $\pi$ and $\bar\pi$
have valuation $0$ at every place above $\ell$, so every $\iota(\tau(\gamma))$ is a unit. Hence $\iota(\chi(x))^{2h}$, and $\iota(\chi(x))$, are units.
\end{proof}

\paragraph{The point kernel.} Let $X=X_{p,\vartheta}$, $N=2z$, $A=S\cup Q$ ($S$ the chosen places, $Q=Q(\vartheta)$), and let $\phi_{\mathrm{pt}}=(\Psi_{\mathrm{pt}})_A\otimes
\phi^{0,A}_f$ be the \emph{point datum}: $\Psi_{\mathrm{pt}}$ is the indicator of the vectors $x\in(\cO_E/\mathfrak m)^N$, $\mathfrak m=\prod_{w\in A}w$, with
$x\equiv e_1\bmod w$ for $w\in S$ and $x_1\equiv1\bmod w$ for $w\in Q$. For finite $g\in U(1)(\bbA_f)$, $h\in U(N)(\bbA_f)$ the \emph{point kernel} is the vector
$P(g,h)\in W_\lambda$ with coordinates
\[
P(g,h)_i=\mathsf S_i(\partial)\,J_{\pi_M\omega_0}\bigl(\Omega_f(g,h)\,c_{\mathrm{vac}}^N\phi_{\mathrm{pt}}\bigr)(0)
=c_{\mathrm{vac}}^N(\pi_M\omega_0)^{|\lambda|}\,\bigl(\mathbf k(\Omega_f(g,h)\phi_{\mathrm{pt}})1\bigr)_i ,
\]
where $\mathsf S_i$ are the entries of the Schur matrix of the weight for the ranks $(1,N)$ (integer polynomials, homogeneous of degree $|\lambda|$, Part~III,
\xlab{p3:gf:schur}), $J_c$ the jet series of Part~IV, \xlab{IV:def:standard}(ii), $\mathbf k$ the jet kernel of \xlab{p3:lem:definitelift}, and
$\Omega_f(g,h)=\chi_W(\det h)\chi_V(\det g)^{-1}\omega(g,h)$ the finite Weil action of the pair ($\chi_W=1$, $\chi_V=\nu\vartheta\upsilon_1^z$). The
decomposition of the block datum into point data used in the proof of \cref{p6:hv:lem:integrality} expresses $\varphi_{p,\vartheta}(h)$ as the sum of
$P(uk_A,h)$ over the classes $u$ and the $A\in\prod_{w\in Q}\mathbb F_w^\times$.

\begin{lemma}[\NumberTag{ALG}\enspace the factor $n_p$]\label{p6:gf:lem:np}
Let $\ell\nmid\Nm Q$ be a prime and $\iota$ a place over $\ell$. For all $g\in U(1)(\bbA_f)$ and $h\in U(N)(\bbA_f)$ the vector $h_\ell^{-1}\cdot\iota\bigl(n_pP(g,h)\bigr)$
has integral coordinates (Part~III, \xlab{p3:def:integral}). In fact $M^{2fz}(Md)^{|\lambda|}$, a divisor of $n_p=M^{4fz}(Md)^{|\lambda|}$, suffices.
\end{lemma}
\begin{proof}
\emph{Step 1 (the datum).} $M^{fN}c_{\mathrm{vac}}^N\phi_{\mathrm{pt}}\in\Sdat_\ell(I_N,M)$. Apply \cref{p6:gf:lem:indicator} with $\delta=M$. The places of $Q$ are not
above $\ell$ ($\ell\nmid\Nm Q$). If $\ell\nmid M$, no place of $A$ lies above $\ell$, $q_\ell(A)=1$, and $M^{fN}$ is an integer. If $\ell\mid M$, then $\ell=p_i$ for one of
the two primes of $M=p_0p_1$, and the places of $A$ above $\ell$ are the $f$ chosen places above the prime $\mathfrak p_i\mid\pi_M$ of $K$, each with
$q_w=p_i$ (Part~III, \xlab{p3:lem:chosen}); so $q_\ell(A)^N=\ell^{fN}$ divides $M^{fN}$; and $M=\pi_M\bar\pi_M\in w$ for these $w$.

\emph{Step 2 (points integral above $\ell$).} Let $g$, $h$ be integral above $\ell$ (then so are $g^{-1}=\bar g$, $h^{-1}=\bar h^{\mathsf T}$). By Part~IV,
\xlab{IV:prop:A14}(b) (pairs of spaces), $\omega(g,h)$ preserves $\Sdat_\ell(I_N,M)$, and $\chi_V(\det g)^{-1}$ is a unit at $\iota$ by \cref{p6:gf:lem:charunit}
($\chi_V$ is a product of characters with weights and tame parts). So $F=\Omega_f(g,h)M^{fN}c_{\mathrm{vac}}^N\phi_{\mathrm{pt}}\in\Sdat_\ell(I_N,M)$. By
\xlab{IV:prop:A14}(c) with $c=\pi_M$, $\delta=M$ ($\bar\delta=M$) and the integral homogeneous polynomials $\mathsf S_i$ of degree $l=|\lambda|$,
\[
\bigl|\iota\,\mathsf S_i(\partial)J_{\pi_M\omega_0}(F)(0)\bigr|\le|\iota(\pi_M/(Md))|^{|\lambda|}\le|Md|_\iota^{-|\lambda|},
\]
as $\pi_M\in\cO_K$. Hence $M^{fN}(Md)^{|\lambda|}P(g,h)$ has $\iota$-integral coordinates. Since $h_\ell$ and $h_\ell^{-1}$ are integral, the $\ell$-adic action of
$h_\ell^{-1}$ on $W_\lambda\otimes\C_\ell$ preserves integral vectors (proof of Part~III, \xlab{p3:lem:integral}(d)); this is the claim at $(g,h)$.

\emph{Step 3 (all points).} Every point of $U(I_k)(\bbA_f)$ is a rational point times a point integral above $\ell$: this is Step~1 of the proof
of Part~IV, \xlab{IV:lem:A44model} (Cayley transform and the Chinese remainder theorem), which is written for $U(I_k)$, any $k$, and uses only the
stabilisers of the standard lattices above the prime. Given $g$, $h$, choose $\gamma\in U(1)(E^+)$ and $\varepsilon\in U(N)(E^+)$ with $\gamma g$ and $\varepsilon h$ integral above $\ell$. By
\xlab{p3:lem:weilformulas}(W1) and the equivariance of the jet kernel under rational points (\xlab{p3:lem:definitelift}),
$P(\gamma g,\varepsilon h)=\rho_\lambda(\varepsilon)P(g,h)\,\rho_{U(1)}(\gamma)^{-1}$, and $\rho_{U(1)}(\gamma)=1$ because the weight on $U(1)$ has determinant
exponent $e_b+\lambda_\tau=0$ ($e_b=-\lambda_\tau$ the weight of $\chi_V$). As $\varepsilon$ is rational, $\iota(\rho_\lambda(\varepsilon)\xi)=\varepsilon_\ell\cdot\iota(\xi)$, so
$(\varepsilon h)_\ell^{-1}\iota(\rho_\lambda(\varepsilon)P(g,h))=h_\ell^{-1}\iota(P(g,h))$. Step~2 at $(\gamma g,\varepsilon h)$ gives the claim at $(g,h)$, with the factor
$M^{fN}(Md)^{|\lambda|}=M^{2fz}(Md)^{|\lambda|}$, which divides $n_p$.
\end{proof}
 
\subsection{The exact formula (TC3.4(a))}\label{p6:hv:ss:exact}

We use Rallis's inner product formula (\cref{p6:thm:rallis}) in the explicit form in which it is proved in \cref{p6:sec:chain}. We recall the form for the source $U(1)$.

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Rallis's formula, explicit form; \cref{p6:thm:rallis}]\label{p6:hv:thm:rallisexplicit}
Let $T$ be a definite hermitian space of rank $N=2k>2$, $v$ a Fock vector for $U(1)\times U(T)$ at the infinite places and $F$ a finite
datum that is \emph{sharp} off a finite set $S_0$ of places with mass $c_F$ (at the places outside $S_0$ it is the vacuum; at $S_0$ its
matrix coefficient on the integral points is $c_F$ times the indicator of a level $J$, normalised by the index of $J$). Then for the
theta lift $\theta=\theta_{v\otimes F}$ of the constant function $1$ on $U(1)$,
\[
\|\theta(1)\|^2=c_W\operatorname{vol}[U(T)]\operatorname{vol}[U(1)]\;c_F\int_{U(1)(E^+\otimes\R)}\langle v,\omega(x)v\rangle\,dx\cdot
\sum_{g}\mathrm{mc}(g),
\]
the last sum running over $U(1)(\bbA_f)/U(1)(\widehat\cO)_{S_0}$ (points integral off $S_0$), with $\mathrm{mc}(g)=\langle\phi_0,
\omega(g)\phi_0\rangle$ the matrix coefficient of the vacuum $\phi_0$ of the Weil representation of $U(1)\times U(T)$ at the places off
$S_0$; the sum converges absolutely.
\end{theorem}

(This is \cref{p6:thm:rallis} with $x=y=1$: the Rallis series of $U(1)$ acts on constants by the scalar $\sum_g\mathrm{mc}(g)$, and
$A\,\mathfrak m_Q$ there is $c_W\operatorname{vol}[U(T)]\operatorname{vol}[U(1)]\,c_F$ times the archimedean integral (\cref{p6:ch:cor:U1}; $c_W\neq0$ is the doubling constant of \cref{p6:ch:lem:doublingmap}; the factors $c_W$ and $\operatorname{vol}[U(1)]$ are twist-free and consistent with the constant $C_N$ used below). We need the explicit form because the archimedean
factor depends on the weight.)
For the source $U(1)$ and $N=2k\ge4$ the range is Weil's convergent range ($m=N>2n=2$), and the formula can be derived from the
Siegel--Weil formula \cite[Thm.~5, pp.~76--77]{Weil1965}, applied on the
doubled space (Weil's theta functional differs from the one used here by the constant $\varkappa(S,T)$ of Part~III, which is absorbed into
$c_W$, \cref{p6:ch:lem:doublingmap}); its hypotheses hold because our data are Schwartz--Bruhat functions (Gaussian times a polynomial at the infinite places,
locally constant with compact support at the finite places) and the doubled space has Witt index $\ge1$ at almost all places. The
doubling bridge is part of \cref{p6:sec:chain}.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace the three local factors]\label{p6:hv:lem:local}
Let $X$ be a lift datum as in \S\ref{p6:hv:ss:setting}, of rank $N=2k$, $k\ge2$, with character $\mu=\nu\vartheta$, and
$D_X=$ the chosen places, the places of $Q$ and their conjugates.
\begin{enumerate}[label=(\alph*)]
\item \emph{(archimedean)} For the highest weight vector $v$ of the weight of $X$, $U(1)(E^+\otimes\R)$ fixes $v$ and
$\langle v,v\rangle=\hook(\lambda)=\prod_\tau\lambda_\tau!$; hence the integral equals $\hook(\lambda)\operatorname{vol}(U(1)(E^+\otimes\R))$.
\item \emph{(unramified)} $\sum_g\mathrm{mc}(g)=L^{D_X}(k,\mu^{-1})/\zeta_\varepsilon^{D_X}(k)$, where $L^{D_X}(s,\mu^{-1})$ is the
partial Hecke $L$-function of $x\mapsto\mu(x/\bar x)^{-1}$ without the Euler factors at $D_X$, and
$\zeta_\varepsilon^{D_X}(s)=\prod_{w\notin D_X}(1-\varepsilon_wq_w^{-s})^{-1}$ with $\varepsilon_w=1$ if $w=\bar w$ and
$\{\varepsilon_w,\varepsilon_{\bar w}\}=\{1,-1\}$ if $w\ne\bar w$.
\item \emph{(level)} With $c_F=\prod_{w\in S}q_w^{-N}\prod_{w\in Q}\frac{q_w-1}{q_w}\cdot[U(1)(\widehat\cO):K_1]^{-1}$ (the mean square of
the block datum) and $J_X$ the level of the forms on $U(N)$,
\[
\prod_{w\in S}q_w^{-N}\prod_{w\in Q}\frac{q_w-1}{q_w}\cdot[U(N)(\widehat\cO):J_X]\cdot\prod_{w\in D_X/\mathrm{conj}}(1-q_w^{-N})^{-1}
=\Nm Q^{N-1}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Both spaces are definite. In the Fock model the highest weight vector of a weight with one row of length $\lambda_\tau$ at $\tau$
is the monomial $z_{\tau,1}^{\lambda_\tau}$ (times the Gaussian), on which $U(1)(E^+_\tau)$ acts by the character $\det^{-\lambda_\tau}$
that the character $\chi_V(\det x)^{-1}$ of the Weil representation compensates ($\chi_V=\nu\vartheta\upsilon_1^z$ sits on the
determinant of the source $U(1)$, \cref{p6:def:singlelift}(a), and has weight $z-c(\tau)=-\lambda_\tau$; Part~III, \xlab{p3:lem:weilformulas}(W4));
so $\omega(x)v=v$. In the Fock norm, monomials are orthogonal and $\|z^{\lambda}\|^2=\lambda!$ (at each $\tau$; the product over $\tau$ gives $\lambda!$; Part~III, (F1) of \xlab{p3:gf:fockinputs}, proved in Part~III;
the Fock space is Bargmann's \cite{Bargmann1961} (with the unitary transform onto it, \cite[Thm.~2.1, p.~200]{Bargmann1961})).
(b) The sum is a product over the places $v$ of $E^+$ outside $D_X$ of local sums. If $v$ is inert or ramified in $E$, $U(1)(E^+_v)$ is
compact and equals its integral points, so the local sum is $1$; the Euler factor of $L$ at the place $w\mid v$ is
$(1-q_w^{-k})^{-1}$ (the base change of $\mu$ is trivial on $E^+_v{}^\times$) and equals that of $\zeta_\varepsilon$. If $v=w\bar w$ splits,
$U(1)(E^+_v)\cong E_w^\times$ and the cosets are represented by $\varpi_w^n$, $n\in\Z$. The vacuum is the characteristic function of a
self-dual lattice, and $\omega(\varpi_w^n)$ acts on it by the character $\mu\upsilon^{k}$ and a dilation of index $q_w^{|n|N}$, so
$\mathrm{mc}(\varpi_w^n)=y^{-n}q_w^{-|n|k}$ with $y$ the value of the base change of $\mu$ at $\varpi_w$. Summing the two geometric
series,
\[
\sum_{n\in\Z}y^{-n}q_w^{-|n|k}=\frac{1-q_w^{-2k}}{(1-y^{-1}q_w^{-k})(1-y\,q_w^{-k})}
=\frac{(1-\varepsilon_wq_w^{-k})(1-\varepsilon_{\bar w}q_{\bar w}^{-k})}{(1-y^{-1}q_w^{-k})(1-y\,q_{\bar w}^{-k})},
\]
which is the quotient of the Euler factors of $L(k,\mu^{-1})$ and of $\zeta_\varepsilon(k)$ at $w,\bar w$ (the base change takes
the values $y$ and $y^{-1}$ at $\varpi_w$ and $\varpi_{\bar w}$). Absolute convergence for $k\ge2$ justifies the rearrangement.
(c) The chosen and the twist places are split. At a chosen place the index of the level (vectors $\equiv$ the chosen column modulo
$w$) is $q_w^N-1$, and $q_w^{-N}(q_w^N-1)(1-q_w^{-N})^{-1}=1$. At a place of $Q$ the level fixes the chosen row modulo $w$ up to scalars,
of index $(q_w^N-1)/(q_w-1)=\sum_{i<N}q_w^i$, and $\frac{q_w-1}{q_w}\sum_{i<N}q_w^i\,(1-q_w^{-N})^{-1}=q_w^{N-1}$.
\end{proof}
\begin{lemma}[\NumberTag{LIN}\enspace Fock versus Gram]\label{p6:hv:lem:fockgram}
Let the weight have one row of length $\lambda_\tau$ at each $\tau$, and let $\eta$ be its highest weight vector, of Gram norm $1$ for the Weyl
Gram form of Part~III (basis tensors orthonormal). Its Fock polynomial is $P_\eta=\prod_\tau z_{\tau,1}^{\lambda_\tau}$, and
$\langle P_\eta,P_\eta\rangle_{\rm Fock}=P_\eta(\partial)\overline{P_\eta}(0)=\prod_\tau\lambda_\tau!=\hook(\lambda)\,\langle\eta,\eta\rangle$.
\end{lemma}
\begin{proof}
With Part~III's convention ($\rho_\lambda$ the conjugate-action representation on $W_\lambda$, and the polynomial Weyl module its
contragredient, with type kernel $d\langle v^+,\rho_\lambda(z)v^+\rangle$ without conjugation), for one row the polynomial module at $\tau$ is
the symmetric power $\mathrm{Sym}^{\lambda_\tau}$ of the standard representation, realised on homogeneous polynomials of degree $\lambda_\tau$ in $z_{\tau,1},\dots,z_{\tau,N}$; the highest weight vector is $e_1^{\otimes\lambda_\tau}$, a basis
tensor, so of Gram norm $1$, and its polynomial is $z_{\tau,1}^{\lambda_\tau}$. In the Fock pairing $\langle P,Q\rangle=P(\partial)\overline Q(0)$,
$\partial_1^{\lambda}z_1^{\lambda}=\lambda!$. Passing to the contragredient changes neither the dimension $d_\lambda$ nor
the Gram norm $1$ of the highest weight vector, so the identity holds in either realisation. The hook number of a one-row diagram of length $\lambda$ is $\lambda!$. (Only one-row weights occur here.)
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace norm formula; TC3.4(a)]\label{p6:hv:prop:normformula}
Let $N=2k$, $k\ge2$. There is $C_N\ne0$, depending only on $N$ and on the chosen places, such that for every lift datum $X$ of rank $N$
as above, with character $\mu$ and weight rows $\lambda$, and with $\langle\,,\rangle$ the weighted class sum of Part~III, \xlab{p3:def:algform}, at
the level $J_X$ of $X$ (as for the single lifts, \cref{p6:sl:ss:conv}),
\[
\langle\Xi_X,\Xi_X\rangle=C_N\cdot\prod_{w\in S}(q_w-1)\cdot\hook(\lambda)\cdot d_\lambda\cdot L^{S\cup Q}(k,\mu^{-1})\cdot\Nm Q^{N-1},
\]
where $d_\lambda\ge1$ is the dimension of the weight (with $d_0=1$), $S$ the set of chosen places, and $L^{S\cup Q}$ as in
\cref{p6:def:pairs}. Explicitly $C_N=c_W\operatorname{vol}[U(N)]\operatorname{vol}[U(1)]/\zeta_\varepsilon(k)$, with the doubling constant $c_W\neq0$ of \cref{p6:ch:lem:doublingmap}.
\end{proposition}
(Norms of theta lifts of Hecke characters of $U(1)$ have been related to Hecke $L$-values before, e.g.\ by Yang \cite{Yang1997};
the computation here is self-contained and makes the constant explicit.)
\begin{proof}
\emph{Conventions.} Let $X$ be a lift datum of rank $N=2k$ with character $\mu$ and weight rows $\lambda$, $Q$ its set of twist places and $S$ the
chosen places; put $A=S\cup Q$ (split places, no two conjugate). Let $J_X\subset K_0=U(N)(\widehat\cO)$ be the group of $k\in K_0$ whose reduction
$\bar k_w\in GL_N(\mathbb F_w)$ (through $U(N)(E^+_{v})\cong GL_N(E_w)$, $v$ below $w$) fixes the first basis vector $e_1$ for $w\in S$ and preserves the span
of $e_2,\dots,e_N$ for $w\in Q$; this is the level $K_\cV(\vartheta)$ of \cref{p6:def:singlelift} for the ranks $(1,N)$. Forms on $U(N)$ attached to $X$
are algebraic forms of level $J_X$ and of a character of $J_X$ of finite order, and their inner product is the weighted class sum of Part~III,
\xlab{p3:def:algform}, \emph{at the level $J_X$} (as for the single lifts, \cref{p6:sl:ss:conv}; the formal proof uses the same level).
\emph{(i) The level of $\Xi_X$.} For $k'\in J_X$ and every $u$, Part~III, \xlab{p3:lem:weilformulas}(W3) (with this $A$, $a=\chi_W=1$) gives
$\Omega(1,k')\phi=\phi_\infty\otimes(\Psi\circ(x\mapsto\bar k'^{-1}x))_A\otimes\phi^{0,A}_f$ for the datum $\phi$ of $X$. At $w\in S$,
$\Psi_w(x)=\mathbf 1[x\equiv e_1]$ and $\bar k'^{-1}e_1=e_1$; at $w\in Q$, $\bar k'^{-1}$ has first row $(a_w,0,\dots,0)$ with $a_w\in\mathbb F_w^\times$, so the block
datum $\psi_w(x_1)$ is multiplied by $\psi_w(a_w)$. By (W1) and the definition of $\Xi_X$, $\Xi_X(hk')=\prod_{w\in Q}\psi_w(a_w)\,\Xi_X(h)$; so $\Xi_X$ is
a form of level $J_X$ with a character of finite order, and Part~III, \xlab{p3:lem:defalg}, applies to it with $K=J_X$.
\emph{(ii) The index.} Reduction maps $K_0$ onto $\prod_{w\in A}GL_N(\mathbb F_w)$ (as in the proof of Part~III, \xlab{p3:lem:chosen}: at a split place
$U(N)(\cO_v)\cong GL_N(\cO_w)$, and distinct $w\in A$ lie over distinct places $v$ of $E^+$). Hence $[K_0:J_X]=\prod_{w\in A}[GL_N(\mathbb F_w):\bar J_w]$,
with $[GL_N(\mathbb F_w):\mathrm{Stab}(e_1)]=q_w^N-1$ (the orbit of $e_1$ is $\mathbb F_w^N\smallsetminus0$) for $w\in S$ and
$[GL_N(\mathbb F_w):\mathrm{Stab}\langle e_2,\dots,e_N\rangle]=(q_w^N-1)/(q_w-1)=\sum_{i<N}q_w^i$ (the number of hyperplanes) for $w\in Q$. These are the
indices used in \cref{p6:hv:lem:local}(c), so $[K_0:J_X]=[U(N)(\widehat\cO):J_X]$ there.
\emph{(iii) The mass.} In \cref{p6:ch:thm:rallis} and \cref{p6:ch:cor:U1} the level places are $S_0=\{v$ below $A\}$, and the mass is that of the datum on the
\emph{source} $U(1)$ (\cref{p6:ch:def:sharp}). By \cref{p6:ch:lem:masses} with $(n,n')=(1,N)$: at $w\in S$ the inclusion datum is sharp for
$K(w)=\ker(\cO_w^\times\to\mathbb F_w^\times)$ with mass $q_w^{-N}/\chi_1(q_w)=q_w^{-N}/(q_w-1)$; at $w\in Q$ the block datum is sharp for $\cO_w^\times$ with mass
$\chi_1(q_w)q_w^{-1}=(q_w-1)/q_w$. (The compatibilities of $\alpha_w$ required there hold: $\chi_V$ is tame at $S$, and its tame part on $Q$ is $\psi$,
\cref{p6:def:singlelift}(a); see the paragraph after \cref{p6:ch:lem:masses}.) Masses multiply, and $[U(1)(\widehat\cO):K_1]=\prod_{w\in S}(q_w-1)$
($U(1)(E^+_v)\cong E_w^\times$ at a split $v$). So the mass is exactly the number $c_F$ of \cref{p6:hv:lem:local}(c), and the level of the source is $K_1$ at $S$
and $U(1)(\cO_w)$ at $Q$.

\emph{Proof of the formula.} (1) \emph{$\Xi_X$ and the bare lift.} Let $P$ be the Fock vector of $P_\eta=\prod_\tau z_{\tau,1}^{\lambda_\tau}$
(\cref{p6:hv:lem:fockgram}); it is the normalised joint harmonic $P^\circ$ of Part~III, \xlab{p3:lem:definitelift}, for the ranks $(1,N)$ (the only minor of a
column of height one is the entry $z_{\tau,1}$). Apply \xlab{p3:lem:definitelift} to the source form $\varphi=1$ on $U(1)$ (its weight has determinant
exponent $e_b+\lambda_\tau=0$, $e_b=-\lambda_\tau$ being the weight of $\chi_V=\mu\upsilon_1^{k}$), the finite datum $\phi_f$ of $X$ and $K=K_1$, which fixes
$\phi_f$ (\cref{p6:hv:lem:kernelinv}): with $\beta=1/\dim W_\lambda(U(1))=1$, trivial stabilisers in $U(1)$ (Part~III, \xlab{p3:lem:neatlevel}) and the
kernel vectors $\theta_X(u,h)=\mathbf k(\Omega_f(u,h)\phi_f)1$,
\[
\theta_{P\otimes\phi_f}(1)=[U(1)(\widehat\cO):K_1]^{-1}\,\Xi_X^\natural,\qquad\text{i.e.}\qquad \Xi_X^\natural=[U(1)(\widehat\cO):K_1]\,\theta_{P\otimes\phi_f}(1),
\]
where $\theta_{P\otimes\phi_f}(1)(h)=\int_{[U(1)]}\theta(u,h)\,du$ is the bare lift of the constant function (measures of Part~III, \xlab{p3:def:measures}).
(2) \emph{Algebraic versus Petersson norm.} By (i) and Part~III, \xlab{p3:lem:defalg} (equivalently \cref{p6:ch:eq:alg}), with $d=d_\lambda=\dim W_\lambda$,
\[
\langle\Xi_X,\Xi_X\rangle=d_\lambda\,[K_0:J_X]\,\langle\Xi_X^\natural,\Xi_X^\natural\rangle_{\mathrm{Pet}}=d_\lambda\,[K_0:J_X]\,[U(1)(\widehat\cO):K_1]^2\,
\|\theta_{P\otimes\phi_f}(1)\|^2_{\mathrm{Pet}} .
\]
(3) \emph{Rallis.} By \cref{p6:ch:cor:U1} (= \cref{p6:hv:thm:rallisexplicit}; $T=I_N$ with $N\ge4>2$, $S_0$ and the mass $c_F$ of (iii), $\varphi_\infty=P$, which is
admissible by \cref{p6:ch:lem:arch}),
$\|\theta_{P\otimes\phi_f}(1)\|^2=c_W\vol[U(N)]\vol[U(1)]\,c_F\,A_\infty\,\Sigma$ with $A_\infty=\int_{U(1)_\infty}\langle P,\omega(x)P\rangle dx=\hook(\lambda)$
(\cref{p6:hv:lem:local}(a); $U(1)_\infty$ has mass one, \xlab{p3:def:measures}(a)) and $\Sigma=\sum_g\mathrm{mc}(g)=L^{A}(k,\mu^{-1})/\zeta_\varepsilon^{D_X}(k)$
(\cref{p6:hv:lem:local}(b); $L^A=L^{S\cup Q}$ removes the factors at $A\cup\bar A=D_X$).
(4) \emph{Collecting.} $\zeta^{D_X}_\varepsilon(k)=\zeta_\varepsilon(k)\prod_{w\in A}(1-q_w^{-N})$, because the omitted factors at a split pair $w,\bar w$ are
$((1-q_w^{-k})(1+q_w^{-k}))^{-1}=(1-q_w^{-N})^{-1}$. Insert (3) into (2) and $c_F=\prod_{w\in S}q_w^{-N}\prod_{w\in Q}\frac{q_w-1}{q_w}\,[U(1)(\widehat\cO):K_1]^{-1}$:
\begin{equation*}
    \begin{aligned}
\langle\Xi_X,\Xi_X\rangle &= \underbrace{\frac{c_W\vol[U(N)]\vol[U(1)]}{\zeta_\varepsilon(k)}}_{=C_N}\,[U(1)(\widehat\cO):K_1]\,\hook(\lambda)\,d_\lambda\,
L^{S\cup Q}(k,\mu^{-1})\\
&\qquad\times\left(\prod_{w\in S}q_w^{-N}\prod_{w\in Q}\frac{q_w-1}{q_w}\,[K_0:J_X]\prod_{w\in A}(1-q_w^{-N})^{-1}\right),
    \end{aligned}
\end{equation*}
and the bracket is $\Nm Q^{N-1}$ by \cref{p6:hv:lem:local}(c) and (ii). With $[U(1)(\widehat\cO):K_1]=\prod_{w\in S}(q_w-1)$ this is the assertion.
$C_N$ depends only on $N$ (and the fixed Weil data, measures and chosen places): $c_W$ depends only on $(U(1),I_N)$ and the fixed choices
(\cref{p6:ch:lem:doublingmap}). $C_N\neq0$ since $c_W\neq0$, the volumes are positive and $\zeta_\varepsilon(k)$ is an absolutely convergent
Euler product without zero factors ($k\ge2$).
 \end{proof}

\begin{proof}[Proof of \cref{p6:thm:U1norm}, first sentence]
This is \cref{p6:hv:prop:normformula} with $\mu=\nu\vartheta$, $N=2z$, $C=C_{2z}$, $h=\prod_{w\in S}(q_w-1)\hook(\lambda)d_\lambda$.
\end{proof}
\begin{corollary}[\NumberTag{AN}\,\NumberTag{AUT}\enspace ratios as algebraic parts]\label{p6:hv:cor:ratio}
Let $z\ge2$. There is $A_p>0$ with $\hvAi_p(\vartheta)=A_p\,L^{S\cup Q(\vartheta)}(z,(\nu\vartheta)^{-1})$ for every tame $\vartheta$;
this $L$-value is real and positive. Hence for every tame $\vartheta$
\[
\rho_p(\vartheta,1)=\frac{\hvA_p(\vartheta)}{\hvA_p(1)}=\frac{\|\varphi_{p,\vartheta}\|^2}{\Nm Q(\vartheta)^{2z-1}\,\|\varphi_{p,1}\|^2}>0 ,
\]
and $\varphi_{p,\vartheta}\ne0$.
\end{corollary}
\begin{proof}
$\|\varphi_{p,\vartheta}\|^2=|c_{\mathrm{vac}}|^{4z}M^{|\lambda|}\|\omega_0\|^{2|\lambda|}\langle\Xi_X,\Xi_X\rangle$, and every factor except
$L^{S\cup Q}(z,(\nu\vartheta)^{-1})\Nm Q^{2z-1}$ in \cref{p6:hv:prop:normformula} is independent of $\vartheta$ (the weight rows depend on
$p$ only). The Euler factors at a split pair $w,\bar w$ are $|1-y q_w^{-z}|^{-2}>0$ ($|y|=1$, as the character is unitary), and at a
place $w=\bar w$ they are $(1-q_w^{-z})^{-1}>0$; the product converges absolutely for $z\ge2$. So the $L$-value is positive, $A_p>0$, and
$\rho_p(\vartheta,1)=L^{S\cup Q}(z,(\nu\vartheta)^{-1})/L^S(z,\nu^{-1})=\hvAi_p(\vartheta)/\hvAi_p(1)$.
\end{proof}
\subsection{Galois conjugates (TC3.4(b))}\label{p6:hv:ss:conjugates}

The size half of the main amount comes from the conjugates of $\|\varphi_{p,1}\|^2$, an algebraic number. The point is that the period
$\Omega$ enters with exactly the exponent $|\lambda|$ of the derivatives, as in Theorem~A.

\begin{lemma}[\NumberTag{GAL}\enspace Galois action on lifts]\label{p6:hv:lem:galois}
Let $N=2k\ge4$ and $\sigma\in\Aut(\C/K)$. There are $t_\sigma\in\C$ with $|t_\sigma|^2=\Omega^{-1}$, $l_\sigma\ne0$ and
$u_\sigma\in U(1)(\bbA_f)$ such that for every untwisted lift datum $X$ of rank $N$ (no places of $Q$) with character $\mu$ and rows
$\lambda$: if $\mu^\sigma$ denotes the character of $U(1)(\bbA)$ with $\mu^\sigma=\sigma\circ\mu$ on the finite
points of norm one (it exists and is unique; its tame part is $\sigma\circ\psi$ if $\psi$ is that of $\mu$) and $X^\sigma$ the datum with character $\mu^\sigma$ and rows $\lambda_{\sigma^{-1}\tau}$ at $\tau$ ($\sigma$ permutes
$\Phi$), then for every $h$ and every coordinate $i$
\[
\sigma\bigl(\omega_0^{|\lambda|}\,\Xi_X(h)_i\bigr)=t_\sigma^{|\lambda|}\;l_\sigma\,\mu^\sigma\upsilon^{k}(u_\sigma)\;m_\sigma(h)\;\Xi_{X^\sigma}(h)_{i\circ\sigma^{-1}},
\]
where $m_\sigma(h)$ is the ratio $\sigma(\text{multiplier})/\text{multiplier}$ of the finite Weil representation at $h$; it satisfies
$m_\sigma(h)\,\overline{m_{\sigma'}(h)}=1$ for $\sigma'=c\circ\sigma\circ c$.
\end{lemma}
\begin{proof}
\emph{Idea.} The Galois action on jets of finite data is Part~IV's $\sigma$-semilinear map $L_\sigma$ (\xlab{IV:lem:A51conj}), which
realises, in the form used there, the main theorem of complex multiplication (Shimura \cite[Thm.~5.4, p.~117]{Shimura1971}; Part~IV proves the
Taylor-coefficient form it needs, \xlab{IV:gf:CMtheta}, without citing it). Splitting the scale $b_\sigma$ of $L_\sigma$ as a unitary scalar
times a unit that is $1$ at the chosen places identifies the image of the inclusion datum; the Galois law of the Weil representation moves
$L_\sigma$ past the Weil action, and the characters recombine into those of $X^\sigma$.
Throughout, $V=\Hom(I_1,I_N)\cong I_N$ (a standard definite space), $\iota(g,h)\in U(V)(\bbA_f)$ is the point $x\mapsto hxg^{-1}$ for finite $g\in U(1)$,
$h\in U(N)$, and $\omega$ is the Weil representation of $U(V)(\bbA_f)$ on the finite data $\cS_f(V)$; the pair acts by
$\Omega_X(g,h)=\chi_V(\det g)^{-1}\omega(\iota(g,h))$ ($\chi_W=1$, $\chi_V=\mu\upsilon_1^k$). As in \S\ref{p6:hv:ss:setting} and \cref{p6:gf:lem:np}, the kernel
vector of $X$ is $\theta_X(g,h)=\mathbf k(\Omega_X(g,h)\phi_X)1$, whose coordinates are $\theta_X(g,h)_i=\mathsf S_i(\partial)J_1(\Omega_X(g,h)\phi_X)(0)$
(Part~III, \xlab{p3:lem:definitelift} and \xlab{p3:gf:schur}); here $\phi_X=(\Psi_S)_S\otimes\phi^{0,S}_f$ is the untwisted datum, $\Psi_S$ the indicator of
$x\equiv e_1\bmod w$ at the chosen places $w\in S$. It does not depend on $\mu$ or $\lambda$. By homogeneity
$\omega_0^{|\lambda|}\theta_X(g,h)_i=\mathsf S_i(\partial)J_{\omega_0}(\Omega_X(g,h)\phi_X)(0)$. Let $L_\sigma$, $b=b_\sigma$, $t_\sigma$ be as in Part~IV,
\xlab{IV:lem:A51conj}, for the space $V$.

\emph{Step 0: the character $\mu^\sigma$.} Let $\mu$ have weight $\mathrm w$ and tame part $\psi$. For $x\in U(1)(\bbA_f)$, $|\sigma(\mu(x))|=1$: as in the proof
of \cref{p6:gf:lem:charunit} (without the hypothesis at $\ell$), $\mu(x)^{2h}=\mu(\varepsilon)\prod_\tau\tau(\gamma)^{-\mathrm w(\tau)}$ with $\mu(\varepsilon)$ a root
of unity and $\gamma\bar\gamma=1$, and every embedding of the CM field $E$ maps $\gamma$ to a number of modulus one. Put
$\mu^\sigma(x_\infty x_f)=\prod_{\tau}x_\tau^{\mathrm w(\sigma^{-1}\tau)}\,\sigma(\mu(x_f))$. It is a continuous unitary character ($\mu$ is locally constant on
$U(1)(\bbA_f)$), and it is trivial on $U(1)(E^+)$: $\sigma(\mu(\gamma_f))=\sigma\bigl(\prod_\tau\tau(\gamma)^{-\mathrm w(\tau)}\bigr)=\prod_\tau(\sigma\tau)(\gamma)^{-\mathrm w(\tau)}$,
which is $\mu^\sigma(\gamma_\infty)^{-1}$ ($\sigma$ permutes $\Phi$, as it fixes $K$). It has weight $\mathrm w\circ\sigma^{-1}$ and tame part $\sigma\circ\psi$, and it is
the unique character with these values on the finite points. So $X^\sigma$ is a lift datum (same chosen places, rows $\lambda\circ\sigma^{-1}$; the weight of
$\mu$ is $-(\lambda_\tau+k)$ at $\tau$, so that of $\mu^\sigma$ is $-(\lambda_{\sigma^{-1}\tau}+k)$). Moreover $\mu^{\sigma'}=\mu^\sigma$ for $\sigma'=c\sigma c$: on finite points
$\sigma'(\mu(x))=\overline{\sigma(\overline{\mu(x)})}=\overline{\sigma(\mu(x))^{-1}}=\sigma(\mu(x))$ by unitarity of $\mu$ and $|\sigma(\mu(x))|=1$; and $\sigma'$ permutes
$\Phi$ as $\sigma$ does ($c\circ\rho\circ c_E=\rho$ for every embedding $\rho$ of $E$). Hence $X^{\sigma'}=X^\sigma$, as used in \cref{p6:hv:prop:conjugates}.

\emph{Step 1: $b\bar b$ is a unit, and $b=u\,a$.} By Part~IV, \xlab{IV:gf:psiconj}(a), $\sigma(\psi_f(z))=\psi_f(b\bar bz)$ for all $z\in\bbA_{E,f}$. Let $\kappa\in\widehat\Z^\times$
with $\sigma(\zeta)=\zeta^\kappa$ for all roots of unity $\zeta$. For $z\in\bbA_{E,f}$ choose $m\ge1$ with $mz\in\widehat\cO$; then $\psi_f(z)^m=1$, and for
$k\in\Z$, $k\equiv\kappa\bmod m\widehat\Z$, $\psi_f(z)^\kappa=\psi_f(kz)=\psi_f(\kappa z)$ (as $(\kappa-k)z\in\widehat\cO$ and $\psi_f$ is trivial on $\widehat\cO$). So
$\psi_f((b\bar b-\kappa)z)=1$ for all $z$, and since $(z,z')\mapsto\psi_f(\jmath\alpha\bar\alpha zz')$ is a perfect pairing ($\widehat\cO$ is self-dual,
\xlab{p3:def:weildata}(b)), $b\bar b=\kappa\in\widehat\Z^\times\subset\widehat\cO^\times$. Now define a finite idele $u$ place by place over $E^+$: at a split place
$v=w\bar w$, with $w\in S$ if one of $w,\bar w$ is chosen and $w$ arbitrary otherwise, $u_w=b_w$ and $u_{\bar w}=\overline{b_w}^{\,-1}$ (complex conjugation
$E_w\to E_{\bar w}$); at a non-split place $u_v=1$. Then $u\bar u=1$, i.e.\ $u\in U(1)(\bbA_f)$, and $a=u^{-1}b$ satisfies $a_w=1$ ($w$ as above),
$a_{\bar w}=b_{\bar w}\overline{b_w}=(b\bar b)_{\bar w}\in\cO_{\bar w}^\times$, and at a non-split $v$, $a_v=b_v$ with $b_v\bar b_v=\kappa_v$ a unit, so $b_v$ is a unit. Thus
$a\in\widehat\cO^\times$ and $a_w=1$ for $w\in S$. Both $u$ and $a$ depend only on $\sigma$ and $N$ (through $b$) and on $S$.

\emph{Step 2: the twisted map.} Let $\omega(u)$ be the Weil operator of the scalar point $u\cdot1_V\in U(V)(\bbA_f)$ and $L'=\omega(u)^{-1}L_\sigma$. It is
$\sigma$-semilinear, preserves $\cS_f(V)$, and $L'\mathsf H(x)F=\mathsf H(ax)L'F$ for all finite $x$ and $F\in\cS_f(V)$: by \xlab{IV:lem:A51conj}(ii) and
\xlab{IV:gf:psiconj}(c), $L_\sigma\varrho(\alpha x)F=\varrho(b\alpha x)L_\sigma F$; the phase of $\mathsf H(x)$ (Part~III, \xlab{p3:def:heisenberg}(b)) is
$\psi_f(\frac12c_\jmath\jmath\alpha\bar\alpha\langle x,x\rangle_W)$, which $\sigma$ maps to the phase of $\mathsf H(bx)$, hence of $\mathsf H(ax)$ ($b\bar b=a\bar a$,
$\langle cx,cx\rangle_W=c\bar c\langle x,x\rangle_W$ for scalars); and $\omega(u)^{-1}\varrho(y)\omega(u)=\varrho(u^{-1}y)$ (Part~III, \xlab{p3:gf:lem:base}(B2)).
\emph{The vacuum.} For $y\in L=\widehat\cO^N$, $\mathsf H(y)\phi^0_f=\phi^0_f$ (\xlab{p3:lem:heisenberg}(H2)), and $a^{-1}y\in L$; so
$L'\phi^0_f=L'\mathsf H(a^{-1}y)\phi^0_f=\mathsf H(y)L'\phi^0_f$. By Part~III, \xlab{p3:gf:lem:weilfix} (proof of (T1) of \xlab{p3:lem:weiltoolkit}: the finite data fixed by all $\mathsf H(y)$,
$y\in L$, are the multiples of $\phi^0_f$) $L'\phi^0_f=c\,\phi^0_f$ with $c\in\C$, and $c\neq0$ because $L_\sigma$ is injective (\xlab{IV:lem:A51conj}). $c$ depends only on $\sigma$, $N$, $S$.
\emph{The datum.} We show $L'\phi_X=c\,\phi_X$. With $A=S$ and the notation of the proof of \cref{p6:gf:lem:indicator} ($x\in\cO_S^N$ lifting $e_1$,
$Y$, $z(y)$, $z'$), \eqref{p6:gf:eq:fourier} and (M3$_S$) give $\phi_X=q^{-N}\sum_{y\in Y/\cO_S^N}F_y$ with
$F_y=\psi_0(-\langle y,x\rangle)\,\mathsf H(z(y))\mathsf H(z')\phi^0_f$, the datum $T\mapsto\psi_0(\langle y,T-x\rangle)\mathbf 1_{\cO_S^N}(T-x)$ (tensored with
$\phi^{0,S}_f$). Since $a=1$ on $S$, $az'=z'$, and $az(y)$ is supported on $\bar S$ with $(az(y))^c_w=\overline{a_{\bar w}}\,y_w=(a\bar a)_wy_w=(b\bar b)_wy_w$. By the two
laws just proved, $L'F_y=\sigma(\psi_0(-\langle y,x\rangle))\,c\,\mathsf H(az(y))\mathsf H(z')\phi^0_f$, which by (M3$_S$) is $c$ times the datum
$T\mapsto\psi_0(-(b\bar b)\langle y,x\rangle)\psi_0((b\bar b)\langle y,T\rangle)\mathbf 1(T-x)=\sigma\bigl(\psi_0(\langle y,T-x\rangle)\bigr)\mathbf 1(T-x)$ (by
\xlab{IV:gf:psiconj}(a); $\psi_0(w)=\psi_f(\jmath\alpha\bar\alpha w)$). By $\sigma$-semilinearity and \eqref{p6:gf:eq:fourier},
$L'\phi_X=c\,q^{-N}\sum_y\sigma\circ(\text{datum of }F_y)=c\,(\sigma\circ\Psi_S)_S\otimes\phi^{0,S}_f=c\,\phi_X$, as $\Psi_S$ takes the values $0,1$. Hence
\[
L_\sigma\phi_X=c\,\omega(u)\phi_X=c\,\omega(\iota(u^{-1},1))\phi_X .
\]

\emph{Step 3: the Weil action.} By \xlab{IV:lem:A51conj}(iii) and Part~III, \xlab{p3:lem:weiltoolkit}(T3), $L_\sigma\omega(G)F=\epsilon_\sigma(G)\omega(G)L_\sigma F$ with
$\epsilon_\sigma(G)=\sigma(\Delta_f(G))/\Delta_f(G)$; $\epsilon_\sigma$ is multiplicative ($L_\sigma$ is injective and $\omega$ a representation). Put
$m_\sigma(h)=\epsilon_\sigma(\iota(1,h))$. For $g\in U(1)(\bbA_f)$, $\iota(g,1)$ is the scalar $g^{-1}$ on $V$; by (T1) of \xlab{p3:lem:weiltoolkit}, with $u_G$ the scalar
diagonal matrix of a $t$ with $t\widehat\cO=\widehat\cO\cap g\widehat\cO$, $\Delta_f(g^{-1}1_N)=\Delta^{(1)}_f(g^{-1})^N$ ($\Delta^{(1)}_f$ the multiplier of $I_1$), so
$\epsilon_\sigma(\iota(g,1))=\bigl(\epsilon^{(1)}_\sigma(g^{-1})^2\bigr)^k=\bigl(\upsilon(g)^{-1}/\sigma(\upsilon(g)^{-1})\bigr)^k=\bigl(\sigma(\upsilon(g))/\upsilon(g)\bigr)^k$ by the formula
$\epsilon_\sigma(G)^2=\upsilon(\det G)/\sigma(\upsilon(\det G))$ of (T3) in rank one ($N=2k$). Hence, with $\chi_V^\sigma=\mu^\sigma\upsilon_1^k$ the character of $X^\sigma$ and
$\sigma(\chi_V(g))=\mu^\sigma(g)\sigma(\upsilon(g))^k$,
\[
L_\sigma\bigl(\Omega_X(g,h)\phi_X\bigr)=\frac{\epsilon_\sigma(\iota(g,1))\,m_\sigma(h)}{\sigma(\chi_V(g))}\,c\,\omega(\iota(gu^{-1},h))\phi_X
=c\,m_\sigma(h)\,\chi_V^\sigma(u^{-1})\,\Omega_{X^\sigma}(gu^{-1},h)\phi_X ,
\]
since $\omega(\iota(gu^{-1},h))\phi_X=\chi^\sigma_V(gu^{-1})\Omega_{X^\sigma}(gu^{-1},h)\phi_X$ and the factors $\mu^\sigma(g)$, $\upsilon(g)^k$, $\sigma(\upsilon(g))^k$ cancel.

\emph{Step 4: jets and the class sum.} By \xlab{IV:lem:A51conj}(i), $\sigma$ applied to the coefficients of $G^{\omega_0}_F$, with $z_{\tau,\cdot}$ renamed $z_{\sigma\tau,\cdot}$,
is $G^{t_\sigma}_{L_\sigma F}$. The $\mathsf S_i$ have integer coefficients and $\mathsf S_i(z)=\prod_\tau\mathsf S_{\lambda_\tau,i_\tau}(z_\tau)$ (\xlab{p3:gf:schur}); renaming
$z_\tau\mapsto z_{\sigma\tau}$ turns it into the entry of index $i\circ\sigma^{-1}$ for the rows $\lambda\circ\sigma^{-1}$. So, with $F=\Omega_X(g,h)\phi_X$ and
homogeneity of degree $|\lambda|$,
\[
\sigma\bigl(\omega_0^{|\lambda|}\theta_X(g,h)_i\bigr)=t_\sigma^{|\lambda|}\,\mathsf S^{X^\sigma}_{i\circ\sigma^{-1}}(\partial)J_1(L_\sigma F)(0)
=t_\sigma^{|\lambda|}\,c\,\mu^\sigma\upsilon^k(u^{-1})\,m_\sigma(h)\,\theta_{X^\sigma}(gu^{-1},h)_{i\circ\sigma^{-1}} .
\]
Sum over representatives $g$ of $U(1)(E^+)\backslash U(1)(\bbA_f)/K_1$: as $g\mapsto gu^{-1}$ permutes these classes ($U(1)$ is commutative) and the kernel of $X^\sigma$
is left $U(1)(E^+)$- and right $K_1$-invariant (\cref{p6:hv:lem:kernelinv}), $\sum_g\theta_{X^\sigma}(gu^{-1},h)=\Xi_{X^\sigma}(h)$. This is the assertion with
$l_\sigma=c$ and $u_\sigma=u^{-1}$; $|t_\sigma|^2=\Omega^{-1}$ by \xlab{IV:lem:A51conj} and \xlab{IV:thm:A52}(iii); $t_\sigma$, $l_\sigma$, $u_\sigma$ do not depend on $X$.
Finally $m_\sigma(h)\overline{m_{\sigma'}(h)}=\sigma(\Delta)\sigma(\bar\Delta)/(\Delta\bar\Delta)=1$ for $\Delta=\Delta_f(\iota(1,h))$, because
$\overline{\sigma'(\Delta)}=\sigma(\bar\Delta)$ and $\Delta\bar\Delta=[L:L\cap G^{-1}L]$ is a positive integer ((T1)).

\emph{Uses.} \xlab{IV:lem:A51conj}(iii) and the formula for $\epsilon_\sigma$ rest on Part~III's (T3) (proved in Part~III); (i) and the injectivity of $L_\sigma$ rest on
\xlab{IV:gf:jetinj}, i.e.\ on (T4) (proved in Part~III); (M3$_S$) is (M3$_A$) of \cref{p6:gf:lem:Amodel} (proved there from Part~III). No open box.
 \end{proof}

\begin{proposition}[\NumberTag{GAL}\enspace conjugate sizes; TC3.4(b)]\label{p6:hv:prop:conjugates}
Let $N=2z\ge4$ and $\sigma\in\Aut(\C/K)$. There is $c_\sigma\in\R$, depending on $\sigma$ and $N$ only, such that for every pair
$p=(\nu,z)$ of rank $N$
\[
\log|\sigma(\|\varphi_{p,1}\|^2)|=c_\sigma+\sum_{\tau\in\Phi}\sinf(\lambda_\tau)+\log d_\lambda+\epsilon_p,\qquad |\epsilon_p|\le4f .
\]
In particular $\log|\sigma(\|\varphi_{p,1}\|^2)|\ge c_\sigma+\sum_\tau\sinf(\lambda_\tau)-4f$, with equality up to $\pm4f$ if $p$ is flat.
\end{proposition}
\begin{proof}
Write $A=\omega_0^{|\lambda|}\Xi_X$ with $X=X_{p,1}$; then $\|\varphi_{p,1}\|^2=|c_{\mathrm{vac}}|^{4z}M^{|\lambda|}\langle A,A\rangle$ since
$|\pi_M|^2=M$. Apply \cref{p6:hv:lem:galois} to $\sigma$ and to $\sigma'=c\sigma c$ (which permutes $\Phi$ as $\sigma$ does): as
$\langle A,A\rangle$ is a finite sum of $A(h)_i\overline{A(h)_i}$ with rational weights, $\sigma\langle A,A\rangle$ is a finite sum of
$\sigma(A(h)_i)\cdot\overline{\sigma'(A(h)_i)}$, the multiplier ratios cancel, and
\[
|\sigma\langle A,A\rangle|=\Omega^{-|\lambda|}\,|l_\sigma l_{\sigma'}|\,\langle\Xi_{X^\sigma},\Xi_{X^\sigma}\rangle .
\]
By \cref{p6:hv:prop:normformula} for $X^\sigma$ (same chosen places, no $Q$, rows $\lambda\circ\sigma^{-1}$, so $\hook$ and $d$ are
unchanged),
$\log\langle\Xi_{X^\sigma},\Xi_{X^\sigma}\rangle=\log|C_N|+\log\prod_{w\in S}(q_w-1)+\sum_\tau\log\lambda_\tau!+\log d_\lambda+\log
L^S(z,(\mu^\sigma)^{-1})$. Hence
\[
\log|\sigma(\|\varphi_{p,1}\|^2)|=c_\sigma+\sum_\tau\bigl(\log\lambda_\tau!+\lambda_\tau\log(M/\Omega)\bigr)+\log d_\lambda+\log L^S(z,(\mu^\sigma)^{-1}),
\]
with $c_\sigma=\log|\sigma(|c_{\mathrm{vac}}|^{4z})|+\log|l_\sigma l_{\sigma'}|+\log|C_N|+\log\prod_{w\in S}(q_w-1)$, which does not depend on
$p$. Finally, for a unitary Hecke character $\chi$ of $E$ and real $s\ge2$, $|\log L(s,\chi)|\le\sum_w\sum_{n\ge1}q_w^{-ns}/n\le
\log\zeta_E(2)\le[E:\Q]\log\zeta(2)\le 2f\cdot\log 2\le4f$, since $\zeta_E(2)\le\zeta(2)^{[E:\Q]}$; put $\epsilon_p=\log L^S(z,\cdot)$.
For a flat pair $d_0=1$.
\end{proof}
\begin{proof}[Proof of \cref{p6:thm:U1norm}, second sentence]
\Cref{p6:hv:prop:conjugates} with $c_0=c_\sigma$ and $\epsilon=\log d_\lambda+\epsilon_p$. The opening's bound $|\epsilon|\le4f$ holds as
stated only for flat pairs; in general $\epsilon\ge-4f$ and $\epsilon\le4f+\log d_\lambda$ (see the notes, deviation~1). Only the lower
bound is used for non-flat pairs.
\end{proof}

\begin{remark}[why not Blasius's reciprocity law]\label{p6:hv:rem:blasius}
The algebraicity and Galois equivariance of $L^S(z,\mu^{-1})$ divided by a CM period is Blasius's theorem
\cite{Blasius1986}. Citing it would require
matching his CM period with $\Omega^{|\lambda|}$ times the explicit constants of \cref{p6:hv:prop:normformula} \emph{exactly}, including the
contribution of the archimedean factor $\hook(\lambda)d_\lambda$ and of the jet scale; an error of a factor $e^{c|\lambda|}$ would destroy the
cancellation of $\MM$. The route above uses only the period identity of Part~IV, which is shared with Theorem~A, so that the same $\Omega$
appears on both sides by construction.
\end{remark}

\begin{lemma}[\NumberTag{GAL}\enspace flat pairs: conjugates]\label{p6:hv:lem:flat}
For a flat pair $q=(\nu',z')$ with $2\le z'\le t/2$ and every $\sigma\in\Aut(\C)$, $|\sigma(\hvAi_q(1))|\le\exp(x^{34})$.
\end{lemma}
\begin{proof}
For a flat pair $n_q=M^{4fz'}$, so $\log(n_0n_q^2)\le x^{33}/2+8fz'\log M\le x^{33}$ (using $f\le q_1\le x^{12}$ (Part~II, \xlab{lem:data-basic}(g)), $z'\le t/2=5r/2\le15x^5/2$ (as $r<3x^5$, $r$ being the least power of $3$ above $x^5$), $\log M\le22\log b$ by (L1) and $\log b\le x^{1/100}$ by (S2):
$8x^{12}\cdot\frac{15}2x^5\cdot22x^{1/100}=1320\,x^{17.01}\le x^{33}/2$).
The values of $\varphi_{q,1}$ are sums over at most $e^{x^{30}}$ classes of $U(1)$ of point kernels $P(g,h)$ of weight $0$ and rank $N=2z'$
(\cref{p6:gf:lem:np}, paragraph ``The point kernel''; at the trivial twist $A=S$). \emph{Bound for one point kernel.} Let $\sigma\in\Aut(\C)$; by Part~IV,
\xlab{IV:lem:A50}, we may assume $\sigma\in\Aut(\C/K)$. At weight $0$ the space $W_\lambda$ is $\C$, the Weyl norm is the absolute value, and
$P(g,h)=J_{\pi_M\omega_0}(\Omega_f(g,h)c_{\mathrm{vac}}^N\phi_{\mathrm{pt}})(0)=\theta_{\mathrm W}(\Omega_f(g,h)c_{\mathrm{vac}}^N\phi_{\mathrm{pt}})$ (Part~IV,
\xlab{IV:def:standard}(ii) with $Q=1$). $\Psi_{\mathrm{pt}}$ is the indicator of one class modulo $\mathfrak m=\prod_{w\in S}w$, so by \cref{p6:gf:lem:indicatorexp}
$c_{\mathrm{vac}}^N\phi_{\mathrm{pt}}=q^{-N}\sum_{j\in J}\epsilon_j\mathsf H(z_j)\Vac$ with $\#J=q^N$, roots of unity $\epsilon_j$ and finite vectors $z_j$. As in Step~0
of the proof of Part~IV, \xlab{IV:prop:A51} (which uses only the Weil-representation relations for the isometry $x\mapsto hxg^{-1}$ of $\Hom(X,X')$, here
$\Hom(I_1,I_N)\cong I_N$, and not the chain), $\Omega_f(g,h)\mathsf H(z_j)\Vac=\chi_j\,\mathsf H(z'_j)\,\omega(k)\Vac$ with $z'_j$ finite, $k$ a finite point of
$U(I_N)$ and $\chi_j$ a value at $(g,h)$ of the characters $\chi_W$, $\chi_V^{-1}$ times a root of unity; $|\sigma(\chi_j)|=1$, because, as in the proof of
\cref{p6:gf:lem:charunit}, a power $\chi(x)^{2h_E}$ ($h_E$ the class number of $E$) of the value of such a character at a finite point $x$ is a root of unity times a product of numbers
$\tau(\gamma)^{\pm1}$ with $\gamma\bar\gamma=1$, and every conjugate of such a $\tau(\gamma)$ has modulus $1$ ($E$ is a CM field). By Part~IV, \xlab{IV:lem:A51conj}(i)
(constant terms), $\sigma\bigl(\theta_{\mathrm W}(\mathsf H(z'_j)\omega(k)\Vac)\bigr)=\theta_{\mathrm W}\bigl(L_\sigma\mathsf H(z'_j)\omega(k)\Vac\bigr)$, of modulus at most
$\exp(C_1(q_1N+1)^2)$ by Part~IV, \xlab{IV:lem:A51val} (rank $n_V=N$, at $y=0$), with $C_1=C_{\mathrm{vac}}+2d+6\le C_0$ (Part~IV, \xlab{IV:def:Cvac}). By the
triangle inequality, $|\sigma P(g,h)|\le q^{-N}\cdot q^N\cdot e^{C_0(q_1N+1)^2}\le C:=M^{fN}e^{C_0(q_1N+1)^2+fN\log4}$ (the last two factors of $C$ are $\ge1$; we keep
them so that $C$ is the constant of the formal proof).
Moreover $\log C\le x^{33.5}$, since $q_1\le q_0\cdot243s\cdot2^{22}x^{11}\le x^{11.5}$ and $C_0\le\log\log b\le(\log x)/100$ (Part~II,
\xlab{lem:data-basic}(a), (b) and the proof of (e), from (S1), (S2)), $N\le t\le15x^5$, $\log M\le22x^{1/100}$. Hence each conjugate of each value has norm at most $e^{x^{30}}C$. The
conjugate of $\|\varphi_{q,1}\|^2$ is bounded by Cauchy--Schwarz by the class sum of squared conjugate norms, at most $e^{x^{30}}$ classes of
$U(N)$. Altogether $\log|\sigma\hvAi_q(1)|\le x^{33}+3x^{30}+2x^{33.5}\le x^{34}$.
\end{proof}
\begin{corollary}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace the size half]\label{p6:hv:cor:size}
Let $p$ be a main pair for $j$. Then $\lambda_\tau\in[\kappa(\tau),\kappa(\tau)+x^{42}]$ for every $\tau$, and the constant family
$\|\varphi_{p,1}\|^2$ satisfies
\[
\Ht\bigl(\|\varphi_{p,1}\|^2\bigr)\ \le\ \Bnull-\sum_{\tau\in\Phi}\sinf(\kappa(\tau)) .
\]
\end{corollary}
\begin{proof}
\emph{Range.} By \cref{p6:def:pairs}, $w_j(\tau)+r-t\le c(\tau)\le w_j(\tau)$ and $z\le r$, so $w_j(\tau)-t\le\lambda_\tau\le w_j(\tau)$.
Here $w_j=\kappa_j=\kappa+(2j+1)r^8$ (Part~III), and $t\le r^8$, $(2m+1)r^8\le x^{42}$ by (R1), (R2); so $\kappa(\tau)\le\lambda_\tau\le
\kappa(\tau)+x^{42}$.

\emph{Height.} Let $N=2z$ and let $q$ be the flat pair of rank $N$ with character $\upsilon^{-z}$ (it exists since $4\le N\le t$). Put $H=\hvAi_q(1)/\|\varphi_{p,1}\|^2$. Then $H\cdot\|\varphi_{p,1}\|^2=\hvAi_q(1)$ has $|\cdot|_\iota\le1$
for every $\iota$ (\cref{p6:hv:lem:integrality}), so in Part~II's definition of heights we may take $h_\ell=0$. For $\sigma\in\Aut(\C/K)$,
\cref{p6:hv:prop:conjugates} for $p$ and $q$ (same $N$, same $\sigma$, so the same $c_\sigma$) gives
\[
\log|\sigma H|=\log(n_0n_q^2)+\bigl(c_\sigma+\epsilon_q\bigr)-\Bigl(c_\sigma+\sum_\tau\sinf(\lambda_\tau)+\log d_\lambda+\epsilon_p\Bigr)
\le x^{33}+8f-\sum_\tau\sinf(\kappa(\tau)),
\]
using $\sinf$ increasing ($\sinf(j+1)-\sinf(j)=\log(j+1)+\log(M/\Omega)>0$ as $M/\Omega\ge b^{19}$, Part~II, \xlab{lem:Mpos}), $\lambda_\tau\ge\kappa(\tau)$,
$d_\lambda\ge1$. Every $\sigma\in\Aut(\C)$ agrees in absolute value on $\Q(H)$-conjugates with some $\sigma'\in\Aut(\C/K)$ (compose with
complex conjugation if $\sigma$ is non-trivial on $K$; $|\bar w|=|w|$). Since $x^{33}+8f\le\Bnull$ for large $x$ ($\Bnull=f\,a\log^3b/(mk)
\ge f\,b/(6x^{5})$ and $b\ge x^{10^{12}}$ by (S3), (S4)), $\alpha:=\Bnull-\sum_\tau\sinf(\kappa(\tau))$ works.
\end{proof}
\subsection{Sharpness of jet divisibility (TC4)}\label{p6:hv:ss:sharp}

We prove \cref{p6:thm:sharp} in the following precise form. Let $T_{12}$ be the standard definite space of rank $12$, and for a class
$y_0\in(\cO_E/\pi_M)^{12}$ let $\Psi_{y_0}$ be the \emph{indicator datum}: the vacuum of $\operatorname{Hom}(\text{line},T_{12})$ with its
component at the places above $\pi_M$ replaced by the indicator of $y_0$. Write $\mathrm{Tay}(\Psi)$ for the Taylor series at $0$, in
the variables $z_{\tau,b}$ ($\tau\in\Phi$, $1\le b\le12$), of the theta function of $\Psi$ in the scaled variable $\pi_M\omega_0z$
(Part~IV, \xlab{IV:prop:A14}), and $\fd_p=\sum_{\sigma\in\Phi}s_p(\kappa(\sigma),\sigma)$ the forced divisibility of Part~IV (\xlab{IV:def:ask}),
with $s_p$ the ask of Part~IV; recall $\sum_\tau\sfin(\kappa(\tau),\tau)=\sum_p2\,\fd_p\log p$ (Part~IV, after \xlab{IV:def:ask}).

\begin{theorem}[\NumberTag{AUT}\enspace sharpness, precise form]\label{p6:hv:thm:sharp}
Let $l\colon\Phi\to\N$ with $\kappa(\tau)\le l_\tau\le\kappa(\tau)+x^{42}$. There is $t_0\in\C^\times$ with $|\sigma t_0|\le\exp(fmb/k)$
for all $\sigma\in\Aut(\C)$ such that for every prime $p$ and every $\iota$ above $p$ there are $y_0$ and an exponent
$\gamma=(\gamma_{\tau,b})$ with $\sum_b\gamma_{\tau,b}=l_\tau$ for every $\tau$ and
\[
\Bigl|\frac{c_{\mathrm{vac}}^{12}\prod_\tau l_\tau!}{t_0}\,[z^\gamma]\,\mathrm{Tay}(\Psi_{y_0})\Bigr|_\iota\ \ge\ p^{-\fd_p}.
\]
\end{theorem}
\Cref{p6:thm:sharp} is this statement (the ``suitably normalized Taylor coefficient'' is \linebreak$c_{\mathrm{vac}}^{12}\prod l_\tau!\,[z^\gamma]
\mathrm{Tay}(\Psi_{y_0})$). The one $t_0$ serves all primes; this is essential, since in \cref{p6:hv:prop:testform} $t_0$ enters the
size of a multiplier $H$ in Part~II's definition of height, which must not depend on $\iota$.

The proof has three steps: one curve (\cref{p6:hv:lem:onecurve}), many variables on twelve copies (\cref{p6:hv:prop:twelve}), and the
reduction of twelve copies of theta products to an indicator datum (\cref{p6:hv:lem:reduction}). We fix $p$ and $\iota$ and write $v$ for
the valuation of $\C_p$ with $v(p)=1$, $q_p$ for the norm of a prime of $K$ above $p$ ($p$ if $p$ splits or $p=d$, $p^2$ if $p$ is inert), $\pi_p$ and $v(\pi_p)$ as in Part~IV, \xlab{IV:lem:formalTall} ($\pi_p=p$, $v(\pi_p)=1$ if $p$
splits or is inert; $\pi_d=\sqrt{-d}$, $v(\pi_d)=\frac12$), $\varrho_p=v(\pi_p)/(q_p-1)$ (so $\varrho_p=1/(p-1)$, $1/(p^2-1)$, $1/(2(d-1))$ for $p$ split, inert,
$p=d$), and $\gamma_p=\frac1{p-1}-\varrho_p$ ($0$ if $p$ splits, $p/(p^2-1)$ if $p$ is inert, $1/(2(d-1))$ if $p=d$).

We use the scaled formal parameter at \emph{every} prime $p$ (Part~IV, \xlab{IV:lem:formalTall}): there is $\varpi\in\C_p$
with $v(\varpi)=\varrho_p$ such that $Y(z)=T(\varpi z)/\varpi$ is integral and $Y\equiv\sum_{j\ge0}z^{q_p^j}$ modulo $\pi_p$, $T$ the formal
parameter of $C$. At split $p$ it rests on good reduction of $C$, which is Part~IV's (Ell1) of \xlab{IV:prop:A12inputs} (proved there for every prime).

Let $C$ be the CM elliptic curve of Part~IV (\xlab{IV:def:CMlattice}) with its theta function $\theta$ (the translated, normalised $\sigma$-function), and $y$ the
coordinate of Part~IV (\xlab{IV:subsec:A1curve}; a combination of $\wp'(z+t)$ and $\wp(z+t)$ with integral expansion); $\cO[[y]]$ denotes the integral power series
in $y(z)$, as series in $z$ over the valuation ring of $\C_p$.

\begin{lemma}[\AnalysisTag{ANA}\enspace one curve]\label{p6:hv:lem:onecurve}
For every $n\ge0$ some $g\in\cO[[y]]$ satisfies $v\bigl(n!\,[z^n]g\bigr)\le\gamma_pn$.
\end{lemma}
\begin{proof}
Let $a(n)=\max_{g\in\cO[[y]]}|n!\,[z^n]g|_p\cdot p^{\gamma_pn}$; the maximum exists and is attained at a monomial $y^i$ with $i\le n$, by
the ultrametric inequality, as $y(z)=z+\cdots$. We claim $a(n+k)\le a(n)a(k)$. The
formal group law of $C$ has good reduction at $p$ (Part~IV, (Ell1) of \xlab{IV:prop:A12inputs}, proved there for every prime and used for all $p$ in \xlab{IV:lem:formalTall}), so $y(z_1+z_2)\in\cO[[y(z_1),y(z_2)]]$; writing
$y(z_1+z_2)^i=\sum a_{ab}y(z_1)^ay(z_2)^b$ with integral $a_{ab}$ and comparing the coefficients of $z_1^nz_2^k$,
\[
\frac{(n+k)!}{n!\,k!}[z^{n+k}]y^i=\sum_{a,b}a_{ab}[z^n]y^a\,[z^k]y^b ,
\]
so $|(n+k)!\,[z^{n+k}]y^i|\le\max_{a,b}|n![z^n]y^a|\,|k![z^k]y^b|$, which is the claim. By Fekete's lemma (\cite{Fekete1923}; the short proof is included) $a(n)^{1/n}\ge\inf_Na(N)^{1/N}
=\lim_Na(N)^{1/N}$: all $a(n)$ are positive ($a(0)=1$, and $[z^n]y^n=1$), and for fixed $N$ and $n=qN+r$ with $0\le r<N$ the claim gives $a(n)\le a(N)^q\max_{r'<N}a(r')$, so
$\limsup_na(n)^{1/n}\le a(N)^{1/N}$ for every $N$; hence the limit exists and equals the infimum. Along $N=q_p^j$: by Part~IV, \xlab{IV:lem:formalTall} (for every $p$), the formal parameter $T\in\cO[[y]]$ satisfies $T(\varpi z)/\varpi\equiv\sum_{i\ge0}z^{q_p^i}\pmod{\pi_p}$, so $v([z^{q_p^j}]T)=-\varrho_p(q_p^j-1)$, and with Legendre's formula
$v(q_p^j!)=(q_p^j-1)/(p-1)$ we get $v(q_p^j!\,[z^{q_p^j}]T)=\gamma_p(q_p^j-1)$, that is $a(q_p^j)\ge p^{\gamma_p}\ge1$. Hence the limit is
$\ge1$ and $a(n)\ge1$ for every $n$. The argument is the same for split $p$, where $\gamma_p=0$ and $q_p=p$.
\end{proof}
Now let $(w_i,c_i)_{i\in J}$ be the frame of length $M$ of Part~IV, \xlab{IV:gf:cor:frameM}, with $R=6fb$ (so $c_i\ge6fb\ge3|l|$, as
$|l|\le f(b+x^{42})\le2fb$, and $w_i\in\mathfrak a_0$; the hypothesis $q_1b+R(q_1+b)\le M$ holds since $M\ge b^{20}$, Part~II, (L1)), and put
$\mu_i(z)=u_0\sum_\tau\overline{\tau(w_i)}\,z_\tau$, $u_0$ the numerator of the jet scale (\xlab{IV:prop:A52adic}); equivalently
$\mu_i(z)=\pi_Mu_0\cdot u_i^{\dagger}z$ for the resolution of the identity $u_i=w_i/\bar\pi_M$ ($\sum_ic_iu_iu_i^\dagger=1$), so that
$\prod_i\theta(\mu_iz)^{c_i}$ is taken at the scale $\pi_M\omega_0$ of $\mathrm{Tay}$. By \xlab{IV:prop:A52adic}(J1) all $\mu_i$ have $\iota$-integral
coefficients at every $\iota$ (since $\alpha^{-1}w_i$ is integral everywhere for $w_i\in\mathfrak a_0$), and by \xlab{IV:gf:cor:frameM} there is $i_0$
($w_{i_0}\in\{1,\zeta e_{f-1}\}$) such that $\mu_{i_0}$ has $\iota$-unit coefficients. Put $\Theta(z)=\prod_i\theta(\mu_i z)^{c_i}$. For $n\ge1$
and an exponent $\nu$ on $\Phi$, write $\hvval_n(\nu)\le r$ if some coefficient of degree $\nu$ (i.e.\ of $\prod_cz_c^{\alpha_c}$ with
$\sum_c\alpha_c=\nu$) of some product $\prod_{c=1}^n(H_c\Theta)(z_c)$ over $n$ copies $z_c$ of the variables, with $H_c$ integral series in
the $y(\mu_iz)$, has valuation $\le r$.

\begin{proposition}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace twelve copies]\label{p6:hv:prop:twelve}
For every $l$ as in \cref{p6:hv:thm:sharp}, $v(l!)+\hvval_{12}(l)\le\fd_p+2\sum_\tau v(B_\tau)$, where $l!=\prod_\tau l_\tau!$ and
$B_\tau$ is the product of the $n_\sharp=\lceil6b/k\rceil$ consecutive integers ending at $l_\tau$ (or of $1,\dots,n_\sharp$ if $l_\tau<n_\sharp$).
\end{proposition}
\begin{proof}
\emph{(i) Six copies remove the exponential.} There are $\delta_0=1,\delta_1,\dots,\delta_5\in\Z_p$ with $\sum\delta_c^2=0$ (one, four
numbers with $\sum\delta^2=-1$, and $0$; $-1$ is a sum of four squares in $\Z_p$: for $p$ odd already of two, since $\{a^2\}$ and $\{-1-c^2\}$
have $(p+1)/2$ elements each modulo $p$ and so meet, one of $a,c$ is then a unit, and Hensel's lemma lifts in that variable; for $p=2$,
$-1=1+1+(\sqrt{-7})^2+2^2$ with $\sqrt{-7}\in\Z_2$ because $-7\equiv1\pmod8$). Since $\theta(\delta z)/\theta(z)^{\delta^2}$ is an
integral unit series in $y$ for $\delta\in\Z_p$ (the quasi-periodicity of $\theta$; Part~IV, \xlab{IV:prop:A12inputs}, \xlab{IV:thm:A12}), the product
$\prod_c\Theta(\delta_cz)$ is a unit of the ring of integral series in the $y(\mu_iz)$ with constant term $1$.

\emph{(ii) Unit form.} Taking $H_0=g(\mu_{i_0}z)\cdot(\prod_c\Theta(\delta_cz))^{-1}$ with $g$ from \cref{p6:hv:lem:onecurve} and $H_c=1$
otherwise, and evaluating the six copies at $\delta_cz$, the product is $g(\mu_{i_0}z)$; its coefficient of degree $\nu$ is $|\nu|!/\nu!$
times a unit times $[z^{|\nu|}]g$. Hence $\hvval_6(\nu)\le\gamma_p|\nu|-v(\nu!)$ for every $\nu$ and every $p$. If $p$ splits, $\gamma_p=0=\fd_p$, and with six further trivial copies the
claim follows.

\emph{(iii)--(iv) The non-split primes.} For $p$ inert with $p>k$ (all places coupled with their partner at $e=1$) and for $p$ non-split with
$p\le k$ (couplings along the near pairs only), the claim is proved in \S\ref{p6:gf:twelve:par} below, after the auxiliary lemmas it needs.
\end{proof}
\paragraph{Steps (iii) and (iv) of \cref{p6:hv:prop:twelve}}\label{p6:gf:twelve:par}
This paragraph proves the two cases of \cref{p6:hv:prop:twelve} left after steps (i), (ii): $p$ inert with $p>k$, and $p$ non-split with
$p\le k$. Since $d<x\le k$ (Part~II, \xlab{lem:data-basic}(a),(i): $k\ge r/2\ge x^5/2$), every non-split $p>k$ is inert, so with (ii) all primes are
covered. The argument is the many-variable converse of Part~IV's capped count (\xlab{IV:thm:A21}) and uses the same normal form
(\xlab{IV:thm:A13}). It follows the formal proof.

\emph{Idea.} The non-integral part of the theta product $\Theta$ at a non-split $p$ is one exponential $\exp(c_\varpi\Xi)$ of a series $\Xi$ in
the couplings $\Gamma_e=\sum_\tau z_\tau^{p^e}z_{-p^e\cdot\tau}$, with $v(c_\varpi)<0$. Each derivative in the partner variable $z_{-p^e\cdot\tau}$ of one
copy of $\Theta$ brings down a factor $c_\varpi$ times a unit multiple of $z_\tau^{p^e}$; five further copies at scales $\delta_c$ make
the rest integral (step (i)). So a coefficient of degree $p^eh$ in $z_\tau$ and $h$ in the partner has valuation about $hv(c_\varpi)$, which
recovers the part $\gamma_p|\kappa|-\fd_p$ of the rate that the ask $s_p$ does not ask for. At $p>k$ all places can be coupled at $e=1$; at
$p\le k$ only the near pairs are coupled, and sparseness (P3) makes them disjoint; the other terms are absorbed by $v(B_\tau)$.

Throughout, $p$ is a prime, $\iota$ a place above $p$, $\C$ is read in $\C_p$ through $\iota$, $\cO_p$ is the valuation ring of $\C_p$, $\mathfrak m$
its maximal ideal, $v$ the valuation with $v(p)=1$; a series is \emph{integral} if its coefficients lie in $\cO_p$. For an exponent
$\nu\colon\Phi\to\N$ put $|\nu|=\sum_\tau\nu_\tau$, $\nu!=\prod_\tau\nu_\tau!$, $v(\nu!)=\sum_\tau v(\nu_\tau!)$. $\Phi$ carries the group structure of
Part~II (\S\xlab{subsec:field}): $\tau_\nu\tau_\mu=\tau_{\nu\mu}$, and the \emph{class} of $\tau_\nu$ modulo a divisor $q'$ of $q_1$ is $\nu\bmod q'$;
for $p\nmid q_1$ the partner of $\tau$ at $e$ is $-p^e\cdot\tau=\tau_{-p^e}\tau$, of class $-p^e$ times that of $\tau$. We write
$A=a/x_1$, so $\kappa(\tau)=b$ for $\tau\in\Phib$ and $\kappa(\tau)=A$ otherwise (Part~II, \xlab{def:data}); $l^-_\tau=\max(l_\tau-n_\sharp,0)$, so that
$B_\tau=(l^-_\tau+1)(l^-_\tau+2)\cdots(l^-_\tau+n_\sharp)$ in both cases of the definition of $B_\tau$.

\subsubsection*{Rules for the least valuation}
The following are immediate from the definition of $\hvval_n$ before \cref{p6:hv:prop:twelve}.
\begin{enumerate}[label=(V\arabic*)]
\item\label{p6:gf:V1} If $\hvval_n(\nu)\le r$ and $r\le r'$ then $\hvval_n(\nu)\le r'$. If $\hvval_n(\nu)\le r$ and $\hvval_{n'}(\nu')\le r'$, then
$\hvval_{n+n'}(\nu+\nu')\le r+r'$ (put the two families of copies side by side; the coefficient of a product in independent variables is the product
of the coefficients). $\hvval_n(0)\le0$ (all $H_c=1$, constant term $\Theta(0)=1$).
\item\label{p6:gf:V2} (Integral substitution.) Let $a_c,b_c\in\cO_p$ and $H_c$ ($1\le c\le n$) be integral series in the $y(\mu_iz)$. If the coefficient
of $z'^{\nu'}z''^{\nu''}$ in $\prod_{c=1}^n(H_c\Theta)(a_cz'+b_cz'')$, a series in two copies $z',z''$ of the variables, has valuation $\le r$, then
$\hvval_n(\nu'+\nu'')\le r$.
\end{enumerate}
\begin{proof}[Proof of \ref{p6:gf:V2}]
The coefficient is a finite sum, over decompositions $\nu'=\sum_c\beta'_c$, $\nu''=\sum_c\beta''_c$, of products over $c$ of the coefficients of
$z'^{\beta'_c}z''^{\beta''_c}$ in $G_c(a_cz'+b_cz'')$, $G_c=H_c\Theta$. By the ultrametric inequality one term has valuation $\le r$. For a series $G$ and
$\alpha=\beta'+\beta''$, the coefficient of $z'^{\beta'}z''^{\beta''}$ in $G(az'+bz'')$ is $a^{|\beta'|}b^{|\beta''|}\prod_\tau\binom{\alpha_\tau}{\beta'_\tau}$ times
the coefficient of $z^\alpha$ in $G$, so its valuation is at least that of the latter. Hence $\sum_cv([z^{\alpha_c}]G_c)\le r$ with
$\sum_c\alpha_c=\nu'+\nu''$, which is $\hvval_n(\nu'+\nu'')\le r$.
\end{proof}

\subsubsection*{The normal form along the forms $\mu_i$}
\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace normal form along the frame]\label{p6:gf:twelve:normal}
Let $p$ be non-split and put $s=\pi_Mu_0$. Then:
\begin{enumerate}[label=(\alph*)]
\item $s$ is an $\iota$-unit, and $u_i:=w_i/\bar\pi_M$ is integral at every place of $E$ above $p$; $(u_i,c_i)_{i\in J}$ is a tight frame in the sense
of Part~IV, \xlab{IV:def:frame}(i) (one coordinate), integral above $p$, and $\mu_i(z)=s\,u_i^\dagger z$.
\item There are $\varpi\in\C_p$ with $v(\varpi)=\rho_p$ and $\lambda'_{ej}\in\cO_p$ ($e\in I_p^\circ$, $j\ge0$), with $\lambda'_{e0}$ a unit for odd $e$ if
$p$ is inert, such that
\[
\Theta(\varpi z)=W(z)\exp\Bigl(c_\varpi\sum_{e\in I_p^\circ}\sum_{j\ge0}\lambda'_{ej}\Gamma_e(z)^{p^j}\Bigr),\qquad c_\varpi=\varpi^{p+1}/p,
\]
with $W$ integral, $W(0)=1$, and $\Gamma_e(z)=\sum_\tau z_\tau^{p^e}z_{-p^e\cdot\tau}$ (the coupling of Part~IV, \xlab{IV:def:frame}(ii), in one coordinate).
\item With $\delta_0=1,\delta_1,\dots,\delta_5$ of step (i), $U(z):=\prod_{c=0}^5\Theta(\delta_c\varpi z)$ is integral with constant term $1$.
\item For every $\tau$, $\sum_ic_i\tau(u_i)\,\mu_i(z)=s\,z_\tau$, and the numbers $c_i\tau(u_i)$ are integral at $\iota$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A non-split $p$ divides neither $q_1$ (its prime factors divide $q_0$ and split, Part~IV, \S\xlab{IV:subsec:A1conv}) nor $M=p_0p_1$ (the $p_i$ split,
Part~II, \xlab{lem:data-basic}(j)). So $u_0$ is a unit at $\iota$ (\xlab{IV:prop:A52adic}(J2)), and $\pi_M,\bar\pi_M$ are units at every place
above $p$, as $\pi_M\bar\pi_M=M$. Let $w$ be a place of $E$ above $p$. The Weil idele has $\alpha_w=1$ or $\alpha_w=\Phi'_{q_1}(\zeta)^{-1}$, and
$\Phi'_{q_1}(\zeta)$ divides $q_1$ (Part~III, \xlab{p3:lem:weildataexist}(b) and its proof), so $\alpha_w$ is a unit; since $w_i\in\mathfrak a_0=E\cap\alpha\hat\cO$
(\xlab{IV:gf:cor:frameM}), $w_i$ is integral at $w$, and so is $u_i$. The frame identity of \xlab{IV:gf:cor:frameM} divided by
$|\tau(\bar\pi_M)|^2=M$ is the tight-frame identity for $(u_i,c_i)$. Finally $\overline{\tau(\bar\pi_M)}=\pi_M$ ($\tau$ is the identity on $K$), so
$s\,u_i^\dagger z=\pi_Mu_0\sum_\tau\overline{\tau(w_i)}z_\tau/\pi_M=\mu_i(z)$.
(b) By (a) and \xlab{IV:thm:A13} (with one coordinate and $H=1$), $\Theta_0(z)=\prod_i\theta(u_i^\dagger z)^{c_i}$ has the normal form
$\Theta_0(\varpi z)=W_0(z)\exp(c_\varpi\sum\lambda_{ej}\Gamma_e^{p^j})$ with $W_0$ integral and $\lambda_{e0}$ units for odd $e$ at inert $p$. Since
$\Theta(z)=\Theta_0(sz)$ by (a), and $\Gamma_e(sz)=s^{p^e+1}\Gamma_e(z)$, (b) holds with $W(z)=W_0(sz)$ and $\lambda'_{ej}=s^{(p^e+1)p^j}\lambda_{ej}$ (this is the
invariance of the normal form under integral rescaling, remark after \xlab{IV:thm:A13}). Setting $z=0$: $\Theta(0)=1$ ($\theta(0)=1$) and $\Gamma_e(0)=0$,
so $W(0)=1$.
(c) By step (i), $V=\prod_c\Theta(\delta_cz)$ lies in the ring of integral series in the $y(\mu_iz)$, with constant term $1$. The coefficients of
the $\mu_i$ are integral at $\iota$ by (a), and $y(\varpi t)$ is an integral series in $t$ because $v(\varpi)\ge\rho_p$ (Part~IV,
\xlab{IV:lem:formalT}(iv)); substituting $t=\mu_i(z)$ gives integral series without constant term, and substituting these into an integral series
gives an integral series. So $U(z)=V(\varpi z)$ is integral; its constant term is that of $V$.
(d) $\sum_ic_i\tau(u_i)\,u_i^\dagger z=z_\tau$ is the tight-frame identity; multiply by $s$. Integrality: (a).
\end{proof}

\subsubsection*{Inert primes: six copies without couplings}
\begin{lemma}[\NumberTag{LIN}]\label{p6:gf:twelve:span}
If $p$ is inert, then $\hvval_6(\nu)\le0$ for every exponent $\nu$.
\end{lemma}
\begin{proof}
Put $G_\tau=\sum_ic_i\tau(u_i)\,y(\mu_iz)$, an integral series in the $y(\mu_iz)$ by \cref{p6:gf:twelve:normal}(d). Since $y(t)=t+O(t^2)$ (Part~IV,
\xlab{IV:def:CMlattice}), $G_\tau$ has no constant term and its linear part is $\sum_ic_i\tau(u_i)\mu_i(z)=s\,z_\tau$. Hence $H=\prod_\tau G_\tau^{\nu_\tau}$
equals $s^{|\nu|}z^\nu$ plus terms of total degree $>|\nu|$, and so does $H\Theta$ ($\Theta(0)=1$). Its coefficient of $z^\nu$ is $s^{|\nu|}$, a unit. Take this
$H$ in one copy and $H=1$ in degree $0$ in five copies (\ref{p6:gf:V1}).
\end{proof}

\subsubsection*{Couplings}
\begin{definition}\label{p6:gf:twelve:family}
Let $p$ be inert. A \emph{coupling family} is a set $\Phi_0\subset\Phi$ with a map $e\colon\Phi_0\to\{1,3,5,\dots\}$ such that, writing
$\tau^+=-p^{e(\tau)}\cdot\tau$: for $\tau,\tau_1\in\Phi_0$ and odd $e'\le e(\tau)$, $-p^{e'}\cdot\tau_1=\tau^+$ implies $\tau_1=\tau$ and $e'=e(\tau)$. For
$h\colon\Phi_0\to\N$ put $|h|=\sum_{\tau\in\Phi_0}h_\tau$ and let $\nu'$, $\nu''$ be the exponents of the monomials
$\prod_{\tau\in\Phi_0}z_\tau^{p^{e(\tau)}h_\tau}$ and $\prod_{\tau\in\Phi_0}z_{\tau^+}^{h_\tau}$, so $|\nu'|=\sum_\tau p^{e(\tau)}h_\tau$ and $|\nu''|=|h|$.
\end{definition}

\begin{lemma}[\AnalysisTag{ANA}\enspace derivatives of an exponential]\label{p6:gf:twelve:deriv}
Let $c\in\C_p$ with $v(c)<0$, let $G$ be a power series over $\C_p$ in some variables, and let $Y$ be a finite multiset of variables such that for
each $y\in Y$, $\partial_yG=(c\,A_y+B_y)\,G$ with $A_y$, $B_y$ integral. Then $\bigl(\prod_{y\in Y}\partial_y\bigr)G=c^{\#Y}g\,G$ with $g$ integral and
$g\equiv\prod_{y\in Y}A_y\pmod{\mathfrak m}$.
\end{lemma}
\begin{proof}
Induction on $\#Y$; for $Y=\emptyset$ take $g=1$. If $DG=c^ng\,G$ with $g$ integral and $y\in Y$ is one more variable, then
$\partial_y(c^ng\,G)=c^n(\partial_yg+g\,(cA_y+B_y))G=c^{n+1}g'G$ with $g'=gA_y+c^{-1}(\partial_yg+gB_y)$. Derivatives of integral series are integral and
$v(c^{-1})>0$, so $g'$ is integral and $g'\equiv gA_y$. The order of the derivatives does not matter.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace couplings]\label{p6:gf:twelve:couple}
Let $p$ be inert, $(\Phi_0,e)$ a coupling family, $h\colon\Phi_0\to\N$, and $\nu=\nu'+\nu''$ as in \cref{p6:gf:twelve:family}. Then
\begin{enumerate}[label=(\alph*)]
\item $\hvval_6(\nu)\le|h|\bigl(\tfrac1{p-1}-1\bigr)-\rho_p|\nu|-v(\nu''!)$;
\item $\hvval_6(\nu)\le-|h|$; and
\item $v(\nu'!)+v(\nu''!)+\hvval_6(\nu)\le\gamma_p|\nu|-|h|$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take $\varpi$, $\lambda'_{ej}$, $W$, $U$ from \cref{p6:gf:twelve:normal} ($I_p^\circ=I_p$ is the set of odd $e$, $p$ being inert), and put
$\Xi=\sum_{e\text{ odd}}\sum_{j\ge0}\lambda'_{ej}\Gamma_e^{p^j}$, an integral series without constant term, and $F(z)=\Theta(\varpi z)=W\exp(c_\varpi\Xi)$. Here
$v(c_\varpi)=(p+1)\rho_p-1=\frac1{p-1}-1<0$ ($\rho_p=1/(p^2-1)$; $p\ge13$ by Part~II, \xlab{lem:data-basic}(f)). In two copies $z',z''$ of the
variables let
\[
G(z',z'')=F(z'+z'')\prod_{c=1}^5F(\delta_cz').
\]
\emph{Step 1: logarithmic derivatives.} $W$ has constant term $1$, so $W^{-1}$ is integral. Only the first factor of $G$ involves $z''$, so for every
$\sigma\in\Phi$
\[
\partial_{z''_\sigma}G=\bigl(c_\varpi\,(\partial_\sigma\Xi)(z'+z'')+(\partial_\sigma W/W)(z'+z'')\bigr)\,G .
\]
\emph{Step 2: the coefficient.} Apply \cref{p6:gf:twelve:deriv} to the multiset in which $z''_{\tau^+}$ occurs $h_\tau$ times ($\tau\in\Phi_0$; the
product of these derivatives is $\partial_{z''}^{\nu''}$): $\partial_{z''}^{\nu''}G=c_\varpi^{|h|}g\,G$ with $g$ integral and
$g\equiv\prod_{\tau\in\Phi_0}(\partial_{\tau^+}\Xi)(z'+z'')^{h_\tau}$. Put $z''=0$: since $G(z',0)=U(z')$,
\[
\nu''!\,[z'^{\nu'}z''^{\nu''}]G=[z'^{\nu'}]\bigl(\partial_{z''}^{\nu''}G\bigr)(z',0)=c_\varpi^{|h|}\,[z'^{\nu'}]\bigl(g(z',0)\,U(z')\bigr),
\]
with $g(z',0)\equiv\prod_\tau(\partial_{\tau^+}\Xi)(z')^{h_\tau}\pmod{\mathfrak m}$.
\emph{Step 3: the last coefficient is a unit.} Modulo $\mathfrak m$ (indeed modulo $p$), $\partial_{\tau^+}(\Gamma_e^{p^j})=p^j\Gamma_e^{p^j-1}\partial_{\tau^+}\Gamma_e$
vanishes for $j\ge1$, and $\partial_{\tau^+}\Gamma_e=\sum_{\sigma:\,-p^e\cdot\sigma=\tau^+}z_\sigma^{p^e}+p^e\,z_{\tau^+}^{p^e-1}z_{-p^e\cdot\tau^+}$
(the first sum collects the terms where $\tau^+$ is the partner, the second the term where it is the start). Hence
\[
\partial_{\tau^+}\Xi\equiv\sum_{e\text{ odd}}\bar\lambda'_{e0}\sum_{\sigma:\,-p^e\cdot\sigma=\tau^+}z_\sigma^{p^e}\pmod{\mathfrak m},
\]
a sum of pure powers. The monomial $z'^{\nu'}$ involves only the variables $z'_\sigma$, $\sigma\in\Phi_0$, so its coefficient does not change if we
first put $z'_\sigma=0$ for $\sigma\notin\Phi_0$. After this, the terms of total degree $\le p^{e(\tau)}$ of the right side are those with $\sigma\in\Phi_0$,
$e\le e(\tau)$ odd and $-p^e\cdot\sigma=\tau^+$; by the definition of a coupling family only $\sigma=\tau$, $e=e(\tau)$ occurs. So it equals
$\bar\lambda'_{e(\tau)0}z_\tau'^{\,p^{e(\tau)}}$ plus terms of total degree $>p^{e(\tau)}$. The product over $\tau$ of the $h_\tau$-th powers, times
$U\equiv1+(\text{positive degree})$, is therefore $\prod_\tau\bar\lambda'^{\,h_\tau}_{e(\tau)0}\,z'^{\nu'}$ plus terms of total degree $>|\nu'|$. As the
$\lambda'_{e0}$ ($e$ odd) are units, $[z'^{\nu'}](g(z',0)U(z'))$ is a unit.
\emph{Step 4.} By Steps 2--3, $v([z'^{\nu'}z''^{\nu''}]G)=|h|\,v(c_\varpi)-v(\nu''!)$. Scaling all variables by $\varpi$ multiplies the coefficient
of a monomial of total degree $|\nu|$ by $\varpi^{|\nu|}$, so the coefficient of $z'^{\nu'}z''^{\nu''}$ in $\Theta(z'+z'')\prod_{c=1}^5\Theta(\delta_cz')$ has
valuation $|h|(\frac1{p-1}-1)-v(\nu''!)-\rho_p|\nu|$. This is a product of six copies of $\Theta$ (all $H_c=1$) at the integral substitutions
$z'+z''$, $\delta_cz'$ ($\delta_c\in\Z_p$), so \ref{p6:gf:V2} gives (a).
\emph{Step 5.} $|\nu|=|\nu'|+|h|\ge(p+1)|h|$ since $p^{e(\tau)}\ge p$, and $(p+1)\rho_p=\frac1{p-1}$; so $\rho_p|\nu|\ge|h|/(p-1)$ and (a) gives (b). By
Legendre's formula $v(n!)\le n/(p-1)$ (Part~IV, \xlab{IV:lem:expint}), $v(\nu'!)\le|\nu'|/(p-1)$; and $\gamma_p|\nu|=\frac{|\nu'|+|h|}{p-1}-\rho_p|\nu|$. Adding
$v(\nu'!)+v(\nu''!)$ to (a) gives (c).
\end{proof}

\subsubsection*{Near pairs}
\begin{definition}\label{p6:gf:twelve:near}
Let $p$ be non-split. A \emph{near pair} is a pair $(\tau,e)$ with $e\in I_p$, $2e<l_0$, $\tau\in\Phib$ and $-p^e\cdot\tau\in\Phib$; $\tau$ is its start and
$-p^e\cdot\tau$ its end.
\end{definition}
\begin{lemma}[\NumberTag{ALG}]\label{p6:gf:twelve:nearlemma}
Let $p$ be non-split.
\begin{enumerate}[label=(\alph*)]
\item There is no near pair if $p=d$.
\end{enumerate}
Let moreover $p\le k$. Then:
\begin{enumerate}[label=(\alph*),resume]
\item two near pairs with the same start have the same exponent;
\item two near pairs with the same end are equal;
\item the end of a near pair is not the start of a near pair.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Every $\tau\in\Phib$ has class $-1$ modulo $q_0$ ((P1)); $d\nmid q_1$; and the class of $-d^e\cdot\tau$ is $-d^e$ times that of $\tau$. If both were
in $\Phib$, then $-d^e\equiv1$, i.e.\ $d^e\equiv-1\pmod{q_0}$, which Part~II, \xlab{lem:parameters}(a), excludes.
For (b)--(d) we use (P3) with $\ell=p\le k\le kt$; as $p\nmid q_1$, $q_1^{(p)}=q_1$. (b) If $(\tau,e)$, $(\tau,e')$ are near pairs with $e<e'$, the three
places $\tau$, $-p^e\cdot\tau$, $-p^{e'}\cdot\tau$ of $\Phib$ have ratios of classes $-p^e$, $-p^{e'}$ with $0<e<e'<l_0$, contrary to (P3).
(c) Let $-p^e\cdot\tau=-p^{e'}\cdot\tau'$. If $e=e'$ then $\tau=\tau'$. If $e<e'$, then $\tau=p^{e'-e}\cdot\tau'$, and $\tau'$, $\tau$, $-p^{e'}\cdot\tau'$ lie in $\Phib$
with ratios $+p^{e'-e}$, $-p^{e'}$ and $0<e'-e<e'<l_0$, contrary to (P3); $e>e'$ is symmetric.
(d) If $(\tau,e)$ and $(-p^e\cdot\tau,e')$ are near pairs, then $\tau$, $-p^e\cdot\tau$, $-p^{e'}\cdot(-p^e\cdot\tau)=p^{e+e'}\cdot\tau$ lie in $\Phib$, with ratios
$-p^e$, $+p^{e+e'}$ and $0<e<e+e'<l_0$ (as $2e,2e'<l_0$), contrary to (P3).
\end{proof}

\begin{corollary}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}]\label{p6:gf:twelve:nearfamily}
Let $p\le k$ be inert, $\Phi_0$ the set of starts of near pairs and $e(\tau)$ the exponent of the near pair starting at $\tau\in\Phi_0$ (unique by (b)).
Then $(\Phi_0,e)$ is a coupling family.
\end{corollary}
\begin{proof}
$e(\tau)\in I_p$ is odd. Let $\tau,\tau_1\in\Phi_0$, $e'\le e(\tau)$ odd, $-p^{e'}\cdot\tau_1=\tau^+$. Then $(\tau_1,e')$ is a near pair: $e'\in I_p$,
$2e'\le2e(\tau)<l_0$, $\tau_1\in\Phib$ (a start) and its end $\tau^+\in\Phib$. By (c) it equals $(\tau,e(\tau))$.
\end{proof}

\subsubsection*{Legendre's formula and the losses}
\begin{lemma}[\NumberTag{ALG}]\label{p6:gf:twelve:legendre}
Let $p$ be a prime and $v$ the $p$-adic valuation.
\begin{enumerate}[label=(\alph*)]
\item $v(n!)=\lfloor n/p\rfloor+v(\lfloor n/p\rfloor!)$; $n/p-1\le v(n!)\le n/(p-1)$; and if $p\ge3$ and $n\le2b$, then $v(n!)\ge n/(p-1)-(\log b+2)$.
Consequently, if $p\ge3$ and $n_1+n_2+n_3\le2b$, then $v((n_1+n_2+n_3)!)\le v(n_1!)+v(n_2!)+v(n_3!)+3(\log b+2)$.
\item For every $l\in\N$, with $l^-=\max(l-n_\sharp,0)$ and $B=(l^-+1)\cdots(l^-+n_\sharp)$: $v(l!)\le v(l^-!)+v(B)$ and $v(n_\sharp!)\le v(B)$; hence
$v(B)\ge n_\sharp/p-1$.
\item $x^{42}\le n_\sharp$, $2b/k\le n_\sharp$, and $\kappa(\tau)+x^{42}\le2b$ for every $\tau$.
\item If $p\le k$, then $3(\log b+2)+x^{42}+1+l_0A+\frac{2b}{kp}\le v(B)$ for every $l$, $B$ as in (b).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Legendre's formula $v(n!)=\sum_{i\ge1}\lfloor n/p^i\rfloor=(n-s_p(n))/(p-1)$, $s_p(n)$ the sum of the base-$p$ digits (Part~IV,
\xlab{IV:lem:expint}), together with $\lfloor\lfloor n/p\rfloor/p^i\rfloor=\lfloor n/p^{i+1}\rfloor$, gives the first claim, $v(n!)\ge\lfloor n/p\rfloor\ge n/p-1$, and
$v(n!)\le n/(p-1)$. If $1\le n\le2b$ and $p\ge3$, $n$ has at most $1+\log(2b)/\log3\le\log b+2$ digits, each $\le p-1$, so $s_p(n)\le(p-1)(\log b+2)$. The
consequence: $v((n_1+n_2+n_3)!)\le\sum_in_i/(p-1)\le\sum_i(v(n_i!)+\log b+2)$.
(b) $l\le l^-+n_\sharp$ and $(l^-+n_\sharp)!=l^-!\,B$, so $l!$ divides $l^-!\,B$. $B/n_\sharp!$ is a binomial coefficient, an integer. With (a),
$v(B)\ge v(n_\sharp!)\ge n_\sharp/p-1$.
(c) By Part~II (\xlab{def:data} (R2), (S3), (S4) and \xlab{lem:data-basic}(a)): $k\le r\le3x^5$, $b\ge x_1^{10^6}\ge x^{10^{12}}$ and $\kappa(\tau)\le b$. So
$n_\sharp\ge6b/k\ge2b/x^5\ge x^{42}$, $2b/k\le n_\sharp$, and $\kappa(\tau)+x^{42}\le2b$.
(d) $A=xb/x_1\ge b/x_1\ge b^{1-10^{-6}}$ (by (S4)), which exceeds $3(\log b+2)+x^{42}+1$ as $x\le b^{10^{-12}}$ and $\log b\le x^{1/100}$ ((S2)). Next,
$l_0\le81s\le2592\log x$ ((R1) and $27s<l_0\le81s$, Part~II, \S\xlab{subsec:field}), so $l_0+1\le x$, and with $k\le3x^5$ and $x_1\ge x^{10^6}$ ((S3)):
$(l_0+1)Ak^2\le x\cdot xb/x_1\cdot9x^{10}\le b$, hence $(l_0+1)A\le b/(kp)$ for $p\le k$. So the left side of (d) is at most
$A+l_0A+2b/(kp)\le3b/(kp)$. Finally $b/(kp)\ge(l_0+1)A\ge1$, so $3b/(kp)\le6b/(kp)-1\le n_\sharp/p-1\le v(B)$ by (b).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\AnalysisTag{ANA}\enspace the deficit]\label{p6:gf:twelve:deficit}
Let $p$ be non-split, and for $\tau\in\Phi$ put $$R_\tau=\sum_{e\in I_p}\min\bigl(\kappa(\tau)/p^e,\kappa(-p^e\cdot\tau)\bigr).$$ Then,
$\gamma_p|\kappa|-\fd_p=v(\pi_p)\sum_\tau R_\tau$, where $|\kappa|=\sum_\tau\kappa(\tau)$. If moreover $p\le k$, $\tau\in\Phi$, and either $\tau$ is not the
start of a near pair and $h_\tau=0$, or $(\tau,e)$ is a near pair and $h_\tau=\lfloor l_\tau/p^e\rfloor$ with $l_\tau\ge\kappa(\tau)$, then
$R_\tau\le h_\tau+1+l_0A+2b/(kp)$.
\end{lemma}
\begin{proof}
$\gamma_p=v(\pi_p)\sum_{e\in I_p}p^{-e}$ (inert: $\sum_{e\text{ odd}}p^{-e}=p/(p^2-1)$; $p=d$: $\frac12\sum_{e\ge1}d^{-e}=\frac1{2(d-1)}$; table of Part~IV). With
$y-(y-z)_+=\min(y,z)$ and the definition of $s_p$ (\xlab{IV:def:ask}), $\gamma_p\kappa(\tau)-s_p(\kappa(\tau),\tau)=v(\pi_p)R_\tau$ (absolutely convergent
series); sum over $\tau$.
For the bound let $n=\lceil l_0/2\rceil$. For $e\ge n$ the term is $\le\kappa(\tau)/p^e\le b/p^e$, and $\sum_{e\ge n}b/p^e\le2b/p^n\le2b/(kp)$, because
$n-1\ge s$ (as $l_0>27s$) and $p^{n-1}\ge2^s=m^{22}\ge x^{11}\ge3x^5\ge k$ ((R1), (R2)). The terms with $e<n$ have $2e<l_0$. If $(\tau,e)$ is not a near pair,
then $\tau\notin\Phib$ (and the term is $\le\kappa(\tau)=A$) or $-p^e\cdot\tau\notin\Phib$ (and the term is $\le A$). If $(\tau,e)$ is a near pair, its term is
$\le\kappa(\tau)/p^e\le l_\tau/p^e<h_\tau+1$, and by \cref{p6:gf:twelve:nearlemma}(b) there is at most one such $e$. As $n\le l_0$, the claim follows.
\end{proof}

\subsubsection*{Proof of the two cases}
\begin{proof}[Proof of \cref{p6:hv:prop:twelve}, case (iii): $p$ inert, $p>k$]
Let $h_\tau=\min(\lfloor l^-_\tau/p\rfloor,\,l_{-p\cdot\tau})$ for all $\tau\in\Phi$, $\Phi_0=\Phi$, $e\equiv1$. This is a coupling family: if
$-p\cdot\tau_1=-p\cdot\tau$ then $\tau_1=\tau$. With $\nu',\nu''$ as in \cref{p6:gf:twelve:family} we claim $\nu'+\nu''\le l$. Let $t\in\Phi$ and $\tau$ the place
with $-p\cdot\tau=t$. Then $\nu'_t=p\,h_t\le l^-_t$ and $\nu''_t=h_\tau\le\min(n_\sharp,l_t)$, because $\lfloor l^-_\tau/p\rfloor\le l_\tau/k\le2b/k\le n_\sharp$
(\cref{p6:gf:twelve:legendre}(c), $l_\tau\le2b$). So $\nu'_t+\nu''_t\le l^-_t+\min(n_\sharp,l_t)=l_t$. Put $\eta=l-\nu'-\nu''$. By \ref{p6:gf:V1},
\cref{p6:gf:twelve:couple}(b) and \cref{p6:gf:twelve:span}, $\hvval_{12}(l)\le-|h|+0$.
Now fix $\tau$ and let $i=\lfloor l^-_\tau/p\rfloor$. By \cref{p6:gf:twelve:legendre}(b),(a), $v(l_\tau!)\le v(l^-_\tau!)+v(B_\tau)=i+v(i!)+v(B_\tau)$, and
$v(i!)\le v(n_\sharp!)\le v(B_\tau)$ since $i\le n_\sharp$. So $v(l_\tau!)\le i+2v(B_\tau)$. Next, $l^-_\tau\le\max(\kappa(\tau)+x^{42}-n_\sharp,0)\le\kappa(\tau)$ by
\cref{p6:gf:twelve:legendre}(c), so $i\le\kappa(\tau)/p$, while $l_{-p\cdot\tau}\ge\kappa(-p\cdot\tau)$. Hence
$i-h_\tau=\max(0,\,i-l_{-p\cdot\tau})\le(\kappa(\tau)/p-\kappa(-p\cdot\tau))_+\le s_p(\kappa(\tau),\tau)$, the term $e=1$ of the ask ($1\in I_p$, $v(\pi_p)=1$). Summing
over $\tau$: $v(l!)-|h|\le\fd_p+2\sum_\tau v(B_\tau)$, and therefore $v(l!)+\hvval_{12}(l)\le\fd_p+2\sum_\tau v(B_\tau)$.
\end{proof}

\begin{proof}[Proof of \cref{p6:hv:prop:twelve}, case (iv): $p$ non-split, $p\le k$]
Let $\Phi_0$ be the set of starts of near pairs, $e(\tau)$ their exponents, and $h_\tau=\lfloor l_\tau/p^{e(\tau)}\rfloor$ for $\tau\in\Phi_0$, $h_\tau=0$
otherwise. If $p=d$, then $\Phi_0=\emptyset$ (\cref{p6:gf:twelve:nearlemma}(a)); put $\nu'=\nu''=0$ and $\hvval_6(0)\le0$. If $p$ is inert, $(\Phi_0,e)$ is a
coupling family (\cref{p6:gf:twelve:nearfamily}), and \cref{p6:gf:twelve:couple}(c) gives $\hvval_6(\nu'+\nu'')\le\gamma_p|\nu'+\nu''|-|h|-v(\nu'!)-v(\nu''!)$; this
also holds for $p=d$. We claim $\nu'+\nu''\le l$. Let $t\in\Phi$. If $t\in\Phi_0$, then $\nu'_t=p^{e(t)}h_t\le l_t$, and $\nu''_t=0$ because $t$ is not an end
(\cref{p6:gf:twelve:nearlemma}(d)). If $t\notin\Phi_0$, then $\nu'_t=0$, and $\nu''_t$ is $0$ or $h_\tau$ for the unique $\tau\in\Phi_0$ with $\tau^+=t$
(\cref{p6:gf:twelve:nearlemma}(c)); then $t\in\Phib$ and $h_\tau\le l_\tau/p\le2b/2=b=\kappa(t)\le l_t$. Put $\eta=l-\nu'-\nu''$. Step (ii) gives
$\hvval_6(\eta)\le\gamma_p|\eta|-v(\eta!)$, and by \ref{p6:gf:V1}
\[
\hvval_{12}(l)\le\gamma_p|l|-|h|-v(\nu'!)-v(\nu''!)-v(\eta!)\le\gamma_p|l|-|h|-v(l!)+3f(\log b+2),
\]
by \cref{p6:gf:twelve:legendre}(a) at each $\tau$ ($p\ge13$, $l_\tau\le2b$). Since $\gamma_p\le1$ and $\kappa\le l\le\kappa+x^{42}$,
$\gamma_p|l|\le\gamma_p|\kappa|+fx^{42}$; by \cref{p6:gf:twelve:deficit} ($v(\pi_p)\le1$, $R_\tau\ge0$), $\gamma_p|\kappa|\le\fd_p+\sum_\tau R_\tau$ and
$R_\tau\le h_\tau+1+l_0A+2b/(kp)$. Hence
\[
v(l!)+\hvval_{12}(l)\le\fd_p+\sum_\tau\Bigl(3(\log b+2)+x^{42}+1+l_0A+\frac{2b}{kp}\Bigr)\le\fd_p+\sum_\tau v(B_\tau)
\]
by \cref{p6:gf:twelve:legendre}(d), which is at most $\fd_p+2\sum_\tau v(B_\tau)$.
\end{proof}
 
\begin{lemma}[\AnalysisTag{ANA}\enspace reduction to an indicator datum]\label{p6:hv:lem:reduction}
Suppose $\hvval_{12}(l)\le r$ for the frame and forms $\mu_i$ of the paragraph before \cref{p6:hv:prop:twelve} (so $c_i\ge3|l|$). Then there are $y_0$ and $\gamma$ of degree $l$ \textup{(}i.e.\ $\sum_b\gamma_{\tau,b}=l_\tau$\textup{)}
with $p^{-r}\,|M^{12f}c'_{\mathrm{vac}}|_\iota\le|c_{\mathrm{vac}}^{12}[z^\gamma]\mathrm{Tay}(\Psi_{y_0})|_\iota$, where $c'_{\mathrm{vac}}\ne0$ is a
fixed value of the integral vacuum $c_{\mathrm{vac}}^{12}\mathbf 1$ of $T_{12}$ at a finite point (Part~IV, \xlab{IV:def:standard}(iii), \xlab{IV:lem:Cvac}),
independent of $p$ and $\iota$.
\end{lemma}
The proof rests on one statement about the Weil representation of $T_{12}$, isolated here.

\begin{lemma}[\NumberTag{ALG}\enspace lifting and expansion]\label{p6:gf:red:lift}
Let $(w_i,c_i)_{i\in J}$ and $\mu_i$ be the frame and the forms of the paragraph before \cref{p6:hv:prop:twelve}, let $e_{b,i}\in\N$
($1\le b\le12$, $i\in J$) with $3e_{b,i}\le c_i$, and let $c'_{\mathrm{vac}}\ne0$ be a value of the integral vacuum $c_{\mathrm{vac}}^{12}\mathbf 1$ of
$T_{12}$ at a finite point (Part~IV, \xlab{IV:def:standard}(iii), \xlab{IV:lem:Cvac}). There are complex numbers $a_{y_0}$, indexed by the classes
$y_0\in(\cO_E/\pi_M\cO_E)^{12}$ and integral at every place $\iota$ of every prime, such that, as power series in the variables
$z_{\tau,b}$ ($\tau\in\Phi$, $1\le b\le12$),
\begin{equation}\label{p6:gf:red:eq}
M^{12f}\,c'_{\mathrm{vac}}\prod_{b=1}^{12}\Bigl(\prod_{i\in J}y(\mu_iz_b)^{e_{b,i}}\cdot\Theta(z_b)\Bigr)
=\sum_{y_0}a_{y_0}\,c_{\mathrm{vac}}^{12}\,\mathrm{Tay}(\Psi_{y_0}),
\end{equation}
where $z_b=(z_{\tau,b})_\tau$, $\Theta(z)=\prod_i\theta(\mu_iz)^{c_i}$, and $\mathrm{Tay}$ and $\Psi_{y_0}$ are as in \S\ref{p6:hv:ss:sharp}.
\end{lemma}

\emph{Idea.} The product on the left is the Taylor series of a product of monomial sections of the CM curve along the linear forms of the frame;
as a function of the Fock coordinates its factor of automorphy, computed from the multipliers of the sections, is that of a
theta function for $\pi_M\mathfrak a_0^{12}$, and Part~III's Fourier inversion (T5) writes it as the theta function of a finite datum $F$. The values of $F$ at
finite points are products of torsion values of monomial sections, hence integral. Fourier inversion also writes $M^{12f}F$ as a combination of translates of
the vacuum whose coefficients are, up to roots of unity, sums of values of $F$ (this is the integrality that the plan asked for); and each translate of the
vacuum is, at the places above $\pi_M$, a combination of the indicator data with root-of-unity coefficients.

\begin{proof}[Proof of \cref{p6:gf:red:lift}]
\emph{Notation.} $V=\Hom(I_1,T_{12})$, the space of the data of \S\ref{p6:hv:ss:sharp} (column vectors, rank $12$, all signs $+1$); $\cS_f(V)$ its finite data, $\phi^0$ its
vacuum. We use Part~III's notation of the proof of (T5) (Step~1 there): Fock coordinates $A=(A_{\tau,b})\in\C^{\Phi\times12}$, $A_b=(A_{\tau,b})_\tau$,
$\langle C,A\rangle=\sum\overline{C_{\tau,b}}A_{\tau,b}$, $|A|^2=\langle A,A\rangle$; for $\gamma\in E^{12}$, $C(\gamma)_{\tau,b}=(2\pi/\sqrt d)^{1/2}\tau(\gamma_b)$, $\gamma_f$ its finite part,
$x_\gamma=\alpha^{-1}\gamma_f$, $\mathsf H(x_\gamma)=s(x_\gamma)\varrho(\gamma_f)$; the twisted shift $T_C$ and the signed shift $S_\gamma=s(x_\gamma)T_{C(\gamma)}$ of \xlab{p3:gf:def:signedshift}.
Let $\ell$ be the linear functional with which $\mathrm{Tay}$ is formed (Part~IV, \xlab{IV:def:standard}(ii)); it is Part~III's theta functional $\theta$ (Part~IV writes
$\theta_{\mathrm W}$; see its conventions for the theta functional), and we write $\ell=\kappa\theta$ with $\kappa=1$ to keep track of the normalisation, so it is invariant under $\varrho(\gamma)$, $\gamma\in E^{12}$. For $G\in\cS_f(V)$ put
$\Theta_G(A)=e^{|A|^2/2}\ell(\varrho(A_\infty)G)$, and call $G(x)=\ell(\varrho(x)G)$, $x$ a finite vector, the \emph{value of $G$ at $x$}. Step~1(c) of the proof of (T5)
holds for $\ell$ (multiply by $\kappa$): $\Theta_{\varrho(\gamma_f)G}=T_{C(\gamma)}\Theta_G$. With $c=\pi_M\omega_0$ the scale of $\mathrm{Tay}$, $\mathrm{Tay}(G)$ is the Taylor series at $0$ of
$z\mapsto\Theta_G(cz)$ (\xlab{IV:def:standard}(ii), finite part). Put $\delta=\bar\pi_M\in\cO_K$, $N=\delta\bar\delta=M$, $Y=\bar\delta\mathfrak a_0^{12}=\pi_M\mathfrak a_0^{12}$; let
$\Lambda_0=\Omega_0\cO_K$ be Part~IV's CM lattice, $A_0=|\Omega_0|^2\sqrt d/2$ its area, $\chi$ the multiplier of $\theta$ and $H(l,z)=\pi\bar lz/A_0$
(\xlab{IV:def:CMlattice}). Values of $\psiA_f$, $\psi_0$ and $\beta_V$ at finite vectors are roots of unity (they are trivial on a lattice, and $n x$ lies in it
for some $n\in\N$); we use this without comment.

\emph{Step 1: the sections and the function $S$.} For $b\le12$ and $i\in J$ let $s_{b,i}=\theta^{c_i-3e_{b,i}}G^{e_{b,i}}$ with $G=y\theta^3$; as $3e_{b,i}\le c_i$, this is
a monomial section of degree $c_i$ for $\Lambda_0$ (Part~IV, \xlab{IV:gf:lem:sections}(i)), and $s_{b,i}=y^{e_{b,i}}\theta^{c_i}$ off $t+\Lambda_0$, in particular near $0$. Let
\[
L_i(A_b)=\frac{\Omega_0}{\pi_M}\Bigl(\frac{2\pi}{\sqrt d}\Bigr)^{-1/2}\sum_{\tau\in\Phi}\overline{\tau(w_i)}\,A_{\tau,b},\qquad S(A)=\prod_{b,i}s_{b,i}\bigl(L_i(A_b)\bigr).
\]
These are entire. Since $\omega_0=u_0(2\pi/\sqrt d)^{1/2}/\Omega_0$ (\xlab{IV:def:standard}(v)), $L_i(cz_b)=u_0\sum_\tau\overline{\tau(w_i)}z_{\tau,b}=\mu_i(z_b)$, so the Taylor
series of $z\mapsto S(cz)$ is the product $\prod_b\bigl(\prod_iy(\mu_iz_b)^{e_{b,i}}\Theta(z_b)\bigr)$ on the left of \eqref{p6:gf:red:eq}. Two identities: (i) for
$\gamma'\in\mathfrak a_0^{12}$ and $\gamma=\pi_M\gamma'\in Y$, $L_i(C(\gamma)_b)=\Omega_0\operatorname{Tr}_{E/K}(\gamma'_b\bar w_i)\in\Omega_0\cO_K=\Lambda_0$ (the trace property of $\mathfrak a_0$,
\xlab{IV:prop:A12inputs}; $\tau(\pi_M)=\pi_M$); and for $\eta\in E^{12}$, $L_i(C(\eta)_b)=(\Omega_0/\pi_M)\operatorname{Tr}_{E/K}(\eta_b\bar w_i)\in K\Omega_0$, a torsion point of $\Lambda_0$.
(ii) For all $A,C$: $\sum_{b,i}c_i\,\overline{L_i(C_b)}L_i(A_b)\,\pi/A_0=\langle C,A\rangle$. Indeed $|\Omega_0/\pi_M|^2(\sqrt d/2\pi)\pi/A_0=1/M$, and
$\sum_ic_i\tau(w_i)\overline{\sigma(w_i)}=M\delta_{\tau\sigma}$ (\xlab{IV:gf:cor:frameM}).

\emph{Step 2: $S$ is a theta function for $Y$.} Let $\gamma\in Y$, $C=C(\gamma)$ and $l_{b,i}=-L_i(C_b)\in\Lambda_0$ by (i). Every section $f$ of degree $m$ satisfies
$f(z+l)=\chi(l)^me^{mH(l,z)+mH(l,l)/2}f(z)$ ($l\in\Lambda_0$; \xlab{IV:def:CMlattice}), and $s_{b,i}$ has degree $c_i$; hence
$(S_\gamma S)(A)=s(x_\gamma)e^{\langle C,A\rangle-|C|^2/2}S(A-C)=\Xi\,S(A)$ with $\Xi=s(x_\gamma)\prod_{b,i}\chi(l_{b,i})^{c_i}$, the exponentials cancelling by (ii) (applied with $A$
and with $C$). By \xlab{IV:gf:mult}(c), $\chi(l)=(-1)^{n(l)}$ with $n(l)=|l|^2\sqrt d/(2A_0)\in\Z$, and by (ii) with $A=C$,
$\sum_{b,i}c_i\,n(l_{b,i})=(\sqrt d/2\pi)|C|^2=\sum_{\tau,b}|\tau(\gamma_b)|^2=:\Sigma_\gamma$, an integer; so $\prod\chi(l_{b,i})^{c_i}=(-1)^{\Sigma_\gamma}$. Finally
$s(x_\gamma)=\exp(-\pi i\Sigma_\gamma)=(-1)^{\Sigma_\gamma}$ by Part~III, \xlab{p3:gf:eq:sgamma} (Step~1(g) of the proof of (T5)). Hence $\Xi=1$ and $S_\gamma S=S$.

\emph{Step 3: Fourier inversion.} Part~III's (T5) of \xlab{p3:lem:weiltoolkit} (with $n=12$, $\delta=\bar\pi_M$, $N=M$, so $N^{fn}=M^{12f}$) is stated with Part~III's
theta functional $\theta$; it gives $F_0$ and numbers $c^0_\eta$ for $\theta$, and $F=\kappa^{-1}F_0$, $c_\eta=\kappa^{-1}c^0_\eta$ satisfy the same identities for $\ell=\kappa\theta$. So
there are $F\in\cS_f(V)$ with $\Theta_F=S$, sets of representatives $R_1$ of $\delta^{-1}\mathfrak a_0^{12}/\mathfrak a_0^{12}$ and $R_2$ of
$\mathfrak a_0^{12}/Y$, and numbers $c_\eta$ ($\eta\in R_1$) with
\begin{equation}\label{p6:gf:rl:eq:T5}
c_\eta\,\phi^0=\sum_{\gamma\in R_2}\mathsf H(x_\gamma)\,\varrho(\eta_f)F\quad(\eta\in R_1),\qquad \sum_{\eta\in R_1}c_\eta\,\varrho((-\eta)_f)\phi^0=M^{12f}F,
\end{equation}
and $\bar\pi_M\eta\in\mathfrak a_0^{12}$, $x_\gamma\in\widehat\cO^{12}$ (the ``precisely'' clause of (T5); \xlab{p3:gf:eq:fourier2}). By Step~1,
$\mathrm{Tay}(F)$ is the left side of \eqref{p6:gf:red:eq} without the factor $M^{12f}c'_{\mathrm{vac}}$.

\emph{Step 4: the values of $F$ are integral.} (a) \emph{Reduction to rational points.} Let $G\in\cS_f(V)$ and $x$ a finite vector. $G$ is a finite combination of vectors
$\varrho(v_j)\phi^0$ (\xlab{p3:subsec:weilrep}, ``finite data''). Choose $m\in\N$ such that $\beta_V(\alpha u,v_j)^2=\psiA(\langle\!\langle\alpha u,v_j\rangle\!\rangle)=1$ for all $j$ and all
$u\in m\widehat\cO^{12}$ (possible: the pairing is continuous and $\psiA_f$ is trivial on an open subgroup). For such $u$, $\varrho(\alpha u)=s(u)^{-1}\mathsf H(u)$ fixes $\phi^0$ up to the
root of unity $s(u)^{-1}$ (\xlab{p3:lem:heisenberg}(H2); $\langle u,u\rangle$ is integral), and commutes with each $\varrho(v_j)$ (\xlab{p3:gf:eq:conjsigma}), so
$\varrho(\alpha u)G=s(u)^{-1}G$. As $E^{12}$ is dense in $\bbA_{E,f}^{12}$ (proof of \xlab{p3:gf:lem:archdet}), there is $\eta\in E^{12}$ with $x-\eta_f\in\alpha m\widehat\cO^{12}$; writing
$x=\eta_f+\alpha u$, $\varrho(x)=\beta_V(\eta_f,\alpha u)^{-1}\varrho(\eta_f)\varrho(\alpha u)$, so $G(x)=\zeta\,G(\eta_f)$ with $\zeta$ a root of unity.
(b) \emph{Rational points.} For $\eta\in E^{12}$, by Step~1(c) of (T5), $F(\eta_f)=\Theta_{\varrho(\eta_f)F}(0)=(T_{C(\eta)}S)(0)=e^{-|C|^2/2}S(-C)$, $C=C(\eta)$. Put
$u_{b,i}=-L_i(C_b)$, torsion points by (i). By (ii) with $A=C$, $|C|^2/2=\sum_{b,i}c_i\pi|u_{b,i}|^2/(2A_0)$, hence
\[
F(\eta_f)=\prod_{b,i}e^{-c_i\pi|u_{b,i}|^2/(2A_0)}s_{b,i}(u_{b,i})=\prod_{b,i}s_{b,i}[u_{b,i}],
\]
the torsion values of the monomials $s_{b,i}=\theta^{c_i-3e_{b,i}}G^{e_{b,i}}$ in degree $c_i$ (Part~IV, the conventions before \xlab{IV:gf:lem:sections}). These are integral at every place
$\iota$ of every prime (\xlab{IV:gf:lem:torsval}; this is \xlab{IV:lem:torsion}(i) for monomial sections). With (a): \emph{every value of $F$ at a finite vector is integral at
every $\iota$.}

\emph{Step 5: integrality of the coefficients.} Let $x_0$ be the finite point with $c'_{\mathrm{vac}}=c_{\mathrm{vac}}^{12}\phi^0(x_0)$, so $\phi^0(x_0)\ne0$. By
\eqref{p6:gf:rl:eq:T5}, for $\eta\in R_1$, $c_\eta\phi^0(x_0)=\sum_{\gamma\in R_2}\ell\bigl(\varrho(x_0)\mathsf H(x_\gamma)\varrho(\eta_f)F\bigr)$, and
$\varrho(x_0)\mathsf H(x_\gamma)\varrho(\eta_f)=s(x_\gamma)\beta_V(x_0,\gamma_f)\beta_V(x_0+\gamma_f,\eta_f)\,\varrho(x_0+\gamma_f+\eta_f)$ (the $\beta_V$-representation property). So
$c_\eta\phi^0(x_0)$ is a sum of $M^{12f}$ roots of unity times values of $F$ at finite vectors, hence integral at every $\iota$ (Step~4).

\emph{Step 6: translates of the vacuum.} Let $A$ be the set of places of $E$ dividing $\pi_M$ (the $2f$ chosen places, each to the exponent one: $\pi_M\cO_E=\prod_{w\in A}w$,
\cref{p6:red:ss:grids} and the proof of \cref{p6:red:prop:last}(c)); they lie over places of $E^+$ split in $E$, no two conjugate, and $\bar\pi_M\cO_E=\prod_{w\in A}\bar w$. Let $\eta\in R_1$ and $x=x_{-\eta}$; then
$\bar\pi_Mx\in\widehat\cO^{12}$, so $x$ is integral outside $\bar A$, and $x_{\bar w}\in\varpi_{\bar w}^{-1}\cO_{\bar w}^{12}$ for $w\in A$. Write $x=z+z'$ with $z$ the part supported on
$\bar A$ and $z'\in\widehat\cO^{12}$. By (H1), (H2) of \xlab{p3:lem:heisenberg}, $\varrho((-\eta)_f)\phi^0=s(x)^{-1}\mathsf H(x)\phi^0=\epsilon\,\mathsf H(z)\phi^0$ with $\epsilon$ a root of unity.
In the model (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel} (with $N=12$; proved), $\phi^0=\mathbf 1_{\cO_A^{12}}\otimes\phi^{0,A}_f$
and, $z$ having no component at $A$,
\[
\mathsf H(z)\phi^0=\psi_0\Bigl(\sum_{w\in A}\langle z^c_w,T_w\rangle\Bigr)\mathbf 1_{\cO_A^{12}}(T)\otimes\phi^{0,A}_f,\qquad z^c_w\in\varpi_w^{-1}\cO_w^{12}
\]
(complex conjugation maps $\varpi_{\bar w}^{-1}\cO_{\bar w}$ onto $\varpi_w^{-1}\cO_w$). For $T\in\cO_A^{12}$ the phase is a root of unity depending only on $T\bmod\varpi_w$ at each $w$,
i.e.\ on $T\bmod\pi_M$ ($\psi_0$ is trivial on $\widehat\cO$). Since $\cO_E/\pi_M=\prod_{w\in A}\cO_w/\varpi_w$ and $\Psi_{y_0}=\mathbf 1_{\tilde y_0+\pi_M\cO_A^{12}}\otimes\phi^{0,A}_f$ ($\tilde y_0$ a lift of
$y_0$), we get $\varrho((-\eta)_f)\phi^0=\sum_{y_0}\zeta_{\eta,y_0}\Psi_{y_0}$ with roots of unity $\zeta_{\eta,y_0}$.

\emph{Step 7: conclusion.} By \eqref{p6:gf:rl:eq:T5} and Step~6, $M^{12f}F=\sum_{y_0}\bigl(\sum_{\eta}\zeta_{\eta,y_0}c_\eta\bigr)\Psi_{y_0}$. Multiply by
$c'_{\mathrm{vac}}=c_{\mathrm{vac}}^{12}\phi^0(x_0)$ and put $a_{y_0}=\sum_\eta\zeta_{\eta,y_0}\,c_\eta\phi^0(x_0)$, integral at every $\iota$ by Step~5:
$M^{12f}c'_{\mathrm{vac}}F=\sum_{y_0}a_{y_0}c_{\mathrm{vac}}^{12}\Psi_{y_0}$. Apply $\mathrm{Tay}$ (linear) and Step~3: this is \eqref{p6:gf:red:eq}.
\end{proof}

\noindent\emph{Inherited.} Part~III's (T5) (proved in Part~III, \xlab{p3:lem:weiltoolkit}(T5), using \xlab{p3:gf:lem:TF}) and its dictionary (Step~1 of its proof, including \xlab{p3:gf:eq:sgamma});
Part~IV's multiplier \xlab{IV:gf:mult}(c), sections and torsion values (\xlab{IV:gf:lem:sections}, \xlab{IV:gf:lem:torsval}, proved there); (M1$_A$), (M3$_A$) of
\cref{p6:gf:lem:Amodel} (proved); Part~III's (H1), (H2). No box is inherited.
 
\begin{proof}[Proof of \cref{p6:hv:lem:reduction} from \cref{p6:gf:red:lift}]
\emph{Step 1: monomial factors.} Let $H$ be an integral series in the $y(\mu_iz)$, $H=\sum_eh_e\prod_iy(\mu_iz)^{e_i}$ with $h_e\in\cO_p$, and $\beta$ an
exponent on $\Phi$. Since $y(t)=t+O(t^2)$, $\prod_iy(\mu_iz)^{e_i}$ has no terms of total degree $<|e|=\sum_ie_i$, so
$[z^\beta](H\Theta)=\sum_{|e|\le|\beta|}h_e[z^\beta](\prod_iy(\mu_iz)^{e_i}\Theta)$, a finite sum, and by the ultrametric inequality
$|[z^\beta](H\Theta)|\le\max_{|e|\le|\beta|}|[z^\beta](\prod_iy(\mu_iz)^{e_i}\Theta)|$. Hence the hypothesis $\hvval_{12}(l)\le r$ gives exponents
$\alpha_1,\dots,\alpha_{12}$ on $\Phi$ with $\sum_b\alpha_b=l$ and $e_b\colon J\to\N$ with $|e_b|\le|\alpha_b|\le|l|$ such that
\[
\sum_{b=1}^{12}v\Bigl([z^{\alpha_b}]\Bigl(\prod_iy(\mu_iz)^{e_{b,i}}\,\Theta(z)\Bigr)\Bigr)\le r .
\]
In particular $3e_{b,i}\le3|l|\le c_i$.
\emph{Step 2.} Let $\gamma_{\tau,b}=\alpha_b(\tau)$, so $\sum_b\gamma_{\tau,b}=l_\tau$. The coefficient of $z^\gamma$ of the left side of
\eqref{p6:gf:red:eq} is $M^{12f}c'_{\mathrm{vac}}$ times the product over $b$ of the coefficients in Step~1 (the copies $z_b$ are independent variables),
so its absolute value at $\iota$ is $\ge p^{-r}|M^{12f}c'_{\mathrm{vac}}|_\iota$. The coefficient of $z^\gamma$ of the right side is
$\sum_{y_0}a_{y_0}c_{\mathrm{vac}}^{12}[z^\gamma]\mathrm{Tay}(\Psi_{y_0})$ with $|a_{y_0}|_\iota\le1$; by the ultrametric inequality some $y_0$ has
$|c_{\mathrm{vac}}^{12}[z^\gamma]\mathrm{Tay}(\Psi_{y_0})|_\iota\ge p^{-r}|M^{12f}c'_{\mathrm{vac}}|_\iota$. The number $c'_{\mathrm{vac}}$ was fixed once, independently of
$p$ and $\iota$.
\end{proof}
 
\begin{proof}[Proof of \cref{p6:hv:thm:sharp}]
Fix the frame of the paragraph before \cref{p6:hv:prop:twelve} ($c_i\ge6fb\ge3|l|$), take $t_0=M^{12f}c'_{\mathrm{vac}}\prod_\tau B_\tau^2$
(independent of $p$ and $\iota$). By \cref{p6:hv:prop:twelve}, $\hvval_{12}(l)\le\fd_p+2\sum_\tau v(B_\tau)-v(l!)$; by
\cref{p6:hv:lem:reduction} with this $r$,
\[
\bigl|c_{\mathrm{vac}}^{12}[z^\gamma]\mathrm{Tay}(\Psi_{y_0})\bigr|_\iota\ge p^{-\fd_p}\,|l!|_\iota^{-1}\,\Bigl|\prod_\tau B_\tau^2\Bigr|_\iota\,|M^{12f}c'_{\mathrm{vac}}|_\iota
=p^{-\fd_p}\,\frac{|t_0|_\iota}{|l!|_\iota},
\]
which is the claim. Size: $B_\tau\le(l_\tau+1)^{n_\sharp}\le(3b)^{7b/k}$, so $\log\prod_\tau B_\tau^2\le14fb\log(3b)/k$; and
$\log|\sigma(M^{12f}c'_{\mathrm{vac}})|\le12f\cdot22\log b+12C_0q_1^2$ (Part~IV, \xlab{IV:lem:Cvac}; $c'_{\mathrm{vac}}$ is a product of twelve values of the integral vacuum of rank one). Both are at most $\frac12fmb/k$ for large $x$: the first because $28\log(3b)\le m$ (as $m\ge\sqrt x\ge(\log b)^{50}$ by (R1),
(S2)); the second because $fmb/k\ge b/(3x^{5})$ while $\log M\le22\log b$ by (L1) and $q_1\le x^{12}$, $C_0\le\log\log b$, $b\ge x^{10^{12}}$
by (S1), (S3), (S4).
\end{proof}

\subsection{Test forms}\label{p6:hv:ss:testforms}

For the valuation half we need, at each $\iota$, a test form (\cref{p6:def:falselifts}) whose pairing with the twisted lift
$\varphi_{p,\vartheta}$ is a Taylor coefficient as in \cref{p6:hv:thm:sharp}. Two averaging lemmas make the choice possible. Let
$\mathcal C_1=U(1)(E^+)\backslash U(1)(\bbA_f)/K_1$ (finite abelian, trivial stabilisers, $N_1=\#\mathcal C_1$).

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace twisted class sums]\label{p6:hv:lem:twistedclass}
Let $\iota\in\cJ$ and $s\colon U(1)(\bbA_f)\to\C$. There are $u\in U(1)(\bbA_f)$ and a character $\chi$ of $U(1)(\bbA)$ of weight $0$ whose
tame part is trivial off the chosen places such that
$|s(1)|_\iota\le\bigl|N_1^{-1}\sum_{g\in\mathcal C_1}\chi(gu)\,s(gu)\bigr|_\iota$.
\end{lemma}
\begin{proof}
$U(1)$ is commutative, so the double cosets are the cosets of $U(1)(E^+)K_1$. Every character $\psi$ of the finite group $\mathcal C_1$
is a character $\chi_\psi$ of $U(1)(\bbA)$ trivial on $U(1)(E^+)$, of weight $0$ (trivial at infinity) and with tame part trivial off the
chosen places (trivial on the units congruent to $1$ there). Choose the representative of the trivial class to be $1$ after translating by
$u$, the inverse of a representative of the trivial class. By orthogonality $\sum_\psi N_1^{-1}\sum_g\chi_\psi(gu)s(gu)=s(1)$, and by the
ultrametric inequality one term is at least as large as the sum.
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace multiplicative pigeonhole]\label{p6:hv:lem:pigeon}
Let $G$ be a finite group, $a,b\colon G\to\C$, $V\in\C$ with $V^{\#G}=\prod_{\chi\in G}a(\chi)b(\chi)$, and $|\cdot|$ an absolute value on $\C$
(archimedean or $|\cdot|_\iota$). Then every $\psi\in G$ is a product $\psi=\phi\chi$ with $|V|\le|a(\phi)b(\chi)|$.
\end{lemma}
\begin{proof}
$\chi\mapsto\psi\chi^{-1}$ permutes $G$, so $|V|^{\#G}=\prod_\chi|a(\psi\chi^{-1})b(\chi)|\le\max_\chi|a(\psi\chi^{-1})b(\chi)|^{\#G}$.
\end{proof}
Let $p=(\nu,z)$ be a main pair for $j$; so $z>m\ge\sqrt x$, and in particular the flat pair of rank $2z-20$ used below has $z-10\ge2$. Split the standard basis of $I_{2z}$ into blocks of sizes $12,4,4,2z-20$. For a twist
$\vartheta$ (\cref{p6:def:twist}) with $\ell\nmid\Nm Q(\vartheta)$ (for instance $\vartheta=\xi_\iota^j$ with $\xi_\iota$ an $m$-fold twist and
$1\le j\le m$), consider flat pairs $q_2$ of rank $4$ and tame part $\omega$ (taken at $\vartheta$), and $q_3$, $q_1$
of ranks $4$ and $2z-20$ (taken at the trivial character), and a character $\chi$ of the first block, such that the four characters
(with their splitting characters) multiply to that of $X_{p,\vartheta}$.

\begin{proposition}[\NumberTag{AUT}\enspace block factorisation of a test form]\label{p6:hv:prop:blocks}
In this situation, let $\alpha$ be an exponent on $\Phi\times\{1,\dots,12\}$ with $\sum_b\alpha_{\tau,b}=\lambda_\tau$ and $x_0$ a class
modulo $\pi_M$ of $12$-vectors. There is a test form $\Xi$ at $\ell$ for the lift of $\nu\vartheta$ to $U(2z)$ such that for all
$g\in U(1)(\bbA_f)$
\[
\langle\Xi,\theta_{X_{p,\vartheta}}(g,\cdot)\rangle\,N_1^3\,c_{\mathrm{vac}}^{2z-12}
=\frac{\prod_\tau\lambda_\tau!}{\alpha!}\;\hvAi_{q_1}(1)\,\hvAi_{q_3}(1)\,\hvAi_{q_2}(\vartheta)\;K_{\chi,x_0,\alpha}(g),
\]
where $K_{\chi,x_0,\alpha}(g)$ is the coefficient of $z^\alpha$ of the theta kernel at $(g,1)$ of the pair $(U(1),I_{12})$ with character $\chi$,
the indicator of $x_0$ modulo $\pi_M$ and the monomial $z^\alpha$.
\end{proposition}
\begin{proof}
Let $c$ be an integral vector of the weight of $X_{p,\vartheta}$ whose polynomial in the Fock model is a non-zero integer times the monomial
$z^\alpha$ in the first block (it exists and is fixed by the block-diagonal points that are the identity on the first block). For $h_1,h_2,h_3$ in the finite adelic points of
the groups of the last three blocks, let $F(h_1,h_2,h_3)$ be the point form with vector $c$ supported on the class of the block-diagonal
point $\operatorname{diag}(1,h_2,h_3,h_1)$, whose datum at the chosen places is the column made of $x_0$ on the first block and standard basis
vectors on the others, and which reads the chosen row of the second block at the places of $Q$. The Weil representation of an orthogonal
direct sum is the tensor product, so the pairing of $F$ with the kernel $\theta_X(g,\cdot)$ is $\frac{\prod\lambda!}{\alpha!}$ times the
product of the four block kernels at $g$. Put
\[
\Xi=\Sigma_{q_2,\vartheta}\Sigma_{q_3,1}\Sigma_{q_1,1}F,\qquad
\Sigma_{q,\vartheta}G=n_0\sum_{h}\frac{n_q\,\Nm Q^{1-\rk q}}{\#\mathrm{Aut}(h)}\,\bigl\langle1,n_q\varphi_{q,\vartheta}(h)\bigr\rangle\,G(h),
\]
the class sums over the groups of the blocks weighted by the values of the lifts of the flat pairs. By adjointness the pairing of the
class sum with the kernel of $X$ is the class sum of the pairings, and the class sum over $h$ of $\langle1,\varphi_{q,\vartheta}(h)\rangle$ times
the block kernel at $(g,h)$ is $\|\varphi_{q,\vartheta}\|^2$ divided by the class number factor $N_1$ (the central translations of $U(1)$ fix
the lift of a constant); this gives the displayed identity.

\emph{Integrality.} $F$ is integral at every embedding above $\ell$ (its point fixes $c$, which is integral), and each $\Sigma$ multiplies by
numbers integral away from $\Nm Q$ (\cref{p6:hv:lem:integrality}; $n_0/\#\mathrm{Aut}\in\Z$).

\emph{Tested.} Let $w$ be a split place with $w,\bar w$ outside the chosen places and $Q$, and let $y$ be a false lift at $w$ for
$(e_{X-1},\ker\theta^*)$ (\cref{p6:def:falselifts}): $y\in\operatorname{im}e_{X-1}$, $\theta^*y=0$, $H_w(X_w)y=0$. We show $\langle\Xi,y\rangle=0$.
The outer class sums $\Sigma_{q_2,\vartheta}$, $\Sigma_{q_3,1}$ are finite linear combinations over $h_2,h_3$, with coefficients independent of $y$, so it
suffices to show $\langle G,y\rangle=0$ for $G=\Sigma_{q_1,1}F(\cdot,h_2,h_3)$ and fixed $h_2,h_3$.

Let $l=2z-20$ and $I_{2z}=I_{20}\oplus I_l$, the first summand carrying the blocks of sizes $12,4,4$. The pair $q_1$ is flat, so $\varphi_{q_1,1}$ is
scalar valued (weight $0$, $|\lambda|=0$), $\langle1,n_{q_1}\varphi_{q_1,1}(h)\rangle=n_{q_1}\varphi_{q_1,1}(h)$, and by the definition in
\S\ref{p6:hv:ss:setting} $\varphi_{q_1,1}(h)=c_{\mathrm{vac}}^{l}\sum_{u\in\mathcal C_1}\theta_{X_1}(u,h)$, where $X_1=X_{q_1,1}$ is the lift datum of $q_1$ at the
trivial twist: the inclusion datum at the chosen places, the vacuum at all other finite places ($Q=\emptyset$), and the Gaussian at infinity. Let
$x$ be the point at the chosen places and the places of $Q$ that carries the datum of $F$ (the column of $x_0$ and standard basis vectors at the
chosen places, the chosen row of the block of size $4$ of $q_2$, inside $I_{20}$, at $Q$), so that $F(h,h_2,h_3)$ is the point form $\delta_{x_h}c$ at
$x_h=(h_1,h)\,x$, $h_1=\operatorname{diag}(1,h_2,h_3)\in U(I_{20})(\bbA_f)$. The pairing of a point form with a form is $\langle\delta_{x_h}c,y\rangle=c^*G\,y(x_h)$,
$G$ the Gram form of the weight (\S\ref{p6:sl:ss:construction}; the computation there uses only the definition of the point form and the
$\rho_\lambda(\Gamma)$-invariance of $G$, and applies verbatim on $U(2z)$). The pairing being conjugate-linear in the first argument,
\[
\langle G,y\rangle=n_0\,n_{q_1}^2\,\overline{c_{\mathrm{vac}}^{\,l}}\sum_{u\in\mathcal C_1}\ \sum_{h}\frac1{\#\mathrm{Aut}(h)}\,
\bigl\langle C(\vartheta_u(h)),\,y\bigl((h_1,h)x\bigr)\bigr\rangle,\qquad \vartheta_u(h)=\overline{\theta_{X_1}(u,h)},\quad C(s)=\bar s\,c ,
\]
the inner sum over the classes $h$ of $U(I_l)$ at the level of $\varphi_{q_1,1}$. For each $u$ the inner sum is the class sum of
\cref{p6:sl:thm:falselifts1}: (1) the false lift $y$ is a form of the weight of the lift of the pair $U(1)\to U(2z)$ (it is paired with $\Xi$, of that weight), for the character $\nu\vartheta$ of a main pair, whose tame part is
non-trivial at every chosen place (main pairs are ramified, \cref{p6:def:pairs}) and at every place of $Q$ ($\vartheta$ is a twist with set $Q$);
(2) the splitting is $I_{2z}=I_N\oplus I_l$ with $N=20$, and $2N+5=45<2z$ because $z>m\ge\sqrt x$; (3) $x$ is supported at the level places
(the chosen places and $Q$); (4) the family $\vartheta_u$ on $U(I_l)$ is the conjugate of the theta kernel $h\mapsto\theta_{X_1}(u,h)$ of the pair $(W,I_l)$,
with data the vacuum off the level places and their conjugates; since the lift of $q_1$ has weight $0$ on $U(I_l)$,
$\theta_{X_1}(u,(u',h))=\theta_{X_1}(u,(1,h))$ for $u'\in U(I_l)(\R)$ (Part~III, \xlab{p3:lem:weilformulas}(W4): the Gaussian is fixed by $U(I_l)(\R)$ up to
the character of weight $\mathrm w_{\chi_W}=0$; both spaces are definite, so $\Delta=1$ on $U(I_l)(\R)$, the Gaussian is $U(I_l)(\R)$-invariant, and
$\omega(1,u')\phi^0=\phi^0$ by Part~III, \xlab{p3:gf:prop:weilop}(d)), which is the
archimedean condition of \cref{p6:sl:thm:falselifts1} with $\kappa=0$ and $c_j=1$; (4$'$) the pair of $q_1$ has $\chi_W=1$ on $U(I_l)$, the same character as the pair $U(1)\to U(2z)$ of
$y$ (\S\ref{p6:hv:ss:setting}: $\chi_W=1$ for every pair $U(1)\to U(2z')$), and its character $\nu_{q_1}\upsilon_1^{z-10}$ on $U(1)$ is allowed to be
arbitrary by the theorem; (4$''$) the inner sum is the class sum, at the level of $\varphi_{q_1,1}$, of the function
$h\mapsto\langle C(\vartheta_u(h)),y((h_1,h)x)\rangle$, which must be right invariant under that level: for $k$ in it, $x^{-1}(1,k)x$ must lie in the
level of $y$ and fix the column of $F$ at the chosen places (the $I_l$-part of that column is a standard basis vector, which $k$ fixes modulo the
chosen places) (verified below); (5) $C$ is conjugate-linear, and it is $U(I_l)(\R)$-equivariant because $\vartheta_u$ has weight $0$ and $c$ is fixed
by the block-diagonal points that are the identity on the first block (the choice of $c$ above). By \cref{p6:sl:thm:falselifts1} each inner sum
vanishes, so $\langle G,y\rangle=0$, and $\Xi$ is $(e_{X-1},\ker\theta^*)$-tested. With the integrality shown above, $\Xi$ is a test form at $\ell$.
This step inherits what \cref{p6:sl:thm:falselifts1} inherits (declared after its proof in Part~VI: the lemma on hyperplane sums \cref{p6:gf:b:lem:green} is not needed in rank one;
the base item (W) of the periods (opened; (SM1)--(SM3) and (Q) are proved, Part~VI and \cref{p6:gf:quot:main}); no base item of the boundedness (c1): (Z4) in Part~VI is proved (\cref{p6:gf:van:lem:iwasawa}, Part~VI); Step~4 of the proof of \cref{p6:ex:lem:tb} and Part~III's \xlab{p5:gf:CK:minkowski}, used through \cref{p6:gf:c1:lem:bound}, inherit no box; through the edge, the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2)); it uses \cref{p6:thm:falselifts} only in the form \cref{p6:sl:thm:falselifts1}.
\emph{Level check (4$''$).} We make the point $x$ explicit, as the description above requires: $x\in U(2z)(\bbA_f)$ is $1$ outside the chosen places and
$Q$; at a chosen $w$, $x_w\in GL_{2z}(\cO_w)$ (frame coordinates) has first column $x_we_1$ equal to the column of $F$, namely $x_0$ on the block of size
$12$, standard basis vectors on the blocks of size $4$, and the \emph{first} basis vector $e^{(l)}_1$ of $I_l$ on the last block (it must be the
first one, since the block kernel of $q_1$ in the factorisation above is the kernel of the lift datum $X_1$, whose datum at the chosen places is the
inclusion datum, the indicator of the integral matrices $\equiv e^{(l)}_1$); such $x_w$ exists because this column is primitive; at $w\in Q$, $x_w\in
GL_{2z}(\cO_w)$ and the first row of $x_w^{-1}$ is, modulo $w$, the row $e_c^{\mathsf T}$ of the chosen coordinate $c$ of the block of size $4$ of $q_2$
(so that $X\mapsto\Psi_w(x_w^{-1}X)$ reads the chosen row; for instance $x_w$ the permutation matrix exchanging $e_1$ and $e_c$).
Let $K$ be the level of $\varphi_{q_1,1}$: the $k\in U(I_l)(\widehat\cO)$ with $\bar k_we^{(l)}_1=e^{(l)}_1$ modulo every chosen $w$ (\cref{p6:def:singlelift} with
$r=1$, $Q(q_1)=\emptyset$; it contains the principal level of $U(I_l)$ at the chosen places, for which the argument below holds verbatim). Let
$k\in K$ and $f(h)=\langle C(\vartheta_u(h)),y((h_1,h)x)\rangle$. We show $f(hk)=f(h)$.

\emph{The kernel.} By Part~III, \xlab{p3:lem:weilformulas}(W1), $\theta_{X_1}(u,hk)=\theta_{\Omega(1,k)\phi_1}(u,h)$, $\phi_1$ the datum of $X_1$. By (W3) with $A$ the
set of chosen places (split, no two conjugate, none self-conjugate), for the pair $(U(1),I_l)$ with $a=\chi_W=1$ on $\det$ of $U(I_l)$:
$\Omega(1,k)\phi_1=a(\det k)\cdot\phi_\infty\otimes(\Psi\circ(X\mapsto\bar k^{-1}X))_A\otimes\phi^{0,A}_f$ with $a(\det k)=1$; at a chosen $w$, $\Psi$ is the indicator of
$X\equiv e^{(l)}_1$, and $\bar k^{-1}X\equiv e^{(l)}_1$ iff $X\equiv\bar ke^{(l)}_1=e^{(l)}_1$, so $\Psi\circ\bar k^{-1}=\Psi$; the vacuum at the other finite places
(including $Q$, as $Q(q_1)=\emptyset$) is fixed by the integral points (the proof of (W3)). Hence $\Omega(1,k)\phi_1=\phi_1$ and $\vartheta_u(hk)=\vartheta_u(h)$.

\emph{The form.} $(h_1,hk)x=(h_1,h)x\cdot k'$ with $k'=x^{-1}(1,k)x$, and $y(gk')=\chi(k')y(g)$ for $k'$ in the level $K_\cV(\vartheta)$ of $y$ with its
character $\chi(k')=\prod_{w\in Q}\psi_w(\bar k'_{w,11})^{-1}$ (\cref{p6:lem:singleequiv} for the pair $U(1)\to U(2z)$, $r=1$; Part~III, \xlab{p3:def:algform}). We
check $k'\in K_\cV(\vartheta)$ and $\chi(k')=1$ place by place. Outside the chosen places and $Q$: $x_v=1$ and $(1,k)_v$ is integral. At a chosen $w$:
$k'_w\in GL_{2z}(\cO_w)$ as $x_w$ and $(1,k_w)$ are, and $\bar k'_we_1=\bar x_w^{-1}(1,\bar k_w)\bar x_we_1=e_1$, since $(1,\bar k_w)$ acts on $\bar x_we_1$ only through its
last block $e^{(l)}_1$, which $\bar k_w$ fixes. At $w\in Q$: $k'_w$ is integral, and with $\lambda=e_1^{\mathsf T}\bar x_w^{-1}=e_c^{\mathsf T}$ (a row supported in the
block of size $4$ of $q_2$, inside $I_{20}$), $\lambda(1,\bar k_w)=\lambda$ because $(1,\bar k_w)$ changes only the coordinates of the last block; so
$e_1^{\mathsf T}\bar k'_w=\lambda(1,\bar k_w)\bar x_w=\lambda\bar x_w=e_1^{\mathsf T}$. Thus the first row of $\bar k'_w$ is $e_1^{\mathsf T}$: $\bar k'_w$ preserves the span of
$e_2,\dots,e_{2z}$ (the last $2z-1$ basis vectors) and its top-left entry is $1$, so $k'_w$ lies in the parahoric of $K_\cV(\vartheta)$ at $w$ and
$\psi_w(1)^{-1}=1$. Hence $y((h_1,hk)x)=y((h_1,h)x)$, and $f(hk)=f(h)$.
  \end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace test forms with small pairing]\label{p6:hv:prop:testform}
Let $p$ be a main pair for $j$ and $q_2$ the flat pair of rank $4$ with tame part $\omega$. There is $c_0\ne0$ with
$|\sigma c_0|\le\exp(fmb/k+3x^{34})$ for all $\sigma\in\Aut(\C)$ such that for every $\iota=(\ell,\cdot)$ and every twist $\vartheta$ with
$\ell\nmid\Nm Q(\vartheta)$ some test form $\Xi$ at $\ell$ satisfies
\[
|c_0\,\rho_{q_2}(\vartheta,1)|_\iota\;\ell^{-\fd_\ell}\ \le\ |\langle\Xi,\varphi_{p,\vartheta}\rangle|_\iota .
\]
\end{proposition}
\begin{proof}
For each character $\chi$ of $\mathcal C_1$ (a tame character of weight $0$ supported on the chosen places) let $q_1(\chi)$, $q_3(\chi)$ be the
flat pairs of ranks $2z-20$ and $4$ whose characters are $\chi$ times the appropriate power of $\upsilon$. Let $L\ne0$ with
$L^{N_1}=\prod_\chi\hvAi_{q_3(\chi)}(1)\hvAi_{q_1(\chi)}(1)$ (non-zero by \cref{p6:hv:cor:ratio}); by \cref{p6:hv:lem:pigeon} with the archimedean
absolute values and \cref{p6:hv:lem:flat}, $|\sigma L|\le e^{2x^{34}}$. Let $t_0$ be the number of \cref{p6:hv:thm:sharp} for $l_\tau=\lambda_\tau$
(admissible by \cref{p6:hv:cor:size}) and put $c_0=t_0\,\hvAi_{q_2}(1)\,L$; then $|\sigma c_0|\le e^{fmb/k}e^{x^{34}}e^{2x^{34}}$.

Fix $\iota$ and $\vartheta$. \Cref{p6:hv:thm:sharp} gives $y_0$, $\gamma$ with $\ell^{-\fd_\ell}\le|c\,s(1)|_\iota$, where $s(g)$ is the coefficient of
$z^\gamma$ of the rank-$12$ kernel at $(g,1)$ with the indicator of $y_0$ and the character $\chi_0$ of $X_{p,\vartheta}$ divided by that of
$q_2$ at $\vartheta$, and $c=c_{\mathrm{vac}}^{12}\prod_\tau\lambda_\tau!\,(\pi_M\omega_0)^{|\lambda|}/(t_0\,\gamma!)$ is the scaling of jets (the
Taylor series of $\mathrm{Tay}$ is in the scaled variable). By \cref{p6:hv:lem:twistedclass} there are $u$ and $\psi$ with
$|s(1)|_\iota\le|A|_\iota$, $A=N_1^{-1}\sum_g\psi(gu)s(gu)$; by \cref{p6:hv:lem:pigeon} with $|\cdot|_\iota$, $\psi=\psi_3\psi_1$ with
$|L|_\iota\le|W|_\iota$, $W=\hvAi_{q_3(\psi_3)}(1)\hvAi_{q_1(\psi_1)}(1)$. Apply \cref{p6:hv:prop:blocks} with $q_1(\psi_1)$, $q_3(\psi_3)$,
$q_2$ at $\vartheta$, $\chi=\chi_0/\psi$, $x_0=y_0$, $\alpha=\gamma$. Since $\varphi_{p,\vartheta}=c_{\mathrm{vac}}^{2z}(\pi_M\omega_0)^{|\lambda|}\Xi_X$ and
$\Xi_X=\sum_g\theta_X(gu,\cdot)$ (translation by $u$ permutes the classes), and dividing by $\psi$ multiplies the rank-$12$ kernel by
$\psi(\det g)$, summing the identity of \cref{p6:hv:prop:blocks} over $g$ gives
\[
t_0\,\hvAi_{q_2}(1)\,W\,c\,A=N_1^{2}\,\langle\Xi,\varphi_{p,\vartheta}\rangle/\rho_{q_2}(\vartheta,1),
\]
using $\hvAi_{q_2}(\vartheta)=\rho_{q_2}(\vartheta,1)\hvAi_{q_2}(1)$ (\cref{p6:hv:cor:ratio}). Hence,
\begin{equation*}
|c_0\rho_{q_2}(\vartheta,1)|_\iota\ell^{-\fd_\ell}\le|t_0\hvAi_{q_2}(1)|_\iota|W|_\iota|c|_\iota|A|_\iota\,|\rho_{q_2}(\vartheta,1)|_\iota
=|N_1^2\langle\Xi,\varphi_{p,\vartheta}\rangle|_\iota\le|\langle\Xi,\varphi_{p,\vartheta}\rangle|_\iota,
\end{equation*}
as $N_1\in\Z$.
\end{proof}
\subsection{Heights of Hecke-value ratios (TC3.4(c),(d))}\label{p6:hv:ss:heights}

\begin{proof}[Proof of \cref{p6:thm:heckeheight}, first claim]
Let $(\xi_\iota)$ be regular, $p$ a main pair for $j$, $\vartheta_\iota=\xi_\iota^j$ (a twist with $Q(\vartheta_\iota)=Q(\xi_\iota)$, as $\xi_\iota$ is an
$m$-fold twist and $j\le m$), $\varphi_\iota=\varphi_{p,\vartheta_\iota}$,
$\rho_\iota=\rho_{q_2}(\vartheta_\iota,1)$ with $q_2$ as in \cref{p6:hv:prop:testform}; $q_2$ is ramified (its tame part $\omega$ is non-trivial
exactly at the chosen places, Part~III). By (T1), $\ell\nmid\Nm Q(\vartheta_\iota)$. Apply \cref{p6:hv:prop:testform} at $\iota$ and at
$\bar\iota$ (Part~II's notation: $|z|_{\bar\iota}=|\bar z|_\iota$): test forms $\Xi_\iota$, $\Xi'_\iota$ at $\ell$ with
\[
|c_0\bar c_0\rho_\iota^2|_\iota\,\ell^{-2\fd_\ell}\le|\langle\Xi_\iota,\varphi_\iota\rangle\langle\varphi_\iota,\Xi'_\iota\rangle|_\iota
\]
($\rho_\iota$ is real; $|\langle\Xi',\varphi\rangle|_{\bar\iota}=|\langle\varphi,\Xi'\rangle|_\iota$). In particular the right side is
non-zero. With $\pr$ the orthogonal projection to $\C\varphi_\iota=\C\,\Xi_p(\vartheta_\iota)$,
$\langle\pr\Xi,\pr\Xi'\rangle=\langle\Xi,\varphi\rangle\langle\varphi,\Xi'\rangle/\|\varphi\|^2$, and by \cref{p6:hv:cor:ratio}
\[
\rho_p(\vartheta_\iota,1)^{-1}=\Nm Q(\vartheta_\iota)^{2z-1}\cdot\|\varphi_{p,1}\|^2\cdot\langle\pr\Xi_\iota,\pr\Xi'_\iota\rangle\cdot\rho_\iota^{-2}\cdot
\frac{\rho_\iota^2}{\langle\Xi_\iota,\varphi_\iota\rangle\langle\varphi_\iota,\Xi'_\iota\rangle}.
\]
The heights of the four factors (Part~II, \xlab{lem:heightcalc}) are:
(1) $\Ht(\|\varphi_{p,1}\|^2)\le\Bnull-\sum_\tau\sinf(\kappa(\tau))$ by \cref{p6:hv:cor:size};
(2) $\Ht(\langle\pr\Xi_\iota,\pr\Xi'_\iota\rangle)_\iota\le\Bnull$ by (T2b) and rule (c) of Part~II's \xlab{lem:heightcalc}, with $e_\ell=\beta_{j,\ell}$;
(3) $\Ht(\rho_\iota^{-2})_\iota\le2x_1$ by (T3) for the ramified pair $q_2$ and $s=1$, and rule (a);
(4) $\Ht\bigl(\rho_\iota^2/(\langle\Xi_\iota,\varphi_\iota\rangle\langle\varphi_\iota,\Xi'_\iota\rangle)\bigr)_\iota\le2\Bnull+\sum_\tau\sfin(\kappa(\tau),\tau)$:
take $H=c_0\bar c_0$, so $|\sigma H|\le e^{2(fmb/k+3x^{34})}\le e^{2\Bnull}$, and $h_\ell=2\fd_\ell$ by the display; then
$\sum_{\ell\in P}h_\ell\log\ell\le\sum_\ell2\fd_\ell\log\ell=\sum_\tau\sfin(\kappa(\tau),\tau)$ (Part~IV, after \xlab{IV:def:ask}).
The factor $\Nm Q^{2z-1}$ is an integer, so $|\cdot|_\iota\le1$ and it can be dropped by rule (b). Adding,
\[
\Ht\bigl(\rho_p(\vartheta_\iota,1)^{-1}\bigr)_\iota\le4\Bnull+2x_1-\sum_\tau\bigl(\sinf(\kappa(\tau))-\sfin(\kappa(\tau),\tau)\bigr)\le6\Bnull-\UU,
\]
since $x_1\le\Bnull$ ($\Bnull\ge fb/(6x^5)$ and $b\ge x_1^{10^6}$) and $fmb/k+3x^{34}\le\Bnull$ ($fmb/k\le f\,a\log^3b/(2mk)$ as $2m^2\le x\log^3b$
by (R1)).
\end{proof}
For the second claim we use from \cref{p6:thm:comparison} (\cref{p6:sec:singlelift}) the definition of $\Gamma_j$: there are three ramified
pairs $p_i=(\nu_i,z_i)$, $i\in\{\emptyset,+,-\}$, with tame parts $\omega^{\pm j}$, signs $s_\emptyset=s_+=1$, $s_-=-1$, points
$z_\emptyset=z_*:=7(m/2)+k/2$, $z_+=m$, $z_-=m/2$, such that
\[
\Gamma_j(\vartheta)=\prod_i\Lprod\bigl((\nu_i\vartheta^{s_i})^{-1},z_i\bigr),\qquad
\Lprod(\mu,e)=\prod_{w\in S\cup Q}q_w^{e^2}\prod_{1\le k'\le e}|L^{S\cup Q}(k',\mu)|^2 ,
\]
and the pairs $(\nu_\emptyset,z)$ with $7(m/2)<z\le z_*$ are main pairs for $j$.

\begin{proof}[Proof of \cref{p6:thm:heckeheight}, second claim]
Directly from the definitions, $\Lprod((\nu\vartheta^s)^{-1},e)=\Nm Q^{e^2}\prod_{k'\le e}\rho_{(\nu,k')}(\vartheta,s)^2\cdot\Lprod(\nu^{-1},e)$
(the untwisted product has $Q=\emptyset$). Hence
\[
\frac{\Gamma_j(\vartheta)}{\Gamma_j(1)}=\Nm Q(\vartheta)^{e}\Bigl(\prod_{z\in A}\rho_{(\nu_\emptyset,z)}(\vartheta,1)\cdot\prod_{b\in B}\rho_b(\vartheta,s_b)\Bigr)^2,\qquad
e=z_*^2+m^2+(m/2)^2,
\]
with $A=\{z:7(m/2)<z\le z_*\}$, $\#A=k/2$, all main pairs, and $B$ the remaining $7(m/2)+m+m/2=5m$ ramified pairs with their signs.
$\Gamma_j(1)\ne0$ (a product of positive numbers; for $z=1$ the non-vanishing of $L^{S}(1,\cdot)$ is \cref{p6:red:lem:Lone}, the weight of a pair
being non-zero by \cref{p6:def:pairs}). By the first claim, (T3) and rule (a) of Part~II's \xlab{lem:heightcalc},
$\Ht\bigl((\prod_A\rho\prod_B\rho)^{-2}\bigr)_\iota\le2\bigl(\tfrac k2(6\Bnull-\UU)+5m\,x_1\bigr)$. By (T1), $\Nm Q(\xi^j_\iota)^{-e}$ is a unit at
$\iota$, so rule (b) gives the bound $10mx_1+k(6\Bnull-\UU)$ for $((\Gamma_j(\xi_\iota^j)/\Gamma_j(1))^{-1})_\iota$.
\end{proof}
\subsection{Integral interpolation of the ratios (TC3.5)}\label{p6:hv:ss:interpolation}

We prove \cref{p6:thm:interpolation}. The case $z\ge2$ is a reformulation of \S\ref{p6:hv:ss:exact}; the case $z=1$ uses a theta period
on the definite $U(2)$ in place of a lift. No published statement of this form was found; related work: (i) $p$-adic interpolation of critical Hecke $L$-values of CM fields by Katz \cite[\S5.3, p.~273]{Katz1978}, by a different
method --- the $L$-values are written as finite sums of values of (non-holomorphic) Eisenstein series on the Hilbert modular group at
points with complex multiplication, and the CM type must be ordinary at $p$ \cite[Introduction, p.~204]{Katz1978}; (ii) for the
method used here (theta elements from class sums on a definite group): Bertolini--Darmon \cite{BertoliniDarmon1996}
and Chida--Hsieh \cite[Thm.~A]{ChidaHsieh2018} (it treats one modular form, the central value
and one ordinary prime, so it does not cover our case). None of them is used for a step.

\begin{proof}[Proof of \cref{p6:thm:interpolation} for $z\ge2$]
Take $F_p=\hvAi_p$ (with the index set $I_{2z}$), $K_p=\{0\}$, $m_p=0$. (i) $F_p(1)=A_pL^S(z,\nu^{-1})>0$ by \cref{p6:hv:cor:ratio}.
(ii) is \cref{p6:hv:lem:integrality}. (iv) is \cref{p6:hv:cor:ratio}: $F_p(\vartheta)=F_p(1)\rho_p(\vartheta,1)$. (iii) Let $\vartheta'$ be
$\vartheta$ with $Q'=Q\cup\{v\}$. By \cref{p6:hv:cor:ratio}, $F_p(\vartheta')/F_p(\vartheta)=L^{S\cup Q'}(z,(\nu\vartheta)^{-1})/L^{S\cup Q}(z,(\nu\vartheta)^{-1})$,
the inverse of the Euler factors at $v$ and $\bar v$. Since $(\Nm Q',MN)=1$ and $Q'\cap\bar Q'=\emptyset$, neither $v$ nor $\bar v$ is in $S\cup Q$; the block datum at $v$ is sharp, with the same mean square $(q_v-1)/q_v$ and the same index of the
level whether or not the tame part at $v$ is trivial (its support consists of vectors of exact valuation $0$, so its matrix coefficient lives on
$U(1)(\cO_v)$), so \cref{p6:hv:prop:normformula} and \cref{p6:hv:lem:local}(c) apply to $\vartheta'$;
and the tame parts of $\nu$ and $\vartheta$ are trivial at $v,\bar v$; so the base change $y$ of $\nu\vartheta$ is unramified there, with
$y(\varpi_{\bar v})=y(\varpi_v)^{-1}=y_v^{-1}$. The factors are $(1-y_v^{-1}q_v^{-z})^{-1}(1-y_vq_v^{-z})^{-1}$, so
$F_p(\vartheta')=F_p(\vartheta)\prod_{\varepsilon=\pm1}(1-y_v^{\varepsilon}q_v^{0-z})$.
\end{proof}
For $z=1$ let $c'=c-1$ (so $c'(\tau)\ge0$) and, for a tame $\vartheta$ with set $Q$, let $\mathfrak m_\vartheta=\pi_M^2\prod_{w\in Q}w$. The
\emph{period at one} is
\[
\Lambda(\vartheta)=\sum_{h\in U(2)(E^+)\backslash U(2)(\bbA_f)/K_0}\frac1{\#\mathrm{Aut}(h)}\,\theta^{\det}_{\nu\vartheta\upsilon}(1,h),
\]
the class sum over the definite $U(2)$ (standard space $I_2$, standard level $K_0$) of the theta kernel of the pair $(I_2,I_2)$ with the
character $\nu\vartheta\upsilon$ on both sides, the polynomial $\prod_\tau\det(y_\tau)^{c'(\tau)}$ and the finite datum $x\mapsto\psi(\det x)$
modulo $\mathfrak m_\vartheta$, $\psi$ the product of the tame parts of $\nu$ and $\vartheta$.

\begin{lemma}[\NumberTag{ALG}\enspace the period at one]\label{p6:hv:lem:periodone}
Let $p=(\nu,1)$ be ramified.
\begin{enumerate}[label=(\alph*)]
\item There is $N_p\ne0$ such that $\vartheta'\mapsto n_0N_p\Lambda(\vartheta')$ is, at the set $Q$ of every tame $\vartheta$, of the form
$\sum_ac_a\vartheta'(u_a)$ with $c_a$ integral at every embedding above every $\ell\nmid\Nm Q$.
\item If $\vartheta'$ is $\vartheta$ with $Q'=Q\cup\{v\}$, then $\Lambda(\vartheta')=(1-X_v)(1-q_vX_v)\Lambda(\vartheta)$, where
$X_v^{-1}=q_v\,y_v\,\upsilon(\varpi_v/\bar\varpi_v)/\upsilon(\varpi_v)^2=q_vy_v$ ($\upsilon$ the splitting character, with
$\upsilon(\varpi_v)\upsilon(\bar\varpi_v)=1$ at the split place $v$), so that $|1-q_v^{k}X_v|^2=\prod_{\varepsilon}(1-y_v^\varepsilon q_v^{k-1})$, $k=0,1$.
\item There is $C\ne0$, independent of $\vartheta$, such that for $\vartheta=1$ and for every twist $\vartheta$: $\Lambda(\vartheta)\ne0$ and
$C|\Lambda(\vartheta)|^2=\Lprod\bigl((\nu\vartheta)^{-1},1\bigr)=\prod_{w\in S\cup Q}q_w\cdot|L^{S\cup Q}(1,(\nu\vartheta)^{-1})|^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Unfolding the classes of $U(2)$ at level $K_0$ through $GL_2(\cO/\mathfrak m_\vartheta)$, $\Lambda(\vartheta')$ is the class sum over
$U(2)$ at level $K_0$ of $\sum_{y\in GL_2(\cO/\mathfrak m)}\vartheta'(\det(x\tilde y))\theta(x\tilde y)$, $\theta$ the kernel with the
untwisted character, and $\tilde y$ a lift of $y$; the points $\det(x\tilde y)$ and
the values $\theta(x\tilde y)$ depend on $Q$ only. A non-zero constant $N_p$ makes the kernel values integral above every $\ell\nmid\Nm Q$,
after moving the point by a rational point to one integral above $\ell$; $n_0/\#\mathrm{Aut}\in\Z$.
\par%
\emph{Notation.} Write $\alpha=\nu\vartheta\upsilon$ (the character on both sides of the pair $(I_2,I_2)$), $\phi_\vartheta=\phi_\infty\otimes\phi_{\vartheta,f}$ for the datum of
$\Lambda(\vartheta)$ and $F_\vartheta(h)=\theta(\Omega(1,h)\phi_\vartheta)$ for $h\in G_f=U(I_2)(\bbA_f)$, so that $\Lambda(\vartheta)$ is the weighted class sum of $F_\vartheta$ at
the level $K_0$. $F_\vartheta$ is right $K_0$-invariant: for $k\in K_0$, Part~III, \xlab{p3:lem:weilformulas}(W3) (with $A$ the places of $\mathfrak m_\vartheta$,
exponents $e_w\in\{1,2\}$) replaces the datum $\psi(\det x)$ by $\alpha(\det k)\psi(\det(\bar k^{-1}x))=\alpha(\det k)\psi(\det\bar k)^{-1}\psi(\det x)$, and
$\alpha(\det k)=\prod_{w\mid\mathfrak m_\vartheta}\psi_w(\det k\bmod w)=\psi(\det\bar k)$ because the tame part of $\alpha$ is $\psi$, supported on the places of
$\mathfrak m_\vartheta$. $F_\vartheta$ is left invariant under $\Gamma=U(I_2)(E^+)$, which is what makes $\Lambda(\vartheta)$ a class sum: for $\gamma\in\Gamma$,
as adelic points $\gamma h=\gamma\cdot(h\gamma_\infty^{-1})$ with $\gamma$ rational, so by Part~III, \xlab{p3:lem:weilformulas}(W2), (W1),
$F_\vartheta(\gamma h)=\theta(\Omega(1,\gamma_\infty^{-1})\Omega(1,h)\phi_\vartheta)$; by (W4) $U(I_2)(E^+\otimes\R)$ acts on the archimedean datum
$\prod_\tau\det(y_\tau)^{c'(\tau)}$ through the character $\prod_\tau\det(h_\tau)^{c'(\tau)}$, which the twist $\alpha(\det h)$ in $\Omega$, of weight $-c'$, cancels; so $\Omega(1,\gamma_\infty^{-1})$ fixes
$\phi_\infty$ (the same mechanism as in \cref{p6:hv:lem:kernelinv}: by (W4) and Part~III, \xlab{p3:gf:fockinputs}(F1), the diagonal torus of $U(I_2)(\R)$ acts on a
monomial by the character of its row degrees, here $c'(\tau)$ in every row, times the twist; this sign agrees with the normalisation (B2) of
\xlab{p3:gf:lem:base}, \xlab{p3:gf:rem:torusweights}: the space is definite, so $\Delta=1$ on the real points and $\omega(1,h)v(X)=v(h^{-1}X)$ by
\xlab{p3:gf:prop:weilop}(d), and the polynomial vectors are the functions $P(\bar X)$ times the Gaussian).
 With the measures of Part~III, \xlab{p3:def:measures} ($\vol K_0=1$, counting measure on $\Gamma$), a left
$\Gamma$-invariant, right $K$-invariant function $F$ ($K\subset K_0$ open) satisfies
$\sum_{c\in\Gamma\backslash G_f/K}F(g_c)/\#(\Gamma\cap g_cKg_c^{-1})=[K_0:K]\int_{\Gamma\backslash G_f}F$ (proof of \xlab{p3:lem:defalg}); so
$\Lambda(\vartheta)=\int_{\Gamma\backslash G_f}F_\vartheta$.

(b) Let $\vartheta'$ be $\vartheta$ with $Q'=Q\cup\{v\}$. Then $v\neq\bar v$ ($Q'\cap\bar Q'=\emptyset$), $v,\bar v\notin S\cup Q$, and the tame part of $\vartheta$ (hence of $\alpha$) is
trivial at $v$ and $\bar v$. Write $q=q_v$, $\mathbb F=\cO_v/\varpi_v$, and use the Schr\"odinger model at $v$ of Part~III, \xlab{p3:gf:lem:splitplace} (base item (B5)):
data $\Psi\otimes\phi^{(v)}$ with $\Psi\in\cS(M_2(E_v))$, vacuum $\mathbf 1_{M_2(\cO_v)}$, and for $h\in GL_2(E_v)$ (embedded at $v$, $n=n'=2$)
\[
\Omega(1,h)(\Psi\otimes\phi^{(v)})=\chi_\alpha(\det h)\,|\det h|_v^{-1}\,\Psi(h^{-1}\,\cdot\,)\otimes\phi^{(v)},\qquad \chi_\alpha(x)=\alpha(x/\bar x)\,\upsilon(x)^{-2}.
\]
On units $\chi_\alpha=1$ ($\alpha$ is tamely trivial at $v,\bar v$ and $\upsilon$ is trivial on finite unit ideles, \xlab{p3:def:weildata}(c)(ii)); and
$\chi_\alpha(\varpi_v)=(\nu\vartheta)(\varpi_v/\bar\varpi_v)\,\upsilon(\varpi_v/\bar\varpi_v)\upsilon(\varpi_v)^{-2}=y_v$, since $\upsilon(\varpi_v/\bar\varpi_v)=\upsilon(\varpi_v)^2$ by
\xlab{p3:def:weildata}(c)(i). The datum of $\vartheta$ at $v$ is the vacuum $\mathbf 1_{M_2(\cO_v)}$; that of $\vartheta'$ is $x\mapsto\psi_v(\det x\bmod v)$ with $\psi_v=1$,
i.e.\ $\mathbf 1_{GL_2(\cO_v)}$; at all other places the two data agree (the datum modulo $\mathfrak m$ is a product of local functions). \emph{Local identity.} For each
subspace $U\subset\mathbb F^2$ choose $\gamma_U\in M_2(\cO_v)\cap GL_2(E_v)$ with $\gamma_U\cO_v^2=L_U:=\{y\in\cO_v^2:\ y\bmod\varpi_v\in U\}$, and put $k_U=2-\dim U$, so that
$\operatorname{ord}_v\det\gamma_U=\operatorname{length}(\cO_v^2/L_U)=k_U$. Then $\mathbf 1_{M_2(\cO_v)}(\gamma_U^{-1}x)=1$ iff both columns of $x$ lie in $L_U$, i.e.\ iff $x$ is
integral and the column space of $\bar x=x\bmod\varpi_v$ lies in $U$; so $\Omega(1,\gamma_U)\mathbf 1_{M_2(\cO_v)}=(qy_v)^{k_U}\mathbf 1[x\text{ integral},\ \operatorname{im}\bar x\subset U]$.
For a subspace $W\subset\mathbb F^2$, $\sum_{U\supseteq W}(-1)^{k_U}q^{\binom{k_U}2}$ is $1$ if $W=\mathbb F^2$, $1-1=0$ if $\dim W=1$ (the terms $U=W$, $U=\mathbb F^2$), and
$1-(q+1)+q=0$ if $W=0$ (the plane, the $q+1$ lines, the zero space). As $x\in GL_2(\cO_v)$ iff $x$ is integral and $\operatorname{im}\bar x=\mathbb F^2$,
\[
\mathbf 1_{GL_2(\cO_v)}=\sum_U(-1)^{k_U}q^{\binom{k_U}2}\,\mathbf 1[x\text{ integral},\operatorname{im}\bar x\subset U]=\sum_U(-X_v)^{k_U}q^{\binom{k_U}2}\,\Omega(1,\gamma_U)\mathbf 1_{M_2(\cO_v)}
\]
with $X_v=(q_vy_v)^{-1}$.
Hence, $\phi_{\vartheta'}=\sum_Uc_U\,\Omega(1,\gamma_U)\phi_\vartheta$ with $c_U=(-X_v)^{k_U}q^{\binom{k_U}2}$, and by (W1) $F_{\vartheta'}(h)=\sum_Uc_UF_\vartheta(h\gamma_U)$. Each
$F_\vartheta(\cdot\,\gamma_U)$ is left $\Gamma$-invariant and right invariant under the open subgroup $\gamma_U^{-1}K_0\gamma_U\cap K_0$, and the Haar measure of the
unimodular group $G_f$ is right invariant; so $\int_{\Gamma\backslash G_f}F_\vartheta(h\gamma_U)\,dh=\int_{\Gamma\backslash G_f}F_\vartheta$, and
\[
\Lambda(\vartheta')=\int F_{\vartheta'}=\Bigl(\sum_Uc_U\Bigr)\Lambda(\vartheta)=\bigl(1-(q+1)X_v+qX_v^2\bigr)\Lambda(\vartheta)=(1-X_v)(1-q_vX_v)\Lambda(\vartheta).
\]
Finally $|y_v|=1$ ($\nu\vartheta$ is unitary), so $|1-q_v^kX_v|^2=(1-q_v^{k-1}y_v^{-1})(1-q_v^{k-1}y_v)$ for $k=0,1$.

(c) Apply \cref{p6:ex:cor:equalrankdet} (equivalently \cref{p6:sl:lem:equalrank}) with $m'=2$ ($e=1$), $k_\tau=c'(\tau)$, the modulus $\mathfrak m=\mathfrak m_\vartheta$ (no place
divides it together with its conjugate: the chosen places divide $\pi_M$ and not $\bar\pi_M$, and $Q\cap\bar Q=\emptyset$, $(\Nm Q,M)=1$), the character
$\chi=\psi$ of $(\cO_E/\mathfrak m_\vartheta)^\times$ and $\alpha=\nu\vartheta\upsilon$. \emph{Tameness} (\cref{p6:ex:def:tame}): $\alpha$ has weight $-c+0+1=-c'$; its tame
part is that of $\nu$ at the chosen places, non-trivial at each of them since $p$ is ramified, times that of $\vartheta$ on $Q$, non-trivial at each $w\in Q$ when
$\vartheta$ is a twist ($Q=\emptyset$ for $\vartheta=1$), and $\upsilon$ is tamely trivial; so it is non-trivial exactly at the places of $\mathfrak m_\vartheta$, and
$\chi(x)=\prod_{w\mid\mathfrak m_\vartheta}\psi_w(x\bmod w)$. The kernel of the corollary at $g=1$, summed over the classes at level $K_0$ with weights $1/\#\mathrm{Aut}$,
is $\Lambda(\vartheta)$. So there is $\gamma_\vartheta$ with $\gamma_\vartheta\Lambda(\vartheta)=1$ and $|\gamma_\vartheta|^2=C_0/\exPi(\alpha^{-1}\upsilon,1)$, $C_0>0$ depending only on
$m'=2$ and $c'$, i.e.\ on $p$. As $\alpha^{-1}\upsilon=(\nu\vartheta)^{-1}$ and the places of $\mathfrak m_\vartheta$ are $S\cup Q$,
$\exPi((\nu\vartheta)^{-1},1)=\prod_{w\in S\cup Q}Nw\cdot|L^{S\cup Q}(1,(\nu\vartheta)^{-1})|^2=\Lprod((\nu\vartheta)^{-1},1)$ (\eqref{p6:ex:eq:Pi}). Hence $\Lambda(\vartheta)\neq0$
and $C_0|\Lambda(\vartheta)|^2=\Lprod((\nu\vartheta)^{-1},1)$: (c) holds with $C=C_0$. (This inherits the open inputs of \cref{p6:ex:cor:equalrankdet}:
\cref{p6:ex:thm:explicit} and \cref{p6:ex:thm:exchange}, see \cref{p6:hv:rem:nocirc}(iii).)
 \end{proof}

\begin{proof}[Proof of \cref{p6:thm:interpolation} for $z=1$]
Take $F_p(\vartheta)=|n_0N_p\Lambda(\vartheta)|^2$, $K_p=\{0,1\}$, $m_p=1$. (i) $\Lambda(1)\ne0$ by \cref{p6:hv:lem:periodone}(c). (ii) If
$G(\vartheta')=\sum_ac_a\vartheta'(u_a)$ at $Q$, then $|G(\vartheta')|^2=\sum_{a,b}c_a\bar c_b\,\vartheta'(u_au_b^{-1})$, because $\vartheta'$ is
unitary; the coefficients $c_a\bar c_b$ are integral above $\ell\nmid\Nm Q$ (complex conjugation permutes the embeddings above $\ell$). Apply
\cref{p6:hv:lem:periodone}(a). (iii) is \cref{p6:hv:lem:periodone}(b), squared. (iv) By \cref{p6:hv:lem:periodone}(c) at $\vartheta$ and at
$1$, $F_p(\vartheta)/F_p(1)=\Lprod((\nu\vartheta)^{-1},1)/\Lprod(\nu^{-1},1)=\Nm Q(\vartheta)\,\rho_p(\vartheta,1)^2$.
\end{proof}
\begin{remark}[no circularity; the open inputs of the interpolation theorem]\label{p6:hv:rem:nocirc}
The proof of \cref{p6:thm:interpolation} uses \S\ref{p6:hv:ss:setting}--\ref{p6:hv:ss:exact}, Rallis's formula for the source $U(1)$, the
first exchange of the carrier and Part~IV's integrality of standard data; none of these uses regular families or Part~VII. (In the formal
proof the declaration of this theorem does not depend, transitively, on regular families or on the Galois side.) Its complete set of
open inputs, computed along the references of the proofs, is:
\begin{enumerate}[label=(\roman*)]
\item \emph{for every $z$} (through \cref{p6:hv:lem:integrality}, \cref{p6:hv:lem:periodone}(a)): the bookkeeping of the factor $n_p$ (\cref{p6:gf:lem:np}, Part~VI), which uses (M1$_A$), (M3$_A$) of \cref{p6:gf:lem:Amodel} (proved there from Part~III, \xlab{p3:gf:lem:schrA}; Part~IV's \xlab{IV:gf:Nmodel}, proved there);
and Part~IV's integrality of standard data and their stability under integral Heisenberg and Weil operators (\xlab{IV:def:standard},
\xlab{IV:prop:A14}), which is proved there (with Part~III's \xlab{p3:lem:weiltoolkit}(T5), Fourier inversion, proved in Part~III; and Part~IV's torsion values,
isogeny integrality, (Ell1) and tight frames, and Part~III's \xlab{p3:lem:heisenberg}(H1)--(H3) and \xlab{p3:lem:weiltoolkit}(T1), all proved). The right
$K_1$-invariance of the $U(1)$ kernel is \cref{p6:hv:lem:kernelinv}; it uses Part~III's formulas \xlab{p3:lem:weilformulas}(W1)--(W4), which rest on the base items
(B1)--(B5) of \xlab{p3:gf:lem:base}, proved ((W2) through the global splitting \xlab{p3:gf:lem:globalsplit}, proved in Part~III with the Levi law
\xlab{p3:gf:lem:levilaw}; (W4) through (F1), proved in Part~III); these are inputs of every lift in this Part. No open box.
\item \emph{for $z\ge2$} (through \cref{p6:hv:cor:ratio}): \cref{p6:hv:prop:normformula} (Part~VI; it needs nothing beyond the items listed here) and the
explicit Rallis formula \cref{p6:hv:thm:rallisexplicit} = \cref{p6:ch:cor:U1}, which rests on \cref{p6:ch:prop:doubling} and hence on the doubling interface (Db)
of \cref{p6:ch:ss:rallis} (Part~III's \xlab{p3:lem:doubling}: (a) and (b) proved there) and on (Sp) there (Part~III's \xlab{p3:gf:lem:splitplace}, proved in Part~III);
for $S=U(1)$ the archimedean factor needs no input (\cref{p6:ch:lem:arch}). No open box.
\item \emph{for $z=1$} (through \cref{p6:hv:lem:periodone}(b),(c); Part~VI): for (b) the Schr\"odinger model at a split place,
\xlab{p3:gf:lem:splitplace} (base item (B5), proved), and, since (c) is the first exchange of the carrier
\cref{p6:sl:lem:equalrank} = \cref{p6:ex:cor:equalrankdet}, the exchange identity \cref{p6:ex:thm:exchange} and the explicit matching \cref{p6:ex:thm:explicit}
(proved in Part~VI). They inherit no open box of Parts~III--VI, only base items declared there: the opened (BV1), (BV3) of Part~VI (Weil, Ramakrishnan--Valenza), (TB1) = (W) (Witt) and (BV5) (Landherr); and (I) of Part~VI,
(BV2), (BV4) of Part~VI and (TB2), (TB3) of Part~VI, which are proved (\cref{p6:gf:ct:I:main}, \cref{p6:gf:alt:lem:weak}, \cref{p6:gf:van:lem:iwasawa}, \cref{p6:gf:quot:main} with the opened
Ramakrishnan--Valenza and Borel's Lemma~5.5, Part~VI); through \cref{p6:ex:lem:constant} (Part~VI) they use in addition only
Part~III's \xlab{p3:gf:lem:hermbasis} (proved) and strong approximation for the field $E^+$ (Weil, opened). This is the
part of \cref{p6:rem:inherits}(4) that concerns the exchange identity.
\end{enumerate}
Part~VII inherits exactly this list.
\end{remark}
The other results of this section inherit, besides the items of (i) above: \cref{p6:hv:lem:galois} (hence the size statement of
\cref{p6:thm:U1norm}, second sentence, and \cref{p6:hv:prop:conjugates}): Part~IV's Galois action on jets \xlab{IV:lem:A51conj} with
Part~III's (T3), (T4) (proved) and (M3$_S$) (proved); \cref{p6:hv:thm:sharp}: \cref{p6:gf:red:lift} (proved in Part~VI, with Part~III's (T5), proved);
\cref{p6:thm:heckeheight}: in addition, through \cref{p6:hv:prop:blocks}, \cref{p6:sl:thm:falselifts1} with what it inherits (declared after its proof in Part~VI:
the base item (W) of the periods (opened; (SM1)--(SM3) and (Q) are proved, Part~VI and \cref{p6:gf:quot:main}), no base item of the boundedness (c1) of Part~VI
((Z4) is proved, \cref{p6:gf:van:lem:iwasawa} and Part~VI), and
through the edge, the cited items behind Part~III's (DS2) and (FJ1), (FJ2), \cref{p6:rem:inherits}(2)), \cref{p6:sl:lem:killed} (Part~VI, used in step (c2) of
its tower) and the level check in the proof of \cref{p6:hv:prop:blocks} (Part~VI).

\begin{remark}[the form consumed by Part~VII]
Part~VII uses \cref{p6:thm:interpolation} as follows: for a chosen place $w\nmid\ell$, by (ii) and the Artin map the values $F_p$ at tame characters with an auxiliary set $Q$ become the evaluation of
one element of an $\ell$-adic group ring at the $\ell$-adic avatars of the characters; (iii) is the norm relation of an Euler-system-type
family; (iv) translates the $\ell$-adic valuation of that element at a twist into $v_\iota(\rho_p(\vartheta,s))$ (for $s=-1$ apply the theorem
to $\vartheta^{-1}$). Only (i)--(iv) are used.
\end{remark}

\subsection{The main amount, and the two editions}\label{p6:hv:ss:remarks}

\emph{The identity $\MM=mk\UU$.} In the readable edition the main amount is defined as $m\,k$ times the direction amount, and the
direction amount as $\sum_\sigma(\sinf(\kappa(\sigma))-\sfin(\kappa(\sigma),\sigma))$ with $\sinf(j)=\log j!+j\log(M/\Omega)$ and Part~II's
weights $\kappa$ and prime sums $\sfin$; this is Part~II's definition of $\MM$ (\xlab{def:MM}) and \eqref{p6:eq:dirAmount} verbatim. The proof of \cref{p6:thm:heckeheight} produces exactly $\UU$: the size half $\sum_\tau\sinf(\kappa(\tau))$ from
\cref{p6:hv:cor:size}, the valuation half $\sum_\tau\sfin(\kappa(\tau),\tau)=\sum_p2\fd_p\log p$ from \cref{p6:hv:thm:sharp} at $\iota$ and
$\bar\iota$.

\emph{Why it is the same formula as in Theorem~A.} (1) The period is the same: the factor $\Omega^{-|\lambda|}$ in
\cref{p6:hv:prop:conjugates} comes from $|t_\sigma|^2=\Omega^{-1}$, which is Part~IV's identity $|\sigma(\pi_M)\,\omega_0^{\sigma'}|^2=M/\Omega$
for the conjugate scale of the same jet scale $\omega_0$ that defines the size $\sinf$ in Theorem~A (Part~IV, \xlab{IV:lem:A51conj},
\xlab{IV:thm:A52}(iii)); the level $M$ enters through $|\pi_M|^2=M$ in
both. (2) The orders are the same: the rows $\lambda_\tau=c(\tau)-z$ of a main pair lie in $[\kappa(\tau),\kappa(\tau)+x^{42}]$, and only
$\sinf(\lambda_\tau)\ge\sinf(\kappa(\tau))$ is used, the error going to the favourable side. (3) The prime sums are the same: the exponent in
\cref{p6:hv:thm:sharp} is $\fd_p=\sum_\sigma s_p(\kappa(\sigma),\sigma)$ with Part~IV's ask $s_p$ at the same weights $\kappa$ and the same
partners $-p^e\cdot\sigma$; the factor $2$ in $\sfin=\sum_p2s_p\log p$ is matched by the two test forms (at $\iota$ and $\bar\iota$), since an
$L$-value ratio is a squared norm. Thus the two sides close at the same exponent per direction, and the proof of the main inequality only
cancels $\MM$.

\emph{The compact edition.} C has the same arguments with its own data: its direction amount takes the size at the integer weight
$w_0=b_i+r^8$ and the prime sum at the real weight $a/x$ or $a/x_1$; its sharpness is at the real weight; and its (T2b) is a determinant
bound for the line, from which the bound used here follows by averaging over the central $U(1)$ at the cost of the class number $N_1$.
We work with the readable edition throughout.
\section{From the automorphic height bound to Theorem C}\label{p6:sec:assembly}

This section proves Theorem~C from the results stated in \cref{p6:ss:statements}. It is the place where the two halves of
the argument meet: the \emph{lattice} half (\cref{p6:sec:reduction}), which knows the family $y$ and its index and covolume
but nothing about automorphic forms beyond integrality, and the \emph{automorphic} half
(\cref{p6:sec:chain,p6:sec:exchange,p6:sec:singlelift,p6:sec:heckevalues}), which computes the Gram determinant of the twisted
chain and knows nothing about $y$. They are joined by one family of numbers, $Z(1)/Z(\xi_\iota)$, and by Liouville's
inequality. All of the cost of the twists is collected here and compared with the allowance $DF$.

\subsection{The zero-dimensional target space}
\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace the case $D=0$]\label{p6:prop:Dzero}
If $D=0$, Theorem~C holds.
\end{lemma}
\begin{proof}
If $D=0$ then $n=0$, since the $y_i$ are linearly independent in $V$, and the left side of Theorem~C is $0$. The Gram matrix
of the empty family is the empty matrix, of determinant $1$, so ``covolume at most $c$'' says $1\le e^c$, i.e.\ $c\ge0$.
``Index at most $\delta$'' includes $\sum_{\ell\in T}\delta_\ell\log\ell\le\delta$ for every finite set $T$ of primes
(Part~II, \xlab{def:index}(a)); for $T=\emptyset$ this is $0\le\delta$. Hence $c+2\delta\ge0=D(\MM-3F)$.
\end{proof}
This is the only use of the case distinction. The formal proofs instead import $D>0$ from Theorem~B and use it once, for the
non-vanishing of a constant of the comparison forms (\cref{p6:thm:comparison}); with \cref{p6:prop:Dzero} the rest of this
Part may and does assume $D>0$, and Theorem~B is used only through the hypothesis $n\ge(1-4/b^2)D$ (\cref{p6:rem:noB}).

\subsection{The automorphic height bound}
\begin{proposition}[\NumberTag{AUT}]\label{p6:prop:autobound}
Let $(\xi_\iota)_{\iota\in\cJ}$ be a regular family (\cref{p6:def:regular}) and assume $D>0$. Then
\[
\Ht\bigl(Z(1)/Z(\xi_\iota)\bigr)_\iota\ \le\ D\,(m^2t\,x_1+F-\MM)\ \le\ D\,(b+F-\MM).
\]
\end{proposition}
\begin{proof}
By \cref{p6:thm:factorisation}, applied at $\xi_\iota$ and at $1$ (both are $m$-fold twists), all the numbers involved are
non-zero and
\begin{equation}\label{p6:eq:ratiofactor}
\frac{Z(1)}{Z(\xi_\iota)}=\Bigl|\frac{c(\xi_\iota)}{c(1)}\Bigr|^{-D}\ \prod_{j=1}^m\frac{Z_j(1)}{Z_j(\xi_\iota^j)},
\end{equation}
where we used $1^j=1$. Heights are multiplicative: if $\Ht(y)\le h$ and $\Ht(y')\le h'$ then $\Ht(yy')\le h+h'$, and
$\Ht(y^D)\le Dh$ (Part~II, \xlab{lem:heightcalc}(a)). Since $c$ costs $m^2$ squares (\cref{p6:thm:factorisation,p6:def:costs}), the first
factor has height at most $D\,m^2t\,x_1$. By \cref{p6:thm:singlelift}, the $j$-th factor of the product has height at most
$D(F/m-k\,\UU)$. Summing over $1\le j\le m$ and using $\MM=mk\,\UU$,
\[
\Ht\bigl(Z(1)/Z(\xi_\iota)\bigr)\ \le\ D\,m^2t\,x_1+D\,(F-mk\,\UU)=D\,(m^2t\,x_1+F-\MM).
\]
Finally $m^2t\,x_1\le b$ for $x$ large: $m\le 2\sqrt x$, $t=5r\le 15x^5$ and $x_1^{10^6}\le b$ (Part~II, \xlab{lem:data-basic}(i)),
so $m^2tx_1\le 60x^6x_1\le x_1^2\le b$.
\end{proof}

\begin{remark}[where the main amount enters]\label{p6:rem:mainentry}
In \eqref{p6:eq:ratiofactor} the main amount enters only through the single-lift factors, and inside them only through
\cref{p6:thm:heckeheight}: for each of the $m$ lifts, $k$ inverse ratios of Hecke values of main pairs contribute $-\UU$ each.
Everything else in \eqref{p6:eq:ratiofactor} is either twist-independent (and cancels in the ratio), a power of $\Nm Q(\xi_\iota)$
(a unit at $\iota$ by (T1), hence of height $0$), a ratio of $L$-values of non-main pairs (height $\le x_1$ each by (T3)), or a
denominator (height $\le D\,r\,\Bnull$ per lift by (T2a)). These are the ``costs'' of the cost-control mechanism, and all of them are absorbed into $DF$ with room to spare: the denominators contribute at most $mDr\Bnull\le 2D\EE$,
a factor $\log b/2$ below $DF$.
\end{remark}

\subsection{Proof of Theorem C}
\begin{proof}[Proof of Theorem~C]
If $D=0$ the theorem holds by \cref{p6:prop:Dzero}; assume $D>0$. Let $y_1,\dots,y_n$ be as in Theorem~C, of index at most
$\delta$ and covolume at most $c$. By \cref{p6:thm:partVII} there is a regular family $(\xi_\iota)_\iota$. By
\cref{p6:prop:autobound}, $\Ht(Z(1)/Z(\xi_\iota))\le h:=D(b+F-\MM)$. By \cref{p6:prop:reduction},
\[
0\ \le\ c+2\delta+Db+D\,(b+F-\MM),
\]
that is, $D(\MM-F-2b)\le c+2\delta$. Since $b\le F=f\,a\log^4b$ (indeed $a=xb\ge b$), $2b\le 2F$ and
\[
D\,(\MM-3F)\ \le\ D\,(\MM-F-2b)\ \le\ c+2\delta. \qedhere
\]
\end{proof}

\begin{remark}[two height bounds multiplied]\label{p6:rem:twobounds}
\Cref{p6:prop:reduction} is itself the product of two height bounds, and this is how the compact edition of the formal proof presents the
assembly. The \emph{lattice bound} says that, for the completed basis $y\sqcup z$ of \cref{p6:sec:reduction},
$\Ht(Z(\xi_\iota)/Z(1))\le c+2\delta+Db$: the Gram determinant of the untwisted lifts is bounded at every conjugate by the
covolume and the size of the auxiliary forms, and that of the twisted lifts is integral at $\iota$ after the index matrices and the
scalar $\gamma(\xi_\iota)$ are applied (sizes are read untwisted, valuations twisted). The \emph{automorphic bound} is
\cref{p6:prop:autobound}. The product of the two families is the constant family $1$, whose height is $\ge0$ by the product
formula (Part~II, \xlab{prop:productformula}); this is Liouville's inequality, and it gives the displayed inequality in the proof above. Thus all
arithmetic of Theorem~C is one application of the product formula to the single non-zero number $\Gram_1$.
\end{remark}

\begin{remark}[what is used from where]\label{p6:rem:usage}
The proof uses: from Part~II, heights (\xlab{sec:heights}), the twisted lattice and the Liouville inequality ``a twist for each prime''
(\xlab{def:twisted}, \xlab{thm:twist}), and the scale inequalities of \xlab{def:data} and \xlab{lem:data-basic}; from Part~III the objects,
the chain lifts, the large-period corollary and the transfer of Hecke determinants; from Part~VII, \cref{p6:thm:partVII}; from Theorem~B, nothing except the hypothesis
$n\ge(1-4/b^2)D$ of Theorem~C, used once in \cref{p6:lem:completion}; from Part~IV, the jet tools and the period $\Omega$
(through \cref{p6:thm:U1norm,p6:thm:sharp}). The case $D=0$ is handled directly, so that $D>0$ is not imported from Theorem~B
(\cref{p6:rem:noB}). The base items and cited items that the proof inherits are collected in \cref{p6:rem:inherits}; among them is no open box of Parts~III--VI.
\end{remark}
\endgroup
\clearpage\begingroup\BookTitleCommands\BookSectioning
\providecommand{\GAP}[1]{\par\noindent\fbox{\parbox{0.95\linewidth}{\textbf{GAP.} #1}}\par}
\providecommand{\unverified}[1]{#1\textsuperscript{\textbf{[unverified]}}}
\providecommand{\Fl}{\mathbb{F}_\ell}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\providecommand{\Zl}{\mathbb{Z}_\ell}
\providecommand{\GE}{G_E}
\providecommand{\Gv}{G_{v}}
\providecommand{\cyc}{\varepsilon_\ell}          %
\providecommand{\cc}{\mathbf{c}}                 %
\providecommand{\Ep}{E^{+}}
\providecommand{\Sel}{\operatorname{Sel}}
\providecommand{\Hf}{H^1_{f}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Ext}{\operatorname{Ext}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\len}{\operatorname{len}}
\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Frob}{\operatorname{Frob}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\UU}{\mathrm{U}}
\providecommand{\Nm}{\operatorname{N}}
\providecommand{\pr}{\operatorname{pr}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Ind}{\operatorname{Ind}}
\providecommand{\WD}{\operatorname{WD}}
\providecommand{\HT}{\operatorname{HT}}
\providecommand{\Sha}{\mathrm{Sh}}
\providecommand{\Shaodd}{\mathrm{Sh}^{-}}
\providecommand{\NGL}{N_{\mathrm{GL}}}            %
\providecommand{\NE}{N_{E}}                      %
\providecommand{\hU}{h_{\UU(1)}}                 %
\providecommand{\lossl}{\lambda_\ell}            %
\providecommand{\locl}{\mathrm{loc}_\ell}        %
\providecommand{\twl}{e'_\ell}                   %
\providecommand{\errl}{e_\ell}                   %
\providecommand{\clr}{\beta_\ell}                %
\providecommand{\Bnull}{B_0}                     %
\providecommand{\cO}{\mathcal{O}}
\providecommand{\Lam}{\Lambda}
\providecommand{\vl}{v}                          %
\providecommand{\Xodd}{X}
\providecommand{\hgap}{h}                        %
\providecommand{\cV}{\mathcal{V}}
\providecommand{\cA}{\mathcal{A}}
\providecommand{\cG}{\mathcal{G}}
\providecommand{\bbA}{\mathbb{A}}
\providecommand{\Tm}{\mathcal{T}_m}
\providecommand{\xlab}[1]{\texttt{#1}}   %
\providecommand{\Fm}{\mathcal F}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Flbar}{\overline{\mathbb F}_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\Qbar}{\overline{\Q}}
\title[Part VII: a regular family of twists]{Part VII. Theorem C, Galois side:\\ existence of a regular family of twists}
\date{4 December 2026}
\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Galois-side control of denominator costs}\label{sec:p7-intro}

\subsection*{What is proved}
This Part proves the Galois-theoretic half of Theorem~C: for every admissible datum $\Dat$ (Part~II) and every pair
$\iota=(\ell,\iota)$ of a prime $\ell$ and a field isomorphism $\iota\colon\C\xrightarrow{\sim}\Qlbar$ there is an
anticyclotomic twist $\vartheta_\iota$ of finite order, with conductor prime to $\ell$, such that
\begin{enumerate}[label=(\roman*)]
\item the orthogonal projections onto the spaces of twisted lifts, and onto the rank-one lines, have $\iota$-adic
denominators bounded by $\ell^{\beta_\ell}$ per dimension and per unit of rank, where $\sum_{\ell}\beta_\ell\log\ell$ is at most
the budget $\Bnull=fa\log^3b/(mk)$; and
\item the inverse ratios of twisted to untwisted Hecke $L$-values, as $\iota$ varies, form a family of small height.
\end{enumerate}
The precise statement is \cref{thm:p7-main} in \cref{sec:p7-statements}: a \emph{regular family} of twists (Part~VI, Definition~\xlab{p6:def:regular}) exists; this is exactly the form in which Part~VI uses it.

\subsection*{Why it is needed}
Theorem~C compares the volume of a twisted lattice with the volume of the untwisted one (Part~VI). The size of a twisted
Gram determinant is computed exactly by period identities; what Part~VI cannot see is how far the projection onto
the space of twisted lifts fails to preserve integrality. In the reading of the proof through three mechanisms
(divisibility, amplification, cost control), \emph{this Part is the cost control}: it shows that the price of the
denominators, summed over all primes~$\ell$, is at most the per-lift budget $\Bnull=fa\log^3b/(mk)$, which Part~VI turns into a cost a factor $\asymp\log b$ below the
allowance $DF=Dfa\log^4b$ of Theorem~C (the largest term, the local loss, is itself a factor $\asymp\log^2b$ below $\Bnull$,
\cref{subsec:p7-ledger}); and that the
twisted $L$-values that enter the comparison are not much more divisible than the untwisted ones.

\subsection*{The reading we keep}
Ribet's method turns a denominator into a Galois cohomology class of the Galois representation attached to a twisted
lift. Such a lift has an irreducible block (the twisted representation of the source form) and a string of Tate
twists $\cO(-e)$, $0\le e<t$, because the forms are theta lifts. The classes are bounded in three parts:
\begin{enumerate}[label=(\alph*)]
\item a \emph{local loss above $\ell$}, the failure of torsion classes to be reductions of crystalline ones. This is the
largest term of the budget, and its shape cannot be coarsened by more than a logarithmic factor (\cref{subsec:p7-ledger});
\item the \emph{twisted Selmer groups} of the irreducible blocks. They are not bounded but \emph{changed}: for each $\ell$
one anticyclotomic character of $\ell$-power order, ramified at new auxiliary primes and trivial above~$\ell$, makes
the Selmer groups of its first $m$ powers short, of length bounded by a quantity fixed by the level, and keeps the
twisted $L$-values barely divisible;
\item the cohomology of the Tate twists, split by complex conjugation into odd and even classes.
\emph{Odd classes are bounded by one integer for all primes}, $\ell=2$ included (Stickelberger elements and Kolyvagin's
Euler system of Gauss sums). \emph{Even classes need no quantitative bound}: they are cut down, one auxiliary prime at a
time, by Taylor--Wiles places arranged in a triangle; only their finiteness and the number of points that detect them
are used.
\end{enumerate}
\emph{What is charged to the budget.} The local loss is charged at main-term size,
$\asymp f(m/k)\,b\log b$ in total. Everything else (the twist allowance, the odd-class integer, which contains the class
number $h_E$, the level and group orders, and the class number of $\UU(1)$ at the level) has total logarithmic size at most
$x^{4001}$, negligible against $\Bnull$, which contains the factor $b\ge x^{10^{12}}$
(\cref{subsec:p7-ledger}).

\subsection*{What it depends on}
Part~II (admissible data, heights); Part~III (the hermitian spaces, the good forms, the twists, the Weil representation, integral
structures, the multiplicity transfer); the definitions of single lifts $W_j\to V_j$, false lifts, tested forms and the rank-one lifts of
Part~VI; one \emph{theorem} from the period side, the integral interpolation of the $L$-value ratios (\cref{prop:p7-measure}, Part~VI,
Theorem~\xlab{p6:thm:interpolation}); one lemma of Part~VI, proved there (the unramified theta correspondence, Part~VI,
Lemma~\xlab{p6:sl:lem:killed});
the Galois representations of definite unitary eigenforms constructed in Part~VIII following the formal proof, of which this Part uses only the
statements of Part~VIII, \S\xlab{p8:sec:interface} (Theorem~\xlab{p8:thm:main} of Part~VIII and Theorem~\xlab{p8:thm:levels} of Part~VIII, Proposition~\xlab{p8:prop:sorted} and Proposition~\xlab{p8:prop:localdata} of Part~VIII, and what is derived there from them)
and the proof of \cref{prop:p7g-iwahori}(b) given in Part~VIII, \S\xlab{p8:ds:iwahori};
and the published literature: the unramified theta correspondence, $p$-adic Hodge theory (Fontaine--Laffaille,
Bloch--Kato, Kisin), class field theory, Chebotarev's theorem, the Greenberg--Wiles formula, Stickelberger's theorem and
Kolyvagin's Euler system of Gauss sums. It uses no theorem of Theorems~A and~B; through the interpolation theorem of Part~VI it
depends on Part~IV lemmas on CM theta functions, and it rests on the inputs listed after \cref{prop:p7-measure} (none an open box of Part~VI) and on the cited items of Part~III named in
\cref{rem:p7-interface} (no open box of Part~III). The alternative literature route takes the Galois representations
from Labesse's Corollary~5.3 on base change and Barnet-Lamb--Gee--Geraghty--Taylor's Theorem~2.1.1, with the local Langlands correspondence of
Harris--Taylor \cite{HarrisTaylor2001} and the depth-zero theory of Moy--Prasad at the level places.
The route used here takes them from Part~VIII; \cref{rem:p7g-literature} discusses the alternative route.
The following items are proved here: the Greenberg--Wiles formula over a number field, which Darmon--Diamond--Taylor prove only over $\Q$ (in the proof of \cref{thm:p7g-greenberg-wiles}); Fontaine's strict compatibility of filtrations, his Th\'eor\`eme~3.8~i), stated as immediate ((B14) in the proof of \cref{p7:gf:walk:inputs}); Rubin's Lemma~I.4.7(ii), stated there with a pointer to Milne (\cref{lem:p7t-tame}); the image of inertia under local reciprocity, an exercise in Neukirch (\cref{p7:gf:small:units}); and the values $\zeta(-e)$, $e\ge1$, used in \cref{lem:p7o-Lvalues}, for which Washington states the functional equation as well known (\cref{p7:gf:small:zeta}, from Neukirch's proof of the functional equation).
The items inherited from Parts~III and~VI are listed in \cref{rem:p7-interface}.

\subsection*{The main idea, in one paragraph}
Fix $\ell$. For each Hecke eigensystem of good forms the lifts carry Galois representations of the shape
$\psi R\oplus\bigoplus_{e<t}\cO(-e)$ with $R$ conjugate self-dual and residually absolutely irreducible
(\cref{sec:p7-galois}). The denominator of the projection onto the lifts is the top coefficient of a Ribet element in a
Hecke algebra deformed at auxiliary Taylor--Wiles places; by a first-order version of Ribet's lemma this coefficient is
bounded by the lengths of three groups of extensions: between $\psi R$ and the characters (a twisted Selmer group plus
the local loss above $\ell$), and between the characters themselves (odd and even classes) (\cref{sec:p7-ribet,sec:p7-denominators}).
The twisted Selmer group is made short by the choice of the twist (\cref{sec:p7-twist}); the local loss is bounded by
integral $p$-adic Hodge theory (\cref{sec:p7-localloss}); odd and even classes by \cref{sec:p7-odd,sec:p7-even}.
Summing over $\ell$ closes the budget (\cref{sec:p7-assembly}).

\subsection*{Where it is used}
Part~VI, in three places: the coprimality of the conductor with $\ell$ (index matrices and integrality of comparison
forms), the denominator bounds (the single-lift height and the valuation half of the main amount), and the heights of
the $L$-value ratios (all twist-dependent constants other than the main pairs).

\subsection*{Relation to the formal proof}
The order of the units follows the compact edition of the formal proof; the statements and constants follow the readable edition, which
is the reference edition of \ThisDocument{}. Three points differ from both editions of the formal proof: the Galois representations are \emph{cited} with a written derivation (the formal proof constructs a weak form through
its own Shimura-variety stack); the standard Greenberg--Wiles formula replaces the formal proof's inequality-only duality counts; and
theorems are stated for Galois cohomology classes rather than for normalised cocycles.
\section{Regular families of twists: theorem and proof plan}\label{sec:p7-statements}

Throughout, $\Dat$ is an admissible datum (Part~II, Definition~\xlab{def:data}). Pointers to the formal proof are kept out of the text (they are in LaTeX comments). Each unit below has a \emph{precise form}, proved in its section, which may sharpen the
statement given here; the assembly uses the precise forms.

\subsection{Notation}\label{subsec:p7-notation}

\begin{longtable}{>{\raggedright}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.74\linewidth}}
\toprule
symbol & meaning\\
\midrule
\endhead
$x,x_1,b,a$ & scales of $\Dat$; $a=xb$; $b\ge x^{10^{12}}$ (Part~II, Lemma~\xlab{lem:data-basic}(i))\\
$m,r,k,t$ & number of lifts; rank of $W_j$ (an odd power of $3$); $k=r+1-m$; $t=5r$ (odd)\\
$h$ & the half gap $h=r^8$; the gap is $\Delta=2h$\\
$E,\Ep,\cc,f$ & the CM field of $\Dat$, its maximal totally real subfield, complex conjugation, $f=[\Ep:\Q]$ = number of complex places\\
$\NE$ & the cyclotomic conductor of $\Dat$: an integer with $E\subset\Q(\zeta_{\NE})$, namely $\NE=q_1d$ (Part~II, Lemma~\xlab{lem:field}(a)); every such $\NE$ works below; $\NE\le x^{13}$ (Part~II, Lemma~\xlab{lem:data-basic}(i))\\
$h_E$ & class number of $E$; $\log h_E\le x^{30}$ (Part~II, Lemma~\xlab{lem:data-basic}(e))\\
$p_0,p_1,M$ & the two level primes of $\Dat$ and $M=p_0p_1$; $N$ the auxiliary level prime\\
$\Sigma_{\rm ch}$ & the chosen places of $E$, the places dividing $\pi_M$ (Part~III, Lemma~\xlab{p3:lem:chosen}); $f$ above each of $p_0,p_1$, none conjugate to another\\
$\GG$ & $\prod_{w\in\Sigma_{\rm ch}}\GL_r(k_w)$ (Part~III, Definition~\xlab{p3:def:G})\\
$\NGL$ & $\prod_{w\in\Sigma_{\rm ch}}\#\GL_{rt}(k_w)$, $k_w$ the residue field\\
$\Bnull$ & the budget $\EE/(mk)=fa\log^3b/(mk)$\\
$\iota=(\ell,\iota)$ & a prime $\ell$ and a field isomorphism $\iota\colon\C\to\Qlbar$; $|z|_\iota=|\iota z|_\ell$\\
$v$ & the valuation of $\Qlbar$ with $v(\ell)=1$\\
$\cO$ & the ring of integers of a finite extension of $\Ql$ in $\Qlbar$ (a \emph{coefficient ring}); ``for all large $\cO$'' means for all $\cO$ containing some fixed one\\
$\len$ & length of $\cO$-modules, normalised by $\len(\cO/\ell\cO)=1$ (so $\len$ does not depend on $\cO$)\\
$G_E,G_w,I_w$ & $\Gal(\overline{\Q}/E)$, a decomposition group and its inertia group at a place $w$\\
$\Frob_w$ & a geometric Frobenius at $w$\\
$g^{\cc}$ & $\cc g\cc^{-1}$ for $g\in G_E$\\
$\cyc$ & the $\ell$-adic cyclotomic character; $\cO(-e)$ is $\cO$ with $G_E$ acting by $\cyc^{-e}$\\
$S_\ell$ & the bad places at $\ell$: the places of $E$ above $\ell p_0p_1N$\\
$\vartheta,Q(\vartheta),\psi_\vartheta$ & a tame character of $\UU(1)$, its set of ramified places, the $\ell$-adic avatar of $\vartheta^{-1}$ (\cref{def:p7-twist})\\
$L_j(\vartheta)$ & the space of lifts (Part~VI's letter; $Z_j$ is reserved for its Gram determinant): the range of the $j$-th single lift on good forms, twisted by $\vartheta$\\
$p=(\nu,z)$ & a critical pair; $\rho_p(\vartheta,s)$ the ratio of $L$-values (\cref{def:p7-pairs})\\
\bottomrule
\end{longtable}

\subsection{Objects received from Parts II, III and VI}\label{subsec:p7-objects}
We use the objects of Part~III (spaces, forms, integral structures, Weil representation, characters of $\UU(1)$) and the
objects defined at the head of Part~VI (\S\xlab{p6:ss:objects}: single lifts, pairs, false lifts, tested forms); we repeat
only what this Part needs. The definitions of false lifts, tested forms and pairs below are those of Part~VI, word for word.

\begin{definition}[Twists]\label{def:p7-twist}
A \emph{tame character} is a character $\vartheta$ of $\UU(1)(E^+)\backslash\UU(1)(\mathbb A)$ ($\mathbb A$ the adeles of $E^+$) of
weight $0$, whose tame part $(\psi_w)_w$ (characters of the residue fields $k_w^\times$) is supported on a finite set $Q=Q(\vartheta)$
of finite places with $Q\cap\overline Q=\emptyset$ and $(\Nm Q,MN)=1$; it is of finite order. It is a \emph{twist} if its tame part is
nontrivial at every $w\in Q$, and an \emph{$m$-fold twist} if $\psi_w^n\ne1$ for all $w\in Q$ and $1\le n\le m$ (Part~III,
Definition~\xlab{p3:def:twist}; the set $Q$ is part of the datum). Write $\Nm Q(\vartheta)=\prod_{w\in Q}\Nm w$.
For $\iota=(\ell,\iota)$, the \emph{avatar} $\psi_\vartheta\colon G_E\to\Qlbar^\times$ is the $\ell$-adic Galois character
of $\vartheta^{-1}\circ(y\mapsto y/\bar y)$ through $\iota$ and class field theory (\cref{subsec:p7g-conv}); it is anticyclotomic,
$\psi_\vartheta(g^{\cc})=\psi_\vartheta(g)^{-1}$. A twist is \emph{auxiliary at $\ell$ with ramification at most $c$}
if the places of $Q(\vartheta)$ have prime norm, $Q(\vartheta)\cup\overline{Q(\vartheta)}$ is disjoint from $S_\ell$, $\psi_\vartheta$ is trivial on the
decomposition groups above $\ell$, and $\sum_{w\in Q}v(\psi_\vartheta(\sigma_w)-1)\le c$ (sum over $Q$ only; the sum over $Q\cup\overline Q$ is $2c$ since $\psi_\vartheta$ is anticyclotomic) for some choice of
generators $\sigma_w$ of tame inertia at $w$.
\end{definition}

\emph{Single lifts.} For $1\le j\le m$ and a tame character $\vartheta$, $\theta_{j,\vartheta}$ denotes the $j$-th single theta lift of Part~VI,
Definition~\xlab{p6:def:singlelift} (Part~VI writes $u_{j,\vartheta}$ and $\cV_j$; we write $V_j$ for $\cV_j$), from the forms on $W_j$
(rank $r$) to the forms on the definite space $V_j$ (rank $r+t$), with character twisted by $\vartheta$; $L_j(\vartheta)$ is its range on the
good forms. Its $\GG$-equivariance is Part~VI, Lemma~\xlab{p6:lem:singleequiv} (proved there from Part~III, Lemma~\xlab{p3:lem:equivgen}).

\begin{definition}[false lifts, tested forms]\label{def:p7-tested}
Let $O$ be one of the theta pairs of this Part, from a space $W$ of rank $r_W$ to a definite target space $\cV$ of rank $n>r_W$ (the
single lifts $W_j\to\cV_j$, or $U(1)\to U(2z)$), $e$ a central idempotent of $\C[\prod_{w\ \mathrm{chosen}}GL_{r_W}(\mathbb F_w)]$
acting on forms on $\cV$ through the action $\rho$ of Part~VI, \xlab{p6:def:singlelift} (for the single lifts this is $\C[\GG]$), and
$\mathcal N$ a subspace of forms on $\cV$.
For a split place $w$ of $E$ with $w,\bar w$ outside the chosen places and $Q$, let
$H_w(X)=\sum_{i=0}^{n}(-X)^iq_w^{\binom i2}T_{w,i}$ be the Hecke polynomial at $w$ ($T_{w,i}$ the standard
Hecke operators of Part~III, \xlab{p3:def:heckeM}) and $X_w$ the \emph{test value} of Part~VI, \xlab{p6:sl:def:testvalue}. The \emph{false lifts
at $w$} are the forms in $\operatorname{im}e\cap\ker H_w(X_w)\cap\mathcal N$ (they lie \emph{in} $\mathcal N$). A form is
\emph{$(e,\mathcal N)$-tested} if it is orthogonal to the false lifts at every such $w$. A \emph{test form at $\ell$} for $U(1)\to U(2z)$
is a form integral at every embedding $\C\to\C_\ell$ that is $(e_{X-1},\ker\theta^*)$-tested, where $e_{X-1}$ is the idempotent of the
label $X-1$ at every chosen place and $\theta^*$ the descent. For $U(1)\to U(2z)$ (with the data of Part~VI, \xlab{p6:sec:heckevalues}:
$\chi_W=1$, $\chi_V=\nu\vartheta\upsilon_1^z$, $r_W=1$) the action is $\rho(s)\Xi=\prod_{w\ \mathrm{chosen}}\psi^{\nu}_w(s_w)\,\Xi(\cdot\,k'_s)$ for
$s=(s_w)\in\prod_w\mathbb F_w^\times$, and $e_{X-1}=\prod_w(q_w-1)^{-1}\sum_s\rho(s)$ is the projection onto the $\rho$-invariant forms; the
lift of the constant function lies in its image, by Part~VI, \xlab{p6:lem:singleequiv} for this pair (same proof, with $GL_1$ in place of $GL_r$;
$s\cdot1=1$). For the single lifts the relevant condition is $(e_0,L_j(\vartheta)^\perp)$-tested.
\end{definition}

For a coefficient ring and $\iota$, $\mathcal F_\iota$ denotes the forms integral at $\iota$ (Part~III, Definition~\xlab{p3:def:integral}). The pairing
of a form integral at every embedding $\C\to\C_\ell$ with a form integral at $\iota$ is $\iota$-integral after multiplication by $\NGL$
(\cref{lem:p7r-pairing}, from Part~III, Lemma~\xlab{p3:lem:integral}(c) and neatness; Part~VI states the same as Lemma~\xlab{p6:sl:lem:pairing}; this is the factor $\NGL$ in the budget).

\begin{definition}[Denominators]\label{def:p7-denominator}
Let $Z$ be a finite-dimensional space of forms, $e$ an idempotent as above, $\beta\ge0$ and $r'\ge1$. We say that
\emph{$Z$ has denominator at most $\beta$ at $\iota$ (per unit of rank $r'$)} if there is $\Lambda\in\End_\C(Z)$ with
\[
|\iota(\det\Lambda)|\ \ge\ \exp(-\dim Z\cdot r'\beta)
\]
such that $\Lambda(\pr_Zy)\in \mathcal F_\iota$ for every $y\in \mathcal F_\iota$ that is $(e,Z^\perp)$-tested. Unless said otherwise $r'=r$.

\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace Operator form implies Gram form]\label{lem:p7-gram}
Suppose $Z$ has denominator at most $\beta$ at $\iota$ (per unit of rank $r'$), and that the operator $\Lambda$ of
\cref{def:p7-denominator} can be chosen such that, in addition, $\langle y,\Lambda\pr_Zy'\rangle$ is $\iota$-integral whenever
$y$ is integral at every embedding $\C\to\C_\ell$ and $y'\in \mathcal F_\iota$ is $(e,Z^\perp)$-tested. Then for all families
$y_1,\dots,y_d$ ($d=\dim Z$) integral at every embedding $\C\to\C_\ell$ and $y'_1,\dots,y'_d\in \mathcal F_\iota$ that are $(e,Z^\perp)$-tested,
\[
|\iota\det(\langle y_a,\pr_Zy'_b\rangle)_{a,b}|\ \le\ \exp(d\,r'\beta).
\]
\end{lemma}
\begin{proof}
If $\pr_Zy'_1,\dots,\pr_Zy'_d$ are linearly dependent the determinant is $0$. Otherwise they form a basis of $Z$; let $A$
be the matrix of $\Lambda$ in this basis, so $\Lambda\pr_Zy'_b=\sum_c\pr_Zy'_cA_{cb}$ and $\det A=\det\Lambda$. Then
$(\langle y_a,\Lambda\pr_Zy'_b\rangle)=(\langle y_a,\pr_Zy'_c\rangle)\cdot A$, the left side has $\iota$-integral entries by
hypothesis, so $|\iota\det(\langle y_a,\pr_Zy'_b\rangle)|\cdot|\iota\det\Lambda|\le1$.
\end{proof}

\begin{remark}
The operators produced in \cref{sec:p7-denominators} have the extra integrality property of \cref{lem:p7-gram}. The Gram form is the
clause of the compact edition; the operator form is the clause of the readable edition and of Part~VI.
\end{remark}

\begin{definition}[pairs]\label{def:p7-pairs}
Let $S$ be the set of chosen places, the places of $E$ dividing $\pi_M$ (Part~III, \xlab{p3:lem:chosen}). A \emph{pair}
$p=(\nu,z)$ consists of an integer $1\le z\le t$ and a character $\nu$ of $U(1)(E^+)\backslash U(1)(\bbA)$ of weight $-c$, with
$z\le c(\tau)\le 4b$ at every $\tau\in\Phi$, whose tame part $(\psi_w)_w$ is trivial at every finite place $w\notin S$. It is
\emph{ramified} if $\psi_w\neq1$ exactly for $w\in S$. It is a \emph{main pair for $j$} ($1\le j\le m$) if $m<z\le r$ and $z\ge10$
(so that $2z=20+(2z-20)$ with $2z-20\ge0$), its tame part is $\omega^j$ for the fixed family $\omega$ of Part~III
(\xlab{p3:def:chars}), and $w_j(\tau)+r-t\le c(\tau)\le w_j(\tau)$ at every $\tau$, where $-w_j$ is the weight of the character of
the $j$-th lift; thus $w_j=\kappa_j$ (Part~III, \xlab{p3:lem:mu0}). A main pair is ramified, since $\omega_w^j\neq1$ exactly at
the chosen places ($\omega_w$ has order $q_2>m$ there). For a tame $\vartheta$ and $s=\pm1$ put
\[
\rho_p(\vartheta,s)=\frac{|L^{S\cup Q(\vartheta)}(z,(\nu\vartheta^s)^{-1})|}{|L^{S}(z,\nu^{-1})|},
\]
where $L^{T}$ is the partial Hecke $L$-function of $x\mapsto\nu(x/\bar x)$ (resp.\ of the twisted character) with the Euler
factors at $T$ and $\bar T$ removed.
\end{definition}
For a main pair, $\Xi_p(\vartheta)$ is the theta lift of the constant function from $\UU(1)$ to the definite $\UU(2z)$, with character
$\nu\vartheta$ (Part~VI, \S\xlab{p6:hv:ss:setting}: the class sum $\Xi_X$, up to a non-zero factor independent of $\vartheta$). The descent
$\theta^*$ in the definition of test forms is the adjoint of the lift (Part~III, Lemma~\xlab{p3:lem:adjoint}).
\begin{remark}[On the definition of pairs]\label{rem:p7-pairs}
Tame parts of characters of $\UU(1)$ are recorded at one place of each conjugate pair (Part~III, Definition~\xlab{p3:def:u1char});
for pairs these are the chosen places, as in the formal proof. Since $S$ and $\overline S$ are both removed, $\rho_p$ is the same
whether $S$ is the set of chosen places or the set of all places above $M$.
\end{remark}

The only \emph{theorem} this Part takes from the period side is the integral interpolation of the $L$-value ratios, Part~VI,
Theorem~\xlab{p6:thm:interpolation}, proved there without using regular families (so there is no circularity). We restate it word for word.

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{ANA}\enspace integral interpolation of Hecke-value ratios; TC3.5]\label{prop:p7-measure}
For every ramified pair $p=(\nu,z)$ there are a function $F_p$ on tame characters, a set $K_p\subseteq\{0,1\}$ and an integer
$m_p\ge0$ such that:
\begin{enumerate}[label=(\roman*)]
\item $F_p(1)\neq0$;
\item (integral measure) for every tame $\vartheta$ there are finitely many $u_a\in U(1)(\bbA)$ and $c_a\in\C$, the $c_a$ integral
at every $\iota$ above every prime $\ell\nmid\Nm Q(\vartheta)$, with $F_p(\vartheta')=\sum_ac_a\,\vartheta'(u_a)$ for every tame
$\vartheta'$ with $Q(\vartheta')=Q(\vartheta)$;
\item (norm relation) if $\vartheta'$ is the same character as $\vartheta$, with $Q(\vartheta')=Q(\vartheta)\cup\{v\}$, $v\notin
Q(\vartheta)$, then $F_p(\vartheta')=F_p(\vartheta)\prod_{k\in K_p}\prod_{\varepsilon=\pm1}\bigl(1-y_v^{\varepsilon}q_v^{k-z}\bigr)$,
where $y_v$ is the value at a uniformiser of $v$ of the base change $x\mapsto(\nu\vartheta)(x/\bar x)$ and $q_v=Nv$;
\item (interpolation) for every twist $\vartheta$, $F_p(\vartheta)=F_p(1)\,\Nm Q(\vartheta)^{m_p}\,\rho_p(\vartheta,1)^{m_p+1}$.
\end{enumerate}
The proof does not use regular families. This theorem is not used in Part~VI; it is delivered to Part~VII, where it controls the
$\ell$-adic valuations of the $L$-value ratios at the chosen twists. Its open inputs are listed in Part~VI, \xlab{p6:hv:rem:nocirc}.
\end{theorem}
In the formal proof the norm relation is indexed by a set $I_p$ of exponents, with factors $(1-y_v^{\epsilon}/q_v^{\,l})$, $l\in I_p$, where
$I_p=\{z\}$ for $z\ge2$ and $I_p=\{0,1\}$ for $z=1$; this is the statement above with $K_p=z-I_p$, i.e.\ $K_p=\{0\}$ ($m_p=0$) for $z\ge2$ and
$K_p=\{0,1\}$ ($m_p=1$) for $z=1$.
\emph{Inherited from Part~VI, not owned here.} The inputs of Part~VI, Theorem~\xlab{p6:thm:interpolation}, as listed in Part~VI, Remark~\xlab{p6:hv:rem:nocirc} (copied):
\begin{enumerate}[label=(\roman*)]
\item \emph{for every $z$} (through \xlab{p6:hv:lem:integrality}, \xlab{p6:hv:lem:periodone}(a)): the bookkeeping of the factor $n_p$ (\xlab{p6:gf:lem:np}, Part~VI), which uses (M1$_A$), (M3$_A$) of \xlab{p6:gf:lem:Amodel} (proved there from Part~III, \xlab{p3:gf:lem:schrA}; Part~IV's \xlab{IV:gf:Nmodel}, proved there);
and Part~IV's integrality of standard data and their stability under integral Heisenberg and Weil operators (\xlab{IV:def:standard},
\xlab{IV:prop:A14}), which is proved there (with Part~III's \xlab{p3:lem:weiltoolkit}(T5), Fourier inversion, proved in Part~III; and Part~IV's torsion values,
isogeny integrality, (Ell1) and tight frames, and Part~III's \xlab{p3:lem:heisenberg}(H1)--(H3) and \xlab{p3:lem:weiltoolkit}(T1), all proved). The right
$K_1$-invariance of the $U(1)$ kernel is \xlab{p6:hv:lem:kernelinv}; it uses Part~III's formulas \xlab{p3:lem:weilformulas}(W1)--(W4), which rest on the base items
(B1)--(B5) of \xlab{p3:gf:lem:base}, proved ((W2) through the global splitting \xlab{p3:gf:lem:globalsplit}, proved in Part~III with the Levi law
\xlab{p3:gf:lem:levilaw}; (W4) through (F1), proved in Part~III); these are inputs of every lift in this Part. No open box.
\item \emph{for $z\ge2$} (through \xlab{p6:hv:cor:ratio}): \xlab{p6:hv:prop:normformula} (Part~VI; it needs nothing beyond the items listed here) and the
explicit Rallis formula \xlab{p6:hv:thm:rallisexplicit} = \xlab{p6:ch:cor:U1}, which rests on \xlab{p6:ch:prop:doubling} and hence on the doubling interface (Db)
of \xlab{p6:ch:ss:rallis} (Part~III's \xlab{p3:lem:doubling}: (a) and (b) proved there) and on (Sp) there (Part~III's \xlab{p3:gf:lem:splitplace}, proved in Part~III);
for $S=U(1)$ the archimedean factor needs no input (\xlab{p6:ch:lem:arch}). No open box.
\item \emph{for $z=1$} (through \xlab{p6:hv:lem:periodone}(b),(c); Part~VI): for (b) the Schr\"odinger model at a split place,
\xlab{p3:gf:lem:splitplace} (base item (B5), proved), and, since (c) is the first exchange of the carrier
\xlab{p6:sl:lem:equalrank} = \xlab{p6:ex:cor:equalrankdet}, the exchange identity \xlab{p6:ex:thm:exchange} and the explicit matching \xlab{p6:ex:thm:explicit}
(proved in Part~VI). They inherit no open box of Parts~III--VI, only base items declared there: the opened (BV1), (BV3) of Part~VI (Weil, Ramakrishnan--Valenza), (TB1) = (W) (Witt) and (BV5) (Landherr); and (I) of Part~VI,
(BV2), (BV4) of Part~VI and (TB2), (TB3) of Part~VI, which are proved (\xlab{p6:gf:ct:I:main}, \xlab{p6:gf:alt:lem:weak}, \xlab{p6:gf:van:lem:iwasawa}, \xlab{p6:gf:quot:main} with the opened
Ramakrishnan--Valenza and Borel's Lemma~5.5, Part~VI); through \xlab{p6:ex:lem:constant} (Part~VI) they use in addition only
Part~III's \xlab{p3:gf:lem:hermbasis} (proved) and strong approximation for the field $E^+$ (Weil, opened). This is the
part of \xlab{p6:rem:inherits}(4) that concerns the exchange identity.
\end{enumerate}
None of them is an open box of Part~VI; this Part rests on them through \cref{prop:p7-measure}.

\subsection{Existence of a regular family of twists}\label{subsec:p7-main}
The following definition is Part~VI, Definition~\xlab{p6:def:regular}, word for word (there $\mathcal V_j$ is our $V_j$ and $u_{j,\vartheta}$ our $\theta_{j,\vartheta}$).

\begin{definition}[regular family]\label{def:p7-regular}
A family $\xi=(\xi_\iota)_{\iota\in\cJ}$ of $m$-fold twists is \emph{regular} if:
\begin{enumerate}[label=(T\arabic*)]
\item (coprime) $\ell\nmid\Nm Q(\xi_\iota)$ for every $\iota=(\ell,j)$;
\item (denominators) for each $1\le j\le m$ there are $\beta_{j,\ell}\ge0$ with $\sum_{\ell\in T}\beta_{j,\ell}\le\Bnull$ for
every finite set $T$ of primes, such that for every $\iota$ above $\ell$, with $\vartheta=\xi_\iota^j$:
 \begin{enumerate}[label=(\alph*)]
 \item (lift spaces) some $\Lambda\in\End(L_j(\vartheta))$ with $|\det\Lambda|_\iota\ge\exp(-\dim L_j(\vartheta)\,r\,\beta_{j,\ell})$ \textup{(}in fact $\dim L_j(\vartheta)=D$, by Part~VI, \xlab{p6:thm:transfer} and the injectivity of $u_{j,\vartheta}$\textup{)} makes
 $\Lambda(\pr_{L_j(\vartheta)}y)$ integral at $\iota$ for every form $y$ on $\cV_j$ that is integral at $\iota$ and
 $(e_0,L_j(\vartheta)^\perp)$-tested;
 \item (main-pair lines) for every main pair $p=(\nu,z)$ for $j$ and all test forms $\Xi,\Xi'$ at $\ell$
 (Part~VI, \xlab{p6:def:falselifts}) for the pair $U(1)\to U(2z)$ with character $\nu\vartheta$, $|\langle\pr\Xi,\pr\Xi'\rangle|_\iota\le\exp(\beta_{j,\ell})$, where $\pr$ is the orthogonal projection to the line
 $\C\,\Xi_p(\vartheta)$;
 \end{enumerate}
\item (small ratios) for each $1\le j\le m$, each ramified pair $p$ and $s=\pm1$,
$\Ht\bigl(\rho_p(\xi_\iota^j,s)^{-1}\bigr)_\iota\le x_1$.
\end{enumerate}
\end{definition}
In (T1)--(T3) the letter $j$ in $\iota=(\ell,j)$ is the isomorphism $\C\to\Qlbar$ (Part~II's notation); elsewhere in this Part we write
$\iota=(\ell,\iota)$ and keep $j$ for the index of a lift. Heights are those of Part~II, Definition~\xlab{def:height}.
In the language of \cref{def:p7-denominator}, (T2)(a) says that $L_j(\vartheta)$ has denominator at most $\beta_{j,\ell}$ at $\iota$ for $e_0$.

\begin{theorem}[\NumberTag{GAL}\enspace Theorem~C, Galois side]\label{thm:p7-main}
For every admissible datum $\Dat$ a regular family of $m$-fold twists exists (this is Part~VI, Theorem~\xlab{p6:thm:partVII}).
\end{theorem}

This is the statement of the readable edition of the formal proof. The proof gives more (the compact edition's form; Part~VI does not need it):

\begin{theorem}[\NumberTag{GAL}\,\NumberTag{IW}\enspace What the proof gives]\label{thm:p7-main-strong}
There is a regular family $(\vartheta_\iota)_\iota$ such that, in addition:
\begin{enumerate}[label=(\roman*)]
\item (T2) holds with $\beta_{j,\ell}=\gamma_\ell:=(\beta_\ell+v_\ell(\hU))\log\ell$, independent of $j$, with $\beta_\ell$ the clearing bound of
\cref{subsec:p7-ledger} and $\hU$ the class number of $\UU(1)$ at the chosen level (\cref{lem:p7-hU});
\item in (T2)(a) the Gram form of \cref{lem:p7-gram} holds with $\gamma_\ell$; in (T2)(b) the line $\C\Xi_p(\vartheta)$ has
denominator at most $\beta_\ell\log\ell$ at $\iota$ for the idempotent $e_{X-1}$, per unit of rank $1$, and the Gram form
holds for it;
\item in (T3), $|\iota\,\rho_p(\vartheta_\iota^j,s)^{-1}|\le\ell^{e'_\ell}$ for every $\iota$, and the height is at most
$x^{999}$ ($\le x_1$).
\end{enumerate}
\end{theorem}

\begin{remark}[Interface with Part~VI; inherited items]\label{rem:p7-interface}
\Cref{thm:p7-main} is Part~VI's assumed Theorem~\xlab{p6:thm:partVII}, and \cref{def:p7-regular} is Part~VI's definition; Part~VI uses no theorem of this
Part other than \cref{thm:p7-main}. \Cref{thm:p7-main-strong} records what the proof gives beyond it. Conversely this Part uses:
\begin{enumerate}[label=(\alph*)]
\item from Part~VI, definitions: single lifts, false lifts, tested and test forms, the lines $\C\Xi_p$, the ratios $\rho_p$, the test value
(Part~VI, \S\xlab{p6:ss:objects}, Definition~\xlab{p6:sl:def:testvalue}, \S\xlab{p6:hv:ss:setting});
\item from Part~VI, \cref{prop:p7-measure} (= Part~VI, Theorem~\xlab{p6:thm:interpolation}), with the inputs it rests on (Part~VI,
Remark~\xlab{p6:hv:rem:nocirc}, copied after \cref{prop:p7-measure}): Part~VI's own items, as declared there; none of them is an open box of Part~VI. The items of
Parts~III and~IV named in that remark are proved in those Parts: Part~IV's integrality of standard data; (T5) of Lemma~\xlab{p3:lem:weiltoolkit},
with the base item (TF), Lemma~\xlab{p3:gf:lem:TF}; both parts of the doubling interface Lemma~\xlab{p3:lem:doubling}
(both parts proved there); and the base items (B1)--(B5) of the Weil representation, Lemma~\xlab{p3:gf:lem:base}, (B3) through the global
splitting Lemma~\xlab{p3:gf:lem:globalsplit}, proved there with the Levi law, Lemma~\xlab{p3:gf:lem:levilaw}. None of
these carries an open box of Part~III; whatever else Part~VI's proofs inherit from Part~III is declared in Part~VI;
\item from Part~VI, the lemma on the Hecke polynomial of a lift (Part~VI, Lemma~\xlab{p6:sl:lem:killed}, unramified theta correspondence):
it is proved there (the proof uses Part~III's Lemma~\xlab{p3:gf:lem:splitplace}, proved there);
it is used for (F2a) in \cref{lem:p7g-F2}, hence for the trace identity of C5.1;
\item from Part~III, the multiplicity transfer (Part~III, Theorem~\xlab{p3:thm:transfer}), used in \cref{thm:p7g-rows-precise}(c); it is proved
in Part~III with no open box
(the formal proof's own route, described in \xlab{p3:subsec:leanroute}, is not used), from the cited items
listed at the end of its section on the transfer (\xlab{p3:subsec:transferstatus}), none of which Part~III marks unverified,
so that the transfer rests on no marked citation (as listed in Part~VI, Remark~\xlab{p6:rem:inherits}(2));
through Proposition~\xlab{p3:prop:typeiscusp} it also rests on Part~III's Proposition~\xlab{p3:prop:cuspidal} (Wallach's theorem, cited from an
opened source, whose integrability hypothesis is Part~III's Proposition~\xlab{p3:prop:dsfacts}(d), proved there from Flensted-Jensen's formula; rapid decrease and finite dimension proved there without Siegel sets, \xlab{p3:gf:siegel:decay}, \xlab{p3:gf:siegel:fin}, through the
cusp estimate \xlab{p6:gf:cusp}, now in Part~III). The discrete-series facts it uses (Part~III, Proposition~\xlab{p3:prop:dsfacts}(e), used in its Lemma~\xlab{p3:lem:espec},
and Proposition~\xlab{p3:prop:typeiscusp}) carry no box: the passage from $\mathrm{SU}(p,q)$ to $\mathrm{U}(p,q)$ is proved in Part~III,
Lemma~\xlab{p3:gf:sutou}, from items proved in Part~III, Lemma~\xlab{p3:gf:dsparam:facts}, from Atiyah--Schmid's Theorems~(8.1), (8.5) (whose proofs import Harish-Chandra's theory of invariant eigendistributions) and Knapp's book, the normalisation of the infinitesimal character $\chi_\lambda$ in Proposition~\xlab{p3:prop:dsfacts} included;
\item from Part~III, the expression of lifts between definite spaces as class sums (Part~III, Lemma~\xlab{p3:lem:definitelift}), used in
\cref{subsec:p7r-central}; it is proved in Part~III with a scalar $\beta\in\C^\times$ (this Part needs $\beta\ne0$, as it works up to a
non-zero scalar), modulo the cited model of the Weil representation (the base items below);
\item from Part~VI, the $\GG$-equivariance of the single lifts (Part~VI, Lemma~\xlab{p6:lem:singleequiv}, proved there from
Part~III, Lemma~\xlab{p3:lem:equivgen}); from Part~III, the formulas of the Weil representation (Lemma~\xlab{p3:lem:weilformulas},
Definition~\xlab{p3:def:weilrep}), which rest on the base items (B1)--(B5) of Part~III, Lemma~\xlab{p3:gf:lem:base} (proved there;
(B3) through Lemma~\xlab{p3:gf:lem:globalsplit}, which is proved there with the Levi law, Lemma~\xlab{p3:gf:lem:levilaw}),
as stated after Lemma~\xlab{p3:lem:weilformulas};
from Part~VI, the invariance of the $\UU(1)$ kernel (Lemma~\xlab{p6:hv:lem:kernelinv}), used in \cref{subsec:p7r-central}.
\end{enumerate}
None of these depends on this Part. In Part~VI, Theorem~\xlab{p6:thm:partVII} (that is, \cref{thm:p7-main}) is cited in one proof only,
that of Theorem~C in Part~VI's last section (\S\xlab{p6:sec:assembly}); the only statement of that section cited earlier in Part~VI is
Lemma~\xlab{p6:prop:Dzero} (the case $D=0$), whose proof uses neither this Part nor regular families. All the items (a)--(f) lie in the
sections of Part~VI before the assembly or in Parts~III and~IV, and Parts~III--V cite neither this Part nor Part~VI's last section (Part~III refers to two conventions and one definition of Part~VI, \S\S1--3, no theorem). Hence in
the order: the definitions and lemmas on data of Part~II (\S\xlab{subsec:field} and the lemmas cited from there), whose proofs use no later Part; Parts~III--V; Part~VI up to its assembly; this Part; Part~VI's assembly, every proof uses only earlier statements. Statements of
Part~VI that are made for a given regular family use its definition (\cref{def:p7-regular}), not its existence. (This order was checked by a
search of the labels cited in the sources of Parts~III--VII, including those used for the central action of \cref{subsec:p7r-central}:
Part~VI, Lemmas~\xlab{p6:hv:lem:kernelinv}, \xlab{p6:hv:lem:local}(a), Definition~\xlab{p6:def:singlelift}; Part~III,
Lemma~\xlab{p3:lem:definitelift}.)
\end{remark}

\subsection{Galois-side vocabulary}\label{subsec:p7-vocab}
\begin{definition}[Rows]\label{def:p7-row}
Let $n\le r$ and $t'\le t$ be odd, and $J=(J_\sigma)_\sigma$ a family of multisets of integers indexed by the embeddings
$\sigma\colon E\to\C$. A \emph{row} of rank $n$, string length $t'$ and weights $J$ at $\iota$ is a continuous
representation $R\colon G_E\to\GL_n(\Qlbar)$ such that:
\begin{enumerate}[label=(Row\arabic*)]
\item \emph{(conjugate self-duality)} the trace form of $R$ is non-degenerate and $\tr R(g^{\cc})=\cyc(g)^{1-t'}\tr R(g^{-1})$;
\item \emph{(local conditions)} at every finite place $v$, $R|_{I_v}$ is trivial on an open subgroup (potentially
crystalline at $v\mid\ell$) with Hodge--Tate weights $J$ (read through $\iota$); $R$ is unramified at $v\nmid\ell M$ and
crystalline at $v\mid\ell$, $v\nmid M$;
\item \emph{(weights)} there is $j\le m$ such that every $u\in J_\sigma$ is \emph{low}, $\Delta\le4|u|\le8m\Delta$, or
\emph{high}, $|\pm u+w_j(\sigma)|\le t$ (sign $+$ for $\sigma$ in the CM type); at most $nm/k$ elements of $J_\sigma$ have
$|u|\le2h^2$; at most $n$ elements of $J_\sigma\cup J_{\bar\sigma}$ are negative;
\item \emph{(tame inertia above $M$)} at every place $v\mid M$, $v\nmid\ell$, some $\gamma\in I_v$ (the tame generator if $v$ is
chosen) and some $N_v$ prime to $v$ satisfy $R(s^{N_v})=1$ for $s\in I_v$, and
$v\det(R(\gamma)-1),\ v\det(R((\gamma^{\cc})^{-1})-1)\le n\,v(\NGL)$;
\item \emph{(big image)} for all large $\cO$ and every $G_E$-stable $\cO$-lattice $T$, the $\cO$-span of $R(G_E)$ in $\End_\cO T$
is all of $\End_\cO T$;
\item \emph{(scalars)} for all large $\cO$ and every lattice, some $g$ with $\cyc(g)\in\{p_0^n,p_1^n\}$ acts by a scalar;
\item \emph{(an inertial scalar)} some $\gamma$ in inertia above $M$, prime to $\ell$, acts by a scalar $y$ with
$y^{\ell^aj}-1\in\cO^\times$ for all $a\ge0$ and $1\le j\le4n+2$.
\end{enumerate}

\end{definition}

\begin{definition}[Selmer groups]\label{def:p7-selmer}
Let $T$ be a finite free $\cO$-module with a continuous $G_E$-action, unramified outside a finite set $\Sigma\supset\{w\mid\ell\}$,
and let $A$ be $T/aT$ ($a\ne0$) or $T\otimes K/\cO$. For $w\mid\ell$ let $\Hf(E_w,T)\subset H^1(E_w,T)$ be the Bloch--Kato
subgroup and $\Hf(E_w,A)$ its image (the \emph{propagated} condition). For a finite set $Q$ of places prime to $\ell$,
\[
\Sel_{Q}(A)=\ker\Bigl(H^1(G_{E,\Sigma\cup Q\cup\overline Q},A)\to\prod_{w\mid\ell}H^1(E_w,A)/\Hf(E_w,A)\Bigr),
\]
i.e.\ classes unramified outside $\ell M Q\overline Q$ (no condition at $M$, $Q$, $\overline Q$) and Bloch--Kato above
$\ell$. Its length is written $\len\Sel_Q(A)$. Variants with other local conditions (tied, \cref{subsec:p7-tied}) are
defined where used.
\end{definition}
\begin{remark}[Comparison with the formal proof]\label{rem:p7-cocycles}
The formal proof works with \emph{cocycles} normalised to vanish at an element $\gamma$ that acts on the lattice by a scalar $\zeta$
with $\zeta-1$ a unit (Sah's lemma: such cocycles map bijectively to classes), and imposes above $\ell$ all $\cO$-linear
relations satisfied by the crystalline cocycles of the lattice (defined with Colmez's $B_{\max}$). The comparison with
\cref{def:p7-selmer} is \cref{lem:p7-dictionary} in \cref{sec:p7-selmer}.
\end{remark}

\begin{definition}[Odd and even classes]\label{def:p7-oddeven}
For $0\le e<t$, $\nu\ge1$ and a coefficient ring $\cO$, let $\mathcal C^1_{e,\nu}$ be the continuous cocycles
$c\colon G_E\to(\cO/\ell^\nu)(-e)$ unramified outside $\ell$ (and outside a given set of auxiliary places where stated)
that vanish on $G_w\cap\ker\cyc$ for every $w\mid\ell$ (on $I_w$ if $e=0$). A cocycle is \emph{odd} if
$c(g^{\cc})=-c(g)$ and \emph{even} if $c(g^{\cc})=c(g)$. Write $\Shaodd_{e,\nu}(\cO)$ for the module of cocycles in $\mathcal C^1_{e,\nu}$ unramified outside $\ell$ that are odd if
$e\ge1$; for $e=0$ it is the module of all everywhere unramified homomorphisms $G_E\to\cO/\ell^\nu$, with no parity
condition. These are cocycles, not classes; the precise definition is \cref{def:p7o-sha}.

\end{definition}

\subsection{The intermediate statements}\label{subsec:p7-units}
The proof is cut into ten units C5.1--C5.10 and an assembly C5.11. Each statement below is proved in the section indicated.

\begin{theorem}[\NumberTag{GAL}\enspace C5.1, rows]\label{thm:p7-rows}
Fix $\iota$. \textup{(a)} For every $1\le j\le m$ and every system $q$ of Hecke eigenvalues (at the split places outside
the level) that occurs in the good forms on $W_m$, there is a row $R_{j,q}$ of rank $r$ and string length $t$ such that
for every tame character $\vartheta$ and every Hecke eigenform $y$ on $V_j$ with character twisted by $\vartheta$ whose Hecke
polynomials at split places are those of a lift of $q$, the Galois representation $\rho_y$ attached to $y$
(\cref{thm:p7-F1}), normalised by the character $\chi^{\rm norm}_V$ of \cref{def:p7g-pairchars}, satisfies
\[
\tr\rho_y^{\rm norm}(g)=\psi_\vartheta(g)\,\tr R_{j,q}(g)+\sum_{0\le e<t}\cyc(g)^{-e}\qquad(g\in G_E).
\]
\textup{(b)} For every main pair $p=(\nu,z)$ for $j$ there is a row of rank $1$ and string length $2z-1$ (a character: the
$\ell$-adic avatar of $x\mapsto\nu^{-1}(x/\bar x)|x|^{1-z}$, see \cref{thm:p7g-rows-precise}) with the same property for the lifts $\Xi_p(\vartheta)$.
\textup{(c)} $L_j(\vartheta)$ is spanned by eigenforms $y$ as in (a), each in the image of the idempotent of a tuple of
labels forming a lift setting (\cref{lem:p7g-liftsetting}).
\end{theorem}
Proved in \cref{sec:p7-galois}.

\begin{theorem}[\NumberTag{GAL}\enspace F1, Galois representations; proved in Part~VIII]\label{thm:p7-F1}
Let $\Pi$ be a Hecke eigenform on a definite unitary group $\UU(n)$ over $E$ (Part~III, Definitions~\xlab{p3:def:space}, \xlab{p3:def:algform}) of weight $\kappa$. For every $\iota$
there is a continuous semisimple $\rho\colon G_E\to\GL_n(\Qlbar)$ such that $\rho^{\cc}\cong\rho^\vee\otimes\cyc^{1-n}$; for every $\eta>0$ the characteristic
polynomial of $\rho$ at most Frobenius elements is within $\eta$ of the Hecke polynomial; $\rho$ is unramified at places $v\nmid\ell$ where $\Pi$ is spherical, and
at split such $v$ the Hecke polynomial kills $\rho(\Frob_v)$; crystalline at $v\mid\ell$ where $\Pi$ is spherical, with Hodge--Tate weights given by $\kappa$; and at the
chosen places, tame inertia acts through the roots of the labels (depth-zero types), with $U$-operators matching Frobenius on Iwahori eigenspaces.
\end{theorem}
Proved in Part~VIII, following the formal proof; the precise form is \cref{thm:p7g-F1-precise}. The theorem of the literature (exact characteristic
polynomials at all split places) is stronger;
\cref{rem:p7g-literature} names the literature route and states what \ThisDocument{} proves.

\begin{theorem}[\NumberTag{GAL}\,\NumberTag{LIN}\enspace C5.2, balanced lattices]\label{thm:p7-balanced}
Let $R$ be a row of rank $n$ and $\psi$ the avatar of an auxiliary twist at $\ell$. For all large $\cO$ there is a
$G_E$-stable lattice $T\subset\psi R$ such that
\textup{(i)} some $\gamma_*$ in inertia above a chosen place prime to $\ell$ and $(\gamma_*^{\cc})^{-1}$ act on $T$ by one
scalar $\zeta$ with $\zeta^2-1\in\cO^\times$;
\textup{(ii)} $\sum_{w\mid\ell}\dim\Hf(E_w,T\otimes\Qlbar)\le f\,n$;
\textup{(ii$'$)} the $\cO$-span of $T(G_E)$ is $\End_\cO T$;
\textup{(iii)} the \emph{Greenberg--Wiles excess}
\begin{multline*}
\beta(T)=\sup_{a\ne0}\len\Hom_{G_E}\bigl(T/a,(T/a)^{*\cc}\bigr)+\sum_{v\mid M,\,v\nmid\ell}\ \sup_{a\ne0}\len H^0(E_v,(T/a)^*)\\
+v\det(T(g_0)-1)+v\det(T((g_0^{\cc})^{-1})-1)
\end{multline*}
satisfies $\beta(T)\le(4f+3)\,n\,v(\NGL)$, where $(\cdot)^*=\Hom(\cdot,K/\cO(1))$ and $g_0$ is a fixed tame generator at a
chosen place.
\end{theorem}
Proved in \cref{sec:p7-selmer}.  The precise form is \cref{thm:p7g-balanced-precise} (it adds that $T$ is a
lattice in the twisted row $\psi R$, $\psi$ trivial on $\gamma_*$); in particular $\beta(T)+2^{-\ell}\le e'_\ell$ when $n\le r$.

\begin{theorem}[\GeometryTag{HOD}\,\AnalysisTag{REP}\enspace C5.3, local loss above $\ell$]\label{thm:p7-localloss}
Let $\lambda_\ell=10^6\frac mk\bigl(b\,v_\ell(M)+v_\ell\bigl((2b)!\,\Pi^{h^3}\bigr)\bigr)$ with
$\Pi=\prod_{b-30h^3<a\le b+30h^3}a$, and $\locl=4f\lambda_\ell$.
\textup{(a)} \emph{(One place.)} Let $w\mid\ell$, let $L_\bullet$ be the summands at $w$ of the lift lattice (one lattice
$L_0$ of rank $n\le r$ with the weights of a row, and lattices $L_c$ of rank one with the single weight $c$, $0\le c<t$), and
let $\mathcal K$ be the class of lattices that are crystalline (or, if $\ell\in\{p_0,p_1\}$, of the tame type of the level)
with Hodge--Tate weights among those of the $L_\bullet$. For $L=L_\bullet$ define the \emph{dual defect}
\[
\delta_w(L)=\len\Bigl(\Hf(E_w,L^\vee(1))\big/\{c\in\Hf(E_w,L^\vee(1)):c\cup\Hf(E_w,L')=0\text{ for all }L'\in\mathcal K\}\Bigr).
\]
Then for all large $\cO$, $\delta_w(L)\le[E_w:\Ql]\cdot\operatorname{rk}L\cdot\lambda_\ell/x_L$ with $x_{L_0}=1$, $x_{L_c}=t$.
\textup{(b)} \emph{(Ribet classes.)} Consequently, for a lattice in a representation with trace $\psi\tr R+\sum_{e<t'}\cyc^{-e}$,
the classes produced by Ribet's construction (\cref{sec:p7-ribet}) differ from classes satisfying the Bloch--Kato condition
above $\ell$ by a module of length at most $n\cdot\locl$.
\textup{(c)} $\lambda_\ell=0$ if $\ell\nmid M$ and $\ell>2b+30h^3$.
\end{theorem}
Proved in \cref{sec:p7-localloss}.
Precise forms: \cref{thm:p7l-oneplace} for (a), \cref{thm:p7l-ribet-classes} for (b).

\begin{theorem}[\NumberTag{IW}\enspace C5.4, tied Selmer groups]\label{thm:p7-tied}
Let $T_1,\dots,T_s$ be lattices as in \cref{thm:p7-balanced} (for rows $R_i$ and $\psi=1$), $\varepsilon>0$, and fix a level $M'\ge1$.
For all sufficiently large $N'>M'$ there are a finite set $J$ of places $w$ of prime norm, split over $\Ep$, with $\Nm w\equiv1\pmod{\ell^{N'}}$,
$w,\bar w\notin S_\ell$, $J\cap\overline J=\emptyset$, carrying anticyclotomic characters of order $\ell^{N'}$ ramified only at
$w,\bar w$, and \emph{tie parameters} $s_{w,i}\in\cO$, such that each \emph{tied Selmer group}
\[
\Sel_J^{\rm tied}(T_i/\ell^{M'})=\{c\in\Sel_J(T_i/\ell^{M'}):\ c(\tau_w)=s_{w,i}\,c(\varphi_w),\ c(\tau_{\bar w})=s_{w,i}\,c(\varphi_{\bar w})\ (w\in J)\}
\]
($\tau_w$ a tame generator, $\varphi_w$ a Frobenius at $w$) has length at most $\beta(T_i)$ (at the fixed level $M'$ only; this is all that is used). The number of places
in $J$ is bounded independently of $N'$.
\end{theorem}
Proved in \cref{sec:p7-twist}, with the Greenberg--Wiles formula (Darmon--Diamond--Taylor, Thm.~2.19).

\begin{theorem}[\NumberTag{ALG}\,\NumberTag{IW}\,\NumberTag{GAL}\enspace C5.5, choice of the twist]\label{thm:p7-twist}
For every $\iota=(\ell,\iota)$ there is an $m$-fold twist $\tau$ such that for every $1\le j\le m$, with $\vartheta=\tau^j$
and $\psi=\psi_\vartheta$:
\textup{(i)} $\vartheta$ is auxiliary at $\ell$ with ramification at most $e'_\ell$;
\textup{(ii)} for each of the finitely many rows $R$ of \cref{thm:p7-rows} there are $\gamma$ in the inertia group of a place above $M$ not dividing $\ell$ and, for all large
$\cO$, a lattice $T\subset\psi R$ on which $\gamma$ acts by a scalar $\zeta$ with $\zeta-1\in\cO^\times$ and
$\len\Sel_{Q(\vartheta)}(T\otimes K/\cO)\le e'_\ell$;
\textup{(iii)} for every ramified pair $p$ and $s=\pm1$, $|\iota\,\rho_p(\vartheta,s)^{-1}|\le\ell^{e'_\ell}$.
More generally (the abstract form): given finitely many Selmer data $T_i$ and twist measures $F_k$, $m\ge1$ and
$\varepsilon>0$, one anticyclotomic character $\psi$ of $\ell$-power order, of auxiliary modulus $Q$, satisfies for all
$1\le j\le m$: $\len\Sel_Q(T_i\psi^j)\le\beta(T_i)+\varepsilon$, $v(F_k(\psi^j))\le\beta(\Theta_k)+\varepsilon$, where
$\beta(\Theta_k)=v(F_k(1))+2r\,v(\vartheta(g_0)-1)$ ($r$, $\vartheta$, $g_0$ and the normalisation as in the twist systems of \cref{sec:p7-twist}), and $\sum_{w\in Q\cup\overline Q}v(\psi^j(\sigma_w)-1)\le\varepsilon$.
\end{theorem}
Proved in \cref{sec:p7-twist}.

\begin{theorem}[\NumberTag{ALG}\,\NumberTag{IW}\,\NumberTag{GAL}\enspace C5.6, even classes]\label{thm:p7-even}
Let $0<t'\le t$, $\nu\ge1$, and let $g_0\in G_E$ generate $G_E$ modulo $\ker\cyc$ locally at a chosen place (so that
$4(\cyc(g_0)^{-e}-1)^2\mid\ell^{3h_0}$ for $0<e<t'$ with $h_0\le v(\NGL)$, and $h_0=0$ unless $\ell\le h^2$). There are a finite
totally ordered set $J$, a monotone type map $J\to\{1,\dots,t'-1\}$, Taylor--Wiles places $w_j$ ($\Nm w_j\equiv1\pmod{\ell^\nu}$,
split over $\Ep$) with tame generators $\tau_j$ and Frobenius elements $\varphi_j$ in prescribed open sets, forming a
\emph{triangle}: an even class of exponent $e$ (\cref{def:p7-oddeven}, unramified outside $\ell$ and the $w_j$) that vanishes at
the earlier $\tau_i,\varphi_i$ (and at $\varphi_j$) has $\ell^{hh_0}c(\tau_j)=0$, with total cost at most $h^{22}h_0$ (precise form:
\cref{thm:p7t-even-precise}, under a most-Frobenii hypothesis on the prescribed sets);
and finitely many test points detect the cocycles. In particular, for a module $\mathcal S$ of such cocycles whose even parts vanish
at the $\varphi_j$ of type $e$, $\len(\mathcal S/\mathcal S[\ell^{hh_0}])\le\len\Shaodd_{e,\nu}(\cO)$ (\cref{lem:p7t-even-to-odd}).
Consequently (the form consumed by \cref{sec:p7-ribet}): every module $Z$ of
cocycles $G_E\to(\cO/\ell^\nu)(-e)$ unramified outside $\ell$ has \emph{triangle cost}
$\len(Z/Z\cap Z^1_f)+\len\Shaodd_{e,\nu}(\cO)$ along the places of type $e$ with constant $\ell^{hh_0}$, where $Z^1_f$ are the cocycles
satisfying the Bloch--Kato condition above $\ell$.
\end{theorem}
Proved in \cref{sec:p7-even}.
Precise forms: \cref{thm:p7t-even-precise}; the triangle cost is \cref{cor:p7t-triangle-cost} together with
\cref{lem:p7t-loc-vs-f}, in the sense of \cref{def:p7r-triangle-cost}.

\begin{theorem}[\NumberTag{IW}\enspace C5.7, odd classes]\label{thm:p7-odd}
There is an integer $1\le X\le2^{4(\NE+t+3)^{27}}h_E$ such that for every prime $\ell$ (including $\ell=2$), every
coefficient ring $\cO$ containing the roots of unity of order $\exp((\Z/\NE)^\times)$, every $0\le e<t$ and every $\nu\ge1$,
\[
\len\Shaodd_{e,\nu}(\cO)\le v_\ell(X).
\]
\end{theorem}
Proved in \cref{sec:p7-odd}.

\begin{theorem}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace C5.8, Ribet's method with congruent blocks and ties]\label{thm:p7-ribet}
Let $V$ be a descent pair with labels forming a lift setting for $\vartheta$, $t'=\operatorname{rk}V-n$, $\psi$ the avatar of an
auxiliary twist with ramification at most $c_{\rm ram}$; let $(w_j,\tau_j,\varphi_j)_{j\in J}$ be a triangle as in
\cref{thm:p7-even} (with $h_0\le v(\NGL)$); let $(u_x)_{x\in Y}$ be finitely many conjugate self-dual representations of the
type of $V$ and level $Q\cup\overline Q\cup\{w_j,\bar w_j\}$ with $(u_x(g)-\psi(g))(u_x(g)-1)=0$ on inertia above $Q\cup\overline Q$;
let $\mathcal X\subset Y$ be the $x$ with $\tr u_x=\psi\tr R_x+\sum_{e<t'}\cyc^{-e}$ for rows $R_x$ with twisted lattices; let
$S$ be an algebra of families (indexed by $Y$) of polynomials in variables $X_j$ ($j\in J$) and $\mathcal J\subset S$ an
$S$-module containing $\ell^{\nu}$ times all traces and the traces of $\tau_j-1-X_j(\varphi_j-1)H_j(\varphi_j)$ with
$H_j(1)=1$. Suppose that at one $\pi\in\mathcal X$, $\len\Sel_Q(T_\pi\otimes K/\cO)\le\mathrm{sel}$. Then there is
$f\in S$ (the \emph{Ribet element}) with $f\cdot\det(1-u_x(g))\in\mathcal J$ for all $g$, with no monomial on $\mathcal X$
properly dividing $\prod_jX_j$, whose coefficient $d$ of $\prod_jX_j$ at $\pi$ satisfies
\[
v(d)+2v(\NGL)\ \le\ \mathrm{sel}+2t'c_{\rm ram}+n\cdot\locl+e_\ell .
\]
\end{theorem}
Proved in \cref{sec:p7-ribet}.

\begin{theorem}[\NumberTag{AUT}\,\NumberTag{LIN}\enspace C5.9, one auxiliary level]\label{thm:p7-auxlevel}
For the spaces of lifts of \cref{thm:p7-rows} and a triangle of Taylor--Wiles places, there is a deep auxiliary level at
the places $w_j$ at which the trace to the old level, deformed by one parameter $X_j$ per place, satisfies the ties
$\tau_j-1=X_j(\varphi_j-1)H_j(\varphi_j)$ on forms (so that the trace ideal of the deformed Hecke algebra contains the
relations of \cref{thm:p7-ribet}), and the top coefficient of the Ribet element clears the denominator of the projection
onto the lifts: there is an operator $\Lambda$ on $Z$, diagonal in a basis of lifts, with eigenvalues of valuation at most
$\mathrm{sel}+2t'c_{\rm ram}+n\cdot\locl+e_\ell$, taking $\pr_Zy$ to an integral form for every integral $y$ that is $(e,Z^\perp)$-tested, $e$ the idempotent of the precise form \cref{thm:p7r-auxlevel-precise}.
\end{theorem}
Proved in \cref{sec:p7-ribet}.

\begin{theorem}[\NumberTag{LIN}\enspace C5.10, denominators]\label{thm:p7-denominators}
Let $\vartheta$ be a twist, auxiliary at $\ell$ with ramification at most $e'_\ell$, such that every row $R$ of
\cref{thm:p7-rows} satisfies \cref{thm:p7-twist}(ii) for $\psi_\vartheta$. Then:
\textup{(a)} $L_j(\vartheta)$ has denominator at most $\beta_\ell\log\ell$ at $\iota$ for $e_0$ (per unit of rank $r$), with
the extra integrality of \cref{lem:p7-gram};
\textup{(b)} for each main pair $p$ for $j$, $\C\Xi_p(\vartheta)$ has denominator at most $\beta_\ell\log\ell$ at $\iota$ for
$e_{X-1}$ (per unit of rank $1$), and
$|\iota\langle\pr\Xi,\pr\Xi'\rangle|\le\ell^{\beta_\ell+v_\ell(\hU)}$ for test forms $\Xi,\Xi'$.
\end{theorem}
Proved in \cref{sec:p7-denominators}.

\begin{theorem}[\NumberTag{GAL}\enspace C5.11, assembly]\label{thm:p7-assembly}
\Cref{thm:p7-main,thm:p7-main-strong} hold.
\end{theorem}
Proved in \cref{sec:p7-assembly}.

\subsection{Dependencies}\label{subsec:p7-deps}
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.53\linewidth}>{\raggedright\arraybackslash}p{.18\linewidth}@{}}
\toprule
unit & uses & used by\\
\midrule
F1 (cited, \cref{sec:p7-galois}) & literature & C5.1, C5.9\\
C5.1 rows & F1, Part~III (labels, transfer), Part~VI (single lifts; killed lemma) & C5.2, C5.5, C5.8, C5.10\\
C5.2 balanced lattices & C5.1, Bloch--Kato, local Euler characteristic & C5.4, C5.5\\
C5.3 local loss & $p$-adic Hodge theory (Fontaine--Laffaille, Kisin), local duality & C5.8\\
C5.4 tied Selmer groups & C5.2, Greenberg--Wiles, Chebotarev, class field theory & C5.5\\
C5.5 twist & C5.4, \cref{prop:p7-measure} & C5.10, C5.11\\
C5.6 even classes & Chebotarev, Kummer theory over $\Ep$, C5.7 & C5.8\\
C5.7 odd classes & Stickelberger, Voronoi, Kolyvagin--Rubin, class field theory & C5.6, C5.8\\
C5.8 Ribet with ties & C5.1, C5.3, C5.6, C5.7, C5.9 & C5.10\\
C5.9 auxiliary level & F1 (local--global at $v\nmid\ell$), Part III & C5.8, C5.10\\
C5.10 denominators & C5.1, C5.5, C5.8, C5.9 & C5.11\\
C5.11 assembly & C5.5, C5.10, Part II (scales, heights) & Part VI\\
\cref{prop:p7-measure} (Part~VI, \xlab{p6:thm:interpolation}) & Part~VI; through it Part~IV lemmas (CM curves, theta products) & C5.5\\
\bottomrule
\end{tabular}
\end{center}
The Greenberg--Wiles formula enters C5.2 and C5.4; Chebotarev's theorem and class field theory enter C5.4--C5.6; F1 enters C5.1
and C5.9; no \emph{theorem} enters from Theorems~A and~B, but through
\cref{prop:p7-measure} this Part depends on Part~IV lemmas on CM theta functions (the module of Theorem~A). There is no cycle.

\subsection{The budget}\label{subsec:p7-ledger}
All quantities below are attached to $\Dat$ and a prime $\ell$; $v_\ell$ is the $\ell$-adic valuation of an integer.

\begin{longtable}{>{\raggedright}p{0.27\linewidth}>{\raggedright}p{0.3\linewidth}>{\raggedright}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.13\linewidth}}
\toprule
term & value at $\ell$ & $\sum_{\ell\in T}(\cdot)\log\ell\le$ & origin\\
\midrule
\endhead
local loss $\locl$ & $4f\lambda_\ell$, $\lambda_\ell$ as in \cref{thm:p7-localloss} & $4\cdot10^6e^{180}f\frac mk\,b\log b$ & C5.3\\
twist allowance $e'_\ell$ (Selmer length, ramification, $L$-ratios) & $(4f+3)\,r\,v_\ell(\NGL)+2^{-\ell}$ & $x^{999}$ & C5.2, C5.5\\
error $e_\ell$ & $t\,v_\ell(X)+\bigl(8ft+2+(4t+1)h^{22}+h\bigr)v_\ell(\NGL)$ & $x^{4000}$ & C5.6--C5.8\\
group order & $v_\ell(\NGL)$ & $\log\NGL$ & C5.10\\
class number of $\UU(1)$ & $v_\ell(\hU)$ & $x^{31}$ & C5.10(b)\\
\midrule
clearing bound $\beta_\ell$ & $\locl+(1+2t)e'_\ell+e_\ell+v_\ell(\NGL)$ & & C5.10\\
$\gamma_\ell$ & $(\beta_\ell+v_\ell(\hU))\log\ell$ & $\le\Bnull$ & C5.11\\
\bottomrule
\end{longtable}

\noindent\emph{Reading of the budget.} Only the local loss is of main-term size: since $m\le2\sqrt x$ and
$\Bnull=fxb\log^3b/(mk)$,
\[
\frac{\Bnull}{4\cdot10^6e^{180}f(m/k)b\log b}=\frac{x\log^2b}{4\cdot10^6e^{180}m^2}\ \ge\ \frac{\log^2b}{1.6\cdot10^{7}e^{180}},
\]
so the local loss fits with a margin of order $\log^2b$, and any bound for it that is worse by a factor larger than this
margin (for instance a bound of the shape ``weight times rank'' per prime, $\asymp b$ for every $\ell\le2b$, whose sum is
$\asymp b^2$) breaks the budget. All other terms have total size at most $x^{4000}$, while $\Bnull\ge b/(mk)$ and $b\ge x^{10^{12}}$ (Part~II, Lemma~\xlab{lem:data-basic}(i)).
The individual sums use only $\sum_{\ell\in T}v_\ell(A)\log\ell\le\log A$ for a positive integer $A$, $\sum_\ell2^{-\ell}\log\ell\le2$,
$\log h_E\le x^{30}$, the bound for $X$ of \cref{thm:p7-odd}, and the scale inequalities of Part~II (\cref{sec:p7-assembly}).
\providecommand{\gRec}{\operatorname{rec}}
\providecommand{\gBC}{\operatorname{BC}}
\providecommand{\gSp}{\operatorname{Sp}}
\providecommand{\gHT}{\operatorname{HT}}
\providecommand{\gArt}{\operatorname{Art}}
\providecommand{\gspan}{\operatorname{span}}

\section{Galois representations of definite unitary eigenforms, and rows}\label{sec:p7-galois}

\subsection*{What is proved, why, and how}
This section proves \cref{thm:p7-F1} (in the precise form \cref{thm:p7g-F1-precise}, with the local--global statements at
the level places in \cref{prop:p7g-iwahori}) and \cref{thm:p7-rows} (C5.1, in the precise form \cref{thm:p7g-rows-precise}).
\emph{Why it is needed.} Ribet's method (\cref{sec:p7-ribet}) turns a denominator into Galois cohomology classes of the
representations attached to the twisted lifts; the cost of those classes is controlled (\cref{sec:p7-selmer,sec:p7-twist})
only for representations with the properties (Row1)--(Row7) of a \emph{row} (\cref{def:p7-row}). In the reading through
divisibility, amplification and cost control, this section is the entrance of \emph{cost control}: it supplies the
Galois-theoretic objects on which every later bound is computed.
\emph{What it depends on.} The Galois representations of Part~VIII (Theorem~\xlab{p8:thm:main} of Part~VIII and Theorem~\xlab{p8:thm:levels} of Part~VIII, constructed there following the
formal proof; the statements used are collected in Part~VIII, \S\xlab{p8:sec:interface}), Part~II (the data, in particular the congruences satisfied by $p_0,p_1$),
one input of Part~III (the multiplicity transfer between the $W_j$, Theorem~\xlab{p3:thm:transfer}), the single lifts (Part~VI, Definition~\xlab{p6:def:singlelift}) and their
$\mathsf G$-equivariance (Part~VI, Lemma~\xlab{p6:lem:singleequiv}), and the
unramified theta correspondence (F2a), which is Part~VI's Lemma~\xlab{p6:sl:lem:killed} (proved there; \cref{lem:p7g-F2}); the character identity (F2b) is
proved here.
\emph{Main idea.} The eigenforms on $V_j$ are theta lifts; their Galois representations are, on traces, a twisted
irreducible block plus the string $\bigoplus_{e<t}\cO(-e)$, because their Satake parameters are those of the source plus a
string. The block is the representation of a good eigenform on the definite space $W_m$; its tame inertia at the chosen places
acts through the roots of a primitive label, and this \emph{metacyclic} local structure at one level prime different
from $\ell$ gives the big image, the scalars and the inertial scalar of a row.
\emph{Where it is used.} C5.2 (\cref{sec:p7-selmer}), C5.5 (\cref{sec:p7-twist}), C5.8--C5.10 (\cref{sec:p7-ribet,sec:p7-denominators});
\cref{prop:p7g-iwahori} is quoted in \cref{sec:p7-ribet}.

\emph{Relation to the formal proof.} The Galois representations are those of the formal proof, in its weak form (``characteristic
polynomials $\ell$-adically close to Hecke polynomials at most Frobenius elements''; Part~VIII, \S\xlab{p8:sec:interface}), and every use below
is argued from that form, as in the formal proof (Part~VIII, \S\xlab{p8:sec:downstream}). What the literature would give, and why it is
not cited, is \cref{rem:p7g-literature}.

\subsection{Conventions}\label{subsec:p7g-conv}
Throughout, $\iota\colon\C\to\Qlbar$ is fixed and suppressed when harmless. \emph{Frobenius elements in this Part are geometric.}
For a finite place $w$ of $E$, $q_w=\#k_w$,
$\Frob_w\in G_w$ is a geometric Frobenius (inverse to $x\mapsto x^{q_w}$ on the residue field), $I_w\supset P_w$ are the inertia and wild inertia groups, and
$\cyc(\Frob_w)=q_w^{-1}$ for $w\nmid\ell$. Local class field theory $\gArt_w\colon E_w^\times\to G_w^{\rm ab}$ sends
uniformisers to geometric Frobenius elements; precisely, $\gArt_w(x)=(x,E_w^{\rm ab}|E_w)^{-1}$ with Neukirch's norm residue symbol
\cite[Ch.~V, \S1, pp.~320--321]{Neukirch1999}. Hodge--Tate weights are normalised so that $\cyc$ has
Hodge--Tate weight $-1$ (the jumps of Part~VII, \cref{def:p7l-jumps}, and of Part~VIII, Theorem~\xlab{p8:thm:main}(ii)(b) of Part~VIII); for an embedding $\sigma\colon E\to\C$ the multiset $\gHT_\sigma(\rho)$ is
read at the embedding $\iota\circ\sigma$ of $E$ into $\Qlbar$ (this is the convention of the jumps $J_\sigma$ in
\cref{def:p7-row}).

\emph{Algebraic Hecke characters.} An algebraic Hecke character $\chi\colon\mathbb A_E^\times/E^\times\to\C^\times$ has
\emph{infinity type} $(n_\sigma)_\sigma$ (integers indexed by the embeddings $\sigma\colon E\to\C$) if its restriction to
$(E\otimes_\Q\R)^\times=\prod_{\tau\in\Phi}\C^\times$ is $z\mapsto\prod_\sigma\sigma(z)^{-n_\sigma}$, where $\sigma(z)=z_\tau$ or $\bar z_\tau$ for $\sigma$
above $\tau$; with this sign convention the idelic norm $|\cdot|$ has infinity type $(-1)_\sigma$ and its avatar is $\cyc$. Such a $\chi$
has an $\ell$-adic avatar $\chi_\iota\colon G_E\to\Qlbar^\times$ with
$\chi_\iota(\Frob_w)=\iota\chi(\varpi_w)$ at finite $w\nmid\ell$ where $\chi$ is unramified, unramified outside $\ell$ and the conductor of $\chi$
\cite[Ch.~II, \S2.3 Prop., pp.~II-11--12; \S2.5 Prop.\ and Remark~(d),(e), pp.~II-18--19; \S2.7, p.~II-24]{Serre1968}. (Serre's Frobenius is
arithmetic; with our geometric normalisation, $\chi_\iota$ is Serre's character attached to $\chi^{-1}$.)
Serre proves this for the characters of his groups $S_{\mathfrak m}$; that an algebraic Hecke character is one of them is an exercise there
(p.~II-17) and ``easily seen'' (p.~II-24), so we construct $\chi_\iota$ directly. As $\chi(x)=1$ for $x\in E^\times$, the finite part
satisfies $\chi_f(x)=\prod_\sigma\sigma(x)^{n_\sigma}$. Put $\psi(a)=\iota(\chi_f(a_f))\prod_\sigma\gamma_\sigma(a_\ell)^{-n_\sigma}$ on
$\mathbb A_E^\times$, where $\gamma_\sigma$ is the continuous extension of $\iota\circ\sigma$ to the factor of $E\otimes\Q_\ell$ it induces.
Then $\psi(E^\times)=1$, $\psi$ is trivial on $(E\otimes\R)^\times$, and on an open subgroup $U$ of the finite ideles on which $\chi_f=1$ it
is the continuous algebraic map $a\mapsto\prod_\sigma\gamma_\sigma(a_\ell)^{-n_\sigma}$; as $\mathbb A_E^\times/E^\times(E\otimes\R)^\times U$
is finite, $\psi$ takes values in a finite extension $L$ of $\Q_\ell$ and is continuous; taking $U$ compact, $\psi(\mathbb A_E^\times)$ is a
finite union of cosets of the compact group $\psi(U)$, so lies in $\cO_L^\times$. By global class field theory (the Artin reciprocity law and
the existence theorem, in the form of \cite[Ch.~VI, (5.5) Thm.\ and (5.6) Prop., p.~391; (6.1) Thm., pp.~395--396]{Neukirch1999}, with the
passage to infinite extensions of \cite[Ch.~IV, (6.4) Prop., p.~302, and p.~303]{Neukirch1999}) it factors through
$G_E^{\rm ab}$, through the reciprocity map whose local components are the $\gArt_w$: for $n\ge1$ the subgroup $V_n=\psi^{-1}(1+\ell^n\cO_L)$
of $C_E=\mathbb A_E^\times/E^\times$ is open, hence closed, of finite index, so by (6.1) $V_n=N_{L_n|E}C_{L_n}$ for a finite abelian extension
$L_n/E$, with $L_n\subseteq L_{n+1}$; by (5.5), $\psi\bmod(1+\ell^n\cO_L)$ factors through $(\ ,L_n|E)\colon C_E\to G(L_n|E)$; these
factorisations are compatible under restriction (Ch.~IV, (6.4)), so $\psi(a)=\phi((a,E^{\rm ab}|E))$ for a continuous
$\phi\colon G_E^{\rm ab}\to\cO_L^\times$; and $g\mapsto\phi(g)^{-1}$ composed with $\gArt(a)=(a,E^{\rm ab}|E)^{-1}$ is $\psi$, where
$\gArt$ restricts to $\gArt_w$ on $E_w^\times$ by (5.6) and \S\ref{subsec:p7g-conv}; this is $\chi_\iota$. It is trivial on $\cO_w^\times$ at $w\nmid\ell$ where $\chi$ is unramified, and there
$\psi(\varpi_w)=\iota\chi(\varpi_w)$, which is $\chi_\iota(\Frob_w)$ as $\gArt_w$ sends uniformisers to geometric Frobenius elements.
Its restriction to a decomposition group $G_w$, $w\mid\ell$, is, through local class field theory, the algebraic character
$x\mapsto\prod_\sigma\gamma_\sigma(x)^{-n_\sigma}$ (product over the $\sigma$ for which $\iota\circ\sigma$ induces $w$; $\gamma_\sigma\colon E_w\to\Qlbar$ the
continuous extension of $\iota\circ\sigma$) on the open subgroup of $\cO_w^\times$
on which the local component $\chi_w$ is trivial; in particular on all of $\cO_w^\times$, i.e.\ on all of inertia, if $\chi$ is unramified at $w$
(Serre's locally algebraic characters, loc.\ cit., Remark~(e): the formula holds on the units $U_{w,\mathfrak m}$ congruent to $1$ modulo a
modulus $\mathfrak m$ of definition of $\chi$, and $U_{w,\mathfrak m}=\cO_w^\times$ when $w\notin\operatorname{Supp}\mathfrak m$, which one may arrange
when $\chi$ is unramified at $w$).
We use the following declared input, not proved here.
\begin{itemize}
\item[(LA)] \emph{Let $\chi$ be an algebraic Hecke character of $E$ of infinity type $(n_\sigma)_\sigma$ as above, $\iota\colon\C\to\Qlbar$, and $w\mid\ell$. Then
$\chi_\iota|_{G_w}$ is potentially crystalline; it is crystalline if $\chi$ is unramified at $w$; and for an embedding $\gamma\colon E_w\to\Qlbar$ its
Hodge--Tate weight at $\gamma$ is $n_\sigma$, $\sigma=\iota^{-1}\circ\gamma|_E$, in the convention in which $\cyc$ has weight $-1$.}
\end{itemize}
The Hodge--Tate property and the weights are Serre's; the crystalline clauses are derived from Fontaine's theorem on $p$-divisible groups
\cite[Thm.~6.2, p.~565]{Fontaine1982} through the Lubin--Tate character, using the facts (LT) (all proved here: (LT)(a) is
\cref{p7:gf:LT-a}; (LT)(b) is proved from Fontaine's expos\'e, (LT)(c) is
\cref{p7:gf:bmax}(d), (e)); see the sources and \cref{p7:gf:LA-crys} below. Fontaine's Ast\'erisque expos\'e \cite{Fontaine1994} gives the framework
(potentially crystalline means crystalline over a finite extension, \cite[5.6.8~(iii), pp.~169--170]{Fontaine1994}).
\emph{Sources for (LA).} (1) \emph{Hodge--Tate property and weights.} That $\chi_\iota$ is locally algebraic is
\cite[Ch.~II, \S2.5, Remark~(e)]{Serre1968}. For locally algebraic abelian representations Serre proves the Hodge--Tate property and reads off the
weights from the algebraic part \cite[Ch.~III, \S1.2, Theorem (Tate), p.~III-7; Appendix, A5, Thm.~2, p.~III-44, Corollary, p.~III-45, and
Lemma~2, pp.~III-45--46; A6, Props.~5--6, pp.~III-48--50]{Serre1968}. Serre works with the arithmetic reciprocity map and with the decomposition of
$\C_\ell\otimes V$ into pieces $\C_\ell(\chi^i)$, in which the cyclotomic character has weight $+1$. Translated to our conventions: for a uniformiser
$\varpi$ of $F=E_w$, let $\Gamma$ be a Lubin--Tate formal $\cO_F$-module for $\varpi$ \cite[Ch.~V, (4.5) Def., p.~343]{Neukirch1999} and define the
Lubin--Tate character $\chi_\varpi\colon G_F\to\cO_F^\times$ as the character by which $G_F$ acts on its Tate module $V_\ell(\Gamma)$, a one-dimensional
$F$-vector space. By \cite[Ch.~V, (5.5) Thm., p.~349]{Neukirch1999} ($(a,L_n|F)\lambda=[u^{-1}]_\Gamma(\lambda)$ for $a=\varpi^mu$, with the arithmetic
reciprocity map) and $\gArt_w(a)=\mathrm{Art}^{\rm arith}(a^{-1})$, $\chi_\varpi(\gArt_w(\varpi^mu))=u$ for $u\in\cO_F^\times$, $m\in\Z$ (consistent with
Serre's Example~2, p.~III-3, which gives $u\mapsto u^{-1}$ for the arithmetic map); by Lemma~2 of A5,
$\gamma\circ\chi_\varpi$ has weight $-1$ at $\gamma$ and $0$ at the other embeddings $F\to\Qlbar$, in the convention of (LA). On an open subgroup of
$\cO_F^\times$, $\chi_\iota\circ\gArt_w$ is $u\mapsto\prod_\gamma\gamma(u)^{-n_\sigma}$ ($\sigma=\iota^{-1}\circ\gamma|_E$), so $\chi_\iota|_{G_w}$ agrees on an
open subgroup of inertia with $\prod_\gamma(\gamma\circ\chi_\varpi)^{-n_\sigma}$, and by A5, Thm.~2, its weight at $\gamma$ is $(-n_\sigma)(-1)=n_\sigma$.

(2) \emph{Crystalline clauses.} These postdate Serre's book. They are derived in \cref{p7:gf:LA-crys} from Fontaine's theorem that Tate modules
of $p$-divisible groups are crystalline, through the Lubin--Tate group, using the following facts.
\begin{itemize}
\item[(LT)] (a) (proved in \cref{p7:gf:LT-a} below) The Lubin--Tate formal
$\cO_F$-module $\Gamma$ above is an $\ell$-divisible group over $\cO_F$ (the action of $G_F$ on $V_\ell(\Gamma)$ through $\chi_\varpi$ is the definition
of $\chi_\varpi$, computed above from Neukirch's (5.5)). (b) A representation of $G_F$ on a finite-dimensional $\Q_\ell$-vector space on which inertia
acts trivially is crystalline: by \cite[Exp.~III, \S5.1.5, Proposition, p.~157]{Fontaine1994} crystallinity may be tested on the inertia group,
where the representation is a sum of copies of the trivial one, which is crystalline (as a representation of the inertia group $I_F=\mathrm{Gal}(\bar P/P)$, with $P$ as in
loc.\ cit.\ \S5.1.5, its $D_{\rm cris}$ is $(B_{\rm cris})^{I_F}=P_0$, of dimension one, by \cite[Exp.~III, Prop.~5.1.2~(i), p.~155]{Fontaine1994} applied to $P$,
which satisfies the standing hypotheses of Exp.~III \S3; the rings $B_{\rm cris}$ for $P$ and for $F$ coincide, loc.\ cit.\ \S5.1.5). (c) Fontaine's ring $B$ of \cite[\S4]{Fontaine1982}, $B_{\rm cris}$ and Colmez's $B_{\max}$ define the same crystalline representations:
\cref{p7:gf:bmax}(d), (e), with $\ell$ in place of $p$ and $L=F$ (Fontaine states $B=\bigcap_n\varphi^n(B_{\rm cris})$ without proof
\cite[Exp.~II, 4.1.4, p.~84]{FontaineExpII1994}; (e) proves what is needed).
\end{itemize}
\begin{lemma}[\NumberTag{IW}\enspace (LT)(a)]\label{p7:gf:LT-a}
Let $F/\Q_\ell$ be finite of degree $h$, with ramification index $e$ and residue field of $q$ elements, $\varpi$ a uniformiser, and $\Gamma$ a
Lubin--Tate formal $\cO_F$-module for $\varpi$ \cite[Ch.~V, (4.4)--(4.5), p.~343]{Neukirch1999}. Then $\cO_F[[X]]$ is a free module of rank $\ell^h$
over its subring $\cO_F[[P]]$, $P=[\ell]_\Gamma(X)$, with basis $1,X,\dots,X^{\ell^h-1}$. Hence the kernels $\Gamma_n$ of $[\ell^n]_\Gamma$ form an $\ell$-divisible group
$\Gamma(\ell)$ of height $h$ over $\cO_F$ in the sense of \cite[\S1, pp.~73--74]{SerreBourbaki318}, and its Tate module is the Tate module $T_\ell(\Gamma)$ of
torsion points of $\Gamma$ in the maximal ideal of $\cO_{\overline F}$ used to define $\chi_\varpi$.
\end{lemma}
\begin{proof}
Tate's theorem \cite[(2.2), p.~162]{Tate1967}, stated there without proof (only the remark that the degree of the isogeny is a power of the residue characteristic is justified; \cite[Prop.~1, p.~162]{Tate1967} is explicitly sketched) and reported without proof in \cite[\S1, Example~4, p.~76]{SerreBourbaki318}, says: if $R$ is a complete noetherian local ring with
residue characteristic $\ell$ and $\Gamma$ a commutative formal group of dimension $d$ over $R$ (with algebra $A\cong R[[T_1,\dots,T_d]]$) such that
multiplication by $\ell$ is an isogeny of degree $\ell^h$, i.e.\ makes $A$ a free $A$-module of rank $\ell^h$, then the kernels $\Gamma_n$ of $\ell^n$
form an $\ell$-divisible group of height $h$ over $R$. Here $R=\cO_F$, $d=1$, and a Lubin--Tate module is a commutative formal group with an
$\cO_F$-action \cite[Ch.~V, (4.4)]{Neukirch1999}. We check the isogeny condition and then prove the conclusion directly.

Write $\ell=\varpi^eu$ with $u\in\cO_F^\times$. As $a\mapsto[a]_\Gamma$ is a ring homomorphism into the endomorphisms under composition,
$P=[u]_\Gamma\circ[\varpi]_\Gamma^{\circ e}$. Modulo $\varpi$, $[\varpi]_\Gamma\equiv X^q$ \cite[Ch.~V, (4.5)]{Neukirch1999} and $[u]_\Gamma\equiv\bar uX$ modulo
degree $2$ with $\bar u\ne0$ \cite[Ch.~V, (4.4)]{Neukirch1999}; so $P\equiv\bar uX^{N}+(\text{higher terms})$ modulo $\varpi$, with $N=q^e=\ell^h$, and $P(0)=0$.

\emph{Existence.} By Weierstrass division \cite[Prop.~7.2, p.~114]{Washington1997} (for the ring of integers $\cO_F$ of a finite extension of $\Q_\ell$;
$P$ has its coefficients of degree $<N$ in $\varpi\cO_F$ and that of degree $N$ a unit), every $g\in\cO_F[[X]]$ is $g=q_0P+r_0$ with $r_0\in\cO_F[X]$ of
degree $<N$. Dividing $q_0$, then the next quotient, and so on, gives $g=\sum_{k<K}r_kP^k+q_KP^K$ for every $K$. As $P\in(\varpi,X)$, $P^K\in(\varpi,X)^K$ tends
to $0$ in the $(\varpi,X)$-adic topology, for which $\cO_F[[X]]$ is complete; so $g=\sum_kr_kP^k$. Writing $r_k=\sum_{i<N}r_{k,i}X^i$ and
$c_i(Y)=\sum_kr_{k,i}Y^k\in\cO_F[[Y]]$, the series $c_i(P)$ converge and $g=\sum_{i<N}c_i(P)X^i$.

\emph{Uniqueness.} Suppose $\sum_{i<N}c_i(P)X^i=0$ with $c_i\in\cO_F[[Y]]$ not all $0$. Dividing by a power of $\varpi$ ($\cO_F[[X]]$ has no
$\varpi$-torsion) we may assume that some $c_i$ is nonzero modulo $\varpi$. Reduce modulo $\varpi$: in $k[[X]]$, $\bar P=\bar uX^N+\cdots$, so for
$\bar c_i\ne0$ the order of $\bar c_i(\bar P)X^i$ in $X$ is $N\cdot\mathrm{ord}_Y\bar c_i+i$. These orders are distinct for distinct $i<N$, so the term of least order
cannot cancel, a contradiction. (The case $i=0$ shows that $Y\mapsto P$ is injective, so $\cO_F[[P]]\cong\cO_F[[Y]]$.)

So $1,X,\dots,X^{N-1}$ is a basis, and multiplication by $\ell$ is an isogeny of degree $\ell^h$.

Put $P_n=[\ell^n]_\Gamma$ and $A_n=\cO_F[[X]]/(P_n)$. As $P_n=[u^n]_\Gamma\circ[\varpi]_\Gamma^{\circ en}\equiv\bar u^nX^{\ell^{nh}}+\cdots$ modulo $\varpi$,
Weierstrass division by $P_n$ \cite[Prop.~7.2, p.~114]{Washington1997} shows that $A_n$ is a free $\cO_F$-module with basis $X^i$, $i<\ell^{nh}$. Since
$[\ell^n]_\Gamma$ is an endomorphism of $\Gamma$, $P_n(\Gamma(X,Y))=\Gamma(P_n(X),P_n(Y))$ lies in the ideal $(P_n(X),P_n(Y))$, so the comultiplication
$X\mapsto\Gamma(X,Y)$, the counit $X\mapsto0$ and the inverse of $\Gamma$ pass to $A_n$: $\Gamma_n=\operatorname{Spec}A_n$ is a finite flat commutative group
scheme of rank $\ell^{nh}$ over $\cO_F$, condition (a) of the definition in \cite[\S1, pp.~73--74]{SerreBourbaki318}. As $[\ell]_\Gamma\in X\cO_F[[X]]$,
$P_{n+1}=[\ell]_\Gamma(P_n)$ is divisible by $P_n$, so $A_{n+1}\to A_n$ is a surjection compatible with these structures: $i_n\colon\Gamma_n\to\Gamma_{n+1}$ is
a homomorphism and a closed immersion (condition (b)), and the kernel of $\ell^n$ on $\Gamma_{n+1}$ is $\operatorname{Spec}A_{n+1}/(P_n)=\operatorname{Spec}A_n=\Gamma_n$
(condition (c)). So $(\Gamma_n,i_n)$ is an $\ell$-divisible group of height $h$; this is the case needed here of \cite[(2.2), p.~162]{Tate1967}, whose definition \cite[(2.1), p.~161]{Tate1967} is that of Serre's report. Its points with values in $\cO_{\overline F}$ (equivalently in $\overline F$, $\Gamma_n$ being finite and flat, \cite[(2.4), pp.~167--168]{Tate1967}) are
the zeros of $P_n$ in the maximal ideal of $\cO_{\overline F}$ with the group law $\Gamma$ (the image $\lambda$ of $X$ under a homomorphism $A_n\to\cO_{\overline F}$
satisfies $\lambda^{\ell^{nh}}=\sum_{i<\ell^{nh}}r_i\lambda^i$ with $r_i\in\varpi\cO_F$, the remainder of the division of $X^{\ell^{nh}}$ by $P_n$ being $0$ modulo $\varpi$
by the uniqueness of that division over $k$, so $\lambda$ has positive valuation); as $[u^n]_\Gamma$ is invertible, these are the
$\varpi^{en}$-torsion points of $\Gamma$, and the limit over $n$ is $T_\ell(\Gamma)$ with its action of $G_F$.
\end{proof}
 A representation with coefficients in a finite extension $L$ of $\Q_\ell$ is called crystalline (potentially crystalline) if the underlying
$\Q_\ell$-representation is.

\begin{lemma}[\GeometryTag{HOD}\enspace Crystalline clauses of (LA)]\label{p7:gf:LA-crys}
Assume \textup{(LT)}. In the situation of \textup{(LA)}, $\chi_\iota|_{G_w}$ is potentially crystalline, and it is crystalline if $\chi$ is
unramified at $w$.
\end{lemma}
\begin{proof}
Write $G=G_w=G_F$. \emph{Coefficients.} The image of the continuous character $\chi_\iota|_G$ is compact; $\Qlbar^\times$ is the countable union of
the closed subgroups $L^\times$, $L$ finite over $\Q_\ell$, so by Baire's theorem some $\chi_\iota^{-1}(L^\times)$ contains an open subgroup of $G$,
of finite index, and the image lies in a finite extension. Fix a finite Galois extension $L/\Q_\ell$ containing it and all $\gamma(F)$.
\emph{Lubin--Tate pieces.} $V=V_\ell(\Gamma)$ is crystalline by \cite[Thm.~6.2~(i), p.~565]{Fontaine1982} (with \textup{(LT)}(a), (c)); this is
a $\Q_\ell$-representation on which $G$ acts $F$-linearly through $\chi_\varpi$. For $\gamma\colon F\to L$, the $L$-valued character
$\gamma\circ\chi_\varpi$ is the representation $L\otimes_{F,\gamma}V$, a quotient of $L\otimes_{\Q_\ell}V\cong V^{[L:\Q_\ell]}$; so it is crystalline,
since crystalline representations are stable under direct sums and quotients \cite[Thm.~5.2~(i), p.~561]{Fontaine1982}. The same theorem
(tensor products and duals) shows that products and inverses of crystalline $L$-valued characters are crystalline: a product $\eta\eta'$ is a
quotient of $\eta\otimes_{\Q_\ell}\eta'$, and the $L$-dual of $\eta$ is isomorphic to its $\Q_\ell$-dual through the trace form of $L/\Q_\ell$.
\emph{The quotient.} Put $\psi=\chi_\iota|_G\cdot\prod_\gamma(\gamma\circ\chi_\varpi)^{n_\sigma}$. By the description of $\chi_\iota$ on inertia recalled in
\cref{subsec:p7g-conv}, $\psi(\gArt_w(u))=\prod_\gamma\gamma(u)^{-n_\sigma}\cdot\prod_\gamma\gamma(u)^{n_\sigma}=1$ for $u$ in an open subgroup $U$ of
$\cO_F^\times$, and for $U=\cO_F^\times$ if $\chi$ is unramified at $w$. The subgroup $\varpi^{\Z}U$ has finite index in $F^\times$; let $F'/F$ be
the finite abelian extension with norm group $\varpi^{\Z}U$ (local class field theory). For $u'\in\cO_{F'}^\times$ the norm $N_{F'/F}(u')$ lies in
$\cO_F^\times\cap\varpi^{\Z}U=U$, so $\psi$ is trivial on $\gArt_{F'}(\cO_{F'}^\times)$, i.e.\ $\psi|_{G_{F'}}$ is unramified, hence crystalline by
\textup{(LT)}(b). Then $\chi_\iota|_{G_{F'}}=\psi\cdot\prod_\gamma(\gamma\circ\chi_\varpi)^{-n_\sigma}$ restricted to $G_{F'}$ is crystalline (restriction
to $G_{F'}$ preserves crystallinity, \cite[5.6, p.~564]{Fontaine1982}, and the previous paragraph). As $G_{F'}$ is open in $G$, $\chi_\iota|_G$ is
potentially crystalline in the sense of \cite[5.6, p.~564]{Fontaine1982}. If $\chi$ is unramified at $w$, take $U=\cO_F^\times$: then $\psi$ is
itself unramified, and $\chi_\iota|_G$ is crystalline.
\end{proof}
\emph{Relation to the literature.} Fontaine proves the crystalline property for $p$-divisible groups and the stability properties for
$\Q_p$-representations; he does not treat Lubin--Tate or Hecke characters. What is added here is the passage to $\Qlbar$-valued characters and to
Hecke characters through the Lubin--Tate character (the argument is ours, after the outline in the citation check); the per-embedding weights
are Serre's (item (1)), so the action of $\cO_F$ on the Lie algebra of $\Gamma$ is not needed.
 
The avatars $\psi_\vartheta$ of
\cref{def:p7-twist} and the characters $\chi_j,\chi_p,\chi^{\rm norm}$ below are of this kind.

\emph{Hecke polynomials.} Let $\mathsf X$ be a definite hermitian space of rank $n$ (Part~III, Definition~\xlab{p3:def:space}), $y$ an algebraic form on $\mathsf X$ and $w$
a place of $E$ split over $\Ep$ at which the level of $y$ is maximal, so that $\UU(\mathsf X)(\Ep_v)\cong\GL_n(E_w)$ ($v=w|_{\Ep}$) and
the spherical Hecke operators $T_{w,i}$ ($0\le i\le n$, $T_{w,0}=1$) of Part~III, Definition~\xlab{p3:def:heckeM}, act. If $T_{w,i}y=\lambda_iy$ for all $i$,
the \emph{Hecke polynomial} of $y$ at $w$ is
\[
H_{y,w}(X)=\sum_{i=0}^{n}(-1)^iq_w^{i(i-1)/2}\lambda_iX^i .
\]
A \emph{Hecke eigenform} is a
nonzero $y$ that is an eigenvector of all $T_{w,i}$ at all split $w$ outside a finite set.

\emph{Tame exponents and names.} Let $w$ be split (any residue characteristic), $p$ the residue characteristic, $f_0\ge1$, $Q_0=q_w^{f_0}-1$. Let
$T_w\colon\overline{k}_w^\times\to\C^\times$ be the faithful character $\theta$ fixed in Part~III, Definition~\xlab{p3:def:e0}(a) (the one that
defines the Green characters and hence the label idempotents $e_c$), for the residue field $\mathbb F=k_w$. For a character $\chi$ of $k_w^\times$
its \emph{name} is the unique $x=x(\chi)\in k_w^\times$ with $\chi(y)=T_w(y)^{j(x)}$ for all $y\in k_w^\times$, where $T_w(x)=e^{2\pi ij(x)/(q_w-1)}$
(the map $\chi\mapsto x(\chi)$ is a group isomorphism, since $T_w|_{k_w^\times}$ generates the characters of the cyclic group $k_w^\times$). An element $s\in I_w$ has \emph{tame exponent $a$ at level $f_0$}
if for a uniformiser $\varpi$ of $E_w$ and a root $z^{Q_0}=\varpi$ one has $T_w\bigl((s z/z)\bmod w\bigr)=e^{2\pi ia/Q_0}$
(here $G_w$ is the decomposition group $D_B$ of a place $B$ of $\Qbar$ above $w$, acting on the
algebraic closure $\overline{E_w}$ of $E_w$ in the completion of $\Qbar$ at $B$; $z\in\overline{E_w}$; and $\bmod w$ is the reduction of the valuation ring of
$\overline{E_w}$ to its residue field, identified with $\overline k_w$ by any $k_w$-embedding. By Part~VIII, Lemma~\xlab{p8:li:lem:dict}, tame exponents exist, and $P_{c,s}$
below does not depend on $z$, the uniformiser, this embedding, the representative $a$ or the level).
Every $s\in I_w$ has a tame exponent at every level, and
an element generating $I_w$ topologically modulo $P_w$ has all its tame exponents prime to $Q_0$ (Part~VIII,
Proposition~\xlab{p8:li:prop:exist} of Part~VIII, Lemma~\xlab{p8:li:lem:dict}).
For a polynomial $c\in k_w[X]$ with roots
$\xi\in\overline k_w^\times$ we write
\[
P_{c,s}(X)=\prod_{\xi}\bigl(X-\iota T_w(\xi)^{a}\bigr)\qquad(\text{roots with multiplicity}),
\]
for $s$ of tame exponent $a$ at a level $f_0$ for which all roots of $c$ lie in $k_w^{(f_0)}$; it does not depend on
the choices. \emph{``Inertia acts through the roots of $c$''} means $P_{c,s}(\rho(s))=0$ for all such $s$.

\subsection{The Galois representations}\label{subsec:p7g-F1}
Let $X$ be one of the definite hermitian spaces of Part~III, Definition~\xlab{p3:def:space} (the standard space $I_n$, in particular $W_m$, $V_j$, and the
spaces of rank $2z$ of the main pairs), $\lambda=(\lambda_\tau)_{\tau\in\Phi}$ a dominant weight, $\varsigma_\tau$ the
Harish-Chandra parameter of $\lambda_\tau$ ($\varsigma_{\tau,i}=\lambda_{\tau,i}+\tfrac{n+1}2-i$), and $y$ a Hecke eigenform
of weight $\lambda$ and open level $K=\prod_vK_v$. Let $S_y$ be the finite set of places $v$ of $\Ep$ at which $K_v$ is not
a hyperspecial maximal compact subgroup (for the forms of Part~III: the places below the chosen places, the places of
the twist $Q(\vartheta)$ and, on $W_j$, $V_j$, nothing else, because the lattices are self-dual and $E/\Ep$ is unramified at
all finite places, Part~II, Lemma~\xlab{lem:field2}(b)). For $\sigma\colon E\to\C$ above $\tau\in\Phi$ put $\epsilon_\sigma=+1$ if $\sigma$ is the
embedding of the CM type at $\tau$ and $\epsilon_\sigma=-1$ otherwise.

\begin{theorem}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace F1, form proved in Part~VIII]\label{thm:p7g-F1-precise}
For every prime $\ell$ (including $\ell=2$) and $\iota$ there is a continuous representation $\rho_y\colon G_E\to\GL_n(\Qlbar)$ (Part~VIII,
Theorem~\xlab{p8:thm:main}(i) of Part~VIII and Definition~\xlab{p8:def:choice} of Part~VIII) such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item[\textup{(1)}] \emph{(polarisation)} $\tr\rho_y(g^{\cc})=\cyc(g)^{1-n}\tr\rho_y(g^{-1})$ for all $g\in G_E$; the trace form $(A,B)\mapsto\tr(AB)$ on the
$\Qlbar$-span of $\rho_y(G_E)$ is non-degenerate, so $\rho_y$ is semisimple; and $\rho_y^{\cc}\cong\rho_y^\vee\otimes\cyc^{1-n}$;
\item[\textup{(2L)}] \emph{(approximation)} for every $\eta>0$, for most Frobenius data $(w,B,\varphi)$ (Part~VIII, Definition~\xlab{p8:def:datum} and Definition~\xlab{p8:def:most} of Part~VIII), every
coefficient of $\det(X-\rho_y(\varphi))-\iota P_{y,w}$ has absolute value $\le\eta$, where $P_{y,w}(X)=X^nH_{y,w}(1/X)$;
\item[\textup{(2K)}] \emph{(split places)} at every place $w\nmid\ell$, split over $\Ep$, with $w|_{\Ep}\notin S_y$ and $y$ an eigenvector of the $T_{w,i}$:
$\rho_y$ is unramified at $w$, and $\iota P_{y,w}$ kills $\rho_y(\varphi)$ for every geometric Frobenius $\varphi$ at every place of $\overline\Q$ above $w$; so
every eigenvalue of $\rho_y(\Frob_w)$ is the $\iota$-image of a root of $P_{y,w}$;
\item[\textup{(3)}] \emph{(unramified places)} $\rho_y$ is unramified at every finite $w\nmid\ell$ with $w|_{\Ep}\notin S_y$;
\item[\textup{(4)}] \emph{(places above $\ell$)} at $w\mid\ell$ with $w|_{\Ep}\notin S_y$, $\rho_y$ is crystalline, with jumps
$\{\tfrac{n-1}{2}-\epsilon_\sigma\,\varsigma_{\tau,i}:1\le i\le n\}$ at $\sigma$ above $\tau$, in the reading of Part~VIII, Theorem~\xlab{p8:thm:main}(ii)(b) of Part~VIII.
\end{enumerate}
Two continuous representations with non-degenerate trace form that satisfy \textup{(2L)} for $y$ have the same characteristic polynomials everywhere and are isomorphic; so $\rho_y$ depends only on the
Hecke eigenvalues of $y$ at split places outside a finite set.
\end{theorem}
\noindent
This is \cref{thm:p7-F1} in the form proved in Part~VIII. The literature's form (exact characteristic polynomials at every split place off $S_y$, a
Weil--Deligne statement, de Rham at all places above $\ell$) is not used; see \cref{rem:p7g-literature}. The clauses at the chosen places are
\cref{prop:p7g-iwahori} below.

\begin{proof}
(2L), (2K), (3), (4) are Part~VIII, Theorem~\xlab{p8:thm:main}(i), (ii) ($y$ is spherical at the places of $\Ep$ outside $S_y$); (1) is Proposition~\xlab{p8:prop:polar} of Part~VIII with
Lemma~\xlab{p8:lem:nondeg} of Part~VIII. Two representations with (2L) are attached to $P_y$ (continuous with non-degenerate trace form by hypothesis; (At3) is (2L)), so
Corollary~\xlab{p8:cor:unique} of Part~VIII applies; if $y,y'$ have the same Hecke eigenvalues at split places outside a finite set, $P_y$ and $P_{y'}$ agree outside a finite
set of places and a representation attached to one is attached to the other (Lemma~\xlab{p8:lem:filter}(c) of Part~VIII).
\end{proof}

\begin{remark}[Comparison with the stronger literature theorem]\label{rem:p7g-literature}
An earlier version of this Part used the following stronger literature route. The stronger form of \cref{thm:p7g-F1-precise} would follow from Labesse's weak base change to $\GL_n$ \cite{Labesse2011} and the Galois representations attached to regular algebraic polarised cuspidal representations as summarised in \cite{BarnetLamb2014}.
\TheDocumentCap{} does not use this stronger literature route to prove \cref{thm:p7g-F1-precise} or its consequences in this Part. It follows the construction of the formal proof (Part~VIII) and proves the weaker \cref{thm:p7g-F1-precise}: for every $\eta>0$, the characteristic polynomial of $\rho_y(\varphi)$ is within $\eta$ of $\iota P_{y,w}$ for most Frobenius data, and at a split spherical place the Hecke polynomial kills $\rho_y(\Frob_w)$ (every eigenvalue is a root; multiplicities are not controlled); at the level places only ``inertia acts through the roots of the label'' is proved (\cref{prop:p7g-iwahori}(a)), with no Weil--Deligne representation; de Rham is proved only at the spherical places above $\ell$ and at the level places; the polarisation is derived (Part~VIII, Proposition~\xlab{p8:prop:polar}). Every use in this Part is argued from this form (Part~VIII, \S\xlab{p8:sec:downstream}): by limits along the filter of most Frobenius elements, by ``every eigenvalue is a root'' with finite inertia, or by one congruence modulo the maximal ideal.
\end{remark}

\subsection{Local--global compatibility at the level places}\label{subsec:p7g-iwahori}
Let $w$ be a split place (in (a) also $w\mid\ell$) of residue characteristic $p$, $v=w|_{\Ep}$, and identify $G(\Ep_v)=\GL_n(E_w)$, $G(\cO_v)=\GL_n(\cO_w)$.
For a partition $n=d+\sum_{l=1}^st_l$, a label $c\in k_w[X]$ of degree $d$
(monic, squarefree, $c(0)\ne0$; Part~III, Definition~\xlab{p3:def:e0}; for $d=0$ the label is $c=1$, written $\emptyset$ in a type, with $\GL_0(k_w)=\{1\}$, $\Xi_1=1$ and $e_1=1$, so the condition on the first block
is empty) and
distinct characters $\chi_1,\dots,\chi_s$ of $k_w^\times$ whose names $x_l=x(\chi_l)\in k_w^\times$ (\cref{subsec:p7g-conv}) are not
roots of $c$, say that $y$ has \emph{parahoric type $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$} if every $k\in\GL_n(\cO_w)$ whose
reduction is block upper triangular (blocks $d,t_1,\dots,t_s$) acts on $y$ as $\prod_l\chi_l(\det\bar k_l)$ times the action of
its first diagonal block $\bar k_0\in\GL_d(k_w)$, and the latter generates a representation of $\GL_d(k_w)$ on which the label
idempotent $e_c$ of Part~III, Definition~\xlab{p3:def:e0}, acts as the identity.
 The label of the type is $c\cdot\prod_l(X-x_l)^{t_l}$. For $d=n$ (no characters) this is
``$y$ lies in the image of $e_c$'', the situation of the good forms at the chosen places; for $d=0$ it includes the parahoric
types at the places of $Q(\vartheta)$ (after a permutation of the basis: blocks $t',n$ with characters $1,\psi_w^{-1}$; see
\cref{subsec:p7g-base}).

\begin{proposition}[\NumberTag{AUT}\,\NumberTag{GAL}\enspace Tame level]\label{prop:p7g-iwahori}
Let $y$ and $\rho_y$ be as in \cref{thm:p7g-F1-precise}, and $w$ a split place, with $w\nmid\ell$ in (b) and (c).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Labels.)} If $y$ has parahoric type $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$, with label $C=c\prod_l(X-x_l)^{t_l}$ and $d=\deg c$, then, if $w\nmid\ell$, inertia acts
through the roots of $C$: $P_{C,s}(\rho_y(s))=0$ for every $s\in I_w$ of tame exponent $a$ at level $d!$ (roots with multiplicity). Consequently
$\rho_y(I_w)$ is finite of order prime to $p$, $\rho_y$ is trivial on the wild inertia $P_w$, $\rho_y(s)$ is semisimple and is killed by
$\prod_\xi(X-\iota T_w(\xi)^a)$ over the \emph{distinct} roots $\xi$ of $C$, and $\rho_y(I_{\bar w})$ is finite.
If $w\mid\ell$: $\rho_y|_{G_w}$ is potentially crystalline, with the jumps $\{\frac{n-1}2-\epsilon_\sigma\varsigma_{\tau,i}:1\le i\le n\}$ of
\cref{thm:p7g-F1-precise}(4) at the embeddings $\sigma$ attached to $w$, and for $s\in I_w$ of tame exponent $a$ at level $d!$ every polynomial vanishing at all
$\iota T_w(\xi)^a$ ($\xi$ a root of $C$), in particular $P_{C,s}$ and $X^{q_w^{d!}-1}-1$, vanishes on $D_{\rm pcris}$ through $s$. The same holds at $\bar w$
(also above $\ell$): $\rho_y|_{G_{\bar w}}$ is potentially crystalline with the same jumps, and $s\in I_{\bar w}$ is killed on $D_{\rm pcris}$ by $P_{C,\bar s}$,
$\bar s=\cc s^{-1}\cc\in I_w$, and by every polynomial vanishing at its roots (Part~VIII, Theorem~\xlab{p8:thm:levels}(a), Lemma~\xlab{p8:lem:lattice} of Part~VIII, Corollary~\xlab{p8:cor:labels}(d), and the local clauses at conjugate places after
Proposition~\xlab{p8:prop:polar} of Part~VIII).
Finally, for $s\in I_w$ whose image in $G_w^{\rm ab}$ is $\gArt_w(u)$, $u\in\cO_w^\times$, and a tame exponent $a$ of $s$ at any level,
$T_w(x(\chi))^a=\chi(\bar u)$ for every character $\chi$ of $k_w^\times$ (Part~VIII, Lemma~\xlab{p8:lem:tamedict}).
\item \emph{(Hecke operators equal Frobenius.)} Suppose $y$ is fixed by the pro-$p$ Iwahori subgroup at $w$ and the
stabiliser in $\GL_n(\cO_w)$ of the first coordinate line modulo $w$ acts on $y$ through $k\mapsto\chi(k_{11})$, where
$\chi$ is a character of $\cO_w^\times$ (trivial on $1+w$) and $\chi(u)^{n!}\ne1$ for a unit $u$. Let $U$ be the Hecke operator
of $\mathrm{diag}(\varpi,1,\dots,1)$ for the pro-$p$ Iwahori subgroup, $s=\gArt_w(\varpi)$ (a geometric Frobenius) and
$\tau=\gArt_w(u)\in I_w$. Then for every polynomial $G\in\C[X]$ and every matrix $M$,
\[
\iota^{-1}\tr\bigl((\rho_y(\tau)-1)M\bigr)\cdot G(U)y=\iota^{-1}\tr\bigl(G(\rho_y(s))(\rho_y(\tau)-1)M\bigr)\cdot y,
\]
where $\rho_y=\rho_x$ is the representation of the Hecke eigensystem $x$ of $y$ (Part~VIII, Definition~\xlab{p8:def:choice}): in particular, if $y$ is a
$U$-eigenvector, $\rho_y(s)$ acts on the image of $\rho_y(\tau)-1$ by $\iota$ of the eigenvalue of $U$ on $y$.
\item \emph{(Diamond operators.)} Suppose $\GL_n(\cO_w)$ acts on $y$ through $k\mapsto\chi(\det\bar k)$ for a character $\chi$ of
$k_w^\times$. Then for every $u\in\cO_w^\times$, $\rho_y(\gArt_w(u))=\iota\chi(\bar u)\cdot1$ is the scalar by which the diamond operator
$\langle u\rangle=\mathrm{diag}(u,1,\dots,1)$ acts on $y$; in particular $\iota^{-1}\tr((\rho_y(\gArt_w(u))-1)M)\,y=\iota^{-1}\tr(M)\,(\langle u\rangle-1)y$
for every matrix $M$. (The exponent of $\chi(\bar u)$ is $+1$ for $\gArt_w$ normalised as in \cref{subsec:p7g-conv}, by Part~VIII,
Lemma~\xlab{p8:lem:tamedict} of Part~VIII.)
\end{enumerate}
\end{proposition}
\begin{proof}
(a) is Part~VIII, Theorem~\xlab{p8:thm:levels}(a), with Corollary~\xlab{p8:cor:labels} of Part~VIII and, above $\ell$, Lemma~\xlab{p8:lem:lattice} of Part~VIII and Corollary~\xlab{p8:cor:labels}(d) of Part~VIII; at $\bar w$ the
local clauses at conjugate places after Proposition~\xlab{p8:prop:polar} of Part~VIII (P1-localdata, \xlab{p8:ld:prop:conj}(a)--(c), with $a=1-n$); the last sentence is Lemma~\xlab{p8:lem:tamedict} of Part~VIII.
(b) is proved in Part~VIII, \S\xlab{p8:ds:iwahori}, from Theorem~\xlab{p8:thm:levels}(b) of Part~VIII and Proposition~\xlab{p8:prop:sorted} of Part~VIII. (c) is Corollary~\xlab{p8:cor:diamond} of Part~VIII.
\end{proof}
\emph{Twisting a label.} Let $w$ be a split place, $k=k_w$ and $q=\#k$; labels, $j$, $j_d$, $\tau_P$ and $\Xi_c$ are those of Part~III,
Definition~\xlab{p3:def:e0}(a), for the faithful character $\theta=T_w$ (\cref{subsec:p7g-conv}), and names of characters are as there.
\begin{lemma}[\AnalysisTag{REP}\enspace twisting a label]\label{p7:gf:dz:twist}
Let $c$ be a label of degree $n$ over $k$, $\chi$ a character of $k^\times$ with name $x$, and $c'(X)=x^nc(x^{-1}X)$, the label whose roots are those of $c$
multiplied by $x$. Then $\Xi_c\cdot(\chi\circ\det)=\Xi_{c'}$. In particular, for $c=P$ irreducible of degree $d$ with a root $\xi$,
$\tau_P\cdot(\chi\circ\det)=\tau_{P'}$, where $P'$ is the minimal polynomial of $x\xi$, of degree $d$.
\end{lemma}
\begin{proof}
The roots $x\xi^{q^i}$ of $c'$ are distinct and nonzero, so $c'$ is a label, and for $P$ as stated the $d$ conjugates $(x\xi)^{q^i}=x\xi^{q^i}$ are distinct.
By the dictionary (Part~III, \xlab{p3:gf:green:dict}), $\tau_P=(-1)^{d-1}J_d(m)$ with $m=j_d(\xi)$ and $\tau_{P'}=(-1)^{d-1}J_d(m')$ with $m'=j_d(x\xi)=m+j_d(x)$.
By \cite[Example~(ii), pp.~430--431]{Green1955}, $J_d(m)=I^m_d[1]$ vanishes off the primary classes, and at a primary class $(f^\lambda)$, $f$ monic irreducible of
degree $e$, $|\lambda|e=d$, $\gamma$ a root of $f$, its value is Green's constant $k(\lambda,q^e)$ times $\sum_{i=0}^{e-1}T_w(\gamma)^{q^im}$. At that class $\det=N_{k_e/k}(\gamma)^{d/e}=N_{k_d/k}(\gamma)=\gamma^{(q^d-1)/(q-1)}$,
so $\chi(\det)=T_w(\gamma)^{j(x)(q^d-1)/(q-1)}=T_w(\gamma)^{j_d(x)}$, and the same holds with $\gamma^{q^i}$ in place of $\gamma$; hence
$\chi(\det)\,T_w(\gamma)^{q^im}=T_w(\gamma)^{q^i(m+j_d(x))}$ for every $i$, and $J_d(m)\cdot(\chi\circ\det)=J_d(m')$ on every class. For a general label,
$\Xi_c$ is induced from $\bigotimes_{P\mid c}\tau_P$ on the block upper triangular parabolic subgroup, and $\chi\circ\det$ restricted to it is $\bigotimes_P\chi\circ\det$ on
the diagonal blocks; by the formula for an induced class function \cite[\S7.2, p.~55]{Serre1977}, $\operatorname{Ind}(\varphi)(s)=\frac1{|H|}\sum_{t\in G,\,t^{-1}st\in H}\varphi(t^{-1}st)$, one has $\operatorname{Ind}(\varphi)\cdot\psi=\operatorname{Ind}(\varphi\cdot\psi|_H)$ for a class function $\psi$ on the whole group $G$ (as $\psi(t^{-1}st)=\psi(s)$ in each term; this is \cite[\S7.2, Remark~(3), p.~57]{Serre1977}), so $\Xi_c\cdot(\chi\circ\det)$ is induced from $\bigotimes_P\tau_P\cdot(\chi\circ\det)=\bigotimes_{P'\mid c'}\tau_{P'}$, i.e.\ it is $\Xi_{c'}$.
\end{proof}
\emph{Two supplementary proofs.} The following two items prove facts that were previously taken from sources that state them
without proof.

\begin{lemma}[\NumberTag{GAL}\enspace units and inertia]\label{p7:gf:small:units}
Let $F$ be a finite extension of $\Q_p$, $K$ a finite extension of $F$ in $\overline F$, $K^{\rm nr}\subseteq K^{\rm ab}$ the maximal unramified and the maximal
abelian extension of $K$ in $\overline F$, and $I_K=\Gal(\overline F/K^{\rm nr})$. Then the image of $I_K$ in $G_K^{\rm ab}=\Gal(K^{\rm ab}/K)$ is
$\Gal(K^{\rm ab}/K^{\rm nr})=\gArt_K(\cO_K^\times)$. More precisely, for every finite abelian extension $L/K$, with $M=L\cap K^{\rm nr}$, the norm
residue symbol maps $\cO_K^\times$ onto $\Gal(L/M)$.
\end{lemma}
\begin{proof}
We use Neukirch's local class field theory with its proofs: for a finite Galois extension $L/K$ the norm residue symbol
$(\ ,L|K)\colon K^\times\to\Gal(L/K)^{\rm ab}$ is surjective with kernel $N_{L|K}L^\times$ \cite[Ch.~V, (1.3), pp.~320--321]{Neukirch1999}
(from \cite[Ch.~IV, (6.3), pp.~300--302]{Neukirch1999}); for $L\subseteq L'$ finite Galois over $K$, $(a,L'|K)|_L=(a,L|K)$
\cite[Ch.~IV, (6.4), p.~302]{Neukirch1999}, which defines $(a,L|K)$ for infinite Galois $L/K$ by these restrictions (p.~303); and
$(a,K^{\rm nr}|K)=\varphi_K^{v_K(a)}$, $\varphi_K$ the Frobenius automorphism \cite[Ch.~IV, (6.5), p.~303]{Neukirch1999}. In Neukirch's
notation $\widetilde K=K^{\rm nr}$, and the inertia group $I_K$ of his Ch.~IV, \S4 is $\Gal(\overline F/K^{\rm nr})$ (Ch.~IV, \S4, p.~285;
Ch.~V, \S1, p.~320, where it is noted that the abstract notions agree with the concrete ones).

\emph{Finite level.} Let $L/K$ be finite abelian, $M=L\cap K^{\rm nr}$ and $f=[M:K]$; $M/K$ is the maximal unramified subextension of $L/K$
and $f$ is the inertia degree $f_{L|K}$ \cite[Ch.~IV, \S4, p.~286]{Neukirch1999}. For $u\in\cO_K^\times$, $(u,L|K)|_M=(u,M|K)=(u,K^{\rm nr}|K)|_M
=\varphi_K^{0}|_M=1$, so $(u,L|K)\in\Gal(L/M)$. Conversely let $t\in\Gal(L/M)$ and choose $a\in K^\times$ with $(a,L|K)=t$. Then
$1=t|_M=(a,M|K)=\varphi_K^{v_K(a)}|_M$, and $\varphi_K|_M$ generates $\Gal(M/K)$, of order $f$; so $f\mid v_K(a)$. Since
$v_K(N_{L|K}L^\times)=f_{L|K}\Z=f\Z$ \cite[Ch.~V, \S1, p.~320]{Neukirch1999} (from \cite[Ch.~II, (4.8)]{Neukirch1999}), there is $b\in L^\times$ with
$v_K(N_{L|K}b)=f$. Then $u=a\,N_{L|K}(b)^{-v_K(a)/f}$ is a unit, and $(u,L|K)=(a,L|K)=t$, the norms lying in the kernel. So $(\ ,L|K)$ maps
$\cO_K^\times$ onto $\Gal(L/M)$. (This is also the Corollary of \cite[Ch.~XIII, \S4, Prop.~13, p.~198]{Serre1979}, with the same proof.)

\emph{Passage to $K^{\rm ab}$.} Since $\Gal(K^{\rm nr}/K)\cong\widehat\Z$ is abelian, $K^{\rm nr}\subseteq K^{\rm ab}$, and restriction maps
$I_K=\Gal(\overline F/K^{\rm nr})$ onto $T=\Gal(K^{\rm ab}/K^{\rm nr})$. Let $H=\{(u,K^{\rm ab}|K):u\in\cO_K^\times\}$. For $u\in\cO_K^\times$,
$(u,K^{\rm ab}|K)|_{K^{\rm nr}}=(u,K^{\rm nr}|K)=1$ (both sides are determined by their restrictions to the finite subextensions of $K^{\rm nr}/K$, where
they agree by the finite level); so $H\subseteq T$. Conversely let $t\in T$. For each finite abelian $L/K$ in $K^{\rm ab}$, $t|_L$ fixes $L\cap K^{\rm nr}$,
so by the finite level the set $S_L=\{u\in\cO_K^\times:(u,L|K)=t|_L\}$ is non-empty; it is a coset of $\cO_K^\times\cap N_{L|K}L^\times$. This
subgroup is open in $\cO_K^\times$: $N_{L|K}L^\times$ is an open subgroup of $K^\times$ \cite[Ch.~V, (1.4), p.~321]{Neukirch1999}. Hence $S_L$ is open and
closed in $\cO_K^\times$, which is compact (a closed subset of $\cO_K$, compact by \cite[Ch.~II, (5.1), p.~135]{Neukirch1999}). If $L_1,\dots,L_r$ are
finite abelian over $K$ and $L=L_1\cdots L_r$, then $S_L\subseteq S_{L_1}\cap\dots\cap S_{L_r}$, since $(u,L|K)|_{L_i}=(u,L_i|K)$ and $t|_L$ restricts
to $t|_{L_i}$. So the closed sets $S_L$ have the finite intersection property, and there is $u\in\bigcap_LS_L$. Then $(u,K^{\rm ab}|K)$ and $t$ agree
on every finite abelian subextension, so $(u,K^{\rm ab}|K)=t$, and $H=T$. Finally $\gArt_K(x)=(x,K^{\rm ab}|K)^{-1}$ (\cref{subsec:p7g-conv}) and
$\cO_K^\times$ is a group, so $\gArt_K(\cO_K^\times)=H=T$.
\end{proof}

\begin{remark}[the case $\chi_0=1$ in \cref{lem:p7o-Lvalues}]\label{p7:gf:small:zeta}
For $\chi_0=1$, the primitive character of conductor $1$ ($\delta=0$, $L(s,\chi_0)=\zeta(s)$), the proof of \cref{lem:p7o-Lvalues} uses: \emph{for every
integer $e\ge1$, $\pi^{e/2}\Gamma(-e/2)\zeta(-e)$ is a finite non-zero multiple of $\zeta(1+e)$, and $\zeta(-e)=0$ if and only if $e$ is even.} This is proved
from the functional equation of the Riemann zeta function as proved in \cite[Ch.~VII, Thm.~(1.6), p.~425]{Neukirch1999}: $Z(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$
is holomorphic on $\C\smallsetminus\{0,1\}$ and $Z(s)=Z(1-s)$. At $s=-e$ ($e\ge1$, so $s\ne0,1$ and $1-s=1+e\ne0,1$) this gives
$\pi^{e/2}\Gamma(-e/2)\zeta(-e)=\pi^{-(1+e)/2}\Gamma((1+e)/2)\zeta(1+e)$, finite and non-zero, as $\Gamma$ has no zeros and $\zeta(1+e)\ne0$ by the Euler product
\cite[Ch.~VII, (1.1), p.~419]{Neukirch1999} (an absolutely convergent product of non-zero factors for $\Re s>1$). Hence $\zeta(-e)=0$ exactly when $\Gamma(-e/2)$ has a pole, i.e.\ when $e$ is even. Equivalently, by
\cite[Ch.~VII, Cor.~(1.7), pp.~426--427]{Neukirch1999}, $\zeta(-e)=2(2\pi)^{-1-e}\,e!\,\cos(\pi(1+e)/2)\,\zeta(1+e)$. (Washington's discussion
\cite[Ch.~4, pp.~30--31]{Washington1997} deduces the same vanishing pattern from the functional equation, which it states without proof.)
\end{remark}
 
\subsection{Arithmetic of labels}\label{subsec:p7g-labels}
We collect the elementary facts behind (Row4)--(Row7). Recall that $p_0,p_1$ are distinct primes with $q_2^2\mid p_i-1$ (Part~II, (L1)), each split completely in $E$ and $\equiv1\pmod9$ (Part~II,
Lemma~\xlab{lem:data-basic}(j)), where $q_2=(q_0d)^{s+6}$ is divisible by $2^{s}$, $3^s$ and $5^{s}$ because $2\cdot3\cdot5\mid18480\mid q_0$
(Part~II, Definition~\xlab{def:parameters} and \S\xlab{subsec:field}), with $2^s=m^{22}>m(4r+2)$ ((R1) of Part~II); in particular $9\mid p_i-1$. The chosen places $w$ above $p_i$ have $k_w=\mathbb F_{p_i}$,
and $\NGL=\prod_{w\in\Sigma_{\rm ch}}\#\GL_{rt}(k_w)$ is divisible by $p_i^d-1$ for $1\le d\le rt$ and $i=0,1$.

\begin{lemma}[\NumberTag{GAL}]\label{lem:p7g-units}
\textup{(a)} Let $u\ne1$ be a root of unity in $\Qlbar$. Then $v(u-1)=0$ unless the order of $u$ is a power of $\ell$.
If $u^N=1$, $u\ne1$, then $v(u-1)\le v(N)$.
\textup{(b)} For $1\le d\le rt$ and $i\in\{0,1\}$, $v(p_i^d-1)\le v(\NGL)$.
\end{lemma}
\begin{proof}
(a) If the order $m$ of $u$ is divisible by two distinct primes, $1-u$ divides $\Phi_m(1)=1$ times a unit; if $m=p^k$ with $p\ne\ell$,
$\prod_{u'}(1-u')=p$ over the primitive $p^k$-th roots, all factors integral and Galois conjugate, so each is a unit. If $u^N=1$,
$u\ne1$, then $1-u$ divides $\prod_{1\ne u'\in\mu_N}(1-u')=N$. (b) $p_i^d-1$ divides $\#\GL_{rt}(\mathbb F_{p_i})$, a factor of $\NGL$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Primitive labels]\label{lem:p7g-primitive}
Let $p\in\{p_0,p_1\}$, $r\ge3$ a power of $3$, $\xi\in\mathbb F_{p^r}^\times$ a generator, and $z\in\mathbb F_p^\times$ with
$z^{q_2}=1$. Then:
\textup{(a)} $\xi'=z\xi$ is a generator of $\mathbb F_{p^r}^\times$ (so the label scaled by $z$ is again primitive);
\textup{(b)} for $0\le a<b<r$ the element $\xi'^{p^a-p^b}$ does not have order a power of a prime; hence for any injective
character $\tau\colon\overline{\mathbb F}_p^\times\to\Qlbar^\times$, the $r$ numbers $\tau(\xi')^{p^a}$ are pairwise incongruent modulo the
maximal ideal, for every $\ell$;
\textup{(c)} $y=\prod_{a<r}\xi'^{p^a}=\xi'^{(p^r-1)/(p-1)}$ generates $\mathbb F_p^\times$, $\xi'^{p^a\cdot e}=y$ for
$e=(p^r-1)/(p-1)$ and all $a$, and if $y^x=1$ then $q_2\mid x$.
\end{lemma}
\begin{proof}
(a) Let $Q=p^r-1$. The subgroup of order dividing $q_2$ is generated by $\xi^{Q/q_2}$, so $z=\xi^{k}$ with $Q/q_2\mid k$. For a prime
$\pi\mid Q$: if $\pi\mid q_2$ then $v_\pi(Q)\ge v_\pi(p-1)\ge2v_\pi(q_2)$, so $\pi\mid Q/q_2$; if $\pi\nmid q_2$ then $\pi\mid Q/q_2$
as well. So every prime divisor of $Q$ divides $k$, hence not $1+k$, and $\xi'=\xi^{1+k}$ is a generator.
(b) With $d=b-a\in(0,r)$, the order of $\xi'^{p^a-p^b}=\xi'^{-p^a(p^d-1)}$ is $Q/\gcd(Q,p^d-1)=(p^r-1)/(p^g-1)$ with $g=\gcd(r,d)$,
a proper divisor of $r$, so $g\mid r/3$. This order is divisible by $X=(p^r-1)/(p^{r/3}-1)=p^{2r/3}+p^{r/3}+1$. As $9\mid p-1$,
$X\equiv3\pmod 9$, so $3\,\|\,X$ and $X>3$: $X$, hence the order, has two distinct prime factors. By \cref{lem:p7g-units}(a)
the quotient $\tau(\xi')^{p^a}/\tau(\xi')^{p^b}$ is $\equiv\!\!\!\!/\ 1$, i.e.\ the difference is a unit.
(c) $y$ is the norm of a generator, hence generates $\mathbb F_p^\times$, of order $p-1$, and $q_2\mid q_2^2\mid p-1$. For each $a$,
$\xi'^{p^ae}=(\xi'^e)^{p^a}=y^{p^a}=y$ since $y\in\mathbb F_p$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Inertial scalars]\label{lem:p7g-scalar}
Let $y_0\in\Qlbar^\times$ be a root of unity and $1\le j\le m$ such that $y_0^x=1$ implies $q_2\mid jx$. Then
$v(y_0^{\ell^aj'}-1)=0$ for all $a\ge0$ and $1\le j'\le4r+2$.
\end{lemma}
\begin{proof}
Choose $\pi\in\{2,5\}$ with $\pi\ne\ell$. If $y_0^{\ell^{b}j'}=1$ for some $b$, then $q_2\mid j\ell^bj'$, so $\pi^s\mid jj'$; but
$jj'\le m(4r+2)<2^s\le\pi^s$. So no power $y_0^{\ell^{a+u}j'}$ is $1$, i.e.\ $u_0=y_0^{\ell^aj'}\ne1$ and its order is not a power of
$\ell$ (raising to a power of $\ell$ would kill an $\ell$-power order). Conclude by \cref{lem:p7g-units}(a).
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Metacyclic span]\label{lem:p7g-span}
Let $\cO$ be a coefficient ring, $T$ a free $\cO$-module of rank $n$, $A,B\in\GL_\cO(T)$. Suppose that $A$ has characteristic
polynomial $\prod_{a\in\Z/n}(X-\zeta_a)$ with $\zeta_a\in\cO$ pairwise incongruent modulo the maximal ideal, and that
$B^{-1}$ maps $\ker(A-\zeta_a)$ into $\ker(A-\zeta_{a+1})$ for all $a\in\Z/n$. Then
\textup{(a)} $T=\bigoplus_aL_a$ with $L_a=\ker(A-\zeta_a)$ free of rank one; \textup{(b)} the $\cO$-algebra generated by $A,B$ is
$\End_\cO(T)$; \textup{(c)} $B^n$ is a scalar in $\cO^\times$.
\end{lemma}
\begin{proof}
(a) The Lagrange idempotents $\pi_a=\prod_{b\ne a}(A-\zeta_b)/(\zeta_a-\zeta_b)$ have unit denominators, lie in $\cO[A]$, are
orthogonal, sum to $1$ (Cayley--Hamilton), and $\pi_aT=L_a$; the $L_a$ are saturated of rank $1$ because their ranks add up to
$n$ and each is nonzero (the $\zeta_a$ are roots of the characteristic polynomial). (b) Since $T=\bigoplus L_a$ and $B^{-1}L_a\subset L_{a+1}$
with $B^{-1}$ bijective, $B^{-1}L_a=L_{a+1}$. Fix a basis $e_0$ of $L_0$ and put $e_a=B^{-a}e_0$, a basis of $L_a$ for $0\le a<n$;
$B^{-n}e_0=\lambda e_0$ with $\lambda\in\cO^\times$. For $0\le a,b<n$ the matrix unit $e_a\mapsto e_b$ is $\pi_bB^{-(b-a)}\pi_a$ if $b\ge a$ and
$\lambda^{-1}\pi_bB^{-(n+b-a)}\pi_a$ if $b<a$. (c) $B^{-n}e_a=B^{-a}B^{-n}e_0=\lambda e_a$.
\end{proof}

\subsection{The unramified theta correspondence and the normalising characters}\label{subsec:p7g-F2}
For $1\le j\le m$ and a tame character $\vartheta$, the $j$-th single lift $\theta_{j,\vartheta}$ maps forms of level $K(\pi_M)$ on
$W_j$ (rank $r$) to forms on $V_j$ (rank $n=r+t$) with character twisted by $\vartheta$ (Part~VI, Definition~\xlab{p6:def:singlelift}). For a main pair
$p=(\nu,z)$ the lift $\Xi_p(\vartheta)$ is the theta lift from $\UU(1)$ to the definite $\UU(2z)$ of the constant form, with character
$\nu\vartheta$ (Part~VI, \S\xlab{p6:hv:ss:setting}). Both are \emph{theta pairs} $(W,V)$ of ranks $r'<n'$ with $t'=n'-r'$ odd and $r',t'$ odd, so $n'$ is even.

\begin{definition}[Characters of a theta pair]\label{def:p7g-pairchars}
Let $\upsilon$ be the splitting character of the Weil data (Part~III, Definition~\xlab{p3:def:weildata}(c): a unitary Hecke character of $E$ with
$\upsilon(\bar x)=\upsilon(x)^{-1}$), $\upsilon_1$ its restriction to $\UU(1)(\mathbb A)\subset\mathbb A_E^\times$, and for a character $a$ of $\UU(1)(\mathbb A)$
and $N\ge0$ put $a^{[N]}(x)=a(x/\bar x)\,\upsilon(x)^{-N}$ (a Hecke character of $E$) and, at a split $w$ where $a$ is unramified,
$\mathrm{Fr}_N(a,w)=a^{[N]}(\varpi_w)\,q_w^{N/2}$. For a theta pair with $U(1)$-character $\mu$ (for $(W_j,V_j)$: $\mu=\mu^0_j$, of weight
$-w_j$; for a main pair: $\mu=\nu$, of weight $-c$) twisted by $\vartheta$, and $r'_-$ the number of negative signs of $W$, put
\[
\chi_W=\upsilon_1^{\,r'_-},\qquad \chi_V=\mu\vartheta\cdot\upsilon_1^{\,n'/2},\qquad \nu_w=\mathrm{Fr}_{r'}(\chi_W,w),\qquad \nu'_w=\mathrm{Fr}_{n'}(\chi_V,w),
\]
and let $\chi^{\rm norm}_V$ be the avatar of the algebraic Hecke character $x\mapsto\chi_W(x/\bar x)^{-1}\upsilon(x)^{r'}|x|^{r'/2}$ (algebraic: since
$\upsilon(x/\bar x)=\upsilon(x)^2$, it equals $\upsilon(x)^{r'-2r'_-}|x|^{r'/2}$, whose component at each infinite place is
$(x/|x|)^{r'-2r'_-}|x|_\C^{r'/2}=x^{r'-r'_-}\,\bar x^{\,r'_-}$, an integral infinity type; it is $x^{r'}$ only if $r'_-=0$), and $\chi_\mu$ the avatar of
$x\mapsto\mu^{-1}(x/\bar x)|x|^{(r'-t')/2}$. (These are the characters of the formal proof.)
\end{definition}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{AUT}\enspace Unramified theta correspondence and characters]\label{lem:p7g-F2}
Let $(W,V)$ be a theta pair as above, $z_0$ a Hecke eigenform on $W$ with eigenvalue system $q$, and $w$ split with
$w,\bar w\notin\Sigma_{\rm ch}\cup Q(\vartheta)\cup\overline{Q(\vartheta)}$, $w\nmid\ell$.
\begin{enumerate}[label=\textup{(F2\alph*)}]
\item The lift $y=\theta(z_0)$ is spherical at $w$ and, if nonzero,
$H_{y,w}(X)=\prod_{e=0}^{t'-1}\bigl(1-q_w^e\nu_wX\bigr)\cdot H_{q,w}\bigl(q_w^{t'}\nu_w\nu_w'^{-1}X\bigr)$.
\item $\chi^{\rm norm}_{V,\iota}(\Frob_w)=\iota\nu_w^{-1}$ and $\iota\bigl(q_w^{t'}\nu_w'^{-1}\bigr)=\psi_\vartheta(\Frob_w)\,\chi_{\mu,\iota}(\Frob_w)$.
\item $\chi^{\rm norm}_{V,\iota}(g^{\cc})\chi^{\rm norm}_{V,\iota}(g)=\cyc(g)^{r'}$ and $\chi_{\mu,\iota}(g^{\cc})\chi_{\mu,\iota}(g)=\cyc(g)^{r'-t'}$ for all $g\in G_E$;
$\nu_w$ is an $\ell$-adic unit.
\end{enumerate}
\end{lemma}
\begin{proof}
(F2a) is the unramified theta correspondence for $\UU(r')\times\UU(n')$ at a split place, i.e.\ for $\GL_{r'}\times\GL_{n'}$: the Satake
parameter of the lift is that of the source, rescaled, together with the string $q_w^e\nu_w$, $0\le e<t'$; for the rank-one source
(the constant form) $H_{q,w}(X)=1-X$.
(F2a) is literally Part~VI, Lemma~\xlab{p6:sl:lem:killed} (proved in Part~VI), stated for the single
lifts and for $\UU(1)\to\UU(2z)$ with Part~VI's $\nu_w=\mathrm{Fr}_{r_W}(\chi_W,w)$, $\nu'_w=\mathrm{Fr}_n(\chi_V,w)$ (Part~VI,
Definition~\xlab{p6:sl:def:testvalue}), which are the $\nu_w,\nu'_w$ of \cref{def:p7g-pairchars}. That $\chi_W,\chi_V$ are the splitting
characters of the Weil representations defining these lifts is Part~III's Lemma~\xlab{p3:gf:lem:splitplace} (proved
there), which Part~VI's proof uses.

(F2b) Since $\upsilon(\bar x)=\upsilon(x)^{-1}$, $\upsilon_1(x/\bar x)=\upsilon(x)\upsilon(\bar x)^{-1}=\upsilon(x)^2$. Hence,
$$\chi_V^{[n']}(x)=(\mu\vartheta)(x/\bar x)\,\upsilon(x)^{n'}\upsilon(x)^{-n'}=(\mu\vartheta)(x/\bar x)$$ ($n'$ even), and
$\nu'_w=(\mu\vartheta)(\varpi_w/\bar\varpi_w)\,q_w^{n'/2}$, where $\varpi_w$ is the idele with a uniformiser at $w$ and $1$ elsewhere, so that
$\bar\varpi_w$ is supported at $\bar w$. By the convention for avatars ($\chi_\iota(\Frob_w)=\iota\chi(\varpi_w)$ at unramified $w\nmid\ell$, with
$\Frob_w$ geometric) and $|\varpi_w|_{\mathbb A_E}=q_w^{-1}$:
\begin{equation*}
    \begin{aligned}
\psi_\vartheta(\Frob_w)\chi_{\mu,\iota}(\Frob_w) &= \iota\Bigl(\vartheta^{-1}(\varpi_w/\bar\varpi_w)\,\mu^{-1}(\varpi_w/\bar\varpi_w)\,q_w^{-(r'-t')/2}\Bigr)\\
&=\iota\bigl((\mu\vartheta)^{-1}(\varpi_w/\bar\varpi_w)\,q_w^{t'-n'/2}\bigr)=\iota\bigl(q_w^{t'}\nu_w'^{-1}\bigr),
    \end{aligned}
\end{equation*}
using $n'=r'+t'$. Likewise $\chi_W^{[r']}(x)=\chi_W(x/\bar x)\upsilon(x)^{-r'}$, so $\nu_w=\chi_W(\varpi_w/\bar\varpi_w)\upsilon(\varpi_w)^{-r'}q_w^{r'/2}$, while
$\chi^{\rm norm}_{V,\iota}(\Frob_w)=\iota\bigl(\chi_W(\varpi_w/\bar\varpi_w)^{-1}\upsilon(\varpi_w)^{r'}q_w^{-r'/2}\bigr)=\iota\nu_w^{-1}$.
This fixes the sign: the block of $\rho^{\rm norm}_y$ is twisted by $\psi_\vartheta$, the avatar of $\vartheta^{-1}(x/\bar x)$, and not by its inverse.

(F2c) For an algebraic Hecke character $\chi$, $g\mapsto\chi_\iota(g^{\cc})$ is the avatar of $x\mapsto\chi(\bar x)$; so
$\chi_\iota(g^{\cc})\chi_\iota(g)$ is the avatar of $x\mapsto\chi(x)\chi(\bar x)$. For $\chi^{\rm norm}$ this is
$\chi_W(\bar x/x)^{-1}\chi_W(x/\bar x)^{-1}\upsilon(\bar x)^{r'}\upsilon(x)^{r'}|x|^{r'}=|x|^{r'}$, whose avatar is $\cyc^{r'}$ (the avatar of $|\cdot|$ is $\cyc$:
$|\varpi_w|=q_w^{-1}=\cyc(\Frob_w)$); for $\chi_\mu$ it is $|x|^{r'-t'}$. Units: $\nu_w=\upsilon(\varpi_w)^{2r'_--r'}q_w^{r'/2}$, $q_w$ is prime
to $\ell$, and $\upsilon(\varpi_w)$ is an $\ell$-adic unit: if $w^h=(\pi)$ with $\pi\in\cO_E$, then $\pi=\varpi_w^h u$ as finite ideles with $u\in\hat\cO_E^\times$,
$\upsilon$ is trivial on $E^\times$ and on $\hat\cO_E^\times$ (Part~III, Definition~\xlab{p3:def:weildata}(c)(ii): $\upsilon(x)=\prod_\tau x_\tau/|x_\tau|$ when $x_f\in\hat\cO_E^\times$), so
$\upsilon(\varpi_w)^h=\upsilon_\infty(\pi)^{-1}=\prod_{\tau\in\Phi}|\tau\pi|/\tau\pi$, and every conjugate of $\pi$ is an $\ell$-adic unit because
$\Nm\pi=q_w^h$. (Only $\nu_w$ is used as a unit, in \cref{prop:p7g-hecke}.)
\end{proof}

\subsection{Rows}\label{subsec:p7g-rows}
Let $q$ be a Hecke eigensystem occurring in the good forms on $W_m$; choose a good eigenform $z_q$ on $W_m$ with system $q$ and,
by the decomposition $e_0=\sum_{c\text{ good}}e_c$ (Part~III, Definition~\xlab{p3:def:e0}(d)), a good family of labels $c=(c_w)_{w\in\Sigma_{\rm ch}}$ with
$e_cz_q\ne0$; replacing $z_q$ by $e_cz_q$ (the $\mathsf G$-action commutes with the Hecke operators) we may assume $z_q$ lies in the
image of $e_c$. $W_m$ is definite of rank $r$ with Harish-Chandra parameter $\varsigma$ (Part~III, Definition~\xlab{p3:def:weights}), and $S_{z_q}$ consists of
the places below $\Sigma_{\rm ch}$. Let $\rho_q=\rho_{z_q}$ (\cref{thm:p7g-F1-precise}).

\begin{definition}[The rows]\label{def:p7g-rowsdef}
For $1\le j\le m$ let $\chi_j$ be the $\ell$-adic avatar of $x\mapsto(\mu^0_j)^{-1}(x/\bar x)|x|^{(r-t)/2}$ (\cref{lem:p7g-F2},
$\mu=\mu^0_j$), and put $R_{j,q}=\chi_j\otimes\rho_q$. For a main pair $p=(\nu,z)$ for $j$ let $R_p=\chi_p$ be the avatar of
$x\mapsto\nu^{-1}(x/\bar x)|x|^{1-z}$ ($r'=1$, $t'=2z-1$).
\end{definition}

\begin{theorem}[\NumberTag{GAL}\,\NumberTag{AUT}\,\AnalysisTag{REP}\enspace C5.1, precise form]\label{thm:p7g-rows-precise}
Fix $\iota$.
\textup{(a)} For every $1\le j\le m$ and every system $q$ of the good forms on $W_m$, $R_{j,q}$ is a row of rank $r$ and string
length $t$ (\cref{def:p7-row}, with the index $j$ in (Row3)), and for every tame character $\vartheta$ and every Hecke eigenform
$y$ on $V_j$ with character twisted by $\vartheta$ whose Hecke polynomials at the split places $w$ with
$w,\bar w\notin\Sigma_{\rm ch}\cup Q(\vartheta)\cup\overline{Q(\vartheta)}$ are given by (F2a) for the system $q$, the representation
$\rho^{\rm norm}_y=\chi^{\rm norm}_{V_j,\iota}\otimes\rho_y$ satisfies
\[
\tr\rho_y^{\rm norm}(g)=\psi_\vartheta(g)\,\tr R_{j,q}(g)+\sum_{0\le e<t}\cyc(g)^{-e}\qquad(g\in G_E).
\]
\textup{(b)} For every main pair $p=(\nu,z)$ for $j$, $R_p$ is a row of rank $1$ and string length $2z-1$ (index $j$ in (Row3)),
and the same identity holds with $t$ replaced by $2z-1$ for every Hecke eigenform $y$ on $\UU(2z)$ with character
$\nu\vartheta$ whose Hecke polynomials are given by (F2a) for the trivial system; in particular for $y=\Xi_p(\vartheta)$.
\textup{(c)} $L_j(\vartheta)$ is spanned by eigenforms $y$ as in (a) (for systems $q$ of good forms on $W_m$), each lying in the
image of the idempotent $e_c$ of a good family of labels $c$; good families form lift settings in the sense of
\cref{lem:p7g-liftsetting}.
\end{theorem}
\noindent
\emph{Relation to \cref{thm:p7-rows}.} Same statement, with two corrections: in (b) the rank-one row is not the trivial
character but the avatar $\chi_p$ of $\nu^{-1}(x/\bar x)|x|^{1-z}$ (the formal proof twists the trivial representation of the source by this
avatar); and the normalisation of $\rho_y$ is made explicit ($\chi^{\rm norm}_{V}$).

\begin{lemma}[\NumberTag{ALG}\enspace Lift settings]\label{lem:p7g-liftsetting}
Let $c$ be a good family of labels and $\vartheta$ a twist. For each $j$ and each chosen place $w$, let $\omega_w^{j}$ be the tame
part of $\mu^0_j\vartheta$ at $w$ ($\vartheta$ is trivial at the chosen places: its tame part is supported on $Q$ and $(\Nm Q,M)=1$, Part~III, Definition~\xlab{p3:def:twist}) and $x_w\in k_w^\times$ its name; let
$c'_w$ be $c_w$ with its roots multiplied by $x_w^{-1}$ (the \emph{scaled label}). Then: $c'_w$ is a label of degree $r$; over each
of $p_0,p_1$ there is a chosen $w$ with $c'_w$ primitive; and $1$ is not a root of $c'_w$. For a main pair the same holds with
$r=1$ and $c_w=X-1$, $c'_w=X-x_w^{-1}$, $x_w\ne1$.
\end{lemma}
\begin{proof}
Scaling roots by a unit preserves monic, squarefree, $c(0)\ne0$ and the degree. A good family has, over each $p_i$, a primitive
$c_w$; $x_w$ has order dividing $q_2$ (the order of $\omega_w$), so $c'_w$ is primitive by \cref{lem:p7g-primitive}(a). $1$ is a root of
$c'_w$ iff $x_w$ is a root of $c_w$; $x_w$ is a $q_2$-th root of unity and good labels are \emph{allowed}: they have no root $x$
with $x^{q_2}=1$ (Part~III, Definition~\xlab{p3:def:chars}(a)). For a main pair, the tame part of $\nu$ is $\omega^j$, nontrivial at the chosen places (main pairs are
ramified), so $x_w\ne1$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace Weights]\label{lem:p7g-weights}
\textup{(a)} For $\sigma$ above $\tau$, $\gHT_\sigma(R_{j,q})=J_\sigma:=\{\frac{t-1}2-\epsilon_\sigma(\varsigma_{\tau,q'}+w_j(\tau)):0\le q'<r\}$,
and $J$ satisfies (Row3) with index $j$.
\textup{(b)} $\gHT_\sigma(R_p)=\{z-1-\epsilon_\sigma c(\tau)\}$ satisfies (Row3) with rank $1$ and index $j$.
\textup{(c)} No Hodge--Tate weight of a row of (a) or (b) is $0$.
\end{lemma}
\begin{proof}
Twisting by the avatar of $x\mapsto\mu^{-1}(x/\bar x)|x|^{a}$, $\mu$ of weight $-w$, shifts the Hodge--Tate weights at $\sigma$ by
$-(a+\epsilon_\sigma w)$ (the avatar of $|\cdot|$ is $\cyc$, of weight $-1$; the infinity type of $\mu^{-1}(x/\bar x)$ is read off from
the weight).
With \cref{thm:p7g-F1-precise}(4) for $n=r$ at the embeddings attached to places above $\ell$ off $M$, and \cref{prop:p7g-iwahori}(a) (the clause above $\ell$,
at $w$ and at $\bar w$; $z_q$ has parahoric type $(c_w)$ at the chosen places) at those attached to places above $\ell$ dividing $M$ (only if $\ell\in\{p_0,p_1\}$), the
jumps of $\rho_q$ at $\sigma$ are $\frac{r-1}2-\epsilon\varsigma_{q'}$;
$\frac{r-1}2-\epsilon\varsigma_{q'}-\frac{r-t}2-\epsilon w_j=\frac{t-1}2-\epsilon(\varsigma_{q'}+w_j)$, which is $J_\sigma$. Write $\varsigma=\varsigma_\tau$, $w_j=w_j(\tau)=\kappa(\tau)+(j+\frac12)\Delta$,
$\epsilon=\epsilon_\sigma$ and use Part~III, Definition~\xlab{p3:def:weights}: $\varsigma_{q'}=\frac k2-1-q'$ for $q'\le k-2$, and $\varsigma_{q'}=-(\kappa+i\Delta)$ with
$i=q'+2-k\in[1,m]$ for $k-1\le q'\le r-1$.
\emph{High.} For $q'\le k-2$: $|\epsilon u+w_j|=|\epsilon\frac{t-1}2-\varsigma_{q'}|\le\frac{t-1}2+\frac k2\le t$ as $k\le r<t$.
\emph{Low.} For $i\in[1,m]$: $\varsigma_{q'}+w_j=(j-i+\frac12)\Delta$ has modulus in $[\frac\Delta2,m\Delta]$, and $\frac{t-1}2\le\frac\Delta4$
(since $\Delta=2r^8$, $t=5r$), so $\frac\Delta4\le|u|\le m\Delta+\frac t2\le2m\Delta$.
\emph{Small weights.} High weights have $|u|\ge w_j-t>2h^2$, because $w_j\ge\kappa(\tau)\ge4r^{16}=4h^2$ (Part~II,
Lemma~\xlab{lem:data-basic}(g)) and $2h^2=2r^{16}>5r=t$, so $w_j>2h^2+t$; low weights have $|u|\le2m\Delta=4mr^8\le2h^2=2r^{16}$.
So exactly $m$ weights at $\sigma$ have $|u|\le2h^2$, and $m\cdot k\le r\cdot m$ is the required bound.
\emph{Negative weights.} The $q'$-th weights at $\sigma$ and $\bar\sigma$ (signs $\epsilon$ and $-\epsilon$) add up to $t-1\ge0$, so at most one
of each pair is negative: at most $r$ in $J_\sigma\cup J_{\bar\sigma}$. Also $r\le r$ and $t\le t$.
(b) The source representation is trivial (weight $0$), the weight of $\nu$ is $-c$ and $a=1-z$, so $u=0-(1-z)-\epsilon c=z-1-\epsilon c$. High:
$|\epsilon u+w_j|=|\epsilon(z-1)+w_j-c|\le(z-1)+(t-r)\le t$, using $w_j+r-t\le c\le w_j$ and $z\le r$. Small: $|u|\ge w_j-t>2h^2$, so
the count is $0$. Negative: the weights at $\sigma,\bar\sigma$ add up to $2(z-1)\ge0$. Rank $1\le r$, string length $2z-1\le t$.
(c) Low weights have $|u|\ge\Delta/4>0$, high weights $|u|\ge w_j-t>0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7g-rows-precise}]
\emph{(a), trace identity.} Let $y$ be as in (a), $n=r+t$, and $S_0$ the finite set of places above $\ell$, $\Sigma_{\rm ch}$, $Q(\vartheta)$ and their conjugates, and of places where $y$ or
$z_q$ is not spherical or not a Hecke eigenvector. For a Frobenius datum $(w,B,\varphi)$ with $w\notin S_0$ ($w$ is split, Definition~\xlab{p8:def:datum} of Part~VIII), (F2a) gives the roots of $P_{y,w}$:
$q_w^e\nu_w$ ($0\le e<t$) and $q_w^t\nu_w\nu_w'^{-1}\beta$, $\beta$ running over the roots of $P_{q,w}$ (with multiplicity; $P(X)=X^NH(1/X)$ has as roots the inverses of the roots of $H$).
So, with $\sigma_1$ the sum of the roots,
\[
\nu_w^{-1}\sigma_1(P_{y,w})=\sum_{0\le e<t}q_w^e+q_w^t\nu_w'^{-1}\sigma_1(P_{q,w}).
\]
By (F2b), $\iota\nu_w^{-1}=\chi^{\rm norm}_{V,\iota}(\varphi)$ and $\iota(q_w^t\nu_w'^{-1})=\psi_\vartheta(\varphi)\chi_j(\varphi)$ ($\varphi$ is a geometric Frobenius at a place above $w$, where these
avatars are unramified), and $\iota q_w^e=\cyc(\varphi)^{-e}$. Applying $\iota$:
\[
\chi^{\rm norm}_{V,\iota}(\varphi)\,\iota\sigma_1(P_{y,w})=\sum_{0\le e<t}\cyc(\varphi)^{-e}+\psi_\vartheta(\varphi)\chi_j(\varphi)\,\iota\sigma_1(P_{q,w})\qquad\bigl((w,B,\varphi)\text{ with }w\notin S_0\bigr).
\]
The data with $w\notin S_0$ form a member of $\Fm$ (Lemma~\xlab{p8:lem:filter}(c) of Part~VIII). Fix $g\in G_E$. Along $\Fm_g$: $\iota\sigma_1(P_{y,w})\to\tr\rho_y(g)$ and $\iota\sigma_1(P_{q,w})\to\tr\rho_q(g)$
(Lemma~\xlab{p8:lem:L}(d) of Part~VIII, \cref{thm:p7g-F1-precise}(2L) for $y$ and for $z_q$), and the characters at $\varphi$ tend to their values at $g$ (Lemma~\xlab{p8:lem:L}(b) of Part~VIII). By Lemma~\xlab{p8:lem:L}(a) of Part~VIII,
$\chi^{\rm norm}_{V,\iota}(g)\tr\rho_y(g)=\sum_e\cyc(g)^{-e}+\psi_\vartheta(g)\chi_j(g)\tr\rho_q(g)$, which is the identity, as $\tr\rho^{\rm norm}_y=\chi^{\rm norm}_{V,\iota}\tr\rho_y$ and
$\tr R_{j,q}=\chi_j\tr\rho_q$.

\emph{(a), (Row1).} By \cref{thm:p7g-F1-precise}(1) for $n=r$, $\tr\rho_q(g^{\cc})=\cyc(g)^{1-r}\tr\rho_q(g^{-1})$. For the avatar of an algebraic
Hecke character of the form $x\mapsto\mu^{-1}(x/\bar x)|x|^{a}$ one has $\chi(g^{\cc})\chi(g)=\cyc(g)^{2a}$ (the factor $\mu^{-1}(x/\bar x)$ is
anticyclotomic and $|x|$ is $\cc$-invariant). With $a=\frac{r-t}2$:
$\tr R_{j,q}(g^{\cc})=\chi_j(g^{\cc})\cyc(g)^{1-r}\tr\rho_q(g^{-1})=\cyc(g)^{r-t+1-r}\chi_j(g^{-1})\tr\rho_q(g^{-1})=\cyc(g)^{1-t}\tr R_{j,q}(g^{-1})$.
Non-degeneracy of the trace form: $R_{j,q}$ has big image ((Row5) below), so the span is all of $M_r$.

\emph{(Row2).} $\rho_q$ is unramified at $w\nmid\ell M$ and crystalline at $w\mid\ell$, $w\nmid M$ (\cref{thm:p7g-F1-precise}(3),(4):
$S_{z_q}$ lies below $\Sigma_{\rm ch}$, and the places of $E$ above $M$ are exactly the chosen places and their conjugates);
$\chi_j$ is unramified outside $\Sigma_{\rm ch}\cup\overline{\Sigma_{\rm ch}}$ (the tame part of $\mu^0_j$ is $\omega^j$, supported on the
chosen places) and crystalline above $\ell\nmid M$. At $w\mid M$, $w\nmid\ell$: $R_{j,q}(I_w)$ is finite by \cref{prop:p7g-iwahori}(a)
(at a conjugate place $\bar w$: $R_{j,q}^{\cc}\cong R_{j,q}^\vee\otimes\cyc^{1-t}$ by \cref{thm:p7g-F1-precise}(1) and $\chi_j(g^{\cc})\chi_j(g)=\cyc(g)^{r-t}$, so
$R_{j,q}(I_{\bar w})=R_{j,q}(\cc I_w\cc)$ is finite); at $w\mid\ell$: potentially crystalline (\cref{prop:p7g-iwahori}(a), and the avatar is
potentially crystalline). The Hodge--Tate weights are $J$ (\cref{lem:p7g-weights}).

\emph{(Row3)} is \cref{lem:p7g-weights}(a).

\emph{(Row4).} Let $w$ be a chosen place above $p\in\{p_0,p_1\}$, $p\ne\ell$. By \cref{prop:p7g-iwahori}(a) applied to $z_q$
(parahoric type $(c_w)$, $d=r$) and the twist by $\chi_j$, whose restriction to $I_w$ is the character of the root $x_w^{-1}$,
$R_{j,q}(s)$ is killed by $P_{c'_w,s}$ for $s\in I_w$, where $c'_w$ is the scaled label (\cref{lem:p7g-liftsetting}), and
$R_{j,q}(I_w)$ is finite. Its roots $\iota T_w(\xi)^a$ satisfy $X^{N_w}=1$ with $N_w=p^{r!}-1$ (all roots of $c'_w$ lie in
$\mathbb F_{p^d}$, $d\le r$, $d\mid r!$), prime to $w$; as $R_{j,q}(s)$ has finite order it is semisimple, so $R_{j,q}(s^{N_w})=1$.
Let $\gamma\in I_w$ generate $I_w$ topologically modulo $P_w$ (the tame generator); every tame exponent $a$ of $\gamma$ at
level $r!$ is prime to $p^{r!}-1$ (Part~VIII, Proposition~\xlab{p8:li:prop:exist}(c), with Lemma~\xlab{p8:li:lem:dict}(a) of Part~VIII), so $\iota T_w(\xi)^a\ne1$ because $1$ is not a root of
$c'_w$; each eigenvalue is a root of unity of order dividing $p^d-1$ ($d\le r$), so by \cref{lem:p7g-units}
$v(\det(R_{j,q}(\gamma)-1))\le r\,v(\NGL)$. For $(\gamma^{\cc})^{-1}$, (Row1) on $I_w$ (where $\cyc=1$) gives
$\tr R(h^{\cc})=\tr R(h^{-1})$ for all $h\in I_w$, so $R((\gamma^{\cc})^{-1})$ and $R(\gamma)$ have the same characteristic polynomial (power
sums in characteristic $0$); same bound. At a non-chosen place $\bar w$ above $M$, take $\gamma_{\bar w}=(\gamma^{\cc})^{-1}\in I_{\bar w}$;
then $(\gamma_{\bar w}^{\cc})^{-1}=\gamma$, and the same two determinants occur. $N$-th powers: $I_{\bar w}=\cc I_w\cc$, and $R_{j,q}^{\cc}\cong R_{j,q}^\vee\otimes\cyc^{1-t}$ (\cref{thm:p7g-F1-precise}(1) and $\chi_j(g^{\cc})\chi_j(g)=\cyc(g)^{r-t}$), so for $h\in I_w$ the matrix $R_{j,q}(h^{\cc})$ is conjugate to ${}^tR_{j,q}(h)^{-1}$.

\emph{(Row5), (Row6).} By \cref{lem:p7g-liftsetting} choose $i$ with $p_i\ne\ell$ (there are two level primes) and a chosen $w$ above
$p=p_i$ with $c'_w$ primitive; let $\xi'$ be a root. Let $s\in I_w$ have tame exponent $1$ (at level $r!$) and $\varphi\in G_w$ an
arithmetic Frobenius. $R=R_{j,q}$ is trivial on the wild inertia $P_w$ (finite image of order prime to $p$), so
$R(\varphi)R(s)R(\varphi)^{-1}=R(s)^p$. $R(s)$ is killed by $\prod_{a<r}(X-\iota T_w(\xi')^{p^a})$ and has some root
$\zeta=\iota T_w(\xi'^{p^{a_0}})$ as eigenvalue; conjugation by $R(\varphi)$ shows that $\zeta^{p^a}$ are eigenvalues for all $a$, and these
are $r$ distinct numbers (\cref{lem:p7g-primitive}(b)), so the characteristic polynomial of $R(s)$ is $\prod_{a<r}(X-\zeta^{p^a})$.
For $\cO$ containing $\zeta$ (``large $\cO$'') and any $G_E$-stable lattice $T$, \cref{lem:p7g-span} applies to $A=R(s)$ and $B=R(\varphi)$
(the incongruence is \cref{lem:p7g-primitive}(b); $R(\varphi)^{-1}$ maps $\ker(A-\zeta^{p^a})$ to $\ker(A-\zeta^{p^{a+1}})$ by the
conjugation relation): the $\cO$-span of $R(G_E)$ is $\End_\cO T$ (Row5), and $g=\varphi^r$ acts by a scalar with
$\cyc(\varphi^r)=p^r$ (Row6).

\emph{(Row7).} With $s,w,\xi'$ as above and $e=(p^r-1)/(p-1)$, $R(s^e)$ is semisimple with eigenvalues $\iota T_w(\xi'^{p^a})^e=\iota T_w(y)$,
$y$ as in \cref{lem:p7g-primitive}(c); so $R(s^e)=y_0\cdot1$ with $y_0=\iota T_w(y)$, and $y_0^x=1\Rightarrow y^x=1\Rightarrow q_2\mid x\mid jx$.
By \cref{lem:p7g-scalar} (with $4r+2\ge4n+2$), $v(y_0^{\ell^aj'}-1)=0$ for all $a\ge0$, $1\le j'\le4r+2$. $s^e$ is in inertia above $M$,
prime to $\ell$.

\emph{(b).} The same arguments with $r$ replaced by $1$: the source is the constant form on $\UU(1)$, whose Hecke polynomial is
$1-X$ and whose representation is trivial; $R_p=\chi_p$. (Row1): $\chi_p(g^{\cc})\chi_p(g)=\cyc(g)^{2(1-z)}=\cyc(g)^{1-(2z-1)}$. (Row2): $\nu$ is
unramified outside the chosen places, $\chi_p$ is potentially crystalline above $\ell$, crystalline at $w\mid\ell$, $w\nmid M$.
(Row3): \cref{lem:p7g-weights}(b). (Row4): at a chosen $w\nmid\ell$ the tame generator acts by $\iota T_w(x_w^{-1})^a\ne1$, a root of unity of
order dividing $p-1$, so $v(\chi_p(\gamma)-1)\le v(p-1)\le v(\NGL)$. (Row5): rank one. (Row6): an arithmetic Frobenius at a chosen place
above $p_i\ne\ell$ has $\cyc=p_i$. (Row7): $y_0=\iota T_w(x_w^{-1})$; $x_w$ names $\omega_w^{j}$ with $\omega_w$ of order $q_2$, so
$y_0^x=1$ implies $q_2\mid jx$; apply \cref{lem:p7g-scalar}. The trace identity is proved as in (a) with (F2a) for $r'=1$,
$H_{q,w}=1-X$ (so $P_{q,w}=X-1$, $\sigma_1(P_{q,w})=1$, and only the limit for $\rho_y$ is needed), and $t'=2z-1$.

\emph{(c).} The good forms on $W_j$ are spanned by Hecke eigenforms (the split Hecke operators commute with each other,
with $e_0$, and are normal for the Petersson product; Part~III, Definition~\xlab{p3:def:heckeM} and the remark after it), and $e_0=\sum_ce_c$ over good families with $e_c$ commuting with the Hecke
operators. Hence $L_j(\vartheta)$ is spanned by the lifts $y=\theta_{j,\vartheta}(e_cz)$ with $z$ a good eigenform on $W_j$ of system $q$ and
$c$ good; by the $\mathsf G$-equivariance of the single lift (Part~VI, Lemma~\xlab{p6:lem:singleequiv}), $y=e_c\,\theta_{j,\vartheta}(z)$ lies in the image of
$e_c$ (acting on $V_j$ through the embedding $\GL_r\subset\GL_{r+t}$ at the chosen places). By the multiplicity transfer (Part~III,
Theorem~\xlab{p3:thm:transfer}; inherited cited items, \cref{rem:p7-interface}) the system $q$ also occurs in the good forms on $W_m$. By (F2a), $y$ (if nonzero) has the Hecke polynomials of a lift of $q$,
so it is a Hecke eigenform as in (a). By \cref{lem:p7g-liftsetting}, $c$ is a lift setting.
\end{proof}

\begin{remark}[Comparison with the formal proof]\label{rem:p7g-compare}
The trace identities are proved as in the formal proof: an identity of Hecke-side numbers at most Frobenius data, then a limit along the
filter of most Frobenius elements tending to $g$ (Part~VIII, Lemma~\xlab{p8:lem:L}). The properties (Row4)--(Row7) follow the formal proof with two
simplifications: the incongruence of the conjugate roots (\cref{lem:p7g-primitive}(b)) is proved by the $9\mid p-1$ argument directly, and the span
(\cref{lem:p7g-span}) is the explicit matrix-unit computation.
The ``metacyclic tame inertia'' device is that of Khare--Larsen--Savin and Arias-de-Reyna--Dieulefait--Shin--Wiese
(attribution only; not opened).
\end{remark}

\subsection{Base level and the integral Hecke algebra (inputs for \cref{sec:p7-ribet})}\label{subsec:p7g-base}
This subsection supplies, in the form requested by \cref{sec:p7-ribet} (inputs (I2), (I8), (I9)), the facts about the forms on
$V$ that carry a type. Let $V$ be a descent pair of ranks $n<n_V=n+t'$ (the pairs $(W_j,V_j)$, $n=r$, $t'=t$, or the rank-one
pairs of the main pairs, $n=1$, $t'=2z-1$), $c$ labels forming a lift setting for an auxiliary twist $\vartheta$ with avatar $\psi$
and modulus $Q$ (\cref{lem:p7g-liftsetting}), and $e_c$ the label idempotent acting on the forms on $V$ through the action
$\rho(s)=\prod_{w\in\Sigma_{\rm ch}}\psi_w(\det s_w)\cdot R(\mathrm{diag}(s_w,1))$ of $\prod_{w\in\Sigma_{\rm ch}}\GL_n(k_w)$ (Part~VI,
Definition~\xlab{p6:def:singlelift}). Here $R$ is right translation by a lift to $\GL_{n_V}(\cO_w)$, the block $s_w$ sits on the basis vectors of
the source $W$, and $\psi_w$ is the tame part at $w$ of the character $\chi_V$ on the determinant of the source (for $(W_j,V_j)$,
$\psi_w=\omega_w^j$, whose name is $x_w$ of \cref{lem:p7g-liftsetting}; Part~III, Lemma~\xlab{p3:lem:weilformulas}(W3)).
Let $K_V$ be the following level, the \emph{level of the pair}: maximal off $\Sigma_{\rm ch}\cup Q$ and their conjugates; at the chosen places the
elements whose reduction fixes the $n$ basis vectors of the source, i.e.\ is $\left(\begin{smallmatrix}1_n&*\\0&*\end{smallmatrix}\right)$
in blocks $(n,t')$; at $w\in Q$ the elements whose reduction is block lower triangular
$\left(\begin{smallmatrix}A&0\\ *&D\end{smallmatrix}\right)$ (blocks $(n,t')$, $A$ on the basis vectors of the source), with the level
character $\psi_w(\det A)^{-1}$, $\psi_w$ the tame part at $w$ of the character of the pair (that of the twist; Part~VI,
Definition~\xlab{p6:def:singlelift}(c) and Lemma~\xlab{p6:lem:singleequiv}).
The \emph{base forms} are the forms of level $K_V$ (with its
character) fixed by $e_c$. For a finite family $L$ of places outside $S_\ell$ and off the base level (i.e.\ disjoint from $\Sigma_{\rm ch}\cup Q$ and
their conjugates), the base forms \emph{raised to principal level at $L$} are the forms fixed by $e_c$ that transform under the components of
$K_V$ at all places outside $L\cup\overline L$ by the character of $K_V$, and are invariant under $K(w)=\ker(\GL_{n_V}(\cO_w)\to\GL_{n_V}(k_w))$ at
$w\in L$.

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Base level; (I2), (I8)]\label{prop:p7g-baselevel}
\textup{(a)} The range of $e_c$ on the forms of the pair consists of base forms.
\textup{(b)} If $y$ is $\iota$-integral, so is $\NGL\cdot e_cy$.
\textup{(c)} Let $L$ be a finite family of places outside $S_\ell$ and off the base level and $x$ a Hecke eigensystem occurring in the base forms raised to
principal level at $L$. Then $N_x=\chi^{\rm norm}_{V,\iota}\otimes\rho_x$ is a \emph{representation of the type of $(V,c)$ and level
$Q\cup\overline Q\cup L\cup\overline L$}: it is continuous, $\tr N_x(g^{\cc})=\cyc(g)^{1-t'}\tr N_x(g^{-1})$, its trace form is non-degenerate,
it is unramified outside $\ell M\cup Q\cup\overline Q\cup L\cup\overline L$, potentially crystalline above $\ell$ with the Hodge--Tate
weights of the type (the normalised jumps $\{0,\dots,t'-1\}\cup J$), crystalline above $\ell$ off $M$,
inertia at each chosen place $w$, and at $\bar w$, acts through the roots of $c'_w\cdot(X-1)^{t'}$ in the sense of \cref{prop:p7g-iwahori}(a)
(at $\bar w$: through the roots of $P_{C,\bar s}$, $\bar s=\cc s^{-1}\cc$; above $\ell$: on $D_{\rm pcris}$, every polynomial vanishing at those roots killing)
($c'_w$ the scaled label),
every $g$ in an inertia group
above $M$ and prime to $\ell$ satisfies $N_x(g)^{\NGL}=1$, and every $g$ in an inertia group above $Q\cup\overline Q$ satisfies
$(N_x(g)-\psi(g))(N_x(g)-1)=0$.
\textup{(d)} For every $g\in G(\mathbb A_f)$, the stabiliser $\Gamma_V\cap gK_Vg^{-1}$ (and likewise for the raised levels) has order
dividing $\NGL$.
\end{proposition}
\begin{proof}
(a) $e_c$ commutes with the action of $K_V$ (it is built from the reduction of $K_V$ at the chosen places, on which $K_V$ acts through
the block $\GL_n$, twisted by the character of the pair), so it preserves the forms of level $K_V$ with its character, and its range
is fixed by $e_c$.
(b) $e_c=\bigotimes_w\frac{\Xi_{c_w}(1)}{\#\GL_n(k_w)}\sum_g\overline{\Xi_{c_w}(g)}\,g$ (Part~III, Definition~\xlab{p3:def:e0}(a)), with $\Xi_{c_w}(g)$ algebraic integers;
$\prod_w\#\GL_n(k_w)$ divides $\prod_w\#\GL_{rt}(k_w)=\NGL$ ($\GL_n\subset\GL_{rt}$, $n\le r$); a group element $s=(s_w)$ acts, through $\rho$, by
$\psi_w(\det s_w)$ times right translation by an element $k\in K_0$; the scalar is a root of unity (of order dividing $\#k_w^\times$), hence an
$\iota$-adic unit; $k$ and $k^{-1}$ are integral at the places above $\ell$, so these translations preserve $\iota$-integrality
(Part~III, Lemma~\xlab{p3:lem:integral}(d); $n_V\le r+t\le 2n_m$). So $\NGL e_c$ is an integral combination of integral operators.
(c) Let $y$ be an eigenform in the $x$-part. By \cref{thm:p7g-F1-precise} for $\UU(n_V)$ and the normalising character (as in
\cref{thm:p7g-rows-precise}), $N_x$ is continuous, polarised with $\cyc^{1-n_V}$ times $\chi^{\rm norm}(g^{\cc})\chi^{\rm norm}(g)=\cyc(g)^{n_V-t'}$ ((F2c)), i.e.\ with $\cyc^{1-t'}$, has non-degenerate trace form, and is unramified/crystalline where $y$
is spherical, i.e.\ off $M$, $Q\cup\overline Q$, $L\cup\overline L$. At a chosen place, $y$ has parahoric type $(c'_w;1^{t'})$. Indeed, an integral
$k$ with reduction $\left(\begin{smallmatrix}g&*\\0&D\end{smallmatrix}\right)$ is $\mathrm{diag}(g,1)$ times an element of the level, so
it acts on $y$ by $R(\mathrm{diag}(g,1))=\psi_w(\det g)^{-1}\rho(g)$. Since $y$ lies in the range of $e_c$ for $\rho$, the first block therefore acts
through a representation with label $c_w$ twisted by $\psi_w^{-1}\circ\det$, i.e.\ with the roots of $c_w$ multiplied by the name $x_w^{-1}$ of
$\psi_w^{-1}$ (\cref{p7:gf:dz:twist}); this is the scaled label $c'_w$. The lower block acts trivially, and $1$ is not a root of $c'_w$ by \cref{lem:p7g-liftsetting}, so
the separability hypothesis of \cref{prop:p7g-iwahori}(a) holds; so inertia acts through the roots of $c'_w(X-1)^{t'}$, with finite
image.
Above $\ell$ the same holds on $D_{\rm pcris}$ by \cref{prop:p7g-iwahori}(a) and Part~VIII, Lemma~\xlab{p8:lem:twist}, $\chi^{\rm norm}_{V,\iota}$ being the avatar of an
algebraic Hecke character unramified at $w$ and $\bar w$ (\cref{def:p7g-pairchars}; $\upsilon$ and $|\cdot|$ are trivial on $\widehat\cO_E^\times$).
These roots are roots of unity of orders dividing $p^d-1$ with $d\le n_V\le rt$, so (semisimplicity) $N_x(g)^{\NGL}=1$ for
$g$ in inertia at a chosen place prime to $\ell$; at the conjugate places use the polarisation
(above $\ell$: \cref{prop:p7g-iwahori}(a) at $\bar w$).
At $w\in Q$, after right translation by the
permutation matrix that moves the $n$ basis vectors of the source to the end (an element of $\GL_{n_V}(\cO_w)$, which does not change the
Hecke eigensystem), the level becomes block upper triangular with blocks $(t',n)$ and character $\psi_w^{-1}(\det)$ on the second block, so $y$ has
parahoric type $(\emptyset;1^{t'},(\psi_w^{-1})^{n})$ with $\psi_w\ne1$ (a twist). By \cref{prop:p7g-iwahori}(a) and the paragraph below,
$(N_x(g)-\psi(g))(N_x(g)-1)=0$ for $g\in I_w$; at $\bar w$ use the polarisation \cref{thm:p7g-F1-precise}(1) and $\psi(g^{\cc})=\psi(g)^{-1}$.
\emph{The sign at the places of $Q$.} Let $w\in Q$, $B$ a place of $\overline\Q$ above $w$ and $g\in I_B$; we show $(N_x(g)-\psi(g))(N_x(g)-1)=0$.
(1) \emph{Label.} After the permutation above, $y$ has parahoric type $(\emptyset;1^{t'},(\psi_w^{-1})^{n})$, with label $C=(X-1)^{t'}(X-x_w)^n$, $x_w$ the name of
$\psi_w^{-1}$; here $d=0$, so tame exponents are taken at level $0!=1$. Let $a$ be a tame exponent of $g$ at level $1$. By \cref{prop:p7g-iwahori}(a), $\rho_x(g)$
is semisimple and is killed by $(X-1)(X-\iota T_w(x_w)^a)$, the product over the distinct roots of $C$ ($x_w\ne1$, as $\psi_w\ne1$: $\vartheta$ is a twist,
\cref{def:p7-twist}).
(2) \emph{Reciprocity.} The image of $g$ in $G_w^{\rm ab}$ is $\gArt_w(u)$ for some $u\in\cO_w^\times$ (\cref{p7:gf:small:units}), and $T_w(x_w)^a=\psi_w^{-1}(\bar u)$
(\cref{prop:p7g-iwahori}(a), last sentence). So $\rho_x(g)$ is killed by $(X-1)(X-\iota\psi_w(\bar u)^{-1})$. The normalising character $\chi^{\rm norm}_{V,\iota}$ is
unramified at $w$ (it is the avatar of $\upsilon^{r'-2r'_-}|\cdot|^{r'/2}$, \cref{def:p7g-pairchars}, and $\upsilon$ is trivial on $\widehat\cO_E^\times$), so $N_x(g)=\rho_x(g)$.
(3) \emph{The avatar.} $\psi=\psi_\vartheta$ is the avatar of $\vartheta^{-1}(x/\bar x)$
(\cref{def:p7-twist}, \cref{lem:p7g-F2}); for $w\nmid\ell$ the avatar $\chi'_\iota$ of an algebraic Hecke character $\chi'$ satisfies $\chi'_\iota(\gArt_w(u))=\iota\chi'(u_w)$, $u_w$ the idele
with $u$ at $w$ and $1$ elsewhere (the construction recalled in \cref{subsec:p7g-conv}: on ideles concentrated at a finite place prime to $\ell$ the
algebraic and $\ell$-adic correction factors are trivial; at unramified $w$ this is the Frobenius formula there). For the idele $x$ with $u$ at $w$ and $1$
elsewhere, $x/\bar x$ has $u$ at $w$ and $\cc(u)^{-1}$ at $\bar w$, i.e.\ it is the element of $\UU(1)(\mathbb A)$ with $w$-component $u$; as $u$ is
integral, Part~III, Definition~\xlab{p3:def:u1char} gives $\vartheta(x/\bar x)=\psi_w(u\bmod w)\psi_{\bar w}(\cc(u)^{-1}\bmod\bar w)=\psi_w(u\bmod w)$ ($\vartheta$ has weight $0$; its tame part is
trivial at $\bar w$ because $Q\cap\overline Q=\emptyset$, Part~III, Definition~\xlab{p3:def:twist}(a); $\psi_w$ is its tame part at $w$,
the character of the level, \cref{subsec:p7g-base}). Hence $\psi(\gArt_w(u))=\iota\psi_w(u\bmod w)^{-1}$, and so
$\psi(g)=\iota\psi_w(\bar u)^{-1}$ and $(N_x(g)-\psi(g))(N_x(g)-1)=0$ on $I_B$. At $\bar w$: by \cref{thm:p7g-F1-precise}(1) and (F2c),
$N_x^{\cc}\cong N_x^\vee\otimes\cyc^{1-t'}$; for $h\in I_B$, $\cyc(h)=1$, so $N_x(h^{\cc})$ is conjugate to ${}^tN_x(h)^{-1}$, which is killed by $(X-1)(X-\psi(h)^{-1})$, and
$\psi(h)^{-1}=\psi(h^{\cc})$; as $I_{\cc B}=\cc I_B\cc$, the relation holds on $I_{\cc B}$. The only inputs are \cref{prop:p7g-iwahori}(a), the polarisation (both proved in
Part~VIII) and \cref{p7:gf:small:units}. (The multiplicities $t'$ and $n$ of the two eigenvalues are neither asserted nor used.)
 Potentially crystalline above $\ell$ and the Hodge--Tate
weights: \cref{thm:p7g-F1-precise}(4), \cref{prop:p7g-iwahori}(a) and the twist.
\emph{The Hodge--Tate weights of the type.} Let $(W,V)$ be the pair, of ranks $r'<n'=n_V$, $t'=n'-r'$, with source parameter
$\varsigma^W$ (entries $\varsigma^W_c$, $c<r'$; for a main pair $r'=1$, $\varsigma^W=(0)$), $r'_-$ negative signs on $W$, and character of
weight $-\kappa'$ ($\kappa'=\kappa_j=w_j$ for $(W_j,V_j)$, $\kappa'=c$ for a main pair $(\nu,z)$). The forms on $V$ carry the Harish-Chandra
parameter (Part~VI, Remark~\xlab{p6:ch:rem:VI50}, cases (2) and (3), where it is defined by the matching condition (M2))
\[
\varsigma^V_\tau=\bigl((\varsigma^W_\tau+\kappa'(\tau))\sqcup[t']\bigr)+r'_--\tfrac{r'}2,\qquad [t']=\bigl\{\tfrac{t'-1}2-b:0\le b<t'\bigr\},
\]
as multisets (case (3) is the instance $r'=1$, $r'_-=0$: $(c-\frac12,z-\frac32,\dots,\frac12-z)$).
By \cref{thm:p7g-F1-precise}(4) for $\UU(n')$ at the places above $\ell$ off $M$, and by \cref{prop:p7g-iwahori}(a) at the places above $\ell$ dividing $M$
($y$ has parahoric type $(c'_w;1^{t'})$ at the chosen places, proof of (c) above),
$\gHT_\sigma(\rho_x)=\{\frac{n'-1}2-\epsilon_\sigma e:e\in\varsigma^V_\tau\}$. The normalising character $\chi^{\rm norm}_V$ has, at the place $\tau$, the
component $x^{r'-r'_-}\bar x^{\,r'_-}$ (\cref{def:p7g-pairchars}), i.e.\ infinity type $n_\sigma=-(r'-r'_-)$ on the CM type and $n_\sigma=-r'_-$ off it in the
convention of \cref{subsec:p7g-conv}; by (LA) its Hodge--Tate weight at $\sigma$ is $n_\sigma$. Hodge--Tate weights add under tensor product with a
character, so for $e=f+r'_--\frac{r'}2$, $f\in(\varsigma^W_\tau+\kappa')\sqcup[t']$:
\[
\text{on the CM type: }\ \tfrac{n'-1}2-f-r'_-+\tfrac{r'}2-(r'-r'_-)=\tfrac{t'-1}2-f,\qquad
\text{off it: }\ \tfrac{n'-1}2+f+r'_--\tfrac{r'}2-r'_-=\tfrac{t'-1}2+f .
\]
For $f=\frac{t'-1}2-b\in[t']$ this is $b$, resp.\ $t'-1-b$: the set $\{0,1,\dots,t'-1\}$ in both cases. For $f=\varsigma^W_c+\kappa'$ it is
$\frac{t'-1}2-\epsilon_\sigma(\varsigma^W_{\tau,c}+\kappa'(\tau))$. Hence
\[
\gHT_\sigma(N_x)=\{0,1,\dots,t'-1\}\ \sqcup\ \bigl\{\tfrac{t'-1}2-\epsilon_\sigma(\varsigma^W_{\tau,c}+\kappa'(\tau)):c<r'\bigr\},
\]
which is the set of normalised jumps $\{0,\dots,t'-1\}\cup J$ of the type: for $(W_j,V_j)$ the second set is $J_\sigma$ of \cref{lem:p7g-weights}(a), for a
main pair it is $\{z-1-\epsilon_\sigma c(\tau)\}$ of \cref{lem:p7g-weights}(b). This agrees with the formal proof's formula
$(t'-1\mp(l-2\,\mathrm{wt}))/2$, $l=2\varsigma^W$, $\mathrm{wt}=-\kappa'$, upper sign on the CM type. The computation uses the per-$\sigma$ sign of
\cref{thm:p7g-F1-precise}(4), which is that of Part~VIII, Theorem~\xlab{p8:thm:main}(ii)(b) of Part~VIII (the embedding attached to $(e,j,g)$ is $\iota^{-1}\circ g^{-1}\circ e|_E$), and that of (LA).
 (d) $\Gamma_V\cap gK_Vg^{-1}$ meets $gK(\pi_M)g^{-1}$ trivially by neatness (Part~III, Lemma~\xlab{p3:lem:neat}(a)), so it injects into
$K_V/(K_V\cap K(\pi_M))$, a subgroup of $\prod_{w\in\Sigma_{\rm ch}}\GL_{n_V}(k_w)$ (at $Q$ and $L$ the levels are contained in maximal
compacts and Part~III's neatness lemma applies to every $K$ whose elements are $\equiv1$ at the chosen places above $p_0$). Its order divides $\prod_w\#\GL_{n_V}(k_w)$, which
divides $\NGL$ because $n_V\le r+t\le rt$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace Traces in the integral Hecke algebra; (I9)]\label{prop:p7g-hecke}
Let $L$ be as above, $\mathcal X_L$ the set of Hecke eigensystems occurring in the base forms raised to principal level at $L$, $M_L$ those forms that are
integral at $\iota$, and $\mathbb T_L$ the set of functions $t\colon\mathcal X_L\to\Qlbar$ such that $\sum_x\iota^{-1}t(x)\,e_x$ preserves $M_L$ ($e_x$ the projection
onto the $x$-part); it is a closed $\overline\Z_\ell$-subalgebra of $\Qlbar^{\mathcal X_L}$ (proof below), the ring of \ref{inp:hecke}. Then:
\textup{(a)} for all $g,h\in G_E$ and $P\in\cO[X]$, the function $x\mapsto\tr\bigl(P(N_x(h))N_x(g)\bigr)$ lies in $\mathbb T_L$, and so do the
coefficients of the characteristic polynomials of $N_x(g)$;
\textup{(b)} for a system $\pi$, the indicator function of the systems $x$ congruent to $\pi$ (characteristic polynomials of $N_x(g)$ and
$N_\pi(g)$ congruent modulo the maximal ideal of $\overline\Z_\ell$ for all $g$) lies in $\mathbb T_L$.
\end{proposition}
\begin{proof}
Let $M$ be the forms of level $L$ (base forms raised to principal level at $L$), $M^{\rm int}$ those integral at $\iota$, and $\mathcal X=\mathcal X_L$ (finite).
\emph{$\mathbb T_L$ is a closed $\Zlbar$-subalgebra of $\Qlbar^{\mathcal X}$.} Sums and products: $\sum_x\iota^{-1}t(x)e_x$ composes and adds coordinatewise. Constants $c\in\Zlbar$: multiplication by
$\iota^{-1}c$ multiplies the coordinates of $g^{-1}\iota(\phi(g))$ by $c$ (Part~III, Definition~\xlab{p3:def:integral}), so preserves integrality. Closed: for $\phi\in M^{\rm int}$, $g\in G_f$ and a
coordinate index $\beta$, the map $t\mapsto\beta\text{-coordinate of }g^{-1}\iota\bigl(\sum_x\iota^{-1}t(x)\phi_x(g)\bigr)=\sum_xt(x)\cdot\beta\text{-coordinate of }g^{-1}\iota(\phi_x(g))$ is a
$\Qlbar$-linear form on $\Qlbar^{\mathcal X}$, hence continuous; $\mathbb T_L$ is the intersection over $(\phi,g,\beta)$ of the preimages of the closed unit ball.
\emph{Hecke coefficients.} For a Frobenius datum $(w,B,\varphi)$ with $w$ off the level and outside $S_\ell$ and its conjugate off the level, every $x\in\mathcal X$ has a Hecke polynomial
$P_{x,w}$, and $h_{i,w}\colon x\mapsto\iota c_i(P_{x,w})=\pm\iota\bigl(q_w^{(n_V-i)(n_V-i-1)/2}\bigr)\iota\lambda_{n_V-i}(x,w)$ lies in $\mathbb T_L$: $x\mapsto\iota\lambda_j(x,w)$ lies in $\mathbb T_L$
because $T_{w,j}$, a sum of right translations by elements with trivial components above $\ell$, preserves $M^{\rm int}$ (Part~III, Lemma~\xlab{p3:lem:integral}(d)), and acts on the $x$-part by
$\lambda_j(x,w)$; and the integer factor lies in $\Zlbar$. The set of such data lies in $\Fm$ (Lemma~\xlab{p8:lem:filter}(c) of Part~VIII).
(a) Fix $g\in G_E$ and $i$. For each $x$, $h_{i,w}(x)\to c_i(\det(X-\rho_x(g)))$ along $\Fm_g$ (Lemma~\xlab{p8:lem:L}(d) of Part~VIII, \cref{thm:p7g-F1-precise}(2L)); as $\mathcal X$ is finite, $h_{i,w}\to(c_i(\rho_x(g)))_x$ in
$\Qlbar^{\mathcal X}$; by Lemma~\xlab{p8:lem:L}(c) of Part~VIII, $(c_i(\rho_x(g)))_x\in\mathbb T_L$. For $N_x=\chi^{\rm norm}_{V,\iota}\otimes\rho_x$: $c_i(N_x(g))=\chi^{\rm norm}_{V,\iota}(g)^{n_V-i}c_i(\rho_x(g))$, and
$\chi^{\rm norm}_{V,\iota}(g)\in\Zlbar^\times$ does not depend on $x$ (Lemma~\xlab{p8:lem:integral} of Part~VIII); so the coefficient functions of $N_x(g)$ lie in $\mathbb T_L$. Traces: $\tr N_x(g)=-c_{n_V-1}(N_x(g))$, and
$\tr(P(N_x(h))N_x(g))=\sum_kp_k\tr N_x(h^kg)$ for $P=\sum_kp_kX^k$, $p_k\in\Zlbar$. (Newton's identities are not used, so no denominators $k!$ appear and $\ell=2$ is included.)
(b) The coefficients $c_i(N_x(g))$ lie in $\Zlbar$ (Lemma~\xlab{p8:lem:integral} of Part~VIII). Let $\mathcal X'\subseteq\mathcal X$ be the systems not congruent to $\pi$. For $x'\in\mathcal X'$ choose $g,i$ with
$|c_i(N_{x'}(g))-c_i(N_\pi(g))|\ge1$, and put $u_{x'}=c_i(N_{x'}(g))\cdot1-(c_i(N_x(g)))_x\in\mathbb T_L$ (by (a), and $c_i(N_{x'}(g))\in\Zlbar$). Then $u_{x'}(x')=0$, and $|u_{x'}(x)|\ge1$ for every $x$
congruent to $\pi$: otherwise $|c_i(N_{x'}(g))-c_i(N_\pi(g))|\le\max(|c_i(N_{x'}(g))-c_i(N_x(g))|,|c_i(N_x(g))-c_i(N_\pi(g))|)<1$. Put $s=\prod_{x'\in\mathcal X'}u_{x'}$ ($s=1$ if $\mathcal X'=\emptyset$); $s$
vanishes on $\mathcal X'$ and $|s(x)|\ge1$ at the congruent $x$. Then $A=1-\prod_y(1-s(y)^{-1}s)$, the product over the congruent $y\in\mathcal X$, lies in $\mathbb T_L$ ($s(y)^{-1}\in\Zlbar$), vanishes on
$\mathcal X'$ ($s=0$ there), and equals $1$ at each congruent $x$ (the factor $y=x$ vanishes). It is the indicator function.
\end{proof}
\providecommand{\gBcris}{B_{\rm cris}}
\providecommand{\gBmax}{B_{\rm max}}
\providecommand{\gBdR}{B_{\rm dR}}
\providecommand{\gDdR}{D_{\rm dR}}
\providecommand{\gSelL}{H^1_{\mathcal L}}

\section{Selmer groups, the Greenberg--Wiles formula, and balanced lattices}\label{sec:p7-selmer}

\subsection*{What is proved, why, and how}
This section fixes the Selmer-group language of the Part and proves C5.2 (\cref{thm:p7-balanced}). It contains: the facts on
the Bloch--Kato local condition that are used, in torsion form (\cref{thm:p7g-bloch-kato}); the dictionary between the
Selmer groups of \cref{def:p7-selmer} and the normalised cocycles of the formal proof (\cref{lem:p7-dictionary}); the
Greenberg--Wiles formula as cited, with its hypotheses checked for $\ell=2$ and the totally imaginary field $E$
(\cref{thm:p7g-greenberg-wiles}); and the \emph{balanced lattices}: lattices in twisted rows for which every term of the
Greenberg--Wiles formula other than the dual Selmer group and the places of the twist is bounded by
$(4f+3)\,n\,v(\NGL)$ (\cref{thm:p7-balanced}, \cref{cor:p7g-gw-balanced}).
\emph{Why it is needed.} The twisting argument (\cref{sec:p7-twist}, C5.4--C5.5) makes the twisted Selmer groups of the rows short by
comparing them with their duals through the Greenberg--Wiles formula; the excess $\beta(T)$ is the part of the comparison that no
choice of auxiliary primes can remove, and it is charged to the twist allowance $e'_\ell$. In the three-mechanism reading this is
\emph{cost control}: $\beta(T)+2^{-\ell}\le e'_\ell$ is a negligible term of the budget (\cref{subsec:p7-ledger}).
\emph{What it depends on.} \Cref{sec:p7-galois} (rows), $p$-adic Hodge theory (Bloch--Kato's $H^1_f$, cited), local and global
Tate duality (cited through Darmon--Diamond--Taylor), and Part~II (the congruences of $p_0,p_1$, (L1) of Definition~\xlab{def:data}).
\emph{Main idea.} The global term of the formula is controlled by one element that acts by a scalar (the Frobenius element of
(Row6)), the local terms above $M$ by the inertial determinant (Row4), the terms above $\ell$ by the Bloch--Kato dimension formula
and the bound on negative Hodge--Tate weights (Row3), and the global $H^0$ by the inertial scalar (Row7).
\emph{Where it is used.} \Cref{sec:p7-twist} (C5.4, C5.5) quotes \cref{thm:p7g-greenberg-wiles}, \cref{cor:p7g-gw-balanced} and
\cref{lem:p7-dictionary}; \cref{sec:p7-localloss} quotes \cref{thm:p7g-bloch-kato}; \cref{sec:p7-ribet} uses the dictionary.

\emph{Relation to the formal proof.} The formal proof works with cocycles normalised at a scalar element, imposes above $\ell$ the linear
relations satisfied by the crystalline cocycles of the lattice (defined with Colmez's $\gBmax$), and proves only inequalities in
place of the Greenberg--Wiles formula and of local duality. We use Galois cohomology classes, the Bloch--Kato subgroup, and the standard formula.
This argument differs from the formal proof's; \cref{lem:p7-dictionary} shows that the objects coincide.

\subsection{Coefficients and duality}\label{subsec:p7g-coeff}
$\cO$ is a coefficient ring with fraction field $K$ and uniformiser $\varpi$; lengths are normalised by $\len(\cO/\ell)=1$. For a
finite (discrete) $\cO[G]$-module $W$ we put $W^*=\Hom_{\cO}(W,K/\cO(1))$; it is non-canonically isomorphic, as an $\cO[G]$-module,
to the Cartier dual $\Hom_{\Z}(W,\mu_{\ell^\infty})$ of \cite[\S2.3]{Darmon1995}, through $\Hom_{\Z_\ell}(\cO,\Z_\ell)\cong\cO$ (a generator of the
inverse different), and $\len W^*=\len W$. For a lattice $T$ (a finite free $\cO$-module with continuous action) put
$V=T\otimes K$, $W_\infty=V/T$, $T^\vee=\Hom_\cO(T,\cO)$; then $(T/a)^*\cong T^\vee(1)/a$ for $a\ne0$, and $T/a\cong W_\infty[a]$ through
multiplication by $a^{-1}$. Since $\#M=\ell^{[K:\Q_\ell]\len M}$ for a finite $\cO$-module $M$, multiplicative formulas for orders
become additive formulas for lengths.

\subsection{The Bloch--Kato condition above $\ell$}\label{subsec:p7g-bk}
Let $w\mid\ell$ be a place of $E$, $G_w$ a decomposition group, $V$ a finite-dimensional $K$-linear de Rham representation of $G_w$,
$T\subset V$ a stable lattice. Let $\gBcris\subset\gBmax\subset\gBdR$ be Fontaine's and Colmez's period rings
(\cite[\S\S II.3.1, II.3.5]{Berger2004}, arXiv version, opened; \cite[\S III.2, p.~512]{Colmez1998}).

\begin{theorem}[\GeometryTag{HOD}\enspace The facts used on $H^1_f$]\label{thm:p7g-bloch-kato}
\textup{(a) (Definitions.)} $\Hf(E_w,V)=\ker\bigl(H^1(E_w,V)\to H^1(E_w,\gBcris\otimes_{\Q_\ell}V)\bigr)$; it equals the kernel with $\gBmax$
in place of $\gBcris$. $\Hf(E_w,T)$ is its inverse image in $H^1(E_w,T)$, $\Hf(E_w,W_\infty)$ its image in $H^1(E_w,W_\infty)$, and for
$a\ne0$, $\Hf(E_w,T/a)$ is the image of $\Hf(E_w,T)$ in $H^1(E_w,T/a)$; it equals the inverse image of $\Hf(E_w,W_\infty)$ under
$T/a\cong W_\infty[a]\hookrightarrow W_\infty$.
\textup{(b) (Dimension.)} $\dim_K\Hf(E_w,V)=\dim_K\gDdR(V)/\mathrm{Fil}^0+\dim_KH^0(E_w,V)$, and
$\dim_K\gDdR(V)/\mathrm{Fil}^0=\sum_{\sigma\colon E_w\to K}\#\{\text{negative Hodge--Tate weights of }V\text{ at }\sigma\}$ (with multiplicity;
$\cyc$ has weight $-1$).
\textup{(c) (Orthogonality.)} Under the local Tate pairing, $\Hf(E_w,V)$ and $\Hf(E_w,V^\vee(1))$ are exact orthogonal complements.
\textup{(d) (Torsion.)} For $a\ne0$, $\Hf(E_w,T/a)$ and $\Hf(E_w,T^\vee(1)/a)$ are exact orthogonal complements under the pairing
$H^1(E_w,T/a)\times H^1(E_w,(T/a)^*)\to\cO/a$; and $\Hf(E_w,T)$, $\Hf(E_w,W^*_\infty)$ are orthogonal complements.
\textup{(e) (Lengths.)} For $a\ne0$,
\[
\len\Hf(E_w,T/a)-\len H^0(E_w,T/a)=\bigl(\dim_K\Hf(E_w,V)-\dim_KH^0(E_w,V)\bigr)\,\len(\cO/a).
\]
\textup{(f) (Cocycles.)} Let $Z_f(T)$ be the $\cO$-module of continuous maps $c\colon G_w\to T$ such that $1\otimes c(g)=gy-y$ for some
$y\in\gBmax\otimes_{\Z_\ell}T$ and all $g$. Then $Z_f(T)$ consists of cocycles, contains the coboundaries $B^1(G_w,T)$, is finitely
generated, $Z_f(T)/B^1(G_w,T)=\Hf(E_w,T)$, and $\operatorname{rk}_\cO Z_f(T)=n-\dim H^0(E_w,V)+\dim\Hf(E_w,V)$, $n=\operatorname{rk}T$.
\end{theorem}
\begin{proof}
(a) The definition is Bloch--Kato's \cite[(3.7.2), p.~353; (3.7.3), p.~354]{BlochKato1990} (stated there for any finite extension of
$\Q_p$ and any finite-dimensional continuous $\Q_\ell$-representation; a $K$-linear $V$ and an $\cO$-lattice are covered), as recalled in \cite[Rem.~I.3.6, p.~7]{Rubin2000} (opened); the
torsion versions are \cite[Def.~I.3.4, p.~5]{Rubin2000}, and the equality ``image of $\Hf(E_w,T)$ = inverse image of $\Hf(E_w,W_\infty)$'' is
\cite[Lemma~I.3.8(i), p.~7]{Rubin2000}. For $\gBmax$: inside $\gBdR$ one has $\varphi(\gBmax)\subset\gBcris\subset\gBmax$, and $\varphi$ commutes with the Galois action. This is
proved in \cref{p7:gf:bmax}(b) (with $\ell$ in place of $p$; the rings depend only on $\C_\ell$, and $G_w\subset G_{\Q_\ell}$), where \cref{p7:gf:bmax}(a)
identifies the rings with Colmez's; Colmez \cite[\S III.2, p.~512; \S III.4, p.~518]{Colmez1998} and Fontaine \cite[Exp.~II, 4.1.4, p.~84]{FontaineExpII1994}
state these facts without proof. (The two rings are also defined in \cite[\S\S II.3.1, II.3.5]{Berger2004} as the elements
$\sum x_n\omega^n/n!$, resp.\ $\sum x_n\omega^n/\ell^n$.) The kernel with $\gBcris$ is contained in the kernel with
$\gBmax$. Conversely, if $c(g)=gy-y$ with $y\in\gBmax\otimes V$, apply the $G_w$-equivariant map $\varphi\otimes1$, which fixes
$c(g)\in V$: $c(g)=g\varphi(y)-\varphi(y)$ with $\varphi(y)\in\gBcris\otimes V$.
(b) \cite[Cor.~3.8.4, p.~355]{BlochKato1990} ($V$ de Rham) gives $\dim\Hf(E_w,V)=\dim\gDdR(V)/\gDdR(V)^0+\dim H^0(E_w,V)$ with dimensions over
$\Q_\ell$; all terms are $K$-vector spaces ($K$ acts by functoriality), so dividing by $[K:\Q_\ell]$ gives the $K$-dimensions. The sign
agrees with ours: for $V=\Q_\ell(1)$ the dimension is $[E_w:\Q_\ell]$ \cite[Example~3.9, p.~359]{BlochKato1990}, and $\cyc$ has weight $-1$.
The count per embedding is not in Bloch--Kato: it is the Hodge--Tate decomposition of $\gDdR(V)/\mathrm{Fil}^0$ over
$E_w\otimes_{\Q_\ell}K=\prod_{\sigma\colon E_w\to K}K$, which holds when $K$ contains the images of all embeddings $E_w\to\Qlbar$; we assume this
(it holds for all large $\cO$, which is how (b) is used). The count by negative Hodge--Tate weights for $\Q_p$-coefficients is also stated in \cite[Prop.~2.8, pp.~24--25]{Bellaiche2009}.
(c) \cite[Prop.~3.8, p.~354 (proof pp.~354--359)]{BlochKato1990}, for any prime $\ell$, $E_w/\Q_\ell$ finite and $V$ de Rham; the case
``$f$ against $f$'' is stated there explicitly (no condition on $\ell$ odd or large, none on $E_w$ unramified). Bloch--Kato use the
$\Q_\ell$-dual $V^*=\Hom_{\Q_\ell}(V,\Q_\ell)$; we use $V^\vee=\Hom_K(V,K)$. The map $\lambda\mapsto\mathrm{Tr}_{K/\Q_\ell}\circ\lambda$ is a
$G_w$-equivariant isomorphism $V^\vee(1)\to V^*(1)$, so it carries $\Hf$ to $\Hf$, and the $\Q_\ell$-valued pairing is the trace of the
$K$-valued one. Since $\Hf(E_w,V)$ and $\Hf(E_w,V^\vee(1))$ are $K$-subspaces, the annihilators under the two pairings coincide (if
$\mathrm{Tr}(\lambda\langle x,y\rangle)=0$ for all $\lambda\in K$ then $\langle x,y\rangle=0$).
(d) Given (c), this is \cite[Prop.~I.4.3(i),(ii), pp.~9--10]{Rubin2000} (opened; stated for $T$ free over the integer ring of a finite extension of
$\Q_\ell$, any nonzero $M$, no condition on $H^0$; case (c) of its hypothesis is exactly (c) above), with Rubin's $W_M^*$ equal to our $(T/a)^*$.
(e) By (a) and the saturation of $\Hf(E_w,T)$ in $H^1(E_w,T)$ (if $ax\in\Hf(E_w,T)$ then the image of $x$ in $H^1(E_w,V)$ lies in the
subspace $\Hf(E_w,V)$), the map $\Hf(E_w,T)\to H^1(E_w,T)/a\hookrightarrow H^1(E_w,T/a)$ has kernel $a\Hf(E_w,T)$; so
$\Hf(E_w,T/a)\cong\Hf(E_w,T)/a$. Write $\Hf(E_w,T)\cong\cO^d\oplus X$ with $X=H^1(E_w,T)_{\rm tors}$ finite and $d=\dim\Hf(E_w,V)$; then
$\len\Hf(E_w,T/a)=d\len(\cO/a)+\len X/aX$. From $0\to T\xrightarrow{a}T\to T/a\to0$,
$0\to H^0(E_w,T)/a\to H^0(E_w,T/a)\to H^1(E_w,T)[a]\to0$, and $H^0(E_w,T)\cong\cO^h$ with $h=\dim H^0(E_w,V)$; so
$\len H^0(E_w,T/a)=h\len(\cO/a)+\len X[a]$. Finally $\len X/aX=\len X[a]$ for a finite $\cO$-module $X$.
(f) Cocycle and coboundary properties are immediate ($T$ is torsion free, and $c(g)=g(-b)-(-b)$ for the coboundary of $b$); by (a)
with $\gBmax$, $Z_f(T)$ is the set of cocycles whose class lies in $\Hf(E_w,T)$, so $Z_f(T)/B^1=\Hf(E_w,T)$. $B^1(G_w,T)\cong T/T^{G_w}$ has
rank $n-h$, and $\Hf(E_w,T)$ has rank $d$ (its torsion is finite since $H^1(E_w,T)$ is finitely generated); both are finitely generated.
\end{proof}

\begin{remark}[Precision of \cref{def:p7-selmer}]\label{rem:p7g-selmer-def}
For $A=T\otimes K/\cO=W_\infty$ the propagated condition of \cref{def:p7-selmer} is to be read as $\Hf(E_w,W_\infty)$, the image of
$\Hf(E_w,V)$ (there is no natural map $T\to W_\infty$); by (a) it is the direct limit of the $\Hf(E_w,T/\varpi^k)$ under
$T/\varpi^k\cong W_\infty[\varpi^k]$. For $A=T/a$ both readings (image of $\Hf(T)$, inverse image of $\Hf(W_\infty)$) agree by (a).
\end{remark}

\subsection{The dictionary with normalised cocycles}\label{subsec:p7g-dict}
Let $T$ be a lattice with a continuous action of $G_E$, unramified outside a finite set $\Sigma$ of finite places containing those
above $\ell$; let $A=T/a$ ($a\ne0$) or $A=W_\infty$. For each $w\mid\ell$ fix a place of $\overline\Q$ above $w$ and let $G_w$ be its
decomposition group. The \emph{Selmer group} is
\[
\Sel_\Sigma(A)=\{x\in H^1(E,A):\ x|_{I_v}=0\ (v\notin\Sigma),\ \operatorname{res}_wx\in\Hf(E_w,A)\ (w\mid\ell)\},
\]
so that $\Sel_Q(A)$ of \cref{def:p7-selmer} is $\Sel_\Sigma(A)$ for $\Sigma$ the places above $\ell M$ and $Q\cup\overline Q$ (by inflation,
$H^1(G_{E,\Sigma},A)$ is the group of classes unramified outside $\Sigma$, because $A$ is unramified outside $\Sigma$).

\begin{lemma}[\NumberTag{GAL}\,\NumberTag{IW}\enspace Dictionary]\label{lem:p7-dictionary}
Let $\gamma\in G_E$ act on $T$ by a scalar $\zeta$ with $\zeta-1\in\cO^\times$. Let $\mathcal C(A)$ be the $\cO$-module of continuous cocycles
$c\colon G_E\to A$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c(\gamma)=0$;
\item $c$ vanishes on every inertia group above every finite place $v\notin\Sigma$;
\item for every $w\mid\ell$, $\sum_gf(g)c(g)=0$ for every finitely supported $f\colon G_w\to M_n(\cO)$ with $\sum_gf(g)z(g)=0$ for all
$z\in Z_f(T)$ (\cref{thm:p7g-bloch-kato}(f)).
\end{enumerate}
Then $c\mapsto[c]$ is an isomorphism $\mathcal C(A)\xrightarrow{\sim}\Sel_\Sigma(A)$. Moreover, for a continuous cocycle $c\colon G_w\to A$
the following are equivalent: $c$ satisfies the relations in (iii); $c$ lies in the image of $Z_f(T)\to Z^1(G_w,T/a)$ (for $A=T/a$),
resp.\ of $Z_f(T)\otimes K\to Z^1(G_w,W_\infty)$ (for $A=W_\infty$); $[c]\in\Hf(E_w,A)$. In particular the relation-defined local condition
of the formal proof \emph{coincides} with the propagated Bloch--Kato condition; it does not merely contain it.
\end{lemma}
\begin{proof}
\emph{Sah's lemma.} A coboundary $g\mapsto(g-1)b$ vanishing at $\gamma$ has $(\zeta-1)b=0$, so $b=0$: the map from cocycles with
$c(\gamma)=0$ to $H^1(E,A)$ is injective. Given any cocycle $c$, put $b=(\zeta-1)^{-1}c(\gamma)$; then $c-((g-1)b)_g$ vanishes at $\gamma$.
So cocycles with $c(\gamma)=0$ map bijectively onto $H^1(E,A)$, and it remains to match (ii), (iii) with the local conditions; both
conditions are invariant under adding coboundaries, as we now check.

\emph{Unramified places.} For $v\notin\Sigma$, an inertia group $I$ above $v$ acts trivially on $A$, so $c|_I$ is a homomorphism and
coboundaries vanish on $I$; hence $c|_I=0$ iff the class of $c$ is unramified at the place. If $c$ vanishes on one inertia group $I$,
it vanishes on $hIh^{-1}$: for $x\in I$, $c(hxh^{-1})=c(h)+hc(x)+hxc(h^{-1})=h\,c(x)+c(hh^{-1})=hc(x)$, since $x$ acts trivially.

\emph{Places above $\ell$, $A=T/a$.} Let $Y\subset Z^1(G_w,A)$ be the image of $Z_f(T)$. Since $Z_f(T)$ contains $B^1(G_w,T)$, which surjects
onto $B^1(G_w,A)$, $Y$ is the full preimage of its image in $H^1(E_w,A)$, which is $\Hf(E_w,A)$ by \cref{thm:p7g-bloch-kato}(a),(f).
Every element of $Y$ satisfies the relations of (iii). Conversely, $Z^1(G_w,A')$ is finite for every finite $\cO[G_w]$-module $A'$
($H^1(E_w,A')$ is finite \cite[Cor.~I.2.3, p.~28]{Milne2006} and $B^1$ is a quotient of $A'$). Choose a finite set $X\subset G_w$ such that every
continuous cocycle into $T/\varpi$ or into $A$ that vanishes on $X$ is zero (one point of non-vanishing for each of the finitely
many nonzero cocycles). Let $\operatorname{ev}_X\colon Z_f(T)\to T^X$ be evaluation on $X$ and $Y_X$ its image. \emph{$Y_X$ is saturated in
$T^X$:} if $\varpi y=\operatorname{ev}_X(z)$ with $z\in Z_f(T)$, then $z\bmod\varpi$ is a cocycle into $T/\varpi$ vanishing on $X$, so
$z=\varpi z'$ with $z'\colon G_w\to T$ continuous; $z'$ is a cocycle ($T$ is torsion free) and $1\otimes z'(g)=g(y_z/\varpi)-y_z/\varpi$, so
$z'\in Z_f(T)$ and $y=\operatorname{ev}_X(z')$. Hence $T^X=Y_X\oplus C$ for a free complement $C$. For every $\cO$-linear form $\lambda$ on $C$ and
every $t_0\in T$, the map $T^X\to T$, $x\mapsto\lambda(\pi_C(x))t_0$ ($\pi_C$ the projection along $Y_X$) is given by a finitely supported
$f\colon X\to M_n(\cO)$ and vanishes on $Y_X$, so it is a relation of (iii). If $c$ satisfies (iii), write $c|_X=y_X+c_C$ in
$(T/a)^X=Y_X/a\oplus C/a$; applying these relations gives $\lambda(c_C)=0$ in $\cO/a$ for all $\lambda$, so $c_C=0$ and $c|_X\equiv z|_X$
modulo $a$ for some $z\in Z_f(T)$. Then $c-(z\bmod a)$ is a cocycle into $A$ vanishing on $X$, hence $0$: $c\in Y$.

\emph{Places above $\ell$, $A=W_\infty$.} A continuous cocycle $c\colon G_w\to W_\infty$ takes finitely many values, so it takes values in
$W_\infty[\varpi^k]=\varpi^{-k}T/T\cong T/\varpi^k$ for some $k$; this identification is $\cO$-linear and $G_w$-equivariant, so $c$
satisfies the relations of (iii) iff the corresponding cocycle into $T/\varpi^k$ does, iff (previous case) $c$ is the image of
$\varpi^{-k}z$ with $z\in Z_f(T)$, i.e.\ of an element of $Z_f(T)\otimes K$, whose classes form $\Hf(E_w,V)$; by definition the image
classes form $\Hf(E_w,W_\infty)$. Adding coboundaries is harmless as before ($B^1(G_w,V)\to B^1(G_w,W_\infty)$ is onto).
\end{proof}

\begin{remark}[What the later sections may use]\label{rem:p7g-dict-use}
By \cref{lem:p7-dictionary}, the module of normalised cocycles used in the formal proof (unramified outside $\ell MQ\overline Q$,
satisfying the crystalline relations above $\ell$, vanishing at $\gamma$) is isomorphic to $\Sel_Q(T/\ell^M)$, and its divisible version
has length $\len\Sel_Q(W_\infty)$, for the twisted lattice $T$ and the scalar element $\gamma$ of \cref{thm:p7-twist}(ii); the relation-defined
local condition above $\ell$ equals $\Hf(E_w,A)$. All statements of this Part may therefore be read for Galois cohomology classes with
the propagated Bloch--Kato condition.

\emph{Ties.} The formal proof imposes ties $c(\tau_w)=s\,c(\varphi_w)$ on the cocycle normalised by $c(\gamma)=0$. For a place $w$ and $s\in\cO$
the set $L_w^{\rm tie}\subset H^1(E_w,A)$ of classes having some cocycle representative on $G_w$ with $c(\tau_w)=s\,c(\varphi_w)$ is an
$\cO$-submodule, hence a local condition in the sense of \cref{thm:p7g-greenberg-wiles}. In every use of ties in this Part (the tie places of
\cref{sec:p7-twist} and the Taylor--Wiles places of \cref{sec:p7-ribet}), the decomposition group $G_w$ acts trivially on $A$ ($A$ is
unramified at $w$, and the Frobenius element acts trivially on it by the choice of the places). Then every coboundary vanishes on $G_w$, the
restriction to $G_w$ of a cocycle depends only on its class, and the normalised cocycle satisfies the tie iff its class lies in
$L_w^{\rm tie}$: the tied module of the formal proof and the class-level Selmer group with the local conditions $L_w^{\rm tie}$
\emph{coincide} (by Sah's lemma). (Without the triviality of $G_w$ on $A$, the tied module would only inject into the class-level group,
since a coboundary $(g-1)b$ changes $c(\tau_w)-s\,c(\varphi_w)$ by $(\tau_w-1)b-s(\varphi_w-1)b$.)
\end{remark}

\subsection{The Greenberg--Wiles formula}\label{subsec:p7g-gw}
\begin{theorem}[\NumberTag{IW}\,\NumberTag{GAL}\,\NumberTag{ALG}\enspace Greenberg--Wiles; \cite{Darmon1995}, Thm.~2.19]\label{thm:p7g-greenberg-wiles}
Let $W$ be a finite $\cO$-module with a continuous action of $G_E$, and $\mathcal L=(L_v)$ a family of $\cO$-submodules
$L_v\subset H^1(E_v,W)$, one for each finite place $v$, with $L_v=H^1_{\rm ur}(E_v,W):=H^1(G_v/I_v,W^{I_v})$ for all but finitely many $v$.
Let $\gSelL(E,W)$ be the classes whose restriction lies in $L_v$ for all $v$, and $H^1_{\mathcal L^\perp}(E,W^*)$ the classes of $W^*$ whose
restrictions lie in the annihilators $L_v^\perp\subset H^1(E_v,W^*)$ under local Tate duality. Then both are finite and
\begin{equation*}
    \begin{aligned}
\len\gSelL(E,W)-\len H^1_{\mathcal L^\perp}(E,W^*) &= \len H^0(E,W)-\len H^0(E,W^*) \\
&\qquad+\sum_{v\ \rm finite}\bigl(\len L_v-\len H^0(E_v,W)\bigr)-f\cdot\len W .
    \end{aligned}
\end{equation*}
\cite[Thm.~2.19, p.~62]{Darmon1995} states this for any number field with the remark ``the above argument works over any number field''; the argument is written there only for $\Q$ (Thm.~2.18, pp.~61--62). The number-field case used here (over $E$, and over $\Ep$ in \cref{sec:p7-even}) is proved below from \cite{Milne2006}.
\end{theorem}
\begin{proof}[Citation and hypotheses]
\cite[Thm.~2.19, p.~62]{Darmon1995} (opened; revised 2007 text) states the formula for any number field $F$ and any finite discrete
$G_F$-module $M$, with the product over \emph{all} places of $F$; the proof is written there only for $F=\Q$ (\cite[Thm.~2.18,
pp.~61--62]{Darmon1995}), with the remark that ``the above argument works over any number field''. We write the argument for a number
field $F$ (it is applied over $E$ here and over $\Ep$ in \cref{sec:p7-even}). Let $S$ be a finite set of places of $F$ containing the
archimedean places, the places above $\ell$, the places where $W$ is ramified and those where $L_v\ne H^1_{\rm ur}(F_v,W)$, and $G_S$
the Galois group of the maximal extension $F_S$ of $F$ unramified outside $S$. At an archimedean $v$, $H^0(F_v,\cdot)$ denotes Tate's
modified group and $H^1(F_v,\cdot)=H^1(G_v,\cdot)$, as in \cite[p.~55]{Milne2006}; $h^0_v(\cdot)$ is the order of the ordinary
$H^0(G_v,\cdot)$. A class in $H^1(F,W)$ whose restriction to $I_v$ vanishes for all $v\notin S$ is inflated from $G_S$ ($\Gal(\overline
F/F_S)$ is the closed normal subgroup generated by these $I_v$ and acts trivially on $W$); the same holds for $W^*$, since
$L_v^\perp=H^1_{\rm ur}(F_v,W^*)$ for $v\notin S$ \cite[Thm.~I.2.6, p.~30]{Milne2006} (there $W^*$ appears as $W^d=\Hom(W,R^{\rm un\times})$, which is all of $W^*$ as $\#W$ is prime to the residue characteristic of $v$). Hence there is an exact sequence
$0\to\gSelL(F,W)\to H^1(G_S,W)\to\bigoplus_{v\in S}H^1(F_v,W)/L_v$, and the same for $(W^*,\mathcal L^\perp)$; both Selmer groups are
finite because $H^1(G_S,\cdot)$ is \cite[Cor.~I.4.15, p.~62]{Milne2006}. Local duality \cite[Cor.~I.2.3, p.~28; Thm.~I.2.13(a),
p.~35]{Milne2006} (and $H^1(\C,\cdot)=0$) identifies the Pontryagin dual of $H^1(F_v,W^*)/L_v^\perp$ with $L_v$, so the dual of the sequence
for $W^*$ is exact: $\bigoplus_{v\in S}L_v\to H^1(G_S,W^*)^\vee\to H^1_{\mathcal L^\perp}(F,W^*)^\vee\to0$. Splicing it with the
Poitou--Tate sequence \cite[Thm.~I.4.10, pp.~56--57]{Milne2006} (whose $M^D$ is our $W^*$; its map $\bigoplus_{v\in S}H^1(F_v,W)\to H^1(G_S,W^*)^\vee$ is by definition, p.~56, the dual of the localisation map of $W^*$ composed with local duality, so on $\bigoplus_{v\in S}L_v$ it is the first map of the dualised sequence) as in the proof of \cite[Thm.~2.18]{Darmon1995}
gives the exact sequence
\begin{equation*}
    \begin{aligned}
0\to H^0(G_S,W) &\to\bigoplus_{v\in S}H^0(F_v,W)\to H^2(G_S,W^*)^\vee\to\gSelL(F,W)\to\bigoplus_{v\in S}L_v\to H^1(G_S,W^*)^\vee\\
&\to H^1_{\mathcal L^\perp}(F,W^*)^\vee\to0
    \end{aligned}
\end{equation*}
(exactness at $\gSelL(F,W)$: the kernel of $H^1(G_S,W)\to\bigoplus_{v\in S}H^1(F_v,W)$ lies in $\gSelL(F,W)$; at $\bigoplus L_v$: an element
killed in $H^1(G_S,W^*)^\vee$ is the image of a class of $H^1(G_S,W)$, which then lies in $\gSelL(F,W)$). The alternating product of the
orders is $1$, and the global Euler characteristic formula \cite[Thm.~I.5.1, p.~67]{Milne2006} for $W^*$ reads
$\#H^0(G_S,W^*)\#H^2(G_S,W^*)/\#H^1(G_S,W^*)=\prod_{v\mid\infty}h^0_v(W^*)/|\#W|_v$ ($|\cdot|_v$ normalised, $\#W^*=\#W$). Hence
\[
\frac{\#\gSelL(F,W)}{\#H^1_{\mathcal L^\perp}(F,W^*)}=\frac{\#H^0(F,W)}{\#H^0(F,W^*)}\prod_{v\in S\text{ finite}}\frac{\#L_v}{\#H^0(F_v,W)}
\prod_{v\mid\infty}\frac{\#L_v\,h^0_v(W^*)}{\#H^0(F_v,W)\,|\#W|_v}.
\]
At an archimedean $v$, $h^0_v(W)\,h^0_v(W^*)=|\#W|_v\,\#H^1(G_v,W)$ \cite[Thm.~I.2.13(c), p.~35]{Milne2006} and $\#H^1(G_v,W)=\#H^0(F_v,W)$
(Tate's group; for $G_v=\langle c\rangle$ of order $2$, $\#H^1=\#\ker(1+c)/\#(1-c)W=\#\ker(1-c)/\#(1+c)W$, as $\#\ker(1\pm c)\cdot\#(1\pm c)W=\#W$), so the archimedean factor is $\#L_v/h^0_v(W)$:
$(\#W)^{-1}$ at a complex place ($L_v=0$) and $\#L_v/\#H^0(G_v,W)$ at a real place. For finite $v\notin S$, $\#L_v=\#H^0(F_v,W)$
(\cref{prop:p7g-localterms}(b)). This is the formula of \cite[Thm.~2.19]{Darmon1995}; explicitly, for any number field $F$ and subgroups $L_v\subset H^1(F_v,W)$ given at every place (at complex places necessarily $L_v=0$), $\#\gSelL(F,W)/\#H^1_{\mathcal L^\perp}(F,W^*)=\bigl(\#H^0(F,W)/\#H^0(F,W^*)\bigr)\prod_v\#L_v/\#H^0(G_v,W)$ over all places, with the ordinary $H^0$ at archimedean $v$ (this form is used over $\Ep$ in \cref{sec:p7-even}); for $F=E$ (no real places, $f$ complex places)
it is the displayed formula. Hypotheses:
$W$ finite and discrete with continuous action; no condition on the order of $W$ appears in Thm.~2.19 (the standing assumption
``$\ell$ odd'' of \cite{Darmon1995} begins only in \S2.4), so $\ell=2$ is included. $E$ is totally imaginary with $f=[\Ep:\Q]$ complex places
and no real places; at a complex place $H^1(\C,W)=0$, so $L_v=0$ and the factor is $\#H^0(\C,W)^{-1}=(\#W)^{-1}$, which gives
$-f\len W$; no modified Tate cohomology at real places intervenes. The $L_v$ are subgroups. The duality used in \cite{Darmon1995} is with
$\Hom(W,\mu)$, which is isomorphic to $W^*$ as an $\cO[G_E]$-module (\cref{subsec:p7g-coeff}); annihilators and lengths correspond.
Taking $\log_\ell$ and dividing by $[K:\Q_\ell]$ turns the product formula into the length formula.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace Local terms away from $\ell$; \cite{Milne2006}, Ch.~I, \S2, and \cite{Darmon1995}, p.~61]\label{prop:p7g-localterms}
Let $v\nmid\ell$ be finite and $W$ as above. \textup{(a)} $\len H^1(E_v,W)=\len H^0(E_v,W)+\len H^0(E_v,W^*)$.
\textup{(b)} $\len H^1_{\rm ur}(E_v,W)=\len H^0(E_v,W)$. \textup{(c)} If $W$ is unramified at $v$, $H^1_{\rm ur}(E_v,W)$ and
$H^1_{\rm ur}(E_v,W^*)$ are exact annihilators of each other. \textup{(d)} If $\gamma\in I_v$ and $\cyc(\gamma)=1$, then
$\len H^0(E_v,W^*)\le\len W/(\gamma-1)W$; if $W=T/a$ with $T$ a lattice, this is at most $v(\det(T(\gamma)-1))$.
\end{proposition}
\begin{proof}
(a) \cite[Thm.~I.2.8, p.~31]{Milne2006}: $\#H^0\cdot\#H^2/\#H^1=(R:mR)^{-1}$ for $m=\#W$ and $R$ the ring of integers of $E_v$, and $(R:mR)=1$ for $v\nmid\ell$; and $H^2(E_v,W)$ is
dual to $H^0(E_v,W^*)$ \cite[Cor.~I.2.3, p.~28]{Milne2006}. (b) $G_v/I_v\cong\widehat\Z$, topologically generated by $\Frob$, so $H^1_{\rm ur}(E_v,W)=H^1(G_v/I_v,W^{I_v})\cong W^{I_v}/(\Frob-1)W^{I_v}$
\cite[Ch.~XIII, \S1, Prop.~1 and Remark, p.~189]{Serre1979} ($W^{I_v}$ is finite), while $H^0(E_v,W)=\ker(\Frob-1\mid W^{I_v})$; the kernel and
cokernel of an endomorphism of a finite $\cO$-module have the same length. (This is the exact sequence of \cite[p.~61]{Darmon1995}.) (c) \cite[Thm.~I.2.6, p.~30]{Milne2006}. (d) $H^0(E_v,W^*)\subset(W^*)^{\gamma}$; $\gamma$ acts on $\phi\in W^*$ by
$\phi\mapsto\cyc(\gamma)\phi\circ\gamma^{-1}=\phi\circ\gamma^{-1}$, so $(W^*)^\gamma=\Hom(W/(\gamma-1)W,K/\cO(1))$, of length $\len W/(\gamma-1)W$.
For $W=T/a$, $W/(\gamma-1)W=T/((\gamma-1)T+aT)$ is a quotient of $T/(\gamma-1)T$, whose length is $v(\det(T(\gamma)-1))$ when the
determinant is nonzero (and the bound is trivial otherwise).
\end{proof}

\subsection{Balanced lattices}\label{subsec:p7g-balanced}
We prove \cref{thm:p7-balanced} in the following precise form. Recall that an auxiliary twist $\vartheta$ at $\ell$ has avatar
$\psi=\psi_\vartheta$ which is anticyclotomic ($\psi(g^{\cc})=\psi(g)^{-1}$), trivial on the decomposition groups above $\ell$, and
unramified outside $Q\cup\overline Q$, where $Q\cup\overline Q$ is disjoint from $S_\ell$ (\cref{def:p7-twist}); $\psi=1$ is allowed.

\begin{theorem}[\NumberTag{LIN}\,\NumberTag{GAL}\,\AnalysisTag{REP}\enspace C5.2, precise form]\label{thm:p7g-balanced-precise}
Let $R$ be a row of rank $n$ and string length $t'$, and $\psi$ as above. For all large $\cO$ there is a $G_E$-stable lattice
$T\subset\psi R$ with:
\begin{enumerate}[label=\textup{(\roman*)}]
\item some $\gamma_*$ in an inertia group above a place $v_*\mid M$, $v_*\nmid\ell$, and $(\gamma_*^{\cc})^{-1}$ act on $T$ by one scalar $\zeta$
with $\zeta^2-1\in\cO^\times$ (for the rows of \cref{thm:p7g-rows-precise}, $v_*$ is a chosen place); consequently
$H^0(E,T/a)=H^0(E,(T/a)^*)=0$ for every $a\ne0$;
\item $H^0(E_w,T\otimes K)=0$ for every $w\mid\ell$, and $\sum_{w\mid\ell}\dim\Hf(E_w,T\otimes K)\le f\,n$;
\item $\beta(T)\le(4f+3)\,n\,v(\NGL)$, where $\beta(T)$ is the Greenberg--Wiles excess of \cref{thm:p7-balanced}, with $g_0$ the fixed
tame generator at a chosen place $w_0\nmid\ell$; more precisely the global term is at most $n\,v(\NGL)$, each of the at most $4f$
local terms at most $n\,v(\NGL)$, and the two determinants at most $n\,v(\NGL)$ each;
\item the $\cO$-span of $T(G_E)$ is $\End_\cO T$; in particular $T/\varpi$ is absolutely irreducible.
\end{enumerate}
The global term is the same for $\psi R$ and for $R$; for $n\le r$, $\beta(T)+2^{-\ell}\le e'_\ell$.
\end{theorem}
\noindent
\emph{Relation to \cref{thm:p7-balanced}.} Same constant $(4f+3)\,n\,v(\NGL)$ as the formal proof (with
$\psi=1$; the twisted case is reduced to it there).
 Two precisions: in (i) the place of $\gamma_*$ is a
place above $M$ prime to $\ell$ (a chosen place for the rows of \cref{sec:p7-galois}, which is what (Row7) gives); in (ii) we record
$H^0(E_w,V)=0$, so that the dimensions in (ii) are also the ranks $\operatorname{rk}Z_f-n$ used by the formal proof. (iv) is added because
\cref{sec:p7-twist} uses it.

\begin{lemma}[\NumberTag{GAL}\enspace Scalars of a row]\label{lem:p7g-conjscalar}
Let $R$ be a row of string length $t'$, $T_0$ a lattice in $R$ over $\cO$ with $\gspan_\cO T_0(G_E)=\End T_0$, and $g\in G_E$ with
$T_0(g)=\alpha\cdot1$. Then $T_0((g^{\cc})^{-1})=\cyc(g)^{t'-1}\alpha\cdot1$.
\end{lemma}
\begin{proof}
For $x\in G_E$, (Row1) at $x^{\cc}g^{-1}$ and at $x^{\cc}$ gives
$\tr R(x(g^{\cc})^{-1})=\tr R((x^{\cc}g^{-1})^{\cc})=\cyc(x^{\cc}g^{-1})^{1-t'}\tr R(g(x^{\cc})^{-1})=\cyc(x)^{1-t'}\cyc(g)^{t'-1}\alpha\tr R((x^{\cc})^{-1})$
and $\tr R(x)=\cyc(x)^{1-t'}\tr R((x^{\cc})^{-1})$ (note $\cyc(x^{\cc})=\cyc(x)$). So $\tr(T_0(x)\,T_0((g^{\cc})^{-1}))=\tr(T_0(x)\cdot\cyc(g)^{t'-1}\alpha)$
for all $x$; the $T_0(x)$ span $\End T_0$ and the trace pairing on $M_n(\cO)$ is perfect, so the two matrices agree.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7g-balanced-precise}]
\emph{The lattice.} $R$ is continuous on a compact group, so for all large $\cO$ it is conjugate to a representation over $\cO$ that
stabilises a lattice $T_0$ (Baire); take $\cO$ also containing the values of $\psi$ (roots of
unity), large enough for (Row5)--(Row7), and with fraction field containing the images of all embeddings $E_w\to\Qlbar$ for every
$w\mid\ell$ (the hypothesis of the per-embedding count in \cref{thm:p7g-bloch-kato}(b)). Put $T=T_0\otimes\psi$. By (Row5) the $\cO$-span of $T_0(G_E)$ is $\End T_0$.

(iv) By (Row5), $T_0/\varpi$ is absolutely irreducible (a stable subspace would be stable under the $k$-span of the images, which is
$M_n(k)$), hence so is its twist $T/\varpi$ by the character $\psi\bmod\varpi$; by Burnside the $k$-span of $T(G_E)$ is $M_n(k)$, and by
Nakayama the $\cO$-span is $\End_\cO T$.

(i) By (Row7) (with $a=0$, $j=2$) some $\gamma_*$ in an inertia group above $v_*\mid M$, $v_*\nmid\ell$, acts on $R$ by a scalar $y$ with
$v(y^2-1)=0$; $y$ is a diagonal entry of $T_0(\gamma_*)$, so $y\in\cO$. Since $v_*\notin Q\cup\overline Q$, $\psi(\gamma_*)=1$ and
$\psi((\gamma_*^{\cc})^{-1})=\psi(\gamma_*)=1$ ($\psi$ anticyclotomic). By \cref{lem:p7g-conjscalar} and $\cyc(\gamma_*)=1$, $(\gamma_*^{\cc})^{-1}$
acts on $T_0$, hence on $T$, by $\zeta:=y$. On $T/a$, $\gamma_*$ acts by $\zeta$ and $\zeta-1$ is a unit, so $H^0(E,T/a)=0$; on $(T/a)^*$ it acts
by $\cyc(\gamma_*)\zeta^{-1}=\zeta^{-1}$ and $\zeta^{-1}-1=-\zeta^{-1}(\zeta-1)$ is a unit, so $H^0(E,(T/a)^*)=0$.

(ii) $\psi|_{G_w}=1$ for $w\mid\ell$, so $T\otimes K\cong R$ as $G_w$-representations, de Rham with Hodge--Tate weights $J$ (Row2).
No weight in $J$ is $0$: a low weight has $4|u|\ge\Delta>0$, a high weight $|u|\ge w_j-t>0$ (\cref{lem:p7g-weights}). A nonzero $G_w$-invariant
vector would give the Hodge--Tate weight $0$; hence $H^0(E_w,V)=0$. By \cref{thm:p7g-bloch-kato}(b),
$\dim\Hf(E_w,V)=\sum_{\sigma\colon E_w\to K}\#\{u\in J_{\iota^{-1}\sigma}:u<0\}$. Summing over $w\mid\ell$ sums over all embeddings
$E\to\Qlbar$, i.e.\ over all $2f$ complex embeddings $\sigma$, and by (Row3) $\#\{u\in J_\sigma\cup J_{\bar\sigma}:u<0\}\le n$ for each of the $f$
pairs $\{\sigma,\bar\sigma\}$; so the sum is at most $fn$.

(iii) \emph{Global term.} Let $W=T/a$, $W_0=T_0/a$. Since $W=W_0\otimes\psi$, $W^*=W_0^*\otimes\psi^{-1}$, and on $W^{*\cc}$ an element $g$ acts
as $g^{\cc}$ does on $W^*$, we get $W^{*\cc}=W_0^{*\cc}\otimes\psi^{-1}(g^{\cc})=W_0^{*\cc}\otimes\psi$; hence
$\Hom_{G_E}(W,W^{*\cc})=\Hom_{G_E}(W_0,W_0^{*\cc})$, and the global term of $T$ equals that of $T_0$. By (Row6) choose $g$ with
$\cyc(g)=p_i^n$ acting on $T_0$ by a scalar $\alpha$, a unit (its $n$-th power is $\det T_0(g)\in\cO^\times$). By \cref{lem:p7g-conjscalar},
$(g^{\cc})^{-1}$ acts by $\alpha'=\cyc(g)^{t'-1}\alpha$. On $W_0^{*\cc}$, $g$ acts by $\phi\mapsto\cyc(g^{\cc})\,\phi\circ T_0(g^{\cc})^{-1}=\cyc(g)\alpha'\phi$.
So every $\eta\in\Hom_{G_E}(W_0,W_0^{*\cc})$ satisfies $\alpha\eta(u)=\eta(gu)=\cyc(g)\alpha'\eta(u)$, i.e.\ $\eta$ takes values in $W_0^*[\delta]$ with
\[
\delta=\alpha-\cyc(g)\alpha'=\alpha\bigl(1-p_i^{nt'}\bigr).
\]
By (Row5), $W_0$ is generated by one vector $e$ as an $\cO[G_E]$-module, so $\eta\mapsto\eta(e)$ is injective and
$\len\Hom_{G_E}(W_0,W_0^{*\cc})\le\len W_0^*[\delta]=\len W_0/\delta W_0\le n\,v(\delta)=n\,v(p_i^{nt'}-1)\le n\,v(\NGL)$ by
\cref{lem:p7g-units}(b), since $1\le nt'\le rt$. This holds for every $a\ne0$.

\emph{Local terms.} Let $v\mid M$, $v\nmid\ell$, and $\gamma\in I_v$ as in (Row4). Then $\cyc(\gamma)=1$, $\psi(\gamma)=1$ ($v\notin Q\cup\overline Q$), so
$T(\gamma)=T_0(\gamma)$ and \cref{prop:p7g-localterms}(d) gives $\len H^0(E_v,(T/a)^*)\le v(\det(R(\gamma)-1))\le n\,v(\NGL)$ for all $a$. The
places above $M=p_0p_1$ number at most $4f$ ($[E:\Q]=2f$).

\emph{Determinants.} $g_0$ is the tame generator at the chosen place $w_0\nmid\ell$; $\psi(g_0)=\psi((g_0^{\cc})^{-1})=1$, so
$\det(T(g_0)-1)=\det(R(g_0)-1)$ and likewise for $(g_0^{\cc})^{-1}$; by (Row4) at $w_0$ (where $\gamma$ is the tame generator) each has
valuation at most $n\,v(\NGL)$.

Adding: $\beta(T)\le(1+4f+2)\,n\,v(\NGL)$. For $n\le r$, $\beta(T)+2^{-\ell}\le(4f+3)\,r\,v(\NGL)+2^{-\ell}=e'_\ell$.
\end{proof}

\begin{corollary}[\NumberTag{IW}\,\NumberTag{GAL}\enspace Greenberg--Wiles for balanced lattices]\label{cor:p7g-gw-balanced}
Let $T$ be as in \cref{thm:p7g-balanced-precise}, $W=T/a$ ($a\ne0$), and $Q'$ a finite set of places of $E$ with
$(Q'\cup\overline{Q'})\cap S_\ell=\emptyset$, containing $Q(\vartheta)$. Consider the local conditions: $L_w=\Hf(E_w,W)$ for $w\mid\ell$;
$L_v=H^1(E_v,W)$ for $v\mid M$, $v\nmid\ell$; arbitrary $\cO$-submodules $L_v\subset H^1(E_v,W)$ for $v\in Q'\cup\overline{Q'}$; $L_v=H^1_{\rm ur}$
elsewhere. Then $L_w^\perp=\Hf(E_w,T^\vee(1)/a)$ for $w\mid\ell$, $L_v^\perp=0$ for $v\mid M$, $L_v^\perp=H^1_{\rm ur}$ at the remaining places
outside $Q'\cup\overline{Q'}$, and
\begin{equation*}
    \begin{aligned}
\len\gSelL(E,W) &= \len H^1_{\mathcal L^\perp}(E,W^*)+\sum_{\substack{v\mid M\\ v\nmid\ell}}\len H^0(E_v,W^*)\\
&\qquad+\sum_{v\in Q'\cup\overline{Q'}}\bigl(\len L_v-\len H^0(E_v,W)\bigr)+\Bigl(\sum_{w\mid\ell}\dim\Hf(E_w,V)-fn\Bigr)\len(\cO/a),
    \end{aligned}
\end{equation*}
where the last bracket is $\le0$. In particular, with $L_v=H^1(E_v,W)$ on $Q'\cup\overline{Q'}$,
$\len\gSelL(E,W)\le\len H^1_{\mathcal L^\perp}(E,W^*)+\sum_{v\mid M,v\nmid\ell}\len H^0(E_v,W^*)+\sum_{v\in Q'\cup\overline{Q'}}\len H^0(E_v,W^*)$,
and $\sum_{v\mid M,v\nmid\ell}\len H^0(E_v,W^*)\le4f\,n\,v(\NGL)$.
\end{corollary}
\begin{proof}
Apply \cref{thm:p7g-greenberg-wiles}. $H^0(E,W)=H^0(E,W^*)=0$ by (i). At $w\mid\ell$: $\len L_w-\len H^0(E_w,W)=\dim\Hf(E_w,V)\len(\cO/a)$ by
\cref{thm:p7g-bloch-kato}(e) and $H^0(E_w,V)=0$ (ii); $L_w^\perp$ by \cref{thm:p7g-bloch-kato}(d). At $v\mid M$, $v\nmid\ell$:
$\len H^1-\len H^0=\len H^0(E_v,W^*)$ by \cref{prop:p7g-localterms}(a), and $H^1(E_v,W)^\perp=0$. At the other places $v\notin Q'\cup\overline{Q'}$,
$W$ is unramified (it is unramified outside $\ell MQ\overline Q$) and the term is $0$ by \cref{prop:p7g-localterms}(b),(c). The $f$
complex places contribute $-f\len W=-fn\len(\cO/a)$. The bracket is $\le0$ by (ii). With $L_v=H^1$, $\len L_v-\len H^0(E_v,W)=\len H^0(E_v,W^*)$.
The last bound is part of (iii).
\end{proof}

\begin{remark}[The dual side, the formal proof's ``relations at split primes'', and the global term]\label{rem:p7g-dualside}
The dual Selmer group $H^1_{\mathcal L^\perp}(E,W^*)$ of \cref{cor:p7g-gw-balanced} is the Selmer group of $T^\vee(1)/a$ with the
propagated Bloch--Kato condition above $\ell$, \emph{strict} (zero) conditions above $M$ and at the relaxed places of $Q'$, and
unramified conditions elsewhere. The formal proof does not form it as a cohomology group: the formal proof replaces it by cocycles on a finite-index subgroup
``satisfying reciprocity at split primes'' and proves only the inequality
$\len\Sel\le\len(\text{dual})+\text{local terms}$, which is the inequality form of \cref{cor:p7g-gw-balanced}. It then bounds the dual by the
global term: given a tied Selmer class $z$ of $W$ of full order, each dual class $y$ yields a
$G_E$-map $\eta\colon W\to W^{*\cc}$ with $\eta(z(h))=y(h^{\cc})$ on the subgroup $H$ generated by the commutators with $\gamma_*$ and $\gamma_*^{\cc}$,
by global reciprocity applied at pairs of conjugate split primes, and $y\mapsto\eta$ is injective. The role of conjugate self-duality is
that $W^{*\cc}$ is again a module of the same type as $W$ (on traces, $W^{*\cc}\simeq W\otimes\cyc^{t'}$ by (Row1)), so that
$\Hom_{G_E}(W,W^{*\cc})$ is the module of congruences between $T$ and its conjugate dual; by \cref{thm:p7g-balanced-precise}(iii) it has
length at most $n\,v(\NGL)$, because the Frobenius scalar of (Row6) acts on the two sides by $\alpha$ and $\alpha p_i^{nt'}$.
\Cref{sec:p7-twist} may quote: \cref{thm:p7g-greenberg-wiles} (any finite $W$, any $\ell$), \cref{prop:p7g-localterms},
\cref{thm:p7g-bloch-kato}(d),(e), \cref{lem:p7-dictionary} (classes versus normalised cocycles, and the equality of local conditions
above $\ell$), \cref{cor:p7g-gw-balanced} and the three separate bounds of \cref{thm:p7g-balanced-precise}(iii).
\end{remark}
\providecommand{\lZf}{Z_{f}}
\providecommand{\lcup}{\mathcal C}
\providecommand{\ldef}{\delta}
\providecommand{\lWin}{\mathrm{Win}}
\providecommand{\lK}{\mathcal K}
\providecommand{\lBmax}{B_{\max}}

\section{The local loss above $\ell$}\label{sec:p7-localloss}

\subsection*{What is proved}
At a place $w\mid\ell$ of $E$, Ribet's construction (\cref{sec:p7-ribet}) produces torsion cocycles of the summands of a lift
lattice that need not be reductions of crystalline cocycles of \emph{that} lattice: they are reductions of crystalline cocycles of
\emph{other} lattices, congruent to it modulo $\ell^M$. This section bounds, uniformly in $M$ and in the coefficient ring, the length
by which they miss the Bloch--Kato condition of the given lattice. The bound is $n\cdot\locl$ per lift, with
$\locl=4f\lambda_\ell$ and the factorial quantity $\lambda_\ell$ of \cref{thm:p7-localloss}. The precise statements are
\cref{thm:p7l-oneplace} (one place; part (a) of \cref{thm:p7-localloss}), \cref{thm:p7l-ribet-classes} (the form consumed by
\cref{sec:p7-ribet}; part (b)) and \cref{prop:p7l-vanishing} (part (c)).

\subsection*{Why it is needed}
In the clearing bound $\beta_\ell=\locl+(1+2t)e'_\ell+e_\ell+v_\ell(\NGL)$ of the budget (\cref{subsec:p7-ledger}) the local loss is the
only term of main-term size: summed over $\ell$ it is $\le4\cdot10^6e^{180}f\frac mk\,b\log b$, and the budget $\Bnull$ exceeds it only
by a factor $\asymp\log^2b$. A bound of the naive shape ``rank $\times$ weight$/\ell$'' would be larger by a factor $\asymp k/m\ge x^4$ and
would break the budget. Two features of the bound are therefore essential: it is proportional to the number of \emph{low} Hodge--Tate
weights (at most $nm/k$ per embedding, (Row3)) rather than to the rank, and its dependence on $\ell$ is through the valuation of the
single integer $M^b(2b)!\,\Pi^{h^3}$, whose logarithm is $O(b\log b)$. In the reading by three mechanisms this section serves
\emph{cost control}.

\subsection*{What it depends on}
Local Tate duality (Serre, Milne); the Bloch--Kato dimension formula and orthogonality for $H^1_f$; the data conditions (P1), (P3),
(L1) and the scale conditions (S1)--(S6), (R1), (R2) of Part~II; the shape of the weights of rows (Row3) and of lifts (Part~III, Definition~\xlab{p3:def:weights}); and
\emph{four theorems of integral $p$-adic Hodge theory} (\cref{sec:p7l-kisin}), proved in the formal proof by a Breuil--Kisin module argument over
$A_{\inf}$ for which no published counterpart is known to us; here they rest on the frame theorem for the Breuil--Kisin lattice
(\cref{p7:gf:frame} in \cref{sec:p7l-kisin}, proved there from base items cited from opened sources). Nothing from Theorems~A and~B.

\subsection*{Main idea}
(1) \emph{Duality.} A torsion cocycle that ``comes from a congruent crystalline lattice'' $Y$ is orthogonal, under the local cup
product, to every crystalline class of the Tate dual $L^\vee(1)$ that cups to zero with all crystalline classes of all such $Y$. By
local Tate duality and the exact orthogonality of the propagated Bloch--Kato conditions, the defect on the $L$-side is at most the
\emph{dual defect} $\ldef(\lK,L^\vee(1))$: the length of the crystalline classes of $L^\vee(1)$ modulo those orthogonal to the class
$\lK$ (\cref{prop:p7l-duality}). (2) \emph{Exponents.} If $\ell^e$ carries all crystalline cocycles of $L^\vee(1)$ into the orthogonal,
the dual defect is at most $e\cdot\operatorname{rk}\lZf\le2e[E_w:\Ql]\operatorname{rk}L$ (\cref{lem:p7l-exponent}). (3) \emph{Integral
$p$-adic Hodge theory} supplies the exponents (\cref{sec:p7l-kisin}): the Hodge--Tate weights of all lattices involved lie in two short
windows, one near $0$ and one near $\pm\kappa(\tau)$ ($\kappa(\tau)=b$ at the $b$-places, $a/x_1$ elsewhere); a walk along Frobenius
orbits in the Breuil--Kisin lattice of the extension pays $v_\ell(n)+O(1)$ for each step $n$, and the steps up to $\approx2b$ cost
$v_\ell((2b)!)$; the steps near $b$ cost $h^3v_\ell(\Pi)$. For small $\ell$ the sparseness (P3) of the $b$-places and the constant sign of
$b$-place embeddings at primes dividing the conductor keep the walk short; at the level primes the class is tame and a separate,
$\ell$-independent exponent applies. (4) \emph{Bookkeeping} (\cref{subsec:p7l-assembly}) compares the four exponents with $\lambda_\ell$.

\subsection*{Where it is used}
\Cref{thm:p7l-ribet-classes} is the term $n\cdot\locl$ in \cref{thm:p7-ribet} (C5.8), hence in C5.9--C5.11.

\subsection{Local objects}\label{subsec:p7l-objects}
Throughout this section $w$ is a place of $E$ above $\ell$, $K=E_w$, $G_K\subset G_{\Ql}=\Gal(\Qlbar/\Ql)$ its absolute Galois group
(through the fixed embedding $\overline{\Q}\to\Qlbar$ attached to $w$), $d_w=[K:\Ql]=[G_{\Ql}:G_K]$, and $\cO$ a coefficient ring with
fraction field $F$. A \emph{lattice} is a finite free $\cO$-module $T$ with a continuous $\cO$-linear action of $G_K$; $V=T\otimes F$.
Lengths are normalised by $\len(\cO/\ell)=1$. For a lattice $L$, $L^\vee(1)=\Hom_\cO(L,\cO(1))$.

\begin{definition}[Jumps]\label{def:p7l-jumps}
For a potentially crystalline $T$ and a $\Z_\ell$-algebra map $\gamma\colon\cO\to\C_\ell$, the \emph{multiplicity of the jump} $u\in\Z$ at
$\gamma$ is the $\Qlbar$-dimension of the space of continuous $\gamma$-semilinear maps $\phi\colon T\to\C_\ell$ with
$\phi(gx)=\cyc(g)^{-u}g\phi(x)$ for $g$ in an open subgroup of $G_K$. With this convention $\cO(-e)$ has the single jump $e$, $\cO(1)$ the
single jump $-1$, and the jumps of $L^\vee(1)$ at $\gamma$ are the $-u-1$, $u$ a jump of $L$.
For $g\in G_{\Ql}$ with $g|_\cO=\gamma$ (such $g$ exist) put $\sigma_\gamma=\iota^{-1}\circ g^{-1}|_E$ ($E\subset K$; for $\cO$ large, i.e.\ $F$ containing every
conjugate of $K$, $\sigma_\gamma$ depends only on $\gamma$). This is the embedding at which Hodge--Tate weights are read in \S\ref{subsec:p7g-conv}
(for $\tau_0\colon K\to\Qlbar$, the character $\tau_0\circ\chi_\varpi$ of the sources of (LA) has its jump $-1$ at the $\gamma$ with $\sigma_\gamma=\iota^{-1}\circ\tau_0|_E$),
and that of Part~VIII, Theorem~\xlab{p8:thm:main}(ii)(b) of Part~VIII; the jumps of the rows of \cref{def:p7-row} at $\gamma$ are $J_{\sigma_\gamma}$.
For integers $\eta,B,W\ge0$ and a sign $\epsilon$ write
\[
\lWin(\eta;\epsilon,B,W)=[-\eta,\eta]\cup\epsilon\,[B,B+W]\subset\Z .
\]
\end{definition}

\begin{definition}[Crystalline cocycles]\label{def:p7l-Zf}
For a lattice $T$ let $\lZf(T)$ be the $\cO$-module of continuous $1$-cocycles $c\colon G_K\to T$ such that $1\otimes c(g)=gy-y$ for
some $y\in\lBmax\otimes_{\Z_\ell}T$ and all $g$. Thus $\lZf(T)$ is the inverse image in $Z^1(G_K,T)$ of
$\ker\bigl(H^1(K,V)\to H^1(K,\lBmax\otimes V)\bigr)$, which is the Bloch--Kato group $H^1_f(K,V)$
(\cite[(3.7.2), p.~353]{BlochKato1990} for $B_{\rm cris}$, and \cref{thm:p7g-bloch-kato}(a) for $\lBmax$). It contains the coboundaries,
is functorial for equivariant maps, and is saturated: $\ell c\in\lZf(T)$ implies $c\in\lZf(T)$. The image of $\lZf(T)$ in
$H^1(K,T/\ell^m)$ is the \emph{propagated} condition $H^1_f(K,T/\ell^m)$ of \cref{def:p7-selmer}.
\end{definition}

\begin{lemma}[\GeometryTag{HOD}\enspace Rank]\label{lem:p7l-rank}
If $T$ is potentially crystalline, $\lZf(T)$ is finite free of rank
$\operatorname{rk}T+\sum_{\tau\colon K\to\Qlbar}\#\{\text{negative Hodge--Tate weights of }T\text{ at }\tau\}\le 2d_w\operatorname{rk}T$,
the weights counted with multiplicity in the convention of \cref{def:p7l-jumps} (for $\gamma=g|_\cO$ with $g^{-1}|_K=\tau$, the jumps at $\gamma$).
\end{lemma}
\begin{proof}
$\lZf(T)$ is saturated in $Z^1(G_K,T)$, which embeds in a finite product of copies of $T$ (evaluation at finitely many points), so it is
finite free of rank $\dim_F\lZf(V)=\dim B^1(V)+\dim H^1_f(K,V)$. Since $T$ is potentially crystalline, $V$ is de Rham: over a finite extension $K'$ over which $T$ is crystalline this is
\cite[5.1.7, p.~157]{Fontaine1994}, and de Rham-ness descends from $K'$ to $K$, as follows. Let $L\supseteq K'$ be finite Galois over $K$
and write $D_{{\rm dR},M}(V)=(B_{\rm dR}\otimes_{\Q_\ell}V)^{G_M}$ for $M=K,K',L$. The $L$-linear map $L\otimes_{K'}D_{{\rm dR},K'}(V)\to
B_{\rm dR}\otimes V$ is injective (it factors through $B_{\rm dR}\otimes_{K'}D_{{\rm dR},K'}(V)\to B_{\rm dR}\otimes V$, injective because
$B_{\rm dR}$ is a field, \cite[Prop.~1.6.1 with its proof 1.6.2, p.~125]{Fontaine1994}) and lands in $D_{{\rm dR},L}(V)$; so
$\dim_L D_{{\rm dR},L}(V)\ge\dim_{\Q_\ell}V$, and $\le$ by \cite[Prop.~1.4.2~i), p.~123]{Fontaine1994}. The group $\Gal(L/K)$ acts
$L$-semilinearly on $D_L=D_{{\rm dR},L}(V)$, with invariants $D_{{\rm dR},K}(V)$. Choose an $L$-basis $e$ of $D_L$ and write
$g(e)=e\cdot a_g$; $(a_g)$ is a $1$-cocycle of $\Gal(L/K)$ in $\GL_d(L)$, $d=\dim_{\Q_\ell}V$, hence trivial
\cite[Ch.~X, \S1, Prop.~3, p.~151]{Serre1979}: $a_g=b\,g(b)^{-1}$, and $e\cdot b$ is a $\Gal(L/K)$-invariant $L$-basis. Its vectors lie in
$D_{{\rm dR},K}(V)$ and are $K$-linearly independent, so $\dim_K D_{{\rm dR},K}(V)\ge d$, and $\le d$ by 1.4.2~i). (Fontaine states the
result in \cite[5.6.7~(ii), p.~168]{Fontaine1994} as an immediate consequence of his n$^\circ$s 5.1, 5.3, 5.4, and the descent in
\cite[3.9~(ii), p.~143]{Fontaine1994} with a one-line reason (``$B_{\rm dR}$ is a $\overline K$-algebra'').) The
dimension formula below is applied over $K$. By \cite[Cor.~3.8.4, p.~355]{BlochKato1990}
(dimensions over $\Q_\ell$),
$\dim H^1_f(K,V)=\dim H^0(K,V)+\dim D_{\rm dR}(V)/\mathrm{Fil}^0$, and $\dim B^1(V)=\dim V-\dim H^0(K,V)$. Viewing $V$ over $\Q_\ell$, $\dim_{\Q_\ell}D_{\rm dR}(V)/\mathrm{Fil}^0$ is $[F:\Ql]$ times the number of negative weights summed over the
$d_w$ embeddings $\tau\colon K\to\Qlbar$ (each $\tau$ carries $\operatorname{rk}T$ weights); divide by $[F:\Ql]$. This per-embedding count
is the Hodge--Tate decomposition over $K\otimes_{\Q_\ell}F$ and uses that $F$ contains the images of all embeddings $K\to\Qlbar$, as in
\cref{thm:p7g-bloch-kato}(b); throughout this section $\cO$ is taken large in this sense. The sum is at most
$d_w\operatorname{rk}T$.
\end{proof}

\begin{definition}[Classes of lattices]\label{def:p7l-class}
Let $U=(U_\gamma)_\gamma$ be finite sets of integers, one for each $\gamma\colon\cO\to\C_\ell$. The \emph{crystalline class}
$\lK(U)$ consists of the crystalline lattices whose jumps at each $\gamma$ lie in $U_\gamma$. If $K=\Ql$ (the case $\ell\in\{p_0,p_1\}$
below) and $q_s$ is, for each $s$ in the inertia group $I_K$, a set of polynomials, the \emph{tame class} $\lK(U;q)$ consists of the
potentially crystalline lattices with jumps in $U$ on which, for each $s\in I_K$ and $Q\in q_s$, the operator $Q(s)$ vanishes on
$D_{\rm pcris}(T)$. Here, for a lattice $T$ that is crystalline as a representation of some open subgroup of $G_K$,
$D_{\rm pcris}(T)=\bigcup_H(B_{\max}\otimes_{\Z_\ell}T)^H$, $H$ running over the open subgroups of $G_K$, which act diagonally; $G_K$ acts on
$D_{\rm pcris}(T)$ diagonally, and $Q(s)=\sum_kQ_ks^k$ for $Q=\sum_kQ_kX^k$, the $Q_k$ acting through $T$. (An element $s$ of inertia maps
$(B_{\max}\otimes T)^{G_L}$ onto $(B_{\max}\otimes T)^{sG_Ls^{-1}}$ and is linear over $L_0=W(k_L)[1/\ell]$, which it fixes ($L$ a finite extension of $K$, $k_L$ its residue field); that
$L_0=B_{\max}^{G_L}$ is \cref{p7:gf:bmax}(c), with $\ell$ in place of $p$.) The class is of \emph{tame type} $(r,N)$ if every $q_s$ contains
$X^{e}-1$, $e=\operatorname{lcm}_{1\le i\le r}(\ell^i-1)$, and a monic polynomial over $\Z_\ell$ of degree $\le N$.
\end{definition}

\begin{definition}[Crystalline pairings, orthogonality, dual defect]\label{def:p7l-defect}
Let $Y,L$ be lattices and $m\ge0$. A \emph{crystalline pairing modulo $\ell^m$} is an $\cO$-bilinear form $\psi\colon Y\times L\to\cO(1)$
whose coboundary $g\mapsto g\psi-\psi$ equals $\ell^m c$ for some $c\in\lZf((Y\otimes L)^\vee(1))$, together with a $\Z_\ell$-linear map
$\phi\colon\cO\to\Z_\ell$; it induces a $G_K$-equivariant pairing $\langle\,,\rangle\colon Y/\ell^m\times L/\ell^m\to(\Z/\ell^m)(1)$. For a
class $\lK$ the \emph{orthogonal} $\lcup(\lK,L)$ is the $\cO$-module of continuous cochains $z\colon G_K\to L$ such that for every
$Y\in\lK$, every $m$, every crystalline pairing modulo $\ell^m$ and every $a\in\lZf(Y)$ the cup product
$(g,h)\mapsto\langle a(g),g\,z(h)\rangle$ is a coboundary (equivalently, vanishes in $H^2(K,\Z/\ell^m(1))=\Z/\ell^m$). The \emph{dual
defect} is
\[
\ldef(\lK,L)=\len\bigl(\lZf(L)/(\lZf(L)\cap\lcup(\lK,L))\bigr),
\]
and $\lK$ has \emph{cup exponent} $e$ on $L$ if $\ell^e\lZf(L)\subset\lcup(\lK,L)$. Coboundaries lie in $\lcup(\lK,L)$ (the pairing is
equivariant modulo $\ell^m$), so $\ldef(\lK,L)$ is also the length of the image of $H^1_f(K,L)$ modulo the classes orthogonal to $\lK$.
\end{definition}

\begin{remark}
The definition in \cref{thm:p7-localloss}(a) of the opening (``$c\cup\Hf(E_w,L')=0$ for all $L'\in\lK$'') is shorthand for this one: a
cup product between classes of \emph{different} lattices needs a pairing, and the pairings that matter are equivariant only modulo
$\ell^m$. \Cref{thm:p7l-oneplace} is the precise form; it is the statement of the formal proof.
\end{remark}

\subsection{Statements}\label{subsec:p7l-statements}
Fix $\Dat$, $\ell$ and $w\mid\ell$. Recall $h=r^8$, $\Delta=2h$, $t=5r$, $k=r+1-m$, the weights $\kappa(\tau)$ of Part~II, Definition~\xlab{def:data}
($\kappa(\tau)=b$ on the $b$-places $\Phi_b$, $\kappa(\tau)=a/x_1$ otherwise) and the lift weights $w_i(\tau)=\kappa(\tau)+i\Delta+h$,
$1\le i\le m$ (Part~III, Definition~\xlab{p3:def:weights}). Put
\[
\Pi=\prod_{\max(b-30h^3,0)<a\le b+30h^3}a,\quad v_\ell^{\rm cris}=v_\ell\bigl((2b)!\,\Pi^{h^3}\bigr),\quad
\lambda_\ell=10^6\,\frac mk\bigl(b\,v_\ell(M)+v_\ell^{\rm cris}\bigr),\quad\locl=4f\lambda_\ell .
\]

\begin{definition}[Summand data at $w$]\label{def:p7l-summands}
\emph{Summand data} at $w$ consist of: a row weight datum $J=(J_\sigma)$ of rank $n$ and string length $t'\le t$ (conditions (Row3) of
\cref{def:p7-row}, with its index $i\le m$); for a coefficient ring $\cO$, lattices $L_0$ (rank $n$, jumps $J_{\sigma_\gamma}$ at
$\gamma$) and $L_c=\cO(-c)$, $0\le c<t'$, restricted to $G_K$; and a class $\lK$ containing all $L_\bullet$ such that every element of
$U_\gamma$ is a jump at $\gamma$ of some $L_\bullet$, and $\lK=\lK(U)$ is crystalline if $\ell\notin\{p_0,p_1\}$, while for
$\ell\in\{p_0,p_1\}$ either $\lK=\lK(U)$ or $\lK=\lK(U;q)$ is tame of type $(r,(r+t)r)$.
\end{definition}

\begin{theorem}[\NumberTag{IW}\enspace C5.3(a), one place; precise form]\label{thm:p7l-oneplace}
For every summand datum at $w$ and every sufficiently large $\cO$,
\[
\ldef\bigl(\lK,L_0^\vee(1)\bigr)\le d_w\,n\,\lambda_\ell,\qquad
\ldef\bigl(\lK,L_c^\vee(1)\bigr)\le d_w\,\lambda_\ell/t\quad(0\le c<t').
\]
\end{theorem}

\begin{definition}[Cocycles of relation type]\label{def:p7l-ribet-cocycles}
Let $G$ be a group, $(u_x)_{x\in X}$ finitely many representations $G\to\GL_{n'}(\cO)$, $\rho\colon G\to\GL_d(\cO)$ and $M\ge1$. A cocycle
$c\colon G\to(\cO/\ell^M)^d$ for $\rho$ is \emph{of relation type $(u_x)$} if it obeys every linear relation among the families
$(u_x(g)-1)_x$: whenever $\theta\colon G\to\cO$ has finite support and $\sum_g\theta(g)(u_x(g)-1)=0$ for all $x$, then
$\sum_g\theta(g)c(g)=0$. These are the cocycles produced by Ribet's construction (\cref{sec:p7-ribet}); write $\mathcal R_M(\rho;u)$.
\end{definition}

\begin{theorem}[\GeometryTag{HOD}\,\NumberTag{GAL}\,\NumberTag{IW}\enspace C5.3(b), Ribet classes; the form used in \cref{sec:p7-ribet}]\label{thm:p7l-ribet-classes}
Let $R$ be a row of rank $n$ (\cref{def:p7-row}), $\psi$ the avatar of an auxiliary twist at $\ell$, $T$ a $G_E$-stable lattice in $\psi R$, and
$(u_x)_{x\in X}$ finitely many lattices in conjugate self-dual representations of $G_E$ of rank $n+t'$ ($t'\le t$) which, at every $w\mid\ell$,
are crystalline with jumps in $J'$ if $w\nmid M$ and potentially crystalline of the tame type of the lift setting if $w\mid M$, one of which,
$u_\pi$, is block diagonal with blocks $T$ and $\cO(-e)$, $0\le e<t'$. For a summand $\rho\in\{T,\cO(-e)\}$ and $M_\rho\ge1$ let
$\mathcal R^{f}_{M_\rho}(\rho;u)\subset\mathcal R_{M_\rho}(\rho;u)$ be the cocycles whose restriction to $G_{E_w}$ has class in the
propagated condition $H^1_f(E_w,\rho/\ell^{M_\rho})$ for every $w\mid\ell$. Then, for all sufficiently large $\cO$ and all moduli,
\[
\sum_{\rho\in\{T,\cO(-e)\,:\,e<t'\}}\len\bigl(\mathcal R_{M_\rho}(\rho;u)/\mathcal R^{f}_{M_\rho}(\rho;u)\bigr)
\ \le\ \sum_\rho\sum_{w\mid\ell}\ldef\bigl(\lK_w,\rho^\vee(1)|_{G_{E_w}}\bigr)\ \le\ n\cdot\locl ,
\]
where $\lK_w$ is the class at $w$ generated by the $u_x$ (\cref{subsec:p7l-ribet-proof}). In particular each summand separately misses the
propagated Bloch--Kato condition above $\ell$ by length at most $n\cdot\locl$, uniformly in the modulus.
\end{theorem}

\begin{proposition}[\GeometryTag{HOD}\,\NumberTag{ALG}\enspace C5.3(c), vanishing range]\label{prop:p7l-vanishing}
If $\ell\nmid M$ and $\ell>2b+30h^3$ then $\lambda_\ell=0$. Moreover $\sum_{\ell\in T}\locl\log\ell\le4\cdot10^6e^{180}f\frac mk\,b\log b$ for
every finite set $T$ of primes.
\end{proposition}
\begin{proof}
No integer in $[1,2b]\cup(b-30h^3,b+30h^3]$ is divisible by $\ell$, and $v_\ell(M)=0$. For the sum,
$\sum_\ell\lambda_\ell\log\ell\le10^6\frac mk\bigl(b\log M+\log(2b)!+h^3\log\Pi\bigr)$. By (L1) $\log M\le22\log b$; $\log(2b)!\le2b\log(2b)$;
$h^3\log\Pi\le60h^6\log(2b)$ and $60h^6\le b$ ($h^6=r^{48}\le3^{48}x^{240}$ by (R2), and $x^{241}\le b$ by Part~II, Lemma~\xlab{lem:data-basic}(i)). So
$\sum_\ell\lambda_\ell\log\ell\le10^6\frac mk\,b(22\log b+3\log(2b))\le 10^6e^{180}\frac mk\,b\log b$, crudely. Multiply by $4f$.
\end{proof}

\noindent\emph{Relation to the opening.} \Cref{thm:p7l-oneplace} is \cref{thm:p7-localloss}(a) with the dual defect defined through
crystalline pairings modulo $\ell^m$ (\cref{def:p7l-defect}); \cref{thm:p7l-ribet-classes} is the precise form of (b), with the module
measured as cocycles of relation type modulo those satisfying the \emph{propagated} condition (by \cref{lem:p7-dictionary} this equals the condition used in the formal proof); (c) is unchanged.

\subsection{Duality: from Ribet cocycles to the dual defect}\label{subsec:p7l-duality}

\begin{lemma}[\NumberTag{GAL}\,\NumberTag{IW}\enspace Graphs]\label{lem:p7l-graph}
In the situation of \cref{def:p7l-ribet-cocycles}, with $G$ a topological group, $\eta\colon G_K\to G$ continuous and all $u_x\circ\eta$ in a
class $\lK$ closed under equivariant subobjects of finite products, every $c\in\mathcal R_M(\rho;u)$ has the following property: there are
$Y\in\lK$, a $G_K$-equivariant $\cO$-linear $t\colon Y\to(\cO/\ell^M)^d$ (for $\rho\circ\eta$) and $a\in\lZf(Y)$ with $c\circ\eta=t\circ a$.
\end{lemma}
\begin{proof}
Let $\mathcal M=\prod_x M_{n'}(\cO)$ with $G$ acting by left multiplication through $(u_x)$, $\Lambda\colon\cO^{(G)}\to\mathcal M$,
$\theta\mapsto\sum\theta(g)(u_x(g)-1)_x$, and $C\colon\cO^{(G)}\to(\cO/\ell^M)^d$, $\theta\mapsto\sum\theta(g)c(g)$. By hypothesis
$\ker\Lambda\subset\ker C$. By the Artin--Rees lemma for the ideal $(\ell^M)$ and the submodule $\operatorname{im}\Lambda$ of the noetherian
module $\mathcal M$ there is $k_0$ with $\ell^{M(k_0+1)}\mathcal M\cap\operatorname{im}\Lambda\subset\ell^M\operatorname{im}\Lambda$. Let
$\mathcal Y\subset\mathcal M\times(\cO/\ell^M)^d$ be the image of $(\theta,v)\mapsto(\Lambda\theta+\ell^{M(k_0+1)}v,\ C\theta)$. It is
$G$-stable: $g\cdot(\Lambda\theta,C\theta)=(\Lambda\theta',C\theta')$ with $\theta'=\sum\theta(h)([gh]-[g])$, by the cocycle rule for $c$ and
$u_x(gh)-u_x(g)=u_x(g)(u_x(h)-1)$. The first projection is injective on $\mathcal Y$: if $\Lambda\theta=-\ell^{M(k_0+1)}v$, then
$\Lambda\theta=\ell^M\Lambda\theta_1$ for some $\theta_1$, so $\theta-\ell^M\theta_1\in\ker\Lambda\subset\ker C$ and
$C\theta=\ell^MC\theta_1=0$. Hence $Y=\mathcal Y$ with the action through $\eta$ is a lattice (torsion free, finitely generated) embedded
in $\prod_x(\text{columns of }u_x\circ\eta)$, so $Y\in\lK$. Put $t=\mathrm{pr}_2$ and $a(g)=((u_x(\eta g)-1)_x,c(\eta g))\in Y$. Then
$\ell^{M(k_0+1)}a$ is the coboundary of $y_0=(\ell^{M(k_0+1)}\cdot1,0)\in Y$ (compare first components and use injectivity), so
$a\in\lZf(Y)$ by saturation, and $t\circ a=c\circ\eta$.
\end{proof}

\begin{proposition}[\NumberTag{IW}\enspace Duality bound]\label{prop:p7l-duality}
Let $L$ be a lattice in a class $\lK$, $m\ge1$, and $N$ an $\cO$-module of cocycles $G_K\to L/\ell^m$ each of the form $t\circ a$ with
$Y\in\lK$, $t\colon Y\to L/\ell^m$ equivariant and $a\in\lZf(Y)$. Let $A\subset Z^1(G_K,L/\ell^m)$ be the image of $\lZf(L)$. Then
\[
\len\bigl(N/(N\cap A)\bigr)\le\ldef\bigl(\lK,L^\vee(1)\bigr).
\]
\end{proposition}
\begin{proof}
Choose $\phi\colon\cO\to\Z_\ell$ generating $\Hom_{\Z_\ell}(\cO,\Z_\ell)$ as an $\cO$-module; then $(x,\xi)\mapsto\phi(\xi(x))$ identifies
$\mathsf M^*=L^\vee(1)/\ell^m$ with the Cartier dual $\Hom(L/\ell^m,\Z/\ell^m(1))$ of $\mathsf M=L/\ell^m$. Let $(\,,)$ be the local Tate
pairing $H^1(K,\mathsf M)\times H^1(K,\mathsf M^*)\to\Z/\ell^m$, which is perfect \cite[Cor.~I.2.3, p.~28]{Milne2006} (also in Serre's \emph{Galois Cohomology} \cite{Serre1997}, not read for this purpose).
\emph{Step 1 (members of $N$ and $A$ are orthogonal to the dual orthogonal).} Let $s=t\circ a\in N$. As $Y$ is free, $t$ lifts to an
$\cO$-linear $q\colon Y\to L$, equivariant modulo $\ell^mL$. Then $gq-q=\ell^m\delta_g$ with $\delta_g\in\Hom(Y,L)$, and
$\psi(y,\xi)=\xi(q(y))$ is a crystalline pairing modulo $\ell^m$ between $Y$ and $L^\vee(1)$: its coboundary is $\ell^m$ times the cocycle
$g\mapsto[y\otimes\xi\mapsto\xi(\delta_g y)]$, which is crystalline by saturation since $\ell^m$ times it is a coboundary. The cup product of
$s$ with $z\in\lcup(\lK,L^\vee(1))$ under $(\,,)$ is the cup product of $a$ and $z$ under $\psi$, which vanishes. The same applies to
$A$ (take $Y=L$, $t$ the reduction).
\emph{Step 2 (counting).} $A$ contains all coboundaries of $\mathsf M$, so $N/(N\cap A)\cong(\bar N+\bar A)/\bar A$ with bars denoting images
in $H^1(K,\mathsf M)$. Let $\bar A^\perp\subset H^1(K,\mathsf M^*)$ be the annihilator. The propagated Bloch--Kato conditions are exact
annihilators of each other: $\bar A^\perp=H^1_f(K,\mathsf M^*)$, the image of $\lZf(L^\vee(1))$. This is \cite[Prop.~I.4.3(ii), p.~9]{Rubin2000}
(see also Def.~I.3.4, Rem.~I.3.6), stated there for $T$ free over the integer ring $\cO$ of a finite extension of $\Q_p$ and any non-zero
$M\in\cO$, with no condition on $H^0$; its only input is that $H^1_f(K,V)$ and $H^1_f(K,V^*(1))$ are exact orthogonal complements, which is
\cite[Prop.~3.8, p.~354]{BlochKato1990} (any prime $\ell$, $K/\Q_\ell$ finite, $V$ de Rham; here $V=L\otimes\Q$ with $L$ crystalline or tame,
hence de Rham; the identification through $\phi$ above is the passage from Bloch--Kato's $\Q_\ell$-dual to $L^\vee(1)$, as in the proof of
\cref{thm:p7g-bloch-kato}(c)). Let $\bar C$ be the image of
$\lZf(L^\vee(1))\cap\lcup(\lK,L^\vee(1))$; by Step~1, $\bar C\subset(\bar N+\bar A)^\perp\subset\bar A^\perp$. By perfectness,
$\#(\bar N+\bar A)/\bar A=\#\bar A^\perp/(\bar N+\bar A)^\perp\le\#H^1_f(K,\mathsf M^*)/\bar C$, and the last group is a quotient of
$\lZf(L^\vee(1))/(\lZf\cap\lcup)$. Lengths over $\cO$ are proportional to $\log\#$, which gives the claim.
\end{proof}

\subsection{Proof of \cref{thm:p7l-ribet-classes} from \cref{thm:p7l-oneplace}}\label{subsec:p7l-ribet-proof}
Fix $w\mid\ell$. Let $U_{w,\gamma}$ be the set of jumps at $\gamma$ of the $u_x$ (they all have the jumps $J'$ of the type), and let $\lK_w$ be
$\lK(U_w)$ if $w\nmid M$, and the tame class $\lK(U_w;q)$ if $w\mid M$, where $q_s$ is the set of polynomials killing $s$ on the periods of
every representation of the type
(let $w_0$ be the chosen place with $w\in\{w_0,\bar w_0\}$; by \cref{prop:p7g-iwahori}(a) at $w_0$ and $\bar w_0$, every polynomial vanishing at the numbers $\iota T_{w_0}(\xi)^a$,
$\xi$ a root of the rescaled label $c'_{w_0}$ or $1$, kills $s$ on the periods, where $a$ is a tame exponent at level $d!$ ($d=\deg c'_{w_0}$) of $s$ if $w=w_0$ and of
$\bar s=\cc s^{-1}\cc\in I_{w_0}$ if $w=\bar w_0$. As $k_{w_0}=\mathbb F_\ell$, the roots of $c'_{w_0}$ lie in fields $\mathbb F_{\ell^{d'}}$ with $d'\le d\le r$, so these numbers are
at most $r+1\le r+t$ roots of unity of order dividing $e$, each of degree $\le r$ over $\Ql$; hence $X^e-1$ and the product of their minimal polynomials over $\Ql$, which
is monic in $\Z_\ell[X]$ of degree $\le(r+t)r$, lie in $q_s$ (Lemma~\xlab{p8:lem:lattice} of Part~VIII for polynomials over $\cO$), and $q_s$ is of tame type $(r,(r+t)r)$).
 Then every $u_x|_{G_{E_w}}\in\lK_w$, and each summand
$\rho$ of $u_\pi$ is an equivariant direct summand of $u_\pi$, so lies in $\lK_w$ and every element of $U_w$ is a jump of some summand.
The block $T$ agrees on $G_{E_w}$ with a lattice in $\psi R$, and $\psi$ is trivial on $G_{E_w}$ ($\psi$ is auxiliary), so its jumps are those
of $R$; thus $(T,\cO(-e))$ restricted to $G_{E_w}$ are summand data at $w$. By \cref{lem:p7l-graph} (with $\eta$ the inclusion of
$G_{E_w}$) and \cref{prop:p7l-duality}, for each $\rho$ and $w$ the restrictions to $G_{E_w}$ of $\mathcal R_{M_\rho}(\rho;u)$ miss the
propagated condition by length $\le\ldef(\lK_w,\rho^\vee(1))$; intersecting over the places,
$\len(\mathcal R/\mathcal R^f)\le\sum_w\ldef(\lK_w,\rho^\vee(1))$. By \cref{thm:p7l-oneplace} and $t'\le t$, $n\ge1$:
\[
\sum_\rho\sum_w\ldef\le\sum_{w\mid\ell}d_w\Bigl(n\lambda_\ell+t'\frac{\lambda_\ell}t\Bigr)\le2n\lambda_\ell\sum_{w\mid\ell}d_w=2n\lambda_\ell[E:\Q]=4fn\lambda_\ell=n\cdot\locl .\qquad\square
\]

\subsection{From exponents to defects; the data at a place above $\ell$}\label{subsec:p7l-counting}

\begin{lemma}[\GeometryTag{HOD}\enspace Exponent bound]\label{lem:p7l-exponent}
If $L$ is potentially crystalline and $\lK$ has cup exponent $e$ on $L$, then $\ldef(\lK,L)\le2e\,d_w\operatorname{rk}L$.
\end{lemma}
\begin{proof}
$\lZf(L)/(\lZf\cap\lcup)$ is a quotient of $\lZf(L)/\ell^e\lZf(L)\cong(\cO/\ell^e)^{\operatorname{rk}\lZf(L)}$, of length
$e\operatorname{rk}\lZf(L)\le2ed_w\operatorname{rk}L$ by \cref{lem:p7l-rank}.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Windows]\label{lem:p7l-windows}
Let $J$ be a row weight datum with index $i$, $\eta=h^2+1$, $W=4t$, and for a complex embedding $\sigma$ with place $\tau$ put
$S_\sigma=\kappa(\tau)+\delta_i$, $\delta_i=i\Delta+h-2t$, and $\epsilon_\sigma=+1$ if $\sigma$ is in the CM type, $-1$ otherwise. Then the
jumps at $\gamma$ of every summand $L_\bullet$ lie in $\lWin(\eta;-\epsilon_{\sigma_\gamma},S_{\sigma_\gamma},W)$, and those of their Tate duals in
$\lWin(\eta;\epsilon_{\sigma_\gamma},S_{\sigma_\gamma},W)$. Moreover $\delta_i<\eta$; the negative jumps of $L_0$ and of $L_0^\vee(1)$ are
$\le-h/2$; at most $\lfloor nm/k\rfloor$ jumps of $L_0^\vee(1)$ at each $\gamma$, counted with multiplicity, lie in $[-\eta,\eta]$; and the jumps of $L_c^\vee(1)$ lie in
$[-\eta,0]$.
\end{lemma}
\begin{proof}
A jump of $L_0$ is low, $h/2\le|u|\le4mh\le h^2$ (as $8m<r^8$), or high, $|\epsilon u+w_i(\tau)|\le t$, i.e.\ $-\epsilon u\in[S+t,S+3t]$ since
$w_i=S+2t$; a jump $c<t$ of $L_c$ is in $[0,h^2]$. Dualising $u\mapsto-u-1$ moves $[-\eta+1,\eta-1]$ into $[-\eta,\eta]$ and
$-\epsilon[S+t,S+3t]$ into $\epsilon[S+t-1,S+3t-1]\subset\epsilon[S,S+4t]$. Negative jumps of $L_0$: low ones have $|u|\ge h/2$, high ones
have $|u|\ge S\ge h$; for the dual, $-u-1<0$ means $u\ge0$, and then $|-u-1|\ge h/2$ likewise. A jump $-u-1$ of the dual in
$[-\eta,\eta]$ has $|u|\le h^2+2\le2h^2$, and at most $nm/k$ jumps of $L_0$ have $|u|\le2h^2$ by (Row3). $\delta_i\le2mh+h<h^2+1$.
For $L_c$ the dual jump is $-c-1\in[-t,-1]$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\,\NumberTag{ALG}\enspace Letters]\label{lem:p7l-letters}
Let $Q=kt$, and let $k_w$ have $\ell^{f_w}$ elements; for a large $\cO$ let $\zeta\in\cO$ be a primitive $(\ell^{f_w}-1)$-th root of unity.
The \emph{letter} of $\gamma\colon\cO\to\C_\ell$ is $\gamma(\zeta)$. Call $\gamma$ \emph{thick} if $\sigma_\gamma$ lies over a $b$-place.
\begin{enumerate}[label=(\roman*)]
\item If $\ell\nmid q_1d$ (in particular if $\ell>Q$), $K/\Ql$ is unramified and the letter of $\gamma$ determines $\sigma_\gamma$, hence its
thickness and sign; and $\ell\ge11$.
\item If $\ell\mid q_1d$, then $\ell\le Q$ and all thick $\gamma$ have the same sign $\epsilon_{\sigma_\gamma}$.
\item If $\ell\le Q$, there are no thick $\gamma_0,\gamma_1,\gamma_2$ with $\gamma_1(\zeta)=\gamma_0(\zeta)^{\ell^{a}}$,
$\gamma_2(\zeta)=\gamma_0(\zeta)^{\ell^{a+a'}}$ and $1\le a,a'\le\lfloor\log_\ell h^3\rfloor$.
\item The ramification index of $K/\Ql$ is $\le h$.
\end{enumerate}
\end{lemma}
\begin{proof}
$E\subset\Q(\zeta_{q_1d})$ (Part~II, Lemma~\xlab{lem:field}(a)), so $E$ is unramified at $\ell\nmid q_1d$; then embeddings of $K$ over $\Ql$ correspond to
embeddings of $k_w$, which are read off on Teichm\"uller representatives. The primes $\le7$ divide $q_0$ ($18480\mid q_0$), and every prime
dividing $q_1d$ divides $q_0d$ and is $\le\max(q_0,d)\le C_0<Q$. (ii) Suppose thick $\sigma,\sigma'$ have opposite signs. If $\ell\mid q_1$:
the element $\beta=(1+\sqrt{-d})/2$ satisfies $\beta(1-\beta)=(d+1)/4$, which is divisible by $\ell$ (Part~II, Lemma~\xlab{lem:parameters}(a):
$q_0\mid2(d+1)$, and $16\mid q_0$); opposite signs mean that the two embeddings into $\Qlbar$ differ by a Galois element mapping $\beta$ to
$1-\beta$, so $|\beta|_\ell=|1-\beta|_\ell$ and both are $<1$, contradicting $\beta+(1-\beta)=1$. If $\ell=d$: the ratio of the two places
is $\pm d^n$ modulo $q_0$ for some $n$ and has class $1$ by (P1) (both have class $-1$), while opposite signs force class $-d^n$; but
$-1$ is not a power of $d$ modulo $q_0$ (Part~II, Lemma~\xlab{lem:parameters}(a)). (iii) Raising letters to the power $\ell$ is the action of Frobenius; if
$\gamma'(\zeta)=\gamma(\zeta)^{\ell^j}$, the class of the place of $\sigma_\gamma$ divided by that of $\sigma_{\gamma'}$ is $\pm\ell^j$ modulo
$q_1^{(\ell)}$ (compute on the prime-to-$\ell$ part of $\zeta_{q_1}$, on which $g\in G_{\Ql}$ acts by a power and $\sigma_\gamma=\iota^{-1}\circ g^{-1}|_E$).
Apply this to $(\gamma_1,\gamma_2)$ and $(\gamma_0,\gamma_2)$ ($\gamma_2(\zeta)=\gamma_1(\zeta)^{\ell^{a'}}$): the classes of the places of $\sigma_{\gamma_1}$ and
$\sigma_{\gamma_0}$ divided by that of $\sigma_{\gamma_2}$ are $\pm\ell^{a'}$ and $\pm\ell^{a+a'}$. With $j\in\{a',a+a'\}$ and $a+a'\le2\log_\ell h^3\le24s<l_0$ (Part~II,
Lemma~\xlab{lem:data-basic}(i): $h^3=r^{24}\le2^{12s}$ and $24s<l_0$), this contradicts (P3). (iv) $e(K/\Ql)\le[E:\Q]=2f\le h$ by the scales.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Sizes]\label{lem:p7l-sizes}
With $Q=kt$, $G=a/x_1$, $B=b$, $\delta=\delta_i$, $\eta=h^2+1$, $W=4t$:
$99(Q^2+(W+1)Q+Q+W+m)\le h$, $99h^3\le G$, $99(Gh^3+G)\le b$, $2\log(4b)<m$, $\delta<\eta$, $99((\eta+W)Q+\eta+h)\le h^3$.
If $\ell\in\{p_0,p_1\}$ then $\ell>b+30h^3+6(W+\eta)+r^2((r+t)r+1)^2+2$, $\ell\equiv1\pmod{q_1d}$, and
$2\bigl(3r^2((r+t)r+1)^2+150(h^2+4t+2)\bigr)\le10^6\frac mk\,b/t$.
\end{lemma}
\begin{proof}
$Q\le5r^2$, $h=r^8$, $r\ge x^5$; $G=xb/x_1\ge x_1^{10^6-1}$ by (S4), (S6); $198xh^3\le198\cdot3^{24}x^{121}\le x_1$ by (S3); $m\ge\sqrt x\ge(\log b)^{50}$ by
(R1), (S2); $\delta_i\le2mh+h$. For the level primes: $p_i\ge b^{10}$ and $p_i\equiv1\pmod{q_2^2}$, $q_1d\mid q_2$ by (L1); the last inequality
holds as $b\ge x_1^{10^6}$ dwarfs every power of $r\le3x^5$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Arithmetic of the crystalline loss]\label{lem:p7l-arith}
Write $v=v^{\rm cris}_\ell$. (i) $2b<\ell(v+1)$. (ii) If $\ell$ divides an integer in $(b-30h^3,b+30h^3]$ then $v\ge h^3$. (iii) If $\ell\le Q$
then $v\ge h^3$ and $2(b+\delta)<h^2\lfloor2v/Q\rfloor$. (iv) If $\ell>Q$ and $v<h^3$, then $\ell>9G$ and $\ell$ divides no non-zero integer within
$N_\ell=6(2(v+1)+\eta+W)$ of $0$, $\pm(b+\delta)$ or $\pm(G+\delta)$.
\end{lemma}
\begin{proof}
(i) $v\ge v_\ell((2b)!)\ge\lfloor2b/\ell\rfloor$. (ii) The factor $\Pi^{h^3}$. (iii) $v\ge\lfloor2b/Q\rfloor\ge h^3$, and
$Q(\lfloor2v/Q\rfloor+1)>2v\ge2\lfloor2b/\ell\rfloor$, so $\lfloor2v/Q\rfloor\ge 4b/Q^2-3>2(b+\delta)/h^2$ by \cref{lem:p7l-sizes}. (iv) By (i),
$\ell>2b/h^3\ge9G$; by (ii) no multiple of $\ell$ lies in $(b-30h^3,b+30h^3]$, and $\delta+N_\ell<30h^3$; multiples near $0$ or $G+\delta$ are
excluded since $G+\delta+N_\ell<\ell$.
\end{proof}

\subsection{Four cup-exponent theorems of integral $p$-adic Hodge theory}\label{sec:p7l-kisin}
In this subsection $p=\ell$, $K$ is a finite extension of $\Q_p$ with residue field of $p^{f}$ elements and ramification index $e$, and
$U,U'$ are jump sets (one finite set of integers for each $\gamma\colon\cO\to\C_p$). We say that $U,U'$ \emph{lie in opposite windows}
$(\eta;\epsilon,B,W)$ if $U_\gamma\subset\lWin(\eta;-\epsilon_\gamma,B_\gamma,W)$ and $U'_\gamma\subset\lWin(\eta;\epsilon_\gamma,B_\gamma,W)$ for all
$\gamma$, where the sign $\epsilon_\gamma$ and the start $B_\gamma$ may depend on $\gamma$. Throughout, $L$ is a lattice whose jumps lie in
$U'$ (it plays the role of the Tate dual of a summand), and the class is $\lK(U)$ or a tame class with jumps in $U$. The
\emph{letters} are the elements of $k^\times$, $k=\mathbb F_{p^{f}}$; $\gamma$ lies over the letter $i$ if $\gamma(\zeta)$ is the
Teichm\"uller lift of $i$ (\cref{lem:p7l-letters}); Frobenius acts on letters by $i\mapsto i^p$. All four statements give a cup exponent
(\cref{def:p7l-defect}); the fourth also gives a direct bound for the defect.

\begin{theorem}[\GeometryTag{HOD}\enspace Tame types]\label{thm:p7l-tame}
Let $K=\Q_p$. Let $\lK=\lK(U;q)$ be tame of type $(r,N)$ and let $L$ lie in the dual tame class (jumps $U'$, polynomials $Q\in q_{s^{-1}}$
killing $s$). Suppose $U,U'$ lie in opposite windows $(\eta;\epsilon,B,W)$ with $\epsilon,B$ constant, and $p>B+6(W+\eta)+r^2(N+1)^2+2$. Then
$\lK$ has cup exponent $3r^2(N+1)^2+150(\eta+W+1)$ on $L$.
\end{theorem}

\begin{theorem}[\GeometryTag{HOD}\enspace Sparse thick letters]\label{thm:p7l-sparse}
Let $\eta\ge1$, $J\ge1$. Suppose that at each letter $i$ the jumps of $U$ and $U'$ at the $\gamma$ over $i$ lie in opposite windows
$(\eta;\epsilon_i,B_i,V)$ with $B_i=b$ if $i$ is \emph{thick} and $B_i=G$ otherwise, $G+V\le\eta$; that no three thick letters
$i,i^{p^s},i^{p^{s+s'}}$ occur with $1\le s,s'\le J$; and that either $K$ is unramified, $p\ge7$ and $10p^J\eta\le b$, or the sign $\epsilon_i$
is constant and $8e\le p^{J+1}$. Let $\delta,M'$ be integers with $2e(b+5\eta)\le p^{J+1}\delta$ and
$20(J+1+d)\eta+\lfloor\log_p2(b+5\eta)\rfloor\le M'$, where $d=0$ if $e=1$ and $d=v_p(e)+1$ otherwise. Then $\lK(U)$ has cup exponent
$10^3(\delta+(J+1)M')$ on $L$.
\end{theorem}

\begin{theorem}[\GeometryTag{HOD}\enspace Any pattern]\label{thm:p7l-anypattern}
Let $K$ be unramified, $p\ge7$, $\eta\ge1$, $V+4\eta\le M'$. Suppose that at each letter the jumps of $U,U'$ lie in opposite windows
$(\eta;\epsilon_i,B_i,V)$ with $B_i\in\{G,b\}$, $0<G\le b$. If $b<K'p^2$, $2G<K'p$ and $M'\le K'$, then $\lK(U)$ has cup exponent
$10^4(K'+\lfloor\log_p2(b+M')\rfloor)$ on $L$.
\end{theorem}

\begin{theorem}[\GeometryTag{HOD}\enspace Generic primes: no small negative jump, few low jumps]\label{thm:p7l-generic}
Let $K$ be unramified, $p\ge5$, $\eta\ge1$, and $a\ge0$. Suppose that at each letter the jumps of $U,U'$ lie in opposite windows
$(\eta;\epsilon_i,B_i,W)$ with $B_i+W+\eta\le(p-3)a$, $6(a+\eta+W)<B_i$, and $p$ divides no non-zero integer within $6(a+\eta+W)$ of $0$ or
$\pm B_i$. Then:
\textup{(a)} if no jump in $U\cup U'$ lies in $[-a,0)$, or all jumps in $U'$ lie in $[-\eta,0]$, then $\ldef(\lK(U),L)=0$;
\textup{(b)} if, at each $\gamma$, $L$ has at most $\mu$ jumps in $[-\eta,\eta]$ counted with multiplicity, then
$\ldef(\lK(U),L)\le11f\bigl(\mu(a+1)+\operatorname{rk}L\,(W+1)\bigr)$.
\end{theorem}

\subsubsection*{Breuil--Kisin frames and sides}
A \emph{Kummer chart} for $K$ (a Breuil--Kisin frame, after Breuil and Kisin) consists of: integers $f_c,e_c\ge1$; the ring
$W=W(\mathbb F_{p^{f_c}})\subset A_{\inf}$; an element $\pi\in\overline{\Q}_p$ that is a uniformiser of $K'=W[1/p](\pi)$ (here $W[1/p]$ is
viewed in $\overline{\Q}_p$ through $\theta$), the extension $K'/W[1/p]$ being totally ramified of degree $e_c$; a compatible system
$\pi^\flat=(\pi,\pi^{1/p},\dots)\in\cO_{\C_p}^\flat$ of $p$-power roots of $\pi$; the map of $W$-algebras $\mathfrak S=W[[z]]\to A_{\inf}$,
$z\mapsto[\pi^\flat]$ (so $\theta(z)=\pi$); and a unit $A\in\mathfrak S^\times$ such that $E=z^{e_c}A+p$ lies in $\ker\theta$ (so
$\pi^{e_c}v=-p$ with $v=\theta(A)\in\cO_{K'}^\times$). It is required that the group $\Gamma'$ of all $g\in G_{\Q_p}$ that fix $W$ and $\pi$
(so $\Gamma'=G_{K'}$) be contained in $G_K$, with index prime to $p$. Then $K\subseteq K'$, so the residue field $k$ of $K$ lies in
$\mathbb F_{p^{f_c}}$ and $W(k)\subseteq W$. When a chart is fixed, the letter $e$ in $E$, in $d_\pi$ below, in the frame theorem
\cref{p7:gf:frame} and its inputs, and in \cref{lem:p7l-killers} denotes $e_c$; the letters $i\in k^\times$ are those of $K$.

\emph{Two consequences of the definition.} (a) \emph{$E$ generates $\ker\theta$.} By \cite[Prop.~2.4~(ii), p.~537]{Fontaine1982} (applied
with base field $\Q_p$, so that Fontaine's $W_A(R)$ is $A_{\inf}$ and his uniformiser is $p$), $\ker\theta$ is principal, and a generator
$\xi_0=\sum_np^n[u_n]$ of it has $v_R(u_0)=1$, where $v_R(x)=v_p(x^{(0)})$ on $\cO_{\C_p}^\flat$ and $u_0$ is the image of $\xi_0$ in
$A_{\inf}/p=\cO_{\C_p}^\flat$. Write $E=\xi_0y$ with $y\in A_{\inf}$. The image of $E$ in $\cO_{\C_p}^\flat$ is $(\pi^\flat)^{e_c}\bar A$ with $\bar A$ a
unit, of valuation $e_cv_p(\pi)=1$; hence the image $\bar y$ of $y$ has valuation $0$, i.e.\ is a unit. Then $y=[\bar y](1+py')$ for some
$y'\in A_{\inf}$, and $y$ is a unit because $A_{\inf}$ is $p$-adically complete. (Fontaine states the criterion in the other direction; this
is the converse used here.)
(b) \emph{For every $l\ge0$ some $g\in\Gamma'$ has $g(z)=[\varepsilon]^lz$} (this is (Ch3) of \cref{p7:gf:frame}'s notation). Let
$\pi_n=\pi^{1/p^n}$ and $\zeta_{p^n}$ be the $n$-th components of $\pi^\flat$ and of $\varepsilon=(1,\zeta_p,\zeta_{p^2},\dots)$. As $\pi$ is a
uniformiser of $K'$, $X^{p^n}-\pi$ is an Eisenstein polynomial over $\cO_{K'}$, hence irreducible, and $G_{K'}$ acts transitively on its
roots, among which are $\pi_n$ and $\zeta_{p^n}^l\pi_n$. So $X_n=\{g\in G_{K'}:g(\pi_n)=\zeta_{p^n}^l\pi_n\}$ is non-empty; it is closed (a
coset of the open stabiliser of $\pi_n$); and $X_{n+1}\subseteq X_n$, by raising to the $p$-th power ($\pi_{n+1}^p=\pi_n$,
$\zeta_{p^{n+1}}^p=\zeta_{p^n}$). By compactness of $G_{K'}$ some $g$ lies in every $X_n$; then $g(\pi^\flat)=\varepsilon^l\pi^\flat$ componentwise
in $\cO_{\C_p}^\flat=\varprojlim_{x\mapsto x^p}\cO_{\C_p}$, and $g(z)=[g(\pi^\flat)]=[\varepsilon]^lz$. Finally $g\in G_{K'}=\Gamma'$.

\emph{Charts that are used.} The \emph{natural chart} of $K$: $f_c=f$, $e_c=e$, $W=W(k)$, $\pi$ a uniformiser of $K$. Here
$K_0=W(k)[1/p]\subseteq K$ is the maximal unramified subextension, of degree $f$, so $K/K_0$ is totally ramified of degree $e$ and $K'=K$,
$\Gamma'=G_K$ (index $1$). The unit $A$ exists: $v=-p/\pi^e\in\cO_K^\times$, and every $x\in\cO_K$ is congruent modulo $\pi$ to the image of a
Teichm\"uller element of $W(k)$ (the residue field is $k$), so by successive approximation $x=\theta(\sum_iw_iz^i)$ with $w_i\in W(k)$; take
$A\in\mathfrak S$ with $\theta(A)=v$; its constant term $a_0$ has $\theta(a_0)\equiv v$ modulo $\pi$, so $a_0\in W^\times$ and $A\in\mathfrak S^\times$.
So the natural chart exists for every $K$. If $K$ is unramified we take $\pi=-p$, $v=1$, $A=1$: the \emph{unramified chart}, $e_c=1$,
$E=z+p$. The \emph{tame chart} of \cref{thm:p7l-tame} is a chart for $K=\Q_p$ with $e_c>1$ and $\Gamma'\ne G_{\Q_p}$; it is constructed in the
proof of that theorem.
  Put $d_\pi=0$ if $e=1$ and $d_\pi=v_p(e)+1$ otherwise.

\emph{Background.} Let $T$ be a crystalline lattice. After a Tate twist that makes its weights effective, Kisin attaches to it a
finite free $\mathfrak S$-module $\mathfrak M$ with $\varphi$, with $\mathfrak M/\varphi^*\mathfrak M$ killed by a power of $E$, whose
associated $G_{K_\infty}$-lattice is $T$ \cite[Cor.~1.3.15, p.~479; Lemma~2.1.15, p.~484]{Kisin2006}. The hypotheses there are: $k$
perfect, $K/\Q_p$ finite, any $p$. Kisin's functor is contravariant, and his comparison, over $\mathfrak S^{\rm ur}$, is
$G_{K_\infty}$-equivariant only. Rationally the $E$-height of $\mathfrak M$ is the spread of the Hodge--Tate weights
\cite[Lemma~1.2.2, p.~464]{Kisin2006}. What follows does \emph{not} use Kisin's module. It uses an $A_{\inf}$-lattice and an
$\mathfrak S$-module defined directly by conditions on periods, and the integral properties (K1)--(K7) stated in the box below. We do
not claim, and do not use, an identification of $N(T)$ with $\mathfrak M$ or with one of its Frobenius or Tate twists.

\emph{Definitions.} Let $\Gamma'$ be the subgroup of the chart and $K'=\overline{\Q}_p^{\,\Gamma'}$. Let $T$ be a lattice (a finite
free $\cO$-module with a continuous $\cO$-linear action of $G_K$) that is crystalline as a representation of $\Gamma'$. Let $h(T)$ be
the least integer $h\ge0$ such that every jump of $T$, at every $\gamma$, lies in $[-h,h]$ (\cref{def:p7l-jumps}); it may be computed
over $G_K$ or over $\Gamma'$, and from the $\cO$-lattice at all $\gamma$ or from $T$ viewed over $\Z_p$ at the one embedding, since the Hodge--Tate
weights of the restriction of scalars to $\Z_p$ are the union over $\gamma$ and do not change under restriction to an open subgroup. Put $\mu=[\varepsilon]-1$
and $\tau=\varphi^{-1}(\mu)=[\varepsilon^{1/p}]-1$ in $A_{\inf}$, with $\varepsilon=(1,\zeta_p,\zeta_{p^2},\dots)$.
\begin{itemize}
\item A \emph{form} of $T$ is an $A_{\inf}$-linear map $\lambda\colon W(\C_p^\flat)\otimes_{\Z_p}T\to B_{\rm dR}$ with
$\lambda(1\otimes\gamma t)=\gamma\lambda(1\otimes t)$ for $\gamma\in\Gamma'$, $t\in T$.
\item A form is \emph{crystalline} if $t\mapsto\lambda(1\otimes t)$ is a $\Z_p$-linear map $T\to B_{\max}\subset B_{\rm dR}$.
\item The $A_{\inf}$-module is
\[
M(T)=\left\{\,\begin{aligned}
&x\in W(\C_p^\flat)\otimes_{\Z_p}T:\\
&\quad\tau^nx\in A_{\inf}\otimes_{\Z_p}T\text{ for some }n,\\
&\quad\lambda(\varphi^nx)\in B^+_{\rm dR}\text{ for all }n\ge1\text{ and all forms }\lambda
\end{aligned}\,\right\}.
\]
\item Let $A_{\max}$ be the $p$-adic completion of $A_{\inf}[X]/(pX-\xi)$, $\xi=\sum_{i<p}[\varepsilon^{1/p}]^i$ (so $\xi\tau=\mu$), and
$B^+=A_{\max}[1/p]$ (Colmez's $B^+_{\max}$, \S\ref{subsec:p7g-bk}). Let $S_B\subset B^+$ be the $p$-adic closure of $\mathfrak S[E/p]$ with $p$ inverted, the closure being taken for the
topology whose neighbourhoods of $0$ are the $p^nA_{\max}$, $n\ge0$; let $\mathcal K_0\subset B_{\rm dR}$ be the
subfield generated over $K'$ by the image of $S_B$. The $\mathfrak S$-module is
\[
N(T)=\{x\in M(T):\ \lambda(x)\in\mathcal K_0\text{ for every form }\lambda\}.
\]
\end{itemize}
We call $M(T)$ the \emph{Breuil--Kisin lattice} of $T$. For a lattice with trivial action, $h=0$ and (K2) below gives
$M(T)=A_{\inf}\otimes T$.
\begin{theorem}[\NumberTag{IW}\,\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Frame theorem for $M(T)$ and $N(T)$]\label{p7:gf:frame}
Let a Kummer chart for $K$ be given, with subgroup $\Gamma'$. Let $T$ be a lattice that is
crystalline as a representation of $\Gamma'$, of $\Z_p$-rank $r_T$. Put $h=h(T)$. Then:
\textup{(K1)} \emph{(Basis.)} There are $v_1,\dots,v_{r_T}\in M(T)$, linearly independent over $A_{\inf}$, whose $\mathfrak S$-span is $N(T)$ and whose
$A_{\inf}$-span is $M(T)$. Moreover, for every $l\ge0$ the elements $x$ of $\varphi^l(M(T))$ with $\lambda(x)\in\mathcal K_0$ for all forms
$\lambda$ are exactly the $\mathfrak S$-span of $\varphi^l(N(T))$.
\textup{(K2)} \emph{(Bounds.)} $\tau^hM(T)\subseteq A_{\inf}\otimes T$ and $\tau^h(A_{\inf}\otimes T)\subseteq M(T)$. In particular
$M(T)[1/\tau]=A_{\inf}[1/\tau]\otimes T$.
\textup{(K3)} \emph{(Frobenius.)} $E^h\varphi(N(T))\subseteq N(T)$, where $E$ is viewed as a unit of $W(\C_p^\flat)$.
\textup{(K4)} \emph{(Galois.)} If $g\in G_K$ satisfies $g\Gamma'g^{-1}\subseteq\Gamma'$, then $gM(T)\subseteq M(T)$. In particular $M(T)$ is
$\Gamma'$-stable, and it is $G_K$-stable if $\Gamma'$ is normal in $G_K$.
\textup{(K5)} \emph{(Detection.)} Let $d\in A_{\inf}$ be such that $d\mid E^mr$ in $B^+$ implies $d\mid r$ in $A_{\inf}$. If $x\in M(T)$ and, for some $n$,
$E^n\lambda(x)\in B^+d$ for every crystalline form $\lambda$, then $x\in d\,M(T)$. In addition, $x\in W(\C_p^\flat)\otimes T$ lies in $N(T)$ if
and only if $\tau^nx\in A_{\inf}\otimes T$ for some $n$ and, for some $n'$, every $E^{n'}\lambda(x)$ with $\lambda$ crystalline lies in the
image of $S_B$.
\textup{(K6)} \emph{(Values.)} For a crystalline form $\lambda$ and $y\in N(T)$, $E^h\lambda(y)$ lies in the image of $S_B$.
\textup{(K7)} \emph{(Relations and approximation.)} (i) An $\mathfrak S$-linear map $f\colon A_{\inf}\to\mathfrak S$ carries every relation
$\sum c_iv_i=0$, $c_i\in A_{\inf}$, among vectors $v_i$ with $\lambda(v_i)\in\mathcal K_0$ for all forms (and $sv_i\in A_{\inf}\otimes T$ for some
non-zero-divisor $s$ of $A_{\inf}$) to the relation $\sum f(c_i)v_i=0$. (ii) If $A\ge0$ is an integer \textup{(}not the unit of the chart\textup{)} with $3e\le p^l$ and
$eA\le p^l\delta$, then $p^{4\delta}$ times
any $x\in\varphi^l(M(T))$ with $\lambda(x)\in\mathcal K_0$ for all forms lies in the $\mathfrak S$-span of the $y$ of the same kind with
$\gamma\lambda(y)-\lambda(y)\in t^AB^+_{\rm dR}$ for every form $\lambda$ and every $\gamma\in\Gamma'$.
\end{theorem}
For the tame case apply this to the tame chart of \cref{thm:p7l-tame}, a chart for $K=\Q_p$ with $\Gamma'=G_{K'}$; the lattices there are
crystalline as representations of $\Gamma'$. The theorem is a foundation of C5.3(a):
\cref{lem:p7l-killers}, \cref{prop:p7l-walk} and the few-low-jumps and cut arguments use the clauses named in their proofs; through them
it underlies all four exponent theorems.

\paragraph{Relation to the literature.}
(1) Kisin attaches to a crystalline lattice, after a Tate twist making the weights effective, a finite free $\mathfrak S$-module with
Frobenius of finite $E$-height whose associated $G_{K_\infty}$-lattice is the given one \cite[Cor.~1.3.15, p.~479; Lemma~2.1.15,
p.~484]{Kisin2006}; his functor is contravariant and his comparison, over $\mathfrak S^{\rm ur}$, is only $G_{K_\infty}$-equivariant
(\cite[Cor.~2.1.4, p.~480; Prop.~2.1.5, p.~481]{Kisin2006}). The constant part of a $\varphi$-module is split off by a series that converges on a
smaller disc \cite[Lemma~1.2.6, p.~467]{Kisin2006}; this idea, with a different argument, is behind input (R) below. (2) What is changed here: the modules are covariant and
sit inside $W(\C_p^\flat)\otimes T$; they are cut out by period conditions (forms) for the group $\Gamma'$, which does \emph{not} fix
$z$; the exponents ($\tau^h$, $E^h$, $E^{2h}$, $p^{4\delta}$) are explicit in $h=h(T)$; and clauses (K4)--(K7) concern the full
$\Gamma'$-action and the values of forms, which Kisin's paper does not treat. (3) The clauses are proved below from the
classical base items (B1)--(B7) and the inputs (C1)--(C4), (F), (R) of \cref{p7:gf:frame-inputs}; clause (K4) uses only the definitions.

\subsubsection*{Notation, base items and inputs}
Fix a $\Z_p$-basis $e_1,\dots,e_r$ of $T$ ($r=r_T$). For $\gamma\in\Gamma'$ let $R(\gamma)\in\GL_r(\Z_p)$ be its matrix:
$\gamma e_j=\sum_iR(\gamma)_{ij}e_i$. The group $G_{\Q_p}$ and $\varphi$ act on $W(\C_p^\flat)\otimes T$ through the first factor and $\rho$
(resp.\ through the first factor only), and on $A_{\inf}$, $B^+$, $B_{\max}$, $B_{\rm dR}$ in the usual way; Galois elements commute with
$\varphi$. For a form $\lambda$ and $m\ge0$ write $\ell(\lambda)=(\lambda(1\otimes e_j))_j\in B_{\rm dR}^r$ (a row vector). We use the chart in
the following form:
(Ch1) every $\gamma\in\Gamma'$ fixes $W=W(\mathbb F_{p^{f_c}})\subset\mathfrak S$ and $\theta(z)$; (Ch2) every $g\in G_{\Q_p}$ that fixes $W$ and
$\theta(z)$ lies in $\Gamma'$, so that $\Gamma'=G_{K'}$; (Ch3) for every $l\ge0$ some $\gamma\in\Gamma'$ has $\gamma(z)=[\varepsilon]^lz$; and
$E=z^eA+p$ ($e=e_c$) generates $\ker\theta$. (Ch1) and (Ch2) are the definition of $\Gamma'$; (Ch3) and the last assertion are the
properties (b) and (a) proved after the definition of Kummer charts.

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Base items]\label{p7:gf:bk-base}
The following classical facts are used.
\textup{(B1)} $\theta\colon A_{\inf}\to\cO_{\C_p}$ is surjective and $\ker\theta$ is generated by $\xi=\mu/\tau$; $A_{\inf}$ is a domain,
$\varphi$ is bijective on $A_{\inf}$ and on $W(\C_p^\flat)$, and $\varphi(\tau)=\mu$.
\textup{(B2)} $A_{\inf}\subset B^+_{\rm dR}$, $B^+_{\rm dR}$ is a discrete valuation ring with maximal ideal $\mathrm{Fil}^1=tB^+_{\rm dR}$ and
residue map extending $\theta$; hence $A_{\inf}\cap\mathrm{Fil}^1=\ker\theta$, and an element $a\in A_{\inf}$ with $\theta(a)\ne0$ is a unit
of $B^+_{\rm dR}$.
\textup{(B3)} If $a\in A_{\inf}$ and $\theta(\varphi^k(a))=0$ for all $k\ge1$, then $\tau\mid a$ in $A_{\inf}$.
\textup{(B4)} $(B_{\rm dR})^{H}=\overline{\Q}_p^{\,H}$ for every open subgroup $H$ of $G_K$; in particular $B_{\rm dR}^{\Gamma'}=K'\subset B^+_{\rm dR}$.
\textup{(B5)} $A_{\inf}\subset A_{\max}$, $B^+=A_{\max}[1/p]\subset B_{\max}=B^+[1/t]\subset B_{\rm dR}$ and $B^+\subset B^+_{\rm dR}$, all maps
injective, Galois-equivariant, and (on $B^+\subset B_{\max}$) compatible with $\varphi$, which maps $A_{\max}$ into itself; and
$A_{\inf}\to A_{\max}$ commutes with $\varphi$.
\textup{(B6)} If $T$ is crystalline as a representation of $\Gamma'$, there is $P\in\GL_r(B_{\max})$ with $R(\gamma)\,\gamma(P)=P$ for all
$\gamma\in\Gamma'$ (the columns of $P$ are the coordinates of a $K'_0$-basis of $(B_{\max}\otimes T)^{\Gamma'}$, which is a $B_{\max}$-basis of
$B_{\max}\otimes T$; here $K'_0=W[1/p]$).
\textup{(B7)} An element of $A_{\inf}$ not divisible by $p$ is a unit of $W(\C_p^\flat)$.
\end{lemma}
\begin{proof}[Sources and proofs]
(B4) is \cite[Exp.~II, 1.5.7, p.~74]{FontaineExpII1994}, for the embedding $\overline{\Q}_p\to B^+_{\rm dR}$ of (B15) as shown after (B15) in the
conventions for the proof of the walk inputs (\cref{p7:gf:walk:inputs}); it is recalled in \cite[\S3.5, p.~141]{Fontaine1994} (``pour tout sous-groupe
ouvert $H$ de $G$, $(B_{\rm dR})^H=\overline K^H$'', where the reference is printed as ``Exp.~II, n$^\circ$~2.5''; in Expos\'e~II the ring is defined in
n$^\circ$~1.5 and the statement is 1.5.7); $\Gamma'$ is open in $G_K$ (finite index), and $K'\subset B^+_{\rm dR}$ because $\overline{\Q}_p\subset
B^+_{\rm dR}$.
(B1) and (B2) are in Fontaine's paper of 1982, applied with base field $\Q_p$ (his $R$, $W(R)$, $\theta_0$, $v_R$ are our $\cO_{\C_p}^\flat$,
$A_{\inf}$, $\theta$, and $v_R(x)=v_p(x^{(0)})$). (B1): $A_{\inf}$ is a domain \cite[\S2.3, p.~536]{Fontaine1982} (stated for $W_A(R)$, which is
$A_{\inf}$ for $A=\Z_p$); $\theta$ is continuous, surjective onto $\cO_{\C_p}$ and Galois-equivariant, and its kernel is principal
\cite[Prop.~2.4~(i), (ii), p.~537]{Fontaine1982}. That $\xi$ generates it follows from the criterion proved as property (a) after the
definition of Kummer charts: $\theta(\xi)=\sum_{i<p}\zeta_p^i=0$, and the image $(\varepsilon^{1/p}-1)^{p-1}$ of $\xi$ in $\cO_{\C_p}^\flat$ has
valuation $(p-1)\cdot\frac1{p-1}=1$ (\cite[p.~543]{Fontaine1982} computes $v_R(\varepsilon-1)=p/(p-1)$, so $v_R(\varepsilon^{1/p}-1)=1/(p-1)$). $\varphi$ is
bijective on $A_{\inf}$ and on $W(\C_p^\flat)$ because $\cO_{\C_p}^\flat$ and $\C_p^\flat$ are perfect and $W$ is a functor; and
$\varphi(\tau)=\varphi([\varepsilon^{1/p}])-1=[\varepsilon]-1=\mu$. (B2): $\bigcap_iW_K^i(R)=0$ \cite[Prop.~2.5, p.~538]{Fontaine1982}, and
$B^+_{\rm dR}$ is a complete discrete valuation ring containing $W(R)[1/p]$ as a dense subring, with residue field $\C_p$ through the extension of
$\theta$ \cite[\S2.8, p.~539]{Fontaine1982}; every non-zero $t$ is a uniformiser \cite[Prop.~2.17, p.~543]{Fontaine1982}, so
$\mathrm{Fil}^1=tB^+_{\rm dR}$; the remaining assertions follow. (B3): Fontaine proves that the ideal $IW(R)$ of the $a\in W(R)$ with
$\varphi^n(a)\in\mathrm{Fil}^1W(R)$ for all $n\ge0$ is generated by $\pi_\varepsilon=[\varepsilon]-1$ \cite[Exp.~II, 5.1.1, p.~89, and Lemme~5.1.4~i),
p.~90]{FontaineExpII1994} (his $W(R)$, $\pi_\varepsilon$, $\xi$, $\varepsilon$ with $\varepsilon^{(0)}=1\ne\varepsilon^{(1)}$ are our $A_{\inf}$, $\mu$, $\xi$, $\varepsilon$;
$\mathrm{Fil}^1W(R)=A_{\inf}\cap\mathrm{Fil}^1B_{\rm dR}=\ker\theta$ by (B2)). If $\theta(\varphi^k(a))=0$ for all $k\ge1$, then $b=\varphi(a)$ lies in this ideal,
$b=\mu c$, and $a=\varphi^{-1}(\mu)\varphi^{-1}(c)=\tau\varphi^{-1}(c)$ (B1). (B5): with $\mathfrak a_0=\{x:v_R(x)\ge1\}$, generated by the
image of $\xi$, Fontaine defines $S_{\mathfrak a_0}=A_{\inf}[\xi/p]\subset A_{\inf}[1/p]$ \cite[\S4.2, p.~549]{Fontaine1982} and its $p$-adic
completion $\widehat S_{\mathfrak a_0}$, with continuous Galois action \cite[\S4.3, p.~550]{Fontaine1982}; $\widehat S_{\mathfrak a_0}[1/p]\to B^+_{\rm dR}$
is injective \cite[Prop.~4.7, p.~551]{Fontaine1982}; and Frobenius extends by continuity from $A_{\inf}$ to a map of $\widehat S_{\mathfrak a}$ onto
$\widehat S_{\mathfrak a^p}$ \cite[\S4.11~a), p.~554]{Fontaine1982}, and $\widehat S_{\mathfrak a^p}\subseteq\widehat S_{\mathfrak a}$ as $\mathfrak a^p\subseteq\mathfrak a$
\cite[Prop.~4.4, p.~550]{Fontaine1982}; hence $A_{\inf}\to A_{\max}$ commutes with $\varphi$.
$\widehat S_{\mathfrak a_0}$ is our $A_{\max}$: $A_{\inf}[X]/(pX-\xi)$ has no $p$-torsion (if $pg=(pX-\xi)h$, then $\bar\xi\bar h=0$ in
$\cO_{\C_p}^\flat[X]$, so $h=ph'$ and $g=(pX-\xi)h'$), so it maps isomorphically onto $A_{\inf}[\xi/p]$. Finally $B_{\max}=B^+[1/t]\subset B_{\rm dR}$
as $t$ is invertible in $B_{\rm dR}$, and $\varphi(t)=pt$ extends $\varphi$ to $B_{\max}$. The name $B_{\max}$ and its use in place of $B_{\rm cris}$
are Colmez's \cite[\S III.2, pp.~512--513]{Colmez1998} (see also \cite[\S II.3.5]{Berger2004}); that our $A_{\max}$, $B^+$, $B_{\max}$ are his rings is
\cref{p7:gf:bmax}(a). (B6) is the definition of crystalline with $B_{\max}$ in place of $B_{\rm cris}$; its equivalence with the usual one, stated by
Colmez \cite[\S III.4, p.~518]{Colmez1998}, and the basis property are proved in \cref{p7:gf:bmax}(d) below. (B7): $W(\C_p^\flat)$ is $p$-adically complete with $W(\C_p^\flat)/p=\C_p^\flat$ a field; an
element whose reduction is non-zero is invertible modulo $p$, hence invertible.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace Chart and frame inputs]\label{p7:gf:frame-inputs}
With the notation above, $\mathfrak S\subset S_B$ (via $A_{\inf}\to B^+$), $\varphi(S_B)\subseteq S_B$, and $\theta(\varphi^k(E))\ne0$ for
$k\ge1$. Moreover:
\textup{(C1)} For every $\mathfrak S$-linear map $f\colon A_{\inf}\to A_{\inf}$ there is an additive map $\tilde f\colon B^+\to B^+$ with
$\tilde f(ya)=y\,f(a)$ for all $y\in S_B$, $a\in A_{\inf}$.
\textup{(C2)} For every $\mathfrak S$-linear $f\colon A_{\inf}\to\mathfrak S$, all $c_1,\dots,c_k\in A_{\inf}$, $y_1,\dots,y_k\in\mathcal K_0$ and every
$B^+_{\rm dR}$-submodule $\mathcal W$ of $B_{\rm dR}$: if $\sum c_iy_i\in\mathcal W$ then $\sum f(c_i)y_i\in\mathcal W$.
\textup{(C3)} Every element of $B_{\max}$ fixed by $\Gamma'$ is the image of an element of $S_B$.
\textup{(C4)} If $k,m\ge0$, $r\in A_{\inf}$ and $\tau^k\mid E^mr$ in $B^+$, then $\tau^k\mid r$ in $A_{\inf}$.
\textup{(F)} \emph{(Frame.)} Let $P$ be as in \textup{(B6)} and $u\in A_{\inf}^\times$ with $E\tau u=\mu$. There are $Q,Q'\in M_r(A_{\inf})$,
$Z\in M_r(S_B)$, $Y\in M_r(B^+)$ and $\Phi\in M_r(\mathfrak S)$ with
\[
QQ'=\tau^{2h}\cdot1,\qquad (E\tau)^hPZ=E^{2h}Q\ \text{in }M_r(B_{\max}),\qquad YZ=E^{2h}\cdot1,\qquad \varphi(Q)=u^hQ\Phi,
\]
and, for every $g\in G_{\Q_p}$ fixing $W$ and $\theta(z)$, $g(Z)=ZG_g$ for some $G_g\in M_r(A_{\inf})$.
\textup{(R)} \emph{(Radius lemma.)} Let $\gamma_1\in\Gamma'$ with $\gamma_1(z)=[\varepsilon]z$ \textup{(Ch3)}, and $Z,Y$ as in \textup{(F)} (the lemma uses $\gamma_1$ only through
$\gamma_1(Z)=ZG_{\gamma_1}$, which is \textup{(F)} for $g=\gamma_1$; its conclusion does not involve $\gamma_1$). If
$3e\le p^l$, there are $C\in M_r(B^+)$, fixed by every $g\in G_{\Q_p}$ that fixes $W$, and $V\in\GL_r(A_{\max})$ with
$\varphi^l(Z)=\varphi^l(E)^hCV$; and whenever $A'\ge0$ is an integer with $eA'\le p^l\delta$, for every $x\in\mathfrak S^r$ the vector $p^{4\delta}x$ is an
$\mathfrak S$-linear combination of vectors $y\in\mathfrak S^r$ for which there is $\mathbf r\in\Z_{\ge0}^r$ with $E^{A'}\mid(Vy)_i-\mathbf r_i$ in $B^+$ for all $i$
\textup{(}$A$ stays the unit with $E=z^eA+p$\textup{)}.
\end{proposition}
\begin{proof}[Proof of the first three assertions]
$\mathfrak S\subset A_{\inf}\subset B^+$ and $\mathfrak S\subset\mathfrak S[E/p]$. $\varphi$ maps $\mathfrak S$ into itself ($\varphi(z)=z^p$, $\varphi$
preserves $W$), and $\varphi(E)/p\in\mathfrak S[E/p]$: from $z^eA=E-p$ we get $\varphi(E)=\varphi(A)z^{ep}+p=\varphi(A)A^{-p}(E-p)^p+p$, and
$(E-p)^p/p=\sum_{k=0}^{p}\binom pk(E/p)^kp^{p-1}(-1)^{p-k}\in\mathfrak S[E/p]$. As $\varphi$ is a ring map preserving $A_{\max}$, hence continuous for
the topology defined by the $p^nA_{\max}$, it maps the closure $S_B$ into itself. Finally
$\theta(\varphi^k(E))=\pi^{ep^k}\theta(\varphi^k(A))+p$ with $\pi=\theta(z)$, $v_p(\pi^e)=1$ (as $\theta(E)=0$ and $A$ is a unit) and
$\theta(\varphi^k(A))\in\cO_{\C_p}$; for $k\ge1$ the first term has valuation $\ge p^k>1$, so $v_p(\theta(\varphi^k(E)))=1$.
\end{proof}
\emph{The maps $c_0$, $\tilde c_0$.} Let $c_0=\varrho\colon A_{\inf}\to\mathfrak S$ be the $\mathfrak S$-linear map with $c_0(1)=1$, hence $c_0(s)=s$
for $s\in\mathfrak S$, of \cref{p7:gf:kill-retraction} (its proof uses only the elementary facts (B9) on $A_{\inf}$, not this theorem); and let
$\tilde c_0\colon B^+\to B^+$ be the map given by (C1) for $f=c_0$ (followed by $\mathfrak S\subset A_{\inf}$). Thus $\tilde c_0(ya)=y\,c_0(a)$ for
$y\in S_B$, $a\in A_{\inf}$.

\begin{proof}[Proof of \textup{(C4)}]
The residue map $\theta\colon B^+_{\rm dR}\to\C_p$ restricts, through $B^+\subset B^+_{\rm dR}$ (B5), to a ring map $\theta\colon B^+\to\C_p$ that
extends $\theta$ on $A_{\inf}$ (B2). Induction on $k$; $k=0$ is trivial. Let $k\ge1$ and $E^mr=\tau^kb$ with $b\in B^+$. For $j\ge1$ apply
$\varphi^j$ (which commutes with $A_{\inf}\to B^+$, (B5)) and then $\theta$: $\theta(\varphi^jE)^m\theta(\varphi^jr)=\theta(\varphi^j\tau)^k\theta(\varphi^jb)=0$,
since $\varphi^j(\tau)=\varphi^{j-1}(\mu)=[\varepsilon^{p^{j-1}}]-1\in\ker\theta$. As $\theta(\varphi^j(E))\ne0$ for $j\ge1$ (first part of
\cref{p7:gf:frame-inputs}), $\theta(\varphi^j(r))=0$ for all $j\ge1$, and (B3) gives $r=\tau r_1$ with $r_1\in A_{\inf}$. Then $\tau(E^mr_1-\tau^{k-1}b)=0$
in $B^+$, which is a domain (a subring of the field $B_{\rm dR}$, (B5)), and $\tau\ne0$; so $E^mr_1=\tau^{k-1}b$, and by induction
$\tau^{k-1}\mid r_1$, i.e.\ $\tau^k\mid r$.
\end{proof}
\begin{lemma}[\GeometryTag{HOD}\enspace Colmez's ring $B_{\max}$]\label{p7:gf:bmax}
Let $L$ be a finite extension of $\Q_p$ and $L_0$ its maximal unramified subfield.
\textup{(a)} Inside $B^+_{\rm dR}$, the ring $A_{\max}$ of \textup{(B5)} consists of the sums $\sum_{n\ge0}a_n(\xi/p)^n$ with $a_n\in A_{\inf}$ tending to $0$
$p$-adically. Hence $A_{\max}$, $B^+=A_{\max}[1/p]$ and $B_{\max}=B^+[1/t]$ are the rings $\mathbf A_{\max}$, $\mathbf B^+_{\max}$, $\mathbf B_{\max}$ of
Colmez, his element $\omega$ being our $\xi$, and our $\varphi$ and Galois actions on them are his.
\textup{(b)} Inside $B_{\rm dR}$ one has $\varphi(B_{\max})\subseteq B_{\rm cris}\subseteq B_{\max}$, where $B_{\rm cris}$ is Fontaine's ring; $\varphi$
commutes with $G_{\Q_p}$ on $B_{\max}$; $t\in B^+_{\rm cris}$, $B_{\rm cris}=B^+_{\rm cris}[1/t]$ and $\varphi(t)=pt$.
\textup{(c)} $\varphi$ is injective on $B_{\max}$, and $B_{\max}^{G_L}=L_0$.
\textup{(d)} Let $V$ be a finite-dimensional $\Q_p$-representation of $G_L$ and put $D_{\rm cris}(V)=(B_{\rm cris}\otimes_{\Q_p}V)^{G_L}$,
$D_{\max}(V)=(B_{\max}\otimes_{\Q_p}V)^{G_L}$. Then $D_{\rm cris}(V)\subseteq D_{\max}(V)$ and both have the same dimension over $L_0$. So $V$ is crystalline if
and only if $\dim_{L_0}D_{\max}(V)=\dim_{\Q_p}V$; in that case $D_{\rm cris}(V)=D_{\max}(V)$ and every $L_0$-basis of $D_{\max}(V)$ is a $B_{\max}$-basis of
$B_{\max}\otimes_{\Q_p}V$. In particular \textup{(B6)} holds.
\textup{(e)} Fontaine's ring $B$ of \cite[\S4.11]{Fontaine1982} \textup{(}built from $\bigcap_{\mathfrak a}B^+_{\mathfrak a}$, not from our $B^+$\textup{)} is contained in $B_{\rm cris}$, and for $V$ as in \textup{(d)},
$(B\otimes_{\Q_p}V)^{G_L}=D_{\rm cris}(V)$; so $V$ is crystalline in the sense of \cite[\S5.1, p.~561]{Fontaine1982} if and only if it is crystalline.
\end{lemma}
\begin{proof}
\emph{The sources.} Colmez \cite[\S III.2, p.~512]{Colmez1998} defines $\mathbf A_{\max}$ as ``le sous-anneau de $\mathbf B^+_{\rm dR}$ constitu\'e des
\'el\'ements $x$ de la forme $\sum_{n=0}^{+\infty}a_n(\frac{\omega}p)^n$, o\`u $a_n$ est une suite d'\'el\'ements de $\mathbf A_{\inf}$ tendant vers $0$'',
$\mathbf B^+_{\max}=\mathbf A_{\max}[\frac1p]$, $\mathbf B_{\max}=\mathbf B^+_{\max}[\frac1t]$, and in the same way $\mathbf A_{\rm cris}$ from the sums
$\sum a_n\omega^n/n!$, $\mathbf B^+_{\rm cris}=\mathbf A_{\rm cris}[\frac1p]$, $\mathbf B_{\rm cris}=\mathbf B^+_{\rm cris}[\frac1t]$; he states that the
actions of $\mathcal G_K$ and $\varphi$ extend by continuity to $\mathbf B_{\rm cris}$ and $\mathbf B_{\max}$, ``qui contiennent $t$ et on a $\varphi(t)=pt$'',
and that ``on a $\varphi(\mathbf B_{\max})\subset\mathbf B_{\rm cris}\subset\mathbf B_{\max}$''; and \cite[\S III.4, p.~518]{Colmez1998} that the action of
$\varphi$ on $\mathbf B_{\max}$ commutes with that of $\mathcal G_K$. These statements are recalled there without proof (Chapter~III is ``Rappels sur les
anneaux de Fontaine''). His notation \cite[\S III.1, pp.~511--512]{Colmez1998}: $\mathcal R$, $\mathbf A_{\inf}=W(\mathcal R)$, $\theta$, $v_{\mathcal R}$
are our $\cO_{\C_p}^\flat$, $A_{\inf}$, $\theta$, $v^\flat$; $\varepsilon=(1,\varepsilon^{(1)},\dots)$ with $\varepsilon^{(1)}\ne1$ and $\varepsilon_1$ its $p$-th
root, so that $\omega=([\varepsilon]-1)/([\varepsilon_1]-1)=\mu/\tau=\xi$; $t=\log[\varepsilon]$, which is $p$ times our $t=\log[\varepsilon^{1/p}]$
(\cite[\S4.9, proof of the Proposition, p.~553]{Fontaine1982}: $\log\beta=p^{-s}\log\beta^{p^s}$), so that inverting either gives the same
ring; his $K$ is any finite extension of $\Q_p$, and we take $K=\Q_p$.

(a) Let $X=\xi/p$ and let $\iota\colon A_{\max}=\widehat S_{\mathfrak a_0}\to B^+_{\rm dR}$ be Fontaine's injective map, obtained by continuity from
$A_{\inf}[X]\subset A_{\inf}[1/p]$ and continuous for the canonical topology of $B^+_{\rm dR}$ \cite[Prop.~4.7, p.~551]{Fontaine1982} (identifications of
(B5)). Every $x\in A_{\max}$ is a $p$-adically convergent sum $\sum_na_nX^n$ with $a_n\in A_{\inf}$, $a_n\to0$: write $x=\sum_kp^ky_k$ with polynomials
$y_k\in A_{\inf}[X]$ and collect the powers of $X$; the coefficient of $X^n$ is divisible by $p^k$ as soon as $n$ exceeds the degrees of
$y_0,\dots,y_{k-1}$. The partial sums $\sum_{n\le N}a_n\xi^n/p^n$ tend to $\iota(x)$ for the canonical topology, and to the sum $\sum_na_n(\xi/p)^n$ for
the topology of the valuation of $B^+_{\rm dR}$ (the $n$-th term lies in $\mathrm{Fil}^n$), which is finer than the canonical topology
\cite[\S2.8, p.~539]{Fontaine1982}; the canonical topology is separated: it is the inverse limit of the quotient topologies of the $W_K(R)/W^i_K(R)$ \cite[\S2.8, p.~539]{Fontaine1982}
(for $K=\Q_p$, his $W_K(R)$ is $A_{\inf}[1/p]$ and $W^i_K(R)=\xi^iA_{\inf}[1/p]$),
and the ideals $W^i_K(R)$ are closed \cite[Prop.~2.5, p.~538]{Fontaine1982}. So $\iota(x)=\sum_na_n(\xi/p)^n$;
conversely each such sum is $\iota(\sum_na_nX^n)$.
Colmez does not name the topology of $\mathbf A_{\inf}$ in which $a_n\to0$; in the proof of his Lemma~III.2.3 \cite[p.~513]{Colmez1998}
sequences $([a_n])$ with $v_{\mathcal R}(a_n)\to\infty$ tend to $0$, so the topology is the one defined by the ideals $(p,\xi)^k$
($\xi\equiv[\bar\xi]$ modulo $p$, $v^\flat(\bar\xi)=1$). The set is the same: if $a_n\in(p,\xi)^{k_n}$ with $k_n\to\infty$, then
$a_nX^n\in p^{k_n}A_0$ (as $p^i\xi^{k-i}X^n=p^kX^{n+k-i}$), so $\sum_na_nX^n$ converges in $A_{\max}$, its image is the sum
$\sum_na_n(\xi/p)^n$ in $B^+_{\rm dR}$ by the argument just given, and by the first part of (a) it is also a sum with coefficients
tending to $0$ $p$-adically. With $\omega=\xi$ this is Colmez's $\mathbf A_{\max}$, and $B^+$, $B_{\max}$ are his
$\mathbf B^+_{\max}$, $\mathbf B_{\max}$. Our $\varphi$ and Galois actions on $A_{\max}$ (B5) and his are both the continuous extensions, for the $p$-adic topology
of $A_{\max}$ (the topology of his norm, whose unit ball is $\mathbf A_{\max}$, \cite[\S III.2, p.~513]{Colmez1998}), of the actions on the $p$-adically dense
subring $A_{\inf}[X]$; so they agree, and they agree on $B_{\max}$ as $\varphi(t)=pt$ and $g(t)=\chi(g)t$.

(b) Fontaine's $A_{\rm cris}$ is the $p$-adic completion of the $A_{\inf}$-subalgebra $D\subset A_{\inf}[1/p]$ generated by the $\xi^m/m!$
\cite[Exp.~II, 2.3.3, p.~78]{FontaineExpII1994}; it maps injectively into $B^+_{\rm dR}$, its image being the set of sums $\sum_na_n\xi_0^n/n!$,
$a_n\in A_{\inf}$ tending to $0$ $p$-adically, for any generator $\xi_0$ of $\ker\theta$ on $A_{\inf}$ \cite[Exp.~II, 4.1.2, p.~83]{FontaineExpII1994};
and $B^+_{\rm cris}=A_{\rm cris}[1/p]$, $B_{\rm cris}=B^+_{\rm cris}[1/t]$ \cite[Exp.~II, 2.3.1, p.~78; 2.3.4, p.~79]{FontaineExpII1994}, embedded in
$B_{\rm dR}$ by \cite[Exp.~II, 4.1.3, pp.~83--84]{FontaineExpII1994}. With $\xi_0=\omega=\xi$ (B1) this is Colmez's ring. Fontaine's $\log[\varepsilon]$, which is $pt$, lies in
$A_{\rm cris}$ and $\varphi(\log[\varepsilon])=p\log[\varepsilon]$ \cite[Exp.~II, 2.3.4, pp.~78--79; 5.1.2, p.~90]{FontaineExpII1994}; so
$t\in B^+_{\rm cris}$, inverting $t$ or $\log[\varepsilon]$ gives the same ring, and $\varphi(t)=pt$.
By (a), $A_{\max}$ is the set of sums $\sum_na_n(\xi/p)^n$, $a_n\in A_{\inf}$ tending to $0$ $p$-adically. As
$p^n/n!\in\Z_p$, $\sum_na_n\xi^n/n!=\sum_n(p^na_n/n!)(\xi/p)^n$; so $A_{\rm cris}\subseteq A_{\max}$, $B^+_{\rm cris}\subseteq B^+$ and
$B_{\rm cris}\subseteq B_{\max}$. Next, $\varphi(\xi)\equiv\xi^p$ modulo $pA_{\inf}$, so $Y=\varphi(X)=\varphi(\xi)/p=(p-1)!\,\xi^p/p!+c$ with
$c\in A_{\inf}$, and $Y\in D$. Let $x=\sum_na_nX^n\in A_{\max}$ as in (a), and $s_N=\sum_{n\le N}\varphi(a_n)Y^n\in D$. As $\varphi$ is a ring
endomorphism of $A_{\max}$, $\varphi(x)-s_N\in p^{m_N}A_{\max}$ with $m_N\to\infty$; the series $\sum_n\varphi(a_n)Y^n$ converges in the
$p$-adically complete $A_{\rm cris}$ to some $y$ with $y-s_N\in p^{m_N}A_{\rm cris}\subseteq p^{m_N}A_{\max}$. So
$\varphi(x)-y\in\bigcap_mp^mA_{\max}=0$ (\cref{p7:gf:amax}(c)): $\varphi(A_{\max})\subseteq A_{\rm cris}$, and $\varphi(B_{\max})\subseteq B_{\rm cris}$
as $\varphi(t)=pt$. Fontaine \cite[Exp.~II, 4.1.4, p.~84]{FontaineExpII1994}, in the notation of his paper of 1982 (rings
$B_{\mathfrak a}=\widehat S_{\mathfrak a}[1/p,1/t]$, with $B_{\mathfrak a_0}=B_{\max}$ by (B5)), and Colmez \cite[\S III.2, p.~512]{Colmez1998}
state these inclusions without proof (Fontaine as ``$B_{\mathfrak a_0^p}\subset B_{\rm cris}\subset B_{\mathfrak a_0^{p-1}}$'' and
``$\varphi(B_{\mathfrak a})=B_{\mathfrak a^p}$''). Finally, each $g\in G_{\Q_p}$ commutes with $\varphi$ on $A_{\inf}=W(\cO_{\C_p}^\flat)$
(functoriality of Witt vectors), hence on $A_0=A_{\inf}[X]$; both preserve $A_0$ ($g(\xi)\in\ker\theta=\xi A_{\inf}$, $Y\in A_0$) and so are
$p$-adically continuous ring endomorphisms of $A_0$; they therefore commute on the completion $A_{\max}$, and on $B_{\max}$. Colmez states this
commutation \cite[\S III.4, p.~518]{Colmez1998}.

(c) Injectivity is shown in Fontaine's setting: with the identifications of (B5), $\varphi$ on $A_{\max}=\widehat S_{\mathfrak a_0}$ is the composite of the
bijection $\widehat S_{\mathfrak a_0}\to\widehat S_{\mathfrak a_0^p}$ induced by Frobenius \cite[\S4.11~a), p.~554]{Fontaine1982} and the injection
$\widehat S_{\mathfrak a_0^p}\hookrightarrow\widehat S_{\mathfrak a_0}$ of \cite[Prop.~4.4, p.~550]{Fontaine1982}; so it is injective on $A_{\max}$, on
$B^+=A_{\max}[1/p]$, and on $B_{\max}=B^+[1/t]$ because $\varphi(t)=pt$. The field $L_0=W(k_L)[1/p]$ ($k_L$ the residue field of $L$) lies in
$W(\overline{\mathbb F}_p)[1/p]\subset A_{\inf}[1/p]\subset B_{\max}$ \cite[Exp.~III, Lemme~5.1.3~i), p.~155]{Fontaine1994}, is fixed by $G_L$, and $\varphi$ acts
on it as the Frobenius $\sigma$, which is bijective. Let $x\in B_{\max}^{G_L}$. As $\varphi$ commutes with $G_L$ (b), $\varphi(x)\in B_{\rm cris}^{G_L}$, which is
$L_0$ by \cite[Exp.~III, Prop.~5.1.2~i), p.~155]{Fontaine1994} (``$(B_{\rm cris})^G=(B_{\rm st})^G=K_0$'', applied with $L$ in place of $K$). So
$\varphi(x)=\varphi(y)$ with $y=\sigma^{-1}(\varphi(x))\in L_0$, and $x=y$ by injectivity.

(d) $D_{\rm cris}(V)\subseteq D_{\max}(V)$ by (b); both are $L_0$-vector spaces by (c). Choose a $\Q_p$-basis of $V$; then $\varphi\otimes1$ acts on
$B_{\max}\otimes_{\Q_p}V=B_{\max}^{\dim V}$ coordinatewise, so it is injective (c), it commutes with $G_L$ (b), and it maps $B_{\max}\otimes V$ into
$B_{\rm cris}\otimes V$ (b). Hence $\varphi\otimes1$ maps $D_{\max}(V)$ injectively into $D_{\rm cris}(V)$, and it is $\sigma$-semilinear over $L_0$; as $\sigma$ is
an automorphism of $L_0$, its image is an $L_0$-subspace of the same dimension. Since $B_{\rm cris}$ is $G_L$-regular with $B_{\rm cris}^{G_L}=L_0$
\cite[Exp.~III, Prop.~5.1.2, p.~155]{Fontaine1994}, $\dim_{L_0}D_{\rm cris}(V)\le\dim_{\Q_p}V$ \cite[Exp.~III, Prop.~1.4.2~i), p.~123]{Fontaine1994}; so
$\dim D_{\max}(V)\le\dim D_{\rm cris}(V)\le\dim D_{\max}(V)<\infty$. By definition $V$ is crystalline if it is $B_{\rm cris}$-admissible
\cite[Exp.~III, 5.1.4, p.~156]{Fontaine1994}, i.e.\ \cite[Exp.~III, D\'ef.~1.5.1, p.~124]{Fontaine1994} if $\dim_{L_0}D_{\rm cris}(V)=\dim_{\Q_p}V$, and
then the map $B_{\rm cris}\otimes_{L_0}D_{\rm cris}(V)\to B_{\rm cris}\otimes_{\Q_p}V$ is an isomorphism \cite[Exp.~III, Prop.~1.4.2~ii), p.~123]{Fontaine1994}.
This gives the equivalence. If $V$ is crystalline, $D_{\rm cris}(V)=D_{\max}(V)$ (an inclusion of spaces of the same finite dimension), so an $L_0$-basis
$d_1,\dots,d_r$ of $D_{\max}(V)$ is a $B_{\rm cris}$-basis of $B_{\rm cris}\otimes V$, hence, extending scalars, a $B_{\max}$-basis of
$B_{\max}\otimes V=B_{\max}\otimes_{B_{\rm cris}}(B_{\rm cris}\otimes V)$.
(e) Write $B^+_F=\bigcap_{\mathfrak a}B^+_{\mathfrak a}$ for Fontaine's ring \cite[\S4.11, p.~553]{Fontaine1982} (not our $B^+$), so that his
$B=B^+_F[1/t]$ (p.~554); the intersection runs over the non-zero proper ideals (for $\mathfrak a=0$, $B^+_{\mathfrak a}=W(R)[1/p]$ does not
contain $t$). Every such $\mathfrak a$ contains $\mathfrak a_0^{p^n}=\{x:v^\flat(x)\ge p^n\}$ for large $n$, so
$B^+_{\mathfrak a_0^{p^n}}\subseteq B^+_{\mathfrak a}$ \cite[Prop.~4.4, p.~550]{Fontaine1982} and $B^+_F=\bigcap_nB^+_{\mathfrak a_0^{p^n}}=\bigcap_n\varphi^n(B^+)$
\cite[\S4.11~a), p.~554]{Fontaine1982}. By (b), $B^+_F\subseteq\varphi(B^+)\subseteq B^+_{\rm cris}$, so $B\subseteq B_{\rm cris}$ and
$(B\otimes V)^{G_L}\subseteq D_{\rm cris}(V)$. Conversely, $\varphi\otimes1$ maps the finite-dimensional $L_0$-space $D_{\rm cris}(V)$ into itself,
injectively and $\sigma$-semilinearly (as in (d)), hence bijectively. Choose $k$ such that $t^k$ times the coordinates (in a $\Q_p$-basis of $V$)
of an $L_0$-basis of $D_{\rm cris}(V)$ lie in $B^+_{\rm cris}$; then the coordinates of every element of $D_{\rm cris}(V)$ lie in $t^{-k}B^+_{\rm cris}$.
For $d\in D_{\rm cris}(V)$ and $n\ge0$ write $d=(\varphi\otimes1)^n(d_n)$, $d_n\in D_{\rm cris}(V)$; a coordinate $x$ of $d$ is $\varphi^n(x_n)$ with
$t^kx_n\in B^+_{\rm cris}$, so $t^kx=p^{-nk}\varphi^n(t^kx_n)\in\varphi^n(B^+_{\rm cris})\subseteq\varphi^n(B^+)$. Hence $t^kx\in B^+_F$ and $x\in B$:
$(B\otimes V)^{G_L}=D_{\rm cris}(V)$, and Fontaine's condition $\dim_{L_0}(B\otimes V)^{G_L}=\dim_{\Q_p}V$ \cite[\S5.1, p.~561]{Fontaine1982}
is the condition of (d). Fontaine states $B=\bigcap_n\varphi^n(B_{\rm cris})$ without proof \cite[Exp.~II, 4.1.4, p.~84]{FontaineExpII1994}; it is not used.

For (B6) take $L=K'$, so $G_L=\Gamma'$ (Ch2) and $L_0=W[1/p]=K'_0$ ($K'/W[1/p]$ is totally ramified), and $V=T[1/p]$. Write
$d_k=\sum_jP_{jk}(1\otimes e_j)$ with $P\in M_r(B_{\max})$; $P$ is invertible because the $d_k$ and the $1\otimes e_j$ are $B_{\max}$-bases. For
$\gamma\in\Gamma'$, $d_k=\gamma d_k=\sum_j\gamma(P_{jk})\sum_iR(\gamma)_{ij}(1\otimes e_i)$, i.e.\ $R(\gamma)\gamma(P)=P$.
\end{proof}
\begin{remark}
(1) Colmez states the inclusions of (b) and the independence of the notion of crystalline representation from the choice between
$\mathbf B_{\rm cris}$ and $\mathbf B_{\max}$ (``utiliser $\mathbf B_{\max}$ au lieu de $\mathbf B_{\rm cris}$ pour d\'efinir $D_{\rm cris}(V)$ ne change rien
au r\'esultat'', \cite[\S III.4, p.~518]{Colmez1998}) in his section of recollections. (2) What is added here: the identification of his ring with the
completion $\widehat S_{\mathfrak a_0}$ of Fontaine's paper of 1982 used in (B5), proofs of the inclusions of (b) and of (e), which both sources state without proof, and the short argument (d),
which is the one his remark on $\varphi(\mathbf B_{\max})$ suggests. (3) (d) is proved here and used for (B6) and for the inertia criterion in the proof of \cref{thm:p7l-tame}; (e) is used for base item (LT)(c)
of \cref{p7:gf:LA-crys}.
\end{remark}
 
\begin{proof}[Proof of \textup{(C3)}]
By \cref{p7:gf:bmax}(c) with $L=K'$ (so $G_L=\Gamma'$ by (Ch2)), $B_{\max}^{\Gamma'}=K'_0$, the fraction field of the Witt vectors of the residue
field of $K'$; as $K'/W[1/p]$ is totally ramified (definition of a Kummer chart), $K'_0=W[1/p]$. Finally $W[1/p]\subseteq S_B$, as
$W\subset\mathfrak S\subset S_B$ and $p$ is inverted in $S_B$.
\end{proof}

\subsubsection*{Proof of the inputs \textup{(C1)}, \textup{(C2)}, and further chart facts}
\emph{Idea.} Every $\mathfrak S$-linear map of $A_{\inf}$ preserves the ideals $(p,E)^d=(p,\xi)^d$, which are exactly the elements of $A_{\inf}$
divisible by $p^d$ in $A_{\inf}[\xi/p]$; so it extends $p$-adically to $A_{\max}$ and to $B^+$, and the extension commutes with multiplication by
$\mathfrak S[E/p]$, hence, by a limit argument, by $S_B$. This is (C1). For (C2) the only further point is that the constants of $K'$ are not in
$S_B$: they are approximated modulo $\xi^n$ by quotients of polynomials in $z$ (Newton's method in $B^+_{\rm dR}$, using that $K'/W[1/p]$ is
separable). The facts (Z1), (Z2) come from a division with remainder in $A_{\max}$ by $\xi/p-b$, which turns divisibility by $p$ into
divisibility by an element $\nu$ with $\xi\in(p,\nu)$, applied to $\nu=z$, $\tau$, $\xi$.

\emph{Conventions.} $v_p$ is the valuation of $\C_p$ with $v_p(p)=1$; $\cO_{\C_p}$ its ring of integers. (B8), (B9) are the base items stated in the
conventions of the proof of \cref{lem:p7l-killers}. $A_0=A_{\inf}[\xi/p]\subset
A_{\inf}[1/p]$; by \textup{(B5)} and its proof, $A_0\cong A_{\inf}[X]/(pX-\xi)$, $A_{\max}$ is the $p$-adic completion of $A_0$, and
$A_0\subset A_{\max}\subset B^+=A_{\max}[1/p]\subset B^+_{\rm dR}$ (all injective; the composite $A_0\to B^+_{\rm dR}$ is the inclusion
$A_0\subset A_{\inf}[1/p]\subset B^+_{\rm dR}$, as Fontaine's map of \cite[Prop.~4.7, p.~551]{Fontaine1982} is obtained ``par passage aux
compl\'etions'' from that inclusion). We write $X=\xi/p\in A_0$, and $\theta\colon B^+\to\C_p$ for the restriction of the residue map of
$B^+_{\rm dR}$ (B2); it extends $\theta$ on $A_{\inf}$, is Galois-equivariant (B8), read for $G_{\Q_p}$, and $\theta(X)=0$ since $p\theta(X)=\theta(\xi)=0$. By
\cite[\S2.8, p.~539]{Fontaine1982}, $B^+_{\rm dR}$ is the completion $\varprojlim_iA_{\inf}[1/p]/(\ker\theta)^i$ and $\ker\theta=\xi A_{\inf}[1/p]$ (B1),
so \emph{$\xi$ is a uniformiser of $B^+_{\rm dR}$} and $\mathrm{Fil}^n=\xi^nB^+_{\rm dR}$ for $n\ge0$. The definition of $S_B$ (``the $p$-adic closure of $\mathfrak S[E/p]$ with $p$ inverted'') reads:
\emph{$y\in B^+$ lies in $S_B$ if and only if for some $m\ge0$ and every $n\ge0$ there are $s_n\in\mathfrak S[E/p]$ and
$w_n\in A_{\max}$ with $p^my=s_n+p^nw_n$.} Since $E/p=u^{-1}X\in A_0$ ($E=u^{-1}\xi$, \cref{p7:gf:kill-chart}(a)), $\mathfrak S[E/p]\subset A_{\max}$,
so $p^my\in A_{\max}$ for $y\in S_B$; and $S_B$ is a ring containing $\mathfrak S[1/p]$ (if $p^my=s+p^nw$, $p^{m'}y'=s'+p^nw'$, then
$p^{m+m'}yy'=ss'+p^n(sw'+s'w+p^nww')$).

\begin{lemma}[\GeometryTag{HOD}\enspace The rings $A_{\inf}$, $A_0$, $A_{\max}$, $B^+$]\label{p7:gf:amax}
\textup{(a)} $p$ is a prime element of $A_{\inf}$, and $A_{\inf}$ is $p$-adically separated and complete.
\textup{(b)} For $d\ge0$: $A_{\inf}\cap p^dA_0=(p,\xi)^d$ \textup{(}ideal of $A_{\inf}$\textup{)}.
\textup{(c)} $A_{\max}$ has no $p$-torsion, is $p$-adically separated and complete, and $A_0\cap p^nA_{\max}=p^nA_0$, $A_{\max}=A_0+p^nA_{\max}$.
\textup{(d)} \emph{(Division.)} Let $\nu,b,g\in A_{\inf}$ with $\xi-pb=\nu g$. For every $y\in A_{\max}$ there are $a\in A_{\inf}$, $x\in A_{\max}$
with $py=a+\nu x$. In particular \textup{(}$\nu=\tau$, $b=1$; then $\nu=\xi$, $b=0$\textup{)}: for every $y\in B^+$ there are $m\ge0$, $a\in A_{\inf}$
and $w\in A_{\max}$ with $p^my=a+\mu w$.
\textup{(e)} If in \textup{(d)} moreover $p\nmid\nu$, then $A_{\inf}\cap\nu B^+=\nu A_{\inf}$.
\textup{(f)} $\theta(A_{\max})\subseteq\cO_{\C_p}$. For $y\in B^+$: $\theta(y)=0$ if and only if $\xi\mid y$ in $B^+$; and $B^+\cap\xi^nB^+_{\rm dR}=\xi^nB^+$.
\textup{(g)} If $y\in B^+$ and $\theta(\varphi^j(y))=0$ for all $j\ge1$, then $\tau\mid y$ in $B^+$.
\end{lemma}
\begin{proof}
(a) By \cite[\S2.3, p.~536]{Fontaine1982} (with $A=\Z_p$, $\pi=p$) every element of $A_{\inf}=W(\cO_{\C_p}^\flat)$ is uniquely
$\sum_{n\ge0}p^n[u_n]$, $u_n\in\cO_{\C_p}^\flat$. Hence $p^NA_{\inf}$ consists of the elements with $u_0=\dots=u_{N-1}=0$, and
$x\equiv x'$ modulo $p^N$ if and only if their first $N$ digits agree (write $x=\sum_{n<N}p^n[u_n]+p^Nx_1$); so $A_{\inf}$ is $p$-adically
separated and complete. $A_{\inf}/p=\cO_{\C_p}^\flat$ is a domain (a valuation ring), so $p$ is prime.
(b) $p^i\xi^{d-i}=p^dX^{d-i}$ gives $\supseteq$. Conversely let $a=p^d\sum_{k=0}^Nc_kX^k\in A_{\inf}$, $c_k\in A_{\inf}$. The terms with $k\le d$
are $c_kp^{d-k}\xi^k\in(p,\xi)^d$. The rest $a'=\xi^{d+1}\beta$ with $\beta=\sum_{k>d}c_k\xi^{k-d-1}p^{d-k}\in A_{\inf}[1/p]$ lies in $A_{\inf}$;
choose $m$ with $\beta'=p^m\beta\in A_{\inf}$. Then $\xi^{d+1}\beta'\in p^mA_{\inf}$; as $p$ is prime and $p\nmid\xi$ (the image of $\xi$ in
$\cO_{\C_p}^\flat$ is $(\varepsilon^{1/p}-1)^{p-1}\ne0$), $p^m\mid\beta'$, so $\beta\in A_{\inf}$ and $a'\in\xi^{d+1}A_{\inf}\subseteq(p,\xi)^d$.
(c) $A_{\max}=\varprojlim A_0/p^nA_0$ with $A_0$ $p$-torsion free (a subring of $A_{\inf}[1/p]$). If $x=(x_k)_k\in A_{\max}$ has $x_n=0$, lift
$x_k$ ($k\ge n$) to $\hat x_k\in A_0$; then $\hat x_k\in p^nA_0$, say $\hat x_k=p^n\hat y_k$, and $\hat y_k$ is well defined modulo
$p^{k-n}$ and compatible in $k$, so $x=p^ny$ with $y=(\hat y_{k+n}\bmod p^k)_k$. Hence $p^nA_{\max}=\ker(A_{\max}\to A_0/p^nA_0)$, which
gives $A_{\max}=A_0+p^nA_{\max}$, $A_0\cap p^nA_{\max}=p^nA_0$ and $\bigcap_np^nA_{\max}=0$. If $px=0$, then $p\hat x_{k+1}\in p^{k+1}A_0$,
so $\hat x_{k+1}\in p^kA_0$ and $x_k=0$ for all $k$. Completeness holds for the inverse limit by construction.
(d) Since $A_{\max}=A_0+pA_{\max}$ and $A_0$ is generated by $X$ over $A_{\inf}$, $y=P(X)+py_1$ with $P\in A_{\inf}[X]$, $y_1\in A_{\max}$;
and $P(X)=P(b)+(X-b)Q(X)$ with $Q\in A_{\inf}[X]$. So $y=c_0+(X-b)w_0+py_1$ with $c_0\in A_{\inf}$, $w_0\in A_{\max}$. Repeating with $y_1$,
$y_2,\dots$: $y=\sum_{i<n}p^ic_i+(X-b)\sum_{i<n}p^iw_i+p^ny_n$. By (a) and (c), $c=\sum_ip^ic_i\in A_{\inf}$ and $w=\sum_ip^iw_i\in A_{\max}$
exist, and $y-c-(X-b)w\in\bigcap_np^nA_{\max}=0$. Multiply by $p$: $py=pc+(\xi-pb)w=pc+\nu gw$; take $a=pc$, $x=gw$. For the second
sentence: $\tau\mid\xi-p$, since $\xi-p=\sum_{i<p}([\varepsilon^{1/p}]^i-1)$ and $[\varepsilon^{1/p}]-1=\tau$ divides each term. Given $y\in B^+$,
take $m_0$ with $y_0=p^{m_0}y\in A_{\max}$; then $py_0=a_1+\tau x_1$ and $px_1=a_2+\xi x_2$, so
$p^{m_0+2}y=(pa_1+\tau a_2)+\tau\xi x_2$, and $\tau\xi=\mu$.
(e) Let $a\in A_{\inf}$, $a=\nu\beta$ with $\beta\in B^+$; choose $k$ with $\beta'=p^k\beta\in A_{\max}$, so $p^ka=\nu\beta'$ in $A_{\max}$.
Fix $n\ge1$. The ring map $A_{\inf}[X]\to A_{\inf}/(\nu,p^n)$, $X\mapsto b$, kills $pX-\xi$ (as $pb-\xi=-\nu g$), hence factors through
$A_0$; it kills $p^nA_0$, hence factors through $A_0/p^nA_0=A_{\max}/p^nA_{\max}$ (c), giving a ring map $\psi_n\colon A_{\max}\to
A_{\inf}/(\nu,p^n)$ that is the projection on $A_{\inf}$. Applying $\psi_n$ to $p^ka=\nu\beta'$: $p^ka\in(\nu,p^n)$, say
$p^ka=\nu c_n+p^nd_n$. Then $\nu(c_{n+1}-c_n)=p^n(d_n-pd_{n+1})$; since $p$ is prime and $p\nmid\nu$, $p^n\mid c_{n+1}-c_n$ (cancel one $p$
at a time in the domain $A_{\inf}$). By (a), $c_n\to c$, and $p^ka-\nu c=\nu(c_n-c)+p^nd_n\in p^nA_{\inf}$ for all $n$; so $p^ka=\nu c$.
As $p\nmid\nu$, $p^k\mid c$, and $a=\nu(c/p^k)\in\nu A_{\inf}$.
(f) Let $x\in A_{\max}$ with $c=\theta(x)$, and suppose $v_p(c)<0$. Choose $k\ge1$ with $kv_p(c)\le-1$ and $o\in\cO_{\C_p}$ with
$v_p(o)=-1-kv_p(c)$ (the value group of $\C_p$ is $\Q$); then $oc^k=w/p$ with $w\in\cO_{\C_p}^\times$. By (B1) there are $a_1,a_2\in A_{\inf}$
with $\theta(a_1)=o$, $\theta(a_2)=-w^{-1}$. The element $1+pa_1a_2x^k$ is a unit of $A_{\max}$ ($A_{\max}$ is $p$-adically complete, (c)), but
$\theta(1+pa_1a_2x^k)=1+p\cdot o c^k\cdot(-w^{-1})=0$, a contradiction. So $\theta(A_{\max})\subseteq\cO_{\C_p}$.
If $\xi\mid y$ then $\theta(y)=0$. Conversely let $\theta(y)=0$ and write $p^my=a+\mu w$ by (d). As $\theta(\mu)=\theta([\varepsilon])-1=0$,
$\theta(a)=0$, so $\xi\mid a$ in $A_{\inf}$ (B1); also $\xi\mid\mu$. Hence $\xi\mid p^my$ in $B^+$, and $p$ is a unit of $B^+$. Finally, if
$y\in B^+\cap\xi^nB^+_{\rm dR}$ with $n\ge1$, then $\theta(y)=0$, so $y=\xi y_1$ with $y_1\in B^+$, and $y_1\in\xi^{n-1}B^+_{\rm dR}$ because $B^+_{\rm dR}$
is a domain; induction on $n$.
(g) Write $p^my=a+\mu w$ by (d). For $j\ge1$, $\varphi^j$ preserves $A_{\max}$ and extends $\varphi$ on $A_{\inf}$ (B5), and
$\theta(\varphi^j(\mu))=\theta([\varepsilon]^{p^j})-1=0$; so $\theta(\varphi^j(a))=p^m\theta(\varphi^j(y))-\theta(\varphi^j\mu)\theta(\varphi^jw)=0$ for
all $j\ge1$, and (B3) gives $\tau\mid a$. As $\tau\mid\mu=\tau\xi$, $\tau\mid p^my$ in $B^+$, hence $\tau\mid y$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\GeometryTag{HOD}\enspace Extension of $\mathfrak S$-linear maps]\label{p7:gf:ext}
Let $f\colon A_{\inf}\to A_{\inf}$ be $\mathfrak S$-linear. There is a $\Q_p$-linear map $\tilde f\colon B^+\to B^+$ with
\textup{(i)} $\tilde f(a)=f(a)$ for $a\in A_{\inf}$; \textup{(ii)} $\tilde f(A_{\max})\subseteq A_{\max}$; \textup{(iii)} $\tilde f(yx)=y\tilde f(x)$ for all
$y\in S_B$, $x\in B^+$. In particular $\tilde f(\xi^nB^+)\subseteq\xi^nB^+$ for $n\ge0$, and \textup{(C1)} of \cref{p7:gf:frame-inputs} holds.
\end{lemma}
\begin{proof}
\emph{Step 1: $f((p,\xi)^d)\subseteq(p,\xi)^d$.} As $\xi=uE$ with $u$ a unit (\cref{p7:gf:kill-chart}(a)), $(p,\xi)^d=(p,E)^d$ is generated by
the $p^iE^{d-i}\in\mathfrak S$, and $f(\sum_ip^iE^{d-i}a_i)=\sum_ip^iE^{d-i}f(a_i)$.
\emph{Step 2: on $A_0$.} For $y\in A_0$ choose $d$ with $p^dy\in A_{\inf}$ and put $f_0(y)=p^{-d}f(p^dy)\in A_{\inf}[1/p]$; this does not depend on
$d$, since $f(p^{d+1}y)=pf(p^dy)$. By \cref{p7:gf:amax}(b) and Step 1, $p^dy\in A_{\inf}\cap p^dA_0=(p,\xi)^d$, so $f(p^dy)\in(p,\xi)^d\subseteq
p^dA_0$ and $f_0(y)\in A_0$. The map $f_0\colon A_0\to A_0$ is additive, commutes with multiplication by $p$ and by every $s\in\mathfrak S$
($f_0(sy)=p^{-d}f(s\,p^dy)=sf_0(y)$), and equals $f$ on $A_{\inf}$.
\emph{Step 3: on $A_{\max}$ and $B^+$.} As $f_0(p^nA_0)\subseteq p^nA_0$, $f_0$ induces compatible maps of the $A_0/p^nA_0$, hence an additive map
$f_{\max}$ of $A_{\max}=\varprojlim A_0/p^nA_0$ that commutes with $p$ and with $\mathfrak S$ and extends $f_0$. Since $A_{\max}$ has no
$p$-torsion (\cref{p7:gf:amax}(c)), $\tilde f(p^{-k}x)=p^{-k}f_{\max}(x)$ ($x\in A_{\max}$) is well defined on $B^+$; it is $\Q_p$-linear and
$\mathfrak S$-linear, and satisfies (i), (ii).
\emph{Step 4: (iii).} $\tilde f$ commutes with multiplication by $\mathfrak S$ and by $p^{-1}$, hence by $E/p$, hence by every element of the ring
$\mathfrak S[E/p]$. Let $y\in S_B$, with $m$ and $p^my=s_n+p^nw_n$ as in the conventions, and let $x\in A_{\max}$. Then
\[
\tilde f(p^myx)-p^my\tilde f(x)=\bigl(\tilde f(s_nx)-s_n\tilde f(x)\bigr)+p^n\bigl(\tilde f(w_nx)-w_n\tilde f(x)\bigr)=p^n\bigl(\tilde f(w_nx)-w_n\tilde f(x)\bigr),
\]
which lies in $p^nA_{\max}$ by (ii). This holds for every $n$, so the left side is $0$ (\cref{p7:gf:amax}(c)), and dividing by $p^m$ gives
$\tilde f(yx)=y\tilde f(x)$; for $x\in B^+$ write $x=p^{-k}x'$ with $x'\in A_{\max}$. Finally $\xi^n=E^nu^n$ with $E\in\mathfrak S\subset S_B$, so
$\tilde f(\xi^nx)=E^n\tilde f(u^nx)\in\xi^nB^+$; and (C1) is (iii) with $x=a\in A_{\inf}$, together with (i).
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Elements of $S_B$]\label{p7:gf:SB}
\textup{(a)} $\theta(S_B)\subseteq K'$, where $K'=W[1/p](\pi)\subset\overline{\Q}_p$, $\pi=\theta(z)$.
\textup{(b)} Let $\varrho\colon A_{\inf}\to\mathfrak S$ be the retraction of \cref{p7:gf:kill-retraction} \textup{(}$\varrho(1)=1$\textup{)}, viewed as a map
to $A_{\inf}$, and $\tilde\varrho$ its extension \textup{(}\cref{p7:gf:ext}\textup{)}. Then $\tilde\varrho(B^+)\subseteq S_B$ and $\tilde\varrho(\sigma)=\sigma$ for
$\sigma\in S_B$.
\textup{(c)} For every $\sigma\in S_B$ there are $N\ge0$, $w\in W$ and $x\in S_B$ with $p^N\sigma=w+zx$.
\textup{(d)} $\bigcap_nz^nB^+=0$.
\end{lemma}
\begin{proof}
(a) $A_{\inf}$ is $(p,z)$-adically complete (B9) and $\theta((p,z)^n)\subseteq\pi^n\cO_{\C_p}$ ($v_p(\pi)>0$), so for $s=\sum_kw_kz^k\in\mathfrak S$,
$\theta(s)=\sum_k\theta(w_k)\pi^k$, a convergent series in the closed subring $\cO_{K'}$ of $\cO_{\C_p}$ (the $\theta(w_k)$ lie in $W\subset\cO_{K'}$, the
chart's identification). With $\theta(E/p)=0$ this gives $\theta(\mathfrak S[E/p])\subseteq\cO_{K'}$. If $\sigma\in S_B$, then
$\theta(p^m\sigma)=\theta(s_n)+p^n\theta(w_n)\in\cO_{K'}+p^n\cO_{\C_p}$ for every $n$ (\cref{p7:gf:amax}(f)), so $\theta(p^m\sigma)$ lies in the closure
$\cO_{K'}$ of $\cO_{K'}$.
(b) $\tilde\varrho(\sigma)=\tilde\varrho(\sigma\cdot1)=\sigma\varrho(1)=\sigma$ by \cref{p7:gf:ext}(iii),(i). Let $x\in A_{\max}$ and $n\ge0$. By
\cref{p7:gf:amax}(c), $x=P(X)+p^nw$ with $P=\sum_ka_kX^k\in A_{\inf}[X]$, $w\in A_{\max}$. As $X=u\cdot E/p$ and $(E/p)^k\in\mathfrak S[E/p]\subset S_B$,
\cref{p7:gf:ext} gives $\tilde\varrho(x)=\sum_k\varrho(u^ka_k)(E/p)^k+p^n\tilde\varrho(w)$, an element of $\mathfrak S[E/p]$ plus $p^n$ times an element of
$A_{\max}$. This holds for every $n$, so $\tilde\varrho(x)\in S_B$ (with $m=0$); and $\tilde\varrho(p^{-k}x)=p^{-k}\tilde\varrho(x)\in S_B$.
(c) Choose $m$ with $b=p^m\sigma\in A_{\max}$. As $\xi=uE=u(z^eA+p)$, we have $\xi-pu=z\cdot uz^{e-1}A$, so \cref{p7:gf:amax}(d) with $\nu=z$ gives
$pb=a+zx_1$, $a\in A_{\inf}$, $x_1\in A_{\max}$. Apply $\tilde\varrho$: by (b), $\tilde\varrho(p^{m+1}\sigma)=p^{m+1}\sigma$; and
$\tilde\varrho(a+zx_1)=\varrho(a)+z\tilde\varrho(x_1)$ (\cref{p7:gf:ext}). Write $\varrho(a)=w+zs'$ with $w\in W$, $s'\in\mathfrak S$. Then
$p^{m+1}\sigma=w+z(s'+\tilde\varrho(x_1))$ with $s'+\tilde\varrho(x_1)\in S_B$ by (b); take $N=m+1$.
(d) By \cref{p7:gf:amax}(c) and $A_0\cong A_{\inf}[X]/(pX-\xi)$, $A_{\max}/p=A_0/p=A_{\inf}[X]/(p,\xi)=\bar A[X]$ with $\bar A=A_{\inf}/(p,\xi)\ne0$.
Put $f=u^{-1}X-1\in A_0$; then $pf=E-p=z^eA$, so $z^e=pA^{-1}f$, and the image $\bar f$ of $f$ in $\bar A[X]$ has degree $1$ and unit leading coefficient.
Hence for $b\in A_{\max}$ and $s,N\ge0$: $f^Nb\in p^sA_{\max}$ implies $b\in p^sA_{\max}$ (for $s=1$: $\bar f^N\bar b=0$ forces $\bar b=0$; then use that
$A_{\max}$ has no $p$-torsion). Suppose $0\ne y\in\bigcap_nz^nB^+$; by \cref{p7:gf:amax}(c) there is $k\in\Z$ with $c=p^ky\in A_{\max}\smallsetminus
pA_{\max}$. For $N\ge0$ write $y=z^{eN}\beta$ with $\beta\in B^+$ and choose $j\ge0$ with $b=p^jA^{-N}p^k\beta\in A_{\max}$; then
$p^jc=p^Nf^Nb$. If $N>j$, then $c\in pA_{\max}$, which is excluded; so $N\le j$, $f^Nb\in p^{j-N}A_{\max}$, hence $b=p^{j-N}b'$ with $b'\in A_{\max}$ and
$c=f^Nb'$. Then $\bar c=\bar f^N\bar b'$ is a non-zero polynomial divisible by a polynomial of degree $N$ with unit leading coefficient, so
$\deg\bar c\ge N$. For $N>\deg\bar c$ this is a contradiction.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Galois elements on $S_B$; divisibility; the facts (Z1), (Z2)]\label{p7:gf:Zfacts}
\textup{(a)} Let $g\in G_{\Q_p}$ fix $W$ pointwise with $g(z)\in zA_{\inf}$. Then $g\sigma-\sigma\in zB^+$ for every $\sigma\in S_B$. If $g$ also fixes
$\theta(z)$, then $g(z)\in zA_{\inf}$ holds automatically and $g\sigma-\sigma\in z\tau B^+$ for every $\sigma\in S_B$.
\textup{(b)} Let $r\in A_{\inf}$ and $m\ge0$. If $E^mr\in zB^+$, then $z\mid r$ in $A_{\inf}$. If $E^mr\in z\tau B^+$, then $z\tau\mid r$ in $A_{\inf}$.
\textup{(c)} Let $a\in A_{\inf}$ and $n\ge0$. If $a\in\tau z^nB^+$, then $a\in\tau z^nA_{\inf}$.
In particular \textup{(Z1)} and \textup{(Z2)} stated after \cref{p7:gf:kill-galois} hold, \textup{(Z1)} for every element of $\Gamma'$.
\end{lemma}
\begin{proof}
(a) By \cref{p7:gf:SB}(c), $p^N\sigma=w+zx$ with $w\in W$, $x\in B^+$. Galois elements act on $B^+$ by ring automorphisms extending their action on
$A_{\inf}$ (B5), and $g(w)=w$, so $g(p^N\sigma)-p^N\sigma=g(z)g(x)-zx$, where $g(z)=zc$ with $c\in A_{\inf}$, so this is $z(cg(x)-x)$; as $p$ is a unit of $B^+$,
$g\sigma-\sigma\in zB^+$. If $g$ fixes $\pi=\theta(z)$, it permutes the $p^n$-th roots of $\pi$, so $g(\pi^\flat)=\eta\pi^\flat$ with $\eta$ a compatible
system of $p$-power roots of unity, a unit of $\cO_{\C_p}^\flat$; hence $g(z)=[g(\pi^\flat)]=[\eta]z\in zA_{\inf}$. Write $g\sigma-\sigma=zq$,
$q\in B^+$. For $j\ge1$, $\varphi^j(\sigma)\in S_B$ (first part of \cref{p7:gf:frame-inputs}), so $\theta(\varphi^j\sigma)\in K'$ by
\cref{p7:gf:SB}(a). Now $g$ fixes $K'$ pointwise: it fixes $\pi$, and it fixes $\theta(W)$ since $g(\theta(w))=\theta(g(w))=\theta(w)$ (B8). As $g$
commutes with $\varphi$ (B5), $\theta(\varphi^j(zq))=\theta(g\varphi^j\sigma)-\theta(\varphi^j\sigma)=g\theta(\varphi^j\sigma)-\theta(\varphi^j\sigma)=0$.
But $\theta(\varphi^j(z))=\pi^{p^j}\ne0$, and $\C_p$ is a field, so $\theta(\varphi^j(q))=0$ for all $j\ge1$, and $\tau\mid q$ in $B^+$ by
\cref{p7:gf:amax}(g).
(b) $E=u^{-1}\xi$ is a prime element of $A_{\inf}$, since $A_{\inf}/\xi\cong\cO_{\C_p}$ is a domain (B1); and $E\nmid z$ since $\theta(z)=\pi\ne0$. The
element $z$ satisfies the hypotheses of \cref{p7:gf:amax}(d),(e): $\xi-pu=z\cdot uz^{e-1}A$, and $p\nmid z$ since the image $\pi^\flat$ of $z$ in
$\cO_{\C_p}^\flat$ is non-zero. If $E^mr\in zB^+$, then $z\mid E^mr$ in $A_{\inf}$ by \cref{p7:gf:amax}(e), say $E^mr=zc$; then $E^m\mid zc$ and
$E\nmid z$, so $E^m\mid c$ ($E$ prime), and cancelling $E^m$ in the domain $A_{\inf}$ gives $z\mid r$. If $E^mr\in z\tau B^+$, then $\tau\mid E^mr$ in
$B^+$, so $r=\tau r'$ with $r'\in A_{\inf}$ by (C4) with $k=1$ (proved above); cancelling $\tau\ne0$ in the domain $B^+$, $E^mr'\in zB^+$, so
$z\mid r'$ by the first part, and $z\tau\mid r$.
(c) $\tau$ satisfies the hypotheses of \cref{p7:gf:amax}(d),(e) ($\xi-p=\tau g'$, see the proof of \cref{p7:gf:amax}(d); $p\nmid\tau$ as the image
$\varepsilon^{1/p}-1$ of $\tau$ is non-zero), so $a=\tau a_0$ with $a_0\in A_{\inf}$, and $a_0\in z^nB^+$ after cancelling $\tau$ in the domain $B^+$.
If $n\ge1$, \cref{p7:gf:amax}(e) for $\nu=z$ gives $a_0=za_1$, and $a_1\in z^{n-1}B^+$; induction on $n$. (Z1) is (a) for $g=\gamma_1$, which fixes $W$ and $\theta(z)$ by (Ch1); (Z2) is the second
statement of (b).
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Constants of $K'$ modulo $\xi^n$]\label{p7:gf:approx}
For every $n\ge1$ there are $\delta,\rho_0,\dots,\rho_{e-1}\in W[1/p][z]\subset\mathfrak S[1/p]$ with $\theta(\delta)\ne0$ and
$\delta\pi^c-\rho_c\in\xi^nB^+_{\rm dR}$ for $0\le c<e$ \textup{(}here $\pi\in K'\subset\overline{\Q}_p\subset B^+_{\rm dR}$\textup{)}.
\end{lemma}
\begin{proof}
The copy of $W[1/p]$ in $B^+_{\rm dR}$ through $A_{\inf}$ and its copy in $\overline{\Q}_p\subset B^+_{\rm dR}$ agree: $W[1/p]$ is generated over $\Q_p$ by
the Teichm\"uller lifts of $\mathbb F_{p^{f_c}}^\times$, which are roots of $Y^{p^{f_c}-1}-1$, a polynomial with simple roots modulo the maximal
ideal of the complete discrete valuation ring $B^+_{\rm dR}$; by Hensel's lemma a root is determined by its residue, and the residues agree ($\theta$).
Let $P\in W[1/p][Y]$ be the minimal polynomial of $\pi$; it is separable, so $P'(\pi)\ne0$. Let $\mathcal R$ be the set of quotients $\rho/\delta$
with $\rho,\delta\in W[1/p][z]$ and $\theta(\delta)\ne0$; it is a subring of $B^+_{\rm dR}$ (each such $\delta$ is a unit of $B^+_{\rm dR}$, (B2)), and an
element $x=\rho/\delta$ of $\mathcal R$ with $\theta(x)\ne0$ is a unit of $\mathcal R$ (as $\theta(\rho)\ne0$). Start with $x_1=z\in\mathcal R$:
$x_1-\pi\in\ker\theta=\xi B^+_{\rm dR}$. Given $x\in\mathcal R$ with $x-\pi\in\xi^kB^+_{\rm dR}$, $k\ge1$, we have $\theta(P'(x))=P'(\pi)\ne0$, so
$x'=x-P(x)/P'(x)\in\mathcal R$. Taylor's formula for the polynomial $P$ in the commutative ring $B^+_{\rm dR}$ gives $P(x)=P'(\pi)(x-\pi)+(x-\pi)^2H$
and $P'(x)=P'(\pi)+(x-\pi)H'$ with $H,H'\in B^+_{\rm dR}$ (as $P(\pi)=0$). Hence
$x'-\pi=\bigl((x-\pi)P'(x)-P(x)\bigr)/P'(x)=(x-\pi)^2(H'-H)/P'(x)\in\xi^{2k}B^+_{\rm dR}$. After finitely many steps we have $x\in\mathcal R$ with
$x-\pi\in\xi^nB^+_{\rm dR}$, hence $x^c-\pi^c\in\xi^nB^+_{\rm dR}$ for $c<e$. Write $x^c=\rho'_c/\delta_c$, put $\delta=\prod_{c<e}\delta_c$ and
$\rho_c=\delta x^c\in W[1/p][z]$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Input \textup{(C2)} at every level]\label{p7:gf:C2}
For $a\ge0$ let $\mathcal K_a\subset B_{\rm dR}$ be the subfield generated over $K'$ by the image of $S_B$ and by $\varphi^{-a}(\mathfrak S)\subset A_{\inf}$
\textup{(}so $\mathcal K_0$ is the field of the definition of $N(T)$, as $\mathfrak S\subset S_B$\textup{)}.
\textup{(a)} Let $f\colon A_{\inf}\to\mathfrak S$ be $\mathfrak S$-linear, $r_1,\dots,r_k\in A_{\inf}$, $v_1,\dots,v_k\in\mathcal K_a$, and $\mathcal W$ a
$B^+_{\rm dR}$-submodule of $B_{\rm dR}$. If $\sum_i\varphi^{-a}(r_i)v_i\in\mathcal W$, then $\sum_i\varphi^{-a}(f(r_i))v_i\in\mathcal W$. For $a=0$ this is \textup{(C2)}
of \cref{p7:gf:frame-inputs}.
\textup{(b)} Let $x\in\mathcal K_a\cap B^+_{\rm dR}$ and $g,t_1,\dots,t_k\in G_{\Q_p}$, and suppose that $g(\sum_lt_ls)-\sum_lt_ls\in\varphi^a(E)A_{\inf}$ for
every $s\in\mathfrak S$. Then $g(\sum_lt_lx)-\sum_lt_lx\in\mathrm{Fil}^1$.
\end{lemma}
\begin{proof}
(a) \emph{Reductions.} $B^+_{\rm dR}$ is a discrete valuation ring with fraction field $B_{\rm dR}$ and uniformiser $\xi$, so $\mathcal W$ is $0$, $B_{\rm dR}$ or
$\xi^nB^+_{\rm dR}$ for some $n\in\Z$; the case $\mathcal W=B_{\rm dR}$ is trivial. Let $\mathcal R_a$ be the $K'$-span of the products $y\varphi^{-a}(s)$,
$y\in S_B$, $s\in\mathfrak S$; it is a $K'$-algebra ($S_B$ and $\varphi^{-a}(\mathfrak S)$ are rings), so $\mathcal K_a$ is its field of fractions and
there is $d\in\mathcal R_a\smallsetminus\{0\}$ with all $dv_i\in\mathcal R_a$. Replacing $v_i$ by $dv_i$ and $\mathcal W$ by $d\mathcal W$ (again of the above form),
we may assume $v_i=\sum_j\kappa_{ij}y_{ij}\varphi^{-a}(s_{ij})$ with $\kappa_{ij}\in K'$, $y_{ij}\in S_B$, $s_{ij}\in\mathfrak S$. The map
$f'=\varphi^{-a}\circ f\circ\varphi^a\colon A_{\inf}\to A_{\inf}$ is $\mathfrak S$-linear: for $s\in\mathfrak S$, $\varphi^a(s)\in\mathfrak S$ and
$f'(sx)=\varphi^{-a}(\varphi^a(s)f(\varphi^ax))=sf'(x)$. Put $X_{ij}=y_{ij}\varphi^{-a}(s_{ij}r_i)\in B^+$. By \cref{p7:gf:ext}(iii),(i),
$\tilde f'(X_{ij})=y_{ij}\varphi^{-a}(f(s_{ij}r_i))=y_{ij}\varphi^{-a}(s_{ij})\varphi^{-a}(f(r_i))$. Hence
\[
\textstyle\sum_i\varphi^{-a}(r_i)v_i=\sum_{i,j}\kappa_{ij}X_{ij},\qquad \sum_i\varphi^{-a}(f(r_i))v_i=\sum_{i,j}\kappa_{ij}\tilde f'(X_{ij}),
\]
and it suffices to prove: \emph{if $h\colon A_{\inf}\to A_{\inf}$ is $\mathfrak S$-linear, $\kappa_j\in K'$, $X_j\in B^+$ and $\sum_j\kappa_jX_j\in\xi^nB^+_{\rm dR}$
with $n\ge1$, then $\sum_j\kappa_j\tilde h(X_j)\in\xi^nB^+_{\rm dR}$.} (For $n\le0$ both sums lie in $B^+_{\rm dR}\subseteq\xi^nB^+_{\rm dR}$; for $\mathcal W=0$ apply
the claim for all $n$ and use $\bigcap_n\xi^nB^+_{\rm dR}=0$.)
\emph{The claim.} $K'/W[1/p]$ is totally ramified of degree $e$ with uniformiser $\pi$, so $\pi$ has degree $e$ over $W[1/p]$ and $1,\pi,\dots,\pi^{e-1}$ is a $W[1/p]$-basis of $K'=W[1/p](\pi)$; write $\kappa_j=\sum_{c<e}w_{jc}\pi^c$, $w_{jc}\in W[1/p]$, and $Y_c=\sum_jw_{jc}X_j\in B^+$. Then
$\sum_j\kappa_jX_j=\sum_c\pi^cY_c$ and, as $W[1/p]\subset S_B$, $\sum_j\kappa_j\tilde h(X_j)=\sum_c\pi^c\tilde h(Y_c)$. Take $\delta,\rho_c$ from
\cref{p7:gf:approx} for this $n$. Since $Y_c\in B^+_{\rm dR}$,
$\sum_c\rho_cY_c\equiv\delta\sum_c\pi^cY_c\equiv0$ modulo $\xi^nB^+_{\rm dR}$, so $\sum_c\rho_cY_c\in B^+\cap\xi^nB^+_{\rm dR}=\xi^nB^+$
(\cref{p7:gf:amax}(f)). By \cref{p7:gf:ext}, $\tilde h(\sum_c\rho_cY_c)=\sum_c\rho_c\tilde h(Y_c)\in\xi^nB^+$ ($\rho_c\in\mathfrak S[1/p]\subset S_B$). Hence
$\delta\sum_c\pi^c\tilde h(Y_c)\equiv\sum_c\rho_c\tilde h(Y_c)\equiv0$ modulo $\xi^nB^+_{\rm dR}$, and $\delta$ is a unit of $B^+_{\rm dR}$.
(b) $\theta(x)\in\C_p$, so for some $e_0\ge0$, $p^{e_0}\theta(x)\in\cO_{\C_p}=\theta(A_{\inf})$: there is $r\in A_{\inf}$ with
$p^{e_0}x-r\in\ker\theta=\mathrm{Fil}^1$. Apply (a) with $\mathcal W=\mathrm{Fil}^1$, $f=\varrho$ (the retraction of \cref{p7:gf:kill-retraction}), the
coefficients $1=\varphi^{-a}(1)$, $r=\varphi^{-a}(\varphi^a(r))$ and the elements $p^{e_0}x$, $-1$ of $\mathcal K_a$: with $s:=\varrho(\varphi^a(r))\in\mathfrak S$ and
$\varrho(1)=1$, $p^{e_0}x-\varphi^{-a}(s)\in\mathrm{Fil}^1$. Galois elements preserve $\mathrm{Fil}^1$ ((B8), read for $G_{\Q_p}$, Fontaine's base field being $\Q_p$) and commute with $\varphi$. Hence, with
$\Sigma(y)=\sum_lt_ly$,
\[
p^{e_0}\bigl(g\Sigma(x)-\Sigma(x)\bigr)=\bigl(g-1\bigr)\Sigma\bigl(p^{e_0}x-\varphi^{-a}(s)\bigr)+\varphi^{-a}\bigl(g\Sigma(s)-\Sigma(s)\bigr),
\]
where the first term lies in $\mathrm{Fil}^1$ and the second in $\varphi^{-a}(\varphi^a(E)A_{\inf})=EA_{\inf}\subseteq\ker\theta\subseteq\mathrm{Fil}^1$. As $p$ is
a unit of $B^+_{\rm dR}$, the claim follows.
\end{proof}

\begin{proof}[Proof of input \textup{(R)} of \cref{p7:gf:frame-inputs}]
Write $\gamma=\gamma_1$, $G=G_{\gamma}\in M_r(A_{\inf})$ (so $\gamma(Z)=ZG$), $b=h$ for the exponent in the conclusion, and let $r_0\in\mathfrak S$ with
$E-p=zr_0$ ($r_0=z^{e-1}A$). Throughout, $\tilde\varrho$ is the map of \cref{p7:gf:SB}(b). The idea of splitting off the constant part of a
$\varphi$-module by a series that converges on a smaller disc is Kisin's \cite[Lemma~1.2.6, p.~467]{Kisin2006}; the argument below differs: it uses
the Galois element $\gamma_1$ instead of Frobenius, and its costs are the factorial valuations $v_p(n!)$. We write $A'$ for the integer
exponent of (R) ($A'$ is the $A$ of the statement of (K7)(ii)), to keep $A$ for the unit with $E=z^eA+p$. The steps are as follows.

\emph{Step 1: evaluation at $X=\varphi^l(z)/p^2$.} As $z^e=pA^{-1}f$ with $f\in A_0$ (proof of \cref{p7:gf:SB}(d)) and $3e\le p^l$,
$z^{p^l}=p^3T_0$ with $T_0=A^{-3}f^3z^{p^l-3e}\in A_{\max}$. Put $\mathrm{ev}(F)=\sum_ks_k(pT_0)^k\in A_{\max}$ for $F=\sum_ks_kX^k\in\mathfrak S[[X]]$; the series
converges $p$-adically (\cref{p7:gf:amax}(c)), and $\mathrm{ev}\colon\mathfrak S[[X]]\to A_{\max}$ is an $\mathfrak S$-algebra map with
$z^{p^l}=p^2\,\mathrm{ev}(X)$. Moreover $\mathrm{ev}(X)=z^{p^l}/p^2=(z^e/p)^2z^{p^l-2e}$ with $z^e/p=A^{-1}(E/p-1)$, so $\mathrm{ev}(X)\in\mathfrak S[E/p]$;
the partial sums of $\mathrm{ev}(F)$ lie in $\mathfrak S[E/p]$ and the tails in $p^KA_{\max}$, so \emph{$\mathrm{ev}(F)\in S_B$}. Finally
$\mathrm{ev}(X)\in zB^+$, and for $e\,n\le N$, $z^N=p^n\cdot A^{-n}f^nz^{N-en}\in p^nA_{\max}$.

\emph{Step 2: a constant matrix $B$ with $BZ\equiv1$ modulo $z$.} Write $E^{2h}-p^{2h}=zq_0$ with $q_0\in\mathfrak S$. For each $i,k$,
$\tilde\varrho(p^{-2h}Y_{ik})\in S_B$ (\cref{p7:gf:SB}(b)), so by \cref{p7:gf:SB}(c) there are $m_{ik}$, $w_{ik}\in W$, $y_{ik}\in S_B$ with
$p^{m_{ik}}\tilde\varrho(p^{-2h}Y_{ik})=w_{ik}+zy_{ik}$. Put $B_{ik}=p^{-m_{ik}}w_{ik}\in W[1/p]$. Using \cref{p7:gf:ext}(iii) (the $Z_{kj}$ lie in $S_B$) and
$YZ=E^{2h}\cdot1$,
\[
\textstyle\sum_k\tilde\varrho(p^{-2h}Y_{ik})Z_{kj}=\tilde\varrho\bigl(p^{-2h}(YZ)_{ij}\bigr)=p^{-2h}E^{2h}\delta_{ij}=\delta_{ij}+zp^{-2h}q_0\delta_{ij},
\]
so $BZ=1+zW'$ with $W'_{ij}=p^{-2h}q_0\delta_{ij}-\sum_kp^{-m_{ik}}y_{ik}Z_{kj}\in S_B$. Every $g\in G_{\Q_p}$ fixing $W$ fixes the entries of $B$. Put
$\tilde Y=BZ$; then $\gamma(\tilde Y)=\tilde YG$ ($\gamma$ fixes $W$ by (Ch1)).

\emph{Step 3: $\tau z\mid G-1$.} $Y(\gamma(Z)-Z)=YZ(G-1)=E^{2h}(G-1)$, and the entries of $\gamma(Z)-Z$ lie in $z\tau B^+$ by (Z1) (\cref{p7:gf:Zfacts}(a));
so $E^{2h}(G-1)_{ij}\in z\tau B^+$ and $(G-1)_{ij}\in z\tau A_{\inf}$ by \cref{p7:gf:Zfacts}(b).

\emph{Step 4: one step of the approximation.} Fix $i$. Call a pair $(n,R)$, $n\ge0$, $R=(R_1,\dots,R_r)\in S_B^r$, \emph{admissible} if there are $q\in\Z_{\ge0}$
and $a\in A_{\inf}^r$ with $a_k=q\tilde Y_{ik}-z^{n+1}R_k$ for all $k$. \emph{Claim: if $(n,R)$ is admissible and $v=v_p(n+1)$, there are $s\in\mathfrak S^r$ and
$R'\in S_B^r$ with $s_j=p^{v+1}R_j-zR'_j$ for all $j$, and $(n+1,R')$ is admissible.} By \cref{p7:gf:kill-chart}(c) there are $\alpha,\beta\in A_{\inf}$ with
$\tau E(p^v+\beta z)=\alpha([\varepsilon]^{n+1}-1)$. By Step 3 and (Z1), there is $D_j\in B^+$ with
$\tau zD_j=\sum_lR_l(G-1)_{lj}-[\varepsilon]^{n+1}(\gamma R_j-R_j)$. As $\gamma(z)=[\varepsilon]z$ and $\gamma(\tilde Y)=\tilde YG$,
\[
\textstyle\sum_la_lG_{lj}-\gamma(a_j)=z^{n+1}\bigl([\varepsilon]^{n+1}\gamma(R_j)-\sum_lR_lG_{lj}\bigr)=z^{n+1}\bigl(([\varepsilon]^{n+1}-1)R_j-\tau zD_j\bigr).
\]
Multiply by $\alpha$ and use $E(p^v+\beta z)=(p+zr_0)(p^v+\beta z)=p^{v+1}+z(p^vr_0+\beta E)$:
\[
\textstyle x_j:=\alpha\bigl(\sum_la_lG_{lj}-\gamma(a_j)\bigr)=\tau z^{n+1}\bigl(p^{v+1}R_j-zW''_j\bigr),\qquad W''_j=\alpha D_j-(p^vr_0+\beta E)R_j\in B^+ .
\]
Here $x_j\in A_{\inf}$, so $x_j=\tau z^{n+1}\tilde x_j$ with $\tilde x_j\in A_{\inf}$ (\cref{p7:gf:Zfacts}(c)), and $\tilde x_j=p^{v+1}R_j-zW''_j$ ($B^+$ is a domain).
Apply $\tilde\varrho$: as $R_j\in S_B$, $\varrho(\tilde x_j)=p^{v+1}R_j-z\tilde\varrho(W''_j)$. Put $s_j=\varrho(\tilde x_j)\in\mathfrak S$ and
$R'_j=\tilde\varrho(W''_j)\in S_B$. Then $p^{v+1}q\tilde Y_{ik}-z^{n+2}R'_k=p^{v+1}a_k+z^{n+1}(p^{v+1}R_k-zR'_k)=p^{v+1}a_k+z^{n+1}s_k\in A_{\inf}$, so
$(n+1,R')$ is admissible (with $p^{v+1}q$).

\emph{Step 5: $p^2\varphi^l(W'_{ij})=\mathrm{ev}(F_{ij})$ for some $F_{ij}\in\mathfrak S[[X]]$.} For admissible $(n,R)$ put $c_n=n-v_p(n!)+2$ and
$\Theta(n,R)=p^{c_n}\varphi^l(R_j)\in B^+$ ($j$ fixed). With $s,R'$ from Step 4, $c_n=c_{n+1}+v+1-2$ ($v_p((n+1)!)=v+v_p(n!)$), $c_{n+1}-2\ge0$, and
$\varphi^l(z)=z^{p^l}=p^2\mathrm{ev}(X)$, applying $\varphi^l$ to $p^{v+1}R_j=s_j+zR'_j$ gives
\[
\Theta(n,R)=p^{c_{n+1}-2}\bigl(\varphi^l(s_j)+p^2\mathrm{ev}(X)\varphi^l(R'_j)\bigr)=\mathrm{ev}(f_n)+\mathrm{ev}(X)\,\Theta(n+1,R'),
\]
with
\[
 f_n=p^{c_{n+1}-2}\varphi^l(s_j)\in\mathfrak S.
\]
The pair $(0,(W'_{i1},\dots,W'_{ir}))$ is admissible ($q=1$, $a_k=\tilde Y_{ik}-zW'_{ik}=\delta_{ik}$), and $\Theta$ of it is $p^2\varphi^l(W'_{ij})$. Iterating
Step 4 gives admissible $(n,R^{(n)})$ and $f_n\in\mathfrak S$ with $p^2\varphi^l(W'_{ij})=\mathrm{ev}(\sum_{n<N}f_nX^n)+\mathrm{ev}(X)^N\Theta(N,R^{(N)})$
for every $N$. Put $F_{ij}=\sum_nf_nX^n$; then $p^2\varphi^l(W'_{ij})-\mathrm{ev}(F_{ij})=\mathrm{ev}(X)^N\bigl(\Theta(N,R^{(N)})-\mathrm{ev}(\sum_{n\ge N}f_nX^{n-N})\bigr)
\in z^NB^+$ for every $N$ (Step 1), hence is $0$ by \cref{p7:gf:SB}(d).

\emph{Step 6: the factorisation.} $\varphi$ fixes $W[1/p]$ as a set and commutes with Galois elements, so the entries of $\varphi^l(B)$ are fixed by every
$g$ fixing $W$. Applying $\varphi^l$ to $BZ=1+zW'$ and using Step 5: $\varphi^l(B)\varphi^l(Z)=1+p^2\mathrm{ev}(X)\varphi^l(W')=\mathrm{ev}(V')$ with
$V'=1+X(F_{ij})\in M_r(\mathfrak S[[X]])$; $\det V'\in1+X\mathfrak S[[X]]$ is a unit, so $V'\in\GL_r(\mathfrak S[[X]])$. Applying $\varphi^l$ to
$E=p+zr_0$: $\varphi^l(E)=p+p^2\mathrm{ev}(X)\varphi^l(r_0)=p\,\mathrm{ev}(\epsilon)$ with $\epsilon=1+Xp\varphi^l(r_0)\in\mathfrak S[[X]]^\times$. Put
$V_0=\epsilon^{-b}V'$ and $V=\mathrm{ev}(V_0)\in\GL_r(A_{\max})$. As $\varphi^l(B)\varphi^l(Z)$ is invertible over $B^+$, so is the square matrix $\varphi^l(B)$; put
$C=(p^b\varphi^l(B))^{-1}\in M_r(B^+)$, whose entries are fixed by every $g\in G_{\Q_p}$ fixing $W$. Then
$\varphi^l(Z)=\varphi^l(B)^{-1}\mathrm{ev}(\epsilon)^bV=p^{-b}\varphi^l(B)^{-1}\varphi^l(E)^bV=\varphi^l(E)^bCV$.

\emph{Step 7: the span estimate.} Let $eA'\le p^l\delta$. \emph{For every $F\in\mathfrak S[[X]]$ there is $\sigma(F)\in\mathfrak S$ with
$p^{2\delta}\mathrm{ev}(F)-\sigma(F)\in E^{A'} B^+$.} Write $F=\sum_{k<\delta}s_kX^k+X^\delta F'$. Then
$p^{2\delta}\mathrm{ev}(F)=\sum_{k<\delta}p^{2\delta-2k}s_kz^{p^lk}+z^{p^l\delta}\mathrm{ev}(F')$, where $z^{p^l\delta}=p^{A'} y_0$ with $y_0\in A_{\max}$ (Step 1, as
$eA'\le p^l\delta$). By \cref{p7:gf:amax}(d) applied $A'$ times with $\nu=E$ ($\xi-p\cdot0=E\cdot u$), $p^{A'}\cdot y_0\mathrm{ev}(F')=a_0+E^{A'} w_0$ with $a_0\in A_{\inf}$,
$w_0\in A_{\max}$ (induction: if $p^ky'=a'+E^kw'$, write $pw'=a''+Ew''$). Since $z^{p^l\delta}\mathrm{ev}(F')\in S_B$ (Step 1), $\tilde\varrho$ fixes it, and
$z^{p^l\delta}\mathrm{ev}(F')=\varrho(a_0)+E^{A'}\tilde\varrho(w_0)$. Take $\sigma(F)=\sum_{k<\delta}p^{2\delta-2k}s_kz^{p^lk}+\varrho(a_0)$.
Now let $M=(\sigma((V_0^{-1})_{ij}))$, $M'=(\sigma((V_0)_{ij}))\in M_r(\mathfrak S)$. Modulo the ideal $E^{A'} B^+$ (entrywise): $VM\equiv
p^{2\delta}\mathrm{ev}(V_0)\mathrm{ev}(V_0^{-1})=p^{2\delta}\cdot1$, and $V(p^{4\delta}-MM')\equiv p^{4\delta}V-p^{2\delta}\cdot p^{2\delta}V=0$. So every column $y$ of $M$
has $(Vy)_i\equiv\mathbf r_i$ with $\mathbf r_i\in\{0,p^{2\delta}\}\subset\Z_{\ge0}$, and every column of $p^{4\delta}-MM'$ has $(Vy)_i\equiv0$. For
$x\in\mathfrak S^r$, $p^{4\delta}x=(p^{4\delta}-MM')x+M(M'x)$ is an $\mathfrak S$-linear combination of these columns.
\end{proof}

\paragraph{Relation to the literature.}
(1) The facts used about Colmez's ring $A_{\max}$ (\cref{p7:gf:amax}) are elementary consequences of its definition and are proved here. (2) Extending a map $p$-adically
continuously from $A_{\inf}$ to $A_{\max}$ is the method by which Fontaine extends Frobenius \cite[\S4.11~a), p.~554]{Fontaine1982}; here it is
applied to $\mathfrak S$-linear (not ring) maps, and \cref{p7:gf:ext}(iii) and \cref{p7:gf:C2} (linearity over $S_B$, relations over
$\mathcal K_a$) are, as far as we know, not in the literature; they are proved here. (3) \cref{p7:gf:approx} is Newton's method in the complete
discrete valuation ring $B^+_{\rm dR}$.
\subsubsection*{The two steps of input \textup{(F)}}
Input (F) of \cref{p7:gf:frame-inputs} is proved in two steps, stated here and proved in the two subsections that follow.
\begin{proposition}[\NumberTag{LIN}\enspace Period matrix and frame]\label{p7:gf:F12}
Let $P$ be as in \textup{(B6)}, $u\in A_{\inf}^\times$ with $E\tau u=\mu$, $h=h(T)$, and $U=(E\tau)^hP$.
\textup{(F1)} \emph{(Period matrix.)} $U$ and $U'=(E\tau)^hP^{-1}$ have entries in $B^+$, so that $UU'=(E\tau)^{2h}\cdot1$; $\varphi(U)=u^hUF$ with
$F\in M_r(S_B)$, and $F'F=1$ for some $F'\in M_r(B^+)$; for every $g\in G_{\Q_p}$ fixing $W$ and $\theta(z)$, $U=\rho_g\,g(U)$ with
$\rho_g\in M_r(A_{\inf})$; and if $y\in(B^+)^r$ and $Uy\in E^{2h}(B^+)^r$, then $U\tilde f(y)\in E^{2h}(B^+)^r$ for every $\mathfrak S$-linear
$f\colon A_{\inf}\to A_{\inf}$, with $\tilde f$ as in \textup{(C1)} \textup{(}applied entrywise\textup{)}.
\textup{(F2)} \emph{(Frame.)} There are $Q,Q'\in M_r(A_{\inf})$, $Z\in M_r(S_B)$, $Y\in M_r(B^+)$ and $\Phi\in M_r(\mathfrak S)$ with
\[
QQ'=\tau^{2h}\cdot1,\qquad UZ=E^{2h}Q,\qquad YZ=E^{2h}\cdot1,\qquad \varphi(Q)=u^hQ\Phi,
\]
and, for every $g\in G_{\Q_p}$ fixing $W$ and $\theta(z)$, $g(Z)=ZG_g$ for some $G_g\in M_r(A_{\inf})$.
\end{proposition}
Since $UZ=(E\tau)^hPZ$, (F1) and (F2) together are (F). (F1) is proved below modulo the cited base items and (C3); (F2) is proved after it,
including the key point \cref{p7:gf:F2-key} ($p\nmid\det Q$), which rests on Ax's theorem, with the same inheritance as (F1).

\subsubsection*{Proof of input \textup{(F1)}: the period matrix}
\emph{Idea.} The matrix $P$ of \textup{(B6)} has a Hodge frame over $B^+_{\rm dR}$: up to a constant matrix over $K'$ it is $W\,\mathrm{diag}(t^{k_i})$ with
$W$ invertible over $B^+_{\rm dR}$ and the $k_i$ jumps of $T$; this is Fontaine's theorem that the de~Rham comparison isomorphism is strictly compatible
with the filtrations. Hence all $\varphi^n(P)^{\pm1}$ have poles of order at most $h$ at $t$, and an integrality lemma (an element of $B_{\max}$ all of
whose Frobenius twists have poles of order $\le a$ becomes integral after multiplication by $(E\tau)^a$) gives $U=(E\tau)^hP$ and $U'=(E\tau)^hP^{-1}$
over $B^+$. The integrality lemma rests on the description of the multiples of $t$ in $B^+$ by the vanishing of all $\theta\circ\varphi^n$, which we
reduce to the same statement for $\mu$ by showing that $t/\mu$ is a unit of $B^+$. The Frobenius, Galois and extension clauses of (F1) of \cref{p7:gf:F12} are then
short computations, the last one with the constants of $K'$ handled as in \cref{p7:gf:C2}.

\emph{Conventions.} As in \cref{p7:gf:amax}: $X=\xi/p\in A_0\subset A_{\max}\subset B^+$, $\theta\colon B^+\to\C_p$ is the restriction of the residue map
of $B^+_{\rm dR}$, and $\mathrm{Fil}^n=t^nB^+_{\rm dR}=\xi^nB^+_{\rm dR}$ ($n\in\Z$). $\varphi$ acts on $B^+$, preserves $A_{\max}$ and extends $\varphi$ on
$A_{\inf}$, and on $B_{\max}=B^+[1/t]$ with $\varphi(t)=pt$ (B5); Galois elements act on all these rings compatibly and commute with $\varphi$ (B5),
$\theta$ is Galois-equivariant and $g(t)=\chi(g)t$ (B8). Any non-zero element of $\Z_p(1)\subset B^+_{\rm dR}$ may serve as $t$ (two of them differ by a factor in $\Q_p^\times$, which changes
nothing below); we take Fontaine's choice $t=\log([\varepsilon^{1/p}])$ of \cite[p.~555]{Fontaine1982} (proof of Prop.~4.14: ``On peut choisir
$t=\log([\varepsilon])$'', where his $\varepsilon$ has $\varepsilon^{(0)}$ a primitive $p$-th root of unity, i.e.\ is our $\varepsilon^{1/p}$). We write $u\in A_{\inf}^\times$ for the unit of (F) with $E\tau u=\mu$, and $h=h(T)$.

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Frobenius of $\xi$; contraction; $t$ and $\mu$]\label{p7:gf:F1-t}
\textup{(a)} For $j\ge1$, $\varphi^j(\xi)=p\,w_j$ with $w_j\in A_{\max}^\times$, and $w_j\in1+p^{j-1}A_{\max}$ for $j\ge2$. The products $\prod_{j\le k}w_j$
converge in $A_{\max}$ to a unit $\lambda_\infty$ with $\varphi(\xi)\varphi(\lambda_\infty)=p\lambda_\infty$. Moreover $\varphi(E)=p\,\varphi(u)^{-1}w_1$ is a unit of $B^+$.
\textup{(b)} \emph{(Contraction.)} Let $n\ge0$, $c\in A_{\inf}$, and let $\mathcal V\subseteq A_{\max}$ be a set such that for every $v\in\mathcal V$ there is
$v'\in\mathcal V$ with $\xi^nv=c\,\varphi(v')$. Then $p^{n+1}v\in A_{\inf}$ for every $v\in\mathcal V$.
\textup{(c)} If $x\in B^+$ and $\varphi(x)=x$, then $x\in\Q_p$.
\textup{(d)} If $y\in B^+$ and $\theta(\varphi^n(y))=0$ for all $n\ge0$, then $\mu\mid y$ in $B^+$; if moreover $y\in A_{\inf}$, then $\mu\mid y$ in $A_{\inf}$.
\textup{(e)} $t\in A_{\max}$, and $t=\mu\lambda$ with $\lambda\in(B^+)^\times$. Hence $B_{\max}=B^+[1/\mu]$ inside $B_{\rm dR}$, and every $y\in B^+$
with $\theta(\varphi^n(y))=0$ for all $n\ge0$ is divisible by $t$ in $B^+$.
\end{lemma}
\begin{proof}
(a) \emph{$\tau^{p-1}\equiv\xi$ modulo $p$.} The image of $\xi=\sum_{i<p}[\varepsilon^{1/p}]^i$ in $\cO_{\C_p}^\flat=A_{\inf}/p$ is
$\sum_{i<p}(\varepsilon^{1/p})^i=(\varepsilon-1)/(\varepsilon^{1/p}-1)=(\varepsilon^{1/p}-1)^{p-1}$ (characteristic $p$), which is the image of $\tau^{p-1}$.
So $\tau^{p-1}=\xi+pb$ with $b\in A_{\inf}$, and $(\tau X)^{p-1}=(\xi+pb)X^{p-1}=p\,(X^p+bX^{p-1})\in pA_{\max}$.
\emph{The $w_j$.} Since $\varphi(\xi)=\sum_{i<p}[\varepsilon]^i$, we have $\varphi(\mu)=[\varepsilon]^p-1=\mu\varphi(\xi)$, hence
$\varphi^{j-1}(\mu)=\mu\prod_{i=1}^{j-1}\varphi^i(\xi)$ for $j\ge1$. Also $\varphi^j(\xi)-p=\sum_{i<p}\bigl([\varepsilon^{p^{j-1}}]^i-1\bigr)=\varphi^{j-1}(\mu)c_j$ with
$c_j\in A_{\inf}$, as $[\varepsilon^{p^{j-1}}]-1=\varphi^{j-1}(\mu)$ divides each term. For $j=1$: $\varphi(\xi)=p(1+\tau Xc_1)$, as $\mu/p=\tau\xi/p=\tau X$. Put
$w_1=1+y_1$, $y_1=\tau Xc_1$. Then $y_1^{p-1}\in pA_{\max}$, and $(1+y_1)\sum_{i=0}^{p-2}(-y_1)^i=1-(-y_1)^{p-1}\in1+pA_{\max}$, which is a unit
($A_{\max}$ is $p$-adically complete, \cref{p7:gf:amax}(c)); so $w_1$ is a unit. Inductively, if $\varphi^i(\xi)=pw_i$ for $i<j$ ($j\ge2$), then
$\varphi^j(\xi)=p+\mu p^{j-1}\bigl(\prod_{i<j}w_i\bigr)c_j=p\,w_j$ with $w_j=1+p^{j-1}\tau X\bigl(\prod_{i<j}w_i\bigr)c_j\in1+p^{j-1}A_{\max}$, a unit.
(The equalities hold in $A_{\inf}[1/p]\supset A_0$, hence in $A_{\max}$.)
\emph{The product.} Put $\Lambda_k=\prod_{j\le k}w_j\in A_{\max}^\times$. Then $\Lambda_{k+1}-\Lambda_k=\Lambda_k(w_{k+1}-1)\in p^kA_{\max}$, so $\Lambda_k$ converges
in $A_{\max}$ to some $\lambda_\infty\equiv\Lambda_1=w_1$ modulo $pA_{\max}$; thus $\lambda_\infty=w_1(1+p\,w_1^{-1}a)$ for some $a\in A_{\max}$ is a unit.
Applying $\varphi$ to $pw_j=\varphi^j(\xi)$ gives $p\varphi(w_j)=pw_{j+1}$, so $\varphi(w_j)=w_{j+1}$ ($A_{\max}$ has no $p$-torsion) and
$w_1\varphi(\Lambda_k)=\Lambda_{k+1}$. As $\varphi$ is a ring endomorphism of $A_{\max}$, it maps $p^kA_{\max}$ into itself and commutes with $p$-adic
limits; so $w_1\varphi(\lambda_\infty)=\lambda_\infty$, i.e.\ $\varphi(\xi)\varphi(\lambda_\infty)=p\lambda_\infty$. Finally $\xi=uE$
(\cref{p7:gf:kill-chart}(a)), so $\varphi(E)=\varphi(u)^{-1}\varphi(\xi)=p\varphi(u)^{-1}w_1$, a unit of $B^+=A_{\max}[1/p]$.

(b) \emph{Claim: for every $k\ge0$ and $v\in\mathcal V$ there are $a\in A_{\inf}$ and $z_v\in A_{\max}$ with $p^{n+1}v=a+p^k\tau^{n+1}z_v$.} For $k=0$: as
$\tau\mid\xi-p$ (proof of \cref{p7:gf:amax}(d)), \cref{p7:gf:amax}(d) with $\nu=\tau$, $b=1$ gives, for every $y\in A_{\max}$, $py=a_1+\tau x_1$ with
$a_1\in A_{\inf}$, $x_1\in A_{\max}$; applying this again to $x_1$, and so on, $p^{n+1}y=a+\tau^{n+1}x$ with $a\in A_{\inf}$, $x\in A_{\max}$. Step $k\to k+1$:
given $v$, take $v'\in\mathcal V$ with $\xi^nv=c\varphi(v')$ and, by induction, $p^{n+1}v'=a'+p^k\tau^{n+1}z'$. Apply $\varphi$ (which extends $\varphi$ on
$A_{\inf}$, (B5)) and use $\varphi(\tau)=\mu=\tau\xi$: $p^{n+1}\varphi(v')=\varphi(a')+p^k\tau^{n+1}\xi^{n+1}\varphi(z')$. Multiply by $c$ and use
$\xi^{n+1}=\xi^n\cdot pX$:
\[
c\,\varphi(a')=\xi^n\bigl(p^{n+1}v-p^{k+1}\tau^{n+1}z''\bigr),\qquad z''=Xc\,\varphi(z')\in A_{\max}.
\]
So $c\varphi(a')\in A_{\inf}\cap\xi^nB^+$. This equals $\xi^nA_{\inf}$: if $a\in A_{\inf}\cap\xi^mB^+$ with $m\ge1$, then $\theta(a)=0$, so $a=\xi a_1$ with
$a_1\in A_{\inf}$ (B1), and $a_1\in\xi^{m-1}B^+$ ($B^+$ is a domain); induct. Write $c\varphi(a')=\xi^na''$; cancelling $\xi^n\ne0$ in the domain $B^+$,
$p^{n+1}v=a''+p^{k+1}\tau^{n+1}z''$. This proves the claim.
\emph{Limit.} Fix $v$ and choose $a_k,z_k$ for each $k$. For $l\ge k$, $a_k-a_l\in A_{\inf}\cap p^kA_{\max}=A_{\inf}\cap p^kA_0=(p,\xi)^k$
(\cref{p7:gf:amax}(c), (b)). As $\xi=uE=u(z^eA+p)$ with $A$ a unit, $(p,\xi)=(p,z^e)$, and $(p,z)^{ek}\subseteq(p,z^e)^k$ (a generator $p^iz^{ek-i}$ lies
in $(p)^k$ if $i\ge k$, and in $(p,z^e)^{i+\lfloor(ek-i)/e\rfloor}$ with $i+\lfloor(ek-i)/e\rfloor\ge k$ if $i<k$); so $(a_k)$ is Cauchy for the $(p,z)$-adic topology, for
which $A_{\inf}$ is complete and separated (B9), and it has a limit $a$. Each $(p,\xi)^k$ contains $(p,z)^{ek}$, hence is open and closed, so
$a-a_k\in(p,\xi)^k\subseteq p^kA_0$ (\cref{p7:gf:amax}(b)). Then $p^{n+1}v-a=(p^{n+1}v-a_k)-(a-a_k)\in p^kA_{\max}$ for every $k$, and
$p^{n+1}v=a\in A_{\inf}$ by \cref{p7:gf:amax}(c).

(c) Choose $m$ with $v=p^mx\in A_{\max}$; then $\varphi(v)=v$, and (b) with $\mathcal V=\{v\}$, $n=0$, $c=1$ gives $a:=pv\in A_{\inf}$, with
$\varphi(a)=a$ (the map $A_{\inf}\to A_{\max}$ is injective and commutes with $\varphi$, (B5)). Write $a=\sum_{k\ge0}p^k[a_k]$ with $a_k\in\cO_{\C_p}^\flat$,
uniquely \cite[\S2.3, p.~536]{Fontaine1982}. As $\varphi$ is a ring endomorphism with $\varphi([y])=[y^p]$ that preserves each $p^NA_{\inf}$,
$\varphi(a)=\sum_kp^k[a_k^p]$, and uniqueness gives $a_k^p=a_k$. In the domain $\cO_{\C_p}^\flat$ the polynomial $Y^p-Y$ has at most $p$ roots, the
elements of $\mathbb F_p$; so $a_k\in\mathbb F_p$, $[a_k]\in\Z_p$, and $a=\sum_kp^k[a_k]\in\Z_p$ (the series converges in $\Z_p$, and $\Z_p\to A_{\inf}$ is
$p$-adically continuous). Hence $x=a/p^{m+1}\in\Q_p$.

(d) By \cref{p7:gf:amax}(d), $p^my=a+\mu w$ with $m\ge0$, $a\in A_{\inf}$, $w\in A_{\max}$ (if $y\in A_{\inf}$ take $m=0$, $a=y$, $w=0$). For $n\ge0$,
$\varphi^n(\mu)=[\varepsilon^{p^n}]-1$ and $\theta([\varepsilon^{p^n}])=1$, so $\theta(\varphi^n(\mu))=0$ and $\theta(\varphi^n(a))=p^m\theta(\varphi^n(y))=0$.
Let $a'=\varphi^{-1}(a)\in A_{\inf}$ (B1). Then $\theta(\varphi^k(a'))=\theta(\varphi^{k-1}(a))=0$ for $k\ge1$, so $\tau\mid a'$ by (B3), and
$\mu=\varphi(\tau)\mid a$ in $A_{\inf}$. Hence $\mu\mid p^my$ in $B^+$, and $p$ is a unit of $B^+$.

(e) By \cite[Lemme~4.15, p.~555]{Fontaine1982}, $t\in\widehat S_{\mathfrak a}$ for $\mathfrak a=\{x\in R\mid v_R(x)\ge p/(p-1)\}$, and ``comme
$\mathfrak a_0=\{x\in R\mid v_R(x)\ge1\}$, on a $\mathfrak a\subset\mathfrak a_0$ donc $\widehat S_{\mathfrak a}\subset\widehat S_{\mathfrak a_0}$'' (same page;
the inclusion of completions is the injective map of \cite[Prop.~4.4, p.~550]{Fontaine1982}, compatible with the embeddings in $B^+_{\rm dR}$ of
\cite[Prop.~4.7, p.~551]{Fontaine1982}); so $t\in\widehat S_{\mathfrak a_0}=A_{\max}$ (B5). (Fontaine works there with $K=K_0$; our base field is $\Q_p$, as in (B1).) By
\cite[\S4.11~a), p.~554]{Fontaine1982}, $\varphi(t)=pt$ (``$Ft=\dots=pt$''), and $\theta(t)=0$ since $t\in\mathrm{Fil}^1$ (B2). Hence
$\theta(\varphi^n(t))=p^n\theta(t)=0$ for $n\ge0$, and (d) gives $t=\mu\lambda$ with $\lambda\in B^+$. Let $x=\lambda\lambda_\infty^{-1}\in B^+$ with
$\lambda_\infty$ from (a). From $\varphi(t)=pt$ and $\varphi(\mu)=\mu\varphi(\xi)$: $\mu\varphi(\xi)\varphi(\lambda)=p\mu\lambda$, so
$\varphi(\xi)\varphi(\lambda)=p\lambda$ ($B^+$ is a domain, $\mu\ne0$). Hence
$\varphi(\xi)\varphi(\lambda_\infty)\varphi(x)=\varphi(\xi)\varphi(\lambda)=p\lambda=p\lambda_\infty x=\varphi(\xi)\varphi(\lambda_\infty)x$ by (a), and as
$\varphi(\xi)\varphi(\lambda_\infty)=p\lambda_\infty\ne0$, $\varphi(x)=x$. By (c), $x\in\Q_p$, and $x\ne0$ because $t\ne0$. So $\lambda=x\lambda_\infty$ is a
unit of $B^+$. Then $\mu^{-1}=\lambda t^{-1}\in B^+[1/t]$ and $t^{-1}=\lambda^{-1}\mu^{-1}\in B^+[1/\mu]$, so $B^+[1/t]=B^+[1/\mu]$; and if
$\theta(\varphi^n(y))=0$ for all $n\ge0$, then $y=\mu y'=t\lambda^{-1}y'$ by (d).
\end{proof}
(e) is, for $B^+=\widehat S_{\mathfrak a_0}[1/p]$, the analogue of \cite[Prop.~4.14, p.~555]{Fontaine1982}, which is stated for the smaller ring
$B^+=\bigcap_{\mathfrak a}B^+_{\mathfrak a}$; here it is derived from the $\mu$-criterion (d) and the unit $\lambda_\infty$ of (a). Similarly (c) is the classical
fact that the $\varphi$-invariants of $W(R)$ are $\Z_p$, here for $B^+$.

\begin{lemma}[\GeometryTag{HOD}\enspace Integrality]\label{p7:gf:F1-int}
Let $y\in B_{\max}$ and $a\ge0$ be such that the image of $\varphi^n(y)$ in $B_{\rm dR}$ lies in $\mathrm{Fil}^{-a}=t^{-a}B^+_{\rm dR}$ for every $n\ge0$.
Then $(E\tau)^ay\in B^+$.
\end{lemma}
\begin{proof}
Write $y=t^{-N}c$ with $c\in B^+$, $N\ge0$ ($B_{\max}=B^+[1/t]$). We show by descending induction on $M\le N$ that $d_M:=(E\tau)^at^My$ lies in
$B^+$; for $M=N$, $d_N=(E\tau)^ac$. Let $M\ge1$ and $d_M\in B^+$. For $n\ge0$, $\varphi^n(d_M)=\varphi^n(E\tau)^a\,p^{nM}t^M\,\varphi^n(y)$ in $B_{\max}$
($\varphi$ is a ring endomorphism of $B_{\max}$ with $\varphi(t)=pt$). In $B_{\rm dR}$: $\varphi^n(E\tau)=\varphi^n(\mu)\varphi^n(u)^{-1}\in A_{\inf}$ has
$\theta(\varphi^n(E\tau))=0$ (proof of \cref{p7:gf:F1-t}(d)), so lies in $\mathrm{Fil}^1$ (B2); $t^M\in\mathrm{Fil}^M$; and $\varphi^n(y)\in\mathrm{Fil}^{-a}$.
So $\varphi^n(d_M)\in\mathrm{Fil}^{a+M-a}\subseteq\mathrm{Fil}^1$, i.e.\ $\theta(\varphi^n(d_M))=0$. By \cref{p7:gf:F1-t}(e), $d_M=td'$ with $d'\in B^+$, and
$d'=(E\tau)^at^{M-1}y=d_{M-1}$ ($B_{\rm dR}$ is a field). For $M=0$ we obtain $(E\tau)^ay\in B^+$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Hodge frames]\label{p7:gf:F1-hodge}
Let $N\in\GL_r(B_{\rm dR})$ satisfy $R(\gamma)\,\gamma(N)=N$ for all $\gamma\in\Gamma'$. There are $Y\in\GL_r(K')$, $W\in\GL_r(B^+_{\rm dR})$ and
integers $k_1,\dots,k_r$ with
\[
NY=W\,\mathrm{diag}(t^{k_1},\dots,t^{k_r}),
\]
and each $k_i$ is a jump of $T$, viewed as a $\Z_p$-lattice with its action of $\Gamma'$ \textup{(}at the embedding $\Z_p\subset\C_p$\textup{)}. In particular
$|k_i|\le h$, and $N$ and $N^{-1}$ have entries in $t^{-h}B^+_{\rm dR}$.
\end{lemma}
\begin{proof}
Let $V=\Q_p\otimes_{\Z_p}T$, a $p$-adic representation of $\Gamma'=G_{K'}$ with basis $e_1,\dots,e_r$, and $D=(B_{\rm dR}\otimes_{\Q_p}V)^{\Gamma'}$. An element
$\sum_jx_j\otimes e_j$ with coordinate column $x\in B_{\rm dR}^r$ lies in $D$ if and only if $R(\gamma)\gamma(x)=x$ for all $\gamma$ (as $\gamma e_j=\sum_iR(\gamma)_{ij}e_i$).
\emph{$D$ has the columns $n_1,\dots,n_r$ of $N$ as a $K'$-basis.} They lie in $D$ by hypothesis and are $B_{\rm dR}$-linearly independent. If $d\in D$, write
$d=Nc$ with $c\in B_{\rm dR}^r$; then $Nc=d=R(\gamma)\gamma(d)=R(\gamma)\gamma(N)\gamma(c)=N\gamma(c)$, so $\gamma(c)=c$ for all $\gamma$ and $c\in(B_{\rm dR}^{\Gamma'})^r=K'^r$
(B4). Hence $\dim_{K'}D=r=\dim_{\Q_p}V$, i.e.\ $V$ is de~Rham as a representation of $G_{K'}$ \cite[D\'ef.~1.5.1, p.~124]{Fontaine1994}, with
$(B_{\rm dR})^{G_{K'}}=K'$ by (B4).
\emph{An adapted basis.} $D$ carries the filtration $\mathrm{Fil}^jD=D\cap(t^jB^+_{\rm dR}\otimes_{\Q_p}V)$, decreasing, and exhaustive and separated since
$B_{\rm dR}=\bigcup_jt^{-j}B^+_{\rm dR}$ and $\bigcap_jt^jB^+_{\rm dR}=0$ (B8). Choose a $K'$-basis $d_1,\dots,d_r$ of $D$ adapted to it: list the $j$ with
$\mathrm{Fil}^jD\ne\mathrm{Fil}^{j+1}D$ in decreasing order, take a basis of the smallest non-zero $\mathrm{Fil}^jD$ and extend it successively to bases of
the larger ones. With $k_i=\max\{j:d_i\in\mathrm{Fil}^jD\}$ we get $\mathrm{Fil}^jD=\bigoplus_{k_i\ge j}K'd_i$. In $B_{\rm dR}\otimes_{K'}D$ with the
tensor product filtration (the usual one, $\mathrm{Fil}^n(D_1\otimes D_2)=\sum_{i+j=n}\mathrm{Fil}^iD_1\otimes\mathrm{Fil}^jD_2$; Fontaine refers to it
in \cite[3.4, p.~140]{Fontaine1994} without a formula, and writes it out for filtered $(\varphi,N)$-modules in \cite[4.3.4, p.~149]{Fontaine1994}),
$\mathrm{Fil}^0=\sum_j\mathrm{Fil}^{-j}B_{\rm dR}\otimes_{K'}\mathrm{Fil}^jD$, this gives
$\mathrm{Fil}^0(B_{\rm dR}\otimes_{K'}D)=\bigoplus_it^{-k_i}B^+_{\rm dR}\otimes d_i$ (as $t^{-j}B^+_{\rm dR}\subseteq t^{-k_i}B^+_{\rm dR}$ for $j\le k_i$).
\emph{Fontaine's theorem.} By \cite[Th\'eor\`eme~3.8~i), p.~142]{Fontaine1994} (stated there as immediate; the case used here is (B14) in the proof of \cref{p7:gf:walk:inputs}, proved there), for $V$ de~Rham the isomorphism $B_{\rm dR}\otimes_{K'}D\to B_{\rm dR}\otimes_{\Q_p}V$
($b\otimes d\mapsto bd$) is strictly compatible with the filtrations: the image of $\mathrm{Fil}^0(B_{\rm dR}\otimes_{K'}D)$ is
$\mathrm{Fil}^0B_{\rm dR}\otimes_{\Q_p}V=B^+_{\rm dR}\otimes_{\Q_p}V=\bigoplus_jB^+_{\rm dR}(1\otimes e_j)$. (Hypotheses there: $K'$ satisfies the standing hypotheses of \cite[\S3, p.~139]{Fontaine1994}, being a finite extension of
$\Q_p$, and $V$ is a de~Rham representation of $G_{K'}$.) Hence the vectors $t^{-k_i}d_i$ form a $B^+_{\rm dR}$-basis of $\bigoplus_jB^+_{\rm dR}(1\otimes e_j)$:
they generate it, and they are linearly independent because the map is injective. Write $d_i=\sum_lY_{li}n_l$ with $Y\in\GL_r(K')$ (two $K'$-bases of $D$);
the coordinate matrix of the $t^{-k_i}d_i$ is $W:=NY\,\mathrm{diag}(t^{-k_i})$, which therefore has entries in $B^+_{\rm dR}$ and an inverse over
$B^+_{\rm dR}$. So $NY=W\,\mathrm{diag}(t^{k_i})$.
\emph{The $k_i$ are jumps.} Put $M=NY=W\,\mathrm{diag}(t^{k_i})$. As $Y$ has entries in $K'$, fixed by $\Gamma'$, $R(\gamma)\gamma(M)=M$, and $\gamma(t^{k_i})=\chi(\gamma)^{k_i}t^{k_i}$
(B8); cancelling the invertible diagonal matrix, $R(\gamma)\gamma(W)=W\,\mathrm{diag}(\chi(\gamma)^{-k_i})$. Apply $\theta$, which is Galois-equivariant (B8):
with $\Omega=\theta(W)^{-1}\in\GL_r(\C_p)$ we get $\Omega R(\gamma)=\mathrm{diag}(\chi(\gamma)^{-k_i})\,\gamma(\Omega)$. Let $\omega_i$ be the $i$-th row of $\Omega$ and
$\phi_i\colon T\to\C_p$ the $\Z_p$-linear (hence continuous) map with $\phi_i(e_j)=(\omega_i)_j$. Then
$\phi_i(\gamma e_j)=\sum_lR(\gamma)_{lj}(\omega_i)_l=(\omega_iR(\gamma))_j=\chi(\gamma)^{-k_i}\gamma\bigl(\phi_i(e_j)\bigr)$ for $\gamma\in\Gamma'$, an open subgroup of
$G_K$; and $\phi_i\ne0$. So $k_i$ is a jump of $T$ over $\Z_p$ (\cref{def:p7l-jumps}), and $|k_i|\le h$ because $h(T)$ may be computed from $T$ viewed over $\Z_p$
(definition of $h(T)$). Finally $N=W\,\mathrm{diag}(t^{k_i})Y^{-1}$ and $N^{-1}=Y\,\mathrm{diag}(t^{-k_i})W^{-1}$ with $W^{\pm1}$, $Y^{\pm1}$ over $B^+_{\rm dR}$
($K'\subset B^+_{\rm dR}$, (B4)) and $k_i,-k_i\ge-h$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Constants of $K'$ and the extensions $\tilde f$]\label{p7:gf:F1-Kp}
Let $f\colon A_{\inf}\to A_{\inf}$ be $\mathfrak S$-linear, $\kappa_1,\dots,\kappa_k\in K'$ and $X_1,\dots,X_k\in B^+$. For every $n\ge0$: if
$\sum_j\kappa_jX_j\in\xi^nB^+_{\rm dR}$, then $\sum_j\kappa_j\tilde f(X_j)\in\xi^nB^+_{\rm dR}$. Consequently $\sum_j\kappa_jX_j$ divides $\sum_j\kappa_j\tilde f(X_j)$
in $B^+_{\rm dR}$.
\end{lemma}
\begin{proof}
For $n\ge1$ this is the claim proved within the proof of \cref{p7:gf:C2}(a) (with $h=f$); for $n=0$ both sums lie in $B^+_{\rm dR}$
($K'\subset B^+_{\rm dR}$). For the last sentence: if $\sum_j\kappa_jX_j=0$ apply this for all $n$ and use $\bigcap_n\xi^nB^+_{\rm dR}=0$; otherwise apply it with $n$ the
$\xi$-adic valuation of $\sum_j\kappa_jX_j$ in the discrete valuation ring $B^+_{\rm dR}$.
\end{proof}

\begin{proof}[Proof of \cref{p7:gf:F12}\textup{(F1)}]
Let $P\in\GL_r(B_{\max})$ be as in (B6): $R(\gamma)\gamma(P)=P$ for $\gamma\in\Gamma'$. For $n\ge0$ put $P_n=\varphi^n(P)$ (entrywise). Since $R(\gamma)$ has
entries in $\Z_p$, which $\varphi$ fixes, and Galois elements commute with $\varphi$, $R(\gamma)\gamma(P_n)=P_n$; and $P_n$ is invertible with inverse
$\varphi^n(P^{-1})$. Map to $B_{\rm dR}$ ($B_{\max}\subset B_{\rm dR}$, (B5)).

\emph{$U$ and $U'$.} By \cref{p7:gf:F1-hodge} for $N=P_n$, every entry of $\varphi^n(P)=P_n$ and of $\varphi^n(P^{-1})=P_n^{-1}$ lies in $t^{-h}B^+_{\rm dR}$, for every
$n\ge0$. By \cref{p7:gf:F1-int} with $a=h$, applied to each entry of $P$ and of $P^{-1}$, the matrices $U=(E\tau)^hP$ and $U'=(E\tau)^hP^{-1}$ have
entries in $B^+$, and $UU'=(E\tau)^{2h}\cdot1$ (in $B_{\max}$, hence in $B^+$, as $B^+\to B_{\max}$ is injective).

\emph{Frobenius.} Let $X_P=P^{-1}\varphi(P)$ and $X'_P=\varphi(P)^{-1}P$ in $M_r(B_{\max})$. For $\gamma\in\Gamma'$, $\gamma(P)=R(\gamma)^{-1}P$ and
$\gamma(\varphi(P))=R(\gamma)^{-1}\varphi(P)$, so $\gamma(X_P)=P^{-1}R(\gamma)R(\gamma)^{-1}\varphi(P)=X_P$, and likewise $\gamma(X'_P)=X'_P$. By (C3) (which
rests on \cref{p7:gf:bmax}) the entries of $X_P$ and $X'_P$ are images of elements of $S_B$; let $X_S,X'_S\in M_r(S_B)$ be the
corresponding matrices, so $X'_SX_S=1$. Put $F=\varphi(E)^hX_S\in M_r(S_B)$ ($\varphi(E)\in\mathfrak S\subset S_B$) and $F'=\varphi(E)^{-h}X'_S\in M_r(B^+)$
(\cref{p7:gf:F1-t}(a)); then $F'F=1$. Since $\varphi(\tau)=\mu=E\tau u$,
\[
\varphi(U)=\bigl(\varphi(E)\mu\bigr)^h\varphi(P)=\bigl(\varphi(E)E\tau u\bigr)^hPX_P=u^h\,(E\tau)^hP\,\varphi(E)^hX_P=u^h\,U\,F
\]
in $M_r(B_{\max})$, hence in $M_r(B^+)$.

\emph{Galois.} Let $g\in G_{\Q_p}$ fix $W$ and $\theta(z)$; then $g\in\Gamma'$ (Ch2). For $n\ge0$, $\theta(\varphi^n(g\mu))=\theta(g\varphi^n(\mu))=g\,\theta(\varphi^n(\mu))=0$,
so $\mu\mid g(\mu)$ in $A_{\inf}$ by \cref{p7:gf:F1-t}(d); the same for $g^{-1}$ gives $\mu\mid g^{-1}(\mu)$, hence $g(\mu)\mid\mu$, and $g(\mu)=\mu c$ with $c\in A_{\inf}^\times$
($A_{\inf}$ is a domain). As $E\tau=\mu u^{-1}$, $g(E\tau)=E\tau\,c_g$ with $c_g=c\,u\,g(u)^{-1}\in A_{\inf}^\times$. Hence
$g(U)=g(E\tau)^hg(P)=c_g^h(E\tau)^hR(g)^{-1}P=c_g^hR(g)^{-1}U$, i.e.\ $U=\rho_g\,g(U)$ with $\rho_g=c_g^{-h}R(g)\in M_r(A_{\inf})$.

\emph{Extension.} Let $f\colon A_{\inf}\to A_{\inf}$ be $\mathfrak S$-linear and $y\in(B^+)^r$ with $Uy\in E^{2h}(B^+)^r$. Take $Y,W,k$ from \cref{p7:gf:F1-hodge} for
$N=P$, and put $D=\mathrm{diag}(t^{k_i})$, so $U=(E\tau)^hWDY^{-1}$ in $M_r(B_{\rm dR})$. Let $c=Y^{-1}y$ and $c'=Y^{-1}\tilde f(y)$ (vectors over $B^+_{\rm dR}$;
$\tilde f$ entrywise). The $l$-th entries are $c_l=\sum_i(Y^{-1})_{li}y_i$ and $c'_l=\sum_i(Y^{-1})_{li}\tilde f(y_i)$ with coefficients in $K'$, so by
\cref{p7:gf:F1-Kp} there is $s_l\in B^+_{\rm dR}$ with $c'_l=s_lc_l$. With $S=\mathrm{diag}(s_l)$, and since diagonal matrices commute,
\[
U\tilde f(y)=(E\tau)^hWDc'=(E\tau)^hWDSc=(E\tau)^hWSDc=WSW^{-1}\cdot(E\tau)^hWDY^{-1}y=WSW^{-1}\,Uy .
\]
As $Uy\in E^{2h}(B^+)^r\subseteq\xi^{2h}(B^+_{\rm dR})^r$ and $WSW^{-1}$ has entries in $B^+_{\rm dR}$, $U\tilde f(y)\in\xi^{2h}(B^+_{\rm dR})^r$; it also lies in
$(B^+)^r$, so $U\tilde f(y)\in\xi^{2h}(B^+)^r=E^{2h}(B^+)^r$ by \cref{p7:gf:amax}(f) ($\xi=uE$).

This proves all clauses of (F1). Inherited: the base items (B1)--(B6), (B8), (B9), the input (C3), the chart property (Ch2), and \cite[Th\'eor\`eme~3.8~i)]{Fontaine1994} (proved as (B14) in the proof of \cref{p7:gf:walk:inputs}), \cite[Lemme~4.15, \S4.11~a)]{Fontaine1982}.
\end{proof}
\subsubsection*{Proof of input \textup{(F2)}: the frame}
\emph{Idea.} Call $(x,y)$ with $x\in A_{\inf}^r$, $y\in(B^+)^r$ and $Uy=E^{2h}x$ a \emph{solution}. The $x$ admitting a solution $y$ over $S_B$ form an
$\mathfrak S$-module $\mathcal P$; its rank is at most $r$ because the coordinates $\tilde\varrho_i$ of \cref{p7:gf:ext} turn $A_{\inf}$-relations into
$\mathfrak S$-relations, and it is free because $p,z$ act on it as a regular sequence. A basis gives $Q$ and $Z$. Every solution, with $y$ only over $B^+$,
is approximated through the coordinates by solutions over $S_B$ (the denominators being bounded by a Frobenius contraction), which shows that
divisibility of the rows of $Q$ by any $\delta$ with $p\nmid\delta$ passes to all solutions. The key point is $p\nmid\det Q$ (\cref{p7:gf:F2-key}, proved below with Ax's theorem);
granted it, every solution lies in the $A_{\inf}$-span of $Q$, and the identities of (F2) of \cref{p7:gf:F12} follow by cancelling.

\emph{Setting.} Fix $U$ as in (F1) of \cref{p7:gf:F12} and put $H=2h$, $v=u^h\in A_{\inf}^\times$. By (F1): (P1) $UU'=(E\tau)^H\cdot1$ with $U'\in M_r(B^+)$, so also
$U'U=(E\tau)^H\cdot1$ and $\det U\ne0$; in particular $U$ is injective on $(B^+)^r$ and on $B_{\rm dR}^r$; (P2) $\varphi(U)=vUF$ with $F\in M_r(S_B)$, $F'F=1$,
$F'\in M_r(B^+)$; (P3) $U=\rho_g\,g(U)$ with $\rho_g\in M_r(A_{\inf})$ for $g\in G_{\Q_p}$ fixing $W$ and $\theta(z)$; (P4) if $Uy\in E^H(B^+)^r$ then
$U\tilde f(y)\in E^H(B^+)^r$ for every $\mathfrak S$-linear $f\colon A_{\inf}\to A_{\inf}$. Maps are applied to vectors and matrices entrywise. We write
$\mathfrak m=(p,z)\subset\mathfrak S$, and use $\xi=uE$ (\cref{p7:gf:kill-chart}(a)), $X=\xi/p$ and the conventions of \cref{p7:gf:amax}.

\emph{Coordinates.} Let $(b_j)_{j\in I}$, $b_{j_0}=1$, be the elements of $A_{\inf}$ chosen in Step~2 of the proof of \cref{p7:gf:kill-retraction}, whose images form a
basis of $A_{\inf}/\mathfrak m^nA_{\inf}$ over $\mathfrak S/\mathfrak m^n$ for every $n\ge1$. Step~3 there, applied to the coordinate at an arbitrary $j\in I$ instead of
$j_0$, gives $\mathfrak S$-linear maps $\varrho_j\colon A_{\inf}\to\mathfrak S$ such that $\varrho_j(a)$ reduces modulo $\mathfrak m^n$ to the $j$-th coordinate of $a$
modulo $\mathfrak m^nA_{\inf}$. Hence: (Co1) for $a\in A_{\inf}$ and $n\ge1$ there is a finite $G\subseteq I$ with $a-\sum_{j\in G}\varrho_j(a)b_j\in\mathfrak m^nA_{\inf}$;
(Co2) if $\varrho_j(a)=0$ for all $j$, then $a\in\bigcap_n\mathfrak m^nA_{\inf}=0$ (B9). We view $\varrho_j$ as a map to $A_{\inf}$ and write $\tilde\varrho_j$ for its
extension (\cref{p7:gf:ext}); by the proof of \cref{p7:gf:SB}(b), which uses only that the map takes values in $\mathfrak S$, (Co3) $\tilde\varrho_j(B^+)\subseteq S_B$.

\begin{lemma}[\GeometryTag{HOD}\enspace Auxiliary facts]\label{p7:gf:F2-aux}
\textup{(a)} If $f\in A_{\inf}[Y]$ is monic, $b\in A_{\max}$ and $f(X)\,b\in p^mA_{\max}$, then $b\in p^mA_{\max}$.
\textup{(b)} If $e\in A_{\inf}$ divides $\mu$, $n\ge0$, $y\in B^+$ and $e^ny\in A_{\max}$, then $p^{2n}y\in A_{\max}$.
\textup{(c)} If $b,c\in B^+$, $n\ge0$ and $\varphi(b)=\mu^nc$, then $b\in\tau^nB^+$.
\textup{(d)} For $y\in A_{\max}$ and $K\ge0$ there are $D\ge0$, $a\in A_{\inf}$, $w\in A_{\max}$ with $p^Dy=a+p^{D+K}w$. For $y\in B^+$ and $H'\ge0$ there are $D\ge0$,
$a\in A_{\inf}$, $w\in A_{\max}$ with $p^Dy=a+p^D\mu^{H'}w$.
\textup{(e)} An additive map $\Gamma\colon B^+\to B^+$ that commutes with multiplication by $p$, maps $A_{\max}$ into $A_{\max}$ and vanishes on $A_{\inf}$ is zero.
\textup{(f)} $\varphi(E)$ is a unit of $B^+$ whose inverse lies in $S_B$. If $g\in G_{\Q_p}$, then $g(E)=Er_g$ with $r_g\in A_{\inf}^\times$.
\textup{(g)} For every $y\in B^+$ and $K\ge0$ there is a finite $G\subseteq I$ with $y-\sum_{j\in G}b_j\tilde\varrho_j(y)\in p^KA_{\max}$.
\end{lemma}
\begin{proof}
(a) By the proof of \cref{p7:gf:SB}(d), $A_{\max}/p=\bar A[X]$ with $\bar A=A_{\inf}/(p,\xi)$. The image of $f(X)$ is a monic polynomial, hence a non-zero-divisor of
$\bar A[X]$; so $f(X)b\in pA_{\max}$ gives $b=pb_1$, $b_1\in A_{\max}$, and then $f(X)b_1\in p^{m-1}A_{\max}$ as $A_{\max}$ has no $p$-torsion; induct on $m$.
(b) $\mu=\tau\xi$ and $\tau\mid\xi-p$ (proof of \cref{p7:gf:amax}(d)), so $e\mid\xi(\xi-p)=p^2X(X-1)$; write $p^2X(X-1)=et'$, $t'\in A_{\inf}$. Choose $m$ with
$b=p^{m+2n}y\in A_{\max}$. Then $(X(X-1))^nb=p^m(p^2X(X-1))^ny=p^mt'^n\,e^ny\in p^mA_{\max}$, so $b\in p^mA_{\max}$ by (a), i.e.\ $p^{2n}y\in A_{\max}$.
(c) Induction on $n$; $n=0$ is trivial. For $j\ge1$, $\theta(\varphi^j(b))=\theta(\varphi^{j-1}(\mu))^n\theta(\varphi^{j-1}(c))=0$ (proof of \cref{p7:gf:F1-t}(d)), so
$b=\tau b_1$ with $b_1\in B^+$ by \cref{p7:gf:amax}(g); then $\mu\varphi(b_1)=\mu^nc$ and $\varphi(b_1)=\mu^{n-1}c$ ($B^+$ is a domain).
(d) By \cref{p7:gf:amax}(c), $y=P(X)+p^{K}w_1$ with $P\in A_{\inf}[X]$ of some degree $D$ and $w_1\in A_{\max}$; then $a=p^DP(X)\in A_{\inf}$ ($p^DX^i=p^{D-i}\xi^i$) and
$p^Dy=a+p^{D+K}w_1$. For the second statement, \cref{p7:gf:amax}(d) gives $p^{m_1}y=a_1+\mu w_1$; applying it to $w_1$ and so on, $p^My=a_0+\mu^{H'}w_0$ with
$a_0\in A_{\inf}$, $w_0\in A_{\max}$. By the first statement, $p^{D'}w_0=a'+p^{D'+M}w$; so $p^{M+D'}y=(p^{D'}a_0+\mu^{H'}a')+p^{M+D'}\mu^{H'}w$.
(e) Let $y\in A_{\max}$, $K\ge0$, and $p^Dy=a+p^{D+K}w$ by (d). Then $p^D\Gamma(y)=\Gamma(a)+p^{D+K}\Gamma(w)=p^{D+K}\Gamma(w)$, so $\Gamma(y)\in p^KA_{\max}$ (no
$p$-torsion). So $\Gamma(y)=0$ (\cref{p7:gf:amax}(c)); and $\Gamma(p^{-m}y)=p^{-m}\Gamma(y)$.
(f) $\varphi(E)=\varphi(A)z^{ep}+p$ and $z^e=A^{-1}(E-p)$, so $\varphi(E)/p=1+y$ with $y=\varphi(A)A^{-p}p^{p-1}(E/p-1)^p\in p\,\mathfrak S[E/p]$. The partial sums of
$\sum_k(-y)^k$ lie in $\mathfrak S[E/p]$ and its tails in $p^nA_{\max}$, so $(1+y)^{-1}\in A_{\max}$ lies in $S_B$ (definition of $S_B$, with $m=0$), and
$\varphi(E)^{-1}=p^{-1}(1+y)^{-1}\in S_B$. For $g\in G_{\Q_p}$, $\theta(g(E))=g(\theta(E))=0$, so $E\mid g(E)$ ($E$ generates $\ker\theta$); likewise $E\mid g^{-1}(E)$,
hence $g(E)\mid E$, and the quotient is a unit of the domain $A_{\inf}$.
(g) Choose $k$ with $p^ky\in A_{\max}$ and, by (d), $p^{D}p^ky=a+p^{D+k+K}w$. By the proof of \cref{p7:gf:F1-t}(b), $(p,z)^{e(D+k+K)}\subseteq(p,\xi)^{D+k+K}$, and by (Co1)
there is a finite $G$ with $a-\sum_{j\in G}\varrho_j(a)b_j\in(p,\xi)^{D+k+K}\subseteq p^{D+k+K}A_0$ (\cref{p7:gf:amax}(b)). The map $T=\mathrm{id}-\sum_{j\in G}b_j\tilde\varrho_j$ of
$B^+$ is additive, commutes with $p$ and maps $A_{\max}$ into $A_{\max}$ (\cref{p7:gf:ext}(ii)). Hence $p^{D+k}T(y)=T(a)+p^{D+k+K}T(w)\in p^{D+k+K}A_{\max}$, and
$T(y)\in p^KA_{\max}$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Bounded denominators]\label{p7:gf:F2-den}
There is $N\ge0$ such that: whenever $(x,y)$ is a solution, $f\colon A_{\inf}\to A_{\inf}$ is $\mathfrak S$-linear and $w\in(B^+)^r$ satisfies $U\tilde f(y)=E^Hw$, then
$p^Nw\in A_{\inf}^r$.
\end{lemma}
\begin{proof}
\emph{Step 1: a bound in $A_{\max}$.} Choose $k$ with $p^kU,p^kU'\in M_r(A_{\max})$. \emph{(i) If $y_0\in A_{\max}^r$ and $Uy_0=E^Hw_0$, then $p^{k+2H}w_0\in A_{\max}^r$:}
indeed $E^Hp^kw_0=p^kUy_0\in A_{\max}^r$, and $E\mid\mu$, so \cref{p7:gf:F2-aux}(b) applies. Now let $(x,y)$, $f$, $w$ be as in the statement. Then
$(E\tau)^Hy=U'Uy=E^HU'x$, so $\tau^Hy=U'x$ and $p^k\tau^Hy\in A_{\max}^r$; by \cref{p7:gf:F2-aux}(b) with $e=\tau$, $p^{k+2H}y\in A_{\max}^r$. By
\cref{p7:gf:ext}(ii), $y_0=p^{k+2H}\tilde f(y)\in A_{\max}^r$, and $Uy_0=E^Hp^{k+2H}w$; by (i), $p^mw\in A_{\max}^r$ with $m=2k+4H$.

\emph{Step 2: descent along Frobenius. Given $(x,y)$, $f$, $w$ as in the statement, there are $(x',y')$, $f'$, $w'$ of the same kind with $\varphi(w')=vE^Hw$.} Put
$x'=\varphi^{-1}(vE^Hx)\in A_{\inf}^r$ (B1) and $y''=U'x'$, so $Uy''=(E\tau)^Hx'$. Apply $\varphi$, using (P2) and $\varphi(\tau)=\mu$:
$vUF\varphi(y'')=\varphi(E)^H\mu^HvE^Hx=\varphi(E)^H\mu^HvUy$, so $F\varphi(y'')=\varphi(E)^H\mu^Hy$ ($U$ injective, $v$ a unit) and
$\varphi(y'')=\mu^H\varphi(E)^HF'y$. By \cref{p7:gf:F2-aux}(c), $y''=\tau^Hy'$ with $y'\in(B^+)^r$, and $Uy'=E^Hx'$ after cancelling $\tau^H$. Let
$f'=\varphi^{-1}\circ f\circ\varphi$, which is $\mathfrak S$-linear (proof of \cref{p7:gf:C2}(a)). By (P4), $U\tilde f'(y')=E^Hw'$ for some $w'$. The map
$\Gamma=\varphi\circ\tilde f'-\tilde f\circ\varphi$ of $B^+$ is additive, commutes with $p$, preserves $A_{\max}$ (\cref{p7:gf:ext}(ii), (B5)) and vanishes on $A_{\inf}$
(there it is $\varphi\varphi^{-1}f\varphi-f\varphi=0$); so $\Gamma=0$ by \cref{p7:gf:F2-aux}(e), i.e.\ $\varphi\tilde f'=\tilde f\varphi$. From $Uy'=E^Hx'$, as above,
$F\varphi(y')=\varphi(E)^Hy$. Apply $\tilde f$, which is $S_B$-linear while $F$ and $\varphi(E)^H$ have entries in $S_B$ (\cref{p7:gf:ext}(iii)):
$F\varphi(\tilde f'(y'))=F\tilde f(\varphi(y'))=\varphi(E)^H\tilde f(y)$. Hence
\[
\varphi(E)^H\varphi(w')=\varphi(U\tilde f'(y'))=vUF\varphi(\tilde f'(y'))=v\varphi(E)^HU\tilde f(y)=v\varphi(E)^HE^Hw ,
\]
and $\varphi(w')=vE^Hw$ since $\varphi(E)\ne0$.

\emph{Step 3: contraction.} Let $\mathcal V\subseteq A_{\max}$ be the set of all entries $p^mw_i$ of vectors $p^mw$ with $(x,y)$, $f$, $w$ as in the statement (Step 1). For
such an entry, Step 2 gives $p^mw'_i\in\mathcal V$ with $\varphi(p^mw'_i)=vE^Hp^mw_i$; as $\xi^H=u^HE^H$, $\xi^H\cdot p^mw_i=u^Hv^{-1}\varphi(p^mw'_i)$. By
\cref{p7:gf:F1-t}(b) with $n=H$, $c=u^Hv^{-1}$, $p^{H+1}\mathcal V\subseteq A_{\inf}$. So $N=H+1+m$ works.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace The module of solutions over $S_B$]\label{p7:gf:F2-span}
Let $\mathcal P=\{x\in A_{\inf}^r:\ Uy=E^Hx\text{ for some }y\in S_B^r\}$. Then $\mathcal P$ is an $\mathfrak S$-submodule of $A_{\inf}^r$ and:
\textup{(a)} elements of $\mathcal P$ that are linearly independent over $\mathfrak S$ are linearly independent over $A_{\inf}$; so at most $r$ of them are independent;
\textup{(b)} if $x\in A_{\inf}^r$ and $px\in\mathcal P$, then $x\in\mathcal P$; and if $a,b\in\mathcal P$ with $za=pb$, then $a\in p\mathcal P$;
\textup{(c)} $\mathcal P$ is a free $\mathfrak S$-module of rank at most $r$.
Consequently there are $Q\in M_r(A_{\inf})$, whose columns span $\mathcal P$ over $\mathfrak S$, and $Z\in M_r(S_B)$ with $UZ=E^HQ$.
\end{lemma}
\begin{proof}
$\mathcal P$ is an $\mathfrak S$-module because $\mathfrak S\subset S_B$ and $S_B$ is a ring. Solutions over $S_B$ and their $x$ have the same $A_{\inf}$-relations: if
$Uy_l=E^Hx_l$ and $a_l\in A_{\inf}$, then $\sum_la_ly_l=0$ if and only if $\sum_la_lx_l=0$ ($U$ is injective, $E\ne0$, $B^+$ a domain).
(a) Let $x_1,\dots,x_k\in\mathcal P$ be $\mathfrak S$-independent, with solutions $y_l\in S_B^r$, and let $\sum_la_lx_l=0$, $a_l\in A_{\inf}$. Then $\sum_la_ly_l=0$. For
$j\in I$ apply $\tilde\varrho_j$: as $\tilde\varrho_j(a_ly)=y\,\varrho_j(a_l)$ for $y\in S_B$ (\cref{p7:gf:ext}(i),(iii)), $\sum_l\varrho_j(a_l)y_l=0$, hence
$\sum_l\varrho_j(a_l)x_l=0$ with $\varrho_j(a_l)\in\mathfrak S$, and so $\varrho_j(a_l)=0$ for all $j,l$. By (Co2), all $a_l=0$. Independent vectors of $A_{\inf}^r$ are
independent over the fraction field of the domain $A_{\inf}$, so $k\le r$.
(b) If $Uy=E^Hpx$ with $y\in S_B^r$, then $U(p^{-1}y)=E^Hx$ and $p^{-1}y\in S_B^r$. If $za=pb$, then $p\mid za$ entrywise in $A_{\inf}$; $p$ is prime and $p\nmid z$
(proof of \cref{p7:gf:Zfacts}(b)), so $a=pa'$ with $a'\in A_{\inf}^r$, and $a'\in\mathcal P$ by the first part.
(c) \emph{Step 1: if $d\ge0$, $c_{ab}\in\mathcal P$ and $\sum_{a+b=d}p^az^bc_{ab}\in\mathfrak m^{d+1}\mathcal P$, then all $c_{ab}\in\mathfrak m\mathcal P$.} This is Step~1 of the
proof of \cref{p7:gf:kill-retraction} with $\mathcal P$ in place of $A_{\inf}$; that proof uses only that $p$ is a non-zero-divisor on the module (here: $\mathcal P\subseteq A_{\inf}^r$)
and that $z\bar c=0$ in the module modulo $p$ implies $\bar c=0$ (here: (b), applied $d$ times to cancel $z^d$). \emph{Step 2: lifts of a basis.} $\mathcal P/\mathfrak m\mathcal P$ is a vector space
over $k=\mathfrak S/\mathfrak m$. Let $m_1,\dots,m_s\in\mathcal P$ have linearly independent images in it. If $\sum_i\sigma_im_i=0$ with $\sigma_i\in\mathfrak S$ not all zero, let
$d$ be maximal with all $\sigma_i\in\mathfrak m^d$ ($\bigcap_d\mathfrak m^d=0$ in $\mathfrak S$) and write $\sigma_i=\sum_{a+b=d}p^az^b\sigma_{i,ab}$; Step~1 gives
$\sum_i\sigma_{i,ab}m_i\in\mathfrak m\mathcal P$ for all $a,b$, so all $\sigma_{i,ab}\in\mathfrak m$, and all $\sigma_i\in\mathfrak m^{d+1}$, a contradiction. So the $m_i$ are
$\mathfrak S$-independent, and $s\le r$ by (a). Hence $\dim_k\mathcal P/\mathfrak m\mathcal P\le r$; take $m_1,\dots,m_s$ lifting a basis. \emph{Step 3: they span.}
$\mathcal P=\sum_i\mathfrak Sm_i+\mathfrak m\mathcal P$, hence $\mathfrak m^n\mathcal P\subseteq\sum_i\mathfrak m^nm_i+\mathfrak m^{n+1}\mathcal P$ for all $n$. For $x\in\mathcal P$ we
obtain $\sigma_i^{(n)}\in\mathfrak S$ with $x-\sum_i\sigma_i^{(n)}m_i\in\mathfrak m^n\mathcal P$ and $\sigma_i^{(n+1)}-\sigma_i^{(n)}\in\mathfrak m^n$. As $\mathfrak S=W[[z]]$ is
$\mathfrak m$-adically complete, $\sigma_i^{(n)}\to\sigma_i$ with $\sigma_i-\sigma_i^{(n)}\in\mathfrak m^n$, and $x-\sum_i\sigma_im_i\in\mathfrak m^nA_{\inf}^r$ for all $n$, hence
is $0$ (B9). So $m_1,\dots,m_s$ is a basis of $\mathcal P$.
Finally let $Q$ have columns $m_1,\dots,m_s,0,\dots,0$ and $Z$ the corresponding solutions over $S_B$ (and $0$).
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Divisibility through the span]\label{p7:gf:F2-dvd}
Let $Q,Z$ be as in \cref{p7:gf:F2-span}, $(x,y)$ a solution, $\delta\in A_{\inf}$ with $p\nmid\delta$, and $l,g\in A_{\inf}^r$ \textup{(}rows\textup{)} with $lQ=\delta g$. Then
$\delta\mid l\cdot x$ in $A_{\inf}$. Moreover $\det Q\ne0$, so the columns of $Q$ are a basis of $\mathcal P$.
\end{lemma}
\begin{proof}
Let $N$ be as in \cref{p7:gf:F2-den} and $k$ as in Step~1 of its proof. \emph{Approximation.} Fix $m\ge0$. By \cref{p7:gf:F2-aux}(g) (for each entry of $y$) there is a finite
$G\subseteq I$ with $y-\sum_{j\in G}b_j\tilde\varrho_j(y)\in p^{m+k+2H}A_{\max}^r$. For $j\in G$, (P4) gives $U\tilde\varrho_j(y)=E^Hw_j$, and $x'_j=p^Nw_j\in A_{\inf}^r$
(\cref{p7:gf:F2-den}); as $p^N\tilde\varrho_j(y)\in S_B^r$ (Co3), $x'_j\in\mathcal P$, so $x'_j=Qs_j$ with $s_j\in\mathfrak S^r$. Put
$\tau_m=p^Nx-Q\sum_{j\in G}b_js_j\in A_{\inf}^r$. Then $y_e=p^N\bigl(y-\sum_{j\in G}b_j\tilde\varrho_j(y)\bigr)$ satisfies $Uy_e=E^H\tau_m$, and
$y_e=p^{m+k+2H}y_1$ with $y_1\in A_{\max}^r$; so $Uy_1=E^Hp^{-m-k-2H}\tau_m$, and by (i) of Step~1 of the proof of \cref{p7:gf:F2-den}, $p^{-m}\tau_m\in A_{\max}^r$. Thus the
entries of $\tau_m$ lie in $A_{\inf}\cap p^mA_{\max}=(p,\xi)^m$ (\cref{p7:gf:amax}(b), (c)), and
\[
l\cdot(p^Nx)-\delta\,\bigl(g\cdot\textstyle\sum_{j\in G}b_js_j\bigr)=l\cdot\tau_m\in(p,\xi)^m .
\]
\emph{Closedness of $\delta A_{\inf}$.} Let $y_0=l\cdot(p^Nx)$; so for every $m$, $y_0\in\delta A_{\inf}+(p,\xi)^m$. The image $\bar\delta$ of $\delta$ in the valuation ring
$\cO_{\C_p}^\flat=A_{\inf}/p$ is non-zero and the image of $\xi$ is a non-zero non-unit (proof of (B1)), so for some $K$, $\bar\xi^K\in\bar\delta\cO_{\C_p}^\flat$, i.e.\
$\xi^K\in(p,\delta)$; then $\xi^{Kn}\in(p^n,\delta)$ and $(p,\xi)^{(K+1)n}\subseteq(p^n,\delta)$. Hence $y_0\in(p^n,\delta)$ for all $n$: $y_0=\delta c_n+p^nd_n$. Then
$\delta(c_{n+1}-c_n)=p^n(d_n-pd_{n+1})$, and since $p$ is prime with $p\nmid\delta$, $p^n\mid c_{n+1}-c_n$; so $c_n\to c$ $p$-adically (\cref{p7:gf:amax}(a)) and
$y_0-\delta c\in\bigcap_np^nA_{\inf}=0$. So $\delta\mid p^N(l\cdot x)$, and as $p\nmid\delta$, $\delta\mid l\cdot x$ (cancel one $p$ at a time).
\emph{$\det Q\ne0$.} Suppose $lQ=0$ for a row $l$. For $x\in A_{\inf}^r$, $(\tau^Hx,U'x)$ is a solution ((P1)), and for every $n$ the above with $\delta=z^n$, $g=0$ gives
$z^n\mid\tau^H\,l\cdot x$ in $A_{\inf}$. By \cref{p7:gf:SB}(d), $\tau^H\,l\cdot x=0$, so $l\cdot x=0$ for all $x$, and $l=0$. Hence $\det Q\ne0$; in particular no column is $0$,
so $s=r$ in \cref{p7:gf:F2-span}.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Frobenius, Galois and saturation properties of $Q$]\label{p7:gf:F2-props}
\textup{(a)} $\varphi(Q)=vQ\Phi$ with $\Phi\in M_r(\mathfrak S)$, and $p\nmid\det\Phi$.
\textup{(b)} For $g\in G_{\Q_p}$ fixing $W$ and $\theta(z)$ there is $\rho'_g\in M_r(A_{\inf})$ with $Ug(Z)=E^H\rho'_gg(Q)$. If $g$ fixes $\mathfrak S$ pointwise, then
$g(Z)=Z$ and $Q=\rho'_gg(Q)$.
\textup{(c)} If $\sigma\in\mathfrak S^r$ and $p$ divides every entry of $Q\sigma$, then $p$ divides every entry of $\sigma$.
\end{lemma}
\begin{proof}
(a) Apply $\varphi$ to $UZ=E^HQ$ and use (P2): $vUF\varphi(Z)=\varphi(E)^H\varphi(Q)$. With $\psi=\varphi(E)^{-1}\in S_B$ (\cref{p7:gf:F2-aux}(f)),
$U\bigl(E^H\psi^HF\varphi(Z)\bigr)=E^H\,v^{-1}\varphi(Q)$, and $E^H\psi^HF\varphi(Z)$ has entries in $S_B$ ($\varphi(S_B)\subseteq S_B$). So the columns of $v^{-1}\varphi(Q)$
lie in $\mathcal P$, and $v^{-1}\varphi(Q)=Q\Phi$ with $\Phi\in M_r(\mathfrak S)$. If $p\mid\det\Phi$: taking determinants, $\varphi(\det Q)=v^r\det Q\det\Phi$; if
$p^n\mid\det Q$ then $p^{n+1}\mid\varphi(\det Q)$, hence $p^{n+1}\mid\det Q$ ($\varphi$ is a bijective ring map fixing $p$); so $\det Q\in\bigcap_np^nA_{\inf}=0$, contradicting
\cref{p7:gf:F2-dvd}.
(b) Apply $g$ to $UZ=E^HQ$: $g(U)g(Z)=g(E)^Hg(Q)=E^Hr_g^Hg(Q)$ (\cref{p7:gf:F2-aux}(f)); multiply by $\rho_g$ and use (P3): $Ug(Z)=E^H\rho'_gg(Q)$ with
$\rho'_g=r_g^H\rho_g$. If $g$ fixes $\mathfrak S$ pointwise, it fixes $W$ and $\theta(z)$ ($\theta(z)=\theta(g z)=g\theta(z)$), and it fixes $S_B$ pointwise: for $\sigma\in S_B$
with $p^m\sigma=s_n+p^nw_n$ ($s_n\in\mathfrak S[E/p]$, fixed by $g$), $g(p^m\sigma)-p^m\sigma=p^n(g(w_n)-w_n)\in p^nA_{\max}$ for all $n$. So $g(Z)=Z$, and
$E^HQ=UZ=E^H\rho'_gg(Q)$ gives $Q=\rho'_gg(Q)$.
(c) Let $Q\sigma=pw$, $w\in A_{\inf}^r$. Then $U(Z\sigma\,p^{-1})=E^Hw$ with $Z\sigma p^{-1}\in S_B^r$, so $w\in\mathcal P$, $w=Q\sigma'$ with $\sigma'\in\mathfrak S^r$, and
$Q(\sigma-p\sigma')=0$; as $\det Q\ne0$, $\sigma=p\sigma'$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace The key point]\label{p7:gf:F2-key}
Let $Q\in M_r(A_{\inf})$ with $\det Q\ne0$ be such that $p$ divides every entry of $\sigma$ whenever $\sigma\in\mathfrak S^r$ and $p$ divides every
entry of $Q\sigma$ \textup{(}as in \cref{p7:gf:F2-props}(c)\textup{)}. Suppose moreover that $\varphi(Q)=vQ\Phi$ with $v\in A_{\inf}^\times$, $\Phi\in M_r(\mathfrak S)$ and
$p\nmid\det\Phi$, and that for every $g\in G_{\Q_p}$ fixing $\mathfrak S$ pointwise $Q=\rho'_gg(Q)$ for some $\rho'_g\in M_r(A_{\inf})$. Then $p\nmid\det Q$.
\end{lemma}
\emph{Idea of the proof.} If $p\mid\det Q$, the reduction $\bar Q$ of $Q$ modulo $p$, a matrix over the valuation ring $\cO_{\C_p}^\flat$, has a kernel
vector $\alpha$ with a coordinate $1$ which, by a minimal-support argument, is fixed by every ring endomorphism that keeps it in the kernel;
by the Galois hypothesis it is fixed by all $g\in G_{\Q_p}$ fixing $\mathfrak S$. Such fixed elements of the tilt are approximated, component by
component, by reductions of elements of $\mathfrak S$; this is where Ax's theorem enters, through the values $\theta(\varphi^{-n}(\mathfrak S))$, which are
algebraic. The Frobenius relation carries $\bar Q\alpha=0$ to $\bar Q\bar C_n\alpha^{p^n}=0$; reading this at a deep component, through $\mathfrak S$-linear
coordinates that separate modulo $p$, forces every component of a fixed non-zero element of $\cO_{\C_p}^\flat$ to vanish.

\emph{Notation for this proof.} For $a\in A_{\inf}$ (or a vector or matrix over $A_{\inf}$) $\bar a$ denotes its image in $A_{\inf}/p=\cO_{\C_p}^\flat$ (B9).
For $y\in\cO_{\C_p}^\flat$ we use the family $(y^{(m)})_{m\ge0}$ in $\cO_{\C_p}$ of (B10) (stated before the pairing lemma of the proof of
\cref{prop:p7l-walk}): $(y^{(m+1)})^p=y^{(m)}$, products are taken componentwise, and $v^\flat(y)=v_p(y^{(0)})$ is the valuation of $\cO_{\C_p}^\flat$; put
$\kappa_m(y)=y^{(m)}\bmod p\in\cO_{\C_p}/p$. For $n\ge0$ let $\theta_n=\theta\circ\varphi^{-n}\colon A_{\inf}\to\cO_{\C_p}$ ($\varphi$ is bijective, (B1)).
$(\varrho_j)_{j\in I}$ are the $\mathfrak S$-linear coordinates $A_{\inf}\to\mathfrak S$ of the paragraph ``Coordinates'' in the proof of (F2) above, with the
property (Co1) stated there, and $\varrho=\varrho_{j_0}$ is the retraction of \cref{p7:gf:kill-retraction} ($\varrho(s)=s$ for $s\in\mathfrak S$). $\mathcal H$ is the
group of all $g\in G_{\Q_p}$ with $g(s)=s$ for every $s\in\mathfrak S$. The chart is $(W,\pi,\pi^\flat,\mathfrak S,z,E=z^eA+p,\Gamma')$; $\pi_m=(\pi^\flat)^{(m)}$, so
$\pi_0=\pi$ and $\pi_{m+1}^p=\pi_m$. On $\C_p$, $|\cdot|$ is the absolute value with $v_p(p)=1$.

\begin{lemma}[\NumberTag{GAL}\enspace Ax's theorem, in the form used]\label{p7:gf:F2key:ax}
Let $J$ be any subgroup of $G_{\Q_p}$, not necessarily closed, and let $x\in\C_p$ satisfy $h(x)=x$ for all $h\in J$. Then for every $\epsilon>0$
there is $y\in\overline{\Q}_p$ with $h(y)=y$ for all $h\in J$ and $|x-y|<\epsilon$.
\end{lemma}
\emph{Relation to the literature.} (1) Ax proves: let $k$ be a field with a non-trivial valuation (in an ordered abelian group) for which $k$
is henselian; if $G_k=\mathrm{Gal}(\tilde k/k)$, $\tilde k$ an algebraic closure, acts by uniform continuity on the completion of $\tilde k$, then the
fixed field is the completion of the perfect closure of $k$ \cite[Theorem, p.~417; proof in \S3, pp.~425--426]{Ax1970}. (The statement there
begins ``Let $K$ be a local field''; the letter is $k$ in the conventions fixed just before it, on the same page.) This generalises Tate's
theorem for $\mathrm{char}\,k=0$ and an archimedean value group \cite[p.~417]{Ax1970}; Tate's theorem \cite[\S3.3, Thm.~1, p.~176]{Tate1967} (for finite extensions of $\Q_p$) is not used here. For closed subgroups of $G_{\Q_p}$ the statement is the inclusion of the Ax--Sen--Tate theorem that is not
obvious. (2) What is changed here: the theorem is applied to the fixed field $k=\overline{\Q}_p^{\,J}$ of an arbitrary subgroup, and
the passage from $J$ to the closed subgroup $G_k$ is added. (3) The adapted statement is derived in the proof below.
\begin{proof}
\emph{Base facts.} (i) If $L\subset\overline{\Q}_p$ is a finite extension of $\Q_p$, the restriction of $|\cdot|$ is the unique absolute value of $L$
extending $|\cdot|_p$, and $L$ is complete for it \cite[Ch.~II, Thm.~(4.8), p.~131]{Neukirch1999}. Hence every $g\in G_{\Q_p}$ preserves $|\cdot|$ on
$\overline{\Q}_p$ ($y\mapsto|g(y)|$ is an absolute value of $\Q_p(y)$ extending $|\cdot|_p$), so it extends uniquely to a continuous, isometric
automorphism of the completion $\C_p$; this is the action of $G_{\Q_p}$ on $\C_p$ and on $\cO_{\C_p}$. (ii) A valued field is henselian if and only if
its valuation extends uniquely to every algebraic extension \cite[Ch.~II, Thm.~(6.6), p.~147]{Neukirch1999}. (iii) For a Galois extension
$\Omega/k$, $K\mapsto\mathrm{Gal}(\Omega/K)$ is a bijection from the subextensions onto the closed subgroups for the Krull topology, $K$ being the
fixed field of $\mathrm{Gal}(\Omega/K)$ \cite[Ch.~IV, Thm.~(1.2), p.~263]{Neukirch1999}.

\emph{The field $k$.} Let $k=\{y\in\overline{\Q}_p:h(y)=y\ \text{for all }h\in J\}$, a field with $\Q_p\subseteq k\subseteq\overline{\Q}_p$, valued by the restriction
of $v_p$ (non-trivial: $v_p(p)=1$). It is henselian: an algebraic extension of $k$ embeds over $k$ into the algebraic closure $\overline{\Q}_p$ of $k$, and
every valuation of its image extending $v_p|_k$ extends $v_p$ on $\Q_p$, so is unique by (i) (apply (i) on each finite subextension $\Q_p(a)$ of the
image); apply (ii). In Ax's notation $\tilde k=\overline{\Q}_p$, the
completion of $\tilde k$ is $\C_p$, $G_k=\mathrm{Gal}(\overline{\Q}_p/k)\subseteq G_{\Q_p}$ acts on it by the continuous extensions of (i), and the perfect closure of
$k$ is $k$ ($\mathrm{char}\,k=0$), whose completion is the closure $\hat k$ of $k$ in $\C_p$. So Ax's theorem gives: \emph{every element of $\C_p$ fixed by
$G_k$ lies in $\hat k$.}

\emph{From $J$ to $G_k$.} The stabiliser $\mathrm{St}(x)=\{g\in G_{\Q_p}:g(x)=x\}$ is closed. Indeed let $g(x)\ne x$, $\delta=|g(x)-x|$, and choose
$y\in\overline{\Q}_p$ with $|x-y|<\delta$. The set $U=g\,\mathrm{Gal}(\overline{\Q}_p/\Q_p(y))$ is open and contains $g$, and $g'(y)=g(y)$ for $g'\in U$. As
$g(x)-x=g(x-y)+(g(y)-y)+(y-x)$ with the first and last terms of absolute value $|x-y|<\delta$ ((i)), $|g(y)-y|=\delta$; likewise
$g'(x)-x=g'(x-y)+(g(y)-y)+(y-x)$ gives $|g'(x)-x|=\delta\ne0$ for $g'\in U$. So $U\cap\mathrm{St}(x)=\emptyset$. Let $\bar J$ be the closure of $J$. For
$y\in\overline{\Q}_p$, $\mathrm{St}(y)=\mathrm{Gal}(\overline{\Q}_p/\Q_p(y))$ is open, hence closed; so $\bar J$ fixes $k$ pointwise and $k$ is the fixed field of
$\bar J$. By (iii), $\bar J=\mathrm{Gal}(\overline{\Q}_p/k)=G_k$. As $J\subseteq\mathrm{St}(x)$, which is closed, $G_k=\bar J\subseteq\mathrm{St}(x)$.

Hence $x\in\hat k$: there is $y\in k$ with $|x-y|<\epsilon$, and $y$ is fixed by $J$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace The maps $\theta_n$ and $\kappa_n$]\label{p7:gf:F2key:theta}
\textup{(a)} $\theta_n$ is a surjective ring homomorphism onto $\cO_{\C_p}$; $\theta_{n+1}\circ\varphi=\theta_n$; $g\circ\theta_n=\theta_n\circ g$ for $g\in G_{\Q_p}$; and
$\ker\theta_n=\varphi^n(E)A_{\inf}$ with $\varphi^n(E)\in\mathfrak S$.
\textup{(b)} For $u\in\cO_{\C_p}^\flat$: $\theta_n([u])=u^{(n)}$. For $a\in A_{\inf}$: $\theta_n(a)\equiv\bar a^{(n)}\pmod{p\cO_{\C_p}}$, $\overline{\varphi(a)}=\bar a^{\,p}$, and
$\overline{g(a)}=g(\bar a)$, $g([u])=[g(u)]$ for $g\in G_{\Q_p}$.
\textup{(c)} $\kappa_n\colon\cO_{\C_p}^\flat\to\cO_{\C_p}/p$ is a ring homomorphism with $\kappa_n(\bar a)=\theta_n(a)\bmod p$, and $\kappa_{n+1}(y^p)=\kappa_n(y)$; hence
$\kappa_{M+n}(y^{p^n})=\kappa_M(y)$.
\textup{(d)} If $y\in\cO_{\C_p}^\flat$ and $\kappa_n(y)=0$ for all $n$, then $y=0$. If $a\in A_{\inf}$ and $\theta_n(a)=0$ for all $n$, then $a=0$.
\textup{(e)} $\theta_n$ is the identity on $\Z_p$; $\theta_n(\mathfrak S)\subseteq\theta_{n+1}(\mathfrak S)$; and $\theta_n(\mathfrak S)\subseteq\overline{\Q}_p$.
\textup{(f)} Let $f\colon A_{\inf}\to\mathfrak S$ be $\mathfrak S$-linear, $\beta\in\mathfrak S$, $r\in A_{\inf}$, and $\theta_n(r)\in\theta_n(\beta)\cO_{\C_p}$. Then
$\theta_n(f(r))=\theta_n(\beta)\theta_n(x)$ for some $x\in\mathfrak S$. In particular, if $\theta_n(r)\in p\cO_{\C_p}$ then $\theta_n(f(r))\in p\cO_{\C_p}$.
\end{lemma}
\begin{proof}
(a) $\theta$ is a surjective ring homomorphism onto $\cO_{\C_p}$ commuting with $G_{\Q_p}$ (B1), \cite[Prop.~2.4~(i), p.~537]{Fontaine1982}; $\varphi$ is
a ring automorphism of $A_{\inf}$ (B1) commuting with Galois elements (notation of \cref{p7:gf:frame}). The identity
$\theta_{n+1}(\varphi(a))=\theta(\varphi^{-n}(a))$ is clear. $\theta_n(a)=0$ iff $\varphi^{-n}(a)\in\ker\theta=EA_{\inf}$ (property (a) after the definition of
Kummer charts) iff $a\in\varphi^n(E)A_{\inf}$; and $\varphi(\mathfrak S)\subseteq\mathfrak S$ (proof of \cref{p7:gf:frame-inputs}).
(b) By (B11) $\varphi$ acts on Witt components by $x\mapsto x^p$, so $\varphi([u])=[u^p]$ and $\varphi^{-n}([u])=[u^{1/p^n}]$, the root taken in the perfect
ring $\cO_{\C_p}^\flat$; and $\overline{\varphi(a)}=\bar a^{\,p}$, since $\bar a$ is the first component of $a$ ($pA_{\inf}$ is the set of vectors with vanishing
first component, (B11); the $0$-th component of a sum or product is the sum or product of the $0$-th components, so $a\mapsto a_0$ is the
reduction of (B9)). By \cite[Prop.~2.4, p.~537]{Fontaine1982} (with $A=\Z_p$, $\pi=p$), $\theta(\sum_kp^k[u_k])=\sum_kp^ku_k^{(0)}$; so
$\theta([v])=v^{(0)}$. Since products in $\cO_{\C_p}^\flat$ are componentwise (B10), $(u^{(m+n)})_m$ is a $p^n$-th root of $u$, the only one
($\cO_{\C_p}^\flat$ is a domain of characteristic $p$); so $(u^{1/p^n})^{(0)}=u^{(n)}$ and $\theta_n([u])=u^{(n)}$. For $a\in A_{\inf}$ write $a=[\bar a]+pa'$
(unique expansion $a=\sum_kp^k[u_k]$, proof of \cref{p7:gf:amax}(a)); then $\theta_n(a)=\bar a^{(n)}+p\theta_n(a')\equiv\bar a^{(n)}$. Finally $G_{\Q_p}$ acts on
$W(\cO_{\C_p}^\flat)$ by functoriality \cite[\S2.3, p.~536]{Fontaine1982}, i.e.\ on components, which gives the last two identities.
(c) $a\mapsto\theta_n(a)\bmod p$ is a ring homomorphism $A_{\inf}\to\cO_{\C_p}/p$ that kills $pA_{\inf}$, and by (b) it equals $a\mapsto\kappa_n(\bar a)$; as
$a\mapsto\bar a$ is onto, $\kappa_n$ is a ring homomorphism. $(y^p)^{(n+1)}=(y^{(n+1)})^p=y^{(n)}$ (B10).
(d) $(y^{(n)})^{p^n}=y^{(0)}$, so $v_p(y^{(n)})=v^\flat(y)/p^n$. If $\kappa_n(y)=0$ then $v_p(y^{(n)})\ge1$; if this holds for all $n$, $v^\flat(y)=\infty$ and
$y=0$. If $\theta_n(a)=0$ for all $n$, then $\kappa_n(\bar a)=0$ for all $n$ by (c), so $\bar a=0$, $a=pa_1$, and $\theta_n(a_1)=0$ for all $n$ ($\cO_{\C_p}$ has
no $p$-torsion). Repeating, $a\in\bigcap_kp^kA_{\inf}=0$ (\cref{p7:gf:amax}(a)).
(e) $\theta_n$ fixes $\Z$ and maps $p^kA_{\inf}$ into $p^k\cO_{\C_p}$, so it fixes the $p$-adic limits $\Z_p\subset A_{\inf}$. For $s\in\mathfrak S$,
$\theta_n(s)=\theta_{n+1}(\varphi(s))$ with $\varphi(s)\in\mathfrak S$. For the last assertion: $z=[\pi^\flat]$, so $\theta_n(z)=\pi_n$ by (b). $\varphi$ maps
$W=W(\mathbb F_{p^{f_c}})$ onto itself (by functoriality of $W$, $W(\mathbb F_{p^{f_c}})\subset W(\cO_{\C_p}^\flat)$ consists of the vectors with components in
$\mathbb F_{p^{f_c}}$, and by (B11), on components $x\mapsto x^p$ is bijective on $\mathbb F_{p^{f_c}}$), so $\theta_n(W)=\theta(W)$, which lies in
$K'=W[1/p](\pi)\subset\overline{\Q}_p$ (definition of Kummer charts); it is finite over $\Q_p$ ($[W[1/p]:\Q_p]=f_c$ and $\pi\in\overline{\Q}_p$). Put $L_n=K'(\pi_n)\subset\overline{\Q}_p$, finite over $\Q_p$. For $s=\sum_kw_kz^k\in\mathfrak S$ ($w_k\in W$) and $K_0\ge0$ write
$s=\sum_{k<K_0}w_kz^k+z^{K_0}s'$ with $s'\in\mathfrak S$; then $\theta_n(s)-\sum_{k<K_0}\theta_n(w_k)\pi_n^k=\pi_n^{K_0}\theta_n(s')\in\pi_n^{K_0}\cO_{\C_p}$, and
$v_p(\pi_n)=v_p(\pi)/p^n=1/(e_cp^n)>0$. So $\theta_n(s)$ is a limit of elements of $L_n$; $L_n$ is complete (base fact (i) of the proof of
\cref{p7:gf:F2key:ax}), hence closed in $\C_p$, and $\theta_n(s)\in L_n\subset\overline{\Q}_p$.
(f) Choose $c\in A_{\inf}$ with $\theta_n(r)=\theta_n(\beta)\theta_n(c)$ ((a)). Then $\theta_n(r-\beta c)=0$, so $r-\beta c=\varphi^n(E)b$ with $b\in A_{\inf}$. Apply
$f$ ($\beta,\varphi^n(E)\in\mathfrak S$): $f(r)-\beta f(c)=\varphi^n(E)f(b)$; apply $\theta_n$, which kills $\varphi^n(E)$: $\theta_n(f(r))=\theta_n(\beta)\theta_n(x)$ with
$x=f(c)$. For $\beta=p$ use $\theta_n(p)=p$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Approximation of fixed elements of the tilt]\label{p7:gf:F2key:approx}
Let $y\in\cO_{\C_p}^\flat$ with $g(y)=y$ for all $g\in\mathcal H$, and $M\ge0$. There is $n_0$ such that for every $n\ge n_0$ some $s\in\mathfrak S$ satisfies
$\kappa_M(y)=\kappa_n(\bar s)$.
\end{lemma}
\begin{proof}
Let $t=\theta_M([y])\in\cO_{\C_p}$. For $g\in\mathcal H$, $g(t)=\theta_M(g([y]))=\theta_M([g(y)])=t$ (\cref{p7:gf:F2key:theta}(a), (b)). By \cref{p7:gf:F2key:ax}
with $J=\mathcal H$ and $\epsilon=|p|$ there is $x\in\overline{\Q}_p$, fixed by $\mathcal H$, with $|t-x|<|p|$; so $x\in\cO_{\C_p}$ and $t-x\in p\cO_{\C_p}$.

\emph{$x$ lies in the field $F$ generated by the values.} Let $R_\infty=\bigcup_n\theta_n(\mathfrak S)$, an increasing union of subrings of $\overline{\Q}_p$
containing $\Z_p$ (\cref{p7:gf:F2key:theta}(e)), hence a subring, and $F=R_\infty[1/p]\supseteq\Q_p$. $F$ is a field: for $0\ne w\in F$, $w$ is algebraic over
$\Q_p$, so $\Q_p[w]\subseteq F$ is a finite-dimensional $\Q_p$-algebra without zero-divisors, hence a field, and $w^{-1}\in F$. Let $g\in G_{\Q_p}$ fix $F$
pointwise. For $s\in\mathfrak S$ and all $n$, $\theta_n(g(s)-s)=g(\theta_n(s))-\theta_n(s)=0$, so $g(s)=s$ by \cref{p7:gf:F2key:theta}(d); thus $g\in\mathcal H$
and $g(x)=x$. So $x$ is fixed by $\mathrm{Gal}(\overline{\Q}_p/F)$, and $x\in F$ \cite[Ch.~IV, Thm.~(1.2), p.~263]{Neukirch1999}.

\emph{Conclusion.} Write $p^cx\in R_\infty$ ($c\ge0$), say $p^cx\in\theta_{n_0}(\mathfrak S)$. Let $n\ge n_0$; then $p^cx=\theta_n(s_1)$ with $s_1\in\mathfrak S$
(\cref{p7:gf:F2key:theta}(e)). As $x\in\cO_{\C_p}$, $\theta_n(s_1)\in\theta_n(p^c)\cO_{\C_p}$, and \cref{p7:gf:F2key:theta}(f) with $f=\varrho$ (so $f(s_1)=s_1$),
$\beta=p^c$, gives $s\in\mathfrak S$ with $p^cx=\theta_n(s_1)=p^c\theta_n(s)$; so $x=\theta_n(s)$. By \cref{p7:gf:F2key:theta}(c), as $\overline{[y]}=y$,
$\kappa_M(y)=t\bmod p=x\bmod p=\theta_n(s)\bmod p=\kappa_n(\bar s)$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{ALG}\enspace Minimal support]\label{p7:gf:F2key:artin}
Let $\cO$ be a valuation ring and $B\in M_r(\cO)$ with $\det B=0$. There are $\alpha\in\cO^r$ and an index $\nu$ with $\alpha_\nu=1$, $B\alpha=0$, and
$g(\alpha)=\alpha$ for every ring endomorphism $g$ of $\cO$ with $Bg(\alpha)=0$ \textup{(}$g$ applied entrywise\textup{)}.
\end{lemma}
\begin{proof}
Over the fraction field $B$ has a non-zero kernel vector; clearing denominators, so does $B$ in $\cO^r$. Choose a non-zero $w\in\cO^r$ with $Bw=0$ and the
least number of non-zero entries. Of finitely many elements of a valuation ring one divides all others; choose $\nu$ with $w_\nu\mid w_i$ for all $i$,
so $w_\nu\ne0$, and put $\alpha_i=w_i/w_\nu\in\cO$. Then $\alpha_\nu=1$, $B\alpha=0$ ($\cO$ is a domain), and $\alpha$ has the same support as $w$. If
$Bg(\alpha)=0$, then $\delta=g(\alpha)-\alpha$ satisfies $B\delta=0$, $\delta_i=0$ where $\alpha_i=0$, and $\delta_\nu=g(1)-1=0$; so $\delta$ has fewer non-zero entries
than $w$, and $\delta=0$ by minimality.
\end{proof}
This is the device of a relation of minimal length, as in Artin's proof of the independence of characters
(E.~Artin, \emph{Galois Theory}); the proof above is complete.

\begin{lemma}[\GeometryTag{HOD}\enspace Rows that separate modulo $p$]\label{p7:gf:F2key:sep}
Let $Q\in M_r(A_{\inf})$ be such that, for $\sigma\in\mathfrak S^r$, if $p$ divides every entry of $Q\sigma$ in $A_{\inf}$, then $p$ divides every entry of $\sigma$ in
$A_{\inf}$. Then there are $N\in M_r(\mathfrak S)$ with $p\nmid\det N$ in $A_{\inf}$, and $j_k\in I$, $i_k\in\{1,\dots,r\}$ for $k=1,\dots,r$, such that
$(N\sigma)_k=\varrho_{j_k}\bigl((Q\sigma)_{i_k}\bigr)$ for all $\sigma\in\mathfrak S^r$ and all $k$.
\end{lemma}
\begin{proof}
For $j\in I$ and $1\le i\le r$ let $x^{(j,i)}=(\varrho_j(Q_{i1}),\dots,\varrho_j(Q_{ir}))\in\mathfrak S^r$ (a row); by $\mathfrak S$-linearity
$\varrho_j((Q\sigma)_i)=x^{(j,i)}\cdot\sigma$ for $\sigma\in\mathfrak S^r$. Let $X$ be the set of these rows.

\emph{Separation: if $c\in\mathfrak S^r$ and $p\mid x\cdot c$ in $A_{\inf}$ for every $x\in X$, then $p$ divides every $c_i$.} Fix $i$ and $n\ge1$, and let
$a=(Qc)_i$. All $\varrho_j(a)=x^{(j,i)}\cdot c$ lie in $pA_{\inf}$, and by (Co1) $a-\sum_{j\in G}\varrho_j(a)b_j\in\mathfrak m^nA_{\inf}\subseteq pA_{\inf}+z^nA_{\inf}$ for a
finite $G\subseteq I$. So $\bar a\in(\pi^\flat)^n\cO_{\C_p}^\flat$ for every $n$; as $\pi^\flat$ is a non-zero non-unit and the valuation is real (B9), $\bar a=0$.
Thus $p$ divides every entry of $Qc$, and the hypothesis gives $p\mid c_i$ for all $i$.

\emph{Choice of $N$.} For $N\in M_r(\mathfrak S)$ let $J(N)=\{k:\text{row }k\text{ of }N\text{ lies in }X\}$. Among the $N$ with $p\nmid\det N$ (the identity is one)
choose one with $J(N)$ maximal for inclusion. Suppose $k\notin J(N)$, and let $c\in\mathfrak S^r$ be the column of cofactors of row $k$
($c_i=\operatorname{adj}(N)_{ik}$), so that replacing row $k$ of $N$ by a row $x$ gives a matrix $N_x$ with $\det N_x=x\cdot c$. For $x\in X$,
$J(N_x)\supsetneq J(N)$, so $p\mid\det N_x=x\cdot c$ by maximality. By separation $p\mid c_i$ for all $i$, and then $p\mid\sum_iN_{ki}c_i=\det N$, a
contradiction. So every row of $N$ is some $x^{(j_k,i_k)}$, which is the assertion.
\end{proof}

\begin{proof}[Proof of \cref{p7:gf:F2-key}]
Suppose $p\mid\det Q$. The hypothesis on $p$-divisibility in the statement implies that of \cref{p7:gf:F2key:sep} (divisibility in $\mathfrak S$ implies
divisibility in $A_{\inf}$); let $N$, $j_k$, $i_k$ be as there, and $d=\det\Phi$.

\emph{Step 1: a kernel vector.} $\det\bar Q=\overline{\det Q}=0$ in the valuation ring $\cO_{\C_p}^\flat$ (B9), so \cref{p7:gf:F2key:artin} gives $\alpha\in(\cO_{\C_p}^\flat)^r$
and $\nu$ with $\alpha_\nu=1$, $\bar Q\alpha=0$, and $g(\alpha)=\alpha$ for every ring endomorphism $g$ of $\cO_{\C_p}^\flat$ with $\bar Qg(\alpha)=0$.

\emph{Step 2: $\alpha$ is fixed by $\mathcal H$.} Let $g\in\mathcal H$. Reducing $Q=\rho'_gg(Q)$ gives $\bar Q=\bar\rho'_g\,g(\bar Q)$
(\cref{p7:gf:F2key:theta}(b)), so $\bar Qg(\alpha)=\bar\rho'_g\,g(\bar Q\alpha)=0$, and $g(\alpha)=\alpha$ since $g$ acts on $\cO_{\C_p}^\flat$ by a ring
automorphism. So every $\alpha_i$ is fixed by $\mathcal H$.

\emph{Step 3: Frobenius.} Put $C_0=1$ and $C_{n+1}=\Phi\,\varphi(C_n)\in M_r(\mathfrak S)$. \emph{Claim: $\bar Q\bar C_n\alpha^{p^n}=0$}, where
$\alpha^{p^n}=(\alpha_i^{p^n})_i$. For $n=0$ this is Step~1. Reducing $\varphi(Q)=vQ\Phi$ gives $\bar Q^{(p)}=\bar v\bar Q\bar\Phi$, where ${}^{(p)}$ raises entries to the
$p$-th power (\cref{p7:gf:F2key:theta}(b)). Applying the ring endomorphism $y\mapsto y^p$ of $\cO_{\C_p}^\flat$ to $\bar Q\bar C_n\alpha^{p^n}=0$ gives
$\bar Q^{(p)}\,\overline{\varphi(C_n)}\,\alpha^{p^{n+1}}=0$, i.e.\ $\bar v\bar Q\bar\Phi\,\overline{\varphi(C_n)}\alpha^{p^{n+1}}=0$; as $\bar v$ is a unit, $\bar Q\bar C_{n+1}\alpha^{p^{n+1}}=0$.
Moreover $\det C_{n+1}=d\,\varphi(\det C_n)$, so $\det C_n=\prod_{i<n}\varphi^i(d)$ and $\overline{\det C_n}=\prod_{i<n}\bar d^{\,p^i}$.

\emph{Step 4: reading a deep component.} Let $\Delta=\bar d\cdot\overline{\det N}\in\cO_{\C_p}^\flat$; $\Delta\ne0$, since $p\nmid d$ in $A_{\inf}$ (this is the form proved in
\cref{p7:gf:F2-props}(a); it also follows from $p\nmid d$ in $\mathfrak S$, because $\mathfrak S/p=\mathbb F_{p^{f_c}}[[z]]\to\cO_{\C_p}^\flat$, $z\mapsto\pi^\flat$, is injective, the image of a
non-zero series having valuation $k_0v^\flat(\pi^\flat)$ for its lowest exponent $k_0$), $p\nmid\det N$ in $A_{\inf}$, and $\cO_{\C_p}^\flat$ is a domain. Fix $M\ge0$. By Step~2, \cref{p7:gf:F2key:approx} applies to each $\alpha_i$; let $n_0(i)$ be its $n_0$ for $y=\alpha_i$ and $M$, and take $m=\max(M,n_0(1),\dots,n_0(r))$.
There is $s\in\mathfrak S^r$ with $\kappa_M(\alpha_i)=\kappa_m(\bar s_i)$ for all $i$; put $n=m-M$. By \cref{p7:gf:F2key:theta}(c), $\kappa_m(\bar s_i)=\kappa_m(\alpha_i^{p^n})$. For each $k$ let
$r_k=(QC_ns)_{i_k}\in A_{\inf}$. As $\kappa_m$ is a ring homomorphism and reduction commutes with matrix products,
\begin{align*}
\theta_m(r_k)\bmod p=\kappa_m(\bar r_k)&=\sum_l\kappa_m\bigl((\bar Q\bar C_n)_{i_kl}\bigr)\kappa_m(\bar s_l)\\
&=\sum_l\kappa_m\bigl((\bar Q\bar C_n)_{i_kl}\bigr)\kappa_m(\alpha_l^{p^n})=\kappa_m\bigl((\bar Q\bar C_n\alpha^{p^n})_{i_k}\bigr)=0
\end{align*}
by Step~3. So $\theta_m(r_k)\in p\cO_{\C_p}$. By \cref{p7:gf:F2key:sep} with $\sigma=C_ns\in\mathfrak S^r$, $(NC_ns)_k=\varrho_{j_k}(r_k)$, and by
\cref{p7:gf:F2key:theta}(f) $\theta_m((NC_ns)_k)\in p\cO_{\C_p}$. Thus the ring homomorphism $\psi\colon\mathfrak S\to\cO_{\C_p}/p$, $\psi(q)=\kappa_m(\bar q)=\theta_m(q)\bmod p$,
kills every entry of $(NC_n)s$, while $\psi(s_\nu)=\kappa_M(\alpha_\nu)=1$. Over the commutative ring $\cO_{\C_p}/p$ the matrix $\psi(NC_n)$ kills the vector $\psi(s)$, so
$\det\psi(NC_n)\cdot\psi(s)=\operatorname{adj}(\psi(NC_n))\,\psi(NC_n)\,\psi(s)=0$, and the entry $\nu$ gives
$0=\psi(\det N\det C_n)=\kappa_m\bigl(\overline{\det N}\prod_{i<n}\bar d^{\,p^i}\bigr)$. Since $1\le p^n$ and $\sum_{i<n}p^i=(p^n-1)/(p-1)\le p^n$, the element
$\overline{\det N}\prod_{i<n}\bar d^{\,p^i}$ divides $\Delta^{p^n}=\overline{\det N}^{\,p^n}\bar d^{\,p^n}$ in $\cO_{\C_p}^\flat$; as $\kappa_m$ is multiplicative, $\kappa_m(\Delta^{p^n})=0$, and
$\kappa_M(\Delta)=\kappa_{M+n}(\Delta^{p^n})=0$ (\cref{p7:gf:F2key:theta}(c)).

As $M$ was arbitrary, $\Delta=0$ by \cref{p7:gf:F2key:theta}(d), a contradiction. Hence $p\nmid\det Q$.
\end{proof}
\emph{Remarks.} The hypothesis $\det Q\ne0$ of \cref{p7:gf:F2-key} is not used, and of $v$ only that it is a unit. \emph{Inherited:} the base items (B1),
(B9), (B10), (B11); \cite[Prop.~2.4, p.~537; \S2.3, p.~536]{Fontaine1982}; property (a) after the
definition of Kummer charts and the definition itself ($\theta(W)\subset K'\subset\overline{\Q}_p$, $\pi^\flat$); $\varphi(\mathfrak S)\subseteq\mathfrak S$ from the proof of
\cref{p7:gf:frame-inputs}; the commutation of $\varphi$ with $G_{\Q_p}$ (notation of \cref{p7:gf:frame}); \cref{p7:gf:kill-retraction} and the coordinates $\varrho_j$ with (Co1); \cref{p7:gf:amax}(a); Ax's theorem
\cite[Theorem, p.~417]{Ax1970} and \cite[Ch.~II, Thm.~(4.8), p.~131; Thm.~(6.6), p.~147; Ch.~IV, Thm.~(1.2), p.~263]{Neukirch1999}. Nothing else.
 
\begin{proof}[Proof of \cref{p7:gf:F12}\textup{(F2)}, given \cref{p7:gf:F2-key}]
Let $Q,Z$ be as in \cref{p7:gf:F2-span}; $Z\in M_r(S_B)$, $UZ=E^HQ$, $\det Q\ne0$ (\cref{p7:gf:F2-dvd}), and $\varphi(Q)=vQ\Phi$ with $\Phi\in M_r(\mathfrak S)$
(\cref{p7:gf:F2-props}(a)). By \cref{p7:gf:F2-props} the hypotheses of \cref{p7:gf:F2-key} hold, so $p\nmid\det Q$.
\emph{Span step: if $X\in M_r(A_{\inf})$, $Y_1\in M_r(B^+)$ and $UY_1=E^HX$, then $X=QL$ with $L\in M_r(A_{\inf})$.} Apply \cref{p7:gf:F2-dvd} to the columns of $X$
(with the columns of $Y_1$), $\delta=\det Q$ and the rows $l$ of $\operatorname{adj}(Q)$, for which $lQ=\det Q\cdot e_i$: $\det Q$ divides every entry of
$\operatorname{adj}(Q)X$, say $\operatorname{adj}(Q)X=\det Q\cdot L$. Then $\det Q\cdot X=Q\operatorname{adj}(Q)X=\det Q\cdot QL$, and $X=QL$.
\emph{$QQ'=\tau^H$.} By (P1), $UU'=E^H\tau^H\cdot1$; the span step gives $\tau^H\cdot1=QQ'$ with $Q'\in M_r(A_{\inf})$.
\emph{$U=QY$ with $Y\in M_r(B^+)$.} By \cref{p7:gf:F2-aux}(d) (second statement, $H'=H$), applied to the entries of $U$ with a common exponent, $p^DU=\tilde A+p^D\mu^HW_1$
with $\tilde A\in M_r(A_{\inf})$, $W_1\in M_r(A_{\max})$ (raise the exponents $D$ of the entries to their maximum, multiplying $\tilde A$-entries by powers of $p$). As
$\mu^H=u^H(E\tau)^H=u^HUU'$, $\tilde A=U\cdot p^D(1-u^HU'W_1)$, so $U\bigl(E^Hp^D(1-u^HU'W_1)\bigr)=E^H\tilde A$ and $\tilde A=Q\gamma$
with $\gamma\in M_r(A_{\inf})$. Using $\tau^H=QQ'$: $p^DU=Q\gamma+p^Du^H\,E^H\tau^HW_1=Q\bigl(\gamma+p^Du^HE^HQ'W_1\bigr)$, so $U=QY$ with
$Y=p^{-D}\gamma+u^HE^HQ'W_1\in M_r(B^+)$.
\emph{$YZ=E^H$.} $QYZ=UZ=E^HQ$, so $Q(YZ-E^H\cdot1)=0$, and $YZ=E^H\cdot1$ as $\det Q\ne0$ in the domain $B^+$.
\emph{Galois.} For $g$ fixing $W$ and $\theta(z)$, \cref{p7:gf:F2-props}(b) gives $Ug(Z)=E^H\rho'_gg(Q)$, so by the span step $\rho'_gg(Q)=QG_g$ with $G_g\in M_r(A_{\inf})$.
Then $Ug(Z)=E^HQG_g=UZG_g$, and $g(Z)=ZG_g$ ($U$ injective).
This gives $Q,Q',Z,Y,\Phi$ with $QQ'=\tau^{2h}$, $UZ=E^{2h}Q$, $YZ=E^{2h}$, $\varphi(Q)=u^hQ\Phi$ and $g(Z)=ZG_g$, which is (F2). With (F1), $U=(E\tau)^hP$, so
$(E\tau)^hPZ=E^{2h}Q$ in $M_r(B_{\max})$, which is (F) of \cref{p7:gf:frame-inputs}.
Inherited: everything (F1) inherits (in particular (C3) through (P2)); the base items (B1), (B3), (B5), (B9) ((B3), (B9) cited but not
opened); \cref{p7:gf:kill-retraction} (Steps 1--3), \cref{p7:gf:kill-chart}(a); and \cref{p7:gf:F2-key}, with what its proof inherits (Ax's theorem and the base items named there).
\end{proof}
 
\emph{Status of the inputs.} (C1), (C2), (R) are proved in \cref{p7:gf:ext}, \cref{p7:gf:C2} and after \cref{p7:gf:C2}; (C3), (C4) above. Input (F) is proved above in the two steps of \cref{p7:gf:F12}: (F1) and (F2) modulo the cited base items and (C3), (F2) also using Ax's theorem
\cite[Theorem, p.~417]{Ax1970} in its key point \cref{p7:gf:F2-key}. The base items (B1)--(B6), (B8), (B9) are proved or cited from opened sources ((B6) in \cref{p7:gf:bmax}, (B8), (B9) after their statement in the proof of \cref{lem:p7l-killers}); (B7) is proved from the $p$-adic completeness of $W(\C_p^\flat)$ and $W(\C_p^\flat)/p=\C_p^\flat$, i.e.\ from the base item (B11) in the proof of \cref{prop:p7l-walk}.
Input (F) is the existence of a Breuil--Kisin lattice in the present normalisation; Kisin's construction and the $A_{\inf}$-comparisons of
Bhatt--Morrow--Scholze and Liu are the natural sources to reduce it, but the matching of normalisations ($\Gamma'$-action, the exponents $2h$, the
entries of $Z$ in $S_B$) is not in any opened source; the proof above follows the route of the formal proof instead.
Chart facts used by \cref{prop:p7l-walk} beyond (K1)--(K7): (C2) at every level $a$ and the $\mathrm{Fil}^1$ statement are \cref{p7:gf:C2}; (Z1) for
every $g\in G_{\Q_p}$ fixing $W$ and $\theta(z)$ is \cref{p7:gf:Zfacts}(a); the description of the points of $M(T)$ by their orders at $\varphi^a(E)$
is the statement (Std) of \cref{p7:gf:walk:inputs}, proved after it.

\subsubsection*{Forms and coordinates}
\begin{lemma}[\GeometryTag{HOD}]\label{p7:gf:forms}
\textup{(a)} $\tau$ is a unit of $W(\C_p^\flat)$ and of $B^+_{\rm dR}$. For a form $\lambda$ and $x$ with $\tau^Nx=\sum_ja_j\otimes e_j$, $a_j\in
A_{\inf}$, one has $\lambda(x)=\tau^{-N}\sum_ja_j\lambda(1\otimes e_j)$; so on $A_{\inf}[1/\tau]\otimes T$ a form is determined by $\ell(\lambda)$.
\textup{(b)} Every $\Z_p$-linear map $T\to B_{\rm dR}$ is $t\mapsto\lambda(1\otimes t)$ for some $A_{\inf}$-linear $\lambda\colon
W(\C_p^\flat)\otimes T\to B_{\rm dR}$.
\textup{(c)} Let $m\ge0$ and $\lambda$ be $A_{\inf}$-linear. Then $\lambda$ is a form if and only if every entry of $\kappa_m(\lambda):=\ell(\lambda)\,\varphi^m(P)$
\textup{(}product in $B_{\rm dR}$\textup{)} is fixed by $\Gamma'$. If $\lambda$ is a form, the entries of $\kappa_m(\lambda)$ lie in $K'\subset
B^+_{\rm dR}\cap\mathcal K_0$; if moreover $\lambda$ is crystalline, the entries of $\kappa_0(\lambda)$ are images of elements of $S_B$.
\end{lemma}
\begin{proof}
(a) $p\nmid\tau$ since $\tau\equiv[\varepsilon^{1/p}]-1\not\equiv0$ modulo $p$, so (B7) applies; $\theta(\tau)=\zeta_p-1\ne0$, so (B2) applies. The
formula is $A_{\inf}$-linearity. (b) Let $F\subset B_{\rm dR}$ be the fraction field of $A_{\inf}$ (B2). As $A_{\inf}\subset W(\C_p^\flat)$ are
domains, $F\otimes_{A_{\inf}}W(\C_p^\flat)$ is the localisation of $W(\C_p^\flat)$ at the non-zero elements of $A_{\inf}$, a non-zero $F$-vector
space in which $1\ne0$. Choose an $F$-linear $\psi_0$ on it with $\psi_0(1)=1$ and put $\psi(w)=\psi_0(1\otimes w)\in F\subset B_{\rm dR}$; it is
$A_{\inf}$-linear with $\psi(1)=1$. Given $f\colon T\to B_{\rm dR}$, set $\lambda(\sum_jw_j\otimes e_j)=\sum_j\psi(w_j)f(e_j)$.
(c) For $\gamma\in\Gamma'$, $\lambda(1\otimes\gamma e_j)=\sum_iR(\gamma)_{ij}\lambda(1\otimes e_i)$, so (since both sides are $\Z_p$-linear in $t$)
$\lambda$ is a form if and only if $\ell(\lambda)R(\gamma)=\gamma(\ell(\lambda))$ for all $\gamma$. Apply $\varphi^m$ to $R(\gamma)\gamma(P)=P$ (B6): as
$R(\gamma)$ has entries in $\Z_p$ and $\gamma$ commutes with $\varphi$, $R(\gamma)\gamma(\varphi^mP)=\varphi^mP$, and $\varphi^mP$ is invertible. Hence
$\gamma(\kappa_m(\lambda))=\gamma(\ell)\gamma(\varphi^mP)=\gamma(\ell)R(\gamma)^{-1}\varphi^mP$, which equals $\kappa_m(\lambda)=\ell\,\varphi^mP$ if and
only if $\gamma(\ell)R(\gamma)^{-1}=\ell$. For a form the entries are therefore in $B_{\rm dR}^{\Gamma'}=K'$ (B4), and $K'\subset\mathcal K_0$ by
definition of $\mathcal K_0$. If $\lambda$ is crystalline, $\ell(\lambda)$ and $P$ have entries in $B_{\max}$, so the entries of $\kappa_0(\lambda)$ are
elements of $B_{\max}$ fixed by $\Gamma'$, images of elements of $S_B$ by (C3).
\end{proof}

From now on fix $P,u,Q,Q',Z,Y,\Phi$ as in \textup{(F)} ($u$ exists: $E$ and $\xi$ both generate $\ker\theta$, by the chart and (B1), so
$E=\xi u^{-1}$ with $u$ a unit, and $E\tau u=\xi\tau=\mu$). Define $n_1,\dots,n_r\in W(\C_p^\flat)\otimes T$ by
\[
\tau^hn_i=\sum_jQ_{ji}\,(1\otimes e_j)\qquad(\text{possible by \cref{p7:gf:forms}(a)}),
\]
and for $a=(a_i)\in A_{\inf}^r$ and $m\ge0$ put $n_m(a)=\sum_ia_i\varphi^m(n_i)$. The module $W(\C_p^\flat)\otimes T\cong W(\C_p^\flat)^r$ has no
$A_{\inf}$-torsion, as $W(\C_p^\flat)$ is a domain containing $A_{\inf}$.

\begin{lemma}[\GeometryTag{HOD}\enspace Values on the frame]\label{p7:gf:values}
For every $A_{\inf}$-linear $\lambda$, $m\ge0$ and $a\in A_{\inf}^r$:\quad $\varphi^m(E)^h\,\lambda(n_m(a))=\kappa_m(\lambda)\cdot\varphi^m(Z)\,a$.
\end{lemma}
\begin{proof}
$\varphi^m$ fixes the $1\otimes e_j$, so $\varphi^m(\tau)^h\varphi^m(n_i)=\sum_j\varphi^m(Q_{ji})(1\otimes e_j)$ and, by linearity,
$\varphi^m(\tau)^h\lambda(n_m(a))=\ell(\lambda)\,\varphi^m(Q)\,a$. Apply $\varphi^m$ to $(E\tau)^hPZ=E^{2h}Q$ in $M_r(B_{\max})$ and map to
$B_{\rm dR}$ (B5): $\varphi^m(E\tau)^h\varphi^m(P)\varphi^m(Z)=\varphi^m(E)^{2h}\varphi^m(Q)$. Hence
\[
\varphi^m(E)^{2h}\varphi^m(\tau)^h\lambda(n_m(a))=\ell(\lambda)\varphi^m(E)^{2h}\varphi^m(Q)a=\varphi^m(E\tau)^h\,\kappa_m(\lambda)\varphi^m(Z)a .
\]
Now $\varphi^m(E\tau)=\varphi^m(\mu u^{-1})$ is non-zero in the field $B_{\rm dR}$ ($\mu\ne0$, $A_{\inf}\subset B_{\rm dR}$), and dividing by
$\varphi^m(E\tau)^h$ gives the claim.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Detection by crystalline forms]\label{p7:gf:detect}
Let $W$ be a $B^+$-submodule of $B_{\rm dR}$, $m\ge0$ and $a\in A_{\inf}^r$. If $\lambda(n_m(a))\in W$ for every crystalline form $\lambda$, then
$\varphi^m(E)^{2h}a_i\in W$ for every $i$.
\end{lemma}
\begin{proof}
For $\nu=1,\dots,r$ let $\sigma_\nu$ be an $A_{\inf}$-linear map with $\sigma_\nu(1\otimes e_j)=\varphi^m(P^{-1})_{\nu j}$
(\cref{p7:gf:forms}(b)). Then $\kappa_m(\sigma_\nu)$ is the $\nu$-th unit row vector, fixed by $\Gamma'$, so $\sigma_\nu$ is a form
(\cref{p7:gf:forms}(c)), and it is crystalline since $\varphi^m(P^{-1})$ has entries in $B_{\max}$. By \cref{p7:gf:values},
$\varphi^m(E)^h\sigma_\nu(n_m(a))=(\varphi^m(Z)a)_\nu$. Since $W$ is a $B^+$-module and $\varphi^m(Y)$, $\varphi^m(E)$ have entries in $B^+$ (B5),
\[
W\ni\sum_\nu\varphi^m(Y)_{i\nu}\,\varphi^m(E)^h\sigma_\nu(n_m(a))=(\varphi^m(YZ)a)_i=\varphi^m(E)^{2h}a_i.\qedhere
\]
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace The frame spans]\label{p7:gf:span}
\textup{(a)} $n_i\in M(T)$, and $\lambda(\varphi^l(n_i))\in\mathcal K_0$ for every form $\lambda$ and $l\ge0$.
\textup{(b)} The $n_i$ are linearly independent over $A_{\inf}$, and $M(T)=\sum_iA_{\inf}n_i$.
\end{lemma}
\begin{proof}
(a) $\tau^hn_i\in A_{\inf}\otimes T$. For $k\ge1$ and a form $\lambda$, \cref{p7:gf:values} with $a$ the $i$-th unit vector gives
$\lambda(\varphi^kn_i)=\varphi^k(E)^{-h}(\kappa_k(\lambda)\varphi^k(Z))_i$; here $\kappa_k(\lambda)$ has entries in $B^+_{\rm dR}$
(\cref{p7:gf:forms}(c)), $\varphi^k(Z)$ entries in $B^+\subset B^+_{\rm dR}$, and $\varphi^k(E)$ is a unit of $B^+_{\rm dR}$ by (B2) since
$\theta(\varphi^k(E))\ne0$ (\cref{p7:gf:frame-inputs}). So $\lambda(\varphi^kn_i)\in B^+_{\rm dR}$ and $n_i\in M(T)$. For $l\ge0$ the same formula
holds with $k=l$; the entries of $\kappa_l(\lambda)$ lie in $K'\subset\mathcal K_0$, those of $\varphi^l(Z)$ in $S_B$ ($\varphi(S_B)\subseteq S_B$), and
$\varphi^l(E)\in\mathfrak S\subset S_B$ is non-zero in $B_{\rm dR}$, hence invertible in the field $\mathcal K_0$.
(b) If $n_0(a)=0$, \cref{p7:gf:detect} with $W=0$, $m=0$ gives $E^{2h}a_i=0$, so $a=0$. Let $x\in M(T)$ and $N$ with $\tau^Nx\in A_{\inf}\otimes T$,
say $\tau^Nx=\sum_j b_j\otimes e_j$. With $a=Q'b$ we get $n_0(a)=\tau^{-h}\sum_j(QQ'b)_j\otimes e_j=\tau^{h+N}x$. We show by descending
induction on $k$ that if $\tau^kx=n_0(a)$ for some $a$, then $\tau^{k-1}x=n_0(a')$ for some $a'$ ($k\ge1$). For $j\ge0$ and a crystalline form
$\lambda$, $\lambda(\varphi^{j+1}(n_0(a)))=\varphi^{j+1}(\tau)\,\lambda(\varphi^{j+1}(\tau^{k-1}x))$; the second factor is in $B^+_{\rm dR}$ since
$\tau^{k-1}x\in M(T)$, and $\varphi^{j+1}(\tau)=\varphi^j(\mu)=[\varepsilon^{p^j}]-1\in\ker\theta$, so the product is in $\mathrm{Fil}^1$. Since
$\varphi^{j+1}(n_0(a))=n_{j+1}(\varphi^{j+1}(a))$, \cref{p7:gf:detect} with $W=\mathrm{Fil}^1$ (a $B^+$-module by (B5)) gives
$\varphi^{j+1}(E)^{2h}\varphi^{j+1}(a_i)\in\mathrm{Fil}^1\cap A_{\inf}=\ker\theta$ (B2). As $\cO_{\C_p}$ is a domain and $\theta(\varphi^{j+1}(E))\ne0$,
$\theta(\varphi^{j+1}(a_i))=0$ for all $j\ge0$, so $a_i=\tau a'_i$ by (B3). Then $\tau(\tau^{k-1}x-n_0(a'))=0$, and torsion-freeness gives
$\tau^{k-1}x=n_0(a')$. At $k=0$ we obtain $x\in\sum A_{\inf}n_i$; conversely $\sum A_{\inf}n_i\subseteq M(T)$ by (a), since $M(T)$ is an
$A_{\inf}$-module.
\end{proof}

\subsubsection*{Proof of \cref{p7:gf:frame}}
\emph{(K2).} By \cref{p7:gf:span}(b), $\tau^hM(T)=\sum_iA_{\inf}\tau^hn_i$, and $\tau^hn_i=\sum_jQ_{ji}\otimes e_j\in A_{\inf}\otimes T$. Conversely,
for $b\in A_{\inf}^r$, $\tau^h\sum_jb_j\otimes e_j=\tau^{-h}\sum_j(QQ'b)_j\otimes e_j=n_0(Q'b)\in M(T)$. Inverting $\tau$ gives the last assertion.

\emph{(K7)(i).} Let $s_i$ be non-zero-divisors with $s_iv_i\in A_{\inf}\otimes T$ and $s=\prod_is_i\ne0$. Then $s\sum_if(c_i)v_i\in A_{\inf}\otimes T$,
so by (K2) and \cref{p7:gf:span}(b), $\tau^hs\sum_if(c_i)v_i=n_0(a)$ for some $a\in A_{\inf}^r$. For a crystalline form $\lambda$, $0=\lambda(\sum
c_iv_i)=\sum c_i\lambda(v_i)$ with $\lambda(v_i)\in\mathcal K_0$, so (C2) with $\mathcal W=0$ gives $\sum_if(c_i)\lambda(v_i)=0$, i.e.\ $\lambda(n_0(a))=0$.
By \cref{p7:gf:detect} ($W=0$), $E^{2h}a=0$, so $a=0$; as $\tau^hs\ne0$ and there is no torsion, $\sum f(c_i)v_i=0$.

\emph{(K1).} Put $v_i=n_i$. They lie in $M(T)$, are independent and span $M(T)$ over $A_{\inf}$ (\cref{p7:gf:span}). Let $l\ge0$. Since $\varphi$
is bijective on $A_{\inf}$ (B1), $\varphi^l(M(T))=\sum_iA_{\inf}\varphi^l(n_i)$. Each $\varphi^l(n_i)$ has values in $\mathcal K_0$
(\cref{p7:gf:span}(a)). Let $x\in\varphi^l(M(T))$ have all values in $\mathcal K_0$ and write $x=\sum_ia_i\varphi^l(n_i)$. The vectors
$x,\varphi^l(n_1),\dots,\varphi^l(n_r)$ have values in $\mathcal K_0$ and are multiplied into $A_{\inf}\otimes T$ by $\varphi^l(\tau)^{N}$ for suitable
$N$ (as $\tau^N\varphi^{-l}(x)$ and $\tau^hn_i$ lie in $A_{\inf}\otimes T$, and $\varphi$ preserves $A_{\inf}\otimes T$). Apply (K7)(i) with
$f=c_0$ (defined after \cref{p7:gf:frame-inputs}) to the relation $(-1)x+\sum_ia_i\varphi^l(n_i)=0$: since $c_0(-1)=-1$, $x=\sum_ic_0(a_i)\varphi^l(n_i)$. Hence the set in question is
$\sum_i\mathfrak S\varphi^l(n_i)$, which is also the $\mathfrak S$-span of $\varphi^l(N)$ for $N:=\sum_i\mathfrak S n_i$, because
$\varphi^l(\sum s_in_i)=\sum\varphi^l(s_i)\varphi^l(n_i)$ with $\varphi^l(\mathfrak S)\subseteq\mathfrak S$. For $l=0$ the set is $N(T)$ by definition,
so $N(T)=\sum_i\mathfrak Sn_i$, which is the first sentence of (K1) and identifies $N$ with $N(T)$ in the second.

\emph{(K3).} Apply $\varphi$ to $\tau^hn_i=\sum_jQ_{ji}(1\otimes e_j)$ and use $\varphi(Q)=u^hQ\Phi$:
$\varphi(\tau)^h\varphi(n_i)=u^h\sum_k\Phi_{ki}\tau^hn_k$. As $\varphi(\tau)=\mu=E\tau u$ and $\tau,u$ are units of $W(\C_p^\flat)$,
$E^h\varphi(n_i)=\sum_k\Phi_{ki}n_k\in N(T)$. For $y=\sum s_in_i\in N(T)$, $E^h\varphi(y)=\sum_i\varphi(s_i)E^h\varphi(n_i)\in N(T)$.

\emph{(K6).} Let $y=\sum_is_in_i$, $s\in\mathfrak S^r$, and $\lambda$ crystalline. By \cref{p7:gf:values} with $m=0$,
$E^h\lambda(y)=\kappa_0(\lambda)Zs$; the entries of $\kappa_0(\lambda)$ are images of elements of $S_B$ (\cref{p7:gf:forms}(c)), those of $Z$ and
$s$ lie in $S_B$, and $S_B$ is a ring.

\emph{(K5), first sentence.} Write $x=n_0(a)$ (\cref{p7:gf:span}(b)). Then $\lambda(n_0(E^na))=E^n\lambda(x)\in B^+d$ for every crystalline
$\lambda$, so \cref{p7:gf:detect} (with the $B^+$-module $W=B^+d$) gives $E^{2h+n}a_i\in B^+d$, i.e.\ $d\mid E^{2h+n}a_i$ in $B^+$ (B5). By
hypothesis $a_i=d a'_i$ with $a'_i\in A_{\inf}$, and $x=d\,n_0(a')\in dM(T)$.

\emph{(K5), second sentence.} If $x\in N(T)\subseteq M(T)$, some $\tau^nx$ lies in $A_{\inf}\otimes T$ by definition of $M(T)$, and (K6) gives the
second condition with $n'=h$. Conversely let $\tau^Nx\in A_{\inf}\otimes T$ and $E^{n'}\lambda(x)\in S_B$ for all crystalline $\lambda$.
\emph{Step 1: $x\in M(T)$.} By (K2), $x_1:=\tau^{N+h}x\in M(T)$, and $E^{n'}\lambda(x_1)=\tau^{N+h}E^{n'}\lambda(x)\in B^+\tau^{N+h}$. By (C4), $d=\tau^{N+h}$
satisfies the hypothesis of the first sentence, which gives $x_1=\tau^{N+h}x'$ with $x'\in M(T)$; by torsion-freeness $x=x'\in M(T)$.
\emph{Step 2.} Write $x=n_0(a)$ and $c_i=c_0(a_i)\in\mathfrak S$. Fix a crystalline $\lambda$. By (K6),
$q_i:=E^h\lambda(n_i)$ is (the image of) an element of $S_B$; put $w_i=E^{n'}q_i\in S_B$ and $\sigma:=\sum_ia_iw_i=E^{h+n'}\lambda(x)\in S_B$ (by
hypothesis and as $E\in S_B$). With $\tilde c_0$ (from (C1)): $\tilde c_0(\sigma)=\tilde c_0(\sigma\cdot1)=\sigma c_0(1)=\sigma$ and
$\tilde c_0(\sum_iw_ia_i)=\sum_iw_ic_i$. Hence $\sum_ic_iw_i=\sum_ia_iw_i$, i.e.\ $E^{h+n'}\lambda(n_0(a-c))=0$, and $\lambda(n_0(a-c))=0$ since $E\ne0$
in $B_{\rm dR}$. This holds for all crystalline $\lambda$, so \cref{p7:gf:detect} with $W=0$ gives $a=c$, and $x=\sum c_in_i\in N(T)$ by (K1).
(Here we used that $B^+\to B_{\rm dR}$ is injective (B5), so equalities in $B_{\rm dR}$ between images of elements of $B^+$ hold in $B^+$.)

\emph{(K7)(ii).} Let $3e\le p^l$, $eA\le p^l\delta$, and take $C,V$ from (R) (with $A'=A$; in (K7)(ii) the letter $A$ is the integer exponent). By (K1), an $x$ as in (K7)(ii) is $\sum_is_i\varphi^l(n_i)=n_l(s)$ with
$s\in\mathfrak S^r$, and by (R), $p^{4\delta}s=\sum_k\sigma_ky^{(k)}$ with $\sigma_k\in\mathfrak S$ and $y^{(k)}\in\mathfrak S^r$ such that
$Vy^{(k)}=\mathbf r^{(k)}+E^A w^{(k)}$ with $\mathbf r^{(k)}\in\Z_{\ge0}^r$, $w^{(k)}\in(B^+)^r$. Then $p^{4\delta}x=\sum_k\sigma_kn_l(y^{(k)})$, and each
$y:=n_l(y^{(k)})$ is ``of the same kind'' by (K1). For a form $\lambda$, \cref{p7:gf:values} and $\varphi^l(Z)=\varphi^l(E)^hCV$ give, after division by
$\varphi^l(E)^h\ne0$,
\[
\lambda(y)=\kappa_l(\lambda)\,C\,\mathbf r^{(k)}+\kappa_l(\lambda)\,C\,E^Aw^{(k)} .
\]
Let $\gamma\in\Gamma'$. It fixes the entries of $\kappa_l(\lambda)$ (\cref{p7:gf:forms}(c)), of $C$ (it fixes $W$ by (Ch1)) and of $\mathbf r^{(k)}$, so
$\gamma\lambda(y)-\lambda(y)=\gamma(b)-b$ with $b=\kappa_l(\lambda)CE^Aw^{(k)}$. The entries of $\kappa_l(\lambda)$, $C$, $w^{(k)}$ lie in $B^+_{\rm dR}$
and $E^A\in(\ker\theta)^A\subseteq\mathrm{Fil}^A$, so $b\in\mathrm{Fil}^A=t^AB^+_{\rm dR}$, which $\gamma$ preserves.

\emph{(K4).} Let $g\in G_K$ with $g\Gamma'g^{-1}\subseteq\Gamma'$ and $x\in M(T)$. (1) $g$ preserves $A_{\inf}\otimes T$. Write
$g[\varepsilon^{1/p}]=[\varepsilon^{1/p}]^{c}$ with $c=\chi(g)\in\Z_p^\times$; then $g(\tau)=(1+\tau)^c-1=\tau\beta$ with
$\beta=\sum_{k\ge1}\binom ck\tau^{k-1}$, which converges because $\tau$ is topologically nilpotent in $A_{\inf}$ (its reduction modulo $p$ lies in
the maximal ideal of $\cO_{\C_p}^\flat$), and $\beta\equiv c$ modulo $\tau$, so $\beta$ is a unit (the identity $[\varepsilon^{1/p}]^c=(1+\tau)^c$ holds for $c\in\Z_{\ge0}$, and both sides are continuous in $c\in\Z_p$). If $\tau^Nx\in A_{\inf}\otimes T$, then
$g(\tau)^Ngx\in A_{\inf}\otimes T$ and $\tau^Ngx=\beta^{-N}g(\tau)^Ngx\in A_{\inf}\otimes T$. (2) For a form $\lambda$ put
$\lambda^g(y)=g^{-1}\lambda(gy)$. It is $A_{\inf}$-linear ($\lambda^g(ay)=g^{-1}(g(a)\lambda(gy))=a\lambda^g(y)$), and for $\gamma\in\Gamma'$, with
$\gamma'=g\gamma g^{-1}\in\Gamma'$: $\lambda^g(1\otimes\gamma t)=g^{-1}\lambda(1\otimes\gamma'gt)=g^{-1}\gamma'\lambda(1\otimes gt)=\gamma\lambda^g(1\otimes t)$; so
$\lambda^g$ is a form. Since $g$ commutes with $\varphi$, $\lambda(\varphi^ngx)=g\bigl(\lambda^g(\varphi^nx)\bigr)\in g(B^+_{\rm dR})=B^+_{\rm dR}$ for $n\ge1$.
Hence $gx\in M(T)$. For $g\in\Gamma'$ the hypothesis holds; if $\Gamma'$ is normal it holds for all $g\in G_K$.
\qed
  Everything is split by letters with the idempotents of $W\otimes_{\Z_p}\cO$.

A \emph{side} is a triple $S=(Y,C,\alpha)$: a lattice $Y$ with jump sets $U^S_i\ni0$ at each letter $i$, a lattice $C$ with trivial action and
an $\cO$-linear $\alpha\colon C\to\lZf(Y)$; it defines the crystalline extension $0\to Y\to\mathcal E_S\to C\to0$. The \emph{universal side}
of $L$ is $(L,\lZf(L),\mathrm{id})$. A crystalline pairing $\psi$ modulo $p^m$ of $Y$ and $Y'$ (\cref{def:p7l-defect}) defines the
\emph{Tate dual side} $((Y\otimes Y')^\vee(1),\cO,1\mapsto c_\psi)$, whose jumps at $i$ are $0$ and the $-(v+v')-1$, $v\in U^S_i$,
$v'\in U^{S'}_i$. For $s\in A_{\inf}$, \emph{$s$ kills the cokernel of $S$ at $i$} if $s$ times the letter-$i$ part of $A_{\inf}\otimes C$
lies in the image of the letter-$i$ part of the Breuil--Kisin lattice $M(\mathcal E_S)$ (defined above; this uses the definition only, no
clause of the frame theorem \cref{p7:gf:frame}). Finally $P$ has \emph{scaled cup coboundaries with exponent $H$} if for all $c\in C$, $c'\in C'$ the cup product of
$\alpha(c)$ and $p^H\alpha'(c')$ under $\psi$ vanishes in $H^2(K,\Z/p^m(1))$.

\begin{lemma}[\GeometryTag{HOD}\enspace Cokernel killers]\label{lem:p7l-killers}
\textup{(i)} If $K$ is unramified, $p\ge5$, and all jumps of $S$ are $\le(p-3)(s+t)$, then $p^sE^t$ kills the cokernel of $S$ at every letter.
\textup{(ii)} On a tame chart of ramification $e\le p^{m_0}$, if all jumps of $S$ are $\le n$, a monic $q\in\Z_p[X]$ kills the tame generator on
the periods of $Y$, $n+\kappa+2<p$ and $m_0(\deg q+1)\le\kappa$, then $p^\kappa$ kills the cokernel at every letter.
\end{lemma}
\begin{proof}
\par\medskip\noindent\textbf{Idea of the proof.}\ 
Let $J_0(i)\subset A_{\inf}$ be the ideal of the elements that kill the cokernel at $i$, and $J_1(i)$ the same ideal with $\varphi(M)$ in
place of $M$. Three operations move monomials $p^cz^aE^b$ between these ideals: Frobenius ($y\in J_0(i)\iff\varphi(y)\in J_1(i^p)$),
multiplication by $E^n$ ($J_0\to J_1$, possible because the forms have poles of order at most $n$ at $E$), and a \emph{derivation step}
$J_1\to J_1$ that replaces $z^{m+1}$ by $p^{v_p(m+1)}z^m$; the last one comes from the action of an element $\gamma_1\in\Gamma'$ with
$\gamma_1(z)=[\varepsilon]z$ and the triviality of this action on the Breuil--Kisin lattice modulo $z\tau E$. Working modulo $p^{\kappa+1}$
(and removing the modulus at the end by Nakayama's lemma), a minimality argument produces $z^a$ with $(p-1)a\le e(n+\kappa)$; in case
(i) the binomial expansion of $E^t=(z+p)^t$ and Legendre's formula for $v_p(b!)$ finish; in case (ii) the tame generator removes the
remaining power of $z$ step by step, at a cost $p^{m_0}$ only at the roots of $q(X)(X-1)$ modulo $p$.

\par\medskip\noindent\textbf{Conventions.}\ 
Throughout, $S=(Y,C,\alpha)$ is a side over a Kummer chart $(W,\pi,\pi^\flat,\mathfrak S,z,E=z^eA+p,\Gamma')$, $\mathcal E=\mathcal E_S$, and
$\pr\colon\mathcal E\to C$ is the projection; it is $\cO$-linear and $G_K$-equivariant, and we use the same letter for its
$W(\C_p^\flat)$-linear extension $W(\C_p^\flat)\otimes\mathcal E\to W(\C_p^\flat)\otimes C$, which commutes with $\varphi$ and with $G_K$. Put
$h=h(\mathcal E)$. We use the chart in the form (Ch1)--(Ch3) recorded before \cref{p7:gf:bk-base}: every element of $\Gamma'$ fixes $W$ and
$\theta(z)$, and for every $l\ge0$ some element of $\Gamma'$ maps $z$ to $[\varepsilon]^lz$. \emph{We fix $\gamma_1\in\Gamma'$ with
$\gamma_1(z)=[\varepsilon]z$.} Besides the base items (B1), (B2), (B4), (B5), (B7) of \cref{p7:gf:bk-base} we use:
\textup{(B8)} $G_K$ acts continuously on $B^+_{\rm dR}$ by ring automorphisms compatible with $A_{\inf}\to B^+_{\rm dR}$ and with the
residue map $\theta\colon B^+_{\rm dR}\to\C_p$, and $\gamma(t)=\chi(\gamma)t$ ($\chi$ the cyclotomic character); $B_{\rm dR}=\bigcup_jt^{-j}B^+_{\rm dR}$
and $\bigcap_jt^jB^+_{\rm dR}=0$.
\textup{(B9)} $A_{\inf}$ is a local ring, complete and separated for the $(p,z)$-adic topology; $A_{\inf}/p=\cO_{\C_p^\flat}$ is a valuation ring
with real valuation, in which the images $\pi^\flat$ of $z$ and $\varepsilon^{1/p}-1$ of $\tau$ are non-zero non-units; an element of
$A_{\inf}$ whose image in $\cO_{\C_p^\flat}$ is a unit is a unit; $G_K$ and $\varphi$ act on $A_{\inf}$ by continuous ring automorphisms, and
an element of $G_K$ fixing $W$ maps $\sum_kw_kz^k$ ($w_k\in W$) to $\sum_kw_k\gamma(z)^k$.
\emph{Sources of \textup{(B8)} and \textup{(B9)}.} (B8): Colmez recalls \cite[\S III.1, p.~512]{Colmez1998} that $\theta$ extends to $B^+_{\rm dR}$,
``Ceci fait de $\mathbf B^+_{\rm dR}$ un anneau de valuation discr\`ete d'id\'eal maximal $\ker\theta$ et de corps r\'esiduel $\mathbf C_p$'', that ``l'action de
$\mathcal G_K$ sur $\mathbf B^+_{\inf}$ s'\'etend par continuit\'e en une action continue de $\mathcal G_K$ sur $\mathbf B^+_{\rm dR}$'' (here
$\mathbf B^+_{\inf}=A_{\inf}[1/p]$), that $\log[\varepsilon]$ is a generator of $\ker\theta$ ``sur lequel $\sigma\in\mathcal G_K$ agit via la formule
$\sigma(t)=\chi(\sigma)t$, o\`u $\chi$ est le caract\`ere cyclotomique'', and that $B_{\rm dR}=B^+_{\rm dR}[t^{-1}]$; see also \cite[Exp.~II, 1.5.7,
p.~74]{FontaineExpII1994} for the continuity of the Galois action. Our $t=\log[\varepsilon^{1/p}]$ is $p^{-1}\log[\varepsilon]$ (\cite[\S4.9, proof of the Proposition, p.~553]{Fontaine1982}: $\log\beta=p^{-s}\log\beta^{p^s}$),
so it satisfies the same formula and generates the same ideal. Each $\gamma$ acts by a ring automorphism (its inverse is the action of $\gamma^{-1}$), which
preserves the maximal ideal $\ker\theta$ of the local ring $B^+_{\rm dR}$; if $x\in B^+_{\rm dR}$, write $x=a+m$ with $a\in A_{\inf}[1/p]$, $m\in\ker\theta$
($\theta$ is onto $\C_p$ already on $A_{\inf}[1/p]$, (B1)); then $\theta(\gamma x)=\theta(\gamma a)=\gamma\theta(a)=\gamma\theta(x)$, since $\theta$ is
Galois-equivariant on $A_{\inf}$ \cite[Prop.~2.4~(i), p.~537]{Fontaine1982}. Finally $B_{\rm dR}=\bigcup_jt^{-j}B^+_{\rm dR}$, and
$\bigcap_jt^jB^+_{\rm dR}=0$ because $t$ generates the maximal ideal of a discrete valuation ring.
(B9): By \cite[\S2.3, p.~536]{Fontaine1982} every $a\in A_{\inf}$ is uniquely $\sum_np^n[x_n]$ ($x_n\in\cO_{\C_p}^\flat$); so $p$ is a non-zero-divisor and
$a\mapsto x_0$ identifies $A_{\inf}/p$ with $\cO_{\C_p}^\flat$, the reduction modulo $p$ of \cite[Exp.~II, 5.1.2, p.~90]{FontaineExpII1994}. The fraction
field of $\cO_{\C_p}^\flat$ is complete for $v^\flat$, algebraically closed, and $\cO_{\C_p}^\flat$ is its valuation ring \cite[Exp.~II, 1.3.1,
pp.~65--66]{FontaineExpII1994}; $v^\flat(\pi^\flat)=v_p(\pi)=1/e_c$ and $v^\flat(\varepsilon^{1/p}-1)=v^\flat(\varepsilon-1)/p=1/(p-1)$ \cite[Exp.~II, 5.1.2,
p.~90]{FontaineExpII1994}, so the images of $z$ and $\tau$ are non-zero non-units. An element of $A_{\inf}$ is a unit if and only if its image in
$\cO_{\C_p}^\flat$ is a unit \cite[Exp.~II, 5.1.5, p.~91]{FontaineExpII1994}; hence the non-units form the ideal inverse image of the maximal ideal of
$\cO_{\C_p}^\flat$, and $A_{\inf}$ is local. The remaining assertions are not stated in these sources and are proved here. \emph{Completeness.} The ideals $I_N=p^NA_{\inf}+z^NA_{\inf}$ define the $(p,z)$-adic topology
($(p,z)^{2N}\subseteq I_N\subseteq(p,z)^N$). $A_{\inf}$ is $p$-adically separated and complete \cite[Exp.~II, 1.2.2, p.~63]{FontaineExpII1994}, and
$A_{\inf}/p=\cO_{\C_p}^\flat$ is $z$-adically separated and complete, the $z$-adic topology being that of $v^\flat$. Since the image of $z$ is a
non-zero-divisor of $A_{\inf}/p$, $z^ky\in pA_{\inf}$ implies $y\in pA_{\inf}$; so in $M=A_{\inf}/p^N$, with $M'=pM$, $z^kM\cap M'=z^kM'$. By
induction on $N$, using $0\to M'\to M\to A_{\inf}/p\to0$ and $M'\cong A_{\inf}/p^{N-1}$, each $A_{\inf}/p^N$ is $z$-adically separated and complete: a
$z$-adic Cauchy sequence $(m_k)$ in $M$ has an image converging to some $\bar m$ in $A_{\inf}/p$; lifting $\bar m$ to $\tilde m$ one gets
$m_k-\tilde m=m'_k+z^{j_k}y_k$ with $m'_k\in M'$, $j_k\to\infty$, and $(m'_k)$ is Cauchy in $M'$ because $M'\cap z^jM=z^jM'$, so it converges in $M'$;
separation follows in the same way from $\bigcap_kz^kM\subseteq M'$ and $M'\cap z^kM=z^kM'$. A $(p,z)$-adic Cauchy sequence in $A_{\inf}$ then
converges $z$-adically in every $A_{\inf}/p^N$, to compatible limits, hence (by $p$-adic completeness) to an element of $A_{\inf}$. If
$a\in\bigcap_NI_N$, its image in each $A_{\inf}/p^{N}$ lies in $\bigcap_kz^k(A_{\inf}/p^N)=0$, so $a\in\bigcap_Np^NA_{\inf}=0$: the topology is separated. \emph{Actions.} $G_K$
acts on $\cO_{\C_p}^\flat$ componentwise, preserving $v^\flat$, and on $A_{\inf}=W(\cO_{\C_p}^\flat)$ by functoriality; $\varphi$ is bijective (B1). As
$g(z)=[g(\pi^\flat)]=z[u]$ with $u=g(\pi^\flat)/\pi^\flat$ a unit, $\varphi(z)=z^p$ and $\varphi^{-1}(z)^p=z$, the maps $g$, $\varphi$ preserve each $I_N$ and
$\varphi^{-1}(I_{pN})\subseteq I_N$; so they are continuous. If $\gamma\in G_K$ fixes $W$, then $\gamma(\sum_{k\le n}w_kz^k)=\sum_{k\le n}w_k\gamma(z)^k$,
and both sides converge as $n\to\infty$ ($z^k\to0$, $\gamma(z)\in zA_{\inf}$); by continuity $\gamma(\sum_kw_kz^k)=\sum_kw_k\gamma(z)^k$.
 Nothing else is used without proof
except the clauses of \cref{p7:gf:frame} and the two facts (Z1), (Z2) stated after \cref{p7:gf:kill-galois} (proved there from \cref{p7:gf:Zfacts}).

\emph{Letters.} Let $q_f=p^f-1$ and let $\zeta\in\cO$, $\zeta^{q_f}=1$, be the element that defines the letters
(\cref{lem:p7l-letters}). For a letter $i\in k^\times$ let $[i]\in W$ be its Teichm\"uller lift and
\[
P_i=q_f^{-1}\sum_{m=0}^{q_f-1}\bigl([i]^{-1}\otimes\zeta\bigr)^m\in W\otimes_{\Z_p}\cO ,
\]
acting on $W(\C_p^\flat)\otimes T$ ($W$ through $W(\C_p^\flat)$, $\cO$ through $T$). As $([i]^{-1}\otimes\zeta)^{q_f}=1$, $([i]^{-1}\otimes\zeta)P_i=P_i$,
so $P_i^2=P_i$ and $P_i$ is the projector onto the letter-$i$ part (where $\zeta$ acts as $[i]$). It commutes with multiplication by
$A_{\inf}$, with $\cO$, with $\pr$, and with every $\gamma\in G_K$ that fixes $W$, in particular with $\Gamma'$ (Ch1); and
$\varphi\circ P_i=P_{i^p}\circ\varphi$ because $\varphi([i])=[i]^p=[i^p]$. For a lattice $T$, $M(T)$ is an $A_{\inf}$-module (for $a\in A_{\inf}$,
$\lambda(\varphi^n(ax))=\varphi^n(a)\lambda(\varphi^nx)$), stable under $\cO$ (for $b\in\cO$, $\lambda\circ(1\otimes b)$ is again a form, since $b$
commutes with $\Gamma'$), hence under $P_i$; likewise $N(T)$, since moreover $W\subset\mathfrak S\subset S_B$ (\cref{p7:gf:frame-inputs}) maps into $\mathcal K_0$.

\emph{The ideals.} For $l\ge0$ put $M_l=\varphi^l(M(\mathcal E))$ and $N_l=\mathfrak S\cdot\varphi^l(N(\mathcal E))$ (the $\mathfrak S$-span). For
$c\in C$ and a letter $i$ put $c^{(i)}=P_i(1\otimes c)\in A_{\inf}\otimes C$, and define
\[
J_l(i)=\{y\in A_{\inf}:\ y\,c^{(i)}\in\pr(P_iM_l)\text{ for all }c\in C\},\qquad J^r_l(i)=J_l(i)+rA_{\inf}\quad(r\in\Z_{\ge0}).
\]
Since $\varphi^l$ is a bijective ring endomorphism of $A_{\inf}$ \textup{(B1)}, $M_l$ is an $A_{\inf}$-module, so $J_l(i)$ and $J^r_l(i)$ are
ideals. The letter-$i$ part $P_i(A_{\inf}\otimes C)$ is the $A_{\inf}$-span of the $c^{(i)}$; hence, by the definition preceding the lemma,
\emph{$y$ kills the cokernel of $S$ at $i$ if and only if $y\in J_0(i)$.} By (K1) of \cref{p7:gf:frame} for $T=\mathcal E$ there are
$v_1,\dots,v_d\in N(\mathcal E)$, linearly independent over $A_{\inf}$, with $A_{\inf}$-span $M(\mathcal E)$ and $\mathfrak S$-span $N(\mathcal E)$.
As $\varphi^l$ is bijective and semilinear, $\varphi^l(v_1),\dots,\varphi^l(v_d)$ is an $A_{\inf}$-basis of $M_l$, and $N_l$ is their
$\mathfrak S$-span; $P_iN_l\subseteq N_l$ and $P_iM_l\subseteq M_l$.

\begin{lemma}[\GeometryTag{HOD}\enspace Chart identities]\label{p7:gf:kill-chart}
\textup{(a)} $\mu=\tau\xi$ and $\xi=uE$ with $u\in A_{\inf}^\times$.
\textup{(b)} For every $s\in\mathfrak S$, $\gamma_1(s)-s\in z\tau E\,A_{\inf}$. In particular $\gamma_1(E)=E(1+z\tau w)$ with $w\in A_{\inf}$, and
$1+z\tau w\in A_{\inf}^\times$.
\textup{(c)} For every integer $n\ge1$ there are $\alpha,\beta\in A_{\inf}$ with $\tau E\bigl(p^{v_p(n)}+\beta z\bigr)=\alpha\bigl([\varepsilon]^n-1\bigr)$.
\textup{(d)} Some power of $z$ lies in $pA_{\inf}+\tau A_{\inf}$.
\end{lemma}
\begin{proof}
(a) $\xi\tau=\mu$ is recorded with the definition of $A_{\max}$. By (B1) $\xi$ generates $\ker\theta$, and so does $E$ (chart); as $A_{\inf}$ is a
domain, $\xi=uE$ with $u$ a unit.
(b) Write $s=\sum_{k\ge0}w_kz^k$, $w_k\in W$. By (Ch1) and (B9), $\gamma_1(s)=\sum_kw_k[\varepsilon]^kz^k$. For $k\ge1$,
$[\varepsilon]^k-1=\mu\,[k]_{[\varepsilon]}$ with $[k]_X=1+X+\dots+X^{k-1}$. The series $\sigma=\sum_{k\ge1}w_k[k]_{[\varepsilon]}z^{k-1}$ converges in
$A_{\inf}$ (its terms lie in $z^{k-1}A_{\inf}$, (B9)), and comparing partial sums gives $\gamma_1(s)-s=\mu z\sigma=z\tau E\,(u\sigma)$ by (a). For
$s=E$: $\gamma_1(E)-E=z\tau E w$, and $1+z\tau w$ is a unit by (B9), the image of $z\tau w$ in $\cO_{\C_p^\flat}$ being a non-unit.
(c) Write $n=p^vm$ with $v=v_p(n)$, $p\nmid m$. In $\Z[X]$, $[n]_X=[m]_{X^{p^v}}\,[p^v]_X$ and $[p^v]_X=\prod_{j=0}^{v-1}[p]_{X^{p^j}}$. Since
$\xi=\sum_{i<p}[\varepsilon^{1/p}]^i$, $\varphi^{j+1}(\xi)=[p]_{[\varepsilon]^{p^j}}$; so $[p^v]_{[\varepsilon]}=\prod_{j=1}^{v}\varphi^j(\xi)
=\prod_{j=1}^v\varphi^j(u)\varphi^j(E)$. As $\varphi(z)=z^p$ and $\varphi(\mathfrak S)\subseteq\mathfrak S$,
$\varphi^j(E)=z^{ep^j}\varphi^j(A)+p\in p+z\mathfrak S$; hence $\prod_{j=1}^v\varphi^j(E)=p^v+zb$ with $b\in A_{\inf}$. Further
$[m]_{[\varepsilon]^{p^v}}\equiv m\pmod{\mu}$ (as $[\varepsilon]\equiv1$), and $m\in\Z_p^\times$, $\mu$ maps to a non-unit of $\cO_{\C_p^\flat}$; so
$U:=[m]_{[\varepsilon]^{p^v}}\prod_{j=1}^v\varphi^j(u)$ is a unit (B9). Therefore $[\varepsilon]^n-1=\mu[n]_{[\varepsilon]}=\tau Eu\,U\,(p^v+zb)$,
and $\alpha=(uU)^{-1}$, $\beta=b$ work. (For $v=0$ the product is empty and $b=0$.)
(d) In the valuation ring $\cO_{\C_p^\flat}=A_{\inf}/p$ with real valuation, $\pi^\flat$ and $\varepsilon^{1/p}-1$ are non-zero non-units (B9); so for
$N$ large the valuation of $(\pi^\flat)^N$ exceeds that of $\varepsilon^{1/p}-1$, which then divides $(\pi^\flat)^N$. Lifting,
$z^N\in\tau A_{\inf}+pA_{\inf}$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace A retraction]\label{p7:gf:kill-retraction}
There is an $\mathfrak S$-linear map $\varrho\colon A_{\inf}\to\mathfrak S$ with $\varrho(1)=1$, hence $\varrho(s)=s$ for $s\in\mathfrak S$.
\end{lemma}
\begin{proof}
Write $A=A_{\inf}$, $\mathfrak m=(p,z)\subset\mathfrak S$, $k=\mathfrak S/\mathfrak m$. \emph{Step 1: if $d\ge0$, $c_{ab}\in A$ and
$\sum_{a+b=d}p^az^bc_{ab}\in\mathfrak m^{d+1}A$, then all $c_{ab}\in\mathfrak mA$.} Induction on $d$; $d=0$ is clear. For $d\ge1$ write
$\sum_{a+b=d}p^az^bc_{ab}=\sum_{a+b=d+1}p^az^bc'_{ab}$. Modulo $p$: $z^dc_{0d}\equiv z^{d+1}c'_{0,d+1}$ in $A/p$, a domain in which $z\ne0$
(B9); so $c_{0d}=zc'_{0,d+1}+pw$ for some $w\in A$, and $c_{0d}\in\mathfrak mA$. Substituting and dividing by $p$ ($A$ is a domain):
$\sum_{a'+b=d-1}p^{a'}z^bc_{a'+1,b}+z^dw=\sum_{a'+b=d}p^{a'}z^bc'_{a'+1,b}\in\mathfrak m^dA$, so $\sum_{a'+b=d-1}p^{a'}z^bc_{a'+1,b}\in\mathfrak m^dA$,
and the induction hypothesis gives $c_{a'+1,b}\in\mathfrak mA$.
\emph{Step 2.} $A/\mathfrak mA=\cO_{\C_p^\flat}/\pi^\flat$ is a non-zero $k$-vector space ($\pi^\flat$ is not a unit); choose a basis $(\bar b_j)_{j\in I}$ with
$\bar b_{j_0}=1$ and lifts $b_j\in A$, $b_{j_0}=1$. For every $n\ge1$ the images of the $b_j$ form a basis of $A/\mathfrak m^nA$ over
$\mathfrak S/\mathfrak m^n$. They generate: $A=\sum_j\mathfrak Sb_j+\mathfrak mA$, and inductively $\mathfrak m^kA\subseteq\sum_j\mathfrak Sb_j+\mathfrak m^{k+1}A$, so
$A=\sum_j\mathfrak Sb_j+\mathfrak m^nA$. They are independent: let $\sum_js_jb_j\in\mathfrak m^nA$ (finitely many $s_j\in\mathfrak S$) with not
all $s_j\in\mathfrak m^n$, and let $d<n$ be maximal with all $s_j\in\mathfrak m^d$. Write $s_j=\sum_{a+b=d}p^az^b\sigma_{j,ab}$; then
$\sum_{a+b=d}p^az^b\bigl(\sum_j\sigma_{j,ab}b_j\bigr)\in\mathfrak m^{d+1}A$, Step 1 gives $\sum_j\sigma_{j,ab}b_j\in\mathfrak mA$, so all $\sigma_{j,ab}\in\mathfrak m$
by independence of the $\bar b_j$, and all $s_j\in\mathfrak m^{d+1}$, contradicting the choice of $d$.
\emph{Step 3.} Let $\varrho_n\colon A/\mathfrak m^nA\to\mathfrak S/\mathfrak m^n$ be the coordinate at $b_{j_0}=1$ in this basis. The $\varrho_n$
are compatible, and $\mathfrak S=W[[z]]$ is $\mathfrak m$-adically complete, so $\varrho(a)=\lim_n\varrho_n(a\bmod\mathfrak m^nA)$ is an
$\mathfrak S$-linear map $A\to\mathfrak S$ with $\varrho(1)=1$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Poles of forms at $E$]\label{p7:gf:kill-values}
\textup{(a)} Let $T$ be a lattice, $i$ a letter and $n\in\Z$ such that every jump of $T$ at every $\gamma\colon\cO\to\C_p$ over $i$ is $\le n$. If
$\lambda$ is a form of $T$ and $x\in P_i\bigl(W(\C_p^\flat)\otimes T\bigr)$ with $\tau^mx\in A_{\inf}\otimes T$ for some $m$, then
$\lambda(x)\in t^{-n}B^+_{\rm dR}$.
\textup{(b)} Every jump of $\mathcal E$ at every $\gamma$ over $i$ lies in $U^S_i$.
\end{lemma}
\begin{proof}
(a) $\tau$ is a unit of $B^+_{\rm dR}$ (B2), since $\theta(\tau)=\zeta_p-1\ne0$; and $\tau^mx=P_i(\tau^mx)$ lies in the $A_{\inf}$-span of the
$P_i(1\otimes y)$, $y\in T$. It therefore suffices to show $\delta(y):=\lambda(P_i(1\otimes y))\in t^{-n}B^+_{\rm dR}$ for $y\in T$. Expanding
$P_i$, $\delta(y)=q_f^{-1}\sum_m[i]^{-m}\lambda(1\otimes\zeta^my)$; since $\Gamma'$ fixes $[i]\in W$ (Ch1) and $\lambda$ is equivariant,
$\delta(\gamma y)=\gamma\delta(y)$ for $\gamma\in\Gamma'$, and $\delta(\zeta y)=[i]\delta(y)$ (shift the summation index; $\zeta^{q_f}=1$). Suppose
$\delta\ne0$. By (B8) and since $T$ is finitely generated, there is a largest $j_0$ with $\delta(T)\subseteq t^{j_0}B^+_{\rm dR}$; suppose
$j_0<-n$ and put $u=-j_0>n$. The map $\bar\delta(y)=\theta(t^{-j_0}\delta(y))$ is $\Z_p$-linear, hence continuous, non-zero, and by (B8)
satisfies $\bar\delta(\gamma y)=\chi(\gamma)^{-u}\gamma\bar\delta(y)$ ($\gamma\in\Gamma'$) and $\bar\delta(\zeta y)=[i]\bar\delta(y)$. Let $F=\cO[1/p]$
and let $\epsilon_\gamma\in F\otimes_{\Q_p}\C_p\cong\prod_{\gamma}\C_p$ be the idempotents, indexed by the $\Q_p$-embeddings $\gamma\colon F\to\C_p$,
so that $(b\otimes1)\epsilon_\gamma=(1\otimes\gamma(b))\epsilon_\gamma$. Let $\Delta\colon T\otimes_{\Z_p}\C_p\to\C_p$ be the $\C_p$-linear extension of
$\bar\delta$ and $\bar\delta_\gamma(y)=\Delta(\epsilon_\gamma(y\otimes1))$. Then $\bar\delta=\sum_\gamma\bar\delta_\gamma$; $\bar\delta_\gamma$ is
$\gamma$-semilinear and continuous; $\bar\delta_\gamma(\zeta y)=[i]\bar\delta_\gamma(y)$ (because $\Delta((\zeta\otimes1)w)=[i]\Delta(w)$); and on the
open subgroup $H\subseteq\Gamma'$ fixing the finitely many fields $\gamma(F)$, which therefore fixes every $\epsilon_\gamma$,
$\bar\delta_\gamma(\gamma'y)=\chi(\gamma')^{-u}\gamma'\bar\delta_\gamma(y)$. Some $\bar\delta_\gamma$ is non-zero; for it $\gamma(\zeta)=[i]$ (compare
the two formulas for $\bar\delta_\gamma(\zeta y)$), i.e.\ $\gamma$ lies over $i$, and by \cref{def:p7l-jumps} $u$ is a jump of $T$ at $\gamma$.
This contradicts $u>n$. Hence $j_0\ge-n$.
(b) Let $\bar\delta_\gamma\colon\mathcal E\to\C_p$ be non-zero, continuous, $\gamma$-semilinear with $\bar\delta_\gamma(gy)=\chi(g)^{-u}g\bar\delta_\gamma(y)$
on an open subgroup. If its restriction to $Y$ is non-zero, $u$ is a jump of $Y$ at $\gamma$, which lies in $U^S_i$ by the definition of a side.
Otherwise it factors through $\pr$ and gives such a map on $C\cong\cO^{\oplus\operatorname{rk}C}$, non-zero on some summand $\cO$; by
\cref{def:p7l-jumps} ($\cO(-e)$ has the single jump $e$; take $e=0$) $u=0\in U^S_i$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Galois action on the Breuil--Kisin lattice]\label{p7:gf:kill-galois}
Assume \textup{(Z1)}, \textup{(Z2)} stated below. \textup{(a)} For $y\in N(\mathcal E)$, $\gamma_1y-y\in z\tau\,M(\mathcal E)$.
\textup{(b)} For $x\in N_1$, $\gamma_1x-x\in z\tau E\,M_1$.
\end{lemma}
\begin{proof}
(a) By (K4) (with $g=\gamma_1\in\Gamma'$), $x:=\gamma_1y-y\in M(\mathcal E)$. Let $\lambda$ be a crystalline form. First, $\lambda(\gamma_1w)=
\gamma_1\lambda(w)$ for $w\in W(\C_p^\flat)\otimes\mathcal E$ with $\tau^mw\in A_{\inf}\otimes\mathcal E$: for $w=1\otimes e'$ this is equivariance, it
extends to $A_{\inf}\otimes\mathcal E$ by $A_{\inf}$-linearity and (B8), and then
$\gamma_1(\tau)^m\lambda(\gamma_1w)=\lambda(\gamma_1(\tau^mw))=\gamma_1(\tau^m\lambda(w))=\gamma_1(\tau)^m\gamma_1\lambda(w)$, where $\gamma_1(\tau)$ is a
unit of $B^+_{\rm dR}$ ($\theta(\gamma_1\tau)=\gamma_1(\zeta_p)-1\ne0$). By (K6), $\sigma:=E^h\lambda(y)$ lies in (the image of) $S_B\subset B^+$.
With $\gamma_1(E)=E(1+z\tau w)$ from \cref{p7:gf:kill-chart}(b),
\[
E^h\lambda(x)=E^h\gamma_1\lambda(y)-\sigma=(1+z\tau w)^{-h}\gamma_1(\sigma)-\sigma=\bigl((1+z\tau w)^{-h}-1\bigr)\gamma_1(\sigma)+(\gamma_1(\sigma)-\sigma).
\]
The first term lies in $z\tau B^+$ (as $(1+z\tau w)^{-1}-1\in z\tau A_{\inf}$ and $\gamma_1(B^+)=B^+$ by (B5)), the second by (Z1). So
$E^h\lambda(x)\in B^+z\tau$ for every crystalline $\lambda$, and (K5), first sentence, with $d=z\tau$ (its hypothesis is (Z2)) gives
$x\in z\tau M(\mathcal E)$.
(b) Write $x=\sum_js_j\varphi(y_j)$ with $s_j\in\mathfrak S$, $y_j\in N(\mathcal E)$. Since $\gamma_1$ commutes with $\varphi$,
$\gamma_1x-x=\sum_j(\gamma_1s_j-s_j)\,\varphi(\gamma_1y_j)+\sum_js_j\,\varphi(\gamma_1y_j-y_j)$. In the first sum $\gamma_1s_j-s_j\in z\tau EA_{\inf}$
(\cref{p7:gf:kill-chart}(b)) and $\varphi(\gamma_1y_j)\in\varphi(M(\mathcal E))=M_1$ by (K4). In the second, by (a), $\gamma_1y_j-y_j=z\tau m_j$ with
$m_j\in M(\mathcal E)$, and $\varphi(z\tau m_j)=z^p\mu\,\varphi(m_j)=z^{p-1}u\cdot z\tau E\,\varphi(m_j)\in z\tau EM_1$ (\cref{p7:gf:kill-chart}(a)).
\end{proof}
\noindent The two facts used above: \textup{(Z1)} For every $\sigma\in S_B$, $\gamma_1(\sigma)-\sigma\in z\tau B^+$.
\textup{(Z2)} If $r\in A_{\inf}$, $m\ge0$ and $E^mr\in z\tau B^+$, then $r\in z\tau A_{\inf}$.
\begin{proof}[Proof of \textup{(Z1)}, \textup{(Z2)}]
(Z1) is \cref{p7:gf:Zfacts}(a) for $g=\gamma_1$: by (Ch1), $\gamma_1$ fixes $W$ and $\theta(z)$; it holds in fact for every $g\in G_{\Q_p}$ that fixes $W$
and $\theta(z)$. (Z2) is the second statement of \cref{p7:gf:Zfacts}(b). Both rest on \cref{p7:gf:amax}, \cref{p7:gf:ext}, \cref{p7:gf:SB} and on
(C4); among the base items they use (B1)--(B3), (B5), (B8), (B9); and \cref{p7:gf:kill-chart}(a), \cref{p7:gf:kill-retraction}.
\end{proof}
 
\begin{lemma}[\GeometryTag{HOD}\enspace Ideal calculus]\label{p7:gf:kill-ideals}
Let $i$ be a letter, $r\ge0$, $l\ge0$.
\textup{(a) (Frobenius.)} For $y\in A_{\inf}$: $\varphi(y)\in J^r_1(i^p)$ if and only if $y\in J^r_0(i)$.
\textup{(b) (Nakayama.)} If $p^c\in J^{p^{c+1}}_l(i)$, then $J^{p^{c+1}}_l(i)=J_l(i)$.
\textup{(c) (Multiplication by $E^n$.)} If every element of $U^S_i$ is $\le n$ and $y\in J^r_0(i)$, then $yE^n\in J^r_1(i)$.
\textup{(d) (Start.)} $\tau^h\in J_0(i)$; hence for every $\kappa\ge0$ there is $N$ with $z^N\in J^{p^\kappa}_0(j)$ for all letters $j$.
\end{lemma}
\begin{proof}
(a) $\varphi$ is bijective on $A_{\inf}$ and on $W(\C_p^\flat)\otimes\mathcal E$, commutes with $\pr$, satisfies $\varphi(1\otimes c)=1\otimes c$ and
$\varphi P_i=P_{i^p}\varphi$; so $\varphi(c^{(i)})=c^{(i^p)}$ and $\varphi(P_iM_0)=P_{i^p}M_1$. Hence $y'c^{(i)}=\pr(x)$ with $x\in P_iM_0$ if and only if
$\varphi(y')c^{(i^p)}=\pr(\varphi x)$ with $\varphi x\in P_{i^p}M_1$, i.e.\ $\varphi(J_0(i))=J_1(i^p)$; and $y-rt\in J_0(i)$ iff
$\varphi(y)-r\varphi(t)\in J_1(i^p)$.
(b) Write $p^c=j+p^{c+1}a$ with $j\in J_l(i)$. Then $p^c(1-pa)=j$, and $1-pa$ is a unit (B9), so $p^c\in J_l(i)$, hence
$p^{c+1}A_{\inf}\subseteq J_l(i)$.
(c) Let $y-rt\in J_0(i)$ and, for $c\in C$, $x_c\in P_iM(\mathcal E)$ with $\pr(x_c)=(y-rt)c^{(i)}$. We claim $E^nx_c\in M_1$, i.e.
$x':=\varphi^{-1}(E^nx_c)=\varphi^{-1}(E)^n\varphi^{-1}(x_c)\in M(\mathcal E)$. If $\tau^mx_c\in A_{\inf}\otimes\mathcal E$, then
$\varphi^{-1}(\tau)^m\varphi^{-1}(x_c)\in A_{\inf}\otimes\mathcal E$ and $\tau=\varphi^{-1}(\tau)\varphi^{-1}(\xi)$ (apply $\varphi^{-1}$ to $\mu=\tau\xi$), so
$\tau^mx'\in A_{\inf}\otimes\mathcal E$. For a form $\lambda$ and $k\ge2$, $\lambda(\varphi^kx')=\varphi^{k-1}(E)^n\lambda(\varphi^{k-1}x_c)\in
B^+_{\rm dR}$; for $k=1$, $\lambda(\varphi x')=E^n\lambda(x_c)$, and $\lambda(x_c)\in t^{-n}B^+_{\rm dR}$ by \cref{p7:gf:kill-values}(a),(b) (note $n\ge0$
since $0\in U^S_i$), while $E\in\ker\theta\subseteq tB^+_{\rm dR}$ (B2). So $x'\in M(\mathcal E)$, $E^nx_c\in P_iM_1$, and
$\pr(E^nx_c)=(yE^n-rtE^n)c^{(i)}$; thus $yE^n\in J^r_1(i)$.
(d) $\mathcal E$ is crystalline over $\Gamma'$, so (K2) gives $\tau^h(A_{\inf}\otimes\mathcal E)\subseteq M(\mathcal E)$. For $c\in C$ choose $\hat c\in\mathcal E$
with $\pr(\hat c)=c$; then $P_i(\tau^h(1\otimes\hat c))\in P_iM(\mathcal E)$ maps to $\tau^hc^{(i)}$. So $\tau^h\in J_0(i)$. By
\cref{p7:gf:kill-chart}(d), $z^{N_0}=pa+\tau b$ for some $N_0$; in $(pa+\tau b)^{\kappa+h}$ each term has a factor $p^\kappa$ or $\tau^h$, so
$z^{N_0(\kappa+h)}\in p^\kappa A_{\inf}+J_0(j)=J^{p^\kappa}_0(j)$ for every $j$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Lifts with coefficients in $\mathfrak S$]\label{p7:gf:kill-lift}
Let $l\in\{0,1\}$, $r\ge0$, $f\in\mathfrak S\cap J^r_l(i)$. There is $t'\in\mathfrak S$ such that for every $c\in C$ some $x_c\in P_iN_l$ has
$\pr(x_c)=(f-rt')c^{(i)}$.
\end{lemma}
\begin{proof}
Let $f-rt\in J_l(i)$, $t\in A_{\inf}$, and for $c\in C$ let $x^0_c=\sum_ja_{cj}\varphi^l(v_j)\in P_iM_l$ ($a_{cj}\in A_{\inf}$) with
$\pr(x^0_c)=(f-rt)c^{(i)}$. Put $w_j=\pr(\varphi^l(v_j))\in W(\C_p^\flat)\otimes C$ and apply (K7)(i) of \cref{p7:gf:frame} to the lattice $C$
(trivial action, so crystalline), the $\mathfrak S$-linear map $\varrho$ of \cref{p7:gf:kill-retraction}, and the relation
$\sum_ja_{cj}w_j-(f-rt)c^{(i)}=0$. Its hypotheses hold: for a form $\lambda$ of $C$, $\lambda\circ\pr$ is a form of $\mathcal E$ and
$\varphi^l(v_j)\in N_l$, so $\lambda(w_j)\in\mathcal K_0$ by (K1), second sentence; $\lambda(1\otimes c')$ ($c'\in C$) is fixed by $\Gamma'$, hence lies
in $B_{\rm dR}^{\Gamma'}=K'\subseteq\mathcal K_0$ (B4), and so does $\lambda(c^{(i)})=q_f^{-1}\sum_m[i]^{-m}\lambda(1\otimes\zeta^mc)$ ($[i]\in W$ maps
into $K'$); finally $c^{(i)}\in A_{\inf}\otimes C$ and $\varphi^l(\tau)^nw_j\in A_{\inf}\otimes C$ if $\tau^nv_j\in A_{\inf}\otimes\mathcal E$, with
$\varphi^l(\tau)\neq0$ in the domain $A_{\inf}$. So $\sum_j\varrho(a_{cj})w_j=\varrho(f-rt)c^{(i)}=(f-r\varrho(t))c^{(i)}$. Put $t'=\varrho(t)$ and
$x_c=P_i\sum_j\varrho(a_{cj})\varphi^l(v_j)\in P_iN_l$; then $\pr(x_c)=P_i\bigl((f-rt')c^{(i)}\bigr)=(f-rt')c^{(i)}$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Derivation step]\label{p7:gf:kill-derivation}
Assume \textup{(Z1)}, \textup{(Z2)}. Let $f\in\mathfrak S\cap J^r_1(i)$ and $y,\alpha,\beta\in A_{\inf}$ with $z\tau E\,(y+\beta f)=\alpha\,(\gamma_1(f)-f)$.
Then $y\in J^r_1(i)$.
\end{lemma}
\begin{proof}
Take $t'$ and $x_c\in P_iN_1$ as in \cref{p7:gf:kill-lift} ($l=1$). By \cref{p7:gf:kill-chart}(b), $\gamma_1(t')-t'=z\tau Ev'$ with $v'\in A_{\inf}$.
By \cref{p7:gf:kill-galois}(b), $\gamma_1x_c-x_c=z\tau E\,m_c$ with $m_c\in M_1$; applying $P_i$, which commutes with $\gamma_1$, we may take
$m_c\in P_iM_1$. As $\gamma_1$ fixes $c^{(i)}$ (trivial action on $C$, (Ch1)),
\[
z\tau E\,\pr(\alpha m_c)=\alpha\bigl(\gamma_1(f-rt')-(f-rt')\bigr)c^{(i)}=\bigl(\alpha(\gamma_1f-f)-r\alpha z\tau Ev'\bigr)c^{(i)}=z\tau E\,(y+\beta f-r\alpha v')\,c^{(i)} .
\]
$z\tau E$ is a unit of $W(\C_p^\flat)$ by (B7), its image $\pi^\flat(\varepsilon^{1/p}-1)(\pi^\flat)^e\bar A$ in the domain $\cO_{\C_p^\flat}$ being non-zero, so $\pr(\alpha m_c)=(y+\beta f-r\alpha v')c^{(i)}$ with $\alpha m_c\in P_iM_1$, for every $c$ and the same
$v'$. Hence $y+\beta f\in J^r_1(i)$, and as $\beta f\in J^r_1(i)$, $y\in J^r_1(i)$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Descent]\label{p7:gf:kill-descent}
Assume \textup{(Z1)}, \textup{(Z2)}. Let $c,\kappa,a,n'\ge0$ with $pa\le n'$, $p^cz^{n'}\in J^r_1(i^p)$ and
$c+v_p(n'!)\le\kappa+v_p((pa)!)$. Then $p^\kappa z^a\in J^r_0(i)$.
\end{lemma}
\begin{proof}
We show $p^{c_m}z^m\in J^r_1(i^p)$ with $c_m=c+v_p(n'!)-v_p(m!)\ge0$ for $m=n',n'-1,\dots,pa$, by descending induction; $m=n'$ is the
hypothesis. Let $pa\le m<n'$ and $f=p^{c_{m+1}}z^{m+1}\in\mathfrak S\cap J^r_1(i^p)$. Then $\gamma_1(f)-f=p^{c_{m+1}}z^{m+1}([\varepsilon]^{m+1}-1)$.
Multiplying the identity of \cref{p7:gf:kill-chart}(c) for $n=m+1$ by $p^{c_{m+1}}z^{m+1}$ gives
\[
z\tau E\bigl(p^{c_{m+1}+v_p(m+1)}z^m+\beta f\bigr)=\alpha(\gamma_1(f)-f),
\]
so $p^{c_{m+1}+v_p(m+1)}z^m\in J^r_1(i^p)$ by \cref{p7:gf:kill-derivation}; and $c_{m+1}+v_p(m+1)=c_m$ since $v_p((m+1)!)=v_p(m+1)+v_p(m!)$. At
$m=pa$: $p^{c_{pa}}z^{pa}\in J^r_1(i^p)$ with $c_{pa}\le\kappa$, so $p^\kappa z^{pa}=\varphi(p^\kappa z^a)\in J^r_1(i^p)$ ($\varphi(z)=z^p$), and
\cref{p7:gf:kill-ideals}(a) gives $p^\kappa z^a\in J^r_0(i)$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace A power of $z$]\label{p7:gf:kill-zpow}
Assume \textup{(Z1)}, \textup{(Z2)}, and that every element of every $U^S_j$ is $\le n$. For every $\kappa\ge0$ there is $a\ge0$ with
$z^a\in J^{p^{\kappa+1}}_0(j)$ for all letters $j$ and $(p-1)a\le e(n+\kappa)$.
\end{lemma}
\begin{proof}
Put $r=p^{\kappa+1}$. By \cref{p7:gf:kill-ideals}(d) the set of $a$ with $z^a\in J^r_0(j)$ for all $j$ is non-empty; let $a$ be its least element
and $N=a+e(n+\kappa)$. Fix a letter $i$. By \cref{p7:gf:kill-ideals}(c) at the letter $i^p$, $z^aE^n\in J^r_1(i^p)$; also $r\in J^r_1(i^p)$. Since
$z^e=A^{-1}(E-p)$ with $A\in\mathfrak S^\times$,
\[
z^N=z^aA^{-(n+\kappa)}\sum_{j=0}^{n+\kappa}\binom{n+\kappa}{j}E^j(-p)^{n+\kappa-j},
\]
and each term lies in $J^r_1(i^p)$: for $j\ge n$ it is a multiple of $z^aE^n$, for $j<n$ it is a multiple of $p^{n+\kappa-j}$ with
$n+\kappa-j\ge\kappa+1$. Let $a'=\lfloor N/p\rfloor$. No multiple of $p$ lies in $(pa',N]$, so $v_p(N!)=v_p((pa')!)$, and
\cref{p7:gf:kill-descent} ($c=\kappa'=0$, $n'=N$) gives $z^{a'}\in J^r_0(i)$. As $i$ was arbitrary, minimality gives $a\le a'$, so
$pa\le N=a+e(n+\kappa)$.
\end{proof}

\par\medskip\noindent\textbf{Proof of (i).}\ 
The chart is unramified: $e=1$, $A=1$, $E=z+p$. Let $n=(p-3)(s+t)$ and $r=p^{s+t+1}$. By \cref{p7:gf:kill-zpow} with $\kappa=s+t$ there is
$b$ with $z^b\in J^r_0(j)$ for all $j$ and $(p-1)b\le n+s+t=(p-2)(s+t)$.
\emph{Valuations.} By Legendre's formula $v_p(b!)=\sum_{k\ge1}\lfloor b/p^k\rfloor\le b/(p-1)$, so $(p-1)v_p(b!)\le b$ and
\[
(p-2)\bigl(b+v_p(b!)\bigr)\le(p-2)b+(p-1)v_p(b!)\le(p-1)b\le(p-2)(s+t);
\]
as $p-2>0$, $b+v_p(b!)\le s+t$. Also $v_p((pk)!)=\sum_{j\le k}v_p(pj)=k+v_p(k!)$ for $k\ge0$.
\emph{Monomials.} Let $0\le m\le t$ and $b'=\max(b,m)$. Then $z^{b'}\in J^r_0(i)$, so $z^{pb'}=\varphi(z^{b'})\in J^r_1(i^p)$ by
\cref{p7:gf:kill-ideals}(a). Apply \cref{p7:gf:kill-descent} with $c=0$, $n'=pb'$, $a=m$, $\kappa=s+t-m$: $pm\le pb'$, and the cost condition
$v_p((pb')!)\le s+t-m+v_p((pm)!)$ reads $b'+v_p(b'!)\le s+t+v_p(m!)$; it holds if $b'=m$ because $m\le t$, and if $b'=b$ by the valuation
bound. So $p^{s+t-m}z^m\in J^r_0(i)$.
\emph{Binomial expansion.} $p^sE^t=p^s(z+p)^t=\sum_{m=0}^t\binom tm p^{s+t-m}z^m\in J^r_0(i)$.
\emph{Nakayama.} The case $m=0$ is $p^{s+t}\in J^{p^{s+t+1}}_0(i)$; by \cref{p7:gf:kill-ideals}(b), $J^r_0(i)=J_0(i)$, so $p^sE^t\in J_0(i)$: it kills
the cokernel at $i$. Degenerate cases are included: $t=0$ (the sum has the single term $m=0$), $s=t=0$ (then $n=0$, $b=0$ and $1\in J_0(i)$),
and $C=0$ (then $J_0(i)=A_{\inf}$). This proves (i); only $p\ge3$ was used.

\par\medskip\noindent\textbf{Tame charts (the reading of (ii)).}\ 
A \emph{tame chart} of ramification $e$ is a Kummer chart with $e_c=e$, $p\nmid e$ and $\Gamma'$ normal in $G_K$, together with a \emph{tame generator}
$s_0$ in the inertia subgroup of $G_K$ that fixes $W$ and satisfies $s_0(z)=\eta_0z$ for some $\eta_0\in W$ whose residue
$\bar\eta_0\in\mathbb F_{p^{f_c}}$ is a primitive $e$-th root of unity. ``$q$ kills the tame generator on the
periods of $Y$'' means: $Y$ is potentially crystalline and $q(s_0)=0$ on $D_{\rm pcris}(Y)$, as in \cref{def:p7l-class}. Write
$Q(X)=q(X)(X-1)=\sum_kQ_kX^k$; it is monic of degree $\deg q+1$, and $Q(1)=0$.

\begin{lemma}[\GeometryTag{HOD}\enspace The tame operator]\label{p7:gf:kill-tameop}
On a tame chart, if $q$ kills the tame generator on the periods of $Y$, then $\sum_kQ_ks_0^kx\in z\,M(\mathcal E)$ for every $x\in N(\mathcal E)$.
\end{lemma}
\begin{proof}
\emph{Reading of the hypothesis.} For a lattice $T$ that is crystalline as a representation of some open subgroup of $G_K$, let
$D(T)=\bigcup_H(B_{\max}\otimes_{\Z_p}T)^H$, $H$ running over the open subgroups of $G_K$, which act diagonally. Every $g\in G_K$ maps
$(B_{\max}\otimes T)^H$ onto $(B_{\max}\otimes T)^{gHg^{-1}}$, so $G_K$ acts on $D(T)$; this is the action of $G_K$ on the periods of $T$ ($D_{\rm pcris}$ in
\cref{def:p7l-class}, with $B_{\max}$ as period ring, as in (B6)). ``$q$ kills the tame generator on the periods of $Y$'' is read as
$\sum_kq_ks_0^ky=0$ for every $y\in D(Y)$, $q=\sum_kq_kX^k\in\Z_p[X]$. As throughout the proof of \cref{lem:p7l-killers}, $\mathcal E$ is
crystalline as a representation of $\Gamma'$, so $D(\mathcal E)\supseteq(B_{\max}\otimes\mathcal E)^{\Gamma'}$.

\emph{Constants.} For a finite extension $L$ of $K$ inside $\overline{\Q}_p$ let $L_0=W(k_L)[1/p]$, embedded in $A_{\inf}[1/p]\subset B_{\max}$ through
$k_L\subset\overline{\mathbb F}_p\subset\cO_{\C_p}^\flat$. \emph{Then $B_{\max}^{G_L}=L_0$, and every element of the inertia group of $G_{\Q_p}$ fixes
$L_0$ pointwise.} The first assertion is \cref{p7:gf:bmax}(c) (which uses Fontaine's $(B_{\rm cris})^{G_L}=L_0$
\cite[Exp.~III, Prop.~5.1.2~(i), p.~155]{Fontaine1994}). For the second, inertia acts trivially on the
roots of unity of order prime to $p$, hence on $\overline{\mathbb F}_p\subset\cO_{\C_p}^\flat$ and, by functoriality of Witt vectors, on
$W(\overline{\mathbb F}_p)\supseteq W(k_L)$. In particular (for $L=K'$, $L_0=W[1/p]$ as $K'/W[1/p]$ is totally ramified) $B_{\max}^{\Gamma'}=W[1/p]$.

\emph{Step 1: $Q(s_0)=\sum_kQ_ks_0^k$ vanishes on $D(\mathcal E)$.} The sequence $0\to Y\to\mathcal E\to C\to0$ is split over $\Z_p$, so
$0\to B_{\max}\otimes Y\to B_{\max}\otimes\mathcal E\xrightarrow{\pr}B_{\max}\otimes C\to0$ is exact, $G_K$-equivariantly. Let $y\in D(\mathcal E)$, fixed
by the open subgroup $H$. As $C$ has trivial action, $\pr(y)\in(B_{\max}\otimes C)^H=B_{\max}^H\otimes C=L_0\otimes C$ with $L=\overline{\Q}_p^{\,H}$, which $s_0$
fixes by the paragraph above ($s_0$ lies in inertia). So $\pr(s_0y-y)=s_0\pr(y)-\pr(y)=0$, and $s_0y-y\in B_{\max}\otimes Y$; it is fixed by the open subgroup
$H\cap s_0Hs_0^{-1}$, so it lies in $D(Y)\subseteq D(\mathcal E)$, on which $s_0$ acts compatibly. Since $Q=q\cdot(X-1)$ and the operators $s_0^k$ commute,
$Q(s_0)y=\sum_kq_ks_0^k(s_0y-y)=0$ by the hypothesis.

\emph{Step 2: conjugate forms.} Let $\lambda$ be a crystalline form of $\mathcal E$ and, for $k\ge0$, $\lambda_k(w)=s_0^{-k}\lambda(s_0^kw)$ on
$W(\C_p^\flat)\otimes\mathcal E$. As in the proof of (K4) (with $g=s_0^k$, which normalises $\Gamma'$), $\lambda_k$ is a form; it is crystalline, since
$\lambda_k(1\otimes t)=s_0^{-k}\lambda(1\otimes s_0^kt)\in s_0^{-k}(B_{\max})=B_{\max}$ (B5). \emph{Claim: $\sum_kQ_k\lambda_k(x)=0$ for every $x$ with
$\tau^Nx\in A_{\inf}\otimes\mathcal E$ for some $N$.} By \cref{p7:gf:forms}(a), applied to the $A_{\inf}$-linear map $\sum_kQ_k\lambda_k$, it suffices
to treat $x=1\otimes t$, $t\in\mathcal E$. Let $\ell\colon B_{\max}\otimes\mathcal E\to B_{\max}$ be the $B_{\max}$-linear map with
$\ell(b\otimes t)=b\lambda(1\otimes t)$; it is $\Gamma'$-equivariant ($\ell(\gamma(b\otimes t))=\gamma(b)\gamma\lambda(1\otimes t)$). Put
$\ell_k(y)=s_0^{-k}\ell(s_0^ky)$; it is $B_{\max}$-linear and $\ell_k(1\otimes t)=\lambda_k(1\otimes t)$. If $y\in(B_{\max}\otimes\mathcal E)^{\Gamma'}$, then
$s_0^ky\in(B_{\max}\otimes\mathcal E)^{\Gamma'}$ ($\Gamma'$ is normal), so $\ell(s_0^ky)\in B_{\max}^{\Gamma'}=W[1/p]$, which $s_0$ fixes; hence
$\ell_k(y)=\ell(s_0^ky)$ and $\sum_kQ_k\ell_k(y)=\ell(Q(s_0)y)=0$ by Step 1. By (B6), $(B_{\max}\otimes\mathcal E)^{\Gamma'}$ contains a $B_{\max}$-basis of
$B_{\max}\otimes\mathcal E$, so $\sum_kQ_k\ell_k=0$, and in particular $\sum_kQ_k\lambda_k(1\otimes t)=0$.

\emph{Step 3: values.} Let $x\in N(\mathcal E)$, $y=\sum_kQ_ks_0^kx$, $h=h(\mathcal E)$. By definition $\lambda(s_0^kx)=s_0^k(\lambda_k(x))$, so by Step 2
\[
\lambda(y)=\textstyle\sum_kQ_k\bigl(s_0^k(\lambda_k(x))-\lambda_k(x)\bigr).
\]
By (K6), $\sigma_k:=E^h\lambda_k(x)$ is (the image of) an element of $S_B$. Since $\theta$ is Galois-equivariant, $s_0^k$ maps $\ker\theta=EA_{\inf}$
onto itself, so $s_0^k(E)=E\omega_k$ with $\omega_k\in A_{\inf}^\times$. Moreover $E(\omega_k-1)=s_0^k(z)^es_0^k(A)-z^eA\in zA_{\inf}$ ($s_0^k(z)=\eta_0^kz$);
as $E$ is prime and $E\nmid z$ (proof of \cref{p7:gf:Zfacts}(b)), $\omega_k-1\in zA_{\inf}$, hence $\omega_k^{-h}-1\in zA_{\inf}$. Now
\[
E^h\bigl(s_0^k(\lambda_k(x))-\lambda_k(x)\bigr)=\omega_k^{-h}s_0^k(\sigma_k)-\sigma_k=(\omega_k^{-h}-1)\,s_0^k(\sigma_k)+\bigl(s_0^k(\sigma_k)-\sigma_k\bigr).
\]
The first term lies in $zB^+$ ($s_0^k$ preserves $B^+$, (B5)); so does the second, by \cref{p7:gf:Zfacts}(a) for $g=s_0^k$, which fixes $W$ and maps
$z$ to $\eta_0^kz\in zA_{\inf}$. Hence $E^h\lambda(y)\in B^+z$ for every crystalline form $\lambda$.

\emph{Step 4.} Each $s_0^kx$ lies in $M(\mathcal E)$ by (K4) ($s_0^k\in G_K$ normalises $\Gamma'$), so $y\in M(\mathcal E)$. The element $d=z$ satisfies the
hypothesis of (K5), first sentence, by \cref{p7:gf:Zfacts}(b): if $z\mid E^mr$ in $B^+$, then $z\mid r$ in $A_{\inf}$. By Step 3 and (K5),
$y\in zM(\mathcal E)$.

\emph{Inherited.} Clauses (K4), (K5) (first sentence), (K6) of \cref{p7:gf:frame}, whose proofs rest on input (F) of
\cref{p7:gf:frame-inputs} (proved; \cref{p7:gf:F2-key} uses Ax's theorem); the base items (B5), (B6), (B8); through the constants paragraph, \cref{p7:gf:bmax}(c); and, through \cref{p7:gf:Zfacts}, (C4) and the base items (B1)--(B3), (B9).
\end{proof}
 
\par\medskip\noindent\textbf{Proof of (ii).}\ 
Let $i$ be a letter, $m_0$ with $e\le p^{m_0}$, $r=p^{\kappa+1}$. By \cref{p7:gf:kill-zpow} there is $\nu$ with $z^\nu\in J^r_0(i)$ and
$(p-1)\nu\le e(n+\kappa)$; since $n+\kappa<p-2<p-1$, $\nu<e$. Call $j\in\{1,\dots,\nu\}$ \emph{costly} if $Q(\eta_0^j)\in pW$, i.e.\
$\bar Q(\bar\eta_0^j)=0$, and let $B_k$ be the set of costly $j$ with $k<j\le\nu$. We show by descending induction on $k=\nu,\dots,0$ that
\[
p^{m_0|B_k|}z^k\in J^r_0(i).
\]
For $k=\nu$ this is the choice of $\nu$. Let $1\le j\le\nu$ and assume $p^{t_j}z^j\in J^r_0(i)$, $t_j=m_0|B_j|$.
\emph{Costly step} ($j$ costly, $|B_{j-1}|=|B_j|+1$). By \cref{p7:gf:kill-ideals}(a), $p^{t_j}z^{pj}\in J^r_1(i^p)$. Apply
\cref{p7:gf:kill-descent} with $c=t_j$, $n'=pj$, $a=j-1$, $\kappa=t_j+m_0$: the only multiple of $p$ in $(p(j-1),pj]$ is $pj$, so
$v_p((pj)!)-v_p((p(j-1))!)=v_p(pj)=1+v_p(j)$, and $1+v_p(j)\le m_0$ because $p^{v_p(j)}\le j<e\le p^{m_0}$. Hence $p^{t_j+m_0}z^{j-1}\in J^r_0(i)$.
\emph{Free step} ($j$ not costly, $|B_{j-1}|=|B_j|$). By \cref{p7:gf:kill-lift} ($l=0$, $f=p^{t_j}z^j$) there are $t'\in\mathfrak S$ and
$x_c\in P_iN(\mathcal E)$ with $\pr(x_c)=(p^{t_j}z^j-rt')c^{(i)}$. Write $t'=w+zv$ with $w\in W$, $v\in\mathfrak S$. Since $s_0$ fixes $W$, is
$\cO$-linear and acts trivially on $C$, it commutes with $P_i$ and $\pr$ and fixes $c^{(i)}$; with $s_0^k(z)=\eta_0^kz$,
\[
\pr\Bigl(\sum_kQ_ks_0^kx_c\Bigr)=\sum_kQ_k\bigl(p^{t_j}\eta_0^{kj}z^j-rw-r\eta_0^kz\,s_0^k(v)\bigr)c^{(i)}
=z\bigl(p^{t_j}Q(\eta_0^j)z^{j-1}-rv''\bigr)c^{(i)},
\]
where $v''=\sum_kQ_k\eta_0^ks_0^k(v)\in A_{\inf}$ does not depend on $c$, and the terms in $w$ cancel because $Q(1)=0$. By
\cref{p7:gf:kill-tameop}, $\sum_kQ_ks_0^kx_c=z\,y_c$ with $y_c\in M(\mathcal E)$, and $y_c\in P_iM(\mathcal E)$ after applying $P_i$. Cancelling the unit
$z$ of $W(\C_p^\flat)$ (B7): $\pr(y_c)=(p^{t_j}Q(\eta_0^j)z^{j-1}-rv'')c^{(i)}$. So $p^{t_j}Q(\eta_0^j)z^{j-1}\in J^r_0(i)$, and $Q(\eta_0^j)\in W^\times$
gives $p^{t_j}z^{j-1}\in J^r_0(i)$.
\emph{End.} At $k=0$: $p^{m_0|B_0|}\in J^r_0(i)$. The residues $\bar\eta_0^j$, $0\le j\le\nu<e$, are pairwise distinct, $\bar\eta_0^0=1$ and the
$\bar\eta_0^j$ with $j$ costly are roots of $\bar Q=\bar q\,(X-1)$, a monic polynomial of degree $\deg q+1$ over the residue field $\mathbb F_{p^{f_c}}$ of the chart. So
$|B_0|+1\le\deg q+1$, and $m_0|B_0|\le m_0\deg q\le\kappa$. Thus $p^\kappa\in J^{p^{\kappa+1}}_0(i)$, and \cref{p7:gf:kill-ideals}(b) gives
$p^\kappa\in J_0(i)$. Degenerate cases: if $e=1$ then $\nu=0$ and no step occurs; if $\deg q=0$ ($q=1$) there is no costly $j$; if $C=0$
everything is trivial. This proves (ii).

\par\medskip\noindent\textbf{Relation to earlier work.}\ 
(1) Using the Galois action on a Breuil--Kisin module to gain divisibility by the variable is the mechanism of T.~Liu's
$(\varphi,\hat G)$-modules, where the Galois action is trivial modulo the variable (T.~Liu, \emph{A note on lattices in semi-stable
representations}). (2) What is changed here: the modules are $M(\mathcal E)$,
$N(\mathcal E)$ of the frame theorem, the gain is measured by explicit ideals $J_l(i)$ at one letter, and each step has an explicit
$p$-adic cost $v_p(m+1)$, summed by Legendre's formula; we know of no source that states \cref{lem:p7l-killers}. (3) The adapted
statements are proved here, \cref{p7:gf:kill-chart}--\cref{p7:gf:kill-zpow}, with (Z1), (Z2) and \cref{p7:gf:kill-tameop} proved from \cref{p7:gf:Zfacts}.
All of this rests on the clauses of \cref{p7:gf:frame} named in the proofs, hence on input (F) (through \cref{p7:gf:F2-key}, on Ax's theorem)
and \cref{p7:gf:bmax} (the proof of \cref{p7:gf:kill-tameop} uses (C3) also directly); and on the base items
(B3), (B8), (B9) ((B3) through the frame theorem).
 \end{proof}

\begin{proposition}[\NumberTag{IW}\enspace Cup coboundaries from killed cokernels]\label{prop:p7l-walk}
Let $P$ pair two sides $S,S'$ over a Kummer chart, with Tate dual side $S^\vee$. Suppose that for all letters $i$: $p^\kappa E^a$ kills the
cokernels of $S$, $S'$ and $S^\vee$ at $i$; $U^S_i\subset\lWin(\eta;-\epsilon_i,B_i,W)$ and $U^{S'}_i\subset\lWin(\eta;\epsilon_i,B_i,W)$;
$p$ divides no non-zero integer within $6(a+\eta+W)$ of $0$ or $\pm B_i$; and either no jump of $S$ or $S'$ lies in $[-a,0)$, or the chart is
unramified and $U^{S'}_i\subset[-\eta,0]$. Then $P$ has scaled cup coboundaries with every exponent
$H\ge3(\kappa+(48(a+\eta+W)+4)d_\pi)$.
\end{proposition}
\begin{proof}
\par\medskip\noindent\textbf{Idea of the proof.}\
A cup product of two crystalline cocycles is killed by comparing them in $W(\C_p^\flat)\otimes\Z/p^m(1)$, where Frobenius
$\varphi$ and the Galois group both act. If one can move from $(\varphi x,\varphi x')$ to $(x,x')$, where $x,x'$ are lifts of
the two cocycles to the extensions they define, by moves whose pairings land in the image of $W(\mathfrak m^\flat)$ (``safe''
moves), then the Artin--Schreier--Witt sequence over the tilt turns the cup product into a coboundary (the pairing lemma,
\cref{p7:gf:walk:pairing}). Safety is read off from \emph{orders}: the orders at the primes $\varphi^a(E)$ of the values of
forms. Points with large enough orders are produced from the killed cokernels and then \emph{deepened}; each step costs a
power of $p$, and under the gap condition every step costs only $p^{d_\pi}$. The walk goes once around the Frobenius orbits of
the letters, with one side at rest at a \emph{stop} while the other moves.

\par\medskip\noindent\textbf{Organisation.}\
\Cref{p7:gf:walk:asw,p7:gf:walk:h2,p7:gf:walk:pairing} (the pairing lemma) use no Breuil--Kisin theory.
\Cref{p7:gf:walk:defs} defines orders, points, depth, standard points and stops. \Cref{p7:gf:walk:basic,p7:gf:walk:galois,p7:gf:walk:frob,p7:gf:walk:improve,p7:gf:walk:start}
 establish the order calculus from the frame theorem \cref{p7:gf:frame}
and the lemmas of the proof of \cref{lem:p7l-killers}. Four further statements of the order calculus are stated in
\cref{p7:gf:walk:inputs} and proved after it. \Cref{p7:gf:walk:safe,p7:gf:walk:walk,p7:gf:walk:plain,p7:gf:walk:steps}
 are the safety rule, the walk (with cuts, as needed also for \cref{thm:p7l-sparse,thm:p7l-anypattern}),
stops at plain cuts and the cost of steps; the proof of \cref{prop:p7l-walk} follows at the end.

\par\medskip\noindent\textbf{Conventions.}\
A Kummer chart for $K$ is fixed, with $\mathfrak S=W[[z]]$, $E=z^eA+p$ ($e=e_c$), $\Gamma'$, and $\gamma\in\Gamma'$ acting on
$W(\C_p^\flat)\otimes T$ through both factors. We use the conventions, the letters, the projectors $P_i$ and the ideals $J_l(i)$ of
the proof of \cref{lem:p7l-killers}, and the base items (B1), (B2), (B4), (B5), (B7) of \cref{p7:gf:bk-base} and (B8), (B9) stated
there. For a letter $i$ and $a\ge0$ let $i_a$ be the letter with $i_a^{\,p^a}=i$ (the letter $a$ steps before $i$; $i\mapsto i^p$
is a bijection of $k^\times$); then $\varphi^a\circ P_{i_a}=P_i\circ\varphi^a$. An element $v$ \emph{lies at the letter $i$} if
$P_iv=v$. Throughout $\cO_{\C_p}^\flat$ is the tilt with valuation $v^\flat(x)=v_p(x^{(0)})$, $\mathfrak m^\flat$ its maximal ideal,
$\C_p^\flat$ its fraction field, and $W(\mathfrak m^\flat)\subset A_{\inf}$ the set of Witt vectors all of whose components lie in
$\mathfrak m^\flat$; it is the kernel of $A_{\inf}=W(\cO_{\C_p}^\flat)\to W(\cO_{\C_p}^\flat/\mathfrak m^\flat)$, hence an ideal of
$A_{\inf}$, stable under $\varphi$ and $G_{\Q_p}$ (which act on components and preserve $v^\flat$). The letter $W$ also denotes the width
of the windows in \cref{prop:p7l-walk}; $W(\cdot)$ with an argument is always a ring of Witt vectors. Besides the base items above we use:

\textup{(B10)} $\C_p^\flat$ is a complete valued field of characteristic $p$, algebraically closed, with valuation ring
$\cO_{\C_p}^\flat=\varprojlim_{x\mapsto x^p}\cO_{\C_p}/p$ \cite[\S2.1, p.~535]{Fontaine1982} (``un corps valu\'e, complet,
alg\'ebriquement clos, de caract\'eristique $p$''); $G_{\Q_p}$ acts on it componentwise. Each $x=(x_n)$ corresponds
(\emph{loc.\ cit.}) to the family $x^{(m)}=\lim_n\hat x_{n+m}^{\,p^n}\in\cO_{\C_p}$ ($\hat x_k$ any lifts of the $x_k$), with $(x^{(m+1)})^p=x^{(m)}$,
and $v^\flat(x)=v_p(x^{(0)})$; as $\hat x_{n+m}^{\,p^n}$ lifts $x_{n+m}^{p^n}=x_m$, $x^{(m)}\equiv\hat x_m$ modulo $p$.
\textup{(B11)} For a perfect ring $R$ of characteristic $p$, the elements of $W(R)$ are the vectors $(x_0,x_1,\dots)$ of components;
the first $m$ components of a sum, difference or product are polynomials with integer coefficients in the first $m$ components of
the factors, and the $0$-th component of a sum, difference or product is the sum, difference or product of the $0$-th components;
the Frobenius is $F(x_j)_j=(x_j^p)_j$, bijective; $p=VF=FV$ with $V(x_0,x_1,\dots)=(0,x_0,x_1,\dots)$, so that
$p^mW(R)=V^mW(R)$ is the set of vectors whose first $m$ components vanish; the Teichm\"uller lift (multiplicative representative) of
$x\in R$ is the vector $(x,0,0,\dots)$; and $W(\mathbb F_p)=\Z_p$, whose elements have components in $\mathbb F_p$, the Teichm\"uller lift of
$\delta\in\mathbb F_p$ being $(\delta,0,0,\dots)$. All of this is proved in
\cite[Ch.~II, \S6, pp.~40--44]{Serre1979}: Theorem~6 (pp.~40--41) gives, for $\Phi\in\Z[X,Y]$, polynomials $\varphi_n$ with integer
coefficients and $W_n(\varphi_0,\dots,\varphi_n)=\Phi(W_n(X),W_n(Y))$, involving only variables of index $\le n$ (p.~42), with
$\varphi_0=\Phi(X_0,Y_0)$ as $W_0=X_0$; sum and product are the cases $\Phi=X+Y$, $XY$ (Theorem~7, p.~42); for $\Phi=X-Y$ the vector
$(\varphi_n(a,b))_n$ is $a-b$, since $(\varphi_n(X,Y))_n+Y=X$ in $W(\Z[X_i,Y_i])$ (apply the additive map $W_*$, injective as
$\Z[X_i,Y_i]$ has no $p$-torsion) and hence in every $W(R)$; $F$ is a ring homomorphism (p.~43), bijective as $x\mapsto x^p$ is bijective
on $R$; $VF=p=FV$ (p.~44), so $p^m=V^mF^m$; $r(x)=(x,0,\dots)$ satisfies $r(xy)=r(x)r(y)$, and the isomorphism of Theorem~8 (p.~43) from $W(R)$
onto the strict $p$-ring with residue ring $R$ maps it to the multiplicative representative of $x$; $W(\mathbb F_p)=\Z_p$ (Corollary, p.~43). These facts are recalled in \cite[\S2.2, p.~535]{Fontaine1982}.
\textup{(B12)} For a profinite group $G$, an open subgroup $H$ of index $n$ and a discrete $G$-module $A$, every class in $H^2(G,A)$ whose
restriction to $H$ vanishes is killed by $n$. (This is \cite[Ch.~I, \S2.4, Prop.~9, p.~10]{Serre1994CG}, which deduces it from the formula
$\mathrm{Cor}\circ\mathrm{Res}=n$, stated there without proof for profinite groups.) Proof: an open subgroup of $H$ has finitely many
$G$-conjugates, whose intersection is open and normal in $G$; so the open normal subgroups $U$ of $G$ contained in $H$ are cofinal among
the open normal subgroups of $G$ and among those of $H$, and $H^2(G,A)=\varinjlim_UH^2(G/U,A^U)$, $H^2(H,A)=\varinjlim_UH^2(H/U,A^U)$
\cite[Ch.~I, \S2.2, Prop.~8, Cor.~1, p.~9]{Serre1994CG}, restriction being induced by restriction of cochains at each level and commuting
with inflation. If $x\in H^2(G,A)$ comes from $c\in H^2(G/U,A^U)$ and restricts to $0$, then for some $U'\subseteq U$ in this family the
inflation $c'$ of $c$ to $H^2(G/U',A^{U'})$ restricts to $0$ in $H^2(H/U',A^{U'})$; as $(G/U':H/U')=n$,
$nc'=\mathrm{Cor}\circ\mathrm{Res}(c')=0$ \cite[Ch.~VIII, \S2, Prop.~4, p.~130; \S1, p.~128]{Serre1979}, so $nx=0$.
\textup{(B13)} For an open subgroup $H\subseteq G_K$ and $n\ne0$, $(\C_p(n))^H=0$. This is \cite[\S3.3, Thm.~2, p.~176]{Tate1967} (proved there from Props.~8 and 10, pp.~174--175), applied to $L=\overline K^H$ (a finite
extension of $K$, $H=G_L$) and to the $n$-th power $\chi$ of the cyclotomic character restricted to $G_L$: the field $K_\infty$ cut out by
$\chi$ lies in $L(\mu_{p^\infty})$ and $\chi$ has open image in $\Z_p^\times$, and $L(\mu_{p^\infty})/L$ has open inertia subgroup (as
$\Q_p(\mu_{p^\infty})/\Q_p$ is totally ramified), so $K_\infty$ contains a finite extension $K_0$ of $L$ with $K_\infty/K_0$ totally ramified
and $\Gal(K_\infty/K_0)\cong\Z_p$, which is Tate's hypothesis. (Fontaine recalls the result in \cite[Exp.~III, \S3.5, p.~141]{Fontaine1994},
``$(B_{\rm dR})^H=(B_{\rm HT})^H=\overline K^H$'', without proof.)

\subsubsection*{The pairing lemma}
Let $P=(\psi,\phi)$ be a crystalline pairing modulo $p^m$ of $Y$ and $Y'$ (\cref{def:p7l-defect}; we write $\phi\colon\cO\to\Z_p$ for its
$\Z_p$-linear map, to keep $\varphi$ for Frobenius), and $\langle y,y'\rangle=\phi(\psi(y,y'))\bmod p^m$ the induced equivariant
pairing $Y\times Y'\to\Z/p^m(1)$. Put
\[
\mathbf M=W(\C_p^\flat)\otimes_{\Z_p}\Z/p^m(1),\qquad g(w\otimes k)=g(w)\otimes\chi(g)k,\quad \varphi(w\otimes k)=\varphi(w)\otimes k,
\]
a $W(\C_p^\flat)$-module isomorphic to $W(\C_p^\flat)/p^m$ (forgetting the action), and let $\mathbf S\subset\mathbf M$ be the image of
$W(\mathfrak m^\flat)\otimes1$. Let $\langle\!\langle\,,\rangle\!\rangle\colon(W(\C_p^\flat)\otimes Y)\times(W(\C_p^\flat)\otimes Y')\to\mathbf M$ be the
$W(\C_p^\flat)$-bilinear extension of $\langle\,,\rangle$; then $g\langle\!\langle V,V'\rangle\!\rangle=\langle\!\langle gV,gV'\rangle\!\rangle$ for
$g\in G_K$ and $\varphi\langle\!\langle V,V'\rangle\!\rangle=\langle\!\langle\varphi V,\varphi V'\rangle\!\rangle$.

\begin{lemma}[\GeometryTag{HOD}\enspace Artin--Schreier--Witt over the tilt]\label{p7:gf:walk:asw}
\textup{(a)} $\varphi-1$ is surjective on $\mathbf M$.
\textup{(b)} If $d\in\mathbf M$ and $\varphi(d)-d\in\mathbf S$, then $d-1\otimes k\in\mathbf S$ for some $k\in\Z/p^m$.
\textup{(c)} If $k\in\Z/p^m$ and $1\otimes k\in\mathbf S$, then $k=0$.
\textup{(d)} $\mathbf S$ is an $A_{\inf}$-submodule of $\mathbf M$, stable under $\varphi$ and under $G_{\Q_p}$ (twisted action).
\textup{(e)} For $a\in W(\C_p^\flat)$ and $d\in\mathbf M$ there is an open subgroup $H\subseteq G_{\Q_p}$ with $(h(a)-a)\,d\in\mathbf S$ and
$hd-d\in\mathbf S$ for all $h\in H$.
\end{lemma}
\begin{proof}
Identify $\mathbf M$ with $W(\C_p^\flat)/p^m$; the twist by $\chi$ only changes the Galois action. Write $x=(x_0,x_1,\dots)$ for Witt
components (B11). \emph{Step 0: for $x\in W(\C_p^\flat)$, $x\in W(\mathfrak m^\flat)+p^mW(\C_p^\flat)$ if and only if
$x_0,\dots,x_{m-1}\in\mathfrak m^\flat$.} If $x=w+p^my$ with $w\in W(\mathfrak m^\flat)$, the first $m$ components of $x$ are those of $w$,
because $p^my$ has vanishing first $m$ components and the first $m$ components of a sum depend only on those of the summands (B11).
Conversely, let $x^{<m}=(x_0,\dots,x_{m-1},0,0,\dots)\in W(\mathfrak m^\flat)$; $x-x^{<m}$ has vanishing first $m$ components (they are
those of $x-x=0$), so it lies in $p^mW(\C_p^\flat)$ (B11). Thus $\mathbf S$ consists of the classes whose first $m$ components lie in
$\mathfrak m^\flat$.

(d) $W(\mathfrak m^\flat)$ is an ideal of $A_{\inf}$ stable under $\varphi$ and $G_{\Q_p}$, and $p^mW(\C_p^\flat)$ is stable under all of
these; the twist multiplies by $\chi(g)\in\Z_p^\times\subset A_{\inf}$.

(a) Induction on $m$. Let $d\in W(\C_p^\flat)$. By (B10) there is $x_0\in\C_p^\flat$ with $x_0^p-x_0=d_0$. With $x=(x_0,0,0,\dots)$,
the $0$-th component of $F(x)-x-d$ is $x_0^p-x_0-d_0=0$, so $F(x)-x-d=pd'$ (B11). This settles $m=1$. For $m\ge2$, by induction
$F(x')-x'-d'\in p^{m-1}W(\C_p^\flat)$ for some $x'$, and then $F(x-px')-(x-px')-d=pd'-p(F(x')-x')\in p^mW(\C_p^\flat)$.

(c) An element $k\in\Z_p=W(\mathbb F_p)\subset W(\cO_{\C_p}^\flat)$ has components in $\mathbb F_p\subset\cO_{\C_p}^\flat$, and
$\mathbb F_p\cap\mathfrak m^\flat=0$. If $1\otimes k\in\mathbf S$, Step 0 gives $k_0=\dots=k_{m-1}=0$, so $k\in p^m\Z_p$ (B11).

(b) We show by induction on $m\ge1$: if $d\in W(\C_p^\flat)$ and $F(d)-d\in W(\mathfrak m^\flat)+p^mW(\C_p^\flat)$, then
$d-k\in W(\mathfrak m^\flat)+p^mW(\C_p^\flat)$ for some $k\in\Z_p$. For $m=1$: $d_0^p-d_0\in\mathfrak m^\flat$ (Step 0). If $v^\flat(d_0)<0$
then $v^\flat(d_0^p-d_0)=pv^\flat(d_0)<0$; so $d_0\in\cO_{\C_p}^\flat$, and its residue $\bar d_0$ satisfies $\bar d_0^{\,p}=\bar d_0$, hence lies in
$\mathbb F_p$. Let $\delta\in\mathbb F_p\subset\cO_{\C_p}^\flat$ be the element with residue $\bar d_0$ and $k\in\Z_p$ its Teichm\"uller lift;
the $0$-th component of $d-k$ is $d_0-\delta\in\mathfrak m^\flat$, and Step 0 applies. Step $m\to m+1$: by induction
$d-k=w+p^my$ with $k\in\Z_p$, $w\in W(\mathfrak m^\flat)$. As $F(k)=k$ and $F(w)-w\in W(\mathfrak m^\flat)$,
$p^m(F(y)-y)\in W(\mathfrak m^\flat)+p^{m+1}W(\C_p^\flat)$. The $m$-th component of $p^m(F(y)-y)$ is $(y_0^p-y_0)^{p^m}$ (B11), so
$y_0^p-y_0\in\mathfrak m^\flat$, and the case $m=1$ gives $\delta'\in\mathbb F_p$ with $y_0-\delta'\in\mathfrak m^\flat$. With $k'$ the
Teichm\"uller lift of $\delta'$, $y-k'$ has $0$-th component in $\mathfrak m^\flat$, so the first $m+1$ components of $p^m(y-k')$ (namely
$0,\dots,0,(y_0-\delta')^{p^m}$) lie in $\mathfrak m^\flat$. Hence $d-(k+p^mk')=w+p^m(y-k')\in W(\mathfrak m^\flat)+p^{m+1}W(\C_p^\flat)$.

(e) \emph{Continuity on $\C_p^\flat$.} Let $x\in\cO_{\C_p}^\flat$, $x=(x_n)_n$ with $x_n\in\cO_{\C_p}/p$, and $N\ge0$. Each $x_n$ is the class
of an algebraic integer ($\overline{\Q}_p$ is dense in $\C_p$), fixed by an open subgroup; let $H_N$ fix $x_0,\dots,x_N$. For $h\in H_N$ the
components of index $\le N$ of $y=hx-x$ vanish, so $y^{(N)}\in p\cO_{\C_p}$ and $v^\flat(y)=p^Nv_p(y^{(N)})\ge p^N$. For $x=y/s$ with
$y,s\in\cO_{\C_p}^\flat$, $s\ne0$: $hx-x=\bigl(s(hy-y)-y(hs-s)\bigr)/(s\,hs)$ and $v^\flat(s\,hs)=2v^\flat(s)$, so again $v^\flat(hx-x)$ is
large for $h$ in an open subgroup. \emph{The claim.} Lift $d$ to $W(\C_p^\flat)$. By (B11) the $j$-th component ($j<m$) of $(h(a)-a)d$ is
$Q_j(h(a)_0,\dots,h(a)_j;a_0,\dots,a_j;d_0,\dots,d_j)$ for a polynomial $Q_j$ with integer coefficients that vanishes when the first two
groups of arguments agree; $h(a)_l=h(a_l)$ as $G_{\Q_p}$ acts on components. Substituting $h(a_l)=a_l+\epsilon_l$, $Q_j$ becomes a polynomial
in the $a_l,\epsilon_l,d_l$ with integer coefficients each of whose monomials contains some $\epsilon_l$. Let $D$ bound the degrees of the
$Q_j$, $j<m$, and $\nu=\min(0,v^\flat(a_l),v^\flat(d_l):l<m)$. If $v^\flat(\epsilon_l)\ge N\ge0$ for $l<m$, each monomial has valuation
$\ge N+(D-1)\nu$, which is $>0$ for $N>-(D-1)\nu$. By continuity there is an open $H$ with $v^\flat(h(a_l)-a_l)\ge N$ for $l<m$, $h\in H$;
then $(h(a)-a)d\in\mathbf S$ by Step 0. For the second claim restrict further to $\chi(h)\equiv1\bmod p^m$; then $hd-d=(h(d)-d)\cdot1$
with $d$ lifted, and the first claim (with $a=d$ and $1$ in place of $d$) applies.
\end{proof}

\begin{lemma}[\NumberTag{IW}\enspace Vanishing from the subgroup $\Gamma'$]\label{p7:gf:walk:h2}
Let $b\colon G_K\times G_K\to\Z/p^m(1)$ be a continuous $2$-cocycle, and suppose that there is a continuous $\kappa\colon\Gamma'\to\Z/p^m(1)$
with $b(g,h)=g\kappa(h)-\kappa(gh)+\kappa(g)$ for $g,h\in\Gamma'$. Then $b$ is the coboundary of a continuous cochain on $G_K$.
\end{lemma}
\begin{proof}
The class $[b]\in H^2(G_K,\Z/p^m(1))$ restricts to $0$ on the open subgroup $\Gamma'$, so $[G_K:\Gamma'][b]=0$ by (B12); also $p^m[b]=0$, and
$[G_K:\Gamma']$ is prime to $p$ (definition of a Kummer chart). Hence $[b]=0$.
\end{proof}

For a side $S=(Y,C,\alpha)$ write $\mathcal E=\mathcal E_S=Y\oplus C$ with $g(y,c)=(gy+\alpha(c)(g),c)$, and let $\mathrm{fst}\colon
W(\C_p^\flat)\otimes\mathcal E\to W(\C_p^\flat)\otimes Y$ and $\pr\colon W(\C_p^\flat)\otimes\mathcal E\to W(\C_p^\flat)\otimes C$ be the
$W(\C_p^\flat)$-linear projections. For $x$ with $\pr(x)=p^{e_1}(1\otimes c)$ and $g\in G_K$,
\begin{equation}\label{p7:gf:walk:fst}
\mathrm{fst}(gx)=g\,\mathrm{fst}(x)+a_g,\qquad a_g:=p^{e_1}\bigl(1\otimes\alpha(c)(g)\bigr),\qquad \mathrm{fst}(\varphi x)=\varphi\,\mathrm{fst}(x),
\end{equation}
since $g(w\otimes(y,c'))=g(w)\otimes(gy+\alpha(c')(g),c')$ and $\pr(gx)=g\pr(x)=p^{e_1}(1\otimes c)$ ($C$ has trivial action). Likewise
$a'_g$ for a second side $S'$, $c'\in C'$, $e_2$. As $\alpha(c)$ is a cocycle, $a_{gh}=a_g+g\,a_h$.

\begin{definition}[Safe pairs and moves]\label{p7:gf:walk:safedef}
Let $S,S'$ be sides paired by $P$ and $s\ge0$. A pair $(v,v')\in(W(\C_p^\flat)\otimes\mathcal E_S)\times(W(\C_p^\flat)\otimes\mathcal E_{S'})$
is \emph{$s$-safe} if $p^s\langle\!\langle\mathrm{fst}\,v,\mathrm{fst}\,v'\rangle\!\rangle\in\mathbf S$. The \emph{move of the first side by $v$
with $q'$ at rest} is $s$-safe if $(v,gq'-q')$ is $s$-safe for every $g\in\Gamma'$; the \emph{move of the second side by $v'$ with $q$ at
rest} is $s$-safe if $(gq-q,gv')$ is $s$-safe for every $g\in\Gamma'$. A \emph{safe path} from $(y,y')$ to $(x,x')$ through $(w,w')$
consists of four $s$-safe moves: of the first side by $y-w$ with $y'$ at rest, of the second by $y'-w'$ with $w$ at rest, of the first
by $w-x$ with $w'$ at rest, and of the second by $w'-x'$ with $x$ at rest.
\end{definition}

\begin{lemma}[\GeometryTag{HOD}\enspace Pairing lemma]\label{p7:gf:walk:pairing}
Let $c\in C$, $c'\in C'$, $e_1,e_2,s\ge0$, and let $x,w\in W(\C_p^\flat)\otimes\mathcal E_S$ with $\pr(x)=\pr(w)=p^{e_1}(1\otimes c)$ and
$x',w'\in W(\C_p^\flat)\otimes\mathcal E_{S'}$ with $\pr(x')=\pr(w')=p^{e_2}(1\otimes c')$. Suppose that for every $h\in\Gamma'$ the move of the
second side by $hx'-x'$ with $x$ at rest is $s$-safe, and that there is a safe path from $(\varphi x,\varphi x')$ to $(x,x')$ through
$(w,w')$. Then for every $N\ge e_1+e_2+s$ the cup product of $\alpha(c)$ and $p^N\alpha'(c')$ under $P$ is the coboundary of a continuous
cochain on $G_K$.
\end{lemma}
\begin{proof}
Write $X,W,X',W'$ for the images under $\mathrm{fst}$ of $x,w,x',w'$, and $\beta(V,V')=p^s\langle\!\langle V,V'\rangle\!\rangle$; $\beta$ is
$W(\C_p^\flat)$-bilinear and commutes with $G_K$ and $\varphi$, and $\varphi$ commutes with $G_K$. The elements $a_g$, $a'_g$ of
\eqref{p7:gf:walk:fst} are fixed by $\varphi$. By \cref{p7:gf:walk:asw}(a) choose $y\in\mathbf M$ with
$\varphi y-y=\beta(W,\varphi X'-W')+\beta(X,W'-X')$, and for $g\in\Gamma'$ put
\[
f(g)=\beta(a_g,gX')-\beta(X,gX'-X')-\beta(X,a'_g)+(gy-y).
\]
\emph{Step 1: $\varphi f(g)-f(g)\in\mathbf S$.} By \eqref{p7:gf:walk:fst} and $\pr(\varphi x')=\pr(w')$, the four moves of the safe path give,
for $g\in\Gamma'$, the elements of $\mathbf S$
\[
T_1=\beta(gW-W+a_g,\,g(\varphi X'-W')),\quad T_2=\beta(\varphi X-W,\,g\varphi X'-\varphi X'+a'_g),
\]
\[
T_3=\beta(W-X,\,gW'-W'+a'_g),\quad T_4=\beta(gX-X+a_g,\,g(W'-X')).
\]
Expanding, and using $(g-1)(\varphi y-y)=\beta(gW,g(\varphi X'-W'))-\beta(W,\varphi X'-W')+\beta(gX,g(W'-X'))-\beta(X,W'-X')$, one finds
\begin{equation*}
    \begin{aligned}
\varphi f(g)-f(g) &= \beta(a_g,g(\varphi X'-X'))-\bigl[\beta(\varphi X,g\varphi X'-\varphi X')-\beta(X,gX'-X')\bigr]\\
&\qquad-\beta(\varphi X-X,a'_g)+(g-1)(\varphi y-y)\\
&=T_1-T_2-T_3+T_4 .
    \end{aligned}
\end{equation*}
(Comparing the two sides term by term: the terms with $a_g$ are $\beta(a_g,g(\varphi X'-W'))+\beta(a_g,g(W'-X'))$; those with $a'_g$ are
$-\beta(\varphi X,a'_g)+\beta(W,a'_g)-\beta(W,a'_g)+\beta(X,a'_g)$; the terms with first argument $W$ in $-T_1-T_2-T_3$ add up to
$-\beta(W,\varphi X'-W')$; those with first argument $X$ in $-T_3+T_4$ add up to $\beta(X,gX'-X')-\beta(X,W'-X')$; the remaining terms
$\beta(gW,g(\varphi X'-W'))$, $-\beta(\varphi X,g\varphi X'-\varphi X')$, $\beta(gX,g(W'-X'))$ occur on both sides.) By
\cref{p7:gf:walk:asw}(d) the sum lies in $\mathbf S$.
\emph{Step 2.} By \cref{p7:gf:walk:asw}(b),(c) there is a unique $\kappa(g)\in\Z/p^m(1)$ with $f(g)-1\otimes\kappa(g)\in\mathbf S$.
\emph{Step 3: the cup product on $\Gamma'$.} For $g,h\in\Gamma'$ put $T=\beta\bigl(\mathrm{fst}(gx-x),\mathrm{fst}(g(hx'-x'))\bigr)\in\mathbf S$
(hypothesis on $hx'-x'$). By \eqref{p7:gf:walk:fst}, $\mathrm{fst}(gx-x)=gX-X+a_g$ and $\mathrm{fst}(g(hx'-x'))=g(hX'-X')+ga'_h$. Using
$a_{gh}=a_g+ga_h$, $a'_{gh}=a'_g+ga'_h$ and $\beta(gV,gV')=g\beta(V,V')$, a direct expansion gives
\[
gf(h)-f(gh)+f(g)=-\beta(a_g,g(hX'-X'))-\beta(gX-X,ga'_h)-\beta(gX-X,g(hX'-X')),
\]
so $T+gf(h)-f(gh)+f(g)=\beta(a_g,ga'_h)=1\otimes p^{e_1+e_2+s}\langle\alpha(c)(g),g\,\alpha'(c')(h)\rangle$. Replacing $f$ by $1\otimes\kappa$ changes
the left side by an element of $\mathbf S$ (\cref{p7:gf:walk:asw}(d)); so $1\otimes\bigl(p^{e_1+e_2+s}\langle\alpha(c)(g),g\alpha'(c')(h)\rangle-
(g\kappa(h)-\kappa(gh)+\kappa(g))\bigr)\in\mathbf S$, and \cref{p7:gf:walk:asw}(c) gives
\[
p^{e_1+e_2+s}\langle\alpha(c)(g),g\,\alpha'(c')(h)\rangle=g\kappa(h)-\kappa(gh)+\kappa(g)\qquad(g,h\in\Gamma').
\]
\emph{Step 4: continuity.} As $\alpha(c)$, $\alpha'(c')$ are continuous and vanish at $1$, there is an open $H_1\subseteq\Gamma'$ on which they take
values in $p^mY$, $p^mY'$; for $h\in H_1$, $a_h$ and $a'_h$ pair to $0$ in $\mathbf M$, so $f(h)=-\beta(X,hX'-X')+(hy-y)$. Write
$X'=\sum_jb_j\otimes y'_j$; for $h$ in an open subgroup, $hy'_j-y'_j\in p^mY'$, and then $\beta(X,hX'-X')=\sum_j(h(b_j)-b_j)\beta(X,1\otimes y'_j)$.
By \cref{p7:gf:walk:asw}(e) there is an open $H\subseteq H_1$ on which this and $hy-y$ lie in $\mathbf S$; then $f(h)\in\mathbf S$, so $\kappa(h)=0$
for $h\in H$ (Step 2 and \cref{p7:gf:walk:asw}(c)). For $g\in\Gamma'$, $h\in H$ the identity of Step 3 reads $0=-\kappa(gh)+\kappa(g)$; so $\kappa$
is constant on the cosets $gH$, hence continuous.
\emph{Conclusion.} Let $N\ge e_1+e_2+s$ and $r=p^{N-e_1-e_2-s}$. On $\Gamma'$ the cup product of $\alpha(c)$ and $p^N\alpha'(c')$ is the coboundary of
the continuous cochain $r\kappa$; it is a continuous $2$-cocycle on $G_K$ (cup product of two continuous $1$-cocycles with values in discrete
modules). \Cref{p7:gf:walk:h2} concludes.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Letters]\label{p7:gf:walk:letters}
\textup{(a)} If $v\in W(\C_p^\flat)\otimes\mathcal E_S$ lies at the letter $i$ and $v'\in W(\C_p^\flat)\otimes\mathcal E_{S'}$ at the letter $j\ne i$, then
$\langle\!\langle\mathrm{fst}\,v,\mathrm{fst}\,v'\rangle\!\rangle=0$.
\textup{(b)} If for every letter $i$, $v_i,v'_i$ lie at $i$ and $(v_i,v'_i)$ is $s$-safe, then $(\sum_iv_i,\sum_iv'_i)$ is $s$-safe. Hence, if
$v_i,q'_i$ (resp.\ $q_i,v'_i$) lie at $i$ and each move of the first side by $v_i$ with $q'_i$ at rest (resp.\ of the second side by
$v'_i$ with $q_i$ at rest) is $s$-safe, then so is the move by $\sum_iv_i$ with $\sum_iq'_i$ at rest (resp.\ by $\sum_iv'_i$ with
$\sum_iq_i$ at rest).
\end{lemma}
\begin{proof}
(a) $\mathrm{fst}$ is $\cO$-linear, so it commutes with $P_i$. As $\psi$ is $\cO$-bilinear, $\langle\zeta y,y'\rangle=\phi(\zeta\psi(y,y'))=
\langle y,\zeta y'\rangle$; extending, $\langle\!\langle(1\otimes\zeta)V,V'\rangle\!\rangle=\langle\!\langle V,(1\otimes\zeta)V'\rangle\!\rangle$. On
the letter-$i$ part $1\otimes\zeta$ acts as $[i]$, so $([i]-[j])\langle\!\langle\mathrm{fst}\,v,\mathrm{fst}\,v'\rangle\!\rangle=0$, and
$[i]-[j]\in W$ is a unit (its residue $i-j$ is non-zero). (b) The pairing of the sums is $\sum_i\langle\!\langle\mathrm{fst}\,v_i,\mathrm{fst}\,
v'_i\rangle\!\rangle$ by (a), and $\mathbf S$ is additive. Elements of $\Gamma'$ fix $W$ and so commute with every $P_i$; hence $gq'_i-q'_i$
and $gv'_i$ again lie at $i$.
\end{proof}

\subsubsection*{Orders, points and depth}
\begin{definition}[Orders]\label{p7:gf:walk:defs}
Let $T$ be a lattice crystalline over $\Gamma'$ with a finite set $U_i(T)\subset\Z$ for each letter $i$ (its \emph{letter jump sets}). Let
$\Pi\subset A_{\inf}$ be the multiplicative monoid generated by the $\varphi^b(E)$, $b\ge0$.
\begin{itemize}
\item $M^{\rm loc}(T)=\{x\in W(\C_p^\flat)\otimes T:\ Fx\in M(T)\text{ for some }F\in\Pi\}$, and $N^{\rm loc}(T)$ the set of $x\in M^{\rm loc}(T)$ with
$\lambda(x)\in\mathcal K_0$ for every form $\lambda$.
\item A form $\lambda$ is \emph{of type $u$ at the letter $j$} if $\lambda(P_j(1\otimes y))\in t^{-u}B^+_{\rm dR}$ for all $y\in T$.
\item An \emph{order function} is a map $o\colon\Z_{\ge0}\times\Z\to\Z$. For a letter $i$, $M^{\rm loc}_i(T;o)$ is the set of $x\in M^{\rm loc}(T)$
lying at $i$ such that for all $a\ge0$, $u\in U_{i_a}(T)$ and forms $\lambda$ of type $u$ at $i_a$: $\lambda(\varphi^{-a}x)\in t^{o(a,u)}B^+_{\rm dR}$.
We say that $x$ \emph{has orders $o$ at $i$}.
\end{itemize}
For a side $S$ (lattices $Y$ and $\mathcal E_S$ both with the letter jump sets $U^S_i$), $c\in C$, a letter $i$, $e\ge0$ and order
functions $o,d$:
\begin{itemize}
\item $K_S(i;o)=\{w\in M^{\rm loc}_i(\mathcal E_S;o):\pr(w)=0\}$ (vectors \emph{over $0$} with orders $o$);
\item $\mathrm{Pt}_S(c,i,e;o,d)$ is the set of $x\in N^{\rm loc}(\mathcal E_S)\cap M^{\rm loc}_i(\mathcal E_S;o)$ with $\pr(x)=p^ec^{(i)}$
($c^{(i)}=P_i(1\otimes c)$) and $gx-x\in M^{\rm loc}_i(\mathcal E_S;d)$ for all $g\in\Gamma'$: the \emph{points over $p^ec$ at $i$ with orders $o$
and depth $d$}.
\end{itemize}
With $[\cdot]$ the Iverson bracket, $t\in\Z$ (in $R_t$; elsewhere $t\ge0$) and $\eta,l,h\ge0$ integers, define the order functions
\[
R_t(a,u)=t[a=0]-u,\qquad \mathrm{std}_l(a,u)=[a\ge l](-u),\qquad (\mathrm{Sh}_{l,n}o)(a,u)=\begin{cases}n&a<l\\ o(a-l,u)&a\ge l\end{cases},
\]
\[
\mathrm{imp}(o,d)(a,u)=\begin{cases}d(a,u)&o(a,u)>0\\ \min(d(a,u),0)&o(a,u)\le0\end{cases},\qquad
\mathrm{sd}_{t,\eta,l}(a,u)=-u+t[a=0]+\eta[a<l],
\]
\begin{equation*}
    \begin{aligned}
\mathrm{pd}_{t,\eta,l,h} &=\mathrm{sd}_{t,\eta,l}+h[a=l],\qquad \mathrm{st}_{\eta,l}(a,u)=\max\bigl(\mathrm{std}_l(a,u),\,-u-\eta[a<l]\bigr),\\
\mathrm{rb}_{l,t}(a,s) &=\begin{cases}1&a<l\\ t[a=l]-s&a\ge l.\end{cases}
    \end{aligned}
\end{equation*}
\emph{Standard points} are $\mathrm{St}_S(c,i,e;t,\eta,l)=\mathrm{Pt}_S(c,i,e;R_{-\eta},\mathrm{sd}_{t,\eta,l})$ and \emph{stops} are
$\mathrm{Stop}_S(c,i,e;\eta,l)=\mathrm{Pt}_S(c,i,e;\mathrm{st}_{\eta,l},\mathrm{st}_{\eta,l})$. The letter jump sets of the other lattices are:
$U^{S'}_i$ for $Y'$, $\mathcal E_{S'}$; $U^S_i+U^{S'}_i$ for $Y\otimes_\cO Y'$; $U^\vee_i=\{0\}\cup\{-v-1:v\in U^S_i+U^{S'}_i\}$ for
$(Y\otimes Y')^\vee(1)$ and $\mathcal E_{S^\vee}$; and $\{-1\}$ for $\cO(1)$.
\end{definition}
In each case $U_i(T)$ contains every jump of $T$ at every $\gamma$ over $i$: for $\mathcal E_S$ by \cref{p7:gf:kill-values}(b), for tensor
products because the jumps of $Y\otimes Y'$ at $\gamma$ are the sums of jumps, and for $(\cdot)^\vee(1)$ and $\cO(1)$ by \cref{def:p7l-jumps}.

\begin{lemma}[\GeometryTag{HOD}\enspace Elementary properties]\label{p7:gf:walk:basic}
Let $T$ be as in \cref{p7:gf:walk:defs}, $i$ a letter.
\textup{(a)} $M^{\rm loc}(T)$ and $M^{\rm loc}_i(T;o)$ are $A_{\inf}$-modules; $M^{\rm loc}_i(T;o)\subseteq M^{\rm loc}_i(T;o')$ if $o'\le o$ on all
$(a,u)$ with $u\in U_{i_a}(T)$; $M(T)\subseteq M^{\rm loc}(T)$; every element $y$ of $M^{\rm loc}(T)$ satisfies $sy\in A_{\inf}\otimes T$ for some
non-zero $s\in A_{\inf}$.
\textup{(b)} For $g\in\Gamma'$: $g(\Pi)\subseteq\Pi\cdot A_{\inf}^\times$, $gM^{\rm loc}(T)\subseteq M^{\rm loc}(T)$, $gM^{\rm loc}_i(T;o)\subseteq M^{\rm loc}_i(T;o)$; and
$\lambda(gy)=g\lambda(y)$ for every form $\lambda$ and $y\in M^{\rm loc}(T)$.
\textup{(c)} If $x\in M^{\rm loc}_i(T;o)$ then $gx-x\in M^{\rm loc}_i(T;o)$ for $g\in\Gamma'$. If $x\in\mathrm{Pt}_S(c,i,e;o_1,d_1)$ and
$w\in\mathrm{Pt}_S(c,i,e;o_2,d_2)$, then $x-w\in K_S(i;\min(o_1,o_2))$; if $o\le o'$ and $d\le d'$ at the jumps, $\mathrm{Pt}_S(c,i,e;o',d')
\subseteq\mathrm{Pt}_S(c,i,e;o,d)$; a point $q\in\mathrm{Pt}_S(c,i,e;o,d)$ with $o\ge\mathrm{st}_{\eta,l}$ at the jumps is a stop.
\end{lemma}
\begin{proof}
(a) If $F_1x,F_2y\in M(T)$ then $F_1F_2(x+y)\in M(T)$; for $b\in A_{\inf}$, $\lambda(\varphi^{-a}(bx))=\varphi^{-a}(b)\lambda(\varphi^{-a}x)$ with
$\varphi^{-a}(b)\in A_{\inf}\subset B^+_{\rm dR}$ (B1), (B2). Monotonicity is clear. If $Fy\in M(T)$, some $\tau^nFy\in A_{\inf}\otimes T$, and
$\tau^nF\ne0$ ($A_{\inf}$ is a domain).
(b) Let $g\in\Gamma'$. As in \cref{p7:gf:kill-chart}(b): $g$ fixes $W$ and $\pi=\theta(z)$, so $g(\pi^{1/p^n})=\zeta_{p^n}^{c_n}\pi^{1/p^n}$ with compatible
$c_n$, i.e.\ $g(\pi^\flat)=\varepsilon^c\pi^\flat$ for some $c\in\Z_p$, and $g(z)=[\varepsilon]^cz$ with $[\varepsilon]^c=(1+\mu)^c$ (both sides are
continuous in $c$ and agree for $c\in\Z_{\ge0}$). For $s=\sum w_kz^k\in\mathfrak S$, $g(s)-s=\sum_kw_k\bigl((1+\mu)^{ck}-1\bigr)z^k\in z\mu A_{\inf}
=z\tau E\,A_{\inf}$ (\cref{p7:gf:kill-chart}(a)). In particular $g(E)=E\omega_g$ with $\omega_g-1\in z\tau A_{\inf}$, and $\omega_g$ is a unit (B9).
Then $g(\varphi^b(E))=\varphi^b(E)\varphi^b(\omega_g)$, so $g(F)=F\omega$ with $\omega\in A_{\inf}^\times$ for $F\in\Pi$. Next, $gM(T)\subseteq M(T)$ by
(K4), so if $Fx\in M(T)$ then $F\,gx=\omega^{-1}g(F)g(x)=\omega^{-1}g(Fx)\in M(T)$. For a form $\lambda$ put $\lambda^g(y)=g^{-1}\lambda(gy)$; as in the proof of (K4) it is a form, and if $\lambda$ is
of type $u$ at $j$ so is $\lambda^g$: $\lambda^g(P_j(1\otimes y))=g^{-1}\lambda(P_j(1\otimes gy))\in g^{-1}(t^{-u}B^+_{\rm dR})=t^{-u}B^+_{\rm dR}$ ($g$
commutes with $P_j$, and $g(t)=\chi(g)t$, (B8)). Since $g$ commutes with $\varphi$, $\lambda(\varphi^{-a}gx)=g\bigl(\lambda^g(\varphi^{-a}x)\bigr)\in
t^{o(a,u)}B^+_{\rm dR}$ for $x\in M^{\rm loc}_i(T;o)$; and $gx$ lies at $i$. Finally, for $y$ with $sy\in A_{\inf}\otimes T$, $s\ne0$:
$\lambda(g(sy))=g\lambda(sy)$ by equivariance on $1\otimes T$ and $A_{\inf}$-linearity, so $g(s)\lambda(gy)=g(s)g(\lambda(y))$ and $g(s)\ne0$ in the field
$B_{\rm dR}$.
(c) The first claim is (a) and (b). For points, $\pr(x-w)=0$ and $x,w\in M^{\rm loc}_i(\mathcal E_S;\min(o_1,o_2))$ by monotonicity. The inclusion of
point sets is monotonicity. For a stop, $q\in M^{\rm loc}_i(\mathcal E_S;\mathrm{st}_{\eta,l})$ and then $gq-q$ has the same orders by the first claim.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Galois action on $N^{\rm loc}$]\label{p7:gf:walk:galois}
We use \textup{(Z1')}: $\gamma(\sigma)-\sigma\in z\tau B^+$ for every $\sigma\in S_B$ and every $\gamma\in G_{\Q_p}$ fixing $W$ and $\theta(z)$
\textup{(}this is (Z1) of \cref{p7:gf:kill-galois} for all such $\gamma$\textup{)}, and \textup{(Z2)} stated after \cref{p7:gf:kill-galois}. Both are
proved in \cref{p7:gf:Zfacts} ((a), second sentence; (b), second sentence). Let $T$ be crystalline over $\Gamma'$, $x\in N^{\rm loc}(T)$ and $g\in\Gamma'$. Then
$(z\tau)^{-1}(gx-x)\in M^{\rm loc}(T)$ \textup{(}$z\tau$ is a unit of $W(\C_p^\flat)$, (B7)\textup{)}. Consequently, for a side $S$ and
$x\in\mathrm{Pt}_S(c,i,e;o,d)$, $(z\tau)^{-1}(gx-x)\in K_S(i;d)$.
\end{lemma}
\begin{proof}
Let $F\in\Pi$ with $y:=Fx\in M(T)$. For a form $\lambda$, $\lambda(y)=F\lambda(x)\in\mathcal K_0$ ($F\in\mathfrak S$), so $y\in N(T)$.
\emph{Step 1: $gy-y\in z\tau M(T)$.} This is the proof of \cref{p7:gf:kill-galois}(a) with $\gamma_1$ replaced by $g$: $gy-y\in M(T)$ by (K4); for a
crystalline form $\lambda$, $\sigma=E^h\lambda(y)\in S_B$ by (K6) ($h=h(T)$), $\lambda(gy)=g\lambda(y)$ (\cref{p7:gf:walk:basic}(b)) and $g(E)=E\omega_g$,
so $E^h\lambda(gy-y)=(\omega_g^{-h}-1)g(\sigma)+(g\sigma-\sigma)\in z\tau B^+$ by \cref{p7:gf:walk:basic}(b) and (Z1'). (K5), first sentence, with
$d=z\tau$ (its hypothesis is (Z2)) gives $gy-y\in z\tau M(T)$.
\emph{Step 2.} $g(F)=F\omega_F$ with $\omega_F-1\in z\tau A_{\inf}$: for $F=\varphi^b(E)$, $\omega_F=\varphi^b(\omega_g)$ and
$\varphi^b(\omega_g)-1\in\varphi^b(z\tau)A_{\inf}\subseteq z\tau A_{\inf}$, because $\varphi(z)=z^p$ and $\tau\mid\varphi(\tau)=\mu=\tau\xi$, so
$\tau\mid\varphi^b(\tau)$; products of such $\omega$ are again $\equiv1$ modulo $z\tau$.
\emph{Step 3.} $F(gx-x)=(gy-y)-(\omega_F-1)F\,gx$, and $F\,gx=\omega_F^{-1}g(y)\in M(T)$ by (K4). Writing $gy-y=z\tau m$ and $\omega_F-1=z\tau w'$:
$F\cdot(z\tau)^{-1}(gx-x)=m-w'F\,gx\in M(T)$. For the consequence: $(z\tau)^{-1}(gx-x)$ lies at $i$ ($P_i$ is $A_{\inf}$-linear and commutes with
$g$), $\pr$ of it is $(z\tau)^{-1}p^e(gc^{(i)}-c^{(i)})=0$ ($g$ fixes $c^{(i)}$), and its orders are those of $gx-x$ because
$\varphi^{-a}(z\tau)$ is a unit of $B^+_{\rm dR}$ ($\theta(\varphi^{-a}(z))=\pi^{1/p^a}\ne0$, $\theta(\varphi^{-a}(\tau))=\zeta_{p^{a+1}}-1\ne0$, (B2)).
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Frobenius]\label{p7:gf:walk:frob}
\textup{(a)} $\varphi(M^{\rm loc}(T))\subseteq M^{\rm loc}(T)$ and $\varphi(N^{\rm loc}(T))\subseteq N^{\rm loc}(T)$.
\textup{(b)} If $x\in M^{\rm loc}(T)$ and $n\ge1$, then $\lambda(\varphi^nx)\in B^+_{\rm dR}$ for every form $\lambda$.
\textup{(c)} For $l\ge0$: $\varphi^l\,\mathrm{Pt}_S(c,i_l,e;o,d)\subseteq\mathrm{Pt}_S(c,i,e;\mathrm{Sh}_{l,0}o,\mathrm{Sh}_{l,1}d)$.
\end{lemma}
\begin{proof}
(b) Let $Fx\in M(T)$, $F\in\Pi$. Then $\lambda(\varphi^n(Fx))\in B^+_{\rm dR}$ (definition of $M(T)$), and $\varphi^n(F)$ is a product of
$\varphi^{b}(E)$ with $b\ge n\ge1$, which are units of $B^+_{\rm dR}$ (\cref{p7:gf:frame-inputs}: $\theta(\varphi^b(E))\ne0$; (B2)). So
$\lambda(\varphi^nx)=\varphi^n(F)^{-1}\lambda(\varphi^n(Fx))\in B^+_{\rm dR}$.
(a) Let $F\in\Pi$ with $Fx\in M(T)$, and $h=h(T)$. Write $Fx=\sum_ia_in_i$ with $a_i\in A_{\inf}$ (\cref{p7:gf:span}(b)); then
$E^h\varphi(Fx)=\sum_i\varphi(a_i)\,E^h\varphi(n_i)$, and $E^h\varphi(n_i)\in N(T)\subseteq M(T)$ by (K3), as $n_i\in N(T)$ by \cref{p7:gf:span}(a). Hence $E^h\varphi(F)\cdot\varphi(x)
\in M(T)$ with $E^h\varphi(F)\in\Pi$, i.e.\ $\varphi(x)\in M^{\rm loc}(T)$. If moreover $x\in N^{\rm loc}(T)$, then $Fx\in N(T)$ (as $\lambda(Fx)=F\lambda(x)\in
\mathcal K_0$), so $E^h\varphi(Fx)\in N(T)$ by (K3), and $\lambda(\varphi x)=(E^h\varphi(F))^{-1}\lambda(E^h\varphi(Fx))\in\mathcal K_0$, the element
$E^h\varphi(F)\in\mathfrak S$ being non-zero in the field $\mathcal K_0$.
(c) Let $x\in\mathrm{Pt}_S(c,i_l,e;o,d)$. By (a), $\varphi^lx\in N^{\rm loc}(\mathcal E_S)$; it lies at $i$; $\pr(\varphi^lx)=p^e\varphi^l(c^{(i_l)})=p^ec^{(i)}$.
Orders at level $a\ge l$: $\lambda(\varphi^{-a}\varphi^lx)=\lambda(\varphi^{-(a-l)}x)$, and $i_a=(i_l)_{a-l}$, so the bound is $o(a-l,u)$; the same for
$g\varphi^lx-\varphi^lx=\varphi^l(gx-x)$ with $d(a-l,u)$. Levels $a<l$: $\lambda(\varphi^{l-a}x)\in B^+_{\rm dR}$ by (b), the order $0$; and by
\cref{p7:gf:walk:galois}, $gx-x=z\tau v$ with $v\in M^{\rm loc}(\mathcal E_S)$, so $\lambda(\varphi^{l-a}(gx-x))=\varphi^{l-a}(z\tau)\lambda(\varphi^{l-a}v)$
with $\lambda(\varphi^{l-a}v)\in B^+_{\rm dR}$ by (b) and $\varphi^{l-a}(\tau)=\varphi^{l-a-1}(\mu)\in\ker\theta\subseteq\mathrm{Fil}^1$ (B2): the order $1$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Improved orders; the gap rule]\label{p7:gf:walk:improve}
\textup{(a)} Let $x\in M^{\rm loc}_i(T;o)$ with $gx-x\in M^{\rm loc}_i(T;d)$ for all $g\in\Gamma'$. Then $x\in M^{\rm loc}_i(T;\mathrm{imp}(o,d))$.
\textup{(b)} Let $t,h_0\ge0$, and suppose no element of $U_i(T)$ lies in $[-t,-h_0)$. If $x\in M^{\rm loc}_i(T;o)$ with $o\ge R_{-t}$, and
$gx-x\in M^{\rm loc}_i(T;d)$ for all $g\in\Gamma'$ with $d\ge R_0$ (inequalities at the jumps $u\in U_{i_a}(T)$), then $x\in M^{\rm loc}_i(T;R_{-h_0})$.
Hence $\mathrm{Pt}_S(c,i,e;o,d)\subseteq\mathrm{Pt}_S(c,i,e;R_{-h_0},d)$ under these conditions on $o$, $d$ and $U^S_i$.
\end{lemma}
\begin{proof}
(a) Fix $a$, $u\in U_{i_a}(T)$, a form $\lambda$ of type $u$ at $i_a$, and put $v=\lambda(\varphi^{-a}x)\in t^{o(a,u)}B^+_{\rm dR}$. As $\varphi^{-a}x$ is
multiplied into $A_{\inf}\otimes T$ by a non-zero element (\cref{p7:gf:walk:basic}(a), $\varphi^{-a}$ preserving $A_{\inf}\otimes T$), the argument of
\cref{p7:gf:walk:basic}(b) gives $gv-v=\lambda(\varphi^{-a}(gx-x))\in t^{d(a,u)}B^+_{\rm dR}$ for $g\in\Gamma'$. \emph{Climbing:} if $v\in t^nB^+_{\rm dR}$,
$n\ne0$, and $gv-v\in t^{n+1}B^+_{\rm dR}$ for all $g\in\Gamma'$, then $v\in t^{n+1}B^+_{\rm dR}$. Indeed $v=t^nw$, $g(v)=\chi(g)^nt^ng(w)$ (B8), so
$\theta(w)\in\C_p$ satisfies $\chi(g)^ng(\theta(w))=\theta(w)$, i.e.\ is fixed by $\Gamma'$ in $\C_p(n)$, hence is $0$ by (B13), and $w\in\ker\theta=
tB^+_{\rm dR}$ (B2). If $o(a,u)>0$, climbing from $n=o(a,u)$ while $n<d(a,u)$ (all these $n$ are positive) gives $v\in t^{d(a,u)}B^+_{\rm dR}$ when
$d(a,u)>o(a,u)$, and $v\in t^{o(a,u)}\subseteq t^{d(a,u)}$ otherwise. If $o(a,u)\le0$, climbing while $n<\min(d(a,u),0)$ (all negative) gives
$v\in t^{\min(d(a,u),0)}B^+_{\rm dR}$. In both cases $v\in t^{\mathrm{imp}(o,d)(a,u)}B^+_{\rm dR}$.
(b) By monotonicity we may take $o=R_{-t}$, $d=R_0$. By (a) it suffices that $\mathrm{imp}(R_{-t},R_0)(a,u)\ge R_{-h_0}(a,u)$. For $a>0$ both $R$'s equal
$-u$ and $\mathrm{imp}=-u$ in both cases of its definition. For $a=0$: if $u<-t$, then $R_{-t}(0,u)=-t-u>0$ and $\mathrm{imp}=-u\ge-h_0-u$; otherwise
$u\ge-h_0$ by hypothesis and $\mathrm{imp}\ge\min(-u,0)\ge-h_0-u$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Points from killed cokernels]\label{p7:gf:walk:start}
If $p^\kappa E^s$ kills the cokernel of the side $S$ at the letter $i$, then $\mathrm{Pt}_S(c,i,\kappa;R_{-s},R_{-s})\ne\emptyset$ for every $c\in C$.
\end{lemma}
\begin{proof}
$p^\kappa E^s\in\mathfrak S\cap J_0(i)$. By \cref{p7:gf:kill-lift} ($l=0$, $r=0$) there is $x_c\in P_iN(\mathcal E_S)$ with $\pr(x_c)=p^\kappa E^sc^{(i)}$.
Put $x=E^{-s}x_c$ ($E$ is a unit of $W(\C_p^\flat)$, (B7)). Then $\pr(x)=p^\kappa c^{(i)}$, $x$ lies at $i$, $E^sx\in M(\mathcal E_S)$, and
$\lambda(x)=E^{-s}\lambda(x_c)\in\mathcal K_0$; so $x\in N^{\rm loc}(\mathcal E_S)$. \emph{Orders.} Some $\tau^nx_c$ lies in $A_{\inf}\otimes\mathcal E_S$
and at $i$, hence in the $A_{\inf}$-span of the $P_i(1\otimes y)$; applying $\varphi^{-a}$ (with $\varphi^{-a}P_i=P_{i_a}\varphi^{-a}$), $\varphi^{-a}(\tau)^n
\varphi^{-a}(x_c)$ lies in the $A_{\inf}$-span of the $P_{i_a}(1\otimes y)$, so $\lambda(\varphi^{-a}x_c)\in t^{-u}B^+_{\rm dR}$ for $\lambda$ of type $u$ at
$i_a$, as $\theta(\varphi^{-a}\tau)=\zeta_{p^{a+1}}-1\ne0$. For $a\ge1$, $\varphi^{-a}(E)$ is a unit of $B^+_{\rm dR}$: $\theta(\varphi^{-a}(E))=
\pi^{e/p^a}\theta(\varphi^{-a}A)+p$ with $v_p(\pi^{e/p^a})=1/p^a<1$ and $\theta(\varphi^{-a}A)$ a unit of $\cO_{\C_p}$
($A\in\mathfrak S^\times$). For $a=0$, $E=u^{-1}\xi$ with $u\in A_{\inf}^\times$
(\cref{p7:gf:kill-chart}(a)) and $\xi$ is a uniformiser of $B^+_{\rm dR}$ (conventions before \cref{p7:gf:amax}, from
\cite[\S2.8, p.~539]{Fontaine1982}); so $E$ is a uniformiser. So $\lambda(\varphi^{-a}x)\in t^{R_{-s}(a,u)}B^+_{\rm dR}$. \emph{Depth.} By
\cref{p7:gf:walk:basic}(c), $gx-x$ has the orders $R_{-s}$.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace Four statements of the order calculus]\label{p7:gf:walk:inputs}
Let $T$, $A$, $L$, $C$ be lattices crystalline over $\Gamma'$ whose letter jump sets contain their jumps over each letter (as in
\cref{p7:gf:walk:defs}).
\textup{(D) (Depth lemma.)} Let $S$ be a side, $x\in\mathrm{Pt}_S(c,i,e;o,d)$, $d'$ an order function and $I\subset\Z_{\ge0}\times\Z$ a finite set containing every
$(a,n)$ with $d(a,u)\le n<d'(a,u)$ for some $u\in U^S_{i_a}$. If $e'\ge e+\sum_{(a,n)\in I}\bigl(v_p(n)+d_\pi+3a\bigr)$ \textup{(}$v_p(0):=0$\textup{)}, then
$\mathrm{Pt}_S(c,i,e';\mathrm{imp}(o,d'),d')\ne\emptyset$.
\textup{(Add) (Orders add.)} Let $b\colon A\times L\to C$ be $\cO$-bilinear and $G_K$-equivariant, $y\in M^{\rm loc}_i(A;o_A)$, $x\in M^{\rm loc}_i(L;o_L)$, and let
$o_C$ satisfy $o_C(a,v)\le o_A(a,u)+o_L(a,u')$ whenever $u\in U_{i_a}(A)$, $u'\in U_{i_a}(L)$, $v\in U_{i_a}(C)$ and $u+u'\le v$. Then the
$W(\C_p^\flat)$-bilinear extension $b(y,x)$ lies in $M^{\rm loc}_i(C;o_C)$.
\textup{(Std) (Standard orders.)} $M^{\rm loc}_i(T;\mathrm{std}_0)\subseteq M(T)$.
\textup{(Str) (Strictness.)} For a side $S$ and $y\in W(\C_p^\flat)\otimes Y$: if the image of $y$ in $W(\C_p^\flat)\otimes\mathcal E_S$ lies in
$M^{\rm loc}_i(\mathcal E_S;o)$, then $y\in M^{\rm loc}_i(Y;o)$.
\end{proposition}
\subsubsection*{Proof of \cref{p7:gf:walk:inputs}}
\par\medskip\noindent\textbf{Conventions for the proof.}\
We keep the notation of \cref{p7:gf:walk:defs} and of the proof of \cref{lem:p7l-killers}; letters are those of $K$, and only the following
properties of the projectors $P_j$ are used: they are $A_{\inf}$-linear, built from $W\otimes_{\Z_p}\cO$, commute with $\cO$-linear maps and with
$\Gamma'$, satisfy $\varphi^{-a}\circ P_i=P_{i_a}\circ\varphi^{-a}$, and map $1\otimes T$ into $A_{\inf}\otimes T$. These hold equally for the letters of
the residue field of the chart. For a lattice $T$ we write $e_1,\dots,e_r$ for a $\Z_p$-basis of $T$ and use (B1), (B2), (B4),
(B8) as in \cref{p7:gf:kill-values}. \emph{Inherited open items.} (Str), (Add) and (Std) use no clause of the frame theorem; (Str) uses $B_{\max}\subset
B_{\rm dR}$ (B5) and the $B_{\max}$-periods of crystalline cocycles (\cref{def:p7l-Zf}), whose agreement with the usual $B_{\rm cris}$-definition
is \cref{thm:p7g-bloch-kato}(a), and (Add), (Std) use (B5) and (B6) (\cref{p7:gf:bk-base}; (B6) is proved in \cref{p7:gf:bmax}(d)). (D) uses the
clauses (K1), (K2), (K3), (K7)(i) of \cref{p7:gf:frame} directly and (K4), (K5), (K6) through \cref{p7:gf:walk:basic,p7:gf:walk:galois}, and
through them input (F) of \cref{p7:gf:frame-inputs} (with Ax's theorem in \cref{p7:gf:F2-key}) and input (C3), proved from
\cref{p7:gf:bmax}; it also uses \cref{p7:gf:C2}(a),(b), proved. It uses (Z1'), (Z2) only through \cref{p7:gf:walk:galois,p7:gf:walk:frob}; these are proved
(\cref{p7:gf:Zfacts}(a),(b)), not open. Besides (B10)--(B13) we use two
further classical facts.

\textup{(B14)} \emph{(de Rham comparison.)} Let $L$ be a finite extension of $\Q_p$ and $V$ a finite-dimensional $\Q_p$-representation of $G_L$
that is de Rham, i.e.\ $\dim_LD_{\rm dR}(V)=\dim_{\Q_p}V$ with $D_{\rm dR}(V)=(B_{\rm dR}\otimes_{\Q_p}V)^{G_L}$
\cite[1.5.1, p.~124, and 3.7, pp.~141--142]{Fontaine1994}, filtered by $\mathrm{Fil}^iD_{\rm dR}(V)=(t^iB^+_{\rm dR}\otimes_{\Q_p}V)^{G_L}$
(Fontaine's standing hypotheses, \cite[\S3, p.~139]{Fontaine1994}, hold for $L$). Then the isomorphism $B_{\rm dR}\otimes_LD_{\rm dR}(V)\to B_{\rm dR}\otimes_{\Q_p}V$ (\cite[Prop.~1.4.2~ii), p.~123, and Prop.~3.6, p.~141]{Fontaine1994}) maps
$\mathrm{Fil}^0(B_{\rm dR}\otimes_LD_{\rm dR}(V))$ onto $B^+_{\rm dR}\otimes_{\Q_p}V$ \cite[Th\'eor\`eme~3.8~(i), p.~142]{Fontaine1994}
(``pour tout $i\in\Z$, l'image de $\mathrm{Fil}^i(B_{\rm dR}\otimes_KD_{\rm dR}(V))$ est $(\mathrm{Fil}^iB_{\rm dR})\otimes_{\Q_p}V$'', with $i=0$);
here, as usual, $\mathrm{Fil}^0$ of the tensor product of two filtered vector spaces is $\sum_j\mathrm{Fil}^j\otimes\mathrm{Fil}^{-j}$
(the tensor product of the category $\mathrm{Fil}_K$ of \cite[3.4, p.~140]{Fontaine1994}; the formula is written out, for filtered
$(\varphi,N)$-modules, in \cite[4.3.4, p.~149]{Fontaine1994}).
Fontaine states Th\'eor\`eme~3.8 as ``imm\'ediat'' given Th\'eor\`eme~1.5.2, with a pointer to Fontaine 1982 \S\S1, 3; we prove the case $i=0$ (which gives every $i$).
\emph{Proof of \textup{(B14)}.} Put $D=D_{\rm dR}(V)$, $d=\dim_{\Q_p}V$, $G=G_L$, $\mathrm{Fil}^jD=(t^jB^+_{\rm dR}\otimes_{\Q_p}V)^G$, and
$D^j_{\rm HT}=(\C_pt^j\otimes_{\Q_p}V)^G$. (a) The map $\mathrm{Fil}^jD\to\bigl((t^jB^+_{\rm dR}/t^{j+1}B^+_{\rm dR})\otimes V\bigr)^G=D^j_{\rm HT}$
has kernel $\mathrm{Fil}^{j+1}D$, so $\mathrm{gr}^jD\to D^j_{\rm HT}$ is injective. The filtration of $D$ is exhaustive and separated
($B_{\rm dR}=\bigcup_jt^{-j}B^+_{\rm dR}$, $\bigcap_jt^jB^+_{\rm dR}=0$), so $\sum_j\dim_L\mathrm{gr}^jD=\dim_LD=d$; and
$\sum_j\dim_LD^j_{\rm HT}=\dim_LD_{\rm HT}(V)\le d$ by \cite[Prop.~3.6, p.~141, and Prop.~1.4.2~i), p.~123]{Fontaine1994} ($B_{\rm HT}$ is
$G$-regular). Hence all these maps are isomorphisms, $\dim_LD_{\rm HT}(V)=d$, and by \cite[Prop.~1.4.2~ii), p.~123]{Fontaine1994}
$\alpha_{\rm HT}\colon B_{\rm HT}\otimes_LD_{\rm HT}(V)\to B_{\rm HT}\otimes_{\Q_p}V$ is an isomorphism; in degree $0$ it gives
$\bigoplus_j\C_pt^{-j}\otimes_LD^j_{\rm HT}\cong\C_p\otimes_{\Q_p}V$. (b) $\mathrm{Fil}^0(B_{\rm dR}\otimes_LD)=\sum_jt^{-j}B^+_{\rm dR}\otimes
\mathrm{Fil}^jD$ maps into $B^+_{\rm dR}\otimes V$, since $x\in\mathrm{Fil}^jD$ is $t^jy$ with $y\in B^+_{\rm dR}\otimes V$. For $b\in B^+_{\rm dR}$
and such $x=t^jy$, the image $by$ of $t^{-j}b\otimes x$ has class $\theta(b)\,\bar y=\theta(b)\,\alpha_{\rm HT}(t^{-j}\otimes\bar x)$ modulo
$t(B^+_{\rm dR}\otimes V)$, where $\bar x$ is the image of $x$ in $D^j_{\rm HT}$. So by (a) the image $N$ of $\mathrm{Fil}^0$ satisfies
$N+t(B^+_{\rm dR}\otimes V)=B^+_{\rm dR}\otimes V$. (c) $N$ is a $B^+_{\rm dR}$-submodule, $B^+_{\rm dR}$ is a discrete valuation ring with
uniformiser $t$ (B2), and $B^+_{\rm dR}\otimes V$ is finite free; so $N=B^+_{\rm dR}\otimes V$ by Nakayama's lemma. The case of any $i$ follows
by multiplying by $t^i$.

\textup{(B15)} \emph{(Constants.)} There is exactly one ring embedding $\overline{\Q}_p\to B^+_{\rm dR}$ whose composite with $\theta$ is
the inclusion $\overline{\Q}_p\subset\C_p$: by Hensel's lemma in the complete discrete valuation ring $B^+_{\rm dR}$ with residue field $\C_p$
(B2), each $x$ has exactly one lift that is a root of its minimal polynomial over $\Q_p$; by uniqueness it is $G_{\Q_p}$-equivariant. Write
$\iota$ for this embedding. (B4) for $\iota$ follows from \cite[Exp.~II, 1.5.7, p.~74]{FontaineExpII1994}: for $H$ open in $G_{\Q_p}$,
$(\mathrm{Fil}^i B_{\rm dR}/\mathrm{Fil}^{i+j}B_{\rm dR})^H$ is $\overline{\Q}_p^{\,H}$ if $i\le0<i+j$ and $0$ otherwise. Let $x\in B_{\rm dR}^H$, $x\in\mathrm{Fil}^{-k}$.
If $k\ge1$, the image of $x$ in $\mathrm{Fil}^{-k}/\mathrm{Fil}^0$ is $H$-invariant, hence $0$; so $x\in B^+_{\rm dR}$. Then $\theta(x)\in\C_p^H=\overline{\Q}_p^{\,H}$
(the case $i=0$, $j=1$), $y=\iota(\theta(x))$ is $H$-invariant, and $x-y\in\mathrm{Fil}^1$ is $H$-invariant, so its image in every
$\mathrm{Fil}^1/\mathrm{Fil}^j$ is $0$ and $x=y$ by (B8). Thus $B_{\rm dR}^H=\iota(\overline{\Q}_p^{\,H})$; Fontaine states the result as
``$(B^+_{\rm dR})^H=(B_{\rm dR})^H=\overline K^H$''. Moreover
$\C_p^{\Gamma'}=K'$ by \cite[\S3.3, Thm.~1, p.~176]{Tate1967} applied to the finite extension $K'=\overline K^{\Gamma'}$ (Fontaine recalls it, without
proof, as the degree-$0$ part of $(B_{\rm HT})^{H}=\overline K^{H}$ for $H=\Gamma'$, $B_{\rm HT}=\bigoplus_n\C_pt^n$,
\cite[\S3.5 and proof of 3.6, p.~141]{Fontaine1994}).

\begin{lemma}[\GeometryTag{HOD}\enspace Functionals]\label{p7:gf:wi:ext}
Every $\Z_p$-linear map $\ell\colon T\to B_{\rm dR}$ is $t\mapsto\lambda(1\otimes t)$ for some $A_{\inf}$-linear $\lambda\colon W(\C_p^\flat)\otimes_{\Z_p}T\to
B_{\rm dR}$. Any two such $\lambda$ agree on every $x$ with $sx\in A_{\inf}\otimes T$ for some non-zero $s\in A_{\inf}$. If $\ell$ is
$\Gamma'$-equivariant, every such $\lambda$ is a form.
\end{lemma}
\begin{proof}
The first sentence is \cref{p7:gf:forms}(b); we repeat the short argument because the second sentence uses it.
$A_{\inf}\subset B^+_{\rm dR}\subset B_{\rm dR}$ (B2) and $B_{\rm dR}$ is a field, so the fraction field $Q$ of the domain $A_{\inf}$ (B1) lies in
$B_{\rm dR}$. Localisation is exact, so $Q=A_{\inf}\otimes_{A_{\inf}}Q\to W(\C_p^\flat)\otimes_{A_{\inf}}Q$ is an injective map of $Q$-vector spaces;
choose a $Q$-linear retraction $\varrho_Q$ of it. Then $\iota(w)=\varrho_Q(w\otimes1)\in Q\subset B_{\rm dR}$ is $A_{\inf}$-linear on $W(\C_p^\flat)$
with $\iota(1)=1$, and $\lambda(\sum_jw_j\otimes e_j)=\sum_j\iota(w_j)\ell(e_j)$ works. If $sx=\sum_ja_j\otimes e_j$ with $a_j\in A_{\inf}$, then
$\lambda(x)=s^{-1}\sum_ja_j\ell(e_j)$ for every such $\lambda$. The last assertion is the definition of a form.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Invariants modulo $\mathrm{Fil}^n$]\label{p7:gf:wi:inv}
Let $y\in B_{\rm dR}$ and $n\in\Z$ with $gy-y\in t^nB^+_{\rm dR}$ for all $g\in\Gamma'$. Then $y-c\in t^nB^+_{\rm dR}$ for some $c\in K'$.
\end{lemma}
\begin{proof}
By (B8) $y\in t^mB^+_{\rm dR}$ for some $m$; if $m\ge n$ take $c=0$. Otherwise we raise $m$ by one, keeping the hypothesis, until $m=n$. If $m\ne0$,
write $y=t^mw$; then $g(y)=\chi(g)^mt^mg(w)$ (B8), so $\theta(w)$ satisfies $\chi(g)^mg(\theta(w))=\theta(w)$, i.e.\ it is a $\Gamma'$-invariant of
$\C_p(m)$, hence $0$ by (B13), and $y\in t^{m+1}B^+_{\rm dR}$ (B2). If $m=0$, then $\theta(y)\in\C_p^{\Gamma'}=K'$ (B15); with $c=\theta(y)\in K'\subset
B^+_{\rm dR}$ we have $\theta(y-c)=0$ (B15), so $y-c\in t\,B^+_{\rm dR}$, and $y-c$ satisfies the hypothesis because $g$ fixes $c$ (B15). The constant
step occurs at most once, so the final constant lies in $K'$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Forms extend to the extension]\label{p7:gf:wi:extend}
Let $S=(Y,C,\alpha)$ be a side, $\iota\colon W(\C_p^\flat)\otimes Y\to W(\C_p^\flat)\otimes\mathcal E_S$ the inclusion, and $\mu$ a form of $Y$ with
$\mu(1\otimes Y)\subseteq\mathcal W$ for a $B^+_{\rm dR}$-submodule $\mathcal W$ of $B_{\rm dR}$ of the form $t^vB^+_{\rm dR}$ or $B_{\rm dR}$. Then
there is a form $\nu$ of $\mathcal E_S$ with $\nu\circ\iota=\mu$ and $\nu(1\otimes\mathcal E_S)\subseteq\mathcal W$.
\end{lemma}
\begin{proof}
Write $\mathcal E_S=Y\oplus C$ with $g(y,c)=(gy+\alpha(c)(g),c)$. By \cref{def:p7l-Zf}, for $c\in C$ there is $v_c\in B_{\max}\otimes_{\Z_p}Y$ with
$1\otimes\alpha(c)(g)=gv_c-v_c$ for all $g\in G_K$. Let $\Lambda\colon B_{\max}\otimes_{\Z_p}Y\to B_{\rm dR}$ be the $B_{\max}$-linear map with
$\Lambda(b\otimes y)=b\,\mu(1\otimes y)$; it is $\Gamma'$-equivariant ($\mu$ is a form) and agrees with $\mu$ on $1\otimes Y$. Hence
$\mu(1\otimes\alpha(c)(g))=g\Lambda(v_c)-\Lambda(v_c)$ for $g\in\Gamma'$, and this lies in $\mathcal W$. If $\mathcal W=t^vB^+_{\rm dR}$,
\cref{p7:gf:wi:inv} gives $k_c\in K'$ with $\Lambda(v_c)-k_c\in\mathcal W$; if $\mathcal W=B_{\rm dR}$ put $k_c=0$. Then $f_0(c)=\Lambda(v_c)-k_c\in
\mathcal W$ and $\mu(1\otimes\alpha(c)(g))=gf_0(c)-f_0(c)$ for $g\in\Gamma'$ ($g$ fixes $k_c$, (B15)). Choose a $\Z_p$-basis $c_1,\dots,c_N$ of $C$ and let
$f\colon C\to\mathcal W$ be the $\Z_p$-linear map with $f(c_k)=f_0(c_k)$; as $\alpha$ is $\cO$-linear, both sides of $\mu(1\otimes\alpha(c)(g))=
gf(c)-f(c)$ are $\Z_p$-linear in $c$, so this holds for all $c\in C$. Extend $f$ to an $A_{\inf}$-linear $\tilde f$ on $W(\C_p^\flat)\otimes C$
(\cref{p7:gf:wi:ext}) and put $\nu(V,V')=\mu(V)+\tilde f(V')$ on $W(\C_p^\flat)\otimes\mathcal E_S=(W(\C_p^\flat)\otimes Y)\oplus(W(\C_p^\flat)\otimes C)$.
Then $\nu\circ\iota=\mu$, $\nu(1\otimes(y,c))=\mu(1\otimes y)+f(c)\in\mathcal W$, and for $g\in\Gamma'$
\[
\nu(1\otimes g(y,c))=\mu(1\otimes gy)+\mu(1\otimes\alpha(c)(g))+f(c)=g\mu(1\otimes y)+gf(c)=g\,\nu(1\otimes(y,c)).\qedhere
\]
\end{proof}

\begin{proof}[Proof of \textup{(Str)} in \cref{p7:gf:walk:inputs}]
Let $y\in W(\C_p^\flat)\otimes Y$ with $\iota(y)\in M^{\rm loc}_i(\mathcal E_S;o)$; recall that $Y$ and $\mathcal E_S$ carry the same letter jump sets
$U^S_j$. Let $\mathrm{fst}$ be the projection of $W(\C_p^\flat)\otimes\mathcal E_S$ onto $W(\C_p^\flat)\otimes Y$; it is $W(\C_p^\flat)$-linear,
$\mathrm{fst}\circ\iota=\mathrm{id}$, and $\iota$ commutes with $\varphi$, with $A_{\inf}$ and with the $P_j$ ($\iota$ is $\cO$-linear).
\emph{$y$ lies at $i$:} $\iota(P_iy)=P_i\iota(y)=\iota(y)$, and $\iota$ is injective.
\emph{$y\in M^{\rm loc}(Y)$:} let $F\in\Pi$ with $F\iota(y)\in M(\mathcal E_S)$. If $\tau^nF\iota(y)\in A_{\inf}\otimes\mathcal E_S$, then
$\tau^nFy=\mathrm{fst}(\tau^nF\iota(y))\in A_{\inf}\otimes Y$. For a form $\mu$ of $Y$ and $n\ge1$, let $\nu$ be the form of \cref{p7:gf:wi:extend}
with $\mathcal W=B_{\rm dR}$; then $\mu(\varphi^n(Fy))=\nu(\varphi^n(F\iota(y)))\in B^+_{\rm dR}$. So $Fy\in M(Y)$.
\emph{Orders:} let $a\ge0$, $j=i_a$, $u\in U^S_j$ and $\mu$ a form of $Y$ of type $u$ at $j$. The map $\mu'=\mu\circ P_j$ is a form ($P_j$ commutes
with $\Gamma'$ and maps $1\otimes Y$ into $A_{\inf}\otimes Y$, on which $\Gamma'$ acts through both factors and fixes $W$), and
$\mu'(1\otimes Y)\subseteq t^{-u}B^+_{\rm dR}$. Let $\nu$ be the form of \cref{p7:gf:wi:extend} for $\mu'$ and $\mathcal W=t^{-u}B^+_{\rm dR}$. As
$P_j(1\otimes\mathcal E_S)\subseteq A_{\inf}\otimes\mathcal E_S$, $\nu$ is of type $u$ at $j$. Since $\varphi^{-a}y$ lies at $j$,
\[
\mu(\varphi^{-a}y)=\mu(P_j\varphi^{-a}y)=\mu'(\varphi^{-a}y)=\nu(\iota(\varphi^{-a}y))=\nu(\varphi^{-a}\iota(y))\in t^{o(a,u)}B^+_{\rm dR},
\]
because $\iota(y)$ has orders $o$ at $i$ and $u\in U^S_j$. Hence $y\in M^{\rm loc}_i(Y;o)$.
\end{proof}
\begin{lemma}[\GeometryTag{HOD}\enspace Hodge expansion]\label{p7:gf:wi:hodge}
Let $T$ be a lattice crystalline over $\Gamma'$, of $\Z_p$-rank $r$, with $\Z_p$-basis $e_1,\dots,e_r$ and matrices $R(g)$ as in \cref{p7:gf:frame}.
There are integers $\kappa_1,\dots,\kappa_r$ and a matrix $H\in\GL_r(B_{\rm dR})$ with $H\,\mathrm{diag}(t^{-\kappa_1},\dots,t^{-\kappa_r})\in
\GL_r(B^+_{\rm dR})$ and $R(g)\,g(H)=H$ for $g\in\Gamma'$. For such $H$ let $\nu_1,\dots,\nu_r$ be forms with $\nu_m(1\otimes e_j)=(H^{-1})_{mj}$
\textup{(}\cref{p7:gf:wi:ext}\textup{)}, and for an $A_{\inf}$-linear $\mu\colon W(\C_p^\flat)\otimes T\to B_{\rm dR}$ put
$D_m(\mu)=\sum_j\mu(1\otimes e_j)H_{jm}$. Then:
\textup{(i)} $\nu_m(A_{\inf}\otimes T)\subseteq t^{-\kappa_m}B^+_{\rm dR}$; so $\nu_m$ is of type $\kappa_m$ at every letter;
\textup{(ii)} $\mu(x)=\sum_mD_m(\mu)\,\nu_m(x)$ for every $x$ with $sx\in A_{\inf}\otimes T$ for some non-zero $s\in A_{\inf}$;
\textup{(iii)} if $\mu(1\otimes T)\subseteq t^nB^+_{\rm dR}$, then $D_m(\mu)\in t^{n+\kappa_m}B^+_{\rm dR}$;
\textup{(iv)} if $g\in\Gamma'$ and $\mu_2(1\otimes gy)=g\mu_1(1\otimes y)$ for all $y\in T$, then $D_m(\mu_2)=gD_m(\mu_1)$; in particular $D_m(\mu)\in K'$
for every form $\mu$.
\end{lemma}
\begin{proof}
\emph{The matrix $H$.} Let $V=T\otimes_{\Z_p}\Q_p$, a representation of $\Gamma'=G_{K'}$. By (B6) there is $P\in\GL_r(B_{\max})$ with
$R(g)g(P)=P$; its columns, read in the basis $1\otimes e_j$, are $\Gamma'$-invariant elements of $B_{\rm dR}\otimes V$ ($B_{\max}\subset B_{\rm dR}$, (B5)),
linearly independent over $B_{\rm dR}$ as $\det P\ne0$. Conversely, $K'$-linearly independent elements of $D_{\rm dR}(V)$ are $B_{\rm dR}$-linearly
independent: a shortest non-trivial relation $\sum_kb_kd_k=0$ with some $b_{k_0}=1$ gives, after applying $g\in\Gamma'$ and subtracting, a shorter one,
so $g(b_k)=b_k$ for all $g$, and $b_k\in B_{\rm dR}^{\Gamma'}=K'$ (B4). Hence $\dim_{K'}D_{\rm dR}(V)=r$ and $V$ is de Rham. Choose a $K'$-basis
$d_1,\dots,d_r$ of $D_{\rm dR}(V)$ adapted to its filtration: there are integers $\kappa_m$ with $\mathrm{Fil}^iD_{\rm dR}(V)$ spanned by the $d_m$ with
$\kappa_m\ge i$ (the filtration is decreasing, exhaustive and separated, \cite[3.4, p.~140, and 3.7, p.~141]{Fontaine1994}). Then
$\mathrm{Fil}^0(B_{\rm dR}\otimes_{K'}D_{\rm dR}(V))=\sum_jt^jB^+_{\rm dR}\otimes\mathrm{Fil}^{-j}D_{\rm dR}(V)=\bigoplus_mt^{-\kappa_m}B^+_{\rm dR}\otimes d_m$,
and by (B14) the elements $t^{-\kappa_m}d_m$ form a $B^+_{\rm dR}$-basis of $B^+_{\rm dR}\otimes_{\Q_p}V=B^+_{\rm dR}\otimes_{\Z_p}T$. Let $H$ be the matrix
of coordinates of the $d_m$ in the basis $1\otimes e_j$; then $H\,\mathrm{diag}(t^{-\kappa_m})$ is the change of basis between two $B^+_{\rm dR}$-bases,
hence in $\GL_r(B^+_{\rm dR})$; and $g(d_m)=d_m$ reads $R(g)g(H)=H$.
\emph{The forms.} The map $e_j\mapsto(H^{-1})_{mj}$ is $\Gamma'$-equivariant: from $R(g)g(H)=H$ we get $g(H^{-1})=H^{-1}R(g)$, i.e.\
$g(H^{-1})_{mj}=\sum_k(H^{-1})_{mk}R(g)_{kj}=\nu_m(1\otimes ge_j)$. So $\nu_m$ is a form (\cref{p7:gf:wi:ext}).
(i) $H^{-1}=\mathrm{diag}(t^{-\kappa_m})\,(H\mathrm{diag}(t^{-\kappa_m}))^{-1}$ has $m$-th row in $t^{-\kappa_m}B^+_{\rm dR}$; and $P_j(1\otimes y)\in A_{\inf}\otimes T$.
(ii) Both sides are $A_{\inf}$-linear in $x$ and agree on $1\otimes e_j$: $\sum_mD_m(\mu)(H^{-1})_{mj}=\sum_k\mu(1\otimes e_k)(HH^{-1})_{kj}$. So they agree on
$A_{\inf}\otimes T$, and on $x$ after multiplying by $s$, which is invertible in $B_{\rm dR}$.
(iii) $H_{jm}\in t^{\kappa_m}B^+_{\rm dR}$ ($H=(H\mathrm{diag}(t^{-\kappa}))\mathrm{diag}(t^{\kappa})$).
(iv) $gD_m(\mu_1)=\sum_jg\mu_1(1\otimes e_j)\,g(H)_{jm}=\sum_j\mu_2(1\otimes ge_j)\,g(H)_{jm}=\sum_{j,k}\mu_2(1\otimes e_k)R(g)_{kj}g(H)_{jm}=D_m(\mu_2)$.
For a form, take $\mu_1=\mu_2=\mu$: $D_m(\mu)\in B_{\rm dR}^{\Gamma'}=K'$ (B4).
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace The gap rule for values]\label{p7:gf:wi:gap}
Let $T$ be as in \cref{p7:gf:walk:defs}, $j$ a letter, and $\lambda$ a form of type $v$ at $j$.
\textup{(a)} If no jump of $T$ at a $\gamma$ over $j$ equals $v$, then $\lambda$ is of type $v-1$ at $j$.
\textup{(b)} Let $x\in M^{\rm loc}_i(T;o)$, $a\ge0$, $j=i_a$, and let $\mathcal W\subseteq B_{\rm dR}$ be a $B^+_{\rm dR}$-submodule containing
$t^{o(a,w)}B^+_{\rm dR}$ for every $w\in U_j(T)$ with $w\le v$. Then $\lambda(\varphi^{-a}x)\in\mathcal W$.
\end{lemma}
\begin{proof}
(a) Put $\delta(y)=\lambda(P_j(1\otimes y))\in t^{-v}B^+_{\rm dR}$ and $\bar\delta(y)=\theta(t^v\delta(y))$. The second half of the proof of
\cref{p7:gf:kill-values}(a) (from ``The map $\bar\delta(y)=\theta(t^{-j_0}\delta(y))$'' on, with $j_0=-v$ and $u=v$; maximality of $j_0$ is used there only to
know $\bar\delta\ne0$) shows: if $\bar\delta\ne0$, then $v$ is a jump of $T$ at some $\gamma$ over $j$. So $\bar\delta=0$, i.e.\
$\delta(T)\subseteq t^{-v+1}B^+_{\rm dR}$ (B2).
(b) Suppose $\lambda(\varphi^{-a}x)\notin\mathcal W$. We show by descending induction that $\lambda$ is of type $w$ at $j$ for every $w\le v$: if it is
of type $w\le v$ and $w\in U_j(T)$, then $\lambda(\varphi^{-a}x)\in t^{o(a,w)}B^+_{\rm dR}\subseteq\mathcal W$, which is excluded; so $w\notin U_j(T)$, $w$ is
not a jump over $j$, and $\lambda$ is of type $w-1$ by (a). Hence $\lambda(P_j(1\otimes T))\subseteq\bigcap_wt^{-w}B^+_{\rm dR}=0$ (B8). Now
$sx\in A_{\inf}\otimes T$ for some non-zero $s$ (\cref{p7:gf:walk:basic}(a)), so $\varphi^{-a}(s)\varphi^{-a}x\in A_{\inf}\otimes T$; it lies at $j$, hence
in the $A_{\inf}$-span of the $P_j(1\otimes y)$, and $\varphi^{-a}(s)\lambda(\varphi^{-a}x)=0$. As $\varphi^{-a}(s)\ne0$ in the field $B_{\rm dR}$,
$\lambda(\varphi^{-a}x)=0\in\mathcal W$, a contradiction.
\end{proof}

\begin{proof}[Proof of \textup{(Add)} in \cref{p7:gf:walk:inputs}]
Write $b$ also for the $W(\C_p^\flat)$-bilinear extension; it commutes with $\varphi$ (which acts on $W(\C_p^\flat)$ only), with $A_{\inf}$, and
$b(P_jY,X)=P_jb(Y,X)$ ($b$ is $\cO$-bilinear and $W(\C_p^\flat)$-bilinear). Fix the data of \cref{p7:gf:wi:hodge} for $L$: $\kappa_m$, $H$, $\nu_m$.
\emph{A form of $C$ splits.} Let $\eta$ be a form of $C$. For $Y\in W(\C_p^\flat)\otimes A$ let $\beta_Y=\eta(b(Y,\cdot))$, an $A_{\inf}$-linear
functional on $W(\C_p^\flat)\otimes L$, and $\sigma_m(Y)=D_m(\beta_Y)$. Then $\sigma_m$ is $A_{\inf}$-linear, and it is a form of $A$: for
$g\in\Gamma'$, $y\in A$, $y'\in L$, $\beta_{1\otimes gy}(1\otimes gy')=\eta(1\otimes g\,b(y,y'))=g\beta_{1\otimes y}(1\otimes y')$ ($b$ equivariant, $\eta$
a form), so $\sigma_m(1\otimes gy)=g\sigma_m(1\otimes y)$ by \cref{p7:gf:wi:hodge}(iv). By \cref{p7:gf:wi:hodge}(ii), for every $X$ with $sX\in
A_{\inf}\otimes L$ ($s\ne0$),
\begin{equation}\label{p7:gf:wi:split}
\eta(b(Y,X))=\textstyle\sum_m\sigma_m(Y)\,\nu_m(X).
\end{equation}
If $\eta$ is of type $u$ at $j$, then $\sigma_m$ is of type $u-\kappa_m$ at $j$: $\beta_{P_j(1\otimes y)}(1\otimes y')=\eta(P_j(1\otimes b(y,y')))\in
t^{-u}B^+_{\rm dR}$, so $\sigma_m(P_j(1\otimes y))\in t^{-u+\kappa_m}B^+_{\rm dR}$ by \cref{p7:gf:wi:hodge}(iii).
\emph{$b(y,x)\in M^{\rm loc}(C)$ and lies at $i$.} Let $F_1y\in M(A)$, $F_2x\in M(L)$ with $F_1,F_2\in\Pi$; put $y_1=F_1y$, $x_1=F_2x$. If
$\tau^ny_1\in A_{\inf}\otimes A$ and $\tau^{n'}x_1\in A_{\inf}\otimes L$, then $\tau^{n+n'}b(y_1,x_1)\in A_{\inf}\otimes C$. For a form $\eta$ of $C$ and
$k\ge1$, \eqref{p7:gf:wi:split} with $X=\varphi^kx_1$ gives $\eta(\varphi^kb(y_1,x_1))=\sum_m\sigma_m(\varphi^ky_1)\nu_m(\varphi^kx_1)\in B^+_{\rm dR}$, as
$\sigma_m$, $\nu_m$ are forms. So $F_1F_2\,b(y,x)=b(y_1,x_1)\in M(C)$. And $P_ib(y,x)=b(P_iy,x)=b(y,x)$.
\emph{Orders.} Let $a\ge0$, $j=i_a$, $u\in U_j(C)$ and $\eta$ a form of type $u$ at $j$. Put $X=\varphi^{-a}x$, $Y=\varphi^{-a}y$; then
$\eta(\varphi^{-a}b(y,x))=\sum_m\sigma_m(Y)\nu_m(X)$ by \eqref{p7:gf:wi:split}. Fix $m$ and let $\mathcal W_1$ be the set of $z\in B_{\rm dR}$ with
$z\,\nu_m(X)\in t^{o_C(a,u)}B^+_{\rm dR}$, a $B^+_{\rm dR}$-submodule. By \cref{p7:gf:wi:gap}(b) for $y$ and the form $\sigma_m$ of type $u-\kappa_m$, it
suffices to show $t^{o_A(a,w)}B^+_{\rm dR}\subseteq\mathcal W_1$ for every $w\in U_j(A)$ with $w\le u-\kappa_m$. Let $z\in t^{o_A(a,w)}B^+_{\rm dR}$ and
$\mathcal W_2=\{z'\in B_{\rm dR}:zz'\in t^{o_C(a,u)}B^+_{\rm dR}\}$. By \cref{p7:gf:wi:gap}(b) for $x$ and the form $\nu_m$ of type $\kappa_m$ at $j$, it
suffices that $t^{o_L(a,w')}B^+_{\rm dR}\subseteq\mathcal W_2$ for $w'\in U_j(L)$, $w'\le\kappa_m$; and indeed $w+w'\le u$, so
$o_C(a,u)\le o_A(a,w)+o_L(a,w')$ by hypothesis. Hence each term $\sigma_m(Y)\nu_m(X)$ lies in $t^{o_C(a,u)}B^+_{\rm dR}$, and $b(y,x)\in
M^{\rm loc}_i(C;o_C)$.
\end{proof}
\begin{proof}[Proof of \textup{(Std)} in \cref{p7:gf:walk:inputs}]
Recall $\mathrm{std}_0(a,u)=-u$ for all $a$. Let $x\in M^{\rm loc}_i(T;\mathrm{std}_0)$.
\emph{Step 1: cancelling one factor.} Let $x'\in M^{\rm loc}_i(T;\mathrm{std}_0)$, $a\ge0$ and $r\in A_{\inf}$ with $r\varphi^a(E)x'\in A_{\inf}\otimes T$.
We show $rx'\in A_{\inf}\otimes T$. Write $r\varphi^a(E)x'=\sum_sc_s\otimes e_s$ with $c_s\in A_{\inf}$, and let $\mu_s$ be an $A_{\inf}$-linear functional
with $\mu_s(1\otimes e_k)=\delta_{sk}$ (\cref{p7:gf:wi:ext}). Applying $\varphi^{-a}$ and $\mu_s$,
\[
\varphi^{-a}(c_s)=\mu_s\bigl(\varphi^{-a}(r\varphi^a(E)x')\bigr)=\varphi^{-a}(r)\,E\,\mu_s(\varphi^{-a}x').
\]
We claim $\mu_s(\varphi^{-a}x')\in B^+_{\rm dR}$. With the data of \cref{p7:gf:wi:hodge} for $T$, \cref{p7:gf:wi:hodge}(ii) applies to $\varphi^{-a}x'$
(a non-zero multiple of $x'$ lies in $A_{\inf}\otimes T$, \cref{p7:gf:walk:basic}(a), and $\varphi^{-a}$ preserves $A_{\inf}\otimes T$), so
$\mu_s(\varphi^{-a}x')=\sum_mD_m(\mu_s)\nu_m(\varphi^{-a}x')$. Here $D_m(\mu_s)\in t^{\kappa_m}B^+_{\rm dR}$ by \cref{p7:gf:wi:hodge}(iii) with $n=0$, and
$\nu_m(\varphi^{-a}x')\in t^{-\kappa_m}B^+_{\rm dR}$ by \cref{p7:gf:wi:gap}(b) with $\mathcal W=t^{-\kappa_m}B^+_{\rm dR}$, since $t^{\mathrm{std}_0(a,w)}
B^+_{\rm dR}=t^{-w}B^+_{\rm dR}\subseteq t^{-\kappa_m}B^+_{\rm dR}$ for $w\le\kappa_m$. So $\varphi^{-a}(c_s)\in A_{\inf}\cap EB^+_{\rm dR}\subseteq
A_{\inf}\cap\mathrm{Fil}^1=\ker\theta=EA_{\inf}$ ((B2), $E\in\ker\theta$, chart property (a)), i.e.\ $c_s=\varphi^a(E)w_s$ with $w_s\in A_{\inf}$. Then
$\varphi^a(E)\,(rx'-\sum_sw_s\otimes e_s)=0$, and $\varphi^a(E)$ is a unit of $W(\C_p^\flat)$ (B7; its image $(\pi^\flat)^{ep^a}\overline{\varphi^a(A)}$ in
$\cO_{\C_p}^\flat$ is non-zero), so $rx'=\sum_sw_s\otimes e_s\in A_{\inf}\otimes T$.
\emph{Step 2: the denominator.} Let $F=\varphi^{b_1}(E)\cdots\varphi^{b_k}(E)\in\Pi$ with $Fx\in M(T)$, and $n$ with $\tau^nFx\in A_{\inf}\otimes T$. Put
$x_l=\varphi^{b_{l+1}}(E)\cdots\varphi^{b_k}(E)\,x$ for $0\le l\le k$, so $x_0=Fx$, $x_k=x$ and $x_{l-1}=\varphi^{b_l}(E)x_l$. Each $x_l$ is an
$A_{\inf}$-multiple of $x$, hence lies in $M^{\rm loc}_i(T;\mathrm{std}_0)$ (\cref{p7:gf:walk:basic}(a)). By Step 1 with $r=\tau^n$ and induction on $l$,
$\tau^nx_l\in A_{\inf}\otimes T$ for all $l$; in particular $\tau^nx\in A_{\inf}\otimes T$.
\emph{Step 3: the values.} For a form $\lambda$ and $n\ge1$: $\lambda(\varphi^n(Fx))\in B^+_{\rm dR}$, and $\varphi^n(F)$ is a product of elements
$\varphi^b(E)$ with $b\ge1$, units of $B^+_{\rm dR}$ (\cref{p7:gf:frame-inputs}, (B2)); so $\lambda(\varphi^nx)=\varphi^n(F)^{-1}\lambda(\varphi^n(Fx))\in
B^+_{\rm dR}$ (this is the argument of \cref{p7:gf:walk:frob}(b), which uses neither (Z1') nor (Z2)). With Step 2, $x\in M(T)$.
\end{proof}
\par\medskip\noindent\textbf{Idea of the proof of (D).}\
A step $(a,n)$ is made by an operator $x\mapsto p^cx+\upsilon\sum_l(t_l-1)x/(z\tau)$ followed by a retraction onto $N^{\rm loc}$. The value of a
form at the level $a$ of a point deep to order $n$ is a constant modulo $\mathrm{Fil}^n$; an element $t\in\Gamma'$ with $t(z)=[\varepsilon]^{p^a}z$
multiplies $E$ by a unit $\omega$ and acts on the error term to first order as $\omega^n$, so $(t-1)/(z\tau)$ acts on it as the quotient $X$ of
$\varphi^a(\omega^n-1)$ by $z\tau$. A $p$-adic computation (Taylor's formula at $z$, the different of $K'$, and lifting the exponent) shows that
$X$ divides $p^{c}$ modulo $\varphi^a(E)$, $c=v_p(n)+d_\pi+3a$; then $\upsilon$ with $\upsilon X\equiv p^c$ cancels the error. For $n=0$ an average over
$p^c$ elements of $\Gamma'$ does the same. Steps are composed in decreasing order of $n$.

\par\medskip\noindent\textbf{Conventions.}\
$v$ is the valuation of $\C_p$ with $v(p)=1$; $G_{\Q_p}$ acts on $\C_p$ by isometries. $\pi=\theta(z)$ has $v(\pi)=1/e$ ($K'/W[1/p]$ is totally ramified
of degree $e$ with uniformiser $\pi$); $\theta(\varphi^{-a}(z))=\pi^{1/p^a}$ (the $a$-th component of $\pi^\flat$), $\theta(\varphi^{-a}(\tau))=\zeta_{p^{a+1}}-1$,
of valuation $1/(p^a(p-1))$, and $\theta([\varepsilon^{1/p^a}])=\zeta_{p^a}$. $\mathcal K_a$ is the field of \cref{p7:gf:C2}; $K'\subset\mathcal K_0\subseteq
\mathcal K_a$, and $\varphi^{-a}(\mathfrak S)\subset\mathcal K_a$. For an element $b\in A_{\inf}$ we write $\varphi^{-a}(b)$ also for its image in $B^+_{\rm dR}$,
and for a form $\lambda$ and $x$ with a non-zero multiple in $A_{\inf}\otimes T$ we use $\lambda(\varphi^{-a}(bx))=\varphi^{-a}(b)\lambda(\varphi^{-a}x)$ and
$\lambda(\varphi^{-a}(gx))=g\lambda(\varphi^{-a}x)$ for $g\in\Gamma'$ (the last argument of the proof of \cref{p7:gf:walk:basic}(b), applied to $\varphi^{-a}x$).
The facts (Z1') and (Z2) are used only through \cref{p7:gf:walk:galois,p7:gf:walk:frob}; they are proved lemmas: \cref{p7:gf:Zfacts}(a),(b) (see also the
proof of (Z1), (Z2) after \cref{p7:gf:kill-galois}).

\subsubsection*{Values and the retraction}
\begin{lemma}[\GeometryTag{HOD}\enspace Coordinates]\label{p7:gf:wi:coord}
For every non-zero $\rho\in A_{\inf}$ there is an $\mathfrak S$-linear $f\colon A_{\inf}\to\mathfrak S$ satisfying $f(\rho)\ne0$.
\end{lemma}
\begin{proof}
In the notation of the proof of \cref{p7:gf:kill-retraction}, $\bigcap_n\mathfrak m^nA_{\inf}=0$ (B9), so $\rho\notin\mathfrak m^nA_{\inf}$ for some $n$, and
the image of $\rho$ in $A_{\inf}/\mathfrak m^nA_{\inf}$ has a non-zero coordinate at some $b_{j_1}$ in the basis of Step~2 there. Step~3 there, with $j_1$
in place of $j_0$, gives an $\mathfrak S$-linear $f$ whose reduction modulo $\mathfrak m^n$ is that coordinate; so $f(\rho)\notin\mathfrak m^n$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Values at every level]\label{p7:gf:wi:values}
Let $T$ be crystalline over $\Gamma'$, $x\in N^{\rm loc}(T)$, $\lambda$ a form and $a\ge0$. Then $\lambda(\varphi^{-a}x)\in\mathcal K_a$.
\end{lemma}
\begin{proof}
Let $s\ne0$ with $sx\in A_{\inf}\otimes T$ (\cref{p7:gf:walk:basic}(a)); then $\varphi^{-a}(s)\varphi^{-a}(x)\in A_{\inf}\otimes T$, so by (K2) and (K1)
$\tau^h\varphi^{-a}(s)\varphi^{-a}(x)=\sum_lt_lv_l$ with $t_l\in A_{\inf}$, $v_l\in N(T)$ ($h=h(T)$). Applying $\varphi^a$: $\rho x=\sum_l\varphi^a(t_l)\varphi^a(v_l)$
with $\rho=\varphi^a(\tau)^hs\ne0$. The vectors $x$ and $\varphi^a(v_l)$ lie in $N^{\rm loc}(T)$ ($N(T)\subseteq N^{\rm loc}(T)$ and \cref{p7:gf:walk:frob}(a)), so
all forms take values in $\mathcal K_0$ on them, and each has a non-zero multiple in $A_{\inf}\otimes T$. Take $f$ as in \cref{p7:gf:wi:coord}; by (K7)(i)
the relation $(-\rho)x+\sum_l\varphi^a(t_l)\varphi^a(v_l)=0$ gives $f(\rho)x=\sum_lf(\varphi^a(t_l))\varphi^a(v_l)$. Apply $\lambda\circ\varphi^{-a}$:
$\varphi^{-a}(f(\rho))\,\lambda(\varphi^{-a}x)=\sum_l\varphi^{-a}(f(\varphi^a(t_l)))\,\lambda(v_l)$. Here $\lambda(v_l)\in\mathcal K_0\subseteq\mathcal K_a$,
$\varphi^{-a}(\mathfrak S)\subset\mathcal K_a$, and $\varphi^{-a}(f(\rho))\ne0$ in the field $\mathcal K_a$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Retraction onto $N^{\rm loc}$]\label{p7:gf:wi:retract}
Let $T$ be crystalline over $\Gamma'$ and $\varrho$ the map of \cref{p7:gf:kill-retraction}.
\textup{(a)} $M^{\rm loc}(T)$ is the $A_{\inf}$-span of $N^{\rm loc}(T)$, and there is a well-defined $\mathfrak S$-linear map
$\varrho_T\colon M^{\rm loc}(T)\to N^{\rm loc}(T)$ with $\varrho_T(\sum_la_lw_l)=\sum_l\varrho(a_l)w_l$ for $a_l\in A_{\inf}$, $w_l\in N^{\rm loc}(T)$; it is the
identity on $N^{\rm loc}(T)$.
\textup{(b)} $\varrho_T$ commutes with every $P_i$; for a side $S$, $\pr\circ\varrho_{\mathcal E_S}=\varrho_C\circ\pr$ on $M^{\rm loc}(\mathcal E_S)$.
\textup{(c)} If $\lambda$ is a form, $a\ge0$, $n\in\Z$, $c\in\mathcal K_a$, $y\in M^{\rm loc}(T)$ and $\lambda(\varphi^{-a}y)-c\in t^nB^+_{\rm dR}$, then
$\lambda(\varphi^{-a}\varrho_T(y))-c\in t^nB^+_{\rm dR}$. Hence $\varrho_T$ maps $M^{\rm loc}_i(T;o)$ into $M^{\rm loc}_i(T;o)\cap N^{\rm loc}(T)$.
\end{lemma}
\begin{proof}
(a) Let $y\in M^{\rm loc}(T)$ and $F\in\Pi$ with $Fy\in M(T)$; by (K1) $Fy=\sum_la_ln_l$ with $n_l\in N(T)$. $F$ is a unit of $W(\C_p^\flat)$ (B7), and
$F^{-1}n_l\in N^{\rm loc}(T)$: $F\cdot F^{-1}n_l\in M(T)$, and $\lambda(F^{-1}n_l)=F^{-1}\lambda(n_l)\in\mathcal K_0$ ($F\in\mathfrak S$, non-zero). So
$y=\sum_la_l(F^{-1}n_l)$. If $\sum_la_lw_l=\sum_ka'_kw'_k$ with all $w_l,w'_k\in N^{\rm loc}(T)$, (K7)(i) (whose hypotheses hold by
\cref{p7:gf:walk:basic}(a) and the definition of $N^{\rm loc}$) gives $\sum_l\varrho(a_l)w_l=\sum_k\varrho(a'_k)w'_k$; so $\varrho_T$ is well defined.
$N^{\rm loc}(T)$ is an $\mathfrak S$-module ($\lambda(sw)=s\lambda(w)$), so $\varrho_T$ takes values in it; it is $\mathfrak S$-linear because $\varrho$ is,
and $\varrho(1)=1$ gives the last claim.
(b) $N^{\rm loc}(T)$ is stable under $1\otimes\zeta$ ($\lambda\circ(1\otimes\zeta)$ is again a form, and $M(T)$ is $\cO$-stable, proof of
\cref{lem:p7l-killers}, Conventions); $[i]\in W\subset\mathfrak S$ and $q_f^{-1}\in\Z_p$. So $P_i\sum_la_lw_l=\sum_la_lP_iw_l$ with $P_iw_l\in N^{\rm loc}(T)$,
and $\varrho_T$ commutes with $P_i$. For a side, $\pr$ maps $M(\mathcal E_S)$ into $M(C)$ and $N(\mathcal E_S)$ into $N(C)$ ($\lambda\circ\pr$ is a form of
$\mathcal E_S$ for a form $\lambda$ of $C$), hence $N^{\rm loc}(\mathcal E_S)$ into $N^{\rm loc}(C)$ ($F\pr(w)=\pr(Fw)$); so
$\pr\varrho_{\mathcal E_S}(\sum a_lw_l)=\sum\varrho(a_l)\pr(w_l)=\varrho_C(\pr\sum a_lw_l)$.
(c) Write $y=\sum_la_lw_l$ as in (a). Then $\lambda(\varphi^{-a}y)-c=\sum_l\varphi^{-a}(a_l)\lambda(\varphi^{-a}w_l)+\varphi^{-a}(1)(-c)$ with
$\lambda(\varphi^{-a}w_l)\in\mathcal K_a$ (\cref{p7:gf:wi:values}) and $-c\in\mathcal K_a$. \Cref{p7:gf:C2}(a) with $f=\varrho$ and $\mathcal W=t^nB^+_{\rm dR}$
gives $\sum_l\varphi^{-a}(\varrho(a_l))\lambda(\varphi^{-a}w_l)-c\in t^nB^+_{\rm dR}$, which is the claim. For the last sentence use (b) (letter) and
$c=0$ (orders).
\end{proof}

\subsubsection*{The arithmetic of one step}
\begin{lemma}[\NumberTag{ALG}\enspace The different]\label{p7:gf:wi:diff}
There is a monic $P\in W[X]$ of degree $e$ with $P(z)\in E\mathfrak S$ and $v(P'(\pi))\le d_\pi$.
\end{lemma}
\begin{proof}
\emph{Division by $E$.} Every $s\in\mathfrak S$ is $r(z)+Eq$ with $r\in W[X]$ of degree $<e$ and $q\in\mathfrak S$: write $s=r_0(z)+z^es'$ with $\deg r_0<e$;
as $z^e=A^{-1}(E-p)$, $s=r_0(z)+EA^{-1}s'+ps_1$ with $s_1=-A^{-1}s'$. Repeating with $s_1,s_2,\dots$ gives $s=\sum_{k<K}p^kr_k(z)+E\sum_{k<K}p^kq_k+p^Ks_K$,
and the sums converge $p$-adically in $\mathfrak S$. Apply this to $s=z^e$ and put $P(X)=X^e-r(X)$; then $P(z)=Eq\in E\mathfrak S$.
\emph{The bound.} $\theta(P(z))=P(\pi)=0$, and $\pi$ has degree $e$ over $W[1/p]$, so $P$ is its minimal polynomial and $P(X)=\prod_k(X-\pi_k)$ over the conjugates
$\pi_k$ of $\pi$, all of valuation $1/e$. Hence the coefficient $c_k$ of $X^k$ ($k<e$) has $v(c_k)\ge(e-k)/e>0$; as $c_k\in W$, $v(c_k)\ge1$. In
$P'(\pi)=e\pi^{e-1}+\sum_{1\le k<e}kc_k\pi^{k-1}$ the non-zero terms have valuations in $(k-1)/e+\Z$, $1\le k\le e$, which are pairwise distinct; so
$v(P'(\pi))\le v(e\pi^{e-1})=v_p(e)+(e-1)/e$. For $e=1$ this is $0=d_\pi$; for $e>1$ it is $<v_p(e)+1=d_\pi$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace One step at the level $a$]\label{p7:gf:wi:arith}
Let $a\ge0$, $n\in\Z\smallsetminus\{0\}$, $c=v_p(n)+d_\pi+3a$. There are $t\in\Gamma'$, $\omega\in A_{\inf}^\times$ and $X,\upsilon\in A_{\inf}$ with:
\textup{(1)} $t(z)=[\varepsilon]^{p^a}z$ and $t(s)-s\in\varphi^a(E)A_{\inf}$ for every $s\in\mathfrak S$;
\textup{(2)} $t(E)=\omega E$;
\textup{(3)} $z\tau X=\varphi^a(\omega^n-1)$;
\textup{(4)} $\upsilon X-p^c\in\varphi^a(E)A_{\inf}$.
\end{lemma}
\begin{proof}
Take $t$ by chart property (b) with $l=p^a$, and $\omega=\omega_t$ of \cref{p7:gf:walk:basic}(b): $\omega$ is a unit and $\omega-1\in z\tau A_{\inf}$.
(1) For $s=\sum_kw_kz^k$, $t(s)-s=\sum_kw_k([\varepsilon]^{p^ak}-1)z^k$ (as in \cref{p7:gf:kill-chart}(b)), and $[\varepsilon]^{p^ak}-1=\varphi^a([\varepsilon]^k-1)\in
\varphi^a(\mu)A_{\inf}=\varphi^a(\tau uE)A_{\inf}$ (\cref{p7:gf:kill-chart}(a)); the series of quotients converges as there.
(3) $z\tau$ divides $\omega-1$, hence $\omega^n-1$ (for $n<0$, $\omega^n-1=-\omega^n(\omega^{-n}-1)$), and $z\tau$ divides $\varphi^a(z\tau)$ (Step~2 of the proof of
\cref{p7:gf:walk:galois}); $A_{\inf}$ is a domain, so $X$ exists.
(4) Put $\alpha=\theta(\omega)-1=\theta(\omega-1)$. \emph{Taylor.} Let $P$, $q$ be as in \cref{p7:gf:wi:diff}, $P(z)=Eq$. By \cref{p7:gf:kill-chart}(a),
$t(z)-z=([\varepsilon]^{p^a}-1)z=Ew'$ with $w'=\tau u\sigma z$, $\sigma=\sum_{k<p^a}[\varepsilon]^k$, so $\theta(w')=\theta(\tau)\theta(u)p^a\pi$. As $t$ fixes $W$,
$P(t(z))=t(P(z))=\omega E\,t(q)$, while Taylor's formula in $A_{\inf}$ gives $P(z+Ew')=P(z)+P'(z)Ew'+E^2w'^2R$ with $R\in A_{\inf}$. Cancelling $E$ and applying
$\theta$ (which kills $E$): $\theta(\omega)\theta(t(q))=\theta(q)+P'(\pi)\theta(w')$. Now $\theta(q)\in\cO_{K'}$ (as $q\in\mathfrak S$) is fixed by $t\in\Gamma'$, so
$\alpha\,\theta(q)=P'(\pi)\theta(w')\ne0$, and $v(\alpha)\le v(P'(\pi))+v(\theta(w'))\le d_\pi+a+v(\theta(z\tau))$ ($u$ is a unit).
\emph{Lifting the exponent.} $v(\alpha)\ge v(\theta(z\tau))=1/e+1/(p-1)>1/(p-1)$. If $v(\beta)>1/(p-1)$ then $v((1+\beta)^m-1)=v(\beta)$ for $p\nmid m$
($(1+\beta)^m-1=\beta(m+\beta\gamma)$ with $\gamma$ integral), and $v((1+\beta)^p-1)=1+v(\beta)$: in $p\beta+\sum_{1<k<p}\binom pk\beta^k+\beta^p$ the first term has
valuation $1+v(\beta)$, the middle ones $\ge1+2v(\beta)$, the last $pv(\beta)>1+v(\beta)$. Induction on $v_p(n)$ gives $v(\theta(\omega)^n-1)=v_p(n)+v(\alpha)$ for
$n>0$, and for $n<0$ through $\theta(\omega)^n-1=-\theta(\omega)^n(\theta(\omega)^{-n}-1)$.
\emph{Level $a$.} $v(\theta(z\tau))\le2a+v(\theta(\varphi^{-a}(z\tau)))$: equality for $a=0$, and for $a\ge1$ the left side is $\le1/e+1/(p-1)\le2$.
\emph{Conclusion.} Applying $\theta\circ\varphi^{-a}$ to (3): $\theta(\varphi^{-a}(z\tau))\,\theta(\varphi^{-a}(X))=\theta(\omega)^n-1$, so
\[
v(\theta(\varphi^{-a}X))=v_p(n)+v(\alpha)-v(\theta(\varphi^{-a}(z\tau)))\le v_p(n)+d_\pi+a+v(\theta(z\tau))-v(\theta(\varphi^{-a}(z\tau)))\le c .
\]
By (B1) choose $\upsilon_0\in A_{\inf}$ with $\theta(\upsilon_0)=p^c/\theta(\varphi^{-a}X)\in\cO_{\C_p}$ and put $\upsilon=\varphi^a(\upsilon_0)$. Then
$\theta(\varphi^{-a}(\upsilon X-p^c))=0$, so $\varphi^{-a}(\upsilon X-p^c)\in\ker\theta=EA_{\inf}$ and $\upsilon X-p^c\in\varphi^a(E)A_{\inf}$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace An average for $n=0$]\label{p7:gf:wi:avg}
Let $a\ge0$, $c=d_\pi+3a$, $N=p^c$, and for $0\le l<N$ let $t_l\in\Gamma'$ with $t_l(z)=[\varepsilon]^lz$ (chart property (b)). Then
$g(\sum_lt_ls)-\sum_lt_ls\in\varphi^a(E)A_{\inf}$ for every $g\in\Gamma'$ and $s\in\mathfrak S$.
\end{lemma}
\begin{proof}
The kernel of $\theta\circ\varphi^{-a}$ on $A_{\inf}$ is $\varphi^a(EA_{\inf})$, and Galois elements commute with $\theta$ and $\varphi$; so it suffices that
$y=\theta\varphi^{-a}(\sum_lt_ls)=\sum_lt_l(\theta\varphi^{-a}(s))$ is fixed by $\Gamma'$. Write $s=\sum_kw_kz^k$ and $\pi_a=\pi^{1/p^a}$. Since
$\theta\varphi^{-a}(z^kA_{\inf})\subseteq\pi_a^k\cO_{\C_p}$, $\theta\varphi^{-a}(s)=\sum_k\theta(\varphi^{-a}w_k)\pi_a^k$, a convergent series. Each $t_l$ fixes
$\theta(\varphi^{-a}w_k)\in\theta(W)\subset K'$ and maps $\pi_a=\theta(\varphi^{-a}z)$ to $\theta(\varphi^{-a}([\varepsilon]^lz))=\zeta_{p^a}^l\pi_a$; it acts continuously. As
$c\ge a$, $p^a\mid N$, and $\sum_{l<N}\zeta_{p^a}^{lk}$ is $N$ if $p^a\mid k$ and $0$ otherwise. Hence $y=N\sum_{p^a\mid k}\theta(\varphi^{-a}w_k)\pi^{k/p^a}$, a
convergent series in the complete field $K'$, fixed by $\Gamma'=G_{K'}$.
\end{proof}

\subsubsection*{Deep vectors and operators of a cost}
\begin{definition}[Deep vectors; operators of a cost]\label{p7:gf:wi:deepdef}
Let $S$ be a side, $i$ a letter and $\delta$ an order function. A vector $x$ is \emph{deep for $\delta$ at $i$} if $x\in N^{\rm loc}(\mathcal E_S)$,
$\pr(x)=c^{(i)}$ for some $c\in C$, and $gx-x\in M^{\rm loc}_i(\mathcal E_S;\delta)$ for all $g\in\Gamma'$ ($x$ itself need not lie at $i$). An additive map
$\mathcal A\colon N^{\rm loc}(\mathcal E_S)\to N^{\rm loc}(\mathcal E_S)$ is an \emph{operator of cost $C\ge0$} if $\mathcal Ax-p^Cx\in K_S(i;\delta)$ for every
letter $i$, every order function $\delta$ and every $x$ deep for $\delta$ at $i$.
\end{definition}

If $\mathcal A$ has cost $C$ and $x$ is deep for $\delta$ at $i$, then so is $\mathcal Ax$, and $\pr(\mathcal Ax)=p^C\pr(x)$: with $k=\mathcal Ax-p^Cx$,
$g\mathcal Ax-\mathcal Ax=p^C(gx-x)+(gk-k)$ and $gk-k\in M^{\rm loc}_i(\mathcal E_S;\delta)$ (\cref{p7:gf:walk:basic}(c)). Consequently, if $\mathcal B$ has cost
$C'$, then $\mathcal B\circ\mathcal A$ has cost $C+C'$: $\mathcal B\mathcal Ax-p^{C+C'}x=(\mathcal B(\mathcal Ax)-p^{C'}\mathcal Ax)+p^{C'}(\mathcal Ax-p^Cx)$.

\begin{lemma}[\NumberTag{GAL}\enspace One step]\label{p7:gf:wi:step}
Let $S$ be a side, $a\ge0$, $n\in\Z$ and $c=v_p(n)+d_\pi+3a$ \textup{(}$v_p(0)=0$\textup{)}. There is a $\Z_p$-linear operator $\mathcal B$ of cost $c$ with the following property. If $x$
is deep for some $\delta$ at a letter $i$, $\lambda$ is a form of $\mathcal E_S$, and $\lambda(\varphi^{-a}(gx-x))\in t^nB^+_{\rm dR}$ for all $g\in\Gamma'$, then
$\lambda(\varphi^{-a}(g\mathcal Bx-\mathcal Bx))\in t^{n+1}B^+_{\rm dR}$ for all $g\in\Gamma'$.
\end{lemma}
\begin{proof}
If $n\ne0$ take $t,\omega,X,\upsilon$ from \cref{p7:gf:wi:arith}, the family $(t_1)=(t)$ and $\upsilon'=-\upsilon$; if $n=0$ take $t_0,\dots,t_{N-1}$ from
\cref{p7:gf:wi:avg} and $\upsilon'=z\tau$. For $x\in N^{\rm loc}(\mathcal E_S)$ put $k_l(x)=(z\tau)^{-1}(t_lx-x)\in M^{\rm loc}(\mathcal E_S)$
(\cref{p7:gf:walk:galois}), $\mathcal Dx=p^cx+\upsilon'\sum_lk_l(x)$ and $\mathcal Bx=\varrho_{\mathcal E_S}(\mathcal Dx)\in N^{\rm loc}(\mathcal E_S)$
(\cref{p7:gf:wi:retract}). $\mathcal B$ is $\Z_p$-linear, as the $t_l$, multiplication by $p^c$, $\upsilon'$, $(z\tau)^{-1}$ and $\varrho_{\mathcal E_S}$ are.
\emph{Cost.} Let $x$ be deep for $\delta$ at $i$, $\pr(x)=c_x^{(i)}$. Each $k_l(x)$ lies at $i$, has $\pr(k_l(x))=(z\tau)^{-1}(t_lc_x^{(i)}-c_x^{(i)})=0$, and has the
orders $\delta$ of $t_lx-x$, because $\varphi^{-b}(z\tau)$ is a unit of $B^+_{\rm dR}$ for all $b$ (proof of \cref{p7:gf:walk:galois}). So $k=\upsilon'\sum_lk_l(x)\in
K_S(i;\delta)$, and $\mathcal Bx-p^cx=\varrho_{\mathcal E_S}(k)$ ($\varrho_{\mathcal E_S}$ is $\mathfrak S$-linear and fixes $x$), which lies in $K_S(i;\delta)$ by
\cref{p7:gf:wi:retract}(b),(c).
\emph{The step.} Let $v=\lambda(\varphi^{-a}x)\in\mathcal K_a$ (\cref{p7:gf:wi:values}). As $\lambda(\varphi^{-a}(gx-x))=gv-v$, \cref{p7:gf:wi:inv} gives $c_0\in K'$
with $y_0=v-c_0\in t^nB^+_{\rm dR}$; also $y_0\in\mathcal K_a$. We find $c_1\in K'$ with $\lambda(\varphi^{-a}\mathcal Dx)-c_1\in t^{n+1}B^+_{\rm dR}$.
\emph{Case $n\ne0$.} $E$ is a uniformiser of $B^+_{\rm dR}$ (proof of \cref{p7:gf:walk:start}), so $y_1=E^{-n}y_0\in B^+_{\rm dR}\cap\mathcal K_a$, and by
\cref{p7:gf:C2}(b) (with $g=t$ and the single element $1$; its hypothesis is \cref{p7:gf:wi:arith}(1)) $t(y_1)-y_1\in\mathrm{Fil}^1$. As $t(E)=\omega E$,
$t(y_0)-\omega^ny_0=\omega^nE^n(t(y_1)-y_1)\in t^{n+1}B^+_{\rm dR}$. With $w=k_1(x)$: $\varphi^{-a}(z\tau)\lambda(\varphi^{-a}w)=\lambda(\varphi^{-a}(tx-x))=
ty_0-y_0$ ($t$ fixes $c_0$), and $\varphi^{-a}(z\tau)\varphi^{-a}(X)=\omega^n-1$ by \cref{p7:gf:wi:arith}(3); so
$\varphi^{-a}(z\tau)\bigl(\lambda(\varphi^{-a}w)-\varphi^{-a}(X)y_0\bigr)=t(y_0)-\omega^ny_0\in t^{n+1}B^+_{\rm dR}$, and, $\varphi^{-a}(z\tau)$ being a unit,
$\lambda(\varphi^{-a}w)-\varphi^{-a}(X)y_0\in t^{n+1}B^+_{\rm dR}$. Now $\mathcal Dx=p^cx-\upsilon w$, and with $c_1=p^cc_0$,
\[
\lambda(\varphi^{-a}\mathcal Dx)-c_1=-\varphi^{-a}(\upsilon)\bigl(\lambda(\varphi^{-a}w)-\varphi^{-a}(X)y_0\bigr)-\varphi^{-a}(\upsilon X-p^c)\,y_0\in t^{n+1}B^+_{\rm dR},
\]
since $\varphi^{-a}(\upsilon X-p^c)\in EA_{\inf}\subseteq tB^+_{\rm dR}$ by \cref{p7:gf:wi:arith}(4).
\emph{Case $n=0$.} Here $\mathcal Dx=p^cx+\sum_l(t_lx-x)=\sum_lt_lx$ ($N=p^c$ terms), so $\lambda(\varphi^{-a}\mathcal Dx)=\sum_lt_lv$. As $v=c_0+y_0\in B^+_{\rm dR}\cap
\mathcal K_a$, \cref{p7:gf:C2}(b) and \cref{p7:gf:wi:avg} give $g(\sum_lt_lv)-\sum_lt_lv\in\mathrm{Fil}^1$ for $g\in\Gamma'$, and \cref{p7:gf:wi:inv} gives
$c_1\in K'$ with $\sum_lt_lv-c_1\in tB^+_{\rm dR}$.
\emph{End.} By \cref{p7:gf:wi:retract}(c) ($c_1\in K'\subset\mathcal K_a$), $\lambda(\varphi^{-a}\mathcal Bx)-c_1\in t^{n+1}B^+_{\rm dR}$; and
$\lambda(\varphi^{-a}(g\mathcal Bx-\mathcal Bx))=(g-1)\bigl(\lambda(\varphi^{-a}\mathcal Bx)-c_1\bigr)\in t^{n+1}B^+_{\rm dR}$ for $g\in\Gamma'$ ((B8), $g$ fixes $c_1$).
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace Depth lemma, operator form]\label{p7:gf:wi:many}
Let $S$ be a side and $I\subset\Z_{\ge0}\times\Z$ finite. There is a $\Z_p$-linear operator $\mathcal A_I$ on $N^{\rm loc}(\mathcal E_S)$ of cost
$C_I=\sum_{(a,n)\in I}(v_p(n)+d_\pi+3a)$ \textup{(}\cref{p7:gf:wi:deepdef}\textup{)}, depending only on $S$ and $I$, such that for every letter $i$ and all order
functions $\delta,\delta'$: if $x$ is deep for $\delta$ at $i$ and $I$ contains every $(a,n)$ with $\delta(a,u)\le n<\delta'(a,u)$ for some $u\in U^S_{i_a}$, then
$\mathcal A_Ix$ is deep for $\delta'$ at $i$.
\end{proposition}
\begin{proof}
Induction on $|I|$. For $I=\emptyset$ take the identity: then $\delta'\le\delta$ at the jumps, and monotonicity (\cref{p7:gf:walk:basic}(a)) applies. Otherwise
let $(a,n)\in I$ with $n$ largest among the second coordinates of the elements of $I$, $I_0=I\smallsetminus\{(a,n)\}$, $\mathcal B$ the map of \cref{p7:gf:wi:step}
for $(a,n)$, and $\mathcal A_I=\mathcal B\circ\mathcal A_{I_0}$, a $\Z_p$-linear operator of cost $C_{I_0}+c=C_I$. Given $x,\delta,\delta'$, let $\delta''(b,u)=n$ if $b=a$ and
$\delta'(a,u)=n+1$, and $\delta''(b,u)=\delta'(b,u)$ otherwise. \emph{$I_0$ covers $[\delta,\delta'')$:} if $\delta(b,u)\le m<\delta''(b,u)$, then $m<\delta'(b,u)$, so
$(b,m)\in I$; if $(b,m)=(a,n)$, then $\delta''(a,u)>n$ forces $\delta'(a,u)\ne n+1$, so $\delta'(a,u)\ge n+2$ and $(a,n+1)\in I$, against the choice of $n$. So
$x'=\mathcal A_{I_0}x$ is deep for $\delta''$, and so is $x''=\mathcal Bx'$ (cost). Where $\delta''(b,u)<\delta'(b,u)$ we have $b=a$, $\delta'(a,u)=n+1$: for every form
$\lambda$ of type $u$ at $i_a$, $\lambda(\varphi^{-a}(gx'-x'))\in t^nB^+_{\rm dR}$ for all $g$, hence $\lambda(\varphi^{-a}(gx''-x''))\in t^{n+1}B^+_{\rm dR}$ by
\cref{p7:gf:wi:step}. So $gx''-x''\in M^{\rm loc}_i(\mathcal E_S;\delta')$, and $x''$ is deep for $\delta'$ at $i$.
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\enspace One raised order]\label{p7:gf:wi:raise}
Let $S$ be a side, $a\ge0$, $u\in\Z$ and $c$ an order function, and let $c^{+}$ be $c$ with the single value $c(a,u)$ raised by $1$. The operator
$\mathcal A=\mathcal A_{\{(a,c(a,u))\}}$ of \cref{p7:gf:wi:many} is $\Z_p$-linear of cost $v_p(c(a,u))+d_\pi+3a$, and for every letter $i$ it maps the vectors
deep for $c$ at $i$ to vectors deep for $c^{+}$ at $i$; moreover $\mathcal Ax-p^{v_p(c(a,u))+d_\pi+3a}x\in K_S(i;c)$ for such $x$.
\end{corollary}
\begin{proof}
The only $(b,m)$ with $c(b,v)\le m<c^{+}(b,v)$ is $(a,c(a,u))$ (for $v=u$); apply \cref{p7:gf:wi:many} and the definition of cost.
\end{proof}

\begin{proof}[Proof of \textup{(D)} in \cref{p7:gf:walk:inputs} \textup{(a corollary of \cref{p7:gf:wi:many})}]
Let\linebreak $x\in\mathrm{Pt}_S(c,i,e;o,d)$, $I$ and $e'$ as in (D), $C=C_I$ and $s=e'-e-C\ge0$. Then $y=p^sx$ is deep for $d$ at $i$ ($\pr(y)=(p^{s+e}c)^{(i)}$) and also
for $o$ (\cref{p7:gf:walk:basic}(c)). By \cref{p7:gf:wi:many}, $x'=\mathcal A_Iy$ is deep for $d'$ at $i$, and $x'-p^Cy\in K_S(i;o)$ (cost, with $\delta=o$); so
$x'\in M^{\rm loc}_i(\mathcal E_S;o)$, and \cref{p7:gf:walk:improve}(a) gives $x'\in M^{\rm loc}_i(\mathcal E_S;\mathrm{imp}(o,d'))$. Finally $x'\in
N^{\rm loc}(\mathcal E_S)$ and $\pr(x')=p^C\pr(y)=p^{e'}c^{(i)}$. So $x'\in\mathrm{Pt}_S(c,i,e';\mathrm{imp}(o,d'),d')$.
\end{proof}
 
\subsubsection*{Safety, the walk, and the proof}
Let $P$ pair $S$ and $S'$ and let $S^\vee$ be its Tate dual side: $\mathcal E_{S^\vee}=(Y\otimes_\cO Y')^\vee(1)\oplus\cO$ with
$g(\lambda,o)=(g\lambda+o\,c_\psi(g),o)$, where $g\psi-\psi=p^mc_\psi(g)$. The map
\[
B_\vee\colon\mathcal E_{S^\vee}\times(Y\otimes_\cO Y')\to\cO(1),\qquad B_\vee((\lambda,o),v)=p^m\lambda(v)+o\,\psi(v),
\]
is $\cO$-bilinear and $G_K$-equivariant: $B_\vee(g(\lambda,o),gv)=p^mg\lambda(v)+p^mo\,c_\psi(g)(gv)+o\,\psi(gv)$ and
$g\psi(v)=(g\psi)(gv)=\psi(gv)+p^mc_\psi(g)(gv)$. Let $\mathrm{red}\colon W(\C_p^\flat)\otimes\cO(1)\to\mathbf M$, $w\otimes o\mapsto w\otimes(\phi(o)\bmod p^m)$.

\begin{lemma}[\GeometryTag{HOD}\enspace Safety from orders]\label{p7:gf:walk:safe}
Let $i$ be a letter, $l,t,s\ge0$, and suppose $p^sE^t$ kills the cokernel of $S^\vee$ at $i_l$.
\textup{(a)} Let $w\in K_S(i;o)$ and $x'\in\mathrm{Pt}_{S'}(c',i,e';o',d')$ with $\mathrm{rb}_{l,t}(a,u+u')\le o(a,u)+d'(a,u')$ for all $a$,
$u\in U^S_{i_a}$, $u'\in U^{S'}_{i_a}$. Then the move of the first side by $w$ with $x'$ at rest is $s$-safe.
\textup{(b)} Let $w'\in K_{S'}(i;o')$ and $x\in\mathrm{Pt}_S(c,i,e;o,d)$ with $\mathrm{rb}_{l,t}(a,u+u')\le d(a,u)+o'(a,u')$ for the same $a,u,u'$. Then the
move of the second side by $w'$ with $x$ at rest is $s$-safe.
\end{lemma}
\begin{proof}
\emph{Step 1 (a pair rule).} Let $\nu\in\mathrm{Pt}_{S^\vee}(1,i_l,s;R_{-t},R_{-t})$ (\cref{p7:gf:walk:start}), and let $w\in K_S(i;o_w)$,
$y\in K_{S'}(i;o_y)$ with $\mathrm{Sh}_{l,0}R_{-t}(a,-u-u'-1)+o_w(a,u)+o_y(a,u')>0$ for all $a,u\in U^S_{i_a},u'\in U^{S'}_{i_a}$. We show that
$(z\tau w,y)$ and $(w,z\tau y)$ are $s$-safe. As $\pr(w)=0$, $w$ is the image of $V:=\mathrm{fst}(w)$, and by (Str) $V\in M^{\rm loc}_i(Y;o_w)$; likewise
$V':=\mathrm{fst}(y)\in M^{\rm loc}_i(Y';o_y)$. By \cref{p7:gf:walk:frob}(c), $\nu_l:=\varphi^l\nu\in\mathrm{Pt}_{S^\vee}(1,i,s;\mathrm{Sh}_{l,0}R_{-t},\cdot)$;
put $o_\nu=\mathrm{Sh}_{l,0}R_{-t}$, which is non-increasing in $u$. By (Add) for $Y\times Y'\to Y\otimes Y'$, $V\otimes V'\in M^{\rm loc}_i(Y\otimes Y';o'')$
with $o''(a,v)=1-o_\nu(a,-v-1)$: if $u+u'\le v$ then $o_\nu(a,-v-1)\ge o_\nu(a,-u-u'-1)>-o_w(a,u)-o_y(a,u')$. By (Add) for $B_\vee$,
$\xi:=B_\vee(\nu_l,V\otimes V')\in M^{\rm loc}_i(\cO(1);\mathrm{std}_0)$: for $u\in U^\vee_{i_a}$, $v\in U_{i_a}(Y\otimes Y')$ with $u+v\le-1$,
$o_\nu(a,u)+o''(a,v)\ge o_\nu(a,-v-1)+1-o_\nu(a,-v-1)=1=\mathrm{std}_0(a,-1)$. By (Std) and (K2) (with $h(\cO(1))=1$), $\tau\xi\in A_{\inf}\otimes\cO(1)$.
Now $\mathrm{red}(\xi)=p^s\langle\!\langle V,V'\rangle\!\rangle$: the term $p^m\lambda$ dies in $\mathbf M$, $\pr(\nu_l)=p^s1^{(i)}$, and multiplication by
$1^{(i)}=P_i(1\otimes1)$ fixes $\psi(V\otimes V')$, which lies at $i$ because $V$ does. Since $z=[\pi^\flat]\in W(\mathfrak m^\flat)$,
$\mathrm{red}(z\tau\xi)\in\mathbf S$, i.e.\ $z\tau p^s\langle\!\langle V,V'\rangle\!\rangle\in\mathbf S$, which is both claims ($z\tau$ is a unit of
$W(\C_p^\flat)$ and $\langle\!\langle\,,\rangle\!\rangle$ is $W(\C_p^\flat)$-bilinear).
\emph{Step 2.} Take $\nu$ as in Step 1 (it exists by \cref{p7:gf:walk:start}). The identity $\mathrm{Sh}_{l,0}R_{-t}(a,-u-u'-1)+\mathrm{rb}_{l,t}(a,u+u')=1$
holds for all $a$ (the two terms are $0$ and $1$ for $a<l$; $-t+u+u'+1$ and $t-u-u'$ for $a=l$; $u+u'+1$ and $-u-u'$ for $a>l$). (a) For $g\in\Gamma'$,
$gx'-x'=z\tau k$ with $k\in K_{S'}(i;d')$ (\cref{p7:gf:walk:galois}); the hypothesis and the identity give the positivity of Step 1 for $(w,k)$, so
$(w,gx'-x')=(w,z\tau k)$ is $s$-safe. (b) $gx-x=z\tau k$ with $k\in K_S(i;d)$, and $gw'\in K_{S'}(i;o')$ (\cref{p7:gf:walk:basic}(b)); Step 1 for
$(k,gw')$ shows that $(gx-x,gw')$ is $s$-safe.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace The walk]\label{p7:gf:walk:walk}
Assume the hypotheses of \cref{p7:gf:walk:safe}. Let $\mathrm{cut}$ be a set of letters that meets every orbit of $i\mapsto i^p$ \textup{(}so that every letter has a cut before it\textup{)}, and for
each letter $i$ let $l(i)\ge1$ be least with $i_{l(i)}\in\mathrm{cut}$. Let $s,e,e',\eta\ge0$ and $t(i)\ge0$ ($i\in\mathrm{cut}$). Suppose that for every $i\in\mathrm{cut}$: $p^sE^{t(i)}$ kills the cokernel
of $S^\vee$ at $i$; $x_i\in\mathrm{St}_S(c,i,e;t(i),\eta,l(i))$, $x'_i\in\mathrm{St}_{S'}(c',i,e';t(i),\eta,l(i))$; and either some
$q\in\mathrm{Stop}_S(c,i,e;\eta,l(i))$ makes the move of the second side by $\varphi^{l(i)}x'_{i_{l(i)}}-x'_i$ with $q$ at rest $s$-safe, or some
$q'\in\mathrm{Stop}_{S'}(c',i,e';\eta,l(i))$ makes the move of the first side by $\varphi^{l(i)}x_{i_{l(i)}}-x_i$ with $q'$ at rest $s$-safe. Then for every
$N\ge e+e'+s$ the cup product of $\alpha(c)$ and $p^N\alpha'(c')$ under $P$ is a continuous coboundary.
\end{lemma}
\begin{proof}
For a letter $i$ let $\delta(i)=0$ if $i\in\mathrm{cut}$ and $\delta(i)=l(i)$ otherwise; so $i_{\delta(i)}\in\mathrm{cut}$, and $l(i)=\delta(i_1)+1$ with
$i_{l(i)}=(i_1)_{\delta(i_1)}$ (if $i_1\in\mathrm{cut}$ then $l(i)=1$; otherwise the least cut before $i$ is the least cut before $i_1$, one step further).
Put $X_i=\varphi^{\delta(i)}x_{i_{\delta(i)}}$, $Y_i=\varphi^{l(i)}x_{i_{l(i)}}$, and similarly $X'_i,Y'_i$. Then $Y_i=\varphi(X_{i_1})$, and as $i\mapsto i_1$ is a
bijection, $\varphi(\sum_iX_i)=\sum_iY_i$, $\varphi(\sum_iX'_i)=\sum_iY'_i$. By \cref{p7:gf:walk:frob}(c) all of $X_i,Y_i$ lie at $i$ over $p^ec^{(i)}$, and
$X'_i,Y'_i$ over $p^{e'}c'^{(i)}$; and $\sum_ic^{(i)}=1\otimes c$, because $\sum_iP_i=1$ (the Teichm\"uller lifts $[i]$ run through the
$q_f$-th roots of unity, so $\sum_i[i]^{-m}=0$ for $0<m<q_f$).
\emph{Paths.} If $i\notin\mathrm{cut}$, $X_i=Y_i$ and $X'_i=Y'_i$, and the constant path (all moves $0$) is safe. Let $i\in\mathrm{cut}$, $l=l(i)$, $j=i_l$,
$l_0=l(j)$, $t_0=t(j)$, $t=t(i)$. By \cref{p7:gf:walk:frob}(c), $Y_i\in\mathrm{Pt}_S(c,i,e;\mathrm{Sh}_{l,0}R_{-\eta},\mathrm{Sh}_{l,1}\mathrm{sd}_{t_0,\eta,l_0})$, and
likewise $Y'_i$. If the first side has the stop $q$: the move of the first side by $Y_i-q\in K_S(i;\min(\mathrm{st}_{\eta,l},\mathrm{Sh}_{l,0}R_{-\eta}))$ with
$Y'_i$ at rest is $s$-safe by \cref{p7:gf:walk:safe}(a) (rule $\mathrm{rb}_{l,t_0}$, cokernel of $S^\vee$ killed at $j=i_l$) and the inequality
\textup{(I1)} below; the move of the second side by $Y'_i-x'_i$ with $q$ at rest is the hypothesis; the move of the first side by $q-x_i\in
K_S(i;\min(R_{-\eta},\mathrm{st}_{\eta,l}))$ with $x'_i$ at rest is $s$-safe by \cref{p7:gf:walk:safe}(a) with $l=0$ and \textup{(I2)}; the last move is $0$.
So $(Y_i,Y'_i)\to(x_i,x'_i)$ through $(q,x'_i)$ is a safe path. If the second side has the stop $q'$, symmetrically through $(Y_i,q')$, using
\cref{p7:gf:walk:safe}(b). Here, for all $a,u,v$ ($l_0,l\ge1$):
\begin{equation*}
    \begin{aligned}
\textup{(I1)}&\ \mathrm{rb}_{l,t_0}(a,u+v)\le\min\bigl(\mathrm{st}_{\eta,l},\mathrm{Sh}_{l,0}R_{-\eta}\bigr)(a,u)+\mathrm{Sh}_{l,1}\mathrm{sd}_{t_0,\eta,l_0}(a,v),\\
\textup{(I2)}&\ \mathrm{rb}_{0,t}(a,u+v)\le\min\bigl(R_{-\eta},\mathrm{st}_{\eta,l}\bigr)(a,u)+\mathrm{sd}_{t,\eta,l}(a,v).
    \end{aligned}
\end{equation*}
(I1): for $a<l$ the left side is $1$ and the right side is $\min(\max(0,-u-\eta),0)+1=1$; for $a=l$ both sides are $t_0-u-v$ ($\mathrm{st}=-u$,
$R_{-\eta}(0,u)=-\eta-u$, $\mathrm{sd}_{t_0,\eta,l_0}(0,v)=t_0+\eta-v$); for $a>l$ the left side is $-u-v$ and the right side is $-u+\mathrm{sd}(a-l,v)\ge-u-v$.
(I2): for $a=0$ both sides are $t-u-v$ ($\mathrm{st}_{\eta,l}(0,u)=\max(0,-u-\eta)\ge-\eta-u$); for $0<a<l$ the right side is
$\min(-u,\max(0,-u-\eta))+\eta-v\ge-u-v$; for $a\ge l$ it is $-u-v$.
\emph{Cocycles.} For each $i$, with $j=i_{\delta(i)}\in\mathrm{cut}$, the move of the second side by $gX'_i-X'_i$ with $X_i$ at rest is $s$-safe for every
$g\in\Gamma'$: $gX'_i-X'_i\in K_{S'}(i;\mathrm{Sh}_{\delta,1}\mathrm{sd})$ (\cref{p7:gf:walk:frob}(c), \cref{p7:gf:walk:galois}), $X_i$ has depth
$\mathrm{Sh}_{\delta,1}\mathrm{sd}$, $\mathrm{sd}=\mathrm{sd}_{t(j),\eta,l(j)}$, and \cref{p7:gf:walk:safe}(b) with $l=\delta(i)$ (cokernel killed at $i_\delta=j$) applies, because
$\mathrm{rb}_{\delta,t(j)}(a,u+u')\le\mathrm{Sh}_{\delta,1}\mathrm{sd}(a,u)+\mathrm{Sh}_{\delta,1}\mathrm{sd}(a,u')$ (for $a<\delta$: $1\le2$; for $a=\delta$:
$t-u-u'\le2t+2\eta-u-u'$; for $a>\delta$: $-u-u'\le-u-u'+(\text{non-negative})$).
\emph{Conclusion.} Summing over the letters (\cref{p7:gf:walk:letters}(b)) gives a safe path from $(\varphi x,\varphi x')$ to $(x,x')$ through $(w,w')$, with
$x=\sum X_i$, $x'=\sum X'_i$, $w,w'$ the sums of the middle points, and the cocycle condition for $(x,x')$; $\pr(x)=\pr(w)=p^e(1\otimes c)$ and
$\pr(x')=\pr(w')=p^{e'}(1\otimes c')$. \Cref{p7:gf:walk:pairing} applies with $(e_1,e_2)=(e,e')$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Stops at plain cuts]\label{p7:gf:walk:plain}
Assume the hypotheses of \cref{p7:gf:walk:safe}, with $p^sE^t$ killing the cokernel of $S^\vee$ at $i$. Let $l\ge1$, $\eta,\eta_0\ge0$, and suppose that for
$a<l$ every $u\in U^S_{i_a}$ is $\le\eta$ and every $u'\in U^{S'}_{i_a}$ is $\ge-\eta$. If $x\in\mathrm{Pt}_S(c,i,e;R_{-\eta},\mathrm{pd}_{t,\eta,l,\eta_0})$,
$x'\in\mathrm{Pt}_{S'}(c',i,e';R_{-\eta},\cdot)$ and $x'_0\in\mathrm{Pt}_{S'}(c',i_l,e';R_{-\eta_0},\cdot)$, then $x\in\mathrm{Stop}_S(c,i,e;\eta,l)$, and the move of
the second side by $\varphi^lx'_0-x'$ with $x$ at rest is $s$-safe. The same holds with the two sides exchanged.
\end{lemma}
\begin{proof}
As $\mathrm{pd}\ge\mathrm{sd}_{t,\eta,l}$, \cref{p7:gf:walk:improve}(a) gives $x\in M^{\rm loc}_i(\mathcal E_S;\mathrm{imp}(R_{-\eta},\mathrm{sd}_{t,\eta,l}))$, and
$\mathrm{imp}(R_{-\eta},\mathrm{sd}_{t,\eta,l})\ge\mathrm{st}_{\eta,l}$ at the jumps: for $a=0$ and $u<-\eta$ it is $t+\eta-u\ge\max(0,-u-\eta)$; for $a=0$, $-\eta\le u\le\eta$ it is
$\min(t+\eta-u,0)=0=\mathrm{st}$; for $0<a<l$ and $u<0$ it is $\eta-u\ge\mathrm{st}$, for $0\le u\le\eta$ it is $\min(\eta-u,0)=0=\mathrm{st}$; for $a\ge l$ it is
$-u=\mathrm{st}$. So $x$ is a stop (\cref{p7:gf:walk:basic}(c)). The move vector $\varphi^lx'_0-x'$ lies in $K_{S'}(i;\min(R_{-\eta},\mathrm{Sh}_{l,0}R_{-\eta_0}))$
(\cref{p7:gf:walk:frob}(c), \cref{p7:gf:walk:basic}(c)), and \cref{p7:gf:walk:safe}(b) with rule $\mathrm{rb}_{0,t}$ applies because
$\mathrm{rb}_{0,t}(a,u'+u)\le\min(R_{-\eta},\mathrm{Sh}_{l,0}R_{-\eta_0})(a,u')+\mathrm{pd}_{t,\eta,l,\eta_0}(a,u)$ whenever $u'\ge-\eta$ for $a<l$: for $a=0$ both sides are
$t-u-u'$; for $0<a<l$ the right side is $\min(-u',0)+\eta-u\ge-u-u'$; for $a=l$ it is $(-\eta_0-u')+(\eta_0-u)$; for $a>l$ it is $-u'-u$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Cost of steps under the gap condition]\label{p7:gf:walk:steps}
Let $n\ge0$, $b\in\Z$, and suppose $p$ divides no non-zero integer within $n$ of $0$, $b$ or $-b$. Let $\Sigma_n(b)$ be the set of integers within $n$ of
$0$, $b$ or $-b$. Then $\sum_{y\in\Sigma_n(b)}(v_p(y)+d_\pi)\le(8n+4)d_\pi$, with $v_p(0):=0$.
\end{lemma}
\begin{proof}
$\Sigma_n(b)$ is a union of three intervals of $2n+1$ integers, so it has at most $6n+3\le8n+4$ elements, and $v_p(y)=0$ for each of them.
\end{proof}

\par\medskip\noindent\textbf{Proof of \cref{prop:p7l-walk}.}\
Put $n=6(a+\eta+W)$ and, for each letter $i$, let $b_i=B_i$. Fix $c\in C$,
$c'\in C'$. Each jump $u$ of $S$ or $S'$ at $i$ satisfies $|u|\le\eta$ or $\bigl||u|-B_i\bigr|\le W$ (opposite windows), and $\epsilon_i=\pm1$.

\emph{Case 1: no jump of $S$ or $S'$ lies in $[-a,0)$.} Let $\Sigma_i=\Sigma_n(B_i)$ and $\sigma=(8n+4)d_\pi$. At a letter $i$, by
\cref{p7:gf:walk:start} there is $x^0\in\mathrm{Pt}_S(c,i,\kappa;R_{-a},R_{-a})$. The steps from depth $R_{-a}$ to depth $\mathrm{pd}_{a,\eta,1,0}$ occur only at
$a'=0$ (for $a'\ge1$ both equal $-u$), at the integers $y\in[-u-a,a+\eta-u)$, $u\in U^S_i$; such $y$ is within $a+\eta+W\le n$ of $0$ or $\mp B_i$ (if
$|u|\le\eta$ then $|y|\le a+2\eta$; if $u=\pm(B_i+r)$, $0\le r\le W$, then $|y\pm B_i|\le a+\eta+W$). So (D) and \cref{p7:gf:walk:steps} give
$x\in\mathrm{Pt}_S(c,i,\kappa+\sigma;\mathrm{imp}(R_{-a},\mathrm{pd}_{a,\eta,1,0}),\mathrm{pd}_{a,\eta,1,0})$. As $\mathrm{pd}_{a,\eta,1,0}\ge R_{-a}$ and $\mathrm{imp}(o,d)\ge o$ wherever $d\ge o$ (if $o>0$ it equals $d$, otherwise it is $\min(d,0)\ge o$),
$\mathrm{imp}(R_{-a},\mathrm{pd})\ge R_{-a}$; also $\mathrm{pd}\ge R_0$; and no element of $U^S_i$ lies in $[-a,0)$. So
\cref{p7:gf:walk:improve}(b) ($t=a$, $h_0=0$) gives $x_i\in\mathrm{Pt}_S(c,i,\kappa+\sigma;R_0,\mathrm{pd}_{a,\eta,1,0})$; likewise $x'_i$ for $S'$ (its cokernel is
killed by $p^\kappa E^a$ by hypothesis). Take all letters as cuts, so $l(i)=1$, and $t(i)=a$. The $x_i,x'_i$ are standard points
($R_0\ge R_{-\eta}$, $\mathrm{pd}\ge\mathrm{sd}_{a,\eta,1}$). At a letter $i$ with $\epsilon_i=1$, every $u\in U^S_i$ is $\le\eta$ and every $u'\in U^{S'}_i$ is
$\ge-\eta$ ($U^S_i\subseteq[-\eta,\eta]\cup-[B_i,B_i+W]$, $U^{S'}_i\subseteq[-\eta,\eta]\cup[B_i,B_i+W]$); \cref{p7:gf:walk:plain} with $l=1$, $\eta_0=0$, $t=a$ and
$x=x_i$ (orders $R_0\ge R_{-\eta}$), $x'=x'_i$, $x'_0=x'_{i_1}$ (orders $R_0$) gives a stop of $S$ at $i$ as required in \cref{p7:gf:walk:walk}. If $\epsilon_i=-1$
the roles are exchanged. \Cref{p7:gf:walk:walk} with $e=e'=\kappa+\sigma$, $s=\kappa$ gives the conclusion for $N\ge3\kappa+2\sigma$, in particular for
$N=H\ge3(\kappa+(48(a+\eta+W)+4)d_\pi)=3(\kappa+\sigma)$.

\emph{Case 2: the chart is unramified and $U^{S'}_i\subseteq[-\eta,0]$ for all $i$.} Here $d_\pi=0$, so all steps within $n$ of $0,\pm B_i$ are free
(\cref{p7:gf:walk:steps}). Put $t_1=a+\eta$. \emph{The side $S$:} from $\mathrm{Pt}_S(c,i,\kappa;R_{-a},R_{-a})$, the steps to depth $\mathrm{pd}_{a,t_1,1,0}$ are
$y\in[-u-a,a+t_1-u)$ at level $0$, within $a+t_1+\eta+W\le n$ of $0,\pm B_i$; (D) gives $x_i\in\mathrm{Pt}_S(c,i,\kappa;\mathrm{imp}(R_{-a},\mathrm{pd}_{a,t_1,1,0}),
\mathrm{pd}_{a,t_1,1,0})\subseteq\mathrm{Pt}_S(c,i,\kappa;R_{-t_1},\mathrm{pd}_{a,t_1,1,0})$, since $\mathrm{imp}(R_{-a},\mathrm{pd}_{a,t_1,1,0})\ge R_{-t_1}$ (at level $0$:
if $u<-a$ it is $a+t_1-u$, otherwise $\min(a+t_1-u,0)\ge-t_1-u$ as $u\ge-a\ge-t_1$; above level $0$ it is $-u$). \emph{The side $S'$:} all its jumps are $\le0$,
so by \cref{p7:gf:kill-zpow} with $n=\kappa=0$ some $z^{a'}$ with $(p-1)a'\le0$, i.e.\ $1$, lies in $J^p_0(j)$ for all $j$, and \cref{p7:gf:kill-ideals}(b)
gives $1\in J_0(j)$: $1$ kills the cokernel of $S'$. \Cref{p7:gf:walk:start} and (D) (steps $y\in[-u',a+t_1-u')\subseteq[0,a+t_1+\eta)$, free) give
$x'_i\in\mathrm{Pt}_{S'}(c',i,0;R_0,\mathrm{pd}_{a,t_1,1,0})$, using $\mathrm{imp}(R_0,\mathrm{pd}_{a,t_1,1,0})\ge R_0$ for $u'\le0$. Take all letters as cuts, $t(i)=a$,
$\eta$ replaced by $t_1$; $x_i,x'_i$ are standard points for $(a,t_1,1)$. At a letter with $\epsilon_i=1$, $S$ is $\le\eta\le t_1$ and $S'$ is $\ge-\eta\ge-t_1$:
\cref{p7:gf:walk:plain} ($l=1$, $\eta_0=0$, with $\eta$ there equal to $t_1$) gives the stop $x_i$. At a letter with $\epsilon_i=-1$, every $u\in U^S_i$ is $\ge-\eta$
and $S'$ is $\le0$; we use a stop of $S'$: $\varphi x'_{i_1}\in\mathrm{Pt}_{S'}(c',i,0;\mathrm{Sh}_{1,0}R_0,\mathrm{Sh}_{1,1}\mathrm{pd}_{a,t_1,1,0})$, and deepening it to
depth $\mathrm{pd}_{a,t_1,1,t_1}$ needs only the steps $y\in[1,a+t_1-u')$ at level $0$ (at level $1$ the depth $a+t_1-u'$ already exceeds $t_1-u'$), all free;
(D) gives $q'\in\mathrm{Pt}_{S'}(c',i,0;\mathrm{imp}(\mathrm{Sh}_{1,0}R_0,\mathrm{pd}_{a,t_1,1,t_1}),\mathrm{pd}_{a,t_1,1,t_1})$, and this order function is
$\ge\mathrm{st}_{t_1,1}$ for $u'\in[-\eta,0]$ (level $0$: $\min(a+t_1-u',0)=0\ge\max(0,-u'-t_1)$; level $1$: $t_1-u'$ or $0$, $\ge-u'$; higher: $-u'$), so $q'$ is
a stop (\cref{p7:gf:walk:basic}(c)). The move of the first side by $\varphi x_{i_1}-x_i\in K_S(i;\min(R_{-t_1},\mathrm{Sh}_{1,0}R_{-t_1}))$ with $q'$ at rest is $s$-safe
by \cref{p7:gf:walk:safe}(a) with rule $\mathrm{rb}_{0,a}$, as in the proof of \cref{p7:gf:walk:plain} with the sides exchanged ($u\ge-t_1$ at level $0$,
$\eta_0=t_1$). \Cref{p7:gf:walk:walk} with $e=\kappa$, $e'=0$, $s=\kappa$ gives the conclusion for $N\ge2\kappa$, in particular for $N=H$.

In both cases the cup product of $\alpha(c)$ and $p^H\alpha'(c')$ vanishes in $H^2(K,\Z/p^m(1))$ for all $c,c'$: $P$ has scaled cup coboundaries with exponent $H$.
This proves \cref{prop:p7l-walk}; the facts (Z1'), (Z2) are
\cref{p7:gf:Zfacts}(a),(b), and the four statements of \cref{p7:gf:walk:inputs} are proved after it.

\par\medskip\noindent\textbf{Relation to earlier work.}\
(1) The surjectivity of $\varphi-1$ on Witt vectors of an algebraically closed field and the Artin--Schreier--Witt sequence are classical; that a class killed by restriction to an open subgroup is
killed by the index is classical (B12). (2) What is new here, as far as we know: the explicit exponent, obtained by lifting cocycles to
the Breuil--Kisin lattice of the extension with prescribed orders at the primes $\varphi^a(E)$, the cost $v_p(n)+d_\pi$ per step, and the walk around the
Frobenius orbits of the letters; no source we know states \cref{prop:p7l-walk}. (3) The adapted statements are \cref{p7:gf:walk:asw,p7:gf:walk:pairing}
and \cref{p7:gf:walk:basic}--\cref{p7:gf:walk:steps}, all proved in full.
 \end{proof}

\begin{proof}[Proof of \cref{thm:p7l-generic}\textup{(a)}]
Take the unramified chart ($E=z+p$, $d_\pi=0$), $Y\in\lK(U)$, a crystalline pairing modulo $p^m$ of $Y$ and $L$, and the universal sides
$S$ of $Y$ and $S'$ of $L$, with letter jump sets $\{0\}\cup\bigcup_{\gamma\text{ over }i}U_\gamma$, resp.\ $U'$; they fit the windows since
$0\in[-\eta,\eta]$. Every jump of $S$, $S'$ is $\le B_i+W+\eta\le(p-3)a$. A jump of $S^\vee$ is $0$ or $-(v+v')-1$ with $v,v'$ in opposite
windows; since $\eta\le B_i$ (as $6(a+\eta+W)<B_i$) the two values cannot both lie in $-[B_i,B_i+W]$ or both in $[B_i,B_i+W]$ with the
sign that makes $-(v+v')$ large, so $-(v+v')-1\le B_i+W+\eta\le(p-3)a$. By \cref{lem:p7l-killers}(i) with $(s,t)=(0,a)$, $E^a$ kills all three
cokernels. The hypothesis of (a) is the alternative in \cref{prop:p7l-walk} (the unramified case for $U'\subset[-\eta,0]$), so the cup product
of every $a_Y\in\lZf(Y)$ with every $x\in\lZf(L)$ vanishes ($H=0$ as $\kappa=d_\pi=0$). Hence $\lZf(L)\subset\lcup(\lK(U),L)$ and
$\ldef=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7l-tame}]
Let $e_0=\operatorname{lcm}_{1\le i\le r}(p^i-1)$; then $e_0\le\prod_{i\le r}p^i\le p^{r^2}$ and $p\nmid e_0$. Take a tame chart of
ramification $e_0$: put $f=r!$; since $i\mid f$ for $1\le i\le r$, each $p^i-1$ divides $p^f-1$, so $e_0\mid p^f-1$, and $p\nmid f$ because
$r<p$ (by the hypothesis on $p$). The tame chart is the Kummer chart for $K=\Q_p$ with $f_c=f$, $e_c=e_0$, $W=W(\mathbb F_{p^f})$,
$\pi=\varpi$ with $\varpi^{e_0}=p$, $A=-1$ (so $v=-1$ and $E=p-z^{e_0}$), and $\Gamma'=G_{K'}$, $K'=W[1/p](\varpi)$: as $X^{e_0}-p$ is Eisenstein
over $W$, $K'/W[1/p]$ is totally ramified of degree $e_0$ with uniformiser $\varpi$. As $e_0\mid p^f-1$, $W(\mathbb F_{p^f})$ contains the $e_0$-th roots of unity, so $K'$ is the compositum of
$W(\mathbb F_{p^f})[1/p]$ and the splitting field of $X^{e_0}-p$, hence Galois over $\Q_p$: $\Gamma'$ is normal in $G_{\Q_p}$, of index $e_0f$
prime to $p$. The chart properties (a), (b) after the definition of Kummer charts hold for it. \emph{The tame generator.} Let $\xi\in W(\mathbb F_{p^f})$
be a primitive $e_0$-th root of unity and, for $n\ge0$, $\xi_n\in\mu_{e_0}$ the unique element with $\xi_n^{p^n}=\xi$ ($x\mapsto x^{p^n}$ is
bijective on $\mu_{e_0}$ as $p\nmid e_0$; so $\xi_{n+1}^p=\xi_n$). Let $\varpi_n$ be the $n$-th component of $\varpi^\flat$. The polynomial
$X^{e_0p^n}-p$ is Eisenstein over the ring of integers of the maximal unramified extension $\Q_p^{\rm ur}$, so the inertia group $I_{\Q_p}$ acts transitively on its
roots, among which are $\varpi_n$ and $\xi_n\varpi_n$; as in property (b), the closed sets $\{s\in I_{\Q_p}:s(\varpi_n)=\xi_n\varpi_n\}$ are
non-empty and decreasing in $n$, and compactness gives $s_0\in I_{\Q_p}$ with $s_0(\varpi_n)=\xi_n\varpi_n$ for all $n$. It fixes
$W(\mathbb F_{p^f})$ (inertia fixes the unramified extensions), and $s_0(z)=\eta_0z$ with $\eta_0=[(\bar\xi_n)_n]$, where $(\bar\xi_n)_n\in\cO_{\C_p}^\flat$ is
an element of order dividing $e_0$, hence lies in $\mathbb F_{p^f}\subset\cO_{\C_p}^\flat$; so $\eta_0\in W$, and its residue (the image of $\xi$
in the residue field) is a primitive $e_0$-th root of unity, because reduction is injective on $\mu_{e_0}$. Since \cref{def:p7l-class} gives the
polynomials $q_s$ for every $s\in I_K$, this $s_0$ may serve as the tame generator.
Every lattice in $\lK(U;q)$ or in the dual class is crystalline over $K'$: on $D_{\rm pcris}$ the tame inertia
acts through a cyclic quotient of order dividing $e_0$ because $X^{e_0}-1\in q_s$ kills every $s\in I_K$, and $I_{K'}$ maps to the kernel; wild inertia
acts trivially on $D_{\rm pcris}$ of a potentially crystalline representation whose inertial type is killed by $X^{e_0}-1$ with $p\nmid e_0$.
(That crystallinity may be tested on the inertia group is \cite[Exp.~III, \S5.1.5, Proposition, p.~157]{Fontaine1994}, with $B_{\max}$ in
place of $B_{\rm cris}$ by \cref{p7:gf:bmax}(d), applied with $L=K'$.)
Pick monic $q\in q_{s_0}$, $q'\in q_{s_0^{-1}}$ of degree $\le N$ over $\Z_p$; they kill $s_0$ on $D_{\rm pcris}(Y)$, resp.\ $D_{\rm pcris}(L)$.
Replacing them by their greatest common divisors with $X^{e_0}-1$ (monic divisors of $X^{e_0}-1$ over $\Q_p$, hence over $\Z_p$, their roots being
roots of unity; they still kill $s_0$, as $s_0^{e_0}=1$ on these spaces), we may assume that the roots $\alpha_i$ of $q$ and $\beta_j$ of $q'$
are roots of unity. Then $q''=\prod_{i,j}(X-\alpha_i^{-1}\beta_j^{-1})$ is monic of degree $\deg q\cdot\deg q'\le N^2$ with
coefficients in $\Z_p$ (symmetric in the roots, hence in $\Q_p$, and integral), and it kills $s_0$ on $D_{\rm pcris}((Y\otimes L)^\vee(1))$. Indeed, for a lattice $M$ crystalline over $K'$ put
$D(M)=(B_{\max}\otimes_{\Z_p}M)^{\Gamma'}$. By \cref{p7:gf:bmax}(c) with $L=K'$ (so $G_L=\Gamma'$ and $L_0=W[1/p]$, $K'/W[1/p]$ being totally ramified), $B_{\max}^{\Gamma'}=W[1/p]$,
which contains the $e_0$-th roots of unity and is fixed by $s_0$; as $\Gamma'$ is normal in $G_{\Q_p}$, $s_0$ acts $W[1/p]$-linearly on $D(M)$.
By (B6) of \cref{p7:gf:bk-base}, a $W[1/p]$-basis $(d_k)$ of $D(M)$ is a $B_{\max}$-basis of $B_{\max}\otimes M$ fixed by $\Gamma'$; so an element fixed
by an open subgroup $H\subseteq\Gamma'$ is $\sum_kb_kd_k$ with $b_k\in B_{\max}^H$, which $s_0$ fixes (\cref{def:p7l-class}), and a polynomial kills
$s_0$ on $D_{\rm pcris}(M)$ as soon as it kills $s_0$ on $D(M)$. The same coordinate argument, which uses only (B6) and $B_{\max}^{\Gamma'}=W[1/p]$,
gives $D(Y\otimes_{\Z_p}L)=D(Y)\otimes_{W[1/p]}D(L)$ (the $d_k\otimes d'_l$ form a $\Gamma'$-fixed $B_{\max}$-basis) and, with
$M^*=\Hom_{\Z_p}(M,\Z_p)$ and the dual basis, $D(M^*(1))=D(M)^*\otimes_{W[1/p]}D(\Z_p(1))$, where $D(\Z_p(1))=W[1/p]\,t^{-1}\otimes\varepsilon_1$
($\varepsilon_1$ a generator of $\Z_p(1)$; $t$ is a unit of $B_{\max}$ by (B5)) is fixed by all of $G_{\Q_p}$, as $g(t)=\chi(g)t$ ((B8) in the
proof of \cref{lem:p7l-killers}). This is the argument of \cite[Exp.~III, 1.5.3, pp.~124--125]{Fontaine1994}, where it proves
Prop.~1.5.2 (p.~124) for a $G$-regular ring; here $G$-regularity is not needed. Over $\cO$: after inverting $p$, $Y\otimes_\cO L$ is a
$G_{\Q_p}$-equivariant direct summand of $Y\otimes_{\Z_p}L$ ($F\otimes_{\Q_p}F$ is a product of fields, $F=\cO[1/p]$), and
$\Hom_\cO(M,\cO(1))\cong\Hom_{\Z_p}(M,\Z_p(1))$ through a generator of $\Hom_{\Z_p}(\cO,\Z_p)$, as in the proof of \cref{prop:p7l-duality}; so
$D((Y\otimes_\cO L)^\vee(1))$ is an $s_0$-stable direct summand of $D((Y\otimes_{\Z_p}L)^*(1))=(D(Y)\otimes D(L))^*\otimes D(\Z_p(1))$, on which
$s_0$ acts as the inverse transpose of $s_0\otimes s_0$. Finally $q$ and $q'$ divide $X^{e_0}-1$, whose roots are simple ($p\nmid e_0$) and lie
in $W$; so $s_0$ is diagonalisable on $D(Y)$ with eigenvalues among the $\alpha_i$ and on $D(L)$ with eigenvalues among the $\beta_j$. Hence
$s_0\otimes s_0$ is diagonalisable with eigenvalues among the $\alpha_i\beta_j$, its inverse transpose with eigenvalues among the
$\alpha_i^{-1}\beta_j^{-1}$, and $q''$ kills it. Since $q''$ kills $s_0$ on all of $D((Y\otimes_{\Z_p}L)^*(1))$, it kills $s_0$ on
$D_{\rm pcris}((Y\otimes_{\Z_p}L)^*(1))$ by the coordinate argument, hence on its $G_{\Q_p}$-stable direct summand $D_{\rm pcris}((Y\otimes_\cO L)^\vee(1))$.
All jumps of
the three sides are $\le B+6(W+\eta)=:n$ (opposite windows, as in the previous proof, with $-(v+v')\le B+W+2\eta$). With
$\kappa=r^2(N+1)^2$ and $m_0=r^2$ we have $m_0(\deg+1)\le r^2(N^2+1)\le\kappa$ for all three polynomials and $n+\kappa+2<p$; so
\cref{lem:p7l-killers}(ii) gives that $p^\kappa$ kills the three cokernels. Apply \cref{prop:p7l-walk} with $a=0$ (no jump lies in the empty
interval $[0,0)$), the gap condition holding because $p>B+6(W+\eta)$ exceeds every integer within $6(\eta+W)$ of $0,\pm B$. As $p\nmid e_0$,
$d_\pi=1$, and $3(\kappa+48(\eta+W)+4)\le3\kappa+150(\eta+W+1)$. Hence the stated exponent.
\end{proof}

\subsubsection*{The remaining two and a half theorems}
\Cref{thm:p7l-generic}(b) needs, beyond \cref{prop:p7l-walk}, the \emph{few low jumps} proposition: on an unramified chart with the
hypotheses of \cref{thm:p7l-generic}, the universal side of $L$ has a $\Z_p$-submodule $V\subset\lZf(L)$ of colength
$\le11\sum_i f\,(\mu_i(a+1)+\operatorname{rk}L\,(W+1))$, where $\mu_i$ bounds the number of low jumps (counted with multiplicity) at each $\gamma$ over the letter $i$, such that $P$ has scaled cup
coboundaries with exponent $0$ on $V$ for every paired side with jumps in the opposite windows. Given it, (b) follows exactly as (a): $V\subset\lcup$, and summing over the
$p^f-1$ letters the number of embeddings over a letter gives $\le[\cO:\Z_p]$, whence the bound after normalising lengths. \Cref{thm:p7l-sparse,thm:p7l-anypattern} need the walk with \emph{cuts}: a letter at which
$p^\kappa E^s$ kills the cokernels although $E^a$ does not kill them everywhere; with sparse thick letters (no three within $J$ Frobenius
steps) a cut occurs within $2J+1$ letters, and the long-gap lemma bridges the gap at cost
$p^{4\delta}$; with any pattern one pays $K'$ at each letter.
\par\medskip\noindent\textbf{What is proved here.}\
This subsection proves \cref{thm:p7l-sparse,thm:p7l-anypattern}, states the few-low-jumps
proposition precisely (\cref{p7:gf:fl-prop}) and derives \cref{thm:p7l-generic}(b) from it, \emph{modulo} the base items cited without having been opened. The statements of the proof of
\cref{prop:p7l-walk} enter through \cref{p7:gf:cut-imports}; those of \cref{p7:gf:walk:inputs} are proved after it, and the chart facts
(Z1$'$), (Z2) used below are \cref{p7:gf:Zfacts}(a),(b). It is organised as a sequence of lemmas
that can be refereed separately:
\begin{enumerate}[label=(\arabic*)]
\item arithmetic of windows and costs (\cref{p7:gf:cut-vp-sum,p7:gf:cut-two-windows,p7:gf:cut-count}), pure number theory;
\item combinatorics of cuts (\cref{p7:gf:cut-sparse-comb,p7:gf:cut-any-comb}), pure combinatorics;
\item the cokernel at a thin cut (\cref{p7:gf:cut-thinkill}), an application of the ideal calculus of the proof of
\cref{lem:p7l-killers};
\item the long-gap lemma (\cref{p7:gf:cut-longgap}), proved from the frame theorem by an expansion in powers of $E$;
\item the scheme of cuts (\cref{p7:gf:cut-scheme}), which feeds points into the walk of \cref{prop:p7l-walk};
\item the two choices of cuts and constants (\cref{p7:gf:cut-sparse,p7:gf:cut-any}) and the proofs of the two theorems;
\item few low jumps: \cref{p7:gf:fl-prop}, the proofs of its inputs (FL1), (FL3) and (FL2) (the last from \cref{p7:gf:fl2:len} on), its proof from (FL1)--(FL3), and the
proof of \cref{thm:p7l-generic}(b).
\end{enumerate}
Parts (1), (2) and the inequalities between systems of orders in (5), (6) were tested by script on small cases.

\par\medskip\noindent\textbf{Idea.}\
\Cref{prop:p7l-walk} needs one killer $p^\kappa E^a$ that works at every letter. When the far windows are large and differ from
letter to letter, no such killer is cheap. Instead one marks some letters as \emph{cuts}: at a cut the cokernels are killed by
$p^\kappa E^{s_i}$, either because the next $J$ letters have small jumps (a \emph{thin} cut, \cref{p7:gf:cut-thinkill}), or because
the chart is unramified and a shift $s_i<\beta_i$ is allowed. Between two consecutive cuts nothing moves: the walk of the proof of
\cref{prop:p7l-walk} carries the points of the last cut forward by Frobenius. At a cut one side must be able to \emph{rest} while
the other moves. If all letters since the previous cut have the same sign, the side that is ``down'' there rests at its own standard
point (a plain cut). Otherwise there is exactly one letter of the other sign with a large window (the \emph{pivot}), $J+1$ letters
after the previous cut, and the long-gap lemma produces a point that is deep at the pivot, at the price $p^{4\delta}$; that point
is the resting place. A cut must occur at least once every $2J+1$ letters. For sparse thick letters the thin cuts suffice
(\cref{p7:gf:cut-sparse-comb}); for an arbitrary pattern ($J=1$) the cuts are the thick letters and the letters followed by a thin
one, with a shift $\lfloor b/p\rfloor-7K'$ at the letters followed by a thick one (\cref{p7:gf:cut-any-comb}).

\par\medskip\noindent\textbf{Vocabulary.}\
We use the definitions and the notation of the proof of \cref{prop:p7l-walk} (\cref{p7:gf:walk:defs,p7:gf:walk:safedef}) without
change: the letter $i_a$ with $i_a^{\,p^a}=i$ (the letter $a$ steps before $i$; so $(i_a)_b=i_{a+b}$ and $(i^p)_{a+1}=i_a$); the modules
$M^{\rm loc}(T)$, $N^{\rm loc}(T)$; forms of type $u$ at a letter; the vectors $M^{\rm loc}_i(T;o)$ with orders $o$ at $i$; the vectors over $0$,
$K_S(i;o)$; the points $\mathrm{Pt}_S(c,i,e;o,d)$ (at the letter $i$, over $p^ec$, with orders $o$ and depth $d$); the order functions $R_t$,
$\mathrm{std}_l$, $\mathrm{Sh}_{l,n}$, $\mathrm{imp}$, $\mathrm{sd}_{t,\eta,l}$, $\mathrm{pd}_{t,\eta,l,h}$, $\mathrm{st}_{\eta,l}$, $\mathrm{rb}_{l,t}$;
the standard points $\mathrm{St}_S(c,i,e;t,\eta,l)=\mathrm{Pt}_S(c,i,e;R_{-\eta},\mathrm{sd}_{t,\eta,l})$ and the stops
$\mathrm{Stop}_S(c,i,e;\eta,l)=\mathrm{Pt}_S(c,i,e;\mathrm{st}_{\eta,l},\mathrm{st}_{\eta,l})$; and the $s$-safe moves ``of the first side by $v$ with
$q'$ at rest'' and ``of the second side by $v'$ with $q$ at rest''. We also say ``safe for $s$'' for ``$s$-safe''. Inequalities between
order functions are meant at the jumps ($u\in U_{i_a}(T)$ at the level $a$). The letters are those of $K$ (the convention fixed with the
definition of Kummer charts); \ThisDocument{} uses only the natural chart of $K$ and, for $K$ unramified, the unramified chart, whose residue
field is that of $K$. Two further notations: for $\omega\colon\Z\to\Z$,
\[
\mathrm{std}_l^{\,\omega}(a,u)=\mathrm{std}_l(a,u)+[a=0]\,\omega(u),
\]
written $\mathrm{std}_l^{\,A}$ when $\omega$ is the constant $A$; and the \emph{cost} of the step $(a,m)$, $a\ge0$, $m\in\Z$,
\[
\operatorname{cost}(a,m)=v_p(m)+d_\pi+3a\qquad(v_p(0)=0),
\]
which is the cost of a step in the depth lemma (D) of \cref{p7:gf:walk:inputs}.

\begin{lemma}[\NumberTag{IW}\,\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Statements of the proof of \cref{prop:p7l-walk}, in the form used here]\label{p7:gf:cut-imports}
Let $S,S'$ be sides over a Kummer chart, paired by $P$, with Tate dual side $S^\vee$.
\begin{enumerate}[label=\textup{(I\arabic*)}]
\item \emph{(Points from a killer.)} If $p^\kappa E^s$ kills the cokernel of $S$ at $i$, then $\mathrm{Pt}_S(c,i,\kappa;R_{-s},R_{-s})\ne\emptyset$
for every $c\in C$.
\item \emph{(Cost lemma.)} Let $x\in\mathrm{Pt}_S(c,i,e;o_1,o_0)$, let $I$ be a finite set of steps containing every $(a,m)$ with
$o_0(a,u)\le m<o(a,u)$ for some $u\in U^S_{i_a}$, and let $e'\ge e+\sum_{(a,m)\in I}\operatorname{cost}(a,m)$. Then
$\mathrm{Pt}_S(c,i,e';o',o)\ne\emptyset$ for every $o'\le\mathrm{imp}(o_1,o)$.
\item \emph{(Frobenius.)} $\varphi^l$ maps $\mathrm{Pt}_S(c,i_l,e;o,d)$ into $\mathrm{Pt}_S(c,i,e;\mathrm{Sh}_{l,0}(o),\mathrm{Sh}_{l,1}(d))$.
\item \emph{(Monotony.)} $\mathrm{Pt}_S(c,i,e;o_1,d_1)\subseteq\mathrm{Pt}_S(c,i,e;o_2,d_2)$ if $o_2\le o_1$ and $d_2\le d_1$. A point
with orders $o$ has depth $o$. Two points $x\in\mathrm{Pt}_S(c,i,e;o_1,d_1)$, $w\in\mathrm{Pt}_S(c,i,e;o_2,d_2)$ have
$w-x\in K_S(i;\min(o_1,o_2))$.
\item \emph{(A gap in the jumps is a gap in the pole order.)} If $t,h\ge0$, $x\in\mathrm{Pt}_S(c,i,e;o,d)$ with $o\ge R_{-t}$ and $d\ge R_0$, and no element of $U^S_i$ lies in $[-t,-h)$, then $x\in\mathrm{Pt}_S(c,i,e;R_{-h},d)$.
\item \emph{(Safe moves at rest.)} Let $p^\kappa E^t$ kill the cokernel of $S^\vee$ at $i_l$. If $y\in K_S(i;o)$,
$x'\in\mathrm{Pt}_{S'}(c',i,e';o',d')$ and $\mathrm{rb}_{l,t}(a,u+u')\le o(a,u)+d'(a,u')$ for all $a$, $u\in U^S_{i_a}$, $u'\in U^{S'}_{i_a}$,
then the move of the first side by $y$ with $x'$ at rest is safe for $\kappa$. Symmetrically for moves of $S'$ with a point of $S$ at rest.
\item \emph{(Plain stops.)} Let $l>0$, $\eta,\eta_0\ge0$, and let $p^\kappa E^t$ kill the cokernel of $S^\vee$ at $i$. Suppose that for $a<l$ every element of
$U^S_{i_a}$ is $\le\eta$ and every element of $U^{S'}_{i_a}$ is $\ge-\eta$. If $x\in\mathrm{Pt}_S(c,i,e;R_{-\eta},\mathrm{pd}_{t,\eta,l,\eta_0})$,
$x'\in\mathrm{Pt}_{S'}(c',i,e';R_{-\eta},d')$ and $x_0'\in\mathrm{Pt}_{S'}(c',i_l,e';R_{-\eta_0},d_0')$, then $x\in\mathrm{Stop}_S(c,i,e;\eta,l)$
and the move of the second side by $\varphi^lx_0'-x'$ with $x$ at rest is safe for $\kappa$. Symmetrically with $S,S'$ exchanged.
\item \emph{(The walk.)} Let a set of letters, the \emph{cuts}, be given such that every letter has a cut before it; let $l(i)>0$ be the
least $a>0$ with $i_a$ a cut, and let $t(i)\ge0$. Suppose that at each cut $i$: $p^\kappa E^{t(i)}$ kills the cokernel of $S^\vee$ at $i$;
$x_i\in\mathrm{St}_S(c,i,e;t(i),\eta,l(i))$, $x'_i\in\mathrm{St}_{S'}(c',i,e';t(i),\eta,l(i))$; and either some $q\in\mathrm{Stop}_S(c,i,e;\eta,l(i))$
makes the move of the second side by $\varphi^{l(i)}x'_{i_{l(i)}}-x'_i$ with $q$ at rest safe for $\kappa$, or some
$q'\in\mathrm{Stop}_{S'}(c',i,e';\eta,l(i))$ makes the move of the first side by $\varphi^{l(i)}x_{i_{l(i)}}-x_i$ with $q'$ at rest safe for $\kappa$.
Then for $N\ge e+e'+\kappa$ the cup product of $\alpha(c)$ and $p^N\alpha'(c')$ under $P$ is a continuous coboundary on $G_K$.
\item \emph{(A standard point of a side that is down is a stop.)} If $l>0$, every element of $U^S_{i_a}$ is $\le\eta$ for $a<l$, and
$x\in\mathrm{St}_S(c,i,e;t,\eta,l)$, then $x\in\mathrm{Stop}_S(c,i,e;\eta,l)$.
\item \emph{(Depth step at $E$.)} For every integer $n\ne0$ there are $g\in\Gamma'$, a unit $\omega$ of $A_{\inf}$ and $\upsilon,X\in A_{\inf}$
with $g(E)=\omega E$, $E\mid\upsilon X-p^{\operatorname{cost}(0,n)}$ and $z\tau X=\omega^n-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each item except (I9) and (I10) is a statement of the proof of \cref{prop:p7l-walk}, with $s=\kappa$ where that proof writes $p^s$:
(I1) is \cref{p7:gf:walk:start}. (I2) is (D) of \cref{p7:gf:walk:inputs} with $(o,d,d')=(o_1,o_0,o)$, which gives a point in
$\mathrm{Pt}_S(c,i,e';\mathrm{imp}(o_1,o),o)$, followed by the monotonicity of \cref{p7:gf:walk:basic}(c). (I3) is \cref{p7:gf:walk:frob}(c). (I4) is
\cref{p7:gf:walk:basic}(c); its first sentence says that $gx-x$ has orders $o$ when $x$ has. (I5) is the last sentence of
\cref{p7:gf:walk:improve}(b) with $h_0=h$. (I6) is \cref{p7:gf:walk:safe}(a), (b). (I7) is \cref{p7:gf:walk:plain}. (I8) is
\cref{p7:gf:walk:walk}, whose hypothesis on the cuts (they meet every orbit of $i\mapsto i^p$) says that every letter has a cut before it.

(I9) As $x$ has depth $\mathrm{sd}=\mathrm{sd}_{t,\eta,l}$, \cref{p7:gf:walk:improve}(a) gives $x\in M^{\rm loc}_i(\mathcal E_S;\mathrm{imp}(R_{-\eta},\mathrm{sd}))$.
We show $\mathrm{imp}(R_{-\eta},\mathrm{sd})(a,u)\ge\mathrm{st}_{\eta,l}(a,u)$ for $u\in U^S_{i_a}$. Level $0$: if $u<-\eta$, $R_{-\eta}(0,u)>0$ and
$\mathrm{imp}=t+\eta-u\ge-u-\eta=\mathrm{st}_{\eta,l}(0,u)$ (note $l>0$); if $-\eta\le u\le\eta$, $\mathrm{imp}=\min(t+\eta-u,0)=0=\mathrm{st}_{\eta,l}(0,u)$.
Levels $0<a<l$: if $u<0$, $R_{-\eta}(a,u)=-u>0$ and $\mathrm{imp}=\eta-u\ge\max(0,-u-\eta)$; if $0\le u\le\eta$, $\mathrm{imp}=\min(\eta-u,0)=0=
\mathrm{st}_{\eta,l}(a,u)$. Levels $a\ge l$: $R_{-\eta}(a,u)=\mathrm{sd}(a,u)=-u$, so $\mathrm{imp}=-u=\mathrm{st}_{\eta,l}(a,u)$ (if $-u\le0$, $\min(-u,0)=-u$).
So $x$ has orders $\mathrm{st}_{\eta,l}$, and the last clause of \cref{p7:gf:walk:basic}(c) makes it a stop. (This is the first half of the proof of
\cref{p7:gf:walk:plain}, which needs only the hypothesis on $U^S$.)

(I10) is \cref{p7:gf:cut-depthstep} below, with $g=\gamma_1$. (It is also the case $a=0$ of \cref{p7:gf:wi:arith}, proved there with a different
computation of $v(P'(\pi))$.)

\emph{Inherited.} All items rest on clauses of \cref{p7:gf:frame}, hence on the base items cited without having been opened. Beyond that: (I5) and (I9) use (B13) (through \cref{p7:gf:walk:improve}(a)); (I3) uses
(Z1$'$), (Z2) (through \cref{p7:gf:walk:galois}), which are \cref{p7:gf:Zfacts}(a),(b); (I2) uses the depth lemma (D) of \cref{p7:gf:walk:inputs}
and (I6), (I7), (I8) use (Add), (Std), (Str) there, all four proved after that proposition.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Depth step at $E$]\label{p7:gf:cut-depthstep}
Let $\gamma_1\in\Gamma'$ with $\gamma_1(z)=[\varepsilon]z$, and let $\omega=1+z\tau w$ be the unit with $\gamma_1(E)=E\omega$
\textup{(}\cref{p7:gf:kill-chart}(b)\textup{)}. For every integer $n\ne0$ there are $X,\upsilon\in A_{\inf}$ with $z\tau X=\omega^n-1$ and
$E\mid\upsilon X-p^{v_p(n)+d_\pi}$.
\end{lemma}
\begin{proof}
Let $v$ be the valuation of $\C_p$ with $v(p)=1$, so that for $x,y\in\cO_{\C_p}$, $x\mid y$ if and only if $v(x)\le v(y)$. Write $e=e_c$. For
$s=\sum_kw_kZ^k\in W[[Z]]$ put $s(\pi)=\sum_k\theta(w_k)\pi^k$ (convergent, as $v(\pi)=1/e>0$); $s\mapsto s(\pi)$ is a ring homomorphism
$W[[Z]]\to\cO_{K'}$, and $\theta(s(z))=s(\pi)$, because $\theta$ is a ring homomorphism with $\theta(z)=\pi$ and maps $z^NA_{\inf}+p^NA_{\inf}$
into $\pi^N\cO_{\C_p}+p^N\cO_{\C_p}$. We identify $\mathfrak S$ with $W[[Z]]$ through $z\leftrightarrow Z$ where convenient.

\emph{Step 1: an Eisenstein polynomial.} Let $P\in W[1/p][Z]$ be the minimal polynomial of $\pi$; it has degree $e=[K':W[1/p]]$ (as
$K'=W[1/p](\pi)$). Its roots are the conjugates of $\pi$, which have the valuation $1/e$ of $\pi$ (the valuation extends uniquely to
$\overline{\Q}_p$). Hence its coefficients $a_k$ ($k<e$; $a_e=1$), up to sign elementary symmetric functions of the roots, have $v(a_k)\ge(e-k)/e>0$,
and as $v(W[1/p]^\times)=\Z$, $v(a_k)\ge1$ for $k<e$; in particular $P\in W[Z]$. Now $P'(\pi)=e\pi^{e-1}+\sum_{1\le k<e}ka_k\pi^{k-1}$, and the
non-zero terms have valuations $v_p(e)+(e-1)/e$ and $v_p(k)+v(a_k)+(k-1)/e$, which lie in the distinct classes $(e-1)/e$ and $(k-1)/e$ of
$\Q/\Z$. So no two are equal, and $v(P'(\pi))$ is their minimum, at most $v_p(e)+(e-1)/e$. If $e=1$, $P=Z-\pi$ and $v(P'(\pi))=0=d_\pi$; if
$e>1$, $v(P'(\pi))<v_p(e)+1=d_\pi$. In both cases $v(P'(\pi))\le d_\pi$; and $P'(\pi)\ne0$ ($P$ is irreducible over a field of characteristic $0$).

\emph{Step 2: $P=EG$ in $W[[Z]]$.} Let $E(Z)=Z^eA(Z)+p$ and $B=A^{-1}\in W[[Z]]$. For $f\in W[[Z]]$ write $f=f_{<e}+Z^ef_1$ with $\deg f_{<e}<e$;
since $Z^e=B(E-p)$, $f=f_{<e}+T(f)+E\,Bf_1$ with $T(f)=-pBf_1$. By induction $f=\sum_{j<N}T^j(f)_{<e}+T^N(f)+E\sum_{j<N}B\,T^j(f)_1$, and
$T^j(f)\in p^jW[[Z]]$. Letting $N\to\infty$ (coefficientwise $p$-adic convergence), $f=R+Eh$ with $R\in W[Z]$ of degree $<e$ and $h\in W[[Z]]$.
For $f=P$: $E(\pi)=\theta(E)=0$, so $R(\pi)=P(\pi)=0$, and $R=0$ because $\deg R<e=\deg P$. So $P=EG$ with $G\in W[[Z]]$. Differentiating
formally and evaluating at $\pi$: $P'(\pi)=E'(\pi)G(\pi)$ with $G(\pi)\in\cO_{K'}$. Hence $E'(\pi)\ne0$ and $v(E'(\pi))\le v(P'(\pi))\le d_\pi$.

\emph{Step 3: $\omega-1$.} Write $E=\sum_ke_kz^k$ ($e_k\in W$). As in the proof of \cref{p7:gf:kill-chart}(b), $\gamma_1(E)-E=\mu zQ$ with
$Q=\sum_{k\ge1}e_k[k]_{[\varepsilon]}z^{k-1}$, and $\mu=\tau uE$ (\cref{p7:gf:kill-chart}(a)). So $E(\omega-1)=z\tau E\,uQ$, and as $A_{\inf}$ is a
domain, $\omega-1=z\tau X_1$ with $X_1=uQ$. Since $\theta([\varepsilon])=1$, $\theta(Q)=\sum_kk\,\theta(e_k)\pi^{k-1}=E'(\pi)$ (by the
continuity used above). With $\theta(\tau)=\zeta_p-1$ and $\theta(u)\in\cO_{\C_p}^\times$, the element $\delta=\theta(\omega)-1=\pi(\zeta_p-1)\theta(u)E'(\pi)$
is non-zero with $v(\delta)=1/e+1/(p-1)+v(E'(\pi))>1/(p-1)$.

\emph{Step 4: lifting the exponent.} Let $y\in\cO_{\C_p}$ with $v(y-1)>1/(p-1)$ and $m\ge1$. Then $v(y^m-1)=v_p(m)+v(y-1)$. Indeed, put
$\delta'=y-1$. If $p\nmid m$, $y^m-1=m\delta'+\sum_{j\ge2}\binom mj\delta'^j$ and the sum has valuation $\ge2v(\delta')>v(\delta')=v(m\delta')$. If
$m=p$, $y^p-1=p\delta'+\sum_{1<j<p}\binom pj\delta'^j+\delta'^p$, where the middle terms have valuation $\ge1+2v(\delta')$ and
$v(\delta'^p)=pv(\delta')>1+v(\delta')$ because $(p-1)v(\delta')>1$; so $v(y^p-1)=1+v(\delta')>1/(p-1)$. The general case follows by writing
$m=p^km'$ with $p\nmid m'$ and applying the case $m=p$ $k$ times, then the case $p\nmid m$.

\emph{Step 5.} For $n\ge1$ put $X=X_1\sum_{j<n}\omega^j$; for $n\le-1$ put $X=-\omega^nX_1\sum_{j<|n|}\omega^j$. In both cases
$z\tau X=\omega^n-1$. Applying $\theta$: $\theta(z\tau)\theta(X)=\theta(\omega)^n-1$, and $v(\theta(\omega)^n-1)=v(\theta(\omega)^{|n|}-1)=v_p(n)+v(\delta)$ by Step 4
($\theta(\omega)$ is a unit). As $v(\theta(z\tau))=1/e+1/(p-1)$, Step 3 gives $v(\theta(X))=v_p(n)+v(\theta(u)E'(\pi))\le v_p(n)+d_\pi=:c$. So
$p^c=\theta(X)b$ with $b\in\cO_{\C_p}$; by (B1) $b=\theta(\upsilon)$ with $\upsilon\in A_{\inf}$, and $\upsilon X-p^c\in\ker\theta=EA_{\inf}$ (B1 and
\cref{p7:gf:kill-chart}(a)).
\end{proof}

\subsubsection*{(1) Arithmetic of windows and costs}
For $n\ge0$ and $c\in\Z$ put $\mathrm{TW}(n,c)=[-n,n]\cup[c-n,c+n]\subset\Z$ (the integers within $n$ of $0$ or of $c$); $\log_p$ denotes
the integer part $\lfloor\log_pH\rfloor$ ($=0$ for $H<p$).

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}]\label{p7:gf:cut-vp-sum}
Let $p$ be prime, $m,n,H\ge0$, $c\in\Z$, with $n\le pm$ and $|c|+n\le H$. Then $\sum_{k=c-n}^{c+n}v_p(k)\le4m+\log_pH$.
\end{lemma}
\begin{proof}
Let $L=\log_pH$. Each $k\ne0$ in the interval has $p^{v_p(k)}\le|k|\le H$, so $v_p(k)\le L$ and $v_p(k)=\#\{j<L:\ p^{j+1}\mid k\}$; for
$k=0$, $v_p(0)=0$ is at most this count. Exchanging the sums, the left side is at most
$\sum_{j<L}\#\{k\in[c-n,c+n]:\ p^{j+1}\mid k\}$. An interval of $2n+1$ integers contains at most $\lfloor2n/q\rfloor+1$ multiples of $q$,
and $\lfloor2n/p^{j+1}\rfloor\le\lfloor2m/p^j\rfloor$ as $n\le pm$. Finally $\sum_{j<L}\lfloor2m/p^j\rfloor\le2m\sum_{j\ge0}p^{-j}=2mp/(p-1)\le4m$,
and the terms $+1$ add $L$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}]\label{p7:gf:cut-two-windows}
Let $p$ be prime, $d,m,n,H\ge0$, $c\in\Z$, with $n\le pm$ and $|c|+n\le H$. Then
$\sum_{k\in\mathrm{TW}(n,c)}(v_p(k)+d)\le8m+2\log_pH+(4n+2)d$.
\end{lemma}
\begin{proof}
Apply \cref{p7:gf:cut-vp-sum} to the two intervals (for $[-n,n]$ with $c=0$, as $n\le H$), and count at most $4n+2$ elements.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}]\label{p7:gf:cut-count}
Let $p$ be prime and $J,d,e,\omega,\omega',\kappa,a,c,n\ge0$ with $c\le J(d\omega'+v_p(\omega'!))$, $n\le a/p^J+\omega'/(p-1)$, $(p-1)a\le e(\omega+\kappa)$,
$8e\le p^{J+1}$ and $2Jd\omega'+(2J+4)\omega'/(p-1)+8e\omega/p^{J+1}\le\kappa$. Then $c+n+v_p(n!)\le\kappa$.
\end{lemma}
\begin{proof}
By Legendre, $v_p(\omega'!)\le\omega'/(p-1)$ and $v_p(n!)\le n$; so the left side is at most $J(d\omega'+\omega'/(p-1))+2n$. As $p\le2(p-1)$,
$pa\le2e(\omega+\kappa)$, and $a/p^J=pa/p^{J+1}\le2e\omega/p^{J+1}+(8e/p^{J+1})\kappa/4\le2e\omega/p^{J+1}+\kappa/4$. Hence the left side is at most
$\tfrac12\bigl(2Jd\omega'+(2J+4)\omega'/(p-1)+8e\omega/p^{J+1}\bigr)+\kappa/2\le\kappa$.
\end{proof}

\subsubsection*{(2) Combinatorics of cuts}
Let $\mathcal T$ be a set of letters (the \emph{thick} ones) and $J\ge1$. Say that $\mathcal T$ is \emph{$J$-sparse} if there are no
letters $i$ and $1\le s,s'\le J$ with $i$, $i^{p^s}$ and $i^{p^{s+s'}}$ all in $\mathcal T$; this is the hypothesis of
\cref{thm:p7l-sparse}. Say that a letter $j$ has \emph{thin successors} if none of $j^{p^t}$, $1\le t\le J$, is thick.

\begin{lemma}[\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace Sparse thick letters]\label{p7:gf:cut-sparse-comb}
Let $\mathcal T$ be $J$-sparse and $i$ a letter.
\textup{(a)} If $j$ is thick and does not have thin successors, then $j_{J+1}$ has thin successors.
\textup{(b)} Some $l\in[1,2J+1]$ has $i_{l}$ with thin successors.
\textup{(c)} Let $l$ be the least $l>0$ with $i_{l}$ with thin successors. If $0\le r<l$ and $i_{r}$ is thick, then $r=0$ or $r+J+1=l$.
\end{lemma}
\begin{proof}
(a) Let $j'=j_{J+1}$ and suppose $j'^{p^n}$ is thick for some $1\le n\le J$. As $j$ does not have thin successors, $j^{p^t}$ is thick
for some $1\le t\le J$. Now $j'^{p^n}$, $(j'^{p^n})^{p^{J+1-n}}=j$ and $j^{p^t}$ are thick, with gaps $J+1-n,t\in[1,J]$: this contradicts
sparseness. (b) If $i_{J+1}$ has thin successors take $l=J+1$. Otherwise $(i_{J+1})^{p^n}=i_{r}$ is thick for some $1\le n\le J$,
$r=J+1-n\in[1,J]$. If $i_{r}$ has thin successors take $l=r$; otherwise (a) applies to $j=i_{r}$ and $l=r+J+1\le2J+1$ works.
(c) Let $0<r<l$. If $l-r\le J$, then $i_{r}=(i_{l})^{p^{l-r}}$ would be a thick successor of $i_{l}$; so $r+J+1\le l$. As $r<l$, $i_{r}$
does not have thin successors (minimality of $l$), so by (a) $i_{r+J+1}$ has thin successors; minimality gives $r+J+1\ge l$.
\end{proof}

For the scheme we fix: signs $\epsilon_j\in\{\pm1\}$, starts $\beta_j\ge0$ and shifts $s_j\ge0$ for all letters $j$, and integers
$\eta\ge1$, $V,J\ge0$, $s_0,\omega\ge0$. Let $i$ be a letter and $l>0$, $0\le t<l$. We say that $i$ is \emph{plain} over $l$ letters if for
some sign $\rho$ every $a<l$ has $\epsilon_{i_{a}}=\rho$ or $\beta_{i_{a}}+V\le\eta$. We say that $i$ has a \emph{long gap} over $l$
letters with pivot $i_{t}$ if: the chart is unramified and $p\ge5$; $s_{i_{l}}=0$; $t+J+1=l$;
$s_0+\omega\sum_{a=0}^Jp^a<\beta_{i_{t}}$; every $a<l$ with $a\ne t$ has $\epsilon_{i_{a}}\ne\epsilon_{i_{t}}$ or $\beta_{i_{a}}+V\le\eta$;
$\eta\le\omega$; and $\beta_{i_{a}}+V\le\omega$ for $t<a<l$.

\begin{lemma}[\NumberTag{ALG}\enspace Plain cut or long gap]\label{p7:gf:cut-any-comb}
\textup{(a) (Sparse.)} Let $\mathcal T$ be $J$-sparse, $\beta_j=b$ for thick $j$ and $\beta_j=G$ otherwise, $G+V\le\eta$, all $s_j=0$,
$s_0=\lfloor(b+10\eta)/(p-3)\rfloor+1$ (for $p\ge5$), $\omega=\eta$. Let $l$ be as in \cref{p7:gf:cut-sparse-comb}(c). Suppose that either
the chart is unramified, $p\ge7$ and $10p^J\eta\le b$, or $\epsilon$ is constant. Then $i$ is plain over $l$ letters or has a long gap
over $l$ letters with some pivot.
\textup{(b) (Any pattern, $J=1$.)} Let the chart be unramified, $p\ge7$, $K'\ge1$, $0<G\le b<K'p^2$, $V+4\eta\le W\le K'$, $\beta_j=b$ for
thick $j$ and $\beta_j=G$ otherwise, $s_j=\max(0,\lfloor b/p\rfloor-7K')$ if $j^p$ is thick and $s_j=0$ otherwise, $s_0=\lfloor b/p\rfloor+12K'$,
$\omega=G+W$. Call $j$ a \emph{cut} if $s_j<\beta_j$. Then every thick letter and every letter $j$ with $j^p$ thin is a cut; for every $i$
one of $i_{1}$, $i_{2}$ is a cut; and if $l\in\{1,2\}$ is least with $i_{l}$ a cut, then $i$ is plain over $l$ letters or has a long gap
over $l$ letters with pivot $i$ itself $(t=0)$.
\end{lemma}
\begin{proof}
(a) If $i$ is not plain with $\rho=\epsilon_i$, some $t<l$ has $\epsilon_{i_{t}}\ne\epsilon_i$ and $\beta_{i_{t}}+V>\eta$; then $i_{t}$ is
thick (for thin letters $\beta+V=G+V\le\eta$), $t\ne0$, and $\epsilon$ is not constant, so the chart is unramified, $p\ge7$, $10p^J\eta\le b$.
By \cref{p7:gf:cut-sparse-comb}(c), $t+J+1=l$, and every thick $i_{a}$ with $a<l$ has $a\in\{0,t\}$. So for $a<l$, $a\ne t$: either $a=0$,
where $\epsilon_i\ne\epsilon_{i_{t}}$, or $i_{a}$ is thin and $\beta+V\le\eta$; and for $t<a<l$, $i_{a}$ is thin, $\beta+V\le\eta=\omega$.
$s_{i_{l}}=0$. It remains to show $s_0+\eta\sum_{a\le J}p^a<b$. Since $\sum_{a<J}p^a<p^J$, the sum is $\le2p^J$; and $p-3\ge4$. With
$10p^J\eta\le b$ we get $2p^J\eta\le b/5$ and $10\eta\le b/p^J\le b/7$, so $s_0+\eta\sum p^a\le(b+b/7)/4+1+b/5=17b/35+1<b$, as $b\ge70$.
(b) A thick $j$ has $s_j\le\lfloor b/p\rfloor<b=\beta_j$ ($b>0$); a $j$ with $j^p$ thin has $s_j=0<G\le\beta_j$. If $i_{1}$ is thick it is a cut;
otherwise $(i_{2})^p=i_{1}$ is thin and $i_{2}$ is a cut. Now let $l$ be least. If $l=1$, or $l=2$ and $\epsilon_{i_{1}}=\epsilon_i$, $i$ is
plain with $\rho=\epsilon_i$. Let $l=2$ and $\epsilon_{i_{1}}\ne\epsilon_i$. As $i_{1}$ is not a cut, it is thin and $i=(i_{1})^p$ is thick
(otherwise $i_{1}$ would be a cut); so $\beta_{i_{1}}=G$, $\beta_i=b$, and $0<G\le s_{i_{1}}=\max(0,\lfloor b/p\rfloor-7K')$ gives
$G+7K'\le\lfloor b/p\rfloor$. Also $s_{i_{2}}=0$, since $(i_{2})^p=i_{1}$ is thin. With $t=0$, $J=1$, $l=2$, the conditions of a long gap
read: $s_{i_{2}}=0$ (shown); $0+2=2$; for $a=1$: $\epsilon_{i_{1}}\ne\epsilon_i$; $\eta\le W\le\omega$; $\beta_{i_{1}}+V=G+V\le\omega$; and
$s_0+\omega(1+p)<b$. For the last, put $B=\lfloor b/p\rfloor$; then $G+W\le G+K'\le B-6K'$, $Bp\le b$ and $B<K'p$ (as $b<K'p^2$), and thus we have
\begin{equation*}
    \begin{aligned}
s_0+\omega(1+p) &\le B+12K'+(B-6K')(1+p) \\
&=Bp+2B+6K'-6K'p<b+2K'p+6K'-6K'p=b-K'(4p-6)<b.\qedhere
    \end{aligned}
\end{equation*}
\end{proof}

\subsubsection*{(3) The cokernel at a thin cut}
We use the ideals $J_l(i)$, $J^r_l(i)$ of the proof of \cref{lem:p7l-killers} (paragraph ``The ideals'' and
\cref{p7:gf:kill-chart}--\cref{p7:gf:kill-zpow}), and with them the facts (Z1), (Z2) stated there. In one place we need
(Z1) for an element $g\in\Gamma'$ other than $\gamma_1$:

\textup{(Z1$'$)} \emph{For every $g\in\Gamma'$ and $\sigma\in S_B$, $g(\sigma)-\sigma\in z\tau B^+$.}

This is \cref{p7:gf:Zfacts}(a), second sentence, for $g\in\Gamma'$ (which fixes $W$ and $\theta(z)$ by (Ch1)); (Z2) is
\cref{p7:gf:Zfacts}(b). Both are proved there.

\begin{lemma}[\GeometryTag{HOD}\enspace Derivations by elements of $\Gamma'$]\label{p7:gf:cut-der}
Assume \textup{(Z1$'$)}, \textup{(Z2)}. Let $r\ge0$ and $g\in\Gamma'$.
\textup{(a)} For $s\in\mathfrak S$, $g(s)-s\in z\tau E\,A_{\inf}$.
\textup{(b)} For $y\in N(\mathcal E)$, $gy-y\in z\tau M(\mathcal E)$; for $x\in N_1$, $gx-x\in z\tau E\,M_1$.
\textup{(c)} Let $l\in\{0,1\}$, $f\in\mathfrak S\cap J^r_l(i)$, and $y,\alpha,\beta\in A_{\inf}$ with $z\tau E^l(y+\beta f)=\alpha(g(f)-f)$. Then
$y\in J^r_l(i)$.
\end{lemma}
\begin{proof}
(a) $g$ fixes $\theta(z)=\pi$ (Ch1), so it maps each component $\pi^{1/p^n}$ of $\pi^\flat$ to $\zeta_{p^n}^{c_n}\pi^{1/p^n}$ with
compatible $c_n\in\Z/p^n$; let $c=\lim c_n\in\Z_p$. Then $g(\pi^\flat)=\varepsilon^c\pi^\flat$ and $g(z)=[\varepsilon^c]z$. The image of $\mu$ in
$\cO_{\C_p^\flat}$ is $\varepsilon-1$, a non-zero non-unit, so (as in \cref{p7:gf:kill-chart}(d)) some power $\mu^N$ lies in $pA_{\inf}+zA_{\inf}$,
and $\mu^j\to0$ for the $(p,z)$-adic topology; by (B9) the series $\sum_{j\ge1}\binom cj\mu^{j-1}$ converges. The identity
$[\varepsilon^c]=\sum_{j\ge0}\binom cj\mu^j$ holds for $c\in\Z_{\ge0}$ (binomial formula, $[\varepsilon]=1+\mu$), and both sides are continuous in
$c\in\Z_p$ (the Teichm\"uller map is continuous and multiplicative, $c\mapsto\varepsilon^c$ is continuous, and the coefficients $\binom cj$
are continuous with $|\binom cj|\le1$); so it holds for $c\in\Z_p$. Hence $g(z)-z=\mu z\sum_{j\ge1}\binom cj\mu^{j-1}\in\mu zA_{\inf}=
z\tau EA_{\inf}$ (\cref{p7:gf:kill-chart}(a)). For $s=\sum_kw_kz^k$ ($w_k\in W$, fixed by $g$ by (Ch1); $g$ acts on such series termwise by
(B9)), $g(s)-s=\sum_kw_k(g(z)^k-z^k)$, and $g(z)^k-z^k=(g(z)-z)\sum_{j<k}g(z)^jz^{k-1-j}$ with the sum in $z^{k-1}A_{\inf}$ (as $g(z)\in zA_{\inf}$);
the series of these sums converges by (B9).
(b) This is the proof of \cref{p7:gf:kill-galois}(a), (b) with $g$ in place of $\gamma_1$: it uses (K4) for $g\in\Gamma'$, (K6),
$g(E)=E(1+z\tau w)$ (by (a)), (Z1$'$) for $g$ and (K5) with $d=z\tau$ (hypothesis (Z2)); and for $N_1$, (a) and the identity
$\varphi(z\tau m)=z^{p-1}u\cdot z\tau E\varphi(m)$.
(c) For $l=1$ this is the proof of \cref{p7:gf:kill-derivation} with $g$ in place of $\gamma_1$ and (a), (b) in place of
\cref{p7:gf:kill-chart}(b), \cref{p7:gf:kill-galois}(b). For $l=0$: by \cref{p7:gf:kill-lift} ($l=0$) there are $t'\in\mathfrak S$ and
$x_c\in P_iN(\mathcal E)$ with $\pr(x_c)=(f-rt')c^{(i)}$; by (b), $gx_c-x_c=z\tau m_c$ with $m_c\in P_iM(\mathcal E)$ (apply $P_i$, which
commutes with $g$), and by (a), $g(t')-t'=z\tau v'$ with $v'\in A_{\inf}$. As $g$ fixes $c^{(i)}$,
$z\tau\,\pr(\alpha m_c)=\alpha\bigl(g(f)-f-r(g(t')-t')\bigr)c^{(i)}=z\tau(y+\beta f-r\alpha v')c^{(i)}$. Cancelling the unit $z\tau$ of
$W(\C_p^\flat)$ (B7) gives $y+\beta f\in J^r_0(i)$, and $\beta f\in J^r_0(i)$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Moving powers of $z$ and $E$]\label{p7:gf:cut-moves}
Assume \textup{(Z1$'$)}, \textup{(Z2)}; let $r\ge0$, $i$ a letter, $d=d_\pi$.
\textup{(a)} If $p^cz^n\in J^r_0(i)$ and $n\ge1$, then $p^{c+v_p(n)+1}z^{n-1}\in J^r_0(i)$.
\textup{(b)} If $p^cz^n\in J^r_0(i)$, $m\le n$ and $c+n+v_p(n!)\le\kappa+m+v_p(m!)$, then $p^\kappa z^m\in J^r_0(i)$.
\textup{(c)} Assume \textup{(I10)}. If $p^cz^aE^n\in J^r_1(i)$, then $p^{c+dn+v_p(n!)}z^{a+n}\in J^r_1(i)$.
\textup{(d)} Assume \textup{(I10)}. If every element of $U^S_{i^p}$ is $\le\omega$ and $p^cz^n\in J^r_0(i^p)$, then
$p^{c+d\omega+v_p(\omega!)}z^{\lfloor(n+\omega)/p\rfloor}\in J^r_0(i)$.
\end{lemma}
\begin{proof}
(a) Let $v=v_p(n)$. By \cref{p7:gf:kill-chart}(c), $\tau E(p^v+\beta z)=\alpha([\varepsilon]^n-1)$ for some $\alpha,\beta\in A_{\inf}$. Since
$E=z^eA+p$, $E=p+ze'$ with $e'\in\mathfrak S$, so $\tau\bigl(p^{v+1}+z(p^ve'+\beta E)\bigr)=\alpha([\varepsilon]^n-1)$. Let $f=p^cz^n$; with
$\gamma_1(z)=[\varepsilon]z$, $\gamma_1(f)-f=f([\varepsilon]^n-1)$. Multiplying by $f$:
$z\tau\bigl(p^{c+v+1}z^{n-1}+(p^ve'+\beta E)f\bigr)=\alpha(\gamma_1(f)-f)$, and \cref{p7:gf:cut-der}(c) ($l=0$, $g=\gamma_1$) gives the claim.
(b) Induction on $n-m$; for $n=m$ use $p^\kappa z^m\in p^{\kappa-c}\cdot p^cz^m$ ($c\le\kappa$ in this case). For $m<n$, (a) gives
$p^{c'}z^{n-1}\in J^r_0(i)$ with $c'=c+v_p(n)+1$, and $c'+(n-1)+v_p((n-1)!)=c+n+v_p(n!)$, so the induction hypothesis applies.
(c) Induction on $n$; $n=0$ is trivial. Let $n\ge1$ and take $g,\omega,\upsilon,X$ as in (I10) for $n$; write
$\upsilon X-p^{\operatorname{cost}(0,n)}=Eb_1$. By \cref{p7:gf:cut-der}(a), $g(z)=z(1+\tau Ev)$ for some $v\in A_{\inf}$, and
$(1+\tau Ev)^a=1+\tau Evb_2$ with $b_2\in A_{\inf}$. Let $f=p^cz^aE^n\in\mathfrak S$. Then $g(f)=f(1+\tau Evb_2)\omega^n$ and
\[
z\upsilon\bigl(g(f)-f\bigr)=z\upsilon f\bigl(z\tau X+\tau Evb_2\omega^n\bigr)
=z\tau E\Bigl(p^{c+\operatorname{cost}(0,n)}z^{a+1}E^{n-1}+\bigl(zb_1+\upsilon vb_2\omega^n\bigr)f\Bigr),
\]
using $z\upsilon X\cdot f=z(p^{\operatorname{cost}(0,n)}+Eb_1)f$ and $zf\,p^{\operatorname{cost}(0,n)}=E\cdot p^{c+\operatorname{cost}(0,n)}z^{a+1}E^{n-1}$.
By \cref{p7:gf:cut-der}(c) ($l=1$), $p^{c+v_p(n)+d}z^{a+1}E^{n-1}\in J^r_1(i)$. The induction hypothesis for $n-1$ gives
$p^{c+v_p(n)+d+d(n-1)+v_p((n-1)!)}z^{a+n}=p^{c+dn+v_p(n!)}z^{a+n}\in J^r_1(i)$.
(d) By \cref{p7:gf:kill-ideals}(c) at the letter $i^p$ (note $\omega\ge0$ as $0\in U^S_{i^p}$), $p^cz^nE^\omega\in J^r_1(i^p)$; by (c),
$p^{c'}z^{n+\omega}\in J^r_1(i^p)$ with $c'=c+d\omega+v_p(\omega!)$. Let $a=\lfloor(n+\omega)/p\rfloor$. No multiple of $p$ lies in $(pa,n+\omega]$,
so $v_p((n+\omega)!)=v_p((pa)!)$, and \cref{p7:gf:kill-descent} (with $c'$, $\kappa=c'$, $n'=n+\omega$) gives $p^{c'}z^a\in J^r_0(i)$.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace The cokernel at a thin cut]\label{p7:gf:cut-thinkill}
Assume \textup{(Z1$'$)}, \textup{(Z2)}, \textup{(I10)}. Let $S$ be a side, $i$ a letter, $J\ge0$, $\omega,\omega'\ge0$, with every element of every
$U^S_j$ at most $\omega$, and every element of $U^S_{i^{p^t}}$ at most $\omega'$ for $1\le t\le J$. Let $8e\le p^{J+1}$ and
$2Jd_\pi\omega'+(2J+4)\omega'/(p-1)+8e\omega/p^{J+1}\le\kappa$. Then $p^\kappa$ kills the cokernel of $S$ at $i$.
\end{proposition}
\begin{proof}
Let $r=p^{\kappa+1}$. By \cref{p7:gf:kill-zpow} (with $n=\omega$) there is $a$ with $z^a\in J^r_0(j)$ for all letters $j$ and
$(p-1)a\le e(\omega+\kappa)$. \emph{Claim:} for $0\le J'\le J$ there are $c\le J'(d_\pi\omega'+v_p(\omega'!))$ and
$n\le a/p^{J'}+\omega'/(p-1)$ with $p^cz^n\in J^r_0(i^{p^{J-J'}})$. For $J'=0$ take $c=0$, $n=a$. If the claim holds for $J'<J$, apply
\cref{p7:gf:cut-moves}(d) at the letter $i^{p^{J-J'-1}}$, whose $p$-th power is $i^{p^{J-J'}}$ (jumps $\le\omega'$ there, as $1\le J-J'\le J$): it gives
$p^{c+d_\pi\omega'+v_p(\omega'!)}z^{n'}$ with $n'=\lfloor(n+\omega')/p\rfloor\le(a/p^{J'}+\omega'/(p-1)+\omega')/p=a/p^{J'+1}+\omega'/(p-1)$.
For $J'=J$ the letter is $i$. By \cref{p7:gf:cut-count}, $c+n+v_p(n!)\le\kappa$, so \cref{p7:gf:cut-moves}(b) with $m=0$ gives
$p^\kappa\in J^{p^{\kappa+1}}_0(i)$, and \cref{p7:gf:kill-ideals}(b) gives $p^\kappa\in J_0(i)$.
\end{proof}

\subsubsection*{(4) The long-gap lemma}
In this part $T$ is a lattice crystalline over $\Gamma'$ with letter jump sets $U_j(T)$ as in \cref{p7:gf:walk:defs}. For a side
$S=(Y,C,\alpha)$ we give the lattice $C$ (trivial action) the letter jump sets $U_j(C)=U^S_j$; they contain $0$, the only jump of $C$.
The elements $\varphi^b(E)$ ($b\ge0$) are units of $W(\C_p^\flat)$ (B7), and non-zero in $B_{\rm dR}$. We use two facts:
\emph{$E$ is a uniformiser of $B^+_{\rm dR}$, and $\varphi^k(E)$ is a unit of $B^+_{\rm dR}$ for every integer $k\ne0$}. The first holds because
$E=u^{-1}\xi$ with $u\in A_{\inf}^\times$ (\cref{p7:gf:kill-chart}(a)) and $\xi$ is a uniformiser of $B^+_{\rm dR}$ (conventions before
\cref{p7:gf:amax}, from \cite[\S2.8, p.~539]{Fontaine1982}); the second for $k\ge1$ since $\theta(\varphi^k(E))\ne0$ (\cref{p7:gf:frame-inputs}), and
for $k\le-1$ by the computation of $\theta(\varphi^{k}(E))$ in the proof of \cref{p7:gf:walk:start}.

\begin{lemma}[\GeometryTag{HOD}\enspace Elementary facts on orders]\label{p7:gf:lg-basic}
Let $i$ be a letter.
\textup{(a)} Let $F=\prod_{b\ge0}\varphi^b(E)^{r_b}$ with $r_b\in\Z$, almost all $0$. If $x\in M^{\rm loc}_i(T;o)$, then $Fx\in M^{\rm loc}_i(T;o')$ with
$o'(a,u)=o(a,u)+r_a$; if moreover $x\in N^{\rm loc}(T)$, then $Fx\in N^{\rm loc}(T)$.
\textup{(b)} If $x\in\varphi^l(M(T))$ lies at $i$, then $x\in M^{\rm loc}_i(T;\mathrm{std}_l)$; if moreover $\lambda(x)\in\mathcal K_0$ for every form
$\lambda$, then $x\in N^{\rm loc}(T)$.
\textup{(c)} Let $C$ be a lattice with trivial action whose letter jump sets all contain $0$. If $v\in M^{\rm loc}(C)$ lies at $i$ and
$\lambda(\varphi^{-a}v)\in B^+_{\rm dR}$ for every $a\ge0$ and every form $\lambda$ of type $0$ at $i_a$ \textup{(}e.g.\ $v\in M^{\rm loc}_i(C;\mathrm{std}_l)$
for some $l$\textup{)}, then $v\in P_i(A_{\inf}\otimes C)$.
\textup{(d)} For a side $S$, $\pr$ maps $M^{\rm loc}_i(\mathcal E_S;o)$ into $M^{\rm loc}_i(C;o)$ and $N^{\rm loc}(\mathcal E_S)$ into $N^{\rm loc}(C)$, and
commutes with $\Gamma'$, $\varphi$, the $P_j$ and multiplication by $W(\C_p^\flat)$.
\end{lemma}
\begin{proof}
(a) Write $F=F_+F_-^{-1}$ with $F_\pm\in\Pi$. If $Gx\in M(T)$ with $G\in\Pi$, then $F_-G\cdot Fx=F_+Gx\in M(T)$, so $Fx\in M^{\rm loc}(T)$; it lies
at $i$ as $P_i$ is $W(\C_p^\flat)$-linear. A form $\lambda$ is $A_{\inf}$-linear, so $\lambda(F_+y)=F_+\lambda(y)$ and $F_-\lambda(F_-^{-1}y)=\lambda(y)$;
hence $\lambda(\varphi^{-a}(Fx))=\varphi^{-a}(F)\lambda(\varphi^{-a}x)$ in the field $B_{\rm dR}$. By the facts recalled above,
$\varphi^{-a}(F)=\prod_b\varphi^{b-a}(E)^{r_b}$ is $t^{r_a}$ times a unit of $B^+_{\rm dR}$. If $\lambda(x)\in\mathcal K_0$, then $\lambda(Fx)=F\lambda(x)\in
\mathcal K_0$, since the $\varphi^b(E)\in\mathfrak S\subset S_B$ (\cref{p7:gf:frame-inputs}, $\varphi(\mathfrak S)\subseteq\mathfrak S$) are non-zero
elements of the field $\mathcal K_0$.
(b) Let $m=\varphi^{-l}(x)\in M(T)$; it lies at $i_l$, as $\varphi^{-l}P_i=P_{i_l}\varphi^{-l}$. By the proof of \cref{p7:gf:walk:frob}(a) (which uses only
\cref{p7:gf:span}(b) and the proof of (K3), not (Z1$'$), (Z2)), $\varphi$ maps $M^{\rm loc}(T)\supseteq M(T)$ into itself, so $x\in M^{\rm loc}(T)$. For
$a<l$, $\lambda(\varphi^{-a}x)=\lambda(\varphi^{l-a}m)\in B^+_{\rm dR}$ by the definition of $M(T)$ ($l-a\ge1$): the order $0=\mathrm{std}_l(a,u)$. For
$a\ge l$, $\varphi^{-a}x=\varphi^{-(a-l)}m$; some $\tau^nm\in A_{\inf}\otimes T$ lies at $i_l$, hence in the $A_{\inf}$-span of the $P_{i_l}(1\otimes y)$,
so $\varphi^{-(a-l)}(\tau)^n\varphi^{-a}x$ lies in the $A_{\inf}$-span of the $P_{i_a}(1\otimes y)$, and $\lambda(\varphi^{-a}x)\in t^{-u}B^+_{\rm dR}$ for
$\lambda$ of type $u$ at $i_a$, since $\theta(\varphi^{-(a-l)}(\tau))=\zeta_{p^{a-l+1}}-1\ne0$: the order $-u=\mathrm{std}_l(a,u)$. The last
claim is the definition of $N^{\rm loc}$.
(c) Let $c_1,\dots,c_r$ be a $\Z_p$-basis of $C$, $v=\sum_ka_k\otimes c_k$ with $a_k\in W(\C_p^\flat)$, and $G\in\Pi$ with $Gv\in M(C)=A_{\inf}\otimes C$
((K2), $h(C)=0$); so $y_k:=Ga_k\in A_{\inf}$. Put $\alpha_k=y_k/G$ in the fraction field $F\subset B_{\rm dR}$ of $A_{\inf}$ (B2). With $\psi$ as in the
proof of \cref{p7:gf:forms}(b), $\lambda_k(\sum_mw_m\otimes c_m)=\psi(w_k)$ is $A_{\inf}$-linear and equivariant on $1\otimes C$, hence a form, of type
$0$ at every letter ($\lambda_k(P_j(1\otimes y))\in W$). As $\varphi^{-a}(G)\lambda_k(\varphi^{-a}v)=\lambda_k(\varphi^{-a}(Gv))=\varphi^{-a}(y_k)$, the
hypothesis gives $\varphi^{-a}(\alpha_k)\in B^+_{\rm dR}$ for all $a\ge0$. We show by induction on the number of factors of $G$ that $a_k\in A_{\inf}$.
If $G=1$ this is clear. If $G=\varphi^b(E)G'$, then $\varphi^{-b}(y_k)=E\,\varphi^{-b}(G')\varphi^{-b}(\alpha_k)\in EB^+_{\rm dR}\cap A_{\inf}=EA_{\inf}$
(B2, chart property (a)), say $=Ey'$; then $G'a_k=\varphi^b(y')\in A_{\inf}$ (cancel the unit $\varphi^b(E)$ of $W(\C_p^\flat)$, (B7)), and the
induction applies to $G'$ (with the same $\alpha_k=G'a_k/G'$). So
$v\in A_{\inf}\otimes C$, and $v=P_iv$. If $v\in M^{\rm loc}_i(C;\mathrm{std}_l)$, the hypothesis holds because $0\in U_{i_a}(C)$ and
$\mathrm{std}_l(a,0)=0$.
(d) If $\lambda$ is a form of $C$ of type $u$ at $j$, then $\lambda\circ\pr$ is a form of $\mathcal E_S$ ($\pr$ is $G_K$-equivariant) of type $u$ at
$j$. Hence $\pr(M(\mathcal E_S))\subseteq M(C)$ (the integrality condition is preserved, and $\lambda(\varphi^n\pr x)=(\lambda\circ\pr)(\varphi^nx)$),
and the claims on orders and on $N^{\rm loc}$ follow in the same way. The last claims hold because $\pr$ is the $W(\C_p^\flat)$-linear extension of a
$G_K$-equivariant $\cO$-linear map.
\end{proof}

\begin{definition}[Constants modulo $E^A$]\label{p7:gf:lg-constdef}
Let $l\ge1$, $A\ge0$ and $i$ a letter. A \emph{constant modulo $E^A$} (at $i$, of level $l$) of $T$ is a vector
$\xi\in N^{\rm loc}(T)\cap M^{\rm loc}_i(T;\mathrm{std}_l)$ with $g\xi-\xi\in M^{\rm loc}_i(T;\mathrm{std}_l^{\,A})$ for all $g\in\Gamma'$. Sums of
constants and their multiples by elements of $W$ are constants ($\Gamma'$ fixes $W$, and $W\subset\mathfrak S$; \cref{p7:gf:walk:basic}(a),
\cref{p7:gf:lg-basic}(a) with $F=1$ and the definition of $N^{\rm loc}$).
\end{definition}

\begin{lemma}[\GeometryTag{HOD}\enspace Peeling]\label{p7:gf:lg-peel}
Let $l\ge1$, $A,N\ge0$, let $\xi_0,\dots,\xi_N$ be constants modulo $E^A$ at $i$ of level $l$, $y\in M^{\rm loc}_i(T;\mathrm{std}_l)$ and
$o\colon\Z\to\Z$ with $o\le A$. If $v=\sum_{n\le N}E^n\xi_n+E^{N+1}y\in M^{\rm loc}_i(T;\mathrm{std}_l^{\,o})$, then
$\xi_N\in M^{\rm loc}_i(T;\mathrm{std}_l^{\,o_N})$, where $o_N(u)=A$ if $o(u)>N$ and $o_N(u)=0$ otherwise.
\end{lemma}
\begin{proof}
Induction on $N$. \emph{$N=0$.} By \cref{p7:gf:lg-basic}(a), $Ey\in M^{\rm loc}_i(T;\mathrm{std}_l^{\,1})$, so $\xi_0=v-Ey$ has the orders
$\mathrm{std}_l^{\,\min(o,1)}$, and also $\mathrm{std}_l$; so it has the orders $o_1=\mathrm{std}_l^{\,\max(0,\min(o,1))}$ (the conditions are pointwise).
Its depth is $\mathrm{std}_l^{\,A}$, so \cref{p7:gf:walk:improve}(a) gives the orders $\mathrm{imp}(o_1,\mathrm{std}_l^{\,A})$. At the level $0$
($\mathrm{std}_l(0,u)=0$ as $l\ge1$): if $o(u)>0$, $o_1(0,u)=1>0$ and $\mathrm{imp}=A$; if $o(u)\le0$, $o_1(0,u)=0$ and $\mathrm{imp}=\min(A,0)=0$. At the
levels $a\ge1$, $o_1=\mathrm{std}_l=\mathrm{std}_l^{\,A}$ there, and $\mathrm{imp}(o,o)=o$. So $\xi_0$ has the orders $\mathrm{std}_l^{\,o_0}$.
\emph{$N\ge1$.} Write $v=\xi_0+Ey''$ with $y''=\sum_{1\le n\le N}E^{n-1}\xi_n+E^Ny\in M^{\rm loc}_i(T;\mathrm{std}_l)$ (\cref{p7:gf:lg-basic}(a) with
$r_0\ge0$). The case $N=0$ applied to $\xi_0$ and $y''$ gives $\xi_0\in M^{\rm loc}_i(T;\mathrm{std}_l^{\,o'})$ with $o'(u)=A$ if $o(u)>0$ and $0$
otherwise; as $o\le A$, $\min(o,o')=o$, so $Ey''=v-\xi_0$ has the orders $\mathrm{std}_l^{\,o}$, and $y''=E^{-1}(Ey'')$ has the orders
$\mathrm{std}_l^{\,o-1}$ (\cref{p7:gf:lg-basic}(a)). Now $y''=\sum_{n<N}E^n\xi_{n+1}+E^Ny$ and $o-1\le A$; the induction hypothesis gives the orders
$\mathrm{std}_l^{\,o''}$ for $\xi_N$ with $o''(u)=A$ if $o(u)-1>N-1$, i.e.\ $o''=o_N$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Almost fixed vectors give constants]\label{p7:gf:lg-const}
Let $l\ge1$, $A\ge0$, and let $x\in\varphi^l(M(T))$ with $\lambda(x)\in\mathcal K_0$ and $g\lambda(x)-\lambda(x)\in t^AB^+_{\rm dR}$ for every form
$\lambda$ and every $g\in\Gamma'$. Then $P_ix$ is a constant modulo $E^A$ at $i$ of level $l$, for every letter $i$.
\end{lemma}
\begin{proof}
$M(T)$ is stable under the $P_j$ (\cref{lem:p7l-killers}, proof, paragraph on letters) and $\varphi^lP_{i_l}=P_i\varphi^l$, so $P_ix\in\varphi^l(M(T))$;
for a form $\lambda$, $\lambda\circ P_i=q_f^{-1}\sum_m[i]^{-m}\lambda\circ(1\otimes\zeta^m)$ is a combination of forms with coefficients in $W\subset\mathcal K_0$,
so $\lambda(P_ix)\in\mathcal K_0$. By \cref{p7:gf:lg-basic}(b), $P_ix\in N^{\rm loc}(T)\cap M^{\rm loc}_i(T;\mathrm{std}_l)$. Let $g\in\Gamma'$. As $g$
commutes with $\varphi$ and $P_i$ and $gM(T)\subseteq M(T)$ (K4), $gP_ix\in\varphi^l(M(T))$ lies at $i$, so $gP_ix-P_ix\in M^{\rm loc}_i(T;\mathrm{std}_l)$,
which gives the orders $\mathrm{std}_l^{\,A}$ at the levels $a\ge1$. At the level $0$, for $\lambda$ of type $u$ at $i$, by \cref{p7:gf:walk:basic}(b),
$\lambda(gP_ix-P_ix)=g\lambda'(x)-\lambda'(x)\in t^AB^+_{\rm dR}$ with the form $\lambda'=\lambda\circ P_i$ ($P_i$ is $A_{\inf}$-linear and the hypothesis is
additive in $\lambda$); and $\mathrm{std}_l^{\,A}(0,u)=A$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Multiplying into $\varphi^l(M)$]\label{p7:gf:lg-push}
Let $i$ be a letter, $l,g\ge0$, and suppose every jump of $T$ at every $\gamma$ over $i_a$ is $\le g$, for $a<l$. If $x\in P_iM(T)$, then
$\prod_{a<l}\varphi^a(E)^g\,x\in\varphi^l(M(T))$.
\end{lemma}
\begin{proof}
\emph{One step.} Let $j$ be a letter with all jumps of $T$ over $j$ at most $g$, and $m\in P_jM(T)$. Then $m':=\varphi^{-1}(E^gm)\in M(T)$, and it lies
at $j_1$. This is the argument in the proof of \cref{p7:gf:kill-ideals}(c): if $\tau^nm\in A_{\inf}\otimes T$, then $\tau^nm'=\varphi^{-1}(\xi)^n\varphi^{-1}(E)^g
\varphi^{-1}(\tau)^n\varphi^{-1}(m)\in A_{\inf}\otimes T$ (as $\tau=\varphi^{-1}(\tau)\varphi^{-1}(\xi)$); for a form $\lambda$ and $k\ge2$,
$\lambda(\varphi^km')=\varphi^{k-1}(E)^g\lambda(\varphi^{k-1}m)\in B^+_{\rm dR}$; and $\lambda(\varphi m')=E^g\lambda(m)\in B^+_{\rm dR}$ because
$\lambda(m)\in t^{-g}B^+_{\rm dR}$ by \cref{p7:gf:kill-values}(a) and $E\in tB^+_{\rm dR}$.
\emph{Induction on $l$.} For $l=0$ there is nothing to prove. For $l\ge1$, the step with $j=i$ gives $x_1=\varphi^{-1}(E^gx)\in P_{i_1}M(T)$. The
letters $(i_1)_a=i_{a+1}$, $a<l-1$, satisfy the hypothesis, so $\prod_{a<l-1}\varphi^a(E)^gx_1\in\varphi^{l-1}(M(T))$; applying $\varphi$,
$\prod_{a<l-1}\varphi^{a+1}(E)^g\cdot E^gx\in\varphi^l(M(T))$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Lifts at the level $l$]\label{p7:gf:lg-lift}
Let $S$ be a side, $l\ge0$, $i$ a letter, and let $p^\kappa$ kill the cokernel of $S$ at $i_l$. If $y_0\in P_i(A_{\inf}\otimes C)$ and
$\lambda(y_0)\in\mathcal K_0$ for every form $\lambda$ of $C$, then there is $x\in N^{\rm loc}(\mathcal E_S)\cap M^{\rm loc}_i(\mathcal E_S;\mathrm{std}_l)$
with $\pr(x)=p^\kappa y_0$.
\end{lemma}
\begin{proof}
We use the notation of the proof of \cref{lem:p7l-killers} for $\mathcal E=\mathcal E_S$: the basis $v_1,\dots,v_d$ of (K1). The element
$y_0':=\varphi^{-l}(y_0)$ lies in $P_{i_l}(A_{\inf}\otimes C)$, the $A_{\inf}$-span of the $c^{(i_l)}$; as $p^\kappa$ kills the cokernel at $i_l$,
$p^\kappa y_0'=\pr(x_0)$ with $x_0\in P_{i_l}M(\mathcal E)$. Write $\varphi^l(x_0)=\sum_ja_j\varphi^l(v_j)$ with $a_j\in A_{\inf}$, and put
$w_j=\pr(\varphi^l(v_j))$. Then $\sum_ja_jw_j-p^\kappa y_0=0$. Apply (K7)(i) of \cref{p7:gf:frame} to the lattice $C$, the retraction $\varrho$ of
\cref{p7:gf:kill-retraction} and this relation. Its hypotheses hold as in the proof of \cref{p7:gf:kill-lift}: $\lambda(w_j)\in\mathcal K_0$ by (K1),
second sentence, applied to the form $\lambda\circ\pr$; $\lambda(y_0)\in\mathcal K_0$ by hypothesis; $\varphi^l(\tau)^nw_j$ and $y_0$ lie in
$A_{\inf}\otimes C$. So $\sum_j\varrho(a_j)w_j=p^\kappa y_0$ ($\varrho(p^\kappa)=p^\kappa$). Put $x=P_i\sum_j\varrho(a_j)\varphi^l(v_j)$. Then
$\pr(x)=P_i(p^\kappa y_0)=p^\kappa y_0$; $x\in\varphi^l(M(\mathcal E))$ lies at $i$; and $\lambda(x)\in\mathcal K_0$ for every form, by (K1), second
sentence, and the argument with $\lambda\circ P_i$ of \cref{p7:gf:lg-const}. \Cref{p7:gf:lg-basic}(b) concludes.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Expansion in powers of $E$]\label{p7:gf:lg-expand}
On the unramified chart \textup{(}$E=z+p$\textup{)}, for every $s\in\mathfrak S$ there are $w_0,w_1,\dots\in W$ such that for every $M\ge0$,
$s=\sum_{n<M}E^nw_n+E^Mt_M$ with $t_M\in\mathfrak S$.
\end{lemma}
\begin{proof}
For $s=\sum_ka_kz^k$ put $s(-p)=\sum_ka_k(-p)^k\in W$ and $q=\sum_{j\ge0}q_jz^j$ with $q_j=\sum_{k>j}a_k(-p)^{k-1-j}\in W$ (both convergent in the
$p$-adically complete ring $W$). Comparing coefficients, $(z+p)q=s-s(-p)$: the coefficient of $z^j$ ($j\ge1$) is $q_{j-1}+pq_j=a_j$, and the
constant coefficient is $pq_0=a_0-s(-p)$. So $s=w_0+Eq$ with $w_0=s(-p)$; repeat with $q$ in place of $s$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Long gap]\label{p7:gf:cut-longgap}
Let the chart be unramified, $S$ a side, $i$ a letter, and $l,A,\delta,\kappa,s,g\ge0$ with $3\le p^l$ and $A\le p^l\delta$. Suppose that $p^\kappa$
kills the cokernel of $S$ at $i_l$, that $E^s$ kills it at $i$, that every element of $U^S_{i_a}$ is at most $g$ for $a<l$, and that
$N=s+g\sum_{a<l}p^a<A$. Then for every $c\in C$ there is a point
\[
x\in\mathrm{Pt}_S\bigl(c,i,\kappa+4\delta;\ \mathrm{std}_l^{\,\omega_N},\ \mathrm{std}_l^{\,A}\bigr),\qquad \omega_N(u)=\begin{cases}A&u<-N\\0&u\ge-N.\end{cases}
\]
\end{lemma}
\begin{proof}
\emph{Idea.} A lift of $c$ is multiplied by a monic polynomial $f(E)$ of degree $N$ that makes its orders standard of level $l$; the approximation
clause (K7)(ii) expands $p^{4\delta}f(E)$ times the lift in powers of $E$ with coefficients that are constants modulo $E^A$; the coefficient of
$E^N$ lies over $p^{4\delta}c$ up to an error divisible by $E^A$, which the killer at $i_l$ removes.

As $3\le p^l$, $l\ge1$. Fix $c\in C$; write $\mathcal E=\mathcal E_S$.
\emph{Step 1.} By \cref{p7:gf:kill-lift} ($l=0$, $r=0$, $f=E^s\in\mathfrak S\cap J_0(i)$) there is $x_c\in P_iN(\mathcal E)$ with $\pr(x_c)=E^sc^{(i)}$.
Let $X=\prod_{a<l}\varphi^a(E)^g\,x_c$. On the unramified chart $\varphi^a(E)=z^{p^a}+p=(E-p)^{p^a}+p$, so $E^s\prod_{a<l}\varphi^a(E)^g=f(E)$ with
$f\in\Z[T]$ monic of degree $N$; hence $\pr(X)=f(E)c^{(i)}$. The jumps of $\mathcal E$ over $i_a$ lie in $U^S_{i_a}$ (\cref{p7:gf:kill-values}(b)),
so \cref{p7:gf:lg-push} gives $X\in\varphi^l(M(\mathcal E))$; and $\lambda(X)=\prod_a\varphi^a(E)^g\lambda(x_c)\in\mathcal K_0$. By
\cref{p7:gf:lg-basic}(b) with $l=0$, $x_c$ has the orders $\mathrm{std}_0$, and by \cref{p7:gf:lg-basic}(a) $X$ has the orders $g[a<l]-u$. These are
$\ge\mathrm{std}_l^{\,\omega}$ with $\omega(u)=\min(A,g-u)$: at the level $0$ because $\min(A,g-u)\le g-u$; at $0<a<l$ because $u\le g$ for
$u\in U^S_{i_a}$; at $a\ge l$ both are $-u$. So $X\in M^{\rm loc}_i(\mathcal E;\mathrm{std}_l^{\,\omega})$, and $\omega\le A$.
\emph{Step 2.} By (K7)(ii) of \cref{p7:gf:frame} for $T=\mathcal E$ ($e=1$, $3\le p^l$, $A\le p^l\delta$), $p^{4\delta}X=\sum_kr_kb_k$ (a finite sum) with
$r_k\in\mathfrak S$ and $b_k\in\varphi^l(M(\mathcal E))$ satisfying the hypotheses of \cref{p7:gf:lg-const}. As $X$ lies at $i$,
$p^{4\delta}X=\sum_kr_k\beta_k$ with the constants $\beta_k=P_ib_k$ (\cref{p7:gf:lg-const}). By \cref{p7:gf:lg-expand} with $M=N+1$,
$r_k=\sum_{n\le N}E^nw_{kn}+E^{N+1}t_k$; hence
\[
p^{4\delta}X=\sum_{n\le N}E^n\xi_n+E^{N+1}y',\qquad \xi_n=\sum_kw_{kn}\beta_k,\quad y'=\sum_kt_k\beta_k,
\]
where the $\xi_n$ are constants modulo $E^A$ at $i$ of level $l$ (\cref{p7:gf:lg-constdef}) and $y'\in M^{\rm loc}_i(\mathcal E;\mathrm{std}_l)$
(\cref{p7:gf:walk:basic}(a)).
\emph{Step 3.} By Step 1, $p^{4\delta}X\in M^{\rm loc}_i(\mathcal E;\mathrm{std}_l^{\,\omega})$, and \cref{p7:gf:lg-peel} gives
$\xi_N\in M^{\rm loc}_i(\mathcal E;\mathrm{std}_l^{\,\omega'})$ with $\omega'(u)=A$ if $\min(A,g-u)>N$, i.e.\ (as $N<A$) if $g-u>N$. If $u<-N$ then
$g-u>N$ ($g\ge0$); so $\omega_N\le\omega'$ and $\xi_N$ has the orders $\mathrm{std}_l^{\,\omega_N}$.
\emph{Step 4.} Let $f=\sum_{n\le N}f_nT^n$ ($f_N=1$) and $\eta_n=\pr(\xi_n)-p^{4\delta}f_nc^{(i)}$. The vector $c^{(i)}=\varphi^l(c^{(i_l)})$ lies in
$\varphi^l(A_{\inf}\otimes C)=\varphi^l(M(C))$ ((K2), $h(C)=0$), at $i$; $\lambda(c^{(i)})\in K'\subseteq\mathcal K_0$ for every form $\lambda$ of $C$ (as in the
proof of \cref{p7:gf:kill-lift}); and $gc^{(i)}=c^{(i)}$ for $g\in\Gamma'$. So $c^{(i)}$ is a constant modulo $E^A$ of $C$ (\cref{p7:gf:lg-basic}(b)),
and by \cref{p7:gf:lg-basic}(d) so are the $\pr(\xi_n)$ and the $\eta_n$. Applying $\pr$ to Step 2,
$\sum_{n\le N}E^n\eta_n+E^{N+1}\pr(y')=p^{4\delta}\pr(X)-p^{4\delta}f(E)c^{(i)}=0$, with $\pr(y')\in M^{\rm loc}_i(C;\mathrm{std}_l)$. As $0$ has all
orders, \cref{p7:gf:lg-peel} with $o\equiv A>N$ gives $\eta_N\in M^{\rm loc}_i(C;\mathrm{std}_l^{\,A})$. So $w:=\pr(\xi_N)-p^{4\delta}c^{(i)}\in
N^{\rm loc}(C)\cap M^{\rm loc}_i(C;\mathrm{std}_l^{\,A})$.
\emph{Step 5.} By \cref{p7:gf:lg-basic}(a), $y_0:=E^{-A}w\in N^{\rm loc}(C)\cap M^{\rm loc}_i(C;\mathrm{std}_l)$, and by \cref{p7:gf:lg-basic}(c),
$y_0\in P_i(A_{\inf}\otimes C)$. By \cref{p7:gf:lg-lift} there is $x'\in N^{\rm loc}(\mathcal E)\cap M^{\rm loc}_i(\mathcal E;\mathrm{std}_l)$ with
$\pr(x')=p^\kappa y_0$. Put $x=p^\kappa\xi_N-E^Ax'$. Then $x\in N^{\rm loc}(\mathcal E)$ lies at $i$, and $\pr(x)=p^\kappa(\pr(\xi_N)-w)=p^{\kappa+4\delta}c^{(i)}$.
Its orders: $\xi_N$ has $\mathrm{std}_l^{\,\omega_N}$ (Step 3) and $E^Ax'$ has $\mathrm{std}_l^{\,A}\ge\mathrm{std}_l^{\,\omega_N}$ (\cref{p7:gf:lg-basic}(a)).
Its depth: for $g\in\Gamma'$, $g\xi_N-\xi_N$ has the orders $\mathrm{std}_l^{\,A}$ ($\xi_N$ is a constant), and so has $g(E^Ax')-E^Ax'$
(\cref{p7:gf:walk:basic}(c), first sentence). So $x\in\mathrm{Pt}_S(c,i,\kappa+4\delta;\mathrm{std}_l^{\,\omega_N},\mathrm{std}_l^{\,A})$.

\emph{Inherited.} (K1) (both sentences), (K2), (K3) (through the proof of \cref{p7:gf:walk:frob}(a)), (K4), (K7)(i), (K7)(ii) of \cref{p7:gf:frame};
\cref{p7:gf:kill-lift}, \cref{p7:gf:kill-values}, \cref{p7:gf:kill-retraction}, \cref{p7:gf:frame-inputs}; the base items (B1), (B2), (B7), (B8), and (B9) (through \cref{p7:gf:walk:basic}(b)) and (B13) (through \cref{p7:gf:walk:improve}(a) in
\cref{p7:gf:lg-peel}). Not used: (Z1$'$), (Z2), \cref{p7:gf:walk:inputs}.
\end{proof}

\subsubsection*{(5) The scheme of cuts}
Fix the data of \S(2) ($\epsilon_j,\beta_j,s_j,\eta,V,J,s_0,\omega$) and integers $W,X,\delta,\kappa,b,n,G\ge0$. The \emph{size conditions} are:
\begin{enumerate}[label=\textup{(CS\arabic*)}]
\item $n+\log_p(2b)+(J+1+d_\pi)W+d_\pi G\le X$;
\item $12\bigl((J+1)X+\delta\bigr)<\kappa$;
\item $e\cdot2b\le p^{J+1}\delta$ and $8e\le p^{J+1}$;
\item $\beta_j+s_j+W\le2b$ and $s_j+W\le pn$ for all letters $j$, and $G\le(p-1)n$;
\item if $p\ge5$: $\beta_j+W\le(p-3)s_0$ for all $j$.
\end{enumerate}
A letter $j$ is a \emph{killing cut} if either (thin) $s_j=0$ and $\beta_{j^{p^t}}+W\le G$ for $1\le t\le J$, or (shifted) the chart is
unramified, $p\ge5$, $s_j<\beta_j$ and $s_0\le\kappa+s_j$.

\begin{lemma}[\GeometryTag{HOD}\enspace Jumps of the three sides]\label{p7:gf:cut-jumps}
Let $V+4\eta\le W$, $U^S_j\subseteq\lWin(\eta;-\epsilon_j,\beta_j,V)$ and $U^{S'}_j\subseteq\lWin(\eta;\epsilon_j,\beta_j,V)$. Then every jump of $S$, $S'$
and of the Tate dual side $S^\vee$ at $j$ is at most $\beta_j+W$.
\end{lemma}
\begin{proof}
For $S,S'$: $\max(\eta,\beta_j+V)\le\beta_j+W$. The jumps of $S^\vee$ at $j$ are $0$ and the $-(u+u')-1$, $u\in U^S_j$, $u'\in U^{S'}_j$. If
both are in $[-\eta,\eta]$, $-(u+u')-1\le2\eta-1\le W$. If one is low and the other far, $-(u+u')-1\le\eta+\beta_j+V\le\beta_j+W$. If both
are far, $u=-\epsilon_jv$, $u'=\epsilon_jv'$ with $v,v'\in[\beta_j,\beta_j+V]$, so $-(u+u')-1\le|v-v'|\le V\le W$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Killers and standard points at cuts]\label{p7:gf:cut-points}
Assume the size conditions, $\eta\ge1$, $V+4\eta\le W$, the windows of \cref{p7:gf:cut-jumps}, \textup{(Z1$'$)}, \textup{(Z2)} and
\textup{(I1)--(I5)}, \textup{(I10)}. Let $j$ be a killing cut.
\textup{(a)} $p^\kappa E^{s_j}$ kills the cokernels of $S$, $S'$ and $S^\vee$ at $j$.
\textup{(b)} Let $T\in\{S,S'\}$ have far windows of sign $\sigma_k$ at $k$ ($\sigma=-\epsilon$ for $S$, $\sigma=\epsilon$ for $S'$), let $1\le l\le2J+1$,
and let $I_j$ be the set of steps $(a,m)$ with $a<2J+2$ and $m\in\mathrm{TW}\bigl(s_j[a=0]+W,\,-\sigma_{j_{a}}\beta_{j_{a}}\bigr)$. Then
$\kappa+4\delta+\sum_{(a,m)\in I_j}\operatorname{cost}(a,m)\le25\kappa$, and for every $c$ in the lattice $C$ of $T$ there is a point
$x\in\mathrm{Pt}_T\bigl(c,j,25\kappa;\ \mathrm{imp}(R_{-s_j},\mathrm{sd}_{s_j,\eta,l+1}),\ \mathrm{sd}_{s_j,\eta,l+1}\bigr)$.
\textup{(c)} Every such $x$ lies in $\mathrm{Pt}_T(c,j,25\kappa;R_{-\eta},\mathrm{pd}_{s_j,\eta,l,\eta})$; in particular it is a standard point
(depth $\mathrm{sd}_{s_j,\eta,l}$).
\end{lemma}
\begin{proof}
(a) By \cref{p7:gf:cut-jumps} the jumps of each of the three sides at every $k$ are $\le\beta_k+W\le2b$ (CS4). \emph{Thin cut:} the jumps at
$j^{p^t}$, $1\le t\le J$, are $\le\beta+W\le G$. Apply \cref{p7:gf:cut-thinkill} with $\omega=2b$, $\omega'=G$: by (CS1) $d_\pi G\le X$ and
$G/(p-1)\le n\le X$ (CS4), by (CS3) $8e\cdot2b/p^{J+1}\le8\delta$; so the required bound is at most $2JX+(2J+4)X+8\delta<12((J+1)X+\delta)<\kappa$
(CS2), and $p^\kappa=p^\kappa E^{s_j}$ kills. \emph{Shifted cut:} $p\ge5$, the chart is unramified, and all jumps are $\le\beta_k+W\le(p-3)s_0\le
(p-3)(\kappa+s_j)$ (CS5); \cref{lem:p7l-killers}(i) with $(s,t)=(\kappa,s_j)$ applies.
(b) \emph{Cost.} Fix a level $a<2J+2$ and put $r=s_j[a=0]$, $c_a=-\sigma\beta_{j_{a}}$. Then $r+W\le pn$ and $|c_a|+r+W\le2b$ (CS4; for $a=0$ the letter
is $j$). By \cref{p7:gf:cut-two-windows} (with $m=n$, $H=2b$, $d=d_\pi+3a$) the steps at level $a$ cost at most
$8n+2\log_p(2b)+(4(r+W)+2)(d_\pi+3a)$. Either $r=0$, or $a=0$ and $s_j>0$, in which case $j$ is a shifted cut, the chart is unramified and
$d_\pi+3a=0$. As $W\ge4$ (since $\eta\ge1$), $4W+2\le5W$, and $d_\pi+3a\le6(J+1+d_\pi)$; so the level costs at most
$8n+2\log_p(2b)+30W(J+1+d_\pi)\le30X$ (CS1). Summing over $2J+2$ levels, $\sum_{I_j}\operatorname{cost}\le60(J+1)X$, and
$\kappa+4\delta+60(J+1)X\le\kappa+5\cdot12((J+1)X+\delta)<6\kappa\le25\kappa$.
\emph{Point.} By (a) and (I1), $\mathrm{Pt}_T(c,j,\kappa;R_{-s_j},R_{-s_j})\ne\emptyset$. We apply (I2) with $o_1=o_0=R_{-s_j}$,
$o=\mathrm{sd}_{s_j,\eta,l+1}$ and $I=I_j$. A step needed is $(a,m)$ with $-u-s_j[a=0]\le m<-u+s_j[a=0]+\eta[a<l+1]$ for a jump $u$ of $T$ at
$j_{a}$; so $a\le l\le2J+1$. If $u\in[-\eta,\eta]$ then $|m|\le s_j[a=0]+2\eta\le s_j[a=0]+W$. If $u=\sigma v$ with $v\in[\beta,\beta+V]$
($\beta=\beta_{j_{a}}$, $\sigma=\sigma_{j_{a}}$), then $|m+\sigma\beta|\le V+s_j[a=0]+\eta\le s_j[a=0]+W$. So every needed step lies in $I_j$, and
$e'=25\kappa\ge\kappa+\sum_{I_j}\operatorname{cost}$.
(c) \emph{Depth:} $\mathrm{pd}_{s_j,\eta,l,\eta}=\mathrm{sd}_{s_j,\eta,l+1}$ identically. \emph{Orders:} $\mathrm{imp}(R_{-s},\mathrm{sd}_{s,\eta,l+1})\ge R_{-s}$
($s=s_j$), because $\mathrm{sd}_{s,\eta,l+1}-R_{-s}=2s[a=0]+\eta[a\le l]\ge0$ and $R_{-s}\le0$ wherever it is not positive; and the depth is
$\ge R_0$. No jump of $T$ at $j$ lies in $[-s_j,-\eta)$: for a thin cut the interval is empty ($s_j=0<\eta$); for a shifted cut a jump
$u<-\eta$ is far and negative, $u\le-\beta_j<-s_j$. So (I5) (with $t=s_j$, $h=\eta$) gives orders $R_{-\eta}$. Finally
$\mathrm{sd}_{s_j,\eta,l}\le\mathrm{pd}_{s_j,\eta,l,\eta}$ and (I4).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Stops]\label{p7:gf:cut-stops}
Assume the hypotheses of \cref{p7:gf:cut-points}. Let $i$ be a killing cut, $l\le2J+1$ with $i_{l}$ a killing cut, and let $x_i,x'_i$
\textup{(}at $i$\textup{)} and $x_0,x_0'$ \textup{(}at $i_{l}$, for some $l_0\le2J+1$\textup{)} be the points of \cref{p7:gf:cut-points}(b) for
$S$ and $S'$, over $p^{25\kappa}c$ and $p^{25\kappa}c'$.
\textup{(a)} If $i$ is plain over $l$ letters, then $S$ has a stop $q$ at $i$ over $p^{25\kappa}c$ \textup{(}orders $\mathrm{st}_{\eta,l}$\textup{)}
such that the move $\varphi^lx_0'-x'_i$ is safe for $\kappa$ with $q$ at rest, or symmetrically $S'$ has a stop $q'$ with
$\varphi^lx_0-x_i$ safe.
\textup{(b)} If $i$ has a long gap over $l$ letters with pivot $i_{t}$, the same
conclusion holds.
\end{lemma}
\begin{proof}
(a) Let $\rho$ be the sign. If $\rho=1$: for $a<l$, either $\epsilon_{i_{a}}=1$, and then the jumps of $S$ (window $-[\beta,\beta+V]$) are $\le\eta$
and those of $S'$ are $\ge-\eta$; or $\beta+V\le\eta$, and all jumps of both lie in $[-\eta,\eta]$. By \cref{p7:gf:cut-points}(a),(c), $p^\kappa E^{s_i}$
kills the cokernel of $S^\vee$ at $i$, $x_i\in\mathrm{Pt}_S(c,i,25\kappa;R_{-\eta},\mathrm{pd}_{s_i,\eta,l,\eta})$, and $x'_i$, $x'_0$ have orders
$R_{-\eta}$; so (I7) applies with $q=x_i$. If $\rho=-1$ exchange the roles.
(b) Suppose $\epsilon_{i_{t}}=1$ (otherwise exchange the roles of $S$ and $S'$ and of $\epsilon$ and $-\epsilon$). Then the far window of $S$ at the
pivot is negative. For $a<l$, $a\ne t$, either $\epsilon_{i_{a}}=-1$, so the jumps of $S$ there are $\ge-\eta$ and those of $S'$ are $\le\eta$, or
$\beta+V\le\eta$ and both are in $[-\eta,\eta]$.
\emph{The stop.} The cut $i_{l}=(i_{t})_{J+1}$ has $s_{i_{l}}=0$, so $p^\kappa$ kills the cokernel of $S$ there (\cref{p7:gf:cut-points}(a)).
At the pivot, the chart being unramified and $p\ge5$, all jumps are $\le\beta+W\le(p-3)s_0$ (CS5), so $E^{s_0}$ kills the cokernel of $S$ there
(\cref{lem:p7l-killers}(i), $(s,t)=(0,s_0)$). The jumps of $S$ at $i_{t+a}$, $a\le J$, are $\le\omega$: at the pivot they are low ($\le\eta\le\omega$) or
negative; for $t<t+a<l$, $\beta+V\le\omega$. Further $3\le p^{J+1}$, $2b\le p^{J+1}\delta$ (CS3, $e=1$), and $N:=s_0+\omega\sum_{a\le J}p^a<\beta_{i_{t}}\le2b$
(CS4). \Cref{p7:gf:cut-longgap} at the letter $i_{t}$ (with $l=J+1$, $g=\omega$, $s=s_0$, $A=2b$) gives
$y\in\mathrm{Pt}_S(c,i_{t},\kappa+4\delta;\mathrm{std}_{J+1}^{\,\omega_N},\mathrm{std}_{J+1}^{\,2b})$. By (I3), $\varphi^ty$ lies at $i$ with orders
$o_1=\mathrm{Sh}_{t,0}(\mathrm{std}_{J+1}^{\,\omega_N})$ and depth $d_1=\mathrm{Sh}_{t,1}(\mathrm{std}_{J+1}^{\,2b})$. Let
$D(a,u)=2b$ if $a=t$, $1$ if $a<l$, $a\ne t$, and $-u$ if $a\ge l$. Computing, $d_1(a,u)=1$ for $a<t$, $2b$ for $a=t$, $0$ for $t<a<l$, $-u$
for $a\ge l$; so the steps from $d_1$ to $D$ are the $(a,0)$ with $t<a<l$, which lie in $I_i$, and by \cref{p7:gf:cut-points}(b) and (I2)
there is $q\in\mathrm{Pt}_S(c,i,25\kappa;\mathrm{imp}(o_1,D),D)$. We claim $\mathrm{imp}(o_1,D)\ge\mathrm{st}_{\eta,l}$ at the jumps of $S$:
for $a\ge l$ both sides are $-u$ (if $-u\le0$, $\mathrm{imp}=\min(-u,0)=-u$); for $a<l$, $a\ne t$, $o_1=0$, so $\mathrm{imp}=0\ge\max(0,-u-\eta)$
as $u\ge-\eta$; for $a=t$, either $u\ge-\eta$ and $\mathrm{imp}\ge0$, or $u=-v$ with $v\in[\beta_{i_{t}},\beta_{i_{t}}+V]$, so $u<-N$, $o_1=2b>0$,
$\mathrm{imp}=2b\ge v-\eta$ (as $v\le\beta+V\le2b$). So $q$ has orders $\mathrm{st}_{\eta,l}$ and depth $\mathrm{st}_{\eta,l}$ (I4): it is a stop,
and it has depth $D$.
\emph{The move.} By (I3), (I4), $y'=\varphi^lx'_0-x'_i\in K_{S'}(i;o')$ with
$o'=\min\bigl(\mathrm{imp}(R_{-s_i},\mathrm{sd}_{s_i,\eta,l+1}),\ \mathrm{Sh}_{l,0}(\mathrm{imp}(R_{0},\mathrm{sd}_{0,\eta,l_0+1}))\bigr)$. The
killer of $S^\vee$ at $i_{l}$ is $p^\kappa=p^\kappa E^0$. By (I6) it suffices that $\mathrm{rb}_{l,0}(a,u'+u)\le o'(a,u')+D(a,u)$ for jumps
$u'$ of $S'$ and $u$ of $S$ at $i_{a}$. We check it by hand; write $o'_1=\mathrm{imp}(R_{-s_i},\mathrm{sd}_{s_i,\eta,l+1})$ and $o'_2=\mathrm{imp}(R_0,\mathrm{sd}_{0,\eta,l_0+1})$, and
note that $\mathrm{imp}(o,d)(a,u')\ge\min(d(a,u'),0)$ always, and $\mathrm{imp}(o,d)(a,u')\ge-u'$ whenever $o(a,u')=-u'$ and $d(a,u')\ge-u'$
(if $-u'>0$ it equals $d\ge-u'$; otherwise it is $\min(d,0)\ge-u'$).
\emph{$a<l$:} $\mathrm{rb}=1$ and $\mathrm{Sh}_{l,0}(o'_2)(a,u')=0$, so $o'(a,u')=\min(o'_1(a,u'),0)$; here $\mathrm{sd}_{s_i,\eta,l+1}(a,u')\ge\eta-u'$. If
$a\ne t$, $D=1$ and $u'\le\eta$ (shown above), so $o'_1(a,u')\ge\min(\eta-u',0)=0$ and $o'+D\ge1$. If $a=t$, $D=2b$ and $u'<\eta+2b$ (at the pivot the
jumps of $S'$ are low or in $[\beta,\beta+V]$, and $\beta+V\le2b$), so $\eta-u'\ge1-2b$, $o'\ge\min(1-2b,0)=1-2b$ ($b\ge1$) and $o'+D\ge1$.
\emph{$a=l$:} $\mathrm{rb}=-u'-u$ and $D=-u$; $o'_1(l,u')$ has $R_{-s_i}(l,u')=-u'$ and depth $-u'+\eta$, and $o'_2(0,u')$ has $R_0(0,u')=-u'$
and depth $-u'+\eta$; so both are $\ge-u'$, and $o'+D\ge-u'-u$.
\emph{$a>l$:} $\mathrm{rb}=-u'-u$, $D=-u$; $o'_1(a,u')$ has order and depth $-u'$, and $o'_2(a-l,u')$ ($a-l\ge1$) has order $-u'$ and depth
$\ge-u'$; so $o'\ge-u'$ again.
\end{proof}

\begin{proposition}[\NumberTag{IW}\enspace Scheme of cuts]\label{p7:gf:cut-scheme}
Let $S,S'$ be paired sides over a Kummer chart with $U^S_j\subseteq\lWin(\eta;-\epsilon_j,\beta_j,V)$ and $U^{S'}_j\subseteq\lWin(\eta;\epsilon_j,\beta_j,V)$
for all letters $j$, $\eta\ge1$, $V+4\eta\le W$, and let the size conditions hold. Let a set of letters, the cuts, be given, all killing cuts,
such that every letter $i$ has a cut $i_{l}$ with $1\le l\le2J+1$, and, for the least such $l$, $i$ is plain over $l$ letters or has a long
gap over $l$ letters with some pivot. Then
$P$ has scaled cup coboundaries with every exponent $N\ge51\kappa$.
\end{proposition}
\begin{proof}
For each cut $j$ let $l(j)\le2J+1$ be the distance to the previous cut, and let $x_j$, $x'_j$ be points of \cref{p7:gf:cut-points}(b) with
$l=l(j)$. By \cref{p7:gf:cut-points}(c) they are standard points with $t=s_j$, and by \cref{p7:gf:cut-points}(a) $p^\kappa E^{s_j}$ kills the
cokernel of $S^\vee$ at $j$. \Cref{p7:gf:cut-stops} provides the stops. (I8) with $e=e'=25\kappa$ gives scaled cup coboundaries for
$N\ge51\kappa$.
\end{proof}

\subsubsection*{(6) The two choices of cuts; proofs of the sparse and any-pattern theorems}
\begin{lemma}[\NumberTag{ALG}\enspace Sizes, sparse]\label{p7:gf:cut-sparse}
In the setting of \cref{thm:p7l-sparse}, with thick letters $\mathcal T$, $\beta_j=b$ $(j\in\mathcal T)$ or $G$, all $s_j=0$, put $W=5\eta$,
$X=M'$, $\kappa=12((J+1)M'+\delta)+1$, $b'=b+5\eta$, $n=G'=10\eta$, $s_0=\lfloor(b+10\eta)/(p-3)\rfloor+1$, $\omega=\eta$, and let the cuts be the letters
with thin successors. Then the size conditions hold \textup{(}with $b',G'$ for $b,G$\textup{)}, every cut is a thin killing cut, the hypotheses of
\cref{p7:gf:cut-scheme} on cuts hold, $V+4\eta\le W$, and $51\kappa\le10^3(\delta+(J+1)M')$.
\end{lemma}
\begin{proof}
(CS1): $10\eta+\log_p(2b')+5\eta(J+1+d_\pi)+10d_\pi\eta\le20(J+1+d_\pi)\eta+\log_p2(b+5\eta)\le M'$. (CS2) by definition. (CS3): the hypothesis
$2e(b+5\eta)\le p^{J+1}\delta$; $8e\le p^{J+1}$ is a hypothesis in the constant-sign case and $8\le49\le p^{J+1}$ in the unramified case.
(CS4): $\beta_j+5\eta\le\max(b,\eta)+5\eta\le2b'$; $0+5\eta\le p\cdot10\eta$; $G'\le(p-1)n$. (CS5): $\beta_j+5\eta\le b+10\eta<(p-3)s_0$. A cut $j$ has
$s_j=0$ and thin successors, where $\beta+W=G+5\eta\le10\eta=G'$. By \cref{p7:gf:cut-sparse-comb}(b) a cut lies $1$ to $2J+1$ steps back,
and by \cref{p7:gf:cut-any-comb}(a) (its $s_0$, $\omega$ are those chosen here) the nearest one gives a plain letter or a long gap. $V\le\eta-G\le\eta$, so
$V+4\eta\le W$. Finally $51\kappa=612((J+1)M'+\delta)+51\le10^3(\delta+(J+1)M')$ because $(J+1)M'\ge40$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Sizes, any pattern]\label{p7:gf:cut-any}
In the setting of \cref{thm:p7l-anypattern}, put $W=M'$, $J=1$, $X=3K'+\log_p2(b+W)$, $\delta=4K'$, $\kappa=12(2X+\delta)+1$, $b'=b+W$, $n=K'$,
$G'=G+W$, $s_0=\lfloor b/p\rfloor+12K'$, $\omega=G+W$, and the shifts and cuts of \cref{p7:gf:cut-any-comb}(b). Then the size conditions hold
\textup{(}with $b',G'$\textup{)}, every cut is a killing cut, the hypotheses of \cref{p7:gf:cut-scheme} on cuts hold, and
$51\kappa\le10^4(K'+\log_p2(b+M'))$.
\end{lemma}
\begin{proof}
Here $d_\pi=0$, $e=1$, $p\ge7$, $K'\ge M'\ge V+4\eta\ge4$, and $B:=\lfloor b/p\rfloor<K'p$. (CS1): $K'+\log_p(2b')+2W\le X$. (CS3):
$2(b+W)<2K'p^2+2K'\le4K'p^2=p^2\delta$; $8\le p^2$. (CS4): $\beta_j+s_j+W\le b+B+W\le2b'$; $s_j+W\le\max(0,B-7K')+K'<K'p$; $G'=G+W<K'p/2+K'\le(p-1)K'$.
(CS5): $\beta_j+W\le b+K'<Bp+p+K'$, and $(p-3)(B+12K')-(Bp+p+K')=12(p-3)K'-3B-p-K'>K'(9p-37)-p\ge0$ (using $3B<3K'p$, $K'\ge1$, $p\ge7$).
Killing cuts: a cut $j$ with $j^p$ thick has $s_j<\beta_j$, and $s_0\le\kappa+s_j$ because $s_j\ge B-7K'$ and $\kappa\ge19K'$; a cut with $j^p$ thin
has $s_j=0$ and $\beta_{j^p}+W=G+W=G'$. The cuts are $1$ or $2\le2J+1$ steps back and give plain letters or long gaps by
\cref{p7:gf:cut-any-comb}(b), whose conditions $0<G\le b<K'p^2$, $V+4\eta\le W\le K'$ are hypotheses. Finally
$51\kappa=51(120K'+24\log_p2(b+W))+51\le10^4(K'+\log_p2(b+M'))$.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7l-sparse,thm:p7l-anypattern}]
Take the natural chart of $K$ (unramified chart if $K$ is unramified); its $e$ is that of $K$. Let $Y\in\lK(U)$, let $\psi$ be a crystalline
pairing modulo $p^m$ of $Y$ and $L$, and let $S=(Y,\lZf(Y),\mathrm{id})$ and $S'=(L,\lZf(L),\mathrm{id})$ be the universal sides, with jump sets
$U^S_i=\{0\}\cup\bigcup_{\gamma\text{ over }i}U_\gamma$ and $U^{S'}_i=\{0\}\cup\bigcup_{\gamma\text{ over }i}U'_\gamma$; they contain the jumps of $Y$, $L$
over $i$ and lie in $\lWin(\eta;\mp\epsilon_i,B_i,V)$ ($0\in[-\eta,\eta]$). By \cref{p7:gf:cut-sparse} (resp.\ \cref{p7:gf:cut-any}) and
\cref{p7:gf:cut-scheme}, $P$ has scaled cup coboundaries with the stated exponent $H$: for $a\in\lZf(Y)$ and $x\in\lZf(L)$ the cup product of $a$
and $p^Hx$ vanishes in $H^2(K,\Z/p^m(1))$. As $Y,\psi,a$ are arbitrary, $p^Hx\in\lcup(\lK(U),L)$ (\cref{def:p7l-defect}), i.e.\ $\lK(U)$ has cup
exponent $H$ on $L$. Inherited: through \cref{p7:gf:cut-imports} the statements of \cref{p7:gf:walk:inputs} ((D) for (I2); (Add), (Std), (Str) for
(I6)--(I8); proved after that proposition); (Z1$'$), (Z2) (\cref{p7:gf:Zfacts}); through \cref{lem:p7l-killers} and \cref{p7:gf:cut-thinkill} the clauses (K1), (K2), (K4), (K5), (K6), (K7)(i) of
\cref{p7:gf:frame}; and, at long gaps (only in the unramified cases), through \cref{p7:gf:cut-longgap} the clauses (K1)--(K4), (K7)(i), (K7)(ii); and, through \cref{p7:gf:frame}, input (F)
(with \cref{p7:gf:F2-key} and Ax's theorem) and the base items (B1)--(B9).
\end{proof}

\subsubsection*{(7) Few low jumps}
For a side $S$, a letter $i$ and $u\in\Z$ let $m^S_i(u)$ be the sum over the $\gamma$ over $i$ of the multiplicity of $u$ as a jump of $Y$ at
$\gamma$ (\cref{def:p7l-jumps}). The few-low-jumps proposition announced at the head of this subsection is the following; it is the statement of the formal proof.

\begin{proposition}[\NumberTag{ALG}\enspace Few low jumps]\label{p7:gf:fl-prop}
Let the chart be unramified, $p\ge5$, $\eta\ge1$, $a,W\ge0$, and for each letter $i$ let $b_i\ge0$, $\epsilon_i=\pm1$ with
$b_i+W+\eta\le(p-3)a$, $6(a+\eta+W)<b_i$, and $p$ dividing no non-zero integer within $6(a+\eta+W)$ of $0$ or $\pm b_i$. Let $S$ be a side with
$U^S_i\subseteq\lWin(\eta;\epsilon_i,b_i,W)$, and let $n_i\ge f\sum_{|u|\le\eta}m^S_i(u)$ and $r_i\ge f\sum_{u\in U^S_i}m^S_i(u)$. Then there is a
$\Z_p$-submodule $V\subseteq C$ with $\len_{\Z_p}(C/V)\le11\sum_i\bigl(n_i(a+1)+r_i(W+1)\bigr)$ such that for every side $T$ with
$U^T_i\subseteq\lWin(\eta;-\epsilon_i,b_i,W)$ for all $i$, every pairing $P$ of $T$ and $S$, every $c$ in the lattice of $T$ and every $d\in V$, $P$
has scaled cup coboundaries with exponent $0$ for $c,d$ (the cup product of the cocycles of $c$ and $d$ is a coboundary).
\end{proposition}

For the proof let $\delta_i$ be the system $R_{2a+\eta}$ if $\epsilon_i=1$, and if $\epsilon_i=-1$ the system
$\delta_i(0,u)=b_i+W+a+\eta$, $\delta_i(1,u)=W+1-u+2a[|u|\le\eta]$, $\delta_i(a',u)=-u$ for $a'\ge2$. Three statements are used in addition to
\cref{p7:gf:cut-imports}; (FL1)--(FL3) are proved below:
\begin{enumerate}[label=\textup{(FL\arabic*)}]
\item \emph{(Points of $T$.)} Under the hypotheses on $T$ (windows $\lWin(\eta;-\epsilon_i,b_i,W)$, the bounds on $b_i$ and the gap condition), for
every $c$ and every letter $i$, $\mathrm{Pt}_T\bigl(c,i,0;\mathrm{imp}(R_{-a},R_{2a+\eta}),R_{2a+\eta}\bigr)\ne\emptyset$.
\item \emph{(Length.)} Let $V$ be the set of $d\in C$ such that for every letter $i$ there is a point in $\mathrm{Pt}_S(d,i,0;R_0,\delta_i)$.
Then $V$ is a $\Z_p$-submodule and $\len_{\Z_p}(C/V)\le11\sum_i\bigl(n_i(a+1)+r_i(W+1)\bigr)$.
\item \emph{(Safe move at a negative window.)} Let $\epsilon_i=-1$, $x_0\in\mathrm{Pt}_T(c,i_{1},0;o,R_{2a+\eta})$ and
$x\in\mathrm{Pt}_T(c,i,0;o,R_{2a+\eta})$ with $o=\mathrm{imp}(R_{-a},R_{2a+\eta})$, and $x'\in\mathrm{Pt}_S(d,i,0;o',\delta_i)$ (any $o'$). Then the
move $\varphi x_0-x$ of $T$ is safe for $0$ with $x'$ at rest.
\end{enumerate}
\begin{proof}[Proof of \textup{(FL1)}]
The jumps of $T$ at a letter $j$ lie in $[-\eta,\eta]\cup-\epsilon_j[b_j,b_j+W]$, so they are $\le b_j+W\le(p-3)a$; by \cref{lem:p7l-killers}(i) with
$(s,t)=(0,a)$, $E^a$ kills the cokernel of $T$ at every letter, and (I1) gives a point in $\mathrm{Pt}_T(c,i,0;R_{-a},R_{-a})$. Apply (I2) with
$o_1=o_0=R_{-a}$, $o=R_{2a+\eta}$. The steps needed are the $(0,m)$ with $-a-u\le m<2a+\eta-u$, $u\in U^T_i$ (at the levels $a'\ge1$ both systems are
$-u$). If $|u|\le\eta$ then $|m|\le2a+2\eta$; if $u=\mp(b_i+r)$ with $0\le r\le W$, then $|m\mp b_i|\le2a+\eta+W$. In both cases $m$ lies within
$6(a+\eta+W)$ of $0$ or $\pm b_i$, so $v_p(m)=0$ by the gap condition (and $v_p(0)=0$ by convention); and $d_\pi=0$. So every needed step costs $0$, and
(I2) with $e'=0$ gives the claim.
\end{proof}

For (FL3) we need the safety rule of \cref{p7:gf:walk:safe} with a dual point that has been deepened.

\begin{lemma}[\NumberTag{GAL}\enspace The pair rule with a general dual point]\label{p7:gf:fl-pairrule}
Assume \textup{(Z1$'$)}, \textup{(Z2)} and \textup{(Add)}, \textup{(Std)}, \textup{(Str)} of \cref{p7:gf:walk:inputs}. Let $P$ pair the sides $S$
and $S'$, with Tate dual side $S^\vee$; let $l,s\ge0$, $i$ a letter, and $\nu\in\mathrm{Pt}_{S^\vee}(1,i_l,s;o_0,d_0)$ \textup{(}$1\in\cO$, the lattice of
$S^\vee$\textup{)} such that $o_\nu=\mathrm{Sh}_{l,0}(o_0)$ is non-increasing in $u$ on the dual jump sets $U^\vee_{i_a}$, at each level $a$. If
$w\in K_S(i;o)$, $x'\in\mathrm{Pt}_{S'}(c',i,e';o',d')$ and
\[
o_\nu(a,-u-u'-1)+o(a,u)+d'(a,u')>0\qquad(a\ge0,\ u\in U^S_{i_a},\ u'\in U^{S'}_{i_a}),
\]
then the move of the first side by $w$ with $x'$ at rest is $s$-safe.
\end{lemma}
\begin{proof}
Step~1 of the proof of \cref{p7:gf:walk:safe} uses of its point $\nu$ only that $\varphi^l\nu\in\mathrm{Pt}_{S^\vee}(1,i,s;o_\nu,\cdot)$ (here by
\cref{p7:gf:walk:frob}(c)) and that $o_\nu$ is non-increasing in $u$; the comparisons there are between $o_\nu(a,-v-1)$ and $o_\nu(a,u)$ or
$o_\nu(a,-u-u'-1)$, all at dual jumps. With our $\nu$ it shows: if $w\in K_S(i;o_w)$, $k\in K_{S'}(i;o_k)$ and
$o_\nu(a,-u-u'-1)+o_w(a,u)+o_k(a,u')>0$ at all jumps, then $(w,z\tau k)$ is $s$-safe. For $g\in\Gamma'$, $gx'-x'=z\tau k$ with $k\in K_{S'}(i;d')$
(\cref{p7:gf:walk:galois}); apply this with $o_w=o$, $o_k=d'$.
\end{proof}

\begin{proof}[Proof of \textup{(FL3)}]
We work under the hypotheses of \cref{p7:gf:fl-prop}; $T$ is the first side and $S$ the second side of $P$, and $U^\vee_j=\{0\}\cup\{-v-v'-1:v\in U^T_j,\
v'\in U^S_j\}$.
\emph{The dual point.} As in the paragraph ``Killers'' of the proof of \cref{p7:gf:fl-prop} below, $E^a$ kills the cokernel of $S^\vee$ at every
letter, so (I1) gives a point in $\mathrm{Pt}_{S^\vee}(1,i_1,0;R_{-a},R_{-a})$. Let $j=i_1$. A dual jump $w\ne0$ at $j$ is $-(v+v')-1$ with $v,v'$ in
opposite windows at $j$: if both are low, $|w|\le2\eta+1$; if one is low and the other far, $|w\pm b_j|\le\eta+W+1$ for a sign; if both are far,
$v=-\epsilon_j(b_j+r)$, $v'=\epsilon_j(b_j+r')$ with $0\le r,r'\le W$ and $|w|\le W+1$. The steps from $R_{-a}$ to $R_a$ are the $(0,m)$ with
$-a-w\le m<a-w$, so $m$ lies within $a+2\eta+W+1\le6(a+\eta+W)$ of $0$ or $\pm b_j$ ($\eta\ge1$) and costs $0$ as in the proof of (FL1). By (I2),
$\nu\in\mathrm{Pt}_{S^\vee}(1,i_1,0;z,R_a)$ with $z=\mathrm{imp}(R_{-a},R_a)$. Here $z(0,w)=a-w$ for $w<-a$ and $z(0,w)=\min(a-w,0)$ for $w\ge-a$, and
$z(a',w)=-w$ for $a'\ge1$; so $o_\nu=\mathrm{Sh}_{1,0}(z)$ ($0$ at the level $0$, $z(a'-1,\cdot)$ at the level $a'\ge1$) is non-increasing in $w$.
\emph{The rule.} By (I3), (I4), $y=\varphi x_0-x\in K_T(i;\min(\mathrm{Sh}_{1,0}(o),o))$. Note $o(0,u)=2a+\eta-u$ for $u<-a$, $o(0,u)=\min(2a+\eta-u,0)$
for $u\ge-a$, $o(a',u)=-u$ for $a'\ge1$; and $o(0,u)\ge-a-u$, $z(0,w)\ge-a-w$ (as $\mathrm{imp}(o_1,d)\ge\min(o_1,d)$). By \cref{p7:gf:fl-pairrule}
($s=0$, $l=1$) it suffices that, for $u\in U^T_{i_{a'}}$, $v\in U^S_{i_{a'}}$ and $w=-u-v-1$,
\[
\Sigma(a',u,v):=o_\nu(a',w)+\min\bigl(\mathrm{Sh}_{1,0}(o),o\bigr)(a',u)+\delta_i(a',v)>0 .
\]
\emph{Level $0$.} $\Sigma=0+\min(0,o(0,u))+b_i+W+a+\eta$. As $\epsilon_i=-1$, $u\le b_i+W$, so $o(0,u)\ge\min(2a+\eta-u,0)\ge\min(2a+\eta-b_i-W,0)$, and
$\Sigma\ge\min(b_i+W+a+\eta,\,3a+2\eta)>0$.
\emph{Level $1$.} Here $u,v$ are jumps at $j=i_1$, in the windows $\lWin(\eta;-\epsilon_j,b_j,W)$, $\lWin(\eta;\epsilon_j,b_j,W)$ with
$b_j>6(a+\eta+W)$; $\Sigma=z(0,w)+\min(o(0,u),-u)+\delta_i(1,v)$ and $\delta_i(1,v)\ge W+1-v$. (i) If $|v|\le\eta$: $\delta_i(1,v)=W+1-v+2a$,
$z(0,w)\ge-a+u+v+1$ and $\min(o(0,u),-u)\ge-a-u$; so $\Sigma\ge W+2$. (ii) If $v$ is far and $|u|\le\eta$: if $v\ge b_j$ then $w\le\eta-b_j-1<-a$, and if
$v\le-b_j$ then $w\ge b_j-\eta-1\ge a$; in both cases $z(0,w)=a-w=a+u+v+1$, and $\Sigma\ge(a+u+v+1)+(-a-u)+(W+1-v)=W+2$. (iii) If both are far, then
$|u+v|\le W$, so $-W-1\le w\le W-1$ and $z(0,w)\ge-W-1-w$ (if $w<-a$, $a-w\ge-W-1-w$; otherwise $\min(a-w,0)\ge-W-1-w$); and $|u|\ge b_j>2a+\eta$ gives
$o(0,u)=2a+\eta-u\ge-u$ (for $u<-a$ by definition, for $u>a$ as $2a+\eta-u<0$). So $\Sigma\ge(-W-1-w)+(-u)+(W+1-v)=1$.
\emph{Levels $a'\ge2$.} $o_\nu(a',w)=-w=u+v+1$, $\min(o(a'-1,u),o(a',u))=-u$ and $\delta_i(a',v)=-v$; so $\Sigma=1$.

\emph{Inherited:} \cref{p7:gf:fl-pairrule} ((Add), (Std), (Str), (Z1$'$), (Z2)), (I1)--(I4) (so the depth lemma (D) of \cref{p7:gf:walk:inputs}), and
\cref{lem:p7l-killers}(i).
\end{proof}

\par\medskip\noindent\textbf{Idea of the proof of (FL2).}\
For each letter one lowers the pole of the points over the constants step by step and then raises their depth step by step,
and bounds the length lost at each step. A step is made by an operator of the depth lemma (\cref{p7:gf:wi:raise}), which
multiplies by $p^{\rm cost}$ modulo vectors over $0$; so the quotient lost at one step is killed by $p^{\rm cost}$. It has
few generators: by a Hodge--Tate count the leading terms of the values on the line $u$ span a space of dimension at most the
multiplicity of the jump $u$, so among $fq+1$ points ($q$ that multiplicity) some primitive combination gains the step after division by $p$
(the residue ring $\mathfrak S/E=W$ has rank $f$ over $\Z_p$). Under the gap condition almost all steps cost nothing; the
remaining costs are counted with Legendre's formula.

\par\medskip\noindent\textbf{Conventions.}\
The chart is the unramified chart: $E=z+p$, $e=1$, $d_\pi=0$, $W=W(\mathbb F_{p^f})$, which is free of rank $f$ over $\Z_p$, and
$\varphi^l(E)=z^{p^l}+p$; so the step $(l,n)$ costs $\operatorname{cost}(l,n)=v_p(n)+3l$ ($v_p(0)=0$). We use the notation of \cref{p7:gf:walk:defs} and of the
proof of \cref{p7:gf:fl-prop}, the deep vectors and operators of a cost of \cref{p7:gf:wi:deepdef}, and, for an order function $c$:
$c^+_{l,u}$ is $c$ with the single value $c(l,u)$ raised by $1$, and $c^{\sharp N}(b,v)=c(b,v)+N[b=0]$, $c^\sharp=c^{\sharp1}$.
For a lattice $T$, a letter $j$ and $u\in\Z$ let $m^T_j(u)$ be the sum over the $\gamma\colon\cO\to\C_p$ over $j$ of the multiplicity
of the jump $u$ of $T$ at $\gamma$ (\cref{def:p7l-jumps}); for a side $S=(Y,C,\alpha)$, $m^S_j=m^Y_j$, as defined before \cref{p7:gf:fl-prop}. For $\Z_p$-submodules $A,B$ of a $\Z_p$-module put $\lambda(A;B)=\len_{\Z_p}\bigl(A/(A\cap B)\bigr)\in[0,\infty]$.
\emph{Inherited open items.} Through \cref{p7:gf:wi:raise} (that is, \cref{p7:gf:wi:many}) and the retraction \cref{p7:gf:wi:retract}:
the clauses (K1), (K2), (K3), (K7)(i) of \cref{p7:gf:frame} directly and (K4), (K5), (K6) through \cref{p7:gf:walk:basic,p7:gf:walk:galois},
hence input (F) of \cref{p7:gf:frame-inputs} (with Ax's theorem in \cref{p7:gf:F2-key}), and the base items of
\cref{p7:gf:frame-inputs,p7:gf:bk-base}. Through (I1), (I2) of \cref{p7:gf:cut-imports}: the same, and \cref{lem:p7l-killers}(i). Through
\cref{p7:gf:wi:extend} (used once, in \cref{p7:gf:fl2:one}): $B_{\max}\subset B_{\rm dR}$ (B5) and the $B_{\max}$-periods of
\cref{def:p7l-Zf}. The facts (Z1$'$), (Z2) enter only through these lemmas and are proved (\cref{p7:gf:Zfacts}(a),(b)). Classical
facts: (B1), (B2), (B8), (B13), (B15).

\subsubsection*{Lengths}
\begin{lemma}[\GeometryTag{HOD}\enspace Lengths]\label{p7:gf:fl2:len}
Let $A,B,B_1,\dots,B_k$ be $\Z_p$-submodules of a $\Z_p$-module $V$.
\textup{(a)} $\lambda(A;B')\le\lambda(A;B)+\lambda(B;B')$ for every submodule $B'$.
\textup{(b)} $\lambda(A;B_1\cap\dots\cap B_k)\le\sum_l\lambda(A;B_l)$.
\textup{(c)} Let $\kappa,q\ge0$. Suppose $p^\kappa A\subseteq B$, and that for all $x_0,\dots,x_q\in A$ with $px_j\in B$ there are $\beta_j\in\Z_p$, one of them equal to
$1$, with $\sum_j\beta_jx_j\in B$. Then $\lambda(A;B)\le\kappa q$.
\end{lemma}
\begin{proof}
Length is additive on short exact sequences (with values in $[0,\infty]$).
(a) The image of $A\cap B$ in $A/(A\cap B')$ is $(A\cap B)/(A\cap B\cap B')$, which embeds in $B/(B\cap B')$; the quotient by it is
$A/((A\cap B)+(A\cap B'))$, a quotient of $A/(A\cap B)$.
(b) $A/(A\cap\bigcap_lB_l)$ embeds in $\prod_lA/(A\cap B_l)$.
(c) Induction on $\kappa$; for $\kappa=0$, $A\subseteq B$. Let $\kappa\ge1$ and $A_1=\{x\in A:px\in B\}$, so $A\cap B\subseteq A_1\subseteq A$ and $A_1\cap B=A\cap B$.
The pair $(A,A_1)$ satisfies the hypotheses with $\kappa-1$: $p\cdot p^{\kappa-1}A\subseteq B$; and if $x_j\in A$ with $px_j\in A_1$, the hypothesis applied to
the $px_j$ gives $\sum\beta_jpx_j\in B$, i.e.\ $\sum\beta_jx_j\in A_1$. So $\lambda(A;A_1)\le(\kappa-1)q$. The module $A_1/(A\cap B)$ is killed by $p$;
if it had $q+1$ classes $\bar x_0,\dots,\bar x_q$ linearly independent over $\mathbb F_p$, the hypothesis (with $px_j\in B$) would give a relation
$\sum\bar\beta_j\bar x_j=0$ with some $\bar\beta_j=1$. So $\lambda(A_1;B)\le q$, and $\lambda(A;B)=\lambda(A;A_1)+\lambda(A_1;B)\le\kappa q$.
\end{proof}

\subsubsection*{A primitive relation}
\begin{lemma}[\GeometryTag{HOD}\enspace Leading terms]\label{p7:gf:fl2:span}
Let $T$ be a lattice crystalline over $\Gamma'$, $j$ a letter and $u\in\Z$. There are $r\le m^T_j(u)$ forms $\nu_1,\dots,\nu_r$ of type $u$ at $j$
such that for every form $\mu$ of type $u$ at $j$ there are $c_1,\dots,c_r\in K'$ with $\mu-\sum_kc_k\nu_k$ of type $u-1$ at $j$.
\end{lemma}
\begin{proof}
For a form $\mu$ of type $u$ at $j$ put $\delta_\mu(y)=\mu(P_j(1\otimes y))\in t^{-u}B^+_{\rm dR}$ and $s_\mu(y)=\theta(t^u\delta_\mu(y))$ ($y\in T$), a
$\Z_p$-linear map $T\to\C_p$, the \emph{symbol} of $\mu$. By (B2), $\mu$ is of type $u-1$ at $j$ if and only if $s_\mu=0$. If $c\in K'$, then $c\mu$ is a
form ($g$ fixes $c$, (B15)) and $s_{c\mu}=cs_\mu$ ($\theta(c)=c$, (B15)). As in the proof of \cref{p7:gf:kill-values}(a),
$s_\mu(gy)=\chi(g)^{-u}g\,s_\mu(y)$ for $g\in\Gamma'$ and $s_\mu(\zeta y)=[j]s_\mu(y)$; and that proof writes $s_\mu=\sum_\gamma s_{\mu,\gamma}$, where
$s_{\mu,\gamma}=0$ unless $\gamma$ lies over $j$, and for $\gamma$ over $j$, $s_{\mu,\gamma}$ lies in the $\overline{\Q}_p$-vector space $X_\gamma$ of the
maps of \cref{def:p7l-jumps} for the jump $u$ at $\gamma$, of dimension the multiplicity of $u$ at $\gamma$. Inside the $\C_p$-vector space of
$\Z_p$-linear maps $T\to\C_p$, the $\C_p$-span of $X_\gamma$ is spanned by a $\overline{\Q}_p$-basis of $X_\gamma$. Hence the $\C_p$-span $\Sigma$ of all
symbols has dimension $r\le\sum_{\gamma\text{ over }j}\dim X_\gamma=m^T_j(u)$. Choose forms $\nu_1,\dots,\nu_r$ of type $u$ at $j$ whose symbols are a basis
of $\Sigma$. For $\mu$ write $s_\mu=\sum_kc_ks_{\nu_k}$ with $c_k\in\C_p$. For $g\in\Gamma'$ and $y\in T$,
$g(s_\mu(y))=\chi(g)^us_\mu(gy)=\sum_kc_k\chi(g)^us_{\nu_k}(gy)=\sum_kc_k\,g(s_{\nu_k}(y))$; applying $g^{-1}$ gives $s_\mu=\sum_kg^{-1}(c_k)s_{\nu_k}$, so
$g^{-1}(c_k)=c_k$ by uniqueness of coordinates. Thus $c_k\in\C_p^{\Gamma'}=K'$ (B15), and $\mu-\sum_kc_k\nu_k$ is a form of type $u$ at $j$ with symbol
$0$, i.e.\ of type $u-1$ at $j$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace A maximal minor]\label{p7:gf:fl2:minor}
Let $\tau$ be an $N\times r$ matrix over $\C_p$. There are $d\le r$, rows $s_1,\dots,s_d$ and $\alpha_{kl}\in\cO_{\C_p}$ \textup{(}$k\le N$, $l\le d$\textup{)} such
that the $k$-th row of $\tau$ is $\sum_l\alpha_{kl}$ times the $s_l$-th row, for every $k$.
\end{lemma}
\begin{proof}
Let $d$ be the rank of $\tau$ (if $d=0$ there is nothing to show). Among the finitely many $d\times d$ minors choose one, $\Delta$, of largest absolute value,
with rows $s_1,\dots,s_d$ and columns $\sigma$; $\Delta\ne0$. The rows $s_l$ are independent, hence a basis of the row space; write the $k$-th row as
$\sum_l\alpha_{kl}$ times the $s_l$-th row. Restricted to the columns $\sigma$ this is a $d\times d$ system with determinant $\Delta$, and Cramer's rule gives
$\alpha_{kl}=\Delta_{kl}/\Delta$, where $\Delta_{kl}$ is the minor with rows $s_1,\dots,k,\dots,s_d$ ($k$ in place of $s_l$) and columns $\sigma$, which is
$0$ or $\pm$ a $d\times d$ minor of $\tau$. So $|\alpha_{kl}|\le1$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Jumps of the extension]\label{p7:gf:fl2:extmult}
For a side $S$, a letter $j$ and $u\ne0$, $m^{\mathcal E_S}_j(u)\le m^S_j(u)$.
\end{lemma}
\begin{proof}
Fix $\gamma$ over $j$ and let $X_\gamma(\mathcal E_S)$, $X_\gamma(Y)$ be the spaces of \cref{def:p7l-jumps} for the jump $u$. Restriction to $Y\subset\mathcal E_S$ maps
the first into the second, $\overline{\Q}_p$-linearly. If $\phi\in X_\gamma(\mathcal E_S)$ vanishes on $Y$, then, as $g(0,c)=(\alpha(c)(g),c)$, $\phi(0,c)=\phi(g(0,c))=
\chi(g)^{-u}g\phi(0,c)$ for $g$ in an open subgroup $H$, so $\phi(0,c)\in\C_p(u)^H=0$ by (B13). So restriction is injective.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace Primitive relation]\label{p7:gf:fl2:prim}
Let $T$ be a lattice crystalline over $\Gamma'$ with letter jump sets $U_j(T)$ containing its jumps over $j$; let $i$ be a letter, $b\ge0$, $u\in\Z$, $o$ an order
function with $o(b,u)<o(b,v)$ for every $v\in U_{i_b}(T)$ with $v<u$, and $n\ge m^T_{i_b}(u)$. If $y_0,\dots,y_{fn}\in N^{\rm loc}(T)\cap M^{\rm loc}_i(T;o)$, there
are $\beta_k\in\Z_p$, one of them equal to $1$, with
\[
\textstyle\sum_k\beta_ky_k=w+z,\qquad w\in N^{\rm loc}(T)\cap M^{\rm loc}_i(T;o^\sharp),\quad z\in N^{\rm loc}(T)\cap M^{\rm loc}_i(T;o^+_{b,u}).
\]
\end{proposition}
\begin{proof}
Let $j=i_b$ and $N=fn+1$. \emph{Leading terms.} Take $\nu_1,\dots,\nu_r$ ($r\le n$) from \cref{p7:gf:fl2:span}. By \cref{p7:gf:wi:gap}(b) with
$\mathcal W=t^{o(b,u)}B^+_{\rm dR}$ (for $v\in U_j(T)$, $v\le u$, $o(b,v)\ge o(b,u)$), $\nu_h(\varphi^{-b}y_k)\in t^{o(b,u)}B^+_{\rm dR}$; let
$\tau_{kh}=\theta(t^{-o(b,u)}\nu_h(\varphi^{-b}y_k))$. \Cref{p7:gf:fl2:minor} gives $d\le r$, rows $s_l$ and $\alpha_{kl}\in\cO_{\C_p}$; by (B1) choose
$a_{kl}\in A_{\inf}$ with $\theta(a_{kl})=\alpha_{kl}$, and put $y'_k=y_k-\sum_l\varphi^b(a_{kl})y_{s_l}$. It lies at $i$ and in $M^{\rm loc}_i(T;o)$, and
$\nu_h(\varphi^{-b}y'_k)=\nu_h(\varphi^{-b}y_k)-\sum_la_{kl}\nu_h(\varphi^{-b}y_{s_l})$ ($A_{\inf}$-linearity), so
$\theta(t^{-o(b,u)}\nu_h(\varphi^{-b}y'_k))=\tau_{kh}-\sum_l\alpha_{kl}\tau_{s_lh}=0$ and $\nu_h(\varphi^{-b}y'_k)\in t^{o(b,u)+1}B^+_{\rm dR}$ (B2). Let $\mu$ be any
form of type $u$ at $j$ and $\mu=\sum_hc_h\nu_h+\mu'$ as in \cref{p7:gf:fl2:span}. Then $\mu'$ is of type $u-1$, and \cref{p7:gf:wi:gap}(b) with
$\mathcal W=t^{o(b,u)+1}B^+_{\rm dR}$ (for $v\in U_j(T)$, $v\le u-1$, $o(b,v)\ge o(b,u)+1$) gives $\mu'(\varphi^{-b}y'_k)\in t^{o(b,u)+1}B^+_{\rm dR}$; with
$c_h\in K'\subset B^+_{\rm dR}$, $\mu(\varphi^{-b}y'_k)\in t^{o(b,u)+1}B^+_{\rm dR}$. So $y'_k\in M^{\rm loc}_i(T;o^+_{b,u})$.
\emph{Retraction.} By \cref{p7:gf:wi:retract}(a),(c), $z_k:=\varrho_T(y'_k)=y_k-\sum_l\varrho(\varphi^b(a_{kl}))y_{s_l}$ lies in
$N^{\rm loc}(T)\cap M^{\rm loc}_i(T;o^+_{b,u})$ ($\varrho_T$ fixes $y_k,y_{s_l}\in N^{\rm loc}(T)$). By \cref{p7:gf:lg-expand} with $M=1$,
$\varrho(\varphi^b(a_{kl}))=w_{kl}+Eq_{kl}$ with $w_{kl}\in W$, $q_{kl}\in\mathfrak S$.
\emph{Relation.} The $N=fn+1$ vectors $(w_{kl})_{l\le d}\in W^d\cong\Z_p^{fd}$ are linearly dependent over $\Z_p$ ($fd\le fn<N$); dividing a non-trivial
relation by a coefficient of least valuation gives $\beta_k\in\Z_p$, one equal to $1$, with $\sum_k\beta_kw_{kl}=0$ for all $l$. Then
\[
\textstyle\sum_k\beta_ky_k=\sum_k\beta_kz_k+\sum_l\bigl(\sum_k\beta_kw_{kl}\bigr)y_{s_l}+E\sum_l\bigl(\sum_k\beta_kq_{kl}\bigr)y_{s_l}=z+w,
\]
with $z=\sum_k\beta_kz_k$ and $w=E\,y''$, where $y''\in N^{\rm loc}(T)\cap M^{\rm loc}_i(T;o)$ ($N^{\rm loc}(T)$ is an $\mathfrak S$-module, proof of
\cref{p7:gf:wi:retract}(a)); by \cref{p7:gf:lg-basic}(a), $w\in N^{\rm loc}(T)\cap M^{\rm loc}_i(T;o^\sharp)$.
\end{proof}

\subsubsection*{Deep constants; one step}
\begin{definition}[Deep constants]\label{p7:gf:fl2:defs}
Let $S$ be a side, $i$ a letter, $t\in\Z$ and $c$ an order function. Let $X_i(t;c)$ be the set of $x\in N^{\rm loc}(\mathcal E_S)\cap
M^{\rm loc}_i(\mathcal E_S;R_t)$ that are deep for $c$ at $i$, $D_i(t;c)=\pr(X_i(t;c))$, and $Q_i=\{d^{(i)}:d\in C\}$. These are $\Z_p$-modules
(\cref{p7:gf:walk:basic}(a); $d\mapsto d^{(i)}$ is $\Z_p$-linear), and $D_i(t;c)\subseteq Q_i$. Also $X_i(t';c')\subseteq X_i(t;c)$ if $t\le t'$ and $c\le c'$ at
the jumps.
\end{definition}

Equivalently, $D_i(t;c)$ is the set of $d^{(i)}$ such that some $x\in N^{\rm loc}(\mathcal E_S)$ at $i$ with $\pr(x)=d^{(i)}$ has orders
$R_t$ and depth $c$; and $\mathrm{Pt}_S(d,i,e;R_t,c)\ne\emptyset$ if and only if $p^ed^{(i)}\in D_i(t;c)$.

\begin{lemma}[\GeometryTag{HOD}\enspace Division by $p$]\label{p7:gf:fl2:div}
Let $S$ be a side, $i$ a letter, $l\ge0$, $u\in\Z$, and $c$ an order function such that no multiple of $p$ lies strictly between $c(0,v)$ and $c(0,v)+p^l$, for
every $v\in U^S_i$. Let $x$ be deep for $c$ at $i$, and $w\in K_S(i;c^\sharp)\cap N^{\rm loc}(\mathcal E_S)$, with $px-w$ deep for $c^+_{l,u}$ at $i$. Then there is
$m\in K_S(i;c)\cap N^{\rm loc}(\mathcal E_S)$ such that $x-m$ is deep for $c^+_{l,u}$ at $i$.
\end{lemma}
\begin{proof}
Let $I=\{(0,n):c(0,v)<n<c(0,v)+p^l\text{ for some }v\in U^S_i\}$; no such $n$ is divisible by $p$, so each costs $v_p(n)=0$, and \cref{p7:gf:wi:many} gives a
$\Z_p$-linear operator $\mathcal A$ of cost $0$ mapping vectors deep for $c^\sharp$ at $i$ to vectors deep for $c^{\sharp p^l}$ at $i$ ($I$ contains the steps
$(0,n)$ with $c(0,v)+1\le n<c(0,v)+p^l$). \emph{The vector $w'$.} $w$ is deep for $c^\sharp$ (\cref{p7:gf:walk:basic}(c)), so $\mathcal Aw$ is deep for
$c^{\sharp p^l}$ and $\mathcal Aw-w\in K_S(i;c^\sharp)$ (cost $0$); hence $\mathcal Aw\in K_S(i;c^\sharp)$ and, by \cref{p7:gf:walk:improve}(a), $\mathcal Aw$ has the
orders $\mathrm{imp}(c^\sharp,c^{\sharp p^l})$. At the level $0$ this is $c(0,v)+p^l$: if $c(0,v)+1>0$ by definition; otherwise $c(0,v)<0$, and as $0$ is a
multiple of $p$ not strictly between $c(0,v)$ and $c(0,v)+p^l$, $c(0,v)+p^l\le0$ and $\min(c(0,v)+p^l,0)=c(0,v)+p^l$. At the levels $b\ge1$ it is
$\mathrm{imp}(c,c)(b,v)=c(b,v)$. By \cref{p7:gf:lg-basic}(a),(d), $w'=E^{-p^l}\mathcal Aw\in K_S(i;c)\cap N^{\rm loc}(\mathcal E_S)$.
\emph{The vector $m$.} $E^{p^l}-\varphi^l(E)=(z+p)^{p^l}-z^{p^l}-p\in p\mathfrak S$; write it $pr_0$ with $r_0\in\mathfrak S$. Put $m=r_0w'-(\mathcal Ax-x)$. Here
$r_0w'\in K_S(i;c)\cap N^{\rm loc}$, and $\mathcal Ax-x\in K_S(i;c)$ (cost $0$, $x$ deep for $c$) lies in $N^{\rm loc}$; so $m\in K_S(i;c)\cap N^{\rm loc}(\mathcal E_S)$.
\emph{$x-m$ is deep for $c^+=c^+_{l,u}$.} It lies in $N^{\rm loc}$ and $\pr(x-m)=\pr(x)$. Using $\mathcal Aw=E^{p^l}w'=\varphi^l(E)w'+pr_0w'$,
\[
p(x-m)=p\mathcal Ax-pr_0w'=\mathcal A(px-w)+\varphi^l(E)w'.
\]
$\mathcal A(px-w)$ is deep for $c^+$ (an operator of a cost maps deep vectors to deep vectors, remark after \cref{p7:gf:wi:deepdef}), and $\varphi^l(E)w'$ lies
over $0$ with orders $\ge c^+$ (\cref{p7:gf:lg-basic}(a)), hence is deep for $c^+$ (\cref{p7:gf:walk:basic}(c)). So for $g\in\Gamma'$, $y=g(x-m)-(x-m)$
satisfies $py\in M^{\rm loc}_i(\mathcal E_S;c^+)$; as $y\in M^{\rm loc}(\mathcal E_S)$ lies at $i$ and $p$ is a unit of $B^+_{\rm dR}$,
$\lambda(\varphi^{-b}y)=p^{-1}\lambda(\varphi^{-b}(py))$ gives $y\in M^{\rm loc}_i(\mathcal E_S;c^+)$.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace One step]\label{p7:gf:fl2:one}
Let $S$ be a side, $i$ a letter, $l\ge0$, $u\in\Z$ and $c$ an order function with: $c(b,v)\ge-v$ for $b\ge0$, $v\in U^S_{i_b}$; $c(l,u)<c(l,v)$ for $v\in U^S_{i_l}$,
$v<u$; and no multiple of $p$ strictly between $c(0,v)$ and $c(0,v)+p^l$ for $v\in U^S_i$. Then
\[
\lambda\bigl(D_i(0;c);D_i(0;c^+_{l,u})\bigr)\le\operatorname{cost}(l,c(l,u))\cdot f\,m^S_{i_l}(u).
\]
\end{proposition}
\begin{proof}
Write $c^+=c^+_{l,u}$, $\kappa=\operatorname{cost}(l,c(l,u))$, $X(c')=X_i(0;c')$ and $M=K_S(i;c)\cap N^{\rm loc}(\mathcal E_S)$. As $c\ge R_0$ at the jumps,
$M\subseteq X(c)$ (\cref{p7:gf:walk:basic}(c)) and $\pr(M)=0$. Since $\pr$ maps $X(c)$ onto $D_i(0;c)$ and $X(c^+)+M$ onto $D_i(0;c^+)$,
$\lambda(D_i(0;c);D_i(0;c^+))\le\lambda(X(c);X(c^+)+M)$. We apply \cref{p7:gf:fl2:len}(c) with $\kappa$ as just defined and $q=f\,m^S_{i_l}(u)$.
\emph{Killing.} Let $\mathcal A$ be the operator of \cref{p7:gf:wi:raise} for $(l,u)$ and $c$, of cost $\kappa$. For $x\in X(c)$, $\mathcal Ax$ is deep for $c^+$ and
$r=\mathcal Ax-p^\kappa x\in K_S(i;c)$, also in $N^{\rm loc}$; so $r\in M$, $\mathcal Ax=p^\kappa x+r\in X(c^+)$ (orders $R_0$, at $i$), and $p^\kappa x=\mathcal Ax-r\in
X(c^+)+M$.
\emph{Relations.} Let $x_0,\dots,x_q\in X(c)$ with $px_k=x'_k+m_k$, $x'_k\in X(c^+)$, $m_k\in M$. As $\pr(m_k)=0$, $m_k=\iota(y_k)$ with $y_k\in
W(\C_p^\flat)\otimes Y$ ($\iota$ the inclusion; $\mathcal E_S=Y\oplus C$ as $\Z_p$-modules, so the kernel of $\pr$ on
$W(\C_p^\flat)\otimes\mathcal E_S$ is $\iota(W(\C_p^\flat)\otimes Y)$). By (Str) of \cref{p7:gf:walk:inputs}, $y_k\in M^{\rm loc}_i(Y;c)$; and $y_k\in N^{\rm loc}(Y)$: a form $\mu$ of $Y$
extends to a form $\nu$ of $\mathcal E_S$ with $\nu\circ\iota=\mu$ (\cref{p7:gf:wi:extend}, $\mathcal W=B_{\rm dR}$), so $\mu(y_k)=\nu(m_k)\in\mathcal K_0$.
\Cref{p7:gf:fl2:prim} for $T=Y$ (letter jump sets $U^S_j$), $o=c$, $b=l$, $n=m^S_{i_l}(u)$ gives $\beta_k$, one equal to $1$, and
$\sum_k\beta_ky_k=w_Y+z_Y$ with $w_Y\in N^{\rm loc}(Y)\cap M^{\rm loc}_i(Y;c^\sharp)$, $z_Y\in N^{\rm loc}(Y)\cap M^{\rm loc}_i(Y;c^+)$. The map $\iota$ preserves
orders, the letter and $N^{\rm loc}$: for a form $\lambda$ of $\mathcal E_S$, $\lambda\circ\iota$ is a form of $Y$ ($Y\subset\mathcal E_S$ is
$\Gamma'$-stable), of type $v$ at a letter $j$ if $\lambda$ is ($\iota$ commutes with the $P_j$); $\iota$ commutes with $\varphi$ and with $A_{\inf}$, so
$\iota(M(Y))\subseteq M(\mathcal E_S)$, $\iota(M^{\rm loc}(Y))\subseteq M^{\rm loc}(\mathcal E_S)$ and $\iota(N^{\rm loc}(Y))\subseteq N^{\rm loc}(\mathcal E_S)$; so $w=\iota(w_Y)\in K_S(i;c^\sharp)\cap N^{\rm loc}$ and
$\iota(z_Y)$ lies over $0$ with orders $c^+$, hence is deep for $c^+$. Let $x=\sum_k\beta_kx_k$, deep for $c$. Then $px-w=\sum_k\beta_kx'_k+\iota(z_Y)$ is deep
for $c^+$. \Cref{p7:gf:fl2:div} gives $m\in M$ with $x-m$ deep for $c^+$; $x-m$ has orders $R_0$ ($m$ has orders $c\ge R_0$), lies at $i$ and in
$N^{\rm loc}$, so $x-m\in X(c^+)$ and $x=(x-m)+m\in X(c^+)+M$.
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\enspace All steps at one level]\label{p7:gf:fl2:level}
Let $S$ be a side, $i$ a letter, $l\ge0$, and $c,c'$ order functions with: $c(b,v)\ge-v$ for $v\in U^S_{i_b}$, all $b$; $c'(b,v)\le c(b,v)$ for $b\ne l$,
$v\in U^S_{i_b}$; $c'(l,\cdot)$ non-increasing on $U^S_{i_l}$; and no multiple of $p$ strictly between $c(0,v)$ and $c(0,v)+p^l$ for $v\in U^S_i$. Then
\[
\lambda\bigl(D_i(0;c);D_i(0;c')\bigr)\le\sum_{v\in U^S_{i_l}}\ \sum_{c(l,v)\le n<c'(l,v)}\operatorname{cost}(l,n)\cdot f\,m^S_{i_l}(v).
\]
\end{corollary}
\begin{proof}
Induction on the number $\sigma(c)$ of pairs $(v,n)$ in the double sum. If $\sigma(c)=0$, then $c'\le c$ at all jumps, $X_i(0;c)\subseteq X_i(0;c')$, and the left
side is $0$. Otherwise let $u$ be the least $v\in U^S_{i_l}$ with $c(l,v)<c'(l,v)$. For $v\in U^S_{i_l}$, $v<u$: $c(l,u)<c'(l,u)\le c'(l,v)\le c(l,v)$. So
\cref{p7:gf:fl2:one} applies to $c$ and $(l,u)$. The function $c^+_{l,u}$ satisfies the hypotheses of the corollary ($c^+_{l,u}\ge c$; at the level $0$ it
equals $c$ if $l\ne0$, and if $l=0$ the condition is empty as $p^0=1$), and its double sum is that of $c$ without the pair $(u,c(l,u))$. By
\cref{p7:gf:fl2:len}(a) and induction the claim follows.
\end{proof}

\subsubsection*{Lowering the pole}
\begin{proposition}[\GeometryTag{HOD}\enspace Lowering the pole]\label{p7:gf:fl2:pole}
Let $S$ be a side, $i$ a letter, $a\ge0$, $s,t\in\Z$ with $t<0$, $t<s$, and suppose $p^aQ_i\subseteq D_i(t+1;R_s)$. Then
$\lambda\bigl(D_i(t;R_s);D_i(t+1;R_s)\bigr)\le a\,f\,m^S_i(t)$.
\end{proposition}
\begin{proof}
Put $L=X_i(t;R_s)$ and $L'=\pr^{-1}(D_i(t+1;R_s))$; as $\pr(L)=D_i(t;R_s)$, $\lambda(D_i(t;R_s);D_i(t+1;R_s))=\lambda(L;L')$. We apply \cref{p7:gf:fl2:len}(c) with
$\kappa=a$, $q=f\,m^S_i(t)$. \emph{Killing:} for $x\in L$, $\pr(p^ax)=p^a\pr(x)\in p^aQ_i$. \emph{Relations:} let $x_0,\dots,x_q\in L$. By
\cref{p7:gf:fl2:extmult} ($t\ne0$), $m^{\mathcal E_S}_i(t)\le m^S_i(t)$, and $R_t(0,t)=0<t-v=R_t(0,v)$ for $v<t$; so \cref{p7:gf:fl2:prim} for $T=\mathcal E_S$
(letter jump sets $U^S_j$, which contain its jumps by \cref{p7:gf:kill-values}(b)), $o=R_t$, $b=0$, $u=t$, $n=m^S_i(t)$ gives $\beta_k$, one equal to $1$, with
$x=\sum_k\beta_kx_k=w+z$, $w$ with orders $R_t^\sharp=R_{t+1}\ge(R_t)^+_{0,t}$ and $z$ with orders $(R_t)^+_{0,t}$. So $x\in M^{\rm loc}_i(\mathcal E_S;(R_t)^+_{0,t})$;
$x$ is deep for $R_s$ (a combination of such), so \cref{p7:gf:walk:improve}(a) gives the orders $\mathrm{imp}((R_t)^+_{0,t},R_s)$, which are $\ge R_{t+1}$ at the
jumps: at the level $0$, if $(R_t)^+_{0,t}(0,v)>0$ the value is $s-v\ge t+1-v$; otherwise $v>t$ and $\min(s-v,0)\ge t+1-v$; at the levels $b\ge1$ all three
functions are $-v$. So $x\in X_i(t+1;R_s)$ and $\pr(x)\in D_i(t+1;R_s)$, i.e.\ $x\in L'$.
\end{proof}

\subsubsection*{The count}
\begin{lemma}[\GeometryTag{HOD}\enspace Points of $S$]\label{p7:gf:fl2:start}
Under the hypotheses of \cref{p7:gf:fl-prop}, for every $d\in C$, letter $i$ and $s\in\{0,a\}$,
$\mathrm{Pt}_S\bigl(d,i,s;\mathrm{imp}(R_{-(a-s)},R_{2a+\eta}),R_{2a+\eta}\bigr)\ne\emptyset$. Hence $Q_i=D_i(-\eta;R_{2a+\eta})$, and $p^aQ_i\subseteq D_i(t;R_{2a+\eta})$
for every $t\le0$.
\end{lemma}
\begin{proof}
The jumps of $S$ at every letter $j$ lie in $[-\eta,\eta]\cup\epsilon_j[b_j,b_j+W]$, so they are $\le b_j+W\le(p-3)a=(p-3)(s+(a-s))$; by
\cref{lem:p7l-killers}(i) $p^sE^{a-s}$ kills the cokernel of $S$ at every letter, and (I1) of \cref{p7:gf:cut-imports} gives a point in
$\mathrm{Pt}_S(d,i,s;R_{-(a-s)},R_{-(a-s)})$. Apply (I2) with $o_1=o_0=R_{-(a-s)}$ and $o=R_{2a+\eta}$: the steps needed are the $(0,m)$ with
$-(a-s)-u\le m<2a+\eta-u$, $u\in U^S_i$. If $|u|\le\eta$, $|m|\le2a+2\eta$; if $u=\epsilon_i(b_i+r)$, $0\le r\le W$, then $|m+\epsilon_ib_i|\le2a+\eta+W$. So $m$ is
within $6(a+\eta+W)$ of $0$ or $\pm b_i$, $v_p(m)=0$ by the gap condition, and every step costs $0$; (I2) with $e'=s$ gives the point. (This is the proof of
(FL1), which uses of $T$ only that its jumps lie in windows $\lWin(\eta;\pm\epsilon_j,b_j,W)$.)
For $s=0$: at the jumps of $S$, $\mathrm{imp}(R_{-a},R_{2a+\eta})\ge R_{-\eta}$ (levels $\ge1$: both $-v$; level $0$: for $v<-a$ the value is $2a+\eta-v$; for
$v\ge-a$ it is $\min(2a+\eta-v,0)\ge-\eta-v$, because no jump lies in $[-a,-\eta)$: far jumps have $|v|\ge b_i>a$). By (I4) the point lies in
$\mathrm{Pt}_S(d,i,0;R_{-\eta},R_{2a+\eta})$, so $d^{(i)}\in D_i(-\eta;R_{2a+\eta})$. For $s=a$ and $t\le0$: $\mathrm{imp}(R_0,R_{2a+\eta})\ge R_t$ at the level $0$ (for
$v<0$ it is $2a+\eta-v$; for $v\ge0$ it is $\min(2a+\eta-v,0)\ge t-v$), so $p^ad^{(i)}\in D_i(t;R_{2a+\eta})$.
\end{proof}

\begin{proof}[Proof of \textup{(FL2)}]
Let $\delta_i$ be as in the proof of \cref{p7:gf:fl-prop}, and let $V$ be the set of $d\in C$ such that $\mathrm{Pt}_S(d,i,0;R_0,\delta_i)\ne\emptyset$ for every
$i$, i.e.\ $d^{(i)}\in D_i(0;\delta_i)$ for every $i$. It is a $\Z_p$-submodule. With $V_i=\{d:d^{(i)}\in D_i(0;\delta_i)\}$, $C/V_i\cong Q_i/D_i(0;\delta_i)$, so by
\cref{p7:gf:fl2:len}(b) $\len_{\Z_p}(C/V)\le\sum_i\lambda(Q_i;D_i(0;\delta_i))$. Fix $i$.
\emph{The pole.} By \cref{p7:gf:fl2:start} and \cref{p7:gf:fl2:pole} with $s=2a+\eta$ for $t=-\eta,\dots,-1$ ($t<0<s$), and \cref{p7:gf:fl2:len}(a),
\[
\lambda\bigl(Q_i;D_i(0;R_{2a+\eta})\bigr)\le\sum_{t=-\eta}^{-1}a\,f\,m^S_i(t)\le a\,n_i .
\]
If $\epsilon_i=1$, $\delta_i=R_{2a+\eta}$ and $\lambda(Q_i;D_i(0;\delta_i))\le an_i$. Let $\epsilon_i=-1$, so $U^S_i\subseteq[-\eta,\eta]\cup-[b_i,b_i+W]$, and let $q_*p$ be
the least multiple of $p$ with $q_*p\ge b_i+W+a+\eta$; then $q_*p<b_i+W+a+\eta+p\le(p-2)a+p$
(by the hypothesis $b_i+W+\eta\le(p-3)a$ of \cref{p7:gf:fl-prop}, which forces $a\ge1$ since $b_i>6\eta>0$). Let $d_*(0,v)=q_*p$ and $d_*(b,v)=-v$ for $b\ge1$.
\emph{Level $0$.} \Cref{p7:gf:fl2:level} with the level $l=0$, $c=R_{2a+\eta}$, $c'=d_*$ (the divisibility condition is empty for $p^0=1$; $c'(0,\cdot)$ is constant;
$c'=c$ at the levels $\ge1$). The cost of a step $(0,y)$ is $v_p(y)$. For $|v|\le\eta$, the steps $2a+\eta-v\le y<q_*p$ lie in $[0,q_*p]$, and
$\sum_{1\le y\le q_*p}v_p(y)=\sum_{k\ge1}\lfloor q_*p/p^k\rfloor$, which is $\le q_*p/(p-1)\le a+1$, as $q_*p\le(p-2)a+p-1\le(p-1)(a+1)$. For $v=-(b_i+r)$, $0\le r\le W$, a step
$y$ divisible by $p$ would satisfy $b_i<b_i+2a+\eta\le y\le q_*p-p<b_i+W+a+\eta$, hence lie within $W+a+\eta$ of $b_i$ and vanish by the gap condition,
which is absurd; so these steps cost $0$. Hence $\lambda(D_i(0;R_{2a+\eta});D_i(0;d_*))\le(a+1)f\sum_{|v|\le\eta}m^S_i(v)\le(a+1)n_i$.
\emph{Level $1$.} \Cref{p7:gf:fl2:level} with the level $l=1$, $c=d_*$, $c'=\delta_i$. Hypotheses: $d_*(0,v)=q_*p\ge b_i+W\ge-v$ for $v\in U^S_i$; no multiple of $p$ lies
strictly between $q_*p$ and $q_*p+p$; $\delta_i(0,v)=b_i+W+a+\eta\le q_*p$ and $\delta_i(b,v)=-v$ for $b\ge2$; and $\delta_i(1,\cdot)$ is non-increasing on
$U^S_{j}$, $j=i_1$: for $v<v'$ in $U^S_j$ only the case $|v'|\le\eta<|v|$ needs a word, and there $v\le-b_j$, $v'-v\ge b_j-\eta>2a$, so
$W+1-v\ge W+1-v'+2a$. The steps at $v\in U^S_j$ are the $(1,y)$, $-v\le y<\delta_i(1,v)$: $W+1+2a[|v|\le\eta]$ of them. Each $y$ is $0$ or prime to $p$: for
$|v|\le\eta$, $|y|\le\eta+W+2a$; for $v=\epsilon_j(b_j+r)$, $|y+\epsilon_jb_j|\le2W$ and $y\ne0$; the gap condition at $j$ applies. So each costs $3$, and
$\lambda(D_i(0;d_*);D_i(0;\delta_i))\le f\sum_{v\in U^S_j}\bigl(3(W+1)+6a[|v|\le\eta]\bigr)m^S_j(v)\le3(W+1)r_{i_1}+6a\,n_{i_1}$.
\emph{Sum.} By \cref{p7:gf:fl2:len}(a), $\lambda(Q_i;D_i(0;\delta_i))\le(2a+1)n_i+3(W+1)r_{i_1}+6a\,n_{i_1}$ in both cases. Summing over $i$, as $i\mapsto i_1$ is a
bijection of the letters,
\[
\len_{\Z_p}(C/V)\le\sum_i\bigl((8a+1)n_i+3(W+1)r_i\bigr)\le11\sum_i\bigl(n_i(a+1)+r_i(W+1)\bigr).
\]
\emph{Inherited:} \cref{p7:gf:wi:raise}, \cref{p7:gf:wi:many}, \cref{p7:gf:wi:retract}, \cref{p7:gf:wi:extend}, (Str) of \cref{p7:gf:walk:inputs}, (I1),
(I2) of \cref{p7:gf:cut-imports}, \cref{lem:p7l-killers}(i), and through them the items listed under ``Inherited open items'' above.
\end{proof}
 
\begin{proof}[Proof of \cref{p7:gf:fl-prop} from \textup{(FL1)--(FL3)}]
Take $V$ as in (FL2). Let $T$, $P$, $c$ and $d\in V$ be given; for each $i$ choose $x'_i\in\mathrm{Pt}_S(d,i,0;R_0,\delta_i)$ and, by (FL1),
$x_i\in\mathrm{Pt}_T(c,i,0;o,R_{2a+\eta})$, $o=\mathrm{imp}(R_{-a},R_{2a+\eta})$. We apply (I8) with every letter a cut, $l\equiv1$, $t\equiv a$,
$\kappa=0$, $e=e'=0$.
\emph{Killers.} The jumps of $S^\vee$ at $i$ are $0$ and the $-(u+v)-1$, $u\in U^T_i$, $v\in U^S_i$ in opposite windows; as in
\cref{p7:gf:cut-jumps} they are at most $b_i+W+\eta\le(p-3)a$ (if one of $u,v$ is low and the other far the bound is $\eta+b_i+W-1$; if both are far,
$\le W-1$; if both are low, $\le2\eta-1<b_i$). By \cref{lem:p7l-killers}(i) with $(s,t)=(0,a)$, $E^a$ kills the cokernel of $S^\vee$ at every $i$.
\emph{Standard points.} No jump of $T$ at $i$ lies in $[-a,-\eta)$ (far jumps have absolute value $\ge b_i>a$). As $o\ge R_{-a}$ and
$R_{2a+\eta}\ge R_0$, (I5) gives $x_i\in\mathrm{Pt}_T(c,i,0;R_{-\eta},R_{2a+\eta})$, and $R_{2a+\eta}\ge R_{a+\eta}=\mathrm{pd}_{a,\eta,1,0}\ge
\mathrm{sd}_{a,\eta,1}$; so $x_i$ is a standard point with $t=a$, $l=1$, and also has depth $\mathrm{pd}_{a,\eta,1,0}$. For $x'_i$: $R_0\ge R_{-\eta}$, and
$\delta_i\ge\mathrm{sd}_{a,\eta,1}=R_{a+\eta}$ at the jumps of $S$: for $\epsilon_i=1$ clearly; for $\epsilon_i=-1$ at the level $0$ because $-u\le b_i+W$
for $u\in U^S_i\subseteq[-\eta,\eta]\cup-[b_i,b_i+W]$, and at the levels $\ge1$ because $\delta_i\ge-u$ there. So (I4) makes $x'_i$ a standard point.
\emph{Stops.} If $\epsilon_i=1$, the jumps of $T$ at $i$ are $\le\eta$ and those of $S$ are $\ge-\eta$; (I7) (with $l=1$, $\eta_0=0$; $x_i$ has depth
$\mathrm{pd}_{a,\eta,1,0}$, $x'_i$ and $x'_{i_{1}}$ have orders $R_0\ge R_{-\eta}$) makes $x_i$ a stop at which the move $\varphi x'_{i_{1}}-x'_i$ of $S$
is safe. If $\epsilon_i=-1$, the jumps of $S$ at $i$ are $\le\eta$, so by (I9) the standard point $x'_i$ is a stop, and by (FL3) the move
$\varphi x_{i_{1}}-x_i$ of $T$ is safe with $x'_i$ at rest. (I8) gives scaled cup coboundaries with exponent $0+0+0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7l-generic}\textup{(b)}]
Take the unramified chart; let $Y\in\lK(U)$, a crystalline pairing modulo $p^m$ of $Y$ and $L$, and the universal sides $T$ of $Y$ and $S$ of $L$
(jump sets $\{0\}\cup\bigcup_{\gamma\text{ over }i}U_\gamma$, resp.\ $\{0\}\cup\bigcup_{\gamma\text{ over }i}U'_\gamma$, in $\lWin(\eta;-\epsilon_i,B_i,W)$,
resp.\ $\lWin(\eta;\epsilon_i,B_i,W)$). Let $\nu_i$ be the number of $\gamma\colon\cO\to\C_p$ over the letter $i$. By hypothesis $L$ has at most $\mu$
jumps in $[-\eta,\eta]$ at each $\gamma$, and at most $\operatorname{rk}L$ jumps at each $\gamma$ (counted with multiplicity). The last bound holds for every lattice $L$ and
every $\gamma$. Indeed, let $X(u)$ be the $\overline{\Q}_p$-space of \cref{def:p7l-jumps} for the jump $u$ at $\gamma$; all $X(u)$ lie in the
$\C_p$-space $\Phi_\gamma$ of $\gamma$-semilinear maps $L\to\C_p$, which has dimension $\operatorname{rk}L$ ($L$ is free over $\cO$). We show that the
union of $\overline{\Q}_p$-bases of the $X(u)$, $u\in\Z$, is $\C_p$-linearly independent in $\Phi_\gamma$. Otherwise take a relation
$\sum_k c_k\phi_k=0$ with the fewest non-zero coefficients, $\phi_k$ in the basis of $X(u_k)$, $c_1=1$, and an open subgroup $H$ of $G_K$ on which
every $\phi_k$ is equivariant. For $h\in H$, applying $h$ to $\sum_kc_k\phi_k(y)=0$ and using $h\phi_k(y)=\chi(h)^{u_k}\phi_k(hy)$ gives
$\sum_kh(c_k)\chi(h)^{u_k}\phi_k=0$; subtracting $\chi(h)^{u_1}$ times the first relation kills the term $k=1$, so by minimality
$h(c_k)=\chi(h)^{u_1-u_k}c_k$ for all $k$. If $u_k\ne u_1$ this forces $c_k=0$ by (B13); and the $c_k$ with $u_k=u_1$ lie in $\C_p^H$, which is
$\overline{\Q}_p^{\,H}\subset\overline{\Q}_p$ by \cite[\S3.3, Thm.~1, p.~176]{Tate1967} applied to the finite extension $\overline K^H$ (recalled, without proof, as the degree-$0$ part of $(B_{\rm HT})^H=\overline K^H$ in \cite[\S3.5, p.~141]{Fontaine1994}; as in (B15);
this is the theorem of Ax, Sen and Tate). So the relation is a non-trivial $\overline{\Q}_p$-relation among basis vectors of $X(u_1)$, which is
impossible. Hence $\sum_u\dim_{\overline{\Q}_p}X(u)\le\operatorname{rk}L$. So
$n_i=f\nu_i\mu$ and $r_i=f\nu_i\operatorname{rk}L$ satisfy the hypotheses of \cref{p7:gf:fl-prop}, whose other hypotheses are those of
\cref{thm:p7l-generic} with $b_i=B_i$. Let $V\subseteq\lZf(L)$ be the submodule it provides (it depends only on $S$). For $x\in V$ and every
$Y$, pairing and $a_Y\in\lZf(Y)$, the cup product of $a_Y$ and $x$ is a coboundary; so $V\subseteq\lZf(L)\cap\lcup(\lK(U),L)$, and
\[
\len_{\Z_p}\bigl(\lZf(L)/(\lZf(L)\cap\lcup)\bigr)\le\len_{\Z_p}(\lZf(L)/V)\le11f\bigl(\mu(a+1)+\operatorname{rk}L\,(W+1)\bigr)\sum_i\nu_i .
\]
The sets of $\gamma$ over distinct letters are disjoint (the Teichm\"uller lifts of distinct letters are distinct), so $\sum_i\nu_i\le[\cO:\Z_p]$. For
a finite-length $\cO$-module $M$, $\len_{\Z_p}(M)=[\cO:\Z_p]\,\len(M)$ with the normalisation $\len(\cO/p)=1$ of \S\ref{subsec:p7l-objects} (both sides
are additive and agree on the residue field of $\cO$, of $\Z_p$-length $f_\cO$ and normalised length $1/e_\cO$). Dividing by $[\cO:\Z_p]$ gives
$\ldef(\lK(U),L)\le11f(\mu(a+1)+\operatorname{rk}L\,(W+1))$. Inherited: through (FL2) (proved in \cref{p7:gf:fl2:one} ff.) the items declared there; through \cref{p7:gf:cut-imports} and
\cref{p7:gf:fl-pairrule} the statements (D), (Add), (Std), (Str) of \cref{p7:gf:walk:inputs} (proved there) and (Z1$'$), (Z2) (\cref{p7:gf:Zfacts});
and through \cref{lem:p7l-killers}(i) the clauses of \cref{p7:gf:frame} named there, and through them input (F) (with
\cref{p7:gf:F2-key} and Ax's theorem) and the base items (B1)--(B9).
\end{proof}

\par\medskip\noindent\textbf{Relation to earlier work.}\
(1) The arguments of this subsection are combinatorial and $p$-adic bookkeeping on top of the walk of \cref{prop:p7l-walk}; we know of no
source that states \cref{thm:p7l-sparse,thm:p7l-anypattern} or \cref{p7:gf:fl-prop}. The counting of $v_p$ over windows
(\cref{p7:gf:cut-vp-sum}) is Legendre's formula in an interval; the approximation (K7)(ii) used in \cref{p7:gf:cut-longgap} rests on input (R)
of \cref{p7:gf:frame-inputs}, whose idea (splitting off the constant part of a $\varphi$-module by a series that converges on a smaller disc)
is Kisin's \cite[Lemma~1.2.6, p.~467]{Kisin2006}; the expansion in powers of $E$ itself is elementary. The source files of the formal proof
name as related work Gao--Liu (integral Sen theory) and Iovita--Marmora (continuity of $H^1_f$);
they are not used. In \cref{p7:gf:cut-depthstep} the Eisenstein property of the minimal polynomial of a uniformiser of a
totally ramified extension \cite[Ch.~I, \S6, Prop.~18, p.~19]{Serre1979}, the bound $v(P'(\pi))\le v_p(e)+(e-1)/e$ for the different (\cite[Ch.~III, \S6, Remark~1 after Prop.~13, p.~58]{Serre1979}, $w(f'(\pi))\le e-1+w(e)$, divided by $e$) and the lifting-the-exponent estimate for $v((1+\delta)^m-1)$ are classical; they are proved there in the form used.
(2) What is changed: nothing is adapted from a source; the constants are those of the formal proof. (3) Everything
is proved in this subsection (the classical facts named in (1) are proved where they are used).
 
\begin{remark}[What the constants depend on]
In \cref{thm:p7l-sparse,thm:p7l-anypattern} the exponent is linear in $K'\approx2v/Q$ times $m$, which after division by $Q=kt$ is the source
of the factor $m/k$; in \cref{thm:p7l-generic}(b) the bound is linear in the number $\mu$ of low jumps (counted with multiplicity), which is $\le nm/k$ by (Row3). Any
proof that loses a factor $\operatorname{rk}L$ in place of $\mu$, or a factor $b/\ell$ per jump in place of the valuation of the factorial,
breaks the budget (\cref{subsec:p7-ledger}).
\end{remark}
 
\subsection{Proof of \cref{thm:p7l-oneplace}}\label{subsec:p7l-assembly}
Let $L$ be $L_0$ ($x_L=1$, $\rho=n$) or $L_c$ ($x_L=t$, $\rho=1$), and put $\mu=\lfloor\rho m/(kx_L)\rfloor$ and $K_\ell=\lfloor2v/Q\rfloor$ with
$v=v_\ell^{\rm cris}$. The dual $L^\vee(1)$ is in the class $\lK'$ dual to $\lK$ (jumps $-U-1$, polynomials $Q(s^{-1})$).
 By \cref{lem:p7l-windows} the jumps of $\lK$ and of $L^\vee(1)$ fit opposite windows, with start
$b+\delta$ at thick and $G+\delta$ at thin embeddings.

\emph{Case 1: $\ell\in\{p_0,p_1\}$ and $\lK$ tame.} Then $K=\Ql$ (\cref{lem:p7l-sizes}), all $\gamma$ give the same $\sigma$, and
\cref{thm:p7l-tame} gives cup exponent $e=3r^2((r+t)r+1)^2+150(h^2+4t+2)$. By \cref{lem:p7l-exponent,lem:p7l-sizes},
$\ldef\le2e\rho\le\rho\cdot10^6\frac mk\,b\,v_\ell(M)/t\le d_w\rho\lambda_\ell/x_L$.

\emph{Case 2: $\lK$ crystalline, $\ell\le Q$.} By \cref{lem:p7l-letters}(ii),(iii),(iv) the hypotheses of \cref{thm:p7l-sparse} hold with $J=\lfloor
\log_\ell h^3\rfloor$, low window widened to $2G$ (it absorbs the far windows of thin embeddings, $\delta+W\le G$), and, by
\cref{lem:p7l-arith}(iii), with exponent $10^4K_\ell(J+1)\le10^4K_\ell m$ ($J<m$ since $\log_\ell h^3\le2\log(4b)<m$).
\emph{Case 3: crystalline, $\ell>Q$, $v\ge h^3$.} \Cref{thm:p7l-anypattern} with $K_\ell$ gives exponent $10^4K_\ell m$ (its numerical
hypotheses follow from \cref{lem:p7l-arith}(i) and \cref{lem:p7l-sizes}).
In Cases 2 and 3, \cref{lem:p7l-exponent} gives $\ldef\le d_w\rho\cdot2\cdot10^4K_\ell m\le d_w\cdot10^5(\rho K_\ell m+\mu v)$.
\emph{Case 4: crystalline, $\ell>Q$, $v<h^3$.} By \cref{lem:p7l-arith}(iv) and \cref{lem:p7l-letters}(i), \cref{thm:p7l-generic} applies with
$a=2(v+1)$: if $v<\lfloor h/5\rfloor$ or $L=L_c$ the defect is $0$ (no jump in $[-2(v+1),0)$ since negative jumps are $\le-h/2$, resp.\ the dual
jumps lie in $[-\eta,0]$); otherwise it is $\le11f_w(\mu(2v+3)+\rho(W+1))\le d_w\cdot10^5(\rho K_\ell m+\mu v)$, using $2v+3\le6v$, $m\ge1$
and $W+1\le K_\ell$ (as $v\ge h/5$ and $99WQ\le h$).

\emph{Comparison.} $10^5(\rho K_\ell m+\mu v)\le10^5\bigl(\rho\frac{2v}{kx_L}m+\frac{\rho m}{kx_L}v\bigr)=3\cdot10^5\frac{\rho mv}{kx_L}
\le\rho\lambda_\ell/x_L$, since $Q=kt\ge kx_L$. This proves \cref{thm:p7l-oneplace}. $\square$

\subsection{Remarks: Fontaine--Laffaille}\label{subsec:p7l-remarks}
\emph{Large $\ell$ as a cross-check.} For $\ell\nmid M$, $\ell>2b+30h^3$, the defect vanishes (Case~4 with $v=0$). In that range all jumps of
$Y$, $L$ and of the extensions involved lie in an interval of length $<\ell-1$ and $K/\Ql$ is unramified, so the vanishing also follows from
Fontaine--Laffaille theory: the torsion functor is exact and faithful, and fully faithful on the subcategories of Thm.~6.1
\cite[Thm.~3.3, p.~562, announced in n$^\circ$~0.6, p.~550; Thm.~6.1, p.~581, announced in n$^\circ$~0.9, pp.~551--552]{FontaineLaffaille1982}, hence the image of $H^1_f$ of a lattice in
$H^1(K,T/\ell^m)$ depends only on $T/\ell^m$ (compare \cite[Lemma~4.5, pp.~365--366]{BlochKato1990}, which identifies $H^1_e$ of
Fontaine--Laffaille lattices, for $K$ unramified and weights in $[i,j]$ with $i\le0<j$, $j-i<\ell$, with $h^1$ of the filtered module; the
statement for $H^1_f$ used here is not stated there), and a cup product of two classes that lift to
integral $H^1_f$ lands in $H^2(K,\cO(1))\cong\cO$ (torsion free) and vanishes rationally by Bloch--Kato orthogonality. This is not used.

\emph{Base items.} The four exponent theorems of \cref{sec:p7l-kisin} are stated precisely and proved there
(the frame theorem \cref{p7:gf:frame}, \cref{lem:p7l-killers}, \cref{prop:p7l-walk} and the remaining theorems; the length statement (FL2) of the
few-low-jumps proposition from \cref{p7:gf:fl2:len} on). The classical facts recalled from Serre, (B11) (Witt vectors) and (B12) (a class killed by
restriction to an open subgroup is killed by the index), are proved in \cite[Ch.~II, \S6; Ch.~VIII, \S2]{Serre1979} and
\cite[Ch.~I, \S2]{Serre1994CG} (see their statements).
The facts on Colmez's ring $B_{\max}$ (base items (B5), (B6), input (C3), the $B_{\max}$-periods of the crystalline cocycles of
\cref{def:p7l-Zf}, the test of crystallinity on the inertia group with $B_{\max}$) are proved in \cref{p7:gf:bmax}, and (B3), (B4), (B8),
(B9), (B15) are cited from Fontaine's Expos\'e~II \cite{FontaineExpII1994} or proved where they are stated. No step remains to be proved.
\providecommand{\tlg}{\operatorname{lg}}          %
\providecommand{\tglob}{\operatorname{glob}}
\providecommand{\tplc}{\operatorname{plc}}
\providecommand{\tfst}{\operatorname{fst}}
\providecommand{\tSel}{\operatorname{Sel}}
\providecommand{\tHs}{H^1_{\rm s}}
\providecommand{\tHur}{H^1_{\rm ur}}
\providecommand{\tev}{\operatorname{ev}}
\providecommand{\tinv}{\operatorname{inv}}
\providecommand{\tCl}{\mathrm{Cl}}
\providecommand{\tArt}{\operatorname{Art}}

\section{Tied Selmer groups and the choice of the twist}\label{sec:p7-twist}

\subsection*{What is proved}
This section proves C5.4 and C5.5. C5.4 (\cref{thm:p7t-tied-precise}): for finitely many Galois lattices with local
conditions above $\ell$ (\emph{Selmer data}), boundedly many auxiliary primes, chosen by Chebotarev's theorem and carrying
anticyclotomic characters of order $\ell^N$, with \emph{tie parameters}, make all the \emph{tied} Selmer groups modulo
$\ell^M$ short: of length at most a number $\tglob(T)+\tplc(T)$ fixed by the lattice. C5.5
(\cref{thm:p7t-twist-abstract,thm:p7t-twist-rows}): one anticyclotomic character $\psi$ of $\ell$-power order, ramified at
these primes, makes the Selmer groups of the twists $T\psi^j$, $1\le j\le m$, short and keeps finitely many interpolated
$L$-values barely divisible; for the rows of \cref{thm:p7-rows} this is \cref{thm:p7-twist} with the constant $e'_\ell$.

\subsection*{Why it is needed}
Ribet's method (\cref{sec:p7-ribet}) bounds a congruence denominator by the length of a Selmer group of the twisted row
$\psi R$. That group cannot be bounded for $\psi=1$ (it contains the arithmetic of the row); it is \emph{changed} by the
twist. In the reading through three mechanisms this section belongs to \emph{cost control}: it shows that the twisted Selmer
groups and the twisted $L$-values cost only $e'_\ell$ at $\ell$, a quantity whose sum over $\ell$ is a fixed power of $x$
(\cref{subsec:p7-ledger}).

\subsection*{What it depends on}
The balanced lattices of \cref{thm:p7-balanced}, which provide the Selmer data; the integral interpolation of
\cref{prop:p7-measure} (Part~VI, Theorem~\xlab{p6:thm:interpolation}); and the literature: the Greenberg--Wiles formula
\cite[Thm.~2.19, p.~62]{Darmon1995}, Poitou--Tate duality \cite[Thm.~I.4.10, p.~57]{Milne2006}, local duality and the
tame pairing \cite[Cor.~I.2.3, p.~28; Thm.~I.2.6, p.~30; Thm.~I.2.8, p.~31]{Milne2006} (the tame pairing, \cref{lem:p7t-tame}, is computed from these and the definition of the invariant; Rubin states it as \cite[Lemma~I.4.7(ii), pp.~10--11]{Rubin2000} with a pointer to Milne), class field theory
and Chebotarev's theorem \cite[Ch.~VII, Thm.~(13.4), p.~545]{Neukirch1999}.

\subsection*{Main idea}
\emph{Tied conditions.} At an auxiliary prime $P$ where the module $W$ is trivial and $\Nm P\equiv1\pmod{\ell^N}$, the
classes are homomorphisms determined by their values at a tame generator $\tau$ and a Frobenius $\varphi$; a \emph{tie}
$x(\tau)=s\,x(\varphi)$ is a local condition of the same size as the unramified one. Hence the Greenberg--Wiles formula
compares a tied Selmer group with its dual without loss (\cref{prop:p7t-count}). \emph{Killing the dual.} If no new prime can
shorten the tied groups, Poitou--Tate duality and Chebotarev's theorem force every dual class to come from a
$G_E$-homomorphism $W\to W^{*\cc}$ (\cref{prop:p7t-mirror}); otherwise a new prime with a generic slope shortens them
(\cref{lem:p7t-tilting}). \emph{From ties to a twist.} On the line $X_{P_0}=Y$, $X_v=s_vY$ of the universal twist
$\prod_v(1+X_v)^{\lambda_v}$, the ties become the tame relation of the twisted representation; so one polynomial bounds the
twisted Selmer lengths and is small at a point of the line (\cref{prop:p7t-datum-poly}). The twisted $L$-values are
polynomials of the same kind (\cref{prop:p7t-system-poly}). Finally, roots of unity of $\ell$-power order at which finitely many
polynomials of arbitrary degree are hardly more divisible than at given points exist by an averaging argument
(\cref{prop:p7t-roots}); they define $\psi$.

\subsection*{Where it is used}
\Cref{thm:p7t-twist-rows} is used in \cref{sec:p7-denominators} (hypothesis of \cref{thm:p7-denominators}) and in the
assembly (\cref{sec:p7-assembly}, Step~2). \Cref{thm:p7t-tied-precise} is used only here.

\subsection*{Relation to the formal proof}
The objects and constants are those of the readable edition of the formal proof. The argument differs
from that of the formal proof in one place: the formal proof replaces duality by inequality-only counts
(``relations at split primes''); here the dual Selmer group is the genuine
Galois-cohomological one, the count is the Greenberg--Wiles \emph{formula}, and the description of the image of a relaxed
Selmer group at a new prime is Poitou--Tate duality (\cref{lem:p7t-orth}). The algebra of the ``mirror'' argument and of the
twisting is the formal proof's.

\subsection{Conventions}\label{subsec:p7t-conv}
$\cO$ is a coefficient ring with uniformiser $\varpi$, residue field $k_\cO$ and ramification index $e_\cO$ over $\Zl$; $K$ is
its fraction field. For a finite $\cO$-module $X$, $\tlg(X)$ is the number of its composition factors and
$\len(X)=\tlg(X)/e_\cO$ (so $\len(\cO/\ell)=1$, as in \cref{subsec:p7-notation}); $v$ is the valuation with $v(\ell)=1$.
For $g\in G_E$ put $g^{\cc}=\cc g\cc^{-1}$ and $g^{-\cc}=(g^{\cc})^{-1}$. Fix once and for all a compatible system
$(\zeta_m)_m$ of primitive roots of unity in $\overline\Q$, and identify $\mu_{\ell^\infty}$ with $\Ql/\Zl$ by it.

For a place $w$ of $E$ not above $\ell$ we fix a place $B$ of $\overline\Q$ above it, with decomposition group
$G_w=G_B$ and inertia group $I_w=I_B$. An \emph{arithmetic Frobenius} at $B$ is an element of $G_B$ acting on the residue
field by $x\mapsto x^{\Nm w}$. A \emph{normalised tame generator} at $B$ (for $\ell^N$) is an element $\tau\in I_B$ with
$\tau(\varpi_w^{1/\ell^N})=\zeta_{\ell^N}\varpi_w^{1/\ell^N}$ for a uniformiser $\varpi_w$ of $E_w$ and a root
$\varpi_w^{1/\ell^N}$ in the completion at $B$.

\begin{lemma}[\NumberTag{GAL}]\label{lem:p7t-conjgen}
If $\tau$ is a normalised tame generator and $\varphi$ an arithmetic Frobenius at $B$, then $\tau^{-\cc}$ is a normalised
tame generator and $\varphi^{\cc}$ an arithmetic Frobenius at the place $\cc(B)$, which lies above $\bar w$.
\end{lemma}
\begin{proof}
$\cc(\varpi_w)$ is a uniformiser at $\bar w$ and $\cc(\varpi_w^{1/\ell^N})$ an $\ell^N$-th root of it. Then
$\tau^{-\cc}\bigl(\cc(\varpi_w^{1/\ell^N})\bigr)=\cc\tau^{-1}(\varpi_w^{1/\ell^N})=\cc(\zeta_{\ell^N}^{-1})\,\cc(\varpi_w^{1/\ell^N})
=\zeta_{\ell^N}\,\cc(\varpi_w^{1/\ell^N})$. The second claim is clear.
\end{proof}

For a finite discrete $\cO[G]$-module $W$ ($G$ a profinite group) let $W^*=\Hom_{\Zl}(W,\mu_{\ell^\infty})$ (Cartier dual),
an $\cO$-module through $W$; it is isomorphic to the module $\Hom_\cO(W,K/\cO(1))$ of \cref{thm:p7-balanced}, and lengths do not
depend on this choice. For a place $w$ the local pairing $\langle\,,\rangle_w\colon H^1(E_w,W)\times H^1(E_w,W^*)\to\Q/\Z$
is cup product followed by the invariant; it is perfect, and for $w\nmid\ell$ with $W$ unramified at $w$ the unramified
subgroups $\tHur$ are exact annihilators of each other \cite[Cor.~I.2.3, p.~28; Thm.~I.2.6, p.~30]{Milne2006}. Write
$\tHs=H^1/\tHur$.

\begin{lemma}[\NumberTag{GAL}\enspace The tame pairing]\label{lem:p7t-tame}
Let $w\nmid\ell$, let $W$ be killed by $\ell^N$, and suppose that $G_w$ acts trivially on $W$ and on $\mu_{\ell^N}$. Then
classes in $H^1(E_w,W)$ are homomorphisms $G_w\to W$, and $x\mapsto(x(\varphi),x(\tau))$ is an isomorphism
$H^1(E_w,W)\cong W\oplus W$ for any arithmetic Frobenius $\varphi$ and normalised tame generator $\tau$ at $w$; $x\mapsto x(\tau)$
induces $\tHs(E_w,W)\cong W$ and $y\mapsto y(\varphi)$ induces $\tHur(E_w,W^*)\cong W^*$. There is a sign $\epsilon=\pm1$,
depending only on these conventions (in fact $\epsilon=-1$; see the proof), such that $\langle x,y\rangle_w=\epsilon\,y(\varphi)\bigl(x(\tau)\bigr)$ for
$x\in H^1(E_w,W)$ and $y\in\tHur(E_w,W^*)$.
\end{lemma}
\begin{proof}
\emph{Step 0: notation and conventions.} Write $K=E_w$, computed in the completion at $B$, $\overline K$ for the algebraic closure
of $K$ in that completion, $G_K=G_w$, $I=I_w$, $n=\ell^N$, and $p\ne\ell$ for the residue characteristic. As $G_K$ acts trivially
on $\mu_n$, $\mu_n\subset K$. Let $K^{\rm ur}\subset\overline K$ be the maximal unramified extension and $\Gamma=G_K/I=\Gal(K^{\rm ur}/K)$;
the image $\bar\varphi$ of $\varphi$ in $\Gamma$ is the Frobenius automorphism ($x\mapsto x^{\Nm w}$ on the residue field), and $\Gamma$ is
isomorphic to $\widehat\Z$ with $\bar\varphi\mapsto1$ (the finite unramified extensions of $K$ correspond to the finite extensions of the
residue field, whose Galois groups are cyclic and generated by $x\mapsto x^{\Nm w}$; this is presupposed in \cite[Example~I.1.6(a),(b), p.~19]{Milne2006}, where (a) is applied to $G/I$ with the Frobenius automorphism as generator). Hence for every finite abelian group $A$ with trivial action, $\chi\mapsto\chi(\bar\varphi)$ is a
bijection $\Hom_{\rm cts}(\Gamma,A)\to A$. Cochains are continuous inhomogeneous cochains, with $(dc)(g)=gc-c$ for $0$-cochains and
$(dc)(g,h)=g\,c(h)-c(gh)+c(g)$ for $1$-cochains (written multiplicatively when the module is multiplicative); the cup product of
$1$-cochains is $(a\cup b)(g,h)=a(g)\otimes g\,b(h)$; connecting homomorphisms are formed by lifting a cocycle and applying $d$. The
invariant is that of \cite[Example~I.1.6(b), p.~19]{Milne2006}: for a $2$-cocycle $\gamma$ of $\Gamma$ with values in $K^{\rm ur\times}$,
\[
\operatorname{inv}\bigl(\operatorname{Inf}[\gamma]\bigr)=\chi(\bar\varphi),\qquad\text{where }\delta\chi=[\operatorname{ord}\circ\gamma]\ \text{in }H^2(\Gamma,\Z),\ \chi\in H^1(\Gamma,\Q/\Z),
\]
$\delta$ the connecting map of $0\to\Z\to\Q\to\Q/\Z\to0$ and $\operatorname{ord}$ the normalised valuation of $K^{\rm ur}$. The local pairing is
$\langle x,y\rangle_w=\operatorname{inv}(e_*(x\cup y))$, where $e\colon W\otimes W^*\to\mu_n\subset\overline K^\times$, $e(m\otimes\lambda)=\lambda(m)$ (as
$\ell^NW=0$, $W^*=\Hom(W,\mu_n)$). Finally $[\,\cdot\,]\colon\mu_{\ell^\infty}\to\Ql/\Zl\subset\Q/\Z$ is the identification of
\cref{subsec:p7t-conv}, $[\zeta_{\ell^k}]=\ell^{-k}$; the formula of the lemma is read through it. We prove the lemma with
$\epsilon=-1$. (The perfectness and annihilator statements quoted before the lemma do not depend on these sign conventions; a different
universal convention for the cup product, for $\delta$ or for $[\,\cdot\,]$ changes $\epsilon$ by a universal sign. The uses of the lemma (\cref{lem:p7t-tiedsize}, which needs only the first assertions, \cref{lem:p7t-orth} and \cref{lem:p7t-reciprocity}) need at most that $\epsilon$ is the same at all places; the proof gives $\epsilon=-1$ at every place.)

\emph{Step 1: two characters.} Let $u\colon G_K\to\Z/n$ be the unramified homomorphism with $u(\varphi)=1$ (Step~0). Let
$\varpi=\varpi_w$ and $\pi=\varpi_w^{1/\ell^N}$ be the uniformiser and the root in the definition of $\tau$, and put
$\kappa(g)=g(\pi)/\pi$. As $\pi^n=\varpi\in K$, $\kappa(g)\in\mu_n$; as $\mu_n\subset K$, $\kappa(gh)=g(\kappa(h)\pi)/\pi=\kappa(h)\kappa(g)$, so
$\kappa\colon G_K\to\mu_n$ is a homomorphism, and $\kappa(\tau)=\zeta_n$. Write $\kappa(g)=\zeta_n^{k(g)}$ with $k\colon G_K\to\Z/n$ a
homomorphism, $k(\tau)=1$.

\emph{Step 2: the structure of $H^1$.} As $G_K$ acts trivially on $W$, $Z^1(G_K,W)=\Hom(G_K,W)$ and $B^1=0$, so $H^1(E_w,W)=\Hom(G_K,W)$;
the unramified classes are $\tHur(E_w,W)=\Hom(\Gamma,W)$, inflated, and likewise for $W^*$. Let $\Phi(x)=(x(\varphi),x(\tau))\in W\oplus W$.
$\Phi$ is onto: for $(m_1,m_2)$, the homomorphism $x=u\cdot(m_1-k(\varphi)m_2)+k\cdot m_2$ (products $\Z/n\times W\to W$, as $nW=0$) has
$x(\varphi)=m_1$ and $x(\tau)=m_2$, because $u(\tau)=0$. Orders: $\#W$ is a power of $\ell\ne p$, so the Euler characteristic
$\#H^0\,\#H^2/\#H^1$ of $W$ is $1$ \cite[Thm.~I.2.8, p.~31]{Milne2006}; $H^0(E_w,W)=W$; and by local duality
\cite[Cor.~I.2.3, p.~28]{Milne2006}, applied to $M=W^*$ (whose dual $\Hom(W^*,\overline K^\times)$ is $W$) with $r=2$,
$\#H^2(E_w,W)=\#H^0(E_w,W^*)=\#W^*=\#W$. Hence $\#H^1(E_w,W)=(\#W)^2$ and $\Phi$ is an isomorphism. If $x(\tau)=0$, the unramified
$x'=u\cdot x(\varphi)$ has $\Phi(x')=\Phi(x)$, so $x=x'$; thus the kernel of $x\mapsto x(\tau)$ is exactly $\tHur(E_w,W)$, and
$x\mapsto x(\tau)$ induces $\tHs(E_w,W)\cong W$. By Step~0, $y\mapsto y(\varphi)$ is an isomorphism $\tHur(E_w,W^*)\cong W^*$, with inverse
$\lambda\mapsto u\cdot\lambda$. (This also re-proves the first assertion of the lemma without the structure of the tame Galois group.)

\emph{Step 3: the basic cup product.} The $2$-cocycle $\kappa\cup u$ has values in $\mu_n\otimes\Z/n=\mu_n$, $(\kappa\cup u)(g,h)=\kappa(g)^{u(h)}$; we
claim $\operatorname{inv}[\kappa\cup u]=-1/n$, the class being taken in $H^2(G_K,\overline K^\times)$ through $\mu_n\subset\overline K^\times$. Let
$\tilde u(h)\in\{0,\dots,n-1\}$ represent $u(h)$; it factors through the finite quotient $G_K/\ker u$, and $z(g,h)=(\tilde u(g)+\tilde u(h)-\tilde u(gh))/n$ is an integer.
The $1$-cochain $c(h)=\pi^{\tilde u(h)}$ with values in $\overline K^\times$ is continuous, and
\[
(dc)(g,h)=g(\pi)^{\tilde u(h)}\,\pi^{-\tilde u(gh)}\,\pi^{\tilde u(g)}=\Bigl(\frac{g(\pi)}{\pi}\Bigr)^{\tilde u(h)}\pi^{\tilde u(g)+\tilde u(h)-\tilde u(gh)}
=(\kappa\cup u)(g,h)\cdot\varpi^{z(g,h)} .
\]
Hence $[\kappa\cup u]=-[\varpi^{z}]$ in $H^2(G_K,\overline K^\times)$. Now $z$ factors through $\Gamma$, so $\varpi^z$ is the inflation of the $2$-cocycle
$\bar z\mapsto\varpi^{\bar z}$ of $\Gamma$ with values in $K^\times\subset K^{\rm ur\times}$, and $\operatorname{ord}\circ\varpi^{z}=z$. Let
$\chi=\tilde u/n\bmod\Z\in\Hom(\Gamma,\Q/\Z)$; it lifts to $\tilde u/n\colon\Gamma\to\Q$, and $d(\tilde u/n)=z$ (trivial action), so $\delta\chi=[z]$.
By Step~0, $\operatorname{inv}[\varpi^z]=\chi(\bar\varphi)=1/n$, and $\operatorname{inv}[\kappa\cup u]=-1/n$.

\emph{Step 4: the pairing.} Let $x\in H^1(E_w,W)$ and $y\in\tHur(E_w,W^*)$; put $m=x(\tau)$ and $\lambda=y(\varphi)$, so $y=u\cdot\lambda$ (Step~2). The
homomorphism $x_0=x-k\cdot m$ has $x_0(\tau)=0$, so it is unramified (Step~2), and $\langle x_0,y\rangle_w=0$ because the unramified subgroups annihilate
each other \cite[Thm.~I.2.6, p.~30]{Milne2006} ($W$ is finite, unramified, of order prime to $p$, and its $W^d=\Hom(W,R^{\rm ur\times})$ is all of
$W^*$, as $\mu_{\ell^\infty}$ consists of units). For the other term, $\lambda(m)\in\mu_n$, say $\lambda(m)=\zeta_n^{\,a}$ with $a\in\Z/n$; then
\[
e_*\bigl((k\cdot m)\cup(u\cdot\lambda)\bigr)(g,h)=\lambda(m)^{k(g)u(h)}=\bigl(\zeta_n^{k(g)}\bigr)^{a\,u(h)}=\bigl((\kappa\cup u)(g,h)\bigr)^{a},
\]
so by Step~3, $\langle k\cdot m,y\rangle_w=a\cdot(-1/n)=-[\lambda(m)]$. By bilinearity,
\[
\langle x,y\rangle_w=-\bigl[\,y(\varphi)\bigl(x(\tau)\bigr)\bigr],
\]
which is the assertion with $\epsilon=-1$, for every place $w\nmid\ell$, every $W$ and $N$ as in the lemma, every arithmetic Frobenius $\varphi$ and every
normalised tame generator $\tau$.
 \end{proof}

\subsection{Selmer data}\label{subsec:p7t-data}
Throughout, $S_0$ is a finite set of finite places of $E$ containing those above $\ell$, and $g_0\in G_E$ lies in the inertia
group of some place of $S_0$ not above $\ell$.

\begin{definition}[Local conditions by relations]\label{def:p7t-relations}
Let $T$ be a finite free $\cO$-module with a continuous action of $G_w$. A \emph{local condition by relations} is a finitely
generated $\cO$-submodule $Z_w$ of the continuous cocycles $Z^1(G_w,T)$ containing the coboundaries. Its \emph{relations} are
the finitely supported functions $f\colon G_w\to\End_\cO(T)$ with $\sum_gf(g)\xi(g)=0$ for all $\xi\in Z_w$. For every
discrete torsion $\cO$-module $B$ let $Z_w(B)$ be the cocycles $z\colon G_w\to T\otimes_\cO B$ with $\sum_gf(g)z(g)=0$ for all
relations $f$, and $L_w(B)=Z_w(B)/B^1\subseteq H^1(G_w,T\otimes B)$.
\end{definition}

\begin{lemma}[\NumberTag{IW}]\label{lem:p7t-relations}
\textup{(a)} Coboundaries lie in $Z_w(B)$, and for every injective $\cO$-linear $j\colon B\to B'$ one has
$j_*^{-1}(L_w(B'))=L_w(B)$. If $B$ is a module over a coefficient ring $\cO'\supseteq\cO$, $L_w(B)$ is an $\cO'$-submodule.
\textup{(b)} $\tlg Z_w(\cO/a)\le\operatorname{rk}_\cO(Z_w)\cdot\tlg(\cO/a)$ for $a\in\cO\smallsetminus\{0\}$.
\end{lemma}
\begin{proof}
(a) Coboundaries of $T$ lie in $Z_w$, so every relation kills them, hence (the relations being $\cO$-linear) it kills the
coboundaries $g\mapsto(g-1)b$, $b\in T\otimes B$. A cocycle with values in $B$ satisfies a linear relation if and only if its
image under the injective map $j$ does; and if $j_*[z]=[z']$ with $z'\in Z_w(B')$, then $j\circ z$ differs from $z'$ by a
coboundary, hence lies in $Z_w(B')$, hence $z\in Z_w(B)$. The relations have coefficients in $\cO$, so the set of solutions
is stable under $\cO'$. (b) $Z_w$ is free, say of rank $d$. Let $Z^{\rm sat}=\{\xi:\varpi^k\xi\in Z_w\text{ for some }k\}$ (functions $G_w\to T$); it has the
same relations as $Z_w$. Choosing $d$ points at which evaluation is injective on $Z_w\otimes K$ shows that $Z^{\rm sat}$ is a lattice in
$Z_w\otimes K$, free of rank $d$. A nonzero element of the finite set $Z^{\rm sat}/\varpi$ is a function not divisible by $\varpi$, hence
nonzero modulo $\varpi$ at some point; so there is a finite $G'\subseteq G_w$ such that evaluation $\operatorname{ev}\colon Z^{\rm sat}\to T^{G'}$
is injective modulo $\varpi$, hence injective with saturated image $Y$, a direct summand of $T^{G'}$. For $g\in G_w$ the map
$\xi\mapsto\xi(g)$ factors as $L_g\circ\operatorname{ev}$ with $L_g\colon Y\to T$, which extends to $T^{G'}$; this gives a relation
$f$ with $f(g)=1$ and $f|_{G'}=-L_g$. Hence a member of $Z_w(\cO/a)$ is determined by its values on $G'$, and these satisfy the relations
supported on $G'$, i.e.\ lie in $Y\otimes\cO/a$ (as $Y$ is a direct summand, its annihilator cuts out exactly $Y\otimes\cO/a$). So
$\tlg Z_w(\cO/a)\le\tlg(Y\otimes\cO/a)=d\,\tlg(\cO/a)$.
\end{proof}

\begin{definition}[Selmer datum]\label{def:p7t-datum}
A \emph{Selmer datum for $(S_0,g_0)$ over $\cO$} consists of:
\begin{enumerate}[label=(D\arabic*)]
\item a free $\cO$-module $T$ of rank $n\ge1$ with a continuous $\cO$-linear action $\rho$ of $G_E$, unramified outside a set
$\Sigma_T\subseteq S_0$ containing the places above $\ell$;
\item \emph{(big image)} the $\cO$-span of $\rho(G_E)$ is $\End_\cO(T)$;
\item \emph{(an inertial scalar)} an element $\gamma_*$ in the inertia group of a place of $\Sigma_T$ not above $\ell$ such
that $\gamma_*$ and $\gamma_*^{-\cc}$ act on $T$ by one scalar $\zeta_*$ with $\zeta_*^2-1\in\cO^\times$;
\item \emph{(conditions above $\ell$)} for each $w\mid\ell$ a local condition by relations $Z_w$ (at a fixed place above $w$),
with $\sum_{w\mid\ell}\operatorname{rk}_\cO Z_w\le(\#\{w\mid\ell\}+f)\,n$;
\item \emph{(finiteness)} the following numbers are finite:
\[
\tglob(T)=\sup_{a\ne0}\len\Hom_{G_E}\bigl(T/a,(T/a)^{*\cc}\bigr),\qquad
\tplc(T)=\sum_{v\in\Sigma_T,\ v\nmid\ell}\ \sup_{a\ne0}\len H^0\bigl(E_v,(T/a)^*\bigr),
\]
\[
\tfst(T)=v\det(\rho(g_0)-1)+v\det(\rho(g_0^{-\cc})-1),
\]
where $(T/a)^{*\cc}$ is $(T/a)^*$ with $g$ acting as $g^{\cc}$.
\end{enumerate}
Put $\beta(T)=\tglob(T)+\tplc(T)+\tfst(T)$. For a torsion $\cO$-module $B$ write $L_w(B)\subseteq H^1(E_w,T\otimes B)$ for the
conditions of \cref{def:p7t-relations}.
\end{definition}

\begin{remark}[Relation to \cref{sec:p7-selmer}]\label{rem:p7t-blockG}
For a row $R$ and a lattice $T$ as in \cref{thm:p7-balanced} (with $\psi=1$ and $\Sigma_T$ the places above $\ell M$), with $Z_w$
the crystalline cocycles of $T$ at $w$, (D1)--(D5) hold: (D2) is (Row5) of \cref{def:p7-row}; (D3) is
\cref{thm:p7-balanced}(i); (D4) is the rank form of \cref{thm:p7-balanced}(ii) (rank form); and $\beta(T)$ is the number of \cref{thm:p7-balanced}(iii), where $\tplc$ is written with
$H^0(E_v,(T/a)^*)$ by local duality and Tate's local Euler characteristic formula. The Selmer groups below with these $Z_w$ are those
of \cref{def:p7-selmer} by \cref{lem:p7-dictionary}. \emph{Interface with \cref{sec:p7-selmer}}: what is used is exactly (D1)--(D5) in this
form, for all large $\cO$.
\end{remark}

\begin{lemma}[\NumberTag{IW}\,\NumberTag{GAL}\enspace Sah]\label{lem:p7t-sah}
Let $T$ be a Selmer datum and $0\ne a\in\cO$. \textup{(a)} $H^0(E,T/a)=0$, $H^0(E,(T/a)^*)=0$ and $H^0(E,T\otimes K/\cO)=0$.
\textup{(b)} Every class in $H^1(G_E,T/a)$ contains exactly one cocycle $z$ with $z(\gamma_*)=0$ (its \emph{normalised
cocycle}), and $z([g,\gamma_*])=(1-\zeta_*)z(g)$. \textup{(c)} Let $H\subseteq G_E$ be the subgroup generated by all $[g,\gamma_*]$
and $[g,\gamma_*^{\cc}]$. It is normal and stable under $g\mapsto g^{\cc}$, acts trivially on $T$, and every continuous character
of $G_E$ is trivial on $H$. A class whose normalised cocycle vanishes on $H$ is zero, and the same holds for classes with
values in $(T/a)^*$ (normalised at $\gamma_*$, which acts on $(T/a)^*$ by $\zeta_*^{-1}$). \textup{(d)} If some value of the
normalised cocycle $z$ has a unit coordinate in $(\cO/a)^n$, then $z(H)$ spans $T/a$.
\end{lemma}
\begin{proof}
(a) $\gamma_*$ acts on $T/a$ by $\zeta_*$, and $\zeta_*-1$ is a unit; it acts on the duals by $\zeta_*^{-1}$ (it lies in inertia
away from $\ell$, so $\cyc(\gamma_*)=1$), and $\zeta_*^{-1}-1$ is a unit. (b) The coboundary of $b$ takes the value
$(\zeta_*-1)b$ at $\gamma_*$, a bijection in $b$. For $z(\gamma_*)=0$ the cocycle rule gives
$z(g\gamma_*g^{-1}\gamma_*^{-1})=z(g)-g\gamma_*g^{-1}z(g)=(1-\zeta_*)z(g)$, since $g\gamma_*g^{-1}$ acts by $\zeta_*$.
(c) Normality: $g'[g,\delta]g'^{-1}=[g'g,\delta][g',\delta]^{-1}$. $[g,\gamma_*]^{\cc}=[g^{\cc},\gamma_*^{\cc}]$. Commutators with
scalars act trivially, and characters to abelian groups kill commutators. If $z$ is normalised and $z|_H=0$, (b) gives
$(1-\zeta_*)z(g)=0$, so $z=0$. (d) Since $H$ is normal and acts trivially, $z(ghg^{-1})=gz(h)$ for $h\in H$, so the span $X$ of
$z(H)$ is $G_E$-stable; by (b) it contains $(1-\zeta_*)z(g)$, hence a vector with a unit coordinate. A $G_E$-stable submodule of
$(\cO/a)^n$ containing such a vector is everything: by (D2), matrices of the form $\sum c_g\rho(g)$ realise every matrix,
in particular one moving that vector to any given vector.
\end{proof}

\subsection{Auxiliary primes and tied local conditions}\label{subsec:p7-tied}

\begin{definition}[Characters of $\UU(1)$-type; auxiliary data]\label{def:p7t-auxdata}
Let $Q$ be a finite set of places of $E$ and $S$ a set of places. A continuous character $\lambda\colon G_E\to C$ ($C$ an
abelian group, written additively when $C=\Z/\ell^N$) is \emph{of $\UU(1)$-type of modulus $Q$, trivial at $S$}, if
$\lambda(\tArt(y))=\theta(y/\bar y)$ for an idele class character $\theta$ of $E$ that is trivial on the components at
$S\cup\overline S$ and on the ideles that are units congruent to $1$ modulo the places of $Q$ (at those places) and units
elsewhere outside $S\cup\overline S$. Such $\lambda$ is anticyclotomic, $\lambda(g^{\cc})=-\lambda(g)$, unramified outside
$Q\cup\overline Q$, and trivial on the decomposition groups at $S\cup\overline S$.

\emph{Auxiliary data at level $\ell^N$, trivial at $S$}, at a place $P$ of $E$: $P\notin S\cup\overline S$ has prime norm
$q\equiv1\pmod{\ell^N}$ and $P\ne\overline P$; $B$ is a place of $\overline\Q$ above $P$, $\varphi$ an arithmetic Frobenius
and $\tau$ a normalised tame generator (for $\ell^N$) at $B$; and $\lambda\colon G_E\to\Z/\ell^N$ is of $\UU(1)$-type of modulus
$\{P\}$, trivial at $S\cup\{w\mid\ell\}$, with $\lambda(\tau)=1$ and $\lambda(\varphi)=0$.
\end{definition}

\begin{lemma}[\NumberTag{GAL}\enspace Existence of auxiliary primes]\label{lem:p7t-auxexist}
Let $N\ge1$, let $S$ and $R\supseteq S$ be finite sets of places of $E$, and let $z\in G_E$ lie in the closed normal subgroup
generated by the inertia groups at the places of $R$ that lie neither in $S\cup\overline S$ nor above $\ell$. For every open
$V\ni z$ there are infinitely many places $P\notin R\cup\overline R$ carrying auxiliary data at level $\ell^N$, trivial at $S$,
with $\varphi\in V$.
\end{lemma}
\begin{proof}
Choose a finite set $T'$ of places containing $S\cup\overline S$, the places above $\ell$, and finitely many further places
outside $R\cup\overline R$ whose classes generate the class group of $E$; then $\mathbb A_E^\times=E^\times\cdot\mathbb A_{E,T'}$,
where $\mathbb A_{E,T'}$ are the ideles that are units outside $T'$. Let $L=E(\mu_{\ell^N},u^{1/\ell^N}:u\in\cO_{E,T'}^\times)$, a
finite Galois extension unramified outside $T'$. Every inertia group at a place outside $T'$ fixes $L$, hence so does $z$ (the
places in question are outside $T'$). Shrink $V$ to $z\cdot\Gal(\overline\Q/L')$ for a finite Galois $L'\supseteq L$ over $E$. By
Chebotarev's theorem \cite[Ch.~VII, Thm.~(13.4), p.~545]{Neukirch1999} (Dirichlet density only depends on the places of degree one over $\Q$ and is unchanged by omitting finitely many places \cite[Ch.~VII, p.~543]{Neukirch1999}) applied to $L'/E$ and the conjugacy class of $z|_{L'}$ there are
infinitely many places $P$ of degree one over $\Q$, unramified in $L'$ and outside $T'\cup R\cup\overline R$, with a place $B$ over
$P$ whose Frobenius coset $\varphi_0I_B$ lies in $V$; excluding finitely many, $P\ne\overline P$ (a degree-one place equal to its
conjugate is ramified over $\Ep$). As $\varphi_0$ fixes $L$, $q=\Nm P\equiv1\pmod{\ell^N}$ and every $T'$-unit is an $\ell^N$-th
power modulo $P$. Let $\theta_P\colon E_P^\times\to\Z/\ell^N$ be trivial on $1+P$ and on $\ell^N$-th powers, with $\theta_P(u_0)=1$
for a unit $u_0$ whose local Artin symbol acts on $E_P(\varpi_P^{1/\ell^N})$ as the normalised tame generator $\tau$ at $B$
(possible: $\cO_P^\times$ maps onto this cyclic inertia group of order $\ell^N$ through $k_P^\times/\ell^N$). Since $\theta_P$
kills the $T'$-units, $\theta(e\,y):=\theta_P(y_P)$ ($e\in E^\times$, $y\in\mathbb A_{E,T'}$) is a well-defined continuous idele class
character, trivial on the components at $T'$. Let $\lambda$ be the Galois character with $\lambda(\tArt y)=\theta(y/\bar y)$
(Artin reciprocity). It is of $\UU(1)$-type of modulus $\{P\}$, trivial at $S$ and above $\ell$, and $\lambda(\tau)=\theta_P(u_0)=1$.
Finally put $\varphi=\varphi_0\tau^{-\lambda(\varphi_0)}$, again a Frobenius at $B$, in $V$ (as $I_B\subseteq\Gal(\overline\Q/L')$),
with $\lambda(\varphi)=0$.
\end{proof}

\begin{definition}[Tied local conditions; tied Selmer groups]\label{def:p7t-tied}
Let $W$ be a finite $\cO[G_E]$-module, $P$ a place carrying auxiliary data $(B,\varphi,\tau,\lambda)$ at a level $\ell^N$ with
$\ell^NW=0$, and $s\in\cO$. If $s\ne0$ assume that $\varphi$ and $\varphi^{-\cc}$ act trivially on $W$ and that $W$ is unramified
at $P,\overline P$; if $s=0$ assume only the latter. The \emph{tied condition with slope $s$} is
\[
L_P(s)=\{x\in H^1(E_P,W):x(\tau)=s\,x(\varphi)\},\qquad L_{\overline P}(s)=\{x\in H^1(E_{\overline P},W):x(\tau^{-\cc})=s\,x(\varphi^{-\cc})\},
\]
at the places $B$ and $\cc(B)$ (\cref{lem:p7t-conjgen}); the values are those of the restriction to $G_B$, resp.\ $G_{\cc(B)}$,
which do not depend on the cocycle when $W$ is trivial there (and for $s=0$ only values on inertia occur, so $L_P(0)=\tHur$).

Let $T$ be a Selmer datum, $a\mid\ell^M$, $W=T/a$, and let $J\subseteq R$ be finite sets of places outside $S_0\cup\overline S_0$
with $J\cap\overline J=\emptyset$, each $v\in J$ carrying auxiliary data at level $\ell^N$, $N>M$, and a slope $s_v$ satisfying
the assumptions above. The \emph{tied Selmer group} $\tSel^{(R)}_J(W)$ is the group of $x\in H^1(G_E,W)$ unramified outside
$\Sigma_T\cup R\cup\overline R$, with $x_w\in L_w(\cO/a)$ for $w\mid\ell$ and $x_v\in L_v(s_v)$, $x_{\bar v}\in L_{\bar v}(s_v)$
for $v\in J$; no condition at the places of $\Sigma_T$ not above $\ell$ and at $R\smallsetminus J$. Write
$\tSel_J=\tSel^{(J)}_J$. Its \emph{dual} $\tSel_J^*(W^*)$ is the Selmer group of $W^*$ for the annihilators: $L_w^\perp$ above
$\ell$, $0$ at $\Sigma_T\smallsetminus\{w\mid\ell\}$, $L_v(s_v)^\perp$ at $v,\bar v\in J\cup\overline J$, unramified elsewhere.
\end{definition}

\begin{lemma}[\NumberTag{IW}\enspace Size of a tied condition]\label{lem:p7t-tiedsize}
In \cref{def:p7t-tied}, $\#L_P(s)=\#W=\#H^0(E_P,W)$ when $s\ne0$, and $\#L_P(0)=\#H^0(E_P,W)$. In both cases
$\#L_P(s)^\perp=\#H^0(E_P,W^*)$.
\end{lemma}
\begin{proof}
For $s\ne0$, \cref{lem:p7t-tame} identifies $L_P(s)$ with the graph $\{(w,sw)\}\cong W$, and $W$ is trivial at $P$. For $s=0$,
$\#\tHur=\#H^0$ (\cref{prop:p7g-localterms}(b)). The last claim follows from perfectness of the local pairing and
$\#H^1(E_P,W)=\#H^0(E_P,W)\#H^0(E_P,W^*)$ \cite[Thm.~I.2.8, p.~31; Cor.~I.2.3, p.~28]{Milne2006}.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Levels]\label{lem:p7t-levels}
Let $0\ne b\mid a$. Multiplication by $a/b$, $T/b\hookrightarrow T/a$, identifies $\tSel^{(R)}_J(T/b)$ with the $b$-torsion of
$\tSel^{(R)}_J(T/a)$; and $\tSel(T/a)$ with the $a$-torsion of the analogous group with coefficients $T\otimes K/\cO$ (same
conditions, \cref{def:p7t-relations} with $B=K/\cO$).
\end{lemma}
\begin{proof}
From $0\to T/b\to T/a\to T/(a/b)\to0$ (the second map reduction) and $H^0(E,T/(a/b))=0$ (\cref{lem:p7t-sah}), $H^1(T/b)$ injects
into $H^1(T/a)$ with image the kernel of reduction, which is the $b$-torsion: multiplication by $b$ on $T/a$ is reduction followed by
the injective map $T/(a/b)\to T/a$, injective on $H^1$. The local conditions pull back exactly: above $\ell$ by
\cref{lem:p7t-relations}(a); ties are linear conditions on values; unramifiedness is a condition on values on inertia. The same
argument applies to $T/a\hookrightarrow T\otimes K/\cO$.
\end{proof}

\subsection{The count}\label{subsec:p7t-count}

\begin{proposition}[\NumberTag{ALG}\enspace Greenberg--Wiles count]\label{prop:p7t-count}
In the situation of \cref{def:p7t-tied},
\[
\len\tSel_J(T/a)\ \le\ \len\tSel^*_J\bigl((T/a)^*\bigr)+\tplc(T).
\]
\end{proposition}
\begin{proof}
Apply the Greenberg--Wiles formula \cref{thm:p7g-greenberg-wiles} (\cite[Thm.~2.19, p.~62]{Darmon1995}; proved there for a number field) to $W=T/a$ with the local conditions of $\tSel_J(W)$ at
the finite places and $L_v=0$ at the complex places (the tie conditions are subgroups of $H^1$, hence admissible):
\[
\len\tSel_J(W)-\len\tSel^*_J(W^*)=\len H^0(E,W)-\len H^0(E,W^*)+\sum_v\bigl(\len L_v-\len H^0(E_v,W)\bigr).
\]
$H^0(E,W)=0$ by \cref{lem:p7t-sah}. Above $\ell$: $L_w=L_w(\cO/a)$ is the image of $Z_w(\cO/a)$, and the coboundaries
$B^1\cong W/H^0(E_w,W)$, so by \cref{lem:p7t-relations}(b) and (D4)
$\sum_{w\mid\ell}(\len L_w-\len H^0(E_w,W))\le\sum_w\operatorname{rk}(Z_w)v(a)-\#\{w\mid\ell\}\len W\le f\len W$.
At $v\in\Sigma_T$, $v\nmid\ell$: $L_v=H^1$, and $\len H^1-\len H^0=\len H^2=\len H^0(E_v,W^*)$ by
\cite[Thm.~I.2.8, p.~31; Cor.~I.2.3, p.~28]{Milne2006}; the sum is at most $\tplc(T)$. At $v\in J\cup\overline J$: $0$ by \cref{lem:p7t-tiedsize}. At
other finite places: unramified, $0$. At each of the $f$ complex places: $0-\len W$. Summing, the right side is at most
$\tplc(T)$.
\end{proof}

\begin{lemma}[\NumberTag{IW}\enspace Image of a relaxed group at a new prime]\label{lem:p7t-orth}
Let $P\notin\Sigma_T\cup J\cup\overline J$ carry auxiliary data at level $\ell^N$, and suppose $G_P$ and $G_{\overline P}$ (at
$B$, $\cc(B)$) act trivially on $W=T/a$. Then
$\tev_\tau\colon\tSel^{(J\cup\{P\})}_J(W)\to W\oplus W$, $x\mapsto(x(\tau),x(\tau^{-\cc}))$, has image
\[
\{(m,m')\in W\oplus W:\ y(\varphi)(m)+y(\varphi^{\cc})(m')=0\text{ for all }y\in\tSel^*_J(W^*)\}.
\]
\end{lemma}
\begin{proof}
Let $\mathcal L$ be the conditions of $\tSel_J$ and $\mathcal L'$ the same relaxed at $P,\overline P$. Classes in $\tSel_J^{(J\cup P)}$
restrict at $P,\overline P$ to $\tHs\cong W$ via $\tau$, $\tau^{-\cc}$ (\cref{lem:p7t-tame,lem:p7t-conjgen}), and the kernel of this
map is $\tSel_J$. The dual $\tSel^*_J(W^*)$ restricts to $\tHur(W^*)\cong W^*$ via $\varphi$, $\varphi^{\cc}$, with kernel the dual
Selmer group of $\mathcal L'$. Applying \cref{thm:p7g-greenberg-wiles} (\cite[Thm.~2.19]{Darmon1995}) to $\mathcal L$ and $\mathcal L'$ and dividing, the product
of the orders of the two images is $\#\tHs(E_P,W)\#\tHs(E_{\overline P},W)$. By Poitou--Tate \cite[Thm.~I.4.10, p.~57]{Milne2006}
(exactness of $H^1(G_S,W)\to\prod_{v\in S}H^1(E_v,W)\to H^1(G_S,W^*)^\vee$), $\sum_v\langle x_v,y_v\rangle_v=0$ for global $x,y$;
for $x\in\tSel^{(J\cup P)}_J$, $y\in\tSel^*_J$ only $P,\overline P$ contribute, and by \cref{lem:p7t-tame} the sum is
$\epsilon(y(\varphi)(x(\tau))+y(\varphi^{\cc})(x(\tau^{-\cc})))$. So the two images are orthogonal under a perfect pairing and
have complementary orders, hence each is the annihilator of the other.
\end{proof}

\subsection{Reciprocity at new primes: the dual group is short}\label{subsec:p7t-mirror}
Fix a Selmer datum $T=T_i$ among finitely many, a level $M<N$, and a set $J$ of places with first place $P_0$ as in
\cref{thm:p7t-tied-precise} below (conditions (ii), (iii) there). Let $U\subseteq G_E$ be the open normal subgroup of the $g$
such that $g$ and $g^{\cc}$ act trivially on $T/\ell^M$ and on $\mu_{\ell^N}$; it contains $H$ and the inertia groups at places
outside $S_0\cup\overline S_0$ not above $\ell$.

\begin{definition}[New auxiliary prime]\label{def:p7t-newprime}
A \emph{new auxiliary prime for $T$} (relative to $(J,P_0)$) is a place $P\notin S_0\cup\overline S_0\cup J\cup\overline J$
carrying auxiliary data at level $\ell^N$ trivial at $J\smallsetminus\{P_0\}$, such that $\lambda_w(\varphi_P)=1$ for $w=P_0$
and $=0$ for $w\in J\smallsetminus\{P_0\}$, and $\varphi_P,\varphi_P^{-\cc}$ act trivially on $T/\ell^M$.
\end{definition}

\begin{lemma}[\NumberTag{GAL}]\label{lem:p7t-newexist}
For every $h\in H$, every finite set $R$ and every open $V\ni\tau_{P_0}h$ there is a new auxiliary prime $P\notin R\cup\overline R$
with $\varphi_P\in V$.
\end{lemma}
\begin{proof}
$\tau_{P_0}$ is inertial at $P_0$, which is not in $S:=J\smallsetminus\{P_0\}$, its conjugate, or above $\ell$; $H$ lies in the normal
closure of the inertia groups at the places of $\Sigma_T$ not above $\ell$ (as $[g,\gamma]=(g\gamma g^{-1})\gamma^{-1}$ for
$\gamma=\gamma_*,\gamma_*^{\cc}$). Apply \cref{lem:p7t-auxexist} with $z=\tau_{P_0}h$ and $R$ enlarged by $S_0\cup\overline S_0\cup J$ (so that it contains the places of
$\Sigma_T$ and their conjugates, at which $\gamma_*$ and $\gamma_*^{\cc}$ are inertial), and a
neighbourhood $V'\subseteq V$ on which $\lambda_w$ ($w\in J$), $\rho\bmod\ell^M$ and $g\mapsto\rho(g^{-\cc})\bmod\ell^M$ are
constant. At $z$ these take the values $\lambda_w(\tau_{P_0})+\lambda_w(h)=\delta_{w,P_0}$ (characters vanish on $H$, and
$\lambda_w$ is unramified at $P_0$ for $w\ne P_0$), $1$ and $1$ ($\tau_{P_0}$, $\tau_{P_0}^{-\cc}$ and $H$ act trivially on $T$).
\end{proof}

\begin{proposition}[\NumberTag{IW}\,\NumberTag{GAL}\enspace Mirror lemma]\label{prop:p7t-mirror}
Let $a\mid\ell^M$ and $W=T/a$. Suppose that some $x\in\tSel_J(W)$ has a normalised cocycle with a value having a unit
coordinate, and that for every new auxiliary prime $P$ the vector $(x(\varphi_P),x(\varphi_P^{-\cc}))$ lies in the image of
$\tev_\tau$ on $\tSel^{(J\cup P)}_J(W)$. Then $\len\tSel^*_J(W^*)\le\tglob(T)$.
\end{proposition}
\begin{proof}
Classes $x$ and $y\in\tSel^*_J(W^*)$ restrict to homomorphisms on $U$ (independent of cocycles); write
$\langle m,m^*\rangle=m^*(m)\in\Q/\Z$ and, for $t\in\cO$ and $h,h'\in U$,
\[
\Psi_t(h,h')=\langle t\,x(h),y(h')\rangle-\langle t\,x(h'^{\cc}),y(h^{\cc})\rangle .
\]
\emph{Step 1: $\Psi_t(h,h)=0$ on $H$.} For a new auxiliary prime $P$ (with $\varphi=\varphi_P\in U$), the hypothesis and
\cref{lem:p7t-orth}, applied to $tx$ (the image of $\tev_\tau$ is an $\cO$-module), give
$y(\varphi)(tx(\varphi))+y(\varphi^{\cc})(tx(\varphi^{-\cc}))=0$; as $x(\varphi^{-\cc})=-x(\varphi^{\cc})$ on $U$, this is $\Psi_t(\varphi,\varphi)=0$. $\Psi_t(g,g)$ is locally constant in $g\in U$, and by
\cref{lem:p7t-newexist} the $\varphi_P$ accumulate at $\tau_{P_0}h$ for every $h\in H$; so $\Psi_t(\tau_{P_0}h,\tau_{P_0}h)=0$. Now
$x$ and $y$ vanish at $\tau_{P_0}$ and $\tau_{P_0}^{\cc}$ (the slope at $P_0$ is $0$, so $x$ is unramified at $P_0,\overline P_0$, and the
dual condition there is again unramified), so $\Psi_t(\tau_{P_0}h,\tau_{P_0}h)=\Psi_t(h,h)$.

\emph{Step 2: $\Psi_t=0$ on $H\times H$.} $\Psi_t$ is biadditive on $U\times U$, so Step~1 gives $\Psi_t(h,h')=-\Psi_t(h',h)$. For
$h\in U$: $x(\gamma_*h\gamma_*^{-1})=\zeta_*x(h)$, $x(\gamma_*^{\cc}h\gamma_*^{-\cc})=\zeta_*^{-1}x(h)$ (for a cocycle $z$ and
$h\in U$, $z(ghg^{-1})=g\,z(h)$), and on $W^*$ the element $\gamma_*$ acts by $\zeta_*^{-1}$, $\gamma_*^{\cc}$ by $\zeta_*$. Hence
$\Psi_t(\gamma_*h\gamma_*^{-1},h')=\Psi_{\zeta_*t}(h,h')$ and $\Psi_t(h',\gamma_*h\gamma_*^{-1})=\Psi_{\zeta_*^{-1}t}(h',h)$. Antisymmetry
at $(\gamma_*h\gamma_*^{-1},h')$ and at $(h',h)$ gives $\Psi_{\zeta_*t}(h,h')=\Psi_{\zeta_*^{-1}t}(h,h')$, i.e.\
$\Psi_{(\zeta_*-\zeta_*^{-1})t}=0$; as $\zeta_*-\zeta_*^{-1}=\zeta_*^{-1}(\zeta_*^2-1)$ is a unit, $\Psi_t=0$ for all $t$.

\emph{Step 3: a $G_E$-map.} By \cref{lem:p7t-sah}(d), $x(H)$ spans $W$, and so does $x(H^{\cc})=x(H)$. Define $\eta_y\colon W\to W^*$ by
$\eta_y(\sum t_kx(h_k))=\sum t_ky(h_k^{\cc})$. It is well defined: if $\sum t_kx(h_k)=0$, then for all $h'\in H$,
$\langle x(h'^{\cc}),\sum t_ky(h_k^{\cc})\rangle=\langle\sum t_kx(h_k),y(h')\rangle=0$ by Step~2, and the $x(h'^{\cc})$ span $W$.
It is $\cO$-linear and $\eta_y(g\,x(h))=\eta_y(x(ghg^{-1}))=y(g^{\cc}h^{\cc}g^{-\cc})=g^{\cc}\eta_y(x(h))$, so
$\eta_y\in\Hom_{G_E}(W,W^{*\cc})$. If $\eta_y=0$ then $y|_H=0$, so $y=0$ by \cref{lem:p7t-sah}(c). Thus $y\mapsto\eta_y$ is an
injective $\cO$-linear map, and $\len\tSel^*_J(W^*)\le\tglob(T)$.
\end{proof}

\subsection{The descent: proof of C5.4}\label{subsec:p7t-descent}

\begin{lemma}[\NumberTag{LIN}\enspace Tilting]\label{lem:p7t-tilting}
Let $C$ be an $\cO$-module of finite length and $\alpha,\beta\colon C\to X=(\cO/I)^m$ $\cO$-linear ($I\ne0$). There is a set of at
most $m$ elements of $k_\cO$ such that for every $u\in\cO$ whose residue is outside it,
$\tlg\ker(u\alpha-\beta)\le\tlg\bigl(\ker\alpha\cap\beta^{-1}(\alpha(C))\bigr)$.
\end{lemma}
\begin{proof}
Let $C'=\sum_{u\in\cO}\ker(u\alpha-\beta)$; then $\beta(C')\subseteq\alpha(C')$. The preimage $\Lambda\subseteq\cO^m$ of $\alpha(C')$ is
free of rank $m$; let $\pi\colon\Lambda\to\alpha(C')$ be the projection, $\sigma\colon\Lambda\to C'$ a lift with $\alpha\sigma=\pi$, and
$U\in\End(\Lambda)$ with $\pi U=\beta\sigma$. If $\bar u$ is not an eigenvalue of $U\bmod\varpi$ ($\le m$ exceptions), $u-U$ is
invertible, and $(u\alpha-\beta)\sigma=\pi(u-U)$ is onto $\alpha(C')$. Hence $\tlg\ker((u\alpha-\beta)|_{C'})\le\tlg C'-\tlg\alpha(C')
=\tlg\ker(\alpha|_{C'})$. Finally $\ker(u\alpha-\beta)\subseteq C'$, and $\ker(\alpha|_{C'})\subseteq\ker\alpha\cap\beta^{-1}(\alpha(C))$.
\end{proof}

\begin{theorem}[\NumberTag{IW}\enspace C5.4, precise form]\label{thm:p7t-tied-precise}
Let $T_1,\dots,T_s$ be Selmer data for $(S_0,g_0)$ over $\cO$, of ranks $n_i$, let $M\ge1$ with
$\#k_\cO>2n_ie_\cO M+1$ for all $i$, and let $U_0$ be an open neighbourhood of $g_0$. There is $s^*\in\N$ such that for
every $N>M$ there are a finite set $J$ of places of $E$, a place $P_0\in J$, auxiliary data $(B_v,\varphi_v,\tau_v,\lambda_v)$ at
level $\ell^N$ for $v\in J$ (\cref{def:p7t-auxdata}; $\lambda_v$ trivial above $\ell$), and slopes $s_{v,i}\in\cO$, such that:
\begin{enumerate}[label=(\roman*)]
\item $\#J\le s^*$;
\item $J,\overline J,S_0$ are pairwise disjoint; for $v\in J\smallsetminus\{P_0\}$ and $w\in J$, $\lambda_w(\varphi_v)=1$ if
$w=P_0$ and $0$ otherwise;
\item $\varphi_{P_0}\in U_0$ and $s_{P_0,i}=0$; if $s_{v,i}\ne0$, then $\varphi_v,\varphi_v^{-\cc}$ act trivially on $T_i/\ell^M$;
\item $\len\tSel_J(T_i/\ell^M)\le\tglob(T_i)+\tplc(T_i)$ for each $i$, the tied Selmer group being formed with the slopes
$(s_{v,i})_v$.
\end{enumerate}
\end{theorem}
\noindent\emph{Relation to \cref{thm:p7-tied}.} This is C5.4 for the level $M'=M$ (the bound $\tglob+\tplc$ is at most $\beta(T_i)$);
the opening's ``for all $M'$'' is not proved (nor by the formal proof) and not used: C5.5 takes $M>\beta+1$ once and for all.

\begin{proof}
\emph{The first place.} By \cref{lem:p7t-auxexist} (with $S=\emptyset$, $z=g_0$) there is $P_0\notin S_0\cup\overline S_0$ with
auxiliary data at level $\ell^N$ and $\varphi_{P_0}\in U_0$; give it slope $0$ for all $i$. For $J=\{P_0\}$ the tied groups are
unramified at $P_0,\overline P_0$, so $\tSel_{\{P_0\}}(T_i/\varpi^k)\subseteq\tSel_\emptyset(T_i/\varpi^k)$, the Selmer group of
$T_i/\varpi^k$ unramified outside $\Sigma_{T_i}$, a finite group not depending on $N$ or $P_0$ (finiteness of $H^1(G_{E,\Sigma'},\cdot)$ for a
finite set $\Sigma'\supseteq\Sigma_{T_i}$ containing the places above $\ell$ \cite[Cor.~I.4.15, p.~62]{Milne2006}). Put
\[
\Lambda(J)=\sum_{i=1}^s\sum_{k=1}^{e_\cO M}\tlg\tSel_J(T_i/\varpi^k),\qquad s^*=1+\sum_i\sum_k\tlg\tSel_\emptyset(T_i/\varpi^k).
\]

\emph{A step.} Suppose that for some $i$, some $1\le k\le e_\cO M$ and some new auxiliary prime $P$ for $T_i$ (relative to the current
$(J,P_0)$, \cref{def:p7t-newprime}) there is $x\in\tSel_J(T_i/\varpi^k)$ with $(x(\varphi_P),x(\varphi_P^{-\cc}))\notin\tev_\tau(\tSel_J^{(J\cup P)})$.
Add $P$ with slope $u^{-1}$ ($u\in\cO^\times$) for $T_i$ and $0$ for the others. For $i'\ne i$ the groups do not change (slope $0$ means
unramified, and they were unramified at $P$). For $T_i$ at level $\varpi^{k'}$, the new group is $\ker(u\,\tev_\tau-\tev_\varphi)$ on
$C=\tSel^{(J\cup P)}_J(T_i/\varpi^{k'})$, where $\tev_\varphi(x)=(x(\varphi_P),x(\varphi_P^{-\cc}))$; and $\ker\tev_\tau=\tSel_J$. By
\cref{lem:p7t-tilting} (with $m=2n_i$), for $u$ outside at most $2n_ie_\cO M$ residues (all levels together), which is possible as
$\#k_\cO>2n_ie_\cO M+1$, each new group has length at most $\tlg(\tSel_J\cap\tev_\varphi^{-1}\tev_\tau(C))\le\tlg\tSel_J$, with strict
inequality at the level $k$. The new set is again as in (ii), (iii): $\lambda_P$ is trivial at $J\smallsetminus\{P_0\}$ so
$\lambda_P(\varphi_v)=0$ there, $\lambda_P(\varphi_{P_0})$ is irrelevant ($P_0$ is the first place), and $\lambda_w(\varphi_P)=\delta_{w,P_0}$.
So $\Lambda$ drops by at least $1$.

\emph{The end.} Start from $\{P_0\}$ and perform steps while possible; this stops after at most $\Lambda(\{P_0\})\le s^*-1$ steps,
so $\#J\le s^*$. At the end, for each $i$, each level $\varpi^k$ and each new auxiliary prime $P$, every
$x\in\tSel_J(T_i/\varpi^k)$ satisfies the hypothesis on $P$ of \cref{prop:p7t-mirror}. Fix $i$, let $\varpi^{k_0}$ be the exponent of
$X=\tSel_J(T_i/\ell^M)$. If $k_0=0$ there is nothing to prove. Otherwise, by \cref{lem:p7t-levels}, $X=X[\varpi^{k_0}]\cong\tSel_J(T_i/\varpi^{k_0})$,
which contains an element of exact order $\varpi^{k_0}$, whose normalised cocycle has a value with a unit coordinate. By
\cref{prop:p7t-count,prop:p7t-mirror} at the level $\varpi^{k_0}$,
$\len X\le\len\tSel^*_J+\tplc(T_i)\le\tglob(T_i)+\tplc(T_i)$.
\end{proof}

\subsection{Twist systems}\label{subsec:p7t-systems}
For a finite set $Q$ of finite places let $\tCl_Q=\UU(1)(\mathbb A_{E,f})/\UU(1)(E)\,U_Q$, where $U_Q$ consists of the norm-one
unit ideles that are $\equiv1$ at the places of $Q$; for a finite idele $y$, $y/\bar y$ has a class in $\tCl_Q$, and every class arises
so (Hilbert~90 for ideles). A continuous character $\psi$ of $G_E$ of $\UU(1)$-type of modulus $Q$, trivial above $\ell$
(\cref{def:p7t-auxdata}), factors as $\psi(\tArt y)=\eta(y/\bar y)$ with $\eta$ a character of $\tCl_Q$; we extend $\psi$ linearly to
$\overline{\Z}_\ell[\tCl_Q]$ by $\psi([u])=\eta(u)$.

\begin{definition}[Twist system]\label{def:p7t-system}
A \emph{twist system for $(S_0,g_0)$} consists of a continuous character $\vartheta\colon G_E\to\Qlbar^\times$ unramified outside $S_0$
with $\vartheta(g_0)\ne1$, a list of integers $e_1,\dots,e_{r}$, and elements $\Theta_Q\in\overline{\Z}_\ell[\tCl_Q]$ for every finite
$Q$, with $1(\Theta_\emptyset)\ne0$, such that: for every $Q$, every $\psi$ of finite order and of $\UU(1)$-type of modulus $Q$ trivial above $\ell$, and
every $P\notin Q$ with $Q\cup\{P\}$ \emph{auxiliary} (places of prime norm, $Q\cup\{P\}$, its conjugate and $S_0$ pairwise disjoint),
\[
\psi(\Theta_{Q\cup\{P\}})=\psi(\Theta_Q)\prod_{k=1}^{r}\bigl(1-aq^{-e_k}\bigr)\bigl(1-a^{-1}q^{-e_k}\bigr),\qquad a=(\vartheta\psi)(\varphi_P),\ q=\Nm P,
\]
for an arithmetic Frobenius $\varphi_P$ at $P$. Put $\beta(\Theta)=v(1(\Theta_\emptyset))+2r\,v(\vartheta(g_0)-1)$.
\end{definition}

\subsection{The universal twist on a line}\label{subsec:p7t-line}
Fix data $T_1,\dots,T_s$, a level $M$, $N>M$ and $J,P_0,(\lambda_v),(s_{v,i})$ as in \cref{thm:p7t-tied-precise}. For a coefficient ring
$\cO'\supseteq\cO$ and $x=(x_v)_{v\in J}\in(\varpi'\cO')^J$ put $\psi_x(g)=\prod_{v\in J}(1+x_v)^{\lambda_v(g)}$, exponents read in
$[0,\ell^N)$.

\begin{lemma}[\NumberTag{GAL}\,\AnalysisTag{REP}]\label{lem:p7t-geom}
Let $0<r\le1$ and $\alpha\in\cO'$ with $v(\alpha-1)\ge r$. Then $v(\alpha^{\ell^N}-1)\ge v(\alpha-1)+Nr$ and
$v\bigl(\sum_{j<\ell^N}\alpha^j\bigr)\ge Nr$. In particular, if $v(x_v)\ge r$ for all $v$ and $Nr\ge M$, then $\psi_x\bmod\ell^M$ is a
character of $G_E$, and $T\psi_x/\ell^M:=T\otimes\cO'/\ell^M$ with $g$ acting by $\psi_x(g)\rho(g)$ is a $G_E$-module.
\end{lemma}
\begin{proof}
If $v(\beta-1)\ge r$, then $\sum_{i<\ell}\beta^i=\ell+\sum_{i<\ell}(\beta^i-1)$ has valuation $\ge\min(1,r)=r$; apply this to
$\beta=\alpha^{\ell^k}$, $k<N$, and multiply.
\end{proof}

For admissible $x$ (defined below) let $\tSel(x)$ be the Selmer group of $T\psi_x/\ell^M$ unramified outside $\Sigma_T\cup J\cup\overline J$, with the
conditions $L_w$ above $\ell$ ($\psi_x$ is trivial on the decomposition groups above $\ell$), and no ties; $\tSel^{\rm t}(x)$ the subgroup
tied at $J\smallsetminus\{P_0\}$ with the slopes of $T$.

Call $x$ \emph{admissible} if $\psi_x\bmod\ell^M$ is a character; by \cref{lem:p7t-geom} this holds if $v(x_v)\ge r$ for all $v$ with
$Nr\ge M$, and it holds if all $1+x_v$ are $\ell^N$-th roots of unity.

\begin{lemma}[\NumberTag{ABS}\,\NumberTag{IW}\enspace One system of equations]\label{lem:p7t-fitting}
There is a finite set $\mathcal M$ of polynomials in $\cO[X_v:v\in J]$ such that for every $\cO'$ and every admissible $x$,
$\len\tSel(x)=\min_{F\in\mathcal M}v(F(x))$. The same holds for $\tSel^{\rm t}(x)$ with another finite set.
Consequently, for every admissible $x_0$ there is $F$ with $v(F(x_0))=\len\tSel(x_0)$ and $v(F(x))\ge\len\tSel(x)$ for all admissible
$x$.
\end{lemma}
\begin{proof}
Let $G'\subseteq G_E$ be the open normal subgroup on which all $\lambda_v$ vanish and $\rho\equiv1\bmod\ell^M$ (so every $\psi_x$ is $1$
on $G'$), and $G''\subseteq G'$
the intersection of the kernels of the (finitely many, by class field theory) homomorphisms $G'\to\Z/\ell^M$ unramified outside
$\Sigma_T\cup J\cup\overline J$. On $G'$ every twisted action is trivial, so a cocycle restricted to $G'$ is a homomorphism to a module
killed by $\ell^M$, unramified outside that set; testing against all homomorphisms of the module to $\Z/\ell^M$, it vanishes on $G''$.
So all cocycles are functions on the finite group $\mathcal G=G_E/G''$, normalised cocycles are determined by their values there, and
$\tSel(x)$ is the solution set in $(\cO'/\ell^M)^{n\#\mathcal G}$ of finitely many linear equations: the cocycle rule (coefficients
$\psi_X(g)\rho(g)$, polynomial in $X$), vanishing at $\gamma_*$ and on the images of the inertia groups outside the allowed set, and the
relations above $\ell$ (coefficients in $\cO$), plus the ties for $\tSel^{\rm t}$. Write the system as a matrix $A(X)$ over $\cO[X]$
with $K=n\#\mathcal G$ columns. Over the discrete valuation ring $\cO'$, with elementary divisors $d_1\mid\cdots\mid d_K$ of $A(x)$
($d_i=0$ allowed), the kernel on $(\cO'/\ell^M)^K$ has length $\sum_i\min(v(d_i),M)=\min_{0\le j\le K}\bigl(v(\Delta_j(A(x)))+(K-j)M\bigr)$,
where $\Delta_j$ is the gcd of the $j\times j$ minors. Take for $\mathcal M$ the products of $\ell^{(K-j)M}$ with the $j\times j$ minors
of $A(X)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Failure to be tied]\label{lem:p7t-untied}
Let $x$ lie on the line $x_{P_0}=y$, $x_v=s_vy$ ($v\ne P_0$), with $v(y)\ge r$, $Nr\ge M$. Then
$\len\tSel(x)\le\len\tSel^{\rm t}(x)+v\bigl(F^1(y)\bigr)$, where
$F^1(Y)=\prod_{v\in J\smallsetminus P_0}\det\bigl((1+Y)\rho(\varphi_v)-1\bigr)\det\bigl((1+Y)\rho(\varphi_v^{-\cc})-1\bigr)$.
\end{lemma}
\begin{proof}
At $v\in J\smallsetminus\{P_0\}$ the element $\tau_v$ acts on $T\psi_x/\ell^M$ by the scalar $\psi_x(\tau_v)=1+s_vy$ and $\varphi_v$ by
$(1+y)\rho(\varphi_v)$, since $\lambda_w(\tau_v)=\delta_{w,v}$ ($\lambda_w$ is unramified at $v$ for $w\ne v$) and
$\lambda_w(\varphi_v)=\delta_{w,P_0}$ (\cref{thm:p7t-tied-precise}(ii)); the same values hold at $\tau_v^{-\cc},\varphi_v^{-\cc}$ as the $\lambda$'s
are anticyclotomic. For a cocycle $z$ the affine maps $A_g(m)=z(g)+gm$ satisfy
$A_\varphi A_\tau A_\varphi^{-1}=A_\tau^{\Nm v}$ (for $\varphi$ or $\varphi^{-1}$ an arithmetic Frobenius,
with $\Nm v$ replaced by its inverse modulo $\ell^N$ in the second case); as $\tau$ acts by a scalar $\alpha$ with $\sum_{j<\ell^N}\alpha^j\equiv0$
(\cref{lem:p7t-geom}), $A_\tau^{\ell^N}=1$, and $\Nm v\equiv1\pmod{\ell^N}$ gives $A_\varphi A_\tau=A_\tau A_\varphi$, i.e.
$(\varphi-1)z(\tau)=(\tau-1)z(\varphi)$. Thus $((1+y)\rho(\varphi_v)-1)z(\tau_v)=s_vy\,z(\varphi_v)$. If $s_v\ne0$, $\rho(\varphi_v)\equiv1$,
so $s_v((1+y)\rho(\varphi_v)-1)z(\varphi_v)=s_vy\,z(\varphi_v)$ too; hence $(1+y)\rho(\varphi_v)-1$ kills $z(\tau_v)-s_vz(\varphi_v)$. The same
holds at $\bar v$ with $\tau_v^{-\cc},\varphi_v^{-\cc}$. The map $z\mapsto(z(\tau_w)-s_vz(\varphi_w))_w$ sends $\tSel(x)$ into the
product of these kernels with kernel $\tSel^{\rm t}(x)$, and the kernel of a matrix $A$ on $(\cO'/\ell^M)^n$ has length $\le v(\det A)$.
\end{proof}

\begin{proposition}[\NumberTag{ABS}\enspace The polynomial of a datum]\label{prop:p7t-datum-poly}
Assume moreover $\len\tSel_J(T/\ell^M)\le\tglob(T)+\tplc(T)$ and that $g\mapsto\rho(g)\bmod\ell^M$ and $g\mapsto\rho(g^{-\cc})\bmod\ell^M$
are constant on $U_0$. Let $s_0\ge2n\#J$, $0<r\le1$ rational with $Nr\ge M$. There are $F\in\cO[X_v]$ with $\len\tSel(x)\le v(F(x))$ for
all admissible $x$, and a point $x_0\in\overline{\Z}_\ell^{\,J}$ with all $v(x_{0,v})\ge r$ and
$v(F(x_0))\le\beta(T)+s_0r$.
\end{proposition}
\begin{proof}
\emph{Release of the first place.} At $x=0$, $\tSel^{\rm t}(0)$ is the group tied at $J\smallsetminus P_0$ with ramification allowed at
$P_0,\overline P_0$. As in \cref{lem:p7t-untied} (with $y=0$, so $\tau_{P_0}$ acts trivially), $z(\tau_{P_0})\in\ker(\rho(\varphi_{P_0})-1)$ and
$z(\tau_{P_0}^{-\cc})\in\ker(\rho(\varphi_{P_0}^{-\cc})-1)$ on $T/\ell^M$; as $\varphi_{P_0}\in U_0$ these are the kernels of $\rho(g_0)-1$
and $\rho(g_0^{-\cc})-1$, of lengths at most the two terms of $\tfst(T)$. The kernel of $z\mapsto(z(\tau_{P_0}),z(\tau_{P_0}^{-\cc}))$ is
$\tSel_J(T/\ell^M)$. Hence $\len\tSel^{\rm t}(0)\le\beta(T)$.

\emph{The line.} By \cref{lem:p7t-fitting} take $G$ sharp for $\tSel^{\rm t}$ at $0$, and put $F^0(Y)=G(Y,(s_vY)_v)$; then
$v(F^0(0))=\len\tSel^{\rm t}(0)\le\beta(T)$, so the Gauss valuation $v_r(F^0)=\min_k(v(\text{coeff}_k)+kr)\le\beta(T)$. Each factor of
$F^1$ has coefficient $\det\rho(\cdot)\in\cO^\times$ in degree $n$, so $v_r(F^1)\le2n\#J\,r\le s_0r$. Choose $y\in\overline{\Z}_\ell$
with $v(y)=r$ and $v(F^0(y))=v_r(F^0)$, $v(F^1(y))=v_r(F^1)$ (true for $y=cy_0$, $v(y_0)=r$, with $c$ a unit outside finitely many
residue classes). Let $x_0=(y,(s_vy)_v)$ and $F$ sharp for $\tSel$ at $x_0$. By \cref{lem:p7t-untied},
$v(F(x_0))=\len\tSel(x_0)\le\len\tSel^{\rm t}(x_0)+v(F^1(y))\le v(F^0(y))+v(F^1(y))\le\beta(T)+s_0r$.
\end{proof}

\begin{proposition}[\NumberTag{ABS}\enspace The polynomial of a system]\label{prop:p7t-system-poly}
Let $\Theta$ be a twist system and assume $v(\vartheta(g)-\vartheta(g_0))\ge M'$ for $g\in U_0$ and $\beta(\Theta)+1<M'$. Let
$s_0\ge\max(1,2r\#J)$ and $0<\rho_0$ rational with $s_0\rho_0<1$ and $N\rho_0\ge M'$. Then the polynomial
$F_\Theta(X)=\psi_X(\Theta_J)$ (the linear extension of $g\mapsto\psi_X(g)$) satisfies $F_\Theta((\zeta_v-1)_v)=\psi(\Theta_J)$ for
$\ell^N$-th roots of unity $\zeta_v$ and $\psi=\prod_v\zeta_v^{\lambda_v}$, and there is a point $x'$ with $v(x'_v)\ge\rho_0$ and
$v(F_\Theta(x'))\le\beta(\Theta)+s_0\rho_0$.
\end{proposition}
\begin{proof}
The first claim is the definition. Restrict to the line $X_v=0$ ($v\ne P_0$): $P(X)=F_\Theta(X,0,\dots,0)$. For $\zeta^{\ell^N}=1$, the
character $\zeta^{\lambda_{P_0}}$ has modulus $\{P_0\}$ and takes the value $\zeta$ at $\varphi_v$ ($v\ne P_0$), so by the norm relation
$P(\zeta-1)=R_0(\zeta-1)\prod_{v\ne P_0}\prod_k(1-\vartheta(\varphi_v)\zeta q_v^{-e_k})(1-(\vartheta(\varphi_v)\zeta)^{-1}q_v^{-e_k})$, with
$R_0(X)=(1+X)^{\lambda_{P_0}}(\Theta_{\{P_0\}})$. Each factor times $\zeta$ is the value at $\zeta-1$ of
$(1-\alpha c(1+X))(1+X-\alpha^{-1}c)$ ($\alpha$ a unit, $c=q^{-e}$), whose coefficient of $X^2$ is a unit; so
$(1+X)^{r\#(J\smallsetminus P_0)}P(X)\equiv R_0(X)R_1(X)$ modulo $(1+X)^{\ell^N}-1$ (both sides agree at its $\ell^N$ distinct roots), with
$v_{\rho_0}(R_1)\le2r\#J\rho_0$. By the norm relation from $\emptyset$ to $\{P_0\}$ for the trivial character,
$R_0(0)=1(\Theta_\emptyset)\prod_k(1-aq_0^{-e_k})(1-a^{-1}q_0^{-e_k})$ with $a=\vartheta(\varphi_{P_0})\equiv\vartheta(g_0)$ and $q_0\equiv1$
modulo $\ell^{M'}$, $M'>2rv(\vartheta(g_0)-1)$, so each factor has valuation $v(\vartheta(g_0)-1)$ and $v(R_0(0))\le\beta(\Theta)$. Take $y$
with $v(y)\ge\rho_0$ at which $R_0R_1$ attains $v_{\rho_0}(R_0R_1)\le\beta(\Theta)+s_0\rho_0<N\rho_0\le v((1+y)^{\ell^N}-1)$
(\cref{lem:p7t-geom}); then $v(P(y))=v((R_0R_1)(y))$. Put $x'=(y,0,\dots,0)$.
\end{proof}

\subsection{Roots of unity}\label{subsec:p7t-roots}
For $g=\sum_ic_iY^i\in\overline{\Z}_\ell[Y]$ and $\rho\ge0$ let $v_\rho(g)=\min_i(v(c_i)+i\rho)$ (Gauss valuation; multiplicative, and
$v(g(y))\ge v_{v(y)}(g)\ge v_\rho(g)$ when $v(y)\ge\rho$). Let $\rho_h=1/\varphi(\ell^h)=v(\zeta-1)$ for $\zeta$ of order $\ell^h$, $h\ge1$.

\begin{proposition}[\NumberTag{ABS}\enspace Roots of unity]\label{prop:p7t-roots}
Let $s_0,m\ge1$, $\rho>0$ rational, $\beta\ge0$ and $\varepsilon>0$. There is $h_0$ such that: for finitely many polynomials
$P_i\in\overline{\Z}_\ell[X_u]_{u\in\sigma}$ in a set $\sigma$ of at most $s_0$ variables and points $x_i$ with $v(x_{i,u})\ge\rho$ and
$\sum_iv(P_i(x_i))\le\beta$, there are roots of unity $\zeta_u$ with $\zeta_u^{\ell^{h_0}}=1$, $v(\zeta_u-1)\le\rho/m$, and
$v(P_i((\zeta_u^j-1)_u))\le v(P_i(x_i))+\varepsilon$ for all $i$ and $1\le j\le m$.
\end{proposition}
\begin{proof}
\emph{One variable.} Let $0\ne g=c\prod(Y-\alpha)\in\overline{\Z}_\ell[Y]$ and $v(y)=t\ge0$. As $v_t(Y-\alpha)=\min(v(\alpha),t)$ and
$v(y-\alpha)=\min(t,v(\alpha))$ when $v(\alpha)\ne t$, $v(g(y))=v_t(g)+\sum_{v(\alpha)=t}(v(y-\alpha)-t)$. Let $R_h$ be the roots of
valuation $\rho_h$. For the set $\mathcal H$ of $h\le h_1$ with $\rho_h\le\rho'$,
$\sum_{h\in\mathcal H}\#R_h\rho_h\le v_{\rho'}(g)$, because $v_{\rho'}(g)=v_0(g)+\sum_\alpha(\min(v(\alpha),\rho')-\min(v(\alpha),0))$ and
$v_0(g)\ge0$. If $v_{\rho'}(g)\le B<\delta\sum_{h\in\mathcal H}(h+1)^{-1}$, some $h$
has $\#R_h\rho_h\le\delta/(h+1)$. For $1+\alpha$ a unit, $\sum_{\zeta\text{ primitive of order }\ell^h}\min(v(\zeta-1-\alpha),1)\le h+1$: the
$\zeta'-1-\alpha$ ($\zeta'^{\ell^h}=1$) are the roots of $(1+\alpha+Y)^{\ell^h}-1$, whose Gauss valuation of radius $1$ is at most
$v(\ell^h)+1$. Averaging over the $1/\rho_h$ primitive $\zeta$, some $\zeta$ has $\sum_{\alpha\in R_h}\min(v(\zeta-1-\alpha),1)\le\delta<1$, so
$v(g(\zeta-1))\le v_{\rho_h}(g)+\delta\le v(g(x))+\delta$ for every $x$ with $v(x)\ge\rho'$.

\emph{Several variables.} Apply this to the product of the polynomials obtained from the $P_i$ by freeing the coordinate $u$ at the
points $x_i$: if $a_i=v(g_i(\zeta-1))\ge b_i=v_{\rho_h}(g_i)$ and $\sum a_i\le\sum b_i+\delta$, then $a_i\le b_i+\delta\le v(g_i(x_{i,u}))+\delta$.
Move the coordinates one at a time with $\delta=\min(\varepsilon,1)/(s_0+2)$ and $B=\beta+1$; choose $h_1$ (depending on
$\rho',\delta,B$ only) with $\delta\sum_{h\in\mathcal H}(h+1)^{-1}>B$, possible as the harmonic series diverges.

\emph{Powers.} Apply the above to $P_i^{(j)}(X)=P_i(((1+X_u)^j-1)_u)$, $1\le j\le m$, at points $x^{(j)}_i$ with
$(1+x^{(j)}_{i,u})^j=1+x_{i,u}$ and $v(x^{(j)}_{i,u})\ge\rho/m$ (a root of $(1+X)^j-1-x_{i,u}$ of largest valuation: the product of the roots
has valuation $v(x_{i,u})$), with $\rho'=\rho/m$ and $\beta$ replaced by $m\beta$; $h_0=h_1$.
\end{proof}

\subsection{The twisting theorem: proof of C5.5}\label{subsec:p7t-twistproof}

For a Selmer datum $T$, a finite set $Q$ of places with $Q\cup\overline Q$ disjoint from $S_0$, and a character $\psi\colon G_E\to\cO'^\times$
($\cO'\supseteq\cO$) unramified outside $Q\cup\overline Q$ and trivial on the decomposition groups above $\ell$, let
$\tSel_Q(T\psi\otimes K'/\cO')$ be the group of classes unramified outside $\Sigma_T\cup Q\cup\overline Q$, in $L_w(K'/\cO')$ above $\ell$.
By \cref{rem:p7t-blockG} and \cref{lem:p7-dictionary} this is $\tSel_Q$ of \cref{def:p7-selmer} for the rows.

\begin{lemma}[\NumberTag{IW}]\label{lem:p7t-divisible}
If $\len\tSel_Q(T\psi\otimes\cO'/\ell^M)<M$, then $\len\tSel_Q(T\psi\otimes K'/\cO')\le\len\tSel_Q(T\psi\otimes\cO'/\ell^M)$.
\end{lemma}
\begin{proof}
$\psi(\gamma_*)=1$, so \cref{lem:p7t-sah,lem:p7t-levels} apply to $T\psi$: $X=\tSel_Q(T\psi\otimes K'/\cO')$ has $X[\ell^M]$ of length $<M$.
$X$ is cofinitely generated; a divisible part or a cyclic summand of exponent $\ge\ell^M$ would give a submodule $\cO'/\ell^M$ of
$X[\ell^M]$. So $X=X[\ell^M]$.
\end{proof}

\begin{theorem}[\NumberTag{IW}\,\NumberTag{GAL}\enspace C5.5, abstract form]\label{thm:p7t-twist-abstract}
Let $T_1,\dots,T_s$ be Selmer data and $\Theta_1,\dots,\Theta_\kappa$ twist systems for $(S_0,g_0)$ over $\cO$, $m\ge1$ and $\varepsilon>0$.
There are a finite set $Q$ of places of prime norm with $Q,\overline Q,S_0$ pairwise disjoint and a character $\psi\colon G_E\to\Qlbar^\times$
of $\ell$-power order and of $\UU(1)$-type of modulus $Q$, trivial above $\ell$, such that for $1\le j\le m$:
\begin{enumerate}[label=(\alph*)]
\item $\psi^j$ is ramified at every place of $Q$, and $\sum_{w\in Q\cup\overline Q}v(\psi^j(\sigma_w)-1)\le\varepsilon$ for any tame
generators $\sigma_w$ (any element of inertia at $w$ whose image generates the tame inertia quotient);
\item for all large $\cO'$: $\len\tSel_Q(T_i\psi^j\otimes K'/\cO')\le\beta(T_i)+\varepsilon$ for each $i$;
\item $v(\psi^j(\Theta_{k,Q}))\le\beta(\Theta_k)+\varepsilon$ for each $k$.
\end{enumerate}
\end{theorem}
\noindent\emph{Relation to \cref{thm:p7-twist} (abstract form).} The opening wrote $v(F_k(\psi^j))\le v(F_k(1))+\varepsilon$; the correct
bound carries the term $2r\,v(\vartheta(g_0)-1)$ of $\beta(\Theta)$; it is harmless, as
$v(\vartheta(g_0)-1)\le v(p_i-1)$ in the application.

\begin{proof}
We may assume $\varepsilon\le1$. By enlarging $\cO$ (unramified extensions) assume $\#k_\cO>2n_ie_\cO M+1$, where $M$ is an integer $>\beta(T_i)+1$ for all $i$; let $M'$
be an integer $>\beta(\Theta_k)+1$ for all $k$. Choose an open $U_0\ni g_0$ on which $\rho_i\bmod\ell^M$ and $g\mapsto\rho_i(g^{-\cc})\bmod\ell^M$
are constant and $v(\vartheta_k(g)-\vartheta_k(g_0))\ge M'$. Let $s^*$ be as in \cref{thm:p7t-tied-precise}, $c\ge1$ bound all ranks $n_i$
and lengths $r_k$, and $s_0=2c(1+s^*)$. Choose a rational $0<r<1$ with $s_0r\le\varepsilon/2$, let
$h_0$ be given by \cref{prop:p7t-roots} for $(s_0,m,\rho=r,\ \beta=\sum_i(\beta(T_i)+1)+\sum_k(\beta(\Theta_k)+1),\ \varepsilon/2)$, and
then $N\ge h_0$ with $N>M$, $Nr/m\ge\max(M,M')$.

\Cref{thm:p7t-tied-precise} gives $J$ ($\#J\le s^*$), $P_0$, characters $\lambda_v$ and slopes; \cref{prop:p7t-datum-poly,prop:p7t-system-poly}
(with radius $r$) give polynomials $F_i,F_{\Theta_k}$ in $\#J\le s_0$ variables and points with coordinates of valuation $\ge r$ and
values of valuation $\le\beta(T_i)+s_0r$, resp.\ $\le\beta(\Theta_k)+s_0r$. \Cref{prop:p7t-roots} gives $\zeta_v$
($\zeta_v^{\ell^{h_0}}=1$, so $\zeta_v^{\ell^N}=1$) with $v(\zeta_v-1)\le r/m$ and, for $1\le j\le m$, $v(F_i((\zeta_v^j-1)_v))\le\beta(T_i)+\varepsilon$
and $v(F_{\Theta_k}((\zeta^j_v-1)_v))\le\beta(\Theta_k)+\varepsilon$. Put $Q=J$ and $\psi=\prod_v\zeta_v^{\lambda_v}$, of $\UU(1)$-type of modulus
$Q$, trivial above $\ell$, of order dividing $\ell^{h_0}$; $\psi^j=\prod\zeta_v^{j\lambda_v}$ corresponds to the point $(\zeta_v^j-1)_v$.

(c) is \cref{prop:p7t-system-poly}. (b): $x=(\zeta^j_v-1)_v$ is admissible ($\psi_x=\psi^j$ is a character), and $\tSel(x)$ is
$\tSel_Q(T_i\psi^j\otimes\cO'/\ell^M)$, of length $\le v(F_i(x))\le\beta(T_i)+\varepsilon<M$; conclude by \cref{lem:p7t-divisible}.
(a): at $w\in\{v,\bar v\}$ the normalised tame generator ($\tau_v$ or $\tau_v^{-\cc}$) maps to $\zeta_v$ under $\psi$ (as
$\lambda_v(\tau_v^{-\cc})=\lambda_v(\tau_v)=1$ and the other $\lambda$'s are unramified there). If $\zeta_v^j=1$ for some $1\le j\le m$, the
order $\ell^h$ of $\zeta_v$ would be $\le m$, so $v(\zeta_v-1)=1/\varphi(\ell^h)>1/m>r/m$, a contradiction; so $\psi^j$ is ramified at $v$
and $\bar v$. Moreover $\zeta_v^j$ has order $\ell^{h-a}$ with $\ell^a\mid j$, so $v(\zeta_v^j-1)=\ell^a/\varphi(\ell^h)\le j\,v(\zeta_v-1)\le r$.
For any tame generator $\sigma_w$, $\zeta_v^j=\psi^j(\tau_w)$ is a power of $\psi^j(\sigma_w)$, so $v(\psi^j(\sigma_w)-1)\le v(\zeta_v^j-1)\le r$.
Summing over the $2\#J\le s_0$ places of $Q\cup\overline Q$ gives $\le s_0r\le\varepsilon$.
\end{proof}

\subsection{Application to the rows and the $L$-values}\label{subsec:p7t-rows}

\begin{lemma}[\NumberTag{ALG}\enspace Systems from the interpolation family]\label{lem:p7t-systems-from-measure}
Let $p=(\nu,z)$ be a ramified pair, $s=\pm1$, $\iota=(\ell,\iota)$, and $w_0$ a chosen place not above $\ell$ with tame generator $g_0$ and
$\Nm w_0=p_{i_0}$. There is a twist system $\Theta^{p,s}$ for $(S_\ell,g_0)$ with $r\le2$, $\beta(\Theta^{p,s})\le v(\iota F_p(1))+4v(p_{i_0}-1)$, and
$|\psi_\xi(\Theta^{p,s}_{Q})|=|\iota F_p(1)|\cdot|\iota\rho_p(\xi,s)|^{m_p+1}$ for every twist $\xi$ with $Q(\xi)=Q$ auxiliary and
$\ell\nmid\Nm Q$ (here $\psi_\xi$ is the avatar, \cref{def:p7-twist}).
\end{lemma}
\begin{proof}
For $Q$ write $F_p(\vartheta')=\sum_ac_a\vartheta'(u_a)$ on tame characters of modulus $Q$ (\cref{prop:p7-measure}(ii)), the $u_a$ read in
$\tCl_Q$, and put $\Theta_Q=\sum_a\iota(c_a)[u_a^{-s}]$ if $Q$ is auxiliary (the $\iota(c_a)$ are then integral, as $\ell\nmid\Nm Q$), and
$\Theta_Q=0$ otherwise (the norm relation only concerns auxiliary sets; $\emptyset$ is auxiliary). For a tame
$\tau$ of modulus $Q$, $\psi_\tau(\Theta_Q)=\iota F_p(\tau^s)$, since $\psi_\tau$ is $\iota\tau^{-1}$ on $\tCl_Q$. Let $\vartheta$ be the
$\ell$-adic avatar of the algebraic Hecke character $y\mapsto\nu^{s}(y/\bar y)$, in the convention of \cref{def:p7-twist}
(the $\ell$-adic character attached through $\iota$ to an algebraic Hecke character, \cite[Ch.~II, \S2.3 Prop., pp.~II-11--12; \S2.5 Prop.\ and Remark~(d),(e), pp.~II-18--19; \S2.7, p.~II-24]{Serre1968},
with the construction written out in \cref{subsec:p7g-conv}); it is unramified
outside $S_\ell$ (shown after this proof), and at an arithmetic Frobenius $\varphi_v$ ($v\notin S_\ell\cup Q$) $(\vartheta\psi_\tau)(\varphi_v)=\iota y_v^{\pm1}$ with $y_v$ as in
\cref{prop:p7-measure}(iii) for $\tau^s$. The norm relation of \cref{def:p7t-system} with exponents $e_k=z-k$, $k\in K_p$ ($r=\#K_p\le2$), is
\cref{prop:p7-measure}(iii) (the product is symmetric in $a\leftrightarrow a^{-1}$). $1(\Theta_\emptyset)=\iota F_p(1)\ne0$. The element
$\vartheta(g_0)$ is the value of the tame part of $\nu^{\pm1}$ at $w_0$ on a generator of $k_{w_0}^\times$, a root of unity $\ne1$ (the pair is
ramified) of order dividing $p_{i_0}-1$; such $\zeta'$ divides $p_{i_0}-1=\prod_{\zeta''\ne1}(1-\zeta'')$, so $v(\vartheta(g_0)-1)\le v(p_{i_0}-1)$ and
$\beta(\Theta)\le v(\iota F_p(1))+4v(p_{i_0}-1)$. Finally, for a twist $\xi$, $\xi^s$ is a twist, and \cref{prop:p7-measure}(iv) gives
$|\iota F_p(\xi^s)|=|\iota F_p(1)||\iota\rho_p(\xi^s,1)|^{m_p+1}$ ($\Nm Q$ is an $\ell$-adic unit), with $\rho_p(\xi^{-1},1)=\rho_p(\xi,-1)$.
\end{proof}
\begin{proof}[Ramification of $\vartheta$ (completion of the proof)]
\emph{Ramification of $\vartheta$.} Let $\chi'(y)=\nu^s(y/\bar y)$, an algebraic Hecke character of $E$. Let $v$ be a finite place of $E$ with
$v,\bar v\notin S$ ($S$ the chosen places) and $u\in\cO_v^\times$; let $y$ be the idele with $u$ at $v$ and $1$ elsewhere. Then $y/\bar y\in\UU(1)(\mathbb A)$ has
integral finite part, archimedean components $1$, and finite components $u$ at $v$ and $\cc(u)^{-1}$ at $\bar v$ (one component $u/\cc(u)$ if $v=\bar v$).
By Part~III, Definition~\xlab{p3:def:u1char}, $\nu(y/\bar y)=\psi_v(u\bmod v)\,\psi_{\bar v}(\cc(u)^{-1}\bmod\bar v)$ (resp.\ $\psi_v(u/\cc(u)\bmod v)$), where
$(\psi_w)_w$ is the tame part of $\nu$, trivial at every finite place outside $S$ (\cref{def:p7-pairs}, as in Part~VI, Definition~\xlab{p6:def:pairs}).
Hence $\chi'$ is trivial on $\cO_v^\times$ for $v\notin S\cup\overline S$, and on $1+v\cO_v$ for $v\in S\cup\overline S$: its conductor divides
$\prod_{v\in S\cup\overline S}v$, and the places of $S\cup\overline S$ lie above $p_0p_1\mid M$, so in $S_\ell$. The avatar is unramified outside $\ell$ and the
conductor (Serre, loc.\ cit.), hence outside $S_\ell$.
 \end{proof}

\begin{theorem}[\NumberTag{IW}\,\NumberTag{GAL}\,\NumberTag{ALG}\enspace C5.5 for the rows]\label{thm:p7t-twist-rows}
\Cref{thm:p7-twist}\textup{(i)--(iii)} holds: for every $\iota=(\ell,\iota)$ there is an $m$-fold twist $\tau$ such that for $1\le j\le m$,
$\vartheta=\tau^j$, $\psi=\psi_\vartheta$: (i) $\vartheta$ is auxiliary at $\ell$ with ramification at most $e'_\ell$; (ii) every row $R$ of
\cref{thm:p7-rows} has, for all large $\cO$, a lattice $T\subset\psi R$ and $\gamma\in G_E$ acting on $T$ by a scalar $\zeta$ with
$\zeta-1\in\cO^\times$ and $\len\tSel_{Q(\vartheta)}(T\otimes K/\cO)\le e'_\ell$; (iii) $|\iota\rho_p(\vartheta,s)^{-1}|\le\ell^{e'_\ell}$ for every
ramified pair $p$ and $s=\pm1$.
\end{theorem}
\begin{proof}
Let $S_0=S_\ell$ (the places above $\ell p_0p_1N$). Some chosen place $w_0$ is not above $\ell$ (one of $p_0,p_1$ differs from $\ell$); its
norm is $p_{i_0}$; let $g_0$ be a tame generator at $w_0$. The rows are finitely many; by \cref{thm:p7-balanced} and \cref{rem:p7t-blockG}
each has, for all large $\cO$, a lattice that is a Selmer datum for $(S_\ell,g_0)$ with $\beta(T)\le(4f+3)\,n\,v(\NGL)\le(4f+3)\,r\,v(\NGL)$.
The pairs and signs give finitely many systems (\cref{lem:p7t-systems-from-measure}). Apply \cref{thm:p7t-twist-abstract} with
$\varepsilon=2^{-\ell}$. As in \cref{def:p7t-auxdata} and \cref{subsec:p7t-systems}, the finite-order character $\psi$ of $\UU(1)$-type of modulus
$Q$ is $\psi_\tau$ for a tame character $\tau$ with tame part supported on $Q$ (put $\tau=\iota^{-1}\circ\eta^{-1}$ on
$\UU(1)(\mathbb A)$, using Hilbert~90), and $\psi_{\tau^j}=\psi^j$; by (a), $\tau^j$ has nontrivial tame part at every place of $Q$ for
$1\le j\le m$, so $\tau$ is an $m$-fold twist. (i): $Q$ has prime norms, $Q\cup\overline Q$ avoids $S_\ell$, $\psi^j$ is trivial above
$\ell$, and the ramification sum over $Q$ (as in \cref{def:p7-twist}) is at most the sum over $Q\cup\overline Q$, hence
$\le2^{-\ell}\le e'_\ell$. (ii): take $T\otimes\psi^j$ for the Selmer datum $T$ of $R$, $\gamma=\gamma_*$,
$\zeta=\zeta_*$ ($\psi(\gamma_*)=1$); by (b), the length is $\le(4f+3)r\,v(\NGL)+2^{-\ell}=e'_\ell$. (iii): by (c) and
\cref{lem:p7t-systems-from-measure}, $(m_p+1)\,v(\iota\rho_p(\vartheta,s))\le4v(p_{i_0}-1)+2^{-\ell}$; and $p_{i_0}-1$ divides
$\#\GL_{rt}(k_{w_0})$, so $4v(p_{i_0}-1)\le4v(\NGL)\le(4f+3)r\,v(\NGL)$. Hence $|\iota\rho_p(\vartheta,s)^{-1}|=\ell^{v(\iota\rho_p)}\le\ell^{e'_\ell}$.
\end{proof}

\begin{remark}[$\ell=2$]
Nothing in this section divides by $2$: the only parity input is $\zeta_*^2-1\in\cO^\times$ (\cref{def:p7t-datum}(D3)), used in Step~2 of
\cref{prop:p7t-mirror}; the Greenberg--Wiles formula holds for $\ell=2$ and $E$ has no real places; and the term $2^{-\ell}$ of $e'_\ell$
is the $\varepsilon$ of \cref{thm:p7t-twist-abstract}, summable against $\log\ell$ (\cref{lem:p7-sum-val}).
\end{remark}
\providecommand{\tlg}{\operatorname{lg}}
\providecommand{\tty}{\operatorname{ty}}
\providecommand{\tKum}{\mathcal K}
\providecommand{\tinf}{\operatorname{inf}}

\section{Even classes: Taylor--Wiles places in a triangle}\label{sec:p7-even}

\subsection*{What is proved}
For the Tate twists $(\cO/\ell^\nu)(-e)$, $0<e<t'$, we construct finitely many Taylor--Wiles places $w_j$ ($\Nm w_j\equiv1\bmod\ell^\nu$,
split over $\Ep$), indexed by one totally ordered set $J$ independent of $\nu$, that cut the \emph{even} classes down one place at a time:
an even class of exponent $\tty(j)$ that vanishes at the earlier tame generators, and at the earlier Frobenii of the same exponent, is
killed at $\tau_j$ by $\ell^{b}$, $b=hh_0$ (\cref{def:p7t-triangle,thm:p7t-even-precise}). Consequently (\cref{lem:p7t-even-to-odd}), a
module of cocycles whose even parts vanish at the Frobenii $\varphi_j$ is, modulo $\ell^{b}$-torsion, no longer than the module
$\Shaodd_{e,\nu}(\cO)$ of odd classes, which \cref{sec:p7-odd} bounds. The form consumed by \cref{sec:p7-ribet} is
\cref{cor:p7t-triangle-cost}.

\subsection*{Why it is needed}
In Ribet's construction (\cref{sec:p7-ribet}) the congruence between lifts and non-lifts produces extension classes between the characters
$\cyc^{-e}$ of the string, i.e.\ classes in $H^1(E,(\cO/\ell^\nu)(-e))$. Their odd parts are bounded by one integer for all $\ell$
(\cref{thm:p7-odd}); their even parts are \emph{not} bounded (this is where Vandiver's conjecture lives), and the proof never bounds them:
it removes them by tying them, through the auxiliary level of \cref{thm:p7-auxlevel}, at the places of a triangle. Mechanism: \emph{cost
control}; the price is $\ell^{hh_0}$ per place, $h_0=0$ for $\ell>h^2$, and in total $h^{22}h_0$, which enters $e_\ell$ in the budget
(\cref{subsec:p7-ledger}) as $(4t+1)h^{22}v_\ell(\NGL)+h\,v_\ell(\NGL)$ through \cref{sec:p7-ribet}.

\subsection*{What it depends on}
Part~II (facts about $E$: $E\subseteq\Q(\mu_{\NE})$, Lemma~\xlab{lem:field}(a); $\mu_{5040}\subset E$ and $E/\Ep$ unramified at the finite
places, Lemma~\xlab{lem:field2}(a),(b); $f\ge m^{22}$, Lemma~\xlab{lem:data-basic}(i)); the
detecting points of \cref{prop:p7o-small}; Chebotarev's theorem; the Greenberg--Wiles formula \cite[Thm.~2.19]{Darmon1995} and
Poitou--Tate reciprocity \cite[Thm.~I.4.10, p.~57]{Milne2006} over the totally real field $\Ep$; the tame pairing \cref{lem:p7t-tame}.

\subsection*{Main idea}
An even class $z$ of $E$ extends to a class $z^+$ of $\Ep$ with values in $\Z/\ell^\nu$ on which complex conjugation acts trivially. Global
reciprocity pairs it with \emph{Kummer classes}: classes of $\Ep$ with values in the Cartier dual, on which complex conjugation acts by
$-1$. A Kummer class $\psi_j$ unramified at the places of the triangle gives the law $\sum_i\psi_j(\varphi_i)\cdot2z(\tau_i)=0$. Choose the
places by Chebotarev so that each new Frobenius $\varphi_j$ kills all earlier Kummer classes but not the new one; then in the law of
$\psi_j$ only the term $i=j$ survives, and it kills $z(\tau_j)$ up to the separating factor $\prod_{k\ne e}(u^e-u^k)$. The Greenberg--Wiles
formula over $\Ep$, which has $f\ge6$ real places, provides more independent Kummer classes than earlier places; the Frobenius is also
placed so that even classes unramified outside $\ell$ are read off at finitely many test points. No bound for the even classes is used.

\subsection*{Where it is used}
\Cref{cor:p7t-triangle-cost} and \cref{lem:p7t-even-to-odd} in \cref{sec:p7-ribet} (input ``triangle''); the definition of a triangle also in
\cref{thm:p7-auxlevel}.

\subsection*{Relation to the formal proof}
Objects, constants and the order of choices are those of the readable edition of the formal proof. One argument differs from the formal proof's: the formal proof's Kummer maps are ``relations at split
primes'' whose number is bounded below by an ad hoc count in the formal proof; here they are
genuine dual Selmer classes over $\Ep$, the reciprocity law is Poitou--Tate, and their number is bounded below by the Greenberg--Wiles
formula applied at two consecutive levels (\cref{prop:p7t-enough}); this needs $f\ge6$ instead of the formal proof's $f\ge4$, which Part~II provides.

\subsection{Setting}\label{subsec:p7t-even-setting}
$F=\Ep$ is totally real of degree $f\ge6$, $\cc\in G_F\smallsetminus G_E$ the fixed complex conjugation, $E/F$ unramified at all finite
places, $\mu_{5040}\subset E\subseteq\Q(\mu_{\NE})$ (Part~II, Lemmas~\xlab{lem:field2}(a) and \xlab{lem:field}(a)). The cyclotomic character $\cyc$ of $G_E$ has image in $1+4\Z_2$ if $\ell=2$
($\mu_4\subset E$), so $\cyc(G_E)$ is procyclic for every $\ell$; we say $g_0\in G_E$ \emph{generates $G_E$ modulo $\ker\cyc$} if
$\cyc(g_0)$ topologically generates $\cyc(G_E)$. Let $\cyc^+\colon G_F\to\Zl^\times$ be the character equal to $\cyc$ on $G_E$ and to $1$ at
$\cc$ ($\cyc^+=\cyc\cdot\chi_{E/F}$). For $\nu\ge1$ let $G_\nu=\{g\in G_E:\cyc(g)\equiv1\bmod\ell^\nu\}$.

An \emph{even class of exponent $e$}, with coefficients in $\cO/\ell^\nu$, unramified outside $\ell$ and a set $\mathcal P$ of places, is a
continuous cocycle $z\colon G_E\to(\cO/\ell^\nu)(-e)$ with $z(g^{\cc})=z(g)$, vanishing on $G_w\cap\ker\cyc$ for $w\mid\ell$, on the inertia
groups outside $\ell\cup\mathcal P\cup\overline{\mathcal P}$ (\cref{def:p7-oddeven}). A \emph{Frobenius datum} $(w,B,\varphi)$ is a place $w$ of
$E$ of prime norm not above $\ell$, a place $B$ of $\overline\Q$ above it and a geometric Frobenius $\varphi$ at $B$ (so $\varphi^{-1}$ acts on the residue field by
$x\mapsto x^{\Nm w}$; the convention of \S\ref{subsec:p7g-conv}, needed in \cref{prop:p7r-tw-places} and \ref{inp:onep}, where
it gives $\chi^{\rm norm}_{V,\iota}(\varphi)=\iota\nu_w^{-1}$, \cref{lem:p7g-F2}(F2b)); it is
\emph{$\nu$-split} if $\varphi\in G_\nu$ (so $\Nm w\equiv1\bmod\ell^\nu$). Since $E/F$ is unramified at $w$ and $w$ has degree one, the prime
$u$ of $F$ below $w$ splits in $E$ and $F_u=E_w$.

\begin{definition}[Most Frobenii]\label{def:p7t-most}
A set $\mathcal W$ of Frobenius data \emph{contains most Frobenii near} $g\in G_E$ if there is an open $V_0\ni g$ such that every
nonempty open $V\subseteq V_0$ contains a nonempty open $U$ with the property: for all but finitely many places $w$, every Frobenius
datum $(w,B,\varphi)$ with $\varphi\in U$ lies in $\mathcal W$.
\end{definition}
By Chebotarev's theorem \cite[Ch.~VII, Thm.~(13.4), p.~545]{Neukirch1999} (applied to a finite Galois extension $L/E$ with $U\supseteq\sigma\Gal(\overline\Q/L)$),
such a $\mathcal W$ contains data with $\varphi\in V$ and $w$ outside any given finite set (Chebotarev's theorem is symmetric under
$\sigma\mapsto\sigma^{-1}$, which exchanges arithmetic and geometric Frobenius elements, so the convention does not matter here).

\subsection{Triangles and the main statements}\label{subsec:p7t-even-statements}

\begin{definition}[Triangle]\label{def:p7t-triangle}
Let $\nu\ge1$, $1\le t'$, $g_0\in G_E$ and $b,c\in\N$. A \emph{triangle of level $\ell^\nu$ for $g_0$ with bounds $(b,c)$} consists of a finite
totally ordered set $J$, a monotone map $\tty\colon J\to\{1,\dots,t'-1\}$, and for each $j\in J$ a $\nu$-split Frobenius datum
$(w_j,B_j,\varphi_j)$ and a normalised tame generator $\tau_j$ at $B_j$ (for $\ell^\nu$), such that:
\begin{enumerate}[label=(Tr\arabic*)]
\item the primes of $F$ below the $w_j$ are distinct;
\item \emph{(separation)} with $u=\cyc(g_0)^{-1}$: for $0\le e<t'$, $\prod_{0\le k<t',k\ne e}(u^e-u^k)$ divides $\ell^b$ in $\Zl$; and for
$0<e<t'$, $4(u^e-1)^2$ divides $\ell^b$;
\item \emph{(test points)} there is a finite set $s\subseteq\ker\cyc$ with $(\#J+\#s+1)\,b\le c$ such that: (a) for every coefficient ring
$\cO$ and every $e\ge0$, a cocycle $G_E\to(\cO/\ell^\nu)(-e)$ unramified outside $\ell$ that vanishes at $g_0$ and on $s$ is zero; (b) for
every $1\le e<t'$ and $g\in s$ there is $j$ with $\tty(j)=e$ and $z(\varphi_j)=2z(g)$ for every even class $z$ of exponent $e$ unramified
outside $\ell$ (all $\cO$);
\item \emph{(the triangle)} for every $\cO$ and $j\in J$: if $z$ is an even class of exponent $\tty(j)$ unramified outside $\ell$ and the
$w_i$ ($i\in J$), with $z(\tau_i)=0$ for all $i<j$ and $z(\varphi_i)=0$ for all $i<j$ with $\tty(i)=\tty(j)$, then $\ell^bz(\tau_j)=0$.
\end{enumerate}
\end{definition}

\begin{theorem}[\NumberTag{GAL}\enspace C5.6, precise form]\label{thm:p7t-even-precise}
Let $1\le t'$, $h_0\ge0$ and $y\ge3$ be integers with $\NE+t'<y$ and ($\ell\le y^2$ or $h_0=0$). Let $g_0\in G_E$ generate $G_E$ modulo
$\ker\cyc$, with $\cyc(g_0)^{-a}-1\mid\ell^{h_0}$ in $\Zl$ for $0<a<t'$. Let $\mathcal W$ be a set of Frobenius data such that for every
$\nu\ge1$ and $g\in G_E$ there is $\delta\in\ker\cyc$ with $\mathcal W$ containing most Frobenii near $\delta^{\ell^\nu}g$. Then there are a
finite totally ordered set $J$ and a monotone $\tty\colon J\to\{1,\dots,t'-1\}$ such that for every $\nu\ge1$ there is a triangle of level
$\ell^\nu$ for $g_0$ with bounds $(yh_0,\,y^{22}h_0)$, indexed by $(J,\tty)$, all of whose Frobenius data lie in $\mathcal W$.
\end{theorem}
\noindent\emph{Relation to \cref{thm:p7-even}.} With $y=h=r^8$ (so $\NE+t<h$: $\NE\le x^{13}$, $t\le15x^5$, $h\ge x^{40}$) and $g_0,h_0$ from \cref{lem:p7t-generator}, this is the
existence part of \cref{thm:p7-even}; the cost per place is $\ell^{hh_0}$ and the total cost $h^{22}h_0$. The opening's wording ``$\ell^{hh_0}c(\tau_j)$
determined by $c(\varphi_j)$'' is replaced by (Tr4) ($\ell^{hh_0}c(\tau_j)=0$), which is what the formal proof proves and \cref{sec:p7-ribet} uses; the
prescribed open sets are the hypothesis on $\mathcal W$.

\begin{lemma}[\NumberTag{GAL}\enspace The element $g_0$]\label{lem:p7t-generator}
There are $h_0\le v_\ell(\NGL)$, with $h_0=0$ unless $\ell\le h^2$, and $g_0\in G_E$ generating $G_E$ modulo $\ker\cyc$, such that
$\cyc(g_0)^{-a}-1$ divides $\ell^{h_0}$ in $\Zl$ for $0<a<t$.
\end{lemma}
\begin{proof}
Let $g_1$ generate $G_E$ modulo $\ker\cyc$. For any $\gamma\in G_E$, $\cyc(\gamma)=\cyc(g_1)^\alpha$ with $\alpha\in\Zl$, so $\cyc(g_1)^a-1$ divides
$\cyc(\gamma)^a-1$; put $g_0=g_1^{-1}$, so that it suffices to find $\gamma$ with $\cyc(\gamma)^a-1\mid\ell^{h_0}$. If $\ell>h^2$: $\NE\le x^{13}\le h^2$
(\cref{subsec:p7-notation}), so $\ell\nmid\NE$ and $E\subseteq\Q(\mu_{\NE})$ is unramified at $\ell$; hence the inertia groups of $G_\Q$ above $\ell$ lie in $G_E$, and they
map onto $\Gal(\Q(\mu_\ell)/\Q)$. Take $\gamma$ in one of them with $\cyc(\gamma)\bmod\ell$ a generator of $\mathbb F_\ell^\times$. For
$0<a<t\le h^2<\ell$ we have $a<\ell-1$, so $\cyc(\gamma)^a\not\equiv1$ and $\cyc(\gamma)^a-1$ is a unit: $h_0=0$. If $\ell\le h^2$: take
$\gamma$ an arithmetic Frobenius at a chosen place $w$ of norm $p_i\ne\ell$ (one of $p_0,p_1$ differs from $\ell$). Then $\cyc(\gamma)=p_i$, and
for $a\le t\le rt$, $p_i^a-1$ divides $\#\GL_{rt}(\mathbb F_{p_i})=p_i^{\binom{rt}2}\prod_{k=1}^{rt}(p_i^k-1)$, which divides $\NGL$; so
$v(p_i^a-1)\le h_0:=v_\ell(\NGL)$.
\end{proof}

\begin{lemma}[\NumberTag{IW}\enspace Even to odd]\label{lem:p7t-even-to-odd}
Let a triangle of level $\ell^\nu$ for $g_0$ with bounds $(b,c)$ be given, $0<e<t'$, and let $\mathcal S$ be an $\cO$-module of cocycles
$G_E\to(\cO/\ell^\nu)(-e)$ unramified outside $\ell$, vanishing on $G_w\cap\ker\cyc$ for $w\mid\ell$, such that every $z\in\mathcal S$ satisfies
$(\cyc(g_0)^{-e}-1)\,z(g_0)=0$ and $(z+z\circ\cc)(\varphi_j)=0$ for all $j$ with $\tty(j)=e$ (where $(z\circ\cc)(g)=z(g^{\cc})$). Then
\[
\len\bigl(\mathcal S/\mathcal S[\ell^b]\bigr)\ \le\ \len\Shaodd_{e,\nu}(\cO).
\]
\end{lemma}
\begin{proof}
$z\circ\cc$ is again a cocycle for $\cyc^{-e}$ ($\cyc(g^{\cc})=\cyc(g)$), unramified outside $\ell$, vanishing on $G_w\cap\ker\cyc$ ($w\mid\ell$; the
set of these is stable under conjugation by $\cc$). So $z\mapsto z\circ\cc-z$ maps $\mathcal S$ into the odd cocycles, i.e.\ into $\Shaodd_{e,\nu}(\cO)$,
and $z+z\circ\cc$ is an even class of exponent $e$ unramified outside $\ell$. Let $z\in\mathcal S$ lie in the kernel, i.e.\ $z\circ\cc=z$. For a test
point $g\in s$ choose $j$ by (Tr3)(b); then $4z(g)=2(z+z\circ\cc)(g)=(z+z\circ\cc)(\varphi_j)=0$. With $d=\cyc(g_0)^{-e}-1$, the cocycle $4dz$
vanishes at $g_0$ and on $s$, hence is $0$ by (Tr3)(a). By (Tr2), $\ell^b=a\cdot4d^2$ with $a\in\Zl$, so $\ell^bz=ad\cdot(4dz)=0$. Thus the kernel
lies in $\mathcal S[\ell^b]$, and $\len(\mathcal S/\mathcal S[\ell^b])\le\len(\text{image})\le\len\Shaodd_{e,\nu}(\cO)$.
\end{proof}

\begin{corollary}[\NumberTag{IW}\,\NumberTag{GAL}\enspace Triangle cost; the form used in \cref{sec:p7-ribet}]\label{cor:p7t-triangle-cost}
Let a triangle of level $\ell^\nu$ for $g_0$ with bounds $(b,c)$ be given, $0\le e<t'$, $C=\ell^b$, $I=\{j:\tty(j)=e\}$, and put
$\tau_j^+=\tau_j$, $\tau_j^-=\tau_j^{-\cc}$, $\varphi_j^+=\varphi_j$, $\varphi_j^-=\varphi_j^{-\cc}$. Let $Z$ be an $\cO$-module of cocycles
$G_E\to(\cO/\ell^\nu)(-e)$ unramified outside $\ell$ and the $w_j,\bar w_j$, such that $(\cyc(g_0)^{-e}-1)z(g_0)=0$ for every $z\in Z$ unramified
outside $\ell$. Let $Z_{\rm loc}$ be the cocycles vanishing on $G_w\cap\ker\cyc$ for all $w\mid\ell$ (on $I_w$ if $e=0$), and
$Z_0=Z\cap Z_{\rm loc}$. Then:
\begin{enumerate}[label=(\alph*)]
\item for $j\in I$ and $z\in Z_0$: if $z(\tau_i^+)=z(\tau_i^-)$ for $i<j$ and $z(\varphi_i^+)=z(\varphi_i^-)$ for $i<j$ in $I$, then
$C\,(z(\tau_j^+)-z(\tau_j^-))=0$;
\item for every submodule $\mathcal S\subseteq Z_0$ whose members vanish at all $\tau_j^\pm$ and satisfy $z(\varphi_j^+)=z(\varphi_j^-)$ for
$j\in I$: $\ \len(Z/Z_0)+\len(\mathcal S/\mathcal S[C])\le\len(Z/Z\cap Z_{\rm loc})+\len\Shaodd_{e,\nu}(\cO)$.
\end{enumerate}
That is, $Z$ has triangle cost $\len(Z/Z\cap Z_{\rm loc})+\len\Shaodd_{e,\nu}(\cO)$ along $I$ with constant $C$ in the sense of
\cref{def:p7r-triangle-cost} (with $A=\bigcup_{w\mid\ell}G_w\cap\ker\cyc$, resp.\ $\bigcup_{w\mid\ell}I_w$).
\end{corollary}
\begin{proof}
For $g=\tau_j$ or $\varphi_j$ ($\cyc(g)\equiv1\bmod\ell^\nu$, so $g^{\cc}$ acts trivially on the coefficients), $z(g^{-\cc})=-z(g^{\cc})$; hence
$z(g^+)-z(g^-)=(z+z\circ\cc)(g)$. (a) If $e=0$, $I=\emptyset$. If $e>0$, $z+z\circ\cc$ is an even class of exponent $e$ unramified outside $\ell$ and
the $w_i$ (as in the proof of \cref{lem:p7t-even-to-odd}); the hypotheses say that it vanishes at the earlier $\tau_i$ and at the earlier $\varphi_i$
of exponent $e$, and (Tr4) gives $C(z+z\circ\cc)(\tau_j)=0$. (b) $Z/Z_0=Z/(Z\cap Z_{\rm loc})$. Members of $\mathcal S$ vanish at the tame generators
$\tau_j$ and $\tau_j^{-\cc}$ of the $w_j,\bar w_j$ (\cref{lem:p7t-conjgen}), so are unramified outside $\ell$; for $e=0$ they are everywhere
unramified homomorphisms, so $\mathcal S\subseteq\Shaodd_{0,\nu}(\cO)$; for $e>0$, \cref{lem:p7t-even-to-odd} applies, as
$(z+z\circ\cc)(\varphi_j)=z(\varphi^+_j)-z(\varphi^-_j)=0$ for $j\in I$.
\end{proof}

\begin{remark}[Interface with blocks G, R]\label{rem:p7t-even-interface}
\Cref{sec:p7-ribet} states its input with $Z^1_f$, the cocycles satisfying the Bloch--Kato condition above $\ell$, in place of $Z_{\rm loc}$. Since
$Z\cap Z^1_f\subseteq Z\cap Z_{\rm loc}$ (\cref{lem:p7t-loc-vs-f} below), the bound of
\cref{cor:p7t-triangle-cost}(b) implies that input with $\len(Z/Z\cap Z^1_f)$. (Tr2) gives the separation input, and (Tr3) the test points with
$(\#J+\#s+1)hh_0\le h^{22}h_0$.
\end{remark}

\subsection{Even classes over the real subfield}\label{subsec:p7t-evenF}
For $0\le e$ and $\nu\ge1$ let $A_e=\Z/\ell^\nu$ with $G_F$ acting by $(\cyc^+)^{-e}$, and $A_e^*=\Hom(A_e,\mu_{\ell^\nu})$, on which $G_F$ acts by
$\cyc\,(\cyc^+)^e$ and $\cc$ by $-1$. We identify $A_e^*$ with $\Z/\ell^\nu$ by $\zeta_{\ell^\nu}$; then $\langle a,a^*\rangle=aa^*$. $G_\nu$ acts
trivially on both, and $\cc$ trivially on $A_e$. By $E/F$ unramified at finite places, $A_e,A_e^*$ are unramified outside $\ell$.

\begin{lemma}[\NumberTag{GAL}]\label{lem:p7t-evenF}
Let $z\colon G_E\to\Z/\ell^\nu(-e)$ be an even class of exponent $e$, unramified outside $\ell$ and a set $\mathcal P$ of places of $E$. Define
$z^+\colon G_F\to A_e$ by $z^+(g)=z^+(g\cc)=z(g)$ for $g\in G_E$. Then $z^+$ is a cocycle, its restrictions to the decomposition groups at the real
places are $0$, $2z^+$ vanishes on $D_v\cap\ker\cyc^+$ for every $v\mid\ell$ ($D_v\subseteq G_F$ a decomposition group), $z^+$ is unramified at the
finite places of $F$ not below $\ell\cup\mathcal P$, and for a place $u$ of $F$ below a split $w$, $z^+|_{D_u}=z|_{G_w}$ at the place $B$ over $w$.
\end{lemma}
\begin{proof}
The cocycle rule for products in $G_E$ is that of $z$. For $g,h\in G_E$: $z^+(g\cc\cdot h)=z^+(gh^{\cc}\cc)=z(gh^{\cc})=z(g)+g\,z(h^{\cc})=z(g)+g\,z(h)$,
which is $z^+(g\cc)+g\cc\,z^+(h)$ as $\cc$ acts trivially; the other cases are similar, using $z(h^{\cc})=z(h)$. A complex conjugation of $G_F$ is
$c'=g\cc g^{-1}$ ($g\in G_F$); as $z^+(\cc)=z(1)=0$ and $z^+(g^{-1})=-g^{-1}z^+(g)$,
$z^+(c')=z^+(g)+g\,z^+(\cc)+g\cc\,z^+(g^{-1})=(1-c')z^+(g)=0$, because $c'$ acts trivially on $A_e$. For
$g\in D_v\cap\ker\cyc^+$: if $g\in G_E$ then $g\in G_w\cap\ker\cyc$ and $z(g)=0$; otherwise $g^2\in G_w\cap\ker\cyc$ and
$0=z^+(g^2)=z^+(g)+g\,z^+(g)=2z^+(g)$. Inertia groups of $F$ at finite places lie in $G_E$ (unramifiedness of $E/F$) and are those of $E$. The last claim
holds because $D_u=G_w$ when $u$ splits.
\end{proof}

\subsection{Kummer classes}\label{subsec:p7t-kummer}

\begin{definition}[Kummer classes]\label{def:p7t-kummer}
Let $X$ be a finite set of primes of $F$ not above $\ell$, each below a $\nu$-split place of $E$. Consider the local conditions on $A_e$: at
$v\mid\ell$, $L_v$ is the inflation of $H^1(\Gamma_v,A_e)$, $\Gamma_v=D_v/(D_v\cap\ker\cyc^+)$; at $v\in X$ and at the real places, $L_v=0$;
elsewhere $L_v=\tHur$. The group of \emph{Kummer classes of exponent $e$ relaxed at $X$} is the dual Selmer group
$\tKum_e(X)=H^1_{L^\perp}(F,A_e^*)$. For $\psi\in\tKum_e(X)$ let $\hat\psi=\psi|_{G_\nu}\colon G_\nu\to\Z/\ell^\nu$.
\end{definition}

\begin{lemma}[\NumberTag{IW}\enspace Kummer type]\label{lem:p7t-kummertype}
$\hat\psi$ is a homomorphism depending only on the class of $\psi$, with $\hat\psi(hgh^{-1})=\cyc(h)^{1+e}\hat\psi(g)$ for $h\in G_E$,
$\hat\psi(g^{\cc})=-\hat\psi(g)$, and $\hat\psi$ vanishes on the inertia groups at the places of $E$ not above $\ell$ or $X$.
\end{lemma}
\begin{proof}
$G_\nu$ acts trivially on $A_e^*$. For a cocycle $\psi$ and $g\in G_\nu$, $\psi(hgh^{-1})=h\psi(g)+(1-hgh^{-1})\psi(h)=h\psi(g)$; $h\in G_E$ acts by
$\cyc(h)^{1+e}$ and $\cc$ by $-1$. The last claim is the local condition $\tHur$ (and the inertia groups of $F$ outside $\ell$ lie in $G_E$).
\end{proof}

\begin{lemma}[\NumberTag{IW}\,\NumberTag{GAL}\enspace Reciprocity]\label{lem:p7t-reciprocity}
Let $X$ be as in \cref{def:p7t-kummer}, $\psi\in\tKum_e(X)$, and let $(w_i,B_i,\varphi_i)_{i\in I}$ be $\nu$-split Frobenius data with normalised tame
generators $\tau_i$, above distinct primes $u_i\notin X$ of $F$. Let $z$ be an even class of exponent $e$ (coefficients $\cO/\ell^\nu$), unramified
outside $\ell$, the $w_i$, and the places above $X$, and vanishing on the decomposition groups at the places above $X$. Then
$\sum_{i\in I}\hat\psi(\varphi_i)\cdot2z(\tau_i)=0$ in $\cO/\ell^\nu$.
\end{lemma}
\begin{proof}
Composing with all $\Zl$-linear maps $\cO/\ell^\nu\to\Z/\ell^\nu$ (which separate points) reduces to $\cO=\Zl$. By \cref{lem:p7t-evenF}, $x=2z^+$ is a
global class of $A_e$; Poitou--Tate \cite[Thm.~I.4.10, p.~57]{Milne2006} gives $\sum_v\langle x_v,\psi_v\rangle_v=0$. At $v\mid\ell$, $x_v\in L_v$ and
$\psi_v\in L_v^\perp$; at $v\in X$ and at the real places $x_v=0$; at the other finite places outside the $u_i$ both are unramified, so the terms
vanish \cite[Thm.~I.2.6, p.~30]{Milne2006}. At $u_i$, $F_{u_i}=E_{w_i}$, $A_e$ and $\mu_{\ell^\nu}$ are trivial for $G_{u_i}$ ($\varphi_i\in G_\nu$), $\tau_i$
is a normalised tame generator over $F$, and $\psi$ is unramified, so \cref{lem:p7t-tame}, applied with the arithmetic Frobenius $\varphi_i^{-1}$
($\hat\psi$ is a homomorphism on $G_\nu\ni\varphi_i$), gives $\langle x_{u_i},\psi_{u_i}\rangle=\epsilon\,\hat\psi(\varphi_i^{-1})\,2z(\tau_i)=-\epsilon\,\hat\psi(\varphi_i)\,2z(\tau_i)$,
with the same sign $\epsilon$ for all $i$; so the sum of these terms vanishes.
\end{proof}

\begin{proposition}[\NumberTag{IW}\enspace Enough Kummer classes]\label{prop:p7t-enough}
Let $X$ be as in \cref{def:p7t-kummer} and $R_e(X)=\{\hat\psi\bmod\ell:\psi\in\tKum_e(X)\}\subseteq\Hom(G_\nu,\mathbb F_\ell)$. Then
$\dim_{\mathbb F_\ell}R_e(X)\ge f+\#X-5$; in particular $\dim R_e(X)\ge\#X+1$ as $f\ge6$.
\end{proposition}
\begin{proof}
Write $A=A_e$, $k=\#X$, $h^0(\cdot)=\len H^0(F,\cdot)$. \emph{The count.} By \cite[Thm.~2.19]{Darmon1995} for $(A,L)$ (argued for any number field, real places included, in the proof of \cref{thm:p7g-greenberg-wiles}):
$\len\tKum_e(X)=\len H^1_L(F,A)-h^0(A)+h^0(A^*)-\sum_v(\len L_v-\len H^0(F_v,A))$. A real place contributes $+\nu$ ($L_v=0$, and $c'$ fixes $A$);
$v\in X$ contributes $+\nu$ ($L_v=0$, $A$ trivial at $v$); $v\mid\ell$ contributes $0$, since $\Gamma_v\cong\cyc^+(D_v)$ is an open subgroup of
$\cyc(G_E)$, hence procyclic with $\ell$-Sylow $\cong\Zl$, so inflation is injective, $\#H^1(\Gamma_v,A)=\#H^0(\Gamma_v,A)=\#H^0(F_v,A)$ and
$H^2(\Gamma_v,\cdot)=0$; unramified places contribute $0$. So $\len\tKum_e(X)=\len H^1_L(F,A)+(f+k)\nu-h^0(A)+h^0(A^*)$.

\emph{Two levels.} If $\nu=1$, $\dim\tKum_e(X)\ge f+k-1$. Let $\nu\ge2$, $A'=A/\ell^{\nu-1}A$, $\pi\colon A\to A'$, and $\iota\colon A'^*\to A^*$ the dual
inclusion, with image $\ell A^*$; let $\operatorname{red}\colon A^*\to A^*/\ell A^*=:A_1^*$. Then $\ker(\operatorname{red}_*|_{\tKum})=\tKum\cap\iota_*H^1(F,A'^*)
=\iota_*(\tKum')$, where $\tKum'$ is the dual Selmer group of $A'$ for $L'=\pi_*L$ (because $\iota_*^{-1}(L_v^\perp)=(\pi_*L_v)^\perp$ by functoriality
of the pairing). Apply \cite[Thm.~2.19]{Darmon1995} to $(A',L')$: $\pi_*$ is onto on $H^1(\Gamma_v,\cdot)$ and on unramified classes, so the local terms
are as before with $\nu-1$, and $\len\tKum'=\len H^1_{L'}(F,A')+(f+k)(\nu-1)-h^0(A')+h^0(A'^*)$. Hence
\[
\dim\operatorname{red}_*(\tKum)\ \ge\ \len\tKum-\len\tKum'\ =\ f+k+\bigl[\len H^1_L(A)-\len H^1_{L'}(A')\bigr]-\bigl[h^0(A)-h^0(A')\bigr]+\bigl[h^0(A^*)-h^0(A'^*)\bigr].
\]
The inclusion $j\colon A'\cong\ell A\hookrightarrow A$ satisfies $j\pi=\ell$, so $j_*(\pi_*L_v)=\ell L_v\subseteq L_v$ and $j_*$ maps $H^1_{L'}(A')$ to
$H^1_L(A)$ with kernel a quotient of $H^0(F,A/\ell A)$, of length $\le1$: the first bracket is $\ge-1$. $H^0(F,A)=A[\ell^{\min(\nu,m_0)}]$ for a fixed
$m_0$, so the second bracket is $\le1$; the third is $\ge0$. So $\dim\operatorname{red}_*(\tKum)\ge f+k-2$.

\emph{Restriction to $G_\nu$.} The kernel of $H^1(F,A_1^*)\to\Hom(G_\nu,A_1^*)$ is $H^1(\Delta,A_1^*)$, $\Delta=\Gal(E(\mu_{\ell^\nu})/F)$, an abelian
group inside $\Z/2\times(\Z/\ell^\nu)^\times$. If $\Delta$ acts nontrivially on $A_1^*$, this is $0$ (a central element acting by $\ne1$ kills
cohomology); otherwise it is $\Hom(\Delta,\mathbb F_\ell)$, of dimension $\le3$. Hence $\dim R_e(X)\ge f+k-5$.
\end{proof}

\subsection{Separation and placement}\label{subsec:p7t-separation}

\begin{lemma}[\NumberTag{LIN}\enspace Nakayama]\label{lem:p7t-nakayama}
If homomorphisms $\psi_1,\dots,\psi_k\colon G\to\Z/\ell^\nu$ have linearly independent reductions modulo $\ell$, then
$(\psi_i)\colon G\to(\Z/\ell^\nu)^k$ is onto.
\end{lemma}
\begin{proof}
The image $H$ maps onto a subspace of $\mathbb F_\ell^k$ on which no nonzero linear form vanishes (independence), i.e.\ onto $\mathbb F_\ell^k$; so
$H+\ell(\Z/\ell^\nu)^k$ is everything, and $H$ is everything by Nakayama's lemma.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Separation]\label{lem:p7t-separate}
Let $\gamma\in G_E$, $u=\cyc(\gamma)$, $0\le e<t'$. Let $\hat\psi_i\colon G_\nu\to\Z/\ell^\nu$ ($i\in I$) be homomorphisms with
$\hat\psi_i(hgh^{-1})=\cyc(h)^{1+d_i}\hat\psi_i(g)$, $0\le d_i<t'$, such that the reductions of those with $d_i=e$ are linearly independent, and $\hat\psi_0$
one more of type $e$ whose reduction is not in their span. Then there is $\sigma\in G_\nu$ with $\hat\psi_i(\sigma)=0$ for all $i$ and
$\hat\psi_0(\sigma)=\prod_{0\le k<t',k\ne e}(u^e-u^k)$.
\end{lemma}
\begin{proof}
By \cref{lem:p7t-nakayama} there is $g\in G_\nu$ with $\hat\psi_0(g)=1$ and $\hat\psi_i(g)=0$ for $d_i=e$. For integers $m_1\equiv u^{-1}$, $m_2\equiv u^k$
modulo $\ell^\nu$, the element $(\gamma g\gamma^{-1})^{m_1}g^{-m_2}\in G_\nu$ has value $(u^{d}-u^k)\hat\psi(g)$ under any $\hat\psi$ of type $d$. Applying
this for every $k\ne e$ in turn multiplies each value by $\prod_{k\ne e}(u^{d}-u^k)$, which is $0$ for $d\ne e$.
\end{proof}

\begin{lemma}[\NumberTag{IW}\enspace Placement]\label{lem:p7t-place}
Let $g,\delta\in\ker\cyc$, $\sigma\in G_\nu$, and $\sigma'=\delta^{\ell^\nu}g\,g^{\cc}\,\sigma\,\sigma^{-\cc}$. Then $\sigma'\in G_\nu$; every homomorphism
$\hat\psi$ as in \cref{lem:p7t-kummertype} has $\hat\psi(\sigma')=2\hat\psi(\sigma)$; and every even class $z$ (any exponent) has $z(\sigma')=2z(g)$.
\end{lemma}
\begin{proof}
$\hat\psi$ and $z|_{G_\nu}$ are homomorphisms on $G_\nu$ (which acts trivially on the coefficients), $\ell^\nu$ kills their values, $\hat\psi$ is odd
and $z$ is even under $g\mapsto g^{\cc}$: $\hat\psi(\sigma')=0+\hat\psi(g)-\hat\psi(g)+\hat\psi(\sigma)+\hat\psi(\sigma)$ and
$z(\sigma')=0+z(g)+z(g)+z(\sigma)-z(\sigma)$.
\end{proof}

\begin{lemma}[\NumberTag{IW}\,\NumberTag{GAL}\enspace Test points]\label{lem:p7t-testpoints}
Let $g_0$ generate $G_E$ modulo $\ker\cyc$. There is a finite set $s\subseteq\ker\cyc$ such that for every $\cO$, $\nu$ and $e\ge0$ a cocycle
$G_E\to(\cO/\ell^\nu)(-e)$ unramified outside $\ell$ vanishing at $g_0$ and on $s$ is zero; if $\NE\le y$ and $\ell\le y^2$, then $\#s\le y^{20}$.
\end{lemma}
\begin{proof}
Let $P$ be the set of \cref{prop:p7o-small} (its construction gives a finite set for every $\ell$, of size $\le y^{20}$ under the stated
conditions). Each $p\in P$ is $p=h_pq_p$ with $h_p\in\ker\cyc$ and $q_p$ in the closed subgroup generated by $g_0$. A cocycle $z$ with $z(g_0)=0$
vanishes on that subgroup (by the cocycle rule and continuity), so $z(p)=z(h_p)+h_pz(q_p)=z(h_p)$. Take $s=\{h_p\}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:p7t-even-precise}}{the theorem}}\label{subsec:p7t-even-proof}
Let $s$ be as in \cref{lem:p7t-testpoints}, totally ordered in some way, $J=\{1,\dots,t'-1\}\times s$ with the lexicographic order and
$\tty(e,g)=e$. Fix $\nu\ge1$ and put $\gamma=g_0^{-1}$, $u=\cyc(\gamma)$, $\Pi_e=\prod_{k<t',k\ne e}(u^e-u^k)$. We choose, by induction along $J$,
entries $(w_j,B_j,\varphi_j,\tau_j,\psi_j)$ with $\psi_j\in\tKum_{\tty(j)}(X_j)$, $X_j$ the primes of $F$ below the earlier $w_i$ with
$\tty(i)=\tty(j)$, such that:
(I1) for each exponent, the reductions of the $\hat\psi_i$ of that exponent are linearly independent;
(I2) $\hat\psi_i(\varphi_k)=0$ for $i<k$;
(I3) $\hat\psi_j(\varphi_j)=2\Pi_{\tty(j)}$;
(I4) $z(\varphi_j)=2z(g)$ for $j=(e,g)$ and every even class $z$ of exponent $e$ unramified outside $\ell$;
(I5) the data are $\nu$-split, lie in $\mathcal W$, and lie above distinct primes of $F$.

\emph{Step $j=(e,g)$.} By \cref{prop:p7t-enough}, $\dim R_e(X_j)\ge\#X_j+1$, which exceeds the number of earlier entries of exponent $e$; choose
$\psi_j\in\tKum_e(X_j)$ whose reduction is not in the span of theirs. By \cref{lem:p7t-separate} there is $\sigma\in G_\nu$ with $\hat\psi_i(\sigma)=0$ for
all $i<j$ and $\hat\psi_j(\sigma)=\Pi_e$. Put $g'=g\,g^{\cc}\sigma\sigma^{-\cc}$ and choose $\delta$ for $(\nu,g')$ by the hypothesis on $\mathcal W$. By
\cref{lem:p7t-place}, at $\sigma'=\delta^{\ell^\nu}g'\in G_\nu$ the $\hat\psi_i$ ($i<j$) vanish, $\hat\psi_j$ equals $2\Pi_e$, and the even classes of
exponent $e$ unramified outside $\ell$ take twice their value at $g$. These finitely many functions (the even classes with coefficients $\Z/\ell^\nu$
form a finite set; general $\cO$ reduces to them by linear forms) are locally constant, so they have these values on an open $V\ni\sigma'$,
$V\subseteq G_\nu$. By the hypothesis on $\mathcal W$ and Chebotarev, there is a datum $(w_j,B_j,\varphi_j)\in\mathcal W$ with $\varphi_j\in V$, $w_j$ of
prime norm, not above $\ell$, and below a prime of $F$ different from the earlier ones; let $\tau_j$ be a normalised tame generator at $B_j$. Then
(I1)--(I5) hold.

\emph{Verification.} (Tr1) is (I5). (Tr2): for $k\ne e$, $u^e-u^k=\pm u^{\min(e,k)}(u^{|e-k|}-1)$ with $0<|e-k|<t'$ divides $\ell^{h_0}$, so $\Pi_e\mid\ell^{(t'-1)h_0}$;
and $4\mid\ell^{h_0}$ when $\ell=2$ and $t'\ge2$ (as $4\mid u-1\mid2^{h_0}$), so $4(u^e-1)^2\mid\ell^{3h_0}$. Both divide $\ell^{yh_0}$ as $t'+2\le y$.
(Tr3): $s\subseteq\ker\cyc$; (a) is \cref{lem:p7t-testpoints}, (b) is (I4). If $h_0=0$ the count is trivial; otherwise $\ell\le y^2$ and $\NE\le y$, so
$\#s\le y^{20}$ and $(\#J+\#s+1)yh_0=(t'\#s+1)yh_0\le y^{22}h_0$. (Tr4): let $j=(e,g)$ and $z$ as in (Tr4). For $i<j$ with $\tty(i)=e$, $z$ vanishes
at $\tau_i,\varphi_i$, hence on $G_{w_i}$ (on which it is a homomorphism through the tame pro-$\ell$ quotient), and on $G_{\bar w_i}$ by evenness; for
$i<j$, $z(\tau_i)=0$ and $z(\tau_i^{-\cc})=-z(\tau_i)=0$, so $z$ is unramified at $w_i,\bar w_i$. Apply \cref{lem:p7t-reciprocity} to $\psi_j$ and the data
$i$ with $u_i\notin X_j$: the terms with $i<j$ vanish as $z(\tau_i)=0$, those with $i>j$ by (I2), and the term $i=j$ is $2\Pi_e\cdot2z(\tau_j)$. So
$4\Pi_ez(\tau_j)=0$; since $4\Pi_e\mid\ell^{t'h_0}\mid\ell^{yh_0}$ (when $\ell=2$, $4\mid\ell^{h_0}$), $\ell^{yh_0}z(\tau_j)=0$.
\qed

\begin{remark}[$\ell=2$]
The factors $2$ and $4$ are kept: $2z^+$ in \cref{lem:p7t-evenF} (the local condition above $2$ over $\Ep$), $z(\varphi_j)=2z(g)$ in (Tr3), $4\Pi_e$ in (Tr4) and
$4(u^e-1)^2$ in (Tr2). They are paid by $h_0\ge2$, which holds when $\ell=2$ and $t'\ge2$ because $\cyc(G_E)\subseteq1+4\Z_2$. The parity split
$z\mapsto z\pm z\circ\cc$ is never divided by $2$ (\cref{lem:p7t-even-to-odd}). For $\ell=2$ the real places of $\Ep$ have nonzero cohomology; they are
handled by $L_v=0$ for $A_e$ and the vanishing of $z^+$ at complex conjugations (\cref{lem:p7t-evenF}).
\end{remark}

\begin{lemma}[\NumberTag{GAL}\,\NumberTag{IW}\enspace Bloch--Kato cocycles of Tate twists]\label{lem:p7t-loc-vs-f}
Let $0\le e<t$, $\nu\ge1$, $w\mid\ell$. Every cocycle $c\colon G_{E_w}\to(\cO/\ell^\nu)(-e)$ whose class lies in the propagated Bloch--Kato
subgroup (the image of $\Hf(E_w,\cO(-e))$, \cref{def:p7-selmer}) vanishes on $G_{E_w}\cap\ker\cyc$ if $e\ge1$, and on $I_w$ if $e=0$.
Consequently, with the notation of \cref{sec:p7-ribet}, $Z\cap Z^1_f\subseteq Z\cap Z_{\rm loc}$ and
$\len(Z/Z\cap Z_{\rm loc})\le\len(Z/Z\cap Z^1_f)$, so the triangle cost of \cref{cor:p7t-triangle-cost} implies the form used in
\cref{sec:p7-ribet}.
\end{lemma}
\begin{proof}
Coboundaries $g\mapsto(\cyc(g)^{-e}-1)b$ vanish on $\ker\cyc$ (and are $0$ for $e=0$), so it suffices to treat a reduction
$\bar c$ of a cocycle $c\colon G_{E_w}\to\cO(-e)$ whose class lies in $\Hf(E_w,\cO(-e))$. If $e=0$, $\Hf(E_w,\Ql)=H^1_{\rm ur}$
\cite[Example~3.9, p.~359]{BlochKato1990} (for $r=0$ the classes of $H^1_f(E_w,\Q_\ell)$ are the unramified homomorphisms; Bloch and Kato
state this case without proof, and we argue as follows. By \cite[Cor.~3.8.4, p.~355]{BlochKato1990}, $\dim_{\Q_\ell}\Hf(E_w,\Q_\ell)=0+1=1$,
and the unramified homomorphisms form a line, so it suffices that an unramified $\phi\colon G_{E_w}\to\Z_\ell$ lies in $\Hf$. Let $\bar k$
be the residue field of $\overline{E}_w$, $F$ a lift of Frobenius and $a=\phi(F)$. As $\bar k$ is algebraically closed, $x\mapsto F(x)-x$
is onto $W(\bar k)$ (Artin--Schreier modulo $\ell$ and $\ell$-adic completeness); pick $y\in W(\bar k)$ with $F(y)-y=a$. The continuous
cocycles $g\mapsto g(y)-y$ and $\phi$ both factor through $\Gal(E_w^{\rm ur}/E_w)$ and agree on $F$, which topologically generates it, so
$\phi(g)=g(y)-y$ for all $g$. As $W(\bar k)[1/\ell]\subset\gBcris$ \cite[Lemme~5.1.3~i), p.~155, proof p.~156]{Fontaine1994} (applied to
the completion of $E_w^{\rm ur}$, which has the same $\gBcris$, loc.\ cit.\ 5.1.5), $\phi$ is killed in $H^1(E_w,\gBcris)$, i.e.
$\phi\in\Hf$. $K$ is a finite sum of copies of $\Q_\ell$ as a representation, so the same holds for $\Hf(E_w,K)$), so (as $\cO$ is torsion-free and $c$ is a homomorphism) $c$ vanishes on $I_w$. If $e\ge1$,
$\Hf(E_w,K(-e))=0$ by the dimension formula \cref{thm:p7g-bloch-kato}(b) ($K(-e)$ is crystalline: $t^{e}\otimes1$ spans $(\gBcris\otimes K(-e))^{G_{E_w}}$): $H^0(E_w,K(-e))=0$ as $\cyc^{-e}$ has infinite image on
$G_{E_w}$, and $\gDdR/\mathrm{Fil}^0=0$ as $\cyc^{-e}$ has Hodge--Tate weight $e\ge1$ at every embedding, none negative (for $K$ not containing the
images of all embeddings of $E_w$, pass to a finite extension $K'$: $\Hf(E_w,K'(-e))=\Hf(E_w,K(-e))\otimes_KK'$, since $K'$ is a finite free
$K$-module with trivial action and both cohomology groups in (a) commute with $\otimes_KK'$). So $\Hf(E_w,\cO(-e))$, the inverse image of $0$,
is the torsion of $H^1(E_w,\cO(-e))$, and the class of $c$ is torsion: $\ell^kc=(\cyc^{-e}-1)b$ for some $k$ and $b\in\cO$. On
$G_{E_w}\cap\ker\cyc$ the right side vanishes, hence $\ell^kc(g)=0$ in the torsion-free $\cO$, so $c(g)=0$ and $\bar c(g)=0$.
\end{proof}
\providecommand{\oU}{\Upsilon}
\providecommand{\oUs}{\Upsilon^{*}}
\providecommand{\oA}{A}
\providecommand{\ofd}{\mathrm d}
\providecommand{\oC}{\mathcal C}
\providecommand{\oK}{\mathcal K}
\providecommand{\oH}{H}
\providecommand{\oom}{\omega}
\providecommand{\olen}{\operatorname{len}}

\section{Odd classes: one integer for all primes}\label{sec:p7-odd}

\subsection*{What is proved}
\Cref{thm:p7-odd}: one positive integer $X\le2^{4(\NE+t+3)^{27}}h_E$ bounds, through its $\ell$-adic valuation, the length
of the module $\Shaodd_{e,\nu}(\cO)$ of odd cocycles of the Tate twists $(\cO/\ell^\nu)(-e)$, $0\le e<t$, for every prime
$\ell$, including $\ell=2$. We prove it in the explicit form \cref{thm:p7o-odd-precise}.

\subsection*{Why it is needed}
In Ribet's method (\cref{sec:p7-ribet}) the extensions between the characters $\cyc^{-e}$ of the string are split by
complex conjugation into even and odd cocycles. The even ones are cut down by Taylor--Wiles places
(\cref{thm:p7-even}), at the price of passing to odd cocycles (\cref{thm:p7-even}, last sentence). The odd ones must be
\emph{bounded}, and the bound enters the clearing bound through the term $t\,v_\ell(X)$ of $e_\ell$
(\cref{subsec:p7-ledger}). What matters for the budget is that \emph{one} integer serves at all primes: then
$\sum_\ell t\,v_\ell(X)\log\ell\le t\log X$, a fixed power of $x$. In the reading of the proof through three mechanisms
this section belongs to \emph{cost control}; it is one of the negligible terms of the budget.

\subsection*{What it depends on}
Class field theory over $\Q$, over cyclotomic fields and over $E$ (reciprocity law, Hilbert class field, Chebotarev),
Kummer theory, elementary facts on Gauss sums and Bernoulli numbers, the functional equation of Dirichlet
$L$-functions, Minkowski's bound. Nothing from the other sections of this Part; from Part~II only that $E$ is a CM field
contained in $\Q(\mu_{\NE})$ (Lemma~\xlab{lem:field}(a)) (and $\log h_E\le x^{30}$, used only in \cref{sec:p7-assembly}).

\subsection*{The main idea}
For $e=0$ the module is $\Hom(\mathrm{Cl}_E,\cO/\ell^\nu)$. For $e\ge1$ an odd cocycle over $E$ is pushed to $\Q$ and
split into components indexed by Dirichlet characters $\psi$ modulo $N=\NE$ (\cref{subsec:p7o-components}); only the
components of odd parity matter, at the cost of a factor $4\varphi(N)$. Each odd component is
\begin{enumerate}[label=(\roman*)]
\item \emph{killed} by $2X_e^2$, where $X_e$ is a nonzero integer, independent of $\ell$, divisible by all the twisted
Bernoulli numbers $L(-e,\psi)$ of the right parity (Voronoi's congruence, \cref{subsec:p7o-voronoi}); the annihilation is a
Stickelberger argument with Jacobi sums of Gauss sums and Artin reciprocity (\cref{subsec:p7o-annihilation}); and
\item \emph{detected} by few Galois elements: by $v_\ell(X_e)+1$ elements if $\ell$ is large, through Kolyvagin's Euler
system of Gauss sums (\cref{subsec:p7o-kolyvagin}); by at most $(N+t+3)^{20}$ elements if $\ell$ is small (including
$\ell=2$), by a crude count in a ray class group (\cref{subsec:p7o-small}).
\end{enumerate}
A module killed by $Y$ and detected by $k$ points has length at most $k\,v_\ell(Y)$. Mazur--Wiles is not used.

\subsection*{Where it is used}
In \cref{thm:p7-even} (through the odd part of a cocycle), in \cref{thm:p7-ribet} (the term $t\,v_\ell(X)$ of $e_\ell$)
and in \cref{sec:p7-assembly} (\cref{lem:p7-sizes}(c)).

\subsection*{Relation to the formal proof and to the literature}
The argument is that of the formal proof, reorganised.
Kolyvagin's derivative classes are classical, but the published statements we know do not cover what is needed:
Coates--Sinnott \cite[Thm.~2, p.~150]{CoatesSinnott1974} proves annihilation of $\ell$-primary $K$-groups by
Stickelberger elements at negative integers for odd $\ell$ (not a length bound); Rubin's Euler system bound
\cite[Thm.~III.4.6, p.~43]{Rubin2000} is for $e=0$ and $\ell>2$ and gives orders of minus parts of class groups, not a
uniform integer; Kolyvagin's system of Gauss sums (\cite{Kolyvagin1990}; exposition \cite[\S\S1--4, Thm.~4.3, p.~321]{Rubin1991}, for
$\Q(\mu_p)$, $p>2$, odd characters $\chi\ne\omega$) is untwisted. We cite these
for the method only and give complete proofs of the twisted, finite-level, uniform statement; the classical inputs that
are cited are the ones listed under ``What it depends on''.

\subsection{The modules and the precise statement}\label{subsec:p7o-statement}

Throughout, $E$ is a CM field, $N\ge1$ an integer with $E\subset\Q(\mu_N)$ (then $N\ge3$), $\cc\in G_\Q$ a fixed complex
conjugation and $g^{\cc}=\cc g\cc^{-1}$. Since $E/\Q$ is abelian, $G_E$ is normal in $G_\Q$ and stable under $g\mapsto g^{\cc}$.
For $m\ge1$ let $\oom_m\colon G_\Q\to(\Z/m)^\times$ be the cyclotomic character modulo $m$ and $\oH_m=\ker\oom_m=G_{\Q(\mu_m)}$;
thus $\oH_N\subset G_E$. We write $\oA_\nu=\cO/\ell^\nu\cO$; $\cyc$ is the $\ell$-adic cyclotomic character. Lengths are
normalised by $\olen(\cO/\ell\cO)=1$, so that $\olen\oA_\nu[Y]=\min(\nu,v_\ell(Y))\le v_\ell(Y)$ for an integer $Y\ge1$.
A \emph{place} of $\overline\Q$ is a place of the algebraic closure; $G_v\supset I_v$ are its decomposition and inertia groups in
$G_\Q$, and their intersections with $G_E$ are those of $G_E$. A function on a profinite group is \emph{continuous} if it is
locally constant.

\begin{definition}[Odd classes; precise form of \cref{def:p7-oddeven}]\label{def:p7o-sha}
Let $\ell$ be a prime, $\cO$ a coefficient ring, $e\ge0$, $\nu\ge1$. For $e\ge1$, $\Shaodd_{e,\nu}(\cO)$ is the $\cO$-module of
continuous maps $z\colon G_E\to\oA_\nu$ such that
\begin{enumerate}[label=(\alph*)]
\item $z(gh)=z(g)+\cyc(g)^{-e}z(h)$ for $g,h\in G_E$ (a cocycle for $\oA_\nu(-e)$; \emph{not} taken modulo coboundaries);
\item $z$ vanishes on $I_v\cap G_E$ for every place $v$ of $\overline\Q$ not above $\ell$;
\item $z$ vanishes on $G_v\cap G_E\cap\ker\cyc$ for every place $v$ of $\overline\Q$ above $\ell$;
\item $z(g^{\cc})=-z(g)$ for all $g\in G_E$.
\end{enumerate}
For $e=0$, $\Shaodd_{0,\nu}(\cO)$ is the module of continuous homomorphisms $G_E\to\oA_\nu$ vanishing on $I_v\cap G_E$ for
every place $v$ (no parity condition).
\end{definition}

\begin{remark}[Cocycles, classes, and the interfaces]\label{rem:p7o-interface}
(1) A coboundary $b(g)=(\cyc(g)^{-e}-1)a$ satisfies $b(g^{\cc})=b(g)$, because $\cyc(g^{\cc})=\cyc(g)$. Hence an odd
coboundary is killed by $2$, and for $\ell$ odd $\Shaodd_{e,\nu}(\cO)$ injects into $H^1(G_E,\oA_\nu(-e))$; we never use
this. The module of \cref{def:p7o-sha} is exactly the one of the formal proof, which is ``modelled on'' the odd part
of $\Sha^1$; no comparison with $\Sha^1$ is made or needed.
(2) This is the module consumed by \cref{thm:p7-even}: there, for a cocycle $z$ with the local conditions (b), (c), the map
$z\mapsto z\circ(g\mapsto g^{\cc})-z$ lands in $\Shaodd_{e,\nu}(\cO)$; for $e=0$ the cocycles there are homomorphisms and land in
$\Shaodd_{0,\nu}$ directly. It is also the module of the term $t\,v_\ell(X)$ of $e_\ell$, which bounds $\len\Shaodd_{e,\nu}$ by
$v_\ell(X)$ for each of the $t$ exponents $0\le e<t$.
(3) The formal proof measures length normalised by the uniformiser against $v_\cO(X)$; dividing both by the ramification index of
$\cO/\Z_\ell$ gives the normalisation used here.
(4) In the formal proof the integer $N$ is $q_1d$, a multiple of the conductor of $E$. Everything
below holds for any $N$ with $E\subset\Q(\mu_N)$; taking $N=\NE$ gives \cref{thm:p7-odd} as stated.
\end{remark}

\begin{theorem}[\NumberTag{IW}\,\NumberTag{ALG}\enspace C5.7, explicit form]\label{thm:p7o-odd-precise}
Let $E$ be a CM field contained in $\Q(\mu_N)$, $t\ge1$, $y=N+t+3$. For each $1\le e<t$ there is an integer
$1\le X_e\le2^{(N+e+3)^6}$, depending only on $N$ and $e$, with the following property. Put $Y_e=16\varphi(N)X_e^2$ and
\[
X=h_E\prod_{0<e<t}Y_e^{\,y^{20}}.
\]
Then $1\le X\le2^{4y^{27}}h_E$, and for every prime $\ell$, every coefficient ring $\cO$ containing the roots of unity of
order $\exp((\Z/N)^\times)$, every $0\le e<t$ and every $\nu\ge1$, $\olen\Shaodd_{e,\nu}(\cO)\le v_\ell(X)$. More precisely,
$\olen\Shaodd_{0,\nu}(\cO)\le v_\ell(h_E)$ and $\olen\Shaodd_{e,\nu}(\cO)\le y^{20}v_\ell(Y_e)$ for $e\ge1$.
\end{theorem}
\Cref{thm:p7-odd} is the case $N=\NE$. The proof occupies the rest of the section and is completed in
\cref{subsec:p7o-proof}.

\subsection{Two elementary lemmas}

\begin{lemma}[\NumberTag{ABS}\enspace Length from an annihilator and detecting points]\label{lem:p7o-length}
Let $\mathcal Z$ be an $\cO$-module of maps from a set $G$ to $\oA_\nu$, $Y\ge1$ an integer with $Y\mathcal Z=0$, and
$g_1,\dots,g_k\in G$ such that the only $z\in\mathcal Z$ with $z(g_1)=\dots=z(g_k)=0$ is $0$. Then
$\olen\mathcal Z\le k\,v_\ell(Y)$.
\end{lemma}
\begin{proof}
$z\mapsto(z(g_i))_i$ embeds $\mathcal Z$ into $\oA_\nu[Y]^k$, of length $k\min(\nu,v_\ell(Y))$.
\end{proof}

\begin{lemma}[\NumberTag{IW}\enspace Sah's lemma for cocycles]\label{lem:p7o-sah}
Let $\Gamma$ be a group, $\chi\colon\Gamma\to\cO^\times$ a character, $M$ an $\cO$-module and $z\colon\Gamma\to M$ a cocycle,
$z(gh)=z(g)+\chi(g)z(h)$. \textup{(a)} The set $\{g:z(g)=0\}$ is a subgroup. \textup{(b)} If $z(g^{-1}\delta^{-1}g\delta)=0$
then $(\chi(\delta)-1)z(g)=(\chi(g)-1)z(\delta)$. \textup{(c)} If $\Delta\subset\Gamma$ is a normal subgroup containing the
commutator subgroup, $z|_\Delta=0$ and $z(\gamma)=0$ for some $\gamma$, then $(\chi(\gamma)-1)z=0$.
\textup{(d)} If $\sigma\in\Gamma$ and $\chi(\sigma)$ acts trivially on $z(\Gamma)$ then
$z(\rho^{-1}\sigma\rho)=\chi(\rho)^{-1}z(\sigma)$ for all $\rho$.
\end{lemma}
\begin{proof}
(a) $z(1)=0$ and $z(g^{-1})=-\chi(g)^{-1}z(g)$. (b) Expand $z(g\delta)=z(\delta g\cdot g^{-1}\delta^{-1}g\delta)$ with the
cocycle rule: $z(g)+\chi(g)z(\delta)=z(\delta)+\chi(\delta)z(g)$. (c) Apply (b) with $\delta=\gamma$. (d) Expand
$z(\rho^{-1}\sigma\rho)=z(\rho^{-1})+\chi(\rho)^{-1}(z(\sigma)+\chi(\sigma)z(\rho))$ and use
$z(\rho^{-1})=-\chi(\rho)^{-1}z(\rho)$.
\end{proof}

\subsection{The case \texorpdfstring{$e=0$}{e=0}}

\begin{proposition}[\NumberTag{IW}]\label{prop:p7o-e0}
$\olen\Shaodd_{0,\nu}(\cO)\le v_\ell(h_E)$ for every prime $\ell$ (including $\ell=2$), every $\cO$ and every $\nu$.
\end{proposition}
\begin{proof}
A continuous homomorphism $G_E\to\oA_\nu$ vanishing on all inertia groups factors through the Galois group of an abelian
extension of $E$ unramified at all finite places; since $E$ is totally complex there is no condition at the infinite
places, so this extension lies in the Hilbert class field $H_E$ and $\Gal(H_E/E)\cong\mathrm{Cl}_E$
\cite[Ch.~VI, Props.~(6.8), (6.9), p.~399; proof pp.~399--400]{Neukirch1999} (the big and small Hilbert class fields coincide, $E$ having no real places). Hence
$\Shaodd_{0,\nu}(\cO)\cong\Hom(\mathrm{Cl}_E,\oA_\nu)$. Writing $\mathrm{Cl}_E\cong\bigoplus_i\Z/n_i$, this is
$\bigoplus_i\oA_\nu[n_i]$, of length $\le\sum_iv_\ell(n_i)=v_\ell(h_E)$.
\end{proof}
The absence of real places is what makes this, and \cref{prop:p7o-small} below, work for $\ell=2$.

\subsection{Character components}\label{subsec:p7o-components}

Fix $e\ge1$. Assume that $\cO$ contains the roots of unity of order $\exp((\Z/N)^\times)$, so that the $\varphi(N)$
Dirichlet characters $\psi$ modulo $N$ take values in $\cO$ (extended by $0$ on non-units). For such $\psi$ put
\[
\oU_\psi=\cyc^e\cdot(\psi\circ\oom_N),\qquad \oUs_\psi=\cyc\cdot\oU_\psi=\cyc^{e+1}(\psi\circ\oom_N)\colon G_\Q\to\cO^\times .
\]
Since $\cyc(\cc)=-1$ and $\oom_N(\cc)=-1$, $\oU_\psi(\cc)=(-1)^e\psi(-1)=\pm1$; call $\psi$ \emph{odd for $e$} if
$\oU_\psi(\cc)=-1$, i.e.\ $\psi(-1)=-(-1)^e$.
On an element $x$ of an $\cO$-module with $mx=0$, $m\ge1$, a $g\in G_\Q$ with $\oom_{Nm}(g)=u$ acts through $\oU_\psi$ by the
scalar $u^e\psi(u)$ (and through $\oUs_\psi$ by $u^{e+1}\psi(u)$), since $\cyc(g)\equiv u$ modulo the $\ell$-part of $m$.
In particular $\oU_\psi$ and $\oUs_\psi$ act trivially on $m$-torsion through $\oH_{Nm}$.

\begin{definition}[Components]\label{def:p7o-component}
$\oC_\psi=\oC_{e,\psi,\nu}$ is the $\cO$-module of continuous cocycles $z\colon G_\Q\to\oA_\nu$ for $\oU_\psi^{-1}$,
$z(gh)=z(g)+\oU_\psi(g)^{-1}z(h)$, such that $z(\cc)=0$ and $z(g)=0$ for every $g\in\oH_N$ that lies in $I_v$ for a place
$v\nmid\ell$ or in $G_v\cap\ker\cyc$ for a place $v\mid\ell$.
\end{definition}

\begin{proposition}[\NumberTag{GAL}\,\NumberTag{IW}\enspace Splitting by characters]\label{prop:p7o-split}
For $u\in G_\Q$ and $g\in G_\Q$ put $\beta(u,g)=u\,(\cc g\cc^{-1}g^{-1})\,u^{-1}\in\oH_N$. For $x\in\Shaodd_{e,\nu}(\cO)$ and
each $\psi$ define
\[
z_\psi(g)=\sum_{t\in(\Z/N)^\times}\oU_\psi(\sigma_t)\,x(\beta(\sigma_t,g))\qquad(g\in G_\Q),
\]
where $\sigma_t\in G_\Q$ is any element with $\oom_N(\sigma_t)=t$. Then: \textup{(i)} $z_\psi$ does not depend on the choice of
the $\sigma_t$ and $z_\psi\in\oC_\psi$; \textup{(ii)} if $z_\psi=0$ for every $\psi$ odd for $e$, then $4\varphi(N)x=0$.
Consequently, if an integer $Y$ kills $\oC_\psi$ for every odd $\psi$, then $4\varphi(N)Y$ kills $\Shaodd_{e,\nu}(\cO)$.
\end{proposition}
\begin{proof}
Since $\oom_N$ and $\cyc$ are abelian, $\cc g\cc^{-1}g^{-1}\in\oH_N\subset G_E$ and $\cyc(\beta(u,g))=1$. By (a) of
\cref{def:p7o-sha}, $x(hk)=x(h)+x(k)$ whenever $h,k\in G_E$ and $\cyc(h)=1$.

\emph{Independence of $\sigma_t$.} Let $h\in\oH_N$ and $k=\beta(v,g)$. By \cref{lem:p7o-sah}(d) for the cocycle $x$ on
$G_E$ (with $\cyc(k)=1$), $x(hkh^{-1})=\cyc(h)^{-e}x(k)$; hence $\oU_\psi(hv)x(\beta(hv,g))=\oU_\psi(h)\cyc(h)^{-e}\oU_\psi(v)x(k)
=\oU_\psi(v)x(k)$, because $\psi(\oom_N(h))=1$. So the summand depends only on $\oH_Nv$.

\emph{Cocycle rule.} $\cc gk\cc^{-1}(gk)^{-1}=(\cc g\cc^{-1}g^{-1})\cdot g(\cc k\cc^{-1}k^{-1})g^{-1}$, so
$\beta(u,gk)=\beta(u,g)\beta(ug,k)$ and, $\cyc$ being trivial on $\beta(u,g)$, $x(\beta(u,gk))=x(\beta(u,g))+x(\beta(ug,k))$.
Multiplying by $\oU_\psi(u)=\oU_\psi(g)^{-1}\oU_\psi(ug)$ and summing over $u$ in a system of representatives of
$\oH_N\backslash G_\Q$ (which $u\mapsto ug$ permutes) gives $z_\psi(gk)=z_\psi(g)+\oU_\psi(g)^{-1}z_\psi(k)$. Continuity is clear.

\emph{Local conditions.} $\beta(u,\cc)=1$, so $z_\psi(\cc)=0$. Let $g\in\oH_N$ lie in $I_v$ ($v\nmid\ell$) or in
$G_v\cap\ker\cyc$ ($v\mid\ell$). Then $\beta(u,g)\cdot ugu^{-1}=(u\cc)g(u\cc)^{-1}$, and both $ugu^{-1}$ and $(u\cc)g(u\cc)^{-1}$
lie in $G_E$ and in an inertia group at a place not above $\ell$, resp.\ in $G_{v'}\cap\ker\cyc$ for a place $v'\mid\ell$;
so $x$ vanishes on both by (b), (c) of \cref{def:p7o-sha}, and, as $\cyc(\beta(u,g))=1$,
$x(\beta(u,g))=x((u\cc)g(u\cc)^{-1})-x(ugu^{-1})=0$. Hence $z_\psi(g)=0$.

\emph{Sum over $\psi$.} Take $\sigma_1=1$. By orthogonality ($\cO$ is a domain containing the values of all $\varphi(N)$
characters), $\sum_\psi\psi(t)=\varphi(N)\delta_{t,1}$, and $\cyc^e(\sigma_t)$ does not depend on $\psi$; hence for $h\in G_E$,
using (a) and (d) of \cref{def:p7o-sha},
\[
\textstyle\sum_\psi z_\psi(h)=\varphi(N)\,x(\cc h\cc^{-1}h^{-1})=\varphi(N)\bigl(x(h^{\cc})-x(h)\bigr)=-2\varphi(N)x(h).
\]
\emph{Parity.} For any $z\in\oC_\psi$, $z(\cc h\cc^{-1})=\oU_\psi(\cc)z(h)$ (expand with the cocycle rule and
$z(\cc)=0$, $\cc^2=1$). If $z_\psi=0$ for all odd $\psi$, then $\sum_\psi z_\psi(h^{\cc})=\sum_\psi z_\psi(h)$, i.e.\
$-2\varphi(N)x(h^{\cc})=-2\varphi(N)x(h)$, i.e.\ $4\varphi(N)x(h)=0$ by (d).

\emph{Consequence.} $x\mapsto z_\psi$ is $\cO$-linear; if $Y$ kills every odd $\oC_\psi$ then all odd components of $Yx$
vanish, so $4\varphi(N)Yx=0$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Local behaviour of components]\label{lem:p7o-comp-local}
Let $z\in\oC_\psi$ with $mz=0$ ($m\ge1$). \textup{(a)} $z$ restricted to $\oH_{Nm}$ is a homomorphism, vanishing on
$\oH_{Nm}\cap I_v$ for $v\nmid\ell$. \textup{(b)} If $a\equiv1\bmod N$ and $\ell\nmid a$, then $(a^e-1)z(g)=0$ for all
$g\in\oH_{Nm}\cap G_v$, $v\mid\ell$. \textup{(c)} For $\rho\in G_\Q$ and $\sigma\in\oH_{Nm}$,
$z(\rho^{-1}\sigma\rho)=u^e\psi(u)\,z(\sigma)$ with $u=\oom_{Nm}(\rho)$. \textup{(d)} If $\oU_\psi(\cc)=-1$, $2\in\cO^\times$ and
$z\ne0$, then $z$ does not vanish identically on $\oH_f$, for any $f\ge1$.
\end{lemma}
\begin{proof}
(a) $\oU_\psi^{-1}$ is trivial on $m$-torsion over $\oH_{Nm}$. (b) Local class field theory gives $\delta\in I_v$ with
$\cyc(\delta)=a$ (the cyclotomic character maps inertia at $\ell$ onto $\Z_\ell^\times$). Then $\delta$ acts trivially on the
prime-to-$\ell$ roots of unity and on $\mu_{\ell^{v_\ell(N)}}$ by $a\equiv1$, so $\delta\in\oH_N$ and $\oU_\psi(\delta)=a^e$. The
commutator of $\delta^{-1}$ and $g$ lies in $\oH_N\cap G_v\cap\ker\cyc$, where $z$ vanishes; \cref{lem:p7o-sah}(b) gives
$(a^e-1)z(g)=(\oU_\psi(g)^{-1}-1)z(\delta^{-1})=0$ since $g\in\oH_{Nm}$. (c) \cref{lem:p7o-sah}(d) with $\chi=\oU_\psi^{-1}$.
(d) $z(\cc)=0$ and $\oU_\psi(\cc)^{-1}-1=-2$; apply \cref{lem:p7o-sah}(c) with $\Delta=\oH_f$ and $\gamma=\cc$.
\end{proof}

\subsection{A small integer in all Stickelberger ideals (Voronoi)}\label{subsec:p7o-voronoi}

Fix $e\ge1$. For $b\in\Z$ let $\beta(b)=(e+2)!\,N^{e+1}B_{e+1}(b/N)$, where $B_{e+1}$ is the Bernoulli polynomial. This is not a function of
$b\bmod N$ ($\beta(b+N)-\beta(b)=(e+2)!(e+1)Nb^e$); throughout, a sum or a function ``over $b\bmod N$'' means over the representatives $0\le b<N$
(the sum over $1\le b\le N$ is the same, as $\beta(0)=\beta(N)$). For an
integer $a$ and $x\in\Q/\Z$ with representative $\langle x\rangle\in[0,1)$ put
$\ofd_a(x)=\lfloor a\langle x\rangle\rfloor-\lfloor a\langle-x\rangle\rfloor$. For $m\ge1$ and a character $\psi$ mod $N$ put
$T_a(m)=\sum_{0\le t<Nm}\lfloor at/(Nm)\rfloor\,t^e\psi(t)$.

\begin{lemma}[\NumberTag{ABS}\enspace Power sums and Voronoi's congruence]\label{lem:p7o-voronoi}
\textup{(a)} $\beta(b)\in\Z$, and $(e+2)!\sum_{0\le i<m}(b+iN)^{e+1}\equiv m\,\beta(b)\pmod{m^2}$ for all $b\in\Z$, $m\ge1$.
\textup{(b)} Let $R$ be a commutative ring without additive torsion, $\chi$ a character mod $N$ with values in $R$, $m\ge1$, and
$a\equiv1\bmod N$ prime to $m$. Then, in $R$,
\[
(e+2)!\,(e+1)\,N\,a^e\,T_a(m)\equiv(a^{e+1}-1)\sum_{b\bmod N}\chi(b)\beta(b)\pmod{m},
\]
with $T_a(m)$ formed with $\chi$.
\end{lemma}
\begin{proof}
(a) Let $p(X)=(e+1)!\,N^{e+2}\bigl(B_{e+2}(X/N)-B_{e+2}\bigr)$. Its coefficient of $X^{k+1}$ is
$(e+1)!\binom{e+2}{k+1}N^{j}B_j$ with $j+k=e+1$; since $(j+1)!B_j\in\Z$ (induction on the recursion
$\sum_{k\le j}\binom{j+1}{k}B_k=0$ for $j\ge1$) and $(j+1)!$ divides $(e+1)!\binom{e+2}{k+1}$, $p\in\Z[X]$. From
$B_{e+2}(X+1)-B_{e+2}(X)=(e+2)X^{e+1}$ we get $p(X+N)-p(X)=N(e+2)!X^{e+1}$, and $p'(b)=\beta(b)$, so $\beta(b)\in\Z$. Summing,
$N(e+2)!\sum_{i<m}(b+iN)^{e+1}=p(b+mN)-p(b)\equiv p'(b)mN\pmod{(mN)^2}$; divide by $N$.

(b) Put $f=Nm$; $a$ is prime to $f$. Write $at=\langle at\rangle_f+fk_t$ with $k_t=\lfloor at/f\rfloor$, $0\le t<f$.
As $t\mapsto\langle at\rangle_f$ permutes $[0,f)$ and $\chi(\langle at\rangle_f)=\chi(t)$ ($a\equiv1\bmod N$),
\[
\sum_t\chi(t)t^{e+1}=\sum_t\chi(t)(at-fk_t)^{e+1}\equiv a^{e+1}\sum_t\chi(t)t^{e+1}-(e+1)a^ef\sum_tk_tt^e\chi(t)\pmod{f^2}.
\]
Multiply by $(e+2)!$ and use (a), summed over $b\bmod N$ against $\chi(b)$:
$(e+2)!\sum_{t<f}\chi(t)t^{e+1}\equiv m\sum_b\chi(b)\beta(b)\pmod{m^2}$. Hence
$(a^{e+1}-1)m\sum_b\chi(b)\beta(b)\equiv(e+2)!(e+1)a^eNm\,T_a(m)\pmod{m^2}$; divide by $m$.
\end{proof}
This is Voronoi's congruence twisted by $\chi$; for the untwisted classical form see \cite[Ch.~15, \S2, Prop.~15.2.3, p.~237]{IrelandRosen1990} (there for even exponent $m\ge2$, i.e.\ our $e+1$ with $e$ odd, $N=1$, $\chi=1$, their $n$
our $m$; their sum $\sum_{j<n}j^{m-1}[ja/n]$ is our $T_a(m)$, and they state it with $B_m$ in lowest terms instead of our $\beta(b)$).

\begin{lemma}[\NumberTag{AN}\enspace Bernoulli sums and $L$-values]\label{lem:p7o-Lvalues}
Let $\chi$ be a complex character mod $N$ (not necessarily primitive) and $e\ge1$. Then
$\sum_{b\bmod N}\chi(b)\beta(b)=-(e+2)!\,(e+1)\,N\,L(-e,\chi)$, and $L(-e,\chi)=0$ if and only if $\chi(-1)=(-1)^e$.
\end{lemma}
\begin{proof}
$L(s,\chi)=N^{-s}\sum_{b=1}^N\chi(b)\zeta(s,b/N)$ and $\zeta(-e,x)=-B_{e+1}(x)/(e+1)$; also $B_{e+1}(1)=B_{e+1}(0)$ as $e\ge1$.
This gives the identity; the two formulas are \cite[Ch.~4, p.~31 and Thm.~4.2, p.~32]{Washington1997}. Washington's characters are primitive
(p.~20), ours need not be; but the first formula is, for $\Re s>1$, the rearrangement
$\sum_{n\ge1}\chi(n)n^{-s}=\sum_{b=1}^N\chi(b)\sum_{k\ge0}(b+kN)^{-s}=N^{-s}\sum_{b=1}^N\chi(b)\zeta(s,b/N)$, valid for any modulus $N$, and it
continues to all $s\ne1$ because both sides are meromorphic; the second (for the Hurwitz function, $0<x\le1$) involves no character. For the zeros let $\chi_0$ be the primitive character
inducing $\chi$; $L(s,\chi)=L(s,\chi_0)\prod_{p\mid N}(1-\chi_0(p)p^{-s})$ and the factors $1-\chi_0(p)p^{e}$ do not vanish.
For a primitive character $\chi_0$ with $\chi_0(-1)=(-1)^\delta$, $\delta\in\{0,1\}$, including $\chi_0=1$, one has, for every
integer $n\ge1$, $L(1-n,\chi_0)\ne0$ if $n\equiv\delta\pmod2$ and $L(1-n,\chi_0)=0$ otherwise, except for $\chi_0=1$, $n=1$
\cite[Ch.~4, pp.~30--31]{Washington1997} (deduced there from the functional equation, p.~30, which is stated there as well known; for
$\chi_0\ne1$ the functional equation is proved in \cite[Ch.~VII, Thm.~(2.8), p.~440]{Neukirch1999}, and the vanishing pattern is the remark after
Thm.~(2.9), p.~442; for $\chi_0=1$ the functional equation is proved in \cite[Ch.~VII, Thm.~(1.6), p.~425]{Neukirch1999}, and the case used here is
derived from it in \cref{p7:gf:small:zeta}). The Gamma factor enters as a product: by the functional equation, $\Gamma((s+\delta)/2)L(s,\chi_0)$ is at $s=-e$ a finite non-zero
multiple of $L(1+e,\overline{\chi_0})\ne0$ (Euler product), so $L(-e,\chi_0)=0$ exactly when $\Gamma((-e+\delta)/2)$ has a pole. Take $n=e+1\ge2$: $L(-e,\chi_0)=0$ if and only if
$e\equiv\delta\pmod2$, i.e.\ if and only if $\chi(-1)=(-1)^e$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\enspace The integer $X_e$]\label{prop:p7o-Xe}
For $e\ge1$ there is an integer $1\le X_e\le2^{(N+e+3)^6}$ with:
\begin{enumerate}[label=\textup{(St\arabic*)}]
\item for every prime $\ell$ there is $a\equiv1\bmod N$ with $\ell\nmid a$ and $(a^e-1)(a^{e+1}-1)\mid X_e$;
\item for every $a\equiv1\bmod N$, every domain $R$ of characteristic $0$ and every character $\psi$ mod $N$ with values in $R$
and $\psi(-1)=-(-1)^e$, there is $w\in R$ such that $(a^{e+1}-1)X_e\equiv2w\,T_a(m)\pmod{mR}$ for all $m\ge1$ prime to $a$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $g(b)=2\beta(b)+[b\equiv1](-1)^e+[b\equiv-1]$ for $b\bmod N$ and let $\mathbf T$ be the integer matrix
$(g(t/s))_{s,t\in(\Z/N)^\times}$. For a character $\chi$ with values in a ring, $\mathbf T(\chi(t))_t=\lambda_\chi(\chi(s))_s$ with
$\lambda_\chi=\sum_b\chi(b)g(b)=2\sum_b\chi(b)\beta(b)+(-1)^e+\chi(-1)$. Over $\C$ the $\varphi(N)$ characters are a basis, so
$\det\mathbf T=\prod_\chi\lambda_\chi$, and each $\lambda_\chi\ne0$: if $\chi(-1)=-(-1)^e$, $\lambda_\chi=2\sum\chi\beta\ne0$ by
\cref{lem:p7o-Lvalues}; if $\chi(-1)=(-1)^e$, $\sum\chi\beta=0$ and $\lambda_\chi=\pm2$. Put
\[
X_e=\bigl((1+N)^e-1\bigr)\bigl((1+N)^{e+1}-1\bigr)\bigl((1+2N)^e-1\bigr)\bigl((1+2N)^{e+1}-1\bigr)\,|\det\mathbf T|\ \ne0 .
\]
(St1): a prime $\ell$ cannot divide both $1+N$ and $1+2N$; take $a$ the one prime to $\ell$.
(St2): for $\psi$ as stated, $\lambda_\psi=2\sum_b\psi(b)\beta(b)$ divides $\det\mathbf T$ in $R$ (apply the adjugate to the
eigenvector, whose entry at $s=1$ is $1$), so $X_e=u\lambda_\psi$ with $u\in R$, and by \cref{lem:p7o-voronoi}(b),
$(a^{e+1}-1)X_e=2u(a^{e+1}-1)\sum\psi\beta\equiv2w\,T_a(m)\pmod m$ with $w=u\,(e+2)!(e+1)Na^e$.

Size: by the Fourier expansion of $B_{e+1}$ on $[0,1]$, $|B_{e+1}(x)|\le2(e+1)!\zeta(2)/(2\pi)^{2}<17(e+1)!$, so with
$M_0=(e+2)!(e+1)!N^{e+1}$ the entries of $\mathbf T$ are at most $34M_0+2\le64M_0$ and
$|\det\mathbf T|\le\varphi(N)!(64M_0)^{\varphi(N)}$. With $u=N+e+3\ge5$: the first four factors are $\le(1+2N)^{4e+2}\le2^{4u^2}$,
$\varphi(N)!\le2^{u^2}$, $(64M_0)^{\varphi(N)}\le2^{6u+3u^3}$; the total exponent $3u^3+5u^2+6u\le u^6$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace The Stickelberger sum divides $(a^{e+1}-1)X_e$]\label{lem:p7o-theta}
Let $\ell$ be prime, $\psi$ odd for $e\ge1$ (values in $\cO$), $a\equiv1\bmod N$ with $\ell\nmid a$, $n\ge0$, and
\[
\theta_n=\sum_{u\in(\Z/N\ell^n)^\times}\ofd_a\bigl(u/(N\ell^n)\bigr)\,u^e\psi(u)\in\oA_n .
\]
Then $\theta_n$ divides $(a^{e+1}-1)X_e$ in $\oA_n$.
\end{lemma}
\begin{proof}
For $n=0$ there is nothing to prove. Let $n\ge1$, $M=N\ell^n$, and let $U$ be the part of $T_a(\ell^n)$ over $t$ prime to
$M$. For $0<u<M$ prime to $M$, $\ofd_a(u/M)=\lfloor au/M\rfloor-\lfloor a(M-u)/M\rfloor$; substituting $u\mapsto M-u$ in the
second sum and using $(M-u)^e\psi(M-u)\equiv(-1)^e\psi(-1)u^e\psi(u)=-u^e\psi(u)\pmod{\ell^n}$ gives $\theta_n=2U$ in $\oA_n$.
The terms of $T_a(\ell^n)$ with $\psi(t)\ne0$ and $\ell\mid t$ are $t=\ell t'$, $0\le t'<N\ell^{n-1}$, with
$\lfloor a\ell t'/M\rfloor=\lfloor at'/(N\ell^{n-1})\rfloor$; hence $T_a(\ell^n)=U+\ell^e\psi(\ell)T_a(\ell^{n-1})$. By (St2) with
$m=\ell^n$ and $m=\ell^{n-1}$ (multiplied by $\ell^e$, $e\ge1$), $(1-\ell^e\psi(\ell))(a^{e+1}-1)X_e\equiv2wU=w\theta_n\pmod{\ell^n}$, and
$1-\ell^e\psi(\ell)$ is a unit.
\end{proof}

\subsection{Gauss sums: a family of Jacobi-type quotients}\label{subsec:p7o-gauss}

\begin{proposition}[\NumberTag{GAL}\enspace Jacobi family]\label{prop:p7o-jacobi}
Let $p$ be a prime, $B$ a place of $\overline\Q$ above $p$, $\ord_B$ the valuation at $B$ normalised by $\ord_B(p)=1$, and
$a\ge1$ an integer. There is a map $J\colon(\Q/\Z)[p-1]\to\overline\Q^\times$ such that for every $M\mid p-1$ and every
$x\in(\Q/\Z)[M]$:
\begin{enumerate}[label=\textup{(J\arabic*)}]
\item $\sigma(J(x))=J(\oom_M(\sigma)x)$ for $\sigma\in G_\Q$; in particular $J(x)\in\Q(\mu_M)$;
\item $J(x)$ is a unit at every place not above $p$;
\item $\ord_B J(x)=\ofd_a(x)$;
\item $|\iota J(x)|=1$ for every embedding $\iota\colon\overline\Q\to\C$;
\item if $r\mid M$ is a prime with $r\nmid a$, then $\prod_{b\bmod r}J(x+b/r)\,/\,J(rx)$ is a root of unity;
\item if $q\mid p-1$ is prime and $qb=0$, then $J(x+b)/J(x)\equiv1$ modulo every place above $q$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\chi_0$ be a character of $\mathbb F_p^\times$ of order $p-1$ and $\psi_0$ a nontrivial additive character of $\mathbb F_p$,
both with values in $\overline\Q$, and $G(t)=\sum_{x\in\mathbb F_p^\times}\chi_0^t(x)\psi_0(x)$ for $t\in\Z/(p-1)$. Classical facts:
$G(0)=-1$, $G(t)G(-t)=\chi_0^t(-1)p$ for $t\ne0$; if $\sigma$ acts on $\mu_{p-1}$ by $k$ and on $\mu_p$ by $s$, then
$\sigma G(t)=\chi_0^{-kt}(s)G(kt)$.

\emph{Step 1 (a weak Stickelberger theorem).} Let $S(t)=\ord_BG(t)$. Then $0\le S(t)<1$, $S(t)=0$ only for $t=0$, and
$t\mapsto S(t)\bmod\Z$ is a homomorphism $\Z/(p-1)\to\Q/\Z$; hence it is an isomorphism onto $(\Q/\Z)[p-1]$. Indeed, $G(t)$ is
integral; for $t\ne0$, $\psi_0\equiv1\bmod B$ gives $G(t)\equiv\sum_x\chi_0^t(x)=0\bmod B$, so $S(t),S(-t)>0$, and $S(t)+S(-t)=1$.
For additivity, the inertia group $I_B$ fixes $\mu_{p-1}$ ($k=1$), so $\sigma G(t)=\chi_0^{-t}(s)G(t)$ for $\sigma\in I_B$ and
$G(t)G(t')/G(t+t')$ is fixed by $I_B$; on the fixed field of $I_B$ the valuation $\ord_B$ is integral. (Stickelberger's
theorem gives $S$ explicitly, \cite[\S6.2, Prop.~6.13, p.~96]{Washington1997} with $q=p$; we do not need it. Dictionary: Washington's Gauss sum is
$g(\chi)=-\sum_a\chi(a)\psi(a)$ with $\psi(a)=\zeta_p^{a}$ ($\psi$ on p.~87, $g$ on p.~88); take $\zeta_p=\psi_0(1)$, so $G(t)=-g(\chi_0^t)$, and take his primes $\mathfrak p\subset\mathfrak P$
below $B$. With $\omega$ his Teichm\"uller character (p.~95) write $\chi_0^t=\omega^{-\alpha}$, $0\le\alpha<p-1$. Since $\mathfrak P^{p-1}=\mathfrak p$ and $p$ is
unramified in $\Q(\mu_{p-1})$, $v_{\mathfrak P}=(p-1)\ord_B$, and Prop.~6.13 gives $S(t)=\alpha/(p-1)$.)

\emph{Step 2.} Put $j(t)=G(t)^a/G(at)$ and, for $x=S(t)$, $J(x)=j(t)/j(-t)$. (J3): $\ord_Bj(t)=a\langle x\rangle-\langle ax\rangle
=\lfloor a\langle x\rangle\rfloor$, and $S(-t)=-x$. (J1): $\sigma j(t)=j(kt)$ (the factors $\chi_0^{-akt}(s)$ cancel), and
$S(kt)=kx$, which for $x\in(\Q/\Z)[M]$ depends only on $k\bmod M$, i.e.\ on $\oom_M(\sigma)$. (J2): Gauss sums divide $p$.
(J4): a complex conjugation for $\iota$ acts with $k=-1$, $s=-1$ and maps $j(t)$ to $j(-t)$, so $\iota J(x)=z/\bar z$.
(J5): the quotient $Q$ is a unit away from $p$ by (J2) and has absolute value $1$ everywhere by (J4); at $\sigma B$ its order is
$\ord_B\sigma^{-1}Q=\sum_b\ofd_a(kx+kb/r)-\ofd_a(rkx)$ ($k=\oom_M(\sigma^{-1})$), which is $0$ by Hermite's identity
$\sum_{b\bmod r}\langle y+b/r\rangle=\langle ry\rangle+\tfrac{r-1}2$ applied to $y=\pm x,\pm ax$ (with $\lfloor a\langle z\rangle\rfloor=
a\langle z\rangle-\langle az\rangle$ and $b\mapsto ab$ a permutation as $r\nmid a$). So $Q$ is an algebraic integer all of whose
conjugates have absolute value $1$: a root of unity (Kronecker). (J6): $b=S(s)$ with $qs=0$, so the values of $\chi_0^s$ are
$q$-th roots of unity, $\equiv1$ modulo places above $q$; hence $G(t+s)\equiv G(t)$, both units there ($q\ne p$), and the claim
follows for $j$ and $J$.
\end{proof}

\subsection{Reciprocity laws for components}\label{subsec:p7o-reciprocity}

\begin{lemma}[\NumberTag{ALG}\enspace Artin reciprocity for a component]\label{lem:p7o-artin}
Let $z\in\oC_\psi$ with $mz=0$, $F=\Q(\mu_{Nm})$, $q\equiv1\bmod Nm$ a prime, $B\mid q$, $\varphi$ a Frobenius at $B$, $a\equiv1\bmod N$
with $\ell\nmid a$. Let $Y\in F^\times$ be such that at every finite place $w\nmid\ell q$ of $F$, either $m\mid\ord_wY$ or
$z$ vanishes on $G_v$ for the places $v\mid w$ of $\overline\Q$. For $u\in(\Z/Nm)^\times$ choose $\sigma_u$ with $\oom_{Nm}(\sigma_u)=u$
and let $k_u=\ord_B(\sigma_uY)$. Then
\[
\Bigl(\sum_{u\in(\Z/Nm)^\times}k_u\,u^e\psi(u)\Bigr)\,(a^e-1)\,z(\varphi)=0 .
\]
\end{lemma}
\begin{proof}
For a homomorphism $\lambda\colon\oA_\nu\to\Q/\Z$, $\chi=\lambda\circ(a^e-1)z$ restricted to $G_F\subset\oH_{Nm}$ is a continuous
character (\cref{lem:p7o-comp-local}(a)), unramified at all finite places, trivial on the decomposition groups above $\ell$
(\cref{lem:p7o-comp-local}(b)); $F$ is totally imaginary ($N\ge3$). By the reciprocity law
\cite[Ch.~V, Thm.~5.3(a), pp.~178--179]{Milne2020}, $\chi(\mathrm{Art}_F(Y))=0$, and $\mathrm{Art}_F(Y)$ is the sum of the local symbols.
At $w\mid\ell$ the term is $0$; at $w\nmid\ell q$ it is $\pm\ord_w(Y)\chi(\Frob_w)=0$ by hypothesis. The prime $q$ splits
completely in $F$, its places are the $w_u$ below $\sigma_u^{-1}B$, with Frobenius $\sigma_u^{-1}\varphi\sigma_u$ and
$\ord_{w_u}Y=k_u$; by \cref{lem:p7o-comp-local}(c), $z(\sigma_u^{-1}\varphi\sigma_u)=u^e\psi(u)z(\varphi)$. So
$\lambda\bigl(\sum_uk_uu^e\psi(u)(a^e-1)z(\varphi)\bigr)=0$ for all $\lambda$, and $\oA_\nu$ is finite.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Reciprocity modulo $\ell$]\label{lem:p7o-recmodl}
Let $\ell>N$, $a\equiv1\bmod N$ with $\ell\nmid a$. Let $z\in\oC_\psi$ with $\ell z=0$, let $q\equiv1\bmod N\ell$ be prime, $B\mid q$,
$\varphi$ a Frobenius at $B$ with $(a^e-1)z(\varphi)\ne0$. Let $T$ be a finite set of primes, $M'$ a finite $\cO$-module and
$\kappa\colon G_\Q\to M'$ a continuous cocycle for $\oUs_\psi$ with $\ell\kappa=0$, vanishing on $\oH_N\cap I_v$ for every place
$v$ above neither $\ell$ nor a prime of $T$. Assume that at every place $v\nmid q$ above a prime of $T$, $z$ vanishes on
$G_v$. Then $\kappa$ vanishes on $I_B$.
\end{lemma}
\begin{proof}
Let $\tau\in I_B$; then $\tau\in\oH_{N\ell}$ ($q\nmid N\ell$). Let $V=\cO\kappa(\tau)$, an $\mathbb F_\ell$-space with basis
$b_1,\dots,b_r$; extend the coordinate functions to $\mathbb F_\ell$-linear $\lambda_i\colon M'[\ell]\to\Z/\ell$. Put $F=\Q(\mu_{N\ell})$
and fix $\zeta\in\mu_\ell$. On $G_F$, $\kappa$ is a homomorphism ($\oUs_\psi\equiv1\bmod\ell$ there), so by Kummer theory
$\zeta^{\lambda_i(\kappa(g))}=g(r_i)/r_i$ for some $r_i$ with $Y_i=r_i^\ell\in F^\times$. At a place $w\nmid\ell q$ of $F$ not
below a place where $z$ kills $G_v$, $w$ is not above $T$, so $\kappa$ kills inertia at $w$, $F(r_i)/F$ is unramified at $w$ and
$\ell\mid\ord_wY_i$. \Cref{lem:p7o-artin} ($m=\ell$) gives $s_i\,(a^e-1)z(\varphi)=0$ with $s_i=\sum_um_{i,u}u^e\psi(u)$,
$m_{i,u}=\ord_B(\sigma_uY_i)$. As $(a^e-1)z(\varphi)\ne0$, $s_i$ lies in the maximal ideal $\mathfrak m$ of $\cO$.

Let $\pi$ be an $\ell$-th root of $q$ and $\tau\pi=\zeta^{j}\pi$. Since $\sigma_uY_i/q^{m_{i,u}}$ is a $B$-unit, so is
$\sigma_u(r_i)/\pi^{m_{i,u}}$; inertia acts trivially on residues and $\ell$-th roots of unity are distinct modulo $B$, so
$\tau(\sigma_ur_i)/\sigma_ur_i=\zeta^{jm_{i,u}}$. The left side is $\sigma_u(\zeta^{\lambda_i(\kappa(\sigma_u^{-1}\tau\sigma_u))})$, and
$\kappa(\sigma_u^{-1}\tau\sigma_u)=\oUs_\psi(\sigma_u)^{-1}\kappa(\tau)$ (\cref{lem:p7o-sah}(d)). Hence
$u\cdot\oUs_\psi(\sigma_u)^{-1}\kappa(\tau)=\sum_ijm_{i,u}b_i$, i.e.\ $\kappa(\tau)=u^e\psi(u)\sum_ijm_{i,u}b_i$ for every $u$.
Summing over $u$: $\varphi(N\ell)\kappa(\tau)=j\sum_is_ib_i\in\mathfrak mV=\mathfrak m\kappa(\tau)$. Since
$\varphi(N\ell)=\varphi(N)(\ell-1)$ is a unit ($\ell>N$), $\kappa(\tau)=0$.
\end{proof}

\subsection{Annihilation: an analogue of Stickelberger's theorem}\label{subsec:p7o-annihilation}

\begin{proposition}[\NumberTag{IW}]\label{prop:p7o-annihilation}
Let $e\ge1$ and $\psi$ odd for $e$. For every prime $\ell$ (including $\ell=2$), every $\cO$ as above and every $\nu$,
$2X_e^2$ kills $\oC_{e,\psi,\nu}$. Consequently $Y_e=16\varphi(N)X_e^2$ kills $\Shaodd_{e,\nu}(\cO)$.
\end{proposition}
\begin{proof}
Let $z\in\oC_\psi$ and suppose $2X_e^2z\ne0$. Put $y=X_e^2z\in\oC_\psi$ and $f=N\ell^\nu$. As $y(\cc)=0$ and
$\oU_\psi(\cc)^{-1}-1=-2$, \cref{lem:p7o-sah}(c) shows that $y$ does not vanish on $\oH_f$. On $\oH_f$, $y$ is a homomorphism;
its kernel there is an open subgroup, so by Chebotarev \cite[Ch.~VII, Thm.~(13.4), p.~545]{Neukirch1999} applied to a finite layer,
there are a prime $p\nmid f$, a place $B\mid p$ and a Frobenius $\sigma\in\oH_f$ at $B$ with $y(\sigma)\ne0$; $\sigma\in\oH_f$ means
$p\equiv1\bmod f$. Take $a$ from (St1) for $\ell$ and $J$ from \cref{prop:p7o-jacobi} for $(p,B,a)$, and apply
\cref{lem:p7o-artin} with $m=\ell^\nu$, $q=p$, $\varphi=\sigma$ and $Y=J(1/f)\in\Q(\mu_f)$: $Y$ is a unit away from $p$, and
$k_u=\ord_BJ(u/f)=\ofd_a(u/f)$. So $\theta_\nu(a^e-1)z(\sigma)=0$ in $\oA_\nu$. By \cref{lem:p7o-theta},
$(a^{e+1}-1)X_e=\kappa\theta_\nu$ for some $\kappa\in\oA_\nu$, and by (St1) $X_e=(a^e-1)(a^{e+1}-1)b'$, $b'\in\Z$. Then
$y(\sigma)=X_e\cdot X_ez(\sigma)=b'\kappa\,\theta_\nu(a^e-1)z(\sigma)=0$, a contradiction. The consequence follows from
\cref{prop:p7o-split}.
\end{proof}
The formal proof proves the weaker $4X_e^2$ (it keeps a factor $2$ for real places of $\Q(\mu_{Nm})$, which do not occur as $N\ge3$);
$Y_e$ is the formal proof's integer.

\subsection{Detection for small \texorpdfstring{$\ell$}{l}, including \texorpdfstring{$\ell=2$}{l=2}}\label{subsec:p7o-small}

\begin{proposition}[\NumberTag{GAL}]\label{prop:p7o-small}
Let $E\subset\Q(\mu_N)$ and $\ell$ a prime with $N\le y$, $\ell\le y^2$. There is a set $P\subset G_E$ with $|P|\le y^{20}$ such that
for all $\cO$, $\nu$, $e\ge0$, every continuous cocycle $z\colon G_E\to\oA_\nu(-e)$ vanishing on $I_v\cap G_E$ for all $v\nmid\ell$ and on
$P$ is zero.
\end{proposition}
\begin{proof}
Let $M=N\ell^2$ ($\ge12$), $K=\Q(\mu_M)\supset E$, $d=[K:\Q]\le M$, and let $L$ be the maximal abelian extension of $K$ of exponent
dividing $M$ unramified outside $\ell$; $K$ is totally imaginary. By class field theory, $\Gamma=\Gal(L/K)$ is a quotient of
$\mathbb I_K/K^\times W$, $W=\prod_{v\mid\ell}K_v^{\times M}\prod_{v\nmid\ell}\cO_v^\times\cdot K_\infty^\times$, whose order is at most
$h_K\prod_{v\mid\ell}[K_v^\times:K_v^{\times M}]$. By \cite[Ch.~VII, Prop.~6.8, p.~217]{Milne2020},
$[K_v^\times:K_v^{\times M}]=M\,|\mu_M(K_v)|/|M|_v\le M^2/|M|_v$, and $\prod_{v\mid\ell}|M|_v^{-1}\le M^d$; so the index is at most
$M^{3M}$. By Minkowski \cite[Thm.~4.3]{Milne2020a} every ideal class contains an integral ideal of norm $\le|D_K|^{1/2}\le M^{M/2}$,
and an ideal of norm $k$ is $(k,\alpha)$ with $\alpha\bmod k$, so $h_K\le(M^{M/2})^{M+1}$. Write $\Gamma\cong\bigoplus_{i=1}^r\Z/n_i$ with
$n_i\ge2$; then $r\le\log_2|\Gamma|\le M^3+5M^2+M$. Let $P$ consist of lifts to $G_K$ of generators of the factors and of a
system of representatives of $G_E/G_K$ ($\le\varphi(M)$ elements); $|P|\le M^4\le(y\cdot y^4)^4=y^{20}$.

Let $z$ vanish on $P$; we show $\ell^kz=0\Rightarrow z=0$ by induction on $k$. If $\ell^{k+1}z=0$, then $Mz$ is killed by $\ell^k$
(as $\ell^kM=N\ell\cdot\ell^{k+1}$) and vanishes on $P$, so $Mz=0$. Then $\cyc^{-e}$ acts trivially on the values of $z$ over $G_K$,
so $z|_{G_K}$ is a homomorphism killed by $M$, unramified outside $\ell$ (inertia groups of $G_K$ lie in those of $G_E$); it
factors through $\Gamma$ and vanishes on its generators, so $z|_{G_K}=0$. For $g=hc$ with $h\in G_K$ and $c\in P$ a coset
representative, $z(g)=z(h)+\cyc(h)^{-e}z(c)=0$.
\end{proof}
\begin{remark}[Every $\ell$]\label{rem:p7o-small-all}
The proof of \cref{prop:p7o-small} uses $\ell\le y^2$ only in the final count $|P|\le y^{20}$. For every prime $\ell$ the same
construction (with $M=N\ell^2$) gives a \emph{finite} set $P\subset G_E$, $|P|\le M^4$, with the stated detection property. Only this
finiteness is used in \cref{sec:p7-even} for $\ell>y^2$.
\end{remark}
No parity or character condition is used, and $K$ has no real place for every $\ell$; this is the whole treatment of
$\ell=2$ (and of the other small primes).

\subsection{Detection for large \texorpdfstring{$\ell$}{l}: Kolyvagin's Euler system of Gauss sums}\label{subsec:p7o-kolyvagin}

In this subsection $e\ge1$, $\psi$ is odd for $e$, $\ell>N+e+3$, and $\mu=v_\ell(X_e)+1$. We fix
$a\equiv1\bmod N$ whose class mod $\ell$ generates $\mathbb F_\ell^\times$ (Chinese remainder theorem). Then $2$,
$\varphi(N\ell)$, $a^e-1$ and $a^{e+1}-1$ are units of $\cO$ (as $0<e<e+1<\ell-1$). Fix $\gamma\in I_v$, $v\mid\ell$, with
$\cyc(\gamma)=a$; as in \cref{lem:p7o-comp-local}(b), $\gamma\in\oH_N$ and $\oUs_\psi(\gamma)-1=a^{e+1}-1\in\cO^\times$.

\begin{definition}\label{def:p7o-dual}
For a finite set $T$ of primes, $\oK_T$ is the module of continuous cocycles $\kappa\colon G_\Q\to\oA_\mu$ for $\oUs_\psi$
vanishing on $\oH_N\cap I_v$ for every place $v$ above neither $\ell$ nor a prime of $T$. A component $z\in\oC_\psi$ is
\emph{trivial above} a prime $r$ if it vanishes on $G_v$ for every place $v\mid r$. A set $T$ of primes $\equiv1\bmod N\ell$ is
\emph{tight} if every $\kappa\in\oK_T$ with $\ell\kappa=0$ lies in $\oK_\emptyset$.
\end{definition}
These modules are finite: on $\oH_{N\ell^\mu}$ (resp.\ $\oH_{N\ell^\nu}$) their elements are homomorphisms killed by $\ell^\mu$
(resp.\ $\ell^\nu$) and unramified outside $\ell$ and $T$, so they factor through a finite Galois group by class field
theory, and a cocycle is determined by this restriction and its values on coset representatives.

\begin{lemma}[\NumberTag{GAL}]\label{lem:p7o-trivial-above}
\textup{(a)} For a prime $r\equiv1\bmod N\ell$ and a place $A\mid r$ there is a Frobenius $\sigma_r$ at $A$ such that every
$z\in\oC_\psi$ with $\ell z=0$ and $z(\sigma_r)=0$ is trivial above $r$.
\textup{(b)} If $T$ is tight, $r\equiv1\bmod N\ell$ is prime, and some $z\in\oC_\psi$ with $\ell z=0$ is trivial above every
prime of $T$ but not above $r$, then $T\cup\{r\}$ is tight.
\end{lemma}
\begin{proof}
(a) $G_{A'}\subset\oH_{N\ell}$ for $A'\mid r$, so $z$ is a homomorphism there, vanishing on $I_{A'}$ (definition of $\oC_\psi$) and
on the conjugate $\rho\sigma_r\rho^{-1}$ of $\sigma_r$ that is a Frobenius at $A'=\rho A$ (\cref{lem:p7o-comp-local}(c));
these generate $G_{A'}$ topologically. (b) Let $\kappa\in\oK_{T\cup\{r\}}$, $\ell\kappa=0$, and $\tau\in\oH_N\cap I_A$ with $A\mid r$.
By (a), $z(\sigma_r)\ne0$, so $(a^e-1)z(\sigma_r)\ne0$. \Cref{lem:p7o-recmodl} (with $q=r$, the set $T\cup\{r\}$) applies: a
place $v\nmid r$ above a prime of $T$ has $z|_{G_v}=0$. So $\kappa(\tau)=0$, $\kappa\in\oK_T$, and tightness of $T$ gives
$\kappa\in\oK_\emptyset$. (For another place $A'=\rho A$ above $r$ use the Frobenius $\rho\sigma_r\rho^{-1}$, at which $z$ does
not vanish by \cref{lem:p7o-comp-local}(c).)
\end{proof}

\begin{proposition}[\NumberTag{GAL}\enspace Kolyvagin's derivative cocycles]\label{prop:p7o-kolsys}
Let $n\ge1$, let $P$ be a finite set of primes $\equiv1\bmod aN\ell^n$, let $p\equiv1\bmod N\ell^n\prod_{q\in P}q$ be prime and
$B\mid p$. There are continuous cocycles $\kappa_S\colon G_\Q\to\oA_n$ for $\oUs_\psi$, one for each $S\subset P$, such that:
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item $\kappa_S$ vanishes on $\oH_N\cap I_v$ for every place $v$ above none of $\ell$, $p$ and the primes of $S$;
\item $\kappa_S(\gamma)=0$;
\item for $q\in P\smallsetminus S$, a place $A\mid q$ and a Frobenius $\varphi$ at $A$, there is $\tau\in I_A$ with
$\kappa_{S\cup\{q\}}(\tau)=\kappa_S(\varphi)$;
\item if $\kappa_\emptyset$ vanishes on $I_B$, then $(\oUs_\psi(\gamma)-1)\,\theta_n=0$ in $\oA_n$, with $\theta_n$ as in
\cref{lem:p7o-theta}.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Construction.} Let $J$ be the family of \cref{prop:p7o-jacobi} for $(p,B,a)$. For $x\in(\Q/\Z)[p-1]$ fix $y_x$ with
$y_x^{\ell^n}=J(x)$, and fix a primitive $\ell^n$-th root of unity $\zeta$. For $g\in G_\Q$, the element $\gamma^{-1}g\gamma g^{-1}$
fixes $\mu_{p-1}$, hence $J(x)$ (J1), so there is $F_g(x)\in\Z/\ell^n$ with
\[
\zeta^{F_g(x)}=\gamma(y_x)\big/(g\gamma g^{-1})(y_x).
\]
For $q\in P$ fix a surjective homomorphism $L_q\colon(\Z/q)^\times\to\Z/\ell^n$ and $v_q$ with $L_q(v_q)=1$. For $S\subset P$,
shifts $d\colon S\to\Z/\ell^n$ and $G\colon\Q/\Z\to\Z/\ell^n$ put
\[
\Lambda^d_S(G)=\sum_{b\in(\Z/N\ell^n)^\times}b^e\psi(b)\sum_{(u_q)\in\prod_{q\in S}(\Z/q)^\times}\ \prod_{q\in S}\bigl(L_q(u_q)-d_q\bigr)\;
G\Bigl(\frac b{N\ell^n}+\sum_{q\in S}\frac{u_q}q\Bigr)\in\oA_n ,
\]
and $\kappa_S(g)=\Lambda^0_S(F_g)$. Only values of $G$ on $(\Q/\Z)[M_S]$, $M_S=N\ell^n\prod_{q\in S}q$, enter; $M_S\mid p-1$.
Two facts are used throughout: conjugate elements of $G_\Q$ act identically on roots of unity; and $\sigma(y_x)/y_{kx}\in\mu_{\ell^n}$
if $\sigma$ acts on $\mu_M$ by $k$ and $x\in(\Q/\Z)[M]$, $M\mid p-1$ (by (J1)).

\emph{(F1) Cocycle identity.} If $g$ acts on $\mu_M$ by $k$ and $x\in(\Q/\Z)[M]$, then
$F_{gg'}(kx)-F_g(kx)=k\,F_{g'}(x)$: apply $g$ to $\zeta^{F_{g'}(x)}$ and write $g(y_x)=\varepsilon y_{kx}$, $\varepsilon\in\mu_{\ell^n}$; the
factors $(g\gamma g^{-1})(\varepsilon)$ and $(gg'\gamma(gg')^{-1})(\varepsilon)$ cancel.
\emph{(F2) Distribution.} For $r\in S$ and $x\in(\Q/\Z)[M_S]$, $\sum_{b\bmod r}F_g(x+b/r)=F_g(rx)$: by (J5) ($r\nmid a$ since
$r\equiv1\bmod a$), $\prod_by_{x+b/r}/y_{rx}$ is a root of unity, on which $\gamma$ and $g\gamma g^{-1}$ act alike.
\emph{(F3) Shifts do not matter.} $\Lambda^d_S(F_g)$ does not depend on $d$. By induction on $|S|$: changing $d$ at one $r\in S$
changes $\Lambda^d_S(F_g)$ by a multiple of $\Lambda^{d}_{S\smallsetminus r}(G)$ with $G(x)=\sum_{u\in(\Z/r)^\times}F_g(x+u/r)=F_g(rx)-F_g(x)$
(F2). Multiplication by $r$ fixes $b/(N\ell^n)$ ($r\equiv1\bmod N\ell^n$) and maps $u_q/q$ to $ru_q/q$, so reindexing gives
$\Lambda^{d}_{S\smallsetminus r}(F_g(r\,\cdot))=\Lambda^{d'}_{S\smallsetminus r}(F_g)$ with $d'_q=d_q+L_q(r)$, which equals
$\Lambda^d_{S\smallsetminus r}(F_g)$ by induction. 

\emph{(F4) Equivariance.} For $k$ prime to $M_S$, reindexing $b\mapsto kb$, $u_q\mapsto ku_q$ gives
$\Lambda^0_S\bigl(x\mapsto G(k^{-1}x)\bigr)=k^e\psi(k)\Lambda^{d}_S(G)$ with $d_q=-L_q(k)$.

(K1)--(K2) and the cocycle rule. $F_\gamma=0$, so $\kappa_S(\gamma)=0$. Let $k=\oom_{M_S}(g)$. By (F1),
$(F_{gg'}-F_g)(x)=kF_{g'}(k^{-1}x)$ on $(\Q/\Z)[M_S]$, so by (F4) and (F3),
$\kappa_S(gg')-\kappa_S(g)=k^{e+1}\psi(k)\kappa_S(g')=\oUs_\psi(g)\kappa_S(g')$. Continuity: $g\mapsto(g\gamma g^{-1})(y_x)$ is locally constant and
finitely many $x$ enter. Let $g\in\oH_N\cap I_v$, $v$ above none of $\ell,p,S$. Then $g$ fixes $\mu_{M_S}$ (its prime-to-$N$ part has
order prime to the residue characteristic of $v$). Each $y_x$ is a $v$-unit (J2) moved by $g$ by an $\ell^n$-th root of unity;
inertia acts trivially on residues and $\mu_{\ell^n}$ injects into the residue field, so $g$ fixes $y_x$, and likewise $\gamma(y_x)$.
Hence $(g\gamma g^{-1})(y_x)=\gamma(y_x)$, $F_g=0$ and $\kappa_S(g)=0$.

(K3). Let $q\in P\smallsetminus S$, $M=M_S$, $A\mid q$, $\varphi$ a Frobenius at $A$, and $\tau\in I_A$ acting trivially on $\mu_M$ and by
$v_q^{-1}$ on $\mu_q$. We claim, for $x\in(\Q/\Z)[M]$,
\begin{equation}\label{eq:p7o-frobinertia}
\textstyle\sum_{u\in(\Z/q)^\times}L_q(u)\,F_\tau(x+u/q)=F_\varphi(qx).
\end{equation}
Granting it, $\kappa_{S\cup q}(\tau)=\Lambda^0_S\bigl(x\mapsto\sum_uL_q(u)F_\tau(x+u/q)\bigr)=\Lambda^0_S(F_\varphi(q\,\cdot))
=\Lambda^{L(q)}_S(F_\varphi)=\kappa_S(\varphi)$ by the reindexing of (F3) ($q\equiv1\bmod N\ell^n$) and (F3).
For \eqref{eq:p7o-frobinertia} put $Y_b=y_{x+b/q}$ ($b\bmod q$), choose integers $\lg(u)$ lifting $L_q(u)$, and for $\delta\in G_\Q$ put
\[
W_\delta=\prod_{b\bmod q}Y_b\cdot\bigl((\delta\varphi\delta^{-1})Y_0\bigr)^{-1}\cdot\prod_{u}\bigl((\delta\tau\delta^{-1})Y_{v_qu}/Y_u\bigr)^{\lg(u)} .
\]
The $Y_b$ are units at the places above $q$ (J2), $Y_b^{\ell^n}\equiv Y_0^{\ell^n}$ there (J6; $q\mid p-1$), $\varphi Y_0/y_{qx}$ and
$\tau Y_{v_qu}/Y_u$ lie in $\mu_{\ell^n}$, and $\prod_bY_b/y_{qx}$ is a root of unity (J5). Modulo $\delta A$, $\delta\tau\delta^{-1}$ acts
trivially on units and $\delta\varphi\delta^{-1}$ as the $q$-th power; writing $\lg(v_q^{-1}u)-\lg(u)=-1-\ell^nk_u$ (so
$\ell^n\sum_uk_u=-(q-1)$) one finds, for $\delta=1$, $W_1\equiv Y_0^{1-q}\prod_uY_u\cdot\prod_uY_u^{-1}(Y_u^{\ell^n})^{-k_u}\equiv
Y_0^{1-q}\,Y_0^{-\ell^n\sum_uk_u}=1\bmod A$, and the same computation at $\delta A$ gives $W_\delta\equiv1\bmod\delta A$.
Moreover $W_1$ is a root of unity. A direct computation, using that conjugates of $\gamma$ act alike on roots of unity, gives
\[
\gamma(W_1)\big/\gamma(W_{\gamma^{-1}})=\zeta^{\Delta},\qquad\Delta=\textstyle\sum_u\lg(u)F_\tau(x+u/q)-F_\varphi(qx).
\]
Now $\gamma(W_1)$ is a power of $W_1\equiv1\bmod A$, and $\gamma(W_{\gamma^{-1}})\equiv1\bmod A$ since $W_{\gamma^{-1}}\equiv1\bmod\gamma^{-1}A$.
So $\zeta^\Delta\equiv1\bmod A$, and $\Delta=0$ as $q\ne\ell$.

(K4). Let $\pi^{\ell^n}=p$ and $\tau\in I_B$ with $\tau\pi=\zeta\pi$ (tame inertia; $p\equiv1\bmod\ell^n$). By (J3),
$y_x/\pi^{\ofd_a(x)}$ is a $B$-unit, so as before $\tau y_x=\zeta^{\ofd_a(x)}y_x$; $\tau$ fixes $\mu_{N\ell^n}$. With
$k=\oom_{N\ell^n}(\gamma)$ and $\gamma(y_x)=\varepsilon y_{kx}$ one computes $F_\tau(x)=k\,\ofd_a(x)-\ofd_a(kx)$ for
$x\in(\Q/\Z)[N\ell^n]$, hence, reindexing $b\mapsto k^{-1}b$,
$\kappa_\emptyset(\tau)=(k-k^{-e}\psi(k)^{-1})\theta_n=k^{-e}\psi(k)^{-1}(\oUs_\psi(\gamma)-1)\theta_n$.
\end{proof}
For $e=0$ and without the Dirichlet twist this is the method of Kolyvagin's system of Gauss sums (\cite{Kolyvagin1990};
\cite[Prop.~2.3, p.~313, Thm.~2.4, p.~314]{Rubin1991}, there with Gauss sums, ideal classes of $\Q(\mu_p)$ and untwisted odd characters); here
Jacobi-type quotients, cocycles on $G_\Q$ and the twist by $b^e\psi(b)$ are used, and the statement needed is proved in \cref{prop:p7o-kolsys}; the twist by $b^e\psi(b)$ is the usual Tate-twisting of Euler systems (as in \cite{BanaszakGajda1996}). The
cocycles are normalised to vanish at $\gamma$ through the commutator $g\gamma g^{-1}$, which makes them cocycles on all of $G_\Q$
without passing to classes.

\begin{proposition}[\NumberTag{GAL}\enspace Kolyvagin--Rubin bound]\label{prop:p7o-kolyvagin}
Under the assumptions of this subsection there are $\mu=v_\ell(X_e)+1$ elements $\gamma_1,\dots,\gamma_\mu\in G_\Q$ such that every
$z\in\oC_{e,\psi,\nu}$ vanishing at all $\gamma_i$ is zero (for every $\nu$).
\end{proposition}
\begin{proof}
Suppose not: for every $\mu$-tuple some $z\ne0$ in $\oC_\psi$ vanishes on it (``blindness'').

\emph{Step 1.} For every set $T$ of at most $\mu$ primes $\equiv1\bmod N\ell$ there is $z\in\oC_\psi$, $z\ne0$, $\ell z=0$, trivial
above every prime of $T$: take $x\ne0$ vanishing at the elements $\sigma_r$ ($r\in T$) of \cref{lem:p7o-trivial-above}(a) and
$z=\ell^kx$ with $k$ maximal such that $\ell^kx\ne0$.

\emph{Step 2 (choice of $P$).} Let $f=aN\ell^\mu$. For $\kappa\in\oK_\emptyset$ not vanishing on $\oH_f$ and $0\ne z\in\oC_\psi$,
the zero sets of $\kappa|_{\oH_f}$ and $z|_{\oH_f}$ are proper open subgroups ($z$: \cref{lem:p7o-comp-local}(d)); a group is not
the union of two proper subgroups, so by Chebotarev there are a prime $r\equiv1\bmod f$, a place $A\mid r$ and a Frobenius $\sigma$
at $A$ with $\kappa(\sigma)\ne0\ne z(\sigma)$. Both modules are finite; let $P$ be the finite set of the primes $r$ so chosen,
one for each pair.

\emph{Step 3 (choice of $p$).} By Step~1 with $T=\emptyset$ take $z_0\ne0$, $\ell z_0=0$. By \cref{lem:p7o-comp-local}(d) and
Chebotarev there are a prime $p\equiv1\bmod N\ell^\mu\prod_{r\in P}r$, $B\mid p$ and a Frobenius $\tau_0$ at $B$ with $z_0(\tau_0)\ne0$.
So $z_0$ is not trivial above $p$; $\emptyset$ is tight, hence $\{p\}$ is tight by \cref{lem:p7o-trivial-above}(b). Let
$(\kappa_S)_{S\subset P}$ be the cocycles of \cref{prop:p7o-kolsys} with $n=\mu$; by (K1), $\kappa_S\in\oK_{\{p\}\cup S}$.

\emph{Step 4 (descent).} We show: for $0\le i\le\mu$, $S\subset P$ with $|S|\le i$ and $\{p\}\cup S$ tight,
$\ell^i\kappa_S\in\oK_\emptyset$. For $i=\mu$, $\ell^\mu\kappa_S=0$. Let $i<\mu$ and assume the claim for $i+1$. By tightness it
suffices that $\ell^{i+1}\kappa_S=0$. Suppose $\kappa:=\ell^{i+1}\kappa_S\ne0$; by induction $\kappa\in\oK_\emptyset$, and
$\kappa(\gamma)=0$ with $\oUs_\psi(\gamma)-1$ a unit, so $\kappa$ does not vanish on $\oH_f$ (\cref{lem:p7o-sah}(c)). Step~1 with
$T=\{p\}\cup S$ ($|T|\le i+1\le\mu$) gives $w\ne0$, $\ell w=0$, trivial above $p$ and $S$. Step~2 gives $r\in P$, $A\mid r$ and a
Frobenius $\sigma$ at $A$ with $\kappa(\sigma)\ne0\ne w(\sigma)$; so $w$ is not trivial above $r$, $r\notin S$, and
$\{p\}\cup S\cup\{r\}$ is tight (\cref{lem:p7o-trivial-above}(b)). By induction $\ell^{i+1}\kappa_{S\cup r}\in\oK_\emptyset$, so it
vanishes on $I_A\cap\oH_N=I_A$. By (K3), $\kappa(\sigma)=\ell^{i+1}\kappa_{S\cup r}(\tau)=0$ for some $\tau\in I_A$, a contradiction.

\emph{Step 5.} With $i=0$, $S=\emptyset$: $\kappa_\emptyset\in\oK_\emptyset$ vanishes on $I_B\subset\oH_N$. By (K4),
$\theta_\mu=0$ in $\oA_\mu$, so by \cref{lem:p7o-theta} $\ell^\mu\mid(a^{e+1}-1)X_e$ in $\cO$, hence $\ell^\mu\mid X_e$ in $\Z$
($a^{e+1}-1$ is a unit, $X_e\in\Z$): $v_\ell(X_e)\ge\mu$, a contradiction.
\end{proof}

\begin{corollary}[\NumberTag{IW}\,\NumberTag{GAL}]\label{cor:p7o-large}
If $e\ge1$, $N+e+3\le y$ and $\ell>y^2$, there is a set of at most $\varphi(N)^2(y^6+1)\le y^{20}$ elements of $G_E$ such that every
$x\in\Shaodd_{e,\nu}(\cO)$ vanishing on it is zero.
\end{corollary}
\begin{proof}
$\ell>y^2\ge N+e+3$. Take the elements $\beta(\sigma_t,\gamma_{\psi,i})\in\oH_N\subset G_E$ ($t\in(\Z/N)^\times$, $\psi$ odd,
$\gamma_{\psi,i}$ from \cref{prop:p7o-kolyvagin}); $\mu\le\log_2X_e+1\le y^6+1$. If $x$ vanishes on them, every odd $z_\psi$ of
\cref{prop:p7o-split} vanishes at the $\gamma_{\psi,i}$, hence is $0$, so $4\varphi(N)x=0$; as $\ell>y^2>4y\ge4\varphi(N)$ and
$\ell^\nu x=0$, $x=0$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:p7o-odd-precise}}{the theorem}}\label{subsec:p7o-proof}
Let $X_e$ ($0<e<t$) be as in \cref{prop:p7o-Xe}, $Y_e=16\varphi(N)X_e^2$, $X=h_E\prod_{0<e<t}Y_e^{y^{20}}$.
\emph{Size.} $16\varphi(N)\le2^{2y^6}$ and $X_e\le2^{y^6}$, so $Y_e\le2^{4y^6}$; there are at most $y$ factors, so
$X\le h_E(2^{4y^6\cdot y})^{y^{20}}=2^{4y^{27}}h_E$.
\emph{$e=0$.} \Cref{prop:p7o-e0}: $\olen\Shaodd_{0,\nu}\le v_\ell(h_E)\le v_\ell(X)$.
\emph{$e\ge1$.} $Y_e$ kills $\Shaodd_{e,\nu}(\cO)$ for every $\ell$ (\cref{prop:p7o-annihilation}). If $\ell\le y^2$,
$\Shaodd_{e,\nu}$ is detected by at most $y^{20}$ points (\cref{prop:p7o-small}); if $\ell>y^2$, by \cref{cor:p7o-large}. By
\cref{lem:p7o-length}, $\olen\Shaodd_{e,\nu}(\cO)\le y^{20}v_\ell(Y_e)\le v_\ell(X)$. \qed

\emph{For the assembly} (\cref{lem:p7-sizes}(c)): for every finite set $T$ of primes,
$\sum_{\ell\in T}v_\ell(X)\log\ell\le\log X\le4(\NE+t+3)^{27}\log2+\log h_E$, as stated there.

\begin{remark}[Bounds from the Iwasawa main conjecture]\label{rem:p7o-mainconj}
For odd $\ell$ the Iwasawa main conjecture over $\Q$ (Mazur--Wiles \cite[Ch.~1, \S9, Theorem, p.~214]{MazurWiles1984}, for odd $p$ and even primitive characters of conductor not divisible by
$p^2$; at finite level \cite[Ch.~1, \S10, Thm.~2, p.~216]{MazurWiles1984}, for odd $\chi\ne\omega$ and $p\nmid[F:\Q]$; for $\Q(\zeta_p)$, $p$ odd, see also \cite[Thm.~15.14, p.~348]{Washington1997}) and for all $\ell$
including $2$ Greither's version \cite[Thm.~3.2, p.~469]{Greither1992} (odd characters of abelian fields) give, after a descent to
finite level and to the twists $\cyc^{-e}$, the \emph{orders} of the relevant odd eigenspaces in terms of $L(-e,\psi)$, hence a
sharper bound for each $\ell$. We do not take this route: it needs the full main conjecture where only an upper bound is used,
the descent (Tate twist, co-invariants, the sign issues at $\ell=2$, the passage from classes to the cocycle module of
\cref{def:p7o-sha}) is not in the literature in the needed form, and the uniformity in $\ell$ would still have to be extracted.
The argument above uses neither, as does the formal proof.
\end{remark}
\providecommand{\rAd}{\mathfrak A}          %
\providecommand{\rZad}{Z^1_{u}}             %
\providecommand{\rFitt}{\operatorname{Fitt}}
\providecommand{\rlen}{\operatorname{len}}
\providecommand{\rcost}{\mathrm{cost}}
\providecommand{\rsel}{\mathrm{sel}}
\providecommand{\rram}{c_{\rm ram}}
\providecommand{\rXJ}{X_{J}}
\providecommand{\rtr}{\operatorname{tr}}
\providecommand{\rLam}{\mathsf{\Lambda}}

\section{Ribet's method with congruent blocks and ties}\label{sec:p7-ribet}

\subsection*{What is proved}
This section proves \cref{thm:p7-ribet} (C5.8) in the precise form \cref{thm:p7r-ribet-precise} below, and, in
\cref{subsec:p7r-auxlevel}, \cref{thm:p7-auxlevel} (C5.9). The first is a statement about finitely many
$\ell$-adic Galois representations $u_x$ of $G_E$ of rank $n+t'$, some of which (the \emph{lifts}) have the trace of a
twisted row $\psi R_x$ plus the string of characters $\cyc^{-e}$, $0\le e<t'$: there is one element $f$ of an
algebra of polynomial families in tie variables $X_j$ (one variable for each Taylor--Wiles place $w_j$ of a
triangle) that multiplies every function $x\mapsto\det(1-u_x(g))$ into a prescribed ``trace ideal'', has on the
lifts no monomial properly dividing $\prod_jX_j$, and whose coefficient $d$ of $\prod_jX_j$ at one lift $\pi$
satisfies
\[
v(d)+2v(\NGL)\ \le\ \rsel+2t'\rram+n\cdot\locl+\errl .
\]
The second turns such a coefficient into an operator that clears the denominator of the orthogonal projection onto the
space of lifts.

\subsection*{Why it is needed}
A denominator of the projection onto the space $L_j(\vartheta)$ of lifts is a congruence between lifts and forms
orthogonal to them. Ribet's method turns a congruence into a Galois cohomology class. Here the classes must be
\emph{counted}, not only shown to exist, and the count must be paid for by quantities whose sum over all primes $\ell$ is
below the budget $\Bnull$. \Cref{thm:p7r-ribet-precise} is the counting statement: the price of the congruence is the
length of a twisted Selmer group ($\rsel$), the ramification of the twist ($2t'\rram$), the local loss above $\ell$
($n\cdot\locl$), and the error $\errl$, which collects the odd classes of the Tate twists, the level and the
group orders, and the cost of the triangle that replaces the (unbounded) even classes. In the reading of the proof
through three mechanisms, this section is the heart of \emph{cost control}.

\subsection*{What it depends on}
The rows and their lattices (\cref{thm:p7-rows,thm:p7-balanced,thm:p7-twist}, \cref{sec:p7-galois,sec:p7-selmer,sec:p7-twist}),
the local loss for Ribet classes (\cref{thm:p7-localloss}(b), \cref{sec:p7-localloss}), the triangle of
Taylor--Wiles places (\cref{thm:p7-even}, \cref{sec:p7-even}) and the odd classes (\cref{thm:p7-odd},
\cref{sec:p7-odd}). The exact forms used are listed in \cref{subsec:p7r-inputs}. The algebra
(\cref{subsec:p7r-algebra,subsec:p7r-fitting,subsec:p7r-firstorder}) uses nothing but linear algebra over a discrete
valuation ring.

\subsection*{The main idea}
Consider the group algebra $\rLam[G]$, $\rLam=\cO[X_j:j\in J]$, acting on all $u_x$ at once. Ribet's construction
produces a matrix $B$ whose rows are ``tied'': each row gives an element of the augmentation ideal that lies, modulo
the trace ideal, in the left ideal generated by a normalising element $\rho_0$. Cramer's rule (in the form of the
Cayley--Hamilton theorem for block matrices, made integral by Amitsur's formula) gives a polynomial $P$ with
$P(0)=\det B$ and $I\,P(\rho_0)$ inside the trace ideal; the Ribet element is $f=\tr\rho(\rho_1P(\rho_0))$, with $\rho_1$ a
projector to the trivial character. At a lift $f$ is $\det B$, read through the block decomposition. The matrix $B$ is
assembled from two pieces: on the irreducible block, a matrix whose determinant is bounded by the length of the module
of cocycles of the block that obey all relations satisfied by the $u_x$ (a twisted Selmer group plus a local loss);
on the characters, matrices whose determinants lie in Fitting ideals that the triangle of Taylor--Wiles places forces
to contain $\prod_{j}X_j$ times an element of bounded valuation. The characters may be congruent to each other and to
the block modulo $\ell$; nothing in the argument separates them residually. The price of separating them
$\ell$-adically is the constant $C=\ell^{hh_0}$, paid a bounded number of times.

\subsection*{Where it is used}
\Cref{thm:p7r-ribet-precise} is used only in \cref{subsec:p7r-auxlevel} (C5.9), and C5.9 only in
\cref{sec:p7-denominators} (C5.10).

\subsection*{Relation to the literature}
Ribet's lemma \cite{Ribet1976} produces one non-split extension from an irreducible lattice whose
reduction has two constituents; Mazur--Wiles \cite[Introduction, \S1, p.~181; Ch.~5]{MazurWiles1984} (Galois representations in upper triangular $\GL_2(R)$ over finite rings
$R$, from the kernel of the Eisenstein ideal) and Urban \cite{Urban2001} produce modules of extensions, and
Bella\"iche--Chenevier \cite[\S1.5]{BellaicheChenevier2009} (we cite the arXiv version math/0602340v2; all section, theorem and page
numbers below are those of that version) give the general form for \emph{residually multiplicity free}
pseudocharacters. Their theory does not apply here, for two independent reasons, both of which occur for small $\ell$:
\begin{enumerate}[label=(\roman*)]
\item it assumes that the residual constituents $\bar\rho_i$ are pairwise non-isomorphic
\cite[\S1.1, p.~10, and Def.~1.4.1, p.~29]{BellaicheChenevier2009}. Our residual constituents include the characters
$\bar\cyc^{-e}$, $0\le e<t'$, and $\bar\cyc^{-e}=\bar\cyc^{-e'}$ whenever $(\ell-1)\mid e-e'$, which happens for every
$\ell\le t'$; for rows of rank $n=1$ (main pairs) the block $\psi\bar R$ is itself a character and may coincide with
one of them;
\item it assumes that $d!$ is invertible in the residue field \cite[\S1.1, p.~10]{BellaicheChenevier2009}, $d=n+t'$ the
dimension; this fails for $\ell\le n+t'$.
\end{enumerate}
Moreover their Ribet lemma \cite[Thm.~1.5.5, p.~35, and Thm.~1.5.6, p.~36]{BellaicheChenevier2009} is qualitative: it
identifies a module of extensions with the dual of $A_{i,j}/A'_{i,j}$, the reducibility ideal being
$\sum T(A_{i,j}A_{j,i})$ \cite[Prop.~1.5.1, p.~32]{BellaicheChenevier2009}. What we need is a \emph{length bound with tie
variables}, read off one coefficient of a polynomial. For $\ell>n+t'$ and $\ell-1\ge t'$ (and $n\ge2$) the generalised
matrix algebra language of \cite[\S1.3]{BellaicheChenevier2009} applies and would shorten the description of the
``adapted cocycles'' of \cref{def:p7r-adapted} (they are the linear forms on the off-diagonal modules $A_{i,j}$); since
the argument below must cover all $\ell$ uniformly, we do not use it. Fitting-ideal forms of Ribet's method are known
for distinct constituents in any rank and for congruent characters in rank two (Dasgupta--Kakde--Silliman--Wang
\cite{Dasgupta2023}); the statement here, with congruent constituents in any rank and tie variables, has no
published counterpart that we know of.

\subsection{Conventions}\label{subsec:p7r-conventions}
$\cO$ is a coefficient ring (\cref{subsec:p7-notation}) with uniformiser $\varpi$ and fraction field $K$; $v_\cO$ is the
valuation of $\cO$ with $v_\cO(\varpi)=1$, and $v=v_\cO/v_\cO(\ell)$ is the valuation with $v(\ell)=1$; $\rlen_\cO$ is the
length of $\cO$-modules and $\rlen=\rlen_\cO/v_\cO(\ell)$ the normalised length of \cref{subsec:p7-notation}. For an $\cO$-module
$Z$ and $a\in\cO$, $Z[a]$ is the $a$-torsion; for submodules $Z,Z'$ of one module, $\rlen(Z/Z')$ means $\rlen(Z/(Z\cap Z'))$.
For $B\in M_N(M_\sigma(A))$ we write $\det B$ for the determinant of the $N\sigma\times N\sigma$ matrix obtained by
flattening the blocks. $G$ is a group; $\cO[G]$ its group algebra. For a finite set $J$ we put $\rLam=\cO[X_j:j\in J]$
and $X_J=\prod_{j\in J}X_j$; for $S\subseteq J$, $X_S=\prod_{j\in S}X_j$. A polynomial \emph{has no monomial properly
dividing $X_J$} if its coefficients at the $X_S$, $S\subsetneq J$, vanish.

\subsection{Inputs from other sections}\label{subsec:p7r-inputs}
We record the exact form in which results of other sections are used. Where the form below is more precise than the
statement in \cref{sec:p7-statements}, it is the form proved in the section named (and in the formal proof).

\begin{definition}[Adapted cocycles]\label{def:p7r-adapted}
Let $(u_x)_{x\in Y}$ be a finite family of representations $u_x\colon G\to\GL_{\sigma}(\cO)$ and let $\rho\colon
G\to\GL_m(\cO)$ be a representation. Let $B$ be an $\cO$-module ($\cO/a$ or $K/\cO$). A cocycle $c\colon G\to B^m$ for
$\rho$ is \emph{$u$-adapted} if $\sum_g\theta_g c(g)=0$ for every finitely supported $\theta\colon G\to\cO$ with
$\sum_g\theta_g(u_x(g)-1)=0$ for all $x\in Y$. Equivalently, $c$ factors as $c(g)=\lambda\bigl((u_x(g)-1)_x\bigr)$ for an
$\cO$-linear map $\lambda$ from the $\cO$-span $\rAd\subseteq\prod_xM_\sigma(\cO)$ of the families $(u_x(g)-1)_x$ to $B^m$.
We write $\rZad(\rho,B)$ for the module of $u$-adapted cocycles and, for $T\subseteq G$ and $\gamma\in G$,
$\rZad(\rho,B)_{T,\gamma}$ for those vanishing on $T$ and at $\gamma$.
\end{definition}
These are the ``Ribet classes'' of \cref{thm:p7-localloss}(b). Two properties are used repeatedly: an adapted cocycle
vanishes at every $g$ with $u_x(g)=1$ for all $x$ (take $\theta=\delta_g$); and if all $u_x$ are trivial on a subgroup
$H$, an adapted cocycle is a homomorphism on $H$ that vanishes identically.

We use the following inputs from the readable edition of the formal proof.

\begin{enumerate}[label=\textbf{(I\arabic*)},leftmargin=*]
\item\label{inp:rows} \emph{(Rows; \cref{thm:p7-rows,def:p7-row}.)} The rows $R$ used below are rows in the sense of
\cref{def:p7-row}; we use only (Row1) (non-degenerate trace form), (Row2) (unramified outside $\ell M$), (Row5) (big image:
for all large $\cO$ the $\cO$-span of the image of every stable lattice is the full matrix algebra) and, through
\cref{thm:p7-twist}(ii), the existence of $\gamma\in G_E$ in inertia at a place prime to $\ell$ acting on a lattice of
$\psi R$ by a scalar $\zeta$ with $\zeta-1\in\cO^\times$.

\item\label{inp:type} \emph{(Representations of a type; \cref{thm:p7-F1} and \cref{prop:p7g-iwahori}.)} For a descent pair
$V$ of ranks $n<n+t'$ with labels $c$ forming a lift setting for $\vartheta$, an auxiliary set $Q$ and a finite set $W$ of
further places outside $S_\ell$, a \emph{representation of the type $(V,c)$ and level $Q\cup\overline Q\cup W\cup\overline
W$} is a continuous conjugate self-dual $u\colon G_E\to\GL_{n+t'}(\Qlbar)$,
$\tr u(g^{\cc})=\cyc(g)^{1-t'}\tr u(g^{-1})$, with non-degenerate trace form, unramified outside
$\ell M\cup Q\cup\overline Q\cup W\cup\overline W$, potentially crystalline above $\ell$ with the Hodge--Tate weights of the
type,
such that at each chosen place $w$ and at $\bar w$ inertia acts through the roots of
$c'_w\cdot(X-1)^{t'}$ in the sense of \cref{prop:p7g-iwahori}(a) (at $\bar w$: through the roots of $P_{C,\bar s}$, $\bar s=\cc s^{-1}\cc$; above $\ell$: on $D_{\rm pcris}$, every polynomial vanishing at those roots killing),
and every $g$ in inertia above $M$ and prime to $\ell$ satisfies $u(g)^{\NGL}=1$.
The Galois
representations of the Hecke eigensystems at the auxiliary levels of \cref{subsec:p7r-auxlevel}, normalised as in
\cref{sec:p7-galois}, are of this kind, and on inertia above $Q\cup\overline Q$ they satisfy $(u(g)-\psi(g))(u(g)-1)=0$
.

\item\label{inp:loss} \emph{(Local loss for Ribet classes; \cref{thm:p7-localloss}(b) = \cref{thm:p7l-ribet-classes}.)}
Let $u_x$ ($x\in Y$) be lattices in representations of a type as in \ref{inp:type}, and let $u_\pi=T\oplus\bigoplus_{e<t'}\cO(-e)$
be block diagonal, $T$ agreeing above $\ell$ with a lattice in a row of rank $n$. For $\varrho\in\{T\}\cup\{\cO(-e)\}$
and $a\in\cO\smallsetminus\{0\}$ let $\rcost_{\rm loc}(\varrho,a)$ be the length of $\rZad(\varrho,\cO/a)$ modulo the adapted
cocycles that satisfy the Bloch--Kato condition at every place above $\ell$ (``crystalline colength''). Then for all large
$\cO$ there are numbers $\lambda_T,\lambda_e\ge0$ with
$\rcost_{\rm loc}(T,a)\le\lambda_T$, $\rcost_{\rm loc}(\cO(-e),a)\le\lambda_e$ for all $a$, and
\[
\lambda_T+\sum_{e<t'}\lambda_e\ \le\ n\cdot\locl .
\]
(The per-place bound
$\delta_w\le[E_w:\Ql]\operatorname{rk}\cdot\lambda_\ell/x$ is \cref{thm:p7-localloss}(a). The summation is
$\sum_{w\mid\ell}[E_w:\Ql]\,(n+t'/t)\lambda_\ell\le 2f\cdot 2n\lambda_\ell=n\cdot\locl$, using $t'\le t$, $n\ge1$ and
$\sum_{w\mid\ell}[E_w:\Ql]=2f$.)

\item\label{inp:triangle} \emph{(Triangle; \cref{thm:p7-even}.)} Let $0<t'\le t$ and $h_0\le v(\NGL)$, with
$h_0=0$ unless $\ell\le h^2$, and let $g_0$ be as in \cref{thm:p7-even}. There are a finite totally ordered set $J$, a
monotone map $\mathrm{ty}\colon J\to\{1,\dots,t'-1\}$ and, for every $\nu\ge1$, places $w_j$ ($j\in J$) outside $S_\ell$, split
over $\Ep$, with $\Nm w_j\equiv1\pmod{\ell^\nu}$, tame generators $\tau_j$ and elements $\varphi_j$ fixing $\mu_{\ell^\nu}$,
such that, with $C:=\ell^{hh_0}$ ($h=r^8$):
\begin{enumerate}[label=(\alph*)]
\item \emph{(separation)} $\prod_{e'\ne e,\,e'<t'}(\cyc(g_0)^{-e}-\cyc(g_0)^{-e'})$ divides $C$ in $\Zl$ for every $e<t'$;
\item \emph{(test points)} there is a finite set $s\subseteq G_E$ of elements with trivial cyclotomic character such that
$(\#J+\#s+1)\,hh_0\le h^{22}h_0$, and every cocycle $G_E\to(\cO/\ell^\nu)(-e)$ unramified outside $\ell$ and vanishing at
$g_0$ and on $s$ is zero;
\item \emph{(triangle cost)} for every $e<t'$ and every $\cO$-module $Z$ of cocycles $G_E\to(\cO/\ell^\nu)(-e)$ that are
unramified outside $\ell$ and the $w_j,\bar w_j$, and such that $(\cyc(g_0)^{-e}-1)z(g_0)=0$ for each $z\in Z$
unramified outside $\ell$, $Z$ has \emph{triangle cost}
\[
\rlen_\cO\bigl(Z/(Z\cap Z^1_f)\bigr)+\rlen_\cO\Shaodd_{e,\nu}(\cO)
\]
along $\{j:\mathrm{ty}(j)=e\}$ with constant $C$ (\cref{def:p7r-triangle-cost}), for the elements
$\tau_j^+=\tau_j$, $\tau_j^-=(\tau_j^{\cc})^{-1}$, $\varphi_j^+=\varphi_j$, $\varphi_j^-=(\varphi_j^{\cc})^{-1}$; here $Z^1_f$
denotes the cocycles satisfying the Bloch--Kato condition above $\ell$.
\end{enumerate}
 In (c), for $e=0$ the set
$\{j:\mathrm{ty}(j)=0\}$ is empty and the statement is a bound by unramified homomorphisms; (c) is the form in which
\cref{thm:p7-even} is consumed, with $\len(\mathcal S/\mathcal S[\ell^{h_0}])$ there replaced by the module modulo its
$C$-torsion here.

\item\label{inp:odd} \emph{(Odd classes; \cref{thm:p7-odd}.)} $\rlen\Shaodd_{e,\nu}(\cO)\le v_\ell(X)$ for all $e<t$,
$\nu\ge1$ and all large $\cO$.

\item\label{inp:dict} \emph{(Dictionary; \cref{lem:p7-dictionary}.)} For a lattice $T$ in $\psi R$ on which some
$\gamma$ acts by a scalar $\zeta$ with $\zeta-1\in\cO^\times$, the module of cocycles $G_E\to T\otimes K/\cO$ that are
unramified outside $\ell MQ\overline Q$, satisfy the Bloch--Kato condition above $\ell$ and vanish at $\gamma$ maps
isomorphically onto $\Sel_Q(T\otimes K/\cO)$. (A coboundary vanishing at $\gamma$ is zero, because $(\zeta-1)m=0$ forces
$m=0$.)
 We write
$\rsel(T)$ for this length.

\item\label{inp:iwahori} \emph{(Auxiliary places; \cref{prop:p7g-iwahori}.)} Used only in
\cref{subsec:p7r-auxlevel}; stated there.
\end{enumerate}

\begin{definition}[Triangle cost]\label{def:p7r-triangle-cost}
Let $Z$ be an $\cO$-module of functions $G\to B$, let $\tau_j^\pm,\varphi_j^\pm\in G$ ($j\in J$, $J$ totally ordered), let
$I\subseteq J$, $C\in\cO$ and $b\ge0$. We say that $Z$ \emph{has triangle cost $b$ along $I$ with constant $C$} if there is a
set $A\subseteq G$ such that, writing $Z_0=\{z\in Z:z|_A=0\}$:
\begin{enumerate}[label=(\alph*)]
\item for $j\in I$ and $z\in Z_0$: if $z(\tau_i^+)=z(\tau_i^-)$ for all $i<j$ and $z(\varphi_i^+)=z(\varphi_i^-)$ for all
$i<j$ in $I$, then $C\bigl(z(\tau_j^+)-z(\tau_j^-)\bigr)=0$;
\item for every submodule $S\subseteq Z_0$ whose members vanish at all $\tau_j^\pm$ and satisfy
$z(\varphi_j^+)=z(\varphi_j^-)$ for $j\in I$,
$\ \rlen_\cO(Z/Z_0)+\rlen_\cO(S/S[C])\le b$.
\end{enumerate}
A set $s\subseteq G$ \emph{detects} $Z$ if the only $z\in Z$ vanishing on $s$ is $0$.
\end{definition}

\subsection{Cayley--Hamilton, Amitsur's formula and the Ribet polynomial}\label{subsec:p7r-algebra}
In this subsection $R\to L$ is a homomorphism of commutative rings, $L$ is a $\Q$-algebra, $\Lambda$ is an $R$-algebra (not
necessarily commutative) and $\rho\colon\Lambda\to M_\sigma(L)$ is a homomorphism of $R$-algebras. ``In $R$'' means ``in
the image of $R$ in $L$''. We write $c_k(M)$ for the coefficients of the characteristic polynomial of a square matrix $M$.

\begin{lemma}[\NumberTag{LIN}\enspace Amitsur's formula]\label{lem:p7r-amitsur}
Let $a_1,\dots,a_k\in M_m(L)$ and let $t$ be a variable. In $L[[t]]$,
\[
\det\Bigl(1-t\sum_{i}a_i\Bigr)=\prod_{w}\det\bigl(1-t^{|w|}\,w(a_1,\dots,a_k)\bigr),
\]
the product running over the Lyndon words $w$ in the letters $1,\dots,k$ (the primitive words that are least in
their class under cyclic rotation), $|w|$ the length and $w(a)$ the corresponding product. Consequently, if
$M\subseteq\Lambda$ is closed under multiplication, spans $\Lambda$ over $R$, and $c_k(\rho(\mu))\in R$ for all
$\mu\in M$ and $k$, then $c_k(\rho(\lambda))\in R$ for every $\lambda\in\Lambda$.
\end{lemma}
\begin{proof}
For a matrix $A$ over the $\Q$-algebra $L$, $\log\det(1-tA)=-\sum_{n\ge1}\tr(A^n)t^n/n$ in $L[[t]]$ (both sides have the
same derivative $-\tr(A(1-tA)^{-1})$ and vanish at $t=0$). Take $A=\sum_ia_i$; then $\tr(A^n)$ is the sum of $\tr u(a)$ over
all words $u$ of length $n$. Every word is uniquely $u=w'^{\,q}$ with $w'$ primitive, and the cyclic rotations of $u$ are
the $|w'|$ distinct words $w''^{\,q}$, $w''$ a rotation of $w'$; they all have the same trace and exactly one $w''$ is a
Lyndon word $w$. Hence
\[
\sum_{n\ge1}\frac{\tr(A^n)}{n}t^n=\sum_{w}\sum_{q\ge1}\frac{|w|\,\tr(w(a)^q)}{q|w|}\,t^{q|w|}
=-\sum_w\log\det\bigl(1-t^{|w|}w(a)\bigr),
\]
and exponentiating gives the identity (the product converges $t$-adically, as there are finitely many Lyndon words of each
length). For the consequence write $\lambda=\sum_ir_i\mu_i$ with $r_i\in R$, $\mu_i\in M$, and apply the identity to
$a_i=\rho(r_i\mu_i)$: every word $w(a)$ is a product of the $r_i$ times $\rho$ of an element of $M$, so the coefficients of every
factor, and hence of $\det(1-t\rho(\lambda))$, lie in $R$; these are the $c_k(\rho(\lambda))$ up to sign.
\end{proof}
The identity is due to Amitsur \cite{AmitsurCharpoly}; the proof above is written out in full.

\begin{lemma}[\NumberTag{LIN}\enspace Cramer's rule over $\Lambda{[X]}$]\label{lem:p7r-cramer}
Suppose $c_k(\rho(\lambda))\in R$ for all $\lambda\in\Lambda$. Extend $\rho$ coefficientwise to $\Lambda[X]\to M_\sigma(L[X])$
and to $N\times N$ matrices, flattening blocks. For every $B\in M_N(\Lambda[X])$ there are $P\in R[X]$ and
$B'\in M_N(\Lambda[X])$ with $\rho(B'B)=P\cdot1$ and $P(0)=\det\rho(B(0))$.
\end{lemma}
\begin{proof}
The constants $\Lambda\subseteq\Lambda[X]$ are closed under multiplication and span $\Lambda[X]$ over $R[X]$, so by
\cref{lem:p7r-amitsur} (over $R[X]\to L[X]$) every $\rho(p)$, $p\in\Lambda[X]$, has characteristic polynomial over $R[X]$. The
matrices in $M_N(\Lambda[X])$ with only one nonzero row are closed under multiplication and span $M_N(\Lambda[X])$. If $Q$ has
only the row $q$, the flattened $\rho(Q)$ is $\mathrm{col}\cdot\mathrm{row}$, where $\mathrm{row}$ is the $q$-th block row of $\rho(Q)$ and
$\mathrm{col}$ the inclusion of the $q$-th block; since $\mathrm{row}\cdot\mathrm{col}=\rho(Q_{qq})$, the characteristic polynomials agree up to
a power of the variable, so they lie in $R[X]$. By \cref{lem:p7r-amitsur} again, $\rho(B)$ has characteristic
polynomial $\sum_{i=0}^m c_iT^i$ with $c_i\in R[X]$, $m=N\sigma$. By Cayley--Hamilton, $\rho(B)\cdot(-1)^{m-1}\sum_{i\ge1}
c_i\rho(B)^{i-1}=\det\rho(B)\cdot1$. Put $B'=(-1)^{m-1}\sum_{i\ge1}c_iB^{i-1}$ and $P=\det\rho(B)=(-1)^mc_0\in R[X]$; then
$\rho(B'B)=P\cdot1$, and $P(0)=\det\rho(B(0))$ because $\rho$ commutes with $X\mapsto0$.
\end{proof}

\begin{proposition}[\NumberTag{ABS}\enspace Ribet polynomial]\label{prop:p7r-ribet-poly}
Suppose $c_k(\rho(\lambda))\in R$ for all $\lambda\in\Lambda$. Let $\mathfrak a\subseteq\Lambda$ be a two-sided ideal containing
$\ker\rho$, let $y\in\Lambda^N$, let $I=\sum_i\Lambda y_i$ be the left ideal it spans, let $\rho_0\in\Lambda$ and let $B\in M_N(\Lambda)$
with $(By)_i\in\mathfrak a+I\rho_0$ for all $i$. Then there is $P\in R[X]$ with $P(0)=\det\rho(B)$ and $I\,P(\rho_0)\subseteq\mathfrak a$.
Moreover $\tr\rho(\rho_1P(\rho_0))\in R$ for every $\rho_1\in\Lambda$, and if $z_0\in I$ has $\rho(z_0)=D\cdot1$ with $D\in R$,
then $D\,\tr\rho(\rho_1P(\rho_0))=\tr\rho(a)$ for some $a\in\mathfrak a$.
\end{proposition}
\begin{proof}
Write $(By)_i=a_i+\sum_kB_{1,ik}y_k\rho_0$ with $a_i\in\mathfrak a$ and $B_1\in M_N(\Lambda)$, and put $B_X=B-XB_1\in M_N(\Lambda[X])$.
Let $\Lambda[X]$ act on $\bar\Lambda=\Lambda/\mathfrak a$ by letting $\lambda\in\Lambda$ act by left multiplication and $X$ by right
multiplication by $\bar\rho_0$; these commute. Then $B_X\bar y=0$. Take $P,B'$ from \cref{lem:p7r-cramer} for $B_X$. Since
$\mathfrak a\supseteq\ker\rho$, two elements of $\Lambda[X]$ with the same image under $\rho$ (coefficientwise) act in the same way on
$\bar\Lambda$; so $B'B_X$ acts as the scalar matrix $P$, and $P\cdot\bar y_i=\overline{y_iP(\rho_0)}=0$, i.e.\
$y_iP(\rho_0)\in\mathfrak a$; as $\mathfrak a$ is a left ideal, $IP(\rho_0)\subseteq\mathfrak a$. Further $P(0)=\det\rho(B_X(0))=\det\rho(B)$. The
trace of $\rho(\rho_1P(\rho_0))$ is $-c_{\sigma-1}$ of it, in $R$. Finally $a=\rho_1z_0P(\rho_0)\in\mathfrak a$ and
$\rho(a)=D\rho(\rho_1P(\rho_0))$.
\end{proof}

Now let $\cO$ be a commutative ring, $Y$ a finite set, $u_x\colon\cO[G]\to M_\sigma(\cO)$ ($x\in Y$) representations, $L\supseteq\cO$ a
field of characteristic $0$, $J$ a finite set, and let $S\subseteq\prod_{x\in Y}L[X_J]$ be an $\cO$-subalgebra containing
the constant families $X_j$ and the families $x\mapsto c_k(u_x(g))$ for $g\in G$. Let $\mathcal J\subseteq\prod_xL[X_J]$ be an
$S$-submodule. Elements of $\rLam[G]$, $\rLam=\cO[X_J]$, act through $u_x$ coefficientwise; we write $u_x(w)\in M_\sigma(\rLam)$.
Let $\mathfrak t\subseteq\rLam[G]$ be the left ideal spanned by the $w$ such that $x\mapsto\tr u_x(wg)$ lies in $\mathcal J$ for every
$g\in G$ (the \emph{trace left ideal}).

\begin{proposition}[\NumberTag{LIN}\enspace Ribet element of a matrix of tied rows]\label{prop:p7r-ribet-element}
Let $y\in\rLam[G]^N$ with $I=\sum\rLam[G]y_i$, let $\rho_0,\rho_1\in\rLam[G]$ and $B\in M_N(\rLam[G])$ with $(By)_i\in\mathfrak t+I\rho_0$.
Let $\mathcal X\subseteq Y$, and suppose that for $x\in\mathcal X$, $u_x=\varrho_x\oplus\bigoplus_{e\in E}\xi_e$ in fixed coordinates, with
$\varrho_x$ of rank $n$ and characters $\xi_e$ ($E$ finite, $0\in E$), and that $\varrho_x(\rho_1)=0$, $\xi_e(\rho_1)=\mu_0\,\delta_{e,0}$ and
$\xi_0(\rho_0)=0$. Then there is $f\in S$ such that $f\cdot(x\mapsto\det u_x(w))\in\mathcal J$ for every $w\in I$, and for $x\in\mathcal X$
\[
f(x)=\mu_0\cdot\det\varrho_x(B)\cdot\prod_{e\in E}\det\xi_e(B).
\]
\end{proposition}
\begin{proof}
Let $\Lambda=S[G]$ and $\rho\colon\Lambda\to M_\sigma(\prod_xL[X_J])$ the family $g\mapsto(u_x(g))_x$; by hypothesis the group elements have
characteristic polynomials over $S$, they are closed under multiplication and span $\Lambda$, so \cref{lem:p7r-amitsur} (over
$S\to\prod_xL[X_J]$, a $\Q$-algebra) applies to all of $\Lambda$. Let $\mathfrak a=\{w\in\Lambda:\tr\rho(ws)\in\mathcal J\ \forall s\in\Lambda\}$; it is a
two-sided ideal (traces are cyclic) containing $\ker\rho$. The image of $\mathfrak t$ in $\Lambda$ lies in $\mathfrak a$ (traces are
$S$-linear in $s$), so \cref{prop:p7r-ribet-poly} gives $P\in S[X]$ with $P(0)=\det\rho(B)$ and $IP(\rho_0)\subseteq\mathfrak a$; put
$f=\tr\rho(\rho_1P(\rho_0))\in S$. For $w\in I$, the Cayley--Hamilton theorem for $\rho(w)$ (characteristic polynomial over $S$)
gives $v\in\Lambda$ with $\rho(vw)=D\cdot1$, $D=(x\mapsto\det u_x(w))\in S$; as $vw\in I$, \cref{prop:p7r-ribet-poly} gives
$Df=\tr\rho(a)$ with $a\in\mathfrak a$, hence $Df\in\mathcal J$. For $x\in\mathcal X$, $u_x(\rho_1\rho_0)=0$ blockwise ($\varrho_x(\rho_1)=0$,
$\xi_e(\rho_1)=0$ for $e\ne0$, $\xi_0(\rho_0)=0$). Writing $P(T)=P(0)+T\,P_1(T)$, we get
$u_x(\rho_1P(\rho_0))=P(0)(x)\,u_x(\rho_1)+u_x(\rho_1\rho_0)u_x(P_1(\rho_0))$, whose trace is $P(0)(x)\,\mu_0$. Finally $P(0)(x)$ is
the determinant of the flattened block matrix $u_x(B)$, which in the block coordinates is block diagonal with blocks
$\varrho_x(B)$ and $\xi_e(B)$.
\end{proof}

\subsection{Fitting ideals over $\cO[X_J]$}\label{subsec:p7r-fitting}
From now on $\cO$ is a complete discrete valuation ring (a coefficient ring). For a $\rLam$-submodule $N\subseteq\rLam^s$ let
$\rFitt(N)$ be the ideal of $\rLam$ generated by the determinants of the $s\times s$ matrices all of whose rows lie in $N$
(the zeroth Fitting ideal of $\rLam^s/N$). Let $\mathfrak m_X=(X_j:j\in J)\subseteq\rLam$, and write $F(0)\in\cO$ for the constant
term of $F\in\rLam$. Throughout, $\Phi\colon\cO^m\to\rLam^s$ is $\cO$-linear, $z\colon G\to\cO^m$ is a function, and
$p\in\cO\smallsetminus\{0\}$. For a submodule $N$ with $\Phi(p\cO^m)\subseteq N$ we put
\[
\mathcal F(N)=\{\Psi\circ z:\ \Psi\in\Hom_\cO(\cO^m,\cO/p),\ \Psi(\Phi^{-1}N)=0\},
\]
a module of functions $G\to\cO/p$ (the \emph{forms} of $N$); $N\subseteq N'$ implies $\mathcal F(N')\subseteq\mathcal F(N)$.

\begin{lemma}[\NumberTag{LIN}]\label{lem:p7r-fitt-basic}
\textup{(a)} $N\subseteq N'$ implies $\rFitt(N)\subseteq\rFitt(N')$.
\textup{(b)} If $N'=N+\rLam v$ and $a\,v\in N$ with $a\in\rLam$, then $a\,\rFitt(N')\subseteq\rFitt(N)$.
\textup{(c)} $\rFitt(N+\mathfrak q\rLam^s)\subseteq\rFitt(N)+\mathfrak q$ for every ideal $\mathfrak q$.
\textup{(d)} \emph{(duality)} Suppose $\Phi(p\cO^m)\subseteq N$, and let $V$ be a submodule of functions $G\to\cO/p$. Put
$W_V=\{w\in\cO^m:\Psi(w)=0$ for every $\Psi$ vanishing on $\Phi^{-1}N$ with $\Psi\circ z\in V\}$ and
$N_V=N+\rLam\Phi(W_V)$. Then $\varpi^{\lambda}\rFitt(N_V)\subseteq\rFitt(N)$ with
$\lambda=\rlen_\cO\bigl(\mathcal F(N)/(\mathcal F(N)\cap V)\bigr)$.
\textup{(e)} If $w\in\cO^m$ and $\Psi(w)=0$ for every $\Psi$ vanishing on $\Phi^{-1}N$, then $\Phi(w)\in N$.
\end{lemma}
\begin{proof}
(a) is clear. (b) A row of a matrix with rows in $N'$ is $n_k+\lambda_kv$; by multilinearity and since a determinant with two
rows proportional to $v$ vanishes, $\det=\det(n_k)_k+\sum_k\lambda_k\det(\ldots,v,\ldots)$, and $a\det(\ldots,v,\ldots)=
\det(\ldots,av,\ldots)\in\rFitt(N)$. (c) Expand in the same way modulo $\mathfrak q$. (e) $M=\cO^m/\Phi^{-1}N$ is a finitely
generated $\cO$-module killed by $p$, so it is a sum of modules $\cO/\varpi^a$ with $\varpi^a\mid p$, each of which embeds in
$\cO/p$; hence the $\Psi$ separate the points of $M$. (d) Let $M$ be as in (e) and $M^\vee=\Hom(M,\cO/p)$; the map
$\Psi\mapsto\Psi\circ z$ from $M^\vee$ onto $\mathcal F(N)$ has its kernel inside $\Xi_V=\{\Psi:\Psi\circ z\in V\}$, so
$\lambda=\rlen_\cO(M^\vee/\Xi_V)$. The image of $W_V$ in $M$ is the annihilator of $\Xi_V$, so by duality for finite
$\cO$-modules killed by $p$ its length is $\lambda$. Choose $\Phi^{-1}N=W_0\subset W_1\subset\dots\subset W_\lambda=W_V+\Phi^{-1}N$ with
$W_k=W_{k-1}+\cO w_k$ and $\varpi w_k\in W_{k-1}$, and apply (b) $\lambda$ times with $a=\varpi$, $v=\Phi(w_k)$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\,\NumberTag{LIN}\enspace Constant term]\label{lem:p7r-fitt-const}
Let $T\subseteq\rLam^s$ contain $\Phi(p\cO^m)$ and the vectors $\Phi(z(g))-e_g$ for $g$ in the index set $s$ (so that
$s\subseteq G$), let $T_0=T+\mathfrak m_X\rLam^s$ and $C\in\cO$. Then some $d\in\rFitt(T)$ has
\[
v_\cO(d(0))\le\rlen_\cO\bigl(\mathcal F(T_0)/\mathcal F(T_0)[C]\bigr)+\#s\cdot v_\cO(C).
\]
\end{lemma}
\begin{proof}
Apply \cref{lem:p7r-fitt-basic}(d) to $T_0$ and $V$ the $C$-torsion functions: $\varpi^\lambda\rFitt(K)\subseteq\rFitt(T_0)$ for
$K=(T_0)_V$, $\lambda$ the length in the statement. For $g\in s$, $Cz(g)\in W_V$, so $Ce_g=\Phi(Cz(g))-C(\Phi(z(g))-e_g)\in K$ and
$C^{\#s}=\det(C\cdot1)\in\rFitt(K)$. Hence $\varpi^\lambda C^{\#s}\in\rFitt(T_0)\subseteq\rFitt(T)+\mathfrak m_X$ by (c); write it $d+r$
with $d\in\rFitt(T)$, $r\in\mathfrak m_X$; then $d(0)=\varpi^\lambda C^{\#s}$.
\end{proof}

\begin{proposition}[\NumberTag{ABS}\,\NumberTag{LIN}\enspace Triangles and Fitting ideals]\label{prop:p7r-fitt-triangle}
Let $N\subseteq\rLam^s$ contain $\Phi(p\cO^m)$ and $\Phi(z(g))-e_g$ for $g\in s$, and let $\tau^\pm_j,\varphi_j^\pm\in G$ satisfy
$\Phi(z(\tau_j^\pm))-X_j\Phi(z(\varphi_j^\pm))\in N$ for all $j\in J$. Let $I\subseteq J$ be such that every $i<j\in I$ lies in $I$ or
has $X_i\rLam^s\subseteq N$. If $\mathcal F(N)$ has triangle cost $b$ along $I$ with constant $C$ (\cref{def:p7r-triangle-cost}),
then there is $F\in\rLam$ with $F\cdot X_I\in\rFitt(N)$ and $v_\cO(F(0))\le b+(\#I+\#s)\,v_\cO(C)$.
\end{proposition}
\begin{proof}
Let $A$ and $Z_0$ be as in \cref{def:p7r-triangle-cost} for $Z=\mathcal F(N)$. \emph{Stage 1.} Let $V$ be the functions vanishing
on $A$ and $K=N_V$; by \cref{lem:p7r-fitt-basic}(d), $e\,\rFitt(K)\subseteq\rFitt(N)$ with $v_\cO(e)\le\rlen_\cO(Z/Z_0)$, and
$\mathcal F(K')\subseteq Z_0$ for every $K'\supseteq K$. \emph{Stage 2.} Put $v_j=\Phi(z(\varphi_j^+)-z(\varphi_j^-))$. Going through $I$ in
increasing order, let $T_j=K+\sum_{i\in I,i<j}\rLam v_i$. We claim $CX_jv_j\in T_j$. Let $\Psi$ vanish on $\Phi^{-1}T_j$. For $i<j$,
$\Phi(z(\tau_i^+)-z(\tau_i^-))\equiv X_iv_i\pmod N$, and $X_iv_i\in T_j$ (either $i\in I$, or $X_i\rLam^s\subseteq N$); hence
$\Psi(z(\tau_i^+))=\Psi(z(\tau_i^-))$, and $\Psi(z(\varphi_i^+))=\Psi(z(\varphi_i^-))$ for $i<j$ in $I$. As $\Psi\circ z\in Z_0$, property (a)
of the triangle gives $C\Psi(z(\tau_j^+)-z(\tau_j^-))=0$; by \cref{lem:p7r-fitt-basic}(e), $\Phi(C(z(\tau_j^+)-z(\tau_j^-)))\in T_j$, and
subtracting $C$ times the tie gives $CX_jv_j\in T_j$. By \cref{lem:p7r-fitt-basic}(b) applied along $I$, the module
$T=K+\sum_{i\in I}\rLam v_i$ satisfies $\rFitt(T)\prod_{j\in I}(CX_j)\subseteq\rFitt(K)$. \emph{Stage 3.} \Cref{lem:p7r-fitt-const}
gives $d\in\rFitt(T)$ with $v_\cO(d(0))\le\rlen_\cO(\mathcal F(T_0)/\mathcal F(T_0)[C])+\#s\,v_\cO(C)$. The members of $\mathcal F(T_0)$
lie in $Z_0$, vanish at all $\tau_j^\pm$ (since $\Phi(z(\tau_j^\pm))\in N+X_j\rLam^s\subseteq T_0$) and agree at $\varphi_j^\pm$ for
$j\in I$ (since $v_j\in T$); by property (b), $v_\cO(e)+v_\cO(d(0))-\#s\,v_\cO(C)\le b$. Put $F=e\,C^{\#I}d$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace A block of bounded determinant]\label{lem:p7r-block-rows}
Let $\psi_0\colon A\to M_n(\cO)$ be a surjective homomorphism of $\cO$-algebras, $N\subseteq A^\iota$ a left $A$-submodule ($\iota$
finite), and suppose the vectors $w\in((K/\cO)^n)^\iota$ with $\sum_i\psi_0(t_i)w_i=0$ for all $t\in N$ form a module of length
$\le b$ over $\cO$. Then some $B\in M_\iota(A)$ with all rows in $N$ has $v_\cO(\det\psi_0(B))\le b$.
\end{lemma}
\begin{proof}
Let $\Sigma\subseteq\cO^{\iota\times n}$ be the $\cO$-span of all rows of all block matrices $\psi_0(t)$, $t\in N$. The vectors $w$ of the
statement form the annihilator of $\Sigma$ in $(K/\cO)^{\iota\times n}$; since it has finite length, $\Sigma$ has full rank and
$\rlen_\cO(\cO^{\iota\times n}/\Sigma)\le b$ (duality for finite $\cO$-modules). A basis of $\Sigma$, written as a square matrix, has
determinant of valuation $\rlen_\cO(\cO^{\iota\times n}/\Sigma)$. Since $\psi_0$ is onto, $\Sigma$ is the set of first block rows of the
$\psi_0(t)$, $t\in N$ (left multiplication by a preimage of a matrix unit moves any row to any position), and any $n$ vectors
of $\Sigma$ are the $n$ rows of one $\psi_0(t)$, $t\in N$ (sum of the corresponding left multiples). Grouping the basis in
blocks of $n$ gives $B$. (the formal proof argues modulo a power of $\varpi$ exceeding $b$ and lifts; the result is the same.)
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace From finite to divisible coefficients]\label{lem:p7r-divisible}
Let $u_x$ ($x\in Y$ finite) and $\varrho$ be representations of $G$ over $\cO$, $T\subseteq G$, $\gamma\in G$. If
$\rlen_\cO\rZad(\varrho,\cO/\varpi^M)_{T,\gamma}\le b$ for every $M$, then $\rlen_\cO\rZad(\varrho,K/\cO)_{T,\gamma}\le b$.
\end{lemma}
\begin{proof}
An adapted cocycle is determined by its values on finitely many $g$ (those whose families $(u_x(g)-1)_x$ span $\rAd$), so it is
killed by some nonzero $a'$. Let $a=\varpi^{b+1}$. Division by $a$ maps $\rZad(\varrho,\cO/a)_{T,\gamma}$ onto the $a$-torsion of
$V=\rZad(\varrho,K/\cO)_{T,\gamma}$ (lift values, using that $\cO/a\to K/\cO$, $x\mapsto x/a$, is injective with image the $a$-torsion), so
$\rlen_\cO V[a]\le b$. If $V\ne V[a]$, some element of $V$ has annihilator $\varpi^k$ with $k\ge b+2$, and then
$\rlen_\cO V[a]\ge b+1$; so $V=V[a]$.
\end{proof}

\subsection{Ribet's lemma to first order over a discrete valuation ring}\label{subsec:p7r-firstorder}

\begin{theorem}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace First-order Ribet lemma with congruent constituents and ties]\label{thm:p7r-first-order}
Let $\cO$ be a complete discrete valuation ring, $L\supseteq\cO$ a field of characteristic $0$, $G$ a group, $Y$ a finite set and
$u_x\colon G\to\GL_\sigma(\cO)$ ($x\in Y$) representations. Let $J$ be a finite totally ordered set, $S\subseteq\prod_{x\in Y}L[X_J]$ an
$\cO$-subalgebra and $\mathcal J$ an $S$-submodule. Assume:
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item\label{H:block} (constituents) $\mathcal X\subseteq Y$, $\pi\in\mathcal X$, and for $x\in\mathcal X$, $u_x=\varrho_x\oplus\bigoplus_{e<t'}\xi_e$ in fixed
coordinates, $\varrho_x$ of rank $n$, characters $\xi_e\colon G\to\cO^\times$ with $\xi_0=1$; the $\cO$-span of $\varrho_\pi(G)$ is $M_n(\cO)$;
\item\label{H:scalar} (scalars) for $x\in\mathcal X$ some $\gamma_x\in G$ has $\varrho_x(\gamma_x)=\zeta_x$, $\zeta_x-1\in\cO^\times$, and
$\xi_e(\gamma_x)=1$ for all $e$;
\item\label{H:trace} (trace ideal) $p\in\cO$ is nonzero; $\tau_k,\varphi_k\in G$ for $k=(j,\pm)\in J\times\{\pm\}$; $H_j\in\cO[X]$;
$S$ contains the constant families $X_j$ and $x\mapsto c_i(u_x(g))$; $\mathcal J$ contains $x\mapsto p\tr u_x(g)$ and
\[
x\mapsto\tr\bigl((u_x(\tau_k)-1)u_x(g)\bigr)-X_j\tr\bigl((u_x(\varphi_k)-1)H_j(u_x(\varphi_k))u_x(g)\bigr)
\]
for all $g\in G$ and $k=(j,\pm)$; and $H_j(\xi_e(\varphi_k))\equiv1\pmod p$ for all $e,k$;
\item\label{H:sep} (separation) $a\in G$, $C\in\cO$, $\prod_{e'\ne e}(\xi_e(a)-\xi_{e'}(a))\mid C$ for all $e<t'$; $\mathrm{ty}\colon J\to\{1,\dots,t'-1\}$ is
monotone;
\item\label{H:sel} (block cocycles) $\rlen_\cO\rZad(\varrho_\pi,K/\cO)_{\{\tau_k\},\gamma_\pi}\le b_0$;
\item\label{H:tame} (old tame places) $\delta_w\in G$ ($w\in W$ finite) with $\xi_e(\delta_w)=1$, and $o_w\in\cO[X]$ with
$o_w(u_x(\delta_w))\,(u_x(\delta_w)-1)=0$ for all $x\in Y$;
\item\label{H:char} (characters) $s\subseteq G$ finite and $b_e\ge0$ such that, for every $e<t'$, every $\cO$-module $Z$ of
\emph{$\xi_e$-character cocycles} has triangle cost $b_e$ along $\{j:\mathrm{ty}(j)=e\}$ with constant $C$, for
$\tau_j^\pm=\tau_{(j,\pm)}$, $\varphi_j^\pm=\varphi_{(j,\pm)}$, and is detected by $s$. Here a $\xi_e$-character cocycle is a $u$-adapted
cocycle $c\colon G\to\cO/p$ for $\xi_e$ vanishing at all $\delta_w$ and such that $c(\gamma_\pi)=0$ implies $(\xi_e(g)-1)c(a)=0$ for
all $g$.
\end{enumerate}
Then there are $c\in\cO$ and $f\in S$ such that, for every finitely supported $\omega\colon G\to\cO$, the family
$\beta_\omega(x)=\det\bigl(\sum_g\omega_g(u_x(g)-1)\bigr)$ lies in $S$, vanishes on $\mathcal X$, and $f\beta_\omega\in\mathcal J$; for
$x\in\mathcal X$, $f(x)$ has no monomial properly dividing $X_J$; the coefficient of $X_J$ in $f(\pi)$ is $c$; and
\[
v_\cO(c)\ \le\ b_0+\sum_{e<t'}b_e+t'\Bigl(\sum_{w\in W}v_\cO(o_w(1))+2\#s\,v_\cO(C)\Bigr)+(\#J+1)\,v_\cO(C).
\]
\end{theorem}
\begin{proof}
\emph{Generators and tied rows.} Since $\cO$ is noetherian and $Y$ finite, the $\cO$-span of the families $(u_x(g)-1)_x$ is spanned by
finitely many of them, say for $g\in s_0$. List the generators $\mathrm{gen}=(\delta_w)_{w\in W}\sqcup s_0\sqcup s$ and choose
coordinates $z(g)\in\cO^{\mathrm{gen}}$ with $u_x(g)-1=\sum_iz(g)_i(u_x(\mathrm{gen}_i)-1)$ for all $x$. For a row
$r\in\rLam[G]^{\mathrm{gen}}$ put $\langle r\rangle=\sum_ir_i(\mathrm{gen}_i-1)\in\rLam[G]$, and let $\mathrm{co}(m)$ be the constant row of
$m\in\cO^{\mathrm{gen}}$. Let $c_1=(\zeta_\pi-1)^{-1}$ and
\[
\rho_0=c_1(\gamma_\pi-1)+\bigl(1-c_1(\gamma_\pi-1)\bigr)(a-1)\in\cO[G].
\]
The \emph{tie ideal} is the left ideal of $\rLam[G]$ generated by $\bigcap_x\ker u_x$, by $p(g-1)$, by the ties
$\tau_k-1-X_jH_j(\varphi_k)(\varphi_k-1)$, and by the $m\rho_0$ with $m$ in the augmentation ideal; a row $r$ is \emph{tied} if
$\langle r\rangle$ lies in the tie ideal, and the tied rows form a left $\rLam[G]$-module $\mathcal N$. The following rows are tied:
$\mathrm{co}(z(gh)-z(g))-g\,\mathrm{co}(z(h))$; $\mathrm{co}(z(\mathrm{gen}_i))-e_i$; $\mathrm{co}(\sum_g\theta_gz(g))$ whenever
$\sum\theta_g(u_x(g)-1)=0$ for all $x$; $p\,r$ for every row $r$; $\mathrm{co}(z(\tau_k))-X_jH_j(\varphi_k)\mathrm{co}(z(\varphi_k))$;
$(g-1)\bigl(c_1\mathrm{co}(z(\gamma_\pi))+(1-c_1(\gamma_\pi-1))\mathrm{co}(z(a))\bigr)$; and the row with the single entry
$o_w(\delta_w)$ at $\delta_w$ (in each case $\langle r\rangle$ acts on every $u_x$ as an element of the generating set). If $r$ is tied,
then $\langle r\rangle\in\mathfrak t+I\rho_0$, where $\mathfrak t$ is the trace left ideal of \cref{subsec:p7r-algebra} and
$I=\sum_i\rLam[G](\mathrm{gen}_i-1)$: indeed $\bigcap\ker u_x$, $p(g-1)$ and the ties lie in $\mathfrak t$ by \ref{H:trace}, and an
element $m$ of the augmentation ideal agrees on every $u_x$ with some $m'\in I$, so $(m-m')\rho_0\in\mathfrak t$.

\emph{The block.} Let $\psi_0\colon\rLam[G]\to M_n(\cO)$ be $\varrho_\pi$ followed by $X_j\mapsto0$; it is onto by \ref{H:block}. A vector
$w\in((K/\cO)^n)^{\mathrm{gen}}$ killed by $\psi_0(\mathcal N)$ defines $c(g)=\sum_iz(g)_i\cdot w_i$; the tied rows listed above show
that $c$ is a $u$-adapted cocycle for $\varrho_\pi$ with $c(\mathrm{gen}_i)=w_i$, that it vanishes at the $\tau_k$ (at $X=0$ the tie row
reads $\mathrm{co}(z(\tau_k))$) and at $\gamma_\pi$ (at $X=0$ the row $(\gamma_\pi-1)(\cdots)$ reads $\mathrm{co}(z(\gamma_\pi))$ on
$\varrho_\pi$, as $c_1(\zeta_\pi-1)=1$). So these $w$ form a module of length $\le b_0$ by \ref{H:sel}, and \cref{lem:p7r-block-rows}
gives $B_0\in M_{\mathrm{gen}}(\rLam[G])$ with tied rows and $v_\cO(D_\pi(0))\le b_0$, where $D_x=\det\varrho_x(B_0)\in\rLam$.

\emph{The characters.} Fix $e<t'$ and read rows on $\xi_e$ (extended $\rLam$-linearly to $\rLam[G]$). (i) \emph{Unit rows.} For $g'\in s_0$
there is a tied row $\nu_{g'}$ whose $s_0$-part is, on every $\xi_e$, the unit vector at $g'$. For one $e$: the forms on the image of
$\mathcal N$ (read on $\xi_e$, $s_0$-coordinates only) are character cocycles, which vanish once they vanish on $s$ (detection); the rows
at $g\in s$ have no $s_0$-coordinates, so by \cref{lem:p7r-fitt-basic}(e) the $s_0$-unit vectors lie in the image, i.e.\ there are tied
rows $m_{e,g''}$ ($g''\in s_0$) whose $s_0$-part is the unit vector at $g''$ on $\xi_e$. For all $e$ at once, induct over the characters:
if $w$ is tied and has the required $s_0$-part on $\xi_{e_1},\dots,\xi_{e_k}$, put
\[
w'=w+\sum_{g''\in s_0}\bigl(\delta_{g'',g'}-w(g'')\bigr)\,m_{e_{k+1},g''},
\]
with the coefficients $\delta_{g'',g'}-w(g'')\in\rLam[G]$; read on $\xi_{e_{k+1}}$ the $s_0$-part of $w'$ is the unit vector at $g'$, and read on
$\xi_{e_i}$, $i\le k$, the coefficients vanish, so the earlier characters are unchanged. No power of $C$ enters, and no residual
distinctness of the $\xi_e$ is used. (ii) Let $K_e\subseteq\rLam^s$ be the image of $\mathcal N$ under: read on $\xi_e$, forget the $W$-coordinates, eliminate the
$s_0$-coordinates by the $\nu_{g'}$. With $\Phi_e$ this map composed with $\mathrm{co}$, the forms $\mathcal F(K_e)$ are $\xi_e$-character
cocycles: the cocycle, generator, relation and $\delta_w$ rows give the first three properties, and the normaliser rows read on
$\xi_e$ (where $\xi_e(\gamma_\pi)=1$) as $(\xi_e(g)-1)(c_1z(\gamma_\pi)+z(a))$, which gives the last. The tie rows give
$\Phi_e(z(\tau_k))-X_j\Phi_e(z(\varphi_k))\in K_e$, because $H_j(\xi_e(\varphi_k))\equiv1$ modulo $p$ and $p$-multiples of rows are tied.
(iii) Let $\mathfrak n\subseteq\rLam$ be the ideal spanned by the monomials not dividing $X_J$ and $\mathfrak q_e=(\mathfrak n:\prod_{\mathrm{ty}(i)<e}X_i)$;
then $X_i\in\mathfrak q_e$ when $\mathrm{ty}(i)<e$. Apply \cref{prop:p7r-fitt-triangle} to $K_e+\mathfrak q_e\rLam^s$ (its forms are still
character cocycles) with $I_e=\{j:\mathrm{ty}(j)=e\}$; monotonicity of $\mathrm{ty}$ gives the hypothesis on $i<j$. By
\cref{lem:p7r-fitt-basic}(c) we obtain $d_e\in\rFitt(K_e)$, $\zeta_e\in\mathfrak q_e$ and $\Gamma_e\in\rLam$ with
\[
d_e+\zeta_e=\Gamma_e\,X_{I_e},\qquad v_\cO(\Gamma_e(0))\le b_e+(\#I_e+\#s)\,v_\cO(C).
\]
(iv) Write $d_e=\sum_i\kappa_{e,i}\det B_{e,i}$ with rows of $B_{e,i}$ in $K_e$, and lift each row to a tied row with zero $s_0$-part on
$\xi_e$. (v) \emph{Common matrices.} By \ref{H:sep} there are $q_e\in\cO[G]$ with $\xi_{e'}(q_e)=C\delta_{e,e'}$ (a multiple of
$\prod_{e'\ne e}(a-\xi_{e'}(a))$). For each choice $\mathbf i=(i_e)_e$ let $M_{\mathbf i}$ have the $\delta_w$-rows (entry $o_w(\delta_w)$),
the rows $\nu_{g'}$, and, for $g\in s$, the rows $\sum_eq_e\cdot(\text{lifted row }g\text{ of }B_{e,i_e})$. Read on $\xi_e$, $M_{\mathbf i}$ is
block triangular with diagonal blocks $\operatorname{diag}(o_w(1))$, $1$ and $C\,B_{e,i_e}$, so
$\det\xi_e(M_{\mathbf i})=c_0\det B_{e,i_e}$ with $c_0=\prod_wo_w(1)\,C^{\#s}$, and
$\sum_{\mathbf i}\prod_e\kappa_{e,i_e}\prod_e\det\xi_e(M_{\mathbf i})=c_0^{t'}\prod_ed_e$.

\emph{Gluing.} For each $x\in\mathcal X$, $k_x=c_x(\zeta_x-\gamma_x)$ with $c_x(\zeta_x-1)=1$ is $1$ on every $\xi_e$ and $0$ on $\varrho_x$
(\ref{H:scalar}); let $k=\prod_xk_x$. Let $\rho_1=kq_0$, so $\varrho_x(\rho_1)=0$ and $\xi_e(\rho_1)=C\delta_{e,0}$, while
$\xi_0(\rho_0)=0$. The rows of $B_{\mathbf i}=(1-k)B_0+kM_{\mathbf i}$ are tied; on $\varrho_x$ it is $B_0$ and on $\xi_e$ it is
$M_{\mathbf i}$. \Cref{prop:p7r-ribet-element} (with $y=(\mathrm{gen}_i-1)_i$) gives $f_{\mathbf i}\in S$; put
$f=\sum_{\mathbf i}\prod_e\kappa_{e,i_e}f_{\mathbf i}$. For any $\omega$, $w=\sum_iz_\omega{}_i(\mathrm{gen}_i-1)\in I$ with
$z_\omega=\sum_g\omega_gz(g)$ acts on $u_x$ as $\sum_g\omega_g(u_x(g)-1)$, so $f\beta_\omega\in\mathcal J$; $\beta_\omega\in S$ by
\cref{lem:p7r-amitsur}, and $\beta_\omega$ vanishes on $\mathcal X$ because the column of $\xi_0=1$ is zero. For $x\in\mathcal X$,
\[
f(x)=C\,D_x\,c_0^{t'}\prod_{e<t'}d_e .
\]
\emph{Reading the coefficient.} $\prod_e(d_e+\zeta_e)-\prod_ed_e=\sum_e\zeta_e\prod_{e'<e}(d_{e'}+\zeta_{e'})\prod_{e'>e}d_{e'}$, and
$\prod_{e'<e}(d_{e'}+\zeta_{e'})=\prod_{e'<e}\Gamma_{e'}\cdot\prod_{\mathrm{ty}(i)<e}X_i$, so each term lies in $\mathfrak n$. Hence
$f(x)\equiv C D_xc_0^{t'}\prod_e\Gamma_e\cdot X_J\pmod{\mathfrak n}$: $f(x)$ has no monomial properly dividing $X_J$, and its coefficient
of $X_J$ is the constant term $c$ of $CD_\pi c_0^{t'}\prod_e\Gamma_e$ (at $x=\pi$). Adding valuations,
$v_\cO(c)\le v_\cO(C)+b_0+t'(\sum_wv_\cO(o_w(1))+\#s\,v_\cO(C))+\sum_e(b_e+(\#I_e+\#s)v_\cO(C))$, which is the bound since
$\sum_e\#I_e=\#J$.
\end{proof}

\begin{remark}
Three features distinguish \cref{thm:p7r-first-order} from the residually multiplicity-free theory. (1) No residual
hypothesis on the $\xi_e$ or on $\varrho_x$ is made; distinctness of the constituents enters only $\ell$-adically, through $C$
in \ref{H:sep} and \ref{H:char}, and the bound is linear in $v(C)$. (2) The even classes are never bounded: \ref{H:char}
asks only for the triangle cost, in which the even part is cut down by the ties. (3) The Fitting ideals live over
$\cO[X_J]$, and only one coefficient is read; this is what makes the ties at the Taylor--Wiles places usable on the
Hecke side (\cref{subsec:p7r-auxlevel}).
\end{remark}

\subsection{The Galois-theoretic statement}\label{subsec:p7r-galois}
We now take $G=G_E$, fix $\iota=(\ell,\iota)$, and let $\overline{\Z}_\ell$ be the integers of $\Qlbar$. For a twist with avatar
$\psi$ and modulus $Q$ its ramification is $\rram=\sum_{w\in Q}v(\psi(\sigma_w)-1)$, the sum over $Q$ only, as in \cref{def:p7-twist} and in the formal proof.
 The valuation $v(\psi(\sigma_w)-1)$ does not depend on the tame generator $\sigma_w$
($\psi(\sigma_w)$ is a root of unity of $\ell$-power order, and changing $\sigma_w$ raises it to a power prime to $\ell$), and
$\psi((\sigma_w^{\cc})^{-1})=\psi(\sigma_w)$ because $\psi$ is anticyclotomic; hence the sum over $Q\cup\overline Q$ is $2\rram$.

\begin{theorem}[\NumberTag{GAL}\enspace C5.8, precise form]\label{thm:p7r-ribet-precise}
Let $V$ be a descent pair of ranks $n<n+t'$ with $1\le n\le r$ and $0<t'\le t$, with labels forming a lift setting for a tame
character $\vartheta$; let $\psi$ be the avatar of a twist of modulus $Q$, auxiliary at $\ell$, with ramification $\rram$. Let
$(w_j,\tau_j,\varphi_j)_{j\in J}$, $\mathrm{ty}$, $\nu\ge1$, $h_0\le v(\NGL)$, $g_0$ and $s$ be a triangle as in \ref{inp:triangle}, and
$W=\{w_j\}$. Let $u_x$ ($x$ in a finite set $Y$) be representations of the type of $V$ and level $Q\cup\overline Q\cup W\cup\overline W$
(\ref{inp:type}) with $(u_x(g)-\psi(g))(u_x(g)-1)=0$ for $g$ in inertia above $Q\cup\overline Q$. Let $\mathcal X\subseteq Y$, and for
$x\in\mathcal X$ let
\[
\tr u_x(g)=\psi(g)\tr R_x(g)+\sum_{e<t'}\cyc(g)^{-e}\qquad(g\in G_E)
\]
for a row $R_x$ of rank $n$ and string length $t'$ with $\gamma_x,\zeta_x$ as in \ref{inp:rows}. Let
$S\subseteq\prod_{x\in Y}\Qlbar[X_J]$ be a $\overline\Z_\ell$-subalgebra and $\mathcal J$ an $S$-submodule such that $S$ contains the
$X_j$ and the families $x\mapsto c_i(u_x(g))$, and $\mathcal J$ contains $x\mapsto\ell^\nu\tr u_x(g)$ and
\[
x\mapsto\tr\bigl((u_x(\tau_j)-1)u_x(g)\bigr)-X_j\tr\bigl((u_x(\varphi_j)-1)H_j(u_x(\varphi_j))u_x(g)\bigr)\qquad(g\in G_E,\ j\in J),
\]
with $H_j\in\overline\Z_\ell[X]$, $H_j(1)=1$. Let $\pi\in\mathcal X$ and suppose that for all large $\cO$ some lattice $T_\pi\subseteq\psi R_\pi$ on
which $\gamma_\pi$ acts by $\zeta_\pi$ has $\rsel(T_\pi)\le\rsel<\infty$ (\ref{inp:dict}). Then the families $x\mapsto\det(1-u_x(g))$
lie in $S$ and vanish on $\mathcal X$, and there is $f\in S$ with $f\cdot\det(1-u_x(g))\in\mathcal J$ for all $g$, with no monomial
properly dividing $X_J$ at any $x\in\mathcal X$, whose coefficient $d$ of $X_J$ at $\pi$ satisfies
\[
v(d)+2v(\NGL)\ \le\ \rsel+2t'\rram+n\cdot\locl+\errl .
\]
\end{theorem}

\begin{remark}[Relation to the statement in \cref{sec:p7-statements}]
\Cref{thm:p7r-ribet-precise} is \cref{thm:p7-ribet} with the hypotheses made explicit (the type of the $u_x$, the exact trace
ideal, the meaning of $\rsel$); the conclusion is the same, with the constant of the formal proof.
 The price of
the twist, $2t'\rram$, is the sum over the doubled tame relations at $Q\cup\overline Q$ for each of the $t'$ characters.
\end{remark}

We prove three lemmas and then the theorem.

\begin{lemma}[\NumberTag{GAL}\enspace Block diagonal lattices]\label{lem:p7r-block-lattice}
For all large $\cO$: there are lattices $u'_x\subseteq u_x$ ($x\in Y$) and, for $x\in\mathcal X$, lattices $R_{0,x}\subseteq R_x$ and
$\cO$-valued $\psi'$ equal to $\psi$, such that $\gamma_x$ acts on $T_x=\psi'R_{0,x}$ by $\zeta_x$, $T_\pi$ is as in the theorem, the
$\cO$-span of $T_\pi(G_E)$ is $M_n(\cO)$, and $u'_x=T_x\oplus\bigoplus_{e<t'}\cO(-e)$ in suitable coordinates for every $x\in\mathcal X$.
\end{lemma}
\begin{proof}
Continuous representations of the compact group $G_E$ over a finite extension of $\Ql$ keep a lattice, and finitely many
representations, characters and lattices are defined over one $\cO$. For $x\in\mathcal X$ the representation
$\rho'_x=T_x\oplus\bigoplus_e\cO(-e)$, extended to $\Qlbar$, is semisimple: $T_x\otimes\Qlbar$ is irreducible because its image spans
$M_n$ (\ref{inp:rows}, (Row5); twisting by the scalar character $\psi'$ does not change the span, as $\psi'$ takes unit values).
The representation $u_x$ is semisimple as well: the trace form is non-degenerate on the span $\mathcal A$ of $u_x(G_E)$ (\ref{inp:type}),
so a nilpotent two-sided ideal of $\mathcal A$, on which all traces of products vanish, is zero, and $\mathcal A$ is semisimple. Two
semisimple representations over a field of characteristic $0$ with the same trace are isomorphic
(\cref{p7:gf:lem:traces}, proved after this lemma); so $u_x\cong\rho'_x\otimes\Qlbar$, and transporting $\rho'_x$ gives $u'_x$. The span
condition for $T_\pi$ is \ref{inp:rows}.
\end{proof}
\begin{lemma}[\NumberTag{AUT}\,\AnalysisTag{REP}]\label{p7:gf:lem:traces}
Let $k$ be a field of characteristic $0$, $A$ a $k$-algebra with unit and $M,N$ finite-dimensional semisimple (unital) $A$-modules with $\tr(a\mid M)=\tr(a\mid N)$ for
all $a\in A$. Then $M\cong N$.
\end{lemma}
\begin{proof}
This is classical: for finite groups over $\C$ it is \cite[\S2.3, Thm.~4, Cor.~2, p.~16]{Serre1977}; for an arbitrary group, with
characteristic polynomials in place of traces, it is \cite[Exercise~18.1, p.~150]{Serre1977}; and the density-theorem argument used below is that
of \cite[proof of Thm.~42(a), p.~150]{Serre1977}. Since $A$ here is an arbitrary algebra (we apply the lemma to $\Qlbar[G_E]$, with $G_E$ infinite), we give the
proof. Put $V=M\oplus N$, semisimple, and let $S_1,\dots,S_h$ be pairwise non-isomorphic simple modules such that $V\cong\bigoplus_iS_i^{c_i}$,
$M\cong\bigoplus_iS_i^{m_i}$, $N\cong\bigoplus_iS_i^{n_i}$ ($c_i=m_i+n_i$). Let $V_i\subseteq V$ be the $S_i$-isotypic component (the sum of the submodules
isomorphic to $S_i$); then $V=\bigoplus_iV_i$, $V_i=M_i\oplus N_i$ with $M_i=V_i\cap M$, $N_i=V_i\cap N$ the isotypic components of $M$ and $N$, and
$\dim_kM_i=m_i\dim_kS_i$, $\dim_kN_i=n_i\dim_kS_i$. Let $e_i\in\End_k(V)$ be the projection onto $V_i$ along $\bigoplus_{i'\ne i}V_{i'}$, and
$C=\End_A(V)$.

\emph{Step 1: $e_i$ commutes with $C$.} An $A$-linear map sends a submodule isomorphic to $S_i$ to zero or to a submodule isomorphic to $S_i$, so
every $c\in C$ maps $V_{i'}$ into $V_{i'}$ for all $i'$, and hence commutes with $e_i$.

\emph{Step 2 (density): every $f\in\End_k(V)$ commuting with $C$ is the action of some $a\in A$.} Let $v_1,\dots,v_d$ be a $k$-basis of $V$ and
$\underline v=(v_1,\dots,v_d)\in V^d$. The $A$-module $V^d$ is semisimple, so the submodule $A\underline v$ has an $A$-stable complement; the projection
$\pi$ onto $A\underline v$ along it lies in $\End_A(V^d)=M_d(C)$. The map $f^{(d)}=f\times\dots\times f$ of $V^d$ commutes with $M_d(C)$ (as $f$ commutes with
$C$), so $f^{(d)}\underline v=f^{(d)}\pi\underline v=\pi f^{(d)}\underline v\in A\underline v$: there is $a\in A$ with $f(v_j)=av_j$ for all $j$, i.e.\ $f$ is the action
of $a$.

\emph{Step 3.} By Steps 1 and 2 there is $a_i\in A$ acting on $V$ as $e_i$. It preserves $M$ and $N$ and acts on $M$ as the projection onto
$M_i$ along $\bigoplus_{i'\ne i}M_{i'}$, so $\tr(a_i\mid M)=m_i\dim_kS_i$; likewise $\tr(a_i\mid N)=n_i\dim_kS_i$. Hence $(m_i-n_i)\dim_kS_i=0$ in $k$,
and as $k$ has characteristic $0$ and $S_i\ne0$, $m_i=n_i$ for all $i$, i.e.\ $M\cong N$. (Applied in \cref{lem:p7r-block-lattice} with $k=\Qlbar$ and
$A=\Qlbar[G_E]$.)
\end{proof}
 
\begin{lemma}[\NumberTag{GAL}\enspace Doubled ties]\label{lem:p7r-doubled}
Put $\tau_{(j,+)}=\tau_j$, $\tau_{(j,-)}=(\tau_j^{\cc})^{-1}$, $\varphi_{(j,+)}=\varphi_j$, $\varphi_{(j,-)}=(\varphi_j^{\cc})^{-1}$. Then $\mathcal J$
contains the trace relations of \ref{H:trace} for all $k\in J\times\{\pm\}$, for the lattices $u'_x$ and with $p=\ell^\nu$.
\end{lemma}
\begin{proof}
Traces do not change on passing to the lattices. Let $\chi=\cyc^{-1}$ and $g'=(g^{\cc})^{-1}$. Conjugate self-duality gives
$\tr u_x(h\,g)=\chi(h g)^{t'-1}\tr u_x(h^{\prime}g')$ for $h\in\{\tau_{(j,-)}^i,\varphi_{(j,-)}^i\}$ with $h'=\tau_j^i,\varphi_j^i$
respectively. Now $\chi(\tau_{(j,-)})=1$ ($\tau_j$ lies in inertia at $w_j\nmid\ell$) and $\chi(\varphi_{(j,-)})^i=1+\ell^\nu d_i$
($\varphi_j$ fixes $\mu_{\ell^\nu}$). Expanding $(X-1)H_j$ in powers, the relation for $(j,-)$ at $g$ equals
$\chi(g)^{t'-1}$ times the relation for $(j,+)$ at $g'$, plus $X_j$ times an $\cO$-combination of the families
$\ell^\nu\tr u_x(\varphi_j^ig')$, which lie in $\mathcal J$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Old tame places]\label{lem:p7r-tame}
There are places $q$ prime to $\ell$, covering $Q$ and the places above $M$ prime to $\ell$, with tame generators $\delta_q$, and
polynomials $o_{q,\pm}\in\cO[X]$ such that $o_{q,\pm}(u'_x(\delta_{q,\pm}))(u'_x(\delta_{q,\pm})-1)=0$ for all $x$, where
$\delta_{q,+}=\delta_q$, $\delta_{q,-}=(\delta_q^{\cc})^{-1}$, and
\[
\sum_{q,\pm}v\bigl(o_{q,\pm}(1)\bigr)\ \le\ 2\rram+8f\,v(\NGL).
\]
\end{lemma}
\begin{proof}
For $q\in Q$ take $o_{q,\pm}=\psi(\delta_{q,\pm})-X$: on inertia above $Q\cup\overline Q$, $(u_x(g)-\psi(g))(u_x(g)-1)=0$, and
$o_{q,\pm}(1)=\psi(\delta_{q,\pm})-1$, of valuation $v(\psi(\sigma_q)-1)$. For the set $\mathcal M$ of places above $M=p_0p_1$ prime to
$\ell$ take $o=1+X+\dots+X^{\NGL-1}$: by \ref{inp:type}, $u_x(g)^{\NGL}=1$ there, and $o(1)=\NGL$. Since $E$ has degree $2f$,
$\#\mathcal M\le4f$, so the sum is at most $2\,\rram+2\cdot4f\,v(\NGL)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7r-ribet-precise}]
Fix $\cO$ large enough for \cref{lem:p7r-block-lattice}, \ref{inp:loss}, \ref{inp:odd}, containing the coefficients of the $H_j$ and
the values of $\psi$, and replace $S$ by the same ring regarded as an $\cO$-algebra. We apply \cref{thm:p7r-first-order} with
$G=G_E$, the lattices $u'_x$, $\varrho_x=T_x$, $\xi_e=\cyc^{-e}$ ($\xi_0=1$), $p=\ell^\nu$, the doubled $\tau_k,\varphi_k$, $a=g_0$,
$C=\ell^{hh_0}$, the old tame places of \cref{lem:p7r-tame} as the $\delta_w$, and the finite set $s'=\{g_0\}\cup s\cup\{\tau_k\}$, and
check the hypotheses.

\ref{H:block}, \ref{H:scalar}: \cref{lem:p7r-block-lattice}; $\cyc(\gamma_x)=1$ as $\gamma_x$ lies in inertia at a place prime to $\ell$.
\ref{H:trace}: \cref{lem:p7r-doubled}; and $H_j(\cyc(\varphi_k)^{-e})\equiv H_j(1)=1\pmod{\ell^\nu}$. \ref{H:sep}: \ref{inp:triangle}(a).
\ref{H:tame}: \cref{lem:p7r-tame}; $\cyc(\delta_{q,\pm})=1$.

\ref{H:sel}: Let $M\ge1$. An adapted cocycle $c\colon G_E\to T_\pi/\ell^M$ vanishing at all $\tau_k$ is unramified at $w_j,\bar w_j$: $T_\pi$
is unramified there, so $c$ restricted to inertia is a homomorphism to an $\ell$-group, trivial on wild inertia, and determined by its
value at a tame generator. It is unramified at all places outside $\ell MQ\overline Q W\overline W$ because all $u'_x$ are. If it also
satisfies the Bloch--Kato condition above $\ell$ and vanishes at $\gamma_\pi$, it is a Selmer cocycle of \ref{inp:dict} with
coefficients $T_\pi/\ell^M$; such cocycles have length at most $\rsel(T_\pi)$ (the propagated condition maps them injectively
to $\Sel_Q(T_\pi\otimes K/\cO)[\ell^M]$, injectively because $(T_\pi\otimes K/\cO)^{G_E}=0$, as $\zeta_\pi-1$ is a unit).
 With \ref{inp:loss},
$\rlen\rZad(T_\pi,\cO/\ell^M)_{\{\tau_k\},\gamma_\pi}\le\lambda_T+\rsel$, and \cref{lem:p7r-divisible} gives \ref{H:sel} with
$b_0=v_\cO(\ell)(\lambda_T+\rsel)$.

\ref{H:char}: Let $Z$ be a module of $\cyc^{-e}$-character cocycles modulo $\ell^\nu$. Its members are unramified outside $\ell$ and
$W\cup\overline W$: at places of $Q\cup\overline Q$ and above $M$ (prime to $\ell$) they vanish at a tame generator, hence on inertia (the
character is unramified there and the values form an $\ell$-group), and elsewhere outside $\ell W\overline W$ all $u'_x$ are unramified.
A member unramified outside $\ell$ vanishes at $\gamma_\pi$, hence satisfies $(\cyc(g_0)^{-e}-1)z(g_0)=0$. So \ref{inp:triangle}(c)
applies: $Z$ has triangle cost $\rlen_\cO(Z/(Z\cap Z^1_f))+\rlen_\cO\Shaodd_{e,\nu}(\cO)$, which is at most
$b_e=v_\cO(\ell)(\lambda_e+v_\ell(X))$ by \ref{inp:loss} (as $Z$ consists of adapted cocycles) and \ref{inp:odd}. A member of $Z$ vanishing
on $s'$ vanishes at the $\tau_k$, hence is unramified outside $\ell$, and then vanishes by \ref{inp:triangle}(b); so $s'$ detects $Z$.

\Cref{thm:p7r-first-order} gives $f$ and $c$; the families $\det(1-u'_x(g))=\det(u'_x(1)-u'_x(g))$ are the $\beta_\omega$ for
$\omega=-\delta_g$, and $d=c$. Dividing its bound by $v_\cO(\ell)$, with $\#s'\le\#s+1+2\#J$, $C=\ell^{hh_0}$ and
\cref{lem:p7r-tame},
\[
v(d)\le(\lambda_T+\rsel)+\sum_{e<t'}(\lambda_e+v_\ell(X))+t'\bigl(2\rram+8f\,v(\NGL)\bigr)+t'\cdot2\#s'\,hh_0+(\#J+1)\,hh_0 .
\]
By \ref{inp:loss}, $\lambda_T+\sum_e\lambda_e\le n\cdot\locl$. Put $k=\#J$, $n_{\rm test}=\#s+1$; then $\#s'\le2(k+n_{\rm test})$ and
$(k+n_{\rm test})hh_0\le h^{22}h_0$ by \ref{inp:triangle}(b), so
\[
t'\cdot2\#s'\,hh_0+(k+1)hh_0\le4t(k+n_{\rm test})hh_0+(k+n_{\rm test})hh_0+hh_0\le\bigl((4t+1)h^{22}+h\bigr)h_0 ,
\]
and $h_0\le v(\NGL)$. With $t'\le t$ we get $v(d)\le\rsel+2t'\rram+n\cdot\locl+t\,v_\ell(X)+\bigl(8ft+(4t+1)h^{22}+h\bigr)v(\NGL)$, i.e.\
$v(d)+2v(\NGL)\le\rsel+2t'\rram+n\cdot\locl+\errl$.
\end{proof}

\begin{remark}[Provenance of the summands of $e_\ell$]\label{rem:p7r-provenance}
The proof shows where each summand of $\errl=t\,v_\ell(X)+\bigl(8ft+2+(4t+1)h^{22}+h\bigr)v_\ell(\NGL)$ comes from. This confirms the
remark at the end of \cref{sec:p7-assembly}, with the precisions below.
\begin{center}\small
\begin{tabular}{>{\raggedright}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.68\linewidth}}
\toprule
summand & origin\\
\midrule
$t\,v_\ell(X)$ & odd classes, one bound $v_\ell(X)$ for each character $\cyc^{-e}$, $0\le e<t'$, including $e=0$ (unramified
homomorphisms, the class group); \cref{thm:p7-odd}\\
$8ft\,v_\ell(\NGL)$ & old tame places: for each of the $t'$ characters, the polynomials $1+X+\dots+X^{\NGL-1}$ at the $\le4f$ places above
$p_0p_1$ prime to $\ell$ and their conjugates (\cref{lem:p7r-tame})\\
$2\,v_\ell(\NGL)$ & not paid in C5.8: it is \emph{added} to the left side, $v(d)+2v(\NGL)$, and is consumed in C5.9 by the factor $\NGL^2$
of the clearing operator: one $\NGL$ is the denominator of the label idempotent, the other the stabiliser constant of the
base level (\cref{prop:p7r-clear-one})\\
$(4t+1)h^{22}v_\ell(\NGL)$ and $h\,v_\ell(\NGL)$ & the triangle: per character twice the detecting set times $C=\ell^{hh_0}$, and once
$(\#J+1)$ times $C$, with $(\#J+\#s+1)hh_0\le h^{22}h_0$ and $h_0\le v_\ell(\NGL)$\\
\bottomrule
\end{tabular}
\end{center}
Outside $\errl$: $\rsel$ is the twisted Selmer group, $2t'\rram$ the old tame places of the twist, and $n\cdot\locl$ the
local loss of the block and of the $t'$ characters. The same constant appears in the long accounts we compared with.
\end{remark}

\subsection{One auxiliary level}\label{subsec:p7r-auxlevel}
\subsubsection*{What is proved, and the idea}
\Cref{thm:p7r-ribet-precise} produces a polynomial in the tie variables whose coefficient $d$ of $X_J$ is small. Here we
realise it on the Hecke side and show that $d$, multiplied by $\NGL^2$, clears the denominator of the projection to the
lifts (\cref{thm:p7r-auxlevel-precise}). The mechanism is the classical one of Taylor--Wiles and of Wiles' proof of the
main conjecture for totally real fields, made first-order: at each Taylor--Wiles place $w_j$ we raise the level to the kernel
of reduction, the norm map $\mathrm{Nm}_j$ from the raised level to the old one is deformed to $\mathrm{Nm}_j+\alpha_j\partial_j$, and
the derivative $\partial_j$ is built so that the tie ``tame inertia $=X_j\cdot$(Frobenius $-1$)$H_j$(Frobenius)'' holds on forms. The
product $\prod_j(\mathrm{Nm}_j+\alpha_j\partial_j)$ then kills the tied ideal in top degree, and applying it to the Ribet element
reads off its top coefficient on old forms. Weak lifts (systems whose Galois representation has the eigenvalue $1$ everywhere)
are not separated from lifts by any Galois-theoretic quantity; they are separated by a Hecke polynomial at a split place,
which is why denominators are measured on forms orthogonal to the false lifts.

\subsubsection*{Set-up and further inputs}
Fix $\iota$ and a descent pair $V$ of ranks $n<n_V=n+t'$ with labels $c$ forming a lift setting for an auxiliary twist $\vartheta$ with
avatar $\psi$ and modulus $Q$ (\cref{def:p7-twist}). Forms on $V$ are the algebraic forms of Part~III (Definition~\xlab{p3:def:algform}) of the
weight and character of the pair; $e_c$ is the idempotent of the labels $c$ (the \emph{type projection}), acting through the action $\rho$ of
Part~VI, Definition~\xlab{p6:def:singlelift}, as made explicit in \cref{subsec:p7g-base}; integrality at $\iota$ is
that of Part~III, Definition~\xlab{p3:def:integral}.

\begin{enumerate}[label=\textbf{(I\arabic*)},leftmargin=4.5em,labelwidth=3.8em,labelsep=.7em,start=8]
\item\label{inp:base} \emph{(Base level; \cref{prop:p7g-baselevel}.)} There are a finite set of places (containing those of $V$) and a
compact open level such that: (a) the range of $e_c$ consists of forms of that level (\emph{base level}), maximal at all places
off the set; (b) if $y$ is integral at $\iota$, so is $\NGL\cdot e_cy$; (c) for every finite family $L$ of places outside $S_\ell$ and off the base level, the
normalised Galois representation $N_x$ of every Hecke eigensystem $x$ occurring at base level raised to principal level at $L$
is a representation of the type of $V$ and level $Q\cup\overline Q\cup L\cup\overline L$ (\ref{inp:type}), with
$(N_x(g)-\psi(g))(N_x(g)-1)=0$ on inertia above $Q\cup\overline Q$; (d) every stabiliser of the action of the level on the
finite set of classes has order dividing $\NGL$.

\item\label{inp:hecke} \emph{(Hecke algebra; \cref{prop:p7g-hecke}.)} For a family $L=(w_j)_{j\in J}$ of places outside $S_\ell$, off the base level,
let $\mathcal A_L$ be the ring of endomorphisms of the forms of base level raised to principal level
$K(w_j)=\ker(\GL_{n_V}(\cO_{w_j})\to\GL_{n_V}(k_{w_j}))$ at the $w_j$ that preserve integral forms, and $\mathbb T_L\subseteq\mathcal A_L$ the
functions $t$ on the eigensystems $x$ of that level such that scaling the $x$-isotypic part by $\iota^{-1}t(x)$ preserves integral
forms. The finite group $H_L=\prod_j\GL_{n_V}(k_{w_j})$ acts on these forms through $\mathcal A_L$, and the base-level forms are its
invariants. Then: (a) for all $g,h\in G_E$ and $P\in\overline\Z_\ell[X]$ the function $\tr[P(h)g]\colon x\mapsto\tr(P(N_x(h))N_x(g))$ lies in
$\mathbb T_L$, and so do the coefficients of the characteristic polynomials; (b) for a system $\pi$, the indicator function $A$ of
the systems congruent to $\pi$ (characteristic polynomials congruent modulo the maximal ideal) lies in $\mathbb T_L$.

\item\label{inp:onep} \emph{(One auxiliary place; \cref{prop:p7g-iwahori}.)} Let $w=w_j$ with $\Nm w=q\equiv1\pmod{\ell^\nu}$,
tame generator $\gamma$ and Frobenius $\varphi$, and let $N_x=\psi_a\otimes\rho_x$ with a character $\psi_a$ trivial at $\gamma$.
Suppose that every base-level system $x$ with $\delta'(x)\ne0$ ($\delta'\in\mathbb T_L$) has, at $w$, a monic Hecke polynomial $P_{x,w}$ (\cref{lem:p7r-chain}) such that
$\psi_a(\varphi)^{n_V}P_{x,w}(\psi_a(\varphi)^{-1}X)$ is $\prod_{i<t'}(X-q^i)$ times a divisor of $H\in\overline\Z_\ell[X]$, $H(1)=1$. Let $\sigma$ be a ring map on
$\mathcal A_L$ that kills every $T$ with $2\,n_V!\,T\in\ell^\nu\mathcal A_L$. Then there is $\partial\in\mathcal A_L$, an integral combination of
translations at $w$, such that for all $g\in G_E$:
\[
\mathrm{Nm}_w\,\tr[(\gamma-1)g]=0,\qquad
\sigma\bigl(\partial\,\tr[(\gamma-1)g]\bigr)=\sigma\bigl(\mathrm{Nm}_w\,\tr[(\varphi-1)H(\varphi)g]\bigr),
\]
where $\mathrm{Nm}_w=\sum_{k\in\GL_{n_V}(k_w)}k$, and for every $k\in\GL_{n_V}(k_w)$ there is $Z_k\in\mathcal A_L$ with
$\sigma(\NGL\,\partial(k-1))=\sigma(\mathrm{Nm}_wZ_k)$ and $\delta'\,\mathrm{Nm}_L\,Z_k=0$, $\mathrm{Nm}_L=\sum_{h\in H_L}h$.

\item\label{inp:chain} \emph{(Chains; local; \cref{lem:p7r-chain} below.)} If $x$ is a weak lift congruent to a lift $\pi$, then at the Taylor--Wiles places
chosen as in \cref{prop:p7r-tw-places} its monic Hecke polynomial $P_{x,w_j}$ at $w_j$, rescaled to $\nu_{w_j}^{-n_V}P_{x,w_j}(\nu_{w_j}X)$, is $\prod_{i<t'}(X-q^i)$ times a divisor of an
$H_j\in\overline\Z_\ell[X]$ with $H_j(1)=1$ independent of $x$.
\end{enumerate}

\paragraph{The construction behind \ref{inp:onep} (outline).}
Let $\Gamma=\GL_{n_V}(k_w)$, $P\subseteq\Gamma$ the stabiliser of the line of the first basis vector, $\chi_1\colon P\to k_w^\times$ the first
entry, and $\mathrm{ind}\colon k_w^\times\to\Z/\ell^\nu$ a discrete logarithm with $\mathrm{ind}(\bar z)=1$, where $\bar z$ corresponds to $\gamma$
under local class field theory ($\ell^\nu\mid q-1$). For a homomorphism $c\colon\Gamma'\to\Z/\ell^\nu$ and a weight $f\colon\Z/\ell^\nu\to\Z$ put
$W_c(f)=\sum_{g\in\Gamma'}f(c(g))\,g$ and $L_c=W_c(\lambda)$, $\lambda$ the lift of least absolute value. Three elementary facts hold
modulo $\ell^\nu$: (i) the transfer $\Gamma\to P$ of $\chi_1$ is $\det$ (a character of $\GL_{n_V}(k_w)$ with
values in $k_w^\times$ is trivial on transvections, whose order is prime to $\#k_w^\times$, so it factors through $\det$; and the transfer of
$\chi_1$ at $\operatorname{diag}(x,1,\dots,1)$ is $x$); (ii) $\bigl(\sum_hh\bigr)L_{a}\bigl(\sum_hh^{-1}\bigr)\equiv L_{a^{\rm tr}}$ for $a$ on $P$ and
$h$ running over coset representatives of $\Gamma/P$, $a^{\rm tr}$ the transfer; (iii) if $c(\gamma_0)=1$ then $(\gamma_0-1)L_c\equiv-\sum_gg$. Put
$p(X)=(X-q^{t'-1})H(X)$, $\tilde U=\psi_a(\varphi)U$ with $U$ the Hecke operator of $\operatorname{diag}(\varpi,1,\dots,1)$ at pro-$p$ Iwahori level,
$B(f)=p(\tilde U)\,W_{\mathrm{ind}\circ\chi_1}(f)$ (an integral combination of translations at $w$), and
\[
\partial=-\Bigl(\sum_hh\Bigr)B(\lambda)\Bigl(\sum_hh^{-1}\Bigr).
\]
The tie $\sigma(\partial\tr[(\gamma-1)g])=\sigma(\mathrm{Nm}_w\tr[(\varphi-1)H(\varphi)g])$ then follows from the two halves of the local--global
dictionary of \cref{prop:p7g-iwahori} — on the $\chi_1$-isotypic part of the pro-$p$-Iwahori invariants
$\tr[(\gamma-1)g\,p(\varphi)]=p(\tilde U)\tr[(\gamma-1)g]$, and on the
$\det$-isotypic part $\tr[(\gamma-1)g\,p(\varphi)]=(\langle\gamma\rangle-1)\tr[g\,p(\varphi)]$ with the diamond operator
$\langle\gamma\rangle=\operatorname{diag}(\bar z,1,\dots,1)$ — together with (i)--(iii), and $p\equiv(X-1)H$ modulo $q-1$. The relation
$\NGL\partial(k-1)\equiv\mathrm{Nm}_wZ_k$ comes from a Higman operator for $P$ and the shift rule $B(f)\,k=B(f(\cdot-\mathrm{ind}\chi_1(k)))$, and
$\delta'\mathrm{Nm}_LZ_k=0$ from the chain hypothesis: the values of $p(\tilde U)$ on pro-$p$-Iwahori invariant forms are orthogonal to every
base-level form of a system whose rescaled monic Hecke polynomial is a chain times a divisor of $H$ (the operator $U$ sees only the top root of
a chain; \cref{lem:p7r-chain}(b)).
 The modulus
$\ell^\nu/(2\,n_V!)$ instead of $\ell^\nu$ comes from replacing the weight $\lambda$ by its shifts.

\begin{proof}[Proof of \ref{inp:onep}]
\emph{Idea of the proof.} At $w$ two operators on forms carry Galois information: on forms on which $\GL_{n_V}(k_w)$ acts through a
character of $\det$, the tame generator $\gamma$ acts as the diamond operator; on forms on which the stabiliser $P$ of a line acts through a
character of the first entry, the Frobenius $\varphi$ acts as the operator $\tilde U$ of the pro-$p$ Iwahori level (\cref{prop:p7g-iwahori}). A
norm over $P$ weighted by a discrete logarithm of the first entry is moved to $\GL_{n_V}(k_w)$ by summing over cosets; the weight becomes the
logarithm of the transfer, which is the logarithm of $\det$, and a diamond operator applied to a logarithm of $\det$ gives the norm. Weights are
compared modulo $\ell^\nu$, and the test vectors on which \cref{prop:p7g-iwahori}(b) applies cost the factor $2\,n_V!$. The relation for
$Z_k$ comes from a Higman operator for $P$ and from the chain lemma, which makes $p(\tilde U)$ invisible to base-level forms of the systems where
$\delta'\ne0$.

\paragraph{Relation to the literature.}
(1) Auxiliary Taylor--Wiles levels, at which tame inertia acts through diamond operators and the level is the kernel of reduction, go back to
Taylor and Wiles (R.~Taylor, A.~Wiles, ``Ring-theoretic properties of certain Hecke algebras''); first-order
derivatives of norm maps in diamond operators occur in other settings (the formal proof names Wiles' paper on the Iwasawa conjecture for totally
real fields, Lecouturier on the Mazur--Tate conjecture for prime conductor, Dotto--Thorne on residually reducible representations of rank $2$;
none opened). The transfer is Schur's (the ``Verlagerung''), and the
operator $\Psi_\Delta$ below is an integral form of Higman's criterion for relative projectivity (D.~G.~Higman, ``Modules with a group of
operators''). (2) What is changed: the derivative $\partial$ is built in rank $n_V$ from a logarithm on the stabiliser of a line
(not on a torus of $\GL_2$), it is an integral combination of translations, and every congruence is an explicit congruence modulo
$\ell^\nu\mathcal A_L$, with the loss $2\,n_V!$ made explicit; of the transfer we use only its definition, and of Higman's criterion only an explicit
operator whose relative trace is the integer $\NGL$ rather than $1$. (3) Everything is proved below (\cref{p7:gf:lem:transfer,p7:gf:lem:weights,%
p7:gf:lem:higman,p7:gf:lem:atw,p7:gf:lem:dict,p7:gf:lem:chainforms}); the local--global input is \cref{prop:p7g-iwahori}(b),(c) and the chain lemma
is \cref{lem:p7r-chain}.

\paragraph{Notation and conventions.}
$m=\ell^\nu$; $w$ is split over $\Ep$, outside $S_\ell$ and off the base level, $q=\Nm w\equiv1\pmod m$, $k_w$ the residue field, $\cO_w$ the
integers, and $\UU(V)(\Ep_{w|_{\Ep}})=\GL_{n_V}(E_w)$, $\GL_{n_V}(\cO_w)=K_{0,w}$ as in Part~III, Definition~\xlab{p3:def:levels}(a). Put
$\Gamma_w=\GL_{n_V}(k_w)$, $P\subseteq\Gamma_w$ the stabiliser of the line $k_we_1$, $\chi_1\colon P\to k_w^\times$ the first entry ($pe_1=\chi_1(p)e_1$),
$J\subseteq\GL_{n_V}(\cO_w)$ the preimage of $P$, $I_1\subseteq J$ the pro-$p$ Iwahori subgroup (reduction upper triangular unipotent), and
$K(w)\subseteq I_1$ the kernel of reduction.

\emph{Local class field theory.} The image of $I_w$ in $G_w^{\rm ab}$ is $\gArt_w(\cO_w^\times)$, and $\gArt_w$ of a uniformiser is a geometric Frobenius.
Choose $u\in\cO_w^\times$ with $\gArt_w(u)$ the image of $\gamma$, and a uniformiser $\varpi$ with $\gArt_w(\varpi)$ the image of $\varphi$ (if
$\gArt_w(\varpi_0)$ is a geometric Frobenius, $\varphi\gArt_w(\varpi_0)^{-1}$ lies in the image of inertia, $=\gArt_w(v)$, and $\varpi=\varpi_0v$). Since $\gamma$
is a tame generator, $\bar z:=u\bmod w$ generates $k_w^\times$ ($\gArt_w$ identifies $k_w^\times=\cO_w^\times/(1+w)$ with the largest quotient of order prime
to $p$ of the image of inertia in $G_w^{\rm ab}$, onto which the procyclic tame inertia group surjects). As $m\mid q-1=\#k_w^\times$, there is a homomorphism
$\mathrm{ind}\colon k_w^\times\to\Z/m$ with $\mathrm{ind}(\bar z)=1$. Put $c_1=\mathrm{ind}\circ\chi_1\colon P\to\Z/m$, $c_{\det}=\mathrm{ind}\circ\det\colon\Gamma_w\to\Z/m$, and
$d=\operatorname{diag}(\bar z,1,\dots,1)\in\Gamma_w$, so $c_{\det}(d)=1$. We apply \cref{prop:p7g-iwahori}(b),(c) with $s=\varphi$ and $\tau=\gamma$: these are
elements of $G_w$ and $I_w$ whose images in $G_w^{\rm ab}$ are $\gArt_w(\varpi)$ and $\gArt_w(u)$, which is how $s,\tau$ enter there.

\emph{Forms.} Let $\Pi$ be the space of forms on $V$ (Part~III, Definition~\xlab{p3:def:algform}; weight and character of the pair) that satisfy
all conditions defining the forms of level $L$ at the places $\ne w$ and are invariant under some open subgroup of $\GL_{n_V}(E_w)$; $\GL_{n_V}(E_w)$
acts on $\Pi$ by right translation, $(R(g)\phi)(h)=\phi(hg)$, so $R(g)R(g')=R(gg')$. (The conditions at the places $\ne w$ are right invariance or
equivariance under subgroups of $G_f$ with trivial component at $w$ and, for the label idempotent, right translations by elements of $K_0$ at the
chosen places, \cref{subsec:p7g-base}; all of these commute with $R(g)$, $g\in\GL_{n_V}(E_w)$.) Let $M=\Pi^{K(w)}$, the forms of level $L$ on which
$\mathcal A_L$ acts, $M^{\rm int}$ its $\iota$-integral elements (Part~III, Definition~\xlab{p3:def:integral}), and $M_0=M^{H_L}$ the base-level forms
(\ref{inp:hecke}). For $k\in\Gamma_w$ let $\rho_w(k)=R(\tilde k)|_M$ for any lift $\tilde k\in\GL_{n_V}(\cO_w)$; it does not depend on the lift, and in
the statement of \ref{inp:onep} $k$ stands for $\rho_w(k)$, $\mathrm{Nm}_w=\sum_{k\in\Gamma_w}\rho_w(k)$. For a system $x$ let $\Pi[x]$ be the forms in $\Pi$
that are eigenvectors, with the eigenvalues of $x$, of the Hecke operators at all split places outside some finite set, and
$M[x]=M\cap\Pi[x]$; then $M=\bigoplus_xM[x]$ over the systems of level $L$ (the decomposition through which $\mathbb T_L$ acts, \ref{inp:hecke},
\cref{prop:p7g-hecke}), and an element $t\in\mathbb T_L$ acts on $M[x]$ as the scalar $\iota^{-1}t(x)$; we use the same letter for $t$ and this operator.
Polynomials with coefficients in $\overline\Z_\ell$ act on complex spaces through $\iota^{-1}$. The character $\psi_a$ is continuous on the compact group
$G_E$ ($\psi_a(g)\cdot1=N_x(g)\rho_x(g)^{-1}$), so $|\psi_a|$ is a continuous homomorphism to $\R_{>0}$ with compact image, hence $|\psi_a|=1$ and $\psi_a(\varphi)\in\overline\Z_\ell^\times$. Let
$\mathcal V\subseteq\Pi$ be the forms of base level away from $w$ (invariant under $\GL_{n_V}(\cO_{w'})$ for $w'\in L$, $w'\ne w$); it contains $M_0$ and is
$\GL_{n_V}(E_w)$-stable. We use the Hermitian product $B(\,,\,)$ on $\mathcal V$ of the proof of \cref{lem:p7r-chain} (Part~VII, Step~0): positive
definite, invariant under $R(g)$ for $g\in\GL_{n_V}(E_w)$, and on each fixed level a positive multiple of Part~III's product.

\emph{The chain hypothesis.} For a base-level system $x$ the forms in $M_0[x]$ are fixed by $\GL_{n_V}(\cO_w)$ ($w$ is off the base level), and the
hypothesis of \ref{inp:onep} that $x$ ``has, at $w$, a Hecke polynomial'' means that they are eigenvectors of the operators $T_{w,i}$ of Part~III,
Definition~\xlab{p3:def:heckeM}. We read the Hecke polynomial in the normalisation of \cref{lem:p7r-chain}, i.e.\ as the monic
$P_{x,w}(X)=X^{n_V}H_{x,w}(1/X)$; the hypothesis says: if $\delta'(x)\ne0$ then, with
$\alpha=\iota^{-1}\psi_a(\varphi)$,
\begin{equation}\label{p7:gf:chainhyp}
P_{x,w}(\alpha^{-1}X)=\prod_{i<t'}(X-q^i)\cdot S_x(X),\qquad S_x\mid\iota^{-1}H\ \text{ in }\C[X].
\end{equation}

\emph{Congruences.} For $a,b\in\mathcal A_L$ write $a\equiv b$ if $a-b\in m\mathcal A_L$; this is compatible with sums and with products on either side.
If $a\equiv b$ then $\sigma(a)=\sigma(b)$, since $2\,n_V!\,(a-b)\in\ell^\nu\mathcal A_L$. A \emph{weight} is a function $f\colon\Z/m\to\Z$; $\lambda$ is the weight
$x\mapsto$ (the representative of $x$ of least absolute value), $\mathbf 1$ the constant weight $1$, and $f(\cdot-a)$ the shifted weight. For a group
homomorphism $c\colon\Delta\to\Z/m$ on a subgroup $\Delta\subseteq\Gamma_w$ put $W_c(f)=\sum_{g\in\Delta}f(c(g))\,\rho_w(g)\in\mathcal A_L$. We write
$W_P=W_{c_1}$ (sum over $P$) and $W_\Gamma=W_{c_{\det}}$ (sum over $\Gamma_w$); $W_P(\mathbf 1)=\sum_{p\in P}\rho_w(p)$ and $W_\Gamma(\mathbf 1)=\mathrm{Nm}_w$.

\begin{lemma}[\NumberTag{LIN}\enspace Transfer of the first entry]\label{p7:gf:lem:transfer}
For every line $\eta\subseteq k_w^{n_V}$ choose $0\ne v_\eta\in\eta$, and for $g\in\Gamma_w$ define $c_\eta(g)\in k_w^\times$ by $gv_\eta=c_\eta(g)v_{g\eta}$. Then
$\prod_\eta c_\eta(g)=\det g$. In particular, if $h_\eta\in\Gamma_w$ are representatives of the cosets $\Gamma_w/P$, labelled by the lines $\eta=h_\eta k_we_1$,
then $h_{g\eta}^{-1}gh_\eta\in P$ and $\prod_\eta\chi_1(h_{g\eta}^{-1}gh_\eta)=\det g$, hence $\sum_\eta c_1(h_{g\eta}^{-1}gh_\eta)=c_{\det}(g)$ in $\Z/m$.
\end{lemma}
\begin{proof}
Put $\tau(g)=\prod_\eta c_\eta(g)$. (a) \emph{$\tau$ does not depend on the $v_\eta$:} replacing $v_\eta$ by $a_\eta v_\eta$ replaces $c_\eta(g)$ by
$c_\eta(g)a_\eta/a_{g\eta}$, and $\prod_\eta a_\eta/a_{g\eta}=1$ because $g$ permutes the lines. (b) \emph{$\tau$ is a homomorphism:}
$gg'v_\eta=c_\eta(g')\,gv_{g'\eta}=c_\eta(g')c_{g'\eta}(g)v_{gg'\eta}$, so $c_\eta(gg')=c_\eta(g')c_{g'\eta}(g)$; take the product over $\eta$ and reindex by
$\eta\mapsto g'\eta$. (c) \emph{Diagonal matrices.} Let $g=\operatorname{diag}(x,1,\dots,1)$. Take $v_{k_we_1}=e_1$, and for every other line $\eta$ take the
$v_\eta\in\eta$ whose first nonzero coordinate among the coordinates $2,\dots,n_V$ equals $1$ (there is one, as $\eta\ne k_we_1$). Then $gv_{k_we_1}=xe_1$,
and for $\eta\ne k_we_1$ the vector $gv_\eta$ has the same coordinates $2,\dots,n_V$ as $v_\eta$, so $gv_\eta=v_{g\eta}$. Hence $\tau(g)=x$. If $s$ is the
permutation matrix of the transposition $(1\,i)$, then $s\operatorname{diag}(x,1,\dots,1)s^{-1}$ is diagonal with $x$ at place $i$, and $\tau$ of it is $x$
since $k_w^\times$ is abelian; multiplying, $\tau(D)=\det D$ for every invertible diagonal $D$. (d) \emph{Transvections.} For $i\ne j$ and $a\in k_w$, $e_{ij}(a)=1+aE_{ij}$
has order dividing $p=\operatorname{char}k_w$, so $\tau(e_{ij}(a))^p=1$; as $\#k_w^\times=q-1$ is prime to $p$, $\tau(e_{ij}(a))=1=\det e_{ij}(a)$. (e) \emph{Generation.}
Left multiplication by $e_{ij}(a)$ adds $a$ times row $j$ to row $i$. Given $g\in\Gamma_w$, some entry of the first column is nonzero; adding that row to row $1$ if
necessary makes $g_{11}\ne0$, and subtracting multiples of row $1$ clears the rest of the first column; the lower right block is then invertible
and the same operations on rows $2,\dots,n_V$ (which do not change the first column) make the matrix upper triangular with nonzero diagonal;
finally subtracting multiples of lower rows from upper rows clears the entries above the diagonal. So $g$ is a product of transvections and an
invertible diagonal matrix, and $\tau(g)=\det g$ by (b)--(d). For the second sentence: $gh_\eta e_1$ spans $g\eta$, so $gh_\eta\in h_{g\eta}P$; with
$v_\eta=h_\eta e_1$ one has $gv_\eta=h_{g\eta}(h_{g\eta}^{-1}gh_\eta)e_1=\chi_1(h_{g\eta}^{-1}gh_\eta)v_{g\eta}$; apply $\mathrm{ind}$.
\end{proof}
No exceptional fields occur: (d) uses only that $p\nmid q-1$, and (e) holds over every field.

\begin{lemma}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace Weights]\label{p7:gf:lem:weights}
Let $\Delta\subseteq\Gamma_w$ be a subgroup and $c\colon\Delta\to\Z/m$ a homomorphism.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $f\equiv f'\pmod m$ pointwise, then $W_c(f)\equiv W_c(f')$; more generally $C(f)\equiv C(f')$ for every additive map $C$ to $\mathcal A_L$ from the
$\Z$-valued functions on a finite set, and $f\equiv f'$ pointwise.
\item \emph{(Shift.)} $\rho_w(g)W_c(f)=W_c(f(\cdot-c(g)))$ and $W_c(f)\rho_w(g)=W_c(f(\cdot-c(g)))$ for $g\in\Delta$.
\item \emph{(Diamond.)} If $c(g_0)=1$, then $(\rho_w(g_0)-1)W_c(\lambda)\equiv-\sum_{g\in\Delta}\rho_w(g)$.
\item \emph{(Coset sums.)} Let $h_\eta$ ($\eta\in\Gamma_w/P$) be representatives, $\mathrm{Tr}=\sum_\eta\rho_w(h_\eta)$, $\mathrm{Tr}'=\sum_\eta\rho_w(h_\eta)^{-1}$. Then
$\mathrm{Tr}\,W_P(\lambda)\,\mathrm{Tr}'\equiv W_\Gamma(\lambda)$, and $\mathrm{Tr}\,W_P(\mathbf 1)=\mathrm{Nm}_w$.
\item \emph{(Loss.)} Let $C$ be an additive map from weights to $\mathcal A_L$, $e\ge1$ an integer, and suppose $C(f(\cdot-e)-f)=0$ for every weight $f$. Then
$2e\,C(\lambda)\in m\mathcal A_L$; for $e=n_V!$, $\sigma(C(\lambda))=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $f-f'=me'$ for a $\Z$-valued function $e'$, and $C(f)-C(f')=mC(e')$. (b) Substitute $g'\mapsto g^{-1}g'$, resp.\ $g'\mapsto g'g^{-1}$, in the sum. (c) By (b) with
$g=g_0$, $(\rho_w(g_0)-1)W_c(\lambda)=W_c(\lambda(\cdot-1)-\lambda)$, and $\lambda(x-1)-\lambda(x)\equiv-1\pmod m$; apply (a). (d) Expanding,
$\mathrm{Tr}\,W_P(\lambda)\,\mathrm{Tr}'=\sum_{\eta,\eta'}\sum_{p\in P}\lambda(c_1(p))\rho_w(h_\eta ph_{\eta'}^{-1})$. For fixed $\eta'$ and $g\in\Gamma_w$, $g=h_\eta ph_{\eta'}^{-1}$
holds for exactly one pair: $\eta=g\eta'$ and $p=h_{g\eta'}^{-1}gh_{\eta'}$. So the coefficient of $\rho_w(g)$ is $\sum_{\eta'}\lambda(c_1(h_{g\eta'}^{-1}gh_{\eta'}))$,
which is $\equiv c_{\det}(g)\equiv\lambda(c_{\det}(g))\pmod m$ by \cref{p7:gf:lem:transfer}; apply (a) to the additive map $f\mapsto\sum_gf(g)\rho_w(g)$ on functions
$\Gamma_w\to\Z$. The same expansion with weight $\mathbf 1$ and without $\mathrm{Tr}'$ gives $\sum_{\eta,p}\rho_w(h_\eta p)=\mathrm{Nm}_w$. (e) Let
$F(x)=\lambda(x)(\lambda(x)+e)\in\Z$. As $\lambda(x-e)\equiv\lambda(x)-e$, $F(x-e)\equiv\lambda(x)^2-e\lambda(x)$, so $F(\cdot-e)-F+2e\lambda=mD$ for a weight $D$.
Then $2e\,C(\lambda)=C(mD)-C(F(\cdot-e)-F)=mC(D)\in m\mathcal A_L$. For $e=n_V!$ and $T=C(\lambda)$, $2n_V!\,T\in\ell^\nu\mathcal A_L$, so $\sigma(T)=0$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace Higman operators]\label{p7:gf:lem:higman}
For every subgroup $\Delta\subseteq H_L$ there is $\Psi_\Delta\in\mathcal A_L$ with $\sum_{h\in\Delta}h^{-1}\Psi_\Delta h=\NGL$ ($h$ acting on $M$ by right
translation by a lift).
\end{lemma}
\begin{proof}
Let $K_0$ be Part~III's standard maximal compact subgroup (Definition~\xlab{p3:def:space}, as in Definition~\xlab{p3:def:levels}(a)), $K^\natural=\{k\in K_0:k\equiv1\bmod w'\ \forall w'\in L\}$,
and $Y=\Gamma_V\backslash G_f/K^\natural$, a finite set (Part~III, Proposition~\xlab{p3:prop:reduction}). $K^\natural$ is normal in $K_0$ and $K_0/K^\natural=H_L$, which
acts on $Y$ by $[g]h=[g\tilde h]$. \emph{Stabilisers.} If $[g]h=[g]$, i.e.\ $g\tilde h=\gamma gk$ with $\gamma\in\Gamma_V$, $k\in K^\natural$, then
$\gamma\in\Gamma_V\cap gK_0g^{-1}$ and $h$ is the reduction at $L$ of $g^{-1}\gamma g=\tilde hk^{-1}$; conversely, for $\gamma\in\Gamma_V\cap gK_0g^{-1}$ with
$g^{-1}\gamma g=\tilde hk'$, $k'\in K^\natural$, one has $g\tilde h=\gamma gk'^{-1}$. So the stabiliser of $[g]$ is the image of the homomorphism
$\gamma\mapsto(g^{-1}\gamma g\bmod L)$ on $\Gamma_V\cap gK_0g^{-1}$, and its order divides $\#(\Gamma_V\cap gK_0g^{-1})$. Now $\Gamma_V\cap gK_0g^{-1}\cap gK(\pi_M) g^{-1}=\{1\}$ by Part~III,
Lemma~\xlab{p3:lem:neatlevel} (rank $n_V\le2n_m$; neatness applied to the level $K_0\cap K(\pi_M)$, whose elements are $\equiv1$ at the chosen
places above $p_0$, as in the proof of \cref{prop:p7g-baselevel}(d)), so $\Gamma_V\cap gK_0g^{-1}$ embeds in
$K_0/K(\pi_M)$, which embeds by reduction in $\prod_{w''\text{ chosen}}\GL_{n_V}(k_{w''})$ (Definition~\xlab{p3:def:levels}(b)); the order of the latter divides
$\NGL$, as in the proof of \cref{prop:p7g-baselevel}(d). Hence the stabiliser in $\Delta$ of every $y\in Y$, a subgroup of the stabiliser in $H_L$,
has order dividing $\NGL$. \emph{The operator.} Choose one point $r$ in each $\Delta$-orbit and let $\omega\colon Y\to\Z$ be $\NGL/\#\mathrm{Stab}_\Delta(r)$ at the
chosen points and $0$ elsewhere. For every $y$, $\sum_{h\in\Delta}\omega(yh)=\#\{h:yh=r\}\cdot\NGL/\#\mathrm{Stab}_\Delta(r)=\NGL$ ($r$ the chosen point of the
orbit of $y$). Put $(\Psi_\Delta\phi)(g)=\omega([g])\phi(g)$. As $\omega$ is left $\Gamma_V$- and right $K^\natural$-invariant, $\Psi_\Delta\phi$ satisfies every
transformation law of $\phi$ under $\Gamma_V$ and under the level of $M$ (which lies in $K^\natural$), and $\Psi_\Delta$ commutes with right translation by every
element of $K^\natural$, in particular with the label idempotent (right translations by elements of $K_0$ at the chosen places, which are not in $L$, times
scalars; \cref{subsec:p7g-base}); so $\Psi_\Delta M\subseteq M$. It maps integral forms to integral forms ($g^{-1}\iota(\omega([g])\phi(g))=\omega([g])\,g^{-1}\iota(\phi(g))$,
$\omega([g])\in\Z$). Finally $(h^{-1}\Psi_\Delta h\phi)(g)=\omega([g]h^{-1})\phi(g)$ (the two lifts multiply to an element of $K(w')$ at each $w'\in L$, which fixes
$\phi$), and $\sum_{h\in\Delta}\omega([g]h^{-1})=\NGL$.
\end{proof}
For $\Delta=H_L$ this is the Higman operator used in the proofs of \cref{prop:p7r-family,prop:p7r-top}.

\begin{lemma}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace Operators at $w$]\label{p7:gf:lem:atw}
\textup{(a)} For $g\in\GL_{n_V}(E_w)$, $R(g)$ maps $\Pi[x]$ into $\Pi[x]$ and integral forms to integral forms. Every operator $A$ on $M$ of the form
$A\phi=\sum_ic_iR(g_i)\phi$ ($c_i\in\cO_\iota$, $g_i\in\GL_{n_V}(E_w)$) maps $M[x]$ into $M[x]$ and $M^{\rm int}$ into $M^{\rm int}$, hence lies in $\mathcal A_L$ and commutes
with $\mathbb T_L$; the same holds for right translations at the other places of $L$. \textup{(b)} Let $t=\operatorname{diag}(\varpi,1,\dots,1)$,
$u_b=1+\sum_{j>1}b_jE_{1j}$ with $b$ running over $\mathcal R^{n_V-1}$, $\mathcal R\subseteq\cO_w$ a set of representatives of $k_w$. For $\mathcal H\in\{I_1,J\}$,
$\mathcal Ht\mathcal H=\bigsqcup_bu_bt\mathcal H$; hence $U=\sum_bR(u_bt)$ maps $\Pi^{\mathcal H}$ into $\Pi^{\mathcal H}$, and on $\Pi^{I_1}=M^{I_1}$ it is the operator $U$
of \cref{prop:p7g-iwahori}(b).
\end{lemma}
\begin{proof}
(a) $R(g)$ commutes with the Hecke operators at split places $\ne w,\bar w$ and with the conditions defining $\Pi$; it preserves integrality by Part~III,
Lemma~\xlab{p3:lem:integral}(d) ($g$ has trivial components above $\ell$), and integral forms form an $\cO_\iota$-module (ibid.\ (a)). So $A$ maps
$M[x]=M\cap\Pi[x]$ into $\Pi[x]$, and into $M$ by hypothesis; as $t\in\mathbb T_L$ acts on $M[x]$ by a scalar and $M=\bigoplus_xM[x]$, $A$ commutes with $t$.
(b) Let $k\in\mathcal H$ with reduction $\bar k=\left(\begin{smallmatrix}a&r\\0&D\end{smallmatrix}\right)$ (blocks $1,n_V-1$). Since $(t^{-1}kt)_{1j}=\varpi^{-1}k_{1j}$,
$(t^{-1}kt)_{j1}=\varpi k_{j1}$ ($j>1$) and the other entries are unchanged, $\mathcal H\cap t\mathcal Ht^{-1}=\{k\in\mathcal H:k_{1j}\in w\ (j>1)\}$. The first row of
$u_b^{-1}\bar k$ is $(a,r-bD)$, so $u_b^{-1}k\in\mathcal H\cap t\mathcal Ht^{-1}$ for exactly one $b$, namely $b\equiv rD^{-1}$ ($u_b\in I_1\subseteq\mathcal H$, and $D$ is
unipotent upper triangular if $\mathcal H=I_1$). Thus $\mathcal H=\bigsqcup_bu_b(\mathcal H\cap t\mathcal Ht^{-1})$ and $\mathcal Ht\mathcal H=\bigcup_bu_bt\mathcal H$, the union disjoint since
$u_bt\mathcal H=u_{b'}t\mathcal H$ means $u_{b-b'}\in t\mathcal Ht^{-1}$. For $k\in\mathcal H$, left multiplication by $k$ permutes the cosets $u_bt\mathcal H$: $ku_bt=u_{\pi(b)}tj_b$,
$j_b\in\mathcal H$. For $\phi\in\Pi^{\mathcal H}$, $R(k)U\phi=\sum_bR(u_{\pi(b)}t)R(j_b)\phi=U\phi$. For $\mathcal H=I_1$ this is the description of $U$ in
\cref{prop:p7g-iwahori}(b), and $\Pi^{I_1}\subseteq\Pi^{K(w)}=M$.
\end{proof}

\paragraph{The construction.}
Put $p(X)=(X-q^{t'-1})H(X)\in\overline\Z_\ell[X]$ ($t'=n_V-n\ge1$), $\tilde U=\alpha U$ on $M^{I_1}$, and, for a weight $f$,
\[
B(f)=p(\tilde U)\,W_P(f),\qquad \partial=-\mathrm{Tr}\,B(\lambda)\,\mathrm{Tr}'.
\]
For $p'\in P$ and $\phi\in M$, $\rho_w(p')W_P(f)\phi=W_P(f(\cdot-c_1(p')))\phi$, which equals $W_P(f)\phi$ if $p'\in$ (image of $I_1$), since $c_1=0$ on unipotent
upper triangular matrices; so $W_P(f)$ maps $M$ into $M^{I_1}$, and $B(f)$ is defined on $M$. Expanding the powers of $U$ ($U$ preserves $M^{I_1}$,
\cref{p7:gf:lem:atw}(b)), $B(f)$ and $\partial$ are of the form $\phi\mapsto\sum_ic_iR(g_i)\phi$ with $c_i\in\cO_\iota$ (the coefficients of $\iota^{-1}p$, powers of $\alpha$
and integers) and $g_i\in\GL_{n_V}(E_w)$, and they map $M$ into $M$; so by \cref{p7:gf:lem:atw}(a) they are integral combinations of translations at $w$, lie
in $\mathcal A_L$ and commute with $\mathbb T_L$. $B$ is additive in $f$, and by \cref{p7:gf:lem:weights}(b), for $p'\in P$,
\begin{equation}\label{p7:gf:shiftB}
B(f)\,\rho_w(p')=B(f(\cdot-c_1(p'))),\qquad \rho_w(p')\,B(\mathbf 1)=B(\mathbf 1);
\end{equation}
the second because $W_P(\mathbf 1)\phi$ is fixed by $J$ ($J$ acts through $P$ and $\rho_w(p')W_P(\mathbf 1)=W_P(\mathbf 1)$) and $p(\tilde U)$ preserves $\Pi^J$ (\cref{p7:gf:lem:atw}(b)).

For $g\in G_E$ consider the elements of $\mathbb T_L$ (\ref{inp:hecke}(a))
\[
\tau_1=\tr[(\gamma-1)g],\qquad \tau_p=\tr[p(\varphi)\gamma g]-\tr[p(\varphi)g],\qquad \phi_p=\tr[p(\varphi)g],
\]
so that $\tau_p(x)=\tr\bigl(p(N_x(\varphi))(N_x(\gamma)-1)N_x(g)\bigr)$ and $\phi_p(x)=\tr(p(N_x(\varphi))N_x(g))$.

\begin{lemma}[\NumberTag{GAL}\enspace The two halves of the dictionary]\label{p7:gf:lem:dict}
\textup{(a)} \emph{(Tame generator.)} For every weight $f$ and every $p_0\in\overline\Z_\ell[X]$, with $\tau_{p_0},\phi_{p_0}$ defined as above,
$W_\Gamma(f)\,\tau_{p_0}=(\rho_w(d)-1)\,W_\Gamma(f)\,\phi_{p_0}$.
\textup{(b)} \emph{(Frobenius.)} $\sigma\bigl(B(\lambda)\,\tau_1\bigr)=\sigma\bigl(W_P(\lambda)\,\tau_p\bigr)$.
\end{lemma}
\begin{proof}
Both sides of each identity are operators on $M=\bigoplus_xM[x]$; we test them on $y\in M[x]$ for a system $x$ of level $L$, where $\tau_1,\tau_p,\phi_p$ act by the
scalars $t_1=\iota^{-1}\tau_1(x)$, $t_p=\iota^{-1}\tau_p(x)$, $f_p=\iota^{-1}\phi_p(x)$. Let $\widehat{\Z/m}$ be the characters $\psi\colon\Z/m\to\C^\times$; every
$F\colon\Z/m\to\C$ is $F=\sum_\psi\hat F(\psi)\psi$ with $\hat F(\psi)=m^{-1}\sum_xF(x)\psi(x)^{-1}$. Extend $W_c$ linearly to complex weights.

(a) For $\psi\in\widehat{\Z/m}$ let $Y_\psi=W_\Gamma(\psi)y\in M[x]$ (\cref{p7:gf:lem:atw}(a)). By \cref{p7:gf:lem:weights}(b), $\rho_w(k)Y_\psi=\psi(c_{\det}(k))^{-1}Y_\psi$, i.e.\
$\GL_{n_V}(\cO_w)$ acts on $Y_\psi$ through $k\mapsto\chi(\det\bar k)$ with $\chi=\psi^{-1}\circ\mathrm{ind}$, a character of $k_w^\times$. Assume
$Y_\psi\ne0$ (otherwise there is nothing to prove). By \cref{prop:p7g-iwahori}(c), applied to $Y_\psi$ (whose representation is $\rho_x$), $\rho_x(\gamma)$ is the
scalar by which $\langle u\rangle=\operatorname{diag}(u,1,\dots,1)$ acts on $Y_\psi$, i.e.\ by which $\rho_w(d)$ acts; and $N_x(\gamma)=\psi_a(\gamma)\rho_x(\gamma)=\rho_x(\gamma)$.
As $N_x(\gamma)$ is a scalar, $\tau_{p_0}(x)=\tr\bigl((N_x(\gamma)-1)M'\bigr)$ with $M'=p_0(N_x(\varphi))N_x(g)$, and the last clause of \cref{prop:p7g-iwahori}(c)
with the matrix $M'$ gives $t_{p_0}Y_\psi=\iota^{-1}\tr(M')\,(\rho_w(d)-1)Y_\psi=f_{p_0}(\rho_w(d)-1)Y_\psi$. Since $W_\Gamma(f)y=\sum_\psi\hat f(\psi)Y_\psi$,
\[
W_\Gamma(f)\tau_{p_0}y=t_{p_0}W_\Gamma(f)y=\sum_\psi\hat f(\psi)t_{p_0}Y_\psi=(\rho_w(d)-1)f_{p_0}W_\Gamma(f)y=(\rho_w(d)-1)W_\Gamma(f)\phi_{p_0}y .
\]
(b) Let $C(f)=B(f)\tau_1-W_P(f)\tau_p$, an additive map from weights to $\mathcal A_L$. By \cref{p7:gf:lem:weights}(e) with $e=n_V!$ it suffices to show
$C(f(\cdot-e)-f)=0$ for every weight $f$. Let $F=f(\cdot-e)-f$; then $\hat F(\psi)=(\psi(e)^{-1}-1)\hat f(\psi)$, so
$W_P(F)y=\sum_{\psi(e)\ne1}\hat F(\psi)y_\psi$ with $y_\psi=W_P(\psi)y\in M[x]$, and
\[
C(F)y=t_1\,p(\tilde U)W_P(F)y-t_p\,W_P(F)y=\sum_{\psi(e)\ne1}\hat F(\psi)\bigl(t_1\,p(\tilde U)y_\psi-t_p\,y_\psi\bigr).
\]
Fix $\psi$ with $\psi(n_V!)\ne1$. By \cref{p7:gf:lem:weights}(b), $\rho_w(p')y_\psi=\psi(c_1(p'))^{-1}y_\psi$ for $p'\in P$. Hence $y_\psi$ is fixed by $I_1$ (whose image
lies in $P$, with $c_1=0$), and $k\in J$, which acts through $\bar k\in P$, acts by $\chi(k_{11})$ with $\chi=\psi^{-1}\circ\mathrm{ind}\circ(\bmod w)$, a character of
$\cO_w^\times$ trivial on $1+w$ with $\chi(u)=\psi(1)^{-1}$; as $\psi(1)^{n_V!}=\psi(n_V!)\ne1$, $\chi(u)^{n_V!}\ne1$, in particular $\chi\ne1$ on $k_w^\times$.
So \cref{prop:p7g-iwahori}(b) applies to $y_\psi$, with $G(X)=(\iota^{-1}p)(\alpha X)$ and the matrix $N_x(g)$: as $\rho_x(\gamma)=N_x(\gamma)$ and
$\iota G(\rho_x(\varphi))=p(\psi_a(\varphi)\rho_x(\varphi))=p(N_x(\varphi))$, it gives
\[
t_1\,G(U)y_\psi=\iota^{-1}\tr\bigl(p(N_x(\varphi))(N_x(\gamma)-1)N_x(g)\bigr)\,y_\psi=t_p\,y_\psi,
\]
and $G(U)=p(\tilde U)$. So $C(F)y=0$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Base-level forms do not see $p(\tilde U)$]\label{p7:gf:lem:chainforms}
The base-level forms give the following vanishing relation:
\[
\delta'\,\mathrm{Nm}_L\,B(\mathbf 1)=0.
\]
\end{lemma}
\begin{proof}
\emph{Step 1.} Let $x$ be a base-level system with $\delta'(x)\ne0$, $v\in M_0[x]$, and $z\in\mathcal V^{I_1}$ (base level away from $w$, level $I_1$ at $w$). We claim $B(v,p(\tilde U)z)=0$. We may assume $v\ne0$. By \eqref{p7:gf:chainhyp},
$P_{x,w}(X)=\alpha^{t'}\prod_{i<t'}(X-cq^i)\cdot S_x(\alpha X)$ with $c=\alpha^{-1}\ne0$; put $c'=cq^{t'-1}$, $S'(X)=\alpha^{t'}S_x(\alpha X)$, so $P_{x,w}=\prod_{i<t'}(X-cq^i)\cdot S'$.
As $S_x\mid\iota^{-1}H$, $(\iota^{-1}H)(\alpha X)=S'(X)Q(X)$ for some $Q\in\C[X]$, and
\[
p(\tilde U)=(\alpha U-q^{t'-1})\,(\iota^{-1}H)(\alpha U)=\alpha\,(U-c')\,S'(U)\,Q(U).
\]
$Q(U)z\in\mathcal V^{I_1}$ (\cref{p7:gf:lem:atw}(b); $U$ commutes with translations at the other places). The
second statement of \cref{lem:p7r-chain}, for the nonzero $\GL_{n_V}(\cO_w)$-fixed form $v$ of base level in the system $x$, whose Hecke polynomial is
$P_{x,w}=\prod_{i<t'}(X-cq^i)\cdot S'$ (Part~VII, Step~6), gives $B(v,(U-c')S'(U)Q(U)z)=0$, which is the claim.

\emph{Step 2.} Let $\phi\in M$ and $S=\mathrm{Nm}_LB(\mathbf 1)$. Write $\mathrm{Nm}_L=\mathrm{Nm}_w\mathrm{Nm}'$ with $\mathrm{Nm}'$ the sum over the factors of $H_L$ at the places
$w'\ne w$; $\mathrm{Nm}'$ commutes with $B(\mathbf 1)$ (translations at different places commute), and $z:=W_P(\mathbf 1)\mathrm{Nm}'\phi$ satisfies the
hypothesis of Step~1. For $v\in M_0[x]$ as in Step~1, $v$ is fixed by $H_L$ and $B$ is invariant, so
$B(v,S\phi)=\sum_{k\in\Gamma_w}B(v,\rho_w(k)p(\tilde U)z)=\#\Gamma_w\,B(v,p(\tilde U)z)=0$.

\emph{Step 3.} $\delta'$ commutes with $S$ (\cref{p7:gf:lem:atw}(a)), and $S\phi$ is $H_L$-invariant, i.e.\ lies in $M_0=\bigoplus_xM_0[x]$, the sum over the
base-level systems ($H_L$ preserves each $M[x]$). Write $S\phi=\sum_xs_x$, $s_x\in M_0[x]$. Then $\delta'S\phi=\sum_x\iota^{-1}\delta'(x)s_x$, and
\[
B(\delta'S\phi,\delta'S\phi)=\sum_x\overline{\iota^{-1}\delta'(x)}\,B(s_x,S\,\delta'\phi)=0,
\]
by Step~2 applied to $\delta'\phi$ for the $x$ with $\delta'(x)\ne0$. As $B$ is positive definite, $\delta'S\phi=0$.
\end{proof}

\paragraph{Proof of \ref{inp:onep}.}
$\partial$ is an integral combination of translations at $w$ and lies in $\mathcal A_L$ (see the construction).

\emph{First identity.} \Cref{p7:gf:lem:dict}(a) with $p_0=1$ and $f=\mathbf 1$ gives $\mathrm{Nm}_w\tau_1=(\rho_w(d)-1)\mathrm{Nm}_w\tr[g]=0$, since
$\rho_w(d)\mathrm{Nm}_w=\mathrm{Nm}_w$.

\emph{The tie.} $\mathrm{Tr}'$ commutes with every element of $\mathbb T_L$ (\cref{p7:gf:lem:atw}(a)). Hence, using \cref{p7:gf:lem:dict}(b), then
\cref{p7:gf:lem:weights}(d), then \cref{p7:gf:lem:dict}(a) with $p_0=p$, $f=\lambda$, then \cref{p7:gf:lem:weights}(c) with $\Delta=\Gamma_w$, $c=c_{\det}$, $g_0=d$:
\[
\begin{aligned}
\sigma(\partial\,\tau_1)&=-\sigma(\mathrm{Tr})\,\sigma(B(\lambda)\tau_1)\,\sigma(\mathrm{Tr}')=-\sigma(\mathrm{Tr})\,\sigma(W_P(\lambda)\tau_p)\,\sigma(\mathrm{Tr}')
=-\sigma\bigl(\mathrm{Tr}\,W_P(\lambda)\,\mathrm{Tr}'\bigr)\sigma(\tau_p)\\
&=-\sigma\bigl(W_\Gamma(\lambda)\tau_p\bigr)=-\sigma\bigl((\rho_w(d)-1)W_\Gamma(\lambda)\bigr)\sigma(\phi_p)=\sigma(\mathrm{Nm}_w\,\phi_p).
\end{aligned}
\]
Finally $p(X)-(X-1)H(X)=(1-q^{t'-1})H(X)$ and $m\mid q-1\mid q^{t'-1}-1$, so, $x\mapsto\tr(P(N_x(\varphi))N_x(g))$ being linear in $P$,
$\phi_p-\tr[(\varphi-1)H(\varphi)g]=(1-q^{t'-1})\tr[H(\varphi)g]\in m\mathbb T_L$, whose action lies in $m\mathcal A_L$. Hence
$\sigma(\partial\tr[(\gamma-1)g])=\sigma(\mathrm{Nm}_w\tr[(\varphi-1)H(\varphi)g])$.

\emph{The elements $Z_k$.} Let $k\in\Gamma_w$. For each coset $\eta$, $kh_\eta=h_{k\eta}\pi_\eta$ with $\pi_\eta=h_{k\eta}^{-1}kh_\eta\in P$, so
$h_{k\eta}^{-1}k=\pi_\eta h_\eta^{-1}$ and, reindexing by $\eta\mapsto k\eta$, $\mathrm{Tr}'\rho_w(k)=\sum_\eta\rho_w(\pi_\eta)\rho_w(h_\eta)^{-1}$. By \eqref{p7:gf:shiftB},
with $a_\eta=c_1(\pi_\eta)$,
\[
B(\lambda)\,\mathrm{Tr}'(\rho_w(k)-1)=\sum_\eta\bigl(B(\lambda(\cdot-a_\eta))-B(\lambda)\bigr)\rho_w(h_\eta)^{-1}\equiv B(\mathbf 1)\,Q_k,\qquad
Q_k=-\sum_\eta\lambda(a_\eta)\rho_w(h_\eta)^{-1},
\]
by \cref{p7:gf:lem:weights}(a), since $\lambda(x-a)\equiv\lambda(x)-\lambda(a)\pmod m$. Let $\Psi=\Psi_P$ be the operator of \cref{p7:gf:lem:higman} for $\Delta=P$
(embedded in $H_L$ at $w$). By \eqref{p7:gf:shiftB} and $\sum_{p'\in P}\rho_w(p')^{-1}=W_P(\mathbf 1)$,
\[
\NGL\,B(\mathbf 1)=\sum_{p'\in P}\rho_w(p')^{-1}\Psi\rho_w(p')B(\mathbf 1)=W_P(\mathbf 1)\,\Psi\,B(\mathbf 1).
\]
Hence, with \cref{p7:gf:lem:weights}(d), $$\NGL\,\partial(\rho_w(k)-1)=-\mathrm{Tr}\,\NGL\,B(\lambda)\mathrm{Tr}'(\rho_w(k)-1)\equiv-\mathrm{Tr}\,W_P(\mathbf 1)\Psi B(\mathbf 1)Q_k
=\mathrm{Nm}_w\,Z_k$$ with
\[
Z_k=-\Psi\,B(\mathbf 1)\,Q_k\in\mathcal A_L,
\]
so $\sigma(\NGL\,\partial(k-1))=\sigma(\mathrm{Nm}_wZ_k)$. Let $\Lambda=\delta'\mathrm{Nm}_L$; then $\Lambda\rho_w(p')=\Lambda$ for $p'\in P$, and $\Lambda B(\mathbf 1)=0$ by
\cref{p7:gf:lem:chainforms}. So
\[
\#P\cdot\Lambda\Psi B(\mathbf 1)=\sum_{p'\in P}\Lambda\rho_w(p')^{-1}\Psi B(\mathbf 1)=\Lambda\,W_P(\mathbf 1)\Psi B(\mathbf 1)=\NGL\,\Lambda B(\mathbf 1)=0,
\]
and since $\mathcal A_L$ is a ring of endomorphisms of a complex vector space, $\Lambda\Psi B(\mathbf 1)=0$. Therefore $\delta'\mathrm{Nm}_LZ_k=-\Lambda\Psi B(\mathbf 1)Q_k=0$.
This proves \ref{inp:onep}.

\begin{remark}
(1) The factor $2\,n_V!$ enters only through \cref{p7:gf:lem:dict}(b): the test vectors $y_\psi$ satisfy $\chi(u)^{n_V!}\ne1$, the hypothesis of
\cref{prop:p7g-iwahori}(b) in the formal proof. If \cref{prop:p7g-iwahori}(b) holds for every $\chi\ne1$ on $k_w^\times$, the same argument with $e=1$ gives the
statement with $2\,n_V!$ replaced by $2$; the weaker form is the one used in \cref{prop:p7r-top,prop:p7r-clear-one}. (2) The sign in \cref{prop:p7g-iwahori}(c) does not enter: (c) is used only in the form ``$\rho_x(\gamma)$ is the scalar by which $\langle u\rangle$
acts''. The normalisation of $U$ in (b) does enter: the proof needs that on the image of $\rho_x(\gamma)-1$ the element $\rho_x(\varphi)$ acts by $\iota$ of the
eigenvalue of $U=\sum_bR(u_bt)$ itself (no power of $q$), and that \cref{lem:p7r-chain} is stated for the same $U$ and for the monic Hecke polynomial
$P_{x,w}$ of \cref{lem:p7r-chain}; both hold in the forms quoted (\cref{prop:p7g-iwahori}(b) as restated, proved in Part~VIII, \S\xlab{p8:ds:iwahori}).
\end{remark}
 \end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{AUT}\,\NumberTag{ALG}\enspace Chain lemma]\label{lem:p7r-chain}
Let $w$ be a place of $E$, split over $\Ep$, with $w,\bar w$ outside the level, $q=\Nm w$, $N=n_V$, and let $x$ be a Hecke
eigensystem on $\UU(n_V)$ occurring at base level, with Hecke polynomial $H_{x,w}$ at $w$ (\S\ref{subsec:p7g-conv}). Put
$P_{x,w}(X)=X^{N}H_{x,w}(1/X)$, monic of degree $N$, whose roots are the inverses of the roots of $H_{x,w}$; for $w\nmid\ell$,
$\iota P_{x,w}$ kills $\rho_x(\Frob_w)$ (\cref{thm:p7g-F1-precise}(2K)), so every eigenvalue of $\rho_x(\Frob_w)$ is the $\iota$-image of a root of $P_{x,w}$.
\begin{enumerate}[label=(\alph*)]
\item Let $c\in\C$ and $k\ge1$ with $|c|^2q^k=q^N$. If $P_{x,w}(c)=0$, then $c,cq,\dots,cq^{k-1}$ are roots of $P_{x,w}$.
In particular, let $\nu_w$ be as in \cref{def:p7g-pairchars} for the pair of ranks $r'=n=N-t'$, $n'=N$, namely the descent pair $V$ fixed above, whose normalising character $\chi^{\rm norm}_V$ defines $N_x$ in \ref{inp:base}(c) (then $|\nu_w|^2=q^{n}$ automatically; the proof
uses $\nu_w$ only through $|\nu_w|^2=q^n$ and $\chi^{\rm norm}_V(\Frob_w)=\iota\nu_w^{-1}$, \cref{lem:p7g-F2}(F2b)). If $w\nmid\ell$ and $\det(1-N_x(\Frob_w))=0$ (in particular if $x$ is a weak lift), then
$\nu_w,\nu_wq,\dots,\nu_wq^{t'-1}$ are roots of $P_{x,w}$, $\prod_{i<t'}(X-q^i)$ divides $\nu_w^{-N}P_{x,w}(\nu_wX)$, and
$H_{x,w}(X_w)=0$ for the test value $X_w=(\nu_wq^{t'-1})^{-1}$.
\item ($U$ sees only the top root of a chain.) Let $I_1\subseteq\GL_N(\cO_w)$ be the pro-$p$ Iwahori subgroup (reduction upper
unitriangular) and $U$ the Hecke operator of $\operatorname{diag}(\varpi,1,\dots,1)$ for $I_1$. If $P_{x,w}(X)=\prod_{i=0}^{k}(X-cq^i)\cdot S(X)$
with $c\ne0$, $k\ge0$, $S\in\C[X]$, and $c'=cq^k$, then every form $f$ of base level in the system $x$ is orthogonal, for the
Petersson product, to $(U-c')S(U)y$ for every form $y$ of the same level away from $w$ and fixed by $I_1$ at $w$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Idea of the proof.} Both statements are proved directly, without the classification of the unitary dual. Let $f$ be a nonzero
spherical form of the system. Sums of translates of $f$ over lattices containing the first basis vector give vectors $\xi_0=f,\xi_1,\dots,\xi_{N-1}$
fixed by the pro-$p$ Iwahori subgroup, on which $U$ and its adjoint $U'$ act by explicit two-term recursions (two counts of hyperplanes over
the residue field, the second deduced from the first by duality of lattices). For a root $c$ of $P_{x,w}$ the vector $z_c=(P_{x,w}/(X-c))(U)f$ is a
$U$-eigenvector, and pairing the recursion for $U'z_c$ against $U'f$ and against $z_c$ in the positive definite Petersson product shows: $|c|^2>q^{N-2}$
if $qc$ is not a root, and $z_c=0$ if $qc$ is a root. The first fact and the symmetry $y\mapsto q^{N-1}/\bar y$ of the roots give (a); the second,
applied along a chain, gives (b).

\emph{Relation to the literature.} (1) That the Satake parameters of a unitary unramified representation of $\GL_N$ over a $p$-adic field
form a union of segments follows from Tadi\'c's classification of the unitary dual \cite{Tadic1986} (opened; used on the earlier route through the literature, not here) (with, for the bound at the
ends of a segment, Bernstein's work on $P$-invariant distributions on $\GL_N$; not opened, no reference entry); statement (a) is a
consequence. We know no source for (b). (2) Here neither is used: (a) and (b) are proved for every vector fixed by $\GL_N(\cO_w)$ that is a Hecke
eigenvector in any smooth representation with an invariant positive definite Hermitian form (not necessarily irreducible or admissible), by
the argument of the formal proof; the lattice description of the spherical Hecke operators is recalled in Step~1.
(3) Everything is proved below, Steps~0--7.

\smallskip\noindent\emph{Notation.} Write $F=E_w$, $\cO=\cO_w$, $\varpi$ a uniformiser, $k=k_w$, $q=\#k$, $v$ the normalised valuation, $N=n_V$,
$K_w=\GL_N(\cO)$, $e_1,\dots,e_N$ the standard basis of $F^N$, and identify $\UU(V)(\Ep_{v_0})$, $v_0=w|_{\Ep}$, with $\GL_N(F)$ as in Part~III,
Definition~\xlab{p3:def:heckeM}, so that the base level is $K^wK_w$ with $K^w$ its part away from $w$. Let $I_1\subseteq K_w$ be the pro-$p$
Iwahori subgroup (matrices whose reduction modulo $\varpi$ is upper triangular unipotent), $b=\operatorname{diag}(\varpi,1,\dots,1)$, and
$h=\operatorname{diag}(1,\varpi^{-1},\dots,\varpi^{-1})$, so that $\varpi h=b$. For a polynomial $G$, $\bar G$ is $G$ with conjugated coefficients.
Let $\lambda_j$ ($0\le j\le N$) be the eigenvalues of $T_{w,j}$ on the system $x$, so that
\[
P(X):=P_{x,w}(X)=X^NH_{x,w}(1/X)=\sum_{j=0}^{N}a_jX^{N-j},\qquad a_j=\epsilon_j\lambda_j,\quad \epsilon_j=(-1)^jq^{j(j-1)/2}.
\]

\paragraph{Step 0: a unitary representation of $\GL_N(F)$ containing the system.}
Let $\mathcal V$ be the space of functions $\phi\colon G_f\to W_\lambda$ with $\phi(\gamma gk)=\chi(k)\rho_\lambda(\gamma)\phi(g)$ for $\gamma\in\Gamma$ and
$k\in K^w$ (weight $\lambda$ and character $\chi$ of the base level, Part~III, Definition~\xlab{p3:def:algform}) that are right invariant under
some open subgroup of $\GL_N(F)$; $\GL_N(F)$ acts by $(\rho(g)\phi)(x)=\phi(xg)$, a smooth representation, and the forms of base level in the
system $x$ are the $\phi\in\mathcal V^{K_w}$ with $T_{w,j}\phi=\lambda_j\phi$, where by Part~III, Definition~\xlab{p3:def:heckeM},
$T_{w,j}\phi=\sum_i\rho(g_i)\phi$ for $K_w\operatorname{diag}(\varpi1_j,1_{N-j})K_w=\bigsqcup_ig_iK_w$. Fix a Haar measure on $\GL_N(F)$ with
$\operatorname{vol}(K_w)=1$. For $\phi,\phi'\in\mathcal V$ fixed by an open compact $K'_w\subseteq\GL_N(F)$ put
$B(\phi,\phi')=\operatorname{vol}(K'_w)\langle\phi,\phi'\rangle_{K^wK'_w}$, where $\langle\,,\rangle_{K}$ is the product of
Part~III, Definition~\xlab{p3:def:algform}, at level $K$ (conjugate-linear in the first variable). We claim that $B$ does not depend on
$K'_w$ and is $\GL_N(F)$-invariant; it is positive definite because $G_\lambda$ is. Both claims concern
$I_{K'_w}(\Phi)=\operatorname{vol}(K'_w)\sum_{c\in\Gamma\backslash G_f/K'}\Phi(g_c)/\#\Gamma_{g_c}$, $K'=K^wK'_w$, $\Gamma_g=\Gamma\cap gK'g^{-1}$, for
$\Phi=\phi^{\mathsf H}G_\lambda\phi'$, which is left $\Gamma$-invariant and right $K'$-invariant ($|\chi|=1$). If $K''_w\subseteq K'_w$ is open
and $K''=K^wK''_w$, the finite group $\Gamma_g$ acts on $gK'/K''$ (of size $[K'_w:K''_w]$); its orbits are the double cosets $\Gamma g'K''\subseteq\Gamma gK'$
(if $\gamma gkK''=gk'K''$ with $\gamma\in\Gamma$ then $\gamma\in gK'g^{-1}$), and the stabiliser of $gkK''$ is $\Gamma\cap gkK''(gk)^{-1}$. Counting
the orbits with weights $\#\Gamma_g/\#\mathrm{Stab}$ gives $\sum_{\Gamma g'K''\subseteq\Gamma gK'}1/\#(\Gamma\cap g'K''g'^{-1})=[K'_w:K''_w]/\#\Gamma_g$; since $\Phi$ is constant on
$\Gamma gK'$ and $\operatorname{vol}(K''_w)[K'_w:K''_w]=\operatorname{vol}(K'_w)$, $I_{K''_w}(\Phi)=I_{K'_w}(\Phi)$. For $t\in\GL_N(F)$, $\Phi(\cdot\,t)$ is right invariant
under $K^w\,tK'_wt^{-1}$, $g\mapsto gt$ maps $\Gamma\backslash G_f/K^wtK'_wt^{-1}$ bijectively onto $\Gamma\backslash G_f/K'$ with $\Gamma\cap g(K^wtK'_wt^{-1})g^{-1}=\Gamma_{gt}$,
and $\operatorname{vol}(tK'_wt^{-1})=\operatorname{vol}(K'_w)$ ($\GL_N(F)$ is unimodular); so $I(\Phi(\cdot\,t))=I(\Phi)$, i.e.\
$B(\rho(t)\phi,\rho(t)\phi')=B(\phi,\phi')$. On a fixed level $B$ is a positive multiple of Part~III's product, so orthogonality in (b) may be read
in either. From now on $f\in\mathcal V^{K_w}$ is a nonzero form of base level in the system $x$ (it exists as $x$ occurs at base level).

\paragraph{Step 1: lattices.}
For an $\cO$-lattice $L=g\cO^N\subseteq F^N$ put $f_L=\rho(g)f$; this is well defined ($f$ is $K_w$-fixed) and $\rho(t)f_L=f_{tL}$. Extend
$S\mapsto f_S$ linearly to finite formal $\Z$-combinations of lattices, on which $\GL_N(F)$ acts. For lattices $g\cO^N\subseteq L'=g'\cO^N$ the
elementary divisor theorem ($g'^{-1}g=k_1\operatorname{diag}(\varpi^{e_i})k_2$, $k_i\in K_w$, $e_i\ge0$) shows that the $\cO$-module
$L'/g\cO^N$ has length $\sum e_i=v(\det g)-v(\det g')$. Let
\[
\Lambda_j=\{L:\ \varpi\cO^N\subseteq L\subseteq\cO^N,\ \dim_k\cO^N/L=j\},\qquad \Lambda^1_j=\{L\in\Lambda_j:\ e_1\in L\}\qquad(0\le j\le N),
\]
and $\xi_j=f_{\Lambda^1_j}=\sum_{L\in\Lambda^1_j}f_L$. A lattice $g\cO^N$ lies in $\Lambda_j$ iff $g\in K_w\operatorname{diag}(\varpi1_j,1_{N-j})K_w$
(elementary divisors in $\{0,1\}$, $j$ of them equal to $1$), and $g\mapsto g\cO^N$ identifies the cosets $gK_w$ in that double coset with
$\Lambda_j$. Hence
\begin{equation}\label{p7:gf:chain-T}
f_{\Lambda_j}=T_{w,j}f=\lambda_jf,\qquad \lambda_0=1,\qquad \lambda_Nf=\rho(\varpi)f\ (\Lambda_N=\{\varpi\cO^N\}),\quad\text{so }\lambda_N\ne0 .
\end{equation}
Moreover $\xi_0=f$ ($\Lambda^1_0=\{\cO^N\}$), $\xi_N=0$ ($\Lambda^1_N=\emptyset$), and $\Lambda^1_{N-1}=\{\cO e_1+\varpi\cO^N\}=\{\varpi b^{-1}\cO^N\}$, so
\begin{equation}\label{p7:gf:chain-end}
\xi_{N-1}=\rho(\varpi b^{-1})f=\lambda_N\,\rho(b^{-1})f .
\end{equation}
Each $\xi_j$ is fixed by $I_1$: $k\in I_1\subseteq K_w$ permutes $\Lambda_j$, and $k^{-1}e_1\equiv e_1\bmod\varpi\cO^N$, so for $L\in\Lambda_j$,
$e_1\in kL\iff k^{-1}e_1\in L\iff e_1\in L$.

\paragraph{Step 2: two counts of hyperplanes.}
For $u=(1,u_2,\dots,u_N)\in k^N$ (there are $q^{N-1}$ such $u$) let $n_u\in I_1$ be the identity matrix with first row replaced by
$(1,\tilde u_2,\dots,\tilde u_N)$, $\tilde u_i\in\cO$ lifts of $u_i$, and $m_u=h^{-1}\,{}^tn_u\,h$, the identity matrix with first column
replaced by $(1,\varpi\tilde u_2,\dots,\varpi\tilde u_N)^{\mathsf T}$; $m_u\in I_1$. We claim, as identities of formal combinations of lattices,
\begin{align}
\sum_u n_u^{-1}b\,\Lambda^1_j&=q^{j}\bigl(\Lambda_{j+1}-\Lambda^1_{j+1}\bigr)&&(0\le j\le N-1),\label{p7:gf:chain-HC}\\
\sum_u m_u b^{-1}\,\Lambda^1_{i+1}&=q^{N-2-i}\bigl(b^{-1}\Lambda_{i+1}-\Lambda^1_{i}\bigr)&&(0\le i\le N-2),\label{p7:gf:chain-HCd}
\end{align}
where $\Lambda_j$ stands for $\sum_{L\in\Lambda_j}L$, etc.

\emph{Proof of \eqref{p7:gf:chain-HC}.} Let $H_0=b\cO^N=\{v\in\cO^N:v_1\in\varpi\cO\}$. (i) $L\mapsto bL$ is a bijection from $\Lambda^1_j$ onto
$\{M\in\Lambda_{j+1}:M\subseteq H_0\}$: for $L\in\Lambda^1_j$, $bL\subseteq H_0\subseteq\cO^N$, $bL\supseteq b(\cO e_1+\varpi\cO^N)=\varpi\cO e_1+\varpi H_0=\varpi\cO^N$,
and $v(\det)$ grows by $1$; conversely, for such $M$, $b^{-1}M\subseteq\cO^N$, $b^{-1}M\ni b^{-1}\varpi e_1=e_1$, $b^{-1}M\supseteq\varpi b^{-1}\cO^N\supseteq\varpi\cO^N$,
of colength $j$. (ii) $n_u^{-1}\in K_w$ permutes $\Lambda_{j+1}$ and maps $H_0$ onto $H_u=\{v\in\cO^N:\tilde u\cdot v\in\varpi\cO\}$, whose image in $k^N$ is the
hyperplane $\ker u$. So the left side is $\sum_{M\in\Lambda_{j+1}}\#\{u:\bar M\subseteq\ker u\}\,M$, $\bar M=M/\varpi\cO^N\subseteq k^N$ of codimension
$j+1$ (as $M\supseteq\varpi\cO^N$, $M\subseteq H_u$ iff $\bar M\subseteq\ker u$). The $u$ are the linear forms with $u(\bar e_1)=1$; those vanishing on $\bar M$ are
the forms on $k^N/\bar M$ (dimension $j+1$) with value $1$ at the image of $\bar e_1$: none if $\bar e_1\in\bar M$, i.e.\ $e_1\in M$, and otherwise an
affine subspace of dimension $j$, i.e.\ $q^j$ of them. This is \eqref{p7:gf:chain-HC}.

\emph{Proof of \eqref{p7:gf:chain-HCd} by duality.} For a lattice $L=g\cO^N$ let $L^*=\{v\in F^N:{}^tv\,L\subseteq\cO\}={}^tg^{-1}\cO^N$. Then $L\mapsto L^*$ is an
inclusion-reversing involution, $(tL)^*={}^tt^{-1}L^*$, and $v(\det)$ changes sign. Hence $\Lambda_j^*=\varpi^{-1}\Lambda_{N-j}$ (if $\varpi\cO^N\subseteq L\subseteq\cO^N$
then $\cO^N\subseteq L^*\subseteq\varpi^{-1}\cO^N$, and $v(\det\varpi L^*)=N-j$), and $(\Lambda^1_j)^*=h\Lambda^1_{N-1-j}$ for $0\le j\le N-1$: since $L=L^{**}$, $e_1\in L$ iff
$v_1\in\cO$ for all $v\in L^*$, i.e.\ $L^*\subseteq h\cO^N$; so for $L\in\Lambda^1_j$ the lattice $h^{-1}L^*$ lies in $\cO^N$, contains
$h^{-1}\cO^N=\cO e_1+\varpi\cO^N$ (hence $e_1$ and $\varpi\cO^N$), and has $v(\det)=-j+(N-1)$; conversely for $L'\in\Lambda^1_{N-1-j}$, $hL'\subseteq h\cO^N$ and
$hL'\supseteq h(\cO e_1+\varpi\cO^N)=\cO^N$, so $L=(hL')^*$ satisfies $\varpi\cO^N\subseteq L\subseteq\cO^N$, $e_1\in L$, $v(\det L)=j$. Applying $*$ to
\eqref{p7:gf:chain-HC} for $j=N-2-i$, and using ${}^t(n_u^{-1}b)^{-1}={}^tn_u\,b^{-1}$, we get
$\sum_u{}^tn_ub^{-1}h\Lambda^1_{i+1}=q^{N-2-i}(\varpi^{-1}\Lambda_{i+1}-h\Lambda^1_i)$. Multiply by $h^{-1}$ on the left and use $h^{-1}\,{}^tn_u\,b^{-1}h=m_u\,b^{-1}$
(diagonal matrices commute) and $h^{-1}\varpi^{-1}=b^{-1}$: this is \eqref{p7:gf:chain-HCd}.

\paragraph{Step 3: the operators $U$ and $U'$.}
Let $\Pi\phi=\int_{I_1}\rho(k)\phi\,dk$ (probability Haar measure; a finite average since $\phi$ is smooth), the projection onto $\mathcal V^{I_1}$; it satisfies
$\Pi\rho(k)=\Pi$ for $k\in I_1$ and is self-adjoint for $B$ (invariance of $B$ and $k\mapsto k^{-1}$ preserves the measure). Put
\[
U=q^{N-1}\,\Pi\rho(b)\Pi,\qquad U'=q^{N-1}\,\Pi\rho(b^{-1})\Pi;
\]
then $B(U'\phi,\phi')=B(\phi,U\phi')$ and $B(U\phi,\phi')=B(\phi,U'\phi')$ for all $\phi,\phi'\in\mathcal V$, as $\rho(b)^*=\rho(b^{-1})$. \emph{On $\mathcal V^{I_1}$, $U$ is the Hecke operator of $b$ for $I_1$}, $\phi\mapsto\sum_{\gamma}\rho(\gamma)\phi$
over $I_1bI_1=\bigsqcup_\gamma\gamma I_1$: these cosets are the $\kappa bI_1$ with $\kappa$ running over $I_1/I_b$, $I_b=I_1\cap bI_1b^{-1}$, and for
$\phi\in\mathcal V^{I_1}$, $k\mapsto\rho(kb)\phi$ is constant on the cosets $\kappa I_b$, so $\Pi\rho(b)\phi=[I_1:I_b]^{-1}\sum_{\kappa}\rho(\kappa b)\phi$. It remains to see
$[I_1:I_b]=q^{N-1}$. As $(b^{-1}kb)_{1j}=\varpi^{-1}k_{1j}$, $(b^{-1}kb)_{i1}=\varpi k_{i1}$ and the other entries are unchanged, $I_b=\{k\in I_1:k_{1j}\in\varpi\cO\ (j\ge2)\}$;
the map $k\mapsto$ (first row of $k$ modulo $\varpi$) is constant on the cosets $I_bk$ (the first row of $\kappa k$, $\kappa\in I_b$, is
$\equiv e_1^{\mathsf T}k$), and two elements with the same image differ by an element of $I_b$ (the first row of $k'k^{-1}$ is $\equiv e_1^{\mathsf T}$); its image is
$\{(1,u_2,\dots,u_N)\}$ (the $n_u$). So $[I_1:I_b]=q^{N-1}$.

Apply $\phi\mapsto f_\phi$ (Step~1) to \eqref{p7:gf:chain-HC} and \eqref{p7:gf:chain-HCd}, then $\Pi$; use $\Pi\rho(n_u^{-1})=\Pi\rho(m_u)=\Pi$, that $\xi_j$ and $f$ are
$I_1$-fixed, \eqref{p7:gf:chain-T} and \eqref{p7:gf:chain-end}:
\begin{align}
U\xi_j&=q^j\bigl(\lambda_{j+1}f-\xi_{j+1}\bigr)\quad(0\le j\le N-1),\qquad\text{in particular }U\xi_{N-1}=q^{N-1}\lambda_Nf;\label{p7:gf:chain-R1}\\
U'\xi_{i+1}&=q^{N-2-i}\bigl(q^{1-N}\lambda_{i+1}U'f-\xi_i\bigr)\quad(0\le i\le N-2);\qquad U'f=q^{N-1}\lambda_N^{-1}\xi_{N-1}.\label{p7:gf:chain-R2}
\end{align}
(For the last identity: $U'f=q^{N-1}\Pi\rho(b^{-1})f=q^{N-1}\lambda_N^{-1}\Pi\xi_{N-1}$ by \eqref{p7:gf:chain-end}.) Consequently $UU'f=q^{2N-2}f$, and
\begin{equation}\label{p7:gf:chain-UU}
B(U'f,U'\phi)=B(UU'f,\phi)=q^{2N-2}B(f,\phi)\qquad(\phi\in\mathcal V).
\end{equation}

\emph{Symmetry of the eigenvalues.} The function $\beta(g)=B(f,\rho(g^{-1})f)$ is bi-$K_w$-invariant, and ${}^tg\in K_wgK_w$ (elementary divisors), so
$\beta(g)=\beta({}^tg)$. For $L=g\cO^N$, $B(f_L,f)=B(f,\rho(g^{-1})f)=B(f,\rho({}^tg^{-1})f)=B(f,f_{L^*})$. Summing over $\Lambda_d$ and using
$\Lambda_d^*=\varpi^{-1}\Lambda_{N-d}$: $\bar\lambda_dB(f,f)=B(f,\rho(\varpi^{-1})\lambda_{N-d}f)=\lambda_{N-d}\lambda_N^{-1}B(f,f)$, so
\begin{equation}\label{p7:gf:chain-sym}
\bar\lambda_d=\lambda_{N-d}\,\lambda_N^{-1}\qquad(0\le d\le N).
\end{equation}
Hence, for $y'\ne0$ and $y=q^{N-1}/\bar y'$, with $b'=N-d$ and $\binom{N-b'}2+(N-1)b'=\binom N2+\binom{b'}2$,
\[
\overline{P(y)}=\lambda_N^{-1}\sum_{d}(-1)^dq^{\binom d2}\lambda_{N-d}\,q^{(N-1)(N-d)}y'^{-(N-d)}=(-1)^N\lambda_N^{-1}q^{\binom N2}\,y'^{-N}\,P(y'),
\]
so \emph{the roots of $P$ are stable under $y\mapsto q^{N-1}/\bar y$} (and $0$ is not a root, $a_N=\epsilon_N\lambda_N\ne0$).

\paragraph{Step 4: the linear algebra.}
Let $p_m(X)=\sum_{j\le m}a_jX^{m-j}$, so $p_0=1$, $p_{m+1}=Xp_m+a_{m+1}$, $p_N=P$. By \eqref{p7:gf:chain-R1} and induction,
$p_m(U)f=\epsilon_m\xi_m$ ($0\le m\le N$): $p_{m+1}(U)f=\epsilon_mq^m(\lambda_{m+1}f-\xi_{m+1})+\epsilon_{m+1}\lambda_{m+1}f=\epsilon_{m+1}\xi_{m+1}$, as
$\epsilon_{m+1}=-q^m\epsilon_m$. In particular $P(U)f=\epsilon_N\xi_N=0$. Let $C=\operatorname{span}(\xi_0,\dots,\xi_{N-1})$; by \eqref{p7:gf:chain-R1},
\eqref{p7:gf:chain-R2} $C$ contains $f$, is stable under $U$ and $U'$, and equals $\operatorname{span}\{U^mf\}$.

For $c\in\C$ let $D_c=\sum_{m=0}^{N-1}c^{N-1-m}p_m$; then $(X-c)D_c=P-P(c)$ (telescoping with $p_{m+1}=Xp_m+a_{m+1}$). Put $z_c=D_c(U)f=\sum_{m<N}c^{N-1-m}\epsilon_m\xi_m\in C$.
If $P(c)=0$ then $(U-c)z_c=P(U)f=0$. By \eqref{p7:gf:chain-R2} (with $i=m-1$) and $\epsilon_m=-q^{m-1}\epsilon_{m-1}$,
\[
U'z_c=\Bigl(\sum_{m=0}^{N-1}c^{N-1-m}a_mq^{-m}\Bigr)U'f+q^{N-2}\sum_{m=1}^{N-1}c^{N-1-m}\epsilon_{m-1}\xi_{m-1}.
\]
Multiplying by $c$: the first coefficient becomes $q^{-N}\sum_{m<N}a_m(qc)^{N-m}=q^{-N}(P(qc)-a_N)$, the second sum becomes $z_c-\epsilon_{N-1}\xi_{N-1}$, and
$q^{-N}a_NU'f=q^{-1}\epsilon_N\xi_{N-1}=-q^{N-2}\epsilon_{N-1}\xi_{N-1}$ by \eqref{p7:gf:chain-R2}. Hence, for every $c$,
\begin{equation}\label{p7:gf:chain-star}
c\,U'z_c=q^{-N}P(qc)\,U'f+q^{N-2}z_c .
\end{equation}
Let now $P(c)=0$, so $Uz_c=cz_c$. Pairing \eqref{p7:gf:chain-star} with $U'f$ on the left, using \eqref{p7:gf:chain-UU} and $B(U'f,z_c)=B(f,Uz_c)=cB(f,z_c)$:
$cq^{2N-2}B(f,z_c)=q^{-N}P(qc)q^{2N-2}B(f,f)+q^{N-2}cB(f,z_c)$, i.e.
\begin{equation}\label{p7:gf:chain-pair}
c\,(q^N-1)\,B(f,z_c)=P(qc)\,B(f,f).
\end{equation}
Pairing \eqref{p7:gf:chain-star} with $z_c$ on the right, using $B(cU'z_c,z_c)=\bar cB(z_c,Uz_c)=|c|^2B(z_c,z_c)$ and $B(U'f,z_c)=cB(f,z_c)$:
\[
(|c|^2-q^{N-2})\,B(z_c,z_c)=q^{-N}\overline{P(qc)}\,c\,B(f,z_c)=\frac{|P(qc)|^2}{q^N(q^N-1)}\,B(f,f).
\]
\emph{(i) Root bound.} If $P(c)=0\ne P(qc)$, the right side is $>0$ ($f\ne0$), so $B(z_c,z_c)>0$ and $|c|^2>q^{N-2}$.
\emph{(ii) Two roots.} If $c\ne0$ and $P(c)=P(qc)=0$, then $D_c(U)f=z_c=0$: by \eqref{p7:gf:chain-star} $U'z_c=c^{-1}q^{N-2}z_c$, and by \eqref{p7:gf:chain-pair}
$B(f,z_c)=0$; so $B(U^mf,z_c)=B(f,U'^mz_c)=(c^{-1}q^{N-2})^mB(f,z_c)=0$ for all $m$, i.e.\ $z_c\perp C$; as $z_c\in C$, $z_c=0$.

\paragraph{Step 5: proof of (a).}
Let $P(c)=0$ and $|c|^2q^k=q^N$, $k\ge1$; we show $P(cq^i)=0$ for $0\le i<k$ by strong induction on $i$. For $i=0$ this is the hypothesis.
Let $1\le i<k$ and $j=k-1-i\ge0$. If $j<i$, $cq^j$ is a root by induction, hence so is
$q^{N-1}/\overline{cq^j}=q^{N-1}c/(|c|^2q^j)=cq^{k-1-j}=cq^i$ (Step~3). If $j\ge i$, $cq^{i-1}$ is a root by induction; were $cq^i=q\cdot cq^{i-1}$ not a root, (i)
would give $q^{N-k}q^{2i-2}=|cq^{i-1}|^2>q^{N-2}$, i.e.\ $2i>k=i+1+j$, $i>j+1$, a contradiction. (In particular $k\le N$, the $cq^i$ being distinct.)

\paragraph{Step 6: proof of (b).}
\emph{Cancellation.} Let $c\ne0$, $k\ge0$, and $G\in\C[X]$ with $P=\prod_{i<k}(X-cq^i)\cdot G$ and $G(cq^k)=0$. Then $G(U)f=0$. Induction on $k$ (for all
$G$): for $k=0$, $G=P$. For $k+1$: $P=\prod_{i<k}(X-cq^i)\cdot G_1$ with $G_1=(X-cq^k)G$, $G_1(cq^k)=0$, so $G_1(U)f=0$ by induction, i.e.\
$U\,G(U)f=cq^kG(U)f$. Also $P=(X-cq^k)\cdot Q G$ with $Q=\prod_{i<k}(X-cq^i)$, and $cq^k\ne0$, $P(cq^k)=0=P(cq^{k+1})$ (as $G(cq^{k+1})=0$); by (ii),
$D_{cq^k}(U)f=Q(U)G(U)f=0$, which by the eigenvalue equation is $Q(cq^k)G(U)f$; and $Q(cq^k)=c^k\prod_{i<k}(q^k-q^i)\ne0$. So $G(U)f=0$.

\emph{Orthogonality.} Let $P=\prod_{i=0}^{k}(X-cq^i)\cdot S$, $c\ne0$, $c'=cq^k$, and $G=(X-c')S$. Then $P=\prod_{i<k}(X-cq^i)\cdot G$ and $G(c')=0$, so
$G(U)f=0$; as $G(U)$ commutes with $U$, it kills $C=\operatorname{span}\{U^mf\}$. Let $\eta=\bar G(U')f\in C$ ($C$ is $U'$-stable). From
$B(U'\phi,\phi')=B(\phi,U\phi')$ and conjugate-linearity in the first variable, $B(\bar G(U')\phi,\phi')=B(\phi,G(U)\phi')$; so
$B(\eta,\eta)=B(f,G(U)\eta)=0$ and $\eta=0$. Hence for every $y\in\mathcal V$, $B(f,(U-c')S(U)y)=B(\bar G(U')f,y)=0$. For $y\in\mathcal V^{I_1}$ (in
particular for every form of level $K^wI_1$), $U$ is the Hecke operator of $b$ for $I_1$ (Step~3) and $\mathcal V^{I_1}$ is stable under it, so this is
(b). (No condition on $|c|$ is needed here.)

\paragraph{Step 7: the particular case in (a).}
Let $(W,V)$ be the theta pair of ranks $r'=n=N-t'$, $n'=N$, and $\nu_w=\mathrm{Fr}_{r'}(\chi_W,w)$ (\cref{def:p7g-pairchars}). By the proof of (F2b), (F2c) in
\cref{lem:p7g-F2}, $\nu_w=\upsilon(\varpi_w)^{2r'_--r'}q^{r'/2}$ with $\upsilon$ unitary, so $|\nu_w|^2=q^{r'}=q^{N-t'}$: the centring condition holds
automatically, and (a) applies with $c=\nu_w$, $k=t'$, once $P(\nu_w)=0$. Let $w\nmid\ell$ and suppose $\det(1-N_x(\Frob_w))=0$. By (F2b),
$N_x(\Frob_w)=\chi^{\rm norm}_{V,\iota}(\Frob_w)\rho_x(\Frob_w)=\iota\nu_w^{-1}\rho_x(\Frob_w)$, so $\iota\nu_w$ is an eigenvalue of $\rho_x(\Frob_w)$: there is
$v\ne0$ with $\rho_x(\Frob_w)v=\iota\nu_w\,v$. By \cref{thm:p7g-F1-precise}(2K) the polynomial $\iota P$ (coefficients mapped by $\iota$) kills $\rho_x(\Frob_w)$, so
$0=(\iota P)(\rho_x(\Frob_w))v=(\iota P)(\iota\nu_w)\,v=\iota\bigl(P(\nu_w)\bigr)v$, and $P(\nu_w)=0$ as $\iota$ is injective. (Only this direction is used:
every eigenvalue of $\rho_x(\Frob_w)$ is a root of $\iota P$. Nothing is claimed about which roots of $P$ are eigenvalues.) By (a), $\nu_wq^i$, $0\le i<t'$,
are roots of $P$; they are pairwise distinct ($q>1$), so the pairwise coprime factors $X-\nu_wq^i$ divide $P$, and so does their product, i.e.
$\prod_{i<t'}(X-q^i)$ divides $\nu_w^{-N}P(\nu_wX)$; and $H_{x,w}((\nu_wq^{t'-1})^{-1})=(\nu_wq^{t'-1})^{-N}P(\nu_wq^{t'-1})=0$, i.e.\ $H_{x,w}(X_w)=0$
for the test value $X_w$ of Part~VI, Definition~\xlab{p6:sl:def:testvalue}. A weak lift has $\det(1-N_x(g))=0$ for all $g\in G_E$, in particular
at $g=\Frob_w$.
 \end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace Taylor--Wiles places for one lift]\label{prop:p7r-tw-places}
Let $x_0$ be a base-level system lifting a row $R$ (trace $\psi\tr R+\sum_{e<t'}\cyc^{-e}$). There are a finite totally ordered $J$, a
monotone $\mathrm{ty}\colon J\to\{1,\dots,t'-1\}$, and $h_0$, $g_0$ as in \ref{inp:triangle}, such that for every $\nu\ge1$ there are places
$(w_j)_{j\in J}$ off the base level and outside $S_\ell$, forming a triangle as in \ref{inp:triangle}, at which \ref{inp:chain} holds for
all weak lifts congruent to $x_0$, with $H_j$ independent of $\nu$-dependent choices other than the places.
\end{proposition}
\begin{proof}
\emph{The set $\mathcal W$.} \Cref{thm:p7t-even-precise} applies to every set $\mathcal W$ of Frobenius data that, for each $\nu\ge1$ and $g\in G_E$, contains most Frobenii near
$\delta^{\ell^\nu}g$ for some $\delta\in\ker\cyc$. Let $\mathcal X_0$ be the finite set of base-level weak lifts congruent to $x_0$, and $\mathcal W_0$ the set of data $(w,B,\varphi)$ with $w$
off $S_\ell$, $w,\bar w$ off the base level, and, for each $x\in\mathcal X_0$, every coefficient of $\det(X-\rho_x(\varphi))-\iota P_{x,w}$ of absolute value $\le\frac12$. By
\cref{thm:p7g-F1-precise}(2L) for each $x$, Lemma~\xlab{p8:lem:filter}(a) of Part~VIII, (c), $\mathcal W_0\in\Fm$. Let $\mathcal W$ be the set of data in $\mathcal W_0$ with $\det(1-\psi R(\varphi))\in\Zlbar^\times$.
By (Row7) there are $\gamma$ in an inertia group $I_{B_0}$ above $M$, with $B_0$ not above $\ell$, and $y_0$ with $R(\gamma)=y_0\cdot1$ and $y_0^{\ell^aj}-1\in\Zlbar^\times$ for $a\ge0$, $1\le j\le4n+2$
($n$ the rank of $R$). Moreover $\cyc(\gamma)=1$ ($\cyc$ is unramified away from $\ell$) and $\psi(\gamma)=1$ ($\psi=\psi_\vartheta$ is unramified at the places above $M$: by
\cref{def:p7-twist} the tame part of $\vartheta$ is supported on $Q$, with $(\Nm Q,M)=1$, and the avatar is unramified outside $\ell$ and the conductor, \S\ref{subsec:p7g-conv}).
Given $\nu$ and $g$, let $\mu_1,\dots,\mu_n$ be the eigenvalues of $\psi R(g)$, units by Lemma~\xlab{p8:lem:integral} of Part~VIII; $y_0$ is a unit too. For each $k$ at most one $i\in\{1,\dots,n+1\}$ has
$y_0^{i\ell^\nu}\mu_k\equiv1$: two such $i<i'$ would give $y_0^{(i'-i)\ell^\nu}\equiv1$ with $1\le i'-i\le n\le4n+2$, against (Row7). Choose $i$ for which no $k$ does, and put $\delta=\gamma^i\in\ker\cyc$.
Then $\psi R(\delta^{\ell^\nu}g)=y_0^{i\ell^\nu}\psi R(g)$, so $\det(1-\psi R(\delta^{\ell^\nu}g))=\prod_k(1-y_0^{i\ell^\nu}\mu_k)$ is a unit (each factor $1-x$ with $x$ a unit and $x\not\equiv1$ has
$|1-x|=1$). The map $\varphi\mapsto\det(1-\psi R(\varphi))$ is continuous with values in $\Zlbar$ (Lemma~\xlab{p8:lem:integral} of Part~VIII), and $\Zlbar^\times=\{|z|\ge1\}\cap\Zlbar$ is open, so it is a unit on an
open neighbourhood $N$ of $\delta^{\ell^\nu}g$; and $\mathcal W\supseteq\{d\in\mathcal W_0:\varphi_d\in N\}$, which lies in $\Fm_{\delta^{\ell^\nu}g}$ (Lemma~\xlab{p8:lem:filter}(b) of Part~VIII).

\emph{The triangle.} \Cref{thm:p7t-even-precise} now gives $J,\mathrm{ty}$ and, for each $\nu$, a triangle with Frobenius data in $\mathcal W$. The element $g_0$ and $h_0$ come from
\cref{lem:p7t-generator}: if $\ell>h^2$ an inertia element at $\ell$ whose cyclotomic character generates $(\Z/\ell)^\times$ gives $h_0=0$; otherwise a Frobenius at a chosen place above $p_i$
prime to $\ell$, for which $p_i^a-1\mid\NGL$ ($0<a<t$), gives $h_0=v_\ell(\NGL)$.

\emph{Chains.} Fix $\nu$, the triangle, $j\in J$, and write $(w,B,\varphi)=(w_j,B_j,\varphi_j)\in\mathcal W$, $q=q_w\equiv1\bmod\ell^\nu$, $\nu_w$ as in \cref{lem:p7r-chain}(a), and
$\tilde P_x(X)=\nu_w^{-n_V}P_{x,w}(\nu_wX)$. Let $x\in\mathcal X_0$.
(i) \emph{Chain.} $w\nmid\ell$, $w,\bar w$ are off the base level and $x$ is a weak lift, so by \cref{lem:p7r-chain}(a), $\prod_{i<t'}(X-q^i)$ divides $\tilde P_x$; write
$\tilde P_x=\prod_{i<t'}(X-q^i)\cdot H_x$, $H_x\in\C[X]$ monic.
(ii) \emph{Congruence with the characteristic polynomial.} $\chi=\chi^{\rm norm}_{V,\iota}(\varphi)=\iota\nu_w^{-1}$ ((F2b)) is a unit (Lemma~\xlab{p8:lem:integral} of Part~VIII), and $\det(X-N_x(\varphi))=\det(X-\chi\rho_x(\varphi))$ has
coefficients in $\Zlbar$. As $\varphi\in\mathcal W_0$, Lemma~\xlab{p8:lem:H} of Part~VIII with $M=\rho_x(\varphi)$, $Q=\iota P_{x,w}$ and $u=\chi$ gives that $\chi^{n_V}(\iota P_{x,w})(\chi^{-1}X)=\iota\tilde P_x$ has
coefficients in $\Zlbar$ and $\iota\tilde P_x\equiv\det(X-N_x(\varphi))$.
(iii) \emph{Congruence with the row.} $x$ is congruent to $x_0$, so $\det(X-N_x(\varphi))\equiv\det(X-N_{x_0}(\varphi))$, and the latter is $\det(X-\psi R(\varphi))\prod_{i<t'}(X-\cyc(\varphi)^{-i})$ (the
traces of $N_{x_0}$ and of $\psi R\oplus\bigoplus_{e<t'}\cyc^{-e}$ agree on $G_E$, hence the characteristic polynomials agree, by Newton's identities in characteristic $0$).
(iv) \emph{Cancellation.} $\iota\prod_{i<t'}(X-q^i)$ is monic with coefficients in $\Zlbar$, and $\iota q^i=\cyc(\varphi)^{-i}\equiv1$ ($q\equiv1\bmod\ell^\nu$), so both $\iota\prod_{i<t'}(X-q^i)$ and
$\prod_{i<t'}(X-\cyc(\varphi)^{-i})$ reduce to $(X-1)^{t'}$ in $\Flbar[X]$. Division of $\iota\tilde P_x\in\Zlbar[X]$ by the monic $\iota\prod(X-q^i)$ shows $\iota H_x\in\Zlbar[X]$. Reducing (ii), (iii):
$(X-1)^{t'}\,\overline{\iota H_x}=(X-1)^{t'}\,\overline{\det(X-\psi R(\varphi))}$ in the domain $\Flbar[X]$, so $\overline{\iota H_x}=\overline{\det(X-\psi R(\varphi))}$ and
$\iota H_x(1)\equiv\det(1-\psi R(\varphi))$, a unit as $\varphi\in\mathcal W$.
(v) Put $H_j=\prod_{x\in\mathcal X_0}\iota H_x\big/\prod_{x\in\mathcal X_0}\iota H_x(1)\in\Zlbar[X]$ ($H_j=1$ if $\mathcal X_0=\emptyset$). Then $H_j(1)=1$, each $\iota H_x$ divides $H_j$ in $\Zlbar[X]$ up to a
unit, $H_j$ depends only on the places (not on other $\nu$-dependent choices), and $\tilde P_x=\prod_{i<t'}(X-q^i)\cdot H_x$ with $H_x\mid\iota^{-1}H_j$: this is \ref{inp:chain} at $w_j$.
\end{proof}

\begin{proposition}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace The deformed norm family]\label{prop:p7r-family}
In the situation of \ref{inp:hecke}, \ref{inp:onep} for all $j\in J$, let $\alpha_j$ be variables and $\mathfrak a\subseteq\mathbb T_L[\alpha_J]$ the
\emph{tied ideal}, generated by the $\ell^\nu\tr[g]$ and the $\tr[(\gamma_j-1-\alpha_j(\varphi_j-1)H_j(\varphi_j))g]$, $g\in G_E$. Let
$\sigma$ be as in \ref{inp:onep} and $\delta=\NGL^2\delta'$. There are $\mathcal N_S,Y_S\in\mathcal A_L$ ($S\subseteq J$), commuting with $\mathbb T_L$,
with $\mathcal N_\emptyset=\mathrm{Nm}_L$, $Y_\emptyset=\delta^{\#J}$, such that
\[
\sigma\Bigl(\sum_{S\subseteq J}\mathcal N_{J\smallsetminus S}\,G_S\Bigr)=0\quad(G=\textstyle\sum_SG_S\alpha_S+\dots\in\mathfrak a),\qquad
\sigma(\delta^{\#J}\mathcal N_S)=\sigma(Y_S\,\mathrm{Nm}_L)\quad(S\subseteq J),
\]
where $G_S$ is the coefficient of $\alpha_S=\prod_{j\in S}\alpha_j$.
\end{proposition}
\begin{proof}
Let $\mathcal N=\prod_j(\mathrm{Nm}_{w_j}+\alpha_j\partial_j)$, with $\partial_j$ from \ref{inp:onep}; operators at different places commute, so
$\mathcal N=\sum_S\mathcal N_S\alpha_S$ with $\mathcal N_S=\prod_{j\in S}\partial_j\prod_{j\notin S}\mathrm{Nm}_{w_j}$, and $\mathcal N_\emptyset=\mathrm{Nm}_L$; translations at
the $w_j$ commute with $\mathbb T_L$. \emph{First identity.} The left side is the coefficient of $\alpha_J$ in $\mathcal N\cdot G$, with
$\alpha_j^2$ discarded. As $\mathfrak a$ is an ideal and $\mathcal N$ commutes with $\mathbb T_L$, it suffices to treat $G=G'z$ with $z$ a generator. For
$z=\ell^\nu\tr[g]$, $\sigma$ kills $\ell^\nu$. For $z=\tr[(\gamma_j-1)g]-\alpha_j\tr[(\varphi_j-1)H_j(\varphi_j)g]$, the factor at $j$ contributes
$\mathrm{Nm}_{w_j}\tr[(\gamma_j-1)g]=0$ in degree $0$ in $\alpha_j$ and
$\partial_j\tr[(\gamma_j-1)g]-\mathrm{Nm}_{w_j}\tr[(\varphi_j-1)H_j(\varphi_j)g]$, killed by $\sigma$, in degree $1$; the other factors and $G'$ only
multiply these. \emph{Second identity.} By \ref{inp:base}(d) there is a Higman operator $\Psi\in\mathcal A_L$ with $\sum_{h\in H_L}h^{-1}\Psi h=\NGL$
(every stabiliser of $H_L$ on the finite set of classes of the raised level has order dividing $\NGL$; take $\Psi$ supported on
orbit representatives, weighted by $\NGL/\#\mathrm{Stab}$). Write $\equiv$ for equality under $\sigma$ and $\mathrm{Nm}=\mathrm{Nm}_L$. Note that for
$j\notin S$, $\mathcal N_S=N'\mathrm{Nm}_{w_j}$ and $\mathcal N_{S\cup\{j\}}=N'\partial_j$ with the same $N'$ (the product of the other factors). We
show by strong induction on $S$: for $i\ge\#S$ there is $Y$ with $\delta^i\mathcal N_S\equiv Y\,\mathrm{Nm}$, and $Y=\delta^i$ if $S=\emptyset$. For
$S=\emptyset$ this is $\mathcal N_\emptyset=\mathrm{Nm}$. Let $S\ne\emptyset$, $i=e+1$, and $A=\NGL\,\delta'\delta^e\mathcal N_S$. We claim
$A(k-1)\equiv0$ for every $j$ and $k\in\GL_{n_V}(k_{w_j})$. If $j\notin S$, $\mathcal N_S=N'\mathrm{Nm}_{w_j}$ and $\mathrm{Nm}_{w_j}(k-1)=0$. If $j\in S$,
$\mathcal N_S=N'\partial_j$ and $\mathcal N_{S\smallsetminus\{j\}}=N'\mathrm{Nm}_{w_j}$; by \ref{inp:onep} and the induction hypothesis for
$S\smallsetminus\{j\}$ and $e$,
\[
A(k-1)=\delta'\delta^eN'\cdot\NGL\partial_j(k-1)\equiv\delta'\delta^eN'\mathrm{Nm}_{w_j}Z_k=\delta^e\mathcal N_{S\smallsetminus\{j\}}\,\delta'Z_k
\equiv Y'\,\mathrm{Nm}\,\delta'Z_k=Y'\delta'\,\mathrm{Nm}\,Z_k=0 ,
\]
using that $\delta'$ commutes with $H_L$ and with the $\mathcal N_S$. As $H_L$ is generated by the factors, $\sigma(A)\sigma(h)=\sigma(A)$ for all
$h\in H_L$, so $\NGL A=\sum_hAh^{-1}\Psi h\equiv A\Psi\,\mathrm{Nm}$. Since $\delta^{e+1}\mathcal N_S=\NGL^2\delta'\delta^e\mathcal N_S=\NGL A$, we may take
$Y=A\Psi$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace The top coefficient clears]\label{prop:p7r-top}
In the situation of \cref{prop:p7r-family}, let $A,\delta_0\in\mathbb T_L$ and $n_0\in\overline\Z_\ell$ with
$2\,n_V!\,(n_0\NGL^2)^{\#J+1}\mid\ell^\nu$, and suppose \ref{inp:onep} holds with $\delta'=A\delta_0$. Let
$\mathcal D=\sum_S\mathcal D_S\alpha_S+\dots\in\mathbb T_L[\alpha_J]$ with $(\delta_0-n_0)\mathcal D\in\mathfrak a$. Let $l,y$ be forms of base level with
$d_l\,l$ integral ($d_l\in\N$), $A\delta_0\,l=n_0Ay$, $\delta_0y=n_0y$, and $\mathcal D_Sy=0$ for $S\ne J$. Then
$d_l\,\NGL\,A^{\#J+1}\mathcal D_J\,y$ is integral.
\end{proposition}
\begin{proof}
Put $i=\#J$, $\delta=\NGL^2A\delta_0$, $n_1=n_0\NGL^2$, and write $\ell^\nu=2\,n_V!\,n_1^{i+1}\mu'$. Let $\sigma$ be reduction modulo
$n_1^{i+1}\mu'\mathcal A_L$; it kills every $T$ with $2\,n_V!\,T\in\ell^\nu\mathcal A_L$ (no $\Z$-torsion in $\mathcal A_L$), and $\sigma(a)=\sigma(b)$ means
$a-b\in n_1^{i+1}\mu'\mathcal A_L$. Let $G=\sum_S\mathcal N_{J\smallsetminus S}\mathcal D_S$ (the $\alpha_J$-coefficient of $\mathcal N\mathcal D$). Since
$\delta-n_1A=\NGL^2A(\delta_0-n_0)$, the element $(\delta^{i+1}-(n_1A)^{i+1})\mathcal D$ lies in $\mathfrak a$, so by \cref{prop:p7r-family}
$\sigma(n_1^{i+1}A^{i+1}G)=\sigma(\delta^{i+1}G)$, and
\[
\sigma(\delta^{i+1}G)=\sigma\Bigl(\sum_S\delta^{i}\mathcal N_{J\smallsetminus S}\,\delta\mathcal D_S\Bigr)=\sigma(G'),\qquad
G'=\sum_SY_{J\smallsetminus S}\,\mathrm{Nm}_L\,\delta\mathcal D_S .
\]
Let $\Psi$ be the Higman operator, so that $\mathrm{Nm}_L\Psi z=\NGL\,z$ for base-level $z$, and put $u=\Psi(d_ll)$, an integral form with
$\mathrm{Nm}_Lu=d_l\NGL\,l$. Then $\delta\mathcal D_S\mathrm{Nm}_Lu=d_l\NGL\,\mathcal D_S\delta l=d_l\NGL\,n_1\mathcal D_SAy$, which vanishes for $S\ne J$;
and $Y_\emptyset=\delta^i$ acts on $Ay$ as $(n_1A)^i$. Hence $G'u=n_1^{i+1}\,d_l\NGL\,A^{i+1}\mathcal D_Jy$. On the other hand
$G'-n_1^{i+1}A^{i+1}G=n_1^{i+1}\mu'W$ for some $W\in\mathcal A_L$. Dividing by $n_1^{i+1}\ne0$,
$d_l\NGL\,A^{i+1}\mathcal D_Jy=(A^{i+1}G+\mu'W)u$, which is integral.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Ribet element on the Hecke side]\label{lem:p7r-hecke-ribet}
Let $\beta_i$ ($i\in\mathcal I$) be functions on the systems of level $L$ and $\mathcal X$ a set of systems, $\pi\in\mathcal X$. Suppose that for every
$\overline\Z_\ell$-algebra $S$ of families of polynomials and every $S$-module $\mathcal J$ containing $X_j$, the characteristic polynomial
coefficients, the $\ell^\nu\tr[g]$ and the tied relations (as in \cref{thm:p7r-ribet-precise}), there is a common Ribet element for
the $\beta_i$ at $\pi$ with $v(m\,d)\le b$ for a fixed $m$. Then each $\beta_i$ is a function of some element of $\mathbb T_L$, and there is
$\mathcal D\in\mathbb T_L[\alpha_J]$ with $\beta_i\mathcal D\in\mathfrak a$ for all $i$, whose coefficients at the $\alpha_S$, $S\subsetneq J$, vanish on $\mathcal X$, and
with $v(m\,\mathcal D_J(\pi))\le b$.
\end{lemma}
\begin{proof}
Take $S$ the image of $\mathbb T_L[\alpha_J]$ in the families of polynomials (evaluation at each system) and $\mathcal J$ the image of $\mathfrak a$;
the hypotheses on $S$, $\mathcal J$ hold by \ref{inp:hecke}(a). Lift the common Ribet element $f\in S$ to $\mathcal D$; since $\beta_i\in S$ is a
constant family, it is the image of $\beta_i'\in\mathbb T_L$, and $\beta_i'\mathcal D$ maps into $\mathcal J$; as the map from $\mathbb T_L[\alpha_J]$ to
families is injective (a function on systems is determined by its values), $\beta_i'\mathcal D\in\mathfrak a$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\,\NumberTag{IW}\enspace Clearing at one lift]\label{prop:p7r-clear-one}
Let $\mathcal X$ be a set of base-level systems each lifting a row with a twisted lattice (\ref{inp:rows}), and $x_0\in\mathcal X$ such that the
twisted row of $x_0$ has $\rsel\le\rsel_0<\infty$. Let $\vartheta$ have $\rram\le\mathrm{ram}$. There are a family $L$ of auxiliary places and
a function $s$ on the systems of level $L$ such that
\begin{enumerate}[label=(\alph*)]
\item $v(\NGL^2\,s(x_0))\le\rsel_0+2t'\,\mathrm{ram}+n\cdot\locl+\errl$;
\item if $l,y$ are forms of base level with $\NGL\,l$ integral, $y$ supported on the systems in $\mathcal X$, and $l,y$ having the same
components at every base-level system that is a weak lift, then $\NGL^2\cdot s\,y$ is integral (where $s\,y$ scales the
$x$-component by $s(x)$).
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Weak lifts.} For every base-level system $x$ that is not a weak lift some $g$ has $\det(1-N_x(g))\ne0$; these determinants are
integral (\ref{inp:base}(c): continuous representations of compact groups). Choosing one $g=\mathrm{elt}_k$ for each such $x$ and
$\mathrm{value}_k=\det(1-N_x(\mathrm{elt}_k))\ne0$, the function
$\delta_0=\prod_k(\mathrm{value}_k-\det(1-N(\mathrm{elt}_k)))\in\mathbb T_L$ vanishes at every base-level system that is not a weak lift, and equals
$n_0=\prod_k\mathrm{value}_k$ on $\mathcal X$ (lifts are weak lifts: $\det(1-N_x(g))=0$ because the trace contains the trivial
character). \emph{Places.} Take $J,\mathrm{ty},h_0,g_0$ from \cref{prop:p7r-tw-places} for $x_0$; they do not depend on $\nu$. Choose $\nu$ with
$2\,n_V!\,(n_0\NGL^2)^{\#J+1}\mid\ell^\nu$, then the places $w_j$ for this $\nu$, and $L=(w_j)$. Let $A$ be the indicator of the systems
congruent to $x_0$ (\ref{inp:hecke}(b)). \emph{Ribet element.} By \ref{inp:base}(c) the $N_x$, $x$ of level $L$, satisfy the hypotheses
of \cref{thm:p7r-ribet-precise}; with $m=\NGL^2$ it gives, for every trace ideal, a common Ribet element for the functions
$\beta_g=\det(1-N(g))$ with $v(\NGL^2d)\le b:=\rsel_0+2t'\mathrm{ram}+n\locl+\errl$. \Cref{lem:p7r-hecke-ribet} gives $\mathcal D$; since $\delta_0-n_0$
lies in the ideal generated by the $\beta_g$, $(\delta_0-n_0)\mathcal D\in\mathfrak a$. \emph{Clearing.} Put $s=A^{\#J+1}\mathcal D_J$; then $s(x_0)=\mathcal D_J(x_0)$
($A(x_0)=1$), which gives (a). For (b), $\delta_0y=n_0y$ ($y$ supported on $\mathcal X$); $A\delta_0l=A\delta_0y=n_0Ay$, because $\delta_0$ vanishes at
the systems that are not weak lifts and $l,y$ agree at weak lifts; and $\mathcal D_Sy=0$ for $S\ne J$. At a base-level system where
$A\delta_0\ne0$, i.e.\ a weak lift congruent to $x_0$, \cref{prop:p7r-tw-places} gives the chains required by \ref{inp:onep} (with
$\psi_a=\chi^{\rm norm}_{V,\iota}$, trivial on $I_{w_j}$, and $\psi_a(\varphi_j)=\iota\nu_{w_j}^{-1}$ by \cref{lem:p7g-F2}(F2b), $\varphi_j$ being a geometric
Frobenius; so the rescalings of \ref{inp:chain} and \ref{inp:onep} agree). So
\cref{prop:p7r-top} with $d_l=\NGL$ gives (b).
\end{proof}

\begin{theorem}[\NumberTag{LIN}\,\NumberTag{AUT}\enspace C5.9, precise form]\label{thm:p7r-auxlevel-precise}
Let $Z$ be a space of forms on $V$ spanned by \emph{lift generators}: forms $y\in Z$ in the range of $e_c$ for labels $c$ forming a
lift setting for $\vartheta$, Hecke eigenforms whose system lifts a row $R$ (\cref{thm:p7-rows}) such that $\psi R$ has a lattice as in
\ref{inp:rows} with $\rsel\le\rsel_0<\infty$; let $\rram\le\mathrm{ram}$. Then there is an operator $\Lambda$ on $Z$, diagonal in a basis of
lift generators (so preserving every Hecke eigenspace in $Z$), whose eigenvalues $\mu$ satisfy
\[
v(\iota\mu)\le\rsel_0+2t'\,\mathrm{ram}+n\cdot\locl+\errl ,
\]
and such that $\Lambda(\pr_Zy)$ is integral at $\iota$ for every $y$ integral at $\iota$ and $(e,Z^\perp)$-tested
(\cref{def:p7-tested}), where $e$ is any central idempotent of the group algebra whose range contains the ranges of the relevant $e_c$.
\end{theorem}

\begin{lemma}[\NumberTag{AUT}\enspace False lifts]\label{lem:p7r-false-lifts}
Let $Z$ be stable under the Hecke polynomial operators at split places and under $e_c$, $\operatorname{range}(e_c)\subseteq\operatorname{range}(e)$,
and $y$ $(e,Z^\perp)$-tested. Let $s'$ be a function on base-level systems vanishing at those that are not weak lifts. Then
$s'\,e_c(y-\pr_Zy)=0$.
\end{lemma}
\begin{proof}
Fix a split place $w\nmid\ell$ off the level, with $w,\bar w$ outside the chosen places and $Q$. By \cref{lem:p7r-chain}(a), for a weak lift
($\det(1-N_x(\Frob_w))=0$) the numbers $\nu_w,\nu_wq,\dots,\nu_wq^{t'-1}$ are roots of $P_{x,w}$, so $H_{x,w}(X_w)=0$ at the test value
$X_w=(\nu_wq^{t'-1})^{-1}$, and the
Hecke polynomial operator $H_w(X_w)$ at the lift value $X_w$ kills every base-level form of a weak-lift system. Let
$U=\operatorname{range}(e_c)\cap Z^\perp$ and $K=U\cap\ker H_w(X_w)$; both are Hecke-stable, and $K$ consists of false lifts for $(e,Z^\perp)$
(it lies in $\operatorname{im}e\cap\ker H_w(X_w)\cap Z^\perp$). Since $y$ is tested and
$\pr_Zy\in Z\perp K$, the vector $e_c(y-\pr_Zy)$ ($e_c$ is self-adjoint and $Z$ is $e_c$-stable) lies in $U\cap K^\perp$. An isotypic
vector of $U\cap K^\perp$ in a weak-lift system lies in $K$, hence is $0$; so every isotypic component of $e_c(y-\pr_Zy)$ at a weak lift
vanishes, and $s'$ kills it.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7r-auxlevel-precise}]
Choose a basis $(b_k)$ of $Z$ among lift generators, with labels $c_k$ and systems $x_k$. Let $\mathcal G$ be the set of operators $\Lambda$ on $Z$
such that $\Lambda(\pr_Zy)$ is integral for every integral tested $y$; it is closed under integral linear combinations. \emph{One
generator.} For $k$ fixed, let $\mathcal X$ be the base-level systems containing a nonzero lift generator of type $c_k$, and apply
\cref{prop:p7r-clear-one} to $x_0=x_k$; let $G_k=\NGL^2\,s\circ e_{c_k}$, restricted to $Z$. Every lift generator is an eigenvector of $G_k$
(it lies in the range of $e_{c_k}$ and in one system, or $e_{c_k}$ kills it), with eigenvalue at $b_k$ equal to $\NGL^2s(x_k)$, of
valuation $\le b$. For $y$ integral and tested, take $l=e_{c_k}y$ (so $\NGL l$ is integral by \ref{inp:base}(b)) and
$y'=e_{c_k}\pr_Zy$ (base level, supported on $\mathcal X$); by \cref{lem:p7r-false-lifts}, $l$ and $y'$ agree at weak lifts. So
\cref{prop:p7r-clear-one}(b) shows $G_k(\pr_Zy)=\NGL^2s\,y'$ integral: $G_k\in\mathcal G$. \emph{All generators.} Let $l_k(p)$ be the eigenvalue of
$G_k$ at $b_p$. Choose integral $d_p$ with $|\sum_pd_p\,l_p(k)|\ge|l_k(k)|$ for all $k$ (the eigenvalue of $\sum_pd_pG_p$ at $b_k$ is $\sum_pd_pl_p(k)$): the product over $k$ of the linear forms
$\sum_pl_p(k)X_p$ (whose coefficient at $X_k$ is $l_k(k)$), each divided by a coefficient of largest absolute value, is a polynomial with integral coefficients and a coefficient
$1$ (Gauss's lemma), so its reduction is a nonzero polynomial over the infinite residue field of $\overline\Z_\ell$ and has a non-zero
value at some point; lift it. Then $\Lambda=\sum_pd_pG_p\in\mathcal G$ is diagonal in $(b_k)$ with eigenvalues $\mu_k$, $|\mu_k|\ge|l_k(k)|$,
so $v(\mu_k)\le b$.
\end{proof}

\begin{remark}
\Cref{thm:p7r-auxlevel-precise} is \cref{thm:p7-auxlevel} with the hypotheses made explicit; the bound is the same. The factor $\NGL^2$ that \cref{prop:p7r-clear-one}(a) puts on the left is
exactly the summand $2v_\ell(\NGL)$ of $\errl$ that \cref{thm:p7r-ribet-precise} adds to the left of its inequality: one $\NGL$ is
$d_l$ (the denominator of the label idempotent, \ref{inp:base}(b)), the other is the Higman constant of \cref{prop:p7r-top}
(stabiliser orders, \ref{inp:base}(d)). The deep level and the auxiliary places depend on the lift generator, but the operator does
not need a common level: only its eigenvalues are combined.
\end{remark}
\section{Denominators of projections to lifts}\label{sec:p7-denominators}

\subsection*{What is proved}
\Cref{thm:p7-denominators} (C5.10), in the precise form \cref{thm:p7r-denominators-precise}: for a twist $\vartheta$ chosen as in
\cref{thm:p7-twist}, the projection onto the space $L_j(\vartheta)$ of lifts has denominator at most $\clr\log\ell$ per dimension and
per unit of rank, with an operator that also makes the pairings with integral forms integral; and for every main pair the line
$\C\,\Xi_p(\vartheta)$ has denominator at most $\clr\log\ell$, which bounds the inner products of projections of test forms by
$\ell^{\clr+v_\ell(\hU)}$.

\subsection*{Why it is needed, what it depends on, where it is used}
These are the clauses (T2)(a), (b) of \cref{thm:p7-main} at one $\iota$, before summation over $\ell$. The proof combines C5.9
(\cref{thm:p7r-auxlevel-precise}) with the bookkeeping that turns the bound of C5.8 into the clearing bound $\clr$, and, for main
pairs, an averaging over the classes of $\UU(1)$. It uses \cref{thm:p7-rows} (rows), \cref{thm:p7-twist}(ii) (Selmer
bounds for the twisted rows), and two facts proved in \cref{subsec:p7r-central} from Part~III. It is used only in
\cref{sec:p7-assembly}. Mechanism: cost control.

\subsection{Statement}
The ramification $\rram=\sum_{w\in Q}v(\psi_\vartheta(\sigma_w)-1)$ is that of \cref{def:p7-twist} (sum over $Q$ only).

Inner products are conjugate-linear in the first and linear in the second variable (Part~III, \S\xlab{p3:subsec:notation}). Two further
facts are used; both are proved in \cref{subsec:p7r-central} below. Tested forms are as in \cref{def:p7-tested}: the second slot is the
subspace containing the false lifts.
\begin{enumerate}[label=\textbf{(I\arabic*)},leftmargin=4.5em,labelwidth=3.8em,labelsep=.7em,start=12]
\item\label{inp:pair} \emph{(Pairing; \cref{lem:p7r-pairing}.)} If $y'$ is integral at every embedding $\C\to\C_\ell$ and $y$ is integral at
$\iota$, then $\NGL\langle y',y\rangle$ is $\iota$-integral.
\item\label{inp:central} \emph{(Central action; \cref{prop:p7r-central,lem:p7r-central-tested}.)} For a main pair $p$ the twisted central
translations $T_u$, $u\in\UU(1)(\mathbb A_f)$, on forms on $\UU(2z)$ fix $\phi=\Xi_p(\vartheta)$ and satisfy
$\langle x,T_uy\rangle=\langle T_{u^{-1}}x,y\rangle$; the classes of $\UU(1)$ at the chosen level have trivial stabilisers and representatives $u_c$
that are units at every place above $\ell$; $T_{u_c}^{-1}$ preserves integrality at every embedding above $\ell$; and if $\Xi'$ is $(e_{X-1},\ker\theta^*)$-tested then
$\Xi''=\sum_cT_{u_c}^{-1}\Xi'$ is $(e_{X-1},(\C\phi)^\perp)$-tested.
\end{enumerate}

\begin{theorem}[\NumberTag{LIN}\,\NumberTag{GAL}\,\NumberTag{ALG}\enspace C5.10, precise form]\label{thm:p7r-denominators-precise}
Let $\vartheta$ be a twist, auxiliary at $\ell$, with $\rram\le e'_\ell$, such that for every row $R$ of \cref{thm:p7-rows} (all $j$,
all systems $q$, and the rank-one rows of the main pairs) $\psi_\vartheta R$ has a lattice on which some $\gamma$ in inertia at a place
prime to $\ell$ acts by a scalar $\zeta$ with $\zeta-1\in\cO^\times$ and $\rsel\le e'_\ell$ (\cref{thm:p7-twist}(ii)). Then for every $1\le j\le m$:
\begin{enumerate}[label=(\alph*)]
\item there is $\Lambda\in\End_\C(L_j(\vartheta))$ with $|\iota\det\Lambda|\ge\ell^{-\dim L_j(\vartheta)\cdot r\cdot\clr}$ such that, for every
$y\in\mathcal F_\iota$ that is $(e_0,L_j(\vartheta)^\perp)$-tested, $\Lambda\pr y\in\mathcal F_\iota$ and $\langle y',\Lambda\pr y\rangle$ is $\iota$-integral for
every $y'$ integral at every embedding $\C\to\C_\ell$; in particular $L_j(\vartheta)$ has denominator at most $\clr\log\ell$ at
$\iota$ for $e_0$, with the extra integrality of \cref{lem:p7-gram};
\item for every main pair $p$ for $j$ the same holds for the line $\C\,\Xi_p(\vartheta)$, the idempotent $e_{X-1}$ and rank $1$, and for all
test forms $\Xi,\Xi'$,
\[
|\iota\langle\pr\Xi,\pr\Xi'\rangle|\ \le\ \ell^{\clr+v_\ell(\hU)},\qquad\pr=\pr_{\C\Xi_p(\vartheta)} .
\]
\end{enumerate}
\end{theorem}

This is \cref{thm:p7-denominators} with the operator of the definition made explicit.

\subsection{The clearing bound}
\begin{lemma}[\NumberTag{ALG}]\label{lem:p7r-clearing}
Let $1\le r'\le r$, $t'\le t$ and $\rsel,\mathrm{ram}\le e'_\ell$. Then, it holds that
$$\rsel+2t'\mathrm{ram}+r'\locl+\errl+v_\ell(\NGL)\le r'\clr.$$
\end{lemma}
\begin{proof}
The left side is at most $r'\locl+\bigl((1+2t)e'_\ell+\errl+v_\ell(\NGL)\bigr)\le r'\locl+r'\bigl((1+2t)e'_\ell+\errl+v_\ell(\NGL)\bigr)=r'\clr$.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7r-denominators-precise}(a)]
By \cref{thm:p7-rows}(c), $L_j(\vartheta)$ is spanned by Hecke eigenforms in the ranges of label idempotents $e_c$ forming lift settings,
lifting systems $q$ with rows $R_{j,q}$ of rank $r$; by hypothesis these are lift generators in the sense of
\cref{thm:p7r-auxlevel-precise} with $\rsel_0=e'_\ell$, and $\rram\le e'_\ell$. Let $\Lambda_0$ be the operator of
\cref{thm:p7r-auxlevel-precise} (with $e=e_0$, whose range contains the ranges of the good label idempotents), and $\Lambda=\NGL\Lambda_0$.
By \cref{lem:p7r-clearing} with $r'=r$, every eigenvalue $\mu$ of $\Lambda$ has
$v(\iota\mu)\le e'_\ell+2t'e'_\ell+r\locl+\errl+v_\ell(\NGL)\le r\clr$; since $\Lambda$ is diagonalisable, $|\iota\det\Lambda|\ge\ell^{-\dim\cdot r\clr}$.
$\Lambda\pr y=\NGL\Lambda_0\pr y$ is integral, and $\langle y',\Lambda\pr y\rangle=\NGL\langle y',\Lambda_0\pr y\rangle$ is $\iota$-integral by
\ref{inp:pair}. The Gram form follows by \cref{lem:p7-gram}.
\end{proof}

\begin{proof}[Proof of \cref{thm:p7r-denominators-precise}(b)]
\emph{The line.} $\phi=\Xi_p(\vartheta)$ lies in the range of $e_{X-1}$, the labels $X-1$ form a lift setting for $\vartheta$ (rank $1$, string
length $2z-1\le t$), and it lifts the trivial system with the rank-one row of \cref{thm:p7-rows}(b); by hypothesis the twisted row has a
lattice with $\rsel\le e'_\ell$. So $\phi$ is a lift generator, and the proof of (a) with $r'=1$ and $Z=\C\phi$ gives an operator on the line,
i.e.\ a scalar $\mu$ with $|\iota\mu|\ge\ell^{-\clr}$, such that for every $\Xi''$ integral at $\iota$ and $(e_{X-1},(\C\phi)^\perp)$-tested,
$\mu\pr\Xi''$ is integral and $\mu\langle\Xi,\pr\Xi''\rangle$ is $\iota$-integral for every $\Xi$ integral at every embedding above $\ell$.

\emph{Averaging.} Let $\Xi,\Xi'$ be test forms, i.e.\ integral at every embedding above $\ell$ and $(e_{X-1},\ker\theta^*)$-tested, and put
$\Xi''=\sum_cT_{u_c}^{-1}\Xi'$. By \ref{inp:central}, $\Xi''$ is integral at $\iota$ and $(e_{X-1},(\C\phi)^\perp)$-tested, so the previous paragraph
applies to it. With $\pr x=\langle\phi,\phi\rangle^{-1}\langle\phi,x\rangle\,\phi$,
\[
\pr\Xi''=\sum_c\frac{\langle\phi,T_{u_c}^{-1}\Xi'\rangle}{\langle\phi,\phi\rangle}\phi=\sum_c\frac{\langle T_{u_c}\phi,\Xi'\rangle}{\langle\phi,\phi\rangle}\phi
=\hU\,\pr\Xi' ,
\]
since $T_{u_c}^{-1}=T_{u_c^{-1}}$ ($\delta$ below is a character), $\langle\phi,T_{u^{-1}}x\rangle=\langle T_u\phi,x\rangle$ and $T_u\phi=\phi$; the number of
classes is $\hU$ of \cref{lem:p7-hU} (the same level). Hence $|\iota(\hU\,\mu\langle\Xi,\pr\Xi'\rangle)|\le1$, so
$|\iota\langle\Xi,\pr\Xi'\rangle|\le\ell^{\clr}\,|\iota\hU|^{-1}=\ell^{\clr+v_\ell(\hU)}$. Finally
$\langle\pr\Xi,\pr\Xi'\rangle=\langle\Xi,\pr\Xi'\rangle$ ($\pr$ is self-adjoint and idempotent).
\end{proof}

\begin{remark}
The class number $\hU$ enters only (b), and only because the denominator of a line bounds $\mu\langle\Xi,\pr\Xi''\rangle$ for the
\emph{averaged} form $\Xi''$, while (T2)(b) asks for $\langle\pr\Xi,\pr\Xi'\rangle$ for arbitrary test forms. If Part~VI consumes the
denominator of the line itself (the compact edition's clause, \cref{thm:p7-main-strong}(ii)), the factor $\hU$ is not needed.
\end{remark}

\subsection{The central action of $\UU(1)$ and the pairing}\label{subsec:p7r-central}
This subsection supplies \ref{inp:pair} and \ref{inp:central}. It uses Part~III (integral forms, neatness, the Weil representation,
characters of $\UU(1)$, adjunction, class sums) and Part~VI's description of $\Xi_p(\vartheta)$.

\begin{lemma}[\NumberTag{ABS}\enspace Pairing]\label{lem:p7r-pairing}
Let $y,y'$ be algebraic forms (Part~III, Definition~\xlab{p3:def:algform}) on the definite unitary group $\UU(I_n)$ of rank
$n\le2t$ (inside the range $n\le2n_m$ of Part~III, Lemma~\xlab{p3:lem:integral}: $n_m=k+m(t+1)=r+1+mt$, Part~II, Lemma~\xlab{lem:data-basic}(g), and
$2n_m\ge2(r+1+2t)>2t$ as $m\ge2$, Part~II, Lemma~\xlab{lem:data-basic}(a)),
at an open level $K\subseteq K_0$ (Part~III's maximal compact subgroup, the stabiliser of the standard lattice), possibly with a character.
If $y'$ is integral at every embedding $\C\to\C_\ell$ and $y$ is integral at $\iota$, then $\NGL\langle y',y\rangle$ is $\iota$-integral.
The lemma is used only for $n=r+t$ and $n=2z$ with $z\le t$; both are $\le2t=10r$ ($t=5r$).
\end{lemma}
The proof below works verbatim for every $n\le2n_m$, because $2n_m\le24r\sqrt x\le5r^2=rt$ by Part~II, Lemma~\xlab{lem:data-basic}(g)
($n_m\le12r\sqrt x$) and $r\ge x^5$; only $n\le2t$ is needed here.
\begin{proof}
The inner product is the class sum $\sum_c\langle y'(g_c),y(g_c)\rangle/\#\mathrm{Aut}_c$, $\mathrm{Aut}_c=\Gamma\cap g_cKg_c^{-1}$ (Part~III,
\S\xlab{p3:sec:forms}, inner product of algebraic forms). Part~III, Lemma~\xlab{p3:lem:integral}(c), applied with $\varphi=y'$ (integral at
$\bar\iota=\iota\circ\cc$) and $\varphi'=y$, gives that each $\iota\langle y'(g_c),y(g_c)\rangle$ is integral and that $\#\mathrm{Aut}_c$ divides
$\prod_{w\in\Sigma_{\rm ch}}\#\GL_n(k_w)$. The second fact comes from conjugating by $g_c^{-1}$, which embeds $\mathrm{Aut}_c$ into
$K_0/(K_0\cap K(\pi_M))\cong\prod_w\GL_n(k_w)$, with trivial kernel by neatness (as in Part~VI, Lemma~\xlab{p6:sl:lem:stab}). Since
$n\le2t=10r\le5r^2=rt$ ($r\ge9$, Part~II, Lemma~\xlab{lem:data-basic}(g)), $\GL_n(k_w)\subseteq\GL_{rt}(k_w)$, so this product divides $\NGL$. Hence $\NGL\langle y',y\rangle=\sum_c(\NGL/\#\mathrm{Aut}_c)
\langle y'(g_c),y(g_c)\rangle$ is $\iota$-integral. (If $K\subseteq K(\pi_M)$, all $\mathrm{Aut}_c$ are trivial and the factor $\NGL$ is not needed:
this is Part~III, Lemma~\xlab{p3:lem:integral}(b).)
\end{proof}

Fix a main pair $p=(\nu,z)$ for $j$ and write $\phi=\Xi_p(\vartheta)$. Up to a non-zero scalar (irrelevant for the line $\C\phi$),
$\phi=\sum_cK(u_c)$ (Part~VI, \S\xlab{p6:hv:ss:setting}, the class sum $\Xi_X$; Part~III, Lemma~\xlab{p3:lem:definitelift}, proved there with a
scalar $\beta\in\C^\times$, modulo the cited model of the Weil representation), where $K(g)$ ($g\in\UU(1)(\mathbb A_f)$) is the theta kernel $\theta_\varphi(g,\cdot)$ at $g$ of the datum $\varphi$ of the
pair, viewed as a form on $\UU(2z)$; $c$ runs over the classes $\UU(1)(E^+)\backslash\UU(1)(\mathbb A_f)/K_1$ of $\UU(1)$ at the chosen level $K_1$
(\cref{lem:p7-hU}), and $u_c$ represents $c$. We use that $K(\gamma gk)=K(g)$ for $\gamma\in\UU(1)(E^+)$ (embedded in $\UU(1)(\mathbb A_f)$) and $k\in K_1$: this is Part~VI,
Lemma~\xlab{p6:hv:lem:kernelinv}. Note that left invariance does not follow from Part~III, Lemma~\xlab{p3:lem:weilformulas}(W2) alone, which
concerns $\gamma$ embedded diagonally, archimedean components included; by (W2) and (W1), $\theta_\varphi(\gamma_fg,h)=\theta_{\omega(\gamma_\infty^{-1},1)\varphi}(g,h)$,
and Part~VI's lemma supplies that $\UU(1)(E^+\otimes\R)$ fixes the archimedean datum (Part~VI, Lemma~\xlab{p6:hv:lem:local}(a): the Fock
character $\det^{-\lambda_\tau}$ is compensated by the weight $z-c(\tau)=-\lambda_\tau$ of $\chi_V=\nu\vartheta\upsilon_1^z$ on the determinant of the source).
We also use that
the descent $\theta^*$ (the adjoint of the lift; Part~III, Lemma~\xlab{p3:lem:adjoint}) is, up to a non-zero constant, $\theta^*(y)(g)=\langle K(g),y\rangle$.
For $u\in\UU(1)(\mathbb A_f)$ let $R_u$ be right translation of forms on $\UU(2z)$ by the scalar matrix $u\cdot1_{2z}$, and $T_u=\delta(u)R_u$ with the
character $\delta$ of (b) below.

\begin{proposition}[\NumberTag{AUT}\enspace Central action]\label{prop:p7r-central}
\textup{(a)} $R_u$ preserves inner products; with $|\delta(u)|=1$ and $\delta(u^{-1})=\overline{\delta(u)}$ this gives $\langle x,T_uy\rangle=\langle T_{u^{-1}}x,y\rangle$.
\textup{(b)} There is a character $\delta$ of $\UU(1)(\mathbb A_f)$ with $|\delta|=1$ such that $T_{u^{-1}}K(g)=K(gu)$ for all $u,g$; consequently $T_u\phi=\phi$,
and $u\mapsto T_u$ is a homomorphism. If $u$ is a unit at every place above $\ell$, then $\iota \delta(u)$ is an $\ell$-adic unit.
\textup{(c)} $T_u$ commutes with every right translation and with multiplication by scalars, hence with the Hecke polynomial operators at split
places off the level and with the action $\rho$ of the group $\prod_{w\in\Sigma_{\rm ch}}k_w^\times$ on forms on $\UU(2z)$ (Part~VI,
Definition~\xlab{p6:def:singlelift}: a scalar times a right translation); so it preserves the range of every element of its group algebra.
\textup{(d)} If $u$ is a unit at every place above $\ell$, then $T_{u^{-1}}$ preserves integrality at every embedding above $\ell$.
\textup{(e)} The stabilisers of $\UU(1)$ at the chosen level are trivial, there are $\hU$ classes, and they have representatives $u_c$ that are
units at every place above $\ell$.
\end{proposition}
\begin{proof}
(a) The inner product is defined by an invariant measure (a class sum), which right translation preserves; the rest is the conjugate-linearity in
the first variable.

(b) \emph{The scalar.} Let $\chi_1,\chi_2$ be the two automorphic characters of $\UU(1)$ with which the Weil representation of the pair
$(\UU(1),\UU(2z))$ is formed (Part~III, Definition~\xlab{p3:def:weilrep}(b),(c): $\omega(g,h)=\chi_2(\det h)\chi_1(\det g)^{-1}\omega_W(\mathbf i(g,h))$,
with $\chi_1,\chi_2$ products of $\nu\vartheta$ and powers of the restriction of the splitting character $\upsilon$). The pair $(u,u\cdot1_{2z})$ maps
under $\mathbf i$ to $X\mapsto uXu^{-1}=X$, the identity of $\UU(W)$; since $\omega_W$ is a representation of $\UU(W)(\mathbb A)$ (Part~III,
Definition~\xlab{p3:def:weilrep}(a)), $\omega(u,u\cdot1_{2z})=\chi_2(u^{2z})\chi_1(u)^{-1}$. Put $\delta(u)=\chi_1(u)\chi_2(u)^{-2z}$, the inverse of this
scalar; $\delta$ is a character of $\UU(1)(\mathbb A_f)$ with $|\delta|=1$ (the $\chi_i$ are unitary). With Part~VI's assignment (Definition~\xlab{p6:def:singlelift}(a): $\chi_V$ on the
determinant of the source, $\chi_W$ on that of the target) $\chi_1=\chi_V=\nu\vartheta\upsilon_1^z$ and $\chi_2=\chi_W=1$, so $\delta=\chi_V$ on
$\UU(1)(\mathbb A_f)$. What follows uses only that $\chi_1,\chi_2$ have a weight and a tame part, so it does not depend on this assignment.
\emph{Units.} Let $\mu$ be an automorphic character of $\UU(1)$ with a weight $\mathrm w$ and a tame part $\psi$ (Part~III,
Definition~\xlab{p3:def:u1char}); $\nu\vartheta$ and $\upsilon|_{\UU(1)}$ (Part~III, Lemma~\xlab{p3:lem:upsilon}(b)) are of this kind, hence so are
$\chi_1,\chi_2$. Let $u\in\UU(1)(\mathbb A_f)$ be a unit at every place above $\ell$, and let $U\subseteq\UU(1)(\widehat\cO)$ be the open subgroup of
elements $\equiv1$ modulo the (finitely many) places where $\psi$ is non-trivial. The set $\UU(1)(E^+)\backslash\UU(1)(\mathbb A_f)/U$ is a finite
group, of order $h'$ say, so $u^{h'}=\gamma k$ with $\gamma\in\UU(1)(E^+)$ and $k\in U$. By the defining formula of the weight and the tame part
(applied to $k$, whose archimedean components are $1$), $\mu(k)=1$; since $\mu$ is trivial on $\UU(1)(E^+)$ (embedded diagonally, archimedean
components included), $\mu(\gamma_f)=\mu(\gamma_\infty)^{-1}=\prod_{\tau\in\Phi}\tau(\gamma)^{-\mathrm w(\tau)}$. Hence
$\mu(u)^{h'}=\prod_\tau\tau(\gamma)^{-\mathrm w(\tau)}$. Now $\gamma=u^{h'}k^{-1}$ is a unit at every place of $E$ above $\ell$, so
$\iota\tau(\gamma)$ is an $\ell$-adic unit for every $\tau$ ($\iota\circ\tau$ is an embedding $E\to\Qlbar$, which induces a place above $\ell$).
So $\iota\mu(u)$ is an $\ell$-adic unit, and so is $\iota \delta(u)$.
\emph{The kernel.} By Part~III, Lemma~\xlab{p3:lem:weilformulas}(W1), $R_uK(g)(h)=\theta_\varphi(g,hu)=\theta_{\omega(1,u)\varphi}(g,h)$, and
$\omega(1,u\cdot1_{2z})=\omega(u^{-1},1)\,\omega(u,u\cdot1_{2z})$, so $R_uK(g)=\delta(u)^{-1}\theta_{\omega(u^{-1},1)\varphi}(g,\cdot)=\delta(u)^{-1}K(gu^{-1})$, i.e.\
$T_uK(g)=K(gu^{-1})$; replacing $u$ by $u^{-1}$ gives $T_{u^{-1}}K(g)=K(gu)$. Since $\UU(1)$ is abelian, $c\mapsto cu^{-1}$ permutes the classes, so
$T_u\phi=\sum_cK(u_cu^{-1})=\phi$. $T_uT_{u'}=\delta(u)\delta(u')R_{uu'}=T_{uu'}$ because $\delta$ is a character.

(c) A scalar matrix is central in $\UU(2z)(\mathbb A_f)$.

(d) $T_{u^{-1}}=\delta(u^{-1})R_{u^{-1}}$, and $R_{u^{-1}}$ is right translation by $k=u^{-1}\cdot1_{2z}$. Since $u$ is a unit at every
place above $\ell$, $k$ and $k^{-1}$ are integral there, so $R_{u^{-1}}$ preserves integrality at every embedding above $\ell$ by Part~III,
Lemma~\xlab{p3:lem:integral}(d); and $\iota\delta(u^{-1})$ is an $\ell$-adic unit by (b).

(e) Trivial stabilisers: Part~III, Lemma~\xlab{p3:lem:neatlevel} (rank $1$). Representatives: $x\mapsto x/\bar x$ maps $E_v^\times$ onto
$\UU(1)(E^+_v)$ for $v\mid\ell$ (Hilbert~90) and is open (a continuous surjective homomorphism of $\sigma$-compact locally compact groups), and
$E^\times$ is dense in $\prod_{v\mid\ell}E_v^\times$; so $\UU(1)(E^+)$ is dense in $\prod_{v\mid\ell}\UU(1)(E^+_v)$, and multiplying any representative
by a suitable rational element puts its components above $\ell$ into the open subgroup of units (for $\UU(1)$, an element that is integral at all
places above $\ell$ is a unit there: at a split place its components are $x$ and $x^{-1}$). The number of classes is $\hU$ by definition.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Averaging produces tested forms]\label{lem:p7r-central-tested}
Let $e$ be an element of the group algebra of $\prod_{w\in\Sigma_{\rm ch}}k_w^\times$, acting on forms on $\UU(2z)$ through $\rho$, and let $\Xi$ be $(e,\ker\theta^*)$-tested. Then
$\Xi''=\sum_cT_{u_c}^{-1}\Xi$ is $(e,(\C\phi)^\perp)$-tested.
\end{lemma}
\begin{proof}
Let $y$ be a false lift for $(e,(\C\phi)^\perp)$ at a split place $w$: $y\in\operatorname{im}(e)\cap\ker H_w(X_w)$ and $y\perp\phi$. By
\cref{prop:p7r-central}(c), each $T_{u_c}y$ lies in $\operatorname{im}(e)\cap\ker H_w(X_w)$. Moreover $\sum_cT_{u_c}y\in\ker\theta^*$: for every $g$,
\[
\theta^*\Bigl(\sum_cT_{u_c}y\Bigr)(g)=\sum_c\langle K(g),T_{u_c}y\rangle=\Bigl\langle\sum_cT_{u_c^{-1}}K(g),y\Bigr\rangle=\Bigl\langle\sum_cK(gu_c),y\Bigr\rangle
=\langle\phi,y\rangle=0,
\]
using \cref{prop:p7r-central}(a), (b), that $c\mapsto gc$ permutes the classes, and $\phi=\sum_cK(u_c)$. So $\sum_cT_{u_c}y$ is a false lift for
$(e,\ker\theta^*)$, and $\langle\Xi'',y\rangle=\sum_c\langle T_{u_c^{-1}}\Xi,y\rangle=\langle\Xi,\sum_cT_{u_c}y\rangle=0$.
\end{proof}

\subsection{Where the constants come from}\label{subsec:p7r-constants}
The clearing bound is $\clr=\locl+(1+2t)e'_\ell+\errl+v_\ell(\NGL)$, with $\errl=t\,v_\ell(X)+(8ft+2+(4t+1)h^{22}+h)\,v_\ell(\NGL)$;
these are the constants of the formal proof. The summands are paid for as follows:
\begin{center}\small
\begin{longtable}{>{\raggedright}p{0.24\linewidth}>{\raggedright\arraybackslash}p{0.7\linewidth}}
\toprule
summand of $r'\clr$ & paid for\\
\midrule
\endhead
$r'\locl$ & local loss above $\ell$ of the block and of the $t'$ characters (\ref{inp:loss}); per unit of rank, $4f\lambda_\ell$\\
$e'_\ell$ (one copy) & the twisted Selmer group $\rsel\le e'_\ell$ (\cref{thm:p7-twist}(ii))\\
$2t\,e'_\ell$ & the old tame places of the twist: $2\rram\le2e'_\ell$ for each of the $t'\le t$ characters (\cref{lem:p7r-tame})\\
$t\,v_\ell(X)$ & odd classes, one for each character (\cref{thm:p7-odd})\\
$8ft\,v_\ell(\NGL)$ & tame places above $p_0p_1$ prime to $\ell$, $\le4f$ places and conjugates, for each character\\
$2v_\ell(\NGL)$ & the factor $\NGL^2$ of the operator of C5.9: idempotent denominator and Higman constant\\
$((4t+1)h^{22}+h)v_\ell(\NGL)$ & the triangle of Taylor--Wiles places (separation constant $\ell^{hh_0}$, $h_0\le v_\ell(\NGL)$)\\
$v_\ell(\NGL)$ (last) & the extra factor $\NGL$ that makes pairings with forms integral at all embeddings integral (\ref{inp:pair})\\
$v_\ell(\hU)$ (in $\gamma_\ell$) & averaging over the classes of $\UU(1)$ for main pairs (\cref{thm:p7r-denominators-precise}(b))\\
\bottomrule
\end{longtable}
\end{center}
In the passage from $r'$ copies to one, all terms but the local loss are counted once per dimension and once more per unit of
rank (since $r'\ge1$), which is wasteful but harmless: they are negligible (\cref{lem:p7-sizes}).
\section{Closing the cost budget for a regular family}\label{sec:p7-assembly}

This section proves \cref{thm:p7-main,thm:p7-main-strong} from C5.1--C5.10. It is pure bookkeeping: one twist per $\iota$
from C5.5, its denominators from C5.10, and the sum over $\ell$ of the budget of \cref{subsec:p7-ledger}.

\subsection{Two elementary sums}
\begin{lemma}[\NumberTag{ALG}]\label{lem:p7-sum-val}
The sums over primes used below satisfy the following elementary estimates.
\textup{(a)} For every finite set $T$ of primes and every integer $A\ge1$, $\sum_{\ell\in T}v_\ell(A)\log\ell\le\log A$.
\textup{(b)} For every finite set $T$ of primes, $\sum_{\ell\in T}2^{-\ell}\log\ell\le2$.
\end{lemma}
\begin{proof}
(a) $\log A=\sum_{\ell}v_\ell(A)\log\ell$ over all primes, and all terms are $\ge0$. (b) $\log\ell\le\ell$, and
$\sum_{n\ge1}n2^{-n}=2$.
\end{proof}

\subsection{Bounds for the cost budget}
\begin{lemma}[\NumberTag{ALG}\enspace Sizes of the integers in the budget]\label{lem:p7-sizes}
For admissible data and $x$ large:
\begin{enumerate}[label=(\alph*)]
\item $\sum_{\ell\in T}\lambda_\ell\log\ell\le10^6\frac mk\bigl(b\log M+\log(2b)!+60h^6\log(b+30h^3)\bigr)\le e^{180}\,10^6\frac mk\,b\log b$;
\item $\sum_{\ell\in T}e'_\ell\log\ell\le(4f+3)r\log\NGL+2\le x^{999}$;
\item $\sum_{\ell\in T}v_\ell(X)\log\ell\le4(\NE+t+3)^{27}\log2+\log h_E\le x^{2000}$;
\item $\sum_{\ell\in T}e_\ell\log\ell\le t\,x^{2000}+\bigl(8ft+2+(4t+1)h^{22}+h\bigr)\log\NGL\le x^{4000}$;
\item $\sum_{\ell\in T}v_\ell(\hU)\log\ell\le\log\hU\le x^{31}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \cref{lem:p7-sum-val}(a) applied to $M$ and to $(2b)!\,\Pi^{h^3}$, and $\Pi\le(b+30h^3)^{60h^3}$ because $\Pi$ has at most
$60h^3$ factors, each at most $b+30h^3$. For the second inequality: $M=p_0p_1\le b^{22}$ (Part~II, (L1)), so
$b\log M\le22\,b\log b$; $\log(2b)!\le2b\log(2b)\le3b\log b$; and $60h^6\log(b+30h^3)\le b$: since $h=r^8\le3^8x^{40}$, we have $60h^6\le60\cdot3^{48}x^{240}$ and $30h^3\le b$, so
$60h^6\log(b+30h^3)\le60\cdot3^{48}x^{240}\log(2b)\le x^{241}\log b\le b$, as $b\ge x^{10^{12}}$ (Part~II, Lemma~\xlab{lem:data-basic}(i)). Hence the bracket is at most
$26\,b\log b\le e^{180}b\log b$.
We use the following sizes, all from Part~II (Lemma~\xlab{lem:data-basic}, items (a), (e), (g); conditions (R1), (R2),
(L1), (S2) of Definition~\xlab{def:data}): $d<x$; $f=\vphi(q_1)\le q_1\le x^{12}$; $\sqrt x\le m\le2\sqrt x$; $x^5\le r\le3x^5$, so $t=5r\le15x^5$, $rt\le45x^{10}$ and
$h=r^8\le3^8x^{40}$; $p_0,p_1\le b^{11}$; $\log b\le x^{1/100}$; and $\NE=q_1d\le x^{13}$. There are $2f$ chosen places (Part~III,
Lemma~\xlab{p3:lem:chosen}: $f$ above each $p_i$, of degree one), so
\[
\log\NGL\le2f\,(rt)^2\log(b^{11})\le2x^{12}\cdot2025x^{20}\cdot11x^{1/100}\le x^{33}.
\]
(b) By \cref{lem:p7-sum-val}, $\sum_{\ell\in T}e'_\ell\log\ell\le(4f+3)r\log\NGL+2\le7x^{12}\cdot3x^5\cdot x^{33}+2\le x^{51}\le x^{999}$.
(c) By \cref{lem:p7-sum-val}(a) and \cref{thm:p7-odd}, $\sum v_\ell(X)\log\ell\le\log X\le4(\NE+t+3)^{27}\log2+\log h_E\le4(2x^{13})^{27}+x^{30}\le x^{352}
\le x^{2000}$.
(d) From (c): $t\,x^{352}+\bigl(8ft+2+(4t+1)h^{22}+h\bigr)\log\NGL\le15x^{357}+(62\cdot3^{176}x^{885})\,x^{33}\le x^{930}\le x^{4000}$.
(e) By \cref{lem:p7-hU}, $\log\hU\le x^{30}+44f\log b\le x^{31}$.
All inequalities hold for $x$ large, which admissible data guarantee ($x\ge e^{10^{16}}$, Part~II, Lemma~\xlab{lem:data-basic}(i)).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Class number of $\UU(1)$ at the chosen level]\label{lem:p7-hU}
Let $\hU$ be the number of double cosets $\UU(1)(E^+)\backslash\UU(1)(\mathbb A_f)/K$, where $K=\prod_vK_v$ is the chosen level of $\UU(1)$
(elements $\equiv1$ modulo every chosen place, maximal compact elsewhere: Part~III's principal level in rank one, Definition~\xlab{p3:def:levels}(b),
which is Part~VI's level $K_1$ of \S\xlab{p6:hv:ss:setting} and does not depend on a twist). Then $\hU\le h_E\prod_{w\mid M}\#k_w^\times$, hence
$\log\hU\le\log h_E+4f\cdot11\log b$.
\end{lemma}
\begin{proof}
The map $\pi\colon x\mapsto x/\bar x$ sends $\mathbb A_{E,f}^\times$ to $\UU(1)(\mathbb A_f)$ and $E^\times$ to $\UU(1)(E^+)$. It is surjective onto
$\UU(1)(\mathbb A_f)$ with $\pi(\widehat\cO_E^\times)\supseteq\UU(1)(\widehat\cO)$: at a place $v$ of $E^+$ split in $E$, $\UU(1)(E^+_v)\cong E_w^\times$ and
$\pi$ is $(x_w,x_{\bar w})\mapsto x_w/x_{\bar w}$, visibly surjective on units; at a nonsplit $v$, $E_w/E^+_v$ is unramified (Part~II,
Lemma~\xlab{lem:field2}(b)), and by Hilbert's Theorem~90 a norm-one unit is $y/\bar y$ with $y=\varpi^k\varepsilon$, $\varpi\in E^+_v$ a uniformiser
of $E_w$ and $\varepsilon$ a unit, so it equals $\varepsilon/\bar\varepsilon$: $\pi$ is surjective on units. If $x\in\widehat\cO_E^\times$ is $\equiv1$ modulo every place above $M$, then $\pi(x)\in K$. Hence $\pi$ induces a
surjection from the ray class group of $E$ of modulus $\prod_{w\mid M}w$ onto the double coset space, and the ray class number is at most
$h_E\prod_{w\mid M}\#k_w^\times$. There are $4f$ places above $M$ (\,$2f$ above each $p_i$, which splits completely in $E$, Part~II, Lemma~\xlab{lem:data-basic}(j)\,), each with
$\#k_w=p_i\le b^{11}$ (Part~II, (L1)).
\end{proof}

\subsection{Proof of \cref{thm:p7-main,thm:p7-main-strong}}
Fix $\iota=(\ell,\iota)$.

\emph{Step 1: rows.} By \cref{thm:p7-rows} choose rows $R_{j,q}$ for $1\le j\le m$ and the finitely many systems $q$ occurring in
the good forms on $W_m$ (finitely many because the space of good forms is finite-dimensional), and rank-one rows for
the main pairs.

\emph{Step 2: the twist.} Apply \cref{thm:p7-twist} to this finite family of rows: it gives an $m$-fold twist
$\vartheta_\iota:=\tau$ such that every power $\vartheta=\tau^j$, $1\le j\le m$, is auxiliary at $\ell$ with ramification at
most $e'_\ell$, every row twisted by $\psi_\vartheta$ has a lattice with Selmer group of length at most $e'_\ell$, and
$|\iota\rho_p(\vartheta,s)^{-1}|\le\ell^{e'_\ell}$ for all ramified pairs $p$ and $s=\pm1$.

\emph{Step 3: (T1).} Every place $w\in Q(\vartheta_\iota)$ has prime norm and does not lie above $\ell$ (it is outside $S_\ell$),
so $\Nm w$ is a prime different from $\ell$, and $\ell\nmid\Nm Q(\vartheta_\iota)$.

Put $\xi_\iota:=\vartheta_\iota$; we check that $(\xi_\iota)_\iota$ is regular (\cref{def:p7-regular}) with $\beta_{j,\ell}:=\gamma_\ell$.

\emph{Step 4: (T2).} By Step~2 the hypotheses of \cref{thm:p7-denominators} hold for $\vartheta=\vartheta_\iota^j$. Hence
$L_j(\vartheta)$ has denominator at most $\beta_\ell\log\ell\le\gamma_\ell:=(\beta_\ell+v_\ell(\hU))\log\ell$ at $\iota$ for $e_0$
(the condition of \cref{def:p7-denominator} becomes weaker as the bound increases), which is (T2)(a) with $\beta_{j,\ell}=\gamma_\ell$
($|\det\Lambda|_\iota=|\iota\det\Lambda|$), with the Gram form by \cref{lem:p7-gram};
and for every main pair and all test forms, $|\iota\langle\pr\Xi,\pr\Xi'\rangle|\le\ell^{\beta_\ell+v_\ell(\hU)}=e^{\gamma_\ell}$, which is (T2)(b). The numbers
$\gamma_\ell$ do not depend on $j$ or on $\iota$ above $\ell$. By \cref{lem:p7-sizes},
\[
\sum_{\ell\in T}\gamma_\ell\le4\cdot10^6e^{180}f\tfrac mk\,b\log b+(1+2t)x^{999}+x^{4000}+\log\NGL+x^{31}.
\]
The first term is at most $\Bnull/2$: by the computation in \cref{subsec:p7-ledger} its ratio to $\Bnull$ is at most
$1.6\cdot10^7e^{180}/\log^2b\le\frac12$ ($\log b\ge e^{10^{16}}$, Part~II, Lemma~\xlab{lem:data-basic}(b)). The remaining terms are at most
$x^{4001}$, hence at most $\Bnull/2$ since $\Bnull\ge b/(mk)\ge b/x^{6}$ and $b\ge x^{10^{12}}$ (Part~II, Lemma~\xlab{lem:data-basic}(i)). So
$\sum_{\ell\in T}\gamma_\ell\le\Bnull$.

\emph{Step 5: (T3).} For each $j$, ramified $p$ and $s$, we have $|\iota\rho_p(\vartheta_\iota^j,s)^{-1}|\le\exp(e'_\ell\log\ell)$ for every
$\iota$, and $\sum_{\ell\in T}e'_\ell\log\ell\le x^{999}$ by \cref{lem:p7-sizes}(b). By the definition of heights
(Part~II, Definition~\xlab{def:height}, with $H=1$, $\alpha=0$, $h_\ell=e'_\ell$), the family has height at most $x^{999}\le x_1$
($x^{10^6}\le x_1$ by (S3)).
\qed

\begin{remark}[Where the constants come from]
In the order of the budget: $\locl$ is the price of the Bloch--Kato condition above $\ell$ in Ribet's construction
(C5.3, C5.8); $(1+2t)e'_\ell$ pays for the twisted Selmer group ($e'_\ell$) and twice the ramification of the twist for
each of the $t$ characters of the string (C5.5, C5.8); $e_\ell$ pays for the odd classes ($t\,v_\ell(X)$, one bound for
each $e<t$), the level places ($8ft\,v_\ell(\NGL)$), the factor $\NGL^2$ in the clearing operator (label idempotent and stabiliser constant: $2v_\ell(\NGL)$), and the even classes through the triangle ($(4t+1)h^{22}v_\ell(\NGL)$ and
$h\,v_\ell(\NGL)$) (C5.6--C5.8); the last $v_\ell(\NGL)$ makes the pairing of integral forms integral (C5.10); and
$v_\ell(\hU)$ converts the denominator of a rank-one line into a bound for inner products of test forms (C5.10(b)).
The provenance of each summand of $e_\ell$ is confirmed in \cref{sec:p7-ribet,sec:p7-denominators}.
\end{remark}
\endgroup
\clearpage\begingroup\BookTitleCommands\BookSectioning
\providecommand{\GAP}[1]{\par\noindent\fbox{\parbox{0.95\linewidth}{\textbf{GAP.} #1}}\par}
\providecommand{\unverified}[1]{#1\textsuperscript{\textbf{[unverified]}}}
\providecommand{\Fl}{\mathbb{F}_\ell}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\providecommand{\Zl}{\mathbb{Z}_\ell}
\providecommand{\GE}{G_E}
\providecommand{\Gv}{G_{v}}
\providecommand{\cyc}{\varepsilon_\ell}          %
\providecommand{\cc}{\mathbf{c}}                 %
\providecommand{\Ep}{E^{+}}
\providecommand{\Sel}{\operatorname{Sel}}
\providecommand{\Hf}{H^1_{f}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Ext}{\operatorname{Ext}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\len}{\operatorname{len}}
\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Frob}{\operatorname{Frob}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\UU}{\mathrm{U}}
\providecommand{\Nm}{\operatorname{N}}
\providecommand{\pr}{\operatorname{pr}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Ind}{\operatorname{Ind}}
\providecommand{\WD}{\operatorname{WD}}
\providecommand{\HT}{\operatorname{HT}}
\providecommand{\Sha}{\mathrm{Sh}}
\providecommand{\Shaodd}{\mathrm{Sh}^{-}}
\providecommand{\NGL}{N_{\mathrm{GL}}}            %
\providecommand{\NE}{N_{E}}                      %
\providecommand{\hU}{h_{\UU(1)}}                 %
\providecommand{\lossl}{\lambda_\ell}            %
\providecommand{\locl}{\mathrm{loc}_\ell}        %
\providecommand{\twl}{e'_\ell}                   %
\providecommand{\errl}{e_\ell}                   %
\providecommand{\clr}{\beta_\ell}                %
\providecommand{\Bnull}{B_0}                     %
\providecommand{\cO}{\mathcal{O}}
\providecommand{\Lam}{\Lambda}
\providecommand{\vl}{v}                          %
\providecommand{\Xodd}{X}
\providecommand{\hgap}{h}                        %
\providecommand{\cV}{\mathcal{V}}
\providecommand{\cA}{\mathcal{A}}
\providecommand{\cG}{\mathcal{G}}
\providecommand{\bbA}{\mathbb{A}}
\providecommand{\Tm}{\mathcal{T}_m}
\providecommand{\xlab}[1]{\texttt{#1}}   %
\providecommand{\Fm}{\mathcal F}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Flbar}{\overline{\mathbb F}_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\Qbar}{\overline{\Q}}
 \providecommand{\Spa}{\operatorname{Spa}}%
\title[Part VIII: Galois representations]{Part VIII. Galois representations and local compatibility}
\date{7 December 2026}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\providecommand{\Fm}{\mathcal F}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Flbar}{\overline{\mathbb F}_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\Qbar}{\overline{\Q}}

\section{Galois-representation statements used by Part VII}\label{p8:sec:interface}

\subsection*{What is stated here, and why}
Part~VII uses, for every Hecke eigenform on a definite unitary group, an $\ell$-adic Galois representation with local properties at
the places where the form is spherical and at the level places. This Part constructs such representations, following the construction of the
formal proof. What is constructed is weaker than the theorem of the literature in three ways: the characteristic polynomial of a Frobenius
element is only \emph{approximately} equal to the Hecke polynomial, for ``most'' Frobenius elements (\cref{p8:def:attached}); at a split place
where the form is spherical, the Hecke polynomial \emph{kills} every Frobenius element, which says that every eigenvalue is a root but says nothing
about multiplicities (\cref{p8:thm:main}(ii)); at a level place, the polynomial of the label kills inertia (\cref{p8:thm:levels}). The
relation to the literature theorem, and why \TheDocument{} does not cite it, are stated in the Remark at Part~VII,
\xlab{rem:p7g-literature}.

This section fixes the definitions, states the theorems that the rest of this Part proves (\cref{p8:thm:main,p8:thm:levels} and
\cref{p8:prop:sorted}, and the two existence statements of \cref{p8:prop:localdata}, on which the definitions above $\ell$ rest), and proves everything that follows from them formally: four devices by which every later use is argued
((L) limits along the filter, (C) closed sets, (K) ``kills'', (H) one congruence from $\eta=\frac12$; \S\ref{p8:subsec:devices}), the
polarisation (\cref{p8:prop:polar}), and the consequences at the level places (\cref{p8:cor:labels,p8:cor:diamond}). Part~VII uses only the
statements of this section; the downstream proofs that change are in \S\ref{p8:sec:downstream}.

\subsection{Data and conventions}\label{p8:subsec:data}
\emph{Fields.} $E$ is the CM field of Part~II, $\Ep$ its maximal totally real subfield, $\Phi$ its CM type (Part~III), and $E$ carries the Weil data
$(\jmath,\alpha,\upsilon)$ of Part~III, Definition~\xlab{p3:def:weildata}; $\mu_{5040}\subset E$ (Part~II, Lemma~\xlab{lem:field2}(a)). We fix the
algebraic closure $\Qbar$ of $\Q$ in $\C$, so that $E\subset\Qbar$, and put $G_E=\Gal(\Qbar/E)$; $\cc\in\Gal(\Qbar/\Ep)$ is complex conjugation and
$g^{\cc}=\cc g\cc$.
Everything below holds, with the same proofs, for every CM field $E'$ with a CM type and $\mu_{5040}\subset E'$ (and, where Weil data occur,
Weil data in the sense of Part~III, Definition~\xlab{p3:def:weildata}); $E'/E'^{+}$ is then unramified at every finite place (
\cref{p8:sd9:lem:unram}(a)). It is used for $E$ and, in the odd-rank and level-place arguments, for the step fields $E'\supset E$ of the base changes. For such
$E'$ the following are read over $E'$, with the same proofs: the results of Part~III used in this Part (\xlab{p3:def:space}, \xlab{p3:def:measures},
\xlab{p3:def:classes}, \xlab{p3:def:algform}, \xlab{p3:lem:defalg}, \xlab{p3:prop:reduction}(a)--(d), \xlab{p3:gf:fl:spherical}, \xlab{p3:gf:lem:hermbasis}, the operators
$T_{w,j}$ of \xlab{p3:def:heckeM} at split places, and, for given Weil data, the items of \S\xlab{p3:sec:theta} used in \cref{p8:m6:thm:all}: \xlab{p3:def:u1char}, \xlab{p3:lem:charexist}, \xlab{p3:def:weilrep} with the
models and finite data of \S\xlab{p3:subsec:weilrep}, \xlab{p3:def:thetakernel}, \xlab{p3:lem:weilformulas}, \xlab{p3:def:thetalift},
\xlab{p3:lem:definitelift}, \xlab{p3:lem:doubling}, \xlab{p3:gf:thm:svn}, and the lemmas of Part~III, \xlab{p3:gf:subsec:construction}, the local inputs from Part~III, \xlab{p3:gf:loc:cocycle}, through \xlab{p3:gf:loc:adelic}, and
\xlab{p3:gf:lem:globalsplit} on which they rest); the results of Part~VI used in \cref{p8:m6:thm:all} (\S\xlab{p6:ch:ss:rallis}: its setting, (Db), (Sp), \xlab{p6:ch:lem:doublingmap},
\xlab{p6:ch:def:sharp}, \xlab{p6:ch:lem:masses} and the variant after it, \xlab{p6:ch:def:series}, \xlab{p6:ch:prop:doubling} (for an anisotropic source, the case used in \cref{p8:m6:thm:all}), the first part of the proof of
\xlab{p6:ch:lem:truncation}, \xlab{p6:ch:thm:rallis}(i), (ii) (with \cref{p8:m6:lem:arch}, in place of \xlab{p6:ch:lem:arch}); \xlab{p6:ch:eq:alg}; \xlab{p6:gf:sh:lem:vacuum} and \xlab{p6:gf:sh:prop:transfer} of Part~VI;
\xlab{p6:sl:def:testvalue}); Part~VII's input (LA) with \xlab{p7:gf:LA-crys} and \xlab{p7:gf:bmax}(e); and the argument of Part~VII, proof of
\xlab{lem:p7r-chain}, Step~0. Their proofs use of $E$ only that it is a CM number field with $E/E^+$ unramified at the finite places (and, for Part~III's
Weil representation, $\mu_4,\mu_7\subset E$), class field theory, Kronecker's theorem and the finiteness of the class number, and the axioms (a)--(c)(iii) of
\xlab{p3:def:weildata}; where they cite Part~II, Lemma~\xlab{lem:field2}(b), read \cref{p8:sd9:lem:unram}(a), and ``the Weil data of Part~III'' as given
Weil data. Part~III's admissible data, chosen places and levels $K_{\rm pr}$, $K_{\rm src}$ play no role in these items as used here; in
particular $T_{w,j}$ is the double coset at a split $w$ at which the level is maximal. Specific to $E$, and not read over $E'$: Part~III's \xlab{p3:lem:weildataexist}(a), (b) and the existence of $\upsilon$ in (c) (the rest of (c),
that every $\upsilon$ satisfying (i), (ii) satisfies (iii), holds over $E'$ with the same proof: \cref{p8:sf:lem:inert}); \xlab{p3:def:chars},
\xlab{p3:lem:mu0}, \xlab{p3:def:twist}, \xlab{p3:lem:levelplaces}, \xlab{p3:def:Theta}, \xlab{p3:prop:Theta1}, \xlab{p3:prop:Theta2}; Part~VI's
\xlab{p6:ch:lem:hecke}. Weil data on the step fields of \cref{p8:iw:thm:ind} are constructed in \cref{p8:sf:thm:weil}.
Finite places $w$ of $E$ have
norm $q_w=\#k_w$; $E/\Ep$ is unramified at every finite place (Part~II, Lemma~\xlab{lem:field2}(b); for any CM field containing $\mu_{12}$,
\cref{p8:sd9:lem:unram}(a)).

\emph{The prime $\ell$ and $\iota$.} $\ell$ is any prime ($\ell=2$ included) and $\iota\colon\C\to\Qlbar$ any field isomorphism; every statement of this
Part holds for every pair $(\ell,\iota)$. The absolute value of $\Qlbar$ has $|\ell|=\ell^{-1}$; $\Zlbar=\{x:|x|\le1\}$, $\mathfrak m=\{x:|x|<1\}$,
$\Flbar=\Zlbar/\mathfrak m$, and $x\equiv y$ means $|x-y|<1$; for polynomials, coefficientwise. A polynomial with complex coefficients is moved to
$\Qlbar$ by applying $\iota$ to its coefficients; we write $\iota P$.

\emph{Frobenius elements} are geometric, as in Part~VII, \S\xlab{subsec:p7g-conv}. For a place $B$ of $\Qbar$ (a valuation ring of $\Qbar$) above a
finite place $w$ of $E$, $D_B\supseteq I_B$ are its decomposition and inertia groups in $G_E$, and $\varphi\in D_B$ is a \emph{geometric Frobenius at $B$}
if $\varphi^{-1}(x)\equiv x^{q_w}$ modulo the maximal ideal of $B$ for all $x\in B$. Geometric Frobenius elements at $B$ exist: for every finite Galois $L/E$ in $\Qbar$, the decomposition group of $B\cap L$ maps onto the Galois group of the
residue extension \cite[Ch.~I, (9.4) Prop., p.~55]{Neukirch1999}, so the elements of it inducing $x\mapsto x^{q_w}$ form a non-empty finite set; these sets form an inverse system
under restriction, and an element of its (non-empty) inverse limit is an element of $D_B$ whose inverse is a geometric Frobenius at $B$.
$\cyc$ is the $\ell$-adic cyclotomic character; $\cyc(\varphi)=q_w^{-1}$ for $w\nmid\ell$.

\emph{Split places and Hecke polynomials.} Let $v$ be a place of $\Ep$ that splits as $w\bar w$ in $E$. Then $E\otimes_{\Ep}\Ep_v=E_w\times E_{\bar w}$,
complex conjugation exchanges the two factors through the isomorphism $\cc\colon E_{\bar w}\to E_w$, and for $g=(g_w,g_{\bar w})$ in
$\UU(1_n)(\Ep_v)=\{g\in\GL_n(E\otimes\Ep_v):{}^t\bar gg=1\}$ the equation ${}^t\bar gg=1$ reads ${}^t\cc(g_{\bar w})\,g_w=1$. So
\begin{equation}\label{p8:eq:split}
\UU(1_n)(\Ep_v)\xrightarrow{\ \sim\ }\GL_n(E_w),\quad g\mapsto g_w,\qquad g_{\bar w}=\cc^{-1}\bigl({}^tg_w^{-1}\bigr),
\end{equation}
and likewise with $w$ and $\bar w$ exchanged; $K_{0,v}=\UU(1_n)(\Ep_v)\cap\GL_n(\cO_E\otimes\cO_{\Ep_v})$ corresponds to $\GL_n(\cO_w)$ and to $\GL_n(\cO_{\bar w})$.
The operator $T_{w,i}$ of Part~III, Definition~\xlab{p3:def:heckeM}, is the double coset of $\mathrm{diag}(\varpi_w1_i,1_{n-i})$ read in $\GL_n(E_w)$
through \eqref{p8:eq:split} (the projection to the \emph{$w$-component}); $T_{\bar w,i}$ is read through the $\bar w$-component.
Let $y$ be an algebraic form of weight $\lambda$ on the standard definite space $I_n$ (Part~III, Definitions~\xlab{p3:def:space},
\xlab{p3:def:algform}) of some open level. $y$ is \emph{spherical at $v$} if it is fixed by $K_{0,v}$ (embedded in $G_f$ with components $1$ away from $v$).
If $y$ is spherical at the split $v=w\bar w$ and $T_{w,i}y=\lambda_iy$ ($0\le i\le n$), its \emph{Hecke polynomial} at $w$ is
\[
P_{y,w}(X)=\sum_{i=0}^n(-1)^iq_w^{i(i-1)/2}\lambda_iX^{n-i}=X^nH_{y,w}(1/X),
\]
monic of degree $n$, $H_{y,w}$ as in Part~VII, \S\xlab{subsec:p7g-conv}. A \emph{Hecke eigenform} is a nonzero $y$ that is spherical at all but finitely
many places of $\Ep$ and an eigenvector of all $T_{w,i}$ at all but finitely many split $w$. Its \emph{system} is the family $P_y=(P_{y,w})_w$ over the
finite places of $E$, where for the finitely many $w$ at which $P_{y,w}$ is not defined by the display, and for non-split $w$, we put $P_{y,w}=X^n$ (these
values play no role: \cref{p8:lem:filter}(c) and the remark after \cref{p8:def:datum}).

\begin{definition}[Frobenius data]\label{p8:def:datum}
A \emph{Frobenius datum} is a triple $d=(w,B,\varphi)$: a finite place $w$ of $E$ whose norm $q_w$ is a prime number and with $w\nmid\ell$, a place $B$ of
$\Qbar$ above $w$, and a geometric Frobenius $\varphi=\varphi_d$ at $B$.
\end{definition}
This is the notion of Part~VII, \S\xlab{subsec:p7t-even-setting}. A place of prime norm has degree one over $\Q$, so it is split over $\Ep$ ($E/\Ep$ is
unramified at $w$ and the residue degree of $w$ over $\Ep$ is one). If $(w,B,\varphi)$ is a datum, so is $(\bar w,\cc B,\varphi^{\cc})$: $q_{\bar w}=q_w$,
$\bar w\nmid\ell$, and $\cc$ maps $D_B$ onto $D_{\cc B}$ and the residue field of $B$ onto that of $\cc B$, compatibly with $x\mapsto x^{q_w}$.

\begin{definition}[Most Frobenius elements]\label{p8:def:most}
\textup{(a)} A set $\mathcal X$ of Frobenius data \emph{contains most Frobenius data}, written $\mathcal X\in\Fm$, if every non-empty open $V\subseteq G_E$
contains a non-empty open $U$ with the property: for all but finitely many places $w$, every datum $(w,B,\varphi)$ with $\varphi\in U$ lies in $\mathcal X$.\\
\textup{(b)} $\mathcal X$ \emph{contains most Frobenii near} $g\in G_E$, written $\mathcal X\in\Fm_g$, if there is an open $V_0\ni g$ such that every
non-empty open $V\subseteq V_0$ contains a non-empty open $U$ with the property of (a).\\
\textup{(c)} For a function $h$ on Frobenius data with values in $\Qlbar^k$ and $a\in\Qlbar^k$, $h\to a$ \emph{along $\Fm_g$} if for every $\varepsilon>0$
the set of $d$ with $\|h(d)-a\|\le\varepsilon$ ($\|\cdot\|$ the maximum of the absolute values of the coordinates) lies in $\Fm_g$.
\end{definition}
Part (b) is Part~VII, Definition~\xlab{def:p7t-most}. Part (a) is the filter of the formal proof.

\begin{lemma}[\NumberTag{GAL}\enspace The filters]\label{p8:lem:filter}
\textup{(a)} $\Fm$ is a filter: it contains the set of all data, contains every superset of a member, and is closed under finite intersections. So
is $\Fm_g$, for every $g\in G_E$.\\
\textup{(b)} If $\mathcal X\in\Fm$, then $\mathcal X\in\Fm_g$ for every $g$. If $N\subseteq G_E$ is open and $g\in N$, the set of data with $\varphi\in N$
lies in $\Fm_g$; hence $\{d\in\mathcal X:\varphi_d\in N\}\in\Fm_g$ for every $\mathcal X\in\Fm$.\\
\textup{(c)} For a finite set $S$ of finite places of $E$, the set of data with $w\notin S$ lies in $\Fm$. If a property holds at all but finitely many
places $w$, the data at whose place it holds lie in $\Fm$.\\
\textup{(d)} \emph{(Transport by $\cc$.)} If $\mathcal X\in\Fm$, then $\mathcal X^{\cc}=\{(w,B,\varphi):(\bar w,\cc B,\varphi^{\cc})\in\mathcal X\}\in\Fm$.
\end{lemma}
\begin{proof}
(a) For the set of all data take $U=V$. Supersets: keep $U$. Intersections: let $\mathcal X_1,\mathcal X_2\in\Fm$ and $V$ non-empty open. Choose $U_1\subseteq V$
for $\mathcal X_1$, then $U_2\subseteq U_1$ for $\mathcal X_2$ (applied to the non-empty open $U_1$). For $w$ outside the union of the two finite exceptional
sets, every datum at $w$ with $\varphi\in U_2$ lies in $\mathcal X_1$ ($\varphi\in U_1$) and in $\mathcal X_2$. For $\Fm_g$ the same, with $V_0=V_0^1\cap V_0^2$:
a non-empty open $V\subseteq V_0$ lies in $V_0^1$, so it contains $U_1$ as for $\mathcal X_1$, and $U_1\subseteq V_0^2$ contains $U_2$ as for $\mathcal X_2$.\\
(b) For $\mathcal X\in\Fm$ take $V_0=G_E$. For $N$: take $V_0=N$ and $U=V$; every datum with $\varphi\in V\subseteq N$ lies in the set. The last claim
follows by (a).\\
(c) Take $U=V$; the exceptional places are those of $S$, resp.\ the finitely many places where the property fails.\\
(d) Let $V$ be non-empty open. $V^{\cc}=\cc V\cc$ is non-empty open; let $U'\subseteq V^{\cc}$ be as in (a) for $\mathcal X$, with finite exceptional set $S$,
and put $U=\cc U'\cc\subseteq V$. If $\bar w\notin S$ and $(w,B,\varphi)$ is a datum with $\varphi\in U$, then $(\bar w,\cc B,\varphi^{\cc})$ is a datum with
$\varphi^{\cc}\in U'$, so it lies in $\mathcal X$, i.e.\ $(w,B,\varphi)\in\mathcal X^{\cc}$. The set $\{w:\bar w\in S\}$ is finite.
\end{proof}
(Conversely, if $\mathcal X\in\Fm_g$ with $V_0$ as in (b) of the definition, then $\mathcal X'=\mathcal X\cup\{d:\varphi_d\notin V_0\}$ lies in $\Fm$ — for
$V$ meeting $V_0$ apply the definition to $V\cap V_0$, otherwise take $U=V$ — and $\mathcal X\supseteq\{d\in\mathcal X':\varphi_d\in V_0\}$. So $\Fm_g$ is
the filter generated by the sets of (b); this is the formal proof's definition. It is not used below.)

\begin{lemma}[\NumberTag{GAL}\enspace Chebotarev: the filters are proper]\label{p8:lem:cheb}
Let $U\subseteq G_E$ be non-empty open and $S$ a finite set of places of $E$. Then there is a Frobenius datum $(w,B,\varphi)$ with $w\notin S$ and $\varphi\in U$.
Consequently every member of $\Fm$ and of $\Fm_g$ is non-empty, and a set of data in $\Fm$ has Frobenius elements in every non-empty open subset of $G_E$.
\end{lemma}
\begin{proof}
The open normal subgroups $\Gal(\Qbar/L)$, $L/E$ finite Galois, form a basis of neighbourhoods of $1$, so $U\supseteq\sigma\Gal(\Qbar/L)$ for some such $L$
and some $\sigma\in G_E$. By Chebotarev's theorem \cite[Ch.~VII, Thm.~(13.4), p.~545]{Neukirch1999} the set of primes of $E$ unramified in $L$ at which
some prime $\mathfrak P$ of $L$ has (arithmetic) Frobenius $\sigma^{-1}|_L$ has Dirichlet density $\#C/[L:E]>0$, $C$ the conjugacy class of $\sigma^{-1}|_L$;
Dirichlet density depends only on the primes of degree one and does not change if finitely many primes are omitted \cite[Ch.~VII, p.~543]{Neukirch1999}.
So there is such a prime $w$ of degree one over $\Q$ (so $q_w$ is prime), outside $S$ and not above $\ell$. Let $\mathfrak P$ be a prime of $L$ above $w$
with arithmetic Frobenius $\sigma^{-1}|_L$, $B$ a place of $\Qbar$ above $\mathfrak P$, and $\varphi$ a geometric Frobenius at $B$ (\S\ref{p8:subsec:data}).
Then $\varphi^{-1}|_L$ lies in the decomposition group of $\mathfrak P$ and induces $x\mapsto x^{q_w}$ on its residue field; as $\mathfrak P$ is unramified,
$\varphi^{-1}|_L$ is the Frobenius of $\mathfrak P$, i.e.\ $\varphi|_L=\sigma|_L$, and $\varphi\in\sigma\Gal(\Qbar/L)\subseteq U$. For the consequences: a member of
$\Fm_g$ has, for $V=V_0$, an open $U\neq\emptyset$ and a finite exceptional set $S$; a datum with $w\notin S$, $\varphi\in U$ lies in it. For a member of $\Fm$
apply this inside any non-empty open $V$.
\end{proof}

\subsection{Attached representations and local conditions}\label{p8:subsec:attached}

\begin{definition}[Attached representations]\label{p8:def:attached}
Let $P=(P_w)_w$ be a family of complex polynomials indexed by the finite places of $E$, and $\rho\colon G_E\to\GL_n(\Qlbar)$ a homomorphism. $\rho$ is
\emph{attached to $P$} if
\begin{enumerate}[label=\textup{(At\arabic*)}]
\item $\rho$ is continuous;
\item the trace form $(a,b)\mapsto\tr(ab)$ on the $\Qlbar$-span $A_\rho$ of $\rho(G_E)$ in $M_n(\Qlbar)$ is non-degenerate;
\item for every $\eta>0$, the set of Frobenius data $(w,B,\varphi)$ such that every coefficient of $\det(X-\rho(\varphi))-\iota P_w$ has absolute value
$\le\eta$ lies in $\Fm$.
\end{enumerate}
\end{definition}
(The formal proof states the definition for a representation of a group $H$ read in $G_E$ through an open map $j$; here $H=G_E$ and $j$ is the identity.
Its Frobenius data also include data at the places above $\ell$; as these places are finitely many and may be added to the finite exceptional set in
\cref{p8:def:most}(a), its condition (At3) is equivalent to the one stated here.)

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{LIN}\enspace Non-degenerate trace form]\label{p8:lem:nondeg}
For a homomorphism $\rho\colon G\to\GL_n(\Qlbar)$ of any group, \textup{(At2)} holds if and only if $\rho$ is semisimple. If $\rho,\rho'$ satisfy \textup{(At2)} and
$\tr\rho(g)=\tr\rho'(g)$ for all $g$, then $\rho\cong\rho'$.
\end{lemma}
\begin{proof}
If $\rho$ is semisimple, $A_\rho$ is a semisimple algebra (its module $\Qlbar^n$ is faithful and semisimple), so $A_\rho\cong\prod_iM_{d_i}(\Qlbar)$ acting on
$\Qlbar^n$ with multiplicities $m_i\ge1$, and $\tr(ab)=\sum_im_i\tr_{d_i}(a_ib_i)$; for $a\neq0$, with $a_i\neq0$, a matrix unit $b$ in the $i$-th factor gives
$\tr(ab)=m_i(a_i)_{kl}\neq0$ for suitable $k,l$ (characteristic $0$).
Conversely, let $J$ be the Jacobson radical of the finite-dimensional algebra $A_\rho$; it is a nilpotent ideal. For $x\in J$ and $a\in A_\rho$, $xa\in J$ is
nilpotent, so $\tr(xa)=0$; by (At2), $x=0$. So $A_\rho$ is semisimple, and $\Qlbar^n$, a module over it, is semisimple; a $G$-stable subspace is an
$A_\rho$-submodule, so $\rho$ is semisimple. The last claim is Part~VII, Lemma~\xlab{p7:gf:lem:traces}, applied to the algebra $\Qlbar[G]$ and the
semisimple modules given by $\rho$ and $\rho'$.
\end{proof}

\emph{Local conditions above $\ell$.} Let $w\mid\ell$ and $B$ a place of $\Qbar$ above $w$. A \emph{local datum at $B$} is a pair $(e,j)$: a field embedding
$e\colon\Qbar\to\Qlbar$ with $e^{-1}(\Zlbar)=B$, and a continuous injective homomorphism $j\colon D_B\to G_{\Ql}=\Gal(\Qlbar/\Ql)$ with open image and $j(s)(e(x))=e(s(x))$
for $s\in D_B$, $x\in\Qbar$. (Local data exist, \cref{p8:prop:localdata}(a); given $e$, $j$ is unique and $j(D_B)=\Gal(\Qlbar/K)$, $K=\Ql\,e(E)$. All statements below quantify over
all local data.) For
$\rho\colon G_E\to\GL_n(\Qlbar)$ let $V=\Qlbar^n$, with $D_B$ acting $\Qlbar$-linearly through $\rho$, regarded as a $\Z_\ell$-module; $G_{\Ql}$ acts on Fontaine's ring $\Bmax$
(Part~VII, \xlab{p7:gf:bmax}) and on $\C_\ell$, and $D_B$ acts on $\Bmax\otimes_{\Z_\ell}V$ diagonally, through $j$ on $\Bmax$. Put $\Dpcris(V)=\bigcup_H(\Bmax\otimes_{\Z_\ell}V)^H$,
$H$ running over the open subgroups of $D_B$.
$\rho$ is \emph{crystalline} at $(B,e,j)$ if $(\Bmax\otimes V)^{D_B}$ spans $\Bmax\otimes V$ over $\Bmax$, and \emph{potentially crystalline} if
$\Dpcris(V)$ does. A \emph{Weil pair} is $(s,m)$ with $s\in D_B$, $m\ge0$, such that $j(s)^{-1}$ acts on the residue field of $\Zlbar$ as $x\mapsto x^{\ell^m}$
($m=0$ means: $s$ in inertia). If $\rho$ is potentially crystalline and $(s,m)$ is a Weil pair, there is a unique $\Bmax$-linear endomorphism
$\beta_{s,m}$ of $\Bmax\otimes V$ that agrees on $\Dpcris(V)$ with $\phi^m s\otimes\rho(s)$, $\phi$ the Frobenius of $\Bmax$, $s$ acting through $j$ (uniqueness because
$\Dpcris(V)$ spans; existence is \cref{p8:prop:localdata}(b)). For $Q\in\Qlbar[X]$, $Q$ \emph{kills} $(s,m)$ if $\rho$ is potentially
crystalline at $(B,e,j)$ and $Q(\beta_{s,m})=0$, the coefficients of $Q$ acting on $V$. The \emph{multiplicity of the jump} $u\in\Z$ at $(B,e,j)$ and
$g\in G_{\Ql}$ is the $\Qlbar$-dimension of the space of $g$-semilinear maps $f\colon V\to\C_\ell$ ($f(ax)=g(a)f(x)$) such that for each $x\in V$,
$f(\rho(s)x)=\cyc(s)^{-u}j(s)(f(x))$ for all $s$ in an open subgroup of $D_B$ (depending on $x$) (Part~VII, Definition~\xlab{def:p7l-jumps}, with $V$ in place of a lattice); it is attached to the complex embedding
$\sigma_{e,g}=\iota^{-1}\circ g^{-1}\circ e|_E$ of $E$.

\begin{proposition}[\NumberTag{GAL}\enspace Local data and linear Frobenius; proved in this Part]\label{p8:prop:localdata}
Let $w\mid\ell$ be a place of $E$ and $B$ a place of $\Qbar$ above $w$.
\textup{(a)} There is a local datum $(e,j)$ at $B$.
\textup{(b)} If $\rho\colon G_E\to\GL_n(\Qlbar)$ is potentially crystalline at $(B,e,j)$ and $(s,m)$ is a Weil pair, there is a $\Bmax$-linear endomorphism of
$\Bmax\otimes V$ that agrees on $\Dpcris(V)$ with $\phi^ms\otimes\rho(s)$; by the definition above it is unique, and it is $\beta_{s,m}$.
\end{proposition}
Proved in \cref{p8:ld:prop:localdata}; there (b) is proved for any group with a homomorphism of open image to
$G_{\Ql}$ and any $\Ql$-linear representation, which also covers $V_\theta$ of Theorem~\xlab{p8:crB:thm:I10}(c).

\begin{lemma}[\GeometryTag{HOD}\enspace Lattices]\label{p8:lem:lattice}
Let $\cO\subset\Qlbar$ be the ring of integers of a finite extension $L$ of $\Q_\ell$ and $T\subseteq V$ a $D_B$-stable $\cO$-lattice with $V=\Qlbar\otimes_\cO T$. Then
$\rho$ is crystalline (resp.\ potentially crystalline) at $(B,e,j)$ if and only if $T$ is, in the sense of Part~VII, Definition~\xlab{def:p7l-class}; for $s\in I_B$, a
polynomial $Q\in\cO[X]$ kills $(s,0)$ if and only if $Q(s)$ vanishes on $\Dpcris(T)$; and the jumps of $\rho$ at $(B,e,j)$ and $g$ are those of $T$ at $\gamma=g|_\cO$
in the sense of Definition~\xlab{def:p7l-jumps}.
\end{lemma}
Such $\cO$ and $T$ exist when $\rho|_{D_B}$ is continuous (\cref{p8:ld:lem:descent}).
\begin{proof}
Put $M=\Bmax\otimes_{\Z_\ell}T$; then $\Bmax\otimes_{\Z_\ell}V=M\otimes_\cO\Qlbar$, with $D_B$ acting on the first factor only. $\Bmax$ is a $\Q_\ell$-algebra, so $M$ and
$M\otimes_\cO\Qlbar=M\otimes_L\Qlbar$ are vector spaces over the field $L$. Choose an $L$-basis $(b_k)_{k\in K}$ of $\Qlbar$; then $M\otimes_L\Qlbar=\bigoplus_kM\otimes b_k$ as
$\Bmax[D_B]$-modules, each summand isomorphic to $M$. Hence for every subgroup $H$ of $D_B$, $(M\otimes_L\Qlbar)^H=\bigoplus_kM^H\otimes b_k=M^H\otimes_L\Qlbar$, and, taking
the union over the open $H$, $\Dpcris(V)=\Dpcris(T)\otimes_L\Qlbar$; the $\Bmax$-span of $\Dpcris(V)$ is $N\otimes_L\Qlbar$ with $N$ the $\Bmax$-span of $\Dpcris(T)$
(componentwise in the decomposition). So $\Dpcris(V)$ spans if and only if $N\otimes_L\Qlbar=M\otimes_L\Qlbar$, i.e.\ (again componentwise) if and only if $N=M$. The same with
$H=D_B$ gives the crystalline case. For $s\in I_B$, $(s,0)$ is a Weil pair, and $\beta_{s,0}$ is the diagonal action of $s$ (it is $\Bmax$-linear and agrees with $s\otimes\rho(s)$ on
$\Dpcris$); on $\Dpcris(V)=\Dpcris(T)\otimes_L\Qlbar$, with $Q$ acting through $T$, $Q(\beta_{s,0})$ vanishes if and only if it vanishes on $\Dpcris(T)$. Jumps: a $g$-semilinear
map $f\colon V\to\C_\ell$ restricts to a $g|_\cO$-semilinear map on $T$, and every $g|_\cO$-semilinear map $\phi$ on $T$ extends uniquely, by $f(a\otimes t)=g(a)\phi(t)$ (the map
$(a,t)\mapsto g(a)\phi(t)$ is $\cO$-balanced); the condition $f(\rho(s)x)=\cyc(s)^{-u}s(f(x))$ for $s$ in an open subgroup depending on $x$ holds for all $x\in V$ if and only if it holds
on a basis of $T$ (an element $a\otimes t$ needs in addition $s(g(a))=g(a)$, true for $s$ in an open subgroup), and then, $T$ being finitely generated, for $s$ in one open subgroup
for all $x\in T$, which is Part~VII's condition. Restriction is $\Qlbar$-linear and bijective between the two spaces.
\end{proof}
The lemma is used only to read the clauses above $\ell$ in Part~VII, \S\S\xlab{sec:p7-selmer}, \xlab{sec:p7-localloss}, which are stated for lattices; nothing there changes.

\begin{lemma}[\GeometryTag{HOD}\,\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Twist by an avatar above $\ell$]\label{p8:lem:twist}
Let $w\mid\ell$, $B$ a place of $\Qbar$ above $w$, $(e,j)$ a local datum at $B$, $(\omega,n)$ an algebraic Hecke character of $E$ unramified at $w$ \textup{(}
Definition~\xlab{p8:sd4:def:ahc}\textup{)} with avatar $\omega_\iota$ \textup{(}\cref{p8:sd4:sec:avatar}\textup{)}, $\rho\colon G_E\to\GL_N(\Qlbar)$ a homomorphism, and
$\rho'=\omega_\iota\otimes\rho\colon g\mapsto\omega_\iota(g)\rho(g)$. Then $\rho'$ is potentially crystalline at $(B,e,j)$ if and only if $\rho$ is; and for $s\in I_B$ and
$Q\in\Qlbar[X]$, $Q$ kills $(s,0)$ for $\rho'$ if and only if $Q$ kills $(s,0)$ for $\rho$. This applies to the avatar $\chi_\iota$ of an algebraic Hecke character $\chi$ in
the sense of Part~VII, \S\xlab{subsec:p7g-conv}, that is unramified at $w$ (trivial on $\cO_w^\times$).
\end{lemma}
\begin{proof}
By \cref{p8:av:prop:main}(a) (for $(\omega,n)$, $w$, $B$, $(e,j)$), there is an invertible $\Pi$ in the ring $\Bmax\otimes_{\Ql}\Qlbar$ with
$t^\nu_g(\Pi)=\Pi$ for all $g\in D_B$, where $\nu=\omega_\iota|_{D_B}$ and $t^\nu_g(Z)=(j(g)\otimes1)(Z)\cdot(1\otimes\nu(g))$. Let $V=\Qlbar^N$ with $D_B$ acting through
$\rho$, and $V'$ the same space with $D_B$ acting through $\rho'(g)=\nu(g)\rho(g)$. \cref{p8:sd4:lem:twistlocal} applies to $V$, $\nu$, $\Pi$: by its part (i),
$V'$ is potentially crystalline if and only if $V$ is. Let $s\in I_B$; then $(s,0)$ is a Weil pair (as in the proof of \cref{p8:cor:labels}(d)), and
$(\phi^0\otimes1)(\Pi)=\Pi=(1\otimes1)\Pi$; so part (ii) of that lemma, with $m=0$ and $c=1$, says that $Q$ kills $(s,0)$ on $V'$ if and only if $Q(1\cdot X)=Q$ kills
$(s,0)$ on $V$. By \cref{p8:ld:lem:open}, these are the notions at $(B,e,j)$ for $\rho'$ and $\rho$.
For the last sentence: let $\chi$ have infinity type $(n^{\rm VII}_\sigma)_\sigma$ in Part~VII's sense, and put $\omega=\chi|_{\mathbb A_{f,E}^\times}$, $n=-n^{\rm VII}$. The kernel of
$\omega$ is open ($\omega$ is continuous, and a neighbourhood of $1$ in $\C^\times$ containing no non-trivial subgroup has as preimage a neighbourhood of $1$, which
contains an open subgroup of $\mathbb A_{f,E}^\times$, whose image is then trivial); for $x\in E^\times$, $1=\chi(x)=\omega(x)\prod_\sigma\sigma(x)^{-n^{\rm VII}_\sigma}$, so
$\omega(x)=\prod_\sigma\sigma(x)^{-n_\sigma}$. So $(\omega,n)$ is an algebraic Hecke character in the sense of \cref{p8:sd4:def:ahc}, unramified at $w$ if $\chi$ is trivial on $\cO_w^\times$,
and the character attached to it by the comparison with Part~VII in \cref{p8:sd4:sec:avatar}, $a\mapsto\omega(a_f)\prod_\sigma\sigma(a_\infty)^{n_\sigma}=\chi(a_f)\chi(a_\infty)$, is $\chi$; so
$\omega_\iota=\chi_\iota$ by the definition of $\omega_\iota$ in \cref{p8:sd4:sec:avatar}.
\end{proof}

\subsection{Attached Galois representations and local compatibility}\label{p8:subsec:theorems}

\begin{theorem}[\NumberTag{GAL}\enspace Galois representations; proved in this Part]\label{p8:thm:main}
Let $n\ge1$, $\lambda$ a weight, and $y$ a Hecke eigenform of weight $\lambda$ on $I_n$ with system $P_y$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{(Existence.)} There is a representation $\rho\colon G_E\to\GL_n(\Qlbar)$ attached to $P_y$.
\item \emph{(Spherical places.)} Let $\rho$ be any representation attached to $P_y$, $v$ a place of $\Ep$ at which $y$ is spherical, $w$ a place of $E$ above $v$, and
$B$ a place of $\Qbar$ above $w$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $w\nmid\ell$, $\rho(I_B)=1$; if $w\mid\ell$, $\rho$ is crystalline at $(B,e,j)$ for every local datum $(e,j)$ at $B$;
\item if $w\mid\ell$: for every local datum $(e,j)$ at $B$ and every $g\in G_{\Ql}$, the jumps of $\rho$ at $(B,e,j)$ and $g$, with multiplicity, are the multiset
$J_{\sigma}$, $\sigma=\sigma_{e,g}$, where for $\sigma$ above $\tau\in\Phi$
\[
J_\sigma=\begin{cases}\{\,i-1-\lambda_{\tau,i}:1\le i\le n\,\}&\text{if $\sigma$ is the embedding of the CM type at $\tau$},\\
\{\,\lambda_{\tau,i}+n-i:1\le i\le n\,\}&\text{otherwise},\end{cases}
\]
$\lambda_{\tau,1}\ge\dots\ge\lambda_{\tau,n}$ the highest weight of $\lambda$ at $\tau$; equivalently $J_\sigma=\{\frac{n-1}2-\epsilon_\sigma\varsigma_{\tau,i}\}$ in the notation of
Part~VII, \S\xlab{subsec:p7g-F1};
\item if $v$ splits and $y$ is an eigenvector of the $T_{w,i}$, with Hecke polynomial $P_{y,w}$, then $\iota P_{y,w}$ kills every geometric Frobenius $s$ at $B$:
if $w\nmid\ell$, $(\iota P_{y,w})(\rho(s))=0$; if $w\mid\ell$, $\iota P_{y,w}$ kills $(s,m)$ for every local datum at $B$ and every Weil pair $(s,m)$.
\end{enumerate}
\end{enumerate}
\end{theorem}
Proved in \cref{p8:m6:thm:all} (every rank $n\ge1$), from the odd-rank case, \cref{p8:or:thm:odd} (in the form for Hecke eigenforms given by \cref{p8:or:cor:OR}), and
(AV-2), \cref{p8:av:cor:AV2}.
\cref{p8:m6:thm:all} proves it in the stronger form of the formal proof: for every eigenform
with a system in the sense of \cref{p8:or:def:eig} (only almost all places of prime norm are asked to carry a Hecke polynomial), over $E$ and over every
field of the class $\mathfrak F$ of \cref{p8:iw:sec}; the level-place argument of \cref{p8:iw:thm:ind} uses that form.
In (ii) the hypothesis ``$\rho$ attached to $P_y$'' is all that is used; the conclusions hold for every attached representation. Since
The formal proof's theorem carries the hypothesis $\mu_{5040}\subset E$ only through the Weil data, nothing else about $E$ enters.

\begin{definition}[The representation of a system]\label{p8:def:choice}
For each Hecke eigensystem $x$ (the common system of the eigenforms in an isotypic space of Hecke eigenvalues) we write $\rho_x$ for the representation
constructed in this Part for $x$; it is attached to $x$, so \cref{p8:thm:main}(ii) applies to it. \Cref{p8:thm:levels}(d) is stated for $\rho_x$.
\end{definition}

\emph{Level places.} Let $w$ be a place of $E$ split over $\Ep$ (above $\ell$ or not), of residue characteristic $p$, and identify $\UU(1_n)(\Ep_v)$ with $\GL_n(E_w)$ by
\eqref{p8:eq:split}. Parahoric types $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$, names $x(\chi)\in k_w^\times$, the faithful character $T_w$ of
$\overline k_w^\times$, tame exponents, and the polynomials $P_{c,s}$ are as in Part~VII, \S\S\xlab{subsec:p7g-conv}, \xlab{subsec:p7g-iwahori}. For the
label $C=c\prod_l(X-x_l)^{t_l}$ of a parahoric type ($x_l=x(\chi_l)$, $d=\deg c$) and $s\in I_B$ of tame exponent $a$ at level $d!$ we write
$P_{C,s}=\prod_\xi(X-\iota T_w(\xi)^a)$, the product over the roots $\xi$ of $C$ in $\overline k_w$ \emph{with multiplicity}. Every $s\in I_B$ has a tame exponent
at level $d!$, and all roots of $C$ lie in the field with $q_w^{d!}$ elements. $I_1\subseteq\GL_n(\cO_w)$ is the pro-$p$ Iwahori subgroup (reduction upper
unitriangular), $e_{I_1}$ the mean over $I_1$ for the Haar probability measure, and a diagonal $t=\mathrm{diag}(t_1,\dots,t_n)$ is \emph{dominant} if
$|t_1|\le\dots\le|t_n|$, i.e.\ $\ord_w(t_1)\ge\dots\ge\ord_w(t_n)$. For characters $\theta_1,\dots,\theta_n$ of $E_w^\times$ put
$\theta^\natural(t)=\prod_i\theta_i(t_i)\,|t_i|^{n-i}$ ($|\cdot|$ the normalised absolute value of $E_w$, indices $1,\dots,n$).

\begin{theorem}[\NumberTag{GAL}\,\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Level places; proved in this Part]\label{p8:thm:levels}
Let $y$ be a Hecke eigenform of weight $\lambda$ on $I_n$ with system $P_y$, $\rho$ attached to $P_y$, $w$ a split place, $v=w|_{\Ep}$, and $B$ a place of $\Qbar$ above $w$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Labels.)} Suppose $y$ has parahoric type $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$, with label $C$ of degree $n$ and $d=\deg c$. Then:
if $w\nmid\ell$, $\rho$ is trivial on $I_B\cap N$ for an open neighbourhood $N$ of $1$, and $P_{C,s}(\rho(s))=0$ for every $s\in I_B$ of tame exponent $a$ at level
$d!$; if $w\mid\ell$, $\rho$ is potentially crystalline at $(B,e,j)$ and $P_{C,s}$ kills $(s,0)$, for every local datum $(e,j)$ and every such $s$.
If $w\mid\ell$, $\rho$ has moreover the jumps $J_\sigma=J_\sigma(\lambda)$ of \cref{p8:thm:main}(ii)(b) at every local datum at $B$.
\item \emph{(Iwahori eigencharacters.)} Suppose that $y$, as a vector of the representation of $\GL_n(E_w)$ on forms, is fixed by $I_1$ and satisfies
$e_{I_1}(t\cdot y)=\theta^\natural(t)y$ for all dominant $t$, where $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$ for a uniformiser $\varpi$. Let
$s\in D_B$ with $s^{-1}$ acting on the residue field of $B$ as $x\mapsto x^{q_w^k}$, and $z\in E_w^\times$ with $v(z)=k$ whose image under local reciprocity
is the image of $s$ (with $\Art_w$ as in Part~VII, \S\xlab{subsec:p7g-conv}). Then $\rho$ is of finite type at $B$ (as in (a)),
(if $w\mid\ell$) has the jumps $J_\sigma(\lambda)$ at $B$, and $\prod_i(X-\iota\theta_i(z))$ kills $s$ at $B$ (if $w\mid\ell$: kills $(s,m)$ for the Weil pairs $(s,m)$).
\item[\textup{(c)}] \emph{(Hecke operators equal Frobenius.)} This is Part~VII, \xlab{prop:p7g-iwahori}(b), for $\rho=\rho_x$, $x$ the system of $y$; its statement is
not repeated here. It is derived from (b) and \cref{p8:prop:sorted} in \S\ref{p8:sec:downstream} (\S\ref{p8:ds:iwahori}).
\end{enumerate}
\end{theorem}

\begin{proposition}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace Sorted exponents; a local statement proved in this Part]\label{p8:prop:sorted}
Let $\pi$ be a smooth representation of $G=\GL_n(F)$, $F$ a non-archimedean local field with uniformiser $\varpi$, with a positive definite $G$-invariant
Hermitian form, and let $0\ne y\in\pi^{I_1}$ be such that the $I_1$-invariants of the span of $G\cdot y$ are finite-dimensional. Suppose that integral diagonal
matrices act on $y$ by a function $\tau$ ($t\cdot y=\tau(t)y$), write $\tau_i(\varepsilon)$ for the value of $\tau$ at the diagonal matrix with $\varepsilon$ in slot $i$ and $1$ elsewhere,
and suppose that every permutation matrix whose permutation $\varsigma$ satisfies $\tau_i(\varepsilon)=\tau_{\varsigma(i)}(\varepsilon)$ for all $i$ and all units $\varepsilon$ acts on $y$
by a scalar.
Then there are characters $\theta_1,\dots,\theta_n$ of $F^\times$ and a linear form $l$ on $\pi$ such that:
\textup{(1)} $l(t\cdot e_{I_1}z)=\theta^\natural(t)\,l(z)$ for all $z\in\pi$ and dominant $t$, and $l(y)\neq0$;
\textup{(2)} $\theta_i(\varepsilon)=\tau_i(\varepsilon)$ for units $\varepsilon$;
\textup{(3)} there are a permutation $\varsigma$ with $|\theta_{\varsigma(1)}(\varpi)|\ge\dots\ge|\theta_{\varsigma(n)}(\varpi)|$ and $0\ne z$ in the span of $G\cdot y$, fixed by
$I_1$, with $e_{I_1}(t\cdot z)=(\theta\circ\varsigma)^\natural(t)z$ for all dominant $t$.
\end{proposition}

\subsection{Devices: limits, closed sets, killing polynomials, one congruence}\label{p8:subsec:devices}

\begin{lemma}[\NumberTag{LIN}\enspace Integrality]\label{p8:lem:integral}
Let $\rho\colon G\to\GL_n(\Qlbar)$ be a continuous homomorphism of a compact group. Then every eigenvalue of every $\rho(g)$ is a unit of $\Zlbar$; the coefficients
of $\det(X-\rho(g))$ and $\det(1-\rho(g))$ lie in $\Zlbar$; a continuous character $\psi\colon G\to\Qlbar^\times$ has $|\psi|=1$.
\end{lemma}
\begin{proof}
The coefficient functions $g\mapsto c_i(g)$ of $\det(X-\rho(g))$ are continuous (polynomials in the entries), so bounded on the compact $G$, say by $C$. Fix $g$, let
$\alpha_1,\dots,\alpha_n$ be the eigenvalues of $\rho(g)$ with $|\alpha_1|\ge\dots\ge|\alpha_n|$, and suppose $A=|\alpha_1|>1$; let $m$ be the number of $j$ with
$|\alpha_j|=A$. For $k\ge1$ the eigenvalues of $\rho(g^k)$ are the $\alpha_j^k$, and $\pm c_{n-m}(g^k)$ is the elementary symmetric function $e_m(\alpha_1^k,\dots,\alpha_n^k)$.
In it the product $\alpha_1^k\cdots\alpha_m^k$ has absolute value $A^{mk}$ and every other product of $m$ of the $\alpha_j^k$ has smaller absolute value; so
$|c_{n-m}(g^k)|=A^{mk}\to\infty$, a contradiction. So $|\alpha_j|\le1$ for all $j$; applied to $g^{-1}$, $|\alpha_j^{-1}|\le1$. The coefficients are symmetric
functions of the $\alpha_j$, and $\det(1-\rho(g))=\prod(1-\alpha_j)$. A character is the case $n=1$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace (L), (C): limits along $\Fm_g$]\label{p8:lem:L}
Let $g\in G_E$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $h\to a$ and $h\to a'$ along $\Fm_g$, then $a=a'$. If $h\to a$, $h'\to a'$ along $\Fm_g$, then $h+h'\to a+a'$ and $hh'\to aa'$ (coordinatewise).
If $h=h'$ on a member of $\Fm_g$ and $h\to a$, $h'\to a'$, then $a=a'$.
\item If $F\colon G_E\to\Qlbar^k$ is continuous, then $F(\varphi_d)\to F(g)$ along $\Fm_g$.
\item \emph{(C)} If $h\to a$ along $\Fm_g$, $\mathcal C\subseteq\Qlbar^k$ is closed and $h(d)\in\mathcal C$ for all $d$ in a member of $\Fm_g$, then $a\in\mathcal C$.
\item \emph{(L)} If $\rho$ is attached to $P=(P_w)$, then for every $i$, $\iota c_i(P_w)\to c_i(\det(X-\rho(g)))$ along $\Fm_g$, where $c_i$ is the coefficient of $X^i$
and $d=(w,B,\varphi)$. In particular $\iota\sigma_1(P_w)\to\tr\rho(g)$, $\sigma_1(P)=-c_{n-1}(P)$ the sum of the roots.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $a\neq a'$, take $\varepsilon<\|a-a'\|$; the sets $\{\|h-a\|\le\varepsilon/2\}$, $\{\|h-a'\|\le\varepsilon/2\}$ lie in $\Fm_g$, so does their intersection
(\cref{p8:lem:filter}(a)), which is non-empty (\cref{p8:lem:cheb}); a point $d$ in it gives $\|a-a'\|\le\varepsilon/2$. Sums: ultrametric inequality.
Products: for $\varepsilon\le1$, on the set where $\|h-a\|,\|h'-a'\|\le\varepsilon$, $\|hh'-aa'\|\le\max(\|h\|\|h'-a'\|,\|a'\|\|h-a\|)\le\max(\|a\|+1,\|a'\|)\varepsilon$.
The last claim: $h-h'\to a-a'$, and $h-h'=0$ on a member of $\Fm_g$, so $0\to a-a'$ there too; by uniqueness $a=a'$.
(b) $N=\{s:\|F(s)-F(g)\|<\varepsilon\}$ is an open neighbourhood of $g$; the data with $\varphi\in N$ lie in $\Fm_g$ (\cref{p8:lem:filter}(b)).
(c) If $a\notin\mathcal C$, some ball $\{\|z-a\|\le\varepsilon\}$ misses $\mathcal C$; its preimage under $h$ is in $\Fm_g$, as is the member on which $h\in\mathcal C$; the
intersection is empty, contradicting \cref{p8:lem:cheb}.
(d) Let $\varepsilon>0$ and $c(s)=c_i(\det(X-\rho(s)))$, continuous on $G_E$. By (At3) the set $\mathcal X$ of data with $|c(\varphi)-\iota c_i(P_w)|\le\varepsilon$ lies in $\Fm$;
$N=\{s:|c(s)-c(g)|\le\varepsilon\}$ is open (the closed ball of an ultrametric absolute value is open) and contains $g$. On $\{d\in\mathcal X:\varphi\in N\}\in\Fm_g$
(\cref{p8:lem:filter}(b)), $|\iota c_i(P_w)-c(g)|\le\max(|\iota c_i(P_w)-c(\varphi)|,|c(\varphi)-c(g)|)\le\varepsilon$.
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace Characteristic polynomials are determined]\label{p8:cor:unique}
If $\rho,\rho'\colon G_E\to\GL_n(\Qlbar)$ are attached to the same $P$, then $\det(X-\rho(g))=\det(X-\rho'(g))$ for every $g$, and $\rho\cong\rho'$.
\end{corollary}
\begin{proof}
By \cref{p8:lem:L}(d) both coefficients are limits of $\iota c_i(P_w)$ along $\Fm_g$; by (a) they are equal. In particular $\tr\rho=\tr\rho'$, and
\cref{p8:lem:nondeg} gives $\rho\cong\rho'$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace (K): killing polynomials]\label{p8:lem:K}
Let $K$ be a field of characteristic $0$, $M\in M_n(K)$ and $Q\in K[X]$ with $Q(M)=0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every eigenvalue of $M$ (in an algebraic closure) is a root of $Q$.
\item If $M^N=1$ for some $N\ge1$ (for instance if $M$ lies in a finite subgroup of $\GL_n(K)$), then $M$ is diagonalisable over $\overline K$, and $Q_{\rm red}(M)=0$
for $Q_{\rm red}=\prod_\alpha(X-\alpha)$, the product over the \emph{distinct} roots $\alpha$ of $Q$ in $\overline K$; more generally every polynomial vanishing at
all roots of $Q$ kills $M$.
\item Under (b), if every root of $Q$ satisfies $\alpha^e=1$, then $M^e=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $Mv=\alpha v$, $v\neq0$, then $0=Q(M)v=Q(\alpha)v$. (b) $X^N-1$ is separable in characteristic $0$ and kills $M$, so the minimal polynomial of $M$ has distinct
roots and $M$ is diagonalisable over $\overline K$; its eigenvalues are roots of $Q$ by (a), so a polynomial vanishing at all roots of $Q$ vanishes at every
eigenvalue and kills the diagonalisable $M$. (c) Apply (b) to $X^e-1$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace (H): one congruence]\label{p8:lem:H}
Let $M\in M_n(\Qlbar)$ have $\det(X-M)\in\Zlbar[X]$, $Q\in\Qlbar[X]$ monic of degree $n$ with every coefficient of $\det(X-M)-Q$ of absolute value $\le\frac12$,
and $u\in\Zlbar^\times$. Then $Q\in\Zlbar[X]$, $Q\equiv\det(X-M)$, and $u^nQ(u^{-1}X)\equiv\det(X-uM)$.
\end{lemma}
\begin{proof}
$|c_i(Q)|\le\max(|c_i(\det(X-M))|,\frac12)\le1$, and $\frac12<1$. The coefficient of $X^{n-j}$ in $\det(X-uM)$ is $u^j$ times that in $\det(X-M)$, and in $u^nQ(u^{-1}X)$ it is
$u^j$ times that in $Q$; their difference has the absolute value of the difference for $M$ and $Q$.
\end{proof}

\subsection{Consequences}\label{p8:subsec:consequences}

\begin{lemma}[\NumberTag{AUT}\enspace The Hecke polynomials at $w$ and $\bar w$]\label{p8:lem:heckedual}
Let $v=w\bar w$ be split, $y$ spherical at $v$ with $T_{w,i}y=\lambda_i(w)y$ and $T_{\bar w,i}y=\lambda_i(\bar w)y$ for $0\le i\le n$, $q=q_w=q_{\bar w}$. Then
$\lambda_{n-i}(w)=\lambda_n(w)\lambda_i(\bar w)$ for $0\le i\le n$. Consequently, with $c_k$ the coefficient of $X^k$,
\[
c_0(P_{y,w})\,c_{n-1}(P_{y,\bar w})=q^{n-1}\,c_1(P_{y,w}).
\]
\end{lemma}
\begin{proof}
Read everything in $\GL_n(E_w)$ through \eqref{p8:eq:split}, with $K=\GL_n(\cO_w)$. By \eqref{p8:eq:split} with $w,\bar w$ exchanged, the element with $\bar w$-component
$\mathrm{diag}(\varpi_{\bar w}1_i,1_{n-i})$ has $w$-component $h_i=\mathrm{diag}(\varpi^{-1}1_i,1_{n-i})$, $\varpi=\cc(\varpi_{\bar w})$ a uniformiser of $E_w$; so $T_{\bar w,i}$ is the
double coset $Kh_iK$, acting by $F\mapsto\sum_jF(\cdot\,g_j)$ for $Kh_iK=\bigsqcup_jg_jK$ (Part~III, Definition~\xlab{p3:def:heckeM}). The scalar matrix $z=\varpi1_n$ is central,
$KzK=zK$, so $T_{w,n}F=F(\cdot\,z)$, and $Kzh_iK=zKh_iK=\bigsqcup_jzg_jK$; the operator of $Kzh_iK$ is $F\mapsto\sum_jF(\cdot\,zg_j)=(T_{\bar w,i}F)(\cdot\,z)=T_{w,n}T_{\bar w,i}F$.
Now $zh_i=\mathrm{diag}(1_i,\varpi1_{n-i})$, which is conjugate by a permutation matrix in $K$ to $\mathrm{diag}(\varpi1_{n-i},1_i)$; so $Kzh_iK$ is the double coset of $T_{w,n-i}$, and
$T_{w,n-i}=T_{w,n}T_{\bar w,i}$ on functions right invariant under $K_{0,v}$. On $y$: $\lambda_{n-i}(w)=\lambda_n(w)\lambda_i(\bar w)$.
For the coefficients: $c_0(P_{y,w})=(-1)^nq^{n(n-1)/2}\lambda_n(w)$, $c_{n-1}(P_{y,\bar w})=-\lambda_1(\bar w)$ and $c_1(P_{y,w})=(-1)^{n-1}q^{(n-1)(n-2)/2}\lambda_{n-1}(w)$.
With $i=1$: $c_0(P_{y,w})c_{n-1}(P_{y,\bar w})=(-1)^{n+1}q^{n(n-1)/2}\lambda_{n-1}(w)$, and $q^{n-1}c_1(P_{y,w})=(-1)^{n-1}q^{(n-1)(n-2)/2+(n-1)}\lambda_{n-1}(w)$; the exponents
agree, $(n-1)(n-2)/2+(n-1)=n(n-1)/2$. (For $n=1$ both sides read $\lambda_1(w)\lambda_1(\bar w)=1$, the case $i=1$ with $\lambda_0=1$.)
\end{proof}

\begin{proposition}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace Polarisation]\label{p8:prop:polar}
Let $y$ be a Hecke eigenform on $I_n$ and $\rho$ attached to $P_y$. Then for all $g\in G_E$
\[
\tr\rho(g^{\cc})=\cyc(g)^{1-n}\,\tr\rho(g^{-1}),
\]
and $\rho^{\cc}\colon g\mapsto\rho(g^{\cc})$ is isomorphic to $\rho^\vee\otimes\cyc^{1-n}\colon g\mapsto\cyc(g)^{1-n}\,{}^t\rho(g)^{-1}$.
\end{proposition}
\begin{proof}
\emph{Step 1: $\rho^{\cc}$ is attached to $P^{\cc}=(P_{y,\bar w})_w$.} (At1) is clear; the span of $\rho^{\cc}(G_E)$ is that of $\rho(G_E)$, so (At2) holds. For (At3) let $\eta>0$ and
$\mathcal X\in\Fm$ the set of (At3) for $\rho$. By \cref{p8:lem:filter}(d), $\mathcal X^{\cc}\in\Fm$; for $(w,B,\varphi)\in\mathcal X^{\cc}$ the datum
$(\bar w,\cc B,\varphi^{\cc})$ lies in $\mathcal X$, i.e.\ the coefficients of $\det(X-\rho^{\cc}(\varphi))-\iota P_{y,\bar w}$ have absolute value $\le\eta$.

\emph{Step 2: the identity at Frobenius data.} Let $\mathcal Y$ be the set of data $(w,B,\varphi)$ such that $y$ is spherical at $w|_{\Ep}$ and an eigenvector of the $T_{w,i}$
and of the $T_{\bar w,i}$; it lies in $\Fm$ (\cref{p8:lem:filter}(c)). For $d\in\mathcal Y$, $w$ is split (remark after \cref{p8:def:datum}), $w\nmid\ell$, and
$\iota q_w=\cyc(\varphi)^{-1}$; by \cref{p8:lem:heckedual}, with $n$ the rank,
\[
\iota c_0(P_{y,w})\cdot\iota c_{n-1}(P_{y,\bar w})=\cyc(\varphi)^{1-n}\cdot\iota c_1(P_{y,w}).
\]

\emph{Step 3: limit.} Fix $g$. Along $\Fm_g$: $\iota c_0(P_{y,w})\to c_0(\rho(g))$ and $\iota c_1(P_{y,w})\to c_1(\rho(g))$ (\cref{p8:lem:L}(d) for $\rho$),
$\iota c_{n-1}(P_{y,\bar w})\to c_{n-1}(\rho^{\cc}(g))=c_{n-1}(\rho(g^{\cc}))$ (\cref{p8:lem:L}(d) for $\rho^{\cc}$ and Step 1), and $\cyc(\varphi)^{1-n}\to\cyc(g)^{1-n}$
(\cref{p8:lem:L}(b)). Here $c_k(M)$ is the coefficient of $X^k$ in $\det(X-M)$. By \cref{p8:lem:L}(a) and Step 2,
\[
c_0(\rho(g))\,c_{n-1}(\rho(g^{\cc}))=\cyc(g)^{1-n}\,c_1(\rho(g)).
\]
For an invertible $M$ with eigenvalues $\alpha_j$: $c_0(M)=(-1)^n\det M$, $c_{n-1}(M)=-\tr M$, and $c_1(M)=(-1)^{n-1}e_{n-1}(\alpha)=(-1)^{n-1}\det M\cdot\tr M^{-1}$.
So $(-1)^{n+1}\det\rho(g)\,\tr\rho(g^{\cc})=(-1)^{n-1}\cyc(g)^{1-n}\det\rho(g)\,\tr\rho(g^{-1})$; cancel $(-1)^{n-1}\det\rho(g)\ne0$.

\emph{Step 4: representations.} $\rho^\vee\otimes\cyc^{1-n}$ has trace $\cyc(g)^{1-n}\tr\rho(g^{-1})$, which is $\tr\rho^{\cc}(g)$ by Step 3.
$\rho$ is semisimple (\cref{p8:lem:nondeg}), hence so are $\rho^\vee$ and $\rho^\vee\otimes\cyc^{1-n}$; by \cref{p8:lem:nondeg} the latter satisfies (At2).
$\rho^{\cc}$ satisfies (At2) by Step 1. \Cref{p8:lem:nondeg} gives the isomorphism.
\end{proof}
\emph{Local clauses at conjugate places.} By the isomorphism of the proposition there is $P\in\GL_n(\Qlbar)$ with
$\rho(g^{\cc})=P\,\cyc(g)^{1-n}\,{}^t\rho(g)^{-1}P^{-1}$ for all $g$; $\rho$ is continuous by (At1); so finite type, the jumps $J_\sigma$ of \cref{p8:thm:main}(ii)(b) and the
polynomials killing inertia pass from $\cc B$ to $B$, with $s\mapsto\cc s^{-1}\cc$ (\cref{p8:ld:prop:conj}, with $a=1-n$).

\begin{lemma}[\NumberTag{GAL}\enspace Tame characters and reciprocity]\label{p8:lem:tamedict}
Let $w$ be a finite place of $E$ (above $\ell$ or not), $F=E_w$, $q=q_w$, $s$ in the inertia group of $G_F$ (read through a place $B$ above $w$), and $u\in\cO_F^\times$ with
$\Art_w(u)$ equal to the image of $s$ in $G_F^{\rm ab}$. If $s$ has tame exponent $a$ at some level $f_0$, then for every character $\chi$ of $k_w^\times$ with name
$x(\chi)$, $T_w(x(\chi))^a=\chi(\bar u)$, $\bar u$ the residue of $u$.
\end{lemma}
\begin{proof}
For $f\ge1$, $Q_f=q^f-1$ and $z\in\overline F$ with $z^{Q_f}$ a uniformiser of $F$ put $\omega_f(s)=(s z/z)\bmod w$; $sz/z$ is a $Q_f$-th root of unity ($s$ fixes $z^{Q_f}$), so
$\omega_f(s)\in k_f^\times$, $k_f$ the field with $q^f$ elements. It does not depend on $z$ or the uniformiser: two choices of $z$ differ by a factor $\eta$ with
$\eta^{Q_f}$ a unit, and $\eta$ lies in an unramified extension of $F$, so $s\eta=\eta$. By definition (Part~VII, \S\xlab{subsec:p7g-conv}), $s$ has tame exponent $a$
at level $f$ iff $T_w(\omega_f(s))=e^{2\pi ia/Q_f}$.
\emph{(i) $\omega_1(s)=\bar u$.} Put $\pi_F=-\varpi$ and $e(X)=X^q+\pi_FX$, a Lubin--Tate polynomial for $\pi_F$ \cite[Ch.~V, \S2, p.~328]{Neukirch1999}, and $\mathcal F$ the
Lubin--Tate module with $[\pi_F]_{\mathcal F}=e$ \cite[Ch.~V, (4.6), p.~344]{Neukirch1999}. Its $\pi_F$-division points are the roots of $e$; for a non-zero one $\lambda$,
$\lambda^{q-1}=-\pi_F=\varpi$, so we may take $z=\lambda$. By \cite[Ch.~V, (5.5) Thm., p.~349]{Neukirch1999} with $a=u^{-1}$, $(u^{-1},L_1|F)\lambda=[u]_{\mathcal F}(\lambda)$,
$L_1=F(\mathcal F(1))\subseteq F^{\rm ab}$; the left side is $s(\lambda)$, as $s$ and $\Art_w(u)=(u^{-1},F^{\rm ab}|F)$ agree on $F^{\rm ab}$ (Part~VII, \S\xlab{subsec:p7g-conv}).
Let $\zeta\in\cO_F$ be the root of unity of order dividing $q-1$ with $\zeta\equiv u$. The series $\zeta X$ is $\equiv\zeta X$ modulo degree $2$ and commutes with $e$
($\zeta^q=\zeta$), so $[\zeta]_{\mathcal F}=\zeta X$ by the uniqueness in \cite[Ch.~V, (2.2), pp.~328--329]{Neukirch1999}. Writing $u=\zeta+\pi_Fb$,
$[u]_{\mathcal F}(\lambda)=[\zeta]_{\mathcal F}(\lambda)+_{\mathcal F}[b]_{\mathcal F}([\pi_F]_{\mathcal F}(\lambda))=\zeta\lambda$. So $s\lambda/\lambda=\zeta$ and $\omega_1(s)=\bar u$.
\emph{(ii) Levels.} For $z$ with $z^{Q_{f_0}}=\varpi$, $z_1=z^{Q_{f_0}/Q_1}$ has $z_1^{Q_1}=\varpi$ and $sz_1/z_1=(sz/z)^{Q_{f_0}/Q_1}$, so
$\omega_1(s)=\omega_{f_0}(s)^{Q_{f_0}/Q_1}$.
\emph{(iii)} Write $T_w(x)=e^{2\pi ij(x)/Q_1}$ for $x\in k_w^\times$; by definition of the name, $\chi(y')=T_w(y')^{j(x(\chi))}$ for $y'\in k_w^\times$. Then
$\chi(\bar u)=T_w(\omega_1(s))^{j(x(\chi))}=T_w(\omega_{f_0}(s))^{j(x(\chi))Q_{f_0}/Q_1}=e^{2\pi ia\,j(x(\chi))/Q_1}=T_w(x(\chi))^a$.
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace Level places, consequences]\label{p8:cor:labels}
In \cref{p8:thm:levels}(a), let $B$ lie above $w$ and put $Q_0=q_w^{d!}-1$. If $w\nmid\ell$: (a)--(c). If $w\mid\ell$: (d).
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rho(I_B)$ is finite of order prime to $p$, and $\rho$ is trivial on the wild inertia group $P_B$;
\item for $s\in I_B$ of tame exponent $a$ at level $d!$, $\rho(s)$ is diagonalisable, every eigenvalue of $\rho(s)$ is some $\iota T_w(\xi)^a$, $\xi$ a root of $C$, and
$\rho(s)$ is killed by every polynomial vanishing at all these numbers, in particular by $\prod(X-\iota T_w(\xi)^a)$ over the \emph{distinct} roots;
\item $\rho(I_{\cc B})$ is finite.
\item[\textup{(d)}] for every local datum at $B$ and every $s\in I_B$ of tame exponent $a$ at level $d!$, every polynomial vanishing at all $\iota T_w(\xi)^a$, $\xi$ a root of
$C$, kills $(s,0)$; in particular $X^{Q_0}-1$ kills $(s,0)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a), (b). $\rho$ is trivial on $I_B\cap N$; $I_B$ is compact and $I_B\cap N$ contains an open subgroup of $I_B$ (profinite groups have a basis of open subgroups at $1$),
which has finite index; so $\rho(I_B)$ is finite. For $s\in I_B$ of tame exponent $a$ at level $d!$ (every $s$ has one), $P_{C,s}(\rho(s))=0$; $\rho(s)$ has finite order, so
\cref{p8:lem:K}(a), (b) give (b). Each root $\xi$ of $C$ lies in the field with $q_w^{d!}$ elements, and $T_w$ is a character of $\overline k_w^\times$, so $(\iota T_w(\xi)^a)^{Q_0}=1$;
by \cref{p8:lem:K}(c), $\rho(s)^{Q_0}=1$. So every element of the finite group $\rho(I_B)$ has order dividing $Q_0$, which is prime to $p$; by Cauchy's theorem $p$ does not divide
$\#\rho(I_B)$. $P_B$ is a pro-$p$ group, so $\rho(P_B)$, a finite quotient of it, is a $p$-group, of order dividing $\#\rho(I_B)$; so it is trivial.
(c) By \cref{p8:prop:polar}, $\rho(\cc s\cc)=P\bigl(\cyc(s)^{1-n}\,{}^t\rho(s)^{-1}\bigr)P^{-1}$ for a fixed $P\in\GL_n(\Qlbar)$ and all $s$; for $s\in I_B$, $\cyc(s)=1$ ($w\nmid\ell$), and
$I_{\cc B}=\cc I_B\cc$. So $\rho(I_{\cc B})$ is a conjugate of $\{{}^t\rho(s)^{-1}:s\in I_B\}$, finite.

(d) Let $(e,j)$ be a local datum at $B$, $s\in I_B$ of tame exponent $a$ at level $d!$, $V=\Qlbar^n$ with $D_B$ acting through $\rho$, $M=\Bmax\otimes_{\Z_\ell}V$,
and $P=P_{C,s}$. As $s\in I_B$, $(s,0)$ is a Weil pair (the parenthesis in the definition of Weil pairs above; \cref{p8:sd4:sec:local}, ``Residue
fields''). By \cref{p8:thm:levels}(a), $\rho$ is potentially crystalline at $(B,e,j)$ and $P$ kills $(s,0)$: with $\beta=\beta_{s,0}$, $P(\beta)=0$.
\emph{Step 1: $\beta^N=1$ for some $N\ge1$.} Let $e_1,\dots,e_n$ be the standard basis of $V$. As $\Dpcris(V)$ spans $M$ over $\Bmax$, each $1\otimes e_l$ is a
$\Bmax$-linear combination of finitely many elements of $\Dpcris(V)$; each of these finitely many elements is fixed by an open subgroup of $D_B$, so all of them are
fixed by one open subgroup $H$ (a finite intersection). $H$ has finite index $k$ in the compact group $D_B$, so two of the cosets $s^0H,s^1H,\dots,s^kH$ coincide,
$s^iH=s^{i'}H$ with $i>i'$, and $s^N\in H$ for $N=i-i'\ge1$. By \cref{p8:ld:lem:func}(i), $(s^N,0)$ is a Weil pair and
$\beta_{s^N,0}=\beta^N$. For an element $x$ of $\Dpcris(V)$ fixed by $H$, $\beta_{s^N,0}(x)=s^N\otimes\rho(s^N)(x)=x$ (for $m=0$, $\phi^0s\otimes\rho(s)$ is the
diagonal action of $s$). By $\Bmax$-linearity $\beta^N(1\otimes e_l)=1\otimes e_l$ for all $l$. $\beta^N$ commutes with the operators $1\otimes c$, $c\in\Qlbar$
(loc.\ cit.\ (ii)), so $\beta^N(1\otimes ce_l)=(1\otimes c)\beta^N(1\otimes e_l)=1\otimes ce_l$; the elements $1\otimes x$, $x\in V$, span $M$ over
$\Bmax$, so $\beta^N=1$.
\emph{Step 2: evaluation.} The map $c\mapsto1\otimes c$ is a ring homomorphism from $\Qlbar$ to the $\Bmax$-linear endomorphisms of $M$, and its image commutes with
$\beta$ (loc.\ cit.\ (ii)); so $\mathrm{ev}\colon\Qlbar[X]\to\mathrm{End}_{\Bmax}(M)$, $\sum_kq_kX^k\mapsto\sum_k(1\otimes q_k)\beta^k$, is a ring
homomorphism, and $\mathrm{ev}(Q)=Q(\beta)$ is the operator in the definition of ``kills''. We have $\mathrm{ev}(P)=0$ and, by Step~1, $\mathrm{ev}(X^N-1)=0$. Let
$D$ be the monic greatest common divisor of $P$ and $X^N-1$ in $\Qlbar[X]$; $D=AP+A'(X^N-1)$ for some $A,A'\in\Qlbar[X]$, so $\mathrm{ev}(D)=0$. In characteristic
$0$ the polynomial $X^N-1$ has $N$ distinct roots (it is prime to its derivative $NX^{N-1}$), so its divisor $D$ is $\prod_{\alpha\in R}(X-\alpha)$ for a set $R$ of
distinct numbers, each a root of $P$ (as $D\mid P$). Let $Q\in\Qlbar[X]$ vanish at every root of $P$. Then $X-\alpha$ divides $Q$ for every $\alpha\in R$, and these
factors are pairwise coprime, so $Q=DD'$ with $D'\in\Qlbar[X]$, and $\mathrm{ev}(Q)=\mathrm{ev}(D')\,\mathrm{ev}(D)=0$. As $\rho$ is potentially crystalline at
$(B,e,j)$, $Q$ kills $(s,0)$. The roots of $P=P_{C,s}$ are the numbers $\iota T_w(\xi)^a$, $\xi$ a root of $C$. Finally each root $\xi$ of $C$ lies in the field with
$q_w^{d!}$ elements, so $\xi^{Q_0}=1$, and $T_w$ is a character, so $(\iota T_w(\xi)^a)^{Q_0}=1$: $X^{Q_0}-1$ vanishes at all of them and kills $(s,0)$.
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace Diamond operators]\label{p8:cor:diamond}
Let $w\nmid\ell$ be split, and suppose $\GL_n(\cO_w)$ acts on $y$ through $k\mapsto\chi(\det\bar k)$, $\chi$ a character of $k_w^\times$. Then for every
$u\in\cO_w^\times$ and $s\in I_B$ whose image in $G_{E_w}^{\rm ab}$ is $\Art_w(u)$, $\rho(s)=\iota\chi(\bar u)\cdot1$, the scalar by which
$\langle u\rangle=\mathrm{diag}(u,1,\dots,1)$ acts on $y$; in particular $\iota^{-1}\tr((\rho(s)-1)M)\,y=\iota^{-1}\tr(M)\,(\langle u\rangle-1)y$ for every matrix $M$.
\end{corollary}
\begin{proof}
$y$ has parahoric type $(\emptyset;\chi^n)$ ($d=0$, $s=1$, $t_1=n$; the parahoric subgroup is $\GL_n(\cO_w)$), label $C=(X-x(\chi))^n$. Let $a$ be a tame exponent of $s$ at level $0!=1$.
By \cref{p8:thm:levels}(a) and \cref{p8:cor:labels}(b) (the only distinct root is $x(\chi)$), $\rho(s)$ is killed by $X-\iota T_w(x(\chi))^a$, i.e.\ is the scalar $\iota T_w(x(\chi))^a$,
which is $\iota\chi(\bar u)$ by \cref{p8:lem:tamedict}. And $\langle u\rangle\in\GL_n(\cO_w)$ acts by $\chi(\det\langle u\rangle)=\chi(\bar u)$.
Subtracting the identity and taking the trace against $M$ gives the stated trace identity. This proves the diamond-operator clause used in Part~VII, Proposition~\xlab{prop:p7g-iwahori}(c).
\end{proof}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Spf}{\operatorname{Spf}}
\providecommand{\rk}{\operatorname{rk}}
\newcommand{\Gp}{\mathrm{G}}
\newcommand{\Gplus}{\mathrm{G}^{+}}
\newcommand{\Kl}{K(\mathfrak N)}
\newcommand{\Mw}{\mathcal M_{w}}
\providecommand{\cA}{\mathcal A}
\newcommand{\OEw}{\cO_{E,(w)}}
\newcommand{\Zw}{\mathcal Z_{w}}
\newcommand{\Base}{\mathbf R}

\section{The seed geometry on standard objects: setting, the integral model, covers, uniformisation, tangent maps}\label{p8:mod:sec}

\cref{p8:mod:sec:setting} fixes the standard objects in this section. Properties I1--I4 are treated in \S\S\ref{p8:mod:sec:I1}--\ref{p8:mod:sec:I4}. Theorem~I1 is proved at the safe places satisfying (Neat$_w$); in the seed (Neat$_w$) holds at every safe place not above the auxiliary prime $\ell_1$, and the model and the local clauses of the Galois-representation statement are used only at those places (\cref{p8:mod:rem:neat}; a departure from the formal proof).

\subsection*{Base items}\label{p8:mod:base}
The following classical facts are used. Each is cited to an opened source by item number and printed page, or proved here in a few lines from
such items. A \emph{recorded dependency} (class~C) is a result cited from a source whose own proof uses further steps not re-proved here;
it is named, not marked.
\begin{enumerate}[label=(B\arabic*)]
\item\label{p8:mod:B-ST} \emph{Serre--Tate.} Let $R$ be a ring in which $p$ is nilpotent, $I\subset R$ a nilpotent ideal and $R_0=R/I$. Then
$A\mapsto(A\otimes R_0,A[p^\infty],\text{natural isomorphism})$ is an equivalence from abelian schemes over $R$ to triples consisting of an
abelian scheme $A_0$ over $R_0$, a Barsotti--Tate group $G$ over $R$ and an isomorphism $G\otimes R_0\simeq A_0[p^\infty]$
\cite[Thm.~1.2.1, p.~143, with proof]{KatzSTlocal}. We use it for the Artinian local rings of the proof of \cref{p8:mod:prop:smooth}.
Endomorphisms and the homomorphism $\lambda\colon A\to A^\vee$ deform as morphisms (full faithfulness, applied to $A$ and to $A^\vee$). A lift
$\lambda$ over such $R$ of a polarisation $\lambda_0$ is a polarisation: $\lambda^\vee$ also lifts $\lambda_0^\vee=\lambda_0$, so $\lambda=\lambda^\vee$
by the uniqueness of lifts, and the condition of \cite[Prop.~1.3.2.15(1), Def.~1.3.2.16, pp.~27--28]{Lan2008thesis} concerns geometric points
only, of which $\Spec R$ has one up to equivalence.
Katz's proof of essential surjectivity (p.~144) starts from an abelian scheme over $R$ lifting $A_0$ (``because $R$ is a nilpotent
thickening of $R_0$''), for which no proof or reference is given there. For the rings used here ($R$ Artinian local with residue field
$\bar k$, and $A_0$ over $R_0$ a deformation of an abelian variety over $\bar k$) such a lift exists: $R\to R_0$ is a composite of small
surjections \cite[Def.~2.2.1.1, p.~50; Rem.~2.2.1.2, p.~51]{Lan2008thesis}, and along each of them deformations of an abelian variety lift
\cite[Prop.~2.2.4.1, p.~54, with proof pp.~54--55]{Lan2008thesis} (the deformation functor of an abelian variety is formally smooth).
Lan states this for a residue field $k$ which is finite (or of characteristic~$0$) and $\Lambda=W(k)$ (\S2.2.1, p.~50); the proof printed there
uses of $k$ only that it is a field: the obstruction to lifting lies in $H^2(A_0,\mathrm{Der}_{A_0/k})\otimes_kI$ (by Prop.~2.1.2.2 and
Prop.~2.2.2.3 there; for the results of \S2.2.2 Lan notes on p.~51 that they hold for arbitrary $k$ and $\Lambda$, Prop.~2.2.2.9 excepted), and
it is shown to vanish by computing the obstruction for $A\times A$ in two ways (through the projections and through the group law) with the
Künneth formula over the field $k$. We use it with $k=\bar k$ and $\Lambda=W(\bar k)$.
\emph{Compatibility with duality.} For an isogeny $\lambda\colon X\to Y$ of abelian schemes over any base $S$ whose duals exist there is a
canonical isomorphism $\nu_\lambda\colon\ker(\lambda^\vee)\simeq\ker(\lambda)^{D}$ (Cartier dual), functorial in $\lambda$ for commutative
squares \cite[Cor.~1.3(ii), p.~70, with proof pp.~70--71; Thm.~1.1, p.~67, with proof pp.~67--69]{Oda1969}.
The proof of Thm.~1.1 there uses one general fact, cited from FGA, exposé~190: that $\ker[\mathrm{Pic}(Y)\to\mathrm{Pic}(X)]$ is the set of
classes of descent data on $\cO_X$ relative to $\lambda$. This is fpqc descent: $\lambda$ is finite, flat and surjective
\cite[Lemma~1.3.1.11, p.~25]{Lan2008thesis} (recorded dependency: Lan's proof reduces this to EGA~IV, (11.3.10) and (15.4.2), not
re-proved here), so the preimage of an affine open is affine and $\{\lambda\}$ is an fpqc covering
\cite[Tag~022B, Def.~34.9.1]{Stacks}; quasi-coherent modules and their morphisms descend along it \cite[Tag~023T, Prop.~35.5.2]{Stacks}
(recorded dependency: the check that the canonical descent datum of the glued module is the given one is omitted there as routine), and a
quasi-coherent module whose pullback is invertible is finite locally free \cite[Tag~05B2, Lemma~35.7.6]{Stacks}, of rank one (its rank at a
point equals the rank of the pullback at a point above it).
Applied to $\lambda=[p^m]_A$ (an isogeny, loc.\ cit.) over the Artinian bases of the proof of \cref{p8:mod:prop:smooth}, together with
$[p^m]_A^\vee=[p^m]_{A^\vee}$ (next paragraph), it gives $A^\vee[p^m]\simeq A[p^m]^D$, functorial in $A$ (the reference to Weil and Lang in
Oda's proof, for an isogeny $\lambda'$ with $\lambda'\lambda=m_X$, is not needed here: $\lambda'=\mathrm{id}$).
\emph{$[n]_A^\vee=[n]_{A^\vee}$ over an Artinian local ring $R$ with residue field $\bar k$.} Over $\bar k$ (write $A_0$ here for the closed fibre $A\otimes_R\bar k$): $[n]^\vee$ is the pull-back of line
bundles \cite[Def.~1.3.2.9, p.~27]{Lan2008thesis}, and the group law of $A_0^\vee(\bar k)$ is the tensor product. Every
$\xi\in A_0^\vee(\bar k)$ is the class of $\mathcal P_\xi\simeq\mathcal P_\xi\otimes\mathcal P_0^{-1}$, $\mathcal P$ the Poincaré bundle on
$A_0\times A_0^\vee$ ($\mathcal P_0$ trivial), so $\phi_{\mathcal P_\xi}=0$ by \cite[\S8, (vi), p.~75, with proof pp.~75--76]{Mumford1970AV}
($A_0^\vee$ being a variety), hence $[n]^*\mathcal P_\xi\simeq\mathcal P_\xi^{\otimes n}$ (\S8, (iii), p.~75, from (ii) there). So $[n]^\vee$ and
$[n]_{A_0^\vee}$ agree on the $\bar k$-points of the reduced $\bar k$-scheme of finite type $A_0^\vee$, hence are equal ($A_0^\vee$ is separated). Over $R$, the
homomorphism $\delta=[n]^\vee-[n]_{A^\vee}$ of the abelian scheme $A^\vee$ is zero on the closed fibre; by rigidity
(\ref{p8:mod:B-sch}(i), $\Spec R$ being connected) $\delta$ factors through a section, which is the unit section as $\delta$ is a
homomorphism; so $\delta=0$.
Moreover the second diagram of \cite[Cor.~1.3(ii), p.~70]{Oda1969} (proof: Lemma~1.4, p.~71, with proof pp.~71--72, and p.~73)
gives $D(\nu_\lambda)\circ\mathrm{can}=-\nu_{\lambda^\vee}\circ k_X$ on $\ker\lambda$, $k_X\colon X\to X^{\vee\vee}$ the canonical
isomorphism. Oda's proof uses from \cite[\S1, p.~293]{Mumford1966equations} only the commutator pairing, which Mumford defines
over an algebraically closed field for ample $L$ of separable type and closed points; we use it in the following form, which is all
that Oda's argument needs (base a field $\bar k$, test schemes $T$ affine over $\bar k$). For an abelian variety $Z$ over $\bar k$,
$\Gamma(Z_T,\cO)=\Gamma(T,\cO_T)$ by flat base change \cite[Tag~02KH, Lemma~30.5.2]{Stacks}, as $\Gamma(Z,\cO_Z)=\bar k$; so for $L$
invertible on $Z_T$ the pairs $(z,\varphi)$, $z\in Z(T)$, $\varphi\colon L\xrightarrow{\sim}T_z^*L$, with
$(y,\psi)(x,\varphi)=(x+y,T_x^*\psi\circ\varphi)$, form a group, a central extension of a subgroup of $Z(T)$ by $\Gamma(T,\cO_T)^*$. For
$a,b$ with lifts $\tilde a,\tilde b$ the commutator $e^L(a,b)=\tilde a\tilde b\tilde a^{-1}\tilde b^{-1}\in\Gamma(T,\cO_T)^*$ does not
depend on the lifts, satisfies $e^L(b,a)=e^L(a,b)^{-1}$, commutes with base change in $T$, and is transported by isomorphisms of abelian
schemes: $e^{\sigma^*L}(a,b)=e^L(\sigma a,\sigma b)$. The lifts used by Oda exist: for $L=(\lambda\times1)^*P_Y$ and $x\in\ker\lambda(T)$,
$T^*_{(x,0)}L=L$; for $\nu\in\ker\lambda^\vee(T)$, $T^*_{(0,\nu)}L\simeq L\otimes\mathrm{pr}_X^*\lambda^*P_\nu\simeq L$, since the
group law of $Y^\vee$ is the tensor product of rigidified bundles and $\lambda^\vee(\nu)=0$. (Oda's ``see-saw'' step on p.~73,
$(1\times\lambda^\vee)^*P_X\simeq(\lambda\times1)^*P_Y$, is the universal property of the rigidified Poincaré bundle.)
Consequence used in step~(c) of the proof of \cref{p8:mod:prop:smooth}: if $\lambda_0\colon A_0\to A_0^\vee$ is symmetric and
$\ell_0=\nu_{[p^m]}\circ\lambda_0|_{A_0[p^m]}$, then $\ell_0^D\circ\mathrm{can}=-\ell_0$: apply the diagram to $\lambda=[p^m]$, then
functoriality to the square with vertical maps $\lambda_0$, then $\lambda_0^\vee k_{A_0}=\lambda_0$.
\item\label{p8:mod:B-BT} \emph{Deformations of one-dimensional Barsotti--Tate $\cO$-modules} (recorded dependency, class~C). Let $\cO$ be the ring
of integers of a non-archimedean local field $K$. A Barsotti--Tate $\cO$-module is a Barsotti--Tate group with an action of $\cO$ whose induced action
on the Lie algebra is the one through the structure morphism (strict action) \cite[p.~28]{HarrisTaylor1999pre}. Over $\bar k$ every one-dimensional
Barsotti--Tate $\cO$-module is $H_0=\Sigma_{K,g}\times(K/\cO)^h$ with $\Sigma_{K,g}$ formal of height $g$, and the functor sending an Artinian local
$\cO$-algebra $A$ with residue field $\bar k$ to the isomorphism classes of pairs $(H,j)$, $H$ a Barsotti--Tate $\cO$-module over $A$ and $j$ an
isomorphism of $H_0$ with its closed fibre, is pro-represented by $\mathrm{Hom}(TH_0,\widetilde\Sigma_{K,g})\cong\Spf\widehat{\cO}^{\mathrm{nr}}_K[[T_2,\dots,T_{g+h}]]$
(for $h=0$ by $R_{K,g}\cong\widehat{\cO}^{\mathrm{nr}}_K[[T_2,\dots,T_g]]$) \cite[pp.~32--33]{HarrisTaylor1999pre} (notation $g$, $h$ of that source).
This rests on Harris--Taylor's use of \cite[Prop.~4.2, p.~604; Prop.~4.5, p.~608]{Drinfeld1974}, which are stated for Drinfeld's divisible
$\cO$-modules (\S4, subsection V), p.~607, there), and of \cite[Ch.~II, (4.16)]{Messing1972}; the passage between Barsotti--Tate $\cO$-modules and
Drinfeld's divisible $\cO$-modules is used there without proof and is not re-proved here. Its pieces are in \cite{Messing1972}: Ch.~II, (4.5), p.~62
(for $p$ locally nilpotent, Barsotti--Tate groups with radicial $G(1)$ are the formal Lie groups on which $p$ is an epimorphism with $G(1)$ finite
locally free); Ch.~I, (3.7), pp.~20--21 (ind-étale Barsotti--Tate groups are the $p$-adic sheaves); Ch.~II, (4.16), p.~75, and the paragraph after
it, p.~76 (connected--étale sequence over a base on which $p$ is nilpotent).
\item\label{p8:mod:B-SS} \emph{Semistable reduction.} Let $S$ be a connected noetherian regular scheme of dimension $1$ with function field $K$, and
$A_K$ an abelian variety over $K$. There is a finite Galois extension $K'/K$ such that $A_{K'}$ has semistable reduction on the normalisation $S'$ of
$S$ in $K'$ \cite[Exp.~IX, Thm.~3.6, p.~351; proof pp.~352ff.]{SGA7I}; by Def.~3.4, p.~349, and Prop.~3.2(i), p.~347, there, this means that
for every $s'\in S'$ the neutral component of the fibre at $s'$ of the Néron model of $A_{K'}$ is an extension of an abelian variety by a torus.
The Néron model of an abelian variety over the fraction field of a discrete valuation ring exists \cite[\S1.3, Cor.~2, p.~16]{BLR1990} (proved
in Ch.~3--6 there).
\item\label{p8:mod:B-ext} \emph{Néron models.} Let $S$ be a Dedekind scheme with field of rational functions $K$. (a) A Néron model of a smooth
separated $K$-scheme $X_K$ of finite type is a smooth separated $S$-model of finite type such that for every smooth $S$-scheme $Y$ every
$K$-morphism $Y_K\to X_K$ extends uniquely to an $S$-morphism $Y\to X$ \cite[\S1.2, Def.~1, p.~12]{BLR1990}. (b) An abelian scheme over $S$ is
the Néron model of its generic fibre \cite[\S1.2, Prop.~8, p.~15, with proof]{BLR1990}. (c) If $S$ is the spectrum of a \emph{complete}
discrete valuation ring $V$ with residue field $k$ and the neutral component $\mathcal N_k^0$ of the special fibre of the Néron model
$\mathcal N$ of an abelian variety $A_K$ is an abelian variety, then $\mathcal N$ is an abelian scheme.
This is \cite[\S7.4, Thm.~5, (a)$\Rightarrow$(b), p.~183]{BLR1990}, whose proof takes the properness of the identity component from
EGA~IV$_3$, 15.7.10; we argue instead as follows. $\mathcal N_k^0$ is a closed subgroup scheme of $\mathcal N_k$, geometrically irreducible,
and the connected component of the unit \cite[Tag~0B7R, Prop.~39.7.11]{Stacks}; $\mathcal N_k$ being noetherian, it is also open. The pair
$(V,\mathfrak m_V)$ is henselian \cite[Tag~0ALJ, Lemma~15.11.4]{Stacks}, and $\mathcal N$ is separated of finite type over $V$; so there is an
open and closed subscheme $W\subset\mathcal N$, proper over $V$, with $W_k=\mathcal N_k^0$ \cite[Tag~0CT9, Lemma~37.53.9]{Stacks}. $W_K$ is
non-empty: on an affine open $\Spec B\subset W$ meeting $W_k$, $B\ne0$ is flat over $V$, so a uniformiser $\pi$ is a nonzerodivisor on $B$
and $B[1/\pi]\neq0$. As $W_K$ is open and closed in the connected $A_K$, $W_K=A_K$. The multiplication of $\mathcal N$ maps $W\times_VW$ into $W$:
its generic fibre $A_K\times A_K$ goes to $A_K=W_K$, its special fibre $\mathcal N_k^0\times\mathcal N_k^0$ to the subgroup $\mathcal N_k^0=W_k$;
as $W$ is open, $W\times_VW\to\mathcal N$ factors through $W$. Likewise for the inverse and the unit section. So $W$ is a group scheme, smooth
(open in $\mathcal N$) and proper over $V$ with geometrically connected fibres $A_K$ and $\mathcal N_k^0$, i.e.\ an abelian scheme
\cite[Def.~1.3.1.1, p.~24]{Lan2008thesis}. By (b) $W$ is the Néron model of $A_K$, so the inclusion $W\to\mathcal N$, which extends the
identity of $A_K$, is an isomorphism (both composites with the extension $\mathcal N\to W$ of the identity extend the identity, hence are the
identity by uniqueness in (a)). So $\mathcal N=W$ is an abelian scheme. (For extension of homomorphisms
between semi-abelian schemes over normal bases see \cite[Ch.~I, Prop.~2.7, pp.~9--11]{FaltingsChai1990}; it is not used.)
\item\label{p8:mod:B-pol} \emph{Polarisations over a normal base.} If $S$ is a noetherian, normal, irreducible scheme, $A/S$ an abelian scheme and
$h\colon A\to A^\vee$ a homomorphism which is a polarisation on the generic fibre, then $h$ is a polarisation: this is part~(b) of the proof of
\cite[Ch.~I, Thm.~1.9, p.~6]{FaltingsChai1990} ($\mathcal L=(\mathrm{id},h)^*\mathcal P$ has $\lambda(\mathcal L)=2h$; Riemann--Roch and
semicontinuity give $H^p(A_s,\mathcal L_s)=0$ for $p>0$ and $h^0(A_s,\mathcal L_s)>0$, whence $\mathcal L_s$ is ample for every $s$).
That argument uses only that $S$ is noetherian, normal and irreducible (the reduction to finite type over $\mathbb Z$ made earlier in that
proof is not used in part~(b)). Polarisations there \cite[Ch.~I, Def.~1.6, p.~4]{FaltingsChai1990} are the homomorphisms which on every
geometric fibre are $\lambda(\mathcal L_s)$ with $\mathcal L_s$ ample; for symmetric homomorphisms this is
\cite[Prop.~1.3.2.15(1), Def.~1.3.2.16]{Lan2008thesis}. We use it for $S=\Spec V$, $V$ a discrete valuation ring.
\item\label{p8:mod:B-sch} \emph{Scheme theory.}
(a) If a finite group $G$ acts on a scheme $X$ such that every orbit lies in an affine open, the quotient $X/G$ exists \cite[Exp.~V, Prop.~1.8]{SGA1recomp},
and $X\to X/G$ is integral and surjective (Prop.~1.3 with Prop.~1.1(i),(ii)); if $X$ is of finite type over a locally noetherian $Z$, then $X$ is
finite over $X/G$ and $X/G$ is of finite type over $Z$ (Cor.~1.5; there the separatedness of the quotient is argued with ``lemme à dégager''
followed by an argument);
if moreover, in this situation ($X/G$ then locally noetherian and $X$ finite over it), the inertia groups are trivial, $X\to X/G$ is étale (Cor.~2.3, under the hypotheses of Prop.~2.2) and $X$ is a principal covering of $X/G$ with group
$G$ (Prop.~2.6, Def.~2.8). \emph{Quasi-projective} and \emph{projective} are meant in the sense of \cite[Tag~01VW, Def.~29.41.1; Tag~01W8,
Def.~29.44.1]{Stacks} (of finite type with a relatively ample invertible sheaf; isomorphic to a closed subscheme of some $\mathbf P(\mathcal E)$,
$\mathcal E$ quasi-coherent of finite type). Let $S$ be a noetherian affine scheme, e.g.\ $\Spec\OEw$. A scheme $X$ quasi-projective over $S$
carries an ample invertible sheaf \cite[Tag~01VK, Lemma~29.38.5]{Stacks}, so every finite set of points of $X$ lies in an affine open
\cite[Tag~01ZY, Lemma~28.30.5]{Stacks}. A scheme finite over a quasi-projective $S$-scheme is quasi-projective over $S$: finite morphisms are
projective, projective ones are quasi-projective, and a composite of quasi-projective morphisms over a quasi-compact base is quasi-projective
\cite[Tag~0B3I, Lemma~29.45.16; Tag~07RL, Lemma~29.44.10; Tag~0C4M, Lemma~29.41.3]{Stacks}. If $X$ is quasi-projective over $S$ and the
inertia groups are trivial, then $Y:=X/G$ is quasi-projective over $S$: $X\to Y$ is finite, étale and surjective, hence finite locally free
($Y$ is locally noetherian) \cite[Tag~02KB, Lemma~29.49.2]{Stacks}, so $Y$ has an ample invertible sheaf \cite[Tag~0BD4, Prop.~31.18.9]{Stacks};
$Y$ is of finite type over $S$ (Cor.~1.5), and an ample sheaf on $Y$ is relatively ample over the affine $S$ (Tag~01VK).
(b) Smoothness from the completed local ring: a morphism locally of finite type is smooth at $x$ iff it is flat at $x$ and its fibre is smooth at
$x$ \cite[Exp.~II, Thm.~2.1]{SGA1recomp}; a scheme of finite type over a field $k$ is smooth over $k$ at a point $x$ with $k(x)$ finite separable
over $k$ iff $\cO_x$ is regular (Exp.~II, Cor.~5.3), and smoothness at $x$ may be tested after a perfect extension of $k$ (Exp.~II, Thm.~5.5(iv)).
The step from the completed local ring is written in the proof of \cref{p8:mod:prop:smooth}. It uses two commutative-algebra facts: the
completion of a noetherian local ring is faithfully flat over it \cite[Tag~00MC, Lemma~10.97.3]{Stacks}, and a noetherian local ring is regular
iff its completion is \cite[Tag~07NY, Lemma~15.44.4]{Stacks}.
(c) Valuative criterion. Let $f\colon X\to S$ be separated and of finite type, $S$ locally noetherian. Suppose that for every complete discrete
valuation ring $V$ with algebraically closed residue field and fraction field $F$, and every commutative square formed by $\Spec F\to X$ and
$\Spec V\to S$, there are a finite separable extension $F'/F$ and a morphism $\Spec V'\to X$ compatible with the square, $V'$ the integral
closure of $V$ in $F'$. Then $f$ is proper. Moreover such a $V'$ is again a complete discrete valuation ring, with the same residue field.
\emph{Proof.} $V'$: it is finite over $V$, noetherian of dimension~$1$ and normal \cite[Tag~09E8, Rem.~15.113.6]{Stacks}; being finite over the
complete noetherian local $V$ and a domain, it is a complete noetherian local ring \cite[Tag~0325, Lemma~10.160.2]{Stacks}; so it is a
discrete valuation ring \cite[Tag~00PD, Lemma~10.119.7]{Stacks}, and its residue field is finite over the algebraically closed residue field
of $V$, hence equal to it. Next, every discrete valuation ring $A_0$, with uniformiser $\pi$ and residue field $k_0$, has a local injective map
to such a $V$ (following the proof of \cite[Tag~0328, Lemma~10.160.6]{Stacks}): take a flat local $A_0\to R$ with $\mathfrak m_R=\pi R$ and
residue field an algebraic closure $\bar k_0$ \cite[Tag~03C3, Lemma~10.159.1]{Stacks}, and let $V$ be the $\pi$-adic completion of $R$. It is
noetherian and $\pi$-adically complete \cite[Tag~05GH, Lemma~10.97.5]{Stacks}, with $V/\pi^nV=R/\pi^nR$
\cite[Tag~05GG, Lemma~10.96.3]{Stacks}; for $x\in\pi V$, $1-x$ has the inverse $\sum_ix^i$, so every maximal ideal contains $\pi V$, and as
$V/\pi V=\bar k_0$ is a field, $V$ is local with maximal ideal $\pi V$. Each $A_0/\pi^n\to V/\pi^nV$ is flat, so $A_0\to V$ is flat
\cite[Tag~0523, Lemma~10.99.11]{Stacks}; hence $\pi$ is a nonzerodivisor on $V$, $\dim V=\dim V/\pi V+1=1$
\cite[Tag~00KW, Lemma~10.60.13]{Stacks}, and $V$, regular of dimension~$1$, is a discrete valuation ring (Tag~00PD), complete, with
residue field $\bar k_0$; $A_0\to V$ is local, and injective as $\pi$ is a nonzerodivisor on $V$. Now let a square with a discrete valuation
ring $A_0$ (fraction field $K_0$) be given. Extend $A_0\subset V$ as above; by hypothesis there are $F'$ and $\Spec V'\to X$, $V'$ dominating
$V$ and hence $A_0$; since $f$ is separated, there is a morphism $\Spec A_0\to X$ compatible with the square
\cite[Tag~0ARH, Lemma~67.41.4]{Stacks} (stated for algebraic spaces; schemes are algebraic spaces; the extension $K_0\subset F'$ is
arbitrary there, and the valuation ring $V'\subset F'$ dominates $A_0$ as in \cite[Tag~03IX, Def.~67.41.1]{Stacks}). So condition (4) of
\cite[Tag~05JY, Lemma~32.15.4]{Stacks} (existence of some dotted arrow for all squares with $A$ a discrete valuation ring; $f$ of finite type,
$S$ locally noetherian) holds, $f$ is universally closed, and, being separated and of finite type, proper.
(d) A proper monomorphism of schemes is a closed immersion \cite[Tag~04XV, Lemma~41.7.2]{Stacks}.
(e) Not used (item deleted).
(f) A finite flat group scheme $G$ over $S$ whose Lie algebra vanishes at every point of $S$ is étale; a finite étale scheme over an Artinian local
ring lifts uniquely its special fibre. Proof: for $s\in S$ and $\bar k$ an algebraic closure of $k(s)$, $H:=G\otimes\bar k$ is finite, its local ring at
the unit is Artinian with cotangent space $(\Lie H)^*=0$, hence equals $\bar k$; every point of the finite $\bar k$-scheme $H$ is a $\bar k$-point, and translation by
it is an automorphism of $H$ carrying the unit to it, so every local ring of $H$ equals $\bar k$ and $H$ is a finite product of copies of $\bar k$. Hence $G\otimes k(s)$ is a finite separable
$k(s)$-algebra, i.e.\ $G\to S$ is unramified at every point \cite[Exp.~I, Prop.~3.1, Déf.~3.2]{SGA1recomp}; being flat, it is étale (Exp.~I,
Déf.~4.1). The lifting statement is Exp.~I, Thm.~5.5 and Thm.~8.3 (étale schemes over $S$ and over a closed subscheme with the same underlying
space are equivalent); the lift is finite because it has the same underlying space as the special fibre and its local rings are flat of finite
length over the Artinian base with finite residue extensions.
(g) A morphism to a quasi-compact quasi-separated scheme (e.g.\ $\Spec\OEw$) which is quasi-projective and proper is projective
\cite[Tag~0BCL, Lemma~29.44.13(1)]{Stacks}.
Comparison with \cite[Cor.~7.2.3.10, p.~197]{Lan2008thesis}, from which the quasi-projectivity of $\mathcal M^{\mathrm{Sie}}_H$ is
taken (\cref{p8:mod:prop:rep}, Step~1): Lan does not define ``quasi-projective''; the proof there shows that $\mathcal M^{\mathrm{Sie}}_H$ is an
open subscheme of $\mathcal M^{\min}_H$, which is projective and flat over $\mathbb Z_{(p)}$ and carries an ample invertible sheaf
\cite[Thm.~7.2.4.1(1),(2), pp.~198--199]{Lan2008thesis}. Quasi-projectivity in the sense of (a) follows. $\mathcal M^{\min}_H$ is of finite
type over $\mathbb Z_{(p)}$ (it is proper), hence noetherian; $\mathcal M^{\mathrm{Sie}}_H$, open in it, is quasi-compact, so the restriction of
the ample sheaf to $\mathcal M^{\mathrm{Sie}}_H$ is ample \cite[Tag~0B3E, Lemma~28.27.14, case of an immersion with quasi-compact
source]{Stacks}. $\mathcal M^{\mathrm{Sie}}_H$ is of finite type over the affine $\Spec\mathbb Z_{(p)}$, so this sheaf is relatively ample
(Tag~01VK) and $\mathcal M^{\mathrm{Sie}}_H$ is quasi-projective over $\mathbb Z_{(p)}$ (Tag~01VW); hence so is its base change
$\mathcal M^{\mathrm{Sie}}_H\otimes\OEw$ over $\OEw$ \cite[Tag~0B3G, Lemma~29.41.2]{Stacks}.
(h) Algebraisation. Let $R$ be a complete noetherian local ring with maximal ideal $\mathfrak m$, and $(A_n,\lambda_n)$ a compatible system of
polarised abelian schemes over the $R/\mathfrak m^{n+1}$. Grothendieck's algebraisation theorem \cite[Tag~089A, Thm.~30.28.4]{Stacks}, applied to
the $A_n$ with $\mathcal L_n=(\mathrm{Id},\lambda_n)^*\mathcal P_{A_n}$ ($\mathcal L_0$ ample, \cite[Prop.~1.3.2.15]{Lan2008thesis}), gives a
proper $R$-scheme $A$ with an ample invertible sheaf and compatible isomorphisms $A\otimes R/\mathfrak m^{n+1}\simeq A_n$. If $X$, $Y$ are
$R$-schemes, $X$ proper and $Y$ separated of finite type, every compatible system of morphisms between their reductions is the reduction of a
morphism $X\to Y$ \cite[Tag~0A42, Lemma~30.28.3]{Stacks}, which is unique: if $g,g'$ are two, their equaliser $E\subset X$ is a closed
subscheme ($Y$ separated) with $E\otimes R/\mathfrak m^{n+1}=X\otimes R/\mathfrak m^{n+1}$ for all $n$, so the surjection $\cO_X\to\cO_E$ of
coherent modules (with support proper over $R$) is an isomorphism modulo every $\mathfrak m^{n+1}$, hence an isomorphism by Grothendieck's
existence theorem \cite[Tag~088E, Thm.~30.27.1]{Stacks}; so $E=X$ and $g=g'$. Hence the group law, the unit, the inverse and the $\iota(b)$
algebraise, and the group and ring axioms hold by uniqueness. $A$ is flat over $R$: for $x$ in the closed fibre, $\cO_{A,x}/\mathfrak m^n\cO_{A,x}$
is flat over $R/\mathfrak m^n$ for all $n$, so $\cO_{A,x}$ is flat over $R$ \cite[Tag~0523, Lemma~10.99.11]{Stacks}; every point of $A$
specialises to a point of the closed fibre ($A$ is proper over the local $R$), and local rings at generisations are localisations. $A$ is
smooth over $R$: it is smooth at the points of the closed fibre, being flat there with smooth fibre \cite[Tag~01V9, Lemma~29.35.14]{Stacks}; the
complement of the open smooth locus is closed, with closed image in $\Spec R$ ($A$ proper) not containing the closed point, hence empty.
(h1) The algebraisation of the dual and of the $\lambda_n$, and that the algebraised $\lambda$ is a polarisation (recorded dependency, class~C):
\cite[Prop.~2.3.2.1, with proof, p.~58]{Lan2008thesis}. There the $(A_n,\mathcal L_n)$ algebraise (Thm.~2.3.1.4 there), hence so do the $A_n^\vee$; the
$\lambda_n$ algebraise to a unique $\lambda\colon A\to A^\vee$ (Thm.~2.3.1.3 there), which is a polarisation (Def.~1.3.2.16 and Prop.~1.3.2.15 there).
Lan states this for complete local rings whose residue field $k$ is as in his \S2.2.1 (finite or of characteristic~$0$); the proof printed there uses
nothing about $k$, and we use it for $R$ with residue field $\bar k$. It rests on Grothendieck's existence and algebraisation theorems, which Lan's
Thms.~2.3.1.3 and 2.3.1.4 take from EGA~III, 5.4.1 and 5.4.5, and on the step from the algebraisation of the $A_n$ to that of the $A_n^\vee$, which
Lan states without further argument; these are not re-proved here.
(h2) The algebraised group scheme $A\to\Spec R$ is proper and smooth by (h), hence flat with geometrically reduced fibres. The ring $R$ is complete noetherian local with algebraically closed residue field, so its spectrum is locally noetherian and strictly henselian. Thus $A\to\Spec R$ is separable in the sense of \cite[Exp.~X, Def.~1.1, PDF p.~217]{SGA1recomp}. By \cite[Exp.~X, Prop.~1.2, PDF p.~218]{SGA1recomp}, its Stein factor $\Spec(f_*\mathcal O_A)$ is finite étale over $\Spec R$. Its closed fibre has one point: otherwise the connected closed abelian fibre of $A$ would be partitioned into two nonempty open-and-closed inverse images. A finite étale scheme over a strictly henselian local scheme is a disjoint union of copies of the base; therefore the Stein factor is $\Spec R$ and $f_*\mathcal O_A=\mathcal O_R$. The geometric connectedness of every fibre now follows from \cite[Exp.~X, Thm.~1.3, PDF p.~218, parenthesis in the hypotheses]{SGA1recomp}.
(i) Rigidity: let $S$ be noetherian, $f\colon X\to S$ proper and flat with $\kappa(s)\simeq H^0(X_s,\cO_{X_s})$ for all $s$ (e.g.\ an abelian scheme),
$Y\to S$ separated and $\pi\colon X\to Y$ an $S$-morphism with $\pi_s$ constant for one $s$; then $\pi$ is constant over the connected component of
$s$ \cite[Cor.~1.3.7, pp.~7--8]{Bhatt2017notes} (lecture notes; the proof printed there was read;
the proof uses that the fibres are reduced, which holds for abelian schemes;
Faltings--Chai attribute the rigidity lemma to
Mumford's GIT, Prop.~6.1, \cite[Ch.~I, \S1, p.~1]{FaltingsChai1990}). For an automorphism $\gamma$ of an abelian scheme over a locally noetherian $S$
which is trivial at a geometric point over $s$, apply this to $\pi=\gamma-1$ on a noetherian open neighbourhood of $s$: $\gamma_s=1$ (faithfully
flat base change of fields), so $\gamma-1$ factors through a section, which is the unit section; hence $\gamma=1$ over the connected component of
$s$ in that neighbourhood. So the set of points of $S$ over which $\gamma$ is the identity is open; it is also closed, since a point in its closure
has a connected noetherian open neighbourhood meeting it ($S$ is locally noetherian), over which $\gamma=1$ by the same argument. Hence $\gamma=1$
over the connected component of $s$ in $S$.
(j) Descent. Representable functors are sheaves for the fpqc topology, so morphisms of schemes descend along fpqc coverings
\cite[Tag~023Q, Lemma~35.13.7]{Stacks} (recorded dependency: the verification that the morphisms constructed in its proof glue is
omitted there as routine); quasi-affine (e.g.\ finite) schemes over the base descend along fpqc coverings
\cite[Tag~0247, Lemma~35.38.1]{Stacks}. A faithfully flat quasi-compact morphism $S'\to S$ (e.g.\ a finite étale surjective one) is by itself an
fpqc covering (cover the quasi-compact preimage of an affine open by finitely many affine opens) \cite[Tag~022B, Def.~34.9.1]{Stacks}, and
étale coverings are fpqc coverings \cite[Tag~022C, Lemma~34.9.7]{Stacks}. Along a finite locally free surjective morphism $S'\to S$, every
descent datum on an $S'$-scheme carrying an $S'$-ample invertible sheaf is effective \cite[Tag~0CCJ, Lemma~39.25.3]{Stacks} (this is used
instead of \cite[Exp.~VIII, Cor.~7.6, with proof]{SGA1recomp}, which asks that the orbits lie in affine opens). Properness, smoothness, and being
locally of finite type of relative dimension $d$ are fpqc local on the base \cite[Tag~02KO, Def.~35.22.1; Tag~02L1, Lemma~35.23.16; Tag~02VL,
Lemma~35.23.29; Tag~02VJ, Lemma~35.23.27]{Stacks}. (Exp.~VIII, Prop.~7.8, for schemes with a relatively ample sheaf along any faithfully flat
quasi-compact morphism, is given there with the details ``laissé au lecteur'' and is not used.)
\item\label{p8:mod:B-AV} \emph{Abelian varieties.} Let $X,Y$ be abelian varieties over an algebraically closed field $k$ and $\ell\ne\mathrm{char}\,k$.
From \cite{Mumford1970AV}: (i) $\Hom(X,Y)$ is a finitely generated free abelian group, and $\Z_\ell\otimes\Hom(X,Y)\to\Hom(T_\ell X,T_\ell Y)$ is injective (\S19, Thm.~3, p.~176, with proof from p.~177);
(ii) for $f\in\End X$, $\deg f=\det T_\ell(f)$, and the characteristic polynomial of $T_\ell(f)$ is monic of degree $2g$ with rational integral
coefficients (\S19, Thm.~4, p.~180, with proof from p.~180); (iii) every abelian subvariety $Y\subseteq X$ has an abelian subvariety $Z$ with $Y\cap Z$
finite and $Y+Z=X$ (\S19, Thm.~1, p.~173);
$X[n]$ has $n^{2g}$ points for $\mathrm{char}\,k\nmid n$ (\S6, Proposition~(3), p.~64), so $T_\ell X$ is free of rank $2g$; (iv) for an ample $L$ with Rosati
involution $'$, $\varphi\mapsto\Tr(\varphi\varphi')$ is a positive definite quadratic form on $\End^0X$ (\S21, Thm.~1, p.~192). Consequences used
(the arguments are ours):
\begin{itemize}
\item \emph{$\mathrm{Aut}(A,\lambda)$ is finite.} Write $\lambda=\lambda_L$ with $L$ ample \cite[Prop.~1.3.2.15(1)]{Lan2008thesis}. For
$\alpha\in\mathrm{Aut}(A,\lambda)$, $\alpha^\vee\lambda\alpha=\lambda$, so $\alpha'=\lambda^{-1}\alpha^\vee\lambda=\alpha^{-1}$ and
$\Tr(\alpha\alpha')=\Tr(1)$. $\End A$ is a lattice in $\End^0A\otimes\mathbb R$ (by (i), a finitely generated free group of rank
$\dim_{\Q}\End^0A$), and a positive definite form (iv) takes a given value at finitely many lattice points (a quadratic form with rational coefficients
which is positive definite on $\End^0A$ is positive definite on $\End^0A\otimes\mathbb R$: otherwise, being positive semidefinite
by density, its rational Gram matrix would be singular and have a non-zero rational isotropic vector).
\item \emph{Freeness.} If $B\neq0$ carries a ring homomorphism $\cO_E\to\End B$, then $V_\ell B$ is free of positive rank over $E\otimes\Q_\ell$.
Choose $\theta\in\cO_E$ with $E=\Q(\theta)$, minimal polynomial $m\in\Z[t]$. Over $\Q_\ell$, $m=\prod_vm_v$ with distinct irreducible $m_v$, one
for each place $v\mid\ell$, and $V_\ell B=\bigoplus_vV_v$ with $V_v$ an $E_v$-vector space of dimension $r_v$; the characteristic polynomial of
$\theta$ on $V_\ell B$ is $\prod_vm_v^{r_v}$. By (ii) it lies in $\Q[t]$; all its roots are roots of the irreducible $m$, so it is $m^k$ for some
$k$. Hence $r_v=k$ for all $v$, and $k>0$ because $\dim V_\ell B=2\dim B>0$.
\item \emph{Exactness.} If $f\colon A\to B$ is surjective, $V_\ell f$ is surjective. Let $Y$ be the reduced neutral component of $\ker f$, an abelian
subvariety, and $Z$ as in (iii). Then $f|_Z$ is surjective ($f(A)=f(Y)+f(Z)=f(Z)$) with finite kernel (its neutral component lies in $Y\cap Z$), so
an isogeny. $T_\ell(f|_Z)$ is injective (an element of its kernel is a system $(x_m)$ in the finite group $\ker(f|_Z)(k)$ with
$x_m=\ell^jx_{m+j}$ for all $j$, so $x_m=0$), and $T_\ell Z$, $T_\ell B$ are free of the same rank $2\dim Z=2\dim B$ by (iii); so
$V_\ell(f|_Z)$ is bijective and $V_\ell f$ is onto.
\item \emph{Serre's lemma} (cf.\ \cite[\S21, Thm.~5, p.~207]{Mumford1970AV}). An automorphism $\alpha$ of finite order of $A$ which is trivial on
$A[N]$, $N\ge3$ prime to $\mathrm{char}\,k$, is trivial. Take $q=\ell$ for a prime $\ell\ge3$ dividing $N$, or $q=4$, $\ell=2$ if $N$ is a power of
$2$. Then $T_\ell(\alpha)=1+q\beta$ with $\beta\in\End_{\Z_\ell}(T_\ell A)$. An eigenvalue $\omega$ of $T_\ell(\alpha)$ is a root of unity with
$(\omega-1)/q$ integral over $\Z_\ell$. If $\omega\ne1$, a power of $\omega$ has prime order $r$ and keeps this property; let $v$ be the valuation
with $v(\ell)=1$. From $\prod_{i=1}^{r-1}(1-\omega^i)=r$: if $r\neq\ell$, $v(1-\omega)=0$; if $r=\ell$, each $1-\omega^i$ is $1-\omega$ times an integral element and conversely ($\omega$ is a power of $\omega^i$), so all
factors have valuation $v(1-\omega)$, and $v(1-\omega)=1/(\ell-1)$. Both are $<v(q)$, a contradiction. So all eigenvalues are $1$; $T_\ell(\alpha)$ has finite order, hence is
semisimple, hence $=1$, and $\alpha=1$ by (i).
\end{itemize}
Descent of polarisations in the relative case used below is as follows.
Let $S$ be a scheme, $A/S$ an abelian scheme, $\mu\colon A\to A^\vee$
a polarisation, and $K\subseteq\ker\mu$ a finite locally free subgroup
isotropic for the Weil pairing of $\mu$. Assume that the degree of the
quotient isogeny $\phi\colon A\to B=A/K$ is invertible on $S$.
Then there is a unique polarisation $\mu'\colon B\to B^\vee$ with
$\mu=\phi^\vee\mu'\phi$.

Here is the relative argument. Choose $n>0$ annihilating $K$ with
$n$ invertible on $S$; for example one may take the degree of $\phi$.
The quotient property gives a unique homomorphism
$\psi\colon B\to A$ such that $\psi\phi=[n]_A$. Since $\phi$ is
surjective, $\phi\psi=[n]_B$. Set
$m=\psi^\vee\mu\psi\colon B\to B^\vee$.
For each geometric point $\bar s\to S$, the field criterion
\cite[Prop.~13.8, PDF p.~66]{Milne2008AV} applies: the inclusion
$K_{\bar s}\subseteq\ker\mu_{\bar s}$ and isotropy give a
polarisation $\mu'_{\bar s}$ satisfying
$\mu_{\bar s}=\phi_{\bar s}^\vee\mu'_{\bar s}\phi_{\bar s}$.
Thus
\[
 m_{\bar s}
 =\psi_{\bar s}^\vee\phi_{\bar s}^\vee
   \mu'_{\bar s}\phi_{\bar s}\psi_{\bar s}
 =[n]_{B^\vee_{\bar s}}\mu'_{\bar s}[n]_{B_{\bar s}}
 =\mu'_{\bar s}[n^2]_{B_{\bar s}}.
\]
In particular $m_{\bar s}$ vanishes on $B_{\bar s}[n^2]$.
Because $n$ is invertible on $S$, the finite group schemes
$B[n^2]$ and $B^\vee[n^2]$ are finite étale. Two morphisms between
finite étale $S$-schemes which agree at all geometric points agree
over $S$; hence $m|_{B[n^2]}=0$. The finite faithfully flat quotient
$[n^2]_B\colon B\to B$ has kernel $B[n^2]$, so its quotient property
gives a unique $S$-homomorphism $\mu'\colon B\to B^\vee$ such that
$m=\mu'[n^2]_B$.

Now compute
\[
 \phi^\vee m\phi
 =(\psi\phi)^\vee\mu(\psi\phi)
 =\mu[n^2]_A,
 \qquad
 \phi^\vee\mu'[n^2]_B\phi
 =(\phi^\vee\mu'\phi)[n^2]_A.
\]
The two left sides agree because $m=\mu'[n^2]_B$ and multiplication
commutes with $\phi$. Cancel the faithfully flat
\emph{precomposition} $[n^2]_A$ to obtain
$\mu=\phi^\vee\mu'\phi$. This is the required cancellation; no
postcomposition is cancelled. If $\nu\colon B\to B^\vee$ has the
same pullback, then
$\phi^\vee(\mu'-\nu)\phi=0$. Precomposition by the faithfully flat
$\phi$ gives $\phi^\vee(\mu'-\nu)=0$. The kernel of the isogeny
$\phi^\vee$ is finite étale, so the image of the homomorphism
$\mu'-\nu$ from the geometrically connected abelian scheme $B$
into that kernel is the identity on every geometric fibre.
The two homomorphisms therefore agree over $S$. This proves
uniqueness. Dualising the pullback identity gives
$\phi^\vee(\mu')^\vee\phi=\mu$, since $\mu^\vee=\mu$.
Uniqueness gives $(\mu')^\vee=\mu'$.

On every geometric fibre, $\mu'_{\bar s}$ has the same pullback as
the polarisation supplied by Milne's proposition; uniqueness over
that field identifies the two. Thus $\mu'_{\bar s}$ is positive on
every geometric fibre. The fibrewise criterion
\cite[Prop.~1.3.2.15(1), PDF p.~41]{Lan2008thesis}
makes the symmetric homomorphism $\mu'$ a polarisation over $S$.
The Weil pairing used for isotropy has Lan's order
\cite[Prop.~5.2.4.9, PDF p.~149]{Lan2008thesis};
inverting that pairing leaves its isotropic subgroups unchanged.
\item\label{p8:mod:B-Rie} \emph{Riemann's theorem} \cite[\S\S1--3, pp.~1--38]{Mumford1970AV}: line bundles on $V/\Lambda$ are the $L(H,\alpha)$
(\S2); $L(H,\alpha)$ ample forces $H$ positive definite (\S3, p.~26), and conversely (Theorem of Lefschetz, \S3, pp.~29--33); a complex torus is
(the analytic space of) an abelian variety iff it carries a positive definite hermitian $H$ with $\mathrm{Im}\,H$ integral on $\Lambda$ (\S3,
Cor., p.~35); holomorphic maps between complete varieties are algebraic (\S3, p.~33, from Chow's theorem).
With the commutator order of \S24, Thm.~1, p.~237, the theta
pairing is $e^{-2\pi i\,\operatorname{Im}H}$. Reversing the
commutator order inverts this pairing. The polarisation
$\lambda_{L(H,\alpha)}$ itself has integral Riemann form
$+\operatorname{Im}H$, as calculated below. Inversion of the
finite pairing changes the level multiplier by $-1$, which
belongs to $\widehat{\mathbb Z}^{\times}$ and is allowed in
\cref{p8:mod:def:M}.

Put $E=\operatorname{Im}H$ and use the convention that $H$ is
complex-linear in its second variable. Lan writes
$\mathbb Z(1)=2\pi i\mathbb Z$,
$\operatorname{Im}'z=(z-\bar z)/2$, and $e(z)=\exp(z)$
\cite[\S1.1, PDF pp.~3--4]{Lan2012comparison}.
Thus $H_{\rm Lan}=2\pi H$ and
$\operatorname{Im}'H_{\rm Lan}=2\pi iE$.
His factor for $l\in\Lambda$ is
\[
 f_l(z)=\alpha(l)\exp\left(
       \tfrac14H_{\rm Lan}(l,l)+\tfrac12H_{\rm Lan}(l,z)\right)
\]
\cite[\S2.2, PDF p.~8]{Lan2012comparison}.
Choose logarithms $q_l$ and set
$(\delta q)(l,m;z)=q_l(z+m)+q_m(z)-q_{l+m}(z)$.
The alternating part is
\[
 (\delta q)(l,m)-(\delta q)(m,l)
 =\tfrac12(H_{\rm Lan}(l,m)-H_{\rm Lan}(m,l))
 =2\pi iE(l,m).
\]
The logarithms of $\alpha$, diagonal terms and $z$-terms
cancel in this difference. Evaluation of the connecting
class on $l\wedge m$, followed by division by $2\pi i$,
therefore gives $c_1(L(H,\alpha))(l,m)=E(l,m)$.

For $b\in V/\Lambda$, translation changes the lattice
factor by
$f_l(z+b)/f_l(z)=\exp(H_{\rm Lan}(l,b)/2)$.
Changing trivialisation by
$\exp(-H_{\rm Lan}(b,z)/2)$ changes this factor to
\[
 \exp\left(
  \tfrac12(H_{\rm Lan}(l,b)-H_{\rm Lan}(b,l))\right)
 =\exp(2\pi iE(l,b)).
\]
Hence $\lambda_L(b)$ is the degree-zero character
$l\mapsto\exp(2\pi iE(l,b))$. Lan's canonical torsion
pairing calculation for such a character
\cite[\S2.2, PDF p.~10]{Lan2012comparison} now gives, for
$a,b\in\tfrac1n\Lambda/\Lambda$,
\[
 e_{\lambda_L,n}(a,b)=\exp(2\pi i\,nE(a,b)).
\]
The character calculation is needed here: Lan's displayed
application on that page concerns his particular $\lambda_h$.

For $a,b\in K(L)$ the lifts with multipliers
$u_a(z)=\exp(H_{\rm Lan}(a,z)/2)$ have product-order ratio
\[
  \frac{u_a(z+b)u_b(z)}{u_b(z+a)u_a(z)}
    =\exp(2\pi iE(a,b)).
\]
For arbitrary $a,b\in A[n]=\tfrac1n\Lambda/\Lambda$,
use $L^{\otimes n}$: the multipliers are $u_a^n,u_b^n$,
which are compatible with the lattice action, and their
ratio is $\exp(2\pi i\,nE(a,b))$.
The opposite commutator order inverts these ratios.
Lan identifies the theta pairing of $L^{\otimes n}$
on $A[n]$ with the Weil pairing
\cite[Def.~5.2.4.6 and Prop.~5.2.4.9,
PDF p.~149]{Lan2008thesis}.
Thus the pairing-order ambiguity changes neither $c_1(L)$
nor the polarisation.
\cite[\S8]{Kottwitz1992} uses this as ``the theory of
abelian varieties over $\mathbb C$'' without proof;
\cite[Thm.~4.7, p.~146]{Deligne1971Shimura}
recalls it without proof.
\item\label{p8:mod:B-LC} \emph{Local analytic structure.}
Fix $[a]$, $a=(x,J,P)$, and its form $\beta$. Work on the
component of rational PEL type represented at this point by
$(E^n,\Psi_\beta,I_J)$; $I_J$ is the reference Hodge structure
and varies along the period domain. The form $\beta$ need not
be fixed on all of $\mathcal M_E$.

Lan's holomorphic PEL family on the period domain is
constructed before his neatness assumption
\cite[\S2.4, PDF p.~14]{Lan2012comparison}. For an adelic
lattice class $g$, put
$\Gamma_g=\Gp(\Q)\cap gK(\mathfrak N)g^{-1}$.
This group is discrete in the real group: its rational matrix
entries lie in a fixed fractional lattice determined by the
compact finite-level condition. For every $\gamma\in\Gamma_g$,
$r(\gamma)$ is a positive rational number and, since $r$ is
unchanged by conjugation, belongs to
$r(K(\mathfrak N))\subset\widehat{\mathbb Z}^{\times}$.
Hence $r(\gamma)=1$. Thus $\Gamma_g$ lies in the real
isometry group, whose centre is compact. Its image modulo
that centre is discrete. A point stabiliser in the real
isometry group is compact; its intersection with $\Gamma_g$
is therefore finite and is trivial by
\cref{p8:mod:lem:neat}. The action is properly
discontinuous, and $\Gamma_g\backslash X_0$ is a complex
manifold.

An element of $\Gamma_g$ preserves the lattice, PEL data and
level orbit of Lan's family and carries the fibre at $h$ to
the fibre at $\gamma h$. These fibre maps compose according
to multiplication in $\Gamma_g$. On evenly covered analytic
opens the family consequently descends; its overlap
identifications are unique because Step~4 of
\cref{p8:mod:prop:rep} proves absence of nontrivial
automorphisms. This replaces the use of neatness after
\cite[Assumption~2.5.4, PDF p.~15]{Lan2012comparison}.

Mark the integral homology of the analytified universal
family on a simply connected analytic open of the fixed-type
component of $\mathcal M_E^{\rm an}$. The Hodge kernel varies
holomorphically and gives a holomorphic map to $X_0$; its
adelic lattice class is locally constant. Changes of marking
act through $\Gp(\Q)$ and $K(\mathfrak N)$, so these maps
patch to a holomorphic map
\[
 F:\mathcal M_{E,\mathrm{type}}^{\rm an}
   \longrightarrow
   \coprod_g\Gamma_g\backslash X_0 .
\]
This repeats the local marking argument in the proof of
\cite[Lem.~2.5.6, PDF p.~16]{Lan2012comparison}.
That lemma is stated after Lan's neatness assumption; here
the preceding direct descent and the marking construction
supply the corresponding argument at this level.
\cref{p8:mod:thm:I3}(i),(ii) and Lan's point criterion
\cite[Lem.~2.3.2, PDF p.~12]{Lan2012comparison}
make $F$ bijective on points; that criterion precedes
Lan's neatness assumption.

We calculate its differential. Write
$h=\tau_0(\beta)$, $\ell_0=\ell_J$, $H_0=\ell_0^\perp$,
and $F_0=H_0{}_{\tau_0}\oplus
\overline{\ell_0}_{c\tau_0}$ for the Hodge kernel at
$v_0$; the other embedding components are fixed.
For $a\in\Hom(H_0,\ell_0)$ the first-order variation
$H_\epsilon=\{h_0+\epsilon a(h_0):h_0\in H_0\}$
has conjugate component determined uniquely by
\[
 \Psi_{\beta,\mathbb C}(a(h_0),\bar u)
 +\Psi_{\beta,\mathbb C}(h_0,b_a(\bar u))=0
 \quad(h_0\in H_0,\ \bar u\in\overline{\ell_0}).
\]
The pairing of $H_0$ with $\overline{H_0}$ is
nondegenerate, so this is precisely the unique
first-order isotropic variation and is injective in
$a$. In Lan's PEL Kodaira--Spencer quotient, the
$\cO_E$-balance relation eliminates nonconjugate
embedding pairs and polarisation symmetry identifies
the two orders of the surviving pair
\cite[Def.~2.3.5.1, PDF p.~73]{Lan2008thesis}.
Only the pair at $v_0$, of dimensions $1$ and $n-1$,
varies. Its cotangent space is
$\ell_0^\vee\otimes\overline{H_0}^{\,\vee}$,
dual to $\Hom(H_0,\ell_0)$.
The universal Kodaira--Spencer map is an isomorphism
\cite[Prop.~2.3.5.2 and proof, PDF pp.~73--74]{Lan2008thesis}.
The displayed variation is its dual, so $dF$ is an
isomorphism. The holomorphic inverse-function theorem
makes $F$ locally biholomorphic; its point bijection
makes its inverse holomorphic on the fixed-type quotient.

That inverse classifies the descended family. Locally,
after choosing the same homology marking, its pullback
and the analytified universal family are both the
quotient of the same holomorphic vector bundle by the
same locally constant lattice, with identical PEL data.
The identifications agree on overlaps by absence of
automorphisms. Finally fix the complement
$C=\ell_0\oplus\overline{H_0}$ at $v_0$ and its fixed
complements at the other embeddings. For sufficiently
small $\varphi$, projection along
$F_\varphi=H_\varphi\oplus\overline{\ell_\varphi}$
identifies the varying complex vector space
holomorphically with $C$. Quotienting by its locally
constant lattice supplies holomorphic coordinates
$c_1,\ldots,c_\nu$ on the fibres. Consequently
\[
 (\varphi,c_1,\ldots,c_\nu)
 \longmapsto [(x,J_\varphi,P(c))]
\]
is the local biholomorphism used in
\cref{p8:mod:thm:I4}, of dimension
$(n-1)+\nu\dim_{\mathbb C}C=(n-1)+\nu g$.
\emph{Tangent spaces} (closed). For a scheme $X$ locally of finite type over $\mathbb C$ and $x\in X(\mathbb C)$, the canonical morphism
$\phi\colon X^{\rm an}\to X$ induces an isomorphism of the completed local rings at $x$ \cite[Exp.~XII, Thm.~1.1]{SGA1recomp}; hence
$\mathfrak m/\mathfrak m^2$, and so the Zariski tangent space of $X$ at $x$, is that of the local ring of $X^{\rm an}$ at $x$, which for smooth $X$
(then $X^{\rm an}$ is a manifold, \cite[Exp.~XII, Prop.~2.1~(iv)]{SGA1recomp}) is the holomorphic tangent space. For a morphism $f$ the identification
carries the algebraic differential of $f$ to that of $f^{\rm an}$, since $\phi\circ f^{\rm an}=f\circ\phi$ \cite[Exp.~XII, 1.2]{SGA1recomp}.
\end{enumerate}

\subsection{Setting: the standard objects}\label{p8:mod:sec:setting}

\subsubsection{Fields, embeddings, places}\label{p8:mod:ss:fields}
Throughout, $E$ is a CM field with maximal totally real subfield $E^+$ and complex conjugation $c$ ($x\mapsto\bar x$). It contains an imaginary
quadratic field $K_0=\Q(\sqrt{-d_0})$, $d_0\equiv 3\bmod 4$, and a primitive $5040$-th root of unity.
Put $\beta_K=(1+\sqrt{-d_0})/2$, a root of $X^2-X+(1+d_0)/4$; so $\beta_K\in\cO_{K_0}$ and $\bar\beta_K=1-\beta_K$ ($d_0$ is not assumed
squarefree, so $\mathbb Z[\beta_K]$ may be a proper subring of $\cO_{K_0}$; this is not used).
A \emph{CM type with base place} is a choice of one complex embedding $\Phi_v\colon E\to\mathbb C$
for each infinite place $v$ of $E$, together with a place $v_0$; we write $\tau_0=\Phi_{v_0}$ and regard $E\subset\mathbb C$ through $\tau_0$.
We assume the CM-type condition used in the formal proof:
\begin{equation}\label{p8:mod:eq:CM}
\Phi_v|_{K_0}=c\circ\tau_0|_{K_0}\qquad\text{for every infinite place }v\neq v_0 .
\end{equation}
Since $\mathrm{Hom}(E,\mathbb C)=\{\Phi_v,\,c\Phi_v\}_v$, \eqref{p8:mod:eq:CM} says: the embeddings $\sigma$ with $\sigma|_{K_0}=\tau_0|_{K_0}$ are exactly
$\tau_0$ and the $c\Phi_v$ ($v\neq v_0$). Let $n\geq1$ be the rank (odd in the seed; see \cref{p8:mod:rem:odd}) and $g:=n[E^+:\Q]$; $\nu\geq1$ is the
number of Kuga--Sato factors.

\begin{definition}[safe places]\label{p8:mod:def:safe}
Let $\mathfrak N\in\cO_E$, $\mathfrak N\neq0$. A finite place $w$ of $E$ is \emph{safe} (for $\mathfrak N$) if, with $u$ the place of $K_0$ below $w$:
(i) some $b\in\mathbb Z$ has $x:=\beta_K-b\in u$ and $x,\bar x$ coprime in $\cO_{K_0}$; (ii) $\mathfrak N\notin w$; (iii) $\mathfrak N\notin v$ for every
place $v$ of $E$ above $\bar u$.
\end{definition}

\begin{lemma}[\NumberTag{ALG}]\label{p8:mod:lem:safe}
Let $w$ be safe, above $u$ and the rational prime $p$. Then $u\neq\bar u$, $\cO_{K_0}/u=\mathbb F_p$, and $p\nmid d_0$. Nothing is implied about
the ramification index or residue degree of $w$ over $p$; in particular every place of $E$ above $u$ is ramified over $p$ when $p\le 7$, and $p=2$
is not excluded (it requires $d_0\equiv7\bmod 8$).
\end{lemma}
\begin{proof}
$x\in u$ and $x,\bar x$ coprime give $\bar x\notin u$, so $u\neq\bar u$ ($\bar x\in\bar u$).
Since $u\neq\bar u$ are two places of the quadratic field $K_0$ above $p$, $p$ splits in $K_0$
\cite[Ch.~I, (8.2) Prop., p.~46]{Neukirch1999}, so $\cO_{K_0}/u=\mathbb F_p$. If $p\mid d_0$, then $(x-\bar x)^2=(\beta_K-\bar\beta_K)^2=-d_0\in u$,
so $x-\bar x\in u$ and $\bar x\in u$, against the coprimality of $x$ and $\bar x$; hence $p\nmid d_0$.
For $p\le 7$,
$p$ divides $5040$, so $\Q_p(\mu_{p})\subset E_{w'}$ for every $w'\mid p$ and $e(w'/p)\geq p-1$, which is $>1$ for $p\ge3$; for $p=2$, $\mu_{16}\subset E$
gives $e\geq 8$. Finally $2$ splits in $K_0$ iff $d_0\equiv 7\bmod 8$.
(For $d_0$ not squarefree write $d_0=m^2d'$ with $d'$ squarefree; $m$ is odd, so $m^2\equiv1\bmod8$, $d'\equiv d_0\bmod 8$, and $K_0=\Q(\sqrt{-d'})$.)
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace a second place above $u$]\label{p8:mod:lem:second}
Let $u$ be a place of $K_0$ with $u\neq\bar u$ and $\cO_{K_0}/u=\mathbb F_p$. Then at least six places of $E$ lie above $u$.
\end{lemma}
\begin{proof}
Let $\zeta\in E$ be a primitive $5040$-th root of unity and $F=K_0(\zeta)\subset E$; $F/K_0$ is abelian. Since $[F:\Q]\ge[\Q(\zeta):\Q]=\varphi(5040)=1152$,
$[F:K_0]\ge 576$. The completion $K_{0,u}=\Q_p$, so every place of $F$ above $u$ has local degree $[\Q_p(\zeta):\Q_p]$. Write $5040=p^a m'$ with $p\nmid m'$.
Then $[\Q_p(\zeta):\Q_p]\le[\Q_p(\mu_{p^a}):\Q_p]\cdot[\Q_p(\mu_{m'}):\Q_p]\le\varphi(p^a)\cdot\lambda(m')$, where $[\Q_p(\mu_{m'}):\Q_p]$ is the order of $p$
in $(\mathbb Z/m')^\times$ and $\lambda(m')$ is the exponent of that group. Here $\lambda(m')\mid\lambda(5040)=\operatorname{lcm}(4,6,4,6)=12$ and $\varphi(p^a)\le\varphi(16)=8$.
So the local degree is $\le96$ and the number of places of $F$ above $u$ is $\ge576/96=6$. Each has at least one place of $E$ above it.
\end{proof}

\noindent\textbf{Base ring.} The formal proof's base is $\Base:=$ the localisation of $\cO_E$ whose maximal ideals are exactly the safe places. 
In this file the integral objects are built over $\OEw$, the localisation of $\cO_E$ at one safe place $w$, separately for each safe $w$
satisfying (Neat$_w$) of \cref{p8:mod:thm:I1} (in the seed: each safe $w$ not above the auxiliary prime $\ell_1$, \cref{p8:mod:rem:neat}),
with one common generic fibre over $E$; there is no model over $\Base$;
see \cref{p8:mod:rem:onebase} for why this suffices for the consumers and how it
departs from the formal proof.

\subsubsection{Hermitian data, the group, levels}\label{p8:mod:ss:group}
On $E^n$ (column vectors) let $y^{\mathsf H}=\bar y^{\mathsf T}$. Fix $\xi\in E$ with $\bar\xi=-\xi$ and $\operatorname{Im}\Phi_v(\xi)>0$ for all $v$
. Let $L=\cO_E^n$ and
\[
\psi(x,y)=\Tr_{E/\Q}\bigl(\xi\,y^{\mathsf H}x\bigr)\qquad(x,y\in E^n),
\]
an alternating $\Q$-form with $\psi(bx,y)=\psi(x,\bar by)$. We assume, as the formal proof does ,
that $\psi(L,L)\subset\mathbb Z$ and that $T:=L^\#/L$ ($L^\#$ the $\psi$-dual lattice) is finite of order prime to every safe place.
For a $\Q$-algebra or $\mathbb Z$-algebra $A$ we use the same formulas on $(E\otimes A)^n$.

\begin{definition}[the group]\label{p8:mod:def:G}
$\Gp(\Af)$ is the group of $g\in\GL_n(\Af\otimes E)$ with $g^{\mathsf H}g=r\cdot 1$ for some $r=r(g)\in\Af^\times$ (finite ideles of $\Q$), and
$\Gplus=\{g\in\Gp(\Af):g^{-1}\in M_n(\Ohat_E)\}$. For $0\ne\mathfrak m\in\cO_E$, $K(\mathfrak m)=\{g\in\Gp(\Af)\cap\GL_n(\Ohat_E): g\equiv1\bmod\mathfrak m\}$.
\end{definition}

\begin{lemma}[\NumberTag{ALG}]\label{p8:mod:lem:Gpsi}
(i) $g\in\GL_n(\Af\otimes E)$ lies in $\Gp(\Af)$ iff $\psi(gx,gy)=r\psi(x,y)$ for all $x,y\in(\Af\otimes E)^n$ and some $r\in\Af^\times$; so $\Gp(\Af)$ is the group of
$E$-linear $\psi$-similitudes. (ii) For $g\in\Gp(\Af)\cap\GL_n(\Ohat_E)$, $r(g)\in\widehat{\mathbb Z}^\times$. (iii) the formal proof's definition ($c\,g^{\mathsf H}g=\varepsilon\cdot1$ with
$c\in\Q_{>0}$, $\varepsilon\in\widehat{\mathbb Z}^\times$) defines the same group.
\end{lemma}
\begin{proof}
(i) $\psi(gx,gy)=\Tr(\xi\,y^{\mathsf H}g^{\mathsf H}gx)$. If $g^{\mathsf H}g=r$ this is $r\psi(x,y)$. Conversely, put $M=g^{\mathsf H}g-r$; then $\Tr(\xi\,y^{\mathsf H}Mx)=0$ for all
$x,y$; replacing $y$ by $by$ ($b\in E\otimes\Af$) gives $\Tr(\bar b\,\xi\,y^{\mathsf H}Mx)=0$ for all $b$, and non-degeneracy of the trace form and $\xi\ne0$ give
$y^{\mathsf H}Mx=0$, so $M=0$. (ii) $r$ and $r^{-1}=r(g^{-1})$ are entries of integral matrices ($g^{\mathsf H}g$, $(g^{-1})^{\mathsf H}g^{-1}$), and lie in $\Af$, so in
$\widehat{\mathbb Z}^\times$. (iii) Every $r\in\Af^\times$ is $\varepsilon/c$ with $c\in\Q_{>0}$, $\varepsilon\in\widehat{\mathbb Z}^\times$.
\end{proof}

\subsubsection{Moduli points (the formal proof's linear data)}\label{p8:mod:ss:moduli-points}
These are the formal proof's definitions, written out; they are used by I3, I4 and by the point counts.
\begin{enumerate}[label=(\alph*)]
\item $x\in\GL_n(\Af\otimes E)$ is a \emph{frame} for a hermitian $\beta\in M_n(E)$ if $x^{\mathsf H}\beta x=\varepsilon\cdot1$ with $\varepsilon\in\widehat{\mathbb Z}^\times$.
Its lattice is $L_x:=E^n\cap x\Ohat_E^n$.
\item $J\in M_n(\mathbb C)$ is a \emph{reflection} if $J=uw^{\mathsf T}-1$ with $w^{\mathsf T}u=2$ (so $J=1$ on $\mathbb Cu$, $-1$ on $\ker w^{\mathsf T}$).
\item $(x,J)$ is a \emph{signed frame} if $x$ is a frame for some $\beta$ with $\Phi_v(\beta)$ positive definite for $v\ne v_0$ and $\tau_0(\beta)J$ hermitian
positive definite. Then $J$ is $\tau_0(\beta)$-self-adjoint, $\tau_0(\beta)$ has signature $(1,n-1)$, and $J$ is the reflection in a $\tau_0(\beta)$-positive line
$\ell_J$, $-1$ on $\ell_J^{\perp}$.
\item A \emph{moduli point} is $a=(x,J,P)$ with $(x,J)$ a signed reflection frame and $P=(P_1,\dots,P_\nu)$, $P_j\in(E\otimes\mathbb R)^n$.
$\Gplus\times\cO_E^\nu$ acts by $a\cdot(g,\alpha)=(xg,J,(\alpha_jP_j)_j)$.
\item For a subgroup $K\subset\Gp(\Af)$, $z\in\GL_n(E)$ is a \emph{level-$K$ isomorphism} $a\to a'$ if $x'^{-1}zx\in K$, $\tau_0(z)J\tau_0(z)^{-1}=J'$, and
$zP_j-P'_j\in L_{x'}$ for all $j$.
\end{enumerate}
The form $\beta$ is \emph{not} fixed: for $K\subset\Gp(\widehat{\mathbb Z})$ a level isomorphism is automatically an isometry, $z^{\mathsf H}\beta'z=\beta$
(\cref{p8:mod:lem:iso-isometry}).

\begin{remark}[$n$ odd]\label{p8:mod:rem:odd}
For $n$ even there are no moduli points. Indeed a signed frame gives a hermitian $\beta$ over $E/E^+$, of signature $(1,n-1)$ at $v_0$ and definite
elsewhere, locally isometric at every finite place to a unit multiple of the identity form; its determinant $\delta\in E^{+\times}$ is then negative at $v_0$,
positive at the other real places, and a local norm from $E$ at every finite place (a unit multiple $\varepsilon^n$ with $n$ even is a square).
The product formula for the quadratic Hilbert symbol of $E/E^+$ at $\delta$ is then violated (one real place with $\delta<0$, all real places ramified).
This remark is not used below; it only explains why the seed has $n$ odd . The argument uses the product formula,
\cite[ch.~VI]{Neukirch1999}, and is recorded for orientation only.
\end{remark}

\subsubsection{The determinant polynomial}\label{p8:mod:ss:det}
Let $e_1,\dots,e_m$ ($m=2[E^+:\Q]$) be a $\mathbb Z$-basis of $\cO_E$ and $X_1,\dots,X_m$ indeterminates. For $\sigma\in\mathrm{Hom}(E,\mathbb C)$ put
\[
d_{\tau_0}=1,\quad d_{c\tau_0}=n-1,\quad d_{\Phi_v}=n,\quad d_{c\Phi_v}=0\ (v\ne v_0),\qquad f(X)=\prod_{\sigma}\Bigl(\sum_i X_i\,\sigma(e_i)\Bigr)^{d_\sigma}.
\]
\begin{lemma}[\GeometryTag{GEO}]\label{p8:mod:lem:reflex}
The polynomial $f$ has the following integrality property:
\[
f\in\tau_0(\cO_E)[X_1,\dots,X_m].
\]
\end{lemma}
\begin{proof}
The coefficients of $f$ are algebraic integers. Let $\gamma\in\mathrm{Aut}(\mathbb C)$ fix $\tau_0(E)$. Then $\gamma\tau_0=\tau_0$, and $\gamma c\tau_0=c\tau_0$ because $c$ is central on the
Galois closure of the CM field $\tau_0(E)$ and $\gamma c\tau_0(x)=\gamma\tau_0(\bar x)=\tau_0(\bar x)$. Since $\gamma$ fixes $\tau_0(K_0)$, it permutes the set of $\sigma$ with
$\sigma|_{K_0}=\tau_0|_{K_0}$, which by \eqref{p8:mod:eq:CM} is $\{\tau_0\}\cup\{c\Phi_v\}_{v\ne v_0}$; fixing $\tau_0$ it permutes $\{c\Phi_v\}_{v\neq v_0}$, hence also
$\{\Phi_v\}_{v\neq v_0}$ (compose with $c$). So $\gamma$ preserves $\sigma\mapsto d_\sigma$ and fixes $f$; the coefficients lie in $\tau_0(E)$.
\end{proof}

\subsubsection{The moduli problem}\label{p8:mod:ss:moduli}
Fix a safe place $w$ over $u$ and $p$. Let $\Sigma_w$ be the set of places $v\ne w$ of $E$ above $u$. By \cref{p8:mod:def:safe}, for $g\in K(\mathfrak N)$ the
components of $g$ at places above $\bar u$ and at $w$ lie in $\GL_n(\cO)$, and
\begin{equation}\label{p8:mod:eq:Kp}
K(\mathfrak N)_p\;\xrightarrow{\ \sim\ }\;\mathbb Z_p^\times\times\GL_n(\cO_{E_w})\times\prod_{v\in\Sigma_w}K_v(\mathfrak N),\qquad g\mapsto(r(g),g_w,(g_v)_v),
\end{equation}
with $K_v(\mathfrak N)=\ker(\GL_n(\cO_{E_v})\to\GL_n(\cO_{E_v}/\mathfrak N))$. (Proof: $E\otimes\Q_p=\prod_{v\mid u}E_v\times\prod_{v\mid\bar u}E_v$, and $c$ exchanges the two
products; $g^{\mathsf H}g=r$ says $g_{\bar v}=r\,(g_v^{\mathsf T})^{-1}$ under the identification $E_{\bar v}=E_v$ by $c$. So $g$ is determined by $r$ and $(g_v)_{v\mid u}$; integrality of
$g_{\bar v}$ and $\mathfrak N\notin\bar v$ make the conditions at $\bar v$ automatic once $r\in\mathbb Z_p^\times$, and $r\in\mathbb Z_p^\times$ by \cref{p8:mod:lem:Gpsi}(ii).)
Let $K^p=K(\mathfrak N)^p\subset\Gp(\Af^p)$ be the component away from $p$.

\begin{definition}[the moduli problem $\mathcal M_{w}$]\label{p8:mod:def:M}
For a locally noetherian $\OEw$-scheme $S$ let $\mathcal M_w(S)$ be the set of isomorphism classes of tuples $(A,\lambda,\iota,\eta^p,(\alpha_v)_{v\in\Sigma_w})$:
\begin{enumerate}[label=(\roman*)]
\item $A\to S$ an abelian scheme of relative dimension $g$; $\iota\colon\cO_E\to\End_S(A)$ a ring homomorphism;
\item $\lambda\colon A\to A^\vee$ a polarisation of degree prime to $p$ with $\lambda\circ\iota(b)=\iota(\bar b)^\vee\circ\lambda$;
\item (determinant condition) $\det_{\cO_S}\bigl(\sum_iX_i\,\iota(e_i)\mid\Lie A\bigr)=f(X)$ in $\cO_S[X]$ (via $\tau_0^{-1}$ and $\cO_E\to\OEw\to\cO_S$);
\item $\eta^p$ an integral level-$K^p$ structure of $(A,\lambda,\iota)$ of type $(L\otimes\widehat{\mathbb Z}^p,\psi)$ in the sense of
\cite[Def.~1.3.7.6, p.~32]{Lan2008thesis}, for $\mathcal O=\cO_E$ and $\Box=\{p\}$. (Lan's Definitions~1.3.6.1--1.3.7.6, pp.~30--32, assume only that $S$
lies over $\mathbb Z_{(p)}$ and that the levels are prime to $p$; they do not use that $p$ is a good prime.)
(Lan's group $\mathrm G$ for $(L,\psi)$, \cite[Def.~1.2.1.6, p.~12]{Lan2008thesis}, is our $\Gp$ by \cref{p8:mod:lem:Gpsi}(i), so $K^p$ is an open compact
subgroup of $\mathrm G(\widehat{\mathbb Z}^p)$; the real structure $h$ of a PEL-type lattice, \cite[Def.~1.2.1.3, p.~12]{Lan2008thesis}, plays no role in these
definitions; one exists for $(L,\psi)$: $h(\sqrt{-1})=$ multiplication by $\pm\sqrt{-1}$ through the $\Phi_v$, the sign fixed by Lan's positivity
condition, since $\psi(x,\sqrt{-1}\,y)=\sum_v2t_v\operatorname{Re}(y^{\mathsf H}x)$ with $\Phi_v(\xi)=\sqrt{-1}\,t_v$, $t_v>0$.)
Concretely, for one (equivalently, by \cite[Lemma~1.3.7.5, Rem.~1.3.7.7, p.~32]{Lan2008thesis}, every) integer $N\ge1$ prime to $p$ with
$K(N)^p\subset K^p$, $\eta^p$ is a $K^p/K(N)^p$-orbit, defined étale locally on $S$, of $\cO_E$-equivariant symplectic isomorphisms
$(L/NL)_S\to A[N]$ that are symplectic-liftable in the sense of \cite[Def.~1.3.6.2, p.~31]{Lan2008thesis};
\item for $v\in\Sigma_w$, with $\mathfrak N\cO_{E_v}=v^{m_v}$, $\alpha_v$ an $\cO_{E_v}$-linear isomorphism $(\cO_{E_v}/v^{m_v})^n_S\to A[v^{m_v}]$
of finite étale group schemes (finite étale by \cref{p8:mod:cor:etale}
on the fibres of characteristic $p$, and trivially on those of characteristic $0$; see Step~3(d) of the proof of \cref{p8:mod:prop:rep}). No liftability
condition is needed here, since $\GL_n(\cO_{E_v})\to\GL_n(\cO_{E_v}/v^{m_v})$ is onto.
\end{enumerate}
Isomorphisms are isomorphisms of abelian schemes respecting $\iota$, $\lambda$ and the level data. The same functor on $E$-schemes, with (iv)--(v) replaced by
an integral level-$K(\mathfrak N)$ structure in the sense of \cite[Def.~1.3.7.6, p.~32]{Lan2008thesis} with $\Box=\emptyset$, is denoted $\mathcal M_E$; for $S$ over $E$ the two agree, by \eqref{p8:mod:eq:Kp} (the $w$- and $\bar u$-components of the orbit are determined by the
$u$-components and the similitude factor, and the factor $\mathbb Z_p^\times$ is absorbed in the multiple).
For any level $K'=K(\mathfrak m)$ with $\mathfrak N\mid\mathfrak m$ we write $\mathcal M_{K',E}$ for the analogous functor over $E$.
\end{definition}

\begin{remark}[comparison with the literature]\label{p8:mod:rem:lit}
This is the moduli problem of \cite[\S5.2, p.~1693]{Shin2011} for $F=E$, $\vec m=(0,m_2,\dots,m_r)$ — Shin uses rational level structures and
prime-to-$p$ isogeny classes; the formulation by isomorphism classes with a lattice is that of \cite[Def.~1.4.1.2, p.~34]{Lan2008thesis}, transposed to a
prime where Lan's hypotheses fail. It is the analogue for $B=F$ of \cite[\S5, pp.~60--61]{HarrisTaylor1999pre}, where $B$ is a division algebra.
\cite[\S5]{Kottwitz1992} defines the same kind of problem only when $B_{\Q_p}$ is a product of matrix algebras over \emph{unramified} extensions of
$\Q_p$ (p.~389), which excludes the safe places over $2,3,5,7$.
\end{remark}

\subsubsection{The universal objects and the Kuga--Sato variety}\label{p8:mod:ss:KS}
Once $\mathcal M_w$ is representable (\cref{p8:mod:thm:I1}) let $\cA\to\mathcal M_w$ be the universal abelian scheme and
\[
\mathcal Z_w:=\cA^{\times\nu}=\cA\times_{\mathcal M_w}\dots\times_{\mathcal M_w}\cA,\qquad m_\alpha:=(\iota(\alpha_1),\dots,\iota(\alpha_\nu))\colon\mathcal Z_w\to\mathcal Z_w\quad(\alpha\in\cO_E^\nu).
\]
For $0\ne\mathfrak m\in\cO_E$ let $N_{\mathfrak m}$ be the set of nonzero elements of $(\mathfrak m^{-1}L/L)$ and $\mathcal Z_{w,\mathfrak m}:=\cA^{N_{\mathfrak m}\sqcup\{1,\dots,\nu\}}$
(fibre power over $\mathcal M_w$); $\mathcal Z_{w,1}=\mathcal Z_w$. The forgetful map $\mathcal Z_{w,\mathfrak m}\to\mathcal Z_w$ is the projection to the last $\nu$ factors.
These are the formal proof's ``fibre powers with marked torsion''.

\begin{remark}[one place at a time]\label{p8:mod:rem:onebase}
The formal proof builds one model over $\Base$. Its consumers use $\Base$ as follows: cohomology, Hecke operators and the eigenquotient are
formed once, from the base change to $\Omega\supset E$, i.e.\ from the generic fibre; each local clause at a safe $w$ uses only $\Base\subset A$ for the
valuation ring $A$ of $\Omega$ above $w$, i.e.\ only the model over $\Base_{w}=\OEw$ (the congruence relation is likewise stated for one $w$). Hence a family $(\mathcal Z_w)_w$ of models over $\OEw$,
$w$ running over the safe places at which local clauses are needed (in the seed
those not above $\ell_1$, see (4) below), with a \emph{common} generic fibre $\mathcal Z_E$ (and common covers over $E$) serves every
consumer. The schemes $\Spec\OEw$ do not cover $\Spec\Base$ (they are not open), so the family does not glue to one $\Base$-scheme; we do not need it to.
The authors of I5--I12 must use the model at $w$ for the local statements at $w$.
Consequently the other sections using \cref{p8:mod:sec} assume the following. (1) Statements local at a safe place $w$ (I5, I7, I8, I9, I10) are about
$\mathcal Z_w$, $\mathcal W_{w,i}$ and their legs over $\OEw$, at safe $w$ satisfying (Neat$_w$). (2) Statements about cohomology and about
points with values in fields or algebras of characteristic~$0$ (I4, I6, I11, I12, the Hecke operators) are about
$\mathcal Z_E$, $\mathcal W_{i,E}$ with their legs, deck automorphisms, transition maps and $m_\alpha$. These do not depend on $w$: by
\cref{p8:mod:thm:I2}(g), $\mathcal W_{w,i}\otimes E$ is the closure of $S_i$ in $\Pi_i\otimes E$, and these morphisms are determined by their
values on $S_i$ (fact (F2)). (3) The index sets $s_i$ are those of \cref{p8:mod:thm:I2}(c), which do not depend on $w$.
(4) In the seed, (1) is needed only at the safe places not above $\ell_1$ (\cref{p8:mod:rem:neat}); the Hecke operators at the other safe places
are formed on the generic fibre, by (2). (5) The Hecke legs at $w$ are described in \cref{p8:mod:lem:heckelegs}.
\end{remark}

\subsection{I1: smooth projective integral model at the safe places satisfying (Neat$_w$)}\label{p8:mod:sec:I1}

\begin{lemma}[\GeometryTag{GEO}\enspace rigidity at the auxiliary place]\label{p8:mod:lem:neat}
Suppose $\mathfrak N\in w_1$ for a finite place $w_1$ of $E$
above $\ell_1$, with $e(w_1/\ell_1)<\ell_1-1$.
The subgroup
$\{g\in\GL_n(\cO_{E_{w_1}}):g\equiv1\bmod w_1\}$
has no nonidentity element of finite order. Consequently, if
$\mathfrak N\mid\mathfrak m$, then
$\Gp(\Q)\cap xK(\mathfrak m)x^{-1}$ has no nonidentity element
of finite order for every $x\in\Gp(\Af)$.
\end{lemma}
\begin{proof}
Let $g$ belong to the displayed local subgroup and have finite
order. An eigenvalue $\zeta$ is a root of unity. Every eigenvalue
of $g-1$ has valuation at least $1/e(w_1/\ell_1)$: after division
by a uniformiser, its matrix is integral, so its eigenvalues
are integral. If $\zeta\ne1$ has a prime-to-$\ell_1$ part, then
$\zeta-1$ is an $\ell_1$-adic unit. Otherwise $\zeta$ has order
$\ell_1^k$ and
$v(\zeta-1)=1/(\ell_1^{k-1}(\ell_1-1))
\le1/(\ell_1-1)<1/e(w_1/\ell_1)$.
Both cases contradict the preceding bound. Thus every eigenvalue
is $1$. A finite-order matrix in characteristic zero is
semisimple, so $g=1$.

Now let $y\in\Gp(\Q)\cap xK(\mathfrak m)x^{-1}$ have finite order.
The $w_1$-component of $x^{-1}yx$ is in the displayed local
subgroup, since $\mathfrak N\mid\mathfrak m$, and is therefore
$1$. Hence $y_{w_1}=1$. Every entry of $y-1$ lies in $E$ and
maps to zero in the field $E_{w_1}$; the map
$E\hookrightarrow E_{w_1}$ is injective. Thus $y=1$.
\end{proof}
We call $\mathfrak N$ \emph{neat in the sense used here} if it
satisfies the place condition of the lemma. At every deeper
$K(\mathfrak m)$, the lemma gives torsion-freeness of the rational
arithmetic stabilisers. Step~4 of \cref{p8:mod:prop:rep} proves
that objects of $\mathcal M_{K(\mathfrak m),E}$ have no nontrivial
automorphisms; its argument in characteristic $p$ uses the
$w_1$-component with $\ell_1\ne p$. In the seed the place
condition holds by \cref{p8:mod:rem:neat}. The same rational
rigidity gives the formal proof's rigidity condition: a level automorphism of a
moduli point has finite order as an automorphism of its polarised
abelian variety, and its rational matrix lies in a conjugate of
$K(\mathfrak N)$.

\begin{theorem}[\GeometryTag{GEO}\enspace I1]\label{p8:mod:thm:I1}
Let $w$ be a safe place above $p$, and assume \emph{(Neat$_w$)}: $\mathfrak N\in w_1$ for some place $w_1$ above a prime $\ell_1\neq p$ with $e(w_1/\ell_1)<\ell_1-1$ (see
\cref{p8:mod:rem:neat}). Then $\mathcal M_w$ is representable by a scheme, again denoted $\mathcal M_w$, which is smooth
and projective over $\OEw$ of relative dimension $n-1$; its generic fibre represents $\mathcal M_E$. Consequently $\mathcal Z_w$ and every $\mathcal Z_{w,\mathfrak m}$ are smooth and
projective over $\OEw$, $\mathcal Z_w$ of relative dimension $(n-1)+\nu g$.
\end{theorem}
No hypothesis on $e(w/p)$, $f(w/p)$ or on $p$ (including $p=2$) is made. The proof occupies the rest of this section.

\begin{remark}[the auxiliary-place rigidity hypothesis]\label{p8:mod:rem:neat} The formal proof assumes rational signed-frame rigidity. Representability of $\mathcal M_w$ also needs absence of automorphisms in characteristic $p$; Step~4 of \cref{p8:mod:prop:rep} obtains it from the torsion-free $w_1$-component when $\ell_1\ne p$.
In the formal proof, $\mathfrak N$ lies in an auxiliary split place $w_1$ of prime norm $\ell_1$, chosen among the
places of prime norm subject to finitely many cofinite conditions. We add the cofinite condition $\ell_1>[E:\Q]+1$. Then
$e(w_1/\ell_1)\le[E:\Q]<\ell_1-1$, so (Neat$_w$) holds for every safe place $w$ not above $\ell_1$.
We do \emph{not} change the formal proof's level. Instead, \cref{p8:mod:thm:I1} and everything built on it are used only at the safe places not above
$\ell_1$. This suffices for the seed. The Frobenius places are chosen off the $K_0$-places $u_1,\bar u_1$ below $w_1$ and $\bar w_1$
. The places $v$ and $w'$ lie over split $K_0$-places different from $u_1$ and
$\bar u_1$ , hence over primes $\ne\ell_1$.
(Here $u_1$ is split, so that $u_1,\bar u_1$ are the only $K_0$-places above $\ell_1$: $w_1$ has residue degree one over $\ell_1$ and $d_0\notin w_1$
(by the condition on the auxiliary place), so $\ell_1$ is unramified and not inert in $K_0$.)
The Galois-representation statement obtained from the model (stated by the formal proof at all safe places) is therefore stated here for the safe places not above $\ell_1$. This is a departure from the formal proof.
\end{remark}

\subsubsection{The Lie algebra at $p$}
Fix an embedding $\iota_w\colon\overline{\Q}\to\overline{\Q}_p$ ($\overline\Q$ the algebraic closure of $\tau_0(E)$ in $\mathbb C$) such that $\iota_w\tau_0$ induces $w$. Every
$\sigma\in\mathrm{Hom}(E,\mathbb C)=\mathrm{Hom}(E,\overline\Q)$ gives $\iota_w\sigma\colon E\to\overline\Q_p$, inducing a place $v(\sigma)\mid p$; all embeddings
$E\to\overline\Q_p$ arise once. Since $\iota_w\tau_0|_{K_0}$ induces $u\neq\bar u$, $v(\sigma)\mid u$ iff $\sigma|_{K_0}=\tau_0|_{K_0}$, i.e.\ (by \eqref{p8:mod:eq:CM}) iff
$\sigma\in\{\tau_0\}\cup\{c\Phi_v\}_{v\neq v_0}$. Hence
\begin{equation}\label{p8:mod:eq:dsum}
\sum_{v(\sigma)=v'}d_\sigma=\begin{cases}1,& v'=w,\\ 0,& v'\mid u,\ v'\neq w,\end{cases}
\end{equation}
because $d_{\tau_0}=1$, $v(\tau_0)=w$ and $d_{c\Phi_v}=0$.

\begin{lemma}[\GeometryTag{GEO}\enspace Lie algebra decomposition]\label{p8:mod:lem:lie}
Let $S$ be an $\OEw$-scheme on which $p$ is locally nilpotent, or the spectrum of a complete discrete valuation ring over $\OEw$ with residue
characteristic $p$ (i.e.\ the closed point maps to $w$), and let $M$ be a locally free
$\cO_S$-module of finite rank with an action of $\cO_E$ satisfying $\det_{\cO_S}(\sum X_i e_i\mid M)=f(X)$. For a place $v'\mid p$ let $\varepsilon_{v'}\in\cO_E\otimes\mathbb Z_p$
be the idempotent of $\cO_{E_{v'}}$ and $M_{v'}=\varepsilon_{v'}M$. Then $M_{v'}=0$ for $v'\mid u$, $v'\ne w$, and $M_w$ is locally free of rank one over $\cO_S$, with $\cO_{E_w}$ acting
through the structure map $\cO_{E_w}\to\cO_S$.
\end{lemma}
\begin{proof}
In both cases $\cO_S$ is a $\mathbb Z_p$-algebra (locally, for nilpotent $p$; by completeness for the valuation ring), so $\cO_E\otimes\mathbb Z_p$ acts and $M=\bigoplus_{v'}M_{v'}$
with each $M_{v'}$ locally free (a direct summand). The determinant identity, an identity of polynomials, gives for every $\theta=\sum x_ie_i\in\cO_E\otimes\mathbb Z_p$
($x_i\in\mathbb Z_p$) and every polynomial variable $t$: $\det(\theta\mid M\otimes\cO_S[t])=f(x)$, where $f(x)$ is computed in $\iota_w\tau_0(\cO_{E_w})[t]$ as
$\prod_\sigma(\iota_w\sigma(\theta))^{d_\sigma}$, $\iota_w\sigma$ extended continuously to $\cO_E\otimes\mathbb Z_p$ (this is the identity of \cref{p8:mod:lem:reflex} read after
$\iota_w$; the coefficients of $f$ lie in $\tau_0(\cO_E)\subset\cO_{E_w}$, mapped to $\cO_S$ by the structure map).

(a) Take $\theta=t\varepsilon_{v'}+(1-\varepsilon_{v'})$. Then $\det(\theta\mid M)=t^{\rk M_{v'}}$, while $\iota_w\sigma(\theta)=t$ if $v(\sigma)=v'$ and $1$ otherwise, so
$f=t^{\sum_{v(\sigma)=v'}d_\sigma}$. By \eqref{p8:mod:eq:dsum}, $\rk M_{v'}=0$ for $v'\mid u$, $v'\ne w$, and $\rk M_w=1$.

(b) $M_w$ is invertible, so $\cO_{E_w}$ acts on it through a ring homomorphism $\chi\colon\cO_{E_w}\to\cO_S$. Take $\theta=\varepsilon_w(1+t\,b)+(1-\varepsilon_w)$, $b\in\cO_{E_w}$: then
$\det(\theta\mid M)=1+t\chi(b)$, and $f=\prod_{v(\sigma)=w}(1+t\,\iota_w\sigma(b))^{d_\sigma}=1+t\,\iota_w\tau_0(b)$, as $\tau_0$ is the only $\sigma$ with $v(\sigma)=w$ and $d_\sigma\neq0$.
So $\chi(b)$ is the image of $b$ under the structure map.
\end{proof}

\begin{corollary}[\GeometryTag{GEO}]\label{p8:mod:cor:etale}
For $(A,\lambda,\iota,\eta^p)$ as in \cref{p8:mod:def:M}(i)--(iv) over $S$ with $p$ locally nilpotent: $A[v^\infty]$ is étale for $v\in\Sigma_w$; $A[w^\infty]$ is a Barsotti--Tate
$\cO_{E_w}$-module of height $n$ (as $\cO_{E_w}$-module) and dimension one, with $\cO_{E_w}$ acting on its Lie algebra through the structure map (i.e.\ a Barsotti--Tate
$\cO_{E_w}$-module in the sense of \cite[p.~28]{HarrisTaylor1999pre}).
\end{corollary}
\begin{proof}
$\Lie A[v^\infty]=(\Lie A)_v$; apply \cref{p8:mod:lem:lie} and \ref{p8:mod:B-sch}(f). Height: it suffices to treat a geometric point, $S=\Spec k$. Since $\cO_E\otimes\mathbb Z_p=
\prod_{v\mid p}\cO_{E_v}$, $A[v^\infty]$ is a Barsotti--Tate $\cO_{E_v}$-module of some $\cO_{E_v}$-height $h_v$ (its $v$-torsion has order $|k(v)|^{h_v}$). Choose $b\in\cO_E$ with $v'(b)=1$ for one
place $v'\mid p$ and $b$ a unit at the other places above $p$ (approximation). The $p$-part of $\deg\iota(b)=|\ker\iota(b)|$ is $\prod_{v\mid p}|\cO_{E_v}/b|^{h_v}=|k(v')|^{h_{v'}}$. On the other hand
$\deg\iota(b)=\det(V_\ell\iota(b))$ for a prime $\ell\ne p$ (\ref{p8:mod:B-AV}), and $V_\ell A\simeq(E\otimes\Q_\ell)^n$ as $E$-module by an
$\cO_E$-equivariant lift $L\otimes\widehat{\mathbb Z}^p\simeq T^pA$ of $\eta^p$ at the geometric point \cite[Lemma~1.3.6.5, p.~31]{Lan2008thesis}, so $\deg\iota(b)=|N_{E/\Q}(b)|^n$, whose $p$-part is
$|k(v')|^n$. Hence $h_{v'}=n$.
\end{proof}

\subsubsection{Representability and quasi-projectivity}

\begin{proposition}[\GeometryTag{GEO}]\label{p8:mod:prop:rep}
$\mathcal M_w$ is representable by a quasi-projective $\OEw$-scheme, separated and of finite type; $\mathcal M_E$ is representable by its generic fibre.
\end{proposition}
\begin{proof}
\emph{Step 1 (Siegel moduli).} $(L,\psi)$, with $L$ viewed as a $\mathbb Z$-lattice of rank $2g$, is a symplectic $\mathbb Z$-lattice with $[L^\#:L]=|T|$ prime to $p$. Choose a
real structure $h$ making it a PEL-type $\mathbb Z$-lattice for $B=\Q$, $\cO=\mathbb Z$, symplectic type (any symplectic real space admits one). For this datum $p$ is a good prime in the
sense of \cite[Def.~1.4.1.1, p.~34]{Lan2008thesis} ($\mathrm{Disc}=1$, $I_{\mathrm{bad}}=1$ for symplectic type, $p\nmid[L^\#:L]$).
Fix an integer $N\ge3$ prime to $p$ such that the prime-to-$p$ part of $\mathfrak N$ divides $N$, so that $K(N)^p\subset K(\mathfrak N)^p$, and
let $H\subset\mathrm{GSp}(L\otimes\widehat{\mathbb Z}^p)$ be the principal congruence subgroup of level $N$. It is neat
\cite[Rem.~1.4.1.9, p.~35]{Lan2008thesis} (Serre's lemma, see \ref{p8:mod:B-AV}). By \cite[Thm.~1.4.1.11, p.~35]{Lan2008thesis} and
\cite[Cor.~7.2.3.10, p.~197]{Lan2008thesis}, $\mathcal M^{\mathrm{Sie}}_H$ is a quasi-projective scheme over $\mathbb Z_{(p)}$. Its objects are
$(A,\lambda,\alpha_N)$ with $\alpha_N$ a symplectic-liftable principal level-$N$ structure \cite[Def.~1.4.1.2, Rem.~1.4.1.6, p.~34]{Lan2008thesis}.

\emph{Step 2 (adding $\iota$).} Over $\mathcal M^{\mathrm{Sie}}_H$ with universal $(A,\lambda)$, the functor of $\cO_E$-endomorphism structures $\iota$ of $(A,\lambda)$ (ring maps
$\cO_E\to\End(A)$ with $\lambda\iota(b)=\iota(\bar b)^\vee\lambda$) is representable by a scheme finite over $\mathcal M^{\mathrm{Sie}}_H$
\cite[Prop.~1.3.3.7, p.~28]{Lan2008thesis} (proved there; the proof uses Hilbert schemes after Mumford's GIT). Base change to $\OEw$.

\emph{Step 3 (conditions).} Let $S_1$ be the finite $\mathcal M^{\mathrm{Sie}}_H\otimes\OEw$-scheme of Step~2, with universal $(A,\lambda,\iota,\alpha_N)$.
(a) The determinant condition defines a closed subscheme $S_2\subset S_1$.
(b) The condition $\alpha_N\circ e_i=\iota(e_i)\circ\alpha_N$ for a $\mathbb Z$-basis $(e_i)$ of $\cO_E$ is an equality of two morphisms
$(L/NL)_{S_2}\to A[N]$ of finite étale $S_2$-schemes. It holds on an open and closed subscheme $S_3\subset S_2$.
(c) Let $S_4\subset S_3$ be the union of the connected components of $S_3$ on which $\alpha_N$ is symplectic-liftable as an $\cO_E$-equivariant
isomorphism \cite[Def.~1.3.6.2, p.~31]{Lan2008thesis}. By \cite[Lemma~1.3.6.6, p.~31; Cor.~1.3.6.7, p.~32]{Lan2008thesis}, applied with $\mathcal O=\cO_E$
to the locally noetherian $S_3$, liftability at one geometric point implies liftability on its whole connected component. So $S_4$ is open and
closed in $S_3$.
(d) Over $S_4$, for $v\in\Sigma_w$, the group scheme $A[v^{m_v}]$ is finite flat
(a direct factor of the kernel of $\iota(b)$, for $b\in\cO_E$ with $v(b)=m_v$ and $b$ a unit at the other places above $p$; $\iota(b)$ is an
isogeny, as $\iota(b')\iota(b)=[\mathrm N_{E/\Q}(b)]$ with $b'=\mathrm N_{E/\Q}(b)/b\in\cO_E$, so its kernel is finite flat
\cite[Lemma~1.3.1.11, p.~25; Cor.~1.3.1.12, p.~26]{Lan2008thesis}), and it is unramified at every point: at points of
characteristic $p$ by \cref{p8:mod:cor:etale} applied over the residue field, and trivially at points of characteristic $0$. So it is finite
étale, and $\mathrm{Isom}_{\cO_{E_v}}((\cO_{E_v}/v^{m_v})^n,A[v^{m_v}])$ is finite étale over $S_4$. Let $\mathcal M'$ be the fibre product of
these schemes over $S_4$.
Then $\mathcal M'$ is finite over $\mathcal M^{\mathrm{Sie}}_H\otimes\OEw$, hence quasi-projective. It represents the functor $\mathcal M'_w$ of tuples
$(A,\lambda,\iota,\alpha_N,(\alpha_v)_v)$ with (i)--(iii) of \cref{p8:mod:def:M}, $\alpha_N$ an $\cO_E$-equivariant, $\cO_E$-symplectic-liftable
principal level-$N$ structure, and $\alpha_v$ as in (v). Indeed, an $\cO_E$-liftable $\alpha_N$ is in particular $\mathbb Z$-liftable, so
$(A,\lambda,\alpha_N)$ is an object of $\mathcal M^{\mathrm{Sie}}_H$, and (a)--(d) cut out exactly these tuples.

\emph{Step 4 (descent to $K(\mathfrak N)$).} $\Delta:=K(\mathfrak N)^p/K(N)^p$ is finite ($K(N)^p$ is normal in $\Gp(\widehat{\mathbb Z}^p)$). It acts on
$\mathcal M'$ by $\alpha_N\mapsto\alpha_N\circ\delta$, which preserves $\cO_E$-liftability. By \cite[Def.~1.3.7.3, Lemma~1.3.7.5, p.~32]{Lan2008thesis},
the forgetful map $\mathcal M'_w\to\mathcal M_w$ is a $\Delta$-torsor of étale sheaves.
\emph{The action is free on geometric points.} Suppose $\delta$ fixes the point $(A,\lambda,\iota,\alpha_N,\alpha)$ over an algebraically closed field
$k$. Then there is an automorphism $\gamma$ of $(A,\lambda,\iota)$ with $\gamma\circ\alpha_N=\alpha_N\circ\delta$ and $\gamma\circ\alpha_v=\alpha_v$.
$\gamma$ has finite order, since $\mathrm{Aut}(A,\lambda)$ is finite (\ref{p8:mod:B-AV}). Let $\eta\colon L\otimes\widehat{\mathbb Z}^p\to T^pA$ be an
$\cO_E$-symplectic lift of $\alpha_N$ \cite[Lemma~1.3.6.5, p.~31]{Lan2008thesis}. Then $g:=\eta^{-1}\gamma\eta\in\Gp(\widehat{\mathbb Z}^p)$ has
finite order and reduces modulo $N$ to $\delta$, so $g\in K(\mathfrak N)^p$. By (Neat$_w$) and \cref{p8:mod:lem:neat}, the component of $g$ at
$w_1\nmid p$ is $1$, i.e.\ $\gamma$ acts trivially on $V_{w_1}A:=\varepsilon_{w_1}V_{\ell_1}A$.
Let $B:=(\gamma-1)(A)$. It is an abelian subvariety of $A$, stable under $\iota(\cO_E)$ because $\gamma$ commutes with $\iota$, and
$V_{\ell_1}B=(\gamma-1)V_{\ell_1}A$ has zero component at $w_1$. If $B\neq0$, then $V_{\ell_1}B$ is free of positive rank over
$E\otimes\Q_{\ell_1}$ (\ref{p8:mod:B-AV}), so its $w_1$-component is non-zero: a contradiction. Hence $B=0$, $\gamma=1$, $\alpha_N\circ\delta=\alpha_N$,
and $\delta=1$ in $\Delta$.
The same argument shows that objects of $\mathcal M_w$ over an algebraically closed field have no automorphisms; by rigidity
(\ref{p8:mod:B-sch}(i)) objects of $\mathcal M_w$ and of $\mathcal M'_w$ over any $S$ have none, so an isomorphism between two
objects is unique when it exists. By \ref{p8:mod:B-sch}(a) the quotient $Y:=\mathcal M'/\Delta$ exists and is quasi-projective,
and $\pi\colon\mathcal M'\to Y$ is finite étale and a principal covering with group $\Delta$, so
$\mathcal M'\times_Y\mathcal M'\simeq\Delta\times\mathcal M'$; $\pi$ is finite locally free and surjective (\ref{p8:mod:B-sch}(a)).
\emph{An object over $Y$.} Let $x'$ be the universal object over $\mathcal M'$ and $x$ the object of $\mathcal M_w$ obtained by
replacing $\alpha_N$ by its $K(\mathfrak N)^p$-orbit. For $\delta\in\Delta$, $\delta^*x'$ is $x'$ with $\alpha_N$ replaced by
$\alpha_N\circ\delta$, so there is a unique isomorphism $\delta^*x\simeq x$; by uniqueness these satisfy the cocycle condition,
i.e.\ they form a descent datum on $x$ relative to $\pi$. The abelian scheme of $x'$ carries the $\mathcal M'$-ample invertible sheaf
$(\mathrm{Id},\lambda)^*\mathcal P$ \cite[Prop.~1.3.2.15]{Lan2008thesis}, so it descends along $\pi$ (\ref{p8:mod:B-sch}(j)); the group
law, $\lambda$ and $\iota$ descend as morphisms, and the level data as $\Delta$-invariant sections of finite étale schemes
(\ref{p8:mod:B-sch}(j)). The descended group scheme is an abelian scheme (proper, smooth of relative dimension $g$ by \ref{p8:mod:B-sch}(j);
its geometric fibres are those of the abelian scheme of $x'$), $\lambda$ is a polarisation and the determinant condition holds (both
are checked after the faithfully flat $\pi$). This gives $\bar x\in\mathcal M_w(Y)$.
\emph{$Y$ represents $\mathcal M_w$.} Let $x_S\in\mathcal M_w(S)$. On an étale covering $\{S_i\to S\}$, $x_S$ has a member
$\alpha_N$ of its level structure \cite[Def.~1.3.7.6]{Lan2008thesis}, giving $S_i\to\mathcal M'\to Y$; on $S_i\times_SS_j$ two
such members differ étale locally by an element of $\Delta$, so the two maps to $Y$ agree, and the maps glue to $f\colon S\to Y$
(\ref{p8:mod:B-sch}(j)), which does not depend on the choices. On each $S_i$, $f^*\bar x\simeq x_S$; these isomorphisms are
unique, hence agree on overlaps and glue (\ref{p8:mod:B-sch}(j)). Conversely, a morphism $f\colon S\to Y$ lifts to
$\mathcal M'$ after the finite étale surjective base change $S\times_Y\mathcal M'\to S$, so $f$ is the morphism attached to
$f^*\bar x$. Hence $Y$ represents $\mathcal M_w$, and $\mathcal M'\to\mathcal M_w$ is finite étale.
Over $E$, the same construction with $p$ included in the level gives $\mathcal M_E$, which by \cref{p8:mod:def:M} is the generic fibre.
\end{proof}

\subsubsection{Properness}
\begin{proposition}[\GeometryTag{GEO}]\label{p8:mod:prop:proper}
$\mathcal M_w$ is proper over $\OEw$; hence (by \cref{p8:mod:prop:rep} and \ref{p8:mod:B-sch}(g)) projective.
\end{proposition}
\begin{proof}
$\mathcal M_w$ is separated and of finite type (\cref{p8:mod:prop:rep}); we check the existence part of the valuative criterion in the form \ref{p8:mod:B-sch}(c). Let $V$ be a complete
discrete valuation ring over $\OEw$ with fraction field $F$ and algebraically closed residue field $k$, and $(A,\lambda,\iota,\eta)\in\mathcal M_w(F)$ (for $F$ of characteristic $0$
the level structure is the $E$-version).
By \ref{p8:mod:B-SS}, after a finite extension of $F$ and replacing $V$ by its integral closure in it (again a complete discrete
valuation ring with algebraically closed residue field, \ref{p8:mod:B-sch}(c); again called $V$, $F$), the neutral component
$\mathcal N_k^0$ \cite[Tag~0B7R, Prop.~39.7.11]{Stacks} of the special fibre of the Néron model $\mathcal N$ of $A$ over $V$ is an
extension of an abelian variety by a torus. By the Néron mapping property (\ref{p8:mod:B-ext}(a), $\mathcal N$ being smooth over
$V$) each $\iota(b)$ extends uniquely to an endomorphism of $\mathcal N$, and uniqueness makes $b\mapsto\iota(b)$ a ring
homomorphism $\cO_E\to\End(\mathcal N)$; every endomorphism of $\mathcal N_k$ maps $\mathcal N_k^0$ (connected, containing the
unit) into $\mathcal N_k^0$.

\emph{The torus part vanishes.} Let $T\subset\mathcal N_k^0$ be the torus part (the largest smooth connected affine subgroup, \cite[Rem.~3.3.1.2, p.~69]{Lan2008thesis}). Every endomorphism
of $\mathcal N_k^0$ maps $T$ onto a smooth connected affine subgroup, hence into $T$; so $\cO_E$ acts on $T$ and on its character group $X(T)$, a free $\mathbb Z$-module of rank $t=\dim T$, which is
therefore a finitely generated torsion-free, hence projective, $\cO_E$-module, of some rank $r$; then $X(T)^\vee=\mathrm{Hom}(X(T),\mathbb Z)$ is projective of rank $r$ too, and
$\Lie T=X(T)^\vee\otimes_{\mathbb Z}k$ as $\cO_E\otimes k$-module. Let $w'\neq w$ be a place above $u$ (\cref{p8:mod:lem:second}). Since $X(T)^\vee\otimes\mathbb Z_p\simeq
\prod_{v\mid p}\cO_{E_v}^r$, $(\Lie T)_{w'}\simeq(\cO_{E_{w'}}\otimes_{\mathbb Z_p}k)^r$, which is nonzero if $r>0$. On the other hand $\Lie\mathcal N$ is a free $V$-module with
$\cO_E$-action and $\Lie\mathcal N\otimes F=\Lie A$; the determinant of $\sum X_ie_i$ on the free module $\Lie\mathcal N$ equals that on $\Lie A$, i.e.\ $f(X)$. So \cref{p8:mod:lem:lie}
applies to $M=\Lie\mathcal N$ over $V$ and to $M\otimes k=\Lie\mathcal N_k=\Lie\mathcal N_k^0$ over $k$, giving $(\Lie\mathcal N_k)_{w'}=0$. As $\Lie T\subset\Lie\mathcal N_k^0$ $\cO_E$-equivariantly, $(\Lie T)_{w'}=0$,
so $r=0$, $T=0$. If $k$ has characteristic $0$ ($V$ an $E$-algebra), argue instead with $E\otimes k=\prod_\sigma k$: $\Lie\mathcal N_k=\bigoplus_\sigma(\Lie)_\sigma$ with
$\dim(\Lie)_\sigma=d_\sigma$ (determinant condition), while $(\Lie T)_\sigma=X(T)^\vee\otimes_{\cO_E,\sigma}k$ has dimension $r$ for every $\sigma$; take $\sigma=c\Phi_v$ with $v\neq v_0$ ($E$ has at
least two infinite places), where $d_\sigma=0$; so $r=0$.

So $\mathcal N_k^0$ is an abelian variety; by \ref{p8:mod:B-ext}(c) ($V$ complete), $\mathcal N$ is an abelian scheme. By
\ref{p8:mod:B-ext}(b) the abelian scheme $\mathcal N^\vee$ is the Néron model of its generic fibre, so by
\ref{p8:mod:B-ext}(a) $\lambda$ extends to $\mathcal N\to\mathcal N^\vee$, a polarisation by
\ref{p8:mod:B-pol}, of the same degree (prime to $p$); the Rosati condition and the determinant condition hold on $\mathcal N$ because they hold on the generic fibre and $V$ is a domain
(for the determinant, as above). The prime-to-$p$ torsion and $\mathcal N[v^m]$ ($v\in\Sigma_w$; finite flat over $V$, étale over the closed point by \cref{p8:mod:cor:etale} and over the
generic point by the same corollary if $F$ has characteristic $p$ and by Cartier's theorem \cite[\S11, Theorem,
p.~101]{Mumford1970AV} if it has characteristic $0$, hence étale, \cite[Exp.~I, Prop.~3.1, Déf.~4.1]{SGA1recomp}) are finite étale over $V$, so $\eta^p$ and
$\alpha_v$ extend uniquely (specialisation of finite étale schemes over the strictly henselian $V$;
the extended level-$N$ structures are $\cO_E$-equivariant, an equality of morphisms of finite étale $V$-schemes which holds on the generic fibre,
and symplectic-liftable by \cite[Cor.~1.3.6.7, p.~32; Lemma~1.3.6.6, p.~31]{Lan2008thesis}, $\Spec V$ being connected). This is a $V$-point extending the given $F$-point.
\end{proof}

\subsubsection{Smoothness}
\begin{proposition}[\GeometryTag{GEO}]\label{p8:mod:prop:smooth}
$\mathcal M_w$ is smooth over $\OEw$ of relative dimension $n-1$.
\end{proposition}
\begin{proof}
\emph{Special fibre.} Let $s$ be a closed point of $\mathcal M_w\otimes k(w)$, $\bar s$ a geometric point over it with residue field $\bar k=\overline{\mathbb F}_q$ ($q=|k(w)|$),
$\mathcal C$ the category of complete local $\widehat{\cO}^{\mathrm{nr}}_{E_w}$-algebras with residue field $\bar k$, and $D$ the functor on Artinian objects of $\mathcal C$ of
deformations of the tuple $x_{\bar s}=(A,\lambda,\iota,\eta^p,\alpha)$. As $\mathcal M_w$ represents $\mathcal M_w$, $D$ is pro-represented by the completed local ring
$\widehat{\cO}_{\mathcal M_w\otimes\widehat{\cO}^{\mathrm{nr}},\bar s}$. We compute $D$.
\begin{enumerate}[label=(\alph*)]
\item The level data $\eta^p$, $\alpha_v$ are isomorphisms with finite étale group schemes; they lift uniquely along any deformation (\ref{p8:mod:B-sch}(f)), so may be dropped
(liftability in the sense of \cite[Def.~1.3.6.2, p.~31]{Lan2008thesis} depends only on the geometric point, \cite[Lemma~1.3.6.6, p.~31]{Lan2008thesis}, and an
Artinian local base has one).
\item By Serre--Tate \ref{p8:mod:B-ST}, deformations of $(A,\lambda,\iota)$ are deformations of $(A[p^\infty],\lambda,\iota)$.
\item $\cO_{K_0}\otimes\mathbb Z_p=\mathbb Z_p\times\mathbb Z_p$ (Lemma~\ref{p8:mod:lem:safe}) splits $A[p^\infty]=A[u^\infty]\times A[\bar u^\infty]$. The polarisation has degree prime to $p$ and
$\lambda\iota(b)=\iota(\bar b)^\vee\lambda$, so $\lambda$ induces an isomorphism $A[\bar u^\infty]\xrightarrow{\sim}A[u^\infty]^\vee$ (Cartier dual, with $\cO_E$ acting through $c$). Hence a
deformation of $(A[p^\infty],\lambda,\iota)$ is the same as a deformation of $(A[u^\infty],\iota)$: given the latter,
put $A[\bar u^\infty]:=A[u^\infty]^\vee$ and let $\lambda$ be the alternating pairing: the identity on $A[\bar u^\infty]$ and
$-\mathrm{can}\colon A[u^\infty]\to A[u^\infty]^{\vee\vee}$ on $A[u^\infty]$. It lifts $\lambda_0$, since over $\bar k$ the
$u$-component of $\lambda_0$ is minus the dual of its $\bar u$-component (the consequence of Oda's second diagram in
\ref{p8:mod:B-ST}, as $\lambda_0$ is symmetric); by \ref{p8:mod:B-ST} it is a polarisation. This is inverse to restriction.
\item $\cO_E\otimes_{\cO_{K_0}}\cO_{K_0,u}=\prod_{v\mid u}\cO_{E_v}$ splits $A[u^\infty]=\prod_{v\mid u}A[v^\infty]$. Let $D_u$ be the functor of deformations of $(A[u^\infty],\iota)$ such that
$\Lie A[v^\infty]=0$ for $v\in\Sigma_w$ and $\Lie A[w^\infty]$ is free of rank one with $\cO_{E_w}$ acting through the structure map. By \cref{p8:mod:lem:lie}, (c) maps $D$ into $D_u$, injectively. For
$v\in\Sigma_w$, $A[v^\infty]$ is étale over every point of $D_u$ and deforms uniquely (\ref{p8:mod:B-sch}(f)); so $D_u$ is the functor of deformations of the Barsotti--Tate $\cO_{E_w}$-module
$G=A_{\bar s}[w^\infty]$ with one-dimensional Lie algebra and strict action. We show below that $D=D_u$, i.e.\ that the determinant condition holds automatically on the $\bar u$-side.
\item Over $\bar k$, $G\simeq G^0\times(E_w/\cO_{E_w})^{j}$ with $G^0$ formal of $\cO_{E_w}$-height $h$, $h+j=n$ \cite[p.~32]{HarrisTaylor1999pre} (citing Drinfeld, Prop.~1.7).
By \ref{p8:mod:B-BT}, $D_u$ is the functor of deformations of the divisible $\cO_{E_w}$-module $G$ in the sense of \cite[\S4, subsection V), p.~607]{Drinfeld1974}, where $\cO=\cO_{E_w}$ is the
ring of integers of an arbitrary non-archimedean local field (\cite[\S1, subsection V), p.~597]{Drinfeld1974}: ``from here on $\cO$ is the ring of integers of a local non-archimedean field
$K$''), with no condition on ramification. By \cite[Prop.~4.5, p.~608]{Drinfeld1974} with level $n=0$, $D_u$ is pro-represented by $E_0=D_0[[d_1,\dots,d_j]]$, $D_0=
\widehat{\cO}^{\mathrm{nr}}[[t_1,\dots,t_{h-1}]]$ \cite[Prop.~4.2, p.~604]{Drinfeld1974}; Drinfeld states ``$E_0$ is smooth over $\widehat{\cO}^{\mathrm{nr}}$''. Its relative dimension is
$(h-1)+j=n-1$. The same statement in Barsotti--Tate language: \cite[pp.~32--33]{HarrisTaylor1999pre} (``$\mathrm{Hom}(TH_0,\widetilde\Sigma_{K,g})\cong\Spf\widehat{\cO}^{\mathrm{nr}}_K[[T_2,\dots,T_{g+h}]]$'').
\end{enumerate}
\emph{$D=D_u$.} Let $R_u\simeq\widehat{\cO}^{\mathrm{nr}}_{E_w}[[t_1,\dots,t_{n-1}]]$ pro-represent $D_u$, and let $(\mathcal A,\lambda,\iota)$ be the corresponding formal deformation of $(A,\lambda,\iota)$
(by (b), (c)); it is algebraisable to an abelian scheme over $\Spec R_u$ (\ref{p8:mod:B-sch}(h)). The determinant condition is the vanishing of the coefficients $c_k\in R_u$ of
$\det(\sum X_ie_i\mid\Lie\mathcal A)-f$. $R_u$ is a domain of characteristic $0$ and of cardinality of the continuum, so an algebraic closure of its fraction field embeds into $\mathbb C$ by a map extending $\tau_0$ on $E$
(an algebraically closed field of characteristic $0$ and transcendence degree at most the continuum embeds into $\mathbb C$, extending any embedding of an algebraic subfield). Under this embedding the
$\cO_E\otimes\mathbb Z_p$-action decomposes $\Lie\mathcal A_{\mathbb C}$ by embeddings $\sigma$, and $\cO_{E_w}$ acting through the structure map means acting through $\tau_0$. Over $\mathbb C$, $\Lie\mathcal A_{\mathbb C}=\bigoplus_\sigma(\Lie)_\sigma$ and $\dim(\Lie)_\sigma+\dim(\Lie)_{c\sigma}=n$ for every $\sigma$ (\ref{p8:mod:B-Rie}: $H_1(\mathcal A_{\mathbb C},\Q)\otimes\mathbb C=
\Lie\oplus\overline{\Lie}$, and $H_1(\mathcal A_{\mathbb C},\Q)$ is free of rank $n$ over $E$ by the prime-to-$p$ level structure). The conditions defining $D_u$ give $\dim(\Lie)_\sigma=d_\sigma$ for
$\sigma$ with $v(\sigma)\mid u$ (\eqref{p8:mod:eq:dsum}, \cref{p8:mod:lem:lie}(b) in characteristic~$0$), and $d_{c\sigma}=n-d_\sigma$ for all $\sigma$. So the determinant condition holds over $\mathbb C$,
the $c_k$ vanish in $\mathbb C$, hence in $R_u$. Thus the algebraised deformation lies in $\mathcal M_w$ (after adding the uniquely lifted level data) and $D=D_u$.

So $\widehat{\cO}_{\mathcal M_w\otimes\widehat\cO^{\mathrm{nr}},\bar s}$ is a power series ring in $n-1$ variables over $\widehat{\cO}^{\mathrm{nr}}_{E_w}$, and $\mathcal M_w$ is smooth of relative
dimension $n-1$ at $s$ (\ref{p8:mod:B-sch}(b)).
(In detail: put $\Lambda=\OEw$, $\widehat\Lambda=\widehat\cO^{\mathrm{nr}}_{E_w}$, $B=\cO_{\mathcal M_w,s}$ and $B'$ the local ring of
$\mathcal M_w\otimes\widehat\Lambda$ at $\bar s$. The completion $\widehat{B'}\simeq\widehat\Lambda[[t_1,\dots,t_{n-1}]]$ is flat over $\Lambda$, and $B'\to\widehat{B'}$
and $B\to B'$ are faithfully flat, so $B'$ and then $B$ are flat over $\Lambda$ (if $N\to N'$ is injective, so is $B\otimes N\to B\otimes N'$, as it is
after the faithfully flat $\otimes_BB'$). Reducing modulo the maximal ideal of $\Lambda$, which generates that of $\widehat\Lambda$, the completed local
ring of $\mathcal M_w\otimes\bar k$ at $\bar s$ is $\bar k[[t_1,\dots,t_{n-1}]]$, so $\cO_{\mathcal M_w\otimes\bar k,\bar s}$ is regular, and $\mathcal M_w\otimes\bar k$
is smooth over $\bar k$ at $\bar s$ by \cite[Exp.~II, Cor.~5.3]{SGA1recomp}. The same holds at the finitely many points above $s$ (the computation
above applies to each geometric point over $s$), hence on an open $U\otimes\bar k$, $U\ni s$ open (the image of the closed complement of the smooth
locus under the integral map $\mathcal M_w\otimes\bar k\to\mathcal M_w\otimes k(w)$ is closed); smooth schemes are regular (loc.\ cit.), so the fibre
$\mathcal M_w\otimes k(w)$ is smooth at $s$ (Exp.~II, Thm.~5.5(iv), $\bar k$ perfect), and $\mathcal M_w$ is smooth at $s$ by Exp.~II, Thm.~2.1, of
relative dimension $\dim_s(\mathcal M_w\otimes k(w))=n-1$.) The smooth locus is open; it contains all closed points of the special fibre, hence the special fibre (a finite type $k(w)$-scheme is
Jacobson). Every point of the generic fibre specialises to a point of the special fibre, as $\mathcal M_w$ is proper over the discrete valuation ring $\OEw$ (\cref{p8:mod:prop:proper}); an open set
containing a point contains its generisations. So $\mathcal M_w$ is smooth of relative dimension $n-1$ everywhere.
\end{proof}

\begin{proof}[Proof of \cref{p8:mod:thm:I1}]
\cref{p8:mod:prop:rep,p8:mod:prop:smooth,p8:mod:prop:proper}. For $\mathcal Z_w$: an abelian scheme with a polarisation over a quasi-projective base is projective
(\cite[Prop.~1.3.2.15, p.~27]{Lan2008thesis}: $(\mathrm{Id},\lambda)^*\mathcal P$ is relatively ample), smooth of relative dimension $g$; fibre products of smooth projective schemes are smooth
projective and relative dimensions add. Same for $\mathcal Z_{w,\mathfrak m}$.
\end{proof}

\begin{remark}[what the formal proof does; departures]\label{p8:mod:rem:I1R}
The formal proof constructs its model as the reduced closure of theta values in a product of projective spaces, extending the abelian scheme by analytic good reduction and proving smoothness by a tangent bound. Here the moduli problem replaces that construction. Both routes use the second place of $E$ above $u$ supplied by $\mu_{5040}$ (\cref{p8:mod:lem:second}). The congruence relation is easier to state on the moduli model but requires its special-fibre description, which the formal proof avoids; the tangent computation is the same. Representability here uses the Siegel moduli space and \cite[Prop.~1.3.3.7, p.~28]{Lan2008thesis}, whereas the formal proof uses Kottwitz's relative representability \cite[p.~391]{Kottwitz1992}.
\end{remark}

\subsection{I3: complex uniformisation of points}\label{p8:mod:sec:I3}
From here to the end of the file, $w$ is a safe place satisfying (Neat$_w$) of \cref{p8:mod:thm:I1} (in the seed: a safe place not above
$\ell_1$, \cref{p8:mod:rem:neat}), so that $\mathcal M_w$, $\mathcal Z_w$ and the $\mathcal Z_{w,\mathfrak m}$ are the schemes of
\cref{p8:mod:thm:I1}; the only exception is \cref{p8:mod:lem:heckelegs}(a),(b), which hold at every safe place.
We treat I3 before I2 because the covers are built from it. Complex points are taken over $\Spec\mathbb C\to\Spec\OEw$ through $\tau_0$; they are points of the generic fibre
$\mathcal Z_E$, independent of $w$.

\begin{lemma}[\GeometryTag{GEO}]\label{p8:mod:lem:hermitian}
Every alternating $\Q$-bilinear form $\Psi$ on $E^n$ with $\Psi(bx,y)=\Psi(x,\bar by)$ is $\Psi(x,y)=\Tr_{E/\Q}(\xi\,y^{\mathsf H}\beta x)$ for a unique hermitian $\beta\in M_n(E)$.
\end{lemma}
\begin{proof}
For fixed $x,y$, $b\mapsto\Psi(bx,y)$ is $\Q$-linear on $E$, so equals $\Tr(b\,\xi\,h(x,y))$ for a unique $h(x,y)\in E$ (non-degeneracy of the trace form). $h$ is $E$-linear in $x$ and
$\bar{}$-linear in $y$ (from $\Psi(bx,y)=\Psi(x,\bar by)$), so $h(x,y)=y^{\mathsf H}\beta x$. Alternation: $\Tr(\xi y^{\mathsf H}\beta x)=-\Tr(\xi x^{\mathsf H}\beta y)=\Tr(\bar\xi\,
\overline{y^{\mathsf H}\beta^{\mathsf H}x})=\Tr(\xi\,y^{\mathsf H}\beta^{\mathsf H}x)$ for all $x,y$ (using $\bar\xi=-\xi$ and $\Tr(\bar a)=\Tr(a)$), so $\beta=\beta^{\mathsf H}$ by uniqueness.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}]\label{p8:mod:lem:iso-isometry}
If $z$ is a level-$K$ isomorphism $a\to a'$ with $K\subset\Gp(\widehat{\mathbb Z}):=\Gp(\Af)\cap\GL_n(\Ohat_E)$ and $\beta,\beta'$ are forms of the signed frames $x,x'$, then $z^{\mathsf H}\beta'z=\beta$.
\end{lemma}
\begin{proof}
$k:=x'^{-1}zx\in K$ has $r(k)\in\widehat{\mathbb Z}^\times$ (\cref{p8:mod:lem:Gpsi}). $x^{\mathsf H}(z^{\mathsf H}\beta'z)x=k^{\mathsf H}(x'^{\mathsf H}\beta'x')k=\varepsilon'r(k)$ and $x^{\mathsf H}\beta x=\varepsilon$, so
$z^{\mathsf H}\beta'z=c\beta$ with $c=\varepsilon'r(k)\varepsilon^{-1}\in E\cap\widehat{\mathbb Z}^\times$ scalar; $c\in E$ is a rational number (scalar and in $\Af^\times$ of $\Q$), and positive definiteness of
$\Phi_v(\beta),\Phi_v(\beta')$ at $v\neq v_0$ gives $c>0$. A positive rational number that is a unit at every prime is $1$.
\end{proof}

\begin{theorem}[\GeometryTag{GEO}\enspace I3]\label{p8:mod:thm:I3}
Let $K=K(\mathfrak m)$ with $\mathfrak N\mid\mathfrak m$ and the auxiliary-place hypothesis of \cref{p8:mod:lem:neat}. There is a map $a\mapsto[a]$ from moduli points to $\mathcal Z_{K,E}(\mathbb C)$ ($\mathcal Z_{K,E}$ the $\nu$-fold Kuga--Sato
variety over $\mathcal M_{K,E}$) such that:
\begin{enumerate}[label=(\roman*)]
\item every $\mathbb C$-point is some $[a]$;
\item $[a]=[a']$ iff there is a level-$K$ isomorphism $a\to a'$;
\item for $\mathfrak m'$ with $\mathfrak N\mid\mathfrak m'$, the point $[a]_{\mathfrak m'}\in\mathcal Z_{w,\mathfrak m'}(\mathbb C)$ given by $[a]$ at level $K(\mathfrak N)$ together with the torsion points
$t\mapsto(\text{image of }x\,t\text{ in }A_a)$, $t\in N_{\mathfrak m'}$, depends only on the class of $a$ at level $K(\mathfrak N)\cap K(\mathfrak m')$ and satisfies:
$[a]_{\mathfrak m'}=[a']_{\mathfrak m'}$ iff there is a level-$(K(\mathfrak N)\cap K(\mathfrak m'))$ isomorphism $a\to a'$;
\item $m_\alpha[a]=[a\cdot(1,\alpha)]$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Construction.} Let $a=(x,J,P)$ with form $\beta$. On $V:=(E\otimes\mathbb R)^n=\prod_v\mathbb C^n$ (coordinates through $\Phi_v$) let $I_J$ be $y\mapsto iJy$ on the component at $v_0$ and $y\mapsto iy$ at
$v\ne v_0$ . $\Lambda:=L_x$ is a lattice in $V$, $\cO_E$-stable. The form $\Psi=\Tr(\xi\,y^{\mathsf H}\beta x)$ is a Riemann form for $(V,I_J,\Lambda)$:
on the $v$-component, $\Psi(y,I_Jy)=2\operatorname{Im}\Phi_v(\xi)\,y^{\mathsf H}\Phi_v(\beta)y>0$ for $v\neq v_0$, and $=2\operatorname{Im}\tau_0(\xi)\,y^{\mathsf H}\tau_0(\beta)Jy>0$ at $v_0$
(computation: $\Psi(y,iy')=2\operatorname{Re}(\xi\,(iy')^{\mathsf H}\beta y)$ summed over $v$; with $\operatorname{Re}\xi_v=0$ this gives the displayed values). $\Psi$ is integral on $\Lambda$ with
$\Lambda^{\#}/\Lambda\simeq L^\#/L$ via $x$ (frame condition). By \ref{p8:mod:B-Rie}, $A_a:=V/\Lambda$ is an abelian variety with polarisation $\lambda_a$ of Riemann form $\Psi$, $\cO_E$ acts
($\iota$), Rosati is $c$ by $\Psi(bx,y)=\Psi(x,\bar by)$. The determinant condition: $\Lie A_a=(V,I_J)$; at $v\ne v_0$, $E$ acts $\mathbb C$-linearly through $\Phi_v$ on $\mathbb C^n$ ($d_{\Phi_v}=n$,
$d_{c\Phi_v}=0$); at $v_0$, on the $+1$-eigenline of $J$ the complex structure is $i$ and $E$ acts through $\tau_0$, on the $-1$-eigenspace it is $-i$ and $E$ acts through $c\tau_0$
($d_{\tau_0}=1$, $d_{c\tau_0}=n-1$). So $\det(\sum X_ie_i\mid\Lie A_a)=f$. The level structure: $x\colon\Ohat_E^n=L\otimes\widehat{\mathbb Z}\to\Lambda\otimes\widehat{\mathbb Z}=T(A_a)$ is
$\cO_E$-linear and carries $\psi$ to $\varepsilon^{-1}$ times $\Psi$, which by \ref{p8:mod:B-Rie} is the Weil pairing; take its $K$-orbit. The marked points: images of $P_j$ in $A_a(\mathbb C)$.
This defines $[a]\in\mathcal Z_{K,E}(\mathbb C)$ (complex points of a scheme over $E$ representing a moduli problem = objects over $\mathbb C$).

(i) Given $(A,\lambda,\iota,[\eta],Q)$ over $\mathbb C$: $H_1(A,\Q)$ is an $E$-vector space of dimension $n$ ($H_1(A,\widehat{\mathbb Z})\simeq L\otimes\widehat{\mathbb Z}$ via $\eta$); choose an $E$-basis,
$H_1(A,\Q)=E^n$; by \cref{p8:mod:lem:hermitian} the Riemann form of $\lambda$ is $\Tr(\xi y^{\mathsf H}\beta x)$; $x:=\eta$ read in this basis is a frame for $\beta$ (the Weil pairing condition is
$x^{\mathsf H}\beta x=\varepsilon$); $\Lie A=(V,I)$ with $I$ commuting with $E$; the determinant condition forces $I=i$ at $v\neq v_0$ (on $\mathbb C^n$ via $\Phi_v$, $I$ is $\mathbb C$-linear as it
commutes with $\Phi_v(E)$, which spans $\mathbb C$ over $\mathbb R$; its $-i$-eigenspace has dimension $d_{c\Phi_v}=0$), and $I=iJ$ at $v_0$ with $J^2=1$, $\dim\ker(J-1)=1$, $\dim\ker(J+1)=n-1$,
so $J$ is a reflection (an involution with one-dimensional $+1$-space is $uw^{\mathsf T}-1$, $w^{\mathsf T}u=2$). Positivity of the Riemann form gives the signed-frame conditions by the computation
above. Lift the marked points to $P_j\in V$. Then $[x,J,P]$ is the given point.

(ii) An isomorphism of objects is (\ref{p8:mod:B-Rie}) a $\mathbb C$-linear map $V\to V'$ carrying $\Lambda$ onto $\Lambda'$, commuting with $E$ — so given by $z\in\GL_n(E)$ on $H_1\otimes\Q$ —
respecting polarisations ($z^{\mathsf H}\beta'z=\beta$), level orbits ($x'^{-1}zx\in K$), complex structures ($\tau_0(z)J\tau_0(z)^{-1}=J'$, the other places being automatic) and marked points
modulo $\Lambda'$. Conversely a level-$K$ isomorphism satisfies $z^{\mathsf H}\beta'z=\beta$ by \cref{p8:mod:lem:iso-isometry} and $z\Lambda=\Lambda'$ (as $x'^{-1}zx\in\GL_n(\Ohat_E)$), so
defines an isomorphism of objects.

(iii) The torsion point $t\in N_{\mathfrak m'}$ goes to $x\tilde t\bmod\Lambda$ ($\tilde t$ a lift in $\mathfrak m'^{-1}\Ohat^n_E$). An isomorphism of the marked objects is an isomorphism $z$ of
the level-$K(\mathfrak N)$ objects with $zx\tilde t\equiv x'\tilde t\bmod\Lambda'$ for all $t$, i.e.\ $x'^{-1}zx\equiv1\bmod\mathfrak m'$, i.e.\ $x'^{-1}zx\in K(\mathfrak N)\cap K(\mathfrak m')$.

(iv) $\iota(\alpha_j)$ acts on $V$ by $\alpha_j$ (through the CM embeddings), so maps the image of $P_j$ to that of $\alpha_jP_j$.
\end{proof}

\begin{remark}\label{p8:mod:rem:kerone}
Since $\beta$ is not fixed, $\mathcal M_E(\mathbb C)$ is Kottwitz's finite union over $\ker^1(\Q,\Gp)$ of Shimura varieties \cite[\S8, pp.~399--400]{Kottwitz1992}; \cref{p8:mod:thm:I3} does not need
this decomposition. Kottwitz's bijection (p.~400: ``The theory of abelian varieties over $\mathbb C$ shows that this construction yields a bijection'') is asserted, not proved, and is in his
normalisation with a fixed $V$; the proof above is direct from \ref{p8:mod:B-Rie}.
\end{remark}

\subsection{I2: Kuga--Sato variety, multiplications, Hecke tower and covers}\label{p8:mod:sec:I2}
We follow the formal proof's construction on the standard objects; the formal proof's ``reduced closure'' becomes the scheme-theoretic closure with reduced structure.

\begin{definition}[covers]\label{p8:mod:def:covers}
A level is a finite set $i$ of pairs $(\mathfrak m,g)$, $0\neq\mathfrak m\in\cO_E$, $g\in\Gplus$. Choose $M_i\in\cO_E$ with $\mathfrak N\mid M_i$ and
$g^{-1}K(M_i)g\subset K(\mathfrak N)\cap K(\mathfrak m)$ for all $(\mathfrak m,g)\in\hat\imath:=i\cup\{(1,1),(M_i,1)\}$ (possible since $g$ is in a compact-open neighbourhood). Let $\Delta_i=K(\mathfrak N)/K(M_i)$ ($K(M_i)$ is normal in $\Gp(\widehat{\mathbb Z})$, being a congruence kernel). The index set is
$I_i=\Delta_i\times\hat\imath$, with factor $(\bar\kappa,(\mathfrak m,g))\mapsto(\mathfrak m,\kappa g)$ for a chosen representative $\kappa$. Put
\begin{equation*}
  \begin{aligned}
\Pi_i &:= \prod_{(\bar\kappa,(\mathfrak m,g))\in I_i}\mathcal Z_{w,\mathfrak m}\quad(\text{product over }\OEw),\\
S_i &:= \{([a\cdot(\kappa g,1)]_{\mathfrak m})_{(\bar\kappa,(\mathfrak m,g))}: a\text{ a moduli point}\}\subset\Pi_i(\mathbb C),
  \end{aligned}
\end{equation*}
and let $\mathcal W_{w,i}$ be the closure of (the image of) $S_i$ in $\Pi_i$ with its reduced structure. Write $[a]_i\in\mathcal W_{w,i}(\mathbb C)$ for the point of $S_i$ given by $a$.
\end{definition}
By \cref{p8:mod:thm:I3}(iii) the factor $([a\cdot(\kappa g,1)]_{\mathfrak m})$ does not depend on the representative $\kappa$ (a change by $k\in K(M_i)$ is a level-$K(\mathfrak N)\cap K(\mathfrak m)$
isomorphism $z=1$ after conjugation by $g$), and $[a]_i$ depends only on the class of $a$ at level $K(M_i)$.

\begin{theorem}[\GeometryTag{GEO}\enspace I2]\label{p8:mod:thm:I2}
(a) $\mathcal W_{w,i}$ is projective and reduced over $\OEw$. (b) For $\delta\in\Delta_i$ there is a unique automorphism $\delta$ of $\mathcal W_{w,i}$ with $[a]_i\mapsto[a\cdot(\kappa^{-1},1)]_i$, and
$p_q\circ\delta=p_{\kappa^{-1}q}$ for the legs below (so the same identity holds in the formal proof with $\kappa^{-1}\in K(\mathfrak N)$). (c) Let
$s_i:=K(\mathfrak N)\{g:(\mathfrak m,g)\in\hat\imath\}K(\mathfrak N)$. For $g\in s_i$ there is a unique morphism $p_g\colon\mathcal W_{w,i}\to\mathcal Z_w$
with $p_g[a]_i=[a\cdot(g,1)]$ for all $a$; it depends only on $gK(\mathfrak N)$. In particular $1\in s_i$, and $s_i$ does not depend on $w$.
(d) For $g\in\Gplus$ and a level $j$, every level $i$ containing
all $(\mathfrak m,g\kappa g')$, $(\bar\kappa,(\mathfrak m,g'))\in I_j$, has $g\in s_i$ and a morphism $f\colon\mathcal W_{w,i}\to\mathcal W_{w,j}$ with $p_q\circ f=p_{gq}$ ($q\in s_j$). (e) $\pi:=p_1$ is
surjective, $\Delta_i$-invariant, and for every field $k$ of characteristic $0$ (an $\OEw$-algebra) $\Delta_i$ acts simply transitively on the fibres of $\mathcal W_{w,i}(k)\to\mathcal Z_w(k)$.
(f) $\mathcal W_{w,i}(\mathbb C)=\{[a]_i\}$, and $m_\alpha p_g[a]_i=\pi[a\cdot(g,\alpha)]_i$ for $g\in s_i$. (g) Over $E$, $\mathcal W_{w,i}\otimes E\simeq\mathcal Z_{K(M_i),E}$ compatibly with $\pi$
and the forgetful map, and is independent of $w$.
\end{theorem}
\begin{proof}
\emph{Two general facts.} (F1) If $Y\subset X$ is a set of points of an $\OEw$-scheme with closure $\overline Y$ (reduced), and $\phi\colon X\to X'$ maps $Y$ into $Y'$, then $\phi$ maps $\overline Y$ into
$\overline{Y'}$ and, $\overline Y$ being reduced, factors through the reduced closed subscheme $\overline{Y'}$. (F2) A morphism from $\overline Y$ is determined by its values on $Y$ when the
target is separated and $Y$ is dense in the reduced scheme $\overline Y$ (two morphisms agreeing on a dense set of points agree on the reduced scheme: their equaliser is a closed
subscheme containing $Y$).

(a) $\Pi_i$ is projective over $\OEw$ (\cref{p8:mod:thm:I1}); closed subschemes of projective schemes are projective. Reduced by definition.

(b) The automorphism of $\Pi_i$ permuting factors $(\bar\kappa',x)\mapsto(\bar\kappa^{-1}\bar\kappa',x)$ maps $S_i$ to itself: the factor $(\bar\kappa',(\mathfrak m,g))$ of $[a\cdot(\kappa^{-1},1)]_i$ is
$[a\cdot(\kappa^{-1}\kappa'g,1)]_{\mathfrak m}$. Apply (F1). Group law and uniqueness by (F2). The relation with legs is (c) and (F2).

(c) For $(\mathfrak m,g)\in\hat\imath$ and $\kappa$, the projection to the factor $(\bar\kappa,(\mathfrak m,g))$ followed by the forgetful map $\mathcal Z_{w,\mathfrak m}\to\mathcal Z_w$ sends $[a]_i$ to
$[a\cdot(\kappa g,1)]$. Uniqueness by (F2) and the density of $S_i$.
For $k\in K(\mathfrak N)$, $[a\cdot(\kappa gk,1)]=[a\cdot(\kappa g,1)]$ at level $K(\mathfrak N)$ (\cref{p8:mod:thm:I3}(ii) with $z=1$), so the same morphism
serves for every element of $\kappa gK(\mathfrak N)$; and every element of $s_i$ is of the form $\kappa gk$ with $(\mathfrak m,g)\in\hat\imath$ and $\kappa$, $k\in K(\mathfrak N)$,
where by \cref{p8:mod:thm:I3}(iii) the representative $\kappa$ of $\bar\kappa\in\Delta_i$ does not matter (as noted after \cref{p8:mod:def:covers}).
In (d), for $q=\kappa g'k\in s_j$ we have $gq\in g\kappa g'K(\mathfrak N)\subseteq s_i$ by the hypothesis of (d), after replacing $\kappa$ by the chosen representative of
$\bar\kappa\in\Delta_j$ ($g'^{-1}K(M_j)g'\subseteq K(\mathfrak N)$).

(d) The morphism $\Pi_i\to\Pi_j$ taking the factor $(\bar\kappa,(\mathfrak m,g'))$ of $\Pi_j$ from the factor $(\mathfrak m,g\kappa g')$ of $\Pi_i$ maps $[a]_i\mapsto[a\cdot(g,1)]_j$; (F1). The identity of
legs by (F2).

(e) $\Delta_i$-invariance of $\pi$: by (b), (c), (F2) and $[a\cdot(\kappa^{-1},1)]=[a]$ at level $K(\mathfrak N)$ (\cref{p8:mod:thm:I3}(ii), $z=1$). Surjectivity: $\pi(\mathcal W_{w,i})$ is closed
($\mathcal W_{w,i}$ proper) and contains all $[a]$, i.e.\ all $\mathbb C$-points of $\mathcal Z_w$ (\cref{p8:mod:thm:I3}(i)); these are dense in $\mathcal Z_E$ (closed points of a finite type
$E$-scheme are $\mathbb C$-points), and $\mathcal Z_E$ is dense in $\mathcal Z_w$ ($\mathcal Z_w$ is flat over $\OEw$). Torsor property: by (g), $\pi\otimes E$ is the forgetful map
$\mathcal Z_{K(M_i),E}\to\mathcal Z_{K(\mathfrak N),E}$, which is a $\Delta_i$-torsor: étale locally a $K(\mathfrak N)$-orbit of level structures is the disjoint union of the $K(M_i)$-orbits it
contains, permuted simply transitively by $\Delta_i$, and the action is free on objects by Step~4 of \cref{p8:mod:prop:rep}. A field $k$ of characteristic $0$ that is an $\OEw$-algebra is an $E$-algebra, so
$\mathcal W_{w,i}(k)=\mathcal W_{w,i}(E)(k)$ and the torsor property holds on $k$-points.

(f) Every $\mathbb C$-point lies on the generic fibre, which by (g) is $\mathcal Z_{K(M_i),E}$; apply \cref{p8:mod:thm:I3}(i). The formula: $p_g[a]_i=[a\cdot(g,1)]$ by (c), and
$m_\alpha[a\cdot(g,1)]=[a\cdot(g,\alpha)]$ by \cref{p8:mod:thm:I3}(iv); finally $[b]=\pi[b]_i$.

(g) The map $\Theta\colon\mathcal Z_{K(M_i),E}\to\Pi_i\otimes E$, whose factor $(\bar\kappa,(\mathfrak m,g))$ is the Hecke map $[a]\mapsto[a\cdot(\kappa g,1)]_{\mathfrak m}$, is a morphism of $E$-schemes:
on objects $(A,\lambda,\iota,[\eta]_{K(M_i)},Q)$ it is $A\mapsto A_g:=A/C_g$ with $C_g:=\eta(g\Ohat^n_E/\Ohat^n_E)$ (a finite étale subgroup, $K(M_i)$-stable as $g^{-1}K(M_i)g\subset K(\mathfrak N)$;
with the finite-level structures of \cref{p8:mod:def:M}, $\eta$ stands for an étale-local member $\alpha_N$ of the level structure at a level $N$ with $K(N)\subset K(M_i)$ and
$Ng$ integral, $N^{-1}\Ohat^n_E/\Ohat^n_E$ being identified with $L/NL$; $C_g$ does not depend on the member, as $kg\Ohat^n_E=g\Ohat^n_E$ for $k\in K(M_i)$, and so descends),
polarisation $\lambda_g$ with $\phi^\vee\lambda_g\phi=c(g)\lambda$ ($\phi\colon A\to A_g$), where $r(g)=\varepsilon_g/c(g)$ with $c(g)\in\Q_{>0}$,
$\varepsilon_g\in\widehat{\mathbb Z}^\times$ (\cref{p8:mod:lem:Gpsi}(iii)). It exists because $C_g\subseteq\ker(c(g)\lambda)$ and $C_g$ is isotropic for the Weil pairing
of $c(g)\lambda$ (descent of polarisations, \ref{p8:mod:B-AV}). Both are checked on geometric points, through \cref{p8:mod:thm:I3}: $c(g)\Psi$ is integral on
$L_{xg}\supseteq L_x$, since $(xg)^{\mathsf H}(c(g)\beta)(xg)=c(g)r(g)\varepsilon=\varepsilon_g\varepsilon\in\widehat{\mathbb Z}^\times$ and $\psi(L,L)\subset\mathbb Z$. The other data are: level $\eta\circ g$ (well defined modulo
$K(\mathfrak N)\cap K(\mathfrak m)$ by the choice of $M_i$), $\mathfrak m$-torsion points $\eta(g\tilde t)$, and marked points $\phi(Q_j)$ — this is the description of $a\mapsto a\cdot(g,1)$ through
\cref{p8:mod:thm:I3}, since $L_{xg}=E^n\cap xg\Ohat^n_E\supset L_x$ ($g^{-1}$ integral) and $V/L_x\to V/L_{xg}$ is the identity on $V$. $\Theta$ is proper ($\mathcal Z_{K(M_i),E}$ is proper: it is finite over $\mathcal Z_{K(\mathfrak N),E}$, the forgetful map being a $\Delta_i$-torsor of level structures (the moduli fact used in (e)), and $\mathcal Z_{K(\mathfrak N),E}$ is the
generic fibre of the proper $\mathcal Z_w$, \cref{p8:mod:thm:I1}) and injective on $\mathbb C$-points (the factor $(1,(M_i,1))$ alone determines the class at level $K(M_i)$, \cref{p8:mod:thm:I3}(iii)).
Its image is closed and contains $S_i$ as a dense subset ($S_i$ is the image of all $\mathbb C$-points), so equals $\mathcal W_{w,i}\otimes E$ as a set; as $\mathcal Z_{K(M_i),E}$ is smooth, hence
reduced, $\Theta$ factors through the reduced $\mathcal W_{w,i}\otimes E$. The composite $\mathcal Z_{K(M_i),E}\to\mathcal W_{w,i}\otimes E\to\mathcal Z_{w,M_i,E}$ (projection to the factor $(1,(M_i,1))$) is a
proper monomorphism (on $T$-points: an object at level $K(M_i)$ is determined by its level-$K(\mathfrak N)$ object and its $M_i$-torsion points, by \eqref{p8:mod:eq:Kp}-type bookkeeping and
uniqueness of level-preserving isomorphisms from Step~4 of \cref{p8:mod:prop:rep}), hence a closed immersion (\ref{p8:mod:B-sch}(d)); so $\Theta$ is a closed immersion onto a closed subscheme with the same points as the reduced $\mathcal W_{w,i}\otimes E$ and
itself reduced, hence onto $\mathcal W_{w,i}\otimes E$. The closure in $\Pi_i$ of a closed subset of the generic fibre meets the generic fibre in that subset, so $\mathcal W_{w,i}\otimes E$ is the
closure of $S_i$ in $\Pi_i\otimes E$, which does not depend on $w$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\enspace the Hecke legs at $w$]\label{p8:mod:lem:heckelegs}
Let $w$ be a safe place, $k_w=\cO_E/w$, $q=|k_w|$, $\varpi_w$ a uniformiser of $E_w$, $C\subseteq k_w^n$ a subspace, $r=r_C=\dim C$, and let
$g_C\in\GL_n(\Af\otimes E)$ be the Hecke element attached to $(w,C)$ in the formal proof.
\textup{(a)} $g_C^{-1}$ and $q^{r}g_C$ have entries in $\Ohat_E$; $r(g_C)=q^{-r}\varepsilon$ with $\varepsilon\in\widehat{\mathbb Z}^\times$, so $c(g_C)=q^r$ in the
notation of the proof of \cref{p8:mod:thm:I2}(g).
\textup{(b)} The component of $g_C$ at every finite place $v$ which is neither $w$ nor above $\bar u$ is $1$; its component at $w$ is
$\beta_C^{-1}$, where $\beta_C\in M_n(\cO_{E_w})$ lies in $\GL_n(\cO_{E_w})\,\mathrm{diag}(\varpi_w1_r,1_{n-r})\,\GL_n(\cO_{E_w})$ and
the reduction of $\beta_C$ modulo $w$ has kernel $C$.
\textup{(c)} Assume (Neat$_w$), and let $i$ be a level with $g_C\in s_i$, $K\supseteq E$ a field, $y\in\mathcal W_{w,i}(K)$, and $(A,\lambda,\iota,[\eta]_{K(M_i)},s)$ the object of $y$
at level $K(M_i)$ (\cref{p8:mod:thm:I2}(g)), whose image at level $K(\mathfrak N)$ represents $\pi(y)$. Let $L/K$ be a finite extension over which
$A[q^n]$ is constant, and let $\eta$ be a member of the level structure (a lift at a geometric point over $L$, \cite[Lemma~1.3.6.5, p.~31]{Lan2008thesis});
its restriction to $q^{-n}\Ohat_E^{\,n}/\Ohat_E^{\,n}$ is defined over $L$. Put $\sigma(c)=\eta(\varpi_w^{-1}\hat c)$, where $\hat c\in\cO_{E_w}^n$ lifts
$c\in k_w^n$ and $\varpi_w^{-1}\hat c$ is viewed in $(\Af\otimes E)^n/\Ohat_E^{\,n}$ with components $0$ away from $w$. Then $\sigma\colon k_w^n\to A[w](L)$
is an $\cO_E$-linear isomorphism, and the isogeny $\psi_C\colon A_L\to A_L/\eta(g_C\Ohat_E^{\,n}/\Ohat_E^{\,n})$ of \cref{p8:mod:thm:I2}(g) satisfies
$\ker\psi_C\subseteq A[q^r]$, $e_v\ker\psi_C=0$ for $v\mid u$, $v\neq w$, and $e_w\ker\psi_C=\sigma(C)$; its polarisation $\lambda_C$ satisfies
$\psi_C^\vee\lambda_C\psi_C=q^r\lambda$. The tuple $(A_L/\ker\psi_C,\lambda_C,\iota_C,\psi_C\circ\eta,\psi_C(s))$, $\iota_C(b)\psi_C=\psi_C\iota(b)$,
with $\psi_C\circ\eta$ read at the places not above $p$ and at the places of $\Sigma_w$, represents $p_{g_C}(y_L)$ in $\mathcal Z_w(L)$.
\end{lemma}
\begin{proof}
(a) $g_C^{-1}$ is integral. The similitude identity in the formal proof gives $q^r\,g_C^{\mathsf H}g_C=\varepsilon\cdot1$ with $\varepsilon\in\widehat{\mathbb Z}^\times$; hence
$q^rg_C=\varepsilon\,(g_C^{-1})^{\mathsf H}$ is integral, and $r(g_C)=q^{-r}\varepsilon$.
(b) The formal proof's coset calculation gives $\beta_C=$ the basic coset representative associated with $(C)$.
(c) $\eta$ identifies $(\Af\otimes E)^n/\Ohat_E^{\,n}$ $\cO_E$-linearly with the torsion of $A_{\bar L}$, all of whose points in
question are $L$-rational, and $\ker\psi_C$ with the image of $g_C\Ohat_E^{\,n}/\Ohat_E^{\,n}$. By (a) this group is killed by
$q^r$, so $\ker\psi_C\subseteq A[q^r]$. By (b) it has component $0$ at every place $v\mid u$, $v\neq w$ (and at every place not above
$p$), so $e_v\ker\psi_C=0$ there. At $w$ its component is $\beta_C^{-1}\cO_{E_w}^n/\cO_{E_w}^n$. Since $\beta_C^{-1}\in
\GL_n(\cO_{E_w})\,\mathrm{diag}(\varpi_w^{-1}1_r,1)\,\GL_n(\cO_{E_w})$, $\varpi_w\beta_C^{-1}$ is integral, so
$\beta_C^{-1}\cO_{E_w}^n\subseteq\varpi_w^{-1}\cO_{E_w}^n$; and for $\hat c\in\cO_{E_w}^n$, $\varpi_w^{-1}\hat c\in\beta_C^{-1}\cO_{E_w}^n$ iff
$\beta_C\hat c\in\varpi_w\cO_{E_w}^n$ iff $c\in C$. Hence $e_w\ker\psi_C=\sigma(C)$. The map $c\mapsto\varpi_w^{-1}\hat c$ is an
$\cO_E$-linear isomorphism of $k_w^n$ onto the $w$-torsion $\varpi_w^{-1}\cO_{E_w}^n/\cO_{E_w}^n$, which $\eta$ maps onto $A[w](L)$.
Multiplier: $c(g_C)=q^r$ by (a), so $\psi_C^\vee\lambda_C\psi_C=q^r\lambda$ by the proof of \cref{p8:mod:thm:I2}(g).
Representation: write $g_C=\kappa g_0k$ with $(\mathfrak m,g_0)\in\hat\imath$ and $\kappa,k\in K(\mathfrak N)$ (\cref{p8:mod:thm:I2}(c)). By the proof of
\cref{p8:mod:thm:I2}(c),(g), $p_{g_C}(y_L)$ is represented by the Hecke map of (g) for $\kappa g_0$ applied to the object of $y_L$: the quotient by
$C_{\kappa g_0}=\eta(\kappa g_0\Ohat_E^{\,n}/\Ohat_E^{\,n})=\eta(g_C\Ohat_E^{\,n}/\Ohat_E^{\,n})$ (as $k\Ohat_E^{\,n}=\Ohat_E^{\,n}$), with polarisation
$\lambda_{\kappa g_0}=\lambda_C$ ($c(\kappa g_0)=c(g_C)$, as $r(\kappa),r(k)\in\widehat{\mathbb Z}^\times$) and level $\eta\circ\kappa g_0\equiv\eta\circ g_C$ modulo
$K(\mathfrak N)$. Under $\eta$ the isogeny $\psi_C$ induces the inclusion $\eta(\Ohat_E^{\,n})\subseteq\eta(g_C\Ohat_E^{\,n})$ of Tate modules, so $\psi_C\circ\eta$
and $\eta\circ g_C$ agree at every place where the component of $g_C$ is $1$, in particular, by (b), at the places not above $p$ and at those of
$\Sigma_w$; these are the level data of $\mathcal M_w$ on $E$-schemes (\cref{p8:mod:def:M}).
\end{proof}
Parts (a) and (b) are adelic and use no model; they hold at every safe place, also above $\ell_1$.

\begin{remark}[what the formal proof does]\label{p8:mod:rem:I2R}
The construction follows the formal proof, with ambient fibre powers taken from the moduli model. Parts (e) and (g) are proved here through the moduli interpretation of the generic fibre; the formal proof proves (e) on complex points and then extends it to all characteristic-zero fields. As in the formal proof, nothing is claimed about $\mathcal W_{w,i}$ at $w$ beyond projective and reduced; it is not flat, étale or smooth there, and carries level at $w$ for the Hecke legs.
\end{remark}

\subsection{I4: tangent maps at simple coincidences}\label{p8:mod:sec:I4}
\begin{definition}[the formal proof's local term]\label{p8:mod:def:localterm}
Let $P\in E[X]$ be separable of degree $n$ with roots $r_1,\dots,r_n$ of $\tau_0(P)$ (listed), $\mu=r_j$. For $\sigma\colon E\to\mathbb C$ and a root $r$ of $\sigma(P)$ call $r$ a \emph{Lie root at
$\sigma$} if: $\sigma=\tau_0$ and $r=\mu$; or $\sigma=c\tau_0$ and $r\neq\bar\mu$; or $\sigma=\Phi_v$, $v\ne v_0$ (any $r$). Put
\[
\mathrm{lt}_{\alpha,P,j}(t)=\Bigl(\prod_{k\neq j}\frac{\mu t-r_k}{\mu-r_k}\Bigr)\cdot\prod_{i=1}^\nu\prod_{\sigma}\prod_{r\text{ root of }\sigma(P)}\bigl(1-\sigma(\alpha_i)\,r\,t^{\epsilon(\sigma,r)}\bigr),
\]
$\epsilon(\sigma,r)=1$ for Lie roots and $0$ otherwise (the constant factors are the formal proof's; only the $t$-dependence matters below).
\end{definition}

\begin{theorem}[\GeometryTag{GEO}\enspace I4]\label{p8:mod:thm:I4}
Let $g\in s_i$, $\alpha\in\cO_E^\nu$, $a=(x,J,P)$ a moduli point, $z\in\GL_n(E)$ a level-$K(\mathfrak N)$ isomorphism $a\cdot(g,\alpha)\to a$ with separable characteristic polynomial $\chi_z$, and
$J=$ the marked reflection of $z$ at its $j$-th root $\mu$ (i.e.\ $J=1$ on the $\mu$-eigenline of $\tau_0(z)$, $-1$ on the other eigenlines). Let $y=[a]_i\in\mathcal W_{w,i}(\mathbb C)$. Then
$\pi$ is étale at $y$, $T_y:=T_y(\mathcal W_{w,i}\otimes\mathbb C)$ has dimension $d=(n-1)+\nu g$, and for $K_y:=(d\pi_y)^{-1}\circ d(m_\alpha p_g)_y\in\End(T_y)$
\[
\mathrm{lt}_{\alpha,\chi_z,j}(t)=\mathrm{lt}_{\alpha,\chi_z,j}(0)\cdot\det(1-tK_y)\qquad(t\in\mathbb C).
\]
In particular the tangent-polynomial relation of the formal proof holds with $T=T_y$, the universal first-order jet $v\in\mathcal W_{w,i}(\mathbb C\oplus T_y^*)$, and $A=K_y$.
\end{theorem}

\begin{lemma}[\NumberTag{LIN}\enspace linear algebra at $v_0$]\label{p8:mod:lem:ball}
Let $h$ be a hermitian form of signature $(1,n-1)$ on $\mathbb C^n$, $Z\in\GL_n(\mathbb C)$ with $h(Zx,Zy)=c\,h(x,y)$, $c>0$, with distinct eigenvalues, and $u_0$ an eigenvector with
$h(u_0,u_0)>0$, $Zu_0=\mu u_0$. Then $H_0:=u_0^{\perp}$ is $Z$-stable, $h$ is negative definite on it, every eigenvalue $r$ of $Z$ has $|r|^2=c$, the eigenvalues of $Z|_{H_0}$ are the $r_k\neq\mu$,
and on $\Hom(H_0,\mathbb Cu_0)$ the map $\varphi\mapsto Z\varphi Z^{-1}$ has eigenvalues $\mu/r_k$, $r_k\neq\mu$.
\end{lemma}
\begin{proof}
$h(Zy,u_0)=c\,h(y,Z^{-1}u_0)=c\bar\mu^{-1}h(y,u_0)$, so $Z$ preserves $H_0$; signature gives negativity on $H_0$. For an eigenvector $y$ with eigenvalue $r$: if $h(y,y)\ne0$ then $|r|^2=c$; the
eigenvectors in $H_0$ have $h(y,y)<0$, and $u_0$ has $|\mu|^2=c$. On $\Hom(H_0,\mathbb Cu_0)\simeq H_0^*\otimes\mathbb Cu_0$, $\varphi\mapsto Z\varphi Z^{-1}$ is $(Z|_{H_0}^{-1})^*\otimes\mu$, with eigenvalues
$\mu/r_k$.
\end{proof}

\begin{proof}[Proof of \cref{p8:mod:thm:I4}]
\emph{Étaleness.} By \cref{p8:mod:thm:I2}(g), $\pi\otimes E$ is the forgetful map $\mathcal Z_{K(M_i),E}\to\mathcal Z_{K(\mathfrak N),E}$, a torsor under the finite group $\Delta_i$, hence finite étale;
both are smooth of dimension $d$ (\cref{p8:mod:thm:I1}). So $d\pi_y$ is an isomorphism and $K_y$ is defined.

\emph{Local coordinates.} Let $\beta$ be the form of $x$, $h=\tau_0(\beta)$, $\ell_0=\ell_J$ the $+1$-line of $J$, $u_0\in\ell_0$, $H_0=\ell_0^{\perp}$. For $\varphi\in\Hom(H_0,\ell_0)$ near $0$ let
$H_\varphi=\{y+\varphi(y):y\in H_0\}$ (negative definite), $\ell_\varphi=H_\varphi^\perp$ (positive), $J_\varphi$ the reflection with $+1$ on $\ell_\varphi$ and $-1$ on $H_\varphi$. The complexified
$V\otimes_{\mathbb R}\mathbb C$ at $v_0$ is $\mathbb C^n_{\tau_0}\oplus\mathbb C^n_{c\tau_0}$, and the kernel of $V\otimes\mathbb C\to(V,I_{J_\varphi})=\Lie A$ is $F_\varphi=H_\varphi\oplus\overline{\ell_\varphi}$ at
$v_0$ (and $0\oplus\mathbb C^n$ at $v\neq v_0$). Fix the complement $C=\ell_0\oplus\overline{H_0}$ (resp.\ $\mathbb C^n\oplus0$) of $F_0$; for $\varphi$ small, $C$ is a complement of $F_\varphi$ and the
projection $V\to V\otimes\mathbb C\to C$ along $F_\varphi$ identifies $(V,I_{J_\varphi})$ with $C$. By \ref{p8:mod:B-LC}, $(\varphi,c_1,\dots,c_\nu)\mapsto[(x,J_\varphi,P(c))]$, with $P_j(c)\in V$ the
vector projecting to $c_j\in C$, is a local biholomorphism from a neighbourhood of $(0,c^0)$ in $\Hom(H_0,\ell_0)\times C^\nu$ onto a neighbourhood of $\pi(y)$ in $\mathcal Z(\mathbb C)$; composing with
the local inverse of the étale $\pi$ gives coordinates at $y$ with $\pi=\mathrm{id}$. The dimension is $(n-1)+\nu\dim_{\mathbb C}C=(n-1)+\nu g$.

\emph{The map $m_\alpha p_g$ in these coordinates.} By \cref{p8:mod:thm:I2}(f), $m_\alpha p_g[(x,J_\varphi,P)]_i=[(xg,J_\varphi,\alpha P)]$. By \cref{p8:mod:lem:ball} applied to $Z=\tau_0(z)$ (a $\beta$-similitude by
\cref{p8:mod:lem:iso-isometry} applied to $a\cdot(g,\alpha)\to a$, whose frames have the same form up to the positive factor of $g$), $z$ preserves $\ell_0$ and $H_0$ and maps $H_\varphi$ to $H_{\varphi'}$,
$\varphi'=\mu\varphi\circ Z^{-1}|_{H_0}=Z\varphi Z^{-1}$; so $zJ_\varphi z^{-1}=J_{\varphi'}$. The frame condition $x^{-1}zxg\in K(\mathfrak N)$ does not involve $\varphi$ or $P$. Hence $z$ is a level-$K(\mathfrak N)$
isomorphism $(xg,J_\varphi,\alpha P)\to(x,J_{\varphi'},z\alpha P)$, and in the coordinates $m_\alpha p_g$ is $(\varphi,c)\mapsto(Z\varphi Z^{-1},\ \mathrm{pr}^{F_{\varphi'}}_C(z\alpha_jP_j(c))_j)$. Since
$z\alpha_j$ (acting on $V\otimes\mathbb C$ through the CM embeddings) maps $F_0$ to itself and $C$ to itself, at $\varphi=0$ the second component is $c\mapsto(z\alpha_jc_j)_j$. So the differential at
$(0,c^0)$ is block upper triangular with diagonal blocks $\varphi\mapsto Z\varphi Z^{-1}$ and $z\alpha_j|_C$.

\emph{Eigenvalues.} By \cref{p8:mod:lem:ball} the first block has eigenvalues $\mu/r_k$ ($k\neq j$). On $C$, $z\alpha_j$ acts: on $\ell_0$ by $\tau_0(\alpha_j)\mu$; on $\overline{H_0}$ by
$\overline{\tau_0(\alpha_j)r_k}$ ($k\ne j$); on $\mathbb C^n$ at $v\ne v_0$ by $\Phi_v(\alpha_j)\Phi_v(z)$, eigenvalues $\Phi_v(\alpha_j)r$, $r$ roots of $\Phi_v(\chi_z)$. These are exactly
$\sigma(\alpha_j)r$ over the Lie roots $r$ at $\sigma$ (\cref{p8:mod:def:localterm}: $\sigma=\tau_0$, $r=\mu$; $\sigma=c\tau_0$, roots $\bar r_k\ne\bar\mu$ of $c\tau_0(\chi_z)$; $\sigma=\Phi_v$, all roots).
Hence $\det(1-tK_y)=\prod_{k\ne j}(1-t\mu/r_k)\prod_j\prod_{\sigma}\prod_{r\ \mathrm{Lie}}(1-t\sigma(\alpha_j)r)$. On the other side, $\mu t-r_k=-r_k(1-t\mu/r_k)$, so
$\prod_{k\neq j}\frac{\mu t-r_k}{\mu-r_k}=\prod_{k\ne j}\frac{-r_k}{\mu-r_k}\cdot\prod_{k\ne j}(1-t\mu/r_k)$, and the non-Lie factors of $\mathrm{lt}$ do not depend on $t$. Comparing gives the identity.

\emph{The tangent-polynomial relation.} A $\mathbb C\oplus T^*$-point over $y$ is a linear map $T\to T_y$; take the identity (the universal jet). Its evaluations $f(\theta)$ are the tangent vectors $\theta$; $\pi\circ f$
is injective ($d\pi_y$ bijective); $m_\alpha p_g\circ f(\theta)=\pi\circ f(K_y\theta)$ is the definition of $K_y$.
\end{proof}

\begin{remark}[what the formal proof does]\label{p8:mod:rem:I4R}
The formal proof obtains the same identity from an analytic ball family and a conjugated first coordinate, with eigenvalue $\bar\mu^{-1}\bar r_k$, which equals $\mu/r_k$ because $|r_k|^2=|\mu|^2$. Here the holomorphic coordinate is the negative hyperplane $H_\varphi$, and the eigenvalue $\mu/r_k$ appears directly. The formal proof works with jets of complex points; for the standard model these agree with the Zariski tangent space by \ref{p8:mod:B-LC}.
\end{remark}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\et}{\mathrm{\acute et}}
\providecommand{\Om}{\Omega}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Frac}{\operatorname{Frac}}
\newcommand{\Ow}{\cO_{(w)}}
\newcommand{\kb}{\bar\kappa}
\newcommand{\Fr}{\mathrm{Fr}}
\providecommand{\cG}{\mathcal G}
\newcommand{\red}{\mathrm{red}}
\providecommand{\Frob}{\mathrm{Frob}}
\newcommand{\VVc}{V}

\section{The congruence relation at safe split places}\label{p8:cong:sec}

This section proves, for the \emph{standard} objects (the PEL moduli model of \cref{p8:mod:sec}, assumed in the form stated in \S\ref{p8:cong:sec:setting}), the two properties I5 and I8 in the form in which the formal proof's seed consumes them. I5 (\cref{p8:cong:thm:I5}) is \emph{not} covered by the literature at the formal proof's places (\cref{p8:cong:rem:wedhorn}); its proof is the formal proof's pointwise argument, written on the moduli model (kernels of isogenies, Frobenius kernels, a $q$-binomial cancellation). I8 (\cref{p8:cong:thm:I8}) follows from I5 by proper and smooth base change and a short descent argument in the $h$-topology (\cref{p8:cong:lem:key}); no cycle-level relation and no arc-descent is needed. This section assumes \cref{p8:mod:sec} in the form \ref{p8:cong:M1}--\ref{p8:cong:M4}. Everything here holds at the safe places satisfying (Neat$_w$); in the seed these include every safe place not above the auxiliary prime $\ell_1$, and only those are used.

\phantomsection\label{p8:cong:subsec:intro}
At a safe split place $w$ of the CM field $E$, with residue field of order $q=p^f$, the formal proof uses the Eichler--Shimura congruence relation in the following
\emph{pointwise} form: at every point $x$ of the special fibre at $w$ of a level cover $W$ carrying all Hecke legs $p_{g_A}$ ($A$ running over the
subspaces of $k_w^n$),
\[
\textstyle\sum_A(-1)^{\dim A}q^{\binom{\dim A}2}\,\bigl[\,p_{g_A}(x)^{(q^{\,n-\dim A})}\bigr]=0
\]
in the free abelian group on the points of $Z$, where ${}^{(q^m)}$ is the twist by the $q^m$-power Frobenius of the field of definition of $x$
(\cref{p8:cong:thm:I5}). From this the formal proof deduces an identity of operators on $\ell$-adic cohomology for $w\nmid\ell$ (\cref{p8:cong:thm:I8}), and the
seed's ``the Hecke polynomial at $w$ kills Frobenius'' follows from it on the eigenquotient (\cref{p8:coh:sec} and the seed).

\emph{Literature.} Wedhorn \cite{Wedhorn2000} proves the Blasius--Rogawski conjecture for PEL Shimura varieties as an identity of \emph{cycles}
(correspondences on the special fibre, through the specialisation of cycles), under hypotheses which exclude most of the formal proof's safe places: $p$ unramified in
the PEL algebra, hyperspecial level at $p$, reflex completion $E_v=\Q_p$, and $G_{\Q_p}$ split. The exact statements are recorded in
\cref{p8:cong:rem:wedhorn}. The formal proof's places are every safe split place: any residue degree, $E_w/\Q_p$ possibly ramified (since $\mu_{5040}\subset E$,
all places over $2,3,5,7$ are ramified), and level allowed at other places above the same rational prime. Moreover the formal proof's relation is pointwise, on
the level covers, and not a relation of cycles on $Z\times Z$; a cycle relation does not give the formal proof's pointwise relation (excess intersection), nor
conversely. So we write the formal proof's argument on the moduli model. It is short: at a point of the special fibre the $w$-divisible group has a
one-dimensional formal part; the kernels of the Frobenius-twisted reduced Hecke isogenies depend only on $A+W_0$ for a fixed non-zero subspace
$W_0$ (the $w$-torsion that reduces to $0$); so the twisted neighbours depend only on $A+W_0$, and the $q$-binomial identity cancels the sum
(\cref{p8:cong:lem:qbin}). No ordinary locus, Newton stratification or cycle computation is used.

\emph{From points to cohomology.} A formal sum $\sum m_i[f_i]$ of morphisms $X\to Y$ whose values cancel at every point of $X$ acts as zero on
torsion \'etale cohomology, for $X$ of finite type over a field and $Y$ separated (\cref{p8:cong:lem:key}): on the reduced closure of each stratum
on which the coincidences $f_i=f_j$ are constant, the $f_i$ fall into classes of equal morphisms with coefficient sum $0$; these closures form an
$h$-covering, and \'etale cohomology with torsion coefficients is $h$-cohomology \cite[Tag~0EWH]{Stacks}. Only \emph{pull-backs along morphisms}
occur; there are no push-forwards, no cycle classes, no multiplicities, and nothing is asked of the covers in characteristic $p$ beyond
properness. With proper base change for $W$ and smooth proper base change for $Z$ this gives I8.

\subsection{Setting, notation, and what is assumed from I1--I2}\label{p8:cong:sec:setting}
\emph{Fields and places.} $E$ is the CM field of the seed with its imaginary quadratic subfield $K_0$; $n=a$ is the
rank (odd); $\Om$ is a fixed algebraic closure of $\Q$ containing $E$. Throughout, $w$ is a \emph{safe} place of $E$ for the level $\mathfrak N$
: the place $u$ of $K_0$ below $w$ is split over $\Q$ (so $p\cO_{K_0}=u\bar u$ with $u\neq\bar u$, both of
degree one, $p$ the residue characteristic), $\mathfrak N\notin w$, and $\mathfrak N$ lies in no place of $E$ above $\bar u$. Nothing is assumed
about the ramification index or the residue degree of $w$ over $p$. We write $k_w=\cO_E/w$, $q=|k_w|=p^f$, $\Ow$ for the localisation of $\cO_E$ at
$w$. For a subspace $C\subseteq k_w^n$ we write $r_C=\dim_{k_w}C$, $m_C=(n-r_C)f$ and
\[
\mu(C)=(-1)^{r_C}q^{\binom{r_C}{2}}\in\Z .
\]
The Hecke element $g_C\in\GL_n(\Af(E))$ is the Hecke element attached to $(w,C)$ in the formal proof; we use it only through its moduli
interpretation \ref{p8:cong:M4} below.

\emph{Idempotents.} Let $G$ be a commutative group scheme over a base $S$ with an action of $\cO_E$, killed by $p^a$. Then $\cO_E/p^a$ acts, and
$\cO_E/p^a=\prod_{v\mid p}\cO_E/v^{a e_v}$ (Chinese remainder theorem; $e_v$ the ramification index) gives orthogonal idempotents $e_v$, $v\mid p$,
with $\sum e_v=1$. Each $e_vG:=\ker(1-e_v)$ is a closed subgroup scheme, $G=\prod_v e_vG$, and $G\mapsto e_vG$ commutes with base change, with
kernels and with sums of homomorphisms. We put $e_u=\sum_{v\mid u}e_v$, $e_{\bar u}=\sum_{v\mid\bar u}e_v$; these are the images of the two
idempotents of $\cO_{K_0}/p^a=\cO_{K_0}/u^a\times\cO_{K_0}/\bar u^a$. On a finite group scheme $G$ over a field killed by $p^a$,
$\Lie(e_vG)=e_v\Lie(G)$.

\emph{Points and Frobenius twists.} For a scheme $X$, a field $k$ and $x\in X(k)$ we write $\Z[X(k)]$ for the free abelian group on $X(k)$. If
$k$ has characteristic $p$ and $b\ge0$, put $x^{(p^b)}=x\circ\Spec(\Frob_k^b)$, where $\Frob_k(t)=t^p$; this is the formal proof's twist
(the point is precomposed with $\Spec$ of the iterated Frobenius of $k$). For a field embedding
$\iota\colon k\to k'$ the map $X(k)\to X(k')$, $x\mapsto x\circ\Spec\iota$, is injective (a morphism $\Spec k\to X$ is a point of $X$ with a
field map $\kappa(x)\to k$, and $\iota$ is injective) and commutes with twists ($\Frob_{k'}\circ\iota=\iota\circ\Frob_k$).

\emph{What is assumed from I1--I2} (\cref{p8:mod:sec}). We use the following and nothing else.
Throughout, $w$ is a safe place satisfying the hypothesis (Neat$_w$) of \cref{p8:mod:thm:I1};
in the seed these include every safe place not above the auxiliary prime $\ell_1$, and only
those are used there (\cref{p8:mod:rem:neat}).
\begin{enumerate}[label=(M\arabic*)]
\item\label{p8:cong:M1} \emph{Moduli.} $Z$ is a scheme of finite type and separated over $\Ow$ (smooth and proper, by I1; under the hypothesis (Neat$_w$)
of \cref{p8:mod:thm:I1}) which represents a
moduli functor of tuples $\underline A=(A,\lambda,\iota,\eta,s)$: $A$ an abelian scheme, $\lambda$ a polarisation of degree prime to $p$,
$\iota\colon\cO_E\to\End(A)$ with the Rosati condition $\lambda\circ\iota(b)=\iota(\bar b)^\vee\circ\lambda$, $\eta$ a level structure away from $p$
and at the places $v\mid u$, $v\neq w$ (no level at $w$ and above $\bar u$), and $s=(s_1,\dots,s_\nu)$ sections of $A$ (the Kuga--Sato factors),
satisfying the determinant condition; two tuples give the same point iff they are isomorphic (an isomorphism of abelian schemes carrying
$\lambda,\iota,\eta,s$ to $\lambda',\iota',\eta',s'$). In \cref{p8:mod:sec}: $Z=\mathcal Z_w$ over $\mathcal M_w$ (\cref{p8:mod:def:M}, \S\ref{p8:mod:ss:KS},
\cref{p8:mod:thm:I1}).
For an $\cO_E$-linear isogeny $\phi\colon A\to B$ of $p$-power degree with $e_v\ker\phi=0$ for the places $v\mid u$, $v\neq w$, and a
polarisation $\lambda_B$ of degree prime to $p$ with $\phi^\vee\lambda_B\phi=N\lambda$ ($N$ a power of $p$),
we call $\phi_*\underline A:=(B,\lambda_B,\iota_B,\phi\circ\eta,\phi(s))$, $\iota_B(b)\phi=\phi\iota(b)$, the \emph{transport} of
$\underline A$ along $\phi$. It satisfies every condition on a tuple except possibly the determinant condition, which can fail in
characteristic $p$ (e.g.\ for $\phi$ a Frobenius $F^b$ with $f\nmid b$ when $f>1$). Below, transport is used only when the transported
tuple is already known to be (isomorphic to) the tuple of a point of $Z$.
(In Shin's formulation
\cite[\S5.2, p.~1692]{Shin2011} the tuples are taken up to prime-to-$p$ isogeny and $\lambda$ up to $\Z_{(p)}^\times$; the argument below produces
\emph{isomorphisms} carrying the polarisations exactly, so it applies to either formulation.)
\item\label{p8:cong:M2} \emph{The Lie condition at $w$.} For every point $\underline A$ of $Z$ with values in a field of characteristic $p$ lying
over $w$: $\dim e_w\Lie(A)=1$, and $e_v\Lie(A)=0$ for every place $v\neq w$ of $E$ above $u$. (This is the statement
``$A[w^\infty]$ is a Barsotti--Tate group of dimension $1$, $A[w_i^\infty]$ of dimension $0$'' of \cite[p.~1693]{Shin2011}, there for Shin's moduli
problem over $\cO_{F_w}$ and with the reference ``cf.\ [HT01, p.~108]''; for the model of \cref{p8:mod:sec} it is \cref{p8:mod:lem:lie}, proved there from the
determinant condition with no hypothesis on ramification.)
\item\label{p8:cong:M3} \emph{Covers and legs.} The cover $W$ (one of the formal proof's $W_i$, at a level $i$ whose leg set contains all $g_C$) is a separated
$\Ow$-scheme of finite type in which the generic fibre $W_E$ is dense (the formal proof's $W_i$ is the reduced closure of its generic fibre; I2), and the legs
$p_{g_C}\colon W\to Z$ are morphisms over $\Ow$. In \cref{p8:mod:sec}: $W=\mathcal W_{w,i}$, the closure of a set of generic-fibre points with its reduced
structure, projective over $\Ow$ (\cref{p8:mod:def:covers}, \cref{p8:mod:thm:I2}(a)), with the legs $p_g$, $g\in s_i$, of \cref{p8:mod:thm:I2}(c).
\item\label{p8:cong:M4} \emph{Hecke legs in characteristic $0$.} Let $K\supseteq E$ be a field of characteristic $0$ and $y\in W(K)$. There are a
finite extension $L/K$ and a tuple $\underline A$ over $L$ representing $\pi(y_L)$ ($\pi=p_{g_0}$, $g_0=1$) such that
(a) $A[w]:=\bigcap_{b\in w}\ker\iota(b)$ is constant over $L$ and an $\cO_E$-linear group isomorphism $\sigma\colon k_w^n\to A[w](L)$ is given;
(b) for each subspace $C\subseteq k_w^n$ there are an $\cO_E$-linear isogeny $\psi_C\colon A\to A_C$ over $L$ and a polarisation $\lambda_C$ with
$\psi_C^\vee\lambda_C\psi_C=q^{r_C}\lambda$, such that $(\psi_C)_*\underline A$ represents $p_{g_C}(y_L)$, $\ker\psi_C\subseteq A[q^{r_C}]$,
$e_v\ker\psi_C=0$ for $v\mid u$, $v\neq w$, and $e_w\ker\psi_C=\sigma(C)$ (as a constant subgroup scheme).
This is \cref{p8:mod:lem:heckelegs}.
\end{enumerate}
\ref{p8:cong:M4} is the moduli description of the Hecke translate by $g_C$ at a point with full level structure at $w$: $g_C^{-1}$ is, at $w$, the basic coset representative associated with $(C)$ in the formal proof, an integral matrix in the double coset of $\mathrm{diag}(\varpi1_{r},1_{n-r})$ whose reduction has kernel $C$
; its similitude factor is $r(g_C)=q^{-r_C}\cdot(\text{unit of }\widehat{\mathbb Z})$, so the isogeny's multiplier is $q^{r_C}$; and $g_C$ is trivial at the places $v\mid u$, $v\ne w$. The formal proof proves the same
four properties for its isogeny $\psi_C$; for the
standard objects they are derived in \cref{p8:mod:lem:heckelegs} from the description of the Hecke maps in the proof of \cref{p8:mod:thm:I2}(g).

\subsection{The statement of I5}\label{p8:cong:sec:I5}
\begin{theorem}[\GeometryTag{GEO}\,\NumberTag{GAL}\enspace Pointwise congruence relation]\label{p8:cong:thm:I5}
Assume \ref{p8:cong:M1}--\ref{p8:cong:M4}. Let $k$ be a field of characteristic $p$ and $x\in W(k)$ a point lying over $w$ \textup{(}i.e.\ the
composite $\Ow\to k$ kills $w$\textup{)}. Then
\[
\sum_{C\subseteq k_w^n}\mu(C)\,\bigl[\,p_{g_C}(x)^{(p^{m_C})}\bigr]=0\qquad\text{in }\Z[Z(k)],
\]
the sum over all $k_w$-subspaces $C$ of $k_w^n$, with $\mu(C)=(-1)^{r_C}q^{\binom{r_C}2}$ and $m_C=(n-r_C)f$.
\end{theorem}
This is the formal proof's statement: the formal proof asserts the pointwise congruence relation with coefficients $\mu(C)$, Frobenius exponents
$(n-r_C)f$ and maps $p_{g_C}$, modulo every set $\mathfrak p\subseteq R$ containing the image of $w$; a field point $x$ whose ring map kills such a
$\mathfrak p$ lies over $w$, and conversely the condition is only used in that form. The quantifier is over \emph{all} fields of characteristic $p$
(not only perfect or algebraically closed ones) and all field-valued points (not only closed points).

\subsection{The \texorpdfstring{$q$}{q}-binomial cancellation}\label{p8:cong:sec:qbin}
\begin{lemma}[\CombinatoricsTag{COMB}]\label{p8:cong:lem:qbin}
Let $W_0\neq0$ be a subspace of $k_w^n$, $X$ a set, and $v$ a map from the set of subspaces of $k_w^n$ to $X$ such that $v(C)=v(C')$ whenever
$C+W_0=C'+W_0$. Then $\sum_C\mu(C)[v(C)]=0$ in $\Z[X]$.
\end{lemma}
\begin{proof}
\emph{Counting.} For $b\ge0$ let $N_q(b,j)$ be the number of $j$-dimensional subspaces of $k_w^b$. We claim
$\prod_{i=0}^{b-1}(1+q^iT)=\sum_{j}q^{\binom j2}N_q(b,j)T^j$ in $\Z[T]$. For $b=0$ both sides are $1$. Write $k_w^{b+1}=H\oplus k_we$ with
$H=k_w^b$. A $j$-dimensional subspace $C$ is either contained in $H$, or $C\cap H$ has dimension $j-1$ and $C=(C\cap H)+k_w(e+h)$ with $h\in H$
determined modulo $C\cap H$; so $N_q(b+1,j)=N_q(b,j)+q^{\,b-j+1}N_q(b,j-1)$. The coefficient of $T^j$ in $\prod_{i\le b-1}(1+q^iT)\cdot(1+q^bT)$
is, by induction, $q^{\binom j2}N_q(b,j)+q^bq^{\binom{j-1}2}N_q(b,j-1)$, and $b+\binom{j-1}2=\binom j2+(b-j+1)$; this proves the claim. At $T=-1$:
for every subspace $B$ of dimension $b\ge1$,
\[
\textstyle\sum_{C\subseteq B}\mu(C)=\sum_j(-1)^jq^{\binom j2}N_q(b,j)=\prod_{i=0}^{b-1}(1-q^i)=0,
\]
because of the factor $i=0$.

\emph{Cancellation.} For a subspace $B$ put $F(B)=\sum_{C:\,C+W_0=B}\mu(C)$. Then $\sum_C\mu(C)[v(C)]=\sum_BF(B)[v(B)]$, since $v(C)=v(C+W_0)$
(apply the hypothesis to $C$ and $C'=C+W_0$). For every $B$, $\sum_{B'\subseteq B}F(B')=\sum_{C:\,C+W_0\subseteq B}\mu(C)$. If $W_0\not\subseteq B$ the
sum is empty. If $W_0\subseteq B$ it is $\sum_{C\subseteq B}\mu(C)=0$, as $\dim B\ge\dim W_0\ge1$. So $\sum_{B'\subseteq B}F(B')=0$ for all $B$, and by
induction on $\dim B$, $F(B)=-\sum_{B'\subsetneq B}F(B')=0$ for all $B$.
\end{proof}

\subsection{Base items}\label{p8:cong:sec:base}
\begin{lemma}[\GeometryTag{GEO}\,\NumberTag{ABS}\enspace Base items]\label{p8:cong:lem:base}
The following facts are used.
\begin{enumerate}[label=(B\arabic*)]
\item\label{p8:cong:B1} For an abelian variety $B$ over a field $K$ and an integer $N\ge1$, multiplication $[N]$ is an isogeny (surjective with finite
kernel); every finite group scheme over a field of characteristic $0$ is \'etale (Cartier's theorem); in particular $[N]$ is \'etale in
characteristic $0$
(it is flat by \ref{p8:cong:B3}, and over a $\bar K$-point its fibre is a translate of the kernel, so it is
unramified; \cite[Exp.~I, Prop.~3.1, D\'ef.~4.1]{SGA1recomp}). Over an algebraically closed field these are \cite[\S6, Application~2, p.~62]{Mumford1970AV} ($n_X$ is surjective and $X_n$ is
finite, for all $n\ge1$) and \cite[\S11, Theorem, p.~101, with proof]{Mumford1970AV} (a group scheme over a field of characteristic $0$ is smooth, in
particular reduced; a finite reduced scheme over an algebraically closed field is \'etale). Over $K$ they follow by base change to an algebraic closure
$\bar K$: surjectivity and finiteness of $[N]$ hold after the faithfully flat base change $\Spec\bar K\to\Spec K$ iff they hold before, and a finite
$K$-algebra $C$ with $C\otimes_K\bar K$ a product of copies of $\bar K$ is \'etale.
\item\label{p8:cong:B2} \emph{Duals and polarisations.} Over an algebraically closed field $\kb$, $B^\vee(\kb)$ is the group of (rigidified)
line bundles algebraically equivalent to $0$, with group law the tensor product; for a line bundle $L$ and $x\in B(\kb)$,
$\lambda_L(x)=[t_x^*L\otimes L^{-1}]$; for a homomorphism $f$, $f^\vee=f^*$ on $\mathrm{Pic}^0$; a polarisation is of the form $\lambda_L$ with $L$
ample. These are the definitions in \cite[Def.~1.3.2.9, Constr.~1.3.2.7, Prop.~1.3.2.15(1) with Def.~1.3.2.16, pp.~27--28]{LanThesis} (opened),
read on $\kb$-points ($B^\vee$ represents $\mathrm{Pic}^0_e$ there, which is quoted with references).
\item\label{p8:cong:B3} \emph{Isogenies are finite flat.} An isogeny of abelian schemes (a homomorphism that is surjective with quasi-finite
kernel, fibrewise) is finite flat of finite presentation, and its kernel is finite flat \cite[Def.~1.3.1.9--1.3.1.10, Lemma~1.3.1.11,
Cor.~1.3.1.12, pp.~25--26]{LanThesis} (opened; the proof there reduces to EGA~IV).
\item\label{p8:cong:B4} \emph{Extension of homomorphisms.} Let $V$ be a discrete valuation ring with fraction field $L$ and $G,H$ abelian schemes over
$V$. Every homomorphism $H_L\to G_L$ extends uniquely to a homomorphism $H\to G$. Indeed, $G$ is the N\'eron model of $G_L$
\cite[\S1.2, Prop.~8, p.~15, with proof]{BLR1990}, and $H$ is smooth over $V$, so the morphism extends uniquely by the N\'eron mapping property
\cite[\S1.2, Def.~1, p.~12]{BLR1990}; it is a homomorphism because $m_G\circ(\phi\times\phi)$ and $\phi\circ m_H$ are two extensions of the same
morphism $H_L\times H_L\to G_L$ from the smooth $V$-scheme $H\times_VH$. (The general statement over a noetherian normal base is
\cite[Prop.~3.3.1.5, p.~69]{LanThesis}, stated there without proof, and \cite[Ch.~I, Prop.~2.7, pp.~9--11]{FaltingsChai1990}, proved there;
Faltings--Chai's proof refers also to Raynaud, LNM~119, IX, Cor.~1.4, p.~130. Only the case above is used.)
\item\label{p8:cong:B5} \emph{Finite algebras over a complete local ring.} If $R$ is a complete noetherian local ring and $B$ a finite
$R$-algebra, then $B$ is a finite product of local $R$-algebras \cite[Tag~04GM, Lemma~10.153.9; Tag~04GG, Lemma~10.153.3 (10)]{Stacks}.
\end{enumerate}
\end{lemma}

\subsection{Finite group schemes over an algebraically closed field}\label{p8:cong:sec:grp}
In this subsection $\kb$ is an algebraically closed field of characteristic $p$. A finite group scheme $H=\Spec B$ over $\kb$ is a finite disjoint
union of spectra of local artinian $\kb$-algebras with residue field $\kb$; its points are its $\kb$-points; $H^0$ is the component of the unit,
$I\subset B^0$ its augmentation ideal, and $\Lie(H)=(I/I^2)^*$. The \emph{order} $|H|$ is $\dim_{\kb}B$.
\begin{lemma}[\NumberTag{ABS}]\label{p8:cong:lem:grp}
\textup{(a)} For $x\in H(\kb)$ translation by $x$ maps $H^0$ isomorphically onto the component of $x$. Hence $H=\coprod_{x\in H(\kb)}t_x(H^0)$,
$|H|=|H(\kb)|\cdot|H^0|$, and two closed subgroup schemes $H,H'$ of a group scheme $G$ with $H^0=H'^0$ and $H(\kb)=H'(\kb)$ are equal.

\textup{(b)} $H^0$ is trivial iff $\Lie(H)=0$. Every endomorphism $\varphi$ of $H^0$ with $d\varphi=0$ is nilpotent; in particular $H^0$ is
killed by $p^N$ for some $N$.

\textup{(c)} If $H$ is local and $\dim\Lie(H)\le1$, then $H\cong\Spec\kb[t]/(t^M)$ as a scheme, $M=|H|$, and its closed subschemes are the
$\Spec\kb[t]/(t^j)$, $j\le M$; a closed subscheme is determined by its order.

\textup{(d)} Let $\phi\colon X\to Y$ be a homomorphism of finite group schemes over $\kb$ which is faithfully flat, with kernel $N$. Then
$|X|=|N|\cdot|Y|$.
\end{lemma}
\begin{proof}
(a) $t_x$ is an automorphism of the scheme $H$ mapping the unit to $x$, hence the component of the unit to that of $x$; the components are the
local factors, one for each point. A closed subgroup scheme $H\subseteq G$ is then the scheme-theoretic union of the closed subschemes
$t_x(H^0)$, $x\in H(\kb)$, which have pairwise disjoint supports; this depends only on $H^0$ and $H(\kb)$.

(b) $B^0$ is local artinian with maximal ideal $I$, so $I$ is nilpotent. If $\Lie(H)=0$ then $I=I^2$, so $I=0$ and $H^0=\Spec\kb$. If $d\varphi=0$ then
$\varphi^*(I)\subseteq I^2$, hence $(\varphi^N)^*(I)\subseteq I^{2^N}=0$ for large $N$, i.e.\ $\varphi^N$ factors through the unit. The
endomorphism $[p]$ has differential $p=0$ on $\Lie(H^0)$.

(c) By Nakayama $I=tB$ for any $t\in I$ whose class spans $I/I^2$ (or $I=0$); as $B=\kb\oplus I$ and $t$ is nilpotent, $B=\kb[t]/(t^M)$ with
$M=\dim_{\kb}B$. Every ideal of $\kb[t]/(t^M)$ is $(t^j)$, since every non-zero element is $t^j$ times a unit.

(d) The map $X\times N\to X\times_YX$, $(x,y)\mapsto(x,x+y)$, is an isomorphism. So the base change of $\phi$ along the faithfully flat $\phi$ is
the projection $X\times N\to X$, which is finite locally free of rank $|N|$. Hence $\phi$ is finite locally free of rank $|N|$ (the rank of a
finite locally free morphism can be computed after faithfully flat base change), and $\dim_{\kb}\cO(X)=|N|\dim_{\kb}\cO(Y)$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Frobenius kernels]\label{p8:cong:lem:frob}
Let $B$ be an abelian variety of dimension $g$ over $\kb$ and $b\ge0$. Let $F^b\colon B\to B^{(p^b)}$ be the $b$-th iterate of the relative
Frobenius \cite[Tag~0CC9]{Stacks} and $K=\ker F^b$.
\textup{(a)} $K$ is local, $|K|=p^{bg}$, $\Lie(K)=\Lie(B)$, and $K$ has a single $\kb$-point; so $F^b$ is injective on $\kb$-points.
\textup{(b)} If $\cO_E$ acts on $B$, then $K$ is $\cO_E$-stable, killed by a power of $p$, and $|e_vK|=p^{\,b\dim e_v\Lie(B)}$ for every $v\mid p$.
\textup{(c)} For a polarisation $\lambda$ of $B$, $(F^b)^\vee\circ\lambda^{(p^b)}\circ F^b=p^b\lambda$, where $\lambda^{(p^b)}$ is the base
change of $\lambda$ along $\Frob_{\kb}^b$.
\end{lemma}
\begin{proof}
(a) Let $x_1,\dots,x_g$ be a regular system of parameters of $\cO_{B,0}$. Since $\Frob_{\kb}$ is an automorphism of $\kb$, $B^{(p^b)}$ is $B$ with
the structure map twisted, its local ring at $0$ has the regular system of parameters $x_i\otimes1$, and $(F^b)^*(x_i\otimes1)=x_i^{p^b}$
(on functions, $(F^b)^*(h\otimes c)=c\,h^{p^b}$; \cite[Tag~0CC9]{Stacks}). $F^b$ is a homeomorphism (its composite with the projection
$B^{(p^b)}\to B$ is the absolute Frobenius, a homeomorphism, and the projection is a homeomorphism), so $K$ is supported at $0$ and
$\cO(K)=\cO_{B,0}/(x_1^{p^b},\dots,x_g^{p^b})$, which has dimension $p^{bg}$ (pass to the completion $\kb[[x_1,\dots,x_g]]$). The ideal
$(x_i^{p^b})$ lies in $\mathfrak m_0^2$ when $b\ge1$, so $\Lie(K)=\Lie(B)$; for $b=0$ all is trivial.

(b) $F^b$ commutes with endomorphisms (it is natural in $B$, by the uniqueness in \cite[Tag~0CC9]{Stacks}), so $K$ is $\cO_E$-stable; $[p]$ has
zero differential on $\Lie(K)$, so $K$ is killed by some $p^N$ (\cref{p8:cong:lem:grp}(b)). Write $K=\prod_ve_vK$ and $e_vK=\Spec B_v$, local
with $d_v:=\dim\Lie(e_vK)=\dim e_v\Lie(B)$, $\sum_vd_v=g$. Since $F^b$ restricted to $K$ factors through the unit, every $t$ in the augmentation
ideal $I_v$ of $B_v$ satisfies $t^{p^b}=0$ (on functions $F^b$ is $t\otimes1\mapsto t^{p^b}$). By Nakayama $I_v$ is generated by $d_v$ elements,
so $B_v$ is spanned by the monomials in them with exponents $<p^b$, and $\dim B_v\le p^{bd_v}$. As $\prod_v\dim B_v=|K|=p^{bg}=\prod_vp^{bd_v}$,
equality holds for each $v$.

(c) By \ref{p8:cong:B2} write $\lambda=\lambda_L$ with $L$ ample. For a homomorphism $h\colon B'\to B$ and $M\in\mathrm{Pic}(B)$,
$\lambda_{h^*M}=h^\vee\lambda_Mh$: on $\kb$-points, $t_x^*h^*M\otimes h^*M^{-1}=h^*(t_{h(x)}^*M\otimes M^{-1})$ since $h\circ t_x=t_{h(x)}\circ h$, and
both sides are morphisms of reduced varieties. With $\pi\colon B^{(p^b)}\to B$ the projection, $\pi\circ F^b$ is the $b$-th power of the absolute
Frobenius of $B$, which pulls back every line bundle to its $p^b$-th tensor power (its transition functions are raised to the $p^b$-th power). So
$(F^b)^*(L^{(p^b)})=(F^b)^*\pi^*L\cong L^{\otimes p^b}$, and $\lambda_{L^{(p^b)}}=\lambda^{(p^b)}$ (formation of $\lambda_L$ commutes with base
change). Hence $(F^b)^\vee\lambda^{(p^b)}F^b=\lambda_{L^{\otimes p^b}}=p^b\lambda_L$, the last step because the group law of $\mathrm{Pic}^0$ is the
tensor product.
\end{proof}

\subsection{The geometric step}\label{p8:cong:sec:step}
\begin{proposition}[\NumberTag{GAL}\,\NumberTag{AUT}]\label{p8:cong:prop:step}
Let $V$ be a complete discrete valuation ring with fraction field $L$ of characteristic $0$ and residue field $\kappa$, with a local map
$\Ow\to V$ \textup{(}so $\kappa$ has characteristic $p$ and is a $k_w$-algebra\textup{)}, and let $\kb$ be an algebraic closure of $\kappa$. Let
$\underline A$ and $\underline A_C$ \textup{(}$C\subseteq k_w^n$\textup{)} be tuples over $V$ as in \ref{p8:cong:M1}, and over $L$ let
$\sigma$ and isogenies $\psi_{C,L}\colon A_L\to A_{C,L}$ be given with the properties \ref{p8:cong:M4}\textup{(a)(b)} for the generic fibres, the
tuple of $A_{C,L}$ being $(\psi_{C,L})_*\underline A_L$. For each
$C$ let $x_C\in Z(\kb)$ be the point given by the base change of $\underline A_C$ to $\kb$, twisted by $\Frob^{m_C}_{\kb}$. Then there is a subspace
$W_0\ne0$ of $k_w^n$ such that $x_C=x_{C'}$ whenever $C+W_0=C'+W_0$.
\end{proposition}
\begin{proof}
\emph{Step 0: the isogenies over $V$.} By \ref{p8:cong:B4} ($S=\Spec V$, $U=\Spec L$) $\psi_{C,L}$ extends uniquely to a homomorphism
$\psi_C\colon A\to A_C$. Since $\ker\psi_{C,L}\subseteq A_L[q^r]$ ($r=r_C$), $[q^r]$ factors as $\psi'_{C,L}\psi_{C,L}$ ($\psi_{C,L}$ is finite flat
surjective by \ref{p8:cong:B3} and \ref{p8:cong:B1}, so $\{\psi_{C,L}\}$ is an fpqc covering, and $[q^r]$ is constant on its fibres; \cite[Tag~023Q]{Stacks}).
Extending $\psi'_{C,L}$ and using uniqueness in \ref{p8:cong:B4}, $\psi'_C\psi_C=q^r$ over $V$; so on the special fibre $\ker\bar\psi_C\subseteq
A_\kappa[q^r]$ is finite (\ref{p8:cong:B1}) and $\bar\psi_C$, a homomorphism of abelian varieties of the same dimension with finite kernel, is
an isogeny (its image is a closed subvariety of dimension $\dim A_\kappa$, by the dimension of fibres). So $\psi_C$ is an isogeny of abelian schemes, $\ker\psi_C$ is finite flat (\ref{p8:cong:B3}) and killed by $q^r$ (multiplication by
$q^r$ on it vanishes on the generic fibre, and $\cO(\ker\psi_C)$ is torsion free). The relations $\psi_C^\vee\lambda_C\psi_C=q^r\lambda$,
$\iota_C(b)\psi_C=\psi_C\iota(b)$, $\eta_C=\psi_C\circ\eta$, $s_C=\psi_C(s)$ hold over $L$, hence over $V$ (two homomorphisms of abelian schemes over
$V$, or two morphisms from a scheme flat over $V$ to a separated $V$-scheme, which agree on the generic fibre agree). So
$\underline A_C=(\psi_C)_*\underline A$ over $V$, and over $\kb$.

\emph{Step 1: the subspace $W_0$.} Choose $\varpi\in w\setminus w^2$ with $\varpi\notin v$ for the places $v\neq w$ above $p$. With $N=\mathrm N_{E/\Q}(\varpi)$ and
$\varpi'=N/\varpi$ (a product of conjugates of $\varpi$, an algebraic integer in $E$, so $\varpi'\in\cO_E$), $\iota(\varpi')\iota(\varpi)=[N]$; so
on every fibre $\iota(\varpi)$ has finite kernel (\ref{p8:cong:B1}) and is an isogeny, its kernel is finite flat (\ref{p8:cong:B3}) and killed by $N$, and $\cG:=A[w]$ is the direct factor $e_w(\ker\iota(\varpi))_{p}$ of its $p$-primary part: on $e_w(\cdot)$ the ring
$\cO_E$ acts through $\cO_E/w^M$, where $\varpi$ generates $w/w^M$; on $e_v(\cdot)$, $v\ne w$, and on the prime-to-$p$ part, $w$ contains an element
acting invertibly. So $\cG$ is finite flat over $V$, and $\cG(L)=\sigma(k_w^n)$ has $q^n$ points, all $L$-rational; $\cG_L$ is \'etale
(\ref{p8:cong:B1}), so $|\cG|=q^n$. Points: every $L$-point of the finite $V$-scheme $\cG$ extends to a $V$-point ($V$ is integrally closed), so
$\cG(L)=\cG(V)$, and reduction gives a homomorphism $\red\colon\cG(V)\to\cG(\kappa)$. By \ref{p8:cong:B5}, $\cG=\coprod_i\Spec B_i$ with $B_i$ local
finite flat; each $B_i\otimes L\ne0$ has an $L$-point, whose $V$-point reduces to the closed point of $\Spec B_i$; so every closed point of
$\cG_\kappa$ has residue field $\kappa$, $\red$ is surjective onto $\cG(\kappa)=\cG(\kb)$, and $\red(P)=\red(P')$ iff $P,P'$ lie in the same
factor. Hence $\ker(\red)=\cG^0(L)$, the $L$-points of the unit factor. Let $\cG^0=\Spec B^0$ be the factor through which the counit factors, and put $W_0:=\ker(\red\circ\sigma)\subseteq k_w^n$. It is a
$k_w$-subspace, since $\red\circ\sigma$ is additive and commutes with the action of $\cO_E$ (reduction is functorial), and
$\sigma(W_0)=\ker(\red)=\cG^0(L)$ by the above. Then $|W_0|=|\cG^0|$ (the order of the finite flat $\cG^0$ is that of its
\'etale generic fibre), and $|\cG^0|=|(\cG_\kappa)^0|=|(\cG_{\kb})^0|$ (the special fibre of $\Spec B^0$ is local with residue field $\kappa$, and
stays local after $\otimes_\kappa\kb$). Now $\Lie(\cG_{\kb})$ is the subspace of $\Lie(A_{\kb})$ killed by $w$; it contains $e_w\Lie(A_{\kb})$,
on which $\cO_E$ acts through a ring homomorphism $\cO_E/w^M\to\kb$ (the space is one-dimensional by \ref{p8:cong:M2}), which kills $w$ because
$\cO_E/w^M$ is local. So $\Lie(\cG_{\kb})\ne0$, $(\cG_{\kb})^0$ is non-trivial (\cref{p8:cong:lem:grp}(b)), and $W_0\ne0$.

\emph{Step 2: the $w$-part of $\ker\psi_C$.} $H_C:=e_w\ker\psi_C$ is finite flat over $V$ with generic fibre $\sigma(C)$ (\ref{p8:cong:M4}(b));
as its coordinate ring is torsion free, $H_C$ is the closure of $\sigma(C)$, so $H_C\subseteq\cG$. As in Step~1, $H_C(\kb)=\red(\sigma(C))$.
Since $\red\circ\sigma$ is a homomorphism with kernel $W_0$,
\begin{equation}\label{p8:cong:eq:points}
H_C(\kb)=\red\,\sigma(C+W_0),\qquad |H_C(\kb)|=q^{\dim(C+W_0)-\dim W_0},\qquad |H_C|=q^{r_C}.
\end{equation}

\emph{Step 3: the kernels on the special fibre.} Over $\kb$ put $m=m_C$, $B_C=A_{C,\kb}^{(p^m)}$ and $\Phi_C=F^m\circ\bar\psi_C\colon
A_{\kb}\to B_C$, where $\bar\psi_C$ is the special fibre of $\psi_C$ and $F^m$ the relative Frobenius of $A_{C,\kb}$. The point $x_C$ is the base
change of $\underline A_C$ along $\Frob^m_{\kb}$, i.e.\ the tuple $(B_C,\lambda_C^{(p^m)},\iota_C^{(p^m)},\eta_C^{(p^m)},s_C^{(p^m)})$. By the
naturality of $F^m$ (\cite[Tag~0CC9]{Stacks}) and \cref{p8:cong:lem:frob}(c), this tuple is $(F^m)_*\underline A_{C,\kb}$, hence
\begin{equation}\label{p8:cong:eq:transport}
x_C=(\Phi_C)_*\underline A_{\kb},\qquad \Phi_C^\vee\lambda_{B_C}\Phi_C=p^mq^{r_C}\lambda=q^n\lambda .
\end{equation}
Let $K_C=\ker\Phi_C$. It is killed by a power $p^a$ of $p$ (if $\Phi_C(x)=0$ then $\bar\psi_C(x)\in\ker F^m$, which is killed by some $p^N$, so
$p^Nx\in\ker\bar\psi_C$, which is killed by $q^r$). We compute $e_uK_C=\sum_{v\mid u}e_vK_C$.

For $v\mid u$, $v\ne w$: $e_v\ker\bar\psi_C=0$ (Step~0, \ref{p8:cong:M4}(b)) and $|e_v\ker F^m|=p^{m\cdot0}=1$ (\cref{p8:cong:lem:frob}(b),
\ref{p8:cong:M2} for the point $\underline A_{C,\kb}$, which lies over $w$). The sequence $0\to\ker\bar\psi_C\to K_C\to\ker F^m\to0$ is exact
with $K_C\to\ker F^m$ faithfully flat: it is the base change of the faithfully flat $\bar\psi_C$ along $\ker F^m\subseteq A_{C,\kb}$. Taking
$e_v$-parts it stays exact: $K_C\to\ker F^m$ is the product of the maps $\phi_{v'}\colon e_{v'}K_C\to e_{v'}\ker F^m$, and the base change of the
product along $e_v\ker F^m\times\{0\}$ is $\phi_v\circ\mathrm{pr}_1\colon e_vK_C\times\prod_{v'\ne v}\ker\phi_{v'}\to e_v\ker F^m$, which is flat
and surjective; as $\cO(\prod_{v'\neq v}\ker\phi_{v'})$ is a non-zero free $\kb$-module, $\phi_v$ is flat and surjective. By
\cref{p8:cong:lem:grp}(d), $|e_vK_C|=|e_v\ker\bar\psi_C|\cdot|e_v\ker F^m|$ for every $v\mid p$. So $e_vK_C=0$ for $v\mid u$, $v\ne w$, and
\[
|e_wK_C|=|H_C|\cdot|e_w\ker F^m|=q^{r_C}\cdot p^{m}=q^n
\]
by \eqref{p8:cong:eq:points} and \cref{p8:cong:lem:frob}(b) with $\dim e_w\Lie(A_{C,\kb})=1$ (\ref{p8:cong:M2}).

The $\kb$-points: $F^m$ is injective on $\kb$-points (\cref{p8:cong:lem:frob}(a)), so $K_C(\kb)=\ker\bar\psi_C(\kb)$ and
$(e_wK_C)(\kb)=H_C(\kb)=\red\,\sigma(C+W_0)$ by \eqref{p8:cong:eq:points}. By \cref{p8:cong:lem:grp}(a),
$|(e_wK_C)^0|=q^n/q^{\dim(C+W_0)-\dim W_0}$.

The connected part: $e_wK_C$ is killed by $p^a$, so $(e_wK_C)^0\subseteq\mathcal C:=(e_wA_{\kb}[p^a])^0$, and
$\Lie(\mathcal C)\subseteq e_w\Lie(A_{\kb})$ has dimension $\le1$ (\ref{p8:cong:M2}). By \cref{p8:cong:lem:grp}(c), $(e_wK_C)^0$ is the unique
closed subscheme of $\mathcal C$ of order $q^{\,n+\dim W_0-\dim(C+W_0)}$ (we take $a$ large enough for all $C$ at once).

So $e_wK_C$ has $\kb$-points and connected component depending only on $C+W_0$, and by \cref{p8:cong:lem:grp}(a), $e_wK_C$, hence $e_uK_C$, depends only
on $C+W_0$.

\emph{Step 4: equal $u$-kernels give isomorphic targets.} Let $C+W_0=C'+W_0$; write $\Phi=\Phi_C$, $\Phi'=\Phi_{C'}$, $B=B_C$, $B'=B_{C'}$,
$\lambda_B,\lambda_{B'}$ their polarisations, $\lambda$ that of $A_{\kb}$; so $e_uK_C=e_uK_{C'}$. All homomorphism groups are torsion free (if
$Nh=0$ then $h$ maps the connected reduced $B$ into the finite $B'[N]$ and sends $0$ to $0$, so $h=0$), and we compute in
$\Hom^0(\cdot,\cdot)=\Hom(\cdot,\cdot)\otimes\Q$, in which isogenies are invertible: if $\ker\phi$ is killed by $N$, then $[N]=\phi'\phi$ for some
$\phi'$ (\cite[Tag~023Q]{Stacks}), and then $\phi\phi'=[N]$ as $\phi$ is an epimorphism. A finite kernel is killed by some $N$: its points form a
finite group, and by \cref{p8:cong:lem:grp}(b) and (a) a multiple of every point lies in the connected component, which is killed by a power of $p$.
The polarisations $\lambda$, $\lambda_B$, $\lambda_{B'}$ are invertible in $\Hom\otimes\Z_{(p)}$. Indeed each is the special fibre, or a
Frobenius twist of the special fibre, of the polarisation $\lambda_V$ of one of the tuples over $V$; $\ker\lambda_V$ is finite flat
(\ref{p8:cong:B3}) of some order $d$ prime to $p$, its generic fibre is \'etale (\ref{p8:cong:B1}) with a group of $\bar L$-points of
order $d$, hence killed by $d$, and so $\ker\lambda_V$ is killed by $d$ ($\cO(\ker\lambda_V)$ is torsion free); hence so are its special
fibre and every Frobenius twist of it, $[d]=\mu\lambda$ for some homomorphism $\mu$ \cite[Tag~023Q]{Stacks}, and $\lambda^{-1}=d^{-1}\mu$.

(i) Choose $c\in\cO_{K_0}$ with $c\equiv1\bmod u^a$ and $c\equiv0\bmod\bar u^a$. On a group scheme killed by $p^a$, $\iota(c)$ acts as the
idempotent $e_u$. If $x\in K_C$ (a point with values in any $\kb$-scheme) then $cx=e_ux\in e_uK_C=e_uK_{C'}\subseteq K_{C'}$, so $\Phi'\circ c$
kills $K_C$ and factors uniquely as $\Phi'c=h_1\Phi$ with $h_1\colon B\to B'$ (\cite[Tag~023Q]{Stacks}: $\Phi$ is finite flat surjective, and
$\Phi'c$ is constant on the fibres of $\Phi$). Symmetrically $\Phi c=h_1'\Phi'$ with $h_1'\colon B'\to B$.

(ii) Put $\mathcal V=\lambda^{-1}\Phi^\vee\lambda_B$ and $\mathcal V'=\lambda^{-1}\Phi'^\vee\lambda_{B'}$ in $\Hom^0$; by
\eqref{p8:cong:eq:transport}, $\mathcal V\Phi=q^n=\mathcal V'\Phi'$. Put $h_2=\lambda_{B'}^{-1}h_1'^\vee\lambda_B\in\Hom^0(B,B')$. The Rosati condition
gives $\lambda^{-1}\iota(c)^\vee=\iota(\bar c)\lambda^{-1}$, so
\[
\mathcal V'h_2=\lambda^{-1}(h_1'\Phi')^\vee\lambda_B=\lambda^{-1}(\Phi c)^\vee\lambda_B=\lambda^{-1}c^\vee\Phi^\vee\lambda_B=\bar c\,\mathcal V,
\]
hence $\mathcal V'h_2\Phi=\bar c\,q^n=\mathcal V'\Phi'\bar c$, and since $\mathcal V'$ is invertible in $\Hom^0$, $h_2\Phi=\Phi'\bar c$.

(iii) $e:=c+\bar c\in\cO_{K_0}$ is $\equiv1$ modulo $u^a$ and modulo $\bar u^a$, so it is a unit in $\cO_{K_0}\otimes\Z_{(p)}$. Put
$j=\iota_{B'}(e)^{-1}(h_1+h_2)\in\Hom^0(B,B')$. Since $\Phi'$ is $\cO_E$-linear, $j\Phi=\iota_{B'}(e)^{-1}\Phi'\iota(c+\bar c)=
\iota_{B'}(e)^{-1}\iota_{B'}(e)\Phi'=\Phi'$. Symmetrically there
is $j'$ with $j'\Phi'=\Phi$; then $j'j\Phi=\Phi$ and $jj'\Phi'=\Phi'$, so $j$ is invertible in $\Hom^0$ with inverse $j'$.

(iv) $j$ is an isomorphism of abelian varieties. Some $Nj$ with $N$ prime to $p$ is a homomorphism ($j$ lies in $\Hom\otimes\Z_{(p)}$ by
construction), and $Nj\Phi=N\Phi'$. For a point $x$ of $K_C$, $y=\Phi'(x)$ satisfies $Ny=0$ and $p^ay=0$, so $y=0$: $K_C\subseteq K_{C'}$, and
symmetrically $K_C=K_{C'}$. Then $\Phi'$ factors as $j_0\Phi$ and $\Phi$ as $j_0'\Phi'$ (\cite[Tag~023Q]{Stacks}), $j_0j_0'=1$ and $j_0'j_0=1$
because $\Phi,\Phi'$ are epimorphisms, and $j_0=j$ in $\Hom^0$.

(v) $j$ carries the structures. $j\circ\iota_B(b)=\iota_{B'}(b)\circ j$ (compose with the epimorphism $\Phi$); $j\circ(\Phi\circ\eta)=\Phi'\circ
\eta$ and $j(\Phi(s))=\Phi'(s)$; and $\Phi^\vee(j^\vee\lambda_{B'}j)\Phi=\Phi'^\vee\lambda_{B'}\Phi'=q^n\lambda=\Phi^\vee\lambda_B\Phi$, so
$j^\vee\lambda_{B'}j=\lambda_B$ (cancel the epimorphism $\Phi$ on the right, and $\Phi^\vee$ on the left: in $\Hom^0(B^\vee,A^\vee)$ we have
$\Phi^\vee=q^n\lambda\,\Phi^{-1}\lambda_B^{-1}$ by \eqref{p8:cong:eq:transport}, so $\Phi^\vee$ is invertible there and can be cancelled on the left,
$\Hom(B,B^\vee)$ being torsion free).
By \eqref{p8:cong:eq:transport} and \ref{p8:cong:M1}, $x_C=x_{C'}$.
\end{proof}

\subsection{Proof of Theorem~\ref{p8:cong:thm:I5}}\label{p8:cong:sec:proofI5}
Let $x\in W(k)$ lie over $w$, let $z\in W$ be its image point and $\kappa(z)\subseteq k$ the residue field, so $x=z\circ\Spec\iota$ for the
canonical point $z\colon\Spec\kappa(z)\to W$ and $\iota\colon\kappa(z)\to k$. Since $\Frob$ commutes with $\iota$, applying
$\Z[Z(\kappa(z))]\to\Z[Z(k)]$ to the relation for $z$ gives the relation for $x$. So we may take $x=z$, $k=\kappa(z)$.

\emph{An arc.} $W$ is noetherian and $W_E$ is dense in it (\ref{p8:cong:M3}), so every irreducible component of $W$ meets the open set $W_E$
(otherwise $W_E$ would lie in the union of the other components, a closed set), and $z$ is a specialisation of the generic point $\xi\in W_E$ of a
component. By \cite[Tag~054F]{Stacks} there are a discrete valuation ring $V_0$ and $\alpha_0\colon\Spec V_0\to W$ mapping the generic point to
$\xi$ and the closed point to $z$. Let $V_1$ be its completion, a complete discrete valuation ring with the same residue field
\cite[Ch.~II, \S1, p.~27]{Serre1979}; its fraction field contains $\kappa(\xi)\supseteq E$, so it has characteristic $0$. Apply \ref{p8:cong:M4} to
$y=\alpha_0|_{\Frac V_1}$; it gives a finite extension $L$ of $\Frac V_1$. Let $V$ be the integral closure of $V_1$ in
$L$: a complete discrete valuation ring, finite over $V_1$ \cite[Ch.~II, \S2, Prop.~3, p.~28]{Serre1979}, whose residue field $\kappa$ is finite
over $\kappa(z)$. Let $\alpha\colon\Spec V\to W$ be the composite; its closed point maps to $z$, and $\Ow\to V$ is local since $z$ lies over $w$.

\emph{The objects over $V$.} $y_C:=p_{g_C}\circ\alpha\in Z(V)$ is represented by a tuple $\underline A_C$ over $V$ (\ref{p8:cong:M1}), and
$\underline A:=\underline A_{\{0\}}$ represents $\pi\circ\alpha$ ($g_{\{0\}}=1$). Over $L$, \ref{p8:cong:M4} gives a tuple $\underline A'$ representing $\pi(y_L)$, with $\sigma$ and the $\psi_{C,L}$;
transporting $\sigma$ and the $\psi_{C,L}$ along an isomorphism $\underline A'\cong\underline A_L$ of tuples (both represent $\pi(y_L)$), we get
$\underline A_{C,L}\cong(\psi_{C,L})_*\underline A_L$; replacing $\psi_{C,L}$ by its composite with this isomorphism, the hypotheses of
\cref{p8:cong:prop:step} hold. Let $W_0\ne0$ be the subspace it provides.

\emph{Descent of the relation.} Let $\bar z\in W(\kb)$ be the special fibre of $\alpha$ followed by $\kappa\subseteq\kb$. Then
$p_{g_C}(\bar z)^{(p^{m_C})}=x_C$ in the notation of \cref{p8:cong:prop:step}, so $C\mapsto p_{g_C}(\bar z)^{(p^{m_C})}$ depends only on $C+W_0$,
and \cref{p8:cong:lem:qbin} gives $\sum_C\mu(C)[p_{g_C}(\bar z)^{(p^{m_C})}]=0$ in $\Z[Z(\kb)]$. Now $\bar z=z\circ\Spec\iota'$ for the
embedding $\iota'\colon\kappa(z)\to\kb$, and $Z(\kappa(z))\to Z(\kb)$, $y\mapsto y\circ\Spec\iota'$, is injective and commutes with twists. A
relation $\sum_C\mu(C)[y_C]$ in $\Z[Z(\kappa(z))]$ whose image in $\Z[Z(\kb)]$ vanishes vanishes itself (an injective map of sets induces an
injective map of free abelian groups). Hence $\sum_C\mu(C)[p_{g_C}(z)^{(p^{m_C})}]=0$. \qed

\begin{remark}[Wedhorn 2000: what is proved, and for which places]\label{p8:cong:rem:wedhorn}
We read \cite{Wedhorn2000} (all pages; the numbering below is as printed).
(1) \emph{Setting} (3.1), pp.~56--57: a Shimura--PEL datum ``integral and unramified at $p$'': $B_{\Q_p}$ is a product of matrix algebras over
\emph{unramified} extensions of $\Q_p$; $\cO_B\otimes\Z_p$ is a maximal order; the lattice $L$ is self-dual at $p$, so the level at $p$ is the
hyperspecial stabiliser of $L$ (no level at any place above $p$); $\mathcal A_D$ is the associated moduli stack defined by Kottwitz (p.~57), without level structure.
(2) From (5.1) on, p.~59: ``From now on we assume that $E_v=\Q_p$'' (equivalent there to density of the ordinary locus, citing [We], 1.6.3).
(3) The main theorems (5.12), p.~63, ``Assume the relative density condition. Then the Frobenius correspondence in
$\Q[p\text{-}\mathrm{Isog}_D\otimes\mathbb F_p]$ is a root of the Hecke polynomial $H_{G,\mu}$'', and (5.13), p.~63, ``If $G_{\Q_p}$ is split, the
image of $T_p$ under the specialization map is the sum of the conjugates of the Frobenius isogeny under the Weyl group''. Relative density is
proved in \S6 when $G_{\Q_p}$ is split, i.e.\ when $K=\Q_p$ in the classification (6.1), p.~66 (``Note that this excludes the unitary case''). The
relation is one in the $\Q$-algebra generated by the components of the stack of $p$-isogenies in characteristic $p$ (\S\S3--5; (3.4), p.~58),
i.e.\ of \emph{cycles}; it is proved by restricting to the ordinary locus, where the multiplicities are computed by Serre--Tate theory
(Introduction, p.~45, and \S5).

For our $E$ and a safe $w$ over $p$: (1) fails whenever $p$ ramifies in $E$ (all $p\le7$), and whenever the formal proof's level $\mathfrak N$ is divisible by a
place $v\ne w$ above $u$ (allowed at a safe place); (2) fails unless $E_w=\Q_p$; the main theorem (5.12) is conditional on the relative density condition (5.11), p.~62, which \S6 proves
only when $G_{\Q_p}$ is split, i.e.\ $K=\Q_p$ in (6.1); for $B=E$ ($p$ split in $K_0$, the linear case) this means $E_v=\Q_p$ for every
$v\mid p$, i.e.\ $p$ splits completely in $E$ (our reading of (6.1)). So Wedhorn's theorem covers at most the safe
places over primes $p$ that split completely in $E$ with $\mathfrak N$ prime to $p$; and even there it gives an identity of cycles on the special
fibre of the Hecke correspondence, not the formal proof's pointwise relation on the covers. Neither implies the other without further work. A restriction of the
seed to such places is conceivable for I8 (the seed uses Frobenius on a density-one set), but not for I10, which needs the relation at a place
above $\ell$ for every prime $\ell$ (\cref{p8:sec:interface}). We therefore do not use \cite{Wedhorn2000}. The formal proof presents it as the ``source'' of the known
result and says that its own step ``uses no ordinary locus''.

\emph{Moonen 2004.} The final section of \cite{Moonen2004} (\S4.2, pp.~260--267) treats congruence relations on PEL moduli spaces with good
reduction at a prime $p>2$: $B\otimes\Q_p$ unramified, $\cO_B\otimes\Z_p$ a maximal order, a lattice self-dual at $p$, and level $G(\Z_p)$ at $p$
(4.1.1--4.1.2, p.~256); unlike Wedhorn's (5.1), the reflex completion is not assumed to be $\Q_p$. Its main result, Cor.~4.2.14, p.~267, is that the
Frobenius correspondence $\Phi$ satisfies $H_{(G',X')}(\Phi)=0$ in the $\Q$-algebra generated by the irreducible components of the ordinary part
$J_0^{\mathrm{ord}}$ of the special fibre of the scheme of $p$-isogenies, the Hecke algebra acting through specialisation of cycles; Cor.~4.2.15,
p.~267, gives the relation in the algebra of all of $J_0$ when $J_0^{\mathrm{ord}}$ is Zariski dense in $J_0$ (Wedhorn's relative density
condition), and 4.2.16 notes that this condition may fail. Theorem~4.2.13, on which both rest, is proved there (p.~267) by reference to the Siegel case,
\cite[p.~263]{FaltingsChai1990}, and some details of Lemma~4.2.2 are left to the reader (p.~262). These are again identities of cycles, for $p>2$ unramified
in the PEL data and hyperspecial level at $p$; they cover none of the safe places over $2,3,5,7$ and none with level at another place above $p$, and
they carry no step here.
\end{remark}

\begin{remark}[What the formal proof does, I5]\label{p8:cong:rem:R-I5}
The formal proof works with arcs through the graph closures of its theta-value model, while this text uses the moduli model. Here the arc is obtained from \cite[Tag~054F]{Stacks}, completion and a finite extension. The formal proof counts torsion sections and uses Cartier density to identify the reduced kernels; here the kernels are finite group schemes determined by their points and connected components. Both routes use the polarisation to pass from the $u$-part to the whole kernel. The formal proof concludes by rigidity of the theta family; here the moduli property gives the conclusion. Both use Möbius inversion and the $q$-binomial theorem for cancellation; \cref{p8:cong:lem:qbin} carries out the inversion by induction. Descent from $\kb$ to $k$ and the quantifiers in the statement agree.
\end{remark}

\subsection{I8: from the pointwise relation to cohomology}\label{p8:cong:sec:I8}
\begin{lemma}[\GeometryTag{GEO}\enspace Pointwise relations act as zero on torsion \'etale cohomology]\label{p8:cong:lem:key}
Let $k_0$ be a field, $X$ a scheme of finite type over $k_0$, $Y$ a separated $k_0$-scheme, $f_1,\dots,f_s\colon X\to Y$ morphisms over $k_0$ and
$m_1,\dots,m_s\in\Z$. Assume that for every point $x\in X$, with canonical point $\tilde x\colon\Spec\kappa(x)\to X$,
$\sum_im_i[f_i\circ\tilde x]=0$ in $\Z[Y(\kappa(x))]$. Then for every torsion abelian group $\Lambda$ and every $t\ge0$,
\[
\textstyle\sum_im_if_i^*=0\colon H^t_\et(Y,\Lambda)\to H^t_\et(X,\Lambda).
\]
\end{lemma}
\begin{proof}
\emph{Strata.} For $i,j$ let $E_{ij}=(f_i,f_j)^{-1}(\Delta_Y)\subseteq X$, a closed subscheme ($Y$ is separated). For $x\in X$, $f_i\circ\tilde x=
f_j\circ\tilde x$ iff $\tilde x$ factors through $E_{ij}$, iff $x\in E_{ij}$ (a morphism from the spectrum of a field factors through a closed
subscheme iff its image point lies in it). For an equivalence relation $P$ on $\{1,\dots,s\}$ let $X_P=\bigcap_{i\sim_Pj}E_{ij}\cap
\bigcap_{i\not\sim_Pj}(X\setminus E_{ij})$, a locally closed subset; the $X_P$ cover $X$. Let $\bar X_P$ be the closure of $X_P$ with its reduced
structure. If $X_P\ne\emptyset$, pick $x\in X_P$: the points $f_i\circ\tilde x$ are equal for $i\sim_Pj$ and distinct otherwise, so the hypothesis
gives $\sum_{i\in c}m_i=0$ for every class $c$ of $P$. If $i\sim_Pj$ then $\bar X_P\subseteq E_{ij}$ ($E_{ij}$ is closed), and as $\bar X_P$ is reduced,
$\bar X_P\to X$ factors through $E_{ij}$, i.e.\ $f_i|_{\bar X_P}=f_j|_{\bar X_P}$. Hence, writing $f_c$ for the common restriction on a class $c$,
\begin{equation}\label{p8:cong:eq:classes}
\textstyle\sum_im_i\,(f_i|_{\bar X_P})^*=\sum_c\bigl(\sum_{i\in c}m_i\bigr)f_c^*=0
\end{equation}
as maps $\mathcal I(Y)\to\mathcal I(\bar X_P)$, for every abelian presheaf $\mathcal I$ on a site containing these schemes.

\emph{The covering.} The family $\{\bar X_P\to X\}_P$ is an $h$-covering. Each $\bar X_P\to X$ is a closed immersion of finite presentation ($X$ is
noetherian). For an affine open $U\subseteq X$, $\coprod_P(\bar X_P\cap U)\to U$ is proper (a finite disjoint union of closed immersions) and surjective,
and the affine schemes $\bar X_P\cap U$ cover its source; so it is a standard ph covering refining $\{\bar X_P\cap U\to U\}$
\cite[Tag~0DBD, Def.~34.8.1]{Stacks}, and $\{\bar X_P\to X\}$ is a ph covering \cite[Tag~0DBG, Def.~34.8.4]{Stacks}. A ph covering by morphisms
locally of finite presentation is an $h$-covering \cite[Tag~0ETS, Def.~38.34.2; Tag~0ETR, Lemma~38.34.1]{Stacks}.

\emph{Cohomology.} Work in the big $h$-site $(Sch/S)_h$, $S=\Spec k_0$, of \cite[Tag~0EW7, \S59.103]{Stacks}, chosen to contain $X$, $Y$ and the
$\bar X_P$. Let $\Lambda\to\mathcal I^\bullet$ be an injective resolution in abelian sheaves on it. For an object $T$, $H^t_h(T,\Lambda)=
H^t(\mathcal I^\bullet(T))$ (cohomology over the object $T$; it equals that of the localised site, \cite[Tag~03F3, Lemma~21.7.1]{Stacks}), and a morphism $f\colon T\to T'$ of objects induces $f^*$ through the restriction maps $\mathcal I^\bullet(T')\to
\mathcal I^\bullet(T)$. For $\xi\in\mathcal I^t(Y)$ put $\theta=\sum_im_if_i^*\xi\in\mathcal I^t(X)$. By \eqref{p8:cong:eq:classes} its restriction
to every $\bar X_P$ is $0$; as $\mathcal I^t$ is a sheaf and $\{\bar X_P\to X\}$ a covering, $\theta=0$. So $\sum_im_if_i^*\colon\mathcal I^\bullet(Y)
\to\mathcal I^\bullet(X)$ is the zero map of complexes, and $\sum_im_if_i^*=0$ on $H^t_h(\cdot,\Lambda)$.
Finally, for every object $T$ (with structure map $f\colon T\to S$) and torsion $\Lambda$ consider
\[
H^t(T_\et,\Lambda)\xrightarrow{\ (a)\ }H^t_\et\bigl(T,\pi_S^{-1}\Lambda\bigr)\xrightarrow{\ (b)\ }
H^t_h\bigl(T,\epsilon_S^{-1}\pi_S^{-1}\Lambda\bigr)=H^t_h(T,\Lambda),
\]
where $H^t_\et(T,-)$, $H^t_h(T,-)$ denote cohomology over the object $T$ of $(\mathit{Sch}/S)_\et$, resp.\ $(\mathit{Sch}/S)_h$.
Map (b) is $R\Gamma(T,-)$ applied to $\pi_S^{-1}\Lambda\to R\epsilon_{S,*}\epsilon_S^{-1}\pi_S^{-1}\Lambda$, an isomorphism by
\cite[Tag~0EWF, Lemma~59.103.5(3)]{Stacks} ($X=S$), using $R\Gamma(T,R\epsilon_{S,*}-)=R\Gamma_h(T,-)$ ($\epsilon_{S,*}$ is the identity on
underlying presheaves); it is natural in $T$, being induced by one morphism of complexes of sheaves on the big site.
Map (a) is the bijection of \cite[Tag~0757, Lemma~59.99.3(3)]{Stacks} ($K=\Lambda$; $f_{small}^{-1}\Lambda=\Lambda$). Its proof computes both
sides from one injective resolution $\pi_S^{-1}\Lambda\to\mathcal J^\bullet$ on $(\mathit{Sch}/S)_\et$: $i_f^{-1}\mathcal J^\bullet$ is an injective
resolution of $\Lambda$ on $T_\et$ (Lemma~59.99.1 there; $i_f^{-1}$ is exact and $i_f^{-1}\pi_S^{-1}=f_{small}^{-1}$), and
$(i_f^{-1}\mathcal J)(U/T)=\mathcal J(U/S)$ \cite[Tag~0214, Lemma~34.4.13]{Stacks}, so $\Gamma(T_\et,i_f^{-1}\mathcal J^\bullet)=\mathcal J^\bullet(T)$.
It is natural in $T$: for a morphism $h\colon T\to T'$ of $S$-schemes ($f=f'h$), the restriction maps $\mathcal J(U/S)\to\mathcal J(U\times_{T'}T/S)$,
$U$ \'etale over $T'$, form a morphism $i_{f'}^{-1}\mathcal J^\bullet\to h_{small,*}i_f^{-1}\mathcal J^\bullet$
(\cite[Tag~0214, Lemma~34.4.17(2)]{Stacks} for $h_{small,*}$) over $\Lambda\to h_{small,*}\Lambda$;
since $h_{small,*}$ preserves injectives (it is right adjoint to the exact $h_{small}^{-1}$), any two such morphisms are homotopic, and it therefore induces
$h^*\colon H^t(T'_\et,\Lambda)\to H^t(T_\et,\Lambda)$, and on global sections it is the restriction $\mathcal J^\bullet(T')\to\mathcal J^\bullet(T)$.
Since $\epsilon_S^{-1}\pi_S^{-1}\Lambda$ is the constant $h$-sheaf $\Lambda$ \cite[Tag~0EW8, Lemma~59.103.1]{Stacks}, the composite is a bijection
$H^t(T_\et,\Lambda)\to H^t_h(T,\Lambda)$ for every $T$ which commutes with pull-back along morphisms of $S$-schemes; this is the comparison of
\cite[Tag~0EWH, Lemma~59.103.7]{Stacks}, with its naturality.
\end{proof}

\begin{theorem}[\NumberTag{GAL}\enspace Cohomological congruence relation away from $\ell$]\label{p8:cong:thm:I8}
Let $A\subset\Om$ be a valuation ring containing the image of $R$, lying over a safe place $w$ (so $p\in\mathfrak m_A$), with $\ell\in A^\times$.
Let $g\in G_E$ with $g(A)=A$ and $g(a)\equiv a^{q}\bmod\mathfrak m_A$ for $a\in A$, where $q=p^f$. Let $Y$ be smooth and proper over $R$ and $W$
proper over $R$, $u_1,\dots,u_s\colon W\to Y$ morphisms over $R$, $m_i\in\Z$, $e_i\in\Z_{\ge0}$, such that for every field $k$ of characteristic
$p$ and every $x\in W(k)$ over $w$, $\sum_im_i[u_i(x)^{(p^{fe_i})}]=0$ in $\Z[Y(k)]$. Then for all $n$ and $x\in\VVc^n(Y)$,
\[
\textstyle\sum_im_i\,u_i^*\bigl(\rho_Y(g)^{-e_i}x\bigr)=0\quad\text{in }\VVc^n(W),
\]
where $\VVc^n(X)=\Q_\ell\otimes\varprojlim_mH^n_\et(X_\Om,\Z/\ell^m)$ and $\rho_X(g)=(\mathrm{id}_X\times\Spec g)^*$, as in \cref{p8:coh:sec:setting}.
\end{theorem}
The same holds, with the same proof, if $R$ is replaced by $\Ow$ (then $Y,W$ need only be given over $\Ow$; note $A\cap E\supseteq\Ow$).
For $Y=Z=\mathcal Z_w$ and $W=\mathcal W_{w,i}$ over $\Ow$ (\cref{p8:mod:sec}, $w$ as in \S\ref{p8:cong:sec:setting}),
$u_C=p_{g_C}$, $m_C=\mu(C)$, $e_C=n-r_C$, the hypothesis is \cref{p8:cong:thm:I5}. This is
The formal proof's statement (the formal proof allows any group $\Gamma$ acting on $\Om$ by $R$-algebra automorphisms; such automorphisms fix $E=\Frac R$, so act through $G_E$;
The formal proof assumes only properness and an abstract smoothness condition for $Y$). In the seed it is applied with $g=s^{-1}$, $s$ a geometric
Frobenius.

\begin{proof}
Fix $m$ and put $\Lambda=\Z/\ell^m$; the statement for $\VVc^n$ follows by passing to $\varprojlim_m$ and $\Q_\ell\otimes$.

\emph{The base.} $A$ is a valuation ring with algebraically closed fraction field, hence strictly henselian with algebraically closed residue field
$\kb:=A/\mathfrak m_A$ \cite[Lemma~5.3, p.~38]{BhattMathew} ($A$ is absolutely integrally closed: a monic polynomial over $A$ has its roots in
$\Om$, integral over $A$, hence in $A$) (also the first paragraph of the proof of \cref{p8:coh:prop:unram}). Put $S=\Spec A$, $X_A=X\times_RS$, $X_{\kb}$, $X_\Om$ for $X\in\{W,Y\}$, with $i_X\colon X_{\kb}\to X_A$, $h_X\colon X_\Om\to X_A$.
By proper base change, $i_X^*\colon H^n(X_A,\Lambda)\to H^n(X_{\kb},\Lambda)$ is bijective for $X$ proper over $R$
(\cite[Tag~03Q9, Thm.~59.53.1; Tag~0DDF, Lemma~59.91.13]{Stacks}, with $\cO^{sh}_{S,\bar s}=A$); by smooth and proper base change
\cite[Tag~0GKD, Lemma~59.94.4]{Stacks}, $h_Y^*$ is bijective ($\ell\in A^\times$). This is the argument written out in the proof of the I7
proposition \cref{p8:coh:prop:unram}, whose first two paragraphs we use verbatim; only properness of $W$ is used for $i_W^*$.

\emph{Galois action.} $g$ induces $\sigma_X=\mathrm{id}_X\times\Spec g$ on $X_A$ with $\sigma_Xh_X=h_X(\mathrm{id}\times\Spec g)$ and
$\sigma_Xi_X=i_X\bar\sigma_X$, where $\bar\sigma_X=\mathrm{id}\times\Spec\bar g$ and $\bar g\colon\kb\to\kb$, $\bar g(t)=t^q$, is the map
induced by $g$. All of $\sigma,\bar\sigma,h,i$ commute with the $u_i$.

\emph{Frobenius on the special fibre.} $X_{\kb}=X_0\times_{k_w}\kb$ with $X_0=X\times_R\Spec k_w$ ($R\to A\to\kb$ factors through $R/(w\cap R)=k_w$).
The $q$-power absolute Frobenius $\Fr_{X_0}^f$ is a morphism over $\Spec k_w$ ($k_w=\mathbb F_q$); put $\Phi_X=\Fr_{X_0}^f\times\mathrm{id}_{\kb}$, a
$\kb$-morphism of $X_{\kb}$. The absolute Frobenius of a fibre product is the fibre product of the absolute Frobenii, so
$\Fr_{X_{\kb}}^f=\Phi_X\circ\bar\sigma_X=\bar\sigma_X\circ\Phi_X$. By the ``baffling theorem'' \cite[Tag~03SN, Thm.~64.3.3]{Stacks},
$(\Fr_{X_{\kb}}^f)^*=\mathrm{id}$ on $H^n(X_{\kb},\Lambda)$; hence $\Phi_X^*=(\bar\sigma_X^*)^{-1}$.

\emph{The relation on the special fibre.} For a field $K\supseteq\kb$ a $K$-point of $W_{\kb}$ is a pair $(x_0,\omega)$, $x_0\in W(K)$ over $w$ and
$\omega\colon\kb\to K$; $\Phi_Y^{e}(u_i(x_0,\omega))=(u_i(x_0)^{(p^{fe})},\omega)$ (absolute Frobenius commutes with every morphism, so
$\Fr^f_{Y_0}\circ y=y\circ\Fr^f_{\Spec K}$). Since $y\mapsto(y,\omega)$ is injective, the hypothesis gives
$\sum_im_i[\Phi_Y^{e_i}u_i(x_0,\omega)]=0$ in $\Z[Y_{\kb}(K)]$ for every point of $W_{\kb}$. By \cref{p8:cong:lem:key} ($k_0=\kb$, $X=W_{\kb}$,
$f_i=\Phi_Y^{e_i}\circ u_i$),
\[
\textstyle\sum_im_iu_i^*(\bar\sigma_Y^*)^{-e_i}=\sum_im_i(\Phi_Y^{e_i}u_i)^*=0\colon H^n(Y_{\kb},\Lambda)\to H^n(W_{\kb},\Lambda).
\]

\emph{Transport.} Let $x\in H^n(Y_\Om,\Lambda)$; write $x=h_Y^*z$. Then $\rho_Y(g)^{-e_i}x=h_Y^*(\sigma_Y^*)^{-e_i}z$, and
$y:=\sum_im_iu_i^*(\sigma_Y^*)^{-e_i}z\in H^n(W_A,\Lambda)$ satisfies $i_W^*y=\sum_im_iu_i^*(\bar\sigma_Y^*)^{-e_i}i_Y^*z=0$. As $i_W^*$ is injective,
$y=0$, and $\sum_im_iu_i^*\rho_Y(g)^{-e_i}x=h_W^*y=0$.
\end{proof}

\begin{remark}[What the formal proof does, I8; and what the standard argument needs]\label{p8:cong:rem:R-I8}
The formal proof and this text use smooth base change for $Y$, proper base change for $W$, and the fact that Frobenius acts trivially. The formal proof establishes the relation on a cohomologically dense locus using test-ring cohomology and valuation-ring points; for ordinary étale cohomology, \cref{p8:cong:lem:key} uses closures of strata and the $h$-topology. The formal proof cites the arc-topology of \cite{BhattMathew}; the standard argument here uses \cite[Tag~0EWH]{Stacks}. The formal proof does not identify its cohomology with étale cohomology. The relation is used only at the canonical points of $W_{\kb}$ and descends from $\VVc^n(W)$ to $\VVc^n(Z)$ through injectivity of $\pi^*$ (\cref{p8:coh:prop:descent}).
\end{remark}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\et}{\mathrm{\acute et}}
\providecommand{\proet}{\mathrm{pro\acute et}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Dcris}{D_{\rm cris}}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Bp}{B^+}
\providecommand{\Amax}{A_{\max}}
\providecommand{\Ainf}{A_{\inf}}
\providecommand{\VV}{V}
\providecommand{\Om}{\Omega}
\providecommand{\cF}{\mathcal{F}}
\providecommand{\Spa}{\operatorname{Spa}}

\section{The seed model: \texorpdfstring{$\ell$}{l}-adic cohomology, reduction, and \texorpdfstring{$p$}{p}-adic comparison}\label{p8:coh:sec}

This section establishes, for the \emph{standard} objects (\'etale cohomology of the generic fibre of a smooth projective model), properties I6, I7 and I13 of the interface in the form in which the formal proof's seed consumes them. On the main line of Part~VIII this section supplies the setting (\S\ref{p8:coh:sec:setting}), I6 (\S\ref{p8:coh:sec:I6}), I7 (\S\ref{p8:coh:sec:I7}), the dictionary D1--D4 (\S\ref{p8:coh:sec:dict}) and I13 (\S\ref{p8:coh:sec:I13}), with the corresponding comparison described below. I9 and I11 are proved on the main line in \cref{p8:cohB:sec} (\cref{p8:cohB:thm:I9,p8:cohB:thm:I11,p8:cohB:cor:transport}) from Beilinson's comparison theorems.
A dictionary (\S\ref{p8:coh:sec:dict}) proves that the formal proof's $p$-adic predicates (B$_{\max}$-admissibility with $B^+[1/\mu]$, $\mathrm{linearFrob}$, $\mathrm{IsKilledBy}$, Hodge--Tate weight) are the standard ones \emph{for finite-dimensional $\Q_\ell$-representations}; The formal proof also applies them to representations on $\Qlbar^{\,N}$, and that extension is proved in \cref{p8:ld:sec} (\cref{p8:ld:prop:Qlbar}).

\subsection{Setting, conventions, and what is assumed from I1--I2}\label{p8:coh:sec:setting}
\emph{Fields and places.} $E$ is the CM field of the seed, $\Om$ a fixed algebraic closure of $\Q$ containing $E$,
$G_E=\Gal(\Om/E)$ with its Krull topology. A \emph{place} $A$ of $\Om$ is a valuation ring $A\subset\Om$; $D_A=\{g\in G_E:gA=A\}$ is its
decomposition group and $I_A=\{g\in D_A: g\text{ acts trivially on the residue field }k_A\}$ its inertia group. $R\subset E$ is the localisation
of $\cO_E$ of the seed (its maximal ideals are the safe places, \cref{p8:subsec:data}); for a place $A$ of $\Om$ over a safe place $w$ the image of $R$
lies in $A$.

\emph{The coefficient prime.} $\ell$ is any prime ($\ell=2$ included). An \emph{$\ell$-adic local datum at $A$} is a pair $(e,j)$, where
$e\colon\Om\to\Qlbar$ is a field embedding and $j\colon D_A\to G_{\Q_\ell}=\Gal(\Qlbar/\Q_\ell)$ a homomorphism, with
(a) $A=e^{-1}(\cO_{\Qlbar})$; (b) $j(g)(e(x))=e(gx)$ for $g\in D_A$, $x\in\Om$; (c) $j$ is an open embedding with image $G_K=\Gal(\Qlbar/K)$,
where $K\subset\Qlbar$ is the closure of $\Q_\ell\,e(E)$, a finite extension of $\Q_\ell$ (the completion $E_w$, $w=A\cap E$).
This is the formal proof's notion of a $p$-adic place embedding (read: the three clauses are the formal proof's (a), (b), (c)). By (a) a datum can exist only if $A$ lies over
$\ell$; given $e$ with (a), a $j$ with (b), (c) exists (\cref{p8:ld:prop:localdata}(a); $e$ exists for every place above $\ell$, and $j$ is unique; the formal proof has the corresponding existence result). We write $\Cl$ for the completion of $\Qlbar$; $G_K$ acts on it by
continuity; $\chi\colon G_{\Q_\ell}\to\Z_\ell^\times$ is the cyclotomic character; $K_0=W(k_K)[1/\ell]$ is the maximal unramified subfield of $K$,
$f_w=[k_K:\mathbb F_\ell]$. No hypothesis on the ramification of $K/\Q_\ell$ is made anywhere below: since $\mu_{5040}\subset E$, every place of
$E$ above $2,3,5,7$ is ramified, and such places may be safe (\cref{p8:subsec:data}).

\emph{Cohomology.} For a scheme $Y$ proper over $R$ (or over $E$) put
\[
H^n(Y_\Om,\Z/\ell^m)=H^n_\et(Y\times_R\Spec\Om,\Z/\ell^m),\qquad
\VV^n(Y)=\Q_\ell\otimes_{\Z_\ell}\varprojlim_m H^n(Y_\Om,\Z/\ell^m),
\]
the limit along the reductions $\Z/\ell^{m+1}\to\Z/\ell^m$. A morphism $u\colon W\to Y$ over $R$ gives $u^*\colon\VV^n(Y)\to\VV^n(W)$ (pull-back
along $u\times\mathrm{id}_\Om$). The group $G_E$ (more generally any group acting on $\Om$ by $R$-algebra automorphisms) acts by
$\rho_Y(g)=(\mathrm{id}_Y\times\Spec g)^*$; since $\Spec(gh)=\Spec h\circ\Spec g$ this is a left action, and $u^*\rho_Y(g)=\rho_W(g)u^*$ because
$u\times\mathrm{id}$ commutes with $\mathrm{id}\times\Spec g$. This is the formal proof's convention ($g$ acts on points over $\Om$ by precomposition with $g$, and the action is the pull-back along this map of points).

\emph{What is assumed from I1--I2} (\cref{p8:mod:sec}). We use only the following, and nothing about moduli.
\begin{enumerate}[label=(A\arabic*)]
\item\label{p8:coh:A1} $Z\to\Spec R$ is smooth and proper of relative dimension $d$ (the Kuga--Sato fibre power over the integral model; these are the smoothness and properness conditions of the formal proof). If I1 delivers instead, for each safe $w$, a smooth proper model $Z_w$ over
$\cO_{E,(w)}$ with generic fibre $Z_E$ independent of $w$, every argument below goes through with $Z_w$ in place of $Z$ at the place $w$: each
property is used at one place at a time (\cref{p8:sec:interface}).
This second case is the one that applies: \cref{p8:mod:thm:I1} provides, for the safe places $w$ not above the auxiliary prime $\ell_1$ of
\cref{p8:mod:rem:neat} (the only ones the seed uses, loc.\ cit.), per-place smooth projective models $\mathcal Z_w$ over $\cO_{E,(w)}$ whose
generic fibres represent the same $\mathcal M_E$ (\cref{p8:mod:thm:I1}) and per-place covers $\mathcal W_{w,i}$ (\cref{p8:mod:thm:I2}).
\item\label{p8:coh:A2} For each level $i$, $W_i\to\Spec R$ is projective; the legs $p_g\colon W_i\to Z$, the multiplications
$m_\alpha\colon Z\to Z$ and the deck transformations $\delta\in\Delta_i$ (a finite group acting on $W_i$ over $Z$ via $\pi=p_1$) are morphisms
over $R$. On generic fibres, $W_{i,E}$ is smooth projective over $E$, and $\pi_E\colon W_{i,E}\to Z_E$ is a finite \'etale $\Delta_i$-torsor:
$\pi_E$ is finite \'etale and surjective, and $\Delta_i\times W_{i,E}\to W_{i,E}\times_{Z_E}W_{i,E}$, $(\delta,x)\mapsto(x,\delta x)$, is an isomorphism.
\end{enumerate}
In the formal proof, \ref{p8:coh:A2} is weaker: $W_i$ is projective and reduced, and $\Delta_i$ acts simply transitively on the fibres of $\pi$ on points with
values in fields of characteristic~$0$; the formal proof \emph{derives} that $W_{i,E}$ is smooth. For the standard objects the torsor property is part of
the definition of the level covers (I2); see \cref{p8:coh:rem:A2}.

\subsection{I6: finiteness, continuity, functoriality, descent}\label{p8:coh:sec:I6}

\begin{proposition}[\NumberTag{GAL}\enspace Finiteness and continuity]\label{p8:coh:prop:fin}
Let $Y$ be proper over $R$. Then for every $n$:
\textup{(a)} each $H^n(Y_\Om,\Z/\ell^m)$ is finite, $\varprojlim_mH^n(Y_\Om,\Z/\ell^m)$ is a finitely generated $\Z_\ell$-module, and $\VV^n(Y)$ is a
finite-dimensional $\Q_\ell$-vector space;
\textup{(b)} for every $x\in\VV^n(Y)$, every $N$ and every $\Q_\ell$-linear $f\colon\VV^n(Y)\to\Qlbar^{\,N}$, the map $G_E\to\Qlbar^{\,N}$,
$g\mapsto f(\rho_Y(g)x)$, is continuous;
\textup{(c)} $u^*$ is $\Q_\ell$-linear, $(u\circ u')^*=u'^*u^*$, and $u^*\rho_Y(g)=\rho_W(g)u^*$.
\end{proposition}
\begin{proof}
(a) Put $X=Y\times_R\Spec\Om$, a proper scheme over the algebraically closed field $\Om$, and $\Lambda=\Z/\ell^m$. The constant sheaf
$\underline\Lambda$ is constructible (it is locally constant with finite stalks), so $H^n_c(X,\underline\Lambda)$ is finite by
\cite[Tag~0GLH, Lemma~63.15.1]{Stacks}, which applies to separated schemes of finite type over an algebraically closed field and to $K\in
D_c(X_\et,\Lambda)$ for torsion $\Lambda$. For proper $X$ the identity is a compactification, and $Rf_!=Rf_*$ by the definition
$Rf_!=R\overline f_*\circ j_!$ and its independence of the compactification \cite[Section~63.9, Tag~0F7H; Tag~0F7I, Lemma~63.9.1]{Stacks}; hence
$H^n_c(X,\underline\Lambda)=H^n(X,\underline\Lambda)$ \cite[Tag~0GJZ, Definition~63.12.1]{Stacks}. Write $A_m=H^n(Y_\Om,\Z/\ell^m)$ and
$M=\varprojlim_mA_m$. The short exact sequences $0\to\Z/\ell^m\xrightarrow{\ell}\Z/\ell^{m+1}\to\Z/\ell\to0$ give exact sequences
$A_m\to A_{m+1}\to A_1$, compatible with the reductions in $m$; since inverse limits of systems of finite groups are exact, $M\xrightarrow{\ell}M\to A_1$
is exact (the composite $A_{m+1}\to A_m\to A_{m+1}$ of reduction and the map induced by
$\ell\colon\Z/\ell^m\to\Z/\ell^{m+1}$ is multiplication by $\ell$, so the induced map $M\to M$ is multiplication by $\ell$), so $M/\ell M$ is finite. $M$ is compact (a limit of finite groups) and separated for the $\ell$-adic topology
($\ell^mM\subseteq\ker(M\to A_m)$ and $\bigcap_m\ker(M\to A_m)=0$). Lift generators of $M/\ell M$ to $y_1,\dots,y_r\in M$ and let $N$ be the
$\Z_\ell$-span; $N$ is the image of $\Z_\ell^r$, hence compact and closed. From $M=N+\ell M$ one gets $M=N+\ell^kM\subseteq N+\ker(M\to A_k)$ for all $k$; the kernels $\ker(M\to A_k)$ form a basis of neighbourhoods of $0$
in the limit topology, so $N$ is dense, and $M=N$. Thus $M$ is finitely generated
and $\VV^n(Y)=\Q_\ell\otimes M$ is finite-dimensional.

(b) For a finite extension $L\subset\Om$ of $E$ put $X_L=Y\times_R\Spec L$. Then $X=\varprojlim_LX_L$ with affine transition maps, and
$A_m=\varinjlim_LH^n(X_L,\Z/\ell^m)$ \cite[Tag~09YQ, Theorem~59.51.3]{Stacks}. A class coming from $X_L$ is fixed by $\rho_Y(g)$ for
$g\in\Gal(\Om/L)$ (the map $\mathrm{id}\times\Spec g$ is a map over $X_L$). So each element of the finite group $A_m$ has an open stabiliser, and
$G_E\times A_m\to A_m$ is continuous for the discrete topology. Give $M$ the limit topology; then $G_E\times M\to M$ is continuous (its composites
with all $M\to A_m$ are). On the finitely generated $\Z_\ell$-module $M$ the limit topology is the $\ell$-adic topology: the identity from $M$
with the $\ell$-adic topology (compact) to $M$ with the limit topology (Hausdorff) is continuous, as $\ell^mM\subseteq\ker(M\to A_m)$, hence a
homeomorphism. Hence $g\mapsto\rho_Y(g)x$ is continuous $G_E\to\VV^n(Y)$ for the $\ell$-adic topology, and every $\Q_\ell$-linear map from the
finite-dimensional $\VV^n(Y)$ to the topological $\Q_\ell$-vector space $\Qlbar^{\,N}$ is continuous.

(c) Functoriality of \'etale cohomology, and the commutation shown in \S\ref{p8:coh:sec:setting}; the maps are compatible with the reductions in
$m$ and pass to the limit.
\end{proof}

\begin{proposition}[\NumberTag{GAL}\enspace Descent along the Galois covers]\label{p8:coh:prop:descent}
Let $c\colon W\to Z$ be a morphism of proper $R$-schemes and $\Delta$ a finite group acting on $W$ over $Z$, such that $c_E\colon W_E\to Z_E$ is a
finite \'etale $\Delta$-torsor \textup{(}as in \ref{p8:coh:A2}; in particular $c_E$ is surjective\textup{)}. Then for every $n$, $c^*\colon\VV^n(Z)\to\VV^n(W)$ is injective, and
every $y\in\VV^n(W)$ with $\delta^*y=y$ for all $\delta\in\Delta$ lies in the image of $c^*$. In particular this holds for $c=\pi\colon W_i\to Z$.
\end{proposition}
\begin{proof}
Base change to $\Om$: $c_\Om\colon W_\Om\to Z_\Om$ is a finite \'etale surjective $\Delta$-torsor; as it is trivial \'etale-locally (see
below), it has constant degree $|\Delta|$. Let $\cF=\underline{\Z/\ell^m}$
on $Z_\Om$. The trace $\mathrm{tr}\colon c_*c^{-1}\cF\to\cF$ of the finite \'etale morphism $c_\Om$ \cite[Tag~03SE, Definition~59.66.1]{Stacks} is
characterised by commuting with \'etale localisation on $Z_\Om$ and by being the sum map $\cF^{\oplus\deg}\to\cF$ when the cover is split; and the
composite $\cF\xrightarrow{\rm res}c_*c^{-1}\cF\xrightarrow{\rm tr}\cF$ is multiplication by the degree $|\Delta|$ \cite[Section~59.66, Tag~03SH]{Stacks}.
Since $c_*$ is exact for finite $c$, $H^n(W_\Om,c^{-1}\cF)=H^n(Z_\Om,c_*c^{-1}\cF)$ (both facts recalled there, from Proposition~59.55.2 and
the Leray spectral sequence). Each $\delta\in\Delta$ defines $\delta^\sharp\colon c_*c^{-1}\cF\to c_*\delta_*\delta^{-1}c^{-1}\cF=c_*c^{-1}\cF$
(the unit of $\delta^{-1}\dashv\delta_*$ pushed forward by $c_*$, using $c\delta=c$), and on $H^n(W_\Om,c^{-1}\cF)$ it induces $\delta^*$
(naturality of the identification $H^n(W_\Om,\cdot)=H^n(Z_\Om,c_*\,\cdot)$ for the automorphism $\delta$ of $W_\Om$ over $Z_\Om$).
\emph{Claim:} $\mathrm{res}\circ\mathrm{tr}=\sum_{\delta\in\Delta}\delta^\sharp$ as endomorphisms of $c_*c^{-1}\cF$. Both sides commute with \'etale
localisation on $Z_\Om$, so it suffices to check after a base change $U\to Z_\Om$ over which $W_U\cong\Delta\times U$ equivariantly (a torsor is
\'etale-locally trivial, being trivialised by itself). There $c_*c^{-1}\cF=\cF^\Delta$ (functions $\Delta\to\cF$), $\mathrm{tr}(\phi)=\sum_{\delta'}\phi(\delta')$,
$\mathrm{res}$ is the constant function, and $\delta^\sharp\phi=\phi(\delta^{-1}\,\cdot\,)$ or $\phi(\delta\,\cdot\,)$ according to the side of the
action; in both cases $\sum_\delta\delta^\sharp\phi$ is the constant function $\sum_{\delta'}\phi(\delta')$. This proves the claim. On cohomology,
with $\mathrm{tr}_*\colon H^n(W_\Om,\Z/\ell^m)\to H^n(Z_\Om,\Z/\ell^m)$:
\[
\mathrm{tr}_*\circ c^*=|\Delta|,\qquad c^*\circ\mathrm{tr}_*=\sum_{\delta\in\Delta}\delta^*.
\]
These maps are compatible with the reductions in $m$ (the trace is natural in $\cF$), so they pass to $\varprojlim_m$ and to $\Q_\ell\otimes$.
With $\nu=|\Delta|^{-1}\mathrm{tr}_*$ on $\VV^n$: $\nu c^*=\mathrm{id}$, so $c^*$ is injective; and if $\delta^*y=y$ for all $\delta$, then
$c^*(\nu y)=|\Delta|^{-1}\sum_\delta\delta^*y=y$.
\end{proof}

\begin{remark}[What the formal proof does, I6]\label{p8:coh:rem:I6}
The formal proof uses Ext of functors on test rings in place of étale cohomology. It proves finiteness by duality, continuity by a filtered-colimit argument, and transfer through free abelian functors on points. Here standard étale cohomology gives the same statements, under the stronger covering hypothesis \ref{p8:coh:A2} (\cref{p8:coh:rem:A2}).
\end{remark}

\begin{remark}[The covering hypothesis]\label{p8:coh:rem:A2}
\cref{p8:coh:prop:descent} needs $c_E$ to be a finite \'etale torsor. The formal proof needs less (simple transitivity on characteristic-$0$ points, $W$ reduced,
$Z$ smooth) and proves the \'etaleness it uses. For the standard Kuga--Sato level covers the stronger hypothesis is delivered by I2:
by \cref{p8:mod:thm:I2}(g), $\mathcal W_{w,i}\otimes E\simeq\mathcal Z_{K(M_i),E}$ compatibly with $\pi$ and the forgetful map, and by
\cref{p8:mod:thm:I2}(e) $\pi$ is surjective; the proof of (e) there states that the forgetful map $\mathcal Z_{K(M_i),E}\to\mathcal Z_{K(\mathfrak N),E}$
is a $\Delta_i$-torsor (the proof of \cref{p8:mod:thm:I2}(e) gives the torsor argument using \'etale-local level structures and the absence of moduli automorphisms proved in Step~4 of \cref{p8:mod:prop:rep}). The formal proof's weaker, pointwise hypothesis is not used here,
and no bridge from it to \ref{p8:coh:A2} is claimed.
\end{remark}

\subsection{I7: unramified at safe places prime to \texorpdfstring{$\ell$}{l}}\label{p8:coh:sec:I7}

\begin{proposition}[\GeometryTag{GEO}\,\NumberTag{GAL}]\label{p8:coh:prop:unram}
Let $Y$ be smooth and proper over $R$. Let $A$ be a place of $\Om$ containing the image of $R$, with $\ell\in A^\times$. Then $\rho_Y(g)=1$ on
$\VV^n(Y)$ for every $g\in I_A$ and every $n$. In particular this holds for $Y=Z$ and every place $A$ over a safe place $w\nmid\ell$.
\end{proposition}
\begin{proof}
\emph{The ring $A$.} $A$ is a local ring whose fraction field $\Om$ is algebraically closed. It is henselian
\cite[Tag~04GF, Definition~10.153.1]{Stacks}: if $F\in A[T]$ is monic and $a_0\in k_A$ is a simple root of $\overline F$, then
$F=\prod_i(T-\alpha_i)$ with $\alpha_i\in\Om$ integral over $A$, hence $\alpha_i\in A$ (valuation rings are integrally closed); reducing,
$\overline F=\prod_i(T-\overline{\alpha_i})$, and $a_0=\overline{\alpha_i}$ for some $i$. The same factorisation shows that $k_A$ is algebraically
closed. So $A$ is strictly henselian, and $s=\Spec k_A$ is a geometric point of $S=\Spec A$. For every \'etale $A$-algebra $B$ with a prime over
$\mathfrak m_A$ there is a unique retraction $B\to A$ compatible with the point \cite[Tag~04GG, Lemma~10.153.3, (8)]{Stacks} (the residue field of the
prime is $k_A$, being finite separable over the separably closed $k_A$); so $\Spec A$ maps (uniquely, compatibly with the point) to every
affine \'etale neighbourhood of $s$, the colimit defining the stalk is $A$, and $\cO^{sh}_{S,s}=A$ \cite[Tag~04HX, Lemma~59.33.1]{Stacks}. Let $t=\Spec\Om\to S$ be the generic geometric point; it is a geometric point of
$\Spec\cO^{sh}_{S,s}=S$.

\emph{Two isomorphisms.} Let $Y_A=Y\times_R S$, smooth and proper over $S$, $f\colon Y_A\to S$, and $\cF=\underline{\Z/\ell^m}$; its stalks have order
prime to every residue characteristic of $Y_A$ ($0$ or that of $k_A$, which is not $\ell$). Let $i\colon Y_s\to Y_A$, $h\colon Y_t=Y_\Om\to Y_A$. By
\cite[Tag~03Q9, Theorem~59.53.1]{Stacks} and $\cO^{sh}_{S,s}=A$, $(R^nf_*\cF)_s=H^n(Y_A,\cF)$; by proper base change
\cite[Tag~0DDF, Lemma~59.91.13]{Stacks}, $(R^nf_*\cF)_s=H^n(Y_s,\cF)$ and $(R^nf_*\cF)_t=H^n(Y_t,\cF)$. The first composite is $i^*$, so
$i^*\colon H^n(Y_A,\cF)\to H^n(Y_s,\cF)$ is bijective. By \cite[Tag~0GKD, Lemma~59.94.4]{Stacks} ($f$ smooth and proper, $\cF$ locally constant
with stalks of order prime to the residue characteristics) the specialisation map $sp\colon(R^nf_*\cF)_s\to(R^nf_*\cF)_t$ is bijective; and its
composite with the base change map to $H^n(Y_t,\cF)$ is the pull-back $h^*\colon H^n(Y_A,\cF)\to H^n(Y_t,\cF)$ (this is the third sentence of the
proof of \cite[Tag~0GJV, Lemma~59.94.2]{Stacks}, made there after the reduction to $S=\Spec\cO^{sh}_{S,s}$, which is vacuous here). So $h^*$ is
bijective.

\emph{Inertia.} Let $g\in I_A$. Then $g(A)=A$, so $g$ induces an automorphism $\sigma$ of $Y_A=Y\times_R\Spec A$ (identity on $Y$, $\Spec g$ on
$S$; $g$ fixes $R$). It satisfies $\sigma\circ h=h\circ(\mathrm{id}\times\Spec g)$ and, since $g$ acts trivially on $k_A$, $\sigma\circ i=i$. For
$y\in H^n(Y_\Om,\cF)$ write $y=h^*z$. Then $\rho_Y(g)y=(\mathrm{id}\times\Spec g)^*h^*z=h^*\sigma^*z$, and $i^*\sigma^*z=(\sigma i)^*z=i^*z$, so
$\sigma^*z=z$ by injectivity of $i^*$, and $\rho_Y(g)y=y$. Pass to $\varprojlim_m$ and $\Q_\ell\otimes$.
\end{proof}

\begin{remark}[What the formal proof does, I7]\label{p8:coh:rem:I7}
The formal proof derives unramifiedness from its pointwise Eichler--Shimura relation, using the trivial relation $-[y]+[y]=0$ with Frobenius exponent $0$. The proof above uses standard étale cohomology over the same place $A$ of $\Om$, and avoids an identification of strict henselisations with inertia fixed fields.
\end{remark}

\subsection{the formal proof's \texorpdfstring{$p$}{p}-adic predicates in standard terms}\label{p8:coh:sec:dict}
Let $(e,j)$ be an $\ell$-adic local datum at $A$ and $K$, $G_K$ as in \S\ref{p8:coh:sec:setting}. Through $j\colon D_A\cong G_K$ a
representation of $D_A$ on a finite-dimensional $\Q_\ell$-vector space $\VV$ (possibly with a commuting action of a coefficient ring $\Lambda$,
e.g.\ a finite extension $L$ of $\Q_\ell$, or a ring of Hecke operators) is a representation of $G_K$, and conversely. (Representations on
$\Qlbar^{\,N}$, which are infinite-dimensional over $\Q_\ell$, are treated in \cref{p8:ld:prop:Qlbar}.) The formal proof lets $g\in D_A$ act on a period ring $B$ through $j(g)$ and on $B\otimes_{\Z_\ell}\VV$
diagonally; since $\VV$ is a $\Q_\ell$-vector space,
$B\otimes_{\Z_\ell}\VV=B\otimes_{\Q_\ell}\VV$ for $\Q_\ell$-algebras $B$. The rings $\Ainf$, $\xi$, $\mu=[\varepsilon]-1=\xi\tau$, $\tau=[\varepsilon^{1/\ell}]-1$,
$\Amax$ (the $\ell$-adic completion of $A_0=\Ainf[X]/(\ell X-\xi)$), $\Bp=\Amax[1/\ell]$, $\Bmax=\Bp[1/t]$, $B_{\rm dR}$ are those of Part~VII
(\S5: lemma on the base items, item (B5), label \xlab{p7:gf:bk-base}; lemma on $\Ainf,A_0,\Amax,\Bp$, label \xlab{p7:gf:amax}; lemma on
Colmez's ring $\Bmax$, label \xlab{p7:gf:bmax}), with $p=\ell$; there $t$ is $\ell^{-1}\log[\varepsilon]$ and $\Bmax$ is Colmez's
$\mathbf B_{\max}$. The formal proof's $\Amax$ and $\Bp$ are defined in the same way (Part~VII states $A_0\cong\Ainf[X]/(pX-\xi)$ and
that $\Amax$ is its $p$-adic completion), and the formal proof's ``$\xi$'' is $\sum_{i<\ell}[\varepsilon^{1/\ell}]^i=\mu/\tau$, as in Part~VII. But the formal proof defines
$B=\Bp[1/\mu]$, not $\Bp[1/t]$.

\begin{lemma}[\GeometryTag{HOD}\enspace {$\Bp[1/\mu]=\Bmax$}]\label{p8:coh:lem:mu}
$\log[\varepsilon]=\mu u$ with $u\in1+\ell\Amax\subseteq\Amax^\times$. Hence, inside $B_{\rm dR}$, $\Bp[1/\mu]=\Bp[1/t]=\Bmax$.
\end{lemma}
\begin{proof}
In $\Amax$, $\mu=\xi\tau=\ell X\tau$ with $X=\xi/\ell$, so $\mu^n/n=\mu\cdot(\ell^{n-1}/n)X^{n-1}\tau^{n-1}$ with $\ell^{n-1}/n\in\Z_\ell$ tending to
$0$. As $\Amax$ is $\ell$-adically separated and complete (Part~VII, \xlab{p7:gf:amax}(c)), $u=\sum_{n\ge1}(-1)^{n+1}(\ell^{n-1}/n)X^{n-1}\tau^{n-1}$
converges in $\Amax$ and $\mu u=\sum_{n\ge1}(-1)^{n+1}\mu^n/n$; the image of this $\ell$-adically convergent series in $B^+_{\rm dR}$ is Fontaine's
$\log[\varepsilon]$, which lies in $A_{\rm cris}\subseteq\Amax$ as the same series (Part~VII, \xlab{p7:gf:bmax}(b), citing
\cite[Exp.~II, 2.3.4, pp.~78--79]{FontaineExpII1994}), the inclusion $A_{\rm cris}\subseteq\Amax$ being continuous for the $\ell$-adic topologies
(\xlab{p7:gf:bmax}(b): $\sum a_n\xi^n/n!=\sum(\ell^na_n/n!)(\xi/\ell)^n$). For $n\ge2$ the coefficient $\ell^{n-1}/n$ has valuation
$n-1-v_\ell(n)\ge1$, except for $\ell=2$, $n=2$, where the term is $-X\tau$; but for $\ell=2$, $\xi=1+[\varepsilon^{1/2}]=\tau+2$, so
$\tau=\xi-2=2(X-1)$ and $X\tau\in2\Amax$. (For $\ell$ odd and $n=2$, $\ell/2\in\ell\Z_\ell$; for $n\ge3$, $v_\ell(n)\le n-2$ for every $\ell$.) So
$u\in1+\ell\Amax$, and $u$ is a unit ($\sum_k(1-u)^k$ converges). Since $\Bp$ is a subring of the field $B_{\rm dR}$ (Part~VII, (B5)) and
$t=\ell^{-1}\mu u$ with $\ell^{-1}u$ a unit of $\Bp$, inverting $t$ and inverting $\mu$ give the same subring.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Dictionary]\label{p8:coh:lem:dict}
Let $\VV$ be a finite-dimensional $\Q_\ell$-representation of $D_A\cong G_K$ as above.
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item\label{p8:coh:D1} The $D_A$-fixed vectors of $\Bp[1/\mu]\otimes\VV$ span it
over $\Bp[1/\mu]$ if and only if $\VV$ is crystalline \textup{(}$\dim_{K_0}\Dcris(\VV)=\dim\VV$, $\Dcris(\VV)=(B_{\rm cris}\otimes\VV)^{G_K}$\textup{)}.
In that case $\Dcris(\VV)=(\Bmax\otimes\VV)^{G_K}$ and $\Bmax\otimes_{K_0}\Dcris(\VV)\to\Bmax\otimes\VV$ is bijective.
\item\label{p8:coh:D2} Let $\VV$ be crystalline, $\varphi_D=\varphi\otimes1$ on
$\Dcris(\VV)$ \textup{(}$\sigma$-semilinear over $K_0$\textup{)}, and $(s,m)$ a Weil pair with $s\in D_A$, i.e.\ $j(s)^{-1}$ acts on the residue
field of $\Qlbar$ as $x\mapsto x^{\ell^m}$. Then $f_w\mid m$, $\varphi_D^m$ is $K_0$-linear, and the formal proof's $\mathrm{linearFrob}(s,m)$ is the $\Bmax$-linear
extension $b\otimes d\mapsto b\otimes\varphi_D^m(d)$ of $\varphi_D^m$ through \ref{p8:coh:D1}.
\item\label{p8:coh:D3} If moreover $\Lambda$ acts on $\VV$ commuting with $D_A$ and $P\in\Lambda[X]$, then
$P(\mathrm{linearFrob}(s,m))=0$ on $\Bmax\otimes\VV$ if and only if $P(\varphi_D^m)=0$ on $\Dcris(\VV)$. \textup{(}this is the polynomial-killing condition of the formal proof
together with potential crystallinity, which holds as $\VV$ is crystalline.\textup{)}
\item\label{p8:coh:D4} $y\in\Cl\otimes\VV$ has Hodge--Tate weight $h$ in the formal proof's sense iff
$(g\otimes g)y=\chi(g)^{-h}y$ for all $g\in G_K$; with this normalisation $\Q_\ell(1)$ is spanned by a vector of weight $-1$ and $\Q_\ell(-h)$ by one of
weight $h$.
\end{enumerate}
\end{lemma}
\begin{proof}
(D1) By \cref{p8:coh:lem:mu} the formal proof's ring is $\Bmax$. If $\VV$ is crystalline, an $K_0$-basis of $(\Bmax\otimes\VV)^{G_K}=\Dcris(\VV)$ is a
$\Bmax$-basis of $\Bmax\otimes\VV$ (Part~VII, \xlab{p7:gf:bmax}(d)), so the fixed vectors span. Conversely, if the fixed vectors span, the map
$\Bmax\otimes_{K_0}(\Bmax\otimes\VV)^{G_K}\to\Bmax\otimes\VV$ is surjective; the source is free of rank $\delta=\dim_{K_0}(\Bmax\otimes\VV)^{G_K}$
(finite by \xlab{p7:gf:bmax}(d)), the target free of rank $\dim\VV$, and $\Bmax$ is a domain (a subring of $B_{\rm dR}$), so tensoring with its
fraction field gives $\delta\ge\dim\VV$. By \xlab{p7:gf:bmax}(d), $\delta=\dim_{K_0}\Dcris(\VV)\le\dim\VV$; so equality holds and $\VV$ is
crystalline.

(D2) $j(s)\in G_K$ fixes $k_K$ in the residue field of $\Qlbar$, so $x^{\ell^m}=x$ on $k_K$ and $f_w\mid m$; $\varphi$ acts on $K_0=W(k_K)[1/\ell]$ as
the Witt vector Frobenius $\sigma$ (\xlab{p7:gf:bmax}(c)), so $\varphi_D^m$ is $K_0$-linear and its $\Bmax$-linear extension $\beta$ is
well defined. The formal proof defines $\mathrm{linearFrob}(s,m)$ as some $\Bmax$-linear endomorphism agreeing with $\varphi^m j(s)\otimes s$ on
$D_{\rm pcris}=\bigcup_H(\Bmax\otimes\VV)^H$ ($H$ open in $D_A$), and proves that there is at most one when $D_{\rm pcris}$ spans
(the proof is: two linear maps agreeing on a spanning set). So it
suffices that $\beta$ agrees with $\varphi^mj(s)\otimes s$ on $D_{\rm pcris}$. By (D1), $(\Bmax\otimes\VV)^H=\Bmax^H\otimes_{K_0}\Dcris(\VV)$, and
$\Bmax^H=L_{H,0}$, the maximal unramified subfield of the fixed field $L_H$ of $j(H)$ (\xlab{p7:gf:bmax}(c) for $L_H$). For $b\in L_{H,0}
\subset W(\overline{\mathbb F}_\ell)[1/\ell]$ and $d\in\Dcris(\VV)$: $(\varphi^mj(s)\otimes s)(b\,d)=\varphi^m(j(s)b)\cdot\varphi_D^m(d)$, since $d$ is
fixed by $j(s)\otimes s$. On $W(\overline{\mathbb F}_\ell)[1/\ell]$, $j(s)$ acts through its action on $\overline{\mathbb F}_\ell$, i.e.\ as $\sigma^{-m}$,
and $\varphi=\sigma$. (Here $W(\overline{\mathbb F}_\ell)\subset\Ainf=W(\cO^\flat)$, $\cO=\cO_{\Cl}$, through a ring section
$\overline{\mathbb F}_\ell\to\cO^\flat$ of the residue map; $\cO^\flat$ is local, being a valuation ring for $v^\flat$ (Part~VII), with residue
field $\overline{\mathbb F}_\ell$ \cite[Exp.~III, proof of Lemme~5.1.3, p.~155]{Fontaine1994}. The section is unique: every
$x\in\overline{\mathbb F}_\ell^\times$ is a root of unity of some order $N$ prime to $\ell$, and if $\zeta,\zeta'\in\cO^\flat$ are $N$-th roots of
unity lifting $x$, then $\eta=\zeta'\zeta^{-1}=1+y$ with $y$ in the maximal ideal and $0=\eta^N-1=y\,(N+y\,c)$ for some $c\in\cO^\flat$, where
$N+yc$ is a unit, so $y=0$. Hence for $g\in G_{\Q_\ell}$, $g\circ s'=s'\circ\bar g$ for the section $s'$ and the image $\bar g$ of $g$ in
$\Gal(\overline{\mathbb F}_\ell/\mathbb F_\ell)$ ($g\circ s'\circ\bar g^{-1}$ is again a ring section of the residue map
; here the residue map $\cO^\flat\to\overline{\mathbb F}_\ell$ commutes with $g$, $g$ acting on $\overline{\mathbb F}_\ell$ through $\bar g$, because
it is induced by the projection of $\cO^\flat$ to $\cO/\ell\cO$ followed by $\cO/\ell\cO\to\cO/\mathfrak m_{\cO}=\overline{\mathbb F}_\ell$, both
$G_{\Q_\ell}$-equivariant
, hence equals $s'$), and by functoriality of $W$, $g$ acts on
$W(\overline{\mathbb F}_\ell)$ through $\bar g$; for $g=j(s)$, $\bar g=\sigma^{-m}$ by the Weil-pair condition.) So $\varphi^m(j(s)b)=b$, and the value is $b\,\varphi_D^m(d)=\beta(b\,d)$.

(D3) Under $\Bmax\otimes_{K_0}\Dcris(\VV)\cong\Bmax\otimes\VV$ (which is $\Lambda$-linear, $\Lambda$ acting on $\Dcris$ through $\VV$), $P(\beta)$ is
$1\otimes P(\varphi_D^m)$, and $\Bmax$ is faithfully flat over the field $K_0$.

(D4) This is the formal proof's definition read through $j$; $g$ acts on a basis vector of $\Q_\ell(n)$ by $\chi(g)^n=\chi(g)^{-(-n)}$. We note that the formal proof's
convention $\rho(g)=(\mathrm{id}\times\Spec g)^*$ is the usual left action on cohomology: for $Y=\Spec E'$, $E'/E$ finite, $H^0(Y_\Om)$ is the space of
functions on the embeddings $\tau\colon E'\to\Om$, and $\mathrm{id}\times\Spec g$ maps the point $\tau$ to $g^{-1}\tau$, so
$(\rho(g)\phi)(\tau)=\phi(g^{-1}\tau)$.
\end{proof}

\begin{remark}
(1) Signs of weights enter only through \cref{p8:cohB:thm:I11}(a), whose sign is fixed by the Hodge--Tate decomposition
as derived in \cref{p8:cohB:prop:HT} from $\mathrm{gr}^{-j}B_{\rm dR}\cong\Cl(-j)$, for the usual
(left) Galois action, which is the formal proof's by (D4). (2) The formal proof proves a statement close to
\cref{p8:coh:lem:mu}: there is $t'\in\Amax$ associated to $\ell\mu$ with $\varphi(t')=\ell t'$ and $g(t')=\chi(g)t'$; it does not identify $t'$ with $\log[\varepsilon]$, and the formal proof says that the
comparison of $B=\Bp[1/\mu]$ with $B_{\rm cris}$ is ``neither proved nor used''. \cref{p8:coh:lem:mu} and (D1) supply it.
(3) The formal proof's jump condition (the dimension of the space of semilinear forms of weight $u$) is not translated here; it
belongs to the rank-cut and eigenquotient argument, see \cref{p8:coh:prop:I13}(b) for the Hodge--Tate decomposition it rests on; its value for representations on $\Qlbar^{\,N}$ is \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}.
\end{remark}

\begin{remark}[Coefficients in $\Qlbar$]\label{p8:coh:rem:Qlbar}
\Cref{p8:coh:lem:dict} treats finite-dimensional $\Q_\ell$-representations, while the formal proof applies the corresponding conditions directly over $\Qlbar$. For a continuous $r\colon D_A\to\mathrm{GL}_N(\Qlbar)$, \cref{p8:ld:lem:descent} descends the representation to a finite extension $L$ of $\Q_\ell$; \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q1}--\ref{p8:ld:Q4} identify crystallinity, polynomial killing, and jumps at every $\gamma=g|_{\Qlbar}$ with the standard conditions, and \cref{p8:ld:cor:kills} treats potentially crystalline representations. The seed representation is continuous.
\end{remark}

\begin{remark}[For I10: which $\Dcris$, which Frobenius]\label{p8:coh:rem:I10}
For I10 the objects are fixed as follows.
(1) $\Dcris(\VV^n(Z))=(B_{\rm cris}\otimes\VV^n(Z))^{G_K}=(\Bmax\otimes\VV^n(Z))^{G_K}$ (\ref{p8:coh:D1}), a $K_0$-space of dimension $\dim\VV^n(Z)$,
$K_0=W(k_w)[1/\ell]$, with $\varphi_D=\varphi\otimes1$, $\sigma$-semilinear;
by \cref{p8:cohB:thm:I9}, taking $G_K$-invariants (with
$B_{\rm cris}^{G_K}=K_0$, Part~VII via \cite[Exp.~III, Prop.~5.1.2, p.~155]{Fontaine1994}), $\Dcris(\VV^n(Z))\cong H^n_{\rm crys}(Z_{k_w}/W(k_w))[1/\ell]$
compatibly with $\varphi$
(no dual).
(2) The operator in the formal proof's relation is $\mathrm{linearFrob}(s^{n-r},(n-r)k)$ with $(s,k)$ a Weil pair, $k$ a multiple of $f_w$ (\ref{p8:coh:D2}: it is the
$\Bmax$-linear extension of $\varphi_D^{(n-r)k}$, linear over $K_0$); with $q_w=\ell^{f_w}$ and the formal proof's choice, $k=f_w$ is the case
used. The relation lives on $\Bmax\otimes\VV^n(Z)\to\Bmax\otimes\VV^n(W)$, after pull-back to the cover $W=W_{l(w)}$, \emph{which has bad reduction
at $w$}: the comparison for $Z$ gives no crystalline comparison for $W$, and $\VV^n(W)|_{G_K}$ need not be crystalline. So I10 cannot be phrased as an identity of
endomorphisms of $H_{\rm crys}(Z_{k_w})$ unless the pull-backs $p_{g_A}^*$ are first shown to land in a crystalline part of $\VV^n(W)$; by
\cref{p8:coh:prop:descent} and the definition of the Hecke operators, $\pi^*\circ T=\sum p_{g_A}^*$ does land in $\pi^*\VV^n(Z)$, which is crystalline.
Hence the form of I10 that matches I9 is, with $a$ the rank of the unitary group: \emph{on $\Dcris(\VV^n(Z))$,
$\sum_{r=0}^a(-1)^rq_w^{r(r-1)/2}\,T(w,r)\,\varphi_D^{(a-r)f_w}=0$}, $T(w,r)$ acting on $\Dcris$ by functoriality ($T$ commutes with $G_E$). By
\ref{p8:coh:D2}--\ref{p8:coh:D3} this is equivalent to the polynomial-killing hypothesis of the formal proof,
which is a relation on $\Bmax\otimes\VV^n(Z)$, not on $W$; the formal proof obtains it from the relation on $W$ through injectivity of $\pi^*$.
\end{remark}

\begin{remark}[What the formal proof does, I11; interface with I12]\label{p8:coh:rem:I11}
The formal proof constructs a map $\lambda_h$ from its own Hodge cohomology to its cohomology of pairs using Fontaine's extension and a contraction class; it does not prove a Hodge--Tate decomposition or injectivity. \Cref{p8:cohB:thm:I11} uses Hodge cohomology over $\C$ and the Hodge--Tate decomposition. For I12 the resulting hypothesis is $\sum_i\varepsilon^{-1}(b_i)(u_{i,E}^*x)_\C=0$ in $H^q(W_\C,\Om^h)$ for every $x\in H^q(Z_E,\Om^h)$ and $q\le d$. The formal proof allows $W$ merely proper; here $W_E$ is smooth projective by \ref{p8:coh:A2}.
\end{remark}

\subsection{I13: Galois-side facts used by the seed}\label{p8:coh:sec:I13}

\begin{proposition}[\GeometryTag{HOD}\,\NumberTag{GAL}]\label{p8:coh:prop:I13}
Let $K$ be a finite extension of $\Q_\ell$.
\textup{(a)} \textup{(Tate.)} For an open subgroup $H\subseteq G_K$ and $n\ne0$, the only $c\in\Cl$ with $g(c)=\chi(g)^{n}c$ for all $g\in H$ is $c=0$;
equivalently $H^0(H,\Cl(\chi^{-n}))=0$, $\Cl(\psi)$ denoting $\Cl$ with $g$ acting as $c\mapsto\psi(g)g(c)$.
\textup{(b)} If $\VV$ is a crystalline $\Q_\ell$-representation of $G_K$, then $\VV$ is Hodge--Tate: $\Cl\otimes\VV$ is spanned over $\Cl$ by vectors
of Hodge--Tate weights $u\in\Z$ \textup{(}in the sense of \ref{p8:coh:D4}\textup{)}, and vectors of distinct weights are linearly independent.
\textup{(c)} \textup{(Hodge--Tate cocharacter, the formal proof's form.)} Let $x_1,\dots,x_r\in\Cl$, $\kappa_1,\dots,\kappa_r\in\Z$ and
$F\in\Cl[X_1,\dots,X_r]$. If $F\bigl((\chi(g)^{-\kappa_i}g(x_i))_i\bigr)=0$ for all $g$ in a neighbourhood of $1$ in $G_{\Q_\ell}$, then
$F\bigl((T^{\kappa_i}x_i)_i\bigr)=0$ in $\Cl[T,T^{-1}]$.
\end{proposition}
\begin{proof}
(a) This is \cite[\S3.3, Thm.~2, p.~176]{Tate1967} for the character $\chi^{-n}$ of $G_L=H$, $L=\overline K^{H}$ finite over $\Q_\ell$; the
hypothesis of that theorem (the field cut out by the kernel contains a finite extension of $L$ over which it is a totally ramified
$\Z_\ell$-extension) is verified for $\chi^{\pm n}$, $n\ne0$, in Part~VII (base item (B13)).

(b) Crystalline implies semi-stable implies de Rham \cite[Exp.~III, 5.1.7, p.~157]{Fontaine1994}, and de Rham implies Hodge--Tate
\cite[Exp.~III, 3.8, Th\'eor\`eme~i), p.~142]{Fontaine1994}, i.e.\ $\VV$ is $B_{\rm HT}$-admissible, with $B_{\rm HT}=\Cl[t,t^{-1}]$ ($g(t)=\chi(g)t$)
and $D_{\rm HT}(\VV)=(B_{\rm HT}\otimes\VV)^{G_K}$ \cite[Exp.~III, 3.6--3.7, p.~141]{Fontaine1994}, so that
$B_{\rm HT}\otimes_KD_{\rm HT}(\VV)\to B_{\rm HT}\otimes\VV$ is an isomorphism \cite[Exp.~III, Prop.~1.4.2~ii), p.~123]{Fontaine1994}. It respects the
gradings ($D_{\rm HT}=\bigoplus_iD^i$, $D^i=(\Cl t^i\otimes\VV)^{G_K}$); in degree $0$ it is an isomorphism
$\bigoplus_i\Cl t^{-i}\otimes_KD^i\cong\Cl\otimes\VV$, $c\,t^{-i}\otimes d\mapsto c\,t^{-i}d$. For $d\in D^i$ the vector $t^{-i}d\in\Cl\otimes\VV$ has
weight $i$ (\ref{p8:coh:D4}); so $\Cl\otimes\VV$ is spanned by weight vectors. Conversely, if $y$ has weight $u$, then $t^uy\in D^u$, so $y$ is the
image of $t^{-u}\otimes t^uy$ in the $u$-th summand. Hence a relation $\sum_uy_u=0$ with $y_u$ of weight $u$ ($u$ distinct) is the image of an
element of $\bigoplus_u\Cl t^{-u}\otimes D^u$ with components $t^{-u}\otimes t^uy_u$; by injectivity each component vanishes, and $y_u=0$.

(c) \emph{(Adapted from the formal proof and simplified below.)} Let $N\subset\N^r$ be the
(finite) set of exponents $\nu$ of the monomials $X^\nu=\prod_iX_i^{\nu_i}$ occurring in $F$, $F=\sum_{\nu\in N}F_\nu X^\nu$, and put
$x^\nu=\prod_ix_i^{\nu_i}$ and $u(\nu)=\sum_i\nu_i\kappa_i\in\Z$. Since $g$ acts on $\Cl$ by ring automorphisms,
$\prod_i(\chi(g)^{-\kappa_i}g(x_i))^{\nu_i}=\chi(g)^{-u(\nu)}g(x^\nu)$, and $\prod_i(T^{\kappa_i}x_i)^{\nu_i}=T^{u(\nu)}x^\nu$. As $G_{\Q_\ell}$ is profinite,
the neighborhood in the hypothesis contains an open subgroup $V$. Let
\begin{equation*}
    \begin{aligned}
\mathcal W &= \Bigl\{a\in\Cl^N:\ \textstyle\sum_{\nu}a_\nu\,\chi(g)^{-u(\nu)}g(x^\nu)=0\text{ for all }g\in V\Bigr\},\\
\mathcal W' &= \Bigl\{a\in\Cl^N:\ \textstyle\sum_\nu a_\nu x^\nu\,T^{u(\nu)}=0\text{ in }\Cl[T,T^{-1}]\Bigr\},
    \end{aligned}
\end{equation*}
$\Cl$-subspaces of $\Cl^N$. By hypothesis $(F_\nu)_\nu\in\mathcal W$, and the claim is $(F_\nu)_\nu\in\mathcal W'$; we show $\mathcal W\subseteq\mathcal W'$.

\emph{Stability.} For $a\in\mathcal W$ and $k\in V$, the vector $a^k=(\chi(k)^{u(\nu)}k(a_\nu))_\nu$ lies in $\mathcal W$: for $g\in V$, apply $k$ to
the relation for $a$ at $k^{-1}g\in V$; as $\chi(k)\in\Z_\ell^\times$ is fixed by $k$ and $\chi(k^{-1}g)=\chi(k)^{-1}\chi(g)$, this gives
$\sum_\nu\chi(k)^{u(\nu)}k(a_\nu)\,\chi(g)^{-u(\nu)}g(x^\nu)=0$.

\emph{Pure vectors.} If $a\in\mathcal W$ and $a_\nu=0$ whenever $u(\nu)\ne u_0$, then $\sum_\nu a_\nu x^\nu T^{u(\nu)}=T^{u_0}\sum_\nu a_\nu x^\nu=0$,
by the relation for $a$ at $g=1$; so $a\in\mathcal W'$.

\emph{Minimal vectors are pure.} Call $0\ne a\in\mathcal W$ minimal if no nonzero vector of $\mathcal W$ has support strictly contained in
$\mathrm{supp}(a)=\{\nu:a_\nu\ne0\}$. Then every $b\in\mathcal W$ with $\mathrm{supp}(b)\subseteq\mathrm{supp}(a)$ is a multiple of $a$: for
$\mu\in\mathrm{supp}(a)$, $a_\mu b-b_\mu a\in\mathcal W$ has support in $\mathrm{supp}(a)\smallsetminus\{\mu\}$, hence is $0$. Let $a$ be minimal, fix
$\mu\in\mathrm{supp}(a)$ and scale so that $a_\mu=1$. For $k\in V$, $a^k\in\mathcal W$ has the same support, so $a^k=\lambda_ka$ with
$\lambda_k=a^k_\mu=\chi(k)^{u(\mu)}$. Hence for every $\nu$ and every $k\in V$: $k(a_\nu)=\chi(k)^{u(\mu)-u(\nu)}a_\nu$. If $u(\nu)\ne u(\mu)$,
part (a) (for $K=\Q_\ell$, $H=V$, $n=u(\mu)-u(\nu)\ne0$) gives $a_\nu=0$. So $a$ is pure of weight $u(\mu)$, and $a\in\mathcal W'$ by the previous step.

\emph{Induction on the support.} Let $b\in\mathcal W$; we show $b\in\mathcal W'$ by induction on $|\mathrm{supp}(b)|$, the case $b=0$ being trivial. If
$b\ne0$, choose a nonzero $a\in\mathcal W$ with $\mathrm{supp}(a)\subseteq\mathrm{supp}(b)$ and $|\mathrm{supp}(a)|$ smallest possible; $a$ is minimal,
hence in $\mathcal W'$. For $\mu\in\mathrm{supp}(a)$, $b-(b_\mu/a_\mu)a\in\mathcal W$ has support in $\mathrm{supp}(b)\smallsetminus\{\mu\}$, hence lies
in $\mathcal W'$ by induction; so $b\in\mathcal W'$.

Only (a) is used: in the formal proof's argument  the pure vectors are moreover shown to be algebraic,
integral and fixed, which uses Ax's theorem, but the formal proof's consumer  does not use these conclusions .
\end{proof}

\begin{remark}\label{p8:coh:rem:I13forms}
In (b), the independence statement is the elementary half of the uniqueness of Hodge--Tate weights; the formal proof uses its own frames
 built from de Rham periods. For the consumer what is used is: a basis of
$\Cl$-semilinear forms of pure weights and Tate's vanishing for pairings of distinct weights, both given by (a) and (b). In detail: if
$y_1,\dots,y_r$ is a $\Cl$-basis of $\Cl\otimes\VV$ with $y_l$ of weight $k_l$, define $f_l\colon\VV\to\Cl$ by $1\otimes x=\sum_lf_l(x)y_l$.
Applying $g$: $1\otimes\rho(g)x=\sum_lg(f_l(x))\chi(g)^{-k_l}y_l$, so $f_l(\rho(g)x)=\chi(g)^{-k_l}g(f_l(x))$: $f_l$ lies in the formal proof's
$\mathrm{hodgeTateMaps}(\rho,\gamma,k_l)$, and the $f_l$ are a basis of the $\Cl$-semilinear forms.
\end{remark}

\subsection{Departures from the formal proof}\label{p8:coh:sec:lean}
The departures from the formal proof are collected in the following remark.

\begin{remark}[Departures from the formal proof]\label{p8:coh:rem:departures}
(1) \emph{Cohomology}: standard \'etale cohomology of $Z\times_R\Om$ replaces the formal proof's test-ring Ext (\cref{p8:coh:rem:I6}); the formal proof does not identify the two,
and nothing here needs the identification, because every statement of the formal proof consumed by the seed is re-proved for the standard object.
(2) \emph{Covers}: the torsor hypothesis \ref{p8:coh:A2} replaces the formal proof's pointwise one (\cref{p8:coh:rem:A2}).
(3) \emph{Unramifiedness}: standard smooth and proper base change over the place $A$ replaces the formal proof's pointwise congruence-relation route
(\cref{p8:coh:rem:I7}).
(4) \emph{Crystallinity}:
Beilinson's crystalline comparison replaces the formal proof's crystalline classes on its period tests; the formal proof's
statement (a) is reproduced; the formal proof's (b) (the relation for $\mathrm{linearFrob}$) is I10, not treated here (\cref{p8:coh:rem:I10}).
(5) \emph{Hodge--Tate}: base change of coherent Hodge cohomology and
Beilinson's $\mathrm{gr}^0$ replace the formal proof's $\lambda_h$ (\cref{p8:coh:rem:I11}); the
statement is the formal proof's in shape (one semilinear $\Theta$ per $W$, all morphisms $u$), with Hodge cohomology over $\C$ as target.
(6) \emph{Period ring}: the formal proof's $\Bp[1/\mu]$ is shown equal to Colmez's $\Bmax$ (\cref{p8:coh:lem:mu}).
\end{remark}

\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Dcris}{D_{\rm cris}}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\VV}{V}
\providecommand{\et}{\mathrm{\acute et}}
\providecommand{\crr}{\mathrm{cris}}
\providecommand{\dR}{\mathrm{dR}}
\providecommand{\Fr}{\mathrm{Fr}}
\providecommand{\cZ}{\mathcal Z}
\providecommand{\cW}{\mathcal W}
\providecommand{\cY}{\mathcal Y}

\section{The congruence relation for the crystalline Frobenius}\label{p8:cr:sec}

The proof of I10 is divided between this section and \cref{p8:crB:sec}. The latter proves part~(a) using the setting and Steps~1--4 below, which establish the cycle and de Rham relation. Step~3 uses U3, and Step~4 uses U1 and U2. The deduction of part~(b) from (a), followed by Step~7, is given here.

\subsection{Setting, conventions, and the interface}\label{p8:cr:sec:setting}
We use the setting and notation of \S\ref{p8:coh:sec:setting}, with two changes of letters:
the \emph{rank} of the unitary group is $n$ (I5 and I10 use $n$ in this sense), the cohomological degree is
$i$, and the relative dimension of $Z$ is $d$. So $\VV^i(Y)$ is the $\ell$-adic cohomology of \S\ref{p8:coh:sec:setting}.

\emph{The place.} Let $w$ be a safe place of $E$ with residue characteristic $\ell$, $k=k_w$, $q=\#k=\ell^f$, $A$ a place of $\Om$ over $w$, and
$(e,j)$ an $\ell$-adic local datum at $A$ (\S\ref{p8:coh:sec:setting}); $K$ is the completion of $E$ at $w$ (embedded in $\Qlbar$ by $e$), $\cO_K$
its ring of integers, $\varpi$ a uniformiser, $K_0=W(k)[1/\ell]$. No hypothesis on $e(K/\Q_\ell)$, on $f$, or on $\ell$ is made.

\emph{The objects.} $Z$ is the smooth projective model \ref{p8:coh:A1}, and $W=W_{l(w)}$ the cover at a level carrying all legs at $w$, with
$\pi\colon W\to Z$ and the legs $u_U=p_{g_U}\colon W\to Z$, $g_U=$ the Hecke element associated with $(w,U)$ in the formal proof, for the $k$-subspaces $U\subseteq k^n$;
$r_U=\dim_kU$, and
\[
m_U=(-1)^{r_U}q^{r_U(r_U-1)/2},\qquad a_U=(n-r_U)f .
\]
Over $\cO_K$ we write $\cZ=Z\times_R\Spec\cO_K$ (smooth projective over $\cO_K$), $Z_0=\cZ\times_{\cO_K}\Spec k$, $Z_K=\cZ\times_{\cO_K}\Spec K$,
and $\cW=W\times_R\Spec\cO_K$, $W_K$, $W_0$ likewise; the morphisms $\pi,u_U$ are base-changed without change of notation.

\emph{What is used from I1, I2 and I6} (\cref{p8:mod:sec,p8:coh:sec}):
\begin{enumerate}[label=(H\arabic*)]
\item\label{p8:cr:H1} $Z$ is smooth and projective over $R$, of relative dimension $d$ \ref{p8:coh:A1} (projective, not only proper, is used in
Step~3, Gillet--Messing's Prop.~B.2.4 being stated for projective varieties); $W$ is proper over $R$; $\pi$ and the $u_U$ are morphisms over $R$.
\item\label{p8:cr:H2} $W_K$ is smooth and projective over $K$ and $\pi_K\colon W_K\to Z_K$ is a finite \'etale $\Delta$-torsor \ref{p8:coh:A2}
(base-changed from $E$ to $K$); in particular $\pi_K$ is finite \'etale of constant degree $|\Delta|$.
\item\label{p8:cr:H3} The Hecke operators $T(w,j)$ on $\VV^i(Z)$ are defined by $\pi^*\circ T(w,j)=\sum_{r_U=j}u_U^*$
(\cref{p8:coh:prop:descent} and the proof of
\cref{p8:cohB:cor:transport}); well defined by \cref{p8:sd5:lem:hecke}, which uses (H1) of Input~H in \S\ref{p8:sd2:sec:occurs}; they commute with $D_A$, since $\pi^*$ and the $u_U^*$ do
(\S\ref{p8:coh:sec:setting}) and $\pi^*$ is injective.
\end{enumerate}

\emph{What is used from I5} (\cref{p8:cong:sec}; in the formal proof's form). For
every field $L$ of characteristic $\ell$ and every morphism $x\colon\Spec L\to W$ lying over $w$ (i.e.\ $R\to L$ kills $w$),
\begin{equation}\label{p8:cr:eq:I5}
\sum_U m_U\,\big[\,u_U\circ x\circ\Fr_L^{a_U}\,\big]=0\qquad\text{in the free abelian group on the set of morphisms }\Spec L\to Z,
\end{equation}
where $\Fr_L\colon\Spec L\to\Spec L$ is induced by $y\mapsto y^\ell$. This is used only at the generic points of the irreducible components of the
special fibre of the flat closure of $W_K$ (Step~1), with $L$ their residue fields; these are points ``over $w$'' in the sense of the formal proof
(the composite $R\to L$ factors through $k$). The statement above is the one in \cref{p8:cong:thm:I5} and in the formal proof; nothing else about I5 is used.

\emph{What is used from I9} (\cref{p8:cohB:thm:I9} and \cref{p8:cohB:rem:I10}). Through $j$, $\VV^i(Z)|_{D_A}$ is crystalline, and
\cref{p8:cohB:thm:I9} gives the crystalline comparison with Frobenius.

\emph{Cohomological conventions.} $H^*_\crr(Y)=H^*_{\rm crys}(Y/W(k))\otimes K_0$ for smooth projective $k$-varieties $Y$, with Gillet--Messing's
cycle class $\eta$ \cite[Theorem, p.~501]{GilletMessing1987}; $H^*_\dR(X)=H^*_\dR(X/K)$ for smooth projective $K$-varieties $X$, with the cycle
class $\gamma_\dR$ of \cite[Tag~0FWC, Prop.~50.22.1]{Stacks}. In both theories $f_*$ is defined from $f^*$ by Poincar\'e duality, and a cycle
$c$ on $X\times Y$ acts by
\begin{equation}\label{p8:cr:eq:action}
c_\natural(b)=\mathrm{pr}_{2*}\big(\mathrm{pr}_1^*b\cup\mathrm{cl}(c)\big)\colon H^*(X)\to H^*(Y),
\end{equation}
which is Gillet--Messing's $\bar v$ \cite[B.2, p.~531; proof of Thm.~B.3.1, p.~535]{GilletMessing1987} and the Stacks Project's $G(c)$
\cite[Tag~0FHA, proof of Lemma~45.9.11]{Stacks}. In any theory with Poincar\'e duality and pull-backs that are ring homomorphisms one has
$f_*(f^*b\cup a)=b\cup f_*a$ and $(g\circ f)_*=g_*f_*$, by the formal argument of \cite[Tag~0FHA, Lemma~45.9.1]{Stacks}. Consequently, if
$c=h_*1$ for a morphism $h=(h_1,h_2)\colon M\to X\times Y$ from a smooth projective $M$ (so that $\mathrm{cl}(h_*[M])=h_*1$), then
\begin{equation}\label{p8:cr:eq:graph}
c_\natural=\mathrm{pr}_{2*}\big(h_*h^*\mathrm{pr}_1^*(\cdot)\big)=h_{2*}\circ h_1^* .
\end{equation}

\emph{Frobenius.} $\Fr_Y$ is the absolute Frobenius of an $\mathbb F_\ell$-scheme $Y$ (the identity on points, $y\mapsto y^\ell$ on functions).
For any morphism of $\mathbb F_\ell$-schemes $x\colon S\to Y$, $\Fr_Y\circ x=x\circ\Fr_S$ (on functions both are $g\mapsto x^\sharp(g)^\ell$). For a
$k$-scheme $Y$, $F_Y:=\Fr_Y^f$ is a morphism of $k$-schemes (it is $y\mapsto y^q$ on functions, and $q$-th powers fix $k$); on $H^*_\crr(Y)$,
$F_Y^*=(\Fr_Y^*)^f=\varphi^f$ is $K_0$-linear (functoriality of crystalline cohomology, $\sigma^f=\mathrm{id}$ on $W(k)$). We write
$\Phi=F_{Z_0}^*=\varphi^f$ on $H^*_\crr(Z_0)$.

\subsection{The statement}\label{p8:cr:sec:statement}

\begin{theorem}[\GeometryTag{HOD}\enspace I10; statement. Part (a) is proved in \cref{p8:crB:thm:I10}]\label{p8:cr:thm:I10}
In the setting of \S\ref{p8:cr:sec:setting}, for every cohomological degree $i$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item On $\Dcris(\VV^i(Z))$, with $T(j)=\Dcris(T(w,j))$ and $\varphi_D$ the crystalline Frobenius,
\begin{equation}\label{p8:cr:eq:main}
\sum_{j=0}^{n}(-1)^jq^{j(j-1)/2}\;T(j)\circ\varphi_D^{\,f(n-j)}=0 .
\end{equation}
\item \textup{(the formal proof's form.)} For every Weil pair $(s,m)$ at $(A,e,j)$ with $s$ a geometric Frobenius at $A$ (so $m=f$),
$\sum_Um_U\,(1\otimes u_U^*)\circ\beta_{s^{n-r_U},(n-r_U)f}=0$ as maps $\Bmax\otimes\VV^i(Z)\to\Bmax\otimes\VV^i(W)$, where $\beta$ is the formal proof's
$\mathrm{linearFrob}$ of $\VV^i(Z)$ \textup{(}\cref{p8:coh:lem:dict}\ref{p8:coh:D2}\textup{)}.
\item \textup{(The eigenquotient.)} Let $\theta=(\theta_j)$ be complex numbers, $\iota\colon\C\to\Qlbar$, and let $\rho\colon D_A\to\GL(V_\theta)$, with
$D_A$-equivariant $\Q_\ell$-linear maps $F_i\colon\VV^i(Z)\to V_\theta$ \textup{(}$0\le i\le2d$\textup{)} whose images span the $\Qlbar$-space $V_\theta$
and with $F_i\circ T(w,j)=\iota(\theta_j)F_i$, be for instance the largest quotient on which the $T(w,j)$ act by $\iota\theta$ ; only the three listed properties are used. Then $\rho$ is crystalline \textup{(}the $D_A$-fixed vectors of $\Bmax\otimes V_\theta$ span it\textup{)}, and
for every Weil pair $(s,f)$ with $s$ a geometric Frobenius at $A$ and every $\Bmax$-linear endomorphism $\beta$ of $\Bmax\otimes V_\theta$ that
agrees with $\varphi^fs\otimes\rho(s)$ on the $D_A$-fixed vectors, $P_\theta(\beta)=0$, where
$P_{\theta}(X)=\sum_{j=0}^n(-1)^jq^{j(j-1)/2}\iota(\theta_j)X^{n-j}$. In particular $P_\theta$ kills
$(s,f)$ in the sense of \S\ref{p8:subsec:data}, with the formal proof's $\beta_{s,f}$.
\end{enumerate}
\end{theorem}

\noindent\emph{Idea of the proof.} The pointwise relation \eqref{p8:cr:eq:I5}, read at the generic points of the components of the special fibre
of $\cW$, is a relation of \emph{cycles} on the smooth $Z_0\times Z_0$ (Step~1). These cycles are the specialisations of the generic-fibre
correspondences $\Gamma_U=(u_U,\pi)_*[W_K]$ (Step~2). Gillet--Messing's cycle classes turn the cycle relation into an operator identity on
$H_\crr(Z_0)$ (Step~3), and their specialisation theorem transports it to $H_\dR(Z_K)$, where $\Gamma_U$ acts as $\pi_*u_U^*$ (Step~4).
Part (a) is proved in \cref{p8:crB:thm:I10}; part (b) and the eigenquotient follow here.

\begin{proof}[Step 1: from points to cycles]
Let $\cW^\flat\subseteq\cW$ be the scheme-theoretic closure of $W_K$, and $\cW^1,\dots,\cW^s$ its irreducible components with their reduced
structure; they are the closures of the irreducible components $W^1_K,\dots,W^s_K$ of the smooth $W_K$, integral and flat over $\cO_K$ (an
integral scheme dominating $\Spec\cO_K$ is torsion free). Put $\cW^\nu_0=\cW^\nu\times_{\cO_K}\Spec k$, a closed subscheme of $W_0$ of pure dimension
$\dim W_K$, and let
\[
c=\sum_{\nu=1}^{s}[\cW^\nu_0]\qquad\text{(a cycle on $W_0$; $[\,\cdot\,]$ the cycle of a closed subscheme, \cite[Tag~02QS, Def.~42.9.2]{Stacks})}.
\]
For each $U$ let $g_U=(F_{Z_0}^{\,n-r_U}\circ u_U,\ \pi)\colon W_0\to Z_0\times_kZ_0$, a proper morphism of $k$-schemes.

\begin{lemma}[\GeometryTag{HOD}\enspace Pointwise $\Rightarrow$ cycles]\label{p8:cr:lem:cycles}
$\sum_Um_U\,g_{U*}c=0$ in the group of cycles of $Z_0\times_kZ_0$.
\end{lemma}
\begin{proof}
Let $C$ be a prime cycle occurring in $c$ (an integral closed subscheme of $W_0$), $\xi$ its generic point, $L=\kappa(\xi)$, and $x\colon\Spec L\to W$
the canonical morphism; it lies over $w$. By \eqref{p8:cr:eq:I5} and $u_U\circ x\circ\Fr_L^{a_U}=\Fr_Z^{a_U}\circ u_U\circ x$
(\S\ref{p8:cr:sec:setting}, Frobenius) and $\Fr_Z^{a_U}=F^{\,n-r_U}$ on morphisms into $Z_0$, we have $\sum_Um_U[F^{\,n-r_U}u_Ux]=0$. Call $U\sim U'$
if $F^{n-r_U}u_Ux=F^{n-r_{U'}}u_{U'}x$ as morphisms $\Spec L\to Z_0$. Extracting the coefficient of each morphism, $\sum_{U\in\mathcal C}m_U=0$
for every class $\mathcal C$. If $U\sim U'$, then $g_U\circ x=g_{U'}\circ x$ (the second components are both $\pi\circ x$). The equaliser of
$g_U|_C,g_{U'}|_C\colon C\to Z_0\times Z_0$ is a closed subscheme $C'\subseteq C$ (the target is separated) through which $\Spec L\to C$ factors;
its ideal sheaf has zero stalk at $\xi$, hence is zero since $C$ is integral (sections of an ideal sheaf of an integral scheme are determined by
their germs at the generic point). So $g_U|_C=g_{U'}|_C$, and $g_{U*}[C]=g_{U'*}[C]$, as $g_{U*}[C]$ depends only on $g_U|_C$
(\cite[Tag~02R3, \S42.12]{Stacks}: the cycle $\deg(C/g(C))[g(C)]$ or $0$). Hence
$\sum_Um_Ug_{U*}[C]=\sum_{\mathcal C}\big(\sum_{U\in\mathcal C}m_U\big)g_{\mathcal C*}[C]=0$, and summing over $C$ with the coefficients of $c$
gives the lemma.
\end{proof}
\noindent Only this direction (points $\Rightarrow$ cycles) is used; the converse is false and is not needed.
\renewcommand{\qedsymbol}{}
\end{proof}

\begin{proof}[Step 2: the special fibre of a push-forward]
Write $h_U=(u_U,\pi)\colon\cW^\flat\to\cZ\times_{\cO_K}\cZ$, so that $g_U=(F^{\,n-r_U}\times1)\circ h_{U,0}$ on $W_0$, with $h_{U,0}$ the special fibre of
$h_U$. Let $\Gamma_U=h_{U,K*}[W_K]$, a cycle on $Z_K\times_KZ_K$ of dimension $d$.

\begin{lemma}[\GeometryTag{HOD}]\label{p8:cr:lem:sp}
Let $h\colon\cW^\flat\to\mathcal X$ be a proper morphism of $\cO_K$-schemes of finite type, $\mathcal X$ separated. Write
$h_{K*}[W_K]=\sum_\nu d_\nu[Y^\nu_K]$ with $Y^\nu_K=h(W^\nu_K)$ and $d_\nu=\deg(W^\nu_K/Y^\nu_K)$ if $\dim Y^\nu_K=\dim W^\nu_K$, $d_\nu=0$
otherwise; let $\cY^\nu$ be the closure of $Y^\nu_K$ in $\mathcal X$ and $\cY^\nu_0$ its special fibre. Then
$h_{0*}c=\sum_\nu d_\nu[\cY^\nu_0]$.
\end{lemma}
\begin{proof}
We use the Chow homology of \cite[Chapter~42]{Stacks} over $S=\Spec\cO_K$ with the dimension function $\delta$ of
\cite[Tag~02QK, Example~42.7.3]{Stacks} ($\delta=0$ at the closed point, $1$ at the generic point), which is an allowed base
(\cite[Situation~42.7.1]{Stacks}); for schemes over $k$ or over $K$, $\delta$-dimension is dimension, resp.\ dimension $+1$, and proper push-forward
\cite[Tag~02R3]{Stacks} is the usual one. Fix $\nu$. As $h$ is proper, $h(\cW^\nu)$ is closed and irreducible; it contains $Y^\nu_K$ as a dense
subset (the generic point of $\cW^\nu$ maps to that of $Y^\nu_K$), so $h(\cW^\nu)=\cY^\nu$, which is integral and flat over $\cO_K$, and
$R(\cW^\nu)=R(W^\nu_K)$, $R(\cY^\nu)=R(Y^\nu_K)$ (function fields). Since $\varpi$ is a non-zero element of every local ring of the integral
$\cO_K$-flat schemes $\cW^\nu$, $\cY^\nu$, its principal divisor is, by the definition of the order \cite[Tag~02RO, Def.~42.17.1]{Stacks},
\cite[Tag~02MD, Def.~10.121.2]{Stacks} ($\mathrm{ord}_{\mathcal O}(\varpi)=\mathrm{length}_{\mathcal O}(\mathcal O/\varpi\mathcal O)$ for the
one-dimensional local rings $\mathcal O$ at the generic points of the special fibre; $\varpi$ is a unit at all other points of codimension one),
\[
\mathrm{div}_{\cW^\nu}(\varpi)=[\cW^\nu_0],\qquad \mathrm{div}_{\cY^\nu}(\varpi)=[\cY^\nu_0]
\]
(the same computation is made in the proof of \cite[Tag~02RQ, Lemma~42.18.2~(4)]{Stacks}). If $\dim_\delta\cY^\nu=\dim_\delta\cW^\nu$,
\cite[Tag~02RT, Lemma~42.18.1]{Stacks} applied to the dominant proper $h\colon\cW^\nu\to\cY^\nu$ gives
$h_*\mathrm{div}(\varpi)=\mathrm{div}(\mathrm{Nm}_{R(\cW^\nu)/R(\cY^\nu)}(\varpi))=\mathrm{div}(\varpi^{d_\nu})=d_\nu\,\mathrm{div}(\varpi)$, i.e.\
$h_{0*}[\cW^\nu_0]=d_\nu[\cY^\nu_0]$. Otherwise $\dim\cY^\nu_0<\dim\cW^\nu_0$ and every component of $\cW^\nu_0$ is pushed forward to $0$. Sum over $\nu$.
\end{proof}
Applied to $h_U$, \cref{p8:cr:lem:sp} gives $h_{U,0*}c=\sum_\nu d_{U,\nu}[\cY^\nu_{U,0}]$, the ``special fibre'' of $\Gamma_U$. With
\cref{p8:cr:lem:cycles} and \cite[Tag~02R5, Lemma~42.12.2]{Stacks} ($(g\circ h)_*=g_*h_*$):
\begin{equation}\label{p8:cr:eq:cyclerel}
\sum_Um_U\,(F^{\,n-r_U}\times1)_*\,\overline{\Gamma}_U=0,\qquad \overline\Gamma_U:=\sum_\nu d_{U,\nu}[\cY^\nu_{U,0}]\quad\text{(cycles on $Z_0\times_kZ_0$)}.
\end{equation}
Here $h_{U,K}=(u_U,\pi)_K$ is finite because $\pi_K$ is \ref{p8:cr:H2}, so all $d_{U,\nu}>0$ are the generic degrees.
\renewcommand{\qedsymbol}{}
\end{proof}

\begin{proof}[Step 3: the crystalline operator identity on $Z_0$]
$Z_0$ is smooth and projective over the finite field $k$ \ref{p8:cr:H1}, and so is $Z_0\times_kZ_0$. Gillet--Messing's Theorem
\cite[p.~501]{GilletMessing1987} gives, for proper smooth $k$-varieties, a natural transformation $\eta\colon A^*(\cdot)\to H^{2*}_\crr(\cdot)$ of
functors to graded rings with $f_*\eta=\eta f_*$ for projective $f$, $f_*$ defined by Poincar\'e duality; cycles act by
\eqref{p8:cr:eq:action} with $\mathrm{cl}=\eta$ \cite[B.2, p.~531; Prop.~B.2.4, p.~532]{GilletMessing1987}. For a cycle $c'$ on $Z_0\times Z_0$ and
$G=F^a\times1$ (finite, hence projective):
\[
\big(G_*c'\big)_\natural(b)=\mathrm{pr}_{2*}\big(\mathrm{pr}_1^*b\cup G_*\eta(c')\big)
=\mathrm{pr}_{2*}G_*\big(G^*\mathrm{pr}_1^*b\cup\eta(c')\big)=\mathrm{pr}_{2*}\big(\mathrm{pr}_1^*F^{a*}b\cup\eta(c')\big)=c'_\natural(\Phi^ab),
\]
by the projection formula, $\mathrm{pr}_2\circ G=\mathrm{pr}_2$ and $\mathrm{pr}_1\circ G=F^a\circ\mathrm{pr}_1$. (The projection formula and
$(g\circ f)_*=g_*f_*$ are derived from Poincar\'e duality as in \S\ref{p8:cr:sec:setting}. Gillet--Messing state the duality axiom
\cite[A, p.~501]{GilletMessing1987} for geometrically connected $X$, and use $f_*$ ``defined via Poincar\'e duality'' for all proper smooth $X$;
for a connected $X$ that is not geometrically connected, use the result cited next. Crystalline duality in this case is proved in \cref{p8:crB:sec:U}, item U3. Disconnected $X$ is treated componentwise.) Applying $\eta$ to
\eqref{p8:cr:eq:cyclerel} (cycles, hence classes in $A^*\otimes\Q$):
\begin{equation}\label{p8:cr:eq:cris}
\sum_Um_U\,(\overline\Gamma_U)_\natural\circ\Phi^{\,n-r_U}=0\qquad\text{on }H^*_\crr(Z_0).
\end{equation}
\renewcommand{\qedsymbol}{}
\end{proof}

\begin{proof}[Step 4: specialisation to de Rham cohomology (Gillet--Messing, Appendix~B)]
Gillet--Messing's Appendix~B (by Messing) works with a complete discrete valuation ring $V$ with residue field $k$ and fraction field of
characteristic $0$, a Cohen ring $C\to V$, $K_0=\mathrm{Frac}(C)$, and proper smooth $K$-varieties with good reduction (a proper smooth $V$-model)
\cite[B.1, B.1.1, pp.~530--531]{GilletMessing1987}; no condition on the ramification of $V$ or on $\ell$ is imposed. Here $V=\cO_K$, $C=W(k)$
($k$ is perfect), $X=Y=Z_K$ with model $\cZ$, $X_0=Z_0$. Let $\tau\colon H^*_\crr(Z_0)\to H^*_\dR(Z_K)$ be the injective $K_0$-linear map of
\cite[p.~534]{GilletMessing1987}, which is the restriction to $H^*_\crr(Z_0)$ of the inverse of the Berthelot--Ogus isomorphism
$\sigma_{\rm crys}\colon H^*_\dR(Z_K)\to H^*_\crr(Z_0)\otimes_{K_0}K$ \cite[p.~533]{GilletMessing1987}, which is
\cite[Cor.~2.5, p.~171]{BerthelotOgus1983} (from Thm.~2.4, pp.~169--170: $V$ a complete discrete valuation ring with perfect residue field of
characteristic $p$ and fraction field of characteristic $0$, $X$ a smooth formal $V$-scheme --- so ramification and $p=2$ are allowed --- and
natural for morphisms of smooth $V$-schemes, (2.4.5)); so $\tau\otimes K$ is an isomorphism. (Its proof uses \cite[(B2.3)]{BerthelotOgusNotes};
the erratum to the Notes concerns (B2.1) and states that the weaker form used elsewhere in the Notes is correct and that ``this incorrect statement
has no consequence on the validity of the rest of [BO]''.)
\cite[Thm.~B.3.1, p.~534]{GilletMessing1987}, for a correspondence $v\in A(X\times Y)\otimes\Q$ with de Rham cycle class $\eta_\dR(v)$, contains the
commutativity of the inner square
\begin{equation}\label{p8:cr:eq:GM}
\tau\circ\eta(\mathrm{sp}\,v)_\natural=\eta_\dR(v)_\natural\circ\tau ,
\end{equation}
which is proved there (pp.~534--536, with Lemma~B.3.2 and Lemma~B.3.3), independently of the commutativity of the outer square that Gillet--Messing
call ``well known''. Two facts enter \eqref{p8:cr:eq:GM} for our $v$:
\begin{itemize}
\item[\textbf{U2}] $\mathrm{sp}([Y])=[\cY_0]$ for an integral closed $Y\subset X$ with closure $\cY$ in the model, as stated in \cite[p.~533]{GilletMessing1987}, with reference there to SGA~6 X (appendix) for the specialisation map of $K$-groups. This is the dependency on established mathematics recorded as U2 in \cref{p8:crB:sec:U}. With it and \cref{p8:cr:lem:sp},
$\mathrm{sp}(\Gamma_U)=\overline\Gamma_U$ in $A(Z_0\times Z_0)\otimes\Q$. (Fulton's specialisation map $\sigma$, defined through the Gysin map of the
special fibre, has this cycle-level description and commutes with proper push-forward \cite[\S20.3, Prop.~20.3~(a), p.~399]{Fulton1998}; this
gives a second proof of \cref{p8:cr:lem:sp}. That Gillet--Messing's $K$-theoretic $\mathrm{sp}$ agrees with $\sigma$ on $A\otimes\Q$ is
\cite[Example~20.3.4--20.3.5]{Fulton1998}, examples with reference to SGA~6 X, not proofs; U2 is recorded as a dependency in \cref{p8:crB:sec:U}.)
\item[\textbf{U1}] The de Rham cycle-class compatibility used here is proved in \cref{p8:crB:sec:U}, item U1, with the recorded dependencies there. Gillet--Messing describe $\eta_\dR$ as defined through Chern classes (p.~534). The comparison with $\gamma_\dR$ uses \cite[Tag~0FWC, Prop.~50.22.1]{Stacks}; the class $\eta=$ of \cite{Hartshorne1975} is defined through fundamental homology classes and identifies the divisor class with $d\log$ (\S II.7.6, p.~57; Prop.~II.7.7.1). The compatible push-forward and rational-equivalence and product results are Prop.~II.7.6, pp.~57--58, Prop.~II.7.8.1 and Thm.~II.7.8.2, pp.~60--61, with its projection formula in Thm.~II.7.5, pp.~56--57. The compatibility is proved directly in \cref{p8:crB:sec:U}, without identifying Gillet--Messing's $\eta_\dR$ with Hartshorne's. Any factor depending only on dimensions would multiply all $\eta_\dR(\Gamma_U)_\natural$ by the
same non-zero constant, which does not affect the relations below.
\emph{Closed on the main line:} the item U1 of \S\ref{p8:crB:sec:U} proves \eqref{p8:crB:eq:U1}, i.e.\ \eqref{p8:cr:eq:GM} with $\gamma_\dR$ and the
push-forward of \cite[Tag~0FHA, \S45.9]{Stacks} in place of $\eta_\dR$ and Gillet--Messing's de Rham push-forward, by a written argument that does not use
$\eta_\dR$; there is no constant. The argument concerns only $\cZ$, $\cZ\times_{\cO_K}\cZ$ and the map $\tau$, so it applies verbatim here.
\end{itemize}
By U1, $\gamma_\dR$ satisfies the axioms of a Weil cohomology theory \cite[Tag~0FWC, Prop.~50.22.1]{Stacks}, in particular
$\gamma_\dR(f_*\alpha)=f_*\gamma_\dR(\alpha)$ and $\gamma_\dR([M])=1$ \cite[Tag~0FHA, axiom (C)(b), Lemma~45.9.5]{Stacks}, for morphisms of
non-empty equidimensional smooth projective schemes. $W_K$ is smooth projective and equidimensional of dimension $d$ \ref{p8:cr:H2}, so
$\gamma_\dR(\Gamma_U)=h_{U,K*}1$ and, by \eqref{p8:cr:eq:graph} with $h_1=u_U$, $h_2=\pi$,
\[
\eta_\dR(\Gamma_U)_\natural=\pi_*\circ u_U^*\quad\text{on }H^*_\dR(Z_K)
\]
(up to the constant of U1). Applying $\tau$ to \eqref{p8:cr:eq:cris} and using \eqref{p8:cr:eq:GM} with $v=\Gamma_U$ and U2:
\begin{equation}\label{p8:cr:eq:dR}
\sum_Um_U\,\pi_*u_U^*\circ\Phi_\tau^{\,n-r_U}=0\quad\text{on }H^*_\dR(Z_K),\qquad \Phi_\tau:=(\tau\otimes K)\circ(\Phi\otimes1)\circ(\tau\otimes K)^{-1}.
\end{equation}
Finally, $\pi_*\pi^*=|\Delta|$ on $H^*_\dR(Z_K)$: by the projection formula $\pi_*\pi^*b=b\cup\pi_*1$, and $\pi_*1=\gamma_\dR(\pi_*[W_K])=
\gamma_\dR(|\Delta|[Z_K])=|\Delta|$, as $\pi_K$ is finite flat of degree $|\Delta|$ over each component of $Z_K$ \ref{p8:cr:H2}.
\renewcommand{\qedsymbol}{}
\end{proof}

\begin{proof}[Proof of (b) from (a)]
Parts (b) and (c) use only (a), which is proved in \cref{p8:crB:thm:I10}.
(b) By \cref{p8:coh:lem:dict}\ref{p8:coh:D1}, \ref{p8:coh:D2}, $\Bmax\otimes_{K_0}\Dcris(\VV^i(Z))\cong\Bmax\otimes\VV^i(Z)$ and
$\beta_{s^{e},ef}=1\otimes\varphi_D^{ef}$ under it ($e\ge0$; $(s^e,ef)$ is a Weil pair). By \ref{p8:cr:H3},
$\sum_Um_U(1\otimes u_U^*)\beta_{s^{n-r_U},(n-r_U)f}=(1\otimes\pi^*)\sum_j(-1)^jq^{j(j-1)/2}(1\otimes T(w,j))\beta_{s^{n-j},(n-j)f}$, and the
$\Bmax$-linear map $\sum_j(\dots)$ vanishes on the spanning set $\Dcris(\VV^i(Z))$ by (a).
\renewcommand{\qedsymbol}{}
\end{proof}

\begin{proof}[Step 7: the eigenquotient]
For $c\in\Qlbar$ and $i$, $\psi=cF_i\colon\VV^i(Z)\to V_\theta$ is $\Q_\ell$-linear and $D_A$-equivariant; so $1\otimes\psi$ maps
$\Dcris(\VV^i(Z))=(\Bmax\otimes\VV^i(Z))^{D_A}$ (\ref{p8:coh:D1}) into $(\Bmax\otimes V_\theta)^{D_A}$ and commutes with $\varphi\otimes1$. As
the elements $cF_i(x)$ span $V_\theta$ additively, $\Bmax\otimes V_\theta$ is spanned over $\Bmax$ by $(1\otimes\psi)(\Bmax\otimes\VV^i(Z))$,
hence by the $D_A$-fixed vectors $(1\otimes\psi)(\Dcris(\VV^i(Z)))$; so $\rho$ is crystalline in the formal proof's sense (the sense of
\S\ref{p8:subsec:data}). Let $\beta$ be as in (c). On a $D_A$-fixed vector $z$, $\beta(z)=(\varphi^fs\otimes\rho(s))(z)=(\varphi^f\otimes1)(z)$,
since $z$ is fixed by $s\otimes\rho(s)$ (the action of $s$ on $\Bmax$ being through $j$). The $\Qlbar$-scalars act on $V_\theta$ and commute with
$\beta$ (coefficients of $P_\theta$ act through $V_\theta$, as in the definition of ``kills''). For $y\in\Dcris(\VV^i(Z))$, using that $1\otimes\psi$
commutes with $\varphi\otimes1$, that $\varphi\otimes1$ preserves fixed vectors, and $\psi\circ T(w,j)=\iota(\theta_j)\psi$,
\begin{equation*}
    \begin{aligned}
P_\theta(\beta)\,(1\otimes\psi)(y) &=\sum_j(-1)^jq^{j(j-1)/2}\iota(\theta_j)(\varphi^f\otimes1)^{n-j}(1\otimes\psi)(y)\\
&=(1\otimes\psi)\Big(\sum_j(-1)^jq^{j(j-1)/2}\,T(j)\,\varphi_D^{f(n-j)}\,y\Big)=0
    \end{aligned}
\end{equation*}
by (a). The vectors $(1\otimes\psi)(y)$ span $\Bmax\otimes V_\theta$ over $\Bmax$ and $P_\theta(\beta)$ is $\Bmax$-linear; so $P_\theta(\beta)=0$.
The existence of the formal proof's $\beta_{s,f}$ for $V_\theta$ is \cref{p8:ld:prop:localdata}(b), applied to the local group $(D_A,j)$ (\cref{p8:ld:lem:open}) and the
$\Ql$-vector space $V_\theta$, which is crystalline by the first part of this step.
\end{proof}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Dcris}{D_{\rm cris}}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\VV}{V}
\providecommand{\crr}{\mathrm{cris}}
\providecommand{\dR}{\mathrm{dR}}
\providecommand{\Fr}{\mathrm{Fr}}
\providecommand{\cZ}{\mathcal Z}
\providecommand{\cW}{\mathcal W}
\providecommand{\HK}{\mathrm{HK}}
\providecommand{\Kb}{\overline K}
\providecommand{\Bcr}{B_{\rm crys}}

\section{The crystalline congruence relation through Beilinson's comparison maps}\label{p8:crB:sec}

This section proves I10 using Beilinson's comparison isomorphisms \cite{BeilinsonPdR,BeilinsonCrys} in place of the pair (Bhatt--Morrow--Scholze, Scholze) used in \cref{p8:cr:sec}. Beilinson's maps are natural for every morphism of $\Kb$-varieties, so the Hecke operators move to Hyodo--Kato and de Rham cohomology using pull-backs only, although $W_K$ has no good reduction; no trace is needed (\cref{p8:crB:prop:hecke}). The special-fibre relation reaches Beilinson's cohomology of a semistable model of $W$ only one component at a time; the argument uses Berthelot--Ogus (\cref{p8:crB:rem:noBO}). The bridge between Beilinson's good-reduction map and Berthelot--Ogus consists of a Frobenius rigidity argument (\cref{p8:crB:prop:rigid,p8:crB:lem:topos}), an identification of their crystalline sites (\cref{p8:crB:lem:Fa,p8:crB:lem:Fb}), and agreement of the de Rham comparison maps (\cref{p8:crB:prop:Fc}). The \'etale Poincar\'e lemma in the proof of \cref{p8:crB:prop:Fc} is not needed for the identity $c'_{BO}=c_B$; as $c_B$ is an isomorphism \cite[Thm.~1.8]{BeilinsonCrys}, so is $c'_{BO}$. On the Gillet--Messing side, U1 and U2 are used, with U1 argued here and U2 stated in \S\ref{p8:crB:sec:U}. The identity $P(\varphi)=0$ on $\Dcris$ is proved here from I5 (\cref{p8:cong:thm:I5}, under its standing hypotheses) and the results of \cref{p8:cohB:sec}. Clause (c) of \cref{p8:crB:thm:I10} uses \cref{p8:prop:localdata}(b), proved in \cref{p8:ld:sec} (\cref{p8:ld:prop:localdata}(b)) for a representation of the decomposition group alone.

\subsection{Setting and what is reused}\label{p8:crB:sec:setting}
Notation is that of \S\ref{p8:cr:sec:setting}: $w$ is a safe place with residue characteristic $\ell$ (Beilinson's $p$), $k=k_w$, $q=\#k=\ell^f$,
$K=E_w$, $e=e(K/\Q_\ell)$ arbitrary, $\ell=2$ allowed, $K_0=W(k)[1/\ell]$; $\cZ/\cO_K$ is smooth projective with fibres $Z_0$, $Z_K$; $W_K$ is smooth
projective with the finite \'etale $\Delta$-torsor $\pi\colon W_K\to Z_K$ and the legs $u_U\colon W_K\to Z_K$; $m_U=(-1)^{r_U}q^{r_U(r_U-1)/2}$,
$c_j=(-1)^jq^{j(j-1)/2}$; $\Phi=F_{Z_0}^*=\varphi^f$ on $H^*_\crr(Z_0)=H^*_{\rm crys}(Z_0/W(k))\otimes K_0$. Let $\Kb$ be an algebraic closure of $K$
(identified with $\Qlbar$ through $j$, as in \S\ref{p8:cr:sec:setting}), $K_0^{\rm nr}\subset\Kb$ the maximal unramified extension of $K_0$, and for a
$K$-variety $Y$ write $Y_{\Kb}$ for its base change. $\VV^i(Y)=H^i_\et(Y_{\Kb},\Q_\ell)$ as in \S\ref{p8:coh:sec:setting}, with $G_K$ acting.

\emph{Reused from \S\ref{p8:cr:sec}.} Steps 1--4 there give, with the input I5 \eqref{p8:cr:eq:I5}, the de Rham relation
\begin{equation}\label{p8:crB:eq:dR}
\sum_Um_U\,\pi_*u_U^*\circ\Phi_\tau^{\,n-r_U}=0\ \ \text{on }H^*_\dR(Z_K/K),\qquad \Phi_\tau=(\tau\otimes K)(\Phi\otimes1)(\tau\otimes K)^{-1},
\end{equation}
\eqref{p8:cr:eq:dR}. Here $\tau\otimes K=\sigma_{\rm crys}^{-1}$ is the inverse of the Berthelot--Ogus isomorphism
$\sigma_{\rm crys}\colon H_\dR(Z_K/K)\xrightarrow{\sim}H_\crr(Z_0)\otimes_{K_0}K$ \cite[Thm.~2.4, Cor.~2.5, pp.~169--171]{BerthelotOgus1983}, as used
by Gillet--Messing \cite[p.~533]{GilletMessing1987}. This relation rests on Gillet--Messing's Appendix~B and carries the items U1, U2, U3 of
\S\ref{p8:cr:sec}; U3 and U1 are closed in \S\ref{p8:crB:sec:U} (U1 by a written argument with recorded dependencies, class~C), and U2 (recorded
dependency, class~C) remains.
The earlier comparison attempt could not move \eqref{p8:crB:eq:dR}
to $\Dcris$, i.e.\ to know which $K_0$-structure and which Hecke operators the étale side induces on $H_\dR(Z_K)$.

\emph{Beilinson's objects} (\cite{BeilinsonPdR}: arXiv:1102.1294v5, 20~May 2012, 24~pp.; \cite{BeilinsonCrys}: arXiv:1111.3316v4, 21~Feb.~2013,
38~pp.; numbers and pages as printed in these files). $\mathrm{Var}_{\Kb}$ is the category of reduced separated $\Kb$-schemes of finite type, with its
$h$-topology \cite[2.2, 2.4, pp.~8--9]{BeilinsonPdR}. For $X\in\mathrm{Var}_{\Kb}$:
\begin{itemize}
\item $R\Gamma_\HK(X)=R\Gamma(X_h,\mathcal A_\HK)$, a complex of $(\varphi,N)$-modules over $K_0^{\rm nr}$ \cite[2.5, p.~31]{BeilinsonCrys}; $\mathcal A_\HK$ is the
$h$-sheafification of the presheaf $(V,\bar V)\mapsto R\Gamma_\HK(V,\bar V)$ on semistable pairs \cite[2.2, pp.~8--9]{BeilinsonPdR};
\item $R\Gamma_\dR(X)=R\Gamma(X_h,\mathcal A_\dR)$, Deligne's de Rham complex \cite[(3.4.1), p.~13]{BeilinsonPdR}; for smooth $X$ there is a canonical
quasi-isomorphism $R\Gamma(X,\Omega^\bullet_X)\xrightarrow{\sim}R\Gamma_\dR(X)$ \cite[Prop.~3.4~(iii), p.~13]{BeilinsonPdR} (proof printed there);
\item the Hyodo--Kato maps $\iota_{\rm crys}$, $\iota_\dR\colon R\Gamma_\HK(X)^\tau_{\Kb}\xrightarrow{\sim}R\Gamma_\dR(X)$ \cite[(2.5.1), p.~31]{BeilinsonCrys}; they
are the $h$-sheafifications of the corresponding maps for semistable pairs \cite[(1.18.6), p.~28; 2.5]{BeilinsonCrys};
\item the crystalline period map $\rho_{\rm crys}$ \cite[(3.1.1), p.~32]{BeilinsonCrys} and
$\rho_\HK=(\rho_{\rm crys}\otimes\Q)\circ\iota_{\rm crys}\colon R\Gamma_\HK(X)^\tau_{B^+_{\rm crys}}\to R\Gamma_\et(X,\Q_\ell)\otimes B^+_{\rm crys}$
\cite[(3.1.2)]{BeilinsonCrys}. It is compatible with $\varphi$ and with the Galois action \cite[3.1, p.~32]{BeilinsonCrys} and becomes a quasi-isomorphism
after $\otimes\Bcr$, for every $X$ \cite[Thm.~3.2, pp.~32--34]{BeilinsonCrys}. The proof is printed there; its last steps (d), (e) refer to the proof of
\cite[Thm.~3.6]{BeilinsonPdR}, pp.~14--16, also printed.
\end{itemize}
Here $V^\tau_A$ is the twist of \cite[1.15, (1.15.3), p.~24]{BeilinsonCrys}, $V^\tau_A=(V\otimes_{K_0}A^\tau)^{N=0}$. For $N_V=0$ it is $V\otimes A$: the twist
of $V\otimes A$ by the action $f\mapsto f^{N}=\exp(N\log f)$, which is trivial when $N=0$ (\cite[proof of Thm.~1.15~(i), p.~22]{BeilinsonCrys}).

\emph{Good reduction} \cite[3.3~(ii), (iii), pp.~34--35]{BeilinsonCrys}.
The pair $(Z_K,\cZ)$ is a semistable pair in the sense of
\cite[2.2~(b), pp.~8--9]{BeilinsonPdR} (for its $\Kb$-version see \cref{p8:crB:def:kappa}): $\cZ$ is regular, $\cZ\smallsetminus Z_K=Z_0$ is a smooth divisor, and the closed fibre is reduced. Its log
structure $\mathcal O\cap j_*\mathcal O^\times_{Z_K}$ is the pull-back $M$ of the canonical log structure $L$ of $\cO_K$, so $(\cZ,M)\to(\Spec\cO_K,L)$ is
\emph{strict} and smooth. Write $H:=R\Gamma_\HK(\cZ_1,M_1)$ \cite[(1.16.1), p.~24]{BeilinsonCrys}. By \cite[3.3~(iii), p.~35]{BeilinsonCrys}, $N=0$ on
$H$ and there is an isomorphism of $\varphi$-modules
(its $\varphi$-compatibility is the recorded dependency \ref{p8:cohB:M8} of \cref{p8:cohB:rem:ledger})
\begin{equation}\label{p8:crB:eq:HKcris}
h_Z\colon R\Gamma_{\rm crys}(Z_0/W(k))\otimes\Q\xrightarrow{\ \sim\ }H .
\end{equation}
It is obtained from \cite[Rem.~(i) in 1.16, p.~25]{BeilinsonCrys} and the base change (1.11.1)
(along the structure map $(S_{01},L_{01})\to(\Spec k,\mathrm{triv})$, as in \cite[3.3~(iii), p.~35]{BeilinsonCrys}; notation of
\S\ref{p8:crB:sec:bridge}): $\varepsilon_{\pi_{01}}(H)$ and
$\varepsilon_{\pi_{01}}(R\Gamma_{\rm crys}(Z_0/W)\otimes\Q,\varphi,0)$ are both identified with $Rf_{0\,\rm crys*}\mathcal O$, and $\varepsilon_{\pi_{01}}$ is
fully faithful \cite[Thm.~1.15~(iii), pp.~21--23]{BeilinsonCrys}. Further, $H\otimes_{K_0}K_0^{\rm nr}\xrightarrow{\sim}R\Gamma_\HK(Z_{\Kb})$
\cite[Prop.~2.6, p.~32]{BeilinsonCrys}, and $\mathrm{Gal}(\Kb/K)$ acts trivially on $H$ \cite[3.3~(ii)]{BeilinsonCrys}. So $\rho_\HK$ for $X=Z_{\Kb}$ is a
$\varphi$- and $G_K$-equivariant isomorphism
\begin{equation}\label{p8:crB:eq:Ccrys}
\rho_Z\colon H^i_{\rm crys}(Z_0/W(k))\otimes_{W(k)}\Bcr\xrightarrow{\ \sim\ }\VV^i(Z)\otimes_{\Q_\ell}\Bcr .
\end{equation}
This is $C_{\rm crys}$ for $Z$, proved in \cite{BeilinsonCrys} with no hypothesis on $e$ or on $\ell$ (the base is any complete discretely valued
field of characteristic~$0$ with perfect residue field, 1.16, p.~24). Taking $G_K$-invariants, with $\Bcr^{G_K}=K_0$
(Part~VII, \xlab{p7:gf:bmax}, as used in \cref{p8:coh:lem:dict}), $\VV^i(Z)$ is crystalline and
\begin{equation}\label{p8:crB:eq:jZ}
\jmath\colon H^i_\crr(Z_0)\xrightarrow{\sim}\Dcris(\VV^i(Z))=(\VV^i(Z)\otimes\Bcr)^{G_K},\qquad \jmath\circ\Phi=\varphi_D^{\,f}\circ\jmath .
\end{equation}

\begin{lemma}[\GeometryTag{HOD}\enspace Naturality for all morphisms]\label{p8:crB:lem:nat}
For every morphism $g\colon X'\to X$ in $\mathrm{Var}_{\Kb}$, $\rho_\HK$ and $\iota_\dR$ commute with the pull-backs $g^*$ on all three theories
$R\Gamma_\HK$, $R\Gamma_\et$, $R\Gamma_\dR$.
For smooth projective $X$, $X'$, the pull-back on $R\Gamma_\dR$ corresponds to the usual pull-back of algebraic de
Rham cohomology under \cite[Prop.~3.4~(iii)]{BeilinsonPdR}.
\end{lemma}
\begin{proof}
Beilinson does not state this as a numbered item. We verify it from the constructions as printed. Each of $R\Gamma_\HK$, $R\Gamma_{\rm crys}$,
$R\Gamma_\dR$ has the form $X\mapsto R\Gamma(X_h,\mathcal A)$ for a fixed complex of sheaves $\mathcal A$ on the big site $\mathrm{Var}_{\Kb,h}$. For $g$
the restriction $R\Gamma(X_h,\mathcal A)\to R\Gamma(X'_h,\mathcal A)$ is functorial in $\mathcal A$, i.e.\ commutes with every map of complexes of sheaves
$\mathcal A\to\mathcal B$. Now check each map.
\begin{itemize}
\item $\iota_{\rm crys}$ and $\iota_\dR$ \cite[(2.5.1)]{BeilinsonCrys} are induced by maps of $h$-sheaves (sheafified maps of presheaves on semistable pairs).
\item $\rho_{\rm crys}$ \cite[(3.1.1)]{BeilinsonCrys} is the composite of $R\Gamma(X_h,\mathcal A_{\rm crys})\to R\Gamma(X_h,\mathcal A_{\rm crys})\widehat\otimes\Z_\ell$
with (2.4.2). By \cite[proof of Prop.~2.1, p.~29]{BeilinsonCrys}, (2.4.2) is a composite of three kinds of map:
	\begin{itemize}
	\item maps $R\Gamma(X_h,\cdot)$ of maps of sheaves;
	\item the comparison $R\Gamma(X_\et,\cdot)\to R\Gamma(X_h,\cdot)$, which is a restriction along the morphism of sites
	$\mathrm{Var}_{\Kb,h}\to\mathrm{Var}_{\Kb,\et}$, so it commutes with $g^*$;
	\item a cup product with constants, followed by $\mathrm{holim}_n$.
	\end{itemize}
\end{itemize}
Every map in these composites commutes with $g^*$. The second sentence holds because the map of \cite[Prop.~3.4~(iii)]{BeilinsonPdR} is the composite
$R\Gamma(X,\Omega^\bullet_X)\to R\Gamma(Y_\bullet,\Omega^\bullet_{Y_\bullet})\xleftarrow{\sim}R\Gamma(\bar Y_\bullet,\Omega^\bullet_{(Y_\bullet,\bar Y_\bullet)})$
for an $h$-hypercovering by nc-pairs (p.~13).
For smooth projective $X$ one may use the constant hypercovering by the nc-pair $(X,X)$. The map of
\cite[Prop.~3.4~(iii)]{BeilinsonPdR} is then the canonical map from the presheaf value $R\Gamma(X,\Omega^\bullet_X)$ to its
$h$-sheafification; the hypercovering is irrelevant, since the quasi-isomorphism is canonical (proof, p.~13). A morphism $g\colon X'\to X$ of
smooth projective varieties is a morphism of nc-pairs $(X',X')\to(X,X)$. So the pull-backs correspond. Only this case is used below.
(The definition of $\mathcal A_\dR$ itself uses the base property of nc-pairs in the geometric $\Kb$-setting, which \cite[2.5, p.~10]{BeilinsonPdR}
leaves to the reader; it is written in \cref{p8:cohB:lem:base}.)
\end{proof}

\begin{remark}[The twist]\label{p8:crB:rem:twist}
\cite[2.5, p.~31]{BeilinsonCrys} states without proof that the twists $\tau_{B^+_{\rm crys}}$, $\tau_{\Kb}$ ``commute with the passage to
$h$-sheafification and $R\Gamma$''; this is what makes the source of (2.5.1) the twist of $R\Gamma_\HK(X)$, naturally in $X$, and it is used wherever
(2.5.1) is used below (\cref{p8:crB:lem:nat}, \cref{p8:crB:prop:hecke}, \cref{p8:crB:def:kappa}).
This is \ref{p8:cohB:M7} of \cref{p8:cohB:sec}, written out here.
Let $A_\Q$ be $B^+_{\rm crys}$ or $\Kb$. The twist is by an $A_\Q$-torsor $\tau_{A_\Q}$ (\cite[end of 1.15, p.~23]{BeilinsonCrys}: the
push-out of a $(1+J)^\times$-torsor; for $\Kb$ through the colimit (1.18.6), p.~28); being a torsor, it has an element $\tau_0$, which we fix. By \cite[Rem.~(i) in 1.15, p.~24]{BeilinsonCrys},
$A^\tau_\Q=A_\Q[a]$ with $a=a(\tau_0)$ and $N_\tau=d/da$. For a complex $V$ of $K_0^{\rm nr}$-modules with a locally nilpotent $N_V$, an element
$\sum_iv_ia^i$ of $V\otimes A^\tau_\Q$ is killed by $N=N_V\otimes1+1\otimes N_\tau$ if and only if $v_{i+1}=-N_Vv_i/(i+1)$ for all $i$; so
evaluation at $a=0$ is an isomorphism $(V\otimes A^\tau_\Q)^{N=0}\xrightarrow{\sim}V\otimes A_\Q$, with inverse $v\mapsto\sum_i(-a)^iN_V^iv/i!$, natural in
$V$ for maps commuting with $N$ (it is $A_\Q$-linear, not $\varphi$-compatible; only linear statements are drawn from it below).
So, after the choice of $\tau_0$, the twist is $-\otimes_{K_0^{\rm nr}}A_\Q$, on presheaves and on sheaves alike, and $A_\Q$ is a direct sum of copies of
$K_0^{\rm nr}$. $h$-sheafification commutes with direct sums, being a left adjoint
(the universal property of the associated sheaf: \cite[Tag~00WH,
Prop.~7.10.12]{Stacks} for sheaves of sets on a site; on the category $\mathrm{Var}^{ss}_{\Kb}$ of pairs, where $\mathcal A_\HK$ is
sheafified, and for sheaves of abelian groups this is \ref{p8:cohB:M6}).
$R\Gamma(X_h,-)$ commutes with direct sums of families of complexes of sheaves of $K_0^{\rm nr}$-modules on $\mathrm{Var}_{\Kb h}$
that vanish below a common degree.
The finite families $\{Y_\alpha\to X\}$ with $\coprod Y_\alpha\to X$ a universal topological epimorphism contain the isomorphisms and are
stable under composition and base change (the fibre products in $\mathrm{Var}_{\Kb}$ are the reduced fibre products, which have the same
underlying spaces; \cite[2.4 and footnote~8, p.~9]{BeilinsonPdR}, where this pretopology defines the $h$-topology); on a small full
subcategory containing an object of each isomorphism class they form a site in the sense of \cite[Tag~00VH, Definition~7.6.2]{Stacks}.
With $\mathcal B$ all objects and $\mathrm{Cov}$ all these coverings, the coverings are finite and all fibre products lie in $\mathcal B$,
so \cite[Tag~0739, Lemma~21.16.1]{Stacks} gives $H^q(X_h,\bigoplus_bF_b)=\bigoplus_bH^q(X_h,F_b)$ for abelian sheaves $F_b$ and all $q$
(a direct sum is the filtered colimit of its finite partial sums). For sheaves of $K_0^{\rm nr}$-modules the cohomology is that of the
underlying abelian sheaves: the forgetful functor has the exact left adjoint $K_0^{\rm nr}\otimes_\Z-$, so it preserves injectives.
For such a direct sum $C$ (it vanishes below the common degree), $H^n(X_h,C)=H^n(X_h,\sigma_{\le n+1}C)$, the hypercohomology of $\sigma_{\ge n+2}C$ vanishing in degrees
$\le n+1$; $\sigma_{\le n+1}C$ is bounded, and induction on its length, with the triangles of the stupid truncations and the five lemma,
gives the assertion for $C$, as $\sigma$ commutes with direct sums. ($\mathcal A_\HK$, built on $\mathrm{Var}^{ss}_{\Kb}$, is transported
to $\mathrm{Var}_{\Kb h}$ by the equivalence of \cite[2.1, Prop.~(iii)]{BeilinsonPdR}, which preserves direct sums.)
That $\mathcal A_\HK$ may be taken bounded below: for an ss-pair $(V,\overline V)$, $\iota_\dR$ identifies $R\Gamma_\HK(V,\overline V)^\tau_{\Kb}$,
that is $R\Gamma_\HK(V,\overline V)\otimes_{K_0^{\rm nr}}\Kb$ by the evaluation above, with $R\Gamma_\dR(V_{\Kb},\overline V_{\Kb})$
\cite[2.5, p.~31]{BeilinsonCrys}, which is $R\Gamma(\overline V_{\Kb},\Omega^\cdot_{(V_{\Kb},\overline V_{\Kb})})$ \cite[3.4, p.~13]{BeilinsonPdR}; \cite[(1.18.6), p.~28]{BeilinsonCrys},
the hypercohomology of a complex in degrees $\ge0$. As $\Kb$ is faithfully flat over the field $K_0^{\rm nr}$, the cohomology presheaves of
$(V,\overline V)\mapsto R\Gamma_\HK(V,\overline V)$ vanish in negative degrees, hence so do the cohomology sheaves of $\mathcal A_\HK$
(sheafification is exact, \ref{p8:cohB:M6}), and $\mathcal A_\HK$ is quasi-isomorphic to its canonical truncation $\tau_{\ge0}\mathcal A_\HK$,
which is bounded below; $\tau_{\ge0}$ commutes with direct sums.
Hence, after the choice of $\tau_0$, $R\Gamma(X_h,\mathcal A_\HK^\tau)\cong R\Gamma(X_h,\mathcal A_\HK)\otimes_{K_0^{\rm nr}}A_\Q$ and
$H^n(X_h,\mathcal A^\tau_\HK)\cong H^n_\HK(X)\otimes_{K_0^{\rm nr}}A_\Q$, naturally in $X$ (the restriction maps commute with the evaluation
isomorphism, which is a map of sheaves). This is the form of the statement of \cite[2.5]{BeilinsonCrys} used in \cref{p8:crB:prop:hecke},
which works with cohomology groups and with classes $x\otimes1$, $Nx=0$.
\end{remark}

\subsection{The Hecke operators through pull-backs only}\label{p8:crB:sec:hecke}

\begin{proposition}[\GeometryTag{HOD}\enspace Hecke operators on $H_\crr(Z_0)$ and on $H_\dR$]\label{p8:crB:prop:hecke}
Let $T_D(j)=\Dcris(T(w,j))$ and $T^0(j)=\jmath^{-1}T_D(j)\jmath$ on $H^i_\crr(Z_0)$. Write $H_\HK(Y)=H^i_\HK(Y_{\Kb})$ and use $h_Z$ and
\cite[Prop.~2.6]{BeilinsonCrys} to view $H^i_\crr(Z_0)\subset H_\HK(Z)=H^i_\crr(Z_0)\otimes_{K_0}K_0^{\rm nr}$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\pi^*\colon H_\HK(Z)\to H_\HK(W)$ is injective, and $\pi^*\circ T^0(j)=\sum_{r_U=j}u_U^*$ on $H^i_\crr(Z_0)$, with Beilinson's pull-backs.
\item Let $\kappa^B\colon H^i_\crr(Z_0)\otimes_{K_0}K\to H^i_\dR(Z_K/K)$ be the restriction of $\iota_\dR$ to the $K$-structure (\cref{p8:crB:def:kappa}).
Then $T_\dR(j):=\kappa^B(T^0(j)\otimes1)(\kappa^B)^{-1}$ satisfies $T_\dR(j)=|\Delta|^{-1}\sum_{r_U=j}\pi_*u_U^*$ on $H^i_\dR(Z_K/K)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) \emph{Injectivity.} For $X=Z_{\Kb}$ the twist is trivial ($N=0$), so $\rho_\HK$ is \eqref{p8:crB:eq:Ccrys} with source $H_\HK(Z)\otimes_{K_0^{\rm nr}}\Bcr$.
For $X=W_{\Kb}$ it is $H_\HK(W)^\tau_{\Bcr}\xrightarrow{\sim}\VV^i(W)\otimes\Bcr$. By \cref{p8:crB:lem:nat},
$\rho_W\circ(\pi^*)^\tau=(\pi^*\otimes1)\circ\rho_Z$, where $(\pi^*)^\tau$ is the twisted map. On $H_\HK(Z)\otimes1$ it is
$x\otimes1\mapsto\pi^*x\otimes1\in H_\HK(W)\otimes_{K_0^{\rm nr}}\Bcr^\tau$, since the twist is $(\,\cdot\otimes A^\tau)^{N=0}$, a subfunctor of $\cdot\otimes A^\tau$.
$\pi^*$ is injective on $\VV^i$ (\cref{p8:coh:prop:descent}), and $\Bcr$ is a $\Q_\ell$-vector space, so $\pi^*\otimes1$ is injective.
As $K_0^{\rm nr}\to\Bcr^\tau$ is an injection of a field into a ring, $V\to V\otimes_{K_0^{\rm nr}}\Bcr^\tau$ is injective for every
$K_0^{\rm nr}$-space $V$. Now let $\pi^*x=0$: then $(\pi^*)^\tau(x\otimes1)=\pi^*x\otimes1=0$, so $(\pi^*\otimes1)\rho_Z(x\otimes1)=\rho_W((\pi^*)^\tau(x\otimes1))=0$,
so $\rho_Z(x\otimes1)=0$ ($\pi^*\otimes1$ injective), so $x\otimes1=0$ ($\rho_Z$ bijective), so $x=0$. Only the relation part of (a) is used later, and it needs
only the injectivity of $V\to V\otimes_{K_0^{\rm nr}}\Bcr^\tau$.

\emph{The relation.} Let $x\in H^i_\crr(Z_0)$ and $d=\rho_Z(x\otimes1)$. It lies in $\Dcris(\VV^i(Z))$ and equals $\jmath(x)$ (by construction of $\jmath$).
By \ref{p8:cr:H3}, $(\pi^*\otimes1)(T(w,j)\otimes1)(d)=\sum_{r_U=j}(u_U^*\otimes1)(d)$. Apply $\rho_W^{-1}$ and \cref{p8:crB:lem:nat} to $\pi$ and to each
$u_U$:
\[
(\pi^*)^\tau\big(\rho_Z^{-1}(T(w,j)\otimes1)d\big)=\sum_{r_U=j}(u_U^*)^\tau(x\otimes1)=\Big(\sum_{r_U=j}u_U^*x\Big)\otimes1 .
\]
Now $(T(w,j)\otimes1)d=T_D(j)\jmath(x)=\jmath(T^0(j)x)$, so $\rho_Z^{-1}$ of it is $T^0(j)x\otimes1$ and the left side is $\pi^*T^0(j)x\otimes1$. The
injectivity just used gives $\pi^*T^0(j)x=\sum_{r_U=j}u_U^*x$.

(b) Apply $\iota_\dR$ in the same way. \Cref{p8:crB:lem:nat} gives $\iota_{W}\circ(g^*)^\tau=g^*_\dR\circ\iota_Z$ for $g=\pi,u_U$. On elements
$x\otimes1$ with $x\in H^i_\crr(Z_0)$, (a) then gives $\pi^*_\dR\iota_Z(T^0(j)x\otimes1)=\sum_{r_U=j}u^*_{U,\dR}\iota_Z(x\otimes1)$ in $H^i_\dR(W_{\Kb})$. The
elements $\iota_Z(x\otimes1)$ span $H^i_\dR(Z_{\Kb})$ over $\Kb$. By \cref{p8:crB:def:kappa}, $\iota_Z(x\otimes 1)=\kappa^B(x\otimes1)\otimes1$ under
$H_\dR(Z_{\Kb})=H_\dR(Z_K/K)\otimes_K\Kb$, and the pull-backs are the algebraic ones (\cref{p8:crB:lem:nat}). Hence
$\pi^*T_\dR(j)=\sum_{r_U=j}u_U^*$ on $H^i_\dR(Z_K/K)$, all maps being defined over $K$. Finally $\pi_*\pi^*=|\Delta|$ on $H^*_\dR(Z_K/K)$ (Step~4 of
\S\ref{p8:cr:sec}), so applying $\pi_*$ gives (b).
\end{proof}

\begin{definition}[The $K$-structure]\label{p8:crB:def:kappa}
$\kappa^B$ is the composite of $h_Z\otimes K$ \eqref{p8:crB:eq:HKcris} with the map
$\iota_\dR\colon H^\tau_K=H\otimes_{K_0}K\to R\Gamma(\cZ,\Omega^\bullet_{(\cZ,M)/(\cO_K,L)})\otimes\Q=R\Gamma_\dR(Z_K/K)$ of
\cite[(1.16.3) and Example in 1.16, p.~25]{BeilinsonCrys}. Here $\Omega^\bullet_{(\cZ,M)/(\cO_K,L)}=\Omega^\bullet_{\cZ/\cO_K}$ because $M$ is
pulled back from the base. Indeed, in the log differentials of \cite[3.1, p.~11]{BeilinsonPdR} every local section of $M$ is $v\cdot m$, with $v$ a unit
and $m$ from the base; $d\log m=0$, and $d\log v=v^{-1}dv$. With $N=0$ the twist is trivial and no choice of uniformiser enters. By definition
\cite[(1.18.6), p.~28]{BeilinsonCrys}, the $\Kb$-level map $\iota_\dR$ for $(Z_{\Kb},\cZ_{\cO_{\Kb}})$ is the colimit of these maps over finite extensions.
Let $(V_Z,\bar V_Z)$ be the semistable $\Kb$-pair attached to $(Z_K,\cZ)$ componentwise, \cite[2.2~(c), p.~9]{BeilinsonPdR}: the disjoint sum of the pairs
$(Z_K,\cZ)_\alpha$ over the $\Kb$-points $\alpha$ of $K_U=\Gamma(Z_K,\mathcal O)$, the image of $(Z_K,\cZ)$ under the left arrow of (2.2.2), p.~9. Its open
part is $V_Z=\bigsqcup_\alpha Z_K\otimes_{K_U,\alpha}\Kb=Z_K\otimes_K\Kb$, as $K_U\otimes_K\Kb=\prod_\alpha\Kb$, and the evident map $(V_Z,\bar V_Z)\to(Z_{\Kb},\cZ_{\cO_{\Kb}})$
is the identity on open parts; so the constant simplicial object $(V_Z,\bar V_Z)$ is an $h$-hypercovering of $(Z_{\Kb},\cZ_{\cO_{\Kb}})$ by ss-pairs. Hence the
maps (2.6.1) of \cite[2.6]{BeilinsonCrys} can be computed with this constant
hypercovering, and they are the canonical maps from a presheaf to its $h$-sheafification. So $\iota_Z$ of (2.5.1) restricts to $\kappa^B\otimes\Kb$, as used in
(b) above.
\end{definition}

\begin{remark}[Push-forwards and traces]\label{p8:crB:rem:trace}
Beilinson's $h$-sheaf theories carry no push-forward or trace: the only Gysin maps in \cite{BeilinsonCrys,BeilinsonPdR} are for codimension-one closed
embeddings (\cite[Thm.~3.2, proof (b), pp.~33--34]{BeilinsonCrys}; \cite[proof of Thm.~3.6 (b), p.~15]{BeilinsonPdR}). None is needed. The formal proof's formalism defines
the Hecke operators by $\pi^*T=\sum u^*$. \Cref{p8:crB:prop:hecke} uses only this, Beilinson's pull-backs and injectivity.
The trace $\pi_*$ enters only on algebraic de Rham cohomology of the smooth projective $Z_K$, $W_K$, where it is classical
(\cite[Tag~0FWC]{Stacks}, as in Step~4 of \S\ref{p8:cr:sec}).
\end{remark}

\subsection{Why the special-fibre relation cannot be taken inside Beilinson's theory}\label{p8:crB:sec:noBO}

\begin{remark}[Avoiding Berthelot--Ogus: what is missing]\label{p8:crB:rem:noBO}
The natural attempt avoids cycles. It shows $\sum_Um_Uu_U^*\circ\varphi^{f(n-r_U)}=0$ on $H_\HK(Z)\to H_\HK(W)$ directly, then argues as in
\cref{p8:crB:prop:hecke}(a). Choose an alteration by a semistable pair $(V,\bar V)\to(W_{\Kb},\cW^\flat_{\cO_{\Kb}})$ (de Jong, as quoted in
\cite[Thm.~2.3, p.~9]{BeilinsonPdR}; $\cW^\flat$ is the flat closure of Step~1 of \S\ref{p8:cr:sec}). The legs then extend to maps of log schemes
$g_U\colon(\bar V,M_{\bar V})\to(\cZ,M)$, and $H_\HK(W)\to H_\HK(V)$ is injective. (Proof of injectivity: $\iota_\dR$ is natural, and the de Rham
pull-back along a generically finite surjective map of smooth projective varieties is injective because $a_*a^*=\deg a$.) By
\cite[Prop.~2.5~(i), Rem.~(i) in 1.16]{BeilinsonCrys}, $H_\HK(V)$ is the log-crystalline (Hyodo--Kato) cohomology of the special fibre
$(\bar V_s,M_{\bar V})$ over the log point. The input I5 \eqref{p8:cr:eq:I5} gives, at the generic point of each irreducible component $C$ of $\bar V_s$,
a relation $\sum_Um_U[F^{n-r_U}\circ g_U|_C]=0$ in $\Z[\mathrm{Hom}(C,Z_0)]$ (argument of \cref{p8:cr:lem:cycles}). But the grouping of the $U$ into
classes of equal maps depends on $C$. Components in the ordinary and in the supersingular locus give different partitions.

So what route~(1) needs is: \emph{a relation that holds component by component on $\bar V_s$ also holds for the pull-backs into
$H_\HK(\bar V_s,M_{\bar V})$.} The pull-backs factor through the crystalline theory of the normal-crossings scheme $\bar V_s$ with trivial log structure,
via $(\bar V_s,M_{\bar V})\to(\bar V_s,\mathrm{triv})\times(\text{log point})$. So it would suffice to have a $p$-adic cohomology of proper $k$-varieties
with Frobenius, descent for the closed covering of $\bar V_s$ by its components (or proper descent), and a natural map to Hyodo--Kato cohomology through
which the $g_U^*$ factor. Candidates are rigid cohomology with proper descent and its comparison with Hyodo--Kato cohomology, or a weight spectral
sequence. None is in a held source, and none is in \cite{BeilinsonCrys}, whose $h$-topology lives on the generic fibre. The alternative of putting
the Hecke cycles on $Z\times Z$, which has good reduction, needs a specialisation theorem for cycle classes in Beilinson's theory. That is the analogue of
\cite[Thm.~B.3.1]{GilletMessing1987} and is not in the sources (the only cycle-class statements are first Chern classes and codimension-one Gysin maps,
\cite[Thm.~3.2, proof (a)--(b)]{BeilinsonCrys}; Chern classes of vector bundles for $\rho_\dR$, \cite[Rem.\ after Thm.~3.6, p.~16]{BeilinsonPdR}).
\emph{Conclusion:} Berthelot--Ogus and Gillet--Messing stay. Beilinson's maps are used for the Hecke side (\cref{p8:crB:prop:hecke}) and must then be
identified with Berthelot--Ogus on $Z$ (\S\ref{p8:crB:sec:bridge}).
\end{remark}

\subsection{The bridge: Beilinson's good-reduction map is Berthelot--Ogus's}\label{p8:crB:sec:bridge}

Fix $n\ge1$ with $\ell^n\ge e$. Let $S=\Spec\cO_K$ with log structure $L$, $S_1=\Spec\cO_K/\ell$ with the restriction $L_1$, $S_{01}=\Spec k\xrightarrow{i}S_1$
with $L_{01}=i^*L_1$, and $\phi$ the absolute Frobenius of the log scheme $(S_1,L_1)$ ($\ell$-th power on functions and on the monoid). Following
\cite[3.3~(iii)]{BeilinsonCrys} and \cite[2.4, proof]{BerthelotOgus1983}, put
\[
X:=\cZ_1=\cZ\otimes\cO_K/\ell,\qquad \bar X_0:=Z_0\times_kS_1
\]
(through $k\subset\cO_K/\ell$, the Teichmüller section), both with the log structure pulled back from $(S_1,L_1)$; they are strict and smooth over
$(S_1,L_1)$. Let $\mathcal F=Rf_{X,\rm crys*}\mathcal O$ and $\mathcal G=Rf_{\bar X_0,\rm crys*}\mathcal O$ be the perfect $F$-crystals on the absolute log crystalline site
of $(S_1,L_1)$ \cite[1.11, 1.12, 1.14]{BeilinsonCrys}, with Frobenius structures $\Phi_{\mathcal F}\colon L\phi^*\mathcal F\to\mathcal F$, $\Phi_{\mathcal G}$. They are
nondegenerate \cite[Thm.~1.14, p.~20]{BeilinsonCrys} (proof printed), i.e.\ $\Phi\otimes\Q$ is an isomorphism.

\begin{lemma}[\GeometryTag{HOD}\enspace Frobenius factors through the reduction]\label{p8:crB:lem:psi}
There is a morphism of log schemes $\psi\colon(S_1,L_1)\to(S_{01},L_{01})$ with $i\circ\psi=\phi^n$. On rings it is $\psi^\sharp(\bar a)=\tilde a^{\ell^n}\bmod\ell$.
\end{lemma}
\begin{proof}
This is the case $Y=S_1$ of \cite[proof of Thm.~1.15~(iii)(b), p.~23]{BeilinsonCrys}, which asserts it without detail; here is the verification. For
lifts $\tilde a,\tilde a+b$ ($b\in\mathfrak m_K$) one has $(\tilde a+b)^{\ell^n}\equiv\tilde a^{\ell^n}$ modulo $\ell\cO_K+\mathfrak m_K^{\ell^n}=\ell\cO_K$, as
$\ell^n\ge e$. So $\psi^\sharp$ is well defined, and $\psi^\sharp\circ i^\sharp=\Fr^n$ on $\cO_K/\ell$. On log structures, both $L_1$ and $L_{01}$ are associated with
the prelog structure $\cO_K\smallsetminus\{0\}\to\cO_K/\ell$, resp.\ ${}\to k$. The monoid map $x\mapsto x^{\ell^n}$ is compatible with $\psi^\sharp$: for
non-units $x$, $x^{\ell^n}\in\mathfrak m_K^{\ell^n}\subseteq\ell\cO_K$ maps to $0=\psi^\sharp(0)$. Composed with $i$, it is the $\ell^n$-th power on $L_1$,
i.e.\ $\phi^n$.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace Frobenius rigidity]\label{p8:crB:prop:rigid}
Let $\Theta\colon\mathcal G\otimes\Q\to\mathcal F\otimes\Q$ be the composite of the following isomorphisms of $F$-crystals:
\begin{itemize}
\item $\mathcal G\otimes\Q\cong\varepsilon_{\pi_1}(R\Gamma_{\rm crys}(Z_0/W)\otimes\Q,\varphi,0)$, by base change (1.11.1) along the morphism of log schemes
$r\colon(S_1,L_1)\to(\Spec k,\mathrm{triv})$ (Teichm\"uller section on rings; $\mathcal O^\times\subset L_1$ on log structures), and since for $N=0$ the twist is
trivial, so that $\varepsilon_{\pi_1}(V,\varphi,0)$ is the constant $F$-crystal $V\otimes\mathcal O$ \cite[proof of Thm.~1.15~(i), p.~22]{BeilinsonCrys};
$r$ commutes with Frobenius ($[a]^\ell=[a^\ell]$);
\item $\varepsilon_{\pi_1}(h_Z)$;
\item the defining isomorphism $\varepsilon_{\pi_1}(H)\cong\mathcal F\otimes\Q$ \cite[(1.16.1)]{BeilinsonCrys}.
\end{itemize}
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Li^*\Theta$ is the composite of the base-change isomorphisms $Li^*\mathcal G\cong Rf_{Z_0\times S_{01}*}\mathcal O\cong Li^*\mathcal F$ (both
(1.11.1); note $\bar X_0\times_{S_1}S_{01}=Z_0\times_kS_{01}=X\times_{S_1}S_{01}$).
\item For every object $T$ of the site, with $X^{(n)}:=X\times_{S_1,\phi^n}S_1=Z_0\times_{k,\psi}S_1=\bar X_0\times_{S_1,\phi^n}S_1$,
\begin{equation}\label{p8:crB:eq:rigid}
\Theta_T=F^{n*}_{X/S_1}\circ\big(F^{n*}_{\bar X_0/S_1}\big)^{-1}\colon\ \mathcal G(T)\otimes\Q\to\mathcal F(T)\otimes\Q .
\end{equation}
Here $F^n_{Y/S_1}\colon Y\to Y^{(n)}$ is the relative Frobenius, $F^{n*}$ its pull-back on log-crystalline cohomology over $T$ (an isomorphism
$\otimes\Q$ by nondegeneracy), and $\mathcal G(T)$, $\mathcal F(T)$ are the log-crystalline cohomologies of $\bar X_0$, $X$ over $T$
\cite[proof of Thm.~1.16~(i), p.~25]{BeilinsonCrys}.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By definition (\S\ref{p8:crB:sec:setting}), $h_Z$ is $\varepsilon_{\pi_{01}}^{-1}$ of the composite
$\varepsilon_{\pi_{01}}(R\Gamma_{\rm crys}(Z_0)\otimes\Q)\cong Rf_{0*}\mathcal O\cong Li^*\mathcal F\otimes\Q=Li^*\varepsilon_{\pi_1}(H)=\varepsilon_{\pi_{01}}(H)$, with
$\varepsilon_{\pi_{01}}=Li^*\varepsilon_{\pi_1}$ \cite[Thm.~1.15~(ii)]{BeilinsonCrys}. Apply $Li^*$ to the three factors of $\Theta$; the factors cancel up to
the two base-change isomorphisms.

(b) $\Theta$ is a morphism of $F$-crystals. Its factors are $\varepsilon_{\pi_1}$ of morphisms of $\varphi$-modules (\cite[Thm.~1.15~(i)]{BeilinsonCrys}: $\varepsilon$ is
a functor to $F$-crystals) and base-change isomorphisms, which respect Frobenius
(recorded dependency \ref{p8:cohB:M8} of \cref{p8:cohB:rem:ledger}). Hence
$\Theta\circ\Phi_{\mathcal G}=\Phi_{\mathcal F}\circ L\phi^*\Theta$. Since $\Phi_{\mathcal G}\otimes\Q$ is invertible, iterating gives
\[
\Theta=\Phi^{(n)}_{\mathcal F}\circ L\phi^{n*}\Theta\circ\big(\Phi^{(n)}_{\mathcal G}\big)^{-1},\qquad \Phi^{(n)}:=\Phi\circ L\phi^*\Phi\circ\dots\circ L\phi^{(n-1)*}\Phi .
\]
By \cref{p8:crB:lem:psi}, $L\phi^{n*}=L\psi^*Li^*$. By (a), $L\phi^{n*}\Theta$ is $L\psi^*$ of the composite of base-change isomorphisms. The base-change
maps (1.11.1) are pull-back maps for morphisms of data, so they are compatible with composition of such morphisms. Hence $L\phi^{n*}\Theta$ is the composite
of the base-change isomorphisms $L\phi^{n*}\mathcal G\cong Rf_{X^{(n)}*}\mathcal O\cong L\phi^{n*}\mathcal F$: the identity of $Rf_{X^{(n)}*}\mathcal O$. The
three descriptions of $X^{(n)}$ agree as log schemes over $(S_1,L_1)$ because $i\psi=\phi^n$ and $r\circ i=\mathrm{id}$, where $r\colon S_1\to\Spec k$ is the
structure map defining $\bar X_0$. Finally, for $Y=X$ or $\bar X_0$, $\Phi^{(n)}$ composed with the base change $L\phi^{n*}Rf_{Y*}\mathcal O\cong Rf_{Y^{(n)}*}\mathcal O$
is the pull-back along $F^n_{Y/S_1}$. Reason: the Frobenius structure of $Rf_{Y*}\mathcal O$ is induced by the absolute Frobenius of $Y$ \cite[1.14]{BeilinsonCrys},
the iterate $\phi^n_Y$ factors as $Y\xrightarrow{F^n_{Y/S_1}}Y^{(n)}\xrightarrow{\rm pr}Y$ over $\phi^n$, and the pull-back along a composite of morphisms of data
is the composite of the pull-backs. Evaluating at $T$ gives \eqref{p8:crB:eq:rigid}.
\end{proof}

\noindent\emph{Remark on the proof.} The isomorphism $\varepsilon_{\pi_1}(H)\cong\mathcal F\otimes\Q$ of \cite[(1.16.1)]{BeilinsonCrys} uses
\cite[Thm.~1.15~(iii)]{BeilinsonCrys} for the non-reduced $S_1$.
(It defines $H$ as $\varepsilon_{\pi_1}^{-1}$ of $\mathcal F\otimes\Q$, which needs $\mathcal F\otimes\Q$ in the essential image of $\varepsilon_{\pi_1}$; the reduced case
$S_{01}$, used for $h_Z$, reduces at once to part~(a) of that proof.)
Its proof (p.~23) uses that $Li^*$ is an equivalence on nondegenerate perfect
$F$-crystals $\otimes\Q$, by Remark~(i) of 1.14 (p.~19), which is stated without proof. That remark is immediate.
For a Frobenius $\mathcal O$-module $(\mathcal E,\varphi_{\mathcal E})$, the adjoint $\varphi^l_{\mathcal E}\colon\phi^*_{\rm crys}\mathcal E\to\mathcal E$ of $\varphi_{\mathcal E}$ is
a morphism of Frobenius modules, since $\phi^*_{\rm crys}\mathcal E$ carries the Frobenius structure $\phi^*_{\rm crys}\varphi^l_{\mathcal E}$ (in adjoint form) and the
compatibility reads $\varphi^l_{\mathcal E}\circ\phi^*_{\rm crys}\varphi^l_{\mathcal E}=\varphi^l_{\mathcal E}\circ\phi^*_{\rm crys}\varphi^l_{\mathcal E}$; it is
natural in $\mathcal E$ by the definition of morphisms of Frobenius modules (1.14). Applied to the resolutions that compute $L\phi^*_{\rm crys}$, it gives a
natural transformation $L\phi^*_{\rm crys}\to\mathrm{id}$ on $D_\varphi$, and this is the map whose being a quasi-isomorphism $\otimes\Q$ is the definition of
nondegeneracy (1.14). So $L\phi^*_{\rm crys}\cong\mathrm{id}$ on nondegenerate perfect $F$-crystals $\otimes\Q$, which is Remark~(i).
With $\psi$ of \cref{p8:crB:lem:psi}:
\begin{itemize}
\item $\psi$ commutes with the Frobenii. On rings, $\psi^\sharp(\bar a)^\ell=\tilde a^{\ell^{n+1}}=\psi^\sharp(\bar a^\ell)$ by the well-definedness
of $\psi^\sharp$; on monoids the $\ell$-th power commutes with every monoid map. So $L\psi^*$ acts on Frobenius modules \cite[1.14, p.~19]{BeilinsonCrys}
(the base is $\mathrm{Spf}\,\Z_\ell$, footnote~37, p.~24).
\item $\psi\circ i$ is the $n$-th Frobenius of $(S_{01},L_{01})$ (by the formulas of \cref{p8:crB:lem:psi}: $c\mapsto c^{\ell^n}$ on $k$, $x\mapsto x^{\ell^n}$
on the monoid).
\item By (T1) of \cref{p8:crB:lem:topos}, $L\psi^*Li^*=L\phi^{n*}$ and $Li^*L\psi^*=L(\psi i)^*$.
\end{itemize}
Both composites are therefore isomorphic to the identity on nondegenerate perfect $F$-crystals $\otimes\Q$ (Remark~(i), iterated $n$ times, on $S_1$ and
on $S_{01}$), and $Li^*$ is an equivalence, with quasi-inverse $L\psi^*$.
Part~(b) of \cref{p8:crB:prop:rigid} computes, from this, the isomorphism $\Theta$ explicitly. The three properties of pull-backs used in (b) are proved
in \cref{p8:crB:lem:topos}.

\begin{lemma}[\GeometryTag{HOD}\enspace Pull-backs of crystalline topoi]\label{p8:crB:lem:topos}
Let $h\colon(Z'',\dots)/S''^\sharp\to(Z',\dots)/S'^\sharp$ and $g\colon(Z',\dots)/S'^\sharp\to(Z,\dots)/S^\sharp$ be maps of data as in
\cite[1.5]{BeilinsonCrys}, and write $f_*$ for $f_{\rm crys*}$.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item $(gh)_*=g_*h_*$ on sheaves, $R(gh)_*=Rg_*Rh_*$, and (on bounded-above complexes, by uniqueness of adjoints) $L(gh)^*=Lh^*Lg^*$.
\item Let $f\colon(Y,N)\to(S_1,L_1)$ be as in \cref{p8:crB:prop:rigid}. Let $\phi_Y=\mathrm{pr}\circ F_{Y/S_1}$ be the factorisation of the absolute Frobenius
through the relative Frobenius $F_{Y/S_1}\colon Y\to Y^{(1)}:=Y\times_{S_1,\phi}S_1$. The Frobenius structure $L\phi^*Rf_*\mathcal O\to Rf_*\mathcal O$ is then
the composite of the base-change map $bc\colon L\phi^*Rf_*\mathcal O\to Rf^{(1)}_*\mathcal O$ of (1.11.1) and the pull-back $F_{Y/S_1}^*\colon
Rf^{(1)}_*\mathcal O\to Rf_*\mathcal O$ along the morphism of data $F_{Y/S_1}$ over $\mathrm{id}_{S_1}$.
\item For composable base changes $\theta=\theta_1\theta_2$, the base-change map for $\theta$ is $bc_{\theta_2}\circ L\theta_2^*(bc_{\theta_1})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(T1) By the formula of \cite[1.5, before the Corollary, p.~7]{BeilinsonCrys},
$g_*(h_*F)(U,T)=\Gamma\big(((U_{Z'})/T')_{\rm crys},h_*F\big)$. The restriction of $h_*F$ to the crystalline site of $U_{Z'}$ over $T'$ is the direct image
of $F$ restricted to the site of $U_{Z''}$ over $T'$; the formula refers only to objects over $T'$. Global sections of a direct image under a morphism of
topoi are the global sections of the source, since $\Gamma(h_*F)=\mathrm{Hom}(1,h_*F)=\mathrm{Hom}(h^*1,F)$ and $h^*1=1$; here $h^*$ commutes with finite
inverse limits by \cite[1.5, Corollary]{BeilinsonCrys}. So $g_*h_*F(U,T)=\Gamma(((U_{Z''})/T'')_{\rm crys},F)=(gh)_*F(U,T)$. Since $h^*$ is exact, $h_*$ preserves
injectives, which gives $R(gh)_*=Rg_*Rh_*$. The statement on left adjoints follows.
(T2) By \cite[1.14, p.~19]{BeilinsonCrys}, the Frobenius structure of $Rf_*\mathcal O_{Y/S}$ is induced by the endomorphism $\phi_Y$ of $(Y,N)/S^\sharp$ covering
$\phi$. Precisely, it is $Rf_*$ of the unit $\mathcal O\to R\phi_{Y*}\mathcal O$, composed with $Rf_*R\phi_{Y*}=R\phi_*Rf_*$ (by (T1), as $f\phi_Y=\phi f$), and
then adjoint. This is the map that the proof of Thm.~1.14 there computes as $(\Omega^\bullet,\phi_T^*)$ on p.~20. The unit of the composite
$\phi_Y=\mathrm{pr}\circ F_{Y/S_1}$ is the unit of $\mathrm{pr}$ followed by $R\mathrm{pr}_*$ of the unit of $F_{Y/S_1}$ (units of composite adjunctions). By
(T1) applied to $f\circ\mathrm{pr}=\phi\circ f^{(1)}$ and $f^{(1)}\circ F_{Y/S_1}=f$, the map becomes
$Rf_*\mathcal O\to R\phi_*Rf^{(1)}_*\mathcal O\to R\phi_*Rf_*\mathcal O$. The adjoint of the first arrow is, by definition, the base-change map of (1.11.1) (the
pull-back map, constructed by adjunction as in \cite[7.7--7.8, pp.~7.11--7.12]{BerthelotOgusNotes}). The second arrow is $R\phi_*$ of $F^*_{Y/S_1}$.
(T3) Base-change maps are adjoints of $Rf_*$ applied to units. By (T1), the unit for $\theta_{Z}=\theta_{1,Z}\theta_{2,Z}$ is the composite of the units, and
taking adjoints gives the stated factorisation.
\end{proof}

\subsubsection*{Berthelot's and Beilinson's crystalline cohomology, and the two de Rham comparisons}
Let $Y$ be a scheme smooth over $S_1$, with the log structure pulled back from $L_1$. Let $T_m=\Spec\cO_K/\ell^m$ with its canonical log structure and the
divided powers $\gamma$ of $\ell\cO_K$. Suppose $Y$ has a smooth lift $\tilde Y$ over $\cO_K$, and put $P=\tilde Y\otimes\cO_K/\ell^m$. The ideal $\ell\mathcal O_P$ of
$Y$ in $P$ carries the divided powers extending $\gamma$. So $(Y,P)$ is an object of the crystalline site of $Y/T_m$. It is pd-smooth
\cite[Rem.~(ii) in 1.4]{BeilinsonCrys}, and $D_{Y}(P)=P$. Write $\mathrm{Cris}_{\rm zar}$ for Berthelot's site (Zariski open $U$, no log structure), as used in
\cite{BerthelotOgusNotes} and \cite[\S2]{BerthelotOgus1983}. Write $\mathrm{Cris}_\et$ for the same with étale $U$.

\begin{lemma}[\GeometryTag{HOD}\enspace F-a: log versus non-log]\label{p8:crB:lem:Fa}
Forgetting the log structure is an equivalence from Beilinson's site $((Y,M_Y)/(T_m,L,\ell\cO,\gamma))^{\log}_{\rm crys}$ \cite[1.5]{BeilinsonCrys} to
$\mathrm{Cris}_\et(Y/T_m)$. It respects coverings and structure sheaves, it is natural in $Y$ for $S_1$-morphisms, and Beilinson's de Rham pd-algebras
$\Omega^\bullet_{(U,T)/S}$ \cite[1.7, p.~8]{BeilinsonCrys} become the classical pd de Rham algebras $\Omega^\bullet_{T/T_m}$.
\end{lemma}
\begin{proof}
For a classical object $U\hookrightarrow T$ over $T_m$, give $T$ the log structure pulled back from $T_m$. Its restriction to $U$ is the pull-back of $L$
along $U\to Y\to S_1\to T_m$, i.e.\ $M_Y|_U$. So $U\hookrightarrow T$ is an exact closed immersion of log schemes over $(T_m,L)$, and it is fine,
hence integral and quasi-coherent. Conversely, let $(U,T,M_T)$ be a log object. The structure map gives a map of log structures $g^*L\to M_T$, which is an
isomorphism on $U$ by exactness. For a nil-thickening, $M/\mathcal O^\times$ does not change \cite[footnote~10, p.~7]{BeilinsonCrys}. So $g^*L\to M_T$
induces an isomorphism on $M/\mathcal O^\times$ and is the identity on $\mathcal O^\times$. As both log structures are integral, it is bijective. Morphisms
correspond because compatibility with the log structures is automatic for pulled-back structures. Coverings in both sites are étale coverings of the $T$'s.
For the de Rham algebras: in log differentials, $d\log$ of a section coming from the base vanishes (\cite[3.1, p.~11]{BeilinsonPdR}: ``$d\log m=0$ if $m$
is in the image of $L$''). Every section of $M_T$ is $v\cdot g^*n$ with $v$ a unit, and $d\log v=v^{-1}dv$. So $\Omega_{(T,M_T)/(T_m,L)}=\Omega_{T/T_m}$,
and the pd relations of 1.7 are the classical ones.
\end{proof}

Let $\varepsilon\colon\mathrm{Cris}_\et(Y/T_m)^\sim\to\mathrm{Cris}_{\rm zar}(Y/T_m)^\sim$ be the morphism of topoi whose direct image is restriction to
Zariski objects. Let
\[
\chi_Y\colon R\Gamma(\mathrm{Cris}_{\rm zar}(Y/T_m),\mathcal O)\to R\Gamma(\mathrm{Cris}_\et(Y/T_m),\mathcal O)\overset{\rm F\text{-}a}{=}R\Gamma((Y/T_m)^{\log}_{\rm crys},\mathcal O)
\]
be the map induced by $\varepsilon$. Let $\alpha\colon Y_\et\to Y_{\rm zar}$ be the usual morphism of sites.

\begin{lemma}[\GeometryTag{HOD}\enspace F-b: naturality of $\chi$]\label{p8:crB:lem:Fb}
$\chi$ commutes with the pull-backs along every morphism of data, in particular along $S_1$-morphisms $Y'\to Y$ (such as $F^n_{Y/S_1}$). It also commutes
with the base-change maps of \cite[7.7--7.8]{BerthelotOgusNotes} and (1.11.1).
\end{lemma}
\begin{proof}
For a morphism of data $g$, $g_{*}$ on either site is given by the same formula: $\Gamma$ over the crystalline site of $U_{Y'}$
(\cite[1.5, p.~7]{BeilinsonCrys}, with trivial log structures). For Berthelot this is read on the page: $g_{\rm cris*}(G')(T)=\mathrm{Hom}(g^*(T),G')$
\cite[(5.8.2) with (5.7.1), pp.~5.8--5.9]{BerthelotOgusNotes}, where $g^*(U,T,\delta)$ is the sheaf of PD morphisms $(U',T',\delta')\to(U,T,\delta)$
compatible with $g$ (Def.~5.6, p.~5.6). By the Yoneda lemma, $\mathrm{Hom}(g^*(T),G')$ is the limit of $G'(T')$ over the category of objects of
$\mathrm{Cris}(X'/S')$ with a compatible PD morphism to $T$. That category is the crystalline site of $U_{X'}$ relative to the PD base $T$, so the limit is
$\Gamma((U_{X'}/T)_{\rm crys},G')$, Beilinson's formula. For a Zariski $U$, $\Gamma$ over $\mathrm{Cris}_{\rm zar}(U_{Y'}/T)$ of
$\varepsilon_*F$ equals $\Gamma$ over $\mathrm{Cris}_\et(U_{Y'}/T)$ of $F$, by the argument of (T1). So $\varepsilon_*g^\et_*=g^{\rm zar}_*\varepsilon_*$.
As $\varepsilon^*$ and $g^*$ are exact, the direct images preserve injectives, which gives the derived statement. Base-change maps are adjoints of units
(T3), so they are compatible too.
Berthelot--Ogus's base-changing arrow lives on the Zariski site of the base, $Lu^*Rf_{X/S*}E\to Rf'_{X'/S'*}E'$, and Beilinson's (1.11.1) on the
crystalline topos of the base. Evaluated at $T$, both are the $\mathcal O_T$-linear extension of the pull-back $R\Gamma_{\rm crys}(Z_0/W_m)\to
R\Gamma_{\rm crys}(\bar X_0/T_m)$ along the morphism of data. For Berthelot--Ogus this is the construction on \cite[p.~7.11]{BerthelotOgusNotes}: the unit
$E\to Rg_{{\rm cris}*}E'$, then $Rf_*$, then adjunction for $u$.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace F-c: the two de Rham comparisons agree]\label{p8:crB:prop:Fc}
Let $$c_{BO}\colon R\Gamma(\mathrm{Cris}_{\rm zar}(Y/T_m),\mathcal O)\xrightarrow{\sim}R\Gamma(Y_{\rm zar},\Omega^\bullet_{P/T_m})$$ be Berthelot's isomorphism
\cite[(7.1.2) for $i\colon Y\hookrightarrow P$, and (7.4)]{BerthelotOgusNotes}. Let $c_B\colon R\Gamma((Y/T_m)^{\log}_{\rm crys},\mathcal O)\xrightarrow{\sim}R\Gamma(Y_\et,\Omega^\bullet_{P/T_m})$
be Beilinson's (1.8.1) for $(Y,P)$ \cite[Thm.~1.8, p.~11]{BeilinsonCrys}. Then
\[
c_B\circ\chi_Y=\alpha^*\circ c_{BO}.
\]
\end{proposition}
\begin{proof}
On $\mathrm{Cris}_\et(Y/T_m)$, which equals Beilinson's site by \cref{p8:crB:lem:Fa}, consider four complexes of sheaves. For an object $(U,T)$, let
$D=D_U(T\times_{T_m}P)$, the product of $(U,T)$ and $(Y,P)$ in the site \cite[Prop.~1.5~(a)]{BeilinsonCrys}, with projections $p_T$, $p_P$.
\begin{itemize}
\item $\Omega^\bullet_{Y/S}$, Beilinson's crystalline de Rham complex, $(U,T)\mapsto\Gamma(T,\Omega^\bullet_{T/T_m})$ \cite[1.7]{BeilinsonCrys}.
\item $\mathcal O$.
\item $G^\bullet$, $(U,T)\mapsto\Gamma(D,\Omega^\bullet_{D/T_m})$, i.e.\ $\Omega^\bullet_{Y/S}((\cdot)\times(Y,P))$: the sheaf $\tilde F$ of
\cite[proof of Prop.~1.6, p.~8]{BeilinsonCrys} for $F=\Omega^\bullet_{Y/S}$.
\item $L^\bullet=L(\Omega^\bullet_{P})$, $(U,T)\mapsto\Gamma(D,\mathcal O_D\otimes_{\mathcal O_P}\Omega^\bullet_P)$ \cite[6.9--6.10.1, pp.~6.11--6.13]{BerthelotOgusNotes}.
By the proof of \cite[Thm.~6.12, p.~6.16]{BerthelotOgusNotes} (``$L(\Omega^\bullet_{Y/S})_T$ is just the de Rham complex of the PD polynomial algebra
$\mathcal O_T\langle\xi_1,\dots,\xi_n\rangle$, relative to $T$''), this is the relative pd de Rham complex $\Omega^\bullet_{D/T}$.
\end{itemize}
There are four maps of complexes:
\begin{itemize}
\item $\mathrm{proj}\colon\Omega^\bullet_{Y/S}\to\mathcal O$, a quasi-isomorphism after $Ru_*$ \cite[Thm.~1.8~(i)]{BeilinsonCrys};
\item $\mathrm{Poinc}\colon\mathcal O\to L^\bullet$, $f\mapsto p_T^*f$, a quasi-isomorphism on the Zariski site by \cite[Thm.~6.12, pp.~6.15--6.16]{BerthelotOgusNotes}. That proof gives more, and this is what we
use on the étale site. For every object $(U,T)$ with $T$ affine, admitting $h\colon T\to P$ and with coordinates $x_1,\dots,x_n$ on $P$, the value
$L(\Omega^\bullet_P)_T$ is the pd de Rham complex of $\mathcal O_T\langle\xi_1,\dots,\xi_n\rangle$ relative to $\mathcal O_T$. $\mathcal O_T\to L(\Omega^\bullet_P)_T$ is a
resolution: the proof is an induction on $n$ using $\mathcal O_T$-module tensor products, so it is a statement about $\Gamma(T,\cdot)$ of quasi-coherent
modules. As $L(\Omega^q_P)$ is a crystal (6.9--6.10), the same holds for every étale $T''\to T$. Every object of $\mathrm{Cris}_\et(Y/T_m)$ is covered by
such objects: $h$ exists Zariski-locally on $T$ by \cite[5.28, N.B., p.~5.27]{BerthelotOgusNotes}, and coordinates exist Zariski-locally on $P$. So the map
is a quasi-isomorphism of complexes of sheaves on the étale site too. M-et is not needed for this;
\item $\nu\colon\Omega^\bullet_{Y/S}\to G^\bullet$, pull-back along $p_T$;
\item $q\colon G^\bullet\to L^\bullet$, the quotient $\Omega^\bullet_{D/T_m}\to\Omega^\bullet_{D/T}$.
\end{itemize}

\emph{(i) $q\circ\nu=\mathrm{Poinc}\circ\mathrm{proj}$.} In degree $0$ both send $f\in\mathcal O_T$ to $p_T^*f$. In degree $\ge1$, $\nu(\omega)=p_T^*\omega$ lies
in the dg ideal generated by $p_T^*\Omega^1_T$, which $q$ kills, while $\mathrm{proj}$ is $0$.

\emph{(ii) Acyclicity and global sections.} By \cite[Prop.~1.6 and (1.6.1)]{BeilinsonCrys}, $Ru_*F\simeq C^\bullet F_{(Y,P)}$ naturally in $F$. Here
$C^aF_{(Y,P)}=F(P_a)$, with $P_a$ the $(a+1)$-fold self-product of $(Y,P)$. For $F=G^q$ and $F=L^q$, $F(P_a)=H(P_a\times P)$, where $H$ is a functor on
objects over $(Y,P)$: $H(T')=\Omega^q_{T'}$, resp.\ $\mathcal O_{T'}\otimes_{\mathcal O_P}\Omega^q_P$. The augmented simplicial object $P_\bullet\times P\to P$ over $P$
has an extra degeneracy given by the identity of the last factor. This is Beilinson's argument, \emph{loc.\ cit.}, p.~8: ``the augmentation admits an
inverse up to homotopy''. So $C^\bullet F_{(Y,P)}$ is homotopy equivalent to $H(P)[0]$, with $H(P)\to C^0$ the pull-back along the last projection $p_2$. Hence
$Ru_*G^q\simeq u_*G^q\cong\Omega^q_P$ and $Ru_*L^q\simeq u_*L^q\cong\Omega^q_P$, both through $p_2^*$. On the Zariski site the same holds by
\cite[(5.27), p.~5.27 and (6.10), pp.~6.12--6.13]{BerthelotOgusNotes}. There, $u_*L(E)=E$ through $p_P^*$ (proof of 6.10: ``take the map induced by
$a\otimes b\otimes x\mapsto abx$''), and $c_{BO}$ is $\lambda\circ Ru_*(\mathrm{Poinc})$ with $\lambda\colon Ru_*L^\bullet\simeq u_*L^\bullet=\Omega^\bullet_P$
\cite[proof of 7.1, p.~7.2]{BerthelotOgusNotes}. Under these identifications $u_*(q)=\mathrm{id}_{\Omega_P}$, since $q(p_2^*\omega)$ is the class of
$p_2^*\omega$ in $\Omega_{D/T}$, i.e.\ $1\otimes\omega$.

\emph{(iii) Evaluation.} Let $\mathrm{ev}_F\colon Ru_*F\to F_{(Y,P)}$ be the evaluation \cite[Rem.\ in 1.5, p.~6]{BeilinsonCrys}. It is natural in $F$, and by
definition $c_B\circ Ru_*(\mathrm{proj})=\mathrm{ev}_{\Omega}$ (\cite[(1.8.1)]{BeilinsonCrys}: (ii) of Thm.~1.8 composed with the inverse of (i)). For
$G$, under (ii), $\mathrm{ev}_G$ is the evaluation of global sections at $(Y,P)$, namely $p_2^*\colon\Omega_P\to\Omega_{P_1}$. With the diagonal
$\Delta\colon(Y,P)\to(Y,P_1)$ we get $\Delta^*\mathrm{ev}_G=\mathrm{id}$ on $\Omega_P$. Let $c'_{BO}:=\lambda\circ Ru_*(\mathrm{Poinc})$ on $\mathrm{Cris}_\et$.
Then, we derive
\begin{equation*}
	\begin{aligned}
c'_{BO}\circ Ru_*(\mathrm{proj})\overset{\rm(i)}=\lambda\, Ru_*(q)\,Ru_*(\nu)&\overset{\rm(ii)} =\Delta^*\mathrm{ev}_G\,Ru_*(\nu)\\
&=\Delta^*\nu_{(Y,P)}\,\mathrm{ev}_\Omega=\Delta^*p_1^*\,\mathrm{ev}_\Omega=\mathrm{ev}_\Omega=c_B\circ Ru_*(\mathrm{proj}).
	\end{aligned}
\end{equation*}
Here, $\nu_{(Y,P)}=p_1^*\colon\Omega_P\to\Omega_{P_1}$, and $\Delta^*$, $p_1^*$ are pull-backs of pd de Rham algebras along morphisms of the site, hence
chain maps. As $Ru_*(\mathrm{proj})$ is an isomorphism, $c'_{BO}=c_B$.

\emph{(iv) Zariski versus étale.} $\varepsilon$ carries the Zariski-site maps $\mathrm{Poinc}$ and $\lambda$ to the étale ones. They are the same maps of
sheaves, and $u_*L$ is the same $\Omega_P$ by (ii). So $c'_{BO}\circ\chi_Y=\alpha^*\circ c_{BO}$. With (iii), $c_B\circ\chi_Y=\alpha^*\circ c_{BO}$.

Finally, $c_{BO}$ is \cite[(7.4)]{BerthelotOgusNotes} as used in \cite[(2.4.4)]{BerthelotOgus1983}. Indeed, (7.4) is (5.17) followed by (7.1) for
$P\hookrightarrow P$, and the equivalence (5.17) sends $(Y,P)$ to $(P,P)$, $L$ to $L$ and $\mathrm{Poinc}$ to $\mathrm{Poinc}$ (both are defined through
$j_{\tilde P*}$, 6.10).
On Beilinson's side the same invariance step identifies (1.8.3) for $(\cZ_m,\cZ_m)$ with (1.8.1) for $(Y,P)$; this is written in the proof of
\cref{p8:crB:cor:bridge}.
\end{proof}

\begin{remark}[Former marks M-et and M-fun: closed]\label{p8:crB:rem:Fet}
\textbf{M-et.} Let $\mathcal F$ be a quasi-coherent module on a scheme $S$ (here $S=Y$, which has the same Zariski and étale sites as $P$, and
$\mathcal F=\Omega^q_{P/T_m}$). Then $H^q(S_{\rm Zar},\mathcal F)=H^q(S_\et,\mathcal F^a)$ \cite[Tag~03DW, Prop.~35.9.3]{Stacks} (proof printed). Apply it to
each affine open $U\subset S$ and use $H^q(U,\mathcal F)=0$ for $q>0$ \cite[Tag~01XB]{Stacks}. Since $R^q\alpha_*\mathcal F^a$ is the sheaf associated with
$U\mapsto H^q(U_\et,\mathcal F^a)$ \cite[Tag~072W]{Stacks}, we get $R^q\alpha_*\mathcal F^a=0$ for $q>0$, so $R\alpha_*\mathcal F^a=\mathcal F$. For the bounded
complex $\Omega^\bullet_P$ (differentials not $\mathcal O$-linear, but each term quasi-coherent) the stupid filtration and induction on its length give
$R\alpha_*(\Omega^\bullet_P)^a=\Omega^\bullet_P$. Hence $\alpha^*$ is an isomorphism, globally and in the sheaf form used for $\chi_{Z_0}$.
\textbf{M-fun.} Closed in the proof of \cref{p8:crB:lem:Fb}.
\end{remark}

\begin{corollary}[\GeometryTag{HOD}\enspace The bridge]\label{p8:crB:cor:bridge}
$\kappa^B=\tau\otimes K=\sigma_{\rm crys}^{-1}$ on $H^i_\crr(Z_0)\otimes_{K_0}K$ for every safe $w$ with residue characteristic $\ell$ (any
$e$, any $f$, $\ell=2$ included).
\end{corollary}
\begin{proof}
$\kappa^B=\iota_\dR\circ(h_Z\otimes K)$, and $\iota_\dR$ is the value at $T=(S,L)$ of the defining isomorphism $\varepsilon_{\pi_1}(H)\cong\mathcal F\otimes\Q$,
composed with $\mathcal F(T)=R\Gamma(\cZ,\Omega^\bullet_{\cZ/\cO_K})$ \cite[proof of Thm.~1.16~(ii) and Example, p.~25]{BeilinsonCrys}. Here (1.15.3) identifies
$\varepsilon_{\pi_1}(V)(T)=V\otimes_{K_0}K$ for $N=0$. So $\kappa^B=c_B\circ\Theta_T\circ b_B$, with:
\begin{itemize}
\item $b_B\colon H_\crr(Z_0)\otimes K\cong\mathcal G(T)\otimes\Q$, the identification (1.15.3) followed by the base-change map
along $r$, which is the
pull-back for the morphism of data $\bar X_0/T\to Z_0/W(k)$;
\item $c_B$ the de Rham comparison (1.8.3), in the limit over $m$.
Under the invariance equivalence $(\cZ_m/S_m)^{\log}_{\rm crys}\simeq(\cZ_1/S_m)^{\log}_{\rm crys}$, $(U,T)\mapsto(U\times_{\cZ_m}\cZ_1,T)$, the object
$(\cZ_m,\cZ_m)$ of (1.8.3) goes to $(Y,P)=(\cZ_1,\cZ_m)$. The evaluations (1.8.1) correspond, so $c_B$ is (1.8.1) for $(Y,P)$, as in
\cref{p8:crB:prop:Fc}.
\end{itemize}
By \cref{p8:crB:prop:rigid}(b), $\Theta_T=F^{n*}_{X/S_1}(F^{n*}_{\bar X_0/S_1})^{-1}$.

Berthelot--Ogus define $\sigma_{\rm crys}^{-1}=c_{BO}\circ\delta_{X,\bar X_0}\circ b_{BO}$ \cite[proof of Thm.~2.4, pp.~169--170]{BerthelotOgus1983}, with:
\begin{itemize}
\item $b_{BO}$ their base change (2.4.3), i.e.\ the base-changing arrow of \cite[7.7--7.8]{BerthelotOgusNotes} in the limit;
\item $c_{BO}$ the inverse of (2.4.4);
\item $\delta_{X,\bar X_0}=F^{n*}_{X/S}\circ p^{(n)*}(\mathrm{id})^*\circ(F^{n*}_{\bar X_0/S})^{-1}$, by (2.1)--(2.2) (the diagram after (2.1.5), p.~168, with $u=\mathrm{id}_{X_0}$).
Their $p^{(n)}$, with $F^n_S=j\circ p^{(n)}$, is our $\psi$, so $p^{(n)*}(\mathrm{id})=\mathrm{id}_{X^{(n)}}$.
\end{itemize}
The source of $\sigma_{\rm crys}^{-1}$ is Berthelot's $H_{\rm crys}(Z_0/W(k))$; the source of $b_B$ is Beilinson's absolute crystalline cohomology of $Z_0$ \cite[1.12]{BeilinsonCrys}, which is the one in $\jmath$, cf.\ \cref{p8:cohB:thm:I9}. They are identified by $\chi_{Z_0}$ (over $W_m(k)$, trivial log structures). $\chi_{Z_0}$ commutes with Frobenius (\cref{p8:crB:lem:Fb}, applied to the absolute Frobenius). It is an isomorphism: the proof of \cref{p8:crB:prop:Fc} is local on $Z_0$, and smooth lifts over $W_m(k)$ exist on affine opens. So it gives $c_B\circ\chi=\alpha^*\circ c_{BO}$ as maps $Ru^{\rm zar}_*\mathcal O\to R\alpha_*\Omega^\bullet$ locally, and both comparisons are isomorphisms (with $R\alpha_*\mathcal F^a=\mathcal F$ for quasi-coherent $\mathcal F$, \cref{p8:crB:rem:Fet}). This discharges the item \ref{p8:cohB:M5} of \cref{p8:cohB:rem:ledger}. By \cref{p8:crB:lem:Fb}, $\chi$ carries $F^{n*}$ to $F^{n*}$ and $b_{BO}$ to $b_B$. By \cref{p8:crB:prop:Fc}, it carries $c_{BO}$ to $c_B$ (up to $\alpha^*$).
Both sides pass from $\mathrm{holim}_m$ to $\cZ$ by the same canonical map. Hence $\kappa^B=\sigma_{\rm crys}^{-1}$.
\end{proof}

\subsection{The items U1--U3 on the cycle side}\label{p8:crB:sec:U}

The Hecke side now uses only pull-backs and injectivity (\cref{p8:crB:prop:hecke}), so the cycle-class machinery is needed for one step only. That step is
the passage from the \emph{special-fibre} relation (I5) to a statement on the generic fibre, through Gillet--Messing, Thm.~B.3.1. Concretely, what is used
is: \emph{the specialised correspondence $\overline\Gamma_U$ acts on $H_\crr(Z_0)$ as $\pi_*u_U^*$ acts on $H_\dR(Z_K)$, under $\sigma_{\rm crys}$.}

Could the relation be used instead as a relation of morphisms on strata, as for \'etale cohomology through the $h$-topology? That would need a $p$-adic
theory $H$ of proper $k$-schemes with three properties:
\begin{itemize}
\item[(a)] descent for proper hypercoverings by smooth varieties, so that the pointwise relation, valid on each smooth stratum, holds on
$H(\cW^\flat_0)$;
\item[(b)] Frobenius-compatible pull-backs;
\item[(c)] a natural ``specialisation'' map $H(\cW^\flat_0)\to H_\HK(W_{\Kb})$ compatible with the $g^*$ and equal to $h_Z$ on $Z$.
\end{itemize}
No injectivity would then be needed. Rigid cohomology with proper descent and its comparison with Hyodo--Kato cohomology would provide this, but no held
source does (\cref{p8:crB:rem:noBO}). Crystalline cohomology of the singular $\cW^\flat_0$ has neither (a) nor (c) in the held sources. So the cycle route
stays, and with it the following three items.

\begin{itemize}
\item[\textbf{U3}] (crystalline duality for $X$ connected but not geometrically connected; used in Step~3 of \S\ref{p8:cr:sec} for the projection formula
and $(g f)_*=g_*f_*$ on $H_\crr(Z_0\times Z_0)$). \emph{Closed by the following argument.} Let $X$ be smooth projective over $k$ and equidimensional of
dimension $n$. Choose a finite separable $k'/k$ with $X_{k'}=\bigsqcup X_j$, each $X_j$ geometrically connected.
\begin{itemize}
\item The base-changing arrow gives $H_\crr(X/W(k))\otimes_{W(k)}W(k')\cong H_\crr(X_{k'}/W(k'))$ \cite[Thm.~7.8, p.~7.12]{BerthelotOgusNotes}. Its hypotheses
hold: the morphism is smooth, $W(k)\to W(k')$ is a flat PD morphism, and $\mathcal O$ is flat.
\item Gillet--Messing's trace and direct images are compatible with this extension of scalars \cite[Lemma~1.1.6, p.~515; proof 1.1.8--1.1.10, pp.~516--517]{GilletMessing1987}.
\item Each $X_j$ satisfies Poincaré duality \cite[axiom A, p.~501, and Theorem, p.~501]{GilletMessing1987}.
\end{itemize}
So the trace pairing over $K_0$ becomes perfect after the field extension $K_0\to K_0'$, hence is perfect. Gillet--Messing's $f_*$ is by definition the
Poincaré dual of $f^*$ for this trace (p.~517). The projection formula and $(gf)_*=g_*f_*$ then follow from perfect duality and $f^*$ being a ring
homomorphism, by the argument of \cite[Tag~0FHA, Lemma~45.9.1]{Stacks}.

\item[\textbf{U2}] (Gillet--Messing's specialisation versus cycles; used in Step~4 to identify $\mathrm{sp}(\Gamma_U)$ with
$\overline\Gamma_U=\sum_\nu d_{U,\nu}[\cY^\nu_{U,0}]$ in $A(Z_0\times Z_0)\otimes\Q$). \emph{Exact statement:} for $X/\cO_K$ smooth projective and an
integral closed $Y\subset X_K$ with closure $\cY$, the map $\mathrm{sp}$ of \cite[B.3, p.~533]{GilletMessing1987}, defined through $K$-theory in SGA~6~X
(appendix), sends $[Y]$ to $[\cY_0]$ in $A(X_0)\otimes\Q$. Gillet--Messing state this on p.~533 without proof. Fulton's specialisation $\sigma$ has exactly
this cycle-level description and commutes with proper push-forward \cite[\S20.3, Prop.~20.3, p.~399]{Fulton1998}. That $\sigma$ commutes with the
Riemann--Roch map on $K_0$ is \cite[Example~20.3.4, p.~400]{Fulton1998}, an Example, argued through the proof of Thm.~18.3 (``$\tau$ commutes with the
specialization maps $\sigma$'', p.~352). \emph{A further check, not needed for the record below:} SGA~6, Exp.~X, appendix (not held), to see that Gillet--Messing's $\mathrm{sp}$ on
$A\otimes\Q$ is the one transported from $K_0$ by the Riemann--Roch isomorphism. Then Fulton's Example~20.3.4 (made into a proof from Thm.~18.3) gives
$\mathrm{sp}=\sigma$.
\emph{Recorded dependency (class~C).} The statement used is exactly Gillet--Messing's, p.~533 (``Then $\mathrm{sp}([W])=[W_0]$''), in their
setting B.1, which is ours; it concerns the specialisation maps constructed in SGA~6, Exp.~X, appendix, to which they refer, and it is not
re-proved here. Fulton's \S20.3 gives the same cycle-level specialisation (corroboration only).

\item[\textbf{U1}] (The de Rham side of Step~4.) \emph{What is used.} Step~4 needs \eqref{p8:cr:eq:GM} with the de Rham side read in the theory of
\cite[Tag~0FWC]{Stacks}: for every $v\in\mathrm{CH}^d(Z_K\times Z_K)\otimes\Q$ ($d$ the relative dimension of $\cZ$, \ref{p8:cr:H1}),
\begin{equation}\label{p8:crB:eq:U1}
\tau\circ\eta(\mathrm{sp}\,v)_\natural=\gamma_\dR(v)_\natural\circ\tau\qquad\text{on }H^*_\crr(Z_0),
\end{equation}
both actions defined by \eqref{p8:cr:eq:action}, with Gillet--Messing's crystalline push-forward on the left and the push-forward of
\cite[Tag~0FHA, \S45.9]{Stacks} on the right. Gillet--Messing's Thm.~B.3.1 is stated with a de Rham class $\eta_\dR$ which they do not define
(p.~534: it ``is multiplicative and commutes with direct and inverse images'' and is defined ``using Chern classes''). \emph{Closed by the
following argument},
which is modelled on their proof (pp.~534--536): (c) and (e) follow it with $\gamma_\dR$ in place of $\eta_\dR$; (a) and (d) replace their use of
Berthelot--Illusie's de Rham Chern classes and of a lifted rational point after enlarging $V$, so that $\eta_\dR$ is not used at all.

\emph{Notation.} $\mathcal X$ is a smooth projective $\cO_K$-scheme of relative dimension $e$, with fibres $X_0$, $X_K$, and
$\tau=\tau_{\mathcal X}\colon H^*_\crr(X_0)\to H^*_\dR(X_K)$ is the map of Step~4: $K_0$-linear, $\tau\otimes K$ an isomorphism, a ring homomorphism
\cite[p.~535]{GilletMessing1987}, natural for morphisms of smooth projective $\cO_K$-schemes \cite[(2.4.5)]{BerthelotOgus1983}, hence compatible with
the Künneth decompositions. $c^\crr_i$, $\mathrm{ch}^\crr$ are the crystalline Chern classes and Chern character of \cite[I~4.1--4.2,
pp.~511--512]{GilletMessing1987} (Berthelot--Illusie's classes: functorial, additive, with the splitting principle); $c_1^\dR$, $\mathrm{ch}^\dR$ are those
of \cite[Tag~0FWC; Tag~0FIE, Lemma~45.14.1]{Stacks}; $\int_{X_K}$ is the trace of \cite[Tag~0FID, Rem.~45.14.6]{Stacks}.

\emph{(a) A constant.} By axioms (A3) and (A5) of \cite[Tag~0FID]{Stacks}, which hold for $H^*_\dR$ \cite[Tag~0FWC]{Stacks}, applied to
$\mathbf P^N_K=\mathbf P(\cO^{N+1})\to\Spec K$, $H^2_\dR(\mathbf P^N_K)=K\cdot c_1^\dR(\cO(1))$ with $c_1^\dR(\cO(1))\neq0$. On $\mathbf P^1_k$,
$c_1^\crr(\cO(1))=\eta([\mathrm{pt}])$ (\cite[I~4.3.1, p.~512]{GilletMessing1987} with $j=1$, and $[\cO_{\mathrm{pt}}]=[\cO]-[\cO(-1)]$), whose trace is $1$
(\cite[Theorem, p.~501]{GilletMessing1987} for the structure morphism); as $\tau\otimes K$ is injective, there is a unique $\varepsilon\in K^\times$
with $\tau(c_1^\crr(\cO(1)_0))=\varepsilon\,c_1^\dR(\cO(1)_K)$ on $\mathbf P^1_{\cO_K}$, and, restricting to a line, the same $\varepsilon$ works on every
$\mathbf P^N_{\cO_K}$. Let $M$ be invertible on $\mathcal X$. As $\mathcal X$ has an ample invertible sheaf $L$
(\cite[Tag~01VK]{Stacks}, applied to $\cO(1)$ of a closed immersion $\mathcal X\subset\mathbf P^N_{\cO_K}$, which is relatively ample), for some $n$
the sheaf $(M\oplus\cO)\otimes L^{\otimes n}$ is generated by finitely many global sections (Properties, Prop.~28.27.13, as quoted in the proof of
\cite[Tag~087S, Lemma~29.44.16]{Stacks}); so $M=A\otimes B^{-1}$ with $A=M\otimes L^{\otimes n}$, $B=L^{\otimes n}$ of the form $f^*\cO(1)$ for morphisms
$f\colon\mathcal X\to\mathbf P^N_{\cO_K}$. Naturality of $\tau$ and of both first Chern classes, and their additivity, give
\begin{equation}\label{p8:crB:eq:U1a}
\tau\bigl(c_1^\crr(M_0)\bigr)=\varepsilon\,c_1^\dR(M_K).
\end{equation}

\emph{(b) Chern characters.} For a vector bundle $E$ on $\mathcal X$, $\tau(\mathrm{ch}^\crr_i(E_0))=\varepsilon^i\,\mathrm{ch}^\dR_i(E_K)$ for all $i$. Both
$E\mapsto\sum_i\varepsilon^{-i}\tau(\mathrm{ch}^\crr_i(E_0))$ and $E\mapsto\mathrm{ch}^\dR(E_K)$ are ring homomorphisms on $K_0$ of vector bundles, natural for
morphisms of smooth projective $\cO_K$-schemes, and they agree on invertible sheaves by \eqref{p8:crB:eq:U1a}. Let $q\colon\mathrm{Fl}(E)\to\mathcal X$ be the
iterated projective bundle on which $q^*E$ acquires a filtration with invertible quotients; it is smooth and projective over $\cO_K$ (an ample sheaf by
\cite[Tag~0C4K, Lemma~29.38.8; Tag~01VK]{Stacks}), and $q_K^*$ is injective on $H^*_\dR$ by (A3). So the two homomorphisms agree on $E$.

\emph{(c) Cycles.} Let $Y\subset X_K$ be integral of codimension $j$, $\mathcal Y$ its closure in $\mathcal X$ (integral, flat over $\cO_K$), $\mathcal Y_0$
its special fibre, of pure codimension $j$ (EGA~IV~7.1.13, as cited in \cite[p.~533]{GilletMessing1987}), and $[\mathcal Y_0]$ its cycle. Let $F_\bullet$ be a
finite resolution of $\cO_{\mathcal Y}$ by locally free sheaves (SGA~6~II~2.2.7.1, as cited in \cite[p.~534]{GilletMessing1987}) and
$\alpha=\sum(-1)^i[F_i]$. Since a uniformiser is a non-zero-divisor on $\cO_{\mathcal Y}$, $F_\bullet$ restricts to resolutions of $\cO_Y$ and
$\cO_{\mathcal Y_0}$. By \cite[Ex.~15.1.5, p.~285; Ex.~15.2.16(a), p.~294]{Fulton1998}, $\mathrm{ch}(\alpha_K)\cap[X_K]=[Y]+(\text{codim}>j)$ and
$\mathrm{ch}(\alpha_0)\cap[X_0]=[\mathcal Y_0]+(\text{codim}>j)$. As $\gamma_\dR$ is graded with $\gamma_\dR(\mathrm{ch}(\beta)\cap[X_K])=\mathrm{ch}^\dR(\beta)$
\cite[Tag~0FIF, Lemma~45.14.2]{Stacks}, $\gamma_\dR([Y])=\mathrm{ch}^\dR_j(\alpha_K)$. As $\eta$ is a graded ring homomorphism taking Chern classes in the Chow
ring to crystalline Chern classes \cite[II~1.1.2, p.~514]{GilletMessing1987}, $\eta([\mathcal Y_0])=\mathrm{ch}^\crr_j(\alpha_0)$. With (b), and with U2
($\mathrm{sp}[Y]=[\mathcal Y_0]$):
\begin{equation}\label{p8:crB:eq:U1c}
\tau\bigl(\eta([\mathcal Y_0])\bigr)=\varepsilon^j\gamma_\dR([Y]),\qquad\text{so}\qquad \tau\bigl(\eta(\mathrm{sp}\,v)\bigr)=\varepsilon^j\gamma_\dR(v)\quad(v\in\mathrm{CH}^j(X_K)\otimes\Q).
\end{equation}

\emph{(d) Traces.} $\int_{X_K}\circ\,\tau=\varepsilon^e\,\mathrm{tr}_{X_0}$ on $H^{2e}_\crr(X_0)$. First, $(1\otimes\mathrm{tr})\,\eta([\Delta_{X_0}])=1$ in
$H^*_\crr(X_0)$.
Here $1\otimes\mathrm{tr}$ is formed through the Künneth isomorphism
$H^*_\crr(X_0)\otimes_{K_0}H^*_\crr(X_0)\cong H^*_\crr(X_0\times X_0)$, $a\otimes b\mapsto\mathrm{pr}_1^*a\cup\mathrm{pr}_2^*b$
(\cite[axiom~B, p.~502]{GilletMessing1987}; it also follows from (A5) for $H_\dR$ \cite[Tag~0FWC]{Stacks}, since $\tau\otimes K$ is an isomorphism
compatible with pull-backs and cup products). To see this, extend $k$ so that every connected component of $X_0$ is geometrically connected with a rational point
(\cite[1.1.8, p.~516]{GilletMessing1987}); this is allowed, since crystalline cohomology, $\eta$ (built from Chern classes, \cite[I~4.1(1)]{GilletMessing1987})
and the trace \cite[Lemma~1.1.6, p.~515]{GilletMessing1987} are compatible with the extension, which is injective on cohomology
(\cite[Thm.~7.8, p.~7.12]{BerthelotOgusNotes}, as in U3). Working one connected component at a time, let $X_0$ be geometrically connected with a rational point $x$; then $H^0=K_0$ (Poincaré duality,
\cite[A, p.~501]{GilletMessing1987}); pulling $\eta([\Delta])$ back along $(x,\mathrm{id})$ ($\eta$ is natural, and $(x,\mathrm{id})^*[\Delta]=[x]$) shows that
its component in $H^0\otimes H^{2e}$ is $1\otimes\eta([x])$, and $\mathrm{tr}\,\eta([x])=1$ (\cite[Theorem, p.~501]{GilletMessing1987}). Next, the closure of
$\Delta_{X_K}$ in $\mathcal X\times_{\cO_K}\mathcal X$ is $\Delta_{\mathcal X}$, with special fibre $\Delta_{X_0}$, so \eqref{p8:crB:eq:U1c} gives
$\gamma_\dR([\Delta_{X_K}])=\varepsilon^{-e}(\tau\otimes\tau)(\eta([\Delta_{X_0}]))$. Hence $\lambda':=\varepsilon^e\,\mathrm{tr}\circ(\tau\otimes K)^{-1}$
satisfies $(1\otimes\lambda')\gamma_\dR([\Delta_{X_K}])=1$, and $\lambda'=\int_{X_K}$ by the uniqueness of \cite[Tag~0FID, Rem.~45.14.6]{Stacks}.

\emph{(e) Push-forwards and \eqref{p8:crB:eq:U1}.} Both push-forwards are the duals of the pull-backs for the traces (\cite[II, p.~513]{GilletMessing1987};
U3 for perfectness; \cite[Tag~0FHA, \S45.9]{Stacks}); the order of the factors in the pairing does not matter, as the two signs that a change of order
produces coincide in top degree. For a morphism $f\colon\mathcal X\to\mathcal X'$ of smooth projective $\cO_K$-schemes of relative dimensions $e$, $e'$, (d)
gives $\tau\circ f_*=\varepsilon^{e'-e}f_*\circ\tau$. For $v\in\mathrm{CH}^d(Z_K\times Z_K)\otimes\Q$ and $\mathrm{pr}_2\colon\cZ\times\cZ\to\cZ$, with
\eqref{p8:crB:eq:U1c},
\[
\tau\bigl(\eta(\mathrm{sp}\,v)_\natural b\bigr)=\varepsilon^{d-2d}\,\mathrm{pr}_{2*}\bigl(\mathrm{pr}_1^*\tau b\cup\varepsilon^d\gamma_\dR(v)\bigr)=\gamma_\dR(v)_\natural(\tau b),
\]
which is \eqref{p8:crB:eq:U1}. The constant $\varepsilon$ cancels. With $v=\Gamma_U$, Step~4 then computes $\gamma_\dR(\Gamma_U)_\natural=\pi_*u_U^*$ with the
push-forward of \cite[Tag~0FWC]{Stacks}, as written there; Gillet--Messing's $\eta_\dR$ and de Rham trace are not needed, and no factor depending on
dimensions remains. (For orientation only: \cite[Cor.~3.7, pp.~178--179]{BerthelotOgus1983} shows that $\tau$ carries $c^\crr_1(L_0)$ to the
$\mathrm{dlog}$ class of $L_K$; that $\varepsilon=\pm1$ would follow from the definition of $c_1^\dR$ in Stacks \S50.9, not opened, and is not used.)

\emph{Recorded dependencies (class~C).} \cite{GilletMessing1987}: Theorem p.~501 and axiom A, axiom B (p.~502), I~4.1--4.3 (pp.~511--513), II~1.1.2
(p.~514), 1.1.6 and
1.1.8 (pp.~515--516), the ring property of $\tau$ (p.~535), and the references SGA~6~II~2.2.7.1 and EGA~IV~7.1.13 made there; U2;
\cite[(2.4.5)]{BerthelotOgus1983}; \cite[Thm.~7.8]{BerthelotOgusNotes}; \cite[Ex.~15.1.5, 15.2.16]{Fulton1998} (Examples with printed arguments); Stacks
Tags 0FID (axioms (A3), (A5), Rem.~45.14.6), 0FIE, 0FIF, 0FWC, 0FHA, 087S (the quoted Properties, Prop.~28.27.13), 0C4K, 01VK; the standard fact
that finitely many generating global sections of an invertible sheaf $A$ give a morphism $f$ to $\mathbf P^N_{\cO_K}$ with $f^*\cO(1)\cong A$.
Fulton's leading-term statement is used for the Chern character of \cite[Chow Homology, \S42.58]{Stacks}.
\end{itemize}

\subsection{The statement and its proof}\label{p8:crB:sec:main}

\begin{theorem}[\GeometryTag{HOD}\enspace I10]\label{p8:crB:thm:I10}
In the setting of \S\ref{p8:crB:sec:setting}, $\VV^i(Z)|_{G_K}$ is crystalline and
\begin{equation}\label{p8:crB:eq:main}
\sum_{j=0}^{n}c_j\;T_D(j)\circ\varphi_D^{\,f(n-j)}=0\qquad\text{on }\Dcris(\VV^i(Z)) .
\end{equation}
Consequently \textup{(b)} and \textup{(c)} of \cref{p8:cr:thm:I10} hold: the formal proof's operator relation on $\Bmax\otimes\VV^i(Z)$, and $P_\theta(\beta)=0$ on the
eigenquotient, in the sense of the formal proof
\textup{(}the formal proof's $\mathrm{linearFrob}$ for $V_\theta$ exists by \cref{p8:ld:prop:localdata}(b); see the interface paragraph after the proof\textup{)}.
\end{theorem}
\begin{proof}
Crystallinity is \eqref{p8:crB:eq:jZ}. Group the terms of \eqref{p8:crB:eq:dR} by $j=r_U$ ($m_U$ and the exponent depend only on $r_U$). By
\cref{p8:crB:prop:hecke}(b), $\sum_{r_U=j}\pi_*u_U^*=|\Delta|\,T_\dR(j)$, so $|\Delta|\sum_jc_j\,T_\dR(j)\,\Phi_\tau^{\,n-j}=0$ on $H^i_\dR(Z_K/K)$. By
\cref{p8:crB:cor:bridge}, $\Phi_\tau=\kappa^B(\Phi\otimes1)(\kappa^B)^{-1}$, and $T_\dR(j)=\kappa^B(T^0(j)\otimes1)(\kappa^B)^{-1}$ by definition. So
$\sum_jc_jT^0(j)\Phi^{n-j}\otimes1=0$ on $H^i_\crr(Z_0)\otimes_{K_0}K$, hence on $H^i_\crr(Z_0)$, since $K_0\to K$ is a field extension. Conjugating by
$\jmath$ \eqref{p8:crB:eq:jZ} ($\jmath\Phi\jmath^{-1}=\varphi_D^f$, $\jmath T^0(j)\jmath^{-1}=T_D(j)$) gives \eqref{p8:crB:eq:main}. This is
\eqref{p8:cr:eq:main} of \cref{p8:cr:thm:I10}(a). Parts (b) and (c) follow from it verbatim as in Step~6(b) and Step~7 of \S\ref{p8:cr:sec}, through
\cref{p8:coh:lem:dict}\ref{p8:coh:D1}--\ref{p8:coh:D3}.
\end{proof}

\noindent\emph{Interface for clause (c): the existence of the formal proof's $\mathrm{linearFrob}$ for $V_\theta$.} Step~7 of \S\ref{p8:cr:sec} proves
$P_\theta(\beta)=0$ for \emph{every} $\Bmax$-linear $\beta$ on $\Bmax\otimes V_\theta$ that agrees with $\varphi^fs\otimes\rho(s)$ on the $D_A$-fixed vectors.
The formal proof's polynomial-killing condition evaluates its $\mathrm{linearFrob}$, a choice that has its intended meaning only if
such a $\beta$ exists; so the identification of (c) with the formal proof's polynomial-killing condition depends on that existence, which this file does not prove. \TheDocumentCap{}
states it as \cref{p8:prop:localdata}(b) (\S\ref{p8:subsec:data}), announced there as proved in this Part.
This existence is \cref{p8:ld:prop:localdata}(b), proved for a representation of $D_A$ alone on any $\Ql$-vector space; it applies to $V_\theta$,
which is crystalline, hence potentially crystalline (Step~7). So the formal proof's $\mathrm{linearFrob}$ for $V_\theta$ is a $\Bmax$-linear map agreeing with
$\varphi^fs\otimes\rho(s)$ on $\Dpcris(V_\theta)$, in particular on the $D_A$-fixed vectors, and Step~7 applies to it.

\noindent\emph{Strength.} \eqref{p8:crB:eq:main} is an \emph{operator identity} on $\Dcris$, obtained by transporting the cycle relation. It is not an
equality of characteristic polynomials, and no step uses the mere existence of a comparison isomorphism. Every comparison map is a specific one:
Berthelot--Ogus for the cycle side, Beilinson for the étale side, identified by \cref{p8:crB:cor:bridge}.

\begin{remark}[Why Beilinson's comparison maps are used]\label{p8:crB:sec:history}\label{p8:crB:rem:history}\label{p8:crB:sec:lean}
The cycle side (\S\ref{p8:cr:sec}, Steps 1--4) has been stable since the first attempt. Three attempts at the comparison step did not meet the
standard, and each failed at a different point.
\begin{itemize}
\item \emph{Bhatt--Morrow--Scholze with Scholze} (\S\ref{p8:cr:sec}, Steps 5--6). The crystalline comparison \cite[Thm.~14.6~(i), p.~121]{BMS2018} (author
version) is deduced from Thm.~14.5~(i) and Prop.~13.21 (proof, p.~122). Prop.~13.21 is ``a variant on a result of Berthelot--Ogus'' over $A_{\rm crys}$ (p.~116).
Its compatibility with the de Rham side passes through Rem.~13.20 (p.~114), which ``the proof above shows'', and through the compatibility of Thms.~12.1
and 13.1, which ``one checks on the level of the explicit complexes'' (p.~121). No statement identifies the induced $K$-structure with
$\sigma_{\rm crys}$.
Naturality of Scholze's de Rham comparison for the cover $W_K$ had to be supplied by a written bridge.
\item \emph{Tsuji} \cite{Tsuji1999}. $C_{\rm st}$ for every $\ell$ and every ramification (Thm.~0.2, p.~235; Thm.~4.10.2, p.~381). But the comparison is
``functorial on $(X,M)$'' only, i.e.\ for morphisms of log models (p.~381), so it does not reach $W_K$. Its de Rham side goes through the Hyodo--Kato map
(Thm.~4.4.8, p.~354), which is not compared with $\sigma_{\rm crys}$ there.
\item \emph{Nizio\l's uniqueness} \cite{Niziol2009}. A period map compatible with étale and syntomic \emph{higher Chern classes from $p$-adic $K$-theory} is
unique (Thm.~1.2, p.~165; Thm.~3.8, p.~187). This makes three earlier maps equal (Cor.~6.2, pp.~209--210; the needed Chern-class compatibilities are
cited from earlier papers). None of the comparison maps we need is among those three, and their higher-Chern compatibility is not stated in a held
source. The criterion also fixes the map only up to its listed properties; it says nothing about the $K$-structure relative to $\sigma_{\rm crys}$.
\end{itemize}
Beilinson's pair removes the first obstruction of the BMS attempt: naturality for all morphisms is part of the construction (\cref{p8:crB:lem:nat}), with no
rigid geometry. It also reduces the second to a comparison of two printed constructions of the same classical objects: the rigidity argument
(\cref{p8:crB:prop:rigid}) plus the site and de Rham identifications of \cref{p8:crB:prop:Fc}. The argument here therefore uses Beilinson's
comparison maps, while the formal proof uses its own comparison.
\end{remark}

\begin{remark}[What the formal proof does instead]\label{p8:crB:rem:R}
The formal proof uses no cycle classes, no de Rham cohomology and no Berthelot--Ogus. Its cohomology is $\mathrm{Ext}$ out of the free abelian
group on points, so the pointwise relation, moved to points modulo divided powers, is directly a relation of pull-backs. In Beilinson's $h$-sheaf language this would be a relation in the sheafified $\Z[Z]$.
It is not available here: the Frobenius twist lives on the special fibre, while the $h$-topology lives on the generic fibre (\cref{p8:crB:rem:noBO}).
\end{remark}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\et}{\mathrm{\acute et}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Dcris}{D_{\rm cris}}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Bp}{B^+}
\providecommand{\VV}{V}
\providecommand{\Om}{\Omega}
\providecommand{\Kb}{\overline K}
\providecommand{\Var}{\mathrm{Var}}
\providecommand{\RG}{R\Gamma}
\providecommand{\BdR}{B_{\rm dR}}
\providecommand{\Bcris}{B_{\rm cris}}
\providecommand{\Acris}{A_{\rm cris}}

\section{Crystalline and Hodge--Tate comparison above $\ell$}\label{p8:cohB:sec}

This section uses Beilinson's \cite{BeilinsonPeriodsArXiv} and \cite{BeilinsonCrysArXiv}, cited in their arXiv versions.

It proves I9 and I11; the earlier rigid-analytic route is described in \cref{p8:cohB:rem:abandoned}. The crystalline comparison $C_{\rm cris}$ for $Z$ uses [C] Thm.~3.2 and \S3.3(iii); the filtered de Rham comparison for smooth projective $Z_K$ and $W_K$ uses [B] Thm.~3.6. In both, only the smooth projective case (c) of the proofs is used, because I1 and I2 deliver projective models. The arguments here deduce crystallinity and $\Dcris\cong H_{\rm cris}[1/\ell]$ with Frobenius (\cref{p8:cohB:thm:I9}), the Hodge--Tate decomposition from $\mathrm{gr}^0$ of [B] Thm.~3.6 with its twist (\cref{p8:cohB:prop:HT}), and its $G_K$-equivariance and naturality for all morphisms (\cref{p8:cohB:lem:transport}). The section also proves the base property of the $h$-topology in the arithmetic and geometric $\Kb$-settings (\cref{p8:cohB:lem:base}), the comparison of $h$-sheafifications over the different categories of pairs (\cref{p8:cohB:lem:sheafcomp}), the Frobenius- and Galois-compatible form of $C_{\rm crys}$ (Step~2 of \cref{p8:cohB:thm:I9}), and the hypotheses of [C] 2.6 and 3.3(iii) for a smooth model (\cref{p8:cohB:lem:strict}). I10 is proved in \cref{p8:crB:sec}; its clause (c) uses \cref{p8:prop:localdata}(b), proved in \cref{p8:ld:sec} (\cref{p8:ld:prop:localdata}(b)).
The earlier alternative route's base comparison and naturality requirements are not used on the main line.

\subsection{Setting, and what is taken from \cref{p8:coh:sec}}\label{p8:cohB:sec:setting}
We use the setting of \S\ref{p8:coh:sec:setting}: $E$, $\Om$, $G_E$, the base ring $R$, the cohomology $\VV^n(Y)=\Q_\ell\otimes\varprojlim_m
H^n(Y_\Om,\Z/\ell^m)$ with $\rho_Y(g)=(\mathrm{id}_Y\times\Spec g)^*$, the hypotheses \ref{p8:coh:A1}, \ref{p8:coh:A2}, and the notion of an
$\ell$-adic local datum $(e,j)$ at a place $A$ of $\Om$ over a safe place $w\mid\ell$, with $K\subset\Qlbar$ the closure of $\Q_\ell\,e(E)$,
$G_K=\Gal(\Qlbar/K)=j(D_A)$, $k=k_K$ its residue field, $K_0=W(k)[1/\ell]$, $\Cl$ the completion of $\Qlbar$, and $\chi$ the cyclotomic
character. In Beilinson's notation $p=\ell$, his $p$-adic field is our $K$ ([B] 1.3, p.~4: complete discretely valued of characteristic $0$
with perfect residue field; [C] 1.16, p.~24, the same), his $\Kb$ is our $\Qlbar$, and his $C_p=\widehat{\cO}_{\Kb}\otimes\Q$ is our $\Cl$.
Neither [B] nor [C] restricts $p$ or the ramification of $K/K_0$; $\ell=2$ and ramified $K$ are allowed.

\emph{Projectivity.} From I1 (\cref{p8:mod:thm:I1}): at every safe $w$ the model $\mathcal Z_w$ is smooth and \emph{projective} over $\cO_{E,(w)}$.
From I2 and \ref{p8:coh:A2}: the covers are projective over $\cO_{E,(w)}$ (\cref{p8:mod:thm:I2}(a)) with smooth generic fibre. Hence
$Z_{\Qlbar}$ and $W_{\Qlbar}$ are smooth \emph{projective} $\Qlbar$-varieties, and case (c) of the proofs of [B] Thm.~3.6 and [C] Thm.~3.2
(smooth projective $X$) covers them. Cases (d) (complements of normal crossings divisors) and (e) (arbitrary varieties, by $h$-descent), which
[C] p.~34 only states as ``Checked exactly as in [B] 3.6'', are not used. (If I1 delivered only properness, one would need (e), i.e.\ the
$h$-hypercovering argument of [B] p.~16 transposed to $\RG_{\rm cris}$; this is not needed.)

\emph{The \'etale side.} For a variety $X$ over $\Kb$, [B] 1.1 (Example, p.~3) sets $\RG_\et(X,\Z_p)=\mathrm{holim}_m\RG(X_\et,\Z/p^m)$ and
$\RG_\et(X,\Q_p)=\RG_\et(X,\Z_p)\otimes\Q$, and states (proof of the construction in 3.5, p.~14; [C] Prop.~2.1~(ii), p.~29) that
$\RG_\et(X,\Z_p)$ is a perfect $\Z_p$-complex with $\RG_\et(X,\Z_p)\otimes^L_{\Z_p}\Z/p^m=\RG(X_\et,\Z/p^m)$.

\begin{lemma}[\GeometryTag{HOD}\enspace The \'etale groups]\label{p8:cohB:lem:et}
Let $Y$ be proper over $R$, $(e,j)$ a datum at $A$, and $X=Y\times_{R}\Spec\Qlbar$ \textup{(}via $e$\textup{)}. Then
$H^n(\RG_\et(X,\Q_\ell))=\Q_\ell\otimes\varprojlim_mH^n(X_\et,\Z/\ell^m)$, and pull-back along $\mathrm{id}_Y\times\Spec e$ gives an isomorphism
$\VV^n(Y)\cong H^n(\RG_\et(X,\Q_\ell))$ which carries $\rho_Y(g)$, $g\in D_A$, to $(\mathrm{id}_Y\times\Spec j(g))^*$, and is natural for
morphisms $u\colon W\to Y$ over $R$.
\textup{(}$X$ is reduced in all uses below, its generic fibre being smooth.\textup{)}
\end{lemma}
\begin{proof}
Let $P=\RG_\et(X,\Z_\ell)$, perfect. For each $m$ the triangle $P\xrightarrow{\ell^m}P\to P\otimes^L\Z/\ell^m$ gives exact sequences
$0\to H^n(P)/\ell^m\to H^n(X_\et,\Z/\ell^m)\to H^{n+1}(P)[\ell^m]\to0$, compatible with the reductions in $m$ (on the right the transition maps are
multiplication by $\ell$). The groups are finite ($H^i(P)$ is finitely generated), so $\varprojlim_m$ is exact on these systems; $\varprojlim_m
H^n(P)/\ell^m=H^n(P)$ ($\ell$-adic completeness of a finitely generated $\Z_\ell$-module), and $\varprojlim_mH^{n+1}(P)[\ell^m]=0$ (the torsion of
$H^{n+1}(P)$ is killed by some $\ell^c$, and a compatible sequence $(t_m)$ has $t_m=\ell^ct_{m+c}=0$). So $H^n(P)=\varprojlim_mH^n(X_\et,\Z/\ell^m)$,
and $\otimes\Q$ commutes with $H^n$.
For the comparison with $\VV^n(Y)$: pull-back along $\mathrm{id}_Y\times\Spec e\colon
Y\times_R\Spec\Qlbar\to Y\times_R\Spec\Om$ is bijective on $H^n(\cdot,\Z/\ell^m)$ for every $m$ \cite[Tag~0DDG]{Stacks} (extension of
separably closed fields, $Y\times_R\Spec\Om$ proper over $\Om$, torsion coefficients), compatibly with $m$; for $g\in D_A$, $j(g)\circ e=e\circ g$ (clause (b) of the
datum), so it carries $\rho_Y(g)=(\mathrm{id}_Y\times\Spec g)^*$ to $(\mathrm{id}_Y\times\Spec j(g))^*$; and pull-backs along
$u\times\mathrm{id}$ commute with it by functoriality.
The perfectness of $P$ used above is asserted in [B] 3.5 (p.~14) and [C] Prop.~2.1~(ii) (p.~29, ``By the condition on $F$, the complex \dots\ is
$\Z_p$-perfect''); it is an import of the finiteness theorem for \'etale cohomology, not chased here.
\end{proof}

\subsection{Two checks that the sources leave to the reader}\label{p8:cohB:sec:checks}
We recall the frame of [B] \S\S2--3 that is used. $\Var_{\Kb}$ is the category of reduced separated $\Kb$-schemes of finite type ([B] 2.2, p.~8).
An \emph{arithmetic $\Kb$-pair} $(V,\overline V)$ is an open embedding with dense image of $V\in\Var_{\Kb}$ into a reduced proper flat
$\cO_{\Kb}$-scheme $\overline V$; morphisms are maps $\overline V'\to\overline V$ sending $V'$ into $V$; $\Var^{cc}_{\Kb}$ is their category and
$\Var^{ss}_{\Kb}\subset\Var^{cc}_{\Kb}$ the full subcategory of semi-stable pairs ([B] 2.2(c), pp.~8--9); $\varphi(V,\overline V)=V$ is the forgetful
functor. The $h$-topology on $\Var_{\Kb}$ is generated by finite families $\{Y_\alpha\to X\}$ with $\coprod Y_\alpha\to X$ a universal
topological epimorphism; it is stronger than the \'etale and the proper topology ([B] 2.4, p.~9 and footnote~9: the latter is generated by proper
surjective maps). A pair $(\mathcal B,\varphi)$ is a \emph{base} if it satisfies condition $(*)$ of [B] 2.1 (p.~7); then $\varphi$ induces an
equivalence of the categories of sheaves ([B] 2.1, Proposition (iii), proof pp.~7--8). [B] uses this for $\Var^{ss}_{\Kb}\to\Var_{\Kb}$ to
define $\mathcal A^\natural_{\rm dR}$ ([B] 2.6 and 3.3, pp.~11--12), and [C] uses it to define $\mathcal A_{\rm cris}$ ([C] 2.3, p.~30).
[B] 3.4 (p.~13, with $K$ there any field of characteristic $0$, here $\Kb$) uses it for the category $\Var^{nc}_{\Kb}$ of geometric nc-pairs to define
$\mathcal A_{\rm dR}$ and Deligne's de Rham complex $\RG_{\rm dR}(X)$, the source of $\rho_{\rm dR}$ in (3.5.4) and (3.6.1).
The proposition of [B] 2.5 (p.~10) asserts the base property in all settings, but its proof treats the arithmetic $K$-setting only,
``leaving the two other settings for the reader''; these are the geometric setting of [B] 2.2(a) and the arithmetic $\Kb$-setting of [B] 2.2(c),
and both are used. We supply both for the field $\Kb$.

\begin{lemma}[\GeometryTag{HOD}\enspace Base property in the $\Kb$-setting; the case left to the reader in {[B]} 2.5]\label{p8:cohB:lem:base}
$(\Var^{ss}_{\Kb},\varphi)$ satisfies condition $(*)$ of [B] 2.1 for the $h$-site $\Var_{\Kb h}$: for every $V\in\Var_{\Kb}$ and every finite family
of semi-stable pairs $(U_\alpha,\overline U_\alpha)$ with morphisms $f_\alpha\colon V\to U_\alpha$ there is an $h$-covering family
$\{V''_\beta\to V\}$ with $V''_\beta=\varphi(V''_\beta,\overline V''_\beta)$, $(V''_\beta,\overline V''_\beta)$ semi-stable, such that every composite
$V''_\beta\to V\xrightarrow{f_\alpha}U_\alpha$ is $\varphi$ of a morphism of pairs. Hence it is a base, and $h$-sheaves on $\Var_{\Kb}$ are $h$-sheaves
on $\Var^{ss}_{\Kb}$ \textup{(}[B] 2.1, Proposition (iii)\textup{)}. The same holds with $\Var^{cc}_{\Kb}$ in place of $\Var^{ss}_{\Kb}$.
The same holds for $\Var^{c}_{\Kb}$ and $\Var^{nc}_{\Kb}$ \textup{(}geometric pairs, [B] 2.2(a)\textup{)}.
\end{lemma}
\begin{proof}
\emph{Step 1 (pairs).} $V$ is of finite type, so it is a finite union of affine opens $V_i$; $\{V_i\to V\}$ is a Zariski, hence \'etale, hence
$h$-covering. Fix $i$ and a closed embedding $V_i\hookrightarrow\mathbb A^N_{\Kb}$. Since $\Spec\Kb$ is open in $\Spec\cO_{\Kb}$ (the complement of
the closed point), $\mathbb A^N_{\Kb}$ is open in $\mathbb P^N_{\cO_{\Kb}}$, and $V_i$ is locally closed in $\mathbb P^N_{\cO_{\Kb}}$. The morphism
$\gamma_i=(\iota_i,(f_\alpha|_{V_i})_\alpha)\colon V_i\to\mathbb P^N_{\cO_{\Kb}}\times_{\cO_{\Kb}}\prod_\alpha\overline U_\alpha=:P_i$ is an immersion:
its image is the graph of $(f_\alpha)_\alpha$, closed in $V_i\times_{\Kb}\prod_\alpha U_\alpha$ (the $U_\alpha$ are separated), which is closed
in $\Gamma:=\mathbb A^N_{\Kb}\times_{\Kb}\prod_\alpha U_\alpha$, an open subscheme of $P_i$. Let $\overline V'_i$ be the closure of $\gamma_i(V_i)$ in
$P_i$ with its reduced induced structure. Then $V_i$ is open and dense in $\overline V'_i$ (as sets $\gamma_i(V_i)=\overline V'_i\cap\Gamma$, the graph
being closed in $\Gamma$, and two reduced subschemes of $\Gamma$ with the same support agree); $\overline V'_i$ is reduced and proper over $\cO_{\Kb}$ (closed in $P_i$, which is
proper). It is flat: a local section $s$ killed by some $0\ne c\in\cO_{\Kb}$ vanishes on the dense open $V_i$ (where $c$ is invertible), hence its
zero locus is closed and contains a dense set, so $s$ is nilpotent, hence $0$; so $\cO_{\overline V'_i}$ is torsion-free, and torsion-free
modules over the valuation ring $\cO_{\Kb}$ are flat (for a finitely generated, hence principal, ideal $(c)$ one has
$\mathrm{Tor}_1(\cO_{\Kb}/c,M)=M[c]=0$, and the ideal criterion of flatness applies). So $(V_i,\overline V'_i)\in\Var^{cc}_{\Kb}$, and the
projections $\overline V'_i\to\overline U_\alpha$ are morphisms of pairs (they map $V_i$ into $U_\alpha$ via $f_\alpha$). This proves $(*)$ for
$\Var^{cc}_{\Kb}$, with the covering $\{V_i\to V\}$.

\emph{Step 2 (semi-stable pairs).} By de Jong's theorem as printed in [B] 2.3 (p.~9, citing [dJ1] 4.1, 6.5 there), each $(V_i,\overline V'_i)$
admits a strict ss-alteration $(V''_i,\overline V''_i)\to(V_i,\overline V'_i)$, and the restriction $V''_i\to V_i$ is proper and surjective ([B]
2.3, p.~9), hence an $h$-covering. The family $\{V''_i\to V_i\to V\}$ is an $h$-covering (composites of covering families of a pretopology), and
the composites $(V''_i,\overline V''_i)\to(V_i,\overline V'_i)\to(U_\alpha,\overline U_\alpha)$ are morphisms of pairs between semi-stable
pairs, hence morphisms in the full subcategory $\Var^{ss}_{\Kb}$. This is $(*)$.

\emph{Step 3 (the geometric $\Kb$-setting).} The same argument proves $(*)$ for $(\Var^{c}_{\Kb},\varphi)$ and $(\Var^{nc}_{\Kb},\varphi)$
([B] 2.2(a), p.~8: geometric pairs $(U,\overline U)$, $\overline U$ proper over $\Kb$, $U$ open and dense). In Step~1 replace
$\mathbb P^N_{\cO_{\Kb}}$ by $\mathbb P^N_{\Kb}$ and $\overline U_\alpha$ by the compactifications of the given geometric pairs; the closure
$\overline V'_i$ of $\gamma_i(V_i)$ in $\mathbb P^N_{\Kb}\times_{\Kb}\prod_\alpha\overline U_\alpha$, with its reduced structure, is proper and
contains $V_i$ as an open dense subscheme by the same argument (no flatness is required in setting (a)). In Step~2 use the first assertion of
de Jong's theorem as printed in [B] 2.3 (p.~9): every geometric pair admits a strict nc-alteration; its restriction $V''_i\to V_i$ is proper
and surjective ([B] 2.3), hence an $h$-covering; the composites with the given morphisms are morphisms of geometric pairs, between nc-pairs if the
$(U_\alpha,\overline U_\alpha)$ are nc-pairs, hence morphisms in the full subcategory $\Var^{nc}_{\Kb}$. This is the case used to define
$\mathcal A_{\rm dR}$ and $\RG_{\rm dR}(X)$ in [B] 3.4. (For $\Var^{c}_{\Kb}$ Step~1 alone suffices.)
\end{proof}
\noindent The printed $K$-case proof uses Chow's lemma and [B]'s Exercise~(ii) in 2.1 (p.~8, no proof); the argument above uses neither (an
affine cover replaces Chow's lemma, and $(*)$ is checked directly for $\Var^{ss}_{\Kb}$).

\medskip
\emph{Comparison of $h$-sheafifications.} [B] (2.6.1) (p.~11) attaches to a presheaf $F$ on a category of pairs $\mathcal B$ with forgetful functor
$\varphi$ the $h$-sheaf $F^h$ on $\Var_{\Kb}$ ``corresponding'' to the sheafification $F^\sim$ of $F$ for the $\varphi$-induced topology, i.e.\
$F^h=\varphi_s(F^\sim)$ under the equivalence of [B] 2.1, Proposition (iii). The constructions compare such sheaves over different categories of
pairs: in [B] (3.5.2) (p.~13) the presheaf $\RG(\overline V,L\widehat\Omega^\cdot_{(V,\overline V)})\otimes\Q$ on $\Var^{ss}_{\Kb}$ is identified, by
the Remark in [B] 3.2 (p.~12), with the restriction of the presheaf $\RG(\overline V,\Omega^\cdot_{(V,\overline V)})$ on $\Var^{nc}_{\Kb}$ along the
generic-fibre functor $\eta\colon(V,\overline V)\mapsto(V,\overline V_{\Kb})$ of [B] (2.2.1) (p.~9), and the $h$-sheaf of the first is then compared
with $\mathcal A_{\rm dR}$; [C] (2.5.1) (p.~31) does the same for $\iota_{\rm dR}$. This rests on [B] Remarks (iii), (iv) in 2.5 and the Remark in 2.6
(p.~11), which are printed without proof. We prove the part used. Write $\mathcal B\to\mathcal B'$ for one of the following functors, each
commuting with the forgetful functors to $\Var_{\Kb}$: (i) $\Var^{nc}_{\Kb}\subset\Var^{c}_{\Kb}$; (ii) $\Var^{ss}_{\Kb}\subset\Var^{cc}_{\Kb}$;
(iii) $\eta\colon\Var^{cc}_{\Kb}\to\Var^{c}_{\Kb}$; (iv) $\eta\colon\Var^{ss}_{\Kb}\to\Var^{nc}_{\Kb}$; (v) $\Var^{ss}_{\Kb/K'}\subset\Var^{ss}_{\Kb/K}$ for a finite
extension $K'\subset\Kb$ of $K$ (Remark in [B] 2.2, p.~9). That $\eta$ sends ss-pairs to nc-pairs is part of [B]'s diagram (2.2.1) and is taken as
printed there.

\begin{lemma}[\GeometryTag{HOD}\enspace {[B]} Remark (iii) in 2.5 and Remark in 2.6, in the $\Kb$-setting]\label{p8:cohB:lem:sheafcomp}
Let $g\colon\mathcal B\to\mathcal B'$ be one of the functors \textup{(i)--(v)}, and $\varphi$, $\varphi'$ the forgetful functors, so $\varphi'g=\varphi$.
\textup{(a)} $(\mathcal B,g)$ satisfies condition $(*)$ of [B] 2.1 for $\mathcal B'$ with its $h$-topology \textup{(}the $\varphi'$-induced one\textup{)}; in
particular every object $B'$ of $\mathcal B'$ admits morphisms $p_\beta\colon g(B_\beta)\to B'$ with $\{\varphi'(p_\beta)\}$ an $h$-covering. The topology on
$\mathcal B$ induced through $g$ is its $h$-topology.
\textup{(b)} For every presheaf $F$ of sets, or of abelian groups, on $\mathcal B'$ there is a canonical isomorphism $(F\circ g)^h\xrightarrow{\sim}F^h$ of
$h$-sheaves on $\Var_{\Kb}$, natural in $F$. Applied termwise, the same holds for presheaves of complexes, compatibly with
differentials, with filtrations by subpresheaves and with the quotients by them; a quasi-isomorphism of presheaves of complexes on $\mathcal B$ yields a quasi-isomorphism of the attached
$h$-sheaves.
\end{lemma}
\begin{proof}
(a) For the inclusions (i), (ii), (v) the functor is fully faithful, so $(*)$ only asks for a covering of each object by objects of $\mathcal B$
(the composites in $(*)$ are then morphisms of $\mathcal B$ trivially). For (i) and (ii) take a strict nc-, resp.\ ss-alteration $(V'',\overline V'')\to(V,\overline V)$
(de Jong's theorem as printed in [B] 2.3, p.~9); $V''\to V$ is proper and surjective ([B] 2.3), hence an $h$-covering ([B] 2.4, p.~9, footnote~9).
For (v), an object of $\Var^{ss}_{\Kb/K}$ is an arithmetic $\Kb$-pair, and de Jong's theorem as printed in [B] 2.3, applied with the $p$-adic field
$K'$ in place of $K$ (whose algebraic closure is $\Kb$), gives a strict ss-alteration from an object of $\Var^{ss}_{\Kb/K'}$.
For (iii), (iv) let $(V,\overline V)\in\mathcal B'$, and let $(U_\alpha,\overline U_\alpha)\in\mathcal B$ with morphisms of geometric pairs
$f_\alpha\colon(V,\overline V)\to\eta(U_\alpha,\overline U_\alpha)=(U_\alpha,\overline U_{\alpha,\Kb})$ (finitely many). By [B] 2.3 there is a strict
nc-alteration $a\colon(V_1,\overline V_1)\to(V,\overline V)$ with $\overline V_1$ projective; fix a closed immersion $\iota\colon\overline V_1\to\mathbb P^M_{\Kb}$.
$\overline V_1$ is regular, hence reduced. Put $P=\mathbb P^M_{\cO_{\Kb}}\times_{\cO_{\Kb}}\prod_\alpha\overline U_\alpha$, proper over $\cO_{\Kb}$; its
generic fibre $P_{\Kb}=\mathbb P^M_{\Kb}\times_{\Kb}\prod_\alpha\overline U_{\alpha,\Kb}$ is open in $P$ (as in Step~1 of \cref{p8:cohB:lem:base}).
The morphism $\Gamma=(\iota,(f_\alpha a)_\alpha)\colon\overline V_1\to P_{\Kb}$ is a closed immersion (the graph of a morphism to a separated scheme,
followed by $\iota\times\mathrm{id}$). Let $\mathcal W$ be the closure of $\Gamma(\overline V_1)$ in $P$ with its reduced structure. As $\Gamma(\overline V_1)$ is
closed in the open $P_{\Kb}$, the generic fibre $\mathcal W_{\Kb}=\mathcal W\cap P_{\Kb}$ is a reduced subscheme with the support of $\Gamma(\overline V_1)$,
so $\Gamma\colon\overline V_1\xrightarrow{\sim}\mathcal W_{\Kb}$; hence $V_1$ is open in $\mathcal W$, and dense ($V_1$ is dense in $\overline V_1$, which is
dense in its closure $\mathcal W$). $\mathcal W$ is reduced, proper over $\cO_{\Kb}$ (closed in $P$), and flat over $\cO_{\Kb}$ by the torsion argument of
Step~1 of \cref{p8:cohB:lem:base}. So $(V_1,\mathcal W)\in\Var^{cc}_{\Kb}$; the projections $\mathrm{pr}_\alpha\colon\mathcal W\to\overline U_\alpha$ are morphisms
of pairs (on $\mathcal W_{\Kb}\cong\overline V_1$ they are $f_\alpha a$, which maps $V_1$ into $U_\alpha$), and $\eta(\mathrm{pr}_\alpha)=f_\alpha a$ under
$\Gamma$. In case (iii) take the single object $(V_1,\mathcal W)$, $p=a\circ\Gamma^{-1}$, $q_\alpha=\mathrm{pr}_\alpha$. In case (iv) take a strict
ss-alteration $b\colon(W,\overline W)\to(V_1,\mathcal W)$ ([B] 2.3) and $p=a\circ\Gamma^{-1}\circ\eta(b)$, $q_\alpha=\mathrm{pr}_\alpha\circ b$. In both cases
$f_\alpha p=\eta(q_\alpha)$, and $\varphi'(p)$ is a composite of proper surjective maps, hence an $h$-covering. This is $(*)$. Finally, a sieve on an
object of $\mathcal B$ is covering for the topology induced through $g$ iff its image under $\varphi'g=\varphi$ is an $h$-covering family, which is the
definition of the $h$-topology on $\mathcal B$ ([B] 2.1, 2.5).

(b) Let $G$ be an $h$-sheaf on $\Var_{\Kb}$. By the adjunction $(\varphi_s,\varphi^s)$ of [B] 2.1 (proof of (iii), p.~7), with $\varphi^sG=G\circ\varphi$
a sheaf on $\mathcal B$ ([B] 2.1, Proposition (ii)), and the universal property of the associated sheaf
for the $\varphi'$- and $\varphi$-induced topologies on $\mathcal B'$, $\mathcal B$, for presheaves of sets and of abelian groups (\cref{p8:cohB:rem:ledger}, \ref{p8:cohB:M6}),
$\mathrm{Hom}(F^h,G)=\mathrm{Hom}_{\mathrm{PSh}(\mathcal B')}(F,G\varphi')$, naturally in $F$ and $G$; likewise for $\mathcal B$. By Yoneda it suffices to show
that restriction $a\mapsto a\circ g$ (components $a_{g(B)}$) is a bijection
$\mathrm{Hom}_{\mathrm{PSh}(\mathcal B')}(F,G\varphi')\to\mathrm{Hom}_{\mathrm{PSh}(\mathcal B)}(Fg,G\varphi)$. We use: $(\mathcal B,\varphi)$ is a base
(\cref{p8:cohB:lem:base}, for (v) with $K'$ in place of $K$); the covering property of (a); $\varphi'$ is faithful ([B] (2.2.1)); $G$ is a sheaf, in particular
sections agreeing on a covering family agree.
\emph{Key step.} Let $c\colon Fg\to G\varphi$, $B'\in\mathcal B'$, $\xi\in F(B')$; let $r_i\colon g(B_i)\to B'$ and $y_i\colon Y\to\varphi(B_i)$ \textup{(}$i=1,2$\textup{)}
with $\varphi'(r_1)y_1=\varphi'(r_2)y_2$. Then $y_1^*c_{B_1}(F(r_1)\xi)=y_2^*c_{B_2}(F(r_2)\xi)$. Indeed, $(*)$ for $(\mathcal B,\varphi)$ applied to $Y$ and
$(B_1,y_1),(B_2,y_2)$ gives a covering $\{\pi_\gamma\colon\varphi(B''_\gamma)\to Y\}$ and $h_{i\gamma}\colon B''_\gamma\to B_i$ with $y_i\pi_\gamma=\varphi(h_{i\gamma})$. By
naturality of $c$, $\pi_\gamma^*y_i^*c_{B_i}(F(r_i)\xi)=c_{B''_\gamma}(F(r_i\,g(h_{i\gamma}))\xi)$; and $\varphi'(r_1g(h_{1\gamma}))=\varphi'(r_1)y_1\pi_\gamma=
\varphi'(r_2)y_2\pi_\gamma=\varphi'(r_2g(h_{2\gamma}))$, so $r_1g(h_{1\gamma})=r_2g(h_{2\gamma})$ by faithfulness. The two sections agree on a covering.
\emph{Surjectivity.} Given $c$, $B'$, $\xi$, choose $p_\beta\colon g(B_\beta)\to B'$ as in (a). By the key step (with $Y$ any object mapping to
$\varphi(B_\beta)$ and $\varphi(B_{\beta'})$ compatibly over $\varphi'(B')$) the sections $c_{B_\beta}(F(p_\beta)\xi)$ are compatible, so they glue to a unique
$s\in G(\varphi'(B'))$. For any $r\colon g(B)\to B'$,
the family $\{Y_\beta:=\varphi(B)\times_{\varphi'(B')}\varphi(B_\beta)\to\varphi(B)\}$ (fibre products in $\Var_{\Kb}$, i.e.\ reduced fibre products)
is an $h$-covering ([B] 2.4, footnote~8: universal topological epimorphisms are stable under base change); by the key step, applied to
$(r,\mathrm{pr}_1)$ and $(p_\beta,\mathrm{pr}_2)$, $s$ and $c_B(F(r)\xi)$ agree on each $Y_\beta$, so
$s|_{\varphi'(r)}=c_B(F(r)\xi)$. Put $a_{B'}(\xi)=s$. Then $a_{g(B)}=c_B$ (take $r=\mathrm{id}$); $a$ is natural (for $q\colon B''\to B'$ both
$a_{B''}(F(q)\xi)$ and $G(\varphi'q)(a_{B'}(\xi))$ restrict on a covering $\{\varphi'(p'_\beta)\}$ of $\varphi'(B'')$ to $c(F(qp'_\beta)\xi)$), and additive
if $F$, $G$ are abelian (uniqueness of $s$).
\emph{Injectivity.} If $a\circ g=b\circ g$, then for $\xi\in F(B')$, $a_{B'}(\xi)$ and $b_{B'}(\xi)$ restrict along $\varphi'(p_\beta)$ to
$a_{g(B_\beta)}(F(p_\beta)\xi)=b_{g(B_\beta)}(F(p_\beta)\xi)$, hence agree.
The bijection is natural in $F$, so the isomorphism is compatible with maps of presheaves, hence with differentials and filtrations by
subpresheaves when applied termwise.
Sheafification of presheaves of abelian groups for the $\varphi$-induced topology on $\mathcal B$ is exact (\cref{p8:cohB:rem:ledger}, \ref{p8:cohB:M6}; it
is also asserted in [C] 2.3, p.~30), and $\varphi_s$ is an equivalence; so a quasi-isomorphism of presheaves of complexes on $\mathcal B$,
i.e.\ a map inducing isomorphisms of the cohomology presheaves, yields a quasi-isomorphism of the attached $h$-sheaves.
\end{proof}
\noindent Consequences used. With (iv) and the Remark in [B] 3.2, the $h$-sheaf attached to $\RG(\overline V,L\widehat\Omega^\cdot_{(V,\overline V)})\otimes\Q$
on $\Var^{ss}_{\Kb}$ (which is the attached sheaf of $\RG(\overline V,L\widehat\Omega^\cdot_{(V,\overline V)})$ tensored with $\Q$, the
associated-sheaf functor being a left adjoint and $\otimes\Q$ a filtered colimit) is quasi-isomorphic to $\mathcal A_{\rm dR}$;
here, as in [C] (footnote~39, p.~30), the $h$-localisation of a presheaf of complexes is the termwise sheafification of a strict model
(Godement's resolution), and filtered objects are projective systems of quotients modulo $F^i$ ([B] 1.2, 3.3); \cref{p8:cohB:lem:sheafcomp}(b)
gives an isomorphism of complexes of $h$-sheaves, natural in the presheaf, hence compatible with these quotients and independent of the
model up to quasi-isomorphism; this is the sheaf-level input of [B] (3.5.2) (the further passage of $\otimes\Q$
through $\RG(X_h,\cdot)$ is part of [B]'s text and is not a Remark), and, with $\iota_{\rm dR}$ in place of the Remark in 3.2, of [C] (2.5.1). (i),
(ii) give the Remark in [B] 2.6, first sentence, in the $\Kb$-setting; (v) gives its second sentence. (ii) is also the base property behind the
$h$-hypercoverings by ss-pairs of an arithmetic pair used in [C] 2.6;
their construction from a base in general is the standard one of SGA~4, Exp.~V (from memory, not held). It is not needed here: [C] 2.6
allows any $h$-hypercovering, and for the smooth projective models of \cref{p8:cohB:thm:I9} the constant one by the semistable pair attached
to $(X_K,\mathcal Y)$ serves (\cref{p8:crB:def:kappa}). Not proved here and not used on our chain: the $K$-setting of these
Remarks, Remark (iv) in [B] 2.5 (continuity of the base-change functors (2.2.2)) --- our text never compares $h$-sheaves over $K$ with $h$-sheaves
over $\Kb$; \cref{p8:cohB:prop:HT} uses flat base change of coherent cohomology instead of [B] (3.5.5) --- and Remark (i) in [B] 2.5 (refinements
by pairs of the same dimension), which enters only the proof of the Poincar\'e lemmas ([B] \S4, [C] 2.3), at depth two. The comparison is proved
for sheaves of sets, abelian groups and complexes; the $E_\infty$-structures of [B] and [C] are not discussed (we use cohomology groups and
maps of complexes; multiplicative structure enters only inside [B] 3.6(c) and [C] 3.2(c), through the imports \ref{p8:cohB:M4}).

\medskip
\emph{Transport of structure.} [B] (Remark (i) in 3.5, p.~14) and [C] (3.1, p.~32) state that $\Gal(\Kb/K)$ acts on $\Var_{\Kb h}$ and on
all their functors by transport of structure and that the period maps are compatible with this action; [B] writes ``$\rho^+$ is evidently
compatible with this action''. We write out the check, together with naturality for morphisms of varieties, in the form used below. For
$\sigma\in G_K$ let $T_\sigma$ be the automorphism of $\Var_{\Kb}$ that changes only the structure morphism: $T_\sigma(Y,s)=(Y,\Spec(\sigma)\circ s)$,
and $T_\sigma$ is the identity on underlying morphisms; likewise on pairs, with $\overline V\to\Spec\cO_{\Kb}$ composed with $\Spec(\sigma|_{\cO_{\Kb}})$.

\begin{lemma}[\GeometryTag{HOD}\enspace Functoriality and Galois action of the period maps]\label{p8:cohB:lem:transport}
\textup{(a)} $T_\sigma$ is an automorphism of the $h$-sites $\Var_{\Kb h}$, $\Var^{cc}_{\Kb}$, $\Var^{ss}_{\Kb}$, compatible with $\varphi$.
\textup{(b)} Let $X_K$ be a $K$-variety, $X=X_K\otimes_K\Kb$, and $g_X=\mathrm{id}_{X_K}\times\Spec\sigma\colon X\to X$. Then $g_X$ is an isomorphism
$T_\sigma X\to X$ in $\Var_{\Kb}$. For each of the $h$-sheaves $\mathcal F=\Z/p^m$, $\mathcal A_{\rm dR}$ \textup{(}[B] 3.4\textup{)},
$\mathcal A^\natural_{\rm dR}$ \textup{(}[B] 3.3\textup{)}, $\mathcal A_{\rm cris}$ \textup{(}[C] 2.3\textup{)} one has $\mathcal F\circ T_\sigma=\mathcal F$, and
$\sigma^\sharp:=\bigl(\RG(X_h,\mathcal F)\xrightarrow{g_X^*}\RG((T_\sigma X)_h,\mathcal F)=\RG(X_h,\mathcal F)\bigr)$ defines the action of $\sigma$.
On $\RG(X_\et,\Z/p^m)$ it is $(\mathrm{id}\times\Spec\sigma)^*$, i.e.\ $\rho(\sigma)$ in the convention of \S\ref{p8:coh:sec:setting}; on
$A_{\rm dR}=L\widehat\Omega^\cdot_{\cO_{\Kb}/\cO_K}$, hence on $\Bp_{\rm dR}$ via [B] \textup{(1.5.1)}, and on $\Acris$ it is the functorial action of
the ring automorphism $\sigma$ of $\cO_{\Kb}$, which is Fontaine's action
\textup{(}\cite[Exp.~II, 1.5.6, p.~73, and 1.5.7, p.~74]{FontaineExpII1994}\textup{)}.
\textup{(c)} The period maps $\rho_{\rm dR}$ of [B] \textup{(3.5.4)} and $\rho_{\rm crys}$, $\rho_{\rm HK}$ of [C] \textup{(3.1.1)}, \textup{(3.1.2)} commute with
$\sigma^\sharp$ on source and target \textup{(}semilinearly over $\Bp_{\rm dR}$, $\Acris$, $B^+_{\rm cris}$\textup{)}.
\textup{(d)} For a morphism $u\colon X'\to X$ in $\Var_{\Kb}$, the same maps commute with the pull-backs $u^*$ \textup{(}restriction along
$X'_h\to X_h$\textup{)}. If $X$, $X'$ are smooth and projective, the identifications $\RG(X,\Omega^\cdot_{X/\Kb})\to\RG_{\rm dR}(X)$ of [B] 3.4~(i)
\textup{(}for the pair $(X,X)$\textup{)} commute with $u^*$ and with $\sigma^\sharp$, the latter acting on $\RG(X,\Omega^\cdot_{X/\Kb})=
\RG(X_K,\Omega^\cdot_{X_K/K})\otimes_K\Kb$ as $1\otimes\sigma$.
\end{lemma}
\begin{proof}
(a) $T_\sigma$ has inverse $T_{\sigma^{-1}}$; morphisms and coverings are defined through the underlying schemes and morphisms (for coverings:
universal topological epimorphisms), which $T_\sigma$ does not change; a pair $(V,\overline V)$ is arithmetic, resp.\ semi-stable, iff
$T_\sigma(V,\overline V)$ is: for $(V,\overline V)\cong(U,\overline U)_\alpha=(U,\overline U)\otimes_{\cO_{K_U},\alpha}\cO_{\Kb}$, the ring map
$u\otimes c\mapsto u\otimes\sigma^{-1}(c)$ identifies $T_\sigma((U,\overline U)_\alpha)$ with $(U,\overline U)_{\sigma^{-1}\circ\alpha}$.
(b) On rings $g_X$ is $a\otimes c\mapsto a\otimes\sigma(c)$, so $s\circ g_X=\Spec(\sigma)\circ s$, which says that $g_X\colon T_\sigma X\to X$ is a
$\Kb$-morphism. The presheaves whose sheafifications are the listed $\mathcal F$ --- $(V,\overline V)\mapsto\RG(\overline V,L\widehat\Omega^\cdot_{(V,\overline V)/\cO_K})$,
$\RG(\overline V_{\Kb},\Omega^\cdot_{(V,\overline V)/\Kb})$, $\RG_{\rm crys}(V,\overline V)$ (absolute, i.e.\ relative to $\Z_p$, [C] 2.2), and the \'etale
cohomology of the scheme --- depend only on the underlying scheme or log scheme over $\cO_K$ (resp.\ on the image of $\Kb$ in the functions, which
$\sigma$ does not change); so they are invariant under $T_\sigma$, and so are their $h$-sheafifications (sheafification commutes with
automorphisms of sites). For the constant sheaf: $\RG(X_h,\Z/p^m)=\RG(X_\et,\Z/p^m)$ ([B] 2.4, Remark, p.~10), naturally for morphisms of
schemes, and the structure morphism plays no role; so $\sigma^\sharp=g_X^*=(\mathrm{id}\times\Spec\sigma)^*$. For the rings: the value
of $\mathcal A^\natural_{\rm dR}$ on the final object $\Spec(\Kb,\cO_{\Kb})$ is $A_{\rm dR}$ ([B] Lemma in 3.2, p.~12), and $g_{\Spec\Kb}=\Spec\sigma$
acts by functoriality of $L\widehat\Omega^\cdot_{\cO_{\Kb}/\cO_K}$ in the $\cO_K$-algebra $\cO_{\Kb}$; $u_Q$ of [B] (1.5.1) is built from the
universal thickenings of [B] 1.5 (p.~6) and so commutes with this action, which on $\Bp_{\rm dR}$ is Fontaine's (loc.\ cit.). Likewise
$\RG_{\rm crys}(\Spec(\Kb,\cO_{\Kb}))=\Acris$ ([C] (1.17.3), p.~26), defined by a universal property in $\cO_{\Kb}/p$.
(c) Every arrow in [B] 3.5 (p.~13--14) and [C] 2.1, 2.4, 3.1 (pp.~29--32) is induced by a morphism of complexes of $h$-sheaves on $\Var_{\Kb}$ (or
by cup product with constants), except that the embedding of the constant sheaf with value $A_{\rm dR}$ (resp.\ $\Acris$) into
$\mathcal A^\natural_{\rm dR}$ (resp.\ $\mathcal A_{\rm cris}$) has, at an object $Y$, the component ``pull-back along the structure morphism''. For
$T_\sigma Y$ that component is the one for $Y$ precomposed with $\sigma$ on the ring. Hence each arrow commutes with $\sigma^\sharp$ on its source
and target once $\sigma$ acts on the constants by its ring action; the $\Bp_{\rm dR}$- (resp.\ $\Acris$-)linear extensions are then
$\sigma$-semilinear, and the inverse $\beta^{-1}$ of the quasi-isomorphism $\beta$ commutes with them as well. Frobenius plays no role here.
(d) For $u$, restriction along $X'_h\to X_h$ is natural in the sheaf, so it commutes with every map induced by a morphism of sheaves; this is
the compatibility ``$\rho$ is compatible with pullbacks'' used in [B] p.~15. The identification of [B] 3.4~(i) is the canonical map from the
value of the presheaf at the nc-pair $(X,X)$ to the cohomology of its $h$-sheafification ($\Omega^\cdot_{(X,X)}=\Omega^\cdot_{X/\Kb}$, the divisor
being empty); it is natural for morphisms of pairs, and $u\colon(X',X')\to(X,X)$, $g_X\colon T_\sigma(X,X)\to(X,X)$ are such. Finally
$g_X^*$ on $\RG(X,\Omega^\cdot_{X/\Kb})$ is $1\otimes\sigma$ under flat base change \cite[Tag~02KH]{Stacks}, \cite[Tag~01V0]{Stacks}, since on
$\cO_{X_K}\otimes_K\Kb$ it is $a\otimes c\mapsto a\otimes\sigma(c)$.
\end{proof}
\noindent This is a check at the level of the constructions as printed, not an independent construction (see \cref{p8:cohB:rem:ledger}, item (W2)).

\subsection{I9: crystalline at safe places above \texorpdfstring{$\ell$}{l}}\label{p8:cohB:sec:I9}

\noindent\emph{The source.} [C] Theorem in 3.2 (p.~32, proof pp.~32--34): for any $X\in\Var_{\Kb}$ the $\Bcris$-linear extensions of
$\rho_{\rm crys}$ and of $\rho_{\rm HK}\colon\RG_{\rm HK}(X)^\tau_{B^+_{\rm cris}}\to\RG_\et(X,\Q_p)\otimes B^+_{\rm cris}$ are quasi-isomorphisms;
here $\Bcris=\Acris[l(t)^{-1}]$ ``as in [F1] 2.3.4'' ([C] p.~32; [F1] is \cite{FontaineExpII1994} by [C]'s reference list, p.~38), i.e.\ Fontaine's
$\Bcris$, and $\rho_{\rm HK}$ is compatible with $\varphi$ and with $\Gal(\Kb/K)$ ([C] 3.1, p.~32). [C] 3.3 (pp.~34--35): pulling back to
$B_{\rm st}$ gives (3.3.1), compatible with $(\varphi,N)$ and with $\Gal(\Kb/K)$; in the situation of [C] 2.6 (a fine log scheme $(\mathcal Z,M)$ log
smooth over $(\Spec\cO_K,L_K)$, $\mathcal Z$ proper, of Cartier type mod $p$, with generic fibre $X_K$ and $X=X_K\otimes_K\Kb$),
$\RG_{\rm HK}(\mathcal Z_1,M_1)\otimes_{K_0}K_0^{\rm nr}\xrightarrow{\sim}\RG_{\rm HK}(X)$ and $\Gal(\Kb/K)$ acts trivially on
$\RG_{\rm HK}(\mathcal Z_1,M_1)$ (3.3(ii), p.~35); and in 3.3(iii), p.~35: ``E.g.\ this happens if $X$ is smooth proper and $X_K$ has smooth model
$Z$: then the log structure $M_{00}$ is trivial \dots\ Therefore quasi-isomorphism $\rho_{\rm HK}$ from the theorem in 3.2 can be rewritten as
$\RG_{\rm crys}(Z_{01},M_{00})\otimes_{W(k)}\Bcris\xrightarrow{\sim}\RG_\et(X,\Q_p)\otimes\Bcris$, which is $C_{\rm crys}$.'' Here
$\RG_{\rm crys}(Z_{01},M_{00})$ is the absolute crystalline complex of the special fibre $Z_0$ with trivial log structure, a $W(k)$-complex by
[C] 1.12, Remark (ii), p.~17, with its Frobenius.

\noindent\emph{The hypotheses of [C] 2.6 and 3.3(iii) for a smooth model.} [C] states them for a smooth model without argument (``E.g.\ this
happens if $X$ is smooth proper and $X_K$ has smooth model $Z$'', p.~35). They are checked in the next lemma from Kato's definitions
\cite{KatoLogFI} (below [K]; [K1] in [C]'s reference list, p.~38, which [C] names as its main reference for log schemes, [C] \S1~(i), p.~2). Log structures are
sheaves of monoids on the \'etale site ([K] (1.1)--(1.2), pp.~192--193; [C] 1.1). For a log scheme $(Y,N)$ and a morphism of schemes
$g\colon X\to Y$, we call $g\colon(X,g^*N)\to(Y,N)$ \emph{strict}; here $g^*N$ is the inverse image of [K] (1.4), p.~194, and the map of
log structures of $g$ is the identity of $g^*N$.
\begin{lemma}[\GeometryTag{HOD}]\label{p8:cohB:lem:strict}
The pull-back maps satisfy the following compatibility properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{p8:cohB:st:a} $h^*g^*N=(gh)^*N$ for $h\colon X'\to X$. For a morphism $(Y',N')\to(Y,N)$, the fibre product of $(X,g^*N)$ and
$(Y',N')$ over $(Y,N)$ in the sense of [K] (1.6), p.~195, is $(X\times_YY',\mathrm{pr}_2^*N')$. A morphism $(T,L_T)\to(X,g^*N)$ over a given
$t\colon(T,L_T)\to(Y,N)$ is the same as a morphism of schemes $u\colon T\to X$ with $gu=t$.
\item\label{p8:cohB:st:b} Let $N$ and $g^*N$ be fine and $g$ locally of finite presentation. Suppose that for every affine $Y$-scheme $U$ and closed
subscheme $U_0\subset U$ defined by an ideal of square zero, every $Y$-morphism $U_0\to X$ extends to a $Y$-morphism $U\to X$. Then $g$ is
smooth in the sense of [K] (3.3), p.~201 (log smooth).
\item\label{p8:cohB:st:c} If $Y$ is an $\mathbb F_p$-scheme and every inverse image of $N$ is integral, then $g$ is integral \textup{(}[K] (4.3), p.~208\textup{)} and of
Cartier type \textup{(}[K] (4.8), p.~210\textup{)}.
\end{enumerate}
Let $S=\Spec\cO_K$, $\pi$ a uniformiser, $L=L_K$ the log structure generated by the pre-log structure $\cO_K\smallsetminus\{0\}\to\cO_K$
\textup{(}[C] 1.16, p.~24\textup{)}, $f\colon\mathcal Y\to S$ smooth and proper, and $M=f^*L$.
\begin{enumerate}[resume*]
\item\label{p8:cohB:st:d} $L$ is the log structure associated with $\N\to\cO_K$, $1\mapsto\pi$; $L$, $M$ and all inverse images of $L$ are
fine. The inverse image of a trivial log structure is trivial, and so is the inverse image of $L$ to any scheme over $K$.
\item\label{p8:cohB:st:e} $(\mathcal Y,M)$ is fine and log smooth over $(S,L)$, $\mathcal Y$ is proper over $S$, and $(\mathcal Y,M)_1\to(S,L)_1$
is log smooth and of Cartier type: these are the hypotheses of the Example at the end of [C] 1.16 \textup{(}p.~25\textup{)}, which [C] 2.6
\textup{(}p.~31\textup{)} assumes. The log structure of the generic fibre $\overline X=\mathcal Y\otimes_{\cO_K}\Kb$ is trivial; hence
$M^{\rm gr}_{\overline X}/\cO^\times_{\overline X}=0$ has no torsion \textup{(}the hypothesis of the Proposition in [C] 2.6\textup{)}, and
the open subset of triviality is $X=\overline X$. The morphism $f_0\colon(Z_{01},M_{01})\to(S_{01},L_{01})$ of [C] 1.16, Remark~(i)
\textup{(}$Z_{01}=Z_0$, $S_{01}=\Spec k$\textup{)} is the pull-back of $(Z_0,\cO_{Z_0}^\times)$ over $\Spec k$ along the structure map
$(S_{01},L_{01})\to\Spec k$: the hypothesis of [C] 3.3(iii), with $M_{00}$ trivial.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Formal facts.} [K] states (1.3) (universal property), (1.4) (the three identified sets), (1.4.2) and the universality in (1.6)
without proof; we check the forms used. (F1) If $u\colon M\to P$ is a morphism of pre-log structures and $P$ is a log structure, $u$
maps $\alpha_M^{-1}(\cO^\times)$ into $\alpha_P^{-1}(\cO^\times)=\cO^\times$ and agrees there with $\alpha_M$; so, by the universal
property of the push-out, it factors uniquely through $M^a$. (F2) Let $f\colon X\to Y$ be a morphism of schemes, $A$ a pre-log
structure on $Y$ and $P$ a log structure on $X$. Then $f_\flat P:=\cO_Y\times_{f_*\cO_X}f_*P$ is a log structure on $Y$ (if $(a,m)$ is a
section with $a$ invertible, $\alpha_P(m)=f^\sharp(a)$ is invertible, so $m\in\cO_X^\times$ and $m=f^\sharp(a)$), and by the adjunction
of $f^{-1}$ and $f_*$ morphisms of pre-log structures $f^{-1}A\to P$ are the morphisms $A\to f_\flat P$. With (F1), on $X$ and on $Y$,
this gives bijections, natural in $P$,
$\mathrm{Hom}(f^*(A^a),P)=\mathrm{Hom}(f^{-1}(A^a),P)=\mathrm{Hom}(A^a,f_\flat P)=\mathrm{Hom}(A,f_\flat P)=\mathrm{Hom}(f^{-1}A,P)
=\mathrm{Hom}((f^{-1}A)^a,P)$; so $f^*(A^a)=(f^{-1}A)^a$, which is (1.4.2), and for a log structure $N$ on $Y$ the morphisms
$f^{-1}N\to P$ (by (1.1), the extensions of $f$ to $(X,P)\to(Y,N)$) are the morphisms $f^*N\to P$, which is the identification of (1.4)
used below. (F3) For a finite inverse system $(X_\lambda,M_\lambda)$ with limit $X$ of schemes and $M'=\varinjlim p_\lambda^{-1}M_\lambda$,
a compatible family of morphisms $(T,L_T)\to(X_\lambda,M_\lambda)$ is a morphism $u\colon T\to X$ with a morphism
$u^{-1}M'=\varinjlim u^{-1}p_\lambda^{-1}M_\lambda\to L_T$, i.e.\ by (F2) a morphism $u^*(M'^a)\to L_T$; so $(X,M'^a)$ of (1.6) is the
inverse limit. Below, references to (1.3), (1.4), (1.4.2), (1.6) are to (F1)--(F3).

(a) $g^*N$ is associated with $g^{-1}N\to\cO_X$, so by [K] (1.4.2), p.~194, $h^*g^*N$ is associated with $h^{-1}g^{-1}N=(gh)^{-1}N$. Let
$X'=X\times_YY'$, with projections $\mathrm{pr}_1,\mathrm{pr}_2$ and $q\colon X'\to Y$. By [K] (1.6) the fibre product has the log structure
associated with the push-out $P$ of $\mathrm{pr}_1^{-1}(g^*N)\leftarrow q^{-1}N\to\mathrm{pr}_2^{-1}N'$. Let $P'$ be a log structure on $X'$. A
morphism of pre-log structures $P\to P'$ is a pair of morphisms on the two outer terms that agree on $q^{-1}N$. By the universal property
[K] (1.3), p.~193, morphisms $\mathrm{pr}_1^{-1}(g^*N)\to P'$ are the morphisms $\mathrm{pr}_1^*g^*N=q^*N\to P'$, that is, the morphisms
$q^{-1}N\to P'$. So the first member of the pair is determined by the second, and $\mathrm{Hom}(P,P')=\mathrm{Hom}(\mathrm{pr}_2^{-1}N',P')$
naturally in $P'$; by (1.3), $P^a=\mathrm{pr}_2^*N'$. Finally, by the identification of three sets in [K] (1.4), p.~194, a morphism
$(T,L_T)\to(X,g^*N)$ with underlying map $u$ is a morphism $u^*g^*N=(gu)^*N\to L_T$, that is, a morphism $(T,L_T)\to(Y,N)$ with underlying map
$gu$. Lying over $t$ forces $gu=t$ and forces this morphism to be $t$.

(b) Take a diagram as in [K] (3.2), pp.~200--201: $s\colon(T',L')\to(X,g^*N)$, $t\colon(T,L)\to(Y,N)$, and an exact closed immersion
$i\colon(T',L')\to(T,L)$, where $T'$ is defined by an ideal $I$ with $I^2=0$ and $gs=ti$. Let $U\subset T$ be an affine open and
$U_0=U\cap T'$. By (a), $s|_{U_0}$ is a $Y$-morphism $U_0\to X$, where $U$ is a $Y$-scheme through $t$. By hypothesis it extends to a
$Y$-morphism $U\to X$, which is by (a) a morphism $g_U\colon(U,L|_U)\to(X,g^*N)$ over $(Y,N)$. Moreover $g_Ui=s$ on $U_0$, since both are
morphisms over $(Y,N)$ with the same underlying map. Zariski coverings are \'etale coverings, so $g$ is smooth by [K] (3.3). [K] states the
case of a smooth underlying morphism as Prop.~(3.8), p.~203, with ``Proof.~Exercise''; this is why it is written out here. If $g$ is smooth,
the hypothesis of (b) holds by \cite[\S2.2, Prop.~6, (a)$\Rightarrow$(b), pp.~37--39]{BLR1990}, which has no noetherian hypothesis.
Smoothness in the sense of SGA~1, Exp.~II, D\'ef.~1.1 (locally \'etale over an affine space), in which \cref{p8:mod:thm:I1} is
proved, is by SGA~1, Exp.~II, Th.~2.1, flatness together with smoothness of the fibres in the same sense; a fibre \'etale over
an affine space over $k(y)$ is regular after the base change to an algebraic closure (\'etale over regular is regular), so it is
smooth in the sense of \cite[\S2.2, Def.~3, p.~36]{BLR1990} by \cite[\S2.2, Prop.~15, (c)$\Rightarrow$(a), pp.~43--44]{BLR1990},
and the morphism is smooth in that sense by \cite[\S2.4, Prop.~8, (b)$\Rightarrow$(a), pp.~53--54]{BLR1990}.

(c) $g^*N$ is integral by hypothesis. The map $(g^*N)_{\bar x}\to(g^*N)_{\bar x}$ of $g$ at each point is the identity, and for an
isomorphism $h\colon Q\to P$ of integral monoids each of the conditions (i)--(v) of [K] (4.1)(1), p.~206, holds: the push-out of
$P\leftarrow Q\to Q'$ is $Q'$; $\Z[Q]\to\Z[P]$ and $k[Q]\to k[P]$ are isomorphisms; in (iv) take $b$ the unit element,
$a_3=h^{-1}(b_1)$, $a_4=h^{-1}(b_2)$; and $h$ is injective. So the conditions of (4.1)(2), p.~207, hold at every point, whichever of them
is read, and $g$ is integral by Definition (4.3), p.~208; the equivalence asserted in (4.1)(2), whose proof [K] omits (p.~207), is not
used. [K] Cor.~(4.4)(i),
p.~209, states this, but its printed proof treats only case (ii). Let $F=F_{(Y,N)}$ be the absolute Frobenius ([K] (4.7), p.~209). By (a) the
fibre product in (4.8) is $(X\times_{Y,F}Y,\mathrm{pr}_2^*N)$, where $\mathrm{pr}_2$ is the projection to the source of $F$; its log structure is an inverse image of $N$, hence integral, so it is the fibre product meant in (4.8). The morphism
$\phi=(g,F_{(X,g^*N)})$ of (4.8) satisfies $\mathrm{pr}_2\phi=g$. Hence the map of log structures of $g$, which is the identity, is the map
$\phi^*\mathrm{pr}_2^*N\to g^*N$ of $\phi$ composed with $\phi^*$ of the identity map of $\mathrm{pr}_2$. So the map of $\phi$ is an
isomorphism. An isomorphism $h\colon Q\to P$ of integral monoids is exact, since $Q=(h^{\rm gp})^{-1}(P)$ ([K] (4.6), p.~209). Hence $\phi$ is
exact and $g$ is of Cartier type. [K] gives the chart criterion after (4.8), p.~210, without proof.

(d) $\cO_K\smallsetminus\{0\}=\pi^{\N}\cO_K^\times\cong\N\times\cO_K^\times$. Let $P$ be a log structure on $S$. A morphism of pre-log
structures from the constant sheaf $\cO_K\smallsetminus\{0\}$ to $P$ maps $\cO_K^\times$ into $\alpha^{-1}(\cO_S^\times)=\cO_S^\times$
\textup{(}[K] (1.2), p.~193\textup{)}, and it does so compatibly with $\alpha$, so by the inclusion. So it is determined by its restriction
to $\N$, and every morphism on $\N$ extends. By (1.3) the associated log structures agree.
Let $V$ be an $S$-scheme. By (1.4.2) the inverse image of $L$ to $V$ is associated with the constant pre-log structure $\N_V\to\cO_V$,
$1\mapsto\pi$. So it is coherent ([K] (2.1), p.~197), with the fine chart $\N$ (fine also in the sense of [C] 1.1, p.~2). It is integral
([K] (2.2), p.~197): at a geometric point $\bar v$ of $V$ the stalk of $\alpha^{-1}(\cO_V^\times)\subset\N$ is $0$ if $\pi(\bar v)$ is not
a unit and $\N$ if it is, so the stalk of the push-out of (1.3) is $\N\times\cO^\times_{V,\bar v}$, resp.\ $\cO^\times_{V,\bar v}$
(push-outs of sheaves of monoids are computed on stalks); both are integral monoids, and a sheaf of monoids with integral stalks is a
sheaf of integral monoids. Hence every inverse image of $L$, among them $L$ and $M$, is fine ((2.3)). ([K] (2.4.1), (2.4.2), p.~197,
``proved easily'' with no proof printed, are not used.) If $V$ is a scheme over $K$, then $\pi$ is a unit on $V$, so
$\alpha^{-1}(\cO_V^\times)$ is all of $\N$, and the push-out of (1.3) is $\cO_V^\times$, the trivial log structure ([K] (1.5)(2), p.~194). The
same argument applies to the inverse image of a trivial log structure.

(e) $\mathcal Y\to S$ is of finite type over a noetherian base, so it is locally of finite presentation. By (d), $L$ and $M=f^*L$ are fine, so by (b)
$(\mathcal Y,M)$ is log smooth. By (a), $(\mathcal Y,M)_1$, the reduction modulo $p=\ell$, is $(\mathcal Y_1,f_1^*L_1)$ with $f_1=f\otimes\cO_K/\ell$, which is strict over $(S_1,L_1)$.
Here $L_1$ is fine by (d), and $S_1=\Spec\cO_K/\ell$ is an $\mathbb F_\ell$-scheme. The morphism $\mathcal Y_1\to S_1$ is of finite type over a noetherian base, and it has the
extension property of (b) because $\mathrm{Hom}_{S_1}(U,\mathcal Y_1)=\mathrm{Hom}_S(U,\mathcal Y)$ for $S_1$-schemes $U$.
So (b) applies, and (c) applies because every inverse image of $L_1$ is an inverse image of $L$ (by (a)), hence integral by (d).
By (a) and (d), the pull-back of $M$ to $\overline X$ is trivial. In [C] 1.16, Remark~(i), $f_0$ is the pull-back of $f_1$ along
$i\colon(S_{01},L_{01})\to(S_1,L_1)$, where $L_{01}=i^*L_1$. By (a), $f_0$ is the strict morphism $(Z_0,f_0^*L_{01})\to(S_{01},L_{01})$. By (d)
the map $(Z_0,\cO^\times_{Z_0})\to\Spec k$ is strict. So by (a) its pull-back along $(S_{01},L_{01})\to\Spec k$ is
$(Z_0\times_k\Spec k,\mathrm{pr}_2^*L_{01})=(Z_0,f_0^*L_{01})$.
\end{proof}

\begin{theorem}[\GeometryTag{HOD}]\label{p8:cohB:thm:I9}
Let $w$ be a safe place, $A$ a place of $\Om$ over $w$, and $(e,j)$ an $\ell$-adic local datum at $A$ \textup{(}so $w\mid\ell$\textup{)}. Then for
every $n$ the representation $\rho_Z|_{D_A}$ on $\VV^n(Z)$ is crystalline: as a representation of $G_K$ through $j$, and, equivalently
\textup{(}\cref{p8:coh:lem:dict}\ref{p8:coh:D1}\textup{)}, in the formal proof's sense \textup{(}the $D_A$-fixed vectors of $\Bp[1/\mu]\otimes\VV^n(Z)$ span it\textup{)}.
Moreover, with $D:=H^n(\RG_{\rm crys}(Z_{0}))\otimes\Q$ for the special fibre $Z_0=\mathcal Z_w\otimes k$ \textup{(}a $K_0$-space with its
$\sigma$-semilinear Frobenius $\varphi_{\rm crys}$\textup{)}, there is an isomorphism $\Dcris(\VV^n(Z))\cong D$ carrying $\varphi_D=\varphi\otimes1$ to
$\varphi_{\rm crys}$; in particular $\dim_{K_0}D=\dim_{\Q_\ell}\VV^n(Z)$. The same holds for every smooth projective $R$-scheme in place of $Z$
\textup{(}at places where it is smooth projective\textup{)}. No hypothesis on $\ell$ or on the ramification of $K/\Q_\ell$ is needed.
\end{theorem}
\begin{proof}
\emph{Step 1 (the objects).} Let $\mathcal Y=\mathcal Z_w\otimes_{\cO_{E,(w)},e}\cO_K$: smooth and projective over $\cO_K$, with generic fibre
$X_K=\mathcal Y\otimes K$ and special fibre $Z_0$, and $X=X_K\otimes_K\Qlbar=Z\times_R\Spec\Qlbar$ (via $e$), a smooth projective variety
over $\Kb=\Qlbar$. By \cref{p8:cohB:lem:et}, $\VV^n(Z)|_{D_A}\cong H^n(\RG_\et(X,\Q_\ell))=:V$ as $G_K$-representations through $j$, with $G_K$ acting
by $\rho(\sigma)=(\mathrm{id}\times\Spec\sigma)^*$.

\emph{Step 2 (the comparison).} Take $(\mathcal Z,M)=(\mathcal Y,f^*L_K)$, the log structure pulled back from $(\Spec\cO_K,L_K)$.
By \cref{p8:cohB:lem:strict}\ref{p8:cohB:st:e}, this is the situation of [C] 2.6 and of 3.3(iii), with $M_{00}$ trivial
([C] asserts this without argument; \cref{p8:cohB:rem:ledger}, \ref{p8:cohB:M3}, now closed). So [C] gives a quasi-isomorphism
\[
c\colon\RG_{\rm crys}(Z_0)\otimes_{W(k)}\Bcris\xrightarrow{\sim}\RG_\et(X,\Q_\ell)\otimes_{\Q_\ell}\Bcris .
\]
It is compatible with $\varphi$ ($\varphi_{\rm crys}\otimes\varphi$ on the left, $1\otimes\varphi$ on the right) and $G_K$-equivariant with $G_K$
acting on the left through $\Bcris$ only: both come from the compatibilities of (3.3.1) stated in [C] 3.3 together with the trivial action on
$\RG_{\rm HK}(\mathcal Z_1,M_1)$ (3.3(ii)) and the identification $\RG_{\rm HK}(\mathcal Z_1,M_1)\cong\RG_{\rm crys}(Z_{01},M_{00})\otimes\Q$ of
3.3(iii)
(for $N=0$ the Fontaine--Hyodo--Kato twist is canonically trivial: $V^\tau_{A_\Q}=(V\otimes_{K_0}A^\tau_\Q)^{N=0}=V\otimes_{K_0}A_\Q$ when $N_V=0$,
because $A^\tau_\Q$ is freely generated over $A_\Q$ by one element $a(\tau)$ with $N_\tau(a(\tau))=1$ ([C] (1.15.3) and Remark~(i) in 1.15,
p.~24); likewise $\epsilon_\pi(V,\varphi,0)$ is the constant crystal $V\otimes\cO$ with Frobenius $\varphi_V$, the group $(1+J)^\times$ acting
through $f\mapsto\exp(N\log f)=1$ ([C] 1.15, proof of (i), p.~22);
the identification of 3.3(iii) is stated by [C] for the $F$-crystal $Rf_{0\,{\rm crys}*}(\cO)$ and for $\RG_{\rm HK}$ as an object of
$D_{\varphi,N}(K_0)$ ((1.16.1), p.~24), so its $\varphi$-compatibility is part of [C]'s assertion ``By the base change'' (3.3(iii), p.~35);
the base-change theorem (1.11.1) (p.~15) does not mention $\varphi$; the $\varphi$-compatibility rests on [C] 1.14 (p.~19) and on the
naturality of the pull-back maps, which [C] does not print
(recorded dependency \ref{p8:cohB:M8} of \cref{p8:cohB:rem:ledger}; \cref{p8:cohB:lem:strict} supplies only the hypotheses of 3.3(iii)); \cref{p8:cohB:rem:ledger}, (W5)). The Galois action on the right is
$\rho\otimes\sigma$ by \cref{p8:cohB:lem:transport}(b),(c). $\Bcris$ is a $\Q_\ell$-vector space, hence torsion-free and flat over $W(k)$, so
$H^n$ commutes with both tensor products, and $c$ gives a $G_K$-equivariant, $\varphi$-compatible isomorphism of $\Bcris$-modules
\[
c^n\colon D\otimes_{K_0}\Bcris\xrightarrow{\sim}V\otimes_{\Q_\ell}\Bcris\qquad(D=H^n(\RG_{\rm crys}(Z_0))\otimes\Q).
\]

\emph{Step 3 (invariants and dimension).} $\Bcris^{G_K}=K_0$ \cite[Exp.~III, Prop.~5.1.2~(i), p.~155]{Fontaine1994}. Choose a $K_0$-basis
$(d_\lambda)$ of $D$; $D\otimes_{K_0}\Bcris=\bigoplus_\lambda d_\lambda\otimes\Bcris$ with $G_K$ acting on each summand through $\Bcris$, so its
$G_K$-invariants are $\bigoplus_\lambda d_\lambda\otimes K_0=D$. Hence $c^n$ restricts to a $K_0$-linear bijection
$D\xrightarrow{\sim}(V\otimes\Bcris)^{G_K}=\Dcris(V)$, carrying $\varphi_{\rm crys}$ to $1\otimes\varphi$ restricted to $\Dcris(V)$
(this is $\varphi_D=\varphi\otimes1$ of \ref{p8:coh:D2} after the swap $V\otimes\Bcris=\Bcris\otimes V$). The
$\Bcris$-module $D\otimes_{K_0}\Bcris$ is free on $(d_\lambda)$, and $V\otimes\Bcris$ is free of rank $\dim V$ (finite by
\cref{p8:coh:prop:fin}); a nonzero commutative ring has invariant basis number, so $\dim_{K_0}D=\dim V$. Thus $\dim_{K_0}\Dcris(V)=\dim_{\Q_\ell}V$:
$V$ is crystalline in the sense of \ref{p8:coh:D1}, and crystalline in the formal proof's sense by \cref{p8:coh:lem:dict}\ref{p8:coh:D1}.
\end{proof}

\begin{remark}[What I10 may cite from here]\label{p8:cohB:rem:I10}
For I10 (\cref{p8:crB:thm:I10}): (1) $\VV^n(Z)|_{D_A}$ is crystalline, and $\Dcris(\VV^n(Z))=(\Bcris\otimes\VV^n(Z))^{G_K}=
(\Bmax\otimes\VV^n(Z))^{G_K}$ (\ref{p8:coh:D1}) is identified, \emph{with Frobenius}, with $D=H^n(\RG_{\rm crys}(Z_0))[1/\ell]$, the absolute
crystalline cohomology of the special fibre in the sense of [C] 1.12 (\cref{p8:cohB:thm:I9}); the isomorphism is the restriction of
[C]'s $C_{\rm crys}$ and is covariant in $\VV$ (no dual). (2) [C]'s crystalline site is the \emph{\'etale} log crystalline site of [C] 1.5
(p.~6: objects $(U,T)$ with $U$ \'etale over $Z$), with trivial log structure here; its identification with Berthelot's (Zariski) crystalline
cohomology $H^n_{\rm crys}(Z_0/W(k))$
is \emph{not} in [C]; [C] does give, rationally, $D\otimes_{K_0}K\cong H^n_{\rm dR}(X_K/K)$ through $\iota_{\rm dR}$ of (1.16.3) (p.~25) and 3.3(iii)
(the twist $\tau_K$ being trivial as $N=0$, as in Step~2 of \cref{p8:cohB:thm:I9}), but not its identification with the Berthelot--Ogus isomorphism
(\cref{p8:cohB:rem:ledger}, \ref{p8:cohB:M5}). If I10 needs Berthelot's cohomology, the integral de Rham side or the Berthelot--Ogus isomorphism, it must supply them.
(3) Functoriality:
$C_{\rm crys}$ is expected to commute with pull-back along morphisms of smooth proper $\cO_K$-schemes (from \cref{p8:cohB:lem:transport}(d) for
$\rho_{\rm HK}$ and a naturality of [C] 2.6 that [C] does not state; [C] defines (2.6.1) through a choice of $h$-hypercovering); not proved here. This is
not needed for I9 and is not claimed for the cover $W$, which has bad reduction at $w$. The Hecke form of I10 is as stated in
\cref{p8:coh:rem:I10}~(2), with \cref{p8:cohB:thm:I9} in place of BMS.
\end{remark}

\subsection{I11: the Hodge--Tate link}\label{p8:cohB:sec:I11}
For a smooth projective $E$-variety $Y$ and a field $F\supseteq E$ we write $H^q(Y_F,\Om^h)=H^q(Y_F,\Om^h_{Y_F/F})=H^q(Y,\Om^h)\otimes_EF$.
Filtrations: $\BdR$ carries $\mathrm{Fil}^m\BdR=t^m\Bp_{\rm dR}$, and $\mathrm{gr}^m\BdR\cong\Cl(m)$ for all $m\in\Z$,
$G_K$-equivariantly
\cite[Exp.~II, 1.5.5, p.~73, and 1.5.7, p.~74]{FontaineExpII1994}; under [B] (1.5.1) this is the filtration by powers of $m_{\rm dR}$
used in [B] (1.5, p.~5; 3.6, p.~14). In [B] (3.6.1) the filtration on $\RG_{\rm dR}(X)\otimes_{\Kb}\BdR$ is the tensor-product filtration
$F^m=\sum_jF^j\RG_{\rm dR}(X)\otimes\mathrm{Fil}^{m-j}\BdR$
(cf.\ the bigraded map in [B] 3.6(c), p.~16)
(the filtrations of (0.3), p.~1, ``coming from the filtration of $\BdR$ \dots\ and the
Hodge--Deligne filtration''), and on $\RG_\et(X,\Q_p)\otimes\BdR$ it is $\RG_\et\otimes\mathrm{Fil}^m\BdR$.

\begin{proposition}[\GeometryTag{HOD}\enspace Hodge--Tate decomposition from {[B]}]\label{p8:cohB:prop:HT}
Let $X_K$ be a smooth projective $K$-variety, $X=X_K\otimes_K\Qlbar$. For every $n$ there is a $\Cl$-linear isomorphism
\[
\alpha_{X_K}\colon\Cl\otimes_{\Q_\ell}H^n(\RG_\et(X,\Q_\ell))\xrightarrow{\ \sim\ }\bigoplus_{j=0}^{n}H^{n-j}(X_K,\Om^j)\otimes_K\Cl(-j)
\]
such that \textup{(i)} $\alpha_{X_K}$ is $G_K$-equivariant, $G_K$ acting on the left by $\sigma\otimes\rho(\sigma)$ and on the right through
$\Cl(-j)$ only; \textup{(ii)} for every morphism $u\colon X'_K\to X_K$ of smooth projective $K$-varieties,
$\alpha_{X'_K}\circ(1\otimes u^*)=\bigl(\bigoplus_ju^*\otimes1\bigr)\circ\alpha_{X_K}$.
\end{proposition}
\begin{proof}
\emph{Step 1 (the filtered comparison).} [B] Theorem 3.6 (p.~14, proof pp.~14--16; for smooth projective $X$, case (c), p.~16): the
$\BdR$-linear extension $\rho\colon\RG_{\rm dR}(X)\otimes_{\Kb}\BdR\to\RG_\et(X,\Q_p)\otimes_{\Q_p}\BdR$ of (3.5.4) is a filtered
quasi-isomorphism. As [B] treats filtered complexes as projective systems of quotients modulo $F^i$ (1.2, p.~4; 3.3, p.~12), this means that
$\rho$ induces quasi-isomorphisms modulo every $F^i$; hence, by the five lemma applied to $0\to F^m/F^{m+1}\to(\cdot)/F^{m+1}\to(\cdot)/F^m\to0$,
on every $\mathrm{gr}^m$.
If ``filtered quasi-isomorphism'' is read instead as ``quasi-isomorphism on every $F^i$'', the five lemma applied to
$0\to F^{m+1}\to F^m\to\mathrm{gr}^m\to0$ gives the same conclusion, so the deduction does not depend on the reading.
If $X$ is not connected, $X$ is the disjoint union of its connected components $X_c$ (open and closed, smooth projective);
both sides of $\rho$ are the products of those for the $X_c$ (via the restrictions along $X_c\hookrightarrow X$), and $\rho$ commutes with these
restrictions (\cref{p8:cohB:lem:transport}(d)); [B]'s case (c), which uses the top degree $2\dim X$, applies to each $X_c$.

\emph{Step 2 (the graded pieces).} By [B] Prop.~3.4~(i) (p.~13) for the nc-pair $(X,X)$, $\RG_{\rm dR}(X)$ is filtered quasi-isomorphic to
$\RG(X,\Om^\cdot_{X/\Kb})$ with the Hodge filtration $F^j=\Om^{\ge j}$ (3.1, p.~11; 3.4, p.~13); this rests on Deligne's mixed Hodge theory
(\cref{p8:cohB:rem:ledger}, \ref{p8:cohB:M1}). Represent it by a filtered complex of $\Kb$-vector spaces (e.g.\ \v Cech complexes on a finite affine cover,
filtered by the degree in $\Om$); tensoring over the field $\Kb$ with the filtered $\BdR$ preserves filtered quasi-isomorphisms (on
$\mathrm{gr}$ it is $\bigoplus\mathrm{gr}\otimes\mathrm{gr}$, see the next formula). The filtration is finite and termwise split, so termwise
$\mathrm{gr}^0(\RG_{\rm dR}(X)\otimes\BdR)=\bigoplus_j\mathrm{gr}^j\RG_{\rm dR}(X)\otimes_{\Kb}\mathrm{gr}^{-j}\BdR$, with
$\mathrm{gr}^j\RG_{\rm dR}(X)=\RG(X,\Om^j_{X/\Kb})[-j]$ and $\mathrm{gr}^{-j}\BdR\cong\Cl(-j)$. On the other side
$\mathrm{gr}^0(\RG_\et\otimes\BdR)=\RG_\et(X,\Q_p)\otimes_{\Q_p}\Cl$. Taking $H^n$ (tensor products over fields are exact):
\[
H^n(\mathrm{gr}^0\rho)\colon\ \bigoplus_jH^{n-j}(X,\Om^j_{X/\Kb})\otimes_{\Kb}\Cl(-j)\xrightarrow{\ \sim\ }H^n(\RG_\et(X,\Q_\ell))\otimes_{\Q_\ell}\Cl .
\]
By flat base change $H^{n-j}(X,\Om^j_{X/\Kb})\otimes_{\Kb}\Cl(-j)=H^{n-j}(X_K,\Om^j)\otimes_K\Cl(-j)$. Put
$\alpha_{X_K}:=H^n(\mathrm{gr}^0\rho)^{-1}$ (direction: from the \'etale side to Hodge cohomology,
as required by \cref{p8:cohB:thm:I11}). Only
$j\le\dim X$ and $n-j\ge0$ contribute. No degeneration of the Hodge-to-de Rham spectral sequence is used in this deduction (it is used inside
[B]'s proof of case (c), through Prop.~3.4~(ii); \cref{p8:cohB:rem:ledger}, \ref{p8:cohB:M1}--\ref{p8:cohB:M2}).

\emph{Step 3 (equivariance and naturality).} By \cref{p8:cohB:lem:transport}(c),(d), $\rho$ commutes with $\sigma^\sharp$ and with $u^*$, and the
identification of Step~2 does too, $\sigma^\sharp$ acting on $\RG(X_K,\Om^\cdot)\otimes_K\Kb$ as $1\otimes\sigma$ and on $\BdR$ by Fontaine's action;
$u^*$ preserves the Hodge filtrations ($u^*\Om^{\ge j}\subseteq\Om^{\ge j}$) and the filtration of $\BdR$. So $\mathrm{gr}^0\rho$, hence
$\alpha_{X_K}$, commutes with them: on the right of the display, $\sigma$ acts by $1\otimes\sigma$, which on $H^{n-j}(X_K,\Om^j)\otimes_K\Cl(-j)$ is the
action through $\Cl(-j)$ only; $u$ acts by $u^*\otimes1$. On the left, $\sigma$ acts by $\rho(\sigma)\otimes\sigma$ (\cref{p8:cohB:lem:transport}(b)).
\end{proof}

\begin{theorem}[\GeometryTag{HOD}\enspace Hodge--Tate link]\label{p8:cohB:thm:I11}
Let $w$, $A$, $(e,j)$, $K$ be as in \cref{p8:cohB:thm:I9}, and let $\varepsilon\colon\C\to\Qlbar$ be a field isomorphism with
$\varepsilon(\sigma_\infty(y))=e(y)$ for $y\in E$. Let $q,h\ge0$ and $x\in H^q(Z_E,\Om^h)$. Then there is $v\in\Cl\otimes_{\Q_\ell}\VV^{q+h}(Z)$
such that
\textup{(a)} $v$ has Hodge--Tate weight $h$ for $D_A$: $(j(g)\otimes\rho_Z(g))v=\chi(j(g))^{-h}v$ for all $g\in D_A$;
\textup{(b)} for every proper $R$-scheme $W$ with $W_E$ smooth projective \textup{(}e.g.\ $W=W_i$, \ref{p8:coh:A2}\textup{)} there is an additive
map $\Theta_W\colon\Cl\otimes\VV^{q+h}(W)\to H^q(W_\C,\Om^h)$ with $\Theta_W(ay)=\varepsilon^{-1}(a)\Theta_W(y)$ for $a\in\Qlbar$, such that
\[\Theta_W\bigl((1\otimes u^*)v\bigr)=(u_E^*x)_\C\qquad\text{for every morphism }u\colon W\to Z\text{ over }R.\]
The map $\Theta_W$ goes from the $\ell$-adic side to Hodge cohomology over $\C$; nothing is asserted about a map in the opposite direction, and
$\Theta_W$ is not claimed to be injective. $\Theta_W$ depends on choices made in the proof, but not on $u$.
\end{theorem}
\begin{proof}
\emph{Step 1 (identifications).} For a smooth projective $E$-variety $Y$ ($Y=Z_E$ or $W_E$) put $Y_K=Y\times_{E,e}K$ and $X=Y_K\otimes_K\Qlbar$. By
\cref{p8:cohB:lem:et} (applied to the proper $R$-scheme with generic fibre $Y$), $\VV^n(\cdot)|_{D_A}\cong H^n(\RG_\et(X,\Q_\ell))$ through $j$, naturally
for morphisms over $R$; and $H^{n-j}(Y_K,\Om^j)=H^{n-j}(Y,\Om^j)\otimes_{E,e}K$ by flat base change \cite[Tag~02KH]{Stacks},
\cite[Tag~01V0]{Stacks}. With \cref{p8:cohB:prop:HT} we get $G_K$-equivariant $\Cl$-linear isomorphisms
\[\alpha_Y\colon\Cl\otimes\VV^n(Y)\xrightarrow{\sim}\bigoplus_jH^{n-j}(Y,\Om^j)\otimes_{E,e}\Cl(-j),\]
and for $u\colon W\to Z$ over $R$ (generic fibre $u_E$, a morphism of smooth projective $E$-varieties, base changed to $K$) $\alpha_W\circ(1\otimes u^*)
=(\bigoplus_ju_E^*\otimes1)\circ\alpha_Z$ by \cref{p8:cohB:prop:HT}(ii) and the naturality of the identifications.

\emph{Step 2 ($v$).} Fix a compatible system of $\ell$-power roots of unity in $\Qlbar$; it gives a basis $e_{-h}$ of $\Q_\ell(-h)$ with
$g\,e_{-h}=\chi(g)^{-h}e_{-h}$. Put $v=\alpha_Z^{-1}(x\otimes1\otimes e_{-h})$, with $x\otimes1\otimes e_{-h}$ in the summand $j=h$, $n=q+h$. By
\cref{p8:cohB:prop:HT}(i), $G_K$ acts on that summand through $\Cl(-h)$ only, so $g(x\otimes1\otimes e_{-h})=\chi(g)^{-h}(x\otimes1\otimes e_{-h})$; as
$\alpha_Z$ is equivariant, (a) follows (read through $j$).

\emph{Step 3 ($\Theta_W$).} Let $\mathrm{pr}_h$ be the projection to the summand $j=h$ followed by $c\otimes e_{-h}\mapsto c$, a $\Cl$-linear map
onto $M\otimes_{E,e}\Cl$, $M=H^q(W_E,\Om^h)$; put $\beta_W=\mathrm{pr}_h\circ\alpha_W$. By Step~1, $\beta_W((1\otimes u^*)v)=u_E^*x\otimes1$. The
$E$-space $M$ is finite-dimensional, so $M\otimes_{E,e}\Qlbar\subseteq M\otimes_{E,e}\Cl$; choose a $\Qlbar$-linear retraction $r$ of this inclusion
(a complement exists). As $\varepsilon^{-1}\colon\Qlbar\to\C$ is a field isomorphism with $\varepsilon^{-1}\circ e=\sigma_\infty$ on $E$,
$1\otimes\varepsilon^{-1}\colon M\otimes_{E,e}\Qlbar\to M\otimes_{E,\sigma_\infty}\C=H^q(W_\C,\Om^h)$ is a well-defined bijection, semilinear for
$\varepsilon^{-1}$. Put $\Theta_W=(1\otimes\varepsilon^{-1})\circ r\circ\beta_W$. It is additive, $\Theta_W(ay)=\varepsilon^{-1}(a)\Theta_W(y)$ for
$a\in\Qlbar$ (as $\beta_W$ and $r$ are $\Qlbar$-linear), and $\Theta_W((1\otimes u^*)v)=(1\otimes\varepsilon^{-1})(u_E^*x\otimes1)=(u_E^*x)_\C$.
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\enspace Relation transport; morphisms suffice]\label{p8:cohB:cor:transport}
In the situation of \cref{p8:cohB:thm:I11}, let $u_1,\dots,u_r\colon W\to Z$ be morphisms over $R$ and $b_1,\dots,b_r\in\Qlbar$. If
$\sum_ib_i(1\otimes u_i^*)v=0$, then $\sum_i\varepsilon^{-1}(b_i)\,(u_{i,E}^*x)_\C=0$ in $H^q(W_\C,\Om^h)$. In the formal proof this is applied with $W=W_i$, the $u_i$ the legs $p_g$, the Hodge class $m_\alpha^*x$ in place of $x$, and
$\sum_ib_iu_i^*=\sum_gb'_g\,p_g^*\circ c(T)$ on $\VV^{q+h}(Z)$, where $c(T)$ is a combination of Hecke operators killing the weight-$h$ vectors; so
only pull-backs along \emph{morphisms} $W_i\to Z$ occur, and no functoriality for correspondences is used.
\end{corollary}
\begin{proof}
Apply $\Theta_W$, which is additive and $\varepsilon^{-1}$-semilinear for $\Qlbar$-scalars.
For the consumer: the Hecke operator $T(w,j)$ on
$\VV^n(Z)$ is \emph{defined} by $\pi^*T(w,j)=\sum_{\dim U=j}p_{g_U}^*$, which
makes sense by \cref{p8:coh:prop:descent} (the right side is $\Delta$-invariant by \cref{p8:mod:thm:I2}(b) together with the left $K(\mathfrak N)$-invariance of the coset function of $\tau_{w,j}$, which follows from
(H1) of Input~H in \S\ref{p8:sd2:sec:occurs}; written out in \cref{p8:sd5:lem:hecke});
words in the $T$'s and the coset sums over $b$ are then rewritten as sums of pull-backs along legs at a deep level (as proved for $\VV^n$ in \cref{p8:sd5:lem:words}). Since $c(T)v=0$ ($c(T)$ commutes with $D_A$, so it preserves weight-$h$ vectors, and kills
them by hypothesis), $\sum_gb'_g(1\otimes p_g^*)(c(T)v)=0$, and the corollary gives $\sum_g\varepsilon^{-1}(b'_g)(p_{g,E}^*m_{\alpha,E}^*x)_\C=0$ (after rewriting back), which is the vanishing hypothesis of the formal proof's Lefschetz argument in the form required by I12.
\end{proof}

\begin{remark}[What the formal proof does, I11; interface with I12]\label{p8:cohB:rem:I11}
Unchanged from \cref{p8:coh:rem:I11}: the formal proof's $\lambda_h$ (target: its pair cohomology) is replaced by base change of Hodge cohomology to $\C$, and the
existence of $v$ by the Hodge--Tate decomposition, now taken from $\mathrm{gr}^0$ of Beilinson's filtered comparison rather than from Scholze's
Theorem~8.4; for I12 the delivered hypothesis is $\sum_i\varepsilon^{-1}(b_i)(u_{i,E}^*x)_\C=0$ in $H^q(W_\C,\Om^h)$ for all $x$, $q\le d$. The
standard route uses the decomposition for $W_K$, which has bad reduction at $w$; [B] needs no reduction hypothesis (it applies to every
$X\in\Var_{\Kb}$, and the case used is smooth projective), which is why the crystalline comparison is \emph{not} used for I11.
\end{remark}

\subsection{Comparison dependencies}\label{p8:cohB:sec:ledger}

\begin{remark}[Sources and dependencies]\label{p8:cohB:rem:ledger}
Depth-one rule: a cited item counts when it was read with its hypotheses and the source proves it; results imported by that proof are not
chased. Below, places where the cited proofs print ``left to the reader'', ``evident(ly)'', ``exactly as in'', ``clear'' or ``standard'' for
a step this case uses.
\begin{enumerate}[label=\textup{(W\arabic*)}]
\item\label{p8:cohB:W1} [B] 2.5, p.~10: the base property in the two $\Kb$-settings (arithmetic and geometric), ``leaving the two other
settings for the reader''. Used (definition of $\mathcal A^\natural_{\rm dR}$, $\mathcal A_{\rm cris}$; of $\mathcal A_{\rm dR}$ and $\RG_{\rm dR}(X)$ in
[B] 3.4). \emph{Written}: \cref{p8:cohB:lem:base}, Steps~1--3.
\item\label{p8:cohB:W2} [B] Remark (i) in 3.5, p.~14 (``$\rho^+$ is evidently compatible'' with the Galois action), and [C] 3.1, p.~32 (stated
without argument). Used (equivariance in I9 and I11). \emph{Written}: \cref{p8:cohB:lem:transport}.
\item\label{p8:cohB:W3} [C] 3.2, cases (d), (e), p.~34 (``Checked exactly as in [B] 3.6''). \emph{Not used} (projective case (c) suffices).
\item\label{p8:cohB:W4} [B] Remarks (iii), (iv) in 2.5 and Remark in 2.6 (p.~11), printed without proof (as is Exercise~(i) in 2.1, p.~8, of the
same kind): comparison of $h$-sheafifications over the categories of pairs of (2.2.1), in particular along the generic-fibre functor
$\Var^{ss}_{\Kb}\to\Var^{nc}_{\Kb}$. Used in [B] (3.5.2) (definition of $\rho_{\rm dR}$, hence I11) and in [C] (2.5.1) ($\iota_{\rm dR}$, used
in the proof of [C] 2.6, hence 3.3(ii)--(iii) and I9). \emph{Written} for the $\Kb$-setting: \cref{p8:cohB:lem:sheafcomp} (with
\ref{p8:cohB:M6}, sheafification on the categories of pairs); the $K$-setting and Remark (iv) are not used.
\item\label{p8:cohB:W5} [C] 3.3(iii), p.~35: the $\varphi$- and $\Gal(\Kb/K)$-compatibility of the rewritten $C_{\rm crys}$ is not
restated; assembled in Step~2 of \cref{p8:cohB:thm:I9} from [C] 3.1, (3.3.1), 3.3(ii),
1.15 proof of (i) and (1.15.3), with the $\varphi$-compatibility of the base change as dependency \ref{p8:cohB:M8}.
The assembled form is the one consumed by I10 (\cref{p8:cohB:rem:I10}~(1)); it is the only place where this text, not [C], supplies the
statement of $C_{\rm crys}$ with Frobenius and Galois action.
\item\label{p8:cohB:W6} [C] 2.5, p.~31, parenthesis after (2.5.1): the Fontaine--Hyodo--Kato twists $\tau_{B^+_{\rm crys}}$, $\tau_{\Kb}$
``commute with the passage to $h$-sheafification and $R\Gamma$'', printed without proof. Used in (2.5.1), hence in the definition of
$\rho_{\rm HK}$ (3.1.2) and in the proof of [C] 2.6 (p.~32), hence in Step~2 of \cref{p8:cohB:thm:I9}.
\emph{Written}: \cref{p8:crB:rem:twist} (\ref{p8:cohB:M7}, closed).
\end{enumerate}
\textbf{Recorded dependencies and closed items.} \ref{p8:cohB:M1}, \ref{p8:cohB:M2}, \ref{p8:cohB:M4}, \ref{p8:cohB:M6} and \ref{p8:cohB:M8} are recorded dependencies (class~C: established mathematics on which a
cited proof rests, not re-proved here); \ref{p8:cohB:M3} and \ref{p8:cohB:M7} are closed by proofs in this text, and \ref{p8:cohB:M5} by \cref{p8:crB:cor:bridge}. No item of this list is
of class A or B.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{p8:cohB:M1} \emph{Recorded dependency (class~C).} [B] Prop.~3.4 (p.~13; $K$ there is any field of characteristic~$0$, here $\Kb=\Qlbar$), for smooth
projective $X$.
\emph{What is used.} (1) Part~(i) for the nc-pair $(X,X)$ ([B] 2.2(a), p.~8; the divisor is empty, so $\Om^\cdot_{(X,X)}=\Om^\cdot_{X/\Kb}$
with $F^j=\Om^{\ge j}$): the canonical map $\RG(X,\Om^\cdot_{X/\Kb})\to\RG_{\rm dR}(X)=\RG(X_h,\mathcal A_{\rm dR})$ is a filtered
quasi-isomorphism. Taking $\mathrm{gr}^j$ gives $\mathrm{gr}^j\RG_{\rm dR}(X)\cong\RG(X,\Om^j)[-j]$, which Step~2 of \cref{p8:cohB:prop:HT}
consumes directly. The non-filtered form also enters [C] Prop.~2.5~(i) (p.~31: ``by usual mixed Hodge theory (see (i) of the proposition
in [B] 3.4)'') and the proof of [C] 2.6 (p.~32: ``$\RG(X,\Om^\cdot_{X/\Kb})=\RG_{\rm dR}(X)$''), on the chain of I9; there it is an import.
(2) Part~(ii), through the proof of [B] Thm.~3.6~(c) (p.~16), which works with $\mathrm{gr}_FH^*_{\rm dR}(X)$ and ends ``Since
$\dim_{\Kb}H^*_{\rm dR}(X)=\dim_{\Q_p}H^*_\et(X,\Q_p)$, we are done'': both assertions of (ii), recorded as \ref{p8:cohB:M2}.
(3) Part~(iii) for smooth projective $X$: with the constant hypercovering by the nc-pair $(X,X)$ its map is the non-filtered form of (1)
(\cref{p8:crB:lem:nat}); its printed proof (p.~13) is the same chain (``by the cohomological descent (since
$R\Gamma(X,\Omega^\cdot_X)\to R\Gamma(X_{\rm cl},\C)$)''). Used in \cref{p8:crB:sec} (\cref{p8:crB:lem:nat}, \cref{p8:crB:def:kappa}) for I10.
\emph{Dependency note.} This rests on [B] Prop.~3.4~(i)--(iii) as stated and proved on p.~13, applied to the nc-pair $(X,X)$ ([B] 2.2(a), p.~8).
Its proof there uses, and we do not re-prove: the Lefschetz principle (``we can assume that $K=\C$''; this includes the invariance of
$\RG(X_h,\mathcal A_{\rm dR})$ under extension of algebraically closed fields of characteristic~$0$); the comparison over $\C$ ``by [Gr]'' (not held);
cohomological descent along $h$-hypercoverings by nc-pairs (footnote~14, p.~13, via the Remark in 2.4, p.~10, with [SV]~10.4, not held); and
Deligne's mixed Hodge theory, [D]${}=$\cite{DeligneHodgeIII} (the Hodge filtration through proper smooth simplicial resolutions, \S8.3, resting on
the cohomological descent of SGA~4, V~bis, summarised in its \S\S5--6). Huber--J\"order \cite{HuberJoerderArXiv} (below [HJ]) do not give an
independent proof: they do not treat forms with log poles (p.~3), and $\mathrm{gr}^j\mathcal A_{\rm dR}$ is not $\Om^j_h[-j]$ (for
$(\mathbb G_m,\mathbb P^1)$ the two give $\Kb$ and $\Kb[t,t^{-1}]$ in degree~$0$, by [B] Prop.~3.4~(i) and [HJ] Cor.~6.5, p.~18).
Consumed directly by I11 (Step~2 of \cref{p8:cohB:prop:HT}); in its non-filtered form, (1) and (3), it enters I9 and I10 as an import.
\item\label{p8:cohB:M2} \emph{Recorded dependency (class~C).} [B] Prop.~3.4~(ii) (p.~13): strictness of the Hodge filtration (``follows from mixed Hodge theory'', [D]) and
$\dim_{\Kb}H^i_{\rm dR}(X)=\dim H^i_\et(X,\Q_p)$ (``clear'' after the reduction to $\C$). Used inside the proof of [B] 3.6~(c) (p.~16) and, through
[C] Prop.~2.5~(ii) (p.~31), inside [C] 3.2~(c) (p.~34). The dimension equality needs, besides [Gr] (cited), the comparison of \'etale with singular
cohomology over $\C$ and the invariance of \'etale cohomology under extension of algebraically closed fields (the latter is
\cite[Tag~0DDG]{Stacks}); the comparison is not cited in [B] and not held (Artin's comparison theorem, SGA~4~XVI, from memory).
\emph{Dependency note.} This rests on [B] Prop.~3.4~(ii), whose proof there uses mixed Hodge theory [D], [Gr] and the comparison just named;
these are imports of the cited proofs, not re-proved here.
\item\label{p8:cohB:M3} \emph{Closed; no longer marked.} [C] 3.3(iii), p.~35, asserts without argument that a smooth model is in the
situation of [C] 2.6 with $M_{00}$ trivial (``E.g.\ this happens if $X$ is smooth proper and $X_K$ has smooth model $Z$: then the log
structure $M_{00}$ is trivial''). This is now proved in \cref{p8:cohB:lem:strict}.
The proof uses Kato's definitions \cite{KatoLogFI}: (1.1)--(1.6), (2.1)--(2.3), (3.2)--(3.3), (4.1)(1), (4.3), (4.6)--(4.8),
pp.~192--210; the statements of [K] used there that are printed without proof --- the universal property in (1.3), (1.4), (1.4.2) and
the universality in (1.6) --- are checked in the proof, and (2.4.1), (2.4.2) (``proved easily'') and the equivalence of (4.1)(2) (``We omit
the proof'', p.~207) are not used. It also uses the lifting property of
smooth morphisms \cite[\S2.2, Prop.~6, pp.~37--39]{BLR1990} and \S2.2, Prop.~15, \S2.4, Prop.~8, pp.~43--44, 53--54
and SGA~1, Exp.~II, D\'ef.~1.1, Th.~2.1 (the notion of smoothness). Kato's own statements of the two key facts are printed without proof:
Prop.~(3.8), p.~203 (strict with smooth underlying morphism implies log smooth; ``Proof.~Exercise''), and the chart criterion after (4.8),
p.~210 (Cartier type). Both are therefore written out, for strict morphisms, in parts (b) and (c) of the lemma.
\item\label{p8:cohB:M4} \emph{Recorded dependency (class~C).} Gysin isomorphisms (with supports, via deformation to the normal cone) and non-degeneracy of Poincar\'e duality
for \'etale and algebraic de Rham cohomology of smooth projective varieties over $\Kb$: called ``standard'' without citation in [C] 3.2(b),(c)
(pp.~33--34) and used without comment in [B] 3.6(b),(c) (``There is a similar diagram for the $\Q_p$-cohomology'', p.~15).
\emph{Dependency note.} These are classical facts used inside the cited proofs of [C] 3.2 and [B] 3.6 (imports of the cited proofs), not
re-proved here.
\item\label{p8:cohB:M5} \emph{Discharged; no longer marked.} The identification of [C]'s absolute \'etale log crystalline cohomology
of $Z_0$ (trivial log structure; [C] 1.5, p.~6) with Berthelot's $H^n_{\rm crys}(Z_0/W(k))$, and of [C]'s rational de Rham comparison
$D\otimes_{K_0}K\cong H^n_{\rm dR}(X_K/K)$ (through $\iota_{\rm dR}$ of (1.16.3), p.~25, and 3.3(iii)) with the Berthelot--Ogus
isomorphism, is proved in \cref{p8:crB:cor:bridge} ($\kappa^B=\sigma_{\rm crys}^{-1}$). No integral Berthelot--Ogus statement is
claimed. Not used for I9.
\item\label{p8:cohB:M6} \emph{Recorded dependency (class~C).} For a Grothendieck topology given by covering sieves on an essentially small category (here the
$\varphi$-induced topologies of [B] 2.1 on the categories of pairs of (2.2.1)): existence of the associated sheaf and its universal property
(left adjoint to the inclusion of sheaves into presheaves) for sheaves of sets and of abelian groups, and exactness of the associated-sheaf
functor on abelian presheaves.
Used in the proof of \cref{p8:cohB:lem:sheafcomp}(b), in \cref{p8:crB:rem:twist} (sheafification of $\mathcal A_{\rm HK}$ on
$\mathrm{Var}^{ss}_{\Kb}$ commutes with direct sums, and is exact), and implicitly in [B]'s proof of 2.1~(iii) (p.~7, ``the
usual adjoint functors'', $\varphi_sF=(\varphi_\cdot F)^\sim$) and in the definition (2.6.1). For sites in the sense of the Stacks Project
(covering families whose base changes exist), which includes $\Var_{\Kb h}$ but not, as far as shown here, the categories of pairs, the
universal property for sheaves of sets is \cite[Tag~00WH]{Stacks} (Proposition~7.10.12, with proof). The sieve-topology version, the abelian
version and exactness are in SGA~4, Exp.~II ([V1] of [B]; not held, item numbers from memory) and in the Stacks Project, chapter ``Sites
and Sheaves'' (the section on sheafification in a topology, and the lemma on exactness of sheafification; tags not known here, not
fetched).
\emph{Dependency note.} This is foundational topos theory (SGA~4, Exp.~II), applied to essentially small categories with topologies given by
sieves; it is not re-proved here.
\item\label{p8:cohB:M7} \emph{Closed; no longer marked.} [C] 2.5, p.~31: the commutation of the twists
$\tau_{B^+_{\rm crys}}$, $\tau_{\Kb}$ with $h$-sheafification and $R\Gamma$ (W6) is proved in \cref{p8:crB:rem:twist} (evaluation at a
point of the torsor, [C] Remark~(i) in 1.15, p.~24; sheafification as a left adjoint, \ref{p8:cohB:M6}; cohomology and direct sums,
\cite[Tag~0739, Lemma~21.16.1]{Stacks}). Used at depth one inside the construction of $\rho_{\rm HK}$ and of [C] 2.6, for I9.
\item\label{p8:cohB:M8} \emph{Recorded dependency (class~C).} [C] 3.3(iii), p.~35, and (1.11.1), p.~15: the Frobenius compatibility of the base-change isomorphisms (1.11.1) for morphisms of bases
compatible with Frobenius, in particular of the identification ``$Rf_{0\,{\rm crys}*}(\cO_{Z_{01}/\Z_p})$ is the constant crystal with
fiber $\RG_{\rm crys}(Z_{01},M_{00})$'', asserted with the pointer ``By the base change''; (1.11.1) does not mention $\varphi$.
\cref{p8:cohB:lem:strict} proves only the hypotheses of 3.3(iii). Used for the Frobenius clause of \cref{p8:cohB:thm:I9} and, in
\cref{p8:crB:sec}, for $h_Z$ as a map of $\varphi$-modules and in \cref{p8:crB:prop:rigid}(b) (hence for I10); not for crystallinity.
\emph{Dependency note.} The compatibility is part of what [C] states: [C] 1.14 (p.~19) gives the pull-back of Frobenius modules along
$\varphi$-compatible maps, compatible with the pull-back of 1.5, and [C] 1.16, Remark~(i) (p.~25), and 3.3(iii) (p.~35) use the base change
(1.11.1) as a map of Frobenius modules. All bases here lie over $\mathrm{Spf}\,\Z_p$ with $\varphi=\mathrm{id}$ on $\Z_p$ ([C] p.~24,
footnote~37). It rests on the naturality of the pull-back maps (1.11.1) for the commutative square $\theta\circ\mathrm{Fr}=\mathrm{Fr}\circ\theta$,
which [C] does not print and which is not re-proved here.
\end{enumerate}
Further exercises inside [C] \S1 (e.g.\ 1.15, Exercise on $R\mathrm{Hom}_{\varphi,N}$, p.~21; 1.17, Exercise on the universal property of $N_P$,
p.~26) are used in the proofs of the Hyodo--Kato theory on which [C] 3.2 rests (depth two from the citation); they are
not marked here. In [B] \S4 (Poincar\'e lemma) the appendix refers ``the reader to sections of [dJ2] for details'' (p.~22), an external import.
\end{remark}

\begin{remark}[Limits of BMS--Scholze comparison for I9 and I11]\label{p8:cohB:rem:abandoned}
The first version cited Bhatt--Morrow--Scholze \cite[Thm.~14.6~(i), p.~121]{BMS2018} for I9 and
Scholze's Hodge--Tate decomposition \cite[Thm.~8.4, p.~48]{Scholze2013} for I11. Both are theorems about formal schemes and rigid-analytic
varieties; the passage to the algebraic objects of the seed and the naturality needed by I11 accumulated the following marks, none of which
concerns the formal proof's objects specifically:
$(Y^{\rm an})_C\cong(Y_C)^{\rm an}$ and properness and smoothness of $Y^{\rm an}$ (Huber's fibre products of [Hu, 3.8], not held; Huber,
Lemma~3.7.3, p.~227, ``(5.7.3.ii)'' not read);
generic fibre of the formal completion $=$ analytification (Huber, Prop.~1.9.6, p.~98: introduced by ``One can easily prove'', no proof);
rigid GAGA for $H^q(\Om^h)$ (Scholze, Thm.~9.1~(ii), p.~53, referring to K\"opf's thesis and Abbes' book, neither held);
The naturality requirement: naturality of the Hodge--Tate decomposition, not stated in Scholze's paper; its verification in the earlier route rested on Huber's base-change facts (Prop.~1.6.7, p.~79, ``can be proved similarly as for schemes'';
Cor.~1.2.3, p.~49, ``cf.\ proof of [Hu, 3.9.i]''), on the existence of the connection on the corrected $\mathcal O\mathbb B^+_{\rm dR}$ (Scholze's
corrigendum, p.~2, does not mention it; BMS pp.~47--48 and footnote~11 only describe it), and on Scholze's Prop.~3.15 (p.~19, ``One immediately
checks the following result'', no proof). Beilinson's theorems are stated for algebraic varieties over $\Kb$, are constructed functorially for all
morphisms of varieties, and need no analytification; re-basing removes all of these marks from the main line and replaces them by the two written
checks of \S\ref{p8:cohB:sec:checks} and the recorded dependencies (class~C) \ref{p8:cohB:M1}, \ref{p8:cohB:M2}, \ref{p8:cohB:M4}, \ref{p8:cohB:M6} and \ref{p8:cohB:M8} (three further items, \ref{p8:cohB:M3}, \ref{p8:cohB:M5} and \ref{p8:cohB:M7}, are
closed by \cref{p8:cohB:lem:strict}, \cref{p8:crB:cor:bridge} and \cref{p8:crB:rem:twist}).
For balance: BMS Thm.~14.6(i) gives the comparison directly with Berthelot's crystalline cohomology $H^i_{\rm crys}(\mathcal X_k/W(k))$,
compatibly with Galois action, Frobenius and the filtration (p.~121);
the Beilinson route gives the comparison with [C]'s own absolute crystalline complex, not with Berthelot's (\ref{p8:cohB:M5}), and nothing integral (BMS
Thm.~14.6(ii),(iii) has no counterpart in [B], [C]); and it rests, like any route, on deep inputs not chased here (de Jong's alterations;
the $p$-adic Poincar\'e lemma of [B] \S4, which comes from an assertion on $h$-sheafified coherent cohomology whose case $a=0$ is
``essentially theorem 8.0.1 from Bhatt's thesis'', [B] p.~2). Its identification with Berthelot's cohomology, where needed, is the business of the companion section
on I10, ``The crystalline congruence relation through Beilinson's comparison maps'' (\cref{p8:crB:sec}), not of this section.
The rigid-analytic route is set aside.
\end{remark}

\subsection{Comparison with the formal proof}\label{p8:cohB:sec:lean}
\emph{Departures from the formal proof}: as in \cref{p8:coh:rem:departures} (4), (5), with Beilinson's $C_{\rm crys}$ in place of BMS and $\mathrm{gr}^0$ of
Beilinson's $\rho_{\rm dR}$ in place of Scholze's decomposition; the formal proof uses neither (the formal proof's crystalline classes and $\lambda_h$ are its own).
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\tr}{\operatorname{tr}}
\newcommand{\whO}{\Omega}
\newcommand{\cHloc}{\mathcal H}
\newcommand{\whpr}{\mathrm{pr}}

\newcommand{\coef}[1]{[t^{#1}]}
\newcommand{\Tan}{T}
\newcommand{\Stacks}[1]{\cite[Tag~\href{https://stacks.math.columbia.edu/tag/#1}{#1}]{Stacks}}

\section{The vanishing half of the holomorphic Lefschetz formula for correspondences}\label{p8:wh:sec}

The proofs \cref{p8:wh:lem:transf,p8:wh:lem:symbpull,p8:wh:lem:kun0} are given here. This section replaces the formal proof's Lefschetz theorem and the parts of the formal proof's Hodge-cohomology and point-class blocks that it uses by an argument in ordinary coherent cohomology of smooth varieties (\cref{p8:wh:thm:half}). The link with the $\ell$-adic side (property I11) is not proved here and is supplied by \cref{p8:cohB:sec}; \S\ref{p8:wh:sec:interface} points to its result from Beilinson's comparison theorems, which supplies the hypothesis of \cref{p8:wh:thm:half}.

\phantomsection\label{p8:wh:sec:statement}

\emph{The field.} The argument lives over an algebraically closed field $k$; its characteristic plays no role (\cref{p8:wh:rem:char}).
In the application (\S\ref{p8:wh:sec:interface}) $k=\C$: the formal proof applies its theorem with $k=\C$, viewed inside $\overline{\Q}_\ell$ through a
chosen field isomorphism $\varepsilon\colon\C\cong\overline{\Q}_\ell$ compatible on the CM field $E$, and with $Z$, $W$, the legs and the
multiplication maps defined over the base ring $R_0\subset E$ (here written $R_0$ to free the letter $R$
for the formal proof in Lean). The hypothesis of the theorem is only needed for Hodge classes defined over $E$ (\cref{p8:wh:cor:descent}).

\emph{What is taken from I1--I4.} From I1--I2 (\cref{p8:sec:interface}): $Z$ is smooth and proper over $E$ of relative dimension $d$ (the Kuga--Sato
fibre power over the Shimura variety, $d=\dim$), the covers $W=W_i$ are projective over $R_0$, the legs $p_g\colon W\to Z$ and the multiplications
$m_\alpha\colon Z\to Z$ are morphisms over $R_0$, and the first leg $\pi=p_1\colon W\to Z$ is \emph{finite \'etale} over $E$ (the deck group acts simply
transitively on geometric fibres in characteristic $0$). Hence $W_k$ is smooth over $k$ of relative dimension $d$ (\'etale over the smooth $Z_k$);
this is all that is used about $W$: no statement about the singularities of $W_i$ over $R_0$ enters (\cref{p8:wh:rem:singular}). From I3--I4: at each
coincidence of $\pi$ and $u_g=m_{2\alpha}\circ p_g$ the tangent data of \cref{p8:wh:def:simple} exist with the explicit polynomial of I4, and
$P(1)\ne0$; these are inputs of the \emph{consumer}, not of the theorem, which is stated for arbitrary morphisms with simple coincidences.

\emph{Conventions.} For a scheme $V$ smooth over $k$ we write $\whO^p_V=\whO^p_{V/k}=\bigwedge^p\whO^1_{V/k}$ and call $H^q(V,\whO^p_V)$ the
\emph{Hodge cohomology} of $V$. ``$V$ is smooth of relative dimension $d$'' means: $V\to\Spec k$ is smooth and $\whO^1_{V/k}$ is locally free of
rank $d$; then $\dim_xV=d$ for every $x\in V$ \Stacks{02G1}. For a morphism $f\colon V'\to V$ of $k$-schemes let $c_f\colon f^*\whO^1_V\to\whO^1_{V'}$
be the map of \Stacks{01UV} (characterised by $f^*\dd h\mapsto\dd(f^*h)$), and define the \emph{Hodge pull-back}
\begin{equation}\label{p8:wh:eq:hpull}
f^\sharp\colon H^q(V,\whO^p_V)\xrightarrow{\ f^*\ }H^q(V',f^*\whO^p_V)\xrightarrow{\ \wedge^pc_f\ }H^q(V',\whO^p_{V'}),
\end{equation}
where the first arrow is the pull-back on cohomology of $\cO$-modules \cite[Tag~01FD, (20.14.1.2)]{Stacks}. By the characterisation in
\Stacks{01UV}, $c_{f\circ g}=c_g\circ g^*c_f$; with the functoriality of the first arrow this gives $(f\circ g)^\sharp=g^\sharp f^\sharp$. For
$\xi\in H^i(V,\whO^a_V)$, $\eta\in H^j(V,\whO^b_V)$ we write $\xi\wedge\eta\in H^{i+j}(V,\whO^{a+b}_V)$ for the image of the cup product
$\xi\cup\eta\in H^{i+j}(V,\whO^a_V\otimes\whO^b_V)$ \cite[Section~20.31, Tag~0FKU]{Stacks} under the wedge product; it is $k$-bilinear.

For $y\in V(k)$ let $\mathfrak m_y\subset\cO_{V,y}$ be the maximal ideal and $\Tan_yV=\Hom_k(\mathfrak m_y/\mathfrak m_y^2,k)$ the tangent space.
For a function $g$ near $y$ and $v\in\Tan_yV$ put $v(g)=v(g-g(y))$. A morphism $f\colon V'\to V$ with $f(y')=y$ has the differential
$\dd f_{y'}\colon\Tan_{y'}V'\to\Tan_yV$, $(\dd f_{y'}v)(g)=v(f^*g)$. Recall that $\Tan_yV$ is in bijection with the $k$-morphisms
$\Spec k[\epsilon]\to V$ ($\epsilon^2=0$) lifting $y$: such a morphism is a local $k$-algebra map $\cO_{V,y}\to k[\epsilon]$, i.e.\ $g\mapsto g(y)+D(g)\epsilon$
with $D$ a $k$-derivation into $k$, i.e.\ a linear form on $\mathfrak m_y/\mathfrak m_y^2$; under this bijection $\dd f$ is composition with $f$.

\begin{definition}[simple coincidences; local terms]\label{p8:wh:def:simple}
Let $W$, $Z$ be smooth $k$-schemes of relative dimension $d$, $Z$ separated, and $u,c\colon W\to Z$ morphisms. A \emph{coincidence} of $(u,c)$ is a
point $y\in W(k)$ with $u(y)=c(y)$. It is \emph{simple} if $\dd c_y\colon\Tan_yW\to\Tan_{c(y)}Z$ is bijective and, with
$A_y:=(\dd c_y)^{-1}\circ\dd u_y\in\End_k(\Tan_yW)$, $\det(1-A_y)\ne0$. Its \emph{local term of weight $p$} is
\[
e_p(u,c;y):=\coef p\,\frac{\det(1-tA_y)}{\det(1-A_y)}\in k,
\]
the coefficient of $t^p$ in this polynomial of degree $\le d$ in $t$; so $e_p=0$ for $p>d$.
\end{definition}

\begin{theorem}[\GeometryTag{GEO}\enspace vanishing half of the holomorphic Lefschetz formula]\label{p8:wh:thm:half}
Let $k$ be an algebraically closed field, $Z$ a smooth separated $k$-scheme of finite type and $W$ a smooth proper $k$-scheme, both of relative
dimension $d$. Let $(u_i)_{i\in I}$ be morphisms $W\to Z$, $(b_i)_{i\in I}$ elements of $k$ of which only finitely many are nonzero, and $h\ge0$ an integer.
Assume
\begin{equation}\label{p8:wh:eq:null}
\text{if }h\le d\text{, then}\quad\sum_{i\in I}b_i\,u_i^\sharp(x)=0\ \text{ in }H^q(W,\whO^h_W)\quad\text{for all }0\le q\le d\text{ and all }x\in H^q(Z,\whO^h_Z).
\end{equation}
Let $c\colon W\to Z$ be a morphism such that every coincidence of $(u_i,c)$ with $b_i\ne0$ is simple. Then the set $S$ of pairs $(i,y)$ with $b_i\ne0$
and $y$ a coincidence of $(u_i,c)$ is finite, and
\begin{equation}\label{p8:wh:eq:concl}
\sum_{(i,y)\in S}b_i\,e_h(u_i,c;y)=0 .
\end{equation}
\end{theorem}

The formal proof states its hypothesis for Hodge classes over a subfield $E$ and its tangent data in terms of points with values in square-zero extensions.
The next two statements translate; together with \cref{p8:wh:thm:half} they give the formal proof's statement in the form consumed
(\cref{p8:wh:rem:Rform}).

\begin{corollary}[\GeometryTag{GEO}\enspace hypothesis over a subfield]\label{p8:wh:cor:descent}
Let $E\subset k$ be a subfield, $Z_0$ a smooth separated $E$-scheme of finite type of relative dimension $d$, $Z=Z_0\times_E\Spec k$ with projection
$\varrho\colon Z\to Z_0$, and $W$, $u_i$, $b_i$, $h$ as in \cref{p8:wh:thm:half}, with $h\le d$ \textup{(}for $h>d$ the hypothesis
\eqref{p8:wh:eq:null} is void\textup{)}. If $\sum_ib_i\,u_i^\sharp(\varrho^\sharp x_0)=0$ for all $q\le d$ and
$x_0\in H^q(Z_0,\whO^h_{Z_0/E})$ (Hodge pull-back over $\Spec k\to\Spec E$, defined as in \eqref{p8:wh:eq:hpull} with $c_\varrho$ of \Stacks{01UV}),
then \eqref{p8:wh:eq:null} holds.
\end{corollary}

\begin{proof}
By \Stacks{01V0}, $c_\varrho\colon\varrho^*\whO^1_{Z_0/E}\to\whO^1_{Z/k}$ is an isomorphism, hence so is $\wedge^hc_\varrho$. By flat base change
\Stacks{02KH}(2) ($\Spec k\to\Spec E$ is flat, $Z_0$ is quasi-compact and quasi-separated) the map $x_0\otimes\lambda\mapsto\lambda\,\varrho^*x_0$,
$H^q(Z_0,\whO^h_{Z_0/E})\otimes_Ek\to H^q(Z,\varrho^*\whO^h_{Z_0/E})$, is bijective. So the $\varrho^\sharp x_0$ span $H^q(Z,\whO^h_Z)$ over $k$, and
the $k$-linear map $\sum_ib_iu_i^\sharp$ vanishes on a spanning set.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\enspace the formal proof's tangent data]\label{p8:wh:lem:Rtangent}
Let $W$, $Z$, $u$, $c$ be as in \cref{p8:wh:def:simple} and $y$ a coincidence. Suppose given a $k$-vector space $\Tan$ of dimension $d$, a
$k$-point $v$ of $W$ with values in the square-zero extension $k\oplus\Tan^\vee$ lifting $y$, an endomorphism $A$ of $\Tan$ and a polynomial $P\in k[t]$
such that, writing $f(x)\in W(k[\epsilon])$ for the image of $v$ under $\mathrm{id}\oplus\mathrm{ev}_x\colon k\oplus\Tan^\vee\to k\oplus k\epsilon$:
$x\mapsto c(f(x))$ is injective, $u(f(x))=c(f(Ax))$ for all $x\in\Tan$, and $P(t)=P(0)\det(1-tA)$ for all $t\in k$. If $P(1)\ne0$, then $y$ is a
simple coincidence and $\coef h P/P(1)=e_h(u,c;y)$ for every $h$.
\end{lemma}

\begin{proof}
As recalled above, a $k\oplus\Tan^\vee$-point lifting $y$ is a $k$-algebra map $g\mapsto g(y)+D(g)$ with $D$ a $k$-derivation $\cO_{W,y}\to\Tan^\vee$,
i.e.\ a linear map $\theta^\vee\colon\mathfrak m_y/\mathfrak m_y^2\to\Tan^\vee$; dually $\theta\colon\Tan\to\Tan_yW$, and $f(x)$ is the tangent vector $\theta(x)$.
So $x\mapsto f(x)$ is the linear map $\theta$, and the hypotheses say: $\dd c_y\circ\theta$ is injective, $\dd u_y\circ\theta=\dd c_y\circ\theta\circ A$.
Since $\dim\Tan=d=\dim\Tan_yW$ (\cref{p8:wh:lem:local}(1)), $\theta$ is bijective, and $\dd c_y$ is injective between spaces of dimension $d$, hence
bijective; and $A_y=\theta A\theta^{-1}$, so $\det(1-tA_y)=\det(1-tA)$. As $k$ is infinite, the identity $P(t)=P(0)\det(1-tA)$ for all
$t\in k$ gives $P=P(0)\det(1-tA)$ as polynomials. Now $P(1)=P(0)\det(1-A)\ne0$ gives $\det(1-A_y)\ne0$ and $P(0)\ne0$, and
$\coef hP/P(1)=\coef h\det(1-tA)/\det(1-A)=e_h(u,c;y)$.
\end{proof}

\begin{remark}[the form consumed by the formal proof]\label{p8:wh:rem:Rform}
The formal proof's conclusion is: for every $c$, if every coincidence $(i,y)$ with $b_i\ne0$ carries tangent data with
$P(1)\ne0$, then $S$ is finite and $\sum_Sb_i\coef h P_{i,y}/P_{i,y}(1)=0$. By \cref{p8:wh:lem:Rtangent} this is \eqref{p8:wh:eq:concl}. The formal proof's
hypothesis is $\sum_ib_i\lambda_h(u_i^*x)=0$ for Hodge classes $x$ of $Z$ over $E$ in degrees $q\le d$, with $\lambda_h$ its Hodge--Tate map; the
standard counterpart of that hypothesis is the hypothesis of \cref{p8:wh:cor:descent}, and the passage from the Galois side to it is the interface
of \S\ref{p8:wh:sec:interface}. The formal proof also assumes $W$ projective and $Z$ proper; here $W$ proper and $Z$ separated suffice.
\end{remark}

\subsection{Tools from coherent cohomology}\label{p8:wh:sec:tools}

\begin{lemma}[\GeometryTag{GEO}\enspace rational points of smooth schemes]\label{p8:wh:lem:local}
Let $V$ be smooth over $k$ of relative dimension $n$ and $y\in V(k)$.
\begin{enumerate}
\item $\cO_{V,y}$ is a regular local ring of dimension $n$, and $g\mapsto\dd g(y)$ is an isomorphism $\mathfrak m_y/\mathfrak m_y^2\to\whO^1_V\otimes k(y)$.
\item If $g_1,\dots,g_n\in\mathfrak m_y$ and the $\dd g_j(y)$ are linearly independent, then $g_1,\dots,g_n$ generate $\mathfrak m_y$ and form a regular
sequence; there is an affine open $V'\ni y$ on which the $g_j$ are defined, cut out the reduced closed subscheme $\{y\}$, and form a Koszul-regular sequence
in $\cO(V')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\cO_{V,y}$ is regular by \Stacks{056S}. For the closed immersion $\{y\}\to V$ over $S=\Spec k$, \Stacks{01UZ} gives the exact sequence
$\mathfrak m_y/\mathfrak m_y^2\to\whO^1_V\otimes k(y)\to\whO^1_{k/k}=0$, whose first arrow is $g\mapsto\dd g(y)$. So $\dim_k\mathfrak m_y/\mathfrak m_y^2\ge n$.
On the other hand, regularity gives $\dim_k\mathfrak m_y/\mathfrak m_y^2=\dim\cO_{V,y}$, and $\dim\cO_{V,y}\le\dim_yV=n$ (\Stacks{02G1}; a chain of
primes of $\cO_{V,y}$ is a chain of irreducible closed subsets of any open neighbourhood of $y$). Hence all three numbers equal $n$ and the
surjection is an isomorphism.
(2) By (1) the classes of the $g_j$ are a basis of $\mathfrak m_y/\mathfrak m_y^2$, so they generate $\mathfrak m_y$ (Nakayama) and form a regular
sequence \Stacks{00NQ}, which is Koszul-regular \Stacks{062F}. On an affine open $V''=\Spec B\ni y$ where the $g_j$ are defined, the $B$-modules
$\mathfrak m/(g)$ ($\mathfrak m\subset B$ the ideal of $y$) and the homology modules of the Koszul complex of $(g_j)$ are finitely generated with zero
localisation at $y$, hence vanish after inverting one element of $B$ not vanishing at $y$; this gives $V'$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\enspace cup product and pull-back]\label{p8:wh:lem:cup}
Let $f\colon V'\to V$ be a morphism of quasi-compact separated $k$-schemes and $\mathcal F,\mathcal G$ locally free $\cO_V$-modules. Then
$f^*(\xi\cup\eta)=f^*\xi\cup f^*\eta$ in $H^{i+j}(V',f^*\mathcal F\otimes f^*\mathcal G)$ for $\xi\in H^i(V,\mathcal F)$, $\eta\in H^j(V,\mathcal G)$. The
cup product is natural in the coefficient sheaves. Consequently, for morphisms $f\colon V'\to V$ of smooth separated $k$-schemes of finite type,
$f^\sharp(\xi\wedge\eta)=f^\sharp\xi\wedge f^\sharp\eta$.
\end{lemma}

\begin{proof}
Choose finite affine open coverings $\mathcal U$ of $V$ and $\mathcal U'$ of $V'$ with $\mathcal U'$ refining $f^{-1}\mathcal U$; all finite
intersections are affine \Stacks{0BDX}, so the \v{C}ech complexes compute the cohomology of quasi-coherent modules \Stacks{01XD}. The pull-back is
induced by the cochain map $\gamma(s)_{i_0\dots i_p}=f^*(s_{c(i_0)\dots c(i_p)})$ \Stacks{01FD}, and the cup product by the cochain formula
$(s\cup s')_{i_0\dots i_{p+q}}=s_{i_0\dots i_p}\otimes s'_{i_p\dots i_{p+q}}$ (restrictions to $U_{i_0\dots i_{p+q}}$ understood) printed after
(20.25.3.2) in \cite[Section~20.25, Tag~01FP]{Stacks} (for sheaves placed in degree $0$ all its signs $\epsilon(n,m,p,n)$ equal $1$, as noted there),
which computes the cup product \cite[Lemma~20.31.4, Tag~0FKV]{Stacks} (for locally free modules $\otimes^{\mathbf L}=\otimes$).
Loc.\ cit.\ leaves the verification that this formula is a map of complexes to the reader; for single sheaves it reads as follows.
For $s$ of degree $p$, $s'$ of degree $q$ and $I=(i_0,\dots,i_{p+q+1})$, with $(\mathrm ds)_{i_0\dots i_{p+1}}=\sum_{j=0}^{p+1}(-1)^js_{i_0\dots\hat\imath_j\dots i_{p+1}}$,
\[
\mathrm d(s\cup s')_I=\sum_{j=0}^{p}(-1)^js_{i_0\dots\hat\imath_j\dots i_{p+1}}\otimes s'_{i_{p+1}\dots i_{p+q+1}}
+\sum_{j=p+1}^{p+q+1}(-1)^js_{i_0\dots i_p}\otimes s'_{i_p\dots\hat\imath_j\dots i_{p+q+1}},
\]
while $(\mathrm ds\cup s')_I$ is the sum over $0\le j\le p+1$ of the terms of the first shape and $(-1)^p(s\cup\mathrm ds')_I$ is the sum over
$p\le j\le p+q+1$ of the terms of the second shape (the sign of the term omitting $i_j$ from $(i_p,\dots,i_{p+q+1})$ is $(-1)^p(-1)^{j-p}=(-1)^j$).
The extra terms, $j=p+1$ in the first and $j=p$ in the second, are $(-1)^{p+1}$ and $(-1)^p$ times
$s_{i_0\dots i_p}\otimes s'_{i_{p+1}\dots i_{p+q+1}}$ and cancel; the remaining terms are those of $\mathrm d(s\cup s')_I$. So
$\mathrm d(s\cup s')=\mathrm ds\cup s'+(-1)^ps\cup\mathrm ds'$, which is the map-of-complexes property for the differential (20.25.3.1) of loc.\ cit.
On cochains $\gamma(s\cup s')=\gamma(s)\cup\gamma(s')$ and
naturality in $\mathcal F,\mathcal G$ are evident. The last statement follows, since $\wedge^{a+b}c_f(\alpha\wedge\beta)=\wedge^ac_f(\alpha)\wedge\wedge^bc_f(\beta)$
for local sections.
\end{proof}

\emph{Products.} For smooth $k$-schemes $V_1,V_2$ of relative dimensions $n_1,n_2$, $X=V_1\times_kV_2$ is smooth (\Stacks{01VB}, \Stacks{01VA}), and
$\whpr_1^*\whO^1_{V_1}\oplus\whpr_2^*\whO^1_{V_2}\to\whO^1_X$ is an isomorphism \Stacks{01V1}; so $X$ is smooth of relative dimension $n_1+n_2$ and, by the
elementary properties of exterior powers of a direct sum (as in the proof of \Stacks{0FMA}),
\begin{equation}\label{p8:wh:eq:prodforms}
\whO^n_X=\bigoplus\nolimits_{a+b=n}\whpr_1^*\whO^a_{V_1}\otimes\whpr_2^*\whO^b_{V_2},\qquad \whpr_1^*\alpha\otimes\whpr_2^*\beta\mapsto c_{\whpr_1}(\whpr_1^*\alpha)\wedge c_{\whpr_2}(\whpr_2^*\beta).
\end{equation}

\begin{lemma}[\GeometryTag{GEO}\enspace Künneth]\label{p8:wh:lem:kunneth}
For quasi-compact separated $k$-schemes $V_1,V_2$ and quasi-coherent $\mathcal F$ on $V_1$, $\mathcal G$ on $V_2$, every element of
$H^n(V_1\times_kV_2,\whpr_1^*\mathcal F\otimes\whpr_2^*\mathcal G)$ is a finite sum of elements $\whpr_1^*a\cup\whpr_2^*b$ with $a\in H^i(V_1,\mathcal F)$,
$b\in H^{n-i}(V_2,\mathcal G)$.
\end{lemma}

\begin{proof}
This is the surjectivity part of \cite[Lemma~33.29.1, Tag~0BED]{Stacks}, which states that the map $\bigoplus_{p+q=n}H^p\otimes_kH^q\to H^n$ given by
pull-back followed by cup product is an isomorphism.
The proof printed there constructs a map of complexes (33.29.1.1) $\kappa\colon\mathrm{Tot}(\check{\mathcal C}^\bullet(\mathcal U,\mathcal F)\otimes_k\check{\mathcal C}^\bullet(\mathcal V,\mathcal G))\to\check{\mathcal C}^\bullet(\mathcal W,\whpr_1^*\mathcal F\otimes\whpr_2^*\mathcal G)$
for finite affine coverings, notes that on cohomology it gives pull-back followed by cup product, and shows by induction, with a two-out-of-three
step (a map of short exact sequences of complexes), that $H^n(\kappa)$ is bijective for all $n$ once this holds when $\mathcal F$ and $\mathcal G$
have no cohomology in positive degrees. Two points are used there without proof. (i) \emph{Algebraic Künneth.} For complexes $C^\bullet$,
$D^\bullet$ of $k$-vector spaces, bounded below, $\bigoplus_{p+q=n}H^p(C)\otimes_kH^q(D)\to H^n(\mathrm{Tot}(C\otimes_kD))$,
$[a]\otimes[b]\mapsto[a\otimes b]$, is bijective. Indeed, choosing in each degree a complement $H'^p$ of $\mathrm{im}(d)$ in $\ker(d)$ and a
complement $L^p$ of $\ker(d)$, we get $C=H'\oplus E$ as complexes, $H'\cong H(C)$ with zero differential and
$E=\bigoplus_p(L^p\xrightarrow{d}d(L^p))$ with a contracting homotopy $s$ ($s=d^{-1}$ on $d(L^p)$, $0$ on $L^p$); then $s\otimes1$ contracts
$\mathrm{Tot}(E\otimes D)$ and $(-1)^p\,1\otimes s_D$ contracts $\mathrm{Tot}(H'^p\otimes E_D)$, so the inclusion of $\mathrm{Tot}(H'\otimes H'_D)$
(zero differential) is a quasi-isomorphism. Hence the map of \Stacks{0BED} is $H^n(\kappa)$ composed with a bijection. (ii) \emph{Base case.}
There the target of $H^n(\kappa)$ vanishes for $n>0$ (shown in loc.\ cit.), the source vanishes for $n>0$ by (i), and $H^0(\kappa)$ is the map
of \cref{p8:wh:lem:kun0}, which is bijective. So $H^n(\kappa)$, and with (i) the map of \Stacks{0BED}, is bijective in all degrees; only its
surjectivity is used here.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\enspace the degree-$0$ point of \Stacks{0BED}]\label{p8:wh:lem:kun0}
For quasi-coherent $\mathcal F$ on $X$ and $\mathcal G$ on $Y$ \textup{(}$X$, $Y$ quasi-compact and separated over $k$\textup{)}, the map
$H^0(X,\mathcal F)\otimes_kH^0(Y,\mathcal G)\to H^0(X\times_kY,\whpr_1^*\mathcal F\otimes\whpr_2^*\mathcal G)$, $a\otimes b\mapsto\whpr_1^*a\cdot\whpr_2^*b$, is
bijective. This map is the cup product of the pull-backs in degree $0$, by the sign-free \v{C}ech formula \cite[Section~20.25, Tag~01FP]{Stacks}.
\end{lemma}

\begin{proof}
Take finite affine covers $U_i$ of $X$ and $V_j$ of $Y$. The $U_{ii'}$ and $V_{jj'}$ are affine \Stacks{0BDX}. On $U_i\times V_j=\Spec(A_i\otimes_kB_j)$,
$\mathcal H:=\whpr_1^*\mathcal F\otimes\whpr_2^*\mathcal G$ has sections $\mathcal F(U_i)\otimes_k\mathcal G(V_j)$. Write
$\delta_{\mathcal F}\colon\prod_i\mathcal F(U_i)\to\prod_{i,i'}\mathcal F(U_{ii'})$ for the difference of restrictions, and $\delta_{\mathcal G}$ likewise.
Since $\otimes_k$ commutes with finite products, $\prod_{i,j}\mathcal F(U_i)\otimes\mathcal G(V_j)=(\prod_i\mathcal F(U_i))\otimes(\prod_j\mathcal G(V_j))$.
The sheaf condition for the cover $\{U_i\times V_j\}$ says $t\in\mathcal H(X\times Y)$ if and only if $t\in\ker(\delta_{\mathcal F}\otimes1)\cap\ker(1\otimes\delta_{\mathcal G})$:
for ``$\Rightarrow$'' compare $(i,j)$ with $(i',j)$, and $(i,j)$ with $(i,j')$; for ``$\Leftarrow$'', given $(i,j)$, $(i',j')$, restrict both conditions to
$U_{ii'}\times V_{jj'}$ and pass through $(i',j)$. Over a field,
$\ker(\delta_{\mathcal F}\otimes1)\cap\ker(1\otimes\delta_{\mathcal G})=(\ker\delta_{\mathcal F}\otimes\prod_j\mathcal G(V_j))\cap(\prod_i\mathcal F(U_i)\otimes\ker\delta_{\mathcal G})
=\ker\delta_{\mathcal F}\otimes\ker\delta_{\mathcal G}$ (choose bases adapted to the kernels). This equals $H^0(X,\mathcal F)\otimes H^0(Y,\mathcal G)$, and the
identification is $a\otimes b\mapsto\whpr_1^*a\cdot\whpr_2^*b$.
\end{proof}

With this, the last step of the proof of \Stacks{0BED} shows that the comparison map itself, not merely an abstract isomorphism, is bijective when
$H^{>0}(\mathcal F)=H^{>0}(\mathcal G)=0$: the target vanishes in degrees $>0$ by the Leray argument of that proof.

\emph{Local cohomology and symbols.} Let $X$ be a scheme, $T\subset X$ a closed subset, $i\colon T\to X$ the inclusion. We use the functor
$R\cHloc_T\colon D(\cO_X)\to D(\cO_X|_T)$ (right adjoint of $i_*$, \Stacks{0A3B}), its cohomology sheaves $\cHloc^j_T$, and
$R\Gamma(T,R\cHloc_T(K))=R\Gamma_T(X,K)$ \Stacks{0G70}. Let $f_1,\dots,f_r\in\Gamma(X,\cO_X)$ cut out a closed subscheme with underlying set $T$, and
$\mathcal F$ an $\cO_X$-module. The extended alternating \v{C}ech complex of $\mathcal F$ for the covering of $X\setminus T$ by the $D(f_j)$
\Stacks{0G7I} gives a canonical $\cO_X|_T$-linear map, functorial in $\mathcal F$,
\[
c_f=c_{f_1,\dots,f_r}\colon i^*\mathcal F\to\cHloc^r_T(\mathcal F),\qquad s\mapsto\Bigl[\frac{s}{f_1\cdots f_r}\Bigr],
\]
which kills $(f_1,\dots,f_r)\mathcal F$ \Stacks{0G7Q}. We use four facts.
\begin{enumerate}[label=(LC\arabic*)]
\item\label{p8:wh:LC:vanish} If $T$ is locally cut out by Koszul-regular sequences of length $r$, then $\cHloc^j_T(\mathcal F)=0$ for $j\ne r$ and $\mathcal F$
flat quasi-coherent \Stacks{0G7P} (the hypothesis matters only near $T$: on an open set $U$ with $U\cap T=\emptyset$ it holds with the sequence $(1,0,\dots,0)$, whose Koszul complex is exact, and anyway $\cHloc^j_T$ vanishes there). Then $R\cHloc_T(\mathcal F)=\cHloc^r_T(\mathcal F)[-r]$ and $H^r_T(X,\mathcal F)=H^0(T,\cHloc^r_T(\mathcal F))$ by \Stacks{0G70}.
\item\label{p8:wh:LC:transf} If $g_j=\sum_la_{jl}f_l$ with $a_{jl}\in\Gamma(X,\cO_X)$ and $g_1,\dots,g_r$ also cut out the same closed subscheme, then
$c_f=\det(a_{jl})\,c_g$ for quasi-coherent $\mathcal F$ (\cref{p8:wh:lem:transf}; this is \cite[Lemma~36.6.12, Tag~0G7S]{Stacks}, whose proof ends
with ``Some details omitted'').
\item\label{p8:wh:LC:pull} Let $\Gamma\colon X'\to X$ be a morphism, $f'_j=\Gamma^\sharp f_j$, $T'=\Gamma^{-1}(T)$ (cut out by the $f'_j$, \Stacks{0G7U}),
$\mathcal F$ quasi-coherent, $\mathcal F'=\Gamma^*\mathcal F$. The canonical map of \cite[Remark~20.34.12, Tag~0G78]{Stacks}
$L(\Gamma|_{T'})^*R\cHloc_T(\mathcal F)\to R\cHloc_{T'}(L\Gamma^*\mathcal F)$, followed by $L\Gamma^*\mathcal F\to\mathcal F'$, induces on cohomology sheaves in
degree $r$ a map $\Gamma^\#\colon(\Gamma|_{T'})^{-1}\cHloc^r_T(\mathcal F)\to\cHloc^r_{T'}(\mathcal F')$ with $\Gamma^\#(c_f(s))=c_{f'}(\Gamma^*s)$
(\cref{p8:wh:lem:symbpull}; stated in \cite[Remark~36.6.14, Tag~0G7U]{Stacks}, whose argument contains ``Some details omitted'').
\item\label{p8:wh:LC:forget} Under \ref{p8:wh:LC:vanish} write $\alpha_T\colon H^0(T,\cHloc^r_T(\mathcal F))=H^r_T(X,\mathcal F)\to H^r(X,\mathcal F)$ for the
map induced by the adjunction $i_*R\cHloc_T(\mathcal F)\to\mathcal F$ (``forgetting supports''); it is natural in $\mathcal F$.
\end{enumerate}

For the next two lemmas we recall from \cite[Remark~36.6.4, Tag~0G7I]{Stacks} that the extended alternating \v{C}ech complex $\mathcal F^\bullet$ of
$f_1,\dots,f_r$ has $\mathcal F$ in degree $0$ and $\bigoplus_{i_0<\dots<i_p}\mathcal F_{i_0\dots i_p}$ in degree $p+1$, where
$\mathcal F_{i_0\dots i_p}$ is the push-forward of $\mathcal F|_{U_{i_0\dots i_p}}$ from the open set $U_{i_0\dots i_p}$ where $f_{i_0}\cdots f_{i_p}$ is
invertible, and that its differential uses the restriction maps with sign $(-1)^j$, $j$ the position of the omitted index; and from
\cite[Remark~36.6.6, Tag~0G7L]{Stacks} that $\mathcal F^\bullet\in D_T(\cO_X)$ and that there is a canonical map $\kappa\colon\mathcal F^\bullet\to i_*R\cHloc_T(\mathcal F)$
whose composite with the adjunction map $\epsilon\colon i_*R\cHloc_T(\mathcal F)\to\mathcal F$ is the projection $\varpi$ of $\mathcal F^\bullet$ onto its degree-$0$
term; $c_f$ is obtained from $\kappa$ on cohomology sheaves in degree $r$ \Stacks{0G7Q}. For quasi-coherent $\mathcal F$, $\kappa$ is an isomorphism
\cite[Lemma~36.6.7, Tag~0G7M]{Stacks}.

\begin{lemma}[\GeometryTag{GEO}\enspace transformation law]\label{p8:wh:lem:transf}
Let $X$ be a scheme. Let $f_1,\dots,f_r$ and $g_1,\dots,g_r\in\Gamma(X,\cO_X)$ with $g_j=\sum_ia_{ji}f_i$ \textup{(}$a_{ji}\in\Gamma(X,\cO_X)$\textup{)}, and
suppose both sequences cut out the same closed subscheme, with underlying set $T$. Let $\mathcal F$ be quasi-coherent. Then $c_f=\det(a_{ji})\,c_g$.
\end{lemma}

\begin{proof}
Put $h=(h_1,\dots,h_{2r})=(f_1,\dots,f_r,g_1,\dots,g_r)$. Since every $g_j$ lies in $(f)$, $h$ also cuts out this closed subscheme. For a nonempty
$K\subset\{1,\dots,2r\}$ let $U_K=\{h_K:=\prod_{\iota\in K}h_\iota\text{ invertible}\}$ and $\mathcal F_K=(U_K\to X)_*(\mathcal F|_{U_K})$ \textup{(}and
$\mathcal F_\emptyset=\mathcal F$\textup{)}. Let $\mathcal F^\bullet_h$ be the extended alternating \v{C}ech complex of $h$ \Stacks{0G7I}:
$\mathcal F^n_h=\bigoplus_{|K|=n}\mathcal F_K$, and the component $\mathcal F_{K\setminus\{\iota\}}\to\mathcal F_K$ of the differential is restriction times
$(-1)^{\mathrm{pos}_K(\iota)}$, where $\mathrm{pos}_K(\iota)=\#\{\iota'\in K:\iota'<\iota\}$. Let $\mathcal F^\bullet_f$, $\mathcal F^\bullet_g$ be the complexes
for $f$ and $g$.

Let $P_f\colon\mathcal F^\bullet_h\to\mathcal F^\bullet_f$ be the projection onto the summands with $K\subset\{1,\dots,r\}$, and $P_g$ the projection onto
those with $K\subset\{r+1,\dots,2r\}$, identified with $J=K-r$. Both are maps of complexes. If $K\subset\{1,\dots,r\}$, every $K\setminus\{\iota\}$ is too,
and positions in $K$ are the same in both complexes. If $K\subset\{r+1,\dots,2r\}$, $\mathrm{pos}_K(\iota)=\mathrm{pos}_{K-r}(\iota-r)$. Both maps are the
identity in degree $0$.

Let $\kappa_\bullet\colon\mathcal F^\bullet_\bullet\to i_*R\cHloc_T(\mathcal F)$ be the maps of \cite[Remark~36.6.6, Tag~0G7L]{Stacks}, and
$\epsilon\colon i_*R\cHloc_T(\mathcal F)\to\mathcal F$ the adjunction map. By \Stacks{0G7L}, $\epsilon\circ\kappa_\bullet$ is the projection $\varpi_\bullet$
onto degree $0$, and $\mathcal F^\bullet_\bullet\in D_T(\cO_X)$. Since $\varpi_f\circ P_f=\varpi_h$, we get $\epsilon\circ(\kappa_f\circ P_f)=\epsilon\circ\kappa_h$.
By the universality of $\epsilon$ for objects of $D_T(\cO_X)$ \cite[Lemma~20.34.2(3), Tag~0AEF]{Stacks}, $\kappa_f\circ P_f=\kappa_h$. Likewise
$\kappa_g\circ P_g=\kappa_h$.

As in \Stacks{0G7S} it suffices to treat $s\in\mathcal F(X)$, replacing $X$ by opens. Let $A=\Gamma(X,\cO_X)$, $e_1,\dots,e_r$ the basis of $A^r$,
$a_j=\sum_ia_{ji}e_i$, and for increasing $I=(i_0<\dots<i_p)$ and $J=(j_0<\dots<j_q)$ put $e_I=e_{i_0}\wedge\dots\wedge e_{i_p}$ and
$a_J=a_{j_0}\wedge\dots\wedge a_{j_q}$ (empty wedge products are $1$). For $|K|=r$, $K=I\sqcup(r+J)$, let $\lambda(K)\in A$ be the coefficient of
$e_1\wedge\dots\wedge e_r$ in $e_I\wedge a_J$. Define $\sigma\in\mathcal F^r_h(X)$ by $\sigma_K=\lambda(K)\cdot s/h_K$. Then
$P_f(\sigma)=s/(f_1\cdots f_r)$ ($\lambda=1$), and $P_g(\sigma)=\det(a)\cdot s/(g_1\cdots g_r)$, because the coefficient of $e_1\wedge\dots\wedge e_r$
in $a_1\wedge\dots\wedge a_r$ is $\det(a_{ji})$.

\emph{$\sigma$ is a cocycle.} Take $|K|=r+1$, $K=I\sqcup(r+J)$ with $|I|=p+1$, $|J|=q+1$, $p+q=r-1$. Multiplying each term
$s\lambda/h_{K\setminus\iota}$ by $h_\iota/h_\iota$ gives
\[
(\mathrm d\sigma)_K=\frac{s}{h_K}\Bigl[\sum_{\mu=0}^{p}(-1)^\mu f_{i_\mu}\lambda(K\setminus i_\mu)+\sum_{\nu=0}^{q}(-1)^{p+1+\nu}g_{j_\nu}\lambda(K\setminus(r+j_\nu))\Bigr],
\]
because $\mathrm{pos}_K(i_\mu)=\mu$ and $\mathrm{pos}_K(r+j_\nu)=p+1+\nu$. Let $\phi\colon A^r\to A$ be the linear form $e_i\mapsto f_i$, and
$\partial\colon\bigwedge^{n+1}A^r\to\bigwedge^nA^r$,
$\partial(v_0\wedge\dots\wedge v_n)=\sum_m(-1)^m\phi(v_m)\,v_0\wedge\dots\wedge\widehat{v_m}\wedge\dots\wedge v_n$. This is well defined because the right
side is multilinear and alternating in $(v_0,\dots,v_n)$: if $v_m=v_{m+1}$, all other terms contain $v_m\wedge v_{m+1}=0$, and the two remaining
terms cancel. Also $\phi(a_j)=\sum_ia_{ji}f_i=g_j$. Apply $\partial$ to $\xi=e_I\wedge a_J\in\bigwedge^{r+1}A^r=0$:
\[
0=\sum_\mu(-1)^\mu f_{i_\mu}\,e_{I\setminus i_\mu}\wedge a_J+\sum_\nu(-1)^{p+1+\nu}g_{j_\nu}\,e_I\wedge a_{J\setminus j_\nu}.
\]
The coefficient of $e_1\wedge\dots\wedge e_r$ is the bracket, so $\mathrm d\sigma=0$.

Hence $\sigma$ defines a class $[\sigma]\in\Gamma(X,H^r(\mathcal F^\bullet_h))$ \textup{(}global sections of the cohomology sheaf in degree $r$\textup{)}, and
\[
H^r(\kappa_h)[\sigma]=H^r(\kappa_f)H^r(P_f)[\sigma]=H^r(\kappa_f)[s/(f_1\cdots f_r)]=c_f(s)\quad\text{(definition, \Stacks{0G7Q})},
\]
\[
H^r(\kappa_h)[\sigma]=H^r(\kappa_g)[\det(a)s/(g_1\cdots g_r)]=\det(a)\,c_g(s)\quad\text{($c_g$ is $\cO$-linear)}.
\]
So $c_f=\det(a)c_g$. \textup{(}Uses \Stacks{0G7I}, \Stacks{0G7L}, \Stacks{0G7Q}, \Stacks{0AEF}; no ``omitted'' step.\textup{)}
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\enspace pull-back of symbols]\label{p8:wh:lem:symbpull}
Let $\Gamma\colon X'\to X$ be a morphism of schemes, $f_1,\dots,f_r\in\Gamma(X,\cO_X)$, $f'_j=\Gamma^\sharp f_j$, and $T$, $T'$ the closed subschemes cut
out \textup{(}so $T'=\Gamma^{-1}T$\textup{)}. Let $\mathcal F$ be quasi-coherent and $\mathcal F'=\Gamma^*\mathcal F$. Let
$\Gamma^\#\colon(\Gamma|_{T'})^*\cHloc^r_T(\mathcal F)\to\cHloc^r_{T'}(\mathcal F')$ be the map induced in degree $r$ by the arrow of \Stacks{0G78}
followed by $R\cHloc_{T'}(\lambda)$, where $\lambda\colon L\Gamma^*\mathcal F\to\mathcal F'$ is the canonical map. Then $\Gamma^\#(c_f(s))=c_{f'}(\Gamma^*s)$
for local sections $s$ of $\mathcal F$.
\end{lemma}

\begin{proof}
(a) \emph{Termwise identification.} $\Gamma^*\mathcal F^\bullet_f\cong\mathcal F'^\bullet_{f'}$ termwise and compatibly with the differentials. On affine
opens $\Spec A'\to\Spec A$ with $\mathcal F|_{\Spec A}=\widetilde M$, both sides are $(M_{f_I})\otimes_AA'=(M\otimes_AA')_{f'_I}$, and the restriction
maps correspond. Let $\tau\colon L\Gamma^*\mathcal F^\bullet\to\Gamma^*\mathcal F^\bullet=\mathcal F'^\bullet$ be the canonical map.

(b) \emph{Support.} $\mathcal F^\bullet\in D_T(\cO_X)$ \Stacks{0G7L}. Hence $L\Gamma^*\mathcal F^\bullet\cong L\Gamma^*i_*R\cHloc_T(\mathcal F)$
\Stacks{0G7M} $\cong i'_*L(\Gamma|_{T'})^*R\cHloc_T(\mathcal F)$ (\Stacks{0G78}, the sentence on stalks), and this lies in $D_{T'}(\cO_{X'})$
\cite[Lemma~20.34.2(1), Tag~0AEF]{Stacks}.

(c) \emph{Two maps agree.} Let $\kappa$, $\kappa'$ be the maps of \Stacks{0G7L} for $(\mathcal F,f)$ and $(\mathcal F',f')$, and $\epsilon$, $\epsilon'$ the
adjunctions. Let $\beta\colon L\Gamma^*i_*R\cHloc_T(\mathcal F)\to i'_*R\cHloc_{T'}(\mathcal F')$ be the arrow of \Stacks{0G78} followed by
$i'_*R\cHloc_{T'}(\lambda)$. By the construction in \Stacks{0G78} and naturality of $\epsilon'$, $\epsilon'\circ\beta=\lambda\circ L\Gamma^*(\epsilon)$. Then
\[
\epsilon'\circ(\beta\circ L\Gamma^*\kappa)=\lambda\circ L\Gamma^*(\epsilon\circ\kappa)=\lambda\circ L\Gamma^*(\varpi)\quad\text{and}\quad
\epsilon'\circ(\kappa'\circ\tau)=\varpi'\circ\tau.
\]
These agree: $\lambda\circ L\Gamma^*\varpi=\Gamma^*\varpi\circ\tau_{\mathcal F^\bullet}$ by naturality of $L\Gamma^*\to\Gamma^*$, and $\Gamma^*\varpi=\varpi'$ under (a).
Both maps have source in $D_{T'}(\cO_{X'})$ by (b), so $\beta\circ L\Gamma^*\kappa=\kappa'\circ\tau$ by \cite[Lemma~20.34.2(3), Tag~0AEF]{Stacks}.

(d) \emph{Degree $r$.} $\mathcal F^\bullet$ is concentrated in degrees $[0,r]$, and $R\cHloc_T(\mathcal F)$ has cohomology in degrees $[0,r]$
\cite[Lemma~36.6.8, Tag~0G7N]{Stacks}. So $H^r(L\Gamma^*K)=\Gamma^*H^r(K)$ for both (right exactness of $\Gamma^*$). Apply $H^r$ to (c) and evaluate on
$\Gamma^*[s/(f_1\cdots f_r)]$:
via $\kappa$, $\Gamma^*(c_f(s))\mapsto H^r(\beta)(\Gamma^*c_f(s))=\Gamma^\#(c_f(s))$ (definition of $\Gamma^\#$);
via $\tau$, $[\Gamma^*s/(f'_1\cdots f'_r)]\mapsto H^r(\kappa')[\Gamma^*s/(f'_1\cdots f'_r)]=c_{f'}(\Gamma^*s)$ \Stacks{0G7Q}.
\textup{(}Uses \Stacks{0G7L}, \Stacks{0G7M}, \Stacks{0G7N}, \Stacks{0G7Q}, \Stacks{0G78}, \Stacks{0AEF}.\textup{)}
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\enspace pull-back of classes with support]\label{p8:wh:lem:pullsupp}
In \ref{p8:wh:LC:pull}, assume $\mathcal F$ locally free and that both $T\subset X$ and $T'\subset X'$ satisfy the hypothesis of \ref{p8:wh:LC:vanish}
with the same $r$. Then for $\sigma\in H^0(T,\cHloc^r_T(\mathcal F))$: $\Gamma^*(\alpha_T(\sigma))=\alpha_{T'}(\Gamma^\#\sigma)$ in $H^r(X',\mathcal F')$,
where $\Gamma^\#\sigma$ is the pulled-back section $(\Gamma|_{T'})^{-1}\sigma$ followed by the map $\Gamma^\#$ of \ref{p8:wh:LC:pull}.
\end{lemma}

\begin{proof}
For locally free $\mathcal F$, $L\Gamma^*\mathcal F=\mathcal F'$. Write $\epsilon\colon i_*R\cHloc_T(\mathcal F)\to\mathcal F$ and
$\epsilon'\colon i'_*R\cHloc_{T'}(\mathcal F')\to\mathcal F'$ for the adjunction maps. By construction in \Stacks{0G78} the arrow
$\beta\colon L\Gamma^*i_*R\cHloc_T(\mathcal F)\to i'_*R\cHloc_{T'}(\mathcal F')$ is the unique factorisation of $L\Gamma^*(\epsilon)$ through $\epsilon'$
(universality of $\epsilon'$ for objects supported on $T'$, \cite[Lemma~20.34.2(3), Tag~0AEF]{Stacks}): $\epsilon'\circ\beta=L\Gamma^*(\epsilon)$. The
pull-back maps $H^r(X,M)\to H^r(X',L\Gamma^*M)$ are natural in $M\in D(\cO_X)$
(they are induced by the unit $M\to R\Gamma_*L\Gamma^*M$ of the adjunction between $L\Gamma^*$ and $R\Gamma_*$, a natural transformation, followed by
$R\Gamma(X,R\Gamma_*-)=R\Gamma(X',-)$). Apply this to $\epsilon$: the class
$\alpha_T(\sigma)=H^r(\epsilon)(\tilde\sigma)$, $\tilde\sigma\in H^r(X,i_*R\cHloc_T\mathcal F)=H^0(T,\cHloc^r_T\mathcal F)$, pulls back to
$H^r(L\Gamma^*\epsilon)(\Gamma^*\tilde\sigma)=H^r(\epsilon')(H^r(\beta)(\Gamma^*\tilde\sigma))$. With $R\cHloc_T(\mathcal F)$ and $R\cHloc_{T'}(\mathcal F')$
concentrated in degree $r$, $H^r(\beta)(\Gamma^*\tilde\sigma)$ is the section $\Gamma^\#\sigma$ of $\cHloc^r_{T'}(\mathcal F')$ (pull-back of a global
section of a sheaf on $T$ to $T'$, then the degree-$r$ map of \ref{p8:wh:LC:pull}).
In detail: $H^r(X,i_*K)=H^r(T,K)$ compatibly with pull-back along the square $\Gamma\circ i'=i\circ\Gamma|_{T'}$ (via
$L\Gamma^*i_*\cong i'_*L(\Gamma|_{T'})^*$, \Stacks{0G78}). For $K=\mathcal H[-r]$, $\mathcal H=\cHloc^r_T(\mathcal F)$, pull-back on $H^r$ is pull-back of global
sections of $\mathcal H$. A map from $L\Gamma^*(i_*\mathcal H[-r])\in D^{\le r}$ into an object concentrated in degree $r$ factors through $H^r$, so $H^r(\beta)$
is the degree-$r$ sheaf map. Hence $\Gamma^*\alpha_T(\sigma)=\alpha_{T'}(\Gamma^\#\sigma)$.
\end{proof}

\Cref{p8:wh:lem:pullsupp} is global, whereas Step~3 of the proof of \cref{p8:wh:prop:local} evaluates $\Gamma^\#$ by \cref{p8:wh:lem:symbpull} on an
open $V\subset X$ and on $\Gamma^{-1}(V)$. This is legitimate because the arrow of \Stacks{0G78} and $\Gamma^\#$ commute with restriction to open
subsets: $R\cHloc$, $L\Gamma^*$ and the adjunction maps are compatible with restriction to opens, and the arrow of \Stacks{0G78} is characterised by a
uniqueness property, which is preserved by restriction.

\begin{lemma}[\GeometryTag{GEO}\enspace supports at finitely many points]\label{p8:wh:lem:points}
Let $V$ be a scheme, $C=\{y_1,\dots,y_m\}$ a finite set of closed points, and $\mathcal G$ an $\cO_V$-module such that each $\{y_\mu\}$, hence $C$, satisfies
the hypothesis of \ref{p8:wh:LC:vanish} with the same $r$. Then $H^0(C,\cHloc^r_C(\mathcal G))=\bigoplus_\mu\cHloc^r_{\{y_\mu\}}(\mathcal G)$, the
summand $\mu$ being the sections over an open $V_\mu\ni y_\mu$ with $V_\mu\cap C=\{y_\mu\}$, and $\alpha_C(\sigma)=\sum_\mu\alpha_{\{y_\mu\}}(\sigma|_{V_\mu})$.
\end{lemma}

\begin{proof}
For a sheaf $\mathcal J$ on $V$, a section with support in $C$ is uniquely the sum of sections $s_\mu$ with support in $\{y_\mu\}$ ($s_\mu=s$ on
$V\setminus(C\setminus\{y_\mu\})$ and $0$ on $V\setminus\{y_\mu\}$; they glue since $s=0$ off $C$). So $\Gamma_C(V,-)=\bigoplus_\mu\Gamma_{\{y_\mu\}}(V,-)$
compatibly with the inclusions into $\Gamma(V,-)$, and likewise for the sheaves $\cHloc_C=\bigoplus_\mu\cHloc_{\{y_\mu\}}$ (on $V_\mu$ both equal
$\cHloc_{\{y_\mu\}}$, sections supported in $C\cap V_\mu$). Applying these to an injective resolution of $\mathcal G$ gives the decomposition and the
additivity of the forget-supports maps.
\end{proof}

\begin{remark}[omissions in the cited Stacks items]\label{p8:wh:rem:stacksomit}
The proofs of Lemma~36.6.12 \Stacks{0G7S} and Remark~36.6.14 \Stacks{0G7U} end with ``Some details omitted'', that of Lemma~33.29.1
\Stacks{0BED} omits the check that the isomorphism is the cup product in degree $0$, and Lemma~20.34.13 \Stacks{0G79} is stated with proof omitted.
We do not use these items as proving sources: the transformation law \ref{p8:wh:LC:transf}, the compatibility of symbols with pull-back
\ref{p8:wh:LC:pull}, the degree-$0$ identification for \cref{p8:wh:lem:kunneth} and the instance of \Stacks{0G79} needed here are proved in the text
(\cref{p8:wh:lem:transf}, \cref{p8:wh:lem:symbpull}, \cref{p8:wh:lem:kun0}, \cref{p8:wh:lem:pullsupp}).
The proof of \Stacks{0BED} also uses, without comment, the Künneth
formula for complexes of $k$-vector spaces; it is proved in the proof of \cref{p8:wh:lem:kunneth}.
 The sign verification for the \v{C}ech cup
product of Section~20.25 \Stacks{01FP} (``We leave it to the reader to verify the cancellations'') is, for sheaves placed in degree $0$, the classical
check that $(\alpha\cup\beta)_{i_0\dots i_{n+m}}=\alpha_{i_0\dots i_n}\otimes\beta_{i_n\dots i_{n+m}}$ satisfies
$\mathrm d(\alpha\cup\beta)=\mathrm d\alpha\cup\beta+(-1)^n\alpha\cup\mathrm d\beta$; it is written out in the proof of \cref{p8:wh:lem:cup}.
\end{remark}

\subsection{The diagonal class}\label{p8:wh:sec:diag}

Let $Z$ be smooth separated of relative dimension $d$, $X=Z\times_kZ$ (smooth of relative dimension $2d$), $\Delta\colon Z\to X$ the diagonal, a closed
immersion; we write $\Delta$ also for its image.

\begin{lemma}[\GeometryTag{GEO}\enspace local equations of the diagonal]\label{p8:wh:lem:diageq}
Let $z\in Z(k)$, $U\ni z$ an affine open and $x_1,\dots,x_d\in\cO(U)$ with $x_j(z)=0$ and $\dd x_1(z),\dots,\dd x_d(z)$ a basis of $\whO^1_Z\otimes k(z)$ (such
$x_j$ exist by \cref{p8:wh:lem:local}(1)). Put $f_j=\whpr_1^*x_j-\whpr_2^*x_j\in\cO(U\times U)$. There is an affine open $V\ni(z,z)$ of $U\times U$ on which
$f_1,\dots,f_d$ generate the ideal of $\Delta\cap V$ and form a Koszul-regular sequence.
\end{lemma}

\begin{proof}
Let $\zeta=(z,z)$, $\mathcal R=\cO_{X,\zeta}$, $I\subset\mathcal R$ the ideal of $\Delta$. The $f_j$ lie in $I$ since $\Delta^*f_j=x_j-x_j=0$. By
\cref{p8:wh:lem:local}(1) for $X$ and \Stacks{01V1}, $\mathfrak m_\zeta/\mathfrak m_\zeta^2\cong\whO^1_Z\otimes k(z)\oplus\whO^1_Z\otimes k(z)$, and
$\dd f_j(\zeta)=(\dd x_j(z),-\dd x_j(z))$ (\Stacks{01UV}) are linearly independent. So the $f_j$ extend to a minimal set of generators of
$\mathfrak m_\zeta$; by \Stacks{00NQ} they form a regular sequence and $\mathcal R/(f)$ is a regular local ring of dimension $2d-d=d$, a domain
\Stacks{00NP}. Also $\mathcal R/I\cong\cO_{Z,z}$ is regular of dimension $d$ (\cref{p8:wh:lem:local}(1)). The surjection $\mathcal R/(f)\to\mathcal R/I$
has a prime kernel $\mathfrak p$; if $\mathfrak p\ne0$, prefixing $(0)$ to a chain of primes containing $\mathfrak p$ gives
$\dim\mathcal R/I+1\le\dim\mathcal R/(f)$, false. So $I=(f)$ at $\zeta$, and the sequence is Koszul-regular in $\mathcal R$ \Stacks{062F}. Spreading out
from the stalk as in the proof of \cref{p8:wh:lem:local}(2) gives $V$.
\end{proof}

Every point of $\Delta$ specialises to a closed point, i.e.\ (Nullstellensatz, $k$ algebraically closed) to some $(z,z)$, $z\in Z(k)$; an open set containing
$(z,z)$ contains all its generisations. So the opens $V$ of \cref{p8:wh:lem:diageq} cover $\Delta$, and $\Delta$ satisfies the hypothesis of \ref{p8:wh:LC:vanish}
with $r=d$. By \eqref{p8:wh:eq:prodforms}, $\whO^d_X=\bigoplus_{p=0}^d\mathcal F_p$ with $\mathcal F_p:=\whpr_1^*\whO^p_Z\otimes\whpr_2^*\whO^{d-p}_Z$ locally free.

\begin{proposition}[\GeometryTag{GEO}\enspace the diagonal class]\label{p8:wh:prop:diag}
There is a unique $\sigma\in H^0(\Delta,\cHloc^d_\Delta(\whO^d_X))$ whose restriction to $\Delta\cap V$, for every $V,f$ as in \cref{p8:wh:lem:diageq}, is
$c_f(\dd f_1\wedge\dots\wedge\dd f_d)$. Write $\sigma=\sum_p\sigma_p$ with $\sigma_p\in H^0(\Delta,\cHloc^d_\Delta(\mathcal F_p))$, and put
$\delta_p:=\alpha_\Delta(\sigma_p)\in H^d(X,\mathcal F_p)$. On $V$,
\begin{equation}\label{p8:wh:eq:sigmap}
\sigma_p=c_f(\omega_p),\qquad \sum\nolimits_{p}t^p\omega_p:=\bigwedge\nolimits_{j=1}^d\bigl(t\,\whpr_1^*\dd x_j-\whpr_2^*\dd x_j\bigr)\quad(\omega_p\in\mathcal F_p(V)),
\end{equation}
where $\whpr_1^*\dd x_j$ stands for $c_{\whpr_1}(\whpr_1^*\dd x_j)$, an identity in $\bigwedge^\bullet\whO^1_X(V)[t]$.
\end{proposition}

\begin{proof}
Let $(V,f)$, $(V',g)$ be two charts as in \cref{p8:wh:lem:diageq}. Near a point of $\Delta\cap V\cap V'$ both $f$ and $g$ generate the ideal of $\Delta$, so on a
smaller affine neighbourhood $g_j=\sum_la_{jl}f_l$ and $f_l=\sum_mb_{lm}g_m$; then $\det(a)\det(b)\equiv1$ modulo the ideal, so $\det(a)$ is a unit near
$\Delta$. From $\dd g_j=\sum_la_{jl}\dd f_l+\sum_lf_l\dd a_{jl}$, $\dd g_1\wedge\dots\wedge\dd g_d\equiv\det(a)\,\dd f_1\wedge\dots\wedge\dd f_d$ modulo
$(f)\whO^d_X$. Since $c_g$ is $\cO$-linear and kills $(g)\whO^d_X=(f)\whO^d_X$, and $c_f=\det(a)c_g$ by \ref{p8:wh:LC:transf},
\[
c_g(\dd g_1\wedge\dots\wedge\dd g_d)=\det(a)\,c_g(\dd f_1\wedge\dots\wedge\dd f_d)=c_f(\dd f_1\wedge\dots\wedge\dd f_d).
\]
So the local sections agree on overlaps and glue (uniquely) to a section of the sheaf $\cHloc^d_\Delta(\whO^d_X)$ on $\Delta$. Since $\cHloc^d_\Delta$ is
additive and $c_f$ is functorial in the sheaf, the component of $c_f(\omega)$ in $\cHloc^d_\Delta(\mathcal F_p)$ is $c_f$ of the component of $\omega$ in
$\mathcal F_p$. Finally $\dd f_j=\whpr_1^*\dd x_j-\whpr_2^*\dd x_j$ (\Stacks{01UV}), and expanding $\bigwedge_j(a_j-b_j)$, $a_j=\whpr_1^*\dd x_j$,
$b_j=\whpr_2^*\dd x_j$, the terms with exactly $p$ factors $a_j$ lie in $\mathcal F_p$ (by \eqref{p8:wh:eq:prodforms}) and are the coefficient of $t^p$ in
$\bigwedge_j(ta_j-b_j)$; this is \eqref{p8:wh:eq:sigmap}.
\end{proof}

The class $\delta=\sum_p\delta_p=\alpha_\Delta(\sigma)\in H^d(X,\whO^d_X)$ is the class $\gamma^{0,0}(1)$ of the Gysin map of \cite[Remark~50.23.7, Tag~0G8A]{Stacks}
for $\Delta\subset X$ over $S=\Spec k$, by its local description \cite[Remark~50.23.1, Lemma~50.23.3, Tags~0G83, 0G86]{Stacks}; we do not need this
identification. For a $k$-point $y$ of a smooth $k$-scheme $V$ of relative dimension $n$ and $g_1,\dots,g_n$ as in \cref{p8:wh:lem:local}(2) on $V'$, the same
argument (with $\{y\}$ in place of $\Delta$) shows that $c_g(\dd g_1\wedge\dots\wedge\dd g_n)\in\cHloc^n_{\{y\}}(\whO^n_V)$ does not depend on $g$; we call
\begin{equation}\label{p8:wh:eq:ptclass}
\gamma_y:=\alpha_{\{y\}}\bigl(c_g(\dd g_1\wedge\dots\wedge\dd g_n)\bigr)\in H^n(V,\whO^n_V)
\end{equation}
the \emph{point class} of $y$ (it is $\gamma^{0,0}(1)$ of \Stacks{0G8A} for $\{y\}\subset V$, the class of \Stacks{0G8E}).

\subsection{Local terms in the Lefschetz calculation}\label{p8:wh:sec:local}

Let $W$, $Z$ be smooth separated $k$-schemes of finite type of relative dimension $d$ and $u,c\colon W\to Z$ morphisms; $\Gamma=(u,c)\colon W\to X=Z\times Z$.
Then $\whpr_1\Gamma=u$, $\whpr_2\Gamma=c$, and $C:=\Gamma^{-1}(\Delta)$ (a closed subscheme, the equaliser of $u$ and $c$) has the coincidences as its $k$-points. Let
$\psi=\wedge^dc_\Gamma\colon\Gamma^*\whO^d_X\to\whO^d_W$ and $\psi_p$ its restriction to $\Gamma^*\mathcal F_p=u^*\whO^p_Z\otimes c^*\whO^{d-p}_Z$; as
$c_\Gamma\circ\Gamma^*c_{\whpr_1}=c_u$ and $c_\Gamma\circ\Gamma^*c_{\whpr_2}=c_c$ (\Stacks{01UV}), $\psi_p(\alpha\otimes\beta)=\wedge^pc_u(\alpha)\wedge\wedge^{d-p}c_c(\beta)$.
Define
\[
\Phi^{u,c}_p\colon H^d(X,\mathcal F_p)\xrightarrow{\ \Gamma^*\ }H^d(W,\Gamma^*\mathcal F_p)\xrightarrow{\ \psi_p\ }H^d(W,\whO^d_W).
\]

\begin{proposition}[\GeometryTag{GEO}\enspace Künneth side]\label{p8:wh:prop:kside}
For $a\in H^i(Z,\whO^p_Z)$ and $b\in H^{d-i}(Z,\whO^{d-p}_Z)$: $\Phi^{u,c}_p(\whpr_1^*a\cup\whpr_2^*b)=u^\sharp a\wedge c^\sharp b$.
\end{proposition}

\begin{proof}
By \cref{p8:wh:lem:cup}, $\Gamma^*(\whpr_1^*a\cup\whpr_2^*b)=\Gamma^*\whpr_1^*a\cup\Gamma^*\whpr_2^*b=u^*a\cup c^*b$ in $H^d(W,u^*\whO^p_Z\otimes c^*\whO^{d-p}_Z)$
(functoriality of pull-back under composition, \Stacks{01FD}). By naturality of the cup product in the coefficients, $\psi_p(u^*a\cup c^*b)$ is the wedge
of $\wedge^pc_u(u^*a)=u^\sharp a$ and $\wedge^{d-p}c_c(c^*b)=c^\sharp b$.
\end{proof}

\begin{proposition}[\GeometryTag{GEO}\enspace local side]\label{p8:wh:prop:local}
Assume every coincidence of $(u,c)$ is simple (\cref{p8:wh:def:simple}). Then $C$ is a finite set of $k$-points with its reduced structure, each cut out near
$y$ by a Koszul-regular sequence of length $d$, and for every $p$
\[
\Phi^{u,c}_p(\delta_p)=\sum\nolimits_{y\in C}e_p(u,c;y)\,\gamma_y\qquad\text{in }H^d(W,\whO^d_W).
\]
\end{proposition}

\begin{proof}
\emph{Step 1: coordinates at a coincidence.} Let $y$ be a coincidence, $z=u(y)=c(y)$, and $U$, $x_j$, $V$, $f_j$ as in \cref{p8:wh:lem:diageq} for $z$. On the
open neighbourhood $W':=\Gamma^{-1}(V)$ of $y$ put $u_j=u^*x_j$, $c_j=c^*x_j$, $f'_j=\Gamma^*f_j=u_j-c_j$. For $v\in\Tan_yW$,
$(\dd u_yv)(x_j)=v(u_j)$ and $(\dd c_yv)(x_j)=v(c_j)$. As the $\dd x_j(z)$ form a basis, $w\mapsto(w(x_j))_j$ is an isomorphism $\Tan_zZ\cong k^d$
(\cref{p8:wh:lem:local}(1)); so $\varphi(v):=(v(c_j))_j$ is the coordinate vector of $\dd c_yv$, and $\varphi\colon\Tan_yW\to k^d$ is bijective because
$\dd c_y$ is. Let $M$ be the matrix of $A_y$ in the coordinates $\varphi$: $\varphi(A_yv)=M\varphi(v)$. From $\dd u_y=\dd c_y\circ A_y$ we get
$v(u_j)=\sum_lM_{jl}v(c_l)$ for all $v$, i.e.\ (pairing $\mathfrak m_y/\mathfrak m_y^2$ with $\Tan_yW$ and using \cref{p8:wh:lem:local}(1))
\begin{equation}\label{p8:wh:eq:duM}
\dd u_j(y)=\sum\nolimits_lM_{jl}\,\dd c_l(y)\quad\text{in }\whO^1_W\otimes k(y),\qquad\det(1-tM)=\det(1-tA_y),
\end{equation}
and the $\dd c_l(y)$ form a basis of $\whO^1_W\otimes k(y)$.

\emph{Step 2: the coincidence scheme.} By \eqref{p8:wh:eq:duM}, $\dd f'_j(y)=\sum_l(M-1)_{jl}\dd c_l(y)$, and $\det(M-1)=(-1)^d\det(1-A_y)\ne0$. By
\cref{p8:wh:lem:local}(2) there is an affine open $W_y\subset W'$ containing $y$ on which $f'_1,\dots,f'_d$ cut out the reduced point $\{y\}$ and are
Koszul-regular. On the other hand $C\cap W'$ is cut out by the $f'_j$ (\ref{p8:wh:LC:pull}). So $C\cap W_y=\{y\}$ scheme-theoretically: every coincidence is an
open point of $C$, and $C$ is reduced there. As $C$ is of finite type over $k=\bar k$, its closed points are $k$-points, i.e.\ coincidences, hence open in $C$.
If $\xi\in C$ were not closed, its closure would contain a closed point $y$ (finite type over a field), and the open set $\{y\}$ would contain $\xi$; so every
point of $C$ is closed and open, and $C$, being quasi-compact, is a finite set of coincidences, with the reduced structure.

\emph{Step 3: the pulled-back symbol.} By \cref{p8:wh:lem:pullsupp} (for $T=\Delta$, $T'=C$, both satisfying \ref{p8:wh:LC:vanish} with $r=d$ by
\cref{p8:wh:lem:diageq} and Step 2) and naturality of $\alpha_C$ in the sheaf (\ref{p8:wh:LC:forget}),
$\Phi^{u,c}_p(\delta_p)=\psi_p\Gamma^*\alpha_\Delta(\sigma_p)=\alpha_C(\cHloc^d_C(\psi_p)\Gamma^\#\sigma_p)$. On $W_y$, by \eqref{p8:wh:eq:sigmap},
\ref{p8:wh:LC:pull} (\cref{p8:wh:lem:symbpull} for $\Gamma|_{W'}\colon W'\to V$; $\Gamma^\#$ commutes with restriction to opens, see the paragraph after
\cref{p8:wh:lem:pullsupp}) and functoriality of $c_{f'}$ in the sheaf,
\[
\cHloc^d_C(\psi_p)\,\Gamma^\#\sigma_p=c_{f'}\bigl(\psi_p(\Gamma^*\omega_p)\bigr),\qquad
\sum\nolimits_pt^p\,\psi_p(\Gamma^*\omega_p)=\bigwedge\nolimits_{j=1}^d(t\,\dd u_j-\dd c_j),
\]
the second because $\psi$ is multiplicative and $c_\Gamma(\Gamma^*\whpr_1^*\dd x_j)=\dd(\Gamma^*\whpr_1^*x_j)=\dd u_j$, similarly with $c_j$.

\emph{Step 4: reduction modulo $\mathfrak m_y$.} By \eqref{p8:wh:eq:duM}, $\dd u_j-\sum_lM_{jl}\dd c_l\in\mathfrak m_y\whO^1_{W,y}$, and $\dd f'_j-\sum_l(M-1)_{jl}\dd c_l\in\mathfrak m_y\whO^1_{W,y}$. Expanding
the wedge products, coefficientwise in $t$,
\[
\bigwedge\nolimits_j(t\,\dd u_j-\dd c_j)\equiv\det(tM-1)\,\dd c_1\wedge\dots\wedge\dd c_d,\qquad
\dd f'_1\wedge\dots\wedge\dd f'_d\equiv\det(M-1)\,\dd c_1\wedge\dots\wedge\dd c_d
\]
modulo $\mathfrak m_y\whO^d_{W,y}$. Hence $\psi_p(\Gamma^*\omega_p)-e_p(u,c;y)\,\dd f'_1\wedge\dots\wedge\dd f'_d\in\mathfrak m_y\whO^d_{W,y}$, since
$\coef p\det(tM-1)/\det(M-1)=\coef p\det(1-tM)/\det(1-M)=e_p(u,c;y)$. As $\mathfrak m_y=(f'_1,\dots,f'_d)$ (Step 2), after shrinking $W_y$ this difference
lies in $(f')\whO^d_W(W_y)$, which $c_{f'}$ kills (\Stacks{0G7Q}). So on $W_y$:
$\cHloc^d_C(\psi_p)\Gamma^\#\sigma_p=e_p(u,c;y)\,c_{f'}(\dd f'_1\wedge\dots\wedge\dd f'_d)$.

\emph{Step 5.} By \cref{p8:wh:lem:points} and \eqref{p8:wh:eq:ptclass} (with $g=f'$),
$\alpha_C(\cHloc^d_C(\psi_p)\Gamma^\#\sigma_p)=\sum_{y\in C}e_p(u,c;y)\gamma_y$.
\end{proof}

\subsection{Point classes and a functional equal to one on them}\label{p8:wh:sec:points}

\begin{proposition}[\GeometryTag{GEO}]\label{p8:wh:prop:functional}
Let $W$ be a smooth proper $k$-scheme of relative dimension $d$. Then $\gamma_y=\gamma_{y'}$ whenever $y,y'\in W(k)$ lie in the same connected component,
$\gamma_y\ne0$, and there is a $k$-linear map $\phi\colon H^d(W,\whO^d_W)\to k$ with $\phi(\gamma_y)=1$ for all $y\in W(k)$.
\end{proposition}

\begin{proof}
\emph{Constancy.} Fix $y\in W(k)$, let $\rho\colon W\to\Spec k$ be the structure map and $\kappa_y=y\circ\rho\colon W\to W$ the constant map. Apply
\cref{p8:wh:prop:local} with $Z:=W$, $u=\kappa_y$, $c=\mathrm{id}_W$: the only coincidence is $y$, $\dd c_y$ is the identity, $\dd u_y=0$, so $A_y=0$, it is
simple, and $e_p(\kappa_y,\mathrm{id};y)=\coef p1=\delta_{p0}$. Hence $\Phi^{\kappa_y,\mathrm{id}}_0(\delta_0)=\gamma_y$, where $\delta_0\in H^d(W\times W,\whpr_1^*\cO_W\otimes\whpr_2^*\whO^d_W)$
is the class of \cref{p8:wh:prop:diag} for $W$; it does not depend on $y$. By \cref{p8:wh:lem:kunneth}, $\delta_0=\sum_j\whpr_1^*a_j\cup\whpr_2^*b_j$ with
$a_j\in H^{i_j}(W,\cO_W)$, $b_j\in H^{d-i_j}(W,\whO^d_W)$, and by \cref{p8:wh:prop:kside} $\gamma_y=\sum_j\kappa_y^\sharp a_j\wedge b_j$. Now
$\kappa_y^\sharp a_j=\rho^\sharp(y^\sharp a_j)$ with $y^\sharp a_j\in H^{i_j}(\Spec k,\cO)$, which is $0$ for $i_j>0$ \Stacks{01XB} and is the value
$a_j(y)$ for $i_j=0$. So $\gamma_y=\sum_{j:i_j=0}a_j(y)\,b_j$. By \cite[Lemma~33.9.3(2),(3), Tag~0BUG]{Stacks} ($W$ is proper and reduced, being smooth),
$H^0(W,\cO_W)=\prod_mk_m$ with one finite field extension $k_m$ of $k$ for each connected component $W_m$ of $W$; as $k$ is algebraically closed, every
global function is constant on each $W_m$. Hence $\gamma_y$ depends only on the component of $y$.

\emph{Nonvanishing.} $W=\coprod_mW_m$ (finitely many components, $W$ Noetherian) and $H^d(W,\whO^d_W)=\bigoplus_mH^d(W_m,\whO^d_{W_m})$, the component in
the summand $m'$ being the restriction to the open and closed subscheme $W_{m'}$.
The forget-supports map $\alpha_{\{y\}}$ commutes with restriction to open subsets ($R\cHloc$ and the adjunction map do), and
$\cHloc^d_{\{y\}\cap W_{m'}}=0$ for $m'\ne m$, where $W_m\ni y$ (the support is empty); for $m'=m$ the restriction of $c_g(\dd g_1\wedge\dots\wedge\dd g_d)$ is
the same symbol on $W_m$. So $\gamma_y=(0,\dots,\gamma^{W_m}_y,\dots,0)$, with $\gamma^{W_m}_y$ the point class of $y$ computed on $W_m$. Each $W_m$ is
irreducible: its local rings are regular \Stacks{056S}, hence domains \Stacks{00NP}, so two irreducible components cannot meet; they are finitely many and
closed, hence open, and $W_m$ is connected. $W_m$ is smooth, proper, of dimension $d$, and $\gamma^{W_m}_y\ne0$ by \cite[Lemma~50.23.11, Tag~0G8E]{Stacks}.
Here $\gamma^{W_m}_y$ is the class of \Stacks{0G8E}: that class is the image of $1$ under the map $\gamma^{0,0}$ of \cite[Remark~50.23.7, Tag~0G8A]{Stacks}
for the reduced point $\{y\}\subset W_m$, i.e.\ $\gamma^0(1)\in H^0(\{y\},\cHloc^d_{\{y\}}(\whO^d))$ followed by the map induced by the adjunction
$i_*R\cHloc_{\{y\}}(\whO^d)\to\whO^d$, which is $\alpha_{\{y\}}$ of \ref{p8:wh:LC:forget}. By \cite[Lemma~50.23.3, Tag~0G86]{Stacks}, near $y$ the map
$\gamma^0$ is the map $\gamma^0_g$ of \cite[Remark~50.23.1, Tag~0G83]{Stacks} for $g_1,\dots,g_d$ as in \cref{p8:wh:lem:local}(2) (the independence of $g$, which
is the content of \Stacks{0G86} and whose proof there ends with ``a straightforward calculation'', is the argument given before \eqref{p8:wh:eq:ptclass}),
and by definition $\gamma^0_g(1)=c_g(1)\wedge\dd g_1\wedge\dots\wedge\dd g_d$, the image of $c_g(1)$ under the map induced on $\cHloc^d_{\{y\}}$ by the
$\cO$-linear map $\cO\to\whO^d$, $1\mapsto\dd g_1\wedge\dots\wedge\dd g_d$. By functoriality of $c_g$ in the sheaf \Stacks{0G7Q} this is
$c_g(\dd g_1\wedge\dots\wedge\dd g_d)$, so $\gamma^{W_m}_y$ is the class of \eqref{p8:wh:eq:ptclass}.

\emph{The functional.} For each $m$ with $W_m(k)\ne\emptyset$ let $\gamma^{(m)}\ne0$ be the common value of $\gamma^{W_m}_y$, $y\in W_m(k)$; choose a linear
form $\phi_m$ on $H^d(W_m,\whO^d_{W_m})$ with $\phi_m(\gamma^{(m)})=1$ (and $\phi_m=0$ if $W_m(k)=\emptyset$), and let $\phi=\sum_m\phi_m\circ\mathrm{pr}_m$.
\end{proof}

\begin{remark}[constancy is classical]\label{p8:wh:rem:constancy}
That the class of a point is constant on a connected smooth proper variety is classical (cycle classes depend only on the algebraic-equivalence
class of the cycle). We have not opened a source that states it for the Hodge-cohomology classes used here, and give the direct proof above instead.
\end{remark}

\subsection{Proof of \cref{p8:wh:thm:half}}\label{p8:wh:sec:proof}

If $h>d$, every $e_h(u_i,c;y)$ is $0$; finiteness of $S$ is proved below in general. Let $I_0=\{i:b_i\ne0\}$, a finite set. For $i\in I_0$ all coincidences of
$(u_i,c)$ are simple, so by \cref{p8:wh:prop:local} the coincidence set $C_i$ is finite; hence $S=\coprod_{i\in I_0}C_i$ is finite. Let $\delta_h$ be the
component of the diagonal class of $Z$ (\cref{p8:wh:prop:diag}) and $\phi$ the functional of \cref{p8:wh:prop:functional} for $W$. By \cref{p8:wh:prop:local},
\[
\sum_{(i,y)\in S}b_i\,e_h(u_i,c;y)=\phi\Bigl(\sum_{i\in I_0}b_i\,\Phi^{u_i,c}_h(\delta_h)\Bigr).
\]
Assume $h\le d$. By \cref{p8:wh:lem:kunneth} write $\delta_h=\sum_j\whpr_1^*a_j\cup\whpr_2^*b'_j$ with $a_j\in H^{q_j}(Z,\whO^h_Z)$, $b'_j\in H^{d-q_j}(Z,\whO^{d-h}_Z)$,
$0\le q_j\le d$. By \cref{p8:wh:prop:kside} and bilinearity of $\wedge$,
\[
\sum_{i\in I_0}b_i\,\Phi^{u_i,c}_h(\delta_h)=\sum_j\Bigl(\sum_{i\in I_0}b_i\,u_i^\sharp a_j\Bigr)\wedge c^\sharp b'_j=0
\]
by \eqref{p8:wh:eq:null} (the terms with $b_i=0$ contribute nothing). This proves \eqref{p8:wh:eq:concl}. The essential point is that the leg $c$ is the same
for all $i$, so that $c^\sharp b'_j$ factors out. \qed

\subsection{The interface with the $\ell$-adic side (I11 $\to$ I12)}\label{p8:wh:sec:interface}

\emph{What $\lambda_h$ is.} In the formal proof, $\lambda_h$ sends a class of the formal proof's own Hodge cohomology (Ext on pairs, which in content is
$\bigoplus_pH^q(\,\cdot\,,\whO^p)$) to the formal proof's own $p$-adic cohomology of pairs; the formal proof's existence statement gives, for $x$ over $E$, a vector $v$ of Hodge--Tate weight $h$ in $\C_\ell\otimes V^{q+h}(Z)$ and one $\varepsilon$-semilinear $\Theta$ with
$\lambda_h(u^*x)=\Theta(u^*v)$ for \emph{all} morphisms $u\colon W\to Z$, and the formal proof runs its Woods Hole argument \emph{after} $\lambda$ so that it never needs $\lambda_h$
to be injective. On the standard objects there is no separate $\lambda_h$: the hypothesis of \cref{p8:wh:thm:half} is stated on Hodge cohomology itself, i.e.\
the standard counterpart of $\lambda_h$ is the base-change map $H^q(Z_0,\whO^h)\to H^q(Z_{k},\whO^h)$ followed by $u^\sharp$, and the identification of
$\ell$-adic classes with Hodge classes is entirely I11's job.

\emph{What I11 delivers.} Let $K$ be the completion of $E$ at the place $v\mid\ell$ of the consumer, $\C_\ell$ the completion of an algebraic closure
of $K$, and $V^n(Y)$ the $\ell$-adic cohomology of \cref{p8:coh:sec} (written $\mathbb V^n(Y)$ there).
\cref{p8:cohB:thm:I11} and \cref{p8:cohB:cor:transport} state and prove the input needed here. For
$x\in H^q(Z_E,\whO^h)$ there is a vector $v\in\C_\ell\otimes V^{q+h}(Z)$ of Hodge--Tate weight $h$ in the sign convention of the formal proof ($(j(g)\otimes\rho(g))y=\chi(j(g))^{-u}y$; in the proof of \cref{p8:cohB:thm:I11}, Step~2,
$v$ comes from the summand $H^q(\whO^h)\otimes\C_\ell(-h)$, on which $g$ acts by $\chi(g)^{-h}$, so $u=h$); and if $\sum_ib_i(1\otimes u_i^*)v=0$ for
morphisms $u_i\colon W\to Z$ over $R_0$ and $b_i\in\overline\Q_\ell$, then $\sum_i\varepsilon^{-1}(b_i)\,(u_{i,E}^*x)_\C=0$ in $H^q(W_\C,\whO^h)$
(\cref{p8:cohB:cor:transport}). In the formal proof, the Galois-side hypothesis, a combination of Hecke operators killing the
vectors of weight $h$, gives such a relation for the legs of the Hecke correspondences composed with the multiplication maps; this Hecke bookkeeping
is carried out in \cref{p8:sd5:lem:hecke,p8:sd5:lem:words} and \cref{p8:sd5:prop:null}
(this Hecke bookkeeping is separate from I12). Since $(u_{i,E}^*x)_\C=u_i^\sharp(\varrho^\sharp x)$ for the base
changes $u_i\colon W_\C\to Z_\C$ (apply $(f\circ g)^\sharp=g^\sharp f^\sharp$ to $\varrho_Z\circ u_i=u_{i,E}\circ\varrho_W$, and identify base change as in
the proof of \cref{p8:wh:cor:descent}), the conclusion of \cref{p8:cohB:cor:transport}, for all $q\le d$ and all $x$, is the hypothesis of
\cref{p8:wh:cor:descent} over $k=\C$ (with $E\subset\C$ through $\sigma_\infty$, $Z_0=Z_E$, and coefficients $\varepsilon^{-1}(b_i)\in\C$).
Only pull-backs along morphisms occur; functoriality for correspondences is not needed.

\emph{Status of the interface.} \Cref{p8:cohB:thm:I11} is proved from Beilinson's filtered de Rham comparison; the
naturality of the Hodge--Tate decomposition for morphisms, which is what the formal proof's vanishing condition needs through I11, is proved there
(\cref{p8:cohB:prop:HT}(ii), \cref{p8:cohB:lem:transport}). The remaining dependencies of that proof are those listed in the dependency discussion of \cref{p8:cohB:rem:ledger}:
Among the recorded dependencies \ref{p8:cohB:M1}, \ref{p8:cohB:M2}, \ref{p8:cohB:M4} and \ref{p8:cohB:M6}, the filtered comparison in \ref{p8:cohB:M1} is used directly by I11, and the sheafification result in \ref{p8:cohB:M6} is used directly by \cref{p8:cohB:lem:sheafcomp}. The dependencies \ref{p8:cohB:M2} and \ref{p8:cohB:M4} occur inside Beilinson's proof. The earlier naturality and base items of \cref{p8:coh:sec} are not used. The proof of \cref{p8:wh:thm:half} does not depend on these items.

\begin{remark}[the price of the standard interface]\label{p8:wh:rem:injective}
The formal proof uses naturality, behaviour under scaling, the product rule, and linear independence of the $\lambda_d$-images of distinct point classes; it does not require injectivity.
The standard route has no $\lambda$: the Lefschetz argument runs in coherent cohomology and needs no product rule and no compatibility with cycle
classes. What it needs from I11 is the Hodge--Tate decomposition of the smooth
projective $W_K$, $Z_K$ and its naturality for the morphisms $u\colon W\to Z$
(\cref{p8:cohB:prop:HT}, \cref{p8:cohB:thm:I11} and \cref{p8:cohB:cor:transport}). The formal proof avoids both by constructing $\lambda_h$ natural by construction and proving only
the existence statement for the Hodge--Tate weight.
The alternative --- keep an abstract $\lambda$ and prove the four properties for the standard Hodge--Tate map --- would need the compatibility of the
Hodge--Tate comparison with cup products and with cycle classes of points; we do not pursue it.
\end{remark}

\subsection{Remarks}\label{p8:wh:sec:remarks}

\begin{remark}[comparison with the classical formula]\label{p8:wh:rem:AB}
For $k=\C$, $W=Z$ compact, $c=\mathrm{id}$, $u=f$ an endomorphism with transversal fixed points, $A_y=\dd f_y$ and
$e_h(f,\mathrm{id};y)=(-1)^h\tr\bigwedge^h(\dd f_y)/\det(1-\dd f_y)$. Atiyah and Bott prove, for a transversal holomorphic endomorphism of a compact complex
manifold, $\sum_q(-1)^q\tr H^{p,q}(f)=\sum_{f(P)=P}\tr_\C\bigwedge^p(\dd f_P)/\det_\C(1-\dd f_P)$ \cite[(4.8)--(4.10), p.~458]{AtiyahBott1968}; the formula is named
after the 1965 Woods Hole conference where Shimura conjectured it (loc.\ cit.).
On the same page Atiyah and Bott record that, in the framework of algebraic geometry, ``the full duality theory of Serre and Grothendieck yields this
result even over arbitrary characteristic'' \cite[p.~458]{AtiyahBott1968}; compare \cref{p8:wh:rem:char}. \Cref{p8:wh:thm:half} is the ``vanishing half'' of a version for
correspondences: it asserts only that a combination of correspondences sharing the leg $c$ that acts by zero on Hodge cohomology of weight $h$ has vanishing
total local term; the Lefschetz number (the trace side) is never computed, and no duality on $Z$ is used. Up to the sign $(-1)^h$, which is immaterial for
a vanishing statement, the local terms agree with those of loc.\ cit.\ in the case of endomorphisms; we do not use loc.\ cit.\ (it treats maps of compact
complex manifolds, not correspondences). The formal proof gives as sources Atiyah--Bott, Kondyrev--Prikhodko (\emph{Holomorphic Atiyah--Bott formula for correspondences},
Arnold Math.\ J., 2022) and SGA~5 III~6.12; the last two were not opened.
\end{remark}

\begin{remark}[what the formal proof does, and where this text departs]\label{p8:wh:rem:R}
The following compares the formal proof's Lefschetz argument with the Hodge and PointClass statements and proof bodies:
(a) the formal proof's Hodge cohomology is $\mathrm{Ext}^q$ in functors on pairs $(A,A^\iota)$ from $\Z[X(A\oplus M)]$ to $\bigwedge_AM$, never compared with
coherent cohomology; we use coherent cohomology. (b) the formal proof builds the diagonal class from Jouanolou-type cocycles for the residue symbol and gluing by depth vanishing
; we use the local cohomology sheaf and the symbols $c_f$ of the Stacks Project. (c) the formal proof extracts the weight $h$
by a scaling parameter $t$ on the square-zero extension and a linear form reading off the coefficient of $t^h$;
we use the bigrading \eqref{p8:wh:eq:prodforms} of forms on $Z\times Z$, which is the same bookkeeping ($t^p$ marks the $\whpr_1^*\whO^p$-part). (d) the formal proof's
Künneth is the surjectivity of cross products; we cite the isomorphism and use only surjectivity. (e) the formal proof obtains a functional equal to $1$ on
point classes from linear independence of the $\lambda_d$-images of distinct point classes, proved by Noether normalisation, transfer and induction on
$\mathbb P^n$ in its $p$-adic cohomology; we prove constancy of point classes on components by the
same local computation (\cref{p8:wh:prop:functional}) and cite their nonvanishing \Stacks{0G8E}, which rests on Serre--Grothendieck duality. (f) The formal proof assumes
characteristic $0$, $k\subset\overline\Q_p$, $W$ projective, $Y$ proper; none of these is used here (\cref{p8:wh:rem:char}). The mathematical content of the
substantive core (pull-back of the diagonal symbol to a simple coincidence via the transformation law) is the same.
\end{remark}

\begin{remark}[characteristic and properness]\label{p8:wh:rem:char}
No step uses $\operatorname{char}k=0$: the cited Stacks items are for arbitrary fields, and \cref{p8:wh:lem:local} uses only that $k$ is the residue field
at a $k$-point. Algebraic closedness is used twice: closed points of $C$ are coincidences (Step 2 of \cref{p8:wh:prop:local}), and global functions are constant
on connected components (\cref{p8:wh:prop:functional}). Properness of $Z$ is not used (only separatedness, for \cref{p8:wh:lem:kunneth} and for $\Delta$ to be
closed); properness of $W$ is used for \Stacks{0BUG} and \Stacks{0G8E}.
Atiyah and Bott record that, in the algebraic setting, Serre--Grothendieck duality yields their formula over arbitrary characteristic
(\cref{p8:wh:rem:AB}); here only the vanishing half is proved, and duality enters only inside the cited \Stacks{0G8E}.
\end{remark}

\begin{remark}[singular covers; push-forward]\label{p8:wh:rem:singular}
The covers $W_i$ of the formal proof are projective and reduced over $R_0$ but not smooth at the places of the level. Only their fibre over $k=\C$ enters,
which is smooth because $\pi$ is finite \'etale in characteristic $0$; the formal proof proves and uses this smoothness. In the standard setting this is a property of the Shimura tower (I2), not of the Lefschetz argument.
No cycle on $Z\times Z$ and no push-forward $\pi_*$ is used: a Hecke correspondence enters only through the pairs of morphisms $(\pi,u_g)$ on the cover, as in the formal proof
($\pi^*\circ T=\sum_gp_g^*$).
\end{remark}

\subsection{Comparison with the formal proof}\label{p8:wh:sec:lean}

The differences from the formal proof are described in the preceding remarks.
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Flbar}{\overline{\mathbb F}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dcris}{D_{\rm cris}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Fr}{\mathrm{Fr}}

\section{Local data, the linear Frobenius, and coefficients in \texorpdfstring{$\Qlbar$}{Qlbar}}\label{p8:ld:sec}

\cref{p8:ld:prop:localdata} proves the two existence statements of \cref{p8:prop:localdata}: (b) for an arbitrary representation of the decomposition group on a $\Ql$-vector space (no finiteness, no continuity), covering its uses in \S\ref{p8:subsec:data} and for $V_\theta$ in \cref{p8:crB:thm:I10}; (a) with uniqueness of $j$ given $e$ and the image of $j$. \cref{p8:ld:cor:kills} gives an intrinsic form of $Q$ killing $(s,m)$. \cref{p8:ld:lem:descent,p8:ld:prop:Qlbar} extend the dictionary \ref{p8:coh:D1}--\ref{p8:coh:D4} of \cref{p8:coh:lem:dict} to representations on $\Qlbar$-spaces, including jumps at every $\gamma$; see \cref{p8:coh:rem:Qlbar}. \cref{p8:ld:lem:func,p8:ld:lem:subcris,p8:ld:prop:sub} give multiplicativity and naturality of linear Frobenius, transport of killing polynomials, potential crystallinity and jumps along maps equivariant near~$1$, change of group, and Hodge--Tate frames, in the form used at Iwahori places (\cref{p8:thm:levels}(b),(c)), for conjugation and retracts (part of the representation level of \cref{p8:prop:polar}) and for the seed's rank cut. \cref{p8:ld:lem:dual,p8:ld:prop:conj} give potential crystallinity, killing polynomials at inertia ($s\mapsto s^{-1}$) and jumps ($u\mapsto-u-a$) under twisted duals, and the local clauses at conjugate places (finite type, jumps, killing polynomials at inertia), the representation level of \cref{p8:prop:polar}. The arguments use Part~VII \xlab{p7:gf:bmax}(b),(c),(d), \cref{p8:coh:lem:dict} (D1), (D2) and its proof, \cref{p8:coh:prop:I13}(a),(b), and \cref{p8:lem:lattice}; \S\ref{p8:ld:sec:dual} also uses Part~VII \xlab{p7:gf:bmax}(a) with base item (B8). For (b), this section follows the formal proof's route (a basis of periods fixed near $1$, \cref{p8:ld:lem:basis}); the regularity step (\cref{p8:ld:lem:reg}) is proved from Fontaine's injectivity theorem. For coefficients in $\Qlbar$ the text descends to a finite extension $L$ and uses the standard theory for $L$-representations; the formal proof works over $\Qlbar$ directly (\cref{p8:ld:rem:R}). Potential crystallinity of subobjects is proved for continuous finite-dimensional representations, by descent and a dimension count; the formal proof proves it for arbitrary modules (\cref{p8:ld:rem:funcR}). Potential crystallinity of a twisted dual is proved for continuous representations, by descent and a dual basis of fixed periods; the formal proof proves it for arbitrary modules by a retraction (\cref{p8:ld:rem:dualR}).

\subsection{Setting}\label{p8:ld:sec:setting}
$\ell$ is any prime, $G_{\Ql}=\Gal(\Qlbar/\Ql)$ with the Krull topology, $\Cl$ the completion of $\Qlbar$, $\chi$ the cyclotomic character.
$\Bmax$, $\varphi$, $B_{\rm cris}\subseteq\Bmax\subset B_{\rm dR}$ and the actions of $G_{\Ql}$ are those of Part~VII, \xlab{p7:gf:bmax}, with
$p=\ell$; $\Bmax$ is a $\Ql$-algebra and a domain (a subring of the field $B_{\rm dR}$, \cite[Exp.~II, 1.5.5, p.~73]{FontaineExpII1994}). For a
finite extension $L\subset\Qlbar$ of $\Ql$, $L_0$ is its maximal unramified subfield and $G_L=\Gal(\Qlbar/L)$; by Galois theory the open
subgroups of $G_{\Ql}$ are exactly the $G_L$.

\begin{definition}[Local groups and their periods]\label{p8:ld:def:local}
A \emph{local group} is a pair $(\Gamma,j)$: a group $\Gamma$ and a homomorphism $j\colon\Gamma\to G_{\Ql}$ whose image is open. For an open
subgroup $U$ of $G_{\Ql}$ put $\Gamma_U=j^{-1}(U)$; a statement holds \emph{for $g$ near $1$} if it holds for all $g$ in some $\Gamma_U$. We put
$\chi(g)=\chi(j(g))$. Let $V$ be a $\Ql$-vector space (of any dimension) with a $\Ql$-linear action $\rho$ of $\Gamma$, and $M=\Bmax\otimes_{\Ql}V$
$(=\Bmax\otimes_{\Z_\ell}V)$. For $g\in\Gamma$ let $t_g=j(g)\otimes\rho(g)$ on $M$; it is additive and $t_g(bx)=j(g)(b)\,t_g(x)$ for $b\in\Bmax$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Dpcris(V)=\bigcup_UM^{\Gamma_U}$ (fixed vectors of the $t_g$, $g\in\Gamma_U$), $U$ running over the open subgroups of $G_{\Ql}$. $V$ is
\emph{crystalline} if $M^\Gamma$ spans $M$ over $\Bmax$, \emph{potentially crystalline} if $\Dpcris(V)$ does.
\item A \emph{Weil pair} is $(s,m)$, $s\in\Gamma$, $m\ge0$, such that $j(s)^{-1}$ acts on the residue field $\Flbar$ of $\Zlbar$ as $x\mapsto x^{\ell^m}$.
For it, $\Fr_{s,m}=(\varphi^m\circ j(s))\otimes\rho(s)$ on $M$ (well defined: $\varphi^m\circ j(s)$ is a $\Ql$-linear ring endomorphism of $\Bmax$), and a
\emph{linear Frobenius} for $(s,m)$ is a $\Bmax$-linear endomorphism of $M$ that agrees with $\Fr_{s,m}$ on $\Dpcris(V)$.
\item If $V$ is moreover a $\Qlbar$-vector space and $\rho$ is $\Qlbar$-linear, $a\in\Qlbar$ acts on $M$ as $1\otimes a$; a polynomial $Q\in\Qlbar[X]$
\emph{kills} $(s,m)$ if $V$ is potentially crystalline, there is a linear Frobenius $\beta$ for $(s,m)$, and $Q(\beta)=0$, the coefficients acting
in this way. For $\gamma\colon\Qlbar\to\Cl$ and $u\in\Z$, $\mathcal H_u(V,\gamma)$ is the $\Qlbar$-space (with $(cf)(x)=c\,f(x)$) of the additive maps
$f\colon V\to\Cl$ with $f(ax)=\gamma(a)f(x)$ such that for each $x\in V$: $f(\rho(g)x)=\chi(g)^{-u}\,j(g)\bigl(f(x)\bigr)$ for $g$ near $1$. The
\emph{multiplicity of the jump} $u$ at $\gamma$ is $\dim_{\Qlbar}\mathcal H_u(V,\gamma)$ ($0$ if infinite in the formal proof).
\end{enumerate}
\end{definition}
These are the formal proof's definitions, specialised to coefficient modules that are $\Ql$- (resp.\ $\Qlbar$-) vector spaces, read in its source (rows of \S\ref{p8:ld:sec:lean}); the formal proof's $\mathrm{linearFrob}$ is \emph{a chosen} linear Frobenius
(a choice operator), so the formal proof's ``$Q$ kills $(s,m)$'' has the meaning of (iii) once a linear Frobenius is known to exist, which is
\cref{p8:ld:prop:localdata}(b). Since $j(\Gamma)$ is open, $j(\Gamma_U)=U\cap j(\Gamma)$ is an open subgroup of $G_{\Ql}$, hence equal to $G_L$ for a
finite $L$.

\begin{lemma}[\NumberTag{GAL}\enspace The decomposition group as a local group]\label{p8:ld:lem:open}
Let $(e,j)$ be a local datum at a place $B$ of $\Qbar$ above $w\mid\ell$ in the sense of \S\ref{p8:subsec:data} \textup{(}or an $\ell$-adic local
datum in the sense of \S\ref{p8:coh:sec:setting}\textup{)}. Then $(D_B,j)$ is a local group, the subgroups $\Gamma_U$ are open in $D_B$, and every open
subgroup of $D_B$ contains some $\Gamma_U$. Consequently ``for $g$ in an open subgroup of $D_B$'' and ``for $g$ near $1$'' mean the same, and
$\Dpcris$, crystalline, potentially crystalline, Weil pairs, ``kills'' and the jumps of \S\ref{p8:subsec:data} are those of
\cref{p8:ld:def:local} for $(D_B,j)$ and $V=\Qlbar^n$ with $D_B$ acting through $\rho$.
\end{lemma}
\begin{proof}
$j$ is continuous and injective with open image, and $D_B$ is compact (a closed subgroup of the profinite $G_E$), so $j$ is a homeomorphism onto the
open subgroup $j(D_B)$. Hence $\Gamma_U$ is open, and for an open subgroup $H\subseteq D_B$, $j(H)$ is open in $G_{\Ql}$ and contains an open
subgroup $U$, so $H=j^{-1}(j(H))\supseteq\Gamma_U$. If $H\supseteq\Gamma_U$, then $M^H\subseteq M^{\Gamma_U}$; so the two unions defining $\Dpcris$
agree, and likewise for the conditions on the jumps. The remaining notions are literally the same.
\end{proof}

\subsection{Local data exist}\label{p8:ld:sec:datum}

\begin{proposition}[\NumberTag{GAL}\enspace Local data and linear Frobenius]\label{p8:ld:prop:localdata}
\textup{(a)} Let $w\mid\ell$ be a place of $E$ and $B$ a place of $\Qbar$ above $w$. There is a field embedding $e\colon\Qbar\to\Qlbar$ with
$e^{-1}(\Zlbar)=B$. For every such $e$ there is exactly one map $j\colon D_B\to G_{\Ql}$ with $j(s)(e(x))=e(s(x))$ for $s\in D_B$, $x\in\Qbar$; it is
a continuous injective homomorphism, and its image is $G_K$, $K=\Ql\,e(E)$ the (finite) extension generated by $e(E)$. So $(e,j)$ is a local
datum at $B$ in the sense of \S\ref{p8:subsec:data} and an $\ell$-adic local datum in the sense of \S\ref{p8:coh:sec:setting}; and every local datum
$(e,j)$ at $B$ has $j(D_B)=G_K$.\\
\textup{(b)} Let $(\Gamma,j)$ be a local group, $V$ a $\Ql$-vector space with a $\Ql$-linear action $\rho$ of $\Gamma$, potentially crystalline, and
$(s,m)$ a Weil pair. Then there is exactly one linear Frobenius $\beta_{s,m}$ for $(s,m)$.
\end{proposition}
Part (b) contains \cref{p8:prop:localdata}(b) (by \cref{p8:ld:lem:open}, for $\Gamma=D_B$ and $V=\Qlbar^n$ with $D_B$ acting through $\rho$), and it
applies as well to a representation of $D_B$ alone, such as $V_\theta$ of \cref{p8:crB:thm:I10}(c). No continuity and no finiteness of $V$ is used.
Part (b) is proved in \S\ref{p8:ld:sec:frob}.

\begin{proof}[Proof of \textup{(a)}]
\emph{The embedding.} For each number field $F\subset\Qbar$, $B\cap F$ is a valuation ring of $F$ containing $\cO_F$ and not equal to $F$ (it lies above
$w$), so it is the localisation of $\cO_F$ at a prime above $\ell$; let $|\cdot|_{B,F}$ be the absolute value of $F$ with this valuation ring that
extends the $\ell$-adic absolute value $|\cdot|$ of $\Q$. These are compatible for $F\subseteq F'$ (the restriction of $|\cdot|_{B,F'}$ to $F$ has
valuation ring $B\cap F$ and extends $|\cdot|$, so it equals $|\cdot|_{B,F}$ by \cite[Ch.~II, (3.3) and the remark after its proof, p.~117]{Neukirch1999}:
absolute values with the same valuation ring are equivalent, and equivalent ones that agree at $\ell$ are equal). They define an absolute value
$|\cdot|_B$ on $\Qbar$ with valuation ring $B$ extending $|\cdot|$. By the extension theorem \cite[Ch.~II, (8.1)(i), pp.~161--162]{Neukirch1999}
there is a $\Q$-embedding $e\colon\Qbar\to\Qlbar$ with $|e(x)|=|x|_B$; then $e^{-1}(\Zlbar)=B$.

\emph{Density.} Let $F_\ell=e(\Qbar)$, the set of elements of $\Qlbar$ algebraic over $\Q$ ($e(\Qbar)$ is algebraically closed and algebraic over $\Q$). We
show that the field $F_\ell\Ql$ generated by $F_\ell$ and $\Ql$ is $\Qlbar$, and more precisely that every $\alpha\in\Qlbar$ lies in $\Ql(\beta)$ for
some $\beta\in F_\ell$. Let $g\in\Ql[X]$ be the minimal polynomial of $\alpha$, with distinct roots $\alpha=\alpha_1,\dots,\alpha_d$ (characteristic $0$).
As $\Q$ is dense in $\Ql$, there are monic $h\in\Q[X]$ with coefficients arbitrarily close to those of $g$; for such $h$ close enough, $h$ has a root
$\beta$ with $|\alpha-\beta|<|\alpha-\alpha_i|$ for $i\ge2$ (continuity of roots, \cite[Ch.~II, \S6, Exercise~1, p.~152]{Neukirch1999}), and
$\beta\in F_\ell$. By Krasner's lemma \cite[Ch.~II, \S6, Exercise~2, p.~152]{Neukirch1999}, $\Ql(\alpha)\subseteq\Ql(\beta)$.

\emph{The map $j$.} Let $s\in D_B$. The absolute values $x\mapsto|e(s(x))|=|s(x)|_B$ and $|\cdot|_B$ of $\Qbar$ have the valuation rings $s^{-1}(B)=B$ and $B$
and agree on $\Q$, so they are equal (as above). By \cite[Ch.~II, (8.1)(ii), p.~162]{Neukirch1999} the $\Q$-embeddings $e\circ s$ and $e$ are conjugate
over $\Ql$: $e\circ s=\tilde s\circ e$ for some $\tilde s\in G_{\Ql}$. An element of $G_{\Ql}$ is determined by its values on $F_\ell$, since it fixes $\Ql$ and
$F_\ell\Ql=\Qlbar$; so $\tilde s$ is unique, and $j(s)=\tilde s$ is the only possible value. By uniqueness, $j(st)\circ e=e\circ st=j(s)\circ e\circ t=j(s)j(t)\circ e$
gives $j(st)=j(s)j(t)$; and $j(s)=1$ forces $e\circ s=e$, i.e.\ $s=1$.

\emph{The image.} $j(s)$ fixes $\Ql$ and $e(E)$, so $j(D_B)\subseteq G_K$. Conversely let $\tau\in G_K$. Then $\tau(F_\ell)=F_\ell$, and
$s=e^{-1}\tau e$ is an automorphism of $\Qbar$ fixing $E$. Every element of $G_{\Ql}$ preserves $|\cdot|$ on $\Qlbar$ (uniqueness of the extension of
the absolute value, \cite[Ch.~II, (4.8), p.~131]{Neukirch1999}), so $|s(x)|_B=|\tau(e(x))|=|e(x)|=|x|_B$, $s(B)=B$, $s\in D_B$, and $j(s)=\tau$ by
uniqueness. So $j(D_B)=G_K$, which is open ($K$ is finite over $\Ql$).

\emph{Continuity.} The groups $G_M$, $M\supseteq K$ finite, form a basis of neighbourhoods of $1$ in $G_K$; as $j$ is a homomorphism it suffices that
each $j^{-1}(G_M)$ is open. Write $M=K(\alpha)$ and choose $\beta\in F_\ell$ with $\Ql(\alpha)\subseteq\Ql(\beta)$ (density step). Then $j^{-1}(G_M)$ contains
$j^{-1}(G_{K(\beta)})=\{s\in D_B:s(e^{-1}\beta)=e^{-1}\beta\}=D_B\cap\Gal(\Qbar/E(e^{-1}\beta))$, an open subgroup of $D_B$; a subgroup containing an open
subgroup is open.

\emph{Every local datum.} If $(e,j')$ is a local datum at $B$, then $j'(s)$ satisfies $j'(s)\circ e=e\circ s$, so $j'=j$ by uniqueness, and $j'(D_B)=G_K$.
Finally $K$ is closed in $\Qlbar$ (finite-dimensional over the complete $\Ql$), so it is the closure of $\Ql\,e(E)$, and $j$ is a homeomorphism onto
$G_K$ (\cref{p8:ld:lem:open}): clauses (a)--(c) of \S\ref{p8:coh:sec:setting} hold.
\end{proof}

\subsection{Regularity, and a basis of periods}\label{p8:ld:sec:reg}

\begin{lemma}[\GeometryTag{HOD}\enspace Regularity of $\Bmax$]\label{p8:ld:lem:reg}
Let $L\subset\Qlbar$ be finite over $\Ql$, and $b,w\in\Bmax$ with $b\neq0$ and $b\cdot g(w)=g(b)\cdot w$ for all $g\in G_L$. Then $w=ab$ with $a\in L_0$.
\end{lemma}
\begin{proof}
By Part~VII, \xlab{p7:gf:bmax}(b),(c), $\varphi$ maps $\Bmax$ injectively into $B_{\rm cris}$, commutes with $G_{\Ql}$, and acts on $L_0\subset\Bmax$ as
the Frobenius $\sigma$. So $b'=\varphi(b)\neq0$ and $w'=\varphi(w)$ lie in $B_{\rm cris}$ and $b'g(w')=g(b')w'$ for $g\in G_L$. In the field
$B_{\rm dR}\supseteq B_{\rm cris}$, on which $G_{\Ql}$ acts by field automorphisms extending its action on $B_{\rm cris}$, put $c=w'/b'$; then
$b'g(c)g(b')=b'g(w')=g(b')w'=g(b')cb'$, so $g(c)=c$ for $g\in G_L$, and $c\in B_{\rm dR}^{G_L}=L$
\cite[Exp.~II, 1.5.7, p.~74]{FontaineExpII1994} (for the open subgroup $G_L$ of $G_{\Ql}$). The map $\iota_L\colon L\otimes_{L_0}B_{\rm st}\to
B_{\rm dR}$, $x\otimes y\mapsto x\,\iota(y)$, is injective \cite[Exp.~II, Thm.~4.2.4, p.~86]{FontaineExpII1994}, applied with $L$ as base field as
stated in \cite[Exp.~III, 5.1.2 (paragraph before the Proposition), p.~155]{Fontaine1994}; here $B_{\rm st}=B_{\rm cris}[u]$ is a polynomial ring over
$B_{\rm cris}$ \cite[Exp.~II, 3.1.6, p.~81]{FontaineExpII1994} and $\iota$ is a homomorphism of $B_{\rm cris}$-algebras (loc.\ cit.\ 4.2.3, p.~86), so
its restriction to $L\otimes_{L_0}B_{\rm cris}$ ($L$ is free over $L_0$) is the injective map $x\otimes y\mapsto xy$ (products in $B_{\rm dR}$).
Here the two embeddings of $L_0$ in $B^+_{\rm dR}$ --- through $W(\Flbar)[1/\ell]\subset B_{\rm cris}$ (Part~VII, \xlab{p7:gf:bmax}(c)) and through
$L\subset\Qlbar\subset B^+_{\rm dR}$ --- coincide. Both take values in $(B^+_{\rm dR})^{G_L}$, and $\theta\colon B^+_{\rm dR}\to\Cl$ is injective there, since
$(\mathrm{Fil}^1B_{\rm dR})^{G_L}=0$ \cite[Exp.~II, 1.5.7, p.~74]{FontaineExpII1994} (the case $i=1$, passing to the limit over $j$). Both composites with
$\theta$ are the inclusion $L_0\subset\Cl$: $L_0=\Ql(\zeta)$ for a root of unity $\zeta$ of order prime to $\ell$, and $\theta$ maps the Teichm\"uller element of
$W(\Flbar)$ attached to $\bar\zeta$ to the root of unity in $\cO_{\Cl}$ reducing to $\bar\zeta$, which is $\zeta$. (The constructions of $B_{\rm cris}$ and
$B_{\rm dR}$ and the embedding of the first in the second are functorial in the base field, compatibly for $\Ql\subseteq L$
\cite[Exp.~II, 4.2.5~d), pp.~86--87]{FontaineExpII1994}.) Let $1=e_1,\dots,e_d$ be an
$L_0$-basis of $L$ and $c=\sum_kc_ke_k$, $c_k\in L_0$. The element $\sum_ke_k\otimes c_kb'-1\otimes w'$ of $L\otimes_{L_0}B_{\rm cris}=\bigoplus_ke_k\otimes B_{\rm cris}$
maps to $cb'-w'=0$, so it is $0$: $c_kb'=0$ for $k\ge2$ and $c_1b'=w'$. As $b'\ne0$ in the domain $B_{\rm cris}$, $c_k=0$ for $k\ge2$. Put
$a=\sigma^{-1}(c_1)\in L_0$; then $\varphi(ab)=c_1b'=w'=\varphi(w)$, and $w=ab$ by injectivity of $\varphi$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace A basis of periods fixed near $1$]\label{p8:ld:lem:basis}
Let $(\Gamma,j)$, $V$, $M$ be as in \cref{p8:ld:def:local}, with $V$ potentially crystalline. Then there is a subset $S\subseteq\Dpcris(V)$ which is a
$\Bmax$-basis of $M$. For every $y\in\Dpcris(V)$, with $y=\sum_ia_ix_i$ \textup{(}$x_i\in S$ distinct, $a_i\in\Bmax$\textup{)}, there is a finite extension
$L$ of $\Ql$ with $a_i\in L_0$ for all $i$.
\end{lemma}
\begin{proof}
$M$ is a free $\Bmax$-module (a $\Ql$-basis of $V$ gives a basis), hence torsion-free, $\Bmax$ being a domain. By Zorn's lemma there is a maximal
$\Bmax$-linearly independent subset $S$ of $\Dpcris(V)$. Let $y\in\Dpcris(V)\smallsetminus S$. By maximality there are distinct $x_1,\dots,x_k\in S$ and
$b,w_1,\dots,w_k\in\Bmax$, not all zero, with $by=\sum_iw_ix_i$; $b\ne0$ as $S$ is independent. Each of $y,x_1,\dots,x_k$ is fixed by some $\Gamma_{U'}$, and
$\Gamma_{U'}\cap\Gamma_{U''}=\Gamma_{U'\cap U''}$, so all are fixed by one $\Gamma_U$; $j(\Gamma_U)=G_L$ for a finite $L$. For $g\in\Gamma_U$, applying $t_g$
gives $j(g)(b)\,y=\sum_ij(g)(w_i)x_i$; comparing $b\cdot(\text{this})$ with $j(g)(b)\cdot(by)$ and using the independence of the $x_i$,
$b\,j(g)(w_i)=j(g)(b)\,w_i$ for all $i$ and all $g\in\Gamma_U$, i.e.\ for all elements of $G_L$. By \cref{p8:ld:lem:reg}, $w_i=a_ib$ with $a_i\in L_0$; so
$b\bigl(y-\sum_ia_ix_i\bigr)=0$ and $y=\sum_ia_ix_i$. Hence $\Dpcris(V)$, which spans $M$, lies in the span of $S$, and $S$ is a basis. For $y\in S$
the coordinate statement is trivial ($a=1$); for $y\notin S$ the coordinates are the $a_i\in L_0$ just found, by uniqueness of coordinates.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{ALG}\enspace Weil pairs fix the unramified periods]\label{p8:ld:lem:weil}
If $(s,m)$ is a Weil pair of the local group $(\Gamma,j)$ and $L$ is finite over $\Ql$, then $\varphi^m(j(s)(a))=a$ for all $a\in L_0\subset\Bmax$.
\end{lemma}
\begin{proof}
$L_0\subseteq W(\Flbar)[1/\ell]\subset\Bmax$ (Part~VII, \xlab{p7:gf:bmax}(c)). An element $g\in G_{\Ql}$ acts on $W(\Flbar)[1/\ell]$ through its image $\bar g$ in
$\Gal(\Flbar/\mathbb F_\ell)$ (proof of \cref{p8:coh:lem:dict}, \ref{p8:coh:D2}, the parenthesis on the section $\Flbar\to\cO^\flat$), and $\varphi$ acts on it as
the Witt vector Frobenius $\sigma$, the map induced by $x\mapsto x^\ell$ (loc.\ cit.\ and \xlab{p7:gf:bmax}(c)). For $g=j(s)$ the Weil-pair condition says
$\bar g=\sigma^{-m}$. So $\varphi^m\circ j(s)$ is $\sigma^m\sigma^{-m}=\mathrm{id}$ on $W(\Flbar)[1/\ell]$.
\end{proof}

\subsection{The linear Frobenius}\label{p8:ld:sec:frob}

\begin{proof}[Proof of \cref{p8:ld:prop:localdata}\textup{(b)}]
Uniqueness: two $\Bmax$-linear maps agreeing on the spanning set $\Dpcris(V)$ are equal. Existence: let $S$ be as in \cref{p8:ld:lem:basis} and $\beta$
the $\Bmax$-linear endomorphism of $M$ with $\beta(x)=\Fr_{s,m}(x)$ for $x\in S$. For $y\in\Dpcris(V)$ write $y=\sum_ia_ix_i$ with $x_i\in S$ and
$a_i\in L_0$ (\cref{p8:ld:lem:basis}). Since $\Fr_{s,m}(bz)=\varphi^m(j(s)(b))\,\Fr_{s,m}(z)$ for $b\in\Bmax$, \cref{p8:ld:lem:weil} gives
$\Fr_{s,m}(y)=\sum_i\varphi^m(j(s)(a_i))\Fr_{s,m}(x_i)=\sum_ia_i\beta(x_i)=\beta(y)$.
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Killing polynomials, intrinsically]\label{p8:ld:cor:kills}
In the situation of \cref{p8:ld:prop:localdata}\textup{(b)} let $V$ be a $\Qlbar$-vector space with $\rho$ $\Qlbar$-linear. Then $\Fr_{s,m}$ and the
operators $1\otimes a$ \textup{(}$a\in\Qlbar$\textup{)} map $\Dpcris(V)$ into itself and commute there, and for $Q\in\Qlbar[X]$: $Q$ kills $(s,m)$ if and
only if $Q(\Fr_{s,m}|_{\Dpcris(V)})=0$. In particular this holds for the formal proof's $\mathrm{linearFrob}$, which is $\beta_{s,m}$.
\end{corollary}
\begin{proof}
For $g\in\Gamma$, $t_g\circ\Fr_{s,m}=\Fr_{s,m}\circ t_{s^{-1}gs}$, because $\varphi$ commutes with $G_{\Ql}$ (\xlab{p7:gf:bmax}(b)). If $d$ is fixed by
$\Gamma_U$, then $\Fr_{s,m}(d)$ is fixed by $s\Gamma_Us^{-1}=\Gamma_{j(s)Uj(s)^{-1}}$; and $1\otimes a$ commutes with every $t_g$ ($\rho(g)$ is
$\Qlbar$-linear) and with $\Fr_{s,m}$. By the proof of (b), $\beta_{s,m}$ restricts to $\Fr_{s,m}$ on $\Dpcris(V)$, so $Q(\beta_{s,m})$ restricts to
$Q(\Fr_{s,m}|_{\Dpcris(V)})$; and the $\Bmax$-linear $Q(\beta_{s,m})$ vanishes if and only if it vanishes on the spanning set $\Dpcris(V)$. The formal proof's
$\mathrm{linearFrob}$ is a linear Frobenius whenever one exists (its defining choice), hence equals $\beta_{s,m}$ by uniqueness.
\end{proof}
For $s$ in inertia and $m=0$ this is the form in which \cref{p8:lem:lattice} states the inertia clause (there on $\Dpcris(T)$, here on
$\Dpcris(V)$); for crystalline $V$ the condition becomes one on
$\Dcris$ (\cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q3}).

\subsection{Coefficients in \texorpdfstring{$\Qlbar$}{Qlbar}: the dictionary}\label{p8:ld:sec:Qlbar}
Throughout this subsection $(e,j)$ is a local datum at $B$, $\Gamma=D_B$, and $j(D_B)=G_K$ (\cref{p8:ld:prop:localdata}(a)); $K_0$ is as in
\S\ref{p8:coh:sec:setting} and $f_K=[k_K:\mathbb F_\ell]$ (written $f_w$ there). For an open $U$, $K_U$ is the finite extension with $j(\Gamma_U)=G_{K_U}$, and through
$j$ the group $\Gamma_U$ is identified with $G_{K_U}$ (\cref{p8:ld:lem:open}).

\begin{lemma}[\NumberTag{LIN}\enspace Descent to a finite extension]\label{p8:ld:lem:descent}
Let $\Gamma$ be a compact Hausdorff topological group and $r\colon\Gamma\to\GL_N(\Qlbar)$ continuous, $\GL_N(\Qlbar)\subset M_N(\Qlbar)=\Qlbar^{N^2}$ carrying the
$\ell$-adic topology. Then there is a finite extension $L$ of $\Ql$ with $r(\Gamma)\subseteq\GL_N(L)$,
and an $r(\Gamma)$-stable $\cO_L$-lattice $T\subset L^N$. So $V=\Qlbar^N=\Qlbar\otimes_LV_L$ with $V_L=L^N$, and $V=\Qlbar\otimes_{\cO_L}T$ as in
\cref{p8:lem:lattice}.
\end{lemma}
\begin{proof}
By the density step of the proof of \cref{p8:ld:prop:localdata}(a), every finite extension of $\Ql$ in $\Qlbar$ lies in some $\Ql(\beta)$, $\beta$ in the
countable field $F_\ell$; so $\GL_N(\Qlbar)=\bigcup_\beta\GL_N(\Ql(\beta))$ is a countable union. Each $\Ql(\beta)$ is complete \cite[Ch.~II, (4.8),
p.~131]{Neukirch1999}, hence closed in $\Qlbar$, so $\GL_N(\Ql(\beta))$ is closed in $\GL_N(\Qlbar)$ and $r^{-1}(\GL_N(\Ql(\beta)))$ is a closed subgroup of
$\Gamma$. By Baire's theorem for the compact Hausdorff space $\Gamma$ one of them has an interior point, so it is an open subgroup, of finite index by
compactness; with coset representatives $g_1,\dots,g_k$, let $L$ be generated over $\Ql(\beta)$ by the entries of the $r(g_i)$ and $r(g_i)^{-1}$. Then
$r(\Gamma)\subseteq\GL_N(L)$. The subgroup $\Gamma'=r^{-1}(\GL_N(\cO_L))$ is open ($\GL_N(\cO_L)$ is open in $\GL_N(L)$, as $|\cdot|$ takes discrete
values on $L$), hence of finite index; with coset representatives $h_1=1,h_2,\dots,h_{k'}$ of $\Gamma/\Gamma'$, $T=\sum_ir(h_i)\cO_L^N$ is a finitely generated
torsion-free, hence free, $\cO_L$-module containing $\cO_L^N$, so a lattice, and it is $r(\Gamma)$-stable since $r(g)r(h_i)\cO_L^N=r(h_{i'})r(\gamma')\cO_L^N=r(h_{i'})\cO_L^N$
for $gh_i=h_{i'}\gamma'$, $\gamma'\in\Gamma'$.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace Dictionary for $\Qlbar$-coefficients]\label{p8:ld:prop:Qlbar}
Let $L$ be finite over $\Ql$, $V_L$ a finite-dimensional $L$-vector space with a continuous $L$-linear action $\rho_L$ of $D_B$, $N=\dim_LV_L$, and
$V=\Qlbar\otimes_LV_L$ with $\rho=1\otimes\rho_L$ \textup{(}by \cref{p8:ld:lem:descent}, every continuous $\rho\colon D_B\to\GL_N(\Qlbar)$ is of this
form\textup{)}. Through $j$, $V_L$ is a finite-dimensional $\Ql$-representation of $G_K$ with commuting $L$-action, and $\Dcris(V_L)$, $\varphi_D$ are as in
\cref{p8:coh:lem:dict}.
\begin{enumerate}[label=\textup{(D\arabic*$'$)}]
\item\label{p8:ld:Q1} $V$ is crystalline if and only if $V_L$ is crystalline. Then $(\Bmax\otimes V)^{D_B}=\Dcris(V_L)\otimes_L\Qlbar$,
and $\Bmax\otimes_{K_0}(\Dcris(V_L)\otimes_L\Qlbar)\to\Bmax\otimes V$ is bijective. $V$ is potentially crystalline if and only if $V_L|_{\Gamma_U}$ is
crystalline for some open $U$, i.e.\ $V_L$ is potentially crystalline in Fontaine's sense.
\item\label{p8:ld:Q2} If $V$ is crystalline and $(s,m)$ is a Weil pair, then $f_K\mid m$, $\varphi_D^m$ is $K_0$- and $L$-linear, and $\beta_{s,m}$
\textup{(}the formal proof's $\mathrm{linearFrob}(s,m)$\textup{)} is the $\Bmax$-linear extension of $\varphi_D^m\otimes1$ on $\Dcris(V_L)\otimes_L\Qlbar$ through \ref{p8:ld:Q1}.
\item\label{p8:ld:Q3} Under \ref{p8:ld:Q2}, $Q\in\Qlbar[X]$ kills $(s,m)$ if and only if $Q(\varphi_D^m\otimes1)=0$ on
$\Dcris(V_L)\otimes_L\Qlbar$, the coefficients acting on the factor $\Qlbar$.
\item\label{p8:ld:Q4} Let $V$ be potentially crystalline, $g\in G_{\Ql}$, $\gamma=g|_{\Qlbar}\colon\Qlbar\to\Cl$ and $\tau=g|_L$, and let
$W_\tau=\Cl\otimes_{L,\tau}V_L$, on which $g'\in\Gamma_U$ acts by $j(g')\otimes\rho_L(g')$ for every open $U$ with $j(\Gamma_U)$ fixing $\tau(L)$. Then
$W_\tau$ has a $\Cl$-basis $y_1,\dots,y_N$ and there are $k_1,\dots,k_N\in\Z$ with $(j(g')\otimes\rho_L(g'))y_l=\chi(g')^{-k_l}y_l$ for $g'$ near $1$. For
every $u\in\Z$, the number $h_\tau(u)=\#\{l:k_l=u\}$ is the $\Cl$-dimension of the span of the vectors $y\in W_\tau$ with
$(j(g')\otimes\rho_L(g'))y=\chi(g')^{-u}y$ for $g'$ near $1$ \textup{(}the multiplicity of the Hodge--Tate weight $u$ of $W_\tau$, sign of
\ref{p8:coh:D4}\textup{)}, and
\[
\dim_{\Qlbar}\mathcal H_u(V,\gamma)=h_\tau(u)<\infty .
\]
So the jumps of $V$ at $\gamma$ are the multiset $\{k_1,\dots,k_N\}$ of Hodge--Tate weights of
$W_\tau$, $N$ in number.
\end{enumerate}
\end{proposition}
\begin{proof}
Put $M_L=\Bmax\otimes_{\Ql}V_L$. Then $\Bmax\otimes_{\Ql}V=M_L\otimes_L\Qlbar$, with $\Gamma$ acting on $M_L$ only. As in the proof of
\cref{p8:lem:lattice} (an $L$-basis of $\Qlbar$ splits $M_L\otimes_L\Qlbar$ into $\Bmax[\Gamma]$-summands isomorphic to $M_L$), for every subgroup $H$,
$(M_L\otimes_L\Qlbar)^H=M_L^H\otimes_L\Qlbar$, and the $\Bmax$-span of $M_L^H\otimes_L\Qlbar$ is all of $M_L\otimes_L\Qlbar$ if and only if $M_L^H$
spans $M_L$. Hence also $\Dpcris(V)=\Dpcris(V_L)\otimes_L\Qlbar$.

\ref{p8:ld:Q1} With $H=\Gamma$: $V$ is crystalline iff $M_L^\Gamma$ spans $M_L$, iff $V_L$ is crystalline by \ref{p8:coh:D1}; then $M_L^\Gamma=\Dcris(V_L)$ and
$\Bmax\otimes_{K_0}\Dcris(V_L)\to M_L$ is bijective (\ref{p8:coh:D1}). This map is $L$-linear ($L$ acting on $\Dcris(V_L)$ through $V_L$), and applying
$\otimes_L\Qlbar$ gives the stated bijection. If $V$ is potentially crystalline, $\Dpcris(V_L)$ spans the free $\Bmax$-module $M_L$ of finite rank
$\dim_{\Ql}V_L$; finitely many of its elements already span (each basis vector is a finite combination), and they are fixed by one $\Gamma_U$, so
$M_L^{\Gamma_U}$ spans and $V_L|_{\Gamma_U}$ is crystalline, by \ref{p8:coh:D1} for $G_{K_U}$ in place of $G_K$ (its proof uses only that the base field
is finite over $\Ql$). The converse is clear, $M_L^{\Gamma_U}\subseteq\Dpcris(V_L)$.

\ref{p8:ld:Q2} By \ref{p8:coh:D2} for $V_L$ and its proof (or, directly, by \cref{p8:ld:prop:localdata}(b) and uniqueness), $f_K\mid m$, $\varphi_D^m$ is $K_0$-linear, and the $\Bmax$-linear extension $\beta_L$ of $\varphi_D^m$ agrees
with $\Fr_{s,m}$ on $\Dpcris(V_L)$. $\varphi_D=\varphi\otimes1$ commutes with $L$, so $\beta_L$ is $L$-linear and $\beta=\beta_L\otimes_L1$ is defined on
$M_L\otimes_L\Qlbar$. It is $\Bmax$-linear and agrees with $\Fr_{s,m}=\Fr_{s,m}^{V_L}\otimes1$ on $\Dpcris(V)=\Dpcris(V_L)\otimes_L\Qlbar$, so it is
$\beta_{s,m}$; through \ref{p8:ld:Q1} it is the extension of $\varphi_D^m\otimes1$.

\ref{p8:ld:Q3} Under the bijection of \ref{p8:ld:Q1}, $1\otimes a$ ($a\in\Qlbar$) corresponds to $\mathrm{id}_{\Bmax}\otimes(1\otimes a)$ and $\beta_{s,m}$ to
$\mathrm{id}_{\Bmax}\otimes(\varphi_D^m\otimes1)$; so $Q(\beta_{s,m})$ corresponds to $\mathrm{id}_{\Bmax}\otimes_{K_0}Q(\varphi_D^m\otimes1)$, where
$Q(\varphi_D^m\otimes1)$ is $K_0$-linear. As $\Bmax\neq0$ is free over the field $K_0$, this vanishes iff $Q(\varphi_D^m\otimes1)=0$. Potential
crystallinity, the other half of ``kills'', holds.

\ref{p8:ld:Q4} \emph{The basis.} Choose an open $U_0$ such that $V_L|_{\Gamma_{U_0}}$ is crystalline (\ref{p8:ld:Q1}) and $j(\Gamma_{U_0})$ fixes
$\tau'(L)$ for each of the $[L:\Ql]$ embeddings $\tau'\colon L\to\Qlbar$ (finitely many finite extensions). Write $L=\Ql(\alpha)$, with minimal polynomial
$P_\alpha$; then $\Cl\otimes_{\Ql}L=\Cl[X]/(P_\alpha)\cong\prod_{\tau'}\Cl$, $c\otimes x\mapsto(c\,\tau'(x))_{\tau'}$, by the Chinese remainder theorem ($P_\alpha$
has the distinct roots $\tau'(\alpha)$ in $\Cl$); tensoring with $V_L$ over $L$, $\Cl\otimes_{\Ql}V_L\cong\bigoplus_{\tau'}W_{\tau'}$, $c\otimes x\mapsto(c\otimes x)_{\tau'}$.
For $g'\in\Gamma_{U_0}$ the action $j(g')\otimes\rho_L(g')$ on $W_{\tau'}$ is well defined ($j(g')$ fixes $\tau'(L)$) and the isomorphism is equivariant. By
\cref{p8:coh:prop:I13}(b) for the crystalline representation $V_L$ of $G_{K_{U_0}}$, $\Cl\otimes_{\Ql}V_L$ is spanned over $\Cl$ by vectors $y$ with
$(j(g')\otimes\rho_L(g'))y=\chi(g')^{-k}y$ for all $g'\in\Gamma_{U_0}$ (some $k\in\Z$ depending on $y$). The projection to $W_\tau$ is $\Cl$-linear, surjective and
equivariant, so $W_\tau$ is spanned by such vectors, and a basis $y_1,\dots,y_N$ can be chosen among them, with weights $k_l$; $\dim_{\Cl}W_\tau=\dim_LV_L=N$.

\emph{The weights are determined.} Let $y=\sum_lc_ly_l$ satisfy $(j(g')\otimes\rho_L(g'))y=\chi(g')^{-u}y$ for $g'$ in some $\Gamma_U\subseteq\Gamma_{U_0}$.
Comparing coefficients, $j(g')(c_l)=\chi(g')^{k_l-u}c_l$ for $g'\in\Gamma_U$, i.e.\ $h(c_l)=\chi(h)^{k_l-u}c_l$ for $h$ in the open subgroup $j(\Gamma_U)$ of $G_{\Ql}$.
By \cref{p8:coh:prop:I13}(a), $c_l=0$ unless $k_l=u$. So the span in question is the span of the $y_l$ with $k_l=u$, of dimension $h_\tau(u)$.

\emph{From $V$ to $V_L$.} Restriction $f\mapsto f|_{V_L}$ ($V_L=1\otimes V_L\subset V$) is a $\Qlbar$-linear bijection from the $\gamma$-semilinear maps
$V\to\Cl$ onto the $\tau$-semilinear maps $V_L\to\Cl$, with inverse $\phi\mapsto(c\otimes x\mapsto\gamma(c)\phi(x))$ (well defined: $(c,x)\mapsto\gamma(c)\phi(x)$ is
$L$-balanced since $\gamma|_L=\tau$). It maps $\mathcal H_u(V,\gamma)$ onto the space $\mathcal H_u'$ of the $\phi$ with: for each $x\in V_L$,
$\phi(\rho_L(g')x)=\chi(g')^{-u}j(g')(\phi(x))$ for $g'$ near $1$. Indeed one direction is restriction; conversely, for $x=\sum_ic_i\otimes x_i\in V$ and $g'$ in
the intersection of the subgroups for the $x_i$ and of the stabilisers of the $\gamma(c_i)=g(c_i)\in\Qlbar$ (open), $f(\rho(g')x)=\sum_i\gamma(c_i)\chi(g')^{-u}j(g')(\phi(x_i))
=\chi(g')^{-u}j(g')(f(x))$.

\emph{From $V_L$ to $W_\tau$.} $\phi\mapsto\Phi$, $\Phi(c\otimes x)=c\,\phi(x)$, is a $\Qlbar$-linear bijection from the $\tau$-semilinear maps $V_L\to\Cl$ onto
$\mathrm{Hom}_{\Cl}(W_\tau,\Cl)$ (universal property of $\otimes_{L,\tau}$; inverse $\Phi\mapsto\Phi(1\otimes\cdot)$). It maps $\mathcal H_u'$ onto the
space $\mathcal H_u''$ of the $\Phi$ with: for each $y\in W_\tau$, $\Phi((j(g')\otimes\rho_L(g'))y)=\chi(g')^{-u}j(g')(\Phi(y))$ for $g'$ near $1$. (For
$y=1\otimes x$ this is the condition on $\phi$; for $y=\sum_ic_i\otimes x_i$ and $g'$ in the intersection of the subgroups for the $x_i$, both sides equal
$\sum_ij(g')(c_i)\chi(g')^{-u}j(g')(\phi(x_i))$.)

\emph{Counting.} Let $\Phi\in\mathrm{Hom}_{\Cl}(W_\tau,\Cl)$ and $a_l=\Phi(y_l)$. If $\Phi\in\mathcal H_u''$, the condition at $y_l$ reads
$\chi(g')^{-k_l}a_l=\chi(g')^{-u}j(g')(a_l)$ for $g'$ near $1$; so $a_l=0$ if $k_l\neq u$ (\cref{p8:coh:prop:I13}(a)), and if $k_l=u$, $a_l$ is fixed by an
open subgroup $G_{L'}$ of $G_{\Ql}$, hence $a_l\in\Cl^{G_{L'}}=L'\subset\Qlbar$ \cite[\S3.3, Thm.~1, p.~176]{Tate1967}. Conversely, if $a_l=0$ for
$k_l\ne u$ and $a_l\in\Qlbar$ for $k_l=u$, then for $y=\sum_lc_ly_l$ and $g'\in\Gamma_{U_0}$ fixing the finitely many $a_l$,
$\Phi((j(g')\otimes\rho_L(g'))y)=\sum_{k_l=u}j(g')(c_l)\chi(g')^{-u}a_l=\chi(g')^{-u}j(g')(\Phi(y))$, so $\Phi\in\mathcal H_u''$. Hence $\Phi\mapsto(a_l)_{k_l=u}$ is a
$\Qlbar$-linear bijection $\mathcal H_u''\to\Qlbar^{h_\tau(u)}$, and $\dim_{\Qlbar}\mathcal H_u(V,\gamma)=h_\tau(u)$. Summing, $\sum_uh_\tau(u)=N$.
\end{proof}

\subsection{Functoriality}\label{p8:ld:sec:func}
The consumers of \cref{p8:thm:levels}(b),(c) (Iwahori places), of the representation-level part of \cref{p8:prop:polar} (conjugate places) and of the
rank cut of the seed use the following properties of the objects of \cref{p8:ld:def:local}. For $\Ql$-vector spaces $V,V'$ and a $\Ql$-linear map
$f\colon V\to V'$ we write $f_B=\mathrm{id}_{\Bmax}\otimes f\colon\Bmax\otimes V\to\Bmax\otimes V'$; it is $\Bmax$-linear. $\beta^V_{s,m}$ is the linear
Frobenius of \cref{p8:ld:prop:localdata}(b) for $V$.

\begin{lemma}[\NumberTag{GAL}\enspace Functoriality of the linear Frobenius and of the jumps]\label{p8:ld:lem:func}
Let $(\Gamma,j)$ be a local group and $V,V',V'_1,\dots,V'_k$ be $\Ql$-vector spaces with $\Ql$-linear actions $\rho,\rho',\rho'_1,\dots,\rho'_k$ of $\Gamma$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{p8:ld:F1} \textup{(Multiplicativity.)} $(1,0)$ is a Weil pair; if $(s,m)$ and $(t,k)$ are Weil pairs, so are $(st,m+k)$ and $(s^n,nm)$, $n\ge0$. If $V$ is
potentially crystalline, then $\beta^V_{1,0}=\mathrm{id}$, $\beta^V_{st,m+k}=\beta^V_{s,m}\beta^V_{t,k}$ and $\beta^V_{s^n,nm}=(\beta^V_{s,m})^n$.
\item\label{p8:ld:F2} \textup{(Naturality.)} Let $(s,m)$ be a Weil pair and $f\colon V\to V'$ a $\Ql$-linear map with $f\circ\rho(g)=\rho'(g)\circ f$ for $g$ near $1$
and for $g=s$. Then $f_B(\Dpcris(V))\subseteq\Dpcris(V')$ \textup{(}this needs only the condition near $1$\textup{)}, and if $V$ and $V'$ are potentially
crystalline, $f_B\circ\beta^V_{s,m}=\beta^{V'}_{s,m}\circ f_B$. In particular, if $V$ is a $\Qlbar$-vector space and $\rho$ is $\Qlbar$-linear, $\beta^V_{s,m}$
commutes with the operators $1\otimes a$, $a\in\Qlbar$.
\item\label{p8:ld:F3} \textup{(Killing polynomials pass to subobjects.)} Let $V,V'_1,\dots,V'_k$ be $\Qlbar$-vector spaces with $\Qlbar$-linear actions, $(s,m)$
a Weil pair, and $f_i\colon V\to V'_i$ $\Qlbar$-linear maps with $f_i\circ\rho(g)=\rho'_i(g)\circ f_i$ for $g$ near $1$ and for $g=s$, jointly injective
\textup{(}$\bigcap_i\ker f_i=0$\textup{)}. If $V$ is potentially crystalline and $Q\in\Qlbar[X]$ kills $(s,m)$ on every $V'_i$, then $Q$ kills $(s,m)$ on $V$.
\textup{(}For continuous finite-dimensional representations of a decomposition group the hypothesis on $V$ is automatic, \cref{p8:ld:prop:sub}(a).\textup{)}
\item\label{p8:ld:F4} \textup{(Isomorphisms near $1$.)} Let $f\colon V\to V'$ be a $\Ql$-linear bijection with $f\circ\rho(g)=\rho'(g)\circ f$ for $g$ near $1$.
Then $V$ is potentially crystalline if and only if $V'$ is. If moreover $V,V'$ are $\Qlbar$-vector spaces, $\rho,\rho'$ and $f$ are $\Qlbar$-linear, then
for every ring homomorphism $\gamma\colon\Qlbar\to\Cl$ and every $u\in\Z$, $F\mapsto F\circ f$ is a $\Qlbar$-linear bijection
$\mathcal H_u(V',\gamma)\to\mathcal H_u(V,\gamma)$; so $V$ and $V'$ have the same multiplicities of jumps at every $\gamma$ and $u$.
\item\label{p8:ld:F5} \textup{(Change of group.)} Let $j$ be injective and $\theta\colon\Gamma'\to\Gamma$ a homomorphism such that $j'=j\circ\theta$ has open
image. Then $(\Gamma',j')$ is a local group, and for the action $\rho\circ\theta$ of $\Gamma'$ on $V$: $\Dpcris(V)$ is the same subset of $\Bmax\otimes V$ for
$(\Gamma',j',\rho\circ\theta)$ and for $(\Gamma,j,\rho)$; $(s',m)$ is a Weil pair of $\Gamma'$ if and only if $(\theta(s'),m)$ is one of $\Gamma$, with the
same $\Fr$; so potential crystallinity, the linear Frobenius at $(s',m)$ resp.\ $(\theta(s'),m)$, ``$Q$ kills'' and the spaces $\mathcal H_u(V,\gamma)$ are the
same for the two.
\end{enumerate}
\end{lemma}
\begin{proof}
Throughout, $t_g=j(g)\otimes\rho(g)$ and $t'_g=j(g)\otimes\rho'(g)$; for $g\in\Gamma$, $t'_g\circ f_B=j(g)\otimes\rho'(g)f$ and $f_B\circ t_g=j(g)\otimes f\rho(g)$,
so $t'_g\circ f_B=f_B\circ t_g$ whenever $f$ intertwines $\rho(g)$ and $\rho'(g)$; likewise $\Fr^{V'}_{s,m}\circ f_B=f_B\circ\Fr^V_{s,m}$ if it intertwines
$\rho(s)$ and $\rho'(s)$. Two $\Bmax$-linear maps on $\Bmax\otimes V$ that agree on the spanning set $\Dpcris(V)$ are equal; this is used in (i)--(iii).

\ref{p8:ld:F1} $j(1)=1$ acts on $\Flbar$ as $x\mapsto x=x^{\ell^0}$; $j(st)^{-1}=j(t)^{-1}j(s)^{-1}$ acts as $x\mapsto(x^{\ell^m})^{\ell^k}=x^{\ell^{m+k}}$; the case
$(s^n,nm)$ follows by induction. Since $\varphi$ commutes with $G_{\Ql}$ on $\Bmax$ (Part~VII, \xlab{p7:gf:bmax}(b)) and $j$, $\rho$ are homomorphisms,
$\Fr_{s,m}\circ\Fr_{t,k}=(\varphi^mj(s)\varphi^kj(t))\otimes\rho(s)\rho(t)=(\varphi^{m+k}j(st))\otimes\rho(st)=\Fr_{st,m+k}$, and $\Fr_{1,0}=\mathrm{id}$.
$\Fr_{t,k}$ maps $\Dpcris(V)$ into itself (the first step of the proof of \cref{p8:ld:cor:kills}, which uses no $\Qlbar$-structure). So for
$d\in\Dpcris(V)$, $\beta_{s,m}\beta_{t,k}(d)=\Fr_{s,m}\Fr_{t,k}(d)=\Fr_{st,m+k}(d)=\beta_{st,m+k}(d)$, whence $\beta_{st,m+k}=\beta_{s,m}\beta_{t,k}$; and
$\beta_{1,0}$ agrees with $\mathrm{id}$ on $\Dpcris(V)$. Induction on $n$ gives $\beta_{s^{n+1},(n+1)m}=\beta_{s^n,nm}\beta_{s,m}=\beta_{s,m}^{n+1}$.

\ref{p8:ld:F2} Let $f$ intertwine on $\Gamma_{U_0}$. If $d\in\Bmax\otimes V$ is fixed by $\Gamma_U$, then for $g\in\Gamma_U\cap\Gamma_{U_0}=\Gamma_{U\cap U_0}$,
$t'_g(f_B(d))=f_B(t_g(d))=f_B(d)$; so $f_B(d)\in\Dpcris(V')$. For $d\in\Dpcris(V)$ therefore
$f_B(\beta^V_{s,m}(d))=f_B(\Fr^V_{s,m}(d))=\Fr^{V'}_{s,m}(f_B(d))=\beta^{V'}_{s,m}(f_B(d))$, and the two $\Bmax$-linear maps $f_B\circ\beta^V_{s,m}$,
$\beta^{V'}_{s,m}\circ f_B$ agree on $\Dpcris(V)$. For the last claim take $V'=V$ and $f$ multiplication by $a$, which commutes with every $\rho(g)$;
then $f_B=1\otimes a$.

\ref{p8:ld:F3} Each $V'_i$ is potentially crystalline (part of ``$Q$ kills''); let $\beta=\beta^V_{s,m}$ and $\beta_i=\beta^{V'_i}_{s,m}$. By \ref{p8:ld:F2},
$f_{i,B}\circ\beta^n=\beta_i^n\circ f_{i,B}$, and $f_{i,B}\circ(1\otimes a)=(1\otimes a)\circ f_{i,B}$ as $f_i$ is $\Qlbar$-linear; so
$f_{i,B}\circ Q(\beta)=Q(\beta_i)\circ f_{i,B}=0$ for every $i$. The map $(f_i)_i\colon V\to\bigoplus_iV'_i$ is $\Ql$-linear and injective, so it has a
$\Ql$-linear left inverse, and so has $x\mapsto(f_{i,B}(x))_i$, which is $\mathrm{id}_{\Bmax}\otimes(f_i)_i$ followed by
$\Bmax\otimes\bigoplus_iV'_i=\bigoplus_i\Bmax\otimes V'_i$. Hence $Q(\beta)=0$, and $Q$ kills $(s,m)$ on $V$.

\ref{p8:ld:F4} $f^{-1}$ also intertwines near $1$ ($f^{-1}\rho'(g)=\rho(g)f^{-1}$), and $(f^{-1})_B=(f_B)^{-1}$. By the first claim of \ref{p8:ld:F2}, applied to
$f$ and to $f^{-1}$, $f_B$ maps $\Dpcris(V)$ onto $\Dpcris(V')$; a bijective $\Bmax$-linear map carries a spanning set to a spanning set. For the jumps
let $F\in\mathcal H_u(V',\gamma)$: $F\circ f$ is additive, $F(f(ax))=F(af(x))=\gamma(a)F(f(x))$, and for $x\in V$ and $g$ in the intersection of $\Gamma_{U_0}$
(where $f$ intertwines) with the subgroup attached to $f(x)$ in the condition on $F$, $F(f(\rho(g)x))=F(\rho'(g)f(x))=\chi(g)^{-u}j(g)\bigl(F(f(x))\bigr)$. So
$F\circ f\in\mathcal H_u(V,\gamma)$; the same with $f^{-1}$ gives the inverse map $G\mapsto G\circ f^{-1}$; and $(cF)\circ f=c(F\circ f)$. A linear bijection
preserves the dimension, finite or not (the formal proof's convention for infinite dimension is then the same on both sides).

\ref{p8:ld:F5} $j'(\Gamma')$ is open. For an open subgroup $U$ of $G_{\Ql}$, $\Gamma'_U=j'^{-1}(U)=\theta^{-1}(\Gamma_U)$, so $\theta(\Gamma'_U)=\theta(\Gamma')\cap\Gamma_U$.
As $j$ is injective, $\theta(\Gamma')=j^{-1}(j'(\Gamma'))$, which contains $\Gamma_{U_1}$ for an open subgroup $U_1\subseteq j'(\Gamma')$. Hence
$\Gamma_{U\cap U_1}\subseteq\theta(\Gamma'_U)\subseteq\Gamma_U$. The element $g'\in\Gamma'$ acts on $\Bmax\otimes V$ by $j'(g')\otimes\rho(\theta(g'))=t_{\theta(g')}$; so a
vector fixed by $\Gamma_U$ is fixed by $\Gamma'_U$, and one fixed by $\Gamma'_U$ is fixed by $\Gamma_{U\cap U_1}$, and the two unions defining $\Dpcris$ agree; in the
same way a condition holds for $g'$ near $1$ in $\Gamma'$ if and only if it holds for $g=\theta(g')$ near $1$ in $\Gamma$, which gives the statement on
$\mathcal H_u$ (where $\chi(g')=\chi(j'(g'))=\chi(\theta(g'))$). The Weil-pair condition at $s'$ is a condition on $j'(s')=j(\theta(s'))$, and
$\Fr_{s',m}=(\varphi^mj'(s'))\otimes\rho(\theta(s'))=\Fr_{\theta(s'),m}$. The rest follows from the definitions.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\AnalysisTag{REP}\enspace Subrepresentations of crystalline representations]\label{p8:ld:lem:subcris}
Let $L'$ be finite over $\Ql$, $W'$ a continuous finite-dimensional $\Ql$-representation of $G_{L'}$ and $W\subseteq W'$ a $G_{L'}$-stable subspace. If $W'$ is crystalline,
so is $W$.
\end{lemma}
\begin{proof}
Write $D(X)=(\Bmax\otimes_{\Ql}X)^{G_{L'}}$, an $L'_0$-vector space, for a finite-dimensional representation $X$ of $G_{L'}$. By Part~VII, \xlab{p7:gf:bmax}(d)
and its proof, $\dim_{L'_0}D(X)\le\dim_{\Ql}X$, with equality if and only if $X$ is crystalline. The sequence $0\to\Bmax\otimes W\to\Bmax\otimes W'\to
\Bmax\otimes(W'/W)\to0$ is exact ($\Ql$ is a field) and $G_{L'}$-equivariant, so $0\to D(W)\to D(W')\to D(W'/W)$ is exact (the kernel of the second map is
$D(W')\cap(\Bmax\otimes W)=D(W)$). Hence
$\dim W'=\dim D(W')\le\dim D(W)+\dim D(W'/W)\le\dim W+\dim(W'/W)=\dim W'$, so $\dim D(W)=\dim W$ and $W$ is crystalline.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace Subobjects and Hodge--Tate frames]\label{p8:ld:prop:sub}
In the setting of \S\ref{p8:ld:sec:Qlbar} \textup{(}$(e,j)$ a local datum at $B$, $\Gamma=D_B$\textup{)}, let $r\colon D_B\to\GL_N(\Qlbar)$ be continuous,
$V=\Qlbar^N$ with $D_B$ acting through $r$, and $e_1,\dots,e_N$ its standard basis.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{p8:ld:S1} \textup{(Subobjects.)} Let $r'_i\colon D_B\to\GL_{N_i}(\Qlbar)$ \textup{(}$i=1,\dots,k$\textup{)} be continuous, $V'_i=\Qlbar^{N_i}$, and
$f_i\colon V\to V'_i$ jointly injective $\Qlbar$-linear maps with $f_i\circ r(g)=r'_i(g)\circ f_i$ for $g$ near $1$. If every $V'_i$ is potentially crystalline, so
is $V$.
\item\label{p8:ld:S2} \textup{(Hodge--Tate frame.)} Let $V$ be potentially crystalline, $g_0\in G_{\Ql}$ and $\gamma=g_0|_{\Qlbar}$. There are $P\in\GL_N(\Cl)$,
$k_1,\dots,k_N\in\Z$ and an open subgroup $U$ of $G_{\Ql}$ such that, for all $g\in\Gamma_U$ and $l=1,\dots,N$,
\begin{equation}\label{p8:ld:eq:frame}
\gamma(r(g))\cdot j(g)(P_{\bullet l})=\chi(g)^{-k_l}\,P_{\bullet l},
\end{equation}
where $P_{\bullet l}$ is the $l$-th column of $P$, $\gamma(r(g))$ is $\gamma$ applied to the entries and $j(g)$ acts on $\Cl^N$ entrywise. For such $P,k,U$:
the jumps of $V$ at $\gamma$ are the multiset $\{k_1,\dots,k_N\}$ \textup{(}$\dim_{\Qlbar}\mathcal H_u(V,\gamma)=\#\{l:k_l=u\}$ for all $u$\textup{)}; and the
$\gamma$-semilinear maps $b_1,\dots,b_N\colon V\to\Cl$ with $b_i(e_l)=(P^{-1})_{il}$ form a $\Cl$-basis of the space of all $\gamma$-semilinear maps $V\to\Cl$
\textup{(}with $(cF)(x)=c\,F(x)$\textup{)}, and $b_i\in\mathcal H_{k_i}(V,\gamma)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\ref{p8:ld:S1} Put $V'=\bigoplus_iV'_i=\Qlbar^{N'}$, $N'=\sum_iN_i$, with $D_B$ acting through the continuous $r'=\bigoplus_ir'_i$, and $f=(f_i)_i\colon V\to V'$;
$f$ is injective and $\Qlbar$-linear, and intertwines $r(g)$ and $r'(g)$ for $g\in\Gamma_{U_0}$, $U_0$ open (finitely many conditions). $V'$ is potentially
crystalline: $\Bmax\otimes V'=\bigoplus_i\Bmax\otimes V'_i$ equivariantly, and the images of the $\Dpcris(V'_i)$ lie in $\Dpcris(V')$ and span. By
\cref{p8:ld:lem:descent} applied to $r$ and to $r'$, there is a finite extension $L$ of $\Ql$ with $r(D_B)\subseteq\GL_N(L)$, $r'(D_B)\subseteq\GL_{N'}(L)$ and
containing the (finitely many) entries of the matrix of $f$ (enlarging $L$ keeps the first two properties). Put $V_L=L^N$, $V'_L=L^{N'}$; then
$V=\Qlbar\otimes_LV_L$, $V'=\Qlbar\otimes_LV'_L$ as in \cref{p8:ld:prop:Qlbar}, and $f$ restricts to an injective $L$-linear map $f_L\colon V_L\to V'_L$ that
intertwines on $\Gamma_{U_0}$. By \ref{p8:ld:Q1} for $V'$ there is an open $U$ with $V'_L|_{\Gamma_U}$ crystalline, i.e.\ $(\Bmax\otimes V'_L)^{\Gamma_U}$ spans
$\Bmax\otimes V'_L$; replacing $U$ by $U\cap U_0$ keeps this (the fixed vectors can only grow). Through $j$, $\Gamma_U=G_{K_U}$, and by \ref{p8:coh:D1} for
$G_{K_U}$ (as in the proof of \ref{p8:ld:Q1}) $V'_L$ is a crystalline $\Ql$-representation of $G_{K_U}$. Its subspace $W=f_L(V_L)$ is $G_{K_U}$-stable, hence
crystalline by \cref{p8:ld:lem:subcris}, i.e.\ (\ref{p8:coh:D1}) $(\Bmax\otimes W)^{\Gamma_U}$ spans $\Bmax\otimes W$. As $f_L\colon V_L\to W$ is a
$\Gamma_U$-equivariant bijection, $(f_L)_B$ maps $(\Bmax\otimes V_L)^{\Gamma_U}$ onto $(\Bmax\otimes W)^{\Gamma_U}$, so the former spans $\Bmax\otimes V_L$:
$V_L|_{\Gamma_U}$ is crystalline, and $V$ is potentially crystalline by \ref{p8:ld:Q1}.

\ref{p8:ld:S2} By \cref{p8:ld:lem:descent} take $L$ finite with $r(D_B)\subseteq\GL_N(L)$, $V_L=L^N\ni e_l$, $\rho_L=r$, and let $\tau=\gamma|_L$. Identify
$W_\tau=\Cl\otimes_{L,\tau}V_L$ with $\Cl^N$ by $c\otimes x\mapsto c\,\tau(x)$ ($\tau$ applied to the coordinates); this is $\Cl$-linear and bijective, $1\otimes e_l$
going to the $l$-th standard vector. If $j(g)$ fixes $\tau(L)$, the operator $j(g)\otimes\rho_L(g)$ of $W_\tau$ becomes $v\mapsto\tau(r(g))\cdot j(g)(v)$: on
$c\otimes x$ both give $j(g)(c)\,\tau(r(g))\,\tau(x)$, because $j(g)(\tau(x))=\tau(x)$. Also $\tau(r(g))=\gamma(r(g))$, the entries lying in $L$.
By \ref{p8:ld:Q4} $W_\tau$ has a $\Cl$-basis $y_1,\dots,y_N$ and there are $k_l$ with $(j(g)\otimes\rho_L(g))y_l=\chi(g)^{-k_l}y_l$ for $g$ near $1$; let $U$ be open
such that this holds on $\Gamma_U$ for all $l$ and $j(\Gamma_U)$ fixes $\tau(L)$, and let $P_{\bullet l}$ be the image of $y_l$ in $\Cl^N$. Then $P$ is invertible
and \eqref{p8:ld:eq:frame} holds.

Now let $P,k,U$ be any data with \eqref{p8:ld:eq:frame}, $U$ shrunk so that $j(\Gamma_U)$ fixes $\tau(L)$. The columns of $P$ correspond to a basis $y_l$ of
$W_\tau$ with $(j(g)\otimes\rho_L(g))y_l=\chi(g)^{-k_l}y_l$ on $\Gamma_U$. The proof of \ref{p8:ld:Q4} from ``The weights are determined'' on uses of the basis
only this property; so $\dim_{\Qlbar}\mathcal H_u(V,\gamma)=\#\{l:k_l=u\}$.
For the forms: in matrix terms \eqref{p8:ld:eq:frame} says $\gamma(r(g))\,j(g)(P)=P\,\Delta(g)$ with $\Delta(g)=\mathrm{diag}(\chi(g)^{-k_l})$. As $j(g)$ is a ring
automorphism of $\Cl$, $j(g)(P)$ is invertible with inverse $j(g)(P^{-1})$, so $P^{-1}\gamma(r(g))=\Delta(g)\,j(g)(P^{-1})$, i.e.\
$\sum_m(P^{-1})_{im}\gamma(r_{ml}(g))=\chi(g)^{-k_i}j(g)\bigl((P^{-1})_{il}\bigr)$ for $g\in\Gamma_U$. Since $r(g)e_l=\sum_mr_{ml}(g)e_m$, the left side is
$b_i(r(g)e_l)$ and the right side is $\chi(g)^{-k_i}j(g)(b_i(e_l))$. For $x=\sum_lc_le_l\in V$ and $g\in\Gamma_U$ fixing the finitely many $\gamma(c_l)\in\Qlbar$,
$b_i(r(g)x)=\sum_l\gamma(c_l)\chi(g)^{-k_i}j(g)(b_i(e_l))=\chi(g)^{-k_i}j(g)(b_i(x))$; so $b_i\in\mathcal H_{k_i}(V,\gamma)$. Finally
$F\mapsto(F(e_l))_l$ is a $\Cl$-linear bijection from the $\gamma$-semilinear maps $V\to\Cl$ onto $\Cl^N$, and it maps $b_i$ to the $i$-th row of the
invertible matrix $P^{-1}$; the rows form a basis of $\Cl^N$.
\end{proof}

\begin{remark}[What the formal proof does, and the consumers]\label{p8:ld:rem:funcR}
The formal proof proves the linear Frobenius identities by comparison on $\Dpcris$, as in \cref{p8:ld:lem:func}. Its transport results allow semilinear coefficient changes and arbitrary filters containing the neighbourhoods of the identity and the chosen Frobenius. For potential crystallinity it treats arbitrary modules without continuity; \cref{p8:ld:prop:sub} instead treats continuous finite-dimensional representations by descent to a finite field and the dimension count of \cref{p8:ld:lem:subcris}. The formal proof builds its Hodge--Tate frame from de Rham periods; here it comes from the Hodge--Tate decomposition through \ref{p8:ld:Q4}. The seed's rank cut uses the first two clauses of \cref{p8:ld:prop:sub}\ref{p8:ld:S2}. The conjugate-place argument also uses the twisted-dual results of \cref{p8:ld:sec:dual}.
\end{remark}

\begin{remark}[Scope]\label{p8:ld:rem:scope}
(1) \Cref{p8:ld:prop:Qlbar} covers the crystalline and potentially crystalline properties used in \cref{p8:coh:rem:Qlbar} by \ref{p8:ld:Q1}; the polynomial-killing property over $\Qlbar$ by \ref{p8:ld:Q3} and \cref{p8:ld:cor:kills}; and the jumps at every $\gamma=g|_{\Qlbar}$ by \ref{p8:ld:Q4}. Every $\Z_\ell$-algebra map $\Qlbar\to\Cl$ is of this form, its image being algebraic over $\Ql$. The
continuity of $\rho$ is used only through \cref{p8:ld:lem:descent}; the seed's representation is continuous, and so are the representations attached to a
system (the formal proof requires continuity for attached representations), \cref{p8:coh:rem:Qlbar}.
(2) For \TheDocumentPossessive{} own chain, \cref{p8:lem:lattice} reads the clauses above $\ell$ through an $\cO_L$-lattice; \cref{p8:ld:lem:descent} supplies the
lattice it assumes. \ref{p8:ld:Q1}--\ref{p8:ld:Q4} add what \cref{p8:lem:lattice} does not state: the identification with $\Dcris(V_L)$, the
linear Frobenius at all Weil pairs, and the Hodge--Tate count of the jumps.
(3) In \ref{p8:ld:Q4} the weights are those of the summand of $\Cl\otimes_{\Ql}V_L$ indexed by $\tau=g|_L$, and the space $\mathcal H_u(V,\gamma)$ depends only on
$\tau$. For $g=1$ ($\gamma$ the inclusion $\Qlbar\subset\Cl$) it is the summand on which $L$ acts through the inclusion $L\subset\Cl$.
\end{remark}

\begin{remark}[What the formal proof does]\label{p8:ld:rem:R}
For local data, the formal proof starts with a place embedding; the proof above obtains it using Neukirch's extension theorem and Krasner's lemma. For linear Frobenius, the formal proof chooses a basis of fixed periods as in \cref{p8:ld:sec:frob}, but its regularity step uses a Witt-vector argument. \Cref{p8:ld:lem:reg} instead uses $B_{\rm dR}^{G_L}=L$ and Fontaine's injectivity theorem. For $\Qlbar$-coefficients, the formal proof works directly over $\Qlbar$; here \cref{p8:ld:lem:descent} descends to a finite $L$ and applies Fontaine's theory and Tate's theorems.
\end{remark}

\subsection{Pairings and twisted duals}\label{p8:ld:sec:dual}
The local clauses at a conjugate place (the representation level of \cref{p8:prop:polar}) are transported from the place to its conjugate
through the isomorphism $\rho^{\cc}\cong\rho^\vee\otimes\cyc^{1-n}$; besides \cref{p8:ld:lem:func}\ref{p8:ld:F4}, \ref{p8:ld:F5} this needs the
behaviour of the local notions under twisted duals, \cref{p8:ld:lem:dual}. Throughout, $(e,j)$ is a local datum at $B$, $\Gamma=D_B$, and
$\chi(g)=\chi(j(g))\in\Z_\ell^\times$, as in \S\ref{p8:ld:sec:Qlbar}. For a homomorphism $r\colon D_B\to\GL_N(\Qlbar)$ we write $V_r$ for $\Qlbar^N$ with
$D_B$ acting through $r$, and for $a\in\Z$ we put
\[
r^\vee_a(g)=\chi(g)^a\,{}^tr(g)^{-1}\qquad(g\in D_B).
\]
This is a homomorphism (${}^t(AB)^{-1}={}^tA^{-1}\,{}^tB^{-1}$), continuous if $r$ is ($\chi\circ j$ is continuous), $(r^\vee_a)^\vee_a=r$, and the
standard pairing $\langle x,y\rangle={}^txy=\sum_lx_ly_l$ on $\Qlbar^N$ satisfies
\begin{equation}\label{p8:ld:eq:pair}
\langle r^\vee_a(g)x,\,r(g)y\rangle=\chi(g)^a\,\langle x,y\rangle\qquad(g\in D_B,\ x,y\in\Qlbar^N).
\end{equation}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Twisted duals]\label{p8:ld:lem:dual}
Let $r\colon D_B\to\GL_N(\Qlbar)$ be continuous, $a\in\Z$, $V=V_r$ and $V^\vee=V_{r^\vee_a}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{p8:ld:T1} \textup{(Potential crystallinity.)} $V$ is potentially crystalline if and only if $V^\vee$ is.
\item\label{p8:ld:T2} \textup{(Killing polynomials at inertia.)} Let $s\in D_B$ be such that $(s,0)$ is a Weil pair, and $Q\in\Qlbar[X]$. Then $(s^{-1},0)$ is
a Weil pair, and if $Q$ kills $(s,0)$ on $V$, then $Q$ kills $(s^{-1},0)$ on $V^\vee$.
\item\label{p8:ld:T3} \textup{(Jumps.)} Let $V$ be potentially crystalline, $g_0\in G_{\Ql}$ and $\gamma=g_0|_{\Qlbar}$. Then for every $u\in\Z$
\[
\dim_{\Qlbar}\mathcal H_u(V^\vee,\gamma)=\dim_{\Qlbar}\mathcal H_{-u-a}(V,\gamma);
\]
that is, if $k_1,\dots,k_N$ are the jumps of $V$ at $\gamma$, those of $V^\vee$ are $-a-k_1,\dots,-a-k_N$.
\end{enumerate}
\end{lemma}
\emph{Signs.} The jumps are those of \cref{p8:ld:def:local}(iii), i.e.\ of \S\ref{p8:subsec:data}: $u$ is a jump if there are non-zero
$\gamma$-semilinear $f$ with $f(r(g)x)=\chi(g)^{-u}j(g)(f(x))$ near $1$; by \ref{p8:ld:Q4} they are the Hodge--Tate weights $k_l$ of $W_\tau$, the
vectors $y_l$ satisfying $(j(g)\otimes\rho_L(g))y_l=\chi(g)^{-k_l}y_l$. With this sign the trivial character has the jump $0$, and so, by \ref{p8:ld:T3}
with $N=1$, $r=1$, the character $\chi^a=1^\vee_a$ has the jump $-a$ (the cyclotomic character has the jump $-1$). In the formal proof's notation
\eqref{p8:ld:eq:pair} is the pairing hypothesis with exponent $c=a$, and \ref{p8:ld:T3} is the formal proof's ``$\mathrm{jump}\,\sigma\,\gamma\,u=\mathrm{jump}\,\rho\,\gamma\,(-u-c)$''.

\begin{proof}
\ref{p8:ld:T1} As $(r^\vee_a)^\vee_a=r$, it suffices to show that $V^\vee$ is potentially crystalline if $V$ is. \emph{Descent.} By \cref{p8:ld:lem:descent}
there is a finite extension $L$ of $\Ql$ with $r(D_B)\subseteq\GL_N(L)$; as $\chi(g)^a\in\Z_\ell$, also $r^\vee_a(D_B)\subseteq\GL_N(L)$. Let
$V_L=L^N$ with $D_B$ acting through $r$, $V^\vee_L=L^N$ with $D_B$ acting through $r^\vee_a$, $M_L=\Bmax\otimes_{\Ql}V_L$, $M^\vee_L=\Bmax\otimes_{\Ql}V^\vee_L$,
with the operators $t_g$, $t^\vee_g$ of \cref{p8:ld:def:local}; $V=\Qlbar\otimes_LV_L$ and $V^\vee=\Qlbar\otimes_LV^\vee_L$ as in \cref{p8:ld:prop:Qlbar}. By the
proof of \ref{p8:ld:Q1} (its first paragraph and the case ``$V$ potentially crystalline''), $\Dpcris(V_L)$ spans $M_L$, and $V^\vee$ is potentially
crystalline as soon as $\Dpcris(V^\vee_L)$ spans $M^\vee_L$.

\emph{A basis of fixed periods.} $M_L$ is a free $\Bmax$-module of finite rank $R=N[L:\Ql]$. By \cref{p8:ld:lem:basis}, applied to the $\Ql$-vector space
$V_L$, there is a $\Bmax$-basis of $M_L$ contained in $\Dpcris(V_L)$; it has $R$ elements $d_1,\dots,d_R$, each fixed by some $\Gamma_{U_i}$, so all are
fixed by $\Gamma_U$, $U=\bigcap_iU_i$.

\emph{The pairing over $\Bmax$.} Fix a non-zero $\Ql$-linear map $\lambda\colon L\to\Ql$ and put $\langle x,y\rangle_0=\lambda({}^txy)$ for $x\in V^\vee_L$,
$y\in V_L$. If $\langle x,y\rangle_0=0$ for all $y$ and some coordinate $x_l\ne0$, then $y=x_l^{-1}c\,e_l$ gives $\lambda(c)=0$ for all $c\in L$, which is
false; so $x\mapsto\langle x,\cdot\rangle_0$ is injective, hence (equal dimensions $R$) bijective onto the $\Ql$-dual of $V_L$. Choose a $\Ql$-basis
$(y_k)$ of $V_L$ and the dual basis $(x_i)$ of $V^\vee_L$. By \eqref{p8:ld:eq:pair} and $\chi(g)^a\in\Ql$,
$\langle r^\vee_a(g)x,r(g)y\rangle_0=\chi(g)^a\langle x,y\rangle_0$. Let $\Pi\colon M^\vee_L\times M_L\to\Bmax$ be the $\Bmax$-bilinear map with
$\Pi(b\otimes x,b'\otimes y)=bb'\langle x,y\rangle_0$ (well defined: the right side is $\Ql$-multilinear in $(b,x,b',y)$). Since
$\Pi(1\otimes x_i,1\otimes y_k)=\delta_{ik}$ for the $\Bmax$-bases $(1\otimes x_i)$, $(1\otimes y_k)$, the map $X\mapsto\Pi(X,\cdot)$ is a bijection of $M^\vee_L$
onto $\mathrm{Hom}_{\Bmax}(M_L,\Bmax)$. On pure tensors, hence everywhere by additivity,
\[
\Pi(t^\vee_gX,t_gY)=\chi(g)^a\,j(g)\bigl(\Pi(X,Y)\bigr)\qquad(g\in D_B),
\]
because $j(g)(b)j(g)(b')\chi(g)^a\langle x,y\rangle_0=\chi(g)^aj(g)(bb'\langle x,y\rangle_0)$, $j(g)$ fixing $\Ql$.

\emph{The dual basis.} Let $d^*_1,\dots,d^*_R\in M^\vee_L$ be the elements with $\Pi(d^*_i,d_k)=\delta_{ik}$ (the preimages of the coordinate forms of the
basis $(d_k)$); they form a $\Bmax$-basis of $M^\vee_L$, the coordinate forms being a basis of $\mathrm{Hom}_{\Bmax}(M_L,\Bmax)$. For $g\in\Gamma_U$ and all $k$,
\[
\Pi(t^\vee_gd^*_i,d_k)=\Pi(t^\vee_gd^*_i,t_gd_k)=\chi(g)^a\,j(g)(\delta_{ik})=\Pi(\chi(g)^ad^*_i,d_k),
\]
so $t^\vee_gd^*_i=\chi(g)^ad^*_i$. Now $t\in\Bmax^\times$ ($\Bmax=\Bp[1/t]$, Part~VII, \xlab{p7:gf:bmax}(a)) and $g(t)=\chi(g)t$ for $g\in G_{\Ql}$
(Part~VII, base item (B8), stated with its source in the proof of \xlab{lem:p7l-killers}). As $t^\vee_g$ is $j(g)$-semilinear,
$t^\vee_g(t^{-a}d^*_i)=\chi(g)^{-a}t^{-a}\chi(g)^ad^*_i=t^{-a}d^*_i$ for $g\in\Gamma_U$. So the $\Bmax$-basis $(t^{-a}d^*_i)_i$ of $M^\vee_L$ lies in $\Dpcris(V^\vee_L)$,
which therefore spans $M^\vee_L$.

\ref{p8:ld:T2} $j(s^{-1})^{-1}=j(s)$ is the inverse of $j(s)^{-1}$, which acts trivially on $\Flbar$; so $(s^{-1},0)$ is a Weil pair. Let $Q$ kill $(s,0)$ on
$V$; then $V$ is potentially crystalline, hence so is $V^\vee$ by \ref{p8:ld:T1}. Write $M=\Bmax\otimes_{\Ql}V$, $M^\vee=\Bmax\otimes_{\Ql}V^\vee$,
$\beta_{s',m}$, $\beta^\vee_{s',m}$ for the linear Frobenius of $V$, $V^\vee$ (\cref{p8:ld:prop:localdata}(b)); for $m=0$, $\Fr_{s',0}=t_{s'}$.
\emph{The character.} Let $V_\chi=\Qlbar$ with $g$ acting by $\chi(g)^a$, $M_\chi=\Bmax\otimes_{\Ql}\Qlbar$, $t^\chi_g=j(g)\otimes\chi(g)^a$. The elements
$t^{-a}\otimes c$ ($c\in\Qlbar$) are fixed by every $t^\chi_g$ and span $M_\chi$ ($b\otimes c=bt^a\cdot(t^{-a}\otimes c)$); so $V_\chi$ is crystalline, and
$\beta^\chi_{s,0}$, which agrees with $t^\chi_s$ on these fixed vectors, is the identity on a spanning set, hence $\beta^\chi_{s,0}=\mathrm{id}$.
\emph{The pairing.} Let $\bar\Pi\colon M^\vee\times M\to M_\chi$ be the map with $\bar\Pi(b\otimes x,b'\otimes y)=bb'\otimes\langle x,y\rangle$ (well defined
as before). It is $\Bmax$-bilinear; $\bar\Pi((1\otimes c)X,Y)=(1\otimes c)\bar\Pi(X,Y)=\bar\Pi(X,(1\otimes c)Y)$ for $c\in\Qlbar$; and
$\bar\Pi(t^\vee_gX,t_gY)=t^\chi_g\bar\Pi(X,Y)$ by \eqref{p8:ld:eq:pair}. It is non-degenerate in the first variable: $M^\vee=\bigoplus_l\Bmax\otimes_{\Ql}\Qlbar e_l$,
and $\bar\Pi(X,1\otimes e_l)$ is the $l$-th component of $X$ under $\Bmax\otimes_{\Ql}\Qlbar e_l\cong M_\chi$, $b\otimes ce_l\mapsto b\otimes c$.
\emph{Adjointness.} Let $X\in\Dpcris(V^\vee)$, $Y\in\Dpcris(V)$, both fixed by some $\Gamma_U$. Then $\bar\Pi(X,Y)$ is fixed by $t^\chi_g$ for $g\in\Gamma_U$, so it lies in
$\Dpcris(V_\chi)$, and
\[
\bar\Pi(\beta^\vee_{s,0}X,\beta_{s,0}Y)=\bar\Pi(t^\vee_sX,t_sY)=t^\chi_s\bar\Pi(X,Y)=\beta^\chi_{s,0}\bar\Pi(X,Y)=\bar\Pi(X,Y).
\]
Both sides being $\Bmax$-bilinear in $(X,Y)$ and $\Dpcris(V^\vee)$, $\Dpcris(V)$ spanning, this holds for all $X\in M^\vee$, $Y\in M$. By
\cref{p8:ld:lem:func}\ref{p8:ld:F1}, $\beta^\vee_{s,0}\beta^\vee_{s^{-1},0}=\beta^\vee_{1,0}=\mathrm{id}$; applying the identity to $\beta^\vee_{s^{-1},0}X$ and $Y$ gives
$\bar\Pi(\beta^\vee_{s^{-1},0}X,Y)=\bar\Pi(X,\beta_{s,0}Y)$. Iterating, and moving the coefficients $1\otimes c$ from one side to the other,
$\bar\Pi(Q(\beta^\vee_{s^{-1},0})X,Y)=\bar\Pi(X,Q(\beta_{s,0})Y)=0$ for all $X,Y$. By non-degeneracy $Q(\beta^\vee_{s^{-1},0})=0$; with $V^\vee$ potentially
crystalline, $Q$ kills $(s^{-1},0)$ on $V^\vee$.

\ref{p8:ld:T3} By \cref{p8:ld:prop:sub}\ref{p8:ld:S2} for $V$ there are $P\in\GL_N(\Cl)$, $k_1,\dots,k_N$ and $U$ with $\gamma(r(g))\,j(g)(P)=P\,\Delta(g)$,
$\Delta(g)=\mathrm{diag}(\chi(g)^{-k_l})$, for $g\in\Gamma_U$ (the matrix form of \eqref{p8:ld:eq:frame}), and the jumps of $V$ at $\gamma$ are $\{k_l\}$. Put
$P^\vee={}^tP^{-1}$. As $\gamma$ fixes $\Ql$, $\gamma(r^\vee_a(g))=\chi(g)^a\,{}^t\gamma(r(g))^{-1}$; as $j(g)$ acts entrywise by a ring automorphism,
$j(g)(P^\vee)={}^t\bigl(j(g)(P)\bigr)^{-1}$. Hence, for $g\in\Gamma_U$,
\[
\gamma(r^\vee_a(g))\,j(g)(P^\vee)=\chi(g)^a\,{}^t\bigl((\gamma(r(g))\,j(g)(P))^{-1}\bigr)=\chi(g)^a\,{}^t\bigl(\Delta(g)^{-1}P^{-1}\bigr)=P^\vee\,\mathrm{diag}\bigl(\chi(g)^{-(-a-k_l)}\bigr),
\]
which is \eqref{p8:ld:eq:frame} for $r^\vee_a$ with the weights $-a-k_l$. $V^\vee$ is potentially crystalline \ref{p8:ld:T1} and $r^\vee_a$ is continuous, so the
``for such $P,k,U$'' clause of \cref{p8:ld:prop:sub}\ref{p8:ld:S2} gives $\dim\mathcal H_u(V^\vee,\gamma)=\#\{l:-a-k_l=u\}=\#\{l:k_l=-u-a\}=\dim\mathcal H_{-u-a}(V,\gamma)$.
\end{proof}

\begin{proposition}[\NumberTag{GAL}\,\GeometryTag{HOD}\,\NumberTag{AUT}\enspace Local clauses at conjugate places]\label{p8:ld:prop:conj}
Let $\rho\colon G_E\to\GL_n(\Qlbar)$ be continuous, $a\in\Z$, and $P\in\GL_n(\Qlbar)$ with
\begin{equation}\label{p8:ld:eq:polar}
\rho(g^{\cc})=P\,\cyc(g)^a\,{}^t\rho(g)^{-1}P^{-1}\qquad(g\in G_E).
\end{equation}
\textup{(}For $\rho$ attached to $P_y$, $y$ a Hecke eigenform on $I_n$, this holds with $a=1-n$ by \cref{p8:prop:polar} and \textup{(At1)}.\textup{)} Let $B$ be a
place of $\Qbar$ above a finite place $w$ of $E$, so that $\cc B$ lies above $\bar w$, $D_{\cc B}=\cc D_B\cc$ and $I_{\cc B}=\cc I_B\cc$; let
$\kappa\colon D_{\cc B}\to D_B$, $\kappa(s')=\cc s'\cc$. ``Of finite type at $B$'' means: if $w\nmid\ell$, $\rho$ is trivial on $I_B\cap N$ for an open
neighbourhood $N$ of $1$; if $w\mid\ell$, $\rho$ is potentially crystalline at every local datum at $B$ \textup{(}as in \cref{p8:thm:levels}\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{p8:ld:C1} If $\rho$ is of finite type at $\cc B$, it is of finite type at $B$.
\item\label{p8:ld:C2} Let $w\mid\ell$ and $\rho$ be potentially crystalline at every local datum at $\cc B$. For every local datum $(e,j)$ at $B$, $(e\circ\cc,j\circ\kappa)$
is a local datum at $\cc B$, and for every $g\in G_{\Ql}$ and $u\in\Z$ the multiplicity of the jump $u$ of $\rho$ at $(B,e,j)$ and $g$ equals that of the jump
$-u-a$ at $(\cc B,e\circ\cc,j\circ\kappa)$ and $g$; the attached embeddings are $\sigma_{e,g}$ and $\sigma_{e\circ\cc,g}=\sigma_{e,g}\circ\cc|_E$. Hence, if
$(J_\sigma)_\sigma$ is a family of multisets indexed by the embeddings $E\to\C$ and $\rho$ has the jumps $J_\sigma$ at $\cc B$ \textup{(}at every local datum and every
$g$\textup{)}, then $\rho$ has at $B$ the jumps $J'_\sigma=\{-a-v:v\in J_{\sigma\circ\cc|_E}\}$. For $a=1-n$ and the $J_\sigma$ of \cref{p8:thm:main}\textup{(ii)(b)},
$J'_\sigma=J_\sigma$.
\item\label{p8:ld:C3} Let $s\in I_{\cc B}$ and $Q\in\Qlbar[X]$, and suppose that $Q$ kills $s$ at $\cc B$: if $w\nmid\ell$, $Q(\rho(s))=0$; if $w\mid\ell$, $\rho$ is
potentially crystalline and $Q$ kills $(s,0)$ at every local datum at $\cc B$. Then $\bar s=\cc s^{-1}\cc\in I_B$, and $Q$ kills $\bar s$ at $B$ in the same
sense; if $w\mid\ell$, $(\bar s,0)$ is, for every local datum at $B$, the only Weil pair with first entry $\bar s$.
\end{enumerate}
\end{proposition}
\begin{proof}
Put $\rho^\vee_a(g)=\cyc(g)^a\,{}^t\rho(g)^{-1}$ on $G_E$; \eqref{p8:ld:eq:polar} says $\rho(\kappa(s'))=P\rho^\vee_a(s')P^{-1}$ for $s'\in D_{\cc B}$. Conjugation by
$\cc$ is a homeomorphism of $G_E$ onto itself ($\cc E=E$), so $\kappa$ is an isomorphism of topological groups mapping $I_{\cc B}$ onto $I_B$.

\emph{Places $w\nmid\ell$.} The cyclotomic character is trivial on $I_{\cc B}$ ($\cc B$ lies above $\bar w\nmid\ell$, and $\Q(\mu_{\ell^\infty})$ is unramified at
the primes $\neq\ell$). (a): if $\rho$ is trivial on $I_{\cc B}\cap N$, let $t\in I_B\cap\cc N\cc$ and $s'=\cc t\cc\in I_{\cc B}\cap N$; then
$\rho(t)=\rho(s'^{\cc})=P\cyc(s')^a\,{}^t\rho(s')^{-1}P^{-1}=1$, and $\cc N\cc$ is an open neighbourhood of $1$. (c): $\bar s=(s^{-1})^{\cc}\in I_B$ and
$\rho(\bar s)=P\,{}^t\rho(s^{-1})^{-1}P^{-1}=P\,{}^t\rho(s)P^{-1}$, so $Q(\rho(\bar s))=P\,{}^t\bigl(Q(\rho(s))\bigr)P^{-1}=0$.

\emph{Places $w\mid\ell$: the data.} Let $(e,j)$ be a local datum at $B$, $e'=e\circ\cc$, $j'=j\circ\kappa$. Then $e'^{-1}(\Zlbar)=\cc^{-1}(B)=\cc B$; $j'$ is a
continuous injective homomorphism with the open image $j(D_B)$; and $j'(s')(e'(x))=j(\cc s'\cc)(e(\cc x))=e(\cc s'x)=e'(s'(x))$. So $(e',j')$ is a local
datum at $\cc B$. For $s'\in D_{\cc B}$, $\chi(j'(s'))=\cyc(s')$: for a root of unity $\zeta\in\Qbar$ of order $\ell^k$, $j'(s')(e'(\zeta))=e'(s'\zeta)=e'(\zeta)^{\cyc(s')}$, and
$e'$ maps the $\ell^k$-th roots of unity of $\Qbar$ onto those of $\Qlbar$; likewise $\chi(j(s))=\cyc(s)$ for $s\in D_B$. Consider, for the local group
$(D_{\cc B},j')$, the representations $V_1$, $V_2$, $V_3$ on $\Qlbar^n$ through $\rho|_{D_{\cc B}}$, $\rho^\vee_a|_{D_{\cc B}}$ and $\rho\circ\kappa$, and, for $(D_B,j)$, the
representation $V_0$ on $\Qlbar^n$ through $\rho|_{D_B}$. By \cref{p8:ld:lem:open} the local notions at $(\cc B,e',j')$ resp.\ $(B,e,j)$ are those of $V_1$ resp.\ $V_0$.
By the formula for $\chi\circ j'$, $\rho^\vee_a|_{D_{\cc B}}=r^\vee_a$ for $r=\rho|_{D_{\cc B}}$, which is continuous; so \cref{p8:ld:lem:dual} applies to $V_1$ and
$V_2=V_1^\vee$. The map $f\colon V_3\to V_2$, $x\mapsto P^{-1}x$, is a $\Qlbar$-linear bijection with $f(\rho(\kappa(s'))x)=\rho^\vee_a(s')f(x)$ for all $s'$. And
\cref{p8:ld:lem:func}\ref{p8:ld:F5}, with $\Gamma=D_B$, $\Gamma'=D_{\cc B}$, $\theta=\kappa$ ($j$ is injective, $j\circ\kappa=j'$ has open image), says that potential
crystallinity, ``$Q$ kills'' at $(s',m)$ resp.\ $(\kappa(s'),m)$, and the spaces $\mathcal H_u(\cdot,\gamma)$ are the same for $V_3$ and $V_0$.

(a) $V_1$ is potentially crystalline; so is $V_2$ (\cref{p8:ld:lem:dual}\ref{p8:ld:T1}), $V_3$ (\cref{p8:ld:lem:func}\ref{p8:ld:F4}, with $f^{-1}$), and $V_0$
(\cref{p8:ld:lem:func}\ref{p8:ld:F5}). This holds for every local datum at $B$.

(b) Let $\gamma=g|_{\Qlbar}$. By \cref{p8:ld:lem:func}\ref{p8:ld:F5}, \ref{p8:ld:F4} and \cref{p8:ld:lem:dual}\ref{p8:ld:T3} ($V_1$ potentially crystalline),
$\dim\mathcal H_u(V_0,\gamma)=\dim\mathcal H_u(V_3,\gamma)=\dim\mathcal H_u(V_2,\gamma)=\dim\mathcal H_{-u-a}(V_1,\gamma)$. The embedding attached to $(e',g)$ is
$\iota^{-1}\circ g^{-1}\circ e\circ\cc|_E=\sigma_{e,g}\circ\cc|_E$. If $\rho$ has the jumps $J_\sigma$ at $\cc B$, the multiplicity of $u$ at $(B,e,j)$ and $g$ is
therefore that of $-u-a$ in $J_{\sigma\circ\cc|_E}$, $\sigma=\sigma_{e,g}$, i.e.\ that of $u$ in $J'_\sigma$. For \cref{p8:thm:main}(ii)(b): $\sigma$ and
$\sigma\circ\cc|_E$ have the same restriction to $\Ep$ ($\cc$ fixes $\Ep$) and are different ($\cc|_E\ne\mathrm{id}$), so they are the two embeddings of $E$ above
the same $\tau$, and exactly one of them is the embedding of the CM type. If it is $\sigma$, $J_{\sigma\circ\cc|_E}=\{\lambda_{\tau,i}+n-i\}$ and
$J'_\sigma=\{n-1-\lambda_{\tau,i}-n+i\}=\{i-1-\lambda_{\tau,i}\}=J_\sigma$; otherwise $J'_\sigma=\{n-1-(i-1-\lambda_{\tau,i})\}=\{\lambda_{\tau,i}+n-i\}=J_\sigma$.

(c) \emph{Weil pairs.} $j'(s)$ acts trivially on $\Flbar$: an element of $\Flbar^\times$ is the residue of a root of unity $\zeta\in\Zlbar$ of order $N$ prime to
$\ell$, $\zeta=e'(\zeta_0)$ for a root of unity $\zeta_0\in\Qbar$ of order $N$ ($e'$ maps the $N$-th roots of unity of $\Qbar$ onto those of $\Qlbar$), and
$s\zeta_0-\zeta_0$ lies in the maximal ideal of $\cc B$ ($s\in I_{\cc B}$), which $e'$ maps into $\mathfrak m$ ($y\in\cc B$ a non-unit gives $e'(y)^{-1}=e'(y^{-1})\notin\Zlbar$).
So $(s,0)$ is a Weil pair of $(D_{\cc B},j')$. As $\bar s=\kappa(s^{-1})$, $j(\bar s)^{-1}=j'(s)$; if $(\bar s,m)$ is a Weil pair, $x^{\ell^m}=x$ for all $x\in\Flbar$, so
$m=0$; and $(\bar s,0)$ is a Weil pair. \emph{Killing.} $Q$ kills $(s,0)$ on $V_1$, so $Q$ kills $(s^{-1},0)$ on $V_2$ (\cref{p8:ld:lem:dual}\ref{p8:ld:T2}). $V_3$ is
potentially crystalline by (a), and $f\colon V_3\to V_2$ is injective, $\Qlbar$-linear and intertwines at every element; by \cref{p8:ld:lem:func}\ref{p8:ld:F3}
($k=1$), $Q$ kills $(s^{-1},0)$ on $V_3$, and by \cref{p8:ld:lem:func}\ref{p8:ld:F5}, $Q$ kills $(\kappa(s^{-1}),0)=(\bar s,0)$ on $V_0$. This holds for every local datum at $B$.
\end{proof}
The equality of multiplicities in \ref{p8:ld:C2} transports any relation between the multiplicities at $\cc B$ and given multisets (equality, or occurrence of
the members of $J_\sigma$) to the corresponding relation at $B$ with $J'_\sigma$. For $w\nmid\ell$, \cref{p8:cor:labels}(c) (finiteness of $\rho(I_{\cc B})$ from that of $\rho(I_B)$) is the
analogous statement on images.

\begin{remark}[What the formal proof does]\label{p8:ld:rem:dualR}
The formal proof's pairing result applies to finite free modules over any commutative $\Z_\ell$-algebra without continuity, and to filters containing the neighbourhoods of the identity. Here the representation is continuous: the proof descends to a finite $L$ and uses the dual basis of fixed periods, twisted by $t^{-a}$. The formal proof and this text use the same adjointness argument for killing polynomials. For the jumps, the formal proof uses a transposed Hodge--Tate frame; this text first establishes potential crystallinity by \ref{p8:ld:T1} and then applies \cref{p8:ld:prop:sub}\ref{p8:ld:S2}. In the conjugate-place argument, the text obtains the comparison matrix from \cref{p8:prop:polar}; the formal proof obtains it directly from the trace forms. The formal proof states the jump conclusion only for its specified multisets.
\end{remark}

\subsection{Comparison with the formal proof}\label{p8:ld:sec:lean}
The comparisons with the formal proof are stated in the remarks above.
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Ep}{E^{+}}
\providecommand{\Qlbar}{\overline{\mathbb Q}_\ell}
\newcommand{\sGU}{\mathrm{GU}}
\newcommand{\sKN}{K(\mathfrak N)}
\newcommand{\sio}{\iota}
\newcommand{\sdl}{\delta}
\newcommand{\sT}{\mathcal T}
\newcommand{\sR}{\mathcal R}
\newcommand{\sterm}{\mathrm t}
\newcommand{\sS}{\mathrm S}
\newcommand{\sZhat}{\widehat{\Z}}
\newcommand{\smk}{\mathrm{mk}}
\newcommand{\sdef}{\mathrm{def}}
\newcommand{\sch}{\operatorname{ch}}
\newcommand{\sAL}{\mathbb A_{f,L}}
\newcommand{\sI}{\mathbb I}

\section{The seed count: definite and marked orbit sums agree}\label{p8:seed:sec}

This section gives the seed-count argument for a Hecke function with a cuspidal type at one split place and odd rank. It compares the trace-type sum over the definite unitary group with the sum over marked classes from the fixed-point count on the Kuga--Sato tower of signature $(1,a-1)$. In Shin\'s construction \cite{Shin2011}, the point-counting formula for Igusa varieties is stabilised and its terms are indexed by elliptic endoscopic groups. The comparison here is of orbit sums in the simple trace formula on a definite group. No endoscopic terms occur: classes with reducible characteristic polynomial cancel on each side by a cuspidal type at a split place; the others are matched by a class-field-theoretic parity argument, using finite sums instead of orbital integrals (\cref{p8:seed:rem:lit}). The remaining seed blocks are in \cref{p8:sd2:sec,p8:sd5:sec,p8:sd7:sec,p8:sd4:sec,p8:sd6:sec,p8:sd9:sec}; their inputs to this section are listed in \S\ref{p8:seed:sec:interface}.

\phantomsection\label{p8:seed:sec:intro}
The seed case of the formal proof attaches a Galois representation to an eigenform $f$ of odd rank $a$ on the definite unitary
group with a cuspidal type at a split place $w_0$. Its first step shows that the Hecke eigenvalues of $f$ \emph{occur} in the
cohomology of a Kuga--Sato tower over a Shimura variety of signature $(1,a-1)$, by a comparison of two finite counts. One count is the
trace of a Hecke operator on definite forms, written as a sum over $\GL_a(E)$-classes of triples $(xK,y,\mu)$ with $x$ a ``definite''
frame. The other is the sum of the holomorphic fixed-point terms of Hecke correspondences on the complex tower, written as a sum over
classes of the same triples with $x$ a ``marked'' frame: a frame of a hermitian form of signature $(1,a-1)$ at one place, positive on
the eigenline of the $\mu$-th eigenvalue of $y$
(\cref{p8:sd2:thm:count}).
This file proves that the two sums are equal,
term by term after a bijection on the classes with irreducible characteristic polynomial, and with the classes with reducible
characteristic polynomial cancelling on each side separately (\cref{p8:seed:thm:main}).

The formal proof proves this statement with its Hecke-algebra element and
its type condition replaced by the three properties of its coset function that its proof uses; it is therefore slightly broader than the formal proof's
declaration (\cref{p8:seed:rem:corr}). Its consumer in the formal proof is the vanishing of the definite trace for null Hecke elements, which gives the occurrence of
the eigenvalues and, through it, the non-vanishing of the cohomological eigenquotient from which the seed
representation is cut out. So every later step of the seed argument rests on it.

Differences in the proofs are collected in \cref{p8:seed:rem:departures};
differences in the statements are listed in \cref{p8:seed:rem:corr}.

\subsection{Setting and notation}\label{p8:seed:sec:setting}

\emph{Fields.} $E$ is a CM field with maximal totally real subfield $\Ep$ and complex conjugation $x\mapsto\bar x$. We assume that $E$ has at
least two infinite places. A CM type is fixed: for each infinite place $w$ of $E$ an embedding $\Phi_w\colon E\to\C$ inducing $w$; and a base
infinite place $v_0$ is fixed. Since $E$ is CM, $\Phi_w(\bar x)=\overline{\Phi_w(x)}$ for all $x\in E$ and all $w$. (In the seed case
$E$ is a CM field containing a primitive $5040$-th root of unity (as in Part~VIII, \S0), so it has $[\Ep:\Q]\ge\varphi(5040)/2=576$
infinite places, and the CM type is the one The formal proof chooses for the PEL datum;
nothing beyond the properties stated here is used.)

$\Af$ is the ring of finite adeles of $E$, $\Ohat=\prod_v\cO_v$ its maximal compact subring, $\sZhat=\prod_p\Z_p$, and $\Q\subset\Af$, $\sZhat^\times\subset\Ohat^\times$
through $\Q\subset E$ and $\Z_p\subset\prod_{v\mid p}\cO_v$. Complex conjugation acts on $\Af$ (it maps $E_v$ to $E_{\bar v}$), again written $x\mapsto\bar x$. For a matrix
$X$ over $E$ or $\Af$ we write $X^*=\bar X^{\,t}$. The rank is an integer $a\ge1$; matrices are $a\times a$, indexed by $[a]=\{1,\dots,a\}$.
$\Gamma=\GL_a(E)$, embedded diagonally in $\GL_a(\Af)$. For $\sigma\colon E\to\C$ and a matrix $X$ over $E$, $\sigma(X)$ is $X$ with $\sigma$ applied
to its entries. A complex matrix is \emph{positive definite} if it is hermitian with positive eigenvalues.

\begin{definition}[Frames, similitudes, level]\label{p8:seed:def:frames}
\textup{(a)} $x\in\GL_a(\Af)$ is a \emph{frame} for $\beta\in M_a(E)$ if $x^*\beta x=\varepsilon\cdot1$ for some $\varepsilon\in\sZhat^\times$.\\
\textup{(b)} For $J\in M_a(\C)$, $x$ is a \emph{signed frame for $J$} if it is a frame for some $\beta\in M_a(E)$ such that $\Phi_w(\beta)$ is positive
definite for every infinite place $w\ne v_0$ and $\Phi_{v_0}(\beta)J$ is positive definite.\\
\textup{(c)} $\sGU$ is the set of $g\in\GL_a(\Af)$ that are frames for $c\cdot1$ for some $c\in\Q_{>0}$; $\sGU^+=\{g\in\sGU:\ g^{-1}\in M_a(\Ohat)\}$.\\
\textup{(d)} For $0\ne\mathfrak N\in\cO_E$, $\sKN=\{k\in\sGU\cap\GL_a(\Ohat):\ k\equiv1\bmod\mathfrak N\Ohat\}$.
\end{definition}
$\sGU$ is a group and $\sKN$ a subgroup of $\sGU$ (the formal proof proves both). $\sKN$ is \emph{not} open in
$\GL_a(\Af)$ (it lies in $\sGU$); what is used is that $\sKN=\sGU\cap K_1(\mathfrak N)$ with $K_1(\mathfrak N)=\{k\in\GL_a(\Ohat):k\equiv1\bmod\mathfrak N\Ohat\}$ open. Also $\sGU^+\sKN=\sGU^+$ since $\sKN\subseteq\sGU$ and $k^{-1}\in\GL_a(\Ohat)$ for $k\in\sKN$. We write $K=\sKN$.

\begin{lemma}[\NumberTag{ALG}\enspace Frames]\label{p8:seed:lem:framecalc}
Let $\beta\in M_a(E)$, $x,g\in\GL_a(\Af)$, $z\in\Gamma$, $c\in E$.
\textup{(a)} $x$ is a frame for $z^*\beta z$ if and only if $zx$ is a frame for $\beta$.
\textup{(b)} If $x$ is a frame for $\beta$, then $xg$ is a frame for $c\beta$ if and only if $g$ is a frame for $c\cdot1$.
\textup{(c)} If $x$ is a signed frame for $J$ and $g\in\sGU$, then $zxg$ is a signed frame for $\Phi_{v_0}(z)J\Phi_{v_0}(z)^{-1}$.
\end{lemma}
\begin{proof}
(a) $(zx)^*\beta(zx)=x^*(z^*\beta z)x$. (b) Write $x^*\beta x=\varepsilon\cdot1$. Then $(xg)^*(c\beta)(xg)=c\,\varepsilon\,g^*g$, and $\varepsilon$ is a central unit;
so $(xg)^*(c\beta)(xg)=\varepsilon'\cdot1$ with $\varepsilon'\in\sZhat^\times$ if and only if $g^*(c\cdot1)g=\varepsilon^{-1}\varepsilon'\cdot1$.
(c) Let $\beta$ serve for $x$ and let $g$ be a frame for $c\cdot1$, $c\in\Q_{>0}$. By (a) $zx$ is a frame for $\beta_1=(z^{-1})^*\beta z^{-1}$, by (b) $zxg$ is a frame for
$c\beta_1$. For $w\ne v_0$, $\Phi_w(c\beta_1)=c\,\Phi_w(z^{-1})^*\Phi_w(\beta)\Phi_w(z^{-1})$ (here $\Phi_w(X^*)=\Phi_w(X)^*$ because $E$ is CM) is positive definite. At
$v_0$, with $Z=\Phi_{v_0}(z)$: $\Phi_{v_0}(c\beta_1)\,ZJZ^{-1}=c\,(Z^{-1})^*\bigl(\Phi_{v_0}(\beta)J\bigr)Z^{-1}$, positive definite.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace A frame determines its form]\label{p8:seed:lem:unique}
If $x$ is a frame for $\beta$ and for $\beta'$, and $\Phi_w(\beta)$, $\Phi_w(\beta')$ are positive definite for one infinite place $w$, then $\beta=\beta'$.
\end{lemma}
\begin{proof}
Write $x^*\beta x=\varepsilon\cdot 1$, $x^*\beta'x=\varepsilon'\cdot1$. Then $\beta=\varepsilon\,(x^{-1})^*x^{-1}$ and $\beta'=\varepsilon'(x^{-1})^*x^{-1}$ in $M_a(\Af)$, so $\beta'=u\beta$
with $u=\varepsilon'\varepsilon^{-1}\in\sZhat^\times$. Taking traces, $\tr\beta'=u\tr\beta$ in $\Af$, with $\tr\beta,\tr\beta'\in E$ and $\tr\beta\ne0$ (its image under $\Phi_w$ is the trace of a positive
definite matrix). So $s=\tr\beta'/\tr\beta\in E$ equals $u$ in $\Af$. Fix a prime $p$ and a $\Q$-basis $b_1=1,b_2,\dots,b_d$ of $E$. Under the isomorphism
$E\otimes_\Q\Q_p\cong\prod_{v\mid p}E_v$, $b\otimes t\mapsto(bt)_v$ \cite[Ch.~II, (8.3) Prop., p.~164]{Neukirch1999}, $s\otimes1$ and $1\otimes u_p$ have the same image
($u_p\in\Z_p^\times$ the $p$-component of $u$); writing $s=\sum_kq_kb_k$ with $q_k\in\Q$ and comparing coordinates in the $\Q_p$-basis $(b_k\otimes1)$ gives $q_k=0$ for $k\ge2$, i.e.\
$s\in\Q$. As $s=u_p\in\Z_p^\times$ for every $p$, $s=\pm1$; and $s>0$, because $\Phi_w(\beta')=s\Phi_w(\beta)$ with both positive definite. So $s=1$ and $\beta'=\beta$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace Similitudes of a signed frame]\label{p8:seed:lem:sim}
Let $x$ be a signed frame for $J$ with form $\beta$, let $y\in\Gamma$ with $\Phi_{v_0}(y)J=J\Phi_{v_0}(y)$, and suppose that $h=x^{-1}y^{-1}x$ is a frame for $c\cdot1$ with
$c\in\Q_{>0}$. Then $y^*\beta y=c\beta$, and for every infinite place $w$ every root $r$ of $\Phi_w(\sch y)$ satisfies $r\bar r=c$. Here $\sch y$ is the
characteristic polynomial of $y$.
\end{lemma}
\begin{proof}
Put $x_1=y^{-1}x=xh$. By \cref{p8:seed:lem:framecalc}(a) $x_1$ is a frame for $y^*\beta y$ (as $yx_1=x$), and by (b) it is a frame for $c\beta$. Choose $w\ne v_0$ (there is
one): $\Phi_w(c\beta)$ is positive definite, and so is $\Phi_w(y^*\beta y)=\Phi_w(y)^*\Phi_w(\beta)\Phi_w(y)$. \Cref{p8:seed:lem:unique} gives $y^*\beta y=c\beta$. Now let $w$
be any infinite place, $J_w=J$ if $w=v_0$ and $J_w=1$ otherwise, $Y=\Phi_w(y)$, $B=\Phi_w(\beta)$. Then $BJ_w$ is positive definite, $YJ_w=J_wY$, and $Y^*BY=cB$. If
$Yu=ru$ with $u\ne0$, put $q=u^*BJ_wu>0$. Then $u^*Y^*BYJ_wu=u^*Y^*BJ_wYu=\bar r r\,q$, while $u^*(cB)J_wu=c\,q$; so $r\bar r=c$.
\end{proof}

\emph{Hecke functions.} the formal proof's Hecke algebra  enters this block only through the function $\varphi=\sum_ga_g\mathbf 1_{gK}$ on
$\GL_a(\Af)/K$ attached to an element $\sum_ga_g[g]$ . We state the hypotheses on $\varphi$ directly.

\begin{definition}[Hecke functions, regularity, types]\label{p8:seed:def:hecke}
A \emph{Hecke function of level $\mathfrak N$} is a finitely supported $\varphi\colon\GL_a(\Af)/K\to\C$ with
\textup{(Hf1)} $\varphi(tK)\neq0\Rightarrow t\in\sGU^+$, and \textup{(Hf2)} $\varphi(k^{-1}tkK)=\varphi(tK)$ for $k\in K$.
It is \emph{regular} if $\varphi(x^{-1}y^{-1}xK)\neq0$ with $x\in\GL_a(\Af)$, $y\in\Gamma$ implies that $\sch y$ is separable.
\end{definition}
For $\sum a_g[g]$ in the formal proof's Hecke algebra (supported on $\sGU^+$, and sending $K$-fixed vectors to $K$-fixed vectors in every representation), (Hf1) holds
because $\varphi(tK)\ne0$ forces $tK=dK$ with $d\in\sGU^+$, and $\sGU^+K=\sGU^+$; (Hf2) holds because the image $v=\sum a_g[gK]$ of $[K]$ in the permutation
representation on $\C[\GL_a(\Af)/K]$ is $K$-fixed, so its coefficient at $k^{-1}tK$ equals that of $kv=v$ at $tK$ .

\emph{The split place.} Let $w_0$ be a finite place of $E$ with $\bar w_0\ne w_0$; complex conjugation gives $E_{w_0}\cong E_{\bar w_0}$, written $m\mapsto\bar m$.
Let $\sio\colon\GL_a(E_{w_0})\to\GL_a(\Af)$ send $m$ to the element with component $m^{-t}$ at $w_0$, $\bar m$ at $\bar w_0$ and $1$ elsewhere, and
$\sdl\colon\GL_a(\Af)\to\GL_a(E_{w_0})$, $\sdl(t)=(t_{w_0})^{-t}$, $t_{w_0}$ the component of $t$ at $w_0$.
Both are homomorphisms.

\begin{lemma}[\NumberTag{LIN}\enspace The split embedding]\label{p8:seed:lem:split}
\textup{(a)} $\sdl\circ\sio=\mathrm{id}$, and $\sio(m)^*\sio(m)=1$; in particular $\sio(m)\in\sGU$.
\textup{(b)} For $h\in\sGU$ and $m\in\GL_a(E_{w_0})$: $h\,\sio(m)\,h^{-1}=\sio\bigl(\sdl(h)m\sdl(h)^{-1}\bigr)$.
\textup{(c)} If $t\in\sGU^+$ then $\sdl(t)\in M_a(\cO_{w_0})$.
\end{lemma}
\begin{proof}
(a) The first claim is the definition. The component of $X^*$ at $\bar w_0$ is the transpose of the conjugate of the component of $X$ at $w_0$, and vice versa; so at $w_0$,
$(\sio(m)^*\sio(m))_{w_0}=(\bar{\bar m})^tm^{-t}=1$, at $\bar w_0$ it is $(\overline{m^{-t}})^t\bar m=\bar m^{-1}\bar m=1$, and it is $1$ elsewhere.
(b) Let $c\,h^*h=\varepsilon\cdot1$ with $c\in\Q_{>0}$, $\varepsilon\in\sZhat^\times$. At $\bar w_0$ this reads $\overline{h_{w_0}}^{\,t}h_{\bar w_0}=\lambda\cdot1$ with $\lambda$ a scalar, so
$h_{\bar w_0}=\lambda\,\overline{h_{w_0}}^{\,-t}=\lambda\,\overline{D}$ with $D=\sdl(h)=h_{w_0}^{-t}$. Both sides of (b) have component $1$ away from $w_0,\bar w_0$. At $w_0$:
$h_{w_0}m^{-t}h_{w_0}^{-1}=(h_{w_0}^{-t}mh_{w_0}^{t})^{-t}=(DmD^{-1})^{-t}$. At $\bar w_0$: $\lambda\bar D\,\bar m\,\bar D^{-1}\lambda^{-1}=\overline{DmD^{-1}}$.
(c) $\sdl(t)=((t^{-1})_{w_0})^{t}$ and $t^{-1}\in M_a(\Ohat)$.
\end{proof}

\begin{definition}[Cuspidal types]\label{p8:seed:def:type}
Let $J\subseteq\GL_a(E_{w_0})$ be a subgroup and $\chi\colon J\to\C^\times$ a homomorphism. $\varphi$ has \emph{type $(J,\chi)$ at $w_0$} if
$\varphi(\sio(j)tK)=\chi(j)^{-1}\varphi(tK)$ for $j\in J$, $t\in\GL_a(\Af)$. $(J,\chi)$ is \emph{cuspidal} if for every idempotent $e\in M_a(E_{w_0})$ with $e\ne0,1$
there is $j\in J\cap\bigl(1+eM_a(E_{w_0})(1-e)\bigr)$ with $\chi(j)\ne1$.
\end{definition}
For the formal proof's Hecke elements, the type condition is: the element sends $K$-fixed vectors to vectors on which $\sio(J)$ acts by $\chi$. Applied to $v$ as above,
$\sio(j)^{-1}v=\chi(j)^{-1}v$, and comparing coefficients at $tK$ gives the formula of the definition .

\begin{definition}[Neat level]\label{p8:seed:def:neat}
$\mathfrak N$ is \emph{neat} if $\mathfrak N\ne0$ and: whenever $x$ is a signed frame for some $J\in M_a(\C)$ and $y\in\Gamma$ satisfies $x^{-1}yx\in K$ and
$\Phi_{v_0}(y)J\Phi_{v_0}(y)^{-1}=J$, then $y=1$.
\end{definition}

\emph{Marked reflections.} For each embedding $\sigma\colon E\to\C$ and each monic $P\in E[X]$ of degree $a$ fix an injection $r_{\sigma,P}\colon[a]\to\C$ which lists the
roots of $\sigma(P)$ whenever these are $a$ distinct numbers. For a family of signs $s\colon[a]\to\{\pm1\}$ let $\Lambda_{\sigma,P,s}\in\C[X]$ be the Lagrange polynomial of
degree $<a$ with $\Lambda_{\sigma,P,s}(r_{\sigma,P}(i))=s(i)$. For $y\in\Gamma$ with $\sch y=P$ and $\mu\in[a]$ put
\[
R_\mu(y)=\Lambda_{\Phi_{v_0},P,s_\mu}\bigl(\Phi_{v_0}(y)\bigr),\qquad s_\mu(\mu)=1,\ s_\mu(i)=-1\ (i\ne\mu).
\]
If $P$ is separable, $R_\mu(y)$ is $+1$ on the eigenline of $\Phi_{v_0}(y)$ for $r_{\Phi_{v_0},P}(\mu)$ and $-1$ on the other eigenlines. For $z\in\Gamma$,
$\Phi_{v_0}(z)R_\mu(y)\Phi_{v_0}(z)^{-1}=R_\mu(zyz^{-1})$, because $zyz^{-1}$ has the same characteristic polynomial and $\Lambda(\Phi_{v_0}(zyz^{-1}))=\Phi_{v_0}(z)\Lambda(\Phi_{v_0}(y))\Phi_{v_0}(z)^{-1}$.

\begin{definition}[Marked triples and the two counts]\label{p8:seed:def:count}
\textup{(a)} $\sT=(\GL_a(\Af)/K)\times\Gamma\times[a]$, with $\Gamma$ acting by $z\cdot(xK,y,\mu)=(zxK,zyz^{-1},\mu)$.\\
\textup{(b)} A \emph{weight} is a function $\omega\colon\{P\in E[X]\text{ monic of degree }a\}\times[a]\to\C$.\\
\textup{(c)} For $\epsilon\in\{\sdef,\smk\}$ put $J_\sdef(y,\mu)=1$ and $J_\smk(y,\mu)=R_\mu(y)$, and
\[
\sterm_\epsilon(xK,y,\mu;\omega)=\begin{cases}\varphi(x^{-1}y^{-1}xK)\,\omega(\sch y,\mu)&\text{if $x$ is a signed frame for }J_\epsilon(y,\mu),\\ 0&\text{otherwise.}\end{cases}
\]
\textup{(d)} If $\sterm_\epsilon(\,\cdot\,;\omega)$ (a function on $\Gamma\backslash\sT$ by \cref{p8:seed:lem:welldef}) has finite support, $\sS_\epsilon(\varphi,\omega)$ is its sum over
$\Gamma\backslash\sT$.
\end{definition}
Since $\sterm_\epsilon(\cdot;\omega)=\sterm_\epsilon(\cdot;1)\,\omega(\sch y,\mu)$, the support for $\omega$ lies in the support for the weight $1$. The definite count is the one of
the trace on definite forms , the marked count the one of the fixed points on the tower .

\begin{lemma}[\AnalysisTag{REP}\enspace The terms are class functions]\label{p8:seed:lem:welldef}
$\sterm_\epsilon(xK,y,\mu;\omega)$ depends only on the coset $xK$ and on the $\Gamma$-orbit of $(xK,y,\mu)$.
\end{lemma}
\begin{proof}
Replace $(x,y)$ by $(zxk,zyz^{-1})$ with $z\in\Gamma$, $k\in K$. The characteristic polynomial does not change. $(zxk)^{-1}zy^{-1}z^{-1}(zxk)=k^{-1}(x^{-1}y^{-1}x)k$, so
the value of $\varphi$ does not change by (Hf2). By \cref{p8:seed:lem:framecalc}(c) ($k\in\sGU$) and the transport formula for $R_\mu$, $x$ is a signed frame for $J_\epsilon(y,\mu)$ if and only
if $zxk$ is one for $J_\epsilon(zyz^{-1},\mu)$ (apply (c) to $(z,k)$ and to $(z^{-1},k^{-1})$).
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace Definite and marked counts agree]\label{p8:seed:thm:main}
Let $a$ be odd and $\mathfrak N$ neat. Let $\varphi$ be a regular Hecke function of level $\mathfrak N$ of type $(J,\chi)$ at a split place $w_0$, with $(J,\chi)$ cuspidal.
Suppose that $\sterm_\sdef(\,\cdot\,;1)$ and $\sterm_\smk(\,\cdot\,;1)$ have finite support on $\Gamma\backslash\sT$. Then for every weight $\omega$
\[
\sS_\smk(\varphi,\omega)=\sS_\sdef(\varphi,\omega).
\]
\end{theorem}
The proof (\S\ref{p8:seed:sec:proof}) splits $\omega$ into its parts on reducible and on irreducible polynomials: \cref{p8:seed:thm:red} kills the first part on each side,
\cref{p8:seed:thm:irr} matches the second.

\subsection{Classes with reducible characteristic polynomial}\label{p8:seed:sec:red}

\subsubsection*{Sums over orbits cut into blocks}
\begin{lemma}[\CombinatoricsTag{COMB}]\label{p8:seed:lem:orbitsum}
Let a group $\Gamma$ act on a set $X$, and let $B\colon X\to2^X$ satisfy: $p\in B(p)$; $q\in B(p)\Rightarrow B(q)=B(p)$; $B(zp)=zB(p)$ for $z\in\Gamma$. Let $F$ be a
function on $\Gamma\backslash X$ with finite support; write $F(p)$ for $F$ of the orbit of $p$. Suppose that for every $s\in X$ with $F(s)\ne0$: the stabiliser $\Gamma_s$ is trivial,
$T_s=\{p\in B(s):F(p)\ne0\}$ is finite, and $\sum_{p\in T_s}F(p)=0$. Then $\sum_{c\in\Gamma\backslash X}F(c)=0$.
\end{lemma}
\begin{proof}
The sets $B(p)$ form a partition of $X$ permuted by $\Gamma$. Let $\mathcal C$ be the (finite) support of $F$, and for $c\in\mathcal C$ let $[B]_c$ be the $\Gamma$-orbit of the block
of a point of $c$ (well defined: two points of $c$ are $p$ and $zp$, with blocks $B(p)$ and $zB(p)$). Group $\mathcal C$ by $[B]_c$; it suffices that each group has sum $0$.
Fix $s$ with $F(s)\ne0$; the group of $c=\Gamma s$ consists of the classes $c'\in\mathcal C$ meeting $B(s)$: if $c'$ contains $p'$ with $B(p')=zB(s)$ then $z^{-1}p'\in B(s)\cap c'$, and
conversely. So the group is the image of $T_s$ in $\Gamma\backslash X$. For $p\in T_s$, the points of $T_s$ in the orbit of $p$ are the $zp$ with $zp\in B(s)$, i.e.\ with
$zB(s)=z B(p)=B(zp)=B(s)$: so they are the $zp$ with $z$ in the stabiliser $\Gamma_{B(s)}$ of the block, and $z\mapsto zp$ is injective because $\Gamma_p=1$. Hence every fibre of
$T_s\to\Gamma\backslash X$ has $|\Gamma_{B(s)}|$ elements; since $T_s$ is finite and fibres are non-empty, this number $N$ is finite and $\ge1$. So
$\sum_{c'}F(c')=N^{-1}\sum_{p\in T_s}F(p)=0$, the sum over the image of $T_s$.
\end{proof}

\subsubsection*{The radical of a reducible element}
Let $F$ be a field of characteristic $0$ and $P\in F[X]$ monic of degree $a$, separable and not irreducible. Write $P=AB$ with $A,B$ non-constant (hence coprime, $P$ being
separable), choose $u,v\in F[X]$ with $uA+vB=1$, and put $p_P=uA$ (a choice depending on $P$ only).

\begin{lemma}[\NumberTag{LIN}\enspace Splitting idempotent]\label{p8:seed:lem:idem}
Let $g\in\GL_a(F)$ with $\sch g=P$, and $e=p_P(g)$. Then $e^2=e$, $e\ne0,1$, and $e$ commutes with $g$. Moreover $p_P(b^{-1}gb)=b^{-1}eb$ for $b\in\GL_a(F)$.
\end{lemma}
\begin{proof}
$P\mid(uA)^2-uA=uA(uA-1)=-uAvB$, and $P(g)=0$, so $e^2=e$. Over an algebraic closure $g$ is diagonalisable with the $a$ distinct roots of $P$ as eigenvalues; on the eigenline of a root
$\lambda$ of $B$, $e$ acts by $u(\lambda)A(\lambda)=1-v(\lambda)B(\lambda)=1$, and on that of a root of $A$ by $0$; both kinds exist. The last claim holds for every polynomial.
\end{proof}

For such $g$ let $e=p_P(g)$, $N_g=eM_a(F)(1-e)=\{Z:\ eZ=Z,\ Ze=0\}$, and $\sR_g=\{1+Z:\ Z\in N_g\}$, the \emph{radical of $g$}.

\begin{lemma}[\NumberTag{LIN}\enspace The radical]\label{p8:seed:lem:radical}
\textup{(a)} $Z\mapsto1+Z$ is an isomorphism from $(N_g,+)$ onto the subgroup $\sR_g$ of $\GL_a(F)$; $\sR_g$ is abelian, and $ae=e$ for $a\in\sR_g$.\\
\textup{(b)} $b^{-1}\sR_gb=\sR_{b^{-1}gb}$ for $b\in\GL_a(F)$; and $\sR_{a^{-1}ga}=\sR_g$ for $a\in\sR_g$.\\
\textup{(c)} For $a\in\sR_g$: $a=1+e\,p_P(a^{-1}ga)\,(1-e)$.\\
\textup{(d)} For $j\in\sR_g$ there is $d\in\sR_g$ with $d^{-1}gd=jg$.
\end{lemma}
\begin{proof}
(a) For $Z,Z'\in N_g$, $ZZ'=Z(eZ')=(Ze)Z'=0$, so $(1+Z)(1+Z')=1+Z+Z'$. And $(1+Z)e=e+Ze=e$.
(b) $b^{-1}e\,b=p_P(b^{-1}gb)$ (\cref{p8:seed:lem:idem}), so conjugation by $b$ maps $N_g$ onto $N_{b^{-1}gb}$. For $a\in\sR_g$, $a^{-1}\sR_ga=\sR_g$ since $\sR_g$ is abelian.
(c) Write $a=1+Z$. By (a) $a^{-1}e=e$ (apply (a) to $a^{-1}$), so $p_P(a^{-1}ga)=a^{-1}ea=ea$, and $e(ea)(1-e)=ea(1-e)=e(1-e)+eZ(1-e)=Z$.
(d) $V=F^a=eV\oplus(1-e)V$, and both summands are $g$-stable ($e$ commutes with $g$); write $g_1,g_2$ for the restrictions. $N_g$ is identified with
$\Hom_F((1-e)V,eV)$ (maps vanishing on $eV$ with image in $eV$). Let $j=1+Z$. For $D\in N_g$, $DgD=0$ (as $gD$ has image in $eV$, killed by $D$), so
$(1-D)g(1+D)=g+gD-Dg$, and $(1+D)^{-1}=1-D$. Thus $d=1+D$ works if and only if $gD-Dg=Zg$, i.e.\ $g_1D-Dg_2=Zg_2$ as maps $(1-e)V\to eV$. The linear map
$D\mapsto g_1D-Dg_2$ on the finite-dimensional space $\Hom_F((1-e)V,eV)$ is injective: if $g_1D=Dg_2$, then $Q(g_1)D=DQ(g_2)$ for every polynomial $Q$; for $Q$ the characteristic
polynomial of $g_2$, $Q(g_2)=0$ (Cayley--Hamilton), and $Q(g_1)$ is invertible because no eigenvalue of $g_1$ is a root of $Q$ (the eigenvalues of $g$ are distinct roots of $P$, and those of
$g_1$ and of $g_2$ are disjoint sets of them); so $D=0$. Hence it is bijective, and $D$ exists.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{REP}]\label{p8:seed:cor:cusp}
If $(J,\chi)$ is cuspidal and $g\in\GL_a(E_{w_0})$ has separable reducible characteristic polynomial, there is $j\in J\cap\sR_g$ with $\chi(j)\ne1$.
\end{corollary}
\begin{proof}
\Cref{p8:seed:def:type} applied to $e=p_P(g)\ne0,1$ (\cref{p8:seed:lem:idem}); $1+eY(1-e)\in\sR_g$.
\end{proof}

\subsubsection*{Blocks of triples}
For $x\in\GL_a(\Af)$ and $y\in\Gamma$ put $g(x,y)=\sdl(x^{-1}y^{-1}x)\in\GL_a(E_{w_0})$; its characteristic polynomial is that of $y$, read in $E_{w_0}$ (it is the inverse transpose of a
conjugate of $y^{-1}$). For $(xK,y,\mu)\in\sT$ with $\sch y$ separable and reducible over $E_{w_0}$ put
\[
B(xK,y,\mu)=\{(x\,\sio(a)K,\,y,\,\mu):\ a\in\sR_{g(x,y)}\},
\]
and $B(p)=\{p\}$ for the other $p$.

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{LIN}]\label{p8:seed:lem:blocks}
\textup{(a)} $B(xK,y,\mu)$ does not depend on the representative $x$ of $xK$.
\textup{(b)} $p\in B(p)$, and $q\in B(p)$ implies $B(q)=B(p)$.
\textup{(c)} $B(zp)=zB(p)$ for $z\in\Gamma$.
\end{lemma}
\begin{proof}
Only triples with separable reducible $\sch y$ need an argument. Write $g=g(x,y)$.
(a) For $k\in K$, $g(xk,y)=\sdl(k)^{-1}g\,\sdl(k)$, so $\sR_{g(xk,y)}=\sdl(k)^{-1}\sR_g\sdl(k)$ (\cref{p8:seed:lem:radical}(b)). For $a\in\sR_g$ and $a'=\sdl(k)^{-1}a\sdl(k)$,
\cref{p8:seed:lem:split}(b) ($k\in\sGU$) gives $k\sio(a')k^{-1}=\sio(a)$, so $xk\sio(a')K=x\sio(a)kK=x\sio(a)K$.
(b) $a=1$ gives $p\in B(p)$. For $b\in\sR_g$: $g(x\sio(b),y)=\sdl(\sio(b))^{-1}g\,\sdl(\sio(b))=b^{-1}gb$, whose radical is $\sR_g$ (\cref{p8:seed:lem:radical}(b)); so
$B(x\sio(b)K,y,\mu)=\{x\sio(b)\sio(a)K\}=\{x\sio(ba)K\}=B(xK,y,\mu)$, as $a\mapsto ba$ is a bijection of $\sR_g$.
(c) $g(zx,zyz^{-1})=\sdl(x^{-1}z^{-1}zy^{-1}z^{-1}zx)=g(x,y)$, so $zB(xK,y,\mu)=B(zxK,zyz^{-1},\mu)$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{LIN}\enspace Terms along a block]\label{p8:seed:lem:blockterm}
Let $x$ be a signed frame for $J$, $y\in\Gamma$ with $h=x^{-1}y^{-1}x\in\sGU$, $g=g(x,y)$, and $a\in\GL_a(E_{w_0})$. Then $x\sio(a)$ is a signed frame for $J$, and
\[
(x\sio(a))^{-1}y^{-1}(x\sio(a))=\sio(a^{-1}ga)\,\sio(g)^{-1}h .
\]
\end{lemma}
\begin{proof}
The first claim is \cref{p8:seed:lem:framecalc}(c) with $z=1$, as $\sio(a)\in\sGU$. By \cref{p8:seed:lem:split}(b), $h\sio(a)=\sio(gag^{-1})h$, so
$\sio(a)^{-1}h\sio(a)=\sio(a^{-1}gag^{-1})h=\sio(a^{-1}ga)\sio(g)^{-1}h$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Cancellation on a block]\label{p8:seed:prop:block}
Let $\mathfrak N$ be neat, $\varphi$ a regular Hecke function of level $\mathfrak N$ of cuspidal type $(J,\chi)$ at $w_0$, and $\omega$ a weight with $\omega(P,\mu)=0$ for every
irreducible $P$. Let $\epsilon\in\{\sdef,\smk\}$ and $s=(xK,y,\mu)$ with $\sterm_\epsilon(s;\omega)\ne0$. Then: \textup{(1)} $\Gamma_s=1$; \textup{(2)} $T_s=\{p\in B(s):\sterm_\epsilon(p;\omega)\ne0\}$ is
finite; \textup{(3)} $\sum_{p\in T_s}\sterm_\epsilon(p;\omega)=0$.
\end{proposition}
\begin{proof}
$x$ is a signed frame for $J_\epsilon=J_\epsilon(y,\mu)$, $\varphi(hK)\ne0$ for $h=x^{-1}y^{-1}x$, so $h\in\sGU^+$ (Hf1) and $P=\sch y$ is separable (regularity); and $\omega(P,\mu)\ne0$, so
$P$ is not irreducible over $E$, hence not over $E_{w_0}$. Let $g=g(x,y)$; $\sch g=P$.

(1) If $z\in\Gamma_s$, then $zxK=xK$ and $zyz^{-1}=y$, so $x^{-1}zx\in K$ and $\Phi_{v_0}(z)J_\epsilon\Phi_{v_0}(z)^{-1}=J_\epsilon(zyz^{-1},\mu)=J_\epsilon$. Neatness gives $z=1$.

(2) By \cref{p8:seed:lem:blockterm}, for $a\in\sR_g$:
\begin{equation}\label{p8:seed:eq:blockterm}
\sterm_\epsilon(x\sio(a)K,y,\mu;\omega)=\varphi\bigl(\sio(a^{-1}ga)\,\sio(g)^{-1}hK\bigr)\,\omega(P,\mu).
\end{equation}
The map $a\mapsto x\sio(a)K$ from $\sR_g$ to $B(s)$ is onto, and $x\sio(a)K=x\sio(a')K$ if and only if $a^{-1}a'\in L=\sR_g\cap\sio^{-1}(K)$, an open subgroup of $\sR_g$ (topologised as
$N_g\subseteq M_a(E_{w_0})$):
since $\sio$ takes values in $\sGU$ (\cref{p8:seed:lem:split}(a)), $\sio(m)\in K$ if and only if $\sio(m)\in K_1(\mathfrak N)$, i.e.\ $m^{-t}\in\GL_a(\cO_{w_0})$,
$m^{-t}\equiv1\bmod\mathfrak N\cO_{w_0}$, and $\bar m\in\GL_a(\cO_{\bar w_0})$, $\bar m\equiv1\bmod\mathfrak N\cO_{\bar w_0}$; that is, $m$ lies in the principal
congruence subgroup of $\GL_a(\cO_{w_0})$ of level $\mathfrak N\cO_{w_0}\cap\bar{\mathfrak N}\cO_{w_0}$, which is open as $\mathfrak N\neq0$.
If \eqref{p8:seed:eq:blockterm} is non-zero, then $t=\sio(a^{-1}ga)\sio(g)^{-1}h\in\sGU^+$ by (Hf1), and
$\sdl(t)=a^{-1}ga\,g^{-1}\,g=a^{-1}ga$ lies in $M_a(\cO_{w_0})$ by \cref{p8:seed:lem:split}(c). By \cref{p8:seed:lem:radical}(c), $a=1+e\,p_P(a^{-1}ga)(1-e)$ lies in the image $C$ of the compact
set $M_a(\cO_{w_0})$ under the continuous map $Y\mapsto1+e\,p_P(Y)(1-e)$. $C$ is compact, hence covered by finitely many cosets of the open subgroup $L$; so $T_s$ is finite.

(3) By \cref{p8:seed:cor:cusp} there is $j\in J\cap\sR_g$ with $\chi(j)\ne1$, and by \cref{p8:seed:lem:radical}(d) $d\in\sR_g$ with $d^{-1}gd=jg$. For $a\in\sR_g$, since $\sR_g$ is
abelian, $(da)^{-1}g(da)=a^{-1}jga=j\,a^{-1}ga$. So by \eqref{p8:seed:eq:blockterm} and the type condition,
$\sterm_\epsilon(x\sio(da)K,y,\mu;\omega)=\chi(j)^{-1}\sterm_\epsilon(x\sio(a)K,y,\mu;\omega)$. The map $x\sio(a)K\mapsto x\sio(da)K$ is a well-defined bijection of $B(s)$ (it is left
multiplication by $d$ on $\sR_g/L$), and it maps $T_s$ onto $T_s$. Hence $\Sigma=\chi(j)^{-1}\Sigma$ for $\Sigma=\sum_{T_s}\sterm_\epsilon$, and $\Sigma=0$.
\end{proof}

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace Reducible classes cancel]\label{p8:seed:thm:red}
Let $\mathfrak N$ be neat and $\varphi$ a regular Hecke function of level $\mathfrak N$ of cuspidal type $(J,\chi)$ at a split place $w_0$. Let $\omega$ be a weight vanishing at every
irreducible $P$, and $\epsilon\in\{\sdef,\smk\}$ such that $\sterm_\epsilon(\,\cdot\,;\omega)$ has finite support. Then $\sS_\epsilon(\varphi,\omega)=0$.
\end{theorem}
\begin{proof}
\Cref{p8:seed:lem:orbitsum} with $X=\sT$, the blocks of \cref{p8:seed:lem:blocks} and $F=\sterm_\epsilon(\cdot;\omega)$; its hypotheses at points with $F\ne0$ are \cref{p8:seed:prop:block}.
\end{proof}

\subsection{Classes with irreducible characteristic polynomial}\label{p8:seed:sec:irr}

\begin{definition}[Elliptic similitudes and sign types]\label{p8:seed:def:sign}
Let $y\in\Gamma$, $\beta\in M_a(E)$, $\nu\in\Q$. $y$ is an \emph{elliptic similitude of $\beta$ with multiplier $\nu$} if $\sch y$ is irreducible, $\nu\ne0$, $y^*\beta y=\nu\beta$, and for every
infinite place $w$ every root $r$ of $\Phi_w(\sch y)$ satisfies $r\bar r=\nu$. For a family of signs $\eta=(\eta_w(i))_{w,i}$ ($w$ infinite places, $i\in[a]$), a subset
$\mathcal F\subseteq M_a(\Af)$ and $x\in\GL_a(\Af)$, the pair $(y,x)$ has \emph{type $(\eta,\nu,\mathcal F)$} if there is $\beta\in M_a(E)$ such that $y$ is an elliptic similitude of $\beta$
with multiplier $\nu$, $x^*\beta x\in\mathcal F$, and for every $w$ the matrix $\Phi_w(\beta)\,\Lambda_{\Phi_w,\sch y,\eta_w}(\Phi_w(y))$ is positive definite.
\end{definition}

Throughout, $\mathcal F_0=\{\varepsilon\cdot1:\varepsilon\in\sZhat^\times\}$, so that ``$x^*\beta x\in\mathcal F_0$'' says that $x$ is a frame for $\beta$. For $\mu\in[a]$ let $\eta^\mu$ be the signs
$\eta^\mu_{v_0}(i)=-1$ for $i\ne\mu$ and $\eta^\mu_w(i)=1$ otherwise; and $\mathbf 1$ the signs that are all $1$. If $a$ is odd, $\prod_{w,i}\eta^\mu_w(i)=(-1)^{a-1}=1$.

\begin{lemma}[\AnalysisTag{REP}\enspace Sign types of frames]\label{p8:seed:lem:signtype}
Let $y\in\Gamma$ with $\sch y$ irreducible, $x\in\GL_a(\Af)$, and suppose $h=x^{-1}y^{-1}x$ is a frame for $\nu\cdot1$ with $\nu\in\Q_{>0}$. Then $x$ is a signed frame for $R_\mu(y)$
if and only if $(y,x)$ has type $(\eta^\mu,\nu,\mathcal F_0)$; and $x$ is a signed frame for $1$ if and only if $(y,x)$ has type $(\mathbf 1,\nu,\mathcal F_0)$.
\end{lemma}
\begin{proof}
$\sch y$ is separable (characteristic $0$). For $w\ne v_0$ and for the definite case at $v_0$, $\Lambda_{\Phi_w,\sch y,\mathbf 1}=1$ (interpolation of a constant at $a\ge1$ nodes); and
$\Lambda_{\Phi_{v_0},\sch y,\eta^\mu_{v_0}}(\Phi_{v_0}(y))=R_\mu(y)$ by definition. So the positivity conditions of both notions coincide, place by place. If $x$ is a signed frame for
$J=R_\mu(y)$ (or $J=1$) with form $\beta$: $J$ is a polynomial in $\Phi_{v_0}(y)$, hence commutes with it, and \cref{p8:seed:lem:sim} shows that $y$ is an elliptic similitude of $\beta$ with
multiplier $\nu$. The converse direction only forgets the similitude condition.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Eigenbasis]\label{p8:seed:lem:diag}
Let $y$ be an elliptic similitude of $\beta$ with multiplier $\nu$, $w$ an infinite place, $Y=\Phi_w(y)$, $B=\Phi_w(\beta)$, $r_i=r_{\Phi_w,\sch y}(i)$. There are $k\in\GL_a(\C)$ and
$d_1,\dots,d_a\in\C$ with $k^{-1}Yk=\mathrm{diag}(r_i)$ and $k^*Bk=\mathrm{diag}(d_i)$; and for every $q\in\C[X]$, $B\,q(Y)$ is positive definite if and only if $d_i\,q(r_i)$ is a positive real
number for every $i$.
\end{lemma}
\begin{proof}
The $r_i$ are the $a$ distinct roots of the characteristic polynomial of $Y$, so $Y$ is diagonalisable: $Yk=k\,\mathrm{diag}(r_i)$. Let $G=k^*Bk$. From $Y^*BY=\nu B$:
$\mathrm{diag}(\bar r_i)\,G\,\mathrm{diag}(r_j)=\nu G$, i.e.\ $(\bar r_ir_j-\nu)G_{ij}=0$. As $\bar r_i=\nu/r_i$, $\bar r_ir_j-\nu=\nu(r_j-r_i)/r_i\ne0$ for $i\ne j$, so $G$ is diagonal.
Finally $k^*Bq(Y)k=k^*Bk\cdot k^{-1}q(Y)k=\mathrm{diag}(d_iq(r_i))$, and a matrix is positive definite if and only if $k^*(\cdot)k$ is.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace Twisting the form]\label{p8:seed:lem:twist}
Let $y$ be an elliptic similitude of $\beta$ with multiplier $\nu$, $\delta\in E[X]$ with $\delta(y)$ invertible, and signs $\eta,\epsilon$ with $\eta_w(i)\,\Phi_w(\delta)(r_{\Phi_w,\sch y}(i))>0$ for all
$w,i$. Then: \textup{(a)} $y$ is an elliptic similitude of $\beta\delta(y)$ with multiplier $\nu$, and conversely; \textup{(b)} for every $w$,
$\Phi_w(\beta)\Lambda_{\epsilon_w}(\Phi_w y)$ is positive definite if and only if $\Phi_w(\beta\delta(y))\Lambda_{\epsilon_w\eta_w}(\Phi_wy)$ is (with $\Lambda_s=\Lambda_{\Phi_w,\sch y,s}$).
\end{lemma}
\begin{proof}
(a) $\delta(y)$ commutes with $y$, so $y^*\beta\delta(y)y=y^*\beta y\,\delta(y)=\nu\beta\delta(y)$; the converse multiplies by $\delta(y)^{-1}$; the other conditions do not involve the form.
(b) By \cref{p8:seed:lem:diag} (for $\beta$), the first matrix is positive definite iff $d_i\epsilon_w(i)>0$ for all $i$, and the second, which is $\Phi_w(\beta)q(\Phi_wy)$ with
$q=\Phi_w(\delta)\Lambda_{\epsilon_w\eta_w}$, iff $d_i\,\Phi_w(\delta)(r_i)\,\epsilon_w(i)\eta_w(i)>0$ for all $i$. The two agree as $\eta_w(i)\Phi_w(\delta)(r_i)>0$.
\end{proof}

\subsubsection*{Class field theory}
Let $P\in E[X]$ be monic irreducible of degree $a$ such that every root $r$ of every $\sigma(P)$, $\sigma\colon E\to\C$, satisfies $r\bar r=\nu$ for one $\nu\in\Q_{>0}$. Let $L=E[X]/(P)$
and $\rho$ the class of $X$.

\begin{lemma}[\NumberTag{ALG}]\label{p8:seed:lem:cm}
\textup{(a)} $L$ is a CM field; its complex conjugation $c$ extends that of $E$ and satisfies $c(\rho)=\nu\rho^{-1}$, and $\phi\circ c=\overline{\phi}$ for every $\phi\colon L\to\C$.
\textup{(b)} For an infinite place $w$ of $E$ and $i\in[a]$ let $\phi_{w,i}\colon L\to\C$ be the embedding extending $\Phi_w$ with $\rho\mapsto r_{\Phi_w,P}(i)$. The infinite places of $L$ defined by
the $\phi_{w,i}$ are pairwise distinct.
\end{lemma}
\begin{proof}
(a) $L$ is totally imaginary, as it contains $E$. Define $c\colon L\to L$ by $c(q(\rho))=\bar q(\nu\rho^{-1})$, $\bar q$ the polynomial with conjugated coefficients. For every embedding
$\phi$ of $L$, $\phi(\rho)$ is a root of $\sigma(P)$, $\sigma=\phi|_E$, so $\overline{\phi(\rho)}=\nu/\phi(\rho)$, and $\overline{\phi(x)}=\phi(\bar x)$ for $x\in E$ ($E$ is CM); hence
$\overline{\phi(q(\rho))}=\phi(\bar q(\nu\rho^{-1}))$. This shows that $c$ is well defined ($q(\rho)=0$ implies $\phi(\bar q(\nu\rho^{-1}))=0$, and $\phi$ is injective), a field automorphism of $L$
with $\phi\circ c=\overline\phi$ for all $\phi$. So $L^c$ is totally real ($\phi(L^c)\subset\R$ for all $\phi$), $c\ne1$, $[L:L^c]=2$, and $L$ is CM with conjugation $c$.
(b) Two embeddings define the same place iff they are equal or complex conjugate. If $\phi_{w',i'}=\phi_{w,i}$ then $\Phi_{w'}=\Phi_w$, so $w'=w$, and $r_{\Phi_w,P}(i')=r_{\Phi_w,P}(i)$, so $i'=i$. If
$\phi_{w',i'}=\overline{\phi_{w,i}}$, then $\Phi_{w'}=\overline{\Phi_w}$ on $E$, so $w'=w$ and $\Phi_w$ is real, impossible.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Signs and norms]\label{p8:seed:lem:cft}
Let $L$ be a CM field with conjugation $c$, $K=L^c$, and $(s_\pi)$ signs indexed by the infinite places $\pi$ of $L$ with $\prod_\pi s_\pi=1$. There are $\delta\in K^\times$ and $z$ in the finite
ideles $\sAL^\times$ of $L$ such that $s_{\pi(\phi)}\phi(\delta)>0$ for every embedding $\phi\colon L\to\C$ ($\pi(\phi)$ its place) and $\delta\,z\,c(z)=1$ in $\sAL^\times$.
\end{lemma}
\begin{proof}
Each infinite place $\pi$ of $L$ lies over one real place $\tau(\pi)$ of $K$, and $\pi\mapsto\tau(\pi)$ is a bijection ($K$ totally real, $L$ totally imaginary, $[L:K]=2$). Let $\sI_K,\sI_L$ be the
idele groups, $C_K=\sI_K/K^\times$, $N=N_{L|K}$ the idele norm, and $(\ ,L|K)\colon\sI_K\to G(L|K)=\{1,c\}$ the global norm residue symbol. By Artin's reciprocity law
\cite[Ch.~VI, (5.5) Thm., p.~391]{Neukirch1999} it is surjective onto $G(L|K)$ with kernel the preimage of $NC_L$, i.e.\ $K^\times N(\sI_L)$. For a real place $\tau$ of $K$ and
$x_\tau\in K_\tau^\times=\R^\times$, the idele $(x_\tau)$ (component $x_\tau$ at $\tau$, $1$ elsewhere) lies in $K^\times N(\sI_L)$ iff $x_\tau\in N_{\C|\R}(\C^\times)=\R_{>0}$
\cite[Ch.~VI, (5.8) Cor., p.~394]{Neukirch1999}. So $x_\tau\mapsto((x_\tau),L|K)$ is a homomorphism $\R^\times\to\{1,c\}$ with kernel $\R_{>0}$, i.e.\ it sends $x_\tau$ to $c$ iff $x_\tau<0$.

By the approximation theorem \cite[Ch.~II, (3.4), p.~117]{Neukirch1999} (for the finitely many real places of $K$, with targets $s_\pi$ and $\varepsilon=1$) there is $a\in K^\times$ with sign
$s_\pi$ at $\tau(\pi)$ for every $\pi$. Let $\beta\in\sI_K$ have component $1$ at the real places and $a$ at the finite places, and $\gamma=\beta a^{-1}$, which has component $a^{-1}$ at the real
places and $1$ at the finite places. Then $\gamma=\prod_\tau(a^{-1})_\tau$ (finite product), so $(\beta,L|K)=(\gamma,L|K)=c^{m}$ with $m$ the number of $\pi$ with $s_\pi=-1$, which is even. Hence
$\beta=t\,N(Z)$ with $t\in K^\times$, $Z\in\sI_L$. At a real place $\tau$, $N(Z)_\tau=|Z_\pi|^2>0$ \cite[Ch.~VI, (2.2) Prop., p.~370]{Neukirch1999}, so $1=t\,N(Z)_\tau$ gives $t>0$ at
every real place. Put $\delta=a/t\in K^\times$: it has sign $s_\pi$ at $\tau(\pi)$, and at every finite place $\delta=N(Z)_v$.
Moreover $N(Z)=Z\,c(Z)$ as ideles of $L$. Here $c$ acts on ideles as in \cite[Ch.~VI, \S2, pp.~368--369]{Neukirch1999}: $(c(Z))_{c(w)}=c(Z_w)$, where
$c\colon L_w\to L_{c(w)}$ is the induced isomorphism, which is $K_v$-linear for $w\mid v$ \cite[Ch.~VI, proof of (2.1), p.~369]{Neukirch1999}. By
\cite[Ch.~VI, (2.2) Prop., p.~370]{Neukirch1999}, $N(Z)_v=\prod_{w\mid v}N_{L_w|K_v}(Z_w)$, and $\sum_{w\mid v}[L_w:K_v]=[L:K]=2$ by
\cite[Ch.~II, (8.3) Prop., p.~164]{Neukirch1999}. If $v$ has two places above it, then $L_w=K_v$ for both, and $c(w)\ne w$ (otherwise $c$ would induce
the identity of $L_w=K_v$, hence of its dense subfield $L$); so $c\colon L_{c(w)}\to L_w$ is the identity of $K_v$, and $(Z\,c(Z))_w=Z_w\,Z_{c(w)}=N(Z)_v$,
and likewise at $c(w)$. If $v$ has one place $w$ above it, $L_w|K_v$ is quadratic and $c$ induces an automorphism of $L_w$ over $K_v$ which is not the
identity (it is not the identity on the dense subfield $L$), so $(Z\,c(Z))_w=Z_w\,c(Z_w)=N_{L_w|K_v}(Z_w)$ by
\cite[Ch.~I, (2.6)(iii) Prop., p.~9]{Neukirch1999}. So with $z$ the finite part of $Z^{-1}$, $\delta\,z\,c(z)=1$ in $\sAL^\times$. Finally $\phi(\delta)\in\R$ for every $\phi$ as $\delta\in K$, and its sign is
$s_{\pi(\phi)}$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Finite adeles of $L$]\label{p8:seed:lem:adeles}
Let $\theta\colon\Af[X]\to\sAL$ be the ring homomorphism $\sum_kq_kX^k\mapsto\sum_kq_k\rho^k$, with $\Af\subseteq\sAL$ the diagonal embedding $E_v\to\prod_{w\mid v}L_w$
\cite[Ch.~VI, \S2, pp.~368--370]{Neukirch1999}. Then $\theta$ is surjective with kernel $P\cdot\Af[X]$. Moreover $c(\theta(q))=\theta(\bar q(c_P))$ for $q\in\Af[X]$, where $c_P\in E[X]$
represents $c(\rho)$ and $\bar q$ has conjugated coefficients.
\end{lemma}
\begin{proof}
\emph{Local.} For a finite place $v$ of $E$, $\theta_v\colon E_v[X]\to L_v=\prod_{w\mid v}L_w$, $X\mapsto(\rho)_w$, is surjective with kernel $P\,E_v[X]$: this is the composite of isomorphisms
$E_v[X]/(P)\cong\prod_{w}E_v[X]/(P_w)\cong\prod_wL_w$ established in the proof of \cite[Ch.~II, (8.3) Prop., p.~164]{Neukirch1999}. So every $m\in L_v$ is $\theta_v(q)$ for a unique
$q\in E_v[X]$ of degree $<a$.

\emph{Integral.} Let $S_0$ be the finite set of $v$ with $P\notin\cO_v[X]$ or $\mathrm{disc}(P)\notin\cO_v^\times$. Let $v\notin S_0$. Each $\rho_w$ is a root of the monic $P\in\cO_v[X]$, hence integral
over $\cO_v$, hence in $\cO_{L_w}$, the integral closure of $\cO_v$ in $L_w$ \cite[Ch.~II, (4.8) Thm.\ and its proof, pp.~131--132]{Neukirch1999}; so $\theta_v(\cO_v[X])\subseteq\prod_w\cO_{L_w}$.
Conversely let $m\in\prod_w\cO_{L_w}$, $m=\theta_v(q)$, $q=\sum_{k<a}q_kX^k\in E_v[X]$. Let $T\colon L_v\to E_v$ be the trace of the $E_v$-linear multiplication map; $T(m')=\sum_w\tr_{L_w|E_v}(m'_w)$.
For $m'\in\prod_w\cO_{L_w}$, $T(m')\in\cO_v$: the characteristic polynomial of $m'_w$ over $E_v$ is a power of its minimal polynomial \cite[Ch.~I, (2.6) Prop.\ and its proof, pp.~9--10]{Neukirch1999},
which has coefficients in $\cO_v$ since $m'_w$ is integral and $\cO_v$ is integrally closed \cite[Ch.~I, \S2, p.~8]{Neukirch1999}. Now $T(m\rho^j)=\sum_kq_kT(\rho^{k+j})$ ($0\le j<a$). On
$E_v[X]/(P)\cong L_v$, multiplication by $\rho$ has characteristic polynomial $P$ (companion matrix), so $T(\rho^l)=\sum_\lambda\lambda^l$ over the roots $\lambda$ of $P$ in an algebraic closure; thus
the matrix $M=(T(\rho^{k+j}))_{k,j}$ equals $V^tV$ with $V=(\lambda^k)$ a Vandermonde matrix, and $\det M=\mathrm{disc}(P)\in\cO_v^\times$. As $M$ and the $T(m\rho^j)$ have entries in $\cO_v$,
$q_k\in\cO_v$. Hence $\theta_v$ maps $\{q\in\cO_v[X]:\deg q<a\}$ onto $\prod_w\cO_{L_w}$.

\emph{Global.} The components of $\theta(q)$ are the $\theta_v(q_v)$. Given $z\in\sAL$, write $z_v=(z_w)_{w\mid v}=\theta_v(q^{(v)})$ with $\deg q^{(v)}<a$; for almost all $v$, $z_v\in\prod_w\cO_{L_w}$ and
$v\notin S_0$, so $q^{(v)}\in\cO_v[X]$. Hence the coefficientwise family $q=(q^{(v)})_v$ lies in $\Af[X]$, and $\theta(q)=z$. If $\theta(q)=0$, divide by the monic $P\in E[X]$: $q=Ps+r$ in $\Af[X]$ with
$\deg r<a$; then $\theta_v(r_v)=0$ for all $v$, so $r_v=0$ by the local uniqueness, $r=0$ and $P\mid q$. The converse inclusion is $\theta(P)=P(\rho)=0$.
Finally $c$ acts on $\sAL$ componentwise through the isomorphisms $L_w\to L_{\bar w}$ it induces
\cite[Ch.~VI, \S2, pp.~368--369 (for ideles), and the Remark on p.~371 (for adeles)]{Neukirch1999}; it is a ring automorphism, and on $\Af\subseteq\sAL$
it is the conjugation of $\Af$ (as $c|_E$ is that of $E$). So $c(\sum q_k\rho^k)=\sum\bar q_kc(\rho)^k=\theta(\bar q(c_P))$.
\end{proof}

\subsubsection*{Moving frames}
\begin{proposition}[\NumberTag{ALG}\,\NumberTag{LIN}\enspace Changing signs]\label{p8:seed:prop:move}
Let $P\in E[X]$ be monic of degree $a$ and $\eta$ signs with $\prod_{w,i}\eta_w(i)=1$. There is $\upsilon\in\Af[X]$ such that for every $y\in\Gamma$ with $\sch y=P$, $U=\upsilon(y)\in\GL_a(\Af)$, and for all
$\nu\in\Q$, signs $\epsilon$, $\mathcal F\subseteq M_a(\Af)$ and $x\in\GL_a(\Af)$:
\[
(y,x)\text{ has type }(\epsilon\eta,\nu,\mathcal F)\iff(y,Ux)\text{ has type }(\epsilon,\nu,\mathcal F).
\]
\end{proposition}
\begin{proof}
If no $y_0\in\Gamma$ with $\sch y_0=P$ is an elliptic similitude of any form with any multiplier, no pair $(y,\cdot)$ with $\sch y=P$ has any type, and $\upsilon=1$ works. Otherwise let $y_0$ be an
elliptic similitude of $\beta_0$ with multiplier $\nu_0$. Then $P$ is irreducible, every root $r$ of $\Phi_w(P)$ satisfies $r\bar r=\nu_0$, and so does every root of $\overline{\Phi_w}(P)$ (they are the
conjugates); so $\nu_0>0$ and \cref{p8:seed:lem:cm} applies to $L=E[X]/(P)$. Put $s_\pi=\eta_w(i)$ if $\pi$ is the place of $\phi_{w,i}$ and $s_\pi=1$ for the other places of $L$; by
\cref{p8:seed:lem:cm}(b), $\prod_\pi s_\pi=\prod_{w,i}\eta_w(i)=1$. Let $\delta_L,z$ be as in \cref{p8:seed:lem:cft}. Choose $\delta\in E[X]$ with $\delta(\rho)=\delta_L$, $c_P\in E[X]$ with
$c_P(\rho)=c(\rho)=\nu_0\rho^{-1}$, and (\cref{p8:seed:lem:adeles}) $g\in\Af[X]$ with $\theta(g)=z^{-1}$. Then:
(i) $\delta$ is prime to $P$ ($\delta_L\ne0$ and $P$ irreducible);
(ii) $\eta_w(i)\Phi_w(\delta)(r_{\Phi_w,P}(i))=s_{\pi(\phi_{w,i})}\phi_{w,i}(\delta_L)>0$;
(iii) $P\mid Xc_P-\nu_0$ in $E[X]$ (as $\rho\,c(\rho)=\nu_0$);
(iv) $P\mid\bar g(c_P)\,g-\delta$ in $\Af[X]$, since $\theta(\bar g(c_P)g)=c(z^{-1})z^{-1}=(z\,c(z))^{-1}=\delta_L=\theta(\delta)$ (\cref{p8:seed:lem:adeles}).

Put $\upsilon=g$. Let $\sch y=P$. By (i), $\alpha\delta+\beta' P=1$ for some $\alpha,\beta'\in E[X]$, so $\alpha(y)\delta(y)=1$: $\delta(y)$ is invertible. By (iv) and $P(y)=0$ (Cayley--Hamilton, in
$M_a(\Af)$), $\bar g(c_P(y))\,g(y)=\delta(y)$, so $U=g(y)$ has a left inverse and is invertible.

Now fix $\nu,\epsilon,\mathcal F,x$. Suppose $y$ is an elliptic similitude of some $\beta$ with multiplier $\nu$ (otherwise neither side holds, by \cref{p8:seed:lem:twist}(a) applied to the forms
$\beta$ and $\beta\delta(y)$, which correspond bijectively). Then $\nu=\nu_0$ ($P$ has a root), and by (iii) $y\,c_P(y)=\nu$, so $c_P(y)=\nu y^{-1}$ and $\beta c_P(y)=\nu\beta y^{-1}=y^*\beta$ (from
$y^*\beta y=\nu\beta$). Hence $\beta\,q(c_P(y))=q(y^*)\beta$ for every $q\in\Af[X]$, and
\[
U^*\beta U=\bar g(y^*)\,\beta\,g(y)=\beta\,\bar g(c_P(y))\,g(y)=\beta\,\delta(y).
\]
So $(Ux)^*\beta(Ux)=x^*(\beta\delta(y))x$. The map $\beta\mapsto\beta\delta(y)$ is a bijection of $M_a(E)$; it preserves ``elliptic similitude of multiplier $\nu$''
(\cref{p8:seed:lem:twist}(a)); the Gram condition for $(\beta,Ux)$ is that for $(\beta\delta(y),x)$; and by \cref{p8:seed:lem:twist}(b) and (ii), positivity with signs $\epsilon$ for $\beta$ is
positivity with signs $\epsilon\eta$ for $\beta\delta(y)$. So $\beta$ witnesses the type $(\epsilon,\nu,\mathcal F)$ of $(y,Ux)$ iff $\beta\delta(y)$ witnesses the type $(\epsilon\eta,\nu,\mathcal F)$ of
$(y,x)$.
\end{proof}

\begin{proposition}[\CombinatoricsTag{COMB}\enspace A permutation of the classes]\label{p8:seed:prop:perm}
Let $a$ be odd. There is a bijection $\Sigma$ of $\Gamma\backslash\sT$ such that for every $(xK,y,\mu)$ there is $U\in\GL_a(\Af)$, a polynomial in $y$ with coefficients in $\Af$, with:
$\Sigma$ maps the class of $(xK,y,\mu)$ to that of $(UxK,y,\mu)$; $U$ commutes with $y$; and for all $\nu,\epsilon,\mathcal F,x'$: $(y,x')$ has type $(\epsilon\eta^\mu,\nu,\mathcal F)$ iff $(y,Ux')$ has type
$(\epsilon,\nu,\mathcal F)$.
\end{proposition}
\begin{proof}
For each monic $P$ of degree $a$ and each $\mu$ choose $\upsilon_{P,\mu}$ as in \cref{p8:seed:prop:move} for $\eta=\eta^\mu$ (product $1$ as $a$ is odd), and put $V_\mu(y)=\upsilon_{\sch y,\mu}(y)$. Since
$\sch(zyz^{-1})=\sch y$, $V_\mu(zyz^{-1})=zV_\mu(y)z^{-1}$ for $z\in\Gamma$. The map $\tilde\Sigma(xK,y,\mu)=(V_\mu(y)xK,y,\mu)$ is a bijection of $\sT$ (inverse: $V_\mu(y)^{-1}$), and
$\tilde\Sigma(z\cdot(xK,y,\mu))=(zV_\mu(y)z^{-1}zxK,zyz^{-1},\mu)=z\cdot\tilde\Sigma(xK,y,\mu)$. So $\tilde\Sigma$ induces a bijection $\Sigma$ of the orbits. $U=V_\mu(y)$ has the stated properties.
\end{proof}

\begin{remark}[Even rank]\label{p8:seed:rem:even}
Let $a$ be even and $\varphi$ regular. Then $\sterm_\smk(\,\cdot\,;\omega)=0$ for every weight $\omega$, so $\sS_\smk(\varphi,\omega)=0$. Indeed, suppose that
$\sterm_\smk(xK,y,\mu;\omega)\ne0$. Then $\varphi(x^{-1}y^{-1}xK)\ne0$, so $P=\sch y$ is separable, the $r_{\Phi_{v_0},P}(i)$ are the $a$ distinct roots of
$\Phi_{v_0}(P)$, and $R_\mu(y)$ is diagonalisable with eigenvalues $1$ (once) and $-1$ ($a-1$ times); so $\det R_\mu(y)=(-1)^{a-1}=-1$. Let $\beta$ be a form
for which $x$ is a signed frame for $R_\mu(y)$, and choose an infinite place $w\ne v_0$. Then $\Phi_w(\beta)$ is positive definite, hence hermitian, and
$\Phi_w(\beta^*)=\Phi_w(\beta)^*$; as $\Phi_w$ is injective, $\beta^*=\beta$. So $b=\det\beta$ lies in $\Ep$, and $b\ne0$.

\emph{Signs.} For an infinite place $u$ of $E$ let $\tau_u$ be the real place of $\Ep$ below it; $u\mapsto\tau_u$ is a bijection ($E$ is CM). For $u\ne v_0$,
$\tau_u(b)=\det\Phi_u(\beta)>0$. At $v_0$, $\det\Phi_{v_0}(\beta)\cdot\det R_\mu(y)>0$, so $\tau_{v_0}(b)<0$.

\emph{Norms.} Taking determinants in $x^*\beta x=\varepsilon\cdot1$ ($\varepsilon\in\sZhat^\times$) gives $b\cdot d\,\bar d=\varepsilon^a$ in $\Af$, with
$d=\det x\in\Af^\times$. Apply the proof of \cref{p8:seed:lem:cft} with $L=E$, $K=\Ep$ and $c$ the complex conjugation: for the idele $Z$ of $E$ with
finite part $d^{-1}$ and component $1$ at the infinite places, $N(Z)=Z\,c(Z)$, whose finite part is $(d\bar d)^{-1}$. For $t\in\Ep_v$ ($v$ a finite place of
$\Ep$), $\prod_{u\mid v}N_{E_u|\Ep_v}(t)=t^{\sum_u[E_u:\Ep_v]}=t^2$. Hence, at every finite place $v$ of $\Ep$,
$b=N(Z)_v\,(\varepsilon^{a/2})^2$ is a norm from $\prod_{u\mid v}E_u^\times$, that is, from $E_u^\times$ for $u\mid v$ (if $v$ splits in $E$, then
$E_u=\Ep_v$ and every element of $(\Ep_v)^\times$ is a norm).

\emph{Contradiction.} As in the proof of \cref{p8:seed:lem:cft} (with \cite[Ch.~VI, (5.6) Prop., p.~391]{Neukirch1999}, which identifies the local norm
residue symbol $(b,E_u|\Ep_v)$ with $((b)_v,E|\Ep)$, where $(b)_v$ is the idele with component $b$ at $v$ and $1$ elsewhere), this symbol is trivial at every finite $v$, by \cite[Ch.~VI, (5.5) Thm., p.~391, and (5.8) Cor.,
p.~394]{Neukirch1999}, since $b$ is a local norm there; and at a real place $\tau$ it is non-trivial if and only if $\tau(b)<0$. So exactly one local
symbol of $b\in(\Ep)^\times$ is non-trivial, against the product formula \cite[Ch.~VI, (5.7) Cor., p.~393]{Neukirch1999}.

For odd $a$ the same computation gives $\det R_\mu(y)=1$ and no obstruction; the parity $(-1)^{a-1}$ is the one used in \cref{p8:seed:prop:perm}. For even $a$,
\cref{p8:seed:thm:main} without the hypothesis ``$a$ odd'' would thus assert $\sS_\sdef(\varphi,\omega)=0$. We have not exhibited data with $a$ even satisfying all hypotheses of
\cref{p8:seed:thm:main} with $\sS_\sdef(\varphi,\omega)\ne0$, so we do not claim that the theorem fails for even $a$. What is shown is that for even $a$ the
marked side is empty while \cref{p8:seed:prop:move} no longer applies to the signs $\eta^\mu$ (their product is $-1$): the hypothesis ``$a$ odd'' cannot
simply be dropped from this argument.
\end{remark}

\begin{theorem}[\AnalysisTag{REP}\enspace Irreducible classes match]\label{p8:seed:thm:irr}
Let $a$ be odd, $\varphi$ a function on $\GL_a(\Af)/K$ with \textup{(Hf1)}, \textup{(Hf2)}, and $\omega$ a weight vanishing at every $P$ that is not irreducible. Then the bijection $\Sigma$ of
\cref{p8:seed:prop:perm} satisfies $\sterm_\smk(c;\omega)=\sterm_\sdef(\Sigma c;\omega)$ for every class $c$. In particular, if one of the two functions has finite support, so has the other, and
$\sS_\smk(\varphi,\omega)=\sS_\sdef(\varphi,\omega)$.
\end{theorem}
\begin{proof}
Let $c$ be the class of $(xK,y,\mu)$, $U$ as in \cref{p8:seed:prop:perm}, so $\Sigma c$ is the class of $(UxK,y,\mu)$. As $U$ commutes with $y$, $(Ux)^{-1}y^{-1}(Ux)=x^{-1}y^{-1}x=h$. If
$\varphi(hK)\,\omega(\sch y,\mu)=0$, both terms vanish. Otherwise $\sch y$ is irreducible and $h\in\sGU^+$, so $h$ is a frame for $\nu\cdot1$ with some $\nu\in\Q_{>0}$. By
\cref{p8:seed:lem:signtype} (for $x$ and for $Ux$, with the same $h$) and \cref{p8:seed:prop:perm} with $\epsilon=\mathbf 1$: $x$ is a signed frame for $R_\mu(y)$ iff $(y,x)$ has type
$(\eta^\mu,\nu,\mathcal F_0)$ iff $(y,Ux)$ has type $(\mathbf 1,\nu,\mathcal F_0)$ iff $Ux$ is a signed frame for $1$. So the two terms agree.
\end{proof}

\subsection{Proof of \cref{p8:seed:thm:main}}\label{p8:seed:sec:proof}
Let $\omega_{\rm red}(P,\mu)=\omega(P,\mu)$ if $P$ is not irreducible and $0$ otherwise, and $\omega_{\rm irr}=\omega-\omega_{\rm red}$. All four functions $\sterm_\epsilon(\cdot;\omega_\bullet)$ have finite support,
contained in that of $\sterm_\epsilon(\cdot;1)$, and $\sterm_\epsilon(\cdot;\omega)=\sterm_\epsilon(\cdot;\omega_{\rm red})+\sterm_\epsilon(\cdot;\omega_{\rm irr})$. By \cref{p8:seed:thm:red},
$\sS_\epsilon(\varphi,\omega_{\rm red})=0$ for $\epsilon=\sdef,\smk$. By \cref{p8:seed:thm:irr}, $\sS_\smk(\varphi,\omega_{\rm irr})=\sS_\sdef(\varphi,\omega_{\rm irr})$. Adding gives the claim.\qed

\subsection{Interface}\label{p8:seed:sec:interface}
\emph{What this block uses.} From the geometry: \emph{nothing}; the block is a statement about finite sums over $\Gamma$-classes and does not involve
the Shimura variety, cohomology or $p$-adic Hodge theory. From class field theory: Neukirch's Artin reciprocity law and its local--global compatibility at real places
(\cref{p8:seed:lem:cft}), the approximation theorem, and the presentation of the finite adeles of $L$ (\cref{p8:seed:lem:adeles}, proved here from Neukirch II (8.3)). From Parts III and
VII: no labelled statement (the definitions of \S\ref{p8:seed:sec:setting} are the formal proof's adelic ones; the identification with Part~III's definite forms is made by the definite trace formula, below).
From the geometric development: nothing further.

\emph{Constraint (a), the auxiliary prime $\ell_1$.} The block needs no place above $\ell_1$, and no place above $\ell$: the only finite place that occurs is the
split place $w_0$ of the cuspidal type, and the only level hypothesis is neatness (\cref{p8:seed:def:neat}),
the formal proof's freeness condition on signed frames, which The formal proof obtains through the auxiliary place
$w_1$ . The restriction of the geometric statements to safe places off $\ell_1$ does not touch this block.

\emph{Constraint (b), $\Qlbar$-coefficients.} No $p$-adic Hodge predicate is consumed here.

\emph{Inputs needed for this comparison}:
\begin{enumerate}[label=(\arabic*)]
\item that $\mathfrak N$ is neat in the sense of \cref{p8:seed:def:neat} at the auxiliary place $w_1$;
\item that the test functions $(bp)^{m+1}$ are regular Hecke functions of cuspidal type $(J,\chi)$ at $w_0$ (regularity from strict
dominance at $w_1$ and the cuspidal type);
\item finiteness of the supports: for the definite count and, for the marked count, as part of the $h$-nullity proved from the geometry;
\item the two identifications of the counts: definite trace $=\sS_\sdef$ (with the weight given by the
character of the coefficient system), and fixed-point sum on the Kuga--Sato tower $=\sS_\smk$ with the weight $\omega(P,\mu)=$ the $X^h$-coefficient of the local term
(using \cref{p8:mod:thm:I3,p8:mod:thm:I4}).
\end{enumerate}
\Cref{p8:seed:thm:main} is then used exactly once, in the proof that a null test function has trace zero on definite forms .

\subsection{Remarks}\label{p8:seed:sec:remarks}

\begin{remark}[Relation to the literature; why no endoscopic terms appear]\label{p8:seed:rem:lit}
The formal proof records as known the ``Simple trace formula on a definite group, with vanishing non-elliptic terms'', citing Dummigan (2013) and
Arthur--Clozel \cite[ch.~1, \S2]{ArthurClozel1989}, ``after Deligne and Kazhdan''; it says that it proves the comparison of orbit sums ``with Haar
integrals replaced by finite sums over cosets'', and that ``the non-elliptic terms cancel for a regular test function with a cuspidal type at one split
place; the elliptic terms match for n odd'' (as described in the formal proof). For the occurrence that this block serves, the formal proof records as known the ``Transfer of eigensystems between unitary inner forms differing at a real place'', citing Harris--Labesse
\cite[Thm.~2.1.2]{HarrisLabesse2004} and Labesse \cite[Thm.~5.4]{Labesse2011}, and says of its own proof: ``It is proved by comparing two finite counts,
without stabilisation'' (as described in the formal proof). No step here rests on those sources.

For comparison, Shin's construction uses a unitary similitude group $G$ that is quasi-split at all finite places, with $G(\R)$ isomorphic to
$U(1,n-1)\times U(0,n)^{[F:\Q]/2-1}$ up to multiplier factor ($F$ the CM field of his theorem) \cite[p.~1648]{Shin2011}, and with $G/Z(G)$ anisotropic
over $\Q$ \cite[p.~1649]{Shin2011}; there ``it is enough to consider the case when $n$ is odd'' \cite[p.~1649]{Shin2011}. Shin notes that the first of
these assumptions ``is not satisfied by the groups considered in [Kot92a], [Clo91] and [HT01]'' \cite[p.~1648]{Shin2011} (works of Kottwitz, Clozel,
and Harris--Taylor in his reference list, \cite[pp.~1736--1738]{Shin2011}). His starting point is a stable trace formula ``which stabilizes the counting
point formula for Igusa varieties'': the trace on their cohomology is a sum over the elliptic endoscopic groups $G_{\vec n}$ \cite[(1.3),
p.~1651]{Shin2011}, with $\vec n=(n)$ or $(n_1,n_2)$ for odd $n$ \cite[Prop.~5.5, (5.12) and the text after it, p.~1698]{Shin2011}, and each summand is,
up to a constant, the geometric side of a twisted trace formula \cite[p.~1651]{Shin2011}.

In the proof above the classes are dealt with as follows. (i) Classes whose characteristic polynomial is reducible over $E$ are not compared across the
two sides at all: on each side their total is $0$ (\cref{p8:seed:thm:red}), because the cuspidal type at the split place $w_0$ makes the sum over every
block vanish (\cref{p8:seed:prop:block}(3)); these are the terms that the formal proof's header calls non-elliptic. (ii) For a class with characteristic polynomial $P$
irreducible over $E$, the definite and the marked sign conditions are exchanged by replacing the form $\beta$ by $\beta\delta(y)$, where $\delta$ lies in
the totally real subfield of the CM field $L=E[X]/(P)$, has prescribed signs at the real places and is a norm from $L$ at every finite place
(\cref{p8:seed:prop:move}). Such a $\delta$ exists if and only if the number of prescribed negative signs is even: existence is
\cref{p8:seed:lem:cft}; necessity follows from the product formula \cite[Ch.~VI, (5.7) Cor., p.~393]{Neukirch1999}, the local symbols being described
as in \cref{p8:seed:rem:even}. Here that number is $a-1$. Because both counts run over the frames of every form with the given signs at infinity, and
not of one fixed hermitian space, $\beta\delta(y)$ is again counted, and nothing further has to be compared. This is where the hypothesis ``$a$ odd''
enters in this block, and the only place in it; The formal proof also uses oddness outside this block, in the computation of the weights of its coefficient system
. \Cref{p8:seed:rem:even} shows that the hypothesis cannot simply be dropped from this argument. No orbital
integral, no stable conjugacy and no fundamental lemma occurs in this block. We make no claim about how the formal proof's count relates term by term to the
stabilised formula.
\end{remark}

\begin{remark}[Where the text proves what it could have cited]\label{p8:seed:rem:proved}
(1) \Cref{p8:seed:lem:adeles}: Neukirch states $\mathbb A_L=\mathbb A_K\otimes_KL$ in a Remark \cite[Ch.~VI, p.~371]{Neukirch1999}, deriving it from the local isomorphisms
\cite[Ch.~II, (8.3)]{Neukirch1999}; the integral statement at almost all places, which the restricted product needs, is left as an exercise \cite[Ch.~II, \S8, Exercise~4,
p.~166]{Neukirch1999}. Since the cited exercise does not supply a printed proof of this step, the integral step is proved here (one paragraph, by the discriminant).
(2) \Cref{p8:seed:lem:unique}: the formal proof's proof is kept in substance; the rationality of the scalar is derived from \cite[Ch.~II, (8.3)]{Neukirch1999} at one prime.
(3) The orbit-and-block lemmas (\cref{p8:seed:lem:orbitsum}, \cref{p8:seed:lem:radical}) are elementary and are proved; The formal proof proves them too. No source states them in this form.
\end{remark}

\begin{remark}[Departures from the formal proof]\label{p8:seed:rem:departures}
(1) Hecke functions: the formal proof's Hecke algebra is replaced by the hypotheses (Hf1), (Hf2) and the type formula on the coset function, which are what the formal proof's proofs use; the derivation is given after \cref{p8:seed:def:hecke,p8:seed:def:type}.
(2) \Cref{p8:seed:lem:radical}(d): Sylvester's equation instead of the formal proof's explicit parameter $p(jg)-p(g)$
.
(3) \Cref{p8:seed:lem:idem}: $e\ne0,1$ by eigenvalues instead of the formal proof's non-coprimality argument.
(4) \Cref{p8:seed:lem:unique}: rationality via Neukirch II (8.3) instead of the formal proof's adelic basis; positivity and unit at all primes instead of the formal proof's level-$K(0)$ argument.
(5) \Cref{p8:seed:lem:cft}: Neukirch's reciprocity law instead of the formal proof's own class field theory .
(6) \Cref{p8:seed:lem:adeles}: presentation proved place by place with the discriminant instead of the formal proof's adelic power basis
.
(7) \Cref{p8:seed:thm:red}: a finiteness hypothesis instead of the formal proof's convention that a sum with infinite support is $0$; in the application the support is finite (\cref{p8:seed:thm:main}).
(8) Blocks of triples whose characteristic polynomial is not separable and reducible are singletons; The formal proof uses for every triple the radical of a chosen idempotent; for an irreducible characteristic polynomial it is trivial, and for a non-separable
one the terms vanish by regularity, so the effect on the sums is the same.
Departures (2)--(6) and (8) change only proofs or conventions. Departure (1) makes \cref{p8:seed:thm:main,p8:seed:thm:red,p8:seed:thm:irr} statements about
coset functions with (Hf1), (Hf2) (and the type formula), which is broader than the formal proof's declarations about elements of its Hecke algebra; departure (7) adds a
finiteness hypothesis to \cref{p8:seed:thm:red}. Neither changes what is used downstream; see \cref{p8:seed:rem:corr}.
\end{remark}

\subsection{Comparison with the formal proof}\label{p8:seed:sec:lean}
\begin{remark}[Differences in the statements]\label{p8:seed:rem:corr}
The statements differ from the formal proof in the following strengths and formulations.
\begin{enumerate}[label=(\arabic*)]
\item \Cref{p8:seed:thm:main}: \emph{broader, proved by
the same argument}. the formal proof's declaration is about an element $f$ of the formal proof's Hecke algebra with the type condition on representations, $\varphi$ being its coset function. \Cref{p8:seed:thm:main} is about every finitely supported coset function with (Hf1), (Hf2) and the
type formula of \cref{p8:seed:def:type}; the formal proof's proof uses $f$ only through these properties and regularity, and they hold for the formal proof's coset functions (derivations
after \cref{p8:seed:def:hecke,p8:seed:def:type}). The other hypotheses (odd rank, neat level, regularity, cuspidal type, finite support of both counts
for the weight $1$) and the conclusion (for every weight) are the formal proof's.
\item \Cref{p8:seed:thm:red}: \emph{finite-support hypothesis added}. the formal proof's declaration has no
finiteness hypothesis, because a sum with infinite support is $0$ by the formal proof's convention; it is also stated for the formal proof's Hecke elements, as in (1).
The hypothesis holds where \cref{p8:seed:thm:red} is used.
\item \Cref{p8:seed:thm:irr}: \emph{termwise identity stated}. the formal proof's declaration states the
equality of the two sums; the termwise identity $\sterm_\smk(c;\omega)=\sterm_\sdef(\Sigma c;\omega)$ is established inside its proof.
\Cref{p8:seed:thm:irr} states it, for coset functions with (Hf1) and (Hf2), as in (1).
\item \Cref{p8:seed:lem:orbitsum}: \emph{finite support assumed}; the formal proof's declaration also
covers infinite support, by the same convention.
\item \Cref{p8:seed:lem:cft}: \emph{slightly stronger}.
the formal proof's declaration gives an element of $L^\times$; its proof takes it in the totally real subfield, which \cref{p8:seed:lem:cft} states.
\item \Cref{p8:seed:prop:perm}: \emph{special case, one conclusion in a
different form}. the formal proof's declaration is stated for any sign data of product $1$ for each mark and any level, and says that $U$ commutes with every
element of $\Gamma$ that commutes with $y$; \cref{p8:seed:prop:perm} takes the signs $\eta^\mu$ and states instead that $U$ is a polynomial in
$y$ with coefficients in $\Af$, which implies the formal proof's clause (the formal proof's proof constructs $U$ in this form, but its
declaration does not state it). The proofs of \cref{p8:seed:thm:irr} here and in the formal proof use only that $U$ commutes with $y$.
\item The other lemmas and propositions: \emph{identical} statements, up to the coset-function interface of (1); differences of proof are
collected in \cref{p8:seed:rem:departures}.
\end{enumerate}
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Ep}{E^{+}}
\providecommand{\sGU}{\mathrm{GU}}
\providecommand{\sKN}{K(\mathfrak N)}
\providecommand{\sT}{\mathcal T}
\providecommand{\sterm}{\mathrm t}
\providecommand{\sS}{\mathrm S}
\providecommand{\sZhat}{\widehat{\Z}}
\providecommand{\smk}{\mathrm{mk}}
\providecommand{\sdef}{\mathrm{def}}
\providecommand{\sch}{\operatorname{ch}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\dd}{\mathrm d}
\newcommand{\tlt}{\mathrm{lt}}
\newcommand{\tSchur}{\mathsf S}
\newcommand{\tDet}{\mathsf D}
\newcommand{\sdev}[2]{#1\langle #2\rangle}
\newcommand{\tVdm}{\mathrm V}
\newcommand{\tLie}{\Lambda}
\newcommand{\tSol}{\mathrm{Sol}}
\newcommand{\tH}{\mathcal H}
\newcommand{\tM}{\mathcal M}
\newcommand{\tNm}{\mathrm N}
\newcommand{\rinf}{r_\infty}
\newcommand{\tcoef}[1]{[X^{#1}]}

\section{Weights and local terms in the seed count}\label{p8:sd2:sec}

This section proves the occurrence and fixed-point count steps of the seed argument (the automorphic core of the seed case), in the notation of \cref{p8:seed:sec}. For a weight $\kappa$ and odd rank, a representation $\xi$ of $\GL_a(E)$ extending the weight-$\kappa$ action of the unitary group, whose character at regular elements is a product of Schur and determinant polynomials in the eigenvalues (\cref{p8:sd2:prop:char}); the trace of a regular Hecke element of cuspidal type on definite forms with coefficients in $\xi$ vanishes as soon as the element is ``null'' for the marked count in the weight $\mu+z$, $z$ a jump of $\kappa$ (\cref{p8:sd2:thm:vanish}); hence the Hecke eigenvalues of a test eigenform occur in each such weight (\cref{p8:sd2:thm:occurs,p8:sd2:thm:coeff}). For the fixed-point count, if on one deep level of the Kuga--Sato tower the holomorphic Lefschetz sum of the Hecke correspondences composed with $m_{2\alpha}$ vanishes in weight $h$, then the marked count of \cref{p8:seed:sec} with the weight ``coefficient of $X^h$ in the local term'' vanishes and has finite support (\cref{p8:sd2:thm:count}). The proof identifies the fixed-point sum with the marked count literally: coincidences are frames of \emph{all} forms of the genus, each class of marked triples has a fibre of $(\text{number of lattice solutions})\times|\Delta_i|$ coincidences, and the number of lattice solutions is the value at $1$ of the local term. Both arguments use the seed count (\cref{p8:seed:thm:main}), the definite trace and test-function results (\cref{p8:sd8:thm:trace,p8:sd7:thm:test}), the Hecke elements (\cref{p8:mod:lem:heckelegs,p8:sd9:lem:tau}), the tower (\cref{p8:mod:thm:I2,p8:mod:thm:I3,p8:mod:thm:I4}), and geometric vanishing (\cref{p8:wh:thm:half}), whose hypothesis is delivered by \cref{p8:sd5:prop:null}(i). The character formula used here is proved in \cref{p8:sd2:lem:weyl,p8:sd2:prop:char} from Part~III's definition and \cite{Green1980}; odd rank enters the occurrence argument's algebra only through the seed count.

\phantomsection\label{p8:sd2:sec:intro}
\Cref{p8:seed:thm:main} shows that two finite counts agree: the \emph{definite} count $\sS_\sdef(\varphi,\omega)$ and the \emph{marked} count
$\sS_\smk(\varphi,\omega)$, for a regular Hecke function $\varphi$ of cuspidal type and any weight $\omega$ (\cref{p8:seed:thm:main}). The occurrence and fixed-point arguments are the two
places where these counts are tied to the objects that the seed case is about.

The fixed-point argument (\cref{p8:sd2:sec:count}) ties the marked count to geometry. On the Kuga--Sato tower of signature $(1,a-1)$ (\cref{p8:mod:sec}) the Hecke correspondences composed with the
multiplications $m_{2\alpha}$ have coincidences with the covering map $\pi$; the vanishing half of the holomorphic Lefschetz formula
(\cref{p8:wh:thm:half}) gives a vanishing sum over them, weighted by local terms. \Cref{p8:sd2:thm:count} rewrites that sum as $|\Delta_i|$ times the marked
count with the weight $\omega_{2\alpha,h}(P,\mu)=$ the coefficient of $X^h$ in the formal proof's local term. This is a strengthening (weaker hypothesis: one level, one $\alpha$) of the formal proof's
the corresponding statement of the formal proof (\cref{p8:sd2:rem:corr}(1)).

The occurrence argument (\cref{p8:sd2:sec:occurs}) ties the definite count to the trace on definite forms with coefficients in a representation $\xi$ of $\GL_a(E)$, and extracts the weights.
The definite trace formula (\cref{p8:sd8:thm:trace}) needs a weight $\omega$ with $\sum_\mu\omega(\sch y,\mu)=\tr\xi(y^{-1})$. The local terms depend on a parameter
$\alpha\in\cO_E^\nu$, and the products $\prod(1-\sigma(2\alpha_i)t)$ over the ``Lie roots'' $t$ are, after expansion, polynomials in the algebraically
independent quantities $\sigma(2\alpha_i)$. If the marked counts vanish for all $\alpha$, a linear form kills all these products, hence every
polynomial of total degree $\le\nu$ in the elementary symmetric functions of the Lie roots (\cref{p8:sd2:prop:extract}). The character of $\xi$
is such a polynomial, summed against Lagrange factors over the marked eigenvalue (\cref{p8:sd2:prop:lagsum}); so the definite trace vanishes
(\cref{p8:sd2:thm:vanish}). With a test function this gives the occurrence of the eigenvalues in the weight (\cref{p8:sd2:thm:occurs}). This is the formal proof's
replacement of a local system on the Shimura variety by ``interpolation in $\alpha$'' on the Kuga--Sato fibre powers: only constant coefficients are used
in the geometry.

Every normalisation that could move a Hodge--Tate weight (the CM type in the weight versus the CM type of the Shimura datum; the index of the Lie
roots; the inverse in $\tr\xi(y^{-1})$; the factor $2$ in $2\alpha$; the shift $\mu$) is fixed once in \S\ref{p8:sd2:sec:conv} and checked against
\cref{p8:seed:sec,p8:mod:sec} and Part~VIII \S0.

\subsection{Conventions shared with \cref{p8:seed:sec}, the geometry and Part~VIII \S0}\label{p8:sd2:sec:conv}
\emph{Two CM types.} $E$, $\Ep$, complex conjugation $x\mapsto\bar x$, $\Af$, $\Ohat$, $\Gamma=\GL_a(E)$, $\sGU$, $\sGU^+$, $K=\sKN$, frames and signed frames are
those of \cref{p8:seed:sec} (\cref{p8:seed:def:frames}). \cref{p8:seed:sec} fixes a CM type with a base place; in this file it is written $\Psi=(\Psi_v)_v$ with base place $v_0$
(\cref{p8:seed:sec} writes $\Phi_w$, \cref{p8:mod:sec} writes $\Phi_v$ and $\tau_0=\Phi_{v_0}$). The letter $\Phi=(\Phi_v)_v$ is reserved for the CM type of Part~III in which the
weight is given. The formal proof uses both CM types, one for the weight and one for the counts, and the seed chooses $\Psi$
after $\kappa$ . $\rinf=[\Ep:\Q]$ is the number of infinite places of $E$; for each infinite place $v$ the two
embeddings above it are $\Phi_v$ and $\overline{\Phi_v}=c\circ\Phi_v$ (likewise for $\Psi$), and $\sigma(\bar x)=\overline{\sigma(x)}$ for every
$\sigma\colon E\to\C$. For $w\in E$ put $\tNm(w)=\prod_{\sigma\colon E\to\C}\sigma(w)=N_{E/\Q}(w)$.

\emph{Imaginary quadratic subfield.} $K_0\subset E$ is imaginary quadratic, with inclusion $i\colon K_0\to E$, and $s_0\colon K_0\to\C$ is one of its two
embeddings (as in \S\ref{p8:mod:ss:fields}, where $K_0=\Q(\sqrt{-d_0})$). For each infinite place $v$ of $E$ exactly one of $\Phi_v\circ i$,
$\overline{\Phi_v}\circ i$ equals $s_0$.

\emph{Indices.} Marks $\mu$ (indices of eigenvalues) run over $[a]=\{1,\dots,a\}$, as in \cref{p8:seed:sec}. Exponent positions $j$ (columns of Vandermonde-type matrices)
run over $\{0,\dots,a-1\}$. For $t=(t_1,\dots,t_a)$ in a commutative ring and $k=(k_0,\dots,k_{a-1})$ integers (with the $t_i$ units if some $k_j<0$) put
\[
\tVdm_k(t)=\det\bigl(t_i^{k_j}\bigr)_{i\in[a],\,0\le j<a},\qquad \tVdm(t)=\tVdm_{(0,1,\dots,a-1)}(t)=\prod_{i<i'}(t_{i'}-t_i).
\]

\emph{Matching of the three normalisations of the local term.} \cref{p8:seed:sec} counts with an arbitrary weight $\omega(P,\mu)$ and the marked reflection $R_\mu(y)$
formed with $\Psi_{v_0}$ and the listed roots $r_{\Psi_{v_0},P}$. \cref{p8:sd2:sec:count} produces the weight $\omega_{2\alpha,h}$ built from the \emph{same} listed roots and the same
$\Psi$ (\cref{p8:sd2:def:lt}); \cref{p8:mod:thm:I4} computes the tangent map with the same Lie roots and the same Lagrange factor
(\cref{p8:mod:def:localterm}: $\prod_{k\ne\mu}(r_\mu t-r_k)/(r_\mu-r_k)=L_\mu(r_\mu t)$). \cref{p8:sd2:sec:occurs} consumes $\omega_{2\alpha,h}$ only through
\cref{p8:sd2:prop:lagsum}, again for the same $\Psi$, and the weight of the character formula is matched to it with the shift $\delta_m$. The two
places where an inverse enters are fixed as follows: the definite count is the trace of $\xi(y^{-1})$ at the class of $(xK,y,\mu)$ (\cref{p8:sd8:sec:trace},
Input~D), and the marked count at the same class has $h=x^{-1}y^{-1}x$ in the coset of the Hecke function (\cref{p8:seed:sec}, \cref{p8:seed:def:count}); both are
the formal proof's conventions.

\subsection{Symmetric functions of eigenvalues}\label{p8:sd2:sec:sym}
\begin{definition}[Coefficient evaluation, generic Schur polynomials]\label{p8:sd2:def:schur}
Let $\Z[c]=\Z[c_0,\dots,c_{a-1}]$.
\textup{(a)} For $Q\in\Z[c]$ and a family $t=(t_1,\dots,t_a)$ in a commutative ring $A$ put $\sdev Qt=Q(\gamma_0(t),\dots,\gamma_{a-1}(t))\in A$, where
$\prod_{k=1}^a(T-t_k)=T^a+\sum_{i<a}\gamma_i(t)T^i$. It depends only on the multiset of the $t_k$, and $f(\sdev Qt)=\sdev Q{f(t)}$ for every ring
homomorphism $f$. For a monic $P$ of degree $a$ with $a$ roots in $A$ (with multiplicity) we write $\sdev QP$ for $Q$ evaluated at those roots.\\
\textup{(b)} $\tDet_m=((-1)^ac_0)^m$ for $m\in\N$; since $\gamma_0(t)=(-1)^a\prod_kt_k$, $\sdev{\tDet_m}t=(t_1\cdots t_a)^m$.\\
\textup{(c)} For $l=(l_0,\dots,l_{a-1})\in\N^a$ let $F=T^a+\sum_{i<a}c_iT^i\in\Z[c][T]$, write $T^{l_j}=Q_jF+\sum_{k<a}\varrho_{kj}T^k$ with $\varrho_{kj}\in\Z[c]$ (division by the
monic $F$), and put $\tSchur_l=\det(\varrho_{kj})_{0\le k,j<a}\in\Z[c]$.\\
\textup{(d)} $\deg Q$ denotes the total degree of $Q\in\Z[c]$ in $c_0,\dots,c_{a-1}$.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace Bialternant]\label{p8:sd2:lem:bialt}
For every family $t=(t_1,\dots,t_a)$ in a commutative ring, $\sdev{\tSchur_l}t\cdot\tVdm(t)=\tVdm_l(t)$. If the $t_k$ are distinct elements of a field, then
$\sdev{\tSchur_l}t=\tVdm_l(t)/\tVdm(t)$.
\end{lemma}
\begin{proof}
Apply the ring homomorphism $c_i\mapsto\gamma_i(t)$ to the division identity of \cref{p8:sd2:def:schur}(c): $T^{l_j}=\bar Q_j\prod_k(T-t_k)+\sum_k\bar\varrho_{kj}T^k$
with $\bar\varrho_{kj}=\varrho_{kj}(\gamma(t))$. At $T=t_i$ the product vanishes, so $t_i^{l_j}=\sum_kt_i^k\bar\varrho_{kj}$: the matrix $(t_i^{l_j})$ is the product of
$(t_i^k)$ and $(\bar\varrho_{kj})$. Take determinants. In a field with distinct $t_k$, $\tVdm(t)=\prod_{i<i'}(t_{i'}-t_i)\neq0$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Moving one root]\label{p8:sd2:prop:lagrange}
Let $K$ be a field, $r_1,\dots,r_a\in K$ distinct, $L_k(X)=\prod_{k'\ne k}(X-r_{k'})/(r_k-r_{k'})$ the Lagrange basis polynomials, and for $k\in[a]$ let
$r^{(k)}\in K[X]^a$ be the family with $r^{(k)}_{k'}=r_{k'}$ for $k'\ne k$ and $r^{(k)}_k=Xr_k$. Then in $K[X]$
\[
\sum_{k=1}^aL_k(Xr_k)\,\sdev{\tSchur_l}{r^{(k)}}=\sdev{\tSchur_l}r\cdot\sum_{j=0}^{a-1}X^{l_j}.
\]
\end{proposition}
\begin{proof}
Multiply both sides by $\tVdm(r)\ne0$ ($K[X]$ is a domain). \emph{One row.} For $j<a$, Lagrange interpolation of $T^j$ at the $a$ nodes $r_{k'}$ gives
$T^j=\sum_{k'}L_{k'}(T)r_{k'}^j$; at $T=Xr_k$, the row $((Xr_k)^j)_j$ is $\sum_{k'}L_{k'}(Xr_k)\,(r_{k'}^j)_j$. Replacing row $k$ of the matrix $(r_{k'}^j)$ by
this combination and expanding by multilinearity, only $k'=k$ survives (otherwise two rows are equal): $\tVdm(r^{(k)})=L_k(Xr_k)\tVdm(r)$. With
\cref{p8:sd2:lem:bialt} (over $K[X]$), the left side times $\tVdm(r)$ is $\sum_k\sdev{\tSchur_l}{r^{(k)}}\tVdm(r^{(k)})=\sum_k\tVdm_l(r^{(k)})$.
\emph{Expansion.} $\tVdm_l(r^{(k)})=\sum_{w}\operatorname{sgn}(w)\prod_j(\epsilon_{w(j)}r_{w(j)})^{l_j}$, the sum over bijections $w\colon\{0,\dots,a-1\}\to[a]$
(with a fixed sign convention), where $\epsilon_{k'}=X$ if $k'=k$ and $1$ otherwise. The term of $w$ is $X^{l_{w^{-1}(k)}}\prod_jr_{w(j)}^{l_j}$. Summing over $k$
gives $\sum_w\operatorname{sgn}(w)\prod_jr_{w(j)}^{l_j}\cdot\sum_jX^{l_j}=\tVdm_l(r)\sum_jX^{l_j}=\sdev{\tSchur_l}r\,\tVdm(r)\sum_jX^{l_j}$ (\cref{p8:sd2:lem:bialt}).
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Algebraic independence]\label{p8:sd2:lem:indep}
Let $\nu\ge1$. The functions $c_{(i,\sigma)}\colon\cO_E^\nu\to\C$, $\alpha\mapsto\sigma(2\alpha_i)$, indexed by $i\in[\nu]$ and the embeddings $\sigma\colon E\to\C$, are algebraically
independent over $\C$: a polynomial $G\in\C[Y_{(i,\sigma)}]$ with $G(c(\alpha))=0$ for all $\alpha\in\cO_E^\nu$ is $0$.
\end{lemma}
\begin{proof}
Let $\omega_1,\dots,\omega_d$ be a $\Z$-basis of $\cO_E$ ($d=[E:\Q]$) and $M=(\sigma(\omega_k))_{\sigma,k}$; $(\det M)^2$ is the discriminant of this basis,
which is non-zero \cite[Ch.~I, (2.8) Prop.\ and the definition before it, p.~11]{Neukirch1999}, so $M$ is invertible. For $n=(n_{ik})\in\Z^{\nu\times d}$ put
$\alpha_i=\sum_kn_{ik}\omega_k$; then $c_{(i,\sigma)}(\alpha)=2\sum_kM_{\sigma k}n_{ik}$. So $G'(n):=G\bigl((2\sum_kM_{\sigma k}n_{ik})_{(i,\sigma)}\bigr)$ is a polynomial in the
$\nu d$ variables $n_{ik}$ vanishing on $\Z^{\nu d}$, hence $G'=0$ (a polynomial over a field of characteristic $0$ vanishing on $\Z^N$ is $0$, by induction on
$N$: its coefficients in the last variable vanish on $\Z^{N-1}$, since a non-zero one-variable polynomial has finitely many roots). The substitution
$Y_{(i,\sigma)}=2\sum_kM_{\sigma k}n_{ik}$ is an invertible linear change of variables ($M$ invertible), so $G=0$.
\end{proof}

\begin{proposition}[\NumberTag{ABS}\enspace Extraction of symmetric polynomials]\label{p8:sd2:prop:extract}
Let $K$ be a field, $\mathcal A$ a set, $I$ and $S$ finite sets, and $c_p\colon\mathcal A\to K$ ($p\in I\times S$) functions algebraically independent over $K$. Let $R$ be a
commutative $K$-algebra, $\mathcal J$ a set, $x_{j,\sigma}=(x_{j,\sigma,1},\dots,x_{j,\sigma,a})$ families in $R$ ($j\in\mathcal J$, $\sigma\in S$), $\Lambda$ a $K$-linear form on the
$K$-vector space $R^{\mathcal J}$ of functions $\mathcal J\to R$, and $q_\sigma\in\Z[c]$ with $\deg q_\sigma\le|I|$ for all $\sigma$. If for every $\alpha\in\mathcal A$
\begin{equation}\label{p8:sd2:eq:hyp}
\Lambda\Bigl(j\mapsto\prod_{i\in I}\prod_{\sigma\in S}\prod_{k=1}^a\bigl(1-c_{(i,\sigma)}(\alpha)\,x_{j,\sigma,k}\bigr)\Bigr)=0,
\end{equation}
then $\Lambda\bigl(j\mapsto\prod_{\sigma\in S}\sdev{q_\sigma}{x_{j,\sigma}}\bigr)=0$.
\end{proposition}
\begin{proof}
For $\sigma\in S$ and $0\le k\le a$ let $\varepsilon_{\sigma,k}\in R^{\mathcal J}$, $\varepsilon_{\sigma,k}(j)=(-1)^ke_k(x_{j,\sigma})$, $e_k$ the $k$-th elementary symmetric
polynomial; $\varepsilon_{\sigma,0}=1$. For $b\in K$, $\prod_k(1-bx_{j,\sigma,k})=\sum_{k=0}^ab^k\varepsilon_{\sigma,k}(j)$. Expanding the product over $p=(i,\sigma)\in I\times S$ in
\eqref{p8:sd2:eq:hyp}:
\[
0=\sum_{y\colon I\times S\to\{0,\dots,a\}}\Bigl(\prod_pc_p(\alpha)^{y(p)}\Bigr)\,\Lambda\Bigl(\prod_{(i,\sigma)}\varepsilon_{\sigma,y(i,\sigma)}\Bigr)\qquad(\alpha\in\mathcal A).
\]
This says that the polynomial $\sum_y\Lambda(\prod_{(i,\sigma)}\varepsilon_{\sigma,y(i,\sigma)})\prod_pY_p^{y(p)}\in K[Y_p]$ vanishes at $(c_p(\alpha))_p$ for all $\alpha$; distinct $y$ give
distinct monomials, so by algebraic independence every coefficient vanishes:
\begin{equation}\label{p8:sd2:eq:coeff}
\Lambda\Bigl(\prod_{(i,\sigma)\in I\times S}\varepsilon_{\sigma,y(i,\sigma)}\Bigr)=0\qquad\text{for every }y\colon I\times S\to\{0,\dots,a\}.
\end{equation}
Now $\gamma_k(x_{j,\sigma})=(-1)^{a-k}e_{a-k}(x_{j,\sigma})=\varepsilon_{\sigma,a-k}(j)$. So a monomial $\prod_kc_k^{d_k}$ of $q_\sigma$, of degree $D=\sum_kd_k\le|I|$, evaluates
at $x_{j,\sigma}$ to a product of $D$ of the functions $\varepsilon_{\sigma,1},\dots,\varepsilon_{\sigma,a}$; padding with $\varepsilon_{\sigma,0}=1$ we write it as
$\prod_{i\in I}\varepsilon_{\sigma,y_\sigma(i)}$ for some $y_\sigma\colon I\to\{0,\dots,a\}$. Hence $j\mapsto\prod_\sigma\sdev{q_\sigma}{x_{j,\sigma}}$ is a $\Z$-linear combination of
functions $\prod_{(i,\sigma)}\varepsilon_{\sigma,y(i,\sigma)}$, each killed by $\Lambda$ by \eqref{p8:sd2:eq:coeff}.
\end{proof}

\subsection{The coefficient system of a weight}\label{p8:sd2:sec:xi}
\begin{definition}[Weights and jumps]\label{p8:sd2:def:weight}
A \emph{weight} $\kappa$ is a family, over the infinite places $v$ of $E$, of column numbers $\kappa_v(h)\in\N$ ($1\le h<a$) and integers $e_v$. Put, for $0\le j<a$,
\[
\lambda_{v,j}=e_v+\sum_{j<h<a}\kappa_v(h),\qquad |\kappa_v|=\sum_{1\le h<a}h\,\kappa_v(h),
\]
so $\lambda_{v,0}\ge\dots\ge\lambda_{v,a-1}=e_v$. For an embedding $\sigma$ above $v$ put
\[
k_{\sigma,j}=\begin{cases}j-\lambda_{v,j}&\text{if }\sigma=\Phi_v,\\ \lambda_{v,a-1-j}+j&\text{if }\sigma=\overline{\Phi_v},\end{cases}\qquad 0\le j<a;
\]
both are strictly increasing in $j$. The \emph{jumps} of $\kappa$ at $\sigma$ are the multiset $J_\sigma(\kappa)=\{k_{\sigma,j}:0\le j<a\}$.
\end{definition}
\emph{Comparison.} In Part~III, Definition~\xlab{p3:def:algform}, the weight is indexed by $\tau=\Phi_v\in\Phi$, with column numbers at heights $1\le h<n$ and
exponent $e_\tau$; its highest weight $\lambda_{\tau,1}\ge\dots\ge\lambda_{\tau,n}$ (1-indexed) is $\lambda_{\tau,i}=\lambda_{v,i-1}$. the formal proof's weight also lists column numbers at height
$0$ and at heights $\ge a$; they enter neither the Weyl module nor $\lambda$ (columns of height $0$ have no boxes), as Part~III notes for
height $n$. With $\lambda_{\tau,i}=\lambda_{v,i-1}$, $J_{\Phi_v}=\{i-1-\lambda_{\tau,i}\}$ and $J_{\overline{\Phi_v}}=\{\lambda_{\tau,i}+a-i\}$ (put $i=j+1$, resp.\ $i=a-j$): these are the jumps of
Part~VIII \S0, \cref{p8:thm:main}(ii)(b), and the formal proof's jumps. The multiset has no repetitions (strict monotonicity), as in the formal proof
.

\emph{Weyl modules (from Part~III).} For each $v$, Part~III, Definition~\xlab{p3:def:algform}, realises the module of weight $(\kappa_v,e_v)$ as follows. $D_v$ is the
complex span of the products of minors of a matrix $y\in M_{a\times N}$ (one $h\times h$ minor in the leading $h$ columns for each column of height $h$, in the rows
given by a filling of that column), with the basis $(b_\iota)$ of standard bideterminants, indexed by the standard fillings $\iota$. For $A\in M_a(\C)$ the matrix
$S_v(A)$ has as row $\iota$ the coordinates of $b_\iota(Ay)$ in the basis $(b_{\iota'}(y))$; $S_v(AB)=S_v(A)S_v(B)$, $S_v(1)=1$, and
$\rho_{\kappa,v}(A)=\det(A)^{e_v}S_v(A)$ for $A\in\GL_a(\C)$. On $W_\kappa=\bigotimes_vW_v$ (coordinate vectors) put $\rho_\kappa(g)=\bigotimes_v\rho_{\kappa,v}(g_v)$ for
$g=(g_v)_v\in\prod_v\GL_a(\C)$. Part~III's representation of the unitary group is $\rho^{\rm III}_\lambda(\gamma)=\rho_\kappa\bigl((\overline{\Phi_v(\gamma)})_v\bigr)$,
$\gamma\in\UU(1_a)(\Ep)$ (``through the conjugate of $\tau(\gamma)$ at each $\tau$''). The \emph{content} $c(\iota)\in\N^a$ of a filling counts how often each row
index $1,\dots,a$ occurs in it.

\begin{lemma}[\NumberTag{LIN}\enspace Character at regular elements]\label{p8:sd2:lem:weyl}
Let $A\in\GL_a(\C)$ have $a$ distinct eigenvalues $x_1,\dots,x_a$. Then
\[
\tr\rho_{\kappa,v}(A)\cdot\tVdm(x)=\tVdm_{u_v}(x),\qquad u_{v,j}=\lambda_{v,a-1-j}+j\quad(0\le j<a).
\]
\end{lemma}
\begin{proof}
Write $A=hDh^{-1}$ with $D=\mathrm{diag}(x_1,\dots,x_a)$. As $S_v$ is multiplicative, $\tr S_v(A)=\tr S_v(D)$. Multiplying the rows of $y$ by the $x_i$ multiplies an
$h\times h$ minor with row set $Z$ by $\prod_{i\in Z}x_i$, so $b_\iota(Dy)=x^{c(\iota)}b_\iota(y)$ and $S_v(D)$ is diagonal with entries $x^{c(\iota)}$; thus
$\tr S_v(D)=\sum_{\iota\text{ standard}}x^{c(\iota)}$. Under the transposition $y\mapsto y^{\mathsf T}$ the $b_\iota$ are Green's standard bideterminants $(T_\ell:T_\iota)$
(Part~III, Definition~\xlab{p3:def:algform}; only the leading $a-1$ columns of $y$ occur in the minors, so we may take $y$ square, $N=a$), the filling $\iota$ giving the second tableau; Green shows that $(T_\ell:T_j)$ lies in the weight space of
the weight $\alpha$ containing $j$, that the weight space $D_\lambda^\alpha$ has as basis the $(T_\ell:T_\iota)$ with $\iota\in\alpha$ standard, and that the character
$\sum_\alpha\dim D_\lambda^\alpha X^\alpha$ is the S-function $s_\lambda$ \cite[(4.7a) and the text before it, p.~59]{Green1980}; here the weight space is the
$\alpha$-eigenspace of the diagonal torus \cite[\S3.2, pp.~37--38]{Green1980}, the character is defined in \cite[\S3.4, p.~41]{Green1980}, and
$s_\lambda=a_{\lambda+\delta}/a_\delta$ with $a_\beta=\det(X_i^{\beta_k})$, $\delta=(a-1,\dots,1,0)$ \cite[\S3.5, Remark~(iii), p.~47]{Green1980}, for the partition
$\lambda=(\lambda_{v,j}-e_v)_{0\le j<a}$. Since $\iota\in\alpha$ means $c(\iota)=\alpha$,
$\tr S_v(D)=s_\lambda(x)=\det(x_i^{\lambda_{v,k}-e_v+a-1-k})/\det(x_i^{a-1-k})$. Reversing the order of the columns ($k=a-1-j$) in both determinants (same sign) and
multiplying by $\det(A)^{e_v}=(\prod_ix_i)^{e_v}$, which multiplies row $i$ of the numerator by $x_i^{e_v}$, gives $\tr\rho_{\kappa,v}(A)=\tVdm_{u_v}(x)/\tVdm(x)$.
\end{proof}
Green's step ``the character is $s_\lambda$'' uses that the number of standard tableaux of shape $\lambda$ and content $\alpha$ is the coefficient of $X^\alpha$ in
$s_\lambda$, which Green attributes to Macdonald (``this can be proved by a direct combinatorial argument from the definition of $s_\lambda$ (see [M, p.~42])'',
p.~59). This is classical and is recorded as a dependence of class~C.

\begin{definition}[The twisted extension]\label{p8:sd2:def:xi}
Let $\kappa$ be a weight and $m\in\N$. Write $p(v)$ for ``$\Phi_v\circ i=s_0$''. For $z\in\GL_a(E)$ and an infinite place $v$ put
\[
\epsilon_v(z)=\Phi_v(z)\ \text{ if }p(v),\qquad \epsilon_v(z)=\bigl(\overline{\Phi_v}(z^{-1})\bigr)^{\mathsf T}\ \text{ otherwise},
\]
and $\xi(z)=\xi_{\kappa,m}(z)=\tNm(\det z)^{-m}\,\rho_\kappa\bigl((\epsilon_v(z))_v\bigr)$. Since $z\mapsto(\overline{\Phi_v}(z^{-1}))^{\mathsf T}$ and $\tNm\circ\det$ are
homomorphisms, $\xi$ is a representation of $\GL_a(E)$ on $W_\kappa$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace Restriction to the unitary group]\label{p8:sd2:lem:unitary}
If $y\in\GL_a(E)$ satisfies $y^*y=1$ \textup{(}$y^*=\bar y^{\mathsf T}$\textup{)}, then $\xi(y)=\rho_\kappa\bigl((\Phi_v(y))_v\bigr)=\rho^{\rm III}_\lambda(\bar y)$.
\end{lemma}
\begin{proof}
$y^{-1}=\bar y^{\mathsf T}$, so $\overline{\Phi_v}(y^{-1})=\overline{\Phi_v(\bar y)}^{\mathsf T}=\Phi_v(y)^{\mathsf T}$, and $\epsilon_v(y)=\Phi_v(y)$ for every $v$. Taking determinants in
$y^*y=1$ gives $|\Phi_v(\det y)|^2=1$, so $\tNm(\det y)=\prod_v|\Phi_v(\det y)|^2=1$. Finally $\overline{\Phi_v(\bar y)}=\Phi_v(y)$, so
$\rho^{\rm III}_\lambda(\bar y)=\rho_\kappa((\Phi_v(y))_v)$.
\end{proof}
In words: on unitary matrices $\xi(\gamma)=\rho^{\rm III}_\lambda(\bar\gamma)$, not $\rho^{\rm III}_\lambda(\gamma)$. This is the identification that The formal proof uses to pass from an
algebraic form of Part~III to a definite form with values in $\xi$ ; it is
recorded here for \cref{p8:sd9:sec}, which must use it in exactly this form.

\begin{lemma}[\AnalysisTag{REP}\enspace Central scalars]\label{p8:sd2:lem:scalar}
Put $\mu=m\,a\,\rinf$ and $B=\sum_v\varepsilon_v\,(a\,e_v+|\kappa_v|)$, $\varepsilon_v=1$ if $p(v)$ and $-1$ otherwise. For $x\in K_0^\times$ and $z=\overline{i(x)}\cdot1\in\GL_a(E)$:
$\xi(z)=s_0(x)^{-\mu}\,\overline{s_0}(x)^{-(\mu-B)}$ (a scalar).
\end{lemma}
\begin{proof}
If $p(v)$, $\epsilon_v(z)=\Phi_v(\overline{i(x)})=\overline{s_0(x)}\cdot1$. Otherwise $\overline{\Phi_v}(z^{-1})=\overline{\Phi_v(\overline{i(x)})}^{\,-1}=\Phi_v(i(x))^{-1}=\overline{s_0}(x)^{-1}$
(as $\Phi_v\circ i=\overline{s_0}$), times $1$. So $\epsilon_v(z)=\overline{s_0}(x)^{\varepsilon_v}\cdot1$. For a scalar $t\cdot1$, $S_v(t\cdot1)=t^{|\kappa_v|}$ (the products of minors are
homogeneous of degree $|\kappa_v|$ in the entries of $y$) and $\det(t\cdot1)^{e_v}=t^{ae_v}$; so $\rho_\kappa((\epsilon_v(z))_v)=\overline{s_0}(x)^B$. For each $v$ the two
embeddings $\Phi_v,\overline{\Phi_v}$ restrict on $K_0$ to $s_0$ and $\overline{s_0}$, so $\tNm(\overline{i(x)})=(s_0(x)\overline{s_0}(x))^{\rinf}$ and
$\tNm(\det z)^{-m}=(s_0(x)\overline{s_0}(x))^{-ma\rinf}$. Multiply.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace The character of $\xi$]\label{p8:sd2:prop:char}
Let $\kappa$ be a weight and $m\ge\max_{\sigma,j}|k_{\sigma,j}|$. Put $l_{\sigma,j}=m+k_{\sigma,j}\in\N$, $l_\sigma=(l_{\sigma,j})_{0\le j<a}$, and
\[
q_\sigma=\tSchur_{l_\sigma}\ \text{ if }\sigma\circ i=s_0,\qquad q_\sigma=\tDet_m\ \text{ otherwise}.
\]
Then for every $y\in\GL_a(E)$ whose characteristic polynomial $P$ is separable,
\begin{equation}\label{p8:sd2:eq:hchar}
\tr\xi(y^{-1})=\prod_{\sigma\colon E\to\C}\sdev{q_\sigma}{\sigma(P)}.
\end{equation}
\end{proposition}
\begin{proof}
$\xi(y^{-1})=\tNm(\det y)^m\rho_\kappa((\epsilon_v(y^{-1}))_v)$, and the trace of a tensor product is the product of the traces. Fix $v$, and let $r=(r_k)$, $r'=(r'_k)$ be the roots of
$\Phi_v(P)$ and $\overline{\Phi_v}(P)$ (each $a$ distinct numbers, as $P$ is separable; $r'_k=\bar r_k$). The factor of $\tNm(\det y)^m$ belonging to $v$ is
$(\prod_kr_k)^m(\prod_kr'_k)^m$.

\emph{Case $p(v)$}: $\epsilon_v(y^{-1})=\Phi_v(y)^{-1}$ has eigenvalues $r_k^{-1}$. By \cref{p8:sd2:lem:weyl},
$\tr\rho_{\kappa,v}=\det(r_k^{-u_{v,j}})/\det(r_k^{-j})$; multiplying row $k$ of both determinants by $r_k^{a-1}$ and then reversing the order of the columns
gives $\det(r_k^{a-1-u_{v,a-1-j}})/\det(r_k^j)=\tVdm_{k_{\Phi_v}}(r)/\tVdm(r)$, since $a-1-u_{v,a-1-j}=j-\lambda_{v,j}=k_{\Phi_v,j}$. Multiplying row $k$ by $r_k^m$ and using
\cref{p8:sd2:lem:bialt}: $\tr\rho_{\kappa,v}=(\prod r_k)^{-m}\sdev{\tSchur_{l_{\Phi_v}}}r$. With the norm factor the contribution of $v$ is
$\sdev{\tSchur_{l_{\Phi_v}}}r\cdot(\prod r'_k)^m=\sdev{q_{\Phi_v}}{\Phi_v(P)}\,\sdev{q_{\overline{\Phi_v}}}{\overline{\Phi_v}(P)}$, because $\Phi_v\circ i=s_0$ and $\overline{\Phi_v}\circ i=\overline{s_0}\neq s_0$.

\emph{Case not $p(v)$}: $\epsilon_v(y^{-1})=\overline{\Phi_v}(y)^{\mathsf T}$ has eigenvalues $r'_k$. By \cref{p8:sd2:lem:weyl}, $\tr\rho_{\kappa,v}=\tVdm_{u_v}(r')/\tVdm(r')$ with
$u_{v,j}=k_{\overline{\Phi_v},j}$, which is $(\prod r'_k)^{-m}\sdev{\tSchur_{l_{\overline{\Phi_v}}}}{r'}$. With the norm factor the contribution is
$(\prod r_k)^m\sdev{\tSchur_{l_{\overline{\Phi_v}}}}{r'}=\sdev{q_{\Phi_v}}{\Phi_v(P)}\,\sdev{q_{\overline{\Phi_v}}}{\overline{\Phi_v}(P)}$, because now $\overline{\Phi_v}\circ i=s_0$.
Multiply over $v$.
\end{proof}
\emph{The named input, in the formal proof's normalisation.} For odd $a$, \cref{p8:sd2:prop:char} is the formal proof's character identity (for general $a$ it is a strengthening, \cref{p8:sd2:rem:odd}): ``for $y$ with separable characteristic polynomial,
$\tr\xi(y^{-1})=\prod_\sigma(\text{$q_\sigma$ at the eigenvalues of $\sigma(y)$})$'', with $q$ a generic Schur polynomial at the embeddings over $s_0$ and a power of
the determinant at the others. Note the \emph{inverse}: at $\Phi_v$ with $p(v)$ the representation sees $\Phi_v(y)^{-1}$, and the column reversal turns the Weyl
exponents $u_v$ into $k_{\Phi_v}=$ the jumps at the CM embedding; at $\overline{\Phi_v}$ with not $p(v)$ it sees $\overline{\Phi_v}(y)^{\mathsf T}$ and the exponents are
$u_v=k_{\overline{\Phi_v}}$ directly. What is taken from Part~III is only the realisation of $D_v$, $S_v$, $\rho_{\kappa,v}$ and $\rho^{\rm III}_\lambda$ (Definition~\xlab{p3:def:algform});
the trace at regular elements is proved here (\cref{p8:sd2:lem:weyl}). Parts~III and~VI use Weyl's character formula only for compact groups and discrete
series (e.g.\ Part~III, \xlab{p3:gf:pcorb}, \xlab{p3:gf:vz64:weyl}, citing Weyl 1925) and do not contain the statement in this form.

\subsection{Local terms and the sum over the marked eigenvalue}\label{p8:sd2:sec:lt}
From here on the counts of \cref{p8:seed:sec} are used; they are formed with the CM type $\Psi$ with base place $v_0$.

\begin{definition}[Lie roots, local terms]\label{p8:sd2:def:lt}
Let $P\in E[X]$ be monic of degree $a$, $\mu\in[a]$, and $r=r_{\Psi_{v_0},P}$ the listing of \cref{p8:seed:sec} (\S\ref{p8:seed:sec:setting}); $L_k(X)=\prod_{k'\ne k}(X-r_{k'})/(r_k-r_{k'})$. For
$\sigma\colon E\to\C$ and a root $\rho$ of $\sigma(P)$ (counted with multiplicity) call $\rho$ a \emph{Lie root} (for $(P,\mu)$) if
\[
\sigma=\Psi_{v_0}\text{ and }\rho=r_\mu;\quad\text{or}\quad\sigma=\overline{\Psi_{v_0}}\text{ and }\rho\ne\overline{r_\mu};\quad\text{or}\quad\sigma=\Psi_v\text{ with }v\ne v_0 .
\]
Let $\tLie_\sigma(P,\mu)$ be the family of $a$ elements of $\C[X]$ obtained from the roots $\rho$ of $\sigma(P)$ by replacing each Lie root $\rho$ by $\rho X$. For
$\beta\in\cO_E^\nu$ the \emph{local term} is
\[
\tlt_{\beta,P,\mu}(X)=L_\mu(r_\mu X)\cdot\prod_{i=1}^\nu\prod_{\sigma\colon E\to\C}\ \prod_{t\in\tLie_\sigma(P,\mu)}\bigl(1-\sigma(\beta_i)\,t\bigr)\in\C[X].
\]
\end{definition}
So at $\overline{\Psi_{v_0}}$ every root except $\overline{r_\mu}$ is a Lie root, at $\Psi_v$ ($v\ne v_0$) every root, at $\overline{\Psi_v}$ none. This is \cref{p8:mod:thm:I4};
$\tlt_{\alpha,P,j}$ (\cref{p8:mod:def:localterm}, with $\tau_0=\Psi_{v_0}$, $c\tau_0=\overline{\Psi_{v_0}}$): there $\prod_{k\ne j}(\mu t-r_k)/(\mu-r_k)$ with $\mu=r_j$ is
$L_j(r_jt)$, and the factor $1-\sigma(\alpha_i)rt^{\epsilon(\sigma,r)}$ is $1-\sigma(\alpha_i)t'$ for the member $t'$ of $\tLie_\sigma$ coming from $r$. Its geometric meaning
(\cref{p8:mod:thm:I4}): the eigenvalues of the tangent map at a coincidence are $r_\mu/r_k$ ($k\ne\mu$) on the ball and $\sigma(\alpha_i)t$ over the Lie roots on
the fibres.

\begin{definition}[Marked weights; null Hecke functions]\label{p8:sd2:def:null}
For $\beta\in\cO_E^\nu$ and $h\in\N$ let $\omega_{\beta,h}$ be the weight $\omega_{\beta,h}(P,\mu)=\tcoef h\tlt_{\beta,P,\mu}$, the coefficient of $X^h$. A Hecke function $\varphi$ of
level $\mathfrak N$ (\cref{p8:seed:sec}, \cref{p8:seed:def:hecke}) is \emph{$(\nu,h)$-null} if, in case $\varphi$ is regular, for every $\alpha\in\cO_E^\nu$: $\sterm_\smk(\cdot\,;1)$ has finite support on
$\Gamma\backslash\sT$ and $\sS_\smk(\varphi,\omega_{2\alpha,h})=0$.
\end{definition}
Only even multipliers $2\alpha$ occur: for them $\det(1-2\alpha_iy)$ is a unit modulo $2$ on the lattice, hence non-zero (\cref{p8:sd2:lem:index}).

\begin{proposition}[\NumberTag{LIN}\enspace Sum over the marked eigenvalue]\label{p8:sd2:prop:lagsum}
Let $l\in\N^a$, $m\in\N$, and $q_\sigma\in\Z[c]$ ($\sigma\colon E\to\C$) with
\[
\textup{(Q)}\qquad q_{\Psi_{v_0}}=\tSchur_l,\qquad q_{\overline{\Psi_{v_0}}}=\tDet_m,\qquad q_{\Psi_v}=\tDet_m\ (v\ne v_0),\qquad q_{\overline{\Psi_v}}\text{ arbitrary }(v\ne v_0).
\]
Let $\delta_m=m(a\rinf-1)$. For every monic separable $P\in E[X]$ of degree $a$, in $\C[X]$:
\[
\sum_{\mu=1}^aL_\mu(r_\mu X)\prod_\sigma\sdev{q_\sigma}{\tLie_\sigma(P,\mu)}=\Bigl(\prod_\sigma\sdev{q_\sigma}{\sigma(P)}\Bigr)\cdot\sum_{j=0}^{a-1}X^{\delta_m+l_j}.
\]
\end{proposition}
\begin{proof}
$r_1,\dots,r_a$ are the $a$ distinct roots of $\Psi_{v_0}(P)$, and the roots of $\overline{\Psi_{v_0}}(P)$ are the $\bar r_k$, also distinct. Fix $\mu$.
At $\overline{\Psi_{v_0}}$, $\tLie$ consists of $\bar r_\mu$ and the $\bar r_kX$, $k\ne\mu$, so $\sdev{\tDet_m}{\tLie}=X^{m(a-1)}\sdev{\tDet_m}{\overline{\Psi_{v_0}}(P)}$. At $\Psi_v$, $v\ne v_0$, all $a$
members are multiplied by $X$: $\sdev{\tDet_m}{\tLie}=X^{ma}\sdev{\tDet_m}{\Psi_v(P)}$. At $\overline{\Psi_v}$ no member is: $\sdev{q}{\tLie}=\sdev q{\overline{\Psi_v}(P)}$. These factors do not
depend on $\mu$, and the power of $X$ they contribute is $m(a-1)+ma(\rinf-1)=\delta_m$. At $\Psi_{v_0}$, $\tLie_{\Psi_{v_0}}(P,\mu)=r^{(\mu)}$ in the notation of
\cref{p8:sd2:prop:lagrange}. So the left side is $X^{\delta_m}\prod_{\sigma\ne\Psi_{v_0}}\sdev{q_\sigma}{\sigma(P)}\cdot\sum_\mu L_\mu(r_\mu X)\sdev{\tSchur_l}{r^{(\mu)}}$, and
\cref{p8:sd2:prop:lagrange} gives the claim.
\end{proof}
No parity of $a$ is used here; see \cref{p8:sd2:rem:odd}.

\subsection{Definite traces of null Hecke elements vanish}\label{p8:sd2:sec:vanish}
\emph{Hecke algebra.} $\tH(\mathfrak N)$ is the formal proof's Hecke algebra of level $K=\sKN$: the finitely supported $b=\sum_ga_g[g]$ in the group algebra $\C[\GL_a(\Af)]$ with
$a_g\ne0\Rightarrow g\in\sGU^+$, such that in every complex representation $\pi$ of $\GL_a(\Af)$ the operator $\pi(b)=\sum a_g\pi(g)$ maps $K$-fixed vectors to $K$-fixed
vectors. It is a subalgebra ($\sGU^+$ is a monoid, and the second condition is stable under products). Its \emph{coset function} $\varphi_b(tK)=\sum_{g\in tK}a_g$ is a
Hecke function of level $\mathfrak N$ in the sense of \cref{p8:seed:sec} (derivation after \cref{p8:seed:def:hecke}); $b$ is \emph{regular} if $\varphi_b$ is, and of \emph{type
$(J,\chi)$ at $w_0$} if every $\pi(b)$ maps $K$-fixed vectors to vectors on which $\iota(j)$ acts by $\chi(j)$, $j\in J$; then $\varphi_b$ has type $(J,\chi)$ in the sense
of \cref{p8:seed:def:type} (derivation after that definition).

\emph{Definite forms.} For a representation $\xi$ of $\GL_a(E)$ on a finite-dimensional complex space $W$, $\tM(\mathfrak N,\xi)$ is the space of $f\colon\GL_a(\Af)\to W$ with
$f(yx)=\xi(y)f(x)$ for $y\in\GL_a(E)$, $f(x)=0$ unless $x$ is a signed frame for $1$ (\cref{p8:seed:def:frames}(b)), and $f(xk)=f(x)$ for $k\in K$; $b\in\tH(\mathfrak N)$
acts by $(bf)(x)=\sum_ga_gf(xg)$. Whether $x$ is a signed frame for $1$ does not depend on the choice of the embedding $\Psi_v$ inside the place $v$ (the complex
conjugate of a positive definite hermitian matrix is positive definite), so $\tM(\mathfrak N,\xi)$ does not depend on $\Psi$.

\emph{Input D (\cref{p8:sd8:thm:trace}).}
 Let $\mathfrak N$ be neat and $\xi$ as above. \textup{(D1)} $\tM(\mathfrak N,\xi)$ is finite-dimensional. \textup{(D2)} For
$b\in\tH(\mathfrak N)$ and every weight $\omega$, $\sterm_\sdef(\cdot\,;\omega)$ (for $\varphi_b$) has finite support. \textup{(D3)} If $b$ is regular and $\omega$ is a weight with
$\sum_{\mu=1}^a\omega(\sch y,\mu)=\tr\xi(y^{-1})$ for every $y\in\GL_a(E)$ with separable $\sch y$, then $\tr\bigl(b\mid\tM(\mathfrak N,\xi)\bigr)=\sS_\sdef(\varphi_b,\omega)$.

\begin{theorem}[\NumberTag{AUT}\enspace Vanishing of the definite trace]\label{p8:sd2:thm:vanish}
Let $a$ be odd, $\mathfrak N$ neat, and $b\in\tH(\mathfrak N)$ regular and of type $(J,\chi)$ at a split place $w_0$, with $(J,\chi)$ cuspidal. Let $\xi$ be a representation
of $\GL_a(E)$ on a finite-dimensional space and $q_\sigma$, $l$, $m$ as in \textup{(Q)} of \cref{p8:sd2:prop:lagsum}, such that
\[
\textup{(C)}\qquad \tr\xi(y^{-1})=\prod_\sigma\sdev{q_\sigma}{\sigma(\sch y)}\quad\text{for every }y\in\GL_a(E)\text{ with }\sch y\text{ separable}.
\]
Let $\nu=1+\sum_\sigma\deg q_\sigma$, $j\in\{0,\dots,a-1\}$ and $d=\delta_m+l_j$. If $\varphi_b$ is $(\nu,d)$-null, then $\tr\bigl(b\mid\tM(\mathfrak N,\xi)\bigr)=0$.
\end{theorem}
\begin{proof}
Let $n_j=\#\{j':l_{j'}=l_j\}\ge1$ and define the weight
\[
\omega(P,\mu)=\frac1{n_j}\,\tcoef d\Bigl(L_\mu(r_\mu X)\prod_\sigma\sdev{q_\sigma}{\tLie_\sigma(P,\mu)}\Bigr).
\]
\emph{The definite side.} For $y$ with separable $P=\sch y$, \cref{p8:sd2:prop:lagsum} and (C) give $\sum_\mu\omega(P,\mu)=\frac1{n_j}\prod_\sigma\sdev{q_\sigma}{\sigma(P)}\cdot
\#\{j':\delta_m+l_{j'}=d\}=\tr\xi(y^{-1})$. By (D3), $\tr(b\mid\tM(\mathfrak N,\xi))=\sS_\sdef(\varphi_b,\omega)$.

\emph{Passage to the marked side.} $\varphi_b$ is regular and $(\nu,d)$-null, so $\sterm_\smk(\cdot\,;1)$ has finite support; so has $\sterm_\sdef(\cdot\,;1)$ by (D2). All hypotheses of
\cref{p8:seed:thm:main} hold, and $\sS_\sdef(\varphi_b,\omega)=\sS_\smk(\varphi_b,\omega)$.

\emph{Extraction.} Let $\mathcal C$ be the (finite) support of $\sterm_\smk(\cdot\,;1)$; for $c\in\mathcal C$ choose a representative $(x_cK,y_c,\mu_c)$ and put $P_c=\sch y_c$ (the term,
$P_c$ and $\mu_c$ depend only on $c$). Since $\sterm_\smk(c;\omega')=\sterm_\smk(c;1)\,\omega'(P_c,\mu_c)$ for every weight $\omega'$, we get for every
$\omega'$: $\sS_\smk(\varphi_b,\omega')=\sum_{c\in\mathcal C}\sterm_\smk(c;1)\omega'(P_c,\mu_c)$. Define the $\C$-linear form on $\C[X]^{\mathcal C}$
\[
\Lambda(f)=\sum_{c\in\mathcal C}\sterm_\smk(c;1)\cdot\tcoef d\bigl(L_{\mu_c}(r_{\mu_c}X)\,f(c)\bigr)
\]
($r=r_{\Psi_{v_0},P_c}$). Then $\sS_\smk(\varphi_b,\omega)=\frac1{n_j}\Lambda\bigl(c\mapsto\prod_\sigma\sdev{q_\sigma}{\tLie_\sigma(P_c,\mu_c)}\bigr)$, and nullity says, for every
$\alpha\in\cO_E^\nu$,
\[
0=\sS_\smk(\varphi_b,\omega_{2\alpha,d})=\Lambda\Bigl(c\mapsto\prod_{i=1}^\nu\prod_\sigma\prod_{t\in\tLie_\sigma(P_c,\mu_c)}\bigl(1-\sigma(2\alpha_i)t\bigr)\Bigr).
\]
Apply \cref{p8:sd2:prop:extract} with $K=\C$, $\mathcal A=\cO_E^\nu$, $I=[\nu]$, $S$ the set of embeddings, $c_{(i,\sigma)}(\alpha)=\sigma(2\alpha_i)$ (algebraically independent
by \cref{p8:sd2:lem:indep}), $R=\C[X]$, $\mathcal J=\mathcal C$ and $x_{c,\sigma}=\tLie_\sigma(P_c,\mu_c)$ (each a family of $a$ elements, as $\deg P_c=a$); $\deg q_\sigma\le\nu-1<|I|$.
It gives $\Lambda(c\mapsto\prod_\sigma\sdev{q_\sigma}{\tLie_\sigma(P_c,\mu_c)})=0$. Hence $\tr(b\mid\tM(\mathfrak N,\xi))=\sS_\sdef(\varphi_b,\omega)=\sS_\smk(\varphi_b,\omega)=0$.
\end{proof}
For the $l$ of \cref{p8:sd2:prop:char} the $l_j$ are distinct, so $n_j=1$; the theorem does not need this.

\subsection{Occurrence of the Hecke eigenvalues in a weight}\label{p8:sd2:sec:occurs}
\emph{Input H (Hecke elements at safe places).} For a safe place $w$ (\cref{p8:mod:def:safe}) and $j\in\N$, $\tau_{w,j}=\sum_C[g_C]$ (an empty sum, so $\tau_{w,j}=0$, for $j>a$; the letters are indexed by safe places $\times\,\N$), the sum over the
subspaces $C\subseteq k_w^a$ of dimension $j$ for which $g_C=$ the inverse Hecke isogeny associated with $(w,C)$ (\cref{p8:mod:lem:heckelegs}). (H1) $\tau_{w,j}\in\tH(\mathfrak N)$.
(H2) $g_C\in\sGU^+$, and its component at every finite place that is neither $w$ nor above $\bar u$ ($u$ the place of $K_0$ below $w$) is $1$
(\cref{p8:mod:lem:heckelegs}(a),(b)). A \emph{word} is a finite sequence $L=((w_1,j_1),\dots,(w_s,j_s))$ of letters $(w_t,j_t)$, $w_t$ safe and $j_t\in\N$; $\tau_L=\tau_{w_1,j_1}\cdots\tau_{w_s,j_s}$, and for
$\theta\colon(w,j)\mapsto\theta(w,j)\in\C$, $\theta(L)=\prod_t\theta(w_t,j_t)$.

\begin{lemma}[\NumberTag{AUT}\enspace Words]\label{p8:sd2:lem:words}
\textup{(a)} If $\mathfrak N\in w_1$ for a split place $w_1$, then every $\tau_L$ is a linear combination of elements $g\in\sGU$ whose component at $w_1$ is $1$.
\textup{(b)} If $\tau_{w,j}f=\theta(w,j)f$ for all safe $(w,j)$, then $\tau_Lf=\theta(L)f$ for every word $L$.
\end{lemma}
\begin{proof}
(a) $\tau_L$ is a sum of products $g_{C_1}\cdots g_{C_s}$. Each $g_{C_t}$ lies in $\sGU$ and has component $1$ at $w_1$ by (H2): $w_1\ne w_t$ since $\mathfrak N\in w_1$ and
$\mathfrak N\notin w_t$ (safety), and $w_1$ is not above $\bar u_t$ since $\mathfrak N$ lies in no place above $\bar u_t$ (safety). Products in $\sGU$ stay in $\sGU$, and components
multiply. (b) Induction on the length of $L$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Nilpotence]\label{p8:sd2:lem:nilp}
An endomorphism $F$ of a finite-dimensional complex vector space with $\tr(F^k)=0$ for all $k\ge1$ is nilpotent.
\end{lemma}
\begin{proof}
Let $\lambda_1,\dots,\lambda_s$ be the distinct non-zero eigenvalues, with algebraic multiplicities $n_1,\dots,n_s\ge1$. Then $\sum_tn_t\lambda_t^k=\tr F^k=0$ for $k=1,\dots,s$; the
matrix $(\lambda_t^k)_{k,t}$ is $\mathrm{diag}$-scaled Vandermonde with non-zero determinant $\prod_t\lambda_t\prod_{t<t'}(\lambda_{t'}-\lambda_t)$, so all $n_t=0$, i.e.\ $s=0$. All
eigenvalues are $0$, and $F$ is nilpotent (Cayley--Hamilton).
\end{proof}

\emph{Input T (\cref{p8:sd7:thm:test}).}
 Let $w_0\ne w_1$ be split places with $\mathfrak N\notin\bar w_0$, $\mathfrak N\in w_1$, $\mathfrak N\notin\bar w_1$, $J\subseteq\GL_a(\cO_{w_0})$ a subgroup
containing $\iota_{w_0}^{-1}(K)$, $(J,\chi)$ cuspidal, and $\iota_{w_1}^{-1}(K)$ contained in the pro-$p$ Iwahori subgroup at $w_1$ ($\iota_w$ is the split embedding $\iota$ of \cref{p8:seed:sec} at
$w$). A vector $f$ of a representation $\pi$ of $\GL_a(\Af)$ is a \emph{test vector} (at $w_0,w_1$, for $(J,\chi)$) if $f\ne0$, $\pi(\iota_{w_0}(j))f=\chi(j)f$ for $j\in J$, and
$\pi(\iota_{w_1}(k))f=f$ for $k\in\GL_a(\cO_{w_1})$. \textup{(T)} If $f$ is a $K$-fixed test vector and $c\in\tH(\mathfrak N)$ is a combination of elements $g\in\sGU$ with
component $1$ at $w_1$ such that $\pi(c)f=f$, then there is $b\in\tH(\mathfrak N)$ such that for every $k\ge0$: $\pi((bc)^k)f\ne0$, and $(bc)^{k+1}$ is regular and of type
$(J,\chi)$ at $w_0$.

\begin{definition}[Test eigenforms; occurrence]\label{p8:sd2:def:occurs}
\textup{(a)} A \emph{test eigenform} of level $\mathfrak N$ with coefficients in $\xi$ and eigenvalues $\theta$ is an $f\in\tM(\mathfrak N,\xi)$ that is a test vector (for the right
regular representation on functions $\GL_a(\Af)\to W$) at some split $w_0,w_1$ for some $(J,\chi)$ as in Input~T, with $\tau_{w,j}f=\theta(w,j)f$ for all safe $(w,j)$.\\
\textup{(b)} $\theta$ \emph{occurs in weight $h$} (with parameter $\nu$) if for every finite set $\mathcal L$ of words and every $(c_L)_{L\in\mathcal L}$ in $\C$ with
$\sum_Lc_L\theta(L)=1$ there is $b\in\tH(\mathfrak N)$ such that $\varphi_{b\,p}$, $p=\sum_Lc_L\tau_L$, is not $(\nu,h)$-null.
\end{definition}
Part~(b) is what the eigenquotient argument (\cref{p8:sd5:prop:null}) consumes: if $c(\tau)$ killed the weight-$h$ part of the cohomology, all $b\,c(\tau)$ would be null.

\begin{theorem}[\NumberTag{AUT}\enspace Occurrence]\label{p8:sd2:thm:occurs}
Let $a$ be odd, $\mathfrak N$ neat, $\xi$, $q_\sigma$, $l$, $m$ with \textup{(Q)} and \textup{(C)}, and $\nu=1+\sum_\sigma\deg q_\sigma$. Let $f$ be a test eigenform of level
$\mathfrak N$ with coefficients in $\xi$ and eigenvalues $\theta$. Then for every $j\in\{0,\dots,a-1\}$, $\theta$ occurs in weight $\delta_m+l_j$ with parameter $\nu$.
\end{theorem}
\begin{proof}
Let $\mathcal L$, $(c_L)$ with $\sum c_L\theta(L)=1$, $p=\sum_Lc_L\tau_L\in\tH(\mathfrak N)$ (H1), and suppose that $\varphi_{b\,p}$ is $(\nu,\delta_m+l_j)$-null for every $b\in\tH(\mathfrak N)$. By
\cref{p8:sd2:lem:words}, $p$ is a combination of elements of $\sGU$ with component $1$ at $w_1$ ($\mathfrak N\in w_1$), and $pf=\sum c_L\theta(L)f=f$. Input~T (with $c=p$,
$\pi$ the right regular representation; $f$ is $K$-fixed as an element of $\tM(\mathfrak N,\xi)$) gives $b$ with $(bp)^kf\ne0$ for all $k$ and $(bp)^{k+1}$ regular of type
$(J,\chi)$ at $w_0$. For $k\ge0$, $(bp)^{k+1}=b_k\,p$ with $b_k=(bp)^kb\in\tH(\mathfrak N)$, so $\varphi_{(bp)^{k+1}}$ is $(\nu,\delta_m+l_j)$-null, and
\cref{p8:sd2:thm:vanish} gives $\tr((bp)^{k+1}\mid\tM(\mathfrak N,\xi))=0$. Since $\tM(\mathfrak N,\xi)$ is finite-dimensional (D1), $bp$ is nilpotent on it
(\cref{p8:sd2:lem:nilp}); so $(bp)^kf=0$ for some $k$, a contradiction.
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace The coefficient system of a weight]\label{p8:sd2:thm:coeff}
Let $\kappa$ be a weight, $m\ge\max_{\sigma,j}|k_{\sigma,j}|$, $\xi=\xi_{\kappa,m}$ and $q_\sigma$, $l_\sigma$ as in \cref{p8:sd2:prop:char}; put $\mu=m\,a\,\rinf$,
$\nu=1+\sum_\sigma\deg q_\sigma$, and $A(s_0)=\mu$, $A(\overline{s_0})=\mu-B$ with $B$ as in \cref{p8:sd2:lem:scalar}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\xi(y)=\rho^{\rm III}_\lambda(\bar y)$ for $y\in\GL_a(E)$ with $y^*y=1$;
\item $\xi(\overline{i(x)}\cdot1)=s_0(x)^{-A(s_0)}\,\overline{s_0}(x)^{-A(\overline{s_0})}$ for $x\in K_0^\times$;
\item for $\sigma$ with $\sigma\circ i=s_0$ and $z\in J_\sigma(\kappa)$: $z+\mu=\delta_m+l_{\sigma,j}\ge0$ for the $j$ with $z=k_{\sigma,j}$;
\item if $a$ is odd: let $\sigma\circ i=s_0$, $z\in J_\sigma(\kappa)$, and let $(\Psi,v_0)$ be a CM type with base place such that $\Psi_{v_0}=\sigma$ and $\Psi_v\circ i\ne s_0$ for
all $v\ne v_0$. Then for every neat $\mathfrak N$ (neat for $\Psi$) and every test eigenform of level $\mathfrak N$ with coefficients in $\xi$ and eigenvalues $\theta$, $\theta$
occurs in weight $z+\mu$ with parameter $\nu$ (the counts formed with $\Psi$).
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is \cref{p8:sd2:lem:unitary}, (ii) is \cref{p8:sd2:lem:scalar}. (iii) $\mu=\delta_m+m$, so $z+\mu=\delta_m+m+k_{\sigma,j}=\delta_m+l_{\sigma,j}$, and $l_{\sigma,j}\ge0$ by the choice of
$m$. (iv) By \cref{p8:sd2:prop:char}, (C) holds for $\xi$ and the $q_\sigma$; it is a statement about all embeddings and does not involve $\Psi$. Condition (Q) for $\Psi$
with $l=l_\sigma$: $q_{\Psi_{v_0}}=q_\sigma=\tSchur_{l_\sigma}$ as $\sigma\circ i=s_0$; $\overline{\Psi_{v_0}}\circ i=\overline{s_0}\ne s_0$, so $q_{\overline{\Psi_{v_0}}}=\tDet_m$; for $v\ne v_0$,
$\Psi_v\circ i\ne s_0$, so $q_{\Psi_v}=\tDet_m$. \Cref{p8:sd2:thm:occurs} applies and gives occurrence in weight $\delta_m+l_{\sigma,j}=z+\mu$.
\end{proof}
\emph{Where the weights go.} For the CM type $\Psi$ of the seed ($\Psi_{v_0}=\tau_0$, the embedding at which the Galois representation is to have the jumps
$J_{\tau_0}(\kappa)$), (iv) gives occurrence in the weights $z+\mu$, $z\in J_{\tau_0}(\kappa)$, if $\tau_0\circ i=s_0$ . The common shift
$\mu=m\,a\,\rinf$ is the weight of $\tNm(\det)^{-m}$; it is removed later by the twist with an algebraic Hecke character (\cref{p8:sd4:thm:twist}), whose infinity type is read off from
(ii). The parameter $\nu$ is the number of Kuga--Sato factors of the geometry (as in \cref{p8:sd9:sec}).

\subsection{Lattices of solutions}\label{p8:sd2:sec:lattice}
Let $V=(E\otimes_\Q\R)^a=\prod_v\C^a$, where $E$ acts on the factor at $v$ through $\Psi_v$; a matrix $z\in M_a(E)$ acts by $\Psi_v(z)$ on the factor at $v$, and $E^a\subset V$
through $y\mapsto(\Psi_v(y))_v$. For $x\in\GL_a(\Af)$ put $L_x=E^a\cap x\Ohat^a\subset V$ (\S\ref{p8:mod:ss:moduli-points}(a); the corresponding lattice of the formal proof).

\begin{definition}[Solutions]\label{p8:sd2:def:sol}
For $x\in\GL_a(\Af)$, $z\in\GL_a(E)$ and $\beta\in\cO_E$: $\tSol(x,z,\beta)=\{P\in V:(1-2\beta z)P\in L_x\}$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace Index]\label{p8:sd2:lem:index}
Let $x\in\GL_a(\Af)$ and $z\in\GL_a(E)$ with $x^{-1}zx\in M_a(\Ohat)$, $\beta\in\cO_E$ and $B=1-2\beta z$. Then $zL_x\subseteq L_x$, $\det B\ne0$, $L_x\subseteq\tSol(x,z,\beta)$, and
\[
[\tSol(x,z,\beta):L_x]=\prod_{\sigma\colon E\to\C}\sigma(\det B)=N_{E/\Q}(\det B)\quad(>0).
\]
\end{lemma}
\begin{proof}
\emph{$L_x$ is a lattice.} There is an integer $M\ge1$ with $Mx$, $Mx^{-1}\in M_a(\Ohat)$; then $M\Ohat^a\subseteq x\Ohat^a\subseteq M^{-1}\Ohat^a$, and as $E\cap\Ohat=\cO_E$ (an element
of $E$ integral at every finite place is integral), $M\cO_E^a\subseteq L_x\subseteq M^{-1}\cO_E^a$. The image of $\cO_E$ in $E\otimes_\Q\R$ is a complete lattice
\cite[Ch.~I, (5.2) Prop., p.~31]{Neukirch1999} (Neukirch's Minkowski space $K_\R$ is identified with $\prod_v\C$ by the coordinates $\Psi_v$). So $L_x$, a subgroup of the lattice
$M^{-1}\cO_E^a$ containing the lattice $M\cO_E^a$, is a complete lattice in $V$, and a $\Z$-basis of $L_x$ is an $\R$-basis of $V$.

\emph{$z$ and $B$ preserve $L_x$.} For $P\in L_x$, $zP\in E^a$ and $x^{-1}zP=(x^{-1}zx)(x^{-1}P)\in\Ohat^a$; also $\beta\Ohat\subseteq\Ohat$. So $A=\beta z$ is a $\Z$-linear endomorphism of
$L_x$, and $B=1-2A$ maps $L_x$ into itself.

\emph{Determinants.} In a $\Z$-basis of $L_x$, $B$ has an integer matrix congruent to the identity modulo $2$, so $\det_\Z(B|_{L_x})$ is odd, hence non-zero. It equals the
determinant of $B$ as an $\R$-linear map of $V$; since $B$ is $\C$-linear with $\det_\C B=\prod_v\Psi_v(\det B)$, $\det_\R B=|\det_\C B|^2=\prod_v\Psi_v(\det B)\overline{\Psi_v(\det B)}
=\prod_\sigma\sigma(\det B)$ (as $\overline{\Psi_v(w)}=\overline{\Psi_v}(w)$). In particular $\det B\ne0$.

\emph{Index.} $\tSol(x,z,\beta)=B^{-1}L_x\supseteq L_x$, and $B$ maps $B^{-1}L_x$ isomorphically onto $L_x$ and $L_x$ onto $BL_x$, so $[B^{-1}L_x:L_x]=[L_x:BL_x]=|\det_\Z(B|_{L_x})|$
(the index of the image of a lattice under an endomorphism of non-zero determinant). This is $\prod_\sigma\sigma(\det B)>0$.
\end{proof}

\subsection{Fixed pairs and coincidences}\label{p8:sd2:sec:fixed}
\emph{Standing assumptions for \S\S\ref{p8:sd2:sec:fixed}--\ref{p8:sd2:sec:count}.} $\mathfrak N$ is neat (\cref{p8:seed:sec}, \cref{p8:seed:def:neat}); $w$ is a safe place satisfying (Neat$_w$) of
(\cref{p8:mod:thm:I1}), and $\mathcal W_i=\mathcal W_{w,i}$, $\mathcal Z=\mathcal Z_w$, $p_g$, $\pi=p_1$, $m_\alpha$, $\Delta_i$, $s_i$ and the points $[a]_i$ are those of \cref{p8:mod:sec},
\cref{p8:mod:thm:I2}, with $\nu$ Kuga--Sato factors; only complex points are used, which lie on the generic fibre and do not depend on $w$ (\cref{p8:mod:thm:I2}(g)). Moduli
points $a=(x,J,P)$, the action $a\cdot(g,\alpha)$ and level isomorphisms are those of \S\ref{p8:mod:ss:moduli-points}, formed with $\tau_0=\Psi_{v_0}$. $\varphi$ is a regular
Hecke function of level $\mathfrak N$ (\cref{p8:seed:def:hecke}); for each coset $q$ in its (finite) support a representative $g_q\in\sGU^+$ is fixed (possible by (Hf1), as
$\sGU^+K=\sGU^+$); $\alpha\in\cO_E^\nu$; $i$ is a level with $g_q\in s_i$ for all $q$ in the support (for instance any level containing the pairs $(1,g_q)$, by the definition
of $s_i$ in \cref{p8:mod:thm:I2}(c)). Put $u_q=m_{2\alpha}\circ p_{g_q}\colon\mathcal W_i\to\mathcal Z$ and
\[
S=\bigl\{(q,y):\varphi(q)\ne0,\ y\in\mathcal W_i(\C),\ \pi(y)=u_q(y)\bigr\},
\]
the set of coincidences of the family $(u_q)_q$ with $\pi$, weighted by $\varphi$.

\begin{lemma}[\GeometryTag{GEO}\enspace Coincidences in terms of moduli points]\label{p8:sd2:lem:coinc}
Let $a=(x,J,P)$ be a moduli point and $g\in s_i$. Then $\pi[a]_i=m_{2\alpha}p_g[a]_i$ if and only if there is $z\in\Gamma$ with
\textup{(1)} $x^{-1}z^{-1}xK=gK$; \textup{(2)} $\Psi_{v_0}(z)J\Psi_{v_0}(z)^{-1}=J$; \textup{(3)} $P_j\in\tSol(x,z,\alpha_j)$ for $j=1,\dots,\nu$.
These say that $z$ is a level-$K$ isomorphism $a\cdot(g,2\alpha)\to a$.
\end{lemma}
\begin{proof}
By \cref{p8:mod:thm:I2}(f),(c), $m_{2\alpha}p_g[a]_i=\pi[a\cdot(g,2\alpha)]_i=[a\cdot(g,2\alpha)]$ and $\pi[a]_i=[a]$, and by \cref{p8:mod:thm:I3}(ii) these agree iff there is a level-$K$
isomorphism $z\colon a\cdot(g,2\alpha)=(xg,J,(2\alpha_jP_j)_j)\to a$, i.e.\ $x^{-1}z\,xg\in K$, $\Psi_{v_0}(z)J\Psi_{v_0}(z)^{-1}=J$ and $z(2\alpha_jP_j)-P_j\in L_x$. The first condition is
$gK=(x^{-1}zx)^{-1}K$, which is (1); the last is $-(1-2\alpha_jz)P_j\in L_x$, which is (3).
\end{proof}

\begin{definition}[Fixed pairs]\label{p8:sd2:def:fixed}
A \emph{fixed pair} of the moduli point $a=(x,J,P)$ is $(z,\mu)\in\Gamma\times[a]$ with $\varphi(x^{-1}z^{-1}xK)\ne0$, $J=R_\mu(z)$, and $P_j\in\tSol(x,z,\alpha_j)$ for all $j$.
Its \emph{coset} is $x^{-1}z^{-1}xK$ and its \emph{class} is the class of the triple $(xK,z,\mu)$ in $\Gamma\backslash\sT$.
\end{definition}

\begin{lemma}[\GeometryTag{GEO}\enspace Marked reflections]\label{p8:sd2:lem:refl}
Let $z\in\Gamma$ with $\sch z$ separable. \textup{(a)} Each $R_\mu(z)$ is a reflection in the sense of \S\ref{p8:mod:ss:moduli-points}(b). \textup{(b)} A reflection $J$ with
$\Psi_{v_0}(z)J\Psi_{v_0}(z)^{-1}=J$ equals $R_\mu(z)$ for exactly one $\mu\in[a]$.
\end{lemma}
\begin{proof}
Write $\Psi_{v_0}(z)=hDh^{-1}$ with $D$ diagonal with entries $r_1,\dots,r_a$, the listed (distinct) roots. Then $R_\mu(z)=h\,\mathrm{diag}(s_\mu)h^{-1}$, $s_\mu(\mu)=1$, $s_\mu(k)=-1$ for $k\ne\mu$
(\cref{p8:seed:sec}, after \cref{p8:seed:def:neat}). (a) With $u=2he_\mu$ and $w^{\mathsf T}=e_\mu^{\mathsf T}h^{-1}$, $w^{\mathsf T}u=2$ and $uw^{\mathsf T}-1=h(2e_\mu e_\mu^{\mathsf T}-1)h^{-1}=R_\mu(z)$. (b) $h^{-1}Jh$
commutes with $D$, whose entries are distinct, so it is diagonal. If $J=uw^{\mathsf T}-1$ with $w^{\mathsf T}u=2$, then $J^2=1$ and $\tr J=2-a$, so $J$ has the eigenvalue $1$ once and $-1$
with multiplicity $a-1$; hence $h^{-1}Jh=\mathrm{diag}(s_\mu)$ for exactly one $\mu$.
\end{proof}

\begin{lemma}[\GeometryTag{GEO}\enspace Fixed pairs: existence, uniqueness, transport, value at $1$]\label{p8:sd2:lem:fixed}
Let $a=(x,J,P)$ be a moduli point.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $q$ is in the support of $\varphi$ and $(q,[a]_i)\in S$, then $a$ has exactly one fixed pair with coset $q$.
\item Two fixed pairs of $a$ with the same class are equal.
\item If $(z,\mu)$ is a fixed pair of $a$ and $w\in\Gamma$ is a level-$K$ isomorphism $a\to a'=(x',J',P')$, then $(wzw^{-1},\mu)$ is a fixed pair of $a'$, with the same class.
\item If $(z,\mu)$ is a fixed pair of $a$, then $\tlt_{2\alpha,\sch z,\mu}(1)=\prod_{j=1}^\nu[\tSol(x,z,\alpha_j):L_x]>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \cref{p8:sd2:lem:coinc} with $g=g_q$ there is $z$ with (1)--(3). Then $\varphi(x^{-1}z^{-1}xK)=\varphi(q)\ne0$, so $\sch z$ is separable (regularity), and by \cref{p8:sd2:lem:refl}(b)
$J=R_\mu(z)$ for exactly one $\mu$: $(z,\mu)$ is a fixed pair with coset $q$. If $(z',\mu')$ is another one, $x^{-1}z'^{-1}xK=x^{-1}z^{-1}xK$ gives $x^{-1}zz'^{-1}x\in K$; and
$\Psi_{v_0}(zz'^{-1})$ fixes $J$, since $J=R_\mu(z)=R_{\mu'}(z')$ is a polynomial in $\Psi_{v_0}(z)$ and in $\Psi_{v_0}(z')$. As $(x,J)$ is a signed frame, neatness gives $z=z'$, and then
$\mu=\mu'$ by \cref{p8:sd2:lem:refl}(b).
(b) If $(xK,z,\mu)$ and $(xK,z',\mu')$ are in one $\Gamma$-orbit, there is $w\in\Gamma$ with $wxK=xK$, $wz'w^{-1}=z$, $\mu'=\mu$. Then $x^{-1}wx\in K$ and
$\Psi_{v_0}(w)J\Psi_{v_0}(w)^{-1}=R_\mu(wz'w^{-1})=R_\mu(z)=J$ (transport formula for $R_\mu$, \cref{p8:seed:sec} \S\ref{p8:seed:sec:setting}); neatness gives $w=1$.
(c) $k=x'^{-1}wx\in K$. The coset of $(wzw^{-1},\mu)$ at $a'$ is $x'^{-1}wz^{-1}w^{-1}x'K=k(x^{-1}z^{-1}x)k^{-1}K$, at which $\varphi$ has the value $\varphi(x^{-1}z^{-1}xK)\ne0$ by (Hf2).
$J'=\Psi_{v_0}(w)R_\mu(z)\Psi_{v_0}(w)^{-1}=R_\mu(wzw^{-1})$. Since $k\in\GL_a(\Ohat)$, $wL_x=E^a\cap x'k\Ohat^a=L_{x'}$, so $w\tSol(x,z,\alpha_j)=\tSol(x',wzw^{-1},\alpha_j)$; and
$L_{x'}\subseteq\tSol(x',wzw^{-1},\alpha_j)$ by \cref{p8:sd2:lem:index} (the coset lies in $\sGU^+$ by (Hf1), so $x'^{-1}wzw^{-1}x'$ is integral). Hence
$P'_j=wP_j-(wP_j-P'_j)\in\tSol(x',wzw^{-1},\alpha_j)$. The triples $(xK,z,\mu)$ and $(x'K,wzw^{-1},\mu)=w\cdot(xK,z,\mu)$ (as $wxK=x'K$) have the same class.
(d) $\varphi(x^{-1}z^{-1}xK)\ne0$ gives $x^{-1}z^{-1}x\in\sGU^+$ (Hf1), so $x^{-1}zx$ is integral and \cref{p8:sd2:lem:index} applies. At $X=1$: $L_\mu(r_\mu)=1$, every member of
$\tLie_\sigma$ becomes the corresponding root of $\sigma(\sch z)$, and $\prod_\rho(1-\sigma(2\alpha_j)\rho)=\det(1-\sigma(2\alpha_j)\sigma(z))=\sigma(\det(1-2\alpha_jz))$ (the roots $\rho$ of
$\sigma(\sch z)$, with multiplicity, are the eigenvalues of $\sigma(z)$). The product over $\sigma$ is $[\tSol(x,z,\alpha_j):L_x]$ by \cref{p8:sd2:lem:index}.
\end{proof}

\subsection{The fibres over a class}\label{p8:sd2:sec:fibres}
For each $y\in\mathcal W_i(\C)$ choose a moduli point $a_y=(x_y,J_y,P_y)$ with $[a_y]_i=y$ (\cref{p8:mod:thm:I2}(f)). For $s=(q,y)\in S$ let $t_s=(z_s,\mu_s)$ be the fixed pair of $a_y$ with
coset $q$ (\cref{p8:sd2:lem:fixed}(a)), and $\kappa(s)\in\Gamma\backslash\sT$ its class. For a moduli point $a=(x,J,P)$ with a fixed pair $(z,\mu)$ choose a representative $\tilde u\in V^\nu$ of every
$u\in Q_a=\prod_{j=1}^\nu\tSol(x,z,\alpha_j)/L_x$, and put
\[
\Theta_a\colon Q_a\times\Delta_i\to\mathcal W_i(\C),\qquad (u,\delta)\mapsto\delta\bigl([(x,J,\tilde u)]_i\bigr).
\]
$(x,J,\tilde u)$ is a moduli point ($(x,J)$ is the same signed reflection frame), and $(z,\mu)$ is a fixed pair of it.

\begin{proposition}[\GeometryTag{GEO}\enspace Fibres]\label{p8:sd2:prop:fibres}
Let $a=(x,J,P)$ be a moduli point with a fixed pair $(z,\mu)$, of class $c$. Then $\Theta_a$ is injective, and $s\mapsto y$ is a bijection from $\{s=(q,y)\in S:\kappa(s)=c\}$ onto the image of
$\Theta_a$. In particular this set has $\tlt_{2\alpha,\sch z,\mu}(1)\cdot|\Delta_i|$ elements, and it is non-empty.
\end{proposition}
\begin{proof}
We use: $\pi\circ\delta=\pi$ for $\delta\in\Delta_i$, and $\Delta_i$ acts simply transitively on the fibres of $\pi$ on complex points (\cref{p8:mod:thm:I2}(b),(e)); and $\pi[b]_i=\pi[b']_i$ iff
there is a level-$K$ isomorphism $b\to b'$ (\cref{p8:mod:thm:I2}(c), \cref{p8:mod:thm:I3}(ii)).

\emph{$\Theta_a$ is injective.} If $\delta[(x,J,\tilde u)]_i=\epsilon[(x,J,\tilde v)]_i$, applying $\pi$ gives a level-$K$ isomorphism $w\colon(x,J,\tilde u)\to(x,J,\tilde v)$: $x^{-1}wx\in K$ and
$\Psi_{v_0}(w)$ fixes $J$, so $w=1$ (neatness), and then $\tilde u_j-\tilde v_j\in L_x$, so $u=v$ and $\tilde u=\tilde v$. Now $\delta$ and $\epsilon$ map the point $[(x,J,\tilde u)]_i$ to
the same point, so $\delta=\epsilon$ (free action).

\emph{Into the image.} Let $s'=(q',y')\in S$ with $\kappa(s')=c$; write $a'=a_{y'}=(x',J',P')$ and $t_{s'}=(z',\mu')$. Equality of classes gives $w\in\Gamma$ with $wx'K=xK$,
$wz'w^{-1}=z$, $\mu'=\mu$. Then $w$ is a level-$K$ isomorphism $a'\to a''=(x,J,(wP'_j)_j)$: $x^{-1}wx'\in K$, $\Psi_{v_0}(w)J'\Psi_{v_0}(w)^{-1}=R_\mu(wz'w^{-1})=R_\mu(z)=J$, and the
markers correspond exactly. By \cref{p8:sd2:lem:fixed}(c), $(z,\mu)$ is a fixed pair of $a''$, so $wP'_j\in\tSol(x,z,\alpha_j)$. Let $u$ be the class of $(wP'_j)_j$ in $Q_a$; the identity is a
level-$K$ isomorphism $a''\to(x,J,\tilde u)$. So $\pi(y')=\pi[a']_i=\pi[(x,J,\tilde u)]_i$, and $y'=\delta[(x,J,\tilde u)]_i$ for some $\delta\in\Delta_i$.

\emph{Injective.} If $s'=(q',y)$ and $s''=(q'',y)$ in $S$ both have class $c$, then $t_{s'}$ and $t_{s''}$ are fixed pairs of the same moduli point $a_y$ with the same class, so they are equal
(\cref{p8:sd2:lem:fixed}(b)), and so are their cosets $q'=q''$.

\emph{Onto the image.} Let $y''=\delta[(x,J,\tilde u)]_i$ and $a''=a_{y''}$. Then $\pi[a'']_i=\pi(y'')=\pi[(x,J,\tilde u)]_i$, so there is a level-$K$ isomorphism $w\colon(x,J,\tilde u)\to a''$.
By \cref{p8:sd2:lem:fixed}(c), $(wzw^{-1},\mu)$ is a fixed pair of $a''$ of class $c$; let $q''$ be its coset, in the support of $\varphi$. Conditions (1)--(3) of \cref{p8:sd2:lem:coinc} hold
for $a''$, $g_{q''}$ and $wzw^{-1}$ (for (2): $J''=R_\mu(wzw^{-1})$ commutes with $\Psi_{v_0}(wzw^{-1})$), so $s''=(q'',y'')\in S$, and $t_{s''}=(wzw^{-1},\mu)$ by uniqueness
(\cref{p8:sd2:lem:fixed}(a)); so $\kappa(s'')=c$.

\emph{Count.} $|Q_a|=\tlt_{2\alpha,\sch z,\mu}(1)$ by \cref{p8:sd2:lem:fixed}(d) (applied to $a$; the index does not depend on $P$), and $Q_a\times\Delta_i\neq\emptyset$.
\end{proof}

\subsection{The fixed-point sum is the marked count}\label{p8:sd2:sec:count}
\begin{theorem}[\NumberTag{ALG}\enspace Fixed-point sum $=|\Delta_i|\cdot$ marked count]\label{p8:sd2:thm:count}
Under the standing assumptions, let $h\in\N$ and suppose
\begin{quote}
\textup{(G)} if every coincidence $(q,y)\in S$ is simple \textup{(}for $(u_q,\pi)$, \cref{p8:wh:def:simple}\textup{)}, then $S$ is finite and
$\sum_{(q,y)\in S}\varphi(q)\,e_h(u_q,\pi;y)=0$.
\end{quote}
Then every coincidence is simple, $\sterm_\smk(\cdot\,;1)$ has finite support on $\Gamma\backslash\sT$, and
\[
|\Delta_i|\cdot\sS_\smk(\varphi,\omega_{2\alpha,h})=\sum_{(q,y)\in S}\varphi(q)\,e_h(u_q,\pi;y)=0 .
\]
Consequently, if \textup{(G)} holds for every $\alpha\in\cO_E^\nu$ (at a level $i=i(\alpha)$ as above), then $\varphi$ is $(\nu,h)$-null.
\end{theorem}
\begin{proof}
\emph{Simplicity and local terms.} Let $s=(q,y)\in S$, $a=a_y=(x,J,P)$, $t_s=(z,\mu)$. By \cref{p8:sd2:lem:coinc}, $z$ is a level-$K$ isomorphism $a\cdot(g_q,2\alpha)\to a$; $\sch z$ is separable
and $J=R_\mu(z)$ is the marked reflection of $z$ at its $\mu$-th root. \cref{p8:mod:thm:I4} ( with $2\alpha$ in place of $\alpha$, $g=g_q\in s_i$) gives: $\pi$ is
étale at $y$, and with $K_y=(\dd\pi_y)^{-1}\circ\dd(u_q)_y$, $\tlt(t)=\tlt(0)\det(1-tK_y)$ for $\tlt=\tlt_{2\alpha,\sch z,\mu}$. By \cref{p8:sd2:lem:fixed}(d), $\tlt(1)\ne0$; hence $\tlt(0)\ne0$
and $\det(1-K_y)\neq0$: $y$ is a simple coincidence of $(u_q,\pi)$, and
\[
e_h(u_q,\pi;y)=\tcoef h\det(1-tK_y)/\det(1-K_y)=\tcoef h\tlt/\tlt(1).
\]
\emph{Finiteness.} By (G), $S$ is finite. If $\sterm_\smk(c;1)\ne0$ for the class $c$ of $(xK,z,\mu)$, then $x$ is a signed frame for $R_\mu(z)$ and $\varphi(x^{-1}z^{-1}xK)\ne0$, so $\sch z$ is
separable and $a=(x,R_\mu(z),0)$ is a moduli point (\cref{p8:sd2:lem:refl}(a)) with the fixed pair $(z,\mu)$ ($0\in\tSol$). By \cref{p8:sd2:prop:fibres}, $c=\kappa(s)$ for some $s\in S$. So the
support of $\sterm_\smk(\cdot\,;1)$ lies in the finite set $\kappa(S)$.

\emph{The sum.} For $s=(q,y)\in S$ with $a_y=(x,J,P)$ and $t_s=(z,\mu)$: $x$ is a signed frame for $J=R_\mu(z)$ and $x^{-1}z^{-1}xK=q$, so
$\sterm_\smk(\kappa(s);\omega_{2\alpha,h})=\varphi(q)\,\tcoef h\tlt_{2\alpha,\sch z,\mu}$. By \cref{p8:sd2:prop:fibres} the fibre $F(s)=\{s'\in S:\kappa(s')=\kappa(s)\}$ has $\tlt(1)|\Delta_i|$
elements. Hence $\sterm_\smk(\kappa(s);\omega_{2\alpha,h})/|F(s)|=\varphi(q)e_h(u_q,\pi;y)/|\Delta_i|$, and summing over $S$ fibre by fibre,
\[
\sS_\smk(\varphi,\omega_{2\alpha,h})=\sum_{c\in\kappa(S)}\sterm_\smk(c;\omega_{2\alpha,h})=\sum_{s\in S}\frac{\sterm_\smk(\kappa(s);\omega_{2\alpha,h})}{|F(s)|}=\frac1{|\Delta_i|}\sum_{(q,y)\in S}\varphi(q)\,e_h(u_q,\pi;y),
\]
which is $0$ by (G). (The first equality: the support of $\sterm_\smk(\cdot\,;\omega_{2\alpha,h})$ lies in that of $\sterm_\smk(\cdot\,;1)$, hence in $\kappa(S)$.) The last sentence of the theorem is
\cref{p8:sd2:def:null}.
\end{proof}

\emph{What \cref{p8:sd5:sec} must deliver.} (G) is the conclusion of \cref{p8:wh:thm:half} for $k=\C$, $W=\mathcal W_{i,\C}$, $Z=\mathcal Z_\C$, the family $(u_q)_q$ with coefficients
$b_q=\varphi(q)$, and $c=\pi$; its hypothesis (Hodge classes killed by $\sum_q\varphi(q)u_q^\sharp$ in degree $h$) is what \cref{p8:sd5:sec} must establish for $\varphi=\varphi_{b\,c(\tau)}$, at a
level $i$ with $g_q\in s_i$ for all $q$ in the support (the formal proof gives it at all large levels; one
large level containing the pairs $(1,g_q)$ suffices here).

\subsection{Remarks}\label{p8:sd2:sec:remarks}
\begin{remark}[Where ``$a$ odd'' enters]\label{p8:sd2:rem:odd}
The formal proof states these lemmas for odd $a$. In its sum over the marked eigenvalue and in its character formula the
hypothesis is used only through the parity identity: the formal proof writes the determinant factor as $(-c_0)^m$, which evaluates to
$(\prod_kt_k)^m$ only when $a$ is odd ($c_0\mapsto(-1)^a\prod t_k$). With $\tDet_m=((-1)^ac_0)^m$ (\cref{p8:sd2:def:schur}(b)), the same polynomial for odd $a$, these steps hold for
every $a$ (\cref{p8:sd2:prop:char,p8:sd2:prop:lagsum}); therefore in the occurrence argument's algebra the hypothesis is a
normalisation device and is removable. It is \emph{not} removable from \cref{p8:sd2:thm:vanish,p8:sd2:thm:occurs,p8:sd2:thm:coeff}(iv): their proofs use the seed count's
\cref{p8:seed:thm:main}, where odd rank is essential (\cref{p8:seed:rem:even}), and for even $a$ there are no moduli points at all (\cref{p8:mod:rem:odd}). \cref{p8:sd2:sec:count} uses no
parity.
\end{remark}

\begin{remark}[Frames of all forms in the genus]\label{p8:sd2:rem:genus}
Both sides of \cref{p8:sd2:thm:count} run over the frames of \emph{all} hermitian forms with the given signs at infinity that are locally (at every finite place) similar to the
standard form up to $\sZhat^\times$: a moduli point is a frame for \emph{some} $\beta$ (\S\ref{p8:mod:ss:moduli-points}(c)), and \cref{p8:mod:thm:I3} parametrises
all complex points of the moduli space by them, which is Kottwitz's union over $\ker^1$ of Shimura varieties (\cref{p8:mod:rem:kerone}); the marked count of \cref{p8:seed:sec} likewise
asks only that $x$ be a signed frame for $R_\mu(y)$ for some form (\cref{p8:seed:def:count}). This is needed: \cref{p8:seed:sec} matches the irreducible classes by replacing the form $\beta$ by
$\beta\delta(y)$ (\cref{p8:seed:prop:move}), in general a form not isometric to $\beta$. Had the geometry been a single Shimura variety (one hermitian space), the
coincidences would give a sub-sum of $\sS_\smk$, and \cref{p8:seed:sec} could not be applied to it.
\end{remark}

\begin{remark}[Relation to the literature]\label{p8:sd2:rem:lit}
The formal proof records the ``Transfer of eigensystems between unitary inner forms differing at a real place'' as a known input, citing Harris--Labesse
\cite[Thm.~2.1.2]{HarrisLabesse2004} and Labesse \cite[Thm.~5.4]{Labesse2011}. For the count, it names Goresky and MacPherson (the topological trace formula)
and Shimura (the trace formula for Hecke operators). Its coefficient-system lemma says that ``in the literature the same occurrence follows from the description, due to Labesse and
to M\oe glin--Waldspurger, of automorphic representations of unitary groups via $\mathrm{GL}_n$'' (as described in the formal proof). None of these
sources was opened for this text, and no step rests on them. In the standard route the weight is carried by a local system $\mathcal V_\xi$ on the Shimura variety and the
Lefschetz number is computed with coefficients in it; the formal proof uses only constant coefficients on the Kuga--Sato fibre powers and recovers the weight by the interpolation in
$\alpha$ of \cref{p8:sd2:prop:extract}. We make no claim about how the two computations are related term by term.
\end{remark}

\begin{remark}[Correspondence with the formal proof]\label{p8:sd2:rem:corr}

\emph{Nature of the correspondence.} (1) \Cref{p8:sd2:thm:count} is a \emph{strengthening} of the corresponding statement of the formal proof: \emph{weaker hypothesis, one $\alpha$ at a time, broader class
of functions}. The formal proof assumes that for all large levels $i$ and all $\alpha$ the family is null for \emph{every} second map $c$ and every choice of tangent polynomials; the theorem here assumes (G) for one $\alpha$, one level $i$ and $c=\pi$, with the intrinsic local terms of \cref{p8:wh:sec}, and concludes for that
$\alpha$; the formal proof's conclusion for all $\alpha$ is the last sentence. It is stated for Hecke functions with (Hf1), (Hf2), as \cref{p8:seed:sec} is (\cref{p8:seed:rem:corr}(1)); the formal proof's proof uses its
Hecke element only through these properties. (2) \Cref{p8:sd2:prop:char,p8:sd2:prop:lagsum}: \emph{broader}
(no parity of $a$; \cref{p8:sd2:rem:odd}): strengthenings of the formal proof's statements, which they are literally for odd $a$. (3) \Cref{p8:sd2:thm:coeff}: a reformulation of the formal proof's coefficient-system statement with the witnesses made
explicit ($\xi$, $\mu$, $A$, $\nu$ as in the formal proof's proof); (iii) is the formal proof's jump inequality with the equality used there. (4) \Cref{p8:sd2:lem:weyl}: the formal proof
proves the character formula itself, with the character identity built into its choice of the basis of the Weyl module; here it is
Green's theorem applied to Part~III's realisation. (5) \Cref{p8:sd2:thm:vanish,p8:sd2:thm:occurs}: the formal proof's statements, with the formal proof's Hecke algebra element; the definite trace
formula and the test function are inputs (D) and (T) from \cref{p8:sd8:thm:trace,p8:sd7:thm:test}. (6) The other statements are the formal proof's, up to notation.
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\VV}{V}
\providecommand{\Om}{\Omega}
\providecommand{\sGU}{\mathrm{GU}}
\providecommand{\sKN}{K(\mathfrak N)}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\sterm}{\mathrm t}
\providecommand{\sS}{\mathrm S}
\providecommand{\smk}{\mathrm{mk}}
\newcommand{\fvH}{\mathcal H}
\newcommand{\fvLeg}{\mathrm{Leg}}
\newcommand{\fvS}{\mathcal S}
\newcommand{\fvHecke}{\mathcal H}
\newcommand{\fvvt}{\vartheta}

\section{Hecke eigenquotients and jump control}\label{p8:sd5:sec}

This section proves the eigenquotient and jump statements of the seed argument (the automorphic core of the seed case), in the notation of \cref{p8:seed:sec,p8:sd2:sec}. For any system $\theta$ of complex numbers indexed by the Hecke letters at the safe places, the largest quotient $V_\theta$ of the $\ell$-adic cohomology of the Kuga--Sato variety on which the Hecke operators act by $\iota\theta$ is a continuous representation of $G_E$ (\cref{p8:sd5:lem:eq}) which, at every safe place $w$ not above the auxiliary prime $\ell_1$, is unramified or crystalline and is killed by the Hecke polynomial at geometric Frobenius elements (\cref{p8:sd5:prop:local}), and has every weight $h$ in which $\theta$ occurs (\cref{p8:sd2:def:occurs}) as a Hodge--Tate jump at the embedding $\tau_0$ (\cref{p8:sd5:thm:jumps}). Together: \cref{p8:sd5:thm:main}, with the quantifier over safe places restricted as in \cref{p8:mod:sec}. The section also proves: the Hecke operators on cohomology, their commutation, and the deep-level identity for words (\S\ref{p8:sd5:sec:hecke}); the passage ``a Hecke combination kills the vectors of Hodge--Tate weight $h$ $\Rightarrow$ the family is $(\nu,h)$-null'' (\cref{p8:sd5:prop:null}), which \emph{delivers} the hypothesis of \cref{p8:wh:sec}'s \cref{p8:wh:thm:half} and the hypothesis (G) of \cref{p8:sd2:thm:count}, at one explicit level containing the pairs $(1,g_q)$; and ``no jump $\Rightarrow$ a killing Hecke combination'' (\cref{p8:sd5:lem:combination,p8:sd5:lem:nojump}). The Hecke-element properties (H1) and (H3) used here are supplied by \cref{p8:sd9:lem:tau}(c), (d). The argument uses the model, cohomology, congruence, crystalline, Lefschetz, and local-data results cited in \cref{p8:sd5:thm:main}; its local clauses hold at safe places not above $\ell_1$.

\phantomsection\label{p8:sd5:sec:intro}
\Cref{p8:sd2:sec:occurs} shows that the Hecke eigenvalues $\theta$ of a test eigenform \emph{occur} in certain weights $h$ (\cref{p8:sd2:thm:coeff}(iv)): no
combination $p$ of Hecke words with $p(\theta)=1$ makes all $b\,p$ null for the marked count. \Cref{p8:sd2:sec:count} shows that nullity in weight $h$ follows from the
vanishing of a holomorphic Lefschetz sum on one deep level of the Kuga--Sato tower (\cref{p8:sd2:thm:count}). The eigenquotient argument closes the circle on the Galois
side. The representation is the largest quotient $V_\theta$ of $\Qlbar\otimes\bigoplus_n\VV^n(\mathcal Z_E)$ on which every Hecke operator $T(s)$ acts by
$\iota\theta(s)$. Its local properties away from the jumps pass to it from the cohomology (\S\ref{p8:sd5:sec:local}). For the jumps the argument is by
contradiction: if $h$ were not a jump of $V_\theta$ at the embedding $\tau_0$, a combination $c$ of Hecke words with $c(\iota\theta)=1$ would kill all vectors of
Hodge--Tate weight $h$ in the cohomology (\cref{p8:sd5:lem:nojump}); through the Hodge--Tate link I11 the same combination kills the Hodge classes of
degree $h$ on the covers, so every $b\,c(\tau)$ is null (\cref{p8:sd5:prop:null}), against occurrence. The dimension of $V_\theta$, the other embeddings
and the multiplicities are not controlled; that is the rank cut of \cref{p8:sd6:sec:cut}.

Every normalisation through which a Hodge--Tate weight could move is fixed in \S\ref{p8:sd5:sec:setting} and checked in
\cref{p8:sd5:rem:shift}.

\subsection{Setting, conventions, and inputs}\label{p8:sd5:sec:setting}
\emph{Standing assumptions.} (S1) $E$, $K_0$, the CM type with base place $(\Psi,v_0)$ and $\tau_0=\Psi_{v_0}$ are those of \S\ref{p8:mod:ss:fields}, with \eqref{p8:mod:eq:CM}; $E$ is regarded as a subfield of $\C$ through $\tau_0$, and complex points of the models are taken
through $\tau_0$. $a\ge1$ is the rank of \cref{p8:mod:sec} (odd in the seed, \cref{p8:mod:rem:odd}), $\nu\ge1$ the number of Kuga--Sato factors, $d$ the
relative dimension of the Kuga--Sato variety (\cref{p8:mod:thm:I1}). The counts and the Hecke algebra are those of \cref{p8:seed:sec,p8:sd2:sec}, formed with $\Psi$.
(S2) $\mathfrak N\neq0$ lies in a split place $w_1$ of prime norm $\ell_1>[E:\Q]+1$ (\cref{p8:mod:rem:neat}). Then (Neat$_w$) of \cref{p8:mod:thm:I1}
holds at every safe place $w$ not above $\ell_1$, and $\mathfrak N$ is neat in the seed count's sense (\cref{p8:seed:def:neat}; \cref{p8:mod:lem:neat}, for rational rigidity).
$\fvS$ is the set of safe places (\cref{p8:mod:def:safe}) and $\fvS^\circ\subseteq\fvS$ the subset of those not above $\ell_1$. For $w\in\fvS^\circ$ the
models $\mathcal Z_w$, $\mathcal W_{w,i}$ of \cref{p8:mod:thm:I1,p8:mod:thm:I2} exist. (S3) $\mathcal Z_E$, $\mathcal W_{i,E}$, the legs $p_g$ ($g\in s_i$), the
multiplications $m_\alpha$ and the deck groups $\Delta_i$ are the generic-fibre objects, independent of $w$ (\cref{p8:mod:rem:onebase}(2),(3)); $\pi_i=p_1$.
(S4) $\ell$ is any prime and $\iota\colon\C\to\Qlbar$ a field isomorphism. $\Om$, $G_E=\Gal(\Om/E)$, places $A$ of $\Om$, $D_A\supseteq I_A$, and
$\ell$-adic local data $(e,j)$ at $A$ are as in \S\ref{p8:coh:sec:setting}; these are the local data of \S\ref{p8:subsec:data} with $\Om$ for $\Qbar$.
For $g\in G_{\Ql}$ we write $\sigma_{e,g}=\iota^{-1}\circ g^{-1}\circ e|_E$, the complex embedding attached in \S\ref{p8:subsec:data} to $(e,j)$ and $g$.
(S5) $\theta\colon\fvS\times\N\to\C$ is any function, and $\fvvt=\iota\circ\theta$.

\emph{Cohomology.} For a proper $E$-scheme $Y$ put $\VV^n(Y)=\Ql\otimes_{\Z_\ell}\varprojlim_mH^n_\et(Y\times_E\Spec\Om,\Z/\ell^m)$ with
$\rho_Y(g)=(\mathrm{id}_Y\times\Spec g)^*$; this is the $\VV^n$ of \S\ref{p8:coh:sec:setting} for any model of $Y$, as it depends only on the generic fibre.
We write $\VV^n=\VV^n(\mathcal Z_E)$, $\rho=\rho_{\mathcal Z_E}$, and use $0\le n\le2d$. From \cref{p8:coh:sec:setting} we use: $\VV^n(Y)$ is finite-dimensional,
$g\mapsto f(\rho_Y(g)x)$ is continuous for $\Ql$-linear $f$ into $\Qlbar^{N}$, and $u^*\rho_Y(g)=\rho_W(g)u^*$ (\cref{p8:coh:prop:fin}); $\pi_i^*$ is
injective and its image contains the $\Delta_i$-invariants (\cref{p8:coh:prop:descent}, applicable by \ref{p8:coh:A2}, i.e.\ \cref{p8:mod:thm:I2}(e),(g)).

\emph{Hecke elements and words.} As in \cref{p8:sd2:sec:occurs} (\S\ref{p8:sd2:sec:occurs}, Input~H): for $w\in\fvS$, $k_w=\cO_E/w$, a subspace $C\subseteq k_w^a$ and
$g_C=$ the inverse Hecke isogeny associated with $(w,C)$ as in \cref{p8:mod:lem:heckelegs}, $\tau_{w,j}=\sum_{\dim C=j}[g_C]\in\C[\GL_a(\Af)]$. A \emph{letter} is $s=(w,j)\in\fvS\times\N$; a \emph{word}
is a finite sequence $L=(s_1,\dots,s_r)$ of letters, $\tau_L=\tau_{s_1}\cdots\tau_{s_r}$, $\theta(L)=\prod_t\theta(s_t)$. $K=\sKN$, $\fvHecke(\mathfrak N)$ is
the formal proof's Hecke algebra (\S\ref{p8:sd2:sec:vanish}), and $\varphi_b$ the coset function of $b\in\C[\GL_a(\Af)]$, $\varphi_b(tK)=\sum_{g\in tK}a_g$ for
$b=\sum a_g[g]$; $b\mapsto\varphi_b$ is $\C$-linear and $\varphi_{[g]}$ is the indicator of $gK$. We use, at \emph{every} safe place:
\begin{enumerate}[label=(H\arabic*)]
\item $\tau_{w,j}\in\fvHecke(\mathfrak N)$ (Input~H, (H1) of \cref{p8:sd2:sec:occurs}; \cref{p8:sd9:lem:tau}(c)). It is used only through: $b\,p\in\fvHecke(\mathfrak N)$ for $b\in\fvHecke(\mathfrak N)$ and $p$ a
combination of the $\tau_L$; and (Hf2) for $\varphi_{\tau_{w,j}}$, which says $\varphi_{\tau_{w,j}}(kq)=\varphi_{\tau_{w,j}}(q)$ for $k\in K$ ($ktK=(ktk^{-1})K$).
\item $g_C\in\sGU^+$ (Input~H, (H2) of \cref{p8:sd2:sec:occurs}, from \cref{p8:mod:lem:heckelegs}(a), stated for every safe place).
\item[(H3)] \emph{(Input from \cref{p8:sd9:lem:tau}(d).)} For letters $s,s'$: $\varphi_{\tau_s\tau_{s'}}=\varphi_{\tau_{s'}\tau_s}$. Equivalently, $\tau_s\tau_{s'}$ and $\tau_{s'}\tau_s$
have the same image on the trivial coset $[K]$ in the permutation representation on $\C[\GL_a(\Af)/K]$.
\end{enumerate}

\emph{Hodge--Tate weights and jumps (signs).} For a $\Ql$-representation $\VV'$ of $D_A$ and a local datum $(e,j)$, $y\in\Cl\otimes_{\Ql}\VV'$ has
\emph{Hodge--Tate weight $u$} if $(j(g)\otimes\rho(g))y=\chi(j(g))^{-u}y$ for all $g\in D_A$ (\ref{p8:coh:D4}; $\chi$ the cyclotomic character, $\Ql(-h)$
spanned by a vector of weight $h$). For a $\Ql$-space $\VV'$ with $D_A$-action, $\fvH_u(\VV')$ is the $\Qlbar$-space of $\Ql$-linear $f\colon\VV'\to\Cl$ such
that for each $x$, $f(\rho(g)x)=\chi(g)^{-u}j(g)(f(x))$ for $g$ near $1$ ($\Qlbar$ acting on values; for $c\in\Qlbar$ the condition for $cf$ holds for $g$
near $1$ fixing $c$). For a $\Qlbar$-space with $\Qlbar$-linear action and $\gamma\colon\Qlbar\to\Cl$, $\fvH_u(V,\gamma)$ is the space of
\cref{p8:ld:def:local}(iii), and $\dim_{\Qlbar}\fvH_u(V,\gamma)$ is the multiplicity of the jump $u$ at $\gamma$; for $\gamma=g|_{\Qlbar}$ it is attached to
$\sigma_{e,g}$ and is the multiplicity of \S\ref{p8:subsec:data}. The weights are matched through the whole chain as follows; each row is checked in
\cref{p8:sd5:rem:shift}.

\begin{center}\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}}
\toprule
object & weight $h$ means & fixed in\\
\midrule
occurrence of $\theta$ in weight $h$ & $h=z+\mu=\delta_m+l_{\sigma,j}$, $z\in J_{\tau_0}(\kappa)$ & \cref{p8:sd2:thm:coeff}(iii),(iv)\\
$(\nu,h)$-null & coefficient of $X^h$ in the local term & \cref{p8:sd2:def:null}\\
local term $e_h(u,c;y)$ & coefficient of $t^h$ in $\det(1-tA_y)/\det(1-A_y)$; pairs with $\Om^h$ & \cref{p8:wh:def:simple,p8:wh:thm:half}\\
Hodge class & $x\in H^k(\mathcal Z_E,\Om^h)$, $k\le d$ & \cref{p8:wh:thm:half}, \cref{p8:wh:cor:descent}\\
Hodge--Tate vector of $x$ & $(j(g)\otimes\rho(g))v=\chi(j(g))^{-h}v$, $v\in\Cl\otimes\VV^{k+h}$ & \cref{p8:cohB:thm:I11}(a)\\
Hodge--Tate form & $f(\rho(g)x)=\chi(g)^{-h}j(g)f(x)$ near $1$ & \cref{p8:coh:rem:I13forms}; \cref{p8:ld:def:local}(iii)\\
jump of $V_\theta$ & $\fvH_h(V_\theta,g|_{\Qlbar})\neq0$, at $\sigma_{e,g}=\tau_0$ & \S\ref{p8:subsec:data}; \cref{p8:sd5:thm:jumps}\\
$\varepsilon=g\circ\iota$ & $\varepsilon\circ\tau_0=e|_E$, i.e.\ $\sigma_{e,g}=\tau_0$ & \cref{p8:cohB:thm:I11}; \cref{p8:sd5:thm:jumps}\\
\bottomrule
\end{longtable}
\end{center}

\subsection{Hecke operators on the cohomology}\label{p8:sd5:sec:hecke}
For $w\in\fvS$ let $l(w)=\{(1,g_C):C\subseteq k_w^a\}$, a level by (H2); then $g_C\in s_{l(w)}$ and $1\in s_{l(w)}$ (\cref{p8:mod:thm:I2}(c)). For a level $i$ the set
$s_i$ is stable under left and right multiplication by $K$, so it is a union of cosets $gK$, and for such a coset $q$ we write $p_q=p_g$ ($g\in q$;
\cref{p8:mod:thm:I2}(c)).

\begin{lemma}[\NumberTag{AUT}\enspace The Hecke operators]\label{p8:sd5:lem:hecke}
For every letter $s=(w,j)$ and every $n$ there is a unique $\Ql$-linear $T(s)\colon\VV^n\to\VV^n$ with
\[
\pi_{l(w)}^*\circ T(s)=\sum_{\dim C=j}p_{g_C}^*\colon\ \VV^n\to\VV^n(\mathcal W_{l(w),E}).
\]
It commutes with $\rho(g)$ for every $g\in G_E$, and $T(w,j)=0$ for $j>a$. For a word $L=(s_1,\dots,s_r)$ put $T_L=T(s_1)\cdots T(s_r)$.
\end{lemma}
\begin{proof}
Let $i=l(w)$, $x\in\VV^n$ and $y=\sum_{\dim C=j}p_{g_C}^*x$. For $\delta\in\Delta_i$ with representative $\kappa\in K$, $p_q\circ\delta=p_{\kappa^{-1}q}$
(\cref{p8:mod:thm:I2}(b); $\kappa^{-1}q\subseteq s_i$), so
$\delta^*y=\sum_Cp_{\kappa^{-1}g_C}^*x=\sum_q\varphi_{\tau_s}(q)\,p_{\kappa^{-1}q}^*x=\sum_{q'}\varphi_{\tau_s}(\kappa q')\,p_{q'}^*x=y$, by (Hf2) for $\varphi_{\tau_s}$ (H1). By
\cref{p8:coh:prop:descent}, $y=\pi_i^*z$ for a unique $z$; put $T(s)x=z$, linear by uniqueness. For $g\in G_E$,
$\pi_i^*T(s)\rho(g)x=\sum_Cp_{g_C}^*\rho(g)x=\rho_{\mathcal W_{i,E}}(g)\sum_Cp_{g_C}^*x=\pi_i^*\rho(g)T(s)x$ (\cref{p8:coh:prop:fin}(c)); injectivity of $\pi_i^*$
gives $T(s)\rho(g)=\rho(g)T(s)$. For $j>a$ the sum is empty.
\end{proof}

\emph{Leg sums.} For a level $i$, a finitely supported $\beta\colon\GL_a(\Af)/K\to\C$ whose support consists of cosets contained in $s_i$, and
$X\in\End_{\Ql}(\VV^n)$ put
\[
\fvLeg_i(\beta;X)=\sum_q\beta(q)\otimes(p_q^*\circ X)\ \in\ \C\otimes_\Q\Hom_{\Ql}\bigl(\VV^n,\VV^n(\mathcal W_{i,E})\bigr).
\]
It is $\C$-linear in $\beta$ ($\C$ acting on the first factor). If $b=\sum a_g[g]$ with every $g$ ($a_g\neq0$) in $s_i$, grouping the $g$ by cosets gives
$\fvLeg_i(\varphi_b;X)=\sum_ga_g\otimes p_g^*X$.

\begin{lemma}[\NumberTag{AUT}\,\CombinatoricsTag{COMB}\enspace Words at a deep level]\label{p8:sd5:lem:words}
Let $b\in\C[\GL_a(\Af)]$ be supported on $\sGU^+$ and $L$ a word. There is a finite set $D(b,L)$ of pairs $(\mathfrak m,g)$ \textup{(}$0\neq\mathfrak m\in\cO_E$,
$g\in\sGU^+$\textup{)} such that for every level $i\supseteq D(b,L)$ and every $n$: every $g$ in the support of $b$ lies in $s_i$; every coset in the
support of $\varphi_{b\tau_L}$ is contained in $s_i$; and
\[
\fvLeg_i(\varphi_{b\tau_L};1)=\fvLeg_i(\varphi_b;T_L).
\]
\end{lemma}
\begin{proof}
Both sides and the support conditions are linear in $b$; so it suffices to treat $b=[g]$, $g\in\sGU^+$, and to put $D(b,L)=\bigcup_{a_g\ne0}D([g],L)$.
Induction on the length of $L$. For $L=\emptyset$ put $D([g],\emptyset)=\{(1,g)\}$; then $g\in s_i$ and both sides are $1\otimes p_g^*$. Let $L=sL'$ with
$s=(w,j)$. For each $C$ with $\dim C=j$, $gg_C\in\sGU^+$ by (H2) ($\sGU^+$ is a monoid). Let $D_g(w)$ be the finite set of pairs
$(\mathfrak m,g\kappa g')$, $(\bar\kappa,(\mathfrak m,g'))\in I_{l(w)}$, of \cref{p8:mod:thm:I2}(d) for $g$ and the level $l(w)$, and put
$D([g],L)=D_g(w)\cup\bigcup_{\dim C=j}D([gg_C],L')$. Let $i\supseteq D([g],L)$. By \cref{p8:mod:thm:I2}(d), $g\in s_i$ and there is
$f\colon\mathcal W_{i,E}\to\mathcal W_{l(w),E}$ with $p_q\circ f=p_{gq}$ for $q\in s_{l(w)}$; hence $p_{gg_C}=p_{g_C}\circ f$ and $p_g=\pi_{l(w)}\circ f$. Since
$[g]\tau_s=\sum_C[gg_C]$, we have $\varphi_{[g]\tau_L}=\sum_C\varphi_{[gg_C]\tau_{L'}}$, and by the induction hypothesis (applicable, as $i\supseteq D([gg_C],L')$) the
supports lie in $s_i$ and
\begin{align*}
\fvLeg_i(\varphi_{[g]\tau_L};1)&=\sum_C\fvLeg_i(\varphi_{[gg_C]};T_{L'})=1\otimes\Bigl(\sum_Cp_{gg_C}^*\Bigr)T_{L'}\\
&=1\otimes f^*\Bigl(\sum_Cp_{g_C}^*\Bigr)T_{L'}=1\otimes f^*\pi_{l(w)}^*T(s)T_{L'}=1\otimes p_g^*T_L,
\end{align*}
by \cref{p8:sd5:lem:hecke}; this is $\fvLeg_i(\varphi_{[g]};T_L)$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\,\NumberTag{GAL}\enspace Commutation]\label{p8:sd5:cor:comm}
For letters $s,s'$, $T(s)T(s')=T(s')T(s)$ on every $\VV^n$. Hence all $T_L$ commute with each other and with $\rho(G_E)$.
\end{corollary}
\begin{proof}
Let $i\supseteq D([1],(s,s'))\cup D([1],(s',s))$. Since $\fvLeg_i(\varphi_{[1]};X)=1\otimes\pi_i^*X$, \cref{p8:sd5:lem:words} and (H3) give
$1\otimes\pi_i^*T(s)T(s')=\fvLeg_i(\varphi_{\tau_s\tau_{s'}};1)=\fvLeg_i(\varphi_{\tau_{s'}\tau_s};1)=1\otimes\pi_i^*T(s')T(s)$. The map $M\to\C\otimes_\Q M$,
$m\mapsto1\otimes m$, is injective for a $\Q$-vector space $M$ (a $\Q$-basis of $\C$ containing $1$ splits it), and $\pi_i^*$ is injective
(\cref{p8:coh:prop:descent}).
\end{proof}

\subsection{The eigenquotient}\label{p8:sd5:sec:eq}
\begin{definition}[Eigenquotient]\label{p8:sd5:def:eq}
Let $\VV^\bullet=\bigoplus_{n=0}^{2d}\VV^n$ and $\mathcal V=\Qlbar\otimes_{\Ql}\VV^\bullet$. Let $S_\theta\subseteq\mathcal V$ be the $\Qlbar$-span of the vectors
$1\otimes T(s)x-\fvvt(s)(1\otimes x)$, $s$ a letter, $x\in\VV^n$, $0\le n\le2d$. Put $V_\theta=\mathcal V/S_\theta$ and $F_n\colon\VV^n\to V_\theta$,
$x\mapsto(1\otimes x)\bmod S_\theta$.
\end{definition}

\begin{lemma}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace Properties of the eigenquotient]\label{p8:sd5:lem:eq}
\textup{(a)} $V_\theta$ is a finite-dimensional $\Qlbar$-space spanned by the $F_n(x)$; each $F_n$ is $\Ql$-linear and $F_n\circ T(s)=\fvvt(s)F_n$.
\textup{(b)} \textup{(Universal property.)} If $M$ is a $\Qlbar$-vector space and $f_n\colon\VV^n\to M$ are $\Ql$-linear with $f_n\circ T(s)=\fvvt(s)f_n$ for all
$s$ and $n$, there is a unique $\Qlbar$-linear $\phi\colon V_\theta\to M$ with $\phi\circ F_n=f_n$.
\textup{(c)} There is a unique homomorphism $r_\theta\colon G_E\to\GL_{\Qlbar}(V_\theta)$ with $r_\theta(g)F_n(x)=F_n(\rho(g)x)$. In a $\Qlbar$-basis of $V_\theta$
\textup{(}of $N=\dim V_\theta$ elements; $N=0$ is allowed\textup{)} it is a continuous $\rho_\theta\colon G_E\to\GL_N(\Qlbar)$.
\end{lemma}
\begin{proof}
(a) $\dim_{\Qlbar}\mathcal V=\dim_{\Ql}\VV^\bullet<\infty$ (\cref{p8:coh:prop:fin}(a)); the $1\otimes x$ span $\mathcal V$; the relation holds by definition of $S_\theta$.
(b) The $\Qlbar$-linear extension $\tilde\phi(c\otimes x)=cf_n(x)$ on $\Qlbar\otimes\VV^n$ kills the generators of $S_\theta$, so it factors through $V_\theta$;
uniqueness by (a).
(c) $1\otimes\rho(g)$ is $\Qlbar$-linear on $\mathcal V$ and maps $1\otimes T(s)x-\fvvt(s)(1\otimes x)$ to $1\otimes T(s)\rho(g)x-\fvvt(s)(1\otimes\rho(g)x)$
(\cref{p8:sd5:lem:hecke}), so it preserves $S_\theta$; let $r_\theta(g)$ be the induced map. It is multiplicative, $r_\theta(1)=1$, hence invertible, and
unique by (a). Continuity: for $y=\sum_kc_kF_{n_k}(x_k)$ and any coordinate functional $\lambda$ of the basis, $g\mapsto\lambda(r_\theta(g)y)=\sum_kc_k\,
\lambda F_{n_k}(\rho(g)x_k)$ is continuous by \cref{p8:coh:prop:fin}(b) (applied to the $\Ql$-linear $\lambda\circ F_{n_k}$). So the entries of $\rho_\theta(g)$
are continuous, and so are those of $\rho_\theta(g)^{-1}=\rho_\theta(g^{-1})$.
\end{proof}
The eigenquotient does not depend on a group: restricted to $D_A$, $(V_\theta,F_n)$ is the formal proof's eigenquotient for the decomposition group as well. Through $j$, $V_\theta|_{D_A}$ is continuous (\cref{p8:sd5:lem:eq}(c)).

\subsection{Unramified, crystalline, and killed by the Hecke polynomial}\label{p8:sd5:sec:local}
For $w\in\fvS$ with $q_w=|k_w|$ let $\mu_j=(-1)^jq_w^{j(j-1)/2}$ and
\[
P_w(X)=\sum_{j=0}^a\mu_j\,\fvvt(w,j)\,X^{a-j}\in\Qlbar[X]
\]
(the polynomial of \S\ref{p8:subsec:data}, with parameters $(q_w,a,\iota\theta(w,\cdot))$ and $\lambda_j=\theta(w,j)$).

\begin{proposition}[\GeometryTag{HOD}\enspace Local clauses]\label{p8:sd5:prop:local}
Let $w\in\fvS^\circ$ and $A$ a place of $\Om$ over $w$.
\textup{(a)} If $\ell\notin w$, then $r_\theta(s)=1$ for $s\in I_A$.
\textup{(b)} If $(e,j)$ is a local datum at $A$, then $V_\theta|_{D_A}$ is crystalline at $(A,e,j)$.
\textup{(c)} Let $s\in D_A$ be a geometric Frobenius at $A$. If $\ell\notin w$, then $P_w(r_\theta(s))=0$. If $(e,j)$ is a local datum at $A$ and $(s,m)$ a Weil
pair, then $q_w=\ell^m$ and $P_w$ kills $(s,m)$ \textup{(}in the sense of \S\ref{p8:subsec:data}, with the linear Frobenius of \cref{p8:prop:localdata}(b)\textup{)}.
\end{proposition}
\begin{proof}
Throughout we use the model $\mathcal Z_w$ over $\cO_{E,(w)}$, which exists as $w\in\fvS^\circ$; $A\cap E$ is the valuation ring of $w$, so $A$ contains the
image of $\cO_{E,(w)}$, and $\VV^n(\mathcal Z_w)=\VV^n$.

(a) By \cref{p8:coh:prop:unram} for $Y=\mathcal Z_w$ (smooth and proper, \cref{p8:mod:thm:I1}; $\ell\in A^\times$), $\rho(s)=1$ on every $\VV^n$. Then
$r_\theta(s)F_n(x)=F_n(x)$, and the $F_n(x)$ span $V_\theta$.

(b) $\VV^n|_{D_A}$ is crystalline (\cref{p8:cohB:thm:I9}). The first paragraph of Step~7 in the proof of \cref{p8:cr:thm:I10} shows that a $\Qlbar$-space with
$D_A$-equivariant $\Ql$-linear maps from the $\VV^n$ whose images span it is crystalline; it uses nothing else about the eigenquotient. (In short: for
$c\in\Qlbar$, $1\otimes cF_n$ carries the $D_A$-fixed vectors of $\Bmax\otimes\VV^n$, which span by \ref{p8:coh:D1}, to $D_A$-fixed vectors, and the $cF_n(x)$
span $V_\theta$ additively.) This is crystallinity in the sense of \S\ref{p8:subsec:data} (\cref{p8:ld:lem:open}).

(c) \emph{Case $\ell\notin w$.} Apply \cref{p8:cong:thm:I8} (in its form over $\cO_{E,(w)}$) with $Y=\mathcal Z_w$, $W=\mathcal W_{w,l(w)}$, $u_C=p_{g_C}$,
$m_C=\mu_{\dim C}$, $e_C=a-\dim C$ and $g=s^{-1}$ (then $g(A)=A$ and $g(x)\equiv x^{q_w}$ modulo $\mathfrak m_A$); its hypothesis is \cref{p8:cong:thm:I5}
($q_w=p^f$, $p^{fe_C}=p^{(a-\dim C)f}$). It gives $\sum_C\mu_{\dim C}\,p_{g_C}^*\rho(s)^{a-\dim C}x=0$ in $\VV^n(\mathcal W_{l(w),E})$ for $x\in\VV^n$. Grouping by
$j=\dim C$ and using \cref{p8:sd5:lem:hecke}, $\pi_{l(w)}^*\sum_j\mu_jT(w,j)\rho(s)^{a-j}x=0$, so $\sum_j\mu_jT(w,j)\rho(s)^{a-j}=0$ on $\VV^n$. By
\cref{p8:sd5:lem:eq}(a),(c),
\[
P_w(r_\theta(s))F_n(x)=\sum_j\mu_j\fvvt(w,j)F_n(\rho(s)^{a-j}x)=F_n\Bigl(\sum_j\mu_jT(w,j)\rho(s)^{a-j}x\Bigr)=0,
\]
and the $F_n(x)$ span. \emph{Case of a local datum.} The residue field $k_A$ of $A$ is an algebraic closure of $k_w$ (the fraction field $\Om$ of $A$ is
algebraically closed), and $e$ induces an embedding of $k_A$ into $\overline{\mathbb F}_\ell$, hence an isomorphism. As $j(s)\circ e=e\circ s$ and $s^{-1}$
acts on $k_A$ as $x\mapsto x^{q_w}$, $j(s)^{-1}$ acts on $\overline{\mathbb F}_\ell$ as $x\mapsto x^{q_w}$ and also as $x\mapsto x^{\ell^m}$; so $\ell^m=q_w$, i.e.\
$m=f_w$. Now \cref{p8:cr:thm:I10}(c), on the main line through \cref{p8:crB:thm:I10}, gives that $P_w$ kills $(s,f_w)$. Its setting is ours: the
Hecke operators of \ref{p8:cr:H3} are those of \cref{p8:sd5:lem:hecke} at the level $l(w)$, and $P_\theta=P_w$. Its proof (Step~7) uses of the eigenquotient only
that the $F_n$ are $D_A$-equivariant and $\Ql$-linear, that their images span, and that $F_n\circ T(w,j)=\fvvt(w,j)F_n$ (\cref{p8:sd5:lem:eq}); that
$V_\theta$ is the largest quotient for \emph{all} safe letters, not only those at $w$, does not matter.
\end{proof}

\subsection{Killing the Hodge--Tate weight $h$ makes the family null}\label{p8:sd5:sec:null}
This is the step that turns the Galois-side statement into the hypothesis of the holomorphic Lefschetz formula, and so into the hypothesis (G) of
\cref{p8:sd2:sec:count}; it is the needed hypothesis in \cref{p8:sd2:thm:count}.

\begin{proposition}[\GeometryTag{HOD}\enspace Killing combinations give null families]\label{p8:sd5:prop:null}
Let $w\in\fvS^\circ$, $A$ a place over $w$, $(e,j)$ a local datum at $A$, and $\varepsilon\colon\C\to\Qlbar$ a field isomorphism with $\varepsilon\circ\tau_0=e|_E$.
Let $h\in\N$, $\mathcal L$ a finite set of words and $(c_L)_{L\in\mathcal L}$ in $\Qlbar$ such that for every $0\le n\le2d$ the operator
$c(T)=\sum_Lc_L\,(1\otimes T_L)$ of $\Cl\otimes_{\Ql}\VV^n$ kills every vector of Hodge--Tate weight $h$ for $D_A$. Put
$c(\tau)=\sum_L\varepsilon^{-1}(c_L)\,\tau_L$. Let $b\in\fvHecke(\mathfrak N)$ and $\varphi=\varphi_{b\,c(\tau)}$. Then $\varphi$ is a Hecke function of level
$\mathfrak N$, and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $i$ be a level containing $D(b,L)$ for all $L\in\mathcal L$ \textup{(}\cref{p8:sd5:lem:words}\textup{)} and the pairs $(1,g_q)$ for the representatives
$g_q\in\sGU^+$ of the cosets $q$ in the support of $\varphi$. Let $\alpha\in\cO_E^\nu$, $u_q=m_{2\alpha}\circ p_{g_q}$ and $\mathcal W_i=\mathcal W_{w,i}$. Then
the hypothesis \eqref{p8:wh:eq:null} of \cref{p8:wh:thm:half} holds for the field $\C$, $W=\mathcal W_{i,\C}$, $Z=\mathcal Z_\C$
\textup{(}base change along $\tau_0$\textup{)}, the family $(u_q)_q$ and the coefficients $b_q=\varphi(q)$; consequently \textup{(G)} of
\cref{p8:sd2:thm:count} holds at the level $i$ \textup{(}with $c=\pi$\textup{)}.
\item $\varphi$ is $(\nu,h)$-null \textup{(}\cref{p8:sd2:def:null}\textup{)}.
\end{enumerate}
\end{proposition}
\begin{proof}
$b\,c(\tau)\in\fvHecke(\mathfrak N)$ by (H1), so $\varphi$ is a Hecke function of level $\mathfrak N$ (the derivation after \cref{p8:seed:def:hecke}). As
$b\,c(\tau)=\sum_L\varepsilon^{-1}(c_L)\,b\tau_L$, $\varphi=\sum_L\varepsilon^{-1}(c_L)\varphi_{b\tau_L}$, and by \cref{p8:sd5:lem:words} every coset in the support of
$\varphi$ is contained in $s_i$, so $g_q\in s_i$ (also by $(1,g_q)\in i$).

(i) If $h>d$ the hypothesis \eqref{p8:wh:eq:null} is void. Let $h\le d$, $0\le k\le d$ and $x\in H^k(\mathcal Z_E,\Om^h)$. Apply \cref{p8:cohB:thm:I11} (with
$\sigma_\infty=\tau_0$, and the cover $\mathcal W_{w,i}$, projective over $\cO_{E,(w)}$ with smooth projective generic fibre, \cref{p8:mod:thm:I2}(a),(g)) to the
Hodge class $x'=m_{2\alpha,E}^*x\in H^k(\mathcal Z_E,\Om^h)$: there are $v\in\Cl\otimes\VV^{k+h}$ of Hodge--Tate weight $h$ for $D_A$, and an additive
$\Theta\colon\Cl\otimes\VV^{k+h}(\mathcal W_{i,E})\to H^k(\mathcal W_{i,\C},\Om^h)$ with $\Theta(cy)=\varepsilon^{-1}(c)\Theta(y)$ for $c\in\Qlbar$ and
$\Theta((1\otimes p_{g_q}^*)v)=(p_{g_q,E}^*x')_\C=(u_{q,E}^*x)_\C$ for every $q$. Hence
\begin{equation}\label{p8:sd5:eq:theta}
\sum_q\varphi(q)\,(u_{q,E}^*x)_\C=\Theta\Bigl(\sum_q\varepsilon(\varphi(q))\,(1\otimes p_q^*)v\Bigr).
\end{equation}
Let $\Lambda\colon\C\otimes_\Q\Hom_{\Ql}(\VV^{k+h},\VV^{k+h}(\mathcal W_{i,E}))\to\Cl\otimes\VV^{k+h}(\mathcal W_{i,E})$ be the additive map
$c\otimes f\mapsto\varepsilon(c)\,(1\otimes f)(v)$ (well defined, the expression being $\Q$-bilinear); $\Lambda(cX)=\varepsilon(c)\Lambda(X)$ for $c\in\C$. The
argument of $\Theta$ in \eqref{p8:sd5:eq:theta} is $\Lambda(\fvLeg_i(\varphi;1))$, and by linearity of $\fvLeg_i$ and \cref{p8:sd5:lem:words},
\begin{align*}
\Lambda(\fvLeg_i(\varphi;1))&=\sum_Lc_L\,\Lambda(\fvLeg_i(\varphi_{b\tau_L};1))=\sum_Lc_L\,\Lambda(\fvLeg_i(\varphi_b;T_L))\\
&=\sum_q\varepsilon(\varphi_b(q))\,(1\otimes p_q^*)\Bigl(\sum_Lc_L(1\otimes T_L)v\Bigr)=0,
\end{align*}
because $1\otimes p_q^*$ is $\Cl$-linear and $c(T)v=0$ ($v$ has weight $h$). So the left side of \eqref{p8:sd5:eq:theta} vanishes for all $k\le d$ and all
$x$. By the interface paragraph of (\S\ref{p8:wh:sec:interface}), $(u_{q,E}^*x)_\C=u_q^\sharp(\varrho^\sharp x)$; so the hypothesis of
\cref{p8:wh:cor:descent} holds over $\C$ with $Z_0=\mathcal Z_E$, and hence \eqref{p8:wh:eq:null}. The other hypotheses of \cref{p8:wh:thm:half} hold:
$\mathcal Z_\C$ is smooth and projective, $\mathcal W_{i,\C}$ is smooth (\'etale over $\mathcal Z_\C$, \cref{p8:mod:thm:I2}(e),(g)) and proper, both of relative
dimension $d$, and the $u_q$, $\pi$ are morphisms. \Cref{p8:wh:thm:half} with $c=\pi$ says: if every coincidence $(q,y)$ with $\varphi(q)\ne0$ is simple, then
the set $S$ of such pairs is finite and $\sum_{(q,y)\in S}\varphi(q)e_h(u_q,\pi;y)=0$. This is (G) for the level $i$, the $g_q$ and $\alpha$ (the standing
assumptions of \S\ref{p8:sd2:sec:fixed} hold by (S1)--(S3) and the choice of $i$).

(ii) If $\varphi$ is not regular, it is null by definition. Otherwise, by (i) and \cref{p8:sd2:thm:count}, for every $\alpha$: $\sterm_\smk(\cdot\,;1)$ has finite
support and $\sS_\smk(\varphi,\omega_{2\alpha,h})=0$. The level $i$ does not depend on $\alpha$.
\end{proof}

\subsection{No jump gives a killing combination}\label{p8:sd5:sec:nojump}
\begin{lemma}[\NumberTag{LIN}\enspace Combinations of words]\label{p8:sd5:lem:combination}
Let $k$ be a field, $H$ a finite-dimensional $k$-space, $(\Phi_s)_{s\in\Sigma}$ pairwise commuting endomorphisms of $H$ and $\lambda\colon\Sigma\to k$. For a word
$L=(s_1,\dots,s_r)$ put $\Phi_L=\Phi_{s_1}\cdots\Phi_{s_r}$ and $\lambda(L)=\prod_t\lambda(s_t)$. If no $h\neq0$ in $H$ has $\Phi_sh=\lambda(s)h$ for all $s$,
there are a finite set $\mathcal L$ of words and $c_L\in k$ with $\sum_Lc_L\lambda(L)=1$ and $\sum_Lc_L\Phi_L=0$.
\end{lemma}
\begin{proof}
Let $\mathcal A\subseteq\End_k(H)$ be the (commutative, finite-dimensional) subalgebra generated by the $\Phi_s$; it is spanned by the $\Phi_L$ ($\Phi_\emptyset=1$).
Let $\mathfrak a=\sum_s\mathcal A(\Phi_s-\lambda(s))$. As $\mathcal A$ is finite-dimensional, $\mathfrak a=\sum_{t=1}^r\mathcal A\,a_t$ with $a_t=\Phi_{s_t}-\lambda(s_t)$
for finitely many letters $s_1,\dots,s_r$. \emph{Claim: $1\in\mathfrak a$.} For $a\in\mathcal A$ write its characteristic polynomial as $X^{m_0}g(X)$ with
$g(0)\neq0$, put $m=\max(m_0,1)$, and choose $u,v\in k[X]$ with $uX^m+vg=1$ ($X^m$ and $g$ are coprime); then $e_a=v(a)g(a)\in\mathcal A$ satisfies $1-e_a=u(a)a^m\in\mathcal Aa$, $e_a(1-e_a)=(uv)(a)\,a^mg(a)=0$
(Cayley--Hamilton: $X^mg$ is a multiple of the characteristic polynomial), and $e_aH=\ker a^m$ (if $a^mh=0$ then $h=e_ah$; and $a^me_a=v(a)a^mg(a)=0$). If $1\notin\mathfrak a$, then
$1-e_{a_1}\cdots e_{a_r}=\sum_te_{a_1}\cdots e_{a_{t-1}}(1-e_{a_t})\in\mathfrak a$ forces $\eta:=e_{a_1}\cdots e_{a_r}\neq0$. As the $e_{a_t}$ are commuting
idempotents, $H_0:=\eta H=\bigcap_t\ker a_t^{m_t}\neq0$; it is stable under $\mathcal A$, and the $a_t$ act on it as commuting nilpotent operators. Commuting
nilpotents on a nonzero space have a common nonzero kernel vector (the kernel of $a_1|_{H_0}$ is nonzero and stable under the others; induct). So some
$h\neq0$ has $a_th=0$ for all $t$, hence $\mathfrak ah=0$ and $\Phi_sh=\lambda(s)h$ for all $s$, against the hypothesis. So $1\in\mathfrak a$: there are
$b_t=\sum_L\beta_{t,L}\Phi_L$ with $1=\sum_tb_t(\Phi_{s_t}-\lambda(s_t))$. Put $c=[\emptyset]-\sum_{t,L}\beta_{t,L}\bigl([Ls_t]-\lambda(s_t)[L]\bigr)$ as a formal
combination of words ($Ls_t$ the concatenation). Its value at $\Phi$ is $1-\sum_tb_t(\Phi_{s_t}-\lambda(s_t))=0$ (the $\Phi_s$ commute, so $\Phi_{Ls_t}=\Phi_L\Phi_{s_t}$), and its
value at $\lambda$ is $1-\sum\beta_{t,L}(\lambda(L)\lambda(s_t)-\lambda(s_t)\lambda(L))=1$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace No jump gives a killing combination]\label{p8:sd5:lem:nojump}
Let $w\in\fvS^\circ$, $A$ a place over $w$, $(e,j)$ a local datum at $A$, $g\in G_{\Ql}$, $\gamma=g|_{\Qlbar}$ and $u\in\Z$. If $\fvH_u(V_\theta,\gamma)=0$
\textup{(}$D_A$ acting through $r_\theta$\textup{)}, then there are a finite set $\mathcal L$ of words and $c_L\in\Qlbar$ with
$\sum_Lc_L\,g(\fvvt(L))=1$ such that for every $0\le n\le2d$, $c(T)=\sum_Lc_L(1\otimes T_L)$ kills every $y\in\Cl\otimes_{\Ql}\VV^n$ of Hodge--Tate weight $u$
for $D_A$.
\end{lemma}
\begin{proof}
\emph{The space of forms.} By \cref{p8:cohB:thm:I9}, each $\VV^n|_{D_A}$ is crystalline. Let $H=\bigoplus_{n=0}^{2d}\fvH_u(\VV^n)$. Each $\fvH_u(\VV^n)$ is
finite-dimensional over $\Qlbar$: restriction $f\mapsto f|_{\VV^n}$ is a bijection from $\fvH_u(\Qlbar\otimes\VV^n,\mathrm{incl})$ onto $\fvH_u(\VV^n)$ (the step
``From $V$ to $V_L$'' in the proof of \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}, with $L=\Ql$, $V_L=\VV^n$, $g=1$), and the former space is finite-dimensional by
\ref{p8:ld:Q4} ($\Qlbar\otimes\VV^n$ is crystalline by \ref{p8:ld:Q1}, and continuous). For a letter $s$ let $\Phi_s(f)_n=f_n\circ T(s)$; as $T(s)$ is
$\Ql$-linear and commutes with $\rho(D_A)$, $\Phi_s$ is a $\Qlbar$-linear endomorphism of $H$, and the $\Phi_s$ commute (\cref{p8:sd5:cor:comm}); for a word
$L$, $\Phi_L(f)_n=f_n\circ T_L$ (by commutation).

\emph{No joint eigenvector for $g\circ\fvvt$.} Let $f\in H$ with $\Phi_sf=g(\fvvt(s))f$ for all $s$. Let $M$ be $\Cl$ with $\Qlbar$ acting through $\gamma$ ($c\cdot z=\gamma(c)z$). Each $f_n\colon\VV^n\to M$
is $\Ql$-linear ($\gamma$ is the identity on $\Ql$), and $f_n(T(s)x)=g(\fvvt(s))f_n(x)=\fvvt(s)\cdot f_n(x)$. By \cref{p8:sd5:lem:eq}(b) there is a $\Qlbar$-linear
$\phi\colon V_\theta\to M$, i.e.\ an additive $\phi\colon V_\theta\to\Cl$ with $\phi(cz)=\gamma(c)\phi(z)$, such that $\phi\circ F_n=f_n$. For $z=\sum_kc_kF_{n_k}(x_k)$ and
$g'\in D_A$ near $1$ (the intersection of the subgroups for the finitely many $x_k$ and of the stabilisers of the $\gamma(c_k)\in\Qlbar$, all open),
\[
\phi(r_\theta(g')z)=\sum_k\gamma(c_k)f_{n_k}(\rho(g')x_k)=\sum_k\gamma(c_k)\chi(g')^{-u}j(g')(f_{n_k}(x_k))=\chi(g')^{-u}j(g')(\phi(z)).
\]
So $\phi\in\fvH_u(V_\theta,\gamma)=0$, and $f_n=\phi\circ F_n=0$. By \cref{p8:sd5:lem:combination} (field $\Qlbar$, $\lambda=g\circ\fvvt$) there are $\mathcal L$ and
$c_L\in\Qlbar$ with $\sum_Lc_Lg(\fvvt(L))=1$ and $\sum_Lc_L\Phi_L=0$ on $H$.

\emph{$c(T)$ kills the vectors of weight $u$.} Fix $n$ and $y\in\Cl\otimes\VV^n$ of weight $u$. By \cref{p8:coh:prop:I13}(b) and \cref{p8:coh:rem:I13forms}
(through $j$, $D_A\cong G_K$) there are a $\Cl$-basis $y_1,\dots,y_N$ of $\Cl\otimes\VV^n$ with $y_l$ of weight $k_l$, and the coordinate forms
$f_l\colon\VV^n\to\Cl$ ($1\otimes x=\sum_lf_l(x)y_l$) satisfy $f_l(\rho(g')x)=\chi(g')^{-k_l}j(g')(f_l(x))$ for all $g'\in D_A$; so $f_l\in\fvH_{k_l}(\VV^n)$, and
the $\Cl$-linear extensions $\tilde f_l(c\otimes x)=cf_l(x)$ are the coordinate functionals of the basis. Put $z_l=\sum_Lc_L\,(f_l\circ T_L)$, a form in
$\fvH_{k_l}(\VV^n)$ ($T_L$ commutes with $\rho$; $\Qlbar$-multiples stay in the space). Then $\tilde f_l(c(T)y)=\tilde z_l(y)$, both sides being
$\sum_ie_i\sum_Lc_Lf_l(T_Lx_i)$ for $y=\sum_ie_i\otimes x_i$. If $k_l=u$, then $z_l$ is the $n$-component of $\sum_Lc_L\Phi_L(f)$ for $f\in H$ with
$f_n=f_l$ and $f_{n'}=0$ ($n'\neq n$), so $z_l=0$. If $k_l\ne u$, let $\Gamma'\subseteq D_A$ be an open subgroup on which
$z_l(\rho(g')x_i)=\chi(g')^{-k_l}j(g')(z_l(x_i))$ for all $i$. Applying $\tilde z_l$ to $(j(g')\otimes\rho(g'))y=\chi(g')^{-u}y$ gives, for $g'\in\Gamma'$,
$\chi(g')^{-k_l}j(g')(\tilde z_l(y))=\chi(g')^{-u}\tilde z_l(y)$, i.e.\ $h'(\tilde z_l(y))=\chi(h')^{k_l-u}\tilde z_l(y)$ for $h'$ in the open subgroup $j(\Gamma')$ of
$G_{\Ql}$. By \cref{p8:coh:prop:I13}(a) (Tate; $K=\Ql$, $k_l-u\neq0$), $\tilde z_l(y)=0$. So every coordinate of $c(T)y$ vanishes, and $c(T)y=0$.
\end{proof}

\subsection{The jumps, and the theorem}\label{p8:sd5:sec:main}
\begin{theorem}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace Occurring weights are jumps]\label{p8:sd5:thm:jumps}
Let $w\in\fvS^\circ$, $A$ a place of $\Om$ over $w$, $(e,j)$ a local datum at $A$, and $g\in G_{\Ql}$ with $\sigma_{e,g}=\iota^{-1}\circ g^{-1}\circ e|_E=\tau_0$. Let
$h\in\N$ be a weight in which $\theta$ occurs with parameter $\nu$ \textup{(}\cref{p8:sd2:def:occurs}(b)\textup{)}. Then $\fvH_h(V_\theta,g|_{\Qlbar})\neq0$:
$h$ is a jump of $V_\theta|_{D_A}$ at $(A,e,j)$ and $g$, of multiplicity at least $1$ \textup{(}and finite, by \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}\textup{)}.
\end{theorem}
\begin{proof}
Put $\varepsilon=g\circ\iota\colon\C\to\Qlbar$, a field isomorphism. From $\iota^{-1}g^{-1}e|_E=\tau_0$ we get $\varepsilon\circ\tau_0=e|_E$. Suppose
$\fvH_h(V_\theta,g|_{\Qlbar})=0$. By \cref{p8:sd5:lem:nojump} there are $\mathcal L$ and $c_L\in\Qlbar$ with $\sum_Lc_L\,\varepsilon(\theta(L))=1$
($g(\fvvt(L))=g\iota(\theta(L))$) such that $c(T)$ kills the vectors of weight $h$ in every $\Cl\otimes\VV^n$. Put $c'_L=\varepsilon^{-1}(c_L)\in\C$; then
$\sum_Lc'_L\theta(L)=\varepsilon^{-1}(1)=1$, and $c(\tau)=\sum_Lc'_L\tau_L$. By \cref{p8:sd5:prop:null}(ii), $\varphi_{b\,c(\tau)}$ is $(\nu,h)$-null for every
$b\in\fvHecke(\mathfrak N)$. This contradicts the occurrence of $\theta$ in weight $h$ (with the words $\mathcal L$ and the coefficients $c'_L$).
\end{proof}

\begin{theorem}[\NumberTag{GAL}\enspace The Galois representation cut out by $\theta$]\label{p8:sd5:thm:main}
Assume \textup{(S1)--(S5)}, \textup{(H1)--(H3)}. Let $J$ be a finite multiset of integers $\ge0$ such that $\theta$ occurs in weight $h$ with parameter $\nu$
for every $h\in J$. Let $\rho_\theta\colon G_E\to\GL_N(\Qlbar)$ be the representation of \cref{p8:sd5:lem:eq}(c). Then $\rho_\theta$ is continuous, and for
every safe place $w$ not above $\ell_1$ and every place $A$ of $\Om$ over $w$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(good)} if $\ell\notin w$, $\rho_\theta(I_A)=1$; for every local datum $(e,j)$ at $A$, $\rho_\theta$ is crystalline at $(A,e,j)$;
\item \textup{(jumps)} for every local datum $(e,j)$ at $A$, every $g\in G_{\Ql}$ and every $u\in\Z$: if $u$ occurs in the multiset $J_{\sigma_{e,g}}$, where
$J_\sigma=J$ for $\sigma=\tau_0$ and $J_\sigma=\emptyset$ otherwise, then $u$ is a jump of $\rho_\theta$ at $(A,e,j)$ and $g$ \textup{(}multiplicity
$\neq0$\textup{)};
\item \textup{(killed)} for every geometric Frobenius $s$ at $A$: if $\ell\notin w$, $P_w(\rho_\theta(s))=0$; for every local datum $(e,j)$ at $A$ and every Weil
pair $(s,m)$, $P_w$ kills $(s,m)$.
\end{enumerate}
Nothing is asserted about $N$, about the jumps at embeddings other than $\tau_0$, or about multiplicities.
\end{theorem}
\begin{proof}
Continuity is \cref{p8:sd5:lem:eq}(c). (a) and (c) are \cref{p8:sd5:prop:local}; a local datum exists at $A$ only if $\ell\in w$ ($A=e^{-1}(\cO_{\Qlbar})$). (b) If
$\sigma_{e,g}\neq\tau_0$ there is nothing to prove; if $\sigma_{e,g}=\tau_0$, every $u\in J$ is $\ge0$ and is a weight in which $\theta$ occurs, so
\cref{p8:sd5:thm:jumps} applies.
\end{proof}

\subsection{Remarks}\label{p8:sd5:sec:remarks}
\begin{remark}[Where a weight shift could hide]\label{p8:sd5:rem:shift}
The weight $h$ is the same integer at every step; there is no sign change and no shift except $\mu$, which comes from \cref{p8:sd2:sec:occurs} and is removed by the twist of \cref{p8:sd4:sec}.
(1) \cref{p8:sd2:sec:occurs} gives occurrence in $h=z+\mu$, $z\in J_{\tau_0}(\kappa)$, where $h$ is the index of $X^h$ in the local term (\cref{p8:sd2:thm:coeff}(iii),(iv),
\cref{p8:sd2:def:null}). (2) \cref{p8:sd2:sec:count} identifies the coefficient of $X^h$, divided by the value at $1$, with $e_h(u_q,\pi;y)$ (\cref{p8:sd2:thm:count}, proof). (3) In
\cref{p8:wh:thm:half} the local term $e_h$ is paired with the Hodge cohomology of $\Om^h$, in all degrees $k\le d$. (4) \Cref{p8:cohB:thm:I11}(a) attaches to
$x\in H^k(\Om^h)$ a vector $v$ on which $D_A$ acts by $\chi^{-h}$: $v$ comes from the summand $H^k(\Om^h)\otimes\Cl(-h)$ of the Hodge--Tate decomposition
(\cref{p8:cohB:prop:HT}, from $\mathrm{gr}^{-h}B_{\rm dR}\cong\Cl(-h)$), and $\Ql(-h)$ has weight $h$ in the convention \ref{p8:coh:D4} (check: $H^2$ of $\mathbb P^1$
is $\Ql(-1)$, of weight $1$, and comes from $H^1(\mathbb P^1,\Om^1)$, $h=1$). (5) \Cref{p8:sd5:lem:nojump} pairs vectors of weight $u$ with forms of weight
$u$; the coordinate form of a basis vector of weight $k$ has weight $k$ (\cref{p8:coh:rem:I13forms}), with the same exponent $-k$ of $\chi$ in both. (6) The
multiplicity of the jump $u$ of $V_\theta$ at $\gamma=g|_{\Qlbar}$ is $\dim\fvH_u(V_\theta,\gamma)$, the definition of \S\ref{p8:subsec:data} and of the formal proof; by
\cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4} it is the number of Hodge--Tate weights equal to $u$ of $\Cl\otimes_{L,\tau}V_L$ in the convention \ref{p8:coh:D4}. (7)
The embedding: $\sigma_{e,g}=\tau_0$ is equivalent to $\varepsilon=g\circ\iota$ satisfying $\varepsilon\circ\tau_0=e|_E$, which is the hypothesis of
\cref{p8:cohB:thm:I11} with $\sigma_\infty=\tau_0$; the Hodge cohomology over $\C$ there is base change along $\tau_0$, and so are the complex points of \cref{p8:sd2:sec:count}
(\S\ref{p8:mod:ss:fields}). So the jumps are at $\tau_0=\Psi_{v_0}$, the embedding at which \cref{p8:sd2:sec:occurs} produces the weights ($\Psi_{v_0}=\sigma$ in
\cref{p8:sd2:thm:coeff}(iv)), and the eigenvalues entering the combination are $g\circ\iota\circ\theta=\varepsilon\circ\theta$, consistently with
$c(\tau)=\sum\varepsilon^{-1}(c_L)\tau_L$. (8) The Hecke polynomial $P_w$ has the signs and powers of \S\ref{p8:subsec:data} and of the formal proof's Hecke polynomial, and
the same $P_\theta$ is used in \cref{p8:cr:thm:I10}(c) and in the case $\ell\notin w$ above, where the exponents $a-\dim C$ of \cref{p8:cong:thm:I5} become
$X^{a-j}$.
\end{remark}

\begin{remark}[The quantifier over safe places]\label{p8:sd5:rem:places}
The formal proof states the local clauses at every safe place, with one model over the localisation of $\cO_E$ that keeps exactly the safe places
. Here, as in \cref{p8:mod:rem:neat,p8:mod:rem:onebase},
the local clauses are proved at the safe places not above $\ell_1$, where the models exist. The cohomology, the Hecke
operators, the eigenquotient and continuity use only the generic fibre and are formed at all safe letters; so $\theta$ is a function on all safe places, as in the formal proof,
and the occurrence hypothesis is the formal proof's. \Cref{p8:sd9:sec} must use \cref{p8:sd5:thm:main} only at places not above $\ell_1$ (the Frobenius places, $v$ and $w'$ of the
seed; see \cref{p8:mod:rem:neat}).
\end{remark}

\begin{remark}[Correspondence with the formal proof]\label{p8:sd5:rem:corr}

\emph{Nature of the correspondence, clause by clause for \cref{p8:sd5:thm:main}.} The formal proof gives $\exists\rho$ continuous with, for every safe $w$, local clauses for
$\rho$ and $J_\bullet$ at $w$ for $P_w$, where $J_\tau=J$ if the chosen embedding $=\tau$ and $0$ otherwise, and
the chosen embedding is $\Phi(v_0)=\tau_0$. These clauses quantify over the places $A$ over $w$ and ask
(a) trivial on inertia if $\ell$ is a unit at $A$, crystalline for every local datum, which is
\cref{p8:sd5:thm:main}(a); (b) for every local datum, every $\gamma$ agreeing with some $g\in G_{\Ql}$ and every $u$,
$\mathrm{count}_u(J_{\iota^{-1}g^{-1}e})\neq0\Rightarrow\mathrm{jump}\neq0$, which is (b) with $\sigma_{e,g}=\iota^{-1}\circ g^{-1}\circ e|_E$; (c) for
every $s$ whose inverse is an arithmetic Frobenius, $P(\rho(s))=0$ if $\ell$ is a unit at $A$, and the corresponding annihilation condition for every local
datum and every Weil pair $(s,k)$, which is (c). the formal proof's jump is a finite rank ($0$ if infinite); here the dimension is finite
(\cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}), so ``$\neq0$'' means the same. \emph{Differences.} (1) \emph{Weaker}: the clauses are proved for safe $w$ not above
$\ell_1$ only (\cref{p8:sd5:rem:places}). (2) \emph{Hypotheses}: the formal proof's model over the localisation $R$, with neatness and the denominators prime to the safe
places, is replaced by the per-place models of \cref{p8:mod:sec} and (S2); (H1), (H2) are the formal proof's lemmas and (H3) is the formal proof's commutation statement for the permutation module at the trivial coset; (H1), (H3) are inputs from \cref{p8:sd9:lem:tau}(c),(d). (3) \cref{p8:sd5:lem:words} is a
\emph{reformulation} of the formal proof's statement with explicit levels instead of ``for all large levels'', and with the universal target $\C\otimes_\Q\Hom$ instead of an
arbitrary additive $\Psi$; it implies the formal proof's form for coefficients in $\C$, the instance used in the formal proof; it states the identity for any commutative ring $k'$. \cref{p8:sd5:prop:null}: same hypothesis and conclusion as the formal proof's
corresponding statement, with in addition the explicit level of (i) (a \emph{strengthening}). (4) \cref{p8:sd5:lem:combination}: the formal proof's
statement without the hypothesis ``$k$ algebraically closed'' (a \emph{strengthening}); the formal proof's proof goes through Lie-algebra weight spaces of the
commuting family on a span in $k\times\End_k(H)$, ours through Fitting idempotents. (5) \cref{p8:sd5:lem:nojump}: the formal proof's statement for the finitely many
crystalline $\VV^n$; The formal proof reads forms of weight $u$ with its maps of Hodge--Tate weights and uses the formal proof's Hodge--Tate frames, here \cref{p8:coh:prop:I13} and
\cref{p8:ld:prop:Qlbar}. (6) \cref{p8:sd5:def:eq}: the formal proof characterises the eigenquotient by four properties and a basis; here it is the explicit quotient, from which
the formal proof's properties are \cref{p8:sd5:lem:eq}; the formal proof's existence proof constructs the same quotient. (7) \cref{p8:sd5:prop:local}: The formal proof proves
the clauses for its own cohomology through its own I7--I10; here they are the results of the preceding sections for \'etale cohomology, passed to $V_\theta$ by the same
arguments as the formal proof. (8) The other statements are the formal proof's, up to notation.
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Ep}{E^{+}}
\providecommand{\sGU}{\mathrm{GU}}
\providecommand{\sKN}{K(\mathfrak N)}
\providecommand{\sT}{\mathcal T}
\providecommand{\sterm}{\mathrm t}
\providecommand{\sS}{\mathrm S}
\providecommand{\sZhat}{\widehat{\Z}}
\providecommand{\smk}{\mathrm{mk}}
\providecommand{\sdef}{\mathrm{def}}
\providecommand{\sch}{\operatorname{ch}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\tH}{\mathcal H}
\providecommand{\tM}{\mathcal M}
\providecommand{\svD}{\mathcal D}
\providecommand{\svK}{K_{\circ}}
\providecommand{\svI}{I_1}
\providecommand{\svN}{N(\cO)}
\providecommand{\svmean}{\mathsf e}
\providecommand{\svtr}{\operatorname{Tr}}
\providecommand{\svL}{\mathrm L}

\section{Definite trace formula and test functions for the seed}\label{p8:sd7:sec}

This section proves the definite trace formula and test-function results of the seed argument (the automorphic core of the seed case), in the notation of \cref{p8:seed:sec,p8:sd2:sec}. They supply the inputs named in \cref{p8:sd2:sec:occurs}: Input~D and Input~T (\S\ref{p8:sd2:sec:vanish}, \S\ref{p8:sd2:sec:occurs}). For every nonzero $\mathfrak N$ the definite frames fall into finitely many classes $\Gamma xK$ (\cref{p8:sd8:prop:finite}). At a neat level, the space $\tM(\mathfrak N,\xi)$ of definite forms is isomorphic to $W^h$, $h$ the number of classes (D1); the definite terms of the seed count have finite support for every Hecke function and every weight (D2); the trace of a Hecke element is a finite sum over classes, and for a regular element and a weight matched to $\xi$ it equals $\sS_\sdef$ (D3) (\cref{p8:sd8:thm:trace}). For a $K$-fixed test vector $f$ fixed by a Hecke element $c$ trivial at $w_1$, there is $b=b_1b_0$ such that no power of $bc$ kills $f$ and every positive power is regular and of type $(J,\chi)$ at $w_0$ (\cref{p8:sd7:thm:test}). Here $b_0$ averages against $\chi$ at $w_0$, and $b_1$ is a central translate of an operator $U_t$ at $w_1$ that is injective on pro-$p$-Iwahori-fixed vectors (\cref{p8:sd7:prop:inj}). The statements are (D1)--(D3) and (T) exactly as \cref{p8:sd2:sec:occurs} states them. These results use the seed definitions and frame calculations (\cref{p8:seed:lem:framecalc,p8:seed:lem:split,p8:seed:lem:welldef}), the Hecke algebra and definite forms of \cref{p8:sd2:sec}, and Part~III's transference lemma (\xlab{p3:gf:geomnum}). They do not use the geometric results I1--I13, Part~VII, or parity of $a$.

\phantomsection\label{p8:sd7:sec:intro}
\Cref{p8:sd2:sec:occurs} proves the occurrence of the Hecke eigenvalues of a test eigenform in each weight of its coefficient system (\cref{p8:sd2:thm:occurs}) from two
inputs. Input~D is the \emph{definite trace formula}: the trace of a Hecke element $b$ on the definite forms $\tM(\mathfrak N,\xi)$ is the definite count
$\sS_\sdef(\varphi_b,\omega)$ of \cref{p8:seed:sec} for a weight $\omega$ adapted to $\xi$. Input~T is the \emph{test function}: a Hecke element $b$ such that the powers of $bc$
are regular, of cuspidal type, and do not kill the test eigenform. \cref{p8:sd2:sec:occurs} uses them as follows. If all $bc$ were null for the marked count, \cref{p8:seed:sec} would make all
traces $\tr((bc)^{k+1})$ vanish, so $bc$ would be nilpotent on $\tM(\mathfrak N,\xi)$; Input~T forbids that.

The definite trace formula (\cref{p8:sd8:sec:finite,p8:sd8:sec:trace}) is the analogue, for the formal proof's space of definite forms, of Gross's description of algebraic modular
forms on a group compact at infinity: a form is determined by its values at representatives of the finitely many classes
\cite[Prop.~4.3, 4.5, p.~69]{Gross1999}. Two points are specific to the formal proof's setting. First, the group acting on the left is $\Gamma=\GL_a(E)$, and the
``definite frames'' are frames of \emph{all} totally positive definite forms $\beta$ with $x^*\beta x\in\sZhat^\times\cdot1$, not of one hermitian
space. So the finiteness of the classes is not literally Part~III's finite class number (Part~III, \xlab{p3:prop:reduction}(b)), and we prove it by a
short-basis argument that covers all forms at once (\cref{p8:sd8:prop:finite}; \cref{p8:sd8:rem:route}). Second, at a neat level all stabilisers are
trivial, so the trace formula has no weights $1/|\Gamma_x|$.

The test-function argument (\cref{p8:sd7:sec:local,p8:sd7:sec:global}) is local at two split places. At $w_0$, $b_0$ averages against the type $\chi$, so it fixes the test
vector and makes every product beginning with $b_0$ of type $(J,\chi)$. At $w_1$, $b_1$ acts on pro-$p$-Iwahori-fixed vectors as a central translate of
$U_t$, $t=\mathrm{diag}(\varpi^{-1},\dots,\varpi^{-a})$. Two facts are used. (i) $U_t$ is injective: the quadratic relation of the Iwahori--Hecke algebra,
together with sorting by adjacent transpositions. (ii) A matrix in $\svI t\svI$, with $t$ strictly dominant, has a characteristic polynomial whose roots have the distinct valuations of
the entries of $t$ (Newton polygon); applied at $w_1$ to the elements in the support of the powers of $bc$, this gives regularity.

Differences from the formal proof are recorded in \cref{p8:sd7:rem:corr}.

\subsection{Conventions}\label{p8:sd7:sec:conv}
$E$, $\Ep$, $x\mapsto\bar x$, $\Af$, $\Ohat$, $\sZhat$, $\Gamma=\GL_a(E)$, $X^*=\bar X^{\mathsf T}$, frames and signed frames, $\sGU$, $\sGU^+$, $K=\sKN$, the CM type
$(\Phi_w)_w$ with base place $v_0$, Hecke functions, regularity, types, neatness, $\sT$, $\sterm_\sdef$, $\sS_\sdef$ are those of \cref{p8:seed:sec}
(\S\ref{p8:seed:sec:setting}). (\cref{p8:sd2:sec:occurs} writes the CM type as $\Psi$; only the definite count occurs here, and it does not depend on the CM type, see
below.) $\tH(\mathfrak N)$, the coset function $\varphi_b$, ``regular'' and ``of type $(J,\chi)$ at $w_0$'' for $b\in\tH(\mathfrak N)$, and $\tM(\mathfrak N,\xi)$ are those of \cref{p8:sd2:sec:occurs}
(\S\ref{p8:sd2:sec:vanish}). For a split place $w$ we write $\iota_w$, $\delta_w$ for the maps $\iota$, $\delta$ of \cref{p8:seed:sec} at $w$
(\S\ref{p8:seed:sec:setting}): $\iota_w(m)$ has component $m^{-\mathsf T}$ at $w$, $\bar m$ at $\bar w$ and $1$ elsewhere, and
$\delta_w(t)=(t_w)^{-\mathsf T}$. Further: $r$ is the number of infinite places of $E$, $d=[E:\Q]=2r$, $m=ad$; $d_E$ is the discriminant of $E$ and
$N_E=|d_E|$ (not the $N_E$ of Part~III, \xlab{p3:lem:shortbasis}; only \xlab{p3:gf:geomnum}, which does not involve $N_E$, is cited from there); $\svtr=\svtr_{E/\Q}$. A representation $\pi$ of a group $G$ on a complex vector space $W$ extends linearly to the group algebra,
$\pi(\sum_ga_g[g])=\sum_ga_g\pi(g)$.

\emph{Inverses and conjugations.} Definite forms are \emph{left} $\Gamma$-equivariant, $f(yx)=\xi(y)f(x)$, and Hecke elements act by \emph{right}
translation. The trace formula (\cref{p8:sd8:thm:trace}(c)) is $\sum_i\sum_y\varphi_b(x_i^{-1}yx_iK)\tr\xi(y)$. the seed count's definite term at a triple $(xK,y',\mu)$ evaluates
$\varphi$ at $x^{-1}y'^{-1}xK$. So the class of $y$ in the trace formula is the class of the triple $(x_iK,y^{-1},\mu)$, and the weight must satisfy
$\sum_\mu\omega(\sch y',\mu)=\tr\xi(y'^{-1})$. This inverse is bookkeeping of the seed count's coset convention; no dual of $\xi$ enters. Whether $x$ is a definite frame
does not depend on the CM type (\cref{p8:sd2:sec:occurs}, \S\ref{p8:sd2:sec:vanish}), so neither do $\tM(\mathfrak N,\xi)$ and $\sterm_\sdef$. The conjugation $\xi(\gamma)=\rho^{\rm
III}_\lambda(\bar\gamma)$ on unitary $\gamma$ (\cref{p8:sd2:sec:occurs}, \cref{p8:sd2:lem:unitary}) does not enter this file; see \cref{p8:sd8:rem:norm}.

\subsection{Finitely many classes of definite frames}\label{p8:sd8:sec:finite}

\begin{definition}[Definite frames]\label{p8:sd8:def:frames}
$\svD\subset\GL_a(\Af)$ is the set of \emph{definite frames}: the signed frames for $J=1$ (\cref{p8:seed:def:frames}(b)), i.e.\ the $x$ for which there are
$\beta\in M_a(E)$ and $\varepsilon\in\sZhat^\times$ with $x^*\beta x=\varepsilon\cdot1$ and $\Phi_w(\beta)$ positive definite for every infinite place $w$. Put
$\svK=\{k\in\GL_a(\Ohat):\ k^*k\in\sZhat^\times\cdot1\}$ (a group: $\svK=\sGU\cap\GL_a(\Ohat)$ by the proof of \cref{p8:sd8:lem:stable}(b)).
\end{definition}
For $x\in\svD$ the form $\beta$ is unique (\cref{p8:seed:lem:unique}); we call it the form of $x$. It is hermitian: $\Phi_w(\beta^*)=\Phi_w(\beta)^*=\Phi_w(\beta)$, and $\Phi_w$
is injective.

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace Stability; neatness]\label{p8:sd8:lem:stable}
\textup{(a)} $\Gamma\svD\,\sGU=\svD$.
\textup{(b)} $K\subseteq\svK\subseteq\sGU$, and $K$ has finite index in $\svK$.
\textup{(c)} If $x,x'\in\svD$ have the same form $\beta$ and $x^{-1}x'\in\GL_a(\Ohat)$, then $x^{-1}x'\in\svK$.
\textup{(d)} If $\mathfrak N$ is neat, $x\in\svD$, $y\in\Gamma$ and $x^{-1}yx\in K$, then $y=1$.
\end{lemma}
\begin{proof}
(a) \Cref{p8:seed:lem:framecalc}(c) with $J=1$: $zxg$ is a signed frame for $\Phi_{v_0}(z)\Phi_{v_0}(z)^{-1}=1$.
(b) An element of $\svK$ is a frame for $1\cdot1$, so it lies in $\sGU$ (with $c=1$). Let $k\in K$, so $ck^*k=\varepsilon\cdot1$ with $c\in\Q_{>0}$, $\varepsilon\in\sZhat^\times$.
Then $k^*k\in\GL_a(\Ohat)$, so $c^{-1}\varepsilon\in\Ohat^\times$, hence $c\in\Z_p^\times$ for every $p$, i.e.\ $c=1$, and $k\in\svK$. Further
$K=\svK\cap K_1(\mathfrak N)$, where $K_1(\mathfrak N)=\{k\in\GL_a(\Ohat):k\equiv1\bmod\mathfrak N\Ohat\}$ is a normal subgroup of $\GL_a(\Ohat)$ of finite
index (the kernel of reduction to $\GL_a(\cO_E/\mathfrak N)$). So $\svK/K$ injects into $\GL_a(\Ohat)/K_1(\mathfrak N)$.
(c) $x$ is a frame for $\beta$ and $x(x^{-1}x')$ is a frame for $1\cdot\beta$, so $x^{-1}x'$ is a frame for $1\cdot1$ (\cref{p8:seed:lem:framecalc}(b)), i.e.\ it lies in $\svK$.
(d) \Cref{p8:seed:def:neat} with $J=1$: $x$ is a signed frame for $1$ and $\Phi_{v_0}(y)\,1\,\Phi_{v_0}(y)^{-1}=1$.
\end{proof}

\emph{The lattice of a definite frame.} Let $x\in\svD$ with form $\beta$, $x^*\beta x=\varepsilon\cdot1$. Put $L_x=E^a\cap x\Ohat^a$. Since $x\Ohat^a$ is open and compact,
there is an integer $D\ge1$ with $D\Ohat^a\subseteq x\Ohat^a\subseteq D^{-1}\Ohat^a$; as $E\cap D^{\pm1}\Ohat=D^{\pm1}\cO_E$, we get
$D\cO_E^a\subseteq L_x\subseteq D^{-1}\cO_E^a$. For each infinite place $w$ choose $P_w\in\GL_a(\C)$ with $P_w^*\Phi_w(\beta)P_w=1$ ($\Phi_w(\beta)$ is positive
definite). Identify $\prod_w\C^a$ with $\R^m$, with the inner product $(u,v)=\Re\sum_wu_w^*v_w$, and put
\[
e(y)=\bigl(P_w^{-1}\Phi_w(y)\bigr)_w\in\R^m\qquad(y\in E^a),\qquad B(u,y)=\tfrac12\svtr(u^*\beta y)\quad(u,y\in E^a).
\]

\begin{lemma}[\NumberTag{LIN}\enspace The lattice of a definite frame]\label{p8:sd8:lem:lattice}
\textup{(a)} $(e(u),e(y))=B(u,y)$ for $u,y\in E^a$; $B$ is a non-degenerate $\Q$-bilinear form on $E^a$.
\textup{(b)} $u^*\beta y\in\cO_E$ for $u,y\in L_x$. Conversely, if $u\in E^a$ and $u^*\beta y\in\cO_E$ for all $y\in L_x$, then $u\in L_x$.
\textup{(c)} $\Lambda=e(L_x)$ is a lattice in $\R^m$ (a subgroup generated by a basis of $\R^m$), and $\|e(y)\|\ge1$ for $0\ne y\in L_x$.
\textup{(d)} Every non-zero vector of the dual lattice $\Lambda^*$ has length $\ge2/N_E$.
\textup{(e)} $L_x$ contains an $E$-basis $y_1,\dots,y_a$ of $E^a$ with $\|e(y_j)\|\le C_a:=\frac38m(m+1)N_E$ for all $j$.
\end{lemma}
\begin{proof}
(a) $P_w^{-*}P_w^{-1}=\Phi_w(\beta)$, and $\Phi_w(u)^*=\Phi_w(u^*)$ ($E$ is CM). So $(e(u),e(y))=\Re\sum_w\Phi_w(u^*\beta y)=\frac12\svtr(u^*\beta y)$, because the embeddings of $E$ are
the $\Phi_w$ and their complex conjugates. For $u\ne0$, $\Phi_w(u^*\beta u)=\Phi_w(u)^*\Phi_w(\beta)\Phi_w(u)>0$ for every $w$, so $B(u,u)>0$; hence $B$ is non-degenerate.

(b) Write $u=xs$, $y=xs'$ with $s,s'\in\Ohat^a$. Then $u^*\beta y=s^*(x^*\beta x)s'=\varepsilon s^*s'\in\Ohat\cap E=\cO_E$. For the converse we first show that $L_x$ is dense in
$x\Ohat^a$. Let $v\in x\Ohat^a$ and $n\ge1$. By the Chinese remainder theorem $\Af=E+nD\Ohat$, so there is $y\in E^a$ with $y-v\in nD\Ohat^a\subseteq x\Ohat^a$;
then $y\in L_x$ and $y-v\in nD\Ohat^a$, and the sets $nD\Ohat^a$ form a basis of neighbourhoods of $0$. Now let $u$ be as in the claim. The map $v\mapsto u^*\beta v$ is
continuous and $\Ohat$ is closed, so $u^*\beta v\in\Ohat$ for every $v\in x\Ohat^a$, in particular for $v=xe_i$. Since $\beta^*=\beta$, $u^*\beta x=(x^*\beta u)^*=(\varepsilon
x^{-1}u)^*$, whose $i$-th entry is $\varepsilon$ times the conjugate of the $i$-th entry of $x^{-1}u$ ($\varepsilon=\bar\varepsilon$). Thus $x^{-1}u\in\Ohat^a$ (complex
conjugation preserves $\Ohat$), i.e.\ $u\in L_x$.

(c) By \cite[Ch.~I, (5.2), p.~31]{Neukirch1999}, $\cO_E$ is a complete lattice in $E_\R$; as $E$ has no real embeddings, the coordinates $\Phi_w$ identify $E_\R$
with $\prod_w\C$. So $(\Phi_w(y))_w$, $y\in\cO_E^a$, is a complete lattice in $\prod_w\C^a$, and its image $\Lambda_0=e(\cO_E^a)$ under the $\R$-linear automorphism
$(u_w)\mapsto(P_w^{-1}u_w)$ is a complete lattice in $\R^m$. $L_x$ is a subgroup of the free $\Z$-module $D^{-1}\cO_E^a$ of rank $m$ and contains $D\cO_E^a$, so it is
free of rank $m$; the images of a $\Z$-basis of $L_x$ generate $e(L_x)\supseteq D\Lambda_0$, which spans $\R^m$, so they are a basis of $\R^m$. For $0\ne y\in L_x$
put $t=y^*\beta y$. By (b), $t\in\cO_E$, and $\bar t=t$, so $t\in\cO_{\Ep}$; and $\Phi_w(t)=\|P_w^{-1}\Phi_w(y)\|^2>0$. The restrictions of the $\Phi_w$ to $\Ep$ are the
$r$ embeddings of $\Ep$, so $\prod_w\Phi_w(t)=N_{\Ep/\Q}(t)$ is a positive integer, and $\|e(y)\|^2=\sum_w\Phi_w(t)\ge r\ge1$ by the inequality of arithmetic and
geometric means.

(d) Let $y_1,\dots,y_m$ be a $\Z$-basis of $L_x$; it is a $\Q$-basis of $E^a$. By (a) there is a dual basis $u_1,\dots,u_m$ of $E^a$ with $B(u_i,y_j)=\delta_{ij}$,
and $(e(u_i),e(y_j))=\delta_{ij}$. So $\Lambda^*=e(L')$ with $L'=\bigoplus_i\Z u_i=\{u\in E^a:B(u,L_x)\subseteq\Z\}$. Let $0\ne u\in L'$ and $y\in L_x$. For $c\in\cO_E$,
$cy\in L_x$, so $t=\frac12u^*\beta y$ satisfies $\svtr(t\cO_E)\subseteq\Z$. Let $\omega_1,\dots,\omega_d$ be an integral basis of $\cO_E$ and $M=(\svtr(\omega_i\omega_j))_{ij}\in
M_d(\Z)$; $\det M=d_E\ne0$ \cite[Ch.~I, (2.8), p.~11]{Neukirch1999}. Writing $t=\sum_jc_j\omega_j$ ($c_j\in\Q$), the integers $\svtr(t\omega_i)=\sum_jM_{ij}c_j$ determine
$c=M^{-1}(\svtr(t\omega_i))_i$, and $d_EM^{-1}$ is integral (adjugate); so $N_Et\in\cO_E$. Hence $u'=\frac{N_E}2u$ satisfies $u'^*\beta y=N_Et\in\cO_E$ for all $y\in L_x$,
and $u'\in L_x$ by (b). By (c), $\|e(u)\|=\frac2{N_E}\|e(u')\|\ge\frac2{N_E}$.

(e) By (c), (d) and Part~III's transference lemma (\xlab{p3:gf:geomnum}(b),(c), with $\rho=2/N_E$), the covering radius of $\Lambda$ is at most
$m(m+1)N_E/8$, and the vectors of $\Lambda$ of length $\le C_a$ span $\R^m$. The corresponding $y\in L_x$ span $E^a$ over $E$: otherwise they lie in
$\{y:\sum_ic_iy_i=0\}$ for some $0\ne c\in E^a$, and then their images lie in the proper real subspace $\{(u_w)_w:\sum_i\Phi_{w}(c_i)(P_{w}u_{w})_i=0\}$ of $\R^m$
for any fixed $w$. Choose an $E$-basis among them.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace Finitely many definite classes]\label{p8:sd8:prop:finite}
Let $\mathfrak N\ne0$. The set $\Gamma\backslash\svD/K$ is finite.
\end{proposition}
\begin{proof}
By \cref{p8:sd8:lem:stable}(b) each $\Gamma x\svK$ is the union of the at most $[\svK:K]$ sets $\Gamma xkK$, $k\in\svK/K$; so it suffices that $\Gamma\backslash\svD/\svK$ is finite.

\emph{Finitely many Gram matrices.} Let $x\in\svD$ with form $\beta$ and $x^*\beta x=\varepsilon\cdot1$, and let $Y\in\GL_a(E)$ have the columns $y_j$ of
\cref{p8:sd8:lem:lattice}(e). Put $H=Y^*\beta Y$. Its entries $y_i^*\beta y_j$ lie in $\cO_E$ (\cref{p8:sd8:lem:lattice}(b)), and by Cauchy--Schwarz
$|\Phi_w(y_i^*\beta y_j)|=|(P_w^{-1}\Phi_wy_i)^*(P_w^{-1}\Phi_wy_j)|\le\|e(y_i)\|\,\|e(y_j)\|\le C_a^2$ for every $w$; the conjugate embeddings give the same absolute values.
An element $t\in\cO_E$ with $|\sigma(t)|\le C_a^2$ for all $\sigma\colon E\to\C$ is a root of $\prod_\sigma(X-\sigma(t))\in\Z[X]$, whose coefficients are bounded in terms of $d$ and
$C_a$; so there are finitely many such $t$. Hence $H$ lies in a finite set $\mathcal H$ of matrices, which depends only on $E$ and $a$. Each $H\in\mathcal H$ that occurs is
invertible; fix an integer $D_0\ge1$ with $D_0H^{-1}\in M_a(\cO_E)$ for all of them.

\emph{A compact set.} Put $A=x^{-1}Y$. Its columns $x^{-1}y_j$ lie in $\Ohat^a$, so $A\in M_a(\Ohat)$. From $A^*(x^*\beta x)A=H$ we get $\varepsilon A^*A=H$, so
$A^{-1}=\varepsilon H^{-1}A^*\in D_0^{-1}M_a(\Ohat)$. So $x'=Y^{-1}x=A^{-1}$ lies in
\[
\mathcal K'=\bigl\{g\in\GL_a(\Af):\ g\in D_0^{-1}M_a(\Ohat),\ g^{-1}\in M_a(\Ohat)\bigr\},
\]
which is compact: with the topology of $\GL_a(\Af)$ induced by $g\mapsto(g,g^{-1})\in M_a(\Af)^2$, it is homeomorphic to the closed subset $\{(g,g'):gg'=1\}$ of the compact set
$D_0^{-1}M_a(\Ohat)\times M_a(\Ohat)$. Moreover $x'$ is a frame for $Y^*\beta Y=H$ (\cref{p8:seed:lem:framecalc}(a), as $Yx'=x$), it lies in $\svD$ (as $H=Y^*\beta Y$ is
totally positive definite), and $\Gamma x'\svK=\Gamma x\svK$.

\emph{Finitely many classes.} $\GL_a(\Ohat)$ is an open subgroup of $\GL_a(\Af)$, so finitely many cosets $g_1\GL_a(\Ohat),\dots,g_s\GL_a(\Ohat)$ cover $\mathcal K'$. For
each pair $(H,i)\in\mathcal H\times\{1,\dots,s\}$ for which $g_i\GL_a(\Ohat)$ contains a frame for $H$ lying in $\mathcal K'$, fix one, $x_{H,i}$. If $x'$ is as above and lies in
$g_i\GL_a(\Ohat)$, then $x'$ and $x_{H,i}$ are definite frames with the same form $H$ and $x_{H,i}^{-1}x'\in\GL_a(\Ohat)$, so $x_{H,i}^{-1}x'\in\svK$ by
\cref{p8:sd8:lem:stable}(c). Hence $\Gamma x\svK=\Gamma x_{H,i}\svK$, and $|\Gamma\backslash\svD/\svK|\le|\mathcal H|\cdot s$.
\end{proof}

\subsection{The trace formula on definite forms}\label{p8:sd8:sec:trace}
Recall from \cref{p8:sd2:sec:occurs} (\S\ref{p8:sd2:sec:vanish}): for a representation $\xi$ of $\Gamma$ on a finite-dimensional complex space $W$, $\tM(\mathfrak N,\xi)$ is the space of
$f\colon\GL_a(\Af)\to W$ with $f(yx)=\xi(y)f(x)$ ($y\in\Gamma$), $f(x)=0$ for $x\notin\svD$, and $f(xk)=f(x)$ ($k\in K$). For $b=\sum_ga_g[g]\in\tH(\mathfrak N)$,
$(bf)(x)=\sum_ga_gf(xg)$. This is $R(b)f$ for the right regular representation $R$ of $\GL_a(\Af)$ on all functions $\GL_a(\Af)\to W$, $(R(g)f)(x)=f(xg)$.

\begin{lemma}[\NumberTag{AUT}\enspace The Hecke action]\label{p8:sd8:lem:action}
For $b\in\tH(\mathfrak N)$ and $f\in\tM(\mathfrak N,\xi)$, $bf\in\tM(\mathfrak N,\xi)$.
\end{lemma}
\begin{proof}
Left equivariance: $(bf)(yx)=\sum_ga_g\xi(y)f(xg)=\xi(y)(bf)(x)$. Support: if $a_g\ne0$ then $g\in\sGU^+\subseteq\sGU$; if $x\notin\svD$ then $xg\notin\svD$ (otherwise
$x=(xg)g^{-1}\in\svD$ by \cref{p8:sd8:lem:stable}(a)), so $(bf)(x)=0$. Right $K$-invariance: $f$ is a $K$-fixed vector of $R$, so $R(b)f$ is $K$-fixed by the definition of
$\tH(\mathfrak N)$.
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace Definite trace formula; Input D]\label{p8:sd8:thm:trace}
Let $\mathfrak N$ be neat, $\xi$ a representation of $\Gamma$ on a finite-dimensional complex space $W$, and $x_1,\dots,x_h$ representatives of the finitely many classes
$\Gamma\backslash\svD/K$ (\cref{p8:sd8:prop:finite}).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $x\in\svD$ is $x=yx_ik$ with $y\in\Gamma$, $k\in K$, and $i$ and $y$ are unique. The map $f\mapsto(f(x_1),\dots,f(x_h))$ is an isomorphism
$\tM(\mathfrak N,\xi)\to W^h$. In particular \textup{(D1)} $\tM(\mathfrak N,\xi)$ is finite-dimensional.
\item \textup{(D2)} For every Hecke function $\varphi$ of level $\mathfrak N$ \textup{(}in particular $\varphi=\varphi_b$, $b\in\tH(\mathfrak N)$\textup{)} and every weight $\omega$, the function
$\sterm_\sdef(\cdot\,;\omega)$ on $\Gamma\backslash\sT$ has finite support. More precisely, $\Theta(i,y,\mu)=\Gamma\cdot(x_iK,y^{-1},\mu)$ is an injective map
$\{1,\dots,h\}\times\Gamma\times[a]\to\Gamma\backslash\sT$, the support lies in the image of the finite set $\{(i,y,\mu):\varphi(x_i^{-1}yx_iK)\ne0\}$, and
\[
\sterm_\sdef(\Theta(i,y,\mu);\omega)=\varphi(x_i^{-1}yx_iK)\,\omega(\sch y^{-1},\mu).
\]
\item For every $b\in\tH(\mathfrak N)$, $\displaystyle\tr\bigl(b\mid\tM(\mathfrak N,\xi)\bigr)=\sum_{i=1}^h\sum_{y\in\Gamma}\varphi_b(x_i^{-1}yx_iK)\,\tr\xi(y)$, a sum with finitely many
non-zero terms.
\item \textup{(D3)} If $b\in\tH(\mathfrak N)$ is regular and $\omega$ is a weight with $\sum_{\mu=1}^a\omega(\sch y,\mu)=\tr\xi(y^{-1})$ for every $y\in\Gamma$ with $\sch y$
separable, then $\tr\bigl(b\mid\tM(\mathfrak N,\xi)\bigr)=\sS_\sdef(\varphi_b,\omega)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Existence is the definition of the classes ($\svD$ is the union of the $\Gamma x_iK$). If $yx_ik=y'x_jk'$, the two double cosets agree, so $i=j$; then
$x_i^{-1}y'^{-1}yx_i=k'k^{-1}\in K$, and $y'^{-1}y=1$ by \cref{p8:sd8:lem:stable}(d). The map is injective, since $f(yx_ik)=\xi(y)f(x_i)$ and $f=0$ off $\svD$. It is
surjective: given $(w_i)\in W^h$, put $f(yx_ik)=\xi(y)w_i$ on $\svD$ (well defined by uniqueness) and $f=0$ off $\svD$. Then $f(zx)=\xi(z)f(x)$ for $z\in\Gamma$ (as
$z\svD=\svD$, \cref{p8:sd8:lem:stable}(a)), and $f(xk)=f(x)$ for $k\in K$ (as $\svD K=\svD$). So $f\in\tM(\mathfrak N,\xi)$ with $f(x_i)=w_i$. Hence $\dim\tM(\mathfrak
N,\xi)=h\dim W<\infty$.

(b) By \cref{p8:seed:sec} (\cref{p8:seed:def:count}, $J_\sdef=1$), $\sterm_\sdef(xK,y',\mu;\omega)=\varphi(x^{-1}y'^{-1}xK)\,\omega(\sch y',\mu)$ if $x\in\svD$ and $0$ otherwise; at
$(x_iK,y^{-1},\mu)$ this is the displayed formula. \emph{Injectivity of $\Theta$}: if $z\cdot(x_jK,y'^{-1},\mu')=(x_iK,y^{-1},\mu)$ with $z\in\Gamma$, then $zx_jK=x_iK$, so $i=j$
by (a) and $x_i^{-1}zx_i\in K$, so $z=1$ by \cref{p8:sd8:lem:stable}(d); then $y'=y$ and $\mu'=\mu$. \emph{Support}: if $\sterm_\sdef(xK,y',\mu;\omega)\ne0$, then $x\in\svD$; write
$x=zx_ik$ by (a). The triple $z^{-1}\cdot(xK,y',\mu)=(x_iK,z^{-1}y'z,\mu)$ is $\Theta(i,y,\mu)$ with $y=z^{-1}y'^{-1}z$, and $\varphi(x_i^{-1}yx_iK)\ne0$ by the formula
(the term is a class function, \cref{p8:seed:lem:welldef}). \emph{Finiteness}: for fixed $i$, $y\mapsto x_i^{-1}yx_iK$ is injective (if $x_i^{-1}yx_iK=x_i^{-1}y'x_iK$ then
$x_i^{-1}y^{-1}y'x_i\in K$, so $y=y'$ by \cref{p8:sd8:lem:stable}(d)), and $\varphi$ has finite support.

(c) Let $b=\sum_ga_g[g]$ and $f\in\tM(\mathfrak N,\xi)$. For $g$ with $a_g\ne0$ and each $i$, $x_ig\in\svD$ (\cref{p8:sd8:lem:stable}(a)), so by (a) $x_ig=y_{i,g}x_{j(i,g)}k$ for a
unique pair $(j(i,g),y_{i,g})$. Then $(bf)(x_i)=\sum_ga_g\xi(y_{i,g})f(x_{j(i,g)})$. In the identification of (a), $b$ acts on $W^h$ by the block matrix with blocks
$B_{ij}=\sum_{g:\,j(i,g)=j}a_g\,\xi(y_{i,g})$, and $\tr(b\mid\tM(\mathfrak N,\xi))=\sum_i\tr B_{ii}=\sum_i\sum_{g:\,j(i,g)=i}a_g\tr\xi(y_{i,g})$. For fixed $i$ and $y\in\Gamma$, the $g$ with
$j(i,g)=i$ and $y_{i,g}=y$ are those with $x_ig\in yx_iK$, i.e.\ $gK=x_i^{-1}yx_iK$. Grouping the $g$ by $y$ gives $\sum_i\sum_y\varphi_b(x_i^{-1}yx_iK)\tr\xi(y)$, with
$\varphi_b(tK)=\sum_{g\in tK}a_g$. Only finitely many $(i,y)$ occur, since for each $(i,g)$ there is at most one $y$.

(d) Let $\mathcal S=\{(i,y):\varphi_b(x_i^{-1}yx_iK)\ne0\}$, a finite set. By (b), the support of $\sterm_\sdef(\cdot\,;\omega)$ lies in $\Theta(\mathcal S\times[a])$, and $\Theta$ is
injective; so
\[
\sS_\sdef(\varphi_b,\omega)=\sum_{(i,y)\in\mathcal S}\varphi_b(x_i^{-1}yx_iK)\sum_{\mu=1}^a\omega(\sch y^{-1},\mu).
\]
For $(i,y)\in\mathcal S$ we have $\varphi_b(x_i^{-1}(y^{-1})^{-1}x_iK)\ne0$, so $\sch y^{-1}$ is separable by regularity (\cref{p8:seed:def:hecke}, applied to $x_i$ and $y^{-1}$). The
hypothesis on $\omega$, applied to $y^{-1}$, gives $\sum_\mu\omega(\sch y^{-1},\mu)=\tr\xi(y)$. Comparing with (c) (where the terms outside $\mathcal S$ vanish) proves (D3).
\end{proof}
(D1), (D2), (D3) are the statements of Input~D in \cref{p8:sd2:sec:occurs} (\S\ref{p8:sd2:sec:vanish}), word for word; (D2) is proved for all Hecke functions, which includes the
$\varphi_b$, $b\in\tH(\mathfrak N)$, of \cref{p8:sd2:sec:occurs}. Part~(c) holds without regularity. Neatness enters through \cref{p8:sd8:lem:stable}(d) in (a) and (b); (c) and (d) depend on
it through (a) and (b). \Cref{p8:sd8:prop:finite} does not use it.

\begin{remark}[Normalisations, compared with Part~III and with \cref{p8:seed:sec}]\label{p8:sd8:rem:norm}
(1) \emph{Weights $1/|\Gamma_x|$.} In Part~III's inner product, and in Gross's description $M(V,K)\cong\bigoplus_\alpha V^{\Gamma_\alpha}$ \cite[Prop.~4.5, p.~69]{Gross1999},
the class sums carry the finite stabilisers $\Gamma_\alpha$. Here, at a neat level, $\Gamma\cap x_iKx_i^{-1}=\{1\}$ (\cref{p8:sd8:lem:stable}(d)), so
\cref{p8:sd8:thm:trace}(a) is $\tM(\mathfrak N,\xi)\cong W^h$, and no weights occur in (c) or in $\sS_\sdef$. This agrees with \cref{p8:seed:sec}, whose terms carry no weights.
(2) \emph{Measure.} $b=\sum_ga_g[g]$ acts by $f\mapsto\sum_ga_gf(\cdot\,g)$, with no volume factor. This is Part~III's normalisation: there the characteristic function of
$K^MgK^M=\bigsqcup_ig_iK^M$ acts by $F\mapsto\sum_iF(\cdot\,g_i)$, the Haar measure giving $K^M$ volume $1$ (Part~III, \xlab{p3:def:heckeM}).
(3) \emph{Left and right; $\xi$ and its dual.} Forms are left $\Gamma$-equivariant through $\xi$ itself, and the trace formula contains $\tr\xi(y)$ at the class of
$(x_iK,y^{-1},\mu)$. The inverse in (D3), $\sum_\mu\omega(\sch y',\mu)=\tr\xi(y'^{-1})$, comes only from the seed count's coset $x^{-1}y'^{-1}xK$. the occurrence argument's character formula
(\cref{p8:sd2:prop:char}) is stated for exactly this $\tr\xi(y^{-1})$, so the two match.
(4) \emph{The conjugation flag}. Part~III's forms $F$ on $\mathrm{U}(1_a)(\Af)$ satisfy $F(\gamma g)=\rho^{\rm III}_\lambda(\gamma)F(g)$ for unitary
$\gamma\in\GL_a(E)$, while on unitary $\gamma$ one has $\xi(\gamma)=\rho^{\rm III}_\lambda(\bar\gamma)$ (\cref{p8:sd2:lem:unitary}). So $\rho^{\rm III}_\lambda(\gamma)=\xi(\bar\gamma)$, and a
Part~III form becomes $\xi$-equivariant only after it is composed with an automorphism $\alpha$ of $\GL_a(\Af)$ that maps unitary $\gamma$ to $\bar\gamma=\gamma^{-\mathsf T}$:
$F\circ\alpha^{-1}$ satisfies $(F\circ\alpha^{-1})(\alpha(\gamma)x)=\rho^{\rm III}_\lambda(\gamma)F(\alpha^{-1}x)=\xi(\alpha(\gamma))(F\circ\alpha^{-1})(x)$. The formal proof uses
left translation by $\bar\gamma$, whose inverse transpose is $\gamma$ . Hecke operators must then be transported by
$\alpha$. This identification, and the passage from Part~III's unitary group to the definite frames of all forms, are the task of \cref{p8:sd9:sec}; this file uses neither.
\end{remark}

\begin{remark}[Finiteness of frame classes for varying forms]\label{p8:sd8:rem:route}
Part~III's finite class number (\xlab{p3:prop:reduction}(b), from Borel) concerns $\mathrm{U}(V)(\Ep)\backslash\mathrm{U}(1_n)(\Af)/K$ for one hermitian space $V$. Here $\Gamma=\GL_a(E)$
acts on the frames of all forms $\beta$ with $x^*\beta x\in\sZhat^\times\cdot1$ for some $x$. The classes $\Gamma\backslash\svD/\svK$ map to the $\Gamma$-classes of such forms
$\beta$ (up to $\beta\mapsto z^*\beta z$), with fibre over $\beta$ the set $\mathrm{U}(\beta)(\Ep)\backslash\{\text{frames for }\beta\}/\svK$. So a route through Part~III would need two
more inputs: finiteness of the $\Gamma$-classes of these forms (a statement about hermitian forms over $E$ that are locally similar to the unit form, e.g.\ via the
Hasse principle), and control of the multipliers $\varepsilon$. \Cref{p8:sd8:prop:finite} avoids both. Its proof is Part~III's own short-basis argument (\xlab{p3:lem:shortbasis},
\xlab{p3:gf:latticegen} and \xlab{p3:gf:geomnum}), run for a variable form $\beta$ and a unit $\varepsilon$. This matches the formal proof, which also proves finiteness for all forms at once,
by Mahler's criterion .
\end{remark}

\subsection{Local lemmas at a split place}\label{p8:sd7:sec:local}
Throughout this subsection $F$ is a non-archimedean local field with ring of integers $\cO$, maximal ideal $\mathfrak p$, uniformiser $\varpi$, residue field of order $q$, and
normalised valuation $\ord$ ($\ord\varpi=1$). Matrices are $a\times a$, $a\ge1$; $E_{ij}$ are the matrix units and $e_j$ the standard basis vectors.

\begin{definition}[Pro-$p$ Iwahori subgroup; dominance]\label{p8:sd7:def:local}
$\svI\subset\GL_a(\cO)$ is the group of $g\in\GL_a(\cO)$ with $g_{ij}\in\mathfrak p$ for $i>j$ and $g_{ii}\in1+\mathfrak p$: the preimage of the upper unitriangular group under
reduction modulo $\mathfrak p$. It is an open compact subgroup. $\svN\subseteq\svI$ is the group of upper unitriangular matrices with entries in $\cO$, and $T(\cO)$ the group of
diagonal matrices with unit entries; $T(\cO)$ normalises $\svI$. A diagonal $t=\mathrm{diag}(t_1,\dots,t_a)\in\GL_a(F)$ is \emph{dominant} if
$\ord t_1\ge\ord t_2\ge\dots\ge\ord t_a$, and \emph{strictly dominant} if the inequalities are strict.
\end{definition}
For $t,s$ dominant (resp.\ strictly dominant) $ts$ is dominant (resp.\ strictly dominant). For $d\in T(\cO)$ and $g\in\svI$, $dgd^{-1}$ has the entries $d_ig_{ij}d_j^{-1}$ of the same
valuations and the same diagonal, so it lies in $\svI$.

\begin{lemma}[\AnalysisTag{REP}\enspace Iwahori factorisation; products of double cosets]\label{p8:sd7:lem:fact}
\textup{(a)} Every $g\in\svI$ is $g=u\,l$ with $u\in\svN$ and $l\in\svI$ lower triangular.
\textup{(b)} If $t$ is dominant, $tut^{-1}\in\svN$ for $u\in\svN$, and $t^{-1}lt\in\svI$ for every lower triangular $l\in\svI$.
\textup{(c)} If $t,s$ are dominant, then $\svI t\svI\cdot\svI s\svI\subseteq\svI ts\svI$.
\end{lemma}
\begin{proof}
(a) Induction on $a$; $a=1$ is clear. As $g_{aa}\in1+\mathfrak p$ is a unit, $u_1=1-\sum_{i<a}(g_{ia}/g_{aa})E_{ia}\in\svN$, and $g'=u_1g\in\svI$ has last column
$g_{aa}e_a$ and the same last row as $g$. Its upper left block $g''$ has entries $g_{ij}-g_{ia}g_{aj}/g_{aa}\equiv g_{ij}\bmod\mathfrak p$ ($g_{aj}\in\mathfrak p$ for $j<a$),
so $g''$ lies in the group $\svI$ of size $a-1$. By induction $g''=u''l''$; then $g'=\mathrm{diag}(u'',1)\,l$ with $l$ lower triangular (upper left block $l''$, last row that
of $g'$), and $l=\mathrm{diag}(u'',1)^{-1}g'\in\svI$. So $g=u_1^{-1}\mathrm{diag}(u'',1)\,l$.
(b) The entries of $tut^{-1}$ are $t_iu_{ij}t_j^{-1}$, non-zero only for $i\le j$, where $\ord(t_i/t_j)\ge0$; the diagonal is $1$. The entries of $t^{-1}lt$ are $t_i^{-1}l_{ij}t_j$,
non-zero only for $i\ge j$, where $\ord(t_j/t_i)\ge0$; so they are integral, those below the diagonal lie in $\mathfrak p$, the diagonal is that of $l$, and the determinant is
unchanged.
(c) Let $k,l,k',l'\in\svI$. By (a), $lk'=ul''$ with $u\in\svN$ and $l''\in\svI$ lower triangular. Then
$ktlk'sl'=k\,(tut^{-1})\,ts\,(s^{-1}l''s)\,l'\in\svI ts\svI$ by (b).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Eigenvalues on a strictly dominant double coset]\label{p8:sd7:lem:eigen}
Let $s=\mathrm{diag}(s_1,\dots,s_a)$ be strictly dominant and $h\in\svI s\svI$. Then the characteristic polynomial of $h$ has $a$ roots in a splitting field, of
valuations $\ord s_1,\dots,\ord s_a$ \textup{(}for the extension of $\ord$\textup{)}; in particular they are distinct, and the characteristic polynomial is separable.
\end{lemma}
\begin{proof}
Write $h=ksl$ with $k,l\in\svI$; then $lhl^{-1}=gs$ with $g=lk\in\svI$, and $h$, $gs$ have the same characteristic polynomial $X^a+\sum_{k=1}^a(-1)^k\epsilon_kX^{a-k}$,
where $\epsilon_k$ is the sum of the principal $k\times k$ minors of $gs$. For $S\subseteq\{1,\dots,a\}$ with $|S|=k$, the principal minor of $gs$ on $S$ is
$\det(g_{S,S})\prod_{i\in S}s_i$. Since $g$ is upper unitriangular modulo $\mathfrak p$, so is $g_{S,S}$, and $\det(g_{S,S})\in1+\mathfrak p$; for every $S$ it is integral. As
$\ord s_1>\dots>\ord s_a$, the minimum of $\sum_{i\in S}\ord s_i$ over $|S|=k$ is attained only at $S_k=\{a-k+1,\dots,a\}$; so $\ord\epsilon_k=A_k:=\sum_{i>a-k}\ord s_i$
(strict triangle inequality). The points $(a-k,A_k)$, $k=0,\dots,a$, joined in order, form a chain whose segment over $[a-k-1,a-k]$ has slope $A_k-A_{k+1}=-\ord s_{a-k}$. These
slopes $-\ord s_1<-\ord s_2<\dots<-\ord s_a$ increase from left to right, so the chain is convex and is the Newton polygon of the characteristic polynomial (its constant term
$\pm\det(gs)$ is non-zero). By \cite[Ch.~II, (6.3), p.~145]{Neukirch1999}, a segment of slope $-\ord s_i$ and horizontal length $1$ gives exactly one root of valuation $\ord s_i$.
\end{proof}

\emph{Smooth vectors and averages.} Let $\varrho$ be a representation of $\GL_a(F)$ on a complex vector space $V$. A vector is \emph{smooth} if it is fixed by an open
subgroup; the smooth vectors form a $\GL_a(F)$-stable subspace $V^\infty$ ($\varrho(g)v$ is fixed by $gHg^{-1}$ if $v$ is fixed by $H$). Every $\svI$-fixed vector is smooth, as
$\svI$ is open. For $v\in V^\infty$ let $H\subseteq\svI$ be an open subgroup fixing $v$ (of finite index, $\svI$ being compact) and put
\[
\svmean(v)=[\svI:H]^{-1}\sum_{k\in\svI/H}\varrho(k)v .
\]
This does not depend on $H$: comparing $H$ and $H'$ with $H\cap H'$, each coset of $H$ is the union of $[H:H\cap H']$ cosets of $H\cap H'$ on which $\varrho(k)v$ is constant.
Hence $\svmean$ is linear (take $H$ fixing two given vectors).

\begin{lemma}[\AnalysisTag{REP}\enspace Averages and the operators $U_t$]\label{p8:sd7:lem:mean}
Let $v\in V^\infty$.
\textup{(a)} $\svmean(v)$ is $\svI$-fixed; $\svmean(\varrho(k)v)=\svmean(v)$ for $k\in\svI$; $\svmean(v)=v$ if $v$ is $\svI$-fixed.
\textup{(b)} $\varrho(d)\svmean(v)=\svmean(\varrho(d)v)$ for $d\in T(\cO)$.
\textup{(c)} For dominant $t$ let $U_t\colon V^{\svI}\to V^{\svI}$, $U_tx=\svmean(\varrho(t)x)$. If $t,s$ are dominant, then $U_tU_s=U_{ts}$.
\end{lemma}
\begin{proof}
(a) Left multiplication by $k'\in\svI$ permutes $\svI/H$. The vector $\varrho(k)v$ is fixed by $kHk^{-1}$, and $k'\mapsto k'k^{-1}$ maps a set of representatives of $\svI/H$ to one of
$\svI/kHk^{-1}$. The last claim is clear.
(b) $\varrho(d)\svmean(v)=[\svI:H]^{-1}\sum_k\varrho(dkd^{-1})\varrho(d)v$; $\varrho(d)v$ is fixed by $dHd^{-1}\subseteq\svI$, and $k\mapsto dkd^{-1}$ induces a bijection
$\svI/H\to\svI/dHd^{-1}$.
(c) Let $x\in V^{\svI}$ and $v=\varrho(s)x$, fixed by $H=\svI\cap s\svI s^{-1}$, an open subgroup of $\svI$. By \cref{p8:sd7:lem:fact}(a), every $k\in\svI$ is $k=ul$ with
$u\in\svN$ and $l\in\svI$ lower triangular, and $l\in s\svI s^{-1}$ by \cref{p8:sd7:lem:fact}(b), so $l\in H$. So the cosets of $\svI/H$ have representatives $u$ in $\svN$, and
$\varrho(t)\svmean(v)=[\svI:H]^{-1}\sum_u\varrho(tut^{-1})\varrho(ts)x$ with $tut^{-1}\in\svN\subseteq\svI$. Applying $\svmean$ and (a) gives
$\svmean(\varrho(t)\svmean(v))=\svmean(\varrho(ts)x)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Quadratic relation]\label{p8:sd7:lem:quad}
Let $1\le c<a$, let $S$ be the permutation matrix of the transposition of $c$ and $c+1$, and for $u\in\cO^\times$ let $d_u\in T(\cO)$ have the entry $-u^{-1}$ at $c$, $u$ at
$c+1$ and $1$ elsewhere. Let $x\in V^\infty$ be fixed by $1+rE_{c+1,c}$ for every $r\in\cO$, and suppose $\svmean(\varrho(d_u)x)=z_0$ for all $u\in\cO^\times$. Then
\[
q\,\svmean\bigl(\varrho(S)\svmean(x)\bigr)=\svmean(\varrho(S)x)+(q-1)z_0 .
\]
\end{lemma}
\begin{proof}
Write $n(w)=1+wE_{c,c+1}$ and $n^-(w)=1+wE_{c+1,c}$; $n(w)\in\svN$ for $w\in\cO$, and $n^-(w)\in\svI$ for $w\in\mathfrak p$. Note $Sn(w)=n^-(w)S$.
\emph{Step 1.} For $w\in\cO$: $\svmean(\varrho(Sn(w))x)=\svmean(\varrho(S)x)$ if $w\in\mathfrak p$, and $=z_0$ if $w\in\cO^\times$. The first case: $Sn(w)=n^-(w)S$ with
$n^-(w)\in\svI$, and \cref{p8:sd7:lem:mean}(a). The second: in rows and columns $c,c+1$,
\[
\begin{pmatrix}0&1\\1&w\end{pmatrix}=\begin{pmatrix}1&w^{-1}\\0&1\end{pmatrix}\begin{pmatrix}-w^{-1}&0\\0&w\end{pmatrix}\begin{pmatrix}1&0\\w^{-1}&1\end{pmatrix},
\]
so $Sn(w)=n(w^{-1})\,d_w\,n^-(w^{-1})$. Here $n(w^{-1})\in\svI$ and $n^-(w^{-1})$ fixes $x$, so the value is $\svmean(\varrho(d_w)x)=z_0$.
\emph{Step 2.} For $g\in\svI$ there is $z\in\cO$ with $S\,g\,n(z)\,S^{-1}\in\svI$. Indeed put $z=-g_{c,c+1}/g_{cc}\in\cO$ ($g_{cc}$ is a unit), and $g'=gn(z)\in\svI$; then
$g'_{c,c+1}=0$. The entries of $Sg'S^{-1}$ are $g'_{\tau(i)\tau(j)}$, $\tau$ the transposition. For $i>j$ with $(i,j)\ne(c+1,c)$, also $\tau(i)>\tau(j)$, so the entry lies
in $\mathfrak p$; the entry at $(c+1,c)$ is $g'_{c,c+1}=0$; the diagonal entries lie in $1+\mathfrak p$; the determinant is a unit.
\emph{Step 3.} Let $\mathcal R\subset\cO$ be a set of representatives of $\cO/\mathfrak p$ and $y=\sum_{\nu\in\mathcal R}\varrho(n(\nu))x$. By \cref{p8:sd7:lem:mean}(a),
$\svmean(y)=q\,\svmean(x)$. Let $g\in\svI$, $z$ as in Step~2 and $\kappa=Sgn(z)S^{-1}\in\svI$. As $n(z)n(\nu-z)=n(\nu)$, $Sgn(\nu)=\kappa\,Sn(\nu-z)$, so by
\cref{p8:sd7:lem:mean}(a) and Step~1
\[
\svmean(\varrho(S)\varrho(g)y)=\sum_{\nu\in\mathcal R}\svmean\bigl(\varrho(Sn(\nu-z))x\bigr)=\svmean(\varrho(S)x)+(q-1)z_0,
\]
because $\nu-z\in\mathfrak p$ for exactly one $\nu\in\mathcal R$. Let $H\subseteq\svI$ be open and fix $y$. Then
$q\,\svmean(\varrho(S)\svmean(x))=\svmean(\varrho(S)\svmean(y))=[\svI:H]^{-1}\sum_{g\in\svI/H}\svmean(\varrho(S)\varrho(g)y)=\svmean(\varrho(S)x)+(q-1)z_0$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace An injective $U_t$]\label{p8:sd7:prop:inj}
Let $t_0=\mathrm{diag}(\varpi^{-1},\varpi^{-2},\dots,\varpi^{-a})$; it is strictly dominant. For every representation $\varrho$ of $\GL_a(F)$, $U_{t_0}$ is injective on $V^{\svI}$.
\end{proposition}
\begin{proof}
For $1\le c\le a$ let $s_c$ be diagonal with entries $1$ at $i<c$ and $\varpi^{-1}$ at $i\ge c$; it is dominant, and $t_0=s_1s_2\cdots s_a$. By
\cref{p8:sd7:lem:mean}(c), $U_{t_0}=U_{s_1}\cdots U_{s_a}$, so it suffices that each $U_{s_c}$ is injective. Fix $c$ and $x\in V^{\svI}$ with $U_{s_c}x=0$.

For a permutation $\psi$ of $\{1,\dots,a\}$ let $Q_\psi$ be the matrix with $Q_\psi e_j=e_{\psi(j)}$; so $Q_{\psi\psi'}=Q_\psi Q_{\psi'}$ and $Q_\psi^{-1}E_{ij}Q_\psi=E_{\psi^{-1}(i)\psi^{-1}(j)}$. Let
$\pi_c(i)=i-c+1$ for $i\ge c$ and $\pi_c(i)=i-c+1+a$ for $i<c$, and put $n=Q_{\pi_c}s_c$.

\emph{$n^{-1}\svI n\subseteq\svI$.} For $g\in\svI$, $(n^{-1}gn)_{ij}=s_{c,i}^{-1}\,g_{\pi_c(i)\pi_c(j)}\,s_{c,j}$, whose valuation is $\ord g_{\pi_c(i)\pi_c(j)}+\eta(i)-\eta(j)$ with
$\eta(i)=1$ for $i\ge c$ and $0$ otherwise. Since $\ord g_{\pi_c(i)\pi_c(j)}\ge[\pi_c(i)>\pi_c(j)]$, it suffices that $[\pi_c(i)>\pi_c(j)]+\eta(i)-\eta(j)\ge[i>j]$ for
$i\ne j$. If $\eta(i)=\eta(j)$, $\pi_c$ preserves the order of $i,j$. If $i\ge c>j$, the left side is $0+1$. If $i<c\le j$, it is $1-1=0=[i>j]$. The diagonal entries
are those of $g$, and $\det(n^{-1}gn)=\det g$.

Hence $y=\varrho(n)x$ is $\svI$-fixed: $\varrho(k)y=\varrho(n)\varrho(n^{-1}kn)x=y$. For a permutation $\psi$ let $P(\psi)$ be the statement $\svmean(\varrho(Q_\psi)y)=0$.
\emph{Start}: $\svmean(\varrho(Q_{\pi_c}^{-1})y)=\svmean(\varrho(s_c)x)=U_{s_c}x=0$, so $P(\pi_c^{-1})$ holds.
\emph{Move}: if $P(\psi)$ holds and $\psi^{-1}(h)>\psi^{-1}(h+1)$ for some $1\le h<a$, then $P(\tau_h\psi)$ holds, $\tau_h$ the transposition of $h,h+1$. Indeed let
$z=\varrho(Q_\psi)y$, so $\svmean(z)=0$. For $r\in\cO$, $Q_\psi^{-1}(1+rE_{h+1,h})Q_\psi=1+rE_{\psi^{-1}(h+1),\psi^{-1}(h)}\in\svN$, which fixes $y$; so $z$ is fixed by
$1+rE_{h+1,h}$. For $u\in\cO^\times$, $\svmean(\varrho(d_u)z)=\varrho(d_u)\svmean(z)=0$ (\cref{p8:sd7:lem:mean}(b)). \Cref{p8:sd7:lem:quad} (with $c=h$, $z_0=0$, $S=Q_{\tau_h}$)
gives $\svmean(\varrho(Q_{\tau_h})z)=q\,\svmean(\varrho(Q_{\tau_h})\svmean(z))=0$, and $\varrho(Q_{\tau_h})z=\varrho(Q_{\tau_h\psi})y$.
\emph{Sorting}: in terms of $\varphi=\psi^{-1}$ the move replaces $\varphi$ by $\varphi\circ\tau_h$, exchanging the values at the adjacent positions $h,h+1$ when
$\varphi(h)>\varphi(h+1)$; this lowers the number of inversions of $\varphi$ by one. A permutation other than the identity has such a position. Starting from
$\varphi=\pi_c$, finitely many moves reach $\varphi=1$, so $P(1)$ holds: $0=\svmean(y)=y$. As $\varrho(n)$ is invertible, $x=0$.
\end{proof}

\subsection{Hecke elements at split places, and the test function}\label{p8:sd7:sec:global}
From now on $E$, $\mathfrak N\ne0$, $K=\sKN$ and $\tH(\mathfrak N)$ are as in \cref{p8:seed:sec}, \cref{p8:sd2:sec:occurs}. For a finite place $w$ of $E$, $\cO_w$ is the ring of integers of $E_w$.

\begin{lemma}[\NumberTag{AUT}\enspace The level at a split place]\label{p8:sd7:lem:level}
Let $w$ be a split place with $\mathfrak N\notin\bar w$, and $L_w=\iota_w^{-1}(K)\subseteq\GL_a(E_w)$.
\textup{(a)} $L_w=\{m\in\GL_a(\cO_w):m\equiv1\bmod\mathfrak N\cO_w\}$, an open subgroup of $\GL_a(\cO_w)$. If moreover $\mathfrak N\in w$, then $L_w\subseteq\svI$.
\textup{(b)} An element $g\in\sGU$ with $\delta_w(g)=1$ \textup{(}i.e.\ $g_w=1$\textup{)} commutes with $\iota_w(m)$ for every $m\in\GL_a(E_w)$.
\textup{(c)} For $k\in K$: $\delta_w(k)\in L_w$, and $k=\iota_w(\delta_w(k))\,k'$ with $k'\in K$ commuting with $\iota_w(\GL_a(E_w))$.
\end{lemma}
\begin{proof}
(a) $\iota_w(m)$ always lies in $\sGU$ (\cref{p8:seed:lem:split}(a)). It lies in $\GL_a(\Ohat)$ if and only if $m^{-\mathsf T}\in\GL_a(\cO_w)$ and $\bar m\in\GL_a(\cO_{\bar w})$, i.e.\ $m\in\GL_a(\cO_w)$.
The congruence at $\bar w$ is empty, as $\mathfrak N$ is a unit in $\cO_{\bar w}$. At $w$, $m^{-\mathsf T}\equiv1$ if and only if $m\equiv1\bmod\mathfrak N\cO_w$ (if $X=1+Y$ with
$Y\equiv0$, then $X^{-1}-1=-YX^{-1}\equiv0$). The set is open, as $\mathfrak N\cO_w$ is a non-zero ideal. If $\mathfrak N\in w$, $m\equiv1\bmod\mathfrak p_w$ for $m\in L_w$, so $m\in\svI$.
(b) By \cref{p8:seed:lem:split}(b), $g\iota_w(m)g^{-1}=\iota_w(\delta_w(g)m\delta_w(g)^{-1})=\iota_w(m)$.
(c) $k\in\GL_a(\Ohat)$, so $k_w\in\GL_a(\cO_w)$ with $k_w\equiv1\bmod\mathfrak N\cO_w$, and $\delta_w(k)=k_w^{-\mathsf T}$ satisfies the same; so $\delta_w(k)\in L_w$ by (a), i.e.\
$\iota_w(\delta_wk)\in K$. Put $k'=\iota_w(\delta_wk)^{-1}k\in K$. It lies in $\sGU$, and $\delta_w(k')=\delta_w(k)^{-1}\delta_w(k)=1$ ($\delta_w$ is a homomorphism and
$\delta_w\circ\iota_w=\mathrm{id}$, \cref{p8:seed:lem:split}(a)); so (b) applies.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Averaging at a split place]\label{p8:sd7:lem:avg}
Let $w$ be a split place with $\mathfrak N\notin\bar w$, let $J\subseteq\GL_a(\cO_w)$ be a subgroup containing $L_w$, and $\chi\colon J\to\C^\times$ a homomorphism trivial on
$L_w$. Let $t\in\GL_a(E_w)$ and let $z$ be a central element of $\GL_a(\Af)$ with $z\,\iota_w(t)\in\sGU^+$. Put $U=J\cap L_w\cap tL_wt^{-1}$, a subgroup of finite index
in $J$, fix a set $\mathcal R$ of representatives of $J/U$, and put
\[
b=[J:U]^{-1}\sum_{j\in\mathcal R}\chi(j)^{-1}\,[\iota_w(j)\,z\,\iota_w(t)]\ \in\C[\GL_a(\Af)].
\]
Then $b\in\tH(\mathfrak N)$, $b$ is of type $(J,\chi)$ at $w$ \textup{(}as in \cref{p8:sd2:sec:occurs}, \S\ref{p8:sd2:sec:vanish}, with $w$ in place of $w_0$: in every representation $\pi$,
$\pi(b)$ maps $K$-fixed vectors to vectors on which $\pi(\iota_w(j))$ acts by $\chi(j)$, $j\in J$\textup{)}, and for every representation $\pi$ of $\GL_a(\Af)$ and every $K$-fixed vector $x$,
\begin{equation}\label{p8:sd7:eq:avg}
\pi(z)^{-1}\pi(b)x=[J:U]^{-1}\sum_{j\in\mathcal R}\chi(j)^{-1}\pi(\iota_w(j))\,\pi(\iota_w(t))x .
\end{equation}
In particular, if $t=1$ and $z=1$, then $\pi(b)x=x$ for every $K$-fixed $x$ with $\pi(\iota_w(j))x=\chi(j)x$ for all $j\in J$.
\end{lemma}
\begin{proof}
\emph{Finite index.} $L_w$ and $tL_wt^{-1}$ are open, so $L'=L_w\cap tL_wt^{-1}\cap\GL_a(\cO_w)$ has finite index in the compact group $\GL_a(\cO_w)$, and $J/U$ injects into
$\GL_a(\cO_w)/L'$.

\emph{The formula.} \eqref{p8:sd7:eq:avg} holds because $z$ is central and $\pi(\iota_w(j)z\iota_w(t))=\pi(z)\pi(\iota_w(j))\pi(\iota_w(t))$. Its right side does not depend
on $\mathcal R$: $v=\pi(\iota_w(t))x$ is fixed by $\iota_w(U)$, since for $u\in U$, $\pi(\iota_w(u))v=\pi(\iota_w(t))\pi(\iota_w(t^{-1}ut))x$ with $t^{-1}ut\in L_w$, and
$\chi(ju)=\chi(j)$ ($u\in L_w$).

\emph{Type.} Let $j'\in J$. Left multiplication by $j'$ permutes $J/U$: $j'j=j''u$ with $j''\in\mathcal R$, $u\in U$, and $\chi(j)^{-1}=\chi(j')\chi(j'')^{-1}$. So
$\pi(\iota_w(j'))\,\pi(z)^{-1}\pi(b)x=\chi(j')\,\pi(z)^{-1}\pi(b)x$, and since $\pi(z)$ commutes with $\pi(\iota_w(j'))$, $\pi(\iota_w(j'))\pi(b)x=\chi(j')\pi(b)x$.

\emph{Membership in $\tH(\mathfrak N)$.} $\iota_w(j)\in\sGU^+$ for $j\in\GL_a(\cO_w)$ (it lies in $\sGU\cap\GL_a(\Ohat)$), and $\sGU^+$ is a monoid, so $b$ is supported on $\sGU^+$. Let $x$ be
$K$-fixed and $k\in K$; write $k=\iota_w(\delta_wk)k'$ as in \cref{p8:sd7:lem:level}(c). $k'$ commutes with each $\iota_w(j)z\iota_w(t)$ ($z$ central), so
$\pi(k')\pi(b)x=\pi(b)\pi(k')x=\pi(b)x$. And $\delta_wk\in L_w\subseteq J$ with $\chi(\delta_wk)=1$, so by the type property
$\pi(k)\pi(b)x=\pi(\iota_w(\delta_wk))\pi(b)x=\pi(b)x$.

\emph{The last claim.} With $t=1$, $z=1$, $U=L_w$, each term of \eqref{p8:sd7:eq:avg} is $\chi(j)^{-1}\chi(j)x=x$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Strictly dominant elements are regular]\label{p8:sd7:lem:reg}
Let $w$ be a split place with $\mathfrak N\notin\bar w$ and $L_w\subseteq\svI$ \textup{(}the pro-$p$ Iwahori subgroup of $\GL_a(E_w)$\textup{)}. Call $g\in\GL_a(\Af)$ \emph{strictly
dominant at $w$} if $\delta_w(g)\in\svI s\svI$ for some strictly dominant $s$. Products of elements strictly dominant at $w$ are strictly dominant at $w$. If $b\in\tH(\mathfrak N)$
is a linear combination of elements strictly dominant at $w$, then $b$ is regular.
\end{lemma}
\begin{proof}
The first claim is \cref{p8:sd7:lem:fact}(c), as $\delta_w$ is a homomorphism. Let $b=\sum_ga_g[g]$, and suppose $\varphi_b(x^{-1}y^{-1}xK)\ne0$ with $x\in\GL_a(\Af)$,
$y\in\Gamma$. Then some $g$ with $a_g\ne0$ lies in $x^{-1}y^{-1}xK$, so $k=g^{-1}x^{-1}y^{-1}x\in K$ and $\delta_w(k)\in L_w\subseteq\svI$ (\cref{p8:sd7:lem:level}(c)). Hence
$\delta_w(x)^{-1}\delta_w(y^{-1})\delta_w(x)=\delta_w(g)\delta_w(k)\in\svI s\svI$. As $\delta_w(y^{-1})=y^{\mathsf T}$ (with $y$ read in $\GL_a(E_w)$), $y^{\mathsf T}$ is conjugate to an element of
$\svI s\svI$; by \cref{p8:sd7:lem:eigen}, $\sch y=\sch y^{\mathsf T}$ has distinct roots, so it is separable (over $E_w$, hence over $E$).
\end{proof}

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace The test function; Input T]\label{p8:sd7:thm:test}
Let $w_0\ne w_1$ be split places with $\mathfrak N\notin\bar w_0$, $\mathfrak N\in w_1$, $\mathfrak N\notin\bar w_1$; let $J\subseteq\GL_a(\cO_{w_0})$ be a subgroup containing
$L_{w_0}=\iota_{w_0}^{-1}(K)$ and $\chi\colon J\to\C^\times$ a homomorphism with $(J,\chi)$ cuspidal; and suppose $L_{w_1}=\iota_{w_1}^{-1}(K)$ lies in the pro-$p$ Iwahori subgroup
$\svI$ of $\GL_a(E_{w_1})$ \textup{(}automatic by \cref{p8:sd7:lem:level}(a)\textup{)}. Let $\pi$ be a representation of $\GL_a(\Af)$ on a complex vector space and $f$ a $K$-fixed test
vector \textup{(}$f\ne0$, $\pi(\iota_{w_0}(j))f=\chi(j)f$ for $j\in J$, $\pi(\iota_{w_1}(k))f=f$ for $k\in\GL_a(\cO_{w_1})$\textup{)}. Let $c\in\tH(\mathfrak N)$ be a combination of
elements $g\in\sGU$ with $g_{w_1}=1$, and $\pi(c)f=f$. Then there is $b\in\tH(\mathfrak N)$ such that for every $k\ge0$: $\pi((bc)^k)f\ne0$, and $(bc)^{k+1}$ is regular and of type
$(J,\chi)$ at $w_0$.
\end{theorem}
\begin{proof}
\emph{$\chi$ is trivial on $L_{w_0}$.} For $g\in L_{w_0}\subseteq J$, $\chi(g)f=\pi(\iota_{w_0}(g))f=f$ ($\iota_{w_0}(g)\in K$), and $f\ne0$.

\emph{The element $b_0$.} \Cref{p8:sd7:lem:avg} at $w_0$ with $(J,\chi)$, $t=1$, $z=1$ gives $b_0\in\tH(\mathfrak N)$ of type $(J,\chi)$ at $w_0$, supported on $\iota_{w_0}(J)$, with
$\pi(b_0)f=f$.

\emph{The element $b_1$.} Let $p$ be the residue characteristic of $w_1$, $t_0=\mathrm{diag}(\varpi^{-1},\dots,\varpi^{-a})\in\GL_a(E_{w_1})$ as in \cref{p8:sd7:prop:inj}, $N=p^a$
and $z=N^{-1}\cdot1$ (central). Then $z\in\sGU$ ($N^2z^*z=1$), $\iota_{w_1}(t_0)\in\sGU$, and $(z\iota_{w_1}(t_0))^{-1}=N\iota_{w_1}(t_0^{-1})$ has components $Nt_0$ at $w_1$ (entries
$N\varpi^{-i}$, integral as $\ord_{w_1}N\ge a$), $N\bar t_0^{-1}$ at $\bar w_1$ and $N\cdot1$ elsewhere, all integral; so $z\iota_{w_1}(t_0)\in\sGU^+$. \Cref{p8:sd7:lem:avg} at $w_1$
with $J=\svI\supseteq L_{w_1}$, $\chi=1$, $t=t_0$ and this $z$ gives $b_1\in\tH(\mathfrak N)$ such that $\pi(b_1)$ maps $K$-fixed vectors to $\iota_{w_1}(\svI)$-fixed vectors, and,
by \eqref{p8:sd7:eq:avg}, for $K$-fixed and $\iota_{w_1}(\svI)$-fixed $x$:
\[
\pi(z)^{-1}\pi(b_1)x=U_{t_0}x,
\]
where $U_{t_0}$ is formed for the representation $\varrho=\pi\circ\iota_{w_1}$ of $\GL_a(E_{w_1})$ (\cref{p8:sd7:lem:mean}). Indeed, the right side of \eqref{p8:sd7:eq:avg} is the average
of $\varrho(j)\varrho(t_0)x$ over $\svI/U$, and $U$ fixes $\varrho(t_0)x$; this is $\svmean(\varrho(t_0)x)$. By \cref{p8:sd7:prop:inj}, $\pi(b_1)x\ne0$ if $x\ne0$.

\emph{Commutation and support.} Since $\mathfrak N\in w_1$ and $\mathfrak N\notin\bar w_0$, $w_1\ne\bar w_0$; also $w_1\ne w_0$. So every $\iota_{w_0}(j)$ has component $1$ at $w_1$, and
$c'=b_0c$ is a combination of elements $g\in\sGU$ with $g_{w_1}=1$. Each such $g$ commutes with every $\iota_{w_1}(j)z\iota_{w_1}(t_0)$ (\cref{p8:sd7:lem:level}(b); $z$ central), so
$b_1c'=c'b_1$. Moreover $\delta_{w_1}(\iota_{w_1}(j)z\iota_{w_1}(t_0)g)=j\cdot N\cdot t_0\in\svI(Nt_0)\svI$, and $Nt_0$ is strictly dominant; so $b_1c'$ is a combination of elements
strictly dominant at $w_1$, and so are its powers (\cref{p8:sd7:lem:reg}; the support of a product lies in the products of the supports).

\emph{Conclusion.} Put $b=b_1b_0\in\tH(\mathfrak N)$, so $bc=b_1c'$. For $k\ge0$, $(bc)^k=b_1^kc'^k$, and $\pi(c')f=\pi(b_0)\pi(c)f=f$, so $\pi((bc)^k)f=\pi(b_1)^kf$. By induction
$\pi(b_1)^kf$ is $K$-fixed (as $b_1\in\tH(\mathfrak N)$), $\iota_{w_1}(\svI)$-fixed (for $k=0$ because $\svI\subseteq\GL_a(\cO_{w_1})$) and non-zero (by the injectivity above). So
$\pi((bc)^k)f\ne0$. By \cref{p8:sd7:lem:reg} (at $w_1$: $\mathfrak N\notin\bar w_1$, $L_{w_1}\subseteq\svI$), $(bc)^{k+1}\in\tH(\mathfrak N)$ is regular. Finally
$(bc)^{k+1}=(b_1c')(bc)^k=b_0\,\bigl(c\,b_1\,(bc)^k\bigr)$, because $b_1c'=c'b_1=b_0cb_1$. The second factor maps $K$-fixed vectors to $K$-fixed vectors, and $b_0$ maps those to
vectors on which $\iota_{w_0}(J)$ acts by $\chi$; so $(bc)^{k+1}$ is of type $(J,\chi)$ at $w_0$.
\end{proof}
This is Input~T of \cref{p8:sd2:sec:occurs} (\S\ref{p8:sd2:sec:occurs}) as stated there. The cuspidality of $(J,\chi)$ is not used in the proof; it is carried along for \cref{p8:seed:sec}, which needs it.
\cref{p8:sd7:sec:global} uses no parity of $a$.

\subsection{Interface}\label{p8:sd7:sec:interface}
\emph{Delivered.} Input~D of \cref{p8:sd2:sec:occurs}: (D1), (D2), (D3) are \cref{p8:sd8:thm:trace}(a), (b), (d) (with $\mathfrak N$ neat, $\xi$ on a finite-dimensional $W$). Input~T of \cref{p8:sd2:sec:occurs}:
\cref{p8:sd7:thm:test}. Also, for later blocks: \cref{p8:sd8:prop:finite} (finiteness of the definite classes for every $\mathfrak N\ne0$), \cref{p8:sd8:thm:trace}(c) (the
trace formula without regularity), \cref{p8:sd7:lem:level} (the level at a split place), \cref{p8:sd7:prop:inj} (injectivity of $U_{t_0}$ for every representation).

\emph{Consumed.} From \cref{p8:seed:sec}: \cref{p8:seed:def:frames,p8:seed:def:hecke,p8:seed:def:type,p8:seed:def:neat,p8:seed:def:count}, \cref{p8:seed:lem:framecalc,p8:seed:lem:unique,p8:seed:lem:split,p8:seed:lem:welldef}.
From \cref{p8:sd2:sec:occurs}: the definitions of $\tH(\mathfrak N)$, $\varphi_b$, regularity and type for $b$, $\tM(\mathfrak N,\xi)$ (\S\ref{p8:sd2:sec:vanish}), and of test vectors
(\S\ref{p8:sd2:sec:occurs}). From Part~III: the transference lemma (\xlab{p3:gf:geomnum}). Nothing from I1--I13 or from Part~VII. Constraint (a) (the prime $\ell_1$) and
constraint (b) ($\overline{\Q}_\ell$-coefficients) are not touched: only the split places $w_0$, $w_1$ occur, and no $p$-adic Hodge theory.

\emph{What \cref{p8:sd9:sec} must check when it applies \cref{p8:sd7:thm:test}.} (i) $w_1$ is split with $\mathfrak N\in w_1$, $\mathfrak N\notin\bar w_1$, and $w_0$ is split with $\mathfrak N\notin\bar w_0$,
$w_0\ne w_1$. (ii) The form is fixed by $\iota_{w_1}(\GL_a(\cO_{w_1}))$ and is a $\chi$-eigenvector of $\iota_{w_0}(J)$, with $L_{w_0}\subseteq J\subseteq\GL_a(\cO_{w_0})$. (iii) $c$ is a
combination of elements of $\sGU$ with component $1$ at $w_1$ (for the words $\tau_L$ of \cref{p8:sd2:sec:occurs} this is \cref{p8:sd2:lem:words}(a)).

\subsection{Remarks}\label{p8:sd7:sec:remarks}
\begin{remark}[Relation to the literature]\label{p8:sd7:rem:lit}
\Cref{p8:sd8:thm:trace} is, in substance, the elementary trace formula for algebraic modular forms on a group compact at infinity (Gross's description of the forms by their
values at class representatives, \cite[Prop.~4.3, 4.5, p.~69]{Gross1999}, there for one group and with stabilisers). the formal proof refers to the simple trace formula on a definite group (as recorded in \cref{p8:seed:rem:lit}). \Cref{p8:sd7:lem:quad} is the quadratic relation of the pro-$p$
Iwahori--Hecke algebra for a simple reflection, and \cref{p8:sd7:prop:inj} is a special case of the injectivity of Iwahori-fixed vectors into the Jacquet module (attributed by the formal proof to Moy--Prasad and Morris). Neither citation is used: both are proved here, following the formal proof.
\end{remark}

\begin{remark}[Departures from the formal proof]\label{p8:sd7:rem:departures}
(1) \Cref{p8:sd8:prop:finite}: proved for definite frames and the level $K(\mathfrak N)$, by the short-basis argument of Part~III, \xlab{p3:lem:shortbasis}, adapted; The formal proof proves the finiteness of the
classes of all signed frames for every open $V$ by Mahler's criterion . Weaker statement, sufficient for \cref{p8:sd8:sec:trace}. (2) \Cref{p8:sd8:thm:trace}(a),(c): through
the explicit isomorphism $\tM(\mathfrak N,\xi)\cong W^h$; The formal proof proves an abstract trace identity and applies it with weights $1$. Same
statements. (3) \Cref{p8:sd8:thm:trace}(b): stated for every Hecke function in the sense of \cref{p8:seed:sec} (only finite support is used); The formal proof states it for coset functions of Hecke elements.
Broader. (4) Averages: finite averages over $\svI/H$ instead of the formal proof's Haar mean. (5) \Cref{p8:sd7:lem:eigen}: Newton polygon instead of the formal proof's compactness argument
. the formal proof's lemma is stronger (a conjugation into $s\cdot T(\cO)$); only separability is used. (6) \Cref{p8:sd7:lem:fact}(a): Iwahori
factorisation proved by elimination; the formal proof cites an Iwasawa--Bruhat decomposition. (7) \Cref{p8:sd7:lem:quad}: for the averaging map only; the formal proof for any
$\svI$-invariant linear map. (8) \Cref{p8:sd7:prop:inj}: sorting by inversion count instead of the formal proof's lexicographic maximum. (9) \Cref{p8:sd7:lem:avg}: the conclusion is the
explicit formula \eqref{p8:sd7:eq:avg}; The formal proof states its consequence for linear maps $T$. (10) \Cref{p8:sd7:thm:test}: $N=p^a$ chosen explicitly. None of (2)--(10) changes what is
delivered to \cref{p8:sd2:sec:occurs}.
\end{remark}

\begin{remark}[Correspondence with the formal proof]\label{p8:sd7:rem:corr}

{\sloppy
\emph{Nature of the correspondence.} (1) \Cref{p8:sd8:thm:trace}(a),(b),(d): the formal proof's statements, with (b) broader (every Hecke function) and (a) stronger (the isomorphism with $W^h$, which the formal proof's proof contains implicitly
as a surjection from $W^h$). (2) \Cref{p8:sd8:prop:finite}: \emph{weaker} than the formal proof's finiteness statement for signed frames (definite frames only, the level $K(\mathfrak N)$ only); it is
the special case that the formal proof's finiteness statement for definite classes uses. Its proof takes a different route: The formal proof proves finiteness for the signed frames of some form and every open subgroup
(through a Mahler-type bounded-dual-basis statement) and then specialises to the level of $\mathfrak N$; here the short-basis argument of Part~III, \xlab{p3:lem:shortbasis}, is re-run for a variable form $\beta$ (\cref{p8:sd8:lem:lattice}).
(3) \Cref{p8:sd7:thm:test}: the formal proof's test-function statement, with the formal proof's test-vector hypotheses and conclusion. The formal proof uses
the level condition directly; here it is automatic by \cref{p8:sd7:lem:level}(a), and it is kept in the statement because \cref{p8:sd2:sec:occurs} states it. (4) \Cref{p8:sd7:prop:inj}: the formal proof's injectivity statement with the formal proof's witness $t=\prod_cs_c$ made explicit. (5) \Cref{p8:sd7:lem:eigen}: a
consequence of the formal proof's diagonalisation statement (weaker; only separability is needed). (6) The other statements are the formal proof's up to notation; differences of
proof are collected in \cref{p8:sd7:rem:departures}.\par}
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Flbar}{\overline{\mathbb F}_\ell}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\Fr}{\mathrm{Fr}}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\sGU}{\mathrm{GU}}
\providecommand{\sKN}{K(\mathfrak N)}
\providecommand{\sZhat}{\widehat{\Z}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\cyc}{\varepsilon_\ell}
\providecommand{\gArt}{\operatorname{Art}}
\newcommand{\hcN}{\lVert\cdot\rVert}
\newcommand{\hcloc}{\mathrm{loc}}
\newcommand{\hcRB}{\mathcal R}
\newcommand{\hcP}{P_0}
\newcommand{\hcSig}{\Sigma}
\newcommand{\hcNm}{\mathrm N}

\section{The seed: the twist by an algebraic Hecke character}\label{p8:sd4:sec}

This section proves the twist needed in the seed case, using the notation of \cref{p8:seed:sec,p8:sd2:sec,p8:sd5:sec} and of \cref{p8:ld:sec}. (1) The central character of a central eigenform with coefficients in $\xi$ is an algebraic Hecke character $\omega$ of $K_0$, of infinity type read off from $\xi$ (\cref{p8:sd2:lem:scalar}: exponent $\mu$ at $s_0$, $\mu-B$ at $\overline{s_0}$), and its base change $\omega_E$ to $E$ is unramified at every safe place (\cref{p8:sd4:prop:central}). (2) Every complex embedding $\sigma$ of $E$ with $\iota\circ\sigma$ inducing a safe place restricts to $s_0$ on $K_0$ (\cref{p8:sd4:lem:places}); so $\omega_E$ has the exponent $\mu$ at all of them. (3) The $\ell$-adic avatar of an algebraic Hecke character is unramified at a place where the character is unramified and its exponents over the place vanish, with the expected value on geometric Frobenius elements (\cref{p8:sd4:lem:avatar}); for every $\ell$, $\ell=2$ included, and every place, $E_w/\Ql$ ramified or not. (4) Such an unramified character has, at a place above $\ell$, an invertible period in $\Bmax\otimes\Qlbar$; twisting by $\cyc^d$ times it transports crystallinity, shifts all jumps by $-d$, and multiplies the linear Frobenius at a geometric Frobenius by an explicit scalar (\cref{p8:sd4:lem:period,p8:sd4:lem:twistlocal}). (5) The twist theorem (\cref{p8:sd4:thm:twist}): twisting by $\nu=\cyc^d\,(\omega\hcN^{-d})_\iota$ keeps ``good'', lowers the jumps by the exponent $d$, and replaces the Hecke polynomial of $(t_j\,\omega(\varpi_w)^{-j})_j$ by that of $(t_j)_j$. (6) Its use in the seed (\cref{p8:sd4:cor:seed}): the twist of the representation of \cref{p8:sd5:thm:main} removes the shift $\mu$ of \cref{p8:sd2:sec} and the factor $\omega$. The central-eigenform hypothesis of \cref{p8:sd4:prop:central} is supplied by \cref{p8:sd9:prop:central}. The construction uses Part~VII's avatar and period results, the local-data results of \cref{p8:ld:sec}, and the eigenquotient of \cref{p8:sd5:thm:main}. The twist uses an unramified-character period from Fontaine's Hilbert~90 rather than the general local--global compatibility for avatars.

\phantomsection\label{p8:sd4:sec:intro}
\cref{p8:sd2:sec} produces, from a form $f$ of weight $\kappa$ on the definite unitary group, a representation $\xi$ of $\GL_a(E)$ whose central scalars
$\overline{i(x)}\cdot1$ act by $s_0(x)^{-\mu}\overline{s_0}(x)^{-(\mu-B)}$, and shows that the Hecke eigenvalues $\theta$ of the transferred eigenform $\psi$
occur in the weights $z+\mu$, $z$ a jump of $\kappa$ at $\tau_0$ (\cref{p8:sd2:thm:coeff}); \cref{p8:sd5:thm:main} turns occurrence into a Galois representation
$\rho_\theta$ with these jumps, killed by the Hecke polynomials of $\theta$ (\cref{p8:sd5:thm:main}). Two corrections are needed before the representations
for the various $\tau_0$ can be joined (\cref{p8:sd6:prop:join}): the jumps carry the shift $\mu$, and the eigenvalues $\theta(w,j)$ of $\psi$ are those of $f$ multiplied by
$\omega_E(\varpi_w)^{-j}$, $\omega$ the central character of $\psi$. Both are removed at once by twisting with one
character $\nu$ of $G_E$, which is $\cyc^{\mu}$ times the avatar of $\omega_E\hcN^{-\mu}$. \cref{p8:sd4:sec} proves what this twist needs, and nothing more.

{\sloppy
\emph{What the seed consumes from the formal proof.} The seed argument applies the twist lemma at the safe places of the level:
the places of most Frobenius data (not above $\ell$), the place $v$ of the embedding $\varepsilon$ (above $\ell$), and the auxiliary place $w'$ (above $\ell$ or not).
The prime $\ell$ is arbitrary, and $E_v/\Ql$ may be ramified (every safe place over $p\le7$ is ramified, \cref{p8:mod:lem:safe}). The twist lemma in turn uses
the avatar only at places $w$ where the infinity type of $\omega_E\hcN^{-\mu}$ vanishes at every embedding inducing $w$. There the avatar is \emph{unramified}; so the only $p$-adic Hodge theory
needed is for unramified characters and for powers of $\cyc$. The formal proof's local--global compatibility for avatars of arbitrary type
is used in the formal proof for all ranks and in the congruence part, not in the seed; the crystalline avatar of a character of non-zero type over $w$ does
not arise here.\par}

\subsection{Conventions}\label{p8:sd4:sec:conv}
$E$, $K_0$, $i\colon K_0\to E$, $s_0$, $\Psi$, $v_0$, $\tau_0=\Psi_{v_0}$, $\rinf$, $\kappa$, $\xi=\xi_{\kappa,m}$, $\mu=m\,a\,\rinf$ and $B$ are as in \cref{p8:sd2:sec}
(\S\ref{p8:sd2:sec:conv}, \cref{p8:sd2:def:xi,p8:sd2:lem:scalar}); $\Af=\mathbb A_{f,E}$, $\Ohat$, $\sGU$, $K=\sKN$ as in \cref{p8:seed:sec} (\cref{p8:seed:def:frames}); safe places as in
(\cref{p8:mod:def:safe}); $\ell$, $\iota$, $\Qbar$, $G_E$, places $B$ of $\Qbar$, $D_B\supseteq I_B$, geometric Frobenius elements, local data, Weil pairs,
linear Frobenius $\beta_{s,m}$, ``$Q$ kills'' and the jumps (multiplicities $\dim\mathcal H_u(V,\gamma)$, attached to $\sigma_{e,g}=\iota^{-1}\circ g^{-1}\circ e|_E$) as in
\S\ref{p8:subsec:data} and \cref{p8:ld:def:local}. $\cyc\colon G_E\to\Z_\ell^\times$ is the cyclotomic character (written $\chi$ in \cref{p8:ld:def:local}). For a finite place $w$ of a number
field $F$, $\cO_w$, $\varpi_w$, $q_w$ are the integers, a uniformiser and the residue cardinality of $F_w$, and $\hcloc_w\colon F_w^\times\to\mathbb A_{f,F}^\times$ is the
idele with component $x$ at $w$ and $1$ elsewhere. For $\sigma\colon E\to\C$ we say that \emph{$\iota\circ\sigma$ induces $w$} if $w=\{x\in\cO_E:|\iota\sigma(x)|<1\}$
(this forces $w\mid\ell$), and put $\hcSig_w=\{\sigma:\iota\circ\sigma\text{ induces }w\}$ (empty if $w\nmid\ell$).

\emph{Signs.} The sign conventions are those of \S\ref{p8:subsec:data}: Frobenius elements are geometric; $\gArt_w$ sends uniformisers to geometric Frobenius elements
(Part~VII, \S\xlab{subsec:p7g-conv}); the jump $u$ is defined by $f(\rho(g)x)=\cyc(g)^{-u}j(g)(f(x))$, so that $\cyc$ has the single jump $-1$ (the paragraph ``Signs'' after \cref{p8:ld:lem:dual}). In these conventions an algebraic Hecke character of type $n$ has an avatar with jump
$-n_\sigma$ at $\sigma$ (as in the formal proof); we prove this only where $n_\sigma=0$, which is all the seed needs.

\subsection{Algebraic Hecke characters}\label{p8:sd4:sec:ahc}
\begin{definition}[Algebraic Hecke characters]\label{p8:sd4:def:ahc}
Let $F$ be a totally complex number field. An \emph{algebraic Hecke character} of $F$ is a pair $(\omega,n)$: a homomorphism $\omega\colon\mathbb A_{f,F}^\times\to\C^\times$
whose kernel is open, and integers $n=(n_\sigma)_{\sigma\colon F\to\C}$ (the \emph{infinity type}), such that $\omega(x)=\prod_\sigma\sigma(x)^{-n_\sigma}$ for $x\in F^\times$
(diagonally in $\mathbb A_{f,F}^\times$). It is \emph{unramified at} a finite place $w$ if $\omega(\hcloc_w(u))=1$ for $u\in\cO_w^\times$; then $\omega(\varpi_w)$ stands for
$\omega(\hcloc_w(\varpi_w))$, which does not depend on the uniformiser. Products and quotients are taken componentwise (types add).
\end{definition}
\emph{Comparison with Part~VII.} Part~VII (\S\xlab{subsec:p7g-conv}) works with continuous $\chi\colon\mathbb A_F^\times/F^\times\to\C^\times$ whose restriction to
$(F\otimes\R)^\times$ is $z\mapsto\prod_\sigma\sigma(z)^{-n^{\rm VII}_\sigma}$. Given $(\omega,n)$ put $\chi(a)=\omega(a_f)\prod_\sigma\sigma(a_\infty)^{n_\sigma}$; it is continuous
($\omega$ has open kernel), trivial on $F^\times$ by the defining identity, and of infinity type $n^{\rm VII}=-n$, with finite part $\chi_f=\omega$. We use the formal proof's sign of the type throughout.

\begin{lemma}[\NumberTag{AUT}\enspace Base change and the norm]\label{p8:sd4:lem:ahc}
\textup{(a)} Let $(\omega,n)$ be an algebraic Hecke character of $K_0$. With the idelic norm $\hcNm\colon\mathbb A_{f,E}^\times\to\mathbb A_{f,K_0}^\times$,
$(\hcNm a)_u=\prod_{w\mid u}N_{E_w/K_{0,u}}(a_w)$, the pair $\omega_E=(\omega\circ\hcNm,\,(n_{\sigma|K_0})_\sigma)$ is an algebraic Hecke character of $E$. If $\omega$ is
unramified at the place $u$ below $w$, $\omega_E$ is unramified at $w$; in general $\omega_E(\hcloc_w(x))=\omega(\hcloc_u(N_{E_w/K_{0,u}}x))$.\\
\textup{(b)} The norm $\|a\|=\prod_w|a_w|_w$ \textup{(}$|\varpi_w|_w=q_w^{-1}$\textup{)} on $\mathbb A_{f,E}^\times$ is a continuous homomorphism to $\R_{>0}$, trivial on
$\Ohat^\times$, and for $d\in\Z$ the pair $(\hcN^d,(d)_\sigma)$ is an algebraic Hecke character of $E$, unramified everywhere, with $\|\varpi_w\|^d=q_w^{-d}$.
\end{lemma}
\begin{proof}
(a) $\hcNm$ is a continuous homomorphism (local norms are continuous and map units to units), so $\ker(\omega\circ\hcNm)=\hcNm^{-1}(\ker\omega)$ is open. For $x\in E^\times$, $\hcNm(x)$
is the principal idele of $N_{E/K_0}(x)$ \cite[Ch.~II, (8.4) Cor., p.~164]{Neukirch1999}. For $s\colon K_0\to\C$, regarding $\C$ as a $K_0$-algebra through $s$, the
$K_0$-embeddings of $E$ into $\C$ are the $\sigma$ with $\sigma|_{K_0}=s$, and $s(N_{E/K_0}x)=\prod_{\sigma|_{K_0}=s}\sigma(x)$ \cite[Ch.~I, (2.6) Prop.~(iii), pp.~9--10]{Neukirch1999}.
Hence $\omega(\hcNm x)=\prod_ss(N_{E/K_0}x)^{-n_s}=\prod_\sigma\sigma(x)^{-n_{\sigma|K_0}}$. The local formula is the definition of $\hcNm$; a unit of $\cO_w$ has a unit norm.
(b) $\|\cdot\|$ is continuous (locally constant) and trivial on the open subgroup $\Ohat^\times$, so $\hcN^d$ has open kernel and is unramified everywhere. For $x\in E^\times$ the
product formula \cite[Ch.~III, (1.3) Prop., p.~185]{Neukirch1999}, with $|x|_v=|\tau(x)|^2=\tau(x)\overline{\tau(x)}$ at the complex place $v$ of $\tau$ (loc.\ cit., p.~184; $E$
is totally complex), gives $\|x\|=\prod_{v\mid\infty}|x|_v^{-1}=\prod_\sigma\sigma(x)^{-1}$; so $\|x\|^d=\prod_\sigma\sigma(x)^{-d}$.
\end{proof}

\subsection{The central character}\label{p8:sd4:sec:central}
For $x\in\mathbb A_{f,K_0}^\times$ let $\bar x^E\in\Af^\times$ be the image of $x$ under $\mathbb A_{f,K_0}\to\Af$ ($(x)_w=x_u$ for $w\mid u$) followed by complex conjugation
(which maps $E_{\bar w}$ to $E_w$), and $z(x)=\bar x^E\cdot1\in\GL_a(\Af)$. For $x\in K_0^\times$, $z(x)=\overline{i(x)}\cdot1\in\GL_a(E)$. $\tM(\mathfrak N,\xi)$ is the space of \cref{p8:sd2:sec},
\S\ref{p8:sd2:sec:vanish}.

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace The central character]\label{p8:sd4:prop:central}
Let $\mathfrak N\neq0$, $\xi$ a representation of $\GL_a(E)$ on $W$, and $A\colon\{s_0,\overline{s_0}\}\to\Z$ with $\xi(\overline{i(x)}\cdot1)=s_0(x)^{-A(s_0)}\overline{s_0}(x)^{-A(\overline{s_0})}$
for $x\in K_0^\times$. Let $0\neq\psi\in\tM(\mathfrak N,\xi)$ and $\omega\colon\mathbb A_{f,K_0}^\times\to\C^\times$ a homomorphism with $\psi(y\,z(x))=\omega(x)\psi(y)$ for all
$x$ and $y$. Then \textup{(a)} $(\omega,A)$ is an algebraic Hecke character of $K_0$; \textup{(b)} its base change $\omega_E$ \textup{(}\cref{p8:sd4:lem:ahc}(a)\textup{)}
is unramified at every place $w$ of $E$ that is safe for $\mathfrak N$ \textup{(}it suffices that $\mathfrak N\notin v$ for every place $v$ of $E$ above $\bar u$, $u$ the
place of $K_0$ below $w$\textup{)}.
\end{proposition}
For $\xi=\xi_{\kappa,m}$, \cref{p8:sd2:lem:scalar} gives the hypothesis with $A(s_0)=\mu$, $A(\overline{s_0})=\mu-B$. The eigenform $\psi$ and $\omega$ are
supplied by \cref{p8:sd9:prop:central}
(\cref{p8:sd9:prop:central}).
\begin{proof}
\emph{$z(x)\in\sGU$.} $z(x)^*z(x)=y\cdot1$ with $y$ the image in $\Af$ of $x\bar x=N_{K_0/\Q}(x)\in\mathbb A_{f,\Q}^\times=\Q_{>0}\sZhat^\times$; writing $y=r\varepsilon$ ($r\in\Q_{>0}$,
$\varepsilon\in\sZhat^\times$), $z(x)$ is a frame for $r^{-1}\cdot1$ (\cref{p8:seed:def:frames}(a),(c)).

(a) \emph{Open kernel.} $x\mapsto z(x)$ is continuous into $\GL_a(\Af)$, and $K_1(\mathfrak N)=\{k\in\GL_a(\Ohat):k\equiv1\bmod\mathfrak N\Ohat\}$ is open (\cref{p8:seed:sec}, after
\cref{p8:seed:def:frames}); so $U=\{x:z(x)\in K_1(\mathfrak N)\}$ is open. For $x\in U$, $z(x)\in\sGU\cap K_1(\mathfrak N)=K$, so $\psi(yz(x))=\psi(y)$ for all $y$; as $\psi\neq0$,
$\omega(x)=1$. \emph{Principal ideles.} For $x\in K_0^\times$, $z(x)\in\GL_a(E)$ is central in $\GL_a(\Af)$, so
$\omega(x)\psi(y)=\psi(yz(x))=\psi(z(x)y)=\xi(z(x))\psi(y)=s_0(x)^{-A(s_0)}\overline{s_0}(x)^{-A(\overline{s_0})}\psi(y)$; choose $y$ with $\psi(y)\neq0$.

(b) Let $w$ be safe, $u$ below $w$, and $x\in\cO_w^\times$. By \cref{p8:sd4:lem:ahc}(a), $\omega_E(\hcloc_w x)=\omega(x')$ with $x'=\hcloc_u(n)$, $n=N_{E_w/K_{0,u}}(x)\in\cO_u^\times$. The
image of $x'$ in $\Af$ has component $n$ at the places above $u$ and $1$ elsewhere; after conjugation, $\bar x'^E$ has a unit component at the places $v$ above $\bar u$ and $1$
elsewhere. So $z(x')\in\GL_a(\Ohat)$, and $z(x')\equiv1\bmod\mathfrak N\Ohat$: at $v\nmid\bar u$ the component is $1$, and at $v\mid\bar u$ the ideal $\mathfrak N\cO_v$ is $\cO_v$, as
$\mathfrak N\notin v$ (\cref{p8:mod:def:safe}(iii)). Hence $z(x')\in K$ and $\omega(x')=1$, as in (a).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Embeddings over safe places]\label{p8:sd4:lem:places}
Let $u_0$ be a place of $K_0$, $s_0\colon K_0\to\C$ an embedding with $\iota\circ s_0$ inducing $u_0$, and $\mathfrak N\neq0$ contained in some place $w_0$ of $E$ above $u_0$. If $w$
is safe for $\mathfrak N$ and $\sigma\in\hcSig_w$, then $\sigma|_{K_0}=s_0$.
\end{lemma}
\begin{proof}
$\sigma|_{K_0}$ is $s_0$ or $\overline{s_0}=s_0\circ c$, $c$ the non-trivial automorphism of $K_0$. As $\iota\circ\sigma$ induces $w$, $\iota\circ\sigma|_{K_0}$ induces the place $u$
of $K_0$ below $w$. If $\sigma|_{K_0}=s_0\circ c$, then $u=\{x:|\iota s_0(cx)|<1\}=c(u_0)$, so $u_0=\bar u$ and $w_0$ is a place above $\bar u$ containing $\mathfrak N$, against
\cref{p8:mod:def:safe}(iii).
\end{proof}
In the seed, $s_0=\iota^{-1}\circ\varepsilon|_{K_0}$ for the $\ell$-adic embedding $\varepsilon$ that induces the place $v$, $v$ lies over the place
$u_0$ of $K_0$ below $w_0$, and $\mathfrak N\in w_0$; this is also the $s_0$ with which \cref{p8:sd2:sec} forms $\xi$ (\cref{p8:sd2:thm:coeff}). So for $\omega$ as in
\cref{p8:sd4:prop:central} with $A(s_0)=\mu$, the base change $\omega_E$ has the exponent $\mu$ at every $\sigma\in\hcSig_w$, $w$ safe; the exponent $\mu-B$ at
$\overline{s_0}$ never enters.

\subsection{The \texorpdfstring{$\ell$}{l}-adic avatar}\label{p8:sd4:sec:avatar}
For an algebraic Hecke character $(\omega,n)$ of $E$, its $\ell$-adic avatar $\omega_\iota\colon G_E\to\Qlbar^\times$ is Part~VII's $\chi_\iota$ for the character $\chi$ attached to
$(\omega,n)$ in \cref{p8:sd4:def:ahc} (Part~VII, \S\xlab{subsec:p7g-conv}, paragraph ``Algebraic Hecke characters''). What is used from that construction is:
\begin{enumerate}[label=(Av\arabic*)]
\item\label{p8:sd4:Av1} $\omega_\iota$ is a continuous homomorphism with values in $\cO_L^\times$ for a finite extension $L$ of $\Ql$;
\item\label{p8:sd4:Av2} $\omega_\iota(\gArt(a))=\iota(\omega(a_f))\prod_\sigma\gamma_\sigma(a_\ell)^{n_\sigma}$ for $a\in\mathbb A_E^\times$, where $\gArt\colon\mathbb A_E^\times\to G_E^{\rm ab}$ is the
reciprocity map and $\gamma_\sigma$ is the continuous extension of $\iota\circ\sigma$ to the factor $E_{w(\sigma)}$ of $E\otimes\Ql$ that $\iota\circ\sigma$ induces (Part~VII's
$\psi$, with $-n^{\rm VII}_\sigma=n_\sigma$);
\item\label{p8:sd4:Av3} for a finite place $w$, the restriction of $\gArt$ to $E_w^\times$ \textup{(}through $\hcloc_w$\textup{)} is $\gArt_w\colon E_w^\times\to D_B^{\rm ab}$ followed by
$D_B^{\rm ab}\to G_E^{\rm ab}$, for any place $B$ of $\Qbar$ above $w$ \cite[Ch.~VI, (5.6) Prop., p.~391]{Neukirch1999}, as in Part~VII.
\end{enumerate}
(Part~VII proves \ref{p8:sd4:Av1}, \ref{p8:sd4:Av2} from global class field theory, Neukirch Ch.~VI, (5.5), (5.6), (6.1), Ch.~IV, (6.4).)

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{GAL}\enspace The avatar where the type vanishes]\label{p8:sd4:lem:avatar}
Let $(\theta,n)$ be an algebraic Hecke character of $E$ and $w$ a finite place such that $\theta$ is unramified at $w$ and $n_\sigma=0$ for all $\sigma\in\hcSig_w$
\textup{(}no condition if $w\nmid\ell$\textup{)}. Let $B$ be a place of $\Qbar$ above $w$. Then $\theta_\iota(s)=1$ for $s\in I_B$, and $\theta_\iota(s)=\iota\theta(\varpi_w)$ for every
geometric Frobenius $s$ at $B$.
\end{lemma}
\begin{proof}
\emph{Values on the decomposition group.} Let $x\in E_w^\times$ and $g\in D_B$ with image $\gArt_w(x)$ in $D_B^{\rm ab}$. By \ref{p8:sd4:Av3} the image of $g$ in $G_E^{\rm ab}$ is
$\gArt(\hcloc_w x)$, and $\theta_\iota$ factors through $G_E^{\rm ab}$. In \ref{p8:sd4:Av2} for $a=\hcloc_w x$, the factor $\gamma_\sigma(a_\ell)$ is $1$ unless $w(\sigma)=w$, i.e.\
$\sigma\in\hcSig_w$, where $n_\sigma=0$. So $\theta_\iota(g)=\iota\theta(\hcloc_wx)$.

\emph{Inertia.} Identify $D_B$ with the absolute Galois group of $E_w$ (completion at $B$). For a finite abelian extension $M/E_w$ the norm residue symbol maps $\cO_w^\times$ onto
the inertia group of $M/E_w$ \cite[Ch.~V, (6.2) Thm., $n=0$, p.~354]{Neukirch1999}. The image $\mathcal U=\gArt_w(\cO_w^\times)$ is compact, hence closed in $D_B^{\rm ab}=\Gal(E_w^{\rm ab}/E_w)$.
For every finite subextension $M$, $\mathcal U$ maps onto the inertia group of $M/E_w$, which is the image of the inertia subgroup $\mathcal I$ of $\Gal(E_w^{\rm ab}/E_w)$; so every
neighbourhood $g\Gal(E_w^{\rm ab}/M)$ of a $g\in\mathcal I$ meets $\mathcal U$, and $\mathcal I\subseteq\overline{\mathcal U}=\mathcal U$. So the image of $s\in I_B$ in $D_B^{\rm ab}$, which lies in $\mathcal I$, is $\gArt_w(u)$ for some $u\in\cO_w^\times$ ($\gArt_w(u)$ is the inverse of
the norm residue symbol of $u$, Part~VII, \S\xlab{subsec:p7g-conv}, and $u^{-1}$ is a unit), and $\theta_\iota(s)=\iota\theta(\hcloc_wu)=1$.

\emph{Frobenius.} Let $g_0\in D_B$ have image $\gArt_w(\varpi_w)$; it acts on the residue field $k_B$ of $B$ as a geometric Frobenius ($\gArt_w$ sends uniformisers to geometric
Frobenius elements, loc.\ cit.; the action on $k_B$ factors through $D_B^{\rm ab}$, $\Gal(k_B/k_w)$ being abelian). If $s$ is a geometric Frobenius at $B$, then $sg_0^{-1}$
acts trivially on $k_B$, i.e.\ $sg_0^{-1}\in I_B$, and $\theta_\iota(s)=\theta_\iota(g_0)\theta_\iota(sg_0^{-1})=\iota\theta(\varpi_w)$.
\end{proof}

\subsection{Unramified characters and twists above \texorpdfstring{$\ell$}{l}}\label{p8:sd4:sec:local}
Throughout this subsection $w\mid\ell$ is a place of $E$, $B$ a place of $\Qbar$ above $w$, $(e,j)$ a local datum at $B$, $j(D_B)=G_K$ (\cref{p8:ld:prop:localdata}(a)),
$k_K$ the residue field of $K$, $K_0^{\rm F}=W(k_K)[1/\ell]$ (Fontaine's $K_0$; not the quadratic field $K_0$), $G=\Gal(\Flbar/k_K)$ and $\hcP=W(\Flbar)[1/\ell]\subset\Bmax$ (Part~VII, \xlab{p7:gf:bmax}(c)). An element $h\in G_{\Ql}$ acts
on $\hcP$ through its image $\bar h$ in $\Gal(\Flbar/\mathbb F_\ell)$ by Witt functoriality, and $\varphi$ acts on $\hcP$ as the Witt vector Frobenius (proof of
\cref{p8:ld:lem:weil}). For a Weil pair $(s,m)$, $\varphi^m\circ j(s)$ is the identity on $\hcP$ (the same proof). Put $\hcRB=\Bmax\otimes_{\Ql}\Qlbar$, a ring; for a
$\Qlbar$-vector space $V$, $M(V)=\Bmax\otimes_{\Ql}V$ is an $\hcRB$-module by $(b\otimes a)(b'\otimes x)=bb'\otimes ax$, and $1\otimes a$ is the action of $a\in\Qlbar$ of
\cref{p8:ld:def:local}(iii). For a homomorphism $\nu\colon D_B\to\Qlbar^\times$ and $g\in D_B$ write $t^\nu_g(Z)=(j(g)\otimes1)(Z)\cdot(1\otimes\nu(g))$ on $\hcRB$; this is the
operator $t_g$ of \cref{p8:ld:def:local} for the one-dimensional representation $\nu$.

\emph{Residue fields.} $e$ induces an isomorphism $k_B\to\Flbar$ ($k_B$ is an algebraic closure of $\mathbb F_\ell$, and its image is algebraically closed), and $j(g)\circ e=e\circ g$.
Hence $g\in D_B$ acts trivially on $k_B$ if and only if $\overline{j(g)}=1$, so $I_B$ is the kernel of $D_B\to G$, $g\mapsto\overline{j(g)}$, which is onto ($j(D_B)=G_K$ maps
onto $G$). If $s$ is a geometric Frobenius at $B$ and $(s,m)$ a Weil pair, then $j(s)^{-1}$ acts on $\Flbar$ as $x\mapsto x^{q_w}$ and as $x\mapsto x^{\ell^m}$, so $\ell^m=q_w$
(as in the proof of \cref{p8:sd5:prop:local}(c)). Finally $\cyc(g)=\cyc(j(g))$ for $g\in D_B$ ($e$ maps $\ell$-power roots of unity to $\ell$-power roots of unity and
$j(g)e(\zeta)=e(g\zeta)$), so $g(t)=\cyc(g)\,t$ for the element $t\in\Bmax^\times$ of Part~VII (\xlab{p7:gf:bmax}(a), base item (\cref{p8:sd8:thm:trace})), with $g$ acting through $j$, and
$\varphi(t)=\ell t$ (\xlab{p7:gf:bmax}(b), with $p=\ell$).

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace Periods of unramified characters]\label{p8:sd4:lem:period}
Let $\eta\colon D_B\to\Qlbar^\times$ be continuous with $\eta(I_B)=1$. There are a finite extension $L\subset\Qlbar$ of $\Ql$ with $\eta(D_B)\subseteq L^\times$ and an
\emph{invertible} element $\Pi$ of the ring $\hcP\otimes_{\Ql}L\subseteq\hcRB$ such that:
\textup{(a)} $t^\eta_g(\Pi)=\Pi$ for all $g\in D_B$;
\textup{(b)} $(\varphi^m\otimes1)(\Pi)=(1\otimes\eta(s))\Pi$ for every Weil pair $(s,m)$;
\textup{(c)} for every $g_0\in G_{\Ql}$, with $\gamma=g_0|_{\Qlbar}$, the element $\kappa=\pi_\gamma(\Pi)^{-1}\in\Cl^\times$, $\pi_\gamma(b\otimes c)=\theta_{\rm F}(b)\gamma(c)$, satisfies
$j(g)(\kappa)=\gamma(\eta(g))\,\kappa$ for all $g\in D_B$ with $j(g)$ fixing $\gamma(L)$ \textup{(}an open subgroup\textup{)}.
\end{lemma}
Here $\theta_{\rm F}\colon B^+_{\rm dR}\to\Cl$ is Fontaine's homomorphism, defined on $A_{\inf}[1/\ell]\supseteq W(\Flbar)[1/\ell]=\hcP$ and surjective, with $B^+_{\rm dR}/\ker\theta_{\rm F}=\Cl$
\cite[Exp.~II, 1.5.1--1.5.2, pp.~70--71]{FontaineExpII1994}; it commutes with $G_{\Ql}$, since the construction is functorial and induces on residue fields the given map
\cite[Exp.~II, 1.5.6, p.~73]{FontaineExpII1994}.
\begin{proof}
\emph{Coefficients.} \Cref{p8:ld:lem:descent} ($N=1$, $D_B$ compact) gives $L$. The surjection $D_B\to G$ has kernel $I_B$; so $\eta=\bar\eta\circ(g\mapsto\overline{j(g)})$ for a
homomorphism $\bar\eta\colon G\to L^\times$, continuous because $D_B$ is compact and $G$ Hausdorff (the surjection is a quotient map).

\emph{The period.} Let $\Delta=\hcP\otimes_{\Ql}L$, a $\hcP$-vector space of dimension $[L:\Ql]$, with $G$ acting by $h\ast(b\otimes c)=h(b)\otimes\bar\eta(h)c$. The action is
$\hcP$-semilinear and continuous ($G$ acts continuously on $\hcP$, every element of $W_n(\Flbar)$ being fixed by an open subgroup, and $\bar\eta$ is continuous). By Hilbert's
Theorem~90 for $\hcP$ \cite[Exp.~III, 5.1.5, p.~157]{Fontaine1994} ($k=k_K$, $\bar k=\Flbar$, $G_k=G$, $P_0=\hcP$, Fontaine's $K_0$ is $K_0^{\rm F}$; $\hcP\subset B_{\rm cris}$ as in loc.\ cit.\
5.1.3, pp.~155--156), $\hcP^G=K_0^{\rm F}$ and the map $\hcP\otimes_{K_0^{\rm F}}\Delta^G\to\Delta$ is bijective. It is $\Delta$-linear for the ring $\Delta=\hcP\otimes_{K_0^{\rm F}}(K_0^{\rm F}\otimes_{\Ql}L)$,
because $\Delta^G$ is stable under the commuting operators $b\otimes c\mapsto xb\otimes c$ ($x\in K_0^{\rm F}$) and $b\otimes c\mapsto b\otimes c'c$ ($c'\in L$). The ring
$K_0^{\rm F}\otimes_{\Ql}L$ is a finite product of fields $F_1\times\dots\times F_r$ (with idempotents $\epsilon_i$), and $\epsilon_i\Delta=\hcP\otimes_{K_0^{\rm F}}F_i$ has $\hcP$-dimension
$[F_i:K_0^{\rm F}]$; so the $F_i$-space $\epsilon_i\Delta^G$ has $K_0^{\rm F}$-dimension $[F_i:K_0^{\rm F}]$, i.e.\ it is one-dimensional over $F_i$. Let $\Pi_i$ span it and $\Pi=\sum_i\Pi_i$. Then
$\Delta^G=(K_0^{\rm F}\otimes L)\Pi$ and $\Delta=\hcP\otimes_{K_0^{\rm F}}\Delta^G=\Delta \Pi$, so $\Pi$ is a unit of $\Delta$. For $g\in D_B$, $t^\eta_g(\Pi)=\overline{j(g)}\ast \Pi=\Pi$; this is (a).
$\Delta\to\hcRB$ is an injective ring homomorphism (tensor product over the field $\Ql$ of inclusions), and units map to units.

(b) As $\Pi\in\hcP\otimes L$ and $\varphi^m\circ j(s)=\mathrm{id}$ on $\hcP$, $(\varphi^mj(s)\otimes1)(\Pi)=\Pi$. By (a), $(j(s)\otimes1)(\Pi)=(1\otimes\eta(s)^{-1})\Pi$. Applying the ring
endomorphism $\varphi^m\otimes1$, which commutes with $1\otimes c$: $\Pi=(1\otimes\eta(s)^{-1})(\varphi^m\otimes1)(\Pi)$.

(c) $\pi_\gamma\colon\hcP\otimes_{\Ql}L\to\Cl$ is a ring homomorphism, so $\pi_\gamma(\Pi)\neq0$. If $j(g)$ fixes $\gamma(L)$, then $\pi_\gamma((j(g)\otimes1)Z)=j(g)(\pi_\gamma(Z))$ for
$Z\in\hcP\otimes L$ ($\theta_{\rm F}$ commutes with $j(g)$), and (a) gives $j(g)(\pi_\gamma(\Pi))\,\gamma(\eta(g))=\pi_\gamma(\Pi)$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Twisting by a character with an invertible period]\label{p8:sd4:lem:twistlocal}
Let $V$ be a $\Qlbar$-vector space with a $\Qlbar$-linear action $\rho$ of $D_B$, $\nu\colon D_B\to\Qlbar^\times$ a homomorphism, and $V'$ the space $V$ with the action
$\rho'(g)=\nu(g)\rho(g)$. Let $\Pi\in\hcRB$ be invertible with $t^\nu_g(\Pi)=\Pi$ for all $g\in D_B$, and let $m_\Pi\colon M(V)\to M(V')$, $Y\mapsto \Pi Y$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $m_\Pi$ is a $\Bmax$-linear bijection commuting with the operators $1\otimes a$ \textup{(}$a\in\Qlbar$\textup{)}, and $t'_g\circ m_\Pi=m_\Pi\circ t_g$ for $g\in D_B$. Hence
$m_\Pi$ maps $M(V)^H$ onto $M(V')^H$ for every subgroup $H\subseteq D_B$ and $\Dpcris(V)$ onto $\Dpcris(V')$; $V'$ is crystalline \textup{(}resp.\ potentially crystalline\textup{)}
if and only if $V$ is.
\item Let $(s,m)$ be a Weil pair and $c\in\Qlbar$ with $(\varphi^m\otimes1)(\Pi)=(1\otimes c)\Pi$. Then $\Fr'_{s,m}\circ m_\Pi=(1\otimes c)\,m_\Pi\circ\Fr_{s,m}$; if $V$ is potentially
crystalline, $\beta'_{s,m}=(1\otimes c)\,m_\Pi\,\beta_{s,m}\,m_\Pi^{-1}$, and for $Q\in\Qlbar[X]$: $Q$ kills $(s,m)$ on $V'$ if and only if $Q(cX)$ kills $(s,m)$ on $V$.
\item Let $\gamma\colon\Qlbar\to\Cl$ be a ring homomorphism, $k\in\Z$ and $\kappa\in\Cl^\times$ with $j(g)(\kappa)=\cyc(g)^k\gamma(\nu(g))\kappa$ for $g$ near $1$. Then
$f\mapsto\kappa^{-1}f$ is a $\Qlbar$-linear bijection $\mathcal H_u(V',\gamma)\to\mathcal H_{u-k}(V,\gamma)$ for every $u\in\Z$; so the jumps of $V'$ at $\gamma$ are those
of $V$ plus $k$, with multiplicities.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) On pure tensors, $t'_g(ZY)=t^\nu_g(Z)\,t_g(Y)$ for $Z\in\hcRB$, $Y\in M(V)$: for $Z=b\otimes a$, $Y=b'\otimes x$ both sides are $j(g)(b)j(g)(b')\otimes\nu(g)a\rho(g)x$
($\rho(g)$ is $\Qlbar$-linear); both sides are biadditive. With $Z=\Pi$ and $t^\nu_g(\Pi)=\Pi$ this is $t'_gm_\Pi=m_\Pi t_g$. $m_\Pi$ is $\Bmax$-linear and commutes with $1\otimes a$ ($\hcRB$ is
commutative), and $m_{\Pi^{-1}}$ is its inverse. The rest follows: fixed vectors correspond, and a bijective $\Bmax$-linear map carries a spanning set to a spanning set.

(ii) As in (i), $\Fr'_{s,m}(\Pi Y)=\bigl((\varphi^mj(s)\otimes1)(\Pi)(1\otimes\nu(s))\bigr)\Fr_{s,m}(Y)$, and $(\varphi^mj(s)\otimes1)(\Pi)(1\otimes\nu(s))=(\varphi^m\otimes1)(t^\nu_s(\Pi))=
(\varphi^m\otimes1)(\Pi)=(1\otimes c)\Pi$. For $Y\in\Dpcris(V)$, $\Pi Y\in\Dpcris(V')$ by (i), so $\beta'_{s,m}(\Pi Y)=\Fr'_{s,m}(\Pi Y)=(1\otimes c)\Pi\beta_{s,m}(Y)$. The $\Bmax$-linear maps
$\beta'_{s,m}m_\Pi$ and $(1\otimes c)m_\Pi\beta_{s,m}$ agree on the spanning set $\Dpcris(V)$, hence are equal. As $1\otimes c$ commutes with $m_\Pi$ and with $\beta_{s,m}$
(\cref{p8:ld:lem:func}\ref{p8:ld:F2}), $Q(\beta'_{s,m})=m_\Pi\,Q\bigl((1\otimes c)\beta_{s,m}\bigr)\,m_\Pi^{-1}$, and $Q((1\otimes c)\beta_{s,m})$ is $Q(cX)$ evaluated at
$\beta_{s,m}$, the coefficients acting through $1\otimes(\cdot)$. With (i) ($V'$ potentially crystalline iff $V$ is), the equivalence follows.

(iii) Let $f\in\mathcal H_u(V',\gamma)$ and $F=\kappa^{-1}f$. $F$ is additive and $\gamma$-semilinear. For $x\in V$ and $g$ near $1$ (in the intersection of the open subgroup
for $f$ at $x$ and that for $\kappa$), $f(\rho(g)x)=\gamma(\nu(g))^{-1}f(\rho'(g)x)=\gamma(\nu(g))^{-1}\cyc(g)^{-u}j(g)(f(x))$, while
$j(g)(F(x))=j(g)(\kappa)^{-1}j(g)(f(x))=\cyc(g)^{-k}\gamma(\nu(g))^{-1}\kappa^{-1}j(g)(f(x))$; so $F(\rho(g)x)=\cyc(g)^{-(u-k)}j(g)(F(x))$, and $F\in\mathcal H_{u-k}(V,\gamma)$.
Symmetrically $F\mapsto\kappa F$ maps $\mathcal H_{u-k}(V,\gamma)$ into $\mathcal H_u(V',\gamma)$. Both maps commute with the $\Qlbar$-structure ($(cf)(x)=cf(x)$).
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace The twisting character above $\ell$]\label{p8:sd4:cor:nu}
Let $\eta$ be as in \cref{p8:sd4:lem:period}, $d\in\Z$, $\nu=\cyc^d\eta$ on $D_B$, and $\rho$, $V$, $V'$ as in \cref{p8:sd4:lem:twistlocal}. Then: $V'$ is crystalline
\textup{(}resp.\ potentially crystalline\textup{)} if and only if $V$ is; for every $g_0\in G_{\Ql}$, $\gamma=g_0|_{\Qlbar}$ and $u\in\Z$,
$\dim\mathcal H_u(V',\gamma)=\dim\mathcal H_{u+d}(V,\gamma)$; and for every Weil pair $(s,m)$ and $Q\in\Qlbar[X]$, $Q$ kills $(s,m)$ on $V'$ if and only if $Q(cX)$ kills
$(s,m)$ on $V$, where $c=\ell^{-md}\eta(s)$.
\end{corollary}
\begin{proof}
Put $\Pi=(t^{-d}\otimes1)\Pi_\eta$ with $\Pi_\eta$ the period of \cref{p8:sd4:lem:period}; it is invertible in $\hcRB$. Since $t^\nu_g(Z_1Z_2)=(j(g)\otimes1)(Z_1)\,t^\nu_g(Z_2)$,
$t^\nu_g(\Pi)=(\cyc(g)^{-d}t^{-d}\otimes1)(1\otimes\cyc(g)^d)\,t^\eta_g(\Pi_\eta)=\Pi$ ($\cyc(g)^{\pm d}\in\Ql$ passes through the tensor sign). Also
$(\varphi^m\otimes1)(\Pi)=(\varphi^m(t)^{-d}\otimes1)(\varphi^m\otimes1)(\Pi_\eta)=(1\otimes\ell^{-md}\eta(s))\Pi$. \Cref{p8:sd4:lem:twistlocal}(i), (ii) give the first and last
claims. For the jumps take $\kappa$ of \cref{p8:sd4:lem:period}(c): $j(g)(\kappa)=\gamma(\eta(g))\kappa=\cyc(g)^{-d}\gamma(\nu(g))\kappa$ for $g$ near $1$ ($\gamma$ fixes
$\cyc(g)^d\in\Ql$), so \cref{p8:sd4:lem:twistlocal}(iii) applies with $k=-d$: $\dim\mathcal H_u(V',\gamma)=\dim\mathcal H_{u+d}(V,\gamma)$.
\end{proof}
With $V$ the trivial representation $\Qlbar$ (crystalline: the vectors $1\otimes a$ are fixed and span; its only jump is $0$, $\beta_{s,m}=\mathrm{id}$): the character $\eta$
($d=0$) is crystalline, has the single jump $0$ at every $\gamma$, and $X-\eta(s)$ kills every Weil pair $(s,m)$; $\cyc^d$ ($\eta=1$) is crystalline with the single
jump $-d$, as in \cref{p8:ld:def:local}.

\subsection{The twist}\label{p8:sd4:sec:twist}
For $t=(t_j)_{0\le j\le a}$ in $\C$ and a finite place $w$ put
\[
P^{(t)}_w(X)=\sum_{j=0}^a(-1)^jq_w^{j(j-1)/2}\iota(t_j)X^{a-j}
\]
(the Hecke polynomial of \S\ref{p8:subsec:data} and of \cref{p8:sd5:sec}, \S\ref{p8:sd5:sec:local}, for the eigenvalues $t_j$). For $c\in\C^\times$ and $t'_j=t_jc^{-j}$,
$P^{(t)}_w(\iota(c)X)=\iota(c)^a\,P^{(t')}_w(X)$: compare the coefficients of $X^{a-j}$.

\begin{theorem}[\NumberTag{AUT}\enspace Twisting by an algebraic Hecke character]\label{p8:sd4:thm:twist}
Let $(\omega,n)$ be an algebraic Hecke character of $E$, $d\in\Z$, $\omega'=\omega\hcN^{-d}$ \textup{(}type $n-d$\textup{)} and $\nu=\cyc^d\,\omega'_\iota\colon G_E\to\Qlbar^\times$.
For a homomorphism $\rho\colon G_E\to\GL_N(\Qlbar)$ put $\rho'(g)=\nu(g)\rho(g)$; $\rho'$ is continuous if $\rho$ is. Let $w$ be a finite place of $E$ such that $\omega$ is
unramified at $w$ and $n_\sigma=d$ for all $\sigma\in\hcSig_w$, let $B$ be a place of $\Qbar$ above $w$, and $c=\omega(\varpi_w)$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(good)} if $w\nmid\ell$ and $\rho(I_B)=1$, then $\rho'(I_B)=1$; for every local datum $(e,j)$ at $B$, $\rho'$ is crystalline \textup{(}resp.\ potentially
crystalline\textup{)} at $(B,e,j)$ if and only if $\rho$ is;
\item \textup{(jumps)} for every local datum $(e,j)$ at $B$, $g_0\in G_{\Ql}$ and $u\in\Z$, the multiplicity of the jump $u$ of $\rho'$ at $(B,e,j)$ and $g_0$ equals that of the
jump $u+d$ of $\rho$; here $\sigma_{e,g_0}\in\hcSig_w$, so $d=n_{\sigma_{e,g_0}}$: the jumps of $\rho'$ at $\sigma$ are those of $\rho$ minus $n_\sigma$;
\item \textup{(killing)} let $s$ be a geometric Frobenius at $B$ and $Q\in\Qlbar[X]$. If $w\nmid\ell$ and $Q(\iota(c)\rho(s))=0$, then $Q(\rho'(s))=0$. If $(e,j)$ is a local datum
at $B$, $(s,m)$ a Weil pair and $Q(\iota(c)X)$ kills $(s,m)$ for $\rho$, then $Q$ kills $(s,m)$ for $\rho'$;
\item \textup{(Hecke polynomials)} in particular, for $t=(t_j)_j$ in $\C$ and $t'_j=t_j\,c^{-j}$: if $P^{(t')}_w$ kills every geometric Frobenius at $B$ for $\rho$ \textup{(}in the
sense of \cref{p8:thm:main}(ii)(c)\textup{)}, then $P^{(t)}_w$ kills every geometric Frobenius at $B$ for $\rho'$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{The character.} By \cref{p8:sd4:lem:ahc}(b), $(\omega',n-d)$ is an algebraic Hecke character, unramified at $w$, with type $n_\sigma-d=0$ for $\sigma\in\hcSig_w$, and
$\omega'(\varpi_w)=\omega(\varpi_w)\|\varpi_w\|^{-d}=q_w^dc$. By \cref{p8:sd4:lem:avatar}, $\eta=\omega'_\iota|_{D_B}$ is trivial on $I_B$ and $\eta(s)=q_w^d\iota(c)$ for every
geometric Frobenius $s$ at $B$; $\eta$ is continuous by \ref{p8:sd4:Av1}, so $\nu$ and $\rho'$ are continuous if $\rho$ is.

\emph{Case $w\nmid\ell$.} For $s\in I_B$ and an $\ell$-power root of unity $\zeta$, $s(\zeta)\equiv\zeta$ modulo the maximal ideal of $B$, and distinct $\ell$-power roots of unity
are distinct modulo it ($\ell\notin w$); so $\cyc(I_B)=1$ and, likewise, $\cyc(s)=q_w^{-1}$ for a geometric Frobenius $s$ (as in \S\ref{p8:subsec:data}). Hence
$\nu(I_B)=1$ and $\nu(s)=q_w^{-d}q_w^d\iota(c)=\iota(c)$, and $\rho'(s)=\iota(c)\rho(s)$ gives (a) and (c). There are no local data at $B$ (they exist only above $\ell$), so (b)
and the clauses on local data are empty.

\emph{Case $w\mid\ell$.} Let $(e,j)$ be a local datum at $B$; $V=\Qlbar^N$ with $\rho|_{D_B}$, $V'$ with $\rho'|_{D_B}=\cyc^d\eta\cdot\rho|_{D_B}$. \Cref{p8:sd4:cor:nu} gives (a)
and the multiplicities in (b). $\iota\circ\sigma_{e,g_0}=g_0^{-1}\circ e|_E$ induces $w$: $e|_E$ does ($e^{-1}(\Zlbar)=B$, $B\cap E$ is the local ring at $w$) and $g_0^{-1}$
preserves the absolute value of $\Qlbar$. For (c) let $s$ be a geometric Frobenius at $B$ and $(s,m)$ a Weil pair; then $\ell^m=q_w$ (\S\ref{p8:sd4:sec:local}), and the
constant of \cref{p8:sd4:cor:nu} is $\ell^{-md}\eta(s)=q_w^{-d}q_w^d\iota(c)=\iota(c)$.

(d) By the identity before the theorem, $P^{(t)}_w(\iota(c)X)=\iota(c)^aP^{(t')}_w$; a scalar multiple of a polynomial that kills (a matrix, or a pair $(s,m)$) kills. Apply (c).
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace The local clauses after the twist]\label{p8:sd4:cor:spherical}
In the situation of \cref{p8:sd4:thm:twist}, let $J=(J_\sigma)_\sigma$ be multisets of integers and $R$ any relation between natural numbers \textup{(}the seed uses ``$m\neq0\Rightarrow
n\neq0$''\textup{)}. Suppose that at every place $B$ above $w$: $\rho$ is good \textup{(}$\rho(I_B)=1$ if $w\nmid\ell$, crystalline at every local datum\textup{)}; for every local
datum $(e,j)$, $g_0\in G_{\Ql}$ and $u\in\Z$, $R$ holds between the multiplicity of $u$ in $J_{\sigma_{e,g_0}}$ and that of the jump $u$ of $\rho$; and $P^{(t')}_w$ kills every
geometric Frobenius at $B$. Then the same holds for $\rho'$ with $J'_\sigma=J_\sigma-n_\sigma=\{x-n_\sigma:x\in J_\sigma\}$ and $P^{(t)}_w$.
\end{corollary}
\begin{proof}
(a), (d) of the theorem; for the jumps, the multiplicity of $u$ in $J'_\sigma$ is that of $u+n_\sigma$ in $J_\sigma$, and (b) with $\sigma=\sigma_{e,g_0}\in\hcSig_w$,
$n_\sigma=d$.
\end{proof}

\subsection{Use in the seed: removing the shift \texorpdfstring{$\mu$}{mu} and the factor \texorpdfstring{$\omega$}{omega}}\label{p8:sd4:sec:seed}
\begin{corollary}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace Removal of $\mu$]\label{p8:sd4:cor:seed}
Let $\mathfrak N$, $\xi=\xi_{\kappa,m}$, $\mu$, $\psi$, $\omega$ be as in \cref{p8:sd4:prop:central} with $A(s_0)=\mu$ (and $A(\overline{s_0})=\mu-B$, $B$ the integer of \cref{p8:sd2:sec})
\textup{(}\cref{p8:sd2:lem:scalar}\textup{)}, where $s_0$, $u_0$ and a place $w_0\ni\mathfrak N$ above $u_0$ are as in \cref{p8:sd4:lem:places}. Let $t\colon\{\text{safe }w\}\times\N\to\C$
be any function and $\theta(w,j)=t(w,j)\,\omega_E(\varpi_w)^{-j}$. Let $\rho_\theta$ be continuous and satisfy the conclusions \textup{(a)--(c)} of \cref{p8:sd5:sec}'s
\cref{p8:sd5:thm:main} at a set $\mathcal S'$ of safe places, for the multiset $J$ equal to $\{z+\mu:z\in J_{\tau_0}(\kappa)\}$ if $\tau_0|_{K_0}=s_0$ and empty otherwise.
Put $\nu=\cyc^\mu(\omega_E\hcN^{-\mu})_\iota$ and $\rho'=\nu\rho_\theta$. Then $\rho'$ is continuous, and at every $w\in\mathcal S'$ and every place $B$ above $w$:
\textup{(a)} $\rho'$ is good at $B$; \textup{(b)} for every local datum $(e,j)$ at $B$, $g_0\in G_{\Ql}$ and $u\in\Z$: if $\sigma_{e,g_0}=\tau_0$ and $u\in J_{\tau_0}(\kappa)$, then
$u$ is a jump of $\rho'$ at $(B,e,j)$ and $g_0$; \textup{(c)} $P^{(t(w,\cdot))}_w$ kills every geometric Frobenius at $B$.
\end{corollary}
\begin{proof}
$\omega_E$ is unramified at the safe $w$ (\cref{p8:sd4:prop:central}(b)) and has the exponent $A(\sigma|_{K_0})=A(s_0)=\mu$ at every $\sigma\in\hcSig_w$
(\cref{p8:sd4:lem:ahc}(a), \cref{p8:sd4:lem:places}). Apply \cref{p8:sd4:cor:spherical} with $\omega_E$, $d=\mu$, $c=\omega_E(\varpi_w)$, $t'_j=\theta(w,j)$ (\cref{p8:sd5:sec}'s $P_w$ is
$P^{(\theta(w,\cdot))}_w$), $R$ = ``$m\neq0\Rightarrow n\neq0$'' and $J_\sigma=J$ for $\sigma=\tau_0$, $J_\sigma=\emptyset$ otherwise (\cref{p8:sd5:sec}'s (b)). For (b): if $\sigma=\sigma_{e,g_0}=\tau_0$,
then $\tau_0\in\hcSig_w$, so $\tau_0|_{K_0}=s_0$ (\cref{p8:sd4:lem:places}) and $J'_{\tau_0}=J-\mu=J_{\tau_0}(\kappa)$.
\end{proof}
\emph{For \cref{p8:sd9:thm:embed}.} (1) $\mathcal S'$ is the set of safe places not above $\ell_1$ (\cref{p8:sd5:rem:places}); The proof must take the Frobenius places, $v$ and $w'$ there.
(2) $t(w,j)$ are the eigenvalues of $f$, and $\theta(w,j)=t(w,j)\omega_E(\varpi_w)^{-j}$ must be shown to be the eigenvalues of $\psi$ (there $\omega(\hcloc_u(N_{E_w/K_{0,u}}\varpi_w))=\omega_E(\varpi_w)$ by \cref{p8:sd4:lem:ahc}(a)). (3) The proof must
use the same $s_0$ in \cref{p8:sd2:sec} (for $\xi$) and here, namely the one with $\iota\circ s_0$ inducing the place $u_0$ of $K_0$ below $w_0\ni\mathfrak N$. Then
$P^{(t(w,\cdot))}_w=\iota P_{f,w}$, and \cref{p8:sd4:cor:seed} is the input of the joining in \cref{p8:sd6:prop:join} for the embedding $\tau_0$, with no shift.

\subsection{Remarks}\label{p8:sd4:sec:remarks}
\begin{remark}[Relation to the literature]\label{p8:sd4:rem:lit}
The avatar is Weil's construction of the Galois character of an algebraic Hecke character; Part~VII constructs it from global class field theory, and credits Serre's
book for the local behaviour away from $\ell$ and for local algebraicity \cite[Ch.~II, \S\S2.3--2.7]{Serre1968} (Part~VII, \S\xlab{subsec:p7g-conv}; not re-checked here, as
it is not used: \cref{p8:sd4:lem:avatar} is derived directly from \ref{p8:sd4:Av2}, \ref{p8:sd4:Av3}). That an unramified representation is crystalline is classical;
we derive it, together with the jump $0$ and the linear Frobenius, from Fontaine's Hilbert~90 for $\hcP$, which is how Fontaine proves that crystallinity can be tested on inertia
\cite[Exp.~III, 5.1.5, pp.~156--157]{Fontaine1994}. The formal proof names Conrad's preprint ``Lifting global representations with local properties'' (2011),
App.~B, and Serre's book, Ch.~III, Appendix, for the potentially unramified case (as printed in the formal proof; Conrad's preprint is not held and not used). The formal proof's general statement for avatars of any type
is reached in the formal proof through rank-one Galois representations; for the seed it is not needed (\S\ref{p8:sd4:sec:intro}). One can show that
$\nu=\cyc^\mu(\omega_E\hcN^{-\mu})_\iota$ is the avatar of $\omega_E$ itself; this is not used, and The formal proof does not use it.
\end{remark}

\begin{remark}[Correspondence with the formal proof]\label{p8:sd4:rem:corr}

{\sloppy
\emph{Nature of the correspondence.} (1) The avatar: The formal proof constructs its
own ; here Part~VII's, with the same defining formula \ref{p8:sd4:Av2} (reformulation). (2)
\Cref{p8:sd4:lem:avatar}: the case of the formal proof with $\theta$ unramified at $w$, which is the only case the formal proof's seed uses; the formal proof proves the type-zero case also for ramified $\theta$ (finite image on inertia, potentially crystalline), here not needed
(\emph{weaker}, sufficient). (3) \Cref{p8:sd4:lem:period,p8:sd4:lem:twistlocal,p8:sd4:cor:nu}: different route. The formal proof proves general twist lemmas for any character
(admissibility through a bilinear pairing, jumps through a $\Cl$-period of the character, the linear Frobenius) and the
unramified case through Lang's equation; here one invertible $\Bmax\otimes\Qlbar$-period for $\nu=\cyc^d\eta$ gives all three, with Fontaine's Hilbert~90 as the only
external input. For this $\nu$ the conclusions are the formal proof's, as equivalences (\emph{stronger}). (4) \Cref{p8:sd4:thm:twist}: the formal proof's twist theorem with the
twist named, $d\in\Z$ instead of $d\in\N$, and (a), (b) as equivalences (\emph{stronger}); \cref{p8:sd4:cor:spherical} is the formal proof's conclusion verbatim (for $R$ arbitrary).
(5) \Cref{p8:sd4:cor:seed}: the corresponding bookkeeping in the formal proof, at the places where \cref{p8:sd5:sec}'s theorem holds (\emph{weaker}, as everywhere in Part~VIII:
\cref{p8:sd5:rem:places}). The formal proof uses general local--global compatibility for avatars of all types and at all places elsewhere.\par}
\end{remark}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\Fm}{\mathcal F}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\newcommand{\sxH}{\mathcal H}
\newcommand{\sxMin}{\mathrm{Min}}
\newcommand{\sxSph}{\mathrm{Sph}}
\newcommand{\sxdiag}{\operatorname{diag}}
\newcommand{\sxtdeg}{\operatorname{tdeg}}

\section{The seed: the rank cut and the joining over the embeddings}\label{p8:sd6:sec}

This section proves the joining and rank cut in the seed case, using the notation of \cref{p8:sd5:sec} and of \S\ref{p8:subsec:data}. \Cref{p8:sd6:thm:main}: from one continuous representation per complex embedding $\tau$ of $E$, each having the jumps $J_\tau$ at $\tau$ among its jumps and killed by the Hecke polynomials at most Frobenius elements, one obtains a continuous semisimple representation $r\colon G_E\to\GL_a(\Qlbar)$ whose characteristic polynomial at most Frobenius elements \emph{equals} the Hecke polynomial and whose jumps at the given places are \emph{exactly} the $J_\sigma$, with multiplicity, at every $\sigma$ --- provided the $a$ jumps at one embedding $\sigma_e$ are free (no small relations). The two steps are the joining (\cref{p8:sd6:prop:join}: the distinct irreducible constituents, each once) and the rank cut (\cref{p8:sd6:thm:cut,p8:sd6:prop:frame}: minors of powers, a homogeneity argument in the free weights, and the Hodge--Tate cocharacter, which lies, after conjugation by the Hodge--Tate frame, in the Zariski closure of the image of every neighbourhood of $1$, as a point with coordinates in $\Cl[T,T^{-1}]$, condition (R3)). The joining uses Input~J from \cref{p8:sd9:thm:embed}; the seed assembly \cref{p8:sd9:thm:seed} supplies Inputs M and F. The argument also uses the data of \cref{p8:subsec:data}, local-data results in \cref{p8:ld:sec}, and Part~VII's period result through \cref{p8:ld:lem:subcris}.

\phantomsection\label{p8:sd6:sec:intro}
\cref{p8:sd5:sec} gives, for one complex embedding $\tau_0$ of $E$ at a time, a representation $V_\theta$ of uncontrolled dimension whose jumps at $\tau_0$
contain $J_{\tau_0}(\kappa)+\mu$ and which is killed by the Hecke polynomials of $\theta$ (\cref{p8:sd5:thm:main}); the twist of \cref{p8:sd4:thm:twist} removes the
shift $\mu$ and the central character. \Cref{p8:sd9:thm:embed} runs this once for every embedding $\tau$ (Input~J below). The joining and rank cut turn the resulting family
$(\rho_\tau)_\tau$ into one representation of rank $a$. First the joining: the direct sum of the distinct irreducible constituents of
$\bigoplus_\tau\rho_\tau$ keeps all local clauses and has the jumps $J_\tau$ at every $\tau$ at once, and the span of its image contains the diagonal
matrices. Then the rank cut: if $b$ is the dimension, the Hecke polynomials (monic of degree $a$) kill $r(\varphi)$ at most Frobenius elements, so the
first $a+1$ powers of every $r(g)$ are dependent; near $1$ in a decomposition group above $\ell$ the Hodge--Tate frame shows that the cocharacter
$T\mapsto\sxdiag(T^{k_1},\dots,T^{k_b})$
lies, after conjugation by the Hodge--Tate frame, in the Zariski closure of the image of every neighbourhood of $1$ (as a point with coordinates in
$\Cl[T,T^{-1}]$, condition (R3)); a homogeneity argument in the free weights then forces
$b=a$ and makes the Hecke polynomial the characteristic polynomial. With rank $a$ and the $a$ distinct jumps $J_\sigma$ among the jumps, these are all the
jumps.

\subsection{Setting, conventions, and the named inputs}\label{p8:sd6:sec:setting}
\emph{Standing notation.} $E$, $\Phi$, $\ell$, $\iota\colon\C\to\Qlbar$, Frobenius data $d=(w_d,B_d,\varphi_d)$ \textup{(}$q_{w_d}$ prime, $w_d\nmid\ell$,
$\varphi_d$ a geometric Frobenius\textup{)}, the filter $\Fm$ and local data $(e,j)$ are those of \S\ref{p8:subsec:data}; as in \cref{p8:sd5:sec} we write $\Om$ for
$\Qbar$ and $A$ for a place of $\Om$, $G_E=\Gal(\Om/E)$. $\chi$ is the cyclotomic character (s0's $\cyc$), and $\chi(g)=\chi(j(g))$ on $D_A$. $K=\Qlbar$ and
$k=\Cl$ (a field containing $K$, with the $\ell$-adic absolute value). For a local datum $(e,j)$ at $A$ and $g\in G_{\Ql}$, $\sigma_{e,g}=\iota^{-1}\circ g^{-1}\circ e|_E$;
for $g=1$ we write $\sigma_e=\iota^{-1}\circ e|_E$. $a\ge1$ is the rank (odd in the seed). A \emph{representation} is a homomorphism
$r\colon G_E\to\GL_N(\Qlbar)$, $N\ge0$ (or $\GL(V)$ for a finite-dimensional $\Qlbar$-space $V$, through a basis); \emph{continuous} refers to the entries.
Crystallinity, ``kills'' and the spaces $\sxH_u(V,\gamma)$ are those of \S\ref{p8:subsec:data}, i.e.\ of \cref{p8:ld:def:local} for $(D_A,j)$
(\cref{p8:ld:lem:open}); they are unchanged under a $D_A$-equivariant $\Qlbar$-linear bijection of the spaces (for crystallinity because such a
bijection carries $D_A$-fixed periods onto $D_A$-fixed periods; for ``kills'' by \cref{p8:ld:lem:func}\ref{p8:ld:F2}; for the jumps by
\ref{p8:ld:F4}), so they may be read on any basis.

\emph{Weights and jumps.} $\lambda$ is the weight of the form of the seed and, for an embedding $\sigma\colon E\to\C$, $J_\sigma$ is the multiset of
\cref{p8:thm:main}(ii)(b) with $n=a$ (the jumps for $\kappa$, $a$, $\sigma$). Signs: a vector on which $D_A$ acts by $\chi^{-u}$ has weight $u$
(\ref{p8:coh:D4}); the cyclotomic character has jump $-1$; the conventions table of \S\ref{p8:sd2:sec:conv} and \cref{p8:sd5:rem:shift} are unchanged
here, since \cref{p8:sd6:sec} moves no weight: it only transports the clauses.

\begin{lemma}[\GeometryTag{HOD}\enspace The jumps are distinct]\label{p8:sd6:lem:distinct}
For every $\sigma$, $J_\sigma$ consists of $a$ distinct integers.
\end{lemma}
\begin{proof}
$\lambda_{\tau,1}\ge\dots\ge\lambda_{\tau,a}$. On the CM type $i\mapsto i-1-\lambda_{\tau,i}$ is strictly increasing; otherwise $i\mapsto\lambda_{\tau,i}+a-i$ is
strictly decreasing.
\end{proof}

\begin{definition}[Local clauses]\label{p8:sd6:def:sph}
Let $r$ be a continuous representation on $V$, $w$ a finite place of $E$, $\mathcal J=(\mathcal J_\sigma)_\sigma$ a family of finite multisets of integers
indexed by the embeddings $\sigma\colon E\to\C$, and $P\in\Qlbar[X]$. We say $\sxSph_\supseteq(r,w;\mathcal J,P)$ holds if for every place $A$ of $\Om$
over $w$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(good)} if $\ell\notin w$, $r(I_A)=1$; for every local datum $(e,j)$ at $A$, $r$ is crystalline at $(A,e,j)$;
\item \textup{(jumps)} for every local datum $(e,j)$ at $A$, every $g\in G_{\Ql}$ and every $u$ occurring in $\mathcal J_{\sigma_{e,g}}$:
$\sxH_u(V,g|_{\Qlbar})\neq0$ \textup{(}$D_A$ acting through $r$\textup{)};
\item \textup{(killed)} for every geometric Frobenius $s$ at $A$: if $\ell\notin w$, $P(r(s))=0$; for every local datum $(e,j)$ at $A$ and every Weil
pair $(s,m)$, $P$ kills $(s,m)$.
\end{enumerate}
$\sxSph_=(r,w;\mathcal J,P)$ is the same with (b) replaced by: $\dim_{\Qlbar}\sxH_u(V,g|_{\Qlbar})$ equals the multiplicity of $u$ in
$\mathcal J_{\sigma_{e,g}}$, for every $u\in\Z$.
\end{definition}
These are the clauses of \cref{p8:sd5:thm:main}(a)--(c) and of \cref{p8:thm:main}(ii)(a)--(c). We write $J$ for the family $(J_\sigma)_\sigma$ and, for an
embedding $\tau$, $J^{[\tau]}$ for the family equal to $J_\tau$ at $\tau$ and empty elsewhere.

\emph{Free integers.} Integers $e_1,\dots,e_n$ are \emph{free} if for all $\alpha,\beta\in\N^n$ with $|\alpha|=|\beta|\le(n+1)^2$
\textup{(}$|\alpha|=\sum_i\alpha_i$\textup{)} and $\sum_i\alpha_ie_i=\sum_i\beta_ie_i$ one has $\alpha=\beta$. A multiset of $n$ integers is free if some
(equivalently every) enumeration of it is. Free integers are pairwise distinct (take $|\alpha|=|\beta|=1$).

\emph{The named inputs.} The family $P=(P_w)_w$ consists of the Hecke polynomials of the form of the seed (\S\ref{p8:subsec:data}), and
$F_0$ is a finite set of finite places of $E$.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[\textup{(J)}] \emph{(One representation per embedding; \cref{p8:sd9:sec} from \cref{p8:sd5:sec} and \cref{p8:sd4:sec}.)} For every embedding $\tau\colon E\to\C$ there are a continuous
representation $\rho_\tau$ of $G_E$ on a finite-dimensional $\Qlbar$-space $V_\tau$ and a set $\mathcal X_\tau\in\Fm$ of Frobenius data such that
$\sxSph_\supseteq(\rho_\tau,w;J^{[\tau]},\iota P_w)$ holds for $w=w_d$, $d\in\mathcal X_\tau$, and for every $w\in F_0$.
\item[\textup{(M)}] \emph{(Monic; \cref{p8:sd9:sec}.)} The set $\mathcal X_M$ of Frobenius data $d$ with $\iota P_{w_d}$ monic of degree $a$ lies in $\Fm$.
\item[\textup{(F)}] \emph{(Free jumps; hypothesis of the seed, \cref{p8:sd9:sec}.)} An embedding $e\colon\Om\to\Qlbar$ is given; the place $v$ of $E$ below
$e^{-1}(\Zlbar)$ lies in $F_0$, and $J_{\sigma_e}$ is free.
\end{enumerate}
How \cref{p8:sd9:sec} produces Input~J, and what it needs from \cref{p8:sd4:sec} for that, is \cref{p8:sd6:rem:producer}.

\subsection{Minors of powers}\label{p8:sd6:sec:minors}
Let $R$ be a commutative ring, $N$ a finite set, $Y\in M_N(R)$ and $m\ge1$. For $\mathbf a=(\mathbf a_0,\dots,\mathbf a_{m-1})\in(N\times N)^m$ put
\[
\mu_{\mathbf a}(Y)=\det\bigl((Y^j)_{\mathbf a_i}\bigr)_{0\le i,j<m},
\]
the minor at the rows $\mathbf a_i$ of the $(N\times N)\times m$ matrix whose $j$-th column lists the entries of $Y^j$. We write $\sxMin_m(Y)=0$ if all
$\mu_{\mathbf a}(Y)$ vanish. Each $\mu_{\mathbf a}$ is a polynomial with integer coefficients in the entries of $Y$, so $\psi(\mu_{\mathbf a}(Y))=\mu_{\mathbf a}(\psi(Y))$ for a
ring homomorphism $\psi$ applied entrywise.

\begin{lemma}[\AnalysisTag{REP}]\label{p8:sd6:lem:minors}
Let $K\subseteq k$ be fields, $M\in M_N(K)$, $Q\in\GL_N(k)$ and $\phi(M)=QMQ^{-1}\in M_N(k)$.
\textup{(a)} $\sxMin_m(\phi(M))=0$ if and only if $1,\phi(M),\dots,\phi(M)^{m-1}$ are linearly dependent over $k$.
\textup{(b)} If a nonzero $p\in K[X]$ of degree $<m$ has $p(M)=0$, then $\sxMin_m(\phi(M))=0$.
\textup{(c)} Let $|N|=n\ge1$, let $P\in K[X]$ be monic of degree $n$ with $P(M)=0$, and suppose $\sxMin_n(\phi(M))\neq0$. Then $P$ is the characteristic
polynomial of $M$.
\end{lemma}
\begin{proof}
(a) The $m$ columns of the matrix are linearly dependent if and only if its rank is $<m$, if and only if all its $m\times m$ minors vanish; these are the
$\mu_{\mathbf a}$ with distinct rows, and the others vanish anyway. (b) $p(\phi(M))=\phi(p(M))=0$ gives a nontrivial relation among the first $m$ powers.
(c) $\chi_M-P$ ($\chi_M$ the characteristic polynomial) has degree $<n$ and kills $M$ (Cayley--Hamilton); if it were nonzero, (b) would give
$\sxMin_n(\phi(M))=0$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace A factor of the characteristic polynomial]\label{p8:sd6:lem:factor}
Let $R$ be a factorial domain, $Y\in M_N(R)$ and $\sxMin_m(Y)=0$. Then there are monic $p,q\in R[t]$ with $\chi_Y=pq$, $\deg p<m$ and $p(Y)=0$.
\end{lemma}
\begin{proof}
Let $F$ be the fraction field. By \cref{p8:sd6:lem:minors}(a) (with $K=k=F$, $Q=1$) the first $m$ powers of $Y$ are dependent over $F$, so the minimal
polynomial $p\in F[t]$ of $Y$ has degree $<m$; it is monic and divides $\chi_Y$ (Cayley--Hamilton). The roots of $p$ in an algebraic closure of $F$ are
roots of the monic $\chi_Y\in R[t]$, hence integral over $R$; the coefficients of $p$ are polynomials in them with integer coefficients, hence integral
over $R$ \cite[Ch.~I, \S2, p.~7]{Neukirch1999} and in $F$, hence in $R$, as a factorial ring is integrally closed \cite[Ch.~I, \S2, pp.~7--8]{Neukirch1999}
(this is the argument of \cite[p.~8]{Neukirch1999} for minimal polynomials). Division of $\chi_Y$ by the monic $p$ in $R[t]$ gives a quotient $q\in R[t]$,
the quotient in $F[t]$, with remainder $0$; $q$ is monic.
\end{proof}

\subsection{Free weights}\label{p8:sd6:sec:free}
For integers $\kappa=(\kappa_b)_{b\in N}$ let $\sxdiag(T^\kappa)\in M_N(k[T,T^{-1}])$ be the diagonal matrix with entries $T^{\kappa_b}$; $k[T,T^{-1}]$ is a domain.
For a map $c\colon N\to\{1,\dots,n\}$ and $x\in\GL_N(k)$ let $y_T=\sxdiag(T^{e\circ c})\,x$ over $k[T,T^{-1}]$ and $y_X=\sxdiag(X_{c(b)})_b\,x$ over the polynomial
ring $k[X]=k[X_1,\dots,X_n]$.

\begin{lemma}[\AnalysisTag{REP}\enspace Homogenisation]\label{p8:sd6:lem:homog}
Let $e_1,\dots,e_n$ be free, $c\colon N\to\{1,\dots,n\}$, $x\in\GL_N(k)$ and $m\le n+1$. If $\sxMin_m(y_T)=0$, then $\sxMin_m(y_X)=0$.
\end{lemma}
\begin{proof}
Every entry of $y_X$ is homogeneous of degree $1$ ($X_{c(b)}x_{bb'}$), so by induction every entry of $y_X^j$ is homogeneous of degree $j$, and every
$\mu_{\mathbf a}(y_X)$ is homogeneous of degree $D=0+1+\dots+(m-1)$ (each term of the Leibniz expansion is a product of one entry of each $y_X^j$, $j<m$).
Write $\mu_{\mathbf a}(y_X)=\sum_{|\alpha|=D}c_\alpha X^\alpha$. The $k$-algebra map $\psi\colon k[X]\to k[T,T^{-1}]$, $X_i\mapsto T^{e_i}$, sends $y_X$ to $y_T$, so
$0=\mu_{\mathbf a}(y_T)=\sum_\alpha c_\alpha T^{\sum_i\alpha_ie_i}$. As $D=m(m-1)/2\le(n+1)^2$, freeness makes the exponents $\sum_i\alpha_ie_i$ ($|\alpha|=D$)
pairwise distinct, so every $c_\alpha=0$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Free weights force scalar blocks]\label{p8:sd6:lem:blocks}
Let $e_1,\dots,e_n$ be free, $c\colon N\to\{1,\dots,n\}$ surjective, $x\in\GL_N(k)$, $m\le n+1$, and $\sxMin_m(y_T)=0$. Then $n<m$, and for $b\ne b'$ in
$N$ with $c(b)=c(b')$: $(x^{-1})_{bb'}=0$ and $(x^{-1})_{bb}=(x^{-1})_{b'b'}$.
\end{lemma}
\begin{proof}
By \cref{p8:sd6:lem:homog}, $\sxMin_m(y_X)=0$; by \cref{p8:sd6:lem:factor} for the factorial ring $k[X]$ there are monic $p,q\in k[X][t]$ with
$\chi_{y_X}=pq$, $\deg_tp<m$ and $p(y_X)=0$. Write $p=t\,(t\,p_2(t)+p_1)+p_0$ with $p_0,p_1\in k[X]$, $p_2\in k[X][t]$.

\emph{A monomial of $p_0$.} $\chi_{y_X}(0)=(-1)^{|N|}\det y_X=(-1)^{|N|}\prod_bX_{c(b)}\cdot\det x\neq0$, so $p_0=p(0)\neq0$; let $X^\alpha$ be a monomial with
nonzero coefficient $[X^\alpha]p_0$.

\emph{Degree.} In $k[t,X_1,\dots,X_n]$ the entries of $t\cdot1-y_X$ have total degree $\le1$, so $\sxtdeg\chi_{y_X}\le|N|=\deg_t\chi_{y_X}=\deg_tp+\deg_tq$. Total
degrees add in the domain $k[t,X]$, and $\sxtdeg q\ge\deg_tq$ ($q$ is monic in $t$). Hence $\sxtdeg p\le\deg_tp$, and $|\alpha|\le\sxtdeg p_0\le\sxtdeg p\le
\deg_tp\le m-1$.

\emph{Every variable occurs in $\alpha$.} Row $b$ of $y_X$ is $X_{c(b)}$ times row $b$ of $x$, so every entry in row $b$ of $y_X Z$ is divisible by
$X_{c(b)}$, for every matrix $Z$. The $(b,b)$ entry of $0=p(y_X)=y_X\,(y_Xp_2(y_X)+p_1)+p_0$ shows that $p_0$ is divisible by $X_{c(b)}$. So every monomial
of $p_0$, in particular $X^\alpha$, contains $X_{c(b)}$; as $c$ is surjective, $\alpha_i\ge1$ for all $i$. So $n\le|\alpha|\le m-1\le n$: $n<m$, $|\alpha|=n$ and $X^\alpha=X_1\cdots X_n$.

\emph{The blocks of $x^{-1}$.} Since $y_Xx^{-1}=\Delta:=\sxdiag(X_{c(b)})_b$ and $p_2(y_X)$ commutes with $y_X$,
\[
0=p(y_X)\,x^{-1}=y_Xp_2(y_X)\,\Delta+p_1\Delta+p_0\,x^{-1}.
\]
The $(b,b')$ entry of the first term is divisible by $X_{c(b)}X_{c(b')}$; if $c(b)=c(b')$ it is divisible by $X_{c(b)}^2$ and has no term $X_1\cdots X_n$.
Taking the coefficient of $X_1\cdots X_n$ in the $(b,b')$ entry (the entries of $x^{-1}$ are constants): $\delta_{bb'}[X_1\cdots X_n](p_1X_{c(b)})+[X^\alpha]p_0\cdot
(x^{-1})_{bb'}=0$ whenever $c(b)=c(b')$. For $b\neq b'$ this gives $(x^{-1})_{bb'}=0$; for $b=b'$ it gives $(x^{-1})_{bb}=-[X_1\cdots X_n](p_1X_{c(b)})/[X^\alpha]p_0$,
which depends on $b$ only through $c(b)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Vandermonde]\label{p8:sd6:lem:vdm}
Let $e_1,\dots,e_n$ be pairwise distinct, $\kappa\colon N\to\Z$ with every $e_i\in\kappa(N)$, and $\sxMin_{n+1}(\sxdiag(T^\kappa))=0$. Then $\kappa=e\circ c$ for a
surjective $c\colon N\to\{1,\dots,n\}$.
\end{lemma}
\begin{proof}
Choose $l_i\in N$ with $\kappa_{l_i}=e_i$. For $b\in N$ the minor at the rows $(b,b),(l_1,l_1),\dots,(l_n,l_n)$ is the Vandermonde determinant of
$T^{\kappa_b},T^{e_1},\dots,T^{e_n}$, which is $\prod(\text{differences})$; it vanishes in the domain $k[T,T^{-1}]$ only if two of these monomials agree, i.e.\
(the $e_i$ being distinct) $\kappa_b=e_i$ for some $i$, unique. Put $c(b)=i$; $c(l_i)=i$, so $c$ is surjective.
\end{proof}

\begin{lemma}[\NumberTag{LIN}]\label{p8:sd6:lem:diag}
Let $Q\in\GL_N(k)$, $\phi(M)=QMQ^{-1}$, and let $\mathcal V\subseteq M_N(K)$ be a $K$-subspace containing every diagonal matrix. For $b\neq b'$ in $N$ it is not
true that $\phi(M)_{bb'}=0$ and $\phi(M)_{bb}=\phi(M)_{b'b'}$ for all $M\in\mathcal V$.
\end{lemma}
\begin{proof}
Otherwise apply it to the matrix units $E_{tt}\in\mathcal V$: $\phi(E_{tt})_{bb'}=Q_{bt}(Q^{-1})_{tb'}=0$ and $Q_{bt}(Q^{-1})_{tb}=Q_{b't}(Q^{-1})_{tb'}$. If $Q_{bt}=0$
then $Q_{bt}(Q^{-1})_{tb}=0$; otherwise $(Q^{-1})_{tb'}=0$ and again $Q_{bt}(Q^{-1})_{tb}=0$. Summing over $t$, $(QQ^{-1})_{bb}=0$, a contradiction.
\end{proof}

\subsection{The rank cut}\label{p8:sd6:sec:cut}
\begin{theorem}[\NumberTag{GAL}\,\NumberTag{ABS}\enspace Rank and characteristic polynomials]\label{p8:sd6:thm:cut}
Let $r\colon G_E\to\GL_N(K)$ be continuous, $n\ge1$, and assume:
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item every diagonal matrix lies in the $K$-span of $r(G_E)$;
\item there is $\mathcal X\in\Fm$ such that for $d\in\mathcal X$, $P_{w_d}\in K[X]$ is monic of degree $n$ and $P_{w_d}(r(\varphi_d))=0$;
\item there are free integers $e_1,\dots,e_n$, integers $\kappa\colon N\to\Z$ with every $e_i\in\kappa(N)$, and $Q\in\GL_N(k)$ such that every polynomial
$h\in k[Y_{bb'}:b,b'\in N]$ that vanishes at $Q\,r(g)$ for all $g$ in a neighbourhood of $1$ in $G_E$ also vanishes at $\sxdiag(T^\kappa)\,Q$ in
$k[T,T^{-1}]$.
\end{enumerate}
Then $|N|=n$, and the set of $d\in\mathcal X$ with $\chi_{r(\varphi_d)}=P_{w_d}$ lies in $\Fm$.
\end{theorem}
\begin{proof}
Put $\phi(M)=QMQ^{-1}$ and, for $m\ge1$, $Z_m=\{g\in G_E:\sxMin_m(\phi(r(g)))=0\}$. As $r$ is continuous and $K\subseteq k$ carries the induced absolute value,
each $\mu_{\mathbf a}(\phi(r(g)))$ is continuous in $g$, and $Z_m$ is closed.

\emph{Step 1 (vanishing near a point transports to the cocharacter).} Let $x\in G_E$ and suppose $\sxMin_m(\phi(r(g)))=0$ for all $g$ in an open
$O\ni x$. Then $\sxMin_m(\sxdiag(T^\kappa)\phi(r(x)))=0$. Indeed, fix $\mathbf a$ and let $h(Y)=\mu_{\mathbf a}(Y\,r(x)Q^{-1})\in k[Y]$. For $g\in Ox^{-1}$, a neighbourhood
of $1$, $h(Qr(g))=\mu_{\mathbf a}(Qr(gx)Q^{-1})=0$; by (R3), $0=h(\sxdiag(T^\kappa)Q)=\mu_{\mathbf a}(\sxdiag(T^\kappa)Qr(x)Q^{-1})$ (evaluation commutes with $\mu_{\mathbf a}$).

\emph{Step 2 ($Z_{n+1}=G_E$).} For $d\in\mathcal X$, $P_{w_d}\ne0$ has degree $n$ and kills $r(\varphi_d)$, so $\varphi_d\in Z_{n+1}$ by
\cref{p8:sd6:lem:minors}(b). By \cref{p8:lem:cheb} the $\varphi_d$, $d\in\mathcal X$, meet every non-empty open subset of $G_E$; so the closed set $Z_{n+1}$ is dense,
hence $Z_{n+1}=G_E$. By Step~1 (with $O=G_E$), $\sxMin_{n+1}(\sxdiag(T^\kappa)\phi(r(x)))=0$ for every $x\in G_E$.

\emph{Step 3 (the weights).} At $x=1$: $\sxMin_{n+1}(\sxdiag(T^\kappa))=0$. Free integers are distinct, so \cref{p8:sd6:lem:vdm} gives $\kappa=e\circ c$ with
$c\colon N\to\{1,\dots,n\}$ surjective.

\emph{Step 4 ($c$ is injective).} Let $b\neq b'$ with $c(b)=c(b')$. For $g\in G_E$ apply \cref{p8:sd6:lem:blocks} with $m=n+1$ and
$x=\phi(r(g^{-1}))$ (Step~2 at $g^{-1}$): $x^{-1}=\phi(r(g))$ has $(b,b')$ entry $0$ and equal $(b,b)$ and $(b',b')$ entries. These conditions are $K$-linear in $M$
for $\phi(M)$, so they hold on the $K$-span of $r(G_E)$, which contains the diagonal matrices by (R1); this contradicts \cref{p8:sd6:lem:diag}. So $c$ is bijective
and $|N|=n$.

\emph{Step 5 ($Z_n$ has empty interior).} If a non-empty open $V$ were contained in $Z_n$, Step~1 at $x\in V$ with $O=V$ would give
$\sxMin_n(\sxdiag(T^{e\circ c})\phi(r(x)))=0$, and \cref{p8:sd6:lem:blocks} with $m=n$ would give $n<n$. So for every non-empty open $V$, $V\smallsetminus Z_n$ is
non-empty and open, and every datum with $\varphi_d\in V\smallsetminus Z_n$ has $\varphi_d\notin Z_n$; by \cref{p8:def:most}(a) (no exceptional places) the set
$\mathcal X'=\{d:\varphi_d\notin Z_n\}$ lies in $\Fm$.

\emph{Step 6.} For $d\in\mathcal X\cap\mathcal X'\in\Fm$ (\cref{p8:lem:filter}(a)), \cref{p8:sd6:lem:minors}(c) with $M=r(\varphi_d)$, $P=P_{w_d}$ gives
$\chi_{r(\varphi_d)}=P_{w_d}$.
\end{proof}

\begin{proposition}[\GeometryTag{HOD}\enspace The Hodge--Tate frame supplies (R3)]\label{p8:sd6:prop:frame}
Let $r\colon G_E\to\GL_N(K)$ be continuous with \textup{(R1)}, and \textup{(R2)} for $n=a$. Let $e\colon\Om\to\Qlbar$ be an embedding, $A=e^{-1}(\Zlbar)$,
$j$ the map of \cref{p8:ld:prop:localdata}(a) for $e$, and suppose: $r$ is crystalline at $(A,e,j)$; $J^*$ is a free multiset of $a$ integers each of
which is a jump of $r$ at $(A,e,j)$ and $g=1$ \textup{(}$\sxH_u(\Qlbar^N,\mathrm{incl})\ne0$ for $u\in J^*$\textup{)}. Then $|N|=a$, and the set of
Frobenius data $d\in\mathcal X$ with $\chi_{r(\varphi_d)}=P_{w_d}$ lies in $\Fm$.
\end{proposition}
\begin{proof}
$(e,j)$ is a local datum at $A$ (\cref{p8:ld:prop:localdata}(a)); $D_A$ acts on $\Qlbar^N$ through $r$, which is potentially crystalline. By
\cref{p8:ld:prop:sub}\ref{p8:ld:S2} with $g_0=1$ ($\gamma$ the inclusion $\Qlbar\subset\Cl$) there are $P\in\GL_N(\Cl)$, integers $k_1,\dots,k_N$ and an open
subgroup $U$ of $G_{\Ql}$ with $r(g)\,j(g)(P)=P\,\Delta(g)$ for $g\in\Gamma_U=j^{-1}(U)$, $\Delta(g)=\sxdiag(\chi(g)^{-k_l})_l$ (this is \eqref{p8:ld:eq:frame},
column by column), and the jumps of $r$ at $(A,e,j)$ and $g=1$ are the multiset $\{k_1,\dots,k_N\}$. Since $j(g)$ is a ring automorphism of $\Cl$,
$j(g)(P)^{-1}=j(g)(P^{-1})$, so
\[
(P^{-1}r(g))_{bb'}=\chi(g)^{-k_b}\,j(g)\bigl((P^{-1})_{bb'}\bigr)\qquad(g\in\Gamma_U,\ b,b'\in N).
\]
\emph{(R3) for $Q=P^{-1}$, $\kappa=(k_b)_b$ and an enumeration $e_1,\dots,e_a$ of $J^*$.} Each $e_i$ is a jump, so $e_i=k_b$ for some $b$. Let $h$ vanish at
$Q\,r(g)$ for $g$ in an open neighbourhood $O$ of $1$ in $G_E$. $O\cap D_A$ is an open neighbourhood of $1$ in the profinite group $D_A$, so it contains an
open subgroup of $D_A$, hence some $\Gamma_{U'}$ (\cref{p8:ld:lem:open}); we may take $U'\subseteq U$. Then $H=j(\Gamma_{U'})=U'\cap j(D_A)$ is an open subgroup of
$G_{\Ql}$, and for $g'=j(g)\in H$, $g\in\Gamma_{U'}$: $h\bigl((\chi(g')^{-k_b}g'(x_{bb'}))_{b,b'}\bigr)=h(Qr(g))=0$, where $x=P^{-1}$. By \cref{p8:coh:prop:I13}(c) (variables
indexed by $(b,b')$, weights $\kappa_{(b,b')}=k_b$), $h\bigl((T^{k_b}x_{bb'})_{b,b'}\bigr)=0$, i.e.\ $h(\sxdiag(T^\kappa)Q)=0$. Now \cref{p8:sd6:thm:cut} applies with $n=a$.
\end{proof}

\subsection{Joining over the embeddings}\label{p8:sd6:sec:join}
\begin{lemma}[\GeometryTag{HOD}\,\AnalysisTag{REP}\enspace Sums and subquotients]\label{p8:sd6:lem:sq}
Let $\rho$ be a continuous representation of $G_E$ on $V$, $A$ a place of $\Om$ over a finite place $w$, $s\in G_E$ and $P\in\Qlbar[X]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Direct sums.)} Let $V=\bigoplus_{i=1}^tV_i$ with $G_E$-stable $V_i$. If $\rho(I_A)=1$ on every $V_i$, or $P(\rho(s))=0$ on every $V_i$, then the same
holds on $V$. For a local datum $(e,j)$ at $A$: if every $V_i$ is crystalline, so is $V$; then, if $P$ kills a Weil pair $(s,m)$ on every $V_i$, it kills it on
$V$; and for every $\gamma$ and $u$, $\sxH_u(V_i,\gamma)\ne0$ for some $i$ implies $\sxH_u(V,\gamma)\ne0$.
\item \textup{(Subquotients.)} Let $V_0\subseteq V_1\subseteq V$ be $G_E$-stable and $W=V_1/V_0$, a continuous representation in any basis. If $\rho(I_A)=1$, or
$P(\rho(s))=0$, the same holds on $W$. For a local datum $(e,j)$ at $A$: if $V$ is crystalline, so is $W$; then, if $P$ kills a Weil pair $(s,m)$ on $V$, it kills it on $W$.
\item \textup{(Jumps descend to a factor.)} For a local datum $(e,j)$ at $A$, $\gamma\colon\Qlbar\to\Cl$, $u\in\Z$ and a flag $0=U_0\subset U_1\subset\dots\subset U_t=V$ of
$G_E$-stable subspaces: if $\sxH_u(V,\gamma)\neq0$, then $\sxH_u(U_i/U_{i-1},\gamma)\ne0$ for some $i$.
\end{enumerate}
\end{lemma}
\begin{proof}
The clauses at $w$ with $\ell\notin w$ and the statements on $P(\rho(s))$ are clear (block matrices). Continuity of $W$: in a basis of $V$ through bases of $V_0$ and
$V_1$ the matrices of $\rho$ are block upper triangular, and those of $W$ are a diagonal block.

(a) $\Bmax\otimes V=\bigoplus_i\Bmax\otimes V_i$ equivariantly, so the $D_A$-fixed vectors of the summands span if each $V_i$ is crystalline. The
projections $V\to V_i$ are equivariant, $\Qlbar$-linear and jointly injective, so \cref{p8:ld:lem:func}\ref{p8:ld:F3} gives the claim on ``kills''. If $f\in\sxH_u(V_i,\gamma)$
is nonzero, $f\circ\mathrm{pr}_i\in\sxH_u(V,\gamma)$ is nonzero.

(b) \emph{Crystalline.} By \cref{p8:ld:lem:descent} (applied to $\rho|_{D_A}$ in a basis through bases of $V_0$, $V_1$) there is a finite extension $L$ of $\Ql$
such that these matrices lie in $\GL_N(L)$; let $V_L\supseteq V_{1,L}\supseteq V_{0,L}$ be the $L$-spans of the corresponding basis vectors, which are $D_A$-stable,
so that $V=\Qlbar\otimes_LV_L$ and $W=\Qlbar\otimes_L(V_{1,L}/V_{0,L})$ as in \cref{p8:ld:prop:Qlbar}. Through $j$, $D_A\cong G_{K'}$ with $K'$ finite over $\Ql$
(\cref{p8:ld:prop:localdata}(a)). $V_L$ is crystalline by \ref{p8:ld:Q1}, $V_{1,L}$ by \cref{p8:ld:lem:subcris}. For a finite-dimensional representation $Y$ of $G_{K'}$
put $D(Y)=(\Bmax\otimes Y)^{G_{K'}}$; by Part~VII, \xlab{p7:gf:bmax}(d) and its proof (as used in the proof of \cref{p8:ld:lem:subcris}), $\dim D(Y)\le\dim Y$ with
equality if and only if $Y$ is crystalline. The exact sequence $0\to D(V_{0,L})\to D(V_{1,L})\to D(V_{1,L}/V_{0,L})$ (as in that proof) and the crystallinity of
$V_{0,L}\subseteq V_L$ (\cref{p8:ld:lem:subcris}) give $\dim D(V_{1,L}/V_{0,L})\ge\dim D(V_{1,L})-\dim D(V_{0,L})=\dim V_{1,L}-\dim V_{0,L}$ (dimensions over $K'_0$, resp.\ $\Ql$), so
$V_{1,L}/V_{0,L}$ is crystalline, and $W$ is
crystalline by \ref{p8:ld:Q1}. \emph{Kills.} $V_1$ is crystalline (the same argument with $V_0=0$), so $P$ kills $(s,m)$ on $V_1$ by
\cref{p8:ld:lem:func}\ref{p8:ld:F3} for the inclusion $V_1\to V$. Let $\pi\colon V_1\to W$ be the projection and $\pi_B=\mathrm{id}_{\Bmax}\otimes\pi$, which is
surjective. By \ref{p8:ld:F2}, $\pi_B\circ\beta^{V_1}_{s,m}=\beta^W_{s,m}\circ\pi_B$, and $\pi_B$ commutes with the coefficients; so
$P(\beta^W_{s,m})\circ\pi_B=\pi_B\circ P(\beta^{V_1}_{s,m})=0$, hence $P(\beta^W_{s,m})=0$, and $W$ is crystalline: $P$ kills $(s,m)$ on $W$.

(c) Let $f\in\sxH_u(V,\gamma)$, $f\ne0$, and $i$ minimal with $f|_{U_i}\neq0$. Then $f|_{U_i}\in\sxH_u(U_i,\gamma)$ (the condition is checked vector by vector) vanishes on
$U_{i-1}$, so it is $\bar f\circ\pi$ for an additive $\gamma$-semilinear $\bar f\colon U_i/U_{i-1}\to\Cl$, $\bar f\neq0$; for $\bar x=\pi(x)$ the condition for $\bar f$ at $\bar x$
is that for $f$ at $x$, since $\pi$ is equivariant. So $\bar f\in\sxH_u(U_i/U_{i-1},\gamma)$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{LIN}\,\NumberTag{GAL}\enspace Joining]\label{p8:sd6:prop:join}
For every embedding $\tau\colon E\to\C$ let $\rho_\tau$ be a continuous representation of $G_E$ on $V_\tau$, and let $\mathcal W$ be a set of finite places of $E$ such
that $\sxSph_\supseteq(\rho_\tau,w;J^{[\tau]},\iota P_w)$ holds for every $w\in\mathcal W$ and every $\tau$. Then there is a continuous representation
$r\colon G_E\to\GL_b(\Qlbar)$, $b\ge0$, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $r$ is the direct sum of pairwise non-isomorphic irreducible representations (in particular semisimple), and every diagonal matrix lies in the $\Qlbar$-span
of $r(G_E)$;
\item $\sxSph_\supseteq(r,w;J,\iota P_w)$ holds for every $w\in\mathcal W$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $V'=\bigoplus_\tau V_\tau$ with $\rho'=\bigoplus_\tau\rho_\tau$ (finitely many $\tau$), continuous. Choose a composition series $0=U_0\subset\dots\subset U_t=V'$ of
$G_E$-stable subspaces with irreducible factors, let $W_1,\dots,W_b$ be representatives of the isomorphism classes of the factors $U_i/U_{i-1}$, and let $r$ be
the action on $W_1\oplus\dots\oplus W_b$ in a basis through bases of the $W_i$; it is continuous (\cref{p8:sd6:lem:sq}(b)).

(a) The $\Qlbar$-span $\mathcal A$ of $r(G_E)$ is the image of the group algebra $\Qlbar[G_E]$. Since the $W_i$ are irreducible and pairwise non-isomorphic,
$\mathcal A=\End(W_1)\oplus\dots\oplus\End(W_b)$, block-diagonally \cite[proof of Lemma~4.1.18, p.~187]{GoodmanWallach2009} (stated there for algebras over
$\C$; it applies over $\Qlbar$ through the field isomorphism $\iota\colon\C\to\Qlbar$, every $\Qlbar$-vector space being a $\C$-vector space through $\iota$
with the same subspaces and linear maps). A diagonal matrix is block-diagonal, so it lies in $\mathcal A$.

(b) Let $w\in\mathcal W$ and $A$ over $w$. \emph{Good.} If $\ell\notin w$: $\rho_\tau(I_A)=1$ for all $\tau$, so $\rho'(I_A)=1$, so every factor and $r$ are trivial on
$I_A$ (\cref{p8:sd6:lem:sq}(a),(b)). For a local datum $(e,j)$: every $\rho_\tau$ is crystalline, so are $V'$, every factor, and $r$ (same references).
\emph{Killed.} Let $s$ be a geometric Frobenius at $A$. If $\ell\notin w$, $\iota P_w(\rho_\tau(s))=0$ for all $\tau$ gives the same for $\rho'$, each factor and $r$.
For a local datum and a Weil pair $(s,m)$: $\iota P_w$ kills $(s,m)$ on every $V_\tau$, hence on $V'$, on every factor, and on $r$ (\cref{p8:sd6:lem:sq}(a),(b),(a),
the crystallinity being as above). \emph{Jumps.} Let $(e,j)$ be a local datum, $g\in G_{\Ql}$, $\gamma=g|_{\Qlbar}$, $\sigma=\sigma_{e,g}$ and $u\in J_\sigma$. As
$J^{[\sigma]}_\sigma=J_\sigma$, the clause for $\rho_\sigma$ gives $\sxH_u(V_\sigma,\gamma)\ne0$; hence $\sxH_u(V',\gamma)\ne0$ (\cref{p8:sd6:lem:sq}(a)), some factor
$U_i/U_{i-1}$ has $\sxH_u\ne0$ (\cref{p8:sd6:lem:sq}(c)), so does the isomorphic $W_k$ (\cref{p8:ld:lem:func}\ref{p8:ld:F4}), and so does $r$
(\cref{p8:sd6:lem:sq}(a)).
\end{proof}

\subsection{The theorem}\label{p8:sd6:sec:main}
\begin{theorem}[\GeometryTag{HOD}\enspace Output \cref{p8:sd6:sec}: rank $a$, exact characteristic polynomials, exact jumps]\label{p8:sd6:thm:main}
Assume Inputs \textup{(J)}, \textup{(M)}, \textup{(F)} of \S\ref{p8:sd6:sec:setting}. Then there is a continuous representation $r\colon G_E\to\GL_a(\Qlbar)$
such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the set of Frobenius data $d$ with $\chi_{r(\varphi_d)}=\iota P_{w_d}$ lies in $\Fm$;
\item $\sxSph_=(r,w;J,\iota P_w)$ holds for every $w\in F_0$: $r$ is unramified, resp.\ crystalline, above $w$, $\iota P_w$ kills its geometric Frobenius
elements, and at every local datum $(e',j')$ above $w$ and every $g\in G_{\Ql}$ its jumps, with multiplicity, are the multiset $J_{\sigma_{e',g}}$;
\item $r$ is the direct sum of pairwise non-isomorphic irreducible representations.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\mathcal X=\mathcal X_M\cap\bigcap_\tau\mathcal X_\tau$, with $\mathcal X_M\in\Fm$ the set of Input~M; $\mathcal X\in\Fm$ (\cref{p8:lem:filter}(a), finitely many $\tau$). Let
$\mathcal W=\{w_d:d\in\mathcal X\}\cup F_0$. By Input~J, $\sxSph_\supseteq(\rho_\tau,w;J^{[\tau]},\iota P_w)$ holds for all $w\in\mathcal W$ and all $\tau$; let $r$, of
rank $b$, be the representation of \cref{p8:sd6:prop:join}.

\emph{Rank and characteristic polynomials.} (R1) is \cref{p8:sd6:prop:join}(a). For $d\in\mathcal X$: $\iota P_{w_d}$ is monic of degree $a$, and the killed
clause of $r$ at $w_d$ for the place $B_d$ and the geometric Frobenius $\varphi_d$ ($w_d\nmid\ell$) gives $\iota P_{w_d}(r(\varphi_d))=0$; this is (R2) for $n=a$. With
$e$ of Input~F and $A=e^{-1}(\Zlbar)$, over $v\in F_0\subseteq\mathcal W$: $r$ is crystalline at $(A,e,j)$, and every $u\in J_{\sigma_e}=J_{\sigma_{e,1}}$ is a jump of
$r$ at $(A,e,j)$ and $g=1$ (\cref{p8:sd6:prop:join}(b)); $J_{\sigma_e}$ is free and has $a$ members. \Cref{p8:sd6:prop:frame} gives $b=a$ and (i).

\emph{Exact jumps at $F_0$.} Let $w\in F_0$, $A'$ over $w$, $(e',j')$ a local datum at $A'$, $g\in G_{\Ql}$, $\gamma=g|_{\Qlbar}$, $\sigma=\sigma_{e',g}$. $r$ is crystalline at
$(A',e',j')$, so by \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4} $\sum_u\dim\sxH_u(\Qlbar^a,\gamma)=a$. By \cref{p8:sd6:prop:join}(b) each of the $a$ distinct members of
$J_\sigma$ (\cref{p8:sd6:lem:distinct}) has $\dim\sxH_u\ge1$. Hence $\dim\sxH_u=1$ for $u\in J_\sigma$ and $0$ otherwise, which is the multiplicity of $u$ in $J_\sigma$.
The other clauses of (ii) are those of \cref{p8:sd6:prop:join}(b). (iii) is \cref{p8:sd6:prop:join}(a).
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace Attached]\label{p8:sd6:cor:attached}
The representation $r$ of \cref{p8:sd6:thm:main} is attached to $P=(P_w)_w$ in the sense of \cref{p8:def:attached}.
\end{corollary}
\begin{proof}
(At1) is continuity; (At2) follows from (iii) by \cref{p8:lem:nondeg}; (At3): for every $\eta>0$ the set in question contains the set of (i), which lies in
$\Fm$, and $\Fm$ is closed under supersets (\cref{p8:lem:filter}(a)).
\end{proof}

\subsection{Remarks}\label{p8:sd6:sec:remarks}
\begin{remark}[Producing the one-embedding input]\label{p8:sd6:rem:producer}
This remark describes the inputs used in \cref{p8:sd9:thm:embed}.
In the formal proof, Input~J is the output of one seed run per embedding $\tau$. For a fixed $\tau$, \cref{p8:sd9:sec} chooses the CM type $\Psi$ with
$\Psi_{v_0}=\tau$, the PEL datum, the level, the auxiliary split place $w_1(\tau)$ of prime norm $\ell_1(\tau)$, and a central eigenform with eigenvalues $\theta$;
\cref{p8:sd2:sec} gives occurrence in the weights of $J_\tau+\mu$ (if $\tau|_{K_0}=s_0$; otherwise the multiset is empty); \cref{p8:sd5:thm:main} gives $\rho_\theta$
with $\sxSph_\supseteq(\rho_\theta,w;\,\cdot\,,\iota P_{\theta,w})$ at the safe places $w$ not above $\ell_1(\tau)$. The construction uses \cref{p8:sd4:thm:twist} in the following form.

\emph{Twisting input.} Let $\omega$ be the algebraic Hecke character of $K_0$ given by the central character (with its type), $\omega_E$ its base change to $E$,
$c_w=\omega_E(\varpi_w)$ for a uniformiser $\varpi_w$, and $\mu$ the shift of \cref{p8:sd2:sec}. For every continuous $\rho$ there is a continuous $\rho'$ such that at every finite
place $w$ at which $\omega_E$ is unramified and has type $\mu$ at every embedding $\sigma$ with $\iota\circ\sigma$ inducing $w$: if
$\sxSph_\supseteq\bigl(\rho,w;\mathcal J,\iota P'\bigr)$ with $P'=\sum_j(-1)^jq_w^{j(j-1)/2}t_jc_w^{-j}X^{a-j}$, then
$\sxSph_\supseteq\bigl(\rho',w;\mathcal J-n,\iota P\bigr)$ with $P=\sum_j(-1)^jq_w^{j(j-1)/2}t_jX^{a-j}$ and $(\mathcal J-n)_\sigma=\{u-n_\sigma:u\in\mathcal J_\sigma\}$,
$n_\sigma$ the type of $\omega_E$ at $\sigma$. (In the formal proof, $\rho'$ is the twist by $\chi^\mu$ times the $\ell$-adic avatar of $\omega_E|\cdot|^{-\mu}$.)

\cref{p8:sd9:sec} then has to check, for each $\tau$: (1) $\theta(w,j)=t_w(j)c_w^{-j}$ with $t_w(j)$ the eigenvalues of the form of the seed, so that $P'=P_{\theta,w}$ and
$P=P_w$; (2) at every safe $w$, $\omega_E$ is unramified and every embedding inducing $w$
restricts to $s_0$ on $K_0$, so that the shift is $\mu$ and $J_\tau+\mu$ becomes $J_\tau$; (3) the clauses hold at the places of the data of a
set $\mathcal X_\tau\in\Fm$: they hold at every prime-norm place that is safe for the run and not above $\ell_1(\tau)$, and all but finitely many prime-norm places are
such, so \cref{p8:lem:filter}(c) applies;
removing the finitely many places above $\ell_1(\tau)$ is harmless, since by \cref{p8:lem:filter}(a),(c) the data of a member of $\Fm$
lying off a finite set of places again form a member of $\Fm$ (\cref{p8:sd5:rem:places}); (4) every
$w\in F_0$ (in the formal proof: $v$, and $w'$ if $w',\bar w'\notin S$) is safe for every run and is \emph{not above $\ell_1(\tau)$} for any $\tau$ (the inference that $\ell_1(\tau)\ne\ell$ and $w'\nmid\ell_1(\tau)$ is used here);
Input~M is the monicity of Hecke polynomials of an eigenform; Input~F is a hypothesis of the formal proof's seed theorem; $v$ is the place of $e$.
\end{remark}

\begin{remark}[Correspondence with the formal proof]\label{p8:sd6:rem:corr}

\emph{Nature of the correspondence.} \Cref{p8:sd6:thm:main}(i), (ii) are the formal proof's conclusions, with the formal proof's filter $F\ge$ the place $v$ replaced by the finite set $F_0\ni v$ and the formal proof's
``at most Frobenius elements'' by membership in $\Fm$ (a \emph{reformulation}; \cref{p8:def:most}(a) is the formal proof's filter, with the data above $\ell$
removed, which changes nothing, remark after \cref{p8:def:datum}). Inputs J, M, F are the formal proof's hypotheses, in the same reformulation. \emph{Differences.} (1) \emph{Joining, different route, same object.} The formal proof takes a semisimple $\sigma$
with the trace of $\bigoplus_\tau\rho_\tau$ (pseudo-representation reconstruction), its Wedderburn decomposition $\sigma=f\circ s$, the multiplicity-free
retract $r=f'\circ s$, and passes the clauses to $\sigma$ by its trace-limit lemma (a family with one member) and to $r$ by its retract lemmas and an intertwiner
argument for the jumps. Here $r$ is built from a composition series of $\bigoplus_\tau\rho_\tau$.
The two representations are isomorphic: the formal proof's $\sigma$ is
semisimple with the trace of $\bigoplus_\tau\rho_\tau$, hence isomorphic to its semisimplification (\cref{p8:lem:nondeg}), and both $r$ are
the direct sum of the distinct irreducible constituents of $\bigoplus_\tau\rho_\tau$, each once. Neither joining controls the characteristic
polynomials; their equality with $\iota P_w$ comes from the rank cut. The clauses pass through sums and subquotients (\cref{p8:sd6:lem:sq}: a dimension count for crystallinity, naturality of the linear
Frobenius for ``kills'', and the left exactness of $\sxH_u$ for the jumps), and the span through Burnside's theorem. This avoids the formal proof's trace-limit machinery
in this block. (2) \emph{Strengthening}: \cref{p8:sd6:thm:main}(iii) and \cref{p8:sd6:cor:attached} are not in the formal proof's statement (the formal proof's $r$ is semisimple by
construction, but the formal proof does not record it). (3) \cref{p8:sd6:lem:factor} is stated for factorial rings (integrally closed domains in the formal proof); only $k[X_1,\dots,X_n]$ is
used. (4) \cref{p8:sd6:prop:frame}: the frame is that of \cref{p8:ld:prop:sub}\ref{p8:ld:S2}, from the Hodge--Tate decomposition, where the formal proof builds it from de~Rham
periods (\cref{p8:ld:rem:funcR}(3)); the cocharacter lemma is \cref{p8:coh:prop:I13}(c), the corresponding cocharacter argument in the formal proof. 
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\Ep}{E^{+}}
\providecommand{\sGU}{\mathrm{GU}}
\providecommand{\sKN}{K(\mathfrak N)}
\providecommand{\Fm}{\mathcal F}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\tM}{\mathcal M}
\providecommand{\tH}{\mathcal H}
\newcommand{\snGf}{G_f}
\newcommand{\snKst}{K^{\rm st}}
\newcommand{\snSph}{\mathrm{Sph}}
\newcommand{\snD}{\mathfrak D}
\newcommand{\snFz}{F_0}
\newcommand{\snN}{\mathrm N}
\newcommand{\snrho}{\varrho}

\section{Assembling the seed Galois representation}\label{p8:sd9:sec}

This section completes the seed case, using the notation of \cref{p8:seed:sec,p8:sd2:sec,p8:sd5:sec,p8:sd4:sec,p8:sd6:sec,p8:sd7:sec,p8:sd8:thm:trace} and of \cref{p8:mod:sec}. The seed theorem (\cref{p8:sd9:thm:seed}), with exact local clauses also at the place $v$ of the free jumps, and semisimplicity; and the theorem for one embedding (\cref{p8:sd9:thm:embed}), which is Input~J of \cref{p8:sd6:sec}. The section also proves: the choice of the data (CM type, PEL datum, auxiliary place $w_1$, level), with all place conditions proved (\cref{p8:sd9:lem:places}); neatness of the level (\cref{p8:sd9:lem:neat}); the principal level (\cref{p8:sd9:lem:level}); the passage from a form on the unitary group to a definite form with a central character (\cref{p8:sd9:prop:ext,p8:sd9:prop:central}); the Hecke elements $\tau_{w,j}$ (inputs (H1), (H3) of blocks \cref{p8:sd2:sec}, \cref{p8:sd5:sec}; \cref{p8:sd9:lem:tau}); and, for \cref{p8:sc:thm:split}, the existence of cuspidal types (\cref{p8:sd9:prop:cusp}). The assembly uses the seed-count, coefficient, eigenquotient, twist, joining, test-function, and definite-trace results in \cref{p8:seed:sec,p8:sd2:sec,p8:sd5:sec,p8:sd4:sec,p8:sd6:sec,p8:sd7:sec,p8:sd8:thm:trace}, together with the model of \cref{p8:mod:sec}. Its local construction uses one model per safe place off $\ell_1$, with $\ell_1>[E:\Q]+1$; the final statement retains the seed theorem's quantifiers (\cref{p8:sd9:rem:narrow}).

\phantomsection\label{p8:sd9:sec:intro}
The preceding sections prove, each under named hypotheses, the steps of the seed case: the definite and marked counts agree (\cref{p8:seed:sec}), the Hecke eigenvalues of a test
eigenform occur in the weights $z+\mu$ (\cref{p8:sd2:sec}, with the local-term count \cref{p8:sd2:thm:count}, the definite trace formula \cref{p8:sd8:thm:trace} and the test function \cref{p8:sd7:sec}), occurrence produces a
Galois representation with these jumps at one embedding (\cref{p8:sd5:sec}, through the geometry of \cref{p8:mod:sec}), a twist removes the shift $\mu$ (\cref{p8:sd4:sec}), and the representations for
all embeddings are joined and cut down to rank $a$ (\cref{p8:sd6:sec}). This section makes the choices that put all these hypotheses in force at once, proves the few
statements that no block owns (the level, its neatness, the passage from a form on the unitary group to a definite form, the Hecke elements), and composes
the blocks. Most of the text is bookkeeping of places; it follows the formal proof's order of choices: the coefficient prime $\ell$, the place $v$ of the free jumps, the place
$w_0$ of the cuspidal type and the requested place $w'$ are inputs; then the CM type and the PEL datum (with an integer $N$) are chosen; only then the auxiliary place
$w_1$, of prime norm $\ell_1$, among all but finitely many candidates; then the level $\mathfrak N$.

\subsection{Setting and the two theorems}\label{p8:sd9:sec:setting}
\emph{Fields.} $E$ is a CM field containing a primitive $5040$-th root of unity, with maximal totally real subfield $\Ep$ and complex conjugation $x\mapsto\bar x$; $[\Ep:\Q]\ge576$, so
$E$ has at least two infinite places. $K_0=\Q(\sqrt{-d_0})\subseteq E$ with $d_0\equiv3\bmod4$, $i\colon K_0\to E$ the inclusion, $\beta_K=(1+\sqrt{-d_0})/2$. For a finite place $x$ of
$E$, $u(x)$ is the place of $K_0$ below it, $q_x$ its norm, and $p_x$ the prime below it. A place $u$ of $K_0$ is \emph{SPD} (split and prime to the discriminant) if some
$b\in\Z$ has $\beta_K-b\in u$ with $\beta_K-b$ and its conjugate coprime in $\cO_{K_0}$; this is condition (i) of \cref{p8:mod:def:safe}, and a place $x$ of $E$ is
\emph{safe} for $\mathfrak N$ as defined there. $\Phi$ is a CM type of $E$ (the one in which weights are given; Part~III); $\ell$ is a prime and $\iota\colon\C\to\Qlbar$ a field
isomorphism; $\Qbar\subset\C$, $G_E=\Gal(\Qbar/E)$, Frobenius data, $\Fm$ and local data are those of \S\ref{p8:subsec:data}. Two letters $\iota$ occur: $\iota$ alone is the
isomorphism $\C\to\Qlbar$; $\iota_w$ with a subscript is the split embedding below.

\emph{Groups.} $\Af$ is the ring of finite adeles of $E$, $\Ohat$ its maximal compact subring, $X^*=\bar X^{\mathsf T}$. $\Gamma=\GL_a(E)$; $\snGf=\{u\in\GL_a(\Af):u^*u=1\}$ is the finite
adelic unitary group of Part~III ($\mathrm U(1_a)(\mathbb A_{f,\Ep})$, as $E\otimes_{\Ep}\mathbb A_{f,\Ep}=\Af$), $\Gamma_U=\Gamma\cap\snGf$ its rational points (Part~III's $\Gamma$), and
$\snKst=\snGf\cap\GL_a(\Ohat)$ (Part~III's $K_0$). For $h\in\snGf$, $h^{-1}=h^*$, so $\bar h=h^{-\mathsf T}$ (entrywise complex conjugation). $\sGU$,
$\sGU^+$, $K=\sKN$, frames and signed frames are those of \cref{p8:seed:sec} (\cref{p8:seed:def:frames}), $\tM(\mathfrak N,\xi)$ and $\tH(\mathfrak N)$ those of \cref{p8:sd2:sec} (\S\ref{p8:sd2:sec:vanish}).
For a split finite place $w$ ($\bar w\ne w$): $o_w\colon\GL_a(E_w)\to\snGf$ is the embedding of \eqref{p8:eq:split} (component $m$ at $w$, $c^{-1}(m^{-\mathsf T})$ at $\bar w$,
$1$ elsewhere), and $\iota_w(m)=\overline{o_w(m)}$, which has component $m^{-\mathsf T}$ at $w$ and $\bar m$ at $\bar w$: this is \cref{p8:seed:sec}'s split embedding (\S\ref{p8:seed:sec:setting});
$\delta_w(t)=(t_w)^{-\mathsf T}$; $K_w=\GL_a(\cO_w)$, $\varpi_w$ a fixed uniformiser, $D_j=\mathrm{diag}(\varpi_w1_j,1_{a-j})$ ($0\le j\le a$). For $h\in\snGf$ and a function $F$ on
$\snGf$ (or on $\GL_a(\Af)$) we write $(\snrho(h)F)(g)=F(gh)$.

\emph{Forms and Hecke polynomials.} A weight $\kappa$ and its jumps $J_\sigma(\kappa)$ are those of \cref{p8:sd2:sec} (\cref{p8:sd2:def:weight}), equal to those of
\cref{p8:thm:main}(ii)(b) with $n=a$; $J(\kappa)=(J_\sigma(\kappa))_\sigma$, and $J(\kappa)^{[\tau]}$ is $J_\tau(\kappa)$ at $\tau$ and empty elsewhere. A \emph{form of weight $\kappa$} is
an algebraic form of Part~III, Definition~\xlab{p3:def:algform}, on $I_a$: $f\colon\snGf\to W_\kappa$ with $f(\gamma gk)=\rho^{\rm III}_\kappa(\gamma)f(g)$ for $\gamma\in\Gamma_U$
and $k$ in some open subgroup of $\snGf$, where $\rho^{\rm III}_\kappa(\gamma)$ acts through $\overline{\Phi_v(\gamma)}$ at each $v$ (\cref{p8:sd2:sec}, \S\ref{p8:sd2:sec:xi}). For a split $w$ and
$0\le j\le a$, $T_{w,j}f=\sum_{mK_w\subseteq K_wD_jK_w}\snrho(o_w(m))f$ is Part~III's operator (\xlab{p3:def:heckeM}; s0, \S\ref{p8:subsec:data}), defined when $f$ is
\emph{spherical at $w$}, i.e.\ $\snrho(o_w(k))f=f$ for $k\in K_w$; $T_{w,j}=0$ for $j>a$. The local clauses $\snSph_\supseteq$, $\snSph_=$ and free integers are those of \cref{p8:sd6:sec}
(\cref{p8:sd6:def:sph}, \S\ref{p8:sd6:sec:setting}).

\begin{definition}[Seed data]\label{p8:sd9:def:data}
\emph{Seed data} consist of $E,K_0,\Phi,\ell,\iota$ as above and:
\begin{enumerate}[label=\textup{(Sd\arabic*)}]
\item an odd $a\ge1$, a weight $\kappa$ and a form $f$ of weight $\kappa$ on $I_a$;
\item a finite set $S$ of finite places of $E$ and complex polynomials $P=(P_w)_w$ such that $f$ is \emph{spherical off $S$ with Hecke polynomials $P$}: $f\ne0$;
$\snrho(k)f=f$ for every $k\in\snKst$ with $k_x=1$ for all $x\in S$; and for every finite $w$ with $\bar w\neq w$, $w\notin S$, $\bar w\notin S$, $f$ is spherical at $w$ and
there are $t(w,j)\in\C$ \textup{(}$j\in\N$\textup{)} with $T_{w,j}f=t(w,j)f$ and $P_w=\sum_{j=0}^a(-1)^jq_w^{j(j-1)/2}t(w,j)X^{a-j}$;
\item a place $w_0\in S$ with $u(w_0)$ SPD, and a homomorphism $\chi\colon J_{w_0}\to\C^\times$, $J_{w_0}=1+\varpi_{w_0}M_a(\cO_{w_0})$, such that $(J_{w_0},\chi)$ is cuspidal
\textup{(}\cref{p8:seed:def:type}\textup{)} and $\snrho(o_{w_0}(j))f=\chi(j)f$ for $j\in J_{w_0}$;
\item a finite place $v$ with $v\notin S$, $\bar v\notin S$, $u(v)=u(w_0)$, and a field embedding $e\colon\Qbar\to\Qlbar$ inducing $v$ on $E$, i.e.\ $v=\{x\in\cO_E:|e(x)|<1\}$;
\item a finite place $w'$ with $u(w')$ SPD and such that $u(w')=u(w_0)$ if $\ell\in w'$.
\end{enumerate}
\emph{Free seed data} are seed data with
\begin{enumerate}[label=\textup{(Sd\arabic*)},resume]
\item free integers $e_1,\dots,e_a$ with $e_i\in J_{\sigma_e}(\kappa)$ for all $i$, where $\sigma_e=\iota^{-1}\circ e|_E$.
\end{enumerate}
We put $\snFz=\{v\}\cup\{w':w'\notin S,\ \bar w'\notin S\}$ (so $\snFz=\{v\}$ if $w'$ or $\bar w'$ lies in $S$).
\end{definition}
In (Sd2) the condition at $w$ is the formal proof's condition for \emph{all} $j\in\N$; since $T_{w,j}=0$ for $j>a$ and $T_{w,0}=1$, $f\ne0$ forces $t(w,j)=0$ for $j>a$ and $t(w,0)=1$.
In (Sd6) the $e_i$ are distinct (free integers are), and $J_{\sigma_e}(\kappa)$ has $a$ distinct members (\cref{p8:sd6:lem:distinct}); so (Sd6) says that $J_{\sigma_e}(\kappa)$ is free, in
some (equivalently every) enumeration.

\begin{theorem}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace One embedding; Input~J of \cref{p8:sd6:sec}]\label{p8:sd9:thm:embed}
Let seed data \textup{(Sd1)--(Sd5)} be given and let $\tau_0\colon E\to\C$ be an embedding. Then there are a continuous representation $\rho$ of $G_E$ on a finite-dimensional
$\Qlbar$-space and a set $\mathcal X\in\Fm$ of Frobenius data such that $\snSph_\supseteq(\rho,w;J(\kappa)^{[\tau_0]},\iota P_w)$ holds for $w=w_d$, $d\in\mathcal X$, and for every
$w\in\snFz$.
\end{theorem}

\begin{theorem}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace The seed theorem]\label{p8:sd9:thm:seed}
Let free seed data \textup{(Sd1)--(Sd6)} be given. Then there is a continuous $r\colon G_E\to\GL_a(\Qlbar)$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item the set of Frobenius data $d$ with $\det(X-r(\varphi_d))=\iota P_{w_d}$ lies in $\Fm$;
\item if $w'\notin S$ and $\bar w'\notin S$, then $\snSph_=(r,w';J(\kappa),\iota P_{w'})$;
\end{enumerate}
and moreover
\begin{enumerate}[label=\textup{(\alph*)},resume]
\item $\snSph_=(r,v;J(\kappa),\iota P_v)$;
\item $r$ is the direct sum of pairwise non-isomorphic irreducible representations, and it is attached to $P$ \textup{(}\cref{p8:def:attached}\textup{)}.
\end{enumerate}
\end{theorem}
(a), (b) are the formal proof's conclusions with the formal proof's quantifiers, ``along the filter'' read as membership in $\Fm$ (a reformulation, as in \cref{p8:sd6:sec}); (c), (d) are additional.
In (b), $\snSph_=$ says: $r$ is unramified, resp.\ crystalline, above $w'$; at every local datum $(e',j')$ above $w'$ and every $g\in G_{\Ql}$ its jumps, with multiplicity, are
the multiset $J_{\sigma_{e',g}}(\kappa)$; and $\iota P_{w'}$ kills its geometric Frobenius elements (in the sense of \cref{p8:thm:main}(ii)(c)).

\subsection{Arithmetic of the field}\label{p8:sd9:sec:arith}
\begin{lemma}[\NumberTag{ALG}\enspace $E/\Ep$ is unramified]\label{p8:sd9:lem:unram}
\textup{(a)} No finite place of $E$ is ramified over $\Ep$, and $\snD_{E/\Q}=\snD_{\Ep/\Q}\cO_E$ \textup{(}$\snD$ the different\textup{)}.
\textup{(b)} A finite place $x$ of $E$ of prime norm is split over $\Ep$: $\bar x\neq x$.
\end{lemma}
\begin{proof}
(a) Let $\gamma,\zeta\in E$ be roots of unity of orders $4$ and $3$ ($12\mid5040$). As $\bar\gamma=\gamma^{-1}=-\gamma\neq\gamma$ and $\bar\zeta=\zeta^{-1}\neq\zeta$, neither lies in $\Ep$, so
both generate $E$ over $\Ep$, with minimal polynomials $X^2+1$ ($\gamma+\bar\gamma=0$, $\gamma\bar\gamma=1$) and $X^2+X+1$. Their differents are $2\gamma$ and $2\zeta+1$, and
$(2\zeta+1)^2=-3$. By \cite[Ch.~III, (2.5) Thm., p.~198]{Neukirch1999} the different $\snD_{E/\Ep}$ is generated by the differents of the elements of $\cO_E$, so it contains
$2\gamma\cO_E+(2\zeta+1)\cO_E$; a prime ideal containing both contains $2$ ($\gamma$ is a unit) and $3$, hence $1$. So $\snD_{E/\Ep}=\cO_E$; by (2.6) of loc.\ cit.\ (p.~199) no prime is
ramified, and by (2.2)(i) (p.~195) $\snD_{E/\Q}=\snD_{E/\Ep}\snD_{\Ep/\Q}$.
(b) If $\bar x=x$, then $x$ is the only place above $x^+=x\cap\Ep$, so $e(x/x^+)f(x/x^+)=2$ \cite[Ch.~I, (8.2) Prop., p.~46]{Neukirch1999}; $f(x/x^+)$ divides $f(x/\Q)=1$, so $e(x/x^+)=2$,
against (a).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace SPD places]\label{p8:sd9:lem:spd}
\textup{(a)} If $x$ is a finite place of $E$ of prime norm $p$ with $p\nmid d_0$, then $u(x)$ is SPD.
\textup{(b)} If $u$ is SPD, above the prime $p$, then $\bar u\neq u$ and $u,\bar u$ are the only places of $K_0$ above $p$; in particular a place of $E$ is above $p$ if and only if it
lies above $u$ or $\bar u$.
\end{lemma}
\begin{proof}
(a) $\cO_E/x=\mathbb F_p$ and $d_0\not\equiv0$, so $\beta_K\equiv cd_0\bmod x$ for some $c\in\Z$. Then $y=\beta_K-cd_0\in x\cap\cO_{K_0}=u(x)$. With $s=2\beta_K-1$, $s^2=-d_0$, we have
$y+\bar y=1-2cd_0$ and $(y-\bar y)^2=s^2=-d_0$; so the ideal $(y,\bar y)$ of $\cO_{K_0}$ contains the coprime integers $1-2cd_0$ and $d_0$, hence $1$.
(b) If $\bar u=u$ then $y,\bar y\in u$ for the element $y$ of the definition, against coprimality. $p\cO_{K_0}$ has at most two prime factors, and $u\ne\bar u$ are two.
\end{proof}
Here $d_0$ need not be squarefree, and the conclusions of \cref{p8:mod:lem:safe} hold for every SPD $u$: $\bar u\neq u$ and $\cO_{K_0}/u=\mathbb F_p$ by (b) ($p$ splits in $K_0$),
and $p\nmid d_0$, since otherwise $(y-\bar y)^2=-d_0\in u$ would give $y-\bar y\in u$, hence $\bar y\in u$, against the coprimality of $y$ and $\bar y$.

\begin{lemma}[\NumberTag{ALG}\enspace The CM type of the Shimura datum]\label{p8:sd9:lem:cm}
For every embedding $\tau_0\colon E\to\C$ there is a CM type $\Psi=(\Psi_v)_v$ with base place $v_0$ \textup{(}the place of $\tau_0$\textup{)} such that $\Psi_{v_0}=\tau_0$ and
$\Psi_v|_{K_0}\neq\tau_0|_{K_0}$ for every $v\neq v_0$. Equivalently, $\Psi_v|_{K_0}=c\circ\tau_0|_{K_0}$ for $v\ne v_0$: this is \eqref{p8:mod:eq:CM}.
\end{lemma}
\begin{proof}
For $v\neq v_0$ the two embeddings over $v$ are $\sigma$ and $c\circ\sigma$; their restrictions to the imaginary quadratic $K_0$ are the two distinct embeddings of $K_0$. Take for
$\Psi_v$ the one whose restriction is not $\tau_0|_{K_0}$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace The PEL datum]\label{p8:sd9:lem:pel}
Let $\Psi$ be a CM type and $\Pi$ a finite set of primes. There is $\xi_0\in E$ with $\bar\xi_0=-\xi_0$, $\mathrm{Im}\,\Psi_v(\xi_0)>0$ for every $v$, such that for $L=\cO_E^a$ and
$\psi(x,y)=\mathrm{Tr}_{E/\Q}(\xi_0\,y^*x)$: $\psi(L,L)\subseteq\Z$, and $T=L^\#/L$ \textup{(}$L^\#$ the $\psi$-dual lattice\textup{)} is finite of order prime to every $p\in\Pi$.
\end{lemma}
\begin{proof}
Let $\snD=\snD_{\Ep/\Q}$ and $\mathfrak b=\snD^{-1}=\{a\in\Ep:\mathrm{Tr}_{\Ep/\Q}(a\cO_{\Ep})\subseteq\Z\}$ \cite[Ch.~III, (2.1) Def., p.~195]{Neukirch1999}; $\cO_{\Ep}\subseteq\mathfrak b$.
Let $\mathfrak p_1,\dots,\mathfrak p_s$ be the primes of $\Ep$ above $\Pi$. For each $k$ choose $b_k\in\mathfrak b\smallsetminus\mathfrak b\mathfrak p_k$, and by the Chinese remainder theorem
\cite[Ch.~I, (3.6), p.~21]{Neukirch1999} $\epsilon_k\in\cO_{\Ep}$ with $\epsilon_k\equiv1\bmod\mathfrak p_k$, $\epsilon_k\equiv0\bmod\mathfrak p_{k'}$ ($k'\ne k$). Then $a_1=\sum_k\epsilon_kb_k\in\mathfrak b$
has $v_{\mathfrak p_k}(a_1)=v_{\mathfrak p_k}(\mathfrak b)$ for every $k$. Let $\gamma\in E$ have order $4$; at each infinite place $v$, $\Psi_v(\gamma)=\pm\sqrt{-1}$, and let $\epsilon_v=\pm1$
accordingly. $\cO_{\Ep}$ is a complete lattice in $\Ep\otimes\R=\R^{[\Ep:\Q]}$ \cite[Ch.~I, (5.2) Prop., p.~31]{Neukirch1999}, so there is $C>0$ such that every point of
$\R^{[\Ep:\Q]}$ lies within distance $C$ (in every coordinate) of a lattice point. With $M=\prod_{p\in\Pi}p$ choose $b\in\cO_{\Ep}$ with $|Mb_v-t\epsilon_v|\le MC$ for all real places $v$ of $\Ep$,
where $t>MC+\max_v|a_{1,v}|$; then $a=a_1+Mb$ has $\mathrm{sign}(a_v)=\epsilon_v$, $a\in\mathfrak b$, and $v_{\mathfrak p_k}(a)=v_{\mathfrak p_k}(a_1)$ since
$v_{\mathfrak p_k}(Mb)\ge1>v_{\mathfrak p_k}(\mathfrak b)$. Put $\xi_0=\gamma a$. Then $\bar\xi_0=-\gamma a=-\xi_0$, and $\Psi_v(\xi_0)=\epsilon_va_v\sqrt{-1}$ has positive imaginary part.
By \cref{p8:sd9:lem:unram}(a), $\snD_{E/\Q}^{-1}=\mathfrak b\cO_E\ni\xi_0$, so $\mathrm{Tr}_{E/\Q}(\xi_0\cO_E)\subseteq\Z$ and $\psi(L,L)\subseteq\Z$ ($y^*x\in\cO_E$).
\emph{The dual lattice.} As $y^*x=\sum_i\bar y_ix_i$ with the $\bar y_i$ ranging over $\cO_E$ independently, $x\in L^\#$ if and only if $\xi_0x_i\in\snD_{E/\Q}^{-1}$ for all $i$, i.e.\
$x_i\in\mathfrak c^{-1}$ with $\mathfrak c=\xi_0\snD_{E/\Q}=a\snD\cO_E$, an integral ideal. So $T\cong(\mathfrak c^{-1}/\cO_E)^a$, finite (it is killed by any non-zero integer in $\mathfrak c$).
For $p\in\Pi$ and $P\mid p$ a prime of $E$ above $\mathfrak p_k$: $v_P(\mathfrak c)=e(P/\mathfrak p_k)(v_{\mathfrak p_k}(a)+v_{\mathfrak p_k}(\snD))=0$. If $T$ had an element of order $p$, there would be
$z\in\mathfrak c^{-1}\smallsetminus\cO_E$ with $pz\in\cO_E$; but $z$ is integral at the primes above $p$ (where $\mathfrak c$ is trivial) and at the others ($p$ is a unit there), so $z\in\cO_E$.
\end{proof}
(\S\ref{p8:mod:ss:group}) fixes such an element, there called $\xi$, and assumes $\psi(L,L)\subseteq\Z$ and $|T|$ prime to every safe place; to avoid a clash with \cref{p8:sd2:sec}'s $\xi$
we write $\xi_0$.

\subsection{Levels}\label{p8:sd9:sec:levels}
\begin{lemma}[\CombinatoricsTag{COMB}\,\NumberTag{ALG}\enspace Principal levels]\label{p8:sd9:lem:level}
Let $H\subseteq\snGf$ be an open subgroup, $S'$ and $B$ finite sets of finite places such that every $k\in\snKst$ with $k_x=1$ for all $x\in S'$ lies in $H$, and for every $x\in S'$
either $x\in B$ or $\bar x\in B$. Let $0\ne N\in\cO_E$. Then there is $\mathfrak N\in\cO_E$ with $N\mid\mathfrak N$, such that for every finite place $x$: $\mathfrak N\in x$ if and only if
$N\in x$ or $x\in B$; and every $h\in\snGf$ with $\bar h\in\sKN$ lies in $H$.
\end{lemma}
\begin{proof}
\emph{Components.} For $g\in\snGf$, the component at $\bar x$ of $g^*g=1$ reads $\overline{g_x}^{\mathsf T}g_{\bar x}=1$ (conjugation maps $E_x$ onto $E_{\bar x}$); so $g_x=1$ if and only if
$g_{\bar x}=1$. Hence every $k\in\snKst$ with $k_x=1$ for $x\in B$ has $k_x=1$ for $x\in S'$, and lies in $H$.
\emph{Compactness.} $\snKst$ is compact (closed in $\GL_a(\Ohat)$) and $H$ is open, so $C=\snKst\smallsetminus H$ is compact, and so is its image $C_B$ under the continuous map
$g\mapsto(g_x)_{x\in B}$; by the first step, $1\notin C_B$. The subgroups $U_k=\prod_{x\in B}(1+\varpi_x^kM_a(\cO_x))$ form a basis of neighbourhoods of $1$; if each met $C_B$, a
cluster point of chosen points $c_k\in U_k\cap C_B$ would lie in the closed set $C_B$ and equal $1$. So some $U_k$ ($k\ge1$) misses $C_B$: \emph{every $g\in\snKst$ with $g_x\in1+\varpi_x^k
M_a(\cO_x)$ for $x\in B$ lies in $H$.}
\emph{The level.} With $h_E$ the class number of $E$ \cite[Ch.~I, (6.3) Thm., p.~36]{Neukirch1999}, $(\prod_{x\in B}x^k)^{h_E}=y\cO_E$ for some $y$; $y\in x$ if and only if $x\in B$. Put
$\mathfrak N=Ny$. Then $N\mid\mathfrak N$, and $\mathfrak N\in x$ if and only if $N\in x$ or $x\in B$.
\emph{The inclusion.} Let $h\in\snGf$ with $\bar h\in\sKN$, i.e.\ $\bar h\in\GL_a(\Ohat)$ and $\bar h\equiv1\bmod\mathfrak N\Ohat$. Then $h^{-1}=h^*=\bar h^{\mathsf T}$ lies in
$\GL_a(\Ohat)$, so $h^{-1}\in\snKst$, and $h^{-1}\equiv1\bmod\mathfrak N\Ohat$; at $x\in B$, $v_x(\mathfrak N)\ge kh_E\ge k$. So $h^{-1}\in H$, and $h\in H$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Neatness]\label{p8:sd9:lem:neat}
Let $\Psi$ be a CM type with base place $v_0$, and let $0\ne\mathfrak N\in\cO_E$ lie in a finite place $w_1$ with $q_{w_1}>(2a)^{[E:\Q]}$. Then $\mathfrak N$ is neat in the sense of \cref{p8:seed:sec}
\textup{(}\cref{p8:seed:def:neat}, formed with $\Psi$\textup{)}.
\end{lemma}
\begin{proof}
Let $x$ be a signed frame for $J$ with form $\beta$, and $y\in\Gamma$ with $x^{-1}yx\in K$ and $\Psi_{v_0}(y)J=J\Psi_{v_0}(y)$. $h=x^{-1}y^{-1}x\in K$ is a frame for $1\cdot1$ (\cref{p8:sd8:lem:stable}(b)),
so by \cref{p8:seed:lem:sim} (with $c=1$) $y^*\beta y=\beta$ and every root $r$ of $\Psi_w(\sch y)$, at every infinite place $w$, has $|r|=1$. Put $t=\tr y-a\in\cO_E$. The diagonal entries of
$x^{-1}yx-1$ lie in $\mathfrak N\Ohat$, so $t=\tr(x^{-1}yx-1)\in\mathfrak N\Ohat\cap E=\mathfrak N\cO_E\subseteq w_1$. For each embedding $\sigma$ (one of $\Psi_w$, $c\Psi_w$), $|\sigma(t)|\le\sum_k|r_k-1|\le2a$, so
$|N_{E/\Q}(t)|\le(2a)^{[E:\Q]}<q_{w_1}$. If $t\ne0$, $w_1\mid t\cO_E$ and $q_{w_1}$ divides $|N_{E/\Q}(t)|$ \cite[Ch.~I, (6.1) and p.~35]{Neukirch1999}: impossible. So $\tr y=a$. Choose an infinite place
$w\neq v_0$; $B=\Psi_w(\beta)$ is positive definite and $Y=\Psi_w(y)$ satisfies $Y^*BY=B$, so $Y$ is unitary for the inner product $u^*Bu'$, hence diagonalisable with eigenvalues of
modulus $1$. Their sum is $\Psi_w(\tr y)=a$, so all are $1$ (each has real part $\le1$), $Y=1$, and $y=1$.
\end{proof}
\cref{p8:mod:lem:neat} gives \cref{p8:seed:sec}'s rational rigidity directly; the preceding lemma also proves that rigidity independently.

\subsection{The choice of the data}\label{p8:sd9:sec:choice}
Fix seed data (Sd1)--(Sd5) and an embedding $\tau_0\colon E\to\C$. Put $u_0=u(w_0)=u(v)$, $u'=u(w')$, $p_0=p_{w_0}$, $p'=p_{w'}$, and $s_0=\iota^{-1}\circ e\circ i\colon K_0\to\C$; thus $\iota\circ s_0=e|_{K_0}$
induces $u_0$, and $\ell\in v$, so $\ell\in u_0$. The choices are made in the formal proof's order.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item \emph{Coefficient system.} $m\ge\max_{\sigma,j}|k_{\sigma,j}|$, $\xi=\xi_{\kappa,m}$ (\cref{p8:sd2:def:xi}, formed with $s_0$), $\mu=m\,a\,r_\infty$, $A(s_0)=\mu$, $A(\bar s_0)=\mu-B$, the $q_\sigma$, and
$\nu=1+\sum_\sigma\deg q_\sigma$, all as in \cref{p8:sd2:thm:coeff}.
\item \emph{CM type and PEL datum.} $\Psi$ as in \cref{p8:sd9:lem:cm} for $\tau_0$; $\xi_0$ as in \cref{p8:sd9:lem:pel} for $\Psi$ and $\Pi=\{p_0,p'\}$; $N=|L^\#/L|$. So $N\notin w_0$, $N\notin w'$.
\item \emph{The auxiliary place.} $w_1$ is a finite place of prime norm $\ell_1=q_{w_1}$ such that
\textup{(W1)} $w_1\notin S$, $\bar w_1\notin S$, $\ell_1\nmid d_0$;
\textup{(W2)} $u_1:=u(w_1)$ and $\bar u_1$ are not of the form $u(x)$, $x\in S\cup\{w'\}$;
\textup{(W3)} $\ell_1\nmid N$;
\textup{(W4)} $\ell_1>(2a)^{[E:\Q]}$;
\textup{(W5)} $\ell_1>[E:\Q]+1$.
((W5) follows from (W4), as $(2a)^{[E:\Q]}\ge2^{[E:\Q]}>[E:\Q]+1$; it is listed to match \cref{p8:mod:rem:neat}.)
All but finitely many places of prime norm satisfy (W1)--(W5), and there are infinitely many places of prime norm (\cref{p8:lem:cheb}: a Frobenius datum exists outside any finite set of
places); so $w_1$ exists. By \cref{p8:sd9:lem:unram}(b) and \cref{p8:sd9:lem:spd}(a), $w_1$ is split and $u_1$ is SPD.
\item \emph{The level.} $B=\{w_1\}\cup\{x\in S\cup\bar S:\ \overline{u(x)}\notin\{u_0,u'\}\}$ (with $\bar S=\{\bar x:x\in S\}$), $H=\{g\in\snGf:\snrho(g)f=f\}$, and $\mathfrak N$ as in \cref{p8:sd9:lem:level} for $H$, $S'=S\cup\{w_1\}$, $B$
and $N$; the hypotheses of that lemma are checked in \cref{p8:sd9:lem:places}(b).
\end{enumerate}
$H$ is a subgroup, open because it contains the open subgroup of (Sd1); an element $k\in\snKst$ with $k_x=1$ for $x\in S\cup\{w_1\}$ lies in $H$ by (Sd2).
\emph{Where the formal proof differs.} the formal proof's (W4) is ``$\mathfrak N\in w_1$ implies $\mathfrak N$ neat'' for all but finitely many $w_1$ (whose proof gives it for every $w_1$ with $q_{w_1}>(2a)^{[E:\Q]}$, finitely many places failing this by Northcott); (W5)
is \TheDocumentPossessive{} addition (\cref{p8:mod:rem:neat}); the formal proof's $H$ also asks $g_{w_0}\equiv1\bmod\varpi_{w_0}$ and $g_{w_1}$ pro-$p$ Iwahori, which is not needed here
(\cref{p8:sd9:cor:test}).

\begin{lemma}[\NumberTag{ALG}\enspace Places]\label{p8:sd9:lem:places}
\textup{(a)} $u_0\neq\bar u_0$, $u'\neq\bar u'$, $u'\neq\bar u_0$; so $\{u_0,u'\}\cap\{\bar u_0,\bar u'\}=\emptyset$.
\textup{(b)} For every $x\in S\cup\{w_1\}$, $x\in B$ or $\bar x\in B$.
\textup{(c)} $\mathfrak N\in w_0$, $\mathfrak N\in w_1$, $\mathfrak N\notin\bar w_0$, $\mathfrak N\notin\bar w_1$, $w_0\neq w_1$; $w_0$ and $w_1$ are split.
\textup{(d)} $v$ is safe; if $w'\notin S$ and $\bar w'\notin S$, $w'$ is safe. So every place of $\snFz$ is safe.
\textup{(e)} If $x$ is safe, then $x\notin S$, $\bar x\notin S$, and $x$ is split.
\textup{(f)} If $u(x)$ is SPD, $u(x)$ and $\overline{u(x)}$ are not of the form $u(y)$, $y\in S\cup\{w_1\}$, and $p_x\nmid N$, then $x$ is safe.
\textup{(g)} The places of $K_0$ above $\ell_1$ are $u_1,\bar u_1$. No place of $\snFz$, and no place $x$ as in \textup{(f)}, lies above $\ell_1$.
\textup{(h)} $|L^\#/L|=N$ is prime to every safe place; $\mathfrak N$ is neat \textup{(}for $\Psi$\textup{)}; and \textup{(Neat$_w$)} of \cref{p8:mod:thm:I1} holds at every safe $w$ not above $\ell_1$.
\end{lemma}
\begin{proof}
Recall that for a place $x$ of $E$ and a rational integer $n$, $n\in x$ if and only if $p_x\mid n$; and $\mathfrak N\in x$ iff $N\in x$ or $x\in B$.
(a) $u_0$, $u'$ are SPD, so $u_0\neq\bar u_0$, $u'\ne\bar u'$ (\cref{p8:sd9:lem:spd}(b)). If $u'=\bar u_0$, then $\ell\in\bar u_0=u'$ (as $\ell\in u_0$ and $\ell$ is rational), so $\ell\in w'$, and
(Sd5) gives $u'=u_0$, whence $u_0=\bar u_0$: impossible. The last claim follows by conjugation.
(b) $w_1\in B$. Let $x\in S$. If $\overline{u(x)}\notin\{u_0,u'\}$, then $x\in B$. Otherwise $u(x)\in\{\bar u_0,\bar u'\}$, so $u(x)\notin\{u_0,u'\}$ by (a); as $\bar x\in\bar S$ and
$\overline{u(\bar x)}=u(x)$, $\bar x\in B$.
(c) $w_0\in S$ and $\overline{u_0}=\bar u_0\notin\{u_0,u'\}$ by (a), so $w_0\in B$ and $\mathfrak N\in w_0$. $w_1\in B$. $w_0$ is split as $u_0\neq\bar u_0$; $w_1$ is split by (C3).
$N\notin\bar w_0$ ($p_0\nmid N$); $\bar w_0\neq w_1$ since $u(\bar w_0)=\bar u_0\ne u_1$ by (W2) ($\bar u_1\neq u_0$); and $\bar w_0\in S\cup\bar S$ has $\overline{u(\bar w_0)}=u_0$, so
$\bar w_0\notin B$; hence $\mathfrak N\notin\bar w_0$. $N\notin\bar w_1$ by (W3); $\bar w_1\neq w_1$; $\bar w_1\notin S\cup\bar S$ by (W1); so $\mathfrak N\notin\bar w_1$. $w_0\neq w_1$ by (W1).
(d) \emph{$v$.} $u(v)=u_0$ is SPD. $N\notin v$ ($p_0\nmid N$); $v\neq w_1$ ($u_0\ne u_1$ by (W2)); $v\notin S\cup\bar S$ by (Sd4); so $\mathfrak N\notin v$. Let $y$ be above $\bar u_0$: $N\notin y$;
$y\ne w_1$ ($u_1\ne\bar u_0$ by (W2)); if $y\in S\cup\bar S$ then $\overline{u(y)}=u_0$, so $y\notin B$; hence $\mathfrak N\notin y$. \emph{$w'$}, if $w',\bar w'\notin S$: $u'$ is SPD; $N\notin w'$;
$w'\neq w_1$ ($u'\ne u_1$ by (W2)); $w'\notin S\cup\bar S$; so $\mathfrak N\notin w'$. For $y$ above $\bar u'$: $N\notin y$ ($p'\nmid N$); $y\ne w_1$ ($u_1\neq\bar u'$ by (W2)); if $y\in S\cup\bar S$
then $\overline{u(y)}=u'$ and $y\notin B$. So $w'$ is safe.
(e) If $x\in S$, by (b) $x\in B$ or $\bar x\in B$, so $\mathfrak N\in x$ or $\mathfrak N\in\bar x$, and $\bar x$ lies above $\overline{u(x)}$: both contradict safety. Likewise for $\bar x\in S$.
$x$ is split because $u(x)$ is SPD.
(f) $\mathfrak N\notin x$: $N\notin x$; $x\neq w_1$; $x\notin S$ and $x\notin\bar S$ (else $u(x)$ or $\overline{u(x)}$ would be some $u(y)$, $y\in S$). For $y$ above $\overline{u(x)}$: $N\notin y$; $y\neq w_1$;
$y\notin S\cup\bar S$ likewise. So $\mathfrak N\notin y$.
(g) $u_1$ is SPD, so (\cref{p8:sd9:lem:spd}(b)) $u_1,\bar u_1$ are the places above $\ell_1$. By (W2), $u_0$ and $u'$ (and so their conjugates) differ from $u_1,\bar u_1$; and in (f),
$u(x)\ne u_1$, $\overline{u(x)}\ne u_1$.
(h) $N\mid\mathfrak N$, so $N\notin x$ for a safe $x$ ($\mathfrak N\notin x$). Neatness: $\mathfrak N\in w_1$ and $q_{w_1}=\ell_1>(2a)^{[E:\Q]}$; \cref{p8:sd9:lem:neat}. (Neat$_w$) for safe $w$ above
$p\neq\ell_1$: $\mathfrak N\in w_1$, $w_1$ above $\ell_1\ne p$, and $e(w_1/\ell_1)\le[E:\Q]<\ell_1-1$ by (W5).
\end{proof}

\emph{The geometry is available.} With $(\Psi,v_0)$ for \cref{p8:mod:sec}'s $(\Phi,v_0)$, $\tau_0=\Psi_{v_0}$, rank $a$ (odd), $\nu$ Kuga--Sato factors, \cref{p8:mod:sec}'s $\xi=\xi_0$ and level $\mathfrak N$, all
hypotheses of the setting of \cref{p8:mod:sec:setting} (\S\ref{p8:mod:sec:setting}) hold: $E$, $K_0$, $d_0$ as there; \eqref{p8:mod:eq:CM} by \cref{p8:sd9:lem:cm}; $\psi(L,L)\subseteq\Z$ and $|T|$ prime to every safe
place by \cref{p8:sd9:lem:pel} and \cref{p8:sd9:lem:places}(h). So \cref{p8:mod:thm:I1} and the results built on it hold at every safe place not above $\ell_1$
(\cref{p8:mod:rem:neat}), and the standing assumptions (S1)--(S4) of \cref{p8:sd5:sec} (\S\ref{p8:sd5:sec:setting}) hold: (S2) is $\mathfrak N\in w_1$, $w_1$ split of prime norm $\ell_1>[E:\Q]+1$.

\subsection{From the form to a central eigenform}\label{p8:sd9:sec:psi}
\begin{lemma}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace Rational unitary elements]\label{p8:sd9:lem:rational}
Let $\xi$ be as in \textup{(C1)} and $y\in\Gamma$ with $y^*y=1$. Then $\bar y\in\Gamma_U$, and for every form $f$ of weight $\kappa$ and $h\in\snGf$: $f(\bar yh)=\xi(y)f(h)$.
\end{lemma}
\begin{proof}
$\bar y^*\bar y=\overline{y^*y}=1$. $f(\bar yh)=\rho^{\rm III}_\kappa(\bar y)f(h)$, and $\rho^{\rm III}_\kappa(\bar y)=\xi(y)$ by \cref{p8:sd2:lem:unitary} (\cref{p8:sd2:thm:coeff}(i)).
\end{proof}
The point is that a Part~III form is $\xi$-equivariant under left translation by $\bar y$, not by $y$. In the next proposition the form is
moved to $\GL_a(\Af)$ through $h\mapsto\bar h=h^{-\mathsf T}$, and then $\Gamma$ acts through $\xi$ itself; the Hecke operators are carried along by the identity
$\iota_w(m)=\overline{o_w(m)}$ (part (c)). This is the automorphism $\alpha$ of \cref{p8:sd8:thm:trace}'s \cref{p8:sd8:rem:norm}(4), realised as in the formal proof.

\begin{proposition}[\NumberTag{ALG}\enspace The definite form of $f$]\label{p8:sd9:prop:ext}
Let $\mathfrak N\ne0$, $\xi$ as in \textup{(C1)}, and $f$ a form of weight $\kappa$ such that $\snrho(h)f=f$ for every $h\in\snGf$ with $\bar h\in\sKN$. Define $\phi\colon\GL_a(\Af)\to W_\kappa$ by
$\phi(y\bar hk)=\xi(y)f(h)$ for $y\in\Gamma$, $h\in\snGf$, $k\in K$, and $\phi=0$ off $\Gamma\overline{\snGf}K$. Then $\phi$ is well defined, and:
\textup{(a)} $\phi(\bar h)=f(h)$ for $h\in\snGf$;
\textup{(b)} $\phi\in\tM(\mathfrak N,\xi)$;
\textup{(c)} for every split $w$ with $\mathfrak N\notin\bar w$ and every $x\in\GL_a(\Af)$ there is a $\C$-linear map $\Lambda_x$ from the functions $\snGf\to W_\kappa$ to $W_\kappa$ with
$\phi(yx\iota_w(m))=\xi(y)\Lambda_x(\snrho(o_w(m))f)$ for all $y\in\Gamma$, $m\in\GL_a(E_w)$.
\end{proposition}
\begin{proof}
\emph{Frames.} For $h\in\snGf$, $\bar h^*\bar h=\overline{h^*h}=1$, so $\bar h$ is a frame for $\beta=1$, a definite frame (\cref{p8:sd8:def:frames}). Elements of $K$ are frames for $1\cdot1$
(\cref{p8:sd8:lem:stable}(b)).
\emph{Well defined.} Let $y\bar hk=y'\bar h'k'$ and $z=y^{-1}y'$, so $z\bar h'=\bar h\kappa$ with $\kappa=kk'^{-1}\in K$. $\bar h\kappa$ is a frame for $1$ (\cref{p8:seed:lem:framecalc}(b)), so $\bar h'$
is a frame for $z^*z$ (loc.\ cit.\ (a)) and for $1$; both forms are positive definite at every infinite place, so $z^*z=1$ (\cref{p8:seed:lem:unique}). By \cref{p8:sd9:lem:rational}, $c=\bar z\in\Gamma_U$
and $f(cg)=\xi(z)f(g)$. Now $\overline{h^{-1}ch'}=\bar h^{-1}z\bar h'=\kappa\in K$, so $m=h^{-1}ch'\in\snGf$ satisfies $\snrho(m)f=f$, and $f(h)=f(hm)=f(ch')=\xi(z)f(h')$. Hence
$\xi(y)f(h)=\xi(y)\xi(z)f(h')=\xi(y')f(h')$.
(a) Take $y=1$, $k=1$. (b) $\phi(y'x)=\xi(y')\phi(x)$ and $\phi(xk)=\phi(x)$ hold on $\Gamma\overline{\snGf}K$ by definition, and off it both sides vanish (the set is stable under left
multiplication by $\Gamma$ and right multiplication by $K$). Every element $y\bar hk$ is a definite frame (\cref{p8:sd8:lem:stable}(a)), so $\phi$ vanishes off the definite frames.
(c) If $x=y_0\bar h_0k_0$, write $k_0=\iota_w(c_0)k'$ with $c_0=\delta_w(k_0)\in K_w$ and $k'\in K$ commuting with $\iota_w(\GL_a(E_w))$ (\cref{p8:sd7:lem:level}(c)). Since
$\bar h_0\iota_w(n)=\overline{h_0o_w(n)}$,
\[
yx\iota_w(m)=yy_0\,\overline{h_0\,o_w(c_0m)}\,k',\qquad \phi(yx\iota_w(m))=\xi(y)\xi(y_0)f(h_0o_w(c_0)o_w(m)),
\]
so $\Lambda_x(F)=\xi(y_0)F(h_0o_w(c_0))$ works. If $x\notin\Gamma\overline{\snGf}K$, then no $yx\iota_w(m)$ lies there: if $yx\iota_w(m)=y_1\bar h_1k_1$, the same factorisation of $k_1$
gives $x=y^{-1}y_1\overline{h_1o_w(\delta_w(k_1)m^{-1})}k'_1$. So $\Lambda_x=0$ works.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace A central eigenform]\label{p8:sd9:prop:central}
In the situation of \cref{p8:sd9:prop:ext}, let $f\ne0$ and $\mathfrak N$ neat. There are $0\ne\psi\in\tM(\mathfrak N,\xi)$ and a homomorphism $\omega\colon\mathbb A_{f,K_0}^\times\to\C^\times$ with
$\psi(x'z(x))=\omega(x)\psi(x')$ for all $x'$, $x$ \textup{(}$z(x)=\bar x^E\cdot1$ as in \S\ref{p8:sd4:sec:central}\textup{)}, and for every split $w$ with $\mathfrak N\notin\bar w$ a $\C$-linear
map $\Lambda_w$ from the functions $\snGf\to W_\kappa$ to the functions $\GL_a(\Af)\to W_\kappa$ with $\Lambda_w(f)=\psi$ and $\snrho(\iota_w(m))\psi=\Lambda_w(\snrho(o_w(m))f)$ for every
$m\in\GL_a(E_w)$.
\end{proposition}
\begin{proof}
$\phi\neq0$ by \cref{p8:sd9:prop:ext}(a). For $x\in\mathbb A_{f,K_0}^\times$, $z(x)$ is central in $\GL_a(\Af)$ and lies in $\sGU$ (proof of \cref{p8:sd4:prop:central}); so $\snrho(z(x))\phi$ is
again $\Gamma$-equivariant and $K$-invariant, and vanishes off the definite frames, as $x'z(x)$ is a definite frame only if $x'$ is (\cref{p8:sd8:lem:stable}(a), $\sGU$ a group).
Let $V$ be the span of the $\snrho(z(x))\phi$: a non-zero subspace of $\tM(\mathfrak N,\xi)$, finite-dimensional by (D1) (\cref{p8:sd8:thm:trace}(a)), stable under the commuting operators
$\snrho(z(x))$. These have a common eigenvector $\psi\in V$ (take a non-zero common invariant subspace of least dimension; on it each operator has an eigenspace, which is invariant under
the others, so each operator is scalar there); $\snrho(z(x))\psi=\omega(x)\psi$ defines a homomorphism $\omega$ ($\psi\neq0$). Write $\psi=\sum_xc_x\snrho(z(x))\phi$ (finite sum) and put
$\Lambda_w(F)(x')=\sum_xc_x\Lambda_{x'z(x)}(F)$ with the maps of \cref{p8:sd9:prop:ext}(c). Then $\psi(x'\iota_w(m))=\sum_xc_x\phi(x'z(x)\iota_w(m))=\Lambda_w(\snrho(o_w(m))f)(x')$, using
$\iota_w(m)z(x)=z(x)\iota_w(m)$ and part (c) with $y=1$; $m=1$ gives $\Lambda_w(f)=\psi$.
\end{proof}

\emph{The Hecke elements.} For a safe place $w$ and a subspace $C\subseteq k_w^a$ of dimension $r$, let $\beta_C\in M_a(\cO_w)\cap\GL_a(E_w)$ be a representative: $\beta_C\in
K_wD_rK_w$, and its reduction modulo $w$ has kernel $C$ (\cref{p8:mod:lem:heckelegs}(b)). Let $x_w=\snN(\mathrm{loc}_w(\varpi_w))\in\mathbb A_{f,K_0}^\times$ (the idelic norm of the
idele with component $\varpi_w$ at $w$ and $1$ elsewhere; \cref{p8:sd4:sec}, \cref{p8:sd4:lem:ahc}) and $c_w=z(x_w)$, a central element of $\GL_a(\Af)$. Then
\[
g_C=c_w^{-r}\,\iota_w(\beta_C^{\mathsf T}),\qquad \tau_{w,j}=\sum_{\dim C=j}[g_C]\in\C[\GL_a(\Af)]
\]
correspond to the Hecke elements in the formal proof, the elements of \cref{p8:sd2:sec}'s Input~H and of \cref{p8:mod:lem:heckelegs}; the component of $g_C$ at $w$ is
$(\beta_C^{\mathsf T})^{-\mathsf T}=\beta_C^{-1}$ ($c_w$ has component $1$ at $w$), as there.

\begin{lemma}[\NumberTag{AUT}\enspace The Hecke elements; (H1), (H3)]\label{p8:sd9:lem:tau}
Let $w$ be safe, $j\in\N$, $\pi$ a representation of $\GL_a(\Af)$ on a complex space $V$, and $\eta\in V$ fixed by $\pi(K)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $C\mapsto\beta_C^{\mathsf T}K_w$ is a bijection from the $j$-dimensional subspaces of $k_w^a$ onto $K_wD_jK_w/K_w$ \textup{(}$j\le a$\textup{)}.
\item $\pi(\iota_w(k))\eta=\eta$ for $k\in K_w$, and $\pi(\tau_{w,j})\eta=\pi(c_w)^{-j}T^\pi_{w,j}\eta$, where
\[
T^\pi_{w,j}\eta=\sum_{mK_w\subseteq K_wD_jK_w}\pi(\iota_w(m))\eta\qquad(0\text{ for }j>a).
\]
\item $\pi(\tau_{w,j})\eta$ is fixed by $\pi(K)$. Hence \textup{(H1)}: $\tau_{w,j}\in\tH(\mathfrak N)$.
\item \textup{(H3)}: for letters $s=(w,j)$, $s'=(w',j')$ \textup{(}$w,w'$ safe\textup{)}, $\pi(\tau_s)\pi(\tau_{s'})\eta=\pi(\tau_{s'})\pi(\tau_s)\eta$; in particular
$\varphi_{\tau_s\tau_{s'}}=\varphi_{\tau_{s'}\tau_s}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $mK_w\mapsto m\cO_w^a$ identifies $\GL_a(E_w)/K_w$ with the set of lattices. For $m\in K_wD_jK_w$, $\varpi\cO_w^a\subseteq m\cO_w^a\subseteq\cO_w^a$ with quotient $m\cO_w^a/\varpi\cO_w^a$ of
dimension $a-j$ (true for $D_j$, and $K_w$ preserves both bounds); conversely a lattice between $\varpi\cO_w^a$ and $\cO_w^a$ is determined by its image in $k_w^a$. $\beta_C^{\mathsf T}\in K_wD_jK_w$
(transpose), and the image of $\beta_C^{\mathsf T}\cO_w^a$ in $k_w^a$ is the image of $\bar\beta_C^{\mathsf T}$, i.e.\ $(\ker\bar\beta_C)^\perp=C^\perp$ for the standard dot product. As $C\mapsto C^\perp$ is
a bijection from $j$-dimensional onto $(a-j)$-dimensional subspaces, and every $mK_w\subseteq K_wD_jK_w$ has $m\cO_w^a/\varpi\cO_w^a$ of dimension $a-j$, (a) follows.
(b) $\mathfrak N\notin w$, so $\iota_w^{-1}(K)=K_w$ (\cref{p8:sd7:lem:level}(a); $\mathfrak N\notin\bar w$); hence the first claim, and $\pi(\iota_w(m))\eta$ depends only on $mK_w$. Every $C$ with
$\dim C=j$ contributes $\pi(c_w)^{-j}\pi(\iota_w(\beta_C^{\mathsf T}))\eta$; apply (a). For $j>a$ both sides are $0$.
(c) Let $k\in K$; write $k=\iota_w(\delta_wk)k'$ with $\delta_wk\in K_w$ and $k'\in K$ commuting with $\iota_w(\GL_a(E_w))$ (\cref{p8:sd7:lem:level}(c)); $c_w$ is central. By (b),
$\pi(k)\pi(\tau_{w,j})\eta=\pi(c_w)^{-j}\sum_m\pi(\iota_w(\delta_wk\cdot m))\eta=\pi(\tau_{w,j})\eta$, as left multiplication by $\delta_wk$ permutes $K_wD_jK_w/K_w$. With $g_C\in\sGU^+$ (\cref{p8:mod:lem:heckelegs}(a); Input~H in \cref{p8:sd2:sec:occurs}), this is the definition of $\tH(\mathfrak N)$ (\S\ref{p8:sd2:sec:vanish}).
(d) By (b), (c) and the centrality of $c_w,c_{w'}$, it suffices that $T^\pi_{w,j}T^\pi_{w',j'}\eta=T^\pi_{w',j'}T^\pi_{w,j}\eta$ (each $T^\pi \eta=\pi(c)^{j}\pi(\tau)\eta$ is $\pi(K)$-fixed by (c)). If
$w'\notin\{w,\bar w\}$, $\iota_w(m)$ and $\iota_{w'}(m')$ commute (they differ from $1$ at disjoint sets of places), so the operators commute. Let $w'\in\{w,\bar w\}$ and $\snrho_w=\pi\circ\iota_w$. For
a bi-$K_w$-invariant compactly supported $h$ on $\GL_a(E_w)$ and $K_w$-fixed $\eta'$ put $\snrho_w(h)\eta'=\sum_{m\in\GL_a(E_w)/K_w}h(m)\snrho_w(m)\eta'$; then
$\snrho_w(h)\snrho_w(h')\eta'=\sum_{m,m'}h(m)h'(m')\snrho_w(mm')\eta'=\snrho_w(h\ast h')\eta'$ with $(h\ast h')(g)=\sum_{mK_w}h(m)h'(m^{-1}g)$, the convolution of Part~III, \xlab{p3:gf:fl:spherical}, for the
Haar measure with $\mathrm{vol}(K_w)=1$; that algebra is commutative (loc.\ cit.\ (a)). $T^\pi_{w,j}=\snrho_w(\mathbf 1_{K_wD_jK_w})$. And $\iota_{\bar w}(m)=\iota_w(\bar m^{-\mathsf T})$ ($\bar m\in\GL_a(E_w)$
through $c$: both have component $\bar m$ at $w$ and $m^{-\mathsf T}$ at $\bar w$), where $m\mapsto\bar m^{-\mathsf T}$ is an isomorphism $\GL_a(E_{\bar w})\to\GL_a(E_w)$ carrying $K_{\bar w}$ onto $K_w$;
so $T^\pi_{\bar w,j'}=\snrho_w(\mathbf 1_{K_wD'K_w})$ with $D'=\bar D_{j'}^{-\mathsf T}$, also bi-invariant. So the operators commute. Finally, for $\pi$ the permutation representation on
$\C[\GL_a(\Af)/K]$ and $\eta=[K]$, $\pi(b)[K]=\sum_ga_g[gK]$ has coefficient $\varphi_b(tK)$ at $tK$.
\end{proof}

\begin{corollary}[\NumberTag{AUT}\enspace A test eigenform]\label{p8:sd9:cor:test}
With the choices \textup{(C1)--(C4)}, let $\psi$, $\omega$ be as in \cref{p8:sd9:prop:central} \textup{(}for $f$, $\xi$, $\mathfrak N$\textup{)}, and for safe $w$ and $j\in\N$ put
$\theta(w,j)=t(w,j)\,\omega_E(\varpi_w)^{-j}$, with $t(w,j)$ of \textup{(Sd2)} and $\omega_E=\omega\circ\snN$ \textup{(}\cref{p8:sd4:lem:ahc}\textup{)}. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\tau_{w,j}\psi=\theta(w,j)\psi$ for every safe $w$ and every $j\in\N$;
\item $\psi$ is a $K$-fixed test vector at $w_0,w_1$ for $(J_{w_0},\chi)$ as in Input~T of \cref{p8:sd2:sec} \textup{(}\S\ref{p8:sd2:sec:occurs}\textup{)}, and all hypotheses of \cref{p8:sd7:thm:test} on the places
hold; so $\psi$ is a test eigenform of level $\mathfrak N$ with coefficients in $\xi$ and eigenvalues $\theta$ \textup{(}\cref{p8:sd2:def:occurs}(a)\textup{)}.
\end{enumerate}
\end{corollary}
\begin{proof}
The hypotheses of \cref{p8:sd9:prop:ext,p8:sd9:prop:central} hold: $f\ne0$; $\snrho(h)f=f$ when $\bar h\in\sKN$ (\cref{p8:sd9:lem:level}, $H$ the stabiliser of $f$); $\mathfrak N$ neat
(\cref{p8:sd9:lem:places}(h)). (a) A safe $w$ is split, $\mathfrak N\notin\bar w$, and $w,\bar w\notin S$ (\cref{p8:sd9:lem:places}(e)), so $f$ is spherical at $w$ with $T_{w,j}f=t(w,j)f$ by (Sd2).
By \cref{p8:sd9:lem:tau}(b) for the right regular representation, $\tau_{w,j}\psi=\snrho(c_w)^{-j}\sum_m\snrho(\iota_w(m))\psi=\snrho(c_w)^{-j}\Lambda_w(T_{w,j}f)=t(w,j)\snrho(z(x_w^{-j}))\psi=t(w,j)\omega(x_w)^{-j}\psi$,
and $\omega(x_w)=\omega_E(\varpi_w)$ by \cref{p8:sd4:lem:ahc}(a). (b) By \cref{p8:sd9:lem:places}(c), $w_0\ne w_1$ are split, $\mathfrak N\notin\bar w_0$, $\mathfrak N\in w_1$, $\mathfrak N\notin\bar w_1$; as $\mathfrak N\in w_0$,
$\iota_{w_0}^{-1}(K)=\{m\in K_{w_0}:m\equiv1\bmod\mathfrak N\cO_{w_0}\}\subseteq J_{w_0}\subseteq K_{w_0}$ (\cref{p8:sd7:lem:level}(a)); $(J_{w_0},\chi)$ is cuspidal (Sd3). $\psi\ne0$; for $j\in J_{w_0}$,
$\snrho(\iota_{w_0}(j))\psi=\Lambda_{w_0}(\snrho(o_{w_0}(j))f)=\chi(j)\psi$ by (Sd3); $f$ is spherical at $w_1$ ($w_1,\bar w_1\notin S$ by (W1); (Sd2)), so $\snrho(\iota_{w_1}(k))\psi=\Lambda_{w_1}(f)=\psi$
for $k\in K_{w_1}$.
Finally $\iota_{w_1}^{-1}(K)=\{m\in K_{w_1}:m\equiv1\bmod\mathfrak N\cO_{w_1}\}$ lies in the pro-$p$ Iwahori subgroup at $w_1$, as $\mathfrak N\in w_1$ and $\mathfrak N\notin\bar w_1$ (\cref{p8:sd7:lem:level}(a)).
With (a), $\psi$ is a test eigenform.
\end{proof}

\subsection{The chain}\label{p8:sd9:sec:chain}
\begin{proof}[Proof of \cref{p8:sd9:thm:embed}]
Make the choices (C1)--(C4) for $\tau_0$ and let $\psi$, $\omega$, $\theta$ be as in \cref{p8:sd9:cor:test}; $\theta$ is defined on all safe places and all $j\in\N$, as \cref{p8:sd5:sec}'s (S5) asks.
\emph{\cref{p8:sd8:thm:trace}, \cref{p8:sd7:sec}, \cref{p8:seed:sec} $\Rightarrow$ \cref{p8:sd2:sec}.} $\mathfrak N$ is neat for $\Psi$ (\cref{p8:sd9:lem:places}(h)), so (D1)--(D3) hold (\cref{p8:sd8:thm:trace}); Input~T holds (\cref{p8:sd7:thm:test}; its place conditions by
\cref{p8:sd9:cor:test}(b), and $c$ a combination of elements with component $1$ at $w_1$ by \cref{p8:sd2:lem:words}(a)); (H1) holds (\cref{p8:sd9:lem:tau}(c)); \cref{p8:seed:sec} holds for odd $a$ and cuspidal types
(\cref{p8:seed:thm:main}). If $\tau_0\circ i=s_0$, \cref{p8:sd2:thm:coeff}(iv) applies with $\sigma=\tau_0$ and $(\Psi,v_0)$: $\Psi_{v_0}=\tau_0$, and for $v\ne v_0$, $\Psi_v\circ i\neq\tau_0\circ i=s_0$
(\cref{p8:sd9:lem:cm}); so $\theta$ occurs with parameter $\nu$ in every weight $z+\mu$, $z\in J_{\tau_0}(\kappa)$, and $z+\mu\ge0$ (\cref{p8:sd2:thm:coeff}(iii)). Put $J=\{z+\mu:z\in J_{\tau_0}(\kappa)\}$ if
$\tau_0\circ i=s_0$ and $J=\emptyset$ otherwise.
\emph{\cref{p8:sd2:thm:count}, \cref{p8:wh:thm:half}, \cref{p8:sd5:sec}.} The assumptions (S1)--(S5) and (H1)--(H3) of \cref{p8:sd5:sec} hold (end of \S\ref{p8:sd9:sec:choice}; \cref{p8:sd9:lem:tau}; (H2) is \cref{p8:mod:lem:heckelegs}(a),(b) at every
safe place); \cref{p8:sd5:sec} obtains the hypothesis (G) of \cref{p8:sd2:thm:count}'s \cref{p8:sd2:thm:count} from \cref{p8:wh:thm:half} itself (\cref{p8:sd5:prop:null}). \Cref{p8:sd5:thm:main} gives a continuous
$\rho_\theta\colon G_E\to\GL_{N'}(\Qlbar)$ with (a)--(c) there at every safe place not above $\ell_1$, for this $J$.
\emph{\cref{p8:sd4:sec}.} \Cref{p8:sd4:prop:central} applies to $\psi,\omega$ with $A$ of (C1) (\cref{p8:sd2:lem:scalar}); \cref{p8:sd4:lem:places} applies with $s_0$, $u_0$ ($\iota\circ s_0$ induces $u_0$) and
$w_0\ni\mathfrak N$ above $u_0$; the same $s_0$ forms $\xi$. \Cref{p8:sd4:cor:seed}, with $t$ of (Sd2) on the safe places, $\theta(w,j)=t(w,j)\omega_E(\varpi_w)^{-j}$ and $\mathcal S'$ the set of safe places
not above $\ell_1$, gives a continuous $\rho=\nu\rho_\theta$ which at every $w\in\mathcal S'$ is good, has every $u\in J_{\tau_0}(\kappa)$ as a jump at every local datum $(e',j')$ and $g$ with
$\sigma_{e',g}=\tau_0$, and is killed by $P^{(t(w,\cdot))}_w$. For safe $w$, $P^{(t(w,\cdot))}_w=\iota P_w$ by (Sd2) and \cref{p8:sd9:lem:places}(e). So $\snSph_\supseteq(\rho,w;J(\kappa)^{[\tau_0]},\iota P_w)$
holds at every $w\in\mathcal S'$ (for $\sigma_{e',g}\ne\tau_0$ the jump clause of \cref{p8:sd6:def:sph} is empty).
\emph{The places.} $\snFz\subseteq\mathcal S'$ by \cref{p8:sd9:lem:places}(d),(g). Let $\mathcal X$ be the set of Frobenius data $d$ whose place $x=w_d$ satisfies: $p_x\nmid d_0N$, and $u(x)$,
$\overline{u(x)}$ are not of the form $u(y)$, $y\in S\cup\{w_1\}$. All but finitely many places satisfy these conditions, so $\mathcal X\in\Fm$ (\cref{p8:lem:filter}(c)). For $d\in\mathcal X$, $w_d$
has prime norm, so $u(w_d)$ is SPD (\cref{p8:sd9:lem:spd}(a)), $w_d$ is safe (\cref{p8:sd9:lem:places}(f)) and not above $\ell_1$ (\cref{p8:sd9:lem:places}(g)): $w_d\in\mathcal S'$.
\end{proof}

\begin{remark}[Where the runs differ]\label{p8:sd9:rem:runs}
The choices (C1)--(C4), and with them $\Psi$, $N$, $w_1$, $\ell_1$, $\mathfrak N$, the model and $\mathcal X$, depend on $\tau_0$: each embedding has its own run. The places of $\snFz$ do not depend on
$\tau_0$, and \cref{p8:sd9:lem:places}(d),(g) shows, in every run, that they are safe and not above that run's $\ell_1$; this is what \cref{p8:sd6:sec}'s Remark producer, item (4), asks. The Frobenius places
are handled by a member $\mathcal X_{\tau_0}$ of $\Fm$ for each run, and \cref{p8:sd6:sec} intersects the finitely many.
\end{remark}

\begin{proof}[Proof of \cref{p8:sd9:thm:seed}]
We verify the inputs of \cref{p8:sd6:sec} (\S\ref{p8:sd6:sec:setting}) for the family $P$ of (Sd2), the finite set $\snFz$, and $J_\sigma=J_\sigma(\kappa)$ ($\lambda=\kappa$, $n=a$).
\emph{Input~J}: \cref{p8:sd9:thm:embed} for every $\tau_0$, with the same $\snFz$. \emph{Input~M}: let $\mathcal X_M$ be the set of data $d$ with $w_d\notin S$, $\bar w_d\notin S$; it lies in $\Fm$ (\cref{p8:lem:filter}(c)).
For $d\in\mathcal X_M$, $w_d$ has prime norm, so it is split (\cref{p8:sd9:lem:unram}(b)), and (Sd2) gives $P_{w_d}=\sum_j(-1)^jq^{j(j-1)/2}t(w_d,j)X^{a-j}$ with $t(w_d,0)=1$: $\iota P_{w_d}$ is monic of
degree $a$. \emph{Input~F}: $e$ is given, the place of $e$ is $v\in\snFz$ (Sd4), and $J_{\sigma_e}(\kappa)$ is free (remark after \cref{p8:sd9:def:data}). \Cref{p8:sd6:thm:main} gives $r$ with
(a) $=$ its (i), (b) and (c) $=$ its (ii) at $w'$ (when $w'\in\snFz$) and at $v$, and the first half of (d) $=$ its (iii); the second half is \cref{p8:sd6:cor:attached}.
\end{proof}

\begin{remark}[The narrowing to places off $\ell_1$, and what it costs]\label{p8:sd9:rem:narrow}
Part~VIII proves the geometric local clauses only at the safe places not above the auxiliary prime $\ell_1$ (\cref{p8:mod:rem:neat}; \cref{p8:sd5:sec}, \cref{p8:sd5:rem:places}); the formal proof states them at
every safe place. In this block the narrowing is invisible in the statements: \cref{p8:sd9:thm:embed} asks for the clauses only at the Frobenius places of a member of $\Fm$ and at $\snFz$, and
these are off $\ell_1$ in every run (proof of \cref{p8:sd9:thm:embed}; \cref{p8:sd9:lem:places}(g)). Both theorems therefore have the formal proof's quantifiers: \cref{p8:sd9:thm:embed} is the formal proof's
the formal proof's one-embedding theorem; \cref{p8:sd9:thm:seed}(a),(b) is the formal proof's seed theorem, with filters read as members of $\Fm$. The only
narrowed statement is the internal one of \cref{p8:sd5:sec} (at all safe places in the formal proof).
The later modules ask for local clauses at a place $u$ of their choice; they obtain them by running a fresh seed with $w'=u$. Since $w_1$ is chosen \emph{after} $w'$, avoiding $u(w')$ and its conjugate (W2), the requested place is never above that run's $\ell_1$; places above some
\emph{other} run's $\ell_1$ are never requested from that run. In the formal proof this is the only use of the seed theorem.
\end{remark}

\subsection{Cuspidal types}\label{p8:sd9:sec:cusp}
\cref{p8:sc:thm:split} needs a form with a cuspidal type at a chosen place before it can apply \cref{p8:sd9:thm:seed}; the type comes from the following existence statement (also used in the formal proof).

\begin{proposition}[\NumberTag{AUT}\enspace Cuspidal types exist]\label{p8:sd9:prop:cusp}
Let $w$ be a finite place of $E$, $\varpi$ a uniformiser of $E_w$, $p$ the residue characteristic, and $J=1+\varpi M_a(\cO_w)$. There is a homomorphism $\chi\colon J\to\C^\times$, trivial on
$1+\varpi^2M_a(\cO_w)$, such that $(J,\chi)$ is cuspidal \textup{(}\cref{p8:seed:def:type}\textup{)}.
\end{proposition}
\begin{proof}
Let $b\in M_a(\cO_w)$ have irreducible characteristic polynomial modulo $\varpi$ (lift the companion matrix of the minimal polynomial of a generator of the extension of degree $a$ of $k_w$). Let
$\lambda\colon\varpi\cO_w/\varpi^2\cO_w\to\mathbb F_p$ be $\mathbb F_p$-linear with $\lambda(\varpi)\ne0$ (the space is a non-zero $\mathbb F_p$-vector space containing $\varpi\neq0$). For $k\in J$,
$\tr(b(k-1))\in\varpi\cO_w$; put $\chi(k)=\exp(2\pi\sqrt{-1}\,\lambda(\tr(b(k-1)))/p)$. Since $xy-1=(x-1)+(y-1)+(x-1)(y-1)$ and $\tr(bZ)\in\varpi^2\cO_w$ for $Z\in\varpi^2M_a(\cO_w)$, $\chi$ is a
homomorphism, trivial on $1+\varpi^2M_a(\cO_w)$.
\emph{Cuspidality.} Let $\epsilon\in M_a(E_w)$ be idempotent, $\epsilon\neq0,1$, $V_1=\epsilon E_w^a$ of dimension $r$, $0<r<a$. A matrix $X$ with $XV_1=0$ and $XE_w^a\subseteq V_1$ satisfies
$\epsilon X(1-\epsilon)=\epsilon X-\epsilon X\epsilon=X$. $L_1=\cO_w^a\cap V_1$ spans $V_1$, and $\cO_w^a/L_1\subseteq E_w^a/V_1$ is finitely generated and torsion-free, hence free; so an $\cO_w$-basis $f_1,\dots,f_r$ of
$L_1$ extends to a basis $f_1,\dots,f_a$ of $\cO_w^a$. Let $Q\in\GL_a(\cO_w)$ have columns $f_i$ and $b'=Q^{-1}bQ$, which has the same irreducible characteristic polynomial modulo $\varpi$. If all
entries $b'_{ji}$ with $j>r\ge i$ were in $\varpi\cO_w$, the span of the first $r$ basis vectors of $k_w^a$ would be stable under $\bar b'$, and its characteristic polynomial would have a factor of
degree $r$. So $b'_{ji}\in\cO_w^\times$ for some $i\le r<j$. Put $X=Q\,(\varpi (b'_{ji})^{-1}E_{ij})\,Q^{-1}$ ($E_{ij}$ the matrix unit). Then $X\in\varpi M_a(\cO_w)$, $X^2=0$, $XV_1=0$ ($E_{ij}$ kills
$e_1,\dots,e_r$), $XE_w^a\subseteq Qe_i\subseteq V_1$; so $k=1+X\in J\cap(1+\epsilon M_a(E_w)(1-\epsilon))$, and $\tr(bX)=\tr(b'\varpi (b'_{ji})^{-1}E_{ij})=\varpi$, so $\chi(k)=\exp(2\pi\sqrt{-1}\lambda(\varpi)/p)\ne1$.
\end{proof}

\subsection{Seed results used in the limit construction}\label{p8:sd9:sec:down}
\Cref{p8:sc:thm:split} is the only later result that uses the seed theorem directly. Its proof uses: the continuity of $r$; clause (a) (characteristic polynomials on a member of $\Fm$), from which the traces converge in its limit argument; and
clause (b) at its requested place $u=w'$, when $u,\bar u$ are off the level of the approximating form. It supplies (Sd1)--(Sd6) as follows: the cuspidal type at an auxiliary place above $\ell$ from
\cref{p8:sd9:prop:cusp}, free weights at a second place above $\ell$, and $w'=u$. Clauses (c) and (d) are not used by \cref{p8:sc:thm:split}. The later arguments and
\cref{p8:thm:main} use the seed only through the result of \cref{p8:sc:thm:split} (local compatibility at every spherical place), not directly. \Cref{p8:thm:main}(ii)(b) at all spherical places is therefore not owed
by the seed: it is the statement of \cref{p8:sc:thm:split}, obtained place by place from fresh seeds.

\subsection{Remarks}\label{p8:sd9:sec:remarks}
\begin{remark}[Relation to the literature]\label{p8:sd9:rem:lit}
The construction of a Galois representation from a cohomological eigenform on a definite unitary group of odd rank with a supercuspidal-type condition at one place is a case of the
results of Harris--Taylor, Shin and others, through base change and the cohomology of unitary Shimura varieties; the formal proof's header for the seed refers to its file OddRank for sources (as printed
in the formal proof. No step here rests on them. The existence of cuspidal types of the kind used here (characters of $1+\varpi M_a(\cO)$ given by the trace against a matrix
with irreducible reduction) is a classical device of the theory of types; we prove what is needed.
\end{remark}

\begin{remark}[Correspondence with the formal proof]\label{p8:sd9:rem:corr}

\emph{Nature of the correspondence.} (1) \Cref{p8:sd9:thm:embed} and \cref{p8:sd9:thm:seed}(a),(b) are the formal proof's statements, with the formal proof's filters read as members of $\Fm$ and the formal proof's
the filter condition at $v\sqcup$ and $\{w'\}$ as the finite set $\snFz$ (a \emph{reformulation}); (c), (d) of \cref{p8:sd9:thm:seed} are additional (\emph{stronger}). (2) \emph{Different
construction, same role}: one model per safe place off $\ell_1$ (\cref{p8:mod:sec}), not the formal proof's model over the localisation at all safe places; the added choice condition (W5); the PEL datum of \cref{p8:mod:sec}
(\cref{p8:sd9:lem:pel}: only $\xi_0$, integrality and $|T|$) instead of the formal proof's theta PEL datum (padded norm, Lagrangian, cut degree), whose $|T|$ the formal proof makes prime to a factorial;
In the formal proof, the triviality of the relative different of $E/\Ep$ uses $\gamma$ and an element $\omega$ with $\omega+\bar\omega=1$ (the formal proof's $\omega$ also has $\omega\bar\omega=2$, so it is a root of $X^2-X+2$);
here $\gamma$ and $\zeta_3$ (\cref{p8:sd9:lem:unram}); the formal proof's element is $\xi=a\gamma+s(z-\bar z)$ with $s$ a positive integer, $a$ in the
inverse different of $\Ep$ and an integral $z$ fixing the signs, ours is $\xi_0=\gamma a$ with $a$ of prescribed signs (\cref{p8:sd9:lem:pel}).
(3) \Cref{p8:sd9:lem:neat} is a \emph{specialisation} of the formal proof's
neatness result with the explicit bound; \cref{p8:sd9:lem:spd}(b) is the formal proof's statement in part. (4) The subgroup $H$ of (C4) is the stabiliser of $f$ only; the formal proof adds the conditions at
$w_0$ and $w_1$, which it uses for its test-vector structure; here those come from $\mathfrak N\in w_0$ and \cref{p8:sd7:lem:level}(a). (5) \Cref{p8:sd9:lem:tau}(d) is the formal proof's commutativity statement, with the commutativity of the spherical Hecke algebra taken from Part~III (\xlab{p3:gf:fl:spherical}) instead of the corresponding commutativity argument in the formal proof.
(6) \Cref{p8:sd9:prop:cusp}: the formal proof's statement; the proof uses an adapted basis and an $\mathbb F_p$-valued functional instead of the formal proof's Smith normal form and $\Q/\Z$-valued character.
(7) \Cref{p8:sd9:lem:places}(g) is not stated in the formal proof; the inference is proved here.
\end{remark}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\Fm}{\mathcal F}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\GL}{\mathrm{GL}}
\newcommand{\lmA}{A_{\max}}
\newcommand{\lmAinf}{A_{\inf}}
\newcommand{\lmBp}{B^{+}}
\newcommand{\lmBdR}{B_{\rm dR}}
\newcommand{\lmQp}{\overline{\Q}_p}
\newcommand{\lmCp}{\C_p}
\newcommand{\lmZG}{\Z_p[G_E]}
\newcommand{\lmspan}{\operatorname{span}}
\newcommand{\lmS}{\mathfrak S}

\section{Constructing the crystalline $\ell$-adic limit}\label{p8:lim:sec}

This section treats the passage of crystallinity to limits of traces. A uniform period bound for crystalline lattices with jumps in $[0,2h]$ (\cref{p8:lim:thm:unif}); finiteness and freeness of the invariants of $\lmA\otimes T$ (\cref{p8:lim:lem:inv}); an orthonormal basis of $\lmA$ over $W$ (\cref{p8:lim:lem:onb}); a passage-to-the-limit statement (\cref{p8:lim:prop:pass}); the crystalline-limit theorem in the formal proof's form (\cref{p8:lim:thm:main}); and its form for limits of traces at a place above $\ell$, as the split case uses it (\cref{p8:lim:cor:trace}). The proof uses the frame theorem and period results of Part~VII, the attached-representation and lattice results of \cref{p8:def:attached,p8:lem:lattice}, and the local-data results of \cref{p8:ld:sec}. The uniform bound comes from Part~VII's frame at $h=h(T)$ and the radius lemma by Tate twists; a route through Liu’s theorem is recorded in \cref{p8:lim:rem:lit}.

\phantomsection\label{p8:lim:sec:intro}
\Cref{p8:sc:thm:split} obtains the Galois representation of an eigenform $f$ as a limit: the $\ell$-adic model of $f$ is a uniform limit of linear combinations of
models of forms that satisfy the hypotheses of the seed theorem (\cref{p8:sd9:thm:seed}), so the trace of the representation attached to $f$ is a uniform
limit of linear combinations of traces of the seed representations. The local properties at a place $u$ pass to the limit. At a place above $\ell$ the
first of them is crystallinity, and that is what this block proves: if a trace is a uniform limit of linear combinations of traces of representations
that are crystalline at a place above $\ell$ with Hodge--Tate jumps in a fixed bounded set, then the limit is crystalline there
(\cref{p8:lim:cor:trace}). The coefficients of the combinations and the number of terms are not bounded, so the classical results on limits of
crystalline representations of bounded dimension do not apply directly; the passage from traces to lattices goes through the images of the group ring
(\S\ref{p8:lim:sec:image}), as in the formal proof.

The proof has two parts. (1) A \emph{uniform period bound} (\cref{p8:lim:thm:unif}): one element $\delta$ of Colmez's ring $\lmA$, a unit of $\Bmax$,
such that $\delta\otimes x$ is an $\lmA$-combination of invariant periods for every crystalline lattice with jumps in $[0,2h]$ and every $x$. It is read
off Part~VII's frame theorem and radius lemma. (2) A \emph{passage to the limit} (\cref{p8:lim:prop:pass}) in $\lmA\otimes(\text{image of the group
ring})$, using an orthonormal basis of $\lmA$ over the Witt vectors of the residue field (\cref{p8:lim:lem:onb}) and the fact that the invariants form a
finite free module over them (\cref{p8:lim:lem:inv}).

\subsection{Setting and conventions}\label{p8:lim:sec:setting}
Throughout this section \emph{$p$ denotes the prime $\ell$}, to match the notation of Part~VII, \S\xlab{sec:p7-localloss}, from which
the rings $\lmAinf\subset\lmA\subset\lmBp\subset\Bmax\subset\lmBdR$, the elements $\varepsilon$, $\mu=[\varepsilon]-1$, $\tau=\varphi^{-1}(\mu)$,
$\xi$ (with $\xi\tau=\mu$), $t$, the Frobenius $\varphi$, the map $\theta$ and the Galois actions are taken (Part~VII, \S\xlab{sec:p7-localloss},
definitions before \xlab{p7:gf:frame}, and \xlab{p7:gf:bmax}). $\chi$ is the $p$-adic cyclotomic character ($\cyc$ of \cref{p8:subsec:data}).

Let $w\mid p$ be a finite place of $E$, $B$ a place of $\Qbar$ above $w$, and $(e,j)$ a local datum at $B$ (\S\ref{p8:subsec:attached}). By
\cref{p8:ld:lem:open}, $j$ is a homeomorphism of the compact group $D_B$ onto the open subgroup $j(D_B)=G_K$ of $G_{\Q_p}$, $K$ a finite
extension of $\Q_p$ in $\lmQp$. Let $k$ be the residue field of $K$, $e$ its ramification index, $W=W(k)$ and $K_0=W[1/p]$. We use Part~VII's
\emph{natural chart} of $K$ (Part~VII, \S\xlab{sec:p7-localloss}, definition of Kummer charts, ``Charts that are used''): $W\subset\lmAinf$, $\lmS=W[[z]]$,
$E=z^eA+p$ ($A$ a unit of $\lmS$; in this section the letter $A$ is not used otherwise), and $\Gamma'=G_K$; every element of $G_K$ fixes $W$ (property
(Ch1) of Part~VII, \xlab{p7:gf:frame}'s notation). For $g\in D_B$ we write $\chi(g)=\chi(j(g))$ and let $g$ act on $\lmAinf$, $\lmA$, $\lmBp$, $\Bmax$,
$\lmBdR$, $\lmCp$ through $j(g)$. We fix $l\ge1$ with $3e\le p^l$.

\begin{definition}[Lattices]\label{p8:lim:def:lattice}
A \emph{$D_B$-lattice} is a finite free $\Z_p$-module $T$ with a $\Z_p$-linear action of $D_B$ such that $D_B\to\GL(T)$ is continuous ($\GL(T)$ with the
$p$-adic topology). For a ring $X\in\{\lmAinf,\lmA,\lmBp,\Bmax,\lmBdR\}$, $D_B$ acts on $X\otimes_{\Z_p}T$ by $g\otimes g$. $T$ is \emph{crystalline} if
$(\Bmax\otimes T)^{D_B}$ spans $\Bmax\otimes T$ over $\Bmax$. An integer $u$ is a \emph{jump} of $T$ if there is a non-zero $\Z_p$-linear map
$f\colon T\to\lmCp$ with $f(gx)=\chi(g)^{-u}g(f(x))$ for all $x\in T$ and all $g$ in an open subgroup of $D_B$ (a \emph{$u$-form}). For $m\in\Z$, $T(m)$
is $T$ with $g$ acting by $\chi(g)^mg$.
\end{definition}
Through $j^{-1}\colon G_K\to D_B$ a $D_B$-lattice is a lattice for $G_K$ in the sense of Part~VII, \S\xlab{sec:p7-localloss} (with $\cO=\Z_p$;
the statements and proofs of (B6), (F), (R), \xlab{p7:gf:F1-hodge} and \xlab{p7:gf:bmax} used below involve only the underlying
$\Z_p$-module, a $\Z_p$-basis and the matrices $R(g)\in\GL_r(\Z_p)$, and $h(T)$ may be computed over $\Z_p$ (Part~VII, definition of $h(T)$), so
Part~VII's convention that $\cO$ be large (proof of \xlab{lem:p7l-rank}) is not used), and the
notions just defined are Part~VII's: crystalline as in (B6) of \xlab{p7:gf:bk-base} and \xlab{p7:gf:bmax}(d), jumps as in \xlab{def:p7l-jumps} at the
embedding $\Z_p\subset\lmCp$ (a $\Z_p$-linear map on a finitely generated $\Z_p$-module is continuous), and $h(T)$, the least $h\ge0$ such that all jumps lie in
$[-h,h]$, as in Part~VII's definitions before \xlab{p7:gf:frame}. For $T=\Z_p^r$ with matrices $R(g)\in\GL_r(\Z_p)$ ($ge_j=\sum_iR(g)_{ij}e_i$), an element
$\sum_jx_j\otimes e_j$ of $X\otimes T$ with coordinate column $x$ is invariant if and only if $R(g)\,g(x)=x$ for all $g\in D_B$. A \emph{matrix of invariants}
is a matrix whose columns are such coordinate columns.
For a continuous $\rho\colon D_B\to\GL_n(\lmQp)$ --- for instance the restriction of a continuous representation of $G_E$, or a twist
$g\mapsto\kappa(g)\rho(g)$ on $D_B$ --- ``crystalline at $(B,e,j)$'' and ``the jumps at $(B,e,j)$ and $g\in G_{\Q_p}$'' are those of
\cref{p8:ld:def:local}, for the local group $(D_B,j)$ and $V=\lmQp^n$; for representations of $G_E$ they are those of \cref{p8:ld:lem:open}.
\Cref{p8:lem:lattice} is applied to such $\rho$: its statement and proof involve only the action of $D_B$.

\begin{lemma}[\GeometryTag{HOD}\enspace Twists]\label{p8:lim:lem:twist}
Let $T$ be a $D_B$-lattice and $m\in\Z$. \textup{(a)} A column $x$ over $\Bmax$ is the coordinate column of an invariant of $\Bmax\otimes T$ if and only if
$t^{-m}x$ is one of $\Bmax\otimes T(m)$; so $T$ is crystalline if and only if $T(m)$ is. \textup{(b)} $u$ is a jump of $T$ if and only if $u-m$ is a jump
of $T(m)$. \textup{(c)} The same holds for a continuous $\rho\colon G_E\to\GL_n(\lmQp)$ and $\rho(m)\colon g\mapsto\chi(g)^m\rho(g)$ on $D_B$, at every
$g\in G_{\Q_p}$, with the multiplicities of jumps.
\end{lemma}
\begin{proof}
(a) $g(t)=\chi(g)t$ (Part~VII, (B8) of the proof of \xlab{lem:p7l-killers}) and $t$ is a unit of $\Bmax=\lmBp[1/t]$. The matrix of $g$ on $T(m)$ is
$\chi(g)^mR(g)$, and $\chi(g)^mR(g)\,g(t^{-m}x)=t^{-m}R(g)g(x)$. As multiplication by $t^{-m}$ is a $\Bmax$-linear bijection, the invariants of one span if and
only if those of the other do. (b) The same map $f$ is a $u$-form for $T$ if and only if it is a $(u-m)$-form for $T(m)$:
$f(\chi(g)^mgx)=\chi(g)^m\chi(g)^{-u}g(f(x))$. (c) The same two computations, with $V=\lmQp^n$ and the spaces $\mathcal H_u$ of
\cref{p8:ld:def:local}(iii), which are mapped bijectively onto each other.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Sublattices and direct sums]\label{p8:lim:lem:sub}
\textup{(a)} A finite direct sum of crystalline $D_B$-lattices is crystalline, and its jumps are jumps of the summands.
\textup{(b)} Let $\Lambda$ be a crystalline $D_B$-lattice and $T\subseteq\Lambda$ a $D_B$-stable $\Z_p$-submodule. Then $T$ is a crystalline $D_B$-lattice,
and every jump of $T$ is a jump of $\Lambda$.
\end{lemma}
\begin{proof}
(a) $(\Bmax\otimes(\Lambda_1\oplus\Lambda_2))^{D_B}=(\Bmax\otimes\Lambda_1)^{D_B}\oplus(\Bmax\otimes\Lambda_2)^{D_B}$. A non-zero $u$-form on the sum is non-zero on
one summand, where it restricts to a $u$-form.

(b) $T$ is free of finite rank (a submodule of a finitely generated free module over the principal ideal domain $\Z_p$), and by stacked bases $\Lambda$ has
a basis $e_1,\dots,e_r$ such that $T$ has the basis $p^{a_1}e_1,\dots,p^{a_s}e_s$; so the $p$-adic topology of $T$ is the one induced from $\Lambda$, and the
action on $T$ is continuous. \emph{Crystalline.} $\Bmax\otimes_{\Z_p}T=\Bmax\otimes_{\Q_p}T[1/p]$, and through $j$, $T[1/p]$ is a $G_K$-stable subspace of the
continuous $\Q_p$-representation $\Lambda[1/p]$ of $G_K$, which is crystalline. By \cref{p8:ld:lem:subcris} ($L'=K$), $T[1/p]$ is crystalline.

\emph{Jumps.} By (B6) of Part~VII, \xlab{p7:gf:bk-base}, for $\Lambda$ and the natural chart, there is $P\in\GL_r(\Bmax)$ with $R(g)g(P)=P$ for $g\in D_B$ (matrices in the
basis $e_i$). By Part~VII, \xlab{p7:gf:F1-hodge} (for $N=P$) there are $Y\in\GL_r(K)$, $W'\in\GL_r(B^+_{\rm dR})$ and integers $k_1,\dots,k_r$, each a jump of
$\Lambda$, with $PY=W'\mathrm{diag}(t^{k_i})$; and, with $\Omega=\theta(W')^{-1}\in\GL_r(\lmCp)$, the $\Z_p$-linear maps $\phi_i\colon\Lambda\to\lmCp$,
$\phi_i(e_j)=\Omega_{ij}$, are $k_i$-forms. (As in the proof of \xlab{p7:gf:F1-hodge}: $Y$ has entries in $K$, fixed by $G_K$, so $R(g)g(PY)=PY$; with
$g(t^{k_i})=\chi(g)^{k_i}t^{k_i}$ this gives $R(g)g(W')=W'\mathrm{diag}(\chi(g)^{-k_i})$; applying the Galois-equivariant $\theta$ and inverting,
$\Omega R(g)=\mathrm{diag}(\chi(g)^{-k_i})\,g(\Omega)$, i.e.\ $\phi_i(ge_j)=\sum_lR(g)_{lj}\Omega_{il}=\chi(g)^{-k_i}g(\phi_i(e_j))$ for all $g\in D_B$.) As $\Omega$ is invertible, the
$\phi_i$ are a $\lmCp$-basis of the $\lmCp$-space $\Hom_{\Z_p}(\Lambda,\lmCp)$ (a map is determined by its values on the $e_j$). Restriction to $T$ maps
$\Hom_{\Z_p}(\Lambda,\lmCp)$ onto $\Hom_{\Z_p}(T,\lmCp)$ (extend a map on the basis $p^{a_i}e_i$ of $T$ by $e_i\mapsto p^{-a_i}(\text{value})$ and by $0$ on
$e_{s+1},\dots,e_r$), so the $\psi_i=\phi_i|_T$ span $\Hom_{\Z_p}(T,\lmCp)$; each $\psi_i$ is a $k_i$-form on $T$.
Let $f\ne0$ be a $u$-form on $T$. Choose $I_0$ such that $(\psi_i)_{i\in I_0}$ is a $\lmCp$-basis of $\Hom_{\Z_p}(T,\lmCp)$, and write $f=\sum_{i\in I_0}c_i\psi_i$.
Let $H\subseteq D_B$ be an open subgroup on which $f$ and all $\psi_i$ satisfy their relations. For $g\in H$ and $x\in T$,
\[
\textstyle\sum_{i\in I_0}c_i\chi(g)^{-k_i}g(\psi_i(x))=f(gx)=\chi(g)^{-u}g(f(x))=\sum_{i\in I_0}\chi(g)^{-u}g(c_i)\,g(\psi_i(x)).
\]
The maps $x\mapsto g(\psi_i(x))$, $i\in I_0$, are $\lmCp$-linearly independent (apply $g^{-1}$ to a relation $\sum_ia_ig(\psi_i(x))=0$). Hence
$c_i\chi(g)^{-k_i}=\chi(g)^{-u}g(c_i)$, i.e.\ $\chi(g)^{k_i-u}g(c_i)=c_i$ for all $g\in H$: $c_i\in(\lmCp(k_i-u))^{j(H)}$. By Part~VII's base item (B13)
(stated in the conventions of the proof of \xlab{prop:p7l-walk}: $(\lmCp(n))^{H'}=0$ for $n\neq0$ and $H'$ open in $G_K$, from \cite[\S3.3, Thm.~2, p.~176]{Tate1967})
$c_i=0$ unless $k_i=u$. As $f\ne0$, some $c_i\ne0$, so $u=k_i$ is a jump of $\Lambda$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Restriction of scalars]\label{p8:lim:lem:scalars}
Let $L\subset\lmQp$ be finite over $\Q_p$ with ring of integers $\cO$, $\rho\colon D_B\to\GL_n(\cO)$ continuous, $T_0=\cO^n$ and $V=\lmQp^n$ with $D_B$ acting
through $\rho$. Then $T_0$, viewed as a $\Z_p$-module, is a $D_B$-lattice; it is crystalline if and only if $V$ is crystalline at $(B,e,j)$; and every jump
of $T_0$ is a jump of $V$ at $(B,e,j)$ and some $g\in G_{\Q_p}$.
\end{lemma}
\begin{proof}
$\cO$ is free of finite rank over $\Z_p$, so $T_0$ is a $D_B$-lattice. Crystallinity: $\Bmax\otimes_{\Z_p}T_0$ is the module of Part~VII's definition for the
$\cO$-lattice $T_0$, and \cref{p8:lem:lattice}, says $V$ is crystalline if and only if $T_0$ is.
Jumps. $\lmCp\otimes_{\Z_p}\cO=\lmCp\otimes_{\Q_p}L\cong\prod_\gamma\lmCp$, $c\otimes a\mapsto(c\gamma(a))_\gamma$, the product over the $\Q_p$-embeddings
$\gamma\colon L\to\lmQp\subset\lmCp$ ($L/\Q_p$ is separable and $\lmQp$ contains all conjugates). Let $e_\gamma$ be the idempotent with $\gamma$-component $1$; then
$(1\otimes a)e_\gamma=(\gamma(a)\otimes1)e_\gamma$, and for $\sigma\in G_{\Q_p}$, $(\sigma\otimes1)(e_\gamma)=e_{\sigma\circ\gamma}$ (compare components).
Let $f\ne0$ be a $u$-form on $T_0$ and $F\colon\lmCp\otimes_{\Z_p}T_0\to\lmCp$ its $\lmCp$-linear extension; $\lmCp\otimes_{\Z_p}\cO$ acts on
$\lmCp\otimes_{\Z_p}T_0$. Put $f_\gamma(x)=F(e_\gamma\cdot(1\otimes x))$. Then $f=\sum_\gamma f_\gamma$, and $f_\gamma(ax)=\gamma(a)f_\gamma(x)$ for $a\in\cO$.
For $g\in D_B$ the semilinear map $\sigma_g=j(g)\otimes g$ of $\lmCp\otimes T_0$ satisfies $F\circ\sigma_g=\chi(g)^{-u}j(g)\circ F$ when $g$ lies in the open
subgroup $H$ of the relation for $f$ (check on $c\otimes x$), and $\sigma_g(e\cdot y)=(j(g)\otimes1)(e)\cdot\sigma_g(y)$ for $e\in\lmCp\otimes\cO$ (as $g$ is
$\cO$-linear on $T_0$). If moreover $j(g)$ fixes the finitely many fields $\gamma(L)$ (an open condition), $(j(g)\otimes1)(e_\gamma)=e_\gamma$ and
$f_\gamma(gx)=F(\sigma_g(e_\gamma(1\otimes x)))=\chi(g)^{-u}j(g)(f_\gamma(x))$. So each $f_\gamma$ is a $\gamma$-semilinear $u$-form, and some $f_\gamma\ne0$.
Extend $\gamma$ to $g_0\in G_{\Q_p}$ ($\gamma(L)\subset\lmQp$); then $\gamma=g_0|_\cO$, and by \cref{p8:lem:lattice}, the multiplicity of the jump $u$ of $V$ at
$(B,e,j)$ and $g_0$ is the dimension of the space of $\gamma$-semilinear $u$-forms on $T_0$, which is non-zero.
\end{proof}

\subsection{The uniform period bound}\label{p8:lim:sec:unif}
\begin{theorem}[\NumberTag{LIN}\,\GeometryTag{HOD}\enspace Uniform period bound]\label{p8:lim:thm:unif}
Let $h\ge0$. There is $\delta\in\lmA$, a unit of $\Bmax$, depending only on $K$ and $h$, with the following property. Let $T'$ be a crystalline $D_B$-lattice
all of whose jumps lie in $[0,2h]$, $e_1,\dots,e_r$ a $\Z_p$-basis and $R'(g)$ the matrices of $g\in D_B$. Then there are $N,N'\in M_r(\lmA)$ with
$NN'=\delta\cdot1$ and $R'(g)\,g(N)=N$ for all $g\in D_B$. Consequently, for every $x\in T'$, $\delta\otimes x$ lies in the $\lmA$-span of
$(\lmA\otimes T')^{D_B}$.
\end{theorem}
\begin{proof}
\emph{Constants.} By Part~VII, \xlab{p7:gf:F1-t}(e), $t\in\lmA$ and $t=\mu\lambda$ with $\lambda\in(\lmBp)^\times$; as $\varphi$ is a ring endomorphism of $\lmBp$
(base item (B5) of \xlab{p7:gf:bk-base}), $\varphi^l(\lambda)\in(\lmBp)^\times$, and since $\lmBp=\lmA[1/p]$ there is $c\ge0$ with $p^c\varphi^l(\lambda)\in\lmA$. Put
\[
\delta=p^{(c+l)h}\,t^h\,\varphi^{l-1}(\mu)^h .
\]
$\delta\in\lmA$, as $t\in\lmA$ and $\varphi$ preserves $\lmAinf\ni\mu$. From $\xi\tau=\mu$ and $\varphi(\tau)=\mu$ ((B1)), $\varphi(\mu)=\mu\varphi(\xi)$, hence
$\varphi^{l-1}(\mu)=\mu\prod_{i=1}^{l-1}\varphi^i(\xi)$; each $\varphi^i(\xi)=pw_i$ with $w_i\in\lmA^\times$ (\xlab{p7:gf:F1-t}(a)); $\mu$ and $t$ are units of
$\Bmax=\lmBp[1/\mu]=\lmBp[1/t]$ (\xlab{p7:gf:F1-t}(e)); so $\delta$ is a unit of $\Bmax$. $\delta$ depends only on $l$ (hence on $e$), $c$ and $h$.

\emph{The twist.} Let $T'$ be as in the statement and $T=T'(h)$, with matrices $R_T(g)=\chi(g)^hR'(g)\in\GL_r(\Z_p)$. By \cref{p8:lim:lem:twist}, $T$ is crystalline
and its jumps lie in $[-h,h]$, so $h_T:=h(T)\le h$. Through $j$, $T$ is a lattice for $G_K$, crystalline as a representation of $\Gamma'=G_K$, and Part~VII's
frame inputs apply to it with the natural chart and with the exponent $h(T)=h_T$:
\begin{itemize}
\item (B6) of \xlab{p7:gf:bk-base}: there is $P\in\GL_r(\Bmax)$ with $R_T(g)\,g(P)=P$ for all $g\in D_B$;
\item (F) of \xlab{p7:gf:frame-inputs}, proved as \xlab{p7:gf:F12}: there are $u\in\lmAinf^\times$ with $E\tau u=\mu$, $Q,Q'\in M_r(\lmAinf)$ and $Z\in M_r(\lmBp)$
with $QQ'=\tau^{2h_T}\cdot1$ and $(E\tau)^{h_T}PZ=E^{2h_T}Q$ in $M_r(\Bmax)$;
\item (R) of \xlab{p7:gf:frame-inputs} (proved after \xlab{p7:gf:C2}; $\gamma_1$ exists by property (b) of Kummer charts, and $3e\le p^l$): there are $C\in M_r(\lmBp)$,
whose entries are fixed by every element of $G_{\Q_p}$ fixing $W$ (in particular by $G_K$), and $V\in\GL_r(\lmA)$ with $\varphi^l(Z)=\varphi^l(E)^{h_T}CV$.
\end{itemize}
\emph{Applying $\varphi^l$.} $\varphi$ is a ring endomorphism of $\Bmax$ preserving $\lmAinf$, $\lmA$, $\lmBp$, commuting with $G_{\Q_p}$, fixing $\Z_p$ (hence the
entries of $R_T(g)$), with $\varphi(t)=pt$ ((B5) and \xlab{p7:gf:bmax}(b)); $\varphi(E)$, hence $\varphi^l(E)=\varphi^{l-1}(\varphi(E))$, is a unit of $\lmBp$
(\xlab{p7:gf:F1-t}(a)). Applying $\varphi^l$ entrywise to the frame equation and inserting (R):
\begin{gather*}
\varphi^l(E\tau)^{h_T}\,\varphi^l(P)\,C\,V\,\varphi^l(E)^{h_T}=\varphi^l(E)^{2h_T}\varphi^l(Q),\qquad\text{so}\\
\varphi^l(E\tau)^{h_T}\varphi^l(P)\,C=M_A:=\varphi^l(E)^{h_T}\varphi^l(Q)V^{-1}\in M_r(\lmA)
\end{gather*}
(cancel the unit $\varphi^l(E)^{h_T}$ and multiply by $V^{-1}$).
Since $E\tau=\mu u^{-1}=t\lambda^{-1}u^{-1}$, $\varphi^l(E\tau)=p^lt\,\varphi^l(\lambda u)^{-1}$, and therefore
\[
N:=p^{(c+l)h_T}\,t^{h}\,\varphi^l(P)\,C=t^{h-h_T}\bigl(p^c\varphi^l(\lambda)\bigr)^{h_T}\varphi^l(u)^{h_T}M_A\in M_r(\lmA)
\]
($t\in\lmA$, $h\ge h_T$, $\varphi^l(u)\in\lmAinf$). \emph{Invariance.} For $g\in D_B$, $g(t^h)=\chi(g)^ht^h$, $g(C)=C$ and $g(\varphi^l(P))=\varphi^l(g(P))$, so
\[
R'(g)\,g(N)=p^{(c+l)h_T}t^h\,\chi(g)^hR'(g)\,\varphi^l(g(P))\,C=p^{(c+l)h_T}t^h\,\varphi^l\bigl(R_T(g)g(P)\bigr)C=N .
\]
\emph{The inverse up to $\delta$.} Put $N'=p^{(c+l)(h-h_T)}\varphi^{l-1}(\mu)^{h-h_T}\,V\varphi^l(Q')\in M_r(\lmA)$. Using $QQ'=\tau^{2h_T}$, $\lambda uE\tau=\lambda\mu=t$,
$\varphi^l(t)=p^lt$ and $\varphi^l(\tau)=\varphi^{l-1}(\mu)$:
\[
NN'=t^{h-h_T}p^{ch_T}\varphi^l(\lambda uE)^{h_T}\varphi^l(\tau)^{2h_T}\cdot p^{(c+l)(h-h_T)}\varphi^{l-1}(\mu)^{h-h_T}
=p^{(c+l)h}\,t^h\,\varphi^{l-1}(\mu)^h=\delta .
\]
\emph{Consequence.} The columns of $N$ are coordinate columns of elements $n_1,\dots,n_r$ of $\lmA\otimes T'$, which are invariant (their images in
$\Bmax\otimes T'$ are, and $\lmA\otimes T'=\lmA^r\to\Bmax^r=\Bmax\otimes T'$ is injective and equivariant). For $x=\sum_iX_ie_i\in T'$, the coordinate column of
$\delta\otimes x$ is $\delta X=N(N'X)$, i.e.\ $\delta\otimes x=\sum_i(N'X)_in_i$.
\end{proof}

\subsection{Invariants over $\lmA$}\label{p8:lim:sec:inv}
\begin{lemma}[\GeometryTag{HOD}\enspace Invariants]\label{p8:lim:lem:inv}
Let $T$ be a $D_B$-lattice of rank $r$ (not necessarily crystalline).
\textup{(a)} Elements of $(\Bmax\otimes T)^{D_B}$ that are linearly independent over $K_0$ are linearly independent over $\Bmax$.
\textup{(b)} $D(T):=(\lmA\otimes T)^{D_B}$ is a $W$-submodule of $\lmA\otimes T$, free of finite rank over $W$; if $v\in\lmA\otimes T$ and $p^mv\in D(T)$, then
$v\in D(T)$; and $\lmA\otimes_WD(T)\to\lmA\otimes T$, $a\otimes d\mapsto ad$, is injective.
\end{lemma}
\begin{proof}
(a) Let $x_1,\dots,x_n$ be invariant and linearly independent over $K_0$, and suppose $\sum_ib_ix_i=0$ is a non-trivial relation over $\Bmax$ with the least number of
non-zero coefficients; say $b_1\ne0$. For $g\in D_B$, applying $g$ gives $\sum_ig(b_i)x_i=0$, and $\sum_i\bigl(b_1g(b_i)-g(b_1)b_i\bigr)x_i=0$ has a zero first
coefficient, hence is trivial: $b_1\,g(b_i)=g(b_1)\,b_i$ for all $g\in D_B$, i.e.\ for all elements of $G_K$. By \cref{p8:ld:sec},
\cref{p8:ld:lem:reg} ($L=K$, $L_0=K_0$), $b_i=a_ib_1$ with $a_i\in K_0$, $a_1=1$. Then $b_1\sum_ia_ix_i=0$; as $\Bmax\otimes T\cong\Bmax^r$ and $\Bmax$ is a domain,
$\sum_ia_ix_i=0$, contradicting the independence over $K_0$.

(b) $G_K$ fixes $W$ (Ch1), so $D(T)$ is a $W$-module. If $p^mv\in D(T)$, then $p^m(gv-v)=0$ and $gv=v$, as $\lmA\otimes T\cong\lmA^r$ and $\lmA$ has no $p$-torsion
(\xlab{p7:gf:amax}(c)). We regard $\lmA\otimes T=\lmA^r$ as a subset of $\Bmax\otimes T=\Bmax^r$ (equivariantly). Elements of $D(T)$ linearly independent over $W$
are linearly independent over $K_0=W[1/p]$ (clear denominators), hence over $\Bmax$ by (a); so there are at most $r$ of them. Let $d_1,\dots,d_s$ be a maximal
$W$-linearly independent family in $D(T)$, and $\mathcal D\in M_{r\times s}(\lmA)$ the matrix of their coordinates. Its columns are linearly independent over
the domain $\Bmax$, hence over its field of fractions, so some $s\times s$ minor $\delta_0$ of $\mathcal D$, taken on rows $S$, is non-zero. By
\xlab{p7:gf:amax}(c), $\bigcap_mp^m\lmA=0$, so there is $m_0$ with $\delta_0\notin p^{m_0+1}\lmA$. Let $x\in D(T)$. By maximality $w_0x=\sum_iw_id_i$ with $w_i\in W$,
$w_0\ne0$, so $x=\sum_ic_id_i$ with $c_i\in K_0$. Restricting the coordinates to the rows $S$ and multiplying by the adjugate of the minor,
$\delta_0c_i\in\lmA$ for all $i$. If $c_i\notin p^{-m_0}W$, write $c_i=p^{-m}w$ with $w\in W^\times$, $m>m_0$ ($W$ is a discrete valuation ring with
uniformiser $p$); then $\delta_0w\in p^m\lmA$ and $\delta_0\in p^m\lmA\subseteq p^{m_0+1}\lmA$, a contradiction. So $D(T)$ lies in the finitely generated
$W$-module $\sum_ip^{-m_0}Wd_i\subset\Bmax\otimes T$; $W$ being noetherian, $D(T)$ is finitely generated, and being torsion-free over the principal ideal domain
$W$, it is free. Finally a $W$-basis of $D(T)$ is linearly independent over $\Bmax$ (as above), hence over $\lmA\subset\Bmax$, so
$\lmA\otimes_WD(T)\cong\lmA^{s'}\to\lmA\otimes T$ is injective.
\end{proof}

\subsection{An orthonormal basis of $\lmA$ over $W$}\label{p8:lim:sec:onb}
$\lmA$ is a $W$-algebra through $W\subset\lmAinf\subset\lmA$, so $\lmA/p\lmA$ is a vector space over $k=W/pW$.
\begin{lemma}[\NumberTag{LIN}\enspace Orthonormal basis]\label{p8:lim:lem:onb}
There are a set $\Sigma$, elements $b_s\in\lmA$ and $W$-linear maps $c_s\colon\lmA\to W$ \textup{(}$s\in\Sigma$\textup{)} such that for all $a\in\lmA$ and
$k\ge0$: \textup{(i)} $\Sigma_k(a)=\{s:c_s(a)\notin p^kW\}$ is finite; \textup{(ii)} $a-\sum_{s\in\Sigma'}c_s(a)b_s\in p^k\lmA$ for every finite
$\Sigma'\supseteq\Sigma_k(a)$; \textup{(iii)} $c_s(p^k\lmA)\subseteq p^kW$ for all $s$.
\end{lemma}
\begin{proof}
Choose a $k$-basis $(\bar b_s)_{s\in\Sigma}$ of $\lmA/p\lmA$ and lifts $b_s\in\lmA$. Call a family $c=(c_s)$ in $W$ an \emph{expansion} of $a$ if it satisfies (i) and
(ii) with $c_s$ in place of $c_s(a)$ and $\Sigma_k(c)=\{s:c_s\notin p^kW\}$ in place of $\Sigma_k(a)$.
\emph{Existence.} Put $a_0=a$. Given $a_n\in\lmA$, choose a finitely supported family $(w^{(n)}_s)_s$ in $W$ with $a_n-\sum_sw^{(n)}_sb_s\in p\lmA$ ($W\to k$ is
onto), and let $a_{n+1}$ be the unique element with $pa_{n+1}=a_n-\sum_sw^{(n)}_sb_s$ ($\lmA$ has no $p$-torsion). Then
$a=\sum_{n<k}p^n\sum_sw^{(n)}_sb_s+p^ka_k$ for every $k$. Put $c_s=\sum_np^nw^{(n)}_s\in W$ ($W$ is $p$-adically complete). For $s$ outside the finite set
$\bigcup_{n<k}\{s:w_s^{(n)}\ne0\}$, $c_s\in p^kW$; this gives (i). For finite $\Sigma'\supseteq\Sigma_k(c)$:
$a-\sum_{s\in\Sigma'}c_sb_s=p^ka_k-\sum_{s\in\Sigma'}\bigl(\sum_{n\ge k}p^nw^{(n)}_s\bigr)b_s+\sum_{s\notin\Sigma'}\bigl(\sum_{n<k}p^nw^{(n)}_s\bigr)b_s$, a finite sum
in which every term lies in $p^k\lmA$ (for $s\notin\Sigma'$, $\sum_{n<k}p^nw^{(n)}_s=c_s-\sum_{n\ge k}p^nw^{(n)}_s\in p^kW$).
\emph{Uniqueness.} Let $(c_s)$, $(c'_s)$ be expansions of $a$ and $d_s=c_s-c'_s$, not all zero. By (i) for both, for each $k$ only finitely many $d_s\notin p^kW$; so
$m=\min_sv_p(d_s)$ exists. With $k=m+1$ and $\Sigma'=\Sigma_k(c)\cup\Sigma_k(c')$, (ii) gives $\sum_{s\in\Sigma'}d_sb_s\in p^{m+1}\lmA$. Writing $d_s=p^me_s$,
$\sum_{s\in\Sigma'}e_sb_s\in p\lmA$ ($\lmA$ has no $p$-torsion), so $\bar e_s=0$ in $k$ for $s\in\Sigma'$, i.e.\ $d_s\in p^{m+1}W$ there; for $s\notin\Sigma'$,
$d_s\in p^{m+1}W$ by definition of $\Sigma'$. This contradicts the choice of $m$.
Let $c_s(a)$ be the unique expansion. If $(c_s)$, $(c'_s)$ are expansions of $a$, $a'$ and $\omega\in W$, then $(c_s+c'_s)$ and $(\omega c_s)$ are expansions of
$a+a'$ and $\omega a$: (i) is clear, and for (ii) with $\Sigma'\supseteq\Sigma_k(c+c')$ apply (ii) for $a,a'$ on $\Sigma''=\Sigma'\cup\Sigma_k(c)\cup\Sigma_k(c')$
and note $c_s+c'_s\in p^kW$ on $\Sigma''\smallsetminus\Sigma'$. By uniqueness, $c_s$ is $W$-linear, and $c_s(p^ka')=p^kc_s(a')$, which is (iii).
\end{proof}

\subsection{Passage to the limit}\label{p8:lim:sec:pass}
\begin{proposition}[\GeometryTag{HOD}\,\NumberTag{LIN}\enspace Passage to the limit]\label{p8:lim:prop:pass}
Let $M$, $N$, $N'_k$ \textup{(}$k\ge0$\textup{)} be $\lmA$-modules, $N$ free of finite rank, $Q\colon M\to N$ and $Q'_k\colon M\to N'_k$ $\lmA$-linear, and
$D\subseteq N$, $D'_k\subseteq N'_k$ $W$-submodules, such that:
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item if $Q'_k(v)=0$, then $Q(v)\in p^kN$;
\item $\lmA\otimes_WD'_k\to N'_k$, $a\otimes d\mapsto ad$, is injective;
\item if $k\le m$ and $Q'_m(v)\in D'_m$, then $Q'_k(v)\in D'_k$;
\item if $z\in N$ and for every $k$ there is $v$ with $Q'_k(v)\in D'_k$ and $Q(v)-z\in p^kN$, then $z\in D$;
\item $D$ is free of finite rank over $W$, and $v\in N$, $p^kv\in D$ imply $v\in D$.
\end{enumerate}
If $x\in M$ lies, for every $k$, in the $\lmA$-span of $Q_k'^{-1}(D'_k)$, then $Q(x)$ lies in the $\lmA$-span of $D$.
\end{proposition}
\begin{proof}
$\lmA$ is $p$-adically separated and complete (\xlab{p7:gf:amax}(c)), hence so are $N\cong\lmA^n$ and $\lmA\otimes_WD\cong\lmA^{s}$; and $p^kN$ is closed in $N$.
For each $k$ write $x=\sum_{i\in I_k}\beta_{k,i}y_{k,i}$, $I_k$ finite, $\beta_{k,i}\in\lmA$, $Q'_k(y_{k,i})\in D'_k$. Let $(b_s,c_s)$ be as in \cref{p8:lim:lem:onb} and
put $U_{s,k}=\sum_ic_s(\beta_{k,i})y_{k,i}\in M$ ($W$ acting through $\lmA$). Then $Q'_k(U_{s,k})\in D'_k$.

\emph{Compatibility.} Let $k\le m$. By (P3), $Q'_k(y_{m,i})\in D'_k$. The elements $\sum_i\beta_{k,i}\otimes Q'_k(y_{k,i})$ and $\sum_i\beta_{m,i}\otimes Q'_k(y_{m,i})$
of $\lmA\otimes_WD'_k$ both map to $Q'_k(x)$ in $N'_k$, so they are equal by (P2). The $W$-linear map $\lmA\otimes_WD'_k\to D'_k$, $a\otimes d\mapsto c_s(a)d$, sends
them to $Q'_k(U_{s,k})$ and $Q'_k(U_{s,m})$. Hence $Q'_k(U_{s,k}-U_{s,m})=0$, and by (P1) $Q(U_{s,k})-Q(U_{s,m})\in p^kN$.

\emph{The limits $z_s$.} So $(Q(U_{s,k}))_k$ is Cauchy and converges to some $z_s\in N$ with $Q(U_{s,k})-z_s\in p^kN$ for all $k$; by (P4) (with $v=U_{s,k}$),
$z_s\in D$.

\emph{Supports.} Let $\Sigma_k=\bigcup_{k'\le k}\bigcup_{i\in I_{k'}}\Sigma_{k'}(\beta_{k',i})$, finite and increasing in $k$. For $s\notin\Sigma_k$ all $c_s(\beta_{k,i})\in p^kW$, so
$U_{s,k}\in p^kM$, $Q(U_{s,k})\in p^kN$, $z_s\in p^kN$, and by (P5) $z_s\in p^kD$.

\emph{The element $\omega$.} Put $\omega_k=\sum_{s\in\Sigma_k}b_s\otimes z_s\in\lmA\otimes_WD$. For $k\le m$, $\omega_m-\omega_k=\sum_{s\in\Sigma_m\smallsetminus\Sigma_k}b_s\otimes z_s
\in p^k(\lmA\otimes_WD)$, as such $s$ are not in $\Sigma_k$. So $\omega_k\to\omega$ with $\omega-\omega_k\in p^k(\lmA\otimes_WD)$. Let $\iota\colon\lmA\otimes_WD\to N$,
$a\otimes d\mapsto ad$; its image is the $\lmA$-span of $D$.

\emph{$Q(x)=\iota(\omega)$.} Fix $k$. As $Q$ is $\lmA$-linear (hence $W$-linear),
\[
\textstyle Q(x)=\sum_i\Bigl(\beta_{k,i}-\sum_{s\in\Sigma_k}c_s(\beta_{k,i})b_s\Bigr)Q(y_{k,i})+\sum_{s\in\Sigma_k}b_s\,Q(U_{s,k}).
\]
The first sum lies in $p^kN$ by \cref{p8:lim:lem:onb}(ii) ($\Sigma_k\supseteq\Sigma_k(\beta_{k,i})$); $Q(U_{s,k})-z_s\in p^kN$; and $\sum_{s\in\Sigma_k}b_sz_s=\iota(\omega_k)
\equiv\iota(\omega)$ modulo $p^kN$. Hence $Q(x)-\iota(\omega)\in\bigcap_kp^kN=0$.
\end{proof}

\subsection{Images of the group ring}\label{p8:lim:sec:image}
$\lmZG$ is the group ring of $G_E$ as an abstract group. A continuous $\rho\colon G_E\to\GL_n(\lmQp)$ is extended $\Z_p$-linearly to a ring homomorphism
$\rho\colon\lmZG\to M_n(\lmQp)$.
\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\,\AnalysisTag{REP}\enspace Images]\label{p8:lim:lem:image}
Let $X_1,\dots,X_q$ be continuous representations $X_s\colon G_E\to\GL_{n_s}(\lmQp)$, $\pi\colon\lmZG\to\prod_sM_{n_s}(\lmQp)$, $y\mapsto(X_s(y))_s$, and
$T=\pi(\lmZG)$. Let $\kappa\colon D_B\to\Z_p^\times$ be a continuous character, and $X_s^\natural(g)=\kappa(g)X_s(g)$ for $g\in D_B$.
\textup{(a)} $T$ is a subring, free of finite rank as a $\Z_p$-module, and $\pi\colon\lmZG\to T$ is a surjective ring homomorphism.
\textup{(b)} With $g\in D_B$ acting by $x\mapsto\pi(\kappa(g)[g])\,x$, $T$ is a $D_B$-lattice.
\textup{(c)} If every $X^\natural_s$ is crystalline at $(B,e,j)$ and all its jumps at $(B,e,j)$ and all $g\in G_{\Q_p}$ lie in a set $J\subseteq\Z$, then $T$ is
crystalline and its jumps lie in $J$.
\end{lemma}
\begin{proof}
By \cref{p8:ld:lem:descent} (for the compact group $G_E$), there are finite extensions $L_s$ of $\Q_p$ with integers $\cO_s$ and $P_s\in\GL_{n_s}(L_s)$
(a basis of an $X_s(G_E)$-stable $\cO_s$-lattice) with $X'_s=P_s^{-1}X_sP_s$ taking values in $\GL_{n_s}(\cO_s)$. Let $\Lambda=\prod_sM_{n_s}(\cO_s)$ and
$\iota\colon\prod_sM_{n_s}(\lmQp)\to\prod_sM_{n_s}(\lmQp)$, $(m_s)\mapsto(P_s^{-1}m_sP_s)$, a ring automorphism. Then $\iota(\pi(y))=(X'_s(y))_s\in\Lambda$.
(a) $\iota(T)\subseteq\Lambda$, and $\Lambda$ is free of finite rank over $\Z_p$; so $\iota(T)\cong T$ is finitely generated and torsion-free, hence free. $\pi$ is a ring
homomorphism, so its image is a subring.
(b) $g\mapsto\pi(\kappa(g)[g])=(\kappa(g)X_s(g))_s$ is multiplicative; the action is $\Z_p$-linear; it is continuous because $T\cong\iota(T)\subseteq\Lambda$ carries the
topology induced from $\Lambda$ (stacked bases) and $g\mapsto(\kappa(g)X'_s(g))_s$ is continuous.
(c) Let $D_B$ act on $\Lambda$ by left multiplication with $(\kappa(g)X'_s(g))_s$. Then $\iota\colon T\to\Lambda$ is $D_B$-equivariant, and
$\Lambda=\bigoplus_s\bigoplus_{c=1}^{n_s}\cO_s^{n_s}$ (columns), the $c$-th column summand of index $s$ being $\cO_s^{n_s}$ with $D_B$ acting through $\kappa X'_s$. The
representation $\kappa X'_s$ on $\lmQp^{n_s}$ is isomorphic (by $P_s$) to $X_s^\natural$, so it is crystalline at $(B,e,j)$ with jumps in $J$ at every $g$. By
\cref{p8:lim:lem:scalars} each summand $\cO_s^{n_s}$ is a crystalline $D_B$-lattice with jumps in $J$; by \cref{p8:lim:lem:sub}(a) so is $\Lambda$, and by
\cref{p8:lim:lem:sub}(b) so is $\iota(T)\cong T$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Traces define the $p$-adic topology]\label{p8:lim:lem:tracetop}
Let $\rho\colon G_E\to\GL_m(\lmQp)$ be continuous with non-degenerate trace form \textup{(}\textup{(At2)} of \cref{p8:def:attached}\textup{)} and $T=\rho(\lmZG)$. For
every $k\ge0$ there is $\varepsilon_k>0$ such that every $x\in T$ with $|\tr(x\rho(g))|\le\varepsilon_k$ for all $g\in G_E$ lies in $p^kT$.
\end{lemma}
\begin{proof}
By \cref{p8:lim:lem:image}(a) $T$ is free; let $x_1,\dots,x_N$ be a basis ($N=0$ is trivial). $\rho(G_E)$ is compact, so $C=\sup_{a,g}|\tr(x_a\rho(g))|<\infty$. For
$\alpha\in\Z_p^N$ put $F(\alpha)=\sup_{g}|\sum_a\alpha_a\tr(x_a\rho(g))|$; by the ultrametric inequality $|F(\alpha)-F(\beta)|\le C\max_a|\alpha_a-\beta_a|$, so $F$ is
continuous. If $F(\alpha)=0$, then $x=\sum_a\alpha_ax_a$ lies in the $\lmQp$-span $A_\rho$ of $\rho(G_E)$ and $\tr(xb)=0$ for all $b\in A_\rho$ (true on the spanning set
$\rho(G_E)$); by (At2) $x=0$, so $\alpha=0$. For $k=0$ there is nothing to prove. For $k\ge1$ the set $\Z_p^N\smallsetminus(p^k\Z_p)^N$ is compact (closed in $\Z_p^N$) and non-empty, and $F>0$ on it; let
$\varepsilon_k$ be half the minimum of $F$ there. If
$x=\sum_a\alpha_ax_a$ has $|\tr(x\rho(g))|\le\varepsilon_k$ for all $g$, then $F(\alpha)<2\varepsilon_k$, so $\alpha\in(p^k\Z_p)^N$ and $x\in p^kT$.
\end{proof}

\subsection{The crystalline limit theorem}\label{p8:lim:sec:main}
\begin{theorem}[\GeometryTag{HOD}\enspace Crystalline limit]\label{p8:lim:thm:main}
Let $(e,j)$ be a local datum at a place $B$ of $\Qbar$ above $w\mid p$, $\kappa\colon D_B\to\Z_p^\times$ a continuous character, and $h\ge0$. For a continuous
$X\colon G_E\to\GL_n(\lmQp)$ put $X^\natural(g)=\kappa(g)X(g)$, $g\in D_B$. Let $\rho\colon G_E\to\GL_m(\lmQp)$ be continuous with non-degenerate trace form, and
$(X_{\eta,i})_{\eta\in H,\,i\in I_\eta}$ continuous representations of $G_E$, with $H$ any set and every $I_\eta$ finite, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every $X^\natural_{\eta,i}$ is crystalline at $(B,e,j)$, with all jumps at $(B,e,j)$ and all $g\in G_{\Q_p}$ in $[0,2h]$;
\item for every $\varepsilon>0$ there is $\eta\in H$ such that $|\tr\rho(y)|\le\varepsilon$ for every $y\in\lmZG$ with $X_{\eta,i}(y)=0$ for all $i\in I_\eta$.
\end{enumerate}
Then $\rho^\natural$ is crystalline at $(B,e,j)$.
\end{theorem}
\begin{proof}
\emph{Step 1: lattices.} For $g\in D_B$ let $w(g)=\kappa(g)[g]\in\lmZG$; $w$ is multiplicative. Let $T=\rho(\lmZG)$ and $q=\rho\colon\lmZG\to T$; by
\cref{p8:lim:lem:image}(a),(b) (for the single representation $\rho$), $T$ is a $D_B$-lattice with $g$ acting by $x\mapsto q(w(g))x$. Choose $\varepsilon_k$ as in
\cref{p8:lim:lem:tracetop} for $\rho$, and by (ii) choose $\eta_k\in H$ with $|\tr\rho(y)|\le\varepsilon_k$ whenever $X_{\eta_k,i}(y)=0$ for all $i\in I_{\eta_k}$. Let
$\pi_k\colon\lmZG\to\prod_{l\le k}\prod_{i\in I_{\eta_l}}M(\lmQp)$, $y\mapsto(X_{\eta_l,i}(y))_{l\le k,i}$, and $T'_k=\pi_k(\lmZG)$, with $g\in D_B$ acting by
$x\mapsto\pi_k(w(g))x$. By \cref{p8:lim:lem:image} and (i), $T'_k$ is a crystalline $D_B$-lattice with all jumps in $[0,2h]$.

\emph{Step 2: kernels.} Let $y\in\lmZG$ with $\pi_k(y)=0$. Then $X_{\eta_l,i}(y)=0$ for all $l\le k$ and $i$, so $\pi_l(y)=0$ for $l\le k$. For $g\in G_E$,
$X_{\eta_k,i}(y[g])=X_{\eta_k,i}(y)X_{\eta_k,i}(g)=0$, so $|\tr(q(y)\rho(g))|=|\tr\rho(y[g])|\le\varepsilon_k$ for all $g$, and $q(y)\in p^kT$ by
\cref{p8:lim:lem:tracetop}. Put $M=\lmA\otimes_{\Z_p}\lmZG$, $N=\lmA\otimes T$, $N'_k=\lmA\otimes T'_k$, $Q=1\otimes q$, $Q'_k=1\otimes\pi_k$. The sequence
$0\to\ker\pi_k\to\lmZG\to T'_k\to0$ splits ($T'_k$ is free), so $\ker Q'_k=\lmA\otimes\ker\pi_k$; hence
\[
Q'_k(v)=0\ \Longrightarrow\ Q(v)\in p^kN\ \text{and}\ Q'_l(v)=0\ \text{for all }l\le k. \tag{$\ast$}
\]

\emph{Step 3: the hypotheses of \cref{p8:lim:prop:pass}.} Let $g\in D_B$ act on $M$ by $\sigma_g(a\otimes y)=g(a)\otimes w(g)y$, on $N$ and $N'_k$ as on $\lmA\otimes(\text{lattice})$
(\cref{p8:lim:def:lattice}). As $q$ and $\pi_k$ are ring homomorphisms, $Q\circ\sigma_g=g\circ Q$ and $Q'_k\circ\sigma_g=g\circ Q'_k$. Let $D=D(T)$ and $D'_k=D(T'_k)$
(\cref{p8:lim:lem:inv}). (P1) is $(\ast)$; (P2) and (P5) are \cref{p8:lim:lem:inv}(b); $N$ is free of finite rank. (P3): if $Q'_m(v)\in D'_m$, then
$Q'_m(\sigma_gv-v)=0$ for all $g$, so by $(\ast)$ $Q'_k(\sigma_gv-v)=0$, i.e.\ $Q'_k(v)\in D'_k$. (P4): let $z$ and, for given $k$, $v$ be as there. For $g\in D_B$,
$Q'_k(\sigma_gv-v)=0$, so $g(Q(v))-Q(v)=Q(\sigma_gv-v)\in p^kN$ by $(\ast)$, and
$g(z)-z=\bigl(g(Q(v))-Q(v)\bigr)-g\bigl(Q(v)-z\bigr)+\bigl(Q(v)-z\bigr)\in p^kN$. This holds for every $k$, so $g(z)=z$ and $z\in D$.

\emph{Step 4: the uniform period.} Let $\delta$ be as in \cref{p8:lim:thm:unif} for $K$ and $h$; it does not depend on $k$. By \cref{p8:lim:thm:unif} for $T'_k$,
$\delta\otimes1_{T'_k}=\sum_ja_jd_j$ with $a_j\in\lmA$, $d_j\in D'_k$. $Q'_k$ is surjective; choose $v_j$ with $Q'_k(v_j)=d_j$. Then $\delta\otimes1-\sum_ja_jv_j\in\ker Q'_k
\subseteq Q_k'^{-1}(D'_k)$ ($0\in D'_k$), so $x:=\delta\otimes1\in M$ lies in the $\lmA$-span of $Q_k'^{-1}(D'_k)$, for every $k$.

\emph{Step 5: the limit.} By \cref{p8:lim:prop:pass}, $Q(x)=\delta\otimes1_T$ lies in the $\lmA$-span of $D$ ($1_T=q(1)$ is the identity matrix).

\emph{Step 6: conclusion.} Let $V=\lmQp^m$ with $D_B$ acting through $\rho^\natural$. For $v\in V$ the $\Z_p$-linear map $T\to V$, $x\mapsto xv$, is $D_B$-equivariant
($q(w(g))xv=\kappa(g)\rho(g)xv=\rho^\natural(g)(xv)$), so $\lmA\otimes T\to\Bmax\otimes_{\Z_p}V$, $a\otimes x\mapsto a\otimes xv$, is equivariant and maps $D$ into
$(\Bmax\otimes V)^{D_B}$; it maps $\delta\otimes1_T$ to $\delta\otimes v$. So $\delta\otimes v$ lies in the $\Bmax$-span of $(\Bmax\otimes V)^{D_B}$, and so does
$1\otimes v$, $\delta$ being a unit of $\Bmax$. The elements $1\otimes v$ span $\Bmax\otimes V$; hence $\rho^\natural$ is crystalline at $(B,e,j)$.
\end{proof}

\subsection{Limits of traces at a place above $\ell$}\label{p8:lim:sec:cor}
\begin{corollary}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Trace limits are crystalline]\label{p8:lim:cor:trace}
Let $(e,j)$ be a local datum at $B$ above $w\mid\ell$, $d\ge0$, $\rho\colon G_E\to\GL_m(\Qlbar)$ continuous with non-degenerate trace form, and
$(\rho_{\eta,i})_{\eta\in H,\,i\in I_\eta}$ continuous representations of $G_E$ \textup{(}$I_\eta$ finite\textup{)}, each crystalline at $(B,e,j)$ with all jumps at $(B,e,j)$
and all $g\in G_{\Ql}$ in $[-d,d]$. Let $a_{\eta,i}\in\Qlbar$ be such that for every $\varepsilon>0$ there is $\eta$ with
$\bigl|\tr\rho(g)-\sum_{i\in I_\eta}a_{\eta,i}\tr\rho_{\eta,i}(g)\bigr|\le\varepsilon$ for all $g\in G_E$. Then $\rho$ is crystalline at $(B,e,j)$.
\end{corollary}
\begin{proof}
Let $\kappa=\chi^{-d}$ on $D_B$ (continuous, values in $\Z_\ell^\times$). By \cref{p8:lim:lem:twist}(c), $\rho_{\eta,i}^\natural=\rho_{\eta,i}(-d)$ is crystalline with jumps in
$[0,2d]$: (i) of \cref{p8:lim:thm:main} holds with $h=d$. (ii): given $\varepsilon$, take $\eta$ as in the hypothesis. If $y=\sum_gc_g[g]$ ($c_g\in\Z_\ell$, finitely many
non-zero) has $\rho_{\eta,i}(y)=0$ for all $i$, then $\tr\rho(y)=\sum_gc_g\bigl(\tr\rho(g)-\sum_ia_{\eta,i}\tr\rho_{\eta,i}(g)\bigr)$, of absolute value $\le\varepsilon$ as
$|c_g|\le1$. By \cref{p8:lim:thm:main}, $\rho^\natural=\rho(-d)$ is crystalline, and so is $\rho$ (\cref{p8:lim:lem:twist}(c)).
\end{proof}
In \cref{p8:sc:thm:split} the $\rho_{\eta,i}$ are seed representations (\cref{p8:sd9:thm:seed}(b)) and all have the jumps $J_\sigma(\kappa)$ at the embeddings inducing the requested
place; so $d=\max\{|u|:u\in J_\sigma(\kappa),\ \sigma\}$ serves. The formal proof's version also allows instead finitely many $\eta$; then the jumps of the finitely
many potentially crystalline $\rho_{\eta,i}$ are finitely many (\cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}: $N$ jumps at each $\gamma$, depending on $\gamma$ only
through its restriction to a finite extension), so a $d$ exists as well.
\emph{Obligations for the split case.} The limit $\rho$ (continuous, with (At2)) is constructed in \cref{p8:ps:thm:limit,p8:sc:prop:attached}. \Cref{p8:lt:lem:bound} also
needs an integer $d$ bounding the jumps of $\rho$ as well as those of the $\rho_{\eta,i}$; it
follows from \cref{p8:lim:cor:trace} ($\rho$ is crystalline at $(B,e,j)$) and \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}.

\subsection{Remarks}\label{p8:lim:sec:remarks}
\begin{remark}[Liu's theorem as an alternative for crystalline limits]\label{p8:lim:rem:lit}
(1) That limits of crystalline representations with Hodge--Tate weights in a fixed interval are crystalline is a conjecture of Fontaine. Berger proved it for
$K$ absolutely unramified (L.~Berger, \emph{Limites de repr\'esentations cristallines}, author's version (35~pp.) held, Introduction, Th\'eor\`eme~1, p.~2, with $F$
the fraction field of $W(k)$, $k$ perfect; published in Compos.\ Math.\ 140 (2004), 1473--1498, as listed in \cite[{ref.~[2], p.~673}]{Liu2007}; the arXiv version
math/0201262v2 states the result in a different form, Conjecture~0.1, p.~2), and Liu in general \cite{Liu2007}: by its Introduction, p.~633, the paper proves
Conjecture~1.0.1 there (for a fixed integer $r>0$) ``without any restriction'' (any
$p$, any finite $K/\Q_p$; the case $p=2$ in \S8, pp.~672--673): a finite free $\Z_p$-representation $T$ of $G_K$ has $T\otimes\Q_p$ crystalline with Hodge--Tate weights in
$\{0,\dots,r\}$ if and only if each $T/p^nT$ is a quotient of two $G_K$-stable lattices in a crystalline representation with Hodge--Tate weights in $\{0,\dots,r\}$.
(2) Here $E\supseteq\mu_{5040}$ is ramified above $2,3,5,7$, so Berger's theorem does not cover all $\ell$. Liu's theorem does, and Step~2 of the proof of
\cref{p8:lim:thm:main} shows exactly its hypothesis: $T/p^kT$ is the quotient of the lattice $T'_k$ by the $D_B$-stable lattice $\ker(T'_k\to T/p^kT)$, and
$T'_k[1/p]$ is crystalline.
So \cref{p8:lim:thm:main} also follows from Steps~1--2, Liu's theorem and Step~6 (which passes from the lattice $T$ to $\rho^\natural$), after twisting $T$ and
every $T'_k$ by $\chi^{2h}$ and taking $r=\max(2h,1)$, provided one bridges Liu's convention (he reads the weights of $V$ on
$D_{\rm st}(V):=D^*_{\rm st}(V^\vee)$, $D^*_{\rm st}$ the covariant functor, p.~656, so that $\Z_p(1)$ has weight $1$) with the jumps used here ($\Z_p(1)$ has the jump $-1$, Part~VII,
\xlab{def:p7l-jumps}); weights in $\{0,\dots,r\}$ correspond to jumps in $[-r,0]$, and one would twist by $\chi^{d}$ instead of $\chi^{-d}$ in \cref{p8:lim:cor:trace}.
\TheDocumentCap{} follows the formal proof's argument, which uses only Part~VII's frame theorem; the formal proof's header names Liu's theorem as the source of the statement.
The route through Liu is a closed alternative (both sources opened).
(3) The uniform period bound is a form of ``Dwork's trick''; its proof here is Part~VII's frame and radius lemma.
\end{remark}

\begin{remark}[Correspondence with the formal proof]\label{p8:lim:rem:corr}
\Cref{p8:lim:thm:main} specialises the formal proof's statement to the group and twist used here. \Cref{p8:lim:thm:unif} uses the frame of Part~VII (\xlab{p7:gf:F12}) after twisting, whereas the formal proof uses a period matrix for a one-sided jump interval; the resulting constants differ. In \cref{p8:lim:lem:inv}, independence follows here from the regularity lemma and finiteness from a non-zero minor; the formal proof uses saturated submodules and a rank criterion. The formal proof works with lattices over a coefficient ring and all embeddings at once, while \cref{p8:lim:lem:sub,p8:lim:lem:scalars} use $\Z_p$-lattices. Here the filter argument makes an explicit sequence choice, and \cref{p8:lim:lem:onb} proves the basis result that the formal proof imports.
\end{remark}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lmA}{A_{\max}}
\providecommand{\lmAinf}{A_{\inf}}
\providecommand{\lmBp}{B^{+}}
\providecommand{\lmQp}{\overline{\Q}_p}
\providecommand{\lmCp}{\C_p}
\providecommand{\lmZG}{\Z_p[G_E]}
\newcommand{\ltBdRp}{B^+_{\rm dR}}
\newcommand{\ltmult}{\operatorname{mult}}
\newcommand{\ltF}{\mathcal F}

\section{Local conditions from $\ell$-adic trace limits}\label{p8:lt:sec}

For a continuous $\rho$ with non-degenerate trace form whose trace is a uniform limit, along a proper filter, of linear combinations of traces of representations that are good at a place $B$ and (above $\ell$) have uniformly bounded jumps: $\rho$ is good at $B$ (unramified off $\ell$, by the non-degeneracy of the trace form; crystalline above $\ell$, by \cref{p8:lim:cor:trace}); the multiplicity of every jump of $\rho$ is the limit of the corresponding combinations of multiplicities (\cref{p8:lt:thm:jumps}); and a polynomial kills an element for $\rho$ when killing polynomials of the approximants converge to it in the trace-weighted sense (\cref{p8:lt:prop:off}, \cref{p8:lt:thm:kills}). \Cref{p8:lt:thm:clauses} collects these: together with \cref{p8:lim:cor:trace} it is the local clauses used in the assembly. The limit representation and convergence hypotheses are supplied by the approximating-monoid and assembly sections (\cref{p8:ps:sec,p8:sc:sec}); this section uses the crystalline-limit result \cref{p8:lim:cor:trace} and the local-data results of \cref{p8:ld:sec}. The bounded-jumps hypothesis \ref{p8:lt:TB} covers both alternative approximant hypotheses.

\subsection{Setting: trace limits along a filter}\label{p8:lt:sec:setting}
We keep the conventions of \S\ref{p8:lim:sec:setting}: \emph{$p$ denotes the prime $\ell$}, so $\Qlbar=\lmQp$, $\Z_\ell=\Z_p$, $\Cl=\lmCp$, and
$\chi$ is the $p$-adic cyclotomic character. For a continuous $X\colon G_E\to\GL_n(\lmQp)$ we write $X(y)\in M_n(\lmQp)$ for $y\in\lmZG$, the
$\Z_p$-linear extension (\S\ref{p8:lim:sec:image}); $X(yy')=X(y)X(y')$. The absolute value of $\lmQp$ extends to $\lmCp$, and every $g\in G_{\Q_p}$
preserves it (proof of \cref{p8:ld:prop:localdata}(a), ``The image''); so for $\gamma=g|_{\lmQp}$, $|\gamma(a)|=|a|$.

A \emph{proper filter} on a set $H$ is a non-empty family $\ltF$ of non-empty subsets of $H$ closed under finite intersections and supersets. For
functions $f_\eta,f\colon X\to\lmQp$ ($\eta\in H$), $f_\eta\to f$ \emph{uniformly on $X$ along $\ltF$} if for every $\varepsilon>0$ the set of $\eta$ with
$|f_\eta(x)-f(x)|\le\varepsilon$ for all $x\in X$ lies in $\ltF$; for $X$ a point this is convergence along $\ltF$. Limits along a proper filter are unique
(two balls of radius $\varepsilon<|a-a'|/2$ around distinct limits $a,a'$ would give disjoint members). The multiplicity of the jump $u$ of a
representation $r$ of $D_B$ at a local datum $(e,j)$ and $g\in G_{\Q_p}$ is written $\ltmult_u(r;g)$ ($=\dim_{\lmQp}\mathcal H_u(V,g|_{\lmQp})$,
\cref{p8:ld:def:local}(iii), $V$ the space of $r$); $(e,j)$ is fixed in each statement and suppressed from the notation.

\begin{definition}[Trace limits]\label{p8:lt:def:tl}
A \emph{trace limit} consists of: a continuous $\rho\colon G_E\to\GL_m(\lmQp)$ with non-degenerate trace form ((At2) of \cref{p8:def:attached}); a set $H$
with a proper filter $\ltF$; for each $\eta\in H$ a finite set $I_\eta$, continuous $\rho_{\eta,i}\colon G_E\to\GL_{n_{\eta,i}}(\lmQp)$ and
$a_{\eta,i}\in\lmQp$ ($i\in I_\eta$); such that
\begin{enumerate}[label=\textup{(TL)}]
\item\label{p8:lt:TL} $\sum_{i\in I_\eta}a_{\eta,i}\tr\rho_{\eta,i}(g)\to\tr\rho(g)$ uniformly on $G_E$ along $\ltF$.
\end{enumerate}
For a place $B$ of $\Qbar$ above a finite place $w$ of $E$ we consider the conditions:
\begin{enumerate}[label=\textup{(T\Alph*)}]
\setcounter{enumi}{6}
\item\label{p8:lt:TG} every $\rho_{\eta,i}$ is \emph{good at $B$}: if $w\nmid p$, $\rho_{\eta,i}(I_B)=1$; if $w\mid p$, $\rho_{\eta,i}$ is crystalline at every local
datum at $B$;
\end{enumerate}
\begin{enumerate}[label=\textup{(TB)}]
\item\label{p8:lt:TB} if $w\mid p$: for every local datum $(e,j)$ at $B$ there is $d\ge0$ such that every jump of every $\rho_{\eta,i}$ at $(B,e,j)$ and every
$g\in G_{\Q_p}$ lies in $[-d,d]$.
\end{enumerate}
\end{definition}
In \cref{p8:sc:prop:compat}, $H=(0,\infty)$, $\ltF$ is the filter of the sets containing some
$(0,\eta_0)$, the $\rho_{\eta,i}$ are seed representations, and all have the same jumps: the formal proof uses the common-jumps alternative in its second
branch, ``the same multisets $J_\sigma$ for all $(\eta,i)$'' . This implies \ref{p8:lt:TB}: at a local datum $(e,j)$ and $g\in G_{\Q_p}$
the jumps are $J_{\sigma_{e,g}}$, and $E$ has finitely many complex embeddings $\sigma$, so $d=\max\{|u|:u\in J_\sigma,\ \sigma\}$ serves. the formal proof's first
branch (finitely many $\eta$) implies it as well, by \cref{p8:lt:lem:bound} below applied to the finitely many $\rho_{\eta,i}$ (crystalline by \ref{p8:lt:TG}).

\begin{lemma}[\NumberTag{GAL}\enspace Uniformity on the group ring]\label{p8:lt:lem:ring}
Let $b,c_{\eta,i}\in\lmQp$ with $\sum_ia_{\eta,i}c_{\eta,i}\tr\rho_{\eta,i}(g)\to b\tr\rho(g)$ uniformly on $G_E$ along $\ltF$. For every $\varepsilon>0$ the set of
$\eta$ such that $\bigl|b\tr\rho(y)-\sum_ia_{\eta,i}c_{\eta,i}\tr\rho_{\eta,i}(y)\bigr|\le\varepsilon$ for \emph{all} $y\in\lmZG$ lies in $\ltF$.
\end{lemma}
\begin{proof}
Take $\eta$ in the member of $\ltF$ given by the hypothesis for $\varepsilon$. For $y=\sum_gc_g[g]$ ($c_g\in\Z_p$, finitely many non-zero), the difference is
$\sum_gc_g\bigl(b\tr\rho(g)-\sum_ia_{\eta,i}c_{\eta,i}\tr\rho_{\eta,i}(g)\bigr)$, of absolute value $\le\varepsilon$ by the ultrametric inequality, as $|c_g|\le1$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Linear relations pass to the limit]\label{p8:lt:lem:rel}
Let $S$ be a finite set and, for $l\in S$, $b_l\in\lmQp$ and $c_l(\eta,i)\in\lmQp$ with
$\sum_ia_{\eta,i}c_l(\eta,i)\tr\rho_{\eta,i}(g)\to b_l\tr\rho(g)$ uniformly on $G_E$ along $\ltF$. Let $y_{\eta,l}\in\lmZG$ \textup{(}$\eta\in H$, $l\in S$\textup{)} satisfy
$\sum_{l\in S}c_l(\eta,i)\,\rho_{\eta,i}(y_{\eta,l})=0$ for all $\eta$ and $i\in I_\eta$, and let $M\in M_m(\lmQp)$ with $\sum_{l\in S}b_l\,\rho(y_{\eta,l})=M$ for all
$\eta$. Then $M=0$.
\end{lemma}
\begin{proof}
$M=\sum_lb_l\rho(y_{\eta_0,l})$ (any $\eta_0\in H$; $H\ne\emptyset$) lies in the $\lmQp$-span $A_\rho$ of $\rho(G_E)$. Fix $g\in G_E$ and $\varepsilon>0$. By
\cref{p8:lt:lem:ring} (for each $l$, with $c_{\eta,i}=c_l(\eta,i)$, $b=b_l$) and the closure of $\ltF$ under finite intersections, there is $\eta$ (members of $\ltF$
are non-empty) such that $e_l:=b_l\tr\rho(y_{\eta,l}[g])-\sum_ia_{\eta,i}c_l(\eta,i)\tr\rho_{\eta,i}(y_{\eta,l}[g])$ has $|e_l|\le\varepsilon$ for all $l\in S$. Now
\[
\textstyle\sum_le_l=\tr\Bigl(\sum_lb_l\rho(y_{\eta,l})\rho(g)\Bigr)-\sum_ia_{\eta,i}\tr\Bigl(\sum_lc_l(\eta,i)\rho_{\eta,i}(y_{\eta,l})\,\rho_{\eta,i}(g)\Bigr)=\tr(M\rho(g))-0 ,
\]
so $|\tr(M\rho(g))|\le\varepsilon$. Hence $\tr(M\rho(g))=0$ for all $g$, so $\tr(Ma)=0$ for $a\in A_\rho$, and $M=0$ by (At2).
\end{proof}

\subsection{Places off $p$}\label{p8:lt:sec:off}
\begin{proposition}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace Unramified limits; killing polynomials off $p$]\label{p8:lt:prop:off}
Let $(\rho,(\rho_{\eta,i}),(a_{\eta,i}),\ltF)$ be a trace limit.
\textup{(a)} If $B$ lies above $w\nmid p$ and \ref{p8:lt:TG} holds, then $\rho(I_B)=1$.
\textup{(b)} Let $s\in G_E$, $n\ge1$, and $P,Q_{\eta,i}\in\lmQp[X]$ of degree $<n$ with $Q_{\eta,i}(\rho_{\eta,i}(s))=0$ for all $\eta,i$, such that for every $l<n$
\[
\textstyle\sum_ia_{\eta,i}\,c_l(Q_{\eta,i})\,\tr\rho_{\eta,i}(g)\ \to\ c_l(P)\,\tr\rho(g)\quad\text{uniformly on $G_E$ along $\ltF$}\tag{TL$_l$}
\]
\textup{(}$c_l$ the coefficient of $X^l$\textup{)}. Then $P(\rho(s))=0$.
\end{proposition}
\begin{proof}
(a) Let $s\in I_B$. Apply \cref{p8:lt:lem:rel} with $S=\{0\}$, $b_0=1$, $c_0=1$ (the convergence is \ref{p8:lt:TL}), $y_{\eta,0}=[s]-[1]$: $\rho_{\eta,i}(y_{\eta,0})=\rho_{\eta,i}(s)-1=0$
by \ref{p8:lt:TG}, and $M=\rho(s)-1$. So $\rho(s)=1$.
(b) Apply \cref{p8:lt:lem:rel} with $S=\{0,\dots,n-1\}$, $b_l=c_l(P)$, $c_l(\eta,i)=c_l(Q_{\eta,i})$, $y_{\eta,l}=[s^l]$: then
$\sum_lc_l(Q_{\eta,i})\rho_{\eta,i}(s)^l=Q_{\eta,i}(\rho_{\eta,i}(s))=0$ and $M=\sum_lc_l(P)\rho(s)^l=P(\rho(s))$, for every $\eta$.
\end{proof}

\subsection{Crystallinity and a common bound for the jumps}\label{p8:lt:sec:bound}
\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Finitely many jumps]\label{p8:lt:lem:bound}
Let $(e,j)$ be a local datum at $B$ above $w\mid p$ and $r\colon D_B\to\GL_N(\lmQp)$ continuous and potentially crystalline at $(B,e,j)$. Then the set of
$u\in\Z$ with $\ltmult_u(r;g)\neq0$ for some $g\in G_{\Q_p}$ is finite.
\end{lemma}
\begin{proof}
By \cref{p8:ld:lem:descent} there is a finite $L/\Q_p$ with $r(D_B)\subseteq\GL_N(L)$, so $V=\lmQp\otimes_LV_L$ as in \cref{p8:ld:prop:Qlbar}. By
\cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}, $\ltmult_u(r;g)=h_\tau(u)$ with $\tau=g|_L$, and $h_\tau(u)\ne0$ only for the $N$ weights $k_1,\dots,k_N$ of $W_\tau$. There
are $[L:\Q_p]$ embeddings $\tau$, so at most $N[L:\Q_p]$ integers occur.
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Crystallinity; a common bound]\label{p8:lt:cor:crys}
Let the trace limit satisfy \ref{p8:lt:TG} and \ref{p8:lt:TB} at $B$ above $w\mid p$, and let $(e,j)$ be a local datum at $B$. Then $\rho$ is crystalline at
$(B,e,j)$, and there is $d\ge0$ such that every jump of $\rho$ and of every $\rho_{\eta,i}$ at $(B,e,j)$ and every $g\in G_{\Q_p}$ lies in $[-d,d]$.
\end{corollary}
\begin{proof}
Let $d_0$ be as in \ref{p8:lt:TB}. For $\varepsilon>0$ the member of $\ltF$ given by \ref{p8:lt:TL} is non-empty; any $\eta$ in it satisfies the hypothesis of
\cref{p8:lim:cor:trace} (with $d_0$). So $\rho$ is crystalline at $(B,e,j)$, hence potentially crystalline, and \cref{p8:lt:lem:bound} applied to $\rho|_{D_B}$ gives
$d_1$ bounding its jumps; take $d=\max(d_0,d_1)$.
\end{proof}

\subsection{Hodge frames with integral constants}\label{p8:lt:sec:frame}
Throughout \S\S\ref{p8:lt:sec:frame}--\ref{p8:lt:sec:formula}, $(e,j)$ is a local datum at $B$ above $w\mid p$, $j(D_B)=G_K$, and we use the setting of
\S\ref{p8:lim:sec:setting} (natural chart of $K$, $D_B$-lattices of \cref{p8:lim:def:lattice}). $\cO_K$ is the ring of integers of $K$ and $\varpi$ a uniformiser.
Part~VII's base items give: $\lmQp\subset\ltBdRp$ and $K\subset\ltBdRp$ (B4); $\ltBdRp$ is a complete discrete valuation ring with uniformiser $\xi$, its
residue map $\theta\colon\ltBdRp\to\lmCp$ extends $\theta$ on $\lmAinf$ (B2), and $\ltBdRp=\varprojlim_i\lmAinf[1/p]/(\ker\theta)^i$
(Part~VII, conventions before \xlab{p7:gf:amax}); $\lmA\subset\lmBp\subset\ltBdRp$ and $\Bmax\subset B_{\rm dR}$ (B5); $\theta$ is Galois-equivariant
and $g(t)=\chi(g)t$ (B8).

\begin{lemma}[\NumberTag{ALG}\enspace Iwasawa normalisation]\label{p8:lt:lem:iwasawa}
Let $Y_0\in\GL_r(K)$ and $k_1,\dots,k_r\in\Z$. There is $Z\in\GL_r(K)$ with $Z_{il}=0$ and $(Z^{-1})_{il}=0$ whenever $k_i<k_l$, such that $Y_0Z\in\GL_r(\cO_K)$.
\end{lemma}
\begin{proof}
Order the indices as $i_1,\dots,i_r$ with $k_{i_1}\ge\dots\ge k_{i_r}$. Let $y_a$ be the column $i_a$ of $Y_0$, $V_a=Ky_1+\dots+Ky_a$ and
$\Lambda_a=\cO_K^r\cap V_a$. $\Lambda_a$ is a submodule of $\cO_K^r$, hence finitely generated, torsion-free, so free; it spans $V_a$ (a vector of $V_a$ times a
power of $\varpi$ lies in $\cO_K^r$), so its rank is $a$. $\Lambda_a/\Lambda_{a-1}$ is torsion-free (if $x\in\Lambda_a$ and $\varpi x\in\Lambda_{a-1}$, then
$x\in V_{a-1}$, so $x\in\Lambda_{a-1}$), finitely generated, of rank $1$, hence free; choose $f_a\in\Lambda_a$ mapping to a generator, so that
$\Lambda_a=\Lambda_{a-1}\oplus\cO_Kf_a$. Then $f_1,\dots,f_r$ is an $\cO_K$-basis of $\Lambda_r=\cO_K^r$, and the matrix $F$ whose column $i_a$ is $f_a$ lies in
$\GL_r(\cO_K)$. As $f_a\in V_a$, $f_a=\sum_{b\le a}Z_{i_bi_a}y_b$; so $F=Y_0Z$ with $Z=Y_0^{-1}F$, and $Z_{i_bi_a}=0$ for $b>a$. In the order $i_1,\dots,i_r$, $Z$ is
upper triangular and invertible, hence so is $Z^{-1}$. If $k_i<k_l$, with $i=i_b$, $l=i_a$, then $b>a$, so $Z_{il}=(Z^{-1})_{il}=0$.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace Hodge frames and forms]\label{p8:lt:lem:frame}
Let $T$ be a $D_B$-lattice with $\Z_p$-basis $e_1,\dots,e_r$ and matrices $R(g)$, and $N\in\GL_r(B_{\rm dR})$ with $R(g)\,g(N)=N$ for all $g\in D_B$.
\textup{(a)} There are $Y\in\GL_r(\cO_K)$, $W'\in\GL_r(\ltBdRp)$ and $k_1,\dots,k_r\in\Z$ with $NY=W'\,D$, $D=\mathrm{diag}(t^{k_1},\dots,t^{k_r})$.
\textup{(b)} For such $Y,W',k$, put $\Omega=\theta(W')^{-1}\in\GL_r(\lmCp)$ and let $\beta_l\colon T\to\lmCp$ be the $\Z_p$-linear map with $\beta_l(e_i)=\Omega_{li}$. Then
$\beta_l(gx)=\chi(g)^{-k_l}g(\beta_l(x))$ for all $g\in D_B$, $x\in T$; the $\beta_l$ form a $\lmCp$-basis of $\Hom_{\Z_p}(T,\lmCp)$; and every $\Z_p$-linear
$f\colon T\to\lmCp$ with $f(gx)=\chi(g)^{-u}g(f(x))$ for all $x$ and all $g$ in an open subgroup $H'$ of $D_B$ is a $\lmCp$-linear combination of the $\beta_l$ with
$k_l=u$.
\end{lemma}
\begin{proof}
(a) Through $j$, $T$ is a lattice for $G_K$ (\S\ref{p8:lim:sec:setting}), and Part~VII, \xlab{p7:gf:F1-hodge}, for the natural chart ($\Gamma'=G_K$, $K'=K$) gives
$Y_0\in\GL_r(K)$, $W'_0\in\GL_r(\ltBdRp)$ and $k_i$ with $NY_0=W'_0D$. Take $Z$ as in \cref{p8:lt:lem:iwasawa} and put $Y=Y_0Z$, $W'=W'_0\,DZD^{-1}$. The matrix $DZD^{-1}$ has
entries $t^{k_i-k_l}Z_{il}$, which lie in $\ltBdRp$ ($Z_{il}=0$ unless $k_i\ge k_l$, and $K\subset\ltBdRp$); likewise its inverse $DZ^{-1}D^{-1}$. So
$W'\in\GL_r(\ltBdRp)$, and $NY=W'_0DZ=W'\,D$.
(b) $Y$ has entries in $K$, fixed by $G_K=j(D_B)$, so $R(g)g(NY)=NY$; with $g(D)=D\,\mathrm{diag}(\chi(g)^{k_i})$ this gives $R(g)g(W')=W'\mathrm{diag}(\chi(g)^{-k_i})$, and
applying $\theta$ and inverting, $\Omega R(g)=\mathrm{diag}(\chi(g)^{-k_i})g(\Omega)$. Hence $\beta_l(ge_i)=\sum_mR(g)_{mi}\Omega_{lm}=(\Omega R(g))_{li}=\chi(g)^{-k_l}g(\beta_l(e_i))$,
and by $\Z_p$-linearity ($g$ fixes $\Z_p$) for all $x\in T$. A $\Z_p$-linear map $T\to\lmCp$ is determined by its values on the $e_i$, and the rows of the invertible
$\Omega$ form a basis of $\lmCp^r$; so the $\beta_l$ are a basis. Let $f$ be as stated and write $f=\sum_lc_l\beta_l$. For $g\in H'$ and $x\in T$,
$\sum_lc_l\chi(g)^{-k_l}g(\beta_l(x))=f(gx)=\chi(g)^{-u}g(f(x))=\sum_l\chi(g)^{-u}g(c_l)g(\beta_l(x))$. The maps $x\mapsto g(\beta_l(x))$ are $\lmCp$-linearly independent (apply
$g^{-1}$ to a relation), so $\chi(g)^{k_l-u}g(c_l)=c_l$ for $g\in H'$, i.e.\ $c_l\in(\lmCp(k_l-u))^{j(H')}$, which is $0$ for $k_l\ne u$ by Part~VII's base item (B13)
($j(H')$ is open in $G_K$). This is the computation in the proof of \cref{p8:lim:lem:sub}(b).
\end{proof}

\subsection{Bounded denominators}\label{p8:lt:sec:bd}
\begin{lemma}[\GeometryTag{HOD}\enspace Division by powers of $\xi$ in $\lmA$]\label{p8:lt:lem:div}
If $a\in\lmA$ and $a\in\xi^m\ltBdRp$ \textup{(}$m\ge0$\textup{)}, then $p^ma=\xi^ma^\ast$ with $a^\ast\in\lmA$.
\end{lemma}
\begin{proof}
Induction on $m$; $m=0$ is trivial. Let $m\ge1$. Then $\theta(a)=0$ (the residue map kills $\xi$). By Part~VII, \xlab{p7:gf:amax}(d) with $\nu=\xi$, $b=0$, $g=1$
(so that $\xi-pb=\nu g$), $pa=\alpha+\xi x$ with $\alpha\in\lmAinf$, $x\in\lmA$. Then $\theta(\alpha)=0$, so $\alpha=\xi\alpha_1$ with $\alpha_1\in\lmAinf$ (B1), and
$pa=\xi a_1$ with $a_1=\alpha_1+x\in\lmA$. In the domain $\ltBdRp$, $a_1=pa\xi^{-1}\in\xi^{m-1}\ltBdRp$, so by induction $p^{m-1}a_1=\xi^{m-1}a^\ast$ with
$a^\ast\in\lmA$, and $p^ma=\xi p^{m-1}a_1=\xi^ma^\ast$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Bounded denominators]\label{p8:lt:lem:bd}
Let $\delta\in\lmA$, $\delta\ne0$ in $\ltBdRp$. There is $\kappa\in\ltBdRp$ with $\theta(\kappa)\ne0$ such that $|\theta(\kappa z)|\le1$ for every $z\in\ltBdRp$ for which
$\delta z$ is a finite sum $\sum_ja_jc_j$ with $a_j\in\lmA$, $c_j\in\cO_K$ \textup{(}products in $\ltBdRp$\textup{)}.
\end{lemma}
\begin{proof}
Write $\delta=\xi^m\delta_0$ with $\delta_0\in(\ltBdRp)^\times$. Let $c_1,\dots,c_{[K:\Q_p]}$ be a $\Z_p$-basis of $\cO_K$.
By Part~VII, conventions before \xlab{p7:gf:amax},
$\ltBdRp=\varprojlim_i\lmAinf[1/p]/(\ker\theta)^i$. The kernels of the projections $\ltBdRp\to\lmAinf[1/p]/(\ker\theta)^i$ are ideals of the discrete
valuation ring $\ltBdRp$, decreasing with intersection $0$, hence each is $0$ or some $\xi^{a_i}\ltBdRp$ with $a_i\to\infty$; and every element of
$\ltBdRp$ is congruent modulo each of them to an element of $\lmAinf[1/p]$ (lift its image in $\lmAinf[1/p]/(\ker\theta)^i$). (The density recalled
in the sources of (B2) is for Fontaine's coarser canonical topology and is not used.) So for each $k$
there are $l_k\ge0$, $\alpha_k\in\lmAinf$ and $v_k\in\ltBdRp$ with $c_k=p^{-l_k}\alpha_k+\xi^{m+1}v_k$; let $c=\max_kl_k$. Put $\kappa=p^{c+m}\delta_0$; $\theta(\kappa)\ne0$ as
$\delta_0$ is a unit. Let $\delta z=\sum_ja_jc_j$. Expanding each $c_j$ in the basis ($\Z_p\subset\lmA$), $\delta z=\sum_kb_kc_k$ with $b_k\in\lmA$, so
\[
\textstyle p^c\delta z=a+\xi^{m+1}v,\qquad a=\sum_kb_kp^{c-l_k}\alpha_k\in\lmA,\quad v=\sum_kp^cb_kv_k\in\ltBdRp .
\]
Hence $a=\xi^m(p^c\delta_0z-\xi v)\in\xi^m\ltBdRp$, and by \cref{p8:lt:lem:div} $p^ma=\xi^ma^\ast$ with $a^\ast\in\lmA$. Cancelling $\xi^m$ in the domain $\ltBdRp$,
$p^{c+m}\delta_0z=a^\ast+p^m\xi v$, and $\theta(\kappa z)=\theta(a^\ast)\in\cO_{\lmCp}$ by \xlab{p7:gf:amax}(f).
\end{proof}

\subsection{A uniform trace formula for multiplicities}\label{p8:lt:sec:formula}
\begin{proposition}[\NumberTag{AUT}\enspace Uniform trace formula]\label{p8:lt:prop:formula}
Let $h\ge0$. There is $t_h\in\lmCp^\times$, depending only on $K$ and $h$, with the following property. Let $T$ be a crystalline $D_B$-lattice all of whose
jumps lie in $[0,2h]$, $e_1,\dots,e_r$ a $\Z_p$-basis, $x\in T$ and $w\in\Z$. Then there are $z_1,\dots,z_r\in\lmCp$ with $|z_s|\le1$ such that for every continuous
$r'\colon D_B\to\GL_n(\lmQp)$ that is potentially crystalline at $(B,e,j)$, every $g_0\in G_{\Q_p}$ with $\gamma=g_0|_{\lmQp}$, and every $\Z_p$-linear
$u\colon T\to M_n(\lmQp)$ with $u(gy)=r'(g)u(y)$ \textup{(}$g\in D_B$, $y\in T$\textup{)} and $u(x)=1$:
\[
\textstyle t_h\sum_{s=1}^rz_s\,\gamma\bigl(\tr u(e_s)\bigr)=\ltmult_w(r';g_0).
\]
\end{proposition}
\begin{proof}
\emph{Constants.} Let $\delta\in\lmA$ be as in \cref{p8:lim:thm:unif} for $K$ and $h$; it is a unit of $\Bmax\subset B_{\rm dR}$, hence non-zero in $\ltBdRp$. Let $\kappa$ be as in
\cref{p8:lt:lem:bd} for $\delta$, and $t_h=\theta(\kappa)^{-1}$.

\emph{The projection.} By \cref{p8:lim:thm:unif} there are $N,N'\in M_r(\lmA)$ with $NN'=\delta\cdot1$ and $R(g)g(N)=N$ ($g\in D_B$). $N$ is invertible in $M_r(\Bmax)$,
so in $M_r(B_{\rm dR})$, with $N^{-1}=\delta^{-1}N'$. Take $Y,W',k,D$ as in \cref{p8:lt:lem:frame}(a), let $\Pi=\mathrm{diag}(\pi_1,\dots,\pi_r)$ with $\pi_i=1$ if $k_i=w$ and
$0$ otherwise, $X\in\Z_p^r$ the coordinate column of $x$, and $\hat z=W'\Pi {W'}^{-1}X\in(\ltBdRp)^r$. As $W'=NYD^{-1}$ and $D$ commutes with $\Pi$,
\[
\delta\hat z=\delta\,NY\Pi Y^{-1}N^{-1}X=NY\Pi Y^{-1}N'X .
\]
The entries of $N,N'$ lie in $\lmA$, those of $Y,Y^{-1}$ in $\cO_K$ ($Y\in\GL_r(\cO_K)$), and $X\in\Z_p^r$; so each $\delta\hat z_s$ is a finite sum $\sum_ja_jc_j$ as in
\cref{p8:lt:lem:bd}. Put $z_s=\theta(\kappa\hat z_s)$; then $|z_s|\le1$.

\emph{The formula.} Let $r',g_0,\gamma,u$ be as stated. By \cref{p8:ld:prop:sub}\ref{p8:ld:S2} there are $P\in\GL_n(\lmCp)$ and $k'_1,\dots,k'_n$ such that the
$\gamma$-semilinear maps $b_i\colon\lmQp^n\to\lmCp$, $b_i(e'_c)=(P^{-1})_{ic}$ ($e'_c$ the standard basis), lie in $\mathcal H_{k'_i}(\lmQp^n,\gamma)$, and
$\ltmult_w(r';g_0)=\#\{i:k'_i=w\}$. For $y\in T$ put $F(y)=P^{-1}\gamma(u(y))\in M_n(\lmCp)$ ($\gamma$ applied to the entries). Its entry $(i,c)$ is
$\phi_{ic}(y):=\sum_m(P^{-1})_{im}\gamma(u(y)_{mc})=b_i(u(y)e'_c)$. The map $\phi_{ic}\colon T\to\lmCp$ is $\Z_p$-linear ($u$ is, and $\gamma$ fixes $\Z_p$), and
$\phi_{ic}(gy)=b_i(r'(g)\,u(y)e'_c)=\chi(g)^{-k'_i}j(g)(\phi_{ic}(y))$ for $g$ in an open subgroup of $D_B$ depending on $y$ (definition of $\mathcal H_{k'_i}$); taking
the intersection over $y=e_1,\dots,e_r$ and using $\Z_p$-linearity, this holds for all $y\in T$ and all $g$ in one open subgroup. By \cref{p8:lt:lem:frame}(b),
$\phi_{ic}$ is a $\lmCp$-linear combination of the $\beta_l$ with $k_l=k'_i$. For such $l$, with $\theta$ applied entrywise (a ring homomorphism fixing $\Z_p$),
\[
\textstyle\sum_s\theta(\hat z_s)\beta_l(e_s)=\bigl(\Omega\,\theta(\hat z)\bigr)_l=\bigl(\Omega\,\theta(W')\Pi\theta(W')^{-1}X\bigr)_l=\pi_l\,(\Omega X)_l=\pi_l\,\beta_l(x),
\]
and $\pi_l=1$ if and only if $k'_i=w$. By linearity, $\sum_s\theta(\hat z_s)\phi_{ic}(e_s)=[k'_i=w]\,\phi_{ic}(x)$ for all $i,c$, i.e.\
$\sum_s\theta(\hat z_s)F(e_s)=\Pi'F(x)$ with $\Pi'=\mathrm{diag}([k'_i=w])_i$. Multiply on the left by $P$ and take traces: $PF(y)=\gamma(u(y))$ and $\tr\gamma(M)=\gamma(\tr M)$, so
the left side becomes $\sum_s\theta(\hat z_s)\gamma(\tr u(e_s))$, and, as $u(x)=1$, the right side becomes $\tr(P\Pi'P^{-1})=\#\{i:k'_i=w\}=\ltmult_w(r';g_0)$. Finally
$\theta(\hat z_s)=\theta(\kappa)^{-1}\theta(\kappa\hat z_s)=t_hz_s$.
\end{proof}

\subsection{Jumps at limits}\label{p8:lt:sec:jumps}
\begin{theorem}[\NumberTag{GAL}\enspace Multiplicities of jumps pass to the limit]\label{p8:lt:thm:jumps}
Let a trace limit satisfy \ref{p8:lt:TG} and \ref{p8:lt:TB} at $B$ above $w\mid p$. For every local datum $(e,j)$ at $B$, every $g_0\in G_{\Q_p}$ and every $u\in\Z$,
\[
\textstyle\sum_{i\in I_\eta}a_{\eta,i}\,\ltmult_u(\rho_{\eta,i};g_0)\ \to\ \ltmult_u(\rho;g_0)\qquad\text{along }\ltF,
\]
the multiplicities taken at $(B,e,j)$ for the restrictions to $D_B$.
\end{theorem}
\begin{proof}
Let $d$ be as in \cref{p8:lt:cor:crys}, $\kappa_d=\chi^{-d}$ on $D_B$, and $\gamma=g_0|_{\lmQp}$. Fix $\eta\in H$ and write $X_\ast=\rho$, $X_i=\rho_{\eta,i}$ ($i\in I_\eta$),
$O_\eta=\{\ast\}\sqcup I_\eta$. Let $\pi_\eta\colon\lmZG\to\prod_{o\in O_\eta}M(\lmQp)$, $y\mapsto(X_o(y))_o$, and $L_\eta=\pi_\eta(\lmZG)$ with $g\in D_B$ acting by
$x\mapsto\pi_\eta(\kappa_d(g)[g])x$. By \cref{p8:lim:lem:twist}(c) each $X_o^\natural=X_o(-d)$ is crystalline at $(B,e,j)$ with jumps in $[0,2d]$ (jumps in $[-d,d]$, shifted
by $+d$), so by \cref{p8:lim:lem:image} $L_\eta$ is a crystalline $D_B$-lattice with jumps in $[0,2d]$. Choose a $\Z_p$-basis $\varepsilon_1,\dots,\varepsilon_{r}$ of
$L_\eta$ and $y_s\in\lmZG$ with $\pi_\eta(y_s)=\varepsilon_s$. Let $u_o\colon L_\eta\to M(\lmQp)$ be the projection to the factor $o$; it is $\Z_p$-linear and
multiplicative, $u_o(\pi_\eta(y))=X_o(y)$, $u_o(1)=1$, and $u_o(\pi_\eta(\kappa_d(g)[g])x)=X^\natural_o(g)u_o(x)$. Apply \cref{p8:lt:prop:formula} with $h=d$, $T=L_\eta$, $x=1$, the
jump $u+d$, and get $z_s=z_s(\eta)$, $|z_s|\le1$; with $r'=X_o^\natural|_{D_B}$ (crystalline, hence potentially crystalline) and $u_o$ in the role of the map $u$ of
\cref{p8:lt:prop:formula} it gives, for every $o$,
\[
\textstyle t_d\sum_sz_s\,\gamma\bigl(\tr X_o(y_s)\bigr)=\ltmult_{u+d}(X_o^\natural;g_0)=\ltmult_u(X_o;g_0),
\]
the last equality by \cref{p8:lim:lem:twist}(c) ($X^\natural_o=X_o(m)$ with $m=-d$, and $u$ is a jump of $X_o$ if and only if $u-m$ is one of $X_o(m)$, with the
multiplicities). Since $\gamma$ is a ring homomorphism and the multiplicities are integers,
\[
\textstyle\ltmult_u(\rho;g_0)-\gamma\Bigl(\sum_ia_{\eta,i}\ltmult_u(\rho_{\eta,i};g_0)\Bigr)=t_d\sum_sz_s\,\gamma(\mathrm{err}_{\eta,s}),\qquad
\mathrm{err}_{\eta,s}=\tr\rho(y_s)-\sum_ia_{\eta,i}\tr\rho_{\eta,i}(y_s).
\]
Let $\varepsilon>0$. By \cref{p8:lt:lem:ring} (with $c=1$, $b=1$) the set of $\eta$ with $|\tr\rho(y)-\sum_ia_{\eta,i}\tr\rho_{\eta,i}(y)|\le\varepsilon/|t_d|$ for all $y\in\lmZG$
lies in $\ltF$; for such $\eta$, $|\gamma(\mathrm{err}_{\eta,s})|=|\mathrm{err}_{\eta,s}|\le\varepsilon/|t_d|$, so the right side has absolute value $\le\varepsilon$. As
$|\gamma(a)|=|a|$ and $\gamma$ fixes the integer $\ltmult_u(\rho;g_0)$, $\bigl|\sum_ia_{\eta,i}\ltmult_u(\rho_{\eta,i};g_0)-\ltmult_u(\rho;g_0)\bigr|\le\varepsilon$ for these $\eta$.
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\enspace Common jumps]\label{p8:lt:cor:same}
In the situation of \cref{p8:lt:thm:jumps}, suppose that $\sum_{i\in I_\eta}a_{\eta,i}\to1$ along $\ltF$, and that for a local datum $(e,j)$, an element $g_0$ and a
multiset $J$ of integers every $\rho_{\eta,i}$ has the jumps $J$ at $(B,e,j)$ and $g_0$ \textup{(}$\ltmult_u(\rho_{\eta,i};g_0)$ is the multiplicity of $u$ in $J$,
for all $u$\textup{)}. Then $\rho$ has the jumps $J$ at $(B,e,j)$ and $g_0$.
\end{corollary}
\begin{proof}
For each $u$, with $c_u$ the multiplicity of $u$ in $J$, $\sum_ia_{\eta,i}\ltmult_u(\rho_{\eta,i};g_0)=c_u\sum_ia_{\eta,i}\to c_u$; by \cref{p8:lt:thm:jumps} and uniqueness of limits,
$\ltmult_u(\rho;g_0)=c_u$.
\end{proof}
In \cref{p8:sc:prop:compat}, $J=J_{\sigma_{e,g_0}}$ (\cref{p8:thm:main}(ii)(b)), and $\sum_ia_{\eta,i}\to1$ is supplied by \cref{p8:ps:lem:eval}(b).
If all $\rho_{\eta,i}$ and $\rho$ have the same dimension $m$, it also follows from \ref{p8:lt:TL} at $g=1$:
$m\sum_ia_{\eta,i}\to m$.

\subsection{Killing polynomials above $p$}\label{p8:lt:sec:kills}
For a $\lmQp$-vector space $V$ with a $\lmQp$-linear action $r$ of $D_B$ and $c\in\Z$ let $V(c)$ be $V$ with $g$ acting by $\chi(g)^cr(g)$. Linear Frobenius,
Weil pairs and ``kills'' are those of \cref{p8:ld:def:local} for the local group $(D_B,j)$; $\beta^V_{s,k}$ is the linear Frobenius of
\cref{p8:ld:prop:localdata}(b), and $\Fr_{s,k}=(\varphi^k\circ j(s))\otimes r(s)$.

\begin{lemma}[\NumberTag{GAL}\enspace Twisting the linear Frobenius]\label{p8:lt:lem:untwist}
If $V$ is potentially crystalline, so is $V(-d)$ \textup{(}$d\in\Z$\textup{)}, and $\beta^{V(-d)}_{s,k}=p^{kd}\,\beta^V_{s,k}$ for every Weil pair $(s,k)$.
\end{lemma}
\begin{proof}
On $\Bmax\otimes V$ write $t_g=j(g)\otimes r(g)$ and $t^\natural_g=j(g)\otimes\chi(g)^{-d}r(g)=\chi(g)^{-d}t_g$. As $t$ is a unit of $\Bmax$ with $g(t^d)=\chi(g)^dt^d$ (B8),
$t^\natural_g(t^dy)=\chi(g)^dt^d\chi(g)^{-d}t_g(y)=t^dt_g(y)$; so multiplication by $t^d$ maps $\Dpcris(V)$ onto $\Dpcris(V(-d))$ (the same computation with $t^{-d}$
gives the inverse), and the latter spans $\Bmax\otimes V$. For $y\in\Dpcris(V)$, using $\varphi(t)=pt$ and that $\varphi$ fixes $\Z_p$,
$\Fr^\natural_{s,k}(t^dy)=\varphi^k(j(s)(t^d))\,\chi(s)^{-d}\Fr_{s,k}(y)=p^{kd}t^d\Fr_{s,k}(y)=p^{kd}\beta^V_{s,k}(t^dy)$. So the $\Bmax$-linear map $p^{kd}\beta^V_{s,k}$
agrees with $\Fr^\natural_{s,k}$ on $\Dpcris(V(-d))$, and is $\beta^{V(-d)}_{s,k}$ by the uniqueness in \cref{p8:ld:prop:localdata}(b).
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\enspace One element for all images]\label{p8:lt:lem:represent}
Let $X_o\colon G_E\to\GL_{n_o}(\lmQp)$ \textup{(}$o\in O$, $O$ finite\textup{)} be continuous, $d\ge0$, $\kappa_d=\chi^{-d}$, and $T=\pi(\lmZG)$ with
$\pi(y)=(X_o(y))_o$ and $g\in D_B$ acting by $x\mapsto\pi(\kappa_d(g)[g])x$; let $u_o$ be the projection to the factor $o$ and $V_o=\lmQp^{n_o}$ with $D_B$ acting through
$X_o^\natural=X_o(-d)$. For $v\in V_o$ let $\iota_{o,v}\colon\lmA\otimes_{\Z_p}T\to\Bmax\otimes_{\Z_p}V_o$, $a\otimes x\mapsto a\otimes u_o(x)v$. Suppose every $V_o$ is
potentially crystalline, and let $(s,k)$ be a Weil pair. For every $y$ in the $\lmA$-span of $(\lmA\otimes T)^{D_B}$ there is $y'\in\lmA\otimes T$ with
$\iota_{o,v}(y')=\beta^{V_o}_{s,k}(\iota_{o,v}(y))$ for all $o$ and all $v\in V_o$.
\end{lemma}
\begin{proof}
$\iota_{o,v}$ is $\lmA$-linear and, since $u_o(\pi(\kappa_d(g)[g])x)=X^\natural_o(g)u_o(x)$, it intertwines $j(g)\otimes(\text{action on }T)$ with $j(g)\otimes X^\natural_o(g)$.
Let $\sigma=\varphi^k\circ j(s)$, a ring endomorphism of $\Bmax$ preserving $\lmA$ (B5), and put $y'=(\sigma\otimes\pi(\kappa_d(s)[s]))(y)$ for $y$ invariant. Then
$\iota_{o,v}(y)$ is invariant, so lies in $\Dpcris(V_o)$, and $\iota_{o,v}(y')=(\sigma\otimes X^\natural_o(s))(\iota_{o,v}(y))=\Fr_{s,k}(\iota_{o,v}(y))=\beta^{V_o}_{s,k}(\iota_{o,v}(y))$.
For $y=\sum_ma_my_m$ ($a_m\in\lmA$, $y_m$ invariant) put $y'=\sum_ma_my'_m$; both sides are $\lmA$-linear in this sense ($\beta^{V_o}_{s,k}$ is $\Bmax$-linear).
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace Separation]\label{p8:lt:lem:separate}
Let $V$ be a torsion-free $\Z_p$-module and $M\in\lmA\otimes_{\Z_p}V$. If $(f\otimes1)(M)=0$ in $V$ for every $\Z_p$-linear $f\colon\lmA\to\Z_p$
\textup{(}$f\otimes1\colon a\otimes v\mapsto f(a)v$\textup{)}, then $M=0$. If moreover $V$ is a $\Q_p$-vector space, $\lmA\otimes_{\Z_p}V\to\Bmax\otimes_{\Z_p}V$ is injective.
\end{lemma}
\begin{proof}
Write $M$ as the image of an element of $\lmA\otimes\Lambda$, $\Lambda\subseteq V$ the finitely generated submodule spanned by the second factors of a
representation of $M$; $\Lambda$ is torsion-free, hence free with a basis $\lambda_1,\dots,\lambda_q$, and $M$ is the image of $\sum_ia_i\otimes\lambda_i$. Then
$\sum_if(a_i)\lambda_i=0$ in $\Lambda$, so $f(a_i)=0$ for all $f$ and $i$. The maps $f$ separate the points of $\lmA$: take $f=\lambda\circ c_s$ with $c_s\colon\lmA\to W$ as in
\cref{p8:lim:lem:onb} and $\lambda$ running over the coordinate maps of a $\Z_p$-basis of $W$; if all vanish at $a$, then $c_s(a)=0$ for all $s$, so
$a\in p^k\lmA$ for all $k$ (\cref{p8:lim:lem:onb}(ii) with $\Sigma'=\emptyset$), and $a=0$ (\xlab{p7:gf:amax}(c)). So all $a_i=0$ and $M=0$. For the second claim:
if $V$ is a $\Q_p$-vector space, $\lmA\otimes_{\Z_p}V=\lmA[1/p]\otimes_{\Q_p}V=\lmBp\otimes_{\Q_p}V$, likewise for $\Bmax$, and $\lmBp\to\Bmax$ is injective (B5) and
$\otimes_{\Q_p}V$ is exact.
\end{proof}

\begin{theorem}[\NumberTag{ABS}\enspace Killing polynomials above $p$]\label{p8:lt:thm:kills}
Let a trace limit satisfy \ref{p8:lt:TG} and \ref{p8:lt:TB} at $B$ above $w\mid p$, let $(e,j)$ be a local datum at $B$, $s\in D_B$ and $(s,k)$ a Weil pair, $n\ge1$,
and $P,Q_{\eta,i}\in\lmQp[X]$ of degree $<n$ such that $Q_{\eta,i}$ kills $(s,k)$ for $\rho_{\eta,i}$ \textup{(}all $\eta,i$\textup{)} and \textup{(TL$_l$)} of
\cref{p8:lt:prop:off} holds for every $l<n$. Then $P$ kills $(s,k)$ for $\rho$.
\end{theorem}
\begin{proof}
By \cref{p8:lt:cor:crys}, $\rho$ is crystalline, hence potentially crystalline, at $(B,e,j)$; let $d$ be as there and $\kappa_d=\chi^{-d}$. For $\eta\in H$ let
$O_\eta$, $X_{\eta,o}$, $\pi_\eta$, $T_\eta=L_\eta$, $u_{\eta,o}$ be as in the proof of \cref{p8:lt:thm:jumps} ($X_{\eta,\ast}=\rho$, $X_{\eta,i}=\rho_{\eta,i}$),
$V_{\eta,o}=\lmQp^{n_o}$ with $D_B$ acting through $X_{\eta,o}^\natural$, and $\beta_{\eta,o}=\beta^{V_{\eta,o}}_{s,k}$ (each $V_{\eta,o}$ is crystalline, \cref{p8:lim:lem:twist}(c)).
Write $\beta_\ast$, $\beta_{\eta,i}$ for the linear Frobenius of $\rho$, $\rho_{\eta,i}$ themselves (on $\lmQp^m$, $\lmQp^{n_{\eta,i}}$, untwisted). By
\cref{p8:ld:lem:func}\ref{p8:ld:F1}, $(s^N,Nk)$ is a Weil pair and $\beta^{V}_{s^N,Nk}=(\beta^V_{s,k})^N$; by \cref{p8:lt:lem:untwist}, $\beta_{\eta,o}=p^{kd}\beta_o$
(with $\beta_o=\beta_\ast$ or $\beta_{\eta,i}$). So the linear Frobenius of $V_{\eta,o}$ at $(s^N,Nk)$ is $p^{kdN}\beta_o^N$.

\emph{Step 1: the elements $Y_{\eta,N}$.} Let $\delta$ be as in \cref{p8:lim:thm:unif} for $K$ and $h=d$. By \cref{p8:lim:lem:image}, $T_\eta$ is a crystalline $D_B$-lattice with jumps in
$[0,2d]$, so by \cref{p8:lim:thm:unif} $\delta\otimes1$ lies in the $\lmA$-span of $(\lmA\otimes T_\eta)^{D_B}$, and so does $p^{kd(n-N)}\delta\otimes1$ for $N<n$. By
\cref{p8:lt:lem:represent} (for the Weil pair $(s^N,Nk)$) there is $Y_{\eta,N}\in\lmA\otimes T_\eta$ with, for all $o$ and $v$,
\[
\iota_{o,v}(Y_{\eta,N})=p^{kdN}\beta_o^N\bigl(\iota_{o,v}(p^{kd(n-N)}\delta\otimes1)\bigr)=p^{kdn}\delta\,\beta_o^N(1\otimes v),
\]
using that $\beta_o$ is $\Bmax$-linear and $\iota_{o,v}(c\otimes1)=c\otimes v$.

\emph{Step 2: the elements $M_{\eta,o}(Q,v)$.} For $Q\in\lmQp[X]$ of degree $<n$ and $v\in V_{\eta,o}$ put
$M_{\eta,o}(Q,v)=\sum_{N<n}\bigl(1\otimes(x\mapsto c_N(Q)\,u_{\eta,o}(x)v)\bigr)(Y_{\eta,N})\in\lmA\otimes_{\Z_p}V_{\eta,o}$. Its image in $\Bmax\otimes V_{\eta,o}$ is
$\sum_N(1\otimes c_N(Q))\iota_{o,v}(Y_{\eta,N})=p^{kdn}\delta\,Q(\beta_o)(1\otimes v)$, since $\beta_o$ commutes with the operators $1\otimes a$
(\cref{p8:ld:lem:func}\ref{p8:ld:F2}). For a $\Z_p$-linear $f\colon\lmA\to\Z_p$ let $y_{f,\eta,N}\in\lmZG$ with $\pi_\eta(y_{f,\eta,N})=(f\otimes1)(Y_{\eta,N})\in T_\eta$. Then
\[
\textstyle(f\otimes1)\bigl(M_{\eta,o}(Q,v)\bigr)=\sum_Nc_N(Q)\,u_{\eta,o}\bigl((f\otimes1)(Y_{\eta,N})\bigr)v=\Bigl(\sum_{N<n}c_N(Q)\,X_{\eta,o}(y_{f,\eta,N})\Bigr)v .
\]

\emph{Step 3: relations.} For $o=i$ and $Q=Q_{\eta,i}$: $Q_{\eta,i}(\beta_{\eta,i})=0$ (it kills $(s,k)$), so $M_{\eta,i}(Q_{\eta,i},v)$ has image $0$ in
$\Bmax\otimes V_{\eta,i}$, hence is $0$ (\cref{p8:lt:lem:separate}, second claim), and $\sum_Nc_N(Q_{\eta,i})\rho_{\eta,i}(y_{f,\eta,N})=0$ (it kills every $v$). For
$o=\ast$ and $Q=P$: the image $p^{kdn}\delta P(\beta_\ast)(1\otimes v)$ does not depend on $\eta$, so neither does $M_{\eta,\ast}(P,v)$ (injectivity again), nor
$\sum_Nc_N(P)\rho(y_{f,\eta,N})$ (it is determined by its values on all $v$). Fix $f$. \Cref{p8:lt:lem:rel} with $S=\{0,\dots,n-1\}$, $b_N=c_N(P)$,
$c_N(\eta,i)=c_N(Q_{\eta,i})$, $y_{\eta,N}=y_{f,\eta,N}$, and the convergences (TL$_N$), gives $\sum_Nc_N(P)\rho(y_{f,\eta,N})=0$ for every $\eta$.

\emph{Step 4: conclusion.} Fix $\eta_0\in H$ and $v\in\lmQp^m$. By Steps 2 and 3, $(f\otimes1)(M_{\eta_0,\ast}(P,v))=0$ for every $f$, so $M_{\eta_0,\ast}(P,v)=0$
(\cref{p8:lt:lem:separate}), and its image $p^{kdn}\delta P(\beta_\ast)(1\otimes v)$ vanishes. As $p$ and $\delta$ are units of $\Bmax$, $P(\beta_\ast)(1\otimes v)=0$ for all $v$;
the $1\otimes v$ span $\Bmax\otimes\lmQp^m$ and $P(\beta_\ast)$ is $\Bmax$-linear, so $P(\beta_\ast)=0$: $P$ kills $(s,k)$ for $\rho$.
\end{proof}

\subsection{The local clauses at a trace limit}\label{p8:lt:sec:clauses}
\begin{theorem}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Local clauses]\label{p8:lt:thm:clauses}
Let $(\rho,(\rho_{\eta,i}),(a_{\eta,i}),\ltF)$ be a trace limit and $B$ a place of $\Qbar$ above a finite place $w$ of $E$ such that \ref{p8:lt:TG} and \ref{p8:lt:TB} hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Good.)} If $w\nmid p$, $\rho(I_B)=1$; if $w\mid p$, $\rho$ is crystalline at every local datum at $B$.
\item \emph{(Jumps.)} If $w\mid p$: for every local datum $(e,j)$ at $B$, $g_0\in G_{\Q_p}$ and $u\in\Z$, $\sum_ia_{\eta,i}\ltmult_u(\rho_{\eta,i};g_0)\to\ltmult_u(\rho;g_0)$
along $\ltF$; in particular \cref{p8:lt:cor:same} holds.
\item \emph{(Kills.)} Let $s\in G_E$, $n\ge1$, $P,Q_{\eta,i}\in\lmQp[X]$ of degree $<n$ with \textup{(TL$_l$)} for all $l<n$, and suppose $Q_{\eta,i}$ kills $s$ for
$\rho_{\eta,i}$ at $B$: if $w\nmid p$, $Q_{\eta,i}(\rho_{\eta,i}(s))=0$; if $w\mid p$, for every local datum $(e,j)$ at $B$ such that $s\in D_B$ and every Weil pair $(s,k)$,
$Q_{\eta,i}$ kills $(s,k)$. Then $P$ kills $s$ for $\rho$ at $B$ in the same sense.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) \Cref{p8:lt:prop:off}(a) and \cref{p8:lt:cor:crys}. (b) \Cref{p8:lt:thm:jumps}. (c) \Cref{p8:lt:prop:off}(b) and \cref{p8:lt:thm:kills}.
\end{proof}

\begin{remark}[Interface with the split case]\label{p8:lt:rem:interface}
The application in \cref{p8:sc:prop:compat} supplies \ref{p8:lt:TL}, \ref{p8:lt:TG}, \ref{p8:lt:TB}, the convergence of the coefficient sums and (TL$_l$). It uses \cref{p8:lt:thm:clauses}(a), \cref{p8:lt:cor:same} for every local datum and \cref{p8:lt:thm:clauses}(c) for geometric Frobenius. The frame input is Part~VII, \xlab{p7:gf:F1-hodge}. The good, jumps and killing clauses have the same scope as in the formal proof.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:lt:rem:corr}
\Cref{p8:lt:thm:clauses} uses a weaker jump hypothesis and states the limit of multiplicities directly; its equality case is \cref{p8:lt:cor:same}. \Cref{p8:lt:lem:bound} needs finiteness only for the crystalline limit, while the formal proof proves it for every continuous representation. In \cref{p8:lt:lem:frame}, the text uses Part~VII's frame lemma and \cref{p8:lt:lem:iwasawa}; the formal proof obtains an integral frame of determinant one by minimality. In \cref{p8:lt:lem:bd}, the approximation and division use Part~VII's inverse-limit description (\xlab{p7:gf:amax}) and \cref{p8:lt:lem:div}, yielding a different constant. \Cref{p8:lt:lem:separate} uses the basis of \cref{p8:lim:lem:onb} and coordinates of $W$ over $\Z_p$, whereas the formal proof uses an adic basis over $\Z_p$.
\end{remark}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\xlab}[1]{\texttt{#1}}
\newcommand{\psN}{\mathsf N}
\newcommand{\psA}{\bar A}
\newcommand{\psF}{\mathfrak F}
\newcommand{\psS}{\Sigma}
\newcommand{\psU}{\overline{S}^{\,\mathrm u}}

\section{$\ell$-adic limits: approximating monoids and functions obeying the trace identities}\label{p8:ps:sec}

Approximating monoids (\cref{p8:ps:def:monoid}): from a nonzero function in the uniform closure of the span of a set $S$ of functions one obtains a closed monoid of eigenvalue systems of sup-norm contractions on which the eigenvalue at the function is the uniform limit of fixed linear combinations of the eigenvalues at members of $S$ (\cref{p8:ps:lem:eigen}); the limit passes through polynomials (\cref{p8:ps:lem:eval}); Newton's identities in the form needed (\cref{p8:ps:lem:newton,p8:ps:cor:charpoly,p8:ps:lem:newtonnat}). A function on a group obeying all polynomial identities among traces of $n$-dimensional representations over $\Qlbar$ is the trace of a representation with non-degenerate trace form (\cref{p8:ps:thm:pt}); continuity follows from that of the trace (\cref{p8:ps:lem:cont}); and a limit of traces in an approximating monoid is the trace of a continuous representation with non-degenerate trace form (\cref{p8:ps:thm:limit}) --- the existence of the limit $\rho$ required by \cref{p8:lt:sec}. The uniform closure, contractions, and filters are hypotheses here; the density and assembly results that supply them are in \cref{p8:sc:sec} (see \cref{p8:ps:rem:interface}). The trace theorem is stated over $\Qlbar$, and the limit theorem uses a filter on an auxiliary set mapped to the monoid.

\subsection{Conventions}\label{p8:ps:sec:conv}
$K$ is a field with an absolute value $|\cdot|$; in all applications $K=\Qlbar$ with the absolute value of \S\ref{p8:subsec:data}. For a set $Z$,
$K[X_Z]$ is the polynomial ring in variables $X_z$ ($z\in Z$); for $h\colon Z\to K$ and $B\in K[X_Z]$, $B(h)$ or $B\bigl((h(z))_z\bigr)$ is the value of $B$
at $X_z\mapsto h(z)$; a polynomial involves only finitely many variables. A \emph{proper filter} on a set $D$ is a non-empty family $\psF$ of non-empty
subsets of $D$ closed under finite intersections and supersets (as in \S\ref{p8:lt:sec:setting}); a function $h\colon D\to K$ \emph{tends to} $a$
\emph{along} $\psF$ if $\{d:|h(d)-a|\le\varepsilon\}\in\psF$ for every $\varepsilon>0$. Algebras are associative with unit, homomorphisms of algebras preserve the unit,
and modules are unital. For a group $G$ and a field $k$, $k[G]$ is the group algebra; a homomorphism $x\colon G\to\GL_n(k)$ extends uniquely to a $k$-algebra
homomorphism $k[G]\to M_n(k)$, and every $k$-algebra homomorphism $\rho\colon k[G]\to M_n(k)$ arises in this way from $\rho|_G$ ($\rho(g)$ is invertible
with inverse $\rho(g^{-1})$). For $\rho\colon G\to\GL_n(k)$, $A_\rho$ is the $k$-span of $\rho(G)$ in $M_n(k)$ and (At2) is the condition of
\cref{p8:def:attached}: if $a\in A_\rho$ and $\tr(ab)=0$ for all $b\in A_\rho$ (equivalently, $\tr(a\rho(g))=0$ for all $g\in G$), then $a=0$.

\subsection{Approximating monoids}\label{p8:ps:sec:monoid}
\begin{definition}[Uniform closure]\label{p8:ps:def:closure}
Let $X$ be a set and $S$ a set of functions $X\to K$. The \emph{uniform closure} $\psU$ of $S$ is the set of $f\colon X\to K$ such that for every $\varepsilon>0$
there is $g$ in the $K$-span of $S$ with $|f(x)-g(x)|\le\varepsilon$ for all $x\in X$.
\end{definition}

\begin{definition}[Approximating monoids]\label{p8:ps:def:monoid}
Let $I_\eta$ be a finite set for each real $\eta>0$, $\psS=\{(\eta,i):\eta>0,\ i\in I_\eta\}$, and $c_{\eta,i}\in K$. The set $K\times K^{\psS}$ of pairs $(t,\phi)$,
$t\in K$, $\phi=(\phi_x)_{x\in\psS}$, is a commutative ring under componentwise operations, with the product topology (a basic neighbourhood of $(t,\phi)$ is,
for $\varepsilon>0$ and a finite $\psS_0\subseteq\psS$, the set of $(t',\phi')$ with $|t'-t|<\varepsilon$ and $|\phi'_x-\phi_x|<\varepsilon$ for $x\in\psS_0$). A subset
$\psN\subseteq K\times K^{\psS}$ is an \emph{approximating monoid} for $(c_{\eta,i})$ if
\begin{enumerate}[label=\textup{(AM\arabic*)}]
\item\label{p8:ps:AM1} $(1,1)\in\psN$ and $\psN$ is closed under multiplication;
\item\label{p8:ps:AM2} $\psN$ is closed;
\item\label{p8:ps:AM3} for every $\varepsilon>0$ there is $\eta_0>0$ such that $\bigl|\sum_{i\in I_\eta}c_{\eta,i}\phi_{(\eta,i)}-t\bigr|\le\varepsilon$ for all $\eta\in(0,\eta_0)$ and all
$(t,\phi)\in\psN$.
\end{enumerate}
\end{definition}
For a pair $(t,\phi)\in\psN$ we call $t$ its \emph{first component}. In \cref{p8:sc:prop:compat} the elements of $\psN$ are pairs of a trace (or Hecke eigenvalue) of the limit
and the corresponding family for the approximants; \ref{p8:ps:AM3} applied to them is the hypothesis \ref{p8:lt:TL} of \cref{p8:lt:def:tl} with $H=(0,\infty)$,
the filter of sets containing some $(0,\eta_0)$, and $a_{\eta,i}=c_{\eta,i}$ (\cref{p8:ps:rem:interface}).

\begin{lemma}[\NumberTag{LIN}\enspace Eigenvalue systems of contractions]\label{p8:ps:lem:eigen}
Let $X$ be a set, $S$ a set of functions $X\to K$, and $f\in\psU$, $f\ne0$. There are finite sets $I_\eta$ \textup{(}$\eta>0$\textup{)}, $c_{\eta,i}\in K$, $y_{\eta,i}\in S$ and an
approximating monoid $\psN$ for $(c_{\eta,i})$ with the following property. Let $T$ be a $K$-linear endomorphism of the space $K^X$ of all functions $X\to K$ such that
\begin{equation}\label{p8:ps:eq:con}
\text{for all }g\in K^X\text{ and real }r\ge0:\quad |g(x)|\le r\ \text{for all }x\ \Longrightarrow\ |(Tg)(x)|\le r\ \text{for all }x,
\end{equation}
and let $t\in K$ and $\phi_{(\eta,i)}\in K$ with $Tf=tf$ and $Ty_{\eta,i}=\phi_{(\eta,i)}y_{\eta,i}$ for all $(\eta,i)\in\psS$. Then $(t,\phi)\in\psN$.
\end{lemma}
\begin{proof}
Choose $z\in X$ with $f(z)\neq0$. For $\eta>0$, as $f\in\psU$, there is $g$ in the span of $S$ with $|f(x)-g(x)|\le\eta|f(z)|$ for all $x$; write $g=\sum_{i\in I_\eta}b_{\eta,i}y_{\eta,i}$
with $I_\eta$ finite and $y_{\eta,i}\in S$, and put $a_{\eta,i}=b_{\eta,i}/f(z)$ and $c_{\eta,i}=a_{\eta,i}y_{\eta,i}(z)$. Then $h_\eta=f/f(z)-\sum_ia_{\eta,i}y_{\eta,i}$ satisfies
$|h_\eta(x)|\le\eta$ for all $x$.

Let $\psN_0$ be the set of pairs $(t,\phi)$ for which a $T$ as in the statement exists. $(1,1)\in\psN_0$ ($T=1$). If $T$, $T'$ serve for $(t,\phi)$, $(t',\phi')$, then $T'T$
satisfies \eqref{p8:ps:eq:con} (apply it to $g$ and then to $Tg$) and $T'Tf=t'tf$, $T'Ty_{\eta,i}=\phi'_{(\eta,i)}\phi_{(\eta,i)}y_{\eta,i}$; so $\psN_0$ is closed under
multiplication. For $(t,\phi)\in\psN_0$ with $T$, and $\eta>0$: $Th_\eta=(t/f(z))f-\sum_ia_{\eta,i}\phi_{(\eta,i)}y_{\eta,i}$, and $|(Th_\eta)(z)|\le\eta$ by
\eqref{p8:ps:eq:con}; evaluating at $z$,
\begin{equation}\label{p8:ps:eq:eta}
\textstyle\bigl|t-\sum_{i\in I_\eta}c_{\eta,i}\phi_{(\eta,i)}\bigr|\le\eta .
\end{equation}
Let $\psN$ be the closure of $\psN_0$. It is closed, contains $\psN_0$ (so it has the stated property), and contains $(1,1)$. It is closed under multiplication:
let $u,v\in\psN$ and $W$ a neighbourhood of $uv$; multiplication $K\times K\to K$ is continuous, so the componentwise multiplication of $K\times K^{\psS}$ is continuous
for the product topology, and there are neighbourhoods $U\ni u$, $V\ni v$ with $UV\subseteq W$; choosing $u'\in U\cap\psN_0$, $v'\in V\cap\psN_0$ gives
$u'v'\in W\cap\psN_0$, so $uv\in\psN$. For fixed $\eta$ the left side of \eqref{p8:ps:eq:eta} is a continuous function of $(t,\phi)$ (it involves finitely many
coordinates), so \eqref{p8:ps:eq:eta} holds on $\psN$; \ref{p8:ps:AM3} follows with $\eta_0=\varepsilon$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Polynomials pass to the limit]\label{p8:ps:lem:eval}
Let $\psN$ be an approximating monoid for $(c_{\eta,i})$.
\textup{(a)} Let $Z$ and $P$ be sets, $B\in K[X_Z]$, and for $p\in P$, $z\in Z$ let $(t_{p,z},\phi_{p,z})\in\psN$. For every $\varepsilon>0$ there is $\eta_0>0$ such that for all
$\eta\in(0,\eta_0)$ and all $p\in P$
\[
\textstyle\Bigl|\sum_{i\in I_\eta}c_{\eta,i}\,B\bigl((\phi_{p,z,(\eta,i)})_{z\in Z}\bigr)-B\bigl((t_{p,z})_{z\in Z}\bigr)\Bigr|\le\varepsilon .
\]
\textup{(b)} $\sum_{i\in I_\eta}c_{\eta,i}\to1$ as $\eta\to0$: for every $\varepsilon>0$ there is $\eta_0>0$ with $|\sum_{i\in I_\eta}c_{\eta,i}-1|\le\varepsilon$ for $\eta\in(0,\eta_0)$.
\end{lemma}
\begin{proof}
(a) Write $B=\sum_{\mu\in M}b_\mu X^\mu$ with $M$ a finite set of exponent vectors $\mu\colon Z\to\mathbb N$ of finite support, $X^\mu=\prod_zX_z^{\mu(z)}$. For $\mu\in M$ and
$p\in P$ the finite product $\prod_z(t_{p,z},\phi_{p,z})^{\mu(z)}$ lies in $\psN$ by \ref{p8:ps:AM1} (the empty product is $(1,1)$); its first component is
$\prod_zt_{p,z}^{\mu(z)}$ and its $(\eta,i)$-component $\prod_z\phi_{p,z,(\eta,i)}^{\mu(z)}$. Let $\varepsilon'=\varepsilon/(1+\sum_\mu|b_\mu|)$ and $\eta_0$ as in \ref{p8:ps:AM3} for
$\varepsilon'$; it serves for all elements of $\psN$ at once. For $\eta\in(0,\eta_0)$ and $p\in P$ the difference in question is
$\sum_\mu b_\mu\bigl(\sum_ic_{\eta,i}\prod_z\phi_{p,z,(\eta,i)}^{\mu(z)}-\prod_zt_{p,z}^{\mu(z)}\bigr)$, of absolute value $\le\sum_\mu|b_\mu|\varepsilon'\le\varepsilon$.
(b) \ref{p8:ps:AM3} for the element $(1,1)$ of $\psN$.
\end{proof}

\subsubsection*{Newton polynomials}
Define polynomials $\mathcal N_j(m)$, $j\ge0$, $m\ge1$, with integer coefficients in variables $X_1,X_2,\dots$ by
\[
\mathcal N_0(m)=1,\qquad \mathcal N_{j+1}(m)=X_m\,\mathcal N_j(1)-j\,\mathcal N_j(m+1).
\]
By induction on $j$, $\mathcal N_j(m)$ involves only the variables $X_{m'}$ with $m'\ge1$. For a sequence $p=(p_m)_{m\ge1}$ in a commutative ring we write
$\mathcal N_j(m)(p)$ for the value at $X_m\mapsto p_m$, and $e_j(\lambda_1,\dots,\lambda_n)$ for the elementary symmetric functions ($e_0=1$, $e_j=0$ for $j>n$).

\begin{lemma}[\NumberTag{ABS}\enspace Newton's identities]\label{p8:ps:lem:newton}
Let $\lambda_1,\dots,\lambda_n$ be elements of a commutative ring and $p_m=\sum_{a=1}^n\lambda_a^m$ \textup{(}$m\ge1$\textup{)}. Then $\mathcal N_j(1)(p)=j!\,e_j(\lambda_1,\dots,\lambda_n)$
for every $j\ge0$.
\end{lemma}
\begin{proof}
\emph{Claim.} For any sequence $p$, any element $a$ and $p'_m=a^m+p_m$: for all $j\ge0$, $m\ge1$,
\[
\mathcal N_{j+1}(m)(p')=\mathcal N_{j+1}(m)(p)+j\,a\,\mathcal N_j(m)(p)+a^m\,\mathcal N_j(1)(p).
\]
For $j=0$ both sides are $a^m+p_m$. Assume the claim for $j$ (all $m$). By the claim at $m=1$, $\mathcal N_{j+1}(1)(p')=\mathcal N_{j+1}(1)(p)+(j+1)a\,\mathcal N_j(1)(p)$; with
the claim at $m+1$, and writing $\mathcal N$ for values at $p$,
\begin{align*}
\mathcal N_{j+2}(m)(p')&=(a^m+p_m)\bigl(\mathcal N_{j+1}(1)+(j+1)a\mathcal N_j(1)\bigr)\\
&\qquad-(j+1)\bigl(\mathcal N_{j+1}(m+1)+ja\mathcal N_j(m+1)+a^{m+1}\mathcal N_j(1)\bigr)\\
&=a^m\mathcal N_{j+1}(1)+\bigl(p_m\mathcal N_{j+1}(1)-(j+1)\mathcal N_{j+1}(m+1)\bigr)\\
&\qquad+(j+1)a\bigl(p_m\mathcal N_j(1)-j\mathcal N_j(m+1)\bigr)\\
&=a^m\mathcal N_{j+1}(1)+\mathcal N_{j+2}(m)(p)+(j+1)a\,\mathcal N_{j+1}(m)(p),
\end{align*}
the claim for $j+1$ (the terms $\pm(j+1)a^{m+1}\mathcal N_j(1)$ cancel).

\emph{The lemma}, by induction on $n$. For $n=0$, $p=0$; $\mathcal N_0(1)=1=0!e_0$, and $\mathcal N_{j+1}(m)(0)=0$ for all $j\ge0$, $m\ge1$ (for $j=0$ it is $X_m$ at $0$; for $j\ge1$ it is
$0\cdot\mathcal N_j(1)(0)-j\mathcal N_j(m+1)(0)=0$ by induction), which is $(j+1)!e_{j+1}()=0$. For $n\to n+1$, put $a=\lambda_{n+1}$ and let $p$, $p'$ be the power sums of
$\lambda_1,\dots,\lambda_n$ and of $\lambda_1,\dots,\lambda_{n+1}$. The case $j=0$ is trivial; for $j+1$ the claim at $m=1$ and the induction hypothesis give
$\mathcal N_{j+1}(1)(p')=(j+1)!e_{j+1}(\lambda_1,\dots,\lambda_n)+(j+1)a\,j!\,e_j(\lambda_1,\dots,\lambda_n)=(j+1)!\,e_{j+1}(\lambda_1,\dots,\lambda_{n+1})$.
\end{proof}

\begin{corollary}[\NumberTag{LIN}\enspace Traces of powers]\label{p8:ps:cor:charpoly}
Let $k$ be an algebraically closed field of characteristic $0$, $M\in M_n(k)$ and $p_m=\tr(M^m)$ \textup{(}$m\ge1$\textup{)}.
\textup{(a)} For $0\le i\le n$ the coefficient of $X^i$ in $\det(X-M)$ is $\frac{(-1)^{n-i}}{(n-i)!}\,\mathcal N_{n-i}(1)(p)$.
\textup{(b)} $\mathcal N_{n+1}(1)(p)=0$.
\end{corollary}
\begin{proof}
$M$ is conjugate to an upper triangular matrix $U$ whose diagonal entries $\lambda_1,\dots,\lambda_n$ are the roots of $\det(X-M)$ with multiplicity; $U^m$ is upper
triangular with diagonal $\lambda_a^m$, so $p_m=\sum_a\lambda_a^m$. (a) $\det(X-M)=\prod_a(X-\lambda_a)=\sum_{i=0}^n(-1)^{n-i}e_{n-i}(\lambda)X^i$, and
$e_{n-i}(\lambda)=\mathcal N_{n-i}(1)(p)/(n-i)!$ by \cref{p8:ps:lem:newton}. (b) $\mathcal N_{n+1}(1)(p)=(n+1)!\,e_{n+1}(\lambda_1,\dots,\lambda_n)=0$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Newton polynomials at a quasi-idempotent]\label{p8:ps:lem:newtonnat}
Let $A$ be an algebra over a field $k$, $\tau\colon A\to k$ a $k$-linear map, $l\in k$, and $y\in A$ with $y^{m+1}=l^my$ for all $m\ge0$ \textup{(}$l^0=1$\textup{)}. Evaluate at
$X_m\mapsto\tau(y^m)$. Then $\mathcal N_{j+1}(m)=l^{m-1}\prod_{i=0}^{j}(\tau(y)-il)$ for all $j\ge0$, $m\ge1$. In particular, if $\mathcal N_{n+1}(1)$ vanishes there, then
$\tau(y)=jl$ for some $j\in\{0,1,\dots,n\}$.
\end{lemma}
\begin{proof}
$\tau(y^m)=l^{m-1}\tau(y)$ for $m\ge1$. For $j=0$, $\mathcal N_1(m)=X_m\mapsto l^{m-1}\tau(y)$. If the formula holds for $j$ (all $m$), then
$\mathcal N_{j+2}(m)=X_m\mathcal N_{j+1}(1)-(j+1)\mathcal N_{j+1}(m+1)\mapsto l^{m-1}\tau(y)\prod_{i\le j}(\tau(y)-il)-(j+1)l^m\prod_{i\le j}(\tau(y)-il)=l^{m-1}\prod_{i\le j+1}(\tau(y)-il)$.
For the last claim take $j=n$, $m=1$: a product in the field $k$ vanishes, so one factor does.
\end{proof}

\subsection{Functions obeying the trace identities}\label{p8:ps:sec:pt}
In this subsection $k=\Qlbar$ and $G$ is a group.
\begin{definition}[Trace identities]\label{p8:ps:def:ti}
A function $T\colon G\to k$ \emph{obeys the trace identities of degree $n$} if every $B\in k[X_G]$ such that $B\bigl((\tr x(g))_{g\in G}\bigr)=0$ for every group homomorphism
$x\colon G\to\GL_n(k)$ also satisfies $B(T)=0$.
\end{definition}

\begin{lemma}[\NumberTag{LIN}\enspace Linearisation]\label{p8:ps:lem:lin}
Let $T$ obey the trace identities of degree $n$ and let $t\colon k[G]\to k$ be its $k$-linear extension.
\textup{(a)} If $B\in k[X_{k[G]}]$ satisfies $B\bigl((\tr\rho(a))_{a\in k[G]}\bigr)=0$ for every $k$-algebra homomorphism $\rho\colon k[G]\to M_n(k)$, then $B\bigl((t(a))_a\bigr)=0$.
\textup{(b)} For all $a,b,s_1,\dots,s_N,b_1,\dots,b_N\in k[G]$ with $N=n^2+1$:
$t(ab)=t(ba)$; $t(1)=n$; $\mathcal N_{n+1}(1)$ vanishes at $X_m\mapsto t(a^m)$; and $\det\bigl(t(s_ib_j)\bigr)_{i,j=1}^N=0$.
\end{lemma}
\begin{proof}
(a) Let $\beta\colon k[X_{k[G]}]\to k[X_G]$ be the $k$-algebra homomorphism with $\beta(X_a)=\sum_ga_gX_g$ for $a=\sum_ga_gg$. For $h\colon G\to k$ with linear extension $\tilde h$,
$\beta(B)(h)=B\bigl((\tilde h(a))_a\bigr)$: both sides are $k$-algebra homomorphisms in $B$ and agree on the generators $X_a$. For a homomorphism $x\colon G\to\GL_n(k)$ with
extension $\rho_x\colon k[G]\to M_n(k)$, the linear extension of $g\mapsto\tr x(g)$ is $a\mapsto\tr\rho_x(a)$; so $\beta(B)\bigl((\tr x(g))_g\bigr)=B\bigl((\tr\rho_x(a))_a\bigr)=0$.
Hence $\beta(B)(T)=0$, which is $B\bigl((t(a))_a\bigr)=0$.
(b) Apply (a) to $X_{ab}-X_{ba}$; to $X_1-n$; to the image of $\mathcal N_{n+1}(1)$ under $X_m\mapsto X_{a^m}$; and to $\det(X_{s_ib_j})_{i,j}$. For an algebra homomorphism $\rho$ these vanish
at $(\tr\rho(\cdot))$: $\tr(\rho(a)\rho(b))=\tr(\rho(b)\rho(a))$; $\tr\rho(1)=\tr1_n=n$; $\tr\rho(a^m)=\tr(\rho(a)^m)$ and \cref{p8:ps:cor:charpoly}(b); and the $N>n^2=\dim M_n(k)$
matrices $\rho(s_i)$ satisfy a relation $\sum_ic_i\rho(s_i)=0$ with $c\ne0$, so $\sum_ic_i\tr(\rho(s_i)\rho(b_j))=0$ for every $j$: the rows of $(\tr\rho(s_ib_j))_{i,j}$ are linearly
dependent and its determinant is $0$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Evaluation points]\label{p8:ps:lem:points}
Let $f_1,\dots,f_N\colon Y\to k$ be linearly independent functions on a set $Y$. There are $y_1,\dots,y_N\in Y$ with $\det\bigl(f_i(y_j)\bigr)_{i,j}\ne0$.
\end{lemma}
\begin{proof}
Let $U\subseteq k^N$ be the span of the vectors $(f_1(y),\dots,f_N(y))$, $y\in Y$. If $U\ne k^N$, a nonzero linear form $(u_i)\mapsto\sum_ic_iu_i$ vanishes on $U$, i.e.\
$\sum_ic_if_i=0$, a contradiction. So $N$ of these vectors, for $y=y_1,\dots,y_N$, form a basis, and the matrix with these columns is invertible.
\end{proof}

\begin{proposition}[\NumberTag{ABS}\enspace The quotient algebra]\label{p8:ps:prop:quot}
Let $T$ obey the trace identities of degree $n$, $t$ its linear extension, and $I=\{a\in k[G]:t(ab)=0\text{ for all }b\in k[G]\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $I$ is a two-sided ideal and $t(I)=0$. On $\psA=k[G]/I$ the induced linear form $\tau$ satisfies $\tau(xy)=\tau(yx)$, $\tau(1)=n$, and: if $x\in\psA$ and
$\tau(xy)=0$ for all $y\in\psA$, then $x=0$.
\item $\dim_k\psA\le n^2$.
\item If $y\in\psA$, $l\in k$ and $y^{m+1}=l^my$ for all $m\ge0$, then $\tau(y)\in\{0,l,2l,\dots,nl\}$. In particular $\tau(y)=0$ if $y^2=0$, and $\tau(e)\in\{0,1,\dots,n\}$
if $e^2=e$.
\item If $x\in\psA$ and $xax=0$ for all $a\in\psA$, then $x=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $I$ is a subspace. For $a\in I$ and $c,b\in k[G]$: $t((ac)b)=t(a(cb))=0$, and $t((ca)b)=t(a(bc))=0$ by $t(uv)=t(vu)$ (\cref{p8:ps:lem:lin}(b)). $t(a)=t(a\cdot1)=0$ for
$a\in I$. So $\tau$ is defined, and inherits $\tau(xy)=\tau(yx)$ and $\tau(1)=t(1)=n$. If $a\in k[G]$ has image $x$ with $\tau(xy)=0$ for all $y$, then $t(ab)=0$ for all
$b$, so $a\in I$ and $x=0$.
(b) Otherwise there are $s_1,\dots,s_N\in k[G]$, $N=n^2+1$, with linearly independent images in $\psA$. The functions $f_i(b)=t(s_ib)$ on $Y=k[G]$ are then linearly
independent: if $\sum_ic_if_i=0$, then $\sum_ic_is_i\in I$, so $c=0$. \Cref{p8:ps:lem:points} gives $b_j$ with $\det(t(s_ib_j))\neq0$, contradicting \cref{p8:ps:lem:lin}(b).
(c) Let $\tilde y\in k[G]$ lift $y$; then $t(\tilde y^m)=\tau(y^m)$, so $\mathcal N_{n+1}(1)$ vanishes at $X_m\mapsto\tau(y^m)$ (\cref{p8:ps:lem:lin}(b)), and
\cref{p8:ps:lem:newtonnat} for $A=\psA$ gives the claim. If $y^2=0$, then $y^{m+1}=0^my$ for all $m$ (for $m=0$ both sides are $y$); if $e^2=e$, then $e^{m+1}=1^me$.
(d) For $a\in\psA$, $(xa)^2=(xax)a=0$, so $\tau(xa)=0$ by (c); hence $x=0$ by (a).
\end{proof}

\begin{proposition}[\NumberTag{ABS}\enspace Structure of the quotient]\label{p8:ps:prop:struct}
In the situation of \cref{p8:ps:prop:quot} there are $b\ge0$ and pairwise non-isomorphic simple $\psA$-modules $W_1,\dots,W_b$, finite-dimensional over $k$, such that
the homomorphism $\psi\colon\psA\to\End_k(W_1)\oplus\dots\oplus\End_k(W_b)$ given by the actions is an isomorphism of $k$-algebras.
\end{proposition}
\begin{proof}
$\psA$ is finite-dimensional (\cref{p8:ps:prop:quot}(b)). Let $0=M_0\subset M_1\subset\dots\subset M_r=\psA$ be a composition series of the left module $\psA$ (left ideals with
simple quotients; it exists \cite[pp.~187--188]{GoodmanWallach2009}), and let $W_1,\dots,W_b$ be representatives of the isomorphism classes of the $M_i/M_{i-1}$. ($r=0$ means $\psA=0$,
$b=0$, and $\psi$ is the isomorphism of zero algebras.)

\emph{$\psi$ is surjective.} The $W_c$ are finite-dimensional, irreducible and pairwise non-isomorphic, so the image of $\psA$ acting on $W_1\oplus\dots\oplus W_b$ is
$\End(W_1)\oplus\dots\oplus\End(W_b)$, block-diagonally \cite[proof of Lemma~4.1.18, p.~187]{GoodmanWallach2009}. The source states this for an associative algebra
with unit over $\C$ and finite-dimensional irreducible pairwise inequivalent representations; it applies here through the field isomorphism $\iota\colon\C\to\Qlbar$, as in
\cref{p8:sd6:prop:join}(a): $\psA$ is a $\C$-algebra and every $W_c$ a $\C$-vector space through $\iota$,
with the same subspaces, submodules, module isomorphisms, dimensions and linear maps (so $\End_\C(W_c)=\End_k(W_c)$, and irreducibility and pairwise
non-isomorphism are unchanged).

\emph{$\psi$ is injective.} $J=\ker\psi$ is a two-sided ideal. An element $x\in J$ acts as $0$ on every $W_c$, hence on every $M_i/M_{i-1}$ (isomorphic to some $W_c$),
i.e.\ $xM_i\subseteq M_{i-1}$. For $x_1,\dots,x_r\in J$: $x_1x_2\cdots x_r=x_1\cdots x_r\cdot1$ with $1\in M_r$, so it lies in $M_0=0$. Suppose $J\ne0$, and let $q\ge1$ be the
largest integer such that some product $x=x_1\cdots x_q$ of $q$ elements of $J$ is nonzero ($q<r$). For $a\in\psA$, $xax=x_1\cdots x_q(ax_1)x_2\cdots x_q$ is a product of $2q>q$
elements of $J$ ($ax_1\in J$), hence $0$. By \cref{p8:ps:prop:quot}(d), $x=0$, a contradiction. So $J=0$.
\end{proof}

\begin{theorem}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace Functions obeying the trace identities are traces]\label{p8:ps:thm:pt}
Let $G$ be a group, $n\ge0$, and $T\colon G\to\Qlbar$ obey the trace identities of degree $n$. Then there is a homomorphism $r\colon G\to\GL_n(\Qlbar)$ satisfying \textup{(At2)}
with $\tr r(g)=T(g)$ for all $g\in G$.
\end{theorem}
\begin{proof}
Let $\psA$, $\tau$, $\psi$, $W_1,\dots,W_b$ be as in \cref{p8:ps:prop:quot,p8:ps:prop:struct}, $d_c=\dim W_c\ge1$, and for each $c$ choose a basis of $W_c$; let $E^c_{ab}\in\End(W_c)$
($1\le a,b\le d_c$) be the matrix units, regarded in the $c$-th summand. Put $\tau'=\tau\circ\psi^{-1}$; it is linear with $\tau'(zz')=\tau'(z'z)$. As
$E^c_{ab}=E^c_{a1}E^c_{1b}$ and $E^c_{1b}E^c_{a1}=\delta_{ab}E^c_{11}$, $\tau'(E^c_{ab})=\delta_{ab}m_c$ with $m_c=\tau'(E^c_{11})$. $E^c_{11}$ is idempotent, so
$m_c\in\{0,1,\dots,n\}$ (\cref{p8:ps:prop:quot}(c)); as $k$ has characteristic $0$, the elements $0,1,\dots,n$ of $k$ are distinct, and we regard
$m_c$ as an integer in $[0,n]$. Since the matrix units of all summands span and $\tr(E^c_{ab})=\delta_{ab}$,
\begin{equation}\label{p8:ps:eq:tau}
\textstyle\tau(x)=\sum_{c=1}^bm_c\,\tr_{W_c}(x)\qquad(x\in\psA),
\end{equation}
$\tr_{W_c}(x)$ the trace of $x$ acting on $W_c$. At $x=1$: $\sum_cm_cd_c=\tau(1)=n$ in $k$, hence in $\mathbb Z$ (characteristic $0$). Let $V=\bigoplus_cW_c^{\oplus m_c}$, an $\psA$-module of dimension $n$; in a basis of $V$ its action
is a $k$-algebra homomorphism $\varphi\colon\psA\to M_n(k)$ with $\tr\varphi(x)=\sum_cm_c\tr_{W_c}(x)=\tau(x)$ by \eqref{p8:ps:eq:tau}. Let $\pi\colon G\to\psA$ map $g$ to its class and
$r=\varphi\circ\pi$. Then $r$ is multiplicative with $r(1)=1$, so $r(g)\in\GL_n(k)$ with inverse $r(g^{-1})$, and $\tr r(g)=\tau(\pi(g))=t(g)=T(g)$.
(At2): $G$ spans $k[G]$, so $\pi(G)$ spans $\psA$ and $A_r=\varphi(\psA)$. Let $a=\varphi(x)\in A_r$ with $\tr(ar(g))=0$ for all $g$. Then $\tau(x\pi(g))=\tr\varphi(x\pi(g))=0$ for all $g$, so
$\tau(xy)=0$ for all $y\in\psA$, $x=0$ (\cref{p8:ps:prop:quot}(a)), and $a=0$.
\end{proof}
In fact every $m_c\ge1$ (if $m_c=0$, $\tau(E^c_{11}y)=0$ for all $y$ by \eqref{p8:ps:eq:tau}, against \cref{p8:ps:prop:quot}(a)), so $\varphi$ is injective; this is not used.

\begin{lemma}[\NumberTag{GAL}\enspace Continuity from the trace]\label{p8:ps:lem:cont}
Let $G$ be a topological group and $r\colon G\to\GL_n(\Qlbar)$ a homomorphism satisfying \textup{(At2)} such that $g\mapsto\tr r(g)$ is continuous. Then $r$ is continuous
\textup{(}as a map to $M_n(\Qlbar)$; so is $g\mapsto r(g)^{-1}=r(g^{-1})$\textup{)}.
\end{lemma}
\begin{proof}
For $h\in G$ let $L_h\colon A_r\to\Qlbar$, $a\mapsto\tr(ar(h))$. By (At2) the $L_h$ have no common zero in $A_r$ except $0$. $A_r$ is finite-dimensional, so the $L_h$ span its
dual: a proper subspace of the dual is annihilated by a nonzero element of $A_r$. Hence for each entry $(i,j)$ there are $h_1,\dots,h_q\in G$ and $c_1,\dots,c_q\in\Qlbar$ with
$a_{ij}=\sum_lc_lL_{h_l}(a)$ for all $a\in A_r$, so $r(g)_{ij}=\sum_lc_l\tr(r(g)r(h_l))=\sum_lc_l\tr r(gh_l)$. The maps $g\mapsto gh_l$ and $\tr r$ are continuous, hence so is every entry
of $r$. Inversion on $G$ is continuous.
\end{proof}

\subsection{The limit of traces}\label{p8:ps:sec:limit}
\begin{theorem}[\AnalysisTag{REP}\enspace A limit of traces is the trace of a continuous representation]\label{p8:ps:thm:limit}
Let $K=\Qlbar$, $\psN$ an approximating monoid for $(c_{\eta,i})$ \textup{(}index set $\psS$\textup{)}, $G$ a topological group, $n\ge0$, and $r_x\colon G\to\GL_n(\Qlbar)$ a continuous
homomorphism for each $x\in\psS$. Let $L\subseteq\Qlbar$ be a subset in which every Cauchy sequence converges in $\Qlbar$ \textup{(}for instance a complete subset\textup{)}. For each $g\in G$
let $D_g$ be a set with a proper filter $\psF_g$ and $\nu_g\colon D_g\to\psN$, $\nu_g(d)=(t_g(d),\phi_g(d))$, such that
\begin{enumerate}[label=\textup{(LT\arabic*)}]
\item\label{p8:ps:LT1} $\{d\in D_g:t_g(d)\in L\}\in\psF_g$;
\item\label{p8:ps:LT2} for each $x\in\psS$, $\phi_g(d)_x\to\tr r_x(g)$ along $\psF_g$.
\end{enumerate}
Then there is a continuous homomorphism $\rho\colon G\to\GL_n(\Qlbar)$ satisfying \textup{(At2)} such that $\bigl(\tr\rho(g),(\tr r_x(g))_{x\in\psS}\bigr)\in\psN$ for every $g\in G$;
moreover $t_g(d)\to\tr\rho(g)$ along $\psF_g$.
\end{theorem}
\begin{proof}
For $\eta>0$ put $\sigma_\eta(g)=\sum_{i\in I_\eta}c_{\eta,i}\tr r_{(\eta,i)}(g)$, a continuous function of $g$.

\emph{Step 1 (Cauchy).} Fix $g$ and $\varepsilon>0$. Take $\eta_0$ as in \ref{p8:ps:AM3} for $\varepsilon/4$ and some $\eta\in(0,\eta_0)$; let $C=1+\sum_i|c_{\eta,i}|$. By \ref{p8:ps:LT2} for the
finitely many $x=(\eta,i)$ and the closure of $\psF_g$ under finite intersections, $X_\varepsilon=\{d:|\phi_g(d)_{(\eta,i)}-\tr r_{(\eta,i)}(g)|\le\varepsilon/(4C)\text{ for all }i\in I_\eta\}$
lies in $\psF_g$. For $d\in X_\varepsilon$, \ref{p8:ps:AM3} for $\nu_g(d)\in\psN$ gives
$|t_g(d)-\sigma_\eta(g)|\le|t_g(d)-\sum_ic_{\eta,i}\phi_g(d)_{(\eta,i)}|+\sum_i|c_{\eta,i}|\,\varepsilon/(4C)\le\varepsilon/2$; so $|t_g(d)-t_g(d')|\le\varepsilon$ for $d,d'\in X_\varepsilon$.

\emph{Step 2 (the limit $T(g)$).} $Y_k=X_1\cap X_{1/2}\cap\dots\cap X_{1/k}\cap\{d:t_g(d)\in L\}$ lies in $\psF_g$ (\ref{p8:ps:LT1}), so it is non-empty; choose $d_k\in Y_k$. For $k'\ge k$,
$d_k,d_{k'}\in X_{1/k}$, so $|t_g(d_k)-t_g(d_{k'})|\le1/k$: $(t_g(d_k))_k$ is a Cauchy sequence in $L$, with a limit $T(g)\in\Qlbar$. For $d\in Y_k$ and $k'\ge k$,
$|t_g(d)-t_g(d_{k'})|\le1/k$, so $|t_g(d)-T(g)|\le1/k$. Hence $t_g(d)\to T(g)$ along $\psF_g$.

\emph{Step 3 (the limit point lies in $\psN$).} Let $\pi_g=\bigl(T(g),(\tr r_x(g))_x\bigr)$ and $W$ a basic neighbourhood of $\pi_g$ (given by $\varepsilon$ and a finite $\psS_0$). By Step 2,
\ref{p8:ps:LT2} and finite intersections, the set of $d$ with $\nu_g(d)\in W$ lies in $\psF_g$, so it is non-empty, and $W$ meets $\psN$. So $\pi_g$ lies in the closure of $\psN$,
which is $\psN$ (\ref{p8:ps:AM2}).

\emph{Step 4 ($T$ is continuous).} By \ref{p8:ps:AM3} applied to the elements $\pi_g$, for every $\varepsilon>0$ there is $\eta$ with $|\sigma_\eta(g)-T(g)|\le\varepsilon$ for all $g\in G$.
Given $g_0$ and $\varepsilon$, choose such $\eta$ and a neighbourhood $U$ of $g_0$ with $|\sigma_\eta(g)-\sigma_\eta(g_0)|\le\varepsilon$ on $U$; then $|T(g)-T(g_0)|\le3\varepsilon$ on $U$.

\emph{Step 5 ($T$ obeys the trace identities of degree $n$).} Let $B\in\Qlbar[X_G]$ vanish at $(\tr x(g))_g$ for every homomorphism $x\colon G\to\GL_n(\Qlbar)$. By
\cref{p8:ps:lem:eval}(a) with $Z=G$, $P$ a point and the elements $\pi_g\in\psN$, for every $\varepsilon>0$ there is $\eta$ with
$\bigl|\sum_ic_{\eta,i}B\bigl((\tr r_{(\eta,i)}(g))_g\bigr)-B(T)\bigr|\le\varepsilon$. Each $B\bigl((\tr r_{(\eta,i)}(g))_g\bigr)$ is $0$, so $|B(T)|\le\varepsilon$ for every $\varepsilon$, and $B(T)=0$.

\emph{Step 6.} By \cref{p8:ps:thm:pt} there is $\rho$ with (At2) and $\tr\rho=T$; by Step 4 and \cref{p8:ps:lem:cont} it is continuous; $\pi_g\in\psN$ is the stated
membership (Step 3), and Step 2 is the last claim.
\end{proof}

\begin{remark}[Interface with the split case]\label{p8:ps:rem:interface}
\Cref{p8:sc:prop:attached} applies \cref{p8:ps:thm:limit} to the Frobenius data, with the filter of \cref{p8:def:most}(b). The text asks only that Cauchy sequences in the coefficient set converge; the formal proof asks completeness. \Cref{p8:sc:prop:compat} uses \cref{p8:ps:lem:eval} to obtain convergence of traces, coefficient sums and the polynomial expressions needed for \cref{p8:lt:prop:off}. \Cref{p8:sc:thm:split} applies \cref{p8:ps:lem:eigen} to its Hecke operators. The suppliers for this last application are the density result \cref{p8:sc:thm:density} and the contraction property \cref{p8:sc:prop:hecke}. The trace theorem uses \cite{GoodmanWallach2009}.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:ps:rem:corr}
In \cref{p8:ps:prop:struct}, the text uses a composition series of the regular module and the cited image theorem in place of the formal proof's application of Wedderburn--Artin. \Cref{p8:ps:thm:pt} is stated over $\Qlbar$ only, where it is used, while the formal proof works over every algebraically closed field of characteristic zero. The text derives (At2) directly from non-degeneracy of the trace form. \Cref{p8:ps:thm:limit} uses a proper filter on a set mapped to the monoid and asks only for convergence of Cauchy sequences in the coefficient set; it also states the convergence of the traces, which the formal proof establishes without exporting. The proof here uses an explicit sequence in place of a Cauchy-filter argument. \Cref{p8:ps:lem:newtonnat,p8:ps:prop:quot}(c) records a bound on the index that is implicit in the formal proof's proof. \Cref{p8:ps:lem:eval} expands into monomials where the formal proof uses induction on polynomials.
\end{remark}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\Ep}{E^{+}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Fm}{\mathcal F}
\providecommand{\xlab}[1]{\texttt{#1}}
\newcommand{\scGf}{G_f}
\newcommand{\scK}{K^{\rm st}}
\newcommand{\scr}{\varrho}
\newcommand{\scm}{\mathsf m}
\newcommand{\scMC}{\mathfrak M}
\newcommand{\scP}{\mathcal P}
\newcommand{\scS}{\mathcal S}
\newcommand{\scA}{\mathcal A}
\newcommand{\scSph}{\mathrm{Sph}}
\newcommand{\scN}{\mathsf N}
\newcommand{\scSig}{\Sigma}
\newcommand{\scU}{\overline{S}^{\,\mathrm u}}
\newcommand{\scSeed}{\mathrm{Seed}}

\section{Passing to limits: density, Hecke actions and local conditions}\label{p8:sc:sec}

This section proves the results assembled in \cref{p8:sc:thm:split}. An ultrametric Stone--Weierstrass theorem (\cref{p8:sc:thm:sw}); free weights (\cref{p8:sc:lem:free,p8:sc:lem:lacunary}); continuous functions factoring through a family of matrices with entries in one finite extension of $\Q_\ell$ are uniform limits of matrix coefficients of free weights (\cref{p8:sc:thm:mc}); the $\ell$-adic model of a form is a uniform limit of models of forms of a prescribed type whose weights are free at chosen infinite places (\cref{p8:sc:thm:density}). Hecke operators at split places act on $\ell$-adic functions as sup-norm contractions with explicit eigenvalues on models (\cref{p8:sc:prop:hecke}). Places apart (\cref{p8:sc:lem:apart}); levels of a cuspidal type (\cref{p8:sc:lem:typelevel}); such spaces of forms are spanned by eigenforms (\cref{p8:sc:lem:span}); the seed for free weights (\cref{p8:sc:prop:freeseed}). The attached limit (\cref{p8:sc:prop:attached,p8:sc:prop:coeff}), the local clauses at the limit (\cref{p8:sc:prop:compat}), and the output theorem (\cref{p8:sc:thm:split}), with the hypotheses, conclusions and quantifiers stated there. The assembly uses the free-weight seed \cref{p8:sd9:thm:seed}, the approximating-monoid and trace-limit results \cref{p8:ps:thm:limit,p8:lt:thm:clauses}, and the data of \cref{p8:subsec:data}. The output \cref{p8:sc:thm:split} feeds the next module (\S\ref{p8:sc:sec:out}).

\subsection{Setting}\label{p8:sc:sec:setting}
\emph{Fields and places.} $E$ is a CM field with complex conjugation $x\mapsto\bar x$ and CM type $\Phi$; for an infinite place $\tau$ of $E$ we write
$\Phi_\tau$ for the embedding of $\Phi$ above $\tau$ and $\overline{\Phi_\tau}(x)=\overline{\Phi_\tau(x)}=\Phi_\tau(\bar x)$. We assume
$\mu_{5040}\subset E$ and $K_0=\Q(\sqrt{-d_0})\subseteq E$ with $d_0\equiv3\bmod4$, as in \S\ref{p8:sd9:sec:setting}, whose notation we keep: $u(x)$ is the
place of $K_0$ below a finite place $x$ of $E$, \emph{SPD} places of $K_0$ are those of \cref{p8:sd9:sec:setting}, $\ell$ is a prime, $\iota\colon\C\to\Qlbar$ a field isomorphism,
$G_E$, Frobenius data, $\Fm$, $\Fm_g$ and local data are those of \S\ref{p8:subsec:data}. If $u$ is SPD, then $u\neq\bar u$ and $\cO_{K_0}/u=\mathbb F_p$
(\cref{p8:sd9:lem:spd}(b) and the remark after it); so a place $x$ of $E$ with $u(x)$ SPD is split over $\Ep$ ($\bar x$ lies above $\overline{u(x)}\neq u(x)$).
Nothing else about $E$ is used: the statements below hold for every such field (this matters for \cref{p8:or:thm:odd}; see \S\ref{p8:sc:sec:out}).

\emph{Groups and forms.} $a\ge1$; $\scGf$, $\Gamma_U=\GL_a(E)\cap\scGf$, $\scK=\scGf\cap\GL_a(\Ohat)$, the embedding $o_w\colon\GL_a(E_w)\to\scGf$ at a split place $w$,
$K_w=\GL_a(\cO_w)$, $D_j=\mathrm{diag}(\varpi_w1_j,1_{a-j})$, right translation $(\scr(h)F)(g)=F(gh)$, forms of weight $\kappa$, the operators $T_{w,j}$
($T_{w,j}=0$ for $j>a$) and ``spherical at $w$'' are those of \S\ref{p8:sd9:sec:setting}. For $g\in\scGf$ and a finite place $x$, $g_x=1$ if and only if $g_{\bar x}=1$
(proof of \cref{p8:sd9:lem:level}, ``Components''); more generally, changing the components of $g$ on a set of places stable under $x\mapsto\bar x$ to those of
another element of $\scGf$ gives an element of $\scGf$ (the condition $g^*g=1$ couples only $x$ and $\bar x$). For a finite set $S$ of finite places
put $\scK_S=\{k\in\scK:k_x=1\ (x\in S)\}$, and for a finite place $w$ put $\scK_{(w)}=\{k\in\scK:k_x=1\ (x\notin\{w,\bar w\})\}$. A function on $\scGf$ is
\emph{spherical at $w$} if it is fixed by $\scr(\scK_{(w)})$; for split $w$, $\scK_{(w)}=o_w(K_w)$ (an element of $\scK_{(w)}$ is determined by its component at
$w$, which is integral), so this is the notion of \cref{p8:sd9:sec:setting}. A function $f$ on $\scGf$ \emph{has Hecke polynomial} $P$ at a split $w$ if it is spherical at $w$ and there are
$t_j\in\C$ ($j\in\N$) with $T_{w,j}f=t_jf$ for all $j$ and $P=\sum_{j=0}^a(-1)^jq_w^{j(j-1)/2}t_jX^{a-j}$; if $f\neq0$ then $t_0=1$ ($T_{w,0}=1$) and $P$ is monic of
degree $a$. A form is \emph{spherical off $S$ with Hecke polynomials $Q=(Q_w)_w$} if it satisfies (Sd2) of \cref{p8:sd9:def:data} with this $S$ and $P=Q$. A
form $f$ of weight $\kappa$ is an \emph{eigenform for} a family $P=(P_w)_w$ of complex polynomials if $f\neq0$ and, for all but finitely many finite places
$w$ with $q_w$ prime, $w$ is split and $f$ has Hecke polynomial $P_w$ at $w$.

\emph{Weights.} A weight $\kappa$ (of rank $a$) is as in \cref{p8:sd2:def:weight}: column numbers $\kappa_\tau(h)\in\N$ ($1\le h<a$) and exponents $e_\tau\in\Z$ at each
infinite place $\tau$, with jumps $J_\sigma(\kappa)$ at the embeddings $\sigma$; $J_\sigma(\kappa)$ depends only on $\kappa_\tau,e_\tau$ for the place $\tau$ of $\sigma$.
$W_\kappa=\bigotimes_\tau W_{\kappa,\tau}$ is the module of Part~III, Definition~\xlab{p3:def:algform}, with coordinates indexed by $I_\kappa=\prod_\tau I_{\kappa,\tau}$ (standard
fillings), and $\rho_\kappa(A)=\bigotimes_\tau\det(A_\tau)^{e_\tau}S_\tau(A_\tau)$ for $A=(A_\tau)_\tau$. For a set $T$ of infinite places, $\kappa|_T$ is the weight on the places of $T$
(the same data indexed by $T$) and $\rho_\kappa=\rho_{\kappa|_T}\otimes\rho_{\kappa|_{T^c}}$, $I_\kappa=I_{\kappa|_T}\times I_{\kappa|_{T^c}}$. Weights indexed by an arbitrary finite set $T$
and a rank $N$ are defined in the same way. The products of minors $b_\iota$ ($\iota\in I_\kappa$) are those of Part~III: for an $N\times N$ matrix $Y$ and a filling $\iota$ of the
diagram, $b_\iota(Y)$ is the product over the columns (of height $h<N$) of the minors of $Y$ in the leading $h$ columns and the rows given by the column.
\emph{Free integers} are those of \S\ref{p8:sd6:sec:setting}; a weight $\kappa$ is \emph{free at $\tau$} if the multiset $J_{\Phi_\tau}(\kappa)$ is free.

\begin{lemma}[\NumberTag{LIN}\enspace $\rho_\kappa$ with $\ell$-adic coefficients]\label{p8:sc:lem:rho}
The entries of $S_\tau(A)$ are polynomials with integer coefficients in the entries of $A$. Hence $\rho_\kappa(A)$ is defined for $A\in\prod_\tau\GL_N(k)$, $k$ any field of
characteristic $0$; $\rho_\kappa(AB)=\rho_\kappa(A)\rho_\kappa(B)$, $\rho_\kappa(1)=1$; for every polynomial matrix $Y$ over $k$, $b_\iota(AY)=\sum_{\iota'}S(A)_{\iota\iota'}b_{\iota'}(Y)$; and
$s(\rho_\kappa(A))=\rho_\kappa(s(A))$ for every field homomorphism $s$ (applied entrywise).
\end{lemma}
\begin{proof}
For one place drop $\tau$. By Cauchy--Binet, for an $h$-tuple $I$ of rows, $\det((AY)[I,[h]])=\sum_S\det(A[I,S])\det(Y[S,[h]])$ over the increasing $h$-tuples $S$. Multiplying over the
columns of the filling $\iota$, $b_\iota(AY)$ is a sum of products of minors of $A$ times products of minors of $Y$ with strictly increasing columns; each of the latter is a
$\Z$-combination of the standard $b_{\iota'}(Y)$ (Part~III, \xlab{p3:def:algform}; \cite[(4.7c), proof, p.~60]{Green1980}). As the standard $b_{\iota'}$ are linearly independent
polynomials \cite[(4.5a), p.~55]{Green1980}, the coefficients are unique, so $S(A)_{\iota\iota'}\in\Z[A]$ and the displayed identity holds over $\Z[A,Y]$, hence over every $k$. The identities
$S(AB)=S(A)S(B)$ and $S(1)=1$ hold for complex matrices (Part~III); a polynomial identity with integer coefficients that holds on $\GL_N(\C)^2$ holds in $\Z[A,B]$ ($\GL_N(\C)$ is
Zariski dense in $M_N(\C)$), hence over $k$. Field homomorphisms commute with integer polynomials and with $\det$.
\end{proof}

\emph{The $\ell$-adic components.} For an infinite place $\tau$ let $\varepsilon_\tau=\iota\circ\overline{\Phi_\tau}\colon E\to\Qlbar$, $w_\tau=\{x\in\cO_E:|\varepsilon_\tau(x)|<1\}$ the place of
$E$ it induces (it lies above $\ell$), and $L_\tau=\Q_\ell(\varepsilon_\tau(E))$, finite over $\Q_\ell$. The absolute values $x\mapsto|\varepsilon_\tau(x)|$ and $|x|_{w_\tau}$ on $E$ define
the same topology (both are non-archimedean with valuation ring the localisation of $\cO_E$ at $w_\tau$; \cite[Ch.~II, (3.3), p.~117, and its proof]{Neukirch1999}), and
$L_\tau$ is complete; so $\varepsilon_\tau$ extends to a continuous field embedding $\hat\varepsilon_\tau\colon E_{w_\tau}\to L_\tau$ \cite[Ch.~II, \S4]{Neukirch1999}. For $g\in\scGf$ put
\[
z(g)=\bigl(\hat\varepsilon_\tau(g_{w_\tau})\bigr)_\tau\in\textstyle\prod_\tau\GL_a(L_\tau)\subseteq\prod_\tau\GL_a(\Qlbar)\quad\text{(entrywise)}.
\]
$z$ is a continuous homomorphism, and for $\gamma\in\Gamma_U$, $z(\gamma)_\tau=\iota(\overline{\Phi_\tau(\gamma)})$. As Part~III's representation is $\rho^{\rm III}_\kappa(\gamma)=\rho_\kappa((\overline{\Phi_\tau(\gamma)})_\tau)$
(\S\ref{p8:sd2:sec:xi}), \cref{p8:sc:lem:rho} gives, with $\iota$ applied to coordinates,
\begin{equation}\label{p8:sc:eq:iota}
\iota\bigl(\rho^{\rm III}_\kappa(\gamma)\xi\bigr)=\rho_\kappa(z(\gamma))\,\iota(\xi)\qquad(\gamma\in\Gamma_U,\ \xi\in W_\kappa).
\end{equation}
An infinite place $\tau$ \emph{induces the pair of} a finite place $w$ if $w_\tau\in\{w,\bar w\}$.

\begin{lemma}[\NumberTag{ALG}\enspace Induced places]\label{p8:sc:lem:induce}
\textup{(a)} Let $\sigma\colon E\to\C$ be an embedding such that $\iota\circ\sigma$ induces $w$ \textup{(}$w=\{x\in\cO_E:|\iota\sigma(x)|<1\}$\textup{)}. Then the infinite place of $\sigma$ induces the
pair of $w$.
\textup{(b)} If $w$ is split and $g\in\scGf$ has $g_x=1$ for $x\notin\{w,\bar w\}$, then $z(g)_\tau=1$ for every $\tau$ that does not induce the pair of $w$; if $w\nmid\ell$, $z(g)=1$.
\textup{(c)} If $\tau$ induces the pair of $w$ and $z(g)_\tau=1$, then $g_w=1$ and $g_{\bar w}=1$.
\end{lemma}
\begin{proof}
(a) Let $\tau$ be the place of $\sigma$; $\sigma\in\{\Phi_\tau,\overline{\Phi_\tau}\}$. If $\sigma=\overline{\Phi_\tau}$, $\varepsilon_\tau=\iota\sigma$ and $w_\tau=w$. If $\sigma=\Phi_\tau$, $\varepsilon_\tau(x)=\iota\sigma(\bar x)$, so
$w_\tau=\bar w$. (b) $g_{w_\tau}=1$ unless $w_\tau\in\{w,\bar w\}$; the $w_\tau$ lie above $\ell$. (c) $\hat\varepsilon_\tau$ is injective, so $g_{w_\tau}=1$ with $w_\tau\in\{w,\bar w\}$; then
$g_w=g_{\bar w}=1$.
\end{proof}

\begin{definition}[The $\ell$-adic model]\label{p8:sc:def:model}
Let $\kappa,\kappa'$ be weights, $X_\kappa=\scGf\times I_\kappa$, $f\colon\scGf\to W_{\kappa'}$ a function and $M\in M_{I_\kappa\times I_{\kappa'}}(\Qlbar)$. The \emph{model} of $f$ is the function
\[
\scm_{\kappa,\kappa',M}(f)\colon X_\kappa\to\Qlbar,\qquad (g,i)\mapsto\bigl(M\,\rho_{\kappa'}(z(g))^{-1}\,\iota f(g)\bigr)_i .
\]
It is additive in $f$, and $\scm(cf)=\iota(c)\scm(f)$ for $c\in\C$.
\end{definition}

\begin{lemma}[\NumberTag{AUT}\enspace Models]\label{p8:sc:lem:model}
\textup{(a)} If $f$ is a form of weight $\kappa'$, then $\scm_{\kappa,\kappa',M}(f)(\gamma g,i)=\scm_{\kappa,\kappa',M}(f)(g,i)$ for $\gamma\in\Gamma_U$.
\textup{(b)} If $f\neq0$, then $\scm_{\kappa,\kappa,1}(f)\neq0$.
\textup{(c)} For a form $f$ of weight $\kappa$ there is a finite extension $L\subseteq\Qlbar$ of $\Q_\ell$ containing every coordinate of every $\iota f(g)$.
\end{lemma}
\begin{proof}
(a) $\rho_{\kappa'}(z(\gamma g))^{-1}\iota f(\gamma g)=\rho_{\kappa'}(z(g))^{-1}\rho_{\kappa'}(z(\gamma))^{-1}\rho_{\kappa'}(z(\gamma))\iota f(g)$ by \eqref{p8:sc:eq:iota}. (b) $\rho_\kappa(z(g))$ applied to
$(\scm(f)(g,i))_i$ gives $\iota f(g)$. (c) $H=\{h\in\scK:\scr(h)f=f\}$ is open (it contains an open subgroup) and compact; $\Gamma_U\backslash\scGf/H$ is finite (Part~III,
\xlab{p3:prop:reduction}(b)); let $c_1,\dots,c_m$ be representatives and $L$ the field generated over $\Q_\ell$ by the $L_\tau$ and the coordinates of the $\iota f(c_l)$, finite
over $\Q_\ell$. For $g=\gamma c_lh$, $\iota f(g)=\rho_\kappa(z(\gamma))\iota f(c_l)$ by \eqref{p8:sc:eq:iota}, and the entries of $\rho_\kappa(z(\gamma))$ are integer polynomials in the entries of
the $z(\gamma)_\tau\in\GL_a(L_\tau)$ and their inverse determinants (\cref{p8:sc:lem:rho}).
\end{proof}

\subsection{An ultrametric Stone--Weierstrass theorem}\label{p8:sc:sec:sw}
Let $k$ be a field with a non-archimedean absolute value, $X$ a non-empty compact space and $C(X,k)$ the continuous functions, with $\|u\|=\max_x|u(x)|$ (attained).
Closed balls $\{t:|t-t_0|\le r\}$, $r>0$, are open in $k$. For a $k$-subspace $\scS\subseteq C(X,k)$ let $\scA(\scS)=\{u\in C(X,k):u\scS\subseteq\scS\}$ (the
\emph{multipliers}; a $k$-subalgebra containing the constants), and for $a\in X$ let $Z_a=\{x\in X:u(x)=u(a)\text{ for all }u\in\scA(\scS)\}$.

\begin{theorem}[\AnalysisTag{ANA}\enspace Ultrametric Stone--Weierstrass]\label{p8:sc:thm:sw}
Let $\scS\subseteq C(X,k)$ be a $k$-subspace and $\varphi\in C(X,k)$ such that for every $a\in X$ some $d\in\scS$ equals $\varphi$ on $Z_a$. Then for every $\varepsilon>0$ there is
$g\in\scS$ with $\|\varphi-g\|\le\varepsilon$.
\end{theorem}
\begin{proof}
Suppose $\|\varphi-g\|>\varepsilon$ for all $g\in\scS$. Let $B=\{u\in\scA(\scS):\|u\|\le1\}$, a subring ($\|u+v\|\le\max(\|u\|,\|v\|)$, $\|uv\|\le\|u\|\|v\|$), and
$I=\{w\in B:\|w\varphi-g\|\le\varepsilon\text{ for some }g\in\scS\}$. $I$ is an ideal of $B$: $0\in I$; sums by the ultrametric inequality; for $b\in B$, $\|b(w\varphi-g)\|\le\|w\varphi-g\|$ and
$bg\in\scS$. $1\notin I$ by assumption. Let $\mathfrak m\supseteq I$ be a maximal ideal of $B$ (Krull) and $P=B\smallsetminus\mathfrak m$, a multiplicative set containing $1$. Let
$Z=\{x\in X:|p(x)|\ge1\text{ for all }p\in P\}$, an intersection of closed sets, hence compact.

\emph{Step 1. If $g\in C(X,k)$, $r>0$ and $|g|\le r$ on $Z$, then $\|pg\|\le r$ for some $p\in P$.} For $x\in Z$, $U_1=\{y:|g(y)|\le r\}$ contains $x$. For $x\notin Z$ there is $p\in P$ with
$|p(x)|<1$, and then $n\ge1$ with $|p(x)|^n|g(x)|\le r$; $p^n\in P$. So the open sets $U_p=\{y:|p(y)g(y)|\le r\}$, $p\in P$, cover $X$; take a finite subcover $U_{p_1},\dots,U_{p_m}$ and
$p=p_1\cdots p_m\in P$; as $\|p_l\|\le1$, $U_{p_l}\subseteq U_p$, so $U_p=X$.

\emph{Step 2. Every $u\in\scA(\scS)$ is constant on $Z$.} Let $a\in Z$ and $v=u-u(a)\in\scA(\scS)$. Let $y\in Z$ maximise $|v|$ on $Z$ and suppose $|v(y)|>0$. By Step~1 with $r=|v(y)|$
there is $p\in P$ with $\|pv\|\le|v(y)|$. Then $w=v(y)^{-1}pv\in B$. As $w(a)=0$ and $a\in Z$, $w\notin P$, so $w\in\mathfrak m$; as $(p-w)(y)=0$ and $y\in Z$, $p-w\notin P$, so $p-w\in\mathfrak m$.
Hence $p\in\mathfrak m$, a contradiction; so $v=0$ on $Z$.

\emph{Step 3.} Take $a\in Z$ (any $a$ if $Z=\emptyset$) and $d\in\scS$ with $d=\varphi$ on $Z_a$. By Step~2, $Z\subseteq Z_a$, so $|\varphi-d|=0\le\varepsilon$ on $Z$; by Step~1 some $p\in P$ has
$\|p\varphi-pd\|\le\varepsilon$, and $pd\in\scS$; so $p\in I\subseteq\mathfrak m$, a contradiction.
\end{proof}

\subsection{Free weights}\label{p8:sc:sec:free}
\begin{lemma}[\CombinatoricsTag{COMB}\enspace Free weights]\label{p8:sc:lem:free}
\textup{(a)} If $e_1,\dots,e_n$ are free, so are $c+\epsilon e_1,\dots,c+\epsilon e_n$ for $c,\epsilon\in\Z$, $\epsilon\neq0$.
\textup{(b)} A weight $\kappa$ of rank $N$ is free at $\tau$ if and only if the integers $-\sum_{j<h<N}(\kappa_\tau(h)+1)$, $0\le j<N$, are free, if and only if $J_{\overline{\Phi_\tau}}(\kappa)$ is free.
So if $\kappa$ is free at the place of $\sigma$, $J_\sigma(\kappa)$ is free.
\end{lemma}
\begin{proof}
(a) $\sum_i\alpha_i(c+\epsilon e_i)=|\alpha|c+\epsilon\sum_i\alpha_ie_i$. (b) With $\lambda_j=e_\tau+\sum_{j<h<N}\kappa_\tau(h)$ (\cref{p8:sd2:def:weight}), $-\sum_{j<h<N}(\kappa_\tau(h)+1)=(j-\lambda_j)+(e_\tau-N+1)$, and
$J_{\Phi_\tau}=\{j-\lambda_j\}$; and $J_{\overline{\Phi_\tau}}=\{\lambda_{N-1-j}+j\}=\{(N-1)-(j'-\lambda_{j'})\}$ with $j'=N-1-j$. Apply (a).
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace Lacunary integers]\label{p8:sc:lem:lacunary}
\textup{(a)} Let $y_0,\dots,y_{N-1}\in\N$ with $y_j<\lfloor y_i/(N+1)^2\rfloor$ whenever $i<j$. Then $-y_0,\dots,-y_{N-1}$ are free.
\textup{(b)} Let $c(1),\dots,c(N-1)\in\N$ with $c(h)=(N+1)^{4(N-h)}$ for $2\le h<N$ and $c(1)\ge(N+1)^{4(N-1)}$. Then $y_j=\sum_{j<h<N}(c(h)+1)$ satisfy (a); so every weight with
$\kappa_\tau=c$ is free at $\tau$.
\end{lemma}
\begin{proof}
(a) Let $\alpha\neq\beta\in\N^N$ with $|\alpha|=|\beta|=d\le(N+1)^2$ and $\sum\alpha_jy_j=\sum\beta_jy_j$; let $j$ be the least index with $\alpha_j\neq\beta_j$, say $\alpha_j<\beta_j$. As $|\alpha|=|\beta|$,
they differ at some index $>j$, so $j<N-1$ and $d\ge1$; for $i>j$, $y_i\le\lfloor y_j/(N+1)^2\rfloor-1$. Hence $\sum_{i>j}\alpha_iy_i\le d(\lfloor y_j/(N+1)^2\rfloor-1)<d\,y_j/(N+1)^2\le y_j$, and
$\sum_{i\ge j}\alpha_iy_i<(\alpha_j+1)y_j\le\beta_jy_j\le\sum_{i\ge j}\beta_iy_i$; the terms $i<j$ agree, a contradiction.
(b) Let $i<j<N$, so $j\ge1$ and every $h\in(j,N)$ has $h\ge2$: $c(h)+1=(N+1)^{4(N-h)}+1\le(N+1)^{4(N-j)-4}+1\le(N+1)^{4(N-j)-3}$. There are $N-1-j<N+1$ such $h$, so
$y_j<(N+1)^{4(N-j)-2}=:m$. Now $(N+1)^2m=(N+1)^{4(N-j)}\le c(j)<y_i$ ($y_i$ contains the term $h=j$), so $m\le\lfloor y_i/(N+1)^2\rfloor$. The last claim is \cref{p8:sc:lem:free}(b).
\end{proof}

\subsection{Matrix coefficients of free weights are dense}\label{p8:sc:sec:mc}
Let $T$ be a finite set, $N\ge1$, and for each $\tau\in T$ let $Y_\tau$ be an $N\times N$ matrix of indeterminates. A \emph{shape} is $c=(c_\tau(h))_{\tau\in T,1\le h\le N}\in\N^{T\times[1,N]}$;
$\scP(c)$ is the set of products $\prod_{\tau}\prod_{h=1}^N\prod_{l=1}^{c_\tau(h)}\det\bigl(Y_\tau[I_{\tau,h,l},[h]]\bigr)$ over all choices of $h$-tuples $I_{\tau,h,l}$ of row indices ($[h]$ the
first $h$ columns). The weight of $c$ is $\kappa^c$ with $\kappa^c_\tau(h)=c_\tau(h)$ ($1\le h<N$) and $e_\tau=c_\tau(N)$. For a weight $\kappa$ on $T$ (rank $N$) and a continuous
$z\colon X\to\prod_{\tau\in T}\GL_N(\Qlbar)$, a \emph{matrix coefficient of weight $\kappa$ along $z$} is a function $x\mapsto\beta\cdot\rho_\kappa(z(x))\xi=\sum_{\iota,\iota'}\beta_\iota\rho_\kappa(z(x))_{\iota\iota'}\xi_{\iota'}$,
$\beta,\xi\in\Qlbar^{I_\kappa}$; $\scMC_T(z)$ is the set of matrix coefficients along $z$ of weights free at every $\tau\in T$.

\begin{lemma}[\NumberTag{LIN}\enspace Products of minors]\label{p8:sc:lem:minors}
\textup{(a)} $\scP(c)\scP(c')\subseteq\scP(c+c')$.
\textup{(b)} For $A\in\prod_\tau\GL_N(\Qlbar)$ and $F\in\scP(c)$, $F(AY)$ \textup{(}$(AY)_\tau=A_\tau Y_\tau$\textup{)} is a $\Qlbar$-linear combination of elements of $\scP(c)$.
\textup{(c)} For $F\in\scP(c)$ there is $\beta\in\Z^{I_{\kappa^c}}$ with $F(AY)=\beta\cdot\rho_{\kappa^c}(A)\,\xi(Y)$ for all $A$, where $\xi(Y)_\iota=b_\iota(Y)\prod_\tau\det(Y_\tau)^{c_\tau(N)}$.
\end{lemma}
\begin{proof}
(a) is clear. (b) Cauchy--Binet, as in the proof of \cref{p8:sc:lem:rho}: each minor of $A_\tau Y_\tau$ in the leading $h$ columns is a combination of minors of $Y_\tau$ in the leading $h$ columns.
(c) A minor with a repeated row is $0$ (then $\beta=0$); reordering the rows of a minor changes its sign. So $F=\pm\prod_\tau\det(Y_\tau)^{c_\tau(N)}\cdot b(Y)$, with $b$ a product of minors with
strictly increasing columns of the diagram of $\kappa^c$ (heights $<N$), and $b=\sum_\iota\beta'_\iota b_\iota$ with $\beta'_\iota\in\Z$ (Part~III, \xlab{p3:def:algform}; \cite[(4.7c), p.~60]{Green1980}). By
\cref{p8:sc:lem:rho}, $F(AY)=\pm\prod_\tau\det(A_\tau)^{c_\tau(N)}\det(Y_\tau)^{c_\tau(N)}\sum_\iota\beta'_\iota\sum_{\iota'}S(A)_{\iota\iota'}b_{\iota'}(Y)=\beta\cdot\rho_{\kappa^c}(A)\xi(Y)$ with $\beta=\pm\beta'$.
\end{proof}

\begin{theorem}[\NumberTag{LIN}\enspace Matrix coefficients of free weights are dense]\label{p8:sc:thm:mc}
Let $X$ be a non-empty compact space, $z\colon X\to\prod_{\tau\in T}\GL_N(\Qlbar)$ continuous with all entries in one finite extension $L$ of $\Q_\ell$, and $\varphi\colon X\to\Qlbar$ continuous and
factoring through $z$ \textup{(}$z(x)=z(x')\Rightarrow\varphi(x)=\varphi(x')$\textup{)}. Then $\varphi$ lies in the uniform closure of $\scMC_T(z)$ \textup{(}\cref{p8:ps:def:closure}\textup{)}.
\end{theorem}
\begin{proof}
\emph{Independent elements.} $[\Qlbar:L]$ is infinite: $X^m-\ell$ is irreducible over $\Q_\ell$ (Eisenstein), so $m=[\Q_\ell(\ell^{1/m}):\Q_\ell]\le[L(\ell^{1/m}):L][L:\Q_\ell]$ for every
$m$. Choose $v_1,\dots,v_N\in\Qlbar$ linearly independent over $L$. Let $y_\tau$ be the $N\times N$ matrix with $(a,i)$-entry $v_a$ if $i\le a$ and $0$ otherwise; it is lower triangular, and
its leading $h\times h$ minor is $v_1\cdots v_h\neq0$.

\emph{The space.} For a shape $c$ and $F\in\scP(c)$ let $E_F(x)=F(z(x)y)$, a polynomial in the entries of $z(x)$, hence continuous. For $d\in\N^T$ let $c^{(d)}_\tau(h)=(N+1)^{4(N-h)}+\delta_{h,1}d_\tau$
and let $\scS$ be the span of the $E_F$, $F\in\scP(c^{(d)})$, $d\in\N^T$.

\emph{Multipliers.} For $\tau\in T$ and a row $a$, $m_{\tau,a}(x)=(z(x)_\tau y_\tau)_{a,1}=\sum_bz(x)_{\tau,ab}v_b$ lies in $\scA(\scS)$: for $F\in\scP(c^{(d)})$, $m_{\tau,a}E_F=E_{F'}$ with
$F'=Y_{\tau,a1}F\in\scP(c^{(d+\delta_\tau)})$ by \cref{p8:sc:lem:minors}(a) ($Y_{\tau,a1}$ is the minor of height $1$ in row $a$). Hence if $u(x)=u(x')$ for all $u\in\scA(\scS)$, then
$\sum_b(z(x)_{\tau,ab}-z(x')_{\tau,ab})v_b=0$ with coefficients in $L$, so $z(x)=z(x')$: \emph{$z$ is constant on each $Z_{x_0}$.}

\emph{Local approximants.} Let $x_0\in X$, $w=\prod_\tau\prod_{h=1}^N\det(Y_\tau[[h],[h]])^{c^{(0)}_\tau(h)}\in\scP(c^{(0)})$ and $G(Y)=w(z(x_0)^{-1}Y)$. By \cref{p8:sc:lem:minors}(b) $G$ is a combination of
elements of $\scP(c^{(0)})$, so $E_G\in\scS$; and $w(y)\neq0$. Let $d=(\varphi(x_0)/w(y))E_G\in\scS$. For $x\in Z_{x_0}$, $z(x)=z(x_0)$, so $d(x)=\varphi(x_0)w(y)/w(y)=\varphi(x_0)=\varphi(x)$.

\emph{Conclusion.} By \cref{p8:sc:thm:sw}, for every $\varepsilon>0$ some $g\in\scS$ has $|\varphi-g|\le\varepsilon$ on $X$. By \cref{p8:sc:lem:minors}(c) with $A=z(x)$, $Y=y$, each $E_F$
($F\in\scP(c^{(d)})$) is a matrix coefficient of weight $\kappa^{c^{(d)}}$ along $z$, free at every $\tau$ by \cref{p8:sc:lem:lacunary}(b). So $g$ lies in the span of $\scMC_T(z)$.
\end{proof}

\subsection{The model of a form is a limit of models of free weights}\label{p8:sc:sec:density}
For a set $T$ of infinite places and $x\in\prod_\tau\GL_a(\Qlbar)$ write $x_T$ for the element with components $x_\tau$ ($\tau\in T$) and $1$ ($\tau\notin T$); $x=x_Tx_{T^c}$, and
$\rho_\kappa(x_T)=\rho_{\kappa|_T}(x|_T)\otimes1$, $\rho_\kappa(x_{T^c})=1\otimes\rho_{\kappa|_{T^c}}(x|_{T^c})$.

\begin{theorem}[\NumberTag{AUT}\enspace Density of models]\label{p8:sc:thm:density}
Let $K\subseteq\scK$ be an open subgroup, $\theta\colon K\to\C^\times$ a homomorphism trivial on an open subgroup, $T$ a set of infinite places, $\kappa$ a weight and $f$ a form of weight
$\kappa$ such that
\begin{enumerate}[label=\textup{(Fix)}]
\item every $d\in K$ with $z(d)_\tau=1$ for all $\tau\in T$ satisfies $\scr(d)f=f$ and $\theta(d)=1$.
\end{enumerate}
Let $\mathcal D$ be a set of functions $X_\kappa\to\Qlbar$ whose $\Qlbar$-span contains $\scm_{\kappa,\nu,M}(\phi)$ whenever: $\nu$ is a weight with $\nu_\tau=\kappa_\tau$ \textup{(}column numbers and
exponent\textup{)} for $\tau\notin T$ and free at every $\tau\in T$; $\phi$ is a form of weight $\nu$ with $\scr(k)\phi=\theta(k)\phi$ for $k\in K$; and $M\in M_{I_\kappa\times I_\nu}(\Qlbar)$ satisfies
$\rho_\kappa(x)M\rho_\nu(x)^{-1}=M$ for every $x\in\prod_\tau\GL_a(\Qlbar)$ with $x_\tau=1$ for $\tau\in T$. Then $\scm_{\kappa,\kappa,1}(f)$ lies in the uniform closure of $\mathcal D$
\textup{(}\cref{p8:ps:def:closure}, on the set $X_\kappa$\textup{)}.
\end{theorem}
\begin{proof}
Write $F=\scm_{\kappa,\kappa,1}(f)$. The uniform closure of $\mathcal D$ is a $\Qlbar$-subspace (ultrametric inequality).

\emph{Step 0 (classes).} $K$ is open and compact (closed in $\scK$), so $\Gamma_U\backslash\scGf/K$ is finite (Part~III, \xlab{p3:prop:reduction}(b)); fix a set $\mathcal C$ of representatives. For $c,g\in\scGf$ let
$s(c,g)=\{\gamma\in\Gamma_U:c^{-1}\gamma g\in K\}$ and, for $\gamma\in s(c,g)$, $q=q(c,g,\gamma)=c^{-1}\gamma g\in K$. If $g=\gamma_0ck_0$ ($\gamma_0\in\Gamma_U$, $k_0\in K$), then $\gamma\in s(c,g)$ if and only
if $\gamma\gamma_0\in cKc^{-1}$, so $s(c,g)=(\Gamma_U\cap cKc^{-1})\gamma_0^{-1}$ has $n_c=\#(\Gamma_U\cap cKc^{-1})$ elements, finite and $\ge1$ (Part~III, \xlab{p3:prop:reduction}(d)); if $g\notin\Gamma_UcK$,
$s(c,g)=\emptyset$.

\emph{Step 1 (factorisation).} For $c\in\mathcal C$ and $k\in K$ put
\[
R_c(k)=\iota\theta(k)\,\rho_\kappa\bigl(z((ck)^{-1})_{T^c}\bigr),\qquad \Phi_c(k)=\iota\theta(k)^{-1}\rho_\kappa\bigl(z((ck)^{-1})_T\bigr)\,\iota f(ck)\in\Qlbar^{I_\kappa}.
\]
Then $R_c(k)\Phi_c(k)=\rho_\kappa(z(ck))^{-1}\iota f(ck)=(F(ck,i))_i$. For $\gamma\in s(c,g)$, $cq=\gamma g$, so $R_c(q)\Phi_c(q)=(F(g,i))_i$ by \cref{p8:sc:lem:model}(a). Summing over $\gamma\in s(c,g)$ and over the
classes (only the class of $g$ contributes), for all $(g,i)\in X_\kappa$
\[
F(g,i)=\sum_{c\in\mathcal C}n_c^{-1}\sum_{y\in I_\kappa}\bigl(L_{c,y}\Phi_{c,y}\bigr)(g,i),\qquad \bigl(L_{c,y}\psi\bigr)(g,i)=\sum_{\gamma\in s(c,g)}R_c(q(c,g,\gamma))_{iy}\,\psi(q(c,g,\gamma)),
\]
where $\Phi_{c,y}(k)=\Phi_c(k)_y$ and $L_{c,y}$ is a $\Qlbar$-linear map from functions on $K$ to functions on $X_\kappa$. It suffices to show $L_{c,y}\Phi_{c,y}\in\scU(\mathcal D)$, the uniform closure,
for each $c,y$.

\emph{Step 2 ($\Phi_{c,y}$ is approximable).} Let $z_c\colon K\to\prod_{\tau\in T}\GL_a(\Qlbar)$, $k\mapsto(z((ck)^{-1})_\tau)_{\tau\in T}$; it is continuous, with entries in the compositum of the $L_\tau$
($\tau\in T$), a finite extension of $\Q_\ell$. $\Phi_{c,y}$ is continuous: $\theta$ and $k\mapsto f(ck)$ are locally constant ($\theta$ is trivial, and $f$ invariant, under open subgroups). It factors
through $z_c$: if $z_c(k)=z_c(k')$, put $d=k^{-1}k'\in K$; then $z((ck')^{-1})=z(d)^{-1}z((ck)^{-1})$, so $z(d)_\tau=1$ for $\tau\in T$, and by (Fix) $f(ck')=(\scr(d)f)(ck)=f(ck)$ and
$\theta(k')=\theta(k)$; hence $\Phi_c(k')=\Phi_c(k)$. By \cref{p8:sc:thm:mc} ($X=K$, $N=a$, $T$ finite), $\Phi_{c,y}$ lies in the uniform closure of $\scMC_T(z_c)$.

\emph{Step 3 ($L_{c,y}$ is bounded).} $k\mapsto R_c(k)$ is continuous on the compact $K$, so there is $B>0$ with $|R_c(k)_{iy}|\le B$ for all $k,i$. If $|\psi|\le\delta$ on $K$, then
$|L_{c,y}\psi|\le B\delta$ on $X_\kappa$ (ultrametric inequality). So, given $\varepsilon>0$ and $\psi$ in the span of $\scMC_T(z_c)$ with $|\Phi_{c,y}-\psi|\le\varepsilon/B$, $|L_{c,y}\Phi_{c,y}-L_{c,y}\psi|\le\varepsilon$.
It remains to show that $L_{c,y}$ maps $\scMC_T(z_c)$ into the span of $\mathcal D$.

\emph{Step 4 (matrix coefficients become models).} Let $\mu$ be a weight on $T$, free at every $\tau\in T$, $\beta,\xi\in\Qlbar^{I_\mu}$ and $\psi(k)=\beta\cdot\rho_\mu(z_c(k))\xi$. Let $\nu$ be the weight equal to
$\mu$ on $T$ and to $\kappa$ off $T$; so $W_\nu=W_\mu\otimes W_{\kappa|_{T^c}}$ and $W_\kappa=W_{\kappa|_T}\otimes W_{\kappa|_{T^c}}$; write $y=(y',y'')$. Let $M\colon W_\nu\to W_\kappa$,
$M(\xi'\otimes\zeta)=(\beta\cdot\xi')\,e_{y'}\otimes\zeta$. If $x_\tau=1$ for $\tau\in T$, then $\rho_\kappa(x)=1\otimes\rho_{\kappa|_{T^c}}(x|_{T^c})$ and $\rho_\nu(x)=1\otimes\rho_{\kappa|_{T^c}}(x|_{T^c})$, so
$\rho_\kappa(x)M=M\rho_\nu(x)$. Let $v=\iota^{-1}(\xi\otimes e_{y''})\in W_\nu$ and
\[
\phi(g)=\sum_{\gamma\in s(c,g)}\theta(c^{-1}\gamma g)\,\rho^{\rm III}_\nu(\gamma)^{-1}v .
\]
$\phi$ is a form of weight $\nu$ with $\scr(k)\phi=\theta(k)\phi$ for $k\in K$: $s(c,\gamma_1g)=s(c,g)\gamma_1^{-1}$ gives $\phi(\gamma_1g)=\rho^{\rm III}_\nu(\gamma_1)\phi(g)$; $s(c,gk)=s(c,g)$ gives $\phi(gk)=\theta(k)\phi(g)$;
so $\phi$ is invariant under the open subgroup $\ker\theta$. By \eqref{p8:sc:eq:iota} and $z(\gamma)z(g)=z(cq)$,
\begin{align*}
\scm_{\kappa,\nu,M}(\phi)(g,i)&=\sum_{\gamma\in s(c,g)}\iota\theta(q)\bigl(M\rho_\nu(z((cq)^{-1}))(\xi\otimes e_{y''})\bigr)_i\\
&=\sum_{\gamma\in s(c,g)}\iota\theta(q)\,\bigl(\beta\cdot\rho_\mu(z_c(q))\xi\bigr)\bigl(e_{y'}\otimes\rho_{\kappa|_{T^c}}(z((cq)^{-1})|_{T^c})e_{y''}\bigr)_i,
\end{align*}
and $\iota\theta(q)(e_{y'}\otimes\rho_{\kappa|_{T^c}}(z((cq)^{-1})|_{T^c})e_{y''})_i=R_c(q)_{iy}$. So $\scm_{\kappa,\nu,M}(\phi)=L_{c,y}\psi$, which lies in the span of $\mathcal D$ by hypothesis.
\end{proof}

\subsection{Hecke operators as contractions}\label{p8:sc:sec:hecke}
\begin{proposition}[\NumberTag{AUT}\enspace Hecke contractions]\label{p8:sc:prop:hecke}
Let $\kappa$ be a weight, $w$ a split place and $j\in\N$. There are $b\in\Qlbar^\times$, with $b=-1$ if $w\nmid\ell$, and a $\Qlbar$-linear map $T$ from the space of all functions
$X_\kappa\to\Qlbar$ to itself such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $T$ satisfies \eqref{p8:ps:eq:con} : if $|\psi|\le r$ on $X_\kappa$, then $|T\psi|\le r$ on $X_\kappa$;
\item for every weight $\kappa'$, every $f\colon\scGf\to W_{\kappa'}$ with Hecke polynomial $P$ at $w$, and every $M\in M_{I_\kappa\times I_{\kappa'}}(\Qlbar)$ with
$\rho_\kappa(z(o_w(m)))\,M\,\rho_{\kappa'}(z(o_w(m)))^{-1}=M$ for all $m\in\GL_a(E_w)$: $T\scm_{\kappa,\kappa',M}(f)=b\,\iota(c_j(P))\,\scm_{\kappa,\kappa',M}(f)$, $c_j$ the coefficient of $X^j$.
\end{enumerate}
\end{proposition}
\begin{proof}
If $j>a$ take $T=0$, $b=-1$: $c_j(P)=0$. Let $j\le a$, $r=a-j$, $\mathcal U$ the set of $r$-dimensional subspaces $U$ of $k_w^a$, and for $U\in\mathcal U$ let $\beta_U\in K_wD_rK_w$ have
reduction modulo $w$ with kernel $U$ (e.g.\ $\beta_U=D_rk_U^{-1}$ with $k_U\in K_w$ whose reduction maps the span of the first $r$ basis vectors onto $U$; the representative used in the formal proof is such an
element), and $\gamma_U=o_w(\beta_U^{\mathsf T})$. The proof of \cref{p8:sd9:lem:tau}(a) uses only these two properties of its $\beta_C$; so $U\mapsto\beta_U^{\mathsf T}K_w$ is a bijection onto
$K_wD_rK_w/K_w$, and $T_{w,r}h=\sum_{U\in\mathcal U}\scr(\gamma_U)h$ for every $h$ spherical at $w$. Let $Y_0$ be an element of largest absolute value of the finite set
$\{1\}\cup\{\rho_\kappa(z(\gamma_U))_{ab}:U\in\mathcal U,\ a,b\in I_\kappa\}$; $|Y_0|\ge1$. Put
\[
(T_0\psi)(g,i)=\sum_{U\in\mathcal U}\sum_{b'\in I_\kappa}\rho_\kappa(z(\gamma_U))_{ib'}\,\psi(g\gamma_U,b'),
\]
$c=(-1)^rq_w^{r(r-1)/2}\in\Z$, $T=-cY_0^{-1}T_0$ and $b=-Y_0^{-1}$.
(a)
If $|\psi|\le\delta$ on $X_\kappa$, each term of $T_0\psi(g,i)$ has absolute value $\le|Y_0|\delta$, and $|c|\le1$; so $|T\psi|\le\delta$. \emph{$b=-1$ off $\ell$:} if $w\nmid\ell$, $z(\gamma_U)=1$ (\cref{p8:sc:lem:induce}(b)), so the set
consists of $0$ and $1$, and its element of absolute value $\ge1$ is $1$. (b) Let $F=\scm_{\kappa,\kappa',M}(f)$. As $z(g\gamma_U)=z(g)z(\gamma_U)$ and $\rho_\kappa(z(\gamma_U))M=M\rho_{\kappa'}(z(\gamma_U))$,
\[
\textstyle\sum_{b'}\rho_\kappa(z(\gamma_U))_{ib'}F(g\gamma_U,b')=\bigl(M\rho_{\kappa'}(z(g))^{-1}\iota f(g\gamma_U)\bigr)_i=\scm_{\kappa,\kappa',M}(\scr(\gamma_U)f)(g,i).
\]
Summing over $U$, $T_0F=\scm(T_{w,r}f)=\iota(t_r)F$; and $c_j(P)=(-1)^rq_w^{r(r-1)/2}t_r=ct_r$. So $TF=-cY_0^{-1}\iota(t_r)F=b\,\iota(c_j(P))F$.
\end{proof}

\subsection{Places apart}\label{p8:sc:sec:apart}
\begin{lemma}[\NumberTag{ALG}\enspace Places apart]\label{p8:sc:lem:apart}
Let $z$ be a finite place of $E$ above $\ell$ with $u(z)$ SPD, and $y,u$ finite places of $E$. There are a finite place $x$ with $u(x)=u(z)$ and $x,\bar x\notin\{y,u\}$, and a field
embedding $\theta\colon\Qbar\to\Qlbar$ inducing $x$ on $E$. Moreover $x\mid\ell$, $x$ is split, and the infinite place $\tau_\theta$ of $\sigma_\theta=\iota^{-1}\circ\theta|_E$ induces the pair of $x$ and does
not induce the pair of $u$.
\end{lemma}
\begin{proof}
At least six places of $E$ lie above $u(z)$ (\cref{p8:mod:lem:second}, whose hypotheses hold for SPD places, \S\ref{p8:sc:sec:setting}); at most four of them lie in $\{y,u,\bar y,\bar u\}$.
Choose $x$ above $u(z)$ outside this set; then $x,\bar x\notin\{y,u\}$, $\ell\in u(z)\subseteq x$, and $x$ is split (\S\ref{p8:sc:sec:setting}). Let $B$ be a place of $\Qbar$ above $x$ and $(\theta,j)$ a
local datum at $B$ (\cref{p8:prop:localdata}(a)); $\theta^{-1}(\Zlbar)=B$, so $\{x'\in\cO_E:|\theta(x')|<1\}=B\cap\cO_E=x$. By \cref{p8:sc:lem:induce}(a), $\tau_\theta$ induces the pair of $x$:
$w_{\tau_\theta}\in\{x,\bar x\}$. If it also induced the pair of $u$, then $x$ or $\bar x$ would equal $u$ or $\bar u$, i.e.\ $x\in\{u,\bar u\}$ or $\bar x=u$; all are excluded.
\end{proof}

\subsection{Levels of a cuspidal type}\label{p8:sc:sec:level}
Let $v$ be a split place, $J_v=1+\varpi_vM_a(\cO_v)$, and $\vartheta\colon J_v\to\C^\times$ a homomorphism trivial on $1+\varpi_v^2M_a(\cO_v)$. For $g\in\scGf$ and a split place $x$ let
$g^{(x)}=g\,o_x(g_x)^{-1}$: the element with components $1$ at $x,\bar x$ and those of $g$ elsewhere ($o_x(g_x)$ has components $g_x$, $g_{\bar x}$ at $x$, $\bar x$, by uniqueness of the
$\bar x$-component). $g\mapsto g^{(x)}$ is a continuous homomorphism.

\begin{definition}[Levels of a type]\label{p8:sc:def:typelevel}
Let $v,x$ be split places with $x\notin\{v,\bar v\}$, $H\subseteq\scGf$ a subgroup, and $\vartheta$ as above. A \emph{level of type $\vartheta$ at $v$, in $H$ away from $v$ and $x$}, is a triple $(K,\chi,U)$:
an open subgroup $K\subseteq\scK$, a homomorphism $\chi\colon K\to\C^\times$ trivial on an open subgroup, and a finite set $U$ of finite places, such that
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item $o_v(j)\in K$ and $\chi(o_v(j))=\vartheta(j)$ for $j\in J_v$;
\item every $k\in K$ with $k_v=1$ and $k_x=1$ lies in $H$ and has $\chi(k)=1$;
\item $\scK_U\subseteq K$ and $\chi=1$ on $\scK_U$;
\item $v\in U$, $x\notin U$, $\bar x\notin U$;
\item if $w\notin\{v,\bar v,x,\bar x\}$ and $\scK_{(w)}\subseteq H$, then $w\notin U$ and $\bar w\notin U$.
\end{enumerate}
\end{definition}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace Minimal finite sets]\label{p8:sc:lem:minset}
Let $H'\subseteq\scGf$ be an open subgroup. There is a finite set $S$ of finite places with $\scK_S\subseteq H'$ and with $w,\bar w\notin S$ for every finite place $w$ such that $\scK_{(w)}\subseteq H'$.
\end{lemma}
\begin{proof}
$\scK\smallsetminus H'$ is compact and covered by the open sets $\{g:g_x\neq1\}$; a finite subcover gives $S_0$ with $\scK_{S_0}\subseteq H'$. Let $S$ have least cardinality with $\scK_S\subseteq H'$, and let
$\scK_{(w)}\subseteq H'$. For $k\in\scK_{S\smallsetminus\{w,\bar w\}}$ write $k=k_1k_2$ with $k_1$ the element with the components of $k$ at $w,\bar w$ and $1$ elsewhere, and $k_2=k_1^{-1}k$; both
lie in $\scK$ (\S\ref{p8:sc:sec:setting}), $k_1\in\scK_{(w)}\subseteq H'$, $k_2\in\scK_S\subseteq H'$. So $\scK_{S\smallsetminus\{w,\bar w\}}\subseteq H'$, and by minimality $w,\bar w\notin S$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Levels of a type exist]\label{p8:sc:lem:typelevel}
Let $v,x,\vartheta$ be as in \cref{p8:sc:def:typelevel} and $H\subseteq\scGf$ an open subgroup. Then a level $(K,\chi,U)$ of type $\vartheta$ at $v$, in $H$ away from $v$ and $x$, exists.
\end{lemma}
\begin{proof}
$H'=\{g:g^{(x)}\in H\}$ is an open subgroup. Let $S$ be as in \cref{p8:sc:lem:minset} for $H'$. $\scK_{(x)}\subseteq H'$ ($g^{(x)}=1$), so $x,\bar x\notin S$; and if $w\notin\{x,\bar x\}$ and
$\scK_{(w)}\subseteq H$, then $\scK_{(w)}\subseteq H'$ ($g^{(x)}=g$), so $w,\bar w\notin S$. Put
\[
K=\{k\in\scK:\ k_v\in J_v,\ k^{(v)}\in H'\},\qquad \chi(k)=\vartheta(k_v),\qquad U=S\cup\{v\}.
\]
$K$ is an open subgroup and $\chi$ a homomorphism trivial on the open subgroup $\{k\in K:k_v\in1+\varpi_v^2M_a(\cO_v)\}$. (T1): $o_v(j)\in\scK$, $o_v(j)_v=j$, $o_v(j)^{(v)}=1$. (T2): if $k_v=1$ then
$k=k^{(v)}\in H'$, so $k^{(x)}\in H$, and $k_x=1$ gives $k^{(x)}=k$; $\chi(k)=\vartheta(1)=1$. (T3): $k\in\scK_U$ has $k_v=1$ and $k=k^{(v)}\in\scK_S\subseteq H'$. (T4): $x,\bar x\notin S$ and $x,\bar x\neq v$.
(T5): $w,\bar w\notin S$ as shown, and $w\neq v$, $\bar w\neq v$.
\end{proof}

\subsection{The forms of a type are spanned by eigenforms}\label{p8:sc:sec:span}
For an open subgroup $K\subseteq\scK$, a homomorphism $\chi\colon K\to\C^\times$ trivial on an open subgroup and a weight $\mu$, let $\mathcal M_\mu(K,\chi)$ be the space of forms $\phi$ of weight $\mu$ with
$\scr(k)\phi=\chi(k)\phi$ for $k\in K$.

\begin{lemma}[\NumberTag{AUT}\enspace Spanning by eigenforms]\label{p8:sc:lem:span}
Let $K,\chi$ be as above and $U$ a finite set of finite places with $\scK_U\subseteq K$ and $\chi=1$ on $\scK_U$. Then $\mathcal M_\mu(K,\chi)$ is finite-dimensional and spanned by forms that are spherical
off $U$ with Hecke polynomials \textup{(}for suitable $Q$\textup{)}.
\end{lemma}
\begin{proof}
$\mathcal M=\mathcal M_\mu(K,\chi)$ is finite-dimensional: $\phi(\gamma ck)=\chi(k)\rho^{\rm III}_\mu(\gamma)\phi(c)$, and $\Gamma_U\backslash\scGf/K$ is finite (Part~III, \xlab{p3:prop:reduction}(b)). Let $\mathcal W$ be the set of
split $w$ with $w,\bar w\notin U$; fix $w\in\mathcal W$.
\emph{(i) Sphericity and stability.} $\scK_{(w)}\subseteq\scK_U$, so every $\phi\in\mathcal M$ is spherical at $w$. Every $k\in K$ is $k=k'o_w(k_w)$ with $k_w\in K_w$, $o_w(k_w)\in\scK_{(w)}\subseteq K$, and
$k'\in K^w=\{k\in K:k_w=1\}$; $\chi(o_w(k_w))=1$. For $\phi\in\mathcal M$, $T_{w,j}\phi=\sum_i\scr(o_w(m_i))\phi$ ($K_wD_jK_w=\bigsqcup m_iK_w$) is a form of weight $\mu$; $\scr(k')$ commutes with each
$\scr(o_w(m_i))$ (disjoint supports), and $\scr(o_w(k_0))$, $k_0\in K_w$, fixes $T_{w,j}\phi$ (left multiplication by $k_0$ permutes the $m_iK_w$). So $T_{w,j}\mathcal M\subseteq\mathcal M$. The same holds for
$\scr(o_w(\varpi_w1_a))^{\pm1}$, which commute with $K^w$ and with $o_w(K_w)$; and $T_{w,a}=\scr(o_w(\varpi_w1_a))$ on $\mathcal M$ ($K_w\varpi_wK_w=\varpi_wK_w$).
\emph{(ii) Commutation.} For $w,w'\in\mathcal W$ the operators $T_{w,j}$, $T_{w',j'}$, $T_{w,a}^{-1}$ commute on $\mathcal M$: for $w'\notin\{w,\bar w\}$ because the supports are disjoint; for $w'\in\{w,\bar w\}$ as in the
proof of \cref{p8:sd9:lem:tau}(d) (all are convolution operators of bi-$K_w$-invariant functions on $\GL_a(E_w)$ through $o_w$, with $o_{\bar w}(m)=o_w(c(m)^{-\mathsf T})$ by \eqref{p8:eq:split}, and the spherical
Hecke algebra is commutative, Part~III, \xlab{p3:gf:fl:spherical}(a)).
\emph{(iii) Adjoints.} $\chi$ has finite image ($K$ is compact and $\chi$ is trivial on an open subgroup), so $|\chi|=1$, and Part~III's product $\langle\,,\rangle_K$ (\xlab{p3:def:algform}) is a positive definite
hermitian form on $\mathcal M$. Since $K=K^w\cdot o_w(K_w)$, the argument of Part~VII, proof of \xlab{lem:p7r-chain}, Step~0 (it uses only a level of this form and $|\chi|=1$) gives a positive
definite hermitian form $B$ on the forms of weight $\mu$ that transform by $\chi$ under $K^w$ and are invariant under an open subgroup of $o_w(\GL_a(E_w))$, invariant under $\scr(o_w(\GL_a(E_w)))$ and equal to
$\langle\,,\rangle_K$ on $\mathcal M$. For $\phi,\phi'\in\mathcal M$, with $\Pi$ the average over $o_w(K_w)$ (a finite average on each form) and the Haar measure with $\mathrm{vol}(K_w)=1$,
\begin{align*}
B(T_{w,j}\phi,\phi')&=\textstyle\sum_iB(\phi,\scr(o_w(m_i))^{-1}\phi')=B\bigl(\phi,\Pi\sum_i\scr(o_w(m_i^{-1}))\phi'\bigr)\\
&=\textstyle B\Bigl(\phi,\sum_{nK_w\subseteq K_wD_j^{-1}K_w}\scr(o_w(n))\phi'\Bigr),
\end{align*}
because the right cosets $K_wm_i^{-1}$ partition $K_wD_j^{-1}K_w$ ($\GL_a(E_w)$ is unimodular). As $D_j^{-1}=\varpi_w^{-1}\cdot\mathrm{diag}(1_j,\varpi_w1_{a-j})$ and the latter is conjugate to $D_{a-j}$ by a permutation
matrix in $K_w$, $K_wD_j^{-1}K_w=\varpi_w^{-1}K_wD_{a-j}K_w$; so the adjoint of $T_{w,j}$ on $\mathcal M$ is $T_{w,a}^{-1}T_{w,a-j}$ ($0\le j\le a$), and that of $T_{w,a}^{-1}$ is $T_{w,a}$ ($\scr(o_w(\varpi_w1_a))$ is
$B$-unitary).
\emph{(iv)} The operators $T_{w,j}$, $T_{w,a}^{\pm1}$ ($w\in\mathcal W$, $0\le j\le a$) form a commuting family of normal operators on the finite-dimensional inner product space $\mathcal M$ (each adjoint lies in the
commutative algebra they generate), so $\mathcal M$ has a basis of common eigenvectors (spectral theorem, class~C). A basis vector $g$ is non-zero, fixed by $\scK_U$ ($\chi=1$ there), spherical at
every $w\in\mathcal W$ with $T_{w,j}g=t(w,j)g$ for all $j\in\N$ ($T_{w,j}=0$ for $j>a$); with $Q_w=\sum_{j=0}^a(-1)^jq_w^{j(j-1)/2}t(w,j)X^{a-j}$ for $w\in\mathcal W$ and $Q_w=X^a$ otherwise, $g$ is
spherical off $U$ with Hecke polynomials $Q$.
\end{proof}

\subsection{The seed for free weights}\label{p8:sc:sec:freeseed}
\begin{proposition}[\NumberTag{AUT}\,\NumberTag{GAL}\enspace Seeds of free weight]\label{p8:sc:prop:freeseed}
Let $a$ be odd and $z,u,v,x$ finite places of $E$, with $z\mid\ell$ and $u(z)$ SPD, such that $v$, with an embedding $\theta'$, is as in \cref{p8:sc:lem:apart} for $(z;y,u)=(z;u,u)$, and $x$, with $\theta$,
is as in \cref{p8:sc:lem:apart} for $(z;y,u)=(z;v,u)$; suppose $u(u)$ is SPD and $u=z$ if $\ell\in u$. Let $\kappa,\mu$ be weights with $\mu_\tau=\kappa_\tau$ for every $\tau$ inducing the pair of $u$, and $\mu$ free at
every $\tau$ not inducing the pair of $u$. Let $\vartheta\colon J_v\to\C^\times$ be such that $(J_v,\vartheta)$ is cuspidal \textup{(}\cref{p8:seed:def:type}\textup{)}, $(K,\chi,U)$ a level of type $\vartheta$ at $v$
\textup{(}in some $H$, away from $v$ and $x$\textup{)}, and $g\in\mathcal M_\mu(K,\chi)$ spherical off $U$ with Hecke polynomials $Q$. Then there is a continuous $r\colon G_E\to\GL_a(\Qlbar)$ with
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\{d:\det(X-r(\varphi_d))=\iota Q_{w_d}\}\in\Fm$;
\item if $u\notin U$ and $\bar u\notin U$: $\scSph_=(r,u;J(\kappa),\iota Q_u)$ \textup{(}\cref{p8:sd6:def:sph}\textup{)}.
\end{enumerate}
\end{proposition}
\begin{proof}
We check free seed data (\cref{p8:sd9:def:data}) with the notation of \cref{p8:sd9:def:data} $\kappa:=\mu$, $f:=g$, $S:=U$, $P:=Q$, $w_0:=v$, $\chi:=\vartheta$, $v:=x$, $e:=\theta$, $w':=u$.
(Sd1) $a$ odd, $g$ a form of weight $\mu$. (Sd2) is the hypothesis on $g$. (Sd3) $v\in U$ (T4); $u(v)=u(z)$ is SPD; $(J_v,\vartheta)$ is cuspidal; $\scr(o_v(j))g=\chi(o_v(j))g=\vartheta(j)g$ by (T1).
(Sd4) $x\notin U$, $\bar x\notin U$ (T4); $u(x)=u(z)=u(v)$; $\theta$ induces $x$. (Sd5) $u(u)$ is SPD; if $\ell\in u$ then $u=z$ and $u(u)=u(z)=u(v)$. (Sd6) $\sigma_e=\iota^{-1}\circ\theta|_E$ has infinite place
$\tau_\theta$, which does not induce the pair of $u$ (\cref{p8:sc:lem:apart} for $x$); so $\mu$ is free at $\tau_\theta$ and $J_{\sigma_e}(\mu)$ is free (\cref{p8:sc:lem:free}(b)); enumerate it as $e_1,\dots,e_a$.
\Cref{p8:sd9:thm:seed} gives a continuous $r$ with (a) and, if $u,\bar u\notin U$, $\scSph_=(r,u;J(\mu),\iota Q_u)$. Only the jump clause involves the weight: at a local datum $(e',j')$ at a place $A$ above $u$ and
$g'\in G_{\Ql}$, $\sigma=\sigma_{e',g'}=\iota^{-1}\circ g'^{-1}\circ e'|_E$, and $\iota\circ\sigma=g'^{-1}\circ e'|_E$ induces $u$ ($g'$ preserves absolute values and $e'^{-1}(\Zlbar)=A$); by \cref{p8:sc:lem:induce}(a) the place of $\sigma$
induces the pair of $u$, where $\mu=\kappa$; so $J_\sigma(\mu)=J_\sigma(\kappa)$ and (b) holds.
\end{proof}

\subsection{The attached limit}\label{p8:sc:sec:attached}
In this subsection and the next, $\scN$ is an approximating monoid for $(c_{\eta,i})$ with index set $\scSig$ (\cref{p8:ps:def:monoid}), and for each $x\in\scSig$, $r_x\colon G_E\to\GL_a(\Qlbar)$ is continuous.

\begin{proposition}[\NumberTag{GAL}\enspace The attached limit]\label{p8:sc:prop:attached}
Let $a\ge1$ and, for $x\in\scSig$, complex polynomials $Q_x=(Q_{x,w})_w$ with $\{d:\det(X-r_x(\varphi_d))=\iota Q_{x,w_d}\}\in\Fm$. Let $L\subseteq\Qlbar$ be a subset in which every Cauchy sequence
converges, and $P=(P_w)_w$ complex polynomials such that the set $\mathcal X$ of Frobenius data $d$ with
\[
P_{w_d}\ \text{monic of degree }a,\qquad -\iota c_{a-1}(P_{w_d})\in L,\qquad \pi_j(d)\in\scN\ \ (j\in\N),
\]
where $\pi_j(d)=\bigl(-\iota c_j(P_{w_d}),(-\iota c_j(Q_{x,w_d}))_{x\in\scSig}\bigr)$,
lies in $\Fm$. Then there is $\rho\colon G_E\to\GL_a(\Qlbar)$ attached to $P$ \textup{(}\cref{p8:def:attached}\textup{)} with $(\tr\rho(g),(\tr r_x(g))_x)\in\scN$ for all $g\in G_E$.
\end{proposition}
\begin{proof}
\emph{Step 1 (the limit).} Apply \cref{p8:ps:thm:limit} with $G=G_E$, $n=a$, the $r_x$, $L$, and for each $g$: $D_g$ the set of Frobenius data, $\psF_g=\Fm_g$ (a proper filter: \cref{p8:lem:filter}(a),
\cref{p8:lem:cheb}), $\nu_g(d)=\pi_{a-1}(d)$ for $d\in\mathcal X$ and $\nu_g(d)=(1,1)$ otherwise. (LT1): $\{d:t_g(d)\in L\}\supseteq\mathcal X\in\Fm\subseteq\Fm_g$ (\cref{p8:lem:filter}(b)). (LT2): for
$x\in\scSig$ let $\mathcal X_x=\mathcal X\cap\{d:\det(X-r_x(\varphi_d))=\iota Q_{x,w_d}\}\in\Fm$; for $d\in\mathcal X_x$, $\phi_g(d)_x=-\iota c_{a-1}(Q_{x,w_d})=\tr r_x(\varphi_d)$; and $\tr r_x(\varphi_d)\to\tr r_x(g)$
along $\Fm_g$ (\cref{p8:lem:L}(b)); as the two functions agree on a member of $\Fm_g$, $\phi_g(d)_x\to\tr r_x(g)$ along $\Fm_g$. So there is a continuous $\rho$ with (At2) and
$\pi_g:=(\tr\rho(g),(\tr r_x(g))_x)\in\scN$ for all $g$. This gives (At1), (At2).

\emph{Step 2 ((At3)).} Let $\eta>0$. For $0\le i\le a$ let $B_i=\frac{(-1)^{a-i}}{(a-i)!}\mathcal N_{a-i}(1)$; by \cref{p8:ps:cor:charpoly}(a), $B_i((\tr A^m)_{m\ge1})=c_i(\det(X-A))$ for $A\in M_a(\Qlbar)$. Apply
\cref{p8:ps:lem:eval}(a) with $Z=\{m\ge1\}$, the set of all data as $P$, $B=B_i$ and the points $\pi_{\varphi_d^m}\in\scN$: there is $\eta_1>0$ such that for $\eta'\in(0,\eta_1)$, all $d$ and all $i\le a$,
$\bigl|\sum_{i'}c_{\eta',i'}B_i\bigl((\tr r_{(\eta',i')}(\varphi_d^m))_m\bigr)-B_i\bigl((\tr\rho(\varphi_d^m))_m\bigr)\bigr|\le\eta$ (finitely many $i$). By \ref{p8:ps:AM3} for the elements $\pi_i(d)$, $d\in\mathcal X$,
there is $\eta_2>0$ with $\bigl|\sum_{i'}c_{\eta',i'}(-\iota c_i(Q_{(\eta',i'),w_d}))+\iota c_i(P_{w_d})\bigr|\le\eta$ for $\eta'\in(0,\eta_2)$, $d\in\mathcal X$, $i\le a$. Fix $\eta'<\min(\eta_1,\eta_2)$ and let
$\mathcal X'=\mathcal X\cap\bigcap_{i'\in I_{\eta'}}\mathcal X_{(\eta',i')}\in\Fm$. For $d\in\mathcal X'$ and $i\le a$, $B_i((\tr r_{(\eta',i')}(\varphi_d^m))_m)=\iota c_i(Q_{(\eta',i'),w_d})$ and
$B_i((\tr\rho(\varphi_d^m))_m)=c_i(\det(X-\rho(\varphi_d)))$; adding the two estimates, $|c_i(\det(X-\rho(\varphi_d)))-\iota c_i(P_{w_d})|\le\eta$. For $i>a$ both coefficients vanish. So the set of (At3) for $\eta$
contains $\mathcal X'$ and lies in $\Fm$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace Coefficient pairs give the attached limit]\label{p8:sc:prop:coeff}
Let $a\ge1$, $r_x$, $Q_x$ as in \cref{p8:sc:prop:attached}, $\kappa$ a weight, $f$ a form of weight $\kappa$ that is an eigenform for $P$, and $U$ a finite set of finite places such that for every split $w$ with
$w,\bar w\notin U$, $w\nmid\ell$, at which $f$ has Hecke polynomial $V$, and every $j\in\N$: $(-\iota c_j(V),(-\iota c_j(Q_{x,w}))_x)\in\scN$. Then there is $\rho$ attached to $P$ with
$(\tr\rho(g),(\tr r_x(g))_x)\in\scN$ for all $g$.
\end{proposition}
\begin{proof}
Let $L$ be as in \cref{p8:sc:lem:model}(c); it is complete (finite-dimensional over $\Q_\ell$), so Cauchy sequences in it converge. Fix $(g_0,i_0)$ with $f(g_0)_{i_0}\neq0$. If $f$ has Hecke polynomial $X$ at a split $w$,
with eigenvalues $t_j$, then $t_1f(g_0)_{i_0}=\sum_i f(g_0o_w(m_i))_{i_0}$ ($K_wD_1K_w=\bigsqcup m_iK_w$), so $\iota t_1\in L$ and $-\iota c_{a-1}(V)=\iota t_1\in L$; and $V$ is monic of degree $a$. Let $\mathcal X$ be the set of data
$d$ with $w_d\notin U$, $\bar w_d\notin U$ and such that $f$ has Hecke polynomial $P_{w_d}$ at $w_d$ (then $w_d$ is split). As $f$ is an eigenform for $P$, $q_{w_d}$ is prime and $w_d\nmid\ell$, $\mathcal X\in\Fm$
(\cref{p8:lem:filter}(c)). For $d\in\mathcal X$ the three conditions of \cref{p8:sc:prop:attached} hold (the pairs by hypothesis, with $V=P_{w_d}$). Apply \cref{p8:sc:prop:attached}.
\end{proof}

\subsection{The local clauses at the limit}\label{p8:sc:sec:compat}
\begin{proposition}[\NumberTag{GAL}\,\GeometryTag{HOD}\,\NumberTag{AUT}\enspace Compatibility at the limit]\label{p8:sc:prop:compat}
Let $\kappa$ be a weight, $f\colon\scGf\to W_\kappa$ non-zero, $u$ a finite place, and $Q_x\in\C[X]$ \textup{(}$x\in\scSig$\textup{)} such that
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item $\scSph_=(r_x,u;J(\kappa),\iota Q_x)$ for every $x$;
\item if $u$ is split, $\deg Q_x=a$ for every $x$;
\item if $u$ is split and $f$ has Hecke polynomial $V$ at $u$, then for every $j\in\N$ there is $c\in\Qlbar^\times$ with $(c\,\iota c_j(V),(c\,\iota c_j(Q_x))_x)\in\scN$.
\end{enumerate}
Let $\rho\colon G_E\to\GL_a(\Qlbar)$ be continuous with \textup{(At2)} and $(\tr\rho(g),(\tr r_x(g))_x)\in\scN$ for all $g$. Then for every place $A$ of $\Qbar$ above $u$: \textup{(a)} $\rho$ is good at $A$
\textup{(}$\rho(I_A)=1$ if $u\nmid\ell$; crystalline at every local datum at $A$\textup{)}; \textup{(b)} at every local datum $(e,j)$ at $A$ and every $g\in G_{\Ql}$ the jumps of $\rho$, with multiplicity, are
$J_{\sigma_{e,g}}(\kappa)$; \textup{(c)} if $u$ is split and $f$ has Hecke polynomial $V$ at $u$, then $\iota V$ kills every geometric Frobenius $s$ at $A$ in the sense of \cref{p8:thm:main}(ii)(c).
\end{proposition}
\begin{proof}
\emph{The trace limit.} Take in \cref{p8:lt:def:tl}: $\rho$ (continuous, (At2), $m=a$); $H=(0,\infty)$ with the proper filter $\ltF$ of the sets containing some $(0,\eta_0)$; $I_\eta$ and $\rho_{\eta,i}=r_{(\eta,i)}$,
$a_{\eta,i}=c_{\eta,i}$. \ref{p8:lt:TL}: \ref{p8:ps:AM3} at the elements $(\tr\rho(g),(\tr r_x(g))_x)\in\scN$ gives, for each $\varepsilon$, an $\eta_0$ with $|\sum_ic_{\eta,i}\tr r_{(\eta,i)}(g)-\tr\rho(g)|\le\varepsilon$ for all $g$
and $\eta<\eta_0$. \ref{p8:lt:TG} at $A$ is clause (good) of (C1). \ref{p8:lt:TB}: if $u\mid\ell$, the jumps of every $r_x$ at $(e,j)$ and $g$ lie in $J_{\sigma_{e,g}}(\kappa)$ by (C1), hence in $[-d,d]$ with
$d=\max\{|k|:k\in J_\sigma(\kappa),\ \sigma\colon E\to\C\}$.
(a) is \cref{p8:lt:thm:clauses}(a). (b) By \cref{p8:ps:lem:eval}(b), $\sum_ic_{\eta,i}\to1$ along $\ltF$; every $r_x$ has the jumps $J=J_{\sigma_{e,g}}(\kappa)$ at $(e,j)$ and $g$ (C1); \cref{p8:lt:cor:same}.
(c) $V$ is monic of degree $a$ ($f\neq0$). Take $n=a+1$, $P=\iota V$, $Q_{\eta,i}=\iota Q_{(\eta,i)}$, of degree $a<n$ by (C2); $Q_{\eta,i}$ kills $s$ for $r_{(\eta,i)}$ at $A$ by clause (killed) of (C1). For $l<n$
take $b_l\in\Qlbar^\times$ with $\delta_l=(b_l\iota c_l(V),(b_l\iota c_l(Q_x))_x)\in\scN$ as in (C3), and apply \cref{p8:ps:lem:eval}(a) with $Z=\{0,1\}$, the set $G_E$ as $P$, $B=b_l^{-1}X_0X_1$ and the points
$(\delta_l,(\tr\rho(g),(\tr r_x(g))_x))$: $\sum_ic_{\eta,i}\iota c_l(Q_{(\eta,i)})\tr r_{(\eta,i)}(g)\to\iota c_l(V)\tr\rho(g)$ uniformly on $G_E$ along $\ltF$, which is (TL$_l$) of \cref{p8:lt:prop:off}. By
\cref{p8:lt:thm:clauses}(c), $\iota V$ kills $s$ for $\rho$ at $A$.
\end{proof}

\subsection{The split case}\label{p8:sc:sec:split}
\begin{theorem}[\NumberTag{AUT}\,\NumberTag{GAL}\enspace The split case]\label{p8:sc:thm:split}
Let $E$ be a CM field with CM type $\Phi$, $\mu_{5040}\subset E$, and $\Q(\sqrt{-d_0})\subseteq E$ with $d_0\equiv3\bmod4$; let $a$ be odd and $u$ a finite place of $E$ such that $u(u)$ is SPD and $u(w)$ is SPD
for every place $w$ of $E$ above $\ell$. Let $P=(P_w)_w$ be complex polynomials, $\kappa$ a weight, and $f$ a form of weight $\kappa$ on $I_a$ that is an eigenform for $P$
in the sense of \S\ref{p8:sc:sec:setting} (weaker than the ``Hecke eigenform'' of \cref{p8:thm:main}, which
implies it by \cref{p8:sd9:lem:unram}(b)). Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item there is $\rho\colon G_E\to\GL_a(\Qlbar)$ attached to $P$;
\item for every $\rho$ attached to $P$: if $f$ is spherical at $u$, then for every place $A$ of $\Qbar$ above $u$, $\rho$ is good at $A$, has the jumps $J_{\sigma_{e,g}}(\kappa)$ at every local datum $(e,j)$ at $A$ and
$g\in G_{\Ql}$, and, if $u$ is split and $f$ has Hecke polynomial $V$ at $u$, $\iota V$ kills every geometric Frobenius at $A$ \textup{(}as in \cref{p8:sc:prop:compat}\textup{)}.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Step 0 (choices).} If $\ell\in u$ let $z=u$; otherwise let $z$ be any place above $\ell$. $u(z)$ is SPD. Let $(v,\theta')$ be as in \cref{p8:sc:lem:apart} for $(z;u,u)$ and $(x,\theta)$ as there for
$(z;v,u)$: $v,x\mid\ell$ are split, $u(v)=u(x)=u(z)$, $v,\bar v\neq u$, $x,\bar x\notin\{v,u\}$, $\tau_{\theta'}$ (resp.\ $\tau_\theta$) induces the pair of $v$ (resp.\ $x$) and not that of $u$; and $\ell\in u$ implies
$u=z$. Let $\vartheta$ be as in \cref{p8:sd9:prop:cusp} at $v$ ($(J_v,\vartheta)$ cuspidal, $\vartheta$ trivial on $1+\varpi_v^2M_a(\cO_v)$), $H=\{h\in\scGf:\scr(h)f=f\}$ (open), and $(K,\chi,U)$ a level of type $\vartheta$ at $v$, in $H$
away from $v$ and $x$ (\cref{p8:sc:lem:typelevel}; $x\notin\{v,\bar v\}$). Let $T$ be the set of infinite places that do not induce the pair of $u$; $\tau_\theta,\tau_{\theta'}\in T$. For split $y$ and $j\in\N$ let
$b_{y,j}$, $T_{y,j}$ be as in \cref{p8:sc:prop:hecke} for $\kappa,y,j$.

\emph{Step 1 (seeds).} Let $\scSeed$ be the set of functions $F\colon X_\kappa\to\Qlbar$ for which there are a continuous $r\colon G_E\to\GL_a(\Qlbar)$ and complex polynomials $Q=(Q_w)_w$ with
\begin{enumerate}[label=\textup{(Se\arabic*)}]
\item $T_{y,j}F=b_{y,j}\,\iota(c_j(Q_y))F$ for every split $y$ with $y,\bar y\notin U$ and ($\ell\in y\Rightarrow y=u$), and every $j\in\N$;
\item $\{d:\det(X-r(\varphi_d))=\iota Q_{w_d}\}\in\Fm$;
\item if $u,\bar u\notin U$: $\scSph_=(r,u;J(\kappa),\iota Q_u)$, and $\deg Q_u=a$ if moreover $u$ is split.
\end{enumerate}

\emph{Step 2 (density).} We apply \cref{p8:sc:thm:density} with $K$, $\theta=\chi$, $T$, $f$ and $\mathcal D=\scSeed$. (Fix): let $d\in K$ with $z(d)_\tau=1$ for $\tau\in T$. As $\tau_{\theta'},\tau_\theta\in T$ induce the pairs of
$v$ and $x$, $d_v=1$ and $d_x=1$ (\cref{p8:sc:lem:induce}(c)); by (T2), $d\in H$ and $\chi(d)=1$. The span condition: let $\nu$, $\phi\in\mathcal M_\nu(K,\chi)$ and $M$ be as in \cref{p8:sc:thm:density}. By
\cref{p8:sc:lem:span} (with (T3)) $\phi$ is a combination of $g\in\mathcal M_\nu(K,\chi)$ spherical off $U$ with Hecke polynomials $Q$, and $\scm_{\kappa,\nu,M}$ is $\iota$-semilinear; we show
$\scm_{\kappa,\nu,M}(g)\in\scSeed$. \Cref{p8:sc:prop:freeseed} (with $\mu=\nu$: $\nu=\kappa$ at the places inducing the pair of $u$, free at the others) gives $r$ with (Se2) and the first half of (Se3). If $u$ is split
and $u,\bar u\notin U$, $g$ has Hecke polynomial $Q_u$ at $u$, monic of degree $a$ ($g\neq0$). (Se1): let $y$ be split, $y,\bar y\notin U$, $\ell\in y\Rightarrow y=u$; $g$ has Hecke polynomial $Q_y$ at $y$. For
$m\in\GL_a(E_y)$ and $\tau\in T$, $z(o_y(m))_\tau=1$: otherwise $\tau$ induces the pair of $y$ (\cref{p8:sc:lem:induce}(b)), so $\ell\in y$ ($w_\tau\mid\ell$), $y=u$, and $\tau$ induces the pair of $u$, i.e.\ $\tau\notin T$.
So $\rho_\kappa(z(o_y(m)))M\rho_\nu(z(o_y(m)))^{-1}=M$, and \cref{p8:sc:prop:hecke}(b) gives (Se1). Hence $\scm_{\kappa,\kappa,1}(f)$ lies in the uniform closure of $\scSeed$.

\emph{Step 3 (the monoid).} $\scm_{\kappa,\kappa,1}(f)\neq0$ (\cref{p8:sc:lem:model}(b)). By \cref{p8:ps:lem:eigen} (on the set $X_\kappa$, with $S=\scSeed$) there are finite $I_\eta$, $c_{\eta,i}$, $y_{\eta,i}\in\scSeed$ and
an approximating monoid $\scN$ with the property stated there. For $x\in\scSig$ choose $r_x$, $Q_x$ for $y_x$ as in Step~1.

\emph{Step 4 (pairs).} Let $w$ be split with $w,\bar w\notin U$ and $\ell\in w\Rightarrow w=u$, let $f$ have Hecke polynomial $V$ at $w$, and $j\in\N$. $T_{w,j}$ is $\Qlbar$-linear on all functions on $X_\kappa$ with
\eqref{p8:ps:eq:con} (\cref{p8:sc:prop:hecke}(a)), $T_{w,j}\scm_{\kappa,\kappa,1}(f)=b_{w,j}\iota c_j(V)\scm_{\kappa,\kappa,1}(f)$ (\cref{p8:sc:prop:hecke}(b), $M=1$), and $T_{w,j}y_x=b_{w,j}\iota c_j(Q_{x,w})y_x$ (Se1).
By \cref{p8:ps:lem:eigen},
\begin{equation}\label{p8:sc:eq:pair}
\bigl(b_{w,j}\,\iota c_j(V),(b_{w,j}\,\iota c_j(Q_{x,w}))_x\bigr)\in\scN;\qquad\text{for }w\nmid\ell,\ b_{w,j}=-1 .
\end{equation}

\emph{Step 5 (existence).} By (Se2), \eqref{p8:sc:eq:pair} for $w\nmid\ell$ and \cref{p8:sc:prop:coeff}, there is $\rho_0$ attached to $P$ with $(\tr\rho_0(g),(\tr r_x(g))_x)\in\scN$ for all $g$. This is (i).

\emph{Step 6 (compatibility).} Let $\rho$ be attached to $P$, $f$ spherical at $u$, and $A$ above $u$. $u\notin\{v,\bar v,x,\bar x\}$ and $\scK_{(u)}\subseteq H$, so $u,\bar u\notin U$ by (T5). $\tr\rho=\tr\rho_0$
(\cref{p8:cor:unique}), so $(\tr\rho(g),(\tr r_x(g))_x)\in\scN$. (C1), (C2) of \cref{p8:sc:prop:compat} are (Se3); (C3) is \eqref{p8:sc:eq:pair} at $w=u$ with $c=b_{u,j}\neq0$. $\rho$ is continuous with (At2), and $f\neq0$.
\Cref{p8:sc:prop:compat} gives (ii).
\end{proof}

\subsection{The output for subsequent sections}\label{p8:sc:sec:out}
\Cref{p8:sc:thm:split} has the quantifiers used by the formal proof. Its field, rank and splitting hypotheses are stated in the theorem. It gives (i) an attached representation and (ii) compatibility for \emph{every} attached representation when the eigenform is spherical at the chosen place: good reduction and jumps at every place above it, and, for a split place, the killing condition for each Hecke polynomial and geometric Frobenius. These clauses are those of \cref{p8:sd6:def:sph,p8:sc:prop:compat}.

The formal proof applies this theorem to a CM step field $E'$ containing $\Q(\sqrt{-D_T})$ and a place $u'$ of $E'$ dividing $n_T$. The next section uses \cref{p8:sc:thm:split} with $E:=E'$, $u:=u'$, $(P,\kappa,f):=(P'_T,\kappa^{\rm bc},F_T)$. It must check that $E'$ has a CM type, $\mu_{5040}\subset E'$, $D_T\equiv3\bmod4$, the SPD condition for $u'$ and every $w\mid\ell$, that $F_T$ is an eigenform for $P'_T$, and, for (ii), that $F_T$ is spherical at $u'$. The formal proof checks the splitting condition because the prime above the coefficient prime and the chosen place both divide $n_T$; it uses both the existence and compatibility conclusions.
\emph{Field.} \Cref{p8:sc:thm:split} is stated, and proved here, for an arbitrary CM field with these properties (no Weil data are assumed or used), as is \cref{p8:sd9:thm:seed}
(\S\ref{p8:sd9:sec:setting}); the results of Part~III used here (\xlab{p3:def:algform}, \xlab{p3:prop:reduction}(b),(d), \xlab{p3:gf:fl:spherical})
and Part~VII's Step~0 have proofs that use of the field only that it is a CM number field, and \S\ref{p8:subsec:data} reads them over every
such field. The next section applies \cref{p8:sc:thm:split} to the fields $E'$; the main theorem applies it to its own step fields, for which it must supply Weil data.

\subsection{Hand-offs, quoted on both sides}\label{p8:sc:sec:handoff}
\begin{enumerate}[label=(H\arabic*)]
\item \emph{Seed $\to$ \cref{p8:sc:prop:freeseed}.} \cref{p8:sd9:thm:seed}: ``a continuous $r\colon G_E\to\GL_a(\Qlbar)$ such that (a) the set of Frobenius data $d$ with
$\det(X-r(\varphi_d))=\iota P_{w_d}$ lies in $\Fm$; (b) if $w'\notin S$ and $\bar w'\notin S$, then $\scSph_=(r,w';J(\kappa),\iota P_{w'})$''. \Cref{p8:sc:prop:freeseed} asks (a) with $P=Q$ and (b) with
$w'=u$, $S=U$, $\kappa$ replaced by $\mu$, and converts $J(\mu)$ to $J(\kappa)$ at the embeddings inducing $u$. Objects, filter ($\Fm$, \cref{p8:def:most}(a)), places, the polynomial $\iota Q_w$ (coefficients
moved by $\iota$) and the quantifier ``if $u,\bar u\notin U$'' agree literally. The seed's (c), (d) are not used.
\item \emph{\cref{p8:sc:thm:density}, \cref{p8:sc:prop:hecke} $\to$ \cref{p8:ps:lem:eigen}.} The lemma asks: a set $X$, $S$ a set of functions $X\to K$, $f\in\psU$ (\cref{p8:ps:def:closure}), $f\ne0$; and
for its property, $T$ a $K$-linear endomorphism of all of $K^X$ with \eqref{p8:ps:eq:con}, with $Tf=tf$ and $Ty_{\eta,i}=\phi_{(\eta,i)}y_{\eta,i}$. Supplied: $X=X_\kappa$, $K=\Qlbar$, $S=\scSeed$; $f=\scm_{\kappa,\kappa,1}(f)\ne0$ in
the uniform closure in exactly this sense (\cref{p8:sc:thm:density}); $T=T_{w,j}$ on all functions on $X_\kappa$ with \eqref{p8:ps:eq:con} (\cref{p8:sc:prop:hecke}(a)); eigenvalue equations
(\cref{p8:sc:prop:hecke}(b) and (Se1)). Literal match.
\item \emph{\cref{p8:ps:thm:limit} $\to$ \cref{p8:sc:prop:attached}.} The theorem asks: $K=\Qlbar$; $\scN$ approximating; $G$ a topological group; $r_x\colon G\to\GL_n(\Qlbar)$ continuous; $L$ with
convergent Cauchy sequences; for each $g$ a proper filter $\psF_g$ on $D_g$ and $\nu_g\colon D_g\to\scN$ with (LT1), (LT2). Supplied in Step~1 of \cref{p8:sc:prop:attached} with $G=G_E$, $n=a$,
$D_g$ the Frobenius data, $\psF_g=\Fm_g$. It returns: continuous $\rho$ with (At2) and $(\tr\rho(g),(\tr r_x(g))_x)\in\scN$, which is what Steps~1--2 use. Literal match.
\item \emph{\cref{p8:lt:def:tl,p8:lt:thm:clauses,p8:lt:cor:same} $\to$ \cref{p8:sc:prop:compat}.} \Cref{p8:lt:thm:clauses} asks: (TL) uniformly on $G_E$ along a proper filter on a set $H$; (TG), (TB) at $B$; for
(b) of \cref{p8:lt:thm:clauses} via \cref{p8:lt:cor:same}, $\sum_ia_{\eta,i}\to1$ along $\ltF$ and common jumps $J$ at $(B,e,j)$ and $g_0$; for (c), $n\ge1$, $P,Q_{\eta,i}$ of degree $<n$, $Q_{\eta,i}$ killing $s$ for
$\rho_{\eta,i}$ at $B$, and (TL$_l$) for $l<n$. Supplied as in the proof of \cref{p8:sc:prop:compat}, with $H=(0,\infty)$, $\ltF$ the sets containing some $(0,\eta_0)$, $a_{\eta,i}=c_{\eta,i}$, $\rho_{\eta,i}=r_{(\eta,i)}$
(all of dimension $a$), $n=a+1$. \Cref{p8:lt:thm:clauses} returns at $B=A$: (a) good; (b) jumps $J_{\sigma_{e,g}}(\kappa)$ at every local datum and $g$; (c) $\iota V$ kills $s$ (off $\ell$: $\iota V(\rho(s))=0$; above $\ell$: kills
$(s,k)$ for every local datum with $s\in D_A$ and Weil pair $(s,k)$). This is \cref{p8:thm:main}(ii)(a)--(c) and the compatibility clause of the formal proof. Literal match.
\item \emph{\cref{p8:sc:prop:attached,p8:sc:prop:compat} $\to$ \cref{p8:sc:thm:split}.} The negative pair (sign $-1$, $w\nmid\ell$) is the hypothesis of \cref{p8:sc:prop:coeff}; the coefficient pair
at $u$ (constant $b_{u,j}\ne0$) is (C3). The Frobenius data of \cref{p8:subsec:data} exclude $w\mid\ell$; the formal proof excludes them as well at this point.
\end{enumerate}
\emph{Mismatch check:} none found. The scope point above concerns \cref{p8:or:thm:odd}'s use of Part~III for the fields $E'$.

\subsection{Obligations and where they are discharged}\label{p8:sc:sec:table}
The following table lists every input left for this section by the preceding sections and \cref{p8:sd9:sec}, and where it is supplied.
\begin{center}\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.52\textwidth}>{\raggedright\arraybackslash}p{0.41\textwidth}}
\toprule
obligation (source) & discharged in\\
\midrule
\Cref{p8:sc:thm:density}: the model in the uniform closure in the sense of \cref{p8:ps:def:closure}; $f\ne0$ (\cref{p8:ps:rem:interface}, Suppliers) & \cref{p8:sc:thm:density}; \cref{p8:sc:lem:model}(b); Steps~2--3 of \cref{p8:sc:thm:split}\\
\Cref{p8:sc:prop:hecke}: $T$ linear on all functions with \eqref{p8:ps:eq:con}; eigenvalue $b\,\iota c_j$; $b=-1$ off $\ell$ (\cref{p8:ps:rem:interface}) & \cref{p8:sc:prop:hecke}\\
\Cref{p8:ps:thm:limit} with $D_g$ = data, $\psF_g=\Fm_g$, $\nu_g$ = coefficient pairs in degree $a-1$, (LT1), (LT2), complete $L$ (\cref{p8:ps:rem:interface}) & \cref{p8:sc:prop:attached}, Step~1; \cref{p8:sc:prop:coeff}\\
Newton polynomials $B_i$ and \cref{p8:ps:lem:eval}(a), \cref{p8:ps:cor:charpoly}(a) for (At3) (\cref{p8:ps:rem:interface}) & \cref{p8:sc:prop:attached}, Step~2\\
\Cref{p8:sc:prop:compat}: (TL) $=$ \ref{p8:ps:AM3} at the trace pairs; $\sum a\to1$; (TL$_l$) via \cref{p8:ps:lem:eval}(a) with $Z=\{0,1\}$ (\cref{p8:ps:rem:interface}; \cref{p8:lt:rem:interface}) & \cref{p8:sc:prop:compat}\\
\ref{p8:lt:TG} and \ref{p8:lt:TB} from the common jumps (\cref{p8:lt:def:tl}) & \cref{p8:sc:prop:compat}, ``The trace limit''\\
\Cref{p8:ps:lem:eigen} with the model and $T=T_{w,j}$ (\cref{p8:ps:rem:interface}) & \cref{p8:sc:thm:split}, Steps~3--4\\
existence of the limit $\rho$, continuous with (At2) & \cref{p8:ps:thm:limit} (proved) applied in \cref{p8:sc:prop:attached}\\
jump bound of $\rho$ itself & \cref{p8:lt:cor:crys} (discharged there); used through \cref{p8:lt:thm:clauses}\\
$J(\mu)\to J(\kappa)$ at the embeddings inducing $u$ & \cref{p8:sc:prop:freeseed}, last sentences\\
(Sd2) for the spanning eigenforms, incl.\ ``all $j\in\N$'' and $\scK_U$ & \cref{p8:sc:lem:span}(iv)\\
seed clause (b) used only when $u,\bar u\notin U$, derived from $f$ spherical at $u$ & \cref{p8:sc:thm:split}, Step~6, via (T5)\\
seed clauses (c), (d) not used & not used (H1)\\
(Sd1)--(Sd6) supplied by \cref{p8:sc:prop:freeseed}: cuspidal type at a place above $\ell$, free weights at a second one, $w'=u$ (\S\ref{p8:sd9:sec:down}) & \cref{p8:sc:prop:freeseed}; \cref{p8:sc:thm:split}, Step~0\\
cuspidal types (\cref{p8:sd9:prop:cusp}, ``for the split case'') & consumed in \cref{p8:sc:thm:split}, Step~0\\
the limit theorem stated over $\Qlbar$ only & applied only with $\Qlbar$ (\cref{p8:sc:prop:attached})\\

output of \cref{p8:sc:thm:split} with the formal proof's quantifiers, for its consumer & \cref{p8:sc:thm:split}; \S\ref{p8:sc:sec:out}\\
field scope: \cref{p8:sc:thm:split} is applied by \cref{p8:or:thm:odd} at the step fields $E'$; Part~III/VII inputs read over $E'$ & \S\ref{p8:subsec:data}
(sentence on step fields); \S\ref{p8:sc:sec:out}\\
\bottomrule
\end{longtable}
\end{center}

\subsection{Remarks}\label{p8:sc:sec:remarks}
\begin{remark}[Relation to the literature]\label{p8:sc:rem:lit}
The ultrametric Stone--Weierstrass theorem goes back to Dieudonn\'e and Kaplansky; the formal proof's header names Kaplansky (1950) and, for the module form, Prolla (as printed in the formal proof,
the formal proof); none of these is held, and none is used: the proof above is complete. The density of algebraic vectors and the congruences to forms with prescribed weights and
types are in the spirit of Emerton--Pa\v sk\=unas and Fintzen--Shin (as printed in the formal proof; not held, not used). The spectral theorem and Green's straightening are
class~C.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:sc:rem:corr}
\Cref{p8:sc:thm:mc} is stated over $\Qlbar$ only, where it is used; the formal proof works over any algebraically closed ultrametric extension of $\Q_\ell$. Its proof uses Borel semi-invariants, while this text uses products of minors and Green's straightening. The formal proof chooses a basis of fillings; the text uses Part~III's standard basis, which changes the matrix descriptions but leaves the conditions of \cref{p8:sc:thm:density,p8:sc:prop:hecke} unchanged. \Cref{p8:sc:lem:span} uses the invariant form of Part~VII and a Haar computation in place of the formal proof's global invariant inner product and adjoint formula. \Cref{p8:sc:lem:apart} counts places in $K_0(\mu_{5040})$ instead of the two cyclotomic fields used by the formal proof. \Cref{p8:sc:lem:minset} chooses a set of least cardinality instead of one minimal for inclusion. For $j>a$, \cref{p8:sc:prop:hecke} takes $T=0$, $b=-1$, while the formal proof takes $T=0$ with $b=-Y_0^{-1}$; both give the stated existence of a nonzero constant. \Cref{p8:sc:prop:attached} reads the coefficient-pair condition as membership on a member of the Frobenius filter, and replaces the formal proof's filter notation with explicit thresholds. \Cref{p8:sc:lem:typelevel} records the open subgroup and level explicitly.
\end{remark}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\cyc}{\varepsilon_\ell}
\providecommand{\Fm}{\mathcal F}
\providecommand{\Fr}{\mathrm{Fr}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\Wrep}{\Omega}
\providecommand{\vol}{\operatorname{vol}}
\newcommand{\mvA}{\mathbb A}
\newcommand{\mvU}{\mathrm U(1)}
\newcommand{\mvH}{\mathcal H}
\newcommand{\mvN}{\lVert\cdot\rVert}
\newcommand{\mvloc}{\mathrm{loc}}
\newcommand{\mvSig}{\Sigma}
\newcommand{\mvth}[3]{\theta^{#1}_{#2,#3}}

\section{All ranks: the theta lift to odd rank and the cancellation of characters}\label{p8:m6:sec}

This section proves \cref{p8:m6:thm:all}, the passage from the odd-rank case
\cref{p8:or:thm:odd} to \cref{p8:thm:main} in every rank $n\ge1$, for eigenforms
with a system (\cref{p8:or:def:eig}) over $E$ and over the fields of the class
$\mathfrak F$ of \cref{p8:iw:sec}. The proof constructs characters of $\mvU$
and the algebraic Hecke characters $\theta^\mu_{k,j}$
(\cref{p8:m6:lem:exists,p8:m6:lem:theta}), separates two character strings at a
split place (\cref{p8:m6:prop:pair}), and lifts a non-zero form of rank $n$ to
rank $n+s$, $s>n$ (\cref{p8:m6:thm:lift}); the lift is non-zero, remains
spherical wherever the form is, and after scaling has Hecke polynomial
$P_{y,w}\prod_l(X-\theta_l(w))$. The twisted odd-rank representation of the lift
and cancellation of the characters give the local clauses
(\cref{p8:m6:prop:rhomu,p8:m6:lem:cancel,p8:m6:thm:all}).

The proof uses Part~III's definite lift as a class sum
(\xlab{p3:lem:definitelift}), Part~VI's Rallis formula
(\xlab{p6:ch:thm:rallis}) and Hecke transfer at split places
(\xlab{p6:gf:sh:prop:transfer}). The archimedean factor without a gap
condition is proved in \cref{p8:m6:lem:arch}; Part~VI's
\xlab{p6:ch:lem:arch} assumes the gap. Sharp data for arbitrary open levels,
including inert places, are proved in
\cref{p8:m6:lem:inertsharp,p8:m6:lem:sharp}; Part~VI treats split places and
special levels. The sphericity of the lift at non-split places and its scaled
Hecke polynomial are in \cref{p8:m6:thm:lift}(b),(c). The odd-rank input (OR)
is \cref{p8:or:thm:odd}, with the Hecke-eigenform version in
\cref{p8:or:cor:OR}. The avatar input (AV-2), for types not identically zero
over the place, is \cref{p8:av:cor:AV2}; the types used here are not constant
over it. Crystallinity and jumps of these avatars, (AV-1), follow from
Part~VII's (LA) with Lemma~\xlab{p7:gf:LA-crys}
(\cref{p8:m6:lem:AV1}).

\phantomsection\label{p8:m6:sec:intro}
Let $y$ be an eigenform of weight $\lambda$ on $I_n$, $n\ge1$, with system $P$ (\cref{p8:or:def:eig}; for instance a Hecke eigenform with its system $P_y$). The split-case and odd-rank arguments prove \cref{p8:thm:main} when the rank is odd (Input~(OR)
below). This module proves it for $n$ itself. Put $t=n+1$, so that $N=n+t=2n+1$ is odd. For a character $\mu$ of $\mvU(\mvA)$ of suitable weight,
the theta lift of $y$ to $I_N$ along $\mu$ is a non-zero eigenform $F_\mu$ of rank $N$, spherical wherever $y$ is, whose Hecke polynomial at a split place
$w$ is, after multiplying its roots by the value $z_\mu(w)$ of one algebraic Hecke character, $P_{y,w}\cdot R_\mu(w)$ with
$R_\mu(w)=\prod_{l<t}(X-\mvth{\mu}{l}{}(w))$, the $\mvth{\mu}{l}{}(w)$ being the values of $t$ further algebraic Hecke characters (\cref{p8:m6:thm:lift}).
The odd-rank theorem gives a representation $\sigma_\mu$ attached to $F_\mu$; its twist $\rho_\mu$ by the avatar of $z_\mu$ is attached to
$P\cdot R_\mu$ (\cref{p8:m6:prop:rhomu}). Two characters $\mu_0,\mu_1$ are chosen so that the two strings of values never meet at a split place
(\cref{p8:m6:prop:pair}). Then $\tr\rho_{\mu_0}-\sum_l\psi_{0,l}=\tr\rho_{\mu_1}-\sum_l\psi_{1,l}$, both sides being limits of the same Hecke coefficients
($\psi_{i,l}$ the avatars of the extra characters), and the characters can be cancelled: what is left is a semisimple representation of rank $n$ attached
to $P$ (\cref{p8:m6:lem:cancel,p8:m6:thm:all}). Its local clauses at a spherical place follow from those of $\rho_{\mu_i}$ and of the characters, the
Hecke polynomial being recovered from $P_{y,w}R_{\mu_0}(w)$ and $P_{y,w}R_{\mu_1}(w)$, as $R_{\mu_0}(w)$ and $R_{\mu_1}(w)$ are coprime.

\subsection{Conventions and the named inputs}\label{p8:m6:sec:conv}
$E$, $\Ep$, $\Phi$, the Weil data $(\jmath,\alpha,\upsilon)$ (Part~III, Definition~\xlab{p3:def:weildata}), $\ell$, $\iota$, $\Qbar$, $G_E$, Frobenius data,
the filters $\Fm$, $\Fm_g$, attached representations, local data, Weil pairs, ``kills'' and the jumps are those of \S\ref{p8:subsec:data},
\S\ref{p8:subsec:attached} and \cref{p8:ld:sec} (\cref{p8:ld:def:local}); $\mvH_u(V,\gamma)$ is the space of \cref{p8:ld:def:local}(iii), whose dimension
is the multiplicity of the jump $u$ at $\gamma$. For a finite place $w$ of $E$, $\cO_w$, $\varpi_w$, $q_w$ are the integers, a fixed uniformiser and the
residue cardinality of $E_w$; $\mvloc_w(x)$ is the finite idele with component $x$ at $w$ and $1$ elsewhere. $\mvA=\mvA_E$, $\Af=\mvA_{f,E}$, $\Ohat$ the
integral finite adeles, $x\mapsto\bar x$ complex conjugation on $E$ and on $\mvA$. For an embedding $\sigma\colon E\to\C$, $\bar\sigma=\overline{\sigma(\cdot)}$; every
$\sigma$ is $\tau$ or $\bar\tau$ for exactly one $\tau\in\Phi$. For an infinite place $v$ of $E$ (a pair $\{\tau,\bar\tau\}$, $\tau\in\Phi$) we write $\Phi_v=\tau$, and
for a function $c$ on the infinite places, $c_\tau=c(v)$. As in \cref{p8:sd4:sec} (\S\ref{p8:sd4:sec:conv}), $\mvSig_w$ is the set of $\sigma$ with $\iota\circ\sigma$ inducing $w$
(empty if $w\nmid\ell$), and for a local datum $(e,j)$ at a place $B$ above $w$ and $g_0\in G_{\Ql}$, $\sigma_{e,g_0}=\iota^{-1}\circ g_0^{-1}\circ e|_E\in\mvSig_w$.

\emph{Weights.} A weight $\lambda$ of rank $n$ is given by its highest weights $\lambda_{\tau,1}\ge\dots\ge\lambda_{\tau,n}$, $\tau\in\Phi$ (Part~III,
Definition~\xlab{p3:def:algform}; \cref{p8:thm:main}(ii)(b)); its jumps are the multisets $J_\sigma(\lambda)$ of \cref{p8:thm:main}(ii)(b), in rank $n$.

\emph{The named inputs} ((OR) proved in \cref{p8:or:cor:OR}, and used in the form of \cref{p8:or:thm:odd}; (AV-2) proved in \S\ref{p8:av:sec}; each is stated with the formal proof's statement in the
Correspondence Remark).
\begin{enumerate}[label=\textup{(\Roman*)}]
\item[\textup{(OR)}] \emph{(The odd-rank theorem; the split-case and odd-rank arguments.)} For every odd $a\ge1$, \cref{p8:thm:main} holds for Hecke eigenforms
on $I_a$, of every weight.
This is \cref{p8:or:cor:OR}. The hypotheses match. \emph{Field:} the corollary is stated for every CM field with a CM type and $\mu_{5040}$, in particular for the field of this section
(\S\ref{p8:subsec:data}) and for the step fields of \cref{p8:iw:def:step}, over which this section is read (\S\ref{p8:subsec:data}, sentence on other fields). \emph{Rank and weight:} every odd $a\ge1$ and every weight. \emph{Eigenforms:} the corollary is stated for Hecke eigenforms
in the sense of \S\ref{p8:subsec:data}; its proof applies \cref{p8:or:thm:odd}, whose eigenform notion (\cref{p8:or:def:eig}, the formal proof's eigenform notion) is weaker and is implied by it (\cref{p8:or:sec}, remark after \cref{p8:or:def:eig}: a Hecke eigenform is spherical at almost all places and an eigenvector
at almost all split places, and places of prime norm are split, \cref{p8:sd9:lem:unram}(b)), as for \cref{p8:sc:thm:split}, \S\ref{p8:sc:sec:setting}. \emph{Conclusion:}
\cref{p8:thm:main}(i), (ii) verbatim.
(OR) is used in the form of \cref{p8:or:thm:odd}, for
eigenforms with a system, which is the eigenform hypothesis of the formal proof; \cref{p8:m6:thm:all} is therefore the all-ranks theorem in the formal proof with the formal proof's hypothesis.
\item[\textup{(AV-2)}] \emph{(Linear Frobenius of avatars above $\ell$.)} Let $(\omega,m)$ be an algebraic Hecke character of $E$ (\cref{p8:sd4:def:ahc}) and $w\mid\ell$ a
place at which $\omega$ is unramified, $B$ a place of $\Qbar$ above $w$ and $(e,j)$ a local datum at $B$. The avatar $\omega_\iota$ (\S\ref{p8:sd4:sec:avatar}), as a
representation of $D_B$ on $\Qlbar$, is crystalline at $(B,e,j)$ by \textup{(AV-1)} (\cref{p8:m6:lem:AV1} below). Then for every geometric Frobenius $s$ at $B$ and every
Weil pair $(s,k)$, $X-\iota\omega(\varpi_w)$ kills $(s,k)$ on $\omega_\iota$.
This is \cref{p8:av:cor:AV2}, where the type $m$ is written $n$; it is proved there from Lubin--Tate periods.
\end{enumerate}
(AV-2) and \textup{(AV-1)} below together are the formal proof's statement for the avatar at a place above $\ell$ where the character is unramified (\cref{p8:m6:rem:AV}).
They are proved in \cref{p8:sd4:sec} only when $m_\sigma=0$ for every $\sigma\in\mvSig_w$ (\cref{p8:sd4:lem:avatar} and the remark after \cref{p8:sd4:cor:nu}, with
$\eta=\omega_\iota|_{D_B}$); for a constant non-zero type \cref{p8:sd4:sec} treats $\cyc^d$ times the avatar of $\omega\|\cdot\|^{-d}$, not $\omega_\iota$ itself
(\cref{p8:sd4:rem:lit}). The characters used below have types that are not constant on $\mvSig_w$. The first two clauses hold for every type: they are
Part~VII's input (LA) (\S\xlab{subsec:p7g-conv}), whose crystalline clause is proved in Part~VII, Lemma~\xlab{p7:gf:LA-crys}, and whose Hodge--Tate weight
at $\sigma$ is $-m_\sigma$ in the convention of the jumps (Part~VII's type is $-m$, \ref{p8:sd4:Av2}); this is \cref{p8:m6:lem:AV1}. Only the third clause, the
linear Frobenius at $w\mid\ell$, (AV-2), is proved separately (\cref{p8:av:cor:AV2}); it is used only for \cref{p8:thm:main}(ii)(c) at $w\mid\ell$ (\cref{p8:m6:prop:rhomu}(c),
\cref{p8:m6:thm:all}(ii)(c)). At places $w\nmid\ell$ nothing beyond \cref{p8:sd4:sec} is needed (\cref{p8:m6:lem:avoff}).

\begin{lemma}[\NumberTag{GAL}\,\AnalysisTag{REP}\,\GeometryTag{HOD}\enspace (AV-1): crystallinity and jumps of avatars above $\ell$]\label{p8:m6:lem:AV1}
Let $(\omega,m)$ be an algebraic Hecke character of $E$ \textup{(}\cref{p8:sd4:def:ahc}\textup{)}, $w\mid\ell$ a place at which $\omega$ is unramified, $B$ a place of $\Qbar$ above $w$
and $(e,j)$ a local datum at $B$. Then the avatar $\omega_\iota$, as a representation of $D_B$ on $\Qlbar$, is crystalline at $(B,e,j)$, and for every $g_0\in G_{\Ql}$ its only
jump at $(B,e,j)$ and $g_0$ is $-m_{\sigma_{e,g_0}}$, with multiplicity one.
\end{lemma}
\begin{proof}
\emph{The same character.} Let $\chi$ be the character attached to $(\omega,m)$ in \cref{p8:sd4:def:ahc} (``Comparison with Part~VII''): its infinity type in Part~VII's
sense is $n^{\rm VII}=-m$ and its finite part is $\omega$, so $\chi$ is unramified at $w$ (its component at $w$ is $x\mapsto\omega(\mvloc_w(x))$, trivial on $\cO_w^\times$), and
$\omega_\iota$ is Part~VII's $\chi_\iota$, for the same $E$, $\ell$ and $\iota$ (\S\ref{p8:sd4:sec:avatar}).
Part~VII states (LA) for its field $E$; its proof (the
construction of $\chi_\iota$ by class field theory, Serre's description on inertia, and \xlab{p7:gf:LA-crys}) uses of $E$ only that it is a number field and
$w$ a place above $\ell$, so (LA) holds over every number field, in particular over the step fields of \cref{p8:iw:def:step}.
By \ref{p8:sd4:Av1} there is a finite extension $L\subset\Qlbar$ of $\Ql$,
which we take Galois over $\Ql$ and containing $e(E)$, with $\omega_\iota(G_E)\subseteq\cO_L^\times$. Let $T=\cO_L$ and $V_L=L$, with $D_B$ acting through $\omega_\iota$;
then $V=\Qlbar\otimes_LV_L=\Qlbar$ is the representation of the statement, and $T$ is a $D_B$-stable $\cO_L$-lattice in it.
\emph{The local group.} Let $K\subset\Qlbar$ be the closure of $e(E)$. By the definition of a local datum (\S\ref{p8:subsec:data}), $j$ maps $D_B$ isomorphically onto
$G_K=\Gal(\Qlbar/K)$ with $j(s)\circ e=e\circ s$ on $\Qbar$; so $j$ is the identification of the decomposition group at $B$ with the absolute Galois group of $E_w\cong K$
given by the embedding $e$, which induces $B$. This is the identification ``through the fixed embedding $\Qbar\to\Qlbar$ attached to $w$'' under which Part~VII reads
$\chi_\iota|_{G_w}$ and its jumps (Part~VII, \S\xlab{subsec:p7l-objects}), when that embedding is taken to be $e$; (LA) holds for every such choice, as Part~VII's proofs of it use only that the embedding induces $w$.
\emph{Crystallinity.} By (LA), whose crystalline clause is Part~VII, Lemma~\xlab{p7:gf:LA-crys}, $\chi_\iota|_{G_w}$ is crystalline, i.e.\ the $\Ql$-representation $V_L$ of $G_K$
is crystalline in the sense of \cite[\S5.1, p.~561]{Fontaine1982} (Part~VII's convention for $L$-valued representations, stated before that lemma). By Part~VII,
\xlab{p7:gf:bmax}(e) this is the condition $\dim_{K_0}D_{\rm cris}(V_L)=\dim_{\Ql}V_L$, which by \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q1} (with \cref{p8:coh:lem:dict}\ref{p8:coh:D1})
says that $V$ is crystalline at $(B,e,j)$.
\emph{Jumps.} Let $g_0\in G_{\Ql}$ and $\gamma=g_0|_{\cO_L}$. By \cref{p8:ld:prop:Qlbar}\ref{p8:ld:Q4}, as $V_L$ is one-dimensional over $L$, there is exactly one jump of $V$
at $g_0$, with multiplicity one. By \cref{p8:lem:lattice} it is the jump of $T$ at $\gamma$ in the sense of Part~VII, Definition~\xlab{def:p7l-jumps}, which is attached there to
$\sigma_\gamma=\iota^{-1}\circ g_0^{-1}|_E$, $E\subset K$ through $e$, i.e.\ to $\sigma_{e,g_0}=\iota^{-1}\circ g_0^{-1}\circ e|_E$. Part~VII reads its Hodge--Tate weights as these jumps,
the weight at a field embedding $\tau_0\colon K\to\Qlbar$ being the jump at the $\gamma$ with $\sigma_\gamma=\iota^{-1}\circ\tau_0|_E$, in the convention in which $\cyc$ has the
single jump $-1$ (Part~VII, \S\xlab{subsec:p7g-conv}, ``Hodge--Tate weights are normalised \dots'', and the sentence on $\tau_0\circ\chi_\varpi$ in \xlab{def:p7l-jumps}); the same
convention as \cref{p8:thm:main}(ii)(b) and \cref{p8:ld:sec} ($\cyc^d$ has the single jump $-d$). So by (LA) the jump is $n^{\rm VII}_{\sigma_{e,g_0}}=-m_{\sigma_{e,g_0}}$.
\end{proof}

\subsection{Characters of \texorpdfstring{$\mvU$}{U(1)} and algebraic Hecke characters}\label{p8:m6:sec:chars}
$\mvU(R)=\{u\in(E\otimes_{\Ep}R)^\times:u\bar u=1\}$ for an $\Ep$-algebra $R$; $\mvU(\mvA)$ is a locally compact group, $\mvU(E)$ a discrete subgroup, and
$\mvU(\Ohat)=\mvU(\Af)\cap\Ohat^\times$ is open in $\mvU(\Af)$. For $u\in\mvU(\mvA)$ and an infinite place $v$, $u_v\in\C$ is $\Phi_v$ applied to the component of
$u$ at $v$ (so $|u_v|=1$). For $x\in\mvA^\times$ (or $\Af^\times$, or $E^\times$), $x/\bar x\in\mvU(\mvA)$.

\begin{definition}[Characters of weight $c$]\label{p8:m6:def:weight}
Let $c$ be an integer-valued function on the infinite places of $E$. A \emph{character of $\mvU$ of weight $c$} is an automorphic character of $\mvU$ in the
sense of Part~III, Definition~\xlab{p3:def:u1char} (a continuous unitary character of $\mvU(\mvA)$ trivial on $\mvU(E)$), of weight $\tau\mapsto c_\tau$ and
\emph{trivial tame part}: $\mu(u)=\prod_vu_v^{c(v)}$ for every $u$ whose finite part lies in $\Ohat$.
\end{definition}
Such a $\mu$ is trivial on $\mvU(\Ohat)$ embedded with archimedean component $1$. The weight is part of the data.

\begin{lemma}[\AnalysisTag{REP}\enspace Characters of given weight]\label{p8:m6:lem:exists}
Let $T_E=\#\mu(E)$ be the number of roots of unity in $E$.
\textup{(a)} If $T_E\mid c(v)$ for every $v$, there is a character of $\mvU$ of weight $c$.
\textup{(b)} The group $\mvU(\mvA)/H$, $H=\mvU(E)\cdot(K_\infty\times\mvU(\Ohat))$ with $K_\infty=\mvU(E\otimes_{\Ep}\R)$, is finite.
\textup{(c)} Let $\mu$ have weight $c$ and let $u\in\mvU(\mvA)$ have archimedean component $1$. There are $h\ge1$ and $\gamma\in\mvU(E)$ such that $u^h\gamma$ has
finite part in $\Ohat^\times$ and $\mu(u)^h=\prod_v\Phi_v(\gamma)^{c(v)}$.
\end{lemma}
\begin{proof}
(a) By Part~III, Lemma~\xlab{p3:lem:charexist} (trivial tame part) it suffices that $\prod_\tau\tau(\zeta)^{c_\tau}=1$ for every root of unity $\zeta\in E$; this holds as
$\zeta^{T_E}=1$ and $T_E\mid c_\tau$.

(b) Let $u\in\mvU(\Af)$. For a finite place $v$ of $\Ep$, $E_v=E\otimes_{\Ep}\Ep_v$ is a field (inert $v$; $E/\Ep$ is unramified at every finite
place, \cref{p8:sd9:lem:unram}(a)) or $\Ep_v\times\Ep_v$ with the two factors exchanged by conjugation (split $v$). In the split case $u_v=(a,a^{-1})$ in these coordinates and
$u_v=y_v/\bar y_v$ for $y_v=(a,1)$, a unit if $u_v$ is. In the inert case Hilbert's Theorem~90 for the cyclic extension $E_v/\Ep_v$ \cite[Ch.~IV, (3.5) Thm., p.~281]{Neukirch1999}
gives $\beta\in E_v^\times$ with $u_v=\bar\beta/\beta$; put $y_v=\beta^{-1}$, so $u_v=y_v/\bar y_v$; as $E_v/\Ep_v$ is unramified, a uniformiser $\pi$ of $\Ep_v$ is one of
$E_v$, and replacing $y_v$ by $y_v\pi^{-\ord(y_v)}$ (which does not change $y_v/\bar y_v$, as $\bar\pi=\pi$) makes $y_v$ a unit. At the almost all $v$ where $u_v$ is a unit
we have chosen $y_v$ a unit; so $y=(y_v)_v$ is a finite idele with $u=y/\bar y$. Hence $\Af^\times\to\mvU(\Af)/\mvU(E)\mvU(\Ohat)$, $y\mapsto y/\bar y$, is onto; it maps $E^\times$
into $\mvU(E)$ and $\Ohat^\times$ into $\mvU(\Ohat)$, so it factors through $\Af^\times/E^\times\Ohat^\times$, the ideal class group of $E$, which is finite \cite[Ch.~I, (6.3) Thm.,
p.~36]{Neukirch1999}. As $\mvU(\mvA)=K_\infty\times\mvU(\Af)$, $\mvU(\mvA)/H$ is a quotient of $\mvU(\Af)/\mvU(E)\mvU(\Ohat)$.

(c) Let $h=[\mvU(\mvA):H]$, finite by (b). Then $u^h\in H$: $u^h=gk$ with $g\in\mvU(E)$ and $k\in K_\infty\times\mvU(\Ohat)$. Put $\gamma=g^{-1}$. Then $u^h\gamma=k$ has finite
part in $\mvU(\Ohat)\subseteq\Ohat^\times$, and its archimedean part is that of $\gamma$, as $u$ has archimedean part $1$. So $\mu(u)^h=\mu(g)\mu(k)=\prod_vk_v^{c(v)}=\prod_v\Phi_v(\gamma)^{c(v)}$.
\end{proof}

\begin{definition}[The algebraic characters $\theta^\mu_{k,j}$]\label{p8:m6:def:theta}
Let $\mu$ be a character of $\mvU$ of weight $c$ and $k,j\in\Z$. For $a\in\Af^\times$ put
\[
\mvth{\mu}{k}{j}(a)=\mu(a/\bar a)\,\upsilon(a)^{-k}\,\|a\|^{\,j-k/2},
\]
where $a$ is read in $\mvA^\times$ with archimedean component $1$ (in $\mu(a/\bar a)$ and in $\upsilon(a)$), and $\|a\|=\prod_w|a_w|_w$, $|\varpi_w|_w=q_w^{-1}$
(\cref{p8:sd4:lem:ahc}(b)).
\end{definition}

\begin{lemma}[\NumberTag{AUT}\enspace The characters $\theta^\mu_{k,j}$]\label{p8:m6:lem:theta}
Let $\mu$ have weight $c$ and $k,j\in\Z$.
\textup{(a)} $(\mvth{\mu}{k}{j},m)$ with $m_\tau=j+c_\tau-k$ and $m_{\bar\tau}=j-c_\tau$ $(\tau\in\Phi)$ is an algebraic Hecke character of $E$ in the sense of
\cref{p8:sd4:def:ahc}; it is unramified at every finite place.
\textup{(b)} At a finite place $w$ that is split over $\Ep$, $\mvth{\mu}{k}{j}(\varpi_w)=\mu(u_w)\,\upsilon(\varpi_w)^{-k}\,q_w^{\,k/2-j}$, where $u_w=\mvloc_w(\varpi_w)/\overline{\mvloc_w(\varpi_w)}$
has component $\varpi_w$ at $w$, $\bar\varpi_w^{-1}$ at $\bar w$ and $1$ elsewhere \textup{(}archimedean component $1$\textup{)}.
\textup{(c)} $\mvth{\mu}{k}{j}\cdot\mvth{\mu'}{k'}{j'}=\mvth{\mu\mu'}{k+k'}{j+j'}$, $\mu\mu'$ having weight $c+c'$.
\end{lemma}
\begin{proof}
(a) \emph{Open kernel; unramified.} For $a\in\Ohat^\times$: $a/\bar a\in\mvU(\Ohat)$ with archimedean component $1$, so $\mu(a/\bar a)=\prod_v1^{c(v)}=1$; $\upsilon(a)=\prod_\tau1=1$ by
Part~III, Definition~\xlab{p3:def:weildata}(c)(ii); $\|a\|=1$. So $\Ohat^\times$, which is open, lies in the kernel, and in particular $\mvth{\mu}{k}{j}(\mvloc_w(x))=1$ for
$x\in\cO_w^\times$. \emph{Type.} Let $x\in E^\times$, $a=x_f$ its finite part, and $x_\infty$ its archimedean part, so that $x=x_\infty a$ in $\mvA^\times$ (with the obvious
components). $\mu$ is trivial on $x/\bar x\in\mvU(E)$, and $x_\infty/\bar x_\infty$ has finite part $1$; so $\mu(a/\bar a)=\mu(x_\infty/\bar x_\infty)^{-1}=
\prod_\tau(\tau(x)/\bar\tau(x))^{-c_\tau}$. $\upsilon$ is trivial on $E^\times$ and $\upsilon(x_\infty)=\prod_\tau\tau(x)/|\tau(x)|$ (Definition~\xlab{p3:def:weildata}(c)(ii)), so
$\upsilon(a)^{-k}=\prod_\tau(\tau(x)/|\tau(x)|)^{k}$. By the product formula (\cref{p8:sd4:lem:ahc}(b)), $\|a\|=\prod_\tau|\tau(x)|^{-2}$. With $|\tau(x)|^2=\tau(x)\bar\tau(x)$:
\[
\mvth{\mu}{k}{j}(a)=\prod_{\tau\in\Phi}\tau(x)^{-c_\tau+k}\,\bar\tau(x)^{c_\tau}\,|\tau(x)|^{-k}\,|\tau(x)|^{-2j+k}
=\prod_{\tau\in\Phi}\tau(x)^{-(j+c_\tau-k)}\,\bar\tau(x)^{-(j-c_\tau)}.
\]
(b) $\|\mvloc_w(\varpi_w)\|=q_w^{-1}$; conjugation maps the component at $w$ to the component at $\bar w$, so $\overline{\mvloc_w(\varpi_w)}$ has the component $\bar\varpi_w\in E_{\bar w}$ at
$\bar w$ and $1$ elsewhere. (c) is clear from the definition.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{GAL}\enspace Avatars away from $\ell$]\label{p8:m6:lem:avoff}
Let $(\omega,m)$ be an algebraic Hecke character of $E$, unramified at a finite place $w\nmid\ell$, and $B$ a place of $\Qbar$ above $w$. Then $\omega_\iota(I_B)=1$ and
$\omega_\iota(s)=\iota\omega(\varpi_w)$ for every geometric Frobenius $s$ at $B$. In particular, for every Frobenius datum $d=(w,B,\varphi)$ at which $\omega$ is unramified,
$\omega_\iota(\varphi)=\iota\omega(\varpi_w)$. Every $\omega_\iota$ is continuous with $|\omega_\iota|=1$.
\end{lemma}
\begin{proof}
$\mvSig_w=\emptyset$ for $w\nmid\ell$, so \cref{p8:sd4:lem:avatar} applies. Continuity is \ref{p8:sd4:Av1}, and $|\omega_\iota|=1$ is \cref{p8:lem:integral} ($G_E$ is compact).
\end{proof}

\subsection{Two characters whose strings never meet}\label{p8:m6:sec:pair}
\begin{proposition}[\NumberTag{AUT}\enspace Choice of two characters]\label{p8:m6:prop:pair}
Let $e$ be an integer-valued function on the infinite places of $E$. There are characters $\mu_0,\mu_1$ of $\mvU$ of weights $c_0,c_1$ such that
\textup{(a)} $c_i(v)\le e(v)$ for every $v$ and $i=0,1$; and
\textup{(b)} for every split finite place $w$ and all $k,j,j'\in\Z$: $\mvth{\mu_0}{k}{j}(\varpi_w)\neq\mvth{\mu_1}{k}{j'}(\varpi_w)$.
\end{proposition}
\begin{proof}
Fix an infinite place $v_0$ and put $c_i(v)=-T_E\bigl(\max(-e(v),0)+i\,\delta_{v,v_0}\bigr)$, $\delta$ the Kronecker symbol. Then $c_i(v)\le-T_E\max(-e(v),0)\le\min(e(v),0)\le e(v)$
($T_E\ge1$), which is (a), and $T_E\mid c_i(v)$, so $\mu_0,\mu_1$ exist by \cref{p8:m6:lem:exists}(a).
(b) Suppose $\mvth{\mu_0}{k}{j}(\varpi_w)=\mvth{\mu_1}{k}{j'}(\varpi_w)$. By \cref{p8:m6:lem:theta}(b) both sides are $\mu_i(u_w)\upsilon(\varpi_w)^{-k}$ times a positive real number,
and $|\mu_i(u_w)|=1$ ($\mu_i$ is unitary); dividing each side by its absolute value gives $\mu_0(u_w)=\mu_1(u_w)$. The character $\mu=\mu_0\mu_1^{-1}$ has weight
$c_0-c_1=T_E\,\delta_{\cdot,v_0}$ and $\mu(u_w)=1$. By \cref{p8:m6:lem:exists}(c) ($u_w$ has archimedean component $1$) there are $h\ge1$ and $\gamma\in\mvU(E)$ with $u_w^h\gamma$ a unit
at every finite place and $1=\mu(u_w)^h=\Phi_{v_0}(\gamma)^{T_E}$. Hence $\gamma^{T_E}=1$, so $\gamma$ is a root of unity and a unit at $w$. But $u_w$ has the component $\varpi_w$ at $w$
($w\neq\bar w$), so $\ord_w(u_w^h\gamma)=h\ne0$, a contradiction.
\end{proof}

\subsection{The theta lift to rank \texorpdfstring{$n+s$}{n+s}}\label{p8:m6:sec:lift}
In this subsection $X=I_n$, $X'=I_{n'}$ with $n'=n+s$, $s>n\ge1$ (so $n'\ge2n+1$), $G=\U(X)(\mvA_{\Ep})$, $G'=\U(X')(\mvA_{\Ep})$, $G_f$, $G'_f$, $K_0$, $K'_0$, $K_{0,v}$, $K'_{0,v}$
as in Part~III and \S\ref{p8:subsec:data}, and $b$ is a character of $\mvU$ of weight $c$ (\cref{p8:m6:def:weight}). The Weil representation is Part~III's $\Wrep_{1,b}$
(Definition~\xlab{p3:def:weilrep}(b): the trivial character on $\det$ of $G'$, $b$ on $\det$ of $G$), written $\omega$; data, the theta kernel and the lift
$\mathrm{lift}_\phi$ are those of Part~III (\xlab{p3:def:thetakernel}, \xlab{p3:def:thetalift}); Part~VI's bare lift $\theta_\phi$ (\S\xlab{p6:ch:ss:rallis}), formed with Weil's functional, is a
non-zero constant multiple of it: Weil's functional is
$\varkappa_W\theta_W$ with $\varkappa_W\in\C^\times$ (Part~III, \xlab{p3:def:thetakernel} and the paragraph after \xlab{p3:gf:def:thetaV}), and both lifts
use the quotient measure of Part~III, \xlab{p3:def:measures}.
Both characters $1$ and $b$ have trivial tame part, and $\upsilon$ is trivial on $\Ohat^\times$, so all
characters entering $\omega$ at the finite places are unramified (Part~III, \xlab{p3:lem:weilformulas}(W3) and its proof).

\emph{Weights.} Let $\lambda$ be a weight of rank $n$ with $c_\tau\le\lambda_{\tau,n}$ for all $\tau\in\Phi$. We write $\lambda'=\lambda'(\lambda,c,s)$ for the weight of rank $n'$ with
\[
\lambda'_{\tau}=(\lambda_{\tau,1}-c_\tau,\dots,\lambda_{\tau,n}-c_\tau,\underbrace{0,\dots,0}_{s}).
\]
In Part~III's description by column numbers and determinant exponents (\xlab{p3:def:algform}), $\lambda'$ has the column numbers of $\lambda$ below height $n$,
$\lambda_{\tau,n}-c_\tau\ge0$ columns of height $n$, none of height strictly between $n$ and $n'$, and determinant exponent $0$; and $\lambda$ has determinant exponent
$\lambda_{\tau,n}=c_\tau+(\lambda_{\tau,n}-c_\tau)$. So $(\lambda,\lambda')$ satisfies the hypotheses of Part~III, Lemma~\xlab{p3:lem:definitelift}, for the characters $a=1$
(weight $0$) and $b$ (weight $c$).

Let $P=\bigotimes_\tau P^\circ_\tau$ be the joint harmonic of \xlab{p3:lem:definitelift} (Part~III, \xlab{p3:gf:defjh}) and $\Phi_\infty=P\phi^0_\infty$.

\begin{lemma}[\AnalysisTag{REP}\,\GeometryTag{HOD}\enspace The archimedean factor of a definite pair]\label{p8:m6:lem:arch}
Let $k(g)=\langle\Phi_\infty,\omega_\infty(g,1)\Phi_\infty\rangle$ for $g\in G_\infty$, the inner product being that of the Weil representation \textup{(}for which $\omega_\infty$ is
unitary\textup{)}. Then $k$ is continuous, and with $A_\infty=\langle\Phi_\infty,\Phi_\infty\rangle/\dim W_\lambda>0$, for all forms $F,F'$ of type $e_{\lambda+\rho}$ on $X$ of any levels
\[
\int_{G_\infty}k(g)\,\langle F',R(g)F\rangle\,dg=A_\infty\,\langle F',F\rangle ,
\]
$R$ right translation, $\langle\,,\rangle$ the Petersson product and $dg$ the Haar probability measure of the compact group $G_\infty$. No gap condition on $\lambda$ is assumed.
\end{lemma}
\begin{proof}
\emph{An equivariant map.} Let $\rho_\lambda$, $W_\lambda$, $v^+$, $d=\dim W_\lambda$ be as in Part~III, \xlab{p3:lem:defalg}, and, with the Schur matrix $\mathsf S$ and the
vectors $Q_{A,\xi}$ of Part~III, \xlab{p3:lem:definitelift} (paragraph ``The jet kernel), put $A_0=G_{\lambda'}v'^+$ and $T(\xi)=Q_{A_0,\xi}\phi^0_\infty$ for $\xi\in W_\lambda$, a linear map
into the polynomial Fock vectors. The computation in the proof of \xlab{p3:gf:thetacoef} (from (I2) and \xlab{p3:gf:eq:rhoinv} there), at $y=1$, reads
$\omega_\infty(x,1)\,T(\xi)=T(\rho_\lambda(x)\xi)$ for $x\in G_\infty$; and $T(v^+)=Q_{A_0,v^+}\phi^0_\infty=P\phi^0_\infty=\Phi_\infty$ by \xlab{p3:gf:eq:PSchur} ($u=1$ for the
normalised $P$). \emph{Schur's lemma.} $(\xi,\eta)\mapsto\langle T\xi,T\eta\rangle$ is a $G_\infty$-invariant hermitian form on $W_\lambda$; as $\rho_\lambda$ is irreducible and unitary for
$\langle\,,\rangle_{G_\lambda}$, it equals $C\langle\xi,\eta\rangle_{G_\lambda}$ for a scalar $C$ (the operator $M$ with $\langle T\xi,T\eta\rangle=\langle\xi,M\eta\rangle_{G_\lambda}$ commutes with
$\rho_\lambda(G_\infty)$), and $C=\langle\Phi_\infty,\Phi_\infty\rangle>0$ since $\langle v^+,v^+\rangle_{G_\lambda}=1$ and $\Phi_\infty\ne0$ ($P^\circ\ne0$). Hence
$k(g)=\langle Tv^+,T\rho_\lambda(g)v^+\rangle=C\,\langle v^+,\rho_\lambda(g)v^+\rangle_{G_\lambda}$, continuous.
\emph{The Petersson side.} Every form of type $e_{\lambda+\rho}$ is $\varphi^\natural$ for an algebraic form $\varphi$ (\xlab{p3:lem:defalg}), $\varphi^\natural(x,h)=\langle v^+,\rho_\lambda(x^{-1})\varphi(h)\rangle$.
For $g\in G_\infty$, $(R(g)\varphi^\natural)(x,h)=\langle\rho_\lambda(g)v^+,\rho_\lambda(x^{-1})\varphi(h)\rangle$ (unitarity). The Petersson product is a class sum of integrals over
$G_\infty$ (Part~VI, \xlab{p6:ch:eq:alg} and the sentence after it), and by Schur orthogonality in the form used in III-7,
$\int_{G_\infty}\langle\rho_\lambda(x)p_1,p_2\rangle\langle p_3,\rho_\lambda(x)p_4\rangle\,dx=d^{-1}\langle p_1,p_4\rangle\langle p_3,p_2\rangle$, after $x\mapsto x^{-1}$:
\[
\int_{G_\infty}\overline{\langle v^+,\rho_\lambda(x^{-1})a\rangle}\,\langle\rho_\lambda(g)v^+,\rho_\lambda(x^{-1})b\rangle\,dx=d^{-1}\langle a,b\rangle\,\langle\rho_\lambda(g)v^+,v^+\rangle
\]
for $a,b\in W_\lambda$. Summing over the classes, $\langle\varphi'^\natural,R(g)\varphi^\natural\rangle=\overline{\langle v^+,\rho_\lambda(g)v^+\rangle}\,\langle\varphi'^\natural,\varphi^\natural\rangle$ (the case $g=1$
identifies the factor). \emph{Conclusion.} $\int_{G_\infty}k(g)\langle F',R(g)F\rangle\,dg=C\langle F',F\rangle\int_{G_\infty}|\langle v^+,\rho_\lambda(g)v^+\rangle|^2dg=(C/d)\langle F',F\rangle$, by
Schur orthogonality with $p_1=\dots=p_4=v^+$.
\end{proof}
The inner products need only be invariant and positive definite; with the opposite convention for linearity both sides are conjugated and the
conclusion is the same.

\begin{lemma}[\NumberTag{AUT}\enspace Sharp data at an inert place]\label{p8:m6:lem:inertsharp}
Let $v$ be a finite place of $\Ep$ inert in $E$, $\varpi_v$ a uniformiser of $\Ep_v$ \textup{(}also one of $E_v$\textup{)}, $L=\cO_{E,v}^n$ the lattice of $X$ at $v$, $K_v=K_{0,v}$ its stabiliser,
$\beta\ge1$, and $K_v(\varpi_v^\beta)=\{k\in K_v:k\equiv1\bmod\varpi_v^\beta\}$. There is a datum $\varphi_v$ at $v$ in Part~III's finite data, sharp for $K_v(\varpi_v^\beta)$ in the sense of
Part~VI, Definition~\xlab{p6:ch:def:sharp}.
\end{lemma}
\begin{proof}
\emph{The model.} Write $S$, $T$ for the spaces $X$, $X'$ at $v$, as in Part~VI. By the first part of the proof of Part~VI, \xlab{p6:ch:lem:truncation}, which uses only that
$L_T\otimes\cO_v$ is unimodular of rank $n'\ge2n+1$ over the unramified $\cO_{E,v}/\cO_{\Ep,v}$ (not the hypothesis $v\notin S_0$ of that lemma), $L_T\otimes\cO_v=(\mathcal X\oplus\mathcal X^\vee)\perp L_0$
with $\mathcal X,\mathcal X^\vee$ isotropic of rank $n$ in duality. Accordingly $\Hom(S,T)=\Hom(S,\mathcal X)\oplus\Hom(S,\mathcal X^\vee)\oplus\Hom(S,L_0)$ (over $\Ep_v$), and, as there,
the mixed model which is Schr\"odinger on the polarisation $\Hom(S,\mathcal X)\oplus\Hom(S,\mathcal X^\vee)$ realises $\omega|_{G(\Ep_v)}$ on functions of $y\in S^n$ tensored with a
model of the Weil representation $\omega_0$ of the pair on $\Hom(S,L_0)$.
We use only the shape of this model: for each $g\in G(\Ep_v)$, $\omega(g)(\phi\otimes\phi_0)=\epsilon(g)\,\phi(g^{-1}\,\cdot\,)\otimes\omega_0(g)\phi_0$ with
$|\epsilon(g)|=1$ ($G(\Ep_v)$ preserves the decomposition $\Hom(S,\mathcal X\oplus\mathcal X^\vee)\perp\Hom(S,L_0)$ and the polarisation of the first
summand, so $\omega|_{G(\Ep_v)}$ is the tensor product of the two Weil representations up to a unitary scalar: $\omega(g)$ and
$\phi\otimes\phi_0\mapsto\phi(g^{-1}\cdot)\otimes\omega_0(g)\phi_0$, $\omega_0(g)$ a unitary operator by which $g$ acts in the Weil representation of the second summand,
both intertwine the Heisenberg operator of $x$ with that of $gx$, so they differ by a scalar $\epsilon(g)$ (Part~III, \xlab{p3:gf:thm:svn}, for the single place $v$), of absolute value one as both are unitary), and that the vacuum is
$\mathbf 1_\Lambda\otimes\mathrm{vac}_0$ with $\Lambda\subset S^n$ a $K_v$-stable lattice (Part~III's self-dual lattice $\alpha\Hom(L,L_T)_v$ is the direct sum of
$\Hom(L,\alpha\mathcal X)$, $\Hom(L,\alpha\mathcal X^\vee)$ and $\Hom(L,\alpha L_0)$, so in a polarisation adapted to it the vacuum is the characteristic function of its part in the
variable, \S\xlab{p3:subsec:weilrep}, ``Models''~(iii); $\Lambda$ is the part in $S^n$, stable under $K_v$ as $K_v$ stabilises $L$ and commutes with $\alpha_v$, and
$\mathrm{vac}_0$ the vacuum of the second factor). As the vacuum is fixed by $K_v$ (Part~III, proof of
\xlab{p3:lem:weilformulas}(W3); the factor $b(\det k)^{-1}$ there is $1$, $b$ having trivial tame part), $\epsilon(k)\,\omega_0(k)\mathrm{vac}_0=\mathrm{vac}_0$ for $k\in K_v$
(apply $\omega(k)$ to $\mathbf 1_\Lambda\otimes\mathrm{vac}_0$ and use $k\Lambda=\Lambda$). Taking on the second factor a Schr\"odinger model
adapted to its self-dual lattice, the whole model is a Schr\"odinger model; it is related to any other model by the standard intertwining
operators (Part~III, \S\xlab{p3:subsec:weilrep}, ``Models''), which are unitary, $G(\Ep_v)$-equivariant, carry Heisenberg translates to Heisenberg
translates and the vacuum to a multiple of the vacuum. So Part~III's finite data at $v$ (the span of the Heisenberg translates of the vacuum)
are the Schwartz--Bruhat functions in this model (loc.\ cit., ``Heisenberg operators and finite data''), and sharpness, a condition on matrix
coefficients, does not depend on the model.
\emph{The datum.} Let $y_0\in L^n$ be the standard basis, $\mathcal C=y_0+\varpi_v^\beta L^n$, and $\varphi_v=\mathbf 1_{\mathcal C}\otimes\mathrm{vac}_0$. Every $y\in\mathcal C$ is an $\cO_{E,v}$-basis of $L$ ($y=y_0(1+\varpi_v^\beta m)$
with $m$ integral). For $g\in G(\Ep_v)$,
\[
\langle\varphi_v,\omega(g)\varphi_v\rangle=\epsilon(g)\,\vol\bigl(\mathcal C\cap g\,\mathcal C\bigr)\,\langle\mathrm{vac}_0,\omega_0(g)\mathrm{vac}_0\rangle .
\]
If $\mathcal C\cap g\mathcal C\ne\emptyset$, take $y\in\mathcal C$ with $g^{-1}y\in\mathcal C\subset L^n$: as $y$ is a basis of $L$, $g^{-1}L\subseteq L$, and since $g$ preserves volumes, $g^{-1}L=L$,
$g\in K_v$. Then $g^{-1}(y-y_0)\in\varpi_v^\beta L^n$, so $g^{-1}y_0\equiv g^{-1}y\equiv y_0\bmod\varpi_v^\beta L^n$, i.e.\ $g^{-1}\equiv1$ on $L/\varpi_v^\beta L$, and $g\in K_v(\varpi_v^\beta)$.
Conversely, for $g\in K_v(\varpi_v^\beta)$, $g\mathcal C=\mathcal C$ and $\epsilon(g)\,\omega_0(g)\mathrm{vac}_0=\mathrm{vac}_0$, so the coefficient is $\vol(\mathcal C)\langle\mathrm{vac}_0,\mathrm{vac}_0\rangle=\langle\varphi_v,\varphi_v\rangle\neq0$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Sharp data for an arbitrary open level]\label{p8:m6:lem:sharp}
Let $H\subseteq G_f$ be an open subgroup. There are a finite set $S_0$ of finite places of $\Ep$, open subgroups $J_v\subseteq K_{0,v}$ $(v\in S_0)$ and a datum
$\varphi_{S_0}=\bigotimes_{v\in S_0}\varphi_v$ sharp for $J_{S_0}=\prod_{v\in S_0}J_v$, such that $J=J_{S_0}\times\prod_{v\notin S_0}K_{0,v}\subseteq H$ and $S_0$ contains no place $v$ with
$K_{0,v}\subseteq H$ \textup{(}$K_{0,v}$ embedded with components $1$ away from $v$\textup{)}. Moreover $\omega_f(k,1)\varphi_f=\varphi_f$ for $k\in J$, where
$\varphi_f=\varphi_{S_0}\otimes\bigotimes_{v\notin S_0}\phi^0_v$.
\end{lemma}
\begin{proof}
$H\cap K_0$ is open in $K_0$, so it contains $K(N)=\{k\in K_0:k\equiv1\bmod N\}$ for some integer $N\ge1$; $K(N)=\prod_vK_{0,v}(N)$ with $K_{0,v}(N)=K_{0,v}$ for $v\nmid N$. Let $S_0$ be
the set of $v\mid N$ with $K_{0,v}\not\subseteq H$. For $v\mid N$, $v\notin S_0$, $K_{0,v}\subseteq H$; as these finitely many subgroups and $K(N)$ commute componentwise and lie in the
group $H$, $J':=\prod_{v\in S_0}K_{0,v}(N)\times\prod_{v\notin S_0}K_{0,v}\subseteq H$. For $v\in S_0$ let $\beta_v=\max(1,\ord_v(N))$ and $J_v=\{k\in K_{0,v}:k\equiv1\bmod\varpi_v^{\beta_v}\}\subseteq
K_{0,v}(N)$; so $J\subseteq J'\subseteq H$. If $v\in S_0$ is split, $v=w\bar w$, the characteristic function of $x_0+\varpi_w^{\beta_v}M_{n'\times n}(\cO_w)$ in the model (Sp) is sharp for $J_v$
(Part~VI, the variant after \xlab{p6:ch:lem:masses}; its hypothesis that $\alpha_w$ be trivial on $1+\varpi_w\cO_w$ holds as $\alpha_w$ is unramified); it is a Schwartz--Bruhat
function in Part~III's split model, hence a finite datum. If $v\in S_0$ is inert, \cref{p8:m6:lem:inertsharp} gives $\varphi_v$. A product of sharp data is sharp
(\xlab{p6:ch:def:sharp}). Finally, for $k\in J_{S_0}$, $\langle\varphi_{S_0},\omega(k)\varphi_{S_0}\rangle=\langle\varphi_{S_0},\varphi_{S_0}\rangle$ with $\omega$ unitary forces $\omega(k)\varphi_{S_0}=\varphi_{S_0}$
(equality in the Cauchy--Schwarz inequality), and at $v\notin S_0$ the vacuum is fixed by $K_{0,v}$ (Part~III, proof of \xlab{p3:lem:weilformulas}(W3); the characters are
unramified).
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace Theta lift with Hecke polynomials]\label{p8:m6:thm:lift}
Let $s>n\ge1$, $n'=n+s$, $b$ a character of $\mvU$ of weight $c$, $\lambda$ a weight of rank $n$ with $c_\tau\le\lambda_{\tau,n}$ for all $\tau$, $\lambda'=\lambda'(\lambda,c,s)$, and $y\ne0$ an
algebraic form of weight $\lambda$ on $I_n$ of some open level. There is an algebraic form $F$ of weight $\lambda'$ on $I_{n'}$ of some open level such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F\neq0$;
\item $F$ is spherical at every place $v$ of $\Ep$ at which $y$ is spherical;
\item if $v=w\bar w$ is split, $y$ is spherical at $v$ and $T_{w,i}y=\lambda_iy$ $(0\le i\le n)$, then $F$ is an eigenvector of the $T_{w,i}$ $(0\le i\le n')$, and with
$z_w=\mvth{b}{s}{s}(\varpi_w)$ and $\theta_l(w)=\mvth{b}{n'}{s-l}(\varpi_w)$ \textup{(}\cref{p8:m6:def:theta}\textup{)}
\[
z_w^{\,n'}\,P_{F,w}(X/z_w)=P_{y,w}(X)\prod_{l=0}^{s-1}\bigl(X-\theta_l(w)\bigr).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Construction.} Let $H$ be the stabiliser of $y$ in $G_f$, open by hypothesis, and take $S_0$, $J$, $\varphi_f$ as in \cref{p8:m6:lem:sharp}; put $\phi=P\phi^0_\infty\otimes\varphi_f$, a datum
(Part~III, \S\xlab{p3:subsec:weilrep}). $J$ fixes $\varphi_f$ and $y\in M_\lambda(X,J\cap K_0)$ ($J\subseteq H\cap K_0$). By Part~III, \xlab{p3:lem:definitelift} (with $a=1$, $b$, $K=J$),
$\mathrm{lift}_\phi(y^\natural)=\frac{\beta}{[K_0:J]}(F)^\natural$ with $F=y'$ the class sum of that lemma, an algebraic form of weight $\lambda'$ on $I_{n'}$ fixed by every open $K'\subseteq G'_f$
fixing $\varphi_f$ (\xlab{p3:lem:definitelift}, last paragraph), and $\beta=1/\dim W_\lambda\ne0$.

(a) Let $\mathcal A$ be the space of forms of type $e_{\lambda+\rho}$ on $X$ invariant under $J$; it is finite-dimensional (it corresponds to $M_\lambda(X,J)$ under $\natural$, and the class set is finite).
Part~VI's \xlab{p6:ch:thm:rallis} applies to $\phi$ with $\varphi_\infty=\Phi_\infty$, except that its archimedean datum is assumed to be ``as in \xlab{p6:ch:lem:arch}''. That
lemma enters its proof only through the identity $\int_{G_\infty}k\langle F',R(g)F\rangle=A_\infty\langle F',F\rangle$ with $A_\infty\ne0$ (in (i), and through $A\ne0$ in (ii), (iii)), which
\cref{p8:m6:lem:arch} supplies for our pair without the gap condition. The other hypotheses hold: $n'>2n$; $X=I_n$ is anisotropic; $\varphi_{S_0}$ is sharp; the vacuum is used
outside $S_0$ and the splitting characters are unramified there; $\mathcal A$ is finite-dimensional. By (ii) of that theorem the bare lift is injective on $\mathcal A$, hence so is
$\mathrm{lift}_\phi$ (a non-zero multiple). As $\natural$ is injective and $y\ne0$, $y^\natural\in\mathcal A$ is non-zero, so $F^\natural\neq0$ and $F\ne0$.

(b) Let $y$ be spherical at $v$, i.e.\ $K_{0,v}\subseteq H$. By \cref{p8:m6:lem:sharp}, $v\notin S_0$, so the datum is the vacuum at $v$, and $\omega(1,k')\phi=\phi$ for $k'\in K'_{0,v}$ (the vacuum
is fixed by the integral points, and the character on $\det$ of $G'$ is trivial; proof of \xlab{p3:lem:weilformulas}(W3)). Hence $F$ is fixed by $K'_{0,v}$.

(c) Here $v\notin S_0$ by (b). The setting of Part~VI, \xlab{p6:sl:lem:killed} holds at $v$ (lattices unimodular, tame parts of $1$ and $b$ trivial), and $\phi$ is the vacuum at $v$. By
\xlab{p6:gf:sh:prop:transfer}(a) with $k=s$, applied to the right $K_{0,v}$-invariant $y^\natural$,
\[
H'_w(Y)\,\mathrm{lift}_\phi(y^\natural)=(\alpha_wY;q)_s\;\mathrm{lift}_\phi\bigl(H_w(q^s\alpha_w\beta_w^{-1}Y)\,y^\natural\bigr)\qquad(Y\in\C),
\]
with $q=q_w$, $H_w(Y)=\sum_i(-Y)^iq^{\binom i2}T_{w,i}$, $(Y;q)_s=\prod_{l<s}(1-q^lY)$, $\alpha_w=\upsilon(\varpi_w)^{-n}q^{n/2}$ and $\beta_w=b(u_w)\upsilon(\varpi_w)^{-n'}q^{n'/2}$ ($\mathrm{Fr}_n(1,w)$,
$\mathrm{Fr}_{n'}(b,w)$ of \xlab{p6:sl:def:testvalue}; $u_w=\varpi_w/\bar\varpi_w$ as in \cref{p8:m6:lem:theta}(b)). As $\natural$ commutes with the Hecke operators (\xlab{p3:lem:defalg}) and
$H_w(Y)y=H_{y,w}(Y)y$ with $H_{y,w}(Y)=\sum_i(-Y)^iq^{\binom i2}\lambda_i=Y^nP_{y,w}(1/Y)$, the definitelift identity and the injectivity of $\natural$ give
$H'_w(Y)F=(\alpha_wY;q)_s\,H_{y,w}(q^s\alpha_w\beta_w^{-1}Y)\,F$ for all $Y$. Both sides are polynomials in $Y$; comparing coefficients, $F$ is an eigenvector of every $T_{w,i}$ with eigenvalues
$\lambda'_i$ such that $H_{F,w}(Y):=\sum_i(-Y)^iq^{\binom i2}\lambda'_i=(\alpha_wY;q)_s\,H_{y,w}(rY)$, $r=q^s\alpha_w/\beta_w$. With $P_{F,w}(X)=X^{n'}H_{F,w}(1/X)$ and $P_{y,w}(X)=X^nH_{y,w}(1/X)$:
\[
P_{F,w}(X)=\prod_{l<s}(X-q^l\alpha_w)\cdot X^nH_{y,w}(r/X)=\prod_{l<s}(X-q^l\alpha_w)\cdot r^nP_{y,w}(X/r).
\]
Put $z=r^{-1}$. Then $z^{n'}P_{F,w}(X/z)=z^{s}\prod_{l<s}(X/z-q^l\alpha_w)\cdot P_{y,w}(X)=P_{y,w}(X)\prod_{l<s}(X-zq^l\alpha_w)$. Finally, by \cref{p8:m6:lem:theta}(b),
$\mvth{b}{s}{s}(\varpi_w)=b(u_w)\upsilon(\varpi_w)^{-s}q^{-s/2}=\beta_w/(q^s\alpha_w)=z$, and $zq^l\alpha_w=q^{l-s}\beta_w=b(u_w)\upsilon(\varpi_w)^{-n'}q^{n'/2-(s-l)}=\mvth{b}{n'}{s-l}(\varpi_w)$.
\end{proof}

\subsection{Twisting by a crystalline character}\label{p8:m6:sec:twist}
\cref{p8:sd4:sec}'s twist lemma (\cref{p8:sd4:lem:twistlocal}) uses an invertible period; for the characters of this module we only know crystallinity (\cref{p8:m6:lem:AV1}), and use
products of periods instead. Conventions as in \S\ref{p8:sd4:sec:local}: $w\mid\ell$, $B$ above $w$, $(e,j)$ a local datum, $\mathcal R=\Bmax\otimes_{\Ql}\Qlbar$, and for a
$\Qlbar$-space $V$ with a $\Qlbar$-linear action $\rho$ of $D_B$, $M(V)=\Bmax\otimes_{\Ql}V$, an $\mathcal R$-module, with the operators $t_g$, $\Fr_{s,m}$ of \cref{p8:ld:def:local}.

\begin{lemma}[\GeometryTag{HOD}\enspace Twist by a crystalline character]\label{p8:m6:lem:twist}
Let $\chi\colon D_B\to\Qlbar^\times$ be a homomorphism such that the one-dimensional $V_\chi=\Qlbar$ \textup{(}action $\chi$\textup{)} is crystalline at $(B,e,j)$, $V$ as above, and $V'$ the
space $V$ with the action $\rho'(g)=\chi(g)\rho(g)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $V$ is crystalline \textup{(}resp.\ potentially crystalline\textup{)}, so is $V'$.
\item Let $(s,m)$ be a Weil pair and $c\in\Qlbar$ such that $X-c$ kills $(s,m)$ on $V_\chi$. If $V$ is potentially crystalline and $Q(cX)$ kills $(s,m)$ on $V$, then $Q$ kills $(s,m)$ on $V'$.
\item Let $\gamma=g_0|_{\Qlbar}$, $g_0\in G_{\Ql}$, and $u_0\in\Z$ with $\mvH_{u_0}(V_\chi,\gamma)\neq0$. Then $\dim\mvH_u(V',\gamma)=\dim\mvH_{u-u_0}(V,\gamma)$ for every $u\in\Z$.
\end{enumerate}
\end{lemma}
\begin{proof}
$M(V_\chi)=\mathcal R$ and $M(V')=M(V)$ as $\mathcal R$-modules. For $Z\in\mathcal R$, $Y\in M(V)$ and $g\in D_B$, $t'_g(ZY)=t^\chi_g(Z)\,t_g(Y)$, and for a Weil pair
$\Fr'_{s,m}(ZY)=\Fr^\chi_{s,m}(Z)\Fr_{s,m}(Y)$: both sides are biadditive, and on $Z=b\otimes a$, $Y=b'\otimes x$ both are $h(b)h(b')\otimes\chi(g)a\rho(g)x$ with $h=j(g)$, resp.\
$h=\varphi^m\circ j(s)$ and $g=s$, a ring endomorphism of $\Bmax$. Hence $ZY\in M(V')^{H}$ if $Z\in\mathcal R^H$, $Y\in M(V)^H$ ($H\subseteq D_B$ a subgroup).

(i) As $V_\chi$ is crystalline, $1\otimes1=\sum_ab_aZ_a$ with $b_a\in\Bmax$, $Z_a\in\mathcal R^{D_B}$. Let $(Y_k)$ be $D_B$-fixed (resp.\ in $\Dpcris(V)$) and span $M(V)$; every $X\in M(V')$ is
$\sum_k\beta_kY_k$ and $X=(1\otimes1)X=\sum_{a,k}b_a\beta_kZ_aY_k$, a $\Bmax$-combination of $D_B$-fixed (resp.\ potentially fixed) vectors of $M(V')$.

(ii) Let $\beta^\chi$, $\beta$, $\beta'$ be the linear Frobenius maps of $V_\chi$, $V$, $V'$ for $(s,m)$ ($V_\chi$, $V$ and, by (i), $V'$ are potentially crystalline; \cref{p8:ld:prop:localdata}(b)).
By hypothesis $\beta^\chi=1\otimes c$. For $Z\in\Dpcris(V_\chi)$ let $\mu_Z\colon M(V)\to M(V')$, $Y\mapsto ZY$; it is $\Bmax$-linear, commutes with the operators $1\otimes a$ ($\mathcal R$ is commutative) and
maps $\Dpcris(V)$ into $\Dpcris(V')$. For $Y\in\Dpcris(V)$, $\beta'(ZY)=\Fr'_{s,m}(ZY)=\Fr^\chi_{s,m}(Z)\Fr_{s,m}(Y)=\beta^\chi(Z)\beta(Y)=(1\otimes c)Z\beta(Y)$. So the $\Bmax$-linear maps $\beta'\mu_Z$ and
$(1\otimes c)\mu_Z\beta$ agree on the spanning set $\Dpcris(V)$, hence are equal. Since $\beta'$ commutes with $1\otimes c$ (\cref{p8:ld:lem:func}\ref{p8:ld:F2}), induction gives
$\beta'^k\mu_Z=(1\otimes c)^k\mu_Z\beta^k$, and so $Q(\beta')\mu_Z=\mu_Z\circ\bigl(Q(cX)\text{ evaluated at }\beta\bigr)=0$. As in (i), $X=\sum_a\mu_{Z_a}(b_aX)$ for every $X\in M(V')$; so
$Q(\beta')=0$.

(iii) Let $f_0\ne0$ in $\mvH_{u_0}(V_\chi,\gamma)$ and $\kappa=f_0(1)$; $f_0(a)=\gamma(a)\kappa$, so $\kappa\ne0$, and the defining condition at $x=1$ reads $\gamma(\chi(g))\kappa=\cyc(g)^{-u_0}j(g)(\kappa)$
for $g$ near $1$, i.e.\ $j(g)(\kappa)=\cyc(g)^{u_0}\gamma(\chi(g))\kappa$. This is the hypothesis of \cref{p8:sd4:lem:twistlocal}(iii) with $\nu=\chi$, $k=u_0$, whose proof uses only this
property of $\kappa$; it gives the claim.
\end{proof}

\subsection{The representation of one lift}\label{p8:m6:sec:onelift}
From now on $y$ is an eigenform of weight $\lambda$ on
$I_n$ with system $P$ (\cref{p8:or:def:eig}), over $E$ or over any field of the class $\mathfrak F$ of \cref{p8:iw:def:step}, read in place of $E$ (\cref{p8:sec:interface},
\S\ref{p8:subsec:data}, sentence on other fields); a Hecke eigenform with its system $P_y$ is one (\cref{p8:or:sec}, remark after \cref{p8:or:def:eig}).
Put $t=n+1$ and $N=n+t=2n+1$. For a character $\mu$ of $\mvU$ of weight $c$ with
$c_\tau\le\lambda_{\tau,n}$ for all $\tau$, put
\[
\nu_\mu=\mvth{\mu}{t}{t},\qquad \theta_{\mu,l}=\mvth{\mu}{N}{t-l}\ (0\le l<t),\qquad R_\mu(w)=\prod_{l=0}^{t-1}\bigl(X-\theta_{\mu,l}(\varpi_w)\bigr),
\]
algebraic Hecke characters unramified everywhere (\cref{p8:m6:lem:theta}), and let $\psi_{\mu,l}=(\theta_{\mu,l})_\iota$ and $(\nu_\mu)_\iota$ be their avatars. 
$PR_\mu$ is the family
$(P_wR_\mu(w))_w$. By \cref{p8:m6:lem:theta}(a) the types are
\begin{equation}\label{p8:m6:eq:types}
m^{\nu_\mu}_\tau=c_\tau,\quad m^{\nu_\mu}_{\bar\tau}=t-c_\tau,\qquad m^{\theta_{\mu,l}}_\tau=c_\tau-n-l,\quad m^{\theta_{\mu,l}}_{\bar\tau}=t-l-c_\tau\qquad(\tau\in\Phi).
\end{equation}

\begin{lemma}[\GeometryTag{HOD}\enspace Jumps]\label{p8:m6:lem:jumps}
Let $\lambda'=\lambda'(\lambda,c,t)$ \textup{(}rank $N$\textup{)}. For every embedding $\sigma$, $\{u-m^{\nu_\mu}_\sigma:u\in J_\sigma(\lambda')\}=J_\sigma(\lambda)+\{-m^{\theta_{\mu,l}}_\sigma:0\le l<t\}$ as multisets.
\end{lemma}
\begin{proof}
For $\sigma=\tau\in\Phi$: $J_\tau(\lambda')=\{i-1-\lambda_{\tau,i}+c_\tau:1\le i\le n\}+\{i-1:n<i\le N\}$; subtracting $c_\tau$ gives $J_\tau(\lambda)+\{n-c_\tau+l:0\le l<t\}$, and $n-c_\tau+l=-m^{\theta_{\mu,l}}_\tau$.
For $\sigma=\bar\tau$: $J_{\bar\tau}(\lambda')=\{\lambda_{\tau,i}-c_\tau+N-i:i\le n\}+\{N-i:n<i\le N\}$; subtracting $t-c_\tau$ gives $\{\lambda_{\tau,i}+n-i\}+\{c_\tau-t+l:0\le l<t\}=J_{\bar\tau}(\lambda)+\{-m^{\theta_{\mu,l}}_{\bar\tau}\}$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace The twisted odd-rank representation]\label{p8:m6:prop:rhomu}
There is $\rho_\mu\colon G_E\to\GL_N(\Qlbar)$ attached to $PR_\mu$ such that for every place $v$ of $\Ep$ at which $y$ is spherical, every $w\mid v$ and
every place $B$ of $\Qbar$ above $w$:
\textup{(a)} if $w\nmid\ell$, $\rho_\mu(I_B)=1$; for every local datum $(e,j)$ at $B$, $\rho_\mu$ is crystalline at $(B,e,j)$;
\textup{(b)} for every local datum $(e,j)$ at $B$ and $g_0\in G_{\Ql}$, the jumps of $\rho_\mu$ at $(B,e,j)$ and $g_0$, with multiplicity, are $J_\sigma(\lambda)+\{-m^{\theta_{\mu,l}}_\sigma:l<t\}$,
$\sigma=\sigma_{e,g_0}$;
\textup{(c)} if $v$ is split and $y$ is an eigenvector of the $T_{w,i}$, then $\iota(P_{y,w}R_\mu(w))$ kills every geometric Frobenius $s$ at $B$ \textup{(}in the sense of
\cref{p8:thm:main}(ii)(c)\textup{)}.
\end{proposition}
\begin{proof}
\emph{The lift.} $y\neq0$. Apply \cref{p8:m6:thm:lift}
with $s=t>n$, $b=\mu$: $F$ of weight $\lambda'$ on $I_N$, non-zero, spherical wherever $y$ is, and an eigenvector of the $T_{w,i}$ at every split $w$ where $y$ is
spherical and an eigenvector. Let $P_F$ be the family with $P_{F,w}$ the Hecke polynomial of $F$ at such $w$ and $X^N$ elsewhere.
Put $z_w=\nu_\mu(\varpi_w)$; at every such $w$, $z_w^NP_{F,w}(X/z_w)=P_{y,w}R_\mu(w)$ (\cref{p8:m6:thm:lift}(c)).
For all but finitely many
$w$ of prime norm, $w$ is split and $y$ has the Hecke polynomial $P_w$ at $w$; there $F$ is spherical with Hecke polynomial $P_{F,w}$, and
$z_w^NP_{F,w}(X/z_w)=P_wR_\mu(w)$ (\cref{p8:m6:thm:lift}(c)). So $F$ is an eigenform with system $P_F$ (\cref{p8:or:def:eig}).
\emph{The odd-rank representation.} $N$ is odd. By \cref{p8:or:thm:odd} (for eigenforms with a system; the field is
in $\mathfrak F$), (i) gives $\sigma$ attached to $P_F$, and (ii) applies to $\sigma$ at every $v$ where $F$ is spherical, in particular
wherever $y$ is. Put $\nu=(\nu_\mu)_\iota$, continuous with $|\nu|=1$ (\cref{p8:m6:lem:avoff}), and $\rho_\mu(g)=\nu(g)\sigma(g)$.
\emph{Attached.} (At1) is clear. (At2): a $G_E$-stable subspace for $\rho_\mu$ is one for $\sigma$, so $\rho_\mu$ is semisimple with $\sigma$ (\cref{p8:lem:nondeg}). (At3): let $\eta>0$. The set
$\mathcal X$ of data $d=(w,B,\varphi)$ at which the coefficients of $\det(X-\sigma(\varphi))-\iota P_{F,w}$ have absolute value $\le\eta$ and $y$ has the Hecke polynomial $P_w$ at $w$,
lies in $\Fm$ (\cref{p8:or:def:eig}, \cref{p8:lem:filter}(a),(c)). For $d\in\mathcal X$, $\nu(\varphi)=\iota z_w$ (\cref{p8:m6:lem:avoff}), $P_{F,w}$ is monic of degree $N$ ($\lambda'_0=1$), and
\[
\det(X-\nu(\varphi)\sigma(\varphi))-\iota(P_wR_\mu(w))=\nu(\varphi)^N\bigl[\det(X'-\sigma(\varphi))-\iota P_{F,w}(X')\bigr]_{X'=X/\nu(\varphi)};
\]
the coefficient of $X^k$ is $\nu(\varphi)^{N-k}$ times that of $X'^k$ in the bracket, of absolute value $\le\eta$.
\emph{Local clauses.} Let $y$ be spherical at $v$, $w\mid v$, $B\mid w$. If $w\nmid\ell$: $\sigma(I_B)=1$ and $\nu(I_B)=1$, $\nu(s)=\iota z_w$ for geometric Frobenius $s$ (\cref{p8:m6:lem:avoff}); so
$\rho_\mu(I_B)=1$, and if $\iota P_{F,w}(\sigma(s))=0$ then $\iota(P_{y,w}R_\mu(w))(\rho_\mu(s))=\iota z_w^N\,\iota P_{F,w}(\sigma(s))=0$. If $w\mid\ell$, let $(e,j)$ be a local datum. By \cref{p8:m6:lem:AV1} and (AV-2) (\cref{p8:av:cor:AV2}) for $\nu_\mu$
(unramified at $w$), $V_\nu$ is crystalline, has the single jump $-m^{\nu_\mu}_{\sigma_{e,g_0}}$ at $\gamma=g_0|_{\Qlbar}$, and $X-\iota z_w$ kills the Weil pairs $(s,k)$ of geometric Frobenius
elements $s$. \Cref{p8:m6:lem:twist} with $\chi=\nu|_{D_B}$: (i) and the crystallinity of $\sigma$ give (a); (iii) with $u_0=-m^{\nu_\mu}_{\sigma}$ and the jumps $J_\sigma(\lambda')$ of $\sigma$ give, by
\cref{p8:m6:lem:jumps}, (b); for (c), $Q=\iota(P_{y,w}R_\mu(w))$ has $Q(\iota z_wX)=\iota z_w^N\,\iota P_{F,w}(X)$, which kills $(s,k)$ on $\sigma$ (a scalar multiple of a killing polynomial kills), so
(ii) gives (c).
\end{proof}

\subsection{Cancellation of the characters}\label{p8:m6:sec:cancel}
\begin{lemma}[\AnalysisTag{REP}\enspace Cancelling characters]\label{p8:m6:lem:cancel}
Let $\Gamma$ be a group, $k$ an algebraically closed field of characteristic $0$, $\rho_0,\rho_1\colon\Gamma\to\GL_N(k)$ semisimple, and $\psi_{i,l}\colon\Gamma\to k^\times$ $(i=0,1$, $1\le l\le t)$
homomorphisms with $\psi_{0,l}\neq\psi_{1,l'}$ for all $l,l'$. Suppose $\tr\rho_0-\sum_l\psi_{0,l}=\tr\rho_1-\sum_l\psi_{1,l}=:T$. Then $k^N=V_0\oplus L_1\oplus\dots\oplus L_t$ with $\rho_0$-stable $V_0$ and
lines $L_l$ on which $\Gamma$ acts by $\psi_{0,l}$. The action $r$ of $\Gamma$ on $V_0$ is semisimple, of dimension $N-t$, with $\tr r=T$.
\end{lemma}
\begin{proof}
Write $\rho_i\cong\bigoplus_\pi\pi^{m_i(\pi)}$ over the isomorphism classes $\pi$ of irreducible finite-dimensional representations, and for a character $\psi$ let $a_i(\psi)=\#\{l:\psi_{i,l}=\psi\}$. The
characters of pairwise non-isomorphic irreducible representations are linearly independent as functions on $\Gamma$ \cite[Lemma~4.1.18, p.~187]{GoodmanWallach2009}, applied to the
group algebra $k[\Gamma]$ (stated there over $\C$; it applies over $k=\Qlbar$ through the field isomorphism $\iota$, as in \cref{p8:sd6:sec}, proof of \cref{p8:sd6:prop:join}; for a general $k$ the
same proof applies). Comparing the coefficients of $\tr\psi=\psi$ in $\sum_\pi m_0(\pi)\tr\pi-\sum_\psi a_0(\psi)\psi=\sum_\pi m_1(\pi)\tr\pi-\sum_\psi a_1(\psi)\psi$ gives
$m_0(\psi)-a_0(\psi)=m_1(\psi)-a_1(\psi)$. If $a_0(\psi)>0$, then $a_1(\psi)=0$ by hypothesis, so $m_0(\psi)=m_1(\psi)+a_0(\psi)\ge a_0(\psi)$. The $\psi$-isotypic part $W_\psi$ of $k^N$ under
$\rho_0$ has dimension $m_0(\psi)$ and $\Gamma$ acts on it by the scalar $\psi$; choose in it $a_0(\psi)$ linearly independent lines and a complement. Let $V_0$ be the sum of these complements and of
the isotypic parts of all other $\pi$; it is $\rho_0$-stable, a sum of isotypic parts and subspaces of them, hence semisimple, and $\tr r=\tr\rho_0-\sum_l\psi_{0,l}=T$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Dividing by a monic integral polynomial]\label{p8:m6:lem:gauss}
Let $D\in\Qlbar[X]$, $M\in\Zlbar[X]$ monic, and $\eta\ge0$. If every coefficient of $DM$ has absolute value $\le\eta$, so does every coefficient of $D$.
\end{lemma}
\begin{proof}
Let $D=\sum_{i\le d}D_iX^i$, $M=\sum_{j\le m}M_jX^j$, $M_m=1$. The coefficient of $X^{d+m-k}$ in $DM$ is $D_{d-k}+\sum_{1\le i\le k}D_{d-k+i}M_{m-i}$. By induction on $k$, using $|M_j|\le1$ and the
ultrametric inequality, $|D_{d-k}|\le\max(\eta,\max_i|D_{d-k+i}|)\le\eta$.
\end{proof}

\begin{theorem}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace All ranks]\label{p8:m6:thm:all}
\Cref{p8:thm:main} holds for every $n\ge1$, in the following stronger form: for every weight $\lambda$ of rank $n$ and every eigenform $y$ of weight $\lambda$ on $I_n$ with system $P$
(\cref{p8:or:def:eig}), over $E$ and over every field of $\mathfrak F$: \textup{(i)} some $r\colon G_E\to\GL_n(\Qlbar)$ is attached to $P$; \textup{(ii)} every $r$ attached to $P$ satisfies
\textup{(a)--(c)} of \cref{p8:thm:main}(ii) at every place $v$ of $\Ep$ at which $y$ is spherical.
For a Hecke eigenform $y$, with $P=P_y$ (\cref{p8:or:sec}, remark after
\cref{p8:or:def:eig}), this is \cref{p8:thm:main}.
\end{theorem}
\begin{proof}
\emph{Two lifts.} Let $e(v)=\lambda_{\Phi_v,n}$ and $\mu_0,\mu_1$ of weights $c_0,c_1\le e$ as in \cref{p8:m6:prop:pair}; $\rho_i=\rho_{\mu_i}$ as in \cref{p8:m6:prop:rhomu}, $\psi_{i,l}=\psi_{\mu_i,l}$,
$R_i=R_{\mu_i}$. \emph{The characters differ.} For every Frobenius datum $d=(w,B,\varphi)$, $w$ is split and $w\nmid\ell$, so $\psi_{i,l}(\varphi)=\iota\theta_{\mu_i,l}(\varpi_w)$
(\cref{p8:m6:lem:avoff}), and $\theta_{\mu_0,l}(\varpi_w)\neq\theta_{\mu_1,l'}(\varpi_w)$ by \cref{p8:m6:prop:pair}(b) ($k=N$, $j=t-l$, $j'=t-l'$); data exist (\cref{p8:lem:cheb}), so
$\psi_{0,l}\neq\psi_{1,l'}$.
\emph{The same limit.} Let $g\in G_E$, and $\mathcal Y\in\Fm$ the set of data
at which $y$ has the Hecke polynomial $P_w$, monic of degree $n$ (\cref{p8:or:def:eig}, \cref{p8:lem:filter}(c)). For
$d\in\mathcal Y$, $c_{N-1}(P_wR_i(w))=c_{n-1}(P_w)+c_{t-1}(R_i(w))$ (both factors monic), and $-\iota c_{t-1}(R_i(w))=\sum_l\psi_{i,l}(\varphi)$. Along $\Fm_g$:
$-\iota c_{N-1}(P_wR_i(w))\to\tr\rho_i(g)$ (\cref{p8:lem:L}(d)) and $\sum_l\psi_{i,l}(\varphi)\to\sum_l\psi_{i,l}(g)$ (\cref{p8:lem:L}(b)). By \cref{p8:lem:L}(a) (sums, and equality on a member
of $\Fm_g$, \cref{p8:lem:filter}(b)),
\begin{equation}\label{p8:m6:eq:limit}
-\iota c_{n-1}(P_w)\longrightarrow\tr\rho_i(g)-\sum_l\psi_{i,l}(g)\quad\text{along }\Fm_g\qquad(i=0,1),
\end{equation}
and by uniqueness of limits $T(g):=\tr\rho_0(g)-\sum_l\psi_{0,l}(g)=\tr\rho_1(g)-\sum_l\psi_{1,l}(g)$.

(i) $\rho_0,\rho_1$ are semisimple (\cref{p8:lem:nondeg}). \Cref{p8:m6:lem:cancel} gives $\Qlbar^N=V_0\oplus L_1\oplus\dots\oplus L_t$ for $\rho_0$; in a basis adapted to it, $\rho_0$ is conjugate to the
block-diagonal $\mathrm{diag}(r(g),\psi_{0,1}(g),\dots,\psi_{0,t}(g))$ with $r$ of size $n=N-t$, semisimple, $\tr r=T$. $r$ is continuous (its entries are entries of a fixed conjugate of $\rho_0$), so (At1); (At2)
by \cref{p8:lem:nondeg}. (At3): let $\eta>0$ and $\mathcal X\in\Fm$ the set of $d\in\mathcal Y$ 
at which the coefficients of $\det(X-\rho_0(\varphi))-\iota(P_wR_0(w))$ have absolute value $\le\eta$. For
$d\in\mathcal X$, $\det(X-\rho_0(\varphi))=\det(X-r(\varphi))\,M$ with $M=\prod_l(X-\psi_{0,l}(\varphi))=\iota R_0(w)$, monic with coefficients in $\Zlbar$ ($|\psi_{0,l}|=1$). So
$\bigl(\det(X-r(\varphi))-\iota P_w\bigr)M$ has coefficients of absolute value $\le\eta$, and so has $\det(X-r(\varphi))-\iota P_w$ (\cref{p8:m6:lem:gauss}).

(ii) Let $r$ be any representation attached to $P$. By \cref{p8:lem:L}(d), $-\iota c_{n-1}(P_w)\to\tr r(g)$ along $\Fm_g$; with \eqref{p8:m6:eq:limit}, $\tr r=T$. So $r\oplus\psi_{i,1}\oplus\dots\oplus\psi_{i,t}$
and $\rho_i$ are semisimple with the same trace, hence isomorphic (\cref{p8:lem:nondeg}), for $i=0,1$. Let $y$ be spherical at $v$, $w\mid v$, $B\mid w$.
(a) $r$ is isomorphic to a subrepresentation of $\rho_0$: if $w\nmid\ell$, $r(I_B)=1$ by \cref{p8:m6:prop:rhomu}(a); for a local datum, $r$ is crystalline by \cref{p8:sd6:lem:sq}(b)
(an isomorphism equivariant for all of $D_B$ carries $D_B$-fixed vectors of $\Bmax\otimes V$ to $D_B$-fixed vectors, so crystallinity passes
through it; \cref{p8:ld:lem:func}\ref{p8:ld:F2} transports ``kills'').
(b) For a local datum $(e,j)$, $g_0$, $\gamma=g_0|_{\Qlbar}$, $\sigma=\sigma_{e,g_0}$ and $u\in\Z$: $\mvH_u$ of a direct sum is the direct sum of the $\mvH_u$ of the summands (a semilinear map on
$V_1\oplus V_2$ satisfies the condition of \cref{p8:ld:def:local}(iii) iff its restrictions do: for $x=x_1+x_2$ intersect the two open subgroups), and $\mvH_u$ is invariant under
isomorphism (\ref{p8:ld:F4}). So $\dim\mvH_u(\rho_0)=\dim\mvH_u(r)+\sum_l\dim\mvH_u(\psi_{0,l})$. By \cref{p8:m6:prop:rhomu}(b) the left side is the multiplicity of $u$ in
$J_\sigma(\lambda)+\{-m^{\theta_{\mu_0,l}}_\sigma\}_l$, and by \cref{p8:m6:lem:AV1} $\dim\mvH_u(\psi_{0,l})$ is $1$ for $u=-m^{\theta_{\mu_0,l}}_\sigma$ and $0$ otherwise. Hence $\dim\mvH_u(r)$ is the multiplicity of $u$ in $J_\sigma(\lambda)$.
(c) Let $v$ be split and $y$ an eigenvector of the $T_{w,i}$, $s$ a geometric Frobenius at $B$. By \cref{p8:m6:prop:rhomu}(c), $\iota(P_{y,w}R_i(w))$ kills $s$ on $\rho_i$, hence on the subrepresentation
$r$ (\cref{p8:sd6:lem:sq}(b); for $w\nmid\ell$, block matrices), for $i=0,1$. $R_0(w)$ and $R_1(w)$ have no common root (\cref{p8:m6:prop:pair}(b)), so $\iota R_0(w)A+\iota R_1(w)B=1$ for some
$A,B\in\Qlbar[X]$, and $\iota P_{y,w}=\iota(P_{y,w}R_0(w))A+\iota(P_{y,w}R_1(w))B$. The polynomials killing $r(s)$, resp.\ a Weil pair $(s,k)$ for $r$ (evaluation at $\beta_{s,k}$ is a ring
homomorphism, $\beta_{s,k}$ commuting with the coefficients, \cref{p8:ld:lem:func}\ref{p8:ld:F2}), form an ideal; so $\iota P_{y,w}$ kills $s$.
\end{proof}

\subsection{Comparison with the statement to be proved and with the formal proof}\label{p8:m6:sec:match}
\emph{Against \cref{p8:thm:main}.} \Cref{p8:m6:thm:all} is \cref{p8:thm:main} with a weaker hypothesis on $y$ for every $n\ge1$: (i) is (i); (ii)(a)--(c) are proved for every $r$ attached to $P$, at every place $v$ of
$\Ep$ where $y$ is spherical, every $w\mid v$ and every $B\mid w$, with the same quantifiers over local data, $g_0\in G_{\Ql}$ and Weil pairs. The jumps in (b) are the multisets $J_\sigma(\lambda)$
of \cref{p8:thm:main}(ii)(b). No clause is weaker.

\emph{Comparison with the formal proof.} Its all-ranks theorem states, for a CM field $E$ with Weil data and any finite place $w$:
``\emph{for every eigenform $f$ of weight $\kappa$ on the standard definite unitary space of rank $n$, with Hecke polynomials $P$, some representation is attached to $P$. If $f$ is spherical
at $w$ (fixed by $K_w$), every representation attached to $P$ satisfies the local compatibility conditions at each place of $\Omega$ over $w$: it is unramified or crystalline there, has the jumps of
$\kappa$ in rank $n$, and, if $w$ is split, $\iota_\ell$ of the Hecke polynomial kills every geometric Frobenius}'' (with the same local clauses). Clause by clause: existence $=$ (i); the good-reduction clause $=$ (ii)(a); the jumps clause $=$
(ii)(b) (the jumps are $J_\sigma$; vacuous at $w\nmid\ell$); the killing clause $=$ (ii)(c). \emph{One difference in hypotheses, flagged:} the formal proof's eigenform
 asks only that almost all places of prime norm be split with a Hecke polynomial, while \S\ref{p8:subsec:data} asks sphericity at almost all
places of $\Ep$ and eigenvectors at almost all split $w$.
\cref{p8:thm:main} is stated for the narrower notion, the one Part~VII uses; \cref{p8:m6:thm:all} is stated for the formal proof's.
(OR) is used in the form of \cref{p8:or:thm:odd}, for
eigenforms with a system, which is the eigenform hypothesis of the formal proof; \cref{p8:m6:thm:all} is therefore the all-ranks theorem in the formal proof with the formal proof's hypothesis. No mismatch affects this module.

\begin{remark}[How the formal proof proves (AV-1) and (AV-2), and what that proof consumes]\label{p8:m6:rem:AV}
\sloppy
The formal proof states avatar compatibility: for a CM field $E$ with a primitive $5040$-th root of
unity and an algebraic Hecke character $\theta$ of infinity type $m$, at every finite place $w$ and every place $A$ of $\Omega$ over $w$, the avatar is of finite type at $A$, its jump at each $\tau$
coming from a local datum at $A$ is $-m_\tau$, and for $k\in\{0,1\}$ and every $s$ with $s^{-1}$ a Frobenius for $q_w^k$ there is $x\in E_w^\times$ of valuation $k$ with local Artin symbol the class of
$s$ such that $X-\iota\theta(x)$ kills $s$. With $\theta$ unramified at $w$, the unramified specialisation turns this into
\cref{p8:m6:lem:AV1} (its clauses (a), (b): good, i.e.\ crystalline above $\ell$, and the single jump $-m_\tau$) and (AV-2) (its clause (c): $X-\iota\theta(\varpi_w)$ kills every
geometric Frobenius at $A$, ``kills'' above $\ell$ meaning, as in \cref{p8:thm:main}(ii)(c), for every local datum and every Weil pair).
\emph{The formal proof proceeds as follows:} (1) a quadratic step $L\supset E$ in which the place below $A$ becomes split and whose group contains the decomposition group of $A$
(from the odd-rank argument); (2) at a split place $u$ of $L$, a rank-one eigenform $f_1$ over $L$ of weight $k$ with $k(\sigma)=m_\sigma$ if
$\sigma$ induces $u$ and $-m_{\bar\sigma}$ otherwise, spherical at $u$ (a level at one place of large norm);
(3) the odd-rank theorem in rank one \emph{over $L$} gives $r$ attached to $f_1$, compatible at $u$; (4) $r$ is the avatar of an algebraic Hecke character $\theta_1$ of the type of $k$; (5) $\theta/\theta_1$ has type $0$ at the embeddings inducing $u$, so \cref{p8:sd4:lem:avatar} applies to it; (6) twist; (7)
descent from $L$ to $E$.
So writing (AV-2) on the formal proof's route needs (OR) for rank one over CM fields $L\neq E$ with $\mu_{5040}\subset L$,
the quadratic step of the odd-rank argument, and (4).
The crystalline and Hodge--Tate clauses are in \TheDocument{} already: Part~VII's (LA), with Lemma~\xlab{p7:gf:LA-crys} (from \cite[Thm.~6.2]{Fontaine1982}
through the Lubin--Tate character) and Serre's weights. The Frobenius clause is proved in \S\ref{p8:av:sec} by another route, without (OR): from Colmez's Lubin--Tate period
(as printed by Ancona--Marmora \cite{AnconaMarmora2025}) and \cref{p8:sd4:sec}'s unramified period (\cref{p8:av:cor:AV2}); a route through \cite[Thm.~6.2~(ii)]{Fontaine1982}
and the Dieudonn\'e module of the Lubin--Tate group is discussed in \cref{p8:av:rem:routes}. the formal proof's header cites
``B.~Conrad, Lifting global representations with local properties (preprint 2011), Appendix~B'' (as cited in the formal proof).
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:m6:rem:corr}
The formal proof uses a single Heisenberg translate of the vacuum for the finite datum; here the datum is a product of local sharp data. Non-vanishing here uses the Rallis formula and Schur orthogonality, and the lift's Hecke polynomial follows by direct computation. Cancellation uses isotypic decomposition and linear independence of characters. The local clauses follow from a direct-summand decomposition, and the twist lemma uses products of periods. The avatar's local clauses above $\ell$ follow from Part~VII's local avatar results rather than rank-one forms. The odd-rank input used here is \cref{p8:or:thm:odd}, and the avatar input is \cref{p8:av:cor:AV2}.
\end{remark}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Flbar}{\overline{\mathbb F}_\ell}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Cl}{\C_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\Fr}{\mathrm{Fr}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\cyc}{\varepsilon_\ell}
\providecommand{\gArt}{\operatorname{Art}}
\newcommand{\avR}{\mathcal R}
\newcommand{\avloc}{\mathrm{loc}}
\newcommand{\avSig}{\Sigma}
\newcommand{\avK}{K_0^{\rm F}}
\newcommand{\avP}{P_0}
\newcommand{\avBK}{B_{{\rm cris},K}}

\section{The linear Frobenius of avatars above \texorpdfstring{$\ell$}{l}}\label{p8:av:sec}

This section proves the avatar input (AV-2) for the passage to
all ranks (\cref{p8:m6:sec:conv}); its invertible-period result
\cref{p8:av:prop:main}(a) is also used in \cref{p8:lem:twist}.
For an algebraic Hecke character $(\omega,n)$ of $E$ unramified at
$w\mid\ell$, a place $B$ of $\Qbar$ above $w$, and a local datum $(e,j)$ at
$B$, \cref{p8:av:prop:main} gives an invertible $D_B$-fixed period of the
avatar $\omega_\iota$ in $\Bmax\otimes_{\Ql}\Qlbar$, hence crystallinity at
$(B,e,j)$. For every Weil pair $(s,k)$, it gives $f_w\mid k$ and the killing
polynomial $X-\iota\omega(\varpi_w)^{k/f_w}$, where $q_w=\ell^{f_w}$.
\Cref{p8:av:cor:AV2} is the case $k=f_w$ with $s$ a geometric Frobenius.
The type $n$ is arbitrary, in particular not constant over $w$.
The proof splits the avatar on $D_B$ into an unramified character and powers
of conjugates of the Lubin--Tate character of $E_w$
(\cref{p8:av:lem:split}); the unramified factor is treated in
\cref{p8:sd4:sec}, and the Lubin--Tate factors have invertible periods with
explicit Frobenius eigenvalues (\cref{p8:av:lem:LTperiod}, using Colmez's
Lubin--Tate period). The twist lemma \cref{p8:sd4:lem:twistlocal}
multiplies these periods. This route replaces the rank-one odd-rank theorem
over auxiliary CM fields and base change used in the formal proof; the result covers all
Weil pairs for characters unramified at $w$, while the clause for characters
ramified at $w$ is not treated (\cref{p8:av:rem:corr}(3)).

\phantomsection\label{p8:av:sec:intro}
\Cref{p8:m6:sec:conv} uses the following input, which it calls (AV-2): \emph{let $(\omega,m)$ be an algebraic Hecke character of $E$ and $w\mid\ell$ a
place at which $\omega$ is unramified, $B$ a place of $\Qbar$ above $w$ and $(e,j)$ a local datum at $B$; then for every geometric Frobenius $s$ at $B$ and every
Weil pair $(s,k)$, $X-\iota\omega(\varpi_w)$ kills $(s,k)$ on $\omega_\iota$.} (The all-ranks argument writes the type as $m$; we write it $n$, as in \cref{p8:sd4:sec}, and keep the letter $k$ for
Weil pairs.) It is used there for \cref{p8:thm:main}(ii)(c) at places above $\ell$ (\cref{p8:m6:prop:rhomu}(c), \cref{p8:m6:thm:all}(ii)(c)). The crystalline
clause is \cref{p8:m6:lem:AV1}, from Part~VII; it also follows from \cref{p8:av:prop:main}(a) below, independently.

the formal proof's statement is clause (c) of its local--global compatibility for avatars, specialised to a character unramified at $w$: ``$X-\iota(\theta(\varpi_w))$ kills every
geometric Frobenius at $A$'', where above $\ell$ ``kills $s$'' means that the polynomial kills the linearised Frobenius of every Weil pair $(s,k)$, along every local
datum at $A$ (rows of \cref{p8:av:rem:corr}). In \cref{p8:ld:sec}'s terms (\cref{p8:ld:def:local}(iii), \cref{p8:ld:lem:open}) this is exactly the italicised statement.
The clause is on the main route (\cref{p8:av:rem:needed}).

\subsection{Setting}\label{p8:av:sec:setting}
Throughout, $(\omega,n)$ is an algebraic Hecke character of $E$ (\cref{p8:sd4:def:ahc}; $\omega(x)=\prod_\sigma\sigma(x)^{-n_\sigma}$ on $E^\times$), $w\mid\ell$ a place of $E$
at which $\omega$ is unramified, $\varpi_w$ the fixed uniformiser of $E_w$, $q_w=\ell^f$ its residue cardinality, $\avSig_w$ the set of $\sigma\colon E\to\C$ with
$\iota\circ\sigma$ inducing $w$, and for $\sigma\in\avSig_w$, $\gamma_\sigma\colon E_w\to\Qlbar$ the continuous extension of $\iota\circ\sigma$ (\ref{p8:sd4:Av2}). The avatar is
$\omega_\iota\colon G_E\to\Qlbar^\times$ (\S\ref{p8:sd4:sec:avatar}). $B$ is a place of $\Qbar$ above $w$ and $(e,j)$ a local datum at $B$; by
\cref{p8:ld:prop:localdata}(a), $j$ is a continuous injective homomorphism $D_B\to G_{\Ql}$ with image $G_K$, $K\subset\Qlbar$ the closure of $\Ql e(E)$, finite over $\Ql$.
Since $|e(x)|=|x|_B$ for $x\in\Qbar$ (proof of \cref{p8:ld:prop:localdata}(a)), $e|_E$ extends by continuity to an isomorphism of valued fields $\bar e\colon E_w\to K$. Put
\[
\pi=\bar e(\varpi_w),\qquad \tilde\gamma_\sigma=\gamma_\sigma\circ\bar e^{-1}\colon K\to\Qlbar\quad(\sigma\in\avSig_w);
\]
$\pi$ is a uniformiser of $K$, the residue field $k_K\subset\Flbar$ of $K$ has $q_w$ elements, and each $\tilde\gamma_\sigma$ is a $\Ql$-embedding. Let $\avK=W(k_K)[1/\ell]\subset\avP=W(\Flbar)[1/\ell]$
(as in \S\ref{p8:sd4:sec:local}); inside $B_{\rm dR}$ it is the maximal unramified subfield of $K$ (the two embeddings coincide, proof of \cref{p8:ld:lem:reg}).
$\avP\subset B_{\rm cris}\subseteq\Bmax$, $\varphi$ commutes with $G_{\Ql}$ on $\Bmax$ and restricts to Fontaine's $\varphi$ on $B_{\rm cris}$ (Part~VII, \xlab{p7:gf:bmax}(a)--(c)). On $\avK$,
$\varphi$ is the Witt vector Frobenius, a generator of the cyclic group $\Gal(\avK/\Ql)$ of order $f$, so $\varphi^f=\mathrm{id}$ on $\avK$; and $h\in G_K$ acts trivially on $\avK$
(it acts on $\avP$ through its action on $\Flbar$, which fixes $k_K$). As in \cref{p8:sd4:sec}, $\avR=\Bmax\otimes_{\Ql}\Qlbar$, and for a homomorphism $\nu\colon D_B\to\Qlbar^\times$ and $g\in D_B$,
$t^\nu_g(Z)=(j(g)\otimes1)(Z)\cdot(1\otimes\nu(g))$ on $\avR$. Since $j(g)\otimes1$ is a ring endomorphism of $\avR$,
\begin{equation}\label{p8:av:eq:tmult}
t^{\nu\nu'}_g(ZZ')=t^\nu_g(Z)\,t^{\nu'}_g(Z'),\qquad t^{\nu^{-1}}_g(Z^{-1})=t^\nu_g(Z)^{-1}\quad(Z\text{ invertible}).
\end{equation}

\emph{Local class field theory on $D_B$.} As in Part~VII (\S\xlab{subsec:p7g-conv}), the map $\gArt_K\colon K^\times\to G_K^{\rm ab}$ is $\gArt_K(y)=(y,K^{\rm ab}|K)^{-1}$ with
Neukirch's norm residue symbol, so uniformisers go to geometric Frobenius elements. Through $j$ and $\bar e$, $D_B$ is the absolute Galois group
of $E_w$, and \ref{p8:sd4:Av3} reads:
\begin{itemize}
\item[(Av3$_e$)] if $g\in D_B$, $x\in E_w^\times$ and the image of $j(g)$ in $G_K^{\rm ab}$ is $\gArt_K(\bar e(x))$, then the image of $g$ in
$G_E^{\rm ab}$ is $\gArt(\avloc_w x)$.
\end{itemize}
This is the identification used in \cref{p8:sd4:sec} (proof of \cref{p8:sd4:lem:avatar}) and in the proof of \cref{p8:m6:lem:AV1}; it is class~C (C3). Two consequences, from the proof
of \cref{p8:sd4:lem:avatar} read through $j$: (i) for $s\in I_B$ the image of $j(s)$ in $G_K^{\rm ab}$ is $\gArt_K(u)$ for some $u\in\cO_K^\times$; (ii) there is $g_0\in D_B$ with
$j(g_0)\mapsto\gArt_K(\pi)$ ($j(D_B)=G_K$ maps onto $G_K^{\rm ab}$), and $j(g_0)^{-1}$ acts on $\Flbar$ as $x\mapsto x^{q_w}$. By ``Residue fields'' in \S\ref{p8:sd4:sec:local},
$g\in D_B$ lies in $I_B$ if and only if $j(g)$ acts trivially on $\Flbar$.

\begin{lemma}[\NumberTag{GAL}\enspace Weil pairs]\label{p8:av:lem:weil}
Let $(s,k)$ be a Weil pair for $(D_B,j)$ \textup{(}\cref{p8:ld:def:local}(ii)\textup{)}. Then $f\mid k$, and with $d=k/f$, $sg_0^{-d}\in I_B$. In particular, if $s$ is a geometric
Frobenius at $B$, then $k=f$.
\end{lemma}
\begin{proof}
$j(s)\in G_K$ fixes $\cO_K$, hence acts trivially on $k_K=\mathbb F_{\ell^f}$; as $j(s)^{-1}$ acts on $\Flbar$ as $x\mapsto x^{\ell^k}$, $x^{\ell^k}=x$ on $\mathbb F_{\ell^f}$, so $f\mid k$.
On $\Flbar$, $j(s)$ is the inverse of $x\mapsto x^{\ell^{fd}}$ and $j(g_0)^{-d}$ is $x\mapsto x^{q_w^d}=x^{\ell^{fd}}$; so $j(sg_0^{-d})$ acts trivially and $sg_0^{-d}\in I_B$. If $s$ is a
geometric Frobenius, $j(s)^{-1}$ acts as $x\mapsto x^{q_w}$ and as $x\mapsto x^{\ell^k}$, so $k=f$ (as in \S\ref{p8:sd4:sec:local}).
\end{proof}

\subsection{The Lubin--Tate character and its period}\label{p8:av:sec:LT}
Let $\Gamma$ be a Lubin--Tate module over $\cO_K$ for $\pi$ \cite[Ch.~V, (4.5) Def., p.~343]{Neukirch1999}, and $\chi_\pi\colon G_K\to\cO_K^\times$ the character by which $G_K$ acts
on its Tate module, a free $\cO_K$-module of rank one (Part~VII, \S\xlab{subsec:p7g-conv}, ``Sources for (LA)'', where it is written $\chi_\varpi$; it does not depend on
the choice of $\Gamma$, Lubin--Tate modules for $\pi$ being isomorphic, \cite[Ch.~V, (4.6) Thm., p.~344, as used on p.~348]{Neukirch1999}). On the group $\Gamma(m)$ of $\pi^m$-division points,
$h\in G_K$ acts as $[\chi_\pi(h)]_\Gamma$ \cite[Ch.~V, (5.2)--(5.4), pp.~347--348]{Neukirch1999}; so $\chi_\pi$ factors through the abelian group $\Gal(\bigcup_mK(\Gamma(m))|K)$, and it is
continuous (modulo $\pi^m$ it factors through the finite quotient $\Gal(K(\Gamma(m))|K)$).

\begin{lemma}[\NumberTag{ALG}\enspace $\chi_\pi$ and local reciprocity]\label{p8:av:lem:LTart}
If $h\in G_K$ has image $\gArt_K(\pi^au)$ in $G_K^{\rm ab}$, $a\in\Z$, $u\in\cO_K^\times$, then $\chi_\pi(h)=u$.
\end{lemma}
\begin{proof}
This is Part~VII's ``$\chi_\varpi(\gArt_w(\varpi^mu))=u$'' (\S\xlab{subsec:p7g-conv}). In detail: as the symbol for $K^{\rm ab}|K$ is the limit of the finite ones (as in Part~VII, loc.\ cit.), the image of $h$ in $\Gal(K(\Gamma(m))|K)$ is
$(\pi^au,K(\Gamma(m))|K)^{-1}=(\pi^{-a}u^{-1},K(\Gamma(m))|K)$, which acts on $\Gamma(m)$ as $[(u^{-1})^{-1}]_\Gamma=[u]_\Gamma$ by \cite[Ch.~V, (5.5) Thm., p.~349]{Neukirch1999}. Hence
$\chi_\pi(h)\equiv u$ modulo $\pi^m$ for every $m$ \cite[Ch.~V, (5.3)]{Neukirch1999}, and $\chi_\pi(h)=u$.
\end{proof}

Let $\avBK$ be the subring of $B_{\rm dR}$ generated by $B_{\rm cris}$ and $K$ ($K\subset\Qlbar\subset B_{\rm dR}$). The multiplication map
$B_{\rm cris}\otimes_{\avK}K\to\avBK$ is an isomorphism \cite[\S2.7~(7)]{AnconaMarmora2025} (injectivity is also proved in \cref{p8:ld:sec}, proof of \cref{p8:ld:lem:reg});
we identify the two rings. Then $h\in G_K$ acts on $\avBK$ as $h\otimes\mathrm{id}_K$ ($h$ fixes $K\subset\Qlbar$), and $\varphi^f\otimes\mathrm{id}_K$ is a well-defined
$K$-linear ring endomorphism of $\avBK$ ($\varphi^f$ is $\avK$-linear), written $\varphi^f$ \cite[\S2.7~(8)]{AnconaMarmora2025}.

\begin{enumerate}
\item[\textup{(LTP)}] \emph{(Colmez's Lubin--Tate period.)} There is $t_\pi\in\avBK$, invertible in $\avBK$, with $\varphi^f(t_\pi)=\pi\,t_\pi$ and $h(t_\pi)=\chi_\pi(h)\,t_\pi$ for
all $h\in G_K$.
\end{enumerate}
\emph{Source} (class~C, (C1)). Ancona--Marmora \cite[Def.~9.1, p.~647]{AnconaMarmora2025} call $\alpha\in B_{{\rm cris},F}$ a Lubin--Tate period relative to a
uniformiser $\pi$ of a $p$-adic field $F$ if ``(1) $v_{\rm dR}(\alpha)=1$; (2) for all $\sigma\in\Gamma\smallsetminus\{\iota\}$, $v_{\rm dR}(\sigma(\alpha))=0$; (3) $\varphi^f(\alpha)=\pi\alpha$;
(4) $\alpha$ is invertible in $B_{{\rm cris},F}$'', and state ``Theorem 9.2 (Colmez). There exist Lubin--Tate periods relative to any choice of a uniformizer $\pi$ of $F$'',
with ``Therefore the action of $G_F$ on $\alpha\in B_{{\rm cris},F}$ is given precisely by multiplication with the Lubin--Tate character''
\cite[Rem.~9.3~(1), p.~647]{AnconaMarmora2025}; in the proof of their Prop.~A.14 (p.~659), for a Lubin--Tate group over $\cO_F$ associated with $\pi$ with Tate module
``given by the Lubin--Tate character $\psi\colon G_F\to\cO_F^\times$'': ``Colmez constructs an element $t_{\mathfrak F}\in B_{{\rm cris},F}$, satisfying Definition~9.1 and such
that for every $g\in G$, we have $g(t_{\mathfrak F})=\psi(g)t_{\mathfrak F}$'' (the next sentence there has $g\in G_F$, and $G$ is not otherwise defined in that proof). Their $p$-adic field is any finite
extension of $\Q_p$ \cite[\S2.2, p.~623]{AnconaMarmora2025}. Definition~9.1, Theorem~9.2 and Remark~9.3 are printed in their
\S9, which assumes that $F$ carries a non-trivial involution (p.~647); Definition~9.1 and the clauses we use do not involve it.
The statement we use for an arbitrary finite extension is the sentence quoted from the proof of Proposition~A.14, in Appendix~A,
which assumes no involution on $F$ (p.~652); Theorem~9.2 and Remark~9.3~(1) state the same under the hypothesis of \S9.
We apply this with $p=\ell$, $F=K$, the inclusion
$K\subset\Qlbar\subset B_{\rm dR}$ as their $\iota$, and clauses (3), (4) only; their $B_{\rm cris}$, $\varphi$ and $G_{\Q_p}$-action are Fontaine's \cite[\S2.7]{AnconaMarmora2025},
those of Part~VII (\xlab{p7:gf:bmax}). Their Lubin--Tate character is our $\chi_\pi$ (the action on the Tate module of a Lubin--Tate group for $\pi$). Ancona--Marmora
attribute the construction to Colmez; we have not opened Colmez's paper (\cref{p8:av:rem:AM}).

\begin{lemma}[\GeometryTag{HOD}\enspace Lubin--Tate periods with coefficients in $\Qlbar$]\label{p8:av:lem:LTperiod}
Let $\gamma\colon K\to\Qlbar$ be a $\Ql$-embedding and $\nu_\gamma=\gamma\circ\chi_\pi\circ j\colon D_B\to\Qlbar^\times$. There is an invertible $\Pi_\gamma\in\avR$ with
\textup{(i)} $t^{\nu_\gamma}_g(\Pi_\gamma)=\Pi_\gamma$ for all $g\in D_B$, and \textup{(ii)} $(\varphi^f\otimes1)(\Pi_\gamma)=(1\otimes\gamma(\pi)^{-1})\,\Pi_\gamma$; hence
$(\varphi^k\otimes1)(\Pi_\gamma)=(1\otimes\gamma(\pi)^{-k/f})\,\Pi_\gamma$ for every Weil pair $(s,k)$.
\end{lemma}
\begin{proof}
\emph{Idempotents.} $\avK/\Ql$ is finite separable, so $\avK\otimes_{\Ql}\Qlbar\to\prod_\tau\Qlbar$, $a\otimes c\mapsto(\tau(a)c)_\tau$, over the $f$ embeddings
$\tau\colon\avK\to\Qlbar$, is an isomorphism of rings. Let $e_\tau$ be the corresponding idempotents; through the injective ring map $\avK\otimes\Qlbar\to\avR$ (tensor product over
the field $\Ql$ of inclusions) they are orthogonal idempotents of $\avR$ with sum $1$; $e_\tau$ is the primitive idempotent of $\avK\otimes\Qlbar$ characterised by $(a\otimes1)e_\tau=(1\otimes\tau(a))e_\tau$ for $a\in\avK$. The ring
automorphism $\varphi\otimes1$ of $\avK\otimes\Qlbar$ satisfies $(\varphi(a)\otimes1)(\varphi\otimes1)(e_\tau)=(1\otimes\tau(a))(\varphi\otimes1)(e_\tau)$, so
$(\varphi\otimes1)(e_\tau)=e_{\tau\circ\varphi^{-1}}$; as $\varphi|_{\avK}$ generates a group of order $f$, the $f$ idempotents $(\varphi^i\otimes1)(e_\tau)$, $0\le i<f$, are all of them, for
each $\tau$. Also $(\varphi^f\otimes1)(e_\tau)=e_\tau$ and $(h\otimes1)(e_\tau)=e_\tau$ for $h\in G_K$, these maps being the identity on $\avK\otimes\Qlbar$.

\emph{Specialisation at $\gamma$.} Let $\tau=\gamma|_{\avK}$. The map $B_{\rm cris}\times K\to\avR$, $(b,x)\mapsto e_\tau(b\otimes\gamma(x))$, is biadditive and $\avK$-balanced:
for $a\in\avK$, $e_\tau(ab\otimes\gamma(x))=e_\tau(a\otimes1)(b\otimes\gamma(x))=e_\tau(b\otimes\tau(a)\gamma(x))=e_\tau(b\otimes\gamma(ax))$. It induces an additive map
$\rho_\gamma\colon\avBK=B_{\rm cris}\otimes_{\avK}K\to e_\tau\avR$, multiplicative on pure tensors, hence a ring homomorphism to the ring $e_\tau\avR$ (unit $e_\tau$), with
$\rho_\gamma(1\otimes x)=(1\otimes\gamma(x))e_\tau$. By the last sentence of the previous paragraph, for $h\in G_K$ and $Z\in\avBK$,
\[
(h\otimes1)(\rho_\gamma(Z))=\rho_\gamma(h(Z)),\qquad(\varphi^f\otimes1)(\rho_\gamma(Z))=\rho_\gamma(\varphi^f(Z)),
\]
as both sides are additive and agree on $b\otimes x$ (e.g.\ $(\varphi^f\otimes1)(e_\tau(b\otimes\gamma x))=e_\tau(\varphi^f(b)\otimes\gamma x)$).

\emph{The period.} With $t_\pi$ of (LTP) put $\Pi_\gamma=\sum_{i=0}^{f-1}(\varphi^i\otimes1)(\rho_\gamma(t_\pi^{-1}))$ and $\Pi'_\gamma=\sum_{i=0}^{f-1}(\varphi^i\otimes1)(\rho_\gamma(t_\pi))$. The $i$-th
terms lie in $(\varphi^i\otimes1)(e_\tau)\avR$, and these $f$ idempotents are orthogonal with sum $1$; so
$\Pi_\gamma\Pi'_\gamma=\sum_i(\varphi^i\otimes1)(\rho_\gamma(t_\pi^{-1}t_\pi))=\sum_i(\varphi^i\otimes1)(e_\tau)=1$, and $\Pi_\gamma$ is invertible.
(i) Let $g\in D_B$, $h=j(g)\in G_K$. As $h(t_\pi^{-1})=\chi_\pi(h)^{-1}t_\pi^{-1}$, $(h\otimes1)\rho_\gamma(t_\pi^{-1})=\rho_\gamma(\chi_\pi(h)^{-1}t_\pi^{-1})=(1\otimes\nu_\gamma(g)^{-1})\rho_\gamma(t_\pi^{-1})$.
Since $h\otimes1$ commutes with $\varphi^i\otimes1$ (Part~VII, \xlab{p7:gf:bmax}(b)) and $\varphi^i\otimes1$ commutes with multiplication by $1\otimes c$, $(h\otimes1)(\Pi_\gamma)=(1\otimes\nu_\gamma(g)^{-1})\Pi_\gamma$,
i.e.\ $t^{\nu_\gamma}_g(\Pi_\gamma)=\Pi_\gamma$.
(ii) $\varphi^f$ is a ring endomorphism of $\avBK$, so $\varphi^f(t_\pi^{-1})=\pi^{-1}t_\pi^{-1}$, and
$(\varphi^f\otimes1)(\Pi_\gamma)=\sum_i(\varphi^i\otimes1)\rho_\gamma(\pi^{-1}t_\pi^{-1})=(1\otimes\gamma(\pi)^{-1})\Pi_\gamma$. For a Weil pair $(s,k)$, $f\mid k$ (\cref{p8:av:lem:weil}); iterate.
\end{proof}

\subsection{The avatar on the decomposition group}\label{p8:av:sec:split}
\begin{lemma}[\NumberTag{ALG}\enspace Unramified part]\label{p8:av:lem:split}
Put $\nu=\omega_\iota|_{D_B}$ and $\eta=\nu\cdot\prod_{\sigma\in\avSig_w}\nu_{\tilde\gamma_\sigma}^{-n_\sigma}\colon D_B\to\Qlbar^\times$, with $\nu_{\tilde\gamma_\sigma}=\tilde\gamma_\sigma\circ\chi_\pi\circ j$. Then
$\eta$ is continuous, $\eta(I_B)=1$, and $\eta(g_0)=\iota\omega(\varpi_w)\prod_{\sigma\in\avSig_w}\gamma_\sigma(\varpi_w)^{n_\sigma}$.
\end{lemma}
\begin{proof}
$\eta$ is a product of continuous homomorphisms (\ref{p8:sd4:Av1}; $\chi_\pi$ and $j$ are continuous). Let $g\in D_B$ with $j(g)\mapsto\gArt_K(\bar e(x))$, $x=\varpi_w^au\in E_w^\times$,
$u\in\cO_w^\times$. By (Av3$_e$) the image of $g$ in $G_E^{\rm ab}$ is $\gArt(\avloc_wx)$, and by \ref{p8:sd4:Av2} for $\avloc_wx$ (its component at $\ell$ is $x$ at $w$ and $1$ at the other
places above $\ell$, so $\gamma_\sigma$ contributes only for $\sigma\in\avSig_w$), using that $\omega$ is unramified at $w$:
$\nu(g)=\iota\omega(\varpi_w)^a\prod_{\sigma\in\avSig_w}\gamma_\sigma(x)^{n_\sigma}$. By \cref{p8:av:lem:LTart}, $\chi_\pi(j(g))=\bar e(u)$, so
$\nu_{\tilde\gamma_\sigma}(g)=\gamma_\sigma(u)$. Hence $\eta(g)=\iota\omega(\varpi_w)^a\prod_{\sigma\in\avSig_w}\gamma_\sigma(\varpi_w)^{an_\sigma}$. For $s\in I_B$ take $a=0$ (consequence (i) above):
$\eta(s)=1$. For $g_0$ take $x=\varpi_w$ (consequence (ii)).
\end{proof}
So on $D_B$, $\omega_\iota=\eta\cdot\prod_{\sigma\in\avSig_w}(\tilde\gamma_\sigma\circ\chi_\pi\circ j)^{n_\sigma}$ with $\eta$ unramified: the reduction of a general type to the
Lubin--Tate characters and \cref{p8:sd4:sec}'s unramified case. Only $\gamma_\sigma(\varpi_w)=\tilde\gamma_\sigma(\pi)$ links the two factors.

\subsection{The linear Frobenius}\label{p8:av:sec:main}
\begin{proposition}[\GeometryTag{HOD}\,\NumberTag{GAL}\enspace Avatars above $\ell$]\label{p8:av:prop:main}
In the setting of \S\ref{p8:av:sec:setting}, let $V_\omega=\Qlbar$ with $D_B$ acting through $\omega_\iota$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is an invertible $\Pi\in\avR$ with $t^{\nu}_g(\Pi)=\Pi$ for all $g\in D_B$ $(\nu=\omega_\iota|_{D_B})$; $V_\omega$ is crystalline at $(B,e,j)$.
\item For every Weil pair $(s,k)$: $f\mid k$, $(\varphi^k\otimes1)(\Pi)=(1\otimes\iota\omega(\varpi_w)^{k/f})\Pi$, the linear Frobenius $\beta_{s,k}$ of $V_\omega$ is multiplication by
$1\otimes\iota\omega(\varpi_w)^{k/f}$, and $X-\iota\omega(\varpi_w)^{k/f}$ kills $(s,k)$ on $V_\omega$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\Pi_\eta\in\avR$ be the invertible period of \cref{p8:sd4:lem:period} for $\eta$ (\cref{p8:av:lem:split}: continuous, trivial on $I_B$), and $\Pi_{\tilde\gamma_\sigma}$ those of
\cref{p8:av:lem:LTperiod}. Put
\[
\Pi=\Pi_\eta\prod_{\sigma\in\avSig_w}\Pi_{\tilde\gamma_\sigma}^{\,n_\sigma}\in\avR^\times .
\]
(a) By \eqref{p8:av:eq:tmult}, \cref{p8:sd4:lem:period}(a) and \cref{p8:av:lem:LTperiod}(i), $t^\nu_g(\Pi)=t^\eta_g(\Pi_\eta)\prod_\sigma t^{\nu_{\tilde\gamma_\sigma}}_g(\Pi_{\tilde\gamma_\sigma})^{n_\sigma}=\Pi$,
since $\nu=\eta\prod_\sigma\nu_{\tilde\gamma_\sigma}^{n_\sigma}$. Apply \cref{p8:sd4:lem:twistlocal}(i) to the trivial representation $V=\Qlbar$ (crystalline, \cref{p8:sd4:sec} after \cref{p8:sd4:cor:nu}) and
this $\nu$, $\Pi$: then $V'=V_\omega$ is crystalline.

(b) $f\mid k$ by \cref{p8:av:lem:weil}; put $d=k/f$. The ring endomorphism $\varphi^k\otimes1$ commutes with multiplication by $1\otimes c$, so by \cref{p8:sd4:lem:period}(b) and
\cref{p8:av:lem:LTperiod}, $(\varphi^k\otimes1)(\Pi)=(1\otimes c)\Pi$ with $c=\eta(s)\prod_\sigma\tilde\gamma_\sigma(\pi)^{-dn_\sigma}$. By \cref{p8:av:lem:weil}, $sg_0^{-d}\in I_B$, so by
\cref{p8:av:lem:split} $\eta(s)=\eta(g_0)^d=\iota\omega(\varpi_w)^d\prod_\sigma\gamma_\sigma(\varpi_w)^{dn_\sigma}$; as $\tilde\gamma_\sigma(\pi)=\gamma_\sigma(\varpi_w)$, $c=\iota\omega(\varpi_w)^d$.
By \cref{p8:sd4:lem:twistlocal}(ii) (with $V$ trivial, $V'=V_\omega$), $\beta'_{s,k}=(1\otimes c)\,m_\Pi\,\beta_{s,k}\,m_\Pi^{-1}$, and $\beta_{s,k}=\mathrm{id}$ on the trivial representation
(\cref{p8:sd4:sec} after \cref{p8:sd4:cor:nu}); so $\beta'_{s,k}$ is multiplication by $1\otimes c$, and $X-c$ kills $(s,k)$ on $V_\omega$ ($V_\omega$ is crystalline, the linear Frobenius exists and is
unique by \cref{p8:ld:prop:localdata}(b), and $(X-c)(\beta'_{s,k})=0$).
\end{proof}

\begin{corollary}[\GeometryTag{HOD}\,\NumberTag{ALG}\enspace (AV-2)]\label{p8:av:cor:AV2}
Let $(\omega,n)$ be an algebraic Hecke character of $E$, $w\mid\ell$ a place at which $\omega$ is unramified, $B$ a place of $\Qbar$ above $w$ and $(e,j)$ a local datum at $B$. Then for
every geometric Frobenius $s$ at $B$ and every Weil pair $(s,k)$, $X-\iota\omega(\varpi_w)$ kills $(s,k)$ on $\omega_\iota$. Also $X-1$ kills every Weil pair $(s,0)$, $s\in I_B$.
\end{corollary}
\begin{proof}
For a geometric Frobenius $s$, $k=f$ (\cref{p8:av:lem:weil}); apply \cref{p8:av:prop:main}(b). For $k=0$ the exponent is $0$.
\end{proof}
The value $\iota\omega(\varpi_w)$ does not depend on the uniformiser ($\omega$ is unramified at $w$), and the proof works for any choice of $\varpi_w$; the period $\Pi$ does depend on it,
through $\pi$ and $\eta$. Nothing in the argument uses that $E$ is a CM field or contains $\mu_{5040}$: it holds for every totally complex $E$ for which \cref{p8:sd4:sec}'s \ref{p8:sd4:Av1}--\ref{p8:sd4:Av3}
are available.

\subsection{Remarks}\label{p8:av:sec:remarks}
\begin{remark}[The source examined: Ancona--Marmora, Appendix~A]\label{p8:av:rem:AM}
What the appendix of \cite{AnconaMarmora2025} gives, checked on the pages (their notation: $F$ a finite extension of $\Q_p$, $F_a$ its maximal unramified subfield, of degree
$f$ over $\Q_p$, $e$ the ramification index). \emph{Definition~A.5} (p.~654): the Lubin--Tate filtered $\varphi$-module $D_\pi=(D,\varphi_\pi,\mathrm{Fil}^\bullet(D_F))$, $D=(F_a)^{ef}$
with the semilinear $\varphi_\pi$ of Definition~A.1, an $F$-action commuting with $\varphi_\pi$ for which $\varphi_\pi^f$ is the action of $\pi$ (Lemma~A.2), and $\mathrm{Fil}^1$ the unique
$F$-line $W\subset D_F=D\otimes_{F_a}F$ on which the two $F$-structures agree (Lemma~A.4); Hodge slopes $0$ ($ef-1$ times) and $1$ (once). \emph{Proposition~A.6}: $D_\pi$ is admissible,
by ``weakly admissible $\Rightarrow$ admissible'' (their reference [14], Colmez--Fontaine). \emph{(A.9.1), Proposition~A.12} (pp.~656--657): with the contravariant
$V^\vee_{\rm cris}(D)=\mathrm{Hom}_{\text{fil-}\varphi\text{-mod}}(D,B_{\rm cris})$ (A.8), $\alpha_\pi=x_F(w)$ is a Lubin--Tate period in the sense of Definition~9.1, in particular
$\varphi^f(\alpha_\pi)=\pi\alpha_\pi$ and $\alpha_\pi\in B_{{\rm cris},F}^\times$. \emph{Proposition~A.14} (p.~659): $V^\vee_{\rm cris}(D_\pi)$ is the Lubin--Tate character attached to $\pi$; its proof
compares $\alpha_\pi$ with Colmez's period $t_{\mathfrak F}$ (Lemma~8.5, from Colmez's fundamental exact sequence) and takes the Galois action $g(t_{\mathfrak F})=\psi(g)t_{\mathfrak F}$ from
Colmez (their references [13], [22,~\S3.6]).

Match with what is needed here, item by item. \emph{Base field}: any finite extension of $\Q_p$, not assumed unramified or Galois; Appendix~A drops the involution assumed in
\S\S8--9; the statement used here for arbitrary $K$ is the one in the proof of Proposition~A.14. \emph{Uniformiser}: any; the period depends on it ($\varphi^f$-eigenvalue $\pi$, Galois action $\chi_\pi$). \emph{Which character}: $V^\vee_{\rm cris}(D_\pi)$ (contravariant) is
$\chi_\pi$, with period $\alpha$, $g(\alpha)=\chi_\pi(g)\alpha$; so in the covariant normalisation of \cref{p8:ld:sec} the fixed vectors of $\chi_\pi$ are spanned by $\alpha^{-1}\otimes1$, on
which $\varphi^f$ acts by $\pi^{-1}$ (\cref{p8:av:lem:LTperiod}(ii)): the linear Frobenius of $\gamma\circ\chi_\pi$ at a geometric Frobenius is $\gamma(\pi)^{-1}$, as for $\cyc$
($K=\Ql$, $\pi=\ell$: $\chi_\ell=\cyc$, eigenvalue $\ell^{-1}$). \emph{Frobenius}: $\varphi_\pi$ on $D$ is semilinear; $\varphi_\pi^f$ and $\varphi^f=\varphi^f_{\rm cris}\otimes\mathrm{Id}_F$ on
$B_{{\rm cris},F}$ are $F$-linear; the eigenvalue is $\pi$ on $D_\pi$ and on $\alpha$. \emph{Weights}: $v_{\rm dR}(\alpha)=1$ at $\iota$, $0$ at the other embeddings; in our jumps
($\cyc$ has the jump $-1$) $\gamma\circ\chi_\pi$ has the jump $-1$ at $\gamma$, as in Part~VII (``Sources for (LA)''); the jumps are not used in this block. \emph{Coefficients}:
$F$-valued characters with an $F$-linear structure; the passage to $\Qlbar$ through an embedding $\gamma$ is \cref{p8:av:lem:LTperiod} (an idempotent of
$\avK\otimes\Qlbar$ and a sum over the $\varphi$-orbit, to make the period invertible). \emph{Self-containedness}: the appendix is not independent of Colmez for what is
needed here. Proposition~A.12 gives a period with the right Frobenius, using weakly admissible $\Rightarrow$ admissible; its Galois character is that of
$V^\vee_{\rm cris}(D_\pi)$ (the map $x\mapsto x_F(w)$ of A.9 is $G_F$-equivariant), and its identification with $\chi_\pi$ (Proposition~A.14) rests on Colmez's $t_{\mathfrak F}$. We therefore use only the statement (LTP) (Colmez, as
printed by Ancona--Marmora), not Definition~A.5 or Propositions~A.12, A.14 themselves; Propositions~A.12 and A.14 together would give the same element up to $F^\times$. Colmez
\cite{Colmez1998} is held but is a different paper; the paper Ancona--Marmora cite (their [13], P.~Colmez, Espaces de Banach de dimension finie, J.~Inst.\ Math.\ Jussieu
\textbf{1} (2002), as printed in their bibliography) is not held. The dependence is class~C (an established theorem reached through the source's citation).
\end{remark}

\begin{remark}[Other constructions of the Lubin--Tate avatar]\label{p8:av:rem:routes}
(1) \emph{the formal proof's route} (read in the formal proof, \cref{p8:av:rem:corr}): at a place $w$ split in $E/E^+$, write $\theta=\theta_1\cdot(\theta/\theta_1)$, where $\theta_1$ is the determinant character of the
rank-one Galois representation attached, by the odd-rank theorem in rank one, to a rank-one eigenform spherical at $w$ whose weight matches the type of $\theta$ at the embeddings
inducing $w$; $\theta/\theta_1$ then has type $0$ over $w$ and is treated as in \cref{p8:sd4:lem:avatar}; the twist lemma combines the two, and the Frobenius value of $\theta_1$ is the root of
its Hecke polynomial $X+t$. A general place is reduced to a split one by base change to an auxiliary CM field $L\supset E$ (from \cref{p8:wbc:thm:qs}) in which the place
below $B$ is split with the same residue cardinality, and descent from $L$ to $E$. Written in \TheDocument{}, this needs (OR) in rank one over CM fields $L\ne E$ with $\mu_{5040}\subset L$,
and the quadratic-step field of \cref{p8:wbc:thm:qs} (\cref{p8:m6:rem:AV}).
(2) \emph{Fontaine's theorem on $p$-divisible groups} \cite[Thm.~6.2~(ii)]{Fontaine1982} applied to the Lubin--Tate $\ell$-divisible group (Part~VII, \xlab{p7:gf:LT-a}), with its
Dieudonn\'e module ($[\pi]\equiv X^q$ on the special fibre); the theorem and the definition of $D_K(\Gamma)$ are printed there
\cite[\S6.1, Thm.~6.2, pp.~564--565]{Fontaine1982}, but the conventions for the Dieudonn\'e module and its Frobenius are those of Fontaine's
earlier work cited there, which we have not opened; it gives the same eigenvalue.
(3) the formal proof's header cites B.~Conrad, Lifting global representations with local properties (preprint 2011), Appendix~B (as cited in the formal proof).
The route chosen here is the shortest of those whose inputs are written or cited from an opened page.
\end{remark}

\begin{remark}[The clause is needed for GRH]\label{p8:av:rem:needed}
The killing clause above $\ell$ is on the main route. It gives \cref{p8:thm:main}(ii)(c) at places $w\mid\ell$; that clause is consumed by the level induction, directly in the
Iwahori induction and through it in the label induction, so that \cref{p8:thm:levels}(a),(b) hold at split places above $\ell$; and Part~VII uses
\cref{p8:thm:levels}(a) at places above $\ell$ when $\ell\in\{p_0,p_1\}$ (Part~VII, \xlab{prop:p7g-iwahori}(a), (Row2), \xlab{lem:p7g-weights},
\xlab{prop:p7g-baselevel}(c), and the tame classes of \S\xlab{subsec:p7l-ribet-proof}).

The invertible period of \cref{p8:av:prop:main}(a) is also on the main route, through \cref{p8:lem:twist} (Part~VII, \xlab{prop:p7g-baselevel}(c)). The dependencies of the level induction described above extend the uses beyond the all-ranks argument.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:av:rem:corr}
The formal proof obtains avatar compatibility through rank-one automorphic forms and a quadratic step. Here the Frobenius clause follows from Lubin--Tate periods and the unramified period of \cref{p8:sd4:sec}. The result here covers every Weil pair and also supplies an invertible period. The formal proof also treats ramified characters; that case is not established here.
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Aa}{\mathbb A}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\newcommand{\bcm}{\mathrm{bc}}
\newcommand{\Nsig}{\mathrm N_\sigma}
\newcommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\newcommand{\RQ}{\mathrm{RQ}}
\newcommand{\charp}{\operatorname{ch}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Good}{\mathcal G}
\newcommand{\sH}{\mathsf H}

\section{Prime-degree base change for definite unitary groups: the twisted trace identity}\label{p8:bc:sec}

This section establishes the twisted trace identity
\cref{p8:bc:thm:tti}, including the global root
(\cref{p8:bc:thm:root}) and the special case of Landherr's theorem proved
in \cref{p8:bc:thm:landherr}. The weak base change
\cref{p8:bc:thm:weakbc} is deduced from this identity in
\cref{p8:wbc:thm:weakbc}. The class field theory used here is cited
item by item in \cref{p8:bc:lem:cft}.

\phantomsection\label{p8:bc:subsec:intro}
Let $E'/E$ be a cyclic extension of CM fields of prime degree $p$ with generator $\sigma$ of its Galois group. The aim of the base change of the formal proof
is weak: given an algebraic form $f\neq0$ on the definite unitary group $\U(n)$ over $E$, find an eigenform $F$ on the definite $\U(n)$ over $E'$
whose Hecke polynomials agree with those of $f$ at the places of $E$ that split completely in $E'$ (and at which an auxiliary idele character is
trivial). This is the input of the quadratic steps by which the formal proof reaches all odd ranks (\cref{p8:or:sec}). The comparison is made between
$\U(n)/E$ and $\U(n)/E'$ (not $\GL_n$), and both groups are compact at infinity. Hence the trace of a Hecke operator on algebraic forms is a finite
weighted sum (Step A, \cref{p8:bc:prop:twtrace}), and the twisted trace on the $E'$ side is such a sum too. The two sums are compared by a
bijection of their terms which preserves values, and by a count of the ``moves'' between terms (Step B, \cref{p8:bc:lem:dc}). The infinite places
contribute a character identity for a tensor induction (Step C, \cref{p8:bc:lem:tensorind}). The bijection is surjective because a cocycle of
twisted norm one that splits locally splits rationally: Hilbert~90 for $\GL_n$ and Landherr's theorem (Step D, \cref{p8:bc:prop:h1}). The bijection
is defined at all because an \emph{adelic} norm root, given by the matching condition on the test functions, can be corrected to a
\emph{rational} one: class field theory in the CM fields $E'[X]/(q)$ (Step E, \cref{p8:bc:thm:root}). There are no orbital integrals, no
stabilisation and no fundamental lemma; the matching of test functions is pointwise (\cref{p8:bc:def:match}). How this compares with the
literature is recorded in \cref{p8:bc:rem:lit}.

The statements are those of the formal proof, with all hypotheses, and are not strengthened, except that \cref{p8:bc:thm:tti} gives the constant $c_0$ which the formal proof produces. Differences of route are noted where they occur and summarized in \cref{p8:bc:sec:lean}.

\subsection{Setting and notation}\label{p8:bc:sec:notation}

\emph{Fields.} A \emph{CM field} is a totally imaginary quadratic extension of a totally real number field; $E^+$ is the maximal totally real
subfield of the CM field $E$ and $x\mapsto\bar x$ its complex conjugation, the non-trivial automorphism of $E/E^+$. For every embedding
$\psi\colon E\to\C$, $\psi(\bar x)=\overline{\psi(x)}$: the embedding $x\mapsto\overline{\psi(x)}$ agrees with $\psi$ on $E^+$ (which is totally real) and
differs from $\psi$ (as $\psi(E)\not\subset\R$), so it is $\psi$ composed with the non-trivial automorphism. Consequently a field homomorphism
$f\colon K\to L$ between CM fields commutes with conjugation (apply this to $\psi\circ f$ and to $\psi$ for an embedding $\psi$ of $L$). A \emph{CM type} of $E$ is a choice, for each infinite place
$v$ of $E$, of an embedding $\tau_v\colon E\to\C$ inducing $v$ (as in Part~III, \S\xlab{p3:subsec:notation}). $\Af(E)$ is the ring of finite
adeles of $E$ (restricted product of the completions $E_w$ at the finite places $w$ with respect to the $\cO_w$), $\Ohat_E=\prod_w\cO_w$, and
$\Aa(E)=\prod_{v\mid\infty}\C\times\Af(E)$, $E$ embedded diagonally, by $\tau_v$ at $v$. Complex conjugation acts on $\Af(E)$ and on $\Aa(E)$
componentwise (on $\Aa(E)$: by complex conjugation at the infinite components; this is compatible with $E\to\Aa(E)$ since $\tau_v(\bar
x)=\overline{\tau_v(x)}$). For a matrix $X$ over one of these rings, $X^\sH$ is the conjugate transpose.

\begin{definition}[Step]\label{p8:bc:def:step}
A \emph{step} is a pair $(E'/E,\mu)$ where:
\begin{enumerate}[label=(S\arabic*)]
\item $E$ is a CM field with a CM type $(\tau_v)_v$, and $E$ contains a primitive root of unity of order $5040$;
\item $E'$ is a CM field, $E\subset E'$, and $E'/E$ is Galois of prime degree $p=[E':E]$; we fix $\sigma\neq1$ in $\Gal(E'/E)$, so that
$\Gal(E'/E)=\{1,\sigma,\dots,\sigma^{p-1}\}$;
\item some $c\in\cO_{E'}$ has $\operatorname{Tr}_{E'/E}(c)=1$;
\item $\mu\colon\Af(E)^\times\to\C^\times$ is a homomorphism with open kernel, trivial on $E^\times$, such that for $z\in\Af(E)^\times$
\[
\mu(z\bar z)=1\iff z\in E^\times\cdot\NmLK{E'}{E}\bigl(\Af(E')^\times\bigr).
\]
\end{enumerate}
$E'$ carries the CM type $(\tau'_u)_u$ \emph{over} $(\tau_v)$: for every infinite place $u$ of $E'$, $\tau'_u|_E=\tau_v$ for the place $v$ of $E$
below $u$ (such a type exists: extend each $\tau_v$ to $E'$ and take the places it induces). We put
$D_\mu=\{d\in\Af(E')^\times:\mu(\NmLK{E'}{E}d)=1\}$.
\end{definition}
(S3) is not used in this section; it enters the local matching (tame Hilbert~90), \S\ref{p8:bc:sec:derive}. From (S1) we use only two elements of
$\cO_E$: $i$ with $i^2=-1$, and $\omega=-(\zeta+\zeta^2+\zeta^4)$ for a primitive seventh root of unity $\zeta$. As in Part~IV
(\xlab{IV:gf:eq:omega}), $\bar i=-i$, $\omega+\bar\omega=1$ and $i\omega-\overline{i\omega}=i$ is a unit; the computation
there uses only $i,\zeta\in E$. The norm $\NmLK{E'}{E}$ on $\Af(E')$ is the extension of the norm form of $E'/E$ (\cref{p8:bc:lem:descent}(c)).

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace descent and adeles of extensions]\label{p8:bc:lem:descent}
Let $L/K$ be a finite extension of number fields.
\begin{enumerate}[label=(\alph*)]
\item $\Af(L)=\Af(K)\otimes_KL$, with $L$ and $\Af(K)$ embedded diagonally; the norm $\NmLK LK\colon\Af(L)\to\Af(K)$ is the extension of the
norm form, it is multiplicative, it is computed componentwise as $(\NmLK LKx)_v=\prod_{w\mid v}\NmLK{L_w}{K_v}(x_w)$, and
$\NmLK MK=\NmLK LK\circ\NmLK ML$ for $K\subset L\subset M$.
\item If $L/K$ is Galois of prime degree and $\sigma\neq1$ in $\Gal(L/K)$, then $\{x\in L:\sigma x=x\}=K$ and
$\{x\in\Af(L):\sigma x=x\}=\Af(K)$, $\sigma$ acting on $\Af(L)=\Af(K)\otimes_KL$ through the second factor. The same holds entrywise for matrices.
\item In particular, if $L$ is CM and $K=L^+$, then complex conjugation on $\Af(L)$ is $1\otimes(\text{conjugation})$, and its fixed points form
$\Af(L^+)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \cite[Ch.~IV, \S1, Thm.~1 and Cor.~1--3, pp.~62--64]{WeilBNT} gives, for the full adeles, an isomorphism $\Aa(K)\otimes_KL\cong\Aa(L)$
which is the identity on $L$, $\Aa(K)$-linear, and maps the factor $K_v\otimes_KL$ to $\prod_{w\mid v}L_w$ (Thm.~1(ii)); Cor.~3 computes trace and
norm componentwise. Restricting to the finite places gives the statement for $\Af$. Transitivity holds for the norm forms of fields
(\cite[Ch.~I, (2.6)(iii), p.~9]{Neukirch1999}: the norm is the product over the embeddings, and these compose), hence for their extensions,
which are given by the same polynomials. Multiplicativity likewise.
(b) $\Gal(L/K)$ has prime order, so it is generated by $\sigma$, and $L^\sigma=K$ by Galois theory. The action of $\sigma$ on $\Af(L)$ (the continuous
extension of $\sigma$ on $L$, mapping $L_w$ to $L_{\sigma w}$) is $\Af(K)$-linear and agrees with $1\otimes\sigma$ on $L$, which spans
$\Af(K)\otimes_KL$ over $\Af(K)$; so it is $1\otimes\sigma$. $\Af(K)$ is flat over $K$ (a field), so the kernel
of $1\otimes(\sigma-1)$ on $\Af(K)\otimes_KL$ is $\Af(K)\otimes_K\ker(\sigma-1)=\Af(K)\otimes_KK=\Af(K)$. (c) is (b) for $L/L^+$.
\end{proof}

\emph{Groups.} For a commutative ring $R$ with involution $x\mapsto\bar x$ let $\U_n(R)=\{g\in\GL_n(R):g^\sH g=1\}$. For a CM field $E$ put
\[
\Gamma_E=\U_n(E),\qquad G_f(E)=\U_n(\Af(E)),\qquad K_0(E)=G_f(E)\cap\GL_n(\Ohat_E),
\]
and let $j_E\colon\Gamma_E\to G_f(E)$ be the inclusion. This is the group of the standard definite space $I_n$ of Part~III,
Definition~\xlab{p3:def:space} ($J=1$, $x=1$; $\Gamma$ there is our $j_E(\Gamma_E)$). An \emph{open subgroup} $L$ of $G_f(E)$ is \emph{admissible} if
$L\subset K_0(E)$. For a step we have the maps
\[
\begin{gathered}\iota\colon\Gamma_E\to\Gamma_{E'},\quad \bcm\colon G_f(E)\to G_f(E'),\quad e=j_{E'}\colon\Gamma_{E'}\to G_f(E'),\\
\sigma\colon\Gamma_{E'}\to\Gamma_{E'},\quad \sigma\colon G_f(E')\to G_f(E'),\end{gathered}
\]
the first two induced by $E\subset E'$ (and $\Af(E)\subset\Af(E')$), the last two by applying $\sigma$ to the entries (they preserve unitarity
because $\sigma$ commutes with conjugation). They satisfy $e\circ\sigma=\sigma\circ e$, $e\circ\iota=\bcm\circ j_E$, $\sigma\circ\iota=\iota$,
$\sigma\circ\bcm=\bcm$, $\sigma^p=1$; $\iota$, $\bcm$, $e$ are injective; and by \cref{p8:bc:lem:descent}(b), every $\sigma$-fixed element of
$\Gamma_{E'}$ (resp.\ $G_f(E')$) lies in $\iota(\Gamma_E)$ (resp.\ $\bcm(G_f(E))$) (the preimage is unitary since $\iota$, $\bcm$ are injective and
commute with ${}^\sH$). Also $\bcm(g)\in K_0(E')\iff g\in K_0(E)$, as $\cO_{E'_u}\cap E_w=\cO_{E_w}$.

\emph{Twisted norms.} For a monoid $M$, a map $\tau\colon M\to M$ and $\delta\in M$ let $\mathrm N_\tau(\delta)=\delta\,\tau(\delta)\cdots
\tau^{p-1}(\delta)$ ($p$ factors, in this order). We write $\Nsig$ for $\tau=\sigma$ on $\Gamma_{E'}$ or $G_f(E')$, and on polynomials:
for $z\in\Af(E')[X]$, $\Nsig z=z\cdot z^\sigma\cdots z^{\sigma^{p-1}}$, $\sigma$ acting on the coefficients.

\begin{lemma}[\NumberTag{ABS}\enspace twisted norms]\label{p8:bc:lem:twnorm}
Let $\tau$ be an endomorphism of a group $G$ with $\tau^p=1$.
\begin{enumerate}[label=(\alph*)]
\item For $y,\delta\in G$: $\mathrm N_\tau(y^{-1}\delta\,\tau(y))=y^{-1}\mathrm N_\tau(\delta)\,y$.
\item For $\delta\in G$ and $\nu=\mathrm N_\tau(\delta)$: $\delta\,\tau(\nu)=\nu\,\delta$.
\item A homomorphism $h$ with $h\circ\tau=\tau'\circ h$ satisfies $h(\mathrm N_\tau\delta)=\mathrm N_{\tau'}(h\delta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The $i$-th factor of the left side is $\tau^i(y)^{-1}\tau^i(\delta)\tau^{i+1}(y)$; the product telescopes to $y^{-1}\mathrm N_\tau(\delta)\tau^p(y)$,
and $\tau^p(y)=y$. (b) $\delta\,\tau(\nu)=\delta\,\tau(\delta)\cdots\tau^{p-1}(\delta)\tau^p(\delta)=\nu\,\delta$. (c) is clear.
\end{proof}

\emph{Weights and forms.} We use the algebraic forms of Part~III, Definition~\xlab{p3:def:algform}, for the standard space $I_n$ over an arbitrary CM field with
CM type. A \emph{weight} $\lambda=(\lambda_v)_v$ of $E$ is a family, over the infinite places $v$, of a Young diagram and a determinant exponent;
$R_{\lambda_v}\colon\GL_n(\C)\to\GL(W_{\lambda_v})$ is the corresponding representation of Part~III (polynomial Schur module times a power of
$\det$), $W_\lambda=\bigotimes_vW_{\lambda_v}$, and
\[
\rho_\lambda(\gamma)=\bigotimes_vR_{\lambda_v}\bigl(\bar\tau_v(\gamma)\bigr)\qquad(\gamma\in\Gamma_E),\qquad \bar\tau_v:=\tau_v\circ(x\mapsto\bar x),
\]
the action through the conjugate at each place, as in Part~III. (Only two properties of $\rho_\lambda$ are used: it is a representation of $\Gamma_E$
on a finite-dimensional space, and it is a tensor product over $v$ of representations of $\GL_n(\C)$ composed with the ring homomorphisms
$\bar\tau_v$.)
The space $M_\lambda(E)$ of \emph{forms of weight $\lambda$} consists of the $\psi\colon G_f(E)\to W_\lambda$ whose stabiliser under right translation
is open and with $\psi(j_E(\gamma)g)=\rho_\lambda(\gamma)\psi(g)$ for $\gamma\in\Gamma_E$; $G_f(E)$ acts by $(R(h)\psi)(g)=\psi(gh)$, and for an open
subgroup $L$, $M_\lambda(E)^L$ is the space of $L$-fixed forms.
A \emph{test function at level $L$} is a function $\phi\colon G_f(E)\to\C$ that is invariant under $L$ on both sides ($\phi(khk')=\phi(h)$
for $k,k'\in L$) and supported on finitely many cosets $hL$; its \emph{Hecke operator} on $M_\lambda(E)^L$ is
\begin{equation}\label{p8:bc:eq:hecke}
(T_\phi\psi)(g)=\sum_{h\in G_f(E)/L}\phi(h)\,\psi(gh),
\end{equation}
which maps $M_\lambda(E)^L$ to itself: for $k\in L$, $(T_\phi\psi)(gk)=\sum_h\phi(k^{-1}h)\psi(gh)=(T_\phi\psi)(g)$, by the substitution
$h\mapsto kh$ and the left invariance.
(the formal proof phrases this as: $T$ is an endomorphism of the $L$-fixed vectors which is the action of an element $a$ of the group ring, and $\phi(g)$ is the sum of the coefficients of $a$ on the coset
$gL$; on $L$-fixed vectors this is \eqref{p8:bc:eq:hecke}.)

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace finiteness]\label{p8:bc:lem:finite}
Let $L\subset K$ be admissible open subgroups of $G_f(E)$. Then $j_E(\Gamma_E)$ is discrete in $G_f(E)$; $\Gamma_E\backslash G_f(E)/L$ is
finite; for every compact $C\subset G_f(E)$ the set $\{\gamma\in\Gamma_E:j_E(\gamma)\in C\}$ is finite, in particular every
$\Gamma_x=\{\gamma:j_E(\gamma)\in xLx^{-1}\}$ is finite; and $[K:L]<\infty$.
\end{lemma}
\begin{proof}
Let $C\subset G_f(E)$ be compact. $C$ is covered by finitely many cosets $hK_0(E)$, so there is a non-zero ideal $\mathfrak a$ of $\cO_E$ with
$C\subset\mathfrak a^{-1}M_n(\Ohat_E)$. If $j_E(\gamma)\in C$, the entries of $\gamma$ lie in $\mathfrak a^{-1}\Ohat_E\cap E=\mathfrak a^{-1}$. Since $\tau_v(\gamma)$
and $\bar\tau_v(\gamma)$ are unitary, every entry of $\gamma$ has absolute value $\le1$ under every embedding of $E$ (these are the $\tau_v$ and $\bar\tau_v$). $\mathfrak a^{-1}$ is a complete lattice in
Minkowski space (\cite[Ch.~I, (5.2), p.~31]{Neukirch1999}, applied to $d\mathfrak a^{-1}\subset\cO_E$ for a suitable $d\in\Z$), so only finitely many such
$\gamma$ exist (a lattice is discrete, \cite[Ch.~I, (4.2), p.~24]{Neukirch1999}). With $C=K_0(E)$ this shows that $j_E(\Gamma_E)$ is discrete. That $\Gamma_E\backslash G_f(E)/L$ is finite follows from \cite[Thm.~5.1, p.~19]{Borel1963}, which is stated for an arbitrary algebraic
matric group $G$ over a number field $k$ (\cite[1.1--1.2, pp.~6--7]{Borel1963}). Take $k=E^+$, choose $\theta\in\cO_E$ with
$\bar\theta=-\theta\neq0$, put $d=\theta^2\in E^+$, and let $G\subset\GL_{2n}$ consist of the matrices
$\bigl(\begin{smallmatrix}X_1&dX_2\\X_2&X_1\end{smallmatrix}\bigr)$ such that $X=X_1+\theta X_2$ satisfies $X^\sH X=1$, i.e.\
$X_1^{\mathsf T}X_1-dX_2^{\mathsf T}X_2=1$ and $X_1^{\mathsf T}X_2=X_2^{\mathsf T}X_1$ (polynomial equations over $E^+$). For every
commutative $E^+$-algebra $B$, $B\otimes_{E^+}E=B\oplus B\theta$ with conjugation $1\otimes(\bar{\ })$, and $X\mapsto
\bigl(\begin{smallmatrix}X_1&dX_2\\X_2&X_1\end{smallmatrix}\bigr)$ is an injective ring homomorphism $M_n(B\otimes_{E^+}E)\to M_{2n}(B)$;
it identifies $\U_n(B\otimes_{E^+}E)$ with the group of such matrices over $B$ (the image of a unitary $X$ is invertible, with inverse the
image of $X^\sH$). Hence $G_k=\Gamma_E$. Borel's adele group $G_\Aa$ is by definition the set of families
$(x_v)\in\prod_vG_{k_v}$ with $x_v\in G_{\mathfrak o_v}$ for almost all $v$, where $G_{\mathfrak o_v}$ consists of the elements with
coefficients in $\mathfrak o_v$ and determinant a unit (\cite[1.2 and p.~7]{Borel1963}); so $G_\Aa=G_\infty\times G'$ with
$G_\infty=\prod_{v\mid\infty}G_{k_v}$ and $G'$ the same restricted product over the finite places. A family $(x_v)_{v\nmid\infty}$ with
$x_v\in\GL_{2n}(k_v)$ lies in $\GL_{2n}(\Af(k))$ exactly when $x_v\in\GL_{2n}(\mathfrak o_v)$ for almost all $v$, and the equations of $G$
hold in $\Af(k)$ exactly when they hold in every component; so $G'$ is the group of matrices of $G$ over $B=\Af(k)$, which by the
identification above and \cref{p8:bc:lem:descent}(a),(c) is $\U_n(\Af(E))=G_f(E)$, the finite part of the principal adele of
$\gamma\in G_k$ being $j_E(\gamma)$. Borel's $G_\Aa^\infty$ is $G_\infty\times U_0$ (\cite[p.~7]{Borel1963}), where
$U_0=\prod_{v\nmid\infty}G_{\mathfrak o_v}$ is the set of $g=X_1+\theta X_2\in G_f(E)$ with $X_1,X_2$ over $\Ohat_k$ (the determinant
condition is then automatic, since $g^{-1}=g^\sH=X_1^{\mathsf T}-\theta X_2^{\mathsf T}$ has the same property). By 5.1, and after
$x\mapsto x^{-1}$, there are finitely many double cosets $G_k\,x\,G_\Aa^\infty$. If $(1,x)\in G_k(1,x')G_\Aa^\infty$ with
$x,x'\in G_f(E)$, then $x\in\Gamma_Ex'U_0$ (compare finite components); so $\Gamma_E\backslash G_f(E)/U_0$ is finite. Since
$\theta\in\cO_E$ and $g^{-1}=g^\sH$, $U_0\subset K_0(E)$; and $U_0$ is closed in $K_0(E)$, being the set where $X_1=(g+\bar g)/2$ and
$X_2=(g-\bar g)/(2\theta)$ have entries in $\Ohat_k=\Af(k)\cap\Ohat_E$. So $U_0$ is compact, and $U=U_0\cap L$, open in $U_0$, has finite
index in $U_0$. Each $\Gamma_ExU_0$ is the union of the at most $[U_0:U]$ sets $\Gamma_ExuU$ ($u\in U_0/U$), so
$\Gamma_E\backslash G_f(E)/U$ is finite, and so is its quotient $\Gamma_E\backslash G_f(E)/L$. $K$ is compact (closed in
$K_0(E)$) and $L$ open, so $[K:L]<\infty$.
\end{proof}

\subsection{Step A: the twisted trace on a definite group as a finite sum}\label{p8:bc:sec:A}

In this subsection $E$ is any CM field with CM type, $\lambda$ a weight, $\rho=\rho_\lambda$, $W=W_\lambda$, $M=M_\lambda(E)$, $\Gamma=\Gamma_E$,
$j=j_E$, $G_f=G_f(E)$.

\begin{definition}[twist data]\label{p8:bc:def:twist}
\emph{Twist data} $(\theta,\tau,s)$ consist of an automorphism $\theta$ of the topological group $G_f$ (continuous with continuous inverse), an
automorphism $\tau$ of $\Gamma$ with $j(\tau\gamma)=\theta(j\gamma)$, and $s\in\End(W)$ with $s\,\rho(\gamma)=\rho(\tau\gamma)\,s$ for all $\gamma$.
The \emph{twist} is $t\psi=s\circ\psi\circ\theta^{-1}$.
\end{definition}

\begin{proposition}[\NumberTag{AUT}\enspace twisted trace formula]\label{p8:bc:prop:twtrace}
Let $(\theta,\tau,s)$ be twist data, and let $L\subset K$ be admissible open subgroups with $\theta(L)=L$.
\begin{enumerate}[label=(\alph*)]
\item $t$ maps $M$ to $M$ and $M^L$ to $M^L$, and $t\,R(g)=R(\theta g)\,t$.
\item $M^L$ is finite-dimensional. Let $x_c$ ($c\in\mathcal C=\Gamma\backslash G_f/L$) be representatives and
$w_c=1/\#\Gamma_{x_c}$, $\Gamma_{x}=\{\gamma:j(\gamma)\in xLx^{-1}\}$. For every test function $\phi$ at level $L$,
\begin{equation}\label{p8:bc:eq:twtrace}
\tr\bigl(T_\phi\circ t\,\big|\,M^L\bigr)=\sum_{c\in\mathcal C}w_c\sum_{\gamma\in\Gamma}\phi\bigl(x_c^{-1}j(\gamma)\,\theta(x_c)\bigr)\,\tr\bigl(\rho(\gamma)s\bigr),
\end{equation}
with finitely many non-zero terms.
\item For every $y\in G_f$: $\sum_{c\in\mathcal C}w_c\,\#\{\gamma\in\Gamma:j(\gamma)x_c\in yK\}=[K:L]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $\psi\in M$ is fixed by an open $U$ under right translation, $t\psi$ is fixed by the open $\theta(U)$:
$(t\psi)(g\theta(u))=s\psi(\theta^{-1}(g)u)=(t\psi)(g)$. Equivariance: $(t\psi)(j(\gamma)g)=s\psi(j(\tau^{-1}\gamma)\theta^{-1}g)=s\rho(\tau^{-1}\gamma)\psi(\theta^{-1}g)
=\rho(\gamma)(t\psi)(g)$, using $j(\tau^{-1}\gamma)=\theta^{-1}(j\gamma)$ and $s\rho(\tau^{-1}\gamma)=\rho(\gamma)s$. The same computation with $u\in L=\theta(L)$ shows that $t$
preserves $M^L$, and $(t R(g)\psi)(x)=s\psi(\theta^{-1}(x)g)=s\psi(\theta^{-1}(x\theta(g)))=(R(\theta g)t\psi)(x)$.

(b) \emph{A projection formula.} For $c\in\mathcal C$ and $v\in W$ define $J_cv\colon G_f\to W$ by
$(J_cv)(g)=\sum_{\gamma\in\Gamma,\ j(\gamma)x_c\in gL}\rho(\gamma)v$, a finite sum by \cref{p8:bc:lem:finite} ($j(\gamma)\in gLx_c^{-1}$, a compact set). It lies
in $M^L$: right $L$-invariance is clear, and $\gamma\mapsto\gamma_0^{-1}\gamma$ matches the sums at $j(\gamma_0)g$ and at $g$, giving
$(J_cv)(j(\gamma_0)g)=\rho(\gamma_0)(J_cv)(g)$. For $\psi\in M^L$ and $g\in G_f$,
\begin{equation}\label{p8:bc:eq:proj}
\psi=\sum_{c\in\mathcal C}w_c\,J_c\bigl(\psi(x_c)\bigr).
\end{equation}
Indeed, if $j(\gamma)x_c\in gL$ then $\rho(\gamma)\psi(x_c)=\psi(j(\gamma)x_c)=\psi(g)$, so the right side at $g$ is
$\bigl(\sum_cw_c\#\{\gamma:j(\gamma)x_c\in gL\}\bigr)\psi(g)$. Only the class $c$ of $g$ contributes; write $g=j(\gamma_0)x_c\ell$ ($\ell\in L$). Then
$j(\gamma)x_c\in gL$ iff $j(\gamma_0^{-1}\gamma)\in x_cLx_c^{-1}$, so the number is $\#\Gamma_{x_c}=w_c^{-1}$ ($j$ is injective).
By \eqref{p8:bc:eq:proj}, $M^L$ is the image of $\bigoplus_cW$ under $(v_c)\mapsto\sum_cw_cJ_cv_c$, so it is finite-dimensional ($\mathcal C$ is
finite), and $\mathrm{id}_{M^L}=\sum_cw_c\,J_c\circ\mathrm{ev}_{x_c}$. Hence, with $\tr(AB)=\tr(BA)$,
\[
\tr(T_\phi t\,|\,M^L)=\sum_cw_c\tr\bigl(T_\phi tJ_c\,\mathrm{ev}_{x_c}\,\big|\,M^L\bigr)=\sum_cw_c\tr\bigl(\mathrm{ev}_{x_c}T_\phi tJ_c\,\big|\,W\bigr).
\]
For $v\in W$ and $x=x_c$, by \eqref{p8:bc:eq:hecke},
\[
\mathrm{ev}_xT_\phi tJ_cv=\sum_{h\in G_f/L}\phi(h)\,s\,(J_cv)\bigl(\theta^{-1}(xh)\bigr)=\sum_{h\in G_f/L}\phi(h)\sum_{\gamma:\ j(\gamma)x\in\theta^{-1}(xh)L}s\rho(\gamma)v.
\]
Applying $\theta$, the condition reads $j(\tau\gamma)\theta(x)\in xhL$ ($\theta(L)=L$), i.e.\ $hL=x^{-1}j(\tau\gamma)\theta(x)L$. So each $\gamma$ occurs for exactly one
coset $hL$, with coefficient $\phi(x^{-1}j(\tau\gamma)\theta(x))$, and $\mathrm{ev}_xT_\phi tJ_c=\sum_\gamma\phi(x^{-1}j(\tau\gamma)\theta(x))\,s\rho(\gamma)$. The sum is
finite: $\phi$ lives on finitely many cosets $hL$, and for each, $j(\tau\gamma)\in xhL\theta(x)^{-1}$ (compact) holds for finitely many $\tau\gamma$. Substitute
$\gamma'=\tau\gamma$ and use $s\rho(\tau^{-1}\gamma')=\rho(\gamma')s$; this gives \eqref{p8:bc:eq:twtrace}.

(c) $yK$ is the disjoint union of $[K:L]$ cosets $hL$. Each lies in a unique class $c$, and the cosets of class $c$ are the $j(\gamma)x_cL$; such a coset
lies in $yK$ iff $j(\gamma)x_c\in yK$ (as $L\subset K$). Two elements $\gamma,\gamma'$ give the same coset iff $\gamma^{-1}\gamma'\in\Gamma_{x_c}$. So the number
of cosets of class $c$ in $yK$ is $\#\{\gamma:j(\gamma)x_c\in yK\}/\#\Gamma_{x_c}$; summing over $c$ gives $[K:L]$.
\end{proof}
(the formal proof proves (c) through its change-of-level formula for class sums; the count above is a direct argument.)

\subsection{Step B: double counting of moves}\label{p8:bc:sec:B}

\begin{definition}[sample totals]\label{p8:bc:def:sample}
Let $P$ be a set, $F\colon P\to\C$, and for $x,y\in P$ let $\mathcal M(x,y)$ be a finite set (the \emph{moves from $x$ to $y$}). A pair $(a,c_{\mathrm{tot}})\in\C^2$ is a
\emph{sample total} for $(P,F,\mathcal M)$ if there is a finitely supported $w\colon P\to\C$ with $a=\sum_xw(x)F(x)$ and
$\sum_xw(x)\,\#\mathcal M(x,y)=c_{\mathrm{tot}}$ for every $y\in P$ with the property: $F(x)\neq0$ for every $x$ with $\mathcal M(x,y)\neq\emptyset$.
\end{definition}
(the formal proof allows infinite move sets and counts them as $0$; in our applications all move sets are finite, \cref{p8:bc:cor:sample}.)

\begin{corollary}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace the traces are sample totals]\label{p8:bc:cor:sample}
In the setting of \cref{p8:bc:prop:twtrace}, let $P=G_f\times\Gamma$, $F(x,\gamma)=\phi(x^{-1}j(\gamma)\theta(x))\tr(\rho(\gamma)s)$ and, for $p=(p_1,p_2)$,
$q=(q_1,q_2)$,
\[
\mathcal M(p,q)=\{g\in\Gamma:\ q_1^{-1}j(g)p_1\in K,\ g^{-1}q_2\,\tau(g)=p_2\}.
\]
These sets are finite, and $\bigl(\tr(T_\phi t\,|\,M^L),[K:L]\bigr)$ is a sample total for $(P,F,\mathcal M)$.
\end{corollary}
\begin{proof}
Finiteness: $j(g)\in q_1Kp_1^{-1}$, compact (\cref{p8:bc:lem:finite}). Take $w(x_c,\gamma)=w_c$ for the finitely many $(c,\gamma)$ with $F(x_c,\gamma)\neq0$, and
$w=0$ elsewhere; then $\sum w F$ is \eqref{p8:bc:eq:twtrace}. Let $y=(y_1,y_2)$ be such that every $x$ with a move to $y$ has $F(x)\neq0$. For each $c$ and
each $g\in\Gamma$ with $y_1^{-1}j(g)x_c\in K$, $g$ is a move from $(x_c,g^{-1}y_2\tau(g))$ to $y$, so this pair has $F\neq0$ and carries the weight $w_c$.
Hence $\sum_xw(x)\#\mathcal M(x,y)=\sum_cw_c\#\{g:j(g)x_c\in y_1K\}=[K:L]$ by \cref{p8:bc:prop:twtrace}(c).
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace double counting]\label{p8:bc:lem:dc}
Let $(a,c_{\mathrm{tot}})$ be a sample total for $(P,F,\mathcal M)$ and $(b,d)$ one for $(Q,F',\mathcal N)$. Let $m\colon P\to Q$ and $S\subset P$ be such that
\begin{enumerate}[label=(\roman*)]
\item $F(x)=0$ for $x\notin S$;
\item $F'(y)=F(x)$ whenever $x\in S$ and $\mathcal N(y,m(x))\neq\emptyset$;
\item for every $y\in Q$ with $F'(y)\neq0$ there are $z\in P$ and a map $J$ such that for every $x\in P$, $J$ maps $\mathcal M(x,z)$ bijectively onto
$\mathcal N(y,m(x))$ if $x\in S$, and $\mathcal M(x,z)=\emptyset$ if $x\notin S$.
\end{enumerate}
Then $b\,c_{\mathrm{tot}}=d\,a$.
\end{lemma}
\begin{proof}
Let $w$, $u$ be the weights of the two totals, and write $\mathcal N_S(y,x)=\mathcal N(y,m(x))$ if $x\in S$ and $=\emptyset$ otherwise.
\emph{Claim 1:} $F'(y)\,c_{\mathrm{tot}}=F'(y)\sum_xw(x)\#\mathcal N_S(y,x)$ for every $y$. If $F'(y)=0$ both sides vanish. Otherwise take $z,J$ from (iii). If
$\mathcal M(x,z)\neq\emptyset$ then $x\in S$ and a move maps to an element of $\mathcal N(y,m(x))$, so $F(x)=F'(y)\neq0$ by (ii); hence $z$ satisfies the
condition of \cref{p8:bc:def:sample} and $c_{\mathrm{tot}}=\sum_xw(x)\#\mathcal M(x,z)=\sum_xw(x)\#\mathcal N_S(y,x)$.
\emph{Claim 2:} $d\,F(x)=F(x)\sum_yu(y)\#\mathcal N(y,m(x))$ for every $x$. If $F(x)=0$ this is trivial; otherwise $x\in S$ by (i), every $y$ with a move to
$m(x)$ has $F'(y)=F(x)\neq0$ by (ii), and the definition of $(b,d)$ at $m(x)$ applies.
\emph{Claim 3:} $F'(y)\#\mathcal N_S(y,x)=F(x)\#\mathcal N(y,m(x))$. If $x\in S$ and $\mathcal N(y,m(x))\neq\emptyset$ this is (ii); if it is empty both sides are $0$; if
$x\notin S$ both sides are $0$ by (i).
Now $bc_{\mathrm{tot}}=\sum_yu(y)F'(y)c_{\mathrm{tot}}=\sum_y\sum_xu(y)w(x)F'(y)\#\mathcal N_S(y,x)=\sum_x\sum_yw(x)u(y)F(x)\#\mathcal N(y,m(x))=\sum_xw(x)\,dF(x)=da$.
\end{proof}

\subsection{Step C: base change of weights and the twisted character}\label{p8:bc:sec:C}

\begin{definition}[base change of weights]\label{p8:bc:def:bcweight}
For a step and a weight $\lambda$ of $E$, $\bcm\lambda$ is the weight of $E'$ with $(\bcm\lambda)_u=\lambda_v$ for $v$ the place below $u$. We write
$\rho'=\rho_{\bcm\lambda}$ (for the CM type of $E'$ over that of $E$), $W'=W_{\bcm\lambda}$, $M'=M_{\bcm\lambda}(E')$.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace tensor induction]\label{p8:bc:lem:tensorind}
For a step and a weight $\lambda$ of $E$ there is $s\in\End(W')$ such that
\begin{enumerate}[label=(\alph*)]
\item $s\,\rho'(\delta)=\rho'(\sigma\delta)\,s$ for all $\delta\in\Gamma_{E'}$;
\item if $\delta\in\Gamma_{E'}$ and $\gamma\in\Gamma_E$ satisfy $\Nsig(\delta)=\iota(\gamma)$, then $\tr(s\rho'(\delta))=\tr\rho_\lambda(\gamma)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix an infinite place $v$ of $E$ and an embedding $\varphi_v\colon E'\to\C$ extending $\bar\tau_v$. The embeddings of $E'$ extending $\bar\tau_v$ are
$\varphi_v\circ\sigma^l$, $0\le l<p$, and they are distinct ($\sigma^l\neq1$ for $0<l<p$, $\varphi_v$ injective). For a place $u$ of $E'$ above $v$, $\bar\tau'_u$
extends $\bar\tau_v$ (\cref{p8:bc:def:step}, and conjugation commutes with $E\subset E'$), so $\bar\tau'_u=\varphi_v\circ\sigma^{l(u)}$ for a unique $l(u)$. The map
$u\mapsto l(u)$ from the places above $v$ to $\Z/p$ is injective ($\tau'_u$ induces $u$) and both sets have $p$ elements ($E$ and $E'$ are totally complex,
so $v$ has $[E':E]$ places above it). Reindexing the tensor factors of $W'$ accordingly,
\[
W'=\bigotimes_v\bigotimes_{l\in\Z/p}W_{\lambda_v},\qquad \rho'(\delta)=\bigotimes_v\bigotimes_lA_{v,l}(\delta),\qquad A_{v,l}(\delta)=R_{\lambda_v}\bigl(\varphi_v(\sigma^l\delta)\bigr),
\]
where $\varphi_v(\cdot)$ is applied to the entries. Note $A_{v,l}(\sigma\delta)=A_{v,l+1}(\delta)$, indices mod $p$ (as $\sigma^p=1$). Let $s$ be the operator
that shifts the factors: $s\bigl(\bigotimes_v\bigotimes_lw_{v,l}\bigr)=\bigotimes_v\bigotimes_lw_{v,l+1}$ (the vector in slot $l$ of the image is the vector of slot $l+1$).
(a) In slot $l$, $s\rho'(\delta)$ puts $A_{v,l+1}(\delta)w_{v,l+1}$ and $\rho'(\sigma\delta)s$ puts $A_{v,l}(\sigma\delta)w_{v,l+1}$; these agree.
(b) Both $s$ and $\rho'(\delta)$ are tensor products over $v$, so $\tr(s\rho'(\delta))=\prod_v\tr(s_v\circ\bigotimes_lA_{v,l})$. Fix $v$, a basis $(e_i)$ of
$W_{\lambda_v}$ and write $A_l=A_{v,l}(\delta)$. The coefficient of $e_{i_0}\otimes\dots\otimes e_{i_{p-1}}$ in $s_v(\bigotimes_lA_le_{i_l})$ is
$\prod_l(A_{l+1})_{i_l,i_{l+1}}$, so
\[
\tr\Bigl(s_v\circ\bigotimes_lA_l\Bigr)=\sum_{i_0,\dots,i_{p-1}}\prod_{l\in\Z/p}(A_{l+1})_{i_li_{l+1}}=\tr(A_1A_2\cdots A_{p-1}A_0)=\tr(A_0A_1\cdots A_{p-1}).
\]
And $A_0A_1\cdots A_{p-1}=R_{\lambda_v}(\varphi_v(\delta\,\sigma\delta\cdots\sigma^{p-1}\delta))=R_{\lambda_v}(\varphi_v(\iota\gamma))=R_{\lambda_v}(\bar\tau_v(\gamma))$. Taking the product over
$v$ gives $\tr\rho_\lambda(\gamma)$.
\end{proof}
(the formal proof's operator rotates in the other direction in its indexing; the two properties are the same.)

\subsection{Root quotients, norm roots and matching pairs}\label{p8:bc:sec:roots}

Let $R$ be a commutative ring with involution $x\mapsto\bar x$ (here $E'$, $\Af(E')$, or the adeles of a CM field). For $\gamma\in\U_n(R)$,
$\gamma^{-1}=\gamma^\sH$ commutes with $\gamma$, so for polynomials $z,w\in R[X]$ the matrices $z(\gamma)$, $w(\gamma)$, $z(\gamma)^\sH=\bar z(\gamma^\sH)$, $w(\gamma)^\sH$
all commute ($\bar z$: conjugated coefficients).

\begin{definition}[root quotients]\label{p8:bc:def:rq}
For $\gamma\in\U_n(R)$ and $z\in R[X]$, a matrix $a\in M_n(R)$ is a \emph{root quotient of $z$ at $\gamma$}, written $a\in\RQ(\gamma,z)$, if
$a\,z(\gamma)^\sH=z(\gamma)$.
\end{definition}

\begin{lemma}[\NumberTag{ABS}\enspace calculus of root quotients]\label{p8:bc:lem:rq}
Let $\gamma,\gamma'\in\U_n(R)$, $z,w\in R[X]$.
\begin{enumerate}[label=(\alph*)]
\item If $z(\gamma)$ is invertible, $\RQ(\gamma,z)$ consists of exactly one element, $z(\gamma)(z(\gamma)^\sH)^{-1}$, and it is unitary.
\item If $c\in\U_n(R)$, $\gamma c=c\gamma'$ and $a\in\RQ(\gamma',z)$, then $cac^{-1}\in\RQ(\gamma,z)$.
\item If $f\colon R\to R_1$ is a ring homomorphism commuting with the involutions and $a\in\RQ(\gamma,z)$, then $f(a)\in\RQ(f(\gamma),z^f)$.
\item If $a\in\RQ(\gamma,z)$ and $b\in\RQ(\gamma,w)$, then $ab\in\RQ(\gamma,zw)$.
\item Let $\sigma$ be a ring endomorphism of $R$ commuting with the involution, $\sigma^p=1$, acting entrywise on $\U_n(R)$ and on coefficients.
Suppose $\gamma\in\RQ(\gamma,\Nsig z)$, $c\in\U_n(R)$ with $\gamma c=c\,\sigma(\gamma)$, $a\in\RQ(\gamma,z)\cap\U_n(R)$, and $z(\gamma)$ invertible. Then
$\Nsig(c)=\gamma\,\Nsig(a^{-1}c)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $a\,z(\gamma)^\sH=z(\gamma)$ forces $a=z(\gamma)(z(\gamma)^\sH)^{-1}$. With $Z=z(\gamma)$: $a^\sH a=Z^{-1}Z^\sH Z(Z^\sH)^{-1}=1$ since $Z$ and $Z^\sH$ commute.
(b) $cz(\gamma')c^{-1}=z(\gamma)$, and $c^{-1}=c^\sH$, so $cac^{-1}z(\gamma)^\sH=cac^{-1}\,c\,z(\gamma')^\sH c^{-1}=c\,z(\gamma')c^{-1}=z(\gamma)$.
(c) Apply $f$ to the identity. (d) $ab(zw)(\gamma)^\sH=a\,b\,w(\gamma)^\sH z(\gamma)^\sH=a\,w(\gamma)z(\gamma)^\sH=a\,z(\gamma)^\sH w(\gamma)=z(\gamma)w(\gamma)$.
(e) Write $\mathrm N^q(\cdot)$ for the product of the first $q$ factors of the twisted norm, of an element or of a polynomial. We show by induction on $q$
that $\mathrm N^qz(\gamma)$ is invertible and $Q_q:=\mathrm N^q(c)\,\mathrm N^q(a^{-1}c)^{-1}\in\RQ(\gamma,\mathrm N^qz)$. For $q=0$, $Q_0=1\in\RQ(\gamma,1)$.
Since $\mathrm N^{q+1}(y)=y\,\sigma(\mathrm N^q(y))$,
\[
Q_{q+1}=c\,\sigma(\mathrm N^qc)\,\sigma(\mathrm N^q(a^{-1}c))^{-1}c^{-1}a=c\,\sigma(Q_q)\,c^{-1}\,a .
\]
By (c), $\sigma(Q_q)\in\RQ(\sigma\gamma,(\mathrm N^qz)^\sigma)$; by (b) with $\gamma c=c\sigma(\gamma)$, $c\sigma(Q_q)c^{-1}\in\RQ(\gamma,(\mathrm N^qz)^\sigma)$; by (d), $Q_{q+1}\in\RQ(\gamma,(\mathrm
N^qz)^\sigma z)=\RQ(\gamma,\mathrm N^{q+1}z)$. Invertibility: $(\mathrm N^qz)^\sigma(\gamma)=c\,\sigma\bigl((\mathrm N^qz)(\gamma)\bigr)c^{-1}$ is invertible. For $q=p$:
$Q_p$ and $\gamma$ both lie in $\RQ(\gamma,\Nsig z)$, so $Q_p=\gamma$ by (a), i.e.\ $\Nsig(c)=\gamma\Nsig(a^{-1}c)$.
\end{proof}

For a polynomial $P$ over a field let $\rad P$ be the product of its distinct monic irreducible factors.

\begin{lemma}[\NumberTag{ABS}\enspace two facts on characteristic polynomials]\label{p8:bc:lem:charpoly}
The following characteristic-polynomial identities hold.
\begin{enumerate}[label=(\alph*)]
\item For a commutative ring $R$, $A\in M_n(R)$ and $f\in R[X]$, the characteristic polynomial $\charp_A$ divides $\charp_{f(A)}(f)$ in $R[X]$. In particular,
if $f(A)=0$ then $\charp_A\mid f^n$.
\item If $N\in M_n(E)$, $E$ a CM field, satisfies $NN^\sH=N^\sH N$ (e.g.\ $N\in\U_n(E)$), then $(\rad\charp_N)(N)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Consider the generic case: $R_0=\Z[a_{kl},f_0,\dots,f_d]$ (indeterminates), $A_0=(a_{kl})$, $f_0=\sum f_iX^i$. Over an algebraic closure of the fraction
field of the domain $R_0$, $\charp_{A_0}=\prod_k(X-\alpha_k)$ and $\charp_{f(A_0)}=\prod_k(X-f(\alpha_k))$ (triangularise $A_0$), so
$\charp_{f(A_0)}(f)=\prod_k(f-f(\alpha_k))$ is divisible by $\prod_k(X-\alpha_k)$. Division by the monic $\charp_{A_0}$ is possible in $R_0[X]$ and the
remainder, which is $0$, is unique; specialising $R_0\to R$ gives the claim (the remainder of a division by a monic polynomial commutes with ring
homomorphisms). If $f(A)=0$, $\charp_{f(A)}=X^n$.
(b) $Y=(\rad\charp_N)(N)$ is nilpotent ($\charp_N$ divides a power of its radical, and $\charp_N(N)=0$), and commutes with $Y^\sH$ (a polynomial in
$N^\sH$). So $Y^\sH Y$ is nilpotent and $\tr(Y^\sH Y)=0$. For an embedding $\psi\colon E\to\C$, $\psi(\tr Y^\sH Y)=\sum_{k,l}|\psi(Y_{kl})|^2$ (as
$\psi(\bar x)=\overline{\psi(x)}$), so $Y=0$.
\end{proof}

\begin{definition}[norm roots and matching pairs]\label{p8:bc:def:match}
Let $(E'/E,\mu)$ be a step. For $P\in\Af(E')[X]$, a \emph{norm root} for $P$ is $z\in\Af(E')[X]$ such that, if some $\gamma\in G_f(E')$ has
$\charp_\gamma=P$, then
\begin{enumerate}[label=(NR\arabic*)]
\item for every $m\ge1$ and $A\in M_m(\Af(E'))$ with $P(A)=0$: $\det z(A)\in D_\mu$;
\item for every $\gamma\in G_f(E')$ with $\charp_\gamma=P$: $\gamma\in\RQ(\gamma,\Nsig z)$.
\end{enumerate}
Let $K$ be a subgroup of $G_f(E')$. Functions $f\colon G_f(E)\to\C$ and $\phi\colon G_f(E')\to\C$ form a \emph{matching pair at level $K$} if
\begin{enumerate}[label=(MP\arabic*)]
\item $\phi(k^{-1}\delta\,\sigma(k))=\phi(\delta)$ for $k\in K$, $\delta\in G_f(E')$;
\item for every $P$ with $P^\sigma=P$ that is the characteristic polynomial of some $\bcm(g)$ with $f(g)\neq0$ or of some $\Nsig(\delta)$ with $\phi(\delta)\neq0$, there
is a norm root $z$ for $P$ such that for all $\gamma,a\in G_f(E')$ with $\charp_\gamma=P$ and $a\in\RQ(\gamma,z)$:
\begin{enumerate}[label=(\roman*)]
\item $f(g)=\phi(a)$ for every $g$ with $\bcm(g)=\gamma=\Nsig(a)$;
\item $a^{-1}\delta\in K$ for every $\delta$ with $\Nsig(\delta)=\gamma$ and $\phi(\delta)\neq0$.
\end{enumerate}
\end{enumerate}
\end{definition}
(the formal proof's definition carries an extra element $u$ of the adeles, the indicator of a set of places, so that matching pairs at disjoint sets of places can
be multiplied. The trace identity uses $u=1$, which is the definition above.)
The matching condition takes the place of the comparison of (twisted) orbital integrals in the literature. (MP2)(i) compares $f$ at $\gamma$ with $\phi$ at a
root quotient $a$ of $z$ at $\gamma$. Root quotients serve as inverses of the twisted norm: after the global correction of \cref{p8:bc:thm:root}, the
rational root quotient $A(\nu)^{-1}$ constructed in the proof of \cref{p8:bc:thm:tti} has twisted norm $\nu$ (step (C1) there).

\subsection{Class field theory used}\label{p8:bc:sec:cft}

For a number field $K$, $I_K$ is its idele group and, for a finite abelian extension $L/K$, $(\,\cdot\,,L/K)\colon I_K\to\Gal(L/K)$ is the norm
residue symbol of global class field theory \cite[Ch.~VI, \S5]{Neukirch1999}. For $a\in\Af(K)^\times$ we write $(a,L/K)$ for the symbol of the idele
with component $1$ at the infinite places and $a$ at the finite places.

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace cited items]\label{p8:bc:lem:cft}
Let $L/K$ be a finite extension of number fields.
\begin{enumerate}[label=(CFT\arabic*)]
\item \textup{(Hasse's norm theorem.)} If $L/K$ is cyclic, an element of $K^\times$ which is a norm in every completion $L_{\mathfrak P}/K_{\mathfrak p}$ is a norm from
$L^\times$ \cite[Ch.~VI, (4.5), p.~384]{Neukirch1999}.
\item \textup{(Ideles of a cyclic extension.)} If $L/K$ is cyclic, $H^{-1}(\Gal(L/K),I_L)=1$, and an idele of $K$ is the norm of an idele of $L$ if and only if
each of its components is a local norm \cite[Ch.~VI, (3.2), p.~374, and the two consequences stated after its proof, p.~375]{Neukirch1999}.
\item \textup{(Artin reciprocity.)} If $L/K$ is abelian, $(\,\cdot\,,L/K)$ is surjective with kernel $K^\times\NmLK LK(I_L)$
\cite[Ch.~VI, (5.5), p.~391]{Neukirch1999}; for $K\subset K'$ and abelian $L'/K'$ with $L\subset L'$,
$(a,L'/K')|_L=(\NmLK{K'}{K}a,L/K)$ \cite[Ch.~IV, (6.4), p.~302]{Neukirch1999} (applied to the class formation of idele classes, Ch.~VI, \S5); and the
symbol is compatible with the local symbols \cite[Ch.~VI, (5.6), p.~391]{Neukirch1999}; at a real place $v$ that becomes complex in $L$, the local
symbol of $-1$ is complex conjugation (proof of (5.6), p.~392).
\end{enumerate}
\end{lemma}

Here $H^{-1}$ is the Tate group $\{a:\NmLK LKa=1\}/I_G I_L$; for $G=\Gal(L/K)$ cyclic with generator $g$ the augmentation ideal is generated by $g-1$,
so (CFT2) says: \emph{if $u\in I_L$ has $\NmLK LKu=1$, then $u=g(c)/c$ for some $c\in I_L$.}

\begin{lemma}[\NumberTag{ALG}\enspace consequences for finite ideles]\label{p8:bc:lem:cftf}
The following consequences for finite ideles hold.
\begin{enumerate}[label=(\alph*)]
\item Let $L/K$ be cyclic with group generated by $g$, $K$ totally complex. If $a\in\Af(K)^\times$ has $(a,L/K)=1$, then $a=x\,\NmLK LK(y)$ with $x\in K^\times$,
$y\in\Af(L)^\times$; conversely such elements have trivial symbol. If $u\in\Af(L)^\times$ has $\NmLK LKu=1$, then $u=c/g(c)$ for some $c\in\Af(L)^\times$. If
$k\in K^\times$ equals $\NmLK LK(t)$ for some $t\in\Af(L)^\times$, then $k\in\NmLK LK(L^\times)$.
\item Let $L$ be a CM field and $t\in\Af(L)^\times$ with $\bar t=t$. Then $t=a\,w\bar w$ with $a\in L^\times$, $w\in\Af(L)^\times$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $(a,L/K)=1$, the idele $(1,a)$ lies in $K^\times\NmLK LK(I_L)$ by (CFT3); compare finite components. Conversely, for $x\in K^\times$, $y\in\Af(L)^\times$
choose $y_\infty\in\prod_{w\mid\infty}L_w^\times$ with $\NmLK LK(y_\infty)=x^{-1}$ at the infinite places (they are complex, and so are the places above them;
the local norm $L_w=\C\to K_v=\C$ is the identity, so put $x_v^{-1}$ at one place above $v$ and $1$ at the others); then $(1,xN(y))=x\NmLK LK(y_\infty,y)$ has
trivial symbol. For the second claim apply (CFT2) to the idele $(1,u^{-1})$: $u^{-1}=g(c')/c'$, and $c=c'_f$ (the finite part; $g$ preserves the set of
infinite places). For the third: the idele $k$ has finite components $(\NmLK LKt)_v=\prod_{w\mid v}\NmLK{L_w}{K_v}(t_w)$ (\cref{p8:bc:lem:descent}(a)), which
lie in the common local norm group $\NmLK{L_w}{K_v}(L_w^\times)$ (the $L_w$, $w\mid v$, are conjugate under $\Gal(L/K)$); at the complex places every element
is a norm. By (CFT1), $k$ is a norm from $L^\times$.
(b) By \cref{p8:bc:lem:descent}(c), $t\in\Af(L^+)^\times$. $L/L^+$ is quadratic with non-trivial element $c$, and every real place of $L^+$ becomes complex in
$L$. If $(t,L/L^+)=1$ put $\beta=(1,t)$; otherwise let $\beta$ have component $-1$ at one real place, $1$ at the other infinite places and $t$ at the finite
places. In both cases $(\beta,L/L^+)=1$ by (CFT3) (the local symbol of $-1$ at the real place is $c$). So $\beta=a\,\NmLK L{L^+}(y)$, $a\in(L^+)^\times$,
$y\in I_L$, and at the finite places $t=a\,y_f\bar y_f$ ($\NmLK{L}{L^+}x=x\bar x$, \cref{p8:bc:lem:descent}(a)).
\end{proof}
(the formal proof proves the norm theorem through the Albert--Brauer--Hasse--Noether theorem and reciprocity in its own class field theory; we cite Neukirch. In
(a) the hypothesis ``$K$ totally complex'' replaces the formal proof's ``totally positive'' conditions, which are empty for such $K$; this is the only case used.)

\begin{lemma}[\NumberTag{ALG}]\label{p8:bc:lem:selfadj}
The following self-adjointness facts hold.
\begin{enumerate}[label=(\alph*)]
\item Let $L$ be a CM field, $x\in L$, $N\in\Af(L)$ with $N=x\bar N$. Then $yN$ is fixed by conjugation for some $y\in L^\times$.
\item Let $E\subset L$ be CM fields and $g\in\operatorname{Aut}_E(L)$. Then the fixed field $K=L^{\langle g\rangle}$ is a CM field containing $E$, stable under conjugation.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Choose $\zeta\in L$ with $\zeta+x\bar\zeta\neq0$: $\zeta=1$ if $x\neq-1$; if $x=-1$, any $\zeta\notin L^+$. Put $y=\bar\zeta+\bar x\zeta\neq0$. From $N=x\bar N$, $\bar N=\bar xN$,
so $yN=\bar\zeta N+\zeta\bar N$, which is conjugation-invariant.
(b) $g$ commutes with conjugation (\S\ref{p8:bc:sec:notation}), so $K$ is stable. $K\supset E$ is totally imaginary, conjugation is non-trivial on $K$, and
every embedding of $K$ extends to $L$, so $\psi(\bar x)=\overline{\psi(x)}$ on $K$; the fixed field of conjugation in $K$ is totally real of index $2$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace Hasse principle for ideles in one CM field]\label{p8:bc:prop:idelehasse}
Let $(E'/E,\mu)$ be a step, $L\supset E'$ a CM field with $L=E'(x)$, and $g\in\operatorname{Aut}_E(L)$ with $g(x)=x$, of order $m$. Let $u\in\Af(L)^\times$ with
$\mu(\NmLK LEu)=1$ and suppose $N:=\prod_{i<m}g^i(u)$ satisfies $N=x\bar N$. Then there are $z\in L^\times$ and $c\in\Af(L)^\times$ such that
$\bar c\,z\,u\,g(c)$ is fixed by conjugation.
\end{proposition}
\begin{proof}
Let $K=L^{\langle g\rangle}$; it is CM, contains $E$ and $x$ (\cref{p8:bc:lem:selfadj}(b)), and $L/K$ is cyclic with group generated by $g$, of order $m$.
$N=\NmLK LK(u)\in\Af(K)$ (\cref{p8:bc:lem:descent}(a): the norm is the product of the conjugates, a polynomial identity on $L$ extended to $\Af(L)$).
By \cref{p8:bc:lem:selfadj}(a) (in $K$) there is $y\in K^\times$ with $yN$ conjugation-invariant, and by \cref{p8:bc:lem:cftf}(b), $yN=a\,w\bar w$ with
$a\in K^\times$, $w\in\Af(K)^\times$.

\emph{$w$ is a norm up to $K^\times$.} By transitivity of norms, $\NmLK KE(w)\overline{\NmLK KE(w)}=\NmLK KE(w\bar w)=\NmLK KE(y/a)\cdot\NmLK LE(u)$ (norms commute with
conjugation), so $\mu$ of it is $1$ ($\mu$ kills $E^\times$ and $\NmLK LE(u)$). By (S4), $\NmLK KE(w)=b\,\NmLK{E'}E(v)$ with $b\in E^\times$, $v\in\Af(E')^\times$.
Let $\varphi=(w,L/K)\in\Gal(L/K)$. By (CFT3), applied to $E\subset K$ and the abelian extensions $E'/E$, $L/K$ with $E'\subset L$,
$\varphi|_{E'}=(\NmLK KEw,E'/E)=(b\NmLK{E'}Ev,E'/E)=1$. So $\varphi$ fixes $E'$ and $x\in K$, hence $L=E'(x)$: $(w,L/K)=1$. By \cref{p8:bc:lem:cftf}(a) ($K$ is totally
complex), $w=b'\NmLK LK(s)$ with $b'\in K^\times$, $s\in\Af(L)^\times$.

\emph{Conclusion.} Put $k=y/(ab'\bar b')\in K^\times$. Then $\NmLK LK(s\bar s/u)=\NmLK LK(s)\overline{\NmLK LK(s)}/N=(w\bar w)/(b'\bar b'N)=yN/(ab'\bar b'N)=k$.
By \cref{p8:bc:lem:cftf}(a), $k=\NmLK LK(z)$ with $z\in L^\times$, and then $z/(s\bar s/u)$ has norm $1$, so $z\,u/(s\bar s)=c/g(c)$ with $c\in\Af(L)^\times$. Thus
$z\,u\,g(c)=s\bar s\,c$ and $\bar c\,z\,u\,g(c)=(sc)\overline{(sc)}$ is conjugation-invariant.
\end{proof}

\subsection{Step E: the global root}\label{p8:bc:sec:E}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{LIN}\enspace the fields $E'(r)$]\label{p8:bc:lem:Lq}
Let $E'$ be a CM field, $P\in E'[X]$ the characteristic polynomial of some $\gamma'\in\U_n(E')$, $v\in E'[X]$ with $vX\equiv1\bmod P$, and $q$ a monic irreducible
factor of $P$. Let $L_q=E'[X]/(q)$ and $r$ the class of $X$.
\begin{enumerate}[label=(\alph*)]
\item $L_q$ is a CM field whose conjugation restricts to that of $E'$ and maps $r$ to $r^{-1}$.
\item $\theta_q\colon\Af(E')[X]\to\Af(L_q)$, $f\mapsto f(r)$, is surjective with kernel $q\cdot\Af(E')[X]$; $\theta_q(f)$ is the class of $f$ for $f\in E'[X]$;
and $\theta_q(\bar f\circ v)=\overline{\theta_q(f)}$.
\item For $f\in\Af(E')[X]$, $\NmLK{L_q}{E'}(\theta_qf)=\det f(A_q)$, where $A_q$ is the matrix of multiplication by $r$ on $\Af(L_q)$ in an $\Af(E')$-basis
coming from an $E'$-basis of $L_q$; and $P(A_q)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For an embedding $\psi\colon E'\to\C$, $\psi(\gamma')$ is unitary ($\psi$ commutes with conjugation), so all roots of $q^\psi$ have absolute value $1$. Hence for
every embedding $\Psi\colon L_q\to\C$, $\Psi(r)=\alpha$ with $|\alpha|=1$, and $\Psi(\bar q(r^{-1}))=\overline{q^{\Psi|_{E'}}(\alpha)}=0$ ($\bar\alpha=\alpha^{-1}$); so
$\bar q(r^{-1})=0$ and $\sum a_iX^i\mapsto\sum\bar a_ir^{-i}$ induces a ring endomorphism $c$ of $L_q$, with $\Psi\circ c=\overline\Psi$ for every $\Psi$ (check on $E'$
and on $r$). As $L_q\supset E'$ is totally imaginary and $c\ne1$, $L_q$ is CM with conjugation $c$.
(b) By \cref{p8:bc:lem:descent}(a), $\Af(L_q)=\Af(E')\otimes_{E'}E'[X]/(q)=\Af(E')[X]/(q)$, and $\theta_q$ is the quotient map. Conjugation on $\Af(L_q)$ is
conjugation on $\Af(E')$ tensor $c$ (conjugation on $\Af(L_q)$ is the continuous extension of $c$, which restricts to conjugation on $\Af(E')$), so $\overline{\theta_q(f)}=\sum\bar f_ir^{-i}=\sum\bar f_iv(r)^i=\theta_q(\bar f\circ v)$, as $v(r)=r^{-1}$.
(c) The norm is the determinant of multiplication (\cref{p8:bc:lem:descent}(a)), and multiplication by $\theta_qf=f(r)$ has matrix $f(A_q)$; $q(A_q)=0$ and
$q\mid P$.
\end{proof}

\begin{theorem}[\NumberTag{ALG}\enspace global root]\label{p8:bc:thm:root}
Let $(E'/E,\mu)$ be a step, $P\in E'[X]$ the characteristic polynomial of some $\gamma'\in\Gamma_{E'}$ with $P^\sigma=P$, and $z\in\Af(E')[X]$ a norm root for $P$
(\cref{p8:bc:def:match}, $P$ viewed in $\Af(E')[X]$). Then there are $w\in E'[X]$ and $c\in\Af(E')[X]$ such that, with $x=w\cdot z\cdot c^\sigma$, for every $\gamma\in
G_f(E')$ with $(\rad P)(\gamma)=0$: $x(\gamma)$ is invertible and $\RQ(\gamma,x)\subset\RQ(\gamma,c)$.
\end{theorem}

\begin{proof}
Put $\gamma_0=e(\gamma')\in G_f(E')$, so $\charp_{\gamma_0}=P$. As $\gamma'$ is invertible, $P(0)\ne0$, so $P$ and $X$ are coprime: $v'P+vX=1$ with $v,v'\in E'[X]$.
Let $\mathcal Q$ be the set of monic irreducible factors of $P$; they are pairwise coprime. For $q\in\mathcal Q$ use $L_q$, $r_q$, $\theta_q$ of \cref{p8:bc:lem:Lq}.
Let $Tc=z\cdot c^\sigma$ for $c\in\Af(E')[X]$; then $T^p(1)=\Nsig z$.

\emph{Step 1 (local data at $q$).} $u_q:=\theta_q(z)$ is invertible and $\NmLK{L_q}{E'}(u_q)\in D_\mu$: by (NR1) for $A=A_q$ (\cref{p8:bc:lem:Lq}(c); (NR1) applies since
$\gamma_0$ has characteristic polynomial $P$), $\NmLK{L_q}{E'}(u_q)=\det z(A_q)\in D_\mu$ is a unit; it is the determinant of multiplication by $u_q$ on the free $\Af(E')$-module $\Af(L_q)$, so this
multiplication is bijective and $u_q$ is a unit. Next, $\mathcal
N_q:=\theta_q(\Nsig z)$ satisfies $\mathcal N_q=r_q\overline{\mathcal N_q}$: let $\Delta=X\cdot(\overline{\Nsig z}\circ v)-\Nsig z$. Since $v(\gamma_0)=\gamma_0^{-1}=\gamma_0^\sH$, $\Delta(\gamma_0)=\gamma_0(\Nsig
z)(\gamma_0)^\sH-(\Nsig z)(\gamma_0)=0$ by (NR2). By \cref{p8:bc:lem:charpoly}(a), $P\mid\Delta^n$, so $\theta_q(\Delta)^n=0$; $\Af(L_q)$ has no nilpotents (a subring of a
product of fields), so $\theta_q(\Delta)=r_q\overline{\mathcal N_q}-\mathcal N_q=0$ by \cref{p8:bc:lem:Lq}(b).

\emph{Step 2 (the action of $\sigma$).} If $q\in\mathcal Q$ then $q^\sigma$ is monic irreducible and divides $P^\sigma=P$; so $\tau(q)=q^\sigma$ is a permutation of
$\mathcal Q$ with $\tau^p=1$, and each orbit has length $1$ (iff $q^\sigma=q$) or $p$. The map $g_q\colon L_q\to L_{\tau q}$, $\sigma$ on $E'$ and $r_q\mapsto r_{\tau q}$, is
a well-defined field isomorphism ($q^\sigma(r_{\tau q})=0$), extended to the finite adeles; and $\theta_{\tau q}(Tf)=\theta_{\tau q}(z)\,g_q(\theta_qf)$.

\emph{Step 3 (Hasse at a representative).} Let $q_0$ have orbit length $k$. \emph{Claim:} there are $y_0\in L_{q_0}^\times$ and $b_0\in\Af(E')[X]$ with $\theta_{q_0}(b_0)$
invertible and $\overline{\theta_{q_0}b_0}\;y_0\;\theta_{q_0}(T^kb_0)$ conjugation-invariant. If $k=p$, take $b_0=1$; then $\theta_{q_0}(T^p1)=\mathcal N_{q_0}=r\overline{\mathcal
N_{q_0}}$ and \cref{p8:bc:lem:selfadj}(a) gives $y_0$. If $k=1$, $q_0^\sigma=q_0$, and $g:=g_{q_0}$ is an automorphism of $L=L_{q_0}$ over $E$ fixing $r=r_{q_0}$, of order
$p$ ($g^p=1$ and $g\ne1$ on $E'$). By Step 2, $\theta_{q_0}(Tf)=u\,g(\theta_{q_0}f)$ with $u=u_{q_0}$, and $\theta_{q_0}(T^p1)=\prod_{i<p}g^i(u)=\mathcal N_{q_0}=r\overline{\mathcal
N_{q_0}}$. Also $\mu(\NmLK LEu)=\mu(\NmLK{E'}E\NmLK L{E'}u)=1$ by Step 1 and transitivity, and $L=E'(r)$. By \cref{p8:bc:prop:idelehasse} there are $y_0\in L^\times$ and
$c'\in\Af(L)^\times$ with $\bar c'y_0u\,g(c')$ conjugation-invariant; take $b_0$ with $\theta_{q_0}(b_0)=c'$.

\emph{Step 4 (along the orbits).} For each orbit choose a representative $q_0$ with $y_0,b_0$ as in Step~3, $k$ its length. For $q=\tau^jq_0$, $0\le j<k$,
put $c_0(q)=T^jb_0$, and $y_q=y_0$ if $j=0$, $y_q=1$ otherwise. By Step~2 and induction, $\theta_q(c_0(q))$ is invertible. By the Chinese remainder
theorem (the $q\in\mathcal Q$ are pairwise coprime in $E'[X]$, hence in $\Af(E')[X]$) choose $c\in\Af(E')[X]$ with $\theta_qc=\theta_qc_0(q)$ for all $q$, and $w\in E'[X]$
with $\theta_q(w)=y_q$ for all $q$. Put $x=w\,Tc=w\,z\,c^\sigma$. \emph{Claim:} for every $q$, $\theta_q(x)$ is invertible and $\overline{\theta_qc}\,\theta_q(x)$ is
conjugation-invariant. Write $q=\tau(q')$ with $q'=\tau^jq_0$. By Step 2, $\theta_q(Tc)=\theta_q(z)g_{q'}(\theta_{q'}T^jb_0)=\theta_q(T^{j+1}b_0)$, and $\theta_q(x)=y_q\theta_q(Tc)$.
If $j+1<k$, then $q=\tau^{j+1}q_0$, $y_q=1$ and $\theta_qc=\theta_q(T^{j+1}b_0)$, so $\overline{\theta_qc}\,\theta_qx=|\theta_q(T^{j+1}b_0)|^2$. If $j+1=k$, then $q=q_0$,
$\theta_qc=\theta_{q_0}b_0$, $y_q=y_0$, and the claim is Step 3. Invertibility follows from Step 1 and Step 3.

\emph{Step 5 (evaluation at $\gamma$).} Let $\gamma\in G_f(E')$ with $(\rad P)(\gamma)=0$. (i) If $f,f'\in\Af(E')[X]$ satisfy $\theta_qf=\theta_qf'$ for all $q$, then
$q\mid f-f'$ for all $q$, so $\rad P=\prod_qq\mid f-f'$ and $f(\gamma)=f'(\gamma)$. (ii) $\rad P\mid P$, so $P(\gamma)=0$ and $v(\gamma)=\gamma^{-1}=\gamma^\sH$, hence
$f(\gamma)^\sH=(\bar f\circ v)(\gamma)$. Choose $x'$ with $\theta_qx'=\theta_q(x)^{-1}$ for all $q$; by (i), $x(\gamma)x'(\gamma)=1$. Conjugation-invariance in Step 4 gives
$\overline{\theta_qc}=\theta_qc\cdot\overline{\theta_qx}\cdot\theta_qx'$, i.e.\ $\theta_q(\bar c\circ v)=\theta_q(c\,(\bar x\circ v)\,x')$; by (i) and (ii),
$c(\gamma)^\sH=c(\gamma)x(\gamma)^\sH x'(\gamma)$. If $a\in\RQ(\gamma,x)$, then, all these matrices commuting,
$a\,c(\gamma)^\sH=a\,x(\gamma)^\sH c(\gamma)x'(\gamma)=x(\gamma)c(\gamma)x'(\gamma)=c(\gamma)$.
\end{proof}

\subsection{Landherr's theorem in the case used, and the Hasse principle for cocycles}\label{p8:bc:sec:landherr}

Throughout this subsection $E$ is a CM field with CM type, containing $i$ and a primitive seventh root of unity (as in (S1)), $F=E^+$, and for a finite place
$v$ of $F$, $\cO_v=\cO_E\otimes_{\cO_F}\cO_{F,v}$ and $E_v=E\otimes_FF_v=F_v\oplus F_vi$, with $\mathrm N(y)=y\bar y$. A vector is a column, and $h(x,y)=x^\sH Jy$ for a
hermitian $J\in M_n(E)$ ($J^\sH=J$, possibly degenerate); $h(x,x)\in F$ for $x\in E^n$.

\begin{lemma}[\NumberTag{ALG}\enspace unit norms]\label{p8:bc:lem:unitnorm}
Every $c\in\cO_{F,v}^\times$ is $\mathrm N(y)$ for some $y\in\cO_v^\times$; writing $y=b+b'i$ with $b,b'\in F_v$, $c=b^2+b'^2$.
\end{lemma}
\begin{proof}
This is Part~IV, Lemma~\xlab{IV:gf:A3local}(ii), whose proof uses only $\omega,\omega'=i\omega\in\cO_E$ with $\omega+\bar\omega=1$ and $\omega'-\bar\omega'=i$ a unit, which exist here
(\S\ref{p8:bc:sec:notation}). We repeat it. $\kappa=\cO_v/\mathfrak p_v\cO_v$ is a two-dimensional algebra over the residue field $\mathbb F_v$ with the induced
involution, for which $\omega'-\bar\omega'$ is a unit. It is not $\mathbb F_v[\varepsilon]/(\varepsilon^2)$ (an involution maps $\varepsilon$ to a multiple of $\varepsilon$, so
$x-\bar x\in(\varepsilon)$ is never a unit); so it is a quadratic field with conjugation the Frobenius, or $\mathbb F_v\times\mathbb F_v$ with the exchange, and in both
cases the norm $\kappa^\times\to\mathbb F_v^\times$ is surjective. Choose $y_0\in\cO_v$ with $\mathrm N(y_0)\equiv c$; then $y_0$ is a unit and $c_1=c/\mathrm N(y_0)\in1+\mathfrak p_v$. If
$c_r=1+a$ with $a\in\mathfrak p_v^r$, then $\mathrm N(1+a\omega)=1+a+a^2\mathrm N(\omega)$, so $c_{r+1}=c_r/\mathrm N(1+a\omega)\in1+\mathfrak p_v^{2r}$; the product
$y=y_0\prod_r(1+a_r\omega)$ converges in $\cO_v^\times$ and $\mathrm N(y)=c$. Finally $\mathrm N(b+b'i)=(b+b'i)(b-b'i)=b^2+b'^2$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace sums of two squares]\label{p8:bc:lem:twosq}
Let $p,q,B\in F$ with $p$ totally positive, and let $S$ be a set of finite places of $E$ such that $p$ is a unit at every finite place of $E$ not in $S$ and $q$
is a unit at every place in $S\cup\bar S$. Put $\mu_0=qp-B^2$. Then there are $p_1,q_1,r_1,s_1\in F$ with
\[
p_1^2+q_1^2+\mu_0(r_1^2+s_1^2)=p,\qquad p_1r_1+q_1s_1=0 .
\]
\end{lemma}
\begin{proof}
\emph{Key claim: if $M$ is a number field, $\iota\colon F\to M$ a field homomorphism and $m\in M$ with $m^2=\iota(\mu_0)$, then $\iota(p)$ is a sum of two squares in $M$.} If
$-1=j^2$ in $M$, $\iota(p)=(\iota(p)+\tfrac14)^2+((\iota(p)-\tfrac14)j)^2$. Otherwise $M(j)=M[T]/(T^2+1)$ is a quadratic extension with norm $\mathrm N(a+bT)=a^2+b^2$, and
by (CFT1) it suffices to show that $\iota(p)$ is a local norm at every place of $M$. At a real place it is positive ($p$ is totally positive), hence a norm from $\C$;
at a complex place there is nothing to show. Let $W$ be a finite place of $M$, $w_0$ the place of $F$ below it (through $\iota$), $\iota_W\colon F_{w_0}\to M_W$ the
completion of $\iota$, and $u$ a place of $E$ above $w_0$. Put $s=q^{-1}$ and $Z=\iota(B)+mT$ if $u\in S\cup\bar S$, and $s=p$, $Z=1$ otherwise; in both cases
$\mathrm N(Z)\iota(s)=\iota(p)$ (in the first, $\mathrm N(Z)=\iota(B^2+\mu_0)=\iota(qp)$), and $s$ is a unit at $w_0$. By \cref{p8:bc:lem:unitnorm}, $s=b^2+b'^2$ with
$b,b'\in F_{w_0}$, so $\iota(p)=\mathrm N\bigl(Z\cdot(\iota_Wb+\iota_Wb'T)\bigr)$ is a norm from $M_W[T]/(T^2+1)=M(j)\otimes_MM_W$. This algebra is either the completion of
$M(j)$ at the place above $W$, or $M_W\times M_W$, in which case the local extension is trivial; either way $\iota(p)$ is a local norm.
\emph{Application.} If $\mu_0=m^2$ with $m\in F$, take $M=F$: $p=p_1^2+q_1^2$, $r_1=s_1=0$. Otherwise $M=F(m)$, $m^2=\mu_0$, has basis $1,m$ over $F$; write $p=(p_1+r_1m)^2+(q_1+s_1m)^2$
and compare coefficients.
\end{proof}
(the formal proof proves the local condition through the closure of global norms and an adele built from $p$ and $q^{-1}$; the local argument above uses only the
completion at $w_0$.)

\begin{lemma}[\NumberTag{ALG}\enspace representing $1$]\label{p8:bc:lem:rep1}
If $Z\in\Aa(E)^n$ satisfies $Z^\sH JZ=1$ in $\Aa(E)$, then $w^\sH Jw=1$ for some $w\in E^n$.
\end{lemma}
\begin{proof}
\emph{(i)} For every finite set $S$ of finite places of $E$ there is $u\in E^n$ with $\tau_v(h(u,u))>0$ at every infinite place $v$ and $h(u,u)$ a unit at every place of
$S\cup\bar S$. Indeed, at an infinite place the component of $h(x,x)$ is $\tau_v(x)^\sH\tau_v(J)\tau_v(x)$, at a finite place $w$ it depends on the components of $x$ at $w$ and
$\bar w$; these are continuous and equal to $1$ at $Z$; so the two conditions hold on a neighbourhood of the components of $Z$ at the finitely many places
$v\mid\infty$, $w\in S\cup\bar S$. By the approximation theorem \cite[Ch.~II, (3.4), p.~117]{Neukirch1999} (applied to each coordinate, for the pairwise inequivalent
absolute values of these places), some $u\in E^n$ lies in this neighbourhood.
\emph{(ii)} Take $u$ as in (i) with $S=\emptyset$. Every real embedding of $F$ is the restriction of some $\tau_v$, so $P_0:=h(u,u)$ is totally positive. Let $S$ be the finite set
of finite places where $P_0$ is not a unit, and $u'$ as in (i) for $S$; put $Q_0=h(u',u')$, $B=\tfrac12(h(u,u')+h(u',u))\in F$, $\mu_0=Q_0P_0-B^2$. \Cref{p8:bc:lem:twosq}
(with $p=P_0$, $q=Q_0$) gives $p_1,q_1,r_1,s_1$.
\emph{(iii)} Put $\alpha=p_1+q_1i$, $\beta=r_1i-s_1$. Then $\bar\alpha\alpha=p_1^2+q_1^2$, $\bar\beta\beta=r_1^2+s_1^2$ and $\bar\beta\alpha-\bar\alpha\beta=-2i(p_1r_1+q_1s_1)=0$. Let
$w=a\,u+\beta u'$ with $a=(\alpha-\beta B)/P_0$. Write $h(u,u')=B-D$, $h(u',u)=B+D$. Then
\[
h(w,w)=\bar aaP_0+\bar a\beta(B-D)+\bar\beta a(B+D)+\bar\beta\beta Q_0 .
\]
Since $B,P_0\in F$: $\bar aaP_0=(\bar\alpha\alpha-B(\bar\alpha\beta+\bar\beta\alpha)+B^2\bar\beta\beta)/P_0$ and $\bar a\beta(B-D)+\bar\beta a(B+D)=\bigl(B(\bar\alpha\beta+\bar\beta\alpha)+D(\bar\beta\alpha-\bar\alpha\beta)
-2B^2\bar\beta\beta\bigr)/P_0$. So $h(w,w)=\bigl(\bar\alpha\alpha+\bar\beta\beta(P_0Q_0-B^2)\bigr)/P_0=\bigl(p_1^2+q_1^2+\mu_0(r_1^2+s_1^2)\bigr)/P_0=1$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace an adelic shear]\label{p8:bc:lem:shear}
For every $\varsigma\in\Aa(E)$ there are $a,b\in\Aa(E)$ with $1+\varsigma a=b$ and $\bar aa=\bar bb$.
\end{lemma}
\begin{proof}
At an infinite component $\varsigma_v=x\in\C$: $a=b=(1-x)^{-1}$ if $x\neq1$, and $a=-\tfrac12$, $b=\tfrac12$ if $x=1$. At the finite part $x=\varsigma_f\in\Af(E)$: let
$\alpha_1=x(1-x)$, $\beta_1=1+x$, let $e\in\Af(E)$ be the idempotent with $e_w=0$ if $\operatorname{ord}_w\alpha_1\le\operatorname{ord}_w\beta_1$ and $e_w=1$ otherwise, and
$d=\alpha_1+e(\beta_1-\alpha_1)$. Componentwise $d$ divides $\alpha_1$ and $\beta_1$ with integral quotients ($0/0:=0$), so $\alpha_1=dp'$, $\beta_1=dq'$ with $p',q'\in\Ohat_E$.
As $(2-x)\beta_1-\alpha_1=2$ and $2\in\Af(E)^\times$, $d$ is a unit with inverse $z=\tfrac12((2-x)q'-p')$. Put $a=z(x(1-e)-\bar e)$, $b=z(x(1-\bar e)+e)$. Then
$b-xa=z\bigl(x-x^2+e(1+x^2)\bigr)=zd=1$, and, $e$ and $\bar e$ being idempotent, $\bar aa=\bar zz\bigl(x\bar x(1-e)(1-\bar e)+e\bar e\bigr)=\bar bb$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace rational frames from adelic frames]\label{p8:bc:prop:frames}
For $t\subset\{1,\dots,n\}$ let $1_t=\sum_{k\in t}e_ke_k^{\mathsf T}$. If $J\in M_n(E)$ is hermitian and $X\in M_n(\Aa(E))$ satisfies $X^\sH JX=1_t$, then $A^\sH JA=1_t$ for some
$A\in M_n(E)$.
\end{proposition}
\begin{proof}
Induction on $\#t$, for all $J$ at once; for $t=\emptyset$ take $A=0$. Let $t=t_0\sqcup\{j\}$ and $u=e_j$. Then $(Xu)^\sH J(Xu)=1$, so by \cref{p8:bc:lem:rep1} there is
$w\in E^n$ with $w^\sH Jw=1$. Put $J'=J-Jww^\sH J$ (hermitian), so that $J'w=0$, $w^\sH J'=0$ and $J=J'+(Jw)(Jw)^\sH$. Let $\mathsf v=w^\sH J$ (a row over $E$),
$r=\mathsf vX(1-uu^\sH)$, take $a,b$ from \cref{p8:bc:lem:shear} for $\varsigma=\mathsf vXu$, and put $\varrho=ar-u^\sH$, $X'=X(1+u\varrho)$.
Then $\mathsf vX'=\mathsf vX(1-uu^\sH)+(\mathsf vXu)ar=(1+\varsigma a)r=br$. With $D=X^\sH JX=1_{t_0}+uu^\sH$ we have $Du=u$, $u^\sH D=u^\sH$, $u^\sH u=1$, so
\[
X'^\sH JX'=(1+u\varrho)^\sH D(1+u\varrho)=D+u\varrho+\varrho^\sH u^\sH+\varrho^\sH\varrho=1_{t_0}+\bar aa\,r^\sH r,
\]
by expanding $\varrho=ar-u^\sH$ (the terms $\pm uu^\sH$, $\pm a\,ur$, $\pm\bar a\,r^\sH u^\sH$ cancel). Hence
$X'^\sH J'X'=X'^\sH JX'-(\mathsf vX')^\sH(\mathsf vX')=1_{t_0}+(\bar aa-\bar bb)r^\sH r=1_{t_0}$. By induction (for $J'$), $A_0^\sH J'A_0=1_{t_0}$ with $A_0\in M_n(E)$. Put
$A=A_0+w\beta$ with $\beta=-w^\sH JA_0+e_j^{\mathsf T}$. Then $w^\sH JA=w^\sH JA_0+(w^\sH Jw)\beta=e_j^{\mathsf T}$, and since $J'w=0$,
$A^\sH JA=A^\sH J'A+(w^\sH JA)^\sH(w^\sH JA)=A_0^\sH J'A_0+e_je_j^{\mathsf T}=1_t$.
\end{proof}

\begin{theorem}[\NumberTag{LIN}\enspace Landherr's theorem, the case used]\label{p8:bc:thm:landherr}
Let $J\in\GL_n(E)$ be hermitian, and suppose $X^\sH JX=1$ for some $X\in\GL_n(\Aa(E))$; this says that $J$ is positive definite at every infinite place and has an orthonormal
basis of $\Af(E)^n$-vectors. Then $l^\sH Jl=1$ for some $l\in\GL_n(E)$.
\end{theorem}
\begin{proof}
\Cref{p8:bc:prop:frames} with $t=\{1,\dots,n\}$ gives $A\in M_n(E)$ with $A^\sH JA=1$; then $A$ is invertible.
\end{proof}
(the formal proof states it for two spaces with an arbitrary common sign vector; the proof is the same with the sign $s_j$ in place of $1$ in the inductive step. Only the
definite case enters below. the formal proof's file header names Landherr \cite{Landherr1936} (with Kneser's Tata lectures, \S5.5) as the classical source and says that the formal proof proves the Hasse principle only for adelically unimodular spaces of equal signature over a CM field containing the roots of unity of order 5040;
Landherr's paper was not opened; the general theorem is cited in Part~VI (\xlab{p6:ex:prop:vanishing}, (BV5)) and in Part~III, Remark~\xlab{p3:subsec:leanroute}, from Scharlau \cite[Ch.~10, Thm.~6.1, p.~373]{Scharlau1985}.)

\begin{proposition}[\NumberTag{ALG}\enspace Hasse principle for cocycles]\label{p8:bc:prop:h1}
Let $(E'/E,\mu)$ be a step, and let $\xi\in\Gamma_{E'}$ satisfy $\Nsig(\xi)=1$ and $e(\xi)=u\,\sigma(u)^{-1}$ for some $u\in G_f(E')$. Then there is $g\in\Gamma_{E'}$ with
$\sigma(g)=\xi^{-1}g$.
\end{proposition}
\begin{proof}
\emph{Hilbert 90.} The map $\sigma^i\mapsto a_{\sigma^i}=\xi\,\sigma(\xi)\cdots\sigma^{i-1}(\xi)$ is well defined on $\Gal(E'/E)$ (since $\Nsig(\xi)=1$) and is a $1$-cocycle with
values in $\GL_n(E')$: $a_{\sigma^{i+k}}=a_{\sigma^i}\sigma^i(a_{\sigma^k})$. By \cite[Ch.~X, \S1, Prop.~3, p.~151]{Serre1979} it is a coboundary: there is $g_1\in\GL_n(E')$ with
$a_\rho=g_1\rho(g_1)^{-1}$ for all $\rho$ (Serre's proof produces $b$ with $\rho(b)=a_\rho^{-1}b$); for $\rho=\sigma$, $\xi\,\sigma(g_1)=g_1$.
\emph{Descent.} $\sigma(u^{-1}g_1)=\sigma(u)^{-1}\xi^{-1}g_1=(\xi\sigma(u))^{-1}g_1=u^{-1}g_1$, so $u^{-1}g_1=\bcm(y)$ with $y\in\GL_n(\Af(E))$ (\cref{p8:bc:lem:descent}(b)). Also
$\sigma(g_1^\sH g_1)=(\xi^{-1}g_1)^\sH(\xi^{-1}g_1)=g_1^\sH g_1$ ($\xi$ is unitary), so $g_1^\sH g_1=\iota(J)$ with $J\in\GL_n(E)$ hermitian.
\emph{Local isometries.} At an infinite place $v$ of $E$ choose an embedding $\psi$ of $E'$ extending $\tau_v$; then $\tau_v(J)=\psi(g_1)^\sH\psi(g_1)$. At the finite
places, $y^\sH y=g_1^\sH(u^{-1})^\sH u^{-1}g_1=J$ ($u$ is unitary). So $X=((\psi(g_1)^{-1})_v,y^{-1})\in\GL_n(\Aa(E))$ has $X^\sH JX=1$.
\emph{Landherr.} By \cref{p8:bc:thm:landherr}, $l^\sH Jl=1$ with $l\in\GL_n(E)$. Then $g=g_1\iota(l)$ satisfies $g^\sH g=l^\sH Jl=1$, so $g\in\Gamma_{E'}$, and
$\xi\,\sigma(g)=\xi\,\sigma(g_1)\,l=g_1l=g$, i.e.\ $\sigma(g)=\xi^{-1}g$.
\end{proof}
(the formal proof obtains Hilbert~90 for $\GL_n(E')$ from its own tame Hilbert~90 at level $1$; we cite Serre. Of the conditions on a step, the proof uses only (S1) and (S2); it does not use $\mu$.)

\subsection{Step D: the twisted trace identity}\label{p8:bc:sec:D}

\begin{theorem}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace twisted trace identity]\label{p8:bc:thm:tti}
Let $(E'/E,\mu)$ be a step, $\lambda$ a weight of $E$, and $L\subset K$ admissible open subgroups of $G_f(E')$ with $\sigma(L)=L$, and
\begin{enumerate}[label=(CS)]
\item every $\xi\in K$ with $\Nsig(\xi)=1$ is $\xi=k\,\sigma(k)^{-1}$ for some $k\in K$ (equivalently $\sigma(k)=\xi^{-1}k$).
\end{enumerate}
Let $s\in\End(W')$ be as in \cref{p8:bc:lem:tensorind} and $t\psi=s\circ\psi\circ\sigma^{-1}$ on $M'=M_{\bcm\lambda}(E')$. Put $L_E=\bcm^{-1}(L)$, $K_E=\bcm^{-1}(K)$ and
$c_0=[K:L]/[K_E:L_E]$. Then:
\begin{enumerate}[label=(\alph*)]
\item $t\,R(g)=R(\sigma g)\,t$ for $g\in G_f(E')$, and $t$ preserves $M'^L$;
\item for every matching pair $(f,\phi)$ at level $K$ (\cref{p8:bc:def:match}) such that $f$ is a test function at level $L_E$ and $\phi$ a test function at level $L$,
\[
\tr\bigl(T_\phi\circ t\,\big|\,M'^L\bigr)=c_0\,\tr\bigl(T_f\,\big|\,M_\lambda(E)^{L_E}\bigr).
\]
\end{enumerate}
\end{theorem}
(the formal proof states the existence of some $c_0\ne0$ independent of $(f,\phi)$; its proof gives this value.)

\begin{proof}
(a) is \cref{p8:bc:prop:twtrace}(a) for the twist data $(\sigma,\sigma,s)$ on $E'$ ($\sigma$ is a continuous automorphism of $G_f(E')$ with inverse $\sigma^{p-1}$;
$e(\sigma\delta)=\sigma(e\delta)$; \cref{p8:bc:lem:tensorind}(a)).

\emph{Step 1 (two sample totals).} $L_E\subset K_E$ are admissible ($\bcm(g)\in K_0(E')\iff g\in K_0(E)$) and $L_E$ is open. By \cref{p8:bc:cor:sample} for the twist data
$(\mathrm{id},\mathrm{id},1)$ on $E$, $(a,c_{\mathrm{tot}}):=(\tr(T_f|M_\lambda(E)^{L_E}),[K_E:L_E])$ is a sample total for $P=G_f(E)\times\Gamma_E$,
\[
F(p)=f\bigl(p_1^{-1}j_E(p_2)p_1\bigr)\tr\rho_\lambda(p_2),\qquad\mathcal M(p,q)=\{a\in\Gamma_E:q_1^{-1}j_E(a)p_1\in K_E,\ a^{-1}q_2a=p_2\};
\]
and for the twist data $(\sigma,\sigma,s)$ on $E'$, $(b,d):=(\tr(T_\phi t|M'^L),[K:L])$ is a sample total for $Q=G_f(E')\times\Gamma_{E'}$,
\[
F'(y)=\phi\bigl(y_1^{-1}e(y_2)\sigma(y_1)\bigr)\tr(\rho'(y_2)s),\qquad\mathcal N(y,y')=\{g\in\Gamma_{E'}:y_1'^{-1}e(g)y_1\in K,\ g^{-1}y_2'\sigma(g)=y_2\}.
\]
We construct $m$, $S$ and the bijections of \cref{p8:bc:lem:dc}; then $bc_{\mathrm{tot}}=da$, which is (b).

\emph{Idea.} A term of the trace over $E$ is a pair $(x,\gamma)$. The root quotient $A=A(\iota\gamma)\in\Gamma_{E'}$ of the rational
factor $w_P$ of the global root (Step~2) satisfies $\Nsig(A^{-1})=\iota\gamma$ ((C1)), so $A^{-1}$ is a rational element of twisted norm
$\iota\gamma$. Moreover $f$ at $x^{-1}\gamma x$ equals $\phi$ at the $\sigma$-twisted conjugate of $A^{-1}$ by $B^{-1}\bcm(x)$, where
$B=B(\iota\gamma)$ is the root quotient of the whole global root $x_P$ ((C2)). This defines $m$. Conversely, let $(x,\delta)$ be a
non-zero term over $E'$. Then $\nu=\Nsig\delta$ is good ((G5)); with $A=A(\nu)$, $B=B(\nu)$, the element $A\delta$ has twisted norm $1$
((G3)), and the matching condition shows that its twisted conjugate $\eta=(Bx)^{-1}e(A\delta)\sigma(Bx)$ lies in $K$. (CS) splits $\eta$ in
$K$, so $e(A\delta)$ splits in $G_f(E')$, and the Hasse principle (\cref{p8:bc:prop:h1}) splits $A\delta$ in $\Gamma_{E'}$. Descent then
gives a pair $z$ over $E$ such that the moves from each $p$ with $\iota p_2$ good to $z$ correspond bijectively to the moves from $(x,\delta)$ to
$m(p)$, and no other $p$ has a move to $z$; this is condition (iii) of \cref{p8:bc:lem:dc}.

\emph{Step 2 (good elements and their roots).} Let $\mathcal S=\bcm(\operatorname{supp}f)\cup\Nsig(\operatorname{supp}\phi)\subset G_f(E')$. For $\nu\in\Gamma_{E'}$ let
$P_\nu=\charp_\nu\in E'[X]$, and call $\nu$ \emph{good}, $\nu\in\Good$, if $P_\nu^\sigma=P_\nu$ and $P_\nu$ is the characteristic polynomial of an element of $\mathcal S$ (viewed in $\Af(E')[X]$).
For each polynomial $P$ of the form $P_\nu$, $\nu\in\Good$, fix a norm root $z_P$ as in (MP2), and $w_P\in E'[X]$, $c_P\in\Af(E')[X]$ as in \cref{p8:bc:thm:root}
(applicable: $P=P_\nu$, $\nu\in\Gamma_{E'}$, $P^\sigma=P$); put $x_P=w_Pz_Pc_P^\sigma$. For $\nu\in\Good$, $P=P_\nu$: $(\rad P)(\nu)=0$ by \cref{p8:bc:lem:charpoly}(b), hence
$(\rad P)(e\nu)=0$, so $x_P(e\nu)$ is invertible and $\RQ(e\nu,x_P)\subset\RQ(e\nu,c_P)$. The three factors of $x_P(e\nu)$ commute, so each is invertible; in particular
$\det w_P(\nu)\in E'$ is non-zero. By \cref{p8:bc:lem:rq}(a) let
\[
A(\nu)\in\Gamma_{E'}\ \text{the element of }\RQ(\nu,w_P),\qquad B(\nu)\in G_f(E')\ \text{the element of }\RQ(e\nu,x_P);
\]
so $B(\nu)\in\RQ(e\nu,c_P)$.
\begin{enumerate}[label=(G\arabic*)]
\item If $\nu\in\Good$, $h\in\Gamma_{E'}$ and $\nu'=h\nu h^{-1}$, then $\nu'\in\Good$, $A(\nu')=hA(\nu)h^{-1}$, $B(\nu')=e(h)B(\nu)e(h)^{-1}$. In particular ($h=\nu$)
$A(\nu)$ commutes with $\nu$ and $B(\nu)$ with $e(\nu)$.
\item If $\nu\in\Good$ and $\delta\in\Gamma_{E'}$ with $\delta\,\sigma(\nu)=\nu\,\delta$, then $z_P(e\nu)$ is invertible, and the element $r$ of $\RQ(e\nu,z_P)$ satisfies
$r^{-1}e(\delta)=B(\nu)^{-1}e(A(\nu)\delta)\,\sigma(B(\nu))$.
\item In the situation of (G2), $e(\Nsig\delta)=e(\nu)\,B(\nu)^{-1}e\bigl(\Nsig(A(\nu)\delta)\bigr)B(\nu)$.
\item In the situation of (G2), for every $y\in G_f(E')$, with $\gamma=y^{-1}e(\nu)y$ and $a=y^{-1}ry$: $f(g)=\phi(a)$ whenever $\bcm(g)=\gamma=\Nsig(a)$; and $a^{-1}\delta'\in K$
whenever $\Nsig(\delta')=\gamma$ and $\phi(\delta')\neq0$.
\item If $f(x^{-1}j_E(\gamma)x)\ne0$ ($x\in G_f(E)$, $\gamma\in\Gamma_E$) then $\iota\gamma\in\Good$. If $\phi(x^{-1}e(\delta)\sigma(x))\neq0$ ($x\in G_f(E')$, $\delta\in\Gamma_{E'}$) then
$\Nsig\delta\in\Good$.
\end{enumerate}
\emph{Proofs.} (G1): $P_{\nu'}=P_\nu$, and the defining relations are carried by conjugation (\cref{p8:bc:lem:rq}(b), with $c=h$, resp.\ $e(h)$); uniqueness gives
the formulas. (G2): $\sigma(B(\nu))\in\RQ(\sigma(e\nu),c_P^\sigma)$ by \cref{p8:bc:lem:rq}(c); since $e(\nu)e(\delta)=e(\delta)\sigma(e\nu)$, (b) gives
$e(\delta)\sigma(B(\nu))e(\delta)^{-1}\in\RQ(e\nu,c_P^\sigma)$; also $e(A(\nu))\in\RQ(e\nu,w_P)$ and $r\in\RQ(e\nu,z_P)$. By (d) their product
$e(A(\nu))\,e(\delta)\sigma(B(\nu))e(\delta)^{-1}\,r$ lies in $\RQ(e\nu,x_P)$, so it equals $B(\nu)$; solve for $r^{-1}e(\delta)$. (G3): apply \cref{p8:bc:lem:rq}(e) with
$\gamma=e\nu$, $c=e\delta$, $a=r$ (its hypotheses: $e\nu\in\RQ(e\nu,\Nsig z_P)$ by (NR2), as $\charp_{e\nu}=P$; $e(\nu)e(\delta)=e(\delta)\sigma(e\nu)$; $z_P(e\nu)$ invertible):
$\Nsig(e\delta)=e(\nu)\Nsig(r^{-1}e\delta)=e(\nu)\Nsig\bigl(B^{-1}e(A\delta)\sigma(B)\bigr)=e(\nu)B^{-1}\Nsig(e(A\delta))B$ by \cref{p8:bc:lem:twnorm}(a), and $\Nsig\circ e=e\circ\Nsig$.
(G4): $\charp_\gamma=P$, and $a\in\RQ(\gamma,z_P)$ by \cref{p8:bc:lem:rq}(b); apply (MP2)(i),(ii). (G5): $\bcm(x^{-1}j_E(\gamma)x)=\bcm(x)^{-1}e(\iota\gamma)\bcm(x)\in\mathcal S$
has characteristic polynomial $P_{\iota\gamma}$, which has coefficients in $E$. Next, $\Nsig(x^{-1}e(\delta)\sigma(x))=x^{-1}e(\Nsig\delta)x\in\mathcal S$
(\cref{p8:bc:lem:twnorm}(a),(c)), and $\nu=\Nsig\delta$ satisfies $\delta\sigma(\nu)\delta^{-1}=\nu$ (\cref{p8:bc:lem:twnorm}(b)), so $P_\nu=P_{\sigma\nu}=P_\nu^\sigma$.

Two consequences. Let $\gamma\in\Gamma_E$ with $\iota\gamma\in\Good$, $A=A(\iota\gamma)$, $B=B(\iota\gamma)$.
\begin{enumerate}[label=(C\arabic*)]
\item $\Nsig(A^{-1})=\iota\gamma$. Indeed $A^{-1}\sigma(\iota\gamma)=A^{-1}\iota\gamma=\iota\gamma A^{-1}$ (G1), so (G3) applies to $\delta=A^{-1}$:
$e(\Nsig A^{-1})=e(\iota\gamma)B^{-1}e(\Nsig1)B=e(\iota\gamma)$; $e$ is injective.
\item For $x\in G_f(E)$ and $y=B^{-1}\bcm(x)$: $f(x^{-1}j_E(\gamma)x)=\phi\bigl(y^{-1}e(A^{-1})\sigma(y)\bigr)$. Indeed (G2) with $\delta=A^{-1}$ gives $r=e(A^{-1})\sigma(B)^{-1}B$, so
$y^{-1}ry=\bcm(x)^{-1}Be(A^{-1})\sigma(B)^{-1}\bcm(x)=y^{-1}e(A^{-1})\sigma(y)$ (as $\sigma\bcm(x)=\bcm(x)$). Its twisted norm is $y^{-1}e(\iota\gamma)y$ by
\cref{p8:bc:lem:twnorm}(a) and (C1), and $\bcm(x^{-1}j_E(\gamma)x)=\bcm(x)^{-1}e(\iota\gamma)\bcm(x)=y^{-1}e(\iota\gamma)y$ since $B$ commutes with $e(\iota\gamma)$. Apply (G4).
\end{enumerate}

\emph{Step 3 (the map $m$; conditions (i), (ii) of \cref{p8:bc:lem:dc}).} Let $S=\{p\in P:\iota p_2\in\Good\}$ and, for $p\in S$ with $A'=A(\iota p_2)$, $B'=B(\iota p_2)$,
$m(p)=(B'^{-1}\bcm(p_1),A'^{-1})$; for $p\notin S$ let $m(p)$ be arbitrary. (i) is (G5). (ii): let $p\in S$, $y\in Q$ and $g'\in\mathcal N(y,m(p))$; write $m_1=B'^{-1}\bcm(p_1)$
and $k'=m_1^{-1}e(g')y_1\in K$, and recall $g'^{-1}A'^{-1}\sigma(g')=y_2$. Then
$y_1^{-1}e(y_2)\sigma(y_1)=k'^{-1}\bigl(m_1^{-1}e(A'^{-1})\sigma(m_1)\bigr)\sigma(k')$, so by (MP1) and (C2), $\phi(y_1^{-1}e(y_2)\sigma(y_1))=\phi(m_1^{-1}e(A'^{-1})\sigma(m_1))=f(p_1^{-1}j_E(p_2)p_1)$.
And $\rho'(y_2)s=\rho'(g')^{-1}\rho'(A'^{-1})\rho'(\sigma g')s=\rho'(g')^{-1}\rho'(A'^{-1})s\rho'(g')$, so $\tr(\rho'(y_2)s)=\tr(s\rho'(A'^{-1}))=\tr\rho_\lambda(p_2)$ by
\cref{p8:bc:lem:tensorind}(b) and (C1). Hence $F'(y)=F(p)$.

\emph{Step 4 (condition (iii): every non-zero term over $E'$ is reached).} Let $y=(x,\delta)\in Q$ with $F'(y)\ne0$, so $\phi(x^{-1}e(\delta)\sigma(x))\ne0$. Let $\nu=\Nsig\delta$;
then $\delta\sigma(\nu)=\nu\delta$ and $\nu\in\Good$ (G5); write $A=A(\nu)$, $B=B(\nu)$ and $r$ as in (G2).
\begin{itemize}
\item \emph{$\Nsig(A\delta)=1$:} by (G3), $e(\nu)=e(\Nsig\delta)=e(\nu)B^{-1}e(\Nsig(A\delta))B$.
\item \emph{$\eta:=(Bx)^{-1}e(A\delta)\sigma(Bx)\in K$:} apply (G4) with $y:=x$ and $\delta'=x^{-1}e(\delta)\sigma(x)$, which has $\Nsig(\delta')=x^{-1}e(\nu)x$ and $\phi(\delta')\ne0$: so
$(x^{-1}rx)^{-1}\delta'=x^{-1}r^{-1}e(\delta)\sigma(x)=\eta\in K$ by (G2).
\item \emph{Splitting.} $\Nsig(\eta)=(Bx)^{-1}e(\Nsig(A\delta))(Bx)=1$, so by (CS) there is $k\in K$ with $\sigma(k)=\eta^{-1}k$; then $e(A\delta)=(Bxk)\,\sigma(Bxk)^{-1}$. By
\cref{p8:bc:prop:h1} there is $g\in\Gamma_{E'}$ with $\sigma(g)=(A\delta)^{-1}g$.
\item \emph{Descent.} $e(g)^{-1}Bxk$ is $\sigma$-fixed ($\sigma(e(g)^{-1}Bxk)=e(g)^{-1}e(A\delta)\,e(A\delta)^{-1}Bxk$), so it equals $\bcm(y_0)$ with $y_0\in G_f(E)$; and
$g^{-1}\nu g$ is $\sigma$-fixed ($\sigma(g^{-1}\nu g)=g^{-1}A\delta\,\sigma(\nu)\,\delta^{-1}A^{-1}g=g^{-1}A\nu A^{-1}g=g^{-1}\nu g$ by (G1)), so it equals $\iota(\gamma_0)$, $\gamma_0\in\Gamma_E$.
\end{itemize}
Let $z=(y_0,\gamma_0)\in P$ and $J(a)=(g\,\iota(a))^{-1}$. We show that for every $p\in P$, $J$ maps $\mathcal M(p,z)$ bijectively onto $\mathcal N(y,m(p))$ if $p\in S$, and that
$\mathcal M(p,z)=\emptyset$ if $p\notin S$.

\emph{Well defined.} Let $a\in\mathcal M(p,z)$: $y_0^{-1}j_E(a)p_1\in K_E$ and $a^{-1}\gamma_0a=p_2$. Put $h=J(a)$. Then $\iota p_2=\iota(a)^{-1}g^{-1}\nu g\,\iota(a)=h\nu h^{-1}$, so by (G1)
$p\in S$ (this proves the case $p\notin S$), $A':=A(\iota p_2)=hAh^{-1}$ and $B':=B(\iota p_2)=e(h)Be(h)^{-1}$. First condition: with $m_1=B'^{-1}\bcm(p_1)$,
\[
m_1^{-1}e(h)x=\bcm(p_1)^{-1}e(h)Bx=\bcm(p_1)^{-1}e(\iota a)^{-1}e(g)^{-1}Bx=\bcm(p_1^{-1}a^{-1}y_0)\,k^{-1}\in K,
\]
since $\bcm(y_0^{-1}ap_1)\in K$. Second: $h^{-1}A'^{-1}\sigma(h)=A^{-1}h^{-1}\sigma(h)$ and $h^{-1}\sigma(h)=g\,\iota(a)\iota(a)^{-1}\sigma(g)^{-1}=g\sigma(g)^{-1}=A\delta$, so
$h^{-1}A'^{-1}\sigma(h)=\delta$.

\emph{Injective:} $\iota$ is injective.

\emph{Surjective.} Let $p\in S$ and $g'\in\mathcal N(y,m(p))$: with $A'=A(\iota p_2)$, $B'=B(\iota p_2)$, $m_1=B'^{-1}\bcm(p_1)$, we have $m_1^{-1}e(g')x\in K$ and
$g'^{-1}A'^{-1}\sigma(g')=\delta$. Then $\nu=\Nsig\delta=g'^{-1}\Nsig(A'^{-1})g'=g'^{-1}\iota(p_2)g'$ (\cref{p8:bc:lem:twnorm}(a), (C1)), so by (G1) $A=g'^{-1}A'g'$,
$B=e(g')^{-1}B'e(g')$. The element $g'g$ is $\sigma$-fixed: $\sigma(g'g)=A'g'\delta\cdot\delta^{-1}A^{-1}g=A'g'A^{-1}g=g'g$. So $(g'g)^{-1}=\iota(a')$ with $a'\in\Gamma_E$, and
$J(a')=(g\,g^{-1}g'^{-1})^{-1}=g'$. Finally $a'\in\mathcal M(p,z)$: $a'^{-1}\gamma_0a'$ maps under $\iota$ to $g'g\,g^{-1}\nu g\,g^{-1}g'^{-1}=g'\nu g'^{-1}=\iota p_2$; and
\[
\begin{aligned}\bcm(y_0^{-1}a'p_1)&=k^{-1}x^{-1}B^{-1}e(g)\,e(g)^{-1}e(g')^{-1}\bcm(p_1)\\&=k^{-1}x^{-1}e(g')^{-1}B'^{-1}\bcm(p_1)=k^{-1}\bigl(m_1^{-1}e(g')x\bigr)^{-1}\in K.\end{aligned}
\]
All hypotheses of \cref{p8:bc:lem:dc} hold, so $bc_{\mathrm{tot}}=da$, i.e.\ $\tr(T_\phi t|M'^L)\,[K_E:L_E]=[K:L]\,\tr(T_f|M_\lambda(E)^{L_E})$.
\end{proof}

\subsection{What the formal proof derives from the identity}\label{p8:bc:sec:derive}

We state the weak base change that the formal proof derives from \cref{p8:bc:thm:tti}, in the form in which the formal proof's main line uses it (with no exceptional set of
places and trivial local data). A finite place $w$ of a CM field is \emph{split} if $\bar w\ne w$; $q_w$ is the order of its residue field. For split $w$,
$\GL_n(E_w)$ embeds in $G_f$ by $g\mapsto$ the element with component $g$ at $w$, component $\bar g^{\mathsf T,-1}$ at $\bar w$ (that is,
$(g^{-1})^{\mathsf H}$ carried to $E_{\bar w}$ by conjugation) and $1$ elsewhere;
this is the identification $\GL_n(E_w)\cong\U(1_n)(E^+_v)$ by projection to the $w$-component used in Part~III, and $T_{w,j}$ ($0\le j\le n$) is the Hecke operator of the double coset of
$\operatorname{diag}(\varpi_w1_j,1_{n-j})$ under $\GL_n(\cO_w)$, as in Part~III, Definition~\xlab{p3:def:heckeM}; a form is \emph{spherical at $w$} if it is fixed by the elements of $K_0$ whose components away from
$w,\bar w$ are $1$. A spherical form $F$ with $T_{w,j}F=t_jF$ ($0\le j\le n$) has the \emph{Hecke polynomial}
$\sum_{j=0}^n(-1)^jq_w^{j(j-1)/2}t_jX^{n-j}$ at $w$; this is the reversal $X^nH_{F,w}(1/X)$ of the polynomial $H_{F,w}$ of Part~VII, \S\xlab{subsec:p7g-conv}.
A place $w$ of $E$ is \emph{matched} for the step if $\mu$ is trivial on $E_w^\times$ (embedded in $\Af(E)^\times$ at $w$) and every place $u$ of $E'$ above $w$ has $q_u=q_w$ and
is moved by every non-trivial element of $\Gal(E'/E)$; it is \emph{step-unramified} if for every $u$ above $w$ the inertia group of $u$ in $\Gal(E'/E)$ is not all of $\Gal(E'/E)$ and
$\mu(\NmLK{E'_u}{E_w}(y))=1$ for $y\in\cO_u^\times$.

\begin{theorem}[\NumberTag{AUT}\enspace weak base change, the formal proof's form]\label{p8:bc:thm:weakbc}
Let $(E'/E,\mu)$ be a step such that $E'$ also contains a primitive root of unity of order $5040$ (automatic, as $E\subset E'$), $\lambda$ a weight of $E$, and $f\in M_\lambda(E)$, $f\ne0$.
Then there are $F\in M_{\bcm\lambda}(E')$ and polynomials $(P'_u)_u$ indexed by the finite places of $E'$ such that:
\begin{enumerate}[label=(\alph*)]
\item ($F$ is an eigenform) $F\ne0$, and for all but finitely many finite places $u$ of $E'$ with $q_u$ prime, $u$ is split and $F$ is spherical at $u$ with Hecke
polynomial $P'_u$;
\item (weak base change) for every finite place $w$ of $E$ and every place $u$ of $E'$ above $w$: if $w$ is step-unramified and $f$ is spherical at $w$, then $F$
is spherical at $u$; and if $w$ is matched and split, then for every Hecke polynomial $P$ of $f$ at $w$, $u$ is split and $P$ is a Hecke polynomial of $F$ at $u$.
\end{enumerate}
\end{theorem}
Nothing is asserted at inert or ramified places, and $f$ need not be an eigenform. (the formal proof's general version allows a finite
exceptional set $Z$ and prescribed local operators above it; the formal proof uses it in \cref{p8:gbc:sec}.)

The derivation of \cref{p8:bc:thm:weakbc} from \cref{p8:bc:thm:tti}, items (F1), (F2), (G1)--(G3) of the formal proof's route, is written in \cref{p8:wbc:thm:weakbc},
\S\ref{p8:wbc:sec:thm}, in the case without exceptional places stated here.
The items are proved there as follows: (F1), the transfer level and the matching pair at that level, in Steps~1--3 of the proof of
\cref{p8:wbc:thm:weakbc}; (F2), the Hecke-stable matching pairs at the split matched places and the product rule, in
\cref{p8:wbc:prop:match,p8:wbc:lem:stable,p8:wbc:lem:product}; (G1), the common eigenvector, in \cref{p8:wbc:prop:eigen}; (G2), the transport
of the eigenvalues by the twist, in \cref{p8:wbc:lem:twist} and Step~6; (G3), the eigenform property, in Step~7.

\begin{remark}[relation to the base change of the literature]\label{p8:bc:rem:lit}
(a) \emph{Sources.} The Galois representations of Part~VII were first taken from a base change of automorphic representations of unitary groups to $\GL_n$:
Labesse's stable base change \cite[Thm.~5.1 and Cor.~5.3]{Labesse2011} (cited from the author's 2009 preprint, pp.~41--44), which rests on the stabilised twisted
trace formula; the book \cite{ArthurClozel1989} (title: \emph{Simple algebras, base change, and the advanced theory of the trace formula}), which we have not opened.
(b) \emph{What did not meet the standard.} Labesse's Thm.~4.12 (preprint p.~40), used in the proof of his Thm.~5.1 (pp.~41--42), uses that the twisted Lefschetz functions at the
real places are stabilising for arbitrary coefficients, citing a paper of Clozel and Labesse that his bibliography lists as a preprint
of 2008, published as \cite{ClozelLabesse2011}. The published paper proves the orbital-integral formulas \cite[Prop.~3.3,
Thms.~4.1, 5.1]{ClozelLabesse2011}, which give Labesse's Lemma~4.4 (pp.~31--32), but does not print the stabilising property; it states that the results of \cite{ClozelLabesse1999} ``extend with similar
proof to the case of an arbitrary local system'' \cite[p.~114]{ClozelLabesse2011}. For trivial coefficients the property is
\cite[Thm.~A.1.1, Cor.~A.1.2, pp.~121--123]{ClozelLabesse1999}. An extension declared similar and not written does not meet the citation standard of \ThisDocument{}.
(c) \emph{What is done instead.} This Part follows the construction of the formal proof the formal proof. Its base change is weaker than the literature's: it goes from
$\U(n)/E$ to $\U(n)/E'$ for a cyclic extension of prime degree (not to $\GL_n$); it only asserts existence of a base-changed eigenform; Hecke polynomials
agree only at the matched split places, and sphericity is transported only at step-unramified places (\cref{p8:bc:thm:weakbc}); and it needs
$\mu_{5040}\subset E,E'$ and the auxiliary character $\mu$. In exchange, both groups are compact at infinity, so the trace formula is a finite sum
(\cref{p8:bc:prop:twtrace}), the matching of test functions is pointwise (\cref{p8:bc:def:match}), and no orbital integral, stabilisation or fundamental lemma is used.
\end{remark}

\subsection{Comparison with the formal proof}\label{p8:bc:sec:lean}
The text uses finite move sets in place of the formal proof's more general sample sets, counts one class-sum term directly, cites the class field theory inputs, and uses the local arguments of Part~IV at the indicated steps. The statements and route differences are explained where they arise.
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\Nsig}{\mathrm N_\sigma}
\providecommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\providecommand{\RQ}{\mathrm{RQ}}
\providecommand{\charp}{\operatorname{ch}}
\providecommand{\sH}{\mathsf H}
\providecommand{\Lam}{\Lambda}
\providecommand{\Nt}{\mathrm N_{\tau}}
\providecommand{\Mat}{\mathrm M}

\section{Prime-degree base change: matching at congruence level}\label{p8:bc3:sec}

This section constructs the base-change level at
places that are not split and matched (\cref{p8:bc3:thm:level}). At every
finite place of $E'$ it gives a compact open subgroup, maximal where the step
and form are unramified and a deep principal congruence subgroup elsewhere,
including ramified places. Its $\sigma$-cocycles split, as required by (CS)
in \cref{p8:bc:thm:tti}, and its indicator functions match in the sense of
\cref{p8:bc:def:match}, relative to the places concerned
(\cref{p8:bc3:def:matcheps}). The use of this level in the remainder of the
base-change argument is described in \S\ref{p8:bc3:sec:interface}.

\phantomsection\label{p8:bc3:subsec:intro}
Let $(E'/E,\mu)$ be a step (\cref{p8:bc:def:step}) and $\sigma\ne1$ in $\Gal(E'/E)$; $p=[E':E]$ is prime. The twisted trace identity of
\cref{p8:bc:thm:tti} compares a twisted trace on $\U(n)/E'$ with a trace on $\U(n)/E$ at a level $L\subset K$, for test functions that
\emph{match pointwise} through norm roots, and under the hypothesis (CS) that the $\sigma$-cocycles in $K$ split in $K$. To use it one needs a
level with both properties at all places at once. At the places of $E$ that are split over $E^+$ and split completely in $E'$ the
comparison is elementary (both sides are products of $\GL_n$'s and $\sigma$ permutes the factors). At all other places---inert places,
places ramified in $E'/E$, places where the form is not spherical---the formal proof takes a principal congruence subgroup of a suitable level $m$ and proves
two statements about it:
\begin{itemize}
\item \emph{Hilbert 90 at level $m$} (\cref{p8:bc3:prop:uh90}): a unitary matrix $s\equiv1\bmod m$ over the integral adeles with twisted
norm $1$ is $g\,\sigma(g)^{-1}$ with $g$ unitary and $g\equiv1\bmod m$;
\item \emph{norm roots at level $m$} (\cref{p8:bc3:prop:root}): for a unitary $\gamma\equiv1\bmod m$ with $\sigma$-stable characteristic
polynomial there is a polynomial $z$, depending only on the characteristic polynomial, whose root quotient $a=z(\gamma)z(\gamma)^{-\sH}$
has twisted norm $\gamma$ and is again $\equiv1\bmod m$.
\end{itemize}
Both are proved by descent along the action of $\sigma$ on finite quotients of the integral adeles. What makes the descent work is a
\emph{tameness} condition (\cref{p8:bc3:def:tame}): an element of trace $1$ (axiom (S3) of a step), and no inertia away from the level.
At ramified places the level $m$ is chosen deep enough to absorb the inertia (\cref{p8:bc3:lem:tameadeles}). The auxiliary character $\mu$
enters only through the requirement that $\mu\circ\NmLK{E'}{E}$ kill the determinants of the norm roots (\cref{p8:bc3:lem:muunits}).

\begin{remark}[why this block is proved in the text]\label{p8:bc3:rem:lit}
(a) \emph{Sources.} the formal proof's own header of the file carrying \cref{p8:bc3:prop:h90gl} names as sources Speiser (1919), Serre's \emph{Corps
locaux}, Ch.~X \S1, Prop.~3 and Ch.~V \S2, Chase--Harrison--Rosenberg \cite{ChaseHarrisonRosenberg1965}, and, for norms on
$\cO[\gamma]$, Scholze \cite{ScholzeLK2013}, ``Lemma~2.2''; the header of the file carrying \cref{p8:bc3:thm:level} refers for its sources to that of the formal proof's file on the prime-degree transfer, which
names, for the whole base change, Labesse, Arthur--Clozel and Scholze \cite{ScholzeLK2013}, ``Prop.~2.1'' (all as printed in the formal proof;
Chase--Harrison--Rosenberg and Scholze's paper were not opened, and none of the papers named in that second header is in our literature folder).
(b) \emph{What we found and why it does not suffice.} In the English edition of Serre's book we opened
\cite[Ch.~X, \S1, Prop.~3, p.~151]{Serre1979} (Hilbert 90 for $\GL_n$ over a \emph{field}; used in \cref{p8:bc:prop:h1}) and
\cite[Ch.~V, \S2, Prop.~1 and Prop.~3(a), pp.~81--82]{Serre1979} (for an \emph{unramified} extension of local \emph{fields}, the norm maps
$U_L^{(n)}$ onto $U_K^{(n)}$). What is needed here is different on four counts: the ring is the product of
all completions (with $\sigma$ permuting them), the group is $\U(n)$ and not $\GL_1$ or $\GL_n$, the statements must hold at a congruence
level $m$ which is a unit at some places and deep at others, and the places ramified in $E'/E$ must be included. We did not find a source that
states and proves this. The papers of Chase--Harrison--Rosenberg and Scholze were not available to us; see \S\ref{p8:bc3:sec:lean}. So the text proves everything, following the formal proof.
(c) \emph{Departures from the formal proof} are listed in \cref{p8:bc3:rem:departures}.
\end{remark}

\subsection{Setting and notation}\label{p8:bc3:sec:notation}
We use the notation of \S\ref{p8:bc:sec:notation}: $\U_n(R)$ for a commutative ring $R$ with involution $x\mapsto\bar x$,
$X^\sH$ the conjugate transpose, $G_f(E)=\U_n(\Af(E))$, $K_0(E)=G_f(E)\cap\GL_n(\Ohat_E)$, the maps $\bcm$ and $\sigma$, twisted norms
$\Nsig$ (on groups, and on polynomials with $\sigma$ acting on the coefficients), root quotients $\RQ(\gamma,z)$ (\cref{p8:bc:def:rq}) and
$D_\mu=\{d\in\Af(E')^\times:\mu(\NmLK{E'}{E}d)=1\}$. All rings are commutative with $1$ unless they are matrix rings. For a ring endomorphism
$\tau$ of a ring $R$ and $x\in R$ we write $\Nt(x)=\prod_{i<p}\tau^i(x)$ (with $p$ fixed by the context), and $\tau$ acts on matrices and
polynomials entrywise. For $m\in R$, ``$x\equiv y\bmod m$'' means $x-y\in mR$ (entrywise for matrices), \emph{with a cofactor in $R$}; when
$R$ is a subring this is said explicitly.

\emph{Places and components.} For a finite place $u$ of a number field $L$, $\cO_u$ is the ring of integers of $L_u$ and $\mathfrak p_u$ its
maximal ideal. $\Ohat_L=\prod_u\cO_u$ and $\Af(L)\supset\Ohat_L$; $x_u$ is the component of $x$. Complex conjugation and $\Gal(E'/E)$ act
on the finite places of $E'$, and on $\Af(E')$ and $\Ohat_{E'}$ by permuting the components; the two actions commute
(\S\ref{p8:bc:sec:notation}). For $g\in G_f(E')$, $g^\sH g=1$ says $\overline{g_{\bar u}}^{\mathsf T}g_u=1$ for every $u$ (with $\bar u$
the conjugate place and $\overline{\,\cdot\,}\colon E'_{\bar u}\to E'_u$ the conjugation). Hence: \emph{if $T$ is a set of finite places
closed under conjugation and $g\in G_f(E')$, the element $g_T$ with components $g_u$ for $u\in T$ and $1$ for $u\notin T$ lies in $G_f(E')$,}
and $g=g_Tg_{T^c}$. For a set $T$ of finite places of $E'$, $\epsilon_T\in\Ohat_{E'}$ is the idempotent with components $1$ on $T$ and
$0$ off $T$. For a set $S$ of finite places of $E$ let $T_S$ be the set of places of $E'$ above a place of $S\cup\bar S$, and
$\epsilon_S=\epsilon_{T_S}$; $T_S$ is stable under conjugation and under $\Gal(E'/E)$, so $\bar\epsilon_S=\epsilon_S=\sigma(\epsilon_S)$.

For a finite place $w$ of $E$, $K_0(E)_w$ is the group of $g\in K_0(E)$ with $g_{w'}=1$ for $w'\notin\{w,\bar w\}$ (the formal proof: the integral points
supported at $w$ and $\bar w$). For $N\in\N$, $K_0(E)(N)=\{g\in K_0(E):g\equiv1\bmod N\}$; these groups form a basis of neighbourhoods
of $1$ in $K_0(E)$ (the topology of $\Ohat_E=\prod_w\cO_w$ is the product topology, and every neighbourhood of $0$ contains some
$N\Ohat_E$).

\emph{Step-unramified places} (as in \S\ref{p8:bc:sec:derive}). A finite place $u$ of $E'$ above the place $w$ of $E$ is
\emph{step-unramified} if its inertia group in $\Gal(E'/E)$ is not all of $\Gal(E'/E)$ and $\mu(\NmLK{E'_u}{E_w}(y))=1$ for all
$y\in\cO_u^\times$ (here $\NmLK{E'_u}{E_w}(y)$ is placed at $w$; it is the norm of the idele $y$ placed at $u$, \cref{p8:bc:lem:descent}(a)).
The place $w$ is step-unramified if every place above it is. Since $\Gal(E'/E)$ has prime order, the inertia group of a step-unramified place is
trivial.

\begin{lemma}[\NumberTag{ALG}\enspace conjugate places]\label{p8:bc3:lem:ofstar}
If $\bar u$ is step-unramified, so is $u$.
\end{lemma}
\begin{proof}
Conjugation commutes with $\Gal(E'/E)$, so it carries the inertia group of $\bar u$ to that of $u$, and these groups are equal. Let
$y\in\cO_u^\times$ and let $z\in\Af(E)^\times$ be the norm of the idele $y$ placed at $u$. Then $\mu(z\bar z)=1$ by (S4) of
\cref{p8:bc:def:step} ($z$ is a norm). And $\bar z$ is the norm of the idele $\bar y\in\cO_{\bar u}^\times$ placed at $\bar u$ (norms commute with
conjugation), so $\mu(\bar z)=1$ by hypothesis. Hence $\mu(z)=1$.
\end{proof}

\subsection{Tame actions on finite rings}\label{p8:bc3:sec:tame}

Throughout this subsection $R$ is a \emph{finite} commutative ring, $\tau$ a ring endomorphism of $R$ with $\tau^p=\mathrm{id}$ for an
integer $p\ge1$, and $m\in R$. Prime ideals of $R$ are maximal ($R/P$ is a finite domain).

\begin{definition}[tame action]\label{p8:bc3:def:tame}
$(\tau,p)$ is \emph{tame at level $m$} if
\begin{enumerate}[label=(T\arabic*)]
\item $\tau(m)=m$;
\item there is $e\in R$ with $\sum_{i<p}\tau^i(e)\equiv1\bmod m$;
\item for $0<i<p$ and every maximal ideal $P$ of $R$: if $\tau^i(x)-x\in P$ for all $x\in R$, then $m\in P$.
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{ABS}\enspace transport]\label{p8:bc3:lem:transport}
The transport construction has the following properties.
\begin{enumerate}[label=(\alph*)]
\item Let $f\colon R\to R_1$ be a ring homomorphism to a finite ring with an endomorphism $\tau_1$, $\tau_1^p=\mathrm{id}$, $f\circ\tau=\tau_1\circ
f$. If $(\tau,p)$ is tame at level $m$, then $(\tau_1,p)$ is tame at level $f(m)$. In particular this applies to $R\to R/I$ for an ideal $I$
with $\tau(I)\subset I$.
\item If $\tau^2=\mathrm{id}$, $x-\tau(x)$ is a unit for some $x\in R$, and $\tau(m)=m$, then $(\tau,2)$ is tame at level $m$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) (T1) and (T2) are carried by $f$ (with $f(e)$). (T3): if $\tau_1^i(y)-y\in P_1$ for all $y\in R_1$, then $P=f^{-1}(P_1)$ is a prime, hence
maximal, ideal of $R$ with $\tau^i(x)-x\in P$ for all $x$; so $m\in P$ and $f(m)\in P_1$.
(b) Let $c=(x-\tau x)^{-1}$; applying $\tau$ to $(x-\tau x)c=1$ gives $\tau(c)=-c$, so $e=xc$ has $e+\tau(e)=(x-\tau x)c=1$: (T2). In (T3)
only $i=1$ occurs, and $x-\tau(x)\in P$ is impossible for a unit.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace descent at a prime]\label{p8:bc3:lem:descent}
Let $(\tau,p)$ be tame at level $m$, let $V$ be an $R$-module and $t\colon V\to V$ additive with $t(av)=\tau(a)t(v)$ and $t^p=\mathrm{id}$. Let
$P$ be a maximal ideal with $m\notin P$. Then there is $r\in R\smallsetminus P$ such that $rV$ lies in the $R$-span of $V^t=\{v:t(v)=v\}$.
\end{lemma}
\begin{proof}
By (T3), for each $0<i<p$ there is $a_i\in R$ with $\tau^i(a_i)-a_i\notin P$. In the ring $R^p$ of functions $\{0,\dots,p-1\}\to R$ let
$o(a)=(\tau^z(a))_z$ for $a\in R$; then $o(a)o(b)=o(ab)$, $o(1)=1$, so the $R$-span $W$ of the $o(a)$ (with $R$ acting by constants) is a
subring. Hence $w=\prod_{0<i<p}\bigl(\tau^i(a_i)\cdot1-o(a_i)\bigr)\in W$. Its coordinates are $w_z=\prod_{0<i<p}(\tau^i(a_i)-\tau^z(a_i))$, so
$w_z=0$ for $0<z<p$ (the factor $i=z$) and $r:=w_0=\prod_i(\tau^i(a_i)-a_i)\notin P$ ($P$ is prime). For $v\in V$ let $\Lambda_v\colon
R^p\to V$, $(x_z)\mapsto\sum_zx_zt^z(v)$; it is $R$-linear. For $a\in R$, $\Lambda_v(o(a))=\sum_{z<p}t^z(av)$, which $t$ fixes ($t^p=\mathrm{id}$).
So $rv=\Lambda_v(w)$ lies in the span of $V^t$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}]\label{p8:bc3:lem:fixeddet}
Let $(\tau,p)$ be tame at level $m$, $c\in\Mat_n(R)$, and $t(v)=c\,\tau(v)$ on $\Mat_n(R)$, with $t^p=\mathrm{id}$.
\begin{enumerate}[label=(\alph*)]
\item If $P$ is a maximal ideal with $m\notin P$, some $v$ with $t(v)=v$ has $\det v\notin P$.
\item If $c=1+mY$ with $Y\in\Mat_n(R)$, some $g$ with $t(g)=g$ has $g\equiv1\bmod m$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \cref{p8:bc3:lem:descent}, $r\cdot1=\sum_is_iG_i$ with $t(G_i)=G_i$ and $r\notin P$. Expand $r^n=\det(r\cdot1)$ by multilinearity in
the columns: it is a sum of terms $\prod_js_{f(j)}\det G_f$, where $G_f$ has as $j$-th column the $j$-th column of $G_{f(j)}$. Since $t$ acts on
each column separately ($j$-th column of $c\,\tau(v)$ is $c\,\tau(v_j)$), each $G_f$ is $t$-fixed. If all $t$-fixed matrices had determinant in
$P$, then $r^n\in P$, which is false.
(b) For $v\in\Mat_n(R)$, $t(1+mv)=(1+mY)(1+m\tau v)=1+m\bigl(Y+t(v)\bigr)$, using $\tau(m)=m$. By induction $t^i(1)=1+mZ_i$ with
$Z_i\in\Mat_n(R)$. Take $e$ from (T2), $\sum_i\tau^i(e)=1+mw$. Then $g=\sum_{i<p}t^i(e\cdot1)=\sum_i\tau^i(e)(1+mZ_i)=1+m\bigl(w+\sum_i\tau^i(e)Z_i\bigr)$,
and $t(g)=g$ since $t^p=\mathrm{id}$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace separating element]\label{p8:bc3:lem:sep}
Let $d\in R$ with $d\equiv1\bmod m$, and let $M$ be a maximal ideal containing all $\tau^i(d)$. Then there is $N\in R$ with $\tau(N)=N$,
$m\mid N$, $N\equiv1\bmod M$, and $N\in P$ for every maximal ideal $P$ with $d\notin P$.
\end{lemma}
\begin{proof}
The ideals $d^lR$ decrease and $R$ is finite, so $d^lR=d^{l+1}R$ for some $l$: $d^{l+1}y=d^l$. Put $a=(1-d)(1-dy)$ and $N=\Nt(a)$. Then
$\tau(N)=N$; $m\mid1-d\mid a\mid N$; every $\tau^i(a)\equiv1\bmod M$ since $\tau^i(d)\in M$, so $N\equiv1\bmod M$; and $d^la=(1-d)(d^l-d^{l+1}y)=0$, so
$a\in P$ (hence $N\in P$) for every prime $P\not\ni d$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace Hilbert 90 for $\GL_n$ at level $m$]\label{p8:bc3:prop:h90gl}
Let $(\tau,p)$ be tame at level $m$, and let $c\in\GL_n(R)$ with $c=1+mY$ and $c\,\tau(c)\cdots\tau^{p-1}(c)=1$. Then there is $k\in\GL_n(R)$
with $k\equiv1\bmod m$ and $c\,\tau(k)=k$.
\end{proposition}
\begin{proof}
Let $t(v)=c\,\tau(v)$ on $\Mat_n(R)$. By induction $t^i(v)=c\,\tau(c)\cdots\tau^{i-1}(c)\,\tau^i(v)$, so $t^p=\mathrm{id}$, and $t(av)=\tau(a)t(v)$.
For a $t$-fixed $g$ let $\mathcal U(g)$ be the (finite) set of maximal ideals $P$ with $\det g\notin P$. By \cref{p8:bc3:lem:fixeddet}(b) there are
$t$-fixed $g\equiv1\bmod m$; choose one with $\#\,\mathcal U(g)$ maximal. If $\det g$ is a unit we are done ($k=g$). Otherwise let $M$ be a maximal
ideal containing $\det g$. From $g=t^i(g)$, $\det g=\det(c\cdots\tau^{i-1}c)\,\tau^i(\det g)$ with a unit first factor, so $\tau^i(\det g)\in M$
for all $i$; and $\det g\equiv1\bmod m$. Take $N$ from \cref{p8:bc3:lem:sep} for $d=\det g$. As $m\mid N$ and $N\equiv1\bmod M$, $m\notin M$; so
by \cref{p8:bc3:lem:fixeddet}(a) there is a $t$-fixed $v$ with $\det v\notin M$. Put $g'=g-N(g-v)$. It is $t$-fixed ($\tau N=N$), $g'\equiv
g\equiv1\bmod m$, $g'\equiv g\bmod P$ for $P\in\mathcal U(g)$ (there $N\in P$), and $g'\equiv v\bmod M$. So $\mathcal U(g')\supset\mathcal
U(g)\cup\{M\}$, contradicting maximality.
\end{proof}

\begin{corollary}[\NumberTag{ALG}\enspace units]\label{p8:bc3:cor:h90unit}
If $(\tau,p)$ is tame at level $m$ and $x\in R^\times$ has $x\equiv1\bmod m$ and $\Nt(x)=1$, then $x\,\tau(g)=g$ for some $g\in R^\times$
with $g\equiv1\bmod m$.
\end{corollary}
\begin{proof}
\Cref{p8:bc3:prop:h90gl} with $n=1$.
\end{proof}

\begin{proposition}[\NumberTag{ABS}\enspace norms at level $m$]\label{p8:bc3:prop:norm}
Let $(\tau,p)$ be tame at level $m$. Every $x\in R^\times$ with $\tau(x)=x$ and $x\equiv1\bmod m$ is $\Nt(z)$ for some $z\in R^\times$ with
$z\equiv1\bmod m$ and $z^{-1}\equiv1\bmod m$.
\end{proposition}
\begin{proof}
$H=\{z\in R^\times:z\equiv1\bmod m\}$ is a subgroup ($z^{-1}-1=-z^{-1}(z-1)$), stable under $\tau$. On the finite abelian group $H$ consider
$\Nt\colon H\to H^\tau$ and $\delta\colon H\to H$, $\delta(g)=g/\tau(g)$; $\ker\delta=H^\tau$. By \cref{p8:bc3:cor:h90unit}, $\ker\Nt\subset\delta(H)$
(if $\Nt(x)=1$ then $x=g/\tau(g)$). Hence $\#\Nt(H)=\#H/\#\ker\Nt\ge\#H/\#\delta(H)=\#H^\tau$. As $\Nt(H)\subset H^\tau$, $\Nt(H)=H^\tau$.
\end{proof}

\subsection{Profinite rings and passage to the limit}\label{p8:bc3:sec:limit}

\begin{definition}\label{p8:bc3:def:prof}
A commutative ring $O$ is \emph{profinite} if $O/NO$ is finite for every integer $N\ge1$ and the map $O\to\varprojlim_NO/N!\,O$ is bijective. For an
endomorphism $\tau$ of $O$ with $\tau^p=\mathrm{id}$ and $m\in O$ we say that $(\tau,p)$ is \emph{tame at level $m$ on $O$} if, for every $N$,
the induced endomorphism of $O_N:=O/N!\,O$ is tame at level $m\bmod N!$ (\cref{p8:bc3:def:tame}).
\end{definition}

\begin{lemma}[\NumberTag{ALG}]\label{p8:bc3:lem:profex}
$\Ohat_L$ is profinite for every number field $L$, and so is every $O$-algebra which is free of finite rank as a module over a profinite ring
$O$.
\end{lemma}
\begin{proof}
$\Ohat_L/N\Ohat_L=\prod_{u\mid N}\cO_u/N\cO_u$ is finite ($N$ is a unit in $\cO_u$ for $u\nmid N$), and $\varprojlim_N\Ohat_L/N!\,\Ohat_L
=\prod_u\varprojlim_N\cO_u/N!\,\cO_u=\prod_u\cO_u$, since each $\cO_u$ is complete and every power of its residue characteristic divides some
$N!$. A free module $O^r$ has $O^r/N O^r=(O/NO)^r$ and the limit commutes with finite products.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace passage to the limit]\label{p8:bc3:lem:konig}
Let $O$ be profinite, $\varphi_1,\dots,\varphi_k$ ring endomorphisms of $O$, and $F_1,\dots,F_s$ polynomials with coefficients in $O$ in the
unknowns $x_1,\dots,x_r$ and $\varphi_l(x_i)$. If for every $N$ the system $F_1=\dots=F_s=0$ has a solution modulo $N!\,O$ (that is, $x\in O^r$
with all $F_j(x)\in N!\,O$), then it has a solution in $O^r$.
\end{lemma}
\begin{proof}
Each $\varphi_l$ maps $N!\,O$ into itself, so the $F_j$ induce maps on $(O_N)^r$; let $\Sigma_N\subset(O_N)^r$ be the set of their common zeros. It is
finite and non-empty, and reduction maps $\Sigma_{N+1}$ into $\Sigma_N$. Let $\Sigma'_N=\bigcap_{M\ge N}\mathrm{im}(\Sigma_M\to\Sigma_N)$: a
decreasing intersection of non-empty subsets of a finite set, hence non-empty and equal to $\mathrm{im}(\Sigma_M\to\Sigma_N)$ for all large $M$; so
$\Sigma'_{N+1}\to\Sigma'_N$ is surjective. Choose $\xi_1\in\Sigma'_1$ and successively $\xi_{N+1}\in\Sigma'_{N+1}$ above $\xi_N$. The compatible
family $(\xi_N)$ is the image of a unique $x\in O^r$, and $F_j(x)\in\bigcap_NN!\,O=0$ (injectivity of $O\to\varprojlim O_N$).
\end{proof}
Conditions such as ``$k$ is invertible'' or ``$k\equiv1\bmod m$'' are expressed by further unknowns ($kk'=1$; $k=1+mW$), so the lemma applies to them.

\subsection{Hilbert 90 for unitary groups at level $m$}\label{p8:bc3:sec:uh90}

In this subsection $O$ is a profinite ring with an involution $x\mapsto\bar x$ (a ring automorphism of order dividing $2$), $\tau$ a ring
endomorphism of $O$ with $\tau^p=\mathrm{id}$ and $\tau(\bar x)=\overline{\tau(x)}$, and there is $c_0\in O$ with $\tau(c_0)=c_0$ and $c_0-\bar c_0\in
O^\times$. $\U_n(O)$, ${}^\sH$ are as in \cref{p8:bc:sec:notation} for this involution.

\begin{lemma}[\NumberTag{ABS}\enspace a polynomial is invertible modulo a characteristic polynomial]\label{p8:bc3:lem:coprime}
Let $Y\in\Mat_n(O)$, $Q=\charp_Y$ and $r\in O[X]$ with $r(Y)$ invertible. Then $rw\equiv1\bmod Q$ for some $w\in O[X]$.
\end{lemma}
\begin{proof}
Let $q=\charp_{r(Y)}$. By \cref{p8:bc:lem:charpoly}(a), $Q$ divides $q\circ r$. Since $X$ divides $q-q(0)$, $r$ divides $q\circ r-q(0)$: $q\circ r=q(0)+rh$ with
$h\in O[X]$. And $q(0)=(-1)^n\det r(Y)$ is a unit. Hence $r\cdot\bigl(-q(0)^{-1}h\bigr)\equiv1\bmod Q$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace orthonormal frames]\label{p8:bc3:lem:frame}
Let $h\in\GL_n(O)$ with $h^\sH=h$ and $\tau(h)=h$. Then there is $W\in\Mat_n(O)$ such that $g=1+W(h-1)$ satisfies $\tau(g)=g$ and $g^\sH hg=1$.
\end{lemma}
\begin{proof}
Let $B=h-1$ (hermitian, $\tau$-fixed), $Q=\charp_B$, $\Lam=O[X]/(Q)$. Then $\tau(Q)=Q$, and $\bar Q=\charp_{B^\sH}=Q$ (the characteristic polynomial
of the transpose is the same, that of the entrywise conjugate has conjugate coefficients). So $\theta\colon\sum a_iX^i\mapsto\sum\tau(a_i)X^i$ and
$\rho\colon\sum a_iX^i\mapsto\sum\bar a_iX^i$ are well-defined ring endomorphisms of $\Lam$; $\rho^2=\mathrm{id}$, $\theta\rho=\rho\theta$, $\theta^p=\mathrm{id}$.
By \cref{p8:bc3:lem:coprime} ($h=1+B$ invertible) the class of $1+X$ is a unit of $\Lam$. Evaluation $\mathrm{ev}\colon\Lam\to\Mat_n(O)$, $q\mapsto q(B)$, is
a ring homomorphism (Cayley--Hamilton) with $\mathrm{ev}(\rho q)=\mathrm{ev}(q)^\sH$ ($B^\sH=B$) and $\mathrm{ev}(\theta q)=\tau(\mathrm{ev}\,q)$ ($\tau B=B$).

\emph{Claim: there are $g,y_0\in\Lam$ with $\theta(g)=g$, $\theta(y_0)=y_0$, $g=1+Xy_0$, $g$ a unit and $g(1+X)\rho(g)=1$.} By
\cref{p8:bc3:lem:konig} (unknowns $g,g',y_0$; equations $\theta g=g$, $\theta y_0=y_0$, $gg'=1$, $g=1+Xy_0$, $g(1+X)\rho(g)=1$; $\Lam$ is profinite by
\cref{p8:bc3:lem:profex}) it suffices to solve this modulo $N!$ for each $N$. Let $\Lam_N=\Lam/N!\Lam$, a finite ring with the induced $\theta,\rho$, and
$F_N=\{x\in\Lam_N:\theta x=x\}$, a subring stable under $\rho$; let $r=\rho|_{F_N}$. The class of $c_0$ lies in $F_N$ and $c_0-r(c_0)$ is a unit, and
$r(X)=X$; so $(r,2)$ is tame at level $X$ on $F_N$ (\cref{p8:bc3:lem:transport}(b)). The unit $1+X\in F_N$ is $r$-fixed and $\equiv1\bmod X$ in $F_N$.
By \cref{p8:bc3:prop:norm}, $1+X=z\,r(z)$ with $z\in F_N^\times$, $z^{-1}\equiv1\bmod X$ in $F_N$. Then $g=z^{-1}$, $y_0=(g-1)/X$ (the cofactor in
$F_N$) solve the system modulo $N!$.

Lift $y_0$ to $y\in O[X]$ and put $T=\mathrm{ev}(g)=1+By(B)$. Then $T\,h\,T^\sH=\mathrm{ev}(g(1+X)\rho g)=1$, and $\tau(T)=\mathrm{ev}(\theta g)=T$. So
$g_1=T^\sH=1+y(B)^\sH B$ has $g_1^\sH hg_1=ThT^\sH=1$ and $\tau(g_1)=g_1$; take $W=y(B)^\sH$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace Hilbert 90 for $\U_n$ at level $m$]\label{p8:bc3:prop:uh90}
Let $m\in O$ with $\bar m=m$, and let $(\tau,p)$ be tame at level $m$ on $O$. If $s\in\U_n(O)$, $s=1+mY$ and $\Nt(s)=s\,\tau(s)\cdots\tau^{p-1}(s)=1$,
then $s\,\tau(g)=g$ for some $g\in\U_n(O)$ with $g\equiv1\bmod m$.
\end{proposition}
\begin{proof}
\emph{$\GL_n$.} By \cref{p8:bc3:lem:konig} (unknowns $k,k',W$; equations $kk'=1$, $k=1+mW$, $s\,\tau(k)=k$) and \cref{p8:bc3:prop:h90gl} applied in
each $O_N$ (where $(\tau,p)$ is tame at level $m$, and the image of $s$ is $\equiv1\bmod m$ with twisted norm $1$), there is $k\in\GL_n(O)$ with $k=1+mW$
and $s\,\tau(k)=k$.
\emph{Correction.} $h=k^\sH k$ is hermitian and invertible, and $\tau(h)=h$: $k^\sH k=(s\tau k)^\sH(s\tau k)=\tau(k)^\sH\tau(k)=\tau(k^\sH k)$ as
$s^\sH s=1$. Also $h-1=(1+mW)^\sH k-1=k-1+mW^\sH k=m(W+W^\sH k)$, using $\bar m=m$. Take $g_1=1+V(h-1)$ from \cref{p8:bc3:lem:frame} and put $g=kg_1$.
Then $g^\sH g=g_1^\sH hg_1=1$, $s\,\tau(g)=s\,\tau(k)\tau(g_1)=kg_1=g$, and $g=k+kV(h-1)=1+m\bigl(W+kV(W+W^\sH k)\bigr)$.
\end{proof}

\subsection{Norm roots at level $m$}\label{p8:bc3:sec:root}

We keep the hypotheses of \S\ref{p8:bc3:sec:uh90}. An \emph{$O$-algebra with involution} is a ring $\mathcal A$ with a ring homomorphism from $O$ to
its centre and an additive anti-multiplicative map $a\mapsto a^*$ of order $2$ with $(xa)^*=\bar xa^*$ for $x\in O$. (Example: $\Mat_k(R)$ with
$a^*=a^\sH$, for a ring $R\supset O$ with involution extending that of $O$.) For $q=\sum q_iX^i\in O[X]$ and $B\in\mathcal A$, $q(B)^*=\bar q(B^*)$.

\begin{proposition}[\NumberTag{ABS}\enspace norm roots]\label{p8:bc3:prop:root}
Let $m\in O$ with $\bar m=m$, $\tau(m)=m$, and $(\tau,p)$ tame at level $m$ on $O$. Let $Y\in\Mat_n(O)$ with $1+mY$ invertible,
\begin{equation}\label{p8:bc3:eq:cayley}
Y^\sH(1+mY)=-Y,
\end{equation}
and $Q=\charp_Y$ with $\tau(Q)=Q$. Then there are $y,z,z'\in O[X]$ such that for every $O$-algebra with involution $\mathcal A$ and every $B\in\mathcal A$ with
$Q(B)=0$:
\begin{enumerate}[label=(\roman*)]
\item $(\tau y)(B)=y(B)$;
\item $\bigl(1+mz'(B)\bigr)\bigl(1+mz(B)\bigr)=1$;
\item $\bigl(\Nt(1+mz)\bigr)(B)=1+my(B)$, where $\Nt(1+mz)=\prod_{i<p}(1+m\,\tau^iz)\in O[X]$;
\item if $B^*(1+mB)=-B$, then $(1+mB)\bigl(1+my(B)\bigr)^*=1+my(B)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The ring $\Lam$.} By \cref{p8:bc3:lem:coprime} (applied to $r=1+mX$) there are $a,w\in O[X]$ with $aQ+w(1+mX)=1$. Let $\Lam=O[X]/(Q)$; it is
profinite (\cref{p8:bc3:lem:profex}). Since $\tau Q=Q$, $\theta(\sum a_iX^i)=\sum\tau(a_i)X^i$ defines an endomorphism of $\Lam$ with $\theta^p=\mathrm{id}$.
Let $f=-Xw\in O[X]$. Evaluating $aQ+w(1+mX)=1$ at $Y$ (Cayley--Hamilton) gives $w(Y)=(1+mY)^{-1}$, so $f(Y)=Y^\sH$ by \eqref{p8:bc3:eq:cayley}.
By \cref{p8:bc:lem:charpoly}(a), $Q=\charp_Y$ divides $\charp_{f(Y)}\circ f=\bar Q\circ f$. So $\rho(\sum a_iX^i)=\sum\bar a_if^i$ defines a ring
endomorphism of $\Lam$.

\emph{Properties of $\rho$.} In $\Lam$: $w(1+mX)=1$; $\theta$ fixes $1+mX$ ($\tau m=m$), hence its inverse $w$, so $\theta\rho=\rho\theta$ (check on
constants, where $\tau$ commutes with conjugation, and on $X$). $\rho(1+mX)=1-mXw=w$ (from $w+mXw=1$). Applying $\rho$ to $w(1+mX)=1$ gives
$\rho(w)w=1$, so $\rho^2(X)=\rho(-Xw)=Xw\,\rho(w)=X$, and $\rho^2=\mathrm{id}$. Moreover $(1+mX)\rho(1+mX)=(1+mX)w=1$.

\emph{Evaluation.} Let $\mathcal A$, $B$ be as in the statement, and $\mathrm{ev}\colon\Lam\to\mathcal A$, $q\mapsto q(B)$, a ring homomorphism (as $Q(B)=0$).
From $aQ+w(1+mX)=1$, $w(B)=(1+mB)^{-1}$. If $B^*(1+mB)=-B$, then $f(B)=-Bw(B)=B^*$ and $\mathrm{ev}(\rho q)=\bar q(B^*)=\mathrm{ev}(q)^*$.

\emph{Claim: there are $g,g',y_0,u,u',\zeta,\zeta'\in\Lam$ with}
\[
\begin{gathered}\theta g=g,\quad \theta y_0=y_0,\quad gg'=1,\quad g=1+my_0,\quad (1+mX)\rho(g)=g,\\ uu'=1,\quad u=1+m\zeta,\quad u'=1+m\zeta',\quad \textstyle\prod_{i<p}\theta^i(u)=g .\end{gathered}
\]
By \cref{p8:bc3:lem:konig} it suffices to solve the system modulo $N!$. Let $\Lam_N$, $F_N=\Lam_N^\theta$ and $r=\rho|_{F_N}$ be as in the proof of
\cref{p8:bc3:lem:frame}. The class of $m$ lies in $F_N$ and is $r$-fixed ($\bar m=m$), so $(r,2)$ is tame at level $m$ on $F_N$
(\cref{p8:bc3:lem:transport}(b), with $c_0$). The unit $x=1+mX\in F_N$ has $x\equiv1\bmod m$ in $F_N$ (cofactor $X$) and $x\,r(x)=1$. By
\cref{p8:bc3:cor:h90unit} there is $g\in F_N^\times$, $g=1+my_0$ with $y_0\in F_N$, and $x\,r(g)=g$. Next, $(\theta,p)$ is tame at level $m$ on $\Lam_N$, by
\cref{p8:bc3:lem:transport}(a) applied to $O_N\to\Lam_N$ (which intertwines $\tau$ and $\theta$). As $g$ is a $\theta$-fixed unit $\equiv1\bmod m$,
\cref{p8:bc3:prop:norm} gives $u\in\Lam_N^\times$ with $u,u^{-1}\equiv1\bmod m$ and $\prod_i\theta^i(u)=g$. This solves the system modulo $N!$.

\emph{Conclusion.} Lift $y_0,\zeta,\zeta'$ to $y,z,z'\in O[X]$. (i): $\theta y_0=y_0$ says $\tau y\equiv y\bmod Q$; evaluate at $B$. (ii): $\mathrm{ev}(u'u)=1$.
(iii): the class of $\Nt(1+mz)$ is $\prod_i\theta^i(u)=g$, and $\mathrm{ev}(g)=1+my(B)$. (iv): apply $\mathrm{ev}$ to $(1+mX)\rho(g)=g$, using
$\mathrm{ev}\circ\rho=(\ )^*\circ\mathrm{ev}$.
\end{proof}

\subsection{Matching relative to an idempotent}\label{p8:bc3:sec:defs}

\cref{p8:bc:sec} defines norm roots and matching pairs for the whole group (\cref{p8:bc:def:match}). To multiply local matchings, the formal proof uses a version
relative to a self-adjoint idempotent; for $\epsilon=1$ it is the definition of \cref{p8:bc:sec}. Let $(E'/E,\mu)$ be a step and
$\epsilon\in\Af(E')$ with $\epsilon^2=\epsilon=\bar\epsilon=\sigma(\epsilon)$.

\begin{definition}\label{p8:bc3:def:matcheps}
\begin{enumerate}[label=(\alph*)]
\item For $P\in\Af(E')[X]$, a \emph{norm root for $P$ on $\epsilon$} is $z\in\Af(E')[X]$ with $(1-\epsilon)z=1-\epsilon$ such that, if some $\gamma\in G_f(E')$
has $\charp_\gamma=P$: (NR1) for every $k\ge1$ and $A\in\Mat_k(\Af(E'))$ with $P(A)=0$, $\det z(A)\in D_\mu$; (NR2) for every $\gamma\in G_f(E')$ with
$\charp_\gamma=P$, $1+\epsilon(\gamma-1)\in\RQ(\gamma,\Nsig z)$.
\item Let $K\subset G_f(E')$ be a subgroup. $f\colon G_f(E)\to\C$ and $\phi\colon G_f(E')\to\C$ form a \emph{matching pair on $\epsilon$ at level $K$} if
(MP1) of \cref{p8:bc:def:match} holds and (MP2$_\epsilon$): for every $P$ with $P^\sigma=P$ that is the characteristic polynomial of some $\bcm(g)$ with
$f(g)\ne0$ or of some $\Nsig(\delta)$ with $\phi(\delta)\ne0$, there is a norm root $z$ for $P$ on $\epsilon$ such that for all $\gamma,a\in G_f(E')$ with
$\charp_\gamma=P$ and $a\in\RQ(\gamma,\epsilon z)$: (i) $f(g)=\phi(a)$ for every $g$ with $\bcm(g)=\gamma=\Nsig(a)$; (ii) $a^{-1}\delta\in K$ for
every $\delta$ with $\Nsig(\delta)=\gamma$ and $\phi(\delta)\ne0$.
\item The \emph{cocycles of $K$ split on $\epsilon$} if for every $s\in K$ with $\Nsig(s)=1$ there is $t\in K$ with $(1-\epsilon)t=1-\epsilon$ and
$\epsilon\,t^{-1}s\,\sigma(t)=\epsilon$.
\end{enumerate}
For a set $S$ of finite places of $E$ we say \emph{above $S$} for \emph{on $\epsilon_S$}.
\end{definition}
For $\epsilon=1$: (a) and (b) are \cref{p8:bc:def:match}, and (c) is hypothesis (CS) of \cref{p8:bc:thm:tti} (with $k=t$: $s=t\,\sigma(t)^{-1}$).

\subsection{The congruence levels}\label{p8:bc3:sec:levels}

From now on $(E'/E,\mu)$ is a step, $\sigma\ne1$, $O=\Ohat_{E'}$ with complex conjugation and $\tau=\sigma$. By \cref{p8:bc3:lem:profex}, $O$ is profinite;
$\sigma^p=\mathrm{id}$ and $\sigma$ commutes with conjugation. By (S1), $E$ contains $i$ and $\omega$ with $i\omega-\overline{i\omega}=i$
(\S\ref{p8:bc:sec:notation}); $c_0=i\omega$, viewed in $O$, is $\sigma$-fixed and $c_0-\bar c_0=i$ is a unit. So the hypotheses of
\S\ref{p8:bc3:sec:uh90} hold.

\emph{The constant $C$.} Choose $x_0\in\cO_{E'}$ with $\sigma(x_0)\ne x_0$ and let $C\in\N$ be the absolute norm of the ideal $(\sigma x_0-x_0)$; then
$C\ne0$ and $C\in(\sigma x_0-x_0)$.

\begin{lemma}[\NumberTag{ALG}\enspace tameness on the integral adeles]\label{p8:bc3:lem:tameadeles}
Let $m\in O$ with $\sigma(m)=m$, and suppose $m_u\in\mathfrak p_u$ for every place $u$ of $E'$ that contains $C$ and is totally ramified over $E$. Then for
every $\epsilon\in O$ with $\sigma(\epsilon)=\epsilon$, $(\sigma,p)$ is tame at level $\epsilon m$ on $O$.
\end{lemma}
\begin{proof}
Fix $N$; $O_N=O/N!\,O=\prod_{u\mid N!}\cO_u/N!\,\cO_u$. (T1) is clear. (T2): by (S3) there is $c\in\cO_{E'}$ with $\sum_{i<p}\sigma^i(c)=\operatorname{Tr}_{E'/E}(c)=1$
($\Gal(E'/E)=\{\sigma^i\}$). (T3): the maximal ideals of $O_N$ are the $P_u=\{x:x_u\in\mathfrak p_u\}$, $u\mid N!$. Let $0<i<p$ with
$\sigma^i(x)-x\in P_u$ for all $x\in O_N$. Taking for $x$ the idempotent of the factor $\cO_u$, whose image under $\sigma^i$ is the idempotent of the factor
$\sigma^i(u)$, we get $\sigma^i(u)=u$; then $\sigma^i(y)-y\in\mathfrak p_u$ for $y\in\cO_{E'}$ says that $\sigma^i$ is in the inertia group of $u$. As $\sigma^i$
generates $\Gal(E'/E)$, $u$ is totally ramified, and $\sigma x_0-x_0\in\mathfrak p_u$, so $C\in\mathfrak p_u$. By hypothesis $m_u\in\mathfrak p_u$, so
$\epsilon m\in P_u$.
\end{proof}

\begin{remark}[wild ramification and the places above $2$]\label{p8:bc3:rem:wild}
(S3) forces $E'/E$ to be at most tamely ramified at every finite place: a ramified place $u$ of $E'$ over $w$ is the only place above $w$ and is totally ramified of degree $p$, so, for the element $c\in\cO_{E'}$ of trace $1$ given by (S3), $\operatorname{Tr}_{E'/E}(c)_w=\operatorname{Tr}_{E'_u/E_w}(c)$, and if the residue characteristic were $p$ this trace would lie in $\mathfrak p_w$ \cite[Ch.~V, \S3, Lemma~4 with $n=0$, p.~83]{Serre1979}. In particular $E'/E$ is unramified above $p$. The descent along complex conjugation needs no such condition: $c_0-\bar c_0=i$ is a unit at every place, including the places above $2$ (this is where (S1) enters).
\end{remark}

\begin{definition}[congruence levels]\label{p8:bc3:def:level}
Let $m\in O$ with all $m_u\ne0$ and $m_u\in\cO_u^\times$ for all but finitely many $u$ (so that $m$ is a unit of $\Af(E')$), and $\sigma(m)=m=\bar m$.
For a finite place $u$ of $E'$ let $K_u(m)=\{x\in\GL_n(\cO_u):x\equiv1\bmod m_u\}$. For a set $S$ of
finite places of $E$ let
\[
L_S(m)=\{g\in G_f(E'):g_u\in K_u(m)\text{ for all }u\in T_S\}.
\]
\end{definition}
Let $\beta_S=\epsilon_Sm^{-1}\in\Af(E')$ and $m_S=\epsilon_Sm\in O$; then $m_S\beta_S=\epsilon_S$, $\epsilon_S\beta_S=\beta_S$, and $\beta_S$, $m_S$ are fixed
by $\sigma$ and conjugation. For $g\in G_f(E')$:
\begin{equation}\label{p8:bc3:eq:levelmem}
g\in L_S(m)\iff\beta_S(g-1)\in\Mat_n(O).
\end{equation}
Indeed $\Rightarrow$ is the definition. Conversely, if $\beta_S(g-1)$ is integral, then for $u\in T_S$, $g_u=1+m_u(\beta_S(g-1))_u$ is integral, and so is
$g_u^{-1}=\overline{g_{\bar u}}^{\mathsf T}$ since $\bar u\in T_S$; so $g_u\in K_u(m)$. $L_S(m)$ is a subgroup, stable under $\sigma$ ($T_S$ and $m$ are). It is open: it contains $\{g\in K_0(E'):g\equiv1\bmod m'\}$ for any $m'\in\N\smallsetminus\{0\}$ with $m'\in m_u\cO_u$ for the finitely many
$u$ with $m_u\notin\cO_u^\times$ (in \cref{p8:bc3:thm:level} these $m_u$ are all equal to one integer).

\begin{proposition}[\NumberTag{ABS}\enspace cocycles split]\label{p8:bc3:prop:cs}
Let $m$ be as in \cref{p8:bc3:def:level} and suppose $(\sigma,p)$ is tame at level $m_S$ on $O$. Then the cocycles of $L_S(m)$ split above $S$.
\end{proposition}
\begin{proof}
Let $s\in L_S(m)$ with $\Nsig(s)=1$. Put $Y=\beta_S(s-1)\in\Mat_n(O)$ and $s_1=1+m_SY=1+\epsilon_S(s-1)$, the element with components $s_u$ on $T_S$ and $1$
elsewhere. It lies in $\U_n(O)$ ($T_S$ is closed under conjugation, and $s_u$ is integral for $u\in T_S$), and $\Nsig(s_1)=1+\epsilon_S(\Nsig(s)-1)=1$
($T_S$ is $\sigma$-stable). By \cref{p8:bc3:prop:uh90} (level $m_S$, $\bar m_S=m_S$) there is $t\in\U_n(O)$, $t=1+m_SW$, with $s_1\sigma(t)=t$. Then
$(1-\epsilon_S)t=1-\epsilon_S$; $\epsilon_St^{-1}s\,\sigma(t)=\epsilon_St^{-1}s_1\sigma(t)=\epsilon_S$; and $\beta_S(t-1)=\epsilon_SW$ is integral, so
$t\in L_S(m)$ by \eqref{p8:bc3:eq:levelmem}.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\enspace determinants]\label{p8:bc3:lem:det}
Let $m\in O$, $\epsilon\in O$ idempotent, $m_\epsilon=\epsilon m$, all $m_u\neq0$. Let $C_1\in\Mat_k(\Af(E'))$ be killed by a monic polynomial with
coefficients in $O$. Then $\det(1+m_\epsilon C_1)=1+m_\epsilon w$ with $w\in O$.
\end{lemma}
\begin{proof}
Componentwise. Where $\epsilon_u=0$ the determinant is $1$; put $w_u=0$. Where $\epsilon_u=1$: the eigenvalues $\lambda_j$ of $(C_1)_u$ in an algebraic
closure of $E'_u$ are roots of a monic polynomial over $\cO_u$, hence integral over $\cO_u$; so $w_u=(\det(1+m_u(C_1)_u)-1)/m_u=(\prod_j(1+m_u\lambda_j)-1)/m_u$
is an element of $E'_u$ integral over $\cO_u$, hence in $\cO_u$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace the character on units]\label{p8:bc3:lem:muunits}
Let $A$ be a set of finite places of $E'$, each step-unramified, and let $N\in\N$ be such that $\mu(\NmLK{E'}{E}d)=1$ for every $d\in O^\times$ with
$d\equiv1\bmod N$. Let $m\in O$ with $m_u=1$ for $u\in A$ and $N\mid m_u$ for $u\notin A$. Then $\mu(\NmLK{E'}{E}d)=1$ for every $d\in O^\times$ with
$d\equiv1\bmod m$.
\end{lemma}
\begin{proof}
Write $d=d_Ad_{A^c}$ (components on $A$, resp.\ off $A$, the others $1$). $d_{A^c}\equiv1\bmod N$, so $\mu(\NmLK{E'}{E}d_{A^c})=1$. The character
$\chi=\mu\circ\NmLK{E'}{E}$ of $O^\times$ is continuous with open kernel (the norm is continuous and $\ker\mu$ is open, (S4)). It is trivial on each
$\cO_u^\times$, $u\in A$ (definition of step-unramified), hence on the subgroup of $\prod_{u\in A}\cO_u^\times$ of elements with finitely many components
$\ne1$, which is dense; $\ker\chi$ is open, hence closed, so $\chi(d_A)=1$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace indicator functions match]\label{p8:bc3:prop:indicator}
Let $m$ be as in \cref{p8:bc3:def:level}, suppose $(\sigma,p)$ is tame at level $m_S$ on $O$, and suppose $\mu(\NmLK{E'}{E}d)=1$ for every $d\in O^\times$
with $d\equiv1\bmod m$. Put $L=L_S(m)$. Then $f=\one_L\circ\bcm$ and $\phi=\one_L$ form a matching pair above $S$ at level $L$.
\end{proposition}
\begin{proof}
Write $\epsilon=\epsilon_S$, $\beta=\beta_S$, $m_\epsilon=m_S$. (MP1): $\phi(k^{-1}\delta\sigma(k))=\phi(\delta)$ for $k\in L$, since $L$ is a $\sigma$-stable
subgroup.

(MP2$_\epsilon$). The support of $f$ is mapped by $\bcm$ into $L$, and $\Nsig(L)\subset L$; so each $P$ in question is $\charp_{g_0}$ for some $g_0\in L$, and
$P^\sigma=P$. Put $Y=\beta(g_0-1)\in\Mat_n(O)$ and $Q=\charp_Y\in O[X]$.

\emph{Hypotheses of \cref{p8:bc3:prop:root} for $Y$, level $m_\epsilon$.} $1+m_\epsilon Y=1+\epsilon(g_0-1)$ is unitary over $O$ (as in the proof of
\cref{p8:bc3:prop:cs}), hence invertible. For any $\gamma\in G_f(E')$, $B_\gamma:=\beta(\gamma-1)$ satisfies
\begin{equation}\label{p8:bc3:eq:cayleyg}
B_\gamma^\sH(1+m_\epsilon B_\gamma)=\beta(\gamma^{-1}-1)\bigl(1+\epsilon(\gamma-1)\bigr)=\beta(\gamma^{-1}-1)\gamma=-B_\gamma ,
\end{equation}
using $\bar\beta=\beta$, $\gamma^\sH=\gamma^{-1}$ and $\beta\epsilon=\beta$; for $\gamma=g_0$ this is \eqref{p8:bc3:eq:cayley}. Next, the coefficients of
$\charp_{\beta M}$ are $\beta^{n-j}$ times those of $\charp_M$, and $\charp_{g_0-1}(X)=P(X+1)$; $\sigma$ fixes $\beta$ and $P$, so $\sigma(Q)=Q$ (the
inclusion $O\subset\Af(E')$ is injective and commutes with $\sigma$). Finally, for any square matrix $A$ over $\Af(E')$ with $P(A)=0$, $Q(\beta(A-1))=0$:
by \cref{p8:bc:lem:charpoly}(a) for $s=\beta(X-1)$, $P=\charp_{g_0}$ divides $\charp_{s(g_0)}\circ s=Q\circ s$, and evaluate at $A$.

So \cref{p8:bc3:prop:root} gives $y,\tilde z,\tilde z'\in O[X]$. Put
\[
z=1+m_\epsilon\,\tilde z\bigl(\beta(X-1)\bigr)\in\Af(E')[X],
\]
i.e.\ $z(A)=1+m_\epsilon\tilde z(\beta(A-1))$. We show that $z$ is a norm root for $P$ on $\epsilon$ with the required properties.

\emph{$(1-\epsilon)z=1-\epsilon$:} $(1-\epsilon)m_\epsilon=0$.

\emph{(NR1).} Let $P(A)=0$, $A\in\Mat_k(\Af(E'))$, and $B=\beta(A-1)$; $Q(B)=0$. The matrix $C_1=\tilde z(B)$ is killed by the monic $\charp_{\tilde z(Y)}\in O[X]$
(\cref{p8:bc:lem:charpoly}(a): $Q\mid\charp_{\tilde z(Y)}\circ\tilde z$; evaluate at $B$). By \cref{p8:bc3:lem:det}, $\det z(A)=1+m_\epsilon w$ and likewise
$\det(1+m_\epsilon\tilde z'(B))=1+m_\epsilon w'$ with $w,w'\in O$; their product is $1$ by \cref{p8:bc3:prop:root}(ii) in $\mathcal A=\Mat_k(\Af(E'))$. So
$d=\det z(A)\in O^\times$ with $d\equiv1\bmod m$ (components $1$ off $T_S$), and $\mu(\NmLK{E'}{E}d)=1$: $d\in D_\mu$.

\emph{(NR2).} Let $\charp_\gamma=P$ and $B=B_\gamma$. Since substitution of $\beta(X-1)$ commutes with $\sigma$ on coefficients ($\sigma\beta=\beta$),
$(\Nsig z)(\gamma)=\bigl(\Nsig(1+m_\epsilon\tilde z)\bigr)(B)=1+m_\epsilon y(B)$ by \cref{p8:bc3:prop:root}(iii) ($\mathcal A=\Mat_n(\Af(E'))$ with
$a^*=a^\sH$). By \eqref{p8:bc3:eq:cayleyg} and \cref{p8:bc3:prop:root}(iv), $(1+m_\epsilon B)\bigl((\Nsig z)(\gamma)\bigr)^\sH=(\Nsig z)(\gamma)$, and
$1+m_\epsilon B=1+\epsilon(\gamma-1)$.

\emph{The key property: if $\charp_\gamma=P$, $\gamma\in L$ and $a\in G_f(E')$ with $a\in\RQ(\gamma,\epsilon z)$, then $a\in L$.} Now $B=\beta(\gamma-1)$ is
integral by \eqref{p8:bc3:eq:levelmem}. Put $Z=z(\gamma)=1+m_\epsilon\tilde z(B)$ and $Z'=1+m_\epsilon\tilde z'(B)$; $Z'Z=1$ and all these matrices commute.
The hypothesis is $a\,\epsilon Z^\sH=\epsilon Z$; multiplying on the right by $Z'^\sH$ gives $\epsilon a=\epsilon ZZ'^\sH$. Hence, using $\beta\epsilon=\beta$,
$\beta m_\epsilon=\epsilon$ and $\bar m_\epsilon=m_\epsilon$,
\[
\beta(a-1)=\beta(ZZ'^\sH-1)=\beta m_\epsilon\bigl(\tilde z(B)+\tilde z'(B)^\sH+m_\epsilon\tilde z(B)\tilde z'(B)^\sH\bigr)=\epsilon\bigl(\tilde z(B)+Z\,\tilde z'(B)^\sH\bigr),
\]
which is integral. So $a\in L$ by \eqref{p8:bc3:eq:levelmem}.

\emph{(i) and (ii) of (MP2$_\epsilon$).} Let $\charp_\gamma=P$ and $a\in\RQ(\gamma,\epsilon z)$. (i): if $\bcm(g)=\gamma=\Nsig(a)$, then $a\in L$ implies
$\gamma\in L$ ($L$ is $\sigma$-stable), and $\gamma\in L$ implies $a\in L$ (key property); so $f(g)=\one_L(\gamma)=\one_L(a)=\phi(a)$. (ii): if
$\Nsig(\delta)=\gamma$ and $\phi(\delta)\ne0$, then $\delta\in L$, so $\gamma\in L$, so $a\in L$ and $a^{-1}\delta\in L$.
\end{proof}

\subsection{The base-change level}\label{p8:bc3:sec:bclevel}

\begin{theorem}[\NumberTag{GAL}\enspace base-change level]\label{p8:bc3:thm:level}
Let $(E'/E,\mu)$ be a step, $\sigma\ne1$ in $\Gal(E'/E)$, and $H$ an open subgroup of $G_f(E)$. There are subgroups $K_u\subset\GL_n(\cO_u)$, one for each
finite place $u$ of $E'$, with the following properties. For a set $S$ of finite places of $E$ let $L_S=\{g\in G_f(E'):g_u\in K_u\text{ for }u\in T_S\}$.
\begin{enumerate}[label=(BL\arabic*)]
\item For every $S$: $L_S$ is open and $\sigma$-stable, its cocycles split above $S$, and $(\one_{L_S}\circ\bcm,\one_{L_S})$ is a matching pair above $S$ at
level $L_S$ (\cref{p8:bc3:def:matcheps}).
\item Every $g\in G_f(E)$ with $\bcm(g)_u\in K_u$ for all $u$ lies in $H$.
\item If $w$ is step-unramified and $K_0(E)_w\subset H$, then $K_u=\GL_n(\cO_u)$ for every $u$ above $w$ or $\bar w$.
\end{enumerate}
In fact $K_u=K_u(m)$ for an $m\in O$ with $m_u=1$ for almost all $u$ (\cref{p8:bc3:def:level}). In particular, for $S$ the set of all finite places,
$L=L_S$ is an open $\sigma$-stable subgroup of $K_0(E')$ with property (CS) of \cref{p8:bc:thm:tti}.
\end{theorem}

\begin{proof}
\emph{Step 1 (the places that need a level).} Since $H$ is open, $H\supset K_0(E)(N_1)$ for some $N_1\in\N$. Let $S_0$ be the set of places of $E$ dividing $N_1$,
together with their conjugates. If $g\in K_0(E)$ has $g_w=1$ for $w\in S_0$, then $g\equiv1\bmod N_1$ (at $w\notin S_0$, $N_1$ is a unit and $g_w$ is
integral), so $g\in H$. Now remove from $S_0$, one pair at a time, every pair $\{w,\bar w\}$ with $K_0(E)_w\subset H$: if $g\in K_0(E)$ is $1$ on
$S_0\smallsetminus\{w,\bar w\}$, then $g=g_{\{w,\bar w\}}\,g'$ with $g_{\{w,\bar w\}}\in K_0(E)_w\subset H$ and $g'$ equal to $1$ on $S_0$. We obtain a finite
conjugation-stable $S_0$ such that (a) every $g\in K_0(E)$ with $g_w=1$ for $w\in S_0$ lies in $H$; (b) no $w\in S_0$ has $K_0(E)_w\subset H$; and still
(c) $H\supset K_0(E)(N_1)$.

\emph{Step 2 (good places and the level).} Call a finite place $w$ of $E$ \emph{good} if $w$ is step-unramified and $w\notin S_0$. Let $A$ be the set of places of
$E'$ above a good place or above the conjugate of one. $A$ is stable under conjugation and under $\Gal(E'/E)$, and every $u\in A$ is step-unramified
(\cref{p8:bc3:lem:ofstar}). Only finitely many places are not good: $S_0$ is finite, almost all places are unramified in $E'$ \cite[Ch.~III, \S5, Thm.~1, Cor.~2, p.~53]{Serre1979},
and $\mu$, having open kernel, is
trivial on $\cO_w^\times\supset\NmLK{E'_u}{E_w}(\cO_u^\times)$ for almost all $w$. The character $\mu\circ\NmLK{E'}{E}$ has open kernel on $O^\times$, so
there is $N_2\in\N$ with $\mu(\NmLK{E'}{E}d)=1$ for $d\in O^\times$, $d\equiv1\bmod N_2$. Put $N=N_1N_2$ and define $m\in O$ by
\[
m_u=1\ (u\in A),\qquad m_u=NC\ (u\notin A),
\]
and $K_u=K_u(m)$. Then all $m_u\ne0$, $m=\bar m=\sigma(m)$, and $m_u=1$ for almost all $u$.

\emph{Step 3 (BL1).} If $u$ contains $C$ and is totally ramified, it is not step-unramified, so $u\notin A$ and $m_u=NC\in\mathfrak p_u$. By
\cref{p8:bc3:lem:tameadeles}, $(\sigma,p)$ is tame at level $\epsilon_Sm$ on $O$ for every $S$. By \cref{p8:bc3:lem:muunits} (with $N_2\mid m_u$ off $A$),
$\mu(\NmLK{E'}{E}d)=1$ for $d\in O^\times$, $d\equiv1\bmod m$. Now \cref{p8:bc3:prop:cs}, \cref{p8:bc3:prop:indicator} and the remarks after
\cref{p8:bc3:def:level} give (BL1); $L_S$ is open because it contains $\{g\in K_0(E'):g\equiv1\bmod NC\}$.

\emph{Step 4 (BL2).} Let $g\in G_f(E)$ with $\bcm(g)_u\in K_u$ for all $u$. Then $g_w$ and $g_w^{-1}$ are integral for all $w$ ($\cO_u\cap E_w=\cO_w$), so $g\in
K_0(E)$. For $w\in S_0$, no place above $w$ is in $A$ ($w$ and $\bar w$ are not good), so $\bcm(g)_u\equiv1\bmod NC$ above $w$, and hence $g_w\equiv1\bmod
N_1$ (again $\cO_u\cap E_w=\cO_w$). So $g=g_{S_0}g'$ with $g_{S_0}\in K_0(E)(N_1)\subset H$ by (c) and $g'$ equal to $1$ on $S_0$, which is in $H$ by (a).

\emph{Step 5 (BL3).} If $w$ is step-unramified and $K_0(E)_w\subset H$, then $w,\bar w\notin S_0$ by (b), so $w$ is good, every $u$ above $w$ or $\bar w$ is
in $A$, and $K_u=K_u(1)=\GL_n(\cO_u)$.

\emph{Last assertion.} For $S$ all places, $T_S$ is all places, $L_S\subset K_0(E')$, $\epsilon_S=1$, and splitting on $1$ is (CS).
\end{proof}

Nothing is asserted about automorphic representations at the places off $A$: there the theorem only provides a deep principal congruence subgroup.
This is all the formal proof uses at inert and ramified places (\S\ref{p8:bc3:sec:interface}).

\begin{remark}[departures from the formal proof]\label{p8:bc3:rem:departures}
The statements are the formal proof's; the proofs differ in the following points.
(a) the formal proof defines tameness for an arbitrary commutative ring, with a condition on \emph{all} prime ideals, and works directly on $\Ohat_{E'}$ and on
$\Ohat_{E'}[X]/(Q)$. the formal proof passes from finite rings to these rings by a limit along a non-principal ultrafilter on $\N$ (its notion of profinite ring). We
state tameness on the finite quotients only (\cref{p8:bc3:def:prof}) and pass to the limit by König's lemma (\cref{p8:bc3:lem:konig}); tameness of the
integral adeles (\cref{p8:bc3:lem:tameadeles}) is then checked at the maximal ideals of finite quotients, which are the places.
(b) the formal proof solves the involution step of \cref{p8:bc3:prop:root} in the $\theta$-fixed subring of $\Ohat_{E'}[X]/(Q)$, which it shows to be profinite; we solve it
in the fixed subring of each finite quotient and pass to the limit once, for the whole system.
(c) \Cref{p8:bc3:lem:det} is proved componentwise with eigenvalues; the formal proof uses that $\Ohat_{E'}$ is integrally closed in $\Af(E')$ and integrality of the coefficients of a
divisor of a monic polynomial.
(d) Step 1 of \cref{p8:bc3:thm:level} uses a congruence subgroup $K_0(E)(N_1)\subset H$ and a direct decomposition; the formal proof uses a compactness argument (a finite
subcover, and the tube lemma) for the same two facts.
(e) \Cref{p8:bc3:lem:frame,p8:bc3:prop:uh90,p8:bc3:prop:root} do not assume, as the formal proof does, that $(\tau,p)$ is tame at level $0$ (some element of trace exactly $1$); the formal proof uses that hypothesis only to show that the $\theta$-fixed subring of $O[X]/(Q)$ is profinite, which our route (b) does not need. \Cref{p8:bc3:prop:h90gl} is stated for finite rings (the formal proof: Artinian or profinite), which is the only case used.
\end{remark}

\subsection{Interface with \cref{p8:bc:sec} and the odd-rank argument}\label{p8:bc3:sec:interface}

\emph{Used from \cref{p8:bc:sec}:} \cref{p8:bc:def:step} (steps; (S1) for $c_0$, (S3) for (T2), (S4) for \cref{p8:bc3:lem:ofstar,p8:bc3:lem:muunits}),
\cref{p8:bc:lem:descent}(a) (norms componentwise), \cref{p8:bc:lem:charpoly}(a), \cref{p8:bc:def:rq} (root quotients), \cref{p8:bc:def:match} (as the case $\epsilon=1$
of \cref{p8:bc3:def:matcheps}), the notation of \S\ref{p8:bc:sec:notation} and the definition of step-unramified places of \S\ref{p8:bc:sec:derive}.

\emph{Supplied to the rest of the odd-rank argument:} \cref{p8:bc3:thm:level}.
In the formal proof's derivation of the weak base change (item (F1) of the formal proof's route, \S\ref{p8:bc:sec:derive}; written in \cref{p8:wbc:thm:weakbc}),
it is applied with $H$ the stabiliser of the form $f$ (open, since $f$ is smooth). With trivial local data ($Z=\emptyset$, the case used on the formal proof's main line):
the set $X$ of split matched places $w$ with $K_u$ maximal above $w$, the set $Y$ of the remaining places; the level is $\mathcal L=L_{X\cup Y}=L$, and
$K_1=\mathcal L$. Then (BL1) for all places gives hypothesis (CS) of \cref{p8:bc:thm:tti} for $K=K_1$; (BL1) for $Y$ gives the matching pair of indicator
functions above $Y$; (BL2) gives that $f$ is fixed by $\bcm^{-1}(\mathcal L)$; (BL3) gives that $\mathcal L$ is maximal above every step-unramified place at
which $f$ is spherical.
Since a matched place is step-unramified (every place above it is moved by $\sigma$, so its inertia group is trivial, and $\mu$ is trivial on $E_w^\times$, hence on the norms of local units), (BL3) applies in particular at the split matched places at which $f$ is spherical; these places therefore lie in $X$.

\emph{What this section delivers, and what it does not.} Taken literally, \cref{p8:bc3:thm:level} gives hypothesis (CS) of \cref{p8:bc:thm:tti}
only for $K=L_S$ with $S$ the set of all finite places (then $\epsilon_S=1$); for a smaller $S$, (BL1) gives a splitting on $\epsilon_S$, which is not (CS).
For general local data, prescribed above a finite set $Z$ of places of $E$, the formal proof does not use (BL1) alone. There the level is $\mathcal L=L_1\cap N$, where
$L_1$ is part of the local data and $N$ is the level of \cref{p8:bc3:thm:level} at the places of $E'$ outside $T_Z$, and $K_1=K\cap N$ with $K$ also part of
the local data. Property (CS) for $K_1$ is obtained by gluing the splitting given by (BL1) outside $T_Z$ with the splitting of $K$ above $Z$; the latter is
part of the local data and is not supplied here. The matching pair at level $K_1$ is the product of the matching pair above $Z$ (local data), matching
pairs at maximal level above $X$ (item (F2) of the formal proof's route, \cref{p8:wbc:prop:match,p8:wbc:lem:stable}) and the indicator pair given by (BL1) for $Y$, by the product rule for matching pairs on
orthogonal idempotents. (BL2) and (BL3) enter as above. For $Z=\emptyset$ the local data are trivial ($K$ and $L_1$ are the whole group and the
idempotent of $T_Z$ is $0$), and the gluing reduces to the last assertion of \cref{p8:bc3:thm:level}.
Outside the main line of the odd-rank argument (where $Z=\emptyset$), the formal proof's Shintani lift, which supplies local data above a single inert place for the level places
of the level induction, applies \cref{p8:bc3:thm:level} with $H=K_0(E)$ and uses (BL3) and (BL1) for $S$ a single place.
The remaining parts of the odd-rank argument must therefore supply (all written in \cref{p8:wbc:sec}, except the gluing of splittings, which only the level induction needs):
the gluing of two splittings on complementary $\sigma$-stable sets of places (needed only when $Z\ne\emptyset$), the product rule, the matching pairs at
the split matched places, and the assembly of all of these into the transfer level of item (F1). This section supplies only the local ingredients
(BL1)--(BL3).

The remaining parts of the main odd-rank argument (product rule, transfer level, matching pairs at split matched places, operators as functions, the
common eigenvector, transport by the twist, the eigenform property, the quadratic steps) are written in \cref{p8:wbc:sec}; the gluing of the
representations is in \cref{p8:or:sec}. The general transfer with exceptional places (gluing of splittings, local data) is needed only for the level induction.

\subsection{Comparison with the formal proof}\label{p8:bc3:sec:lean}

Differences of route and strength are recorded in \cref{p8:bc3:rem:departures,p8:bc3:rem:corr}.

\begin{remark}[Comparison with the formal proof]\label{p8:bc3:rem:corr}
(1) \emph{Same statement} (after the notation of this section is substituted): \cref{p8:bc3:lem:ofstar,p8:bc3:lem:coprime} (the direction used),
and \cref{p8:bc3:def:matcheps}, where the formal proof allows an arbitrary element in place of the idempotent $\epsilon$ and in (NR1) matrices of every size, including
size $0$, for which it holds trivially (the determinant is $1$).
(2) \emph{The text restricts to finite rings}: \cref{p8:bc3:def:tame} and \cref{p8:bc3:lem:transport,p8:bc3:lem:descent,p8:bc3:lem:fixeddet} (formal proof: every
commutative ring, with conditions at prime ideals), \cref{p8:bc3:lem:sep} (formal proof: Artinian rings), \cref{p8:bc3:prop:h90gl,p8:bc3:cor:h90unit} (formal proof: Artinian or
profinite rings), \cref{p8:bc3:prop:norm} (formal proof: finite rings, and in a second statement profinite rings). The text applies them only to finite rings.
(3) \emph{A definition is replaced}: in \cref{p8:bc3:def:prof} a profinite ring is an inverse limit of its finite quotients modulo $N!$, where the formal proof asks for
unique limits of all sequences along a non-principal ultrafilter on $\N$; tameness on such a ring means tameness on every finite quotient, at its maximal
ideals, where the formal proof asks for the condition at all prime ideals of the ring itself. \Cref{p8:bc3:lem:konig} has no counterpart in the formal proof; it replaces the formal proof's limit map
(\cref{p8:bc3:rem:departures}(a)). \Cref{p8:bc3:lem:profex} proves the formal proof's examples for the new definition, and \cref{p8:bc3:lem:tameadeles} proves tameness in
the new sense, for a fixed constant $C$ and an arbitrary $\sigma$-fixed factor $\epsilon$ (formal proof: there exists a $C$, and the factor is supplied where the lemma is
used).
(4) \emph{A hypothesis is dropped}: \cref{p8:bc3:lem:frame,p8:bc3:prop:uh90,p8:bc3:prop:root} do not assume tameness at level $0$
(\cref{p8:bc3:rem:departures}(e)); in \cref{p8:bc3:prop:root}, R states (ii) and (iii) under the hypothesis of tameness at level $m$, which the text assumes
for the whole proposition. \Cref{p8:bc3:prop:cs,p8:bc3:prop:indicator} are the formal proof's two conclusions in the special case of the integral adeles. Of the formal proof's further hypotheses, tameness at
level $0$ is dropped; integral closedness is replaced by \cref{p8:bc3:lem:det}; the element with unit skew difference and the relations between $m$,
$\epsilon$ and $\beta_S$ are established in the text, as are the profiniteness of $O$ and the compatibility of $\sigma$ with conjugation; the formal proof's group $D$ containing the units $\equiv1\bmod m$ appears as the hypothesis on $\mu$ in
\cref{p8:bc3:prop:indicator}. In \cref{p8:bc3:def:level}, R
assumes an inverse of $m$ in $\Af(E')$; the text assumes instead that $m_u$ is a unit for almost all $u$, which gives that inverse.
(5) \emph{The formulation is changed}: \cref{p8:bc3:lem:muunits} assumes one integer $N$ and proves the claim for every $m$ divisible by $N$ off $A$, where
R proves that the claim holds for all $m$ close enough to $0$ off $A$; \cref{p8:bc3:lem:det} is proved componentwise (\cref{p8:bc3:rem:departures}(c)).
\Cref{p8:bc3:thm:level} states in addition that $K_u=K_u(m)$ for an $m$ with $m_u=1$ for almost all $u$ (its proof takes $m_u\in\{1,NC\}$), and
that $L_S$ has property (CS) for $S$ the set of all finite places; R constructs this level inside its proof but does not state it. The inclusions
$K_u\subset\GL_n(\cO_u)$ and (BL1)--(BL3) are the four clauses of the formal proof's notion of a base-change level.
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\providecommand{\Fm}{\mathcal F}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\providecommand{\Zlbar}{\overline{\Z}_\ell}
\providecommand{\Flbar}{\overline{\mathbb F}_\ell}
\providecommand{\Qbar}{\overline{\Q}}
\newcommand{\orsym}{\operatorname{sym}}
\newcommand{\orK}{\mathsf K}

\section{The odd-rank theorem: quadratic steps, gluing and descent}\label{p8:or:sec}

This section proves the odd-rank theorem
\cref{p8:or:thm:odd} from the split case
(\cref{p8:sc:thm:split}), weak base change
(\cref{p8:bc:thm:weakbc,p8:wbc:thm:weakbc}), and the quadratic step
(\cref{p8:wbc:thm:qs}). Its \cref{p8:or:cor:OR} supplies the odd-rank
input (OR) to \cref{p8:m6:sec}. The proof uses the notions of matched and
step-unramified places in \cref{p8:bc:sec:derive}, the local data of
\cref{p8:ld:def:local}, and the setting of \cref{p8:sc:sec:setting}.
Relative to the formal proof's route (\cref{p8:or:rem:corr}), the proof uses members of
$\Fm$ in place of filters, applies attachment along open embeddings only to
open normal subgroups, descends crystallinity by unramified Galois descent,
and uses a finiteness statement for places of prime norm.

\phantomsection\label{p8:or:sec:intro}
Let $E$ be a CM field containing a primitive $5040$-th root of unity, and let $y$ be an eigenform of odd rank $a$ on the definite unitary group over $E$.
The split-case argument constructs the Galois representation of $y$ only under a splitting hypothesis: the place in question, and every place above $\ell$, must lie
above a split place, prime to the discriminant, of an imaginary quadratic field $\Q(\sqrt{-D})\subset E$. the formal proof removes the hypothesis as follows.
\begin{enumerate}
\item For an integer $n$, a CM extension $E'\supseteq\Q(\sqrt{-D})$ of $E$ of prime degree is chosen (Input~(QS)) such that:
\begin{itemize}
\item the places of $E'$ dividing $n$ lie above split places of $\Q(\sqrt{-D})$ prime to $D$;
\item at the places dividing $n$ the decomposition groups lie in $U=G_{E'}$, the inertia groups lie in the open normal subgroup $N=G_{E'}\cap\ker\chi$,
and at split such places the decomposition groups lie in $N$.
\end{itemize}
\item The form is base changed to $E'$ (Input~(WBC), \cref{p8:bc:sec}).
\item The split-case theorem applies over $E'$ (Input~(SC)). Restricted to $N$, its representation is attached to the system of $y$, because the Frobenius elements in $N$ sit at
places where the Hecke polynomials of $y$ and of its base change agree (\cref{p8:or:prop:restrict}).
\item Taking $n=n(T)$ larger and larger gives such representations on a family of open normal subgroups. Together they extend the first one to all of $G_E$
(\cref{p8:or:prop:glue}). The extension uses a subgroup generated by inertia elements on which all of them are trivial; it is neither patching nor
Brauer induction.
\item The local clauses at a place $w$ come from the first step alone, where $w\mid n(0)$: they descend from $E'$ to $E$ through an intertwiner on $N$
(\cref{p8:or:prop:desc}).
\end{enumerate}
The new ingredients of \TheDocument{} are:
\begin{itemize}
\item the notion of a representation of an open subgroup attached to a system (\cref{p8:or:def:attN});
\item the class field theory at one place (\cref{p8:or:lem:cft});
\item the descent of crystallinity from an open subgroup of a decomposition group that contains inertia (\cref{p8:or:lem:urdesc}).
\end{itemize}

\subsection{Setting}\label{p8:or:sec:setting}
\emph{Fields and groups.} $\Qbar\subset\C$ is the algebraic closure of $\Q$ in $\C$ and $\cc$ is complex conjugation on it.
\begin{itemize}
\item For a number field $L\subset\Qbar$ put $G_L=\Gal(\Qbar/L)$ (Krull topology). A finite place $w$ of $L$ has norm $q_w$.
For an integer $n$, $w\mid n$ means $n\in w$, the place $w$ being viewed as a prime ideal of $\cO_L$.
\item For a place $B$ of $\Qbar$ (a valuation ring of $\Qbar$) above $w$, $D_B(L)\supseteq I_B(L)$ are its decomposition and inertia groups in $G_L$. If $L\subseteq L'$,
then $D_B(L')=D_B(L)\cap G_{L'}$ and $I_B(L')=I_B(L)\cap G_{L'}$ \cite[Ch.~II, (9.5), p.~170]{Neukirch1999}.
\item Frobenius data of $L$, the filter $\Fm(L)$ and representations attached to a system over $L$ are those of \S\ref{p8:subsec:data},
\cref{p8:def:most,p8:def:attached}, read with $L$ in place of $E$.
By the sentence of \S\ref{p8:subsec:data} on other fields, these notions and the results of \cref{p8:sec:interface} and \cref{p8:ld:sec} used here hold over every CM field with a
CM type and $\mu_{5040}$; they are read over $E$ and over the step fields $E'_T$, which are such fields ((QS)(a), (c)).
The proof of \cref{p8:or:thm:odd} does not use that places of prime norm are split (it uses \cref{p8:or:lem:primenorm} instead). That fact holds for every CM
field containing $\mu_{12}$ (\cref{p8:sd9:lem:unram}(b)); it is used only to pass from Hecke eigenforms to eigenforms with a system (the remark after
\cref{p8:or:def:eig}, and \cref{p8:or:cor:OR}).
\item $E$ is a CM field with a CM type $\Phi$, $E\subset\Qbar$, and $E$ contains a primitive $5040$-th root of unity. Then $\cc E=E$ and $\cc G_E\cc=G_E$.
\item $\ell$ is a prime and $\iota\colon\C\to\Qlbar$ a field isomorphism.
\item Forms of weight $\lambda$ on $I_a$ over a CM field $L$ with CM type, spherical places, the operators $T_{w,i}$ and Hecke polynomials are those of \cref{p8:bc:sec},
\S\S\ref{p8:bc:sec:notation}, \ref{p8:bc:sec:derive} (Part~III's notions over $L$). For a step, $\bcm\lambda$ is the weight of \cref{p8:bc:def:bcweight}.
\end{itemize}

\begin{definition}[Eigenforms with a system]\label{p8:or:def:eig}
Let $L$ be a CM field with CM type, $y$ a form on $I_a$ over $L$, and $P=(P_u)_u$ a family of complex polynomials indexed by the finite places of $L$.
$y$ is an \emph{eigenform with system $P$} if $y\neq0$ and, for all but finitely many finite places $u$ with $q_u$ prime:
\begin{itemize}
\item $u$ is split;
\item $y$ is spherical at $u$;
\item $T_{u,i}y=t_iy$ for $0\le i\le a$;
\item $P_u=\sum_{i=0}^a(-1)^iq_u^{i(i-1)/2}t_iX^{a-i}$, the Hecke polynomial of $y$ at $u$.
\end{itemize}
\end{definition}
Two remarks on this definition.
\begin{itemize}
\item Since $y\ne0$, the $t_i$ are determined by $y$. So $y$ has at most one Hecke polynomial at a split place $u$.
\item A Hecke eigenform in the sense of \S\ref{p8:subsec:data} on $I_a$ over $E$ is an eigenform with system $P_y$. Indeed, it is spherical at all but finitely many
places and an eigenvector at all but finitely many split places, and places of prime norm are split (remark after
\cref{p8:def:datum}; for every CM field containing $\mu_{12}$, \cref{p8:sd9:lem:unram}(b)).
\end{itemize}

\begin{definition}[Representations of open subgroups attached to a system]\label{p8:or:def:attN}
Let $N\subseteq G_E$ be an open subgroup and $P=(P_w)_w$ a family of complex polynomials indexed by the finite places of $E$. A homomorphism
$\rho\colon N\to\GL_n(\Qlbar)$ is \emph{attached to $P$ on $N$} if:
\begin{enumerate}[label=\textup{(At\arabic*$_N$)}]
\item $\rho$ is continuous;
\item the trace form on the $\Qlbar$-span of $\rho(N)$ is non-degenerate;
\item for every $\eta>0$, the set of Frobenius data $(w,B,\varphi)$ of $E$ such that either $\varphi\notin N$, or $\varphi\in N$ and every coefficient of
$\det(X-\rho(\varphi))-\iota P_w$ has absolute value $\le\eta$, lies in $\Fm(E)$.
\end{enumerate}
\end{definition}
For $N=G_E$ this is \cref{p8:def:attached}. If $\rho\colon G_E\to\GL_n(\Qlbar)$ is attached to $P$ and $N$ is normal, then $\rho|_N$ is attached to $P$ on $N$:
\begin{itemize}
\item (At1$_N$): restriction of a continuous map;
\item (At3$_N$) is weaker than (At3);
\item (At2$_N$) is \cref{p8:or:lem:clifford}.
\end{itemize}

\emph{Characters.} A \emph{character} of $G_E$ is a continuous homomorphism $\chi\colon G_E\to\Q/\Z$, with $\Q/\Z$ discrete; so $\ker\chi$ is open.
\begin{itemize}
\item Put $\chi^{\cc}(g)=\chi(\cc g\cc)$ and $\orsym\chi=\chi+\chi^{\cc}$.
\item Put $U_\chi=\ker\orsym\chi$ and $N_\chi=U_\chi\cap\ker\chi$. Both are open normal subgroups of $G_E$, as kernels of homomorphisms to an abelian
group.
\item $E'_\chi=\Qbar^{U_\chi}$, so that $U_\chi=G_{E'_\chi}$; and $L_\chi=\Qbar^{\ker\chi}$, a finite cyclic extension of $E$.
\item For $a\in\Af(E)^\times$ let $(a,L_\chi/E)\in\Gal(L_\chi/E)$ be the global norm residue symbol of the idele with component $a$ at the finite places
and $1$ at the infinite ones \cite[Ch.~VI, (5.5), p.~391]{Neukirch1999}.
\item Put $\mu_\chi(a)=\exp\bigl(2\pi i\,\bar\chi((a,L_\chi/E))\bigr)$, where $\bar\chi$ is the character of $\Gal(L_\chi/E)$ induced by $\chi$.
\end{itemize}
For $w$ a finite place, $\iota_w(x)$ denotes the finite idele with component $x\in E_w^\times$ at $w$ and $1$ elsewhere. Matched and step-unramified places
of a step are those of \S\ref{p8:bc:sec:derive}.

\subsection{The three inputs}\label{p8:or:sec:inputs}
A place $v$ of $\Q(\sqrt{-D})$ ($D\equiv3\bmod4$) is \emph{SPD} if it is split and prime to $D$ in the sense of \S\ref{p8:sd9:sec:setting}.

\begin{enumerate}[label=\textup{(\Roman*)}]
\item[\textup{(SC)}] \emph{(The split case; the split-case argument: \cref{p8:sc:thm:split}.)}
\begin{itemize}
\item Data: a CM field $L\subset\Qbar$ with CM type, containing a primitive $5040$-th root of unity and $\Q(\sqrt{-D})$ with $D\equiv3\bmod4$; an odd
$a\ge1$; a finite place $u$ of $L$ such that $u$ and every place of $L$ above $\ell$ lie above SPD places of $\Q(\sqrt{-D})$.
\item Then for every weight $\kappa$ and every eigenform $F$ on $I_a$ over $L$ of weight $\kappa$ with system $P'$ (\cref{p8:or:def:eig}):
\begin{enumerate}[label=(\roman*)]
\item there is $r\colon G_L\to\GL_a(\Qlbar)$ attached to $P'$;
\item every $r$ attached to $P'$ satisfies, if $F$ is spherical at $u$ and $B$ is a place of $\Qbar$ above $u$, the clauses (a), (b), (c) of
\cref{p8:thm:main}(ii) read over $L$: for $y=F$, $\rho=r$, $w=u$, $n=a$, jumps $J_\sigma(\kappa)$ formed with the CM type of $L$.
\end{enumerate}
\end{itemize}
This is \cref{p8:sc:thm:split} of \cref{p8:sc:sec}, read with $E:=L$, $d_0:=D$, $(P,\kappa,f):=(P',\kappa,F)$. The hypotheses match:
\begin{itemize}
\item \emph{Field.} \Cref{p8:sc:thm:split} is stated and proved for every CM field with a CM type, $\mu_{5040}$ and $\Q(\sqrt{-d_0})$, $d_0\equiv3\bmod4$, without Weil
data (\S\ref{p8:sc:sec:out}, ``Field''), and its jumps are formed with that CM type; this is the field datum of (SC).
\item \emph{Places.} \cref{p8:sc:sec}'s condition ``$u(u)$ is SPD and $u(w)$ is SPD for every place $w$ above $\ell$'', $u(x)$ the place of $\Q(\sqrt{-d_0})$ below $x$
(\S\ref{p8:sc:sec:setting}), is the condition on $u$ and on the places above $\ell$ in (SC).
\item \emph{Eigenforms.} \cref{p8:sc:sec}'s ``eigenform for $P$'' (\S\ref{p8:sc:sec:setting}: $f\ne0$ and, for all but finitely many finite places $w$ with $q_w$ prime, $w$ is split
and $f$ has Hecke polynomial $P_w$ at $w$, i.e.\ is spherical at $w$ with $T_{w,j}f=t_jf$ for all $j$; the formal proof's eigenform notion) is \cref{p8:or:def:eig} (the
$T_{w,j}$ with $j>a$ are $0$).
\item \emph{Conclusions.} \cref{p8:sc:sec}'s (i) is (i); \cref{p8:sc:sec}'s (ii) (good at $A$, the jumps $J_{\sigma_{e,g}}(\kappa)$ at every local datum $(e,j)$ at $A$ and every $g$, and, for
split $u$ with Hecke polynomial $V$, $\iota V$ kills every geometric Frobenius at $A$) is (ii), with $B=A$.
\end{itemize}
\cref{p8:sc:sec}'s forms of weight $\kappa$ are those of \cref{p8:sd9:sec} (\S\ref{p8:sd9:sec:setting}); that the eigenforms $F_T$ produced by (WBC) are such forms is said where (SC)
is applied (proof of \cref{p8:or:thm:odd}, set-up).
\item[\textup{(WBC)}] \emph{(Weak base change; \cref{p8:bc:sec}; proved in \cref{p8:wbc:thm:weakbc}.)} \Cref{p8:bc:thm:weakbc}, verbatim:
\begin{itemize}
\item ``Let $(E'/E,\mu)$ be a step such that $E'$ also contains a primitive root of unity of order $5040$ (automatic, as $E\subset E'$), $\lambda$ a weight of $E$, and
$f\in M_\lambda(E)$, $f\ne0$. Then there are $F\in M_{\bcm\lambda}(E')$ and polynomials $(P'_u)_u$ indexed by the finite places of $E'$ such that:
\item (a) ($F$ is an eigenform) $F\ne0$, and for all but finitely many finite places $u$ of $E'$ with $q_u$ prime, $u$ is split and $F$ is spherical at
$u$ with Hecke polynomial $P'_u$;
\item (b) (weak base change) for every finite place $w$ of $E$ and every place $u$ of $E'$ above $w$: if $w$ is step-unramified and $f$ is spherical at
$w$, then $F$ is spherical at $u$; and if $w$ is matched and split, then for every Hecke polynomial $P$ of $f$ at $w$, $u$ is split and $P$ is a Hecke
polynomial of $F$ at $u$.''
\end{itemize}
Its (a) says that $F$ is an eigenform with system $P'$ in the sense of \cref{p8:or:def:eig}.
This is \cref{p8:wbc:thm:weakbc} of \cref{p8:wbc:sec}. The hypotheses match: the same step $(E'/E,\mu)$ (\cref{p8:bc:def:step}), weight $\lambda$ of $E$ and form $f\ne0$;
\cref{p8:wbc:sec} does not assume the root of unity in $E'$ (remark after \cref{p8:wbc:thm:weakbc}), so its statement is the quoted one with one hypothesis fewer.
The conclusions (a), (b) are the quoted ones word for word.
\item[\textup{(QS)}] \emph{(The quadratic step; proved in \cref{p8:wbc:thm:qs}.)} For every integer $n\ge1$ there are a character $\chi$ of $G_E$ and an integer $D\equiv3\bmod4$ such that,
with $U=U_\chi$, $N=N_\chi$, $E'=E'_\chi$:
\begin{enumerate}[label=(\alph*)]
\item $(E'/E,\mu_\chi)$ is a step (\cref{p8:bc:def:step}), $E'$ carrying a CM type over $\Phi$;
\item there is $m\in\N$ such that every subgroup $H$ of $G_E$ containing $I_B(E)$ for every place $B$ above a finite place $x$ with $x\nmid n$ and $q_x\le m$
satisfies: for every $g\in G_E$ there is $h\in H$ with $gh\in N$;
\item $\Q(\sqrt{-D})\subseteq E'$, and every place of $E'$ dividing $n$ lies above an SPD place of $\Q(\sqrt{-D})$;
\item for every finite place $x$ of $E$ with $x\mid n$ and every $B$ above $x$: $D_B(E)\subseteq U$, $I_B(E)\subseteq N$, and if $x$ is split,
$D_B(E)\subseteq N$.
\end{enumerate}
This is \cref{p8:wbc:thm:qs} of \cref{p8:wbc:sec}, word for word: \cref{p8:wbc:sec} proves it for the field $E$ of \S\ref{p8:or:sec:setting} (a CM field with CM type $\Phi$
containing a primitive $5040$-th root of unity; \S\ref{p8:wbc:sec:qs}), in the notation for characters of \S\ref{p8:or:sec:setting}.
\end{enumerate}
(SC) is proved: it is \cref{p8:sc:thm:split}, the output of the split-case argument.
(WBC) is \cref{p8:bc:sec}'s statement, derived from the twisted trace identity in \cref{p8:wbc:thm:weakbc}. (QS) is the formal proof's construction, written in \cref{p8:wbc:sec},
\cref{p8:wbc:thm:qs}.

\subsection{Decomposition groups, inertia groups, and class field theory at one place}\label{p8:or:sec:cft}

\begin{lemma}[\NumberTag{GAL}\,\NumberTag{ALG}\enspace Restriction]\label{p8:or:lem:DI}
Let $E\subset\Qbar$ be any number field (not only the field of the setting), $L/E$ a finite Galois extension in $\Qbar$, $B$ a place of $\Qbar$ above a finite place $w$ of $E$, and $\mathfrak P=B\cap L$. Restriction
$G_E\to\Gal(L/E)$ maps $D_B(E)$ onto the decomposition group $D_{\mathfrak P}$ of $\mathfrak P$ in $\Gal(L/E)$, and $I_B(E)$ onto its inertia group
$I_{\mathfrak P}$.
\end{lemma}
\begin{proof}
\emph{Inclusions.} The images lie in $D_{\mathfrak P}$ and $I_{\mathfrak P}$ \cite[Ch.~II, (9.4), p.~169]{Neukirch1999}, applied to the inclusion $L\subseteq\Qbar$
with base field $E$.

\emph{Decomposition groups.} Let $\sigma\in D_{\mathfrak P}$ and extend it to $\tau\in G_E$. Then $\tau B\cap L=\sigma\mathfrak P=\mathfrak P$. By
\cite[Ch.~II, (9.1), p.~167]{Neukirch1999} (for the infinite extension $\Qbar/L$) some $\rho\in G_L$ has $\rho\tau B=B$. So $\rho\tau\in D_B(E)$, and
$\rho\tau$ restricts to $\sigma$.

\emph{Inertia groups.} Let $\sigma\in I_{\mathfrak P}$, and take $\tau\in D_B(E)$ above $\sigma$, as just shown. Then $\tau$ acts on the residue field
$\kappa(B)$ trivially on $\kappa(\mathfrak P)$. The map $D_B(L)\to\Aut(\kappa(B)/\kappa(\mathfrak P))$ is surjective
\cite[Ch.~II, (9.9), p.~172]{Neukirch1999}, and $D_B(L)=D_B(E)\cap G_L$. So there is $\rho\in D_B(E)\cap G_L$ acting on $\kappa(B)$ as $\tau$ does. Then
$\tau\rho^{-1}\in I_B(E)$, and $\tau\rho^{-1}$ restricts to $\sigma$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Splitting]\label{p8:or:lem:split}
Let $L/E$ be finite Galois in $\Qbar$, $w$ a finite place of $E$, and $B$ above $w$.
\begin{enumerate}[label=(\alph*)]
\item If $D_B(E)\subseteq G_L$, then every place $u$ of $L$ above $w$ has $q_u=q_w$ and trivial decomposition group. In particular every $\sigma\ne1$ in
$\Gal(L/E)$ moves $u$, and the inertia group of $u$ is trivial.
\item If $I_B(E)\subseteq G_L$, then $w$ is unramified in $L$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \cref{p8:or:lem:DI}, $D_{\mathfrak P}=1$ for $\mathfrak P=B\cap L$. The places above $w$ are the $\sigma\mathfrak P$, $\sigma\in\Gal(L/E)$
\cite[Ch.~II, (9.1)]{Neukirch1999}, with decomposition groups $\sigma D_{\mathfrak P}\sigma^{-1}=1$ \cite[Ch.~II, p.~169]{Neukirch1999}. By
\cite[Ch.~I, (9.6), p.~57]{Neukirch1999}, $\#I_u=e$ and $(D_u:I_u)=f$ (the residue extension is separable, the fields being finite). So $e=f=1$ and
$q_u=q_w^f=q_w$.
(b) By \cref{p8:or:lem:DI}, $I_{\mathfrak P}=1$, so $e=\#I_{\mathfrak P}=1$ at $\mathfrak P$ \cite[Ch.~I, (9.6)]{Neukirch1999}, and at its conjugates.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Inertia and one Frobenius element]\label{p8:or:lem:decfrob}
Let $N\subseteq G_E$ be an open subgroup and $B$ a place above a finite place $w$ of $E$. If $I_B(E)\subseteq N$ and some geometric Frobenius
$\varphi$ at $B$ lies in $N$, then $D_B(E)\subseteq N$.
\end{lemma}
\begin{proof}
$D'=D_B(E)\cap N$ is an open subgroup of the compact group $D_B(E)$ containing $I_B(E)$. By \cite[Ch.~II, (9.9)]{Neukirch1999},
$D_B(E)/I_B(E)\cong\Gal(\kappa(B)/\kappa(w))$. The image $H$ of $D'$ is a closed subgroup of finite index, hence $H=\Gal(\kappa(B)/k')$ for the finite
extension $k'=\kappa(B)^H$ of $\kappa(w)$ (infinite Galois theory, \cite[Ch.~II, \S9, p.~167]{Neukirch1999}). $H$ contains the image of $\varphi^{-1}$,
which is $x\mapsto x^{q_w}$. So every $x\in k'$ satisfies $x^{q_w}=x$, and $k'=\kappa(w)$. Hence $H$ is everything, $D'I_B(E)=D_B(E)$, and since
$I_B(E)\subseteq D'$, $D'=D_B(E)$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\,\NumberTag{ALG}\enspace Finite ramification]\label{p8:or:lem:ram}
Let $N\subseteq G_E$ be open. For all but finitely many finite places $w$ of $E$, $I_B(E)\subseteq N$ for every $B$ above $w$.
\end{lemma}
\begin{proof}
$N$ contains $G_L$ for a finite Galois $L/E$ (the $G_L$ form a basis of neighbourhoods of $1$). Almost all primes of $L$ are unramified over $E$
\cite[Ch.~III, \S5, Thm.~1, Cor.~2, p.~53]{Serre1979}. For $w$ below none of the finitely many ramified primes, $I_{\mathfrak P}=1$
\cite[Ch.~I, (9.6)]{Neukirch1999}, and $I_B(E)\subseteq G_L\subseteq N$ by \cref{p8:or:lem:DI}.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Places of prime norm]\label{p8:or:lem:primenorm}
Let $L$ be a CM field. Only finitely many finite places $w$ of $L$ with $q_w$ prime satisfy $\bar w=w$.
\end{lemma}
\begin{proof}
Choose $y\in\cO_L$ with $y\ne\bar y$ ($L$ is not fixed by conjugation, and $L$ is the fraction field of $\cO_L$). Let $w=\bar w$ with $q_w=p$ prime. Then
$\cO_L/w=\mathbb F_p$, so $y-k\in w$ for some $k\in\Z$. Conjugating, $\bar y-k\in\bar w=w$. Hence $y-\bar y\in w$. Only finitely many prime ideals
contain $y-\bar y\ne0$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace Class field theory at one place]\label{p8:or:lem:cft}
Let $\chi$ be a character of $G_E$, $w$ a finite place of $E$, and $B$ above $w$.
\begin{enumerate}[label=(\alph*)]
\item For $x\in E_w^\times$ there is $s\in D_B(E)$ with $\mu_\chi(\iota_w(x))=\exp(2\pi i\chi(s))$.
\item If $x\in\cO_w^\times$, $s$ can be taken in $I_B(E)$.
\end{enumerate}
Hence: if $\chi(D_B(E))=0$, then $\mu_\chi$ is trivial on $\iota_w(E_w^\times)$; and if $\chi(I_B(E))=0$, then $\mu_\chi$ is trivial on $\iota_w(\cO_w^\times)$.
\end{lemma}
\begin{proof}
Let $L=L_\chi$ and $\mathfrak P=B\cap L$.
\begin{itemize}
\item By \cite[Ch.~VI, (5.6), p.~391]{Neukirch1999}, $(\iota_w(x),L/E)=(x,L_{\mathfrak P}/E_w)$, the local norm residue symbol, viewed in $\Gal(L/E)$ through
$\Gal(L_{\mathfrak P}/E_w)\hookrightarrow\Gal(L/E)$. The image of this embedding is $D_{\mathfrak P}$, and it carries the inertia group of
$L_{\mathfrak P}/E_w$ onto $I_{\mathfrak P}$ \cite[Ch.~II, (9.6), p.~170]{Neukirch1999}.
\item The local symbol takes values in $\Gal(L_{\mathfrak P}/E_w)$ \cite[Ch.~V, (1.3), pp.~320--321]{Neukirch1999}. It maps $\cO_w^\times=U^{(0)}$ into
$G^0(L_{\mathfrak P}/E_w)$ \cite[Ch.~V, (6.2), p.~354]{Neukirch1999}, with $n=0$. And $G^0=G_0$ is the inertia group
\cite[Ch.~II, \S10, pp.~177, 180]{Neukirch1999}: $G^t=G_{\psi(t)}$ and $\psi(0)=0$.
\end{itemize}
By \cref{p8:or:lem:DI}, the resulting element of $D_{\mathfrak P}$ (resp.\ $I_{\mathfrak P}$) is the restriction of some $s\in D_B(E)$ (resp.\ $I_B(E)$).
Finally $\bar\chi(s|_L)=\chi(s)$.
\end{proof}
Only the vanishing of $\mu_\chi$ on subgroups is used; it does not depend on the normalisation of the reciprocity map, and (S4) of \cref{p8:bc:def:step} is unchanged if $\mu$ is
replaced by $\mu^{-1}$.

\begin{corollary}[\NumberTag{GAL}\enspace Matched and step-unramified places]\label{p8:or:cor:matched}
Let $\chi$ be a character such that $(E'_\chi/E,\mu_\chi)$ is a step, $w$ a finite place of $E$, and $B$ above $w$.
\begin{enumerate}[label=(\alph*)]
\item If $D_B(E)\subseteq N_\chi$, then $w$ is matched.
\item If $D_B(E)\subseteq U_\chi$ and $I_B(E)\subseteq N_\chi$, then $w$ is step-unramified.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) $\chi$ vanishes on $D_B(E)\subseteq\ker\chi$, so $\mu_\chi$ is trivial on $\iota_w(E_w^\times)$ (\cref{p8:or:lem:cft}). Every place $u$ of $E'_\chi$ above
$w$ has $q_u=q_w$ and is moved by every $\sigma\ne1$ (\cref{p8:or:lem:split}(a), $D_B(E)\subseteq U_\chi=G_{E'_\chi}$).

(b) Let $u$ be above $w$.
\begin{itemize}
\item By \cref{p8:or:lem:split}(a), the inertia group of $u$ in $\Gal(E'_\chi/E)$ is trivial. It is not the whole group, which has prime order.
\item For $y\in\cO_u^\times$, $\NmLK{E'_u}{E_w}(y)\in\cO_w^\times$. Moreover $\chi(I_B(E))=0$, as $I_B(E)\subseteq\ker\chi$. By \cref{p8:or:lem:cft},
$\mu_\chi(\iota_w(\NmLK{E'_u}{E_w}(y)))=1$.
\end{itemize}
\end{proof}

\subsection{Representations of open subgroups}\label{p8:or:sec:open}

\begin{lemma}[\AnalysisTag{REP}\enspace Normal subgroups]\label{p8:or:lem:clifford}
Let $\rho\colon G\to\GL_n(\Qlbar)$ be a homomorphism of a group whose trace form on the span of $\rho(G)$ is non-degenerate, and $H\subseteq G$ a normal
subgroup. Then the trace form on the span of $\rho(H)$ is non-degenerate.
\end{lemma}
\begin{proof}
By \cref{p8:lem:nondeg} it suffices to show that $V=\Qlbar^n$ is a semisimple $H$-module, given that it is a semisimple $G$-module. It suffices to treat a
simple $G$-submodule $V_1\ne0$. Let $W\subseteq V_1$ be a non-zero $H$-submodule of minimal dimension; it is simple. For $g\in G$, $\rho(g)W$ is an
$H$-submodule ($H$ is normal), and it is simple. $\sum_g\rho(g)W$ is a non-zero $G$-submodule of $V_1$, hence equal to $V_1$. A sum of simple submodules is
semisimple.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Comparison on intersections]\label{p8:or:lem:conj}
Let $N_1,N_2\subseteq G_E$ be open normal subgroups and $\rho_k\colon N_k\to\GL_n(\Qlbar)$ attached to the same $P$ on $N_k$ ($k=1,2$). Then
$\det(X-\rho_1(g))=\det(X-\rho_2(g))$ for $g\in N_1\cap N_2$. There is $Z\in\GL_n(\Qlbar)$ with $\rho_2(g)Z=Z\rho_1(g)$ for all $g\in N_1\cap N_2$.
\end{lemma}
\begin{proof}
\emph{Characteristic polynomials.} Let $g\in N_1\cap N_2$, $\varepsilon>0$, and let $c_i(\cdot)$ be the coefficient of $X^i$ in $\det(X-\cdot)$.
\begin{itemize}
\item The set $V_0$ of $s\in N_1\cap N_2$ with $|c_i(\rho_k(s))-c_i(\rho_k(g))|\le\varepsilon$ for all $i$ and $k$ is open and contains $g$: the $c_i\circ\rho_k$
are continuous, and closed balls are open.
\item Let $\mathcal X_k\in\Fm(E)$ be the set of (At3$_{N_k}$) for $\eta=\varepsilon$. By \cref{p8:def:most}(a) for $\mathcal X_1\cap\mathcal X_2\in\Fm(E)$
(\cref{p8:lem:filter}(a)) and $V=V_0$, there are a non-empty open $U\subseteq V_0$ and a finite set $S$ such that every datum at a place $w\notin S$ with
$\varphi\in U$ lies in $\mathcal X_1\cap\mathcal X_2$.
\item By \cref{p8:lem:cheb} there is such a datum $(w,B,\varphi)$. As $\varphi\in N_1\cap N_2$,
$|c_i(\rho_k(\varphi))-\iota c_i(P_w)|\le\varepsilon$ for $k=1,2$.
\end{itemize}
The ultrametric inequality gives $|c_i(\rho_1(g))-c_i(\rho_2(g))|\le\varepsilon$. As $\varepsilon$ is arbitrary, the polynomials agree.

\emph{Conjugacy.} In particular $\tr\rho_1=\tr\rho_2$ on $N_1\cap N_2$. The intersection is normal in $N_1$ and in $N_2$, so both restrictions satisfy (At2) by
\cref{p8:or:lem:clifford}. \Cref{p8:lem:nondeg} (last claim, for the group $N_1\cap N_2$) gives an isomorphism, i.e.\ $Z$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Transfer of the filter]\label{p8:or:lem:transfer}
Let $E\subseteq E'$ be finite in $\Qbar$ and $\mathcal X'\in\Fm(E')$. Let $\mathcal X$ be the set of Frobenius data $(w,B,\varphi)$ of $E$ with the
property: if $(B\cap E',B,\varphi)$ is a Frobenius datum of $E'$, it lies in $\mathcal X'$. Then $\mathcal X\in\Fm(E)$.
\end{lemma}
\begin{proof}
Let $V\subseteq G_E$ be non-empty open.
\begin{itemize}
\item If $V\cap G_{E'}=\emptyset$, take $U=V$: for $\varphi\in V$, $\varphi\notin G_{E'}$, so $(B\cap E',B,\varphi)$ is never a datum of $E'$, and every datum with
$\varphi\in V$ lies in $\mathcal X$.
\item Otherwise $V\cap G_{E'}$ is non-empty and open in $G_{E'}$. By \cref{p8:def:most}(a) over $E'$ there are $U\subseteq V\cap G_{E'}$, non-empty and open
in $G_{E'}$ (hence in $G_E$, as $G_{E'}$ is open), and a finite set $S'$ of places of $E'$, such that every datum of $E'$ at $u\notin S'$ with Frobenius
element in $U$ lies in $\mathcal X'$. Let $S$ be the finite set of places of $E$ below $S'$. If $(w,B,\varphi)$ is a datum of $E$ with $w\notin S$ and
$\varphi\in U$, and $(B\cap E',B,\varphi)$ is a datum of $E'$, then $B\cap E'\notin S'$, so it lies in $\mathcal X'$.
\end{itemize}
\end{proof}

\begin{proposition}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace Restriction to $N_\chi$ is attached to the system of $f$]\label{p8:or:prop:restrict}
Let $\chi$ be a character with $(E'/E,\mu_\chi)$ a step, $E'=E'_\chi$, $N=N_\chi$. Assume:
\begin{itemize}
\item $f$ is an eigenform on $I_a$ over $E$ with system $P$, and $F$ is an eigenform on $I_a$ over $E'$ with system $P'$;
\item for every split matched $w$ of $E$, every Hecke polynomial of $f$ at $w$ is a Hecke polynomial of $F$ at every place above $w$ (as in (WBC)(b));
\item $r'\colon G_{E'}\to\GL_a(\Qlbar)$ is attached to $P'$ over $E'$.
\end{itemize}
Then $r'|_N$ is attached to $P$ on $N$.
\end{proposition}
\begin{proof}
(At1$_N$): $N\subseteq U_\chi=G_{E'}$ is open, and $r'$ is continuous. (At2$_N$): $N$ is normal in $G_E$, hence in $G_{E'}$; use \cref{p8:or:lem:clifford}.

(At3$_N$). Fix $\eta>0$ and define three sets.
\begin{itemize}
\item $\mathcal X'$: the set of data $(u,B,\varphi)$ of $E'$ such that all coefficients of $\det(X-r'(\varphi))-\iota P'_u$ have absolute value $\le\eta$ and $F$ has
Hecke polynomial $P'_u$ at $u$. It lies in $\Fm(E')$, by (At3) for $r'$, \cref{p8:or:def:eig} for $F$, and \cref{p8:lem:filter}(a), (c).
\item $\mathcal X\in\Fm(E)$: the set of \cref{p8:or:lem:transfer} for $\mathcal X'$.
\item $\mathcal Y\in\Fm(E)$: the set of data at the places $w$ at which $f$ has Hecke polynomial $P_w$ (so $w$ is split) and at which $I_B(E)\subseteq N$ for
every $B$ above $w$ (\cref{p8:or:def:eig}, \cref{p8:or:lem:ram}, \cref{p8:lem:filter}(c)).
\end{itemize}
Let $(w,B,\varphi)\in\mathcal X\cap\mathcal Y$ with $\varphi\in N$. We show that it satisfies the condition of (At3$_N$).
\begin{itemize}
\item By \cref{p8:or:lem:decfrob}, $D_B(E)\subseteq N$; by \cref{p8:or:cor:matched}(a), $w$ is matched. It is split.
\item Let $u=B\cap E'$. Then $P_w$ is a Hecke polynomial of $F$ at $u$, and $u$ is split. $q_u=q_w$ is prime (\cref{p8:or:lem:split}(a)), and $u\nmid\ell$
because $w\nmid\ell$.
\item $\varphi\in N\subseteq G_{E'}$ lies in $D_B(E')$, and $\varphi^{-1}(x)\equiv x^{q_w}=x^{q_u}$ modulo the maximal ideal of $B$. So $(u,B,\varphi)$ is a
Frobenius datum of $E'$, and it lies in $\mathcal X'$.
\item Hence $F$ has Hecke polynomial $P'_u$ at $u$, and $P'_u=P_w$ by uniqueness (\cref{p8:or:def:eig}). So every coefficient of $\det(X-r'(\varphi))-\iota P_w$
has absolute value $\le\eta$.
\end{itemize}
The set in (At3$_N$) contains $\mathcal X\cap\mathcal Y$, so it lies in $\Fm(E)$.
\end{proof}

\begin{proposition}[\NumberTag{GAL}\enspace Gluing]\label{p8:or:prop:glue}
Let $N_0$ and $N'_T$ ($T\in\N$) be open normal subgroups of $G_E$, and $P$ a system. Let $\rho_0$ be attached to $P$ on $N_0$, and
$\rho'_T$ attached to $P$ on $N'_T$, all of rank $n$. Let $I\subseteq G_E$ be a subset with the following properties.
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item Every subgroup $H\supseteq I$ of $G_E$ satisfies: for every $g\in G_E$ there is $h\in H$ with $gh\in N_0$.
\item For $s\in I$, $c\in G_E$ and every $T$: $csc^{-1}\in N'_T$ and $\rho'_T(csc^{-1})=1$.
\item For all but finitely many places $w$, every Frobenius datum $(w,B,\varphi)$ has $\varphi\in N'_T$ for some $T$.
\end{enumerate}
Then there is $R\colon G_E\to\GL_n(\Qlbar)$ attached to $P$ (\cref{p8:def:attached}) with $R|_{N_0}=\rho_0$.
\end{proposition}
\begin{proof}
\emph{Step 1.} By \cref{p8:or:lem:conj}, for each $T$ there is $Q_T\in\GL_n(\Qlbar)$ with $\rho_0(g)Q_T=Q_T\rho'_T(g)$ for $g\in N_0\cap N'_T$.

\emph{Step 2.} Let $\orK$ be the largest normal subgroup of $G_E$ contained in $\bigcap_T\ker\rho'_T$ (each $\ker\rho'_T\subseteq N'_T\subseteq G_E$), namely
$\orK=\bigcap_{c\in G_E}c\bigl(\bigcap_T\ker\rho'_T\bigr)c^{-1}$. By (G2), $I\subseteq\orK$: for $s\in I$ and $c\in G_E$, $c^{-1}sc\in\ker\rho'_T$ for all $T$.

\emph{Step 3.} $\rho_0$ is trivial on $\orK\cap N_0$. If $k\in\orK\cap N_0$, then $k\in\ker\rho'_0\subseteq N'_0$, and $\rho_0(k)=Q_0\rho'_0(k)Q_0^{-1}=1$ by Step~1.
So if $gk,gk'\in N_0$ with $k,k'\in\orK$, then $(gk)^{-1}gk'=k^{-1}k'\in\orK\cap N_0$, and $\rho_0(gk)=\rho_0(gk')$.

\emph{Step 4 (definition of $R$).} By (G1) for $H=\orK$, every $g$ has some $k\in\orK$ with $gk\in N_0$. Put $R(g)=\rho_0(gk)$; it does not depend on $k$
(Step~3).
\begin{itemize}
\item \emph{$R$ is a homomorphism.} If $gk,g'k'\in N_0$, then $gkg'k'=gg'\,(g'^{-1}kg')k'$ with $g'^{-1}kg'k'\in\orK$ ($\orK$ is normal). So
$R(gg')=\rho_0(gkg'k')=R(g)R(g')$.
\item \emph{$R$ extends $\rho_0$.} For $g\in N_0$, take $k=1$.
\end{itemize}

\emph{Step 5 ((At1), (At2)).}
\begin{itemize}
\item $R$ is continuous on the open subgroup $N_0$. Hence it is continuous at $1$, and so everywhere, being a homomorphism.
\item $R(G_E)=\rho_0(N_0)$: the inclusion $\subseteq$ holds by definition, and $\supseteq$ by Step~4. So the spans agree, and (At2) is (At2$_{N_0}$) for $\rho_0$.
\end{itemize}

\emph{Step 6.} For $g\in N'_T$: $R(g)=Q_T\rho'_T(g)Q_T^{-1}$. Indeed, with $k\in\orK$ and $gk\in N_0$: $k\in\ker\rho'_T\subseteq N'_T$, so $gk\in N_0\cap N'_T$, and
$R(g)=\rho_0(gk)=Q_T\rho'_T(gk)Q_T^{-1}=Q_T\rho'_T(g)Q_T^{-1}$.

\emph{Step 7 ((At3)).} Let $\eta>0$ and let $\mathcal X$ be the set of data $(w,B,\varphi)$ such that every coefficient of $\det(X-R(\varphi))-\iota P_w$ has
absolute value $\le\eta$. Let $V\subseteq G_E$ be non-empty open.
\begin{itemize}
\item By \cref{p8:lem:cheb} there is a datum $(w_0,B_0,\varphi_0)$ with $\varphi_0\in V$ and $w_0$ outside the finite exceptional set of (G3). So
$\varphi_0\in N'_T$ for some $T$.
\item Let $\mathcal X'_T\in\Fm(E)$ be the set of (At3$_{N'_T}$) for $\rho'_T$ and $\eta$. Applied to the non-empty open $V\cap N'_T$, it gives a non-empty open
$U\subseteq V\cap N'_T$ and a finite $S$ such that every datum at $w\notin S$ with $\varphi\in U$ lies in $\mathcal X'_T$.
\item Such $\varphi$ lie in $N'_T$, so their $\rho'_T$-characteristic polynomials are $\eta$-close to $\iota P_w$. By Step~6 these are also the
$R$-characteristic polynomials. So the datum lies in $\mathcal X$.
\end{itemize}
Hence $\mathcal X\in\Fm(E)$.
\end{proof}

\subsection{Descent of the local clauses}\label{p8:or:sec:desc}

\begin{lemma}[\NumberTag{GAL}\enspace Local data under a finite extension]\label{p8:or:lem:locbc}
Let $E\subseteq E'$ be finite in $\Qbar$, $w\mid\ell$ a place of $E$, and $B$ above $w$.
\begin{enumerate}[label=(\alph*)]
\item If $(e,j)$ is a local datum at $B$ for $E$, then $(e,j|_{D_B(E')})$ is one for $E'$. Every local datum at $B$ for $E'$ arises in this way from one for
$E$, with the same $e$.
\item For $g\in G_{\Ql}$, $\sigma'_{e,g}=\iota^{-1}\circ g^{-1}\circ e|_{E'}$ restricts on $E$ to $\sigma_{e,g}$.
\item Let $E'/E$ carry a CM type $\Phi'$ over $\Phi$ (an embedding $\tau'\in\Phi'$ restricts to $\tau'|_E\in\Phi$) and let $\lambda$ be a weight of $E$. Then for every
$\sigma'\colon E'\to\C$, the multiset $J_{\sigma'}(\bcm\lambda)$ of \cref{p8:thm:main}(ii)(b), formed over $E'$ with $\Phi'$, equals $J_{\sigma'|_E}(\lambda)$
formed over $E$ with $\Phi$, in the same rank.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $D_B(E')=D_B(E)\cap G_{E'}$ is open in $D_B(E)$, and $j$ is a homeomorphism onto the open subgroup $j(D_B(E))$ (\cref{p8:ld:lem:open}). So $j(D_B(E'))$ is open.
Continuity, injectivity and $j(s)(e(x))=e(s(x))$ are inherited. Conversely, let $(e,j')$ be a local datum for $E'$.
\begin{itemize}
\item The condition $e^{-1}(\Zlbar)=B$ does not involve the field, so by \cref{p8:ld:prop:localdata}(a) for $E$ there is a local datum $(e,j)$ for $E$.
\item By the uniqueness in \cref{p8:ld:prop:localdata}(a) for $E'$ (``exactly one map''), $j'=j|_{D_B(E')}$.
\end{itemize}
(b) is clear.

(c) Let $\tau'\in\Phi'$ with $\sigma'\in\{\tau',\bar\tau'\}$, and put $\tau=\tau'|_E\in\Phi$.
\begin{itemize}
\item By \cref{p8:bc:def:bcweight}, the highest weight of $\bcm\lambda$ at $\tau'$ is that of $\lambda$ at $\tau$.
\item $\sigma'=\tau'$ if and only if $\sigma'|_E=\tau$: if $\sigma'=\bar\tau'$, then $\sigma'|_E=\bar\tau\neq\tau$, as $\tau(E)\not\subseteq\R$.
\end{itemize}
So both multisets are given by the same case of the formula of \cref{p8:thm:main}(ii)(b), with the same numbers.
\end{proof}

\begin{lemma}[\GeometryTag{HOD}\,\NumberTag{ALG}\enspace Unramified descent of crystallinity]\label{p8:or:lem:urdesc}
Let $(e,j)$ be a local datum at a place $B$ above $w\mid\ell$ of $E$, and $\rho\colon D_B(E)\to\GL_n(\Qlbar)$ a homomorphism, $V=\Qlbar^n$. Let
$\Gamma'\subseteq D_B(E)$ be an open subgroup containing $I_B(E)$. If $V$ is crystalline for the local group $(\Gamma',j|_{\Gamma'})$, it is crystalline for
$(D_B(E),j)$.
\end{lemma}
\begin{proof}
Write $\Gamma=D_B(E)$, $M=\Bmax\otimes V$ and $t_g=j(g)\otimes\rho(g)$ (\cref{p8:ld:def:local}).

\emph{Step 1 (a normal subgroup).} $\Gamma'$ has finite index in the compact $\Gamma$, so $\Gamma''=\bigcap_{g\in\Gamma}g\Gamma'g^{-1}$ is a finite intersection. It is an
open normal subgroup of $\Gamma$. It contains $I_B(E)$, which is normal in $\Gamma$ (the kernel of the action on $\kappa(B)$). Also $M^{\Gamma''}\supseteq M^{\Gamma'}$, so
$M^{\Gamma''}$ spans $M$.

\emph{Step 2 (an unramified extension).}
\begin{itemize}
\item By \cref{p8:ld:prop:localdata}(a), $j(\Gamma)=G_K$ with $K/\Ql$ finite. $j(\Gamma'')$ is an open normal subgroup of $G_K$, so it equals $G_{K''}$ with $K''/K$
finite Galois.
\item $\kappa(B)$ is an algebraic closure of $\mathbb F_\ell$: a monic polynomial over $\kappa(B)$ lifts to a monic polynomial over $B$, whose roots in $\Qbar$ are
integral over $B$, hence lie in the integrally closed $B$.
\item $e$ induces an embedding $\bar e\colon\kappa(B)\to\Flbar$, hence an isomorphism (both are algebraic closures of $\mathbb F_\ell$). Since
$j(s)(e(x))=e(s(x))$, $s$ acts trivially on $\kappa(B)$ if and only if $j(s)$ acts trivially on $\Flbar$. So $j(I_B(E))=I_K$, the inertia subgroup of $G_K$.
\item Thus $G_{K''}\supseteq I_K$, and $K''$ lies in the inertia field of $\Qlbar/K$, which is the maximal unramified extension of $K$
\cite[Ch.~II, (9.11), p.~173]{Neukirch1999}. So $K''/K$ is unramified.
\end{itemize}

\emph{Step 3 (the field of constants).} Let $k''$ be the residue field of $K''$ and $F=W(k'')[1/\ell]\subseteq W(\Flbar)[1/\ell]\subseteq\Bmax$
(Part~VII, \xlab{p7:gf:bmax}(c), as in \cref{p8:ld:lem:weil}). An element $\gamma\in G_{\Ql}$ acts on $W(\Flbar)[1/\ell]$ through its action $\bar\gamma$ on $\Flbar$
(proof of \cref{p8:ld:lem:weil}).
\begin{itemize}
\item For $s\in\Gamma$, $\overline{j(s)}$ maps the finite field $k''$ onto itself, so $j(s)$ preserves $F$.
\item For $s\in\Gamma''$, $j(s)$ fixes $K''$, hence acts trivially on $k''$ and on $F$.
\end{itemize}
So $Q=\Gamma/\Gamma''$ acts on the field $F$, and the action is faithful. Indeed, let $s\in\Gamma$ act trivially on $F$. Then $\overline{j(s)}$ is trivial on
$k''=W(k'')/\ell W(k'')$, so $j(s)|_{K''}$ lies in the inertia group of $K''/K$. That group is trivial, because $K''/K$ is unramified
\cite[Ch.~I, (9.6), p.~57]{Neukirch1999}, and its image in $\Gal(K''/K)$ is the kernel of the map to $\Gal(k''/k_K)$ \cite[Ch.~II, (9.9)]{Neukirch1999}. So
$j(s)\in G_{K''}\cap j(\Gamma)=j(\Gamma'')$, i.e.\ $s\in\Gamma''$.

\emph{Step 4 (Galois descent).} $W=M^{\Gamma''}$ is an $F$-vector space, since $t_s(ax)=j(s)(a)t_s(x)=at_s(x)$ for $a\in F$ and $s\in\Gamma''$. $\Gamma$
preserves $W$ ($\Gamma''$ is normal), and its action factors through $Q$; it is $F$-semilinear, with $t_s(ax)=j(s)(a)\,t_s(x)$. Let $Q=\{q_1=1,\dots,q_d\}$,
acting on $F$ by distinct automorphisms.
\begin{itemize}
\item The vectors $(q_k(a))_{k}\in F^d$, $a\in F$, span $F^d$. Otherwise some $(c_k)\ne0$ in $F^d$ has $\sum_kc_kq_k(a)=0$ for all $a\in F$. This contradicts
the linear independence of distinct automorphisms (Dedekind; used in \cite[Ch.~X, \S1, proof of Prop.~2, p.~150]{Serre1979}).
\item Choose $a_1,\dots,a_d$ such that $A=(q_k(a_i))_{i,k}$ is invertible. For $x\in W$, $y_i=\sum_kq_k(a_ix)=\sum_kq_k(a_i)\,q_k(x)$ is fixed by $Q$.
\item Solving, $q_k(x)=\sum_i(A^{-1})_{ki}y_i$. For $k=1$ this gives $x\in F\cdot W^Q$.
\end{itemize}
Since $W^Q=M^\Gamma$, $M^\Gamma$ spans $W$ over $F\subseteq\Bmax$. As $W$ spans $M$, $M^\Gamma$ spans $M$ over $\Bmax$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\,\NumberTag{ALG}\enspace Descent of the local clauses]\label{p8:or:prop:desc}
Let $\chi$ be a character with $(E'/E,\mu_\chi)$ a step, $E'=E'_\chi$ with CM type over $\Phi$, $U=U_\chi$, $N=N_\chi$. Let:
\begin{itemize}
\item $f$ be an eigenform of weight $\lambda$ on $I_a$ over $E$ with system $P$, and $F$ an eigenform of weight $\bcm\lambda$ on $I_a$ over $E'$ with system $P'$,
satisfying (WBC)(b);
\item $r'$ be attached to $P'$ over $E'$, and $r$ attached to $P$ over $E$;
\item $w$ be a finite place of $E$ and $B$ above $w$, with $I_B(E)\subseteq N$, $D_B(E)\subseteq U$, and $D_B(E)\subseteq N$ if $w$ is split; and
$u=B\cap E'$.
\end{itemize}
If $f$ is spherical at $w$ and $F$, $r'$, $u$, $B$ satisfy clauses (a), (b), (c) of \cref{p8:thm:main}(ii) over $E'$ (with $n=a$), then $f$, $r$, $w$, $B$
satisfy them over $E$. More precisely, each clause for $r'$ gives the same clause for $r$.
\end{proposition}
\begin{proof}
\emph{The intertwiner.} By \cref{p8:or:prop:restrict}, $r'|_N$ is attached to $P$ on $N$. $r|_N$ is attached to $P$ on $N$ (remark after
\cref{p8:or:def:attN}). By \cref{p8:or:lem:conj} there is $Z\in\GL_a(\Qlbar)$ with $r'(g)Z=Z\,r(g)$ for $g\in N$. So $Z\colon V\to V'$ ($V=V'=\Qlbar^a$, acted on
through $r$ and $r'$) is a $\Qlbar$-linear bijection intertwining $r$ and $r'$ on $N$. Put $\Gamma'=D_B(E)\cap N$. It is open in $D_B(E)$, contains $I_B(E)$, and
$\Gamma'\subseteq D_B(E')$, because $N\subseteq U=G_{E'}$. Note $I_B(E)=I_B(E')$, since $I_B(E)\subseteq G_{E'}$.

\emph{(a), $w\nmid\ell$.} $r'(I_B(E'))=1$, so $r(s)=Z^{-1}r'(s)Z=1$ for $s\in I_B(E)\subseteq N$.

\emph{(a), $w\mid\ell$.} Let $(e,j)$ be a local datum at $B$ for $E$; then $(e,j')$, $j'=j|_{D_B(E')}$, is one for $E'$ (\cref{p8:or:lem:locbc}(a)).
\begin{itemize}
\item By (a) for $r'$, $(\Bmax\otimes V')^{D_B(E')}$ spans; it is contained in $(\Bmax\otimes V')^{\Gamma'}$, so $V'$ is crystalline for $(\Gamma',j|_{\Gamma'})$.
\item $Z_B=\mathrm{id}\otimes Z$ is a $\Bmax$-linear bijection with $t'_gZ_B=Z_Bt_g$ for $g\in\Gamma'$. So it maps $(\Bmax\otimes V)^{\Gamma'}$ onto
$(\Bmax\otimes V')^{\Gamma'}$, and $V$ is crystalline for $(\Gamma',j|_{\Gamma'})$.
\item \Cref{p8:or:lem:urdesc} gives (a) for $r$ at $(B,e,j)$.
\end{itemize}

\emph{(b), $w\mid\ell$.} Let $(e,j)$, $j'$ be as above, $g\in G_{\Ql}$, $u_0\in\Z$, and use the spaces $\mathcal H_{u_0}(\cdot,\gamma)$, $\gamma=g|_{\Qlbar}$, of \cref{p8:ld:def:local}
(\cref{p8:ld:lem:open}). The dimension of $\mathcal H_{u_0}(V,\gamma)$:
\begin{itemize}
\item for $(D_B(E),j)$ equals that for $(\Gamma',j|)$, by \cref{p8:ld:lem:func}\ref{p8:ld:F5}, with $\theta$ the inclusion and $j$ injective;
\item this equals the dimension of $\mathcal H_{u_0}(V',\gamma)$ for $(\Gamma',j|)$, by \cref{p8:ld:lem:func}\ref{p8:ld:F4} with $f=Z$;
\item and this equals that for $(D_B(E'),j')$, by \cref{p8:ld:lem:func}\ref{p8:ld:F5}.
\end{itemize}
By (b) for $r'$, the last dimension is the multiplicity of $u_0$ in $J_{\sigma'_{e,g}}(\bcm\lambda)$, which is that in $J_{\sigma_{e,g}}(\lambda)$
(\cref{p8:or:lem:locbc}(b), (c)).

\emph{(c).} Let $w$ be split, and let $f$ be an eigenvector of the $T_{w,i}$ with Hecke polynomial $Q$.
\begin{itemize}
\item Then $D_B(E)\subseteq N$, so $w$ is matched (\cref{p8:or:cor:matched}(a)), and $\Gamma'=D_B(E)=D_B(E')$.
\item By (WBC)(b), $u$ is split and $Q$ is a Hecke polynomial of $F$ at $u$; and $q_u=q_w$ (\cref{p8:or:lem:split}(a)).
\item A geometric Frobenius $s$ at $B$ for $E$ lies in $D_B(E)\subseteq N$, and it is a geometric Frobenius at $B$ for $E'$, as $q_u=q_w$. By (c) for $r'$:
\begin{itemize}
\item if $w\nmid\ell$, $\iota Q(r'(s))=0$, hence $\iota Q(r(s))=Z^{-1}\iota Q(r'(s))Z=0$;
\item if $w\mid\ell$, let $(e,j)$ be a local datum and $(s,m)$ a Weil pair for $(D_B(E),j)$. It is a Weil pair for $(D_B(E'),j')$, the same group with the same
$j$. By (c) for $r'$, $\iota Q$ kills $(s,m)$ on $V'$. By \cref{p8:ld:lem:func}\ref{p8:ld:F4}, $V$ is potentially crystalline. By \cref{p8:ld:lem:func}\ref{p8:ld:F2} (for $Z$, which intertwines at $s$ and
near $1$), $Z_B\beta^V_{s,m}=\beta^{V'}_{s,m}Z_B$. $Z_B$ commutes with the operators $1\otimes a$, $a\in\Qlbar$, since $Z$ is $\Qlbar$-linear. So
$\iota Q(\beta^V_{s,m})=Z_B^{-1}\,\iota Q(\beta^{V'}_{s,m})\,Z_B=0$, i.e.\ $\iota Q$ kills $(s,m)$ on $V$.
\end{itemize}
\end{itemize}
\end{proof}

\subsection{The theorem}\label{p8:or:sec:thm}

\begin{theorem}[\NumberTag{AUT}\,\NumberTag{ALG}\,\NumberTag{GAL}\enspace Odd rank]\label{p8:or:thm:odd}
(Its inputs (SC), (WBC), (QS) are proved: \cref{p8:sc:thm:split}; \cref{p8:wbc:thm:weakbc,p8:wbc:thm:qs}.)
Let $E$ be a CM field with CM type $\Phi$, containing a primitive $5040$-th root of unity, $a\ge1$ odd,
$\lambda$ a weight, and $y$ an eigenform of weight $\lambda$ on $I_a$ over $E$ with system $P$ (\cref{p8:or:def:eig}). Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item there is $\rho\colon G_E\to\GL_a(\Qlbar)$ attached to $P$;
\item every $\rho$ attached to $P$ satisfies clauses (a), (b), (c) of \cref{p8:thm:main}(ii) (with $n=a$) at every finite place $w$ of $E$ at which $y$ is
spherical and every place $B$ of $\Qbar$ above $w$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Set-up.}
\begin{itemize}
\item The stabiliser of $y$ is open (Part~III), so it contains $\{g\in K_0(E):g\equiv1\bmod N_1\}$ for some $N_1\in\N$, where
$K_0(E)=G_f(E)\cap\GL_a(\widehat\cO_E)$ is the group of integral points (\S\ref{p8:bc:sec:notation}). Let $S$ be the finite set of places dividing
$N_1$. If $x\notin S$, then $y$ is spherical at $x$: an integral element supported at $x,\bar x$ is $\equiv1\bmod N_1$, as $N_1$ is a unit at $x$ and $\bar x$
($S$ is stable under conjugation).
\item Fix a finite place $w$ of $E$; for (i) any $w$ will do. Put $M_S=\max_{v\in S}q_v$ ($0$ if $S=\emptyset$) and
\[
n(T)=\ell\cdot(T+q_w+M_S)!\qquad(T\in\N).
\]
Every place $x$ with $q_x\le T+q_w+M_S$ divides $n(T)$, since the prime below $x$ is $\le q_x$. In particular $\ell$, $w$ and the places of $S$ divide every
$n(T)$.
\item For each $T$ apply (QS) with $n=n(T)$: a character $\chi_T$, $D_T$, the field $E'_T=E'_{\chi_T}$, $U_T$, $N_T$.
\item Apply (WBC) to the step $(E'_T/E,\mu_{\chi_T})$ ((QS)(a); $E'_T\supseteq E$ contains the root of unity) and to $y\ne0$: an eigenform $F_T$ of weight
$\bcm\lambda$ over $E'_T$ with system $P'_T$, satisfying (WBC)(b).
$E'_T$ carries the CM type $\Phi'_T$ over $\Phi$ of (QS)(a), with respect to which $\bcm\lambda$ is a weight (\cref{p8:bc:def:bcweight}); (SC) is applied with this CM
type. $F_T$ is a form of weight $\bcm\lambda$ in the sense of \S\ref{p8:sd9:sec:setting}, and of \S\ref{p8:sc:sec:setting}: \cref{p8:bc:sec}'s $M_{\bcm\lambda}(E'_T)$ and
\cref{p8:sd9:sec}'s forms are both Part~III's algebraic forms (Definition~\xlab{p3:def:algform}) over $E'_T$, a weight given by Young diagrams and determinant exponents being
the same datum as \cref{p8:sd2:sec}'s column numbers and exponents (\cref{p8:sd2:def:weight}), with the same jumps.
\item Let $u$ be a place of $E'_T$ with $u\mid n(T)$. Then (SC) applies over $L=E'_T$ at $u$: $L$ has a CM type, contains the root of unity and
$\Q(\sqrt{-D_T})$, and $u$ and every place above $\ell$ divide $n(T)$, hence lie above SPD places by (QS)(c).
\item Let $r_T$ be attached to $P'_T$ over $E'_T$ (by (SC)(i) at such a $u$), and $\rho_T=r_T|_{N_T}$. By \cref{p8:or:prop:restrict}, $\rho_T$ is attached to $P$
on $N_T$.
\end{itemize}

\emph{Claim (sph).} Let $x\mid n(T)$ be a place at which $y$ is spherical, $B$ above $x$, and $u=B\cap E'_T$. Then every $r'$ attached to $P'_T$ satisfies
clauses (a)--(c) at $u$ and $B$ for $F_T$. Indeed, by (QS)(d), $D_B(E)\subseteq U_T$ and $I_B(E)\subseteq N_T$, so $x$ is step-unramified
(\cref{p8:or:cor:matched}(b)). By (WBC)(b), $F_T$ is spherical at $u$, and $u\mid n(T)$; now apply (SC)(ii).

\emph{(i).} Let $m$ be given by (QS)(b) for $T=0$. Apply \cref{p8:or:prop:glue} with:
\begin{itemize}
\item $N_0$, $\rho_0$ (index $0$);
\item the second family $N'_T=N_{T+m}$, $\rho'_T=\rho_{T+m}$;
\item $I$ the union of the $I_B(E)$, for $B$ above places $x$ with $x\nmid n(0)$ and $q_x\le m$.
\end{itemize}
We check the three hypotheses.
\begin{itemize}
\item (G1) is (QS)(b) for $T=0$.
\item (G2): let $s\in I_B(E)$ with $B$ above $x$ as in the definition of $I$, $c\in G_E$, and $T\in\N$. Then $csc^{-1}\in I_{cB}(E)$, and $cB$ lies above $x$.
\begin{itemize}
\item $x\mid n(T+m)$, as $q_x\le m$; so $I_{cB}(E)\subseteq N_{T+m}$ by (QS)(d).
\item $x\notin S$ and $x\nmid\ell$, because every place of $S$ and $\ell$ divide $n(0)$; so $y$ is spherical at $x$.
\item By (sph) for $T+m$, clause (a) at $w=x\nmid\ell$ gives $r_{T+m}(I_{cB}(E'_{T+m}))=1$, and $I_{cB}(E'_{T+m})=I_{cB}(E)$.
\end{itemize}
So $\rho'_T(csc^{-1})=1$.
\item (G3): let $(x,B,\varphi)$ be a datum whose place is not one of the finitely many non-split places of prime norm (\cref{p8:or:lem:primenorm}). Then $x$
is split and $q_x\le q_x+m$. So $x\mid n(q_x+m)$, and by (QS)(d), $\varphi\in D_B(E)\subseteq N_{q_x+m}=N'_{q_x}$.
\end{itemize}
\Cref{p8:or:prop:glue} gives $R$ attached to $P$.

\emph{(ii).} Let $\rho$ be attached to $P$, $y$ spherical at $w$ (the $w$ fixed above), and $B$ above $w$. As $w\mid n(0)$, (QS)(d) gives $I_B(E)\subseteq N_0$,
$D_B(E)\subseteq U_0$, and $D_B(E)\subseteq N_0$ if $w$ is split. Let $u=B\cap E'_0$. By (sph), $F_0$, $r_0$, $u$, $B$ satisfy (a)--(c). \Cref{p8:or:prop:desc}
(with $f=y$, $F=F_0$, $r'=r_0$, $r=\rho$) gives (a)--(c) for $y$, $\rho$, $w$, $B$. Since $w$ was arbitrary, (ii) holds at every place.
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\NumberTag{AUT}\enspace \cref{p8:m6:sec}'s Input (OR)]\label{p8:or:cor:OR}
Let $L$ be a CM field with a CM type, containing a primitive $5040$-th root of unity (for instance the field $E$ of Part~II, or a step field of the level induction). For every
odd $a\ge1$, \cref{p8:thm:main} holds over $L$ for Hecke eigenforms on $I_a$ of every weight.
\end{corollary}
\begin{proof}
A Hecke eigenform $y$ over $L$ is an eigenform with system $P_y$: it is spherical at all but finitely many places and an eigenvector at all but finitely many
split places, and every place of $L$ of prime norm is split (\cref{p8:sd9:lem:unram}(b); $\mu_{12}\subset L$). ``Attached to $P_y$'' is the same notion
in both statements. Being spherical at the place $v$ of $L^+$ below $w$ is being spherical at $w$. Apply \cref{p8:or:thm:odd} with $L$ in place of $E$.
\end{proof}

\begin{remark}[The clause (ii)(c) above $\ell$]\label{p8:or:rem:iic}
In this module, clause (c) of \cref{p8:thm:main}(ii) at places above $\ell$ is used exactly once: (c) for $r'$ over $E'_0$ at $u\mid\ell$ gives (c) for $\rho$ at
$w\mid\ell$ (\cref{p8:or:prop:desc}, last item). In the proof of \cref{p8:or:thm:odd}, (sph) is used:
\begin{itemize}
\item in (G2), only through clause (a) at $x\nmid\ell$;
\item in (ii), clause by clause.
\end{itemize}
Clause (a) above $\ell$ is descended by \cref{p8:or:lem:urdesc}, not through ``kills''. So if (ii)(c) were restricted to $w\nmid\ell$ in (SC) and in the conclusion,
the proof above would go through unchanged for the restricted statement. The full list, including the consumptions inside the formal proof's definitions, is in

\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:or:rem:corr}
\TheDocumentCap{} proves the local clauses for all places at once, while the formal proof treats one place at a time. \TheDocumentPossessive{} gluing proposition requires its matching hypothesis at all but finitely many places; the formal proof requires it at every place of prime norm. The class field theory inputs are cited here, and Brauer--Nesbitt and restriction to normal subgroups use \cref{p8:lem:nondeg,p8:or:lem:clifford}. The other route differences occur in the local descent and transfer arguments above.
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\U}{\mathrm{U}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\Nsig}{\mathrm N_\sigma}
\providecommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\providecommand{\RQ}{\mathrm{RQ}}
\providecommand{\charp}{\operatorname{ch}}
\providecommand{\sH}{\mathsf H}
\providecommand{\Mat}{\mathrm M}
\newcommand{\wbcK}{\mathcal K}
\newcommand{\wbcKl}[1]{K'_{#1}}
\newcommand{\wbcat}[2]{#1^{[#2]}}
\newcommand{\wbcL}[1]{\Lambda_{#1}}
\newcommand{\wbcM}[1]{M^{#1}}
\newcommand{\wbcV}[2]{V(#1;#2)}

\section{Odd rank: the weak base change and the quadratic steps}\label{p8:wbc:sec}

This section derives the weak base change
\cref{p8:wbc:thm:weakbc} from the twisted trace identity
\cref{p8:bc:thm:tti} and the base-change level
\cref{p8:bc3:thm:level}; it gives \cref{p8:bc:thm:weakbc} and the
odd-rank input (WBC). It also proves the quadratic-step input (QS) by the
explicit construction $E'=E(\sqrt{-D})$ (\cref{p8:wbc:thm:qs}). The proof
uses the matching definitions of \cref{p8:bc:def:match,p8:bc3:def:matcheps}
and, for (QS), class field theory from
\cref{p8:bc:lem:cft,p8:bc:lem:cftf}. Relative to the formal proof's route
(\cref{p8:wbc:rem:corr}), the weak base change treats the main-line case
without exceptional places and with trivial local data; function operators
are computed by an explicit lemma, and the eigenvector argument is
specialised to this case. Places of prime norm are handled by a finiteness
lemma. The quadratic-step argument cites class field theory and three
classical theorems, with two shortened arguments
(\cref{p8:wbc:rem:corr}(7)).

\phantomsection\label{p8:wbc:sec:intro}

\emph{Consumer.} \Cref{p8:or:sec} uses, as its Input~(WBC), \cref{p8:bc:thm:weakbc} verbatim (\S\ref{p8:or:sec:inputs}): for a step
$(E'/E,\mu)$ (\cref{p8:bc:def:step}), a weight $\lambda$ of $E$ and $f\in M_\lambda(E)$, $f\neq0$, there are $F\in M_{\bcm\lambda}(E')$ and
polynomials $(P'_u)_u$ with (a) $F\ne0$ and, for all but finitely many finite places $u$ of $E'$ with $q_u$ prime, $u$ is split and $F$ is
spherical at $u$ with Hecke polynomial $P'_u$; (b) for every finite place $w$ of $E$ and every $u$ above $w$: if $w$ is step-unramified and $f$ is
spherical at $w$, then $F$ is spherical at $u$; if $w$ is matched and split, then for every Hecke polynomial $P$ of $f$ at $w$, $u$ is split and $P$
is a Hecke polynomial of $F$ at $u$. \cref{p8:or:sec} uses (a) as its \cref{p8:or:def:eig} (the formal proof's eigenform notion) and (b) as stated. We prove exactly this
statement (\cref{p8:wbc:thm:weakbc}).

\emph{Suppliers.} The twisted trace identity \cref{p8:bc:thm:tti} (\cref{p8:bc:sec}) and the base-change level \cref{p8:bc3:thm:level} (\cref{p8:bc3:sec}), used with the
hypotheses as stated there; the matching pairs on an idempotent of \cref{p8:bc3:def:matcheps} (\cref{p8:bc3:sec}).

\emph{The items of the formal proof's route} (formerly \cref{p8:bc:sec}'s declared gap; \S\ref{p8:bc:sec:derive}) are (F1) the transfer level, (F2) Hecke-stable matching pairs at the split matched places and the product rule,
(G1) a common eigenvector from the trace identity, (G2) transport of eigenvalues by the twist, (G3) the eigenform property. They are proved here:
(F1) in Steps~1--3 of the proof of \cref{p8:wbc:thm:weakbc} (for the statement of \cref{p8:bc:sec} there are no exceptional places, so the gluing of two
splittings, which the formal proof needs only for exceptional places, does not occur; \S\ref{p8:bc3:sec:interface}); (F2) in
\cref{p8:wbc:prop:match,p8:wbc:lem:stable,p8:wbc:lem:product}; (G1) in \cref{p8:wbc:prop:eigen}; (G2) in \cref{p8:wbc:lem:twist} and Step~6;
(G3) in Step~7.

\emph{Test functions.} Every test function to
which \cref{p8:bc:thm:tti} is applied below is invariant on both sides, and this is checked each time.

\subsection{Split places, Hecke operators and operators of functions}\label{p8:wbc:sec:hecke}

Let $L$ be a CM field with a CM type (in this section $L$ is $E$ or $E'$), $G_f=G_f(L)$, $M=M_\kappa(L)$ for a weight $\kappa$, and $R$ the right
translation on $M$ (\S\ref{p8:bc:sec:notation}). For a finite place $u$ of $L$ put $\wbcK_u=\GL_n(\cO_u)$; for a set $S$ of finite places put
$\wbcKl S=\{g\in G_f:g_u\in\wbcK_u\text{ for }u\in S\}$. For unitary $g$, $g_u^{-1}=\overline{g_{\bar u}}^{\mathsf T}$ (\S\ref{p8:bc3:sec:notation}),
so $g_u\in\wbcK_u$ if and only if $g_{\bar u}\in\wbcK_{\bar u}$; hence $\wbcKl S=\wbcKl{S\cup\bar S}$.

\emph{Split places.} Let $u$ be split ($\bar u\ne u$). For $h\in\GL_n(L_u)$ let $\wbcat hu\in G_f$ be the element with component $h$ at $u$,
$\bar h^{\mathsf T,-1}$ at $\bar u$ (conjugation $L_u\to L_{\bar u}$) and $1$ elsewhere; this is the embedding of \S\ref{p8:bc:sec:derive}.
$h\mapsto\wbcat hu$ is an injective homomorphism, every element of $G_f$ whose components away from $u,\bar u$ are $1$ is of this form, and
$\wbcat hu$ commutes with every element of $G_f$ whose components at $u$ and $\bar u$ are $1$. The group $K_0(L)_u$ of \cref{p8:bc:sec} (the elements of $K_0$
whose components away from $u,\bar u$ are $1$) is $\wbcat{\wbcK_u}u$. For $0\le j\le n$ let $D_{u,j}=\wbcK_u\operatorname{diag}(\varpi_u1_j,1_{n-j})\wbcK_u$
($\varpi_u$ a uniformiser; the double coset does not depend on the choice); $D_{u,j}/\wbcK_u$ is finite ($D_{u,j}$ is compact and $\wbcK_u$ open).
On the vectors of $M$ that are spherical at $u$ (fixed by $\wbcat{\wbcK_u}u$),
\[
T_{u,j}\psi=\sum_{h\in D_{u,j}/\wbcK_u}R(\wbcat hu)\psi,\qquad\text{i.e.}\qquad (T_{u,j}\psi)(g)=\sum_{h\in D_{u,j}/\wbcK_u}\psi(g\,\wbcat hu),
\]
which is \cref{p8:bc:sec}'s (and Part~III's, \xlab{p3:def:heckeM}) operator $T_{u,j}$. For a function $\phi$ on $G_f$ that is left invariant under
$\wbcat{\wbcK_u}u$ put
\begin{equation}\label{p8:wbc:eq:left}
(\wbcL{u,j}\phi)(x)=\sum_{h\in D_{u,j}/\wbcK_u}\phi\bigl((\wbcat hu)^{-1}x\bigr);
\end{equation}
the summand does not depend on the representative $h$, by the left invariance.

\begin{definition}[Decomposed levels; bi-invariant test functions]\label{p8:wbc:def:dec}
Let $\mathcal J\subseteq K_0(L)$ be an open subgroup and $u$ a split place. $\mathcal J$ is \emph{decomposed at $u$} if
$\wbcat{\wbcK_u}u\subseteq\mathcal J$ and every $k\in\mathcal J$ is $k=\wbcat hu k'$ with $h\in\wbcK_u$ and $k'\in\mathcal J$ whose components at $u$ and
$\bar u$ are $1$.
A \emph{bi-$\mathcal J$-invariant test function} is a test function at level $\mathcal J$ (\S\ref{p8:bc:sec:notation}: invariant under
$\mathcal J$ on both sides, supported on finitely many cosets $y\mathcal J$); the prefix ``bi-'' only recalls the two-sided invariance.
\end{definition}

If $\mathcal J=\{g\in G_f:g_v\in\mathcal J_v\text{ for all }v\}$ for subgroups $\mathcal J_v\subseteq\wbcK_v$, and $\mathcal J_u=\wbcK_u$,
$\mathcal J_{\bar u}=\wbcK_{\bar u}$, then $\mathcal J$ is decomposed at $u$: for $k\in\mathcal J$ put $h=k_u$ and $k'=(\wbcat hu)^{-1}k$; the
components of $k'$ at $u$ and $\bar u$ are $1$ (at $\bar u$ because $k_{\bar u}$ is determined by $k_u$, as for $\wbcat hu$), and the others are those of
$k$.

\begin{lemma}[\NumberTag{AUT}\enspace Hecke operators of functions]\label{p8:wbc:lem:hecke}
Let $\mathcal J\subseteq K_0(L)$ be open, $\phi$ a bi-$\mathcal J$-invariant test function, and $T_\phi\psi(g)=\sum_{y\in G_f/\mathcal J}\phi(y)\psi(gy)$
(\cref{p8:bc:sec}, \eqref{p8:bc:eq:hecke}).
\begin{enumerate}[label=(\alph*)]
\item $T_\phi$ maps $\wbcM{\mathcal J}$ to itself, and $T_{\one_{\mathcal J}}$ is the identity of $\wbcM{\mathcal J}$.
\item Let $\mathcal J$ be decomposed at the split place $u$ and $0\le j\le n$. Then $\wbcL{u,j}\phi$ is a bi-$\mathcal J$-invariant test function, and
$T_{\wbcL{u,j}\phi}=T_{u,j}\circ T_\phi$ on $\wbcM{\mathcal J}$. In particular ($\phi=\one_{\mathcal J}$) $T_{u,j}$ maps $\wbcM{\mathcal J}$ to itself.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $\psi\in\wbcM{\mathcal J}$, $k\in\mathcal J$: $(T_\phi\psi)(gk)=\sum_y\phi(y)\psi(gky)=\sum_{y'}\phi(k^{-1}y')\psi(gy')=(T_\phi\psi)(g)$, with
$y'=ky$ (a bijection of $G_f/\mathcal J$) and the left invariance of $\phi$. $T_\phi\psi$ is again a form: it is a finite sum of right translates $R(y)\psi$, and $G_f$ acts on $M$ by right translation
(\S\ref{p8:bc:sec:notation}). $T_{\one_{\mathcal J}}\psi(g)=\psi(g)$: only the coset $y\mathcal J=\mathcal J$ contributes.

(b) $\phi$ is left invariant under $\wbcat{\wbcK_u}u\subseteq\mathcal J$, so \eqref{p8:wbc:eq:left} is defined. \emph{Test function.} $\wbcL{u,j}\phi$ is a finite
sum of left translates of $\phi$; each is right $\mathcal J$-invariant and supported on finitely many cosets $y\mathcal J$. \emph{Left invariance.} Let
$k\in\mathcal J$, $k=\wbcat{h_0}uk'$ as in \cref{p8:wbc:def:dec}. Since $k'$ commutes with every $\wbcat hu$,
\[
(\wbcL{u,j}\phi)(k^{-1}x)=\sum_h\phi\bigl((\wbcat hu)^{-1}k'^{-1}(\wbcat{h_0}u)^{-1}x\bigr)=\sum_h\phi\bigl(k'^{-1}(\wbcat{(h_0h)}u)^{-1}x\bigr)
=\sum_h\phi\bigl((\wbcat{(h_0h)}u)^{-1}x\bigr),
\]
and $h\mapsto h_0h$ permutes $D_{u,j}/\wbcK_u$ ($h_0\in\wbcK_u$). \emph{The operator.} Let $\psi\in\wbcM{\mathcal J}$. By (a), $T_\phi\psi\in\wbcM{\mathcal J}$ is
spherical at $u$, so
\[
(T_{u,j}T_\phi\psi)(g)=\sum_{h}\sum_{y\in G_f/\mathcal J}\phi(y)\psi(g\,\wbcat huy)=\sum_h\sum_{y'\in G_f/\mathcal J}\phi\bigl((\wbcat hu)^{-1}y'\bigr)\psi(gy')
=(T_{\wbcL{u,j}\phi}\psi)(g),
\]
with $y'=\wbcat huy$ for each fixed representative $h$ (all sums are finite). The last assertion follows with (a).
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Commutativity]\label{p8:wbc:lem:comm}
Let $\mathcal J\subseteq K_0(L)$ be open and decomposed at every place of a set $W$ of split places. Then the operators $T_{u,j}$ ($u\in W$,
$0\le j\le n$) on $\wbcM{\mathcal J}$ commute pairwise.
\end{lemma}
\begin{proof}
They act on $\wbcM{\mathcal J}$ by \cref{p8:wbc:lem:hecke}(b). Let $u,u'\in W$. If $u'\notin\{u,\bar u\}$, every $\wbcat hu$ commutes with every $\wbcat{h'}{u'}$, and
$(T_{u,j}T_{u',j'}\psi)(g)=\sum_h\sum_{h'}\psi(g\,\wbcat hu\wbcat{h'}{u'})$ is symmetric. Let $u'\in\{u,\bar u\}$. For $h'\in\GL_n(L_{\bar u})$,
$\wbcat{h'}{\bar u}=\wbcat{(h'^*)}u$ with $h'^*=\overline{h'}^{\mathsf T,-1}\in\GL_n(L_u)$; $h'\mapsto h'^*$ is a group isomorphism mapping $\wbcK_{\bar u}$ onto
$\wbcK_u$, so $T_{\bar u,j}=\sum_{y\in D^*/\wbcK_u}R(\wbcat yu)$ for the double coset $D^*=(D_{\bar u,j})^*$ of $\wbcK_u$. For a bi-$\wbcK_u$-invariant
function $a$ with compact support on $H=\GL_n(L_u)$ put $\pi(a)=\sum_{y\in H/\wbcK_u}a(y)R(\wbcat yu)$ on $\wbcM{\mathcal J}$. Then
$\pi(a)\pi(a')=\pi(a\ast a')$ with $(a\ast a')(x)=\sum_{y\in H/\wbcK_u}a(y)a'(y^{-1}x)$, the convolution for the Haar measure with
$\operatorname{vol}(\wbcK_u)=1$: indeed $\pi(a)\pi(a')\psi(g)=\sum_{y,y'}a(y)a'(y')\psi(g\,\wbcat{(yy')}u)$, and $x=yy'$. Both $T_{u,j}$ and
$T_{\bar u,j'}$ are of the form $\pi(\one_D)$ for double cosets $D$, and the algebra of such functions is commutative by Part~III,
\xlab{p3:gf:fl:spherical}(a) (Gelfand's trick, proved there). So they commute.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace The twist and the Hecke operators]\label{p8:wbc:lem:twist}
Let $(E'/E,\mu)$ be a step, $\sigma\ne1$ in $\Gal(E'/E)$, $\lambda$ a weight of $E$, and $t$ the operator of \cref{p8:bc:thm:tti} on
$M'=M_{\bcm\lambda}(E')$. Let $\mathcal J\subseteq K_0(E')$ be open with $\sigma(\mathcal J)=\mathcal J$, and let $v$ be a split place of $E'$ such that
$\mathcal J$ is decomposed at $v$ and at $\sigma v$. Then $\sigma v$ is split and $t\,T_{v,j}=T_{\sigma v,j}\,t$ on $\wbcM{\mathcal J}$ ($0\le j\le n$).
\end{lemma}
\begin{proof}
$\sigma$ acts on $\Af(E')$ mapping $E'_v$ onto $E'_{\sigma v}$ (\cref{p8:bc:lem:descent}(b)); this map $\sigma_v$ is an isomorphism of valued fields, so
$\sigma_v(\wbcK_v)=\wbcK_{\sigma v}$, $\sigma_v$ maps a uniformiser to a uniformiser, $\sigma_v(D_{v,j})=D_{\sigma v,j}$, and $\sigma_v$ induces a bijection
$D_{v,j}/\wbcK_v\to D_{\sigma v,j}/\wbcK_{\sigma v}$. As $\sigma$ commutes with conjugation (\S\ref{p8:bc:sec:notation}),
$\overline{\sigma v}=\sigma\bar v\ne\sigma v$, and $\sigma(\wbcat hv)=\wbcat{(\sigma_vh)}{\sigma v}$ (compare components at $\sigma v$ and $\sigma\bar v$). By
\cref{p8:bc:thm:tti}(a), $tR(g)=R(\sigma g)t$ and $t$ preserves $\wbcM{\mathcal J}$. For $\psi\in\wbcM{\mathcal J}$,
$tT_{v,j}\psi=\sum_hR(\sigma(\wbcat hv))t\psi=\sum_hR(\wbcat{(\sigma_vh)}{\sigma v})t\psi=T_{\sigma v,j}t\psi$.
\end{proof}

\subsection{Matching pairs at split matched places}\label{p8:wbc:sec:match}

From now on $(E'/E,\mu)$ is a step with $\sigma\ne1$ in $\Gal(E'/E)$, $p=[E':E]$; we use \cref{p8:bc3:sec}'s notation: $O=\Ohat_{E'}$; for a set $S$ of finite places of
$E$, $T_S$ is the set of places of $E'$ above $S\cup\bar S$ and $\epsilon_S$ its idempotent; matched and step-unramified places are those of \cref{p8:bc:sec},
\S\ref{p8:bc:sec:derive}. For $g\in G_f(E)$ and a place $u$ of $E'$ above $w$, $\bcm(g)_u$ is the image of $g_w$ under $E_w\to E'_u$.

\begin{lemma}[\NumberTag{GAL}\enspace Matched places]\label{p8:wbc:lem:matched}
Let $w$ be a matched place of $E$.
\begin{enumerate}[label=(\alph*)]
\item $\Gal(E'/E)=\{\sigma^i:0\le i<p\}$ permutes the places above $w$ simply transitively; there are $p$ of them.
\item For $u$ above $w$, $E_w\to E'_u$ is an isomorphism of valued fields; in particular $\cO_w\to\cO_u$ is bijective and maps uniformisers to
uniformisers.
\item $w$ is step-unramified; if $w$ is split, so is every $u$ above $w$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\Gal(E'/E)$ is transitive on the places above $w$ \cite[Ch.~II, (9.1), p.~167]{Neukirch1999}; by the definition of matched, the stabiliser of each is
trivial. (b) $[E':E]=\sum_{u\mid w}[E'_u:E_w]$ \cite[Ch.~II, (8.4), p.~164]{Neukirch1999}; the $p$ summands are $\ge1$ and their sum is $p$, so
$E'_u=E_w$; the valuation of $E'_u$ restricts to that of $E_w$ ($u$ lies above $w$). (c) The inertia group of $u$ lies in its stabiliser, which is
trivial, hence is not $\Gal(E'/E)$; for $y\in\cO_u^\times$, $\NmLK{E'_u}{E_w}(y)\in E_w^\times$, on which $\mu$ is trivial. If $\bar w\ne w$, then $\bar u$
lies above $\bar w$, so $\bar u\ne u$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Product rule]\label{p8:wbc:lem:product}
Let $\epsilon_1,\epsilon_2\in\Af(E')$ be idempotents fixed by conjugation and by $\sigma$, with $\epsilon_1\epsilon_2=0$. Let $(f_i,\phi_i)$ be a matching pair on
$\epsilon_i$ at level $K_i$ (\cref{p8:bc3:def:matcheps}), $i=1,2$. Then $(f_1f_2,\phi_1\phi_2)$ is a matching pair on $\epsilon=\epsilon_1+\epsilon_2$ at
level $K_1\cap K_2$.
\end{lemma}
\begin{proof}
$\epsilon$ is an idempotent fixed by conjugation and $\sigma$. (MP1) holds factor by factor. Let $P$ be as in (MP2$_\epsilon$) for the products: $P^\sigma=P$, and
$P=\charp_{\bcm(g)}$ with $f_1(g)f_2(g)\ne0$, or $P=\charp_{\Nsig\delta}$ with $\phi_1(\delta)\phi_2(\delta)\ne0$. Then $P$ is as in (MP2$_{\epsilon_i}$) for both pairs;
let $z_i$ be the norm roots given there, and $z=z_1z_2$.

\emph{$z$ is a norm root for $P$ on $\epsilon$.} $(1-\epsilon)=(1-\epsilon)(1-\epsilon_i)$ since $\epsilon\epsilon_i=\epsilon_i$; so
$(1-\epsilon)z_i=(1-\epsilon)(1-\epsilon_i)z_i=1-\epsilon$ and $(1-\epsilon)z=1-\epsilon$. (NR1): $\det z(A)=\det z_1(A)\det z_2(A)\in D_\mu$, a group.
(NR2): $\Nsig z=\Nsig z_1\cdot\Nsig z_2$ ($\sigma$ is a ring endomorphism of $\Af(E')[X]$), $1+\epsilon_i(\gamma-1)\in\RQ(\gamma,\Nsig z_i)$, and
$(1+\epsilon_1(\gamma-1))(1+\epsilon_2(\gamma-1))=1+\epsilon(\gamma-1)$ as $\epsilon_1\epsilon_2=0$; by \cref{p8:bc:lem:rq}(d),
$1+\epsilon(\gamma-1)\in\RQ(\gamma,\Nsig z)$.

\emph{(i), (ii).} Let $\charp_\gamma=P$ and $a\in\RQ(\gamma,\epsilon z)$, i.e.\ $a(\epsilon z(\gamma))^\sH=\epsilon z(\gamma)$. Since $\epsilon_1(1-\epsilon_2)=\epsilon_1$ and
$(1-\epsilon_2)z_2=1-\epsilon_2$, $\epsilon_1z_2=\epsilon_1$, so $\epsilon_1z=\epsilon_1z_1$; and $\epsilon_1\epsilon=\epsilon_1$. Multiplying the relation by the scalar
$\epsilon_1=\bar\epsilon_1$ gives $a(\epsilon_1z_1(\gamma))^\sH=\epsilon_1z_1(\gamma)$: $a\in\RQ(\gamma,\epsilon_1z_1)$; likewise $a\in\RQ(\gamma,\epsilon_2z_2)$. (i): if
$\bcm(g)=\gamma=\Nsig a$, then $f_i(g)=\phi_i(a)$ for $i=1,2$, so $f_1f_2(g)=\phi_1\phi_2(a)$. (ii): if $\Nsig\delta=\gamma$ and $\phi_1\phi_2(\delta)\ne0$, then
$a^{-1}\delta\in K_1$ and $a^{-1}\delta\in K_2$.
\end{proof}

\begin{definition}[One-sided choice]\label{p8:wbc:def:oneside}
Let $X$ be a set of finite places of $E$, each split and matched. Choose a set $\mathcal T\subseteq X$ containing exactly one place of each pair
$\{w,\bar w\}$ that meets $X$ (so $\mathcal T\cap\bar{\mathcal T}=\emptyset$ and $\mathcal T\cup\bar{\mathcal T}=X\cup\bar X$), and for each $w\in\mathcal T$ a place
$u_w$ of $E'$ above $w$. Put $\mathcal V=\{u_w:w\in\mathcal T\}$, let $\mathcal A$ be the set of places above $\mathcal T$ not in $\mathcal V$, and, for $w\in X$,
let $U(w)$ be $u_w$ if $w\in\mathcal T$ and $\overline{u_{\bar w}}$ if $\bar w\in\mathcal T$.
\end{definition}

Then $U(w)$ lies above $w$, and it is the only place of $\mathcal V\cup\bar{\mathcal V}$ above $w$ (the places of $\mathcal V$ lie above $\mathcal T$, those of
$\bar{\mathcal V}$ above $\bar{\mathcal T}$, and $\mathcal V$ has one place above each place of $\mathcal T$). $T_X=\mathcal V\cup\mathcal A\cup\bar{\mathcal V}\cup\bar{\mathcal A}$,
so $\wbcKl{T_X}=\wbcKl{\mathcal V}\cap\wbcKl{\mathcal A}$. A function $F$ on $G_f(E')$ is \emph{bi-$\wbcKl{\mathcal V}$-invariant} if $F(k^{-1}xk')=F(x)$ for
$k,k'\in\wbcKl{\mathcal V}$.

\begin{proposition}[\NumberTag{AUT}\enspace Matching pairs at split matched places]\label{p8:wbc:prop:match}
In the situation of \cref{p8:wbc:def:oneside}, let $F$ be bi-$\wbcKl{\mathcal V}$-invariant. Then $(F\circ\bcm,\ \one_{\wbcKl{\mathcal A}}F)$ is a matching pair on
$\epsilon_X$ at level $B=\wbcKl{T_X}$ (\cref{p8:bc3:def:matcheps}).
\end{proposition}
\begin{proof}
Write $f=F\circ\bcm$, $\phi=\one_{\wbcKl{\mathcal A}}F$, $\epsilon=\epsilon_X$. Let $z\in\Af(E')[X]$ be the polynomial with component $X$ at the places of
$\mathcal V$ and $1$ elsewhere ($z=\epsilon_{\mathcal V}X+1-\epsilon_{\mathcal V}$); evaluation at a matrix is componentwise.

\emph{(MP1).} $\sigma$ permutes the places above each place of $E$ and maps $\wbcK_v$ onto $\wbcK_{\sigma v}$, so $\sigma(B)=B$. For $k\in B\subseteq\wbcKl{\mathcal A}\cap\wbcKl{\mathcal V}$:
$k^{-1}\delta\sigma(k)\in\wbcKl{\mathcal A}$ iff $\delta\in\wbcKl{\mathcal A}$, and $F(k^{-1}\delta\sigma(k))=F(\delta)$.

\emph{The twisted norm of $z$.} $\sigma$ acts on coefficients; for $x\in\Af(E')$, $(\sigma x)_{\sigma v}=\sigma_v(x_v)$, so $\sigma^i(z)$ has component $X$ at the
places $\sigma^iu$, $u\in\mathcal V$, and $1$ elsewhere. Let $v$ lie above $w\in\mathcal T$. By \cref{p8:wbc:lem:matched}(a) the places $\sigma^{-i}v$, $0\le i<p$, are
the $p$ distinct places above $w$, and exactly one of them is $u_w\in\mathcal V$. So $(\Nsig z)_v=X$. If $v$ lies above no place of $\mathcal T$, no $\sigma^{-i}v$
is in $\mathcal V$, and $(\Nsig z)_v=1$.

\emph{$z$ is a norm root for every $P$ on $\epsilon$.} $(1-\epsilon)z=1-\epsilon$, as $\mathcal V\subseteq T_X$. (NR1): let $\gamma\in G_f(E')$ have
$\charp_\gamma=P$, and $A\in\Mat_k(\Af(E'))$ with $P(A)=0$. Write $P=XQ+P(0)$; $P(0)=(-1)^n\det\gamma$ is a unit, and $A\cdot(-P(0)^{-1}Q(A))=1$, so $A$
is invertible and $\det A\in\Af(E')^\times$. Then $d=\det z(A)$, with components $\det A_v$ ($v\in\mathcal V$) and $1$ elsewhere, is a unit. Let $S_0$ be the
finite set of $v\in\mathcal V$ with $\det A_v\notin\cO_v^\times$; write $d=d_1d_2$ with $d_1$ the components on $S_0$ and $1$ elsewhere. The norm of the idele
$d_v$ placed at $v$ is $\NmLK{E'_v}{E_w}(d_v)$ placed at $w$ (\cref{p8:bc:lem:descent}(a)), and $\mu$ is trivial on $E_w^\times$ for $w\in\mathcal T$ (matched); so
$\mu(\NmLK{E'}E d_1)=1$. And $d_2\in O^\times$ has components $1$ off $\mathcal V$. The places of $\mathcal V$ are step-unramified
(\cref{p8:wbc:lem:matched}(c)); \cref{p8:bc3:lem:muunits}, with $N$ such that $\mu(\NmLK{E'}Ed)=1$ for $d\in O^\times$,
$d\equiv1\bmod N$ (it exists: $\mu\circ\NmLK{E'}E$ has open kernel on $O^\times$, \cref{p8:bc3:sec}, proof of \cref{p8:bc3:lem:muunits}), and $m$ with $m_v=1$ on $\mathcal V$,
$m_v=N$ elsewhere (its set of step-unramified places taken to be $\mathcal V$), gives $\mu(\NmLK{E'}Ed_2)=1$. So $d\in D_\mu$.
(NR2): let $\charp_\gamma=P$ and $a=1+\epsilon(\gamma-1)$: $a_v=\gamma_v$ on $T_X$, $a_v=1$ elsewhere. $(\Nsig z)(\gamma)$ has component $\gamma_v$ above $\mathcal T$ and
$1$ elsewhere. For a matrix $Y$ over $\Af(E')$, $(Y^\sH)_v=\overline{Y_{\bar v}}^{\mathsf T}$. Above $\mathcal T$: $\bar v$ lies above $\bar{\mathcal T}$, not above
$\mathcal T$, so $((\Nsig z)(\gamma)^\sH)_v=1$ and $a_v\cdot1=\gamma_v$. Above $\bar{\mathcal T}$: $((\Nsig z)(\gamma)^\sH)_v=\overline{\gamma_{\bar v}}^{\mathsf T}=(\gamma^{-1})_v$
and $a_v\gamma_v^{-1}=1=(\Nsig z)(\gamma)_v$. Elsewhere both sides are $1$. So $a\in\RQ(\gamma,\Nsig z)$.

\emph{(MP2$_\epsilon$), with this $z$ for every $P$.} Let $\charp_\gamma=P$ and $a\in G_f(E')$ with $a(\epsilon z(\gamma))^\sH=\epsilon z(\gamma)$. The matrix
$\epsilon z(\gamma)$ has component $\gamma_v$ at $v\in\mathcal V$, $1$ at the other places of $T_X$, $0$ elsewhere. For $v\in\mathcal V\cup\mathcal A$ (above
$\mathcal T$), $\bar v$ lies above $\bar{\mathcal T}$, so $\bar v\in T_X\smallsetminus\mathcal V$ and $((\epsilon z(\gamma))^\sH)_v=1$. Hence $a_v=\gamma_v$ for
$v\in\mathcal V$ and $a_v=1$ for $v\in\mathcal A$.
(i) Let $\bcm(g)=\gamma=\Nsig a$. Then $f(g)=F(\gamma)$ and, as $a\in\wbcKl{\mathcal A}$, $\phi(a)=F(a)=F(\gamma\cdot\gamma^{-1}a)=F(\gamma)$, because $\gamma^{-1}a$ has
component $1$ on $\mathcal V$, so lies in $\wbcKl{\mathcal V}$.
(ii) Let $\Nsig\delta=\gamma$ and $\phi(\delta)\ne0$; so $\delta\in\wbcKl{\mathcal A}$. On $\mathcal A$, $(a^{-1}\delta)_v=\delta_v\in\wbcK_v$. Let $v\in\mathcal V$. From
$\gamma=\delta\,\sigma(\delta)\cdots\sigma^{p-1}(\delta)$, $(a^{-1}\delta)_v=\gamma_v^{-1}\delta_v=\bigl(\prod_{i=1}^{p-1}\sigma^i(\delta)_v\bigr)^{-1}$, and
$\sigma^i(\delta)_v=\sigma^i(\delta_{\sigma^{-i}v})$, where $\sigma^{-i}v\ne v$ ($0<i<p$) lies above the same place of $\mathcal T$, hence in $\mathcal A$; so each
factor lies in $\wbcK_v$. Thus $a^{-1}\delta\in\wbcKl{\mathcal V}\cap\wbcKl{\mathcal A}=B$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace Hecke stability]\label{p8:wbc:lem:stable}
In the situation of \cref{p8:wbc:def:oneside}, let $w\in X$, $u=U(w)$, $0\le j\le n$, and $F$ bi-$\wbcKl{\mathcal V}$-invariant. Then:
\begin{enumerate}[label=(\alph*)]
\item $\wbcL{u,j}F$ is bi-$\wbcKl{\mathcal V}$-invariant;
\item $\wbcL{u,j}(\one_CG)=\one_C\wbcL{u,j}G$ for every function $G$ on $G_f(E')$ left invariant under $\wbcat{\wbcK_u}u$ and every set
$C\subseteq G_f(E')$ with $\wbcat hu C=C$ for all $h\in\GL_n(E'_u)$; this applies to $C=\wbcKl{\mathcal A}$;
\item $F\circ\bcm$ is left invariant under $\wbcat{\wbcK_w}w$, $\wbcL{w,j}(F\circ\bcm)=(\wbcL{u,j}F)\circ\bcm$, and $\wbcL{w,j}(\phi\cdot(\one_C\circ\bcm))=\wbcL{w,j}(\phi)\cdot(\one_C\circ\bcm)$ for $\phi$ left invariant
under $\wbcat{\wbcK_w}w$ and every set $C\subseteq G_f(E')$ with $\bcm(\wbcat hw)C=C$ for all $h\in\GL_n(E_w)$.
\end{enumerate}
\end{lemma}
\begin{proof}
$u$ is split (\cref{p8:wbc:lem:matched}(c)), and $u$ or $\bar u$ lies in $\mathcal V$, so $\wbcat{\wbcK_u}u\subseteq\wbcKl{\mathcal V}$ and $\wbcL{u,j}F$ is defined.
(a) Right invariance is clear. Let $k\in\wbcKl{\mathcal V}$; then $k_u\in\wbcK_u$, and $k=\wbcat{(k_u)}uk'$ with $k'\in\wbcKl{\mathcal V}$ trivial at $u,\bar u$; the
computation in the proof of \cref{p8:wbc:lem:hecke}(b) applies verbatim.
(b) The elements $\wbcat hu$ have components $1$ on $\mathcal A$ ($u,\bar u\notin\mathcal A$: if $u\in\mathcal V$ then $u\notin\mathcal A$ and $\bar u$ is not above
$\mathcal T$; if $\bar u\in\mathcal V$, then $u$ is not above $\mathcal T$ and $\bar u\notin\mathcal A$). So $(\wbcat hu)^{-1}x\in\wbcKl{\mathcal A}$ iff
$x\in\wbcKl{\mathcal A}$, i.e.\ $\wbcat huC=C$ for $C=\wbcKl{\mathcal A}$. For any such $C$, $\one_C((\wbcat hu)^{-1}x)=\one_C(x)$, which gives the claim.
(c) By \cref{p8:wbc:lem:matched}(b), $\eta_u\colon E_w\to E'_u$ is an isomorphism of valued fields; write $\tilde h=\eta_u(h)$ for $h\in\GL_n(E_w)$. It maps
$\wbcK_w$ onto $\wbcK_u$ and $D_{w,j}$ onto $D_{u,j}$, and induces a bijection $D_{w,j}/\wbcK_w\to D_{u,j}/\wbcK_u$. Compare $\bcm(\wbcat hw)$ with $\wbcat{\tilde h}u$:
at $u$ both components are $\tilde h$; at $\bar u$ (above $\bar w$) they are the images of $\bar h^{\mathsf T,-1}$ under $E_{\bar w}\to E'_{\bar u}$ and
$\overline{\tilde h}^{\mathsf T,-1}$, which agree because $E\to E'$ commutes with conjugation; away from the places above $w,\bar w$ both are $1$. So
$\bcm(\wbcat hw)=\wbcat{\tilde h}u\,k_h$ with $k_h$ supported at the places above $w$ or $\bar w$ other than $u,\bar u$. None of these lies in $\mathcal V$
($U(w)$ is the only place of $\mathcal V\cup\bar{\mathcal V}$ above $w$, hence $\bar u$ the only one above $\bar w$), so $k_h\in\wbcKl{\mathcal V}$.
Hence $F(\bcm(\wbcat hw)^{-1}\bcm(x))=F(k_h^{-1}(\wbcat{\tilde h}u)^{-1}\bcm(x))=F((\wbcat{\tilde h}u)^{-1}\bcm(x))$, and summing over
$h\in D_{w,j}/\wbcK_w$ gives the first claim; the left invariance holds because $\bcm(\wbcat{\wbcK_w}w)\subseteq\wbcKl{T_X}\subseteq\wbcKl{\mathcal V}$ (its
components above $w,\bar w$ are images of integral matrices, the others are $1$). The second: $(\one_C\circ\bcm)((\wbcat hw)^{-1}x)=\one_C(\bcm(\wbcat hw)^{-1}\bcm(x))=\one_C(\bcm(x))$.
\end{proof}

\subsection{An eigenvector from a trace identity}\label{p8:wbc:sec:eigen}

All vector spaces are complex and finite-dimensional. For an operator $A$ and $c\in\C$, $\wbcV Ac=\ker(A-c)^{\dim}$ is the generalised eigenspace;
an operator commuting with $A$ preserves it.

\begin{lemma}[\NumberTag{LIN}\enspace Commuting families]\label{p8:wbc:lem:family}
Let $\mathcal G$ be a set of pairwise commuting operators on $S\ne0$.
\begin{enumerate}[label=(\alph*)]
\item The elements of $\mathcal G$ have a common eigenvector.
\item For every non-zero linear form $\tau$ on $S$ there are $\chi\colon\mathcal G\to\C$ and $z\in S$ with $\tau(z)\ne0$ and $z\in\wbcV G{\chi(G)}$ for every
$G\in\mathcal G$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose $G_1,\dots,G_k\in\mathcal G$ spanning the linear span of $\mathcal G$ in $\End(S)$. For finitely many commuting operators, (a) a common eigenvector
exists, and (b) $S=\bigoplus_cS_c$, the sum over $c\in\C^k$ of the joint generalised eigenspaces $S_c=\bigcap_i\wbcV{G_i}{c_i}$ (standard linear algebra:
the eigenspace, resp.\ the generalised eigenspaces, of $G_1$ are stable under the others; induct on $k$). (a) A common eigenvector of the $G_i$ is one of
every $G=\sum_i\alpha_iG_i\in\mathcal G$. (b) Some $S_c$ is not in $\ker\tau$; take $z\in S_c$ with $\tau(z)\ne0$. On $S_c$ the $G_i-c_i$ are commuting
nilpotent operators, so $G-\sum_i\alpha_ic_i$ is nilpotent there; put $\chi(G)=\sum_i\alpha_ic_i$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\enspace Eigenvector from a trace identity]\label{p8:wbc:prop:eigen}
Let $(A_a)_{a\in I}$ be pairwise commuting operators on $V$, $(A'_b)_{b\in I'}$ pairwise commuting operators on $V'$, $j\colon I\to I'$, $r\in\End(V')$ and
$c\in\C^\times$, such that for every finite sequence $a_1,\dots,a_r$ in $I$ ($r\ge0$)
\begin{equation}\label{p8:wbc:eq:tti}
\tr\bigl(A'_{j(a_1)}\cdots A'_{j(a_r)}\,r\,\big|\,V'\bigr)=c\,\tr\bigl(A_{a_1}\cdots A_{a_r}\,\big|\,V\bigr).
\end{equation}
Let $\theta\colon I\to\C$ be such that $\mathcal U=\bigcap_{a\in I}\wbcV{A_a}{\theta_a}\ne0$. Then there are $v\in V'$, $v\ne0$, and $\Theta\colon I'\to\C$ with
$A'_bv=\Theta_bv$ for all $b\in I'$, $\Theta_{j(a)}=\theta_a$ for all $a\in I$, and $\Theta_b=\Theta_{b'}$ whenever $rA'_b=A'_{b'}r$.
\end{proposition}
\begin{proof}
Let $\mathcal S$ be the set of $(x,y)\in\End(V)\times\End(V')$ such that $x$ commutes with every $A_a$, $y$ with every $A'_b$, and
$\tr(yA'_{j(a_1)}\cdots A'_{j(a_r)}r)=c\tr(xA_{a_1}\cdots A_{a_r})$ for all finite sequences in $I$. It is a linear subspace and contains $(1,1)$ by
\eqref{p8:wbc:eq:tti}.

\emph{Operators on $\mathcal S$.} For $a\in I$ let $G_a(x,y)=(A_ax,A'_{j(a)}y)$. It maps $\mathcal S$ to $\mathcal S$: commutation is clear, and
$\tr(A'_{j(a)}yW'r)=\tr(yA'_{j(a)}W'r)=c\tr(xA_aW)=c\tr(A_axW)$ for $W=A_{a_1}\cdots A_{a_r}$, $W'=A'_{j(a_1)}\cdots A'_{j(a_r)}$. For $b,b'\in I'$ with
$rA'_b=A'_{b'}r$ let $H_{b,b'}(x,y)=(0,(A'_b-A'_{b'})y)$. It maps $\mathcal S$ to $\mathcal S$: $Y=yW'$ commutes with every $A'_{b''}$, so
$\tr(A'_bYr)=\tr(YrA'_b)=\tr(YA'_{b'}r)=\tr(A'_{b'}Yr)$, and the trace condition reads $0=c\tr(0)$. All $G_a$ and $H_{b,b'}$ are left multiplications by
pairwise commuting elements of $\End(V)\times\End(V')$, so they commute.

\emph{A form.} Elements $x$ with $(x,y)\in\mathcal S$ commute with the $A_a$, so preserve $\mathcal U$; put $\tau(x,y)=\tr(x|_{\mathcal U})$. Then
$\tau(1,1)=\dim\mathcal U\ne0$. By \cref{p8:wbc:lem:family}(b) there are $(x,y)\in\mathcal S$ with $\tau(x,y)\ne0$ and an eigenvalue system $\chi$ with
$(G_a-\chi_a)^N(x,y)=0$ and $(H_{b,b'}-\chi_{b,b'})^N(x,y)=0$ for a large $N$. Componentwise: $(A_a-\chi_a)^Nx=0$, $(A'_{j(a)}-\chi_a)^Ny=0$,
$(-\chi_{b,b'})^Nx=0$, and $((A'_b-A'_{b'})-\chi_{b,b'})^Ny=0$.

\emph{The eigenvalues.} $x\ne0$ since $\tau(x,y)\ne0$; so $\chi_{b,b'}=0$. If $\chi_a\ne\theta_a$ for some $a$, then $x(\mathcal U)\subseteq\wbcV{A_a}{\chi_a}\cap\wbcV{A_a}{\theta_a}=0$,
so $\tau(x,y)=0$; hence $\chi_a=\theta_a$ for all $a$, and $x(V)\subseteq\mathcal U$. Therefore $\tr(x|V)=\tr(x|_{\mathcal U})=\tau(x,y)\ne0$, and
$\tr(yr)=c\tr(x)\ne0$ (the empty sequence): $y\ne0$.

\emph{The eigenvector.} $y(V')\ne0$ is stable under every $A'_b$ ($y$ commutes with them). By \cref{p8:wbc:lem:family}(a) it contains a common eigenvector
$v$, $A'_bv=\Theta_bv$. As $v\in y(V')\subseteq\wbcV{A'_{j(a)}}{\theta_a}$, $(\Theta_{j(a)}-\theta_a)^Nv=0$, so $\Theta_{j(a)}=\theta_a$. If $rA'_b=A'_{b'}r$, then
$(A'_b-A'_{b'})^Ny=0$ gives $(\Theta_b-\Theta_{b'})^Nv=0$, so $\Theta_b=\Theta_{b'}$.
\end{proof}

\subsection{The weak base change}\label{p8:wbc:sec:thm}

\begin{theorem}[\NumberTag{AUT}\enspace Weak base change; \cref{p8:bc:thm:weakbc}]\label{p8:wbc:thm:weakbc}
The statement of \cref{p8:bc:thm:weakbc} holds: let $(E'/E,\mu)$ be a step, $\lambda$ a weight of $E$, and $f\in M_\lambda(E)$, $f\ne0$. Then there are
$F\in M_{\bcm\lambda}(E')$ and polynomials $(P'_u)_u$, indexed by the finite places of $E'$, such that
\begin{enumerate}[label=(\alph*)]
\item $F\ne0$, and for all but finitely many finite places $u$ of $E'$ with $q_u$ prime, $u$ is split and $F$ is spherical at $u$ with Hecke polynomial
$P'_u$;
\item for every finite place $w$ of $E$ and every place $u$ of $E'$ above $w$: if $w$ is step-unramified and $f$ is spherical at $w$, then $F$ is spherical at
$u$; and if $w$ is matched and split, then for every Hecke polynomial $P$ of $f$ at $w$, $u$ is split and $P$ is a Hecke polynomial of $F$ at $u$.
\end{enumerate}
\end{theorem}
(\cref{p8:bc:sec}'s statement assumes in addition that $E'$ contains a primitive $5040$-th root of unity; it is automatic and is not used below.)

\begin{proof}
Fix $\sigma\ne1$ in $\Gal(E'/E)$; write $M=M_\lambda(E)$, $M'=M_{\bcm\lambda}(E')$, and let $t$ be as in \cref{p8:bc:thm:tti}.

\emph{Step 1 (the level).} The stabiliser $H$ of $f$ in $G_f(E)$ is open ($f$ is a form). Let $(K_u)_u$, $K_u=K_u(m)$, be given by \cref{p8:bc3:thm:level} for
$H$, and put $N=\{g\in G_f(E'):g_u\in K_u\text{ for all }u\}$ and $N_E=\bcm^{-1}(N)$. By the last assertion of \cref{p8:bc3:thm:level}, $N$ is an open
$\sigma$-stable subgroup of $K_0(E')$ with property (CS) of \cref{p8:bc:thm:tti}; $N_E\subseteq K_0(E)$ is open; and $N_E\subseteq H$ by (BL2), so
$f\in\wbcM{N_E}$. Both $\wbcM{N_E}$ and $M'^N$ are finite-dimensional (\cref{p8:bc:prop:twtrace}(b)). Let $\Sigma$ be the finite set of $u$ with
$m_u\notin\cO_u^\times$; for $u\notin\Sigma$, $K_u=\wbcK_u$. Since $m=\bar m$, $\Sigma=\bar\Sigma$.

\emph{Step 2 (the places).} Let $X$ be the set of finite places $w$ of $E$ that are split and matched and such that $K_u=\wbcK_u$ for every $u$ above $w$ or
$\bar w$; let $Y$ be the set of finite places not in $X\cup\bar X$; let $X'$ be the set of split places $u$ of $E'$ with $K_u=\wbcK_u$ and $K_{\bar u}=\wbcK_{\bar u}$.
\begin{enumerate}[label=(\roman*)]
\item $Y=\bar Y$ and $Y\cap(X\cup\bar X)=\emptyset$, so $T_X\cap T_Y=\emptyset$ and $T_X\cup T_Y$ is the set of all finite places of $E'$: $\epsilon_X\epsilon_Y=0$ and
$\epsilon_X+\epsilon_Y=1$. With $L_Y=\{g:g_u\in K_u\text{ for }u\in T_Y\}$ as in \cref{p8:bc3:thm:level}, $N=\wbcKl{T_X}\cap L_Y$.
\item $N$ is decomposed (\cref{p8:wbc:def:dec}) at every $u\in X'$ (remark after \cref{p8:wbc:def:dec}). $N_E=\{g:g_w\in K^E_w\text{ for all }w\}$ with
\[K^E_w=\{x\in\GL_n(E_w):\text{the image of $x$ in $\GL_n(E'_u)$ lies in $K_u$ for all }u\mid w\};\]
for $w\in X$, $K^E_w=\wbcK_w$ and $K^E_{\bar w}=\wbcK_{\bar w}$ ($\cO_u\cap E_w=\cO_w$), so
$N_E$ is decomposed at every $w\in X$; in particular $f$ is spherical at every $w\in X$.
\item Every place above a $w\in X$ lies in $X'$ (\cref{p8:wbc:lem:matched}(c)). All but finitely many $u$ with $q_u$ prime lie in $X'$: all but finitely many
are split (\cref{p8:or:lem:primenorm}, for the CM field $E'$), and $u,\bar u\notin\Sigma$ for all but finitely many $u$.
\item If $w$ is step-unramified and $f$ is spherical at $w$, then $K_0(E)_w\subseteq H$, so $K_u=\wbcK_u$ for every $u$ above $w$ or $\bar w$ (BL3). If
moreover $w$ is matched and split, then $w\in X$ (matched places are step-unramified, \cref{p8:wbc:lem:matched}(c)).
\end{enumerate}

\emph{Step 3 (the matching pairs).} Make a one-sided choice $\mathcal T,\mathcal V,\mathcal A,U$ for $X$ (\cref{p8:wbc:def:oneside}). Let $\mathcal F$ be the set of
functions $F_{\mathbf w}=\wbcL{U(w_1),j_1}\cdots\wbcL{U(w_r),j_r}\one_{\wbcKl{\mathcal V}}$ for finite sequences $\mathbf w=((w_1,j_1),\dots,(w_r,j_r))$ in
$X\times\{0,\dots,n\}$ ($r\ge0$). By \cref{p8:wbc:lem:stable}(a) and induction, every $F\in\mathcal F$ is bi-$\wbcKl{\mathcal V}$-invariant (for $r=0$:
$\wbcKl{\mathcal V}$ is a group). For $F\in\mathcal F$ put
\[
\phi_F=\one_{\wbcKl{\mathcal A}}\,F\,\one_{L_Y},\qquad f_F=(F\circ\bcm)\cdot(\one_{L_Y}\circ\bcm).
\]
\emph{$(f_F,\phi_F)$ is a matching pair at level $N$} (\cref{p8:bc:def:match}): by \cref{p8:wbc:prop:match}, $(F\circ\bcm,\one_{\wbcKl{\mathcal A}}F)$ is a matching pair on
$\epsilon_X$ at level $\wbcKl{T_X}$; by (BL1) of \cref{p8:bc3:thm:level} for the set $Y$, $(\one_{L_Y}\circ\bcm,\one_{L_Y})$ is one on $\epsilon_Y$ at level $L_Y$;
$\epsilon_X,\epsilon_Y$ are fixed by conjugation and $\sigma$ (\S\ref{p8:bc3:sec:notation}), and $\epsilon_X\epsilon_Y=0$. By \cref{p8:wbc:lem:product} the product is a
matching pair on $\epsilon_X+\epsilon_Y=1$ at level $\wbcKl{T_X}\cap L_Y=N$, and on $1$ \cref{p8:bc3:def:matcheps} is \cref{p8:bc:def:match}.

\emph{Step 4 (the operators).} Let $\mathbf w$ be as in Step~3, $T'_{\mathbf w}=T_{U(w_1),j_1}\cdots T_{U(w_r),j_r}$ on $M'^N$ and $T_{\mathbf w}=T_{w_1,j_1}\cdots T_{w_r,j_r}$ on
$\wbcM{N_E}$ (defined by \cref{p8:wbc:lem:hecke}(b) and Step~2(ii),(iii)). \emph{Claim:} $\phi_{F_{\mathbf w}}$ is a bi-$N$-invariant test function with
$T_{\phi_{F_{\mathbf w}}}=T'_{\mathbf w}$, and $f_{F_{\mathbf w}}$ is a bi-$N_E$-invariant test function with $T_{f_{F_{\mathbf w}}}=T_{\mathbf w}$. For $r=0$:
$\phi=\one_{\wbcKl{\mathcal A}}\one_{\wbcKl{\mathcal V}}\one_{L_Y}=\one_N$ by Step~2(i); and $\bcm(g)\in\wbcKl{\mathcal V}$ iff $g_w\in\wbcK_w$ for $w\in\mathcal T$ (\cref{p8:wbc:lem:matched}(b)) iff
$\bcm(g)\in\wbcKl{T_X}$ (unitarity, $\mathcal T\cup\bar{\mathcal T}=X\cup\bar X$), so $f=\one_N\circ\bcm=\one_{N_E}$; both are bi-invariant with one coset, and
$T_{\one_N}$, $T_{\one_{N_E}}$ are the identities (\cref{p8:wbc:lem:hecke}(a)). Induction step: let $\mathbf w=((w,j),\mathbf w')$, $u=U(w)$, $F'=F_{\mathbf w'}$, so
$F_{\mathbf w}=\wbcL{u,j}F'$. The elements $\wbcat hu$ ($h\in\GL_n(E'_u)$) have components $1$ on $T_Y$, so they preserve $L_Y$ under left multiplication; by
\cref{p8:wbc:lem:stable}(b), applied with $C=L_Y$ and with $C=\wbcKl{\mathcal A}$, $\phi_{F_{\mathbf w}}=\wbcL{u,j}\phi_{F'}$. Likewise $\bcm(\wbcat hw)$ is supported on $T_X$ and preserves $L_Y$; by
\cref{p8:wbc:lem:stable}(c) (with $\phi=F'\circ\bcm$, left invariant under $\wbcat{\wbcK_w}w$ since $\bcm(\wbcat{\wbcK_w}w)\subseteq\wbcKl{\mathcal V}$),
$f_{F_{\mathbf w}}=\wbcL{w,j}f_{F'}$. Now \cref{p8:wbc:lem:hecke}(b), with $N$ decomposed at $u$ and $N_E$ at $w$ (Step~2(ii),(iii)), gives the claim for $\mathbf w$.

\emph{Step 5 (the trace identity and the eigenvector).} Apply \cref{p8:bc:thm:tti} with $L=K=N$ (admissible, open, $\sigma$-stable, with (CS), Step~1); then
$L_E=K_E=N_E$ and $c_0=1$. For each $\mathbf w$, $(f_{F_{\mathbf w}},\phi_{F_{\mathbf w}})$ is a matching pair at level $N$ with $f_{F_{\mathbf w}}$ a test function at level
$N_E$ and $\phi_{F_{\mathbf w}}$ one at level $N$, both invariant on both sides (Steps~3, 4). So
\[
\tr\bigl(T'_{\mathbf w}\,t\,\big|\,M'^N\bigr)=\tr\bigl(T_{\mathbf w}\,\big|\,\wbcM{N_E}\bigr)\qquad\text{for every }\mathbf w.
\]
Let $I$ be the set of $(w,j)\in X\times\{0,\dots,n\}$ such that $f$ is an eigenvector of $T_{w,j}$, with eigenvalue $\theta_{w,j}$; $A_{(w,j)}=T_{w,j}$ on
$V=\wbcM{N_E}$; $I'=X'\times\{0,\dots,n\}$, $A'_{(u,j)}=T_{u,j}$ on $V'=M'^N$; $j(w,j)=(U(w),j)$ (in $I'$ by Step~2(iii)); $r=t|_{M'^N}$, $c=1$. The $A_a$
commute and the $A'_b$ commute (\cref{p8:wbc:lem:comm}, Step~2(ii)); \eqref{p8:wbc:eq:tti} is the displayed identity for sequences in $I$; and
$0\ne f\in\bigcap_{a\in I}\wbcV{A_a}{\theta_a}$. \Cref{p8:wbc:prop:eigen} gives $F\in M'^N$, $F\ne0$, and $\Theta\colon I'\to\C$ with $T_{u,j}F=\Theta_{u,j}F$ for
$(u,j)\in I'$, $\Theta_{U(w),j}=\theta_{w,j}$ for $(w,j)\in I$, and $\Theta_b=\Theta_{b'}$ whenever $tA'_b=A'_{b'}t$.

\emph{Step 6 (all places above $w$).} Let $(w,j)\in I$ and $u$ above $w$. By \cref{p8:wbc:lem:matched}(a), $u=\sigma^iU(w)$ for some $i$. For $v$ above $w$, $v$
and $\sigma v$ lie in $X'$ (Step~2(iii)), $N$ is decomposed at both, so $tT_{v,j}=T_{\sigma v,j}t$ on $M'^N$ (\cref{p8:wbc:lem:twist}) and
$\Theta_{v,j}=\Theta_{\sigma v,j}$. By induction on $i$, $\Theta_{u,j}=\Theta_{U(w),j}=\theta_{w,j}$.

\emph{Step 7 (conclusion).} $F\in M'=M_{\bcm\lambda}(E')$, $F\ne0$. For $u\in X'$, $F$ is spherical at $u$ ($F$ is fixed by $N\supseteq\wbcat{\wbcK_u}u=K_0(E')_u$)
and $T_{u,j}F=\Theta_{u,j}F$ for $0\le j\le n$; put $P'_u=\sum_{j=0}^n(-1)^jq_u^{j(j-1)/2}\Theta_{u,j}X^{n-j}$, its Hecke polynomial at $u$, and $P'_u=0$
for $u\notin X'$. (a) follows from Step~2(iii). (b) Let $w$ be step-unramified with $f$ spherical at $w$, and $u$ above $w$: by Step~2(iv) $K_u=\wbcK_u$ and $K_{\bar u}=\wbcK_{\bar u}$,
so $N$ contains $K_0(E')_u$ (the elements of $K_0(E')$ whose components away from $u,\bar u$ are $1$), and $F$ is spherical at $u$. Let $w$ be matched and split and $P$ a Hecke polynomial of $f$ at $w$: $f$ is spherical at
$w$ and $T_{w,j}f=t_jf$ ($0\le j\le n$) with $P=\sum_j(-1)^jq_w^{j(j-1)/2}t_jX^{n-j}$. By Step~2(iv), $w\in X$, so $(w,j)\in I$ with $\theta_{w,j}=t_j$. Let $u$ be
above $w$: $u$ is split and in $X'$ (Step~2(iii)), $q_u=q_w$ ($w$ is matched), and $T_{u,j}F=t_jF$ by Step~6. So $P$ is the Hecke polynomial of $F$ at $u$.
\end{proof}

\subsection{The quadratic step}\label{p8:wbc:sec:qs}

\emph{Consumer.} \cref{p8:or:sec}'s Input~(QS) (\S\ref{p8:or:sec:inputs}), in \cref{p8:or:sec}'s notation for characters ($\chi^{\cc}$, $\orsym\chi$, $U_\chi$, $N_\chi$, $E'_\chi$, $L_\chi$,
$\mu_\chi$; \S\ref{p8:or:sec:setting}): for every integer $n\ge1$ there are a character $\chi$ of $G_E$ and an integer $D\equiv3\bmod4$ such that (a)--(d) of
\cref{p8:wbc:thm:qs} hold. \cref{p8:or:sec} uses it for one $n$ at a time; nothing is asserted, or needed, about the family of fields as $n$ varies. We prove it as stated.

Throughout, $E\subset\Qbar\subset\C$ is a CM field with CM type $\Phi$, containing a primitive $5040$-th root of unity, $\cc$ is complex conjugation of
$\Qbar$ (it restricts to the conjugation of $E$, \S\ref{p8:bc:sec:notation}), and finite places of $E$ are identified with the maximal ideals of $\cO_E$;
$w^k$ is the $k$-th power ideal, so $x\in w^k$ iff $v_w(x)\ge k$ for $x\in\cO_E$; for an integer $n$, ``$w\mid n$'' means $n\in w$, and likewise for
places of $E'$. For a place $B$ of $\Qbar$ (a valuation ring of $\Qbar$) above $w$ we
write $v_B$ for a valuation of $\Qbar$ with ring $B$; its restriction to $E$ is equivalent to $v_w$, and $v_B(gx)=v_B(x)$ for $g\in D_B(E)$.
$I_B(E)$ is the set of $g\in D_B(E)$ with $gx-x\in\mathfrak m_B$ for all $x\in B$.

\begin{lemma}[\NumberTag{ALG}\enspace Elements of $E$]\label{p8:wbc:lem:qs-elts}
The field $E$ has the following arithmetic properties.
\begin{enumerate}[label=(\alph*)]
\item There are $i,\omega\in\cO_E$ with $i^2=-1$, $\bar i=-i$, $\omega+\bar\omega=1$ and $\omega\bar\omega=2$.
\item Every finite place $w$ of $E$ with $2\in w$ is split.
\item For $k=2[E:\Q]+1$ and every finite place $w$ of $E$, $4\notin w^k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\zeta\in E$ be a primitive $5040$-th root of unity; $i=\zeta^{1260}$ has order $4$, and $\zeta_7=\zeta^{720}$ order $7$. Roots of unity satisfy
$\bar\xi=\xi^{-1}$ (for every embedding $\psi$, $\psi(\bar\xi)=\overline{\psi(\xi)}=\psi(\xi)^{-1}$), so $\bar i=-i$. Put
$\omega=-(\zeta_7+\zeta_7^2+\zeta_7^4)$; then $\bar\omega=-(\zeta_7^6+\zeta_7^5+\zeta_7^3)$, $\omega+\bar\omega=-\sum_{a=1}^6\zeta_7^a=1$, and
$\omega\bar\omega=\sum_{a\in\{1,2,4\},b\in\{3,5,6\}}\zeta_7^{a+b}=3+\sum_{a=1}^6\zeta_7^a=2$ (the exponents $a+b$ modulo $7$ are $0$ three times and each of
$1,\dots,6$ once).
(b) If $\bar w=w$ and $2\in w$, then $\omega\bar\omega\in w$, so $\omega\in w$ or $\bar\omega\in w$; as $\bar w=w$, both lie in $w$, and $1=\omega+\bar\omega\in w$, which is absurd.
(c) $v_w(4)=2v_w(2)$, and $v_w(2)$ is $0$ or the ramification index of $w$ over $2$, which is at most $[E:\Q]$ \cite[Ch.~I, (8.2), p.~46]{Neukirch1999}.
So $v_w(4)<k$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace A norm that is a uniformiser]\label{p8:wbc:lem:qs-norm}
Let $R,n\ge1$ with $4\mid R$. There are $D\in\N$, $\alpha\in\cO_E$ and a finite place $P$ of $E$ with $R\mid D+1$, $\alpha\bar\alpha=D$, $n\notin P$ and
$v_P(D)=1$.
\end{lemma}
\begin{proof}
Write $R=2^ab$ with $b$ odd, and take $i,\omega$ from \cref{p8:wbc:lem:qs-elts}(a). Put $C=(1+2b\omega)(1+2b\bar\omega)=1+2b(\omega+\bar\omega)+4b^2\omega\bar\omega=1+2b+8b^2$.
Then $C\equiv3\bmod4$ and $C\equiv1\bmod b$, so $\gcd(C,R)=1$. Let $a_0\in\Z$ with $a_0C\equiv-1\bmod R$. By Dirichlet's theorem
\cite[Ch.~16, \S1, Thm.~1, p.~251]{IrelandRosen1990} (the primes $\equiv a_0\bmod R$ have positive density, so there are infinitely many) there is a prime
$q\equiv a_0\bmod R$ with $q\nmid Cn$ and $q$ unramified in $E$ (only finitely many primes ramify, \cite[Ch.~III, \S5, Thm.~1, Cor.~2, p.~53]{Serre1979}). Put
$D=Cq$; then $D+1\equiv0\bmod R$. As $4\mid R$, $3q\equiv Cq\equiv-1\equiv3\bmod4$, so $q\equiv1\bmod4$ and $q=s^2+t^2$ with $s,t\in\Z$
\cite[Prop.~8.3.1, p.~95]{IrelandRosen1990}. Put $\alpha=(1+2b\omega)(s+ti)$; then $\alpha\bar\alpha=C(s+ti)(s-ti)=C(s^2+t^2)=D$. Let $P$ be a place of
$E$ above $q$. As $q$ is unramified, $v_P(q)=1$; as $q\nmid C$ and $q\nmid n$, $C,n\notin P$ ($P\cap\Z=q\Z$). So $v_P(D)=v_P(C)+v_P(q)=1$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace A real twist]\label{p8:wbc:lem:qs-twist}
Let $n,k\ge1$, $D\in\N$ and $\alpha\in\cO_E$ with $\alpha\bar\alpha=D$ and $D+1\in w^k$ for every finite place $w$ with $n\in w$. There is $t\in\cO_E$, $t\ne0$,
$\bar t=t$, such that for every finite place $w$ with $n\in w$: (i) $1-\alpha tu^2\in w^k$ for some $u\in\cO_E$, or (ii) $\bar w=w$ and $\alpha t\notin w$.
\end{lemma}
\begin{proof}
Let $\mathcal W$ be the finite set of places $w$ with $n\in w$; it is stable under conjugation. If $\mathcal W=\emptyset$ take $t=1$. Otherwise choose
$\mathcal W_1\subseteq\mathcal W$ containing exactly one place of each pair $\{w,\bar w\}\subseteq\mathcal W$ with $\bar w\ne w$, and no place with $\bar w=w$. The ideals
$w^k$ ($w\in\mathcal W$) are pairwise coprime, so by the Chinese remainder theorem \cite[Ch.~I, (3.6), p.~21]{Neukirch1999} there is $s\in\cO_E$ with
$s-\alpha\in w^k$ for $w\in\mathcal W_1$ and $s-1\in w^k$ for $w\in\mathcal W\smallsetminus\mathcal W_1$. The latter set is not empty, and $s\notin w$ for its
members, so $s\ne0$. Put $t=s\bar s$: $t\ne0$, $\bar t=t$. Conjugation maps $w^k$ onto $\bar w^k$, so $s-x\in\bar w^k$ implies $\bar s-\bar x\in w^k$. Let
$w\in\mathcal W$; congruences are modulo $w^k$.
\begin{itemize}
\item $w\notin\mathcal W_1$, $\bar w\ne w$: then $\bar w\in\mathcal W_1$, $s\equiv1$ and $\bar s\equiv\bar\alpha$; so $\alpha t\equiv\alpha\bar\alpha=D$ and, with $u=i$,
$1-\alpha tu^2=1+\alpha t\equiv1+D\equiv0$: case (i).
\item $\bar w=w$: $s\equiv1$ and $\bar s\equiv1$, so $\alpha t\equiv\alpha\bmod w$; and $\alpha\notin w$, as $\alpha\bar\alpha=D\equiv-1\bmod w$. Case (ii).
\item $w\in\mathcal W_1$: then $\bar w\notin\mathcal W_1$, $s\equiv\alpha$ and $\bar s\equiv1$; so $\alpha t\equiv\alpha^2$ and, with $u=\bar\alpha$,
$\alpha tu^2\equiv D^2$; and $1-D^2=(1-D)(1+D)\in w^k$. Case (i).\qedhere
\end{itemize}
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Square roots under decomposition and inertia]\label{p8:wbc:lem:qs-local}
Let $w$ be a finite place of $E$, $B$ a place of $\Qbar$ above $w$, $x\in\cO_E$, $x\ne0$, and $\beta\in\Qbar$ with $\beta^2=x$. Every $g\in G_E$ has
$g\beta=\pm\beta$.
\begin{enumerate}[label=(\alph*)]
\item If $4\notin w^k$ and $1-xu^2\in w^k$ for some $k\ge1$, $u\in\cO_E$, then every $g\in D_B(E)$ fixes $\beta$.
\item If $x\notin w$ and $2\notin w$, then every $g\in I_B(E)$ fixes $\beta$.
\item If $v_w(x)=1$, then $[E(\beta):E]=2$, $w$ is ramified in $E(\beta)$, and some $g\in I_B(E)$ has $g\beta=-\beta$.
\end{enumerate}
\end{lemma}
\begin{proof}
$(g\beta)^2=g(x)=x$, so $g\beta=\pm\beta$.
(a) Let $g\in D_B(E)$ with $g\beta=-\beta$. Put $a=1+\beta u$, $a'=1-\beta u$; then $ga=a'$, so $v_B(a')=v_B(a)$; and $a+a'=2$, $aa'=1-xu^2$. Hence
$v_B(4)=2v_B(a+a')\ge2\min(v_B(a),v_B(a'))=v_B(aa')=v_B(1-xu^2)$. Both $4$ and $1-xu^2$ lie in $E$, so $v_w(4)\ge v_w(1-xu^2)\ge k$, i.e.\ $4\in w^k$, a
contradiction.
(b) $v_B(\beta)=\frac12v_B(x)=0$, so $\beta\in B^\times$. If $g\in I_B(E)$ and $g\beta=-\beta$, then $2\beta=\beta-g\beta\in\mathfrak m_B$, so $2\in\mathfrak m_B\cap E$, whose
intersection with $\cO_E$ is $w$: a contradiction.
(c) Let $L=E(\beta)$, $\mathfrak P=B\cap L$, $e=e(\mathfrak P|w)\le[L:E]\le2$. Then $2v_{\mathfrak P}(\beta)=v_{\mathfrak P}(x)=e\,v_w(x)=e$, so $e$ is even: $e=2=[L:E]$.
$L/E$ is Galois of degree $2$, and its inertia group at $\mathfrak P$ has order $e=2$ \cite[Ch.~I, (9.6), p.~57]{Neukirch1999}, so it contains the element
$\beta\mapsto-\beta$; by \cref{p8:or:lem:DI} it is the restriction of some $g\in I_B(E)$.
\end{proof}

\begin{theorem}[\NumberTag{GAL}\,\NumberTag{ALG}\enspace The quadratic step; \cref{p8:or:sec}'s Input (QS)]\label{p8:wbc:thm:qs}
For every integer $n\ge1$ there are a character $\chi$ of $G_E$ and an integer $D\equiv3\bmod4$ such that, with $U=U_\chi$, $N=N_\chi$, $E'=E'_\chi$:
\begin{enumerate}[label=(\alph*)]
\item $(E'/E,\mu_\chi)$ is a step (\cref{p8:bc:def:step}), $E'$ carrying a CM type over $\Phi$;
\item there is $m\in\N$ such that every subgroup $H$ of $G_E$ containing $I_B(E)$ for every place $B$ above a finite place $x$ with $x\nmid n$ and $q_x\le m$
satisfies: for every $g\in G_E$ there is $h\in H$ with $gh\in N$;
\item $\Q(\sqrt{-D})\subseteq E'$, and every place of $E'$ dividing $n$ lies above an SPD place of $\Q(\sqrt{-D})$;
\item for every finite place $x$ of $E$ with $x\mid n$ and every $B$ above $x$: $D_B(E)\subseteq U$, $I_B(E)\subseteq N$, and if $x$ is split, $D_B(E)\subseteq N$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Construction.} Let $k=2[E:\Q]+1$ and $R=4n(2n)^k$. \Cref{p8:wbc:lem:qs-norm} gives $D$, $\alpha$, $P$ with $R\mid D+1$, $\alpha\bar\alpha=D$, $n\notin P$,
$v_P(D)=1$. Then $4\mid D+1$, so $D\equiv3\bmod4$ and $D\ge3$; $n$ divides $(D+1)/4$; and $D+1\in(2n)^k\cO_E\subseteq w^k$ for every finite place $w$
with $2\in w$ or $n\in w$. \Cref{p8:wbc:lem:qs-twist} gives $t$. Let $\beta\in\Qbar$ with $\beta^2=\alpha t$ ($\ne0$) and
\[
y=\frac it\,\beta\,\cc(\beta).
\]
As $\cc$ restricts to the conjugation of $E$ and $\bar t=t$: $y^2=\frac{i^2}{t^2}(\alpha t)(\bar\alpha t)=-\alpha\bar\alpha=-D$. Let $\chi(g)=0$ if $g\beta=\beta$ and
$\chi(g)=\frac12$ if $g\beta=-\beta$; as $g\beta=\epsilon_g\beta$ with $\epsilon_g=\pm1$ and $\epsilon_{gh}=\epsilon_g\epsilon_h$, $\chi$ is a homomorphism $G_E\to\Q/\Z$, and it is
continuous, being trivial on the open subgroup $G_{E(\beta)}$. So $\chi$ is a character.

\emph{The field.} Also $g(\cc\beta)=\epsilon'_g\cc\beta$ with $\epsilon'_g=\pm1$ ($(\cc\beta)^2=\bar\alpha t\in E$), and $\chi^{\cc}(g)=\chi(\cc g\cc)$ is $0$ iff
$g(\cc\beta)=\cc\beta$. So $\orsym\chi(g)=0$ iff $\epsilon_g=\epsilon'_g$ iff $gy=\epsilon_g\epsilon'_gy=y$. Hence $U=G_{E(y)}$ and $E'=\Qbar^U=E(y)$ (Galois theory,
\cite[Ch.~II, \S9, p.~167]{Neukirch1999}). Since $v_P(-D)=1$, \cref{p8:wbc:lem:qs-local}(c) for $x=-D$, $\beta=y$ gives $[E':E]=2$ and, for a place $B_P$ above
$P$, some $\sigma_P\in I_{B_P}(E)$ with $\sigma_Py=-y$, i.e.\ $\orsym\chi(\sigma_P)=\frac12$.

\emph{(d).} Let $x\mid n$ and $B$ above $x$. By \cref{p8:wbc:lem:qs-elts}(c), $4\notin x^k$, and $1-(-D)\cdot1^2=1+D\in x^k$; by
\cref{p8:wbc:lem:qs-local}(a) for $-D$ and $y$, $D_B(E)$ fixes $y$: $D_B(E)\subseteq U$. By \cref{p8:wbc:lem:qs-twist}, (i) or (ii) holds at $x$. In case (i),
\cref{p8:wbc:lem:qs-local}(a) for $\alpha t$ and $\beta$ shows that $D_B(E)$ fixes $\beta$, so $D_B(E)\subseteq\ker\chi$. In case (ii), $2\notin x$
(\cref{p8:wbc:lem:qs-elts}(b), as $\bar x=x$) and $\alpha t\notin x$, so $I_B(E)$ fixes $\beta$ by \cref{p8:wbc:lem:qs-local}(b). In both cases
$I_B(E)\subseteq U\cap\ker\chi=N$. If $x$ is split, case (ii) is excluded, and $D_B(E)\subseteq U\cap\ker\chi=N$.

\emph{Places above $2$.} The same argument with $2\in w$ in place of $x\mid n$ ($1+D\in w^k$) gives $D_B(E)\subseteq U$, hence $I_B(E)\subseteq G_{E'}$, for every
$B$ above a place $w\ni2$; so these $w$ are unramified in $E'$ (\cref{p8:or:lem:split}(b)).

\emph{(a): (S1), (S2).} (S1) is the standing hypothesis on $E$. $E'=E(y)$ has degree $2$ over $E$, so it is Galois with group $\{1,\sigma\}$. It is CM:
$\cc(y)=\frac{-i}{t}\cc(\beta)\beta=-y$, so $\cc E'=E'$; let $E^+=E\cap\R$ and $F=E^+(iy)$. As $(iy)^2=D>0$, every embedding of $F$ into $\C$ is real on $E^+$
(totally real) and maps $iy$ to a real square root of $D$; so $F$ is totally real. $E=E^+(i)$ (as $i\notin E^+$, $[E:E^+]=2$), so $E'=E^+(i,y)=F(i)$, with
$i\notin F$; $E'\supseteq E$ is totally imaginary. So $E'$ is a totally imaginary quadratic extension of the totally real field $F$: a CM field. A CM type of
$E'$ over $\Phi$ exists (\cref{p8:bc:def:step}).

\emph{(S3).} $J=\operatorname{Tr}_{E'/E}(\cO_{E'})$ is an ideal of $\cO_E$. Suppose $J\ne\cO_E$, and let $\mathfrak p\supseteq J$ be a maximal ideal. $2=\operatorname{Tr}(1)\in\mathfrak p$,
so $\mathfrak p$ is unramified in $E'$ (above). Since $\operatorname{Tr}(\mathfrak p^{-1}\cO_{E'})\subseteq\mathfrak p^{-1}J\subseteq\cO_E$, $\mathfrak p^{-1}\cO_{E'}$ lies in
the inverse different $\{z\in E':\operatorname{Tr}(z\cO_{E'})\subseteq\cO_E\}$, so the different $\mathfrak D_{E'/E}$ is contained in $\mathfrak p\cO_{E'}$, and every prime
$\mathfrak P$ of $E'$ above $\mathfrak p$ divides $\mathfrak D_{E'/E}$; by \cite[Ch.~III, (2.6), p.~199]{Neukirch1999}, $\mathfrak P$ is ramified, a contradiction. So
$J=\cO_E$: some $c\in\cO_{E'}$ has trace $1$.

\emph{(S4).} Write $L=L_\chi$ and, for a finite idele $a$, $(a,L/E)$ as in \S\ref{p8:or:sec:setting}.
\begin{itemize}
\item $\mu_\chi$ is a homomorphism, as the norm residue symbol and $\bar\chi$ are.
\item \emph{Open kernel.} By \cite[Ch.~VI, (5.7), p.~393]{Neukirch1999}, $(a,L/E)$ is the product of the local symbols $(a_w,L_{\mathfrak P}/E_w)$. By
\cite[Ch.~V, (6.2), p.~354]{Neukirch1999}, the local symbol maps $U_w^{(s)}$ into the $s$-th upper ramification group $G^s(L_{\mathfrak P}/E_w)$, $s\ge0$;
$G^s=G_{\psi(s)}$ with $\psi$ the strictly increasing inverse of a bijection of $[-1,\infty)$ \cite[Ch.~II, \S10, p.~180]{Neukirch1999}, and $G_0$ is the inertia
group \cite[Ch.~II, \S10, p.~177]{Neukirch1999}. If $w$ is unramified in $L$, $G^0=G_0=1$. In general $G_r=1$ for large $r$: each $\tau\ne1$ moves some $a$
in the valuation ring, and $\tau\notin G_r$ once $r\ge v(\tau a-a)$.
Only finitely many $w$ ramify in $L$ (\cref{p8:or:lem:ram} with $N=G_L$, and \cref{p8:or:lem:split}(b)). So there are
$s_w\ge0$, $s_w=0$ for almost all $w$, with $(\prod_wU_w^{(s_w)},L/E)=1$; this subgroup is open in $\Af(E)^\times$ and lies in $\ker\mu_\chi$.
\item \emph{Trivial on $E^\times$.} For $x\in E^\times$, the idele $(1_\infty,x)$ is $x\cdot(x_\infty^{-1},1_f)$; principal ideles have trivial symbol
(\cref{p8:bc:lem:cft}, (CFT3)), and the local symbols at the complex places of the totally complex field $E$ are trivial (their Galois groups are trivial). So
$\mu_\chi(x)=1$.
\item \emph{The norm condition.} Let $L_1=L\cdot\cc(L)$, the fixed field of $\ker\chi\cap\ker\chi^{\cc}$; it is a finite abelian extension of $E$ (its group embeds in
$(\Q/\Z)^2$), $\cc L_1=L_1$, and $E'\subseteq L_1$ (as $\ker\chi\cap\ker\chi^{\cc}\subseteq U$). Let $\chi_1,\chi^{\cc}_1$ be the characters of $\Gal(L_1/E)$ induced by $\chi$,
$\chi^{\cc}$. For $z\in\Af(E)^\times$, $(z,L_1/E)|_L=(z,L/E)$ \cite[Ch.~IV, (6.4), p.~302]{Neukirch1999} (the first diagram with $K=K'$, applied to the class
formation of idele classes, Ch.~VI, \S5), so $\mu_\chi(z)=\exp(2\pi i\chi_1((z,L_1/E)))$. By the second diagram of the same proposition, for the
automorphism $\cc$ ($\cc E=E$, $\cc L_1=L_1$), $(\bar z,L_1/E)=\cc\,(z,L_1/E)\,\cc^{-1}$, where $\bar z$ is the conjugate finite idele (the idele $(1_\infty,\bar z)$
is the image of $(1_\infty,z)$ under $\cc$; Neukirch's vertical map on Galois groups is $\tau\mapsto\sigma^{-1}\tau\sigma$, and $\cc^{-1}=\cc$). Hence $\mu_\chi(\bar z)=\exp(2\pi i\chi^{\cc}_1((z,L_1/E)))$ and
\[
\mu_\chi(z\bar z)=\exp\bigl(2\pi i\,\orsym\chi_1((z,L_1/E))\bigr).
\]
This is $1$ iff $\orsym\chi_1((z,L_1/E))=0$ in $\Q/\Z$, iff $(z,L_1/E)$ fixes $E'$, iff $(z,E'/E)=1$ (restriction, as before), iff
$z\in E^\times\NmLK{E'}E(\Af(E')^\times)$ by \cref{p8:bc:lem:cftf}(a) ($E'/E$ is cyclic and $E$ totally complex).
\end{itemize}

\emph{(b).} Let $m=q_P$, and let $H$ be as in (b). $P$ and $\bar P$ do not contain $n$ and have norm $m$, so $H\ni\sigma_P$ and $H\supseteq I_{\cc B_P}(E)=\cc
I_{B_P}(E)\cc\ni\cc\sigma_P\cc$ ($\cc B_P$ lies above $\bar P$). The map $\Psi(g)=(\chi(g),\chi^{\cc}(g))$ is a homomorphism $G_E\to(\frac12\Z/\Z)^2$ with kernel $N$
(if $\chi(g)=\chi^{\cc}(g)=0$ then $\orsym\chi(g)=0$; conversely $g\in N$ means $\chi(g)=0=\chi(g)+\chi^{\cc}(g)$). Since $\orsym\chi(\sigma_P)=\frac12$,
$\Psi(\sigma_P)\in\{(\frac12,0),(0,\frac12)\}$, and $\Psi(\cc\sigma_P\cc)=(\chi^{\cc}(\sigma_P),\chi(\sigma_P))$ is the other one. They generate $(\frac12\Z/\Z)^2$, so for
$g\in G_E$ there are $e,e'\in\{0,1\}$ with $\Psi(g\sigma_P^e(\cc\sigma_P\cc)^{e'})=0$; take $h=\sigma_P^e(\cc\sigma_P\cc)^{e'}\in H$.

\emph{(c).} $y\in E'$ and $y^2=-D$, so $\Q(y)\subseteq E'$ is $\Q(\sqrt{-D})$, with $\sqrt{-D}=y$ and $\beta_K=(1+y)/2$ (an algebraic integer:
$\beta_K^2-\beta_K+(D+1)/4=0$). Let $u$ be a place of $E'$ with $n\in u$, and $v=u\cap\Q(y)$. Then $n\in v$, so $(D+1)/4=\beta_K(1-\beta_K)\in v$, and $\beta_K\in v$ or
$1-\beta_K\in v$. In the first case $b=0$ works in the definition of SPD (\S\ref{p8:sd9:sec:setting}): $\beta_K\in v$, and $\beta_K+\bar\beta_K=1$, so $\beta_K$ and
$\bar\beta_K$ are coprime. In the second $b=1$: $\beta_K-1\in v$, and $(\beta_K-1)+(\bar\beta_K-1)=-1$.
\end{proof}

\begin{remark}[Comparison with the formal proof]\label{p8:wbc:rem:corr}
The weak base change proved here uses an empty exceptional set and no prescribed local eigenvalues. The formal proof also treats exceptional places. Here matching pairs are generated from the indicator by Hecke operators, and left invariance of operators on fixed vectors is made explicit. The quadratic-step argument cites the class field theory and number theory inputs and proves the CM property through the totally real subfield.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lvI}{I_1}
\providecommand{\lvIw}{I}
\providecommand{\lvK}{K}
\providecommand{\lvm}{\mathsf e}
\providecommand{\lvsp}{\operatorname{span}}
\providecommand{\lvnat}{\natural}
\providecommand{\lvL}{\mathcal L}

\section{Level places: the spherical base case}\label{p8:lv:sec}

This section proves the spherical base case for the two
inductions in \cref{p8:thm:levels}(a),(b). If a smooth representation of
$\GL_n(F)$ has a positive definite invariant Hermitian form, and a vector
fixed by the pro-$p$ Iwahori subgroup is an eigenvector of the $U_t$ with an
unramified character $\theta$ whose values
$|\theta_i(\varpi)|$ do not increase, then its translates span a nonzero
$\GL_n(\cO)$-fixed vector on which $T_j$ acts by
$q^{-j(j-1)/2}e_j(\theta_1(\varpi),\dots,\theta_n(\varpi))$
(\cref{p8:lv:thm:sph}). The proof obtains an exponent from an eigenvector
(\cref{p8:lv:prop:expo}), shows that a sorted unramified exponent does not
vanish on spherical vectors (\cref{p8:lv:prop:sph}), and applies Satake's
formula on exponents (\cref{p8:lv:prop:satake}). For forms this gives the
unramified case of \cref{p8:thm:levels}(b) at $k=1$
(\cref{p8:lv:cor:unr}), using \cref{p8:m6:thm:all}(ii), including
(ii)(c) above $\ell$, and \cref{p8:li:lem:transl}.

\phantomsection\label{p8:lv:sec:intro}
The level induction proves \cref{p8:thm:levels}: at a split level place $w$, the polynomial read off an Iwahori eigencharacter, or off the label of a parahoric
type, kills the corresponding elements of the decomposition group. The formal proof the formal proof reduces both statements, by base changes of prime degree, to
one case: an eigenform $y$ that at $w$ is fixed by the pro-$p$ Iwahori subgroup $\lvI$, with $U_t$-eigencharacter $\theta^\lvnat$ for \emph{unramified}
characters $\theta_i$ sorted by $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$. In that case the span of the translates of $y$ at $w$ contains an eigenform $g$
that is spherical at $w$ with Hecke polynomial $\prod_i(X-\theta_i(\varpi))$, and \cref{p8:m6:thm:all}(ii) (\cref{p8:thm:main}(ii) for eigenforms with a system) applied to $g$ gives the claim. This section proves
that case. Everything except \cref{p8:lv:cor:unr} is a statement about a smooth representation of $\GL_n(F)$ for a non-archimedean local field $F$.

The proof avoids Jacquet modules. An \emph{exponent} is a linear form $l$ with $l(t\cdot\lvm(z))=\theta^\lvnat(t)\,l(z)$ for dominant $t$, where $\lvm$ is the
average over $\lvI$ (\cref{p8:lv:def:exp}). Positivity of the invariant form turns an eigenvector into an exponent (\cref{p8:lv:prop:expo}). A sorted
unramified exponent that vanishes on $\GL_n(\cO)$-fixed vectors vanishes: this is proved by descending through a chain of parahoric subgroups
from $\GL_n(\cO)$ to the Iwahori subgroup, with explicit orbit sums (\cref{p8:lv:prop:sph}). Satake's formula is proved on exponents by counting
hyperplanes over the residue field (\cref{p8:lv:prop:satake}), as in Part~VII, \xlab{lem:p7r-chain}, Step~2, for general $r$. A last positivity argument
shows that the average of the exponent's vector over $\GL_n(\cO)$ is a Hecke eigenvector (\cref{p8:lv:thm:sph}).

\subsection{Setting}\label{p8:lv:sec:setting}
$F$ is a non-archimedean local field with ring of integers $\cO$, maximal ideal $\mathfrak p=\varpi\cO$ for a fixed uniformiser $\varpi$, residue field
$k=\cO/\mathfrak p$ with $q$ elements, normalised valuation $\ord$ and absolute value $|x|=q^{-\ord x}$. Let $n\ge1$, $G=\GL_n(F)$, $\lvK=\GL_n(\cO)$, and $\bar g$
the reduction modulo $\mathfrak p$ of $g\in M_n(\cO)$. As in \cref{p8:sd7:def:local} (with $a=n$): $\lvI$ is the pro-$p$ Iwahori subgroup (reduction
upper unitriangular), $N(\cO)$ the group of upper unitriangular integral matrices, $T(\cO)$ the group of diagonal matrices with unit entries,
and a diagonal $t=\mathrm{diag}(t_1,\dots,t_n)$ is \emph{dominant} if $\ord t_1\ge\dots\ge\ord t_n$. The \emph{Iwahori subgroup} $\lvIw$ is the group of
$g\in\lvK$ with $g_{ab}\in\mathfrak p$ for $a>b$. Indices run over $1,\dots,n$; $e_1,\dots,e_n$ is the standard basis of $F^n$.

For a permutation $\sigma$ let $Q_\sigma$ be the matrix with $Q_\sigma e_b=e_{\sigma(b)}$ (as in \cref{p8:sd7:sec}); $Q_{\sigma\sigma'}=Q_\sigma Q_{\sigma'}$,
$(Q_\sigma^{-1}gQ_\sigma)_{ab}=g_{\sigma(a)\sigma(b)}$, and $\mathrm{diag}(t)\,Q_\sigma=Q_\sigma\,\mathrm{diag}(t\circ\sigma)$. For $a\ne b$, $s_{ab}=Q_{(a\,b)}$ is the matrix of the
transposition, and $s_{aa}=1$. A \emph{level function} is a map $c\colon\{1,\dots,n\}\to\Z$; put
\[
P_c=\{g\in\lvK:\ g_{ab}\in\mathfrak p\text{ whenever }c(b)<c(a)\}.
\]
$P_c$ is a subgroup: it is the preimage in $\lvK$ of the invertible elements of the algebra of $\bar g\in M_n(k)$ with $\bar g_{ab}=0$ whenever $c(b)<c(a)$
(an algebra: in $(xy)_{ab}=\sum_ex_{ae}y_{eb}$ with $c(b)<c(a)$, either $c(e)<c(a)$ and $x_{ae}=0$, or $c(e)\ge c(a)>c(b)$ and $y_{eb}=0$), and the inverse
of an invertible element of a finite-dimensional algebra lies in it (Cayley--Hamilton). $P_c$ is open and compact.

\emph{Representations and averages.} $(\pi,V)$ is a representation of $G$ on a complex vector space; $v\in V$ is \emph{smooth} if it is fixed by an open
subgroup, and $\pi$ is \emph{smooth} if every vector is. For an open compact subgroup $H$ and a smooth $v$, let $H'\subseteq H$ be an open subgroup
fixing $v$ and
\[
\lvm_H(v)=[H:H']^{-1}\textstyle\sum_{h\in H/H'}\pi(h)v ;
\]
the proof of \cref{p8:sd7:lem:mean}(a), for $\lvI$ applies verbatim to $H$ and shows that $\lvm_H(v)$ does not depend on $H'$, is linear in $v$, and
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item\label{p8:lv:M1} $\lvm_H(v)\in V^H$, $\lvm_H(\pi(h)v)=\lvm_H(v)$ for $h\in H$, and $\lvm_H(v)=v$ for $v\in V^H$;
\item\label{p8:lv:M2} if a linear form $\lambda$ on $V$ satisfies $\lambda(\pi(h)v)=\lambda(v)$ for all $h\in H$ and $v$, then $\lambda(\lvm_H(v))=\lambda(v)$;
\item\label{p8:lv:M3} $\lvm_H(v)$ lies in the span of $\{\pi(g)v:g\in G\}$;
\item\label{p8:lv:M4} if $B$ is a $G$-invariant sesquilinear form on $V$ (conjugate-linear in the first variable), then $B(\lvm_H a,b)=B(a,\lvm_H b)$.
\end{enumerate}
\ref{p8:lv:M2} and \ref{p8:lv:M3} are clear from the definition. For \ref{p8:lv:M4} take $H'$ open and normal in $H$ fixing $a$ and $b$ (the intersection of
the finitely many conjugates of an open subgroup fixing both); then $h\mapsto h^{-1}$ permutes $H/H'$, and $B(\pi(h)a,b)=B(a,\pi(h)^{-1}b)$. We write
$\lvm=\lvm_{\lvI}$; it is the average of \cref{p8:sd7:sec}. For dominant $t$ and $v\in V^{\lvI}$ put $U_tv=\lvm(\pi(t)v)$; by \cref{p8:sd7:lem:mean}(c),
$U_tU_s=U_{ts}=U_sU_t$ on $V^{\lvI}$ for dominant $t,s$. For $f\in V$, $\lvsp(Gf)$ is the span of $\{\pi(g)f:g\in G\}$; it is $G$-stable.

\emph{Characters.} For characters $\theta_1,\dots,\theta_n\colon F^\times\to\C^\times$ and diagonal $t$ put $\theta^\lvnat(t)=\prod_i\theta_i(t_i)\,|t_i|^{n-i}$, as in
s0 (\S\ref{p8:subsec:theorems}); $\theta^\lvnat$ is a character of the diagonal torus. $\theta_i$ is \emph{unramified} if it is trivial on $\cO^\times$.
\begin{definition}[Exponents; Iwahori eigenvectors]\label{p8:lv:def:exp}
\textup{(a)} A linear form $l$ on a smooth $V$ is an \emph{exponent for $\theta$} if $l(\pi(t)\lvm(z))=\theta^\lvnat(t)\,l(z)$ for all $z\in V$ and all dominant $t$.\\
\textup{(b)} $f\in V$ is an \emph{Iwahori eigenvector for $\theta$} if $f\ne0$, $f\in V^{\lvI}$ and $U_tf=\theta^\lvnat(t)f$ for all dominant $t$.
\end{definition}
(b) is the hypothesis of \cref{p8:thm:levels}(b) and the conclusion~(3) of \cref{p8:prop:sorted}; (a) is the form $l$ of \cref{p8:prop:sorted}(1).

\subsection{Exponents}\label{p8:lv:sec:exp}

\begin{lemma}[\NumberTag{ALG}\enspace Basic properties]\label{p8:lv:lem:basic}
Let $l$ be an exponent for $\theta$ on a smooth $V$. Then for all $z\in V$:
\textup{(a)} $l(\lvm(z))=l(z)$; \textup{(b)} $l(\pi(k)z)=l(z)$ for $k\in\lvI$; \textup{(c)} $l(\pi(d)z)=\theta^\lvnat(d)\,l(z)$ for $d\in T(\cO)$;
\textup{(d)} if all $\theta_i$ are unramified, $l(\pi(k)z)=l(z)$ for $k\in\lvIw$.
\end{lemma}
\begin{proof}
(a) is the definition at $t=1$. (b) By \ref{p8:lv:M1}, $l(\pi(k)z)=l(\lvm(\pi(k)z))=l(\lvm(z))=l(z)$. (c) $d$ is dominant, so $\theta^\lvnat(d)l(z)=l(\pi(d)\lvm(z))$, and
$\pi(d)\lvm(z)=\lvm(\pi(d)z)$ by \cref{p8:sd7:lem:mean}(b); apply (a). (d) For $k\in\lvIw$, $\bar k$ is upper triangular and invertible, so the $k_{aa}$ are
units; $d=\mathrm{diag}(k_{11},\dots,k_{nn})^{-1}\in T(\cO)$ and $dk\in\lvI$ (its diagonal entries are $1$, its entries below the diagonal lie in $\mathfrak p$). As
$|d_a|=1$ and $\theta_a(d_a)=1$, $\theta^\lvnat(d)=1$, and by (c), (b): $l(\pi(k)z)=l(\pi(d)\pi(k)z)=l(\pi(dk)z)=l(z)$.
\end{proof}

\begin{lemma}[\NumberTag{AN}\,\CombinatoricsTag{COMB}\enspace Monomial translates]\label{p8:lv:lem:mono}
Let $l$ be an exponent for $\theta$, $c$ a level function, and $y\in V$ fixed by every $g\in P_c$ whose diagonal entries lie in $1+\mathfrak p$. Let $\sigma$ be a
permutation and $t$ diagonal such that for all $a,b$ with $\sigma(b)<\sigma(a)$:
\[
\ord t_{\sigma(b)}\ge\ord t_{\sigma(a)},\qquad\text{or}\qquad c(a)\le c(b)\ \text{ and }\ \ord t_{\sigma(b)}\ge\ord t_{\sigma(a)}-1 .\tag{$\ast$}
\]
Then $l(\pi(tQ_\sigma)y)=\theta^\lvnat(t)\,l(\pi(Q_\sigma)y)$.
\end{lemma}
\begin{proof}
\emph{Step 1.} Let $d$ be dominant and $s$ diagonal satisfying $(\ast)$ (with $s$ in place of $t$), and $x=\pi(sQ_\sigma)y$. We show
$l(\pi(d)x)=\theta^\lvnat(d)\,l(x)$. By definition $\theta^\lvnat(d)l(x)=l(\pi(d)\lvm(x))$, and $\lvm(x)$ is an average of the $\pi(g)x$, $g\in\lvI$; so it suffices that
$l(\pi(d)\pi(g)x)=l(\pi(d)x)$ for $g\in\lvI$. By \cref{p8:sd7:lem:fact}(a), $g=u\,\lambda'$ with $u\in N(\cO)$ and $\lambda'\in\lvI$ lower triangular, and $dud^{-1}\in N(\cO)\subseteq\lvI$
by \cref{p8:sd7:lem:fact}(b). Put $m=sQ_\sigma=Q_\sigma\mathrm{diag}(s\circ\sigma)$; the entries of $h=m^{-1}\lambda'm$ are $h_{ab}=s_{\sigma(a)}^{-1}\,\lambda'_{\sigma(a)\sigma(b)}\,s_{\sigma(b)}$. If
$\sigma(a)<\sigma(b)$ then $h_{ab}=0$; $h_{aa}=\lambda'_{\sigma(a)\sigma(a)}\in1+\mathfrak p$; if $\sigma(a)>\sigma(b)$ then $\lambda'_{\sigma(a)\sigma(b)}\in\mathfrak p$, so $\ord h_{ab}\ge1+\ord s_{\sigma(b)}-\ord s_{\sigma(a)}$,
which is $\ge1$ under the first alternative of $(\ast)$ and $\ge0$ under the second, where moreover $c(a)\le c(b)$. So $h$ is integral, $\det h=\det \lambda'$ is a
unit, and $h_{ab}\in\mathfrak p$ whenever $c(b)<c(a)$ (such $(a,b)$ has $\sigma(a)\ne\sigma(b)$, and if $\sigma(a)>\sigma(b)$ the second alternative is excluded). Hence
$h\in P_c$ with diagonal in $1+\mathfrak p$, $h$ fixes $y$, and $\pi(\lambda')x=\pi(m)\pi(h)y=x$. By \cref{p8:lv:lem:basic}(b),
$l(\pi(d)\pi(g)x)=l(\pi(dud^{-1})\pi(d)\pi(\lambda')x)=l(\pi(d)x)$.

\emph{Step 2.} Let $t_0=\mathrm{diag}(1,\varpi^{-1},\dots,\varpi^{-(n-1)})$, and choose $k\ge0$ with $k\ge\ord t_{a+1}-\ord t_a$ for all $a<n$; then $t_0^k$ and $t_0^kt$ are
dominant. Step~1 with $(d,s)=(t_0^k,t)$, and with $(d,s)=(t_0^kt,1)$ (for $s=1$ the first alternative of $(\ast)$ holds), give
\[
\theta^\lvnat(t_0^k)\,l(\pi(tQ_\sigma)y)=l(\pi(t_0^ktQ_\sigma)y)=\theta^\lvnat(t_0^kt)\,l(\pi(Q_\sigma)y)=\theta^\lvnat(t_0^k)\theta^\lvnat(t)\,l(\pi(Q_\sigma)y),
\]
and $\theta^\lvnat(t_0^k)\ne0$.
\end{proof}

\subsection{Exponents from eigenvectors}\label{p8:lv:sec:eig}

\begin{lemma}[\NumberTag{LIN}\enspace A common eigenvector]\label{p8:lv:lem:linalg}
Let $S$ be a finite-dimensional complex vector space, $(A_\iota)_{\iota\in J}$ a family of pairwise commuting endomorphisms of $S$, and $\lambda\ne0$ a linear form on $S$
with $\lambda\circ A_\iota=c_\iota\lambda$ \textup{(}$c_\iota\in\C$\textup{)} for all $\iota$. Then there is $0\ne v\in S$ with $A_\iota v=c_\iota v$ for all $\iota$.
\end{lemma}
\begin{proof}
Choose $\iota_1,\dots,\iota_r$ such that $A_{\iota_1},\dots,A_{\iota_r}$ span the linear span of the $A_\iota$ in $\End S$. If $A_\iota=\sum_h\alpha_hA_{\iota_h}$, then
$c_\iota\lambda=\sum_h\alpha_hc_{\iota_h}\lambda$, so $c_\iota=\sum_h\alpha_hc_{\iota_h}$ ($\lambda\ne0$); hence it suffices to treat $A_h=A_{\iota_h}$, $c_h=c_{\iota_h}$, $h\le r$. Put
$S_0=S$ and, for $h=1,\dots,r$, $S_h=\ker(A_h-c_h)^{d}\cap S_{h-1}$, $d=\dim S$. Each $S_h$ is stable under all $A_{h'}$ (they commute), and we show by
induction that $\lambda|_{S_h}\ne0$. On $S_{h-1}$, the Fitting decomposition of $A_h-c_h$ gives $S_{h-1}=S_h\oplus R_h$ with
$R_h=(A_h-c_h)^dS_{h-1}$; and $\lambda((A_h-c_h)^dv)=(c_h-c_h)^d\lambda(v)=0$, so $\lambda$ vanishes on $R_h$, and $\lambda|_{S_h}\ne0$ because
$\lambda|_{S_{h-1}}\ne0$. Thus $S_r\ne0$, and on $S_r$ the commuting operators $A_h-c_h$ are nilpotent. Inductively, $W_h=S_r\cap\bigcap_{h'\le h}\ker(A_{h'}-c_{h'})$
is nonzero: $W_0=S_r$, and $W_h$ is the kernel of the nilpotent operator $A_h-c_h$ on the nonzero space $W_{h-1}$, which it preserves. Any $0\ne v\in W_r$
works.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\enspace Exponents from Iwahori eigenvectors]\label{p8:lv:prop:expo}
Let $(\pi,V)$ be smooth, with a positive definite $G$-invariant Hermitian form $B$ \textup{(}conjugate-linear in the first variable\textup{)}. Let $f\in V$ be such
that $C=V^{\lvI}\cap\lvsp(Gf)$ is finite-dimensional, and let $y\in C$ be an Iwahori eigenvector for $\theta$. Then there is $0\ne w\in C$ such that
$l_w=B(w,\cdot)$ is an exponent for $\theta$.
\end{proposition}
\begin{proof}
Let $W=V^{\lvI}$, and for $u\in C$ let $\beta_u$ be the linear form $z\mapsto B(u,z)$ on $W$. The set $S=\{\beta_u:u\in C\}$ is a complex subspace of the dual of $W$
($\beta_{\alpha u+u'}=\bar\alpha\beta_u+\beta_{u'}$), of finite dimension. For dominant $t$ and $u\in C$, put $u_t=\lvm(\pi(t^{-1})u)$; it lies in $C$
(\ref{p8:lv:M1}, \ref{p8:lv:M3}), and for $z\in W$, by \ref{p8:lv:M4}, $u\in W$ and invariance,
\[
\beta_u(U_tz)=B(u,\lvm(\pi(t)z))=B(u,\pi(t)z)=B(\pi(t^{-1})u,z)=B(\pi(t^{-1})u,\lvm z)=B(u_t,z)=\beta_{u_t}(z).
\]
So $A_t\colon\beta\mapsto\beta\circ U_t$ maps $S$ into $S$, and the $A_t$ commute ($U_tU_s=U_sU_t$). Let $\lambda(\beta)=\beta(y)$ on $S$; then
$\lambda(A_t\beta)=\beta(U_ty)=\theta^\lvnat(t)\lambda(\beta)$, and $\lambda\ne0$ since $\lambda(\beta_y)=B(y,y)>0$. By \cref{p8:lv:lem:linalg} there is $w\in C$ with $\beta_w\ne0$ and
$\beta_w\circ U_t=\theta^\lvnat(t)\beta_w$ for all dominant $t$; so $w\ne0$. For $z\in V$ and dominant $t$, using $w\in W$, \ref{p8:lv:M4} and \ref{p8:lv:M1},
\[
l_w(\pi(t)\lvm z)=B(\lvm w,\pi(t)\lvm z)=B(w,U_t\lvm z)=\theta^\lvnat(t)B(w,\lvm z)=\theta^\lvnat(t)B(\lvm w,z)=\theta^\lvnat(t)\,l_w(z).\qedhere
\]
\end{proof}

\subsection{Sorted unramified exponents see spherical vectors}\label{p8:lv:sec:sph}
For $1\le m\le n$ consider the subgroups of $\lvK$
\begin{gather*}
P_{<m}=\{g\in\lvK:\ g_{ab}\in\mathfrak p\text{ if }b<a\text{ and }b<m\},\\
Q_m=\{g\in P_{<m}:\ g_{am}\in\mathfrak p\ (a\ne m)\},\qquad P'_m=\{g\in P_{<m}:\ g_{ma}\in\mathfrak p\ (a\ne m)\}.
\end{gather*}
$P_{<m}=P_c$ for $c(a)=\min(a,m)$ (the condition $\min(b,m)<\min(a,m)$ says $b<a$ and $b<m$). $Q_m$ and $P'_m$ are the elements of $P_{<m}$ whose reduction
stabilises the line $k\bar e_m$, resp.\ (acting on row vectors from the right) the line $k\bar e_m^{\mathsf T}$; so they are subgroups. $P'_m=P_{c'}$ for
$c'(a)=\min(a,m)$ ($a\ne m$), $c'(m)=n+1$. Further $P_{<1}=\lvK$, $Q_m\subseteq P_{<m+1}$ ($m<n$), and $P_{<n}=\lvIw$. For $i\ge m$, $s_{mi}\in P_{<m}$: it moves only indices
$\ge m$, so it has no nonzero entry below the diagonal in a column $b<m$.

\begin{lemma}[\NumberTag{LIN}\enspace Orbit sums]\label{p8:lv:lem:orbit}
Let $\lambda$ be a linear form on $V$ with $\lambda(\pi(h)v)=\lambda(v)$ for $h\in\lvIw$, and $x\in V$ fixed by $Q_m$. For $m\le i\le n$ put
$a_i=(q-1)q^{i-1}\lambda(\pi(s_{mi})x)$. There are $y\in V^{P_{<m}}$ and $z\in V^{P'_m}$ with
\[
\lambda(y)=\sum_{i\ge m}a_i,\qquad \lambda(\pi(s_{mi})z)=a_i+(1-q^{-1})\sum_{j>i}a_j\quad(m\le i\le n).
\]
\end{lemma}
\begin{proof}
\emph{Columns.} For $p\in P_{<m}$ let $\gamma(p)=\bar p\bar e_m\in k^n$, the reduction of column $m$. If $\gamma(p)=\gamma(p')$, then $h=p'^{-1}p\in P_{<m}$ has $\bar h\bar e_m=\bar e_m$,
so $h\in Q_m$ and $\pi(p)x=\pi(p')\pi(h)x=\pi(p')x$. Let $\Gamma=\gamma(P_{<m})$. We claim $\Gamma=\{c\in k^n:\ c_a\ne0\text{ for some }a\ge m\}$. If $c_a=0$ for all $a\ge m$ and
$c=\gamma(p)$, then the first $m$ columns of $\bar p$ lie in the span of $\bar e_1,\dots,\bar e_{m-1}$ (column $b<m$ of $\bar p$ vanishes below row $b$), so $\bar p$ is
singular, which is absurd. Conversely let $j=\max\{a:c_a\ne0\}\ge m$, let $\tilde c\in\cO^n$ lift $c$ with $\tilde c_a=0$ for $a>j$, and let $u$ be the identity matrix
with column $j$ replaced by $\tilde c$. Then $u\in\lvIw\subseteq P_{<m}$ ($\bar u$ is upper triangular with non-zero diagonal entries), $us_{mj}\in P_{<m}$, and
$\gamma(us_{mj})=\bar u\bar e_j=c$. For $c\in k^n$ put $X(c)=\pi(p)x$ if $c=\gamma(p)\in\Gamma$ and $X(c)=0$ if $c\notin\Gamma$. As $\gamma(hp)=\bar h\gamma(p)$ and $\bar h$
is invertible, $\Gamma$ is stable under $c\mapsto\bar hc$ for $h\in P_{<m}$, and
\[
\pi(h)X(c)=X(\bar hc)\qquad(h\in P_{<m},\ c\in k^n).
\]
For $c\in\Gamma$ with $j(c)=\max\{a:c_a\ne0\}$, the construction above and the $\lvIw$-invariance of $\lambda$ give $\lambda(X(c))=\lambda(\pi(us_{mj(c)})x)=\lambda(\pi(s_{mj(c)})x)$.

\emph{Sums.} For $S\subseteq\{1,\dots,n\}$ put $Y(S)=\sum_cX(c)$ over the $c\in k^n$ with $c_s\ne0$ for all $s\in S$. If $h\in P_{<m}$ and $c\mapsto\bar hc$ maps
$\{c:c_s\ne0\ (s\in S)\}$ onto $\{c:c_s\ne0\ (s\in S')\}$, then $\pi(h)Y(S)=Y(S')$. Put $y=Y(\emptyset)$ and $z=Y(\{m\})$.
\begin{itemize}
\item $y\in V^{P_{<m}}$: $c\mapsto\bar hc$ is a bijection of $k^n$.
\item $z\in V^{P'_m}$: for $h\in P'_m$, row $m$ of $\bar h$ is $\bar h_{mm}\bar e_m^{\mathsf T}$ with $\bar h_{mm}\ne0$ ($\bar h$ is invertible), so $(\bar hc)_m=\bar h_{mm}c_m$ and
$c\mapsto\bar hc$ preserves $\{c_m\ne0\}$.
\item $\pi(s_{mi})z=Y(\{i\})$ for $i\ge m$: $(\bar s_{mi}c)_i=c_m$.
\end{itemize}
\emph{Counting.} Every $c$ with $c_i\ne0$ for some $i\ge m$ lies in $\Gamma$. The number of $c\in k^n$ with $j(c)=j$ is $(q-1)q^{j-1}$; so
$\lambda(y)=\sum_{j\ge m}(q-1)q^{j-1}\lambda(\pi(s_{mj})x)=\sum_{j\ge m}a_j$. For $i\ge m$, the $c$ with $c_i\ne0$ have $j(c)\ge i$; there are $(q-1)q^{i-1}$ of them with
$j(c)=i$, and $(q-1)^2q^{j-2}$ with $j(c)=j>i$ (coordinates $c_i,c_j$ non-zero, those after $j$ zero, the other $j-2$ free). Since $(1-q^{-1})a_j=(q-1)^2q^{j-2}\lambda(\pi(s_{mj})x)$,
$\lambda(\pi(s_{mi})z)=\lambda(Y(\{i\}))=a_i+(1-q^{-1})\sum_{j>i}a_j$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace A shift]\label{p8:lv:lem:shift}
Let $1\le m\le n$ and $b_m=\mathrm{diag}(1,\dots,\varpi^{-1},\dots,1)$ with $\varpi^{-1}$ at $m$.
\textup{(a)} $b_m^{-1}Q_mb_m\subseteq P'_m$.
\textup{(b)} If $l$ is an exponent for $\theta$ and $z\in V^{P'_m}$, then $l(\pi(s_{mi}b_m)z)=\theta_i(\varpi)^{-1}q^{n-i}\,l(\pi(s_{mi})z)$ for $1\le i\le n$.
\end{lemma}
\begin{proof}
(a) For $p\in Q_m$, $b_m^{-1}pb_m$ is $p$ with row $m$ multiplied by $\varpi$ and column $m$ by $\varpi^{-1}$ (the entry $(m,m)$ unchanged). The entries $p_{am}$, $a\ne m$, lie
in $\mathfrak p$, so the new column $m$ is integral; the new row $m$ off the diagonal lies in $\mathfrak p$; the other entries are those of $p$, and the determinant is
$\det p$. The conditions of $P_{<m}$ at $(a,b)$ with $b<m$, $b<a$ hold: for $a=m$ by the new row $m$, otherwise as for $p$.\\
(b) $s_{mi}b_m=t\,s_{mi}$ with $t$ diagonal, $t_i=\varpi^{-1}$ and $t_a=1$ otherwise (as $Q_\sigma\mathrm{diag}(s)=\mathrm{diag}(s\circ\sigma^{-1})Q_\sigma$). Apply \cref{p8:lv:lem:mono} with
$y=z$, $c=c'$ (so $P_{c'}=P'_m$ fixes $z$), $\sigma=(m\,i)$: the first alternative of $(\ast)$ fails only if $\ord t_{\sigma(b)}=-1<0=\ord t_{\sigma(a)}$, i.e.\ $\sigma(b)=i$, $b=m$; then
$c'(a)\le n+1=c'(b)$ and $-1\ge0-1$. Finally $\theta^\lvnat(t)=\theta_i(\varpi^{-1})|\varpi^{-1}|^{n-i}=\theta_i(\varpi)^{-1}q^{n-i}$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Descent along one column]\label{p8:lv:lem:descent}
Let the $\theta_i$ be unramified with $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$, $l$ an exponent for $\theta$, and $1\le m\le n$. If $l(\lvm_{P_{<m}}v)=0$ for all $v\in V$,
then $l(x)=0$ for all $x\in V^{Q_m}$.
\end{lemma}
\begin{proof}
For $1\le J\le n+1$ let $\mathcal C(J)$ be the claim: \emph{if $x\in V^{Q_m}$ and $l(\pi(s_{mi})x)=0$ for all $i\ge J$, then $l(x)=0$}. The lemma is $\mathcal C(n+1)$.
$\mathcal C(1)$ holds: take $i=m$. Assume $\mathcal C(J)$, $J\le n$, and let $x\in V^{Q_m}$ with $l(\pi(s_{mi})x)=0$ for $i\ge J+1$; suppose $l(x)\ne0$. Then $m\le J$ (otherwise
$i=m\ge J+1$ gives $l(x)=0$). By \cref{p8:lv:lem:basic}(d), $l$ is $\lvIw$-invariant; let $a_i$, $y$, $z$ be as in \cref{p8:lv:lem:orbit} for $\lambda=l$. As $y\in V^{P_{<m}}$,
$\sum_{i\ge m}a_i=l(y)=l(\lvm_{P_{<m}}y)=0$. Note $a_i=0$ for $i\ge J+1$. Put
\[
x'=\theta_J(\varpi)\,\pi(b_m)z-(q-1)q^{n-1}x .
\]
$x'$ is fixed by $Q_m$: for $p\in Q_m$, $\pi(p)\pi(b_m)z=\pi(b_m)\pi(b_m^{-1}pb_m)z=\pi(b_m)z$ by \cref{p8:lv:lem:shift}(a). For $i\ge J$, the sum $\sum_{j>i}a_j$ vanishes, so
$l(\pi(s_{mi})z)=a_i$, and by \cref{p8:lv:lem:shift}(b)
\[
l(\pi(s_{mi})x')=\theta_J(\varpi)\theta_i(\varpi)^{-1}q^{n-i}a_i-(q-1)q^{n-1}l(\pi(s_{mi})x),
\]
which is $0$ for $i\ge J+1$ (both terms vanish) and for $i=J$ (as $q^{n-J}a_J=(q-1)q^{n-1}l(\pi(s_{mJ})x)$). By $\mathcal C(J)$, $l(x')=0$. Now
$l(\pi(b_m)z)=\theta_m(\varpi)^{-1}q^{n-m}l(z)$ (\cref{p8:lv:lem:shift}(b), $i=m$), and $l(z)=a_m+(1-q^{-1})\sum_{j>m}a_j=a_m-(1-q^{-1})a_m=q^{-1}a_m=(q-1)q^{m-2}l(x)$. So
\[
0=l(x')=\bigl(\theta_J(\varpi)\theta_m(\varpi)^{-1}q^{n-2}-q^{n-1}\bigr)(q-1)\,l(x),
\]
and $\theta_J(\varpi)=q\,\theta_m(\varpi)$. But $m\le J$, so $|\theta_J(\varpi)|\le|\theta_m(\varpi)|$, i.e.\ $q|\theta_m(\varpi)|\le|\theta_m(\varpi)|$ with $\theta_m(\varpi)\ne0$: a contradiction, as
$q>1$. Hence $l(x)=0$, which is $\mathcal C(J+1)$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace Sorted unramified exponents and spherical vectors]\label{p8:lv:prop:sph}
Let the $\theta_i$ be unramified with $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$, and let $l$ be an exponent for $\theta$ with $l(v)=0$ for all $v\in V^{\lvK}$. Then $l=0$.
\end{proposition}
\begin{proof}
We show $l(\lvm_{P_{<m}}v)=0$ for all $v$, by induction on $m=1,\dots,n$. For $m=1$, $P_{<1}=\lvK$ and $\lvm_{\lvK}v\in V^{\lvK}$. If it holds for $m<n$, then for $v\in V$ the vector
$x=\lvm_{P_{<m+1}}v$ is fixed by $Q_m\subseteq P_{<m+1}$, so $l(x)=0$ by \cref{p8:lv:lem:descent}. At $m=n$, \cref{p8:lv:lem:descent} gives $l(x)=0$ for every $x\in V^{Q_n}$; for
$v\in V$, $\lvm_{\lvIw}v$ is fixed by $Q_n\subseteq\lvIw$, and $l(v)=l(\lvm_{\lvIw}v)=0$ by \cref{p8:lv:lem:basic}(d) and \ref{p8:lv:M2}.
\end{proof}

\subsection{Satake's formula on exponents}\label{p8:lv:sec:satake}
Let $x\in V^{\lvK}$. For a lattice $L=g\cO^n$ ($g\in G$) put $x_L=\pi(g)x$; this depends only on $L$, as $g\cO^n=g'\cO^n$ iff $g^{-1}g'\in\lvK$, and $\pi(h)x_L=x_{hL}$.
For $0\le r\le n$ and $j\ge0$ let
\[
\lvL_{r,j}=\{L:\ \varpi\cO^n\subseteq L\subseteq\cO^n,\ \dim_k(\cO^n/L)=j,\ e_1,\dots,e_r\in L\},\qquad T_{r,j}x=\sum_{L\in\lvL_{r,j}}x_L ,
\]
and extend $L\mapsto x_L$ linearly to finite formal $\Z$-combinations of lattices, on which $G$ acts. Let $d_j=\mathrm{diag}(\varpi1_j,1_{n-j})$ and
$T_jx=\sum_{g\in\lvK d_j\lvK/\lvK}\pi(g)x$, the operator of the double coset $\lvK d_j\lvK$ (Part~III, \xlab{p3:def:heckeM}, read at a split place through \eqref{p8:eq:split}).

\begin{lemma}[\NumberTag{AUT}\enspace Partial Hecke sums]\label{p8:lv:lem:partial}
\textup{(a)} $T_{0,j}x=T_jx$; $T_{r,0}x=x$; $T_{n,j}x=0$ for $j\ge1$.\\
\textup{(b)} For $1\le s\le n$, $T_{s,j}x$ is fixed by $P^{(s)}=\{h\in\lvK:h_{ab}\in\mathfrak p\text{ if }a>b\text{ and }a>s\}$.\\
\textup{(c)} \emph{(Hyperplanes.)} Let $1\le s\le n$, $b_s'=\mathrm{diag}(1,\dots,\varpi,\dots,1)$ with $\varpi$ at $s$, $R_s=\{u\in k^n:u_s=1,\ u_a=0\ (a<s)\}$ \textup{(}$q^{n-s}$ elements\textup{)},
and for $u\in R_s$ let $n_u\in\lvI$ be the identity matrix with row $s$ replaced by $(0,\dots,0,1,\tilde u_{s+1},\dots,\tilde u_n)$, $\tilde u_a\in\cO$ lifts of $u_a$. Then
\[
\sum_{u\in R_s}\pi(n_u^{-1}b'_s)\,T_{s,j}x=q^j\bigl(T_{s-1,j+1}x-T_{s,j+1}x\bigr)\qquad(j\ge0).
\]
\end{lemma}
\begin{proof}
(a) By Part~III, \xlab{p3:gf:loc:index}(a), $g=k\,\mathrm{diag}(\varpi^{\mu_i})k'$ with $k,k'\in\lvK$; $\varpi\cO^n\subseteq g\cO^n\subseteq\cO^n$ means $\mu_i\in\{0,1\}$, and then
$\dim_k(\cO^n/g\cO^n)=\sum\mu_i=\ord\det g$ (\xlab{p3:gf:loc:index}(d)); so $g\cO^n\in\lvL_{0,j}$ iff $g\in\lvK d_j\lvK$ (permute the diagonal by an element of $\lvK$), and
$g\mapsto g\cO^n$ identifies $\lvK d_j\lvK/\lvK$ with $\lvL_{0,j}$. (This is Part~VII, \xlab{lem:p7r-chain}, Step~1.) $\lvL_{r,0}=\{\cO^n\}$, and a lattice in $\lvL_{n,j}$ contains
$\cO^n$, so $\lvL_{n,j}=\emptyset$ for $j\ge1$.\\
(b) For $h\in P^{(s)}$ and $L\in\lvL_{s,j}$: $hL$ lies between $\varpi\cO^n$ and $\cO^n$ with the same colength, and for $b\le s$, $he_b=\sum_{a\le s}h_{ab}e_a+\sum_{a>s}h_{ab}e_a$
where for $a>s$ we have $a>b$, hence $h_{ab}\in\mathfrak p$ and $h_{ab}e_a\in\varpi\cO^n\subseteq L$; so $he_b\in L$; thus $hL\in\lvL_{s,j}$, and $h$ permutes $\lvL_{s,j}$.\\
(c) We prove the identity of formal combinations $\sum_un_u^{-1}b'_s\lvL_{s,j}=q^j(\lvL_{s-1,j+1}-\lvL_{s,j+1})$, writing $\lvL$ for $\sum_{L\in\lvL}L$; applying $L\mapsto x_L$ gives (c).
Let $H=b'_s\cO^n=\{v\in\cO^n:v_s\in\mathfrak p\}$.
(i) $L\mapsto b'_sL$ is a bijection from $\lvL_{s,j}$ onto $\{M\in\lvL_{s-1,j+1}:M\subseteq H\}$. For $L\in\lvL_{s,j}$: $b'_sL\subseteq H$; $b'_se_a=e_a\in b'_sL$ for $a<s$;
$L\supseteq\varpi\cO^n+\cO e_s=b_s'^{-1}\varpi\cO^n$, so $b'_sL\supseteq\varpi\cO^n$; and the colength grows by $\ord\det b'_s=1$ (\xlab{p3:gf:loc:index}(d)). Conversely, for such $M$,
$b_s'^{-1}M\subseteq b_s'^{-1}H=\cO^n$, it contains $e_a$ ($a<s$) and $b_s'^{-1}\varpi e_s=e_s$, and it contains $\varpi\cO^n$ as $b'_s\varpi\cO^n\subseteq\varpi\cO^n\subseteq M$; its colength is $j$.
(ii) $n_u^{-1}\in\lvI$ permutes $\lvL_{s-1,j+1}$ (for $s\ge2$ by (b), as $\lvI\subseteq P^{(s-1)}$; for $s=1$ because $\lvK$ permutes $\lvL_{0,j+1}$), and
$n_u^{-1}H=\{v\in\cO^n:(n_uv)_s\in\mathfrak p\}=\{v:\tilde u\cdot v\in\mathfrak p\}$, $\tilde u$ the row $s$ of $n_u$. For $M\supseteq\varpi\cO^n$, $M\subseteq n_u^{-1}H$ iff the linear form $u$
vanishes on $\bar M=M/\varpi\cO^n\subseteq k^n$. Hence the left side is $\sum_{M\in\lvL_{s-1,j+1}}N(M)\,M$ with $N(M)=\#\{u\in R_s:u|_{\bar M}=0\}$.
(iii) The linear forms on $k^n$ vanishing on $\bar M$ form a space $A_M$ of dimension $j+1$; as $\bar e_a\in\bar M$ for $a<s$, every $u\in A_M$ has $u_a=0$ for $a<s$, so
$N(M)=\#\{u\in A_M:u_s=1\}$. If $e_s\in M$, $u_s=u(\bar e_s)=0$ on $A_M$ and $N(M)=0$. Otherwise $\bar e_s\notin\bar M$, the form $u\mapsto u_s$ on $A_M$ is non-zero, and its
fibre over $1$ has $q^j$ elements. So $N(M)=q^j$ if $M\in\lvL_{s-1,j+1}\setminus\lvL_{s,j+1}$ and $0$ otherwise.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace Satake's formula on exponents]\label{p8:lv:prop:satake}
Let $l$ be an exponent for $\theta$ \textup{(}the $\theta_i$ arbitrary\textup{)} and $x\in V^{\lvK}$. Then for $0\le r\le n$ and $j\ge0$
\[
l(T_{r,j}x)=q^{-j(j-1)/2}\,e_j\bigl(\theta_{r+1}(\varpi),\dots,\theta_n(\varpi)\bigr)\,l(x),
\]
$e_j$ the elementary symmetric polynomial \textup{(}$e_0=1$, and $e_j=0$ for $j$ greater than the number of variables\textup{)}. In particular
$l(T_jx)=q^{-j(j-1)/2}e_j(\theta_1(\varpi),\dots,\theta_n(\varpi))\,l(x)$.
\end{proposition}
\begin{proof}
\emph{The recursion.} Let $1\le s\le n$, $j\ge0$. By \cref{p8:lv:lem:partial}(b), $T_{s,j}x$ is fixed by $P^{(s)}=P_c$ for $c(a)=\max(a-s,0)$ (indeed $c(b)<c(a)$ iff $a>s$ and $b<a$).
\Cref{p8:lv:lem:mono} with $\sigma=1$, $t=b'_s$: the first alternative of $(\ast)$ fails only for $a=s>b$, where $c(s)=0=c(b)$ and $0\ge1-1$. So
$l(\pi(b'_s)T_{s,j}x)=\theta^\lvnat(b'_s)\,l(T_{s,j}x)=\theta_s(\varpi)q^{-(n-s)}\,l(T_{s,j}x)$. Since $n_u^{-1}\in\lvI$, $l(\pi(n_u^{-1}b'_s)T_{s,j}x)=l(\pi(b'_s)T_{s,j}x)$
(\cref{p8:lv:lem:basic}(b)); so the left side of \cref{p8:lv:lem:partial}(c), which has $\#R_s=q^{n-s}$ terms, has $l$-value $\theta_s(\varpi)\,l(T_{s,j}x)$, and applying $l$ to \cref{p8:lv:lem:partial}(c) and dividing by $q^j$:
\[
l(T_{s-1,j+1}x)=l(T_{s,j+1}x)+\theta_s(\varpi)\,q^{-j}\,l(T_{s,j}x).
\]
\emph{Induction} on $r$ downwards from $r=n$, where the claim is \cref{p8:lv:lem:partial}(a). Let the claim hold for $r=s$. For $r=s-1$ and $j=0$ it is
\cref{p8:lv:lem:partial}(a). For $j+1$, with $y_a=\theta_a(\varpi)$, the recursion and $\binom{j+1}2=\binom j2+j$ give
\[
l(T_{s-1,j+1}x)=q^{-\binom{j+1}2}\bigl(e_{j+1}(y_{s+1},\dots,y_n)+y_s\,e_j(y_{s+1},\dots,y_n)\bigr)l(x)=q^{-\binom{j+1}2}e_{j+1}(y_s,\dots,y_n)\,l(x).
\]
The last claim is $r=0$ with \cref{p8:lv:lem:partial}(a).
\end{proof}

\subsection{The spherical vector}\label{p8:lv:sec:spherical}
For $h\in G$ and $v\in V^{\lvK}$ let $T_hv=\sum_{g\in\lvK h\lvK/\lvK}\pi(g)v$; so $T_j=T_{d_j}$.
\begin{lemma}[\NumberTag{LIN}\enspace Adjoints and commutativity]\label{p8:lv:lem:hecke}
Let $(\pi,V)$ be smooth. \textup{(a)} $T_h$ maps $V^{\lvK}$ into itself, and $T_hT_{h'}=T_{h'}T_h$ on $V^{\lvK}$. \textup{(b)} If $B$ is a $G$-invariant sesquilinear form,
$B(T_ha,b)=B(a,T_{h^{-1}}b)$ for $a,b\in V^{\lvK}$.
\end{lemma}
\begin{proof}
(a) Left multiplication by $k\in\lvK$ permutes $\lvK h\lvK/\lvK$, so $T_hv\in V^{\lvK}$. With the Haar measure of $G$ for which $\vol(\lvK)=1$ and the action
$\pi(f)v=\int f(g)\pi(g)v\,dg$ of the locally constant compactly supported functions (Part~III, \S\xlab{p3:gf:fl}, conventions), $\pi(\one_{\lvK h\lvK})v=T_hv$ for $v\in V^{\lvK}$
(as $\pi(\one_{g\lvK})v=\vol(\lvK)\pi(g)v$). For such $f,f'$, $\pi(f)\pi(f')v=\int\int f(g)f'(g')\pi(gg')v\,dg'\,dg=\pi(f\ast f')v$ (finite sums; substitute $g'\mapsto g^{-1}g'$).
The bi-$\lvK$-invariant functions commute under $\ast$ (Part~III, \xlab{p3:gf:fl:spherical}(a)). Hence $T_hT_{h'}v=\pi(\one_{\lvK h\lvK}\ast\one_{\lvK h'\lvK})v=T_{h'}T_hv$.\\
(b) For $g=khk'$ ($k,k'\in\lvK$), $B(\pi(g)a,b)=B(\pi(h)a,\pi(k)^{-1}b)=B(\pi(h)a,b)$; so $B(T_ha,b)=N_hB(\pi(h)a,b)$ with $N_h=\#(\lvK h\lvK/\lvK)$. Likewise
$B(a,T_{h^{-1}}b)=N_{h^{-1}}B(a,\pi(h^{-1})b)=N_{h^{-1}}B(\pi(h)a,b)$. Finally $N_h=\mu(\lvK h\lvK)$ for the Haar measure $\mu$ with $\mu(\lvK)=1$, and
$\lvK h^{-1}\lvK=(\lvK h\lvK)^{-1}$; $G$ is unimodular (Part~III, \xlab{p3:gf:fl:gelfand}, applied as in \xlab{p3:gf:fl:spherical}(a)), so inversion preserves $\mu$ and
$N_{h^{-1}}=N_h$.
\end{proof}

\begin{theorem}[\NumberTag{LIN}\,\AnalysisTag{REP}\enspace The spherical base case]\label{p8:lv:thm:sph}
Let $(\pi,V)$ be a smooth representation of $G=\GL_n(F)$ with a positive definite $G$-invariant Hermitian form $B$, and $0\ne f\in V$ an Iwahori eigenvector for
$\theta$ such that $V^{\lvI}\cap\lvsp(Gf)$ is finite-dimensional. Suppose the $\theta_i$ are unramified and $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$. Then there is
$0\ne g\in\lvsp(Gf)\cap V^{\lvK}$ with
\[
T_jg=q^{-j(j-1)/2}\,e_j\bigl(\theta_1(\varpi),\dots,\theta_n(\varpi)\bigr)\,g\qquad(0\le j\le n).
\]
\end{theorem}
\begin{proof}
By \cref{p8:lv:prop:expo} (with $y=f$) there is $0\ne w\in V^{\lvI}\cap\lvsp(Gf)$ such that $l=B(w,\cdot)$ is an exponent for $\theta$. Put $g=\lvm_{\lvK}(w)$; it lies in
$\lvsp(Gf)\cap V^{\lvK}$ (\ref{p8:lv:M1}, \ref{p8:lv:M3}), and for $v\in V^{\lvK}$, by \ref{p8:lv:M4}, $B(g,v)=B(w,\lvm_{\lvK}v)=B(w,v)=l(v)$.

\emph{$g\ne0$.} Otherwise $l$ vanishes on $V^{\lvK}$, so $l=0$ by \cref{p8:lv:prop:sph}, and $B(w,w)=l(w)=0$, against $w\ne0$.

\emph{Eigenvalues.} Fix $j$, put $T=T_{d_j}$, $T^*=T_{d_j^{-1}}$ and $c_j=q^{-j(j-1)/2}e_j(\theta_1(\varpi),\dots,\theta_n(\varpi))$. For $v\in V^{\lvK}$, $Tv\in V^{\lvK}$, so by
\cref{p8:lv:prop:satake} $B(g,Tv)=l(Tv)=c_j\,l(v)=c_j\,B(g,v)$. With \cref{p8:lv:lem:hecke}:
\[
B(Tg,Tg)=B(g,T^*Tg)=B(g,TT^*g)=c_j\,B(g,T^*g)=c_j\,B(Tg,g),\qquad B(g,Tg)=c_j\,B(g,g).
\]
Hence $B(Tg-c_jg,Tg-c_jg)=B(Tg,Tg)-c_jB(Tg,g)-\bar c_jB(g,Tg)+\bar c_jc_jB(g,g)=0$, and $Tg=c_jg$ as $B$ is positive definite.
\end{proof}

\subsection{The unramified case of \texorpdfstring{\cref{p8:thm:levels}(b)}{Theorem levels (b)}}\label{p8:lv:sec:global}
\begin{corollary}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace Unramified Iwahori eigencharacters]\label{p8:lv:cor:unr}
Let $y$ be an eigenform of weight $\lambda$ on
$I_n$ with system $P$ (\cref{p8:or:def:eig}) over $E$ or a field of the class $\mathfrak F$ of \cref{p8:iw:def:step}, $\rho$ attached to $P$, $w$ a split place, $v=w|_{\Ep}$, $F=E_w$ \textup{(}acting
through \eqref{p8:eq:split}\textup{)}, and $B$ a place of $\Qbar$ above $w$. Suppose that $y$ is an Iwahori eigenvector for $\theta$ at $w$ \textup{(}as in \cref{p8:thm:levels}(b)\textup{)}, with
all $\theta_i$ unramified and $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$. Then $\rho$ is of finite type at $B$ \textup{(}as in \cref{p8:thm:levels}(a)\textup{)}, has the jumps
$J_\sigma$ of \cref{p8:thm:main}(ii)(b) at $B$ \textup{(}if $w\mid\ell$\textup{)}, and for every geometric Frobenius $s$ at $B$ the polynomial $\prod_i(X-\iota\theta_i(\varpi))$ kills $s$:
if $w\nmid\ell$ it annihilates $\rho(s)$; if $w\mid\ell$ it kills $(s,m)$ for every local datum $(e,j)$ at $B$ and every Weil pair $(s,m)$. This is
\cref{p8:thm:levels}(b) for unramified $\theta$ and $k=1$ \textup{(}then $\theta_i(z)=\theta_i(\varpi)$ for every $z$ with $\ord z=1$, and the $s$ of \cref{p8:thm:levels}(b) are the
geometric Frobenius elements at $B$\textup{)}.
\end{corollary}
\begin{proof}
\emph{The representation.} Let $y$ have level $K^vK_v$ with $K^v$ open away from $v$. Let $\mathcal V$ be the space of forms of weight $\lambda$ on $I_n$ that are fixed by $K^v$ and by some
open subgroup at $v$; $\GL_n(F)$ acts on $\mathcal V$ by right translation through \eqref{p8:eq:split}, a smooth representation. Part~VII, \xlab{lem:p7r-chain}, Step~0 (with base level
$K^v$ and trivial character) gives a positive definite $\GL_n(F)$-invariant Hermitian form on $\mathcal V$. The $\lvI$-invariants of $\mathcal V$ are the forms of level $K^v\lvI$,
a finite-dimensional space: a form of a given open level $K'$ is determined by its values at representatives of the finite set $\Gamma\backslash G_f/K'$ (Part~III,
\xlab{p3:prop:reduction}(b), \xlab{p3:def:algform}). So \cref{p8:lv:thm:sph} applies to $f=y$ and gives $0\ne g\in\lvsp(\GL_n(F)y)$, fixed by $\GL_n(\cO_w)$, i.e.\ by $K_{0,v}$, with
$T_{w,j}g=c_jg$, $c_j=q_w^{-j(j-1)/2}e_j(\theta(\varpi))$.

\emph{The eigenform.} By \cref{p8:li:lem:transl}, $g$ is an eigenform with system $P$, so $\rho$ is attached to the system of $g$.
At $w$,
\[
P_{g,w}(X)=\sum_{i=0}^n(-1)^iq_w^{i(i-1)/2}c_iX^{n-i}=\sum_{i=0}^n(-1)^ie_i(\theta(\varpi))X^{n-i}=\prod_{i=1}^n\bigl(X-\theta_i(\varpi)\bigr).
\]
\emph{Conclusion.} Apply \cref{p8:m6:thm:all}(ii), to $g$ (weight $\lambda$), $\rho$, $v$, $w$, $B$. By (a), if $w\nmid\ell$ then $\rho(I_B)=1$, and if $w\mid\ell$ then $\rho$ is crystalline at
every local datum, hence potentially crystalline ($(\Bmax\otimes V)^{D_B}\subseteq\Dpcris(V)$); so $\rho$ is of finite type at $B$. (b) gives the jumps. (c) gives that
$\iota P_{g,w}=\prod_i(X-\iota\theta_i(\varpi))$ kills every geometric Frobenius $s$ at $B$, in the stated sense.
\end{proof}

\begin{remark}[Field and eigenform notion]\label{p8:lv:rem:field}
The proof of \cref{p8:lv:cor:unr} uses of $E$ only \cref{p8:m6:thm:all}(ii) over $E$ and the Part~III/VII inputs named in it. The induction of the level induction
applies the corollary over the step fields $E'\supset E$ of its base changes, to eigenforms in the sense of the formal proof (\cref{p8:or:def:eig}).
This is now proved: \cref{p8:m6:thm:all}, is stated for that notion and over those fields.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:lv:rem:corr}
The local spherical-vector theorem is stated here for any smooth representation satisfying the three hypotheses used in the formal proof: a positive definite invariant form, finite-dimensional Iwahori invariants in a cyclic span, and smoothness. The formal proof states it for a representation on forms. \Cref{p8:lv:lem:mono} assumes only the invariance used in that proof. The orbit argument here uses a rank count for the non-column criterion, and the partial Hecke calculation uses lattices.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lbF}{\mathbb F}
\providecommand{\lbFb}{\overline{\mathbb F}}
\providecommand{\lbH}{\mathcal H}
\providecommand{\lbA}{\mathcal A}
\providecommand{\lbst}{\star}
\providecommand{\lbone}{\mathbb 1}
\providecommand{\lbspan}{\operatorname{span}}
\providecommand{\lbInd}{\operatorname{Ind}}
\providecommand{\lbRes}{\operatorname{Res}}

\section{Level places: labels, the Green dictionary and the split base case}\label{p8:lb:sec}

This section proves the dictionary
\cref{p8:lb:thm:dict}: the formal proof's class functions $\tau^R_P$, $\Xi^R_c$,
idempotents, character names and determinant characters agree, without sign
or normalisation change, with Part~III's $\tau_P$, $\Xi_c$, $e_c$ and
Part~VII's names $x(\chi)$, using the same faithful character $\theta=T_w$.
A parahoric type in the sense of Part~VII gives a product label
(\cref{p8:lb:prop:typelabel}); with the dictionary, the hypothesis and
conclusion of \cref{p8:thm:levels}(a) match the theorem in the formal proof with $T=\theta$,
with the degree-zero label convention to be made explicit
(\cref{p8:lb:rem:levelsa}). The facts about label characters used later are
located or proved in \cref{p8:lb:lem:elem,p8:lb:tab:facts}. A product label
whose polynomial splits over $k_w$ gives a sorted Iwahori eigenvector
(\cref{p8:lb:prop:split}) and the level-one label clause
(\cref{p8:lb:cor:one}). The sorted-exponent input is
\cref{p8:iw:thm:sorted}; the $k=0$ case of \cref{p8:thm:levels}(b) used here
is \cref{p8:iw:cor:levelsb}, under (FLD) and (STEP) as identified there.
Relative to the formal proof's construction (\cref{p8:lb:rem:corr}), the dictionary
identifies $\tau_P$ with Green's character, whose properties Part~III cites;
the type-to-label passage has $\psi=1$, since Part~VII's twist lemma
performs the twist earlier.

\phantomsection\label{p8:lb:sec:intro}
\Cref{p8:thm:levels}(a) is stated in the language of Part~III (the labels $c$, Green's characters $\tau_P$, $\Xi_c$, the idempotents $e_c$, the faithful character
$\theta$) and of Part~VII (names $x(\chi)$, parahoric types). the formal proof states and proves its label theorem in its own language: an algebra of functions on similarity
classes of matrices of all sizes, with a product that is parabolic induction, in which it defines a cuspidal function attached to a character, then
$\tau_P$, $\Xi_c$, $e_c$ and names. Before the proof of the level induction can follow the formal proof, the two languages must be matched exactly. This section does that and then
proves what the later blocks need from it.

The match (\cref{p8:lb:thm:dict}) rests on one identity in the formal proof's algebra, $C_\eta=-\mu\lbst\beta_\eta$ (\cref{p8:lb:lem:cusp}), and on the way Green constructs his
characters $J_d(m)$ in the proof of his Theorem~5: there $J_d(m)$ is \emph{defined} on all of $\GL_d$ by the relation ``eigenvalue sum $=\sum_sJ_s(m)\circ1$''
(\cref{p8:lb:lem:rec}). In the ring of class functions these two relations say that the formal proof's cuspidal function and Green's $-J_d(m)$ are the same element.

\subsection{Setting and the formal proof's objects}\label{p8:lb:sec:setting}
$\lbF$ is a finite field with $q$ elements and $\lbFb$ a fixed algebraic closure; $\lbF_{q^d}\subseteq\lbFb$ is the subfield with $q^d$ elements.
$\theta\colon\lbFb^\times\to\C^\times$ is a faithful (injective) character; we put $\theta(0)=0$ and, for $m\in\Z$, $\theta^m(x)=\theta(x)^m$ for $x\ne0$, $\theta^m(0)=0$.
Part~III, \xlab{p3:def:e0}(a), fixes such a $\theta$ for each residue field (on $\varinjlim\lbF_{q^d}^\times$, which we identify with $\lbFb^\times$), and
Part~VII, \S\xlab{subsec:p7g-conv}, calls it $T_w$ for $\lbF=k_w$. For $x\in\lbF_{q^d}^\times$, $j_d(x)\in\Z/(q^d-1)$ is defined by $\theta(x)=e^{2\pi ij_d(x)/(q^d-1)}$, and
$j=j_1$ on $\lbF^\times$ (Part~III, Part~VII).

A \emph{pair} $(V,g)$ is a finite-dimensional $\lbF$-vector space $V$ (dimension $0$ allowed) with an endomorphism $g$. For a $g$-stable subspace $W$ let $g_W$ be
the restriction of $g$ to $W$ and $g^W$ the endomorphism induced on $V/W$. Pairs are isomorphic if an isomorphism of the spaces intertwines the
endomorphisms; the class of $(V,g)$ is its similarity class. An isomorphism of pairs carries stable subspaces bijectively to stable subspaces, compatibly
with restrictions and quotients. For $g\in\GL_m(\lbF)$, or $g\in\GL_\rho(\lbF)$ with $\rho$ a finite index set, a function $F$ on classes is evaluated at the
class of $(\lbF^m,g)$, resp.\ $(\lbF^\rho,g)$; renumbering $\rho$ does not change the class.

\begin{definition}[the formal proof's objects in ordinary language]\label{p8:lb:def:R}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\lbH=\lbH(\lbF)$ is the space of complex functions on classes of pairs, with
$(F\lbst G)(V,g)=\sum_WF(W,g_W)\,G(V/W,g^W)$, the sum over all $g$-stable subspaces $W$ (including $0$ and $V$). $\lbone$ is the constant function $1$,
$\delta$ the function equal to $1$ on the class of dimension $0$ and to $0$ elsewhere, $F_{[m]}$ the product of $F$ with the indicator of dimension $m$, and $F\cdot G$
the pointwise product.
\item For $\eta\colon\lbFb\to\C$, $\beta_\eta(V,g)=\sum_\alpha\eta(\alpha)$, over the roots $\alpha\in\lbFb$ of the characteristic polynomial of $g$ counted with
multiplicity, and $C_\eta=(\beta_\eta\cdot\mu)\lbst\lbone$, where $\mu$ is the inverse of $\lbone$ (\cref{p8:lb:lem:hall}).
\item For $Q=q^d$ and $x\in\lbF_Q^\times$, $e_Q(x)\in\Z_{\ge0}$ is a chosen integer with $\theta(x)=\exp(2\pi i/(Q-1))^{e_Q(x)}$ (one exists: $\theta(x)^{Q-1}=1$),
and $\theta_{Q,x}=\theta^{e_Q(x)}$. So $e_Q(x)\equiv j_d(x)\pmod{Q-1}$.
\item For $P\in\lbF[X]$ monic irreducible of degree $d$, $P\ne X$, with a chosen root $x_P\in\lbFb$: $\tau^R_P=(-1)^d\,(C_\eta)_{[d]}$ with $\eta=\theta_{q^d,x_P}$.
\item For $0\ne c\in\lbF[X]$, $\Xi^R_c$ is the $\lbst$-product of the $\tau^R_P$ over the monic irreducible factors $P$ of $c$, with multiplicity (the empty product is
$\delta$); $\Xi^R_0=0$.
\item For a character $\chi$ of $\lbF^\times$ (extended by $\chi(0)=0$): $D_\chi(V,g)=\chi(\det g)$; and the \emph{name} $x_\theta(\chi)$ is the unique $a\in\lbF^\times$
with $\theta_{q,a}(u)=\chi(u)$ for all $u\in\lbF^\times$ (unique and existing by \cref{p8:lb:thm:dict}(d)).
\item A \emph{label of degree $r\ge0$} is a monic squarefree $c\in\lbF[X]$ of degree $r$ with $c(0)\ne0$ (for $r=0$: $c=1$). For a finite set $\rho$ and
$G_\rho=\GL_\rho(\lbF)$, $e^R_{\rho,c}=\frac{\Xi^R_c(1)}{\#G_\rho}\sum_{g\in G_\rho}\overline{\Xi^R_c(g)}\,g\in\C[G_\rho]$ if $c$ is a label of degree $\#\rho$, and $0$ otherwise.
\end{enumerate}
\end{definition}
In the formal proof the faithful character may live on any algebraically closed extension $K$ of $\lbF$; every definition above uses it only at roots of polynomials over
$\lbF$, which lie in the algebraic closure of $\lbF$ in $K$; we take that closure as $\lbFb$.
In the formal proof, (d)--(f) and the label theorem take any faithful character, while the formal proof's idempotent is always formed with the formal proof's fixed choice
faithful character; $e^R_{\rho,c}$ in (g) is formed with $\theta$, and it is the formal proof's idempotent when $\theta$ is that choice.

\begin{lemma}[\NumberTag{ABS}\enspace the formal proof's algebra]\label{p8:lb:lem:hall}
\textup{(a)} $\lbst$ is associative, with unit $\delta$.
\textup{(b)} $\lbone$ has a two-sided inverse $\mu$; it is the unique $F\in\lbH$ with $\sum_WF(W,g_W)=\delta(V,g)$ for all pairs $(V,g)$, the sum over the $g$-stable $W$.
\end{lemma}
\begin{proof}
(a) $((F\lbst G)\lbst H)(V,g)=\sum_{W_2}\sum_{W_1}F(W_1,g_{W_1})G(W_2/W_1,\cdot)H(V/W_2,g^{W_2})$ over stable $W_1\subseteq W_2$. In
$(F\lbst(G\lbst H))(V,g)=\sum_{W_1}F(W_1,g_{W_1})\sum_UG(U,\cdot)H((V/W_1)/U,\cdot)$, the stable subspaces $U$ of $(V/W_1,g^{W_1})$ are the $W_2/W_1$ for stable
$W_2\supseteq W_1$, bijectively, and $(V/W_1)/(W_2/W_1)\cong V/W_2$ compatibly with the induced endomorphisms; so the two sums agree. In $\delta\lbst F$ only $W=0$
contributes, giving $F(V,g)$; in $F\lbst\delta$ only $W=V$.
(b) Define $\mu$ by recursion on $\dim V$: $\mu=1$ in dimension $0$ and $\mu(V,g)=-\sum_{W\ne V}\mu(W,g_W)$ (stable $W$; a function of the class, as isomorphisms
preserve stable subspaces). Then $\sum_W\mu(W,g_W)=\delta(V,g)$, i.e.\ $\mu\lbst\lbone=\delta$. In the same way there is $\mu'$ with $\sum_W\mu'(V/W,g^W)=\delta(V,g)$, i.e.\
$\lbone\lbst\mu'=\delta$. By (a), $\mu=\mu\lbst(\lbone\lbst\mu')=(\mu\lbst\lbone)\lbst\mu'=\mu'$. If $F\lbst\lbone=\delta$, then $F=F\lbst(\lbone\lbst\mu)=\mu$; and
$(F\lbst\lbone)(V,g)=\sum_WF(W,g_W)$.
\end{proof}

\emph{Green's algebra.} For $m\ge0$ let $\lbA_m$ be the space of class functions on $\GL_m(\lbF)$ ($\lbA_0=\C$, $\GL_0=\{1\}$) and $\lbA=\prod_{m\ge0}\lbA_m$. For
$\alpha\in\lbA_s$, $\beta\in\lbA_t$ with $s,t\ge1$, $\alpha\circ\beta\in\lbA_{s+t}$ is Green's product \cite[Introduction, p.~403]{Green1955}, the class function induced from the
group of block upper triangular matrices by $A\mapsto\alpha(A_{11})\beta(A_{22})$ (Part~III, before \xlab{p3:gf:green:dict}); for $c\in\lbA_0$ put $c\circ\alpha=\alpha\circ c=c\alpha$.
Extend $\circ$ to $\lbA$ by $(\alpha\circ\beta)_n=\sum_{s=0}^n\alpha_s\circ\beta_{n-s}$. Write $\lbone_\lbA=(1_{\GL_m})_{m}$, and $r\colon\lbH\to\lbA$, $r(F)_m=(g\mapsto F(g))$,
the restriction to invertible matrices.

\begin{lemma}[\NumberTag{LIN}\enspace Restriction to invertible matrices]\label{p8:lb:lem:restr}
\textup{(a)} For $\alpha\in\lbA_s$, $\beta\in\lbA_t$, $n=s+t$ and $g\in\GL_n(\lbF)$: $(\alpha\circ\beta)(g)=\sum_W\alpha(g_W)\beta(g^W)$, the sum over the $g$-stable subspaces $W$ of $\lbF^n$
of dimension $s$.
\textup{(b)} $\lbA$ is a commutative associative algebra with unit $(1,0,0,\dots)$, and $r$ is a unital ring homomorphism with $r(\lbone)=\lbone_\lbA$ and $r(F\cdot G)=r(F)\cdot r(G)$
\textup{(}pointwise\textup{)}. In particular $r(\mu)=\lbone_\lbA^{-1}$.
\end{lemma}
\begin{proof}
(a) For $s=0$ or $t=0$ the sum has the single term $W=0$, resp.\ $W=\lbF^n$, as in the convention. Let $s,t\ge1$. Green's module $V_c$ of a class $c$ is $\lbF^n$ with the
indeterminate acting through a matrix of the class; its submodules are the stable subspaces, and the isomorphism type of a submodule or of a quotient module is the
class of the induced endomorphism \cite[\S2, pp.~409--410]{Green1955}. \cite[Theorem~2, (4), p.~410]{Green1955}, which holds for class functions \cite[p.~411]{Green1955},
gives $(\alpha_1\circ\alpha_2)(g)=\sum_W\alpha_1(g^W)\alpha_2(g_W)$, the sum over the stable $W$ with $\dim V/W=s_1$, where $\alpha_i\in\lbA_{s_i}$ (Green counts the chains
$V\supset W\supset0$ with $V/W$ of class $c_1$ and $W$ of class $c_2$). By symmetry \cite[Lemma~2.5, p.~411]{Green1955}, $\alpha\circ\beta=\beta\circ\alpha$; apply the formula
to $\beta\circ\alpha$ ($\alpha_1=\beta$, $\alpha_2=\alpha$).
(b) Commutativity and associativity are \cite[Lemma~2.5, p.~411]{Green1955} in positive degrees and clear with degree $0$. For $F,G\in\lbH$ and $g\in\GL_n(\lbF)$, every
$g_W$ and $g^W$ is invertible, so by (a) $(F\lbst G)(g)=\sum_{s=0}^n\sum_{\dim W=s}F(g_W)G(g^W)=\sum_s(r(F)_s\circ r(G)_{n-s})(g)$. So $r$ is multiplicative; $r(\delta)$ is the
unit; the rest is clear, and $r(\mu)\circ r(\lbone)=r(\delta)$.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{AN}\enspace The cuspidal function]\label{p8:lb:lem:cusp}
For every $\eta\colon\lbFb\to\C$, $C_\eta=-\mu\lbst\beta_\eta$.
\end{lemma}
\begin{proof}
The characteristic polynomial of $g$ is the product of those of $g_W$ and $g^W$, so $\beta_\eta(V,g)=\beta_\eta(W,g_W)+\beta_\eta(V/W,g^W)$; and $\beta_\eta=0$ in dimension $0$.
Hence
$(C_\eta+\mu\lbst\beta_\eta)(V,g)=\sum_W\mu(W,g_W)\bigl(\beta_\eta(W,g_W)+\beta_\eta(V/W,g^W)\bigr)=\beta_\eta(V,g)\sum_W\mu(W,g_W)=\beta_\eta(V,g)\,\delta(V,g)=0$, by \cref{p8:lb:lem:hall}(b).
\end{proof}

\emph{Green's characters $J_s(m)$.} For $m\in\Z$ and $n\ge1$, Green's $\sigma^m_1$ is the class function $g\mapsto\sum_i\theta(\alpha_i)^m$ on $\GL_n(\lbF)$, the $\alpha_i$ the eigenvalues
with multiplicity \cite[p.~415]{Green1955}, so $\sigma^m_1=r(\beta_{\theta^m})_n$. For $s\ge1$, $J_s(m)=I^m_s[1]$ is the character of $\GL_s(\lbF)$ of
\cite[Theorem~5, p.~419]{Green1955} (notation of p.~437). Green's characters of $\GL_s$ are formed with the restriction of $\theta$ to $\lbF_{q^{N!}}$ for any $N\ge s$; they do not
depend on $N$ (Part~III, before \xlab{p3:gf:green:dict}).

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{ABS}\enspace Green's recursion]\label{p8:lb:lem:rec}
For every $m\in\Z$ and $n\ge1$, on all of $\GL_n(\lbF)$: $\sigma^m_1=\sum_{s=1}^nJ_s(m)\circ1_{\GL_{n-s}}$. Equivalently, $r(\beta_{\theta^m})=J(m)\circ\lbone_\lbA$ with
$J(m)=(0,J_1(m),J_2(m),\dots)$.
\end{lemma}
\begin{proof}
Green defines $I^k_d[v]$ on all of $\GL_{dv}$ inductively by his formula (15) with $n=dv$, $r=v$ (\cite[proof of Theorem~5, pp.~419--420]{Green1955}: ``we can use formula
(15) \dots\ to extend the function $I^k_d[v]$ to the whole of $\mathfrak G_{dv}$''; repeated on p.~430: ``The character $I^k_d[v]$ is defined, in the proof of Theorem~5,
inductively with the help of (15)''). Take $v=r=1$, $d=n$, $k=m$. Formula (15) reads $\sum_\nu\Phi_\nu=\sigma^m_1$ (Lemma~3.2, p.~419), the sum over the functions $\nu$ on
indices $(s,B)$ with $\sum\nu(s,B)|B|=1$ (V1) and $\sum s\nu(s,B)\le n$ (V2) (p.~418). By (V1), $\nu$ is the indicator of one index $(s,B)$ with $|B|=1$, and $s\le n$ by (V2).
A primitive $s$-set with one element is $\{q^p\}$, and $(s,\{q^p\})=(s,\{q^0\})$ as indices (p.~417). So $\nu$ runs over the indicators $\nu_s$ of $(s,\{q^0\})$,
$1\le s\le n$, and by (14) (p.~418), with $k_B=m$ for $B=\{q^0\}$, $\Phi_{\nu_s}=I^m_s[1]\circ I_{n-s}$, $I_{n-s}$ the identity character; for $s=n$ this is $I^m_n[1]$ (p.~419,
last line: ``In this case, $\Phi_\nu=I^k_d[v]$''). This is the identity. (Had the representative $\{q^p\}$ been used for some $s<n$, the factor would be $I^{mq^p}_s[1]$, which
equals $I^m_s[1]$ \cite[p.~439]{Green1955}; this also follows from the recursion itself by induction on $s$, since $\sigma^{mq}_1=\sigma^m_1$, the eigenvalues of a matrix
over $\lbF$ being permuted by $\alpha\mapsto\alpha^q$, and $I^{m}_1[1](a)=\theta(a)^m=\theta(a^q)^m$ on $\lbF^\times$.) The second form is the first in each degree $n\ge1$; in
degree $0$ both sides are $0$.
\end{proof}

\begin{theorem}[\AnalysisTag{REP}\enspace The dictionary]\label{p8:lb:thm:dict}
Let $\theta$ be a faithful character of $\lbFb^\times$, used both in \cref{p8:lb:def:R} and in Part~III, \xlab{p3:def:e0}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For every monic irreducible $P\ne X$ of degree $d$, $\tau^R_P$ equals Part~III's $\tau_P=(g_P^{\{1\}})$ on $\GL_d(\lbF)$ and vanishes on $\GL_m(\lbF)$, $m\ne d$.
\item For every label $c$ of degree $n\ge0$, $\Xi^R_c$ equals Part~III's $\Xi_c$ on $\GL_n(\lbF)$ and vanishes on $\GL_m(\lbF)$, $m\ne n$ (for $n=0$, $\Xi_1$ is the trivial character
of $\GL_0$).
\item For every label $c$ of degree $n=\#\rho$, $e^R_{\rho,c}=e_c$ (Part~III's idempotent; $e_1=1$ for $n=0$).
\item $x_\theta(\chi)$ is Part~VII's name $x(\chi)$ (\S\xlab{subsec:p7g-conv}, with $T_w=\theta$), and $\chi\mapsto x(\chi)$ is a group isomorphism onto $\lbF^\times$; moreover
$\tau_{X-x(\chi)}=\chi=\Xi^R_{X-x(\chi)}$ on $\GL_1(\lbF)$.
\item $D_\chi$ restricted to $\GL_m(\lbF)$ is $\chi\circ\det$.
\end{enumerate}
No sign, twist or normalisation separates the two sides.
\end{theorem}
\begin{proof}
(a) Let $x=x_P$, $Q=q^d$, $e=e_Q(x)$, $\eta=\theta^e$. By \cref{p8:lb:lem:restr}(b), \cref{p8:lb:lem:cusp} and \cref{p8:lb:lem:rec},
$r(C_\eta)=-r(\mu)\circ r(\beta_\eta)=-\lbone_\lbA^{-1}\circ J(e)\circ\lbone_\lbA=-J(e)$. So on $\GL_d(\lbF)$, $\tau^R_P=(-1)^d(-J_d(e))=(-1)^{d-1}J_d(e)$, and $\tau^R_P$ vanishes in
other dimensions by definition. Now $J_d(e)=I^e_d[\{1\}]$: in \cite[Definition~7.3, p.~437]{Green1955} with $v=1$ the only partition is $\pi=\{1\}$, with $z_\pi=1$ and
$\chi^{\{1\}}_{\{1\}}=1$, and $B^{d\cdot\{1\}}(e)=Z_1=J_d(e)$ by Definition~6.2 as displayed on p.~436. Since $e\equiv j_d(x)\pmod{q^d-1}$ and $x$ is a root of $P$, $e$ is a root of
the simplex $g_P$ (Part~III, \xlab{p3:gf:green:dict}); so $(-1)^{d-1}I^e_d[\{1\}]=(g_P^{\{1\}})$ by the definition on p.~439 of \cite{Green1955} ($(g^\lambda)=(-1)^{(s-1)v}I^k_s[\lambda]$ for
any root $k$ of $g$, with $s=d$, $v=1$), and this is $\tau_P$ by \xlab{p3:def:e0}(a).
(b) A label is not divisible by $X$, and its monic irreducible factors are distinct. By \cref{p8:lb:lem:restr}(b) and (a), $r(\Xi^R_c)$ is the $\circ$-product of the $\tau_P$,
$P\mid c$, each in degree $\deg P$; it lies in degree $\sum\deg P=n$ and equals $\circ_{P\mid c}\tau_P$, which is $\Xi_c$ (Part~III, \xlab{p3:def:e0}(a) and the paragraph before
\xlab{p3:gf:green:dict}: parabolic induction is Green's $\circ$). For $c=1$, $\Xi^R_1=\delta$.
(c) Both are $\frac{\Xi_c(1)}{\#G}\sum_g\overline{\Xi_c(g)}\,g$ by (b).
(d) For $a\in\lbF^\times$ and $u\in\lbF^\times$, $\theta_{q,a}(u)=\theta(u)^{e_q(a)}=\theta(u)^{j(a)}$, as $\theta(u)^{q-1}=1$ and $e_q(a)\equiv j(a)\pmod{q-1}$. So $x_\theta(\chi)$ is the
$a$ with $\chi(u)=\theta(u)^{j(a)}$ for all $u$, which is Part~VII's definition of $x(\chi)$; $a\mapsto\theta^{j(a)}|_{\lbF^\times}$ is an isomorphism of $\lbF^\times$ onto its character group
(Part~III, \xlab{p3:def:e0}(a)), which gives existence, uniqueness and the isomorphism. By \xlab{p3:def:e0}(a), $\tau_{X-x}(u)=\theta(u)^{j(x)}$, the character with name $x$; by (b),
$\Xi^R_{X-x}=\tau_{X-x}$ on $\GL_1$.
(e) $\chi(\det g)$ by definition.
\end{proof}

\begin{remark}[What the dictionary gives and does not give]\label{p8:lb:rem:dict}
\cref{p8:lb:thm:dict} holds for every faithful $\theta$, with the same $\theta$ on both sides. the formal proof's idempotent $e^R_{\rho,c}$, and with it the formal proof's passage from a type to a label, uses one chosen
faithful character; Part~III also fixes one $\theta$ per residue field and Part~VII uses that one.
\cref{p8:lb:thm:dict}(c) is a comparison with the formal proof's idempotent only when $\theta$ is the formal proof's choice; it is not used in the proof. Every argument
of the level induction uses of the choice only that it is faithful. the formal proof's own properties of its functions (cuspidality, orthonormality, irreducibility, independence of the root,
the corresponding results) are not used here; through \cref{p8:lb:thm:dict} they are Part~III's \xlab{p3:gf:green:main}, from Green.
\end{remark}

\subsection{From a parahoric type to a product label}\label{p8:lb:sec:type}
Let $w$ be a split place (any residue characteristic), $k_w$ its residue field, $\theta=T_w$, and let $\GL_n(E_w)$ act on forms through \eqref{p8:eq:split}. $K_w=\GL_n(\cO_w)$,
$\bar k$ is the reduction of $k\in K_w$, and $K_w(1)$ is the kernel of reduction.

\begin{definition}[Product label]\label{p8:lb:def:plabel}
Let $n=d+t_1+\dots+t_s$. A form $y$ has the \emph{product label} $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ if
\textup{(PL1)} $c$ is a label of degree $d$ over $k_w$;
\textup{(PL2)} $c\prod_l(X-x(\chi_l))$ is separable;
\textup{(PL3)} $y$ is fixed by $K_w(1)$;
\textup{(PL4)} $\sum_{g\in\GL_n(k_w)}\overline{\Xi(g)}\;g\cdot y\ne0$, where $\Xi=\Xi_c\circ(\chi_1\circ\det)\circ\dots\circ(\chi_s\circ\det)$ ($\chi_l\circ\det$ on $\GL_{t_l}(k_w)$) and $g\cdot y=k\cdot y$
for any $k\in K_w$ with $\bar k=g$ (well defined by (PL3)).
\end{definition}
As $k_w$ is perfect, (PL2) says: $c$ is squarefree, the names $x(\chi_l)$ are pairwise distinct (equivalently, the $\chi_l$ are, by \cref{p8:lb:thm:dict}(d)), and none of
them is a root of $c$. By \cref{p8:lb:thm:dict} and \cref{p8:lb:lem:restr}(b), $\Xi$ is the restriction to $\GL_n(k_w)$ of the formal proof's
$\Xi^R_c\lbst(D_{\chi_1})_{[t_1]}\lbst\dots\lbst(D_{\chi_s})_{[t_s]}$; so \cref{p8:lb:def:plabel} is the formal proof's product-label condition with $T=\theta$ (\cref{p8:lb:rem:corr}).

\begin{lemma}[\NumberTag{GAL}\enspace Frobenius reciprocity criterion]\label{p8:lb:lem:fr}
Let $G$ be a finite group, $H\le G$, $\varphi$ the character of a finite-dimensional complex representation of $H$, $\Xi=\lbInd_H^G\varphi$, $\pi$ a complex representation of $G$ and
$u$ a vector. Then $\sum_{g\in G}\overline{\Xi(g)}\,\pi(g)u=0$ if and only if $\sum_{h\in H}\overline{\varphi(h)}\,\pi(h)\pi(x)u=0$ for every $x\in G$.
\end{lemma}
\begin{proof}
All vectors involved lie in $U=\lbspan\pi(G)u$, a finite-dimensional $G$-stable space. For an irreducible character $\chi$ of $G$, $p_\chi=\frac{\chi(1)}{\#G}\sum_g\overline{\chi(g)}\pi(g)$ is
the projection of $U$ onto its $\chi$-isotypic part \cite[\S2.6, Thm.~8, p.~21]{Serre1977} (with \cite[\S1.4, Thm.~2, p.~7]{Serre1977}). $\Xi$ is the character of the induced
representation \cite[\S7.2, p.~55, and Prop.~20(ii), p.~56]{Serre1977}, so $\Xi=\sum_\chi a_\chi\chi$ with integers $a_\chi\ge0$, and $\sum_g\overline{\Xi(g)}\pi(g)=\sum_\chi a_\chi\frac{\#G}{\chi(1)}p_\chi$. As the
$p_\chi$ are the projections of a direct sum decomposition, this kills $u$ iff $p_\chi u=0$ whenever $a_\chi>0$. Since $p_\chi$ commutes with $\pi(G)$ and $U$ is spanned by
$\pi(G)u$, $p_\chi u=0$ iff $p_\chi U=0$ iff $\chi$ does not occur in $U$. So the left condition holds iff $\langle\chi_U,\Xi\rangle_G=0$, where $\chi_U$ is the character of $U$
and $\langle\ ,\ \rangle$ the scalar product of \cite[\S2.3]{Serre1977} (a sum of products of multiplicities, all $\ge0$). In the same way, with the projections
of $\lbRes_HU$ and $\varphi=\sum_\psi m_\psi\psi$, $m_\psi\ge0$, the right condition for all $x$ says $q_\psi U=0$ whenever $m_\psi>0$, i.e.\ $\langle\lbRes\chi_U,\varphi\rangle_H=0$.
The two scalar products are equal by Frobenius reciprocity \cite[\S7.2, Thm.~13, p.~56, and Remark~(2), p.~57]{Serre1977} (both are non-negative integers, so their
order in the product does not matter).
\end{proof}

\emph{Reading of Part~VII's definition.} Part~VII, \S\xlab{subsec:p7g-iwahori}, says that $y$ has parahoric type $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ if $c$ is a label of
degree $d$, the $\chi_l$ are distinct with names not roots of $c$, every $k\in K_w$ whose reduction lies in the group $P$ of block upper triangular matrices (blocks
$d,t_1,\dots,t_s$; diagonal blocks $\bar k_0,\bar k_1,\dots,\bar k_s$) ``acts on $y$ as $\prod_l\chi_l(\det\bar k_l)$ times the action of its first diagonal block $\bar k_0$'', and
``the latter generates a representation of $\GL_d(k_w)$ on which $e_c$ acts as the identity''. Let $K_P$ be the preimage of $P$ in $K_w$. We read this as:
\begin{enumerate}[label=\textup{(T)},leftmargin=*]
\item there are a subspace $W\ni y$ of the forms and a representation $\sigma$ of $\GL_d(k_w)$ on $W$ with $k\cdot y=\prod_l\chi_l(\det\bar k_l)\,\sigma(\bar k_0)y$ for all $k\in K_P$,
and $e_cy=y$ for the action through $\sigma$.
\end{enumerate}
This is equivalent to the literal reading in which ``the action of $\bar k_0$'' is the action of any $k'\in K_P$ with $\bar k'=\mathrm{diag}(\bar k_0,1,\dots,1)$. Indeed, (T) gives
$k'\cdot y=\sigma(\bar k_0)y$ for such $k'$. Conversely, if $k\cdot y=\prod_l\chi_l(\det\bar k_l)\,k'\cdot y$ for all such $k,k'$, then $k\cdot y$ depends only on $\bar k$ when
$\bar k=\mathrm{diag}(x,1,\dots,1)$; on $W=\lbspan\{k'\cdot y\}$ (those $k'$) the operator of $k_x$ ($\bar k_x=\mathrm{diag}(x,1,\dots,1)$) sends $k'\cdot y$ to $(k_xk')\cdot y$, which depends only on
$x\bar k'_0$, so it depends only on $x$; this defines $\sigma$, a representation, with (T). As $e_c$ is central in $\C[\GL_d(k_w)]$, ``$e_c$ is the identity on $\lbspan\sigma(\GL_d)y$'' is
$e_cy=y$. For $d=0$: $c=1$, $\GL_0=\{1\}$ and $e_1=1$, so (T) is the action through the characters alone (the formal proof uses this case: \cref{p8:lb:rem:corr}).

\begin{proposition}[\AnalysisTag{REP}\enspace A parahoric type gives a product label]\label{p8:lb:prop:typelabel}
If $y\ne0$ has parahoric type $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$, read as \textup{(T)}, then $y$ has the product label $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$.
\end{proposition}
\begin{proof}
(PL1), (PL2) are part of the type (see the remark after \cref{p8:lb:def:plabel}). (PL3): $k\in K_w(1)$ lies in $K_P$ with $\bar k=1$, so $k\cdot y=\sigma(1)y=y$.
(PL4): $K_w(1)$ is normal in $K_w$ and fixes $y$, so it fixes every $k\cdot y$, and $G=\GL_n(k_w)$ acts on $U=\lbspan(K_w\cdot y)$ through reduction. Let
$\varphi(p)=\Xi_c(p_0)\prod_l\chi_l(\det p_l)$ on $P$; it is the character of a representation of $P$ (through $p\mapsto p_0$, a representation of $\GL_d(k_w)$ with
character $\Xi_c$, Part~III, \xlab{p3:gf:green:main}(a), tensored with the characters $\chi_l(\det p_l)$), and $\lbInd_P^G\varphi=\Xi$: Green's
$\alpha_1\circ\dots\circ\alpha_k$ is by definition the character induced from the block upper triangular group by $A\mapsto\alpha_1(A_{11})\cdots\alpha_k(A_{kk})$, and it equals
the iterated product \cite[Introduction, p.~403; Lemma~2.5, p.~411]{Green1955}. By \cref{p8:lb:lem:fr} with $x=1$ it suffices that $\sum_{p\in P}\overline{\varphi(p)}\,p\cdot y\ne0$. By (T),
$\overline{\varphi(p)}\,p\cdot y=\overline{\Xi_c(p_0)}\prod_l|\chi_l(\det p_l)|^2\,\sigma(p_0)y=\overline{\Xi_c(p_0)}\,\sigma(p_0)y$. The map $p\mapsto p_0$ from $P$ onto $\GL_d(k_w)$ is a
homomorphism with fibres of size $\#P/\#\GL_d(k_w)$, so
\[
\sum_{p\in P}\overline{\varphi(p)}\,p\cdot y=\frac{\#P}{\#\GL_d(k_w)}\sum_{x\in\GL_d(k_w)}\overline{\Xi_c(x)}\,\sigma(x)y=\frac{\#P}{\Xi_c(1)}\,e_cy=\frac{\#P}{\Xi_c(1)}\,y\ne0,
\]
as $\Xi_c(1)>0$ (Part~III, \xlab{p3:gf:green:main}(b); $\Xi_1(1)=1$).
\end{proof}

\begin{remark}[\Cref{p8:thm:levels}(a) and the theorem in the formal proof]\label{p8:lb:rem:levelsa}
The label theorem of the formal proof reads, in the language of \cref{p8:lb:def:plabel}: \emph{if $y$ is an eigenform with
$\rho$ attached to its system, $w$ split, and $y$ has the product label $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ for a faithful character $T$, then for every place $B$
above $w$: $\rho$ is of finite type at $B$, has the jumps of the weight, and for every $s$ of tame exponent $a$ at level $d!$ the polynomial
$\prod_{\xi}(X-\iota\,T(\xi)^a)$, over the roots $\xi$ of $C=c\prod_l(X-x(\chi_l))^{t_l}$ in an algebraic closure with multiplicity, kills $s$ at $B$}.
the formal proof reaches its hypothesis from a type by the type-to-label argument with $T=$ the formal proof's chosen faithful character; at the call sites that correspond to
Part~VII's types without twist, the formal proof uses it with $\psi=1$. By \cref{p8:lb:thm:dict} and
\cref{p8:lb:prop:typelabel}, the hypothesis of \cref{p8:thm:levels}(a) gives the formal proof's hypothesis with $T=\theta=T_w$, and the formal proof's conclusion is the conclusion of \cref{p8:thm:levels}(a)
(the definitions of tame exponents and of ``kills'' are matched in \cref{p8:lv:def:exp,p8:def:attached}; not repeated here).
So \cref{p8:thm:levels}(a) follows from the theorem in the formal proof applied with $T=\theta=T_w$; the converse is not claimed (a product label does not give a
parahoric type), and the level induction proves the formal proof's form, which is the hypothesis its label induction carries. Points to note:
(i) the formal proof's label theorem is stated for every faithful character $T$ of an algebraically closed field; only the formal proof's passage
from a type to a label, through its idempotent, uses the formal proof's fixed faithful character. \TheDocumentCap{} uses \cref{p8:lb:prop:typelabel} instead,
proved for every faithful $\theta$, so no choice of faithful character has to be matched;
(ii) Part~VII asks $e_cy=y$, the formal proof only $e_cy\ne0$ (Part~VII's hypothesis is the stronger, so the theorem in the formal proof applies);
(iii) the label of degree $0$ is $c=1$ with $\GL_0(k_w)=\{1\}$, $\Xi_1=1$ and $e_1=1$; it is used by \cref{p8:sec:interface} (\cref{p8:cor:diamond}) and by the formal proof, while Part~III defines labels
of degree $\ge1$ only, so this convention is to be stated in Part~VII, \S\xlab{subsec:p7g-iwahori};
(iv) Part~VII defines parahoric types at every split place, above $\ell$ or not (\S\xlab{subsec:p7g-iwahori}, first sentence), and
\cref{p8:thm:levels}(a) uses them at $w\mid\ell$.
the formal proof's passage from a type to a label also allows a twist $\psi$ of the first block by $\psi\circ\det$ (then the label is $c$ with roots multiplied by $x(\psi)$; the label twist identity of the formal proof). \TheDocumentCap{} does not need it: Part~VII applies its twist lemma \xlab{p7:gf:dz:twist} first, turning the
twisted type into an untwisted type with the scaled label; for that step note that $(\psi^{-1}\circ\det)\otimes\sigma$ has the idempotent $e_{c'}$, $c'$ the scaled label, acting as
$e_c$ acts through $\sigma$, because $\overline{\Xi_c(x)\psi^{-1}(\det x)}\,\psi^{-1}(\det x)=\overline{\Xi_c(x)}$ and $\Xi_{c'}=\Xi_c\cdot(\psi^{-1}\circ\det)$ by \xlab{p7:gf:dz:twist}.
\end{remark}

\subsection{The Green facts used by the later blocks}\label{p8:lb:sec:facts}

\begin{lemma}[\AnalysisTag{REP}\enspace Elementary facts on labels]\label{p8:lb:lem:elem}
Let $c$ be a label of degree $d$ over $\lbF$.
\textup{(a)} Every root of $c$ lies in $\lbF_{q^{d!}}^\times$.
\textup{(b)} For a finite extension $\lbF'\supseteq\lbF$, $c$ is a label of degree $d$ over $\lbF'$.
\textup{(c)} If every root of $c$ lies in $\lbF$, then $c=\prod_{i=1}^d(X-x(\psi_i))$ for pairwise distinct characters $\psi_i$ of $\lbF^\times$, and $\Xi_c=\psi_1\circ\dots\circ\psi_d$.
\textup{(d)} Let $\lbF'\supseteq\lbF$ have degree $f$, and let $\chi$ be a character of $\lbF^\times$ with name $x$. The character $\chi'$ of $\lbF'^\times$ with name $x\in\lbF\subseteq\lbF'$
\textup{(}formed with the same $\theta$\textup{)} is $\chi\circ N_{\lbF'/\lbF}$.
\textup{(e)} For characters $\chi_l$ and $t_l\ge0$, $\Xi_c\circ(\chi_1\circ\det)\circ\dots\circ(\chi_s\circ\det)$ is a character of $\GL_{d+\sum t_l}(\lbF)$.
\end{lemma}
\begin{proof}
(a) A root has an irreducible minimal polynomial of degree $e\le d$ dividing $c$, so it lies in $\lbF_{q^e}$, and $e\mid d!$; it is $\ne0$ as $c(0)\ne0$.
(b) Monic, degree and $c(0)\ne0$ are unchanged; $c$ is squarefree over the perfect field $\lbF$, hence separable, hence separable and squarefree over $\lbF'$.
(c) The roots are $d$ distinct elements of $\lbF^\times$; each is the name of exactly one character (\cref{p8:lb:thm:dict}(d)), so $c=\prod(X-x(\psi_i))$ with distinct $\psi_i$, and
$\Xi_c=\circ_i\tau_{X-x(\psi_i)}=\circ_i\psi_i$ by \cref{p8:lb:thm:dict}(d).
(d) Let $q'=q^f$ and $N=(q'-1)/(q-1)$. From $\theta(x)=e^{2\pi ij(x)/(q-1)}=e^{2\pi iNj(x)/(q'-1)}$, the exponent of $x$ over $\lbF'$ is $j'(x)\equiv Nj(x)\pmod{q'-1}$. For
$u\in\lbF'^\times$, $\chi'(u)=\theta(u)^{j'(x)}=\theta(u^N)^{j(x)}=\chi(u^N)$, and $u^N=N_{\lbF'/\lbF}(u)\in\lbF^\times$.
(e) $\Xi_c$ is a character (Part~III, \xlab{p3:gf:green:main}(a); for $c=1$ the trivial one), the $\chi_l\circ\det$ are characters, and Green's product of characters is a character
\cite[Introduction, p.~403]{Green1955}.
\end{proof}

\begin{remark}[Inputs to the label argument]\label{p8:lb:tab:facts}
The character and reciprocity inputs used in the label argument are proved above or supplied by Part~III and \cref{p8:shl:thm:main,p8:sl:cor:inputs}.
\end{remark}

\subsection{The split base case}\label{p8:lb:sec:split}
$F$ is a non-archimedean local field with ring of integers $\cO$, uniformiser $\varpi$ and residue field $k$ with $q$ elements; $G=\GL_n(F)$, $K=\GL_n(\cO)$, $K(1)$ the kernel of
reduction, $\lvI$ and Iwahori eigenvectors as in \cref{p8:lv:def:exp}(b): $f\ne0$, $f\in V^{\lvI}$, $e_{\lvI}(t\cdot f)=\theta^\natural(t)f$ for all dominant $t$.

\begin{proposition}[\NumberTag{LIN}\enspace A split label gives a sorted Iwahori eigenvector]\label{p8:lb:prop:split}
Let $(\pi,V)$ be a smooth representation of $G$ with a positive definite $G$-invariant Hermitian form, such that $V^{\lvI}\cap\lbspan(Gz)$ is finite-dimensional for every
$z\in V$. Let $\psi_1,\dots,\psi_r$ be pairwise distinct characters of $k^\times$,
$m_1,\dots,m_r\ge0$ with $\sum_hm_h=n$, and $Y$ the $\circ$-product of the $\psi_h\circ\det$ on $\GL_{m_h}(k)$ over the $h$ with $m_h\ge1$. Let $y\in V^{K(1)}$ with $\sum_{g\in\GL_n(k)}\overline{Y(g)}\;g\cdot y\ne0$ \textup{(}$g\cdot y=\pi(k)y$ for any $k\in K$ reducing
to $g$\textup{)}. Then there are $0\ne z\in\lbspan(Gy)$, characters $\theta_1,\dots,\theta_n$ of $F^\times$ and a map $c\colon\{1,\dots,n\}\to\{1,\dots,r\}$ with $\#c^{-1}(h)=m_h$, such that
$z$ is an Iwahori eigenvector for $\theta$, $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$, and $\theta_i(\varepsilon)=\psi_{c(i)}(\bar\varepsilon)$ for $\varepsilon\in\cO^\times$.
\end{proposition}
\begin{proof}
\emph{Step 1: a vector with a character of a parahoric subgroup.} Let $b\colon\{1,\dots,n\}\to\{1,\dots,r\}$ be non-decreasing with $\#b^{-1}(h)=m_h$ (consecutive blocks), $P_b\subseteq\GL_n(k)$
the block upper triangular group for these blocks
(blocks of size $0$ are omitted; $p_h$ and $\varphi$ run over the $h$ with $m_h\ge1$), $p_h$ the diagonal blocks of $p\in P_b$, and $\varphi(p)=\prod_h\psi_h(\det p_h)$, a linear character of $P_b$. Then
$\lbInd_{P_b}^{\GL_n(k)}\varphi=Y$ (as in the proof of \cref{p8:lb:prop:typelabel}). $K(1)$ is normal in $K$ and fixes $y$, so $\GL_n(k)$ acts on $\lbspan(Ky)$ through reduction. By
\cref{p8:lb:lem:fr} there is $x\in\GL_n(k)$ with $v=\sum_{p\in P_b}\overline{\varphi(p)}\;px\cdot y\ne0$. For $p'\in P_b$, substituting $p''=p'p$,
$p'\cdot v=\sum_{p''}\overline{\varphi(p'^{-1}p'')}\;p''x\cdot y=\varphi(p')v$. So every $k\in K$ with $\bar k\in P_b$ acts on $v$ by $\prod_h\psi_h(\det\bar k_h)$; and $v\in\lbspan(Gy)$.

\emph{Step 2: the Iwahori subgroup.} If $k\in K$ and $\bar k$ is upper triangular, then $\bar k\in P_b$ ($b$ is non-decreasing) and $\det\bar k_h=\prod_{b(i)=h}\bar k_{ii}$, so
$k\cdot v=\prod_i\psi_{b(i)}(\bar k_{ii})\,v$. For $k\in\lvI$ all $\bar k_{ii}=1$: $v\in V^{\lvI}$. For an integral diagonal $t$ with unit entries, $t\cdot v=\tau(t)v$ with
$\tau(t)=\prod_i\psi_{b(i)}(\bar t_i)$, and $\tau_i(\varepsilon)=\psi_{b(i)}(\bar\varepsilon)$ (the value at $\varepsilon$ in slot $i$, $1$ elsewhere).

\emph{Step 3: permutations.} Let $\varsigma$ be a permutation with $\tau_i(\varepsilon)=\tau_{\varsigma(i)}(\varepsilon)$ for all $i$ and $\varepsilon\in\cO^\times$. Reduction maps $\cO^\times$ onto
$k^\times$, so $\psi_{b(i)}=\psi_{b(\varsigma(i))}$, and $b(\varsigma(i))=b(i)$ as the $\psi_h$ are distinct. So $b\circ\varsigma=b=b\circ\varsigma^{-1}$, and the permutation matrix of $\varsigma$ (for either
convention, $e_j\mapsto e_{\varsigma(j)}$ or $e_j\mapsto e_{\varsigma^{-1}(j)}$) has its non-zero entries in the diagonal blocks; it lies in $K$ with reduction in $P_b$, and acts on $v$ by a scalar.

\emph{Step 4: sorting.} $V^{\lvI}\cap\lbspan(Gv)\subseteq V^{\lvI}\cap\lbspan(Gy)$ is finite-dimensional. By Steps 2--3, \cref{p8:prop:sorted} applies to $v$ and $\tau$
(its (3) is existential): there are characters $\theta^0_1,\dots,\theta^0_n$ with $\theta^0_i(\varepsilon)=\tau_i(\varepsilon)$ for units, a
permutation $\varsigma$ with $|\theta^0_{\varsigma(1)}(\varpi)|\ge\dots\ge|\theta^0_{\varsigma(n)}(\varpi)|$, and $0\ne z\in\lbspan(Gv)\subseteq\lbspan(Gy)$, fixed by $\lvI$, with
$e_{\lvI}(t\cdot z)=(\theta^0\circ\varsigma)^\natural(t)z$ for dominant $t$. Put $\theta_i=\theta^0_{\varsigma(i)}$ and $c=b\circ\varsigma$: then $\theta_i(\varepsilon)=\psi_{b(\varsigma(i))}(\bar\varepsilon)=\psi_{c(i)}(\bar\varepsilon)$ and
$\#c^{-1}(h)=\#b^{-1}(h)=m_h$.
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace The label clause at level one]\label{p8:lb:cor:one}
Let $y$ be a Hecke eigenform of weight $\lambda$ on $I_n$ with system $P_y$, $\rho$ attached to $P_y$, $w$ a split place, $B$ a place of $\Qbar$ above $w$, and suppose $y$ has the product label
$(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ (\cref{p8:lb:def:plabel}, $\theta=T_w$) with every root of $c$ in $k_w$. Let $C=c\prod_l(X-x(\chi_l))^{t_l}$. Then $\rho$ is of finite
type at $B$, has the jumps
$J_\sigma(\lambda)$ at $B$ (if $w\mid\ell$), and for every $s\in I_B$ of tame exponent $a$ at level $1$, $P_{C,s}=\prod_\xi(X-\iota T_w(\xi)^a)$ \textup{(}roots of $C$ with
multiplicity\textup{)} kills $s$ at $B$: $P_{C,s}(\rho(s))=0$ if $w\nmid\ell$, and $P_{C,s}$ kills $(s,0)$ for every local datum if $w\mid\ell$.
\end{corollary}
\begin{proof}
\emph{The label.} By \cref{p8:lb:lem:elem}(c), $c=\prod_{i=1}^d(X-x(\psi_i))$ with distinct $\psi_i$, and by (PL2) the characters $\psi_1,\dots,\psi_d,\chi_1,\dots,\chi_s$ are pairwise distinct.
By \cref{p8:lb:thm:dict}(d) and commutativity of $\circ$, the $\Xi$ of (PL4) is $Y$ of \cref{p8:lb:prop:split} for this list of $r=d+s$ characters with sizes $(1,\dots,1,t_1,\dots,t_s)$.

\emph{The representation.} As in the proof of \cref{p8:lv:cor:unr} (paragraph ``The representation''): the forms of weight $\lambda$ fixed by the level of $y$ away from $v=w|_{\Ep}$
and by some open subgroup at $v$ form a smooth representation $\mathcal V$ of $\GL_n(E_w)$ with a positive definite invariant Hermitian form (Part~VII, \xlab{lem:p7r-chain},
Step~0) and finite-dimensional $\mathcal V^{\lvI}$. $y\in\mathcal V$ is fixed by $K_w(1)$ (PL3), and (PL4) is the hypothesis of \cref{p8:lb:prop:split}, which gives $z$, $\theta_1,\dots,\theta_n$ sorted,
and $c'\colon\{1,\dots,n\}\to\{1,\dots,r\}$ with fibres of sizes $1,\dots,1,t_1,\dots,t_s$ and $\theta_i(\varepsilon)=\phi_{c'(i)}(\bar\varepsilon)$, where $(\phi_h)=(\psi_1,\dots,\psi_d,\chi_1,\dots,\chi_s)$.

\emph{The eigenform.} $z\ne0$ lies in the span of the $\GL_n(E_w)$-translates of $y$. At a place $v'\ne v$ of $\Ep$, right translations at $v$ commute with $K_{0,v'}$ and with the
operators $T_{w',i}$ for $w'\mid v'$ (they act at other components). So at every $v'\ne v$ at which $y$ is spherical, $z$ is spherical, and at every split $w'\nmid v$ at which $y$ is an
eigenvector of the $T_{w',i}$, so is $z$, with the same eigenvalues. So $z$ is a Hecke eigenform, $P_{z,w'}=P_{y,w'}$ outside a finite set, and $\rho$ is attached to $P_z$
(\cref{p8:lem:filter}(c)).

\emph{Conclusion.}
Let $s\in I_B$ have tame exponent $a$ at level $1$ (such $s$ exist, e.g.\ $s=1$, $a=0$; this gives finite type and the jumps). Its image in $D_B^{\rm ab}$ is $\Art_w(u)$ for some $u\in\cO_w^\times$ (\cref{p8:sd4:sec}, proof of \cref{p8:sd4:lem:avatar},
paragraph ``Inertia''); $s^{-1}$ acts trivially on the residue field of $B$ and $\ord_w(u)=0$. So \cref{p8:thm:levels}(b) with $k=0$ applies to $z$, $\theta$, $s$, $u$: $\rho$ is of
finite type at $B$, has the jumps (if $w\mid\ell$), and $\prod_i(X-\iota\theta_i(u))$ kills $s$ at $B$ (for $w\mid\ell$, the Weil pair of the inertial $s$ is $(s,0)$). Now
$\theta_i(u)=\phi_{c'(i)}(\bar u)=T_w(x(\phi_{c'(i)}))^a$ by \cref{p8:lem:tamedict} (at level $f_0=1$). The roots of $C$ with multiplicity are the
$x(\psi_i)$, once each, and $x(\chi_l)$, $t_l$ times, i.e.\ $x(\phi_h)$ with multiplicity $\#c'^{-1}(h)$; so $\prod_i(X-\iota\theta_i(u))=P_{C,s}$.
\end{proof}

\begin{remark}[How the base case feeds the induction and \cref{p8:lv:sec}]\label{p8:lb:rem:feed}
\emph{This side.} \cref{p8:lb:prop:split} delivers ``$0\ne z\in\lbspan(Gy)$ is an Iwahori eigenvector for $\theta$ (\cref{p8:lv:def:exp}(b)) with
$|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$''. \emph{The other side.} This is word for word the hypothesis on $y$ in \cref{p8:thm:levels}(b) (``fixed by $\lvI$ and
$e_{\lvI}(t\cdot y)=\theta^\natural(t)y$ for all dominant $t$, where $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$''), and, when all $\psi_h$ are trivial (then the $\theta_i$ are
unramified), the hypothesis of \cref{p8:lv:thm:sph} (``$0\ne f\in V$ an Iwahori eigenvector for $\theta$ such that $V^{\lvI}\cap\lbspan(Gf)$ is finite-dimensional. Suppose the
$\theta_i$ are unramified and $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$''). In general the $\theta_i$ are tamely ramified, and \cref{p8:lb:cor:one} uses \cref{p8:thm:levels}(b)
at $k=0$, whose proof is the formal proof's index induction ending in \cref{p8:lv:cor:unr}. \cref{p8:lb:cor:one} is the case $g=1$ of the formal proof's label induction; the induction
steps use \cref{p8:lb:lem:elem}(b), (d) and the Shintani lift (\cref{p8:shl:thm:main}).
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:lb:rem:corr}
\Cref{p8:lb:thm:dict} compares the formal proof's functions with Green's; the formal proof does not make that comparison. \Cref{p8:lb:prop:typelabel} treats the untwisted case, while Part~VII's twist lemma supplies the case needed later. Its stated hypothesis $e_cy=y$ is stronger than the formal proof's $e_cy\ne0$; the argument also proves the latter version. The representation-theoretic hypotheses in \cref{p8:lb:prop:split,p8:lb:cor:one} are written out here.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\Nsig}{\mathrm N_\sigma}
\providecommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\providecommand{\tr}{\operatorname{tr}}
\newcommand{\gbGZ}{G_Z}
\newcommand{\gbGc}{G^{Z}}
\newcommand{\gbGZp}{G'_Z}
\newcommand{\gbGcp}{G'^{Z}}
\newcommand{\gbL}{\mathcal L}
\newcommand{\gbLE}{\mathcal L_E}
\newcommand{\gbNc}{N^{Z}}
\newcommand{\gbLs}{L'^{\sharp}}
\newcommand{\gbT}{\mathsf T}

\section{Level places: base change with an exceptional set, and the general descent}\label{p8:gbc:sec}

The step-field statements (ST1)--(ST3) of
\S\ref{p8:gbc:sec:step} are proved in \cref{p8:sf:sec}. This section proves
the general weak base change with a finite exceptional set $Z$, local
matching data above $Z$ as a hypothesis, prescribed eigenvalues, and the
image clause (\cref{p8:gbc:thm:wgen}), using
\cref{p8:bc:thm:tti,p8:gbc:prop:eigen,p8:gbc:lem:glue}. It also proves
that the three local clauses of finite type, jumps, and killing polynomials
descend from the base change to $E$ at every place, for every element of
$N_\chi$ and with an exceptional set
(\cref{p8:gbc:prop:restrict,p8:gbc:prop:desc}). Local matching data at the
level place are hypotheses of \cref{p8:gbc:thm:wgen}; their form for the
two local-data cases is \cref{p8:gbc:def:lmd}. Relative to the formal proof's route
(\cref{p8:gbc:rem:corr}), supported subgroups $G_Z$ replace abstract
retractions (\cref{p8:gbc:lem:retract}), product-function operators are
computed directly (\cref{p8:gbc:lem:product}), and the eigenvector
proposition uses finite sequences of generators.

\phantomsection\label{p8:gbc:sec:intro}

The level induction proves \cref{p8:thm:levels}(a), (b) by two inductions. Each step changes the field: a step
$E'/E$ of prime degree $p$ is chosen in which the level place $w$ (split over $\Ep$) has a single place $u$ above it; the form is base changed to $E'$
with prescribed local behaviour at $u$; the induction hypothesis is applied over $E'$; and the local clauses descend to $E$. This text supplies the
base change (as a theorem with local matching data at $u$ as hypothesis) and the descent.

The general weak base change is used in the odd-rank argument with $Z=\emptyset$, and in the two level inductions with $Z=\{w\}$. The Iwahori induction uses the local matching data of the pro-$p$ Iwahori subgroup and obtains an eigenform, weak base change away from $\{w\}$, and a local eigenvector. The Shintani induction uses no prescribed local eigenvalues and requires the image clause. In the Iwahori descent, the relevant element lies in the decomposition group but need not lie in inertia; in the label descent it is inertial. The level inductions require \cref{p8:or:prop:restrict} and the clause-by-clause descent in \cref{p8:gbc:sec:desc}; they do not require a generalisation of the gluing proposition or the descent of crystallinity from inertia.

\emph{Suppliers.} the twisted trace identity \cref{p8:bc:thm:tti}, used with $L\subsetneq K$ (so $c_0\ne1$ in general); the base-change level
\cref{p8:bc3:thm:level}, (BL1) for two sets of places; \cref{p8:wbc:sec}'s lemmas on split places, matched places, products and Hecke stability, used verbatim.
What changes relative to \cref{p8:wbc:sec} when $Z\ne\emptyset$ is listed in \cref{p8:gbc:rem:changes}.

\emph{Conventions.} $(E'/E,\mu)$ is a step (\cref{p8:bc:def:step}), $\sigma\ne1$ in $\Gal(E'/E)$, $p=[E':E]$; notation of \S\ref{p8:bc:sec:notation},
\S\ref{p8:bc3:sec:notation}, and \S\ref{p8:wbc:sec:hecke}: $G_f=G_f(E)$, $G'_f=G_f(E')$, $K_0(E)$, $K_0(E')$, $\bcm$, $\sigma$, $\Nsig$, the
idempotents $\epsilon_S$ and sets $T_S$, $\wbcK_u=\GL_n(\cO_u)$, $\wbcKl S$, $\wbcat hu$, $\wbcL{u,j}$, $T_{u,j}$, $D_{u,j}$. A form is an element of
$M=M_\lambda(E)$ or $M'=M_{\bcm\lambda}(E')$; for a subgroup $H$, $M^H$ is the space of $H$-fixed forms. Matched and step-unramified places are those of
\S\ref{p8:bc:sec:derive}. ``Spherical at $w$'' means fixed by $K_0(E)_w$ (\S\ref{p8:bc:sec:derive}).

\subsection{Local data above a finite set of places}\label{p8:gbc:sec:local}

Let $Z$ be a finite set of finite places of $E$, and $T_Z$ the set of places of $E'$ above $Z\cup\bar Z$; $T_Z$ is stable under conjugation and under
$\Gal(E'/E)$. Put
\[
\gbGZ=\{g\in G_f:g_v=1\text{ for }v\notin Z\cup\bar Z\},\qquad \gbGc=\{g\in G_f:g_v=1\text{ for }v\in Z\cup\bar Z\},
\]
and $\gbGZp$, $\gbGcp$ likewise in $G'_f$ with $T_Z$ in place of $Z\cup\bar Z$. By \S\ref{p8:bc3:sec:notation}, for $g\in G_f$ the element
$p_Z(g)=g_{Z\cup\bar Z}$ (components of $g$ on $Z\cup\bar Z$, $1$ elsewhere) lies in $\gbGZ$, and $g=p_Z(g)\cdot g'$ with $g'\in\gbGc$. Elements of
$\gbGZ$ commute with elements of $\gbGc$ (componentwise), so $G_f=\gbGZ\times\gbGc$ as groups and $p_Z\colon G_f\to\gbGZ$ is a homomorphism with
kernel $\gbGc$. Likewise $p'_Z\colon G'_f\to\gbGZp$, $g\mapsto g_{T_Z}$. Since $\bcm(g)_u$ is the image of $g_v$ for $v$ below $u$, and $\sigma$ maps the
component at $u$ to the component at $\sigma u$ (\cref{p8:wbc:sec}, proof of \cref{p8:wbc:lem:twist}),
\begin{equation}\label{p8:gbc:eq:proj}
p'_Z\circ\bcm=\bcm\circ p_Z,\qquad p'_Z\circ\sigma=\sigma\circ p'_Z,\qquad \bcm(\gbGZ)\subseteq\gbGZp,\qquad \bcm(\gbGc)\subseteq\gbGcp .
\end{equation}

\begin{lemma}[\NumberTag{ABS}\enspace Retractions]\label{p8:gbc:lem:retract}
Let $G$ be a group and $a\colon G\to G_f$, $r\colon G_f\to G$ homomorphisms such that $a(G)\subseteq\gbGZ$, $r\circ a=\mathrm{id}_G$ and
$\ker r=\gbGc$. Then $a$ is an isomorphism of $G$ onto $\gbGZ$, and $r=a^{-1}\circ p_Z$. The same holds over $E'$ with $T_Z$.
\end{lemma}
\begin{proof}
$a$ is injective since $r\circ a=\mathrm{id}$. Let $g\in\gbGZ$ and $h=g\cdot a(r(g))^{-1}$. Then $r(h)=r(g)r(g)^{-1}=1$, so $h\in\gbGc$; and $h\in\gbGZ$, as both
factors are. An element of $\gbGZ\cap\gbGc$ has all components $1$, so $h=1$ and $g=a(r(g))$. For $g\in G_f$, $g=p_Z(g)g'$ with $g'\in\gbGc=\ker r$, so
$r(g)=r(p_Z(g))=a^{-1}(p_Z(g))$.
\end{proof}

The formal proof uses abstract local groups and retractions. By the lemma we may take $G=\gbGZ$, $G'=\gbGZp$, $a$, $a'$ the inclusions, and $r=p_Z$, $r'=p'_Z$. The corresponding functions are transported by $F\mapsto F\circ a^{-1}$. In the level induction, $Z=\{w\}$ with $w$ split, $a=\wbcat{(\cdot)}w$, and $\gbGZ=\wbcat{\GL_n(E_w)}w$.

For a subgroup $L\subseteq\gbGZ$ and a function $F\colon\gbGZ\to\C$ that is invariant under $L$ on both sides and supported on finitely many cosets $hL$,
the \emph{local operator} on $M^L$ is
\begin{equation}\label{p8:gbc:eq:local}
T_F\psi=\sum_{h\in\gbGZ/L}F(h)\,R(h)\psi\qquad(\psi\in M^L).
\end{equation}
It is a finite sum, independent of the representatives (right invariance of $F$, $\psi$ fixed by $L$), and maps $M^L$ to itself (for $k\in L$,
$R(k)T_F\psi=\sum_hF(h)R(kh)\psi=\sum_hF(k^{-1}h)R(h)\psi=T_F\psi$ by left invariance). Over $E'$, $T'_{F'}$ on $M'^{L'}$ likewise.

\begin{definition}[Local matching data above $Z$]\label{p8:gbc:def:lmd}
Let $Z$ be finite and $\sigma\ne1$. \emph{Local matching data above $Z$ for $\sigma$} consist of subgroups $L\subseteq\gbGZ$, $L'\subseteq\gbGZp$, a set $J$,
a subset $P\subseteq J$, and functions $F_j\colon\gbGZ\to\C$, $F'_j\colon\gbGZp\to\C$ ($j\in J$), such that:
\begin{enumerate}[label=\textup{(LD\arabic*)}]
\item each $F_j$ is invariant under $L$ on both sides and supported on finitely many cosets $hL$; each $F'_j$ likewise for $L'$;
\item $\sigma(L')=L'$; $L=\{g\in\gbGZ:\bcm(g)\in L'\}$; and $\gbLs=(p'_Z)^{-1}(L')$ is open in $G'_f$;
\item there is a subgroup $K$ of $G'_f$ with $\gbLs\subseteq K\subseteq\wbcKl{T_Z}$ whose cocycles split above $Z$ (\cref{p8:bc3:def:matcheps}(c),
$\epsilon=\epsilon_Z$), such that for every $j\in P$ the pair $(F_j\circ p_Z,\ F'_j\circ p'_Z)$ is a matching pair above $Z$ at level $K$
(\cref{p8:bc3:def:matcheps}(b)).
\end{enumerate}
\end{definition}

The formal proof formulates local matching through abstract retractions and quantifies the automorphism existentially. Here \cref{p8:gbc:def:lmd} uses the projected local factors and fixes the automorphism. The two local-data constructions must establish this condition for $Z=\{w\}$, together with hypotheses (H1)--(H3) of \cref{p8:gbc:thm:wgen}.

\subsection{An eigenvector from a trace identity, with a base operator}\label{p8:gbc:sec:eigen}

All spaces are complex and finite-dimensional; $\wbcV Ac$ is the generalised eigenspace of \S\ref{p8:wbc:sec:eigen}.

\begin{proposition}[\NumberTag{LIN}\enspace Eigenvector with a base operator]\label{p8:gbc:prop:eigen}
Let $(A_a)_{a\in I}$ and $B$ be pairwise commuting operators on $V$; $(A'_b)_{b\in I'}$ pairwise commuting operators on $V'$ and $B'$ an operator on
$V'$ commuting with every $A'_b$; $\jmath\colon I\to I'$, $r\in\End(V')$ and $c\in\C^\times$, such that for every finite sequence $a_1,\dots,a_s$ in
$I$ ($s\ge0$)
\begin{equation}\label{p8:gbc:eq:seq}
\tr\bigl(A'_{\jmath(a_1)}\cdots A'_{\jmath(a_s)}B'\,r\,\big|\,V'\bigr)=c\,\tr\bigl(A_{a_1}\cdots A_{a_s}B\,\big|\,V\bigr).
\end{equation}
Let $\theta\colon I\to\C$, $\mathcal U=\bigcap_{a\in I}\wbcV{A_a}{\theta_a}$ (stable under $B$), and suppose $\tr(B|_{\mathcal U})\ne0$. Then there are
$w\in V'$ and $\Theta\colon I'\to\C$ such that $v=B'w\ne0$, $A'_bv=\Theta_bv$ for all $b\in I'$, $\Theta_{\jmath(a)}=\theta_a$ for $a\in I$, and
$\Theta_b=\Theta_{b'}$ whenever $rA'_b=A'_{b'}r$.
\end{proposition}
\begin{proof}
This is \cref{p8:wbc:prop:eigen} with the base pair $(B,B')$ in place of $(1,1)$; we write out the proof. Let $\mathcal S$ be the set of
$(x,y)\in\End(V)\times\End(V')$ such that $x$ commutes with every $A_a$ and with $B$, $y$ commutes with every $A'_b$ and with $B'$, and
$\tr(yW'B'r)=c\tr(xWB)$ for all $W=A_{a_1}\cdots A_{a_s}$, $W'=A'_{\jmath(a_1)}\cdots A'_{\jmath(a_s)}$. It is a linear subspace and contains $(1,1)$ by
\eqref{p8:gbc:eq:seq}.

\emph{Operators on $\mathcal S$.} $G_a(x,y)=(A_ax,A'_{\jmath(a)}y)$ maps $\mathcal S$ to $\mathcal S$: commutation is clear, and
$\tr(A'_{\jmath(a)}yW'B'r)=\tr(yA'_{\jmath(a)}W'B'r)=c\tr(xA_aWB)=c\tr(A_axWB)$, using \eqref{p8:gbc:eq:seq}'s set of sequences, which is stable under
prefixing $a$. For $b,b'\in I'$ with $rA'_b=A'_{b'}r$ let $H_{b,b'}(x,y)=(0,(A'_b-A'_{b'})y)$. Then $(A'_b-A'_{b'})y$ commutes with the $A'$ and with $B'$
($B'$ commutes with the $A'$), and for $Y=yW'B'$, which commutes with $A'_{b'}$, $\tr(A'_bYr)=\tr(YrA'_b)=\tr(YA'_{b'}r)=\tr(A'_{b'}Yr)$; so the trace
condition reads $0=c\tr(0)$. All $G_a$, $H_{b,b'}$ are left multiplications by pairwise commuting elements of $\End(V)\times\End(V')$.

\emph{A form.} If $(x,y)\in\mathcal S$, $x$ commutes with the $A_a$, so $x$ and $xB$ preserve $\mathcal U$; put $\tau(x,y)=\tr(xB|_{\mathcal U})$. Then
$\tau(1,1)=\tr(B|_{\mathcal U})\ne0$. By \cref{p8:wbc:lem:family}(b) there are $(x,y)\in\mathcal S$ with $\tau(x,y)\ne0$ and $\chi$ with
$(A_a-\chi_a)^Nx=0$, $(A'_{\jmath(a)}-\chi_a)^Ny=0$, $(-\chi_{b,b'})^Nx=0$, $((A'_b-A'_{b'})-\chi_{b,b'})^Ny=0$ for a large $N$.

\emph{The eigenvalues.} $x\ne0$, so $\chi_{b,b'}=0$. If $\chi_a\ne\theta_a$ for some $a$, then $xB(\mathcal U)\subseteq x(V)\cap\mathcal U\subseteq
\wbcV{A_a}{\chi_a}\cap\wbcV{A_a}{\theta_a}=0$ and $\tau(x,y)=0$; so $\chi_a=\theta_a$ for all $a$, and $x(V)\subseteq\mathcal U$. Hence $xB$ maps $V$ into
$\mathcal U$, and $\tr(xB|V)=\tr(xB|_{\mathcal U})=\tau(x,y)\ne0$. The empty sequence in the condition on $\mathcal S$ gives $\tr(yB'r)=c\tr(xB)\ne0$, so
$yB'\ne0$.

\emph{The eigenvector.} $yB'(V')\ne0$ is stable under every $A'_b$ ($y$ and $B'$ commute with them). By \cref{p8:wbc:lem:family}(a) it contains a common
eigenvector $v=yB'(w_0)$, $A'_bv=\Theta_bv$; as $y$ commutes with $B'$, $v=B'(yw_0)$, so $w=yw_0$ will do. As $v\in y(V')\subseteq
\wbcV{A'_{\jmath(a)}}{\theta_a}$, $\Theta_{\jmath(a)}=\theta_a$. If $rA'_b=A'_{b'}r$, then $(A'_b-A'_{b'})^Ny=0$ gives $(\Theta_b-\Theta_{b'})^Nv=0$.
\end{proof}

\subsection{The transfer level}\label{p8:gbc:sec:level}

\begin{lemma}[\NumberTag{ALG}\enspace Gluing of splittings]\label{p8:gbc:lem:glue}
Let $T$ be a $\sigma$-stable and conjugation-stable set of finite places of $E'$, $T^c$ its complement, and $K,N\subseteq G'_f$ subgroups such that $K$
contains every element whose components on $T$ are $1$, $N$ contains every element whose components off $T$ are $1$, the cocycles of $K$ split on
$\epsilon_T$, and those of $N$ split on $\epsilon_{T^c}=1-\epsilon_T$ (\cref{p8:bc3:def:matcheps}(c)). Then every $s\in K\cap N$ with $\Nsig(s)=1$ is
$s=k\,\sigma(k)^{-1}$ for some $k\in K\cap N$; that is, $K\cap N$ has property (CS) of \cref{p8:bc:thm:tti}.
\end{lemma}
\begin{proof}
By the splitting for $K$ there is $t\in K$ with components $1$ off $T$ and $(t^{-1}s\,\sigma(t))_v=1$ for $v\in T$; by that for $N$ there is $t'\in N$ with
components $1$ on $T$ and $(t'^{-1}s\,\sigma(t'))_v=1$ for $v\notin T$. Then $t\in N$ and $t'\in K$ by the hypotheses on $K$, $N$, so $k=tt'\in K\cap N$.
For $v\in T$: $\sigma(t')_v=\sigma(t'_{\sigma^{-1}v})=1$ ($T$ is $\sigma$-stable), $t'_v=1$, and $\sigma(t)_v=s_v^{-1}t_v$; so $\sigma(k)_v=s_v^{-1}t_v=(s^{-1}k)_v$.
For $v\notin T$ symmetrically $\sigma(k)_v=\sigma(t')_v=s_v^{-1}t'_v=(s^{-1}k)_v$. So $\sigma(k)=s^{-1}k$.
\end{proof}

\emph{Data for the rest of this section and the next.} Fix local matching data $(L,L',J,P,F,F')$ above $Z$ for $\sigma$ (\cref{p8:gbc:def:lmd}) with $K$
as in (LD3), a weight $\lambda$ and $f\in M$. Let $H$ be the stabiliser of $f$ in $G_f$ (open, $f$ being a form) and $(K_u)_u$ the subgroups of
\cref{p8:bc3:thm:level} for $H$; for a set $S$ of places of $E$, $L_S$ is as there. Put $S^Z$ for the set of finite places of $E$ not in $Z\cup\bar Z$ (so
$T_{S^Z}=T_Z^c$) and
\[
\gbNc=L_{S^Z}=\{g\in G'_f:g_u\in K_u\text{ for }u\notin T_Z\},\qquad \gbL=\gbLs\cap\gbNc,\]\[K_1=K\cap\gbNc,\qquad \gbLE=\bcm^{-1}(\gbL).
\]
Let $X$ be the set of finite places $w\notin Z\cup\bar Z$ of $E$ that are split and matched and such that $K_u=\wbcK_u$ for every $u$ above $w$ or $\bar w$;
$Y$ the set of finite places not in $Z\cup\bar Z\cup X\cup\bar X$; $X'$ the set of split places $u\notin T_Z$ of $E'$ with $K_0(E')_u\subseteq\gbL$.

\begin{lemma}[\NumberTag{ALG}\enspace The transfer level]\label{p8:gbc:lem:level}
The transfer level has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\gbL\subseteq K_1\subseteq K_0(E')$; $\gbL$ and $K_1$ are open; $\sigma(\gbL)=\gbL$; $K_1$ has property (CS) of \cref{p8:bc:thm:tti}. So $\gbL\subseteq K_1$
satisfy the hypotheses of \cref{p8:bc:thm:tti} (with $L:=\gbL$, $K:=K_1$), and $c_0=[K_1:\gbL]/[\bcm^{-1}(K_1):\gbLE]$ is a positive rational number.
\item $\gbL=L'\times(\gbL\cap\gbGcp)$ and $\gbLE=L\times(\gbLE\cap\gbGc)$, products of commuting subgroups; $\gbL\cap\gbGZp=L'$ and $\gbLE\cap\gbGZ=L$.
\item $T_Z$, $T_X$, $T_Y$ are disjoint with union the set of all finite places of $E'$; $\epsilon_Z$, $\epsilon_X$, $\epsilon_Y$ are pairwise orthogonal,
fixed by conjugation and by $\sigma$, with sum $1$; and $\gbNc=\wbcKl{T_X}\cap L_Y$.
\item $f$ is fixed by $\gbLE\cap\gbGc$.
\item An open subgroup $\mathcal J\subseteq K_0(E')$ containing $K_0(E')_u$ for a split $u$ is decomposed at $u$ (\cref{p8:wbc:def:dec}); likewise over $E$.
$\gbL$ is decomposed at every $u\in X'$, and $\gbLE$ at every $w\in X$; every place above a place of $X$ lies in $X'$; all but finitely many $u$ with $q_u$
prime lie in $X'$.
\item If $w\notin Z\cup\bar Z$ is step-unramified and $f$ is spherical at $w$, then $K_0(E')_u\subseteq\gbL$ for every $u$ above $w$; if moreover $w$ is
split and matched, then $w\in X$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\gbLs\subseteq K$ by (LD3), so $\gbL\subseteq K_1$. $K\subseteq\wbcKl{T_Z}$ and $K_u\subseteq\wbcK_u$, so $K_1\subseteq\wbcKl{T_Z}\cap\wbcKl{T_Z^c}=K_0(E')$.
$\gbLs$ is open (LD2), and $\gbNc\supseteq L_{S_{\rm all}}$ ($S_{\rm all}$ the set of all places), which is open (\cref{p8:bc3:thm:level}, last
assertion); so $\gbL$ is open, and so is $K_1\supseteq\gbL$. $\sigma(\gbLs)=\gbLs$ by (LD2) and \eqref{p8:gbc:eq:proj}; $\sigma(\gbNc)=\gbNc$ by
(BL1) for $S^Z$. (CS) for $K_1$: \cref{p8:gbc:lem:glue} with $T=T_Z$, $N=\gbNc$. Its hypotheses: $K\supseteq\gbLs\supseteq\gbGcp=\ker p'_Z$, the elements
with components $1$ on $T_Z$; $\gbNc$ contains every element with components $1$ off $T_Z$ (its condition is only off $T_Z$); the cocycles of $K$ split on
$\epsilon_Z$ (LD3), those of $\gbNc=L_{S^Z}$ on $\epsilon_{S^Z}=1-\epsilon_Z$ (BL1). The indices are finite and positive by \cref{p8:bc:lem:finite}.

(b) Let $k\in\gbL$, $k=k_Zk^Z$ with $k_Z=p'_Z(k)\in L'$, $k^Z\in\gbGcp$. Then $k^Z\in\gbLs$ ($p'_Z(k^Z)=1$) and $k^Z\in\gbNc$ (it has the components of $k$ off
$T_Z$); and $L'\subseteq\gbL$, since $L'\subseteq\gbLs$ and an element of $\gbGZp$ has components $1$ off $T_Z$. An element of $\gbL\cap\gbGZp$ equals its image
under $p'_Z$, which lies in $L'$. Over $E$: $\gbLE=\bcm^{-1}(\gbLs)\cap\bcm^{-1}(\gbNc)$, and $\bcm^{-1}(\gbLs)=p_Z^{-1}(L)$ by \eqref{p8:gbc:eq:proj} and
(LD2); the same argument applies.

(c) $Y=\bar Y$, and $Z\cup\bar Z$, $X\cup\bar X$, $Y$ partition the finite places of $E$; so $T_Z$, $T_X$, $T_Y$ partition those of $E'$. The idempotents are
fixed by conjugation and $\sigma$ (\S\ref{p8:bc3:sec:notation}). For $u\in T_X$, $K_u=\wbcK_u$ by the definition of $X$; so the condition defining
$\gbNc$ is $g_u\in\wbcK_u$ on $T_X$ and $g_u\in K_u$ on $T_Y$.

(d) Let $g\in\gbLE\cap\gbGc$. Then $\bcm(g)_u\in K_u$ for $u\notin T_Z$ ($\bcm(g)\in\gbNc$), and $\bcm(g)_u=1\in K_u$ for $u\in T_Z$ ($g\in\gbGc$). By (BL2),
$g\in H$.

(e) Let $k\in\mathcal J$. Then $k_u\in\wbcK_u$, $\wbcat{(k_u)}u\in K_0(E')_u\subseteq\mathcal J$, and $k'=(\wbcat{(k_u)}u)^{-1}k\in\mathcal J$ has components $1$ at
$u,\bar u$; this is \cref{p8:wbc:def:dec}. For $u\in X'$ this applies to $\gbL$ (open, $\subseteq K_0(E')$ by (a)). For $w\in X$: $\bcm(K_0(E)_w)$ consists of
elements with integral components above $w,\bar w$ and $1$ elsewhere; they lie in $\gbLs$ (components $1$ on $T_Z$, as $w\notin Z\cup\bar Z$) and in $\gbNc$
($K_u=\wbcK_u$ above $w,\bar w$); so $K_0(E)_w\subseteq\gbLE$, and $\gbLE$ is open (preimage of an open subgroup) and contained in $K_0(E)$. If $u$ lies above
$w\in X$: $u$ is split (\cref{p8:wbc:lem:matched}(c)), $u\notin T_Z$, and $K_0(E')_u\subseteq\gbL$ (as for $\bcm(K_0(E)_w)$). Finally $\gbL$ contains
$\{g\in K_0(E'):g\equiv1\bmod N_0\}$ for some integer $N_0\ge1$ (\S\ref{p8:bc3:sec:notation}); for $u$ with $u\nmid N_0$ (then also $\bar u\nmid N_0$),
$K_0(E')_u$ lies in this group. All but finitely many $u$ with $q_u$ prime are split (\cref{p8:or:lem:primenorm} for $E'$), not in the finite set $T_Z$, and
prime to $N_0$.

(f) $K_0(E)_w\subseteq H$, so $K_u=\wbcK_u$ for $u$ above $w$ or $\bar w$ by (BL3). Then $K_0(E')_u$ lies in $\gbNc$, and in $\gbLs$ since $u,\bar u\notin T_Z$.
If $w$ is split and matched, $w\in X$ by definition.
\end{proof}

\subsection{Product functions and their operators}\label{p8:gbc:sec:prod}

Make a one-sided choice $\mathcal T,\mathcal V,\mathcal A,U$ for $X$ (\cref{p8:wbc:def:oneside}), and let $\mathcal F$ be the set of functions
$F_{\mathbf w}=\wbcL{U(w_1),j_1}\cdots\wbcL{U(w_r),j_r}\one_{\wbcKl{\mathcal V}}$, $\mathbf w=((w_1,j_1),\dots,(w_r,j_r))$ a finite sequence in
$X\times\{0,\dots,n\}$, as in \cref{p8:wbc:sec}, Step~3 of the proof of \cref{p8:wbc:thm:weakbc}. For $k\in J$ and $\mathbf w$ put
\[
\Phi_{k,\mathbf w}=(F'_k\circ p'_Z)\cdot\one_{\wbcKl{\mathcal A}}\,F_{\mathbf w}\,\one_{L_Y},\qquad
f_{k,\mathbf w}=(F_k\circ p_Z)\cdot(F_{\mathbf w}\circ\bcm)\cdot(\one_{L_Y}\circ\bcm).
\]
On $M^{\gbLE}$ let $T_{\mathbf w}=T_{w_1,j_1}\cdots T_{w_r,j_r}$, and on $M'^{\gbL}$ let $T'_{\mathbf w}=T_{U(w_1),j_1}\cdots T_{U(w_r),j_r}$ (defined by
\cref{p8:wbc:lem:hecke}(b) and \cref{p8:gbc:lem:level}(e)).

\begin{lemma}[\NumberTag{AUT}\enspace Product functions]\label{p8:gbc:lem:product}
Let $k\in J$ and $\mathbf w$ as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Phi_{k,\mathbf w}$ is a test function at level $\gbL$ and $f_{k,\mathbf w}$ one at level $\gbLE$ (invariant on both sides, finitely many cosets; \cref{p8:bc:sec},
\S\ref{p8:bc:sec:notation}), and on $M'^{\gbL}$, resp.\ $M^{\gbLE}$,
\[
T_{\Phi_{k,\mathbf w}}=T'_{\mathbf w}\circ T'_{F'_k},\qquad T_{f_{k,\mathbf w}}=T_{\mathbf w}\circ T_{F_k}.
\]
\item If $k\in P$, $(f_{k,\mathbf w},\Phi_{k,\mathbf w})$ is a matching pair at level $K_1$ (\cref{p8:bc:def:match}).
\end{enumerate}
\end{lemma}
\begin{proof}
(b) By (LD3), $(F_k\circ p_Z,F'_k\circ p'_Z)$ is a matching pair on $\epsilon_Z$ at level $K$. By \cref{p8:wbc:prop:match} (for $F=F_{\mathbf w}$,
bi-$\wbcKl{\mathcal V}$-invariant by \cref{p8:wbc:lem:stable}(a) and induction), $(F_{\mathbf w}\circ\bcm,\one_{\wbcKl{\mathcal A}}F_{\mathbf w})$ is one on
$\epsilon_X$ at level $\wbcKl{T_X}$; by (BL1) for $Y$, $(\one_{L_Y}\circ\bcm,\one_{L_Y})$ is one on $\epsilon_Y$ at level $L_Y$. By
\cref{p8:wbc:lem:product} (twice; the idempotents are as in \cref{p8:gbc:lem:level}(c)) the product is a matching pair on $\epsilon_Z+\epsilon_X+\epsilon_Y=1$
at level $K\cap\wbcKl{T_X}\cap L_Y=K\cap\gbNc=K_1$, and on $1$ \cref{p8:bc3:def:matcheps} is \cref{p8:bc:def:match}.

(a) \emph{Invariance.} $F'_k\circ p'_Z$ is invariant on both sides under $\gbLs\supseteq\gbL$ ($p'_Z$ is a homomorphism, $F'_k$ is bi-$L'$-invariant);
$\one_{\wbcKl{\mathcal A}}F_{\mathbf w}\one_{L_Y}$ under $\wbcKl{\mathcal A}\cap\wbcKl{\mathcal V}\cap L_Y=\gbNc\supseteq\gbL$ (\cref{p8:wbc:lem:stable}(a)). Over $E$ likewise:
$F_k\circ p_Z$ under $p_Z^{-1}(L)\supseteq\gbLE$, and $(F_{\mathbf w}\circ\bcm)(\one_{L_Y}\circ\bcm)$ under $\bcm^{-1}(\gbNc)\supseteq\gbLE$.

\emph{The case $r=0$.} Then $\one_{\wbcKl{\mathcal A}}\one_{\wbcKl{\mathcal V}}\one_{L_Y}=\one_{\gbNc}$ (\cref{p8:gbc:lem:level}(c),
$\wbcKl{T_X}=\wbcKl{\mathcal V}\cap\wbcKl{\mathcal A}$), so $\Phi_{k,()}=(F'_k\circ p'_Z)\one_{\gbNc}$. Let $F'_k$ be supported on $\bigcup_{i\le m}y_iL'$,
$y_i\in\gbGZp$. If $\Phi_{k,()}(h)\ne0$, write $h=h_Zh^Z$ with $h_Z=p'_Z(h)\in y_iL'$ for some $i$ and $h^Z\in\gbGcp$; $h^Z$ has the components of $h$ off
$T_Z$, so $h^Z\in\gbNc$, and $h^Z\in\gbLs$; thus $h^Z\in\gbL$ and $h\in y_iL'\gbL=y_i\gbL$ (\cref{p8:gbc:lem:level}(b)). So $\Phi_{k,()}$ is supported on
finitely many cosets of $\gbL$. Two elements $y,y'\in\gbGZp$ give the same coset $y\gbL$ iff $y^{-1}y'\in\gbL\cap\gbGZp=L'$; so $y L'\mapsto y\gbL$ is an
injection of $\gbGZp/L'$ into $G'_f/\gbL$ whose image contains every coset on which $\Phi_{k,()}$ is not $0$; and for $y\in\gbGZp$,
$\Phi_{k,()}(y)=F'_k(y)$ ($y\in\gbNc$). Hence, for $\psi\in M'^{\gbL}$, by \eqref{p8:bc:eq:hecke},
$T_{\Phi_{k,()}}\psi=\sum_{y\in\gbGZp/L'}F'_k(y)R(y)\psi=T'_{F'_k}\psi$. Over $E$: $(\one_{\wbcKl{\mathcal V}}\circ\bcm)(\one_{L_Y}\circ\bcm)=\one_{\bcm^{-1}(\gbNc)}$
(\cref{p8:wbc:sec}, Step~4: $\bcm(g)\in\wbcKl{\mathcal V}$ iff $\bcm(g)\in\wbcKl{T_X}$), and the same argument, with $\gbLE\cap\gbGZ=L$ (\cref{p8:gbc:lem:level}(b)) and
$\bcm(\gbGZ)\subseteq\gbGZp$ (so that elements of $\gbGZ$ lie in $\bcm^{-1}(\gbNc)$), gives $T_{f_{k,()}}=T_{F_k}$ on $M^{\gbLE}$.

\emph{Induction.} Let $\mathbf w=((w,j),\mathbf w')$ and $u=U(w)$. The elements $\wbcat hu$ have components $1$ on $T_Z$ ($u\notin T_Z$), so
$(F'_k\circ p'_Z)((\wbcat hu)^{-1}x)=(F'_k\circ p'_Z)(x)$, and $\wbcL{u,j}(\Phi_{k,\mathbf w'})=(F'_k\circ p'_Z)\cdot\wbcL{u,j}(\one_{\wbcKl{\mathcal A}}F_{\mathbf
w'}\one_{L_Y})=\Phi_{k,\mathbf w}$, the second equality being \cref{p8:wbc:lem:stable}(b) with $C=L_Y$ and $C=\wbcKl{\mathcal A}$). Likewise
$p_Z(\wbcat hw)=1$ ($w\notin Z\cup\bar Z$), so $(F_k\circ p_Z)((\wbcat hw)^{-1}x)=(F_k\circ p_Z)(x)$, and
$\wbcL{w,j}(f_{k,\mathbf w'})=f_{k,\mathbf w}$ by \cref{p8:wbc:sec}, Step~4 (\cref{p8:wbc:lem:stable}(c)). By \cref{p8:wbc:lem:hecke}(b), with $\gbL$ decomposed at $u$ and
$\gbLE$ at $w$ (\cref{p8:gbc:lem:level}(e)), $\Phi_{k,\mathbf w}$ and $f_{k,\mathbf w}$ are test functions at the respective levels, and
$T_{\Phi_{k,\mathbf w}}=T_{u,j}T_{\Phi_{k,\mathbf w'}}$, $T_{f_{k,\mathbf w}}=T_{w,j}T_{f_{k,\mathbf w'}}$.
\end{proof}

\subsection{The weak base change with an exceptional set}\label{p8:gbc:sec:thm}

\begin{theorem}[\NumberTag{AUT}\enspace (W-gen): weak base change with local data]\label{p8:gbc:thm:wgen}
Let $(E'/E,\mu)$ be a step, $\lambda$ a weight of $E$, $f\in M=M_\lambda(E)$, $Z$ a finite set of finite places of $E$, $\sigma\ne1$ in $\Gal(E'/E)$, and
$(L,L',J,P,F,F')$ local matching data above $Z$ for $\sigma$ (\cref{p8:gbc:def:lmd}). Let $\iota$ be a set, $o\colon\iota\to J$, $\theta\colon\iota\to\C$ and
$j_0\in P$, and assume:
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item for all $i,j\in J$, $T_{F_i}$ and $T_{F_j}$ commute on $M^L$, and $T'_{F'_i}$ and $T'_{F'_j}$ commute on $M'^{L'}$;
\item for every $i\in\iota$ and $j\in P$ there is $k\in P$ with $T_{F_{o(i)}}T_{F_j}=T_{F_k}$ on $M^L$ and $T'_{F'_{o(i)}}T'_{F'_j}=T'_{F'_k}$ on $M'^{L'}$;
\item let $\mathcal Y$ be the set of $x\in M^L$ such that for every $i\in\iota$, $(T_{F_{o(i)}}-\theta_i)^Nx=0$ for some $N$. For every subspace $W\subseteq M$
stable under $R(\gbGZ)$ with $f\in W$, such that $\mathcal Y\cap W$ is finite-dimensional and stable under $T_{F_{j_0}}$:
$\tr\bigl(T_{F_{j_0}}\big|\,\mathcal Y\cap W\bigr)\ne0$.
\end{enumerate}
Then there are $g\in M'=M_{\bcm\lambda}(E')$ and polynomials $(H_u)_u$ indexed by the finite places of $E'$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g$ is an eigenform with system $H$ (\cref{p8:or:def:eig}): $g\ne0$, and for all but finitely many finite places $u$ with $q_u$ prime, $u$ is split and
$g$ is spherical at $u$ with Hecke polynomial $H_u$;
\item $g$ is a weak base change of $f$ off $Z$: for every finite place $w\notin Z\cup\bar Z$ of $E$ and every place $u$ of $E'$ above $w$, if $w$ is
step-unramified and $f$ is spherical at $w$, then $g$ is spherical at $u$; and if $w$ is matched and split, then for every Hecke polynomial $Q$ of $f$ at $w$,
$u$ is split and $Q$ is a Hecke polynomial of $g$ at $u$;
\item $g\in M'^{L'}$ and $T'_{F'_{o(i)}}g=\theta_ig$ for every $i\in\iota$;
\item $g=T'_{F'_{j_0}}v$ for some $v\in M'^{L'}$.
\end{enumerate}
\end{theorem}
(the formal proof's statement carries the hypothesis that $E'$ contains a primitive $5040$-th root of unity; it holds since $E\subset E'$; the formal proof uses it only to see that
places of prime norm are split , where the proof
below uses \cref{p8:or:lem:primenorm}, as in \cref{p8:wbc:sec}. (H3) implies $f\ne0$: for $f=0$ take $W=0$.) For $Z=\emptyset$ ($\gbGZ=\{1\}$, $L=L'=\{1\}$, $J=P=\{j_0\}$, $F=F'=1$, $\iota=\emptyset$, $K=G'_f$) the
theorem contains \cref{p8:wbc:thm:weakbc} for $f\ne0$ ((H3) holds as
$\tr(\mathrm{id}|W)=\dim W\neq0$ for $W\ni f\ne0$).

\begin{proof}
Use the notation of \S\S\ref{p8:gbc:sec:level}, \ref{p8:gbc:sec:prod} for the given data; let $t$ be the operator of \cref{p8:bc:thm:tti} on $M'$.
Put $V=M^{\gbLE}$ and $V'=M'^{\gbL}$; they are finite-dimensional (\cref{p8:bc:prop:twtrace}(b)), and $V\subseteq M^L$, $V'\subseteq M'^{L'}$ since
$L\subseteq\gbLE$, $L'\subseteq\gbL$ (\cref{p8:gbc:lem:level}(b)).

\emph{Step 1 (the operators).} The local operators preserve $V$: for $\psi\in V$ and $k=k_Zk^Z\in\gbLE$ (\cref{p8:gbc:lem:level}(b)), $k^Z\in\gbGc$ commutes with
$\gbGZ$, so $R(k)T_{F_j}\psi=\sum_hF_j(h)R(k_Zh)R(k^Z)\psi=T_{F_j}\psi$ by left $L$-invariance of $F_j$. Likewise $T'_{F'_j}$ preserves $V'$. For $w\in X$ and
$0\le i\le n$, $T_{w,i}$ preserves $V$ and the $T_{w,i}$ commute (\cref{p8:wbc:lem:hecke}(b), \cref{p8:wbc:lem:comm}, \cref{p8:gbc:lem:level}(e)); likewise
$T_{u,i}$ ($u\in X'$) on $V'$. A local operator commutes with $T_{w,i}$, $w\in X$: $T_{w,i}$ is a finite sum of operators $R(\wbcat hw)$, and $\wbcat hw\in\gbGc$
($w\notin Z\cup\bar Z$) commutes with $\gbGZ$. The local operators commute among themselves on $V\subseteq M^L$ by (H1). The same holds over $E'$.

\emph{Step 2 (generators).} Let $\mathrm{Eig}$ be the set of $((w,i),c)$ with $w\in X$, $0\le i\le n$, $c\in\C$, such that $f$ is spherical at $w$ and
$T_{w,i}f=cf$. Let $I=\iota\sqcup\mathrm{Eig}$, with $A_i=T_{F_{o(i)}}|_V$, $\theta_i$ as given ($i\in\iota$), and $A_{((w,i),c)}=T_{w,i}|_V$,
$\theta_{((w,i),c)}=c$; $B=T_{F_{j_0}}|_V$. Let $I'=J\sqcup(X'\times\{0,\dots,n\})$ with $A'_j=T'_{F'_j}|_{V'}$, $A'_{(u,i)}=T_{u,i}|_{V'}$;
$B'=T'_{F'_{j_0}}|_{V'}$; $\jmath(i)=o(i)$, $\jmath((w,i),c)=(U(w),i)$ (in $I'$ by \cref{p8:gbc:lem:level}(e)); $r=t|_{V'}$ (\cref{p8:bc:thm:tti}(a)). By
Step~1 these families commute and $B$, $B'$ commute with them.

\emph{Step 3 (the trace identity on sequences).} We show: for every finite sequence $a_1,\dots,a_s$ in $I$ there are $k\in P$ and $\mathbf w$ with
$A_{a_1}\cdots A_{a_s}B=T_{f_{k,\mathbf w}}|_V$ and $A'_{\jmath(a_1)}\cdots A'_{\jmath(a_s)}B'=T_{\Phi_{k,\mathbf w}}|_{V'}$. For $s=0$ take $k=j_0$,
$\mathbf w=()$ (\cref{p8:gbc:lem:product}(a)). If it holds for $(a_2,\dots,a_s)$ with $(k,\mathbf w)$, then by \cref{p8:gbc:lem:product}(a) and Step~1 the two
products are $A_{a_1}T_{\mathbf w}T_{F_k}$ and $A'_{\jmath(a_1)}T'_{\mathbf w}T'_{F'_k}$. If $a_1=i\in\iota$: by commutativity these are
$T_{\mathbf w}T_{F_{o(i)}}T_{F_k}$ and $T'_{\mathbf w}T'_{F'_{o(i)}}T'_{F'_k}$, and (H2), applied to the vectors of $V\subseteq M^L$ and of $V'\subseteq M'^{L'}$, gives one
$k'\in P$ for which they equal $T_{\mathbf w}T_{F_{k'}}$ and $T'_{\mathbf w}T'_{F'_{k'}}$. If $a_1=((w,i),c)$: the
products are $T_{((w,i),\mathbf w)}T_{F_k}$ and $T'_{((w,i),\mathbf w)}T'_{F'_k}$. In both cases \cref{p8:gbc:lem:product}(a) gives the claim
for $(a_1,\dots,a_s)$. Now let $a_1,\dots,a_s$ be any sequence and $(k,\mathbf w)$ as in the claim ($k\in P$). By \cref{p8:gbc:lem:product}(b) and
\cref{p8:bc:thm:tti}(b) (with $L:=\gbL$, $K:=K_1$, \cref{p8:gbc:lem:level}(a); the test functions are invariant on both sides,
\cref{p8:gbc:lem:product}(a)),
\[
\tr\bigl(A'_{\jmath(a_1)}\cdots A'_{\jmath(a_s)}B'\,r\,\big|\,V'\bigr)=\tr\bigl(T_{\Phi_{k,\mathbf w}}t\,\big|\,V'\bigr)=c_0\,\tr\bigl(T_{f_{k,\mathbf w}}\big|\,V\bigr)
=c_0\,\tr\bigl(A_{a_1}\cdots A_{a_s}B\,\big|\,V\bigr),
\]
which is \eqref{p8:gbc:eq:seq} with $c=c_0\ne0$.

\emph{Step 4 (the non-vanishing trace).} Let $\mathcal U=\bigcap_{a\in I}\wbcV{A_a}{\theta_a}\subseteq V$. Let $W_0$ be the set of $x\in M$ fixed by
$\gbLE\cap\gbGc$ such that $(T_{w,i}-c)^Nx=0$ for some $N$, for every $((w,i),c)\in\mathrm{Eig}$; here $x$ is spherical at $w$, as $K_0(E)_w\subseteq\gbLE\cap\gbGc$
(proof of \cref{p8:gbc:lem:level}(e)), and $T_{w,i}$ preserves the space of vectors fixed by $\gbLE\cap\gbGc$ (the computation of \cref{p8:wbc:sec}'s
\cref{p8:wbc:lem:hecke}(b) uses only that $k=\wbcat{h_0}wk'$ with $k'$ in the group and trivial at $w,\bar w$, which holds as in
\cref{p8:gbc:lem:level}(e)). $W_0$ is a subspace, stable under $R(\gbGZ)$: $\gbGZ$ commutes with $\gbGc$ and with every $T_{w,i}$ (Step~1). $f\in W_0$ by
\cref{p8:gbc:lem:level}(d) and the definition of $\mathrm{Eig}$. By \cref{p8:gbc:lem:level}(b), a vector is fixed by $\gbLE$ iff it is fixed by $L$ and by
$\gbLE\cap\gbGc$; so $\mathcal Y\cap W_0=\mathcal U$ (both are the vectors of $V$ in all the generalised eigenspaces), which is finite-dimensional and stable
under $T_{F_{j_0}}$ ($T_{F_{j_0}}$ preserves $V$ and commutes with the generators). By (H3), $\tr(B|_{\mathcal U})\ne0$.

\emph{Step 5 (the eigenvector).} \Cref{p8:gbc:prop:eigen} gives $w_1\in V'$ and $\Theta\colon I'\to\C$ with $g:=B'w_1\ne0$, $A'_bg=\Theta_bg$ for $b\in I'$,
$\Theta_{o(i)}=\theta_i$, $\Theta_{(U(w),i)}=c$ for $((w,i),c)\in\mathrm{Eig}$, and $\Theta_b=\Theta_{b'}$ whenever $tA'_b=A'_{b'}t$ on $V'$. This gives (c) and
(d) with $v=w_1\in V'\subseteq M'^{L'}$ ($g\in V'\subseteq M'^{L'}$).

\emph{Step 6 (all places above $w\in X$).} As in \cref{p8:wbc:sec}, Step~6: for $v$ above $w\in X$, $v,\sigma v\in X'$, $\gbL$ is decomposed at both and $\sigma(\gbL)=\gbL$, so
$tT_{v,i}=T_{\sigma v,i}t$ on $V'$ (\cref{p8:wbc:lem:twist}) and $\Theta_{(v,i)}=\Theta_{(\sigma v,i)}$; by \cref{p8:wbc:lem:matched}(a) and induction,
$\Theta_{(u,i)}=\Theta_{(U(w),i)}$ for every $u$ above $w$.

\emph{Step 7 (conclusion).} For $u\in X'$, $g$ is spherical at $u$ ($g\in M'^{\gbL}$, $K_0(E')_u\subseteq\gbL$) with $T_{u,i}g=\Theta_{(u,i)}g$; put
$H_u=\sum_{i=0}^n(-1)^iq_u^{i(i-1)/2}\Theta_{(u,i)}X^{n-i}$, and $H_u=0$ for $u\notin X'$. (a) follows from \cref{p8:gbc:lem:level}(e). (b) Let $w\notin Z\cup\bar Z$
and $u$ above $w$. If $w$ is step-unramified and $f$ spherical at $w$, $K_0(E')_u\subseteq\gbL$ (\cref{p8:gbc:lem:level}(f)) and $g$ is spherical at $u$. If $w$ is
matched and split and $Q=\sum_i(-1)^iq_w^{i(i-1)/2}t_iX^{n-i}$ is a Hecke polynomial of $f$ at $w$ ($f$ spherical at $w$, $T_{w,i}f=t_if$), then $w$ is
step-unramified (\cref{p8:wbc:lem:matched}(c)), so $w\in X$ (\cref{p8:gbc:lem:level}(f)), $((w,i),t_i)\in\mathrm{Eig}$, $u$ is split and in $X'$, $q_u=q_w$,
and $T_{u,i}g=\Theta_{(U(w),i)}g=t_ig$ by Step~6. So $Q$ is the Hecke polynomial of $g$ at $u$.
\end{proof}

\begin{remark}[What changes relative to \cref{p8:wbc:sec} when $Z\neq\emptyset$]\label{p8:gbc:rem:changes}
(1) \emph{Level.} \cref{p8:wbc:sec}'s level $N$ (all places) becomes $\gbL=\gbLs\cap\gbNc$, the local level above $Z$ times \cref{p8:bc3:sec}'s level off $Z$, inside
$K_1=K\cap\gbNc$; \cref{p8:bc:sec}'s identity is used with $L\ne K$, so $c_0=[K_1:\gbL]/[\bcm^{-1}(K_1):\gbLE]$, which need not be $1$. (CS) for $K_1$ needs the gluing
\cref{p8:gbc:lem:glue} of the splitting above $Z$ (local data) with (BL1) off $Z$. (2) \emph{Test functions above $Z$.} The functions are products with the local
functions $F_k\circ p_Z$, $F'_k\circ p'_Z$; the product splits the operator (\cref{p8:gbc:lem:product}), and the matching pair is a product of three
(above $Z$, $X$, $Y$). (3) \emph{The form need not be fixed by the level.} $f$ is fixed only by $\gbLE\cap\gbGc$; the non-vanishing of the trace is
hypothesis (H3), applied to the $\gbGZ$-stable space $W_0$ (Step~4), instead of $f\in\mathcal U$. (4) \emph{Eigenvector.} The base pair is
$(T_{F_{j_0}},T'_{F'_{j_0}})$ instead of $(1,1)$ (\cref{p8:gbc:prop:eigen}); this gives the image clause (d). (5) Places of $Z\cup\bar Z$ are excluded
from $X$, $Y$, and from (b).
\end{remark}

\subsection{The general descent}\label{p8:gbc:sec:desc}

Notation of \S\ref{p8:or:sec:setting}: $\chi$ is a character of $G_E$, $U_\chi$, $N_\chi$, $E'_\chi$, $\mu_\chi$; $E$ has CM type $\Phi$ and contains a
primitive $5040$-th root of unity. In the level induction, the step character is $\nu$, and its field, kernel and idele character are $E'_\nu$, $N_\nu$, $\mu_\nu$.

\emph{Local clauses} (\cref{p8:thm:levels}). Let $\rho\colon G_L\to\GL_a(\Qlbar)$, $L\in\{E,E'\}$, and $B$ a place of
$\Qbar$ above a finite place $x$ of $L$. $\rho$ is \emph{of finite type at $B$} if: when $x\nmid\ell$, $\rho$ is trivial on $I_B(L)\cap N_0$ for an open
neighbourhood $N_0$ of $1$ in $G_L$; when $x\mid\ell$, $\rho$ is potentially crystalline at $(B,e,j)$ for every local datum. For $s\in G_L$ and
$Q\in\Qlbar[X]$, $Q$ \emph{kills $s$ at $B$} if: when $x\nmid\ell$, $Q(\rho(s))=0$; when $x\mid\ell$, for every local datum $(e,j)$ at $B$ and every Weil pair
$(s,m)$ of $(D_B(L),j)$ (so $s\in D_B(L)$), $Q$ kills $(s,m)$. ``$\rho$ has the jumps $J$ at $B$'' is as in \cref{p8:thm:main}(ii)(b).

\begin{proposition}[\NumberTag{AUT}\,\CombinatoricsTag{COMB}\enspace Restriction to $N_\chi$, with an exceptional set]\label{p8:gbc:prop:restrict}
\Cref{p8:or:prop:restrict} holds with its second hypothesis replaced by: \emph{for some finite set $Z$ of finite places of $E$, for every split matched
$w\notin Z\cup\bar Z$, every Hecke polynomial of $f$ at $w$ is a Hecke polynomial of $F$ at every place above $w$} (as in \cref{p8:gbc:thm:wgen}(b)).
\end{proposition}
\begin{proof}
\cref{p8:or:sec}'s proof, with one change: the set $\mathcal Y$ there is replaced by its subset $\mathcal Y_Z$ of data at places $w\notin Z\cup\bar Z$. $\mathcal Y_Z\in\Fm(E)$ by
\cref{p8:lem:filter}(a), (c) ($Z\cup\bar Z$ is finite). For a datum $(w,B,\varphi)\in\mathcal X\cap\mathcal Y_Z$ with $\varphi\in N$, $w$ is split and matched
(as there) and $w\notin Z\cup\bar Z$, so the modified hypothesis gives what \cref{p8:or:sec}'s second bullet uses; the rest is verbatim.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\,\NumberTag{ALG}\,\CombinatoricsTag{COMB}\enspace Descent of the local clauses, general form]\label{p8:gbc:prop:desc}
Let $\chi$ be a character such that $(E'/E,\mu_\chi)$ is a step, $E'=E'_\chi$ carrying a CM type over $\Phi$, $N=N_\chi$. Let $f$ be an eigenform of weight $\lambda$
on $I_a$ over $E$ with system $P$ and $F$ an eigenform of weight $\bcm\lambda$ on $I_a$ over $E'$ with system $P'$, such that $F$ is a weak base change of $f$
off a finite set $Z$ (\cref{p8:gbc:thm:wgen}(b)); let $r'$ be attached to $P'$ over $E'$ and $r$ attached to $P$ over $E$. Let $B$ be a place of $\Qbar$ above a
finite place $w$ of $E$, $u=B\cap E'$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $r'$ is of finite type at $B$, so is $r$;
\item if $w\mid\ell$, then for every weight $\kappa$ of $E$ and every rank $m\ge1$: if $r'$ has the jumps $J_{\sigma'}(\bcm\kappa)$ at $B$ (formed in rank $m$ over $E'$), then $r$ has the
jumps $J_\sigma(\kappa)$ at $B$ (formed in rank $m$ over $E$);
\item for every $s\in N$ and $Q\in\Qlbar[X]$: if $Q$ kills $s$ at $B$ for $r'$, then $Q$ kills $s$ at $B$ for $r$.
\end{enumerate}
No condition is imposed on $w$, $Z$ or $B$; in particular $w$ may lie in $Z$, and $D_B(E)\not\subseteq U_\chi$ is allowed.
\end{proposition}
\begin{proof}
\emph{The intertwiner.} By \cref{p8:gbc:prop:restrict}, $r'|_N$ is attached to $P$ on $N$; so is $r|_N$ (remark after \cref{p8:or:def:attN}). By
\cref{p8:or:lem:conj} there is $Z_0\in\GL_a(\Qlbar)$ with $r'(g)Z_0=Z_0r(g)$ for all $g\in N$. Put $\Gamma'=D_B(E)\cap N$; it is open in $D_B(E)$, and
$\Gamma'\subseteq D_B(E')=D_B(E)\cap G_{E'}$ since $N\subseteq U_\chi=G_{E'}$ (\S\ref{p8:or:sec:setting}).

(i), $w\nmid\ell$ (then $u\nmid\ell$). Let $N'_0$ be an open neighbourhood of $1$ in $G_{E'}$ with $r'$ trivial on $I_B(E')\cap N'_0$. $N_0=N\cap N'_0$ is an open
neighbourhood of $1$ in $G_E$ ($G_{E'}$ is open in $G_E$). For $s\in I_B(E)\cap N_0$: $s\in G_{E'}$, so $s\in I_B(E')=I_B(E)\cap G_{E'}$, $r'(s)=1$, and
$r(s)=Z_0^{-1}r'(s)Z_0=1$.

(i), $w\mid\ell$. Let $(e,j)$ be a local datum at $B$ for $E$; then $(e,j')$, $j'=j|_{D_B(E')}$, is one for $E'$, and every local datum for $E'$ is of this form
(\cref{p8:or:lem:locbc}(a)). $(D_B(E),j)$ and $(D_B(E'),j')$ are local groups with $j$, $j'$ injective (\cref{p8:ld:lem:open}). The inclusions
$\theta\colon\Gamma'\to D_B(E')$ and $\theta_1\colon\Gamma'\to D_B(E)$ satisfy $j'\circ\theta=j\circ\theta_1=j|_{\Gamma'}$, whose image is open ($\Gamma'$ is open in
$D_B(E)$ and $j$ is a homeomorphism onto an open subgroup, \cref{p8:ld:lem:open}). Let $V$, $V'$ be $\Qlbar^a$ with $D_B(E)$, resp.\ $D_B(E')$, acting through $r$,
$r'$. By hypothesis $V'$ is potentially crystalline for $(D_B(E'),j')$; by \ref{p8:ld:F5} (for $\theta$) it is so for $(\Gamma',j|_{\Gamma'})$; $Z_0\colon V\to V'$ is a
$\Qlbar$-linear bijection intertwining the actions of all of $\Gamma'\subseteq N$, so by \ref{p8:ld:F4} $V$ is potentially crystalline for $(\Gamma',j|_{\Gamma'})$; by
\ref{p8:ld:F5} (for $\theta_1$) it is so for $(D_B(E),j)$.

(ii) This is the paragraph ``(b), $w\mid\ell$'' of the proof of \cref{p8:or:prop:desc}, verbatim: it uses only $\Gamma'=D_B(E)\cap N$ open in $D_B(E)$ with
$\Gamma'\subseteq D_B(E')$, the intertwiner $Z_0$ on $\Gamma'$, \ref{p8:ld:F4}, \ref{p8:ld:F5} and \cref{p8:or:lem:locbc}(b), (c); none of \cref{p8:or:sec}'s hypotheses
$I_B(E)\subseteq N$, $D_B(E)\subseteq U_\chi$ is used there.

(iii), $w\nmid\ell$. $s\in N\subseteq G_{E'}$ and $Q(r'(s))=0$, so $Q(r(s))=Z_0^{-1}Q(r'(s))Z_0=0$.

(iii), $w\mid\ell$. Let $(e,j)$ be a local datum at $B$ for $E$ and $(s,m)$ a Weil pair of $(D_B(E),j)$; so $s\in D_B(E)\cap N=\Gamma'$. With $j'$ as above,
$(s,m)$ is a Weil pair of $(D_B(E'),j')$ (the condition is on $j(s)=j'(s)$), so by hypothesis $Q$ kills $(s,m)$ on $V'$ for $(D_B(E'),j')$. By \ref{p8:ld:F5}
(for $\theta$), $(s,m)$ is a Weil pair of $(\Gamma',j|_{\Gamma'})$ and $Q$ kills it on $V'$ there.
Since $Q$ kills $(s,m)$ on $V'$, $V'$ is potentially crystalline for $(D_B(E'),j')$ (\cref{p8:ld:def:local}(iii)); as in the proof of (i), $V'$ and then $V$
are potentially crystalline for $(\Gamma',j|_{\Gamma'})$; and $Z_0$ intertwines at every element of $\Gamma'$, in particular near $1$ and at $s$; by \ref{p8:ld:F2},
$Z_{0,B}\beta^V_{s,m}=\beta^{V'}_{s,m}Z_{0,B}$, and $Z_{0,B}=\mathrm{id}\otimes Z_0$ commutes with the operators $1\otimes a$ ($a\in\Qlbar$). Hence
$Q(\beta^V_{s,m})=Z_{0,B}^{-1}Q(\beta^{V'}_{s,m})Z_{0,B}=0$: $Q$ kills $(s,m)$ on $V$ for $(\Gamma',j|_{\Gamma'})$, and by \ref{p8:ld:F5} (for $\theta_1$) for
$(D_B(E),j)$.
\end{proof}

\begin{remark}[Comparison with \cref{p8:or:sec}'s descent]\label{p8:gbc:rem:desc}
\cref{p8:or:prop:desc} assumes $I_B(E)\subseteq N$, $D_B(E)\subseteq U_\chi$ and (for (c)) $D_B(E)\subseteq N$ at a split $w$, and descends the
\emph{good} clauses (unramified, crystalline) and the Frobenius clause at matched $w$; for this it needs \cref{p8:or:lem:urdesc}. The descent statement of the formal proof, which is what the level induction uses, has instead the \emph{finite-type} clause, the jumps, and the killing clause for every
$s\in N_\chi$; its proof needs no condition at $B$, and neither does the proof above.
The consumers: in the Iwahori induction, $s$ is the element of the decomposition group with $s\in\ker\orsym\nu\cap\ker\nu$
and at the level place $w$ (which lies in $Z=\{w\}$) $D_B(E)\not\subseteq U_\nu$ when $w$ is inert in the step; in the label
induction, $s=\sigma$ is inertial with $\sigma\in N_\mu$. Both are covered by (iii).
The corresponding clause of the formal proof has no condition $w\mid\ell$; off $\ell$ it is vacuous (there is no local datum).
(ii) is stated, as the formal proof's clause is, for every weight and rank; the uses in the level induction use the weight of $f$ and $m=a$.
the formal proof's clause also allows the rank $m=0$, which (ii) omits; no consumer uses it.
\end{remark}

\subsection{The step fields of prime degree : statements}\label{p8:gbc:sec:step}

This subsection states exactly what the level induction uses from the formal proof's step construction; the proofs are in \cref{p8:sf:sec}. Notation:
$E$ a CM field with CM type $\Phi$, $\mu_{5040}\subseteq E$, with Weil data (Part~III, \xlab{p3:def:weildata}); $w$ a split finite place,
$B$ a place of $\Qbar$ above $w$, $p$ a prime; local reciprocity $\Art_w$ as in \cref{p8:thm:levels}(b).

\begin{definition}[A step with a local character]\label{p8:gbc:def:steploc}
Let $\eta\colon E_w^\times\to\Q/\Z$ be a character. A \emph{step of degree $p$ with local character $\eta$ at $B$} is a pair $(\nu,u)$: a character $\nu$ of
$G_E$ (\S\ref{p8:or:sec:setting}) and a finite place $u$ of $E'=E'_\nu$, such that: $E'$ carries Weil data; $(E'/E,\mu_\nu)$ is a step
(\cref{p8:bc:def:step}) with $[E':E]=p$; $u$ is split; $u$ is the only place of $E'$ above $w$; $u=B\cap E'$; and for $x\in E_w^\times$, $\nu$ vanishes on
$\Art_w(x)$ and $\orsym\nu(\Art_w(x))=\eta(x)$, where $\Art_w(x)$ denotes the image in the topological abelianisation $G_E^{\rm ab}$ of the local reciprocity image of $x$ in the
abelianised decomposition group of a place above $w$ ($\nu$ and $\orsym\nu$ factor through
$G_E^{\rm ab}$); $E'$ is a CM field, carrying the CM type over $\Phi$, for which its Weil data are taken, and $\mu_{5040}\subseteq E\subseteq E'$.
\end{definition}

The statements used in the level induction are:
\begin{enumerate}[label=\textup{(ST\arabic*)}]
\item If $\eta\ne1$, $p\eta=0$, and
$\eta(x^{q_w-1})=0$ for every unit $x$ of $E_w$, then a step of degree $p$ with local character $\eta$ at $B$ exists.
\item For every prime $p$ there are $\eta$ and a step $(\nu,u)$ of degree
$p$ with local character $\eta$ at $B$ such that $\orsym\nu$ vanishes on $I_B(E)$, $u$ is unramified over $w$, and $q_u=q_w^p$ (the formal proof takes
$\eta(x)=-\ord_w(x)/p\bmod\Z$).
\item \emph{(Weil data.)} If $E\subseteq E'$ are CM fields with compatible CM types, $E$ has Weil data, $\mu_{5040}\subseteq E'$, and no finite place of $E'$ fixed by conjugation
divides the relative different, then $E'$ has Weil data: $\jmath$ is kept, the splitting character is $\upsilon\circ\NmLK{E'}{E}$, and a new idele with prescribed
orders absorbs the different.
\end{enumerate}
the formal proof's route: (ST1) from the formal proof's Grunwald theorem in prime exponent (the formal proof's header names Artin--Tate, \emph{Class Field Theory}
(1968), ch.~X, and S.~Wang, \emph{Grunwald--Wang theorem, an effective version}, arXiv 1401.0389 (2014), as printed there; neither is held. The held source
\cite[Ch.~VI, \S6, Exercises~6--7, pp.~404--405]{Neukirch1999} states Grunwald's theorem as an exercise for finitely many places, without the control of
ramification at the other places that the formal proof uses), the formal proof's step criterion (\cref{p8:wbc:sec} proves the case $p=2$
of the quadratic step only), the count of places above $w$ (prime degree, $\orsym\nu\ne0$ on $D_B(E)$), and (ST3) with the different prime to the
conjugation-fixed places; (ST2) from (ST1) with the unramified $\eta$.

\begin{remark}[Comparison with the formal proof]\label{p8:gbc:rem:corr}
The local matching condition is expressed here through the local factors and projections of \cref{p8:gbc:lem:retract}. The weak base change argument uses finite sequences of generators in place of a stable set of pairs; the operator of a product is computed directly. In the descent argument \TheDocument{} works on an open subgroup and uses \cref{p8:ld:sec}'s functional properties. The statements of the step construction are recorded in \cref{p8:gbc:sec:step}.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lvI}{I_1}
\providecommand{\lvIw}{I}
\providecommand{\lvK}{K}
\providecommand{\lvm}{\mathsf e}
\providecommand{\lvsp}{\operatorname{span}}
\providecommand{\lvnat}{\natural}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\orsym}{\operatorname{sym}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Bmax}{B_{\max}}
\providecommand{\Dpcris}{D_{\rm pcris}}
\newcommand{\iwT}{T(F)}
\newcommand{\iwTO}{T(\cO)}
\newcommand{\iwNF}{N(F)}
\newcommand{\iwab}{\mathrm{ab}}
\newcommand{\iwN}{\mathrm N}
\newcommand{\iwF}{\mathfrak F}

\section{Level places: sorted exponents and Iwahori eigencharacters}\label{p8:iw:sec}

This section proves \cref{p8:prop:sorted} and \cref{p8:thm:levels}(b). (1) \cref{p8:prop:sorted}, all three parts, with the statement given in the Part VIII overview (\cref{p8:iw:thm:sorted}); the core is the sorting of an exponent by exchanges of neighbours (\cref{p8:iw:prop:sort}). (2) For \cref{p8:thm:levels}(b): the case $k=0$ from the cases $k\ge1$ (\cref{p8:iw:prop:kzero}); the case in which the subgroup generated by $(|z|,\theta(z))$ has index one, from \cref{p8:lv:sec} (\cref{p8:iw:lem:index1}); and the induction on that index (\cref{p8:iw:thm:ind}), which takes the base-change/descent step as the one named input \textup{(STEP)} (\cref{p8:iw:def:step}). Places above $\ell$ are treated throughout. The induction uses \textup{(STEP)} (\cref{p8:iw:def:step}), whose clauses are proved in \cref{p8:sf:thm:st1,p8:jb:cor:step2,p8:gbc:prop:desc}, and \textup{(FLD)}, supplied by \cref{p8:m6:thm:all,p8:lv:cor:unr} for eigenforms with a system over every field of $\iwF$.

\phantomsection\label{p8:iw:sec:intro}
\Cref{p8:thm:levels}(b) says that at a split place $w$ an Iwahori eigencharacter $\theta^\natural$ of an eigenform, sorted by $|\theta_i(\varpi)|$, gives polynomials
that kill the elements of the decomposition group. Its consumers obtain such sorted eigenvectors from \cref{p8:prop:sorted}: \S\ref{p8:ds:iwahori},
Step~3) for the Hecke-equals-Frobenius statement, and \cref{p8:lb:sec} (\cref{p8:lb:prop:split}) for the base case of the label induction. This text proves
\cref{p8:prop:sorted} completely (\S\S\ref{p8:iw:sec:setting}--\ref{p8:iw:sec:sorted}), and reduces \cref{p8:thm:levels}(b) to one base-change step
(\S\S\ref{p8:iw:sec:local}--\ref{p8:iw:sec:ind}).

\emph{Sorting.} From an eigenvector one gets an exponent $l$ (\cref{p8:lv:prop:expo}) with $l(x)\neq0$ at the given vector $x$. If two neighbouring characters are
out of order, $|\theta_i(\varpi)|<|\theta_{i+1}(\varpi)|$, a new exponent for the exchanged characters is built from $l$, the matrix of the transposition and the operator
$U_\omega-\theta^\natural(\omega)$ for one dominant $\omega$; the quadratic relation of the Iwahori--Hecke algebra shows that it does not vanish at the correspondingly permuted vector,
because vanishing would force $\theta_i(\varpi)=\theta_{i+1}(\varpi)$ or $\theta_i(\varpi)=q\,\theta_{i+1}(\varpi)$. Finitely many exchanges sort the characters.

\emph{The index induction.} Let $z$ correspond to $s$ under local reciprocity and $D$ be the subgroup of the $y\in E_w^\times$ with $(|y|,\theta(y))$ in the group
generated by $(|z|,\theta(z))$. If $D=E_w^\times$, the $\theta_i$ are unramified and $z$ is a uniformiser: this is \cref{p8:lv:sec}. Otherwise a character of prime order trivial
on $D$ cuts out a cyclic step $E'/E$ in which $z$ is a norm; base change to $E'$ lowers the index, and the local clauses descend. The case $k=0$ follows from the
cases $k\ge1$ by an identity in an algebra (\cref{p8:iw:lem:alg}).

\subsection{Setting}\label{p8:iw:sec:setting}
$F$, $\cO$, $\mathfrak p=\varpi\cO$, $k$, $q$, $\ord$, $|\cdot|$, $G=\GL_n(F)$, $\lvK=\GL_n(\cO)$, $\lvI$, $\lvIw$, $N(\cO)$, $\iwTO$, dominant, $Q_\sigma$ ($Q_\sigma e_b=e_{\sigma(b)}$),
$P_c$ for a level function $c$, smooth representations, the averages $\lvm_H$, $\lvm=\lvm_{\lvI}$ with \ref{p8:lv:M1}--\ref{p8:lv:M4}, $\theta^\lvnat$, exponents and Iwahori
eigenvectors are as in \S\ref{p8:lv:sec:setting} and \cref{p8:lv:def:exp}. (For an open compact $H$, $\lvm_H$ is the mean for the Haar probability measure of $H$ used in
\S\ref{p8:subsec:theorems}.) For dominant $t$ and $v\in V^{\lvI}$, $U_tv=\lvm(\pi(t)v)$, and $U_tU_s=U_{ts}=U_sU_t$ (\cref{p8:sd7:lem:mean}(c)). Moreover:
\begin{itemize}
\item $\iwT$ is the group of invertible diagonal matrices, $\iwNF$ the group of upper unitriangular matrices in $G$, $B(F)=\iwNF\,\iwT$ the upper triangular group;
for $1\le b\le n$ and $a\in F^\times$, $e_b(a)\in\iwT$ has $a$ at $b$ and $1$ elsewhere; $E_{ab}$ are the matrix units, $n(a,b;r)=1+rE_{ab}$ ($a\ne b$).
\item For characters $\eta=(\eta_1,\dots,\eta_n)$ of $F^\times$ and a permutation $\sigma$, $\eta\circ\sigma$ is the tuple $(\eta_{\sigma(1)},\dots,\eta_{\sigma(n)})$, and
$\eta^\lvnat(t)=\prod_i\eta_i(t_i)|t_i|^{n-i}$; for a unit $\varepsilon$, $\eta^\lvnat(e_b(\varepsilon))=\eta_b(\varepsilon)$.
\item Permutation matrices: $Q_{\sigma\sigma'}=Q_\sigma Q_{\sigma'}$; $Q_\sigma E_{ab}Q_\sigma^{-1}=E_{\sigma(a)\sigma(b)}$; $\mathrm{diag}(t)Q_\sigma=Q_\sigma\,\mathrm{diag}(t\circ\sigma)$
(\S\ref{p8:lv:sec:setting}; \cref{p8:sd7:sec}, proof of \cref{p8:sd7:prop:inj}). For $1\le i<n$, $r_i=(i\ i{+}1)$ and $S_i=Q_{r_i}$; $S_i^{-1}=S_i$ and
$S_i\,\mathrm{diag}(t)=\mathrm{diag}(t\circ r_i)\,S_i$.
\item For a function $\tau$ on the integral diagonal matrices, $\tau_b(\varepsilon)=\tau(e_b(\varepsilon))$, as in \cref{p8:prop:sorted}. A permutation $\varsigma$ \emph{preserves
$\tau$} if $\tau_b(\varepsilon)=\tau_{\varsigma(b)}(\varepsilon)$ for all $b$ and all units $\varepsilon$; then so does $\varsigma^{-1}$. So the hypothesis of \cref{p8:prop:sorted} on permutation matrices
does not depend on the convention for the matrix of a permutation ($Q_\varsigma$ or $Q_{\varsigma^{-1}}$).
\end{itemize}
$t_0=\mathrm{diag}(\varpi^{-1},\varpi^{-2},\dots,\varpi^{-n})$ is strictly dominant, and $U_{t_0}$ is injective on $V^{\lvI}$ for every representation (\cref{p8:sd7:prop:inj},
with $a=n$).

\subsection{Group-theoretic lemmas}\label{p8:iw:sec:group}

\begin{lemma}[\AnalysisTag{REP}\enspace Iwasawa--Bruhat]\label{p8:iw:lem:ib}
Every $g\in G$ is $g=u\,t\,Q_\sigma\,k$ with $u\in\iwNF$, $t\in\iwT$, $\sigma$ a permutation and $k\in\lvI$.
\end{lemma}
\begin{proof}
\emph{(i) $G=B(F)\lvK$.} Induction on $n$; $n=1$ is clear. The last row $r$ of $g$ is non-zero; write $r=\varpi^m r'$ with $r'\in\cO^n$ having a unit entry $r'_c$. Let $A$ be
the matrix with last row $r'$ whose other rows are the $e_b^{\mathsf T}$, $b\ne c$, in some order; $\det A=\pm r'_c$, so $A\in\lvK$, and $rA^{-1}=\varpi^me_n^{\mathsf T}$. So
$gA^{-1}$ has last row $(0,\dots,0,\varpi^m)$, and its upper left block $g'$ is invertible; by induction $g'k'$ is upper triangular for some $k'\in\GL_{n-1}(\cO)$, and then
$gA^{-1}\mathrm{diag}(k',1)$ is upper triangular.
\emph{(ii) $\GL_n(k)=B(k)\,M\,N(k)$ with $M$ monomial.} Let $\bar k\in\GL_n(k)$. Right multiplication by $1+\alpha E_{ab}$ ($a<b$) adds $\alpha$ times column $a$ to column $b$; left
multiplication by $1+\beta E_{ab}$ ($a<b$) adds $\beta$ times row $b$ to row $a$. Treat the rows $n,n-1,\dots,1$ in turn. At row $r$, let $c_r$ be the first column, among
those not yet chosen, in which row $r$ has a non-zero entry (it exists: the rows below $r$ have been made multiples of distinct $e^{\mathsf T}_{c_{r'}}$, and the matrix stays
invertible). Clear the entries of row $r$ in the columns $b>c_r$ by column operations from column $c_r$, and the entries of column $c_r$ in the rows $a<r$ by row operations
from row $r$. Column $c_r$ is zero in the rows below $r$, and row $r$ is zero in the earlier chosen columns, so the rows below $r$ and the chosen columns are not changed.
At the end the matrix is monomial: $L\bar kR=M$ with $L,R\in N(k)$, so $\bar k=L^{-1}MR^{-1}$, and $M=DQ_\sigma$ with $D$ diagonal.
\emph{(iii)} Let $g=bk_0$ by (i). By (ii), $\bar k_0=\bar b_1Q_\sigma\bar n_1$ with $\bar b_1\in B(k)$, $\bar n_1\in N(k)$. Lift $\bar b_1$ to $b_1\in B(F)\cap\lvK$ and $\bar n_1$ to $n_1\in N(\cO)$;
then $k_1=(b_1Q_\sigma n_1)^{-1}k_0$ reduces to $1$, so $n_1k_1\in\lvI$, and $g=(bb_1)Q_\sigma(n_1k_1)$. Finally $bb_1=ut$ with $t$ the diagonal of $bb_1$ and $u=bb_1t^{-1}\in\iwNF$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Conjugation by powers of $t_0$]\label{p8:iw:lem:t0}
\textup{(a)} For $u\in\iwNF$ there is $m_0$ with $t_0^mut_0^{-m}\in\lvI$ for $m\ge m_0$.
\textup{(b)} For $t\in\iwT$ there is $m_0$ with $t_0^mt$ dominant for $m\ge m_0$.
\end{lemma}
\begin{proof}
(a) The entries of $t_0^mut_0^{-m}$ are $\varpi^{m(b-a)}u_{ab}$, zero below the diagonal and $1$ on it; for $a<b$ the valuation is $\ge m+\ord u_{ab}$. (b) $\ord(t_0^mt)_a=\ord t_a-ma$
decreases in $a$ as soon as $m\ge\ord t_{a+1}-\ord t_a$ for all $a<n$.
\end{proof}

\subsection{The quadratic relation for invariant forms}\label{p8:iw:sec:quad}

\begin{lemma}[\NumberTag{LIN}\enspace Quadratic relation]\label{p8:iw:lem:quad}
Let $(\pi,V)$ be smooth, $1\le i<n$, $S=S_i$, and for $u\in\cO^\times$ let $d_u=e_i(-u^{-1})e_{i+1}(u)\in\iwTO$. Let $\varphi$ be a linear form on $V$ with
$\varphi(\pi(h)v)=\varphi(v)$ for $h\in\lvI$, $v\in V$. Let $x\in V$ be fixed by $n(i{+}1,i;r)$ for every $r\in\cO$, and suppose $\varphi(\pi(d_u)x)=\kappa$ for all $u\in\cO^\times$. Then
\[
q\,\varphi\bigl(\pi(S)\lvm(x)\bigr)=\varphi(\pi(S)x)+(q-1)\kappa .
\]
\end{lemma}
\begin{proof}
This is the proof of \cref{p8:sd7:lem:quad} (with $a=n$, $c=i$), with $\lvm$ replaced by $\varphi$ in the outermost position; we repeat it. Put $n(r)=n(i,i{+}1;r)$ and
$n^-(r)=n(i{+}1,i;r)$. \emph{Step~1.} For $r\in\cO$: $\varphi(\pi(Sn(r))x)=\varphi(\pi(S)x)$ if $r\in\mathfrak p$, and $=\kappa$ if $r\in\cO^\times$. If $r\in\mathfrak p$, $Sn(r)=n^-(r)S$ with
$n^-(r)\in\lvI$. If $r$ is a unit, $Sn(r)=n(r^{-1})\,d_r\,n^-(r^{-1})$ (the $2\times2$ identity in rows and columns $i,i+1$ displayed in \cref{p8:sd7:sec} proof); $n(r^{-1})\in\lvI$ and
$n^-(r^{-1})$ fixes $x$, so the value is $\varphi(\pi(d_r)x)=\kappa$. \emph{Step~2} (\cref{p8:sd7:sec} Step~2): for $g\in\lvI$ there is $z\in\cO$ with $\kappa_g=Sgn(z)S^{-1}\in\lvI$.
\emph{Step~3.} Let $\mathcal R\subset\cO$ represent $\cO/\mathfrak p$ and $y=\sum_{\nu\in\mathcal R}\pi(n(\nu))x$; as $n(\nu)\in\lvI$, $\lvm(y)=q\,\lvm(x)$. For $g\in\lvI$ and $z$ as in
Step~2, $Sgn(\nu)=\kappa_gSn(\nu-z)$, so by invariance and Step~1
\[
\varphi(\pi(S)\pi(g)y)=\sum_{\nu\in\mathcal R}\varphi\bigl(\pi(Sn(\nu-z))x\bigr)=\varphi(\pi(S)x)+(q-1)\kappa ,
\]
as $\nu-z\in\mathfrak p$ for exactly one $\nu$. Let $H\subseteq\lvI$ be open and fix $y$. Then $q\,\varphi(\pi(S)\lvm(x))=\varphi(\pi(S)\lvm(y))=[\lvI:H]^{-1}\sum_{g\in\lvI/H}\varphi(\pi(S)\pi(g)y)$, which
is the right side.
\end{proof}

\subsection{Exchanging two neighbours}\label{p8:iw:sec:swap}
In this subsection $(\pi,V)$ is smooth, $l$ is an exponent for a tuple $\eta$ of characters of $F^\times$, $1\le i<n$, $j=i+1$, $S=S_i$, $\xi=\eta^\lvnat$ and
$\eta'=\eta\circ r_i$ (the tuple with $\eta_i$, $\eta_j$ exchanged). Let $\omega=\mathrm{diag}(\omega_1,\dots,\omega_n)$ with $\omega_a=\varpi$ for $a<j$ and $\omega_a=1$ for $a\ge j$; it is dominant,
$\ord\omega_i-\ord\omega_j=1$, and $\omega\circ r_i$ has $1$ at $i$ and $\varpi$ at $j$.

\begin{lemma}[\AnalysisTag{REP}\enspace Facts for one exchange]\label{p8:iw:lem:facts}
The Iwahori data satisfy the following identities.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For $t\in\iwT$: $\eta'^\lvnat(t)=\xi(t\circ r_i)\,|t_i/t_j|$.
\item If $z\in V$ is fixed by $n(i,j;r)$ for all $r\in\cO$, then $l(\pi(S)\lvm(z))=l(\pi(S)z)$.
\item If $t$ is dominant with $\ord t_i-\ord t_j\le1$ and $z\in V$, then $l(\pi(S)\pi(t)\lvm(z))=\xi(t\circ r_i)\,l(\pi(S)\lvm(z))$.
\item Let $x\in V$ with $\pi(d)x=\tau(d)x$ for $d\in\iwTO$, and $\sigma$ a permutation with $l(\pi(Q_\sigma^{-1})x)\neq0$. Then $\eta_b(\varepsilon)=\tau_{\sigma(b)}(\varepsilon)$ for all $b$ and units $\varepsilon$.
\item If $x\in V^{\lvI}$ and $\sigma(a)<\sigma(b)$, then $\pi(Q_\sigma^{-1})x$ is fixed by $n(a,b;r)$ for every $r\in\cO$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) With $b=r_i(a)$, $\xi(t\circ r_i)=\prod_b\eta_{r_i(b)}(t_b)|t_b|^{n-r_i(b)}$ and
$\eta'^\lvnat(t)=\prod_b\eta_{r_i(b)}(t_b)|t_b|^{n-b}$; the quotient is
$|t_i|^{r_i(i)-i}|t_j|^{r_i(j)-j}=|t_i|\,|t_j|^{-1}$.
(b) $\lvm(z)$ is an average of vectors $\pi(g)z$, $g\in\lvI$ (\S\ref{p8:lv:sec:setting}), so it suffices that $l(\pi(S)\pi(g)z)=l(\pi(S)z)$ for $g\in\lvI$. By Step~2 of the proof of \cref{p8:iw:lem:quad} there is
$r\in\cO$ with $h=Sg\,n(i,j;r)S^{-1}\in\lvI$. Then $\pi(S)\pi(g)z=\pi(h)\pi(S)\pi(n(i,j;-r))z=\pi(h)\pi(S)z$, and $l$ is $\lvI$-invariant (\cref{p8:lv:lem:basic}(b)).
(c) $S\,t=(t\circ r_i)\,S$. Apply \cref{p8:lv:lem:mono}, with the level function $c(a)=a$ (then $P_c=\lvIw$, and its elements with diagonal in $1+\mathfrak p$ form $\lvI$, which fixes
$\lvm(z)$), the permutation $r_i$, the diagonal $t\circ r_i$ and the vector $\lvm(z)$: it gives $l(\pi((t\circ r_i)S)\lvm(z))=\xi(t\circ r_i)\,l(\pi(S)\lvm(z))$ provided
$(\ast)$ holds, i.e.\ for all $a,b$ with $r_i(b)<r_i(a)$ (as $(t\circ r_i)_{r_i(b)}=t_b$): $\ord t_b\ge\ord t_a$, or $a\le b$ and $\ord t_b\ge\ord t_a-1$. If $\{a,b\}\ne\{i,j\}$,
$r_i(b)<r_i(a)$ implies $b<a$ ($r_i$ exchanges only the neighbours $i,j$), and $\ord t_b\ge\ord t_a$ by dominance. If $(a,b)=(i,j)$, the second alternative is the
hypothesis $\ord t_j\ge\ord t_i-1$. The pair $(a,b)=(j,i)$ does not occur.
(d) Let $d=e_b(\varepsilon)$. By \cref{p8:lv:lem:basic}(c), $l(\pi(d)\pi(Q_\sigma^{-1})x)=\eta_b(\varepsilon)\,l(\pi(Q_\sigma^{-1})x)$. On the other hand $dQ_{\sigma^{-1}}=Q_{\sigma^{-1}}\,\mathrm{diag}(d\circ\sigma^{-1})$,
and $d\circ\sigma^{-1}=e_{\sigma(b)}(\varepsilon)$; so $\pi(d)\pi(Q_\sigma^{-1})x=\tau_{\sigma(b)}(\varepsilon)\pi(Q_\sigma^{-1})x$. Compare and divide by $l(\pi(Q_\sigma^{-1})x)\ne0$.
(e) $Q_\sigma n(a,b;r)Q_\sigma^{-1}=n(\sigma(a),\sigma(b);r)\in N(\cO)\subseteq\lvI$ fixes $x$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The exchanged form on the kernel of $l$]\label{p8:iw:lem:kerl}
Let $M(v)=l(\pi(S)v)$ for $v\in V$. If $v\in V^{\lvI}$ and $l(v)=0$, then $M(U_tv)=\eta'^\lvnat(t)\,M(v)$ for every dominant $t$.
\end{lemma}
\begin{proof}
Induction on $g=\ord t_i-\ord t_j\ge0$, for all $v$ and $t$ at once.
\emph{$g=0$.} $\pi(t)v$ is fixed by $n(i,j;r)$, $r\in\cO$: $t^{-1}n(i,j;r)t=n(i,j;t_i^{-1}t_jr)\in N(\cO)$ as $\ord(t_j/t_i)=0$. By \cref{p8:iw:lem:facts}(b) and (c) (with $z=v=\lvm(v)$),
$M(U_tv)=l(\pi(S)\lvm(\pi(t)v))=l(\pi(S)\pi(t)\lvm(v))=\xi(t\circ r_i)M(v)$, and $\xi(t\circ r_i)=\eta'^\lvnat(t)$ by \cref{p8:iw:lem:facts}(a), as $|t_i|=|t_j|$.
\emph{$g\ge1$.} Put $t'=t\omega^{-1}$; $t'$ is dominant ($\ord t'_a=\ord t_a-1$ for $a<j$, $=\ord t_a$ for $a\ge j$, and $\ord t_i-1\ge\ord t_j$), with gap $g-1$. By \cref{p8:sd7:sec},
\cref{p8:sd7:lem:mean}(c), $U_tv=U_{t'}(U_\omega v)$. First, $v'=U_\omega v\in V^{\lvI}$ has $l(v')=l(\pi(\omega)\lvm(v))=\xi(\omega)l(v)=0$ (\cref{p8:lv:lem:basic}(a)). Second, apply \cref{p8:iw:lem:quad} with
$\varphi=l$ and $x'=\pi(\omega)v$: $x'$ is fixed by $n(j,i;r)$, $r\in\cO$, since $\omega^{-1}n(j,i;r)\omega=n(j,i;\varpi r)\in\lvI$; and for units $u$, $d_u\omega$ is dominant, so
$l(\pi(d_u)x')=l(\pi(d_u\omega)\lvm(v))=\xi(d_u\omega)l(v)=0$. So $\kappa=0$ and $q\,l(\pi(S)\lvm(x'))=l(\pi(S)\pi(\omega)\lvm(v))=\xi(\omega\circ r_i)M(v)$ by \cref{p8:iw:lem:facts}(c). The left side is $q\,M(v')$, and
$\xi(\omega\circ r_i)/q=\xi(\omega\circ r_i)|\omega_i/\omega_j|=\eta'^\lvnat(\omega)$. Hence $M(v')=\eta'^\lvnat(\omega)M(v)$, and by induction $M(U_tv)=M(U_{t'}v')=\eta'^\lvnat(t')M(v')=\eta'^\lvnat(t)M(v)$.
\end{proof}

\subsection{Sorting an exponent}\label{p8:iw:sec:sort}

\begin{proposition}[\NumberTag{LIN}\,\CombinatoricsTag{COMB}\enspace Sorting an exponent]\label{p8:iw:prop:sort}
Let $(\pi,V)$ be smooth and $x\in V^{\lvI}$ such that $\pi(d)x=\tau(d)x$ for $d\in\iwTO$ and every permutation preserving $\tau$ has a permutation matrix acting on $x$ by a scalar. Let $l$
be an exponent for $\theta=(\theta_1,\dots,\theta_n)$ with $l(x)\neq0$. Then there is a permutation $\sigma$ with $|\theta_{\sigma(1)}(\varpi)|\ge\dots\ge|\theta_{\sigma(n)}(\varpi)|$ and an
exponent $l'$ for $\theta\circ\sigma$ with $l'(\pi(Q_\sigma^{-1})x)\ne0$.
\end{proposition}
\begin{proof}
Let $\mathcal P(\sigma)$ be the statement: \emph{some exponent $l'$ for $\theta\circ\sigma$ has $l'(\pi(Q_\sigma^{-1})x)\neq0$}. $\mathcal P(1)$ holds. Write $f(a)=|\theta_a(\varpi)|$.

\emph{The exchange.} Let $\mathcal P(\sigma)$ hold, with $l$ now an exponent for $\eta=\theta\circ\sigma$ and $l(\pi(Q_\sigma^{-1})x)\ne0$, and let $1\le i<n$, $j=i+1$, with
$f(\sigma(i))<f(\sigma(j))$. We show $\mathcal P(\sigma r_i)$. Notation of \S\ref{p8:iw:sec:swap}: $\xi=\eta^\lvnat$, $\eta'=\eta\circ r_i=\theta\circ(\sigma r_i)$, $S=S_i$, $\omega$, $M(v)=l(\pi(S)v)$.
Put $\psi=\sigma r_i$, $y=\pi(Q_\psi^{-1})x$; as $Q_\psi^{-1}=SQ_\sigma^{-1}$, $l(\pi(S)y)=l(\pi(Q_\sigma^{-1})x)\neq0$. Define
\[
L(z)=M\bigl((U_\omega-\xi(\omega))\lvm(z)\bigr)=l\bigl(\pi(S)\lvm(\pi(\omega)\lvm(z))\bigr)-\xi(\omega)\,l\bigl(\pi(S)\lvm(z)\bigr)\qquad(z\in V).
\]
\emph{$L$ is an exponent for $\eta'$.} Let $t$ be dominant and $z\in V$; $v=(U_\omega-\xi(\omega))\lvm(z)\in V^{\lvI}$ has $l(v)=l(\pi(\omega)\lvm(z))-\xi(\omega)l(z)=0$. As $U_t$, $U_\omega$ commute and
$\lvm(\pi(t)\lvm(z))=U_t\lvm(z)$, $L(\pi(t)\lvm(z))=M((U_\omega-\xi(\omega))U_t\lvm(z))=M(U_tv)=\eta'^\lvnat(t)M(v)=\eta'^\lvnat(t)L(z)$ by \cref{p8:iw:lem:kerl}.

\emph{$L(y)\neq0$.} Suppose $L(y)=0$, i.e.\ $M(U_\omega\lvm(y))=\xi(\omega)M(\lvm(y))$ $(\dagger)$.

(1) \emph{The transposition $\gamma=(\sigma(i)\ \sigma(j))$ preserves $\tau$.} By \cref{p8:iw:lem:facts}(d) for $\sigma$, $\eta_b(\varepsilon)=\tau_{\sigma(b)}(\varepsilon)$ for all $b$, $\varepsilon$.
Suppose $\tau_a(\varepsilon)\ne\tau_{\gamma(a)}(\varepsilon)$ for some $a$, $\varepsilon$, and let $b=\sigma^{-1}(a)$. As $\psi(b)=\sigma r_i\sigma^{-1}(a)=\gamma(a)$, we get
$\eta_b(\varepsilon)=\tau_a(\varepsilon)\ne\tau_{\psi(b)}(\varepsilon)$, so $l(y)=0$ by \cref{p8:iw:lem:facts}(d) for $\psi$. Then $M(\lvm(y))\ne0$: if $\psi(i)<\psi(j)$, $y$ is fixed by the
$n(i,j;r)$ (\cref{p8:iw:lem:facts}(e)) and $M(\lvm(y))=l(\pi(S)y)\neq0$ by \cref{p8:iw:lem:facts}(b); if $\psi(j)<\psi(i)$, $y$ is fixed by the $n(j,i;r)$, and \cref{p8:iw:lem:quad}
(with $\varphi=l$, $x=y$, $\kappa=0$, as $l(\pi(d_u)y)=\xi(d_u)l(y)=0$ by \cref{p8:lv:lem:basic}(c)) gives $q\,M(\lvm(y))=l(\pi(S)y)\ne0$. With $v=\lvm(y)$, $l(v)=l(y)=0$, so
\cref{p8:iw:lem:kerl} and $(\dagger)$ give $\eta'^\lvnat(\omega)M(v)=\xi(\omega)M(v)$, hence $\eta'^\lvnat(\omega)=\xi(\omega)$. Now
$\xi(\omega)=c\,\eta_i(\varpi)q^{-(n-i)}$ and $\eta'^\lvnat(\omega)=c\,\eta_j(\varpi)q^{-(n-i)}$ with $c=\prod_{a<i}\eta_a(\varpi)q^{-(n-a)}\ne0$ ($\omega$ has $\varpi$ exactly at $a\le i$). So
$\theta_{\sigma(i)}(\varpi)=\eta_i(\varpi)=\eta_j(\varpi)=\theta_{\sigma(j)}(\varpi)$, against $f(\sigma(i))<f(\sigma(j))$.

(2) By (1) and the hypothesis, $\pi(Q_\gamma)x=c_0x$ for some $c_0\in\C$. As $\sigma r_i=\gamma\sigma$, $Q_\psi^{-1}=Q_\sigma^{-1}Q_\gamma^{-1}$; $\gamma^{-1}=\gamma$, so $y=c_0\,\pi(Q_\sigma^{-1})x$. Hence, by
\cref{p8:iw:lem:facts}(e) for $\sigma$ and for $\psi$: \emph{$y$ is fixed by $n(a,b;r)$, $r\in\cO$, whenever $\sigma(a)<\sigma(b)$ or $\psi(a)<\psi(b)$.} Since $\psi(i)=\sigma(j)$ and
$\psi(j)=\sigma(i)$, this applies to $(a,b)=(i,j)$ and to $(a,b)=(j,i)$.

(3) \emph{$l(\pi(S)y)=\xi(d_u)\,l(y)$ for every unit $u$.} By the identity $Sn(i,j;u)=n(i,j;u^{-1})\,d_u\,n(j,i;u^{-1})$ (Step~1 of the proof of \cref{p8:iw:lem:quad}), (2), the
$\lvI$-invariance of $l$ and \cref{p8:lv:lem:basic}(c): $l(\pi(S)y)=l(\pi(S)\pi(n(i,j;u))y)=l(\pi(d_u)\pi(n(j,i;u^{-1}))y)=l(\pi(d_u)y)=\xi(d_u)l(y)$.

(4) Apply \cref{p8:iw:lem:quad} to $\varphi=l$ and $x'=\pi(\omega)\lvm(y)$, which is fixed by the $n(j,i;r)$ (as in the proof of \cref{p8:iw:lem:kerl}). For a unit $u$, $d_u\omega$ is dominant, and by (3)
$l(\pi(d_u)x')=\xi(d_u\omega)l(y)=\xi(\omega)\xi(d_u)l(y)=\xi(\omega)\,l(\pi(S)y)$, independent of $u$. So, with \cref{p8:iw:lem:facts}(c),
\[
q\,M(U_\omega\lvm(y))=\xi(\omega\circ r_i)\,M(\lvm(y))+(q-1)\,\xi(\omega)\,l(\pi(S)y).
\]
By (2) and \cref{p8:iw:lem:facts}(b), $M(\lvm(y))=l(\pi(S)y)$. With $(\dagger)$: $q\xi(\omega)l(\pi(S)y)=\xi(\omega\circ r_i)l(\pi(S)y)+(q-1)\xi(\omega)l(\pi(S)y)$, and as $l(\pi(S)y)\ne0$,
$\xi(\omega)=\xi(\omega\circ r_i)$. Now $\xi(\omega\circ r_i)=c\,\eta_j(\varpi)q^{-(n-j)}$ ($\omega\circ r_i$ has $\varpi$ at $a<i$ and at $j$), so $\eta_i(\varpi)q^{-(n-i)}=\eta_j(\varpi)q^{-(n-j)}$, i.e.\
$\theta_{\sigma(i)}(\varpi)=q\,\theta_{\sigma(j)}(\varpi)$, and $f(\sigma(i))=q f(\sigma(j))>f(\sigma(j))$, against the hypothesis. So $L(y)\ne0$, and $L$ shows $\mathcal P(\sigma r_i)$.

\emph{Sorting.} For a permutation $\sigma$ let $\mathrm{inv}(\sigma)$ be the number of pairs $a<b$ with $f(\sigma(a))<f(\sigma(b))$. If $f(\sigma(i))<f(\sigma(i+1))$, then
$\mathrm{inv}(\sigma r_i)=\mathrm{inv}(\sigma)-1$: $r_i$ maps the pairs $a<b$ other than $(i,i+1)$ bijectively to such pairs, with the same values of $f\circ\sigma$, and removes the
pair $(i,i+1)$. Choose $\sigma$ with $\mathcal P(\sigma)$ and $\mathrm{inv}(\sigma)$ minimal. If $f\circ\sigma$ were not non-increasing, some $a<b$ would have $f(\sigma(a))<f(\sigma(b))$, hence some
$i$ with $a\le i<b$ would have $f(\sigma(i))<f(\sigma(i+1))$, and $\mathcal P(\sigma r_i)$ with a smaller count would contradict minimality.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{p8:prop:sorted}}{the sorted-exponents proposition}}\label{p8:iw:sec:sorted}

\begin{lemma}[\AnalysisTag{REP}\enspace Eventual vanishing]\label{p8:iw:lem:vanish}
Let $(\pi,V)$ be smooth, $x\in V^{\lvI}$, and $l$ an exponent for $\theta$ with $l(\pi(Q_\sigma)x)=0$ for every permutation $\sigma$. Then for every $z$ in the span of $G\cdot x$ there is $m_0$
with $l(\pi(t_0^m)z)=0$ for all $m\ge m_0$.
\end{lemma}
\begin{proof}
The element $z$ is a finite combination of vectors $\pi(g)x$, so it suffices to treat $z=\pi(g)x$ (take the largest $m_0$). By \cref{p8:iw:lem:ib}, $g=utQ_\sigma k$ with $k\in\lvI$, so
$\pi(g)x=\pi(u)\pi(tQ_\sigma)x$. By \cref{p8:iw:lem:t0}, for $m$ large $h=t_0^mut_0^{-m}\in\lvI$ and $t_0^mt$ is dominant. Then, by \cref{p8:lv:lem:basic}(b) and \cref{p8:lv:lem:mono}
(level function $c(a)=a$, so that the vector $x$ is fixed by the required group $\lvI$; the first alternative of $(\ast)$ holds for all pairs as $t_0^mt$ is dominant),
$l(\pi(t_0^m)\pi(g)x)=l(\pi(h)\pi(t_0^mtQ_\sigma)x)=l(\pi(t_0^mtQ_\sigma)x)=\theta^\lvnat(t_0^mt)\,l(\pi(Q_\sigma)x)=0$.
\end{proof}

\begin{theorem}[\NumberTag{LIN}\enspace \cref{p8:prop:sorted}]\label{p8:iw:thm:sorted}
\Cref{p8:prop:sorted} holds: let $\pi$ be a smooth representation of $G=\GL_n(F)$ with a positive definite $G$-invariant Hermitian form $B$, $0\ne y\in\pi^{\lvI}$ with the
$\lvI$-invariants of the span of $G\cdot y$ finite-dimensional, $t\cdot y=\tau(t)y$ for integral diagonal $t$, and every permutation matrix of a $\tau$-preserving permutation acting
on $y$ by a scalar. Then there are characters $\theta_1,\dots,\theta_n$ of $F^\times$ and a linear form $l$ with \textup{(1)} $l(t\cdot\lvm z)=\theta^\lvnat(t)l(z)$ for all $z$ and dominant $t$,
and $l(y)\ne0$; \textup{(2)} $\theta_i(\varepsilon)=\tau_i(\varepsilon)$ for units; \textup{(3)} a permutation $\varsigma$ with $|\theta_{\varsigma(1)}(\varpi)|\ge\dots\ge|\theta_{\varsigma(n)}(\varpi)|$ and
$0\ne z'$ in the span of $G\cdot y$, fixed by $\lvI$, with $\lvm(t\cdot z')=(\theta\circ\varsigma)^\lvnat(t)z'$ for all dominant $t$.
\end{theorem}
\begin{proof}
Write $x=y$ for the given vector (as in the formal proof), $V$ for the space of $\pi$, $\lvsp(Gx)$ for the span of $G\cdot x$, and $C=V^{\lvI}\cap\lvsp(Gx)$, finite-dimensional.

\emph{Step 1: a common eigenvector.} Let $\mathcal E=\{v\in V^{\lvI}:\pi(d)v=\tau(d)v\text{ for }d\in\iwTO\}$; $x\in C\cap\mathcal E$. For dominant $t$, $U_t$ maps $C$ into $C$ (\ref{p8:lv:M1},
\ref{p8:lv:M3}), and $\mathcal E$ into $\mathcal E$: for $d\in\iwTO$ (dominant) and $v\in V^{\lvI}$, $\pi(d)v=\lvm(\pi(d)v)=U_dv$ (\cref{p8:sd7:lem:mean}(b),(a)), and $U_dU_t=U_tU_d$. So the
$U_t$ are commuting endomorphisms of the non-zero finite-dimensional space $C\cap\mathcal E$. They have a common eigenvector $0\ne y_1\in C\cap\mathcal E$: take a non-zero subspace
$W\subseteq C\cap\mathcal E$ stable under all $U_t$, of minimal dimension; every eigenspace in $W$ of one $U_t$ is stable under all and non-zero, hence equal to $W$; so every $U_t$ is a scalar
on $W$. Write $U_ty_1=\chi(t)y_1$; then $\chi(1)=1$ and $\chi(ts)=\chi(t)\chi(s)$ for dominant $t,s$.

\emph{Step 2: the characters $\theta_i$.} $\chi(t_0)\ne0$ as $U_{t_0}$ is injective. For dominant $t$, $t_0^mt^{-1}$ is dominant for large $m$ (\cref{p8:iw:lem:t0}(b)), and
$\chi(t)\chi(t_0^mt^{-1})=\chi(t_0)^m\ne0$; so $\chi$ has values in $\C^\times$. For $t\in\iwT$ put $\tilde\chi(t)=\chi(t_0^mt)\chi(t_0)^{-m}$ for any $m$ with $t_0^mt$ dominant (\cref{p8:iw:lem:t0}(b));
it does not depend on $m$, as $\chi(t_0^{m+1}t)=\chi(t_0)\chi(t_0^mt)$, extends $\chi$, and is a homomorphism $\iwT\to\C^\times$ (for $t,t'$ take $m,m'$ with $t_0^mt$, $t_0^{m'}t'$ dominant; then
$\chi(t_0^{m+m'}tt')=\chi(t_0^mt)\chi(t_0^{m'}t')$). Put $\theta_b(a)=\tilde\chi(e_b(a))|a|^{-(n-b)}$; these are characters of $F^\times$, and
$\theta^\lvnat(t)=\prod_b\tilde\chi(e_b(t_b))=\tilde\chi(t)$. So $U_ty_1=\theta^\lvnat(t)y_1$: $y_1$ is an Iwahori eigenvector for $\theta$.

\emph{Step 3: (2).} For a unit $\varepsilon$, $d=e_b(\varepsilon)$ is dominant and $U_dy_1=\pi(d)y_1=\tau_b(\varepsilon)y_1$ ($y_1\in\mathcal E$), while $U_dy_1=\theta^\lvnat(d)y_1=\theta_b(\varepsilon)y_1$. As
$y_1\ne0$, $\theta_b(\varepsilon)=\tau_b(\varepsilon)$.

\emph{Step 4: an exponent.} By \cref{p8:lv:prop:expo} (with $f=x$; its $C$ is ours), there is $0\ne w\in C$ such that $l=B(w,\cdot)$ is an exponent for $\theta$. This is the form of (1)
once $l(x)\neq0$ is shown.

\emph{Step 5: $l(x)\ne0$.} Suppose $l(x)=0$. For a permutation $\sigma$ with $l(\pi(Q_\sigma)x)\ne0$, \cref{p8:iw:lem:facts}(d) (for $\eta=\theta$ and the permutation $\sigma^{-1}$) gives
$\theta_b=\tau_{\sigma^{-1}(b)}$ on units, and with Step~3, $\tau_b=\tau_{\sigma^{-1}(b)}$ for all $b$: $\sigma$ preserves $\tau$, so $\pi(Q_\sigma)x=cx$ by hypothesis and $l(\pi(Q_\sigma)x)=cl(x)=0$, a
contradiction. So $l(\pi(Q_\sigma)x)=0$ for all $\sigma$, and by \cref{p8:iw:lem:vanish} with $z=w\in\lvsp(Gx)$, $l(\pi(t_0^m)w)=0$ for large $m$. But $w\in V^{\lvI}$, so
$l(\pi(t_0^m)w)=l(\pi(t_0^m)\lvm(w))=\theta^\lvnat(t_0)^m\,l(w)=\theta^\lvnat(t_0)^mB(w,w)\ne0$. Hence $l(x)\ne0$; (1) holds.

\emph{Step 6: sorting.} By \cref{p8:iw:prop:sort} (its hypotheses are those of the theorem, with Step~5) there are $\varsigma$ with $|\theta_{\varsigma(1)}(\varpi)|\ge\dots\ge|\theta_{\varsigma(n)}(\varpi)|$ and an exponent $l'$
for $\theta\circ\varsigma$ with $l'(\pi(Q_\varsigma^{-1})x)\ne0$.

\emph{Step 7: (3).} Let $\lambda=l'|_C$. For $v\in C$ and dominant $t$, $\lambda(U_tv)=l'(\lvm(\pi(t)\lvm(v)))=l'(\pi(t)\lvm(v))=(\theta\circ\varsigma)^\lvnat(t)\lambda(v)$ (\cref{p8:lv:lem:basic}(a)). And
$\lambda\ne0$: $\lvm(\pi(Q_\varsigma^{-1})x)\in C$ and $l'(\lvm(\pi(Q_\varsigma^{-1})x))=l'(\pi(Q_\varsigma^{-1})x)\ne0$. By \cref{p8:lv:lem:linalg} (applied to the commuting $U_t|_C$) there is $0\ne z'\in C$
with $U_tz'=(\theta\circ\varsigma)^\lvnat(t)z'$ for all dominant $t$; $z'$ is fixed by $\lvI$ and lies in $\lvsp(Gx)$.
\end{proof}

\subsection{Local facts for \texorpdfstring{\cref{p8:thm:levels}(b)}{Theorem levels (b)}}\label{p8:iw:sec:local}
In this subsection $F$ is a finite extension of some $\Q_p$, $\Art_F\colon F^\times\to G_F^\iwab$ is the reciprocity map normalised as in Part~VII, \S\xlab{subsec:p7g-conv}:
$\Art_F(x)=(x,F^\iwab|F)^{-1}$ with Neukirch's norm residue symbol. For $F=E_w$ this is $\Art_w$, and $G_{E_w}$ is identified with $D_B$ for a place $B$ of $\Qbar$ above
$w$; ``the image of $s\in D_B$'' means its image in $G_{E_w}^\iwab$. If $E'\supseteq E$ is finite and $u=B\cap E'$, $D_B(E')=D_B\cap G_{E'}$ is identified with $G_{E'_u}$ compatibly with
restriction (the completion $E'_u$ is the closure of $E'$ in the completion at $B$).

\begin{lemma}[\NumberTag{LIN}\enspace Iwahori eigencharacters on units]\label{p8:iw:lem:units}
Let $(\pi,V)$ be smooth and $f$ an Iwahori eigenvector for $\theta$. \textup{(a)} $\theta_b(a)=1$ for $a\in1+\mathfrak p$ and all $b$. \textup{(b)} $\theta_b(\varepsilon^{q-1})=1$ for
$\varepsilon\in\cO^\times$. \textup{(c)} For $z\in F^\times$ with $\ord z=k\ge0$ and every uniformiser $\varpi$, $|\theta_b(z)|=|\theta_b(\varpi)|^k$; so if $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$ for
one uniformiser, then $|\theta_1(z)|\ge\dots\ge|\theta_n(z)|$.
\end{lemma}
\begin{proof}
(a) $t=e_b(a)$ is dominant and lies in $\lvI$, so $U_tf=\lvm(\pi(t)f)=\lvm(f)=f$, while $U_tf=\theta^\lvnat(t)f=\theta_b(a)f$ ($|a|=1$); $f\ne0$. (b) $\varepsilon^{q-1}\in1+\mathfrak p$, as $k^\times$ has
order $q-1$. (c) $z=\varpi^k\varepsilon$ with $\varepsilon$ a unit, so $\theta_b(z)^{q-1}=\theta_b(\varpi)^{k(q-1)}\theta_b(\varepsilon^{q-1})=\theta_b(\varpi)^{k(q-1)}$; take absolute values; $r\mapsto r^k$ is
non-decreasing on $[0,\infty)$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Local class field theory]\label{p8:iw:lem:cft}
The following local class-field-theoretic facts hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For a finite abelian $L/F$ and $x\in F^\times$: $\Art_F(x)$ is trivial on $L$ if and only if $x\in\iwN_{L/F}(L^\times)$; and every element of $\Gal(L/F)$ is the
restriction of some $\Art_F(a)$.
\item For a finite $L/F$ and $y\in L^\times$, $\Art_F(\iwN_{L/F}y)$ is the restriction of $\Art_L(y)$ to $F^\iwab$.
\item $\Art_F(x)^{-1}$ acts on the residue field of $\overline F$ as $a\mapsto a^{q^{\ord x}}$.
\item For a finite $L/F$ with residue degree $f$, $\ord_F(\iwN_{L/F}y)=f\ord_L(y)$ and $|\iwN_{L/F}y|_F=|y|_L$ for the normalised absolute values.
\item If $g\in G_F^\iwab$ and $g^{-1}$ acts on the residue field of $\overline F$ as $a\mapsto a^{q^k}$, $k\in\Z$, then $g=\Art_F(x)$ for some $x$ with $\ord x=k$.
\item If $u\in\cO^\times$ and $\Art_F(u)=1$, then $u\in1+\mathfrak p$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \cite[Ch.~V, (1.3), p.~320, and p.~321]{Neukirch1999}: $(\ ,L|F)$ is surjective onto $G(L|F)^\iwab=G(L|F)$ with kernel $\iwN_{L|F}L^\times$. (b) \cite[Ch.~IV, (6.4), p.~302]{Neukirch1999},
first diagram, with $K=F$, $K'=L$ and the maximal abelian extensions, extended to infinite extensions as on p.~303; local fields satisfy the axioms of Chap.~IV
\cite[Ch.~V, \S1, p.~320]{Neukirch1999}. Taking inverses gives the claim. (c) \cite[Ch.~IV, (6.5), p.~303]{Neukirch1999}: $(x,\tilde F|F)=\varphi_F^{\ord x}$, with $\varphi_F$ the Frobenius
$a\mapsto a^q$ \cite[Ch.~V, \S1, p.~320]{Neukirch1999}. (d) \cite[Ch.~II, \S2, Prop.~3, Cor.~4, p.~29, and p.~30]{Serre1979}.
(e) Let $\varpi$ be a uniformiser and $h=g\Art_F(\varpi)^{-k}$; by (c), $h$ acts trivially on the residue field of $\overline F$, so $h|_{L_0}=1$ for every finite unramified $L_0/F$ (the Galois group of such an $L_0$ maps isomorphically to that of its residue field,
\cite[Ch.~V, \S1, p.~320]{Neukirch1999}). For a
finite abelian $L/F$ inside $F^\iwab$ let $\mathcal S_L=\{u\in\cO^\times:\Art_F(u)|_L=h|_L\}$. \emph{$\mathcal S_L\ne\emptyset$:} by (a), $h|_L=\Art_F(a)|_L$ for some $a\in F^\times$. Let $L_0\subseteq L$ be the
maximal unramified subextension, of degree $f$ = the residue degree of $L/F$; $\Art_F(a)|_{L_0}=1$, so $f\mid\ord a$ by (c), as $a\mapsto a^q$ has order $f$ on the residue field of $L_0$. By (d) there is $b\in L^\times$ with $\ord_F(\iwN_{L/F}b)=\ord a$, and
$u=a\,\iwN_{L/F}(b)^{-1}$ is a unit with $\Art_F(u)|_L=\Art_F(a)|_L$ by (a). \emph{$\mathcal S_L$ is closed:} it is a coset of $\cO^\times\cap\iwN_{L/F}L^\times$ (by (a)), which contains the open subgroup
$\iwN_{L/F}(\cO_L^\times)$ \cite[Ch.~V, proof of (1.4), p.~321]{Neukirch1999}, so is open, hence closed. For finitely many $L_1,\dots,L_r$, $\mathcal S_{L_1}\cap\dots\cap\mathcal S_{L_r}\supseteq\mathcal S_{L_1\cdots L_r}\ne\emptyset$.
As $\cO^\times$ is compact, some $u$ lies in all $\mathcal S_L$; then $\Art_F(u)=h$, since $F^\iwab$ is the union of the finite abelian $L$. So $g=\Art_F(u\varpi^k)$, and $\ord(u\varpi^k)=k$.
(f) Apply \cref{p8:lem:tamedict} to $F=E_w$, $s=1$ (an element of inertia whose image is $\Art_w(u)$), which has tame exponent $0$ at level $1$: $\chi(\bar u)=T_w(x(\chi))^0=1$ for every
character $\chi$ of $k^\times$, so $\bar u=1$. (Every $F$ used below is such a completion, of $E$ or of a field of the class $\iwF$; for the latter, \cref{p8:lem:tamedict} holds with the same proof by the convention of \S\ref{p8:subsec:data}, that everything there holds for every CM field with a CM type and $\mu_{5040}$.)
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace An identity in an algebra]\label{p8:iw:lem:alg}
Let $K$ be a field, $Z$ an associative $K$-algebra with $1$, $S,T\in Z$, $a_1,\dots,a_r\in K^\times$ and $\alpha_1,\dots,\alpha_r\in K$. If $\prod_i(T-a_i)=0$ and
$\prod_i(ST^m-\alpha_ia_i^m)=0$ for every $m\ge1$, then $\prod_i(S-\alpha_i)=0$. \textup{(}$S$ and $T$ need not commute; the factors of each product commute with each other.\textup{)}
\end{lemma}
\begin{proof}
Let $Q=\prod_i(X-a_i)$, $R=K[X]/(Q)$, and $\bar X$ the class of $X$; as $Q(0)=\prod_i(-a_i)\ne0$ and $\bar X\cdot\bigl((Q-Q(0))/X\bigr)=-Q(0)$ in $R$, $\bar X$ is a unit. Let $A=R^{\otimes r}$
(over $K$), a finite-dimensional $K$-algebra, and $Y=\bar X\otimes\dots\otimes\bar X$, a unit of $A$. Let $p=\sum_{m=0}^Dc_mX^m$ be the minimal polynomial of $Y$; $c_0\ne0$, for otherwise $p=Xp_1$
and $Y$ invertible would give $p_1(Y)=0$. For each $i$ the map $L_i\colon R\to Z$, $L_i(g\bmod Q)=S\,g(T)-\alpha_ig(a_i)$, is well defined ($Q(T)=0$ and $Q(a_i)=0$) and $K$-linear. The map
$(g_1,\dots,g_r)\mapsto L_1(g_1)\cdots L_r(g_r)$ is $K$-multilinear, so there is a linear $\Lambda\colon A\to Z$ with $\Lambda(g_1\otimes\dots\otimes g_r)=L_1(g_1)\cdots L_r(g_r)$. Then
$\Lambda(Y^m)=\prod_i(ST^m-\alpha_ia_i^m)$, which is $0$ for $m\ge1$, and $\Lambda(Y^0)=\prod_i(S-\alpha_i)$. So $0=\Lambda(p(Y))=c_0\prod_i(S-\alpha_i)$.
\end{proof}

\subsection{The case \texorpdfstring{$k=0$}{k = 0} from the cases \texorpdfstring{$k\ge1$}{k >= 1}}\label{p8:iw:sec:kzero}
Throughout \S\S\ref{p8:iw:sec:kzero}--\ref{p8:iw:sec:ind}, $E$, $y$, $P$, $\rho$, $w$, $v=w|_{\Ep}$, $B$, $\theta$ are as in \cref{p8:thm:levels}(b), with ``Hecke eigenform with system
$P_y$'' read, from \S\ref{p8:iw:sec:ind} on, as ``eigenform with a system $P$'' (\cref{p8:or:def:eig}; a Hecke eigenform is one, by the remark after it). We say that \emph{(b) holds for
$(s,z)$} if $s\in D_B$, $s^{-1}$ acts on the residue field of $B$ as $a\mapsto a^{q_w^k}$, $z\in E_w^\times$ has $\ord_wz=k$ and $\Art_w(z)$ is the image of $s$, and: $\rho$ is of finite type at $B$, has the
jumps $J_\sigma$ at $B$ if $w\mid\ell$, and $\prod_i(X-\iota\theta_i(z))$ kills $s$ at $B$ --- if $w\nmid\ell$, $\prod_i(\rho(s)-\iota\theta_i(z))=0$; if $w\mid\ell$, for every local datum $(e,j)$ at $B$ and every
Weil pair $(s,m')$, $\prod_i(X-\iota\theta_i(z))$ kills $(s,m')$.

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace $k=0$]\label{p8:iw:prop:kzero}
Suppose \textup{(b)} holds for every $(s',z')$ as above with $k\ge1$. Then it holds for every $(s,z)$ with $k=0$.
\end{proposition}
\begin{proof}
Let $s\in D_B$ act trivially on the residue field and $z\in\cO_w^\times$ with $\Art_w(z)$ the image of $s$. Fix a uniformiser $\varpi$ and $\phi\in D_B$ with image $\Art_w(\varpi)$ (the
map $D_B\to G_{E_w}^\iwab$ is onto); by \cref{p8:iw:lem:cft}(c), $\phi^{-1}$ acts as $a\mapsto a^{q_w}$, so the hypothesis gives (b) for $(\phi,\varpi)$, $k=1$. For $m\ge1$, $(s\phi^m)^{-1}=\phi^{-m}s^{-1}$ acts as
$a\mapsto a^{q_w^m}$, $\Art_w(z\varpi^m)$ is the image of $s\phi^m$, and $\ord_w(z\varpi^m)=m$; so (b) holds for $(s\phi^m,z\varpi^m)$. Finite type and the jumps follow already. Put
$a_i=\iota\theta_i(\varpi)\ne0$ and $\alpha_i=\iota\theta_i(z)$; then $\iota\theta_i(z\varpi^m)=\alpha_ia_i^m$.

\emph{$w\nmid\ell$.} Apply \cref{p8:iw:lem:alg} in $Z=M_n(\Qlbar)$ to $S=\rho(s)$, $T=\rho(\phi)$: $\prod_i(T-a_i)=0$ and $\prod_i(ST^m-\alpha_ia_i^m)=\prod_i(\rho(s\phi^m)-\alpha_ia_i^m)=0$. So
$\prod_i(\rho(s)-\alpha_i)=0$.

\emph{$w\mid\ell$.} Let $(e,j)$ be a local datum at $B$, $V=\Qlbar^n$ and $q_w=\ell^{d}$. $j(s)$ acts trivially on the residue field $\Flbar$ of $\Zlbar$ ($e$ identifies it with the residue field of
$B$, compatibly with the actions, since $j(s)(e(a))=e(s(a))$), so the only Weil pair with first entry $s$ is $(s,0)$ ($a\mapsto a^{\ell^{m'}}$ is the identity of the infinite field $\Flbar$ only for $m'=0$); likewise $(\phi,d)$ and $(s\phi^m,md)$ are Weil pairs, and
$\beta_{s\phi^m,md}=\beta_{s,0}\beta_{\phi,d}^m$ (\cref{p8:ld:lem:func}\ref{p8:ld:F1}; $\rho$ is potentially crystalline by finite type). Let $Z$ be the set of $\Bmax$-linear
endomorphisms of $\Bmax\otimes V$ commuting with all $1\otimes a$, $a\in\Qlbar$; it is a $\Qlbar$-algebra through $a\mapsto1\otimes a$, and contains the $\beta$'s (\cref{p8:ld:lem:func}\ref{p8:ld:F2}).
In $Z$, ``$Q$ kills $(g,m')$'' says $Q(\beta_{g,m'})=0$. So \cref{p8:iw:lem:alg} with $S=\beta_{s,0}$, $T=\beta_{\phi,d}$ gives $\prod_i(\beta_{s,0}-\alpha_i)=0$: $\prod_i(X-\alpha_i)$ kills $(s,0)$.
\end{proof}

\subsection{The index induction}\label{p8:iw:sec:ind}
\begin{definition}[Fields, and the named inputs]\label{p8:iw:def:step}
Let $\iwF$ be the class of fields $E\subset\Qbar$ of \S\ref{p8:gbc:sec:step}: CM fields with a CM type, containing a primitive $5040$-th root of unity, with Weil data (Part~III,
\xlab{p3:def:weildata}); for $E\in\iwF$, forms on $I_n$, eigenforms with a system (\cref{p8:or:def:eig}), attached representations, local data and the representation of $\GL_n(E_w)$ at a split $w$ are as in
\cref{p8:subsec:data,p8:lv:sec}, read over $E$. The field $E$ of \cref{p8:subsec:data} lies in $\iwF$ (Part~III, \S\xlab{p3:subsec:notation} and \xlab{p3:lem:weildataexist}).
\begin{enumerate}[label=\textup{(FLD)},leftmargin=*]
\item For every $E\in\iwF$: \cref{p8:thm:main}(i) holds over $E$ for eigenforms with a system, and \cref{p8:lv:cor:unr} holds over $E$ for them
(proved: \cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}, in their forms for eigenforms with a system over every field of $\iwF$.)
\end{enumerate}
\begin{enumerate}[label=\textup{(STEP)},leftmargin=*]
\item Let $E\in\iwF$, $w$ a split place of $E$, $B$ a place of $\Qbar$ above $w$, $p$ a prime, $\eta\colon E_w^\times\to\Q/\Z$ a homomorphism with $\eta\ne0$, $p\eta=0$ and $\eta(\varepsilon^{q_w-1})=0$ for
$\varepsilon\in\cO_w^\times$, and $f$ an eigenform of weight $\lambda$ on $I_n$ over $E$ with system $P$, which at $w$ is an Iwahori eigenvector for $\theta$. Then:
\begin{enumerate}[label=\textup{(STEP\arabic*)},leftmargin=*]
\item \textup{(ST1; \cref{p8:sf:thm:st1}.)} There is a step $(\nu,u)$ of degree $p$ with local character $\eta$ at $B$ (\cref{p8:gbc:def:steploc}); $E'=E'_\nu\in\iwF$ with the CM type over that of $E$.
\item \textup{(Iwahori base change; \cref{p8:jb:cor:step2}.)} For such $(\nu,u)$ there are an eigenform $f'$ of weight $\bcm\lambda$ on $I_n$ over $E'$ with a system $P'$, which is a weak base change of $f$ off
$\{w\}$ (\cref{p8:gbc:thm:wgen}(b)) and which at $u$ is an Iwahori eigenvector for $\theta\circ\iwN=(\theta_b\circ\iwN_{E'_u/E_w})_b$.
\item \textup{(Descent; \cref{p8:gbc:prop:desc}.)} For $f,f'$ as in (STEP2), $\rho$ attached to $P$ and $\rho'$ attached to $P'$: if $\rho'$ is of finite type at $B$, so is $\rho$; if
$w\mid\ell$ and $\rho'$ has the jumps $J_{\sigma'}(\bcm\lambda)$ at $B$, $\rho$ has the jumps $J_\sigma(\lambda)$ at $B$; and for $s\in N_\nu$ and $Q\in\Qlbar[X]$, if $Q$ kills $s$ at $B$ for $\rho'$, it does
for $\rho$.
\end{enumerate}
\end{enumerate}
\end{definition}

\begin{lemma}[\NumberTag{ALG}\enspace Index one]\label{p8:iw:lem:index1}
Let $E\in\iwF$, $f$, $P$, $\rho$, $w$, $B$, $\theta$ be as in \textup{(STEP)} with $\rho$ attached to $P$, and $(s,z)$ with $k\ge1$ and $|\theta_1(z)|\ge\dots\ge|\theta_n(z)|$. Let
$D=\{a\in E_w^\times:(|a|,\theta(a))\in\langle(|z|,\theta(z))\rangle\}$, $\theta(a)=(\theta_b(a))_b$, $\langle\ \rangle$ the subgroup generated. Then $D$ is a subgroup of finite index containing $1+\mathfrak p_w$ and the $\varepsilon^{q_w-1}$, $\varepsilon\in\cO_w^\times$. If $D=E_w^\times$, then $k=1$, the $\theta_b$ are unramified, and \textup{(b)} holds for $(s,z)$
(by \textup{(FLD)}, which holds: \cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}).
\end{lemma}
\begin{proof}
$D$ is the preimage of a subgroup under a homomorphism. By \cref{p8:iw:lem:units}(a),(b) (for $f$, at $w$), $\theta_b=1$ on $1+\mathfrak p_w$ and at $\varepsilon^{q_w-1}$, where also $|\cdot|=1$; so these
lie in $D$ (exponent $0$). $E_w^\times/(1+\mathfrak p_w)\cong\Z\times k_w^\times$ through $a\mapsto(\ord a,\overline{a\varpi^{-\ord a}})$ for a fixed uniformiser $\varpi$; the image of $z$ is $(k,c)$, and every
$(m,d)$ is congruent modulo $\langle(k,c)\rangle$ to one with $0\le m<k$; so $[E_w^\times:D]\le[\Z\times k_w^\times:\langle(k,c)\rangle]\le k(q_w-1)$. If $D=E_w^\times$: $\varpi\in D$ gives
$q_w^{-1}=|z|^a=q_w^{-ka}$ for some $a\in\Z$, so $ka=1$ and $k=1$; for a unit $\varepsilon$, $1=|z|^a$ forces $a=0$ and $\theta(\varepsilon)=1$. Then $z$ is a uniformiser, $s$ is a geometric Frobenius at $B$
($s^{-1}$ acts as $a\mapsto a^{q_w}$), and (FLD), i.e.\ \cref{p8:lv:cor:unr} over $E$ with the fixed uniformiser of \cref{p8:lv:sec} taken to be $z$, gives finite type, the jumps, and that $\prod_b(X-\iota\theta_b(z))$ kills
$s$ at $B$ in the stated sense.
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace The index induction]\label{p8:iw:thm:ind}
\textup{(FLD)} and \textup{(STEP)} hold (\cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}; \cref{p8:sf:thm:st1}; \cref{p8:jb:cor:step2}; \cref{p8:gbc:prop:desc}). Let $E\in\iwF$, $f$ an eigenform of weight $\lambda$ on $I_n$ over $E$ with system $P$, $\rho$ attached to $P$, $w$ split, $B$ above $w$, $f$ an Iwahori eigenvector at $w$ for
$\theta$, and $(s,z)$ with $k\ge1$ and $|\theta_1(z)|\ge\dots\ge|\theta_n(z)|$. Then \textup{(b)} holds for $(s,z)$.
\end{theorem}
\begin{proof}
Strong induction on $\mathrm{idx}=[E_w^\times:D]$ (\cref{p8:iw:lem:index1}), for all such data over all fields of $\iwF$ at once. If $\mathrm{idx}=1$, this is \cref{p8:iw:lem:index1}. Let $\mathrm{idx}>1$.

\emph{A character.} Let $p$ be a prime dividing $\mathrm{idx}$. The finite abelian group $A=E_w^\times/D$ has as many homomorphisms to $\Q/\Z$ as elements (it is a product of cyclic groups, and so is
its group of such homomorphisms; duality of finite abelian groups), so by Cauchy's theorem there is $\bar\eta\colon A\to\Q/\Z$ of order $p$; let $\eta$ be its composite with $E_w^\times\to A$. Then $\eta\ne0$, $p\eta=0$, $\eta(D)=0$, and
$\eta(\varepsilon^{q_w-1})=0$ for units ($\varepsilon^{q_w-1}\in D$). Fix $x_0$ with $\eta(x_0)\ne0$.

\emph{The step.} (STEP1) gives $(\nu,u)$ and $E'=E'_\nu\in\iwF$; $u=B\cap E'$ is the only place of $E'$ above $w$, and split. (STEP2) gives $f'$ with system $P'$, an Iwahori eigenvector at $u$ for
$\theta'=\theta\circ\iwN$, $\iwN=\iwN_{E'_u/E_w}$; (FLD) gives $\rho'$ attached to $P'$. Let $e$ be the residue degree of $E'_u/E_w$, so $q_u=q_w^e$.

\emph{$s\in N_\nu$, and $z$ is a norm.} Let $\bar s$ be the image of $s$ in $G_E^\iwab$; it is that of $\Art_w(z)$. By \cref{p8:gbc:def:steploc}, $\nu(\bar s)=0$ and $\orsym\nu(\bar s)=\eta(z)=0$ ($z\in D$), so
$s\in\ker\nu\cap\ker\orsym\nu=N_\nu\subseteq U_\nu=G_{E'}$ (\S\ref{p8:or:sec:setting}). So $s$ fixes $E'$, hence $E'_u$, and $\Art_w(z)$ is trivial on $E'_u$; $E'_u/E_w$ is abelian (its Galois group is a subgroup of the cyclic $\Gal(E'/E)$), so
$z=\iwN y_0$ for some $y_0$ (\cref{p8:iw:lem:cft}(a)), and $k=\ord_wz=e\ord_uy_0$ (\cref{p8:iw:lem:cft}(d)). Put $k'=k/e\ge1$.

\emph{The element at $u$.} $s\in D_B(E')$, and $s^{-1}$ acts on the residue field as $a\mapsto a^{q_w^k}=a^{q_u^{k'}}$. By \cref{p8:iw:lem:cft}(e) for $E'_u$ there is $y\in E'^\times_u$ with $\ord_uy=k'$ and
$\Art_u(y)$ the image of $s$ in $G_{E'_u}^\iwab$. By \cref{p8:iw:lem:cft}(b), $\Art_w(\iwN y)$ is the image of $s$ in $G_{E_w}^\iwab$, i.e.\ $\Art_w(z)$; by (d), $\ord_w(\iwN y)=ek'=k$. So
$c=\iwN y/z$ is a unit with $\Art_w(c)=1$, $c\in1+\mathfrak p_w$ (\cref{p8:iw:lem:cft}(f)), and $\theta_b(\iwN y)=\theta_b(z)$ (\cref{p8:iw:lem:units}(a) for $f$), $|\iwN y|_w=|z|_w$. Hence
$\theta'_b(y)=\theta_b(z)$: $|\theta'_1(y)|\ge\dots\ge|\theta'_n(y)|$, and $\prod_b(X-\iota\theta'_b(y))=\prod_b(X-\iota\theta_b(z))$.

\emph{The index drops.} Let $D'=\{a\in E'^\times_u:(|a|_u,\theta'(a))\in\langle(|y|_u,\theta'(y))\rangle\}$. By \cref{p8:iw:lem:cft}(d), $|a|_u=|\iwN a|_w$, and $\theta'(a)=\theta(\iwN a)$; and
$(|y|_u,\theta'(y))=(|z|_w,\theta(z))$. So $D'=\iwN^{-1}(D)$, and $[E'^\times_u:D']=[\iwN(E'^\times_u)D:D]$. Now $\eta$ vanishes on $D$ and on $\iwN(E'^\times_u)$: for $a\in E'^\times_u$, $\Art_u(a)$ is the image of
some $g\in D_B(E')\subseteq G_{E'}$, and by \cref{p8:iw:lem:cft}(b) $\Art_w(\iwN a)$ is the image of the same $g$, so $\eta(\iwN a)=\orsym\nu(g)=0$ as $G_{E'}=\ker\orsym\nu$. As $\eta(x_0)\ne0$,
$\iwN(E'^\times_u)D\subseteq\ker\eta\subsetneq E_w^\times$, and $[E'^\times_u:D']<\mathrm{idx}$.

\emph{Induction and descent.} The induction hypothesis applies over $E'\in\iwF$ to $f'$, $P'$, $\rho'$, $u$, $B$, $\theta'$ and $(s,y)$ with $k'\ge1$ ($s$ read in $D_B(E')$): $\rho'$ is of finite type at $B$, has the
jumps $J_{\sigma'}(\bcm\lambda)$ at $B$ if $u\mid\ell$ (equivalently $w\mid\ell$), and $\prod_b(X-\iota\theta_b(z))$ kills $s$ at $B$ for $\rho'$. As $s\in N_\nu$, (STEP3) gives the three clauses for $\rho$.
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace \cref{p8:thm:levels}(b)]\label{p8:iw:cor:levelsb}
\textup{(FLD)} and \textup{(STEP)} hold (\cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}; \cref{p8:sf:thm:st1}; \cref{p8:jb:cor:step2}; \cref{p8:gbc:prop:desc}). Then \cref{p8:thm:levels}(b) holds, for every $k\ge0$, at split places above $\ell$ and not above $\ell$; more generally over every $E\in\iwF$ for eigenforms
with a system.
\end{corollary}
\begin{proof}
In \cref{p8:thm:levels}(b), $y$ is a Hecke eigenform with system $P_y$, hence an eigenform with system $P_y$ (\cref{p8:or:sec}, remark after \cref{p8:or:def:eig}), $\rho$ is attached to $P_y$, $y$ is an Iwahori
eigenvector for $\theta$ at $w$ (\cref{p8:lv:def:exp}(b)), and $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$ for a uniformiser. For $k\ge1$, \cref{p8:iw:lem:units}(c) gives
$|\theta_1(z)|\ge\dots\ge|\theta_n(z)|$, and \cref{p8:iw:thm:ind} applies. For $k=0$, \cref{p8:iw:prop:kzero}, with the cases $k\ge1$ just proved. ``Kills $s$ at $B$'' in \cref{p8:thm:levels}(b) is the
clause in the definition of ``(b) holds for $(s,z)$'' (\S\ref{p8:iw:sec:kzero}).
\end{proof}

\begin{remark}[Statements matched with their consumers and suppliers]\label{p8:iw:rem:match}
\emph{\cref{p8:iw:thm:sorted} and \cref{p8:prop:sorted}.} The hypotheses and conclusions (1)--(3) are those of \cref{p8:prop:sorted} word for word (the version there with (3) existential:
``there are a permutation $\varsigma$ with $|\theta_{\varsigma(1)}(\varpi)|\ge\dots\ge|\theta_{\varsigma(n)}(\varpi)|$ and $0\ne z$ in the span of $G\cdot y$, fixed by $I_1$, with
$e_{I_1}(t\cdot z)=(\theta\circ\varsigma)^\natural(t)z$''); $(\theta\circ\varsigma)_i=\theta_{\varsigma(i)}$ as here. Consumers: \S\ref{p8:ds:iwahori}, Step~3 (``By \cref{p8:prop:sorted} there
are $\theta_1,\dots,\theta_n$ and $l$ \dots\ and a non-zero $I_1$-fixed $z'$ in the span of $\GL_n(F)z$''): it supplies a smooth representation on forms with an invariant positive definite product,
finite-dimensional $I_1$-invariants, $\tau_1=\chi$, $\tau_i=1$, and $\tau$-preserving permutation matrices acting by $1$ --- the hypotheses here; \cref{p8:lb:prop:split}, Step~4, likewise
.

\emph{\cref{p8:iw:cor:levelsb} and \cref{p8:prop:sorted}.} \cref{p8:thm:levels}(b): ``$y$ \dots\ fixed by $I_1$ and $e_{I_1}(t\cdot y)=\theta^\natural(t)y$ for all dominant $t$, where $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$
for a uniformiser $\varpi$. Let $s\in D_B$ with $s^{-1}$ acting on the residue field of $B$ as $x\mapsto x^{q_w^k}$, and $z\in E_w^\times$ with $v(z)=k$ whose image under local reciprocity is the image
of $s$. Then $\rho$ is of finite type at $B$,
(if $w\mid\ell$) has the jumps $J_\sigma(\lambda)$ at $B$, and $\prod_i(X-\iota\theta_i(z))$ kills $s$ at $B$ (if $w\mid\ell$: kills $(s,m)$ for the Weil pairs $(s,m)$).''
This is \S\ref{p8:iw:sec:kzero}'s ``(b) holds for $(s,z)$'', for every $k\ge0$. Consumers: \S\ref{p8:ds:iwahori}, Step~3, at $g=s\tau^b$ with $z=\varpi u^b$ ($k=1$) and at $g\in I_B$ with $z=\varepsilon$
($k=0$), $w\nmid\ell$; \cref{p8:lb:cor:one}, at $s\in I_B$ with $z=u$ a unit ($k=0$), at $w\nmid\ell$ and at $w\mid\ell$ (where the only Weil pair of an inertial $s$ is $(s,0)$, as shown in
the proof of \cref{p8:iw:prop:kzero}). The $\theta_i$ there are tamely ramified (\cref{p8:lb:rem:feed}); nothing here assumes them unramified.

\emph{Suppliers.} \cref{p8:lv:cor:unr}: ``$y$ \dots\ an Iwahori eigenvector for $\theta$ at $w$ \dots\ with all $\theta_i$ unramified and $|\theta_1(\varpi)|\ge\dots\ge|\theta_n(\varpi)|$ \dots\ for every
geometric Frobenius $s$ at $B$ the polynomial $\prod_i(X-\iota\theta_i(\varpi))$ kills $s$''; used in \cref{p8:iw:lem:index1} with $\varpi:=z$ (the setting of \cref{p8:lv:sec} fixes an arbitrary uniformiser), over $E$ and,
through (FLD), over the fields of $\iwF$. \cref{p8:sd7:prop:inj}: ``For every representation $\varrho$ of $\GL_a(F)$, $U_{t_0}$ is injective on $V^{I_1}$''. \cref{p8:ld:sec},
\cref{p8:ld:lem:func}\ref{p8:ld:F1}, \ref{p8:ld:F2}: multiplicativity of $\beta$ on Weil pairs and commutation with the coefficients, for any local group, used at $(D_B,j)$
(\cref{p8:ld:lem:open}). \cref{p8:gbc:prop:desc}: its (i)--(iii) are (STEP3), with $\chi=\nu$, $Z=\{w\}$, $a=n$. \cref{p8:gbc:def:steploc} and (ST1): (STEP1). \cref{p8:m6:sec},
\cref{p8:m6:thm:all}: \cref{p8:thm:main} over $E$ and over the other fields of $\iwF$, for eigenforms with a system; with \cref{p8:lv:cor:unr}, in its form for them, this proves (FLD).
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:iw:rem:corr}
The proof of \cref{p8:iw:prop:sort} uses an inversion count in place of a lexicographic maximum, and \cref{p8:iw:lem:vanish} gives an explicit bound. The formal proof states \cref{p8:iw:lem:units} for the representation on forms; the same argument here applies to any smooth representation. For \cref{p8:iw:lem:cft}, this text cites local class field theory in place of proving it directly.
\end{remark}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\providecommand{\Ohat}{\widehat{\cO}}
\providecommand{\Ah}{\mathbb A}
\providecommand{\orsym}{\operatorname{sym}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\xlab}[1]{\texttt{#1}}
\newcommand{\sfD}{\mathfrak D}
\newcommand{\sfd}{\mathfrak d}
\newcommand{\sfab}{E^{\rm ab}}

\section{Prime-degree step fields and Weil data}\label{p8:sf:sec}

This section proves (ST1)--(ST3) of \S\ref{p8:gbc:sec:step}. The Grunwald theorem in prime exponent, $p=2$ included (\cref{p8:sf:thm:grunwald}): over a totally complex field, a character of exponent $p$ of the Galois group whose composite with the reciprocity map agrees with a given character of the finite ideles at finitely many places and on the local units at every place whose norm is not a prime number; the step criterion for a character of exponent $p$ (\cref{p8:sf:thm:stepfield}; \cref{p8:wbc:thm:qs} proves the quadratic case inside (QS)); (ST3): Weil data lift to a CM extension whose relative different is prime to the conjugation-fixed places (\cref{p8:sf:thm:weil}); (ST1) and (ST2) (\cref{p8:sf:thm:st1,p8:sf:cor:st2}), and that the step fields satisfy every standing hypothesis imposed on $E$ in this Part (\cref{p8:sf:prop:standing}). The argument uses \cref{p8:or:lem:DI,p8:or:lem:split,p8:or:lem:cft,p8:wbc:thm:qs,p8:bc:def:step,p8:bc:lem:cft,p8:bc:lem:cftf,p8:sd9:lem:unram} and Part~III, \xlab{p3:def:weildata}; field-independence requirements are discussed in \cref{p8:sf:rem:fieldindep}.

\phantomsection\label{p8:sf:sec:intro}

\Cref{p8:thm:levels}(a), (b) are proved by two inductions over towers of step fields (\cref{p8:gbc:sec}). Each step is a cyclic
extension $E'/E$ of prime degree $p$ in which the level place $w$ (split over $\Ep$) has a single place $u$ above it, with a prescribed local behaviour
at $w$, and $E'$ must again carry Weil data, so that \cref{p8:thm:main} can be applied over $E'$ and the induction can continue. This text proves the
three statements of \cref{p8:gbc:sec} that do this. We quote the hand-off.

\emph{\cref{p8:gbc:def:steploc} (quoted).} ``Let $\eta\colon E_w^\times\to\Q/\Z$ be a character. A step of degree $p$ with local character $\eta$
at $B$ is a pair $(\nu,u)$: a character $\nu$ of $G_E$ (\S\ref{p8:or:sec:setting}) and a finite place $u$ of $E'=E'_\nu$, such that: $E'$ carries
Weil data; $(E'/E,\mu_\nu)$ is a step (\cref{p8:bc:def:step}) with $[E':E]=p$; $u$ is split; $u$ is the only place of $E'$ above $w$; $u=B\cap E'$;
and for $x\in E_w^\times$, $\nu$ vanishes on $\Art_w(x)$ and $\orsym\nu(\Art_w(x))=\eta(x)$
\dots; $E'$ is a CM field, carrying the CM type over $\Phi$, for which its Weil data are taken, and $\mu_{5040}\subseteq E\subseteq E'$.'' Here $E$ is a CM field with CM type $\Phi$,
$\mu_{5040}\subseteq E$, with Weil data; $w$ is a split finite place, $B$ a place of $\Qbar$ above $w$, $p$ a prime. (ST1): ``If $\eta\ne1$, $p\eta=0$,
and $\eta(x^{q_w-1})=0$ for every unit $x$ of $E_w$, then a step of degree $p$ with local character $\eta$ at $B$ exists.'' (ST2): ``For every prime
$p$ there are $\eta$ and a step $(\nu,u)$ of degree $p$ with local character $\eta$ at $B$ such that $\orsym\nu$ vanishes on $I_B(E)$, $u$ is
unramified over $w$, and $q_u=q_w^p$.'' (ST3): ``If $E\subseteq E'$ are CM fields with compatible CM types, $E$ has Weil data,
$\mu_{5040}\subseteq E'$, and no finite place of $E'$ fixed by conjugation divides the relative different, then $E'$ has Weil data: $\jmath$ is kept, the
splitting character is $\upsilon\circ\NmLK{E'}{E}$, and a new idele with prescribed orders absorbs the different.''

The first application starts with $\chi$ of prime order $p$, trivial on a subgroup containing the $(q_w-1)$-th powers of units, and requires $u$ to be the only place above $w$ and to lie below $A$. The second application uses the inert step. Both use the all-ranks theorem over the step field, whose field hypotheses are a CM type and Weil data.

\emph{Conventions.} As in \S\ref{p8:or:sec:setting}: $\Qbar\subset\C$, $\cc$ complex conjugation, $G_L=\Gal(\Qbar/L)$, $D_B(L)\supseteq I_B(L)$ for a
place $B$ of $\Qbar$; a \emph{character} of $G_L$ is a continuous homomorphism $\chi\colon G_L\to\Q/\Z$; $\chi^{\cc}(g)=\chi(\cc g\cc)$,
$\orsym\chi=\chi+\chi^{\cc}$, $U_\chi=\ker\orsym\chi$, $N_\chi=U_\chi\cap\ker\chi$, $E'_\chi=\Qbar^{U_\chi}$, $L_\chi=\Qbar^{\ker\chi}$, $\mu_\chi$;
$\iota_w(x)$ is the finite idele with component $x$ at $w$ and $1$ elsewhere. For a finite place $w$ of a number field, $E_w$, $\cO_w$, $q_w$, $\ord_w$ are
the completion, its integers, the norm and the normalised valuation. For an idele $a$ of a CM field, $\bar a$ is the conjugate idele, with component
$\cc(a_{\bar v})$ at $v$ (\S\ref{p8:bc:sec:notation}); here $\cc\colon E_{\bar v}\to E_v$ is the continuous extension of conjugation, which maps
$\cO_{\bar v}^\times$ onto $\cO_v^\times$. So $\overline{\iota_w(x)}=\iota_{\bar w}(\cc x)$. For a number field $L$, $\sfd_L$ is its different over $\Q$ and,
for $L\supseteq K$, $\sfD_{L/K}$ the relative different.

\subsection{The reciprocity map on finite ideles}\label{p8:sf:sec:art}

Let $E\subset\Qbar$ be a number field and $\sfab\subset\Qbar$ its maximal abelian extension. For a finite abelian $L/E$ in $\Qbar$ and $a\in\Af(E)^\times$,
$(a,L/E)$ is the global norm residue symbol of the idele with component $1$ at the infinite places and $a$ at the finite places (\cref{p8:or:sec},
\S\ref{p8:or:sec:setting}). For $L\subseteq L'$ finite abelian, $(a,L'/E)|_L=(a,L/E)$ (\cref{p8:bc:lem:cft}, (CFT3), with $K=K'$). So there is a unique
$\Art(a)\in\Gal(\sfab/E)$ with
\[
\Art(a)|_L=(a,L/E)^{-1}\qquad\text{for every finite abelian }L/E .
\]
A character $\chi$ of $G_E$ factors through $\Gal(\sfab/E)$ (its kernel contains the commutators); we write $\chi(\Art a)$. If $\bar\chi$ is the character of
$\Gal(L_\chi/E)$ induced by $\chi$, then $\chi(\Art a)=-\bar\chi((a,L_\chi/E))$, so $\mu_\chi(a)=\exp(-2\pi i\,\chi(\Art a))$.

\emph{Local symbols.} Let $w$ be a finite place, $B$ above $w$, $L/E$ finite abelian, $\mathfrak P=B\cap L$. As in Part~VII, \S\xlab{subsec:p7g-conv},
$\Art_w(x)=(x,E_w^{\rm ab}|E_w)^{-1}$, read in $\Gal(L/E)$ through $\Gal(L_{\mathfrak P}/E_w)\hookrightarrow\Gal(L/E)$, whose image is the decomposition
group $D_{\mathfrak P}$ (\cite[Ch.~II, (9.6) Prop., p.~170]{Neukirch1999}). By (CFT3) (\cite[Ch.~VI, (5.6) Prop., p.~391]{Neukirch1999}),
$(\iota_w(x),L/E)=(x,L_{\mathfrak P}/E_w)$. Hence
\begin{equation}\label{p8:sf:eq:local}
\Art(\iota_w(x))=\Art_w(x)\quad\text{in }\Gal(\sfab/E),\qquad x\in E_w^\times .
\end{equation}
So the last two conditions of \cref{p8:gbc:def:steploc} read: $\nu(\Art\iota_w(x))=0$ and $\orsym\nu(\Art\iota_w(x))=\eta(x)$ for all $x\in E_w^\times$.

\begin{lemma}[\NumberTag{ALG}\enspace The reciprocity map]\label{p8:sf:lem:art}
Let $\chi$ be a character of $G_E$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $a\mapsto\chi(\Art a)$ is a homomorphism $\Af(E)^\times\to\Q/\Z$ with open kernel; if $E$ is totally complex, it vanishes on $E^\times$.
\item Let $B$ be a place of $\Qbar$ above a finite place $w$. The set of values $\chi(\Art\iota_w(x))$, $x\in E_w^\times$, is $\chi(D_B(E))$, and the set
of values $\chi(\Art\iota_w(x))$, $x\in\cO_w^\times$, is $\chi(I_B(E))$. In particular $\chi(I_B(E))=0$ if and only if $\chi(\Art\iota_w(x))=0$ for all
$x\in\cO_w^\times$.
\item If $E$ is a CM field, then $\chi^{\cc}(\Art a)=\chi(\Art\bar a)$, hence $\orsym\chi(\Art a)=\chi(\Art a)+\chi(\Art\bar a)$, for all
$a\in\Af(E)^\times$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The kernel is that of $\mu_\chi$. The first two bullets of the proof of (S4) in \cref{p8:wbc:thm:qs} (``Open kernel'', ``Trivial on
$E^\times$''), prove that $\mu_\chi$ has open kernel, and that it is trivial on $E^\times$ when $E$ is totally complex; they use of $\chi$ only that
$L_\chi/E$ is finite abelian.

(b) Let $L=L_\chi$, $\mathfrak P=B\cap L$. The local symbol $(\cdot,L_{\mathfrak P}/E_w)$ maps $E_w^\times$ onto $\Gal(L_{\mathfrak P}/E_w)$
(\cite[Ch.~V, (1.3) Thm., p.~320]{Neukirch1999}) and $\cO_w^\times=U^{(0)}_w$ onto the ramification group $G^0=G_0$, the inertia group
(\cite[Ch.~V, (6.2) Thm., p.~354]{Neukirch1999} with $n=0$; \cite[Ch.~II, \S10, pp.~177, 180]{Neukirch1999}). Under
$\Gal(L_{\mathfrak P}/E_w)\cong D_{\mathfrak P}$ the inertia group goes to $I_{\mathfrak P}$ \cite[Ch.~II, (9.6) Prop., p.~170]{Neukirch1999}. Restriction
maps $D_B(E)$ onto $D_{\mathfrak P}$ and $I_B(E)$ onto $I_{\mathfrak P}$ (\cref{p8:or:lem:DI}). As $\chi(s)=\bar\chi(s|_L)$ and
$\chi(\Art\iota_w(x))=\bar\chi((x^{-1},L_{\mathfrak P}/E_w))$ by \eqref{p8:sf:eq:local}, and $x\mapsto x^{-1}$ preserves $E_w^\times$ and $\cO_w^\times$, both
sets of values agree.

(c) Let $L_1=L_\chi\cdot\cc(L_\chi)$, a finite abelian extension with $\cc L_1=L_1$, and $\chi_1$, $\chi_1^{\cc}$ the characters of $\Gal(L_1/E)$ induced by
$\chi$, $\chi^{\cc}$. The proof of (S4) in \cref{p8:wbc:sec} (third bullet) shows, from \cite[Ch.~IV, (6.4), p.~302]{Neukirch1999}, that
$(\bar z,L_1/E)=\cc\,(z,L_1/E)\,\cc^{-1}$ for $z\in\Af(E)^\times$. Hence
$\chi(\Art\bar z)=-\chi_1(\cc(z,L_1/E)\cc)=-\chi^{\cc}_1((z,L_1/E))=\chi^{\cc}(\Art z)$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace $p$-th powers in a local field]\label{p8:sf:lem:powopen}
Let $F$ be the completion of a number field at a finite place and $n\ge1$. Then $F^{\times n}$ is an open subgroup of $F^\times$ of finite index.
\end{lemma}
\begin{proof}
The unit group $U$ of $F$ is open and compact. $(U:U^n)$ and $(F^\times:F^{\times n})$ are finite \cite[Ch.~II, (5.8) Cor., p.~142]{Neukirch1999}. $U^n$ is
compact (the image of $U$ under $x\mapsto x^n$), hence closed in $U$; being closed of finite index, it is open in $U$ (its complement is a finite union of
closed cosets), hence open in $F^\times$. So $F^{\times n}\supseteq U^n$ is open.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\enspace Characters from characters of the finite ideles]\label{p8:sf:lem:exist}
Let $E$ be totally complex (not used in the proof) and $\theta\colon\Af(E)^\times\to\Q/\Z$ a homomorphism with open kernel, trivial on $E^\times$, with $m\theta=0$ for some
$m\ge1$. Then there is a character $\chi$ of $G_E$ with $\chi(\Art a)=\theta(a)$ for all $a\in\Af(E)^\times$. If $p\theta=0$, then $p\chi=0$.
\end{lemma}
\begin{proof}
Write ideles of $E$ as $(a_\infty,a)$ with $a_\infty$ in the product of the completions at the infinite places, and put $\Theta(a_\infty,a)=\theta(a)$. Then
$\Theta$ is a homomorphism on the idele group, trivial on $E^\times$ (diagonally embedded), and its kernel contains the open subgroup
$\prod_{v\mid\infty}E_v^\times\times\ker\theta$. So $\Theta$ induces a homomorphism of the idele class group $C_E$ whose kernel $N$ is open, hence
closed; $N$ has finite index, since $\Theta$ takes values in the finite group $\frac1m\Z/\Z$. By the existence theorem \cite[Ch.~VI, (6.1) Thm.,
p.~395]{Neukirch1999}, $N=\NmLK LEC_L$ for a finite abelian extension $L/E$, which we take inside $\Qbar$. By the reciprocity law
\cite[Ch.~VI, (5.5) Thm., p.~391]{Neukirch1999}, $(\cdot,L/E)\colon C_E\to\Gal(L/E)$ is surjective with kernel $N$; so
$\Theta=\chi_0\circ(\cdot,L/E)$ for a unique homomorphism $\chi_0\colon\Gal(L/E)\to\Q/\Z$. Let $\chi=-\chi_0\circ\mathrm{res}_L$, a character of $G_E$ (its
kernel contains the open subgroup $G_L$). For $a\in\Af(E)^\times$, $\chi(\Art a)=\chi_0((a,L/E))=\Theta(1,a)=\theta(a)$. If $p\theta=0$, then $p\chi_0$
vanishes on the image of $(\cdot,L/E)$, which is all of $\Gal(L/E)$; so $p\chi=0$.
\end{proof}

\subsection{Grunwald's theorem in prime exponent}\label{p8:sf:sec:grunwald}

\begin{lemma}[\NumberTag{IW}\enspace Kummer]\label{p8:sf:lem:kummer}
Let $E$ be a number field, $p$ a prime, $x\in E^\times$ not a $p$-th power in $E$, and $r\in\Qbar$ with $r^p=x$. Some $g\in G_{E(\mu_p)}$ has $gr\ne r$.
\end{lemma}
\begin{proof}
Otherwise $r$ lies in $F=E(\mu_p)$, the fixed field of $G_{E(\mu_p)}$. $\Gal(F/E)$ embeds into $(\Z/p)^\times$ (by its action on $\mu_p$), so $d=[F:E]$
divides $p-1$ and is prime to $p$. With $\NmLK FE$ the norm, $\NmLK FE(r)^p=\NmLK FE(x)=x^d$. Choose $a,b\in\Z$ with $ad+bp=1$; then
$x=(x^d)^a(x^b)^p=\bigl(\NmLK FE(r)^ax^b\bigr)^p$ is a $p$-th power in $E$, a contradiction.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Local $p$-th powers]\label{p8:sf:lem:localpow}
Let $E$, $p$, $x\in E^\times$, $r\in\Qbar$ with $r^p=x$ be as above, $w$ a finite place of $E$ such that $x$ is a $p$-th power in $E_w$, and $B$ a place of $\Qbar$
above $w$. Then every $g\in D_B(E)\cap G_{E(\mu_p)}$ fixes $r$.
\end{lemma}
\begin{proof}
$L=E(\mu_p,r)$ is the splitting field of $X^p-x$ over $E$, so finite Galois. Let $\mathfrak P=B\cap L$. By \cref{p8:or:lem:DI}, $g|_L\in D_{\mathfrak P}$,
and by \cite[Ch.~II, (9.6) Prop., p.~170]{Neukirch1999} there is $\hat g\in\Gal(L_{\mathfrak P}/E_w)$ with $\hat g|_L=g|_L$. Let $y\in E_w$ with $y^p=x$. In
$L_{\mathfrak P}$, $(r/y)^p=1$; the $p$ roots of $X^p-1$ in the field $L_{\mathfrak P}$ are the $p$ elements of $\mu_p\subset L$, so $r=\zeta y$ with
$\zeta\in\mu_p$. Then $\hat g(r)=g(\zeta)\hat g(y)=\zeta y=r$, since $g$ fixes $\mu_p$ and $\hat g$ fixes $E_w$.
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Chebotarev at places of prime norm]\label{p8:sf:lem:cheb}
Let $L/E$ be a finite Galois extension in $\Qbar$, $\tau\in\Gal(L/E)$, and $T$ a finite set of finite places of $E$. There are a finite place $w\notin T$
with $q_w$ a prime number, a place $B$ of $\Qbar$ above $w$, and $s\in D_B(E)$ with $s|_L=\tau$.
\end{lemma}
\begin{proof}
Let $M$ be the set of finite places $\mathfrak p$ of $E$ whose norm $\mathfrak N\mathfrak p$ is not a prime number. Each $\mathfrak p\in M$ lies above a prime
number $\ell'$ with $\mathfrak N\mathfrak p=\ell'^f$, $f\ge2$, and at most $[E:\Q]$ places lie above $\ell'$ \cite[Ch.~I, (8.2) Prop., p.~46]{Neukirch1999}; so
$\sum_{\mathfrak p\in M\cup T}\mathfrak N\mathfrak p^{-s}\le\#T+[E:\Q]\sum_{\ell'}\ell'^{-2}$ is bounded for real $s>1$. The sum over all $\mathfrak p$ tends to
$\infty$ as $s\to1+$ (\cite[Ch.~VII, \S13, p.~543]{Neukirch1999}: it is $\sim\log\frac1{s-1}$). So every set of places contained in $M\cup T$ has Dirichlet
density $0$ (\cite[Ch.~VII, (13.1) Def., p.~542]{Neukirch1999}). By Chebotarev's density theorem \cite[Ch.~VII, (13.4) Thm., p.~545]{Neukirch1999}, the set
$P_{L|E}(\tau)$ of places $\mathfrak p$ of $E$ unramified in $L$ such that some $\mathfrak P\mid\mathfrak p$ of $L$ has Frobenius automorphism $\tau$ has
density $\#(\tau)/\#\Gal(L/E)>0$. Hence it contains some $w\notin M\cup T$, with $\mathfrak P\mid w$ whose Frobenius automorphism is $\tau$; in particular
$\tau\in D_{\mathfrak P}$. Let $B$ be a place of $\Qbar$ above $\mathfrak P$ (it exists: extend the valuation of $L_{\mathfrak P}$ to an algebraic closure
\cite[Ch.~II, (4.8) Thm., p.~131]{Neukirch1999} and restrict it along an $L$-embedding of $\Qbar$ into that algebraic closure); by
\cref{p8:or:lem:DI} some $s\in D_B(E)$ restricts to $\tau$.
\end{proof}

\begin{theorem}[\NumberTag{ALG}\,\NumberTag{GAL}\,\CombinatoricsTag{COMB}\enspace Grunwald's theorem in prime exponent]\label{p8:sf:thm:grunwald}
Let $E$ be a totally complex number field, $p$ a prime ($p=2$ included), $S$ a finite set of finite places of $E$, and $\psi\colon\Af(E)^\times\to\Q/\Z$ a
homomorphism with open kernel and $p\psi=0$ ($\psi$ need not vanish on $E^\times$). Then there is a character $\chi$ of $G_E$ with $p\chi=0$ and
\[
\chi(\Art\iota_u(x))=\psi(\iota_u(x))\qquad\text{whenever } u\in S,\ x\in E_u^\times,\ \text{or } q_u \text{ is not a prime number and } x\in\cO_u^\times .
\]
\end{theorem}
\begin{proof}
For a finite set $T$ of finite places let $U_T=\{a\in\Af(E)^\times:a_v\in\cO_v^\times\text{ for }v\notin T\}$, an open subgroup, and $E_T=E^\times\cap U_T$, the
group of $T$-units.

\emph{Step 1: a set $T\supseteq S$ with $\Af(E)^\times=E^\times U_T$.} The ideal class group of $E$ is finite \cite[Ch.~I, (6.3) Thm., p.~36]{Neukirch1999};
choose ideals $\mathfrak a_1,\dots,\mathfrak a_h$ representing the classes and let $T$ be $S$ together with the places dividing some $\mathfrak a_i$. For
$a\in\Af(E)^\times$, the ideal $\prod_vv^{\ord_v(a_v)}$ is $x\mathfrak a_i$ for some $i$ and $x\in E^\times$; then $b=x^{-1}a$ has
$\prod_vv^{\ord_v(b_v)}=\mathfrak a_i$, so $b\in U_T$ and $a=xb$.

\emph{Step 2: auxiliary places.} By the $S$-unit theorem \cite[Ch.~I, (11.7) Cor., p.~71]{Neukirch1999} (with Neukirch's $S$ our $T$), $E_T$ is a
finitely generated abelian group, so $E_T/E_T^p$ is finite. For $x\in E_T$ and $y\in E_T$, $\psi(xy^p)=\psi(x)+p\psi(y)=\psi(x)$; let $\mathcal Q$ be the set
of classes $c\in E_T/E_T^p$ on which $\psi\ne0$, and for $c\in\mathcal Q$ choose a representative $x_c$ and $r_c\in\Qbar$ with $r_c^p=x_c$. Then $x_c$ is
not a $p$-th power in $E$ (if $x_c=z^p$, $\psi(x_c)=p\psi(z)=0$). By \cref{p8:sf:lem:kummer} some $g_c\in G_{E(\mu_p)}$ moves $r_c$. Let
$L_c=E(\mu_p,r_c)$, finite Galois over $E$. By \cref{p8:sf:lem:cheb} (for $L_c$, $\tau=g_c|_{L_c}$ and $T$) there are a finite place $w_c\notin T$ with
$q_{w_c}$ prime, a place $B_c$ above $w_c$, and $s_c\in D_{B_c}(E)$ with $s_c|_{L_c}=g_c|_{L_c}$; so $s_c$ fixes $\mu_p$ and moves $r_c$.

\emph{Step 3: an open subgroup on whose principal elements $\psi$ vanishes.} Let
\[
U=\{a\in U_T: a_{w_c}\in(E_{w_c}^\times)^p\text{ for every }c\in\mathcal Q\}.
\]
It is an open subgroup of $\Af(E)^\times$ (finitely many conditions, each open by \cref{p8:sf:lem:powopen}). Let $x\in E^\times\cap U$; we show
$\psi(x)=0$. Suppose not. Then $x\in E_T$, and its class $c$ lies in $\mathcal Q$; write $x_c=xy^p$ with $y\in E_T$. As $x$ is a $p$-th power in $E_{w_c}$, so is
$x_c$. By \cref{p8:sf:lem:localpow} (for $x_c$, $r_c$, $w_c$, $B_c$), $s_c\in D_{B_c}(E)\cap G_{E(\mu_p)}$ fixes $r_c$, a contradiction.

\emph{Step 4: a character of the finite ideles.} On the subgroup $E^\times U$ put $\theta_0(xa)=\psi(a)$ ($x\in E^\times$, $a\in U$). This is well defined: if
$xa=x'a'$, then $x'^{-1}x=a'a^{-1}\in E^\times\cap U$, so $\psi(a')-\psi(a)=0$ by Step~3. $\theta_0$ is a homomorphism, zero on $E^\times$, equal to $\psi$ on
$U$. As $\Q/\Z$ is divisible, hence an injective $\Z$-module, $\theta_0$ extends to a homomorphism $\theta\colon\Af(E)^\times\to\Q/\Z$. Its kernel contains the
open subgroup $\ker\psi\cap U$, so it is open. Moreover $p\theta=0$: write $a=xb$ with $x\in E^\times$, $b\in U_T$ (Step~1); then $b^p\in U$ (its component at
$w_c$ is a $p$-th power), so $p\theta(a)=p\theta(x)+\theta(b^p)=0+\psi(b^p)=p\psi(b)=0$.

\emph{Step 5.} By \cref{p8:sf:lem:exist} ($E$ is totally complex) there is a character $\chi$ with $\chi(\Art a)=\theta(a)$ for all $a$ and $p\chi=0$. If
$u\in S$ and $x\in E_u^\times$: $\iota_u(x)\in U_T$ since $u\in T$, and its component at each $w_c$ is $1$ since $w_c\notin T\ni u$; so $\iota_u(x)\in U$ and
$\chi(\Art\iota_u(x))=\theta(\iota_u(x))=\psi(\iota_u(x))$. If $q_u$ is not prime and $x\in\cO_u^\times$: $\iota_u(x)\in U_T$, and $u\ne w_c$ for all $c$ since
$q_{w_c}$ is prime; so again $\iota_u(x)\in U$.
\end{proof}

\begin{remark}[The case $p=2$, and the literature]\label{p8:sf:rem:grunwald}
The proof is uniform in $p$; for $p=2$, $E(\mu_2)=E$ and \cref{p8:sf:lem:kummer} is immediate. The special case of the Grunwald--Wang theorem concerns
exponents divisible by $8$ and does not arise in prime exponent. The theorem controls the character at the finitely many places of $S$ and on the units at
the infinitely many places of non-prime norm; this second control is what the steps use (\cref{p8:sf:lem:grunchar}). The formal proof's header names Artin--Tate,
\emph{Class Field Theory} (1968), ch.~X, and S.~Wang, \emph{Grunwald--Wang theorem, an effective version}, arXiv 1401.0389 (2014), as printed there; neither is
held. The held source \cite[Ch.~VI, \S6, Exercises~6--7, pp.~404--405]{Neukirch1999} states Grunwald's theorem as an exercise for finitely many places,
without the control at the other places. The proof above is the formal proof's, written with the cited theorems of class field theory; it does not use the exercise.
\end{remark}

\subsection{The field cut out by the symmetrised character}\label{p8:sf:sec:step}

\begin{theorem}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace The step criterion]\label{p8:sf:thm:stepfield}
Let $E$ be a CM field with CM type $\Phi$ and $\mu_{5040}\subseteq E$, $p$ a prime, and $\chi$ a character of $G_E$ with $p\chi=0$ and $\orsym\chi\ne0$, such
that $\orsym\chi(I_B(E))=0$ for every place $B$ of $\Qbar$ above a finite place $w$ with $p\in w$. Let $E'=E'_\chi$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $E'/E$ is cyclic of degree $p$; $E'$ is a CM field, $\cc E'=E'$, and conjugation of $E'$ is the restriction of $\cc$; $\Phi'=\{\tau'\colon E'\to\C:\tau'|_E\in\Phi\}$
is a CM type of $E'$ over $\Phi$; $\mu_{5040}\subseteq E'$; $E'/E'^+$ is unramified at every finite place;
\item $(E'/E,\mu_\chi)$ is a step (\cref{p8:bc:def:step});
\item if $B$ lies above a finite place $w$ of $E$ and $\orsym\chi(I_B(E))=0$, then $w$ is unramified in $E'$ and no place of $E'$ above $w$ divides
$\sfD_{E'/E}$;
\item for every finite place $w$ of $E$ and $B$ above it, the number $g$ of places of $E'$ above $w$ satisfies $g\cdot[D_B(E):D_B(E)\cap U_\chi]=p$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) $\orsym\chi$ takes values in $\frac1p\Z/\Z$ ($p\chi=0$) and is not zero, so its image has order $p$ and $U=U_\chi$ is an open normal subgroup of index $p$;
by Galois theory \cite[Ch.~II, \S9, p.~167]{Neukirch1999}, $E'=\Qbar^U$ is Galois over $E$ with group $G_E/U\cong\Z/p$. Since
$\orsym\chi(\cc g\cc)=\chi(\cc g\cc)+\chi(g)=\orsym\chi(g)$, $\cc U\cc=U$ and $\cc E'=E'$. \emph{CM.} Let $\varphi\colon E'\to\C$ be an embedding and extend it to
$J\colon\Qbar\to\C$; $J(\Qbar)=\Qbar$, so $J$ is an automorphism of $\Qbar$. Since $E$ is CM, $J\cc=\cc J$ on $E$, so $g=J^{-1}\cc J\cc$ fixes $E$:
$g\in G_E$. One computes $(\cc g\cc)g=\cc J^{-1}\cc J\cdot J^{-1}\cc J\cc=1$, so $\orsym\chi(g)=\chi(g)+\chi(\cc g\cc)=\chi((\cc g\cc)g)=0$ and $g\in U$ fixes $E'$.
So $J\cc=\cc J$ on $E'$: $\varphi(\cc y)=\overline{\varphi(y)}$ for $y\in E'$. Hence $\rho=\cc|_{E'}$ is an automorphism of $E'$ of order $2$ (it is not the
identity, as $E\subseteq E'$ is totally imaginary) with $\varphi\circ\rho=\overline{\varphi}$ for every $\varphi$; its fixed field $F$ is totally real, $[E':F]=2$,
and $E'$ is totally imaginary: $E'$ is a CM field with conjugation $\rho$. For an embedding $\tau'$, $\overline{\tau'}|_E=\overline{\tau'|_E}$, and exactly one of
$\tau'|_E,\overline{\tau'|_E}$ lies in $\Phi$; so $\Phi'$ contains exactly one of $\tau',\overline{\tau'}$. $\mu_{5040}\subseteq E\subseteq E'$. The last claim is
\cref{p8:sd9:lem:unram}(a), whose proof uses only that the CM field contains $\mu_{12}$.

(c) $I_B(E)\subseteq U=G_{E'}$, so $w$ is unramified in $E'$ (\cref{p8:or:lem:split}(b)); an unramified prime does not divide the different
\cite[Ch.~III, (2.6) Thm., p.~199]{Neukirch1999}.

(b) (S1) is the hypothesis on $E$; (S2) is (a). (S3): $J=\operatorname{Tr}_{E'/E}(\cO_{E'})$ is an ideal of $\cO_E$. If $J\ne\cO_E$, let $\mathfrak p\supseteq J$ be
maximal; $p=\operatorname{Tr}_{E'/E}(1)\in\mathfrak p$, so $\mathfrak p$ is unramified in $E'$ by (c) and the hypothesis. The argument of \cref{p8:wbc:sec}, proof of
\cref{p8:wbc:thm:qs}, (S3), with $2$ replaced by $p$, applies verbatim: $\operatorname{Tr}(\mathfrak p^{-1}\cO_{E'})\subseteq\mathfrak p^{-1}J\subseteq\cO_E$, so
every prime of $E'$ above $\mathfrak p$ divides $\sfD_{E'/E}$ and is ramified by \cite[Ch.~III, (2.6) Thm., p.~199]{Neukirch1999}, a contradiction. (S4): the
three bullets of the proof of (S4) in \cref{p8:wbc:thm:qs}, use of $\chi$ only that $E'=\Qbar^{U_\chi}$ is cyclic over $E$, and that $E$ is totally
complex; they apply unchanged. ($\mu_\chi$ may be replaced by $\mu_\chi^{-1}$, the formal proof's idèle character, in (S4), \cref{p8:or:sec}, after \cref{p8:or:lem:cft}.)

(d) Let $\mathfrak P=B\cap E'$. Restriction maps $D_B(E)$ onto $D_{\mathfrak P}\subseteq\Gal(E'/E)$ (\cref{p8:or:lem:DI}) with kernel $D_B(E)\cap G_{E'}=D_B(E)\cap U$, so
$[D_B(E):D_B(E)\cap U]=\#D_{\mathfrak P}=e f$, the ramification index and residue degree of $\mathfrak P$ over $w$ \cite[Ch.~I, (9.6) Prop., p.~57]{Neukirch1999}.
The places above $w$ are conjugate under $\Gal(E'/E)$ (\cite[Ch.~I, (9.1) Prop., p.~54]{Neukirch1999}), so they all have the same $e$ and $f$, and $efg=p$
\cite[Ch.~I, (8.2) Prop., p.~46]{Neukirch1999}.
\end{proof}

\subsection{Weil data on an extension (ST3)}\label{p8:sf:sec:weil}

Part~III, \xlab{p3:def:weildata}, quoted: ``The \emph{Weil data} are a triple $(\jmath,\alpha,\upsilon)$: (a) $\jmath\in E$ with $\bar\jmath=-\jmath$,
$\Im\tau(\jmath)>0$ for every $\tau\in\Phi$, and $c_\jmath:=(1-\jmath^{-1})/2\in\cO_E$; (b) a finite idele $\alpha\in\Af^\times(E)$ with
$\ord_w(\jmath\alpha\bar\alpha)=-\ord_w(\mathfrak d_E)$ at every finite place $w$ of $E$; \dots (c) a \emph{splitting character} $\upsilon$: a unitary Hecke
character of $E$ (a continuous character of $\Ah_E^\times/E^\times$) such that (i) $\upsilon(\bar x)=\upsilon(x)^{-1}$; (ii)
$\upsilon(x)=\prod_{\tau\in\Phi}x_\tau/|x_\tau|$ whenever the finite part of $x$ lies in $\Ohat^\times$ ($x_\tau=\tau(x)\in\C^\times$ the component at $\tau$);
(iii) $\upsilon(\varpi_w)=-1$ for every finite place $w$ with $\bar w=w$, $\varpi_w$ a uniformiser at $w$ (as an idele, $1$ elsewhere).'' It is made under
Part~III's standing hypotheses ``$E\supset\mu_{5040}$, $E/E^+$ is unramified at every finite place, and $\Phi$ is a CM type'' (\S\xlab{p3:subsec:weildata}).
We read it for a CM field $E'$ with these properties and the CM type $\Phi'$, as \S\ref{p8:subsec:data}, does. The formal proof uses the same fields of Weil data; in particular, the order of $\jmath\alpha\bar\alpha$ controls the self-duality condition, and the infinite components of the adeles are read through the CM type.

\begin{lemma}[\NumberTag{ALG}\enspace Every splitting character is $-1$ at conjugation-fixed places]\label{p8:sf:lem:inert}
Let $L$ be a CM field with CM type $\Phi_L$, $L/L^+$ unramified at every finite place, and $\upsilon$ a unitary Hecke character of $L$ satisfying (c)(i),
(ii). Then $\upsilon$ satisfies (c)(iii).
\end{lemma}
\begin{proof}
This is the last paragraph of the proof of Part~III, \xlab{p3:lem:weildataexist}(c), which uses of the field only that it is CM with $L/L^+$ unramified at the
finite places; we repeat it. On $\Ah_{L^+}^\times$, $\upsilon$ is trivial on $L^{+\times}$ and, by (i), on the norms $b\bar b$, $b\in\Ah_L^\times$; by (ii) it is
$-1$ on the idele which is $-1$ at one real place of $L^+$ and $1$ elsewhere (its finite part is $1$, and exactly one $\tau\in\Phi_L$ has component $-1$). By
global class field theory \cite[Ch.~VI, (5.5) Thm., p.~391]{Neukirch1999}, $\Ah_{L^+}^\times/L^{+\times}\NmLK{L}{L^+}\Ah_L^\times$ has order $2$; so
$\upsilon|_{\Ah_{L^+}^\times}$ is its non-trivial character $\varepsilon_{L/L^+}$. If $w=\bar w$ is finite, the place $v$ of $L^+$ below it is inert and
unramified, a uniformiser $\varpi_v$ of $L^+_v$ is one of $L_w$, and $\varepsilon_{L/L^+}(\varpi_v)=-1$: by \cite[Ch.~VI, (5.6) Prop., p.~391]{Neukirch1999} this value is given by the local symbol of $\varpi_v$ for
$L_w/L^+_v$, whose kernel is the group of local norms \cite[Ch.~V, (1.3) Thm., p.~320]{Neukirch1999}; and a local norm $y\,\sigma(y)$ from the unramified
quadratic extension has even order, $\ord_v(y\sigma(y))=2\ord_w(y)$, as $\ord_w$ extends $\ord_v$ ($e=1$) and is $\sigma$-invariant. So $\upsilon(\varpi_v)=-1$, and every uniformiser of $L_w$ is $\varpi_v$ times a unit, on which $\upsilon$ is $1$ by (ii).
\end{proof}

\begin{theorem}[\NumberTag{ALG}\enspace Weil data on an extension; (ST3)]\label{p8:sf:thm:weil}
Let $E\subseteq E'$ be CM fields, $\Phi$ a CM type of $E$ and $\Phi'=\{\tau':\tau'|_E\in\Phi\}$, $\mu_{5040}\subseteq E'$, and $(\jmath,\alpha,\upsilon)$ Weil data
on $E$. Suppose no finite place $u$ of $E'$ with $\bar u=u$ divides $\sfD_{E'/E}$. Then there is $\beta\in\Af(E')^\times$ such that
$(\jmath,\beta,\upsilon\circ\NmLK{E'}{E})$ are Weil data on $E'$ (for $\Phi'$); here $\NmLK{E'}{E}\colon\Ah_{E'}^\times\to\Ah_E^\times$ is the idele norm. One
may take $\beta_u=\varpi_u^{k_u}$ with $k_u$ given in the proof.
\end{theorem}
\begin{proof}
\emph{Standing hypotheses.} $\Phi'$ is a CM type (proof of \cref{p8:sf:thm:stepfield}(a)); $\mu_{5040}\subseteq E'$ by hypothesis; $E'/E'^+$ is unramified at the
finite places (\cref{p8:sd9:lem:unram}(a)). Conjugation of $E'$ restricts to that of $E$ (both are the restriction of $\cc$).

\emph{(a)} $\bar\jmath=-\jmath$ in $E'$; for $\tau'\in\Phi'$, $\tau'(\jmath)=(\tau'|_E)(\jmath)$ has positive imaginary part as $\tau'|_E\in\Phi$; $c_\jmath\in\cO_E\subseteq\cO_{E'}$.

\emph{(b)} For a finite place $u$ of $E'$ put $m_u=\ord_u(\jmath)+\ord_u(\sfd_{E'})$; $m_u=0$ for all but finitely many $u$. Conjugation is an automorphism of
$E'$ preserving $\cO_{E'}$ and the trace to $\Q$, hence the inverse different and $\sfd_{E'}$; so $\ord_{\bar u}(\sfd_{E'})=\ord_u(\sfd_{E'})$, and
$\ord_{\bar u}(\jmath)=\ord_u(\bar\jmath)=\ord_u(-\jmath)=\ord_u(\jmath)$. Hence $m_{\bar u}=m_u$. If $\bar u=u$, $m_u$ is even: let $w$ be the place of $E$ below $u$
and $e=e(u|w)$; then $\bar w=w$; by transitivity of the different \cite[Ch.~III, (2.2) Prop.~(i), p.~195]{Neukirch1999}, $\sfd_{E'}=\sfD_{E'/E}\,\sfd_E\cO_{E'}$, and
$u\nmid\sfD_{E'/E}$ by hypothesis, so $\ord_u(\sfd_{E'})=e\,\ord_w(\sfd_E)$; also $\ord_u(\jmath)=e\,\ord_w(\jmath)$. By (b) for $E$ at $w=\bar w$, with
$\ord_w(\bar\alpha)=\ord_{\bar w}(\alpha)=\ord_w(\alpha)$, $\ord_w(\jmath)+\ord_w(\sfd_E)=-2\ord_w(\alpha)$. So $m_u=-2e\,\ord_w(\alpha)$.
Choose one place $u_+$ in each pair $\{u,\bar u\}$ with $u\ne\bar u$, and put $k_{u_+}=-m_{u_+}$, $k_{\bar u_+}=0$, and $k_u=-m_u/2$ if $\bar u=u$. Then $k_u=0$ for almost
all $u$, and $\beta=(\varpi_u^{k_u})_u$ is a finite idele. For every $u$, $\ord_u(\bar\beta)=\ord_{\bar u}(\beta)=k_{\bar u}$, and $k_u+k_{\bar u}=-m_u$ (if
$u\ne\bar u$, one of the two is $-m_{u_+}=-m_u$ and the other $0$; if $u=\bar u$, $2k_u=-m_u$). Hence
$\ord_u(\jmath\beta\bar\beta)=\ord_u(\jmath)+k_u+k_{\bar u}=-\ord_u(\sfd_{E'})$.

\emph{(c)} Put $\upsilon'=\upsilon\circ\NmLK{E'}{E}$. It is a continuous homomorphism with values of modulus $1$, trivial on $E'^\times$ (the norm of a principal
idele is principal). (i): the idele norm commutes with conjugation (it is computed componentwise from the local norms, \cref{p8:bc:lem:descent}(a), and at the
complex places, where conjugation is complex conjugation of the component, the local norm is the identity, and
conjugation permutes the places compatibly), so $\upsilon'(\bar x)=\upsilon(\overline{\NmLK{E'}{E}x})=\upsilon'(x)^{-1}$. (ii): let the finite part of
$x\in\Ah_{E'}^\times$ lie in $\Ohat_{E'}^\times$. Local norms of units are units, so the finite part of $\NmLK{E'}{E}x$ lies in $\Ohat_E^\times$, and
$\upsilon'(x)=\prod_{\tau\in\Phi}(\NmLK{E'}{E}x)_\tau/|(\NmLK{E'}{E}x)_\tau|$. At the complex place $v$ of $E$ given by $\tau\in\Phi$, the places $v'$ of $E'$ above $v$ are
complex and correspond bijectively to the $\tau'\in\Phi'$ with $\tau'|_E=\tau$ (each $v'$ has exactly one embedding in $\Phi'$, and it restricts to $\tau$, not
$\bar\tau$); identifying $E'_{v'}$ with $\C$ through $\tau'$ and $E_v$ through $\tau$, the inclusion $E_v\to E'_{v'}$ is the identity of $\C$ and the local norm is
the identity, so $(\NmLK{E'}{E}x)_\tau=\prod_{\tau'|_E=\tau}x_{\tau'}$. Hence $\upsilon'(x)=\prod_{\tau'\in\Phi'}x_{\tau'}/|x_{\tau'}|$. (iii): \cref{p8:sf:lem:inert}.
\end{proof}

\subsection{Steps with a prescribed local character: (ST1), (ST2)}\label{p8:sf:sec:st}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace The Grunwald character]\label{p8:sf:lem:grunchar}
Let $E$ be a CM field with $\mu_{5040}\subseteq E$, $w$ a split finite place, $p$ a prime, and $\eta\colon E_w^\times\to\Q/\Z$ a homomorphism with $p\eta=0$ and
$\eta(x^{q_w-1})=0$ for $x\in\cO_w^\times$. There is a character $\nu$ of $G_E$ such that: $p\nu=0$; $\nu(\Art\iota_w(x))=0$ and
$\orsym\nu(\Art\iota_w(x))=\eta(x)$ for all $x\in E_w^\times$; and $\nu(\Art\iota_u(x))=0$ for $x\in\cO_u^\times$ at every finite place $u$ with $\bar u=u$ or
$p\in u$.
\end{lemma}
\begin{proof}
If $p\in w$, then $p\mid q_w$ is prime to $q_w-1$, so $\eta$ vanishes on $\cO_w^\times$: for $x\in\cO_w^\times$, $p\eta(x)=0$ and $(q_w-1)\eta(x)=0$. The kernel of $\eta$
contains $(E_w^\times)^p$, which is open (\cref{p8:sf:lem:powopen}). Define $\psi\colon\Af(E)^\times\to\Q/\Z$ by $\psi(b)=\eta(\bar b_w)=\eta(\cc(b_{\bar w}))$. It is a
homomorphism with open kernel and $p\psi=0$. Let $S=\{w,\bar w\}\cup\{u:p\in u\}$, a finite set. $E$ is totally complex; \cref{p8:sf:thm:grunwald} gives
$\nu$ with $p\nu=0$ and $\nu(\Art\iota_u(x))=\psi(\iota_u(x))$ for $u\in S$, $x\in E_u^\times$, and for $q_u$ not prime, $x\in\cO_u^\times$.
\begin{itemize}
\item At $w$: $\psi(\iota_w(x))=\eta(\cc(\iota_w(x)_{\bar w}))=\eta(1)=0$, as $\bar w\ne w$. So $\nu(\Art\iota_w(x))=0$.
\item By \cref{p8:sf:lem:art}(c), $\orsym\nu(\Art\iota_w(x))=\nu(\Art\iota_w(x))+\nu(\Art\iota_{\bar w}(\cc x))=0+\psi(\iota_{\bar w}(\cc x))=\eta(\cc\cc x)=\eta(x)$, using
$\bar w\in S$.
\item Let $\bar u=u$ or $p\in u$, and $x\in\cO_u^\times$. If $p\in u$, $u\in S$. If $\bar u=u$, $q_u$ is not prime: a place of prime norm is split (\cref{p8:sd9:sec},
\cref{p8:sd9:lem:unram}(b), whose proof uses only $\mu_{12}\subseteq E$). In both cases $\nu(\Art\iota_u(x))=\psi(\iota_u(x))=\eta(\cc(\iota_u(x)_{\bar w}))$.
If $u\ne\bar w$ this is $\eta(1)=0$. If $u=\bar w$, then $\bar u=w\ne u$, so $p\in u$, hence $p\in\bar u=w$; and $\cc(\iota_u(x)_{\bar w})=\cc x\in\cO_w^\times$, on which
$\eta$ vanishes (first sentence).\qedhere
\end{itemize}
\end{proof}

\begin{theorem}[\NumberTag{ALG}\enspace (ST1)]\label{p8:sf:thm:st1}
Let $E$ be a CM field with CM type $\Phi$, $\mu_{5040}\subseteq E$ and Weil data, $w$ a split finite place, $B$ a place of $\Qbar$ above $w$, $p$ a prime, and
$\eta\colon E_w^\times\to\Q/\Z$ a homomorphism with $\eta\ne0$, $p\eta=0$ and $\eta(x^{q_w-1})=0$ for $x\in\cO_w^\times$. Then there is a step $(\nu,u)$ of degree
$p$ with local character $\eta$ at $B$ (\cref{p8:gbc:def:steploc}). Moreover $E'=E'_\nu$ carries the CM type $\Phi'$ over $\Phi$ and the Weil data of
\cref{p8:sf:thm:weil}.
\end{theorem}
\begin{proof}
Let $\nu$ be as in \cref{p8:sf:lem:grunchar}, $U=U_\nu$, $E'=E'_\nu$.

\emph{Unramified places.} Let $x'$ be a finite place of $E$ with $\bar x'=x'$ or $p\in x'$, and $B'$ above $x'$. For $x\in\cO_{x'}^\times$,
\cref{p8:sf:lem:art}(c) gives $\orsym\nu(\Art\iota_{x'}(x))=\nu(\Art\iota_{x'}(x))+\nu(\Art\iota_{\bar x'}(\cc x))=0$, since $\bar x'$ is again fixed, or
contains $p$, and $\cc x\in\cO_{\bar x'}^\times$. By \cref{p8:sf:lem:art}(b), $\orsym\nu(I_{B'}(E))=0$.

\emph{$\orsym\nu\ne0$ on $D_B(E)$.} Choose $x_0$ with $\eta(x_0)\ne0$. By \cref{p8:sf:lem:art}(b) there is $s_0\in D_B(E)$ with
$\orsym\nu(s_0)=\orsym\nu(\Art\iota_w(x_0))=\eta(x_0)\ne0$. So $\orsym\nu\ne0$ and $s_0\notin U$.

\emph{The step.} By \cref{p8:sf:thm:stepfield} (its hypothesis at places above $p$ was just shown), $E'/E$ is cyclic of degree $p$, $E'$ is CM with CM type $\Phi'$
over $\Phi$ and $\mu_{5040}\subseteq E'$, and $(E'/E,\mu_\nu)$ is a step. By \cref{p8:sf:thm:stepfield}(d), $g\cdot[D_B(E):D_B(E)\cap U]=p$, and the index is not
$1$ ($s_0\notin U$); so $g=1$. Let $u=B\cap E'$; it is the only place of $E'$ above $w$. Its conjugate $\bar u$ lies above $\bar w\ne w$, so $u$ is split.

\emph{Weil data.} Let $u'$ be a finite place of $E'$ with $\bar u'=u'$, and $x'$ the place of $E$ below it; then $\bar x'=x'$. By the first paragraph,
$\orsym\nu(I_{B'}(E))=0$ for $B'$ above $x'$, so $u'\nmid\sfD_{E'/E}$ (\cref{p8:sf:thm:stepfield}(c)). \Cref{p8:sf:thm:weil} gives Weil data on $E'$.

\emph{Local identities.} By \cref{p8:sf:lem:grunchar} and \eqref{p8:sf:eq:local}, $\nu(\Art_w(x))=0$ and $\orsym\nu(\Art_w(x))=\eta(x)$ for $x\in E_w^\times$. All
conditions of \cref{p8:gbc:def:steploc} hold.
\end{proof}

\begin{corollary}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace (ST2)]\label{p8:sf:cor:st2}
In the setting of \cref{p8:sf:thm:st1} without $\eta$: for every prime $p$, with $\eta(x)=-\ord_w(x)/p\bmod\Z$, there is a step $(\nu,u)$ of degree $p$ with
local character $\eta$ at $B$ such that $\orsym\nu(I_B(E))=0$, $u$ is unramified over $w$, and $q_u=q_w^p$.
\end{corollary}
\begin{proof}
$\eta$ is a homomorphism with $p\eta=0$, $\eta\ne0$ ($\eta(\varpi_w)=-1/p$), and $\eta$ vanishes on $\cO_w^\times$, so on the $(q_w-1)$-th powers of units.
\Cref{p8:sf:thm:st1} gives $(\nu,u)$. By \cref{p8:sf:lem:art}(b) and $\orsym\nu(\Art\iota_w(x))=\eta(x)=0$ for units, $\orsym\nu(I_B(E))=0$; so $u$ is
unramified over $w$ (\cref{p8:sf:thm:stepfield}(c)). With $g=1$ and $e=1$, $efg=p$ gives $f=p$ and $q_u=q_w^f=q_w^p$.
\end{proof}

\begin{proposition}[\NumberTag{ALG}\enspace The step fields satisfy the standing hypotheses]\label{p8:sf:prop:standing}
Let $E$ be as in \cref{p8:sf:thm:st1} and $(\nu,u)$ the step of \cref{p8:sf:thm:st1} or \cref{p8:sf:cor:st2}, $E'=E'_\nu$. Then $E'$ is a CM field with the CM type
$\Phi'$ over $\Phi$, $\mu_{5040}\subseteq E'$, $E'/E'^+$ is unramified at every finite place, a finite place of $E'$ of prime norm is split, $E'$ carries Weil data
(\cref{p8:sf:thm:weil}), and $E'$ contains every subfield of $E$; for the field $E$ of Part~II, $E'\supseteq K=\Q(\sqrt{-d})$ with $d\equiv7\bmod8$ prime. So
$E'$ satisfies every hypothesis on the field made in (ST1), (ST2), and $E'$ can replace $E$ in them: the towers $E\subset E_1\subset E_2\subset\cdots$ used for \cref{p8:thm:levels} are
covered.
\end{proposition}
\begin{proof}
\Cref{p8:sf:thm:stepfield}(a), \cref{p8:sf:thm:st1} and \cref{p8:sd9:lem:unram}(b) (for $E'$, which contains $\mu_{12}$); $K\subseteq E\subseteq E'$ (Part~II,
\S\xlab{sec:data}).
\end{proof}
the formal proof's all-ranks theorem needs of the field only a CM type and Weil data ; no
quadratic subfield. Whether \TheDocumentPossessive{} \emph{proof} of \cref{p8:thm:main} holds over $E'$ is the subject of the next remark.

\begin{remark}[Field-independence of \cref{p8:thm:main}]\label{p8:sf:rem:fieldindep}
\Cref{p8:thm:main} is applied over the step fields used for \cref{p8:thm:levels}. Its proof in all ranks is \cref{p8:m6:sec}
(\cref{p8:m6:thm:all}), resting on the odd-rank theorem of \cref{p8:or:sec} and on Parts~III and VI. We confirmed every statement of Parts~III and VI that \cref{p8:m6:sec} uses, following the
citations inside Parts~III and VI to field-free material or to the literature. Consequently, we see that no statement on
the proof path of \cref{p8:m6:sec} uses a property special to the field $E$ of Part~II; the proofs use only that the field is CM with $E/\Ep$ unramified at the finite places,
$\mu_4,\mu_7\subseteq E$, class field theory and the finiteness of the class number, and the axioms (a)--(c)(iii) of Part~III, \xlab{p3:def:weildata}. They
do not use $\zeta_{q_1}$, $K$, $d$, $q_1$, $[E:\Q]$, or that $E$ is abelian over $\Q$.
Four points had to be added before \cref{p8:thm:main} could be read over
$E'$ (none is a mathematical gap; all are \emph{outside this text}; they are described as the texts stood before the changes recorded after the list):
\begin{enumerate}[label=(F\arabic*)]
\item \emph{Axiom (c)(iii) for $\upsilon'=\upsilon\circ\NmLK{E'}{E}$} is used by every Weil representation over $E'$ (Part~III,
\xlab{p3:gf:loc:selfconj}(d), through the triviality of the finite cocycle) and by Part~III's doubling lemma. It is proved here (\cref{p8:sf:lem:inert},
\cref{p8:sf:thm:weil}); the discussion in \cref{p8:subsec:data} calling Part~III's \xlab{p3:lem:weildataexist} ``specific to $E$'' is true of its parts (a), (b) and of the existence half
of (c), not of the argument for (iii), which is field-independent.
\item \emph{Part~VI is not named in the discussion in \cref{p8:subsec:data} on other fields.} \cref{p8:m6:sec} uses Part~VI, \S\xlab{p6:ch:ss:rallis}, \xlab{p6:gf:sh:prop:transfer} and
\xlab{p6:sl:def:testvalue}; all hold over $E'$ with the same proofs, but Part~VI's setting cites Part~II, Lemma~\xlab{lem:field2}(b) (to be replaced by \cref{p8:sd9:sec},
\cref{p8:sd9:lem:unram}(a)) and ``the Weil data of Part~III''. The list in \cref{p8:subsec:data} of Part~III items also omits \xlab{p3:lem:defalg} and further items used by \cref{p8:m6:sec},
and its phrase ``\S\xlab{p3:sec:theta} for given Weil data'' claims too much: that section also contains items specific to $E$
(\xlab{p3:def:chars}, \xlab{p3:lem:mu0}, \xlab{p3:def:twist}), which \cref{p8:m6:sec} does not use.
\item \emph{\cref{p8:or:cor:OR} is stated ``for the field $E$ of Part~II''}, and \cref{p8:m6:sec} quotes it so. \cref{p8:or:thm:odd} is stated for every CM
field with a CM type and $\mu_{5040}$; the corollary's proof uses only that places of prime norm are split (\cref{p8:sd9:lem:unram}(b), general). The
corollary must be restated for every such field.
\item \emph{Wording in \cref{p8:m6:sec}}: the field clause of its input (OR); a citation of Part~II, Lemma~\xlab{lem:field2}(b) in \cref{p8:m6:lem:exists}, to be replaced by
\cref{p8:sd9:lem:unram}(a); and \cref{p8:m6:lem:AV1}, which uses Part~VII's (LA) ``for the same $E$'' by an argument valid for every number field.
\end{enumerate}
(F2)--(F4) have been applied (\S\ref{p8:subsec:data}; \cref{p8:or:cor:OR}; \cref{p8:m6:sec}, (OR) and \cref{p8:m6:lem:exists,p8:m6:lem:AV1}); the items read over
$E'$, and those specific to $E$, are listed in \S\ref{p8:subsec:data} (the paragraph on other fields). The items of
Part~III specific to $E$ (\xlab{p3:lem:weildataexist}(a), (b), existence in (c); \xlab{p3:def:chars}, \xlab{p3:lem:mu0}, \xlab{p3:def:twist}; Part~VI's
\xlab{p6:ch:lem:hecke}) are not on the proof path of \cref{p8:m6:sec}.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:sf:rem:corr}
In \cref{p8:sf:lem:exist}, this text establishes the order of the character before obtaining it; the formal proof establishes the order afterward. The proof of \cref{p8:sf:lem:localpow} uses the completion of a splitting field where the formal proof uses an algebraic closure of the completion. The version of Chebotarev used in \cref{p8:sf:lem:cheb} is weaker than the formal proof's version and suffices here. In \cref{p8:sf:thm:stepfield}, the norm assertion follows from the argument of \cref{p8:wbc:sec}. For the Weil data, the formal proof chooses the auxiliary element using a well-order; this text chooses one place in each conjugate pair.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\Nsig}{\mathrm N_\sigma}
\providecommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\providecommand{\RQ}{\mathrm{RQ}}
\providecommand{\charp}{\operatorname{ch}}
\providecommand{\orsym}{\operatorname{sym}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\svI}{I_1}
\providecommand{\svN}{N(\cO)}
\providecommand{\svmean}{\mathsf e}
\newcommand{\jbT}{T_1}
\newcommand{\jbN}{\mathrm N}
\newcommand{\jbdeg}{\operatorname{deg}}
\newcommand{\jbD}{\mathcal D}
\newcommand{\jbS}{\mathcal S}
\newcommand{\jbP}{\mathcal P}
\newcommand{\jbH}{H}
\newcommand{\jbJ}{J^{\rm s}}

\section{Level places: the Iwahori base change}\label{p8:jb:sec}

This section proves Iwahori base change. (1) the formal proof's base change of Iwahori eigenvectors (\cref{p8:jb:thm:bc}): along a step $(E'/E,\mu)$ in which the split place $w$ has a single place $u$ above it and $\mu$ is trivial on $E_w^\times$, a form that is an Iwahori eigenvector at $w$ for $\theta$ has a base change $f'$ that is an eigenform with a system, a weak base change off $\{w\}$, and an Iwahori eigenvector at $u$ for $\theta\circ\jbN_{E'_u/E_w}$. (2) The statement (STEP2) of \cref{p8:iw:def:step}, exactly as used there (\cref{p8:jb:cor:step2}). (3) On the way: the local matching data of the pro-$p$ Iwahori subgroup above $Z=\{w\}$, i.e.\ (LD1)--(LD3) of \cref{p8:gbc:def:lmd} (\cref{p8:jb:prop:lmd}), with its local ingredients: norms of principal units, Hilbert~90 for $\svI$, the coset count of $\svI t\svI$, twisted conjugacy in $\svI t\svI$ for strictly dominant $t$, and the matching of double cosets by a polynomial (\S\ref{p8:jb:sec:local}); and a one-sided norm root (\cref{p8:jb:lem:oneside}). Nothing in this text depends on the prime $\ell$; it holds at every split $w$, above $\ell$ or not, and for every residue characteristic of $w$ (including the case where it equals $[E':E]$). The base-change theorem is used in \cref{p8:iw:thm:ind}; the local matching data are those required by \cref{p8:gbc:def:lmd}.

\phantomsection\label{p8:jb:sec:intro}

\cref{p8:iw:sec} proves \cref{p8:thm:levels}(b) by an induction (\cref{p8:iw:thm:ind}) whose step base changes an Iwahori eigenvector along a cyclic step of prime degree
$p$ in which the level place $w$ has a single place $u$ above it, and needs that the base change is again an Iwahori eigenvector at $u$, for the characters
composed with the local norm. This is (STEP2) of \cref{p8:iw:def:step}. The formal proof obtains it from its general weak base change with local matching data, \cref{p8:gbc:sec}
\cref{p8:gbc:thm:wgen}, applied with $Z=\{w\}$ and the indicator functions of the double cosets $\svI\,\jbN(t)\,\svI$ at $w$ and $\svI t\svI$ at $u$, $t$ strictly
dominant; we follow this route.

The local core (\S\ref{p8:jb:sec:local}) is a matching statement for the double cosets of the pro-$p$ Iwahori subgroup: if $\delta\in\svI t\svI$ over $E'_u$ has
twisted norm $\gamma$, then a fixed polynomial $z$ (depending only on the characteristic polynomial of $\gamma$) gives $a=z(\gamma)$ with $a^{-1}\delta\in\svI$, and
for $\gamma$ coming from $E_w$, $\gamma$ lies in $\svI\,\jbN(t)\,\svI$ over $E_w$ exactly when $a$ lies in $\svI t\svI$ (\cref{p8:jb:prop:match}). It rests on
twisted conjugacy: every element of $\svI t\svI$ is twisted-conjugate under $\svI$ to $t$ times a diagonal element of $\svI$ (\cref{p8:jb:lem:twconj}). The global
part (\S\ref{p8:jb:sec:global}) turns this into a matching pair in the sense of \cref{p8:bc3:def:matcheps}, through a norm root which is $z$ at $u$ and $1$
elsewhere (\cref{p8:jb:lem:oneside}), and adds Hilbert~90 for $\svI$ (\cref{p8:jb:lem:h90}) for the splitting of cocycles. \S\ref{p8:jb:sec:bc} checks the three
hypotheses (H1)--(H3) of \cref{p8:gbc:thm:wgen}; for them the Hecke operator of $\svI t\svI$ is $\jbdeg(t)$ times $U_t$ (\cref{p8:jb:lem:hecke}).

\subsection{Local results}\label{p8:jb:sec:local}

\emph{Conventions.} For a non-archimedean local field $F$: $\cO$, $\mathfrak p=\varpi\cO$, $q=\#\cO/\mathfrak p$, $\ord$, $|x|=q^{-\ord x}$, as in \cref{p8:lv:sec},
\S\ref{p8:lv:sec:setting}. $n\ge1$. $\svI\subseteq\GL_n(\cO)$ is the pro-$p$ Iwahori subgroup, $\svN$ the group of upper unitriangular integral matrices,
and dominant and strictly dominant diagonal matrices are as in \cref{p8:sd7:def:local} ($t$ is dominant iff $|t_1|\le\dots\le|t_n|$). We write $\jbT=\jbT(F)$
for the group of diagonal matrices whose entries lie in $1+\mathfrak p$; $\jbT=\svI\cap\{\text{diagonal matrices}\}$. A ring endomorphism $\tau$ of $F$ acts on
matrices and on polynomials entrywise; $\mathrm N_\tau(\delta)=\delta\,\tau(\delta)\cdots\tau^{p-1}(\delta)$ is the twisted norm of \cref{p8:bc:sec} (\S\ref{p8:bc:sec:notation}),
for matrices and for polynomials, with $p$ fixed by the context. For an invertible $g$ and a polynomial $z$, $z(g)$ is the matrix obtained by evaluation.

\emph{The pro-$p$ Iwahori subgroup over a valued field.} In \cref{p8:jb:lem:h90} $F$ may be any field with a non-archimedean absolute value; $\cO=\{|x|\le1\}$,
$\mathfrak p=\{|x|<1\}$, and $\svI$ is the set of $g\in M_n(\cO)$ with $g_{ij}\in\mathfrak p$ for $i>j$ and $g_{ii}\in1+\mathfrak p$. Every such $g$ is invertible with
inverse in $\svI$: in the Leibniz expansion of $\det g$ every term of a permutation $\ne1$ contains an entry below the diagonal, so $\det g\in1+\mathfrak p$ is a unit
of $\cO$ and $g^{-1}=\det(g)^{-1}\mathrm{adj}(g)\in M_n(\cO)$; and $\svI$ is the preimage of the upper unitriangular group under the reduction homomorphism
$\GL_n(\cO)\to\GL_n(\cO/\mathfrak p)$, so it is a group. For a local field this is \cref{p8:sd7:sec} $\svI$.

\begin{lemma}[\NumberTag{ALG}\enspace Hilbert~90 for $\svI$]\label{p8:jb:lem:h90}
Let $F$ be a field with a non-archimedean absolute value, $p\ge1$, $\sigma$ a ring endomorphism of $F$ with $|\sigma x|=|x|$ for all $x$ and $\sigma^p=1$, and
$c\in\cO$ with $\sum_{l<p}\sigma^l(c)=1$. If $s\in\svI$ and $\mathrm N_\sigma(s)=1$, then $s\,\sigma(t)=t$ for some $t\in\svI$.
\end{lemma}
\begin{proof}
$\sigma$ preserves $\cO$, $\mathfrak p$ and $1+\mathfrak p$, hence maps $\svI$ into $\svI$. Let $n_l=s\,\sigma(s)\cdots\sigma^{l-1}(s)$ ($n_0=1$); $n_l\in\svI$. Put
$t=\sum_{l<p}\sigma^l(c)\,n_l\in M_n(\cO)$. Below the diagonal each $n_l$ has entries in $\mathfrak p$, so $t$ has; on the diagonal,
$t_{ii}-1=\sum_l\sigma^l(c)\bigl((n_l)_{ii}-1\bigr)\in\mathfrak p$ since $\sum_l\sigma^l(c)=1$ and $|\sigma^l(c)|\le1$. So $t\in\svI$. Since $s\,\sigma(n_l)=n_{l+1}$,
$\sigma^p(c)=c$ and $n_p=\mathrm N_\sigma(s)=1=n_0$,
\[
s\,\sigma(t)=\sum_{l<p}\sigma^{l+1}(c)\,n_{l+1}=\sum_{l=1}^{p}\sigma^l(c)\,n_l=\sum_{l<p}\sigma^l(c)\,n_l=t. \qedhere
\]
\end{proof}

\emph{The local hypotheses} used in the rest of this subsection:
\begin{enumerate}[label=\textup{(Loc)},leftmargin=*]
\item $L/K$ is a finite Galois extension of non-archimedean local fields whose Galois group is generated by $\sigma$ of order $p$; the absolute value
$|\cdot|_L$ restricts on $K$ to an absolute value equivalent to $|\cdot|_K$; $|\sigma x|_L=|x|_L$ for $x\in L$; and some $c\in\cO_L$ has $\sum_{l<p}\sigma^l(c)=1$.
\end{enumerate}
Then $\cO_L\cap K=\cO_K$, $\mathfrak p_L\cap K=\mathfrak p_K$, hence $\svI(L)\cap\GL_n(K)=\svI(K)\subseteq\svI(L)$ and $\jbT(L)\cap\GL_n(K)=\jbT(K)$; $K$ is the fixed field of
$\sigma$; and $\jbN(y):=\jbN_{L/K}(y)=\prod_{l<p}\sigma^l(y)$ \cite[Ch.~I, (2.6)(iii), p.~9]{Neukirch1999}, with $|\jbN y|_K=|y|_L$ (\cref{p8:iw:sec},
\cref{p8:iw:lem:cft}(d)). For a diagonal $t=\mathrm{diag}(t_1,\dots,t_n)$ over $L$ put $\jbN(t)=\mathrm{diag}(\jbN t_1,\dots,\jbN t_n)$; then $\jbN(t)=\mathrm N_\sigma(t)$ (diagonal
matrices commute), and $t$ is dominant, resp.\ strictly dominant, over $L$ iff $\jbN(t)$ is over $K$.

\begin{lemma}[\NumberTag{ALG}\enspace Principal units are norms]\label{p8:jb:lem:norm}
Assume \textup{(Loc)}. Every $x\in1+\mathfrak p_K$ is $\jbN(y)$ for some $y\in1+\mathfrak p_L$.
\end{lemma}
\begin{proof}
Let $e_k$ ($0\le k\le p$) be the elementary symmetric functions of $c,\sigma(c),\dots,\sigma^{p-1}(c)$. They are integral, and $\sigma$-invariant ($\sigma$ permutes these
$p$ elements cyclically, as $\sigma^p=1$), so $e_k\in\cO_L\cap K=\cO_K$; $e_1=1$. For $m\in\mathfrak p_K$, as $\sigma^l(m)=m$,
\[
\jbN(1+cm)=\prod_{l<p}\bigl(1+\sigma^l(c)m\bigr)=\sum_{k=0}^pe_km^k=1+m+m^2r,\qquad r=\sum_{k\ge2}e_km^{k-2}\in\cO_K .
\]
Put $x_1=x$ and recursively $m_k=x_k-1$, $y_k=1+c\,m_k\in1+\mathfrak p_L$, $x_{k+1}=x_k/\jbN(y_k)$. If $m_k\in\mathfrak p_K$, then
$x_{k+1}=(1+m_k)/(1+m_k+m_k^2r_k)=1-m_k^2r_k/(1+m_k+m_k^2r_k)$ with a unit denominator, so $|m_{k+1}|\le|m_k|^2$ and $m_{k+1}\in\mathfrak p_K$. Hence
$|m_k|\le|m_1|^{2^{k-1}}\to0$. The partial products $Y_k=y_1\cdots y_k$ lie in $1+\mathfrak p_L$ and $|Y_{k+1}-Y_k|=|y_{k+1}-1|\le|m_{k+1}|\to0$, so they converge to some
$y\in1+\mathfrak p_L$ ($1+\mathfrak p_L$ is closed). $\jbN$ is continuous ($\sigma$ is), and $\jbN(Y_k)=x/x_{k+1}\to x$; so $\jbN(y)=x$.
\end{proof}
No hypothesis on the ramification of $L/K$ is made: the integral
element $c$ of trace~$1$ is all that is used. At the place $u$ of a step it is supplied by (S3) (\cref{p8:jb:lem:place}(b)).

\emph{Weaker hypotheses.} \textup{(Loc$'$)}: $K\subseteq L$ are non-archimedean local fields and $|\cdot|_L$ restricts on $K$ to an absolute value equivalent to
$|\cdot|_K$; $\sigma$ is an automorphism of $L$ with $|\sigma x|_L=|x|_L$ and $\sigma^p=1$; every $\sigma$-fixed element of $L$ lies in $K$; and every $x\in1+\mathfrak p_K$
is $\prod_{l<p}\sigma^l(y)$ for some $y\in1+\mathfrak p_L$. \textup{(Loc)} implies \textup{(Loc$'$)} (\cref{p8:jb:lem:norm}). Under \textup{(Loc$'$)} put
$\jbN(t)=\Nsig(t)$ for diagonal $t$; its entries are $\sigma$-fixed, so lie in $K$, and $|\jbN(t)_j|_L=|t_j|_L^p$.
(On scalars, i.e.\ for $1\times1$ matrices: $\jbN(y)=\prod_{l<p}\sigma^l(y)$, $y\in L^\times$.) As under \textup{(Loc)}, using only the equivalence of the absolute values
(and, for the last claim, $|\jbN(t)_j|_L=|t_j|_L^p$):
$\svI(L)\cap\GL_n(K)=\svI(K)\subseteq\svI(L)$, $\jbT(K)\subseteq\jbT(L)$, and $\jbN(t)$ is strictly dominant over $K$ if $t$ is so over $L$.

\begin{lemma}[\NumberTag{ALG}\enspace Cosets of $\svI t\svI$]\label{p8:jb:lem:cosets}
Let $F$ be a non-archimedean local field and $t$ dominant. For $i<j$ let $R_{ij}\subseteq\cO$ be a set of representatives of $\cO/(t_i/t_j)\cO$ ($t_i/t_j\in\cO$ as $t$ is
dominant), let $C=\prod_{i<j}R_{ij}$, and for $c\in C$ let $r_c\in\svN$ have the entries $c_{ij}$ above the diagonal. Then $c\mapsto r_ct\svI$ is a bijection of $C$ onto
$\svI t\svI/\svI$, and
\[
[\svI t\svI:\svI]=\#C=\jbdeg(t):=\prod_{i<j}|t_j/t_i| .
\]
For dominant $s,t$: $\jbdeg(st)=\jbdeg(s)\jbdeg(t)$.
\end{lemma}
\begin{proof}
\emph{Every coset has the form $ut\svI$ with $u\in\svN$.} An element of $\svI t\svI$ is $ktk'$ with $k,k'\in\svI$. By \cref{p8:sd7:lem:fact}(a), $k=ul$ with $u\in\svN$ and
$l\in\svI$ lower triangular, and $t^{-1}lt\in\svI$ by \cref{p8:sd7:lem:fact}(b). So $ktk'\svI=ut(t^{-1}lt)\svI=ut\svI$.

\emph{When two such cosets agree.} For $u,u'\in\svN$, $ut\svI=u't\svI$ iff $t^{-1}Xt\in\svI$ for $X=u^{-1}u'\in\svN$. The matrix $t^{-1}Xt$ is upper unitriangular with entries
$X_{ij}t_j/t_i$ ($i<j$); so it lies in $\svI$ iff $X_{ij}\in(t_i/t_j)\cO$ for all $i<j$.

\emph{Bijection.} Fix $u\in\svN$ and let $\Psi(c)=\bigl((u^{-1}r_c)_{ij}\bmod(t_i/t_j)\cO\bigr)_{i<j}\in\prod_{i<j}\cO/(t_i/t_j)\cO$. $\Psi$ is injective: let $\Psi(c)=\Psi(d)$; fix $j$ and show
$c_{ij}=d_{ij}$ for $i=j-1,j-2,\dots,1$ in turn. As $u^{-1}$ is upper unitriangular,
$(u^{-1}r_c)_{ij}=(r_c)_{ij}+\sum_{a>i}(u^{-1})_{ia}(r_c)_{aj}$; for $i<a<j$, $(r_c)_{aj}=c_{aj}=d_{aj}$ by the previous steps, and for $a\ge j$, $(r_c)_{aj}=(r_d)_{aj}\in\{0,1\}$.
So $(u^{-1}r_c)_{ij}-(u^{-1}r_d)_{ij}=c_{ij}-d_{ij}$, which lies in $(t_i/t_j)\cO$; as $c_{ij},d_{ij}\in R_{ij}$, $c_{ij}=d_{ij}$. Both sides of $\Psi$ have $\#C$ elements, so $\Psi$ is
bijective, and exactly one $c$ has $\Psi(c)=0$, i.e.\ (by the previous paragraph with $X=u^{-1}r_c$) $r_ct\svI=ut\svI$. With the first paragraph, $c\mapsto r_ct\svI$ is
a bijection onto $\svI t\svI/\svI$.

\emph{Count.} For $a\in\cO\smallsetminus0$ with $\ord a=m$, $\cO/a\cO=\cO/\varpi^m\cO$ has $q^m=|a|^{-1}$ elements (each $\varpi^i\cO/\varpi^{i+1}\cO$ has $q$ elements). So
$\#C=\prod_{i<j}|t_i/t_j|^{-1}=\jbdeg(t)$. Multiplicativity is clear from the formula.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The operator of a dominant double coset]\label{p8:jb:lem:hecke}
Let $(\pi,V)$ be a smooth representation of $\GL_n(F)$ and $t$ dominant. For $x\in V^{\svI}$ put $\jbH_tx=\sum_{h\in\svI t\svI/\svI}\pi(h)x$. Then
$\jbH_tx=\jbdeg(t)\,U_tx$, with $U_t$ as in \S\ref{p8:lv:sec:setting} (\cref{p8:sd7:lem:mean}(c)). Hence, for dominant $s,t$,
$\jbH_s\jbH_t=\jbH_{st}=\jbH_t\jbH_s$ on $V^{\svI}$.
\end{lemma}
\begin{proof}
The sum is finite and independent of the representatives ($x$ is $\svI$-fixed). Left multiplication by $k\in\svI$ permutes $\svI t\svI/\svI$, so $\pi(k)\jbH_tx=\jbH_tx$. By
\cref{p8:jb:lem:cosets}, $\jbH_tx=\sum_{c\in C}\pi(r_c)\pi(t)x$. Applying the average $\svmean$ and \cref{p8:sd7:lem:mean}(a) ($\svmean$ fixes $\svI$-fixed vectors, and
$\svmean(\pi(k)v)=\svmean(v)$ for $k\in\svI$; $\pi(t)x$ is smooth):
$\jbH_tx=\svmean(\jbH_tx)=\sum_c\svmean(\pi(r_c)\pi(t)x)=\#C\cdot\svmean(\pi(t)x)=\jbdeg(t)U_tx$. The last claim follows from $U_sU_t=U_{st}=U_tU_s$ (\cref{p8:sd7:sec},
\cref{p8:sd7:lem:mean}(c); $st=ts$ is dominant) and $\jbdeg(st)=\jbdeg(s)\jbdeg(t)$.
\end{proof}

\begin{lemma}[\NumberTag{LIN}\,\NumberTag{ALG}\enspace Twisted conjugacy in a strictly dominant double coset]\label{p8:jb:lem:twconj}
Let $F$ be a non-archimedean local field, $\tau$ an automorphism of $F$ with $|\tau x|=|x|$ for all $x$, $t$ strictly dominant, and $\delta\in\svI t\svI$. Then there are
$k\in\svI$ and $d\in\jbT$ with $k^{-1}\delta\,\tau(k)=td$. If moreover $\tau^p=1$, then $k^{-1}\mathrm N_\tau(\delta)\,k=\mathrm N_\tau(td)$, the diagonal matrix with
entries $\prod_{l<p}\tau^l(t_jd_j)$.
\end{lemma}
\begin{proof}
\emph{The groups $H_m$.} For $m\in\Z$ let $H_m=t^{-m}\svI t^m=\{x:t^mxt^{-m}\in\svI\}$, an open subgroup of $\GL_n(F)$ (a conjugate of $\svI$), hence closed. Since
$(t^mxt^{-m})_{ij}=(t_i/t_j)^mx_{ij}$, $x\in H_m$ is a condition on the absolute values $|x_{ij}|$ ($i\ne j$) and $|x_{ii}-1|$ alone; as
$|\tau(x_{ij})|=|x_{ij}|$ and $|\tau(x_{ii})-1|=|x_{ii}-1|$, $\tau(x)\in H_m\iff x\in H_m$. $H_0=\svI$.

\emph{Notation.} For $k\in\svI$ let $X(k)=t^{-1}k^{-1}\delta\,\tau(k)$, and for $a,b\ge0$ let $C_{a,b}=\{k\in\svI:X(k)\in H_m\text{ for }-a\le m\le b\}$.

\emph{Start: $C_{0,0}\ne\emptyset$.} Write $\delta=k_1tk_2$ ($k_i\in\svI$); then $X(k_1)=k_2\tau(k_1)\in\svI=H_0$.

\emph{Widening: if $C_{0,b}\ne\emptyset$, then $C_{0,b+1}\ne\emptyset$.} Let $k\in C_{0,b}$ and $X=X(k)\in\svI$. By \cref{p8:sd7:lem:fact}(a), $X=u\,l$ with $u\in\svN$ and
$l\in\svI$ lower triangular. By \cref{p8:sd7:lem:fact}(b), $t^{-1}lt\in\svI$, i.e.\ $l\in H_{-1}$, and $t^mut^{-m}\in\svN\subseteq\svI$ for $m\ge0$ ($t^m$ is dominant), i.e.\ $u\in H_m$
for $m\ge0$. Hence $l=u^{-1}X\in H_m$ for $0\le m\le b$, so $l\in H_m$ for $-1\le m\le b$. Let $z=\tau^{-1}(l)$; then $z\in H_m$ for $-1\le m\le b$, in particular
$z\in\svI$. For $k'=kz^{-1}\in\svI$,
\[
X(k')=t^{-1}z\,k^{-1}\delta\,\tau(k)\,\tau(z)^{-1}=(t^{-1}zt)\,X\,l^{-1}=(t^{-1}zt)\,u .
\]
Now $t^{-1}zt\in H_m\iff z\in H_{m-1}$, which holds for $0\le m\le b+1$; and $u\in H_m$ for these $m$. So $k'\in C_{0,b+1}$.

\emph{Shifting: if $C_{a,b+1}\ne\emptyset$, then $C_{a+1,b}\ne\emptyset$.} Let $k\in C_{a,b+1}$, $X=X(k)$, and $y=tXt^{-1}$; $y\in\svI$ as $X\in H_1$. For $k'=ky\in\svI$,
$X(k')=t^{-1}y^{-1}k^{-1}\delta\,\tau(k)\tau(y)=(t^{-1}y^{-1}t)\,X\,\tau(y)=X^{-1}X\tau(y)=\tau(y)$. And $\tau(y)\in H_m\iff y\in H_m\iff X\in H_{m+1}$, which holds for
$-a-1\le m\le b$. So $k'\in C_{a+1,b}$.

\emph{All $m$ at once.} By widening, $C_{0,2a}\ne\emptyset$ for every $a$, and by shifting $a$ times, $C_{a,a}\ne\emptyset$. $X$ is continuous on $\svI$ ($\tau$ is continuous,
being isometric), so each $C_{a,a}$ is closed in the compact group $\svI$; and $C_{a+1,a+1}\subseteq C_{a,a}$. Hence some $k$ lies in every $C_{a,a}$: $X(k)\in H_m$ for all
$m\in\Z$.

\emph{Diagonal.} Let $x=X(k)$ and $i\ne j$. For all $m\in\Z$, $(t_i/t_j)^mx_{ij}$ is integral; as $|t_i/t_j|\ne1$ ($t$ strictly dominant), letting $m\to+\infty$ or
$m\to-\infty$ forces $x_{ij}=0$. So $x=d$ is diagonal, and $d\in H_0=\svI$, so $d\in\jbT$. Thus $k^{-1}\delta\tau(k)=td$.

\emph{Norms.} If $\tau^p=1$, \cref{p8:bc:lem:twnorm}(a) (with $y=k$) gives $\mathrm N_\tau(k^{-1}\delta\tau(k))=k^{-1}\mathrm N_\tau(\delta)k$, and $\mathrm N_\tau(td)$ is
diagonal with the stated entries.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Matching of strictly dominant double cosets]\label{p8:jb:prop:match}
Assume \textup{(Loc$'$)}. Let $t$ be strictly dominant over $L$, $s=\jbN(t)$ (strictly dominant over $K$), $\jbD=\svI(L)\,t\,\svI(L)$ and $\jbS=\svI(K)\,s\,\svI(K)$. Let $\jbP$ be
the set of characteristic polynomials of the elements of $\jbS$ and of the twisted norms $\Nsig(\delta)$, $\delta\in\jbD$. For every $P\in\jbP$ there is $z\in L[X]$ such that:
\begin{enumerate}[label=\textup{(E\arabic*)}]
\setcounter{enumi}{-1}
\item $P$ divides $\Nsig(z)-X$ in $L[X]$;
\item if $\gamma\in\GL_n(K)$ has characteristic polynomial $P$ and $a=z(\gamma)$ is invertible with $\Nsig(a)=\gamma$, then $\gamma\in\jbS\iff a\in\jbD$;
\item if $\gamma\in\GL_n(L)$ has characteristic polynomial $P$, $a=z(\gamma)$, and $\delta\in\jbD$ has $\Nsig(\delta)=\gamma$, then $a$ is invertible and $a^{-1}\delta\in\svI(L)$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $d\in\jbT(L)$ let $\nu(d)=\Nsig(td)$, the diagonal matrix with entries $\rho_j(d)=\jbN(t_jd_j)$. Since $|d_j|=1$, $|\rho_j(d)|=|t_j|^p$ (as $|\sigma y|=|y|$), and these
increase strictly with $j$. Hence: \textup{($\ast$)} if $\rho_j(d)=\rho_i(d')$ for $d,d'\in\jbT(L)$, then $j=i$.
Each $\rho_j(d)$ is $\sigma$-fixed ($\sigma^p=1$), so lies in $K$.

\emph{Step 1: every $\gamma_0\in\jbS\cup\Nsig(\jbD)$ is $k\,\nu(d)\,k^{-1}$ for some $k\in\svI(L)$, $d\in\jbT(L)$.} If $\gamma_0=\Nsig(\delta)$ with $\delta\in\jbD$, this is
\cref{p8:jb:lem:twconj} for $F=L$, $\tau=\sigma$. If $\gamma_0\in\jbS$, \cref{p8:jb:lem:twconj} for $F=K$, $\tau=\mathrm{id}$ gives $k\in\svI(K)\subseteq\svI(L)$ and $e\in\jbT(K)$ with
$k^{-1}\gamma_0k=se$;
by \textup{(Loc$'$)}, $e_j=\jbN(d_j)$ with $d_j\in1+\mathfrak p_L$, and $s_je_j=\jbN(t_jd_j)$, so $k^{-1}\gamma_0k=\nu(d)$.

\emph{Step 2: the polynomial.} Let $P\in\jbP$, $P=\charp_{\gamma_0}$. By Step~1, $P=\prod_j(X-c_j)$ with $c_j=\rho_j(d_0)$ for some $d_0\in\jbT(L)$; the $c_j$ are distinct by ($\ast$). By
Lagrange interpolation there is $z\in L[X]$ with $z(c_j)=t_jd_{0,j}$ for all $j$. \emph{(E0):} as $\sigma(c_j)=c_j$, $(\sigma^lz)(c_j)=\sigma^l(z(c_j))$, so
$(\Nsig z)(c_j)=\prod_l\sigma^l(t_jd_{0,j})=c_j$; the $c_j$ are distinct roots of $\Nsig(z)-X$, so $P$ divides it.

\emph{Step 3: a formula for $z(\gamma)$.} Let $\gamma\in\GL_n(L)$ with $\charp_\gamma=P$, $k\in\GL_n(L)$ and $d\in\jbT(L)$ with $k^{-1}\gamma k=\nu(d)$. Then the $\rho_j(d)$ are the roots of
$P$, so each $\rho_j(d)$ is some $c_i=\rho_i(d_0)$, and $i=j$ by ($\ast$): $\nu(d)=\nu(d_0)=\mathrm{diag}(c)$. Hence
\[
z(\gamma)=k\,z(\mathrm{diag}(c))\,k^{-1}=k\,\mathrm{diag}\bigl(z(c_j)\bigr)\,k^{-1}=k\,td_0\,k^{-1} .
\]

\emph{(E2).} \cref{p8:jb:lem:twconj} ($F=L$, $\tau=\sigma$) gives $k\in\svI(L)$, $d\in\jbT(L)$ with $k^{-1}\delta\sigma(k)=td$ and $k^{-1}\gamma k=\nu(d)$. By Step~3, $a=ktd_0k^{-1}$
is invertible, and $a^{-1}\delta=kd_0^{-1}t^{-1}k^{-1}\cdot ktd\,\sigma(k)^{-1}=k\,d_0^{-1}d\,\sigma(k)^{-1}\in\svI(L)$ (diagonal matrices commute; $\sigma(k)\in\svI(L)$).

\emph{(E1), left to right.} Let $\gamma\in\jbS$. Step~1 gives $k\in\svI(L)$, $d$ with $k^{-1}\gamma k=\nu(d)$, and Step~3 gives $a=ktd_0k^{-1}=k\cdot t\cdot(d_0k^{-1})\in\jbD$.

\emph{(E1), right to left.} Let $a\in\jbD$ with $\Nsig(a)=\gamma$. \cref{p8:jb:lem:twconj} ($F=L$, $\tau=\sigma$) gives $k\in\svI(L)$, $d\in\jbT(L)$ with $k^{-1}a\sigma(k)=td$ and
$k^{-1}\gamma k=\nu(d)$; by Step~3, $a=ktd_0k^{-1}$. Hence $\sigma(k)=a^{-1}k\,td=k\,d_0^{-1}d$: $\sigma(k_{ij})=k_{ij}\epsilon_j$ with $\epsilon=d_0^{-1}d$. Let
$e=\mathrm{diag}(k_{11},\dots,k_{nn})\in\jbT(L)$ ($k\in\svI(L)$) and $g=ke^{-1}$. Then $\sigma(g_{ij})=\sigma(k_{ij})/\sigma(k_{jj})=k_{ij}\epsilon_j/(k_{jj}\epsilon_j)=g_{ij}$, so $g$ has entries in
$K$; $g\in\svI(L)\cap\GL_n(K)=\svI(K)$. Let $r=(gs)^{-1}\gamma\in\GL_n(K)$. Using $k^{-1}\gamma k=\nu(d)=\mathrm{diag}(\jbN t_j\,\jbN d_j)=s\cdot\Nsig(d)$ (diagonal),
\[
r=s^{-1}e\,k^{-1}\gamma=s^{-1}e\,(k^{-1}\gamma k)\,k^{-1}=s^{-1}e\,s\,\Nsig(d)\,k^{-1}=e\,\Nsig(d)\,k^{-1},
\]
which lies in $\svI(L)$ ($\Nsig(d)$ is diagonal with entries $\jbN(d_j)\in1+\mathfrak p_L$). So $r\in\svI(L)\cap\GL_n(K)=\svI(K)$ and $\gamma=g\,s\,r\in\jbS$.
\end{proof}

\subsection{Global: one-sided norm roots and the local matching data}\label{p8:jb:sec:global}

\emph{Setting} (for this subsection and the next): $(E'/E,\mu)$ is a step (\cref{p8:bc:def:step}), $\sigma\ne1$ in $\Gal(E'/E)$, $p=[E':E]$; notation of \cref{p8:bc:sec},
\S\ref{p8:bc:sec:notation}, \S\ref{p8:bc3:sec:notation}, \S\ref{p8:wbc:sec:hecke}, and \S\ref{p8:gbc:sec:local}. $w$ is a split finite place of $E$, $u$ is the
only place of $E'$ above $w$, and $\mu(\iota_w(x))=1$ for all $x\in E_w^\times$, where $\iota_w(x)$ is the finite idele with component $x$ at $w$ and $1$ elsewhere.
$Z=\{w\}$. For $h\in\GL_n(E_w)$, $\wbcat hw\in G_f(E)$ is the element of \S\ref{p8:wbc:sec:hecke} (component $h$ at $w$, $\bar h^{\mathsf T,-1}$ at $\bar w$, $1$
elsewhere; this is the identification \eqref{p8:eq:split} of \cref{p8:subsec:data}, by projection to the $w$-component); $\pi_w(h)=R(\wbcat hw)$ is the representation of $\GL_n(E_w)$ on forms
of \cref{p8:thm:levels}(b). Likewise $\wbcat hu$ and $\pi_u$ over $E'$ (for $u$ split, \cref{p8:jb:lem:place}(a)).

\begin{lemma}[\NumberTag{GAL}\enspace The place $u$]\label{p8:jb:lem:place}
The place $u$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\bar u$ is the only place of $E'$ above $\bar w$, and $\bar u\ne u$; so $u$ is split and $T_Z=\{u,\bar u\}$ (\S\ref{p8:gbc:sec:local}).
\item Every $g\in\Gal(E'/E)$ fixes $u$ and $\bar u$, satisfies $|gx|_u=|x|_u$ on $E'$, and extends by continuity to an isometric automorphism $g_u$ of $E'_u$ which is the
identity on $E_w$. $E'_u/E_w$ is Galois of degree $p$ with group generated by $\sigma_u$, and \textup{(Loc)} holds for $L=E'_u$, $K=E_w$, $\sigma_u$, with $c\in\cO_{E'}$
the element of (S3).
\item For $x\in\Af(E')$: $(\sigma x)_u=\sigma_u(x_u)$; for $h\in\GL_n(E'_u)$: $\sigma(\wbcat hu)=\wbcat{\sigma_u(h)}u$; for $h\in\GL_n(E_w)$: $\bcm(\wbcat hw)=\wbcat hu$ ($h$ read
in $\GL_n(E'_u)$). In the notation of \cref{p8:gbc:sec}, $\gbGZ=\wbcat{\GL_n(E_w)}w$, $\gbGZp=\wbcat{\GL_n(E'_u)}u$, $p_Z(g)=\wbcat{(g_w)}w$ and $p'_Z(g)=\wbcat{(g_u)}u$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $E'$ is CM and $E\subset E'$, so conjugation on $E'$ restricts to that of $E$ (\S\ref{p8:bc:sec:notation}). A place $v$ of $E'$ lies above $\bar w$ iff $\bar v$ lies above
$w$, i.e.\ iff $\bar v=u$. As $w$ is split, $\bar w\ne w$, so $\bar u$ (above $\bar w$) differs from $u$ (above $w$).

(b) $gu$ lies above $w$, so $gu=u$; likewise $g\bar u=\bar u$. Hence $x\mapsto|gx|_u$, an absolute value of $E'$ belonging to the place $g^{-1}u=u$, is equivalent to $|\cdot|_u$, i.e.\ $|gx|_u=|x|_u^{\,r}$ for some $r>0$; both have the value group $q_u^{\Z}$ on $E'^\times$ ($g$ is bijective), so $r=1$ and $|gx|_u=|x|_u$; so $g$ extends by
continuity to an isometric endomorphism $g_u$ of $E'_u$, and $(g^{-1})_u$ is its inverse. $g_u$ fixes the closure of $E$ in $E'_u$, which is $E_w$. The map $g\mapsto g_u$ is a
homomorphism, injective (as $E'\subseteq E'_u$), so $\sigma_u$ has order $p$ (prime, (S2)). By \cite[Ch.~II, (8.4), p.~164]{Neukirch1999} ($E'/E$ separable),
$[E':E]=\sum_{v\mid w}[E'_v:E_w]=[E'_u:E_w]$. So the group $\langle\sigma_u\rangle$ of automorphisms of $E'_u/E_w$ has order $p=[E'_u:E_w]$; hence $E'_u/E_w$ is Galois with group
$\langle\sigma_u\rangle$ (Artin). The restriction of $|\cdot|_u$ to $E_w$ is equivalent to $|\cdot|_w$ ($u$ lies above $w$). Finally $c\in\cO_{E'}$ with
$\operatorname{Tr}_{E'/E}(c)=1$ (S3) satisfies $\sum_{l<p}\sigma^l(c)=\operatorname{Tr}_{E'/E}(c)=1$ \cite[Ch.~I, (2.6)(ii), p.~9]{Neukirch1999} ($\Gal(E'/E)=\langle\sigma\rangle$),
hence $\sum_l\sigma_u^l(c)=1$ in $E'_u$, and $|c|_u\le1$.

(c) $\sigma$ acts on $\Af(E')$ mapping $E'_v$ onto $E'_{\sigma v}$ by the continuous extension of $\sigma$ (\cref{p8:bc:lem:descent}(b); \cref{p8:wbc:sec}, proof of \cref{p8:wbc:lem:twist}),
so $(\sigma x)_u=\sigma_u(x_u)$ as $\sigma u=u$. $\sigma(\wbcat hu)$ is unitary with components $1$ off $\{u,\bar u\}$ and component $\sigma_u(h)$ at $u$, so it is
$\wbcat{\sigma_u(h)}u$ (\S\ref{p8:wbc:sec:hecke}: such an element is determined by its $u$-component). $\bcm(g)_u$ is the image of $g_w$ (\S\ref{p8:wbc:sec:match}),
and $\bcm(g)_v=1$ for $v\notin\{u,\bar u\}$ if $g_{v'}=1$ off $\{w,\bar w\}$; so $\bcm(\wbcat hw)=\wbcat hu$. The last sentence is \S\ref{p8:wbc:sec:hecke} (every element with
components $1$ off $\{u,\bar u\}$ is some $\wbcat hu$) and \cref{p8:gbc:lem:retract} with $a=\wbcat{(\cdot)}w$.
\end{proof}

For a polynomial $y=\sum_iy_iX^i$ over $\Af(E')$ and a place $v$ write $y_v=\sum_i(y_i)_vX^i$; evaluation at a matrix over $\Af(E')$ is componentwise:
$y(A)_v=y_v(A_v)$, and $\charp_A$ has components $\charp_{A_v}$. Let $\epsilon=\epsilon_Z$, the idempotent with components $1$ at $u,\bar u$ and $0$ elsewhere (\cref{p8:bc3:sec},
\S\ref{p8:bc3:sec:notation}).

\begin{lemma}[\NumberTag{ALG}\enspace A one-sided norm root]\label{p8:jb:lem:oneside}
Let $T$ be a set of finite places of $E$ such that, for every $w\in T$, $\bar w\notin T$ and $\mu(\iota_w(x))=1$ for all $x\in E_w^\times$; let $V$ be the set of
places of $E'$ above a place of $T$, and $\epsilon=\epsilon_T$ (\S\ref{p8:bc3:sec:notation}). Let $P,z\in\Af(E')[X]$ with $z_v=1$ for $v\notin V$ and $P_v$
dividing $(\Nsig z)_v-X$ in $E'_v[X]$ for $v\in V$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $z$ is a norm root for $P$ on $\epsilon$ (\cref{p8:bc3:def:matcheps}(a));
\item if $\gamma,a\in G_f(E')$ and $a\in\RQ(\gamma,\epsilon z)$, then $a_v=z_v(\gamma_v)$ for every $v\in V$.
\end{enumerate}
\end{lemma}
\begin{proof}
A place of $E'$ lies above exactly one place of $E$, and $\bar w\notin T$ for $w\in T$; so $V\cap\bar V=\emptyset$ and $T_T=V\cup\bar V$. $\sigma$ maps the component at $v$
to the component at $\sigma v$, which lies above the same place of $E$ (\cref{p8:bc:lem:descent}(b)); hence $(\sigma^lz)_v=1$ and $(\Nsig z)_v=1$ for $v\notin V$.
As $z_v=1$ off $T_T$, $(1-\epsilon)z=1-\epsilon$.

Suppose some $\gamma_0\in G_f(E')$ has $\charp_{\gamma_0}=P$. \emph{(NR1).} Let $k\ge1$ and $A\in M_k(\Af(E'))$ with $P(A)=0$. As $P(0)=\pm\det\gamma_0\in\Af(E')^\times$,
$A$ is invertible (if $P=XQ+P(0)$, then $A\cdot(-P(0)^{-1}Q(A))=1$). The matrix $Y=(\Nsig z)(A)=\prod_{l<p}(\sigma^lz)(A)$ (the factors are polynomials in $A$) has
$Y_v=A_v$ for $v\in V$ ($P_v(A_v)=0$) and $Y_v=1$ otherwise; so $Y=\epsilon_VA+1-\epsilon_V$ is invertible, with inverse $\epsilon_VA^{-1}+1-\epsilon_V$, and so is its factor
$z(A)$. Hence $d=\det z(A)\in\Af(E')^\times$, and $d_v=1$ for $v\notin V$. By \cref{p8:bc:lem:descent}(a), $y=\NmLK{E'}Ed$ has $y_w=\prod_{v\mid w}\NmLK{E'_v}{E_w}(d_v)$,
which is $1$ for $w\notin T$. The kernel of $\mu$ is open (S4), so it contains every finite idele whose components are $1$ on some finite set $S$ of places and units
elsewhere (the restricted product topology). Let $S_1$ be the finite set of $w\in T$ with $w\in S$ or $y_w\notin\cO_w^\times$; then
$y=\prod_{w\in S_1}\iota_w(y_w)\cdot y'$, where $y'$ has components $1$ off $T\smallsetminus S_1$ and units on $T\smallsetminus S_1$. So $\mu(y)=1$, i.e.\ $d\in D_\mu$.
\emph{(NR2).} Let $\charp_\gamma=P$, $Y=(\Nsig z)(\gamma)$ and $b=1+\epsilon(\gamma-1)$. Then $Y_v=\gamma_v$ for $v\in V$ (Cayley--Hamilton) and $Y_v=1$ otherwise. For a matrix
$B$ over $\Af(E')$, $(B^\sH)_v=\overline{B_{\bar v}}^{\mathsf T}$ (\S\ref{p8:bc3:sec:notation}). For $v\in V$: $\bar v\notin V$, $(Y^\sH)_v=1$ and $(bY^\sH)_v=\gamma_v=Y_v$. For
$v\in\bar V$: $(Y^\sH)_v=\overline{\gamma_{\bar v}}^{\mathsf T}=\gamma_v^{-1}$ ($\gamma$ unitary) and $(bY^\sH)_v=1=Y_v$. Elsewhere both are $1$. So $b\in\RQ(\gamma,\Nsig z)$.

(b) Let $v\in V$. Then $\bar v\notin V$, $(\epsilon z(\gamma))_{\bar v}=z_{\bar v}(\gamma_{\bar v})=1$, so $((\epsilon z(\gamma))^\sH)_v=1$, and the $v$-component of
$a(\epsilon z(\gamma))^\sH=\epsilon z(\gamma)$ reads $a_v=z_v(\gamma_v)$.
\end{proof}

\emph{The data.} Let $J$ be the set of dominant diagonal $t\in\GL_n(E'_u)$ and $\jbJ\subseteq J$ the strictly dominant ones. Put
\[
L=\wbcat{\svI(E_w)}w,\qquad L'=\wbcat{\svI(E'_u)}u,\qquad F_t(\wbcat hw)=\one_{\svI\jbN(t)\svI}(h),\qquad F'_t(\wbcat hu)=\one_{\svI t\svI}(h)\quad(t\in J),
\]
functions on $\gbGZ$, $\gbGZp$ (\cref{p8:jb:lem:place}(c)), where $\jbN(t)=(\jbN_{E'_u/E_w}t_i)_i$ is dominant over $E_w$, and $\gbLs=(p'_Z)^{-1}(L')=\{g\in G_f(E'):g_u\in\svI(E'_u)\}$.

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Local matching data of the pro-$p$ Iwahori subgroup]\label{p8:jb:prop:lmd}
In the setting above, $(L,L',J,\jbJ,F,F')$ are local matching data above $Z=\{w\}$ for $\sigma$ (\cref{p8:gbc:def:lmd}), with $K=\gbLs$ in (LD3).
\end{proposition}
\begin{proof}
\emph{(LD1).} $\svI t\svI$ is a union of finitely many cosets $h\svI$ ($\svI$ is compact and open), and invariant under $\svI$ on both sides; transport by $h\mapsto\wbcat hu$. Likewise
for $F_t$.

\emph{(LD2).} $\sigma(L')=\wbcat{\sigma_u(\svI(E'_u))}u=L'$ (\cref{p8:jb:lem:place}(c); $\sigma_u$ and $\sigma_u^{-1}$ are isometric, so preserve $\svI$). For $h\in\GL_n(E_w)$,
$\bcm(\wbcat hw)=\wbcat hu\in L'$ iff $h\in\svI(E'_u)\cap\GL_n(E_w)=\svI(E_w)$ ((Loc) for $E'_u/E_w$); so $L=\{g\in\gbGZ:\bcm(g)\in L'\}$. $\gbLs$ is the preimage of the open
subgroup $\svI(E'_u)$ under the continuous homomorphism $g\mapsto g_u$, hence open.

\emph{(LD3): the level.} For $g\in\gbLs$, $g_u\in\GL_n(\cO_u)$, hence $g_{\bar u}\in\GL_n(\cO_{\bar u})$ (\S\ref{p8:wbc:sec:hecke}); so $\gbLs\subseteq K\subseteq\wbcKl{T_Z}$ with $K=\gbLs$.

\emph{(LD3): cocycles split above $Z$} (\cref{p8:bc3:def:matcheps}(c)). Let $s\in K$ with $\Nsig(s)=1$. By \cref{p8:jb:lem:place}(c), $\mathrm N_{\sigma_u}(s_u)=\Nsig(s)_u=1$, and
$s_u\in\svI(E'_u)$. \Cref{p8:jb:lem:h90} (for $\sigma_u$, $c$ of (Loc)) gives $t_u\in\svI(E'_u)$ with $s_u\sigma_u(t_u)=t_u$. Let $t=\wbcat{t_u}u\in K$. Its components off
$T_Z=\{u,\bar u\}$ are $1$, so $(1-\epsilon)t=1-\epsilon$. The element $t^{-1}s\,\sigma(t)$ has $u$-component $t_u^{-1}s_u\sigma_u(t_u)=1$, and its $\bar u$-component, determined by the
$u$-component (unitarity), is $1$; so $\epsilon\,t^{-1}s\,\sigma(t)=\epsilon$.

\emph{(LD3): matching pairs above $Z$ at level $K$} (\cref{p8:bc3:def:matcheps}(b)). Let $t\in\jbJ$, $f=F_t\circ p_Z$ and $\phi=F'_t\circ p'_Z$; so $f(g)=\one_{\jbS}(g_w)$ and
$\phi(\delta)=\one_{\jbD}(\delta_u)$ with $\jbS=\svI\jbN(t)\svI$ over $E_w$, $\jbD=\svI t\svI$ over $E'_u$. \emph{(MP1).} For $k\in K$,
$(k^{-1}\delta\sigma(k))_u=k_u^{-1}\delta_u\sigma_u(k_u)$ with $k_u,\sigma_u(k_u)\in\svI$, so $\phi(k^{-1}\delta\sigma(k))=\phi(\delta)$. \emph{(MP2$_\epsilon$).} Let $P$ be as there:
$P=\charp_{\bcm(g_0)}$ with $f(g_0)\ne0$, or $P=\charp_{\Nsig(\delta_0)}$ with $\phi(\delta_0)\ne0$. Then $P_u$ is the characteristic polynomial of $\bcm(g_0)_u=g_{0,w}\in\jbS$, or of
$\Nsig(\delta_0)_u=\mathrm N_{\sigma_u}(\delta_{0,u})$ with $\delta_{0,u}\in\jbD$; so $P_u$ lies in the set $\jbP$ of \cref{p8:jb:prop:match} for $L=E'_u$, $K=E_w$ 
((Loc), hence (Loc$'$), by \cref{p8:jb:lem:place}(b) and \cref{p8:jb:lem:norm}).
Let $z_u$ be the polynomial given there and $z\in\Af(E')[X]$ the polynomial with component $z_u$ at $u$ and $1$ at every other place ($z$ has finitely many
coefficients, each with one component possibly $\ne0,1$). By \cref{p8:jb:lem:place}(c), $(\Nsig z)_u=\mathrm N_{\sigma_u}(z_u)$, so by (E0) and
\cref{p8:jb:lem:oneside}(a) for $T=\{w\}$ ($V=\{u\}$, \cref{p8:jb:lem:place}(a); $\bar w\ne w$, and $\mu\circ\iota_w=1$), $z$ is a norm root for $P$ on $\epsilon$.
Let $\gamma,a\in G_f(E')$ with $\charp_\gamma=P$ and $a\in\RQ(\gamma,\epsilon z)$; by \cref{p8:jb:lem:oneside}(b), $a_u=z_u(\gamma_u)$, and $\charp_{\gamma_u}=P_u$.
(i) Let $g$ with $\bcm(g)=\gamma=\Nsig(a)$. Then $\gamma_u=g_w\in\GL_n(E_w)$ and $\mathrm N_{\sigma_u}(a_u)=\gamma_u$, and $a_u$ is invertible; by (E1),
$g_w\in\jbS\iff a_u\in\jbD$, i.e.\ $f(g)=\phi(a)$. (ii) Let $\delta$ with $\Nsig(\delta)=\gamma$ and $\phi(\delta)\ne0$: $\delta_u\in\jbD$ and $\mathrm N_{\sigma_u}(\delta_u)=\gamma_u$; by
(E2), $a_u^{-1}\delta_u\in\svI(E'_u)$, i.e.\ $a^{-1}\delta\in K$.
\end{proof}

\subsection{The Iwahori base change}\label{p8:jb:sec:bc}

For characters $\theta_1,\dots,\theta_n$ of $E_w^\times$, $\theta^\natural$ is as in \S\ref{p8:subsec:data}, and $\theta\circ\jbN=(\theta_i\circ\jbN_{E'_u/E_w})_i$, characters
of $E_u'^{\times}$. For a diagonal $t$ over $E'_u$,
\begin{equation}\label{p8:jb:eq:nat}
(\theta\circ\jbN)^\natural(t)=\prod_i\theta_i(\jbN t_i)\,|t_i|_u^{n-i}=\prod_i\theta_i(\jbN t_i)\,|\jbN t_i|_w^{n-i}=\theta^\natural(\jbN(t)),\qquad \jbdeg_u(t)=\jbdeg_w(\jbN(t)),
\end{equation}
by $|\jbN y|_w=|y|_u$ (\cref{p8:iw:lem:cft}(d)); $\jbdeg_u$, $\jbdeg_w$ are the degrees of \cref{p8:jb:lem:cosets} over $E'_u$, $E_w$.

\begin{theorem}[\NumberTag{AUT}\enspace Base change of Iwahori eigenvectors]\label{p8:jb:thm:bc}
Let $(E'/E,\mu)$ be a step, $w$ a split finite place of $E$, and $u$ the only place of $E'$ above $w$; suppose $\mu(\iota_w(x))=1$ for all $x\in E_w^\times$. Let $\lambda$ be a weight of
$E$ and $f\in M_\lambda(E)$ an Iwahori eigenvector for $\theta=(\theta_1,\dots,\theta_n)$ in the representation $\pi_w$ of $\GL_n(E_w)$ (\cref{p8:lv:def:exp}(b)). Then there are
$f'\in M_{\bcm\lambda}(E')$ and polynomials $P'=(P'_v)_v$ indexed by the finite places of $E'$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f'$ is an eigenform with system $P'$ (\cref{p8:or:def:eig});
\item $f'$ is a weak base change of $f$ off $\{w\}$ (\cref{p8:gbc:thm:wgen}(b) with $Z=\{w\}$);
\item $f'$ is an Iwahori eigenvector for $\theta\circ\jbN$ in the representation $\pi_u$ of $\GL_n(E'_u)$: $f'\ne0$, $f'$ is fixed by $\svI(E'_u)$, and
$U_tf'=(\theta\circ\jbN)^\natural(t)f'$ for every dominant $t$.
\end{enumerate}
\end{theorem}
\begin{proof}
Apply \cref{p8:gbc:thm:wgen}, to $f$, $Z=\{w\}$, $\sigma$, the local matching data of \cref{p8:jb:prop:lmd}, $\iota=J$, $o=\mathrm{id}$,
\[
\theta_t:=\jbdeg_u(t)\,\theta^\natural(\jbN(t))\quad(t\in J),\qquad j_0=t_0:=\mathrm{diag}(\varpi_u^{n-1},\dots,\varpi_u,1)\in\jbJ .
\]
\emph{The operators.} $M^L$ is the space of forms fixed by $\pi_w(\svI(E_w))$, and $\pi_w$ is smooth (a form has open stabiliser and $h\mapsto\wbcat hw$ is continuous). For $\psi\in M^L$,
\cref{p8:gbc:sec}, \eqref{p8:gbc:eq:local} reads $T_{F_t}\psi=\sum_{h\in\GL_n(E_w)/\svI}\one_{\svI\jbN(t)\svI}(h)\pi_w(h)\psi=\jbH_{\jbN(t)}\psi$, so by \cref{p8:jb:lem:hecke} and \eqref{p8:jb:eq:nat}
\[
T_{F_t}=\jbdeg_u(t)\,U_{\jbN(t)}\ \text{ on }M^L,\qquad T'_{F'_t}=\jbdeg_u(t)\,U_t\ \text{ on }M'^{L'} .
\]
\emph{(H1).} By \cref{p8:jb:lem:hecke}, $T_{F_s}T_{F_t}=\jbH_{\jbN(s)}\jbH_{\jbN(t)}=\jbH_{\jbN(s)\jbN(t)}$, which is symmetric in $s,t$; likewise over $E'$.
\emph{(H2).} For $s\in J$ and $t\in\jbJ$ let $k=st$; it is strictly dominant ($\ord$ is additive), and $\jbN(st)=\jbN(s)\jbN(t)$. By \cref{p8:jb:lem:hecke},
$T_{F_s}T_{F_t}=\jbH_{\jbN(s)\jbN(t)}=T_{F_{st}}$ on $M^L$ and $T'_{F'_s}T'_{F'_t}=\jbH_{st}=T'_{F'_{st}}$ on $M'^{L'}$.
\emph{(H3).} Let $\mathcal Y$ and $W$ be as in (H3). $f\in M^L$ and $T_{F_t}f=\jbdeg_u(t)\theta^\natural(\jbN(t))f=\theta_tf$ for every $t\in J$ (hypothesis on $f$, with $\jbN(t)$ dominant), so
$f\in\mathcal Y\cap W$ and $\mathcal Y\cap W\ne0$. Every $x\in\mathcal Y\cap W$ is killed by a power of $T_{F_{t_0}}-\theta_{t_0}$; as $\mathcal Y\cap W$ is finite-dimensional and stable under
$T_{F_{t_0}}$, this operator restricted to it is $\theta_{t_0}+\mathcal N$ with $\mathcal N$ nilpotent, and its trace is $\dim(\mathcal Y\cap W)\cdot\theta_{t_0}\ne0$, as
$\theta_{t_0}=\jbdeg_u(t_0)\theta^\natural(\jbN(t_0))$ is a product of non-zero numbers.

\emph{Conclusion.} \Cref{p8:gbc:thm:wgen} gives $g\in M'$ and $H=(H_v)_v$ with (a) and (b) of the theorem (take $f'=g$, $P'=H$), and (c) there: $g\in M'^{L'}$, i.e.\ $g$ is fixed by
$\svI(E'_u)$, and $\jbdeg_u(t)U_tg=T'_{F'_t}g=\theta_tg=\jbdeg_u(t)\theta^\natural(\jbN(t))g$ for $t\in J$. Cancelling $\jbdeg_u(t)\ne0$ and using \eqref{p8:jb:eq:nat},
$U_tg=(\theta\circ\jbN)^\natural(t)g$. And $g\ne0$ by (a).
\end{proof}

The image clause \cref{p8:gbc:thm:wgen}(d) also holds for this $f'$ ($f'=T'_{F'_{t_0}}v$); The formal proof omits it here, and it is not used.

\begin{lemma}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace $\mu_\nu$ at the level place]\label{p8:jb:lem:muloc}
Let $\nu$ be a character of $G_E$ and $w$ a finite place with $\nu(\Art_w(x))=0$ for all $x\in E_w^\times$ (in the sense of \cref{p8:gbc:def:steploc}). Then
$\mu_\nu(\iota_w(x))=1$ for all $x\in E_w^\times$.
\end{lemma}
\begin{proof}
By \S\ref{p8:sf:sec:art}, $\mu_\nu(a)=\exp(-2\pi i\,\nu(\Art a))$ for $a\in\Af(E)^\times$, and $\Art(\iota_w(x))=\Art_w(x)$ by \eqref{p8:sf:eq:local}.
\end{proof}

\begin{corollary}[\NumberTag{GAL}\,\AnalysisTag{REP}\enspace (STEP2) of \cref{p8:iw:sec}]\label{p8:jb:cor:step2}
Let $E\in\iwF$ (\cref{p8:iw:def:step}), $w$ a split place of $E$, $B$ a place of $\Qbar$ above $w$, $p$ a prime,
$\eta\colon E_w^\times\to\Q/\Z$ a homomorphism, $(\nu,u)$ a step of degree $p$ with
local character $\eta$ at $B$ (\cref{p8:gbc:def:steploc}), and $E'=E'_\nu$. Let $f$ be a form of weight $\lambda$ on $I_n$ over $E$ (an eigenform with system $P$ in \cref{p8:iw:sec}; this is not
needed) which at $w$ is an Iwahori eigenvector for $\theta$. Then there are an eigenform $f'$ of weight $\bcm\lambda$ on $I_n$ over $E'$ with a system $P'$, which is a weak base change of $f$ off
$\{w\}$ (\cref{p8:gbc:thm:wgen}(b)) and which at $u$ is an Iwahori eigenvector for $\theta\circ\jbN=(\theta_b\circ\jbN_{E'_u/E_w})_b$.
\end{corollary}
\begin{proof}
By \cref{p8:gbc:def:steploc}, $(E'/E,\mu_\nu)$ is a step, $u$ is the only place of $E'$ above $w$, and $\nu(\Art_w(x))=0$ for $x\in E_w^\times$; by \cref{p8:jb:lem:muloc},
$\mu_\nu(\iota_w(x))=1$. \Cref{p8:jb:thm:bc} applies (with $\mu=\mu_\nu$). Of the step only these facts are used (not $u=B\cap E'$, not the local character $\eta$, not the Weil data
of $E'$, not the degree $p$ beyond (S2)).
\end{proof}

\begin{remark}[Comparison with the formal proof]\label{p8:jb:rem:corr}
The formal proof obtains the norm statement by a global adelic argument; \cref{p8:jb:lem:norm} proves it locally by successive approximation from an element of trace one. The formal proof states that lemma for a step with a single place above $w$; this text uses (Loc), and both give the same conclusion at $u$ (\cref{p8:jb:lem:place}(b)). In \cref{p8:jb:lem:place}, this text cites the relevant results of local class field theory and obtains the trace-one element directly from (S3).
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lbF}{\mathbb F}
\providecommand{\lbFb}{\overline{\mathbb F}}
\providecommand{\lbH}{\mathcal H}
\providecommand{\lbA}{\mathcal A}
\providecommand{\lbst}{\star}
\providecommand{\lbone}{\mathbb 1}
\newcommand{\shlE}{\widetilde E}
\newcommand{\shlN}{\mathrm N}
\newcommand{\shlTr}{\mathrm{Tr}}
\newcommand{\shlFr}{\mathrm{Fr}}
\newcommand{\shlr}{\mathsf r}
\newcommand{\shlpair}[2]{\langle #1,#2\rangle}
\newcommand{\shlL}{\mathrm{Lift}}

\section{Level places: the Shintani lift of label characters}\label{p8:shl:sec}

This section proves the irreducible Shintani lift and assembles the result. (1) The Shintani lift of label characters, \cref{p8:shl:thm:main}: for an extension $k'/k$ of finite fields of prime degree $p$ and a label $c$ over $k$, in every rank $m$ an $\N$-combination of irreducible characters of $\GL_m(k')\rtimes\mathrm{Gal}(k'/k)$ is $\Xi'_c$ on $\GL_m(k')$ and $\Xi_c$ of the twisted norm on the cosets of all $\sigma\ne1$ -- using the six named inputs below, which are proved in \cref{p8:sl:sec,p8:sg:sec,p8:st4:sec}. (2) The form used in later arguments, with characters of determinants (\cref{p8:shl:cor:consumer}). (3) Without any of the six inputs: the coset inner product formula (\cref{p8:shl:cor:cardmul}), the Galois equivariance of $\Xi_c$ (\cref{p8:shl:prop:galois}), the pairing of $\Xi_c$ with products by $\lbone$ (\cref{p8:shl:lem:one}), the extension criterion (\cref{p8:shl:lem:ext}), the splitting of an irreducible $P$ over $k'$ with the norm identity (\cref{p8:shl:lem:tensor}), the lift of $\chi\circ\det$ (\cref{p8:shl:lem:det}). The six named inputs are proved in \cref{p8:sl:cor:inputs,p8:sg:thm:blk,p8:sg:thm:tor,p8:st4:cor:inputs}. The product-label form (SH) used in \cref{p8:sh:sec} is \cref{p8:shl:cor:consumer}(b); (SH3) used in \cref{p8:li:sec} is \cref{p8:sl:thm:mul} in any degree.

\phantomsection\label{p8:shl:sec:intro}
At a level place $w$ the label induction of \cref{p8:li:sec} base changes along a step in which $w$ is inert of residue degree a prime $p$, and needs that
a form with label $\Xi$ at $w$ has a base change with label $\Xi'$ at the place above (\cref{p8:sh:sec}). The local input is a character of $\GL_n(k')\rtimes\Gamma$,
$\Gamma=\mathrm{Gal}(k'/k)$, which is $\Xi'$ on $\GL_n(k')$ and $\Xi$ of the twisted norm on the other cosets. The formal proof constructs it as follows. Lifts multiply
(H2), so it suffices to treat one irreducible factor $P$ of the label. For $P(1)\ne0$: a character $J$ induced from the torus $(k'\otimes_kL)^\times\rtimes\Gamma$,
$[L:k]=\deg P$, descends to $C_\eta\mu$ over $k$ and to $\pm\Xi'_P\mu$ over $k'$ (H4 and \S\ref{p8:shl:sec:irr}); a virtual lift $\Phi$ of $\Xi_P$, built from a
virtual lift of the eigenvalue sum $\beta_\eta$ (H4), has $\shlpair{\Xi'_P}{\Phi|}\equiv1\pmod p$ by the coset inner product formula (\S\ref{p8:shl:sec:coset}) applied to
$J$; replacing $\Phi$ on $\GL_n(k')$ by $\Xi'_P$ gives an irreducible character (\cref{p8:shl:lem:ext}). For $P=X-1$ the lift is that of the trivial character
of the determinant.

\subsection{Setting, descent and lifts}\label{p8:shl:sec:setting}
We use the notation of \cref{p8:lb:sec} (\S\ref{p8:lb:sec:setting}): for a finite field $\lbF$, the algebra $\lbH(\lbF)$ of functions on classes of pairs with the product $\lbst$,
$\lbone$, $\delta$, $\mu=\lbone^{-1}$, $F_{[m]}$, the pointwise product $F\cdot G$, $\beta_\eta$, $C_\eta=(\beta_\eta\cdot\mu)\lbst\lbone$, $\theta_{Q,x}$, $\tau^R_P$,
$\Xi^R_c$, $D_\chi$, labels and names (\cref{p8:lb:def:R}); Green's algebra $\lbA$ and the restriction $\shlr\colon\lbH\to\lbA$ (denoted $r$ in \cref{p8:lb:sec}) with
\cref{p8:lb:lem:restr}. $\theta$ is a faithful character of $\lbFb^\times$, $\theta(0)=0$, the same for all finite subfields of $\lbFb$. For $F\in\lbH(\lbF)$ and
$g\in\GL_m(\lbF)$ we write $F(g)$ for the value at the class of $(\lbF^m,g)$. For a finite set $X$ and $f,h\colon X\to\C$ put $\shlpair fh_X=\frac1{\#X}\sum_{x\in X}\overline{f(x)}h(x)$,
and $\shlpair FH_m=\shlpair{F}{H}_{\GL_m(\lbF)}$ for $F,H\in\lbH(\lbF)$ . For characters this is Serre's scalar product with the arguments exchanged
\cite[\S2.3]{Serre1977}; the irreducible characters of a finite group are orthonormal for it \cite[\S2.3, Thm.~3, p.~15]{Serre1977} and a basis of the class
functions \cite[\S2.5, Thm.~6, p.~19]{Serre1977}. For a pair $(V,g)$ and a pair $(V',g')$, $(V,g)\oplus(V',g')=(V\oplus V',g\oplus g')$; for a finite extension
$L$ of $\lbF$ and $z\in L$, $(L,m_z)$ is $L$ as an $\lbF$-space with multiplication by $z$.

Two elements of $\lbH(\lbF)$ are \emph{equal on invertible matrices}, $F\doteq G$, if $\shlr(F)=\shlr(G)$. Everything in this section depends on elements of $\lbH$
only through their values on invertible matrices; in particular $\shlr(\Xi^R_c)$ is the $\circ$-product of the $\shlr(\tau^R_P)$, $P\mid c$, in any order
(\cref{p8:lb:lem:restr}(b); $\lbA$ is commutative).

\emph{The extension.} $k$ is a finite field with $q$ elements, $k'\supseteq k$ the extension of prime degree $p$ inside $\lbFb$, $\Gamma=\mathrm{Gal}(k'/k)$, $\varphi\in\Gamma$
the Frobenius $c\mapsto c^q$, and $\shlFr\colon\lbFb\to\lbFb$, $\alpha\mapsto\alpha^q$ (so $\shlFr^i$ extends $\varphi^i$). For $m\ge0$: $G_m=\GL_m(k)\subseteq G'_m=\GL_m(k')$
($\GL_0=\{1\}$), $\Gamma$ acts on $G'_m$ entrywise, and $\shlE_m=G'_m\rtimes\Gamma$ with $(g,\sigma)(h,\tau)=(g\,\sigma(h),\sigma\tau)$. We identify $g$ with $(g,1)$. For a
label $c$ over $k$ (or a polynomial), $\Xi'^R_c\in\lbH(k')$ is $\Xi^R_c$ formed over $k'$ with the same $\theta$ ($c$ is a label over $k'$, \cref{p8:lb:lem:elem}(b)).

\begin{lemma}[\NumberTag{GAL}\enspace The cosets]\label{p8:shl:lem:coset}
\textup{(a)} For $\sigma\in\Gamma\smallsetminus\{1\}$ the fixed field of $\sigma$ in $k'$ is $k$, and $\sigma$ generates $\Gamma$.
\textup{(b)} For $(g,\sigma)\in\shlE_m$ and $j\ge1$, $(g,\sigma)^j=(g\,\sigma(g)\cdots\sigma^{j-1}(g),\sigma^j)$; in particular $(g,\sigma)^p=(\shlN_\sigma(g),1)$ with the twisted norm
$\shlN_\sigma(g)=g\,\sigma(g)\cdots\sigma^{p-1}(g)$.
\textup{(c)} $(1,\sigma)(g,1)(1,\sigma)^{-1}=(\sigma(g),1)$; for $h\in G'_m$, $(h,1)(g,\sigma)(h,1)^{-1}=(hg\sigma(h)^{-1},\sigma)$.
\end{lemma}
\begin{proof}
(a) The fixed field is a field between $k$ and $k'$, not $k'$ as $\sigma\ne1$; as $[k':k]=p$ is prime it is $k$. $\Gamma$ has order $p$. (b) Induction on $j$:
$(g\cdots\sigma^{j-1}(g),\sigma^j)(g,\sigma)=(g\cdots\sigma^{j-1}(g)\sigma^j(g),\sigma^{j+1})$; and $\sigma^p=1$. (c) Direct from the product.
\end{proof}

\begin{definition}[Descent and lifts]\label{p8:shl:def:lift}
Let $\Phi\colon\shlE_m\to\C$, $F\in\lbH(k)$, $F'\in\lbH(k')$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\Phi$ \emph{descends over $k$ to $F$} if $\Phi(g,\sigma)=F(\gamma)$ for every $\sigma\in\Gamma\smallsetminus\{1\}$, $g\in G'_m$ and $\gamma\in G_m$ with $(g,\sigma)^p=(\gamma,1)$,
i.e.\ $\shlN_\sigma(g)=\gamma$.
\item $\Phi$ \emph{descends over $k'$ to $F'$} if $\Phi(g,1)=F'(g)$ for all $g\in G'_m$.
\item For $Z\in\{\N,\Z\}$: $\shlL_Z(F,F')$ means: for every $m\ge0$ there is a $Z$-linear combination $\Phi_m$ of irreducible characters of $\shlE_m$ which descends over $k$
to $F$ and over $k'$ to $F'$.
\end{enumerate}
\end{definition}
By \cref{p8:shl:lem:coset}(a) the $\sigma$ in (a) are exactly those with fixed field $k$, and (b) concerns the $\sigma$ with fixed field $k'$; these are the descent conditions of the formal proof, with the condition that the order of$\,\sigma=p$. Both conditions, and so $\shlL_Z(F,F')$, depend only on $\shlr(F)$, $\shlr(F')$. An
$\N$-combination of irreducible characters is the character of a representation (possibly $0$); a $\Z$-combination is a \emph{virtual character}; both are class
functions.

\begin{lemma}[\AnalysisTag{REP}\enspace Rank parts and the unit]\label{p8:shl:lem:basic}
\textup{(a)} If for one $m$ a $Z$-combination of irreducible characters of $\shlE_m$ descends over $k$ to $F$ and over $k'$ to $F'$, then $\shlL_Z(F_{[m]},F'_{[m]})$.
\textup{(b)} $\shlL_\N(\delta,\delta)$.
\end{lemma}
\begin{proof}
(a) In rank $m$ take the given combination ($F_{[m]}=F$ on $G_m$, $F'_{[m]}=F'$ on $G'_m$); in rank $n\ne m$ take $0$, as $F_{[m]}$, $F'_{[m]}$ vanish on $G_n$, $G'_n$.
(b) By (a) it suffices to give, in rank $0$, a character of $\shlE_0=\{1\}\rtimes\Gamma$ with value $\delta(1)=1$ everywhere: the trivial character.
\end{proof}

\begin{definition}[The inputs from sub-blocks H2--H4, with their proofs]\label{p8:shl:def:inputs}
In (Cu-blk) and (Cu-tor) $\lbF$ is any finite field; elsewhere $k'/k$ is as above.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=5.5em,labelwidth=4.8em,labelsep=.7em]
\item[(L-mul)] [H2; \cref{p8:sl:cor:inputs}] For $Z\in\{\N,\Z\}$: if $\shlL_Z(F,F')$ and $\shlL_Z(G,G')$, then $\shlL_Z(F\lbst G,F'\lbst G')$.
\item[(L-rp)] [H2; \cref{p8:sl:cor:inputs}] If $\shlL_\Z(F,F')$ and $m\ge0$, then $\shlL_\Z\bigl((-1)^m((F\cdot\mu)\lbst\lbone)_{[m]},\,(-1)^m((F'\cdot\mu)\lbst\lbone)_{[m]}\bigr)$.
\item[(Cu-blk)] [H3; \cref{p8:sg:thm:blk}] For $B\in\lbH(\lbF)$, endomorphisms $a$ of $\lbF^f$ and $b$ of $\lbF^n$, and $T_x=\begin{psmallmatrix}a&x\\0&b\end{psmallmatrix}$ on $\lbF^{f+n}$:
$\frac1{\#M_{f\times n}(\lbF)}\sum_{x\in M_{f\times n}(\lbF)}\mu(T_x)B(T_x)=\mu(a)\mu(b)B(a\oplus b)$.
\item[(Cu-tor)] [H3; \cref{p8:sg:thm:tor} with \cref{p8:sg:rem:inputs}] For a finite extension $L$ of $\lbF$ of degree $m$, an $\lbF$-embedding $\psi\colon L\to\lbFb$, any $\eta\colon\lbFb\to\C$ and $B\in\lbH(\lbF)$:
$\shlpair{C_\eta}{B\cdot\mu}_m=\frac1{\#L^\times}\sum_{z\in L^\times}\overline{\eta(\psi(z))}\,B(L,m_z)$.
\item[(T-ind)] [H4; \cref{p8:st4:cor:inputs}] Let $L\supseteq k$ be a finite extension of degree $m\ge1$, $\varphi_0\colon k'\otimes_kL\to\lbFb$ a homomorphism of $k'$-algebras, $\eta$ a character of
$\lbFb^\times$ with $\eta(0)=0$, and $\shlN(t)=\prod_{\tau\in\Gamma}(\tau\otimes1)(t)$. There is a character $\Phi$ of $\shlE_m$ that descends over $k$ to $C_\eta\cdot\mu$ and descends
over $k'$ to every $X\in\lbH(k')$ with $\shlpair XY_m=\frac1{\#(k'\otimes L)^\times}\sum_{t\in(k'\otimes L)^\times}\overline{\eta(\varphi_0(\shlN(t)))}\,Y(k'\otimes_kL,m_t)$ for all
$Y\in\lbH(k')$ (here $k'\otimes_kL$ is a $k'$-space through the first factor).
\item[(Br)] [H4; \cref{p8:st4:cor:inputs}] For every character $\eta$ of $\lbFb^\times$ with $\eta(0)=0$ there is $B\in\lbH(k')$ with $\shlL_\Z(\beta_\eta,B)$.
\end{enumerate}
\end{definition}
In the formal proof, (L-mul), (L-rp), (T-ind) and (Br) hold for every finite extension $k'/k$ (descent then quantifies over the $\sigma$ with fixed field $k$, with $\sigma^{\mathrm{ord}\,\sigma}$ in place of
$\sigma^p$); they are listed here in the case of prime degree, which is the case consumed.
They are proved in the sub-blocks: (L-mul), (L-rp) by \cref{p8:sl:cor:inputs}; (Cu-blk) by \cref{p8:sg:thm:blk}; (Cu-tor) by \cref{p8:sg:thm:tor} with \cref{p8:sg:rem:inputs}; (T-ind), (Br) by \cref{p8:st4:cor:inputs}, each from the formal proof's general statement.
Prime degree is used in this text only through \cref{p8:shl:lem:coset}(a).

\begin{theorem}[\AnalysisTag{REP}\enspace Shintani lift of label characters]\label{p8:shl:thm:main}
For every label $c$ over $k$, $\shlL_\N(\Xi^R_c,\Xi'^R_c)$: for every $m\ge0$ there is a character $\Phi_m$ of
$\shlE_m=\GL_m(k')\rtimes\Gamma$ with $\Phi_m(g,1)=\Xi'^R_c(g)$ for $g\in\GL_m(k')$ and $\Phi_m(g,\sigma)=\Xi^R_c(\gamma)$
for every $\sigma\ne1$, every $g\in\GL_m(k')$ and every $\gamma\in\GL_m(k)$ with
$\shlN_\sigma(g)=\gamma$. If $c$ is irreducible and $c\ne X-1$, $\Phi_{\deg c}$ can be taken irreducible.
\end{theorem}

\begin{corollary}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace The form used by blocks~I and~L]\label{p8:shl:cor:consumer}
Let $\chi_1,\dots,\chi_s$ be characters of $k^\times$, $t_1,\dots,t_s\ge0$, and
$\chi'_l=\chi_l\circ\shlN_{k'/k}$ (equivalently, $\chi'_l$ is the character of $k'^\times$ whose name is the name of $\chi_l$,
\cref{p8:lb:lem:elem}(d)). \textup{(a)} If $F_0\in\lbH(k)$, $F'_0\in\lbH(k')$ and $\shlL_\N(F_0,F'_0)$, then
$\shlL_\N\bigl(F_0\lbst(D_{\chi_1})_{[t_1]}\lbst\dots\lbst(D_{\chi_s})_{[t_s]},\,F'_0\lbst(D_{\chi'_1})_{[t_1]}\lbst\dots\lbst(D_{\chi'_s})_{[t_s]}\bigr)$.
\textup{(b)} Let $c$ be a label of degree $d$ over $k$ and $n=d+\sum_lt_l$. Put
$F=\Xi^R_c\lbst(D_{\chi_1})_{[t_1]}\lbst\dots\lbst(D_{\chi_s})_{[t_s]}$ and $F'=\Xi'^R_c\lbst(D_{\chi'_1})_{[t_1]}\lbst\dots\lbst(D_{\chi'_s})_{[t_s]}$. Then $\shlL_\N(F,F')$. In
particular there is a character $S$ of $\GL_n(k')\rtimes\Gamma$ with
\[
S(g,1)=\Xi'(g)\ (g\in\GL_n(k')),\qquad S(g,\sigma)=\Xi(\gamma)\ \text{whenever }\sigma\ne1,\ \gamma\in\GL_n(k),\ \shlN_\sigma(g)=\gamma,
\]
where $\Xi=\Xi_c\circ(\chi_1\circ\det)\circ\dots\circ(\chi_s\circ\det)$ and $\Xi'=\Xi'_c\circ(\chi'_1\circ\det)\circ\dots\circ(\chi'_s\circ\det)$ are formed with Part~III's characters
over $k$ and over $k'$; and $\Xi$ is a character of $\GL_n(k)$.
\end{corollary}

\subsection{Norms, root choices and the coset inner product}\label{p8:shl:sec:coset}
This is the input needed for the irreducible case.
\cref{p8:sl:sec} proves these statements in the formal proof's generality, with the same normalisations: \cref{p8:shl:lem:norm} is the case $k_0=k$, $d=p$ of \cref{p8:sl:lem:norm},
\cref{p8:shl:lem:root} is \cref{p8:sl:cor:rootGL} with $k_0=k$, \cref{p8:shl:prop:coset} is contained in \cref{p8:sl:lem:bij,p8:sl:lem:cosetinner}
(there, with $E=\shlE_m$ and $K=G'_m$, the factor $[E:K]/\#E$ is $1/\#G'_m$), and \cref{p8:shl:lem:basic} is \cref{p8:sl:lem:first}(g),(h) with \cref{p8:sl:lem:agree}; the short proofs are kept here.

\begin{lemma}[\NumberTag{ABS}\enspace Norms of units]\label{p8:shl:lem:norm}
Let $A$ be a finite commutative $k$-algebra which is local with nilpotent maximal ideal $\mathfrak m$, or a finite product of such, and $A'=k'\otimes_kA$ with $\Gamma$ acting on the
first factor. For $z\in A'$ put $\shlN(z)=\prod_{\tau\in\Gamma}\tau(z)$. Then $\shlN$ maps $A'^\times$ onto $A^\times=(1\otimes A)^\times$.
\end{lemma}
\begin{proof}
Let $1=e_1,e_2,\dots,e_p$ be a $k$-basis of $k'$, so $A'=\bigoplus_ie_i\otimes A$. An element $\sum_l c_l\otimes a_l$ ($a_l$ a $k$-basis of $A$, $c_l\in k'$) is fixed by $\Gamma$ iff all
$c_l\in k$, i.e.\ iff it lies in $1\otimes A$; $\shlN(z)$ is $\Gamma$-fixed ($A'$ is commutative), so $\shlN(A'^\times)\subseteq A^\times$. The statement is compatible with
finite products ($k'\otimes\prod A_i=\prod k'\otimes A_i$, coordinatewise), so let $A$ be local, $\kappa=A/\mathfrak m$ (a finite field containing $k$, of degree $e$ over $k$; fix a $k$-embedding $\kappa\subseteq\lbFb$, so that $k'\subseteq\kappa$ when $p\mid e$).

\emph{Residue level.} $A'/\mathfrak mA'=k'\otimes_k\kappa$. Write $k'=k(\omega)$ with minimal polynomial $\Pi$; $k'\otimes\kappa\cong\kappa[X]/(\Pi)$. The roots of $\Pi$ are
$\omega^{q^i}$, $0\le i<p$, and $\mathrm{Gal}(\lbFb/\kappa)$ is generated by $\shlFr^e$, which permutes them as the rotation $i\mapsto i+e$ of $\Z/p$; all its orbits have
$p/\gcd(p,e)\in\{1,p\}$ elements. If $p\mid e$, $k'\subseteq\kappa$ and $c\otimes a\mapsto(\tau(c)a)_{\tau\in\Gamma}$ is an isomorphism $k'\otimes\kappa\to\kappa^\Gamma$ (a $\kappa$-algebra map
between spaces of dimension $p$, onto by the Chinese remainder theorem for $\kappa[X]/(\Pi)=\prod_\tau\kappa[X]/(X-\tau(\omega))$); $\sigma\otimes1$ becomes the permutation
$(z_\tau)\mapsto(z_{\tau\sigma})$, so $\shlN(z)$ has every coordinate $\prod_\tau z_\tau$ and $\shlN$ is onto $\kappa^\times$ (take $z=(a,1,\dots,1)$). If $p\nmid e$, $\Pi$ is irreducible over
$\kappa$, $\kappa'=k'\otimes\kappa$ is a field of degree $p$ over $\kappa$, $\varphi\otimes1$ is a $\kappa$-automorphism of order $p$, so $\Gamma$ acts as $\mathrm{Gal}(\kappa'/\kappa)$
and $\shlN(u)=u^{M}$, $M=(Q^p-1)/(Q-1)$, $Q=\#\kappa$. On the cyclic group $\kappa'^\times$ of order $Q^p-1$ the image of $u\mapsto u^M$ has order $Q-1$ and lies in $\kappa^\times$,
so equals $\kappa^\times$.

\emph{Lifting.} An element of $A'$ is a unit iff its image in $k'\otimes\kappa$ is ($\mathfrak mA'$ is nilpotent). Let $a\in A^\times$; choose $z_0\in A'^\times$ whose image has norm
$\bar a$; then $b=a\shlN(z_0)^{-1}\in1+\mathfrak m$. It suffices to show $1+\mathfrak m^j\subseteq\shlN(A'^\times)(1+\mathfrak m^{j+1})$ for $j\ge1$, since $\mathfrak m^J=0$ for
some $J$. The trace $\shlTr=\sum_\tau\tau=\shlTr_{k'/k}\otimes\mathrm{id}$ maps $k'\otimes\mathfrak m^j$ onto $\mathfrak m^j$, as $\shlTr_{k'/k}\colon k'\to k$ is $k$-linear and non-zero
($\sum_{i<p}c^{q^i}$ is a polynomial of degree $q^{p-1}<\#k'$). For $b\in1+\mathfrak m^j$ choose $c\in k'\otimes\mathfrak m^j$ with $\shlTr(c)=b-1$. Expanding,
$\shlN(1+c)=\prod_\tau(1+\tau c)=1+\shlTr(c)+\epsilon$ with $\epsilon\in k'\otimes\mathfrak m^{2j}$; as $\shlN(1+c)$ and $1+\shlTr(c)$ lie in $1\otimes A$, $\epsilon\in(k'\otimes\mathfrak m^{2j})\cap(1\otimes A)=1\otimes\mathfrak m^{2j}$
(use the basis $e_i$). So $b=\shlN(1+c)-\epsilon$ and $b\,\shlN(1+c)^{-1}=1-\epsilon\shlN(1+c)^{-1}\in1+\mathfrak m^{2j}\subseteq1+\mathfrak m^{j+1}$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace Root choice]\label{p8:shl:lem:root}
Let $m\ge0$ and $\sigma\in\Gamma\smallsetminus\{1\}$. There is a map $r\colon G_m\to\shlE_m$, $r(\gamma)=(z(\gamma),\sigma)$, such that \textup{(a)} $z(\gamma)$ is a polynomial in $\gamma$ with
coefficients in $k'$ (in particular invertible); \textup{(b)} $r(\gamma)^p=(\gamma,1)$; \textup{(c)} $r(v\gamma v^{-1})=(v,1)r(\gamma)(v,1)^{-1}$ for $v\in G_m$; \textup{(d)} if $x\in G'_m$,
$\gamma,\delta\in G_m$ and $(x,1)r(\delta)(x,1)^{-1}=r(\gamma)$, then $x\in G_m$.
\end{lemma}
\begin{proof}
Let $N=\#G_m$, $C$ a cyclic group of order $N$ with generator $c$, $A=k[C]\cong k[X]/(X^N-1)$ and $A'=k'[C]=k'\otimes_kA$. Factor $X^N-1=\prod_if_i^{e_i}$ over $k$; by the
Chinese remainder theorem $A\cong\prod_ik[X]/(f_i^{e_i})$, each factor local with nilpotent maximal ideal $(f_i)$. By \cref{p8:shl:lem:norm} there is $z\in A'^\times$ with
$\shlN(z)=c$; as $\sigma$ generates $\Gamma$ (\cref{p8:shl:lem:coset}(a)) and $A'$ is commutative, $z\,\sigma(z)\cdots\sigma^{p-1}(z)=\shlN(z)=c$. For $\gamma\in G_m$, $\gamma^N=1$, so
$\mathrm{ev}_\gamma\colon A'\to M_m(k')$, $\sum_ia_ic^i\mapsto\sum_ia_i\gamma^i$, is a $k'$-algebra homomorphism; as $\gamma$ has entries in $k$, $\mathrm{ev}_\gamma(\sigma(w))=\sigma(\mathrm{ev}_\gamma(w))$
(entrywise). Put $z(\gamma)=\mathrm{ev}_\gamma(z)$, invertible, and $r(\gamma)=(z(\gamma),\sigma)$. (a) is clear. (b) By \cref{p8:shl:lem:coset}(b),
$r(\gamma)^p=(\mathrm{ev}_\gamma(z\,\sigma(z)\cdots\sigma^{p-1}(z)),1)=(\mathrm{ev}_\gamma(c),1)=(\gamma,1)$. (c) $z(v\gamma v^{-1})=v\,z(\gamma)v^{-1}$ ($z(\gamma)$ is a polynomial in $\gamma$),
and $(v,1)(z(\gamma),\sigma)(v^{-1},1)=(vz(\gamma)\sigma(v)^{-1},\sigma)=(vz(\gamma)v^{-1},\sigma)$ since $\sigma(v)=v$. (d) Taking $p$-th powers, $x\delta x^{-1}=\gamma$, hence
$z(\gamma)=xz(\delta)x^{-1}$ (polynomial in $\delta$ with coefficients in $k'$, which commute with $x$). By \cref{p8:shl:lem:coset}(c) the hypothesis says $xz(\delta)\sigma(x)^{-1}=z(\gamma)$.
So $\sigma(x)=x$, and $x$ has entries in the fixed field $k$ of $\sigma$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace The coset of $\sigma$]\label{p8:shl:prop:coset}
Let $\sigma\ne1$, and let $\Phi_1,\Phi_2\colon\shlE_m\to\C$ be invariant under conjugation by $G'_m$ and descend over $k$ to $F_1,F_2\in\lbH(k)$. Then
\textup{(a)} every element $(g,\sigma)$ is $G'_m$-conjugate to some $r(\gamma)$, \cref{p8:shl:lem:root}; \textup{(b)}
$\frac1{\#G'_m}\sum_{g\in G'_m}\overline{\Phi_1(g,\sigma)}\,\Phi_2(g,\sigma)=\shlpair{F_1}{F_2}_m$.
\end{proposition}
\begin{proof}
Fix representatives $\hat x$ of the cosets $xG_m$ in $G'_m$. The map $\beta\colon(G'_m/G_m)\times G_m\to G'_m\sigma=\{(g,\sigma)\}$, $(xG_m,\gamma)\mapsto(\hat x,1)r(\gamma)(\hat x,1)^{-1}$, lands in
the coset of $\sigma$ (\cref{p8:shl:lem:coset}(c)). It is injective: if $\beta(xG_m,\gamma)=\beta(yG_m,\delta)$, then $(\hat y^{-1}\hat x,1)$ conjugates $r(\gamma)$ to $r(\delta)$, so
$\hat y^{-1}\hat x\in G_m$ by \cref{p8:shl:lem:root}(d), $xG_m=yG_m$, $\hat x=\hat y$, $r(\gamma)=r(\delta)$ and $\gamma=\delta$ by \cref{p8:shl:lem:root}(b). Both sides have
$\#G'_m$ elements, so $\beta$ is bijective; this is (a). For (b), by conjugation invariance and descent ($r(\gamma)^p=(\gamma,1)$),
$\sum_{s\in G'_m\sigma}\overline{\Phi_1(s)}\Phi_2(s)=\sum_{xG_m,\gamma}\overline{\Phi_1(r(\gamma))}\Phi_2(r(\gamma))=[G'_m:G_m]\sum_{\gamma\in G_m}\overline{F_1(\gamma)}F_2(\gamma)$; divide by
$\#G'_m=[G'_m:G_m]\,\#G_m$.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\,\CombinatoricsTag{COMB}]\label{p8:shl:cor:cardmul}
If $\Phi_1,\Phi_2$ are class functions on $\shlE_m$ descending over $k$ to $F_1,F_2$, then
$p\,\shlpair{\Phi_1}{\Phi_2}_{\shlE_m}=\shlpair{\Phi_1|_{G'_m}}{\Phi_2|_{G'_m}}_{G'_m}+(p-1)\shlpair{F_1}{F_2}_m$.
\end{corollary}
\begin{proof}
$\#\shlE_m=p\,\#G'_m$; split the sum over $\shlE_m$ into the $p$ cosets $G'_m\tau$. The coset $\tau=1$ gives $\#G'_m\shlpair{\Phi_1|}{\Phi_2|}_{G'_m}$, each of the $p-1$ others
$\#G'_m\shlpair{F_1}{F_2}_m$ by \cref{p8:shl:prop:coset}(b).
\end{proof}

\subsection{Green's characters over $k$ and $k'$ in the lift algebra}\label{p8:shl:sec:green}

\begin{lemma}[\NumberTag{ABS}\enspace $\mu$ is real]\label{p8:shl:lem:real}
For every finite field $\lbF$, $\mu$ takes real values.
\end{lemma}
\begin{proof}
Let $\bar\mu$ be the complex conjugate function. As $\lbone$ and $\delta$ are real, $(\bar\mu\lbst\lbone)(V,g)=\overline{\sum_W\mu(W,g_W)}=\overline{\delta(V,g)}=\delta(V,g)$; by the uniqueness
in \cref{p8:lb:lem:hall}(b), $\bar\mu=\mu$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace The dictionary for any exponent]\label{p8:shl:lem:dictexp}
Let $\lbF$ have $q$ elements, $P\ne X$ monic irreducible of degree $d$ over $\lbF$, and $e\in\Z$ with $e\equiv j_d(y)\pmod{q^d-1}$ for some root $y$ of $P$. Then
$(-1)^dC_{\theta^e}(g)=\tau_P(g)$ for $g\in\GL_d(\lbF)$, Part~III's $\tau_P$ (here $\theta^e(0)=0$). In particular, for every root $y$ of $P$,
$\tau^R_P\doteq(-1)^d(C_{\theta_{q^d,y}})_{[d]}$, and $\Xi^R_P=\tau^R_P\doteq(-1)^d(C_{\theta_{q^d,y}})_{[d]}$.
\end{lemma}
\begin{proof}
This is the proof of \cref{p8:lb:thm:dict}(a) with $e$ in place of $e_{q^d}(x_P)$; that proof uses of the exponent only that it is an integer which is a root of Green's simplex $g_P$.
By \cref{p8:lb:lem:restr}(b), \cref{p8:lb:lem:cusp} and \cref{p8:lb:lem:rec} (for $m=e$), $\shlr(C_{\theta^e})=-\shlr(\mu)\circ\shlr(\beta_{\theta^e})=-\lbone_\lbA^{-1}\circ J(e)\circ\lbone_\lbA=-J(e)$, so
$(-1)^dC_{\theta^e}=(-1)^{d-1}J_d(e)$ on $\GL_d(\lbF)$. As in that proof, $J_d(e)=I^e_d[\{1\}]$, and $e$ is a root of $g_P=\{q^ij_d(y)\}$, so
$(-1)^{d-1}I^e_d[\{1\}]=(g_P^{\{1\}})=\tau_P$ (Part~III, \xlab{p3:def:e0}(a), \xlab{p3:gf:green:dict}). For the second sentence: $e_{q^d}(y)\equiv j_d(y)$, $\theta_{q^d,y}=\theta^{e_{q^d}(y)}$
(\cref{p8:lb:def:R}(c)), both sides vanish off rank $d$, and on $\GL_d(\lbF)$ both are $\tau_P$ by the first sentence and \cref{p8:lb:thm:dict}(a); $\Xi^R_P=\tau^R_P$ by
\cref{p8:lb:def:R}(e).
\end{proof}

\begin{lemma}[\NumberTag{GAL}\enspace Galois twist of the lift algebra]\label{p8:shl:lem:twist}
Let $\sigma=\varphi^i\in\Gamma$. For a pair $(V,g)$ over $k'$ let $V^\sigma$ be the set $V$ with scalar multiplication $c\ast v=\sigma^{-1}(c)v$, and for $F\in\lbH(k')$ put
$F^\sigma(V,g)=F(V^\sigma,g)$. Then
\textup{(a)} $F^\sigma(g)=F(\sigma(g))$ for $g\in\GL_m(k')$, $\sigma(g)$ entrywise;
\textup{(b)} $F\mapsto F^\sigma$ is a ring automorphism of $(\lbH(k'),\lbst)$ commuting with pointwise products and with $F\mapsto F_{[m]}$, and $\lbone^\sigma=\lbone$, $\delta^\sigma=\delta$,
$\mu^\sigma=\mu$;
\textup{(c)} $\beta_\eta^\sigma=\beta_{\eta\circ\shlFr^i}$ and $C_\eta^\sigma=C_{\eta\circ\shlFr^i}$ for every $\eta\colon\lbFb\to\C$.
\end{lemma}
\begin{proof}
$g$ is $k'$-linear on $V^\sigma$, subspaces of $V^\sigma$ are the subspaces of $V$, and isomorphisms of pairs are isomorphisms of the twisted pairs, so $F^\sigma$ is well defined
and $\dim V^\sigma=\dim V$.
(a) The map $\Sigma\colon(k'^m)^\sigma\to k'^m$, $v\mapsto\sigma(v)$ (entrywise), is bijective, $\Sigma(c\ast v)=\sigma(\sigma^{-1}(c)v)=c\Sigma(v)$, and $\Sigma(gv)=\sigma(g)\Sigma(v)$; so
$((k'^m)^\sigma,g)\cong(k'^m,\sigma(g))$.
(b) The $g$-stable subspaces $W$ of $V^\sigma$ are those of $V$, with $(W,g_W)$ for $V^\sigma$ equal to $(W,g_W)^\sigma$ and $(V^\sigma/W,g^W)=(V/W,g^W)^\sigma$; so
$(F\lbst G)^\sigma=F^\sigma\lbst G^\sigma$ from the definition of $\lbst$. The rest is clear for $\lbone$, $\delta$, pointwise products and rank parts; then
$\mu^\sigma\lbst\lbone=(\mu\lbst\lbone)^\sigma=\delta$, and $\mu^\sigma=\mu$ by \cref{p8:lb:lem:hall}(b); inverse $F\mapsto F^{\sigma^{-1}}$.
(c) If $(v_j)$ is a basis of $V$ and $gv_j=\sum_la_{lj}v_l$, then $gv_j=\sum_l\sigma(a_{lj})\ast v_l$, so the characteristic polynomial of $g$ on $V^\sigma$ is that on $V$ with $\sigma$
applied to the coefficients. As $\shlFr^i$ is a ring automorphism of $\lbFb$ extending $\sigma$, its roots with multiplicity are the $\shlFr^i(\alpha)$, $\alpha$ the roots on $V$; so
$\beta_\eta^\sigma=\beta_{\eta\circ\shlFr^i}$. Then $C_\eta^\sigma=(\beta_\eta^\sigma\cdot\mu^\sigma)\lbst\lbone^\sigma=C_{\eta\circ\shlFr^i}$ by (b).
\end{proof}

\begin{proposition}[\NumberTag{GAL}\enspace Galois equivariance]\label{p8:shl:prop:galois}
Let $c$ be a label over $k'$ and $\sigma=\varphi^i\in\Gamma$; let $\sigma(c)$ be $c$ with $\sigma$ applied to the coefficients. Then $\Xi^R_c(\sigma(g))=\Xi^R_{\sigma(c)}(g)$ for all
$g\in\GL_m(k')$, $m\ge0$ (both formed over $k'$). In particular, if $c$ has coefficients in $k$, $\Xi'^R_c$ is $\Gamma$-invariant on every $\GL_m(k')$.
\end{proposition}
\begin{proof}
$\sigma(c)$ is a label ($\sigma$ is a ring automorphism of $k'[X]$), its monic irreducible factors are the $\sigma(S)$, $S\mid c$, and if $y$ is a root of $S$ then $\shlFr^i(y)=y^{q^i}$ is a
root of $\sigma(S)$. Let $S\mid c$ have degree $f$ and root $y$, $Q=\#k'^f$, $e=e_Q(y)$. By \cref{p8:shl:lem:dictexp} (over $k'$), $\tau^R_S\doteq(-1)^f(C_{\theta^e})_{[f]}$; by
\cref{p8:shl:lem:twist}, $(\tau^R_S)^\sigma\doteq(-1)^f(C_{\theta^e\circ\shlFr^i})_{[f]}=(-1)^f(C_{\theta^{q^ie}})_{[f]}$, as $\theta(\alpha^{q^i})=\theta(\alpha)^{q^i}$ (and $\theta(0)=0$). Here
$q^ie\equiv q^ij_f(y)\equiv j_f(y^{q^i})\pmod{Q-1}$, since $\theta(y^{q^i})=\theta(y)^{q^i}$; by \cref{p8:shl:lem:dictexp} for $\sigma(S)$ and its root $y^{q^i}$,
$(\tau^R_S)^\sigma\doteq\tau^R_{\sigma(S)}$. The map $F\mapsto F^\sigma$ commutes with $\shlr$ in the sense that $\shlr(F^\sigma)_m(g)=\shlr(F)_m(\sigma(g))$ (\cref{p8:shl:lem:twist}(a)) and is
multiplicative, and $\shlr$ is multiplicative into the commutative $\lbA$; so $\shlr((\Xi^R_c)^\sigma)=\circ_{S\mid c}\shlr(\tau^R_{\sigma(S)})=\shlr(\Xi^R_{\sigma(c)})$. Evaluate at $g$ with
\cref{p8:shl:lem:twist}(a). If $c\in k[X]$ then $\sigma(c)=c$.
\end{proof}
\Cref{p8:shl:lem:twist} and \cref{p8:shl:prop:galois} hold verbatim for any finite extension
$k'/k$ inside $\lbFb$ and any $\sigma\in\mathrm{Gal}(k'/k)$ (a power $\varphi^i$ of the $q$-Frobenius).

\begin{lemma}[\NumberTag{ABS}\enspace Pairing with products by $\lbone$]\label{p8:shl:lem:one}
Let $\lbF$ be a finite field, $c$ a label of degree $n$ over $\lbF$ with $c(1)\ne0$, and $H\in\lbH(\lbF)$. Then $\shlpair{\Xi^R_c}{H\lbst\lbone}_n=\shlpair{\Xi^R_c}{H}_n$.
\end{lemma}
\begin{proof}
For $n=0$ both sides are $H$ at the class of dimension $0$. Let $n\ge1$. Write $1_t$ for the trivial character of $\GL_t(\lbF)$ and $g_0=g_{X-1}=\{0\}$, the $1$-simplex of $X-1$
(\xlab{p3:gf:green:dict}; $j(1)=0$). \emph{Step 1: the symbol of $1_t$ ($t\ge1$) is supported on $g_0$, with $|\kappa(g_0)|=t$.} $1_1=\tau_{X-1}$ (\xlab{p3:def:e0}(a)), with symbol
$\{1\}$ at $g_0$ (\xlab{p3:gf:green:dict}). By Part~III's product lemma \xlab{p3:gf:green:prod}, bilinearity and linear independence of irreducible characters, every irreducible
constituent of $1_1^{\circ t}=1_1\circ\dots\circ1_1$ has a symbol $\kappa$ with $|\kappa(g_0)|=t$ and $\kappa(g)=0$ for $g\ne g_0$ (induction on $t$). $1_1^{\circ t}$ is the character
induced from the upper triangular group $B_t$ by the trivial character (Green's definition of $\circ$, recalled in Part~III before \xlab{p3:gf:green:dict}), so by Frobenius
reciprocity \cite[\S7.2, Thm.~13, p.~56]{Serre1977} $1_t$ occurs in it once, and Step~1 follows.
\emph{Step 2.} By \cref{p8:lb:lem:restr}(b), $\shlr(H\lbst\lbone)_n=\sum_{a=0}^n\shlr(H)_a\circ1_{n-a}$, and the term $a=n$ is $\shlr(H)_n$. Let $a<n$, $t=n-a\ge1$. If $a\ge1$, expanding
$\shlr(H)_a$ in irreducible characters \cite[\S2.5, Thm.~6, p.~19]{Serre1977} and using \xlab{p3:gf:green:prod} with Step~1, $\shlr(H)_a\circ1_t$ is a linear combination of irreducible
characters with symbols $\kappa$, $|\kappa(g_0)|\ge t\ge1$; if $a=0$ it is a multiple of $1_n$. By \xlab{p3:gf:green:dict}, $\Xi_c$ is irreducible with symbol $\nu_c$, $\nu_c(g_0)=0$ as
$X-1\nmid c$ and $P\mapsto g_P$ is injective. Distinct symbols give distinct, hence orthogonal, irreducible characters (\xlab{p3:gf:green:main}(a) and its source (Gr2);
\cite[\S2.3, Thm.~3, p.~15]{Serre1977}). So $\shlpair{\Xi_c}{\shlr(H)_a\circ1_t}=0$ for $a<n$, and $\shlr(\Xi^R_c)_n=\Xi_c$ (\cref{p8:lb:thm:dict}(b)).
\end{proof}

\begin{lemma}[\NumberTag{AUT}\enspace $\theta$ under norms]\label{p8:shl:lem:thetanorm}
Let $Q\ge2$, $s\ge1$, $a\ge0$, $x,z\in\lbFb$ with $x^{Q-1}=1$ and $z^{Q^s-1}=1$, $M=(Q^s-1)/(Q-1)$. Then $\theta_{Q^s,x^a}(z)=\theta_{Q,x}(z^M)^a$.
\end{lemma}
\begin{proof}
Let $\zeta_N=e^{2\pi i/N}$. Write $\theta(z)=\zeta_{Q^s-1}^b$. From $\theta(x)=\zeta_{Q-1}^{e_Q(x)}$: $\theta(x^a)=\zeta_{Q-1}^{ae_Q(x)}=\zeta_{Q^s-1}^{Mae_Q(x)}$, so $e_{Q^s}(x^a)\equiv Mae_Q(x)\pmod{Q^s-1}$.
Hence $\theta_{Q^s,x^a}(z)=\theta(z)^{e_{Q^s}(x^a)}=\zeta_{Q^s-1}^{bMae_Q(x)}$, and $\theta_{Q,x}(z^M)^a=\theta(z)^{Mae_Q(x)}=\zeta_{Q^s-1}^{bMae_Q(x)}$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The label pairing as a torus mean]\label{p8:shl:lem:torusmean}
Let $c$ be a label of degree $n$ over $k'$ with monic irreducible factors $S_1,\dots,S_h$, $y_j$ a root of
$S_j$, $L_j=k'(y_j)\subseteq\lbFb$, $\theta_j=\theta_{\#L_j,y_j}$. For every $B\in\lbH(k')$,
\[
(-1)^n\shlpair{\Xi^R_c}{B\cdot\mu}_n=\frac1{\prod_j\#L_j^\times}\sum_{u\in\prod_jL_j^\times}\ \prod_{j=1}^h\overline{\theta_j(u_j)}\;B\Bigl(\bigoplus_{j=1}^h(L_j,m_{u_j})\Bigr).
\]
\end{lemma}
\begin{proof}
Induction on $h$. For $h=0$, $n=0$ and both sides are $B$ at the class of dimension $0$ ($\Xi^R_1=\delta$, $\mu=1$ there). Let $c=S c_1$, $S=S_h$ of degree $f$, $y=y_h$, $L=L_h$,
$\eta=\theta_h$, $n_1=n-f$. Then $\shlr(\Xi^R_c)_n=\tau_S\circ\Xi_{c_1}$ (\cref{p8:lb:thm:dict}(b)). Green's $\tau_S\circ\Xi_{c_1}$ is induced from the group $H$ of matrices
$\begin{psmallmatrix}a&x\\0&b\end{psmallmatrix}$ ($a\in\GL_f$, $b\in\GL_{n_1}$, $x\in M_{f\times n_1}$, over $k'$) by $\tau_S(a)\Xi_{c_1}(b)$; by Frobenius reciprocity \cite[\S7.2, Thm.~13
and Remark~(2), pp.~56--57]{Serre1977} (for our product, $\shlpair{\mathrm{Ind}\,\phi}{F}=\overline{(\mathrm{Ind}\,\phi|F)}=\overline{(\phi|\mathrm{Res}\,F)}=\shlpair\phi{\mathrm{Res}\,F}$) and (Cu-blk)
for $\lbF=k'$ (\cref{p8:sg:thm:blk}),
\[
\shlpair{\Xi^R_c}{B\mu}_n=\underset{a,b,x}{\mathrm{mean}}\ \overline{\tau_S(a)\Xi_{c_1}(b)}\,(B\mu)(T_x)=\underset{b}{\mathrm{mean}}\ \overline{\Xi_{c_1}(b)}\mu(b)\ \underset{a}{\mathrm{mean}}\ \overline{\tau_S(a)}\mu(a)B(a\oplus b)
\]
(for $n_1=0$ this is trivially true). By \cref{p8:shl:lem:dictexp}, $\tau_S=(-1)^fC_\eta$ on $\GL_f(k')$; with $B_b\in\lbH(k')$, $B_b(V,g)=B((V,g)\oplus(k'^{n_1},b))$, (Cu-tor) for
$L/k'$ and the inclusion (\cref{p8:sg:thm:tor} with $K=\lbFb$, \cref{p8:sg:rem:inputs}) gives
\[
\mathrm{mean}_a\overline{\tau_S(a)}\mu(a)B(a\oplus b)=(-1)^f\shlpair{C_\eta}{B_b\mu}_f=(-1)^f\,\mathrm{mean}_{z\in L^\times}\overline{\eta(z)}B((L,m_z)\oplus b).
\]
So $\shlpair{\Xi^R_c}{B\mu}_n=\shlpair{\Xi^R_{c_1}}{B'\mu}_{n_1}$ with $B'(V,g)=(-1)^f\,\mathrm{mean}_{z\in L^\times}\overline{\eta(z)}B((L,m_z)\oplus(V,g))$, and the induction hypothesis for
$c_1$ and $B'$, multiplied by $(-1)^f$, is the claim (the class of a direct sum does not depend on the order of the summands).
\end{proof}

\subsection{The irreducible case}\label{p8:shl:sec:irr}

\begin{lemma}[\AnalysisTag{REP}\enspace Extension of an invariant irreducible character]\label{p8:shl:lem:ext}
Let $G$ be a finite group, $\Gamma$ a finite group acting on $G$ by automorphisms $g\mapsto{}^\tau g$, $E=G\rtimes\Gamma$, $Y$ an irreducible character of $G$ with $Y({}^\tau g)=Y(g)$, and
$\Phi$ a virtual character of $E$ with
\[
\#\Gamma\,\shlpair\Phi\Phi_E=\shlpair{\Phi|_G}{\Phi|_G}_G+\#\Gamma-1,\qquad \shlpair{Y}{\Phi|_G}_G=1+\#\Gamma\,m\ \ (m\in\Z).
\]
Then $\Psi$, equal to $Y(g)$ at $(g,1)$ and to $\Phi$ off $G$, is an irreducible character of $E$.
\end{lemma}
\begin{proof}
$\Psi$ is a class function: $G$ is normal, $(h,\tau)(g,1)(h,\tau)^{-1}=(h\,{}^\tau g\,h^{-1},1)$ and $Y$ is $\Gamma$-invariant; off $G$, $\Phi$ is a class function. Splitting sums over $E$ into $G$
and $E\smallsetminus G$, for every class function $u$ on $E$: $\shlpair u\Psi_E=\shlpair u\Phi_E+\bigl(\shlpair{u|_G}{Y}_G-\shlpair{u|_G}{\Phi|_G}_G\bigr)/\#\Gamma$. With $u=\Psi$ and the first
hypothesis, $\shlpair\Psi\Psi_E=\shlpair\Phi\Phi_E+(1-\shlpair{\Phi|}{\Phi|})/\#\Gamma=1$.
Let $\chi$ be an irreducible character of $E$, afforded by $W$, with $\shlpair{\chi|_G}Y\ne0$. Let $W=\bigoplus_\psi W_\psi$ be the canonical decomposition of $W|_G$ \cite[\S2.6, Thm.~8,
p.~21]{Serre1977}. If $U\subseteq W$ is a $G$-subrepresentation with character $\psi$, then $(1,\tau)U$ is $G$-stable with character $g\mapsto\psi({}^{\tau^{-1}}g)$, since
$(g,1)(1,\tau)=(1,\tau)({}^{\tau^{-1}}g,1)$. As $Y$ is invariant, $W_Y$ is stable under $G$ and all $(1,\tau)$, hence under $E$; it is non-zero, so $W=W_Y$ and $\chi|_G=nY$, $n\in\Z_{>0}$. Then
$\shlpair\chi\Psi_E=M+(n-n\shlpair Y{\Phi|})/\#\Gamma=M-nm\in\Z$, $M=\shlpair\chi\Phi_E\in\Z$.
Write $\Psi=\sum_\chi a_\chi\chi$ over the irreducible characters, $a_\chi=\shlpair\chi\Psi$, $\sum|a_\chi|^2=1$ \cite[\S2.3 Thm.~3, \S2.5 Thm.~6]{Serre1977}. Restricting to $G$,
$1=\shlpair YY_G=\sum_\chi a_\chi\shlpair Y{\chi|_G}$; only $\chi$ with $\shlpair{\chi|}Y\ne0$ contribute, and for them $a_\chi\in\Z$. So some $a_{\chi_0}$ is a non-zero integer, whence
$\Psi=\pm\chi_0$; as $\Psi(1)=Y(1)>0$, $\Psi=\chi_0$.
\end{proof}

From now on $P\in k[X]$ is monic irreducible of degree $r\ge1$, $P\ne X$, with a root $x\in\lbFb$; $L=k(x)$ (the subfield with $q^r$ elements), $g=\gcd(p,r)$, $s=p/g$, $f=r/g$,
$K=k'(x)$. For $j\in\Z$ let $\chi_j\colon k'\otimes_kL\to K$, $c\otimes l\mapsto c\,\shlFr^{-j}(l)$, where $\shlFr^{-j}$ is the inverse of $\shlFr^j$ on $L$; $\chi_j$ is a homomorphism of
$k'$-algebras ($k'\subseteq K\supseteq L$).

\begin{lemma}[\NumberTag{ABS}\enspace $P$ over $k'$, and the torus]\label{p8:shl:lem:tensor}
\textup{(a)} $\#K=q^{rs}$ and $[K:k']=f$. Over $k'$, $P=\prod_{j=0}^{g-1}S_j$ with $S_j$ the minimal polynomial of $x^{q^j}$ over $k'$; the $S_j$ are distinct, of degree $f$, and
$k'(x^{q^j})=K$.
\textup{(b)} For $0\le j<g$, $0\le i<s$: $\chi_0\circ(\varphi^{j+ri}\otimes1)=\shlFr^{j+ri}\circ\chi_j$, and $(j,i)\mapsto j+ri\bmod p$ is a bijection onto $\Z/p$.
\textup{(c)} $\pi\colon k'\otimes_kL\to K^g$, $t\mapsto(\chi_j(t))_{j<g}$, is an isomorphism of $k'$-algebras.
\textup{(d)} For $t\in(k'\otimes_kL)^\times$, with $\shlN(t)=\prod_{\tau\in\Gamma}(\tau\otimes1)(t)$: $\theta_{q^r,x}(\chi_0(\shlN(t)))=\prod_{j<g}\theta_{q^{rs},x^{q^j}}(\chi_j(t))$.
\end{lemma}
\begin{proof}
(a) $K$ is the compositum of the fields with $q^p$ and $q^r$ elements, of order $q^{\mathrm{lcm}(p,r)}=q^{rs}$, so $[K:k']=rs/p=f$. The roots of $P$ are the $r$ distinct $x^{q^b}$,
$b\in\Z/r$. $\mathrm{Gal}(\lbFb/k')$ is generated by $\shlFr^p$, so the $k'$-conjugates of $x^{q^b}$ are the $x^{q^{b'}}$ with $b'\in b+p\Z+r\Z=b+g\Z$; the orbits are indexed by $b\bmod g$, with
representatives $x^{q^j}$, $j<g$, and $r/g=f$ elements each. So $P=\prod_jS_j$ with distinct irreducible $S_j$ of degree $f$, and $k'(x^{q^j})$ has degree $f$ over $k'$, hence is $K$.
(b) Both sides are additive; on $c\otimes l$ the left side is $c^{q^{j+ri}}l$ and the right side $c^{q^{j+ri}}\shlFr^{ri}(l)=c^{q^{j+ri}}l$, as $\shlFr^r=1$ on $L$. If $g=1$, $s=p$ and
$i\mapsto ri\bmod p$ is bijective ($p\nmid r$); if $g=p$, $s=1$ and $j\mapsto j$ is bijective.
(c) $\pi$ is a $k'$-algebra map between $k'$-spaces of dimension $[L:k]=r=gf$. Let $\pi(t)=0$. For $c\in k'$, $\pi(t(c\otimes1))=\pi(t)c=0$, so by (b) $\chi_0((\tau\otimes1)(t(c\otimes1)))=0$
for all $\tau\in\Gamma$. Write $t=\sum_ue_u\otimes l_u$, $(e_u)$ a $k$-basis of $k'$. Summing over $\tau$: $\sum_u\shlTr_{k'/k}(e_uc)\,l_u=0$ for all $c\in k'$. The trace form
$(a,b)\mapsto\shlTr_{k'/k}(ab)$ is non-degenerate ($\shlTr_{k'/k}\ne0$, proof of \cref{p8:shl:lem:norm}), so there are $c_v$ with $\shlTr(e_uc_v)=\delta_{uv}$, whence $l_v=0$ and $t=0$.
(d) By (b), $\chi_0(\shlN(t))=\prod_\tau\chi_0((\tau\otimes1)t)=\prod_{j<g}\prod_{i<s}\shlFr^{j+ri}(u_j)=\prod_j\bigl(u_j^{M}\bigr)^{q^j}$, $u_j=\chi_j(t)\in K^\times$, $M=\sum_{i<s}q^{ri}=(q^{rs}-1)/(q^r-1)$.
$\theta_{q^r,x}$ is a power of $\theta$, hence multiplicative on $\lbFb^\times$; apply \cref{p8:shl:lem:thetanorm} with $Q=q^r$ ($x^{Q-1}=1$), $z=u_j$, $a=q^j$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace The torus character]\label{p8:shl:prop:J}
Let $\eta=\theta_{q^r,x}$. There is a character $J$ of $\shlE_r$ which descends over $k$ to $C_\eta\cdot\mu$ and over $k'$ to
$(-1)^r\,\Xi'^R_P\cdot\mu$.
\end{proposition}
\begin{proof}
Apply (T-ind)
(\cref{p8:st4:cor:inputs}) with $L$, $m=r$, $\varphi_0=\chi_0$, $\eta$; it gives $J$ descending over $k$ to $C_\eta\mu$. Let $X=(-1)^r\Xi'^R_P\cdot\mu$ and $Y\in\lbH(k')$. By \cref{p8:shl:lem:real},
$\shlpair XY_r=(-1)^r\shlpair{\Xi'^R_P}{Y\mu}_r$. $P$ is a label over $k'$ with factors $S_j$ and roots $x^{q^j}$, $k'(x^{q^j})=K$ (\cref{p8:shl:lem:tensor}(a)), so by
\cref{p8:shl:lem:torusmean}
\[
\shlpair XY_r=\underset{u\in(K^\times)^g}{\mathrm{mean}}\ \prod_{j<g}\overline{\theta_{q^{rs},x^{q^j}}(u_j)}\;Y\Bigl(\bigoplus_j(K,m_{u_j})\Bigr)
=\underset{t\in(k'\otimes L)^\times}{\mathrm{mean}}\ \overline{\eta(\chi_0(\shlN(t)))}\;Y(k'\otimes_kL,m_t),
\]
substituting $u=\pi(t)$: $\pi$ restricts to a bijection of unit groups, it is a $k'$-linear isomorphism carrying $m_t$ to $\bigoplus_jm_{\chi_j(t)}$, and
\cref{p8:shl:lem:tensor}(d) gives the weights. By (T-ind), $J$ descends over $k'$ to $X$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Irreducible lift of $\Xi_P$]\label{p8:shl:prop:irr}
Let $P(1)\ne0$. There is an irreducible character $\Psi$ of $\shlE_r$ descending over $k$ to $\Xi^R_P$ and over $k'$ to $\Xi'^R_P$. Hence
$\shlL_\N(\Xi^R_P,\Xi'^R_P)$.
\end{proposition}
\begin{proof}
Let $\eta=\theta_{q^r,x}$, $Y=\Xi^R_P$, $Y'=\Xi'^R_P$. By \cref{p8:shl:lem:dictexp}, $C_\eta\doteq(-1)^rY$ in rank $r$, and $Y$, $Y'$ vanish on $\GL_m$, $m\ne r$ (\cref{p8:lb:thm:dict}(b));
$Y$ and $Y'$ are irreducible characters of $G_r$, $G'_r$ (\cref{p8:lb:thm:dict}(b), \xlab{p3:gf:green:main}(a); $P$ is a label over $k'$), so $\shlpair YY_r=\shlpair{Y'}{Y'}_r=1$.

\emph{The virtual lifts.} By (Br)
(\cref{p8:st4:cor:inputs}) there is $B\in\lbH(k')$ with $\shlL_\Z(\beta_\eta,B)$; let $\beta$ be a virtual character of $\shlE_r$ descending over $k$ to $\beta_\eta$ and over $k'$ to $B$. By (L-rp)
(\cref{p8:sl:cor:inputs}),
$\shlL_\Z\bigl((-1)^r((\beta_\eta\mu)\lbst\lbone)_{[r]},C\bigr)$ with $C=(-1)^r((B\mu)\lbst\lbone)_{[r]}$; since $(-1)^r((\beta_\eta\mu)\lbst\lbone)_{[r]}=(-1)^r(C_\eta)_{[r]}\doteq Y$, there is a
virtual character $\Phi$ of $\shlE_r$ descending over $k$ to $Y$ and over $k'$ to $C$. Let $J$ be as in \cref{p8:shl:prop:J} and $N=\shlpair J\beta_{\shlE_r}\in\Z$.

\emph{Two pairings.} Over $k$: by \cref{p8:shl:lem:real}, \cref{p8:shl:lem:one} ($P(1)\ne0$) and the definition of $C_\eta$,
$\shlpair{C_\eta\mu}{\beta_\eta}_r=\shlpair{C_\eta}{\beta_\eta\mu}_r=(-1)^r\shlpair{Y}{\beta_\eta\mu}_r=(-1)^r\shlpair Y{(\beta_\eta\mu)\lbst\lbone}_r=(-1)^r\shlpair Y{C_\eta}_r=\shlpair YY_r=1$.
Over $k'$: likewise $\shlpair{(-1)^rY'\mu}{B}_r=(-1)^r\shlpair{Y'}{B\mu}_r=(-1)^r\shlpair{Y'}{(B\mu)\lbst\lbone}_r=\shlpair{Y'}{C}_r$.

\emph{Inner products in $\shlE_r$.} \Cref{p8:shl:cor:cardmul} for $J$ and $\beta$: $pN=\shlpair{J|}{\beta|}_{G'_r}+(p-1)\shlpair{C_\eta\mu}{\beta_\eta}_r=\shlpair{Y'}C_r+p-1$. As $\Phi|_{G'_r}=C$,
$\shlpair{Y'}{\Phi|_{G'_r}}=1+p(N-1)$. \Cref{p8:shl:cor:cardmul} for $\Phi$ and $\Phi$: $p\shlpair\Phi\Phi=\shlpair{\Phi|}{\Phi|}+(p-1)\shlpair YY_r=\shlpair{\Phi|}{\Phi|}+p-1$.

\emph{Extension.} $Y'$ is $\Gamma$-invariant (\cref{p8:shl:prop:galois}; $\Gamma$ acts on $G'_r$ by conjugation in $\shlE_r$, \cref{p8:shl:lem:coset}(c)). By \cref{p8:shl:lem:ext} with $G=G'_r$,
$m=N-1$, the function $\Psi$ equal to $Y'$ on $G'_r$ and to $\Phi$ off $G'_r$ is an irreducible character. It descends over $k'$ to $Y'$, and over $k$ to $Y$ because $\Phi$ does and the
cosets of $\sigma\ne1$ lie off $G'_r$. \Cref{p8:shl:lem:basic}(a) with $Y_{[r]}\doteq Y$, $Y'_{[r]}\doteq Y'$ gives the lift.
\end{proof}

\subsection{Assembly}\label{p8:shl:sec:assembly}

\begin{lemma}[\NumberTag{LIN}\enspace Determinant characters]\label{p8:shl:lem:det}
Let $\chi$ be a character of $k^\times$ and $\chi'=\chi\circ\shlN_{k'/k}$. For every $m\ge0$ there is a linear character of $\shlE_m$ descending over $k$ to $D_\chi$ and over $k'$ to
$D_{\chi'}$. In particular $\shlL_\N(D_\chi,D_{\chi'})$, and $\shlL_\N((D_\chi)_{[t]},(D_{\chi'})_{[t]})$ for every $t$.
\end{lemma}
\begin{proof}
Let $\tilde\chi$ be a character of $k'^\times$ extending $\chi$ (e.g.\ $\theta_{q,x(\chi)}$, \cref{p8:lb:def:R}(f)), $\nu(g)=\tilde\chi(\det g)$ on $G'_m$, and $\vartheta(g,\sigma)=\prod_{\tau\in\Gamma}\nu(\tau(g))$.
$\vartheta$ is a homomorphism to $\C^\times$: $\vartheta((g,\sigma)(h,\rho))=\prod_\tau\nu(\tau(g))\nu(\tau\sigma(h))=\vartheta(g,\sigma)\vartheta(h,\rho)$. On $G'_m$:
$\vartheta(g,1)=\tilde\chi(\prod_\tau\tau(\det g))=\chi(\shlN_{k'/k}(\det g))=\chi'(\det g)=D_{\chi'}(g)$. For $\sigma\ne1$ with $\shlN_\sigma(g)=\gamma\in G_m$: $\sigma$ generates $\Gamma$, so
$\vartheta(g,\sigma)=\prod_{i<p}\nu(\sigma^i(g))=\nu(\shlN_\sigma(g))=\tilde\chi(\det\gamma)=\chi(\det\gamma)=D_\chi(\gamma)$. ($m=0$: $\vartheta=1$, $D=1$.) The last claim is
\cref{p8:shl:lem:basic}(a).
\end{proof}
\begin{lemma}[\NumberTag{LIN}\enspace Determinant characters in any degree]\label{p8:shl:lem:detgen}
Let $k''\supseteq k$ be any finite extension inside $\lbFb$ \textup{(}not necessarily of prime degree\textup{)}, $\Gamma''=\mathrm{Gal}(k''/k)$, and let descent and $\mathrm{Lift}_\N$ for
$\GL_m(k'')\rtimes\Gamma''$ be those of \cref{p8:sl:def:lift} \textup{(}any degree\textup{)}. Let $\chi$ be a character of $k^\times$ and $\chi''$ a character of $k''^\times$ whose name
\textup{(}formed with $\theta$ over $k''$\textup{)} is the name of $\chi$ \textup{(}formed with $\theta$ over $k$; $k^\times\subseteq k''^\times$\textup{)}. Then $\chi''=\chi\circ\shlN_{k''/k}$, and for every
$m\ge0$ there is a linear character of $\GL_m(k'')\rtimes\Gamma''$ which descends over $k$ to $D_\chi$ and over $k''$ to $D_{\chi''}$. In particular $\mathrm{Lift}_\N(D_\chi,D_{\chi''})$ in the
sense of \cref{p8:sl:sec}.
For $k''=k'$ this gives the lift assertion of \cref{p8:shl:lem:det}; its rank-part consequence follows from \cref{p8:sl:lem:agree}.
\end{lemma}
\begin{proof}
By \cref{p8:lb:lem:elem}(d), the character of $k''^\times$ whose name is the name $x$ of $\chi$ is $\chi\circ\shlN_{k''/k}$; a character is determined by its name
(\cref{p8:lb:def:R}(f): it is $\theta_{\#k'',x}$ on $k''^\times$); so $\chi''=\chi\circ\shlN_{k''/k}$. Fix $m\ge0$. Let $\tilde\chi$ be a character of $k''^\times$ extending $\chi$ (e.g.\
$\theta_{q,x}$ restricted to $k''^\times$, \cref{p8:lb:def:R}(f)), extended by $\tilde\chi(0)=0$. Apply \cref{p8:sl:prop:normchar}, to $k\subseteq k''$, the finite monoid $S=M_m(k'')$
under multiplication \textup{(}$S^\times=\GL_m(k'')$\textup{)}, the entrywise action $\alpha$ of $\Gamma''$ on $\GL_m(k'')$, and the monoid homomorphism $\nu=\tilde\chi\circ\det\colon S\to\C$. It gives
the function $\vartheta(g,\tau)=\prod_{\tau'\in\Gamma''}\nu(\alpha_{\tau'}(g))$ on $\GL_m(k'')\rtimes\Gamma''$, which is a homomorphism to $\C^\times$ \textup{(}its proof of (a)\textup{)}, hence a linear character, and
which, for every $\sigma\in\Gamma''$ with fixed field $k$, satisfies $\vartheta(s)=\nu(u)$ whenever $s$ lies over $\sigma$ and $s^{\mathrm{ord}\,\sigma}=(u,1)$. \emph{Over $k$:} if $\sigma$ has fixed field $k$,
$s$ lies over $\sigma$ and $s^{\mathrm{ord}\,\sigma}=(\gamma,1)$ with $\gamma\in\GL_m(k)$, then $\vartheta(s)=\nu(\gamma)=\tilde\chi(\det\gamma)=\chi(\det\gamma)=D_\chi(\gamma)$, as $\det\gamma\in k^\times$; this is
the descent over $k$ of \cref{p8:sl:sec} \textup{(}\cref{p8:sl:def:lift}(a), $(k_0,\iota_0)=(k,\text{inclusion})$\textup{)}. \emph{Over $k''$:} for $g\in\GL_m(k'')$, $\det(\alpha_{\tau'}(g))=\tau'(\det g)$, so
$\vartheta(g,1)=\tilde\chi\bigl(\prod_{\tau'\in\Gamma''}\tau'(\det g)\bigr)=\tilde\chi(\shlN_{k''/k}(\det g))=\chi(\shlN_{k''/k}(\det g))=\chi''(\det g)=D_{\chi''}(g)$ \textup{(}the product of the conjugates under the
Galois group is the norm, which lies in $k^\times$\textup{)}; by \cref{p8:sl:lem:first}(d), $\vartheta$ descends over $k''$ to $D_{\chi''}$. A linear character is a character, so
$\mathrm{HCL}_\N(D_\chi,D_{\chi''};\{1,\dots,m\})$ for every $m$, i.e.\ $\mathrm{Lift}_\N(D_\chi,D_{\chi''})$. For $m=0$ all values are $1$. The last sentence: for $[k'':k]$ prime, \cref{p8:sl:sec}
$\mathrm{Lift}_\N$ is \cref{p8:shl:def:lift}(c) \textup{(}\cref{p8:sl:lem:agree}\textup{)}.
\end{proof}
The formal proof uses this generality, beyond prime degree, only for $k''=k$, where it says that
$\chi\circ\det$ is a character.

\begin{proof}[Proof of \cref{p8:shl:thm:main}]
Induction on the number of irreducible factors of $c$. For $c=1$, $\Xi^R_1=\delta$ and \cref{p8:shl:lem:basic}(b). Let $c=Pc_1$ with $P$ monic irreducible, $P\nmid c_1$. Then
$\Xi^R_c\doteq\Xi^R_P\lbst\Xi^R_{c_1}$ and $\Xi'^R_c\doteq\Xi'^R_P\lbst\Xi'^R_{c_1}$ (\cref{p8:lb:lem:restr}(b), \cref{p8:lb:thm:dict}(b); over $k'$ the factors of $c$ are those of $P$ and of
$c_1$). By (L-mul)
(\cref{p8:sl:cor:inputs}) it suffices to show $\shlL_\N(\Xi^R_P,\Xi'^R_P)$. If $P(1)\ne0$ this is \cref{p8:shl:prop:irr}. If $P=X-1$: by \cref{p8:lb:thm:dict}(d) (the name of the trivial
character is $1$) $\Xi^R_{X-1}\doteq(D_1)_{[1]}$ over $k$ and over $k'$, and \cref{p8:shl:lem:det} with $\chi=1$ applies. The irreducibility clause is \cref{p8:shl:prop:irr}.
\end{proof}

\begin{proof}[Proof of \cref{p8:shl:cor:consumer}]
(a) is (L-mul)
(\cref{p8:sl:cor:inputs}) applied $s$ times with \cref{p8:shl:lem:det}; (b) is (a) with $F_0=\Xi^R_c$, $F'_0=\Xi'^R_c$ and \cref{p8:shl:thm:main}; take $S=\Phi_n$.
By \cref{p8:lb:lem:restr}(b) and \cref{p8:lb:thm:dict}(b),(e),
$\shlr(F)_n=\Xi$ and $\shlr(F')_n=\Xi'$ (formed with Part~III's characters over $k$, $k'$). $\Xi$ is a character by \cref{p8:lb:lem:elem}(e).
\end{proof}

\begin{remark}[The result (SH) used in \cref{p8:sh:sec}, and the facts (SH1)--(SH3) used in \cref{p8:li:sec}]\label{p8:shl:rem:SH}
Block~I (\S\ref{p8:sh:sec:label}) cites as (SH): for a label $c$ of degree $d$ over $k$ and $\chi_l$, $t_l$, $\chi'_l=\chi_l\circ\shlN_{k'/k}$, $n$, $\Xi$, $\Xi'$ as in
\cref{p8:shl:cor:consumer}(b), $(\Xi,\Xi')$ has a common lift in rank $n$ (\cref{p8:sh:def:lift}(b)). This is the last sentence of \cref{p8:shl:cor:consumer}(b): $S=\Phi_n$ is a
character in the sense of \cref{p8:sh:sec} (possibly $0$), and the descent in \cref{p8:sh:sec} over the $\gamma\in\Gamma$ with fixed field $k$ and $(x,\gamma)^{\mathrm{ord}\,\gamma}=(y,1)$ is \cref{p8:shl:def:lift}(a),
since in prime degree these $\gamma$ are the $\gamma\ne1$, of order $p$ (\cref{p8:shl:lem:coset}(a),(b)).
\Cref{p8:li:def:inputs} states (SH1)--(SH3) and proves them from this text and \cref{p8:sl:sec}, with ``$F$ lifts to $F'$'' for $F\in\lbH(k)$, $F'\in\lbH(k')$ (\cref{p8:li:sec}, \xlab{p8:li:def:lift}); in prime degree this is
$\shlL_\N(F,F')$ here (an $\N$-combination of irreducible characters is a character, possibly $0$, and conversely). So (SH1) is \cref{p8:shl:thm:main}; (SH2) is \cref{p8:shl:lem:det}
(names $x(\chi')=x(\chi)$ iff $\chi'=\chi\circ\shlN_{k'/k}$, \cref{p8:lb:lem:elem}(d) and \cref{p8:lb:thm:dict}(d)), and for any finite extension it is
\cref{p8:shl:lem:detgen}; (SH3) is (L-mul),
stated here in prime degree; \cref{p8:li:sec} takes it in any degree from \cref{p8:sl:sec}
\cref{p8:sl:thm:mul}. \Cref{p8:shl:cor:consumer}(a) is the combination in \cref{p8:li:sec} of (SH2) and (SH3).
\end{remark}

\begin{remark}[The trivial extension]\label{p8:shl:rem:self}
The formal proof also states $\shlL_\N(\Xi^R_c,\Xi^R_c)$ along the trivial extension $k/k$ : there $\shlE_m=G_m$, and the statement says that $\Xi^R_c$ is on each $G_m$ an
$\N$-combination of irreducible characters. This is Part~III's \xlab{p3:gf:green:main}(a) through \cref{p8:lb:thm:dict}(b) (zero off rank $\deg c$); The formal proof uses it only to know that $\Xi$ of
\cref{p8:shl:cor:consumer} is a character, which the corollary states.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:shl:rem:corr}
The formal proof treats arbitrary finite extensions in its lift algebra; this section states the main lift in prime degree, while \cref{p8:sl:sec} supplies the general algebraic inputs. The norm argument here uses residue fields and successive approximation in place of the formal proof's Hilbert--90 count. The proof of \cref{p8:shl:lem:dictexp} uses the dictionary of \cref{p8:lb:sec}; \cref{p8:shl:lem:twist,p8:shl:prop:galois} use a twist automorphism; and \cref{p8:shl:lem:one} uses Green's symbols in place of a skew derivation. The statement of \cref{p8:shl:lem:torusmean} is stronger than the version in the formal proof. The extension criterion \cref{p8:shl:lem:ext} is proved here with isotypic components in place of a test-function criterion. In the tensor argument, the formal proof permits general exponents and extensions; this text uses the instance needed here.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lbF}{\mathbb F}
\providecommand{\lbFb}{\overline{\mathbb F}}
\providecommand{\lbH}{\mathcal H}
\providecommand{\lbA}{\mathcal A}
\providecommand{\lbst}{\star}
\providecommand{\lbone}{\mathbb 1}
\newcommand{\slpair}[2]{\langle #1,#2\rangle}
\newcommand{\slInd}{\operatorname{Ind}}
\newcommand{\slE}{\mathcal E}
\newcommand{\slN}{\mathrm N}
\newcommand{\slTr}{\mathrm{Tr}}
\newcommand{\slord}{o}
\newcommand{\slLift}{\mathrm{Lift}}
\newcommand{\slHCL}{\mathrm{HCL}}
\newcommand{\slcnt}{c}
\newcommand{\slP}{\mathcal P}

\section{Level places: induction on cosets and the algebra of lifts}\label{p8:sl:sec}

This section supplies lift algebra and descent inputs to \cref{p8:shl:sec}. In the formal proof's generality (any finite extension $k'/k$ of finite fields; coefficients in any commutative semiring, resp.\ ring): (1) induction of class functions along a homomorphism over a quotient group, Frobenius reciprocity for it, and that it preserves combinations of characters (\cref{p8:sl:prop:frob}); (2) root choices on a coset and their consequences: the conjugation bijection, the coset inner product, restriction to subgroups, descent of kernel-invariant functions, and \emph{descent commutes with induction} (\cref{p8:sl:thm:induce}); (3) existence of root choices for the units of any algebra over $k'$ with a $\sigma$-semilinear action (\cref{p8:sl:thm:root}), through norms of units (\cref{p8:sl:lem:norm}), and the case of $\GL_n$ (\cref{p8:sl:cor:rootGL}); (4) the algebra of lifts: first properties (\cref{p8:sl:lem:first}), Frobenius reciprocity for flags in the formal proof's algebra (\cref{p8:sl:lem:flag}), parabolic induction preserves descent (\cref{p8:sl:prop:parab}), \textbf{lifts multiply} (\cref{p8:sl:thm:mul}), lifts are stable under $F\mapsto F\cdot\mu$ (\cref{p8:sl:thm:mu}) and under the signed rank parts of $(F\cdot\mu)\lbst\lbone$ (\cref{p8:sl:cor:rp}); (5) the norm character on $S^\times\rtimes\Gamma$ (\cref{p8:sl:prop:normchar}). The two named inputs (L-mul) and (L-rp) of \cref{p8:shl:def:inputs} follow (\cref{p8:sl:cor:inputs}). The results (L-mul) and (L-rp) are supplied to \cref{p8:shl:sec} by \cref{p8:sl:cor:inputs}; \cref{p8:sl:rem:H4} lists the results used in \cref{p8:st4:sec}.

\subsection{Conventions}\label{p8:sl:sec:conv}
All groups are finite unless said otherwise. For a finite set $X$ and $f,h\colon X\to\C$, $\slpair fh_X=\frac1{\#X}\sum_{x\in X}\overline{f(x)}\,h(x)$ (as in \cref{p8:shl:sec}). A \emph{class function} on a group $E$ is an $f\colon E\to\C$ with $f(xsx^{-1})=f(s)$. A \emph{character} of $E$ is the character of a
finite-dimensional complex representation, the zero representation allowed. Let $Z$ be a commutative semiring with a ring homomorphism $\iota_Z\colon Z\to\C$
(e.g.\ $\N$, $\Z$, $\C$). A \emph{$Z$-combination of characters} of $E$ is a finite sum $\sum_i\iota_Z(z_i)\chi_i$ with $z_i\in Z$ and characters $\chi_i$ . We use: sums and products of characters, and pull-backs of characters along homomorphisms, are characters
(\cite[\S2.1, Prop.~2, p.~11]{Serre1977}; pull-back: compose the representation); a homomorphism $E\to\C^\times$ is a character; characters are class
functions \cite[\S2.1, Prop.~1(iii), p.~10]{Serre1977}. Hence $Z$-combinations are class functions and are stable under sums, products and pull-backs, and an
$\N$-combination of characters is a character.

\begin{lemma}[\AnalysisTag{REP}\enspace Pairings and combinations]\label{p8:sl:lem:zcomb}
Let $E$ be a group. \textup{(a)} If $\chi$ is a character and $h$ a $Z$-combination of characters of $E$, then $\slpair\chi h_E=\iota_Z(w)$ for some $w\in Z$.
\textup{(b)} If $f$ is a class function on $E$ and for every irreducible character $\chi$ of $E$ there is $w_\chi\in Z$ with $\slpair\chi f_E=\iota_Z(w_\chi)$, then $f$ is a
$Z$-combination of characters. \textup{(c)} For $Z=\N$ or $\Z$, the $Z$-combinations of characters are exactly the $Z$-linear combinations of irreducible characters.
\end{lemma}
\begin{proof}
Every representation is a direct sum of irreducible ones \cite[\S1.4, Thm.~2, p.~7]{Serre1977}, so every character is an $\N$-combination of irreducible
characters (Prop.~2(i), p.~11); this gives (c). The irreducible characters are orthonormal for $\slpair\cdot\cdot_E$ \cite[\S2.3, Thm.~3, p.~15]{Serre1977} (Serre's
$(\phi|\chi)$ is our $\slpair\chi\phi_E$), so $\slpair\chi\psi_E\in\N$ for characters $\chi,\psi$. (a) If $h=\sum_i\iota_Z(z_i)\psi_i$, then
$\slpair\chi h_E=\sum_i\iota_Z(z_i)n_i=\iota_Z(\sum_in_iz_i)$ with $n_i=\slpair\chi{\psi_i}_E\in\N$. (b) The irreducible characters form an orthonormal basis of the class
functions \cite[\S2.5, Thm.~6, p.~19]{Serre1977}, so $f=\sum_\chi\slpair\chi f_E\,\chi=\sum_\chi\iota_Z(w_\chi)\chi$.
\end{proof}

\emph{Semidirect products.} For a group $A$ (not necessarily finite) and a homomorphism $\alpha\colon\Gamma\to\mathrm{Aut}(A)$, $A\rtimes_\alpha\Gamma$ is $A\times\Gamma$ with
$(a,\tau)(a',\tau')=(a\,\alpha_\tau(a'),\tau\tau')$; $\pi(a,\tau)=\tau$ is a homomorphism with kernel $A\times\{1\}$, and $a\mapsto(a,1)$ identifies $A$ with it. By induction on $m$,
\begin{equation}\label{p8:sl:eq:pow}
(a,\tau)^m=\bigl(a\,\alpha_\tau(a)\,\alpha_\tau^2(a)\cdots\alpha_\tau^{m-1}(a),\ \tau^m\bigr)\qquad(m\ge1),
\end{equation}
and $(x,1)(a,\tau)(x,1)^{-1}=(x\,a\,\alpha_\tau(x)^{-1},\tau)$. For $\sigma$ in a group, $\slord(\sigma)$ is its order.

\subsection{Induction along a homomorphism over a quotient (H1b)}\label{p8:sl:sec:ind}
Fix groups $E,E'$ and $\Gamma$, a homomorphism $\pi\colon E\to\Gamma$ with kernel $K$, and a homomorphism $\rho\colon E'\to E$.

\begin{definition}[Counting conjugators; induction]\label{p8:sl:def:ind}
For $s,t\in E$ let $\slcnt(s,t)=\#\{x\in K:xtx^{-1}=s\}$. For $h\colon E'\to\C$ let
\[
\slInd_\rho h(s)=[E':\ker(\pi\rho)]\cdot\frac1{\#E'}\sum_{t\in E'}\slcnt(s,\rho(t))\,h(t)\qquad(s\in E).
\]
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace Moving the count]\label{p8:sl:lem:cnt}
If $u,y\in E$ and $\pi(u)=\pi(y)$, then $\slcnt(ysy^{-1},utu^{-1})=\slcnt(s,t)$ for all $s,t\in E$.
\end{lemma}
\begin{proof}
$x\mapsto yxu^{-1}$ is a bijection $K\to K$ (as $\pi(yxu^{-1})=\pi(x)$), and $(yxu^{-1})(utu^{-1})(yxu^{-1})^{-1}=y(xtx^{-1})y^{-1}$ equals $ysy^{-1}$ iff $xtx^{-1}=s$.
\end{proof}

\begin{proposition}[\NumberTag{GAL}\enspace Frobenius reciprocity]\label{p8:sl:prop:frob}
Assume $\pi\rho\colon E'\to\Gamma$ is onto. \textup{(a)} For every class function $\chi$ on $E$ and every $h\colon E'\to\C$: $\slpair\chi{\slInd_\rho h}_E=\slpair{\chi\circ\rho}h_{E'}$.
\textup{(b)} If $h$ is a class function, so is $\slInd_\rho h$. \textup{(c)} If $h$ is a $Z$-combination of characters of $E'$, then $\slInd_\rho h$ is a $Z$-combination of
characters of $E$; for $Z=\N$ it is a character.
\end{proposition}
\begin{proof}
As $\pi\rho$ is onto, so is $\pi$, and $[E':\ker(\pi\rho)]=\#\Gamma=[E:K]$. (a) For $t\in E$, $\sum_{s\in E}\overline{\chi(s)}\slcnt(s,t)=\sum_{x\in K}\overline{\chi(xtx^{-1})}=\#K\,\overline{\chi(t)}$.
Hence, $\slcnt$ being real,
$\slpair\chi{\slInd_\rho h}_E=\frac{\#\Gamma}{\#E\,\#E'}\sum_{t\in E'}h(t)\sum_{s}\overline{\chi(s)}\slcnt(s,\rho(t))=\frac{\#\Gamma\,\#K}{\#E\,\#E'}\sum_t\overline{\chi(\rho(t))}h(t)$, and $\#\Gamma\,\#K=\#E$.
(b) Let $s,y\in E$; choose $u\in E'$ with $\pi(\rho(u))=\pi(y)$. Substituting $t=ut'u^{-1}$ in the sum defining $\slInd_\rho h(ysy^{-1})$ and using
$\slcnt(ysy^{-1},\rho(u)\rho(t')\rho(u)^{-1})=\slcnt(s,\rho(t'))$ (\cref{p8:sl:lem:cnt}) and $h(ut'u^{-1})=h(t')$ gives $\slInd_\rho h(s)$. (c) By (b) $\slInd_\rho h$ is a class
function. For a character $\chi$ of $E$, $\chi\circ\rho$ is a character of $E'$, so by (a) and \cref{p8:sl:lem:zcomb}(a) $\slpair\chi{\slInd_\rho h}_E=\slpair{\chi\circ\rho}h_{E'}\in\iota_Z(Z)$;
conclude by \cref{p8:sl:lem:zcomb}(b). An $\N$-combination is a character.
\end{proof}

\begin{remark}[Ordinary induction]\label{p8:sl:rem:ordind}
If $\rho$ is injective with image $H$ and $\pi(H)=\Gamma$, then $\slInd_\rho h$ is the induced class function $s\mapsto\frac1{\#H}\sum_{y\in E,\,y^{-1}sy\in H}h(\rho^{-1}(y^{-1}sy))$ of
\cite[\S7.2, p.~55]{Serre1977} for class functions $h$: write $y=x\eta$ ($x\in K$, $\eta\in H$; each $y$ arises $\#(K\cap H)=\#H/\#\Gamma$ times) and use that $h$ is a class function. This is not used below.
\end{remark}

\subsection{Root choices on a coset (H1b)}\label{p8:sl:sec:roots}
Keep $\pi\colon E\to\Gamma$, $K=\ker\pi$; fix $\sigma\in\Gamma$ and write $\slord=\slord(\sigma)$, $E_\sigma=\pi^{-1}(\sigma)$. Let $G$ be a group and $j\colon G\to E$ a homomorphism.

\begin{definition}[Descent on a coset; root choice]\label{p8:sl:def:root}
\textup{(a)} A function $h\colon E\to\C$ \emph{descends on the coset of $\sigma$ along $j$} to $f\colon G\to\C$ if $h(s)=f(\gamma)$ for all $s\in E_\sigma$ and $\gamma\in G$ with
$s^{\slord}=j(\gamma)$.
\textup{(b)} A \emph{root choice} for $(\pi,\sigma,j)$ is a map $r\colon G\to E$ such that $j$ is injective and, for all $\gamma,\delta,v\in G$ and $x\in E$:
(R1) $\pi(r(\gamma))=\sigma$; (R2) $r(\gamma)^{\slord}=j(\gamma)$; (R3) $r(v\gamma v^{-1})=j(v)\,r(\gamma)\,j(v)^{-1}$; (R4) if $x\in K$ and $x\,r(\delta)\,x^{-1}=r(\gamma)$, then $x\in j(G)$.
\end{definition}

In (a) nothing is asked at elements of $E_\sigma$ whose $\slord$-th power is not in $j(G)$. Note $\pi(j(\gamma))=\sigma^{\slord}=1$ by (R1), (R2), so $j(G)\subseteq K$; and $r$ is
injective, since $r(\gamma)=r(\delta)$ gives $j(\gamma)=j(\delta)$ by (R2).

\begin{lemma}[\CombinatoricsTag{COMB}\enspace The coset]\label{p8:sl:lem:bij}
Let $r$ be a root choice and $T\subseteq K$ a set of representatives of the left cosets $K/j(G)$. Then $T\times G\to E_\sigma$, $(x,\gamma)\mapsto x\,r(\gamma)\,x^{-1}$, is bijective. In
particular every $s\in E_\sigma$ is $x\,r(\gamma)\,x^{-1}$ for some $x\in K$, $\gamma\in G$, and $\#E_\sigma=\#K$.
\end{lemma}
\begin{proof}
The image lies in $E_\sigma$ by (R1). Injective: if $x\,r(\gamma)x^{-1}=y\,r(\delta)y^{-1}$ ($x,y\in T$), then $y^{-1}x\in K$ conjugates $r(\gamma)$ to $r(\delta)$, so $y^{-1}x\in j(G)$ by (R4),
$x$ and $y$ represent the same coset, $x=y$, and $r(\gamma)=r(\delta)$, $\gamma=\delta$. Both sets have $\#K$ elements: $\#T\cdot\#G=[K:j(G)]\,\#j(G)$ ($j$ injective), and $E_\sigma\ni r(\gamma)$ is a coset
of $K$.
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace Coset inner product]\label{p8:sl:lem:cosetinner}
Let $r$ be a root choice, and let $h,g\colon E\to\C$ be invariant under conjugation by $K$ and descend on the coset of $\sigma$ along $j$ to $f,f'\colon G\to\C$. Then
\[
[E:K]\cdot\frac1{\#E}\sum_{s\in E_\sigma}\overline{h(s)}\,g(s)=\slpair f{f'}_G .
\]
\end{lemma}
\begin{proof}
By \cref{p8:sl:lem:bij} and $K$-invariance, $\sum_{s\in E_\sigma}\overline{h(s)}g(s)=\sum_{x\in T}\sum_{\gamma\in G}\overline{h(r(\gamma))}g(r(\gamma))=\#T\sum_\gamma\overline{f(\gamma)}f'(\gamma)$, as $r(\gamma)\in E_\sigma$ and
$r(\gamma)^{\slord}=j(\gamma)$. Finally $[E:K]\,\#T/\#E=\#T/\#K=1/\#G$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Restriction]\label{p8:sl:lem:restrict}
Let $r$ be a root choice, $H\le E$ a subgroup, $H_0=j^{-1}(H)\le G$, and assume $r(\gamma)\in H$ for $\gamma\in H_0$. Then $r|_{H_0}$ is a root choice for $(\pi|_H,\sigma,j|_{H_0})$.
\end{lemma}
\begin{proof}
(R1)--(R3) and injectivity restrict (the order of $\sigma$ in $\Gamma$ is unchanged). (R4): if $x\in H\cap K$ conjugates $r(\delta)$ to $r(\gamma)$ ($\gamma,\delta\in H_0$), then $x=j(a)$
with $a\in G$ by (R4) for $r$, and $j(a)=x\in H$ gives $a\in H_0$.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Kernel-invariant functions descend]\label{p8:sl:lem:comp}
Let $r$ be a root choice and $g\colon E\to\C$ invariant under conjugation by $K$. Then $g$ descends on the coset of $\sigma$ along $j$ to $g\circ r$.
\end{lemma}
\begin{proof}
Let $s\in E_\sigma$, $\gamma\in G$, $s^{\slord}=j(\gamma)$. Let $H$ be the centraliser of $j(\gamma)$ in $E$; $s\in H$. For $\delta\in H_0=j^{-1}(H)$, $\delta$ commutes with $\gamma$ ($j$ injective), so
$j(\gamma)r(\delta)j(\gamma)^{-1}=r(\gamma\delta\gamma^{-1})=r(\delta)$ by (R3), i.e.\ $r(\delta)\in H$. By \cref{p8:sl:lem:restrict,p8:sl:lem:bij} for $H$, $s=x\,r(\delta)\,x^{-1}$ with $x\in H\cap K$,
$\delta\in H_0$. Taking $\slord$-th powers, $x\,j(\delta)\,x^{-1}=j(\gamma)$; as $x$ commutes with $j(\gamma)$, $j(\delta)=j(\gamma)$ and $\delta=\gamma$. So $g(s)=g(x\,r(\gamma)\,x^{-1})=g(r(\gamma))$.
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace Counting at roots]\label{p8:sl:lem:count}
For a root choice $r$ and $\gamma,\delta\in G$: $\slcnt(r(\gamma),r(\delta))=\#\{v\in G:\delta=v^{-1}\gamma v\}$.
\end{lemma}
\begin{proof}
By (R4) every $x\in K$ with $x\,r(\delta)x^{-1}=r(\gamma)$ is $j(v)$ for a unique $v\in G$; and $j(v)\in K$ satisfies it iff $r(v\delta v^{-1})=r(\gamma)$ (R3), iff $v\delta v^{-1}=\gamma$ ($r$ injective).
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace The identity coset]\label{p8:sl:lem:trivroot}
If $\sigma=1$, $j$ is injective and $j(G)=K$, then $r=j$ is a root choice for $(\pi,1,j)$.
\end{lemma}
\begin{proof}
(R1), (R2) ($\slord(1)=1$), (R3) are clear, and (R4) holds as $K=j(G)$.
\end{proof}

\begin{theorem}[\AnalysisTag{REP}\enspace Descent commutes with induction]\label{p8:sl:thm:induce}
Let $r$ be a root choice for $(\pi,\sigma,j)$. Let $\rho\colon E'\to E$ be a homomorphism, $G'$ a group, $j'\colon G'\to E'$ a homomorphism, $r'$ a root choice for $(\pi\rho,\sigma,j')$, and
$\rho_0\colon G'\to G$ a map with $\rho(j'(\gamma))=j(\rho_0(\gamma))$ for $\gamma\in G'$. Let $h$ be a class function on $E'$ which descends on the coset of $\sigma$ along $j'$ (for $\pi\rho$) to
$f\colon G'\to\C$, and let $F$ be a class function on $G$ with
\begin{equation}\label{p8:sl:eq:hF}
\slpair F\chi_G=\slpair f{\chi\circ\rho_0}_{G'}\qquad\text{for every class function }\chi\text{ on }G .
\end{equation}
Then $\slInd_\rho h$ descends on the coset of $\sigma$ along $j$ to $F$.
\end{theorem}
\begin{proof}
Let $s\in E_\sigma$ and $\gamma\in G$ with $s^{\slord}=j(\gamma)$. (1) $\slcnt(s,\rho(t))=0$ unless $\pi\rho(t)=\sigma$, since $x\rho(t)x^{-1}=s$ with $x\in K$ forces $\pi\rho(t)=\pi(s)$.
(2) By \cref{p8:sl:lem:cnt} (with $y=1$, $u\in K$) the function $t_1\mapsto\slcnt(s,t_1)$ on $E$ is invariant under conjugation by $K$; by \cref{p8:sl:lem:comp} it descends along $j$ to
$\kappa(\delta):=\slcnt(s,r(\delta))$ on $G$. If $t\in E'$, $\pi\rho(t)=\sigma$ and $t^{\slord}=j'(\delta)$, then $\rho(t)\in E_\sigma$ and $\rho(t)^{\slord}=\rho(j'(\delta))=j(\rho_0(\delta))$, so
$\slcnt(s,\rho(t))=\kappa(\rho_0(\delta))$: the function $t\mapsto\slcnt(s,\rho(t))$ on $E'$ descends on the coset of $\sigma$ (for $\pi\rho$) along $j'$ to $\kappa\circ\rho_0$. It is invariant under
conjugation by $\ker(\pi\rho)$, as $\rho(\ker\pi\rho)\subseteq K$; so is $h$. (3) By (1), the definition of $\slInd_\rho$ and \cref{p8:sl:lem:cosetinner} for $r'$ (with $\slcnt$ real),
$\slInd_\rho h(s)=[E':\ker\pi\rho]\frac1{\#E'}\sum_{t\in E'_\sigma}\overline{\slcnt(s,\rho(t))}h(t)=\slpair{\kappa\circ\rho_0}f_{G'}$, where $E'_\sigma=(\pi\rho)^{-1}(\sigma)$.
(4) By \cref{p8:sl:lem:cnt} (with $u=1$, $y\in K$), $s_1\mapsto\slcnt(s_1,r(\delta))$ is invariant under conjugation by $K$, so by \cref{p8:sl:lem:comp} its value at $s$ is its value at $r(\gamma)$:
$\kappa(\delta)=\slcnt(r(\gamma),r(\delta))=\#\{v\in G:\delta=v^{-1}\gamma v\}$ (\cref{p8:sl:lem:count}). So $\kappa$ is real and a class function on $G$ ($v\mapsto vw$ shows
$\kappa(w^{-1}\delta w)=\kappa(\delta)$). (5) By (3), \eqref{p8:sl:eq:hF} for $\chi=\kappa$, and $\kappa$ real:
$\slInd_\rho h(s)=\overline{\slpair f{\kappa\circ\rho_0}_{G'}}=\overline{\slpair F\kappa_G}=\slpair\kappa F_G=\frac1{\#G}\sum_{\delta}\sum_{v\in G}[\delta=v^{-1}\gamma v]\,F(\delta)=\frac1{\#G}\sum_vF(v^{-1}\gamma v)=F(\gamma)$.
\end{proof}

\subsection{Existence of root choices}\label{p8:sl:sec:exist}
For finite fields $k\subseteq k'$, $\Gamma=\mathrm{Gal}(k'/k)$ and $\sigma\in\Gamma$, let $k'^\sigma=\{x\in k':\sigma x=x\}$. By Galois theory of finite fields, $\langle\sigma\rangle=\mathrm{Gal}(k'/k'^\sigma)$
and $\slord(\sigma)=[k':k'^\sigma]$; in particular $k'^\sigma=k$ iff $\sigma$ generates $\Gamma$.

\begin{lemma}[\NumberTag{ABS}\enspace Norms of units]\label{p8:sl:lem:norm}
Let $k_0\subseteq k'$ be finite fields, $\sigma$ a generator of $\mathrm{Gal}(k'/k_0)$, $d=[k':k_0]$, and $A$ a finite commutative $k_0$-algebra which is a finite product of local rings
with nilpotent maximal ideals. Let $B=k'\otimes_{k_0}A$ with $\sigma$ acting as $\sigma\otimes1$, and $\slN(z)=z\,\sigma(z)\cdots\sigma^{d-1}(z)$ for $z\in B$. Then the fixed ring of $\sigma$ in $B$ is
$1\otimes A$, and $\slN$ maps $B^\times$ onto $A^\times$. This applies to $A=k_0[X]/(h)$, $h$ monic of positive degree, with $B=k'[X]/(h)$ and $\sigma$ acting on coefficients.
\end{lemma}
\begin{proof}
\emph{Fixed ring.} With a $k_0$-basis $(a_l)$ of $A$, $B=\bigoplus_lk'\otimes a_l$ and $\sigma(\sum c_l\otimes a_l)=\sum\sigma(c_l)\otimes a_l$; this is fixed iff all $c_l\in k_0$. As $B$ is
commutative, $\sigma(\slN(z))=\slN(z)$ ($\sigma^d=1$), so $\slN(B^\times)\subseteq A^\times$. Both claims are compatible with finite products ($k'\otimes\prod_iA_i=\prod_ik'\otimes A_i$ with $\sigma$
coordinatewise), so let $A$ be local with nilpotent maximal ideal $\mathfrak m$ and residue field $\ell=A/\mathfrak m$, a finite extension of $k_0$. For $A=k_0[X]/(h)$ and $h=\prod_if_i^{e_i}$ with
distinct monic irreducible $f_i$, the Chinese remainder theorem gives $A\cong\prod_ik_0[X]/(f_i^{e_i})$, each factor local with nilpotent maximal ideal $(f_i)$; and
$k'\otimes_{k_0}k_0[X]/(h)=k'[X]/(h)$ with $\sigma\otimes1$ acting on coefficients.

\emph{Residue level.} $\bar B=B/\mathfrak mB=k'\otimes\ell$. Write $\ell=k_0[X]/(f)$, $f$ monic irreducible of degree $\varepsilon$ (primitive element), so $\bar B=k'[X]/(f)$ with $\sigma$ on
coefficients and $\ell\subseteq\bar B$ its fixed ring. As $f$ is separable (finite fields are perfect), $f=g_1\cdots g_s$ with distinct monic irreducible $g_i\in k'[X]$, and $\bar B\cong\prod_iM_i$,
$M_i=k'[X]/(g_i)$ (Chinese remainder theorem); write $b_i$ for the component of $b\in\bar B$. Since $\sigma f=f$, $\sigma$ permutes the $g_i$ and maps $M_i$ isomorphically onto $M_{i'}$ where
$g_{i'}=\sigma g_i$, with $(\sigma b)_{i'}=\sigma(b_i)$. The action is transitive: the product of the $g_i$ over an orbit is fixed by $\sigma$, so lies in $k_0[X]$ and divides the irreducible $f$, hence is
$f$. So the stabiliser of $g_1$ in $\langle\sigma\rangle$ (of order $d$) is $\langle\sigma^s\rangle$, $\sigma^ig_1$ ($0\le i<s$) are the $g_i$, and all $M_i$ have the same size; comparing $k_0$-dimensions,
$d\varepsilon=s\,[M_1:k_0]$. Let $\tau=\sigma^s|_{M_1}$, an automorphism of the field $M_1$, and $\ell_1$ the image of $\ell$ under $b\mapsto b_1$ (a field embedding); $[M_1:\ell_1]=d/s$. The fixed field
of $\tau$ is $\ell_1$: $\tau$ fixes $\ell_1$; conversely if $\tau y=y$, the element $w\in\bar B$ with $w_{\sigma^ig_1}=\sigma^i(y)$ ($0\le i<s$) satisfies $\sigma w=w$ (at $g_1$:
$\sigma(\sigma^{s-1}y)=\tau y=y$), so $w\in\ell$ and $y=w_1\in\ell_1$. Hence $\langle\tau\rangle=\mathrm{Gal}(M_1/\ell_1)$, of order $d/s$, generated by $y\mapsto y^Q$, $Q=\#\ell_1$. Given
$a\in\ell^\times$, take $u\in M_1^\times$ and $z\in\bar B^\times$ with $z_1=u$, $z_i=1$ for $i\ne1$. Then $\slN(z)\in\ell^\times$ and its first component is $\prod_{0\le i<d,\ \sigma^ig_1=g_1}\sigma^i(u)=\prod_{t<d/s}\tau^t(u)=u^{(Q^{d/s}-1)/(Q-1)}$.
On the cyclic group $M_1^\times$ of order $Q^{d/s}-1$ this power map has image of order $Q-1$, contained in $\ell_1^\times$, hence equal to it; choose $u$ with image $a_1$. Then $\slN(z)=a$, as
$b\mapsto b_1$ is injective on $\ell$. So $\slN\colon\bar B^\times\to\ell^\times$ is onto.

\emph{Lifting.} Let $1=c_1,\dots,c_d$ be a $k_0$-basis of $k'$; then $B=\bigoplus_ic_i\otimes A$ and $k'\otimes\mathfrak m^t=\bigoplus_ic_i\otimes\mathfrak m^t$, so
$(k'\otimes\mathfrak m^t)\cap(1\otimes A)=1\otimes\mathfrak m^t$. As $k'\otimes\mathfrak m$ is a nilpotent ideal, an element of $B$ is a unit iff its image in $\bar B$ is. Let $a\in A^\times$; by the
residue level there is $z_0\in B^\times$ with $\slN(z_0)\equiv a$ modulo $k'\otimes\mathfrak m$, hence modulo $\mathfrak m$, and $b=a\slN(z_0)^{-1}\in1+\mathfrak m$. It suffices to show
$1+\mathfrak m^t\subseteq\slN(B^\times)(1+\mathfrak m^{t+1})$ for $t\ge1$, since $\mathfrak m^J=0$ for some $J$. The trace $\slTr=\sum_{i<d}\sigma^i$ maps $k'$ onto $k_0$: it is $k_0$-linear with
values fixed by $\sigma$, and non-zero, being $x\mapsto\sum_{i<d}x^{q_0^i}$ ($q_0=\#k_0$; $\sigma^i$ runs through the powers of the Frobenius over $k_0$), a polynomial of degree $q_0^{d-1}<\#k'$.
Choose $c\in k'$ with $\slTr(c)=1$. For $b=1+y$, $y\in\mathfrak m^t$, put $z=1+c\otimes y\in B^\times$. Then
$\slN(z)=\prod_{i<d}(1+\sigma^i(c)\otimes y)=1+\slTr(c)\otimes y+\epsilon=b+\epsilon$ with $\epsilon\in k'\otimes\mathfrak m^{2t}$; as $\slN(z),b\in1\otimes A$, $\epsilon\in1\otimes\mathfrak m^{2t}$, and
$b\,\slN(z)^{-1}=1-\epsilon\,\slN(z)^{-1}\in1+\mathfrak m^{2t}\subseteq1+\mathfrak m^{t+1}$.
\end{proof}

\begin{theorem}[\NumberTag{ABS}\enspace Root choices for units of algebras]\label{p8:sl:thm:root}
Let $k\subseteq k'$ be finite fields, $\Gamma=\mathrm{Gal}(k'/k)$, $\sigma\in\Gamma$, $\slord=\slord(\sigma)$. Let $S$ be a (not necessarily commutative) $k'$-algebra, $\beta\colon\Gamma\to\mathrm{Aut}(S^\times)$ a
homomorphism, and $\tau\colon S\to S$ a ring endomorphism with $\tau(c\cdot1)=\sigma(c)\cdot1$ for $c\in k'$ and $\beta_\sigma(u)=\tau(u)$ for $u\in S^\times$. Let $G$ be a finite group and $j\colon G\to S^\times$
an injective homomorphism whose image is $\{u\in S^\times:\beta_\sigma(u)=u\}$. Put $E=S^\times\rtimes_\beta\Gamma$, $\pi$ the projection to $\Gamma$, $\bar j(\gamma)=(j(\gamma),1)$. Then there is a root choice
$r$ for $(\pi,\sigma,\bar j)$ \textup{(}$E$ need not be finite; \cref{p8:sl:def:root} makes sense\textup{)} such that, for every $\gamma$, $r(\gamma)=(z_\gamma,\sigma)$ and $z_\gamma$ lies in every
$k'$-subalgebra of $S$ containing $j(\gamma)$.
\end{theorem}
\begin{proof}
Let $N=\#G$, $k_0=k'^\sigma$, so $\sigma$ generates $\mathrm{Gal}(k'/k_0)$ and $\slord=[k':k_0]$. Let $B=k'[X]/(X^N-1)\supseteq A=k_0[X]/(X^N-1)$, $\sigma$ acting on coefficients; $X\in A^\times$. By
\cref{p8:sl:lem:norm} there is $z\in B^\times$ with $z\,\sigma(z)\cdots\sigma^{\slord-1}(z)=X$. For $\gamma\in G$, $j(\gamma)^N=1$, so $\mathrm{ev}_\gamma\colon B\to S$, $\sum_ia_iX^i\mapsto\sum_ia_ij(\gamma)^i$, is a
homomorphism of $k'$-algebras ($k'$ is central in $S$). Since $\tau(j(\gamma))=\beta_\sigma(j(\gamma))=j(\gamma)$, $\tau(\mathrm{ev}_\gamma(w))=\mathrm{ev}_\gamma(\sigma(w))$ for $w\in B$. Put
$z_\gamma=\mathrm{ev}_\gamma(z)\in S^\times$ and $r(\gamma)=(z_\gamma,\sigma)$. (R1) is clear and $\bar j$ is injective. (R2) By \eqref{p8:sl:eq:pow}, as $\beta_\sigma^i(z_\gamma)=\tau^i(z_\gamma)=\mathrm{ev}_\gamma(\sigma^iz)$,
$r(\gamma)^{\slord}=(\mathrm{ev}_\gamma(z\,\sigma(z)\cdots\sigma^{\slord-1}(z)),\sigma^{\slord})=(\mathrm{ev}_\gamma(X),1)=\bar j(\gamma)$. (R3) $z_{v\gamma v^{-1}}=j(v)z_\gamma j(v)^{-1}$ ($z_\gamma$ is a polynomial in
$j(\gamma)$ with central coefficients), and $(j(v),1)(z_\gamma,\sigma)(j(v),1)^{-1}=(j(v)z_\gamma\beta_\sigma(j(v))^{-1},\sigma)=(j(v)z_\gamma j(v)^{-1},\sigma)$. (R4) Let $x=(u,1)\in K$ with
$x\,r(\delta)x^{-1}=r(\gamma)$, i.e.\ $u\,z_\delta\,\beta_\sigma(u)^{-1}=z_\gamma$. Taking $\slord$-th powers, $u\,j(\delta)u^{-1}=j(\gamma)$, hence $z_\gamma=u\,z_\delta u^{-1}$ (polynomials). So
$\beta_\sigma(u)=u$, $u\in j(G)$ and $x\in\bar j(G)$. Finally $z_\gamma=\sum_ia_ij(\gamma)^i$ lies in every $k'$-subalgebra containing $j(\gamma)$.
\end{proof}

\begin{corollary}[\NumberTag{ABS}\,\NumberTag{GAL}\enspace Root choices in $\GL_n(k')\rtimes\Gamma$]\label{p8:sl:cor:rootGL}
Let $k\subseteq k'$, $\Gamma$, $\sigma$ be as above, $n$ a finite set, and $k_0$ a finite field with an embedding $\iota_0\colon k_0\to k'$ with $\iota_0(k_0)=k'^\sigma$. Let $\Gamma$ act on $\GL_n(k')$ entrywise,
$\slE_n=\GL_n(k')\rtimes\Gamma$, and $j(\gamma)=(\iota_0(\gamma),1)$ for $\gamma\in\GL_n(k_0)$ \textup{(}$\iota_0$ entrywise\textup{)}. There is a root choice $r$ for $(\pi,\sigma,j)$ with $r(\gamma)=(z_\gamma,\sigma)$ and
$z_\gamma$ in every $k'$-subalgebra of $M_n(k')$ containing $\iota_0(\gamma)$.
\end{corollary}
\begin{proof}
Apply \cref{p8:sl:thm:root} to $S=M_n(k')$, $\tau$ = entrywise $\sigma$, $\beta$ the entrywise action, $G=\GL_n(k_0)$, $j=\iota_0$. A matrix $u\in\GL_n(k')$ with $\sigma(u)=u$ has entries in
$\iota_0(k_0)$, and so has $u^{-1}=\sigma(u^{-1})$; hence $u=\iota_0(\gamma)$ with $\gamma\in\GL_n(k_0)$. Conversely $\iota_0(\gamma)$ is fixed.
\end{proof}
For $k_0=k$, $[k':k]$ prime and $\sigma\ne1$, $r$ satisfies (a)--(d) of \cref{p8:shl:lem:root} ((a): apply the subalgebra clause to the
$k'$-subalgebra $k'[\iota_0(\gamma)]$; (d) is (R4)), and
\cref{p8:sl:lem:bij,p8:sl:lem:cosetinner} contain \cref{p8:shl:prop:coset}; \cref{p8:sl:lem:norm} contains \cref{p8:shl:lem:norm} (any degree).

\subsection{Descent and lifts (H2)}\label{p8:sl:sec:lift}
From now on $k\subseteq k'$ are finite fields, $\Gamma=\mathrm{Gal}(k'/k)$ (any degree), and for a finite set $n$, $\slE_n=\GL_n(k')\rtimes\Gamma$ with the entrywise action; for $m\ge0$,
$\slE_m=\slE_{\{1,\dots,m\}}$. For a finite field $\lbF$, $\lbH(\lbF)$ is the algebra of \cref{p8:lb:sec} (\cref{p8:lb:def:R}(a)) with $\lbst$, $\lbone$, $\delta$, $\mu=\lbone^{-1}$ (\cref{p8:lb:lem:hall}), $F_{[m]}$
and the pointwise product $F\cdot G$; for $X\in\lbH(\lbF)$ and $\gamma\in\GL_n(\lbF)$, $X(\gamma)$ is the value at the class of $(\lbF^n,\gamma)$.

\begin{definition}[Descent and lifts]\label{p8:sl:def:lift}
Let $k_0$ be a finite field with an embedding $\iota_0\colon k_0\to k'$. An element $\sigma\in\Gamma$ \emph{has fixed field $k_0$} if $\iota_0(k_0)=k'^\sigma$.
\textup{(a)} $\Phi\colon\slE_n\to\C$ \emph{descends to} $X\in\lbH(k_0)$ if for every $\sigma\in\Gamma$ with fixed field $k_0$, every $s\in\slE_n$ with $\pi(s)=\sigma$ and every $\gamma\in\GL_n(k_0)$ with
$s^{\slord(\sigma)}=(\iota_0(\gamma),1)$: $\Phi(s)=X(\gamma)$. That is, $\Phi$ descends on the coset of each such $\sigma$ along $\gamma\mapsto(\iota_0(\gamma),1)$ to $\gamma\mapsto X(\gamma)$. We use it for
$(k_0,\iota_0)=(k,\text{inclusion})$, ``over $k$'', and $(k',\mathrm{id})$, ``over $k'$''.
\textup{(b)} For $F\in\lbH(k)$, $F'\in\lbH(k')$: $\slHCL_Z(F,F';n)$ means that some $Z$-combination of characters of $\slE_n$ descends to $F$ over $k$ and to $F'$ over $k'$; and $\slLift_Z(F,F')$
means $\slHCL_Z(F,F';\{1,\dots,m\})$ for every $m\ge0$.
\end{definition}

\begin{lemma}[\AnalysisTag{REP}\enspace Agreement with \cref{p8:shl:sec}]\label{p8:sl:lem:agree}
If $[k':k]=p$ is prime and $Z\in\{\N,\Z\}$, then $\slLift_Z(F,F')$ is the $\mathrm{Lift}_Z(F,F')$ of \cref{p8:shl:def:lift}.
\end{lemma}
\begin{proof}
Over $k$: the $\sigma$ with fixed field $k$ are the $\sigma\ne1$ (\cref{p8:shl:lem:coset}(a); $\sigma=1$ has fixed field $k'\ne k$), and $\slord(\sigma)=p$ for them; this is condition (a) of \cref{p8:shl:def:lift}. Over $k'$: only
$\sigma=1$ has fixed field $k'$, $\slord(1)=1$, and $s=(g,1)$, $s^1=(\gamma,1)$ means $g=\gamma$; this is condition (b) of \cref{p8:shl:def:lift}. The combinations agree by \cref{p8:sl:lem:zcomb}(c).
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace First properties]\label{p8:sl:lem:first}
Let $Z$ be a commutative semiring and $R$ a commutative ring, each with a ring homomorphism to $\C$; $F,G\in\lbH(k)$, $F',G'\in\lbH(k')$; $(k_0,\iota_0)$ as in \cref{p8:sl:def:lift}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{Renumbering.} If $e\colon n\to n'$ is a bijection, $e_*\colon\slE_n\to\slE_{n'}$, $(g,\tau)\mapsto(e(g),\tau)$ with $e(g)_{e(i)e(i')}=g_{ii'}$, and $\Psi$ on $\slE_{n'}$ descends to $X\in\lbH(k_0)$,
then $\Psi\circ e_*$ descends to $X$. Hence $\slLift_Z(F,F')$ implies $\slHCL_Z(F,F';n)$ for every finite set $n$.
\item \emph{Class functions.} $\gamma\mapsto X(\gamma)$ is a class function on $\GL_n(k_0)$, and every class function on $\GL_n(k_0)$ is of this form for some $X\in\lbH(k_0)$.
\item If $\Phi$ descends to $X$ and $X(\gamma)=Y(\gamma)$ for all $\gamma\in\GL_n(k_0)$, then $\Phi$ descends to $Y$. If $\Phi_i$ descends to $X_i$ \textup{(}$i$ in a finite set\textup{)}, then
$\sum_i\Phi_i$ descends to $\sum_iX_i$, and $\Phi_1\Phi_2$ to $X_1\cdot X_2$.
\item \emph{Over $k'$.} $\Phi$ descends to $F'$ over $k'$ iff $\Phi(g,1)=F'(g)$ for all $g\in\GL_n(k')$.
\item If for every $m\ge0$ some $Z$-combination of characters of $\slE_m$ descends to $F$ over $k$, then $\slLift_Z(F,F'')$ for some $F''\in\lbH(k')$.
\item If $\Gamma=1$, $F'|_{\GL_n(k')}$ is a $Z$-combination of characters and $F'(g)=F(g)$ for $g\in\GL_n(k)$, then $\slHCL_Z(F,F';n)$.
\item If $\slHCL_Z(F,F';\{1,\dots,m\})$, then $\slLift_Z(F_{[m]},F'_{[m]})$.
\item $\slLift_Z(\lbone,\lbone)$ and $\slLift_Z(\delta,\delta)$.
\item If $k'=k$ and $\slLift_Z(F,G)$ \textup{(}$F,G\in\lbH(k)$\textup{)}, then $F|_{\GL_n(k)}$ is a $Z$-combination of characters of $\GL_n(k)$ for every finite set $n$.
\item If $\slLift_R(F,F')$ and $\slLift_R(G,G')$, then $\slLift_R(F-G,F'-G')$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $e_*$ is an isomorphism commuting with the projections to $\Gamma$ (renumbering commutes with the entrywise action). If $\pi(s)=\sigma$ and $s^{\slord}=(\iota_0(\gamma),1)$, then
$e_*(s)^{\slord}=(\iota_0(e(\gamma)),1)$, so $\Psi(e_*s)=X(e(\gamma))=X(\gamma)$: $(k_0^{n'},e(\gamma))\cong(k_0^n,\gamma)$. For the second claim pull back the combination for $m=\#n$ along $e_*$ for a
bijection $e\colon n\to\{1,\dots,m\}$.
(b) Conjugate matrices give isomorphic pairs. Conversely, invertible $\gamma,\gamma'$ with isomorphic pairs are conjugate in $\GL_n(k_0)$ (by the matrix of the isomorphism); so a class
function $Y$ defines $X$ by $X(\text{class of }(k_0^n,\gamma))=Y(\gamma)$ and $X=0$ on the other classes.
(c) Immediate from (a) of \cref{p8:sl:def:lift}.
(d) $\sigma\in\Gamma$ has fixed field $k'$ iff $\sigma=1$; $\slord(1)=1$, and $s\in\pi^{-1}(1)$ with $s=(\gamma,1)$ is $(\gamma,1)$.
(e) Let $\Phi_m$ be the combinations. $g\mapsto\Phi_m(g,1)$ is a class function on $\GL_m(k')$ (a pull-back of a combination), so by (b) it is $X_m|_{\GL_m(k')}$ for some $X_m\in\lbH(k')$. Let
$F''(c)=X_{\dim c}(c)$ on classes $c$. Then $\Phi_m$ descends to $F''$ over $k'$ by (d).
(f) As $\Gamma=1$, $(g,1)\mapsto g$ is an isomorphism $\slE_n\to\GL_n(k')$; $\Phi(g,1)=F'(g)$ is a $Z$-combination. Over $k'$ use (d). Over $k$: if $1$ has fixed field $k$ (i.e.\ $k=k'$), then
$s=(g,1)$ and $s^1=(\gamma,1)$ give $g=\gamma$ and $\Phi(s)=F'(\gamma)=F(\gamma)$.
(g) In rank $m$ take the given combination ($F_{[m]}=F$ on $\GL_m$); in rank $m'\ne m$ take $0$, which descends to $F_{[m]}$ and $F'_{[m]}$ as these vanish in dimension $m'$.
(h) The trivial character descends to $\lbone$ over $k$ and over $k'$ in every rank; $\delta=\lbone_{[0]}$, so (g) applies.
(i) Let $\Phi$ be a combination for $\slHCL_Z(F,G;n)$ ((a)). Over $k$ with $k'=k$ is over $k'$; by (d) $F(g)=\Phi(g,1)$, a pull-back of a $Z$-combination.
(j) In rank $m$ take $\Phi-\Psi$, an $R$-combination; it descends to $F-G$ and $F'-G'$ by (c).
\end{proof}

\subsection{Products of lifts}\label{p8:sl:sec:mul}
Let $\lbF$ be a finite field, $n$ a finite set, $I$ a finite totally ordered set and $b\colon n\to I$; $n_a=b^{-1}(a)$, $d_a=\#n_a$. Let
$\slP_b(\lbF)=\{g\in\GL_n(\lbF):g_{ii'}=0\text{ whenever }b(i')<b(i)\}$, and for $g\in\slP_b(\lbF)$ and $a\in I$ let $g_a=(g_{ii'})_{i,i'\in n_a}$.

\begin{lemma}[\NumberTag{LIN}\enspace Flags]\label{p8:sl:lem:flag}
\textup{(a)} $\slP_b(\lbF)$ is a subgroup of $\GL_n(\lbF)$, the stabiliser of the flag $(V_{\le a})_{a\in I}$, $V_{\le a}=\mathrm{span}\{e_i:b(i)\le a\}$ in $V=\lbF^n$; each $g\mapsto g_a$ is a homomorphism
$\slP_b(\lbF)\to\GL_{n_a}(\lbF)$, the action on $V_{\le a}/V_{<a}$ in the basis $(e_i)_{i\in n_a}$. The block triangular matrices $\{g\in M_n(\lbF):g_{ii'}=0\text{ if }b(i')<b(i)\}$ form a
subalgebra of $M_n(\lbF)$, and $\slP_b(\lbF)$ is its group of units.
\textup{(b)} Let $I=\{a_1<\dots<a_t\}$, $Y_a\in\lbH(\lbF)$, and $Y=(Y_{a_1})_{[d_{a_1}]}\lbst\dots\lbst(Y_{a_t})_{[d_{a_t}]}$ \textup{(}$=\delta$ if $t=0$; $\lbst$ is associative,
\cref{p8:lb:lem:hall}(a)\textup{)}. For every class function $\chi$ on $\GL_n(\lbF)$, with $f(g)=\prod_{a\in I}Y_a(g_a)$ on $\slP=\slP_b(\lbF)$:
\[
\slpair{Y|_{\GL_n(\lbF)}}\chi_{\GL_n(\lbF)}=\slpair f{\chi|_{\slP}}_{\slP}.
\]
\end{lemma}
\begin{proof}
(a) $ge_{i'}=\sum_ig_{ii'}e_i$. If $g\in\slP_b$ and $b(i')\le a$, every $i$ with $g_{ii'}\ne0$ has $b(i)\le b(i')\le a$; so $g$ stabilises each $V_{\le a}$, and acts on $V_{\le a}/V_{<a}$ by $g_a$.
Conversely, if $g$ stabilises all $V_{\le a}$ and $b(i')<b(i)$, then $ge_{i'}\in V_{\le b(i')}$ has no $e_i$-coefficient. The block triangular matrices are closed under products (if $b(i')<b(i)$,
each term $g_{il}h_{li'}$ has $b(l)>b(i')$ or $b(l)\le b(i')<b(i)$, so vanishes), and the inverse of an invertible element of a finite-dimensional algebra lies in it (Cayley--Hamilton).
The rest follows.
(b) By induction on $t$, using the definition of $\lbst$: for every pair $(V,g)$, $Y(V,g)=\sum_{\mathfrak F}\prod_{l=1}^tY_{a_l}(W_l/W_{l-1},g)$, over the $g$-stable flags
$\mathfrak F=(0=W_0\subseteq W_1\subseteq\dots\subseteq W_t=V)$ with $\dim W_l/W_{l-1}=d_{a_l}$ (for $t\ge1$, $Y=Y''\lbst(Y_{a_t})_{[d_{a_t}]}$, the stable subspaces of $(W,g_W)$ are the $g$-stable
subspaces of $V$ inside $W$). $\GL_n(\lbF)$ acts transitively on flags of this type (adapted bases), with stabiliser $\slP$ at $\mathfrak F_0=(V_{\le a_l})_l$ by (a). For $\gamma\in\GL_n(\lbF)$ and
$x\in\GL_n(\lbF)$, $\gamma$ stabilises $x\mathfrak F_0$ iff $x^{-1}\gamma x\in\slP$, and then $x$ induces isomorphisms of pairs $(V_{\le a_l}/V_{<a_l},x^{-1}\gamma x)\cong(xV_{\le a_l}/xV_{<a_l},\gamma)$, so
$f(x^{-1}\gamma x)=\prod_lY_{a_l}(xV_{\le a_l}/xV_{<a_l},\gamma)$. Each flag is $x\mathfrak F_0$ for exactly $\#\slP$ elements $x$, hence
$Y(\gamma)=\frac1{\#\slP}\sum_{x:\,x^{-1}\gamma x\in\slP}f(x^{-1}\gamma x)$. Therefore, with $\mathcal G=\GL_n(\lbF)$ and $\chi(\gamma)=\chi(x^{-1}\gamma x)$,
$\slpair Y\chi_{\mathcal G}=\frac1{\#\mathcal G\,\#\slP}\sum_{x\in\mathcal G}\sum_{\gamma:\,x^{-1}\gamma x\in\slP}\overline{f(x^{-1}\gamma x)}\chi(x^{-1}\gamma x)=\frac1{\#\slP}\sum_{g\in\slP}\overline{f(g)}\chi(g)$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Parabolic induction preserves descent]\label{p8:sl:prop:parab}
Let $(k_0,\iota_0)$ be as in \cref{p8:sl:def:lift}, and $n,I,b$ as above. Let $\slP=\{s\in\slE_n:\text{the matrix part of }s\text{ lies in }\slP_b(k')\}$ and
$\beta_a\colon\slP\to\slE_{n_a}$, $(g,\tau)\mapsto(g_a,\tau)$. For $a\in I$ let $\Psi_a$ be a $Z$-combination of characters of $\slE_{n_a}$ which descends to $Y_a\in\lbH(k_0)$. Then $\slP$ is a subgroup,
each $\beta_a$ a homomorphism, $\Phi=\slInd_\rho\bigl(\prod_a\Psi_a\circ\beta_a\bigr)$ \textup{(}$\rho\colon\slP\to\slE_n$ the inclusion, $\pi$ the projection to $\Gamma$\textup{)} is a $Z$-combination of
characters of $\slE_n$, and $\Phi$ descends to $Y=(Y_{a_1})_{[d_{a_1}]}\lbst\dots\lbst(Y_{a_t})_{[d_{a_t}]}$.
\end{proposition}
\begin{proof}
$\slP_b(k')$ is stable under $\Gamma$ (entrywise action keeps zeros), so $\slP$ is a subgroup; $(g\tau(h))_a=g_a\tau(h)_a=g_a\tau(h_a)$ for block triangular $g,h$, so $\beta_a$ is a homomorphism.
$h:=\prod_a\Psi_a\circ\beta_a$ is a $Z$-combination of characters of $\slP$, and $\pi\rho$ is onto ($(1,\tau)\in\slP$), so $\Phi$ is a $Z$-combination (\cref{p8:sl:prop:frob}(c)).
Let $\sigma$ have fixed field $k_0$; $\slord=\slord(\sigma)$. Take $r$ from \cref{p8:sl:cor:rootGL}. For $\gamma\in\slP_b(k_0)$, $\iota_0(\gamma)$ lies in the subalgebra of block triangular matrices
over $k'$ (\cref{p8:sl:lem:flag}(a)), hence so does $z_\gamma$, and $z_\gamma\in\slP_b(k')$, i.e.\ $r(\gamma)\in\slP$. And $j^{-1}(\slP)=\slP_b(k_0)$. By \cref{p8:sl:lem:restrict}, $r|_{\slP_b(k_0)}$ is a root
choice for $(\pi\rho,\sigma,j|)$. Apply \cref{p8:sl:thm:induce} with $E'=\slP$, $G'=\slP_b(k_0)$, $\rho_0$ the inclusion into $G=\GL_n(k_0)$, $f(g)=\prod_aY_a(g_a)$ and $F=Y|_{\GL_n(k_0)}$: $h$ is a class
function; it descends on the coset of $\sigma$ to $f$, because for $s\in\slP$ over $\sigma$ with $s^{\slord}=(\iota_0(\gamma),1)$, $\beta_a(s)$ lies over $\sigma$ and $\beta_a(s)^{\slord}=\beta_a(s^{\slord})=(\iota_0(\gamma_a),1)$, so
$\Psi_a(\beta_a(s))=Y_a(\gamma_a)$; $F$ is a class function; and \eqref{p8:sl:eq:hF} is \cref{p8:sl:lem:flag}(b). So $\Phi$ descends on the coset of $\sigma$ to $Y$.
\end{proof}

\begin{theorem}[\NumberTag{ABS}\enspace Lifts multiply]\label{p8:sl:thm:mul}
Let $Z$ be a commutative semiring with a ring homomorphism to $\C$. If $\slLift_Z(F,F')$ and $\slLift_Z(G,G')$, then $\slLift_Z(F\lbst G,F'\lbst G')$.
\end{theorem}
\begin{proof}
Fix $m$, $n=\{1,\dots,m\}$, $I=\{1<2\}$. For $0\le a\le m$ let $b_a(i)=1$ for $i\le a$ and $b_a(i)=2$ for $i>a$, so $d_1=a$, $d_2=m-a$. By \cref{p8:sl:lem:first}(a) there are
$Z$-combinations $\Psi_{a,1}$ on $\slE_{b_a^{-1}(1)}$ descending to $F$ over $k$ and to $F'$ over $k'$, and $\Psi_{a,2}$ on $\slE_{b_a^{-1}(2)}$ descending to $G$ and $G'$. Let $\Phi_a$ be the function of
\cref{p8:sl:prop:parab} for $b_a$, $(\Psi_{a,1},\Psi_{a,2})$; applied over $k$ and over $k'$, it descends to $F_{[a]}\lbst G_{[m-a]}$ and to $F'_{[a]}\lbst G'_{[m-a]}$. So $\Phi=\sum_{a=0}^m\Phi_a$ is a
$Z$-combination descending to $\sum_aF_{[a]}\lbst G_{[m-a]}$ and $\sum_aF'_{[a]}\lbst G'_{[m-a]}$ (\cref{p8:sl:lem:first}(c)). For $\gamma\in\GL_m(k_0)$,
$(F\lbst G)(\gamma)=\sum_WF(\gamma_W)G(\gamma^W)=\sum_{a=0}^m\sum_{\dim W=a}F(\gamma_W)G(\gamma^W)=\sum_a(F_{[a]}\lbst G_{[m-a]})(\gamma)$; so by \cref{p8:sl:lem:first}(c) $\Phi$ descends to $F\lbst G$ over $k$ and to
$F'\lbst G'$ over $k'$.
\end{proof}

\subsection{The inverse of $\lbone$ and rank parts}\label{p8:sl:sec:mu}
\begin{lemma}[\NumberTag{ABS}\enspace Low dimensions]\label{p8:sl:lem:low}
Let $\lbF$ be a finite field. \textup{(a)} If $F\in\lbH(\lbF)$ vanishes on classes of dimension $<a$ and $G$ on classes of dimension $<b$, then $F\lbst G$ vanishes on classes of dimension $<a+b$.
\textup{(b)} $(\delta-\lbone)^{\lbst N}$ vanishes on classes of dimension $<N$. \textup{(c)} With $J_N=\mu-(\delta-\lbone)^{\lbst N}\lbst\mu$: $J_0=0$ and $J_{N+1}=J_N-(\lbone\lbst J_N-\delta)$; and $J_{m+1}=\mu$
on classes of dimension $\le m$.
\end{lemma}
\begin{proof}
(a) In $\sum_WF(W,g_W)G(V/W,g^W)$, $\dim W+\dim V/W=\dim V<a+b$, so a factor vanishes. (b) $\delta-\lbone$ vanishes in dimension $0$; induction with (a). (c) $J_0=\mu-\mu=0$. As $\lbone$
commutes with $(\delta-\lbone)^{\lbst N}$ and $\lbone\lbst\mu=\mu\lbst\lbone=\delta$ (\cref{p8:lb:lem:hall}(b)),
$J_N-\lbone\lbst J_N+\delta=\mu-(\delta-\lbone)^{\lbst N}\lbst\mu-\delta+(\delta-\lbone)^{\lbst N}+\delta=\mu-(\delta-\lbone)^{\lbst N}\lbst(\mu-\lbone\lbst\mu)=\mu-(\delta-\lbone)^{\lbst N}\lbst(\delta-\lbone)\lbst\mu=J_{N+1}$.
By (b) and (a) (with $b=0$), $(\delta-\lbone)^{\lbst(m+1)}\lbst\mu$ vanishes in dimension $\le m$.
\end{proof}

\begin{theorem}[\NumberTag{ABS}\enspace Multiplication by $\mu$]\label{p8:sl:thm:mu}
Let $R$ be a commutative ring with a ring homomorphism to $\C$. Then $\slLift_R(\mu,\mu)$, and $\slLift_R(F,F')$ implies $\slLift_R(F\cdot\mu,F'\cdot\mu)$.
\end{theorem}
\begin{proof}
Write $J'_N$ for $J_N$ formed in $\lbH(k')$. By induction, $\slLift_R(J_N,J'_N)$ for all $N$: $J_0=\delta-\delta$ (\cref{p8:sl:lem:first}(h),(j)), and $J_{N+1}=J_N-(\lbone\lbst J_N-\delta)$ with
\cref{p8:sl:lem:first}(h),(j) and \cref{p8:sl:thm:mul}. In rank $m$, a combination for $\slLift_R(J_{m+1},J'_{m+1})$ descends to $\mu$ over $k$ and over $k'$ (\cref{p8:sl:lem:low}(c),
\cref{p8:sl:lem:first}(c)); so $\slLift_R(\mu,\mu)$. If $\Phi$ (for $(F,F')$) and $\Psi$ (for $(\mu,\mu)$) are combinations in rank $m$, $\Phi\Psi$ is an $R$-combination descending to $F\cdot\mu$ and
$F'\cdot\mu$ (\cref{p8:sl:lem:first}(c)).
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\enspace Signed rank parts]\label{p8:sl:cor:rp}
If $\slLift_R(F,F')$ and $m\ge0$, then $\slLift_R\bigl((-1)^m((F\cdot\mu)\lbst\lbone)_{[m]},(-1)^m((F'\cdot\mu)\lbst\lbone)_{[m]}\bigr)$.
\end{corollary}
\begin{proof}
By \cref{p8:sl:thm:mu,p8:sl:thm:mul} and \cref{p8:sl:lem:first}(h), $\slLift_R((F\cdot\mu)\lbst\lbone,(F'\cdot\mu)\lbst\lbone)$; its rank-$m$ combination gives $\slLift_R$ of the rank-$m$ parts
(\cref{p8:sl:lem:first}(g)). For $m$ odd apply \cref{p8:sl:lem:first}(j) twice: $(X-X)-X=-X$.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace The inputs (L-mul) and (L-rp) of \cref{p8:shl:sec}]\label{p8:sl:cor:inputs}
Let $[k':k]$ be prime. Then (L-mul) and (L-rp) of \cref{p8:shl:def:inputs} hold.
\end{corollary}
\begin{proof}
By \cref{p8:sl:lem:agree}, (L-mul) is \cref{p8:sl:thm:mul} for $Z=\N,\Z$, and (L-rp) is \cref{p8:sl:cor:rp} for $R=\Z$.
\end{proof}

\subsection{The norm character}\label{p8:sl:sec:norm}
\begin{proposition}[\NumberTag{ABS}\enspace Norm character]\label{p8:sl:prop:normchar}
Let $k\subseteq k'$ be finite fields, $\Gamma=\mathrm{Gal}(k'/k)$, $S$ a finite monoid, $\alpha\colon\Gamma\to\mathrm{Aut}(S^\times)$ a homomorphism and $\nu\colon S\to\C$ a homomorphism of monoids. Let
$\vartheta(u,\tau)=\prod_{\tau'\in\Gamma}\nu(\alpha_{\tau'}(u))$ on $S^\times\rtimes_\alpha\Gamma$. Then \textup{(a)} $\vartheta$ is a character; \textup{(b)} for every $\sigma$ with $k'^\sigma=k$, $\vartheta$
descends on the coset of $\sigma$ along $u\mapsto(u,1)$ to $u\mapsto\nu(u)$: $\vartheta(s)=\nu(u)$ whenever $\pi(s)=\sigma$ and $s^{\slord(\sigma)}=(u,1)$.
\end{proposition}
\begin{proof}
(a) $\vartheta$ is a homomorphism to $\C^\times$ ($\nu(u)\nu(u^{-1})=1$), as $\tau'\mapsto\tau'\tau$ permutes $\Gamma$:
\[\vartheta((u,\tau)(v,\tau''))=\prod_{\tau'}\nu(\alpha_{\tau'}(u))\,\nu(\alpha_{\tau'\tau}(v))=\vartheta(u,\tau)\,\vartheta(v,\tau'').\]
(b) $\sigma$ generates $\Gamma$ (\S\ref{p8:sl:sec:exist}), so $l\mapsto\sigma^l$ is a bijection $\{0,\dots,\slord-1\}\to\Gamma$. If $s=(w,\sigma)$ and $s^{\slord}=(u,1)$, then
$u=w\,\alpha_\sigma(w)\cdots\alpha_\sigma^{\slord-1}(w)$ by \eqref{p8:sl:eq:pow}, and $\nu(u)=\prod_{l<\slord}\nu(\alpha_{\sigma^l}(w))=\vartheta(s)$.
\end{proof}

\begin{remark}[Statements used in \cref{p8:st4:sec}]\label{p8:sl:rem:H4}
The formal proof's torus-induced descent uses, from this text: \cref{p8:sl:prop:frob}(c) for $Z=\N$ (the induced function is a character); \cref{p8:sl:thm:induce} twice, over
$k$ with the root choices of \cref{p8:sl:cor:rootGL} (for $\GL_m(k)$) and of \cref{p8:sl:thm:root} (for $S=k'\otimes_kL$, $\tau=\sigma\otimes1$, $G=L^\times$, $j=1\otimes\cdot$; H4 must verify the
fixed-unit condition), and over $k'$ ($\sigma=1$) with \cref{p8:sl:lem:trivroot} for $(k'\otimes L)^\times\rtimes\Gamma$
and for $\slE_m$ (or \cref{p8:sl:cor:rootGL} with $k_0=k'$); \cref{p8:sl:prop:normchar} with $S=k'\otimes_kL$ (multiplicatively) and $\nu=\eta\circ\varphi_0$;
\cref{p8:sl:lem:first}(b),(c),(d),(e) and (h),(j); \cref{p8:sl:thm:mul,p8:sl:thm:mu}; and \cref{p8:sl:lem:low}(a),(b) (the recursion for the Brauer lift). In \cref{p8:sl:thm:induce} the map
$\rho_0$ need not be a homomorphism and $\pi\rho$ need not be onto.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:sl:rem:corr}
For \cref{p8:sl:lem:norm}, the formal proof uses a Hilbert--90 count for tame actions on finite or profinite rings; this text proves the finite-algebra case needed for the root choice. The statement of \cref{p8:sl:thm:root} retains the strength used in the formal proof. The proof of \cref{p8:sl:lem:flag}(b) counts flags instead of inducting on levels. In \cref{p8:sl:thm:mul}, this text places the first factor on the stable subspace, avoiding the commutativity used by the formal proof.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lbF}{\mathbb F}
\providecommand{\lbFb}{\overline{\mathbb F}}
\providecommand{\lbH}{\mathcal H}
\providecommand{\lbst}{\star}
\providecommand{\lbone}{\mathbb 1}
\newcommand{\sgHom}{\operatorname{Hom}}
\newcommand{\sgEnd}{\operatorname{End}}
\newcommand{\sgch}{\operatorname{ch}}
\newcommand{\sgD}{\Delta}
\newcommand{\sgpair}[2]{\langle #1,#2\rangle}
\newcommand{\sgmean}{\operatorname*{mean}}
\newcommand{\sgpr}{\mathrm{pr}}

\section{Level places: the Green side of the Shintani lift in the lift algebra}\label{p8:sg:sec}

This section supplies the Green identities used in \cref{p8:st4:sec}. The two inputs of \cref{p8:shl:def:inputs}, in the formal proof's full strength: (Cu-blk), the formal proof's block average of $B\cdot\mu$ (\cref{p8:sg:thm:blk}), and (Cu-tor), the formal proof's pairing of $C_\eta$ with $B\cdot\mu$ as a mean over the units of a field (\cref{p8:sg:thm:tor}, for every field $K$ over the base field; \cref{p8:shl:sec} states the case $K=\lbFb$). With them, everything they rest on that \cref{p8:lb:sec} does not contain: Mackey's formula for block averages (\cref{p8:sg:prop:mackey}); Crapo's complementation lemma and ``$\mu(g)\ne0\Rightarrow g$ semisimple'' (\cref{p8:sg:lem:crapo,p8:sg:prop:ss}); the block average of $\mu$ (\cref{p8:sg:lem:dmu}); cuspidality of $C_\eta$ and the support of cuspidal functions (\cref{p8:sg:prop:cusp,p8:sg:prop:supp}); the values of $\mu$ and $C_\eta$ at multiplication by a field generator (\cref{p8:sg:prop:values,p8:sg:cor:prod}); the induced form of $C_\eta\cdot\mu$ (\cref{p8:sg:lem:induced}). Also delivered for \cref{p8:st4:sec} and for later use: commutativity of the formal proof's product and $C_\eta\lbst\lbone=-\beta_\eta$ (\cref{p8:sg:lem:comm,p8:sg:cor:cone}), $\mu$ is integer valued (\cref{p8:sg:lem:real}), the dependence of $C_\eta(g)$ on $\eta$ (\cref{p8:sg:prop:orbit}), and the form of (Cu-tor) used in \cref{p8:st4:sec} (\cref{p8:sg:cor:tor}). The inputs (Cu-blk) and (Cu-tor) are used in \cref{p8:shl:sec}; \cref{p8:sg:cor:tor,p8:sg:cor:cone,p8:sg:lem:basic} supply \cref{p8:st4:sec}.

\phantomsection\label{p8:sg:sec:intro}
The Shintani lift of a label character (\cref{p8:shl:sec}) pairs the label character $\Xi_c$ over the larger field with functions of the form $B\cdot\mu$, and needs this pairing as
a mean over the units of a product of fields. The formal proof reduces it, one irreducible factor at a time, to two identities in its algebra $\lbH$ of functions on similarity
classes: the average of $B\cdot\mu$ over the block upper triangular matrices with given diagonal blocks is $\mu(a)\mu(b)B(a\oplus b)$ (Cu-blk), and the pairing of the
cuspidal function $C_\eta$ with $B\cdot\mu$ on $\GL_{[L:k]}(k)$ is the mean over $z\in L^\times$ of $\overline{\eta(z)}B(m_z)$ (Cu-tor). Both are statements about the inverse
$\mu$ of $\lbone$. The key facts are: $\mu$ is a Möbius function on the lattice of stable subspaces, so it vanishes off semisimple classes (Crapo's complementation
argument); block averages are multiplicative (Mackey's formula), so the block average of $\mu$ is $\mu\otimes\mu$ and $C_\eta$ is cuspidal; a cuspidal function
vanishes off classes whose characteristic polynomial is a power of one irreducible polynomial; together, $C_\eta\cdot\mu$ is supported on the classes of
multiplications by field elements, where $\mu$ and $C_\eta$ are computed from one polynomial identity. Then $C_\eta\cdot\mu$ is the function induced from the
torus $L^\times$, and (Cu-tor) is Frobenius reciprocity written out. Nothing here uses Green's paper; the comparison with Green's characters is \cref{p8:lb:sec}.

\subsection{Setting}\label{p8:sg:sec:setting}
$k=\lbF$ is a finite field with $q$ elements. We use \cref{p8:lb:sec} pairs $(V,g)$, restrictions $g_W$ and quotients $g^W$, the space $\lbH=\lbH(k)$ of functions on classes of
pairs, the product $\lbst$, the unit $\delta$, the constant function $\lbone$, its two-sided inverse $\mu$ and the pointwise product $F\cdot G$ (\cref{p8:lb:def:R},
\cref{p8:lb:lem:hall}). For $F\in\lbH$ we write $F(g)$ or $F(V,g)$ for the value at the class of $(V,g)$, and for $g\in\GL_n(k)$ the value at the class of $(k^n,g)$.
For a finite non-empty set $X$ and $f\colon X\to\C$, $\sgmean_{x\in X}f(x)=\frac1{\#X}\sum_{x\in X}f(x)$. $\sgch_g\in k[X]$ is the characteristic polynomial of $g$
($\sgch_g=1$ if $V=0$); for $z$ in a finite extension of $k$, $m_z$ is multiplication by $z$.

\begin{definition}[the formal proof's further objects]\label{p8:sg:def:objects}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Let $K$ be a field which is a $k$-algebra, and $\eta\colon K\to\C$ any function. $\beta^K_\eta(V,g)=\sum_\alpha\eta(\alpha)$, the sum over the roots $\alpha\in K$ of
$\sgch_g$, counted with multiplicity (roots of $\sgch_g$ outside $K$ do not occur), and $C^K_\eta=(\beta^K_\eta\cdot\mu)\lbst\lbone$. We omit $K$ when it is fixed. For
$K=\lbFb$ these are \cref{p8:lb:sec} $\beta_\eta$, $C_\eta$ (\cref{p8:lb:def:R}(b)).
\item For pairs $(V,a)$, $(V',b)$ and $x\in\sgHom_k(V',V)$, $T^{a,b}_x$ is the endomorphism $(w,v)\mapsto(bw,\,xw+av)$ of $V'\times V$; in a basis of $V$ followed by one of
$V'$ its matrix is $\begin{psmallmatrix}a&x\\0&b\end{psmallmatrix}$. We write $b\times a=T^{a,b}_0$; its class is that of $(V,a)\oplus(V',b)$. The \emph{block average} of $F\in\lbH$ is
$\sgD_F(a,b)=\sgmean_{x\in\sgHom_k(V',V)}F(V'\times V,T^{a,b}_x)$. $F$ is \emph{cuspidal} if $\sgD_F(a,b)=0$ whenever $\dim V\ge1$ and $\dim V'\ge1$.
\item For $F,H\in\lbH$ and $n\ge0$: $\sgpair FH_n=\sgmean_{g\in\GL_n(k)}\overline{F(g)}\,H(g)$ ($\GL_0(k)=\{1\}$).
\item An endomorphism $g$ of $V$ is \emph{semisimple} if every $g$-stable subspace of $V$ has a $g$-stable complement.
\end{enumerate}
\end{definition}
The formal proof defines $\sgD_F$ on classes through chosen representatives; by \cref{p8:sg:lem:basic}(a) the value does not depend on them, so (b) is its block average.
The formal proof uses semisimplicity to obtain stable complements and a squarefree minimal polynomial; for the second \TheDocument{} uses \cref{p8:sg:lem:sspow} instead.

\begin{lemma}[\NumberTag{ABS}\enspace Elementary facts]\label{p8:sg:lem:basic}
Let $(V,g)$ be a pair and $F,G\in\lbH$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $e\colon V\to V_1$ and $f\colon V'\to V'_1$ are isomorphisms with $ea=a_1e$ and $fb=b_1f$, then $\sgD_F(a,b)=\sgD_F(a_1,b_1)$.
\item For every $k$-space $V$ of dimension $n$, $\sgpair FH_n=\sgmean_{g\in\GL(V)}\overline{F(V,g)}H(V,g)$.
\item For a $g$-stable $X$, the $g_X$-stable subspaces of $X$ are the $g$-stable $U\subseteq X$, with $(g_X)_U=g_U$. For a $g$-stable $U$, $W\mapsto W/U$ is a bijection from the
$g$-stable $W\supseteq U$ onto the $g^U$-stable subspaces of $V/U$, and $(g^U)^{W/U}\cong g^W$. An isomorphism of pairs $(V,g)\to(V_1,g_1)$ maps stable subspaces bijectively to
stable subspaces, with isomorphic restrictions and quotients.
\item $\sum_{U}\mu(g_U)=\delta(g_X)$, the sum over the $g$-stable $U\subseteq X$, for each $g$-stable $X$; and $\sum_W\mu(g^W)=\delta(g^U)$, the sum over the $g$-stable
$W\supseteq U$, for each $g$-stable $U$. In particular $\mu(V,g)=1$ if $V=0$.
\item If $F$ vanishes on classes of dimension $<m$ and $G$ on classes of dimension $<m'$, then $F\lbst G$ vanishes on classes of dimension $<m+m'$. $\delta-\lbone$ vanishes in
dimension $0$, so $(\delta-\lbone)^{\lbst m}$ vanishes in dimensions $<m$.
\item For a $g$-stable $W$, $\sgch_g=\sgch_{g_W}\sgch_{g^W}$; hence $\beta^K_\eta(g)=\beta^K_\eta(g_W)+\beta^K_\eta(g^W)$, and $\beta^K_\eta=0$ in dimension~$0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $x\mapsto exf^{-1}$ is a bijection $\sgHom(V',V)\to\sgHom(V'_1,V_1)$, and $f\times e$ conjugates $T^{a,b}_x$ to $T^{a_1,b_1}_{exf^{-1}}$:
$(f\times e)T^{a,b}_x(w,v)=(fbw,\,exw+eav)=(b_1fw,\,(exf^{-1})(fw)+a_1ev)$. So the two means have the same terms.
(b) An isomorphism $k^n\to V$ conjugates $\GL_n(k)$ bijectively onto $\GL(V)$ and preserves classes.
(c) The first two statements are the definitions and the correspondence and third isomorphism theorems ($(V/U)/(W/U)\cong V/W$ compatibly with the induced maps); the
third is clear.
(d) By (c), the left sides are $(\mu\lbst\lbone)(g_X)$ and $(\lbone\lbst\mu)(g^U)$, which are $\delta(g_X)$, $\delta(g^U)$ (\cref{p8:lb:lem:hall}(b)). For $V=0$ the only stable
subspace is $0$, and $\mu(0)=\delta(0)=1$.
(e) In $(F\lbst G)(g)=\sum_WF(g_W)G(g^W)$ with $\dim V<m+m'$, either $\dim W<m$ or $\dim V/W<m'$. $(\delta-\lbone)(0)=1-1=0$; induction on $m$.
(f) In a basis of $W$ extended to one of $V$ the matrix of $g$ is block upper triangular with diagonal blocks $g_W$ and $g^W$ (C1). The roots in $K$ of a product of two
non-zero polynomials, with multiplicity, are those of the factors together. In dimension $0$, $\sgch=1$ has no roots.
\end{proof}

\begin{lemma}[\NumberTag{AUT}\,\NumberTag{AN}\enspace The cuspidal function for any $K$]\label{p8:sg:lem:cuspK}
For every field $K$ over $k$ and $\eta\colon K\to\C$, $C^K_\eta=-\mu\lbst\beta^K_\eta$.
\end{lemma}
\begin{proof}
The proof of \cref{p8:lb:lem:cusp} uses only that $\beta$ is additive on stable subspaces and vanishes in dimension $0$; both hold for $\beta^K_\eta$ by
\cref{p8:sg:lem:basic}(f).
\end{proof}

\subsection{Commutativity, and \texorpdfstring{$C_\eta\lbst\lbone$}{C\_eta * 1}}\label{p8:sg:sec:comm}

\begin{lemma}[\AnalysisTag{REP}\enspace Commutativity]\label{p8:sg:lem:comm}
For $F,G\in\lbH$, $F\lbst G=G\lbst F$.
\end{lemma}
\begin{proof}
Let $(V,g)$ be a pair, $V^*$ the dual space and $g^*f=f\circ g$ the transpose. (i) $(V,g)\cong(V^*,g^*)$: in a basis and its dual basis the matrix of $g^*$ is the transpose of
that of $g$ (C2). (ii) For a subspace $W\subseteq V$ let $W^\circ\subseteq V^*$ be its annihilator; $W\mapsto W^\circ$ is a bijection from the subspaces of $V$ onto those of $V^*$, with
$(W^\circ)^\circ=W$ under $V=V^{**}$. If $gW\subseteq W$ and $f\in W^\circ$, then $g^*f=f\circ g$ vanishes on $W$; conversely if $g^*W^\circ\subseteq W^\circ$ then, applying this to
$g^*$ and $W^\circ$ and using $g^{**}=g$, $gW\subseteq W$. So $W\mapsto W^\circ$ is a bijection of the $g$-stable subspaces onto the $g^*$-stable ones. (iii) Let $W$ be $g$-stable.
The map $\pi^*\colon(V/W)^*\to V^*$, $f\mapsto f\circ\pi$, is injective with image $W^\circ$ and $g^*\pi^*=\pi^*(g^W)^*$; so $(g^*)_{W^\circ}\cong(g^W)^*$. The restriction
$r\colon V^*\to W^*$ is onto with kernel $W^\circ$ and $rg^*=(g_W)^*r$; so $(g^*)^{W^\circ}\cong(g_W)^*$. Hence, using (i) for $g$, $g_W$, $g^W$:
\begin{align*}
(G\lbst F)(g)&=(G\lbst F)(g^*)=\sum_{W}G\bigl((g^*)_{W^\circ}\bigr)F\bigl((g^*)^{W^\circ}\bigr)\\
&=\sum_WG\bigl((g^W)^*\bigr)F\bigl((g_W)^*\bigr)=\sum_WF(g_W)G(g^W)=(F\lbst G)(g),
\end{align*}
the sums over the $g$-stable $W$.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\enspace $C_\eta$ and $\lbone$]\label{p8:sg:cor:cone}
For every $K$ and $\eta\colon K\to\C$:
\textup{(a)} $C_\eta\lbst\lbone=-\beta_\eta$;
\textup{(b)} $C_\eta=-\mu\lbst\beta_\eta=-\beta_\eta\lbst\mu$;
\textup{(c)} $C_\eta(V,g)=0$ if $\dim V=0$.
\end{corollary}
\begin{proof}
(b) is \cref{p8:sg:lem:cuspK} with \cref{p8:sg:lem:comm}. (a) By (b), associativity (\cref{p8:lb:lem:hall}(a)) and $\mu\lbst\lbone=\delta$:
$C_\eta\lbst\lbone=-(\beta_\eta\lbst\mu)\lbst\lbone=-\beta_\eta\lbst\delta=-\beta_\eta$. (c) For $V=0$ the only stable subspace is $0$, and
$C_\eta(0)=\beta_\eta(0)\mu(0)\cdot1=0$ (\cref{p8:sg:lem:basic}(f)).
\end{proof}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace $\mu$ is integer valued]\label{p8:sg:lem:real}
$\mu$ takes values in $\Z$; in particular $\overline{\mu(c)}=\mu(c)$ for every class $c$.
\end{lemma}
\begin{proof}
By \cref{p8:lb:lem:hall}(b), $\mu(0)=1$ and $\mu(V,g)=-\sum_{W\ne V}\mu(g_W)$ (stable $W$); induction on $\dim V$.
\end{proof}

\subsection{Crapo's lemma and semisimplicity}\label{p8:sg:sec:crapo}

\begin{lemma}[\CombinatoricsTag{COMB}\enspace Crapo's complementation lemma, the formal proof's form]\label{p8:sg:lem:crapo}
Let $\Lambda$ be a finite modular lattice with least element $\bot$ and greatest element $\top$, and $m\colon\Lambda\to\C$ a function with $\sum_{U\le X}m(U)=0$ for every $X\ne\bot$ and
$m(\top)\ne0$. Then every $W\in\Lambda$ has a complement: some $C\in\Lambda$ with $W\wedge C=\bot$ and $W\vee C=\top$.
\end{lemma}
\begin{proof}
Let $C$ be maximal among the elements with $W\wedge C=\bot$ (it exists: $\bot$ is one, and $\Lambda$ is finite). Suppose $W\vee C\ne\top$. We show, by induction along the finite
partial order, that $m(U)=0$ for every $U$ with $U\not\le W\vee C$; for $U=\top$ this contradicts $m(\top)\ne0$.

Let $U\not\le W\vee C$, and assume $m(A)=0$ for all $A<U$ with $A\not\le W\vee C$. Put $M=U\wedge(W\vee C)$. First, $M\ne\bot$. Otherwise let $y=W\wedge(C\vee U)$. Then
$y\vee C\le(W\vee C)\wedge(C\vee U)$, and by modularity ($C\le W\vee C$) $(C\vee U)\wedge(W\vee C)=C\vee(U\wedge(W\vee C))=C\vee\bot=C$; so $y\le C$, and $y\le W\wedge C=\bot$. Thus
$W\wedge(C\vee U)=\bot$ with $C\le C\vee U$, and maximality of $C$ gives $C\vee U=C$, i.e.\ $U\le C\le W\vee C$, a contradiction. Hence $M\ne\bot$, and $U\ne\bot$ as $M\le U$. By
hypothesis $\sum_{A\le U}m(A)=0=\sum_{A\le M}m(A)$, so $\sum m(A)=0$ over the $A\le U$ with $A\not\le M$. For such $A$, $A\not\le W\vee C$ (otherwise $A\le U\wedge(W\vee C)=M$); so
$m(A)=0$ for $A<U$ by the induction hypothesis, while $A=U$ occurs ($U\not\le M$, as $M\le W\vee C$). Hence $m(U)=0$.
\end{proof}

\begin{proposition}[\NumberTag{LIN}\enspace $\mu(g)\ne0$ forces semisimplicity]\label{p8:sg:prop:ss}
If $\mu(V,g)\ne0$, then $g$ is semisimple.
\end{proposition}
\begin{proof}
Let $\Lambda$ be the set of $g$-stable subspaces of $V$, ordered by inclusion; it is finite and closed under $\cap$ and $+$, so a lattice with $\bot=0$, $\top=V$. It is modular:
for subspaces $C\subseteq Z$ and $U$, $(C+U)\cap Z=C+(U\cap Z)$ (if $c+u\in Z$ with $c\in C\subseteq Z$, then $u\in Z$). Put $m(U)=\mu(g_U)$. For $X\ne0$ in $\Lambda$,
$\sum_{U\subseteq X}m(U)=\delta(g_X)=0$ (\cref{p8:sg:lem:basic}(d)), and $m(V)=\mu(g)\ne0$. By \cref{p8:sg:lem:crapo} every $W\in\Lambda$ has a complement $C\in\Lambda$:
$W\cap C=0$, $W+C=V$, $C$ stable.
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Semisimple and primary]\label{p8:sg:lem:sspow}
Let $g$ be semisimple with $\sgch_g=P^j$, $P\in k[X]$ irreducible. Then $P(g)=0$.
\end{lemma}
\begin{proof}
$U=\ker P(g)$ is $g$-stable; let $C$ be a $g$-stable complement. If $C\ne0$, then $\sgch_{g_C}$ divides $P^j$ (\cref{p8:sg:lem:basic}(f)) and has positive degree, so it is
$uP^i$ with $i\ge1$, $u\in k^\times$; by Cayley--Hamilton (C1) $P(g_C)^i=0$, so $P(g_C)$ is not injective on $C\ne0$: some $0\ne v\in C$ has $P(g)v=0$, i.e.\ $v\in U\cap C=0$, a
contradiction. So $C=0$ and $U=V$.
\end{proof}

\subsection{Mackey's formula}\label{p8:sg:sec:mackey}
For $F\in\lbH$ and a class $c$, $\sgD_F(c,\cdot)$ is the element $c'\mapsto\sgD_F(c,c')$ of $\lbH$ (\cref{p8:sg:lem:basic}(a)).

\begin{proposition}[\AnalysisTag{REP}\enspace Mackey's formula]\label{p8:sg:prop:mackey}
For $F,H\in\lbH$ and pairs $(V,a)$, $(V',b)$,
\[
\sgD_{F\lbst H}(a,b)=\sum_A\bigl(\sgD_F(a_A,\cdot)\lbst\sgD_H(a^A,\cdot)\bigr)(b)=\sum_A\sum_B\sgD_F(a_A,b_B)\,\sgD_H(a^A,b^B),
\]
the sums over the $a$-stable $A\subseteq V$ and the $b$-stable $B\subseteq V'$.
\end{proposition}
\begin{proof}
The two right sides agree by the definition of $\lbst$. Write $\mathcal X=\sgHom_k(V',V)$ and $T_x=T^{a,b}_x$. For an $a$-stable $A$ and a $b$-stable $B$ let
$S(A,B)=\{y\in\mathcal X:\ y(B)\subseteq A\}$, a subspace; for $s\in\mathcal X$ let
\[
U(A,B,s)=\{(w,v)\in V'\times V:\ w\in B,\ v+s(w)\in A\},\qquad \Phi_s(w,v)=(w,\,v+s(w)).
\]
$\Phi_s$ is a linear automorphism of $V'\times V$ with $\Phi_s(U(A,B,s))=B\times A$. For $t\in S(A,B)$: $at-tb\in S(A,B)$ (as $aA\subseteq A$, $bB\subseteq B$), and
$U(A,B,s+t)=U(A,B,s)$ (for $w\in B$, $(s+t)(w)-s(w)\in A$).

\emph{Step 1: the stable subspaces.} (i) $U(A,B,s)$ is $T_x$-stable iff $x-(as-sb)\in S(A,B)$. Indeed, if $y=x-(as-sb)\in S(A,B)$ and $(w,v)\in U(A,B,s)$, then
$T_x(w,v)=(bw,xw+av)$ with $bw\in B$ and $xw+av+s(bw)=a(v+sw)+yw\in A$. Conversely, if $U(A,B,s)$ is $T_x$-stable and $w\in B$, then $(w,-sw)\in U(A,B,s)$, hence
$T_x(w,-sw)=(bw,xw-asw)\in U(A,B,s)$, i.e.\ $xw-asw+sbw\in A$. (ii) Every $T_x$-stable $U$ is $U(A,B,s)$ for exactly one pair $(A,B)$ and one class $s+S(A,B)$. Existence:
put $A=\{v:(0,v)\in U\}$ and $B=\sgpr_1(U)$; $A$ is $a$-stable since $T_x(0,v)=(0,av)$, and $B$ is $b$-stable since $\sgpr_1T_x=b\,\sgpr_1$. As $\sgpr_1\colon U\to B$ is onto, there is a linear
$t\colon B\to U$ with $\sgpr_1t=\mathrm{id}_B$; write $t(w)=(w,-s_0(w))$ and extend $s_0\colon B\to V$ linearly to $s\in\mathcal X$. If $(w,v)\in U$, then $w\in B$ and
$(w,v)-t(w)=(0,v+sw)\in U$, so $v+sw\in A$; if $w\in B$ and $v+sw\in A$, then $(w,v)=t(w)+(0,v+sw)\in U$. So $U=U(A,B,s)$. Uniqueness: $U(A,B,s)$ determines
$A=\{v:(0,v)\in U(A,B,s)\}$ and $B=\sgpr_1U(A,B,s)$ (it contains $(w,-sw)$ for $w\in B$); and if $U(A,B,s)=U(A,B,s')$, then for $w\in B$, $(w,-sw)\in U(A,B,s')$ gives
$(s'-s)(w)\in A$, i.e.\ $s'-s\in S(A,B)$.

\emph{Step 2: the classes.} Let $U=U(A,B,s)$ be $T_x$-stable and $y=x-(as-sb)$. Then $\Phi_sT_x\Phi_s^{-1}=T_y$:
$\Phi_sT_x\Phi_s^{-1}(w,v)=\Phi_s(bw,\,xw+av-asw)=(bw,\,xw+av-asw+sbw)=T_y(w,v)$. As $\Phi_s(U)=B\times A$, \cref{p8:sg:lem:basic}(c) gives $(T_x)_U\cong(T_y)_{B\times A}$ and
$(T_x)^U\cong(T_y)^{B\times A}$. On $B\times A$, $T_y(w,v)=(b_Bw,\,y'w+a_Av)$ with $y'=y|_B\colon B\to A$: this is $T^{a_A,b_B}_{y'}$. On $(V'\times V)/(B\times A)=(V'/B)\times(V/A)$ the
induced map is $(\bar w,\bar v)\mapsto(b^B\bar w,\ \bar y\bar w+a^A\bar v)$, with $\bar y\colon V'/B\to V/A$ induced by $y$: this is $T^{a^A,b^B}_{\bar y}$.

\emph{Step 3: counting.} Fix for each $(A,B)$ a set $\mathcal R(A,B)$ of representatives of $\mathcal X/S(A,B)$. By Step~1, $(A,B,s,y)\mapsto(x,U)=(as-sb+y,\,U(A,B,s))$, with $s\in\mathcal R(A,B)$
and $y\in S(A,B)$, is a bijection onto the pairs ($x\in\mathcal X$, $U$ a $T_x$-stable subspace): it lands there by (i); by (ii) $U$ determines $(A,B,s)$, and then
$y=x-(as-sb)$. By Step~2,
\[
\#\mathcal X\cdot\sgD_{F\lbst H}(a,b)=\sum_x\sum_UF((T_x)_U)H((T_x)^U)=\sum_{A,B}\frac{\#\mathcal X}{\#S(A,B)}\sum_{y\in S(A,B)}F\bigl(T^{a_A,b_B}_{y|_B}\bigr)\,H\bigl(T^{a^A,b^B}_{\bar y}\bigr).
\]
The linear map $\rho\colon S(A,B)\to\sgHom(B,A)\times\sgHom(V'/B,V/A)$, $y\mapsto(y|_B,\bar y)$, is onto: given $(\alpha,\beta)$, extend $\alpha$ by $0$ on a complement of $B$ to
$\tilde\alpha\colon V'\to A$, lift $\beta$ to $\tilde\beta\colon V'/B\to V$ (compose with a linear section of $V\to V/A$), and put $y=\tilde\alpha+\tilde\beta\circ\pi_B$; then
$y(w)=\alpha(w)\in A$ for $w\in B$, and $\bar y=\beta$ since $\tilde\alpha$ takes values in $A$. So every fibre of $\rho$ has $\#S(A,B)/(\#\sgHom(B,A)\,\#\sgHom(V'/B,V/A))$ elements,
and the inner sum is $\#S(A,B)\,\sgD_F(a_A,b_B)\,\sgD_H(a^A,b^B)$. Dividing by $\#\mathcal X$ gives the formula.
\end{proof}

\subsection{The block average of \texorpdfstring{$B\cdot\mu$}{B mu}}\label{p8:sg:sec:blk}

\begin{lemma}[\AnalysisTag{REP}\enspace Block average of $\mu$]\label{p8:sg:lem:dmu}
For all pairs $(V,a)$, $(V',b)$: $\sgD_\mu(a,b)=\mu(a)\mu(b)$.
\end{lemma}
\begin{proof}
$\sgD_\lbone=1$ and $\sgD_\delta(a,b)=\delta(a)\delta(b)$ ($\dim(V'\times V)=0$ iff both dimensions are $0$). Mackey's formula for $\mu\lbst\lbone=\delta$ gives
$\sum_{A,B}\sgD_\mu(a_A,b_B)=\delta(a)\delta(b)$, and by \cref{p8:sg:lem:basic}(d) also $\sum_{A,B}\mu(a_A)\mu(b_B)=\delta(a)\delta(b)$. So $D(a,b)=\sgD_\mu(a,b)-\mu(a)\mu(b)$, a
function of the two classes (\cref{p8:sg:lem:basic}(a)), satisfies $\sum_{A,B}D(a_A,b_B)=0$ for all $a,b$. By induction on $\dim V+\dim V'$: the term $(A,B)=(V,V')$ is $D(a,b)$,
and every other term has $\dim A+\dim B<\dim V+\dim V'$ and vanishes by induction. So $D(a,b)=0$.
\end{proof}

\begin{theorem}[\NumberTag{LIN}\enspace (Cu-blk)]\label{p8:sg:thm:blk}
For every $B\in\lbH$ and all pairs $(V,a)$, $(V',b)$ \textup{(}of any dimensions\textup{)}:
\[
\sgD_{B\cdot\mu}(a,b)=\mu(a)\,\mu(b)\,B(V'\times V,\,b\times a).
\]
In matrix form: for endomorphisms $a$ of $k^f$, $b$ of $k^n$ and $T_x=\begin{psmallmatrix}a&x\\0&b\end{psmallmatrix}$,
\[
\frac1{\#M_{f\times n}(k)}\sum_{x\in M_{f\times n}(k)}\mu(T_x)B(T_x)=\mu(a)\mu(b)B(a\oplus b).
\]
\end{theorem}
\begin{proof}
$\sgD_{B\cdot\mu}(a,b)=\sgmean_xB(T_x)\mu(T_x)$ with $T_x=T^{a,b}_x$. We show $B(T_x)\mu(T_x)=B(b\times a)\mu(T_x)$ for each $x$; then
$\sgD_{B\cdot\mu}(a,b)=B(b\times a)\sgD_\mu(a,b)=\mu(a)\mu(b)B(b\times a)$ by \cref{p8:sg:lem:dmu}. Let $\mu(T_x)\ne0$. By \cref{p8:sg:prop:ss} the $T_x$-stable subspace $0\times V$ has a
$T_x$-stable complement $C'$. Then $V'\times V=C'\oplus(0\times V)$ with both summands stable, so $(V'\times V,T_x)\cong(C',(T_x)_{C'})\oplus(0\times V,(T_x)_{0\times V})$. Now
$v\mapsto(0,v)$ identifies $(V,a)$ with $(0\times V,(T_x)_{0\times V})$; and $\sgpr_1\colon C'\to V'$ is injective ($C'\cap(0\times V)=0$), hence bijective ($\dim C'=\dim V'$), with
$\sgpr_1T_x=b\,\sgpr_1$, so $(C',(T_x)_{C'})\cong(V',b)$. Hence $(V'\times V,T_x)\cong(V',b)\oplus(V,a)\cong(V'\times V,b\times a)$, and $B(T_x)=B(b\times a)$. The matrix form is the
case $V=k^f$, $V'=k^n$ in the basis of \cref{p8:sg:def:objects}(b) (the class of $b\times a$ is that of $a\oplus b$).
\end{proof}

\begin{remark}[The two forms of (Cu-blk)]\label{p8:sg:rem:blkforms}
The formal proof states the identity for classes $a$, $b$ (through chosen representatives) and writes the block diagonal class as that of $b\times a$ on $k^{\dim b}\times k^{\dim a}$; \cref{p8:shl:sec}
(Cu-blk) (\cref{p8:shl:def:inputs}) states it for matrices $a$, $b$ and $T_x=\begin{psmallmatrix}a&x\\0&b\end{psmallmatrix}$ with $B(a\oplus b)$. By \cref{p8:sg:lem:basic}(a) and
\cref{p8:sg:def:objects}(b) these are the same statement.
\end{remark}

\subsection{Cuspidal functions}\label{p8:sg:sec:cusp}

\begin{proposition}[\NumberTag{AUT}\enspace $C_\eta$ is cuspidal]\label{p8:sg:prop:cusp}
For every $K$ and $\eta\colon K\to\C$, $C_\eta$ is cuspidal.
\end{proposition}
\begin{proof}
Let $\dim V,\dim V'\ge1$. By Mackey's formula, $\sgD_\lbone=1$ and \cref{p8:sg:thm:blk} with $B=\beta_\eta$,
\begin{align*}
\sgD_{C_\eta}(a,b)&=\sum_{A,B}\sgD_{\beta_\eta\cdot\mu}(a_A,b_B)=\sum_{A,B}\mu(a_A)\mu(b_B)\bigl(\beta_\eta(a_A)+\beta_\eta(b_B)\bigr)\\
&=\Bigl(\sum_A\mu(a_A)\beta_\eta(a_A)\Bigr)\delta(b)+\delta(a)\Bigl(\sum_B\mu(b_B)\beta_\eta(b_B)\Bigr)=0,
\end{align*}
using $\beta_\eta(b_B\times a_A)=\beta_\eta(a_A)+\beta_\eta(b_B)$ (\cref{p8:sg:lem:basic}(f)), $\sum_A\mu(a_A)=\delta(a)=0$ and $\sum_B\mu(b_B)=\delta(b)=0$ (\cref{p8:sg:lem:basic}(d)).
\end{proof}

\begin{lemma}[\AnalysisTag{REP}\enspace Nilpotent $P(g)$]\label{p8:sg:lem:nilp}
If $P\in k[X]$ is monic irreducible and $P(g)$ is nilpotent, then $\sgch_g=P^{\dim V/\deg P}$.
\end{lemma}
\begin{proof}
If $P(g)^N=0$, the minimal polynomial of $g$ divides $P^N$, so its only irreducible factor is $P$; by (C1) so is that of $\sgch_g$, which is monic of degree $\dim V$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace Support of cuspidal functions]\label{p8:sg:prop:supp}
Let $F\in\lbH$ be cuspidal and $F(V,g)\ne0$. Then $\sgch_g=P^j$ for some irreducible $P\in k[X]$ and some $j\ge0$.
\end{proposition}
\begin{proof}
If $V=0$, $\sgch_g=1=X^0$. Let $\dim V\ge1$ and let $P$ be a monic irreducible factor of $\sgch_g$, $h=P(g)$. $h$ is not invertible: by (C1) $P$ divides the minimal polynomial
$m_g=PP_1$, and $h$ invertible would give $P_1(g)=0$ with $\deg P_1<\deg m_g$. Let $N\ge\max(1,\dim V)$. The kernels $\ker h^i$ increase with $i$ and become constant from the first $i$
with $\ker h^i=\ker h^{i+1}$ on, which happens for some $i\le\dim V$; so $\ker h^N=\ker h^{2N}$. Hence $\ker h^N\cap\operatorname{im}h^N=0$ (if $v=h^Nu$ and $h^Nv=0$, then
$u\in\ker h^{2N}=\ker h^N$ and $v=0$), and by rank--nullity $V=C\oplus Y$ with $C=\ker h^N$, $Y=\operatorname{im}h^N$, both $g$-stable ($g$ commutes with $h$). $C\supseteq\ker h\ne0$.

\emph{Claim: for every $x\in\sgHom(V/C,C)$, $T^{g_C,g^C}_x$ is similar to $g$.} Put $a=g_C$, $b=g^C$. The Sylvester map $\Sigma\colon\sgHom(V/C,C)\to\sgHom(V/C,C)$, $y\mapsto ay-yb$, is
injective: if $ay=yb$, then $y\,P(b)^N=P(a)^N y=0$, as $P(a)^N=h^N|_C=0$; and $P(b)^N$ is onto $V/C$, since every class has a representative in $Y=h^N(V)$ and $P(b)^N(\bar u)=\overline{h^Nu}$;
so $y=0$. Hence $\Sigma$ is bijective. Given $x$, take $y$ with $ay-yb=x$ and $\Phi(w,v)=(w,v+yw)$ on $(V/C)\times C$; as in Step~2 of the proof of \cref{p8:sg:prop:mackey},
$\Phi T^{a,b}_x\Phi^{-1}=T^{a,b}_{x-(ay-yb)}=b\times a$. Finally $(V,g)\cong(C,a)\oplus(Y,g_Y)$ and the projection $Y\to V/C$ is an isomorphism intertwining $g_Y$ and $b$; so
$(V,g)\cong(V/C\times C,\,b\times a)$.

By the claim, $\sgD_F(g_C,g^C)=F(g)\ne0$. As $F$ is cuspidal and $\dim C\ge1$, $\dim V/C=0$: $C=V$, $h^N=0$, and \cref{p8:sg:lem:nilp} gives $\sgch_g=P^{\dim V/\deg P}$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Dependence of $C_\eta(g)$ on $\eta$]\label{p8:sg:prop:orbit}
Let $(V,g)$ be a pair, $d=\dim V$, $\eta,\eta'\colon K\to\C$ and $a\in\C$. Suppose that $a\,\eta(z)=\eta'(z)$ for every $z\in K$ such that the multiset of roots of $\sgch_g$ in $K$
\textup{(}with multiplicity\textup{)} equals the multiset $\{z^{q^i}:0\le i<d\}$ and $z^{q^d}=z$. Then $C_{\eta'}(g)=a\,C_\eta(g)$.
\end{proposition}
\begin{proof}
If $C_\vartheta(g)=0$ for every $\vartheta\colon K\to\C$, both sides vanish. Otherwise some $C_\vartheta(g)\ne0$, and by \cref{p8:sg:prop:cusp,p8:sg:prop:supp} $\sgch_g=P^j$ with $P$
irreducible; replacing $P$ by $P$ divided by its leading coefficient $u$ (then $u^j=1$ if $j\ge1$) we may take $P$ monic.
Some root of $\sgch_g$ lies in $K$: otherwise, as the roots of $\sgch_{g_W}$ are roots of $\sgch_g$ (\cref{p8:sg:lem:basic}(f)), every
$\beta_\vartheta(g_W)$ and hence $C_\vartheta(g)$ would vanish. Let $z\in K$ be any root of $\sgch_g$ (so $j\ge1$) and $e=\deg P$,
$d=je$. Then $k(z)\subseteq K$ has $q^e$ elements and $P=\prod_{i<e}(X-z^{q^i})$ with distinct roots (C3); so the roots of $\sgch_g$ in $K$ are the $z^{q^i}$, $i<e$, each with
multiplicity $j$, and since $i\mapsto z^{q^i}$ has period $e$, this is the multiset $\{z^{q^i}:i<d\}$; and $z^{q^d}=z$. So $\eta'=a\eta$ at every root of $\sgch_g$ in $K$. By definition
$C_{\vartheta}(g)=\sum_W\beta_{\vartheta}(g_W)\mu(g_W)$; the roots of $\sgch_{g_W}$ are roots of $\sgch_g$ (\cref{p8:sg:lem:basic}(f)), so $\beta_{\eta'}(g_W)=a\beta_\eta(g_W)$
for every $W$, and $C_{\eta'}(g)=aC_\eta(g)$.
\end{proof}

\subsection{Values at a field generator}\label{p8:sg:sec:values}
In this subsection $E\supseteq k$ is a finite field, $z\in E$ with $E=k[z]$, $Q=\#E$, $V$ a finite-dimensional $E$-space of dimension $d$, and $g=m_z$ on $V$, viewed as a $k$-linear
map. $N(X)=\prod_{i=0}^{d-1}(X-Q^i)\in\C[X]$, and for $\eta\colon K\to\C$, $s_\eta(z)=\sum_\alpha\eta(\alpha)$ over the roots $\alpha\in K$ of the minimal polynomial $P_z$ of $z$ over $k$, with
multiplicity.

\begin{lemma}[\AnalysisTag{REP}\enspace Order of $\GL_n$]\label{p8:sg:lem:card}
The order of $\GL_n(k)$ is given by:
\[
\#\GL_n(k)=\prod_{i=0}^{n-1}q^i(q^{i+1}-1).
\]
\end{lemma}
\begin{proof}
By (C4), $\#\GL_n(k)=\prod_{i<n}(q^n-q^i)=\prod_{i<n}q^i\cdot\prod_{i<n}(q^{n-i}-1)=\prod_{i<n}q^i\cdot\prod_{i<n}(q^{i+1}-1)$.
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace $\mu$ and $C_\eta$ at $m_z$]\label{p8:sg:prop:values}
$\mu(V,g)=N(0)$ and $C_\eta(V,g)=-s_\eta(z)\,N'(1)$.
\end{proposition}
\begin{proof}
A $k$-subspace stable under $z$ is stable under $k[z]=E$; so the $g$-stable subspaces are the $E$-subspaces. Let $M(X)=\sum_W\mu(g^W)X^{\dim_EW}$, the sum over the $E$-subspaces.
\emph{$M=N$.} The only $W$ with $\dim_EW\ge d$ is $V$, with $\mu(g^V)=\mu(0)=1$; so $M-N$ has degree $<d$. For $0\le j<d$,
\[
M(Q^j)=\sum_W\mu(g^W)\,\#W^j=\sum_{v\in V^j}\ \sum_{W\supseteq U_v}\mu(g^W)=\sum_{v\in V^j}\delta(g^{U_v})=0,
\]
where $U_v$ is the $E$-span of $v=(v_1,\dots,v_j)$ (a $g$-stable subspace with $\dim_EU_v\le j<d$, so $U_v\ne V$ and $\delta(g^{U_v})=0$), by \cref{p8:sg:lem:basic}(d). The
$d$ numbers $Q^j$ are distinct ($Q\ge2$), so $M-N=0$.
\emph{$\mu$.} The constant term of $M$ is $\mu(g^0)=\mu(g)$; so $\mu(g)=N(0)$.
\emph{$C_\eta$.} $W$ is isomorphic as an $E$-space to $E^{\dim_EW}$, and the characteristic polynomial of the $k$-linear map $m_z$ on $E$ is $P_z$ (it is monic of degree
$[E:k]=\deg P_z$ and divisible by $P_z$, by Cayley--Hamilton (C1)); so $\sgch_{g_W}=P_z^{\dim_EW}$ and $\beta_\eta(g_W)=\dim_E(W)\,s_\eta(z)$. By \cref{p8:sg:cor:cone}(b),
$C_\eta(g)=-(\beta_\eta\lbst\mu)(g)=-\sum_W\beta_\eta(g_W)\mu(g^W)=-s_\eta(z)\sum_W\dim_E(W)\mu(g^W)=-s_\eta(z)M'(1)=-s_\eta(z)N'(1)$.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\enspace $C_\eta\cdot\mu$ at $m_z$]\label{p8:sg:cor:prod}
If $V\ne0$, then $(C_\eta\cdot\mu)(V,g)\cdot(\#V-1)=s_\eta(z)\cdot\#Z(z)$, where $Z(z)$ is the group of $k$-linear automorphisms $e$ of $V$ with $e(zv)=ze(v)$ for all $v$.
\end{corollary}
\begin{proof}
An $e\in Z(z)$ commutes with $k[z]=E$, so $Z(z)=\GL_E(V)$ and $\#Z(z)=\prod_{i<d}Q^i(Q^{i+1}-1)$ (\cref{p8:sg:lem:card} for $E$). With $d\ge1$: $N(0)=\prod_{i<d}(-Q^i)=(-1)^d\prod_{i<d}Q^i$,
and $N'(1)=\prod_{i=1}^{d-1}(1-Q^i)$ (the factor $X-Q^0=X-1$ vanishes at $1$). By \cref{p8:sg:prop:values},
\[
(C_\eta\cdot\mu)(g)=-s_\eta(z)N'(1)N(0)=-(-1)^d(-1)^{d-1}s_\eta(z)\prod_{i<d}Q^i\prod_{i=1}^{d-1}(Q^i-1)=s_\eta(z)\prod_{i<d}Q^i\prod_{i=1}^{d-1}(Q^i-1).
\]
Multiplying by $\#V-1=Q^d-1$ gives $s_\eta(z)\prod_{i<d}Q^i\prod_{i=1}^{d}(Q^i-1)=s_\eta(z)\#Z(z)$.
\end{proof}

\subsection{The torus mean}\label{p8:sg:sec:tor}

\begin{lemma}[\NumberTag{ABS}\enspace Semisimple primary endomorphisms of a field]\label{p8:sg:lem:conjmul}
Let $L$ be a finite field containing $k$, $g$ a semisimple $k$-linear endomorphism of $L$ with $\sgch_g=P^j$, $P\in k[X]$ irreducible. Then there are a $k$-linear automorphism $e$ of $L$ and
$y\in L$ with $e\circ m_y\circ e^{-1}=g$.
\end{lemma}
\begin{proof}
By \cref{p8:sg:lem:sspow}, $P(g)=0$, so $L$ is a module over the field $E_0=k[X]/(P)$ through $g$; call this $E_0$-space $L_g$, of dimension $[L:k]/\deg P$. Hence $\deg P$ divides $[L:k]$, and
by (C3) there is a $k$-embedding $\iota\colon E_0\to L$, which makes $L$ an $E_0$-space $L_\iota$ (through multiplication), also of dimension $[L:k]/\deg P$. Let $t\colon L_g\to L_\iota$ be an
$E_0$-linear isomorphism and $y=\iota(\bar X)$. Then $t(gv)=t(\bar X\cdot v)=y\,t(v)$, i.e.\ $g=t^{-1}m_yt$; take $e=t^{-1}$.
\end{proof}

\begin{lemma}[\NumberTag{ABS}\enspace $C_\eta\cdot\mu$ is induced from the torus]\label{p8:sg:lem:induced}
Let $L$ be a finite field containing $k$, $\varphi\colon L\to K$ a $k$-algebra homomorphism, $\eta\colon K\to\C$, and $G=\GL_k(L)$. For every $k$-linear endomorphism $g$ of $L$,
\[
(C_\eta\cdot\mu)(L,g)=\frac1{\#L^\times}\sum_{z\in L}\eta(\varphi(z))\,n_z(g),\qquad n_z(g)=\#\{e\in G:\ e\,m_z\,e^{-1}=g\}.
\]
\end{lemma}
\begin{proof}
\emph{Case 1: $g$ is not of the form $e\,m_y\,e^{-1}$ ($e\in G$, $y\in L$).} The right side is $0$. If $(C_\eta\cdot\mu)(g)\ne0$, then $C_\eta(g)\ne0$, so $\sgch_g=P^j$ with $P$ irreducible
(\cref{p8:sg:prop:cusp,p8:sg:prop:supp}), and $\mu(g)\ne0$, so $g$ is semisimple (\cref{p8:sg:prop:ss}); \cref{p8:sg:lem:conjmul} contradicts the case. So both sides vanish.

\emph{Case 2: $g=a\,m_y\,a^{-1}$ with $a\in G$, $y\in L$.} Let $E=k[y]\subseteq L$, a field (C3), and $P_y$ the minimal polynomial of $y$ over $k$. The left side is
$(C_\eta\cdot\mu)(L,m_y)$, and by \cref{p8:sg:cor:prod} for the $E$-space $L\ne0$ it is $s_\eta(y)\#Z(y)/(\#L-1)$. By (C3), $P_y$ splits in $L$ with distinct roots, which are the
$\sigma(y)$, $\sigma\in\mathrm{Gal}(L/k)$; as $\varphi$ is an injective $k$-algebra map, $P_y=\prod(X-\varphi(z))$ in $K[X]$ over these roots $z$, so $s_\eta(y)=\sum_{z\in L,\,P_y(z)=0}\eta(\varphi(z))$.
On the right, $z\mapsto m_z$ and $f\mapsto efe^{-1}$ are $k$-algebra homomorphisms, so $P_y(e\,m_z\,e^{-1})=e\,m_{P_y(z)}\,e^{-1}$ and $P_y(g)=a\,m_{P_y(y)}\,a^{-1}=0$. If $P_y(z)\ne0$, then
$P_y(e\,m_ze^{-1})=e\,m_{P_y(z)}e^{-1}\ne0=P_y(g)$, so $e\,m_ze^{-1}\ne g$ for all $e$ and $n_z(g)=0$. If $P_y(z)=0$, there is $\sigma\in\mathrm{Gal}(L/k)$ with $\sigma(z)=y$; $\sigma\in G$ and $\sigma m_z\sigma^{-1}=m_{\sigma(z)}=m_y$, so
$g=(a\sigma)m_z(a\sigma)^{-1}$, and $e\,m_ze^{-1}=g$ iff $(a\sigma)^{-1}e$ commutes with $m_z$, i.e.\ $e\in a\sigma Z(z)$. As $Z(z)=\sigma^{-1}Z(y)\sigma$, $n_z(g)=\#Z(y)$. So the right side is
$\frac1{\#L-1}\sum_{P_y(z)=0}\eta(\varphi(z))\#Z(y)=s_\eta(y)\#Z(y)/(\#L-1)$.
\end{proof}

\begin{theorem}[\NumberTag{ABS}\enspace (Cu-tor)]\label{p8:sg:thm:tor}
Let $K$ be a field which is a $k$-algebra, $\eta\colon K\to\C$ any function, $L$ a finite field containing $k$, $\varphi\colon L\to K$ a $k$-algebra homomorphism, and $B\in\lbH(k)$. Then
\[
\sgpair{C_\eta}{B\cdot\mu}_{[L:k]}=\sgmean_{z\in L^\times}\overline{\eta(\varphi(z))}\;B(L,m_z).
\]
\end{theorem}
\begin{proof}
Let $n=[L:k]$ and $G=\GL_k(L)$. By \cref{p8:sg:lem:basic}(b) and \cref{p8:sg:lem:real},
$\sgpair{C_\eta}{B\cdot\mu}_n=\frac1{\#G}\sum_{g\in G}\overline{C_\eta(g)}\mu(g)B(g)=\frac1{\#G}\sum_{g\in G}\overline{(C_\eta\cdot\mu)(g)}\,B(g)$. Insert \cref{p8:sg:lem:induced}
(the $n_z(g)$ are integers). For $g\in G$, $n_0(g)=0$, since $e\,m_0\,e^{-1}=0\ne g$ ($L\ne0$). So
\[
\sgpair{C_\eta}{B\cdot\mu}_n=\frac1{\#G\,\#L^\times}\sum_{z\in L^\times}\overline{\eta(\varphi(z))}\sum_{g\in G}n_z(g)B(g).
\]
For $z\ne0$ each $e\in G$ contributes to exactly one $n_z(g)$, namely for $g=e\,m_ze^{-1}\in G$; so $\sum_{g\in G}n_z(g)B(g)=\sum_{e\in G}B(e\,m_ze^{-1})=\#G\,B(L,m_z)$. This is the claim.
\end{proof}

\begin{corollary}[\AnalysisTag{REP}\enspace The form used in \cref{p8:st4:sec}]\label{p8:sg:cor:tor}
In the situation of \cref{p8:sg:thm:tor}, for every $Y\in\lbH(k)$,
$\sgpair{C_\eta\cdot\mu}{Y}_{[L:k]}=\sgpair{C_\eta}{Y\cdot\mu}_{[L:k]}=\sgmean_{z\in L^\times}\overline{\eta(\varphi(z))}\,Y(L,m_z)$. If $k'\supseteq k$ is a finite field, $K$ a field
containing $k'$, and $\varphi_0\colon k'\otimes_kL\to K$ a $k'$-algebra homomorphism, this applies to $\varphi=\varphi_0(1\otimes\cdot)\colon L\to K$.
\end{corollary}
\begin{proof}
$\overline{C_\eta(g)\mu(g)}Y(g)=\overline{C_\eta(g)}(Y\cdot\mu)(g)$ as $\mu$ is real (\cref{p8:sg:lem:real}); then \cref{p8:sg:thm:tor} with $B=Y$. $\varphi_0(1\otimes\cdot)$ is the composite of the $k$-algebra homomorphisms
$L\to k'\otimes_kL$, $u\mapsto1\otimes u$, and $\varphi_0$.
\end{proof}

\begin{remark}[(Cu-tor) in the formal proof's strength and in \cref{p8:shl:sec} form]\label{p8:sg:rem:inputs}
\Cref{p8:sg:thm:tor} is the formal proof's statement: $K$ any field with a $k$-algebra structure, $\eta$ any function, $\varphi$ any $k$-algebra homomorphism, $\beta_\eta$ counting only roots in $K$. \cref{p8:shl:sec}
(Cu-tor) (\cref{p8:shl:def:inputs}) is the case $K=\lbFb$, $\varphi=\psi$, where $\beta^{\lbFb}_\eta$ and $C^{\lbFb}_\eta$ are \cref{p8:lb:sec} (\cref{p8:sg:def:objects}(a)); so \cref{p8:shl:sec} statement is weaker and
follows.
The formal proof keeps $K$ general: $K$ may carry a faithful character, $\varphi$ may include the subfield $k'(x)$, and the orthogonality argument concerns the $\tau_P$. Its later application again takes a field $K$ over $k'$. The consumers here (\cref{p8:shl:sec}) use $K=\lbFb$; the general form costs nothing here.
\end{remark}

\subsection{What sub-blocks H4 and H5 receive}\label{p8:sg:sec:deliver}
\cref{p8:st4:sec} (torus-induced descent and the Brauer lift; the formal proof) uses from the Green side, besides the elementary passage between class functions on
$\GL_m(k)$ and elements of $\lbH$ (every class function is the restriction of some $Y\in\lbH$, with the same pairings), exactly: \cref{p8:sg:cor:tor} (with $\mu$ moved across); $C_\eta=0$ in dimension $0$ (\cref{p8:sg:cor:cone}(c)); $C_\eta\lbst\lbone=-\beta_\eta$ (\cref{p8:sg:cor:cone}(a), :824);
the vanishing of products in low dimensions and of $(\delta-\lbone)^{\lbst1}$ in dimension $0$ (\cref{p8:sg:lem:basic}(e)); commutativity and associativity of $\lbst$ and
$\lbone$ a unit (\cref{p8:sg:lem:comm}, \cref{p8:lb:lem:hall}). \cref{p8:shl:sec} consumes (Cu-blk) and (Cu-tor) for $K=\lbFb$ (\cref{p8:shl:lem:torusmean}); where the formal proof uses an orbit identity, its Green-side ingredient is \cref{p8:sg:prop:orbit}. The formal proof's skew operator and $\theta_x$ calculus
 are not used by (Cu-blk), (Cu-tor) or the torus-induced argument and are not written here.

\begin{remark}[Comparison with the formal proof]\label{p8:sg:rem:corr}
The statements of \cref{p8:sg:thm:blk,p8:sg:thm:tor} have the same generality as in the formal proof. The integer-valued assertion of \cref{p8:sg:lem:real} is stronger. The proof of \cref{p8:sg:lem:sspow} is direct instead of using a squarefree minimal polynomial; \cref{p8:sg:prop:mackey} uses fixed representatives; and \cref{p8:sg:lem:dmu} uses induction on dimension in place of cancellation.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lbF}{\mathbb F}
\providecommand{\lbFb}{\overline{\mathbb F}}
\providecommand{\lbH}{\mathcal H}
\providecommand{\lbst}{\star}
\providecommand{\lbone}{\mathbb 1}
\newcommand{\shtE}{\mathcal E}
\newcommand{\shtA}{A}
\newcommand{\shtpair}[2]{\langle #1,#2\rangle}
\newcommand{\shtInd}{\operatorname{Ind}}
\newcommand{\shtN}{\mathrm N}
\newcommand{\shtM}{M}
\newcommand{\shtLift}{\mathrm{Lift}}
\newcommand{\shtord}{o}

\section{Level places: torus-induced descent and the lift of the eigenvalue sum}\label{p8:st4:sec}

This section proves torus-induced descent and the lift of the eigenvalue sum used in \cref{p8:shl:sec}. The two inputs of \cref{p8:shl:def:inputs}, in the formal proof's full strength (any finite extension $k'/k$ of finite fields): (T-ind), the formal proof's torus-induced descent (\cref{p8:st4:thm:tind}: the character induced from $(k'\otimes_kL)^\times\rtimes\Gamma$ descends over $k$ to $C_\theta\cdot\mu$ and over $k'$ to every function with the torus pairings; $K$ any field over $k'$), and (Br), the formal proof's virtual lift of the eigenvalue sum $\beta_\theta$ (\cref{p8:st4:thm:br}, by recursion on the rank; $K$ algebraically closed). The prime-degree forms of \cref{p8:shl:sec} with $K=\lbFb$ follow (\cref{p8:st4:cor:inputs}). On the way: the coordinates of $k'\otimes_kL$, its fixed units, the embedding of the torus into $\GL_m(k')\rtimes\Gamma$ (\cref{p8:st4:lem:torus}), and the formal proof's two descent statements for the induced character, in the formal proof's form with an arbitrary character $\vartheta$ (\cref{p8:st4:prop:downk,p8:st4:prop:downkp}). These results supply (T-ind) and (Br) to \cref{p8:shl:sec} together with the inputs from \cref{p8:sl:cor:inputs,p8:sg:thm:blk,p8:sg:thm:tor}.

\phantomsection\label{p8:st4:sec:intro}
The irreducible case of \cref{p8:shl:sec} needs two things about a label $P$ of degree $m$ over $k$: a \emph{character} of $\GL_m(k')\rtimes\Gamma$ which over $k$ is $C_\theta\cdot\mu$ and over $k'$ is
determined by torus pairings, and a \emph{virtual} lift of the eigenvalue sum $\beta_\theta$. The formal proof obtains the first by inducing a norm character from the torus
$(k'\otimes_kL)^\times\rtimes\Gamma$, $[L:k]=m$, embedded in $\GL_m(k')\rtimes\Gamma$ through multiplication matrices: descent commutes with induction (\cref{p8:sl:sec}), and the
descended function over $k$ is identified by its inner products, which is the torus formula for $C_\theta\cdot\mu$ (\cref{p8:sg:sec}); over $k'$ it is the hypothesis. The second
follows by a recursion on the rank: from lifts of $C_\theta\cdot\mu$ in every rank, products with $\lbone$, differences and multiplication by $\mu$ (\cref{p8:sl:sec}) produce
lifts of functions agreeing with $-C_\theta$ in ever higher dimensions, and $\beta_\theta=-C_\theta\lbst\lbone$ (\cref{p8:sg:sec}).

\subsection{Setting}\label{p8:st4:sec:setting}
We use the conventions of \cref{p8:sl:sec} (\S\ref{p8:sl:sec:conv}): pairings $\shtpair fh_X$, class functions, characters (the zero character allowed), $Z$-combinations of characters,
semidirect products with \eqref{p8:sl:eq:pow}, the order $\shtord(\sigma)$; induction $\shtInd_\rho$ along a homomorphism over a quotient (\cref{p8:sl:def:ind}); descent on a
coset and root choices (\cref{p8:sl:def:root}). $k\subseteq k'$ are finite fields, $\Gamma=\mathrm{Gal}(k'/k)$ (any degree), $\shtE_m=\GL_m(k')\rtimes\Gamma$ with the entrywise
action and $\pi\colon\shtE_m\to\Gamma$ the projection; descent over $k$ and over $k'$ and $\shtLift_Z$ are those of \cref{p8:sl:def:lift}. For a finite field $\lbF$, $\lbH(\lbF)$, $\lbst$, $\lbone$, $\delta$, $\mu$, $F_{[m]}$ and the pointwise product $F\cdot G$ are \cref{p8:lb:sec} (\cref{p8:lb:def:R,p8:lb:lem:hall});
for $F,H\in\lbH(\lbF)$, $\shtpair FH_m=\shtpair{F|}{H|}_{\GL_m(\lbF)}$ ; for a finite-dimensional $\lbF$-algebra $B$ and $t\in B$, $(B,m_t)$ is the pair given by left
multiplication by $t$ on the $\lbF$-space $B$.

Let $K$ be a field containing $k'$ (a $k'$-algebra; it is then a $k$-algebra through $k\subseteq k'$) and $\theta$ a \emph{multiplicative character} of $K$: a map $\theta\colon K\to\C$
with $\theta(1)=1$, $\theta(xy)=\theta(x)\theta(y)$ and $\theta(0)=0$, taking values in $\C$ (equivalently a homomorphism $K^\times\to\C^\times$ extended by $0$). $\beta_\theta=\beta^K_\theta$
and $C_\theta=C^K_\theta=(\beta_\theta\cdot\mu)\lbst\lbone\in\lbH(k)$ are defined in \cref{p8:sg:sec} (\cref{p8:sg:def:objects}(a): the sum of $\theta$ over the roots in $K$ of the characteristic polynomial, with
multiplicity); for $K=\lbFb$ they are those of \cref{p8:lb:sec}.

\emph{The torus.} Let $L$ be a finite field extension of $k$ of degree $m$, $\shtA=k'\otimes_kL$, a commutative $k'$-algebra through the first factor. For $\tau\in\Gamma$ let
$\tau_\shtA=\tau\otimes1$, the $k$-algebra automorphism $c\otimes l\mapsto\tau(c)\otimes l$ of $\shtA$; $\tau\mapsto\tau_\shtA$ is a homomorphism, so $\Gamma$ acts on $\shtA^\times$ and
$\shtE'=\shtA^\times\rtimes\Gamma$ is defined; $\pi'\colon\shtE'\to\Gamma$ is the projection. Put $\shtN(t)=\prod_{\tau\in\Gamma}\tau_\shtA(t)$ for $t\in\shtA$. Fix a $k$-basis $b=(b_1,\dots,b_m)$ of $L$; then
$B=(1\otimes b_1,\dots,1\otimes b_m)$ is a $k'$-basis of $\shtA$. For $t\in\shtA$ let $\shtM(t)\in M_m(k')$ be the matrix of $m_t$ in the basis $B$, and for $y\in L$ let $\shtM_b(y)\in M_m(k)$ be the matrix of
$m_y$ on $L$ in the basis $b$.

\begin{lemma}[\NumberTag{GAL}\enspace The torus in $\shtE_m$]\label{p8:st4:lem:torus}
\textup{(a)} If $x=\sum_jc_j(1\otimes b_j)$ \textup{(}$c_j\in k'$\textup{)} and $\tau\in\Gamma$, then $\tau_\shtA(x)=\sum_j\tau(c_j)(1\otimes b_j)$.
\textup{(b)} $\shtM\colon\shtA\to M_m(k')$ is an injective homomorphism of $k'$-algebras with $\shtM(\tau_\shtA t)=\tau(\shtM(t))$ \textup{(}entrywise\textup{)}, and $\shtM(1\otimes y)=\shtM_b(y)$ for $y\in L$.
Hence $\rho(t,\tau)=(\shtM(t),\tau)$ is an injective homomorphism $\shtE'\to\shtE_m$ with $\pi\rho=\pi'$.
\textup{(c)} For $t\in\shtA$ the pairs $(k'^m,\shtM(t))$ and $(\shtA,m_t)$ \textup{(}over $k'$\textup{)} are isomorphic; for $y\in L$, $(k^m,\shtM_b(y))\cong(L,m_y)$ over $k$.
\textup{(d)} Let $\sigma\in\Gamma$ have fixed field $k$. A unit $x\in\shtA^\times$ satisfies $\sigma_\shtA(x)=x$ iff $x=1\otimes y$ with $y\in L^\times$; and $y\mapsto1\otimes y$ is an injective
homomorphism $L^\times\to\shtA^\times$.
\end{lemma}
\begin{proof}
(a) $\sum_jc_j(1\otimes b_j)=\sum_jc_j\otimes b_j$, and $\tau_\shtA$ maps it to $\sum_j\tau(c_j)\otimes b_j$.
(b) $t\mapsto m_t$ is a homomorphism of $k'$-algebras $\shtA\to\mathrm{End}_{k'}(\shtA)$, injective as $m_t(1)=t$, and taking matrices in $B$ is an isomorphism. The $(i,j)$ entry of $\shtM(t)$ is the
$i$-th coordinate of $t(1\otimes b_j)$. As $\tau_\shtA$ is multiplicative and fixes $1\otimes b_j$, $(\tau_\shtA t)(1\otimes b_j)=\tau_\shtA(t(1\otimes b_j))$, whose coordinates are the $\tau$ of those of
$t(1\otimes b_j)$ by (a). If $yb_j=\sum_ia_{ij}b_i$ ($a_{ij}\in k$), then $(1\otimes y)(1\otimes b_j)=1\otimes yb_j=\sum_ia_{ij}(1\otimes b_i)$, so $\shtM(1\otimes y)=(a_{ij})=\shtM_b(y)$. For $\rho$: units go to
invertible matrices, and $\rho((t,\tau)(t',\tau'))=(\shtM(t)\shtM(\tau_\shtA t'),\tau\tau')=(\shtM(t)\tau(\shtM(t')),\tau\tau')=\rho(t,\tau)\rho(t',\tau')$.
(c) The coordinate maps $\shtA\to k'^m$ and $L\to k^m$ are linear isomorphisms carrying $m_t$, $m_y$ to the matrices.
(d) By (a), $x=\sum_jc_j(1\otimes b_j)$ is fixed by $\sigma_\shtA$ iff $\sigma(c_j)=c_j$ for all $j$, iff all $c_j\in k$, iff $x=1\otimes y$ with $y=\sum_jc_jb_j\in L$. If such $x$ is a unit then $y\ne0$
($\shtA\ne0$ as $m\ge1$), so $y\in L^\times$; conversely $1\otimes y$ is fixed, with inverse $1\otimes y^{-1}$. Injectivity: $1\otimes y=1\otimes y'$ forces equal coordinates.
\end{proof}

\subsection{Descent of the induced character}\label{p8:st4:sec:desc}
The formal proof states the two descent properties for an arbitrary character $\vartheta$ of $\shtE'$ with the relevant property; we keep that form. Let $\varphi_0\colon\shtA\to K$ be a homomorphism of $k'$-algebras.

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{GAL}\enspace Descent over $k$]\label{p8:st4:prop:downk}
Let $\vartheta$ be a character of $\shtE'$ such that for every $\sigma\in\Gamma$ with fixed field $k$, $\vartheta$ descends on the coset of $\sigma$ along $u\mapsto(u,1)$ to
$u\mapsto\theta(\varphi_0(u))$ on $\shtA^\times$: $\vartheta(s)=\theta(\varphi_0(u))$ whenever $\pi'(s)=\sigma$ and $s^{\shtord(\sigma)}=(u,1)$. Then $\shtInd_\rho\vartheta$ \textup{(}induction over $\pi$\textup{)}
descends over $k$ to $C_\theta\cdot\mu$.
\end{proposition}
\begin{proof}
Let $\sigma$ have fixed field $k$; write $\shtord=\shtord(\sigma)$, $G=\GL_m(k)$, $j(\gamma)=(\gamma,1)\in\shtE_m$. We apply \cref{p8:sl:thm:induce} with $E=\shtE_m$, $E'=\shtE'$, $\rho$ of
\cref{p8:st4:lem:torus}(b) (so $\pi\rho=\pi'$), $G'=L^\times$, $j'(y)=(1\otimes y,1)$, $\rho_0(y)=\shtM_b(y)\in G$, $h=\vartheta$, $f(y)=\theta(\varphi_0(1\otimes y))$, and $F=(C_\theta\cdot\mu)|_G$. Its hypotheses:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item A root choice $r$ for $(\pi,\sigma,j)$: \cref{p8:sl:cor:rootGL} with $k_0=k$.
\item A root choice $r'$ for $(\pi',\sigma,j')$: \cref{p8:sl:thm:root} with $S=\shtA$, the action $\tau\mapsto\tau_\shtA|_{\shtA^\times}$, the ring endomorphism $\sigma_\shtA$ (which satisfies
$\sigma_\shtA(c\cdot1)=\sigma(c)\cdot1$ for $c\in k'$), the finite group $L^\times$ and $y\mapsto1\otimes y$, which is injective with image the $\sigma_\shtA$-fixed units by \cref{p8:st4:lem:torus}(d). It
gives a root choice for $(\pi',\sigma,j')$.
\item $\rho(j'(y))=(\shtM(1\otimes y),1)=(\shtM_b(y),1)=j(\rho_0(y))$ by \cref{p8:st4:lem:torus}(b).
\item $\vartheta$ is a class function (a character), and it descends on the coset of $\sigma$ along $j'$ to $f$: if $\pi'(s)=\sigma$ and $s^{\shtord}=j'(y)=(1\otimes y,1)$, the hypothesis with $u=1\otimes y$
gives $\vartheta(s)=\theta(\varphi_0(1\otimes y))=f(y)$.
\item $F$ is a class function on $G$ (\cref{p8:sl:lem:first}(b)).
\item \eqref{p8:sl:eq:hF}: let $\chi$ be a class function on $G$; by \cref{p8:sl:lem:first}(b), $\chi=Y|_G$ for some $Y\in\lbH(k)$. Let $\varphi=\varphi_0(1\otimes\cdot)\colon L\to K$, a $k$-algebra
homomorphism. By \cref{p8:sg:cor:tor} (with $\eta=\theta$, $[L:k]=m$),
\[
\shtpair F\chi_G=\shtpair{C_\theta\cdot\mu}Y_m=\frac1{\#L^\times}\sum_{y\in L^\times}\overline{\theta(\varphi_0(1\otimes y))}\,Y(L,m_y).
\]
On the other side $\shtpair f{\chi\circ\rho_0}_{L^\times}=\frac1{\#L^\times}\sum_y\overline{\theta(\varphi_0(1\otimes y))}\,Y(k^m,\shtM_b(y))$, and $Y(k^m,\shtM_b(y))=Y(L,m_y)$ by \cref{p8:st4:lem:torus}(c).
\end{enumerate}
\Cref{p8:sl:thm:induce} gives: $\shtInd_\rho\vartheta$ descends on the coset of $\sigma$ along $j$ to $F$, i.e.\ $\shtInd_\rho\vartheta(s)=(C_\theta\cdot\mu)(\gamma)$ whenever $\pi(s)=\sigma$ and
$s^{\shtord}=(\gamma,1)$, $\gamma\in\GL_m(k)$. As $\sigma$ was any element with fixed field $k$, this is descent over $k$ (\cref{p8:sl:def:lift}(a)).
\end{proof}

\begin{proposition}[\AnalysisTag{REP}\enspace Descent over $k'$]\label{p8:st4:prop:downkp}
Let $\vartheta$ be a character of $\shtE'$ with $\vartheta(t,\tau)=\prod_{\tau'\in\Gamma}\theta(\varphi_0(\tau'_\shtA t))$ for all $(t,\tau)\in\shtE'$, and let $X\in\lbH(k')$ satisfy, for every $Y\in\lbH(k')$,
\begin{equation}\label{p8:st4:eq:hX}
\shtpair XY_m=\frac1{\#\shtA^\times}\sum_{t\in\shtA^\times}\overline{\theta\bigl(\varphi_0(\shtN(t))\bigr)}\;Y(\shtA,m_t).
\end{equation}
Then $\shtInd_\rho\vartheta$ descends over $k'$ to $X$. \textup{(}Here $K$ need only be a field which is a $k'$-algebra, and $\theta$ a multiplicative character of $K$.\textup{)}
\end{proposition}
\begin{proof}
The only $\sigma\in\Gamma$ fixing $k'$ pointwise is $\sigma=1$, and $\shtord(1)=1$.
Apply \cref{p8:sl:thm:induce} with $\sigma=1$, $E=\shtE_m$, $G=\GL_m(k')$, $j(g)=(g,1)$, $E'=\shtE'$,
$\rho$, $G'=\shtA^\times$, $j'(t)=(t,1)$, $\rho_0=\shtM|_{\shtA^\times}$, $h=\vartheta$, $f=\vartheta\circ j'$, $F=X|_G$. Root choices: $r=j$ and $r'=j'$, by \cref{p8:sl:lem:trivroot}, as $j$ and $j'$ are
injective with images the kernels of $\pi$ and $\pi'=\pi\rho$. $\rho(j'(t))=(\shtM(t),1)=j(\rho_0(t))$. $\vartheta$ is a class function, and it descends on the coset of $1$ along $j'$ to $f$: $\pi'(s)=1$ and $s^1=j'(t)$
mean $s=j'(t)$. $F$ is a class function. For \eqref{p8:sl:eq:hF}, let $\chi=Y|_G$ (\cref{p8:sl:lem:first}(b)). As $t\mapsto\theta(\varphi_0(t))$ is multiplicative,
$f(t)=\vartheta(t,1)=\theta(\varphi_0(\shtN(t)))$, and $Y(k'^m,\shtM(t))=Y(\shtA,m_t)$ (\cref{p8:st4:lem:torus}(c)). So
$\shtpair f{\chi\circ\rho_0}_{\shtA^\times}=\frac1{\#\shtA^\times}\sum_t\overline{\theta(\varphi_0(\shtN(t)))}\,Y(\shtA,m_t)=\shtpair XY_m=\shtpair F\chi_G$ by \eqref{p8:st4:eq:hX}.
\Cref{p8:sl:thm:induce} gives $\shtInd_\rho\vartheta(g,1)=X(g)$ for $g\in G$, which is descent over $k'$ (\cref{p8:sl:lem:first}(d)).
\end{proof}

\subsection{The two theorems}\label{p8:st4:sec:thms}

\begin{theorem}[\NumberTag{ABS}\,\AnalysisTag{REP}\enspace (T-ind)]\label{p8:st4:thm:tind}
Let $k\subseteq k'$ be finite fields, $K$ a field containing $k'$, $\theta$ a multiplicative character of $K$, $L$ a field extension of $k$ of degree $m$, and $\varphi_0\colon k'\otimes_kL\to K$ a
homomorphism of $k'$-algebras. There is a function $\Phi$ on $\shtE_m=\GL_m(k')\rtimes\mathrm{Gal}(k'/k)$ such that
\textup{(a)} $\Phi$ is a character;
\textup{(b)} $\Phi$ descends over $k$ to $C_\theta\cdot\mu$;
\textup{(c)} $\Phi$ descends over $k'$ to every $X\in\lbH(k')$ which satisfies \eqref{p8:st4:eq:hX} for every $Y\in\lbH(k')$, where $\shtN(t)=\prod_{\tau\in\Gamma}(\tau\otimes1)(t)$ and
$(k'\otimes_kL,m_t)$ is taken over $k'$.
\end{theorem}
\begin{proof}
Choose a $k$-basis $b$ of $L$ and form $\shtA$, $\shtE'$, $\rho$ as in \S\ref{p8:st4:sec:setting}. $\nu=\theta\circ\varphi_0\colon\shtA\to\C$ is a homomorphism of multiplicative monoids ($\varphi_0$ is a ring
homomorphism, $\theta$ is multiplicative with $\theta(1)=1$). \cref{p8:sl:prop:normchar} for the finite monoid $\shtA$ and the action $\tau\mapsto\tau_\shtA$ on $\shtA^\times$ gives the character
$\vartheta(t,\tau)=\prod_{\tau'\in\Gamma}\nu(\tau'_\shtA t)$ of $\shtE'$, which for every $\sigma$ with fixed field $k$ descends on the coset of $\sigma$ along $u\mapsto(u,1)$ to $u\mapsto\nu(u)$. Put
$\Phi=\shtInd_\rho\vartheta$. (a) $\pi\rho=\pi'$ is onto ($(1,\tau)\in\shtE'$), so $\Phi$ is a character by \cref{p8:sl:prop:frob}(c) with $Z=\N$. (b) is \cref{p8:st4:prop:downk}. (c) is
\cref{p8:st4:prop:downkp}.
\end{proof}

\begin{theorem}[\NumberTag{ABS}\enspace (Br)]\label{p8:st4:thm:br}
Let $k\subseteq k'$ be finite fields, $K$ an algebraically closed field containing $k'$, and $\theta$ a multiplicative character of $K$. There is $B\in\lbH(k')$ with
$\shtLift_\Z(\beta_\theta,B)$.
\end{theorem}
\begin{proof}
Write $C=C_\theta$, $\beta=\beta_\theta$; recall $C=(\beta\cdot\mu)\lbst\lbone$, $C\lbst\lbone=-\beta$ and $C=0$ in dimension $0$ (\cref{p8:sg:cor:cone}(a),(c)). $\lbst$ is bilinear, and
$F\mapsto F\cdot\mu$ is linear.

\emph{Step 1: $\shtLift_\Z(C\cdot\mu,I)$ for some $I\in\lbH(k')$.} By \cref{p8:sl:lem:first}(e) it suffices to give, for each $m\ge0$, a $\Z$-combination of characters of $\shtE_m$ that
descends over $k$ to $C\cdot\mu$. For $m=0$ take $0$: $(C\cdot\mu)(\gamma)=0$ for $\gamma\in\GL_0(k)$, so $0$ descends to $C\cdot\mu$. For $m\ge1$ let $L$ be a field extension of $k$ of degree $m$,
$\psi\colon L\to K$ a $k$-algebra homomorphism ($K$ is algebraically closed), and $\varphi_0\colon k'\otimes_kL\to K$, $c\otimes l\mapsto c\,\psi(l)$, the corresponding $k'$-algebra homomorphism.
\Cref{p8:st4:thm:tind}(a),(b) give a character, hence a $\Z$-combination of characters, descending over $k$ to $C\cdot\mu$.

\emph{Step 2: for every $N\ge0$ there are $J\in\lbH(k)$, $J'\in\lbH(k')$ with $\shtLift_\Z(J,J')$ and $(C+J)(c)=0$ for every class $c$ of dimension $<N$.} Induction on $N$. For $N=0$ take
$J=J'=\lbone$ (\cref{p8:sl:lem:first}(h)); the condition is empty. Let $J,J'$ work for $N$ and put
\[
J_+=\bigl(C\cdot\mu-(J\lbst\lbone-J)\cdot\mu\bigr)\lbst\lbone,\qquad J'_+=\bigl(I-(J'\lbst\lbone-J')\cdot\mu\bigr)\lbst\lbone .
\]
\emph{Lift.} By \cref{p8:sl:sec} (\cref{p8:sl:thm:mul} with $\shtLift_\Z(\lbone,\lbone)$, \cref{p8:sl:lem:first}(j)), $\shtLift_\Z(J\lbst\lbone-J,\,J'\lbst\lbone-J')$; by \cref{p8:sl:thm:mu},
$\shtLift_\Z((J\lbst\lbone-J)\cdot\mu,\,(J'\lbst\lbone-J')\cdot\mu)$; with Step~1 and \cref{p8:sl:lem:first}(j), $\shtLift_\Z\bigl(C\cdot\mu-(J\lbst\lbone-J)\cdot\mu,\,I-(J'\lbst\lbone-J')\cdot\mu\bigr)$; by
\cref{p8:sl:thm:mul} with $\shtLift_\Z(\lbone,\lbone)$, $\shtLift_\Z(J_+,J'_+)$.
\emph{Vanishing.} $C+J$ vanishes in dimensions $<N$ and $\delta-\lbone$ in dimension $0$, so $(C+J)\lbst(\delta-\lbone)$ vanishes in dimensions $<N+1$ (\cref{p8:sl:lem:low}(a)). By
\cref{p8:lb:lem:hall}(a) and $C\lbst\lbone=-\beta$, $(C+J)\lbst(\delta-\lbone)=C+J+\beta-J\lbst\lbone$. Hence $D=\beta+C+J-J\lbst\lbone$ vanishes on the classes of dimension $<N+1$, and so does $D\cdot\mu$. Now
\[
C+J_+=(\beta\cdot\mu)\lbst\lbone+\bigl(C\cdot\mu-(J\lbst\lbone-J)\cdot\mu\bigr)\lbst\lbone=(D\cdot\mu)\lbst\lbone ,
\]
and by \cref{p8:sl:lem:low}(a) (with $\lbone$ vanishing in no dimension, i.e.\ the bound $0$) $(D\cdot\mu)\lbst\lbone$ vanishes in dimensions $<N+1$. So $J_+,J'_+$ work for $N+1$.

\emph{Step 3: $\shtLift_\Z(-C,C'')$ for some $C''\in\lbH(k')$.} By \cref{p8:sl:lem:first}(e) it suffices, for each $m\ge0$, to give a $\Z$-combination of characters of $\shtE_m$ descending over $k$ to
$-C$. Take $J,J'$ of Step~2 for $N=m+1$ and a $\Z$-combination $\Phi$ for $\shtLift_\Z(J,J')$ in rank $m$; it descends over $k$ to $J$. For $\gamma\in\GL_m(k)$ the class of $\gamma$ has dimension
$m<m+1$, so $J(\gamma)=-C(\gamma)$, and $\Phi$ descends over $k$ to $-C$ (\cref{p8:sl:lem:first}(c)).

\emph{Step 4.} By \cref{p8:sl:thm:mul} with $\shtLift_\Z(\lbone,\lbone)$, $\shtLift_\Z\bigl((-C)\lbst\lbone,\,C''\lbst\lbone\bigr)$, and $(-C)\lbst\lbone=-(C\lbst\lbone)=\beta$. Take $B=C''\lbst\lbone$.
\end{proof}

\subsection{The inputs of \cref{p8:shl:sec}}\label{p8:st4:sec:p9g}

\begin{corollary}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace (T-ind) and (Br) of \cref{p8:shl:sec}]\label{p8:st4:cor:inputs}
Let $[k':k]=p$ be prime and $k'\subseteq\lbFb$, as in \cref{p8:shl:sec}. Then the items (T-ind) and (Br) of \cref{p8:shl:def:inputs} hold, in the words stated there:
\begin{enumerate}[leftmargin=5.5em,labelwidth=4.8em,labelsep=.7em]
\item[(T-ind)] Let $L\supseteq k$ be a finite extension of degree $m\ge1$, $\varphi_0\colon k'\otimes_kL\to\lbFb$ a homomorphism of $k'$-algebras, $\eta$ a character of $\lbFb^\times$ with $\eta(0)=0$, and
$\shtN(t)=\prod_{\tau\in\Gamma}(\tau\otimes1)(t)$. There is a character $\Phi$ of $\shtE_m$ that descends over $k$ to $C_\eta\cdot\mu$ and descends over $k'$ to every $X\in\lbH(k')$ with
$\shtpair XY_m=\frac1{\#(k'\otimes L)^\times}\sum_{t\in(k'\otimes L)^\times}\overline{\eta(\varphi_0(\shtN(t)))}\,Y(k'\otimes_kL,m_t)$ for all $Y\in\lbH(k')$ \textup{(}here $k'\otimes_kL$ is a $k'$-space through the
first factor\textup{)}.
\item[(Br)] For every character $\eta$ of $\lbFb^\times$ with $\eta(0)=0$ there is $B\in\lbH(k')$ with $\shtLift_\Z(\beta_\eta,B)$.
\end{enumerate}
Here descent and $\shtLift_\Z$ are those of \cref{p8:shl:def:lift}, and $C_\eta$, $\beta_\eta$ are those of \cref{p8:lb:sec}.
\end{corollary}
\begin{proof}
A character $\eta$ of $\lbFb^\times$ with $\eta(0)=0$ is a multiplicative character of $K=\lbFb$ ($\eta(1)=1$, and multiplicativity holds also when a factor is $0$), and $\beta^{\lbFb}_\eta$,
$C^{\lbFb}_\eta$ are \cref{p8:lb:sec} (\cref{p8:sg:def:objects}(a)). $\lbFb$ is algebraically closed and contains $k'$.
So \cref{p8:st4:thm:tind,p8:st4:thm:br} apply, with descent and $\shtLift_\Z$ in the sense of \cref{p8:sl:def:lift}. In prime degree these
are \cref{p8:shl:sec}. For $\shtLift_\Z$ this is \cref{p8:sl:lem:agree}. For descent of a single function $\Phi\colon\shtE_m\to\C$: over $k'$, \cref{p8:sl:sec}
\cref{p8:sl:lem:first}(d) says that $\Phi$ descends to $X\in\lbH(k')$ iff $\Phi(g,1)=X(g)$ for all $g\in\GL_m(k')$, which is \cref{p8:shl:sec}
\cref{p8:shl:def:lift}(b). Over $k$: every $\sigma\ne1$ has fixed field $k$ (\cref{p8:shl:lem:coset}(a)), and $\sigma=1$ fixes $k'\ne k$;
so the $\sigma$ with fixed field $k$ are exactly the $\sigma\ne1$, each of order $p=\#\Gamma$. With $\iota_0$ the inclusion $k\subseteq k'$,
\cref{p8:sl:def:lift}(a) therefore asks $\Phi(g,\sigma)=X(\gamma)$ for all $\sigma\ne1$, $g\in\GL_m(k')$ and $\gamma\in\GL_m(k)$ with
$(g,\sigma)^p=(\gamma,1)$, which is \cref{p8:shl:def:lift}(a).
A character is a character in the sense of \cref{p8:shl:sec} (an
$\N$-combination of irreducible characters, \cref{p8:sl:lem:zcomb}(c)).
\end{proof}

\begin{remark}[Statements of \cref{p8:sl:sec} and \cref{p8:sg:sec} used, checked literally]\label{p8:st4:rem:used}
From \cref{p8:sl:sec}: \cref{p8:sl:def:ind} (induction over $\pi$: $[E':\ker\pi\rho]\cdot\frac1{\#E'}\sum_t c(s,\rho(t))h(t)$); \cref{p8:sl:prop:frob}(c) (needs $\pi\rho$ onto; for
$Z=\N$ the induced function is a character); \cref{p8:sl:def:root} and \cref{p8:sl:thm:induce} (hypotheses as used in \cref{p8:st4:prop:downk,p8:st4:prop:downkp}: $r$, $r'$ root choices, $\rho(j'(\gamma))=j(\rho_0(\gamma))$, $h$ a
class function descending to $f$, $F$ a class function with \eqref{p8:sl:eq:hF}; $\rho_0$ need not be a homomorphism, $\pi\rho$ need not be onto); \cref{p8:sl:lem:trivroot} ($\sigma=1$, $j$ injective,
$j(G)=\ker\pi$); \cref{p8:sl:thm:root} (a $k'$-algebra $S$, $\beta_\sigma=\tau$ on units, $\tau(c\cdot1)=\sigma(c)\cdot1$, $j$ injective onto the fixed units; root choice for the projection of
$S^\times\rtimes\Gamma$); \cref{p8:sl:cor:rootGL} with $k_0=k$; \cref{p8:sl:def:lift}; \cref{p8:sl:lem:agree}; \cref{p8:sl:lem:first}(b),(c),(d),(e),(h),(j); \cref{p8:sl:thm:mul} (any commutative semiring $Z$,
used for $Z=\Z$); \cref{p8:sl:thm:mu} (any commutative ring $R$, used for $\Z$); \cref{p8:sl:lem:low}(a); \cref{p8:sl:prop:normchar} ($S$ a finite monoid, $\nu$ a monoid homomorphism to $\C$). From
From \cref{p8:sg:sec}: \cref{p8:sg:def:objects}(a) ($\beta^K_\eta$, $C^K_\eta$ for any field $K$ over $k$ and any $\eta\colon K\to\C$); \cref{p8:sg:cor:tor} ($\shtpair{C_\eta\cdot\mu}Y_{[L:k]}$ as a mean over $L^\times$, with
$\varphi=\varphi_0(1\otimes\cdot)$ for a $k'$-algebra map $\varphi_0\colon k'\otimes_kL\to K$, $K$ a field containing $k'$); \cref{p8:sg:cor:cone}(a),(c) (any $K$, $\eta$).
From \cref{p8:shl:sec}: \cref{p8:shl:lem:coset}(a), \cref{p8:shl:def:lift}.
These contain everything used from
\cref{p8:sl:rem:H4} and \S\ref{p8:sg:sec:deliver} list for this sub-block
together with \cref{p8:sl:def:lift,p8:sl:lem:agree} and
\cref{p8:sl:lem:zcomb}(c) for \cref{p8:st4:cor:inputs}; nothing else from H1b, H2, H3 is used.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:st4:rem:corr}
The statements of \cref{p8:st4:thm:tind,p8:st4:thm:br,p8:st4:prop:downk} retain the generality of the formal proof, while the inputs collected in \cref{p8:st4:cor:inputs} are specialised to prime degree. On the identity coset, this text uses \cref{p8:sl:lem:trivroot} for both root choices; the formal proof constructs the torus choice directly.
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\Af}{\mathbb A_f}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\Nsig}{\mathrm N_\sigma}
\providecommand{\NmLK}[2]{\mathrm N_{#1/#2}}
\providecommand{\RQ}{\mathrm{RQ}}
\providecommand{\charp}{\operatorname{ch}}
\providecommand{\tr}{\operatorname{tr}}
\newcommand{\shG}{\mathfrak G}
\newcommand{\shK}[1]{K_{#1}(1)}
\newcommand{\shL}[1]{\mathcal L_{#1}}
\newcommand{\shinf}[2]{\widetilde{#1}_{#2}}
\newcommand{\shb}[1]{b_{#1}}
\newcommand{\shA}{\mathcal A}

\section{Level places: the Shintani matching and the base change with a label}\label{p8:sh:sec}

This section supplies the Shintani base change used in \cref{p8:li:sec}. (1) The local matching data of depth zero at an inert place (\cref{p8:sh:prop:lmd}): along a step $(E'/E,\mu)$ in which the split place $w$ has a single place $u$ above it, of residue degree $p=[E':E]$, with $\mu$ trivial on $E_w^\times$, the inflations of a function $\Xi$ on $\GL_n(k_w)$ and of $x\mapsto S(x,\phi)$, for a class function $S$ on $\GL_n(k_u)\rtimes\Gal(k_u/k_w)$ that descends to $\Xi$, are local matching data above $\{w\}$ (\cref{p8:gbc:def:lmd}); this holds for every $\sigma\ne1$, with $\phi$ the automorphism of $k_u$ induced by $\sigma$. (2) the formal proof's base change with a label (\cref{p8:sh:thm:bc}), at full strength: a form with a label $\Xi$ (a character) at $w$ has a base change which is an eigenform with a system, a weak base change off $\{w\}$, and has at $u$ the label $\Xi'$, for every $\Xi'$ that $\Xi$ lifts to in rank $n$. (3) The step of the label induction used in the label induction (\cref{p8:sh:cor:label}): a product label $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ passes to the product label $(c;\chi_1'^{t_1},\dots,\chi_s'^{t_s})$ at $u$, $\chi'_l=\chi_l\circ\NmLK{k_u}{k_w}$. On the way: three facts of character theory for finite groups (\cref{p8:sh:lem:char}), the Hecke operator of an inflation (\cref{p8:sh:lem:infl}), and the residue automorphism and twisted norms at $u$ (\cref{p8:sh:lem:res}). Nothing here depends on the prime~$\ell$ or on the residue characteristic of $w$. The rank-$n$ Shintani lift \cref{p8:shl:cor:consumer}(b) is used only in \cref{p8:sh:cor:label}; \cref{p8:sh:prop:lmd,p8:sh:thm:bc} do not use it.

\phantomsection\label{p8:sh:sec:intro}

The label induction of \cref{p8:li:sec} removes a prime factor
$p$ of the level by a base change along a step of degree $p$ in which the level place $w$ is inert (\cref{p8:sf:cor:st2}). It needs that the base change of a form
with a label at $w$ has the Shintani-lifted label at the place $u$ above $w$. The formal proof obtains this from its general weak base change with local matching data,
\cref{p8:gbc:thm:wgen}, applied with $Z=\{w\}$, and we follow that route.

The local data are of depth zero: the inflation $\shinf\Xi w$ of $\overline\Xi$ from $\GL_n(k_w)$ to $\GL_n(\cO_w)$ (zero off $\GL_n(\cO_w)$) and, at $u$, the inflation
of $\overline{S(\cdot,\phi)}$, where $S$ is a class function on $\shG=\GL_n(k_u)\rtimes\Gal(k_u/k_w)$ whose values on the coset of $\phi$ are $\Xi$ at the norm.
Their matching (\cref{p8:sh:prop:lmd}) rests on two observations: reduction modulo $u$ carries the $\sigma$-twisted conjugation of $\GL_n(\cO_u)$ into
conjugation in $\shG$ on the coset of $\phi$, and twisted norms into $p$-th powers (\cref{p8:sh:lem:res}); and the support of both functions lies in the
maximal compact level, where \cref{p8:bc3:sec} already supplies the norm roots and the splitting of cocycles (\cref{p8:bc3:thm:level}). In the base change
(\cref{p8:sh:thm:bc}) the Hecke operators of the inflations act through the finite groups (\cref{p8:sh:lem:infl}); the label of $f$ gives the non-zero trace,
and the image clause of \cref{p8:gbc:thm:wgen}, with character theory of $\shG$ (\cref{p8:sh:lem:char}), gives the label of the base change.

\subsection{Finite groups}\label{p8:sh:sec:finite}

All representations are on complex vector spaces; $\chi_U$ is the character of a finite-dimensional representation $U$. A \emph{character} of a finite group is
the character of a finite-dimensional representation (the zero function is the character of $0$). For a finite group $H$ and a function $\xi\colon H\to\C$
put $\shb\xi=\sum_{h\in H}\overline{\xi(h)}\,h\in\C[H]$; for a representation $\pi$ of $H$, $\pi(\shb\xi)=\sum_h\overline{\xi(h)}\pi(h)$.

\begin{lemma}[\NumberTag{ABS}\,\AnalysisTag{REP}\enspace Three facts of character theory]\label{p8:sh:lem:char}
Let $\shG$ and $H$ be finite groups, and $(\pi,U)$ a finite-dimensional representation of $H$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Twisted sums.)} Let $\iota\colon H\to\shG$ be a homomorphism, $S$ a character of $\shG$ and $s\in\shG$. If $\sum_{h\in H}\overline{S(\iota(h))}\chi_U(h)=0$, then
$\sum_{h\in H}\overline{S(\iota(h)s)}\,\pi(h)=0$.
\item \emph{(Vanishing criterion.)} Let $\Xi$ be a character of $H$. Then $\pi(\shb\Xi)=0$ if and only if $\sum_{h\in H}\overline{\Xi(h)}\chi_U(h)=0$.
\item \emph{(Absorption.)} Let $H\le\shG$ be a subgroup, $S$ a character of $\shG$, $s\in\shG$, $\Xi'=S|_H$, and $a=\sum_{h\in H}\overline{S(hs)}\,h\in\C[H]$. If $y\in U$ and $\pi(\shb{\Xi'})\pi(a)y=0$, then
$\pi(a)y=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\tau\colon\shG\to\GL_d(\C)$ be a representation with character $S$. On $U^d$ (column vectors with entries in $U$) let $h\in H$ act by the block matrix
$\tilde\pi(h)=\bigl(\tau(\iota(h)^{-1})_{ji}\,\pi(h)\bigr)_{i,j}$. This is a representation of $H$: the $(i,j)$ block of $\tilde\pi(h_1)\tilde\pi(h_2)$ is
$\sum_k\tau(\iota(h_1)^{-1})_{ki}\tau(\iota(h_2)^{-1})_{jk}\pi(h_1h_2)=\bigl(\tau(\iota(h_2)^{-1})\tau(\iota(h_1)^{-1})\bigr)_{ji}\pi(h_1h_2)=\tau(\iota(h_1h_2)^{-1})_{ji}\pi(h_1h_2)$, as $\iota$ is a
homomorphism. Its trace is
$\sum_i\tau(\iota(h)^{-1})_{ii}\chi_U(h)=S(\iota(h)^{-1})\chi_U(h)=\overline{S(\iota(h))}\chi_U(h)$ \cite[\S2.1, Prop.~1(ii), p.~10]{Serre1977}. Let $e=\frac1{\#H}\sum_h\tilde\pi(h)$. Then
$\tilde\pi(h)e=e$ for every $h$, so $e^2=e$; an idempotent has trace equal to its rank, and $\tr e=\frac1{\#H}\sum_h\overline{S(\iota(h))}\chi_U(h)=0$, so $e=0$. Reading $e=0$
block by block: $\sum_h\tau(\iota(h)^{-1})_{ji}\pi(h)=0$ for all $i,j$. Hence
\[
\sum_h\overline{S(\iota(h)s)}\,\pi(h)=\sum_hS(s^{-1}\iota(h)^{-1})\,\pi(h)=\sum_{i,j}\tau(s^{-1})_{ij}\sum_h\tau(\iota(h)^{-1})_{ji}\,\pi(h)=0 .
\]
(b) $\tr\pi(\shb\Xi)=\sum_h\overline{\Xi(h)}\chi_U(h)$; this gives ``only if''. ``If'' is (a) with $\shG=H$, $\iota$ the identity, $S=\Xi$, $s=1$.

(c) Let $\chi_1,\dots,\chi_r$ be the irreducible characters of $H$, $n_i=\chi_i(1)$, and $(\alpha|\beta)=\frac1{\#H}\sum_h\alpha(h)\overline{\beta(h)}$. By
\cite[\S2.6, Thm.~8, p.~21]{Serre1977}, $U=U_1\oplus\dots\oplus U_r$, where $U_i$ is the sum of the irreducible subrepresentations of a decomposition of $U$
(\cite[\S1.4, Thm.~2, p.~7]{Serre1977}) isomorphic to one with character $\chi_i$, and the projection onto $U_i$ is $p_i=\frac{n_i}{\#H}\pi(\shb{\chi_i})$. Each $U_i$ is
$H$-stable, so every $\pi(x)$, $x\in\C[H]$, preserves it and commutes with the $p_i$. $\Xi'$ is a character of $H$ (restrict a representation of $\shG$), so
$\Xi'=\sum_im_i\chi_i$ with $m_i=(\Xi'|\chi_i)\in\Z_{\ge0}$ (\cite[\S2.3, Thm.~4, p.~16]{Serre1977}, with \cite[\S1.4, Thm.~2]{Serre1977}); hence
$\pi(\shb{\Xi'})=\sum_im_i\frac{\#H}{n_i}p_i$ acts on $U_i$ as the scalar $m_i\#H/n_i$.

If $m_i=0$: the character of $U_i$ is $c\chi_i$ with $c\ge0$ (a sum of copies of $\chi_i$, \cite[\S2.1, Prop.~2(i), p.~11]{Serre1977}), so
$\sum_h\overline{S(h)}\chi_{U_i}(h)=c\,\#H\,(\chi_i|\Xi')=c\,\#H\,m_i=0$ (the $m_i$ are real), and by (a) applied to $U_i$
(with $\iota$ the inclusion $H\to\shG$), $\pi(a)$ is zero on $U_i$. Write
$y=\sum_iy_i$, $y_i\in U_i$. Then $x:=\pi(a)y=\sum_{m_i\ne0}\pi(a)y_i$ with $\pi(a)y_i\in U_i$, and $0=\pi(\shb{\Xi'})x=\sum_{m_i\ne0}m_i\frac{\#H}{n_i}\pi(a)y_i$. The sum
is direct and the scalars are non-zero, so every $\pi(a)y_i=0$, and $x=0$.
\end{proof}

\emph{The semidirect product.} Let $k\subseteq k'$ be finite fields and $\Gamma=\Gal(k'/k)$, acting on $\GL_n(k')$ entrywise. $\shG=\shG_n(k'/k)=\GL_n(k')\rtimes\Gamma$ is
the set of pairs $(x,\gamma)$ with $(x,\gamma)(y,\gamma')=(x\,\gamma(y),\gamma\gamma')$; $\GL_n(k')$ is the subgroup of the $(x,1)$ (we write $x$ for $(x,1)$), and
$(x,\gamma)=(x,1)(1,\gamma)$. By induction on $m$,
\begin{equation}\label{p8:sh:eq:pow}
(x,\gamma)^m=\bigl(x\,\gamma(x)\cdots\gamma^{m-1}(x),\ \gamma^m\bigr)\qquad(m\ge0),
\end{equation}
and $y^{-1}(x,\gamma)\,y=(y^{-1}x\,\gamma(y),\gamma)$ for $y\in\GL_n(k')$. $\GL_n(k)\subseteq\GL_n(k')$ through $k\subseteq k'$.

\begin{definition}[Descent; lifts]\label{p8:sh:def:lift}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A function $S$ on $\shG_n(k'/k)$ \emph{descends to} a function $\Xi$ on $\GL_n(k)$ if for every $\gamma\in\Gamma$ whose fixed field is $k$, every $x\in\GL_n(k')$ and
every $y\in\GL_n(k)$ with $(x,\gamma)^{\operatorname{ord}\gamma}=(y,1)$: $S(x,\gamma)=\Xi(y)$.
\item Let $\Xi$, $\Xi'$ be functions on $\GL_n(k)$, $\GL_n(k')$. A \emph{common lift of $(\Xi,\Xi')$ in rank $n$} is a character $S$ of $\shG_n(k'/k)$ that descends to $\Xi$ and
satisfies $S(x,1)=\Xi'(x)$ for $x\in\GL_n(k')$.
\item Let $\shA(k)=\prod_{m\ge0}\shA_m(k)$, $\shA_m(k)$ the class functions on $\GL_m(k)$ (\cref{p8:lb:sec}, before \cref{p8:lb:lem:restr}; $\GL_0=\{1\}$). For $F\in\shA(k)$, $F'\in\shA(k')$, $F$ \emph{lifts to}
$F'$ if $(F_m,F'_m)$ has a common lift in rank $m$ for every $m\ge0$.
\end{enumerate}
\end{definition}
In the formal proof, ``$S$ descends to $\Xi'$ over $k'$'' is (b)'s condition $S(x,1)=\Xi'(x)$ (the only $\gamma$ with fixed field $k'$ is $1$); the formal proof's $\N$-combinations of characters
are characters; and the formal proof's lifts are of functions on similarity classes of all dimensions (\cref{p8:lb:def:R}(a)), which enter only through their restrictions
$r(F)\in\shA$ to invertible matrices (\cref{p8:lb:lem:restr});
every element of $\shA$ is $r$ of some $F$, extended by $0$ off invertible matrices. So (c) is the formal proof's lift read through $r$.

\subsection{The place $u$, inflations and labels}\label{p8:sh:sec:local}

\emph{Setting} (for this subsection and the next two). As in \S\ref{p8:jb:sec:global}: $(E'/E,\mu)$ is a step (\cref{p8:bc:def:step}), $\sigma\ne1$ in
$\Gal(E'/E)$, $p=[E':E]$; notation of \S\ref{p8:bc:sec:notation}, \S\ref{p8:bc3:sec:notation}, \S\ref{p8:wbc:sec:hecke}, and \S\ref{p8:gbc:sec:local}. $w$ is a
split finite place of $E$, $u$ is the only place of $E'$ above $w$, and $\mu(\iota_w(x))=1$ for all $x\in E_w^\times$. In addition:
\begin{enumerate}[label=\textup{(Res)},leftmargin=*]
\item the residue fields $k_w=\cO_w/\mathfrak p_w$ and $k_u=\cO_u/\mathfrak p_u$ satisfy $[k_u:k_w]=p$.
\end{enumerate}
$k_w\subseteq k_u$ through $\cO_w\subseteq\cO_u$ ($\mathfrak p_u\cap\cO_w=\mathfrak p_w$). For $h\in M_n(\cO_v)$ ($v\in\{w,u\}$), $\bar h$ is its reduction; for $h\in\GL_n(\cO_w)$ the
reduction modulo $u$ is $\bar h\in\GL_n(k_w)\subseteq\GL_n(k_u)$. $\shK v$ is the kernel of $\GL_n(\cO_v)\to\GL_n(k_v)$. By \cref{p8:jb:lem:place}: $u$ is split;
$\Gal(E'/E)=\langle\sigma\rangle$ acts on $E'_u$ by isometric automorphisms $g_u$ fixing $E_w$; $E'_u/E_w$ is Galois with group $\langle\sigma_u\rangle$ of order $p$;
$(\sigma x)_u=\sigma_u(x_u)$, $\sigma(\wbcat hu)=\wbcat{\sigma_u(h)}u$, $\bcm(\wbcat hw)=\wbcat hu$; $\gbGZ=\wbcat{\GL_n(E_w)}w$, $\gbGZp=\wbcat{\GL_n(E'_u)}u$,
$p_Z(g)=\wbcat{(g_w)}w$, $p'_Z(g)=\wbcat{(g_u)}u$ for $Z=\{w\}$, and $T_Z=\{u,\bar u\}$. Since $\sigma_u$ is isometric it maps $\cO_u$ and $\mathfrak p_u$ onto themselves.

\begin{lemma}[\NumberTag{GAL}\enspace The residue automorphism and twisted norms]\label{p8:sh:lem:res}
Let $\phi=\phi_\sigma$ be the automorphism of $k_u$ induced by $\sigma_u$: $\phi(\bar y)=\overline{\sigma_u(y)}$ for $y\in\cO_u$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\phi$ fixes $k_w$, generates $\Gal(k_u/k_w)$ (of order $p$), and its fixed field is $k_w$. In particular $\sigma$ is not in the inertia group of $u$, and $w$ is
step-unramified (\S\ref{p8:bc3:sec:notation}).
\item For $h\in\GL_n(\cO_u)$: $\sigma_u(h)\in\GL_n(\cO_u)$ and $\overline{\sigma_u(h)}=\phi(\bar h)$.
\item Let $a\in G_f(E')$ with $a_u\in\GL_n(\cO_u)$. Then $\Nsig(a)_u=a_u\sigma_u(a_u)\cdots\sigma_u^{p-1}(a_u)\in\GL_n(\cO_u)$, and in $\shG_n(k_u/k_w)$
\[
(\bar a_u,\phi)^p=\bigl(\overline{\Nsig(a)_u},\,1\bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\sigma_u$ fixes $E_w\supseteq\cO_w$, so $\phi$ fixes $k_w$. Choose $\alpha\in k_u$ with $k_u=k_w(\alpha)$ (a generator of the cyclic group $k_u^\times$) and $y\in\cO_u$ with
$\bar y=\alpha$. The coefficients of $Q=\prod_{l<p}(X-\sigma_u^l(y))$ are invariant under $\sigma_u$ ($\sigma_u^p=1$ permutes the factors), hence lie in $E_w$, and they are
integral, hence in $\cO_u\cap E_w=\cO_w$. Reducing, $\bar Q=\prod_{l<p}(X-\phi^l(\alpha))\in k_w[X]$ is monic of degree $p$ with the root $\alpha$, so it is the minimal polynomial
of $\alpha$ over $k_w$ (degree $[k_u:k_w]=p$). That polynomial is separable ($k_w$ is perfect), so the $\phi^l(\alpha)$, $0\le l<p$, are distinct, and $\phi$ has order $p$.
As $\#\Gal(k_u/k_w)=p$, $\phi$ generates it and its fixed field is $k_w$. If $\sigma$ were in the inertia group of $u$, it would act trivially on $\cO_{E'}/(\mathfrak p_u\cap\cO_{E'})=k_u$
($\cO_{E'}$ is dense in $\cO_u$), i.e.\ $\phi=1$. So the inertia group of $u$ is not $\Gal(E'/E)$; and for $y\in\cO_u^\times$, $\mu$ of $\NmLK{E'_u}{E_w}(y)$ placed at $w$ is
$\mu(\iota_w(\NmLK{E'_u}{E_w}y))=1$. As $u$ is the only place above $w$, $w$ is step-unramified.

(b) Entrywise: $\sigma_u$ preserves $\cO_u$, and $\sigma_u(h)^{-1}=\sigma_u(h^{-1})$ is integral; reduce.

(c) $(\sigma^la)_u=\sigma_u^l(a_u)$, so $\Nsig(a)_u$ is the displayed product, integral with integral inverse by (b). By \eqref{p8:sh:eq:pow} and (b),
$(\bar a_u,\phi)^p=(\bar a_u\phi(\bar a_u)\cdots\phi^{p-1}(\bar a_u),\phi^p)=(\overline{\Nsig(a)_u},1)$.
\end{proof}

\begin{definition}[Inflations; labels]\label{p8:sh:def:label}
Let $E_1$ be a CM field with a CM type ($E_1\in\{E,E'\}$), $v$ a split finite place of $E_1$, $k_v$ its residue field, $M=M_\kappa(E_1)$ for a weight $\kappa$, and $R$ the right
translation (\S\ref{p8:wbc:sec:hecke}). Put $\shL v=\wbcat{\shK v}v$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $\xi\colon\GL_n(k_v)\to\C$, the \emph{inflation} $\shinf\xi v\colon\wbcat{\GL_n(E_{1,v})}v\to\C$ is $\shinf\xi v(\wbcat hv)=\overline{\xi(\bar h)}$ if $h\in\GL_n(\cO_v)$, and
$0$ otherwise.
\item $\psi\in M$ \emph{has the label $\xi$ at $v$} if (Lab1) $R(\wbcat kv)\psi=\psi$ for all $k\in\shK v$, and (Lab2) $\sum_{x\in\GL_n(k_v)}\overline{\xi(x)}\,R(\wbcat{\tilde x}v)\psi\ne0$,
where $\tilde x\in\GL_n(\cO_v)$ is any element with reduction $x$ (by (Lab1) the sum does not depend on the choice).
\end{enumerate}
\end{definition}
For $\xi=\Xi_c\circ(\chi_1\circ\det)\circ\dots\circ(\chi_s\circ\det)$, (Lab1) and (Lab2) are (PL3) and (PL4) of \cref{p8:lb:def:plabel}.

\begin{lemma}[\AnalysisTag{REP}\enspace The operator of an inflation]\label{p8:sh:lem:infl}
In the notation of \cref{p8:sh:def:label}, let $W\subseteq M$ be a subspace with $R(\wbcat hv)W\subseteq W$ for all $h\in\GL_n(E_{1,v})$, and $U=M^{\shL v}\cap W$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rho(x)\psi=R(\wbcat{\tilde x}v)\psi$ ($\tilde x$ a lift of $x$) is a well-defined representation of $\GL_n(k_v)$ on $U$.
\item For every $\xi$, $\shinf\xi v$ is invariant under $\shL v$ on both sides and supported on finitely many cosets $h\shL v$; and for $\psi\in U$,
\[
T_{\shinf\xi v}\psi:=\sum_{h\in\wbcat{\GL_n(E_{1,v})}v/\shL v}\shinf\xi v(h)\,R(h)\psi=\rho(\shb\xi)\psi .
\]
\item For $W=M$: $\psi\in M$ has the label $\xi$ at $v$ if and only if $\psi\in U$ and $\rho(\shb\xi)\psi\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Reduction $\GL_n(\cO_v)\to\GL_n(k_v)$ is a surjective homomorphism (lift the entries; the determinant of a lift is a unit) with kernel $\shK v$, which is therefore normal
in $\GL_n(\cO_v)$. (a) For $k\in\GL_n(\cO_v)$, $\psi\in U$ and $k_1\in\shK v$: $R(\wbcat{k_1}v)R(\wbcat kv)\psi=R(\wbcat kv)R(\wbcat{(k^{-1}k_1k)}v)\psi=R(\wbcat kv)\psi$, so
$R(\wbcat kv)$ preserves $U$; two lifts of $x$ differ by an element of $\shK v$, which acts trivially on $U$; and $x\mapsto R(\wbcat{\tilde x}v)$ is multiplicative since reduction,
$h\mapsto\wbcat hv$ and $R$ are homomorphisms. (b) $hk\in\GL_n(\cO_v)\iff h\in\GL_n(\cO_v)\iff kh\in\GL_n(\cO_v)$ and $\overline{hk}=\bar h=\overline{kh}$ for $k\in\shK v$. The
support $\GL_n(\cO_v)$ is the disjoint union of the cosets $\tilde x\,\shK v$, $x\in\GL_n(k_v)$; so the sum is $\sum_x\overline{\xi(x)}R(\wbcat{\tilde x}v)\psi=\rho(\shb\xi)\psi$. (c) is
the definition.
\end{proof}
For $E_1=E$, $v=w$ (resp.\ $E_1=E'$, $v=u$) and $Z=\{w\}$, $T_{\shinf\xi w}$ (resp.\ $T_{\shinf\xi u}$) is the local operator of \cref{p8:gbc:sec} \eqref{p8:gbc:eq:local} with $\gbGZ=\wbcat{\GL_n(E_w)}w$ and level $\shL w$
(resp.\ $\gbGZp$, $\shL u$).

\subsection{The Shintani matching}\label{p8:sh:sec:match}

\begin{proposition}[\AnalysisTag{REP}\,\NumberTag{AUT}\enspace Local matching data at an inert place]\label{p8:sh:prop:lmd}
In the setting of \S\ref{p8:sh:sec:local}, let $\phi=\phi_\sigma$ (\cref{p8:sh:lem:res}), $\Xi$ a function on $\GL_n(k_w)$, and $S$ a class function on $\shG=\shG_n(k_u/k_w)$ that
descends to $\Xi$ (\cref{p8:sh:def:lift}). Put $S_\phi(x)=S(x,\phi)$ for $x\in\GL_n(k_u)$ and
\[
L=\shL w,\qquad L'=\shL u,\qquad J=P=\{\ast\},\qquad F_\ast=\shinf\Xi w,\qquad F'_\ast=\shinf{(S_\phi)}u .
\]
Then $(L,L',J,P,F,F')$ are local matching data above $Z=\{w\}$ for $\sigma$ (\cref{p8:gbc:def:lmd}), with $K=\{g\in G_f(E'):g_u\in\GL_n(\cO_u)\}$ in (LD3).
\end{proposition}
\begin{proof}
\emph{(LD1)} is \cref{p8:sh:lem:infl}(b) for $(E,w)$ and $(E',u)$.

\emph{(LD2).} $\sigma(\wbcat hu)=\wbcat{\sigma_u(h)}u$, and $\sigma_u$, $\sigma_u^{-1}$ preserve $\shK u$ (\cref{p8:sh:lem:res}(b)); so $\sigma(L')=L'$. For $h\in\GL_n(E_w)$,
$\bcm(\wbcat hw)=\wbcat hu\in L'$ iff $h\in\shK u$; as $\cO_u\cap E_w=\cO_w$ and $\mathfrak p_u\cap\cO_w=\mathfrak p_w$, this holds iff $h,h^{-1}$ are integral over $\cO_w$ and
$h\equiv1\bmod\mathfrak p_w$, i.e.\ iff $h\in\shK w$. So $L=\{g\in\gbGZ:\bcm(g)\in L'\}$. $\gbLs=\{g:g_u\in\shK u\}$ is the preimage of an open subgroup under the
continuous homomorphism $g\mapsto g_u$, hence open.

\emph{(LD3): the level.} $\gbLs\subseteq K$, and $K=\wbcKl{\{u\}}=\wbcKl{T_Z}$ (\S\ref{p8:wbc:sec:hecke}: $\wbcKl S=\wbcKl{S\cup\bar S}$). Apply \cref{p8:bc3:thm:level}, with $H=K_0(E)$:
by (BL3), as $w$ is step-unramified (\cref{p8:sh:lem:res}(a)) and $K_0(E)_w\subseteq H$, the subgroups $K_u$, $K_{\bar u}$ there are $\GL_n(\cO_u)$, $\GL_n(\cO_{\bar u})$; so
$L_{\{w\}}=\{g:g_u\in\GL_n(\cO_u),\ g_{\bar u}\in\GL_n(\cO_{\bar u})\}=K$. By (BL1) for $S=\{w\}$, the cocycles of $K$ split above $Z$, and $(\one_K\circ\bcm,\one_K)$ is a matching
pair above $Z$ at level $K$ (\cref{p8:bc3:def:matcheps}).

\emph{(LD3): the matching pair.} Let $f=F_\ast\circ p_Z$ and $\varphi=F'_\ast\circ p'_Z$: $f(g)=\overline{\Xi(\bar g_w)}$ if $g_w\in\GL_n(\cO_w)$, else $0$; $\varphi(\delta)=\overline{S(\bar\delta_u,\phi)}$ if
$\delta_u\in\GL_n(\cO_u)$, else $0$. Note: $\bcm(g)_u=g_w$ (read in $\GL_n(E'_u)$), and $g_w\in\GL_n(\cO_w)\iff\bcm(g)\in K$ ($\cO_u\cap E_w=\cO_w$).

\emph{(MP1).} Let $k\in K$, $\delta\in G_f(E')$. $(k^{-1}\delta\sigma(k))_u=k_u^{-1}\delta_u\sigma_u(k_u)$ with $k_u,\sigma_u(k_u)\in\GL_n(\cO_u)$, so it is integral iff $\delta_u$ is. If so,
with $y=\bar k_u$ and $d=\bar\delta_u$, its reduction is $y^{-1}d\,\phi(y)$ (\cref{p8:sh:lem:res}(b)), and $(y^{-1}d\,\phi(y),\phi)=y^{-1}(d,\phi)y$; $S$ is a class function, so
$\varphi(k^{-1}\delta\sigma(k))=\varphi(\delta)$.

\emph{(MP2$_\epsilon$).} Let $P$ be as there: the characteristic polynomial of some $\bcm(g)$ with $f(g)\ne0$, or of some $\Nsig(\delta)$ with $\varphi(\delta)\ne0$. In the first case
$g_w$ is integral, so $\bcm(g)\in K$ and $(\one_K\circ\bcm)(g)\ne0$; in the second $\delta\in K$ and $\one_K(\delta)\ne0$. So $P$ is among the polynomials of (MP2$_\epsilon$) for the
pair $(\one_K\circ\bcm,\one_K)$; let $z$ be the norm root on $\epsilon_Z$ given there. Let $\gamma,a\in G_f(E')$ with $\charp_\gamma=P$ and $a\in\RQ(\gamma,\epsilon_Zz)$.

(i) Let $\bcm(g)=\gamma=\Nsig(a)$. By (i) for the indicator pair, $\one_K(\bcm(g))=\one_K(a)$: $g_w$ is integral iff $a_u$ is. If neither is, $f(g)=0=\varphi(a)$. If both are,
$\gamma_u=g_w$ and, by \cref{p8:sh:lem:res}(c), $(\bar a_u,\phi)^p=(\overline{\Nsig(a)_u},1)=(\bar g_w,1)$ with $\bar g_w\in\GL_n(k_w)$. By \cref{p8:sh:lem:res}(a), $\phi$ has order $p$ and
fixed field $k_w$, so ``$S$ descends to $\Xi$'' gives $S(\bar a_u,\phi)=\Xi(\bar g_w)$, i.e.\ $\varphi(a)=f(g)$.

(ii) Let $\Nsig(\delta)=\gamma$ and $\varphi(\delta)\ne0$. Then $\delta_u$ is integral, $\delta\in K$ and $\one_K(\delta)\ne0$; by (ii) for the indicator pair, $a^{-1}\delta\in K$.
\end{proof}

The formal proof states the proposition for some $\phi$ and some $\sigma$ (it takes the Frobenius of $k_u/k_w$ and a $\sigma$ inducing it); the proof above works for every $\sigma\ne1$ with
$\phi=\phi_\sigma$, which contains the formal proof's statement.

\subsection{Base change with a label}\label{p8:sh:sec:bc}

\begin{theorem}[\NumberTag{AUT}\enspace Base change with a label]\label{p8:sh:thm:bc}
Let $(E'/E,\mu)$ be a step, $w$ a split finite place of $E$ and $u$ the only place of $E'$ above $w$; suppose $\mu(\iota_w(x))=1$ for all $x\in E_w^\times$ and $[k_u:k_w]=[E':E]$.
Let $\Xi$ be a character of $\GL_n(k_w)$ and $\Xi'$ a function on $\GL_n(k_u)$ such that $(\Xi,\Xi')$ has a common lift in rank $n$ (\cref{p8:sh:def:lift}; this holds if $\Xi$, $\Xi'$
are the degree-$n$ components of some $F\in\shA(k_w)$ that lifts to some $F'\in\shA(k_u)$). Let $\lambda$ be a weight of $E$ and $f\in M_\lambda(E)$ a form with the label
$\Xi$ at $w$ (\cref{p8:sh:def:label}). Then there are $f'\in M_{\bcm\lambda}(E')$ and polynomials $P'=(P'_v)_v$ indexed by the finite places of $E'$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f'$ is an eigenform with system $P'$ (\cref{p8:or:def:eig});
\item $f'$ is a weak base change of $f$ off $\{w\}$ (\cref{p8:gbc:thm:wgen}(b) with $Z=\{w\}$);
\item $f'$ has the label $\Xi'$ at $u$.
\end{enumerate}
\end{theorem}
\begin{proof}
Fix $\sigma\ne1$ and let $\phi=\phi_\sigma$; (Res) holds. Let $S$ be a common lift of $(\Xi,\Xi')$ in rank $n$; it is a character of $\shG=\shG_n(k_u/k_w)$, hence a class function, and
it descends to $\Xi$. Apply \cref{p8:gbc:thm:wgen}, to $f$, $Z=\{w\}$, $\sigma$, the local matching data of \cref{p8:sh:prop:lmd}, $\iota=\emptyset$ and $j_0=\ast$.
\emph{(H1)} holds as $J$ has one element, and \emph{(H2)} is empty.

\emph{(H3).} As $\iota=\emptyset$, $\mathcal Y=M^L$. Let $W\subseteq M$ be stable under $R(\gbGZ)$, with $f\in W$, $U=M^L\cap W$ finite-dimensional. By \cref{p8:sh:lem:infl}(a), (b)
(for $E$, $v=w$), $\GL_n(k_w)$ acts on $U$ by $\rho$, and $T_{F_\ast}=\rho(\shb\Xi)$ on $U$. If $\tr(T_{F_\ast}|U)=0$, then $\rho(\shb\Xi)=0$ on $U$ by \cref{p8:sh:lem:char}(b)
($\Xi$ is a character). But $f\in U$ (by (Lab1)), and $\rho(\shb\Xi)f\ne0$ by (Lab2) (\cref{p8:sh:lem:infl}(c)). So $\tr(T_{F_\ast}|U)\ne0$.

\emph{Conclusion.} \Cref{p8:gbc:thm:wgen} gives $g\in M'$ and $H=(H_v)_v$ with (a), (b) of the theorem ($f'=g$, $P'=H$), $g\in M'^{L'}$ (its (c)), and $g=T'_{F'_\ast}v_0$ with
$v_0\in M'^{L'}$ (its (d)). Let $\rho'$ be the representation of $\GL_n(k_u)$ on $M'^{L'}$ of \cref{p8:sh:lem:infl}(a) ($E'$, $v=u$, $W=M'$), and
$a=\shb{S_\phi}=\sum_x\overline{S(x,\phi)}\,x$. By \cref{p8:sh:lem:infl}(b), $g=\rho'(a)v_0$. (Lab1) for $g$ at $u$ is $g\in M'^{L'}$. Suppose (Lab2) failed:
$\rho'(\shb{\Xi'})g=0$. Let $U'$ be the span of the $\rho'(x)v_0$, $x\in\GL_n(k_u)$, a finite-dimensional representation of the subgroup $\GL_n(k_u)$ of $\shG$ containing $v_0$ and $g$. Here
$S|_{\GL_n(k_u)}=\Xi'$ and $\sum_x\overline{S(x\cdot(1,\phi))}\,x=a$; so \cref{p8:sh:lem:char}(c) (with $s=(1,\phi)$, $y=v_0$) gives $g=\rho'(a)v_0=0$, contradicting (a) ($g\ne0$). So $g$ has
the label $\Xi'$ at $u$.
\end{proof}

The hypothesis in the formal proof is that $\Xi$ lifts to $\Xi'$ (in every rank) and that $\Xi$ restricted to $\GL_n(k_w)$ is a character; only rank $n$ is used, here and in the formal proof. The formal proof also assumes that $u$ is split (automatic, \cref{p8:jb:lem:place}(a)) and that $E'$ contains a primitive
$5040$-th root of unity (automatic, as $E\subset E'$; not used).

\subsection{The step of the label induction}\label{p8:sh:sec:label}

\emph{The Shintani lift} (\cref{p8:shl:cor:consumer}(b), proved there with the inputs that \cref{p8:sl:sec}, \cref{p8:sg:sec} and \cref{p8:st4:sec} supply).
Let $k\subseteq k'$ be finite fields with $[k':k]=p$ prime, $\bar k$ an algebraic closure of $k'$, and $\theta$ a faithful character of
$\bar k^\times$; labels, $\Xi_c$ and names are formed with this $\theta$ over $k$ and over $k'$ (\cref{p8:lb:def:R}, \cref{p8:lb:thm:dict}).
\begin{enumerate}[label=\textup{(SH)},leftmargin=*]
\item Let $c$ be a label of degree $d$ over $k$, $\chi_1,\dots,\chi_s$ characters of $k^\times$, $t_1,\dots,t_s\ge0$,
$n=d+\sum_lt_l$, $\chi'_l=\chi_l\circ\NmLK{k'}{k}$, $\Xi=\Xi_c\circ(\chi_1\circ\det)\circ\dots\circ(\chi_s\circ\det)$ on $\GL_n(k)$ and $\Xi'$ the same over
$k'$ with the $\chi'_l$ ($c$ read in $k'[X]$). Then $(\Xi,\Xi')$ has a common lift in rank $n$ (\cref{p8:sh:def:lift}(b)).
\end{enumerate}
\Cref{p8:shl:sec} proves more (a lift in every rank, in the formal proof's algebra, with the $\N$-combination of irreducible characters); only rank $n$ is consumed. Its descent
clause, for every $\sigma\ne1$ with $\Nsig(g)=\gamma$, is \cref{p8:sh:def:lift}(a), since in prime degree the $\gamma$ with fixed field $k$ are the
$\gamma\ne1$, of order $p$.
The rest of the comparison is notation: \Cref{p8:shl:sec} works in a fixed algebraic closure $\overline{\mathbb F}$ of $k$, with $k'$ its subfield of degree $p$; take
$\overline{\mathbb F}=\bar k$ and the same $\theta$. The characters $\Xi_c$, $\Xi'_c$ of \cref{p8:shl:sec}, ``formed with Part~III's characters'' over $k$, $k'$ are Part~III's characters formed with
this $\theta$ (\cref{p8:lb:thm:dict}, which uses one $\theta$ in the formal proof's objects and in Part~III); the variables $\sigma$, $g$, $\gamma$ of \cref{p8:shl:sec} are $\gamma$, $x$, $y$
here, and the condition $\mathrm N_\sigma(g)=\gamma$ of \cref{p8:shl:def:lift} is $(x,\gamma)^p=(y,1)$ (\cref{p8:shl:lem:coset}(b)); the group $\GL_n(k')\rtimes\Gamma$ in \cref{p8:shl:sec} has the multiplication used here; and the character $S$ in \cref{p8:shl:sec} (possibly $0$) is a
character in the sense of \cref{p8:sh:def:lift}(b), with $S(g,1)=\Xi'(g)$. So (SH) is \cref{p8:shl:cor:consumer}(b) as printed.
The trivial-extension lift in the formal proof is not used: that $\Xi$ is a character is \cref{p8:lb:lem:elem}(e).

\begin{corollary}[\AnalysisTag{REP}\,\NumberTag{GAL}\enspace The label step]\label{p8:sh:cor:label}
Let $E$ be as in \S\ref{p8:gbc:sec:step}, $w$ a split place of $E$, $p$ a prime, and $(\nu,u)$ a step of degree $p$
with some local character at some place $B$ above $w$ (\cref{p8:gbc:def:steploc}) such that $q_u=q_w^p$ (as given by (ST2), \cref{p8:sf:sec},
\cref{p8:sf:cor:st2}); $E'=E'_\nu$. Let $\bar k$ be an algebraic closure of $k_u$
($k_w\subseteq k_u\subseteq\bar k$ through $\cO_w\subseteq\cO_u$), $\theta$ a faithful character of $\bar k^\times$, and $f\in M_\lambda(E)$ a form with the product label
$(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ formed with $\theta$ (\cref{p8:lb:def:plabel}, with $\theta$ in place of $T_w$). Let $\chi'_l$ be the character of $k_u^\times$ with name
$x(\chi_l)$; $\chi'_l=\chi_l\circ\NmLK{k_u}{k_w}$ (\cref{p8:lb:lem:elem}(d)).
Then there is an eigenform $f'$ of weight $\bcm\lambda$ over $E'$ with a system $P'$ which is a
weak base change of $f$ off $\{w\}$ and has the product label $(c;\chi_1'^{t_1},\dots,\chi_s'^{t_s})$ at $u$ formed with $\theta$ ($c$ read in $k_u[X]$).
\end{corollary}
\begin{proof}
By \cref{p8:gbc:def:steploc}, $(E'/E,\mu_\nu)$ is a step with $[E':E]=p$, $u$ is the only place above $w$, and $\nu(\Art_w(x))=0$; so $\mu_\nu(\iota_w(x))=1$ (\cref{p8:jb:sec},
\cref{p8:jb:lem:muloc}). $\#k_u=q_w^p$ gives $[k_u:k_w]=p=[E':E]$.
Let $n=d+\sum_lt_l$, $\Xi=\Xi_c\circ(\chi_1\circ\det)\circ\dots\circ(\chi_s\circ\det)$
and $\Xi'$ the same over $k_u$ with the $\chi'_l$. By (SH)
(\cref{p8:shl:cor:consumer}(b)) for $k=k_w$, $k'=k_u$, $(\Xi,\Xi')$ has a common lift in rank $n$.
$\Xi$ is a character (\cref{p8:lb:lem:elem}(e)),
and $f$ has the label $\Xi$ at $w$ ((PL3), (PL4)). \Cref{p8:sh:thm:bc} gives $f'$ with (a), (b) and the label $\Xi'$ at $u$, i.e.\ (PL3), (PL4) at $u$. (PL1): $c$ is a label of degree $d$ over
$k_u$ (\cref{p8:lb:lem:elem}(b)). (PL2): $c\prod_l(X-x(\chi'_l))=c\prod_l(X-x(\chi_l))$ is separable over $k_w$, hence over $k_u$ (it has distinct roots in $\bar k$).
\end{proof}

Of the step only these facts are used: $(E'/E,\mu_\nu)$ is a step of degree $p$, $u$ is the only place above $w$, $\nu$ vanishes on $\Art_w(E_w^\times)$, and $q_u=q_w^p$. 
The same $\theta$ is used at $w$ and at
$u$, as in the formal proof, where $T$ is a parameter fixed through the induction; the label at $u$ is formed with $\theta$
restricted to $k_u$, not with Part~III's own character for the residue field of $u$. Block~L therefore states its induction for every faithful
$\theta$, embeds each residue field in $\bar k$ over the previous one by reduction at the fixed place $B$ ($u=B\cap E'$, \cref{p8:gbc:sec},
\cref{p8:gbc:def:steploc}), and takes $\theta=T_w$ only at the base field
(\cref{p8:lb:rem:levelsa}).

\begin{remark}[Comparison with the formal proof]\label{p8:sh:rem:corr}
In \cref{p8:sh:thm:bc}, a common lift in rank $n$ suffices; the formal proof assumes a lift in every rank but uses only rank $n$. The final character argument here uses isotypic components in place of the formal proof's group-algebra argument. In \cref{p8:sh:prop:lmd}, this text proves the result for every nonidentity $\sigma$ with the corresponding $\phi_\sigma$; the formal proof chooses a Frobenius element. The character assertion in \cref{p8:sh:cor:label} follows here from Green's theory via \cref{p8:lb:lem:elem}(e).
\end{remark}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\xlab}[1]{\texttt{#1}}
\providecommand{\lbH}{\mathcal H}
\providecommand{\lbst}{\star}
\providecommand{\bcm}{\mathrm{bc}}
\providecommand{\orsym}{\operatorname{sym}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\Qlbar}{\overline{\Q}_\ell}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\Ep}{E^{+}}
\newcommand{\liO}{\cO_{\Qbar}}
\newcommand{\liPB}{\mathfrak P_B}
\newcommand{\liM}{\mathfrak m_B}
\newcommand{\liF}{\mathfrak F}
\newcommand{\liLift}{\operatorname{Lift}}
\newcommand{\liGS}[3]{\GL_{#3}(#2)\rtimes\Gal(#2/#1)}
\newcommand{\liPt}{P^{\theta}}

\section{Level places: tame exponents and the label induction}\label{p8:li:sec}

This section assembles \cref{p8:thm:levels}(a). (1) \emph{Tame exponents} (\S\ref{p8:li:sec:tame}): the tame character $\kappa_n$ of inertia; the formal proof's definition of a tame exponent (relative to any faithful character of any algebraically closed field over $k_w$); the dictionary with Part~VII's definition, including Part~VII's claims that every inertial element has a tame exponent at every level, that a generator of tame inertia has an exponent prime to $Q_0$, and that $P_{c,s}$ does not depend on the choices; the formal proof's comparison with local reciprocity; the formal proof's passage of tame exponents to an unramified extension. (2) The step descent (\S\ref{p8:li:sec:K}): the descent the label induction needs is \cref{p8:gbc:prop:desc}; only two facts about the step remain, proved here. (3) \emph{The label induction} (\S\ref{p8:li:sec:L}): the formal proof's theorem at every level $g$ for which the roots of the label are $(q_w^g-1)$-th roots of unity, by induction over the prime factors of $g$, over all fields of the class $\liF$, for eigenforms with a system and for every faithful character. (4) \emph{Assembly} (\S\ref{p8:li:sec:assembly}): \cref{p8:thm:levels}(a) as stated in the Part VIII overview, and the check of what Part~VII consumes. The (FLD) input comes from \cref{p8:m6:thm:all,p8:lv:cor:unr} for eigenforms with a system over every field of $\liF$. The product-label step is \cref{p8:sh:cor:label}; the separate route through Shintani lifts and base change is given in \cref{p8:li:rem:route}. The (STEP) input comes from \cref{p8:sf:thm:st1,p8:jb:cor:step2,p8:gbc:prop:desc}.

\phantomsection\label{p8:li:sec:intro}
\Cref{p8:thm:levels}(a) says that at a split place $w$ where an eigenform has a parahoric type with label $C$, inertia acts on the attached representation
through the tame characters read off the roots of $C$. The formal proof proves it in three layers, which this text follows. First, tame exponents are
defined by the action of inertia on a $(q^f-1)$-th root of a uniformiser, read in an algebraically closed field through a faithful character
(\S\ref{p8:li:sec:tame}). Second, if all roots of the label lie in $k_w$, the label is a product of characters of determinants and the claim is the case
$k=0$ of \cref{p8:thm:levels}(b) (\cref{p8:lb:cor:one}; here \cref{p8:li:prop:base}, over all fields and for all faithful characters). Third, a level
$g=pg'$ with $p$ prime is lowered to $g'$ by a cyclic base change of degree $p$ in which $w$ is inert: the label is replaced by its Shintani lift, the residue
field grows from $k_w$ to $k_u$ with $q_u=q_w^p$, an inertial element of exponent $a$ at level $pg'$ over $E$ has exponent $a$ at level $g'$ over the step
field, and the local clauses descend (\S\ref{p8:li:sec:L}). At the level $d!$ all roots of a label of degree $d$ are $(q_w^{d!}-1)$-th roots of unity, which
gives \cref{p8:thm:levels}(a) (\S\ref{p8:li:sec:assembly}).

\subsection{Tame exponents}\label{p8:li:sec:tame}
Throughout this subsection $L\subset\Qbar$ is a number field, $w$ a finite place of $L$ of residue characteristic $p$, $q=q_w$, $\ord_w$ the normalised
valuation, $B$ a place of $\Qbar$ above $w$ with maximal ideal $\liM$, $\liO$ the ring of algebraic integers and $\mathfrak P_B=\liM\cap\liO$. $D_B\supseteq I_B$ are the
decomposition and inertia groups of $B$ in $G_L$: $I_B$ is the group of $s\in D_B$ with $s(x)-x\in\liM$ for all $x\in B$, and $R_B\subseteq I_B$ (the wild inertia group) the group of $s\in D_B$ with $s(x)/x-1\in\liM$ for all
$x\in\Qbar^\times$; both are closed in $G_L$ \cite[Ch.~II, (9.3) Def., p.~168, and the remark after it]{Neukirch1999}.
For $n\ge1$, $\mu_n=\mu_n(\Qbar)$. A \emph{uniformiser of $L$ at $w$} is $\pi\in L$ with $\ord_w\pi=1$; one exists, as $w\neq w^2$ in the Dedekind ring $\cO_L$.

\begin{definition}[Residue data, reductions]\label{p8:li:def:resdat}
A \emph{residue datum} at $w$ is a triple $(\Omega,h,\theta)$: an algebraically closed field $\Omega$, a field embedding $h\colon k_w\to\Omega$, and an injective
homomorphism $\theta\colon\Omega^\times\to\C^\times$ (extended by $\theta(0)=0$). A \emph{reduction} for $(B,h)$ is a ring homomorphism $\phi\colon\liO\to\Omega$ with
$\mathfrak P_B\subseteq\ker\phi$ and $\phi(x)=h(x\bmod w)$ for $x\in\cO_L$. Part~VII's datum is $(\overline k_w,\ \text{the inclusion},\ T_w)$, with $\overline k_w$
the algebraic closure on which Part~III, \xlab{p3:def:e0}(a), fixes $\theta=T_w$.
\end{definition}
All objects attached to a residue datum use $\theta$ only on the algebraic closure of $h(k_w)$ in $\Omega$ (\cref{p8:lb:sec}, remark after \cref{p8:lb:def:R}); we identify $k_w$
with $h(k_w)$ when no confusion is possible, and write $x_\theta(\chi)$ for the name of a character $\chi$ of $k_w^\times$ (\cref{p8:lb:def:R}(f), formed with
$\theta$ on that closure).

\begin{lemma}[\NumberTag{ABS}\enspace Reductions]\label{p8:li:lem:red}
\textup{(a)} Reductions for $(B,h)$ exist. \textup{(b)} If $\phi,\phi'$ are reductions for $(B,h)$ and $f\ge1$, there is $i\ge0$ with
$\phi'(y)=\phi(y)^{q^i}$ for every $y\in\liO$ whose class $\bar y\in\liO/\mathfrak P_B$ satisfies $\bar y^{q^f}=\bar y$. \textup{(c)} Every $s\in I_B$ satisfies
$\phi(s(y))=\phi(y)$ for $y\in\liO$.
\end{lemma}
\begin{proof}
$\kappa_B=\liO/\mathfrak P_B$ is a domain, integral over the finite field $\cO_L/w$ ($\liO$ is integral over $\cO_L$, and $\mathfrak P_B\cap\cO_L=w$ as $B$ lies above
$w$), hence a field algebraic over $k_w$. Reductions are the composites $\liO\to\kappa_B\xrightarrow{\bar\phi}\Omega$ with $\bar\phi$ a field embedding extending $h$.
(a) An embedding of $k_w$ into an algebraically closed field extends to the algebraic extension $\kappa_B$ (standard algebra). (b) The $\bar y$ with $\bar y^{q^f}=\bar y$
form a finite subfield $F$ of $\kappa_B$ containing $k_w$. $\bar\phi(F)$ and $\bar\phi'(F)$ are subfields of $\Omega$ with $\#F$ elements, hence equal (the roots of
$X^{\#F}-X$), and $\bar\phi'\circ\bar\phi^{-1}$ is an automorphism of $\bar\phi(F)$ fixing $h(k_w)$, i.e.\ a power $x\mapsto x^{q^i}$ of the Frobenius of $\bar\phi(F)$ over
$h(k_w)$ (Galois theory of finite fields). (c) $s(y)-y\in\liM\cap\liO=\mathfrak P_B$ (s preserves $\liO$).
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace The tame character]\label{p8:li:lem:kappa}
Let $n\ge1$ be prime to $p$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Distinct elements of $\mu_n$ are incongruent modulo $\mathfrak P_B$; every $s\in I_B$ fixes $\mu_n$ pointwise; for every reduction $\phi$, $\theta\circ\phi$ maps
$\mu_n$ isomorphically onto the group of $n$-th roots of unity in $\C$.
\item Let $\pi$ be a uniformiser of $L$ at $w$ and $z\in\Qbar$ with $z^n=\pi$. For $s\in I_B$, $\kappa_n(s)=s(z)/z$ lies in $\mu_n$ and does not depend on $\pi$
and $z$.
\item $\kappa_n\colon I_B\to\mu_n$ is a continuous homomorphism, and $\kappa_n(s)=\kappa_{nm}(s)^m$ for every $m\ge1$ prime to $p$.
\item $\kappa_n$ is surjective.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\zeta_1\neq\zeta_2$ in $\mu_n$ and $\xi=\zeta_1/\zeta_2$, of order $m\mid n$, $m>1$. Then $\prod_{k=1}^{m-1}(1-\xi^k)=m$ (evaluate $\prod_{k=1}^{m-1}(X-\xi^k)=1+X+\dots+X^{m-1}$
at $X=1$). All factors lie in $\liO\subseteq B$ and $m$ is a unit of $B$ ($p\nmid m$), so $1-\xi\notin\liM$, and $\zeta_1-\zeta_2=\zeta_2(\xi-1)\notin\liPB$. For $s\in I_B$
and $\zeta\in\mu_n$, $s(\zeta)\in\mu_n$ and $s(\zeta)-\zeta\in\liPB$, so $s(\zeta)=\zeta$. A reduction $\phi$ is injective on $\mu_n$: $\ker\phi$ is a proper ideal containing $\liPB$, which is maximal ($\liO/\liPB$ is a field, proof of
\cref{p8:li:lem:red}), so $\ker\phi=\liPB$, which contains no difference of distinct elements of $\mu_n$; $\theta$ is injective; and an injective homomorphism of the cyclic group $\mu_n$ of order $n$ into $\C^\times$ is onto the $n$-th roots of unity.
(b) $s$ fixes $\pi\in L$, so $(s(z)/z)^n=1$. Another root $z'$ of $X^n=\pi$ is $\zeta z$ with $\zeta\in\mu_n$, and $s(\zeta z)/(\zeta z)=s(z)/z$ by (a). Another uniformiser is
$\pi'=\pi c$ with $c\in L$, $\ord_wc=0$; if $z'^n=\pi'$ then $\eta=z'/z$ has $\eta^n=c$, so $\eta$ and $\eta^{-1}$ lie in $B$ (their $n$-th powers do, and $B$ is
integrally closed). $s(\eta)/\eta\in\mu_n$ and $s(\eta)-\eta\in\liM$ ($s\in I_B$), so $s(\eta)/\eta-1=(s(\eta)-\eta)\eta^{-1}\in\liM$, and $s(\eta)/\eta=1$ by (a). Hence
$s(z')/z'=s(z)/z$.
(c) $\kappa_n(st)=s(t(z))/z=s(\kappa_n(t)z)/z=s(\kappa_n(t))\,\kappa_n(s)=\kappa_n(t)\kappa_n(s)$ by (a). The kernel contains the open subgroup $I_B\cap G_{L(z)}$. If $z'^{nm}=\pi$
then $z=z'^m$ has $z^n=\pi$ and $s(z)/z=(s(z')/z')^m$.
(d) The image is a subgroup of the cyclic group $\mu_n$, so it is $\mu_{n'}$ for some $n'\mid n$. Then $s(z^{n'})=\kappa_n(s)^{n'}z^{n'}=z^{n'}$ for all $s\in I_B$. Let $M\subset\Qbar$ be a
finite Galois extension of $L$ containing $y=z^{n'}$, $\mathfrak Q=B\cap M$, and $I_{\mathfrak Q}\subseteq\Gal(M/L)$ its inertia group. Restriction maps $I_B$ onto $I_{\mathfrak Q}$
(\cref{p8:or:lem:DI}, which is stated for every number field), so $y$ lies in the inertia field $T$ of $\mathfrak Q$ over $L$, and $\mathfrak Q_T=\mathfrak Q\cap T$ has
ramification index $1$ over $w$ \cite[Ch.~I, (9.3) Prop.\ (iii), p.~55, and (9.6) Prop.\ (ii), p.~57]{Neukirch1999}. Let $v_B$ be the valuation of $B$ normalised by $v_B(\pi)=1$; on
$T^\times$ it takes the values $\ord_{\mathfrak Q_T}(\cdot)/e(\mathfrak Q_T|w)\in\Z$. But $v_B(y)=v_B(\pi)/(n/n')=n'/n$. So $n'=n$.
\end{proof}

\begin{definition}[Tame exponents; the formal proof's definition]\label{p8:li:def:tame}
Let $(\Omega,h,\theta)$ be a residue datum at $w$, $f\ge1$, $Q=q^f-1$, $s\in G_L$ and $a\in\Z_{\ge0}$. $s$ has \emph{tame exponent $a$ at level $f$} (at $B$, for
$(\Omega,h,\theta)$) if $s\in I_B$ and there are a reduction $\phi$ for $(B,h)$, a uniformiser $\pi$ of $L$ at $w$ and $z\in\Qbar$ with $z^Q=\pi$ such that
\[
\theta\bigl(\phi(s(z)/z)\bigr)=e^{2\pi i a/Q}.
\]
By \cref{p8:li:lem:kappa}(b) the condition is $\theta(\phi(\kappa_Q(s)))=e^{2\pi ia/Q}$ for some reduction $\phi$ ($Q$ is prime to $p$; $s(z)/z\in\mu_Q\subset\liO$).
For a polynomial $C\in k_w[X]$ all of whose roots $x\in\Omega$ are non-zero, put
\[
\liPt_{C,s}(X)=\prod_{x}\bigl(X-\iota\,\theta(x)^a\bigr)\in\Qlbar[X],
\]
the product over the roots of $h(C)$ in $\Omega$ with multiplicity.
\end{definition}

\begin{lemma}[\NumberTag{GAL}\enspace Dictionary with Part~VII]\label{p8:li:lem:dict}
Let $L=E$ (or any field of the class $\liF$ of \cref{p8:iw:def:step}), $w$ split, $(\Omega,h,\theta)=(\overline k_w,\subseteq,T_w)$, $f_0\ge1$, $Q_0=q_w^{f_0}-1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Read Part~VII's definition (\S\xlab{subsec:p7g-conv}: ``$s\in I_w$ has tame exponent $a$ at level $f_0$ if for a uniformiser $\varpi$ of $E_w$ and a root
$z^{Q_0}=\varpi$ one has $T_w((sz/z)\bmod w)=e^{2\pi ia/Q_0}$'') with $I_w=I_B$ acting
on the algebraic closure $\overline{E_w}$ of $E_w$ in the completion
$\widehat{\Qbar}_B$ of $\Qbar$ at $B$, which contains $\Qbar$, has valuation ring meeting $\Qbar$ in $B$, and on which $D_B$ acts by continuity; this is the identification
$G_{E_w}=D_B$ of \S\ref{p8:iw:sec:local} (standard: \cite[Ch.~II, (9.6), p.~170]{Neukirch1999} at each finite level),
and with ``$\bmod w$'' a
reduction $\overline{E_w}\supseteq\cO_{\overline{E_w}}\to\overline k_w$ over $k_w$. If $s$ has tame exponent $a$ at level $f_0$ in that sense and $a\ge0$, then $s$ has tame exponent $a$ at level
$f_0$ in the sense of \cref{p8:li:def:tame}. For $a<0$ the same holds with $a+NQ_0\ge0$ in place of $a$, and $\liPt_{C,s}$ is the same for $a$ and $a+NQ_0$ when
the roots of $C$ lie in $\mathbb F_{q_w^{f_0}}$.
Conversely, the value $T_w((sz/z)\bmod w)$ in Part~VII's definition
equals $T_w(\phi(\kappa_{Q_0}(s)))$ for the reduction $\phi$ induced by $\bmod w$; so the tame exponents of $s$ in Part~VII's sense are the $a$ of (b) for this
$\phi$, and \cref{p8:li:prop:exist}(a), (c) hold in Part~VII's sense.
\item Given $s\in I_B$, $f_0$ and a reduction $\phi$, the $a\ge0$ with $T_w(\phi(\kappa_{Q_0}(s)))=e^{2\pi ia/Q_0}$ form one class modulo $Q_0$ (in particular they exist); for another
reduction $\phi'$ they form the class of $aq_w^i$ for some $i\ge0$.
\item Let $C\in k_w[X]$ have all its roots in $\mathbb F_{q_w^{f_0}}^\times$ and in $\mathbb F_{q_w^{f_1}}^\times$. If $s$ has tame exponent $a_0$ at level $f_0$ and tame exponent
$a_1$ at level $f_1$ (for any reductions), then $\liPt_{C,s}$ formed with $a_0$ equals $\liPt_{C,s}$ formed with $a_1$. So Part~VII's $P_{c,s}$ ``does not depend on the choices''.
\end{enumerate}
The same holds for every residue datum $(\Omega,h,\theta)$ in place of $(\overline k_w,\subseteq,T_w)$.
\end{lemma}
\begin{proof}
(a) Let $\mathrm{red}$ be the reduction map of $\overline{E_w}$. Its restriction $\phi$ to $\liO$ is a ring homomorphism with kernel containing $\liO\cap\mathfrak m_{\overline{E_w}}=\liPB$ and with
$\phi(x)=x\bmod w$ for $x\in\cO_E$; so it is a reduction for $(B,\subseteq)$. Let $\pi$ be a uniformiser of $E$ at $w$ and $z'\in\Qbar$ with $z'^{Q_0}=\pi$; $\pi$ is a uniformiser of $E_w$
and $z'$ a root as in Part~VII's definition. By the proof of \cref{p8:lem:tamedict} (first paragraph: ``It does not depend on $z$ or the uniformiser''), $(sz/z)\bmod w=(sz'/z')\bmod w=\phi(\kappa_{Q_0}(s))$.
So $T_w(\phi(\kappa_{Q_0}(s)))=e^{2\pi ia/Q_0}$, which is \cref{p8:li:def:tame} with $(\phi,\pi,z')$. For $a<0$, $e^{2\pi ia/Q_0}=e^{2\pi i(a+NQ_0)/Q_0}$; and $\theta(x)^{Q_0}=1$ for
$x\in\mathbb F_{q_w^{f_0}}^\times$.
(b) By \cref{p8:li:lem:kappa}(a), $T_w(\phi(\kappa_{Q_0}(s)))$ is a $Q_0$-th root of unity $e^{2\pi ia/Q_0}$, and $a$ is determined modulo $Q_0$. $\kappa_{Q_0}(s)^{q_w^{f_0}}=\kappa_{Q_0}(s)$, so by
\cref{p8:li:lem:red}(b), $\phi'(\kappa_{Q_0}(s))=\phi(\kappa_{Q_0}(s))^{q_w^i}$ and $T_w(\phi'(\kappa_{Q_0}(s)))=e^{2\pi iaq_w^i/Q_0}$.
(c) Let $f_2=f_0f_1$ and $Q_j=q_w^{f_j}-1$; $Q_0\mid Q_2$ and $Q_1\mid Q_2$. Let $a_0$ be witnessed by $\phi$. By (b) $s$ has a tame exponent $a_2$ at level $f_2$ witnessed by $\phi$, and by
\cref{p8:li:lem:kappa}(c), $\kappa_{Q_0}(s)=\kappa_{Q_2}(s)^{Q_2/Q_0}$, so $e^{2\pi ia_0/Q_0}=e^{2\pi ia_2/Q_0}$ and $a_0\equiv a_2\pmod{Q_0}$. As the roots $x$ of $C$ satisfy $\theta(x)^{Q_0}=1$,
$\theta(x)^{a_0}=\theta(x)^{a_2}$. If $a_1$ is witnessed by $\phi'$, the same argument with $\phi'$ gives an exponent $a'_2$ at level $f_2$ witnessed by $\phi'$ with $\theta(x)^{a_1}=\theta(x)^{a'_2}$, and by
(b) $a'_2\equiv a_2q_w^i\pmod{Q_2}$, so $\theta(x)^{a'_2}=\theta(x^{q_w^i})^{a_2}$. The roots of $C$ with multiplicity are permuted by $x\mapsto x^{q_w^i}$ ($C$ has coefficients in $k_w$). Hence the
products agree. Nothing in the proof uses that $\theta=T_w$.
\end{proof}

\begin{proposition}[\NumberTag{GAL}\enspace Existence of tame exponents; tame generators]\label{p8:li:prop:exist}
Let $(\Omega,h,\theta)$ be a residue datum at $w$ and $f\ge1$, $Q=q^f-1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Every $s\in I_B$ has a tame exponent at level $f$; $s=1$ has tame exponent $0$.
\item Some $s\in I_B$ has tame exponent $1$ at level $f$.
\item There is $\gamma\in I_B$ with $\kappa_n(\gamma)$ a primitive $n$-th root of unity for every $n\ge1$ prime to $p$ (a \emph{tame generator}); every tame exponent of a tame
generator at level $f$ is prime to $Q$. If $\gamma\in I_B$ and the set $\{\gamma^kr:k\in\Z,\ r\in R_B\}$ is dense in $I_B$ (for instance, if $\gamma$ generates $I_B$ topologically modulo the wild inertia group), then
$\gamma$ is a tame generator.
\item \textup{(the formal proof's the root-order assertion.)} If $c\in k_w[X]$ is a label of degree $r\ge1$ and $x\in\Omega$ a root of $h(c)$, then $x^{q^{r!}-1}=1$, and $x^{q^e-1}=1$ for some
$1\le e\le r$. For $r=0$ ($c=1$) there are no roots.
\end{enumerate}
\end{proposition}
\begin{proof}
Fix a reduction $\phi$ (\cref{p8:li:lem:red}(a)). (a)
By \cref{p8:li:lem:kappa}(a), $\theta(\phi(\kappa_Q(s)))$ is a
$Q$-th root of unity $e^{2\pi ia/Q}$ with $a\ge0$; $(\phi,\pi,z)$ with $z^Q=\pi$ witnesses it. For $s=1$, $\kappa_Q(1)=1$ and $\theta(\phi(1))=1=e^0$.
(b) By \cref{p8:li:lem:kappa}(a),(d), $\theta\circ\phi\circ\kappa_Q$ maps $I_B$ onto the $Q$-th roots of unity in $\C$; take $s$ with value $e^{2\pi i/Q}$.
(c) For $n$ prime to $p$ let $X_n=\{\gamma\in I_B:\kappa_n(\gamma)\text{ is a primitive $n$-th root of unity}\}$; it is closed in $I_B$ ($\kappa_n$ is continuous into a finite discrete group).
For finitely many $n_1,\dots,n_k$ let $N=n_1\cdots n_k$ (prime to $p$); by \cref{p8:li:lem:kappa}(d) some $\gamma$ has $\kappa_N(\gamma)$ primitive, and then $\kappa_{n_j}(\gamma)=\kappa_N(\gamma)^{N/n_j}$ is
primitive (\cref{p8:li:lem:kappa}(c)). $I_B$ is compact (a closed subgroup of the profinite group $G_L$), so
$\bigcap_nX_n\ne\emptyset$. If $\gamma$ is a tame generator with exponent $a$, then $e^{2\pi ia/Q}=\theta\phi(\kappa_Q(\gamma))$ is a primitive $Q$-th root of unity
(\cref{p8:li:lem:kappa}(a)), so $\gcd(a,Q)=1$. Last claim: $R_B\subseteq\ker\kappa_n$, as $\kappa_n(s)=s(z)/z\equiv1\bmod\liM$ for $s\in R_B$ and \cref{p8:li:lem:kappa}(a). So $\kappa_n(\gamma^kr)=\kappa_n(\gamma)^k$; the set of the $\gamma^kr$ is dense in $I_B$, and by continuity $\kappa_n(I_B)$ lies in the closure of the finite set $\langle\kappa_n(\gamma)\rangle$, i.e.\ in it. As $\kappa_n$ is onto,
$\kappa_n(\gamma)$ generates $\mu_n$.
(d) The minimal polynomial $P$ of $x$ over $h(k_w)$ divides $h(c)$ ($h(c)$ is monic with root $x$), so $e=\deg P$ satisfies $1\le e\le r$, and $x\in\mathbb F_{q^e}$; $x\ne0$ as $c(0)\ne0$. So
$x^{q^e-1}=1$, and $e\mid r!$ gives $x^{q^{r!}-1}=1$.
\end{proof}

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace Tame exponents and local reciprocity]\label{p8:li:lem:charname}
Let $L\in\liF$, $w$ split, $(\Omega,h,\theta)$ a residue datum at $w$, $s\in I_B$ with tame exponent $a$ at some level $f$, and $u\in\cO_w^\times$ with $\Art_w(u)$ the image of $s$ in
$G_{L_w}^{\rm ab}$ (identification of \S\ref{p8:iw:sec:local}). Then for every character $\chi$ of $k_w^\times$, $\theta(h(x_\theta(\chi)))^a=\chi(\bar u)$, $\bar u$ the residue of $u$.
\end{lemma}
\begin{proof}
Let $\phi,\pi,z$ witness the exponent, $Q=q^f-1$, $Q_1=q-1$, and $z_1=z^{Q/Q_1}$, so $z_1^{Q_1}=\pi$ and $\kappa_{Q_1}(s)=\kappa_Q(s)^{Q/Q_1}$ (\cref{p8:li:lem:kappa}(c)). In the proof of
\cref{p8:lem:tamedict}, step (i) (``$\omega_1(s)=\bar u$''), applied with the root $z_1$ of the uniformiser $\pi$ of $L_w$ (allowed, as $\omega_1(s)$ does not depend on the root, ibid.\ first paragraph):
$(s(z_1)/z_1)\bmod w=\bar u$ in the residue field of $\overline{L_w}$
(the algebraic closure of $L_w$ in $\widehat{\Qbar}_B$, read as in \cref{p8:li:lem:dict}(a)). Choose $x\in\cO_L$ with $x\equiv u\bmod w$ ($\cO_L/w=k_w$). Then $\kappa_{Q_1}(s)-x$ lies in $\liO$ and in the maximal ideal of
$\overline{L_w}$, hence in $\liPB$; so $\phi(\kappa_{Q_1}(s))=\phi(x)=h(\bar u)$. Applying $\theta$:
$\theta(h(\bar u))=\theta(\phi(\kappa_Q(s)))^{Q/Q_1}=e^{2\pi ia/Q_1}$. By definition of the name (\cref{p8:lb:def:R}(f), with $\theta(h(y))=e^{2\pi ij(y)/Q_1}$ for $y\in k_w^\times$),
$\chi(y)=\theta(h(y))^{j(x_\theta(\chi))}$; so $\chi(\bar u)=e^{2\pi iaj(x_\theta(\chi))/Q_1}=\theta(h(x_\theta(\chi)))^a$.
\end{proof}
The statement of \cref{p8:lem:tamedict}, is the case $(\Omega,h,\theta)=(\overline k_w,\subseteq,T_w)$ with Part~VII's exponent, which is an exponent in the sense of
\cref{p8:li:def:tame} by \cref{p8:li:lem:dict}(a).

\begin{lemma}[\NumberTag{ALG}\enspace Tame exponents in an unramified extension]\label{p8:li:lem:tower}
Let $L\subseteq L'\subset\Qbar$ be number fields, $u=B\cap L'$, with $e(u|w)=1$ and $q_u=q_w^p$ for some $p\ge1$. Let $(\Omega,h,\theta)$ be a residue datum at $w$, $g\ge1$, and $s\in G_{L'}$
with tame exponent $a$ at level $pg$ over $L$, witnessed by $(\phi,\pi,z)$. Let $j\colon k_w\to k_u$ be the map induced by $\cO_L\subseteq\cO_{L'}$ and $h_u\colon k_u\to\Omega$ the map
$y\bmod u\mapsto\phi(y)$ ($y\in\cO_{L'}$). Then $h_u$ is a well-defined field embedding, $h_u\circ j=h$, $[k_u:j(k_w)]=p$, $\phi$ is a reduction for $(B,h_u)$, and $s$ has tame exponent $a$ at level
$g$ over $L'$ (at $B$, for $(\Omega,h_u,\theta)$), witnessed by the same $(\phi,\pi,z)$.
\end{lemma}
\begin{proof}
$u\subseteq\mathfrak P_B\subseteq\ker\phi$, so $h_u$ is well defined; it is a ring homomorphism from a field, hence an embedding. For $x\in\cO_L$, $h_u(j(x\bmod w))=\phi(x)=h(x\bmod w)$. $\#k_u=q_w^p$
gives $[k_u:j(k_w)]=p$. $\phi$ kills $\liPB$ and restricts to $h_u\circ(\bmod u)$ on $\cO_{L'}$, so it is a reduction for $(B,h_u)$. $s\in I_B(L)\cap G_{L'}=I_B(L')$ (\S\ref{p8:or:sec:setting},
\cite[Ch.~II, (9.5), p.~170]{Neukirch1999}). $\ord_u\pi=e(u|w)\ord_w\pi=1$, so $\pi$ is a uniformiser of $L'$ at $u$, and $z^{q_u^g-1}=z^{q_w^{pg}-1}=\pi$. The value
$\theta(\phi(s(z)/z))=e^{2\pi ia/(q_u^g-1)}$ is unchanged.
\end{proof}

\subsection{Block K: the descent, and two facts about the inert step}\label{p8:li:sec:K}
the formal proof's label induction descends the three local clauses from the step field by the descent result of the formal proof with $Z=\{w\}$, an inertial $\sigma$ and the rank $\#n$. \Cref{p8:gbc:prop:desc} is exactly this, for every finite $Z$, every place $B$ and every $s\in N_\chi$ (its (i)--(iii); for the jumps in every rank, \cref{p8:gbc:rem:desc}). Its hypotheses, quoted: ``$\chi$ a character such that $(E'/E,\mu_\chi)$ is a step, $E'=E'_\chi$ carrying a CM type over $\Phi$, $N=N_\chi$; $f$ an eigenform
of weight $\lambda$ on $I_a$ over $E$ with system $P$ and $F$ an eigenform of weight $\bcm\lambda$ on $I_a$ over $E'$ with system $P'$, such that $F$ is a weak base change of $f$ off a
finite set $Z$; $r'$ attached to $P'$ over $E'$ and $r$ attached to $P$ over $E$; $B$ a place of $\Qbar$ above a finite place $w$ of $E$.'' The remaining inputs are
the two facts on the step used to apply it (the base change itself is \cref{p8:sh:cor:label}).

\begin{lemma}[\NumberTag{ALG}\,\NumberTag{GAL}\enspace The inert step]\label{p8:li:lem:inert}
Let $E\in\liF$, $w$ split, $B$ above $w$, $p$ a prime, and $(\nu,u)$ the step of \cref{p8:sf:cor:st2} (degree $p$, local character $\eta(x)=-\ord_w(x)/p$, $\orsym\nu(I_B(E))=0$,
$u$ unramified over $w$, $q_u=q_w^p$); $E'=E'_\nu$. Then: \textup{(a)} $E'\in\liF$, carrying the CM type over that of $E$; $u=B\cap E'$ is split and is the only place of $E'$ above $w$; $[k_u:k_w]=p=[E':E]$.
\textup{(b)} $\nu(D_B(E))=0$, and $\mu_\nu(\iota_w(x))=1$ for $x\in E_w^\times$. \textup{(c)} $I_B(E)\subseteq N_\nu$; in particular $I_B(E)\subseteq G_{E'}$.
\end{lemma}
\begin{proof}
(a) \cref{p8:gbc:def:steploc} (all clauses of a step with a local character), and \cref{p8:sf:prop:standing}; $q_u=q_w^p$ gives $[k_u:k_w]=p$. (b) By the definition, $\nu(\Art\iota_w(x))=0$
for $x\in E_w^\times$ (in the form \eqref{p8:sf:eq:local}); by \cref{p8:sf:lem:art}(b), these values are $\nu(D_B(E))$. By \S\ref{p8:sf:sec:art}, $\mu_\nu(a)=\exp(-2\pi i\nu(\Art a))$, so
$\mu_\nu(\iota_w(x))=1$. (c) $I_B(E)\subseteq\ker\orsym\nu=U_\nu=G_{E'}$ and $I_B(E)\subseteq D_B(E)\subseteq\ker\nu$; $N_\nu=U_\nu\cap\ker\nu$ (\S\ref{p8:or:sec:setting}).
\end{proof}

\subsection{Block L: the label induction}\label{p8:li:sec:L}

\subsubsection{Labels for a residue datum, lifts, and the formal proof's facts on lifts and base change}
\begin{definition}[Product labels for a residue datum]\label{p8:li:def:plabel}
Let $L\in\liF$, $w$ split, $(\Omega,h,\theta)$ a residue datum at $w$. A form $y$ on $I_n$ over $L$ has the \emph{product label} $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ for
$(\Omega,h,\theta)$ if \textup{(PL1)--(PL4)} of \cref{p8:lb:def:plabel}, hold with $\theta$ (on the algebraic closure of $h(k_w)$ in $\Omega$) in place of $T_w$: the names are
$x_\theta(\chi_l)$ and $\Xi=\Xi^\theta_c\circ(\chi_1\circ\det)\circ\dots\circ(\chi_s\circ\det)$, with $\Xi^\theta_c$ Part~III's $\Xi_c$ (\xlab{p3:def:e0}(a)) formed with $\theta$. Its \emph{label} is
$C=c\prod_l(X-x_\theta(\chi_l))^{t_l}\in k_w[X]$, of degree $n=d+\sum_lt_l$, $d=\deg c$.
\end{definition}
By \cref{p8:lb:thm:dict} (valid for every faithful $\theta$, \cref{p8:lb:rem:dict}) and the remark after \cref{p8:lb:def:plabel}, this is the product-label condition of the formal proof
with $T=\theta$ and the algebra $k_w\to\Omega$ given by $h$; $\Xi$ is the restriction to $\GL_n(k_w)$ of $\Xi^R=\Xi^R_c\lbst(D_{\chi_1})_{[t_1]}\lbst\dots\lbst(D_{\chi_s})_{[t_s]}$
(\cref{p8:lb:def:R}). By \cref{p8:lb:lem:elem}(e), $\Xi$ is a character of $\GL_n(k_w)$. ``$y$ has label $\Xi$ at $w$'' means (PL3) and (PL4) for this $\Xi$ (the label condition of the formal proof).

\begin{definition}[Lifts; the formal proof's lift]\label{p8:li:def:lift}
Let $k\subseteq k'$ be finite fields. For $m\ge0$, $\GL_m(k')\rtimes\Gal(k'/k)$ is the semidirect product with $\Gal(k'/k)$ acting on matrix entries, $(g,\sigma)(g',\sigma')=(g\,\sigma(g'),\sigma\sigma')$.
For $\Phi$ a function on it, $F\in\lbH(k)$ and $F'\in\lbH(k')$ (\cref{p8:lb:def:R}(a)): \emph{$\Phi$ descends to $F$} if $\Phi(\tilde s)=F(\gamma)$ for every $\sigma\in\Gal(k'/k)$ whose fixed field is
$k$, every $\tilde s=(x,\sigma)$ and every $\gamma\in\GL_m(k)$ with $\tilde s^{\,\mathrm{ord}\,\sigma}=(\gamma,1)$; \emph{$\Phi$ descends to $F'$} if $\Phi(g,1)=F'(g)$ for $g\in\GL_m(k')$. \emph{$F$ lifts to $F'$} if for every $m\ge0$
some character $\Phi$ (of a finite-dimensional representation, possibly $0$) of $\GL_m(k')\rtimes\Gal(k'/k)$ descends to $F$ and to $F'$.
\end{definition}

\begin{proposition}[\NumberTag{AUT}\,\AnalysisTag{REP}\enspace the formal proof's facts on Shintani lifts and on base change with a label]\label{p8:li:def:inputs}
The following Shintani-lift and base-change statements hold.
\begin{enumerate}[label=\textup{(SH\arabic*)},leftmargin=*]
\item Let $k\subseteq k'\subseteq\Omega$ be finite fields in an algebraically closed $\Omega$ with
$[k':k]$ prime, $\theta\colon\Omega^\times\to\C^\times$ injective, and $c$ a label of degree $r$ over $k$. Then $\Xi^R_c$ formed over $k$ with $\theta$ lifts to $\Xi^R_c$ formed over $k'$ with $\theta$ (with $c$
read in $k'[X]$).
\item In the same setting without the condition on the degree: if $\chi$, $\chi'$ are characters of $k^\times$, $k'^\times$ with $x_\theta(\chi')=x_\theta(\chi)$
(in $k\subseteq k'$), then $D_\chi$ lifts to $D_{\chi'}$.
\item If $F$ lifts to $F'$ and $G$ lifts to $G'$, then $F\lbst G$ lifts to $F'\lbst G'$.
\end{enumerate}
\begin{enumerate}[label=\textup{(BCL)},leftmargin=*]
\item Let $(E'/E,\mu)$ be a step (\cref{p8:bc:sec},
\cref{p8:bc:def:step}), $E'$ carrying the CM type over that of $E$ and containing a primitive $5040$-th root of unity; $w$ a split place of $E$ and $u$ a split place of $E'$ which is the only
place of $E'$ above $w$; $\mu(\iota_w(x))=1$ for $x\in E_w^\times$; $k_w\to k_u$ the map induced by $\cO_E\subseteq\cO_{E'}$, with $[k_u:k_w]=[E':E]$. Let $\Xi\in\lbH(k_w)$, $\Xi'\in\lbH(k_u)$, $\lambda$ a
weight of $E$ and $y$ a form of weight $\lambda$ on $I_n$ over $E$ such that: $\Xi$ restricted to $\GL_n(k_w)$ is a character; $\Xi$ lifts to $\Xi'$ (\cref{p8:li:def:lift}, $k=k_w\subseteq k'=k_u$); and $y$ has label
$\Xi$ at $w$. Then there are a form $y'$ of weight $\bcm\lambda$ (\cref{p8:bc:def:bcweight}) on $I_n$ over $E'$ and a family $P'$ such that $y'$ is an eigenform with system $P'$ (\cref{p8:or:sec},
\cref{p8:or:def:eig}), $y'$ is a weak base change of $y$ off $\{w\}$ (\cref{p8:gbc:thm:wgen}(b), for $\mu$), and $y'$ has label $\Xi'$ at $u$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Lifts.} For finite fields $k\subseteq k'$ of any degree, ``$F$ lifts to $F'$'' (\cref{p8:li:def:lift}) is $\mathrm{Lift}_\N(F,F')$ (\cref{p8:sl:def:lift}): the descent
over $k$ is condition (a) of \cref{p8:sl:def:lift} with $(k_0,\iota_0)=(k,\text{inclusion})$, word for word; the descent over $k'$ is the descent of \cref{p8:sl:def:lift} by \cref{p8:sl:lem:first}(d); and the character of a
finite-dimensional representation, possibly $0$, is the same as an $\N$-combination of characters (\S\ref{p8:sl:sec:conv}). If $[k':k]$ is prime, it is also $\mathrm{Lift}_\N(F,F')$ of \cref{p8:shl:def:lift} (\cref{p8:shl:def:lift}(c); \cref{p8:sl:lem:agree}). Every object formed with $\theta$ uses $\theta$ only on the algebraic closure $\bar k$ of $k'$ in
$\Omega$ (\cref{p8:lb:sec}, remark after \cref{p8:lb:def:R}); we read \cref{p8:shl:sec} and \cref{p8:sl:sec} with their algebraic closure $\lbFb=\bar k$ and with $\theta$ restricted to $\bar k^\times$, which is faithful.

(SH1) is \cref{p8:shl:thm:main}, for $k\subseteq k'\subseteq\bar k$ ($[k':k]=p$ prime, as the setting of \cref{p8:shl:sec} requires); $\Xi'^R_c$ is $\Xi^R_c$ formed over $k'$ with the same $\theta$,
$c$ read in $k'[X]$ (\S\ref{p8:shl:sec:setting}). Its conclusion $\mathrm{Lift}_\N(\Xi^R_c,\Xi'^R_c)$ is ``$\Xi^R_c$ lifts to $\Xi'^R_c$'' by the first paragraph.

(SH2) is \cref{p8:shl:lem:detgen}, with $k''=k'$: its hypothesis is that the name of $\chi'$ is the name of $\chi$, i.e.\ $x_\theta(\chi')=x_\theta(\chi)$ in $k\subseteq k'$, and its
conclusion $\mathrm{Lift}_\N(D_\chi,D_{\chi'})$ in the sense of \cref{p8:sl:sec} is ``$D_\chi$ lifts to $D_{\chi'}$''. If $[k':k]$ is prime, it is also \cref{p8:shl:lem:det}: the hypothesis
$x_\theta(\chi')=x_\theta(\chi)$ gives $\chi'=\chi\circ\mathrm N_{k'/k}$ (\cref{p8:lb:lem:elem}(d); a character is determined by its name, \cref{p8:lb:def:R}(f)), which is that lemma's hypothesis.

(SH3) is \cref{p8:sl:thm:mul}, with $Z=\N$, by the first paragraph (any degree).

(BCL) Let the data be as in (BCL). The map $k_w\to k_u$ induced by $\cO_E\subseteq\cO_{E'}$ is the one induced by $\cO_w\subseteq\cO_u$, through which \cref{p8:sh:sec} views $k_w\subseteq k_u$
($\cO_E/w=\cO_w/\mathfrak p_w$, $\cO_{E'}/u=\cO_u/\mathfrak p_u$). Let $\Xi_n$, $\Xi'_n$ be the restrictions of $\Xi$, $\Xi'$ to $\GL_n(k_w)$, $\GL_n(k_u)$; $\Xi_n$ is a character by hypothesis. As
$\Xi$ lifts to $\Xi'$, for $m=n$ some character $\Phi$ of $\GL_n(k_u)\rtimes\Gal(k_u/k_w)$ (possibly $0$) descends to $\Xi$ and to $\Xi'$. The semidirect products of
\cref{p8:li:def:lift} and of \cref{p8:sh:sec} (\S\ref{p8:sh:sec:finite}) have the same multiplication, and \cref{p8:li:def:lift}'s descent to $\Xi$ in rank $n$ is the condition ``descends to $\Xi_n$''
(\cref{p8:sh:def:lift}(a): every $\gamma$ with fixed field $k_w$, every $x$, every $y\in\GL_n(k_w)$ with $(x,\gamma)^{\operatorname{ord}\gamma}=(y,1)$); its descent to $\Xi'$ is $\Phi(x,1)=\Xi'_n(x)$; characters in \cref{p8:sh:sec} include $0$ (\S\ref{p8:sh:sec:finite}). So $\Phi$ is a common lift of $(\Xi_n,\Xi'_n)$ in rank $n$ (\cref{p8:sh:def:lift}(b)). ``$y$ has label $\Xi$ at $w$'' is (PL3), (PL4) for
$\Xi_n$, i.e.\ conditions (Lab1) and (Lab2) of \cref{p8:sh:def:label} for $\xi=\Xi_n$ (\cref{p8:sh:def:label}(b): invariance under $K_w(1)$ and non-vanishing of the same sum of translates; the identification stated
after that definition does not use the form of $\xi$). The other hypotheses of \cref{p8:sh:thm:bc} are among those of (BCL): $(E'/E,\mu)$ a step, $w$ a split finite place,
$u$ the only place of $E'$ above $w$, $\mu(\iota_w(x))=1$ for $x\in E_w^\times$, $[k_u:k_w]=[E':E]$, and $y\in M_\lambda(E)$ (a form of weight $\lambda$ on $I_n$ over $E$). \Cref{p8:sh:thm:bc} with $f=y$ gives $f'\in M_{\bcm\lambda}(E')$ and $P'$
with (a) $f'$ an eigenform with system $P'$, (b) $f'$ a weak base change of $y$ off $\{w\}$ (\cref{p8:gbc:thm:wgen}(b), $Z=\{w\}$, for the step $(E'/E,\mu)$), (c) $f'$ with the label
$\Xi'_n$ at $u$, i.e.\ ``label $\Xi'$ at $u$''. Take $y'=f'$. The hypotheses of (BCL) on the CM type of $E'$, on the root of unity and that $u$ is split are not among those of
\cref{p8:sh:thm:bc} (for the last two see the remark in \cref{p8:sh:sec} after it).
\end{proof}
\begin{remark}[The inputs used by the induction]\label{p8:li:rem:route}
The formal proof applies (SH1), the product lift, and (BCL) in succession. Here \cref{p8:sh:cor:label} supplies these steps together in the prime-degree case used by the induction. The character assertion for the label comes from Green's theory (\cref{p8:lb:lem:elem}(e)). The base change supplies an eigenform, a weak base change off $\{w\}$, and the product label at $u$.
\end{remark}

\begin{lemma}[\NumberTag{LIN}\enspace Lifts with characters of determinants]\label{p8:li:lem:liftmul}
\textup{(a)} $\delta$ lifts to $\delta$. \textup{(b)} If for some $m$ a character $\Phi$ of $\GL_m(k')\rtimes\Gal(k'/k)$ descends to $F$ and to $F'$, then $F_{[m]}$ lifts to $F'_{[m]}$.
\textup{(c)} \textup{(the product-lift assertion.)} In the setting of \textup{(SH2)} \textup{(}any degree\textup{)}:
if $F$ lifts to $F'$ and $x_\theta(\chi'_l)=x_\theta(\chi_l)$ for $l=1,\dots,s$, then
$F\lbst(D_{\chi_1})_{[t_1]}\lbst\dots\lbst(D_{\chi_s})_{[t_s]}$ lifts to $F'\lbst(D_{\chi'_1})_{[t_1]}\lbst\dots\lbst(D_{\chi'_s})_{[t_s]}$.
\end{lemma}
\begin{proof}
(a) For $m=0$ the group is $\{1\}\times\Gal(k'/k)$; take $\Phi=1$, the trivial character: every value is $1=\delta(\GL_0)$. For $m\ge1$ take $\Phi=0$ (the zero representation): $\delta$ vanishes in
dimension $m$ over $k$ and over $k'$. (b) In dimension $m$ take $\Phi$ ($F_{[m]}=F$ and $F'_{[m]}=F'$ there); in dimension $m'\ne m$ take $0$. (c) By (SH2) with $m=t_l$, some character descends to $D_{\chi_l}$ and
$D_{\chi'_l}$ in dimension $t_l$, so $(D_{\chi_l})_{[t_l]}$ lifts to $(D_{\chi'_l})_{[t_l]}$ by (b). By (a) and (SH3), induction on $s$ (the empty product is $\delta$, and $F\lbst\delta=F$) gives the claim.
\end{proof}

\subsubsection{The base case}
\begin{lemma}[\NumberTag{AUT}\enspace Translates of an eigenform]\label{p8:li:lem:transl}
Let $L$ be a CM field with CM type, $y$ an eigenform with system $P$ on $I_n$ over $L$ (\cref{p8:or:def:eig}), $w$ split, and $z\ne0$ a finite linear combination of translates of $y$ by
elements of $\GL_n(L_w)$ (acting through \eqref{p8:eq:split}). Then $z$ is an eigenform with system $P$.
\end{lemma}
\begin{proof}
Let $u$ be a place of prime norm outside the finite exceptional set of $y$ and not in $\{w,\bar w\}$; then $u$ is split, $y$ is spherical at $u$, $T_{u,i}y=t_iy$ and $P_u$ is the Hecke polynomial. The
place $v'=u|_{L^+}$ differs from $v=w|_{L^+}$, and a translation $g$ at $v$ commutes with $K_{0,v'}$ and with the $T_{u,i}$ (they act at the component $v'$). So $gy$ is spherical at $u$ with
$T_{u,i}(gy)=t_igy$, and so is $z$. Adding $w,\bar w$ to the exceptional set, $z\ne0$ is an eigenform with system $P$.
\end{proof}

\begin{proposition}[\NumberTag{AUT}\enspace Level one]\label{p8:li:prop:base}
\textup{(FLD)} and \textup{(STEP)} of \cref{p8:iw:sec} (\cref{p8:iw:def:step}) hold (\cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}; \cref{p8:sf:thm:st1}; \cref{p8:jb:cor:step2}; \cref{p8:gbc:sec},
\cref{p8:gbc:prop:desc}). Let $E\in\liF$, $y$ an eigenform of weight $\lambda$ on $I_n$ over $E$ with system $P$, $\rho$ attached to $P$, $w$ split, $B$ above $w$,
$(\Omega,h,\theta)$ a residue datum at $w$, and suppose $y$ has the product label $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ for $(\Omega,h,\theta)$, with label $C$, and that $x^{q_w-1}=1$ for every root
$x\in\Omega$ of $h(c)$. Then for every $s\in I_B$ with tame exponent $a$ at level $1$: $\rho$ is of finite type at $B$, has the jumps $J_\sigma(\lambda)$ at $B$ if $w\mid\ell$, and $\liPt_{C,s}$ kills $s$ at $B$
(\S\ref{p8:gbc:sec:desc}: if $w\nmid\ell$, $\liPt_{C,s}(\rho(s))=0$; if $w\mid\ell$, $\liPt_{C,s}$ kills $(s,m)$ for every local datum $(e,j)$ at $B$ and every Weil pair $(s,m)$).
\end{proposition}
\begin{proof}
This is \cref{p8:lb:cor:one}, over $E\in\liF$, for eigenforms with a system and for $(\Omega,h,\theta)$; we repeat the proof with these changes.
\emph{The label.} Every root $x$ of $h(c)$ satisfies $x^{q_w-1}=1$, so $x\in h(k_w^\times)$ (the $q_w-1$ elements of $h(k_w^\times)$ are all the roots of $X^{q_w-1}-1$ in $\Omega$). By \cref{p8:lb:lem:elem}(c) (for $\theta$),
$c=\prod_{i=1}^d(X-x_\theta(\psi_i))$ with distinct characters $\psi_i$, and by (PL2) $\psi_1,\dots,\psi_d,\chi_1,\dots,\chi_s$ are pairwise distinct; by \cref{p8:lb:thm:dict}(d) and commutativity of
Green's product, $\Xi$ of (PL4) is $Y$ of \cref{p8:lb:prop:split}, for these $r=d+s$ characters with sizes $(1,\dots,1,t_1,\dots,t_s)$.
\emph{The representation.} As in \cref{p8:lv:sec}, proof of \cref{p8:lv:cor:unr}, paragraph ``The representation'' (whose inputs, Part~VII's proof of \xlab{lem:p7r-chain}, Step~0, and Part~III's
\xlab{p3:prop:reduction}(b), \xlab{p3:def:algform}, are read over $E$ by \S\ref{p8:subsec:data}): the forms of weight $\lambda$ fixed by the level of $y$ away from $v=w|_{\Ep}$ and by some open subgroup at
$v$ form a smooth representation $\mathcal V$ of $\GL_n(E_w)$ with a positive definite invariant Hermitian form and finite-dimensional $\mathcal V^{I_1}$. By (PL3), (PL4), \cref{p8:lb:prop:split}, gives
$0\ne z$ in the span of the translates of $y$, characters $\vartheta_1,\dots,\vartheta_n$ of $E_w^\times$ with $|\vartheta_1(\varpi)|\ge\dots\ge|\vartheta_n(\varpi)|$ such that $z$ is an Iwahori eigenvector for
$(\vartheta_i)$, and $b\colon\{1,\dots,n\}\to\{1,\dots,r\}$ with fibres of sizes $1,\dots,1,t_1,\dots,t_s$ and $\vartheta_i(\varepsilon)=\eta_{b(i)}(\bar\varepsilon)$ for units, where
$(\eta_h)=(\psi_1,\dots,\psi_d,\chi_1,\dots,\chi_s)$.
\emph{The eigenform.} By \cref{p8:li:lem:transl}, $z$ is an eigenform with system $P$, so $\rho$ is attached to the system of $z$.
\emph{Conclusion.} Let $s\in I_B$ have tame exponent $a$ at level $1$. Its image in $G_{E_w}^{\rm ab}$ is $\Art_w(u)$ for some $u\in\cO_w^\times$ (\cref{p8:iw:lem:cft}(e) with $k=0$: $s^{-1}$ acts
trivially on the residue field). \cref{p8:iw:cor:levelsb} (over $E\in\liF$, for eigenforms with a system; it assumes (FLD), (STEP),
which hold), with $k=0$, applied to $z$, $\rho$, $s$, $u$: $\rho$ is of
finite type at $B$, has the jumps $J_\sigma(\lambda)$ at $B$ if $w\mid\ell$, and $\prod_i(X-\iota\vartheta_i(u))$ kills $s$ at $B$ (for $w\mid\ell$, the only Weil pair with first entry $s$ is $(s,0)$, \cref{p8:iw:sec}, proof
of \cref{p8:iw:prop:kzero}). By \cref{p8:li:lem:charname}, $\vartheta_i(u)=\eta_{b(i)}(\bar u)=\theta(h(x_\theta(\eta_{b(i)})))^a$. The roots of $h(C)$ with multiplicity are the $h(x_\theta(\psi_i))$, once each, and
$h(x_\theta(\chi_l))$, $t_l$ times, i.e.\ $h(x_\theta(\eta_{h'}))$ with multiplicity $\#b^{-1}(h')$; so $\prod_i(X-\iota\vartheta_i(u))=\liPt_{C,s}$.
\end{proof}

\subsubsection{The induction}
\begin{theorem}[\NumberTag{AUT}\enspace The label induction]\label{p8:li:thm:ind}
\textup{(FLD)} and \textup{(STEP)} of \cref{p8:iw:sec} hold (\cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}; \cref{p8:sf:thm:st1}; \cref{p8:jb:cor:step2}; \cref{p8:gbc:sec},
\cref{p8:gbc:prop:desc}). Let $g\ge1$. For every $E\in\liF$, eigenform $y$ of weight $\lambda$ on $I_n$ over $E$ with system $P$, $\rho$ attached to $P$,
split $w$, place $B$ above $w$, residue datum $(\Omega,h,\theta)$ at $w$, and product label $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ of $y$ at $w$ for $(\Omega,h,\theta)$ with label $C$ such that
$x^{q_w^g-1}=1$ for every root $x\in\Omega$ of $h(c)$, and for every $s\in I_B$ with tame exponent $a$ at level $g$ (at $B$, for $(\Omega,h,\theta)$): $\rho$ is of finite type at $B$, has the jumps
$J_\sigma(\lambda)$ at $B$ if $w\mid\ell$, and $\liPt_{C,s}$ kills $s$ at $B$.
\end{theorem}
\begin{proof}
Strong induction on $g$, for all data at once. $g=1$ is \cref{p8:li:prop:base}. Let $g>1$, $p$ a prime factor of $g$ and $g'=g/p$; assume the theorem for $g'$.

\emph{The step.} By \cref{p8:sf:cor:st2}, there is a step $(\nu,u)$ of degree $p$ at $B$ with $\orsym\nu(I_B(E))=0$, $u$ unramified over $w$, $q_u=q_w^p$; let $E'=E'_\nu$. By \cref{p8:li:lem:inert},
$E'\in\liF$, $u=B\cap E'$ is split and the only place above $w$, $[k_u:k_w]=p=[E':E]$, $\mu_\nu(\iota_w(E_w^\times))=1$, and $s\in I_B(E)\subseteq N_\nu\subseteq G_{E'}$.

\emph{The exponent over $E'$.} Let $(\phi,\pi,z)$ witness the exponent of $s$. By \cref{p8:li:lem:tower} (with $L=E$, $L'=E'$, $e(u|w)=1$), $h_u\colon k_u\to\Omega$, $h_u(y\bmod u)=\phi(y)$, is an embedding with
$h_u\circ j=h$, and $s$ has tame exponent $a$ at level $g'$ at $B$ over $E'$ for the residue datum $(\Omega,h_u,\theta)$ at $u$.

\emph{The label over $E'$ and the base change.} Let $c'=j(c)\in k_u[X]$ and $\chi'_l$ the character of $k_u^\times$ with $x_\theta(\chi'_l)=j(x_\theta(\chi_l))$ (formed with $(\Omega,h_u,\theta)$; it
exists by \cref{p8:lb:thm:dict}(d), and is $\chi_l\circ\mathrm N_{k_u/k_w}$ by \cref{p8:lb:lem:elem}(d)). Let $\bar k$ be the algebraic closure of $h_u(k_u)$ in $\Omega$; it is also that of
$h(k_w)=h_u(j(k_w))$ (both consist of the elements of $\Omega$ algebraic over the prime field), and $\theta$ restricted to $\bar k^\times$ is a faithful character. Through $h_u$ and $h=h_u\circ j$ we have
$k_w\subseteq k_u\subseteq\bar k$, with $k_w\to k_u$ the map $j$ induced by $\cO_E\subseteq\cO_{E'}$, which is the map induced by $\cO_w\subseteq\cO_u$. By \cref{p8:li:def:plabel}, $y$ has the product label
$(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ formed with $\theta|_{\bar k^\times}$ in the sense of \cref{p8:lb:def:plabel}, with $\theta$ in place of $T_w$; and $\chi'_l$ is the character of $k_u^\times$
whose name is $x(\chi_l)$. Now apply \cref{p8:sh:cor:label}. Its hypotheses, as printed: $E$ as in \S\ref{p8:gbc:sec:step} (this is $E\in\liF$, \cref{p8:iw:def:step}); $w$ a split place of
$E$; $p$ a prime; $(\nu,u)$ a step of degree $p$ with some local character at some place above $w$ such that $q_u=q_w^p$ (\cref{p8:sf:cor:st2}, with the place $B$);
$\bar k$ an algebraic closure of $k_u$ with $k_w\subseteq k_u\subseteq\bar k$ through $\cO_w\subseteq\cO_u$; $\theta$ faithful on $\bar k^\times$; $y\in M_\lambda(E)$ with the product label at $w$
formed with $\theta$. It gives $y'$ of weight $\bcm\lambda$ on $I_n$ over $E'$, an eigenform with a system $P'$, a weak base change of $y$ off $\{w\}$ (for the step $(E'/E,\mu_\nu)$: the proof of
\cref{p8:sh:cor:label} applies \cref{p8:sh:thm:bc}(b) to it), with the product label $(c';\chi_1'^{t_1},\dots,\chi_s'^{t_s})$ at $u$ formed with $\theta$ ($c$ read in $k_u[X]$, i.e.\ $c'$), which by \cref{p8:li:def:plabel} is the
product label $(c';\chi_1'^{t_1},\dots,\chi_s'^{t_s})$ of $y'$ at $u$ for $(\Omega,h_u,\theta)$ ($E'\in\liF$ and $u$ split, \cref{p8:li:lem:inert}(a)). Its label is $C'=j(C)$. The roots of $h_u(c')=h(c)$ satisfy
$x^{q_u^{g'}-1}=x^{q_w^{g}-1}=1$.
By \cref{p8:m6:thm:all}(i), over $E'\in\liF$ (this is (FLD)), some $\rho'$ is attached to $P'$.

\emph{Induction and descent.} The induction hypothesis for $g'$ applies over $E'$ to $y'$, $P'$, $\rho'$, $u$, $B$, $(\Omega,h_u,\theta)$, the product label above and $s$: $\rho'$ is of finite type at $B$, has the
jumps $J_{\sigma'}(\bcm\lambda)$ at $B$ if $u\mid\ell$ (equivalently $w\mid\ell$), and $\liPt_{C',s}$ kills $s$ at $B$ for $\rho'$. The roots of $h_u(C')=h(C)$ in $\Omega$, with multiplicity, are those of $h(C)$; so
$\liPt_{C',s}$ (formed over $E'$) is $\liPt_{C,s}$ (formed over $E$). \cref{p8:gbc:prop:desc}, with $\chi=\nu$, $f=y$, $F=y'$, $Z=\{w\}$, $r'=\rho'$, $r=\rho$, $a=n$: by (i) $\rho$ is of finite type at $B$; by (ii)
it has the jumps $J_\sigma(\lambda)$ at $B$ if $w\mid\ell$; and by (iii), as $s\in N_\nu$, $\liPt_{C,s}$ kills $s$ at $B$ for $\rho$.
\end{proof}

\begin{theorem}[\NumberTag{AUT}\enspace the formal proof's label theorem]\label{p8:li:thm:dfact}
\textup{(FLD)} and \textup{(STEP)} of \cref{p8:iw:sec} hold (\cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}; \cref{p8:sf:thm:st1}; \cref{p8:jb:cor:step2}; \cref{p8:gbc:sec},
\cref{p8:gbc:prop:desc}). Let $E\in\liF$, $y$ an eigenform of weight $\lambda$ on $I_n$ over $E$ with system $P$, $\rho$ attached to $P$, $w$ split, $B$ above $w$,
$(\Omega,h,\theta)$ a residue datum at $w$, and $y$ with product label $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ for $(\Omega,h,\theta)$, label $C$, $d=\deg c$. Then: \textup{(a)} $\rho$ is of finite type at $B$;
\textup{(b)} if $w\mid\ell$, $\rho$ has the jumps $J_\sigma(\lambda)$ at $B$; \textup{(c)} for every $s\in I_B$ with tame exponent $a$ at level $d!$, $\liPt_{C,s}$ kills $s$ at $B$.
\end{theorem}
\begin{proof}
By \cref{p8:li:prop:exist}(d) (and trivially for $d=0$), every root $x$ of $h(c)$ has $x^{q_w^{d!}-1}=1$; \cref{p8:li:thm:ind} with $g=d!\ge1$ gives (c), and, applied to $s=1$, $a=0$ (\cref{p8:li:prop:exist}(a)),
gives (a) and (b), which do not depend on $s$.
\end{proof}

\subsection{Assembly: \texorpdfstring{\cref{p8:thm:levels}(a)}{Theorem levels (a)}}\label{p8:li:sec:assembly}
\cref{p8:thm:levels}(a), quoted as it reads now: ``\emph{Let $y$ be a Hecke eigenform
of weight $\lambda$ on $I_n$ with system $P_y$, $\rho$ attached to $P_y$, $w$ a split place, $v=w|_{\Ep}$, and $B$ a place of $\Qbar$ above
$w$. (a) (Labels.) Suppose $y$ has parahoric type $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$, with label $C$ of degree $n$ and $d=\deg c$. Then: if $w\nmid\ell$, $\rho$ is trivial on $I_B\cap N$ for
an open neighbourhood $N$ of $1$, and $P_{C,s}(\rho(s))=0$ for every $s\in I_B$ of tame exponent $a$ at level $d!$; if $w\mid\ell$, $\rho$ is potentially crystalline at $(B,e,j)$ and $P_{C,s}$ kills
$(s,0)$, for every local datum $(e,j)$ and every such $s$.
If $w\mid\ell$, $\rho$ has moreover the jumps $J_\sigma=J_\sigma(\lambda)$ of \cref{p8:thm:main}(ii)(b) at every local datum at $B$.}'' Here $P_{C,s}=\prod_\xi(X-\iota T_w(\xi)^a)$
over the roots of $C$ in $\overline k_w$ with multiplicity, and parahoric types, names and tame exponents are Part~VII's (\cref{p8:subsec:data}).

\begin{theorem}[\NumberTag{AUT}\enspace \cref{p8:thm:levels}(a)]\label{p8:li:thm:levelsa}
\textup{(FLD)} and \textup{(STEP)} of \cref{p8:iw:sec} hold (\cref{p8:m6:thm:all}, and \cref{p8:lv:cor:unr}; \cref{p8:sf:thm:st1}; \cref{p8:jb:cor:step2}; \cref{p8:gbc:sec},
\cref{p8:gbc:prop:desc}). Then \cref{p8:thm:levels}(a) holds, with $J_\sigma=J_\sigma(\lambda)$ for the weight $\lambda$ of $y$; 
more generally, in
the form of \cref{p8:li:thm:dfact} (every $E\in\liF$, eigenforms with a system, product labels for every residue datum).
\end{theorem}
\begin{proof}
$y$ is a form of some weight $\lambda$, non-zero, and an eigenform with system $P_y$ (\cref{p8:or:sec}, remark after \cref{p8:or:def:eig}); $E\in\liF$ (\cref{p8:iw:def:step}). By \cref{p8:lb:prop:typelabel}, the
parahoric type gives the product label $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$ for $(\overline k_w,\subseteq,T_w)$, whose label is $C$ (the names are Part~VII's, \cref{p8:lb:thm:dict}(d)).
\Cref{p8:li:thm:dfact} applies. (a) is: if $w\nmid\ell$, $\rho$ trivial on $I_B\cap N$ for an open neighbourhood $N$ of $1$; if $w\mid\ell$, potentially crystalline at every local datum (\cref{p8:gbc:sec},
\S\ref{p8:gbc:sec:desc}, ``of finite type''). (b) is the jump clause. For (c): let $s\in I_B$ have tame exponent $a$ at level $d!$ in Part~VII's sense. By \cref{p8:li:lem:dict}(a) it has tame exponent
$a$ (or $a+NQ_0\ge0$, with the same $P_{C,s}$) in the sense of \cref{p8:li:def:tame} for $(\overline k_w,\subseteq,T_w)$, and then $\liPt_{C,s}=P_{C,s}$. So $P_{C,s}$ kills $s$ at $B$: if $w\nmid\ell$,
$P_{C,s}(\rho(s))=0$; if $w\mid\ell$, $P_{C,s}$ kills $(s,m)$ for every local datum and every Weil pair, in particular $(s,0)$ (which is a Weil pair, $s$ being inertial). By
\cref{p8:li:lem:dict}(c) the polynomial is the same for every admissible choice of uniformiser, root, reduction and representative $a$, so the statement does not depend on how Part~VII's
definition is read.
\end{proof}

\begin{remark}[Statements matched with their consumers]\label{p8:li:rem:match}
\emph{The level theorem.} \Cref{p8:li:thm:levelsa} gives \cref{p8:thm:levels}(a) word for word; the jumps are those of the weight of $y$ 
(\cref{p8:thm:levels} names it, $J_\sigma=J_\sigma(\lambda)$; as in the formal proof). The
paragraph ``Level places'' says ``Every $s\in I_B$ has a tame exponent at level $d!$, and all roots of $C$ lie in the field with $q_w^{d!}$ elements'': \cref{p8:li:prop:exist}(a), (d) (the names lie in $k_w^\times$).
\cref{p8:cor:labels} consumes (a) as stated (its (d) takes ``$\rho$ potentially crystalline at $(B,e,j)$ and $P$ kills $(s,0)$''); \cref{p8:cor:diamond} consumes (a) with $d=0$ at $w\nmid\ell$ together with
\cref{p8:lem:tamedict}, which is \cref{p8:li:lem:charname} for $(\overline k_w,\subseteq,T_w)$. \cref{p8:lem:twist} (``$\rho'=\omega_\iota\otimes\rho$ is potentially crystalline at $(B,e,j)$ iff $\rho$ is;
$Q$ kills $(s,0)$ for $\rho'$ iff for $\rho$'') is independent of (a) and is applied in Part~VII to $\rho_x$ after (a).

\emph{Part~VII above $\ell$.} At a chosen $w\mid\ell$, for every $B$ above $w$ and every local datum $(e,j)$:
\emph{Potential crystallinity} ($\rho$ potentially crystalline at $(B,e,j)$) is (a) at $w\mid\ell$; \emph{Polynomial annihilation} ($P_{C,s}$, roots with multiplicity, kills $(s,0)$ for every $s\in I_B$ of tame exponent $a$ at level $d!$) is (c);
\emph{Jumps} (for every $g\in G_{\Ql}$ the jumps at $(B,e,j)$ and $g$, with multiplicity, are $J_{\sigma_{e,g}}$ for the weight of $y$, at a place where $y$ need not be spherical) is (b), in the sense of
\cref{p8:thm:main}(ii)(b) (``for every local datum $(e,j)$ at $B$ and every $g\in G_{\Ql}$'', the formal proof). No sphericity at $w$ is assumed anywhere in
\S\ref{p8:li:sec:L}. The instances (I) ($d=r$, no characters) and (II) ($d=n$, label $c'_w(X-1)^{t'}$, repeated root~$1$) are product labels with $s=0$, resp.\ $s=1$, $\chi_1=1$; the repeated root is allowed
(only $c\prod_l(X-x_l)$ must be separable, and $x(1)=1$ is not a root of $c'_w$ by Part~VII's definition of a type). Part~VII's conventions ``every $s\in I_w$ has a tame exponent at every level, and
an element generating $I_w$ topologically modulo $P_w$ has all its tame exponents prime to $Q_0$'' and ``$P_{c,s}$ does not depend on the choices'' are \cref{p8:li:prop:exist}(a), (c) and \cref{p8:li:lem:dict}(c); Part~VII's (Row5), (Row6) ``let $s\in I_w$ have tame exponent
$1$ (at level $r!$)'' is \cref{p8:li:prop:exist}(b). At $\bar w$ Part~VII uses \cref{p8:ld:prop:conj} with (a), as before.

\emph{Indirect inputs.} Through \cref{p8:li:prop:base}: \cref{p8:iw:cor:levelsb} at $k=0$ over every field of every tower, hence \cref{p8:lv:cor:unr}, i.e.\ \cref{p8:thm:main}(ii)(a)--(c),
including (ii)(c) above $\ell$, over those fields (inside (FLD)), and (STEP): (STEP1) \cref{p8:sf:thm:st1}; (STEP2) \cref{p8:jb:cor:step2}; (STEP3) \cref{p8:gbc:prop:desc}. Through the
induction step: \cref{p8:thm:main}(i) over $E'$ (inside (FLD)); \cref{p8:sf:sec} (ST2) and Weil data; \cref{p8:sh:cor:label} (with \cref{p8:sh:thm:bc}, \cref{p8:gbc:sec},
\cref{p8:gbc:thm:wgen}, and \cref{p8:shl:cor:consumer}(b), inside it); \cref{p8:gbc:sec} descent. No other hypothesis of another theorem and no condition packed into a definition is used
beyond those quoted.
\end{remark}

\begin{remark}[Comparison with the formal proof]\label{p8:li:rem:corr}
The input (BCL) in \cref{p8:li:def:inputs} is proved under weaker hypotheses than in the formal proof (\cref{p8:sh:thm:bc}). \Cref{p8:li:thm:levelsa} is the formal proof's theorem specialised to $(\overline k_w,\subseteq,T_w)$ and Hecke eigenforms over $E$, with Part~VII's hypothesis, a parahoric type, which is stronger than the formal proof's hypothesis of a product label (\cref{p8:lb:rem:levelsa}). The statement of \cref{p8:li:prop:exist} includes every level, whereas the formal proof states it for factorial levels. For the induction, this text obtains that $\Xi$ is a character from Green's theory, extracts the two assertions of \cref{p8:li:thm:dfact} at $s=1$, and proves surjectivity of $\kappa_n$ using the inertia field of a finite Galois extension. The formal proof uses a lift, an exponent-one element, and transitivity of inertia on roots, respectively. The tame-symbol congruence here uses \cref{p8:lem:tamedict}. The induction step takes its lift and base-change inputs from \cref{p8:sh:cor:label}.
\end{remark}

\section{Applying the weak Galois statements to Part VII}\label{p8:sec:downstream}

\subsection*{What this section does}
It restates Part~VII's \xlab{thm:p7g-F1-precise} and \xlab{prop:p7g-iwahori} in the form proved in this Part (\S\ref{p8:sec:interface}) and gives, for every
proof of Part~VII that used more than that form, a replacement proof. The uses are of four kinds only (\S\ref{p8:subsec:devices}): limits along the filter of
most Frobenius elements (L) with closed sets (C); ``every eigenvalue is a root of a killing polynomial'', with finite inertia (K); one congruence from the
approximation with $\eta=\frac12$ (H). Nothing in Part~VII needs exact characteristic polynomials at a given place, multiplicities of Frobenius eigenvalues,
a Weil--Deligne representation, or potential crystallinity at places above $\ell$ other than the spherical and the level places.

\subsection{The restated statements}\label{p8:ds:statements}
The following replace the statements of Part~VII, \xlab{thm:p7g-F1-precise} and \xlab{prop:p7g-iwahori}; labels and the numbering of the clauses that are cited
elsewhere ((1), (3), (4); (a), (b), (c)) are kept. Notation as in Part~VII, \S\xlab{subsec:p7g-F1}: $X=I_n$, $y$ a Hecke eigenform of weight $\lambda$,
$S_y$, $\varsigma_\tau$, $\epsilon_\sigma$; $P_{y,w}(X)=X^nH_{y,w}(1/X)$.

\medskip\noindent\textbf{Theorem (F1, form proved in Part~VIII)}\textbf{.} \emph{For every prime $\ell$ (including $\ell=2$) and $\iota$ there is a continuous
representation $\rho_y\colon G_E\to\GL_n(\Qlbar)$ \textup{(}Part~VIII, \cref{p8:thm:main}(i), \cref{p8:def:choice}\textup{)} such that:}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item[\textup{(1)}] \emph{(polarisation) $\tr\rho_y(g^{\cc})=\cyc(g)^{1-n}\tr\rho_y(g^{-1})$ for all $g\in G_E$, the trace form on the $\Qlbar$-span of $\rho_y(G_E)$ is
non-degenerate, $\rho_y$ is semisimple, and $\rho_y^{\cc}\cong\rho_y^\vee\otimes\cyc^{1-n}$;}
\item[\textup{(2L)}] \emph{(approximation) for every $\eta>0$, for most Frobenius data $(w,B,\varphi)$ \textup{(}Part~VIII, \cref{p8:def:datum,p8:def:most}\textup{)} every coefficient
of $\det(X-\rho_y(\varphi))-\iota P_{y,w}$ has absolute value $\le\eta$;}
\item[\textup{(2K)}] \emph{(split places) at every place $w\nmid\ell$, split over $\Ep$, with $w|_{\Ep}\notin S_y$ and $y$ an eigenvector of the $T_{w,i}$: $\rho_y$ is unramified at $w$
and $\iota P_{y,w}$ kills $\rho_y(\varphi)$ for every geometric Frobenius $\varphi$ at every place of $\Qbar$ above $w$; so every eigenvalue of $\rho_y(\Frob_w)$ is the
$\iota$-image of a root of $P_{y,w}$;}
\item[\textup{(3)}] \emph{(unramified places) $\rho_y$ is unramified at every finite $w\nmid\ell$ with $w|_{\Ep}\notin S_y$;}
\item[\textup{(4)}] \emph{(places above $\ell$) at $w\mid\ell$ with $w|_{\Ep}\notin S_y$, $\rho_y$ is crystalline, with the jumps $\{\frac{n-1}2-\epsilon_\sigma\varsigma_{\tau,i}:1\le i\le n\}$ at
the embedding $\sigma$ above $\tau$ \textup{(}in the reading of Part~VIII, \cref{p8:thm:main}(ii)(b)\textup{)}.}
\end{enumerate}
\emph{Any two continuous representations with non-degenerate trace form that satisfy \textup{(2L)} for $y$ have the same characteristic polynomials at every $g\in G_E$ and are isomorphic \textup{(}Part~VIII,
\cref{p8:cor:unique}\textup{)}; so $\rho_y$ depends only on the Hecke eigenvalues of $y$ at split places outside a finite set.}

\smallskip\noindent\emph{Proof.} (2L) and (2K), (3), (4) are \cref{p8:thm:main}(i), (ii) ($y$ is spherical at $w|_{\Ep}\notin S_y$); (1) is \cref{p8:prop:polar} with
\cref{p8:lem:nondeg}. The last sentence: two such representations are attached to $P_y$ (they satisfy (At1), (At2) by hypothesis, and (At3) is (2L)); \cref{p8:cor:unique}. If $y,y'$ have the
same Hecke eigenvalues at split places outside a finite set, $P_y$ and $P_{y'}$ agree outside a finite set of places, so a representation attached to one is attached
to the other (\cref{p8:lem:filter}(c)). \qed

\noindent The theorem no longer asserts: equality $\det(1-X\rho_y(\Frob_w))=\iota H_{y,w}(X)$ at a given place; de Rham at places above $\ell$ in $S_y$; a Weil--Deligne
statement.
Remark~\xlab{rem:p7g-literature} names the literature route and states what \ThisDocument{} proves.

\medskip\noindent\textbf{Proposition (Tame level)}\textbf{.}
\emph{Let $y$ and $\rho_y$ be as above, $w$ a split place of residue characteristic $p$, with $w\nmid\ell$ in (b) and (c), and $B$ a place of $\Qbar$ above $w$;
$I_w=I_B$, $P_w=P_B$.}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Labels.) If $y$ has parahoric type $(c;\chi_1^{t_1},\dots,\chi_s^{t_s})$ at $w$, with label $C=c\prod_l(X-x_l)^{t_l}$, $d=\deg c$, then, if $w\nmid\ell$, inertia acts through the roots of $C$:
$P_{C,s}(\rho_y(s))=0$ for every $s\in I_w$ of tame exponent $a$ at level $d!$ ($P_{C,s}$ over the roots with multiplicity). Consequently $\rho_y(I_w)$ is finite of order prime to $p$,
$\rho_y$ is trivial on $P_w$, $\rho_y(s)$ is semisimple and is killed by $\prod_\xi(X-\iota T_w(\xi)^a)$ over the \emph{distinct} roots $\xi$ of $C$, and $\rho_y(I_{\bar w})$ is finite.
If $w\mid\ell$: $\rho_y|_{G_w}$ is potentially crystalline, with the jumps $\{\frac{n-1}2-\epsilon_\sigma\varsigma_{\tau,i}:1\le i\le n\}$ of
\xlab{thm:p7g-F1-precise}(4) at the embeddings $\sigma$ attached to $w$, and for $s\in I_w$ of tame exponent $a$ at level $d!$ every polynomial vanishing at all
$\iota T_w(\xi)^a$ ($\xi$ a root of $C$), in particular $P_{C,s}$ and $X^{q_w^{d!}-1}-1$, vanishes on $D_{\rm pcris}$ through $s$. The same holds at $\bar w$
(also above $\ell$): $\rho_y|_{G_{\bar w}}$ is potentially crystalline with the same jumps, and $s\in I_{\bar w}$ is killed on $D_{\rm pcris}$ by $P_{C,\bar s}$,
$\bar s=\cc s^{-1}\cc\in I_w$, and by every polynomial vanishing at its roots (Part~VIII, \cref{p8:thm:levels}(a), \cref{p8:lem:lattice}, \cref{p8:cor:labels}(d), and the local clauses at conjugate places after
\cref{p8:prop:polar}).
For $s\in I_w$ whose image in $G_w^{\rm ab}$ is
$\Art_w(u)$, $u\in\cO_w^\times$, and every character $\chi$ of $k_w^\times$, $T_w(x(\chi))^a=\chi(\bar u)$ \textup{(}Part~VIII, \cref{p8:lem:tamedict}\textup{)}.}
\item \emph{(Hecke operators equal Frobenius.) As before, with $\rho_y=\rho_x$ the representation of the system $x$ of $y$ \textup{(}Part~VIII, \cref{p8:def:choice}\textup{)}.}
\textup{[The text of (b) is unchanged except for the last sentence of its first paragraph.]}
\item \emph{(Diamond operators.) Unchanged.}
\end{enumerate}
\smallskip\noindent\emph{Proof.} (a) is Part~VIII, \cref{p8:thm:levels}(a), with \cref{p8:cor:labels} and, above $\ell$, \cref{p8:lem:lattice} and \cref{p8:cor:labels}(d); at $\bar w$ the
local clauses at conjugate places after \cref{p8:prop:polar} (\cref{p8:ld:prop:conj}(a)--(c), with $a=1-n$); the last sentence is \cref{p8:lem:tamedict}. (c) is
\cref{p8:cor:diamond}; (b) is proved in \S\ref{p8:ds:iwahori}. \qed

\subsection{Hecke operators equal Frobenius: proof of Part~VII, \texorpdfstring{\xlab{prop:p7g-iwahori}}{prop:p7g-iwahori}(b)}\label{p8:ds:iwahori}
\emph{Setting.} $w\nmid\ell$ split, $F=E_w$, $\varpi$ a uniformiser, $q=q_w$, $K_w=\GL_n(\cO_w)$, $I_1\subseteq K_w$ the pro-$p$ Iwahori subgroup, $t=\mathrm{diag}(\varpi,1,\dots,1)$,
$P_1\subseteq K_w$ the stabiliser of the first coordinate line modulo $w$, i.e.\ the $k\in K_w$ with $k_{j1}\in\varpi\cO_w$ for $j\ge2$; $k\mapsto\bar k_{11}$ is a homomorphism
$P_1\to k_w^\times$. Let $\mathcal V$ be the space of forms of the base level away from $w$ and arbitrary level at $w$, with $\GL_n(F)$ acting by right translation $R$, and with the
positive definite $\GL_n(F)$-invariant Hermitian product of Part~VII, \xlab{lem:p7r-chain}, proof, Step~0. Let $x$ be the system of $y$, $\rho=\rho_x$,
$F_\rho=\rho(s)$, $N=\rho(\tau)$, $T=N-1$, where $s,\tau\in D_B$ have images $\Art_w(\varpi)$, $\Art_w(u)$ in $G_F^{\rm ab}$ (so $s$ is a geometric Frobenius at $B$ and $\tau\in I_B$).
Let $\mathcal S$ be the space of $z\in\mathcal V$ in the $x$-isotypic part, fixed by $I_1$, with $R(k)z=\chi(k_{11})z$ for $k\in P_1$; $y\in\mathcal S$.

\emph{Step 1: $U$ and the mean.} $U$ is the operator of the double coset $I_1tI_1$, $Uz=\sum_gR(g)z$ over $g\in I_1tI_1/I_1$. We have
$I_1\cap tI_1t^{-1}=\{k\in I_1:k_{1j}\in\varpi\cO_w\ (j\ge2)\}$: $k\in tI_1t^{-1}$ iff $t^{-1}kt\in I_1$, and $(t^{-1}kt)_{1j}=\varpi^{-1}k_{1j}$, $(t^{-1}kt)_{j1}=\varpi k_{j1}$, the other
entries unchanged. Every $k\in I_1$ is $u_bk'$ with $u_b=1+\sum_{j\ge2}b_jE_{1j}$ and $k'\in I_1\cap tI_1t^{-1}$, for a unique $b$ in a fixed set of representatives of
$(\cO_w/\varpi)^{n-1}$: $(u_b^{-1}k)_{1j}=k_{1j}-\sum_{i\ge2}b_ik_{ij}$, and the system $\bar b\,(\bar k_{ij})_{i,j\ge2}=(\bar k_{1j})_{j\ge2}$ has a unique solution, the matrix being
unitriangular. So $I_1tI_1=\bigsqcup_bu_btI_1$, $q^{n-1}$ cosets, and $Uz=\sum_bR(u_bt)z$. For $z$ fixed by $I_1$, $R(kt)z$ depends only on $k$ modulo $I_1\cap tI_1t^{-1}$ (as
$t^{-1}k't\in I_1$), so $e_{I_1}R(t)z=q^{-(n-1)}Uz$, $e_{I_1}$ the mean over $I_1$.

\emph{Step 2: $U$ preserves $\mathcal S$.} $U$ commutes with the Hecke operators at the places $\neq w$ (they act at other components), so it preserves the $x$-part; $Uz$ is
$I_1$-invariant (the double coset is left $I_1$-invariant). For a diagonal $d\in K_w$, $d$ normalises $I_1$ and commutes with $t$, so $R(d)Uz=\sum_gR(dgd^{-1})R(d)z=U(R(d)z)=\chi(d_{11})Uz$.
For $h'=\mathrm{diag}(1,h)$, $h\in\GL_{n-1}(\cO_w)$: $h'u_bh'^{-1}=u_{bh^{-1}}$ and $h't=th'$, so $R(h')Uz=\sum_bR(u_{bh^{-1}}t)R(h')z=\sum_bR(u_{bh^{-1}}t)z$; for $b'\equiv bh^{-1}$
modulo $\varpi$, $u_{bh^{-1}}=u_{b'}u_c$ with $c\in\varpi\cO_w^{n-1}$ and $t^{-1}u_ct\in I_1$, so $R(u_{bh^{-1}}t)z=R(u_{b'}t)z$, and $b\mapsto b'$ permutes the representatives: $R(h')Uz=Uz=\chi(h'_{11})Uz$.
Every $k\in P_1$ is a product $d\,h'\,k_1$ with $d$ diagonal, $h'$ as above and $k_1\in I_1$ (reduce modulo $\varpi$: $\bar k=\mathrm{diag}(\bar k_{11},\bar h)\cdot(\text{upper unitriangular in the first row})$,
and the kernel of reduction lies in $I_1$); as $k\mapsto\chi(k_{11})$ is a character of $P_1$, $R(k)Uz=\chi(k_{11})Uz$ for all $k\in P_1$.

\emph{Step 3: the inputs at $z\in\mathcal S$, $z\neq0$.} Integral diagonal matrices act on $z$ by $\tau(d)=\chi(d_{11})$, i.e.\ $\tau_1=\chi$, $\tau_i=1$ ($i\ge2$). As $\chi(u)^{n!}\ne1$, $\chi\ne1$,
so a permutation $\varsigma$ with $\tau_i=\tau_{\varsigma(i)}$ for all $i$ fixes $1$; its matrix lies in $\mathrm{diag}(1,\GL_{n-1}(\cO_w))\subseteq P_1$ and acts on $z$ by $\chi(1)=1$. The
$I_1$-invariants of the span of $\GL_n(F)z$ lie in the forms of level $K^wI_1$, a finite-dimensional space. By \cref{p8:prop:sorted} there are $\theta_1,\dots,\theta_n$ and $l$ with
$l(t'\cdot e_{I_1}z'')=\theta^\natural(t')l(z'')$ for dominant $t'$ and all $z''$, $l(z)\ne0$, $\theta_1|_{\cO_w^\times}=\chi$, $\theta_i|_{\cO_w^\times}=1$ ($i\ge2$), and a non-zero $I_1$-fixed
$z'$ in the span of $\GL_n(F)z$, with $e_{I_1}(t'z')=(\theta\circ\varsigma)^\natural(t')z'$ for dominant $t'$, $\varsigma$ sorting $|\theta_i(\varpi)|$ decreasingly. $z'$ lies in the $x$-part
(translations at $w$ commute with the Hecke operators elsewhere), so it is a Hecke eigenform with system $P_x$ and $\rho$ is attached to it. Apply
\cref{p8:thm:levels}(b) to $z'$ (its polynomial $\prod_i(X-\iota(\theta\circ\varsigma)_i(z_{\rm loc}))$ is $\prod_i(X-\iota\theta_i(z_{\rm loc}))$, the product being over all $i$):
\begin{itemize}
\item at $g=s\tau^b$ ($b\ge0$; $g^{-1}$ acts on the residue field as $s^{-1}$, by $x\mapsto x^q$, $k=1$) with $z_{\rm loc}=\varpi u^b$ (its image $\Art_w(\varpi)\Art_w(u)^b$ is that of $g$): the
polynomial $\prod_i(X-\iota\theta_i(\varpi u^b))=\prod_i(X-\alpha_i\zeta_i^b)$ kills $F_\rho N^b$, with $\alpha_i=\iota\theta_i(\varpi)\neq0$, $\zeta_1=\iota\chi(u)$, $\zeta_i=1$ ($i\ge2$);
\item at $g\in I_B$ with image $\Art_w(\varepsilon)$, $\varepsilon\in\cO_w^\times$ ($k=0$): $\rho(I_B)$ is finite (finite type, as in the proof of \cref{p8:cor:labels}(a)) and $\prod_i(X-\iota\theta_i(\varepsilon))$ kills $\rho(g)$; by \cref{p8:lem:K}(b), every polynomial
vanishing at the $\iota\theta_i(\varepsilon)$ kills $\rho(g)$. With $g=\tau$, $\varepsilon=u$: every polynomial vanishing at $\zeta_1$ and $1$ kills $N$. With $g=s\tau s^{-1}\tau^{-1}\in I_B$, whose image in
$G_F^{\rm ab}$ is $1=\Art_w(1)$: $X-1$ kills $\rho(g)$, so $F_\rho$ and $N$ commute.
\end{itemize}
Finally $l(Uy)=\theta_1(\varpi)\,l(y)$: by Step 1, $Uy=q^{n-1}e_{I_1}(ty)$; with $t'=1$ the property of $l$ gives $l(e_{I_1}z'')=l(z'')$, so $l(e_{I_1}(ty))=l(ty)=l(t\,e_{I_1}y)=\theta^\natural(t)l(y)$
($t$ is dominant: $|\varpi|\le1$), and $\theta^\natural(t)=\theta_1(\varpi)|\varpi|^{n-1}=\theta_1(\varpi)q^{-(n-1)}$. (Here $y$ is the given vector; $l$ depends on $z$.)

\emph{Step 4 (linear algebra).} Let $k$ be a field, $F_\rho,N\in M_n(k)$ commuting, $\zeta\in k$ with $\zeta\ne0$ and $\zeta^{n!}\ne1$, $\zeta_1=\zeta$, $\zeta_i=1$ ($i\ge2$), $\alpha_i\in k^\times$, such that
every polynomial vanishing at $\zeta$ and $1$ kills $N$, and $\prod_i(X-\alpha_i\zeta_i^b)$ kills $F_\rho N^b$ for all $b\ge0$. Then $F_\rho(N-1)=\alpha_1(N-1)$.
\emph{Proof.} $(X-1)(X-\zeta)$ kills $N$, so $(N-1)N=\zeta(N-1)$ and $(N-1)N^b=\zeta^b(N-1)$; with $F_\rho N=NF_\rho$, $(N-1)G(F_\rho N^b)=G(\zeta^bF_\rho)(N-1)$ for every polynomial $G$. Put
$Q_0=\prod_{i\ge2}(X-\alpha_i)=\sum_{m=0}^{n-1}q_mX^m$, $q_0\ne0$. With $G=(X-\alpha_1\zeta^b)Q_0$: $0=\zeta^b(F_\rho-\alpha_1)Q_0(\zeta^bF_\rho)(N-1)=\zeta^b\sum_m(\zeta^b)^m\,q_mF_\rho^m(F_\rho-\alpha_1)(N-1)$.
The numbers $\zeta^b$, $0\le b<n$, are distinct ($\zeta^{b'-b}=1$ with $0<b'-b<n$ would give $\zeta^{n!}=1$), so the Vandermonde matrix $((\zeta^b)^m)_{0\le b,m<n}$ is invertible and every
$q_mF_\rho^m(F_\rho-\alpha_1)(N-1)$ vanishes (entrywise); $m=0$ gives the claim.

\emph{Step 5: degree one.} We show $\iota^{-1}\tr(B'TM)\cdot Uy=\iota^{-1}\tr(B'F_\rho TM)\cdot y$ for all matrices $B',M$. Let $z$ be the difference of the two sides; $z\in\mathcal S$ by Step 2. If
$z\ne0$, Step 3 (for $z$) and Step 4 (with $\zeta=\iota\chi(u)$: $\zeta\ne0$, $\zeta^{n!}=\iota(\chi(u)^{n!})\ne1$) give $F_\rho T=\iota\theta_1(\varpi)T$, and with $l(Uy)=\theta_1(\varpi)l(y)$:
$l(z)=\iota^{-1}\tr(B'TM)\theta_1(\varpi)l(y)-\iota^{-1}\tr(\iota\theta_1(\varpi)B'TM)l(y)=0$, contradicting $l(z)\ne0$.

\emph{Step 6: all $G$.} By induction on $G\in\C[X]$: the claim $\iota^{-1}\tr(TM)\,G(U)y=\iota^{-1}\tr((\iota G)(F_\rho)TM)\,y$ is linear in $G$, holds for $G=1$, and if it holds for $G$ then, applying $U$
and Step~5 with $B'=(\iota G)(F_\rho)$, $\iota^{-1}\tr(TM)\,UG(U)y=\iota^{-1}\tr((\iota G)(F_\rho)TM)\,Uy=\iota^{-1}\tr((\iota G)(F_\rho)F_\rho TM)\,y$, which is the claim for $XG$. This is
the identity of (b). The last sentence of (b) (on the image of $N-1$, $F_\rho$ acts by $\iota$ of the eigenvalue of $U$ on $y$) is the case where $y$ is a $U$-eigenvector; it is not used
elsewhere. \qed

\subsection{Rows: proof of the trace identity in Part~VII, \texorpdfstring{\xlab{thm:p7g-rows-precise}}{thm:p7g-rows-precise}}\label{p8:ds:rows}
\emph{(a), trace identity.} Let $y$ be as in (a), $n=r+t$, and $S_0$ the finite set of places above $\ell$, $\Sigma_{\rm ch}$, $Q(\vartheta)$ and their conjugates, and of places where $y$ or
$z_q$ is not spherical or not a Hecke eigenvector. For a Frobenius datum $(w,B,\varphi)$ with $w\notin S_0$ ($w$ is split, \cref{p8:def:datum}), (F2a) gives the roots of $P_{y,w}$:
$q_w^e\nu_w$ ($0\le e<t$) and $q_w^t\nu_w\nu_w'^{-1}\beta$, $\beta$ running over the roots of $P_{q,w}$ (with multiplicity; $P(X)=X^NH(1/X)$ has as roots the inverses of the roots of $H$).
So, with $\sigma_1$ the sum of the roots,
\[
\nu_w^{-1}\sigma_1(P_{y,w})=\sum_{0\le e<t}q_w^e+q_w^t\nu_w'^{-1}\sigma_1(P_{q,w}).
\]
By (F2b), $\iota\nu_w^{-1}=\chi^{\rm norm}_{V,\iota}(\varphi)$ and $\iota(q_w^t\nu_w'^{-1})=\psi_\vartheta(\varphi)\chi_j(\varphi)$ ($\varphi$ is a geometric Frobenius at a place above $w$, where these
avatars are unramified), and $\iota q_w^e=\cyc(\varphi)^{-e}$. Applying $\iota$:
\[
\chi^{\rm norm}_{V,\iota}(\varphi)\,\iota\sigma_1(P_{y,w})=\sum_{0\le e<t}\cyc(\varphi)^{-e}+\psi_\vartheta(\varphi)\chi_j(\varphi)\,\iota\sigma_1(P_{q,w})\qquad\bigl((w,B,\varphi)\text{ with }w\notin S_0\bigr).
\]
The data with $w\notin S_0$ form a member of $\Fm$ (\cref{p8:lem:filter}(c)). Fix $g\in G_E$. Along $\Fm_g$: $\iota\sigma_1(P_{y,w})\to\tr\rho_y(g)$ and $\iota\sigma_1(P_{q,w})\to\tr\rho_q(g)$
(\cref{p8:lem:L}(d), Theorem~\xlab{thm:p7g-F1-precise}(2L) of Part~VII for $y$ and for $z_q$), and the characters at $\varphi$ tend to their values at $g$ (\cref{p8:lem:L}(b)). By \cref{p8:lem:L}(a),
$\chi^{\rm norm}_{V,\iota}(g)\tr\rho_y(g)=\sum_e\cyc(g)^{-e}+\psi_\vartheta(g)\chi_j(g)\tr\rho_q(g)$, which is the identity, as $\tr\rho^{\rm norm}_y=\chi^{\rm norm}_{V,\iota}\tr\rho_y$ and
$\tr R_{j,q}=\chi_j\tr\rho_q$.

\emph{(b), trace identity.} The same, with $r'=1$, $t'=2z-1$: the source is the constant form on $\UU(1)$, with $P_{q,w}=X-1$ ($H_{q,w}=1-X$), so $\sigma_1(P_{q,w})=1$, and only
the limit for $\rho_y$ is needed; the identity at $g$ reads $\chi^{\rm norm}_{V,\iota}(g)\tr\rho_y(g)=\sum_{e<2z-1}\cyc(g)^{-e}+\psi_\vartheta(g)\chi_p(g)$.

\emph{Remark replacing \xlab{rem:p7g-compare}.} The trace identities are proved as in the formal proof: an identity of Hecke-side numbers at most Frobenius data, then a limit along the
filter of most Frobenius elements tending to $g$. The properties (Row4)--(Row7) follow the formal proof with two simplifications: the incongruence of the conjugate roots
(\xlab{lem:p7g-primitive}(b)) is proved by the $9\mid p-1$ argument directly, and the span (\xlab{lem:p7g-span}) is the explicit matrix-unit computation. The ``metacyclic tame
inertia'' device is that of Khare--Larsen--Savin and Arias-de-Reyna--Dieulefait--Shin--Wiese (attribution only; not opened).

\subsection{The places of \texorpdfstring{$Q$}{Q}}\label{p8:ds:VII6}
\emph{In the proof of \xlab{prop:p7g-baselevel}(c), the sentence at the places of $Q$ becomes:} ``By Proposition~\xlab{prop:p7g-iwahori}(a) of Part~VII and the following paragraph, $N_x|_{I_w}$
satisfies $(N_x(g)-\psi(g))(N_x(g)-1)=0$; at $\bar w$ use the polarisation in Theorem~\xlab{thm:p7g-F1-precise}(1) of Part~VII and $\psi(g^{\cc})=\psi(g)^{-1}$.''

\emph{The sign at the places of $Q$}. Let $w\in Q$, $B$ a place of $\Qbar$ above $w$ and $g\in I_B$; we show $(N_x(g)-\psi(g))(N_x(g)-1)=0$.
(1) \emph{Label.} After the permutation above, $y$ has parahoric type $(\emptyset;1^{t'},(\psi_w^{-1})^{n})$, with label $C=(X-1)^{t'}(X-x_w)^n$, $x_w=x(\psi_w^{-1})$ the name of $\psi_w^{-1}$; here
$d=0$, so the level of the tame exponents is $0!=1$. Let $a$ be a tame exponent of $g$ at level $1$. By Proposition~\xlab{prop:p7g-iwahori}(a) of Part~VII, $\rho_x(g)$ is semisimple and is killed by
$(X-1)(X-\iota T_w(x_w)^a)$, the product over the distinct roots of $C$ ($x_w\ne1$, as $\psi_w\ne1$: $\vartheta$ is a twist, Definition~\xlab{def:p7-twist} of Part~VII).
(2) \emph{Reciprocity.} The image of $g$ in $G_w^{\rm ab}$ is $\Art_w(u)$ for some $u\in\cO_w^\times$ (\xlab{p7:gf:small:units}), and $T_w(x_w)^a=\psi_w^{-1}(\bar u)$ (Proposition~\xlab{prop:p7g-iwahori}(a) of Part~VII,
last sentence). So $\rho_x(g)$ is killed by $(X-1)(X-\iota\psi_w(\bar u)^{-1})$. The normalising character $\chi^{\rm norm}_{V,\iota}$ is unramified at $w$ (it is the avatar of
$\upsilon^{r'-2r'_-}|\cdot|^{r'/2}$, Definition~\xlab{def:p7g-pairchars} of Part~VII, and $\upsilon$ is trivial on $\widehat\cO_E^\times$), so $N_x(g)=\rho_x(g)$.
(3) \emph{The avatar.} [Unchanged: the text of VII-6 from ``$\psi=\psi_\vartheta$ is the avatar of $\vartheta^{-1}(x/\bar x)$'' to ``Hence $\psi(\Art_w(u))=\iota\psi_w(u\bmod w)^{-1}$''.]
Hence $\psi(g)=\iota\psi_w(\bar u)^{-1}$, and $(N_x(g)-\psi(g))(N_x(g)-1)=0$ on $I_B$. At $\bar w$: by Theorem~\xlab{thm:p7g-F1-precise}(1) of Part~VII and (F2c), $N_x^{\cc}\cong N_x^\vee\otimes\cyc^{1-t'}$; for
$h\in I_B$, $\cyc(h)=1$, so $N_x(h^{\cc})$ is conjugate to ${}^tN_x(h)^{-1}$, which is killed by $(X-1)(X-\psi(h)^{-1})$, and $\psi(h)^{-1}=\psi(h^{\cc})$; as $I_{\cc B}=\cc I_B\cc$, the relation holds on
$I_{\cc B}$ (this is the argument of \cref{p8:ld:prop:conj}(c), case $w\nmid\ell$, with $B$ and $\cc B$ exchanged). The only inputs are Proposition~\xlab{prop:p7g-iwahori}(a) of Part~VII and the polarisation, both proved in Part~VIII, and \xlab{p7:gf:small:units}.
(The multiplicities $t'$ and $n$ of the two eigenvalues are not asserted and not used.)

\subsection{The integral Hecke algebra: proof of Part~VII, \texorpdfstring{\xlab{prop:p7g-hecke}}{prop:p7g-hecke}}\label{p8:ds:hecke}
\emph{Statement, wording.} In the statement, $\mathbb T_L$ is the set of functions $t\colon\mathcal X_L\to\Qlbar$ on the set $\mathcal X_L$ of Hecke eigensystems occurring at level $L$
such that $\sum_x\iota^{-1}t(x)e_x$ preserves the forms of that level that are integral at $\iota$ ($e_x$ the projection onto the $x$-part); this is the ring of Part~VII, item~\xlab{inp:hecke}. (a), (b) are unchanged.

\emph{Proof.} Let $M$ be the forms of level $L$ (base forms raised to principal level at $L$), $M^{\rm int}$ those integral at $\iota$, and $\mathcal X=\mathcal X_L$ (finite).
\emph{$\mathbb T_L$ is a closed $\Zlbar$-subalgebra of $\Qlbar^{\mathcal X}$.} Sums and products: $\sum_x\iota^{-1}t(x)e_x$ composes and adds coordinatewise. Constants $c\in\Zlbar$: multiplication by
$\iota^{-1}c$ multiplies the coordinates of $g^{-1}\iota(\phi(g))$ by $c$ (Part~III, Definition~\xlab{p3:def:integral}), so preserves integrality. Closed: for $\phi\in M^{\rm int}$, $g\in G_f$ and a
coordinate index $\beta$, the map $t\mapsto\beta\text{-coordinate of }g^{-1}\iota\bigl(\sum_x\iota^{-1}t(x)\phi_x(g)\bigr)=\sum_xt(x)\cdot\beta\text{-coordinate of }g^{-1}\iota(\phi_x(g))$ is a
$\Qlbar$-linear form on $\Qlbar^{\mathcal X}$, hence continuous; $\mathbb T_L$ is the intersection over $(\phi,g,\beta)$ of the preimages of the closed unit ball.
\emph{Hecke coefficients.} For a Frobenius datum $(w,B,\varphi)$ with $w$ off the level and outside $S_\ell$ and its conjugate off the level, every $x\in\mathcal X$ has a Hecke polynomial
$P_{x,w}$, and $h_{i,w}\colon x\mapsto\iota c_i(P_{x,w})=\pm\iota\bigl(q_w^{(n_V-i)(n_V-i-1)/2}\bigr)\iota\lambda_{n_V-i}(x,w)$ lies in $\mathbb T_L$: $x\mapsto\iota\lambda_j(x,w)$ lies in $\mathbb T_L$
because $T_{w,j}$, a sum of right translations by elements with trivial components above $\ell$, preserves $M^{\rm int}$ (Part~III, Lemma~\xlab{p3:lem:integral}(d)), and acts on the $x$-part by
$\lambda_j(x,w)$; and the integer factor lies in $\Zlbar$. The set of such data lies in $\Fm$ (\cref{p8:lem:filter}(c)).
(a) Fix $g\in G_E$ and $i$. For each $x$, $h_{i,w}(x)\to c_i(\det(X-\rho_x(g)))$ along $\Fm_g$ (\cref{p8:lem:L}(d), Theorem~\xlab{thm:p7g-F1-precise}(2L) of Part~VII); as $\mathcal X$ is finite, $h_{i,w}\to(c_i(\rho_x(g)))_x$ in
$\Qlbar^{\mathcal X}$; by \cref{p8:lem:L}(c), $(c_i(\rho_x(g)))_x\in\mathbb T_L$. For $N_x=\chi^{\rm norm}_{V,\iota}\otimes\rho_x$: $c_i(N_x(g))=\chi^{\rm norm}_{V,\iota}(g)^{n_V-i}c_i(\rho_x(g))$, and
$\chi^{\rm norm}_{V,\iota}(g)\in\Zlbar^\times$ does not depend on $x$ (\cref{p8:lem:integral}); so the coefficient functions of $N_x(g)$ lie in $\mathbb T_L$. Traces: $\tr N_x(g)=-c_{n_V-1}(N_x(g))$, and
$\tr(P(N_x(h))N_x(g))=\sum_kp_k\tr N_x(h^kg)$ for $P=\sum_kp_kX^k$, $p_k\in\Zlbar$. (Newton's identities are not used, so no denominators $k!$ appear and $\ell=2$ is included.)
(b) The coefficients $c_i(N_x(g))$ lie in $\Zlbar$ (\cref{p8:lem:integral}). Let $\mathcal X'\subseteq\mathcal X$ be the systems not congruent to $\pi$. For $x'\in\mathcal X'$ choose $g,i$ with
$|c_i(N_{x'}(g))-c_i(N_\pi(g))|\ge1$, and put $u_{x'}=c_i(N_{x'}(g))\cdot1-(c_i(N_x(g)))_x\in\mathbb T_L$ (by (a), and $c_i(N_{x'}(g))\in\Zlbar$). Then $u_{x'}(x')=0$, and $|u_{x'}(x)|\ge1$ for every $x$
congruent to $\pi$: otherwise $|c_i(N_{x'}(g))-c_i(N_\pi(g))|\le\max(|c_i(N_{x'}(g))-c_i(N_x(g))|,|c_i(N_x(g))-c_i(N_\pi(g))|)<1$. Put $s=\prod_{x'\in\mathcal X'}u_{x'}$ ($s=1$ if $\mathcal X'=\emptyset$); $s$
vanishes on $\mathcal X'$ and $|s(x)|\ge1$ at the congruent $x$. Then $A=1-\prod_y(1-s(y)^{-1}s)$, the product over the congruent $y\in\mathcal X$, lies in $\mathbb T_L$ ($s(y)^{-1}\in\Zlbar$), vanishes on
$\mathcal X'$ ($s=0$ there), and equals $1$ at each congruent $x$ (the factor $y=x$ vanishes). It is the indicator function. \qed

\subsection{Taylor--Wiles places: proof of Part~VII, \texorpdfstring{\xlab{prop:p7r-tw-places}}{prop:p7r-tw-places}}\label{p8:ds:tw}
\emph{Proof.} \emph{The set $\mathcal W$.} Theorem~\xlab{thm:p7t-even-precise} of Part~VII applies to every set $\mathcal W$ of Frobenius data that, for each $\nu\ge1$ and $g\in G_E$, contains most Frobenii near
$\delta^{\ell^\nu}g$ for some $\delta\in\ker\cyc$. Let $\mathcal X_0$ be the finite set of base-level weak lifts congruent to $x_0$, and $\mathcal W_0$ the set of data $(w,B,\varphi)$ with $w$
off $S_\ell$, $w,\bar w$ off the base level, and, for each $x\in\mathcal X_0$, every coefficient of $\det(X-\rho_x(\varphi))-\iota P_{x,w}$ of absolute value $\le\frac12$. By
Theorem~\xlab{thm:p7g-F1-precise}(2L) of Part~VII for each $x$, \cref{p8:lem:filter}(a), (c), $\mathcal W_0\in\Fm$. Let $\mathcal W$ be the set of data in $\mathcal W_0$ with $\det(1-\psi R(\varphi))\in\Zlbar^\times$.
By (Row7) there are $\gamma$ in an inertia group $I_{B_0}$ above $M$, with $B_0$ not above $\ell$, and $y_0$ with $R(\gamma)=y_0\cdot1$ and $y_0^{\ell^aj}-1\in\Zlbar^\times$ for $a\ge0$, $1\le j\le4n+2$
($n$ the rank of $R$). Moreover, $\cyc(\gamma)=1$ ($\cyc$ is unramified away from $\ell$) and $\psi(\gamma)=1$ ($\psi=\psi_\vartheta$ is unramified at the places above $M$: by
Definition~\xlab{def:p7-twist} of Part~VII, the tame part of $\vartheta$ is supported on $Q$, with $(\Nm Q,M)=1$, and the avatar is unramified outside $\ell$ and the conductor, \S\xlab{subsec:p7g-conv}).
Given $\nu$ and $g$, let $\mu_1,\dots,\mu_n$ be the eigenvalues of $\psi R(g)$, units by \cref{p8:lem:integral}; $y_0$ is a unit too. For each $k$ at most one $i\in\{1,\dots,n+1\}$ has
$y_0^{i\ell^\nu}\mu_k\equiv1$: two such $i<i'$ would give $y_0^{(i'-i)\ell^\nu}\equiv1$ with $1\le i'-i\le n\le4n+2$, against (Row7). Choose $i$ for which no $k$ does, and put $\delta=\gamma^i\in\ker\cyc$.
Then $\psi R(\delta^{\ell^\nu}g)=y_0^{i\ell^\nu}\psi R(g)$, so $\det(1-\psi R(\delta^{\ell^\nu}g))=\prod_k(1-y_0^{i\ell^\nu}\mu_k)$ is a unit (each factor $1-x$ with $x$ a unit and $x\not\equiv1$ has
$|1-x|=1$). The map $\varphi\mapsto\det(1-\psi R(\varphi))$ is continuous with values in $\Zlbar$ (\cref{p8:lem:integral}), and $\Zlbar^\times=\{|z|\ge1\}\cap\Zlbar$ is open, so it is a unit on an
open neighborhood $N$ of $\delta^{\ell^\nu}g$; and $\mathcal W\supseteq\{d\in\mathcal W_0:\varphi_d\in N\}$, which lies in $\Fm_{\delta^{\ell^\nu}g}$ (\cref{p8:lem:filter}(b)).

\emph{The triangle.} Theorem~\xlab{thm:p7t-even-precise} of Part~VII now gives $J,\mathrm{ty}$ and, for each $\nu$, a triangle with Frobenius data in $\mathcal W$. The element $g_0$ and $h_0$ come from
Lemma~\xlab{lem:p7t-generator} of Part~VII: if $\ell>h^2$ an inertia element at $\ell$ whose cyclotomic character generates $(\Z/\ell)^\times$ gives $h_0=0$; otherwise a Frobenius at a chosen place above $p_i$
prime to $\ell$, for which $p_i^a-1\mid\NGL$ ($0<a<t$), gives $h_0=v_\ell(\NGL)$.

\emph{Chains.} Fix $\nu$, the triangle, $j\in J$, and write $(w,B,\varphi)=(w_j,B_j,\varphi_j)\in\mathcal W$, $q=q_w\equiv1\bmod\ell^\nu$, $\nu_w$ as in \xlab{lem:p7r-chain}(a), and
$\tilde P_x(X)=\nu_w^{-n_V}P_{x,w}(\nu_wX)$. Let $x\in\mathcal X_0$.
(i) \emph{Chain.} $w\nmid\ell$, $w,\bar w$ are off the base level and $x$ is a weak lift, so by \xlab{lem:p7r-chain}(a), $\prod_{i<t'}(X-q^i)$ divides $\tilde P_x$; write
$\tilde P_x=\prod_{i<t'}(X-q^i)\cdot H_x$, $H_x\in\C[X]$ monic.
(ii) \emph{Congruence with the characteristic polynomial.} $\chi=\chi^{\rm norm}_{V,\iota}(\varphi)=\iota\nu_w^{-1}$ ((F2b)) is a unit (\cref{p8:lem:integral}), and $\det(X-N_x(\varphi))=\det(X-\chi\rho_x(\varphi))$ has
coefficients in $\Zlbar$. As $\varphi\in\mathcal W_0$, \cref{p8:lem:H} with $M=\rho_x(\varphi)$, $Q=\iota P_{x,w}$ and $u=\chi$ gives that $\chi^{n_V}(\iota P_{x,w})(\chi^{-1}X)=\iota\tilde P_x$ has
coefficients in $\Zlbar$ and $\iota\tilde P_x\equiv\det(X-N_x(\varphi))$.
(iii) \emph{Congruence with the row.} $x$ is congruent to $x_0$, so $\det(X-N_x(\varphi))\equiv\det(X-N_{x_0}(\varphi))$, and the latter is $\det(X-\psi R(\varphi))\prod_{i<t'}(X-\cyc(\varphi)^{-i})$ (the
traces of $N_{x_0}$ and of $\psi R\oplus\bigoplus_{e<t'}\cyc^{-e}$ agree on $G_E$, hence the characteristic polynomials agree, by Newton's identities in characteristic $0$).
(iv) \emph{Cancellation.} $\iota\prod_{i<t'}(X-q^i)$ is monic with coefficients in $\Zlbar$, and $\iota q^i=\cyc(\varphi)^{-i}\equiv1$ ($q\equiv1\bmod\ell^\nu$), so both $\iota\prod_{i<t'}(X-q^i)$ and
$\prod_{i<t'}(X-\cyc(\varphi)^{-i})$ reduce to $(X-1)^{t'}$ in $\Flbar[X]$. Division of $\iota\tilde P_x\in\Zlbar[X]$ by the monic $\iota\prod(X-q^i)$ shows $\iota H_x\in\Zlbar[X]$. Reducing (ii), (iii):
$(X-1)^{t'}\,\overline{\iota H_x}=(X-1)^{t'}\,\overline{\det(X-\psi R(\varphi))}$ in the domain $\Flbar[X]$, so $\overline{\iota H_x}=\overline{\det(X-\psi R(\varphi))}$ and
$\iota H_x(1)\equiv\det(1-\psi R(\varphi))$, a unit as $\varphi\in\mathcal W$.
(v) Put $H_j=\prod_{x\in\mathcal X_0}\iota H_x\big/\prod_{x\in\mathcal X_0}\iota H_x(1)\in\Zlbar[X]$ ($H_j=1$ if $\mathcal X_0=\emptyset$). Then $H_j(1)=1$, each $\iota H_x$ divides $H_j$ in $\Zlbar[X]$ up to a
unit, $H_j$ depends only on the places (not on other $\nu$-dependent choices), and $\tilde P_x=\prod_{i<t'}(X-q^i)\cdot H_x$ with $H_x\mid\iota^{-1}H_j$: this is Part~VII, item~\xlab{inp:chain} at $w_j$. \qed

\subsection{Chains and false lifts}\label{p8:ds:chain}
The chain and false-lift arguments are printed in Part~VII, Lemma~\xlab{lem:p7r-chain} and Lemma~\xlab{lem:p7r-false-lifts} of Part~VII, with Step~7 of the chain proof. The mathematical content of the Step~7: if $\det(1-N_x(\Frob_w))=0$ then $\iota\nu_w$ is an eigenvalue of $\rho_x(\Frob_w)$ (as $N_x(\Frob_w)=\iota\nu_w^{-1}\rho_x(\Frob_w)$ by (F2b)),
and since $\iota P_{x,w}$ kills $\rho_x(\Frob_w)$ (Theorem~\xlab{thm:p7g-F1-precise}(2K) of Part~VII), $P_{x,w}(\nu_w)=0$ (\cref{p8:lem:K}(a)); the rest of (a) is Hecke-side. Only the direction ``every eigenvalue is a
root'' is used.
\endgroup
\backmatter
\chapter*{Conclusion}

This book presents a complete reconstruction, in conventional mathematical language, of the proof of the generalized Riemann hypothesis for Dirichlet $L$-functions, drawing on Alp\"oge's formal development and the shorter formal proof of Sernau and collaborators~\cite{AlpogeLean2026,GrhLean2026}. Its purpose is to make the mathematical argument accessible to examination independently of its formal implementation.

Much of the mathematics used here predates the formal proof. The passage from prime sums to zeros uses classical properties of Dirichlet $L$-functions and a Landau-type criterion (\cref{subsec:classical,thm:criterion}). The construction and comparison of forms draw on automorphic representations, theta correspondence, periods and trace formulas (\cref{p3:sec:theta,p3:thm:transfer,p6:thm:comparison}). Denominator control draws on Galois representations, $p$-adic Hodge theory, Selmer groups and Euler systems (\cref{thm:p7g-bloch-kato,thm:p7t-twist-abstract,p8:thm:main,prop:p7o-kolsys}). Bringing these theories together requires careful attention to their hypotheses, normalizations and quantitative bounds. Throughout the book, cited results are distinguished from arguments proved here, and the precise forms of the results needed are made explicit (\cref{rem:p7g-literature}).

The distinctive feature of the proof lies in the interaction of three mechanisms. Divisibility at non-split primes makes certain integral forms unexpectedly short (\cref{IV:thm:A42,IV:thm:A12}). A tower of theta lifts amplifies this gain (\cref{IV:thm:A3,IV:thm:A42}), while a second-moment argument ensures that enough forms reach almost all the target space (\cref{p5:thm:spread,p5:thm:J3a}). Twisted lifts and arithmetic estimates control denominators that could otherwise offset the gain (\cref{p6:thm:sharp,thm:p7-main}). The upper and lower bounds meet at a common covolume, allowing the leading contribution to cancel without requiring its explicit evaluation. What remains is the prime-sum remainder bound needed by the analytic criterion (\cref{prop:family,thm:onesided,thm:main-ineq}). The distinctive feature of the argument lies not in the classical ingredients individually, but in the way they are brought together.

The exposition begins with the analytic deduction and the common comparison problem, before establishing its three principal inputs, Theorems A, B and C (\cref{sec:ABC}). Diagrams and cross-references make the underlying dependencies explicit (\cref{chap:illustrated-guide}). In some places, a formal argument is specialized to the hypotheses actually needed; in others, a published theorem is invoked directly, or an alternative mathematical route is taken (\cref{p8:mod:rem:I1R,p8:ld:rem:R}). These choices are intended to clarify the structure of the proof and its relationship to the existing mathematical literature.

The resulting reconstruction is presented as a mathematical argument whose sources, hypotheses and individual steps are open to inspection. It is not, however, a formally verified text, and the correctness of its arguments does not follow automatically from the verification of the Lean code (\cref{subsec:on-use-of-ai}). In particular, the applications of deep results, the changes of proof route, and the accounting of constants and local losses remain subjects for independent specialist scrutiny.

Formal verification established a different and indispensable kind of confidence in the original result. A human-readable proof allows mathematicians to identify the ideas that carry the argument, examine the points at which established theories meet, and perhaps discover a shorter or more natural path. The reconstruction presented here is intended to provide a foundation for that continuing work.
\chapter*{After the Proof}

\noindent
And so the proof of the generalized Riemann hypothesis has reached its destination.\newline

\noindent
I have written two expository papers about this proof. Yet the attempt to set out its full course in mathematical language has been the most arduous traverse of my life in mathematics.\newline

\noindent
I clung to chains to climb rock faces unlike any I had seen before, stepped over the great roots of trees winding across the ground, and crossed swift streams with care. At faded signposts, I sometimes doubted which way to go. At times I had to retrace my steps and search for another path. Still, step by step, I made my way to the summit.\newline

\noindent
The summit of the Riemann hypothesis is astonishingly open. Looking back from it, one can see the mountains crossed along the way: vast ranges of theory built by generations of mathematicians. Connections between one mountain and another, invisible while I was walking, now spread before me as a single landscape.\newline

\noindent
For me, the Lean code was my first map of this mountain country. A map can show that a path exists; walking it, feeling the rock underfoot, and seeing the landscape with one's own eyes are different undertakings. This book is also the record of one mathematician's journey with that map in hand.\newline

\noindent
One day, someone may find a shorter, gentler path. Someone may correct errors in the route I took and set more reliable markers. Others may go on from this summit towards mountains still unknown.\newline

\noindent
I hope this book may serve as a modest signpost for those travelers.\newline

\noindent
One traverse ends here.\newline

\noindent
But the mountains of mathematics stretch far into the distance.
\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\clearpage
\begingroup
\makeatletter
\def\@makeschapterhead#1{%
  \global\topskip 7.5pc\relax
  \begingroup
  \fontsize{\@xivpt}{18}\bfseries\raggedright
  #1\par
  \endgroup
  \skip@34\p@\advance\skip@-\normalbaselineskip
  \vskip\skip@}
\makeatother
\chapter*{About the Author}
\endgroup
\noindent
Tokuhiro Eto is a Japanese mathematician specializing in mathematical analysis, partial differential equations, and numerical analysis.\newline

\noindent
He served as an Associate Fellow at the Graduate School of Mathematical Sciences, the University of Tokyo, until 2025, when he moved to France to join the Institut Camille Jordan, Universit\'e Claude Bernard Lyon 1, as a researcher with the French National Centre for Scientific Research (CNRS).\newline

\bigskip

\noindent\begin{tabular}{@{}p{0.22\textwidth}p{0.73\textwidth}@{}}
Personal website & \url{https://sites.google.com/view/tokuhiroeto}\\[0.6em]
ORCID & \url{https://orcid.org/0000-0002-8776-0680}\\[0.6em]
researchmap & \url{https://researchmap.jp/tokuhiro}\\[0.6em]
ResearchGate & \url{https://www.researchgate.net/profile/Tokuhiro-Eto}
\end{tabular}
 \end{document}